\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[OT2,T5,T2A,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{iftex}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{pdflscape}
\usepackage{adjustbox}
\usepackage{diagbox}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false,pageanchor=false]{hyperref}
\usepackage{lightlinks}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}
\pdfglyphtounicode{tfm:wncyr10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyr10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyr10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyr10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyr10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyr10/J}{0408}
\pdfglyphtounicode{tfm:wncyr10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyr10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyr10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyr10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyr10/A}{0410}
\pdfglyphtounicode{tfm:wncyr10/B}{0411}
\pdfglyphtounicode{tfm:wncyr10/V}{0412}
\pdfglyphtounicode{tfm:wncyr10/G}{0413}
\pdfglyphtounicode{tfm:wncyr10/D}{0414}
\pdfglyphtounicode{tfm:wncyr10/E}{0415}
\pdfglyphtounicode{tfm:wncyr10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyr10/Z}{0417}
\pdfglyphtounicode{tfm:wncyr10/I}{0418}
\pdfglyphtounicode{tfm:wncyr10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyr10/K}{041A}
\pdfglyphtounicode{tfm:wncyr10/L}{041B}
\pdfglyphtounicode{tfm:wncyr10/M}{041C}
\pdfglyphtounicode{tfm:wncyr10/N}{041D}
\pdfglyphtounicode{tfm:wncyr10/O}{041E}
\pdfglyphtounicode{tfm:wncyr10/P}{041F}
\pdfglyphtounicode{tfm:wncyr10/R}{0420}
\pdfglyphtounicode{tfm:wncyr10/S}{0421}
\pdfglyphtounicode{tfm:wncyr10/T}{0422}
\pdfglyphtounicode{tfm:wncyr10/U}{0423}
\pdfglyphtounicode{tfm:wncyr10/F}{0424}
\pdfglyphtounicode{tfm:wncyr10/H}{0425}
\pdfglyphtounicode{tfm:wncyr10/C}{0426}
\pdfglyphtounicode{tfm:wncyr10/Q}{0427}
\pdfglyphtounicode{tfm:wncyr10/X}{0428}
\pdfglyphtounicode{tfm:wncyr10/W}{0429}
\pdfglyphtounicode{tfm:wncyr10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyr10/Y}{042B}
\pdfglyphtounicode{tfm:wncyr10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyr10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyr10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyr10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyr10/a}{0430}
\pdfglyphtounicode{tfm:wncyr10/b}{0431}
\pdfglyphtounicode{tfm:wncyr10/v}{0432}
\pdfglyphtounicode{tfm:wncyr10/g}{0433}
\pdfglyphtounicode{tfm:wncyr10/d}{0434}
\pdfglyphtounicode{tfm:wncyr10/e}{0435}
\pdfglyphtounicode{tfm:wncyr10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyr10/z}{0437}
\pdfglyphtounicode{tfm:wncyr10/i}{0438}
\pdfglyphtounicode{tfm:wncyr10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyr10/k}{043A}
\pdfglyphtounicode{tfm:wncyr10/l}{043B}
\pdfglyphtounicode{tfm:wncyr10/m}{043C}
\pdfglyphtounicode{tfm:wncyr10/n}{043D}
\pdfglyphtounicode{tfm:wncyr10/o}{043E}
\pdfglyphtounicode{tfm:wncyr10/p}{043F}
\pdfglyphtounicode{tfm:wncyr10/r}{0440}
\pdfglyphtounicode{tfm:wncyr10/s}{0441}
\pdfglyphtounicode{tfm:wncyr10/t}{0442}
\pdfglyphtounicode{tfm:wncyr10/u}{0443}
\pdfglyphtounicode{tfm:wncyr10/f}{0444}
\pdfglyphtounicode{tfm:wncyr10/h}{0445}
\pdfglyphtounicode{tfm:wncyr10/c}{0446}
\pdfglyphtounicode{tfm:wncyr10/q}{0447}
\pdfglyphtounicode{tfm:wncyr10/x}{0448}
\pdfglyphtounicode{tfm:wncyr10/w}{0449}
\pdfglyphtounicode{tfm:wncyr10/hard}{044A}
\pdfglyphtounicode{tfm:wncyr10/y}{044B}
\pdfglyphtounicode{tfm:wncyr10/soft}{044C}
\pdfglyphtounicode{tfm:wncyr10/ze}{044D}
\pdfglyphtounicode{tfm:wncyr10/yu}{044E}
\pdfglyphtounicode{tfm:wncyr10/ya}{044F}
\pdfglyphtounicode{tfm:wncyr10/yo}{0451}
\pdfglyphtounicode{tfm:wncyr10/dj}{0452}
\pdfglyphtounicode{tfm:wncyr10/ye}{0454}
\pdfglyphtounicode{tfm:wncyr10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyr10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyr10/j}{0458}
\pdfglyphtounicode{tfm:wncyr10/lj}{0459}
\pdfglyphtounicode{tfm:wncyr10/nj}{045A}
\pdfglyphtounicode{tfm:wncyr10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyr10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyr10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyr10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyr10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyr10/fita}{0473}
\pdfglyphtounicode{tfm:wncyr10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyr10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyi10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyi10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyi10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyi10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyi10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyi10/J}{0408}
\pdfglyphtounicode{tfm:wncyi10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyi10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyi10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyi10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyi10/A}{0410}
\pdfglyphtounicode{tfm:wncyi10/B}{0411}
\pdfglyphtounicode{tfm:wncyi10/V}{0412}
\pdfglyphtounicode{tfm:wncyi10/G}{0413}
\pdfglyphtounicode{tfm:wncyi10/D}{0414}
\pdfglyphtounicode{tfm:wncyi10/E}{0415}
\pdfglyphtounicode{tfm:wncyi10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyi10/Z}{0417}
\pdfglyphtounicode{tfm:wncyi10/I}{0418}
\pdfglyphtounicode{tfm:wncyi10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyi10/K}{041A}
\pdfglyphtounicode{tfm:wncyi10/L}{041B}
\pdfglyphtounicode{tfm:wncyi10/M}{041C}
\pdfglyphtounicode{tfm:wncyi10/N}{041D}
\pdfglyphtounicode{tfm:wncyi10/O}{041E}
\pdfglyphtounicode{tfm:wncyi10/P}{041F}
\pdfglyphtounicode{tfm:wncyi10/R}{0420}
\pdfglyphtounicode{tfm:wncyi10/S}{0421}
\pdfglyphtounicode{tfm:wncyi10/T}{0422}
\pdfglyphtounicode{tfm:wncyi10/U}{0423}
\pdfglyphtounicode{tfm:wncyi10/F}{0424}
\pdfglyphtounicode{tfm:wncyi10/H}{0425}
\pdfglyphtounicode{tfm:wncyi10/C}{0426}
\pdfglyphtounicode{tfm:wncyi10/Q}{0427}
\pdfglyphtounicode{tfm:wncyi10/X}{0428}
\pdfglyphtounicode{tfm:wncyi10/W}{0429}
\pdfglyphtounicode{tfm:wncyi10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyi10/Y}{042B}
\pdfglyphtounicode{tfm:wncyi10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyi10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyi10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyi10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyi10/a}{0430}
\pdfglyphtounicode{tfm:wncyi10/b}{0431}
\pdfglyphtounicode{tfm:wncyi10/v}{0432}
\pdfglyphtounicode{tfm:wncyi10/g}{0433}
\pdfglyphtounicode{tfm:wncyi10/d}{0434}
\pdfglyphtounicode{tfm:wncyi10/e}{0435}
\pdfglyphtounicode{tfm:wncyi10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyi10/z}{0437}
\pdfglyphtounicode{tfm:wncyi10/i}{0438}
\pdfglyphtounicode{tfm:wncyi10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyi10/k}{043A}
\pdfglyphtounicode{tfm:wncyi10/l}{043B}
\pdfglyphtounicode{tfm:wncyi10/m}{043C}
\pdfglyphtounicode{tfm:wncyi10/n}{043D}
\pdfglyphtounicode{tfm:wncyi10/o}{043E}
\pdfglyphtounicode{tfm:wncyi10/p}{043F}
\pdfglyphtounicode{tfm:wncyi10/r}{0440}
\pdfglyphtounicode{tfm:wncyi10/s}{0441}
\pdfglyphtounicode{tfm:wncyi10/t}{0442}
\pdfglyphtounicode{tfm:wncyi10/u}{0443}
\pdfglyphtounicode{tfm:wncyi10/f}{0444}
\pdfglyphtounicode{tfm:wncyi10/h}{0445}
\pdfglyphtounicode{tfm:wncyi10/c}{0446}
\pdfglyphtounicode{tfm:wncyi10/q}{0447}
\pdfglyphtounicode{tfm:wncyi10/x}{0448}
\pdfglyphtounicode{tfm:wncyi10/w}{0449}
\pdfglyphtounicode{tfm:wncyi10/hard}{044A}
\pdfglyphtounicode{tfm:wncyi10/y}{044B}
\pdfglyphtounicode{tfm:wncyi10/soft}{044C}
\pdfglyphtounicode{tfm:wncyi10/ze}{044D}
\pdfglyphtounicode{tfm:wncyi10/yu}{044E}
\pdfglyphtounicode{tfm:wncyi10/ya}{044F}
\pdfglyphtounicode{tfm:wncyi10/yo}{0451}
\pdfglyphtounicode{tfm:wncyi10/dj}{0452}
\pdfglyphtounicode{tfm:wncyi10/ye}{0454}
\pdfglyphtounicode{tfm:wncyi10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyi10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyi10/j}{0458}
\pdfglyphtounicode{tfm:wncyi10/lj}{0459}
\pdfglyphtounicode{tfm:wncyi10/nj}{045A}
\pdfglyphtounicode{tfm:wncyi10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyi10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyi10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyi10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyi10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyi10/fita}{0473}
\pdfglyphtounicode{tfm:wncyi10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyi10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyb10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyb10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyb10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyb10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyb10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyb10/J}{0408}
\pdfglyphtounicode{tfm:wncyb10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyb10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyb10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyb10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyb10/A}{0410}
\pdfglyphtounicode{tfm:wncyb10/B}{0411}
\pdfglyphtounicode{tfm:wncyb10/V}{0412}
\pdfglyphtounicode{tfm:wncyb10/G}{0413}
\pdfglyphtounicode{tfm:wncyb10/D}{0414}
\pdfglyphtounicode{tfm:wncyb10/E}{0415}
\pdfglyphtounicode{tfm:wncyb10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyb10/Z}{0417}
\pdfglyphtounicode{tfm:wncyb10/I}{0418}
\pdfglyphtounicode{tfm:wncyb10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyb10/K}{041A}
\pdfglyphtounicode{tfm:wncyb10/L}{041B}
\pdfglyphtounicode{tfm:wncyb10/M}{041C}
\pdfglyphtounicode{tfm:wncyb10/N}{041D}
\pdfglyphtounicode{tfm:wncyb10/O}{041E}
\pdfglyphtounicode{tfm:wncyb10/P}{041F}
\pdfglyphtounicode{tfm:wncyb10/R}{0420}
\pdfglyphtounicode{tfm:wncyb10/S}{0421}
\pdfglyphtounicode{tfm:wncyb10/T}{0422}
\pdfglyphtounicode{tfm:wncyb10/U}{0423}
\pdfglyphtounicode{tfm:wncyb10/F}{0424}
\pdfglyphtounicode{tfm:wncyb10/H}{0425}
\pdfglyphtounicode{tfm:wncyb10/C}{0426}
\pdfglyphtounicode{tfm:wncyb10/Q}{0427}
\pdfglyphtounicode{tfm:wncyb10/X}{0428}
\pdfglyphtounicode{tfm:wncyb10/W}{0429}
\pdfglyphtounicode{tfm:wncyb10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyb10/Y}{042B}
\pdfglyphtounicode{tfm:wncyb10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyb10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyb10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyb10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyb10/a}{0430}
\pdfglyphtounicode{tfm:wncyb10/b}{0431}
\pdfglyphtounicode{tfm:wncyb10/v}{0432}
\pdfglyphtounicode{tfm:wncyb10/g}{0433}
\pdfglyphtounicode{tfm:wncyb10/d}{0434}
\pdfglyphtounicode{tfm:wncyb10/e}{0435}
\pdfglyphtounicode{tfm:wncyb10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyb10/z}{0437}
\pdfglyphtounicode{tfm:wncyb10/i}{0438}
\pdfglyphtounicode{tfm:wncyb10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyb10/k}{043A}
\pdfglyphtounicode{tfm:wncyb10/l}{043B}
\pdfglyphtounicode{tfm:wncyb10/m}{043C}
\pdfglyphtounicode{tfm:wncyb10/n}{043D}
\pdfglyphtounicode{tfm:wncyb10/o}{043E}
\pdfglyphtounicode{tfm:wncyb10/p}{043F}
\pdfglyphtounicode{tfm:wncyb10/r}{0440}
\pdfglyphtounicode{tfm:wncyb10/s}{0441}
\pdfglyphtounicode{tfm:wncyb10/t}{0442}
\pdfglyphtounicode{tfm:wncyb10/u}{0443}
\pdfglyphtounicode{tfm:wncyb10/f}{0444}
\pdfglyphtounicode{tfm:wncyb10/h}{0445}
\pdfglyphtounicode{tfm:wncyb10/c}{0446}
\pdfglyphtounicode{tfm:wncyb10/q}{0447}
\pdfglyphtounicode{tfm:wncyb10/x}{0448}
\pdfglyphtounicode{tfm:wncyb10/w}{0449}
\pdfglyphtounicode{tfm:wncyb10/hard}{044A}
\pdfglyphtounicode{tfm:wncyb10/y}{044B}
\pdfglyphtounicode{tfm:wncyb10/soft}{044C}
\pdfglyphtounicode{tfm:wncyb10/ze}{044D}
\pdfglyphtounicode{tfm:wncyb10/yu}{044E}
\pdfglyphtounicode{tfm:wncyb10/ya}{044F}
\pdfglyphtounicode{tfm:wncyb10/yo}{0451}
\pdfglyphtounicode{tfm:wncyb10/dj}{0452}
\pdfglyphtounicode{tfm:wncyb10/ye}{0454}
\pdfglyphtounicode{tfm:wncyb10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyb10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyb10/j}{0458}
\pdfglyphtounicode{tfm:wncyb10/lj}{0459}
\pdfglyphtounicode{tfm:wncyb10/nj}{045A}
\pdfglyphtounicode{tfm:wncyb10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyb10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyb10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyb10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyb10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyb10/fita}{0473}
\pdfglyphtounicode{tfm:wncyb10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyb10/izhitsa}{0475}
\DeclareRobustCommand{\textcyr}[1]{{\fontencoding{OT2}\fontfamily{wncyr}\selectfont\pdfnoligatures\font #1}}

\makeatletter\newcommand{\NoetherNewcommand}{\@ifstar{\Noether@nc{*}}{\Noether@nc{}}}\def\Noether@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother
\newcommand{\NoetherRosetteGlyph}{%
  \begin{tikzpicture}[x=0.1363584905660377pt,y=-0.1363584905660377pt,baseline=(current bounding box.south)]
    \path[use as bounding box] (0,0) rectangle (108,108);
    \fill[even odd rule]
    (33.5,84) -- (32.5,83) -- (30.5,83) -- (29,81.5) -- (29,76.5) -- (30.5,75) -- (31.5,75) -- (32.5,74) -- (34.5,74) -- (36,72.5) -- (36,71.5) -- (35.5,71) -- (33.5,71) -- (33,70.5) -- (33,69.5) -- (30.5,67) -- (28.5,69) -- (26.5,69) -- (24.5,71) -- (23.5,71) -- (22.5,72) -- (21.5,72) -- (20.5,73) -- (18.5,73) -- (17.5,72) -- (16.5,73) -- (16,72.5) -- (16,68.5) -- (18.5,66) -- (19.5,66) -- (20,65.5) -- (20,64.5) -- (26,58.5) -- (26,56.5) -- (24,54.5) -- (24,53.5) -- (17,46.5) -- (17,45.5) -- (16.5,45) -- (15.5,45) -- (15,44.5) -- (15,42.5) -- (15.5,42) -- (17.5,42) -- (19.5,44) -- (20.5,44) -- (21,44.5) -- (20,45.5) -- (21,46.5) -- (21,47.5) -- (22,48.5) -- (22,49.5) -- (29,56.5) -- (29,57.5) -- (27,59.5) -- (27,60.5) -- (26,61.5) -- (26,62.5) -- (24,64.5) -- (24,65.5) -- (22,67.5) -- (22.5,68) -- (24.5,68) -- (25.5,67) -- (28.5,67) -- (29.5,66) -- (31.5,66) -- (32.5,65) -- (33.5,65) -- (34.5,64) -- (36.5,64) -- (37.5,63) -- (38.5,63) -- (39.5,62) -- (41.5,62) -- (42.5,61) -- (44.5,61) -- (45.5,60) -- (46.5,60) -- (47.5,59) -- (48.5,59) -- (49,58.5) -- (49,57.5) -- (49.5,57) -- (51.5,57) -- (52,56.5) -- (50.5,55) -- (49.5,55) -- (48.5,54) -- (47.5,54) -- (46.5,53) -- (45.5,53) -- (43,50.5) -- (43,49.5) -- (42,48.5) -- (42,47.5) -- (41.5,47) -- (40.5,47) -- (39.5,48) -- (33.5,48) -- (32,46.5) -- (32,44.5) -- (34,42.5) -- (34,40.5) -- (33.5,40) -- (32.5,40) -- (31.5,39) -- (26.5,39) -- (26,38.5) -- (26,35.5) -- (27.5,34) -- (31.5,34) -- (33,35.5) -- (33,36.5) -- (34.5,38) -- (37.5,38) -- (38,37.5) -- (38,36.5) -- (41,33.5) -- (41,31.5) -- (40,30.5) -- (40,27.5) -- (39,26.5) -- (39,25.5) -- (38,24.5) -- (38,23.5) -- (37,22.5) -- (37,19.5) -- (37.5,19) -- (38.5,20) -- (39.5,20) -- (41,21.5) -- (41,24.5) -- (42,25.5) -- (42,27.5) -- (43,28.5) -- (43,30.5) -- (44,31.5) -- (44,35.5) -- (45,36.5) -- (45,37.5) -- (45.5,38) -- (46.5,38) -- (47,38.5) -- (47,40.5) -- (48,41.5) -- (48,42.5) -- (49,43.5) -- (49,44.5) -- (50,45.5) -- (50,48.5) -- (53,51.5) -- (52,52.5) -- (52,55.5) -- (53.5,57) -- (56.5,57) -- (58.5,59) -- (59.5,59) -- (60.5,60) -- (61.5,60) -- (62,60.5) -- (62,61.5) -- (63,62.5) -- (63,64.5) -- (63.5,65) -- (64.5,65) -- (65.5,64) -- (68.5,64) -- (69.5,65) -- (73.5,65) -- (74,65.5) -- (74,66.5) -- (75,67.5) -- (75,68.5) -- (75.5,69) -- (76,68.5) -- (76,66.5) -- (76.5,66) -- (78.5,68) -- (80.5,68) -- (81.5,69) -- (84.5,69) -- (85,68.5) -- (84,67.5) -- (84,65.5) -- (83.5,65) -- (82.5,65) -- (82,64.5) -- (82.5,64) -- (84.5,64) -- (86,65.5) -- (86,66.5) -- (88.5,69) -- (89.5,69) -- (90,69.5) -- (90,70.5) -- (91,71.5) -- (91,72.5) -- (93,74.5) -- (91.5,76) -- (90.5,76) -- (88.5,74) -- (87.5,74) -- (86.5,73) -- (85.5,73) -- (83.5,71) -- (82.5,71) -- (81.5,70) -- (80.5,70) -- (79.5,69) -- (77.5,69) -- (74.5,72) -- (73.5,72) -- (73,72.5) -- (73,74.5) -- (73.5,75) -- (78.5,75) -- (79.5,74) -- (80.5,74) -- (81,74.5) -- (81,78.5) -- (80,79.5) -- (80,80.5) -- (78.5,82) -- (73.5,82) -- (73,81.5) -- (73,79.5) -- (72,78.5) -- (72,77.5) -- (71.5,77) -- (70.5,77) -- (69.5,76) -- (68.5,76) -- (68,76.5) -- (68,77.5) -- (67,78.5) -- (67,79.5) -- (66.5,80) -- (65.5,80) -- (65,80.5) -- (66,81.5) -- (64.5,83) -- (63,81.5) -- (63,79.5) -- (62,78.5) -- (62,77.5) -- (61,76.5) -- (61,74.5) -- (60,73.5) -- (60,72.5) -- (59,71.5) -- (59,68.5) -- (58,67.5) -- (58,64.5) -- (56,62.5) -- (56,61.5) -- (55.5,61) -- (54.5,62) -- (53.5,62) -- (52,63.5) -- (52,64.5) -- (51,65.5) -- (51,66.5) -- (50,67.5) -- (50,68.5) -- (49,69.5) -- (49,70.5) -- (48,71.5) -- (48,75.5) -- (46,77.5) -- (46,79.5) -- (44.5,81) -- (42.5,81) -- (42,80.5) -- (44,78.5) -- (44,77.5) -- (43.5,77) -- (41.5,77) -- (39.5,75) -- (38.5,76) -- (37.5,76) -- (37,76.5) -- (37,78.5) -- (36,79.5) -- (38,81.5) -- (38,82.5) -- (37.5,83) -- (34.5,83) -- cycle
    (65.5,22) -- (63.5,22) -- (63,21.5) -- (63.5,21) -- (65.5,21) -- (66,21.5) -- cycle
    (55.5,28) -- (53.5,28) -- (53,27.5) -- (53.5,27) -- (54.5,27) -- (57.5,24) -- (59.5,24) -- (60,24.5) -- (57.5,27) -- (56.5,27) -- cycle
    (64.5,26) -- (64,25.5) -- (64.5,25) -- (65,25.5) -- cycle
    (63.5,29) -- (63,28.5) -- (63,27.5) -- (63.5,27) -- (64.5,27) -- (65,27.5) -- cycle
    (58.5,55) -- (57,53.5) -- (57,52.5) -- (56,51.5) -- (56,49.5) -- (57,48.5) -- (57,46.5) -- (60,43.5) -- (60,42.5) -- (59.5,42) -- (58.5,42) -- (58,41.5) -- (59,40.5) -- (59,39.5) -- (61.5,37) -- (62.5,37) -- (63.5,36) -- (65.5,36) -- (66.5,37) -- (68.5,37) -- (70,35.5) -- (69,34.5) -- (69,32.5) -- (68,31.5) -- (68.5,31) -- (74.5,31) -- (75,31.5) -- (75,32.5) -- (76,33.5) -- (76,35.5) -- (75,36.5) -- (75,37.5) -- (72,40.5) -- (72,41.5) -- (71,42.5) -- (72,43.5) -- (72,44.5) -- (72.5,45) -- (73.5,45) -- (74.5,46) -- (75.5,46) -- (76.5,45) -- (78.5,45) -- (79.5,44) -- (80,44.5) -- (80,47.5) -- (79.5,48) -- (77.5,48) -- (76.5,49) -- (74.5,49) -- (73.5,50) -- (71.5,50) -- (70.5,51) -- (68.5,51) -- (67.5,52) -- (65.5,52) -- (64.5,53) -- (63.5,53) -- (62.5,54) -- (59.5,54) -- cycle
    (86.5,50) -- (85.5,50) -- (85,49.5) -- (86,48.5) -- (86,46.5) -- (85.5,46) -- (82.5,46) -- (81.5,47) -- (81,46.5) -- (82,45.5) -- (82,44.5) -- (82.5,44) -- (84.5,44) -- (86.5,42) -- (88.5,42) -- (89.5,41) -- (92.5,41) -- (93,41.5) -- (93,42.5) -- (94,43.5) -- (94,44.5) -- (93.5,45) -- (92.5,45) -- (88.5,49) -- (87.5,49) -- cycle
    (44,42.5) -- (43.5,42) -- (43,42.5) -- (43.5,43) -- cycle
    (45,43.5) -- (44.5,43) -- (44,43.5) -- (44.5,44) -- cycle
    (80.5,60) -- (79.5,60) -- (79,59.5) -- (79,56.5) -- (81,54.5) -- (81,53.5) -- (82.5,52) -- (83,52.5) -- (83,53.5) -- (82,54.5) -- (82,55.5) -- (81.5,56) -- (80.5,56) -- (80,56.5) -- (80,57.5) -- (81,58.5) -- (81,59.5) -- cycle
    (55.5,54) -- (55,53.5) -- (55.5,53) -- (56,53.5) -- cycle
    (43,65.5) -- (42.5,65) -- (42,65.5) -- (42.5,66) -- cycle
    (61,67.5) -- (60.5,67) -- (60,67.5) -- (60.5,68) -- cycle
    (47,69.5) -- (47,68.5) -- (46.5,68) -- (46,68.5) -- (46,69.5) -- (46.5,70) -- cycle
    (62,68.5) -- (61.5,68) -- (61,68.5) -- (61.5,69) -- cycle
    (67.5,97) -- (65.5,97) -- (64,95.5) -- (64,94.5) -- (61.5,92) -- (60.5,92) -- (54.5,86) -- (53.5,86) -- (49.5,90) -- (48.5,90) -- (47.5,91) -- (46.5,91) -- (45.5,92) -- (45,91.5) -- (45,90.5) -- (45.5,90) -- (46.5,90) -- (48.5,88) -- (49.5,88) -- (54.5,83) -- (55.5,83) -- (60.5,88) -- (61.5,88) -- (62.5,89) -- (63.5,89) -- (64,89.5) -- (64,90.5) -- (64.5,91) -- (66.5,91) -- (67,90.5) -- (66,89.5) -- (67,88.5) -- (65,86.5) -- (65,85.5) -- (65.5,85) -- (66.5,85) -- (67,85.5) -- (67,86.5) -- (68,87.5) -- (68,90.5) -- (69,91.5) -- (69,94.5) -- (70,95.5) -- (69.5,96) -- (68.5,96) -- cycle
    (40.5,96) -- (36.5,96) -- (36,95.5) -- (37,94.5) -- (37,91.5) -- (40.5,88) -- (41.5,88) -- (42,88.5) -- (41,89.5) -- (41,92.5) -- (42,93.5) -- (42,94.5) -- cycle;
  \end{tikzpicture}%
}
\newunicodechar{§}{\S{}}
\newunicodechar{—}{---}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{glyphsource}
\GlyphSourceBegin{SC}{0}{MFSMKL+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{722 [890]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<02D2> <2014>
<057C> <3001>
<057D> <3002>
<0585> <300A>
<0586> <300B>
<2527> <4E00>
<2528> <4E01>
<252B> <4E03>
<2530> <4E07>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2538> <4E0E>
<2544> <4E13>
<2545> <4E14>
<254F> <4E1B>
<2550> <4E1C>
<2559> <4E22>
<255B> <4E24>
<255C> <4E25>
<255E> <4E27>
<2562> <4E2A>
<2565> <4E2D>
<256D> <4E32>
<2577> <4E3A>
<2578> <4E3B>
<257C> <4E3E>
<2585> <4E45>
<258A> <4E48>
<258B> <4E49>
<258E> <4E4B>
<2591> <4E4E>
<259F> <4E58>
<25A6> <4E5D>
<25A8> <4E5F>
<25B2> <4E66>
<25DE> <4E86>
<25E1> <4E88>
<25E2> <4E89>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EE> <4E92>
<25F0> <4E94>
<25F7> <4E9A>
<25F8> <4E9B>
<2605> <4EA1>
<260B> <4EA4>
<260F> <4EA6>
<2611> <4EA7>
<2625> <4EB2>
<2633> <4EBA>
<2639> <4EC0>
<263E> <4EC5>
<2646> <4ECA>
<2648> <4ECB>
<264C> <4ECD>
<264D> <4ECE>
<2656> <4ED6>
<2668> <4EE3>
<266A> <4EE4>
<266D> <4EE5>
<2675> <4EEC>
<2687> <4EF6>
<2688> <4EF7>
<268C> <4EFB>
<2694> <4EFF>
<26B0> <4F17>
<26B2> <4F18>
<26B6> <4F1A>
<26BD> <4F20>
<26D2> <4F30>
<26D7> <4F34>
<26E3> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FB> <4F4E>
<2702> <4F53>
<2704> <4F55>
<270A> <4F59>
<270D> <4F5B>
<270E> <4F5C>
<2743> <4F7F>
<2755> <4F8B>
<276D> <4F9B>
<2771> <4F9D>
<277E> <4FA7>
<27A5> <4FBF>
<27AF> <4FC3>
<27B0> <4FC4>
<27D5> <4FDD>
<27DF> <4FE1>
<27F0> <4FEE>
<2822> <500D>
<282A> <5012>
<2843> <501F>
<2874> <503C>
<2886> <5047>
<2897> <504F>
endbfchar
100 beginbfchar
<28A9> <505A>
<28AD> <505C>
<28DC> <5076>
<2986> <50CF>
<2A5A> <5141>
<2A5D> <5143>
<2A60> <5145>
<2A65> <5148>
<2A69> <514B>
<2A6E> <514D>
<2A93> <5165>
<2A98> <5168>
<2A9F> <516B>
<2AA2> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AAE> <5173>
<2AAF> <5174>
<2AB1> <5176>
<2AB3> <5178>
<2AC5> <5185>
<2ACE> <518D>
<2AE2> <5199>
<2B04> <51B2>
<2B05> <51B3>
<2B0A> <51B5>
<2B24> <51C6>
<2B36> <51CF>
<2B55> <51E0>
<2B56> <51E1>
<2B63> <51ED>
<2B74> <51F8>
<2B78> <51FA>
<2B79> <51FB>
<2B7D> <51FD>
<2B8C> <5206>
<2B8F> <5207>
<2B92> <520A>
<2B9C> <5212>
<2BA2> <5217>
<2BA5> <5219>
<2BA6> <521A>
<2BAA> <521D>
<2BAD> <5220>
<2BB4> <5224>
<2BBC> <5229>
<2BBF> <522B>
<2BC5> <5230>
<2BCE> <5236>
<2BCF> <5237>
<2BD6> <523B>
<2BED> <524D>
<2BF8> <5254>
<2C1C> <5269>
<2C78> <529B>
<2C7B> <529E>
<2C7C> <529F>
<2C7D> <52A0>
<2C7E> <52A1>
<2C87> <52A8>
<2C88> <52A9>
<2CA7> <52BF>
<2CC4> <52D2>
<2D0C> <52FE>
<2D7A> <533A>
<2D8D> <5341>
<2D93> <5347>
<2D94> <5348>
<2D96> <534A>
<2D9E> <534F>
<2DA3> <5353>
<2DA5> <5355>
<2DC9> <5370>
<2DCE> <5373>
<2DD0> <5374>
<2DD5> <5377>
<2DEA> <5386>
<2DF0> <538B>
<2E0C> <539F>
<2E3D> <53BB>
<2E48> <53C2>
<2E52> <53C8>
<2E55> <53CA>
<2E56> <53CB>
<2E57> <53CC>
<2E59> <53CD>
<2E5E> <53D1>
<2E65> <53D6>
<2E66> <53D7>
<2E67> <53D8>
<2E68> <53D9>
<2E7A> <53E3>
<2E7C> <53E5>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E94> <53F7>
<2EA3> <5404>
endbfchar
100 beginbfchar
<2EA7> <5408>
<2EAB> <540C>
<2EAD> <540D>
<2EAE> <540E>
<2EB1> <5411>
<2ED0> <5426>
<2EDB> <542B>
<2F0B> <5448>
<2F0F> <544A>
<2F20> <5458>
<2F38> <5468>
<2F4A> <5473>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<2FC6> <54CD>
<2FE4> <54E5>
<2FEE> <54EA>
<3053> <552F>
<307F> <5546>
<3342> <56DB>
<3346> <56DE>
<334A> <56E0>
<3363> <56F0>
<3369> <56F4>
<3373> <56FA>
<3376> <56FD>
<3377> <56FE>
<3385> <5706>
<3389> <5708>
<33BC> <5728>
<33C5> <5730>
<33D2> <573A>
<33E4> <5747>
<33F4> <5750>
<3447> <578B>
<3490> <57C3>
<34BB> <57DF>
<34EB> <57FA>
<3529> <5821>
<35FD> <589E>
<3686> <58EB>
<368D> <58F0>
<36A6> <5904>
<36AB> <5907>
<36B9> <590D>
<36BE> <590F>
<36CF> <5916>
<36D4> <591A>
<36DB> <591F>
<36E6> <5927>
<36EA> <5929>
<36F5> <5931>
<36F8> <5934>
<3712> <5947>
<372D> <5956>
<3743> <5960>
<3780> <597D>
<378C> <5982>
<37E9> <59A8>
<3840> <59CB>
<384C> <59D0>
<38CC> <5A01>
<3BEC> <5B50>
<3BF5> <5B57>
<3BF7> <5B58>
<3BF8> <5B59>
<3C07> <5B64>
<3C0C> <5B66>
<3C42> <5B83>
<3C4D> <5B88>
<3C4F> <5B89>
<3C56> <5B8C>
<3C73> <5B9A>
<3C77> <5B9C>
<3C7A> <5B9E>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CC9> <5BC6>
<3CFC> <5BDF>
<3D38> <5BF9>
<3D3B> <5BFB>
<3D3C> <5BFC>
<3D44> <5C01>
<3D49> <5C04>
<3D4C> <5C06>
<3D5D> <5C0F>
<3D62> <5C11>
<3D65> <5C14>
<3D68> <5C16>
<3D6C> <5C1A>
<3D71> <5C1D>
<3D7D> <5C24>
<3D94> <5C31>
<3DA9> <5C3D>
<3DAA> <5C3E>
<3DAC> <5C40>
<3DD0> <5C55>
<3DDC> <5C5E>
<411B> <5DE5>
endbfchar
100 beginbfchar
<411C> <5DE6>
<4128> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412F> <5DF4>
<414F> <5E0C>
<4176> <5E26>
<4181> <5E2D>
<4182> <5E2E>
<4193> <5E38>
<419E> <5E42>
<41ED> <5E72>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41FA> <5E7A>
<4205> <5E7F>
<4211> <5E86>
<4222> <5E8F>
<4228> <5E94>
<422A> <5E95>
<4248> <5EA6>
<42F5> <5EF6>
<42F8> <5EF7>
<42FF> <5EFA>
<4308> <5F00>
<430C> <5F02>
<430F> <5F03>
<4324> <5F0F>
<432F> <5F15>
<4345> <5F20>
<436C> <5F31>
<437C> <5F3A>
<43AE> <5F52>
<43AF> <5F53>
<43B4> <5F55>
<43CD> <5F62>
<43E7> <5F71>
<43F9> <5F7C>
<4402> <5F80>
<4403> <5F81>
<4407> <5F84>
<4408> <5F85>
<440D> <5F88>
<4410> <5F8B>
<4422> <5F97>
<4440> <5FAA>
<444C> <5FAE>
<445B> <5FB7>
<446F> <5FC3>
<4471> <5FC5>
<4472> <5FC6>
<4489> <5FD7>
<44AD> <5FEB>
<44BE> <5FF5>
<44CC> <5FFD>
<44D2> <6001>
<44E2> <600E>
<44EE> <6015>
<44F8> <601D>
<4509> <6027>
<4525> <603B>
<4542> <6050>
<4546> <6052>
<4561> <6062>
<4578> <606F>
<4579> <6070>
<459E> <6089>
<45D9> <60AC>
<4606> <60C5>
<4646> <60EF>
<464B> <60F3>
<4680> <610F>
<469E> <611F>
<46D5> <613F>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<4872> <6218>
<4874> <621A>
<488E> <622A>
<48B4> <6240>
<48D0> <624B>
<48D3> <624D>
<48DB> <6253>
<48E3> <6258>
<48F7> <6267>
<48FB> <6269>
<4912> <6279>
<491B> <627E>
<491C> <627F>
<492E> <628A>
<494F> <62A5>
<4965> <62B5>
<496E> <62BD>
<497A> <62C5>
<4981> <62C9>
<49AB> <62E5>
<49B0> <62E9>
<49B3> <62EC>
endbfchar
50 beginbfchar
<49CE> <6301>
<49D6> <6307>
<49DC> <6309>
<4A64> <6362>
<4A74> <636E>
<4A9F> <6388>
<4AA0> <6389>
<4AAF> <6392>
<4ACF> <63A5>
<4AD3> <63A7>
<4AD6> <63A8>
<4B11> <63CF>
<4B13> <63D0>
<4B15> <63D2>
<4B34> <63E1>
<4B48> <63ED>
<4B57> <63F4>
<4C06> <6458>
<4C5B> <6487>
<4C6C> <6491>
<4CD8> <64CD>
<4DB1> <652F>
<4DBB> <6536>
<4DC0> <6539>
<4DC8> <653E>
<4DD0> <6545>
<4DD4> <6548>
<4DEC> <6559>
<4DEE> <655B>
<4DF9> <6563>
<4E0C> <6570>
<4E11> <6574>
<4E35> <6587>
<4E53> <6599>
<4E70> <65AD>
<4E74> <65B0>
<4E88> <65B9>
<4E8F> <65BD>
<4EB4> <65CF>
<4ED7> <65E0>
<4EDC> <65E2>
<4EE3> <65E5>
<F246> <5177>
<F263> <5305>
<F266> <5316>
<F26B> <535A>
<F6D1> <2018>
<F6D2> <2019>
<F6D3> <201C>
<F6D4> <201D>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GW{2014}{02D2}{890}\GW{2018}{F6D1}{1000}\GW{2019}{F6D2}{1000}\GW{201C}{F6D3}{1000}\GW{201D}{F6D4}{1000}%
\GC{3001}{057C}{1000}\GC{3002}{057D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{4E00}{2527}{1000}%
\GC{4E01}{2528}{1000}\GC{4E03}{252B}{1000}\GC{4E07}{2530}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}%
\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E0E}{2538}{1000}\GC{4E13}{2544}{1000}\GC{4E14}{2545}{1000}%
\GC{4E1B}{254F}{1000}\GC{4E1C}{2550}{1000}\GC{4E22}{2559}{1000}\GC{4E24}{255B}{1000}\GC{4E25}{255C}{1000}%
\GC{4E27}{255E}{1000}\GC{4E2A}{2562}{1000}\GC{4E2D}{2565}{1000}\GC{4E32}{256D}{1000}\GC{4E3A}{2577}{1000}%
\GC{4E3B}{2578}{1000}\GC{4E3E}{257C}{1000}\GC{4E45}{2585}{1000}\GC{4E48}{258A}{1000}\GC{4E49}{258B}{1000}%
\GC{4E4B}{258E}{1000}\GC{4E4E}{2591}{1000}\GC{4E58}{259F}{1000}\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A8}{1000}%
\GC{4E66}{25B2}{1000}\GC{4E86}{25DE}{1000}\GC{4E88}{25E1}{1000}\GC{4E89}{25E2}{1000}\GC{4E8B}{25E4}{1000}%
\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4E9A}{25F7}{1000}%
\GC{4E9B}{25F8}{1000}\GC{4EA1}{2605}{1000}\GC{4EA4}{260B}{1000}\GC{4EA6}{260F}{1000}\GC{4EA7}{2611}{1000}%
\GC{4EB2}{2625}{1000}\GC{4EBA}{2633}{1000}\GC{4EC0}{2639}{1000}\GC{4EC5}{263E}{1000}\GC{4ECA}{2646}{1000}%
\GC{4ECB}{2648}{1000}\GC{4ECD}{264C}{1000}\GC{4ECE}{264D}{1000}\GC{4ED6}{2656}{1000}\GC{4EE3}{2668}{1000}%
\GC{4EE4}{266A}{1000}\GC{4EE5}{266D}{1000}\GC{4EEC}{2675}{1000}\GC{4EF6}{2687}{1000}\GC{4EF7}{2688}{1000}%
\GC{4EFB}{268C}{1000}\GC{4EFF}{2694}{1000}\GC{4F17}{26B0}{1000}\GC{4F18}{26B2}{1000}\GC{4F1A}{26B6}{1000}%
\GC{4F20}{26BD}{1000}\GC{4F30}{26D2}{1000}\GC{4F34}{26D7}{1000}\GC{4F3C}{26E3}{1000}\GC{4F46}{26EE}{1000}%
\GC{4F4D}{26F9}{1000}\GC{4F4E}{26FB}{1000}\GC{4F53}{2702}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}%
\GC{4F5B}{270D}{1000}\GC{4F5C}{270E}{1000}\GC{4F7F}{2743}{1000}\GC{4F8B}{2755}{1000}\GC{4F9B}{276D}{1000}%
\GC{4F9D}{2771}{1000}\GC{4FA7}{277E}{1000}\GC{4FBF}{27A5}{1000}\GC{4FC3}{27AF}{1000}\GC{4FC4}{27B0}{1000}%
\GC{4FDD}{27D5}{1000}\GC{4FE1}{27DF}{1000}\GC{4FEE}{27F0}{1000}\GC{500D}{2822}{1000}\GC{5012}{282A}{1000}%
\GC{501F}{2843}{1000}\GC{503C}{2874}{1000}\GC{5047}{2886}{1000}\GC{504F}{2897}{1000}\GC{505A}{28A9}{1000}%
\GC{505C}{28AD}{1000}\GC{5076}{28DC}{1000}\GC{50CF}{2986}{1000}\GC{5141}{2A5A}{1000}\GC{5143}{2A5D}{1000}%
\GC{5145}{2A60}{1000}\GC{5148}{2A65}{1000}\GC{514B}{2A69}{1000}\GC{514D}{2A6E}{1000}\GC{5165}{2A93}{1000}%
\GC{5168}{2A98}{1000}\GC{516B}{2A9F}{1000}\GC{516C}{2AA2}{1000}\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}%
\GC{5173}{2AAE}{1000}\GC{5174}{2AAF}{1000}\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{5178}{2AB3}{1000}%
\GC{5185}{2AC5}{1000}\GC{518D}{2ACE}{1000}\GC{5199}{2AE2}{1000}\GC{51B2}{2B04}{1000}\GC{51B3}{2B05}{1000}%
\GC{51B5}{2B0A}{1000}\GC{51C6}{2B24}{1000}\GC{51CF}{2B36}{1000}\GC{51E0}{2B55}{1000}\GC{51E1}{2B56}{1000}%
\GC{51ED}{2B63}{1000}\GC{51F8}{2B74}{1000}\GC{51FA}{2B78}{1000}\GC{51FB}{2B79}{1000}\GC{51FD}{2B7D}{1000}%
\GC{5206}{2B8C}{1000}\GC{5207}{2B8F}{1000}\GC{520A}{2B92}{1000}\GC{5212}{2B9C}{1000}\GC{5217}{2BA2}{1000}%
\GC{5219}{2BA5}{1000}\GC{521A}{2BA6}{1000}\GC{521D}{2BAA}{1000}\GC{5220}{2BAD}{1000}\GC{5224}{2BB4}{1000}%
\GC{5229}{2BBC}{1000}\GC{522B}{2BBF}{1000}\GC{5230}{2BC5}{1000}\GC{5236}{2BCE}{1000}\GC{5237}{2BCF}{1000}%
\GC{523B}{2BD6}{1000}\GC{524D}{2BED}{1000}\GC{5254}{2BF8}{1000}\GC{5269}{2C1C}{1000}\GC{529B}{2C78}{1000}%
\GC{529E}{2C7B}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52A1}{2C7E}{1000}\GC{52A8}{2C87}{1000}%
\GC{52A9}{2C88}{1000}\GC{52BF}{2CA7}{1000}\GC{52D2}{2CC4}{1000}\GC{52FE}{2D0C}{1000}\GC{5305}{F263}{1000}%
\GC{5316}{F266}{1000}\GC{533A}{2D7A}{1000}\GC{5341}{2D8D}{1000}\GC{5347}{2D93}{1000}\GC{5348}{2D94}{1000}%
\GC{534A}{2D96}{1000}\GC{534F}{2D9E}{1000}\GC{5353}{2DA3}{1000}\GC{5355}{2DA5}{1000}\GC{535A}{F26B}{1000}%
\GC{5370}{2DC9}{1000}\GC{5373}{2DCE}{1000}\GC{5374}{2DD0}{1000}\GC{5377}{2DD5}{1000}\GC{5386}{2DEA}{1000}%
\GC{538B}{2DF0}{1000}\GC{539F}{2E0C}{1000}\GC{53BB}{2E3D}{1000}\GC{53C2}{2E48}{1000}\GC{53C8}{2E52}{1000}%
\GC{53CA}{2E55}{1000}\GC{53CB}{2E56}{1000}\GC{53CC}{2E57}{1000}\GC{53CD}{2E59}{1000}\GC{53D1}{2E5E}{1000}%
\GC{53D6}{2E65}{1000}\GC{53D7}{2E66}{1000}\GC{53D8}{2E67}{1000}\GC{53D9}{2E68}{1000}\GC{53E3}{2E7A}{1000}%
\GC{53E5}{2E7C}{1000}\GC{53E6}{2E7D}{1000}\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}%
\GC{53F3}{2E8E}{1000}\GC{53F7}{2E94}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}%
\GC{540D}{2EAD}{1000}\GC{540E}{2EAE}{1000}\GC{5411}{2EB1}{1000}\GC{5426}{2ED0}{1000}\GC{542B}{2EDB}{1000}%
\GC{5448}{2F0B}{1000}\GC{544A}{2F0F}{1000}\GC{5458}{2F20}{1000}\GC{5468}{2F38}{1000}\GC{5473}{2F4A}{1000}%
\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{54CD}{2FC6}{1000}\GC{54E5}{2FE4}{1000}%
\GC{54EA}{2FEE}{1000}\GC{552F}{3053}{1000}\GC{5546}{307F}{1000}\GC{56DB}{3342}{1000}\GC{56DE}{3346}{1000}%
\GC{56E0}{334A}{1000}\GC{56F0}{3363}{1000}\GC{56F4}{3369}{1000}\GC{56FA}{3373}{1000}\GC{56FD}{3376}{1000}%
\GC{56FE}{3377}{1000}\GC{5706}{3385}{1000}\GC{5708}{3389}{1000}\GC{5728}{33BC}{1000}\GC{5730}{33C5}{1000}%
\GC{573A}{33D2}{1000}\GC{5747}{33E4}{1000}\GC{5750}{33F4}{1000}\GC{578B}{3447}{1000}\GC{57C3}{3490}{1000}%
\GC{57DF}{34BB}{1000}\GC{57FA}{34EB}{1000}\GC{5821}{3529}{1000}\GC{589E}{35FD}{1000}\GC{58EB}{3686}{1000}%
\GC{58F0}{368D}{1000}\GC{5904}{36A6}{1000}\GC{5907}{36AB}{1000}\GC{590D}{36B9}{1000}\GC{590F}{36BE}{1000}%
\GC{5916}{36CF}{1000}\GC{591A}{36D4}{1000}\GC{591F}{36DB}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}%
\GC{5931}{36F5}{1000}\GC{5934}{36F8}{1000}\GC{5947}{3712}{1000}\GC{5956}{372D}{1000}\GC{5960}{3743}{1000}%
\GC{597D}{3780}{1000}\GC{5982}{378C}{1000}\GC{59A8}{37E9}{1000}\GC{59CB}{3840}{1000}\GC{59D0}{384C}{1000}%
\GC{5A01}{38CC}{1000}\GC{5B50}{3BEC}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}\GC{5B59}{3BF8}{1000}%
\GC{5B64}{3C07}{1000}\GC{5B66}{3C0C}{1000}\GC{5B83}{3C42}{1000}\GC{5B88}{3C4D}{1000}\GC{5B89}{3C4F}{1000}%
\GC{5B8C}{3C56}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9C}{3C77}{1000}\GC{5B9E}{3C7A}{1000}\GC{5BB6}{3CAB}{1000}%
\GC{5BB9}{3CB2}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BDF}{3CFC}{1000}\GC{5BF9}{3D38}{1000}\GC{5BFB}{3D3B}{1000}%
\GC{5BFC}{3D3C}{1000}\GC{5C01}{3D44}{1000}\GC{5C04}{3D49}{1000}\GC{5C06}{3D4C}{1000}\GC{5C0F}{3D5D}{1000}%
\GC{5C11}{3D62}{1000}\GC{5C14}{3D65}{1000}\GC{5C16}{3D68}{1000}\GC{5C1A}{3D6C}{1000}\GC{5C1D}{3D71}{1000}%
\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}\GC{5C3D}{3DA9}{1000}\GC{5C3E}{3DAA}{1000}\GC{5C40}{3DAC}{1000}%
\GC{5C55}{3DD0}{1000}\GC{5C5E}{3DDC}{1000}\GC{5DE5}{411B}{1000}\GC{5DE6}{411C}{1000}\GC{5DEE}{4128}{1000}%
\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5DF4}{412F}{1000}\GC{5E0C}{414F}{1000}\GC{5E26}{4176}{1000}%
\GC{5E2D}{4181}{1000}\GC{5E2E}{4182}{1000}\GC{5E38}{4193}{1000}\GC{5E42}{419E}{1000}\GC{5E72}{41ED}{1000}%
\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E7A}{41FA}{1000}\GC{5E7F}{4205}{1000}%
\GC{5E86}{4211}{1000}\GC{5E8F}{4222}{1000}\GC{5E94}{4228}{1000}\GC{5E95}{422A}{1000}\GC{5EA6}{4248}{1000}%
\GC{5EF6}{42F5}{1000}\GC{5EF7}{42F8}{1000}\GC{5EFA}{42FF}{1000}\GC{5F00}{4308}{1000}\GC{5F02}{430C}{1000}%
\GC{5F03}{430F}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F20}{4345}{1000}\GC{5F31}{436C}{1000}%
\GC{5F3A}{437C}{1000}\GC{5F52}{43AE}{1000}\GC{5F53}{43AF}{1000}\GC{5F55}{43B4}{1000}\GC{5F62}{43CD}{1000}%
\GC{5F71}{43E7}{1000}\GC{5F7C}{43F9}{1000}\GC{5F80}{4402}{1000}\GC{5F81}{4403}{1000}\GC{5F84}{4407}{1000}%
\GC{5F85}{4408}{1000}\GC{5F88}{440D}{1000}\GC{5F8B}{4410}{1000}\GC{5F97}{4422}{1000}\GC{5FAA}{4440}{1000}%
\GC{5FAE}{444C}{1000}\GC{5FB7}{445B}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}\GC{5FC6}{4472}{1000}%
\GC{5FD7}{4489}{1000}\GC{5FEB}{44AD}{1000}\GC{5FF5}{44BE}{1000}\GC{5FFD}{44CC}{1000}\GC{6001}{44D2}{1000}%
\GC{600E}{44E2}{1000}\GC{6015}{44EE}{1000}\GC{601D}{44F8}{1000}\GC{6027}{4509}{1000}\GC{603B}{4525}{1000}%
\GC{6050}{4542}{1000}\GC{6052}{4546}{1000}\GC{6062}{4561}{1000}\GC{606F}{4578}{1000}\GC{6070}{4579}{1000}%
\GC{6089}{459E}{1000}\GC{60AC}{45D9}{1000}\GC{60C5}{4606}{1000}\GC{60EF}{4646}{1000}\GC{60F3}{464B}{1000}%
\GC{610F}{4680}{1000}\GC{611F}{469E}{1000}\GC{613F}{46D5}{1000}\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}%
\GC{6216}{4870}{1000}\GC{6218}{4872}{1000}\GC{621A}{4874}{1000}\GC{622A}{488E}{1000}\GC{6240}{48B4}{1000}%
\GC{624B}{48D0}{1000}\GC{624D}{48D3}{1000}\GC{6253}{48DB}{1000}\GC{6258}{48E3}{1000}\GC{6267}{48F7}{1000}%
\GC{6269}{48FB}{1000}\GC{6279}{4912}{1000}\GC{627E}{491B}{1000}\GC{627F}{491C}{1000}\GC{628A}{492E}{1000}%
\GC{62A5}{494F}{1000}\GC{62B5}{4965}{1000}\GC{62BD}{496E}{1000}\GC{62C5}{497A}{1000}\GC{62C9}{4981}{1000}%
\GC{62E5}{49AB}{1000}\GC{62E9}{49B0}{1000}\GC{62EC}{49B3}{1000}\GC{6301}{49CE}{1000}\GC{6307}{49D6}{1000}%
\GC{6309}{49DC}{1000}\GC{6362}{4A64}{1000}\GC{636E}{4A74}{1000}\GC{6388}{4A9F}{1000}\GC{6389}{4AA0}{1000}%
\GC{6392}{4AAF}{1000}\GC{63A5}{4ACF}{1000}\GC{63A7}{4AD3}{1000}\GC{63A8}{4AD6}{1000}\GC{63CF}{4B11}{1000}%
\GC{63D0}{4B13}{1000}\GC{63D2}{4B15}{1000}\GC{63E1}{4B34}{1000}\GC{63ED}{4B48}{1000}\GC{63F4}{4B57}{1000}%
\GC{6458}{4C06}{1000}\GC{6487}{4C5B}{1000}\GC{6491}{4C6C}{1000}\GC{64CD}{4CD8}{1000}\GC{652F}{4DB1}{1000}%
\GC{6536}{4DBB}{1000}\GC{6539}{4DC0}{1000}\GC{653E}{4DC8}{1000}\GC{6545}{4DD0}{1000}\GC{6548}{4DD4}{1000}%
\GC{6559}{4DEC}{1000}\GC{655B}{4DEE}{1000}\GC{6563}{4DF9}{1000}\GC{6570}{4E0C}{1000}\GC{6574}{4E11}{1000}%
\GC{6587}{4E35}{1000}\GC{6599}{4E53}{1000}\GC{65AD}{4E70}{1000}\GC{65B0}{4E74}{1000}\GC{65B9}{4E88}{1000}%
\GC{65BD}{4E8F}{1000}\GC{65CF}{4EB4}{1000}\GC{65E0}{4ED7}{1000}\GC{65E2}{4EDC}{1000}\GC{65E5}{4EE3}{1000}%
\GlyphSourceBegin{SC}{1}{UIRWKO+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<4EE4> <65E6>
<4EE5> <65E7>
<4EE8> <65E9>
<4EF7> <65F6>
<4F20> <660E>
<4F2A> <6613>
<4F3A> <661F>
<4F3B> <6620>
<4F52> <662F>
<4F66> <663E>
<4F8E> <665A>
<4FAB> <666E>
<4FBC> <667A>
<4FC8> <6682>
<5087> <66F2>
<5089> <66F4>
<509A> <66FE>
<509C> <66FF>
<50A0> <6700>
<50B1> <6708>
<50B2> <6709>
<50B7> <670D>
<50C9> <6717>
<50D2> <671B>
<50DA> <671F>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F4> <672D>
<50F7> <672F>
<50FE> <6734>
<5112> <6742>
<5113> <6743>
<5120> <674E>
<5135> <675F>
<5138> <6761>
<513D> <6765>
<5168> <6781>
<516D> <6784>
<517F> <6790>
<5191> <679C>
<51B3> <67B6>
<51DB> <67D0>
<522E> <6807>
<5236> <680F>
<5255> <6821>
<5277> <6837>
<5279> <6838>
<527B> <6839>
<527E> <683C>
<528E> <6846>
<5292> <6848>
<5355> <68C0>
<541A> <692D>
<5465> <695A>
<54B4> <6982>
<55DD> <6A21>
<55ED> <6A2A>
<57B0> <6B21>
<582C> <6B62>
<582D> <6B63>
<582E> <6B64>
<5831> <6B65>
<5833> <6B67>
<5855> <6B7B>
<5869> <6B8A>
<586B> <6B8B>
<58AB> <6BB5>
<58E0> <6BCD>
<58E4> <6BCF>
<58F0> <6BD4>
<58F2> <6BD5>
<5916> <6BEB>
<599E> <6C42>
<59A6> <6C47>
<5A2F> <6CA1>
<5A58> <6CBF>
<5A77> <6CD5>
<5A81> <6CDB>
<5A97> <6CE8>
<5ABA> <6D01>
<5ADD> <6D1E>
<5B0C> <6D3E>
<5B11> <6D41>
<5B1E> <6D4B>
<5B6E> <6D88>
<5B71> <6D89>
<5BB3> <6DB5>
<5C23> <6DF1>
<5C30> <6DF7>
<5C45> <6E05>
<5C6E> <6E21>
<5D22> <6E90>
<5D56> <6EAF>
<5DB9> <6EE1>
<5E0B> <6F0F>
<5E17> <6F14>
<6124> <70B9>
<613C> <70C8>
<620E> <7136>
endbfchar
100 beginbfchar
<6276> <7167>
<62EB> <719F>
<6452> <7248>
<6496> <7269>
<64AB> <7279>
<650A> <72B6>
<6558> <72EC>
<6559> <72ED>
<65BD> <732E>
<6665> <7387>
<669C> <73AF>
<669D> <73B0>
<6712> <7406>
<6722> <7410>
<692B> <751A>
<6933> <751F>
<693F> <7528>
<694E> <7531>
<695B> <753B>
<6975> <754C>
<6987> <7559>
<699D> <7565>
<69A3> <756A>
<69D8> <758F>
<6BB4> <767D>
<6BB5> <767E>
<6BBC> <7684>
<6C38> <76D6>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C7D> <76FE>
<6C83> <7701>
<6C91> <770B>
<6CAB> <771F>
<6CDC> <7740>
<6DDD> <77DB>
<6DF1> <77E5>
<6DF8> <77E9>
<6DFD> <77ED>
<6E1C> <7801>
<6E3C> <7814>
<6E79> <7840>
<6EB2> <786E>
<700E> <793A>
<710B> <79BB>
<712A> <79CD>
<712F> <79D1>
<7156> <79E9>
<7162> <79EF>
<7164> <79F0>
<7171> <79FB>
<718C> <7A0B>
<7190> <7A0D>
<71EF> <7A3F>
<7255> <7A76>
<7257> <7A77>
<725F> <7A7A>
<7272> <7A81>
<7331> <7ACB>
<7344> <7AD6>
<7356> <7ADF>
<7358> <7AE0>
<737A> <7AEF>
<73BF> <7B14>
<73DF> <7B26>
<73EE> <7B2C>
<7423> <7B49>
<743E> <7B54>
<7493> <7B80>
<74C5> <7B97>
<74DC> <7BA1>
<7522> <7BC7>
<75B3> <7C07>
<76A4> <7C73>
<76B5> <7C7B>
<772F> <7CB9>
<773D> <7CBE>
<77CB> <7CFB>
<781B> <7D20>
<7826> <7D27>
<7A71> <7E41>
<7B4B> <7EA6>
<7B4C> <7EA7>
<7B4F> <7EAA>
<7B54> <7EAF>
<7B57> <7EB2>
<7B58> <7EB3>
<7B64> <7EBF>
<7B69> <7EC4>
<7B6B> <7EC6>
<7B6D> <7EC8>
<7B74> <7ECF>
<7B78> <7ED3>
<7B7A> <7ED5>
<7B7E> <7ED9>
<7B81> <7EDC>
<7B82> <7EDD>
<7B84> <7EDF>
<7B8C> <7EE7>
endbfchar
100 beginbfchar
<7B92> <7EED>
<7B99> <7EF4>
<7BA1> <7EFC>
<7BBB> <7F16>
<7BBD> <7F18>
<7BCE> <7F29>
<7BE6> <7F3A>
<7C47> <7F6E>
<7C4E> <7F72>
<7C81> <7F8E>
<7CA6> <7FA4>
<7D6C> <7FFB>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7D9E> <8017>
<7E1A> <8054>
<7E28> <805A>
<7ED8> <80AF>
<7F10> <80CC>
<7F7A> <80FD>
<7FB3> <811A>
<8012> <814A>
<817F> <81EA>
<818F> <81F3>
<8191> <81F4>
<8205> <822C>
<82AF> <826F>
<82B3> <8272>
<82CF> <8282>
<82EC> <8292>
<83A0> <82E5>
<83E5> <8303>
<842F> <8328>
<854D> <83B1>
<8553> <83B7>
<8646> <8428>
<867A> <843D>
<86B4> <8457>
<8969> <8574>
<8B91> <8651>
<8BA3> <865A>
<8BE6> <867D>
<8D95> <878D>
<8F04> <884C>
<8F29> <8865>
<8F2E> <8868>
<8FB2> <88AB>
<8FB4> <88AD>
<8FDE> <88C2>
<919B> <897F>
<919E> <8981>
<91A7> <8986>
<920A> <89C1>
<920B> <89C2>
<920D> <89C4>
<920F> <89C6>
<9211> <89C8>
<921C> <89D2>
<9243> <89E3>
<9249> <89E6>
<9280> <8A00>
<962D> <8BA1>
<9630> <8BA4>
<9634> <8BA8>
<9635> <8BA9>
<963A> <8BAE>
<963B> <8BAF>
<963C> <8BB0>
<963E> <8BB2>
<9644> <8BB8>
<9646> <8BBA>
<964A> <8BBE>
<964D> <8BC1>
<9650> <8BC4>
<9652> <8BC6>
<9655> <8BC9>
<9659> <8BCD>
<965D> <8BD1>
<9661> <8BD5>
<9666> <8BDA>
<9669> <8BDD>
<966E> <8BE2>
<9671> <8BE5>
<9672> <8BE6>
<9679> <8BED>
<967B> <8BEF>
<967D> <8BF1>
<9680> <8BF4>
<9683> <8BF7>
<9684> <8BF8>
<9686> <8BFA>
<9687> <8BFB>
<968F> <8C03>
<9694> <8C08>
<969F> <8C13>
<96AE> <8C22>
<9712> <8C61>
<9846> <8D1F>
<9848> <8D21>
endbfchar
100 beginbfchar
<984C> <8D25>
<984F> <8D28>
<9856> <8D2F>
<9861> <8D3A>
<986B> <8D44>
<9872> <8D4B>
<987D> <8D56>
<98A5> <8D70>
<98AF> <8D77>
<98C3> <8D85>
<98CA> <8D8A>
<98F9> <8DA3>
<991D> <8DB3>
<995B> <8DDF>
<9972> <8DEF>
<99CC> <8E2A>
<9AC4> <8EAB>
<9C10> <8F6C>
<9C11> <8F6D>
<9C18> <8F74>
<9C1F> <8F7B>
<9C21> <8F7D>
<9C27> <8F83>
<9C29> <8F85>
<9C7E> <8FB9>
<9C8B> <8FBE>
<9C9B> <8FC4>
<9CA3> <8FC7>
<9CB9> <8FD0>
<9CBC> <8FD1>
<9CC6> <8FD4>
<9CD0> <8FD8>
<9CD1> <8FD9>
<9CD5> <8FDB>
<9CD6> <8FDC>
<9CD7> <8FDD>
<9CD8> <8FDE>
<9CFA> <8FEB>
<9D00> <8FED>
<9D08> <8FF0>
<9D21> <8FF9>
<9D2D> <8FFD>
<9D36> <9000>
<9D3C> <9002>
<9D48> <9006>
<9D4E> <9009>
<9D5D> <900F>
<9D60> <9010>
<9D65> <9012>
<9D6A> <9014>
<9D7C> <901A>
<9D8B> <901F>
<9D8F> <9020>
<9DD8> <903C>
<9DE9> <9042>
<9DF6> <9047>
<9E06> <904D>
<9E1A> <9053>
<9E26> <9057>
<9E99> <907F>
<9EE4> <90A3>
<9F09> <90BB>
<9F49> <90E8>
<9F6B> <90FD>
<A00B> <914D>
<A0A0> <9192>
<A128> <91C7>
<A12C> <91CA>
<A12F> <91CC>
<A130> <91CD>
<A132> <91CF>
<A21D> <9274>
<A5CB> <9488>
<A641> <94FE>
<A64E> <950B>
<A65C> <9519>
<A664> <9521>
<A671> <952E>
<A6C7> <957F>
<A773> <95E8>
<A778> <95ED>
<A779> <95EE>
<A77F> <95F4>
<A79B> <9610>
<A7C6> <9635>
<A7C7> <9636>
<A7DB> <9644>
<A7DC> <9645>
<A7DF> <9648>
<A7E6> <964D>
<A7EC> <9650>
<A807> <9662>
<A809> <9664>
<A82C> <9677>
<A859> <968F>
<A85B> <9690>
<A8B2> <96BE>
<A8C2> <96C6>
<A928> <96F6>
<A940> <9700>
endbfchar
31 beginbfchar
<AA27> <975E>
<AA2B> <9760>
<AA33> <9762>
<AC10> <9875>
<AC14> <9879>
<AC15> <987A>
<AC16> <987B>
<AC19> <987E>
<AC1F> <9884>
<AC21> <9886>
<AC33> <9898>
<AC3B> <98A0>
<AE42> <9996>
<AFBF> <9A6C>
<AFDF> <9A8C>
<AFF7> <9AA4>
<B089> <9AD8>
<B75A> <9ECE>
<B87D> <9F50>
<E666> <FF08>
<E667> <FF09>
<E66A> <FF0C>
<E699> <FF3B>
<E69B> <FF3D>
<F3A9> <6DFB>
<F3D2> <731C>
<F3DB> <73ED>
<F499> <82B1>
<F651> <FF1A>
<F652> <FF1B>
<F653> <FF1F>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{65E6}{4EE4}{1000}\GC{65E7}{4EE5}{1000}\GC{65E9}{4EE8}{1000}\GC{65F6}{4EF7}{1000}\GC{660E}{4F20}{1000}%
\GC{6613}{4F2A}{1000}\GC{661F}{4F3A}{1000}\GC{6620}{4F3B}{1000}\GC{662F}{4F52}{1000}\GC{663E}{4F66}{1000}%
\GC{665A}{4F8E}{1000}\GC{666E}{4FAB}{1000}\GC{667A}{4FBC}{1000}\GC{6682}{4FC8}{1000}\GC{66F2}{5087}{1000}%
\GC{66F4}{5089}{1000}\GC{66FE}{509A}{1000}\GC{66FF}{509C}{1000}\GC{6700}{50A0}{1000}\GC{6708}{50B1}{1000}%
\GC{6709}{50B2}{1000}\GC{670D}{50B7}{1000}\GC{6717}{50C9}{1000}\GC{671B}{50D2}{1000}\GC{671F}{50DA}{1000}%
\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}\GC{672D}{50F4}{1000}\GC{672F}{50F7}{1000}%
\GC{6734}{50FE}{1000}\GC{6742}{5112}{1000}\GC{6743}{5113}{1000}\GC{674E}{5120}{1000}\GC{675F}{5135}{1000}%
\GC{6761}{5138}{1000}\GC{6765}{513D}{1000}\GC{6781}{5168}{1000}\GC{6784}{516D}{1000}\GC{6790}{517F}{1000}%
\GC{679C}{5191}{1000}\GC{67B6}{51B3}{1000}\GC{67D0}{51DB}{1000}\GC{6807}{522E}{1000}\GC{680F}{5236}{1000}%
\GC{6821}{5255}{1000}\GC{6837}{5277}{1000}\GC{6838}{5279}{1000}\GC{6839}{527B}{1000}\GC{683C}{527E}{1000}%
\GC{6846}{528E}{1000}\GC{6848}{5292}{1000}\GC{68C0}{5355}{1000}\GC{692D}{541A}{1000}\GC{695A}{5465}{1000}%
\GC{6982}{54B4}{1000}\GC{6A21}{55DD}{1000}\GC{6A2A}{55ED}{1000}\GC{6B21}{57B0}{1000}\GC{6B62}{582C}{1000}%
\GC{6B63}{582D}{1000}\GC{6B64}{582E}{1000}\GC{6B65}{5831}{1000}\GC{6B67}{5833}{1000}\GC{6B7B}{5855}{1000}%
\GC{6B8A}{5869}{1000}\GC{6B8B}{586B}{1000}\GC{6BB5}{58AB}{1000}\GC{6BCD}{58E0}{1000}\GC{6BCF}{58E4}{1000}%
\GC{6BD4}{58F0}{1000}\GC{6BD5}{58F2}{1000}\GC{6BEB}{5916}{1000}\GC{6C42}{599E}{1000}\GC{6C47}{59A6}{1000}%
\GC{6CA1}{5A2F}{1000}\GC{6CBF}{5A58}{1000}\GC{6CD5}{5A77}{1000}\GC{6CDB}{5A81}{1000}\GC{6CE8}{5A97}{1000}%
\GC{6D01}{5ABA}{1000}\GC{6D1E}{5ADD}{1000}\GC{6D3E}{5B0C}{1000}\GC{6D41}{5B11}{1000}\GC{6D4B}{5B1E}{1000}%
\GC{6D88}{5B6E}{1000}\GC{6D89}{5B71}{1000}\GC{6DB5}{5BB3}{1000}\GC{6DF1}{5C23}{1000}\GC{6DF7}{5C30}{1000}%
\GC{6DFB}{F3A9}{1000}\GC{6E05}{5C45}{1000}\GC{6E21}{5C6E}{1000}\GC{6E90}{5D22}{1000}\GC{6EAF}{5D56}{1000}%
\GC{6EE1}{5DB9}{1000}\GC{6F0F}{5E0B}{1000}\GC{6F14}{5E17}{1000}\GC{70B9}{6124}{1000}\GC{70C8}{613C}{1000}%
\GC{7136}{620E}{1000}\GC{7167}{6276}{1000}\GC{719F}{62EB}{1000}\GC{7248}{6452}{1000}\GC{7269}{6496}{1000}%
\GC{7279}{64AB}{1000}\GC{72B6}{650A}{1000}\GC{72EC}{6558}{1000}\GC{72ED}{6559}{1000}\GC{731C}{F3D2}{1000}%
\GC{732E}{65BD}{1000}\GC{7387}{6665}{1000}\GC{73AF}{669C}{1000}\GC{73B0}{669D}{1000}\GC{73ED}{F3DB}{1000}%
\GC{7406}{6712}{1000}\GC{7410}{6722}{1000}\GC{751A}{692B}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}%
\GC{7531}{694E}{1000}\GC{753B}{695B}{1000}\GC{754C}{6975}{1000}\GC{7559}{6987}{1000}\GC{7565}{699D}{1000}%
\GC{756A}{69A3}{1000}\GC{758F}{69D8}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}\GC{7684}{6BBC}{1000}%
\GC{76D6}{6C38}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{76FE}{6C7D}{1000}%
\GC{7701}{6C83}{1000}\GC{770B}{6C91}{1000}\GC{771F}{6CAB}{1000}\GC{7740}{6CDC}{1000}\GC{77DB}{6DDD}{1000}%
\GC{77E5}{6DF1}{1000}\GC{77E9}{6DF8}{1000}\GC{77ED}{6DFD}{1000}\GC{7801}{6E1C}{1000}\GC{7814}{6E3C}{1000}%
\GC{7840}{6E79}{1000}\GC{786E}{6EB2}{1000}\GC{793A}{700E}{1000}\GC{79BB}{710B}{1000}\GC{79CD}{712A}{1000}%
\GC{79D1}{712F}{1000}\GC{79E9}{7156}{1000}\GC{79EF}{7162}{1000}\GC{79F0}{7164}{1000}\GC{79FB}{7171}{1000}%
\GC{7A0B}{718C}{1000}\GC{7A0D}{7190}{1000}\GC{7A3F}{71EF}{1000}\GC{7A76}{7255}{1000}\GC{7A77}{7257}{1000}%
\GC{7A7A}{725F}{1000}\GC{7A81}{7272}{1000}\GC{7ACB}{7331}{1000}\GC{7AD6}{7344}{1000}\GC{7ADF}{7356}{1000}%
\GC{7AE0}{7358}{1000}\GC{7AEF}{737A}{1000}\GC{7B14}{73BF}{1000}\GC{7B26}{73DF}{1000}\GC{7B2C}{73EE}{1000}%
\GC{7B49}{7423}{1000}\GC{7B54}{743E}{1000}\GC{7B80}{7493}{1000}\GC{7B97}{74C5}{1000}\GC{7BA1}{74DC}{1000}%
\GC{7BC7}{7522}{1000}\GC{7C07}{75B3}{1000}\GC{7C73}{76A4}{1000}\GC{7C7B}{76B5}{1000}\GC{7CB9}{772F}{1000}%
\GC{7CBE}{773D}{1000}\GC{7CFB}{77CB}{1000}\GC{7D20}{781B}{1000}\GC{7D27}{7826}{1000}\GC{7E41}{7A71}{1000}%
\GC{7EA6}{7B4B}{1000}\GC{7EA7}{7B4C}{1000}\GC{7EAA}{7B4F}{1000}\GC{7EAF}{7B54}{1000}\GC{7EB2}{7B57}{1000}%
\GC{7EB3}{7B58}{1000}\GC{7EBF}{7B64}{1000}\GC{7EC4}{7B69}{1000}\GC{7EC6}{7B6B}{1000}\GC{7EC8}{7B6D}{1000}%
\GC{7ECF}{7B74}{1000}\GC{7ED3}{7B78}{1000}\GC{7ED5}{7B7A}{1000}\GC{7ED9}{7B7E}{1000}\GC{7EDC}{7B81}{1000}%
\GC{7EDD}{7B82}{1000}\GC{7EDF}{7B84}{1000}\GC{7EE7}{7B8C}{1000}\GC{7EED}{7B92}{1000}\GC{7EF4}{7B99}{1000}%
\GC{7EFC}{7BA1}{1000}\GC{7F16}{7BBB}{1000}\GC{7F18}{7BBD}{1000}\GC{7F29}{7BCE}{1000}\GC{7F3A}{7BE6}{1000}%
\GC{7F6E}{7C47}{1000}\GC{7F72}{7C4E}{1000}\GC{7F8E}{7C81}{1000}\GC{7FA4}{7CA6}{1000}\GC{7FFB}{7D6C}{1000}%
\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8017}{7D9E}{1000}\GC{8054}{7E1A}{1000}%
\GC{805A}{7E28}{1000}\GC{80AF}{7ED8}{1000}\GC{80CC}{7F10}{1000}\GC{80FD}{7F7A}{1000}\GC{811A}{7FB3}{1000}%
\GC{814A}{8012}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}\GC{81F4}{8191}{1000}\GC{822C}{8205}{1000}%
\GC{826F}{82AF}{1000}\GC{8272}{82B3}{1000}\GC{8282}{82CF}{1000}\GC{8292}{82EC}{1000}\GC{82B1}{F499}{1000}%
\GC{82E5}{83A0}{1000}\GC{8303}{83E5}{1000}\GC{8328}{842F}{1000}\GC{83B1}{854D}{1000}\GC{83B7}{8553}{1000}%
\GC{8428}{8646}{1000}\GC{843D}{867A}{1000}\GC{8457}{86B4}{1000}\GC{8574}{8969}{1000}\GC{8651}{8B91}{1000}%
\GC{865A}{8BA3}{1000}\GC{867D}{8BE6}{1000}\GC{878D}{8D95}{1000}\GC{884C}{8F04}{1000}\GC{8865}{8F29}{1000}%
\GC{8868}{8F2E}{1000}\GC{88AB}{8FB2}{1000}\GC{88AD}{8FB4}{1000}\GC{88C2}{8FDE}{1000}\GC{897F}{919B}{1000}%
\GC{8981}{919E}{1000}\GC{8986}{91A7}{1000}\GC{89C1}{920A}{1000}\GC{89C2}{920B}{1000}\GC{89C4}{920D}{1000}%
\GC{89C6}{920F}{1000}\GC{89C8}{9211}{1000}\GC{89D2}{921C}{1000}\GC{89E3}{9243}{1000}\GC{89E6}{9249}{1000}%
\GC{8A00}{9280}{1000}\GC{8BA1}{962D}{1000}\GC{8BA4}{9630}{1000}\GC{8BA8}{9634}{1000}\GC{8BA9}{9635}{1000}%
\GC{8BAE}{963A}{1000}\GC{8BAF}{963B}{1000}\GC{8BB0}{963C}{1000}\GC{8BB2}{963E}{1000}\GC{8BB8}{9644}{1000}%
\GC{8BBA}{9646}{1000}\GC{8BBE}{964A}{1000}\GC{8BC1}{964D}{1000}\GC{8BC4}{9650}{1000}\GC{8BC6}{9652}{1000}%
\GC{8BC9}{9655}{1000}\GC{8BCD}{9659}{1000}\GC{8BD1}{965D}{1000}\GC{8BD5}{9661}{1000}\GC{8BDA}{9666}{1000}%
\GC{8BDD}{9669}{1000}\GC{8BE2}{966E}{1000}\GC{8BE5}{9671}{1000}\GC{8BE6}{9672}{1000}\GC{8BED}{9679}{1000}%
\GC{8BEF}{967B}{1000}\GC{8BF1}{967D}{1000}\GC{8BF4}{9680}{1000}\GC{8BF7}{9683}{1000}\GC{8BF8}{9684}{1000}%
\GC{8BFA}{9686}{1000}\GC{8BFB}{9687}{1000}\GC{8C03}{968F}{1000}\GC{8C08}{9694}{1000}\GC{8C13}{969F}{1000}%
\GC{8C22}{96AE}{1000}\GC{8C61}{9712}{1000}\GC{8D1F}{9846}{1000}\GC{8D21}{9848}{1000}\GC{8D25}{984C}{1000}%
\GC{8D28}{984F}{1000}\GC{8D2F}{9856}{1000}\GC{8D3A}{9861}{1000}\GC{8D44}{986B}{1000}\GC{8D4B}{9872}{1000}%
\GC{8D56}{987D}{1000}\GC{8D70}{98A5}{1000}\GC{8D77}{98AF}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}%
\GC{8DA3}{98F9}{1000}\GC{8DB3}{991D}{1000}\GC{8DDF}{995B}{1000}\GC{8DEF}{9972}{1000}\GC{8E2A}{99CC}{1000}%
\GC{8EAB}{9AC4}{1000}\GC{8F6C}{9C10}{1000}\GC{8F6D}{9C11}{1000}\GC{8F74}{9C18}{1000}\GC{8F7B}{9C1F}{1000}%
\GC{8F7D}{9C21}{1000}\GC{8F83}{9C27}{1000}\GC{8F85}{9C29}{1000}\GC{8FB9}{9C7E}{1000}\GC{8FBE}{9C8B}{1000}%
\GC{8FC4}{9C9B}{1000}\GC{8FC7}{9CA3}{1000}\GC{8FD0}{9CB9}{1000}\GC{8FD1}{9CBC}{1000}\GC{8FD4}{9CC6}{1000}%
\GC{8FD8}{9CD0}{1000}\GC{8FD9}{9CD1}{1000}\GC{8FDB}{9CD5}{1000}\GC{8FDC}{9CD6}{1000}\GC{8FDD}{9CD7}{1000}%
\GC{8FDE}{9CD8}{1000}\GC{8FEB}{9CFA}{1000}\GC{8FED}{9D00}{1000}\GC{8FF0}{9D08}{1000}\GC{8FF9}{9D21}{1000}%
\GC{8FFD}{9D2D}{1000}\GC{9000}{9D36}{1000}\GC{9002}{9D3C}{1000}\GC{9006}{9D48}{1000}\GC{9009}{9D4E}{1000}%
\GC{900F}{9D5D}{1000}\GC{9010}{9D60}{1000}\GC{9012}{9D65}{1000}\GC{9014}{9D6A}{1000}\GC{901A}{9D7C}{1000}%
\GC{901F}{9D8B}{1000}\GC{9020}{9D8F}{1000}\GC{903C}{9DD8}{1000}\GC{9042}{9DE9}{1000}\GC{9047}{9DF6}{1000}%
\GC{904D}{9E06}{1000}\GC{9053}{9E1A}{1000}\GC{9057}{9E26}{1000}\GC{907F}{9E99}{1000}\GC{90A3}{9EE4}{1000}%
\GC{90BB}{9F09}{1000}\GC{90E8}{9F49}{1000}\GC{90FD}{9F6B}{1000}\GC{914D}{A00B}{1000}\GC{9192}{A0A0}{1000}%
\GC{91C7}{A128}{1000}\GC{91CA}{A12C}{1000}\GC{91CC}{A12F}{1000}\GC{91CD}{A130}{1000}\GC{91CF}{A132}{1000}%
\GC{9274}{A21D}{1000}\GC{9488}{A5CB}{1000}\GC{94FE}{A641}{1000}\GC{950B}{A64E}{1000}\GC{9519}{A65C}{1000}%
\GC{9521}{A664}{1000}\GC{952E}{A671}{1000}\GC{957F}{A6C7}{1000}\GC{95E8}{A773}{1000}\GC{95ED}{A778}{1000}%
\GC{95EE}{A779}{1000}\GC{95F4}{A77F}{1000}\GC{9610}{A79B}{1000}\GC{9635}{A7C6}{1000}\GC{9636}{A7C7}{1000}%
\GC{9644}{A7DB}{1000}\GC{9645}{A7DC}{1000}\GC{9648}{A7DF}{1000}\GC{964D}{A7E6}{1000}\GC{9650}{A7EC}{1000}%
\GC{9662}{A807}{1000}\GC{9664}{A809}{1000}\GC{9677}{A82C}{1000}\GC{968F}{A859}{1000}\GC{9690}{A85B}{1000}%
\GC{96BE}{A8B2}{1000}\GC{96C6}{A8C2}{1000}\GC{96F6}{A928}{1000}\GC{9700}{A940}{1000}\GC{975E}{AA27}{1000}%
\GC{9760}{AA2B}{1000}\GC{9762}{AA33}{1000}\GC{9875}{AC10}{1000}\GC{9879}{AC14}{1000}\GC{987A}{AC15}{1000}%
\GC{987B}{AC16}{1000}\GC{987E}{AC19}{1000}\GC{9884}{AC1F}{1000}\GC{9886}{AC21}{1000}\GC{9898}{AC33}{1000}%
\GC{98A0}{AC3B}{1000}\GC{9996}{AE42}{1000}\GC{9A6C}{AFBF}{1000}\GC{9A8C}{AFDF}{1000}\GC{9AA4}{AFF7}{1000}%
\GC{9AD8}{B089}{1000}\GC{9ECE}{B75A}{1000}\GC{9F50}{B87D}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}%
\GC{FF0C}{E66A}{1000}\GC{FF1A}{F651}{1000}\GC{FF1B}{F652}{1000}\GC{FF1F}{F653}{1000}\GC{FF3B}{E699}{1000}%
\GC{FF3D}{E69B}{1000}%

\GlyphSourceBegin{SCB}{0}{OAPCXQ+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{3AA7373AAF495C1409395CC907F893F79C9ECC0FA25AFC36BFB58721C0C574FC58B99981E1D06D4674A14C60F271E1B9C1E703AF60434B93B956FC1D4C5903E4930C74881B948367D95CC5AB565C9FC1C30FAE73AD0B}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<057C> <3001>
<057D> <3002>
<2527> <4E00>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2538> <4E0E>
<255B> <4E24>
<2562> <4E2A>
<2565> <4E2D>
<2577> <4E3A>
<258B> <4E49>
<258E> <4E4B>
<259F> <4E58>
<25A8> <4E5F>
<25E2> <4E89>
<25E5> <4E8C>
<25E7> <4E8E>
<25EE> <4E92>
<25F0> <4E94>
<2605> <4EA1>
<260B> <4EA4>
<2633> <4EBA>
<264D> <4ECE>
<2656> <4ED6>
<2668> <4EE3>
<266D> <4EE5>
<2687> <4EF6>
<2688> <4EF7>
<268C> <4EFB>
<26B6> <4F1A>
<26D7> <4F34>
<2702> <4F53>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2755> <4F8B>
<2771> <4F9D>
<2822> <500D>
<2A5D> <5143>
<2A60> <5145>
<2A98> <5168>
<2AA2> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AAE> <5173>
<2AB1> <5176>
<2B24> <51C6>
<2B55> <51E0>
<2B78> <51FA>
<2B7D> <51FD>
<2B8C> <5206>
<2B92> <520A>
<2B9C> <5212>
<2BA2> <5217>
<2BA5> <5219>
<2BAA> <521D>
<2BB4> <5224>
<2BBF> <522B>
<2BC5> <5230>
<2BD6> <523B>
<2C1C> <5269>
<2C7D> <52A0>
<2D94> <5348>
<2DA5> <5355>
<2DD5> <5377>
<2E3D> <53BB>
<2E48> <53C2>
<2E55> <53CA>
<2E67> <53D8>
<2E89> <53EF>
<2E94> <53F7>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EB1> <5411>
<2F0F> <544A>
<2F57> <547D>
<2F6A> <548C>
<3053> <552F>
<3342> <56DB>
<334A> <56E0>
<33BC> <5728>
<33C5> <5730>
<33F4> <5750>
<3447> <578B>
<3490> <57C3>
<34BB> <57DF>
<34EB> <57FA>
<3529> <5821>
<36AB> <5907>
<36D4> <591A>
<36E6> <5927>
<3712> <5947>
<3BEC> <5B50>
<3BF7> <5B58>
<3C07> <5B64>
<3C0C> <5B66>
<3C56> <5B8C>
endbfchar
100 beginbfchar
<3C73> <5B9A>
<3CAB> <5BB6>
<3D38> <5BF9>
<3D49> <5C04>
<3D4C> <5C06>
<3D5D> <5C0F>
<3D65> <5C14>
<3D7D> <5C24>
<3DD0> <5C55>
<411B> <5DE5>
<4128> <5DEE>
<412D> <5DF2>
<4176> <5E26>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<4205> <5E7F>
<4228> <5E94>
<4248> <5EA6>
<4308> <5F00>
<430C> <5F02>
<4324> <5F0F>
<432F> <5F15>
<4345> <5F20>
<43AE> <5F52>
<43B4> <5F55>
<43CD> <5F62>
<4403> <5F81>
<444C> <5FAE>
<445B> <5FB7>
<44BE> <5FF5>
<4509> <6027>
<4546> <6052>
<4606> <60C5>
<464B> <60F3>
<4680> <610F>
<4869> <6210>
<4870> <6216>
<4872> <6218>
<48B4> <6240>
<48FB> <6269>
<492E> <628A>
<494F> <62A5>
<496E> <62BD>
<49DC> <6309>
<4A74> <636E>
<4AAF> <6392>
<4AD6> <63A8>
<4B13> <63D0>
<4C06> <6458>
<4DF9> <6563>
<4E0C> <6570>
<4E11> <6574>
<4E35> <6587>
<4E70> <65AD>
<4E88> <65B9>
<4EB4> <65CF>
<4ED7> <65E0>
<4EE3> <65E5>
<4EF7> <65F6>
<4F20> <660E>
<4F3A> <661F>
<4F3B> <6620>
<4F52> <662F>
<4F66> <663E>
<4FBC> <667A>
<5089> <66F4>
<509A> <66FE>
<50A0> <6700>
<50B1> <6708>
<50B2> <6709>
<50DA> <671F>
<50F3> <672C>
<50F7> <672F>
<5138> <6761>
<5168> <6781>
<516D> <6784>
<5191> <679C>
<522E> <6807>
<54B4> <6982>
<55DD> <6A21>
<57B0> <6B21>
<582D> <6B63>
<5869> <6B8A>
<58AB> <6BB5>
<58F0> <6BD4>
<5A77> <6CD5>
<5A97> <6CE8>
<5B6E> <6D88>
<5C6E> <6E21>
<6124> <70B9>
<620E> <7136>
<6276> <7167>
<64AB> <7279>
<65BD> <732E>
<669C> <73AF>
<6712> <7406>
<6933> <751F>
<693F> <7528>
<694E> <7531>
endbfchar
100 beginbfchar
<695B> <753B>
<6BBC> <7684>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6CAB> <771F>
<6DF1> <77E5>
<6DF8> <77E9>
<6DFD> <77ED>
<6E1C> <7801>
<6E3C> <7814>
<6E79> <7840>
<700E> <793A>
<712A> <79CD>
<712F> <79D1>
<7156> <79E9>
<7162> <79EF>
<718C> <7A0B>
<7255> <7A76>
<7257> <7A77>
<7331> <7ACB>
<7358> <7AE0>
<73DF> <7B26>
<73EE> <7B2C>
<7423> <7B49>
<7493> <7B80>
<74C5> <7B97>
<7522> <7BC7>
<76A4> <7C73>
<76B5> <7C7B>
<77CB> <7CFB>
<781B> <7D20>
<7B4B> <7EA6>
<7B4C> <7EA7>
<7B58> <7EB3>
<7B64> <7EBF>
<7B69> <7EC4>
<7B78> <7ED3>
<7B7E> <7ED9>
<7B82> <7EDD>
<7B84> <7EDF>
<7B8C> <7EE7>
<7B92> <7EED>
<7B99> <7EF4>
<7BCE> <7F29>
<7CA6> <7FA4>
<7D6C> <7FFB>
<7E1A> <8054>
<7F7A> <80FD>
<817F> <81EA>
<818F> <81F3>
<8205> <822C>
<82CF> <8282>
<83E5> <8303>
<842F> <8328>
<8646> <8428>
<86B4> <8457>
<8F04> <884C>
<8F29> <8865>
<8F2E> <8868>
<920A> <89C1>
<920D> <89C4>
<9243> <89E3>
<9280> <8A00>
<963A> <8BAE>
<963B> <8BAF>
<963C> <8BB0>
<9646> <8BBA>
<964D> <8BC1>
<9652> <8BC6>
<9659> <8BCD>
<965D> <8BD1>
<9679> <8BED>
<9680> <8BF4>
<9684> <8BF8>
<9686> <8BFA>
<9712> <8C61>
<984F> <8D28>
<987D> <8D56>
<98C3> <8D85>
<98CA> <8D8A>
<9C11> <8F6D>
<9C27> <8F83>
<9C8B> <8FBE>
<9CA3> <8FC7>
<9CD1> <8FD9>
<9D08> <8FF0>
<9D21> <8FF9>
<9D48> <9006>
<9D7C> <901A>
<9D8F> <9020>
<9F49> <90E8>
<A132> <91CF>
<A779> <95EE>
<A77F> <95F4>
<A7C6> <9635>
<A7C7> <9636>
<A7DB> <9644>
<A7EC> <9650>
<A809> <9664>
endbfchar
16 beginbfchar
<A8C2> <96C6>
<A928> <96F6>
<AC10> <9875>
<AC14> <9879>
<AC1F> <9884>
<AC21> <9886>
<AC33> <9898>
<E666> <FF08>
<E667> <FF09>
<E66A> <FF0C>
<F246> <5177>
<F266> <5316>
<F651> <FF1A>
<F652> <FF1B>
<F6D3> <201C>
<F6D4> <201D>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GW{201C}{F6D3}{1000}\GW{201D}{F6D4}{1000}\GC{3001}{057C}{1000}\GC{3002}{057D}{1000}\GC{4E00}{2527}{1000}%
\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E0E}{2538}{1000}%
\GC{4E24}{255B}{1000}\GC{4E2A}{2562}{1000}\GC{4E2D}{2565}{1000}\GC{4E3A}{2577}{1000}\GC{4E49}{258B}{1000}%
\GC{4E4B}{258E}{1000}\GC{4E58}{259F}{1000}\GC{4E5F}{25A8}{1000}\GC{4E89}{25E2}{1000}\GC{4E8C}{25E5}{1000}%
\GC{4E8E}{25E7}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EA1}{2605}{1000}\GC{4EA4}{260B}{1000}%
\GC{4EBA}{2633}{1000}\GC{4ECE}{264D}{1000}\GC{4ED6}{2656}{1000}\GC{4EE3}{2668}{1000}\GC{4EE5}{266D}{1000}%
\GC{4EF6}{2687}{1000}\GC{4EF7}{2688}{1000}\GC{4EFB}{268C}{1000}\GC{4F1A}{26B6}{1000}\GC{4F34}{26D7}{1000}%
\GC{4F53}{2702}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}\GC{4F8B}{2755}{1000}%
\GC{4F9D}{2771}{1000}\GC{500D}{2822}{1000}\GC{5143}{2A5D}{1000}\GC{5145}{2A60}{1000}\GC{5168}{2A98}{1000}%
\GC{516C}{2AA2}{1000}\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5173}{2AAE}{1000}\GC{5176}{2AB1}{1000}%
\GC{5177}{F246}{1000}\GC{51C6}{2B24}{1000}\GC{51E0}{2B55}{1000}\GC{51FA}{2B78}{1000}\GC{51FD}{2B7D}{1000}%
\GC{5206}{2B8C}{1000}\GC{520A}{2B92}{1000}\GC{5212}{2B9C}{1000}\GC{5217}{2BA2}{1000}\GC{5219}{2BA5}{1000}%
\GC{521D}{2BAA}{1000}\GC{5224}{2BB4}{1000}\GC{522B}{2BBF}{1000}\GC{5230}{2BC5}{1000}\GC{523B}{2BD6}{1000}%
\GC{5269}{2C1C}{1000}\GC{52A0}{2C7D}{1000}\GC{5316}{F266}{1000}\GC{5348}{2D94}{1000}\GC{5355}{2DA5}{1000}%
\GC{5377}{2DD5}{1000}\GC{53BB}{2E3D}{1000}\GC{53C2}{2E48}{1000}\GC{53CA}{2E55}{1000}\GC{53D8}{2E67}{1000}%
\GC{53EF}{2E89}{1000}\GC{53F7}{2E94}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}%
\GC{5411}{2EB1}{1000}\GC{544A}{2F0F}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{552F}{3053}{1000}%
\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{5728}{33BC}{1000}\GC{5730}{33C5}{1000}\GC{5750}{33F4}{1000}%
\GC{578B}{3447}{1000}\GC{57C3}{3490}{1000}\GC{57DF}{34BB}{1000}\GC{57FA}{34EB}{1000}\GC{5821}{3529}{1000}%
\GC{5907}{36AB}{1000}\GC{591A}{36D4}{1000}\GC{5927}{36E6}{1000}\GC{5947}{3712}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B58}{3BF7}{1000}\GC{5B64}{3C07}{1000}\GC{5B66}{3C0C}{1000}\GC{5B8C}{3C56}{1000}\GC{5B9A}{3C73}{1000}%
\GC{5BB6}{3CAB}{1000}\GC{5BF9}{3D38}{1000}\GC{5C04}{3D49}{1000}\GC{5C06}{3D4C}{1000}\GC{5C0F}{3D5D}{1000}%
\GC{5C14}{3D65}{1000}\GC{5C24}{3D7D}{1000}\GC{5C55}{3DD0}{1000}\GC{5DE5}{411B}{1000}\GC{5DEE}{4128}{1000}%
\GC{5DF2}{412D}{1000}\GC{5E26}{4176}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}%
\GC{5E7F}{4205}{1000}\GC{5E94}{4228}{1000}\GC{5EA6}{4248}{1000}\GC{5F00}{4308}{1000}\GC{5F02}{430C}{1000}%
\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F20}{4345}{1000}\GC{5F52}{43AE}{1000}\GC{5F55}{43B4}{1000}%
\GC{5F62}{43CD}{1000}\GC{5F81}{4403}{1000}\GC{5FAE}{444C}{1000}\GC{5FB7}{445B}{1000}\GC{5FF5}{44BE}{1000}%
\GC{6027}{4509}{1000}\GC{6052}{4546}{1000}\GC{60C5}{4606}{1000}\GC{60F3}{464B}{1000}\GC{610F}{4680}{1000}%
\GC{6210}{4869}{1000}\GC{6216}{4870}{1000}\GC{6218}{4872}{1000}\GC{6240}{48B4}{1000}\GC{6269}{48FB}{1000}%
\GC{628A}{492E}{1000}\GC{62A5}{494F}{1000}\GC{62BD}{496E}{1000}\GC{6309}{49DC}{1000}\GC{636E}{4A74}{1000}%
\GC{6392}{4AAF}{1000}\GC{63A8}{4AD6}{1000}\GC{63D0}{4B13}{1000}\GC{6458}{4C06}{1000}\GC{6563}{4DF9}{1000}%
\GC{6570}{4E0C}{1000}\GC{6574}{4E11}{1000}\GC{6587}{4E35}{1000}\GC{65AD}{4E70}{1000}\GC{65B9}{4E88}{1000}%
\GC{65CF}{4EB4}{1000}\GC{65E0}{4ED7}{1000}\GC{65E5}{4EE3}{1000}\GC{65F6}{4EF7}{1000}\GC{660E}{4F20}{1000}%
\GC{661F}{4F3A}{1000}\GC{6620}{4F3B}{1000}\GC{662F}{4F52}{1000}\GC{663E}{4F66}{1000}\GC{667A}{4FBC}{1000}%
\GC{66F4}{5089}{1000}\GC{66FE}{509A}{1000}\GC{6700}{50A0}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B2}{1000}%
\GC{671F}{50DA}{1000}\GC{672C}{50F3}{1000}\GC{672F}{50F7}{1000}\GC{6761}{5138}{1000}\GC{6781}{5168}{1000}%
\GC{6784}{516D}{1000}\GC{679C}{5191}{1000}\GC{6807}{522E}{1000}\GC{6982}{54B4}{1000}\GC{6A21}{55DD}{1000}%
\GC{6B21}{57B0}{1000}\GC{6B63}{582D}{1000}\GC{6B8A}{5869}{1000}\GC{6BB5}{58AB}{1000}\GC{6BD4}{58F0}{1000}%
\GC{6CD5}{5A77}{1000}\GC{6CE8}{5A97}{1000}\GC{6D88}{5B6E}{1000}\GC{6E21}{5C6E}{1000}\GC{70B9}{6124}{1000}%
\GC{7136}{620E}{1000}\GC{7167}{6276}{1000}\GC{7279}{64AB}{1000}\GC{732E}{65BD}{1000}\GC{73AF}{669C}{1000}%
\GC{7406}{6712}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7531}{694E}{1000}\GC{753B}{695B}{1000}%
\GC{7684}{6BBC}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{771F}{6CAB}{1000}%
\GC{77E5}{6DF1}{1000}\GC{77E9}{6DF8}{1000}\GC{77ED}{6DFD}{1000}\GC{7801}{6E1C}{1000}\GC{7814}{6E3C}{1000}%
\GC{7840}{6E79}{1000}\GC{793A}{700E}{1000}\GC{79CD}{712A}{1000}\GC{79D1}{712F}{1000}\GC{79E9}{7156}{1000}%
\GC{79EF}{7162}{1000}\GC{7A0B}{718C}{1000}\GC{7A76}{7255}{1000}\GC{7A77}{7257}{1000}\GC{7ACB}{7331}{1000}%
\GC{7AE0}{7358}{1000}\GC{7B26}{73DF}{1000}\GC{7B2C}{73EE}{1000}\GC{7B49}{7423}{1000}\GC{7B80}{7493}{1000}%
\GC{7B97}{74C5}{1000}\GC{7BC7}{7522}{1000}\GC{7C73}{76A4}{1000}\GC{7C7B}{76B5}{1000}\GC{7CFB}{77CB}{1000}%
\GC{7D20}{781B}{1000}\GC{7EA6}{7B4B}{1000}\GC{7EA7}{7B4C}{1000}\GC{7EB3}{7B58}{1000}\GC{7EBF}{7B64}{1000}%
\GC{7EC4}{7B69}{1000}\GC{7ED3}{7B78}{1000}\GC{7ED9}{7B7E}{1000}\GC{7EDD}{7B82}{1000}\GC{7EDF}{7B84}{1000}%
\GC{7EE7}{7B8C}{1000}\GC{7EED}{7B92}{1000}\GC{7EF4}{7B99}{1000}\GC{7F29}{7BCE}{1000}\GC{7FA4}{7CA6}{1000}%
\GC{7FFB}{7D6C}{1000}\GC{8054}{7E1A}{1000}\GC{80FD}{7F7A}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}%
\GC{822C}{8205}{1000}\GC{8282}{82CF}{1000}\GC{8303}{83E5}{1000}\GC{8328}{842F}{1000}\GC{8428}{8646}{1000}%
\GC{8457}{86B4}{1000}\GC{884C}{8F04}{1000}\GC{8865}{8F29}{1000}\GC{8868}{8F2E}{1000}\GC{89C1}{920A}{1000}%
\GC{89C4}{920D}{1000}\GC{89E3}{9243}{1000}\GC{8A00}{9280}{1000}\GC{8BAE}{963A}{1000}\GC{8BAF}{963B}{1000}%
\GC{8BB0}{963C}{1000}\GC{8BBA}{9646}{1000}\GC{8BC1}{964D}{1000}\GC{8BC6}{9652}{1000}\GC{8BCD}{9659}{1000}%
\GC{8BD1}{965D}{1000}\GC{8BED}{9679}{1000}\GC{8BF4}{9680}{1000}\GC{8BF8}{9684}{1000}\GC{8BFA}{9686}{1000}%
\GC{8C61}{9712}{1000}\GC{8D28}{984F}{1000}\GC{8D56}{987D}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}%
\GC{8F6D}{9C11}{1000}\GC{8F83}{9C27}{1000}\GC{8FBE}{9C8B}{1000}\GC{8FC7}{9CA3}{1000}\GC{8FD9}{9CD1}{1000}%
\GC{8FF0}{9D08}{1000}\GC{8FF9}{9D21}{1000}\GC{9006}{9D48}{1000}\GC{901A}{9D7C}{1000}\GC{9020}{9D8F}{1000}%
\GC{90E8}{9F49}{1000}\GC{91CF}{A132}{1000}\GC{95EE}{A779}{1000}\GC{95F4}{A77F}{1000}\GC{9635}{A7C6}{1000}%
\GC{9636}{A7C7}{1000}\GC{9644}{A7DB}{1000}\GC{9650}{A7EC}{1000}\GC{9664}{A809}{1000}\GC{96C6}{A8C2}{1000}%
\GC{96F6}{A928}{1000}\GC{9875}{AC10}{1000}\GC{9879}{AC14}{1000}\GC{9884}{AC1F}{1000}\GC{9886}{AC21}{1000}%
\GC{9898}{AC33}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}\GC{FF0C}{E66A}{1000}\GC{FF1A}{F651}{1000}%
\GC{FF1B}{F652}{1000}%

\GlyphSourceBegin{SCI}{0}{KFEMKG+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0575> <3001>
<0576> <3002>
<2509> <4E00>
<250D> <4E03>
<2514> <4E09>
<2515> <4E0A>
<2516> <4E0B>
<2518> <4E0D>
<251A> <4E0E>
<2526> <4E14>
<253C> <4E24>
<253D> <4E25>
<2544> <4E2A>
<2548> <4E2D>
<2559> <4E3A>
<255A> <4E3B>
<256B> <4E48>
<256C> <4E49>
<256F> <4E4B>
<257F> <4E58>
<2586> <4E5D>
<2588> <4E5F>
<25BD> <4E86>
<25C2> <4E89>
<25C4> <4E8B>
<25C5> <4E8C>
<25C7> <4E8E>
<25CE> <4E92>
<25D1> <4E94>
<25D9> <4E9B>
<25E6> <4EA1>
<25EC> <4EA4>
<25F0> <4EA6>
<25F2> <4EA7>
<261C> <4EC0>
<2622> <4EC5>
<262E> <4ECB>
<2631> <4ECD>
<2633> <4ECE>
<263D> <4ED6>
<264F> <4EE3>
<2651> <4EE4>
<2654> <4EE5>
<265C> <4EEC>
<266D> <4EF6>
<266F> <4EF7>
<2673> <4EFB>
<26A2> <4F1A>
<26A9> <4F20>
<26C2> <4F34>
<26CE> <4F3C>
<26D9> <4F46>
<26E4> <4F4D>
<26E6> <4F4E>
<26EE> <4F53>
<26F0> <4F55>
<26F8> <4F59>
<26FC> <4F5C>
<2733> <4F7F>
<2747> <4F8B>
<2764> <4F9D>
<2798> <4FBF>
<27CA> <4FDD>
<2819> <500D>
<283A> <501F>
<286C> <503C>
<287E> <5047>
<28A2> <505A>
<28D2> <5076>
<297D> <50CF>
<2A52> <5141>
<2A55> <5143>
<2A58> <5145>
<2A5D> <5148>
<2A8D> <5165>
<2A93> <5168>
<2A9A> <516B>
<2A9D> <516C>
<2AA6> <5171>
<2AA9> <5173>
<2AAD> <5176>
<2AC2> <5185>
<2ACB> <518D>
<2ADE> <5199>
<2B22> <51C6>
<2B35> <51CF>
<2B53> <51E0>
<2B54> <51E1>
<2B74> <51FA>
<2B79> <51FD>
<2B87> <5206>
<2B8A> <5207>
<2B95> <5212>
<2B9C> <5217>
<2B9F> <5219>
<2BA4> <521D>
<2BAE> <5224>
<2BB7> <522B>
<2BBD> <5230>
<2BC6> <5236>
endbfchar
100 beginbfchar
<2BCE> <523B>
<2BE5> <524D>
<2C11> <5269>
<2C76> <52A0>
<2C82> <52A9>
<2D0E> <5305>
<2D2C> <5316>
<2D87> <5341>
<2D9D> <5355>
<2DCA> <5373>
<2DE7> <5386>
<2E0A> <539F>
<2E3C> <53BB>
<2E47> <53C2>
<2E52> <53C8>
<2E56> <53CA>
<2E59> <53CC>
<2E5B> <53CD>
<2E60> <53D1>
<2E67> <53D6>
<2E69> <53D8>
<2E80> <53E5>
<2E81> <53E6>
<2E86> <53EA>
<2E8E> <53EF>
<2E99> <53F7>
<2EA8> <5404>
<2EAD> <5408>
<2EB1> <540C>
<2EB5> <540E>
<2EB8> <5411>
<2ED6> <5426>
<2EE1> <542B>
<2F14> <544A>
<2F25> <5458>
<2F5D> <547D>
<2F70> <548C>
<305B> <552F>
<3089> <5546>
<334C> <56DB>
<3355> <56E0>
<3374> <56F4>
<337E> <56FA>
<33C7> <5728>
<33D0> <5730>
<33F0> <5747>
<3454> <578B>
<349E> <57C3>
<34CA> <57DF>
<34F9> <57FA>
<36B2> <5904>
<36B7> <5907>
<36C4> <590D>
<36DA> <5916>
<36E2> <591A>
<36EB> <591F>
<36FB> <5927>
<370A> <5931>
<3726> <5947>
<3791> <597D>
<379D> <5982>
<384F> <59CB>
<3BF9> <5B50>
<3C07> <5B58>
<3C1D> <5B64>
<3C5A> <5B83>
<3C6E> <5B8C>
<3C8B> <5B9A>
<3C93> <5B9E>
<3CCB> <5BB9>
<3D15> <5BDF>
<3D52> <5BF9>
<3D56> <5BFB>
<3D57> <5BFC>
<3D5F> <5C01>
<3D64> <5C04>
<3D68> <5C06>
<3D78> <5C0F>
<3D7D> <5C11>
<3D97> <5C24>
<3DA9> <5C31>
<3DBD> <5C3D>
<3DBE> <5C3E>
<3DE4> <5C55>
<3DEF> <5C5E>
<4111> <5DEE>
<4116> <5DF2>
<4160> <5E26>
<417B> <5E38>
<4186> <5E42>
<41D5> <5E72>
<41D6> <5E73>
<41DC> <5E76>
<41EF> <5E7F>
<420C> <5E8F>
<4212> <5E94>
<4232> <5EA6>
<42E7> <5EFA>
<42EF> <5F00>
<42F3> <5F02>
endbfchar
100 beginbfchar
<430B> <5F0F>
<4316> <5F15>
<432B> <5F20>
<4350> <5F31>
<4360> <5F3A>
<438D> <5F52>
<438E> <5F53>
<4393> <5F55>
<43AC> <5F62>
<43C6> <5F71>
<43D8> <5F7C>
<43E3> <5F81>
<43F1> <5F8B>
<4402> <5F97>
<442D> <5FAE>
<4452> <5FC5>
<449E> <5FF5>
<44B3> <6001>
<44EA> <6027>
<4505> <603B>
<4529> <6052>
<455E> <6070>
<45EF> <60C5>
<4636> <60F3>
<466C> <610F>
<4857> <6210>
<4858> <6211>
<485D> <6216>
<485F> <6218>
<487D> <622A>
<48A6> <6240>
<48C9> <624D>
<48F2> <6269>
<4915> <627F>
<4927> <628A>
<4969> <62BD>
<49AB> <62E9>
<49AE> <62EC>
<49CF> <6301>
<49D7> <6307>
<49DD> <6309>
<4A66> <6362>
<4A7A> <636E>
<4AB7> <6392>
<4AE0> <63A8>
<4B20> <63D0>
<4C15> <6458>
<4DC5> <6536>
<4DDE> <6548>
<4E06> <6563>
<4E18> <6570>
<4E1E> <6574>
<4E44> <6587>
<4E87> <65AD>
<4E8D> <65B0>
<4EA1> <65B9>
<4EA8> <65BD>
<4ECD> <65CF>
<4EF0> <65E0>
<4EF5> <65E2>
<4F11> <65F6>
<4F3A> <660E>
<4F55> <6620>
<4F6D> <662F>
<4F81> <663E>
<4FCB> <666E>
<50AA> <66F2>
<50AC> <66F4>
<50C0> <66FF>
<50C4> <6700>
<50D7> <6709>
<5115> <672B>
<5117> <672C>
<511B> <672F>
<5163> <6761>
<5168> <6765>
<5193> <6781>
<5198> <6784>
<51AB> <6790>
<51BD> <679C>
<5207> <67D0>
<525D> <6807>
<52AB> <6837>
<52AF> <6839>
<52B2> <683C>
<54EE> <6982>
<5617> <6A21>
<57E0> <6B21>
<585B> <6B62>
<585C> <6B63>
<585D> <6B64>
<5860> <6B65>
<5863> <6B67>
<58A5> <6B8A>
<58A7> <6B8B>
<5900> <6BB5>
<5934> <6BCD>
<5937> <6BCF>
<5943> <6BD4>
<59F3> <6C42>
endbfchar
100 beginbfchar
<59FB> <6C47>
<5A86> <6CA1>
<5ACF> <6CD5>
<5ADA> <6CDB>
<5AF1> <6CE8>
<5B6D> <6D3E>
<5B72> <6D41>
<5BD5> <6D88>
<5BD8> <6D89>
<5C9D> <6DF7>
<5CDB> <6E21>
<5E2D> <6EE1>
<5E8C> <6F14>
<61A0> <70B9>
<6286> <7136>
<62E8> <7167>
<6359> <719F>
<6511> <7279>
<65BB> <72EC>
<6626> <732E>
<6705> <73AF>
<6706> <73B0>
<677C> <7406>
<699F> <751F>
<69AB> <7528>
<69BA> <7531>
<69C7> <753B>
<69E1> <754C>
<6C33> <7684>
<6CD8> <76EE>
<6CE2> <76F4>
<6CE8> <76F8>
<6CF4> <76FE>
<6D07> <770B>
<6D21> <771F>
<6E5F> <77DB>
<6E73> <77E5>
<6E7A> <77E9>
<6E7F> <77ED>
<6EBF> <7814>
<6EFC> <7840>
<6F36> <786E>
<7090> <793A>
<718A> <79BB>
<71A8> <79CD>
<71D4> <79E9>
<71E0> <79EF>
<71E2> <79F0>
<71F0> <79FB>
<720A> <7A0B>
<72D3> <7A76>
<72D5> <7A77>
<72DD> <7A7A>
<73AF> <7ACB>
<73F8> <7AEF>
<745E> <7B26>
<746D> <7B2C>
<74A1> <7B49>
<750F> <7B80>
<7540> <7B97>
<762F> <7C07>
<7726> <7C73>
<7737> <7C7B>
<77B1> <7CB9>
<784D> <7CFB>
<789C> <7D20>
<78A7> <7D27>
<7BD1> <7EA6>
<7BD2> <7EA7>
<7BDA> <7EAF>
<7BDE> <7EB3>
<7BEA> <7EBF>
<7BEF> <7EC4>
<7BF3> <7EC8>
<7BFA> <7ECF>
<7BFE> <7ED3>
<7C04> <7ED9>
<7C07> <7EDC>
<7C08> <7EDD>
<7C0A> <7EDF>
<7C18> <7EED>
<7C1F> <7EF4>
<7C54> <7F29>
<7C6C> <7F3A>
<7CCC> <7F6E>
<7D07> <7F8E>
<7D2E> <7FA4>
<7E13> <8003>
<7E16> <8005>
<7E21> <800C>
<7EAD> <8054>
<8007> <80FD>
<8205> <81EA>
<8218> <81F3>
<821A> <81F4>
<8298> <822C>
<8342> <826F>
<8363> <8282>
<8434> <82E5>
<8476> <8303>
endbfchar
50 beginbfchar
<89E1> <8574>
<8F66> <884C>
<8F8D> <8865>
<8F91> <8868>
<9008> <88AB>
<900A> <88AD>
<9031> <88C2>
<91D1> <8981>
<9237> <89C1>
<923A> <89C4>
<923E> <89C8>
<926F> <89E3>
<92A8> <8A00>
<961E> <8BA1>
<9626> <8BA9>
<962D> <8BB0>
<9635> <8BB8>
<9637> <8BBA>
<963B> <8BBE>
<963E> <8BC1>
<9646> <8BC9>
<965A> <8BDD>
<9662> <8BE5>
<966E> <8BF1>
<9671> <8BF4>
<9677> <8BFA>
<9685> <8C08>
<9690> <8C13>
<9705> <8C61>
<9846> <8D1F>
<984F> <8D28>
<987D> <8D56>
<98AF> <8D77>
<98C3> <8D85>
<98C9> <8D8A>
<9909> <8DB3>
<9AB1> <8EAB>
<9BF8> <8F6C>
<9BF9> <8F6D>
<9C0F> <8F83>
<9C66> <8FB9>
<9C73> <8FBE>
<9C8B> <8FC7>
<9CA1> <8FD0>
<9CB8> <8FD8>
<F297> <5177>
<F3FF> <6DFB>
<F429> <731C>
<F731> <201C>
<F732> <201D>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GW{201C}{F731}{1000}\GW{201D}{F732}{1000}\GC{3001}{0575}{1000}\GC{3002}{0576}{1000}\GC{4E00}{2509}{1000}%
\GC{4E03}{250D}{1000}\GC{4E09}{2514}{1000}\GC{4E0A}{2515}{1000}\GC{4E0B}{2516}{1000}\GC{4E0D}{2518}{1000}%
\GC{4E0E}{251A}{1000}\GC{4E14}{2526}{1000}\GC{4E24}{253C}{1000}\GC{4E25}{253D}{1000}\GC{4E2A}{2544}{1000}%
\GC{4E2D}{2548}{1000}\GC{4E3A}{2559}{1000}\GC{4E3B}{255A}{1000}\GC{4E48}{256B}{1000}\GC{4E49}{256C}{1000}%
\GC{4E4B}{256F}{1000}\GC{4E58}{257F}{1000}\GC{4E5D}{2586}{1000}\GC{4E5F}{2588}{1000}\GC{4E86}{25BD}{1000}%
\GC{4E89}{25C2}{1000}\GC{4E8B}{25C4}{1000}\GC{4E8C}{25C5}{1000}\GC{4E8E}{25C7}{1000}\GC{4E92}{25CE}{1000}%
\GC{4E94}{25D1}{1000}\GC{4E9B}{25D9}{1000}\GC{4EA1}{25E6}{1000}\GC{4EA4}{25EC}{1000}\GC{4EA6}{25F0}{1000}%
\GC{4EA7}{25F2}{1000}\GC{4EC0}{261C}{1000}\GC{4EC5}{2622}{1000}\GC{4ECB}{262E}{1000}\GC{4ECD}{2631}{1000}%
\GC{4ECE}{2633}{1000}\GC{4ED6}{263D}{1000}\GC{4EE3}{264F}{1000}\GC{4EE4}{2651}{1000}\GC{4EE5}{2654}{1000}%
\GC{4EEC}{265C}{1000}\GC{4EF6}{266D}{1000}\GC{4EF7}{266F}{1000}\GC{4EFB}{2673}{1000}\GC{4F1A}{26A2}{1000}%
\GC{4F20}{26A9}{1000}\GC{4F34}{26C2}{1000}\GC{4F3C}{26CE}{1000}\GC{4F46}{26D9}{1000}\GC{4F4D}{26E4}{1000}%
\GC{4F4E}{26E6}{1000}\GC{4F53}{26EE}{1000}\GC{4F55}{26F0}{1000}\GC{4F59}{26F8}{1000}\GC{4F5C}{26FC}{1000}%
\GC{4F7F}{2733}{1000}\GC{4F8B}{2747}{1000}\GC{4F9D}{2764}{1000}\GC{4FBF}{2798}{1000}\GC{4FDD}{27CA}{1000}%
\GC{500D}{2819}{1000}\GC{501F}{283A}{1000}\GC{503C}{286C}{1000}\GC{5047}{287E}{1000}\GC{505A}{28A2}{1000}%
\GC{5076}{28D2}{1000}\GC{50CF}{297D}{1000}\GC{5141}{2A52}{1000}\GC{5143}{2A55}{1000}\GC{5145}{2A58}{1000}%
\GC{5148}{2A5D}{1000}\GC{5165}{2A8D}{1000}\GC{5168}{2A93}{1000}\GC{516B}{2A9A}{1000}\GC{516C}{2A9D}{1000}%
\GC{5171}{2AA6}{1000}\GC{5173}{2AA9}{1000}\GC{5176}{2AAD}{1000}\GC{5177}{F297}{1000}\GC{5185}{2AC2}{1000}%
\GC{518D}{2ACB}{1000}\GC{5199}{2ADE}{1000}\GC{51C6}{2B22}{1000}\GC{51CF}{2B35}{1000}\GC{51E0}{2B53}{1000}%
\GC{51E1}{2B54}{1000}\GC{51FA}{2B74}{1000}\GC{51FD}{2B79}{1000}\GC{5206}{2B87}{1000}\GC{5207}{2B8A}{1000}%
\GC{5212}{2B95}{1000}\GC{5217}{2B9C}{1000}\GC{5219}{2B9F}{1000}\GC{521D}{2BA4}{1000}\GC{5224}{2BAE}{1000}%
\GC{522B}{2BB7}{1000}\GC{5230}{2BBD}{1000}\GC{5236}{2BC6}{1000}\GC{523B}{2BCE}{1000}\GC{524D}{2BE5}{1000}%
\GC{5269}{2C11}{1000}\GC{52A0}{2C76}{1000}\GC{52A9}{2C82}{1000}\GC{5305}{2D0E}{1000}\GC{5316}{2D2C}{1000}%
\GC{5341}{2D87}{1000}\GC{5355}{2D9D}{1000}\GC{5373}{2DCA}{1000}\GC{5386}{2DE7}{1000}\GC{539F}{2E0A}{1000}%
\GC{53BB}{2E3C}{1000}\GC{53C2}{2E47}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{2E56}{1000}\GC{53CC}{2E59}{1000}%
\GC{53CD}{2E5B}{1000}\GC{53D1}{2E60}{1000}\GC{53D6}{2E67}{1000}\GC{53D8}{2E69}{1000}\GC{53E5}{2E80}{1000}%
\GC{53E6}{2E81}{1000}\GC{53EA}{2E86}{1000}\GC{53EF}{2E8E}{1000}\GC{53F7}{2E99}{1000}\GC{5404}{2EA8}{1000}%
\GC{5408}{2EAD}{1000}\GC{540C}{2EB1}{1000}\GC{540E}{2EB5}{1000}\GC{5411}{2EB8}{1000}\GC{5426}{2ED6}{1000}%
\GC{542B}{2EE1}{1000}\GC{544A}{2F14}{1000}\GC{5458}{2F25}{1000}\GC{547D}{2F5D}{1000}\GC{548C}{2F70}{1000}%
\GC{552F}{305B}{1000}\GC{5546}{3089}{1000}\GC{56DB}{334C}{1000}\GC{56E0}{3355}{1000}\GC{56F4}{3374}{1000}%
\GC{56FA}{337E}{1000}\GC{5728}{33C7}{1000}\GC{5730}{33D0}{1000}\GC{5747}{33F0}{1000}\GC{578B}{3454}{1000}%
\GC{57C3}{349E}{1000}\GC{57DF}{34CA}{1000}\GC{57FA}{34F9}{1000}\GC{5904}{36B2}{1000}\GC{5907}{36B7}{1000}%
\GC{590D}{36C4}{1000}\GC{5916}{36DA}{1000}\GC{591A}{36E2}{1000}\GC{591F}{36EB}{1000}\GC{5927}{36FB}{1000}%
\GC{5931}{370A}{1000}\GC{5947}{3726}{1000}\GC{597D}{3791}{1000}\GC{5982}{379D}{1000}\GC{59CB}{384F}{1000}%
\GC{5B50}{3BF9}{1000}\GC{5B58}{3C07}{1000}\GC{5B64}{3C1D}{1000}\GC{5B83}{3C5A}{1000}\GC{5B8C}{3C6E}{1000}%
\GC{5B9A}{3C8B}{1000}\GC{5B9E}{3C93}{1000}\GC{5BB9}{3CCB}{1000}\GC{5BDF}{3D15}{1000}\GC{5BF9}{3D52}{1000}%
\GC{5BFB}{3D56}{1000}\GC{5BFC}{3D57}{1000}\GC{5C01}{3D5F}{1000}\GC{5C04}{3D64}{1000}\GC{5C06}{3D68}{1000}%
\GC{5C0F}{3D78}{1000}\GC{5C11}{3D7D}{1000}\GC{5C24}{3D97}{1000}\GC{5C31}{3DA9}{1000}\GC{5C3D}{3DBD}{1000}%
\GC{5C3E}{3DBE}{1000}\GC{5C55}{3DE4}{1000}\GC{5C5E}{3DEF}{1000}\GC{5DEE}{4111}{1000}\GC{5DF2}{4116}{1000}%
\GC{5E26}{4160}{1000}\GC{5E38}{417B}{1000}\GC{5E42}{4186}{1000}\GC{5E72}{41D5}{1000}\GC{5E73}{41D6}{1000}%
\GC{5E76}{41DC}{1000}\GC{5E7F}{41EF}{1000}\GC{5E8F}{420C}{1000}\GC{5E94}{4212}{1000}\GC{5EA6}{4232}{1000}%
\GC{5EFA}{42E7}{1000}\GC{5F00}{42EF}{1000}\GC{5F02}{42F3}{1000}\GC{5F0F}{430B}{1000}\GC{5F15}{4316}{1000}%
\GC{5F20}{432B}{1000}\GC{5F31}{4350}{1000}\GC{5F3A}{4360}{1000}\GC{5F52}{438D}{1000}\GC{5F53}{438E}{1000}%
\GC{5F55}{4393}{1000}\GC{5F62}{43AC}{1000}\GC{5F71}{43C6}{1000}\GC{5F7C}{43D8}{1000}\GC{5F81}{43E3}{1000}%
\GC{5F8B}{43F1}{1000}\GC{5F97}{4402}{1000}\GC{5FAE}{442D}{1000}\GC{5FC5}{4452}{1000}\GC{5FF5}{449E}{1000}%
\GC{6001}{44B3}{1000}\GC{6027}{44EA}{1000}\GC{603B}{4505}{1000}\GC{6052}{4529}{1000}\GC{6070}{455E}{1000}%
\GC{60C5}{45EF}{1000}\GC{60F3}{4636}{1000}\GC{610F}{466C}{1000}\GC{6210}{4857}{1000}\GC{6211}{4858}{1000}%
\GC{6216}{485D}{1000}\GC{6218}{485F}{1000}\GC{622A}{487D}{1000}\GC{6240}{48A6}{1000}\GC{624D}{48C9}{1000}%
\GC{6269}{48F2}{1000}\GC{627F}{4915}{1000}\GC{628A}{4927}{1000}\GC{62BD}{4969}{1000}\GC{62E9}{49AB}{1000}%
\GC{62EC}{49AE}{1000}\GC{6301}{49CF}{1000}\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}\GC{6362}{4A66}{1000}%
\GC{636E}{4A7A}{1000}\GC{6392}{4AB7}{1000}\GC{63A8}{4AE0}{1000}\GC{63D0}{4B20}{1000}\GC{6458}{4C15}{1000}%
\GC{6536}{4DC5}{1000}\GC{6548}{4DDE}{1000}\GC{6563}{4E06}{1000}\GC{6570}{4E18}{1000}\GC{6574}{4E1E}{1000}%
\GC{6587}{4E44}{1000}\GC{65AD}{4E87}{1000}\GC{65B0}{4E8D}{1000}\GC{65B9}{4EA1}{1000}\GC{65BD}{4EA8}{1000}%
\GC{65CF}{4ECD}{1000}\GC{65E0}{4EF0}{1000}\GC{65E2}{4EF5}{1000}\GC{65F6}{4F11}{1000}\GC{660E}{4F3A}{1000}%
\GC{6620}{4F55}{1000}\GC{662F}{4F6D}{1000}\GC{663E}{4F81}{1000}\GC{666E}{4FCB}{1000}\GC{66F2}{50AA}{1000}%
\GC{66F4}{50AC}{1000}\GC{66FF}{50C0}{1000}\GC{6700}{50C4}{1000}\GC{6709}{50D7}{1000}\GC{672B}{5115}{1000}%
\GC{672C}{5117}{1000}\GC{672F}{511B}{1000}\GC{6761}{5163}{1000}\GC{6765}{5168}{1000}\GC{6781}{5193}{1000}%
\GC{6784}{5198}{1000}\GC{6790}{51AB}{1000}\GC{679C}{51BD}{1000}\GC{67D0}{5207}{1000}\GC{6807}{525D}{1000}%
\GC{6837}{52AB}{1000}\GC{6839}{52AF}{1000}\GC{683C}{52B2}{1000}\GC{6982}{54EE}{1000}\GC{6A21}{5617}{1000}%
\GC{6B21}{57E0}{1000}\GC{6B62}{585B}{1000}\GC{6B63}{585C}{1000}\GC{6B64}{585D}{1000}\GC{6B65}{5860}{1000}%
\GC{6B67}{5863}{1000}\GC{6B8A}{58A5}{1000}\GC{6B8B}{58A7}{1000}\GC{6BB5}{5900}{1000}\GC{6BCD}{5934}{1000}%
\GC{6BCF}{5937}{1000}\GC{6BD4}{5943}{1000}\GC{6C42}{59F3}{1000}\GC{6C47}{59FB}{1000}\GC{6CA1}{5A86}{1000}%
\GC{6CD5}{5ACF}{1000}\GC{6CDB}{5ADA}{1000}\GC{6CE8}{5AF1}{1000}\GC{6D3E}{5B6D}{1000}\GC{6D41}{5B72}{1000}%
\GC{6D88}{5BD5}{1000}\GC{6D89}{5BD8}{1000}\GC{6DF7}{5C9D}{1000}\GC{6DFB}{F3FF}{1000}\GC{6E21}{5CDB}{1000}%
\GC{6EE1}{5E2D}{1000}\GC{6F14}{5E8C}{1000}\GC{70B9}{61A0}{1000}\GC{7136}{6286}{1000}\GC{7167}{62E8}{1000}%
\GC{719F}{6359}{1000}\GC{7279}{6511}{1000}\GC{72EC}{65BB}{1000}\GC{731C}{F429}{1000}\GC{732E}{6626}{1000}%
\GC{73AF}{6705}{1000}\GC{73B0}{6706}{1000}\GC{7406}{677C}{1000}\GC{751F}{699F}{1000}\GC{7528}{69AB}{1000}%
\GC{7531}{69BA}{1000}\GC{753B}{69C7}{1000}\GC{754C}{69E1}{1000}\GC{7684}{6C33}{1000}\GC{76EE}{6CD8}{1000}%
\GC{76F4}{6CE2}{1000}\GC{76F8}{6CE8}{1000}\GC{76FE}{6CF4}{1000}\GC{770B}{6D07}{1000}\GC{771F}{6D21}{1000}%
\GC{77DB}{6E5F}{1000}\GC{77E5}{6E73}{1000}\GC{77E9}{6E7A}{1000}\GC{77ED}{6E7F}{1000}\GC{7814}{6EBF}{1000}%
\GC{7840}{6EFC}{1000}\GC{786E}{6F36}{1000}\GC{793A}{7090}{1000}\GC{79BB}{718A}{1000}\GC{79CD}{71A8}{1000}%
\GC{79E9}{71D4}{1000}\GC{79EF}{71E0}{1000}\GC{79F0}{71E2}{1000}\GC{79FB}{71F0}{1000}\GC{7A0B}{720A}{1000}%
\GC{7A76}{72D3}{1000}\GC{7A77}{72D5}{1000}\GC{7A7A}{72DD}{1000}\GC{7ACB}{73AF}{1000}\GC{7AEF}{73F8}{1000}%
\GC{7B26}{745E}{1000}\GC{7B2C}{746D}{1000}\GC{7B49}{74A1}{1000}\GC{7B80}{750F}{1000}\GC{7B97}{7540}{1000}%
\GC{7C07}{762F}{1000}\GC{7C73}{7726}{1000}\GC{7C7B}{7737}{1000}\GC{7CB9}{77B1}{1000}\GC{7CFB}{784D}{1000}%
\GC{7D20}{789C}{1000}\GC{7D27}{78A7}{1000}\GC{7EA6}{7BD1}{1000}\GC{7EA7}{7BD2}{1000}\GC{7EAF}{7BDA}{1000}%
\GC{7EB3}{7BDE}{1000}\GC{7EBF}{7BEA}{1000}\GC{7EC4}{7BEF}{1000}\GC{7EC8}{7BF3}{1000}\GC{7ECF}{7BFA}{1000}%
\GC{7ED3}{7BFE}{1000}\GC{7ED9}{7C04}{1000}\GC{7EDC}{7C07}{1000}\GC{7EDD}{7C08}{1000}\GC{7EDF}{7C0A}{1000}%
\GC{7EED}{7C18}{1000}\GC{7EF4}{7C1F}{1000}\GC{7F29}{7C54}{1000}\GC{7F3A}{7C6C}{1000}\GC{7F6E}{7CCC}{1000}%
\GC{7F8E}{7D07}{1000}\GC{7FA4}{7D2E}{1000}\GC{8003}{7E13}{1000}\GC{8005}{7E16}{1000}\GC{800C}{7E21}{1000}%
\GC{8054}{7EAD}{1000}\GC{80FD}{8007}{1000}\GC{81EA}{8205}{1000}\GC{81F3}{8218}{1000}\GC{81F4}{821A}{1000}%
\GC{822C}{8298}{1000}\GC{826F}{8342}{1000}\GC{8282}{8363}{1000}\GC{82E5}{8434}{1000}\GC{8303}{8476}{1000}%
\GC{8574}{89E1}{1000}\GC{884C}{8F66}{1000}\GC{8865}{8F8D}{1000}\GC{8868}{8F91}{1000}\GC{88AB}{9008}{1000}%
\GC{88AD}{900A}{1000}\GC{88C2}{9031}{1000}\GC{8981}{91D1}{1000}\GC{89C1}{9237}{1000}\GC{89C4}{923A}{1000}%
\GC{89C8}{923E}{1000}\GC{89E3}{926F}{1000}\GC{8A00}{92A8}{1000}\GC{8BA1}{961E}{1000}\GC{8BA9}{9626}{1000}%
\GC{8BB0}{962D}{1000}\GC{8BB8}{9635}{1000}\GC{8BBA}{9637}{1000}\GC{8BBE}{963B}{1000}\GC{8BC1}{963E}{1000}%
\GC{8BC9}{9646}{1000}\GC{8BDD}{965A}{1000}\GC{8BE5}{9662}{1000}\GC{8BF1}{966E}{1000}\GC{8BF4}{9671}{1000}%
\GC{8BFA}{9677}{1000}\GC{8C08}{9685}{1000}\GC{8C13}{9690}{1000}\GC{8C61}{9705}{1000}\GC{8D1F}{9846}{1000}%
\GC{8D28}{984F}{1000}\GC{8D56}{987D}{1000}\GC{8D77}{98AF}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98C9}{1000}%
\GC{8DB3}{9909}{1000}\GC{8EAB}{9AB1}{1000}\GC{8F6C}{9BF8}{1000}\GC{8F6D}{9BF9}{1000}\GC{8F83}{9C0F}{1000}%
\GC{8FB9}{9C66}{1000}\GC{8FBE}{9C73}{1000}\GC{8FC7}{9C8B}{1000}\GC{8FD0}{9CA1}{1000}\GC{8FD8}{9CB8}{1000}%
\GlyphSourceBegin{SCI}{1}{RVWPLI+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
56 beginbfchar
<9CB9> <8FD9>
<9CBD> <8FDB>
<9CC0> <8FDE>
<9CEE> <8FF0>
<9D07> <8FF9>
<9D20> <9002>
<9D2C> <9006>
<9D32> <9009>
<9D44> <9010>
<9D49> <9012>
<9D60> <901A>
<9D72> <9020>
<9DE5> <904D>
<9EC1> <90A3>
<9F28> <90E8>
<9F49> <90FD>
<9FE5> <914D>
<A102> <91CA>
<A105> <91CC>
<A106> <91CD>
<A108> <91CF>
<A6D4> <94FE>
<A6EF> <9519>
<A75A> <957F>
<A80A> <95ED>
<A80B> <95EE>
<A811> <95F4>
<A858> <9635>
<A859> <9636>
<A86D> <9644>
<A86E> <9645>
<A879> <964D>
<A87F> <9650>
<A89D> <9664>
<A8C0> <9677>
<A8EE> <968F>
<A958> <96C6>
<A9BB> <96F6>
<A9CE> <9700>
<AA9D> <975E>
<AAAB> <9762>
<AC74> <9875>
<AC78> <9879>
<AC7A> <987B>
<AC83> <9884>
<AC85> <9886>
<AC97> <9898>
<AE99> <9996>
<B0D6> <9AD8>
<B8CB> <9F50>
<E6AE> <FF08>
<E6AF> <FF09>
<E6B2> <FF0C>
<F6AE> <FF1A>
<F6AF> <FF1B>
<F6B0> <FF1F>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{8FD9}{9CB9}{1000}\GC{8FDB}{9CBD}{1000}\GC{8FDE}{9CC0}{1000}\GC{8FF0}{9CEE}{1000}\GC{8FF9}{9D07}{1000}%
\GC{9002}{9D20}{1000}\GC{9006}{9D2C}{1000}\GC{9009}{9D32}{1000}\GC{9010}{9D44}{1000}\GC{9012}{9D49}{1000}%
\GC{901A}{9D60}{1000}\GC{9020}{9D72}{1000}\GC{904D}{9DE5}{1000}\GC{90A3}{9EC1}{1000}\GC{90E8}{9F28}{1000}%
\GC{90FD}{9F49}{1000}\GC{914D}{9FE5}{1000}\GC{91CA}{A102}{1000}\GC{91CC}{A105}{1000}\GC{91CD}{A106}{1000}%
\GC{91CF}{A108}{1000}\GC{94FE}{A6D4}{1000}\GC{9519}{A6EF}{1000}\GC{957F}{A75A}{1000}\GC{95ED}{A80A}{1000}%
\GC{95EE}{A80B}{1000}\GC{95F4}{A811}{1000}\GC{9635}{A858}{1000}\GC{9636}{A859}{1000}\GC{9644}{A86D}{1000}%
\GC{9645}{A86E}{1000}\GC{964D}{A879}{1000}\GC{9650}{A87F}{1000}\GC{9664}{A89D}{1000}\GC{9677}{A8C0}{1000}%
\GC{968F}{A8EE}{1000}\GC{96C6}{A958}{1000}\GC{96F6}{A9BB}{1000}\GC{9700}{A9CE}{1000}\GC{975E}{AA9D}{1000}%
\GC{9762}{AAAB}{1000}\GC{9875}{AC74}{1000}\GC{9879}{AC78}{1000}\GC{987B}{AC7A}{1000}\GC{9884}{AC83}{1000}%
\GC{9886}{AC85}{1000}\GC{9898}{AC97}{1000}\GC{9996}{AE99}{1000}\GC{9AD8}{B0D6}{1000}\GC{9F50}{B8CB}{1000}%
\GC{FF08}{E6AE}{1000}\GC{FF09}{E6AF}{1000}\GC{FF0C}{E6B2}{1000}\GC{FF1A}{F6AE}{1000}\GC{FF1B}{F6AF}{1000}%
\GC{FF1F}{F6B0}{1000}%

\GlyphSourceBegin{SCS}{0}{IKGZPX+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
26 beginbfchar
<2548> <4E2D>
<2615> <4EBA>
<26EE> <4F53>
<27A3> <4FC4>
<2E0A> <539F>
<2E99> <53F7>
<4104> <5DE5>
<4393> <5F55>
<443C> <5FB7>
<4C15> <6458>
<4E44> <6587>
<4FDD> <667A>
<511B> <672F>
<69BA> <7531>
<6C33> <7684>
<6CD8> <76EE>
<750F> <7B80>
<7DFE> <7FFB>
<8007> <80FD>
<8F91> <8868>
<91D1> <8981>
<962D> <8BB0>
<9637> <8BBA>
<964E> <8BD1>
<966A> <8BED>
<AC74> <9875>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{4E2D}{2548}{1000}\GC{4EBA}{2615}{1000}\GC{4F53}{26EE}{1000}\GC{4FC4}{27A3}{1000}\GC{539F}{2E0A}{1000}%
\GC{53F7}{2E99}{1000}\GC{5DE5}{4104}{1000}\GC{5F55}{4393}{1000}\GC{5FB7}{443C}{1000}\GC{6458}{4C15}{1000}%
\GC{6587}{4E44}{1000}\GC{667A}{4FDD}{1000}\GC{672F}{511B}{1000}\GC{7531}{69BA}{1000}\GC{7684}{6C33}{1000}%
\GC{76EE}{6CD8}{1000}\GC{7B80}{750F}{1000}\GC{7FFB}{7DFE}{1000}\GC{80FD}{8007}{1000}\GC{8868}{8F91}{1000}%
\GC{8981}{91D1}{1000}\GC{8BB0}{962D}{1000}\GC{8BBA}{9637}{1000}\GC{8BD1}{964E}{1000}\GC{8BED}{966A}{1000}%
\GC{9875}{AC74}{1000}%

\GlyphSourceBegin{TC}{0}{QPFWVC+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<02D3> <2014>
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0589> <300E>
<058A> <300F>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2545> <4E14>
<2554> <4E1F>
<255D> <4E26>
<2565> <4E2D>
<256D> <4E32>
<2578> <4E3B>
<2585> <4E45>
<258A> <4E48>
<258E> <4E4B>
<2591> <4E4E>
<25A0> <4E58>
<25A6> <4E5D>
<25A9> <4E5F>
<25DE> <4E86>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
<25EE> <4E92>
<25F0> <4E94>
<25F9> <4E9B>
<25FE> <4E9E>
<2606> <4EA1>
<260B> <4EA4>
<260F> <4EA6>
<2633> <4EBA>
<2639> <4EC0>
<2647> <4ECA>
<2648> <4ECB>
<264C> <4ECD>
<2657> <4ED6>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<2687> <4EF6>
<268D> <4EFB>
<2694> <4EFF>
<26D2> <4F30>
<26D7> <4F34>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FC> <4F4E>
<2704> <4F55>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<276D> <4F9B>
<2771> <4F9D>
<2797> <4FB7>
<27A5> <4FBF>
<27AE> <4FC2>
<27AF> <4FC3>
<27B0> <4FC4>
<27D6> <4FDD>
<27DF> <4FE1>
<27EF> <4FEE>
<281E> <500B>
<2822> <500D>
<2828> <5011>
<282A> <5012>
<2843> <501F>
<2874> <503C>
<2886> <5047>
<28A9> <505A>
<28AD> <505C>
<28DA> <5074>
<28DD> <5076>
<291D> <5099>
<2951> <50B3>
<2974> <50C5>
<2987> <50CF>
<29D7> <50F9>
<2A0F> <5118>
<2A2C> <512A>
<2A5A> <5141>
<2A5D> <5143>
<2A61> <5145>
<2A65> <5148>
<2A69> <514B>
<2A6E> <514D>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
endbfchar
100 beginbfchar
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2AB3> <5178>
<2ACE> <518D>
<2AFA> <51AA>
<2B56> <51E1>
<2B74> <51F8>
<2B78> <51FA>
<2B7D> <51FD>
<2B8D> <5206>
<2B8F> <5207>
<2B92> <520A>
<2BA2> <5217>
<2BAA> <521D>
<2BB4> <5224>
<2BB5> <5225>
<2BBC> <5229>
<2BBD> <522A>
<2BBE> <522B>
<2BC5> <5230>
<2BCE> <5236>
<2BCF> <5237>
<2BD6> <523B>
<2BE6> <5247>
<2BEE> <524D>
<2BF8> <5254>
<2C03> <525B>
<2C1D> <5269>
<2C4D> <5283>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2C88> <52A9>
<2CC4> <52D2>
<2CC8> <52D5>
<2CCF> <52D9>
<2CE1> <52E2>
<2D0C> <52FE>
<2D32> <5316>
<2D8C> <5340>
<2D8D> <5341>
<2D93> <5347>
<2D94> <5348>
<2D96> <534A>
<2DA3> <5353>
<2DA4> <5354>
<2DAC> <535A>
<2DCA> <5370>
<2DCE> <5373>
<2DD5> <5377>
<2DDC> <537B>
<2E0C> <539F>
<2E3D> <53BB>
<2E4A> <53C3>
<2E52> <53C8>
<2E56> <53CB>
<2E58> <53CD>
<2E64> <53D6>
<2E66> <53D7>
<2E78> <53E2>
<2E7A> <53E3>
<2E7C> <53E5>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EAE> <540E>
<2EB1> <5411>
<2ED0> <5426>
<2EDC> <542B>
<2F0F> <544A>
<2F39> <5468>
<2F4A> <5473>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<2FDE> <54E1>
<2FE5> <54E5>
<2FEE> <54EA>
<3053> <552F>
<3080> <5546>
<308C> <554F>
<3121> <55AA>
<3129> <55AE>
<31E7> <5617>
<32FA> <56B4>
<3342> <56DB>
<3346> <56DE>
<334A> <56E0>
<3363> <56F0>
<3373> <56FA>
<338A> <5708>
<3390> <570B>
endbfchar
100 beginbfchar
<3396> <570D>
<339F> <5713>
<33A3> <5716>
<33BC> <5728>
<33C6> <5730>
<33E5> <5747>
<3447> <578B>
<3491> <57C3>
<34BB> <57DF>
<34E7> <57F7>
<34EB> <57FA>
<352A> <5821>
<3549> <5831>
<354D> <5834>
<35FD> <589E>
<3658> <58D3>
<3686> <58EB>
<36BA> <590D>
<36BF> <590F>
<36CF> <5916>
<36D3> <591A>
<36DC> <5920>
<36E6> <5927>
<36EA> <5929>
<36F5> <5931>
<3712> <5947>
<3744> <5960>
<3781> <597D>
<378D> <5982>
<37EA> <59A8>
<3841> <59CB>
<384D> <59D0>
<38CD> <5A01>
<3BEC> <5B50>
<3BF5> <5B57>
<3BF7> <5B58>
<3C08> <5B64>
<3C0C> <5B66>
<3C14> <5B6B>
<3C2B> <5B78>
<3C42> <5B83>
<3C4D> <5B88>
<3C50> <5B89>
<3C56> <5B8C>
<3C73> <5B9A>
<3C77> <5B9C>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CC9> <5BC6>
<3CFD> <5BDF>
<3D0E> <5BE6>
<3D1B> <5BEB>
<3D44> <5C01>
<3D48> <5C04>
<3D4F> <5C07>
<3D50> <5C08>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5C> <5C0E>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DAA> <5C3E>
<3DD0> <5C55>
<3DFB> <5C6C>
<411B> <5DE5>
<411C> <5DE6>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412F> <5DF4>
<414F> <5E0C>
<4181> <5E2D>
<4190> <5E36>
<4193> <5E38>
<41DF> <5E6B>
<41ED> <5E72>
<41EE> <5E73>
<41EF> <5E74>
<41F5> <5E77>
<4203> <5E7E>
<4222> <5E8F>
<422B> <5E95>
<4248> <5EA6>
<424A> <5EA7>
<42CD> <5EE3>
<42F6> <5EF6>
<42F9> <5EF7>
<42FF> <5EFA>
<4324> <5F0F>
<432F> <5F15>
<436C> <5F31>
<4373> <5F35>
<4377> <5F37>
<43BE> <5F59>
<43CD> <5F62>
<43E7> <5F71>
endbfchar
100 beginbfchar
<43F1> <5F77>
<43F9> <5F7C>
<4401> <5F7F>
<4402> <5F80>
<4409> <5F85>
<440D> <5F88>
<4410> <5F8B>
<4413> <5F8C>
<441A> <5F91>
<4422> <5F97>
<442D> <5F9E>
<443E> <5FA9>
<4441> <5FAA>
<444D> <5FAE>
<4458> <5FB5>
<445B> <5FB7>
<446F> <5FC3>
<4471> <5FC5>
<44AE> <5FEB>
<44BF> <5FF5>
<44CC> <5FFD>
<44E2> <600E>
<44EE> <6015>
<44F8> <601D>
<4509> <6027>
<4533> <6046>
<4543> <6050>
<4562> <6062>
<4578> <606F>
<4579> <6070>
<459F> <6089>
<4607> <60C5>
<464B> <60F3>
<4680> <610F>
<469F> <611F>
<46EF> <614B>
<471A> <6163>
<4727> <6167>
<4734> <616E>
<4746> <6176>
<477E> <6191>
<47BF> <61B6>
<47E4> <61C9>
<483E> <61F8>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<4874> <621A>
<488E> <622A>
<4897> <6230>
<48B4> <6240>
<48D0> <624B>
<48D3> <624D>
<48DB> <6253>
<4913> <6279>
<491B> <627E>
<491D> <627F>
<492E> <628A>
<4966> <62B5>
<496E> <62BD>
<4981> <62C9>
<49B3> <62EC>
<49CF> <6301>
<49D7> <6307>
<49DD> <6309>
<4A9F> <6388>
<4AA0> <6389>
<4AAE> <6392>
<4AC7> <63A1>
<4AD0> <63A5>
<4AD4> <63A7>
<4AD6> <63A8>
<4B12> <63CF>
<4B13> <63D0>
<4B16> <63D2>
<4B29> <63DB>
<4B34> <63E1>
<4B49> <63ED>
<4B57> <63F4>
<4C06> <6458>
<4C5B> <6487>
<4C6B> <6490>
<4CC3> <64C1>
<4CD1> <64C7>
<4CD5> <64CA>
<4CD9> <64CD>
<4CE8> <64D4>
<4CF7> <64DA>
<4D2F> <64F4>
<4DB1> <652F>
<4DBB> <6536>
<4DC0> <6539>
<4DC8> <653E>
<4DD0> <6545>
<4DD4> <6548>
<4DEA> <6557>
<4DEB> <6558>
<4DEC> <6559>
<4DFA> <6563>
<4E0C> <6570>
endbfchar
50 beginbfchar
<4E11> <6574>
<4E1B> <6578>
<4E2B> <6582>
<4E35> <6587>
<4E54> <6599>
<4E75> <65B0>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4E90> <65BD>
<4EB5> <65CF>
<4EDD> <65E2>
<4EE3> <65E5>
<4EE4> <65E6>
<4EE8> <65E9>
<4F20> <660E>
<4F2A> <6613>
<4F3A> <661F>
<4F3C> <6620>
<4F52> <662F>
<4F6C> <6642>
<4F8E> <665A>
<4FAB> <666E>
<4FBC> <667A>
<5009> <66AB>
<5087> <66F2>
<5089> <66F4>
<5091> <66F8>
<509A> <66FE>
<509D> <66FF>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50B7> <670D>
<50C9> <6717>
<50D3> <671B>
<50DA> <671F>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F4> <672D>
<F236> <504F>
<F243> <5168>
<F246> <5177>
<F263> <5305>
<F273> <53CA>
<F27B> <5448>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GW{2014}{02D3}{1000}\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}%
\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}\GC{300E}{0589}{1000}\GC{300F}{058A}{1000}\GC{4E00}{2527}{1000}%
\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}%
\GC{4E0D}{2536}{1000}\GC{4E14}{2545}{1000}\GC{4E1F}{2554}{1000}\GC{4E26}{255D}{1000}\GC{4E2D}{2565}{1000}%
\GC{4E32}{256D}{1000}\GC{4E3B}{2578}{1000}\GC{4E45}{2585}{1000}\GC{4E48}{258A}{1000}\GC{4E4B}{258E}{1000}%
\GC{4E4E}{2591}{1000}\GC{4E58}{25A0}{1000}\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A9}{1000}\GC{4E86}{25DE}{1000}%
\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}%
\GC{4E9B}{25F9}{1000}\GC{4E9E}{25FE}{1000}\GC{4EA1}{2606}{1000}\GC{4EA4}{260B}{1000}\GC{4EA6}{260F}{1000}%
\GC{4EBA}{2633}{1000}\GC{4EC0}{2639}{1000}\GC{4ECA}{2647}{1000}\GC{4ECB}{2648}{1000}\GC{4ECD}{264C}{1000}%
\GC{4ED6}{2657}{1000}\GC{4EE3}{2668}{1000}\GC{4EE4}{266B}{1000}\GC{4EE5}{266C}{1000}\GC{4EF6}{2687}{1000}%
\GC{4EFB}{268D}{1000}\GC{4EFF}{2694}{1000}\GC{4F30}{26D2}{1000}\GC{4F34}{26D7}{1000}\GC{4F3C}{26E2}{1000}%
\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}\GC{4F4E}{26FC}{1000}\GC{4F55}{2704}{1000}\GC{4F5C}{270E}{1000}%
\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F9B}{276D}{1000}%
\GC{4F9D}{2771}{1000}\GC{4FB7}{2797}{1000}\GC{4FBF}{27A5}{1000}\GC{4FC2}{27AE}{1000}\GC{4FC3}{27AF}{1000}%
\GC{4FC4}{27B0}{1000}\GC{4FDD}{27D6}{1000}\GC{4FE1}{27DF}{1000}\GC{4FEE}{27EF}{1000}\GC{500B}{281E}{1000}%
\GC{500D}{2822}{1000}\GC{5011}{2828}{1000}\GC{5012}{282A}{1000}\GC{501F}{2843}{1000}\GC{503C}{2874}{1000}%
\GC{5047}{2886}{1000}\GC{504F}{F236}{1000}\GC{505A}{28A9}{1000}\GC{505C}{28AD}{1000}\GC{5074}{28DA}{1000}%
\GC{5076}{28DD}{1000}\GC{5099}{291D}{1000}\GC{50B3}{2951}{1000}\GC{50C5}{2974}{1000}\GC{50CF}{2987}{1000}%
\GC{50F9}{29D7}{1000}\GC{5118}{2A0F}{1000}\GC{512A}{2A2C}{1000}\GC{5141}{2A5A}{1000}\GC{5143}{2A5D}{1000}%
\GC{5145}{2A61}{1000}\GC{5148}{2A65}{1000}\GC{514B}{2A69}{1000}\GC{514D}{2A6E}{1000}\GC{5165}{2A92}{1000}%
\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}%
\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{5178}{2AB3}{1000}%
\GC{518D}{2ACE}{1000}\GC{51AA}{2AFA}{1000}\GC{51E1}{2B56}{1000}\GC{51F8}{2B74}{1000}\GC{51FA}{2B78}{1000}%
\GC{51FD}{2B7D}{1000}\GC{5206}{2B8D}{1000}\GC{5207}{2B8F}{1000}\GC{520A}{2B92}{1000}\GC{5217}{2BA2}{1000}%
\GC{521D}{2BAA}{1000}\GC{5224}{2BB4}{1000}\GC{5225}{2BB5}{1000}\GC{5229}{2BBC}{1000}\GC{522A}{2BBD}{1000}%
\GC{522B}{2BBE}{1000}\GC{5230}{2BC5}{1000}\GC{5236}{2BCE}{1000}\GC{5237}{2BCF}{1000}\GC{523B}{2BD6}{1000}%
\GC{5247}{2BE6}{1000}\GC{524D}{2BEE}{1000}\GC{5254}{2BF8}{1000}\GC{525B}{2C03}{1000}\GC{5269}{2C1D}{1000}%
\GC{5283}{2C4D}{1000}\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52A9}{2C88}{1000}%
\GC{52D2}{2CC4}{1000}\GC{52D5}{2CC8}{1000}\GC{52D9}{2CCF}{1000}\GC{52E2}{2CE1}{1000}\GC{52FE}{2D0C}{1000}%
\GC{5305}{F263}{1000}\GC{5316}{2D32}{1000}\GC{5340}{2D8C}{1000}\GC{5341}{2D8D}{1000}\GC{5347}{2D93}{1000}%
\GC{5348}{2D94}{1000}\GC{534A}{2D96}{1000}\GC{5353}{2DA3}{1000}\GC{5354}{2DA4}{1000}\GC{535A}{2DAC}{1000}%
\GC{5370}{2DCA}{1000}\GC{5373}{2DCE}{1000}\GC{5377}{2DD5}{1000}\GC{537B}{2DDC}{1000}\GC{539F}{2E0C}{1000}%
\GC{53BB}{2E3D}{1000}\GC{53C3}{2E4A}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}\GC{53CB}{2E56}{1000}%
\GC{53CD}{2E58}{1000}\GC{53D6}{2E64}{1000}\GC{53D7}{2E66}{1000}\GC{53E2}{2E78}{1000}\GC{53E3}{2E7A}{1000}%
\GC{53E5}{2E7C}{1000}\GC{53E6}{2E7D}{1000}\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}%
\GC{53F3}{2E8E}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}%
\GC{540E}{2EAE}{1000}\GC{5411}{2EB1}{1000}\GC{5426}{2ED0}{1000}\GC{542B}{2EDC}{1000}\GC{5448}{F27B}{1000}%
\GC{544A}{2F0F}{1000}\GC{5468}{2F39}{1000}\GC{5473}{2F4A}{1000}\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}%
\GC{548C}{2F6A}{1000}\GC{54E1}{2FDE}{1000}\GC{54E5}{2FE5}{1000}\GC{54EA}{2FEE}{1000}\GC{552F}{3053}{1000}%
\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}\GC{55AA}{3121}{1000}\GC{55AE}{3129}{1000}\GC{5617}{31E7}{1000}%
\GC{56B4}{32FA}{1000}\GC{56DB}{3342}{1000}\GC{56DE}{3346}{1000}\GC{56E0}{334A}{1000}\GC{56F0}{3363}{1000}%
\GC{56FA}{3373}{1000}\GC{5708}{338A}{1000}\GC{570B}{3390}{1000}\GC{570D}{3396}{1000}\GC{5713}{339F}{1000}%
\GC{5716}{33A3}{1000}\GC{5728}{33BC}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{578B}{3447}{1000}%
\GC{57C3}{3491}{1000}\GC{57DF}{34BB}{1000}\GC{57F7}{34E7}{1000}\GC{57FA}{34EB}{1000}\GC{5821}{352A}{1000}%
\GC{5831}{3549}{1000}\GC{5834}{354D}{1000}\GC{589E}{35FD}{1000}\GC{58D3}{3658}{1000}\GC{58EB}{3686}{1000}%
\GC{590D}{36BA}{1000}\GC{590F}{36BF}{1000}\GC{5916}{36CF}{1000}\GC{591A}{36D3}{1000}\GC{5920}{36DC}{1000}%
\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{5931}{36F5}{1000}\GC{5947}{3712}{1000}\GC{5960}{3744}{1000}%
\GC{597D}{3781}{1000}\GC{5982}{378D}{1000}\GC{59A8}{37EA}{1000}\GC{59CB}{3841}{1000}\GC{59D0}{384D}{1000}%
\GC{5A01}{38CD}{1000}\GC{5B50}{3BEC}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}\GC{5B64}{3C08}{1000}%
\GC{5B66}{3C0C}{1000}\GC{5B6B}{3C14}{1000}\GC{5B78}{3C2B}{1000}\GC{5B83}{3C42}{1000}\GC{5B88}{3C4D}{1000}%
\GC{5B89}{3C50}{1000}\GC{5B8C}{3C56}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9C}{3C77}{1000}\GC{5BB6}{3CAB}{1000}%
\GC{5BB9}{3CB2}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BDF}{3CFD}{1000}\GC{5BE6}{3D0E}{1000}\GC{5BEB}{3D1B}{1000}%
\GC{5C01}{3D44}{1000}\GC{5C04}{3D48}{1000}\GC{5C07}{3D4F}{1000}\GC{5C08}{3D50}{1000}\GC{5C0B}{3D57}{1000}%
\GC{5C0D}{3D59}{1000}\GC{5C0E}{3D5C}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C16}{3D68}{1000}%
\GC{5C1A}{3D6C}{1000}\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}\GC{5C3E}{3DAA}{1000}\GC{5C55}{3DD0}{1000}%
\GC{5C6C}{3DFB}{1000}\GC{5DE5}{411B}{1000}\GC{5DE6}{411C}{1000}\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}%
\GC{5DF2}{412D}{1000}\GC{5DF4}{412F}{1000}\GC{5E0C}{414F}{1000}\GC{5E2D}{4181}{1000}\GC{5E36}{4190}{1000}%
\GC{5E38}{4193}{1000}\GC{5E6B}{41DF}{1000}\GC{5E72}{41ED}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}%
\GC{5E77}{41F5}{1000}\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}\GC{5EA6}{4248}{1000}%
\GC{5EA7}{424A}{1000}\GC{5EE3}{42CD}{1000}\GC{5EF6}{42F6}{1000}\GC{5EF7}{42F9}{1000}\GC{5EFA}{42FF}{1000}%
\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F31}{436C}{1000}\GC{5F35}{4373}{1000}\GC{5F37}{4377}{1000}%
\GC{5F59}{43BE}{1000}\GC{5F62}{43CD}{1000}\GC{5F71}{43E7}{1000}\GC{5F77}{43F1}{1000}\GC{5F7C}{43F9}{1000}%
\GC{5F7F}{4401}{1000}\GC{5F80}{4402}{1000}\GC{5F85}{4409}{1000}\GC{5F88}{440D}{1000}\GC{5F8B}{4410}{1000}%
\GC{5F8C}{4413}{1000}\GC{5F91}{441A}{1000}\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}\GC{5FA9}{443E}{1000}%
\GC{5FAA}{4441}{1000}\GC{5FAE}{444D}{1000}\GC{5FB5}{4458}{1000}\GC{5FB7}{445B}{1000}\GC{5FC3}{446F}{1000}%
\GC{5FC5}{4471}{1000}\GC{5FEB}{44AE}{1000}\GC{5FF5}{44BF}{1000}\GC{5FFD}{44CC}{1000}\GC{600E}{44E2}{1000}%
\GC{6015}{44EE}{1000}\GC{601D}{44F8}{1000}\GC{6027}{4509}{1000}\GC{6046}{4533}{1000}\GC{6050}{4543}{1000}%
\GC{6062}{4562}{1000}\GC{606F}{4578}{1000}\GC{6070}{4579}{1000}\GC{6089}{459F}{1000}\GC{60C5}{4607}{1000}%
\GC{60F3}{464B}{1000}\GC{610F}{4680}{1000}\GC{611F}{469F}{1000}\GC{614B}{46EF}{1000}\GC{6163}{471A}{1000}%
\GC{6167}{4727}{1000}\GC{616E}{4734}{1000}\GC{6176}{4746}{1000}\GC{6191}{477E}{1000}\GC{61B6}{47BF}{1000}%
\GC{61C9}{47E4}{1000}\GC{61F8}{483E}{1000}\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}\GC{6216}{4870}{1000}%
\GC{621A}{4874}{1000}\GC{622A}{488E}{1000}\GC{6230}{4897}{1000}\GC{6240}{48B4}{1000}\GC{624B}{48D0}{1000}%
\GC{624D}{48D3}{1000}\GC{6253}{48DB}{1000}\GC{6279}{4913}{1000}\GC{627E}{491B}{1000}\GC{627F}{491D}{1000}%
\GC{628A}{492E}{1000}\GC{62B5}{4966}{1000}\GC{62BD}{496E}{1000}\GC{62C9}{4981}{1000}\GC{62EC}{49B3}{1000}%
\GC{6301}{49CF}{1000}\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}\GC{6388}{4A9F}{1000}\GC{6389}{4AA0}{1000}%
\GC{6392}{4AAE}{1000}\GC{63A1}{4AC7}{1000}\GC{63A5}{4AD0}{1000}\GC{63A7}{4AD4}{1000}\GC{63A8}{4AD6}{1000}%
\GC{63CF}{4B12}{1000}\GC{63D0}{4B13}{1000}\GC{63D2}{4B16}{1000}\GC{63DB}{4B29}{1000}\GC{63E1}{4B34}{1000}%
\GC{63ED}{4B49}{1000}\GC{63F4}{4B57}{1000}\GC{6458}{4C06}{1000}\GC{6487}{4C5B}{1000}\GC{6490}{4C6B}{1000}%
\GC{64C1}{4CC3}{1000}\GC{64C7}{4CD1}{1000}\GC{64CA}{4CD5}{1000}\GC{64CD}{4CD9}{1000}\GC{64D4}{4CE8}{1000}%
\GC{64DA}{4CF7}{1000}\GC{64F4}{4D2F}{1000}\GC{652F}{4DB1}{1000}\GC{6536}{4DBB}{1000}\GC{6539}{4DC0}{1000}%
\GC{653E}{4DC8}{1000}\GC{6545}{4DD0}{1000}\GC{6548}{4DD4}{1000}\GC{6557}{4DEA}{1000}\GC{6558}{4DEB}{1000}%
\GC{6559}{4DEC}{1000}\GC{6563}{4DFA}{1000}\GC{6570}{4E0C}{1000}\GC{6574}{4E11}{1000}\GC{6578}{4E1B}{1000}%
\GC{6582}{4E2B}{1000}\GC{6587}{4E35}{1000}\GC{6599}{4E54}{1000}\GC{65B0}{4E75}{1000}\GC{65B7}{4E84}{1000}%
\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65BD}{4E90}{1000}\GC{65CF}{4EB5}{1000}\GC{65E2}{4EDD}{1000}%
\GC{65E5}{4EE3}{1000}\GC{65E6}{4EE4}{1000}\GC{65E9}{4EE8}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}%
\GC{661F}{4F3A}{1000}\GC{6620}{4F3C}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}\GC{665A}{4F8E}{1000}%
\GC{666E}{4FAB}{1000}\GC{667A}{4FBC}{1000}\GC{66AB}{5009}{1000}\GC{66F2}{5087}{1000}\GC{66F4}{5089}{1000}%
\GC{66F8}{5091}{1000}\GC{66FE}{509A}{1000}\GC{66FF}{509D}{1000}\GC{6700}{50A1}{1000}\GC{6703}{50A8}{1000}%
\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}\GC{670D}{50B7}{1000}\GC{6717}{50C9}{1000}\GC{671B}{50D3}{1000}%
\GC{671F}{50DA}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}\GC{672D}{50F4}{1000}%
\GlyphSourceBegin{TC}{1}{LORJHL+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<5121> <674E>
<5135> <675F>
<514C> <6771>
<516D> <6784>
<517F> <6790>
<5191> <679C>
<51B4> <67B6>
<51DC> <67D0>
<5255> <6821>
<5279> <6838>
<527B> <6839>
<527E> <683C>
<528E> <6846>
<5293> <6848>
<5317> <689D>
<535B> <68C4>
<5465> <695A>
<549E> <6975>
<54B5> <6982>
<553E> <69CB>
<55CC> <6A19>
<55DE> <6A21>
<55E0> <6A23>
<5602> <6A38>
<5652> <6A62>
<5663> <6A6B>
<56C1> <6AA2>
<5784> <6B0A>
<57B1> <6B21>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5833> <6B67>
<584F> <6B77>
<5850> <6B78>
<5856> <6B7B>
<5869> <6B8A>
<587E> <6B98>
<58AB> <6BB5>
<58E0> <6BCD>
<58E4> <6BCF>
<58F1> <6BD4>
<5916> <6BEB>
<599E> <6C42>
<59F3> <6C7A>
<5A18> <6C92>
<5A59> <6CBF>
<5A5B> <6CC1>
<5A77> <6CD5>
<5A81> <6CDB>
<5A97> <6CE8>
<5ADD> <6D1E>
<5B0C> <6D3E>
<5B12> <6D41>
<5B6F> <6D88>
<5B71> <6D89>
<5BB3> <6DB5>
<5C24> <6DF1>
<5C31> <6DF7>
<5C46> <6E05>
<5C61> <6E1B>
<5C6E> <6E21>
<5C80> <6E2C>
<5D22> <6E90>
<5D2B> <6E96>
<5D56> <6EAF>
<5DEF> <6EFF>
<5E0C> <6F0F>
<5E17> <6F14>
<5E85> <6F54>
<6125> <70BA>
<613C> <70C8>
<61E5> <7121>
<620F> <7136>
<6276> <7167>
<62EB> <719F>
<6425> <722D>
<643E> <723E>
<6453> <7248>
<6496> <7269>
<64AC> <7279>
<6517> <72C0>
<6568> <72F9>
<65A0> <731C>
<65FB> <734E>
<6628> <7368>
<6638> <7372>
<664D> <737B>
<6665> <7387>
<66EE> <73ED>
<6705> <73FE>
<6712> <7406>
<67B1> <7463>
<6840> <74B0>
<692C> <751A>
<6933> <751F>
<6937> <7522>
<693F> <7528>
<694E> <7531>
endbfchar
100 beginbfchar
<6975> <754C>
<6987> <7559>
<6998> <7562>
<699D> <7565>
<69A4> <756A>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69D9> <758F>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BBC> <7684>
<6C4A> <76E1>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C7E> <76FE>
<6C83> <7701>
<6C91> <770B>
<6CAB> <771F>
<6CD9> <773E>
<6D8A> <77AD>
<6DDD> <77DB>
<6DF1> <77E5>
<6DFD> <77ED>
<6E3C> <7814>
<6E79> <7840>
<6F2B> <78BA>
<6F2E> <78BC>
<6FC0> <790E>
<700F> <793A>
<712F> <79D1>
<7156> <79E9>
<7171> <79FB>
<7191> <7A0D>
<71CB> <7A2E>
<71D3> <7A31>
<71EF> <7A3F>
<720A> <7A4D>
<7256> <7A76>
<7260> <7A7A>
<7273> <7A81>
<72DE> <7AAE>
<7331> <7ACB>
<7356> <7ADF>
<7358> <7AE0>
<737A> <7AEF>
<73C0> <7B14>
<73E0> <7B26>
<73EF> <7B2C>
<7424> <7B49>
<743F> <7B54>
<749F> <7B87>
<74C6> <7B97>
<74DD> <7BA1>
<7515> <7BC0>
<751B> <7BC4>
<7523> <7BC7>
<75B4> <7C07>
<75EC> <7C21>
<76A5> <7C73>
<7730> <7CB9>
<773E> <7CBE>
<77CC> <7CFB>
<77D3> <7D00>
<77DB> <7D04>
<77F0> <7D0D>
<77FE> <7D14>
<780D> <7D1A>
<781B> <7D20>
<7837> <7D30>
<7859> <7D42>
<785D> <7D44>
<7875> <7D50>
<787E> <7D55>
<7898> <7D61>
<78A1> <7D66>
<78B5> <7D71>
<78F9> <7D93>
<790D> <7D9C>
<7933> <7DAD>
<793C> <7DB1>
<7973> <7DCA>
<7995> <7DDA>
<79A8> <7DE3>
<79B3> <7DE8>
<7A48> <7E2E>
<7A6A> <7E3D>
<7A72> <7E41>
<7AB3> <7E5E>
<7ACF> <7E6B>
<7AF2> <7E7C>
<7B15> <7E8C>
<7B64> <7EBF>
<7BE7> <7F3A>
<7C47> <7F6E>
<7C4E> <7F72>
<7C82> <7F8E>
<7CA6> <7FA4>
endbfchar
100 beginbfchar
<7CAF> <7FA9>
<7D6C> <7FFB>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7E29> <805A>
<7E53> <806F>
<7E5D> <8072>
<7ED9> <80AF>
<7F11> <80CC>
<7F7B> <80FD>
<8070> <8173>
<8156> <81D8>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<8206> <822C>
<82AF> <826F>
<82B3> <8272>
<82ED> <8292>
<8336> <82B1>
<83A1> <82E5>
<8430> <8328>
<860E> <840A>
<864E> <842C>
<867B> <843D>
<86B5> <8457>
<87D1> <84CB>
<89F7> <85A9>
<8A45> <85C9>
<8AE7> <860A>
<8B9C> <8655>
<8BA5> <865B>
<8BB0> <865F>
<8D95> <878D>
<8F04> <884C>
<8F0F> <8853>
<8F1D> <885D>
<8F2E> <8868>
<8FB2> <88AB>
<8FDE> <88C2>
<9019> <88DC>
<9025> <88E1>
<9076> <8907>
<917A> <8972>
<919B> <897F>
<919F> <8981>
<91A8> <8986>
<91B2> <898B>
<91B6> <898F>
<91C2> <8996>
<91E5> <89AA>
<9202> <89BD>
<9209> <89C0>
<921B> <89D2>
<9242> <89E3>
<926D> <89F8>
<9280> <8A00>
<928F> <8A08>
<9293> <8A0A>
<929A> <8A0E>
<92AF> <8A17>
<92B1> <8A18>
<92DE> <8A2D>
<92E5> <8A31>
<92EB> <8A34>
<92FA> <8A3B>
<9334> <8A55>
<9346> <8A5E>
<934D> <8A62>
<9356> <8A66>
<936E> <8A71>
<9370> <8A72>
<9372> <8A73>
<93A4> <8A8C>
<93A7> <8A8D>
<93BE> <8A98>
<93CA> <8A9E>
<93CE> <8AA0>
<93D7> <8AA4>
<93E6> <8AAA>
<9412> <8ABF>
<9423> <8AC7>
<942E> <8ACB>
<9448> <8AD6>
<9496> <8AF8>
<94A4> <8AFE>
<94B1> <8B02>
<94F2> <8B1B>
<94F7> <8B1D>
<955E> <8B49>
<9585> <8B58>
<95BA> <8B6F>
<95BC> <8B70>
<95E2> <8B80>
<95FA> <8B8A>
endbfchar
100 beginbfchar
<960F> <8B93>
<963C> <8BB0>
<96F0> <8C4E>
<9713> <8C61>
<977A> <8CA0>
<977C> <8CA2>
<978D> <8CAB>
<97A9> <8CC0>
<97B6> <8CC7>
<97E5> <8CE6>
<97EC> <8CEA>
<97FA> <8CF4>
<98A5> <8D70>
<98C3> <8D85>
<98CA> <8D8A>
<98FA> <8DA3>
<991D> <8DB3>
<995B> <8DDF>
<995E> <8DE1>
<9972> <8DEF>
<9A38> <8E64>
<9AC3> <8EAB>
<9B17> <8EDB>
<9B43> <8EF8>
<9B4F> <8F03>
<9B57> <8F09>
<9B67> <8F14>
<9B68> <8F15>
<9BD1> <8F49>
<9C56> <8FA6>
<9C9C> <8FC4>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9CFB> <8FEB>
<9D01> <8FED>
<9D09> <8FF0>
<9D2E> <8FFD>
<9D37> <9000>
<9D49> <9006>
<9D5E> <900F>
<9D61> <9010>
<9D6B> <9014>
<9D7A> <9019>
<9D7D> <901A>
<9D8C> <901F>
<9D90> <9020>
<9D9C> <9023>
<9DBC> <9031>
<9DC0> <9032>
<9DD9> <903C>
<9DEA> <9042>
<9DF7> <9047>
<9E01> <904B>
<9E07> <904D>
<9E0B> <904E>
<9E1B> <9053>
<9E1E> <9054>
<9E22> <9055>
<9E3B> <905E>
<9E3F> <9060>
<9E59> <9069>
<9E83> <9078>
<9E8A> <907A>
<9E9A> <907F>
<9EA9> <9084>
<9EB9> <908A>
<9EE4> <90A3>
<9F49> <90E8>
<9F6B> <90FD>
<9FCC> <9130>
<A00C> <914D>
<A0A1> <9192>
<A128> <91C7>
<A12E> <91CB>
<A130> <91CD>
<A132> <91CF>
<A141> <91DD>
<A2B2> <92D2>
<A307> <9304>
<A34A> <932B>
<A350> <932F>
<A3C8> <9375>
<A462> <93C8>
<A565> <9451>
<A6BC> <9577>
<A6C8> <9580>
<A6D2> <9589>
<A6D4> <958B>
<A6E1> <9593>
<A75D> <95DC>
<A767> <95E1>
<A7DB> <9644>
<A7E7> <964D>
<A7EC> <9650>
<A807> <9662>
<A808> <9663>
<A809> <9664>
<A823> <9673>
<A82C> <9677>
<A857> <968E>
endbfchar
50 beginbfchar
<A86D> <969B>
<A884> <96A8>
<A897> <96B1>
<A8AD> <96BB>
<A8C3> <96C6>
<A8E3> <96D6>
<A8EB> <96D9>
<A8F3> <96DC>
<A901> <96E2>
<A903> <96E3>
<A929> <96F6>
<A941> <9700>
<AA26> <975E>
<AA2C> <9760>
<AA33> <9762>
<AB4C> <97FF>
<AB50> <9801>
<AB56> <9805>
<AB57> <9806>
<AB59> <9808>
<AB63> <9810>
<AB71> <9818>
<AB93> <982D>
<ABC5> <984C>
<ABD6> <9858>
<ABDB> <985B>
<ABE2> <985E>
<ABF4> <9867>
<AC01> <986F>
<AD3F> <9918>
<AE42> <9996>
<AE74> <99AC>
<AF95> <9A57>
<AFA6> <9A5F>
<B07C> <9AD4>
<B089> <9AD8>
<B72E> <9EBC>
<B75A> <9ECE>
<B77A> <9EDE>
<B868> <9F4A>
<E5A7> <6B04>
<E666> <FF08>
<E667> <FF09>
<E678> <FF1A>
<F3A9> <6DFB>
<F402> <77E9>
<F414> <7A0B>
<F46D> <8017>
<F512> <8D77>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{674E}{5121}{1000}\GC{675F}{5135}{1000}\GC{6771}{514C}{1000}\GC{6784}{516D}{1000}\GC{6790}{517F}{1000}%
\GC{679C}{5191}{1000}\GC{67B6}{51B4}{1000}\GC{67D0}{51DC}{1000}\GC{6821}{5255}{1000}\GC{6838}{5279}{1000}%
\GC{6839}{527B}{1000}\GC{683C}{527E}{1000}\GC{6846}{528E}{1000}\GC{6848}{5293}{1000}\GC{689D}{5317}{1000}%
\GC{68C4}{535B}{1000}\GC{695A}{5465}{1000}\GC{6975}{549E}{1000}\GC{6982}{54B5}{1000}\GC{69CB}{553E}{1000}%
\GC{6A19}{55CC}{1000}\GC{6A21}{55DE}{1000}\GC{6A23}{55E0}{1000}\GC{6A38}{5602}{1000}\GC{6A62}{5652}{1000}%
\GC{6A6B}{5663}{1000}\GC{6AA2}{56C1}{1000}\GC{6B04}{E5A7}{1000}\GC{6B0A}{5784}{1000}\GC{6B21}{57B1}{1000}%
\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}\GC{6B67}{5833}{1000}%
\GC{6B77}{584F}{1000}\GC{6B78}{5850}{1000}\GC{6B7B}{5856}{1000}\GC{6B8A}{5869}{1000}\GC{6B98}{587E}{1000}%
\GC{6BB5}{58AB}{1000}\GC{6BCD}{58E0}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}\GC{6BEB}{5916}{1000}%
\GC{6C42}{599E}{1000}\GC{6C7A}{59F3}{1000}\GC{6C92}{5A18}{1000}\GC{6CBF}{5A59}{1000}\GC{6CC1}{5A5B}{1000}%
\GC{6CD5}{5A77}{1000}\GC{6CDB}{5A81}{1000}\GC{6CE8}{5A97}{1000}\GC{6D1E}{5ADD}{1000}\GC{6D3E}{5B0C}{1000}%
\GC{6D41}{5B12}{1000}\GC{6D88}{5B6F}{1000}\GC{6D89}{5B71}{1000}\GC{6DB5}{5BB3}{1000}\GC{6DF1}{5C24}{1000}%
\GC{6DF7}{5C31}{1000}\GC{6DFB}{F3A9}{1000}\GC{6E05}{5C46}{1000}\GC{6E1B}{5C61}{1000}\GC{6E21}{5C6E}{1000}%
\GC{6E2C}{5C80}{1000}\GC{6E90}{5D22}{1000}\GC{6E96}{5D2B}{1000}\GC{6EAF}{5D56}{1000}\GC{6EFF}{5DEF}{1000}%
\GC{6F0F}{5E0C}{1000}\GC{6F14}{5E17}{1000}\GC{6F54}{5E85}{1000}\GC{70BA}{6125}{1000}\GC{70C8}{613C}{1000}%
\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}\GC{7167}{6276}{1000}\GC{719F}{62EB}{1000}\GC{722D}{6425}{1000}%
\GC{723E}{643E}{1000}\GC{7248}{6453}{1000}\GC{7269}{6496}{1000}\GC{7279}{64AC}{1000}\GC{72C0}{6517}{1000}%
\GC{72F9}{6568}{1000}\GC{731C}{65A0}{1000}\GC{734E}{65FB}{1000}\GC{7368}{6628}{1000}\GC{7372}{6638}{1000}%
\GC{737B}{664D}{1000}\GC{7387}{6665}{1000}\GC{73ED}{66EE}{1000}\GC{73FE}{6705}{1000}\GC{7406}{6712}{1000}%
\GC{7463}{67B1}{1000}\GC{74B0}{6840}{1000}\GC{751A}{692C}{1000}\GC{751F}{6933}{1000}\GC{7522}{6937}{1000}%
\GC{7528}{693F}{1000}\GC{7531}{694E}{1000}\GC{754C}{6975}{1000}\GC{7559}{6987}{1000}\GC{7562}{6998}{1000}%
\GC{7565}{699D}{1000}\GC{756A}{69A4}{1000}\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}%
\GC{758F}{69D9}{1000}\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}\GC{7684}{6BBC}{1000}%
\GC{76E1}{6C4A}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{76FE}{6C7E}{1000}%
\GC{7701}{6C83}{1000}\GC{770B}{6C91}{1000}\GC{771F}{6CAB}{1000}\GC{773E}{6CD9}{1000}\GC{77AD}{6D8A}{1000}%
\GC{77DB}{6DDD}{1000}\GC{77E5}{6DF1}{1000}\GC{77E9}{F402}{1000}\GC{77ED}{6DFD}{1000}\GC{7814}{6E3C}{1000}%
\GC{7840}{6E79}{1000}\GC{78BA}{6F2B}{1000}\GC{78BC}{6F2E}{1000}\GC{790E}{6FC0}{1000}\GC{793A}{700F}{1000}%
\GC{79D1}{712F}{1000}\GC{79E9}{7156}{1000}\GC{79FB}{7171}{1000}\GC{7A0B}{F414}{1000}\GC{7A0D}{7191}{1000}%
\GC{7A2E}{71CB}{1000}\GC{7A31}{71D3}{1000}\GC{7A3F}{71EF}{1000}\GC{7A4D}{720A}{1000}\GC{7A76}{7256}{1000}%
\GC{7A7A}{7260}{1000}\GC{7A81}{7273}{1000}\GC{7AAE}{72DE}{1000}\GC{7ACB}{7331}{1000}\GC{7ADF}{7356}{1000}%
\GC{7AE0}{7358}{1000}\GC{7AEF}{737A}{1000}\GC{7B14}{73C0}{1000}\GC{7B26}{73E0}{1000}\GC{7B2C}{73EF}{1000}%
\GC{7B49}{7424}{1000}\GC{7B54}{743F}{1000}\GC{7B87}{749F}{1000}\GC{7B97}{74C6}{1000}\GC{7BA1}{74DD}{1000}%
\GC{7BC0}{7515}{1000}\GC{7BC4}{751B}{1000}\GC{7BC7}{7523}{1000}\GC{7C07}{75B4}{1000}\GC{7C21}{75EC}{1000}%
\GC{7C73}{76A5}{1000}\GC{7CB9}{7730}{1000}\GC{7CBE}{773E}{1000}\GC{7CFB}{77CC}{1000}\GC{7D00}{77D3}{1000}%
\GC{7D04}{77DB}{1000}\GC{7D0D}{77F0}{1000}\GC{7D14}{77FE}{1000}\GC{7D1A}{780D}{1000}\GC{7D20}{781B}{1000}%
\GC{7D30}{7837}{1000}\GC{7D42}{7859}{1000}\GC{7D44}{785D}{1000}\GC{7D50}{7875}{1000}\GC{7D55}{787E}{1000}%
\GC{7D61}{7898}{1000}\GC{7D66}{78A1}{1000}\GC{7D71}{78B5}{1000}\GC{7D93}{78F9}{1000}\GC{7D9C}{790D}{1000}%
\GC{7DAD}{7933}{1000}\GC{7DB1}{793C}{1000}\GC{7DCA}{7973}{1000}\GC{7DDA}{7995}{1000}\GC{7DE3}{79A8}{1000}%
\GC{7DE8}{79B3}{1000}\GC{7E2E}{7A48}{1000}\GC{7E3D}{7A6A}{1000}\GC{7E41}{7A72}{1000}\GC{7E5E}{7AB3}{1000}%
\GC{7E6B}{7ACF}{1000}\GC{7E7C}{7AF2}{1000}\GC{7E8C}{7B15}{1000}\GC{7EBF}{7B64}{1000}\GC{7F3A}{7BE7}{1000}%
\GC{7F6E}{7C47}{1000}\GC{7F72}{7C4E}{1000}\GC{7F8E}{7C82}{1000}\GC{7FA4}{7CA6}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FFB}{7D6C}{1000}\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8017}{F46D}{1000}%
\GC{805A}{7E29}{1000}\GC{806F}{7E53}{1000}\GC{8072}{7E5D}{1000}\GC{80AF}{7ED9}{1000}\GC{80CC}{7F11}{1000}%
\GC{80FD}{7F7B}{1000}\GC{8173}{8070}{1000}\GC{81D8}{8156}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}%
\GC{81F4}{8192}{1000}\GC{8207}{81B5}{1000}\GC{8208}{81B6}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}%
\GC{822C}{8206}{1000}\GC{826F}{82AF}{1000}\GC{8272}{82B3}{1000}\GC{8292}{82ED}{1000}\GC{82B1}{8336}{1000}%
\GC{82E5}{83A1}{1000}\GC{8328}{8430}{1000}\GC{840A}{860E}{1000}\GC{842C}{864E}{1000}\GC{843D}{867B}{1000}%
\GC{8457}{86B5}{1000}\GC{84CB}{87D1}{1000}\GC{85A9}{89F7}{1000}\GC{85C9}{8A45}{1000}\GC{860A}{8AE7}{1000}%
\GC{8655}{8B9C}{1000}\GC{865B}{8BA5}{1000}\GC{865F}{8BB0}{1000}\GC{878D}{8D95}{1000}\GC{884C}{8F04}{1000}%
\GC{8853}{8F0F}{1000}\GC{885D}{8F1D}{1000}\GC{8868}{8F2E}{1000}\GC{88AB}{8FB2}{1000}\GC{88C2}{8FDE}{1000}%
\GC{88DC}{9019}{1000}\GC{88E1}{9025}{1000}\GC{8907}{9076}{1000}\GC{8972}{917A}{1000}\GC{897F}{919B}{1000}%
\GC{8981}{919F}{1000}\GC{8986}{91A8}{1000}\GC{898B}{91B2}{1000}\GC{898F}{91B6}{1000}\GC{8996}{91C2}{1000}%
\GC{89AA}{91E5}{1000}\GC{89BD}{9202}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}\GC{89E3}{9242}{1000}%
\GC{89F8}{926D}{1000}\GC{8A00}{9280}{1000}\GC{8A08}{928F}{1000}\GC{8A0A}{9293}{1000}\GC{8A0E}{929A}{1000}%
\GC{8A17}{92AF}{1000}\GC{8A18}{92B1}{1000}\GC{8A2D}{92DE}{1000}\GC{8A31}{92E5}{1000}\GC{8A34}{92EB}{1000}%
\GC{8A3B}{92FA}{1000}\GC{8A55}{9334}{1000}\GC{8A5E}{9346}{1000}\GC{8A62}{934D}{1000}\GC{8A66}{9356}{1000}%
\GC{8A71}{936E}{1000}\GC{8A72}{9370}{1000}\GC{8A73}{9372}{1000}\GC{8A8C}{93A4}{1000}\GC{8A8D}{93A7}{1000}%
\GC{8A98}{93BE}{1000}\GC{8A9E}{93CA}{1000}\GC{8AA0}{93CE}{1000}\GC{8AA4}{93D7}{1000}\GC{8AAA}{93E6}{1000}%
\GC{8ABF}{9412}{1000}\GC{8AC7}{9423}{1000}\GC{8ACB}{942E}{1000}\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}%
\GC{8AFE}{94A4}{1000}\GC{8B02}{94B1}{1000}\GC{8B1B}{94F2}{1000}\GC{8B1D}{94F7}{1000}\GC{8B49}{955E}{1000}%
\GC{8B58}{9585}{1000}\GC{8B6F}{95BA}{1000}\GC{8B70}{95BC}{1000}\GC{8B80}{95E2}{1000}\GC{8B8A}{95FA}{1000}%
\GC{8B93}{960F}{1000}\GC{8BB0}{963C}{1000}\GC{8C4E}{96F0}{1000}\GC{8C61}{9713}{1000}\GC{8CA0}{977A}{1000}%
\GC{8CA2}{977C}{1000}\GC{8CAB}{978D}{1000}\GC{8CC0}{97A9}{1000}\GC{8CC7}{97B6}{1000}\GC{8CE6}{97E5}{1000}%
\GC{8CEA}{97EC}{1000}\GC{8CF4}{97FA}{1000}\GC{8D70}{98A5}{1000}\GC{8D77}{F512}{1000}\GC{8D85}{98C3}{1000}%
\GC{8D8A}{98CA}{1000}\GC{8DA3}{98FA}{1000}\GC{8DB3}{991D}{1000}\GC{8DDF}{995B}{1000}\GC{8DE1}{995E}{1000}%
\GC{8DEF}{9972}{1000}\GC{8E64}{9A38}{1000}\GC{8EAB}{9AC3}{1000}\GC{8EDB}{9B17}{1000}\GC{8EF8}{9B43}{1000}%
\GC{8F03}{9B4F}{1000}\GC{8F09}{9B57}{1000}\GC{8F14}{9B67}{1000}\GC{8F15}{9B68}{1000}\GC{8F49}{9BD1}{1000}%
\GC{8FA6}{9C56}{1000}\GC{8FC4}{9C9C}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FD4}{9CC7}{1000}\GC{8FEB}{9CFB}{1000}%
\GC{8FED}{9D01}{1000}\GC{8FF0}{9D09}{1000}\GC{8FFD}{9D2E}{1000}\GC{9000}{9D37}{1000}\GC{9006}{9D49}{1000}%
\GC{900F}{9D5E}{1000}\GC{9010}{9D61}{1000}\GC{9014}{9D6B}{1000}\GC{9019}{9D7A}{1000}\GC{901A}{9D7D}{1000}%
\GC{901F}{9D8C}{1000}\GC{9020}{9D90}{1000}\GC{9023}{9D9C}{1000}\GC{9031}{9DBC}{1000}\GC{9032}{9DC0}{1000}%
\GC{903C}{9DD9}{1000}\GC{9042}{9DEA}{1000}\GC{9047}{9DF7}{1000}\GC{904B}{9E01}{1000}\GC{904D}{9E07}{1000}%
\GC{904E}{9E0B}{1000}\GC{9053}{9E1B}{1000}\GC{9054}{9E1E}{1000}\GC{9055}{9E22}{1000}\GC{905E}{9E3B}{1000}%
\GC{9060}{9E3F}{1000}\GC{9069}{9E59}{1000}\GC{9078}{9E83}{1000}\GC{907A}{9E8A}{1000}\GC{907F}{9E9A}{1000}%
\GC{9084}{9EA9}{1000}\GC{908A}{9EB9}{1000}\GC{90A3}{9EE4}{1000}\GC{90E8}{9F49}{1000}\GC{90FD}{9F6B}{1000}%
\GC{9130}{9FCC}{1000}\GC{914D}{A00C}{1000}\GC{9192}{A0A1}{1000}\GC{91C7}{A128}{1000}\GC{91CB}{A12E}{1000}%
\GC{91CD}{A130}{1000}\GC{91CF}{A132}{1000}\GC{91DD}{A141}{1000}\GC{92D2}{A2B2}{1000}\GC{9304}{A307}{1000}%
\GC{932B}{A34A}{1000}\GC{932F}{A350}{1000}\GC{9375}{A3C8}{1000}\GC{93C8}{A462}{1000}\GC{9451}{A565}{1000}%
\GC{9577}{A6BC}{1000}\GC{9580}{A6C8}{1000}\GC{9589}{A6D2}{1000}\GC{958B}{A6D4}{1000}\GC{9593}{A6E1}{1000}%
\GC{95DC}{A75D}{1000}\GC{95E1}{A767}{1000}\GC{9644}{A7DB}{1000}\GC{964D}{A7E7}{1000}\GC{9650}{A7EC}{1000}%
\GC{9662}{A807}{1000}\GC{9663}{A808}{1000}\GC{9664}{A809}{1000}\GC{9673}{A823}{1000}\GC{9677}{A82C}{1000}%
\GC{968E}{A857}{1000}\GC{969B}{A86D}{1000}\GC{96A8}{A884}{1000}\GC{96B1}{A897}{1000}\GC{96BB}{A8AD}{1000}%
\GC{96C6}{A8C3}{1000}\GC{96D6}{A8E3}{1000}\GC{96D9}{A8EB}{1000}\GC{96DC}{A8F3}{1000}\GC{96E2}{A901}{1000}%
\GC{96E3}{A903}{1000}\GC{96F6}{A929}{1000}\GC{9700}{A941}{1000}\GC{975E}{AA26}{1000}\GC{9760}{AA2C}{1000}%
\GC{9762}{AA33}{1000}\GC{97FF}{AB4C}{1000}\GC{9801}{AB50}{1000}\GC{9805}{AB56}{1000}\GC{9806}{AB57}{1000}%
\GC{9808}{AB59}{1000}\GC{9810}{AB63}{1000}\GC{9818}{AB71}{1000}\GC{982D}{AB93}{1000}\GC{984C}{ABC5}{1000}%
\GC{9858}{ABD6}{1000}\GC{985B}{ABDB}{1000}\GC{985E}{ABE2}{1000}\GC{9867}{ABF4}{1000}\GC{986F}{AC01}{1000}%
\GC{9918}{AD3F}{1000}\GC{9996}{AE42}{1000}\GC{99AC}{AE74}{1000}\GC{9A57}{AF95}{1000}\GC{9A5F}{AFA6}{1000}%
\GC{9AD4}{B07C}{1000}\GC{9AD8}{B089}{1000}\GC{9EBC}{B72E}{1000}\GC{9ECE}{B75A}{1000}\GC{9EDE}{B77A}{1000}%
\GC{9F4A}{B868}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}%
\GlyphSourceBegin{TC}{2}{OIDEFV+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{78DA636460616260646414F7CB2FC90F4E2DCA4C73F6F22E4ED60D4A4D2FCD492C024999FF90FE21D3CD23F74396F1871CD30F79E61F122C1B7EF3FC0AFFC5C22AA7C560CF232FCBC0F0FF3F8FD2F723FCDFCFF2A8FE78C8A3F2FDB220033B23231B5F724DEF9A538E29F949A99E29A97925992595CEF905954599E919250A460686E6BA460646260A60050A1A1925250556FAFAE5E5E57A892011BDE4FC5C7D4D3D0590DB14328B1512154A8A12535273138BB215F2D314DCF3F3D37352153CF392F5C02AC0CE5700BA5F21D85901EA010C09ECFED475C9CC4B4F4A2C29C621ED9E9A07144C6660607856F9ACF6D9CC67B3191819408015187A0CCE0CD50CB719DE313228BCFFCD23FA73CBAF9ABF5BD87EA8FC8917FD7DE9872EEB4F01B6DF9BFE84897E0771FE1E63FF6B9004667FBFF407C837F8F95E14C4FA0DE2F1FDE8F8315F34356FC5860D2B566C5CBF322F2D2D372F5D7ECE9F10D1B419D1B3F749AD5AB87CCB8E65A9114E593A6A7172354BAE6E5878A26FB324DF8FA87AD1550B172F5F5EBA2827A7B4243F7F61F12AF9AAEF39A2ABD9269CEF3B346FDED3A392AF4F6E387C55EAB5FB95DF26BFA54CFDF51AE4AA26CF6E9923BD62DEE4EF5C2BE567AE59D2BF41FAC3D11813AF924C3B7F797BBFFCBC68A99CBEBC0969727C3F637FDE17FD67F4BD6FDDEF8C9F6FBE67AC63E7DB6021FABDEF97D1EFBE8CEF197FDFFCCE60E363606264E414FCA1C0A336E1C777A11F8A3C6A7D3FFE08FDAA11F926FAEBB928004B75039D}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
4 beginbfchar
<E679> <FF1B>
<E67D> <FF1F>
<E699> <FF3B>
<E69B> <FF3D>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}\GC{FF3B}{E699}{1000}\GC{FF3D}{E69B}{1000}%

\GlyphSourceBegin{TCB}{0}{JDKZOS+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0587> <300C>
<0588> <300D>
<2527> <4E00>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<255D> <4E26>
<2565> <4E2D>
<258E> <4E4B>
<25A0> <4E58>
<25A9> <4E5F>
<25E5> <4E8C>
<25EE> <4E92>
<25F0> <4E94>
<2606> <4EA1>
<260B> <4EA4>
<2633> <4EBA>
<2657> <4ED6>
<2668> <4EE3>
<266C> <4EE5>
<2687> <4EF6>
<268D> <4EFB>
<26D7> <4F34>
<2704> <4F55>
<270E> <4F5C>
<2755> <4F8B>
<2771> <4F9D>
<27AE> <4FC2>
<281E> <500B>
<2822> <500D>
<291D> <5099>
<29D7> <50F9>
<2A5D> <5143>
<2A61> <5145>
<2A99> <5169>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2B78> <51FA>
<2B7D> <51FD>
<2B8D> <5206>
<2B92> <520A>
<2BA2> <5217>
<2BAA> <521D>
<2BB4> <5224>
<2BB5> <5225>
<2BC5> <5230>
<2BD6> <523B>
<2BE6> <5247>
<2C1D> <5269>
<2C4D> <5283>
<2C7D> <52A0>
<2D32> <5316>
<2D94> <5348>
<2DD5> <5377>
<2E3D> <53BB>
<2E4A> <53C3>
<2E89> <53EF>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EB1> <5411>
<2F0F> <544A>
<2F57> <547D>
<2F6A> <548C>
<3053> <552F>
<308C> <554F>
<3129> <55AE>
<3342> <56DB>
<334A> <56E0>
<33BC> <5728>
<33C6> <5730>
<3447> <578B>
<3491> <57C3>
<34BB> <57DF>
<34EB> <57FA>
<352A> <5821>
<3549> <5831>
<36D3> <591A>
<36E6> <5927>
<3712> <5947>
<3BEC> <5B50>
<3BF7> <5B58>
<3C08> <5B64>
<3C2B> <5B78>
<3C56> <5B8C>
<3C73> <5B9A>
<3CAB> <5BB6>
<3D48> <5C04>
<3D4F> <5C07>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D7D> <5C24>
<3DD0> <5C55>
<411B> <5DE5>
<4127> <5DEE>
<412D> <5DF2>
<4190> <5E36>
endbfchar
100 beginbfchar
<41EE> <5E73>
<41EF> <5E74>
<4203> <5E7E>
<4248> <5EA6>
<424A> <5EA7>
<42CD> <5EE3>
<4324> <5F0F>
<432F> <5F15>
<4373> <5F35>
<43CD> <5F62>
<442D> <5F9E>
<444D> <5FAE>
<4458> <5FB5>
<44BF> <5FF5>
<4509> <6027>
<4533> <6046>
<4607> <60C5>
<464B> <60F3>
<4680> <610F>
<4727> <6167>
<47E4> <61C9>
<4869> <6210>
<4870> <6216>
<4897> <6230>
<48B4> <6240>
<492E> <628A>
<496E> <62BD>
<49DD> <6309>
<4AAE> <6392>
<4AD6> <63A8>
<4B13> <63D0>
<4C06> <6458>
<4CF7> <64DA>
<4D2F> <64F4>
<4DFA> <6563>
<4E11> <6574>
<4E1B> <6578>
<4E35> <6587>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4EB5> <65CF>
<4EE3> <65E5>
<4F20> <660E>
<4F3A> <661F>
<4F3C> <6620>
<4F52> <662F>
<4F6C> <6642>
<4FBC> <667A>
<5089> <66F4>
<509A> <66FE>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50DA> <671F>
<50F3> <672C>
<5191> <679C>
<5317> <689D>
<549E> <6975>
<54B5> <6982>
<553E> <69CB>
<55CC> <6A19>
<55DE> <6A21>
<57B1> <6B21>
<582D> <6B63>
<5850> <6B78>
<5869> <6B8A>
<58AB> <6BB5>
<58F1> <6BD4>
<5A77> <6CD5>
<5B6F> <6D88>
<5C6E> <6E21>
<5D2B> <6E96>
<6125> <70BA>
<61E5> <7121>
<620F> <7136>
<6425> <722D>
<643E> <723E>
<64AC> <7279>
<664D> <737B>
<6712> <7406>
<6840> <74B0>
<6933> <751F>
<693F> <7528>
<694E> <7531>
<69A5> <756B>
<69AE> <7570>
<6BBC> <7684>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6CAB> <771F>
<6DF1> <77E5>
<6DFD> <77ED>
<6E3C> <7814>
<6FC0> <790E>
<700F> <793A>
<712F> <79D1>
<7156> <79E9>
endbfchar
100 beginbfchar
<71CB> <7A2E>
<720A> <7A4D>
<7256> <7A76>
<72DE> <7AAE>
<7331> <7ACB>
<7358> <7AE0>
<73E0> <7B26>
<73EF> <7B2C>
<7424> <7B49>
<74C6> <7B97>
<7515> <7BC0>
<751B> <7BC4>
<7523> <7BC7>
<75EC> <7C21>
<76A5> <7C73>
<77CC> <7CFB>
<77DB> <7D04>
<77F0> <7D0D>
<780D> <7D1A>
<781B> <7D20>
<785D> <7D44>
<7875> <7D50>
<787E> <7D55>
<78A1> <7D66>
<78B5> <7D71>
<7933> <7DAD>
<7995> <7DDA>
<7A48> <7E2E>
<7ACF> <7E6B>
<7AF2> <7E7C>
<7B15> <7E8C>
<7CA6> <7FA4>
<7CAF> <7FA9>
<7D6C> <7FFB>
<7E53> <806F>
<817F> <81EA>
<818F> <81F3>
<81B5> <8207>
<8206> <822C>
<8430> <8328>
<89F7> <85A9>
<8BB0> <865F>
<8F04> <884C>
<8F0F> <8853>
<8F2E> <8868>
<9019> <88DC>
<91B2> <898B>
<91B6> <898F>
<9242> <89E3>
<9280> <8A00>
<9293> <8A0A>
<92B1> <8A18>
<92FA> <8A3B>
<93E6> <8AAA>
<9448> <8AD6>
<9496> <8AF8>
<94A4> <8AFE>
<955E> <8B49>
<9585> <8B58>
<95BA> <8B6F>
<95BC> <8B70>
<95FA> <8B8A>
<9713> <8C61>
<97EC> <8CEA>
<97FA> <8CF4>
<98C3> <8D85>
<98CA> <8D8A>
<995E> <8DE1>
<9B17> <8EDB>
<9B4F> <8F03>
<9D09> <8FF0>
<9D49> <9006>
<9D7A> <9019>
<9D7D> <901A>
<9D90> <9020>
<9E0B> <904E>
<9E1E> <9054>
<9F49> <90E8>
<A132> <91CF>
<A307> <9304>
<A6D4> <958B>
<A6E1> <9593>
<A75D> <95DC>
<A7DB> <9644>
<A7EC> <9650>
<A808> <9663>
<A809> <9664>
<A857> <968E>
<A8C3> <96C6>
<A929> <96F6>
<AB50> <9801>
<AB56> <9805>
<AB63> <9810>
<AB71> <9818>
<ABC5> <984C>
<ABE2> <985E>
<AC01> <986F>
<AD3F> <9918>
<B07C> <9AD4>
<B77A> <9EDE>
endbfchar
12 beginbfchar
<E666> <FF08>
<E667> <FF09>
<E678> <FF1A>
<E679> <FF1B>
<F243> <5168>
<F246> <5177>
<F273> <53CA>
<F402> <77E9>
<F414> <7A0B>
<F64C> <3001>
<F64D> <3002>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}\GC{4E00}{2527}{1000}%
\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E26}{255D}{1000}%
\GC{4E2D}{2565}{1000}\GC{4E4B}{258E}{1000}\GC{4E58}{25A0}{1000}\GC{4E5F}{25A9}{1000}\GC{4E8C}{25E5}{1000}%
\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EA1}{2606}{1000}\GC{4EA4}{260B}{1000}\GC{4EBA}{2633}{1000}%
\GC{4ED6}{2657}{1000}\GC{4EE3}{2668}{1000}\GC{4EE5}{266C}{1000}\GC{4EF6}{2687}{1000}\GC{4EFB}{268D}{1000}%
\GC{4F34}{26D7}{1000}\GC{4F55}{2704}{1000}\GC{4F5C}{270E}{1000}\GC{4F8B}{2755}{1000}\GC{4F9D}{2771}{1000}%
\GC{4FC2}{27AE}{1000}\GC{500B}{281E}{1000}\GC{500D}{2822}{1000}\GC{5099}{291D}{1000}\GC{50F9}{29D7}{1000}%
\GC{5143}{2A5D}{1000}\GC{5145}{2A61}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}\GC{516C}{2AA3}{1000}%
\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{51FA}{2B78}{1000}%
\GC{51FD}{2B7D}{1000}\GC{5206}{2B8D}{1000}\GC{520A}{2B92}{1000}\GC{5217}{2BA2}{1000}\GC{521D}{2BAA}{1000}%
\GC{5224}{2BB4}{1000}\GC{5225}{2BB5}{1000}\GC{5230}{2BC5}{1000}\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}%
\GC{5269}{2C1D}{1000}\GC{5283}{2C4D}{1000}\GC{52A0}{2C7D}{1000}\GC{5316}{2D32}{1000}\GC{5348}{2D94}{1000}%
\GC{5377}{2DD5}{1000}\GC{53BB}{2E3D}{1000}\GC{53C3}{2E4A}{1000}\GC{53CA}{F273}{1000}\GC{53EF}{2E89}{1000}%
\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{5411}{2EB1}{1000}\GC{544A}{2F0F}{1000}%
\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{552F}{3053}{1000}\GC{554F}{308C}{1000}\GC{55AE}{3129}{1000}%
\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{5728}{33BC}{1000}\GC{5730}{33C6}{1000}\GC{578B}{3447}{1000}%
\GC{57C3}{3491}{1000}\GC{57DF}{34BB}{1000}\GC{57FA}{34EB}{1000}\GC{5821}{352A}{1000}\GC{5831}{3549}{1000}%
\GC{591A}{36D3}{1000}\GC{5927}{36E6}{1000}\GC{5947}{3712}{1000}\GC{5B50}{3BEC}{1000}\GC{5B58}{3BF7}{1000}%
\GC{5B64}{3C08}{1000}\GC{5B78}{3C2B}{1000}\GC{5B8C}{3C56}{1000}\GC{5B9A}{3C73}{1000}\GC{5BB6}{3CAB}{1000}%
\GC{5C04}{3D48}{1000}\GC{5C07}{3D4F}{1000}\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C24}{3D7D}{1000}%
\GC{5C55}{3DD0}{1000}\GC{5DE5}{411B}{1000}\GC{5DEE}{4127}{1000}\GC{5DF2}{412D}{1000}\GC{5E36}{4190}{1000}%
\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E7E}{4203}{1000}\GC{5EA6}{4248}{1000}\GC{5EA7}{424A}{1000}%
\GC{5EE3}{42CD}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F35}{4373}{1000}\GC{5F62}{43CD}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FAE}{444D}{1000}\GC{5FB5}{4458}{1000}\GC{5FF5}{44BF}{1000}\GC{6027}{4509}{1000}%
\GC{6046}{4533}{1000}\GC{60C5}{4607}{1000}\GC{60F3}{464B}{1000}\GC{610F}{4680}{1000}\GC{6167}{4727}{1000}%
\GC{61C9}{47E4}{1000}\GC{6210}{4869}{1000}\GC{6216}{4870}{1000}\GC{6230}{4897}{1000}\GC{6240}{48B4}{1000}%
\GC{628A}{492E}{1000}\GC{62BD}{496E}{1000}\GC{6309}{49DD}{1000}\GC{6392}{4AAE}{1000}\GC{63A8}{4AD6}{1000}%
\GC{63D0}{4B13}{1000}\GC{6458}{4C06}{1000}\GC{64DA}{4CF7}{1000}\GC{64F4}{4D2F}{1000}\GC{6563}{4DFA}{1000}%
\GC{6574}{4E11}{1000}\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}\GC{65B7}{4E84}{1000}\GC{65B9}{4E88}{1000}%
\GC{65BC}{4E8C}{1000}\GC{65CF}{4EB5}{1000}\GC{65E5}{4EE3}{1000}\GC{660E}{4F20}{1000}\GC{661F}{4F3A}{1000}%
\GC{6620}{4F3C}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}\GC{667A}{4FBC}{1000}\GC{66F4}{5089}{1000}%
\GC{66FE}{509A}{1000}\GC{6700}{50A1}{1000}\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}%
\GC{671F}{50DA}{1000}\GC{672C}{50F3}{1000}\GC{679C}{5191}{1000}\GC{689D}{5317}{1000}\GC{6975}{549E}{1000}%
\GC{6982}{54B5}{1000}\GC{69CB}{553E}{1000}\GC{6A19}{55CC}{1000}\GC{6A21}{55DE}{1000}\GC{6B21}{57B1}{1000}%
\GC{6B63}{582D}{1000}\GC{6B78}{5850}{1000}\GC{6B8A}{5869}{1000}\GC{6BB5}{58AB}{1000}\GC{6BD4}{58F1}{1000}%
\GC{6CD5}{5A77}{1000}\GC{6D88}{5B6F}{1000}\GC{6E21}{5C6E}{1000}\GC{6E96}{5D2B}{1000}\GC{70BA}{6125}{1000}%
\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}\GC{722D}{6425}{1000}\GC{723E}{643E}{1000}\GC{7279}{64AC}{1000}%
\GC{737B}{664D}{1000}\GC{7406}{6712}{1000}\GC{74B0}{6840}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}%
\GC{7531}{694E}{1000}\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}\GC{7684}{6BBC}{1000}\GC{76EE}{6C62}{1000}%
\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{771F}{6CAB}{1000}\GC{77E5}{6DF1}{1000}\GC{77E9}{F402}{1000}%
\GC{77ED}{6DFD}{1000}\GC{7814}{6E3C}{1000}\GC{790E}{6FC0}{1000}\GC{793A}{700F}{1000}\GC{79D1}{712F}{1000}%
\GC{79E9}{7156}{1000}\GC{7A0B}{F414}{1000}\GC{7A2E}{71CB}{1000}\GC{7A4D}{720A}{1000}\GC{7A76}{7256}{1000}%
\GC{7AAE}{72DE}{1000}\GC{7ACB}{7331}{1000}\GC{7AE0}{7358}{1000}\GC{7B26}{73E0}{1000}\GC{7B2C}{73EF}{1000}%
\GC{7B49}{7424}{1000}\GC{7B97}{74C6}{1000}\GC{7BC0}{7515}{1000}\GC{7BC4}{751B}{1000}\GC{7BC7}{7523}{1000}%
\GC{7C21}{75EC}{1000}\GC{7C73}{76A5}{1000}\GC{7CFB}{77CC}{1000}\GC{7D04}{77DB}{1000}\GC{7D0D}{77F0}{1000}%
\GC{7D1A}{780D}{1000}\GC{7D20}{781B}{1000}\GC{7D44}{785D}{1000}\GC{7D50}{7875}{1000}\GC{7D55}{787E}{1000}%
\GC{7D66}{78A1}{1000}\GC{7D71}{78B5}{1000}\GC{7DAD}{7933}{1000}\GC{7DDA}{7995}{1000}\GC{7E2E}{7A48}{1000}%
\GC{7E6B}{7ACF}{1000}\GC{7E7C}{7AF2}{1000}\GC{7E8C}{7B15}{1000}\GC{7FA4}{7CA6}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FFB}{7D6C}{1000}\GC{806F}{7E53}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818F}{1000}\GC{8207}{81B5}{1000}%
\GC{822C}{8206}{1000}\GC{8328}{8430}{1000}\GC{85A9}{89F7}{1000}\GC{865F}{8BB0}{1000}\GC{884C}{8F04}{1000}%
\GC{8853}{8F0F}{1000}\GC{8868}{8F2E}{1000}\GC{88DC}{9019}{1000}\GC{898B}{91B2}{1000}\GC{898F}{91B6}{1000}%
\GC{89E3}{9242}{1000}\GC{8A00}{9280}{1000}\GC{8A0A}{9293}{1000}\GC{8A18}{92B1}{1000}\GC{8A3B}{92FA}{1000}%
\GC{8AAA}{93E6}{1000}\GC{8AD6}{9448}{1000}\GC{8AF8}{9496}{1000}\GC{8AFE}{94A4}{1000}\GC{8B49}{955E}{1000}%
\GC{8B58}{9585}{1000}\GC{8B6F}{95BA}{1000}\GC{8B70}{95BC}{1000}\GC{8B8A}{95FA}{1000}\GC{8C61}{9713}{1000}%
\GC{8CEA}{97EC}{1000}\GC{8CF4}{97FA}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}\GC{8DE1}{995E}{1000}%
\GC{8EDB}{9B17}{1000}\GC{8F03}{9B4F}{1000}\GC{8FF0}{9D09}{1000}\GC{9006}{9D49}{1000}\GC{9019}{9D7A}{1000}%
\GC{901A}{9D7D}{1000}\GC{9020}{9D90}{1000}\GC{904E}{9E0B}{1000}\GC{9054}{9E1E}{1000}\GC{90E8}{9F49}{1000}%
\GC{91CF}{A132}{1000}\GC{9304}{A307}{1000}\GC{958B}{A6D4}{1000}\GC{9593}{A6E1}{1000}\GC{95DC}{A75D}{1000}%
\GC{9644}{A7DB}{1000}\GC{9650}{A7EC}{1000}\GC{9663}{A808}{1000}\GC{9664}{A809}{1000}\GC{968E}{A857}{1000}%
\GC{96C6}{A8C3}{1000}\GC{96F6}{A929}{1000}\GC{9801}{AB50}{1000}\GC{9805}{AB56}{1000}\GC{9810}{AB63}{1000}%
\GC{9818}{AB71}{1000}\GC{984C}{ABC5}{1000}\GC{985E}{ABE2}{1000}\GC{986F}{AC01}{1000}\GC{9918}{AD3F}{1000}%
\GC{9AD4}{B07C}{1000}\GC{9EDE}{B77A}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}\GC{FF0C}{F64F}{1000}%
\GC{FF1A}{E678}{1000}\GC{FF1B}{E679}{1000}%

\GlyphSourceBegin{TCI}{0}{KLLMEY+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0580> <300C>
<0581> <300D>
<2509> <4E00>
<250E> <4E03>
<2514> <4E09>
<2515> <4E0A>
<2516> <4E0B>
<2518> <4E0D>
<2526> <4E14>
<253E> <4E26>
<2548> <4E2D>
<255A> <4E3B>
<256F> <4E4B>
<2580> <4E58>
<2586> <4E5D>
<2589> <4E5F>
<25BD> <4E86>
<25C4> <4E8B>
<25C5> <4E8C>
<25CE> <4E92>
<25D1> <4E94>
<25DA> <4E9B>
<25E7> <4EA1>
<25EC> <4EA4>
<25F0> <4EA6>
<261C> <4EC0>
<262E> <4ECB>
<2631> <4ECD>
<263E> <4ED6>
<264F> <4EE3>
<2652> <4EE4>
<2653> <4EE5>
<266D> <4EF6>
<2674> <4EFB>
<26C2> <4F34>
<26CD> <4F3C>
<26D9> <4F46>
<26E4> <4F4D>
<26E7> <4F4E>
<26F0> <4F55>
<26FC> <4F5C>
<2721> <4F75>
<2733> <4F7F>
<273F> <4F86>
<2746> <4F8B>
<2764> <4F9D>
<2798> <4FBF>
<27A1> <4FC2>
<27CB> <4FDD>
<2815> <500B>
<2819> <500D>
<281F> <5011>
<283A> <501F>
<286C> <503C>
<287E> <5047>
<28A2> <505A>
<28D3> <5076>
<2915> <5099>
<2949> <50B3>
<296A> <50C5>
<297E> <50CF>
<29CE> <50F9>
<2A52> <5141>
<2A55> <5143>
<2A59> <5145>
<2A5D> <5148>
<2A8C> <5165>
<2A90> <5167>
<2A94> <5169>
<2A9B> <516B>
<2A9E> <516C>
<2AA6> <5171>
<2AAD> <5176>
<2ACB> <518D>
<2AF5> <51AA>
<2B54> <51E1>
<2B74> <51FA>
<2B79> <51FD>
<2B88> <5206>
<2B8A> <5207>
<2B9B> <5217>
<2BA4> <521D>
<2BAE> <5224>
<2BAF> <5225>
<2BBD> <5230>
<2BC6> <5236>
<2BCE> <523B>
<2BDE> <5247>
<2BE6> <524D>
<2C12> <5269>
<2C41> <5283>
<2C76> <52A0>
<2C82> <52A9>
<2D0E> <5305>
<2D2D> <5316>
<2D87> <5341>
<2DCA> <5373>
<2E0A> <539F>
<2E3C> <53BB>
<2E49> <53C3>
endbfchar
100 beginbfchar
<2E52> <53C8>
<2E57> <53CA>
<2E5A> <53CD>
<2E66> <53D6>
<2E80> <53E5>
<2E81> <53E6>
<2E86> <53EA>
<2E8E> <53EF>
<2EA8> <5404>
<2EAD> <5408>
<2EB1> <540C>
<2EB5> <540E>
<2EB8> <5411>
<2ED6> <5426>
<2EE2> <542B>
<2F14> <544A>
<2F5D> <547D>
<2F70> <548C>
<2FE6> <54E1>
<305B> <552F>
<308A> <5546>
<3096> <554F>
<3132> <55AE>
<3305> <56B4>
<334C> <56DB>
<3355> <56E0>
<337E> <56FA>
<33A0> <570D>
<33C7> <5728>
<33D1> <5730>
<33F1> <5747>
<3454> <578B>
<349F> <57C3>
<34CA> <57DF>
<34F9> <57FA>
<36DB> <5916>
<36E1> <591A>
<36ED> <5920>
<36FB> <5927>
<370A> <5931>
<3726> <5947>
<3792> <597D>
<379E> <5982>
<3850> <59CB>
<3BF9> <5B50>
<3C07> <5B58>
<3C1E> <5B64>
<3C5A> <5B83>
<3C6E> <5B8C>
<3C8B> <5B9A>
<3CCB> <5BB9>
<3D16> <5BDF>
<3D28> <5BE6>
<3D35> <5BEB>
<3D5F> <5C01>
<3D65> <5C04>
<3D6B> <5C07>
<3D74> <5C0D>
<3D77> <5C0E>
<3D78> <5C0F>
<3D7D> <5C11>
<3D97> <5C24>
<3DA9> <5C31>
<3DBE> <5C3E>
<3DE4> <5C55>
<3E0B> <5C6C>
<4110> <5DEE>
<4116> <5DF2>
<4178> <5E36>
<417B> <5E38>
<41D5> <5E72>
<41D6> <5E73>
<41ED> <5E7E>
<420C> <5E8F>
<4232> <5EA6>
<42B8> <5EE3>
<42E7> <5EFA>
<430B> <5F0F>
<4316> <5F15>
<4350> <5F31>
<4357> <5F35>
<435B> <5F37>
<439D> <5F59>
<43AC> <5F62>
<43C6> <5F71>
<43D8> <5F7C>
<43F1> <5F8B>
<43F4> <5F8C>
<4402> <5F97>
<440D> <5F9E>
<442E> <5FAE>
<4439> <5FB5>
<4452> <5FC5>
<449F> <5FF5>
<44EA> <6027>
<4515> <6046>
<455E> <6070>
<45F0> <60C5>
<4636> <60F3>
<466C> <610F>
endbfchar
100 beginbfchar
<46DE> <614B>
<47D5> <61C9>
<4857> <6210>
<4858> <6211>
<485D> <6216>
<487D> <622A>
<4887> <6230>
<48A6> <6240>
<48C9> <624D>
<4916> <627F>
<4927> <628A>
<4969> <62BD>
<49AE> <62EC>
<49D0> <6301>
<49D8> <6307>
<49DE> <6309>
<4AB6> <6392>
<4AE0> <63A8>
<4B20> <63D0>
<4B37> <63DB>
<4C15> <6458>
<4CE2> <64C7>
<4D06> <64DA>
<4D39> <64F4>
<4DC5> <6536>
<4DDE> <6548>
<4E07> <6563>
<4E1E> <6574>
<4E28> <6578>
<4E44> <6587>
<4E8E> <65B0>
<4E9D> <65B7>
<4EA1> <65B9>
<4EA5> <65BC>
<4EA9> <65BD>
<4ECE> <65CF>
<4EF6> <65E2>
<4F3A> <660E>
<4F56> <6620>
<4F6D> <662F>
<4F88> <6642>
<4FCB> <666E>
<50AA> <66F2>
<50AC> <66F4>
<50C1> <66FF>
<50CD> <6703>
<50D8> <6709>
<5115> <672B>
<5117> <672C>
<51AB> <6790>
<51BD> <679C>
<5208> <67D0>
<52AF> <6839>
<52B2> <683C>
<534A> <689D>
<54D7> <6975>
<54EF> <6982>
<5576> <69CB>
<5606> <6A19>
<5618> <6A21>
<561A> <6A23>
<57E1> <6B21>
<585B> <6B62>
<585C> <6B63>
<585E> <6B64>
<5860> <6B65>
<5863> <6B67>
<587D> <6B77>
<587E> <6B78>
<58A4> <6B8A>
<58C2> <6B98>
<5900> <6BB5>
<5934> <6BCD>
<5937> <6BCF>
<5944> <6BD4>
<59F3> <6C42>
<5A6F> <6C92>
<5ACF> <6CD5>
<5ADA> <6CDB>
<5AF1> <6CE8>
<5B6D> <6D3E>
<5B73> <6D41>
<5BD6> <6D88>
<5BD8> <6D89>
<5C9E> <6DF7>
<5CCE> <6E1B>
<5CDB> <6E21>
<5D97> <6E96>
<5E65> <6EFF>
<5E8C> <6F14>
<61A1> <70BA>
<625D> <7121>
<6287> <7136>
<62E8> <7167>
<6359> <719F>
<648F> <722D>
<6512> <7279>
<6607> <731C>
<6690> <7368>
<66B6> <737B>
endbfchar
100 beginbfchar
<676F> <73FE>
<677C> <7406>
<68AB> <74B0>
<699F> <751F>
<69A3> <7522>
<69AB> <7528>
<69BA> <7531>
<69E1> <754C>
<6A14> <756B>
<6A1F> <7570>
<6A27> <7576>
<6C2A> <767C>
<6C33> <7684>
<6CC1> <76E1>
<6CD8> <76EE>
<6CE2> <76F4>
<6CE8> <76F8>
<6CF4> <76FE>
<6D07> <770B>
<6D21> <771F>
<6E5F> <77DB>
<6E73> <77E5>
<6E7F> <77ED>
<6EBF> <7814>
<6FAD> <78BA>
<7045> <790E>
<7091> <793A>
<71D4> <79E9>
<71EF> <79FB>
<724A> <7A2E>
<7252> <7A31>
<7289> <7A4D>
<72D4> <7A76>
<72DE> <7A7A>
<735C> <7AAE>
<73AF> <7ACB>
<73F8> <7AEF>
<745F> <7B26>
<746E> <7B2C>
<74A2> <7B49>
<7541> <7B97>
<7592> <7BC0>
<7598> <7BC4>
<7630> <7C07>
<7669> <7C21>
<7727> <7C73>
<77B2> <7CB9>
<784E> <7CFB>
<785D> <7D04>
<7871> <7D0D>
<787F> <7D14>
<788E> <7D1A>
<789C> <7D20>
<78DA> <7D42>
<78DE> <7D44>
<78F6> <7D50>
<78FF> <7D55>
<7919> <7D61>
<7922> <7D66>
<7936> <7D71>
<797A> <7D93>
<79B5> <7DAD>
<79F5> <7DCA>
<7A18> <7DDA>
<7ACB> <7E2E>
<7AED> <7E3D>
<7B54> <7E6B>
<7B9B> <7E8C>
<7C6D> <7F3A>
<7CCC> <7F6E>
<7D08> <7F8E>
<7D2E> <7FA4>
<7D36> <7FA9>
<7E13> <8003>
<7E16> <8005>
<7E21> <800C>
<7EE4> <806F>
<8008> <80FD>
<8205> <81EA>
<8218> <81F3>
<821B> <81F4>
<8243> <8207>
<8299> <822C>
<8342> <826F>
<8435> <82E5>
<8AB2> <85C9>
<8B53> <860A>
<8C0A> <8655>
<8C1D> <865F>
<8F66> <884C>
<8F71> <8853>
<8F91> <8868>
<9008> <88AB>
<9032> <88C2>
<9069> <88DC>
<9075> <88E1>
<90C0> <8907>
<91AF> <8972>
<91D2> <8981>
<91E4> <898B>
endbfchar
50 beginbfchar
<91E8> <898F>
<922E> <89BD>
<926E> <89E3>
<92A8> <8A00>
<92B7> <8A08>
<92D8> <8A18>
<9304> <8A2D>
<930A> <8A31>
<9310> <8A34>
<931D> <8A3B>
<9388> <8A71>
<938A> <8A72>
<93D9> <8A98>
<9401> <8AAA>
<9438> <8AC7>
<945D> <8AD6>
<94B1> <8AFE>
<94BE> <8B02>
<955C> <8B49>
<95ED> <8B8A>
<9601> <8B93>
<9706> <8C61>
<9777> <8CA0>
<97ED> <8CEA>
<97FB> <8CF4>
<98C3> <8D85>
<98C9> <8D8A>
<9909> <8DB3>
<994A> <8DE1>
<9AB0> <8EAB>
<9AFC> <8EDB>
<9B34> <8F03>
<9BBA> <8F49>
<9CEF> <8FF0>
<9D2D> <9006>
<9D45> <9010>
<9D5E> <9019>
<9D61> <901A>
<9D73> <9020>
<9D7F> <9023>
<F294> <5168>
<F297> <5177>
<F31C> <5C0B>
<F3AF> <6700>
<F3FF> <6DFB>
<F459> <77E9>
<F46C> <7A0B>
<F56B> <8D77>
<F6A9> <3001>
<F6AA> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{F6A9}{1000}\GC{3002}{F6AA}{1000}\GC{300C}{0580}{1000}\GC{300D}{0581}{1000}\GC{4E00}{2509}{1000}%
\GC{4E03}{250E}{1000}\GC{4E09}{2514}{1000}\GC{4E0A}{2515}{1000}\GC{4E0B}{2516}{1000}\GC{4E0D}{2518}{1000}%
\GC{4E14}{2526}{1000}\GC{4E26}{253E}{1000}\GC{4E2D}{2548}{1000}\GC{4E3B}{255A}{1000}\GC{4E4B}{256F}{1000}%
\GC{4E58}{2580}{1000}\GC{4E5D}{2586}{1000}\GC{4E5F}{2589}{1000}\GC{4E86}{25BD}{1000}\GC{4E8B}{25C4}{1000}%
\GC{4E8C}{25C5}{1000}\GC{4E92}{25CE}{1000}\GC{4E94}{25D1}{1000}\GC{4E9B}{25DA}{1000}\GC{4EA1}{25E7}{1000}%
\GC{4EA4}{25EC}{1000}\GC{4EA6}{25F0}{1000}\GC{4EC0}{261C}{1000}\GC{4ECB}{262E}{1000}\GC{4ECD}{2631}{1000}%
\GC{4ED6}{263E}{1000}\GC{4EE3}{264F}{1000}\GC{4EE4}{2652}{1000}\GC{4EE5}{2653}{1000}\GC{4EF6}{266D}{1000}%
\GC{4EFB}{2674}{1000}\GC{4F34}{26C2}{1000}\GC{4F3C}{26CD}{1000}\GC{4F46}{26D9}{1000}\GC{4F4D}{26E4}{1000}%
\GC{4F4E}{26E7}{1000}\GC{4F55}{26F0}{1000}\GC{4F5C}{26FC}{1000}\GC{4F75}{2721}{1000}\GC{4F7F}{2733}{1000}%
\GC{4F86}{273F}{1000}\GC{4F8B}{2746}{1000}\GC{4F9D}{2764}{1000}\GC{4FBF}{2798}{1000}\GC{4FC2}{27A1}{1000}%
\GC{4FDD}{27CB}{1000}\GC{500B}{2815}{1000}\GC{500D}{2819}{1000}\GC{5011}{281F}{1000}\GC{501F}{283A}{1000}%
\GC{503C}{286C}{1000}\GC{5047}{287E}{1000}\GC{505A}{28A2}{1000}\GC{5076}{28D3}{1000}\GC{5099}{2915}{1000}%
\GC{50B3}{2949}{1000}\GC{50C5}{296A}{1000}\GC{50CF}{297E}{1000}\GC{50F9}{29CE}{1000}\GC{5141}{2A52}{1000}%
\GC{5143}{2A55}{1000}\GC{5145}{2A59}{1000}\GC{5148}{2A5D}{1000}\GC{5165}{2A8C}{1000}\GC{5167}{2A90}{1000}%
\GC{5168}{F294}{1000}\GC{5169}{2A94}{1000}\GC{516B}{2A9B}{1000}\GC{516C}{2A9E}{1000}\GC{5171}{2AA6}{1000}%
\GC{5176}{2AAD}{1000}\GC{5177}{F297}{1000}\GC{518D}{2ACB}{1000}\GC{51AA}{2AF5}{1000}\GC{51E1}{2B54}{1000}%
\GC{51FA}{2B74}{1000}\GC{51FD}{2B79}{1000}\GC{5206}{2B88}{1000}\GC{5207}{2B8A}{1000}\GC{5217}{2B9B}{1000}%
\GC{521D}{2BA4}{1000}\GC{5224}{2BAE}{1000}\GC{5225}{2BAF}{1000}\GC{5230}{2BBD}{1000}\GC{5236}{2BC6}{1000}%
\GC{523B}{2BCE}{1000}\GC{5247}{2BDE}{1000}\GC{524D}{2BE6}{1000}\GC{5269}{2C12}{1000}\GC{5283}{2C41}{1000}%
\GC{52A0}{2C76}{1000}\GC{52A9}{2C82}{1000}\GC{5305}{2D0E}{1000}\GC{5316}{2D2D}{1000}\GC{5341}{2D87}{1000}%
\GC{5373}{2DCA}{1000}\GC{539F}{2E0A}{1000}\GC{53BB}{2E3C}{1000}\GC{53C3}{2E49}{1000}\GC{53C8}{2E52}{1000}%
\GC{53CA}{2E57}{1000}\GC{53CD}{2E5A}{1000}\GC{53D6}{2E66}{1000}\GC{53E5}{2E80}{1000}\GC{53E6}{2E81}{1000}%
\GC{53EA}{2E86}{1000}\GC{53EF}{2E8E}{1000}\GC{5404}{2EA8}{1000}\GC{5408}{2EAD}{1000}\GC{540C}{2EB1}{1000}%
\GC{540E}{2EB5}{1000}\GC{5411}{2EB8}{1000}\GC{5426}{2ED6}{1000}\GC{542B}{2EE2}{1000}\GC{544A}{2F14}{1000}%
\GC{547D}{2F5D}{1000}\GC{548C}{2F70}{1000}\GC{54E1}{2FE6}{1000}\GC{552F}{305B}{1000}\GC{5546}{308A}{1000}%
\GC{554F}{3096}{1000}\GC{55AE}{3132}{1000}\GC{56B4}{3305}{1000}\GC{56DB}{334C}{1000}\GC{56E0}{3355}{1000}%
\GC{56FA}{337E}{1000}\GC{570D}{33A0}{1000}\GC{5728}{33C7}{1000}\GC{5730}{33D1}{1000}\GC{5747}{33F1}{1000}%
\GC{578B}{3454}{1000}\GC{57C3}{349F}{1000}\GC{57DF}{34CA}{1000}\GC{57FA}{34F9}{1000}\GC{5916}{36DB}{1000}%
\GC{591A}{36E1}{1000}\GC{5920}{36ED}{1000}\GC{5927}{36FB}{1000}\GC{5931}{370A}{1000}\GC{5947}{3726}{1000}%
\GC{597D}{3792}{1000}\GC{5982}{379E}{1000}\GC{59CB}{3850}{1000}\GC{5B50}{3BF9}{1000}\GC{5B58}{3C07}{1000}%
\GC{5B64}{3C1E}{1000}\GC{5B83}{3C5A}{1000}\GC{5B8C}{3C6E}{1000}\GC{5B9A}{3C8B}{1000}\GC{5BB9}{3CCB}{1000}%
\GC{5BDF}{3D16}{1000}\GC{5BE6}{3D28}{1000}\GC{5BEB}{3D35}{1000}\GC{5C01}{3D5F}{1000}\GC{5C04}{3D65}{1000}%
\GC{5C07}{3D6B}{1000}\GC{5C0B}{F31C}{1000}\GC{5C0D}{3D74}{1000}\GC{5C0E}{3D77}{1000}\GC{5C0F}{3D78}{1000}%
\GC{5C11}{3D7D}{1000}\GC{5C24}{3D97}{1000}\GC{5C31}{3DA9}{1000}\GC{5C3E}{3DBE}{1000}\GC{5C55}{3DE4}{1000}%
\GC{5C6C}{3E0B}{1000}\GC{5DEE}{4110}{1000}\GC{5DF2}{4116}{1000}\GC{5E36}{4178}{1000}\GC{5E38}{417B}{1000}%
\GC{5E72}{41D5}{1000}\GC{5E73}{41D6}{1000}\GC{5E7E}{41ED}{1000}\GC{5E8F}{420C}{1000}\GC{5EA6}{4232}{1000}%
\GC{5EE3}{42B8}{1000}\GC{5EFA}{42E7}{1000}\GC{5F0F}{430B}{1000}\GC{5F15}{4316}{1000}\GC{5F31}{4350}{1000}%
\GC{5F35}{4357}{1000}\GC{5F37}{435B}{1000}\GC{5F59}{439D}{1000}\GC{5F62}{43AC}{1000}\GC{5F71}{43C6}{1000}%
\GC{5F7C}{43D8}{1000}\GC{5F8B}{43F1}{1000}\GC{5F8C}{43F4}{1000}\GC{5F97}{4402}{1000}\GC{5F9E}{440D}{1000}%
\GC{5FAE}{442E}{1000}\GC{5FB5}{4439}{1000}\GC{5FC5}{4452}{1000}\GC{5FF5}{449F}{1000}\GC{6027}{44EA}{1000}%
\GC{6046}{4515}{1000}\GC{6070}{455E}{1000}\GC{60C5}{45F0}{1000}\GC{60F3}{4636}{1000}\GC{610F}{466C}{1000}%
\GC{614B}{46DE}{1000}\GC{61C9}{47D5}{1000}\GC{6210}{4857}{1000}\GC{6211}{4858}{1000}\GC{6216}{485D}{1000}%
\GC{622A}{487D}{1000}\GC{6230}{4887}{1000}\GC{6240}{48A6}{1000}\GC{624D}{48C9}{1000}\GC{627F}{4916}{1000}%
\GC{628A}{4927}{1000}\GC{62BD}{4969}{1000}\GC{62EC}{49AE}{1000}\GC{6301}{49D0}{1000}\GC{6307}{49D8}{1000}%
\GC{6309}{49DE}{1000}\GC{6392}{4AB6}{1000}\GC{63A8}{4AE0}{1000}\GC{63D0}{4B20}{1000}\GC{63DB}{4B37}{1000}%
\GC{6458}{4C15}{1000}\GC{64C7}{4CE2}{1000}\GC{64DA}{4D06}{1000}\GC{64F4}{4D39}{1000}\GC{6536}{4DC5}{1000}%
\GC{6548}{4DDE}{1000}\GC{6563}{4E07}{1000}\GC{6574}{4E1E}{1000}\GC{6578}{4E28}{1000}\GC{6587}{4E44}{1000}%
\GC{65B0}{4E8E}{1000}\GC{65B7}{4E9D}{1000}\GC{65B9}{4EA1}{1000}\GC{65BC}{4EA5}{1000}\GC{65BD}{4EA9}{1000}%
\GC{65CF}{4ECE}{1000}\GC{65E2}{4EF6}{1000}\GC{660E}{4F3A}{1000}\GC{6620}{4F56}{1000}\GC{662F}{4F6D}{1000}%
\GC{6642}{4F88}{1000}\GC{666E}{4FCB}{1000}\GC{66F2}{50AA}{1000}\GC{66F4}{50AC}{1000}\GC{66FF}{50C1}{1000}%
\GC{6700}{F3AF}{1000}\GC{6703}{50CD}{1000}\GC{6709}{50D8}{1000}\GC{672B}{5115}{1000}\GC{672C}{5117}{1000}%
\GC{6790}{51AB}{1000}\GC{679C}{51BD}{1000}\GC{67D0}{5208}{1000}\GC{6839}{52AF}{1000}\GC{683C}{52B2}{1000}%
\GC{689D}{534A}{1000}\GC{6975}{54D7}{1000}\GC{6982}{54EF}{1000}\GC{69CB}{5576}{1000}\GC{6A19}{5606}{1000}%
\GC{6A21}{5618}{1000}\GC{6A23}{561A}{1000}\GC{6B21}{57E1}{1000}\GC{6B62}{585B}{1000}\GC{6B63}{585C}{1000}%
\GC{6B64}{585E}{1000}\GC{6B65}{5860}{1000}\GC{6B67}{5863}{1000}\GC{6B77}{587D}{1000}\GC{6B78}{587E}{1000}%
\GC{6B8A}{58A4}{1000}\GC{6B98}{58C2}{1000}\GC{6BB5}{5900}{1000}\GC{6BCD}{5934}{1000}\GC{6BCF}{5937}{1000}%
\GC{6BD4}{5944}{1000}\GC{6C42}{59F3}{1000}\GC{6C92}{5A6F}{1000}\GC{6CD5}{5ACF}{1000}\GC{6CDB}{5ADA}{1000}%
\GC{6CE8}{5AF1}{1000}\GC{6D3E}{5B6D}{1000}\GC{6D41}{5B73}{1000}\GC{6D88}{5BD6}{1000}\GC{6D89}{5BD8}{1000}%
\GC{6DF7}{5C9E}{1000}\GC{6DFB}{F3FF}{1000}\GC{6E1B}{5CCE}{1000}\GC{6E21}{5CDB}{1000}\GC{6E96}{5D97}{1000}%
\GC{6EFF}{5E65}{1000}\GC{6F14}{5E8C}{1000}\GC{70BA}{61A1}{1000}\GC{7121}{625D}{1000}\GC{7136}{6287}{1000}%
\GC{7167}{62E8}{1000}\GC{719F}{6359}{1000}\GC{722D}{648F}{1000}\GC{7279}{6512}{1000}\GC{731C}{6607}{1000}%
\GC{7368}{6690}{1000}\GC{737B}{66B6}{1000}\GC{73FE}{676F}{1000}\GC{7406}{677C}{1000}\GC{74B0}{68AB}{1000}%
\GC{751F}{699F}{1000}\GC{7522}{69A3}{1000}\GC{7528}{69AB}{1000}\GC{7531}{69BA}{1000}\GC{754C}{69E1}{1000}%
\GC{756B}{6A14}{1000}\GC{7570}{6A1F}{1000}\GC{7576}{6A27}{1000}\GC{767C}{6C2A}{1000}\GC{7684}{6C33}{1000}%
\GC{76E1}{6CC1}{1000}\GC{76EE}{6CD8}{1000}\GC{76F4}{6CE2}{1000}\GC{76F8}{6CE8}{1000}\GC{76FE}{6CF4}{1000}%
\GC{770B}{6D07}{1000}\GC{771F}{6D21}{1000}\GC{77DB}{6E5F}{1000}\GC{77E5}{6E73}{1000}\GC{77E9}{F459}{1000}%
\GC{77ED}{6E7F}{1000}\GC{7814}{6EBF}{1000}\GC{78BA}{6FAD}{1000}\GC{790E}{7045}{1000}\GC{793A}{7091}{1000}%
\GC{79E9}{71D4}{1000}\GC{79FB}{71EF}{1000}\GC{7A0B}{F46C}{1000}\GC{7A2E}{724A}{1000}\GC{7A31}{7252}{1000}%
\GC{7A4D}{7289}{1000}\GC{7A76}{72D4}{1000}\GC{7A7A}{72DE}{1000}\GC{7AAE}{735C}{1000}\GC{7ACB}{73AF}{1000}%
\GC{7AEF}{73F8}{1000}\GC{7B26}{745F}{1000}\GC{7B2C}{746E}{1000}\GC{7B49}{74A2}{1000}\GC{7B97}{7541}{1000}%
\GC{7BC0}{7592}{1000}\GC{7BC4}{7598}{1000}\GC{7C07}{7630}{1000}\GC{7C21}{7669}{1000}\GC{7C73}{7727}{1000}%
\GC{7CB9}{77B2}{1000}\GC{7CFB}{784E}{1000}\GC{7D04}{785D}{1000}\GC{7D0D}{7871}{1000}\GC{7D14}{787F}{1000}%
\GC{7D1A}{788E}{1000}\GC{7D20}{789C}{1000}\GC{7D42}{78DA}{1000}\GC{7D44}{78DE}{1000}\GC{7D50}{78F6}{1000}%
\GC{7D55}{78FF}{1000}\GC{7D61}{7919}{1000}\GC{7D66}{7922}{1000}\GC{7D71}{7936}{1000}\GC{7D93}{797A}{1000}%
\GC{7DAD}{79B5}{1000}\GC{7DCA}{79F5}{1000}\GC{7DDA}{7A18}{1000}\GC{7E2E}{7ACB}{1000}\GC{7E3D}{7AED}{1000}%
\GC{7E6B}{7B54}{1000}\GC{7E8C}{7B9B}{1000}\GC{7F3A}{7C6D}{1000}\GC{7F6E}{7CCC}{1000}\GC{7F8E}{7D08}{1000}%
\GC{7FA4}{7D2E}{1000}\GC{7FA9}{7D36}{1000}\GC{8003}{7E13}{1000}\GC{8005}{7E16}{1000}\GC{800C}{7E21}{1000}%
\GC{806F}{7EE4}{1000}\GC{80FD}{8008}{1000}\GC{81EA}{8205}{1000}\GC{81F3}{8218}{1000}\GC{81F4}{821B}{1000}%
\GC{8207}{8243}{1000}\GC{822C}{8299}{1000}\GC{826F}{8342}{1000}\GC{82E5}{8435}{1000}\GC{85C9}{8AB2}{1000}%
\GC{860A}{8B53}{1000}\GC{8655}{8C0A}{1000}\GC{865F}{8C1D}{1000}\GC{884C}{8F66}{1000}\GC{8853}{8F71}{1000}%
\GC{8868}{8F91}{1000}\GC{88AB}{9008}{1000}\GC{88C2}{9032}{1000}\GC{88DC}{9069}{1000}\GC{88E1}{9075}{1000}%
\GC{8907}{90C0}{1000}\GC{8972}{91AF}{1000}\GC{8981}{91D2}{1000}\GC{898B}{91E4}{1000}\GC{898F}{91E8}{1000}%
\GC{89BD}{922E}{1000}\GC{89E3}{926E}{1000}\GC{8A00}{92A8}{1000}\GC{8A08}{92B7}{1000}\GC{8A18}{92D8}{1000}%
\GC{8A2D}{9304}{1000}\GC{8A31}{930A}{1000}\GC{8A34}{9310}{1000}\GC{8A3B}{931D}{1000}\GC{8A71}{9388}{1000}%
\GC{8A72}{938A}{1000}\GC{8A98}{93D9}{1000}\GC{8AAA}{9401}{1000}\GC{8AC7}{9438}{1000}\GC{8AD6}{945D}{1000}%
\GC{8AFE}{94B1}{1000}\GC{8B02}{94BE}{1000}\GC{8B49}{955C}{1000}\GC{8B8A}{95ED}{1000}\GC{8B93}{9601}{1000}%
\GC{8C61}{9706}{1000}\GC{8CA0}{9777}{1000}\GC{8CEA}{97ED}{1000}\GC{8CF4}{97FB}{1000}\GC{8D77}{F56B}{1000}%
\GC{8D85}{98C3}{1000}\GC{8D8A}{98C9}{1000}\GC{8DB3}{9909}{1000}\GC{8DE1}{994A}{1000}\GC{8EAB}{9AB0}{1000}%
\GC{8EDB}{9AFC}{1000}\GC{8F03}{9B34}{1000}\GC{8F49}{9BBA}{1000}\GC{8FF0}{9CEF}{1000}\GC{9006}{9D2D}{1000}%
\GC{9010}{9D45}{1000}\GC{9019}{9D5E}{1000}\GC{901A}{9D61}{1000}\GC{9020}{9D73}{1000}\GC{9023}{9D7F}{1000}%
\GlyphSourceBegin{TCI}{1}{EKOJHF+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
62 beginbfchar
<9DA1> <9032>
<9DE0> <904B>
<9DE6> <904D>
<9DEA> <904E>
<9DFE> <9054>
<9E1A> <905E>
<9E38> <9069>
<9E61> <9078>
<9E85> <9084>
<9E95> <908A>
<9EC1> <90A3>
<9F28> <90E8>
<9F49> <90FD>
<9FE6> <914D>
<A104> <91CB>
<A106> <91CD>
<A108> <91CF>
<A356> <9304>
<A3AD> <932F>
<A4DD> <93C8>
<A74F> <9577>
<A765> <9589>
<A767> <958B>
<A774> <9593>
<A7EF> <95DC>
<A86D> <9644>
<A87A> <964D>
<A87F> <9650>
<A89B> <9663>
<A89D> <9664>
<A8C0> <9677>
<A8EC> <968E>
<A902> <969B>
<A91A> <96A8>
<A959> <96C6>
<A981> <96D9>
<A997> <96E2>
<A9BC> <96F6>
<A9CF> <9700>
<AA9E> <975E>
<AAAB> <9762>
<ABBB> <9801>
<ABC1> <9805>
<ABC4> <9808>
<ABCF> <9810>
<ABDD> <9818>
<AC2D> <984C>
<AC4A> <985E>
<AC66> <986F>
<ADA0> <9918>
<AE99> <9996>
<B0C9> <9AD4>
<B0D6> <9AD8>
<B777> <9EBC>
<B7C5> <9EDE>
<B8B6> <9F4A>
<E6AE> <FF08>
<E6AF> <FF09>
<E6C0> <FF1A>
<E6C1> <FF1B>
<E6C5> <FF1F>
<F6AC> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{9032}{9DA1}{1000}\GC{904B}{9DE0}{1000}\GC{904D}{9DE6}{1000}\GC{904E}{9DEA}{1000}\GC{9054}{9DFE}{1000}%
\GC{905E}{9E1A}{1000}\GC{9069}{9E38}{1000}\GC{9078}{9E61}{1000}\GC{9084}{9E85}{1000}\GC{908A}{9E95}{1000}%
\GC{90A3}{9EC1}{1000}\GC{90E8}{9F28}{1000}\GC{90FD}{9F49}{1000}\GC{914D}{9FE6}{1000}\GC{91CB}{A104}{1000}%
\GC{91CD}{A106}{1000}\GC{91CF}{A108}{1000}\GC{9304}{A356}{1000}\GC{932F}{A3AD}{1000}\GC{93C8}{A4DD}{1000}%
\GC{9577}{A74F}{1000}\GC{9589}{A765}{1000}\GC{958B}{A767}{1000}\GC{9593}{A774}{1000}\GC{95DC}{A7EF}{1000}%
\GC{9644}{A86D}{1000}\GC{964D}{A87A}{1000}\GC{9650}{A87F}{1000}\GC{9663}{A89B}{1000}\GC{9664}{A89D}{1000}%
\GC{9677}{A8C0}{1000}\GC{968E}{A8EC}{1000}\GC{969B}{A902}{1000}\GC{96A8}{A91A}{1000}\GC{96C6}{A959}{1000}%
\GC{96D9}{A981}{1000}\GC{96E2}{A997}{1000}\GC{96F6}{A9BC}{1000}\GC{9700}{A9CF}{1000}\GC{975E}{AA9E}{1000}%
\GC{9762}{AAAB}{1000}\GC{9801}{ABBB}{1000}\GC{9805}{ABC1}{1000}\GC{9808}{ABC4}{1000}\GC{9810}{ABCF}{1000}%
\GC{9818}{ABDD}{1000}\GC{984C}{AC2D}{1000}\GC{985E}{AC4A}{1000}\GC{986F}{AC66}{1000}\GC{9918}{ADA0}{1000}%
\GC{9996}{AE99}{1000}\GC{9AD4}{B0C9}{1000}\GC{9AD8}{B0D6}{1000}\GC{9EBC}{B777}{1000}\GC{9EDE}{B7C5}{1000}%
\GC{9F4A}{B8B6}{1000}\GC{FF08}{E6AE}{1000}\GC{FF09}{E6AF}{1000}\GC{FF0C}{F6AC}{1000}\GC{FF1A}{E6C0}{1000}%
\GC{FF1B}{E6C1}{1000}\GC{FF1F}{E6C5}{1000}%

\GlyphSourceBegin{TCS}{0}{EJMPQC+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
26 beginbfchar
<2548> <4E2D>
<2615> <4EBA>
<27A3> <4FC4>
<2E0A> <539F>
<4104> <5DE5>
<443C> <5FB7>
<4C15> <6458>
<4E44> <6587>
<4FDD> <667A>
<69BA> <7531>
<6C33> <7684>
<6CD8> <76EE>
<7AF5> <7E41>
<7DFF> <7FFB>
<8C1D> <865F>
<8F71> <8853>
<8F91> <8868>
<91D2> <8981>
<92D8> <8A18>
<93E5> <8A9E>
<945D> <8AD6>
<95B0> <8B6F>
<A356> <9304>
<ABBB> <9801>
<B0C9> <9AD4>
<F35D> <6167>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{4E2D}{2548}{1000}\GC{4EBA}{2615}{1000}\GC{4FC4}{27A3}{1000}\GC{539F}{2E0A}{1000}\GC{5DE5}{4104}{1000}%
\GC{5FB7}{443C}{1000}\GC{6167}{F35D}{1000}\GC{6458}{4C15}{1000}\GC{6587}{4E44}{1000}\GC{667A}{4FDD}{1000}%
\GC{7531}{69BA}{1000}\GC{7684}{6C33}{1000}\GC{76EE}{6CD8}{1000}\GC{7E41}{7AF5}{1000}\GC{7FFB}{7DFF}{1000}%
\GC{865F}{8C1D}{1000}\GC{8853}{8F71}{1000}\GC{8868}{8F91}{1000}\GC{8981}{91D2}{1000}\GC{8A18}{92D8}{1000}%
\GC{8A9E}{93E5}{1000}\GC{8AD6}{945D}{1000}\GC{8B6F}{95B0}{1000}\GC{9304}{A356}{1000}\GC{9801}{ABBB}{1000}%
\GC{9AD4}{B0C9}{1000}%

\GlyphSourceBegin{JP}{0}{KYLGPN+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{B0A622BF9A6E0A2922F03F427ED4EB8BF5A9FA25410474B2C17B98ADDD5E479E67803987BFE3473DC1D078D528B0A7D39F656E24FC366BA79E7330FD27A47375B3A542CEC6397B83ECCCA5D37F3D87175390512085D1ACB4DE371270F1F004F3F77BBBF9F1403001F8116459657EBA671FB7FD8014AA73BF1BABF94F8B307737798A94719ABA84CDE5F62FAA5508808FB7E15FE307F09A9B9C6AE3E205FC18E6059107F8A7CEB9FCEFA0E8E16829FCEAB9DAB217D1CCD2139653B0ED703361917736C73D026F9C506B041F6C5E900E774053855EB9156D5791A74A4183649D669959E2920BA1A347D4A3726A85ADDE9360ABEC2870ADF1BF3965BE031CE7440F668EBAD9563BB8236858ED1BA013F624A402DC4DA460A0C2CDC258948A7BBCBE309D3003F90969274564199BDBD96977B8A8A91BF779EA93892BEF5C7C5FC8558EBE8A044FA0010F20A5C126EDD1B9B93F79C5504F493BF45D6A06DE5AC13D66088F7481B85CDEA43DA6171B2868196FA02ADE09550F321C28876D976C71136504AD5721887B2622612B1882942EA91FBD407F01168549DAD9DD22887701B7610305EF957B5907440FDC67B113F5BD128855C4FE9FD2EA60B21DC9CC395DAA6E35CC5DBC31347F9D6DF085E0263A790B335FE15C06FE17E745682A}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<057C> <3001>
<057D> <3002>
<0580> <3005>
<0587> <300C>
<0588> <300D>
<0589> <300E>
<058A> <300F>
<05BC> <3042>
<05BE> <3044>
<05C0> <3046>
<05C2> <3048>
<05C4> <304A>
<05C5> <304B>
<05C6> <304C>
<05C7> <304D>
<05C8> <304E>
<05C9> <304F>
<05CA> <3050>
<05CB> <3051>
<05CC> <3052>
<05CD> <3053>
<05CE> <3054>
<05CF> <3055>
<05D0> <3056>
<05D1> <3057>
<05D2> <3058>
<05D3> <3059>
<05D4> <305A>
<05D5> <305B>
<05D6> <305C>
<05D7> <305D>
<05D8> <305E>
<05D9> <305F>
<05DA> <3060>
<05DB> <3061>
<05DD> <3063>
<05DE> <3064>
<05DF> <3065>
<05E0> <3066>
<05E1> <3067>
<05E2> <3068>
<05E3> <3069>
<05E4> <306A>
<05E5> <306B>
<05E7> <306D>
<05E8> <306E>
<05E9> <306F>
<05EA> <3070>
<05EB> <3071>
<05EC> <3072>
<05ED> <3073>
<05EF> <3075>
<05F0> <3076>
<05F2> <3078>
<05F3> <3079>
<05F5> <307B>
<05F6> <307C>
<05F8> <307E>
<05F9> <307F>
<05FA> <3080>
<05FB> <3081>
<05FC> <3082>
<05FE> <3084>
<0600> <3086>
<0601> <3087>
<0602> <3088>
<0603> <3089>
<0604> <308A>
<0605> <308B>
<0606> <308C>
<0607> <308D>
<0609> <308F>
<060C> <3092>
<060D> <3093>
<0619> <30A1>
<061A> <30A2>
<061B> <30A3>
<061C> <30A4>
<061E> <30A6>
<061F> <30A7>
<0620> <30A8>
<0622> <30AA>
<0623> <30AB>
<0626> <30AE>
<0627> <30AF>
<0628> <30B0>
<062A> <30B2>
<062C> <30B4>
<062E> <30B6>
<062F> <30B7>
<0630> <30B8>
<0631> <30B9>
<0632> <30BA>
<0633> <30BB>
<0634> <30BC>
<0636> <30BE>
<0637> <30BF>
<0638> <30C0>
<063B> <30C3>
<063C> <30C4>
endbfchar
100 beginbfchar
<063E> <30C6>
<063F> <30C7>
<0640> <30C8>
<0641> <30C9>
<0642> <30CA>
<0643> <30CB>
<0645> <30CD>
<0646> <30CE>
<0649> <30D1>
<064A> <30D2>
<064D> <30D5>
<064E> <30D6>
<064F> <30D7>
<0651> <30D9>
<0652> <30DA>
<0654> <30DC>
<0655> <30DD>
<0656> <30DE>
<0657> <30DF>
<0658> <30E0>
<0659> <30E1>
<065A> <30E2>
<065D> <30E5>
<065E> <30E6>
<065F> <30E7>
<0661> <30E9>
<0662> <30EA>
<0663> <30EB>
<0664> <30EC>
<0665> <30ED>
<066B> <30F3>
<066C> <30F4>
<0673> <30FB>
<0674> <30FC>
<2527> <4E00>
<2530> <4E07>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2537> <4E0E>
<2556> <4E21>
<255D> <4E26>
<2565> <4E2D>
<2578> <4E3B>
<258D> <4E4B>
<259E> <4E57>
<25DE> <4E86>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
<25ED> <4E92>
<25F0> <4E94>
<25F1> <4E95>
<260A> <4EA4>
<2612> <4EA8>
<2633> <4EBA>
<263A> <4EC1>
<2645> <4ECA>
<2648> <4ECB>
<2655> <4ED5>
<2656> <4ED6>
<265A> <4ED8>
<2668> <4EE3>
<266C> <4EE5>
<2678> <4EEE>
<2681> <4EF2>
<2687> <4EF6>
<268C> <4EFB>
<26A2> <4F0A>
<26B5> <4F1A>
<26B9> <4F1D>
<26D7> <4F34>
<26E2> <4F3C>
<26F8> <4F4D>
<26FA> <4F4E>
<2702> <4F53>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<2755> <4F8B>
<2770> <4F9D>
<2777> <4FA1>
<27A5> <4FBF>
<27AC> <4FC2>
<27AF> <4FC3>
<27D5> <4FDD>
<27EF> <4FEE>
<281E> <500B>
<2821> <500D>
<2843> <501F>
<2848> <5023>
<284A> <5024>
<2896> <504F>
<28AC> <505C>
<28DA> <5074>
<28DC> <5076>
<2901> <508D>
endbfchar
100 beginbfchar
<291B> <5099>
<2966> <50BE>
<2981> <50CD>
<2985> <50CF>
<2A2B> <512A>
<2A5D> <5143>
<2A65> <5148>
<2A69> <514B>
<2A92> <5165>
<2A98> <5168>
<2A9E> <516B>
<2AA1> <516C>
<2AA4> <516D>
<2AAB> <5171>
<2AB2> <5177>
<2AB3> <5178>
<2AC5> <5185>
<2AC6> <5186>
<2ACE> <518D>
<2AD7> <5192>
<2AE1> <5199>
<2AF9> <51AA>
<2B5C> <51E6>
<2B77> <51FA>
<2B8B> <5206>
<2B8E> <5207>
<2B92> <520A>
<2BA2> <5217>
<2BA9> <521D>
<2BB3> <5224>
<2BB5> <5225>
<2BBC> <5229>
<2BC4> <5230>
<2BCE> <5236>
<2BCF> <5237>
<2BE6> <5247>
<2BE9> <524A>
<2BED> <524D>
<2C1E> <526A>
<2C28> <526F>
<2C29> <5270>
<2C2C> <5272>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2C88> <52A9>
<2C9D> <52B9>
<2CC8> <52D5>
<2D15> <5305>
<2D31> <5316>
<2D79> <533A>
<2D8D> <5341>
<2D94> <5348>
<2D96> <534A>
<2DA1> <5352>
<2DA8> <5358>
<2DAB> <535A>
<2DB4> <5360>
<2DC8> <5370>
<2DCD> <5373>
<2E0B> <539F>
<2E2C> <53B3>
<2E3C> <53BB>
<2E47> <53C2>
<2E54> <53CA>
<2E57> <53CC>
<2E58> <53CD>
<2E5A> <53CE>
<2E64> <53D6>
<2E66> <53D7>
<2E68> <53D9>
<2E7B> <53E4>
<2E7C> <53E5>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E93> <53F7>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EB1> <5411>
<2ED0> <5426>
<2EDA> <542B>
<2EFA> <543E>
<2F0F> <544A>
<2F38> <5468>
<2F4A> <5473>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<3014> <5506>
<3052> <552F>
<307E> <5546>
<308C> <554F>
<3091> <5553>
<3341> <56DB>
<3346> <56DE>
<3349> <56E0>
<3362> <56F0>
endbfchar
100 beginbfchar
<3366> <56F2>
<3367> <56F3>
<3373> <56FA>
<3398> <570F>
<33BC> <5728>
<33C5> <5730>
<33E3> <5747>
<3447> <578B>
<349C> <57CB>
<34BB> <57DF>
<34EB> <57FA>
<3548> <5831>
<354D> <5834>
<35CF> <5883>
<35F3> <5897>
<3686> <58EB>
<36AE> <5909>
<36BE> <590F>
<36CE> <5916>
<36D3> <591A>
<36E6> <5927>
<36F5> <5931>
<3712> <5947>
<3721> <5951>
<377F> <597D>
<37E0> <59A5>
<383F> <59CB>
<3857> <59D4>
<3A18> <5A92>
<3B83> <5B22>
<3BEC> <5B50>
<3BF4> <5B57>
<3BF6> <5B58>
<3C06> <5B64>
<3C0C> <5B66>
<3C55> <5B8C>
<3C72> <5B9A>
<3C7B> <5B9F>
<3C83> <5BA4>
<3CB1> <5BB9>
<3CC4> <5BC4>
<3CC8> <5BC6>
<3CFB> <5BDF>
<3D3F> <5BFE>
<3D48> <5C04>
<3D5A> <5C0E>
<3D5D> <5C0F>
<3D61> <5C11>
<3D67> <5C16>
<3DA4> <5C3A>
<3DA9> <5C3D>
<3DAA> <5C3E>
<3DAC> <5C40>
<3DCF> <5C55>
<3DDC> <5C5E>
<3E43> <5C90>
<410D> <5DDD>
<4114> <5DE1>
<411C> <5DE6>
<4127> <5DEE>
<412C> <5DF1>
<4137> <5DFB>
<4184> <5E2F>
<4186> <5E30>
<4193> <5E38>
<41A4> <5E45>
<41ED> <5E72>
<41EE> <5E73>
<41EF> <5E74>
<4201> <5E7E>
<420C> <5E83>
<4221> <5E8F>
<4229> <5E95>
<4247> <5EA6>
<4249> <5EA7>
<42F4> <5EF6>
<4324> <5F0F>
<432E> <5F15>
<4343> <5F1F>
<4354> <5F27>
<436B> <5F31>
<4372> <5F35>
<4376> <5F37>
<43AF> <5F53>
<43CD> <5F62>
<43E6> <5F71>
<43F5> <5F79>
<43F9> <5F7C>
<4410> <5F8B>
<4411> <5F8C>
<441C> <5F93>
<4422> <5F97>
<443D> <5FA9>
<4440> <5FAA>
<444B> <5FAE>
<4455> <5FB4>
<446E> <5FC3>
<4471> <5FC5>
<4493> <5FDC>
<44BD> <5FF5>
endbfchar
50 beginbfchar
<44F8> <601D>
<4509> <6027>
<4546> <6052>
<4563> <6063>
<45C4> <60A0>
<45D7> <60AA>
<4606> <60C5>
<464B> <60F3>
<467F> <610F>
<46ED> <614B>
<471A> <6163>
<4733> <616E>
<483C> <61F8>
<4869> <6210>
<486A> <6211>
<4887> <6226>
<48A9> <623B>
<48B3> <6240>
<48D0> <624B>
<48DB> <6253>
<4906> <6271>
<4911> <6279>
<492E> <628A>
<4937> <6291>
<4942> <6298>
<4946> <629C>
<4948> <629E>
<496D> <62BC>
<496E> <62BD>
<497A> <62C5>
<49A5> <62E0>
<49A6> <62E1>
<49B3> <62EC>
<49CE> <6301>
<49D6> <6307>
<49F6> <6319>
<4A14> <632F>
<4A30> <633F>
<4A3D> <6349>
<4A6C> <6368>
<4A9F> <6388>
<4AAE> <6392>
<4ABE> <639B>
<4AC7> <63A1>
<4AC8> <63A2>
<4ACE> <63A5>
<4AD5> <63A8>
<4AEA> <63B2>
<4B11> <63CF>
<4B13> <63D0>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{057C}{1000}\GC{3002}{057D}{1000}\GC{3005}{0580}{1000}\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}%
\GC{300E}{0589}{1000}\GC{300F}{058A}{1000}\GC{3042}{05BC}{1000}\GC{3044}{05BE}{1000}\GC{3046}{05C0}{1000}%
\GC{3048}{05C2}{1000}\GC{304A}{05C4}{1000}\GC{304B}{05C5}{1000}\GC{304C}{05C6}{1000}\GC{304D}{05C7}{1000}%
\GC{304E}{05C8}{1000}\GC{304F}{05C9}{1000}\GC{3050}{05CA}{1000}\GC{3051}{05CB}{1000}\GC{3052}{05CC}{1000}%
\GC{3053}{05CD}{1000}\GC{3054}{05CE}{1000}\GC{3055}{05CF}{1000}\GC{3056}{05D0}{1000}\GC{3057}{05D1}{1000}%
\GC{3058}{05D2}{1000}\GC{3059}{05D3}{1000}\GC{305A}{05D4}{1000}\GC{305B}{05D5}{1000}\GC{305C}{05D6}{1000}%
\GC{305D}{05D7}{1000}\GC{305E}{05D8}{1000}\GC{305F}{05D9}{1000}\GC{3060}{05DA}{1000}\GC{3061}{05DB}{1000}%
\GC{3063}{05DD}{1000}\GC{3064}{05DE}{1000}\GC{3065}{05DF}{1000}\GC{3066}{05E0}{1000}\GC{3067}{05E1}{1000}%
\GC{3068}{05E2}{1000}\GC{3069}{05E3}{1000}\GC{306A}{05E4}{1000}\GC{306B}{05E5}{1000}\GC{306D}{05E7}{1000}%
\GC{306E}{05E8}{1000}\GC{306F}{05E9}{1000}\GC{3070}{05EA}{1000}\GC{3071}{05EB}{1000}\GC{3072}{05EC}{1000}%
\GC{3073}{05ED}{1000}\GC{3075}{05EF}{1000}\GC{3076}{05F0}{1000}\GC{3078}{05F2}{1000}\GC{3079}{05F3}{1000}%
\GC{307B}{05F5}{1000}\GC{307C}{05F6}{1000}\GC{307E}{05F8}{1000}\GC{307F}{05F9}{1000}\GC{3080}{05FA}{1000}%
\GC{3081}{05FB}{1000}\GC{3082}{05FC}{1000}\GC{3084}{05FE}{1000}\GC{3086}{0600}{1000}\GC{3087}{0601}{1000}%
\GC{3088}{0602}{1000}\GC{3089}{0603}{1000}\GC{308A}{0604}{1000}\GC{308B}{0605}{1000}\GC{308C}{0606}{1000}%
\GC{308D}{0607}{1000}\GC{308F}{0609}{1000}\GC{3092}{060C}{1000}\GC{3093}{060D}{1000}\GC{30A1}{0619}{1000}%
\GC{30A2}{061A}{1000}\GC{30A3}{061B}{1000}\GC{30A4}{061C}{1000}\GC{30A6}{061E}{1000}\GC{30A7}{061F}{1000}%
\GC{30A8}{0620}{1000}\GC{30AA}{0622}{1000}\GC{30AB}{0623}{1000}\GC{30AE}{0626}{1000}\GC{30AF}{0627}{1000}%
\GC{30B0}{0628}{1000}\GC{30B2}{062A}{1000}\GC{30B4}{062C}{1000}\GC{30B6}{062E}{1000}\GC{30B7}{062F}{1000}%
\GC{30B8}{0630}{1000}\GC{30B9}{0631}{1000}\GC{30BA}{0632}{1000}\GC{30BB}{0633}{1000}\GC{30BC}{0634}{1000}%
\GC{30BE}{0636}{1000}\GC{30BF}{0637}{1000}\GC{30C0}{0638}{1000}\GC{30C3}{063B}{1000}\GC{30C4}{063C}{1000}%
\GC{30C6}{063E}{1000}\GC{30C7}{063F}{1000}\GC{30C8}{0640}{1000}\GC{30C9}{0641}{1000}\GC{30CA}{0642}{1000}%
\GC{30CB}{0643}{1000}\GC{30CD}{0645}{1000}\GC{30CE}{0646}{1000}\GC{30D1}{0649}{1000}\GC{30D2}{064A}{1000}%
\GC{30D5}{064D}{1000}\GC{30D6}{064E}{1000}\GC{30D7}{064F}{1000}\GC{30D9}{0651}{1000}\GC{30DA}{0652}{1000}%
\GC{30DC}{0654}{1000}\GC{30DD}{0655}{1000}\GC{30DE}{0656}{1000}\GC{30DF}{0657}{1000}\GC{30E0}{0658}{1000}%
\GC{30E1}{0659}{1000}\GC{30E2}{065A}{1000}\GC{30E5}{065D}{1000}\GC{30E6}{065E}{1000}\GC{30E7}{065F}{1000}%
\GC{30E9}{0661}{1000}\GC{30EA}{0662}{1000}\GC{30EB}{0663}{1000}\GC{30EC}{0664}{1000}\GC{30ED}{0665}{1000}%
\GC{30F3}{066B}{1000}\GC{30F4}{066C}{1000}\GC{30FB}{0673}{1000}\GC{30FC}{0674}{1000}\GC{4E00}{2527}{1000}%
\GC{4E07}{2530}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}%
\GC{4E0E}{2537}{1000}\GC{4E21}{2556}{1000}\GC{4E26}{255D}{1000}\GC{4E2D}{2565}{1000}\GC{4E3B}{2578}{1000}%
\GC{4E4B}{258D}{1000}\GC{4E57}{259E}{1000}\GC{4E86}{25DE}{1000}\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}%
\GC{4E8C}{25E5}{1000}\GC{4E92}{25ED}{1000}\GC{4E94}{25F0}{1000}\GC{4E95}{25F1}{1000}\GC{4EA4}{260A}{1000}%
\GC{4EA8}{2612}{1000}\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4ECA}{2645}{1000}\GC{4ECB}{2648}{1000}%
\GC{4ED5}{2655}{1000}\GC{4ED6}{2656}{1000}\GC{4ED8}{265A}{1000}\GC{4EE3}{2668}{1000}\GC{4EE5}{266C}{1000}%
\GC{4EEE}{2678}{1000}\GC{4EF2}{2681}{1000}\GC{4EF6}{2687}{1000}\GC{4EFB}{268C}{1000}\GC{4F0A}{26A2}{1000}%
\GC{4F1A}{26B5}{1000}\GC{4F1D}{26B9}{1000}\GC{4F34}{26D7}{1000}\GC{4F3C}{26E2}{1000}\GC{4F4D}{26F8}{1000}%
\GC{4F4E}{26FA}{1000}\GC{4F53}{2702}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}%
\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F8B}{2755}{1000}\GC{4F9D}{2770}{1000}\GC{4FA1}{2777}{1000}%
\GC{4FBF}{27A5}{1000}\GC{4FC2}{27AC}{1000}\GC{4FC3}{27AF}{1000}\GC{4FDD}{27D5}{1000}\GC{4FEE}{27EF}{1000}%
\GC{500B}{281E}{1000}\GC{500D}{2821}{1000}\GC{501F}{2843}{1000}\GC{5023}{2848}{1000}\GC{5024}{284A}{1000}%
\GC{504F}{2896}{1000}\GC{505C}{28AC}{1000}\GC{5074}{28DA}{1000}\GC{5076}{28DC}{1000}\GC{508D}{2901}{1000}%
\GC{5099}{291B}{1000}\GC{50BE}{2966}{1000}\GC{50CD}{2981}{1000}\GC{50CF}{2985}{1000}\GC{512A}{2A2B}{1000}%
\GC{5143}{2A5D}{1000}\GC{5148}{2A65}{1000}\GC{514B}{2A69}{1000}\GC{5165}{2A92}{1000}\GC{5168}{2A98}{1000}%
\GC{516B}{2A9E}{1000}\GC{516C}{2AA1}{1000}\GC{516D}{2AA4}{1000}\GC{5171}{2AAB}{1000}\GC{5177}{2AB2}{1000}%
\GC{5178}{2AB3}{1000}\GC{5185}{2AC5}{1000}\GC{5186}{2AC6}{1000}\GC{518D}{2ACE}{1000}\GC{5192}{2AD7}{1000}%
\GC{5199}{2AE1}{1000}\GC{51AA}{2AF9}{1000}\GC{51E6}{2B5C}{1000}\GC{51FA}{2B77}{1000}\GC{5206}{2B8B}{1000}%
\GC{5207}{2B8E}{1000}\GC{520A}{2B92}{1000}\GC{5217}{2BA2}{1000}\GC{521D}{2BA9}{1000}\GC{5224}{2BB3}{1000}%
\GC{5225}{2BB5}{1000}\GC{5229}{2BBC}{1000}\GC{5230}{2BC4}{1000}\GC{5236}{2BCE}{1000}\GC{5237}{2BCF}{1000}%
\GC{5247}{2BE6}{1000}\GC{524A}{2BE9}{1000}\GC{524D}{2BED}{1000}\GC{526A}{2C1E}{1000}\GC{526F}{2C28}{1000}%
\GC{5270}{2C29}{1000}\GC{5272}{2C2C}{1000}\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}%
\GC{52A9}{2C88}{1000}\GC{52B9}{2C9D}{1000}\GC{52D5}{2CC8}{1000}\GC{5305}{2D15}{1000}\GC{5316}{2D31}{1000}%
\GC{533A}{2D79}{1000}\GC{5341}{2D8D}{1000}\GC{5348}{2D94}{1000}\GC{534A}{2D96}{1000}\GC{5352}{2DA1}{1000}%
\GC{5358}{2DA8}{1000}\GC{535A}{2DAB}{1000}\GC{5360}{2DB4}{1000}\GC{5370}{2DC8}{1000}\GC{5373}{2DCD}{1000}%
\GC{539F}{2E0B}{1000}\GC{53B3}{2E2C}{1000}\GC{53BB}{2E3C}{1000}\GC{53C2}{2E47}{1000}\GC{53CA}{2E54}{1000}%
\GC{53CC}{2E57}{1000}\GC{53CD}{2E58}{1000}\GC{53CE}{2E5A}{1000}\GC{53D6}{2E64}{1000}\GC{53D7}{2E66}{1000}%
\GC{53D9}{2E68}{1000}\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}%
\GC{53F3}{2E8E}{1000}\GC{53F7}{2E93}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}%
\GC{540D}{2EAC}{1000}\GC{5411}{2EB1}{1000}\GC{5426}{2ED0}{1000}\GC{542B}{2EDA}{1000}\GC{543E}{2EFA}{1000}%
\GC{544A}{2F0F}{1000}\GC{5468}{2F38}{1000}\GC{5473}{2F4A}{1000}\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}%
\GC{548C}{2F6A}{1000}\GC{5506}{3014}{1000}\GC{552F}{3052}{1000}\GC{5546}{307E}{1000}\GC{554F}{308C}{1000}%
\GC{5553}{3091}{1000}\GC{56DB}{3341}{1000}\GC{56DE}{3346}{1000}\GC{56E0}{3349}{1000}\GC{56F0}{3362}{1000}%
\GC{56F2}{3366}{1000}\GC{56F3}{3367}{1000}\GC{56FA}{3373}{1000}\GC{570F}{3398}{1000}\GC{5728}{33BC}{1000}%
\GC{5730}{33C5}{1000}\GC{5747}{33E3}{1000}\GC{578B}{3447}{1000}\GC{57CB}{349C}{1000}\GC{57DF}{34BB}{1000}%
\GC{57FA}{34EB}{1000}\GC{5831}{3548}{1000}\GC{5834}{354D}{1000}\GC{5883}{35CF}{1000}\GC{5897}{35F3}{1000}%
\GC{58EB}{3686}{1000}\GC{5909}{36AE}{1000}\GC{590F}{36BE}{1000}\GC{5916}{36CE}{1000}\GC{591A}{36D3}{1000}%
\GC{5927}{36E6}{1000}\GC{5931}{36F5}{1000}\GC{5947}{3712}{1000}\GC{5951}{3721}{1000}\GC{597D}{377F}{1000}%
\GC{59A5}{37E0}{1000}\GC{59CB}{383F}{1000}\GC{59D4}{3857}{1000}\GC{5A92}{3A18}{1000}\GC{5B22}{3B83}{1000}%
\GC{5B50}{3BEC}{1000}\GC{5B57}{3BF4}{1000}\GC{5B58}{3BF6}{1000}\GC{5B64}{3C06}{1000}\GC{5B66}{3C0C}{1000}%
\GC{5B8C}{3C55}{1000}\GC{5B9A}{3C72}{1000}\GC{5B9F}{3C7B}{1000}\GC{5BA4}{3C83}{1000}\GC{5BB9}{3CB1}{1000}%
\GC{5BC4}{3CC4}{1000}\GC{5BC6}{3CC8}{1000}\GC{5BDF}{3CFB}{1000}\GC{5BFE}{3D3F}{1000}\GC{5C04}{3D48}{1000}%
\GC{5C0E}{3D5A}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D61}{1000}\GC{5C16}{3D67}{1000}\GC{5C3A}{3DA4}{1000}%
\GC{5C3D}{3DA9}{1000}\GC{5C3E}{3DAA}{1000}\GC{5C40}{3DAC}{1000}\GC{5C55}{3DCF}{1000}\GC{5C5E}{3DDC}{1000}%
\GC{5C90}{3E43}{1000}\GC{5DDD}{410D}{1000}\GC{5DE1}{4114}{1000}\GC{5DE6}{411C}{1000}\GC{5DEE}{4127}{1000}%
\GC{5DF1}{412C}{1000}\GC{5DFB}{4137}{1000}\GC{5E2F}{4184}{1000}\GC{5E30}{4186}{1000}\GC{5E38}{4193}{1000}%
\GC{5E45}{41A4}{1000}\GC{5E72}{41ED}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E7E}{4201}{1000}%
\GC{5E83}{420C}{1000}\GC{5E8F}{4221}{1000}\GC{5E95}{4229}{1000}\GC{5EA6}{4247}{1000}\GC{5EA7}{4249}{1000}%
\GC{5EF6}{42F4}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432E}{1000}\GC{5F1F}{4343}{1000}\GC{5F27}{4354}{1000}%
\GC{5F31}{436B}{1000}\GC{5F35}{4372}{1000}\GC{5F37}{4376}{1000}\GC{5F53}{43AF}{1000}\GC{5F62}{43CD}{1000}%
\GC{5F71}{43E6}{1000}\GC{5F79}{43F5}{1000}\GC{5F7C}{43F9}{1000}\GC{5F8B}{4410}{1000}\GC{5F8C}{4411}{1000}%
\GC{5F93}{441C}{1000}\GC{5F97}{4422}{1000}\GC{5FA9}{443D}{1000}\GC{5FAA}{4440}{1000}\GC{5FAE}{444B}{1000}%
\GC{5FB4}{4455}{1000}\GC{5FC3}{446E}{1000}\GC{5FC5}{4471}{1000}\GC{5FDC}{4493}{1000}\GC{5FF5}{44BD}{1000}%
\GC{601D}{44F8}{1000}\GC{6027}{4509}{1000}\GC{6052}{4546}{1000}\GC{6063}{4563}{1000}\GC{60A0}{45C4}{1000}%
\GC{60AA}{45D7}{1000}\GC{60C5}{4606}{1000}\GC{60F3}{464B}{1000}\GC{610F}{467F}{1000}\GC{614B}{46ED}{1000}%
\GC{6163}{471A}{1000}\GC{616E}{4733}{1000}\GC{61F8}{483C}{1000}\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}%
\GC{6226}{4887}{1000}\GC{623B}{48A9}{1000}\GC{6240}{48B3}{1000}\GC{624B}{48D0}{1000}\GC{6253}{48DB}{1000}%
\GC{6271}{4906}{1000}\GC{6279}{4911}{1000}\GC{628A}{492E}{1000}\GC{6291}{4937}{1000}\GC{6298}{4942}{1000}%
\GC{629C}{4946}{1000}\GC{629E}{4948}{1000}\GC{62BC}{496D}{1000}\GC{62BD}{496E}{1000}\GC{62C5}{497A}{1000}%
\GC{62E0}{49A5}{1000}\GC{62E1}{49A6}{1000}\GC{62EC}{49B3}{1000}\GC{6301}{49CE}{1000}\GC{6307}{49D6}{1000}%
\GC{6319}{49F6}{1000}\GC{632F}{4A14}{1000}\GC{633F}{4A30}{1000}\GC{6349}{4A3D}{1000}\GC{6368}{4A6C}{1000}%
\GC{6388}{4A9F}{1000}\GC{6392}{4AAE}{1000}\GC{639B}{4ABE}{1000}\GC{63A1}{4AC7}{1000}\GC{63A2}{4AC8}{1000}%
\GC{63A5}{4ACE}{1000}\GC{63A8}{4AD5}{1000}\GC{63B2}{4AEA}{1000}\GC{63CF}{4B11}{1000}\GC{63D0}{4B13}{1000}%
\GlyphSourceBegin{JP}{1}{OCDRRA+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<4B27> <63DB>
<4B33> <63E1>
<4B4B> <63EE>
<4B57> <63F4>
<4B7C> <640D>
<4BE6> <6442>
<4C05> <6458>
<4CD8> <64CD>
<4DB1> <652F>
<4DBF> <6539>
<4DC3> <653B>
<4DEA> <6557>
<4DEC> <6559>
<4DF9> <6563>
<4E0B> <6570>
<4E11> <6574>
<4E34> <6587>
<4E38> <6589>
<4E53> <6599>
<4E58> <659C>
<4E6F> <65AD>
<4E73> <65B0>
<4E87> <65B9>
<4E8E> <65BD>
<4EB3> <65CF>
<4EDB> <65E2>
<4EE3> <65E5>
<4EE6> <65E8>
<4EE8> <65E9>
<4F20> <660E>
<4F2A> <6613>
<4F48> <6627>
<4F6B> <6642>
<4FAB> <666E>
<4FE7> <6697>
<5051> <66D6>
<505B> <66DC>
<5087> <66F2>
<5089> <66F4>
<5091> <66F8>
<509C> <66FF>
<509F> <6700>
<50B1> <6708>
<50B2> <6709>
<50B7> <670D>
<50D1> <671B>
<50DA> <671F>
<50EE> <6728>
<50F0> <672A>
<50F1> <672B>
<50F2> <672C>
<50FE> <6734>
<5123> <6750>
<5135> <675F>
<5137> <6761>
<513D> <6765>
<517F> <6790>
<5191> <679C>
<5192> <679D>
<5195> <67A0>
<51C9> <67C4>
<521D> <67FB>
<5254> <6821>
<527A> <6839>
<527E> <683C>
<5291> <6848>
<52F0> <6885>
<5406> <691C>
<545D> <6955>
<548B> <696D>
<549C> <6975>
<54B3> <6982>
<553E> <69CB>
<5552> <69D8>
<55CB> <6A19>
<55DD> <6A21>
<55EB> <6A29>
<55ED> <6A2A>
<5649> <6A5F>
<5776> <6B04>
<57AD> <6B20>
<57AF> <6B21>
<582C> <6B62>
<582D> <6B63>
<5836> <6B69>
<5849> <6B74>
<5854> <6B7B>
<5869> <6B8A>
<586A> <6B8B>
<58AA> <6BB5>
<58B4> <6BBA>
<58DF> <6BCD>
<58E1> <6BCE>
<58EF> <6BD4>
<5953> <6C0F>
<5963> <6C17>
<599E> <6C42>
<59B1> <6C4E>
<59F2> <6C7A>
<5A2E> <6CA1>
endbfchar
100 beginbfchar
<5A52> <6CBB>
<5A57> <6CBF>
<5A5B> <6CC1>
<5A65> <6CC9>
<5A76> <6CD5>
<5A97> <6CE8>
<5ADD> <6D1E>
<5B0B> <6D3E>
<5B4D> <6D6E>
<5B6E> <6D88>
<5C22> <6DF1>
<5C2F> <6DF7>
<5C36> <6DFB>
<5C49> <6E08>
<5C61> <6E1B>
<5C80> <6E2C>
<5D0B> <6E80>
<5D21> <6E90>
<5D2A> <6E96>
<5D82> <6EC5>
<5E16> <6F14>
<5E57> <6F38>
<5E82> <6F54>
<5F48> <6FC3>
<6124> <70B9>
<61E4> <7121>
<620E> <7136>
<6276> <7167>
<627A> <7169>
<644F> <7247>
<6451> <7248>
<6496> <7269>
<64AB> <7279>
<650A> <72B6>
<6558> <72EC>
<6559> <72ED>
<65BD> <732E>
<6636> <7372>
<6664> <7387>
<6705> <73FE>
<6712> <7406>
<683F> <74B0>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694E> <7531>
<6975> <754C>
<6986> <7559>
<699D> <7565>
<69A3> <756A>
<69AE> <7570>
<69B2> <7573>
<6BB0> <767A>
<6BB5> <767E>
<6BBC> <7684>
<6C62> <76EE>
<6C6B> <76F4>
<6C72> <76F8>
<6C7D> <76FE>
<6C82> <7701>
<6CAA> <771F>
<6CDB> <7740>
<6D8A> <77AD>
<6DDD> <77DB>
<6DF1> <77E5>
<6DFD> <77ED>
<6E3C> <7814>
<6F2A> <78BA>
<6FBF> <790E>
<700E> <793A>
<7117> <79C1>
<712F> <79D1>
<7156> <79E9>
<7163> <79F0>
<7171> <79FB>
<718C> <7A0B>
<719A> <7A14>
<71CB> <7A2E>
<71EE> <7A3F>
<720A> <7A4D>
<7254> <7A76>
<725E> <7A7A>
<7330> <7ACB>
<7357> <7AE0>
<7379> <7AEF>
<73DF> <7B26>
<73ED> <7B2C>
<741D> <7B46>
<7423> <7B49>
<7428> <7B4B>
<743E> <7B54>
<749E> <7B87>
<74C5> <7B97>
<7513> <7BC0>
<751A> <7BC4>
<7526> <7BC9>
<75EB> <7C21>
<76D9> <7C8B>
<773D> <7CBE>
<77CA> <7CFB>
endbfchar
100 beginbfchar
<77DA> <7D04>
<77EE> <7D0D>
<77FD> <7D14>
<780B> <7D1A>
<781A> <7D20>
<7836> <7D30>
<7858> <7D42>
<785C> <7D44>
<786B> <7D4C>
<7874> <7D50>
<7897> <7D61>
<78B3> <7D71>
<78BF> <7D76>
<7907> <7D9A>
<797E> <7DCF>
<7994> <7DDA>
<79B1> <7DE8>
<79E6> <7E01>
<7A33> <7E26>
<7A47> <7E2E>
<7AD8> <7E70>
<7C46> <7F6E>
<7C81> <7F8E>
<7CA6> <7FA4>
<7CAF> <7FA9>
<7D0B> <7FD2>
<7D6C> <7FFB>
<7D7D> <8003>
<7D81> <8005>
<7ED8> <80AF>
<7EDE> <80B2>
<7F10> <80CC>
<7F79> <80FD>
<817F> <81EA>
<818E> <81F3>
<8190> <81F4>
<81B6> <8208>
<81E2> <821E>
<8204> <822C>
<83A0> <82E5>
<83E3> <8302>
<8491> <8352>
<867A> <843D>
<8694> <8449>
<86B4> <8457>
<8A51> <85CF>
<8A85> <85E4>
<8BA3> <865A>
<8D94> <878D>
<8F04> <884C>
<8F0D> <8853>
<8F2D> <8868>
<8FB1> <88AB>
<9018> <88DC>
<9074> <8907>
<919D> <8981>
<91A7> <8986>
<91B2> <898B>
<91B6> <898F>
<91C1> <8996>
<91DD> <89A7>
<91E3> <89AA>
<91F1> <89B3>
<921B> <89D2>
<9242> <89E3>
<9248> <89E6>
<927F> <8A00>
<9283> <8A02>
<928E> <8A08>
<9299> <8A0E>
<92B0> <8A18>
<92DD> <8A2D>
<92E4> <8A31>
<92E7> <8A33>
<92E9> <8A34>
<92FB> <8A3C>
<9333> <8A55>
<9355> <8A66>
<936D> <8A71>
<936F> <8A72>
<9371> <8A73>
<93A3> <8A8C>
<93A5> <8A8D>
<93BC> <8A98>
<93C9> <8A9E>
<93D5> <8AA4>
<93EA> <8AAC>
<93EC> <8AAD>
<93F6> <8AB2>
<9410> <8ABF>
<942C> <8ACB>
<9447> <8AD6>
<9495> <8AF8>
<94F1> <8B1B>
<9584> <8B58>
<95BB> <8B70>
<9711> <8C61>
<977A> <8CA0>
<978C> <8CAB>
<97B4> <8CC7>
endbfchar
99 beginbfchar
<97D9> <8CDE>
<97EC> <8CEA>
<98A5> <8D70>
<98AF> <8D77>
<98C3> <8D85>
<98C9> <8D8A>
<991D> <8DB3>
<99A0> <8E0F>
<9AC3> <8EAB>
<9B22> <8EE2>
<9B43> <8EF8>
<9B4E> <8F03>
<9B57> <8F09>
<9C45> <8F9E>
<9C80> <8FBA>
<9C86> <8FBC>
<9C95> <8FC2>
<9C9D> <8FC5>
<9CBB> <8FD1>
<9CC5> <8FD4>
<9D07> <8FF0>
<9D2C> <8FFD>
<9D35> <9000>
<9D38> <9001>
<9D47> <9006>
<9D5F> <9010>
<9D69> <9014>
<9D7B> <901A>
<9D8A> <901F>
<9D8D> <9020>
<9D9A> <9023>
<9DBE> <9032>
<9DE8> <9042>
<9DFF> <904B>
<9E05> <904D>
<9E09> <904E>
<9E19> <9053>
<9E1C> <9054>
<9E1F> <9055>
<9E3D> <9060>
<9E40> <9061>
<9E56> <9069>
<9E81> <9078>
<9E88> <907A>
<9E98> <907F>
<9EA7> <9084>
<9F1D> <90CA>
<9F48> <90E8>
<9F6B> <90FD>
<A00B> <914D>
<A129> <91C8>
<A130> <91CD>
<A131> <91CE>
<A132> <91CF>
<A135> <91D1>
<A2DF> <92ED>
<A353> <9332>
<A405> <9396>
<A6BB> <9577>
<A6D2> <9589>
<A6D4> <958B>
<A6E1> <9593>
<A6F8> <95A2>
<A7E5> <964D>
<A7EB> <9650>
<A809> <9664>
<A80A> <9665>
<A844> <9685>
<A855> <968E>
<A858> <968F>
<A868> <9699>
<A86B> <969B>
<A8C1> <96C6>
<A8D7> <96D1>
<A8FF> <96E2>
<A902> <96E3>
<A927> <96F6>
<AA0C> <9752>
<AA25> <975E>
<AA33> <9762>
<AB4B> <97FF>
<AB50> <9801>
<AB56> <9805>
<AB57> <9806>
<AB6F> <9818>
<AB93> <982D>
<ABC5> <984C>
<ABD6> <9858>
<ABE1> <985E>
<B088> <9AD8>
<B76F> <9ED9>
<E666> <FF08>
<E667> <FF09>
<E66A> <FF0C>
<E678> <FF1A>
<E679> <FF1B>
<E699> <FF3B>
<E69B> <FF3D>
<F5AF> <96A3>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{63DB}{4B27}{1000}\GC{63E1}{4B33}{1000}\GC{63EE}{4B4B}{1000}\GC{63F4}{4B57}{1000}\GC{640D}{4B7C}{1000}%
\GC{6442}{4BE6}{1000}\GC{6458}{4C05}{1000}\GC{64CD}{4CD8}{1000}\GC{652F}{4DB1}{1000}\GC{6539}{4DBF}{1000}%
\GC{653B}{4DC3}{1000}\GC{6557}{4DEA}{1000}\GC{6559}{4DEC}{1000}\GC{6563}{4DF9}{1000}\GC{6570}{4E0B}{1000}%
\GC{6574}{4E11}{1000}\GC{6587}{4E34}{1000}\GC{6589}{4E38}{1000}\GC{6599}{4E53}{1000}\GC{659C}{4E58}{1000}%
\GC{65AD}{4E6F}{1000}\GC{65B0}{4E73}{1000}\GC{65B9}{4E87}{1000}\GC{65BD}{4E8E}{1000}\GC{65CF}{4EB3}{1000}%
\GC{65E2}{4EDB}{1000}\GC{65E5}{4EE3}{1000}\GC{65E8}{4EE6}{1000}\GC{65E9}{4EE8}{1000}\GC{660E}{4F20}{1000}%
\GC{6613}{4F2A}{1000}\GC{6627}{4F48}{1000}\GC{6642}{4F6B}{1000}\GC{666E}{4FAB}{1000}\GC{6697}{4FE7}{1000}%
\GC{66D6}{5051}{1000}\GC{66DC}{505B}{1000}\GC{66F2}{5087}{1000}\GC{66F4}{5089}{1000}\GC{66F8}{5091}{1000}%
\GC{66FF}{509C}{1000}\GC{6700}{509F}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B2}{1000}\GC{670D}{50B7}{1000}%
\GC{671B}{50D1}{1000}\GC{671F}{50DA}{1000}\GC{6728}{50EE}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}%
\GC{672C}{50F2}{1000}\GC{6734}{50FE}{1000}\GC{6750}{5123}{1000}\GC{675F}{5135}{1000}\GC{6761}{5137}{1000}%
\GC{6765}{513D}{1000}\GC{6790}{517F}{1000}\GC{679C}{5191}{1000}\GC{679D}{5192}{1000}\GC{67A0}{5195}{1000}%
\GC{67C4}{51C9}{1000}\GC{67FB}{521D}{1000}\GC{6821}{5254}{1000}\GC{6839}{527A}{1000}\GC{683C}{527E}{1000}%
\GC{6848}{5291}{1000}\GC{6885}{52F0}{1000}\GC{691C}{5406}{1000}\GC{6955}{545D}{1000}\GC{696D}{548B}{1000}%
\GC{6975}{549C}{1000}\GC{6982}{54B3}{1000}\GC{69CB}{553E}{1000}\GC{69D8}{5552}{1000}\GC{6A19}{55CB}{1000}%
\GC{6A21}{55DD}{1000}\GC{6A29}{55EB}{1000}\GC{6A2A}{55ED}{1000}\GC{6A5F}{5649}{1000}\GC{6B04}{5776}{1000}%
\GC{6B20}{57AD}{1000}\GC{6B21}{57AF}{1000}\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}\GC{6B69}{5836}{1000}%
\GC{6B74}{5849}{1000}\GC{6B7B}{5854}{1000}\GC{6B8A}{5869}{1000}\GC{6B8B}{586A}{1000}\GC{6BB5}{58AA}{1000}%
\GC{6BBA}{58B4}{1000}\GC{6BCD}{58DF}{1000}\GC{6BCE}{58E1}{1000}\GC{6BD4}{58EF}{1000}\GC{6C0F}{5953}{1000}%
\GC{6C17}{5963}{1000}\GC{6C42}{599E}{1000}\GC{6C4E}{59B1}{1000}\GC{6C7A}{59F2}{1000}\GC{6CA1}{5A2E}{1000}%
\GC{6CBB}{5A52}{1000}\GC{6CBF}{5A57}{1000}\GC{6CC1}{5A5B}{1000}\GC{6CC9}{5A65}{1000}\GC{6CD5}{5A76}{1000}%
\GC{6CE8}{5A97}{1000}\GC{6D1E}{5ADD}{1000}\GC{6D3E}{5B0B}{1000}\GC{6D6E}{5B4D}{1000}\GC{6D88}{5B6E}{1000}%
\GC{6DF1}{5C22}{1000}\GC{6DF7}{5C2F}{1000}\GC{6DFB}{5C36}{1000}\GC{6E08}{5C49}{1000}\GC{6E1B}{5C61}{1000}%
\GC{6E2C}{5C80}{1000}\GC{6E80}{5D0B}{1000}\GC{6E90}{5D21}{1000}\GC{6E96}{5D2A}{1000}\GC{6EC5}{5D82}{1000}%
\GC{6F14}{5E16}{1000}\GC{6F38}{5E57}{1000}\GC{6F54}{5E82}{1000}\GC{6FC3}{5F48}{1000}\GC{70B9}{6124}{1000}%
\GC{7121}{61E4}{1000}\GC{7136}{620E}{1000}\GC{7167}{6276}{1000}\GC{7169}{627A}{1000}\GC{7247}{644F}{1000}%
\GC{7248}{6451}{1000}\GC{7269}{6496}{1000}\GC{7279}{64AB}{1000}\GC{72B6}{650A}{1000}\GC{72EC}{6558}{1000}%
\GC{72ED}{6559}{1000}\GC{732E}{65BD}{1000}\GC{7372}{6636}{1000}\GC{7387}{6664}{1000}\GC{73FE}{6705}{1000}%
\GC{7406}{6712}{1000}\GC{74B0}{683F}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7530}{694D}{1000}%
\GC{7531}{694E}{1000}\GC{754C}{6975}{1000}\GC{7559}{6986}{1000}\GC{7565}{699D}{1000}\GC{756A}{69A3}{1000}%
\GC{7570}{69AE}{1000}\GC{7573}{69B2}{1000}\GC{767A}{6BB0}{1000}\GC{767E}{6BB5}{1000}\GC{7684}{6BBC}{1000}%
\GC{76EE}{6C62}{1000}\GC{76F4}{6C6B}{1000}\GC{76F8}{6C72}{1000}\GC{76FE}{6C7D}{1000}\GC{7701}{6C82}{1000}%
\GC{771F}{6CAA}{1000}\GC{7740}{6CDB}{1000}\GC{77AD}{6D8A}{1000}\GC{77DB}{6DDD}{1000}\GC{77E5}{6DF1}{1000}%
\GC{77ED}{6DFD}{1000}\GC{7814}{6E3C}{1000}\GC{78BA}{6F2A}{1000}\GC{790E}{6FBF}{1000}\GC{793A}{700E}{1000}%
\GC{79C1}{7117}{1000}\GC{79D1}{712F}{1000}\GC{79E9}{7156}{1000}\GC{79F0}{7163}{1000}\GC{79FB}{7171}{1000}%
\GC{7A0B}{718C}{1000}\GC{7A14}{719A}{1000}\GC{7A2E}{71CB}{1000}\GC{7A3F}{71EE}{1000}\GC{7A4D}{720A}{1000}%
\GC{7A76}{7254}{1000}\GC{7A7A}{725E}{1000}\GC{7ACB}{7330}{1000}\GC{7AE0}{7357}{1000}\GC{7AEF}{7379}{1000}%
\GC{7B26}{73DF}{1000}\GC{7B2C}{73ED}{1000}\GC{7B46}{741D}{1000}\GC{7B49}{7423}{1000}\GC{7B4B}{7428}{1000}%
\GC{7B54}{743E}{1000}\GC{7B87}{749E}{1000}\GC{7B97}{74C5}{1000}\GC{7BC0}{7513}{1000}\GC{7BC4}{751A}{1000}%
\GC{7BC9}{7526}{1000}\GC{7C21}{75EB}{1000}\GC{7C8B}{76D9}{1000}\GC{7CBE}{773D}{1000}\GC{7CFB}{77CA}{1000}%
\GC{7D04}{77DA}{1000}\GC{7D0D}{77EE}{1000}\GC{7D14}{77FD}{1000}\GC{7D1A}{780B}{1000}\GC{7D20}{781A}{1000}%
\GC{7D30}{7836}{1000}\GC{7D42}{7858}{1000}\GC{7D44}{785C}{1000}\GC{7D4C}{786B}{1000}\GC{7D50}{7874}{1000}%
\GC{7D61}{7897}{1000}\GC{7D71}{78B3}{1000}\GC{7D76}{78BF}{1000}\GC{7D9A}{7907}{1000}\GC{7DCF}{797E}{1000}%
\GC{7DDA}{7994}{1000}\GC{7DE8}{79B1}{1000}\GC{7E01}{79E6}{1000}\GC{7E26}{7A33}{1000}\GC{7E2E}{7A47}{1000}%
\GC{7E70}{7AD8}{1000}\GC{7F6E}{7C46}{1000}\GC{7F8E}{7C81}{1000}\GC{7FA4}{7CA6}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FD2}{7D0B}{1000}\GC{7FFB}{7D6C}{1000}\GC{8003}{7D7D}{1000}\GC{8005}{7D81}{1000}\GC{80AF}{7ED8}{1000}%
\GC{80B2}{7EDE}{1000}\GC{80CC}{7F10}{1000}\GC{80FD}{7F79}{1000}\GC{81EA}{817F}{1000}\GC{81F3}{818E}{1000}%
\GC{81F4}{8190}{1000}\GC{8208}{81B6}{1000}\GC{821E}{81E2}{1000}\GC{822C}{8204}{1000}\GC{82E5}{83A0}{1000}%
\GC{8302}{83E3}{1000}\GC{8352}{8491}{1000}\GC{843D}{867A}{1000}\GC{8449}{8694}{1000}\GC{8457}{86B4}{1000}%
\GC{85CF}{8A51}{1000}\GC{85E4}{8A85}{1000}\GC{865A}{8BA3}{1000}\GC{878D}{8D94}{1000}\GC{884C}{8F04}{1000}%
\GC{8853}{8F0D}{1000}\GC{8868}{8F2D}{1000}\GC{88AB}{8FB1}{1000}\GC{88DC}{9018}{1000}\GC{8907}{9074}{1000}%
\GC{8981}{919D}{1000}\GC{8986}{91A7}{1000}\GC{898B}{91B2}{1000}\GC{898F}{91B6}{1000}\GC{8996}{91C1}{1000}%
\GC{89A7}{91DD}{1000}\GC{89AA}{91E3}{1000}\GC{89B3}{91F1}{1000}\GC{89D2}{921B}{1000}\GC{89E3}{9242}{1000}%
\GC{89E6}{9248}{1000}\GC{8A00}{927F}{1000}\GC{8A02}{9283}{1000}\GC{8A08}{928E}{1000}\GC{8A0E}{9299}{1000}%
\GC{8A18}{92B0}{1000}\GC{8A2D}{92DD}{1000}\GC{8A31}{92E4}{1000}\GC{8A33}{92E7}{1000}\GC{8A34}{92E9}{1000}%
\GC{8A3C}{92FB}{1000}\GC{8A55}{9333}{1000}\GC{8A66}{9355}{1000}\GC{8A71}{936D}{1000}\GC{8A72}{936F}{1000}%
\GC{8A73}{9371}{1000}\GC{8A8C}{93A3}{1000}\GC{8A8D}{93A5}{1000}\GC{8A98}{93BC}{1000}\GC{8A9E}{93C9}{1000}%
\GC{8AA4}{93D5}{1000}\GC{8AAC}{93EA}{1000}\GC{8AAD}{93EC}{1000}\GC{8AB2}{93F6}{1000}\GC{8ABF}{9410}{1000}%
\GC{8ACB}{942C}{1000}\GC{8AD6}{9447}{1000}\GC{8AF8}{9495}{1000}\GC{8B1B}{94F1}{1000}\GC{8B58}{9584}{1000}%
\GC{8B70}{95BB}{1000}\GC{8C61}{9711}{1000}\GC{8CA0}{977A}{1000}\GC{8CAB}{978C}{1000}\GC{8CC7}{97B4}{1000}%
\GC{8CDE}{97D9}{1000}\GC{8CEA}{97EC}{1000}\GC{8D70}{98A5}{1000}\GC{8D77}{98AF}{1000}\GC{8D85}{98C3}{1000}%
\GC{8D8A}{98C9}{1000}\GC{8DB3}{991D}{1000}\GC{8E0F}{99A0}{1000}\GC{8EAB}{9AC3}{1000}\GC{8EE2}{9B22}{1000}%
\GC{8EF8}{9B43}{1000}\GC{8F03}{9B4E}{1000}\GC{8F09}{9B57}{1000}\GC{8F9E}{9C45}{1000}\GC{8FBA}{9C80}{1000}%
\GC{8FBC}{9C86}{1000}\GC{8FC2}{9C95}{1000}\GC{8FC5}{9C9D}{1000}\GC{8FD1}{9CBB}{1000}\GC{8FD4}{9CC5}{1000}%
\GC{8FF0}{9D07}{1000}\GC{8FFD}{9D2C}{1000}\GC{9000}{9D35}{1000}\GC{9001}{9D38}{1000}\GC{9006}{9D47}{1000}%
\GC{9010}{9D5F}{1000}\GC{9014}{9D69}{1000}\GC{901A}{9D7B}{1000}\GC{901F}{9D8A}{1000}\GC{9020}{9D8D}{1000}%
\GC{9023}{9D9A}{1000}\GC{9032}{9DBE}{1000}\GC{9042}{9DE8}{1000}\GC{904B}{9DFF}{1000}\GC{904D}{9E05}{1000}%
\GC{904E}{9E09}{1000}\GC{9053}{9E19}{1000}\GC{9054}{9E1C}{1000}\GC{9055}{9E1F}{1000}\GC{9060}{9E3D}{1000}%
\GC{9061}{9E40}{1000}\GC{9069}{9E56}{1000}\GC{9078}{9E81}{1000}\GC{907A}{9E88}{1000}\GC{907F}{9E98}{1000}%
\GC{9084}{9EA7}{1000}\GC{90CA}{9F1D}{1000}\GC{90E8}{9F48}{1000}\GC{90FD}{9F6B}{1000}\GC{914D}{A00B}{1000}%
\GC{91C8}{A129}{1000}\GC{91CD}{A130}{1000}\GC{91CE}{A131}{1000}\GC{91CF}{A132}{1000}\GC{91D1}{A135}{1000}%
\GC{92ED}{A2DF}{1000}\GC{9332}{A353}{1000}\GC{9396}{A405}{1000}\GC{9577}{A6BB}{1000}\GC{9589}{A6D2}{1000}%
\GC{958B}{A6D4}{1000}\GC{9593}{A6E1}{1000}\GC{95A2}{A6F8}{1000}\GC{964D}{A7E5}{1000}\GC{9650}{A7EB}{1000}%
\GC{9664}{A809}{1000}\GC{9665}{A80A}{1000}\GC{9685}{A844}{1000}\GC{968E}{A855}{1000}\GC{968F}{A858}{1000}%
\GC{9699}{A868}{1000}\GC{969B}{A86B}{1000}\GC{96A3}{F5AF}{1000}\GC{96C6}{A8C1}{1000}\GC{96D1}{A8D7}{1000}%
\GC{96E2}{A8FF}{1000}\GC{96E3}{A902}{1000}\GC{96F6}{A927}{1000}\GC{9752}{AA0C}{1000}\GC{975E}{AA25}{1000}%
\GC{9762}{AA33}{1000}\GC{97FF}{AB4B}{1000}\GC{9801}{AB50}{1000}\GC{9805}{AB56}{1000}\GC{9806}{AB57}{1000}%
\GC{9818}{AB6F}{1000}\GC{982D}{AB93}{1000}\GC{984C}{ABC5}{1000}\GC{9858}{ABD6}{1000}\GC{985E}{ABE1}{1000}%
\GC{9AD8}{B088}{1000}\GC{9ED9}{B76F}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}\GC{FF0C}{E66A}{1000}%
\GC{FF1A}{E678}{1000}\GC{FF1B}{E679}{1000}\GC{FF3B}{E699}{1000}\GC{FF3D}{E69B}{1000}%

\GlyphSourceBegin{JPB}{0}{YDRYIP+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<057C> <3001>
<057D> <3002>
<0587> <300C>
<0588> <300D>
<05BE> <3044>
<05C0> <3046>
<05C4> <304A>
<05C5> <304B>
<05C6> <304C>
<05C7> <304D>
<05C9> <304F>
<05CB> <3051>
<05CD> <3053>
<05CF> <3055>
<05D0> <3056>
<05D1> <3057>
<05D3> <3059>
<05D7> <305D>
<05D9> <305F>
<05DE> <3064>
<05DF> <3065>
<05E0> <3066>
<05E1> <3067>
<05E2> <3068>
<05E4> <306A>
<05E5> <306B>
<05E8> <306E>
<05E9> <306F>
<05ED> <3073>
<05F2> <3078>
<05F3> <3079>
<05F8> <307E>
<05F9> <307F>
<05FB> <3081>
<05FC> <3082>
<0602> <3088>
<0603> <3089>
<0604> <308A>
<0605> <308B>
<0606> <308C>
<0609> <308F>
<060C> <3092>
<061A> <30A2>
<061B> <30A3>
<061C> <30A4>
<061E> <30A6>
<0620> <30A8>
<0622> <30AA>
<0627> <30AF>
<062E> <30B6>
<062F> <30B7>
<0630> <30B8>
<0631> <30B9>
<0637> <30BF>
<0638> <30C0>
<063C> <30C4>
<063F> <30C7>
<0640> <30C8>
<0641> <30C9>
<0645> <30CD>
<0646> <30CE>
<0649> <30D1>
<064E> <30D6>
<0652> <30DA>
<0654> <30DC>
<0657> <30DF>
<0658> <30E0>
<0659> <30E1>
<065D> <30E5>
<065F> <30E7>
<0661> <30E9>
<0662> <30EA>
<0663> <30EB>
<0664> <30EC>
<066B> <30F3>
<0673> <30FB>
<0674> <30FC>
<2527> <4E00>
<2532> <4E09>
<2536> <4E0D>
<2578> <4E3B>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
<25ED> <4E92>
<2656> <4ED6>
<265A> <4ED8>
<2668> <4EE3>
<2687> <4EF6>
<268C> <4EFB>
<26B5> <4F1A>
<26D7> <4F34>
<26F8> <4F4D>
<2702> <4F53>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2755> <4F8B>
<27AC> <4FC2>
<281E> <500B>
endbfchar
100 beginbfchar
<2821> <500D>
<284A> <5024>
<291B> <5099>
<2985> <50CF>
<2A5D> <5143>
<2A98> <5168>
<2AA1> <516C>
<2AAB> <5171>
<2AE1> <5199>
<2B8B> <5206>
<2BA2> <5217>
<2BB3> <5224>
<2BB5> <5225>
<2BE6> <5247>
<2BED> <524D>
<2C29> <5270>
<2C2C> <5272>
<2C7D> <52A0>
<2D31> <5316>
<2D8D> <5341>
<2D94> <5348>
<2DA8> <5358>
<2E3C> <53BB>
<2E47> <53C2>
<2E89> <53EF>
<2E93> <53F7>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2F4A> <5473>
<2F6A> <548C>
<308C> <554F>
<3341> <56DB>
<3346> <56DE>
<3349> <56E0>
<33BC> <5728>
<3447> <578B>
<34BB> <57DF>
<34EB> <57FA>
<3548> <5831>
<354D> <5834>
<36AE> <5909>
<36D3> <591A>
<36E6> <5927>
<3BEC> <5B50>
<3BF6> <5B58>
<3C06> <5B64>
<3C0C> <5B66>
<3C55> <5B8C>
<3C72> <5B9A>
<3D3F> <5BFE>
<3D5D> <5C0F>
<3DCF> <5C55>
<3DDC> <5C5E>
<4127> <5DEE>
<4137> <5DFB>
<4184> <5E2F>
<41EE> <5E73>
<41EF> <5E74>
<4201> <5E7E>
<4221> <5E8F>
<4229> <5E95>
<4249> <5EA7>
<4324> <5F0F>
<432E> <5F15>
<4372> <5F35>
<43CD> <5F62>
<43F5> <5F79>
<4411> <5F8C>
<441C> <5F93>
<444B> <5FAE>
<4455> <5FB4>
<4493> <5FDC>
<44BD> <5FF5>
<4509> <6027>
<4546> <6052>
<467F> <610F>
<4869> <6210>
<4887> <6226>
<4942> <6298>
<4946> <629C>
<496E> <62BD>
<49A6> <62E1>
<49D6> <6307>
<4AAE> <6392>
<4DF9> <6563>
<4E0B> <6570>
<4E11> <6574>
<4E34> <6587>
<4E87> <65B9>
<4EB3> <65CF>
<4EDB> <65E2>
<4EE3> <65E5>
<4F20> <660E>
<4F6B> <6642>
<505B> <66DC>
<509F> <6700>
<50B1> <6708>
<50B2> <6709>
<50F2> <672C>
endbfchar
100 beginbfchar
<5137> <6761>
<513D> <6765>
<5191> <679C>
<549C> <6975>
<54B3> <6982>
<553E> <69CB>
<55CB> <6A19>
<57AF> <6B21>
<582D> <6B63>
<5869> <6B8A>
<58EF> <6BD4>
<5A2E> <6CA1>
<5A76> <6CD5>
<5A97> <6CE8>
<5B6E> <6D88>
<5D2A> <6E96>
<5E16> <6F14>
<6124> <70B9>
<61E4> <7121>
<620E> <7136>
<6276> <7167>
<64AB> <7279>
<6558> <72EC>
<65BD> <732E>
<6705> <73FE>
<6712> <7406>
<683F> <74B0>
<6933> <751F>
<693F> <7528>
<69AE> <7570>
<69B2> <7573>
<6BB0> <767A>
<6BBC> <7684>
<6C62> <76EE>
<6C6B> <76F4>
<6C72> <76F8>
<6CAA> <771F>
<6DF1> <77E5>
<6DFD> <77ED>
<6E3C> <7814>
<6FBF> <790E>
<700E> <793A>
<712F> <79D1>
<718C> <7A0B>
<71CB> <7A2E>
<720A> <7A4D>
<7254> <7A76>
<7330> <7ACB>
<7357> <7AE0>
<73ED> <7B2C>
<7423> <7B49>
<74C5> <7B97>
<7513> <7BC0>
<76D9> <7C8B>
<77CA> <7CFB>
<77DA> <7D04>
<780B> <7D1A>
<781A> <7D20>
<7858> <7D42>
<7874> <7D50>
<78BF> <7D76>
<7907> <7D9A>
<7994> <7DDA>
<7C46> <7F6E>
<7CA6> <7FA4>
<7CAF> <7FA9>
<7D6C> <7FFB>
<7D81> <8005>
<817F> <81EA>
<8190> <81F4>
<8204> <822C>
<86B4> <8457>
<8F04> <884C>
<8F0D> <8853>
<8F2D> <8868>
<9018> <88DC>
<91B6> <898F>
<9242> <89E3>
<9283> <8A02>
<92B0> <8A18>
<92E7> <8A33>
<92FB> <8A3C>
<93C9> <8A9E>
<9447> <8AD6>
<9495> <8AF8>
<94F1> <8B1B>
<9711> <8C61>
<97EC> <8CEA>
<98C3> <8D85>
<98C9> <8D8A>
<991D> <8DB3>
<9B4E> <8F03>
<9D47> <9006>
<9E09> <904E>
<9E1F> <9055>
<9E88> <907A>
<9EA7> <9084>
<A132> <91CF>
<A135> <91D1>
<A6D4> <958B>
endbfchar
15 beginbfchar
<A6F8> <95A2>
<A7EB> <9650>
<A809> <9664>
<A855> <968E>
<A858> <968F>
<A8C1> <96C6>
<A927> <96F6>
<AB50> <9801>
<AB56> <9805>
<AB6F> <9818>
<ABC5> <984C>
<ABE1> <985E>
<E666> <FF08>
<E667> <FF09>
<E678> <FF1A>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{057C}{1000}\GC{3002}{057D}{1000}\GC{300C}{0587}{1000}\GC{300D}{0588}{1000}\GC{3044}{05BE}{1000}%
\GC{3046}{05C0}{1000}\GC{304A}{05C4}{1000}\GC{304B}{05C5}{1000}\GC{304C}{05C6}{1000}\GC{304D}{05C7}{1000}%
\GC{304F}{05C9}{1000}\GC{3051}{05CB}{1000}\GC{3053}{05CD}{1000}\GC{3055}{05CF}{1000}\GC{3056}{05D0}{1000}%
\GC{3057}{05D1}{1000}\GC{3059}{05D3}{1000}\GC{305D}{05D7}{1000}\GC{305F}{05D9}{1000}\GC{3064}{05DE}{1000}%
\GC{3065}{05DF}{1000}\GC{3066}{05E0}{1000}\GC{3067}{05E1}{1000}\GC{3068}{05E2}{1000}\GC{306A}{05E4}{1000}%
\GC{306B}{05E5}{1000}\GC{306E}{05E8}{1000}\GC{306F}{05E9}{1000}\GC{3073}{05ED}{1000}\GC{3078}{05F2}{1000}%
\GC{3079}{05F3}{1000}\GC{307E}{05F8}{1000}\GC{307F}{05F9}{1000}\GC{3081}{05FB}{1000}\GC{3082}{05FC}{1000}%
\GC{3088}{0602}{1000}\GC{3089}{0603}{1000}\GC{308A}{0604}{1000}\GC{308B}{0605}{1000}\GC{308C}{0606}{1000}%
\GC{308F}{0609}{1000}\GC{3092}{060C}{1000}\GC{30A2}{061A}{1000}\GC{30A3}{061B}{1000}\GC{30A4}{061C}{1000}%
\GC{30A6}{061E}{1000}\GC{30A8}{0620}{1000}\GC{30AA}{0622}{1000}\GC{30AF}{0627}{1000}\GC{30B6}{062E}{1000}%
\GC{30B7}{062F}{1000}\GC{30B8}{0630}{1000}\GC{30B9}{0631}{1000}\GC{30BF}{0637}{1000}\GC{30C0}{0638}{1000}%
\GC{30C4}{063C}{1000}\GC{30C7}{063F}{1000}\GC{30C8}{0640}{1000}\GC{30C9}{0641}{1000}\GC{30CD}{0645}{1000}%
\GC{30CE}{0646}{1000}\GC{30D1}{0649}{1000}\GC{30D6}{064E}{1000}\GC{30DA}{0652}{1000}\GC{30DC}{0654}{1000}%
\GC{30DF}{0657}{1000}\GC{30E0}{0658}{1000}\GC{30E1}{0659}{1000}\GC{30E5}{065D}{1000}\GC{30E7}{065F}{1000}%
\GC{30E9}{0661}{1000}\GC{30EA}{0662}{1000}\GC{30EB}{0663}{1000}\GC{30EC}{0664}{1000}\GC{30F3}{066B}{1000}%
\GC{30FB}{0673}{1000}\GC{30FC}{0674}{1000}\GC{4E00}{2527}{1000}\GC{4E09}{2532}{1000}\GC{4E0D}{2536}{1000}%
\GC{4E3B}{2578}{1000}\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E92}{25ED}{1000}%
\GC{4ED6}{2656}{1000}\GC{4ED8}{265A}{1000}\GC{4EE3}{2668}{1000}\GC{4EF6}{2687}{1000}\GC{4EFB}{268C}{1000}%
\GC{4F1A}{26B5}{1000}\GC{4F34}{26D7}{1000}\GC{4F4D}{26F8}{1000}\GC{4F53}{2702}{1000}\GC{4F55}{2704}{1000}%
\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}\GC{4F8B}{2755}{1000}\GC{4FC2}{27AC}{1000}\GC{500B}{281E}{1000}%
\GC{500D}{2821}{1000}\GC{5024}{284A}{1000}\GC{5099}{291B}{1000}\GC{50CF}{2985}{1000}\GC{5143}{2A5D}{1000}%
\GC{5168}{2A98}{1000}\GC{516C}{2AA1}{1000}\GC{5171}{2AAB}{1000}\GC{5199}{2AE1}{1000}\GC{5206}{2B8B}{1000}%
\GC{5217}{2BA2}{1000}\GC{5224}{2BB3}{1000}\GC{5225}{2BB5}{1000}\GC{5247}{2BE6}{1000}\GC{524D}{2BED}{1000}%
\GC{5270}{2C29}{1000}\GC{5272}{2C2C}{1000}\GC{52A0}{2C7D}{1000}\GC{5316}{2D31}{1000}\GC{5341}{2D8D}{1000}%
\GC{5348}{2D94}{1000}\GC{5358}{2DA8}{1000}\GC{53BB}{2E3C}{1000}\GC{53C2}{2E47}{1000}\GC{53EF}{2E89}{1000}%
\GC{53F7}{2E93}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{5473}{2F4A}{1000}%
\GC{548C}{2F6A}{1000}\GC{554F}{308C}{1000}\GC{56DB}{3341}{1000}\GC{56DE}{3346}{1000}\GC{56E0}{3349}{1000}%
\GC{5728}{33BC}{1000}\GC{578B}{3447}{1000}\GC{57DF}{34BB}{1000}\GC{57FA}{34EB}{1000}\GC{5831}{3548}{1000}%
\GC{5834}{354D}{1000}\GC{5909}{36AE}{1000}\GC{591A}{36D3}{1000}\GC{5927}{36E6}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B58}{3BF6}{1000}\GC{5B64}{3C06}{1000}\GC{5B66}{3C0C}{1000}\GC{5B8C}{3C55}{1000}\GC{5B9A}{3C72}{1000}%
\GC{5BFE}{3D3F}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C55}{3DCF}{1000}\GC{5C5E}{3DDC}{1000}\GC{5DEE}{4127}{1000}%
\GC{5DFB}{4137}{1000}\GC{5E2F}{4184}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E7E}{4201}{1000}%
\GC{5E8F}{4221}{1000}\GC{5E95}{4229}{1000}\GC{5EA7}{4249}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432E}{1000}%
\GC{5F35}{4372}{1000}\GC{5F62}{43CD}{1000}\GC{5F79}{43F5}{1000}\GC{5F8C}{4411}{1000}\GC{5F93}{441C}{1000}%
\GC{5FAE}{444B}{1000}\GC{5FB4}{4455}{1000}\GC{5FDC}{4493}{1000}\GC{5FF5}{44BD}{1000}\GC{6027}{4509}{1000}%
\GC{6052}{4546}{1000}\GC{610F}{467F}{1000}\GC{6210}{4869}{1000}\GC{6226}{4887}{1000}\GC{6298}{4942}{1000}%
\GC{629C}{4946}{1000}\GC{62BD}{496E}{1000}\GC{62E1}{49A6}{1000}\GC{6307}{49D6}{1000}\GC{6392}{4AAE}{1000}%
\GC{6563}{4DF9}{1000}\GC{6570}{4E0B}{1000}\GC{6574}{4E11}{1000}\GC{6587}{4E34}{1000}\GC{65B9}{4E87}{1000}%
\GC{65CF}{4EB3}{1000}\GC{65E2}{4EDB}{1000}\GC{65E5}{4EE3}{1000}\GC{660E}{4F20}{1000}\GC{6642}{4F6B}{1000}%
\GC{66DC}{505B}{1000}\GC{6700}{509F}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B2}{1000}\GC{672C}{50F2}{1000}%
\GC{6761}{5137}{1000}\GC{6765}{513D}{1000}\GC{679C}{5191}{1000}\GC{6975}{549C}{1000}\GC{6982}{54B3}{1000}%
\GC{69CB}{553E}{1000}\GC{6A19}{55CB}{1000}\GC{6B21}{57AF}{1000}\GC{6B63}{582D}{1000}\GC{6B8A}{5869}{1000}%
\GC{6BD4}{58EF}{1000}\GC{6CA1}{5A2E}{1000}\GC{6CD5}{5A76}{1000}\GC{6CE8}{5A97}{1000}\GC{6D88}{5B6E}{1000}%
\GC{6E96}{5D2A}{1000}\GC{6F14}{5E16}{1000}\GC{70B9}{6124}{1000}\GC{7121}{61E4}{1000}\GC{7136}{620E}{1000}%
\GC{7167}{6276}{1000}\GC{7279}{64AB}{1000}\GC{72EC}{6558}{1000}\GC{732E}{65BD}{1000}\GC{73FE}{6705}{1000}%
\GC{7406}{6712}{1000}\GC{74B0}{683F}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7570}{69AE}{1000}%
\GC{7573}{69B2}{1000}\GC{767A}{6BB0}{1000}\GC{7684}{6BBC}{1000}\GC{76EE}{6C62}{1000}\GC{76F4}{6C6B}{1000}%
\GC{76F8}{6C72}{1000}\GC{771F}{6CAA}{1000}\GC{77E5}{6DF1}{1000}\GC{77ED}{6DFD}{1000}\GC{7814}{6E3C}{1000}%
\GC{790E}{6FBF}{1000}\GC{793A}{700E}{1000}\GC{79D1}{712F}{1000}\GC{7A0B}{718C}{1000}\GC{7A2E}{71CB}{1000}%
\GC{7A4D}{720A}{1000}\GC{7A76}{7254}{1000}\GC{7ACB}{7330}{1000}\GC{7AE0}{7357}{1000}\GC{7B2C}{73ED}{1000}%
\GC{7B49}{7423}{1000}\GC{7B97}{74C5}{1000}\GC{7BC0}{7513}{1000}\GC{7C8B}{76D9}{1000}\GC{7CFB}{77CA}{1000}%
\GC{7D04}{77DA}{1000}\GC{7D1A}{780B}{1000}\GC{7D20}{781A}{1000}\GC{7D42}{7858}{1000}\GC{7D50}{7874}{1000}%
\GC{7D76}{78BF}{1000}\GC{7D9A}{7907}{1000}\GC{7DDA}{7994}{1000}\GC{7F6E}{7C46}{1000}\GC{7FA4}{7CA6}{1000}%
\GC{7FA9}{7CAF}{1000}\GC{7FFB}{7D6C}{1000}\GC{8005}{7D81}{1000}\GC{81EA}{817F}{1000}\GC{81F4}{8190}{1000}%
\GC{822C}{8204}{1000}\GC{8457}{86B4}{1000}\GC{884C}{8F04}{1000}\GC{8853}{8F0D}{1000}\GC{8868}{8F2D}{1000}%
\GC{88DC}{9018}{1000}\GC{898F}{91B6}{1000}\GC{89E3}{9242}{1000}\GC{8A02}{9283}{1000}\GC{8A18}{92B0}{1000}%
\GC{8A33}{92E7}{1000}\GC{8A3C}{92FB}{1000}\GC{8A9E}{93C9}{1000}\GC{8AD6}{9447}{1000}\GC{8AF8}{9495}{1000}%
\GC{8B1B}{94F1}{1000}\GC{8C61}{9711}{1000}\GC{8CEA}{97EC}{1000}\GC{8D85}{98C3}{1000}\GC{8D8A}{98C9}{1000}%
\GC{8DB3}{991D}{1000}\GC{8F03}{9B4E}{1000}\GC{9006}{9D47}{1000}\GC{904E}{9E09}{1000}\GC{9055}{9E1F}{1000}%
\GC{907A}{9E88}{1000}\GC{9084}{9EA7}{1000}\GC{91CF}{A132}{1000}\GC{91D1}{A135}{1000}\GC{958B}{A6D4}{1000}%
\GC{95A2}{A6F8}{1000}\GC{9650}{A7EB}{1000}\GC{9664}{A809}{1000}\GC{968E}{A855}{1000}\GC{968F}{A858}{1000}%
\GC{96C6}{A8C1}{1000}\GC{96F6}{A927}{1000}\GC{9801}{AB50}{1000}\GC{9805}{AB56}{1000}\GC{9818}{AB6F}{1000}%
\GC{984C}{ABC5}{1000}\GC{985E}{ABE1}{1000}\GC{FF08}{E666}{1000}\GC{FF09}{E667}{1000}\GC{FF1A}{E678}{1000}%

\GlyphSourceBegin{JPI}{0}{KWBWKN+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{733 [340]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<02DD> <30FB>
<0575> <3001>
<0576> <3002>
<0579> <3005>
<0580> <300C>
<0581> <300D>
<05B5> <3042>
<05B7> <3044>
<05B9> <3046>
<05BB> <3048>
<05BD> <304A>
<05BE> <304B>
<05BF> <304C>
<05C0> <304D>
<05C1> <304E>
<05C2> <304F>
<05C4> <3051>
<05C6> <3053>
<05C8> <3055>
<05C9> <3056>
<05CA> <3057>
<05CB> <3058>
<05CC> <3059>
<05CD> <305A>
<05CE> <305B>
<05D0> <305D>
<05D1> <305E>
<05D2> <305F>
<05D3> <3060>
<05D4> <3061>
<05D6> <3063>
<05D7> <3064>
<05D8> <3065>
<05D9> <3066>
<05DA> <3067>
<05DB> <3068>
<05DC> <3069>
<05DD> <306A>
<05DE> <306B>
<05E1> <306E>
<05E2> <306F>
<05E3> <3070>
<05E6> <3073>
<05E8> <3075>
<05E9> <3076>
<05EB> <3078>
<05EC> <3079>
<05F1> <307E>
<05F2> <307F>
<05F3> <3080>
<05F4> <3081>
<05F5> <3082>
<05F7> <3084>
<05F9> <3086>
<05FA> <3087>
<05FB> <3088>
<05FC> <3089>
<05FD> <308A>
<05FE> <308B>
<05FF> <308C>
<0600> <308D>
<0602> <308F>
<0605> <3092>
<0606> <3093>
<0613> <30A2>
<0615> <30A4>
<0619> <30A8>
<061B> <30AA>
<061F> <30AE>
<0628> <30B7>
<0629> <30B8>
<062A> <30B9>
<062F> <30BE>
<0630> <30BF>
<0631> <30C0>
<0638> <30C7>
<0639> <30C8>
<063E> <30CD>
<063F> <30CE>
<0642> <30D1>
<064A> <30D9>
<064D> <30DC>
<0650> <30DF>
<0651> <30E0>
<0652> <30E1>
<0653> <30E2>
<0656> <30E5>
<0658> <30E7>
<065A> <30E9>
<065B> <30EA>
<065C> <30EB>
<065D> <30EC>
<0664> <30F3>
<066D> <30FC>
<2509> <4E00>
<2514> <4E09>
<2515> <4E0A>
<2516> <4E0B>
<2518> <4E0D>
<2519> <4E0E>
endbfchar
100 beginbfchar
<2538> <4E21>
<2548> <4E2D>
<255A> <4E3B>
<257E> <4E57>
<25C0> <4E88>
<25C4> <4E8B>
<25C5> <4E8C>
<25CD> <4E92>
<25EB> <4EA4>
<262D> <4ECB>
<263C> <4ED5>
<263D> <4ED6>
<2640> <4ED8>
<264F> <4EE3>
<2653> <4EE5>
<265E> <4EEE>
<266D> <4EF6>
<2673> <4EFB>
<26C2> <4F34>
<26E3> <4F4D>
<26E5> <4F4E>
<26EE> <4F53>
<26F0> <4F55>
<26F7> <4F59>
<26FC> <4F5C>
<2746> <4F8B>
<2763> <4F9D>
<276B> <4FA1>
<279F> <4FC2>
<27CA> <4FDD>
<2815> <500B>
<2818> <500D>
<2841> <5024>
<28D0> <5074>
<28D2> <5076>
<2913> <5099>
<297C> <50CF>
<2A55> <5143>
<2A5D> <5148>
<2A8C> <5165>
<2A92> <5168>
<2A9C> <516C>
<2AA6> <5171>
<2AC2> <5185>
<2ACB> <518D>
<2ADD> <5199>
<2AF4> <51AA>
<2B73> <51FA>
<2B86> <5206>
<2B89> <5207>
<2B9B> <5217>
<2BA3> <521D>
<2BAD> <5224>
<2BAF> <5225>
<2BBC> <5230>
<2BC6> <5236>
<2BDE> <5247>
<2BE5> <524D>
<2C1D> <5270>
<2C1F> <5272>
<2C76> <52A0>
<2C96> <52B9>
<2CC2> <52D5>
<2D0D> <5305>
<2D2B> <5316>
<2D87> <5341>
<2DA1> <5358>
<2E09> <539F>
<2E3B> <53BB>
<2E46> <53C2>
<2E59> <53CC>
<2E5A> <53CD>
<2E66> <53D6>
<2E8E> <53EF>
<2E98> <53F7>
<2EA8> <5404>
<2EAC> <5408>
<2EB1> <540C>
<2EE0> <542B>
<2F3D> <5468>
<2F4F> <5473>
<2F5B> <547C>
<2F70> <548C>
<3088> <5546>
<3096> <554F>
<334B> <56DB>
<3351> <56DE>
<3354> <56E0>
<3372> <56F3>
<337E> <56FA>
<33C7> <5728>
<3454> <578B>
<34CA> <57DF>
<34F9> <57FA>
<3559> <5834>
<35DE> <5883>
<36BA> <5909>
<36D9> <5916>
<36E1> <591A>
<36FB> <5927>
endbfchar
100 beginbfchar
<384E> <59CB>
<3A25> <5A92>
<3BF8> <5B50>
<3C04> <5B57>
<3C06> <5B58>
<3C1C> <5B64>
<3C22> <5B66>
<3C6D> <5B8C>
<3C8A> <5B9A>
<3C94> <5B9F>
<3CCA> <5BB9>
<3D14> <5BDF>
<3D5A> <5BFE>
<3D63> <5C04>
<3D75> <5C0E>
<3D78> <5C0F>
<3D7C> <5C11>
<3DBD> <5C3D>
<3DE3> <5C55>
<3DEF> <5C5E>
<3E4E> <5C90>
<4110> <5DEE>
<416E> <5E2F>
<416F> <5E30>
<417B> <5E38>
<41D6> <5E73>
<41EB> <5E7E>
<420B> <5E8F>
<4213> <5E95>
<4231> <5EA6>
<430B> <5F0F>
<4315> <5F15>
<434F> <5F31>
<4356> <5F35>
<435A> <5F37>
<438E> <5F53>
<43AC> <5F62>
<43C5> <5F71>
<43D4> <5F79>
<43F1> <5F8B>
<43F2> <5F8C>
<43FC> <5F93>
<4402> <5F97>
<442C> <5FAE>
<4436> <5FB4>
<4452> <5FC5>
<4474> <5FDC>
<449D> <5FF5>
<44EA> <6027>
<4529> <6052>
<4636> <60F3>
<466B> <610F>
<4857> <6210>
<4875> <6226>
<48A5> <6240>
<48C6> <624B>
<493C> <6298>
<4943> <629E>
<4969> <62BD>
<49A1> <62E1>
<49CF> <6301>
<49D7> <6307>
<49F8> <6319>
<4AB6> <6392>
<4AC7> <639B>
<4AD8> <63A5>
<4ADF> <63A8>
<4B35> <63DB>
<4B87> <640D>
<4DF7> <6559>
<4E06> <6563>
<4E17> <6570>
<4E1D> <6574>
<4E43> <6587>
<4E47> <6589>
<4E8C> <65B0>
<4EA0> <65B9>
<4ECC> <65CF>
<4EF4> <65E2>
<4EFF> <65E8>
<4F3A> <660E>
<4F63> <6627>
<4F87> <6642>
<5075> <66D6>
<50AA> <66F2>
<50B4> <66F8>
<50C3> <6700>
<50D7> <6709>
<50FF> <671F>
<5116> <672C>
<5162> <6761>
<51AA> <6790>
<51BD> <679C>
<52AE> <6839>
<54D5> <6975>
<54ED> <6982>
<5576> <69CB>
<558B> <69D8>
<5605> <6A19>
<57DD> <6B20>
endbfchar
100 beginbfchar
<57DF> <6B21>
<585B> <6B62>
<585C> <6B63>
<5877> <6B74>
<5884> <6B7B>
<58A4> <6B8A>
<58A6> <6B8B>
<58FF> <6BB5>
<5933> <6BCD>
<5942> <6BD4>
<59F2> <6C42>
<5A06> <6C4E>
<5A4A> <6C7A>
<5ACE> <6CD5>
<5AF0> <6CE8>
<5BD5> <6D88>
<5C9C> <6DF7>
<5CA3> <6DFB>
<5CB7> <6E08>
<5CCE> <6E1B>
<5D79> <6E80>
<5D96> <6E96>
<5DF6> <6EC5>
<5E8B> <6F14>
<61A0> <70B9>
<625B> <7121>
<6285> <7136>
<62E8> <7167>
<64B4> <7247>
<6510> <7279>
<65BB> <72EC>
<6625> <732E>
<676F> <73FE>
<677C> <7406>
<68AA> <74B0>
<699F> <751F>
<69AB> <7528>
<69E1> <754C>
<6A1F> <7570>
<6A23> <7573>
<6C26> <767A>
<6C33> <7684>
<6CD8> <76EE>
<6CE1> <76F4>
<6CE8> <76F8>
<6CF3> <76FE>
<6D20> <771F>
<6D53> <7740>
<6E5F> <77DB>
<6E73> <77E5>
<6E7E> <77ED>
<6EBF> <7814>
<6FAC> <78BA>
<7044> <790E>
<7090> <793A>
<7196> <79C1>
<71E1> <79F0>
<71EF> <79FB>
<720A> <7A0B>
<724A> <7A2E>
<7289> <7A4D>
<72D2> <7A76>
<72DC> <7A7A>
<73AE> <7ACB>
<73F7> <7AEF>
<745E> <7B26>
<746C> <7B2C>
<74A1> <7B49>
<7540> <7B97>
<7668> <7C21>
<775B> <7C8B>
<784C> <7CFB>
<785C> <7D04>
<786F> <7D0D>
<787E> <7D14>
<788C> <7D1A>
<789B> <7D20>
<78B7> <7D30>
<78D9> <7D42>
<78DD> <7D44>
<78F5> <7D50>
<7940> <7D76>
<7988> <7D9A>
<7A17> <7DDA>
<7A69> <7E01>
<7ACA> <7E2E>
<7CCB> <7F6E>
<7D2E> <7FA4>
<7D36> <7FA9>
<7E12> <8003>
<7E16> <8005>
<8006> <80FD>
<8205> <81EA>
<8219> <81F4>
<8297> <822C>
<8F66> <884C>
<8F6F> <8853>
<8F90> <8868>
<9068> <88DC>
<90BE> <8907>
endbfchar
50 beginbfchar
<91D0> <8981>
<91E8> <898F>
<921D> <89B3>
<926E> <89E3>
<92A7> <8A00>
<92D7> <8A18>
<9309> <8A31>
<931E> <8A3C>
<93C0> <8A8D>
<93D7> <8A98>
<9404> <8AAC>
<9410> <8AB2>
<9441> <8ACB>
<945C> <8AD6>
<9581> <8B58>
<9704> <8C61>
<9777> <8CA0>
<97EC> <8CEA>
<98A6> <8D70>
<98AF> <8D77>
<98C3> <8D85>
<98C8> <8D8A>
<9909> <8DB3>
<9AB0> <8EAB>
<9B07> <8EE2>
<9B33> <8F03>
<9CED> <8FF0>
<9D1C> <9001>
<9D2B> <9006>
<9D43> <9010>
<9D5F> <901A>
<9D7D> <9023>
<9DE4> <904D>
<9DE8> <904E>
<9DFC> <9054>
<9DFF> <9055>
<9E35> <9069>
<9E5F> <9078>
<9E83> <9084>
<9F27> <90E8>
<9FE5> <914D>
<A0FF> <91C8>
<A106> <91CD>
<A108> <91CF>
<A328> <92ED>
<A477> <9396>
<A74E> <9577>
<A765> <9589>
<A767> <958B>
<A774> <9593>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{0575}{1000}\GC{3002}{0576}{1000}\GC{3005}{0579}{1000}\GC{300C}{0580}{1000}\GC{300D}{0581}{1000}%
\GC{3042}{05B5}{1000}\GC{3044}{05B7}{1000}\GC{3046}{05B9}{1000}\GC{3048}{05BB}{1000}\GC{304A}{05BD}{1000}%
\GC{304B}{05BE}{1000}\GC{304C}{05BF}{1000}\GC{304D}{05C0}{1000}\GC{304E}{05C1}{1000}\GC{304F}{05C2}{1000}%
\GC{3051}{05C4}{1000}\GC{3053}{05C6}{1000}\GC{3055}{05C8}{1000}\GC{3056}{05C9}{1000}\GC{3057}{05CA}{1000}%
\GC{3058}{05CB}{1000}\GC{3059}{05CC}{1000}\GC{305A}{05CD}{1000}\GC{305B}{05CE}{1000}\GC{305D}{05D0}{1000}%
\GC{305E}{05D1}{1000}\GC{305F}{05D2}{1000}\GC{3060}{05D3}{1000}\GC{3061}{05D4}{1000}\GC{3063}{05D6}{1000}%
\GC{3064}{05D7}{1000}\GC{3065}{05D8}{1000}\GC{3066}{05D9}{1000}\GC{3067}{05DA}{1000}\GC{3068}{05DB}{1000}%
\GC{3069}{05DC}{1000}\GC{306A}{05DD}{1000}\GC{306B}{05DE}{1000}\GC{306E}{05E1}{1000}\GC{306F}{05E2}{1000}%
\GC{3070}{05E3}{1000}\GC{3073}{05E6}{1000}\GC{3075}{05E8}{1000}\GC{3076}{05E9}{1000}\GC{3078}{05EB}{1000}%
\GC{3079}{05EC}{1000}\GC{307E}{05F1}{1000}\GC{307F}{05F2}{1000}\GC{3080}{05F3}{1000}\GC{3081}{05F4}{1000}%
\GC{3082}{05F5}{1000}\GC{3084}{05F7}{1000}\GC{3086}{05F9}{1000}\GC{3087}{05FA}{1000}\GC{3088}{05FB}{1000}%
\GC{3089}{05FC}{1000}\GC{308A}{05FD}{1000}\GC{308B}{05FE}{1000}\GC{308C}{05FF}{1000}\GC{308D}{0600}{1000}%
\GC{308F}{0602}{1000}\GC{3092}{0605}{1000}\GC{3093}{0606}{1000}\GC{30A2}{0613}{1000}\GC{30A4}{0615}{1000}%
\GC{30A8}{0619}{1000}\GC{30AA}{061B}{1000}\GC{30AE}{061F}{1000}\GC{30B7}{0628}{1000}\GC{30B8}{0629}{1000}%
\GC{30B9}{062A}{1000}\GC{30BE}{062F}{1000}\GC{30BF}{0630}{1000}\GC{30C0}{0631}{1000}\GC{30C7}{0638}{1000}%
\GC{30C8}{0639}{1000}\GC{30CD}{063E}{1000}\GC{30CE}{063F}{1000}\GC{30D1}{0642}{1000}\GC{30D9}{064A}{1000}%
\GC{30DC}{064D}{1000}\GC{30DF}{0650}{1000}\GC{30E0}{0651}{1000}\GC{30E1}{0652}{1000}\GC{30E2}{0653}{1000}%
\GC{30E5}{0656}{1000}\GC{30E7}{0658}{1000}\GC{30E9}{065A}{1000}\GC{30EA}{065B}{1000}\GC{30EB}{065C}{1000}%
\GC{30EC}{065D}{1000}\GC{30F3}{0664}{1000}\GC{30FB}{02DD}{340}\GC{30FC}{066D}{1000}\GC{4E00}{2509}{1000}%
\GC{4E09}{2514}{1000}\GC{4E0A}{2515}{1000}\GC{4E0B}{2516}{1000}\GC{4E0D}{2518}{1000}\GC{4E0E}{2519}{1000}%
\GC{4E21}{2538}{1000}\GC{4E2D}{2548}{1000}\GC{4E3B}{255A}{1000}\GC{4E57}{257E}{1000}\GC{4E88}{25C0}{1000}%
\GC{4E8B}{25C4}{1000}\GC{4E8C}{25C5}{1000}\GC{4E92}{25CD}{1000}\GC{4EA4}{25EB}{1000}\GC{4ECB}{262D}{1000}%
\GC{4ED5}{263C}{1000}\GC{4ED6}{263D}{1000}\GC{4ED8}{2640}{1000}\GC{4EE3}{264F}{1000}\GC{4EE5}{2653}{1000}%
\GC{4EEE}{265E}{1000}\GC{4EF6}{266D}{1000}\GC{4EFB}{2673}{1000}\GC{4F34}{26C2}{1000}\GC{4F4D}{26E3}{1000}%
\GC{4F4E}{26E5}{1000}\GC{4F53}{26EE}{1000}\GC{4F55}{26F0}{1000}\GC{4F59}{26F7}{1000}\GC{4F5C}{26FC}{1000}%
\GC{4F8B}{2746}{1000}\GC{4F9D}{2763}{1000}\GC{4FA1}{276B}{1000}\GC{4FC2}{279F}{1000}\GC{4FDD}{27CA}{1000}%
\GC{500B}{2815}{1000}\GC{500D}{2818}{1000}\GC{5024}{2841}{1000}\GC{5074}{28D0}{1000}\GC{5076}{28D2}{1000}%
\GC{5099}{2913}{1000}\GC{50CF}{297C}{1000}\GC{5143}{2A55}{1000}\GC{5148}{2A5D}{1000}\GC{5165}{2A8C}{1000}%
\GC{5168}{2A92}{1000}\GC{516C}{2A9C}{1000}\GC{5171}{2AA6}{1000}\GC{5185}{2AC2}{1000}\GC{518D}{2ACB}{1000}%
\GC{5199}{2ADD}{1000}\GC{51AA}{2AF4}{1000}\GC{51FA}{2B73}{1000}\GC{5206}{2B86}{1000}\GC{5207}{2B89}{1000}%
\GC{5217}{2B9B}{1000}\GC{521D}{2BA3}{1000}\GC{5224}{2BAD}{1000}\GC{5225}{2BAF}{1000}\GC{5230}{2BBC}{1000}%
\GC{5236}{2BC6}{1000}\GC{5247}{2BDE}{1000}\GC{524D}{2BE5}{1000}\GC{5270}{2C1D}{1000}\GC{5272}{2C1F}{1000}%
\GC{52A0}{2C76}{1000}\GC{52B9}{2C96}{1000}\GC{52D5}{2CC2}{1000}\GC{5305}{2D0D}{1000}\GC{5316}{2D2B}{1000}%
\GC{5341}{2D87}{1000}\GC{5358}{2DA1}{1000}\GC{539F}{2E09}{1000}\GC{53BB}{2E3B}{1000}\GC{53C2}{2E46}{1000}%
\GC{53CC}{2E59}{1000}\GC{53CD}{2E5A}{1000}\GC{53D6}{2E66}{1000}\GC{53EF}{2E8E}{1000}\GC{53F7}{2E98}{1000}%
\GC{5404}{2EA8}{1000}\GC{5408}{2EAC}{1000}\GC{540C}{2EB1}{1000}\GC{542B}{2EE0}{1000}\GC{5468}{2F3D}{1000}%
\GC{5473}{2F4F}{1000}\GC{547C}{2F5B}{1000}\GC{548C}{2F70}{1000}\GC{5546}{3088}{1000}\GC{554F}{3096}{1000}%
\GC{56DB}{334B}{1000}\GC{56DE}{3351}{1000}\GC{56E0}{3354}{1000}\GC{56F3}{3372}{1000}\GC{56FA}{337E}{1000}%
\GC{5728}{33C7}{1000}\GC{578B}{3454}{1000}\GC{57DF}{34CA}{1000}\GC{57FA}{34F9}{1000}\GC{5834}{3559}{1000}%
\GC{5883}{35DE}{1000}\GC{5909}{36BA}{1000}\GC{5916}{36D9}{1000}\GC{591A}{36E1}{1000}\GC{5927}{36FB}{1000}%
\GC{59CB}{384E}{1000}\GC{5A92}{3A25}{1000}\GC{5B50}{3BF8}{1000}\GC{5B57}{3C04}{1000}\GC{5B58}{3C06}{1000}%
\GC{5B64}{3C1C}{1000}\GC{5B66}{3C22}{1000}\GC{5B8C}{3C6D}{1000}\GC{5B9A}{3C8A}{1000}\GC{5B9F}{3C94}{1000}%
\GC{5BB9}{3CCA}{1000}\GC{5BDF}{3D14}{1000}\GC{5BFE}{3D5A}{1000}\GC{5C04}{3D63}{1000}\GC{5C0E}{3D75}{1000}%
\GC{5C0F}{3D78}{1000}\GC{5C11}{3D7C}{1000}\GC{5C3D}{3DBD}{1000}\GC{5C55}{3DE3}{1000}\GC{5C5E}{3DEF}{1000}%
\GC{5C90}{3E4E}{1000}\GC{5DEE}{4110}{1000}\GC{5E2F}{416E}{1000}\GC{5E30}{416F}{1000}\GC{5E38}{417B}{1000}%
\GC{5E73}{41D6}{1000}\GC{5E7E}{41EB}{1000}\GC{5E8F}{420B}{1000}\GC{5E95}{4213}{1000}\GC{5EA6}{4231}{1000}%
\GC{5F0F}{430B}{1000}\GC{5F15}{4315}{1000}\GC{5F31}{434F}{1000}\GC{5F35}{4356}{1000}\GC{5F37}{435A}{1000}%
\GC{5F53}{438E}{1000}\GC{5F62}{43AC}{1000}\GC{5F71}{43C5}{1000}\GC{5F79}{43D4}{1000}\GC{5F8B}{43F1}{1000}%
\GC{5F8C}{43F2}{1000}\GC{5F93}{43FC}{1000}\GC{5F97}{4402}{1000}\GC{5FAE}{442C}{1000}\GC{5FB4}{4436}{1000}%
\GC{5FC5}{4452}{1000}\GC{5FDC}{4474}{1000}\GC{5FF5}{449D}{1000}\GC{6027}{44EA}{1000}\GC{6052}{4529}{1000}%
\GC{60F3}{4636}{1000}\GC{610F}{466B}{1000}\GC{6210}{4857}{1000}\GC{6226}{4875}{1000}\GC{6240}{48A5}{1000}%
\GC{624B}{48C6}{1000}\GC{6298}{493C}{1000}\GC{629E}{4943}{1000}\GC{62BD}{4969}{1000}\GC{62E1}{49A1}{1000}%
\GC{6301}{49CF}{1000}\GC{6307}{49D7}{1000}\GC{6319}{49F8}{1000}\GC{6392}{4AB6}{1000}\GC{639B}{4AC7}{1000}%
\GC{63A5}{4AD8}{1000}\GC{63A8}{4ADF}{1000}\GC{63DB}{4B35}{1000}\GC{640D}{4B87}{1000}\GC{6559}{4DF7}{1000}%
\GC{6563}{4E06}{1000}\GC{6570}{4E17}{1000}\GC{6574}{4E1D}{1000}\GC{6587}{4E43}{1000}\GC{6589}{4E47}{1000}%
\GC{65B0}{4E8C}{1000}\GC{65B9}{4EA0}{1000}\GC{65CF}{4ECC}{1000}\GC{65E2}{4EF4}{1000}\GC{65E8}{4EFF}{1000}%
\GC{660E}{4F3A}{1000}\GC{6627}{4F63}{1000}\GC{6642}{4F87}{1000}\GC{66D6}{5075}{1000}\GC{66F2}{50AA}{1000}%
\GC{66F8}{50B4}{1000}\GC{6700}{50C3}{1000}\GC{6709}{50D7}{1000}\GC{671F}{50FF}{1000}\GC{672C}{5116}{1000}%
\GC{6761}{5162}{1000}\GC{6790}{51AA}{1000}\GC{679C}{51BD}{1000}\GC{6839}{52AE}{1000}\GC{6975}{54D5}{1000}%
\GC{6982}{54ED}{1000}\GC{69CB}{5576}{1000}\GC{69D8}{558B}{1000}\GC{6A19}{5605}{1000}\GC{6B20}{57DD}{1000}%
\GC{6B21}{57DF}{1000}\GC{6B62}{585B}{1000}\GC{6B63}{585C}{1000}\GC{6B74}{5877}{1000}\GC{6B7B}{5884}{1000}%
\GC{6B8A}{58A4}{1000}\GC{6B8B}{58A6}{1000}\GC{6BB5}{58FF}{1000}\GC{6BCD}{5933}{1000}\GC{6BD4}{5942}{1000}%
\GC{6C42}{59F2}{1000}\GC{6C4E}{5A06}{1000}\GC{6C7A}{5A4A}{1000}\GC{6CD5}{5ACE}{1000}\GC{6CE8}{5AF0}{1000}%
\GC{6D88}{5BD5}{1000}\GC{6DF7}{5C9C}{1000}\GC{6DFB}{5CA3}{1000}\GC{6E08}{5CB7}{1000}\GC{6E1B}{5CCE}{1000}%
\GC{6E80}{5D79}{1000}\GC{6E96}{5D96}{1000}\GC{6EC5}{5DF6}{1000}\GC{6F14}{5E8B}{1000}\GC{70B9}{61A0}{1000}%
\GC{7121}{625B}{1000}\GC{7136}{6285}{1000}\GC{7167}{62E8}{1000}\GC{7247}{64B4}{1000}\GC{7279}{6510}{1000}%
\GC{72EC}{65BB}{1000}\GC{732E}{6625}{1000}\GC{73FE}{676F}{1000}\GC{7406}{677C}{1000}\GC{74B0}{68AA}{1000}%
\GC{751F}{699F}{1000}\GC{7528}{69AB}{1000}\GC{754C}{69E1}{1000}\GC{7570}{6A1F}{1000}\GC{7573}{6A23}{1000}%
\GC{767A}{6C26}{1000}\GC{7684}{6C33}{1000}\GC{76EE}{6CD8}{1000}\GC{76F4}{6CE1}{1000}\GC{76F8}{6CE8}{1000}%
\GC{76FE}{6CF3}{1000}\GC{771F}{6D20}{1000}\GC{7740}{6D53}{1000}\GC{77DB}{6E5F}{1000}\GC{77E5}{6E73}{1000}%
\GC{77ED}{6E7E}{1000}\GC{7814}{6EBF}{1000}\GC{78BA}{6FAC}{1000}\GC{790E}{7044}{1000}\GC{793A}{7090}{1000}%
\GC{79C1}{7196}{1000}\GC{79F0}{71E1}{1000}\GC{79FB}{71EF}{1000}\GC{7A0B}{720A}{1000}\GC{7A2E}{724A}{1000}%
\GC{7A4D}{7289}{1000}\GC{7A76}{72D2}{1000}\GC{7A7A}{72DC}{1000}\GC{7ACB}{73AE}{1000}\GC{7AEF}{73F7}{1000}%
\GC{7B26}{745E}{1000}\GC{7B2C}{746C}{1000}\GC{7B49}{74A1}{1000}\GC{7B97}{7540}{1000}\GC{7C21}{7668}{1000}%
\GC{7C8B}{775B}{1000}\GC{7CFB}{784C}{1000}\GC{7D04}{785C}{1000}\GC{7D0D}{786F}{1000}\GC{7D14}{787E}{1000}%
\GC{7D1A}{788C}{1000}\GC{7D20}{789B}{1000}\GC{7D30}{78B7}{1000}\GC{7D42}{78D9}{1000}\GC{7D44}{78DD}{1000}%
\GC{7D50}{78F5}{1000}\GC{7D76}{7940}{1000}\GC{7D9A}{7988}{1000}\GC{7DDA}{7A17}{1000}\GC{7E01}{7A69}{1000}%
\GC{7E2E}{7ACA}{1000}\GC{7F6E}{7CCB}{1000}\GC{7FA4}{7D2E}{1000}\GC{7FA9}{7D36}{1000}\GC{8003}{7E12}{1000}%
\GC{8005}{7E16}{1000}\GC{80FD}{8006}{1000}\GC{81EA}{8205}{1000}\GC{81F4}{8219}{1000}\GC{822C}{8297}{1000}%
\GC{884C}{8F66}{1000}\GC{8853}{8F6F}{1000}\GC{8868}{8F90}{1000}\GC{88DC}{9068}{1000}\GC{8907}{90BE}{1000}%
\GC{8981}{91D0}{1000}\GC{898F}{91E8}{1000}\GC{89B3}{921D}{1000}\GC{89E3}{926E}{1000}\GC{8A00}{92A7}{1000}%
\GC{8A18}{92D7}{1000}\GC{8A31}{9309}{1000}\GC{8A3C}{931E}{1000}\GC{8A8D}{93C0}{1000}\GC{8A98}{93D7}{1000}%
\GC{8AAC}{9404}{1000}\GC{8AB2}{9410}{1000}\GC{8ACB}{9441}{1000}\GC{8AD6}{945C}{1000}\GC{8B58}{9581}{1000}%
\GC{8C61}{9704}{1000}\GC{8CA0}{9777}{1000}\GC{8CEA}{97EC}{1000}\GC{8D70}{98A6}{1000}\GC{8D77}{98AF}{1000}%
\GC{8D85}{98C3}{1000}\GC{8D8A}{98C8}{1000}\GC{8DB3}{9909}{1000}\GC{8EAB}{9AB0}{1000}\GC{8EE2}{9B07}{1000}%
\GC{8F03}{9B33}{1000}\GC{8FF0}{9CED}{1000}\GC{9001}{9D1C}{1000}\GC{9006}{9D2B}{1000}\GC{9010}{9D43}{1000}%
\GC{901A}{9D5F}{1000}\GC{9023}{9D7D}{1000}\GC{904D}{9DE4}{1000}\GC{904E}{9DE8}{1000}\GC{9054}{9DFC}{1000}%
\GC{9055}{9DFF}{1000}\GC{9069}{9E35}{1000}\GC{9078}{9E5F}{1000}\GC{9084}{9E83}{1000}\GC{90E8}{9F27}{1000}%
\GC{914D}{9FE5}{1000}\GC{91C8}{A0FF}{1000}\GC{91CD}{A106}{1000}\GC{91CF}{A108}{1000}\GC{92ED}{A328}{1000}%
\GC{9396}{A477}{1000}\GC{9577}{A74E}{1000}\GC{9589}{A765}{1000}\GC{958B}{A767}{1000}\GC{9593}{A774}{1000}%
\GlyphSourceBegin{JPI}{1}{LBWVZC+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
23 beginbfchar
<A78A> <95A2>
<A87E> <9650>
<A89C> <9664>
<A8EA> <968E>
<A8ED> <968F>
<A8FD> <9699>
<A900> <969B>
<A957> <96C6>
<A995> <96E2>
<A9BA> <96F6>
<AA9C> <975E>
<AAAB> <9762>
<ABBB> <9801>
<ABC1> <9805>
<ABC2> <9806>
<ABDB> <9818>
<AC2D> <984C>
<AC49> <985E>
<B0D5> <9AD8>
<E6AE> <FF08>
<E6AF> <FF09>
<E6C0> <FF1A>
<E6C1> <FF1B>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{95A2}{A78A}{1000}\GC{9650}{A87E}{1000}\GC{9664}{A89C}{1000}\GC{968E}{A8EA}{1000}\GC{968F}{A8ED}{1000}%
\GC{9699}{A8FD}{1000}\GC{969B}{A900}{1000}\GC{96C6}{A957}{1000}\GC{96E2}{A995}{1000}\GC{96F6}{A9BA}{1000}%
\GC{975E}{AA9C}{1000}\GC{9762}{AAAB}{1000}\GC{9801}{ABBB}{1000}\GC{9805}{ABC1}{1000}\GC{9806}{ABC2}{1000}%
\GC{9818}{ABDB}{1000}\GC{984C}{AC2D}{1000}\GC{985E}{AC49}{1000}\GC{9AD8}{B0D5}{1000}\GC{FF08}{E6AE}{1000}%
\GC{FF09}{E6AF}{1000}\GC{FF1A}{E6C0}{1000}\GC{FF1B}{E6C1}{1000}%

\GlyphSourceBegin{JPS}{0}{ZGNWVU+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
27 beginbfchar
<05DE> <306B>
<05E1> <306E>
<05FB> <3088>
<05FE> <308B>
<0613> <30A2>
<0615> <30A4>
<0628> <30B7>
<0635> <30C4>
<063A> <30C9>
<065E> <30ED>
<2E09> <539F>
<2E98> <53F7>
<4E43> <6587>
<4EFC> <65E5>
<5116> <672C>
<57DF> <6B21>
<69AB> <7528>
<6CD8> <76EE>
<785C> <7D04>
<7DFE> <7FFB>
<91D0> <8981>
<92D7> <8A18>
<930C> <8A33>
<93E4> <8A9E>
<945C> <8AD6>
<A957> <96C6>
<ABBB> <9801>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{306B}{05DE}{1000}\GC{306E}{05E1}{1000}\GC{3088}{05FB}{1000}\GC{308B}{05FE}{1000}\GC{30A2}{0613}{1000}%
\GC{30A4}{0615}{1000}\GC{30B7}{0628}{1000}\GC{30C4}{0635}{1000}\GC{30C9}{063A}{1000}\GC{30ED}{065E}{1000}%
\GC{539F}{2E09}{1000}\GC{53F7}{2E98}{1000}\GC{6587}{4E43}{1000}\GC{65E5}{4EFC}{1000}\GC{672C}{5116}{1000}%
\GC{6B21}{57DF}{1000}\GC{7528}{69AB}{1000}\GC{76EE}{6CD8}{1000}\GC{7D04}{785C}{1000}\GC{7FFB}{7DFE}{1000}%
\GC{8981}{91D0}{1000}\GC{8A18}{92D7}{1000}\GC{8A33}{930C}{1000}\GC{8A9E}{93E4}{1000}\GC{8AD6}{945C}{1000}%
\GC{96C6}{A957}{1000}\GC{9801}{ABBB}{1000}%

\GlyphSourceBegin{KR}{0}{PTYKJX+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{1790 [966] 47546 [966] 47547 [966] 47550 [966] 47554 [966] 47562 [966] 47564 [966] 47566 [966] 47567 [966] 47568 [966] 47571 [966] 47574 [966] 47658 [966] 47662 [966] 47666 [966] 47674 [966] 47677 [966] 47683 [966] 47686 [966] 47690 [966] 47706 [966] 47714 [966] 47715 [966] 47716 [966] 47718 [966] 47722 [966] 47731 [966] 47734 [966] 47735 [966] 47742 [966] 47761 [966] 47770 [966] 47771 [966] 47774 [966] 47777 [966] 47778 [966] 47787 [966] 47789 [966] 47791 [966] 47798 [966] 47802 [966] 47806 [966] 47854 [966] 47882 [966] 47910 [966] 47911 [966] 47914 [966] 47942 [966] 47994 [966] 48022 [966] 48050 [966] 48051 [966] 48054 [966] 48058 [966] 48066 [966] 48067 [966] 48069 [966] 48071 [966] 48106 [966] 48110 [966] 48114 [966] 48122 [966] 48125 [966] 48132 [966] 48134 [966] 48151 [966] 48265 [966] 48274 [966] 48358 [966] 48359 [966] 48366 [966] 48375 [966] 48414 [966] 48498 [966] 48502 [966] 48506 [966] 48514 [966] 48526 [966] 48582 [966] 48586 [966] 48598 [966] 48638 [966] 48642 [966] 48644 [966] 48646 [966] 48654 [966] 48663 [966] 48722 [966] 48726 [966] 48730 [966] 48738 [966] 48739 [966] 48741 [966] 48742 [966] 48744 [966] 48747 [966] 48749 [966] 48750 [966] 48754 [966] 48758 [966] 48766 [966] 48770 [966] 48778 [966] 48834 [966] 48842 [966] 48845 [966] 48850 [966] 48861 [966] 48862 [966] 48894 [966] 48906 [966] 48910 [966] 48946 [966] 48950 [966] 48972 [966] 48973 [966] 49030 [966] 49086 [966] 49090 [966] 49094 [966] 49102 [966] 49105 [966] 49170 [966] 49174 [966] 49226 [966] 49230 [966] 49234 [966] 49247 [966] 49282 [966] 49286 [966] 49290 [966] 49298 [966] 49310 [966] 49314 [966] 49317 [966] 49318 [966] 49319 [966] 49320 [966] 49326 [966] 49327 [966] 49331 [966] 49337 [966] 49338 [966] 49357 [966] 49422 [966] 49423 [966] 49426 [966] 49430 [966] 49433 [966] 49441 [966] 49448 [966] 49450 [966] 49534 [966] 49535 [966] 49538 [966] 49542 [966] 49555 [966] 49618 [966] 49622 [966] 49626 [966] 49634 [966] 49674 [966] 49678 [966] 49682 [966] 49690 [966] 49758 [966] 49794 [966] 49814 [966] 49815 [966] 49818 [966] 49822 [966] 49824 [966] 49831 [966] 49833 [966] 49835 [966] 49870 [966] 49871 [966] 49898 [966] 49906 [966] 49926 [966] 50010 [966] 50014 [966] 50018 [966] 50037 [966] 50038 [966] 50122 [966] 50123 [966] 50262 [966] 50406 [966] 50418 [966] 50421 [966] 50462 [966] 50486 [966] 50487 [966] 50490 [966] 50502 [966] 50507 [966] 50514 [966] 50535 [966] 50543 [966] 50563 [966] 50598 [966] 50602 [966] 50614 [966] 50615 [966] 50618 [966] 50625 [966] 50626 [966] 50627 [966] 50654 [966] 50655 [966] 50658 [966] 50662 [966] 50670 [966] 50671 [966] 50673 [966] 50674 [966] 50675 [966] 50682 [966] 50710 [966] 50711 [966] 50714 [966] 50727 [966] 50729 [966] 50822 [966] 50850 [966] 50854 [966] 50858 [966] 50866 [966] 50962 [966] 50970 [966] 50990 [966] 50994 [966] 50998 [966] 51006 [966] 51046 [966] 51050 [966] 51054 [966] 51062 [966] 51063 [966] 51074 [966] 51075 [966] 51078 [966] 51080 [966] 51082 [966] 51095 [966] 51096 [966] 51099 [966] 51102 [966] 51106 [966] 51124 [966] 51186 [966] 51190 [966] 51202 [966] 51214 [966] 51242 [966] 51243 [966] 51246 [966] 51250 [966] 51263 [966] 51265 [966] 51298 [966] 51299 [966] 51301 [966] 51317 [966] 51438 [966] 51439 [966] 51440 [966] 51442 [966] 51445 [966] 51446 [966] 51522 [966] 51578 [966] 51634 [966] 51642 [966] 51657 [966] 51662 [966] 51663 [966] 51664 [966] 51666 [966] 51669 [966] 51670 [966] 51671 [966] 51673 [966] 51683 [966] 51690 [966] 51691 [966] 51774 [966] 51778 [966] 51790 [966] 51791 [966] 51793 [966] 51803 [966] 51831 [966] 51834 [966] 51838 [966] 51851 [966] 51886 [966] 51887 [966] 51890 [966] 51894 [966] 51902 [966] 52026 [966] 52030 [966] 52034 [966] 52051 [966] 52222 [966] 52226 [966] 52244 [966] 52250 [966] 52278 [966] 52286 [966] 52618 [966] 52838 [966] 52842 [966] 52846 [966] 52854 [966] 52859 [966] 52866 [966] 52887 [966] 52950 [966] 52951 [966] 52952 [966] 52954 [966] 52958 [966] 52967 [966] 52969 [966] 52970 [966] 52971 [966] 52978 [966] 52982 [966] 52994 [966] 52997 [966] 53010 [966] 53062 [966] 53063 [966] 53066 [966] 53118 [966] 53202 [966] 53203 [966] 53206 [966] 53210 [966] 53303 [966] 53342 [966] 53350 [966] 53361 [966] 53363 [966] 53398 [966] 53399 [966] 53402 [966] 53406 [966] 53414 [966] 53447 [966] 53538 [966] 53558 [966] 53930 [966] 53934 [966] 53938 [966] 53987 [966] 53990 [966] 54014 [966] 54015 [966] 54018 [966] 54020 [966] 54022 [966] 54030 [966] 54034 [966] 54040 [966] 54042 [966] 54070 [966] 54071 [966] 54091 [966] 54126 [966] 54130 [966] 54133 [966] 54134 [966] 54142 [966] 54144 [966] 54145 [966] 54146 [966] 54154 [966] 54182 [966] 54183 [966] 54186 [966] 54190 [966] 54202 [966] 54203 [966] 54208 [966] 54210 [966] 54229 [966] 54238 [966] 54242 [966] 54246 [966] 54248 [966] 54253 [966] 54254 [966] 54266 [966] 54270 [966] 54286 [966] 54294 [966] 54322 [966] 54326 [966] 54350 [966] 54371 [966] 54378 [966] 54379 [966] 54382 [966] 54386 [966] 54394 [966] 54397 [966] 54406 [966] 54410 [966] 54414 [966] 54426 [966] 54462 [966] 54481 [966] 54490 [966] 54509 [966] 54511 [966] 54518 [966] 54522 [966] 54526 [966] 54534 [966] 54539 [966] 54546 [966] 54574 [966] 54575 [966] 54578 [966] 54582 [966] 54583 [966] 54589 [966] 54590 [966] 54591 [966] 54593 [966] 54594 [966] 54595 [966] 54602 [966] 54603 [966] 54606 [966] 54610 [966] 54619 [966] 54623 [966] 54630 [966] 54651 [966] 54714 [966] 54715 [966] 54718 [966] 54722 [966] 54730 [966] 54731 [966]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<06FE> <318D>
<B9BA> <AC00>
<B9BB> <AC01>
<B9BE> <AC04>
<B9C2> <AC08>
<B9CA> <AC10>
<B9CC> <AC12>
<B9CE> <AC14>
<B9CF> <AC15>
<B9D0> <AC16>
<B9D3> <AC19>
<B9D6> <AC1C>
<BA2A> <AC70>
<BA2E> <AC74>
<BA32> <AC78>
<BA3A> <AC80>
<BA3D> <AC83>
<BA43> <AC89>
<BA46> <AC8C>
<BA4A> <AC90>
<BA5A> <ACA0>
<BA62> <ACA8>
<BA63> <ACA9>
<BA64> <ACAA>
<BA66> <ACAC>
<BA6A> <ACB0>
<BA73> <ACB9>
<BA76> <ACBC>
<BA77> <ACBD>
<BA7E> <ACC4>
<BA91> <ACD7>
<BA9A> <ACE0>
<BA9B> <ACE1>
<BA9E> <ACE4>
<BAA1> <ACE7>
<BAA2> <ACE8>
<BAAB> <ACF1>
<BAAD> <ACF3>
<BAAF> <ACF5>
<BAB6> <ACFC>
<BABA> <AD00>
<BABE> <AD04>
<BAEE> <AD34>
<BB0A> <AD50>
<BB26> <AD6C>
<BB27> <AD6D>
<BB2A> <AD70>
<BB46> <AD8C>
<BB7A> <ADC0>
<BB96> <ADDC>
<BBB2> <ADF8>
<BBB3> <ADF9>
<BBB6> <ADFC>
<BBBA> <AE00>
<BBC2> <AE08>
<BBC3> <AE09>
<BBC5> <AE0B>
<BBC7> <AE0D>
<BBEA> <AE30>
<BBEE> <AE34>
<BBF2> <AE38>
<BBFA> <AE40>
<BBFD> <AE43>
<BC04> <AE4A>
<BC06> <AE4C>
<BC17> <AE5D>
<BC89> <AECF>
<BC92> <AED8>
<BCE6> <AF2C>
<BCE7> <AF2D>
<BCEE> <AF34>
<BCF7> <AF3D>
<BD1E> <AF64>
<BD72> <AFB8>
<BD76> <AFBC>
<BD7A> <AFC0>
<BD82> <AFC8>
<BD8E> <AFD4>
<BDC6> <B00C>
<BDCA> <B010>
<BDD6> <B01C>
<BDFE> <B044>
<BE02> <B048>
<BE04> <B04A>
<BE06> <B04C>
<BE0E> <B054>
<BE17> <B05D>
<BE52> <B098>
<BE56> <B09C>
<BE5A> <B0A0>
<BE62> <B0A8>
<BE63> <B0A9>
<BE65> <B0AB>
<BE66> <B0AC>
<BE68> <B0AE>
<BE6B> <B0B1>
<BE6D> <B0B3>
<BE6E> <B0B4>
<BE72> <B0B8>
<BE76> <B0BC>
endbfchar
100 beginbfchar
<BE7E> <B0C4>
<BE82> <B0C8>
<BE8A> <B0D0>
<BEC2> <B108>
<BECA> <B110>
<BECD> <B113>
<BED2> <B118>
<BEDD> <B123>
<BEDE> <B124>
<BEFE> <B144>
<BF0A> <B150>
<BF0E> <B154>
<BF32> <B178>
<BF36> <B17C>
<BF4C> <B192>
<BF4D> <B193>
<BF86> <B1CC>
<BFBE> <B204>
<BFC2> <B208>
<BFC6> <B20C>
<BFCE> <B214>
<BFD1> <B217>
<C012> <B258>
<C016> <B25C>
<C04A> <B290>
<C04E> <B294>
<C052> <B298>
<C05F> <B2A5>
<C082> <B2C8>
<C086> <B2CC>
<C08A> <B2D0>
<C092> <B2D8>
<C09E> <B2E4>
<C0A2> <B2E8>
<C0A5> <B2EB>
<C0A6> <B2EC>
<C0A7> <B2ED>
<C0A8> <B2EE>
<C0AE> <B2F4>
<C0AF> <B2F5>
<C0B3> <B2F9>
<C0B9> <B2FF>
<C0BA> <B300>
<C0CD> <B313>
<C10E> <B354>
<C10F> <B355>
<C112> <B358>
<C116> <B35C>
<C119> <B35F>
<C121> <B367>
<C128> <B36E>
<C12A> <B370>
<C17E> <B3C4>
<C17F> <B3C5>
<C182> <B3C8>
<C186> <B3CC>
<C193> <B3D9>
<C1D2> <B418>
<C1D6> <B41C>
<C1DA> <B420>
<C1E2> <B428>
<C20A> <B450>
<C20E> <B454>
<C212> <B458>
<C21A> <B460>
<C25E> <B4A4>
<C282> <B4C8>
<C296> <B4DC>
<C297> <B4DD>
<C29A> <B4E0>
<C29E> <B4E4>
<C2A0> <B4E6>
<C2A7> <B4ED>
<C2A9> <B4EF>
<C2AB> <B4F1>
<C2CE> <B514>
<C2CF> <B515>
<C2EA> <B530>
<C2F2> <B538>
<C306> <B54C>
<C35A> <B5A0>
<C35E> <B5A4>
<C362> <B5A8>
<C375> <B5BB>
<C376> <B5BC>
<C3CA> <B610>
<C3CB> <B611>
<C456> <B69C>
<C4E6> <B72C>
<C4F2> <B738>
<C4F5> <B73B>
<C51E> <B764>
<C536> <B77C>
<C537> <B77D>
<C53A> <B780>
<C546> <B78C>
<C54B> <B791>
<C552> <B798>
<C567> <B7AD>
<C56F> <B7B5>
endbfchar
100 beginbfchar
<C583> <B7C9>
<C5A6> <B7EC>
<C5AA> <B7F0>
<C5B6> <B7FC>
<C5B7> <B7FD>
<C5BA> <B800>
<C5C1> <B807>
<C5C2> <B808>
<C5C3> <B809>
<C5DE> <B824>
<C5DF> <B825>
<C5E2> <B828>
<C5E6> <B82C>
<C5EE> <B834>
<C5EF> <B835>
<C5F1> <B837>
<C5F2> <B838>
<C5F3> <B839>
<C5FA> <B840>
<C616> <B85C>
<C617> <B85D>
<C61A> <B860>
<C627> <B86D>
<C629> <B86F>
<C686> <B8CC>
<C6A2> <B8E8>
<C6A6> <B8EC>
<C6AA> <B8F0>
<C6B2> <B8F8>
<C712> <B958>
<C71A> <B960>
<C72E> <B974>
<C732> <B978>
<C736> <B97C>
<C73E> <B984>
<C766> <B9AC>
<C76A> <B9B0>
<C76E> <B9B4>
<C776> <B9BC>
<C777> <B9BD>
<C782> <B9C8>
<C783> <B9C9>
<C786> <B9CC>
<C788> <B9CE>
<C78A> <B9D0>
<C797> <B9DD>
<C798> <B9DE>
<C79B> <B9E1>
<C79E> <B9E4>
<C7A2> <B9E8>
<C7B4> <B9FA>
<C7F2> <BA38>
<C7F6> <BA3C>
<C802> <BA48>
<C80E> <BA54>
<C82A> <BA70>
<C82B> <BA71>
<C82E> <BA74>
<C832> <BA78>
<C83F> <BA85>
<C841> <BA87>
<C862> <BAA8>
<C863> <BAA9>
<C865> <BAAB>
<C875> <BABB>
<C8EE> <BB34>
<C8EF> <BB35>
<C8F0> <BB36>
<C8F2> <BB38>
<C8F5> <BB3B>
<C8F6> <BB3C>
<C942> <BB88>
<C97A> <BBC0>
<C9B2> <BBF8>
<C9BA> <BC00>
<C9C9> <BC0F>
<C9CE> <BC14>
<C9CF> <BC15>
<C9D0> <BC16>
<C9D2> <BC18>
<C9D5> <BC1B>
<C9D6> <BC1C>
<C9D7> <BC1D>
<C9D9> <BC1F>
<C9E3> <BC29>
<C9EA> <BC30>
<C9EB> <BC31>
<CA3E> <BC84>
<CA42> <BC88>
<CA4E> <BC94>
<CA4F> <BC95>
<CA51> <BC97>
<CA5B> <BCA1>
<CA77> <BCBD>
<CA7A> <BCC0>
<CA7E> <BCC4>
<CA8B> <BCD1>
<CAAE> <BCF4>
<CAAF> <BCF5>
<CAB2> <BCF8>
endbfchar
100 beginbfchar
<CAB6> <BCFC>
<CABE> <BD04>
<CB3A> <BD80>
<CB3E> <BD84>
<CB42> <BD88>
<CB53> <BD99>
<CBFE> <BE44>
<CC02> <BE48>
<CC14> <BE5A>
<CC1A> <BE60>
<CC36> <BE7C>
<CC3E> <BE84>
<CD8A> <BFD0>
<CE66> <C0AC>
<CE6A> <C0B0>
<CE6E> <C0B4>
<CE76> <C0BC>
<CE7B> <C0C1>
<CE82> <C0C8>
<CE97> <C0DD>
<CED6> <C11C>
<CED7> <C11D>
<CED8> <C11E>
<CEDA> <C120>
<CEDE> <C124>
<CEE7> <C12D>
<CEE9> <C12F>
<CEEA> <C130>
<CEEB> <C131>
<CEF2> <C138>
<CEF6> <C13C>
<CF02> <C148>
<CF05> <C14B>
<CF12> <C158>
<CF46> <C18C>
<CF47> <C18D>
<CF4A> <C190>
<CF7E> <C1C4>
<CFD2> <C218>
<CFD3> <C219>
<CFD6> <C21C>
<CFDA> <C220>
<D037> <C27D>
<D05E> <C2A4>
<D066> <C2AC>
<D071> <C2B7>
<D073> <C2B9>
<D096> <C2DC>
<D097> <C2DD>
<D09A> <C2E0>
<D09E> <C2E4>
<D0A6> <C2EC>
<D0C7> <C30D>
<D122> <C368>
<D136> <C37C>
<D2AA> <C4F0>
<D2AE> <C4F4>
<D2B2> <C4F8>
<D2E3> <C529>
<D2E6> <C52C>
<D2FE> <C544>
<D2FF> <C545>
<D302> <C548>
<D304> <C54A>
<D306> <C54C>
<D30E> <C554>
<D312> <C558>
<D318> <C55E>
<D31A> <C560>
<D336> <C57C>
<D337> <C57D>
<D34B> <C591>
<D36E> <C5B4>
<D372> <C5B8>
<D375> <C5BB>
<D376> <C5BC>
<D37E> <C5C4>
<D380> <C5C6>
<D381> <C5C7>
<D382> <C5C8>
<D38A> <C5D0>
<D3A6> <C5EC>
<D3A7> <C5ED>
<D3AA> <C5F0>
<D3AE> <C5F4>
<D3BA> <C600>
<D3BB> <C601>
<D3C0> <C606>
<D3C2> <C608>
<D3D5> <C61B>
<D3DE> <C624>
<D3E2> <C628>
<D3E6> <C62C>
<D3E8> <C62E>
<D3ED> <C633>
<D3EE> <C634>
<D3FA> <C640>
<D3FE> <C644>
<D40E> <C654>
<D416> <C65C>
endbfchar
50 beginbfchar
<D432> <C678>
<D436> <C67C>
<D44E> <C694>
<D463> <C6A9>
<D46A> <C6B0>
<D46B> <C6B1>
<D46E> <C6B4>
<D472> <C6B8>
<D47A> <C6C0>
<D47D> <C6C3>
<D486> <C6CC>
<D48A> <C6D0>
<D48E> <C6D4>
<D49A> <C6E0>
<D4BE> <C704>
<D4D1> <C717>
<D4DA> <C720>
<D4ED> <C733>
<D4EF> <C735>
<D4F6> <C73C>
<D4FA> <C740>
<D4FE> <C744>
<D506> <C74C>
<D50B> <C751>
<D512> <C758>
<D52E> <C774>
<D52F> <C775>
<D532> <C778>
<D536> <C77C>
<D537> <C77D>
<D53D> <C783>
<D53E> <C784>
<D53F> <C785>
<D541> <C787>
<D542> <C788>
<D543> <C789>
<D54A> <C790>
<D54B> <C791>
<D54E> <C794>
<D552> <C798>
<D55B> <C7A1>
<D55F> <C7A5>
<D566> <C7AC>
<D57B> <C7C1>
<D5BA> <C800>
<D5BB> <C801>
<D5BE> <C804>
<D5C2> <C808>
<D5CA> <C810>
<D5CB> <C811>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{318D}{06FE}{966}\GC{AC00}{B9BA}{966}\GC{AC01}{B9BB}{966}\GC{AC04}{B9BE}{966}\GC{AC08}{B9C2}{966}%
\GC{AC10}{B9CA}{966}\GC{AC12}{B9CC}{966}\GC{AC14}{B9CE}{966}\GC{AC15}{B9CF}{966}\GC{AC16}{B9D0}{966}%
\GC{AC19}{B9D3}{966}\GC{AC1C}{B9D6}{966}\GC{AC70}{BA2A}{966}\GC{AC74}{BA2E}{966}\GC{AC78}{BA32}{966}%
\GC{AC80}{BA3A}{966}\GC{AC83}{BA3D}{966}\GC{AC89}{BA43}{966}\GC{AC8C}{BA46}{966}\GC{AC90}{BA4A}{966}%
\GC{ACA0}{BA5A}{966}\GC{ACA8}{BA62}{966}\GC{ACA9}{BA63}{966}\GC{ACAA}{BA64}{966}\GC{ACAC}{BA66}{966}%
\GC{ACB0}{BA6A}{966}\GC{ACB9}{BA73}{966}\GC{ACBC}{BA76}{966}\GC{ACBD}{BA77}{966}\GC{ACC4}{BA7E}{966}%
\GC{ACD7}{BA91}{966}\GC{ACE0}{BA9A}{966}\GC{ACE1}{BA9B}{966}\GC{ACE4}{BA9E}{966}\GC{ACE7}{BAA1}{966}%
\GC{ACE8}{BAA2}{966}\GC{ACF1}{BAAB}{966}\GC{ACF3}{BAAD}{966}\GC{ACF5}{BAAF}{966}\GC{ACFC}{BAB6}{966}%
\GC{AD00}{BABA}{966}\GC{AD04}{BABE}{966}\GC{AD34}{BAEE}{966}\GC{AD50}{BB0A}{966}\GC{AD6C}{BB26}{966}%
\GC{AD6D}{BB27}{966}\GC{AD70}{BB2A}{966}\GC{AD8C}{BB46}{966}\GC{ADC0}{BB7A}{966}\GC{ADDC}{BB96}{966}%
\GC{ADF8}{BBB2}{966}\GC{ADF9}{BBB3}{966}\GC{ADFC}{BBB6}{966}\GC{AE00}{BBBA}{966}\GC{AE08}{BBC2}{966}%
\GC{AE09}{BBC3}{966}\GC{AE0B}{BBC5}{966}\GC{AE0D}{BBC7}{966}\GC{AE30}{BBEA}{966}\GC{AE34}{BBEE}{966}%
\GC{AE38}{BBF2}{966}\GC{AE40}{BBFA}{966}\GC{AE43}{BBFD}{966}\GC{AE4A}{BC04}{966}\GC{AE4C}{BC06}{966}%
\GC{AE5D}{BC17}{966}\GC{AECF}{BC89}{966}\GC{AED8}{BC92}{966}\GC{AF2C}{BCE6}{966}\GC{AF2D}{BCE7}{966}%
\GC{AF34}{BCEE}{966}\GC{AF3D}{BCF7}{966}\GC{AF64}{BD1E}{966}\GC{AFB8}{BD72}{966}\GC{AFBC}{BD76}{966}%
\GC{AFC0}{BD7A}{966}\GC{AFC8}{BD82}{966}\GC{AFD4}{BD8E}{966}\GC{B00C}{BDC6}{966}\GC{B010}{BDCA}{966}%
\GC{B01C}{BDD6}{966}\GC{B044}{BDFE}{966}\GC{B048}{BE02}{966}\GC{B04A}{BE04}{966}\GC{B04C}{BE06}{966}%
\GC{B054}{BE0E}{966}\GC{B05D}{BE17}{966}\GC{B098}{BE52}{966}\GC{B09C}{BE56}{966}\GC{B0A0}{BE5A}{966}%
\GC{B0A8}{BE62}{966}\GC{B0A9}{BE63}{966}\GC{B0AB}{BE65}{966}\GC{B0AC}{BE66}{966}\GC{B0AE}{BE68}{966}%
\GC{B0B1}{BE6B}{966}\GC{B0B3}{BE6D}{966}\GC{B0B4}{BE6E}{966}\GC{B0B8}{BE72}{966}\GC{B0BC}{BE76}{966}%
\GC{B0C4}{BE7E}{966}\GC{B0C8}{BE82}{966}\GC{B0D0}{BE8A}{966}\GC{B108}{BEC2}{966}\GC{B110}{BECA}{966}%
\GC{B113}{BECD}{966}\GC{B118}{BED2}{966}\GC{B123}{BEDD}{966}\GC{B124}{BEDE}{966}\GC{B144}{BEFE}{966}%
\GC{B150}{BF0A}{966}\GC{B154}{BF0E}{966}\GC{B178}{BF32}{966}\GC{B17C}{BF36}{966}\GC{B192}{BF4C}{966}%
\GC{B193}{BF4D}{966}\GC{B1CC}{BF86}{966}\GC{B204}{BFBE}{966}\GC{B208}{BFC2}{966}\GC{B20C}{BFC6}{966}%
\GC{B214}{BFCE}{966}\GC{B217}{BFD1}{966}\GC{B258}{C012}{966}\GC{B25C}{C016}{966}\GC{B290}{C04A}{966}%
\GC{B294}{C04E}{966}\GC{B298}{C052}{966}\GC{B2A5}{C05F}{966}\GC{B2C8}{C082}{966}\GC{B2CC}{C086}{966}%
\GC{B2D0}{C08A}{966}\GC{B2D8}{C092}{966}\GC{B2E4}{C09E}{966}\GC{B2E8}{C0A2}{966}\GC{B2EB}{C0A5}{966}%
\GC{B2EC}{C0A6}{966}\GC{B2ED}{C0A7}{966}\GC{B2EE}{C0A8}{966}\GC{B2F4}{C0AE}{966}\GC{B2F5}{C0AF}{966}%
\GC{B2F9}{C0B3}{966}\GC{B2FF}{C0B9}{966}\GC{B300}{C0BA}{966}\GC{B313}{C0CD}{966}\GC{B354}{C10E}{966}%
\GC{B355}{C10F}{966}\GC{B358}{C112}{966}\GC{B35C}{C116}{966}\GC{B35F}{C119}{966}\GC{B367}{C121}{966}%
\GC{B36E}{C128}{966}\GC{B370}{C12A}{966}\GC{B3C4}{C17E}{966}\GC{B3C5}{C17F}{966}\GC{B3C8}{C182}{966}%
\GC{B3CC}{C186}{966}\GC{B3D9}{C193}{966}\GC{B418}{C1D2}{966}\GC{B41C}{C1D6}{966}\GC{B420}{C1DA}{966}%
\GC{B428}{C1E2}{966}\GC{B450}{C20A}{966}\GC{B454}{C20E}{966}\GC{B458}{C212}{966}\GC{B460}{C21A}{966}%
\GC{B4A4}{C25E}{966}\GC{B4C8}{C282}{966}\GC{B4DC}{C296}{966}\GC{B4DD}{C297}{966}\GC{B4E0}{C29A}{966}%
\GC{B4E4}{C29E}{966}\GC{B4E6}{C2A0}{966}\GC{B4ED}{C2A7}{966}\GC{B4EF}{C2A9}{966}\GC{B4F1}{C2AB}{966}%
\GC{B514}{C2CE}{966}\GC{B515}{C2CF}{966}\GC{B530}{C2EA}{966}\GC{B538}{C2F2}{966}\GC{B54C}{C306}{966}%
\GC{B5A0}{C35A}{966}\GC{B5A4}{C35E}{966}\GC{B5A8}{C362}{966}\GC{B5BB}{C375}{966}\GC{B5BC}{C376}{966}%
\GC{B610}{C3CA}{966}\GC{B611}{C3CB}{966}\GC{B69C}{C456}{966}\GC{B72C}{C4E6}{966}\GC{B738}{C4F2}{966}%
\GC{B73B}{C4F5}{966}\GC{B764}{C51E}{966}\GC{B77C}{C536}{966}\GC{B77D}{C537}{966}\GC{B780}{C53A}{966}%
\GC{B78C}{C546}{966}\GC{B791}{C54B}{966}\GC{B798}{C552}{966}\GC{B7AD}{C567}{966}\GC{B7B5}{C56F}{966}%
\GC{B7C9}{C583}{966}\GC{B7EC}{C5A6}{966}\GC{B7F0}{C5AA}{966}\GC{B7FC}{C5B6}{966}\GC{B7FD}{C5B7}{966}%
\GC{B800}{C5BA}{966}\GC{B807}{C5C1}{966}\GC{B808}{C5C2}{966}\GC{B809}{C5C3}{966}\GC{B824}{C5DE}{966}%
\GC{B825}{C5DF}{966}\GC{B828}{C5E2}{966}\GC{B82C}{C5E6}{966}\GC{B834}{C5EE}{966}\GC{B835}{C5EF}{966}%
\GC{B837}{C5F1}{966}\GC{B838}{C5F2}{966}\GC{B839}{C5F3}{966}\GC{B840}{C5FA}{966}\GC{B85C}{C616}{966}%
\GC{B85D}{C617}{966}\GC{B860}{C61A}{966}\GC{B86D}{C627}{966}\GC{B86F}{C629}{966}\GC{B8CC}{C686}{966}%
\GC{B8E8}{C6A2}{966}\GC{B8EC}{C6A6}{966}\GC{B8F0}{C6AA}{966}\GC{B8F8}{C6B2}{966}\GC{B958}{C712}{966}%
\GC{B960}{C71A}{966}\GC{B974}{C72E}{966}\GC{B978}{C732}{966}\GC{B97C}{C736}{966}\GC{B984}{C73E}{966}%
\GC{B9AC}{C766}{966}\GC{B9B0}{C76A}{966}\GC{B9B4}{C76E}{966}\GC{B9BC}{C776}{966}\GC{B9BD}{C777}{966}%
\GC{B9C8}{C782}{966}\GC{B9C9}{C783}{966}\GC{B9CC}{C786}{966}\GC{B9CE}{C788}{966}\GC{B9D0}{C78A}{966}%
\GC{B9DD}{C797}{966}\GC{B9DE}{C798}{966}\GC{B9E1}{C79B}{966}\GC{B9E4}{C79E}{966}\GC{B9E8}{C7A2}{966}%
\GC{B9FA}{C7B4}{966}\GC{BA38}{C7F2}{966}\GC{BA3C}{C7F6}{966}\GC{BA48}{C802}{966}\GC{BA54}{C80E}{966}%
\GC{BA70}{C82A}{966}\GC{BA71}{C82B}{966}\GC{BA74}{C82E}{966}\GC{BA78}{C832}{966}\GC{BA85}{C83F}{966}%
\GC{BA87}{C841}{966}\GC{BAA8}{C862}{966}\GC{BAA9}{C863}{966}\GC{BAAB}{C865}{966}\GC{BABB}{C875}{966}%
\GC{BB34}{C8EE}{966}\GC{BB35}{C8EF}{966}\GC{BB36}{C8F0}{966}\GC{BB38}{C8F2}{966}\GC{BB3B}{C8F5}{966}%
\GC{BB3C}{C8F6}{966}\GC{BB88}{C942}{966}\GC{BBC0}{C97A}{966}\GC{BBF8}{C9B2}{966}\GC{BC00}{C9BA}{966}%
\GC{BC0F}{C9C9}{966}\GC{BC14}{C9CE}{966}\GC{BC15}{C9CF}{966}\GC{BC16}{C9D0}{966}\GC{BC18}{C9D2}{966}%
\GC{BC1B}{C9D5}{966}\GC{BC1C}{C9D6}{966}\GC{BC1D}{C9D7}{966}\GC{BC1F}{C9D9}{966}\GC{BC29}{C9E3}{966}%
\GC{BC30}{C9EA}{966}\GC{BC31}{C9EB}{966}\GC{BC84}{CA3E}{966}\GC{BC88}{CA42}{966}\GC{BC94}{CA4E}{966}%
\GC{BC95}{CA4F}{966}\GC{BC97}{CA51}{966}\GC{BCA1}{CA5B}{966}\GC{BCBD}{CA77}{966}\GC{BCC0}{CA7A}{966}%
\GC{BCC4}{CA7E}{966}\GC{BCD1}{CA8B}{966}\GC{BCF4}{CAAE}{966}\GC{BCF5}{CAAF}{966}\GC{BCF8}{CAB2}{966}%
\GC{BCFC}{CAB6}{966}\GC{BD04}{CABE}{966}\GC{BD80}{CB3A}{966}\GC{BD84}{CB3E}{966}\GC{BD88}{CB42}{966}%
\GC{BD99}{CB53}{966}\GC{BE44}{CBFE}{966}\GC{BE48}{CC02}{966}\GC{BE5A}{CC14}{966}\GC{BE60}{CC1A}{966}%
\GC{BE7C}{CC36}{966}\GC{BE84}{CC3E}{966}\GC{BFD0}{CD8A}{966}\GC{C0AC}{CE66}{966}\GC{C0B0}{CE6A}{966}%
\GC{C0B4}{CE6E}{966}\GC{C0BC}{CE76}{966}\GC{C0C1}{CE7B}{966}\GC{C0C8}{CE82}{966}\GC{C0DD}{CE97}{966}%
\GC{C11C}{CED6}{966}\GC{C11D}{CED7}{966}\GC{C11E}{CED8}{966}\GC{C120}{CEDA}{966}\GC{C124}{CEDE}{966}%
\GC{C12D}{CEE7}{966}\GC{C12F}{CEE9}{966}\GC{C130}{CEEA}{966}\GC{C131}{CEEB}{966}\GC{C138}{CEF2}{966}%
\GC{C13C}{CEF6}{966}\GC{C148}{CF02}{966}\GC{C14B}{CF05}{966}\GC{C158}{CF12}{966}\GC{C18C}{CF46}{966}%
\GC{C18D}{CF47}{966}\GC{C190}{CF4A}{966}\GC{C1C4}{CF7E}{966}\GC{C218}{CFD2}{966}\GC{C219}{CFD3}{966}%
\GC{C21C}{CFD6}{966}\GC{C220}{CFDA}{966}\GC{C27D}{D037}{966}\GC{C2A4}{D05E}{966}\GC{C2AC}{D066}{966}%
\GC{C2B7}{D071}{966}\GC{C2B9}{D073}{966}\GC{C2DC}{D096}{966}\GC{C2DD}{D097}{966}\GC{C2E0}{D09A}{966}%
\GC{C2E4}{D09E}{966}\GC{C2EC}{D0A6}{966}\GC{C30D}{D0C7}{966}\GC{C368}{D122}{966}\GC{C37C}{D136}{966}%
\GC{C4F0}{D2AA}{966}\GC{C4F4}{D2AE}{966}\GC{C4F8}{D2B2}{966}\GC{C529}{D2E3}{966}\GC{C52C}{D2E6}{966}%
\GC{C544}{D2FE}{966}\GC{C545}{D2FF}{966}\GC{C548}{D302}{966}\GC{C54A}{D304}{966}\GC{C54C}{D306}{966}%
\GC{C554}{D30E}{966}\GC{C558}{D312}{966}\GC{C55E}{D318}{966}\GC{C560}{D31A}{966}\GC{C57C}{D336}{966}%
\GC{C57D}{D337}{966}\GC{C591}{D34B}{966}\GC{C5B4}{D36E}{966}\GC{C5B8}{D372}{966}\GC{C5BB}{D375}{966}%
\GC{C5BC}{D376}{966}\GC{C5C4}{D37E}{966}\GC{C5C6}{D380}{966}\GC{C5C7}{D381}{966}\GC{C5C8}{D382}{966}%
\GC{C5D0}{D38A}{966}\GC{C5EC}{D3A6}{966}\GC{C5ED}{D3A7}{966}\GC{C5F0}{D3AA}{966}\GC{C5F4}{D3AE}{966}%
\GC{C600}{D3BA}{966}\GC{C601}{D3BB}{966}\GC{C606}{D3C0}{966}\GC{C608}{D3C2}{966}\GC{C61B}{D3D5}{966}%
\GC{C624}{D3DE}{966}\GC{C628}{D3E2}{966}\GC{C62C}{D3E6}{966}\GC{C62E}{D3E8}{966}\GC{C633}{D3ED}{966}%
\GC{C634}{D3EE}{966}\GC{C640}{D3FA}{966}\GC{C644}{D3FE}{966}\GC{C654}{D40E}{966}\GC{C65C}{D416}{966}%
\GC{C678}{D432}{966}\GC{C67C}{D436}{966}\GC{C694}{D44E}{966}\GC{C6A9}{D463}{966}\GC{C6B0}{D46A}{966}%
\GC{C6B1}{D46B}{966}\GC{C6B4}{D46E}{966}\GC{C6B8}{D472}{966}\GC{C6C0}{D47A}{966}\GC{C6C3}{D47D}{966}%
\GC{C6CC}{D486}{966}\GC{C6D0}{D48A}{966}\GC{C6D4}{D48E}{966}\GC{C6E0}{D49A}{966}\GC{C704}{D4BE}{966}%
\GC{C717}{D4D1}{966}\GC{C720}{D4DA}{966}\GC{C733}{D4ED}{966}\GC{C735}{D4EF}{966}\GC{C73C}{D4F6}{966}%
\GC{C740}{D4FA}{966}\GC{C744}{D4FE}{966}\GC{C74C}{D506}{966}\GC{C751}{D50B}{966}\GC{C758}{D512}{966}%
\GC{C774}{D52E}{966}\GC{C775}{D52F}{966}\GC{C778}{D532}{966}\GC{C77C}{D536}{966}\GC{C77D}{D537}{966}%
\GC{C783}{D53D}{966}\GC{C784}{D53E}{966}\GC{C785}{D53F}{966}\GC{C787}{D541}{966}\GC{C788}{D542}{966}%
\GC{C789}{D543}{966}\GC{C790}{D54A}{966}\GC{C791}{D54B}{966}\GC{C794}{D54E}{966}\GC{C798}{D552}{966}%
\GC{C7A1}{D55B}{966}\GC{C7A5}{D55F}{966}\GC{C7AC}{D566}{966}\GC{C7C1}{D57B}{966}\GC{C800}{D5BA}{966}%
\GC{C801}{D5BB}{966}\GC{C804}{D5BE}{966}\GC{C808}{D5C2}{966}\GC{C810}{D5CA}{966}\GC{C811}{D5CB}{966}%
\GlyphSourceBegin{KR}{1}{XJQLSX+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{54735 [966] 54742 [966] 54746 [966] 54770 [966] 54790 [966] 54826 [966] 54827 [966] 54830 [966] 54842 [966] 54843 [966] 54847 [966] 54853 [966] 54854 [966] 54966 [966] 54970 [966] 54974 [966] 54987 [966] 55107 [966] 55122 [966] 55127 [966] 55162 [966] 55163 [966] 55166 [966] 55170 [966] 55178 [966] 55179 [966] 55181 [966] 55183 [966] 55190 [966] 55191 [966] 55201 [966] 55218 [966] 55238 [966] 55415 [966] 55751 [966] 55778 [966] 55779 [966] 55782 [966] 55786 [966] 55794 [966] 55799 [966] 55800 [966] 55806 [966] 55890 [966] 55891 [966] 55894 [966] 55906 [966] 55909 [966] 55918 [966] 55946 [966] 55966 [966] 56002 [966] 56003 [966] 56023 [966] 56086 [966] 56142 [966] 56143 [966] 56146 [966] 56150 [966] 56163 [966] 56198 [966] 56226 [966] 56282 [966] 56283 [966] 56303 [966] 56338 [966] 56339 [966] 56342 [966] 56354 [966] 56359 [966] 56366 [966] 56370 [966] 56374 [966] 56478 [966] 56482 [966] 56534 [966] 56542 [966] 56554 [966] 56590 [966] 56606 [966] 56870 [966] 56874 [966] 56886 [966] 56926 [966] 56930 [966] 56934 [966] 56942 [966] 56954 [966] 56962 [966] 56975 [966] 56982 [966] 56983 [966] 57066 [966] 57094 [966] 57178 [966] 57199 [966] 57262 [966] 57318 [966] 57458 [966] 57459 [966] 57462 [966] 57466 [966] 57474 [966] 57518 [966] 57535 [966] 57542 [966] 57546 [966] 57550 [966] 57570 [966] 57654 [966] 57683 [966] 57710 [966] 57714 [966] 57731 [966] 57738 [966] 57766 [966] 57767 [966] 57774 [966] 57878 [966] 57906 [966] 57914 [966] 58046 [966] 58054 [966] 58102 [966] 58106 [966] 58110 [966] 58130 [966] 58131 [966] 58134 [966] 58138 [966] 58146 [966] 58147 [966] 58151 [966] 58158 [966] 58159 [966] 58178 [966] 58179 [966] 58207 [966] 58242 [966] 58246 [966] 58258 [966] 58298 [966] 58302 [966] 58319 [966] 58354 [966] 58355 [966] 58358 [966] 58362 [966] 58371 [966] 58382 [966] 58383 [966] 58386 [966] 58438 [966] 58439 [966] 58457 [966] 58466 [966] 58494 [966] 58513 [966] 58530 [966] 58638 [966] 58655 [966] 58659 [966] 58662 [966] 58690 [966] 58694 [966] 58698 [966] 58706 [966]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<D5CF> <C815>
<D5D6> <C81C>
<D5DA> <C820>
<D5F2> <C838>
<D606> <C84C>
<D62A> <C870>
<D62B> <C871>
<D62E> <C874>
<D63A> <C880>
<D63B> <C881>
<D63F> <C885>
<D645> <C88B>
<D646> <C88C>
<D6B6> <C8FC>
<D6BA> <C900>
<D6BE> <C904>
<D6CB> <C911>
<D743> <C989>
<D752> <C998>
<D757> <C99D>
<D77A> <C9C0>
<D77B> <C9C1>
<D77E> <C9C4>
<D782> <C9C8>
<D78A> <C9D0>
<D78B> <C9D1>
<D78D> <C9D3>
<D78F> <C9D5>
<D796> <C9DC>
<D797> <C9DD>
<D7A1> <C9E7>
<D7B2> <C9F8>
<D7C6> <CA0C>
<D877> <CABD>
<D9C7> <CC0D>
<D9E2> <CC28>
<D9E3> <CC29>
<D9E6> <CC2C>
<D9EA> <CC30>
<D9F2> <CC38>
<D9F7> <CC3D>
<D9F8> <CC3E>
<D9FE> <CC44>
<DA52> <CC98>
<DA53> <CC99>
<DA56> <CC9C>
<DA62> <CCA8>
<DA65> <CCAB>
<DA6E> <CCB4>
<DA8A> <CCD0>
<DA9E> <CCE4>
<DAC2> <CD08>
<DAC3> <CD09>
<DAD7> <CD1D>
<DB16> <CD5C>
<DB4E> <CD94>
<DB4F> <CD95>
<DB52> <CD98>
<DB56> <CD9C>
<DB63> <CDA9>
<DB86> <CDCC>
<DBA2> <CDE8>
<DBDA> <CE20>
<DBDB> <CE21>
<DBEF> <CE35>
<DC12> <CE58>
<DC13> <CE59>
<DC16> <CE5C>
<DC22> <CE68>
<DC27> <CE6D>
<DC2E> <CE74>
<DC32> <CE78>
<DC36> <CE7C>
<DC9E> <CEE4>
<DCA2> <CEE8>
<DCD6> <CF1C>
<DCDE> <CF24>
<DCEA> <CF30>
<DD0E> <CF54>
<DD1E> <CF64>
<DE26> <D06C>
<DE2A> <D070>
<DE36> <D07C>
<DE5E> <D0A4>
<DE62> <D0A8>
<DE66> <D0AC>
<DE6E> <D0B4>
<DE7A> <D0C0>
<DE82> <D0C8>
<DE8F> <D0D5>
<DE96> <D0DC>
<DE97> <D0DD>
<DEEA> <D130>
<DF06> <D14C>
<DF5A> <D1A0>
<DF6F> <D1B5>
<DFAE> <D1F4>
<DFE6> <D22C>
<E072> <D2B8>
<E073> <D2B9>
endbfchar
67 beginbfchar
<E076> <D2BC>
<E07A> <D2C0>
<E082> <D2C8>
<E0AE> <D2F4>
<E0BF> <D305>
<E0C6> <D30C>
<E0CA> <D310>
<E0CE> <D314>
<E0E2> <D328>
<E136> <D37C>
<E153> <D399>
<E16E> <D3B4>
<E172> <D3B8>
<E183> <D3C9>
<E18A> <D3D0>
<E1A6> <D3EC>
<E1A7> <D3ED>
<E1AE> <D3F4>
<E216> <D45C>
<E232> <D478>
<E23A> <D480>
<E2BE> <D504>
<E2C6> <D50C>
<E2F6> <D53C>
<E2FA> <D540>
<E2FE> <D544>
<E312> <D558>
<E313> <D559>
<E316> <D55C>
<E31A> <D560>
<E322> <D568>
<E323> <D569>
<E327> <D56D>
<E32E> <D574>
<E32F> <D575>
<E342> <D588>
<E343> <D589>
<E35F> <D5A5>
<E382> <D5C8>
<E386> <D5CC>
<E392> <D5D8>
<E3BA> <D600>
<E3BE> <D604>
<E3CF> <D615>
<E3F2> <D638>
<E3F3> <D639>
<E3F6> <D63C>
<E3FA> <D640>
<E403> <D649>
<E40E> <D654>
<E40F> <D655>
<E412> <D658>
<E446> <D68C>
<E447> <D68D>
<E459> <D69F>
<E462> <D6A8>
<E47E> <D6C4>
<E491> <D6D7>
<E4A2> <D6E8>
<E50E> <D754>
<E51F> <D765>
<E523> <D769>
<E526> <D76C>
<E542> <D788>
<E546> <D78C>
<E54A> <D790>
<E552> <D798>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{C815}{D5CF}{966}\GC{C81C}{D5D6}{966}\GC{C820}{D5DA}{966}\GC{C838}{D5F2}{966}\GC{C84C}{D606}{966}%
\GC{C870}{D62A}{966}\GC{C871}{D62B}{966}\GC{C874}{D62E}{966}\GC{C880}{D63A}{966}\GC{C881}{D63B}{966}%
\GC{C885}{D63F}{966}\GC{C88B}{D645}{966}\GC{C88C}{D646}{966}\GC{C8FC}{D6B6}{966}\GC{C900}{D6BA}{966}%
\GC{C904}{D6BE}{966}\GC{C911}{D6CB}{966}\GC{C989}{D743}{966}\GC{C998}{D752}{966}\GC{C99D}{D757}{966}%
\GC{C9C0}{D77A}{966}\GC{C9C1}{D77B}{966}\GC{C9C4}{D77E}{966}\GC{C9C8}{D782}{966}\GC{C9D0}{D78A}{966}%
\GC{C9D1}{D78B}{966}\GC{C9D3}{D78D}{966}\GC{C9D5}{D78F}{966}\GC{C9DC}{D796}{966}\GC{C9DD}{D797}{966}%
\GC{C9E7}{D7A1}{966}\GC{C9F8}{D7B2}{966}\GC{CA0C}{D7C6}{966}\GC{CABD}{D877}{966}\GC{CC0D}{D9C7}{966}%
\GC{CC28}{D9E2}{966}\GC{CC29}{D9E3}{966}\GC{CC2C}{D9E6}{966}\GC{CC30}{D9EA}{966}\GC{CC38}{D9F2}{966}%
\GC{CC3D}{D9F7}{966}\GC{CC3E}{D9F8}{966}\GC{CC44}{D9FE}{966}\GC{CC98}{DA52}{966}\GC{CC99}{DA53}{966}%
\GC{CC9C}{DA56}{966}\GC{CCA8}{DA62}{966}\GC{CCAB}{DA65}{966}\GC{CCB4}{DA6E}{966}\GC{CCD0}{DA8A}{966}%
\GC{CCE4}{DA9E}{966}\GC{CD08}{DAC2}{966}\GC{CD09}{DAC3}{966}\GC{CD1D}{DAD7}{966}\GC{CD5C}{DB16}{966}%
\GC{CD94}{DB4E}{966}\GC{CD95}{DB4F}{966}\GC{CD98}{DB52}{966}\GC{CD9C}{DB56}{966}\GC{CDA9}{DB63}{966}%
\GC{CDCC}{DB86}{966}\GC{CDE8}{DBA2}{966}\GC{CE20}{DBDA}{966}\GC{CE21}{DBDB}{966}\GC{CE35}{DBEF}{966}%
\GC{CE58}{DC12}{966}\GC{CE59}{DC13}{966}\GC{CE5C}{DC16}{966}\GC{CE68}{DC22}{966}\GC{CE6D}{DC27}{966}%
\GC{CE74}{DC2E}{966}\GC{CE78}{DC32}{966}\GC{CE7C}{DC36}{966}\GC{CEE4}{DC9E}{966}\GC{CEE8}{DCA2}{966}%
\GC{CF1C}{DCD6}{966}\GC{CF24}{DCDE}{966}\GC{CF30}{DCEA}{966}\GC{CF54}{DD0E}{966}\GC{CF64}{DD1E}{966}%
\GC{D06C}{DE26}{966}\GC{D070}{DE2A}{966}\GC{D07C}{DE36}{966}\GC{D0A4}{DE5E}{966}\GC{D0A8}{DE62}{966}%
\GC{D0AC}{DE66}{966}\GC{D0B4}{DE6E}{966}\GC{D0C0}{DE7A}{966}\GC{D0C8}{DE82}{966}\GC{D0D5}{DE8F}{966}%
\GC{D0DC}{DE96}{966}\GC{D0DD}{DE97}{966}\GC{D130}{DEEA}{966}\GC{D14C}{DF06}{966}\GC{D1A0}{DF5A}{966}%
\GC{D1B5}{DF6F}{966}\GC{D1F4}{DFAE}{966}\GC{D22C}{DFE6}{966}\GC{D2B8}{E072}{966}\GC{D2B9}{E073}{966}%
\GC{D2BC}{E076}{966}\GC{D2C0}{E07A}{966}\GC{D2C8}{E082}{966}\GC{D2F4}{E0AE}{966}\GC{D305}{E0BF}{966}%
\GC{D30C}{E0C6}{966}\GC{D310}{E0CA}{966}\GC{D314}{E0CE}{966}\GC{D328}{E0E2}{966}\GC{D37C}{E136}{966}%
\GC{D399}{E153}{966}\GC{D3B4}{E16E}{966}\GC{D3B8}{E172}{966}\GC{D3C9}{E183}{966}\GC{D3D0}{E18A}{966}%
\GC{D3EC}{E1A6}{966}\GC{D3ED}{E1A7}{966}\GC{D3F4}{E1AE}{966}\GC{D45C}{E216}{966}\GC{D478}{E232}{966}%
\GC{D480}{E23A}{966}\GC{D504}{E2BE}{966}\GC{D50C}{E2C6}{966}\GC{D53C}{E2F6}{966}\GC{D540}{E2FA}{966}%
\GC{D544}{E2FE}{966}\GC{D558}{E312}{966}\GC{D559}{E313}{966}\GC{D55C}{E316}{966}\GC{D560}{E31A}{966}%
\GC{D568}{E322}{966}\GC{D569}{E323}{966}\GC{D56D}{E327}{966}\GC{D574}{E32E}{966}\GC{D575}{E32F}{966}%
\GC{D588}{E342}{966}\GC{D589}{E343}{966}\GC{D5A5}{E35F}{966}\GC{D5C8}{E382}{966}\GC{D5CC}{E386}{966}%
\GC{D5D8}{E392}{966}\GC{D600}{E3BA}{966}\GC{D604}{E3BE}{966}\GC{D615}{E3CF}{966}\GC{D638}{E3F2}{966}%
\GC{D639}{E3F3}{966}\GC{D63C}{E3F6}{966}\GC{D640}{E3FA}{966}\GC{D649}{E403}{966}\GC{D654}{E40E}{966}%
\GC{D655}{E40F}{966}\GC{D658}{E412}{966}\GC{D68C}{E446}{966}\GC{D68D}{E447}{966}\GC{D69F}{E459}{966}%
\GC{D6A8}{E462}{966}\GC{D6C4}{E47E}{966}\GC{D6D7}{E491}{966}\GC{D6E8}{E4A2}{966}\GC{D754}{E50E}{966}%
\GC{D765}{E51F}{966}\GC{D769}{E523}{966}\GC{D76C}{E526}{966}\GC{D788}{E542}{966}\GC{D78C}{E546}{966}%
\GC{D790}{E54A}{966}\GC{D798}{E552}{966}%

\GlyphSourceBegin{KRB}{0}{TCPMTH+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{47546 [966] 47547 [966] 47567 [966] 47568 [966] 47574 [966] 47658 [966] 47662 [966] 47686 [966] 47722 [966] 47735 [966] 47742 [966] 47770 [966] 47787 [966] 47791 [966] 47798 [966] 47802 [966] 47882 [966] 47910 [966] 47911 [966] 47914 [966] 47942 [966] 48022 [966] 48050 [966] 48051 [966] 48066 [966] 48067 [966] 48106 [966] 48110 [966] 48722 [966] 48750 [966] 48894 [966] 48906 [966] 48946 [966] 48950 [966] 49030 [966] 49230 [966] 49310 [966] 49338 [966] 49422 [966] 49535 [966] 49555 [966] 49618 [966] 49674 [966] 49818 [966] 49822 [966] 49835 [966] 49870 [966] 50122 [966] 50418 [966] 50486 [966] 50514 [966] 50535 [966] 50598 [966] 50602 [966] 50626 [966] 50654 [966] 50662 [966] 50710 [966] 50714 [966] 50850 [966] 50962 [966] 50990 [966] 50994 [966] 50998 [966] 51006 [966] 51046 [966] 51063 [966] 51078 [966] 51080 [966] 51082 [966] 51102 [966] 51263 [966] 51298 [966] 51299 [966] 51438 [966] 51442 [966] 51634 [966] 51657 [966] 51662 [966] 51666 [966] 51670 [966] 51683 [966] 51690 [966] 51778 [966] 51791 [966] 51834 [966] 51838 [966] 51886 [966] 51890 [966] 51894 [966] 52026 [966] 52030 [966] 52034 [966] 52222 [966] 52226 [966] 52838 [966] 52842 [966] 52854 [966] 52859 [966] 52887 [966] 52950 [966] 52954 [966] 52971 [966] 52978 [966] 53010 [966] 53062 [966] 53063 [966] 53202 [966] 53210 [966] 53398 [966] 53399 [966] 53930 [966] 54014 [966] 54018 [966] 54022 [966] 54071 [966] 54091 [966] 54126 [966] 54134 [966] 54146 [966] 54154 [966] 54182 [966] 54183 [966] 54186 [966] 54202 [966] 54203 [966] 54210 [966] 54238 [966] 54248 [966] 54266 [966] 54270 [966] 54350 [966] 54371 [966] 54378 [966] 54410 [966] 54414 [966] 54462 [966] 54490 [966] 54518 [966] 54522 [966] 54526 [966] 54539 [966] 54546 [966] 54574 [966] 54578 [966] 54582 [966] 54590 [966] 54594 [966] 54602 [966] 54603 [966] 54606 [966] 54610 [966] 54623 [966] 54630 [966] 54714 [966] 54715 [966] 54718 [966] 54722 [966] 54730 [966] 54735 [966] 54742 [966] 54826 [966] 54827 [966] 54830 [966] 54847 [966] 54854 [966] 54966 [966] 54970 [966] 55127 [966] 55162 [966] 55163 [966] 55166 [966] 55170 [966] 55179 [966] 55181 [966] 55183 [966] 55201 [966] 55415 [966] 55778 [966] 55786 [966] 55794 [966] 55918 [966] 56002 [966] 56086 [966] 56142 [966] 56143 [966] 56163 [966] 56198 [966] 56282 [966] 56338 [966] 56339 [966] 56542 [966] 56870 [966] 56954 [966] 56975 [966] 56982 [966] 57066 [966] 57458 [966] 57459 [966] 57546 [966] 57654 [966] 57731 [966] 57878 [966] 58110 [966] 58130 [966] 58131 [966] 58134 [966] 58146 [966] 58147 [966] 58151 [966] 58158 [966] 58179 [966] 58246 [966] 58302 [966] 58319 [966] 58354 [966] 58382 [966] 58383 [966] 58386 [966] 58438 [966] 58494 [966] 58690 [966]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<B9BA> <AC00>
<B9BB> <AC01>
<B9CF> <AC15>
<B9D0> <AC16>
<B9D6> <AC1C>
<BA2A> <AC70>
<BA2E> <AC74>
<BA46> <AC8C>
<BA6A> <ACB0>
<BA77> <ACBD>
<BA7E> <ACC4>
<BA9A> <ACE0>
<BAAB> <ACF1>
<BAAF> <ACF5>
<BAB6> <ACFC>
<BABA> <AD00>
<BB0A> <AD50>
<BB26> <AD6C>
<BB27> <AD6D>
<BB2A> <AD70>
<BB46> <AD8C>
<BB96> <ADDC>
<BBB2> <ADF8>
<BBB3> <ADF9>
<BBC2> <AE08>
<BBC3> <AE09>
<BBEA> <AE30>
<BBEE> <AE34>
<BE52> <B098>
<BE6E> <B0B4>
<BEFE> <B144>
<BF0A> <B150>
<BF32> <B178>
<BF36> <B17C>
<BF86> <B1CC>
<C04E> <B294>
<C09E> <B2E4>
<C0BA> <B300>
<C10E> <B354>
<C17F> <B3C5>
<C193> <B3D9>
<C1D2> <B418>
<C20A> <B450>
<C29A> <B4E0>
<C29E> <B4E4>
<C2AB> <B4F1>
<C2CE> <B514>
<C3CA> <B610>
<C4F2> <B738>
<C536> <B77C>
<C552> <B798>
<C567> <B7AD>
<C5A6> <B7EC>
<C5AA> <B7F0>
<C5C2> <B808>
<C5DE> <B824>
<C5E6> <B82C>
<C616> <B85C>
<C61A> <B860>
<C6A2> <B8E8>
<C712> <B958>
<C72E> <B974>
<C732> <B978>
<C736> <B97C>
<C73E> <B984>
<C766> <B9AC>
<C777> <B9BD>
<C786> <B9CC>
<C788> <B9CE>
<C78A> <B9D0>
<C79E> <B9E4>
<C83F> <BA85>
<C862> <BAA8>
<C863> <BAA9>
<C8EE> <BB34>
<C8F2> <BB38>
<C9B2> <BBF8>
<C9C9> <BC0F>
<C9CE> <BC14>
<C9D2> <BC18>
<C9D6> <BC1C>
<C9E3> <BC29>
<C9EA> <BC30>
<CA42> <BC88>
<CA4F> <BC95>
<CA7A> <BCC0>
<CA7E> <BCC4>
<CAAE> <BCF4>
<CAB2> <BCF8>
<CAB6> <BCFC>
<CB3A> <BD80>
<CB3E> <BD84>
<CB42> <BD88>
<CBFE> <BE44>
<CC02> <BE48>
<CE66> <C0AC>
<CE6A> <C0B0>
<CE76> <C0BC>
<CE7B> <C0C1>
<CE97> <C0DD>
endbfchar
100 beginbfchar
<CED6> <C11C>
<CEDA> <C120>
<CEEB> <C131>
<CEF2> <C138>
<CF12> <C158>
<CF46> <C18C>
<CF47> <C18D>
<CFD2> <C218>
<CFDA> <C220>
<D096> <C2DC>
<D097> <C2DD>
<D2AA> <C4F0>
<D2FE> <C544>
<D302> <C548>
<D306> <C54C>
<D337> <C57D>
<D34B> <C591>
<D36E> <C5B4>
<D376> <C5BC>
<D382> <C5C8>
<D38A> <C5D0>
<D3A6> <C5EC>
<D3A7> <C5ED>
<D3AA> <C5F0>
<D3BA> <C600>
<D3BB> <C601>
<D3C2> <C608>
<D3DE> <C624>
<D3E8> <C62E>
<D3FA> <C640>
<D3FE> <C644>
<D44E> <C694>
<D463> <C6A9>
<D46A> <C6B0>
<D48A> <C6D0>
<D48E> <C6D4>
<D4BE> <C704>
<D4DA> <C720>
<D4F6> <C73C>
<D4FA> <C740>
<D4FE> <C744>
<D50B> <C751>
<D512> <C758>
<D52E> <C774>
<D532> <C778>
<D536> <C77C>
<D53E> <C784>
<D542> <C788>
<D54A> <C790>
<D54B> <C791>
<D54E> <C794>
<D552> <C798>
<D55F> <C7A5>
<D566> <C7AC>
<D5BA> <C800>
<D5BB> <C801>
<D5BE> <C804>
<D5C2> <C808>
<D5CA> <C810>
<D5CF> <C815>
<D5D6> <C81C>
<D62A> <C870>
<D62B> <C871>
<D62E> <C874>
<D63F> <C885>
<D646> <C88C>
<D6B6> <C8FC>
<D6BA> <C900>
<D757> <C99D>
<D77A> <C9C0>
<D77B> <C9C1>
<D77E> <C9C4>
<D782> <C9C8>
<D78B> <C9D1>
<D78D> <C9D3>
<D78F> <C9D5>
<D7A1> <C9E7>
<D877> <CABD>
<D9E2> <CC28>
<D9EA> <CC30>
<D9F2> <CC38>
<DA6E> <CCB4>
<DAC2> <CD08>
<DB16> <CD5C>
<DB4E> <CD94>
<DB4F> <CD95>
<DB63> <CDA9>
<DB86> <CDCC>
<DBDA> <CE20>
<DC12> <CE58>
<DC13> <CE59>
<DCDE> <CF24>
<DE26> <D06C>
<DE7A> <D0C0>
<DE8F> <D0D5>
<DE96> <D0DC>
<DEEA> <D130>
<E072> <D2B8>
<E073> <D2B9>
<E0CA> <D310>
endbfchar
22 beginbfchar
<E136> <D37C>
<E183> <D3C9>
<E216> <D45C>
<E2FE> <D544>
<E312> <D558>
<E313> <D559>
<E316> <D55C>
<E322> <D568>
<E323> <D569>
<E327> <D56D>
<E32E> <D574>
<E343> <D589>
<E386> <D5CC>
<E3BE> <D604>
<E3CF> <D615>
<E3F2> <D638>
<E40E> <D654>
<E40F> <D655>
<E412> <D658>
<E446> <D68C>
<E47E> <D6C4>
<E542> <D788>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{AC00}{B9BA}{966}\GC{AC01}{B9BB}{966}\GC{AC15}{B9CF}{966}\GC{AC16}{B9D0}{966}\GC{AC1C}{B9D6}{966}%
\GC{AC70}{BA2A}{966}\GC{AC74}{BA2E}{966}\GC{AC8C}{BA46}{966}\GC{ACB0}{BA6A}{966}\GC{ACBD}{BA77}{966}%
\GC{ACC4}{BA7E}{966}\GC{ACE0}{BA9A}{966}\GC{ACF1}{BAAB}{966}\GC{ACF5}{BAAF}{966}\GC{ACFC}{BAB6}{966}%
\GC{AD00}{BABA}{966}\GC{AD50}{BB0A}{966}\GC{AD6C}{BB26}{966}\GC{AD6D}{BB27}{966}\GC{AD70}{BB2A}{966}%
\GC{AD8C}{BB46}{966}\GC{ADDC}{BB96}{966}\GC{ADF8}{BBB2}{966}\GC{ADF9}{BBB3}{966}\GC{AE08}{BBC2}{966}%
\GC{AE09}{BBC3}{966}\GC{AE30}{BBEA}{966}\GC{AE34}{BBEE}{966}\GC{B098}{BE52}{966}\GC{B0B4}{BE6E}{966}%
\GC{B144}{BEFE}{966}\GC{B150}{BF0A}{966}\GC{B178}{BF32}{966}\GC{B17C}{BF36}{966}\GC{B1CC}{BF86}{966}%
\GC{B294}{C04E}{966}\GC{B2E4}{C09E}{966}\GC{B300}{C0BA}{966}\GC{B354}{C10E}{966}\GC{B3C5}{C17F}{966}%
\GC{B3D9}{C193}{966}\GC{B418}{C1D2}{966}\GC{B450}{C20A}{966}\GC{B4E0}{C29A}{966}\GC{B4E4}{C29E}{966}%
\GC{B4F1}{C2AB}{966}\GC{B514}{C2CE}{966}\GC{B610}{C3CA}{966}\GC{B738}{C4F2}{966}\GC{B77C}{C536}{966}%
\GC{B798}{C552}{966}\GC{B7AD}{C567}{966}\GC{B7EC}{C5A6}{966}\GC{B7F0}{C5AA}{966}\GC{B808}{C5C2}{966}%
\GC{B824}{C5DE}{966}\GC{B82C}{C5E6}{966}\GC{B85C}{C616}{966}\GC{B860}{C61A}{966}\GC{B8E8}{C6A2}{966}%
\GC{B958}{C712}{966}\GC{B974}{C72E}{966}\GC{B978}{C732}{966}\GC{B97C}{C736}{966}\GC{B984}{C73E}{966}%
\GC{B9AC}{C766}{966}\GC{B9BD}{C777}{966}\GC{B9CC}{C786}{966}\GC{B9CE}{C788}{966}\GC{B9D0}{C78A}{966}%
\GC{B9E4}{C79E}{966}\GC{BA85}{C83F}{966}\GC{BAA8}{C862}{966}\GC{BAA9}{C863}{966}\GC{BB34}{C8EE}{966}%
\GC{BB38}{C8F2}{966}\GC{BBF8}{C9B2}{966}\GC{BC0F}{C9C9}{966}\GC{BC14}{C9CE}{966}\GC{BC18}{C9D2}{966}%
\GC{BC1C}{C9D6}{966}\GC{BC29}{C9E3}{966}\GC{BC30}{C9EA}{966}\GC{BC88}{CA42}{966}\GC{BC95}{CA4F}{966}%
\GC{BCC0}{CA7A}{966}\GC{BCC4}{CA7E}{966}\GC{BCF4}{CAAE}{966}\GC{BCF8}{CAB2}{966}\GC{BCFC}{CAB6}{966}%
\GC{BD80}{CB3A}{966}\GC{BD84}{CB3E}{966}\GC{BD88}{CB42}{966}\GC{BE44}{CBFE}{966}\GC{BE48}{CC02}{966}%
\GC{C0AC}{CE66}{966}\GC{C0B0}{CE6A}{966}\GC{C0BC}{CE76}{966}\GC{C0C1}{CE7B}{966}\GC{C0DD}{CE97}{966}%
\GC{C11C}{CED6}{966}\GC{C120}{CEDA}{966}\GC{C131}{CEEB}{966}\GC{C138}{CEF2}{966}\GC{C158}{CF12}{966}%
\GC{C18C}{CF46}{966}\GC{C18D}{CF47}{966}\GC{C218}{CFD2}{966}\GC{C220}{CFDA}{966}\GC{C2DC}{D096}{966}%
\GC{C2DD}{D097}{966}\GC{C4F0}{D2AA}{966}\GC{C544}{D2FE}{966}\GC{C548}{D302}{966}\GC{C54C}{D306}{966}%
\GC{C57D}{D337}{966}\GC{C591}{D34B}{966}\GC{C5B4}{D36E}{966}\GC{C5BC}{D376}{966}\GC{C5C8}{D382}{966}%
\GC{C5D0}{D38A}{966}\GC{C5EC}{D3A6}{966}\GC{C5ED}{D3A7}{966}\GC{C5F0}{D3AA}{966}\GC{C600}{D3BA}{966}%
\GC{C601}{D3BB}{966}\GC{C608}{D3C2}{966}\GC{C624}{D3DE}{966}\GC{C62E}{D3E8}{966}\GC{C640}{D3FA}{966}%
\GC{C644}{D3FE}{966}\GC{C694}{D44E}{966}\GC{C6A9}{D463}{966}\GC{C6B0}{D46A}{966}\GC{C6D0}{D48A}{966}%
\GC{C6D4}{D48E}{966}\GC{C704}{D4BE}{966}\GC{C720}{D4DA}{966}\GC{C73C}{D4F6}{966}\GC{C740}{D4FA}{966}%
\GC{C744}{D4FE}{966}\GC{C751}{D50B}{966}\GC{C758}{D512}{966}\GC{C774}{D52E}{966}\GC{C778}{D532}{966}%
\GC{C77C}{D536}{966}\GC{C784}{D53E}{966}\GC{C788}{D542}{966}\GC{C790}{D54A}{966}\GC{C791}{D54B}{966}%
\GC{C794}{D54E}{966}\GC{C798}{D552}{966}\GC{C7A5}{D55F}{966}\GC{C7AC}{D566}{966}\GC{C800}{D5BA}{966}%
\GC{C801}{D5BB}{966}\GC{C804}{D5BE}{966}\GC{C808}{D5C2}{966}\GC{C810}{D5CA}{966}\GC{C815}{D5CF}{966}%
\GC{C81C}{D5D6}{966}\GC{C870}{D62A}{966}\GC{C871}{D62B}{966}\GC{C874}{D62E}{966}\GC{C885}{D63F}{966}%
\GC{C88C}{D646}{966}\GC{C8FC}{D6B6}{966}\GC{C900}{D6BA}{966}\GC{C99D}{D757}{966}\GC{C9C0}{D77A}{966}%
\GC{C9C1}{D77B}{966}\GC{C9C4}{D77E}{966}\GC{C9C8}{D782}{966}\GC{C9D1}{D78B}{966}\GC{C9D3}{D78D}{966}%
\GC{C9D5}{D78F}{966}\GC{C9E7}{D7A1}{966}\GC{CABD}{D877}{966}\GC{CC28}{D9E2}{966}\GC{CC30}{D9EA}{966}%
\GC{CC38}{D9F2}{966}\GC{CCB4}{DA6E}{966}\GC{CD08}{DAC2}{966}\GC{CD5C}{DB16}{966}\GC{CD94}{DB4E}{966}%
\GC{CD95}{DB4F}{966}\GC{CDA9}{DB63}{966}\GC{CDCC}{DB86}{966}\GC{CE20}{DBDA}{966}\GC{CE58}{DC12}{966}%
\GC{CE59}{DC13}{966}\GC{CF24}{DCDE}{966}\GC{D06C}{DE26}{966}\GC{D0C0}{DE7A}{966}\GC{D0D5}{DE8F}{966}%
\GC{D0DC}{DE96}{966}\GC{D130}{DEEA}{966}\GC{D2B8}{E072}{966}\GC{D2B9}{E073}{966}\GC{D310}{E0CA}{966}%
\GC{D37C}{E136}{966}\GC{D3C9}{E183}{966}\GC{D45C}{E216}{966}\GC{D544}{E2FE}{966}\GC{D558}{E312}{966}%
\GC{D559}{E313}{966}\GC{D55C}{E316}{966}\GC{D568}{E322}{966}\GC{D569}{E323}{966}\GC{D56D}{E327}{966}%
\GC{D574}{E32E}{966}\GC{D589}{E343}{966}\GC{D5CC}{E386}{966}\GC{D604}{E3BE}{966}\GC{D615}{E3CF}{966}%
\GC{D638}{E3F2}{966}\GC{D654}{E40E}{966}\GC{D655}{E40F}{966}\GC{D658}{E412}{966}\GC{D68C}{E446}{966}%
\GC{D6C4}{E47E}{966}\GC{D788}{E542}{966}%

\GlyphSourceBegin{KRI}{0}{PCFNQW+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{47611 [920] 47612 [920] 47615 [920] 47629 [920] 47632 [920] 47633 [920] 47636 [920] 47639 [920] 47723 [920] 47727 [920] 47742 [920] 47751 [920] 47771 [920] 47779 [920] 47787 [920] 47799 [920] 47800 [920] 47807 [920] 47835 [920] 47836 [920] 47842 [920] 47843 [920] 47852 [920] 47856 [920] 47863 [920] 47867 [920] 47947 [920] 47975 [920] 47979 [920] 48059 [920] 48087 [920] 48115 [920] 48116 [920] 48119 [920] 48123 [920] 48132 [920] 48171 [920] 48175 [920] 48179 [920] 48187 [920] 48199 [920] 48330 [920] 48339 [920] 48431 [920] 48563 [920] 48571 [920] 48728 [920] 48787 [920] 48791 [920] 48795 [920] 48803 [920] 48804 [920] 48807 [920] 48809 [920] 48815 [920] 48819 [920] 48823 [920] 48899 [920] 48915 [920] 48926 [920] 48927 [920] 48971 [920] 49011 [920] 49015 [920] 49037 [920] 49038 [920] 49095 [920] 49151 [920] 49155 [920] 49159 [920] 49291 [920] 49295 [920] 49312 [920] 49347 [920] 49351 [920] 49355 [920] 49375 [920] 49379 [920] 49382 [920] 49383 [920] 49384 [920] 49396 [920] 49403 [920] 49487 [920] 49506 [920] 49515 [920] 49599 [920] 49600 [920] 49607 [920] 49620 [920] 49683 [920] 49687 [920] 49691 [920] 49699 [920] 49739 [920] 49743 [920] 49747 [920] 49823 [920] 49859 [920] 49879 [920] 49883 [920] 49887 [920] 49896 [920] 49900 [920] 49935 [920] 49963 [920] 49971 [920] 49991 [920] 50075 [920] 50079 [920] 50083 [920] 50187 [920] 50188 [920] 50483 [920] 50486 [920] 50551 [920] 50552 [920] 50555 [920] 50579 [920] 50600 [920] 50628 [920] 50663 [920] 50667 [920] 50679 [920] 50690 [920] 50691 [920] 50719 [920] 50727 [920] 50747 [920] 50775 [920] 50776 [920] 50779 [920] 50915 [920] 50919 [920] 50931 [920] 51027 [920] 51055 [920] 51059 [920] 51063 [920] 51071 [920] 51111 [920] 51115 [920] 51119 [920] 51128 [920] 51139 [920] 51143 [920] 51145 [920] 51147 [920] 51160 [920] 51167 [920] 51251 [920] 51255 [920] 51307 [920] 51311 [920] 51328 [920] 51363 [920] 51364 [920] 51366 [920] 51503 [920] 51505 [920] 51507 [920] 51511 [920] 51643 [920] 51699 [920] 51722 [920] 51727 [920] 51731 [920] 51734 [920] 51735 [920] 51748 [920] 51755 [920] 51843 [920] 51856 [920] 51858 [920] 51899 [920] 51903 [920] 51951 [920] 51952 [920] 51955 [920] 51959 [920] 52091 [920] 52095 [920] 52099 [920] 52116 [920] 52287 [920] 52351 [920] 52683 [920] 52903 [920] 52907 [920] 52919 [920] 52924 [920] 52931 [920] 52952 [920] 53015 [920] 53016 [920] 53019 [920] 53023 [920] 53036 [920] 53043 [920] 53059 [920] 53075 [920] 53127 [920] 53128 [920] 53131 [920] 53183 [920] 53267 [920] 53271 [920] 53275 [920] 53407 [920] 53415 [920] 53428 [920] 53463 [920] 53464 [920] 53467 [920] 53471 [920] 53512 [920] 53603 [920] 53995 [920] 53999 [920] 54052 [920] 54079 [920] 54083 [920] 54085 [920] 54087 [920] 54099 [920] 54105 [920] 54135 [920] 54136 [920] 54156 [920] 54191 [920] 54195 [920] 54198 [920] 54199 [920] 54209 [920] 54210 [920] 54211 [920] 54219 [920] 54247 [920] 54248 [920] 54251 [920] 54255 [920] 54267 [920] 54268 [920] 54275 [920] 54303 [920] 54307 [920] 54313 [920] 54331 [920] 54335 [920] 54387 [920] 54415 [920] 54436 [920] 54443 [920] 54447 [920] 54475 [920] 54479 [920] 54527 [920] 54546 [920] 54555 [920] 54583 [920] 54587 [920] 54591 [920] 54599 [920] 54604 [920] 54611 [920] 54639 [920] 54643 [920] 54647 [920] 54655 [920] 54656 [920] 54658 [920] 54659 [920] 54660 [920] 54667 [920] 54668 [920] 54671 [920] 54675 [920] 54688 [920] 54695 [920] 54716 [920] 54779 [920] 54780 [920] 54783 [920] 54787 [920] 54795 [920] 54796 [920] 54800 [920] 54807 [920] 54835 [920] 54855 [920] 54891 [920] 54892 [920] 54895 [920] 54912 [920] 55031 [920] 55035 [920] 55039 [920] 55052 [920] 55172 [920] 55192 [920] 55227 [920] 55228 [920] 55231 [920] 55235 [920] 55243 [920] 55244 [920] 55246 [920] 55248 [920] 55256 [920] 55283 [920] 55480 [920] 55843 [920] 55847 [920] 55851 [920] 55865 [920] 55955 [920] 55971 [920] 55974 [920] 55983 [920] 56067 [920] 56151 [920] 56207 [920] 56208 [920] 56215 [920] 56228 [920] 56291 [920] 56348 [920] 56403 [920] 56404 [920] 56424 [920] 56547 [920] 56599 [920] 56607 [920] 56935 [920] 56939 [920] 56951 [920] 56991 [920] 56999 [920] 57019 [920] 57040 [920] 57047 [920] 57048 [920] 57131 [920] 57159 [920] 57243 [920] 57264 [920] 57523 [920] 57524 [920] 57611 [920] 57719 [920] 57748 [920] 57779 [920] 57796 [920] 57803 [920] 57831 [920] 57943 [920] 58175 [920] 58195 [920] 58196 [920] 58199 [920] 58203 [920] 58211 [920] 58212 [920] 58216 [920] 58223 [920] 58243 [920] 58244 [920] 58307 [920] 58311 [920] 58363 [920] 58367 [920] 58384 [920] 58419 [920] 58423 [920] 58447 [920] 58448 [920] 58451 [920] 58522 [920] 58559 [920] 58755 [920] 58759 [920] 58771 [920]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<B9FB> <AC00>
<B9FC> <AC01>
<B9FF> <AC04>
<BA0D> <AC12>
<BA10> <AC15>
<BA11> <AC16>
<BA14> <AC19>
<BA17> <AC1C>
<BA6B> <AC70>
<BA6F> <AC74>
<BA7E> <AC83>
<BA87> <AC8C>
<BA9B> <ACA0>
<BAA3> <ACA8>
<BAAB> <ACB0>
<BAB7> <ACBC>
<BAB8> <ACBD>
<BABF> <ACC4>
<BADB> <ACE0>
<BADC> <ACE1>
<BAE2> <ACE7>
<BAE3> <ACE8>
<BAEC> <ACF1>
<BAF0> <ACF5>
<BAF7> <ACFC>
<BAFB> <AD00>
<BB4B> <AD50>
<BB67> <AD6C>
<BB6B> <AD70>
<BBBB> <ADC0>
<BBD7> <ADDC>
<BBF3> <ADF8>
<BBF4> <ADF9>
<BBF7> <ADFC>
<BBFB> <AE00>
<BC04> <AE09>
<BC2B> <AE30>
<BC2F> <AE34>
<BC33> <AE38>
<BC3B> <AE40>
<BC47> <AE4C>
<BCCA> <AECF>
<BCD3> <AED8>
<BD2F> <AF34>
<BDB3> <AFB8>
<BDBB> <AFC0>
<BE58> <B05D>
<BE93> <B098>
<BE97> <B09C>
<BE9B> <B0A0>
<BEA3> <B0A8>
<BEA4> <B0A9>
<BEA7> <B0AC>
<BEA9> <B0AE>
<BEAF> <B0B4>
<BEB3> <B0B8>
<BEB7> <B0BC>
<BF03> <B108>
<BF13> <B118>
<BF1E> <B123>
<BF1F> <B124>
<BF4B> <B150>
<BF73> <B178>
<BF77> <B17C>
<BF8D> <B192>
<BF8E> <B193>
<BFC7> <B1CC>
<BFFF> <B204>
<C003> <B208>
<C007> <B20C>
<C08B> <B290>
<C08F> <B294>
<C0A0> <B2A5>
<C0C3> <B2C8>
<C0C7> <B2CC>
<C0CB> <B2D0>
<C0DF> <B2E4>
<C0E3> <B2E8>
<C0E6> <B2EB>
<C0E7> <B2EC>
<C0E8> <B2ED>
<C0F4> <B2F9>
<C0FB> <B300>
<C14F> <B354>
<C162> <B367>
<C16B> <B370>
<C1BF> <B3C4>
<C1C0> <B3C5>
<C1C7> <B3CC>
<C1D4> <B3D9>
<C213> <B418>
<C217> <B41C>
<C21B> <B420>
<C223> <B428>
<C24B> <B450>
<C24F> <B454>
<C253> <B458>
<C29F> <B4A4>
<C2C3> <B4C8>
<C2D7> <B4DC>
endbfchar
100 beginbfchar
<C2DB> <B4E0>
<C2DF> <B4E4>
<C2E8> <B4ED>
<C2EC> <B4F1>
<C30F> <B514>
<C32B> <B530>
<C333> <B538>
<C347> <B54C>
<C39B> <B5A0>
<C39F> <B5A4>
<C3A3> <B5A8>
<C40B> <B610>
<C40C> <B611>
<C533> <B738>
<C536> <B73B>
<C577> <B77C>
<C578> <B77D>
<C57B> <B780>
<C593> <B798>
<C5A8> <B7AD>
<C5C4> <B7C9>
<C5E7> <B7EC>
<C5EB> <B7F0>
<C5F7> <B7FC>
<C602> <B807>
<C603> <B808>
<C61F> <B824>
<C627> <B82C>
<C63B> <B840>
<C657> <B85C>
<C658> <B85D>
<C65B> <B860>
<C6E3> <B8E8>
<C6E7> <B8EC>
<C6F3> <B8F8>
<C753> <B958>
<C76F> <B974>
<C773> <B978>
<C777> <B97C>
<C77F> <B984>
<C7A7> <B9AC>
<C7AB> <B9B0>
<C7AF> <B9B4>
<C7B8> <B9BD>
<C7C3> <B9C8>
<C7C7> <B9CC>
<C7C9> <B9CE>
<C7CB> <B9D0>
<C7D8> <B9DD>
<C7DF> <B9E4>
<C833> <BA38>
<C837> <BA3C>
<C86B> <BA70>
<C86F> <BA74>
<C880> <BA85>
<C8A3> <BAA8>
<C8A4> <BAA9>
<C8A6> <BAAB>
<C92F> <BB34>
<C931> <BB36>
<C933> <BB38>
<C937> <BB3C>
<C9BB> <BBC0>
<C9F3> <BBF8>
<CA0A> <BC0F>
<CA0F> <BC14>
<CA13> <BC18>
<CA16> <BC1B>
<CA17> <BC1C>
<CA24> <BC29>
<CA2B> <BC30>
<CA83> <BC88>
<CA90> <BC95>
<CA92> <BC97>
<CABB> <BCC0>
<CABF> <BCC4>
<CAEF> <BCF4>
<CAF0> <BCF5>
<CAF3> <BCF8>
<CAF7> <BCFC>
<CB7B> <BD80>
<CB7F> <BD84>
<CB83> <BD88>
<CB94> <BD99>
<CC3F> <BE44>
<CC7F> <BE84>
<CDCB> <BFD0>
<CEA7> <C0AC>
<CEAB> <C0B0>
<CEB7> <C0BC>
<CEBC> <C0C1>
<CEC3> <C0C8>
<CED8> <C0DD>
<CF17> <C11C>
<CF18> <C11D>
<CF1B> <C120>
<CF1F> <C124>
<CF2C> <C131>
<CF33> <C138>
<CF43> <C148>
endbfchar
100 beginbfchar
<CF53> <C158>
<CF87> <C18C>
<CF88> <C18D>
<CF8B> <C190>
<CFBF> <C1C4>
<D013> <C218>
<D017> <C21C>
<D01B> <C220>
<D09F> <C2A4>
<D0A7> <C2AC>
<D0B4> <C2B9>
<D0D7> <C2DC>
<D0D8> <C2DD>
<D0DB> <C2E0>
<D0DF> <C2E4>
<D108> <C30D>
<D163> <C368>
<D2EB> <C4F0>
<D2EF> <C4F4>
<D324> <C529>
<D33F> <C544>
<D343> <C548>
<D345> <C54A>
<D347> <C54C>
<D353> <C558>
<D359> <C55E>
<D377> <C57C>
<D378> <C57D>
<D38C> <C591>
<D3AF> <C5B4>
<D3B3> <C5B8>
<D3B6> <C5BB>
<D3B7> <C5BC>
<D3C1> <C5C6>
<D3C2> <C5C7>
<D3C3> <C5C8>
<D3CB> <C5D0>
<D3E7> <C5EC>
<D3E8> <C5ED>
<D3EB> <C5F0>
<D3EF> <C5F4>
<D3FB> <C600>
<D3FC> <C601>
<D403> <C608>
<D41F> <C624>
<D423> <C628>
<D429> <C62E>
<D43B> <C640>
<D43F> <C644>
<D473> <C678>
<D48F> <C694>
<D4A4> <C6A9>
<D4AB> <C6B0>
<D4AF> <C6B4>
<D4CB> <C6D0>
<D4CF> <C6D4>
<D4FF> <C704>
<D512> <C717>
<D51B> <C720>
<D537> <C73C>
<D53B> <C740>
<D53F> <C744>
<D547> <C74C>
<D54C> <C751>
<D553> <C758>
<D56F> <C774>
<D573> <C778>
<D577> <C77C>
<D57F> <C784>
<D580> <C785>
<D582> <C787>
<D583> <C788>
<D584> <C789>
<D58B> <C790>
<D58C> <C791>
<D58F> <C794>
<D593> <C798>
<D5A0> <C7A5>
<D5A7> <C7AC>
<D5BC> <C7C1>
<D5FB> <C800>
<D5FC> <C801>
<D5FF> <C804>
<D603> <C808>
<D60B> <C810>
<D60C> <C811>
<D610> <C815>
<D617> <C81C>
<D633> <C838>
<D647> <C84C>
<D66B> <C870>
<D66C> <C871>
<D66F> <C874>
<D680> <C885>
<D6F7> <C8FC>
<D6FB> <C900>
<D6FF> <C904>
<D70C> <C911>
<D784> <C989>
<D798> <C99D>
endbfchar
82 beginbfchar
<D7BB> <C9C0>
<D7BC> <C9C1>
<D7BF> <C9C4>
<D7C3> <C9C8>
<D7CB> <C9D0>
<D7CC> <C9D1>
<D7CE> <C9D3>
<D7D0> <C9D5>
<D7D8> <C9DD>
<D7F3> <C9F8>
<D8B8> <CABD>
<DA23> <CC28>
<DA27> <CC2C>
<DA2B> <CC30>
<DA39> <CC3E>
<DA93> <CC98>
<DAA3> <CCA8>
<DAA6> <CCAB>
<DAAF> <CCB4>
<DB03> <CD08>
<DB57> <CD5C>
<DB8F> <CD94>
<DB90> <CD95>
<DB97> <CD9C>
<DBA4> <CDA9>
<DBE3> <CDE8>
<DC1C> <CE21>
<DC53> <CE58>
<DC54> <CE59>
<DC68> <CE6D>
<DCE3> <CEE8>
<DD17> <CF1C>
<DD1F> <CF24>
<DE67> <D06C>
<DE6B> <D070>
<DE77> <D07C>
<DE9F> <D0A4>
<DEA7> <D0AC>
<DEBB> <D0C0>
<DED0> <D0D5>
<DED7> <D0DC>
<DED8> <D0DD>
<DF2B> <D130>
<DF47> <D14C>
<DF9B> <D1A0>
<DFB0> <D1B5>
<E0B3> <D2B8>
<E0B4> <D2B9>
<E10B> <D310>
<E177> <D37C>
<E194> <D399>
<E1B3> <D3B8>
<E1C4> <D3C9>
<E1CB> <D3D0>
<E1E7> <D3EC>
<E257> <D45C>
<E33F> <D544>
<E353> <D558>
<E354> <D559>
<E357> <D55C>
<E35B> <D560>
<E363> <D568>
<E364> <D569>
<E368> <D56D>
<E36F> <D574>
<E383> <D588>
<E384> <D589>
<E3C3> <D5C8>
<E3C7> <D5CC>
<E3FB> <D600>
<E3FF> <D604>
<E410> <D615>
<E433> <D638>
<E437> <D63C>
<E44F> <D654>
<E450> <D655>
<E453> <D658>
<E49A> <D69F>
<E4BF> <D6C4>
<E583> <D788>
<E587> <D78C>
<E593> <D798>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{AC00}{B9FB}{920}\GC{AC01}{B9FC}{920}\GC{AC04}{B9FF}{920}\GC{AC12}{BA0D}{920}\GC{AC15}{BA10}{920}%
\GC{AC16}{BA11}{920}\GC{AC19}{BA14}{920}\GC{AC1C}{BA17}{920}\GC{AC70}{BA6B}{920}\GC{AC74}{BA6F}{920}%
\GC{AC83}{BA7E}{920}\GC{AC8C}{BA87}{920}\GC{ACA0}{BA9B}{920}\GC{ACA8}{BAA3}{920}\GC{ACB0}{BAAB}{920}%
\GC{ACBC}{BAB7}{920}\GC{ACBD}{BAB8}{920}\GC{ACC4}{BABF}{920}\GC{ACE0}{BADB}{920}\GC{ACE1}{BADC}{920}%
\GC{ACE7}{BAE2}{920}\GC{ACE8}{BAE3}{920}\GC{ACF1}{BAEC}{920}\GC{ACF5}{BAF0}{920}\GC{ACFC}{BAF7}{920}%
\GC{AD00}{BAFB}{920}\GC{AD50}{BB4B}{920}\GC{AD6C}{BB67}{920}\GC{AD70}{BB6B}{920}\GC{ADC0}{BBBB}{920}%
\GC{ADDC}{BBD7}{920}\GC{ADF8}{BBF3}{920}\GC{ADF9}{BBF4}{920}\GC{ADFC}{BBF7}{920}\GC{AE00}{BBFB}{920}%
\GC{AE09}{BC04}{920}\GC{AE30}{BC2B}{920}\GC{AE34}{BC2F}{920}\GC{AE38}{BC33}{920}\GC{AE40}{BC3B}{920}%
\GC{AE4C}{BC47}{920}\GC{AECF}{BCCA}{920}\GC{AED8}{BCD3}{920}\GC{AF34}{BD2F}{920}\GC{AFB8}{BDB3}{920}%
\GC{AFC0}{BDBB}{920}\GC{B05D}{BE58}{920}\GC{B098}{BE93}{920}\GC{B09C}{BE97}{920}\GC{B0A0}{BE9B}{920}%
\GC{B0A8}{BEA3}{920}\GC{B0A9}{BEA4}{920}\GC{B0AC}{BEA7}{920}\GC{B0AE}{BEA9}{920}\GC{B0B4}{BEAF}{920}%
\GC{B0B8}{BEB3}{920}\GC{B0BC}{BEB7}{920}\GC{B108}{BF03}{920}\GC{B118}{BF13}{920}\GC{B123}{BF1E}{920}%
\GC{B124}{BF1F}{920}\GC{B150}{BF4B}{920}\GC{B178}{BF73}{920}\GC{B17C}{BF77}{920}\GC{B192}{BF8D}{920}%
\GC{B193}{BF8E}{920}\GC{B1CC}{BFC7}{920}\GC{B204}{BFFF}{920}\GC{B208}{C003}{920}\GC{B20C}{C007}{920}%
\GC{B290}{C08B}{920}\GC{B294}{C08F}{920}\GC{B2A5}{C0A0}{920}\GC{B2C8}{C0C3}{920}\GC{B2CC}{C0C7}{920}%
\GC{B2D0}{C0CB}{920}\GC{B2E4}{C0DF}{920}\GC{B2E8}{C0E3}{920}\GC{B2EB}{C0E6}{920}\GC{B2EC}{C0E7}{920}%
\GC{B2ED}{C0E8}{920}\GC{B2F9}{C0F4}{920}\GC{B300}{C0FB}{920}\GC{B354}{C14F}{920}\GC{B367}{C162}{920}%
\GC{B370}{C16B}{920}\GC{B3C4}{C1BF}{920}\GC{B3C5}{C1C0}{920}\GC{B3CC}{C1C7}{920}\GC{B3D9}{C1D4}{920}%
\GC{B418}{C213}{920}\GC{B41C}{C217}{920}\GC{B420}{C21B}{920}\GC{B428}{C223}{920}\GC{B450}{C24B}{920}%
\GC{B454}{C24F}{920}\GC{B458}{C253}{920}\GC{B4A4}{C29F}{920}\GC{B4C8}{C2C3}{920}\GC{B4DC}{C2D7}{920}%
\GC{B4E0}{C2DB}{920}\GC{B4E4}{C2DF}{920}\GC{B4ED}{C2E8}{920}\GC{B4F1}{C2EC}{920}\GC{B514}{C30F}{920}%
\GC{B530}{C32B}{920}\GC{B538}{C333}{920}\GC{B54C}{C347}{920}\GC{B5A0}{C39B}{920}\GC{B5A4}{C39F}{920}%
\GC{B5A8}{C3A3}{920}\GC{B610}{C40B}{920}\GC{B611}{C40C}{920}\GC{B738}{C533}{920}\GC{B73B}{C536}{920}%
\GC{B77C}{C577}{920}\GC{B77D}{C578}{920}\GC{B780}{C57B}{920}\GC{B798}{C593}{920}\GC{B7AD}{C5A8}{920}%
\GC{B7C9}{C5C4}{920}\GC{B7EC}{C5E7}{920}\GC{B7F0}{C5EB}{920}\GC{B7FC}{C5F7}{920}\GC{B807}{C602}{920}%
\GC{B808}{C603}{920}\GC{B824}{C61F}{920}\GC{B82C}{C627}{920}\GC{B840}{C63B}{920}\GC{B85C}{C657}{920}%
\GC{B85D}{C658}{920}\GC{B860}{C65B}{920}\GC{B8E8}{C6E3}{920}\GC{B8EC}{C6E7}{920}\GC{B8F8}{C6F3}{920}%
\GC{B958}{C753}{920}\GC{B974}{C76F}{920}\GC{B978}{C773}{920}\GC{B97C}{C777}{920}\GC{B984}{C77F}{920}%
\GC{B9AC}{C7A7}{920}\GC{B9B0}{C7AB}{920}\GC{B9B4}{C7AF}{920}\GC{B9BD}{C7B8}{920}\GC{B9C8}{C7C3}{920}%
\GC{B9CC}{C7C7}{920}\GC{B9CE}{C7C9}{920}\GC{B9D0}{C7CB}{920}\GC{B9DD}{C7D8}{920}\GC{B9E4}{C7DF}{920}%
\GC{BA38}{C833}{920}\GC{BA3C}{C837}{920}\GC{BA70}{C86B}{920}\GC{BA74}{C86F}{920}\GC{BA85}{C880}{920}%
\GC{BAA8}{C8A3}{920}\GC{BAA9}{C8A4}{920}\GC{BAAB}{C8A6}{920}\GC{BB34}{C92F}{920}\GC{BB36}{C931}{920}%
\GC{BB38}{C933}{920}\GC{BB3C}{C937}{920}\GC{BBC0}{C9BB}{920}\GC{BBF8}{C9F3}{920}\GC{BC0F}{CA0A}{920}%
\GC{BC14}{CA0F}{920}\GC{BC18}{CA13}{920}\GC{BC1B}{CA16}{920}\GC{BC1C}{CA17}{920}\GC{BC29}{CA24}{920}%
\GC{BC30}{CA2B}{920}\GC{BC88}{CA83}{920}\GC{BC95}{CA90}{920}\GC{BC97}{CA92}{920}\GC{BCC0}{CABB}{920}%
\GC{BCC4}{CABF}{920}\GC{BCF4}{CAEF}{920}\GC{BCF5}{CAF0}{920}\GC{BCF8}{CAF3}{920}\GC{BCFC}{CAF7}{920}%
\GC{BD80}{CB7B}{920}\GC{BD84}{CB7F}{920}\GC{BD88}{CB83}{920}\GC{BD99}{CB94}{920}\GC{BE44}{CC3F}{920}%
\GC{BE84}{CC7F}{920}\GC{BFD0}{CDCB}{920}\GC{C0AC}{CEA7}{920}\GC{C0B0}{CEAB}{920}\GC{C0BC}{CEB7}{920}%
\GC{C0C1}{CEBC}{920}\GC{C0C8}{CEC3}{920}\GC{C0DD}{CED8}{920}\GC{C11C}{CF17}{920}\GC{C11D}{CF18}{920}%
\GC{C120}{CF1B}{920}\GC{C124}{CF1F}{920}\GC{C131}{CF2C}{920}\GC{C138}{CF33}{920}\GC{C148}{CF43}{920}%
\GC{C158}{CF53}{920}\GC{C18C}{CF87}{920}\GC{C18D}{CF88}{920}\GC{C190}{CF8B}{920}\GC{C1C4}{CFBF}{920}%
\GC{C218}{D013}{920}\GC{C21C}{D017}{920}\GC{C220}{D01B}{920}\GC{C2A4}{D09F}{920}\GC{C2AC}{D0A7}{920}%
\GC{C2B9}{D0B4}{920}\GC{C2DC}{D0D7}{920}\GC{C2DD}{D0D8}{920}\GC{C2E0}{D0DB}{920}\GC{C2E4}{D0DF}{920}%
\GC{C30D}{D108}{920}\GC{C368}{D163}{920}\GC{C4F0}{D2EB}{920}\GC{C4F4}{D2EF}{920}\GC{C529}{D324}{920}%
\GC{C544}{D33F}{920}\GC{C548}{D343}{920}\GC{C54A}{D345}{920}\GC{C54C}{D347}{920}\GC{C558}{D353}{920}%
\GC{C55E}{D359}{920}\GC{C57C}{D377}{920}\GC{C57D}{D378}{920}\GC{C591}{D38C}{920}\GC{C5B4}{D3AF}{920}%
\GC{C5B8}{D3B3}{920}\GC{C5BB}{D3B6}{920}\GC{C5BC}{D3B7}{920}\GC{C5C6}{D3C1}{920}\GC{C5C7}{D3C2}{920}%
\GC{C5C8}{D3C3}{920}\GC{C5D0}{D3CB}{920}\GC{C5EC}{D3E7}{920}\GC{C5ED}{D3E8}{920}\GC{C5F0}{D3EB}{920}%
\GC{C5F4}{D3EF}{920}\GC{C600}{D3FB}{920}\GC{C601}{D3FC}{920}\GC{C608}{D403}{920}\GC{C624}{D41F}{920}%
\GC{C628}{D423}{920}\GC{C62E}{D429}{920}\GC{C640}{D43B}{920}\GC{C644}{D43F}{920}\GC{C678}{D473}{920}%
\GC{C694}{D48F}{920}\GC{C6A9}{D4A4}{920}\GC{C6B0}{D4AB}{920}\GC{C6B4}{D4AF}{920}\GC{C6D0}{D4CB}{920}%
\GC{C6D4}{D4CF}{920}\GC{C704}{D4FF}{920}\GC{C717}{D512}{920}\GC{C720}{D51B}{920}\GC{C73C}{D537}{920}%
\GC{C740}{D53B}{920}\GC{C744}{D53F}{920}\GC{C74C}{D547}{920}\GC{C751}{D54C}{920}\GC{C758}{D553}{920}%
\GC{C774}{D56F}{920}\GC{C778}{D573}{920}\GC{C77C}{D577}{920}\GC{C784}{D57F}{920}\GC{C785}{D580}{920}%
\GC{C787}{D582}{920}\GC{C788}{D583}{920}\GC{C789}{D584}{920}\GC{C790}{D58B}{920}\GC{C791}{D58C}{920}%
\GC{C794}{D58F}{920}\GC{C798}{D593}{920}\GC{C7A5}{D5A0}{920}\GC{C7AC}{D5A7}{920}\GC{C7C1}{D5BC}{920}%
\GC{C800}{D5FB}{920}\GC{C801}{D5FC}{920}\GC{C804}{D5FF}{920}\GC{C808}{D603}{920}\GC{C810}{D60B}{920}%
\GC{C811}{D60C}{920}\GC{C815}{D610}{920}\GC{C81C}{D617}{920}\GC{C838}{D633}{920}\GC{C84C}{D647}{920}%
\GC{C870}{D66B}{920}\GC{C871}{D66C}{920}\GC{C874}{D66F}{920}\GC{C885}{D680}{920}\GC{C8FC}{D6F7}{920}%
\GC{C900}{D6FB}{920}\GC{C904}{D6FF}{920}\GC{C911}{D70C}{920}\GC{C989}{D784}{920}\GC{C99D}{D798}{920}%
\GC{C9C0}{D7BB}{920}\GC{C9C1}{D7BC}{920}\GC{C9C4}{D7BF}{920}\GC{C9C8}{D7C3}{920}\GC{C9D0}{D7CB}{920}%
\GC{C9D1}{D7CC}{920}\GC{C9D3}{D7CE}{920}\GC{C9D5}{D7D0}{920}\GC{C9DD}{D7D8}{920}\GC{C9F8}{D7F3}{920}%
\GC{CABD}{D8B8}{920}\GC{CC28}{DA23}{920}\GC{CC2C}{DA27}{920}\GC{CC30}{DA2B}{920}\GC{CC3E}{DA39}{920}%
\GC{CC98}{DA93}{920}\GC{CCA8}{DAA3}{920}\GC{CCAB}{DAA6}{920}\GC{CCB4}{DAAF}{920}\GC{CD08}{DB03}{920}%
\GC{CD5C}{DB57}{920}\GC{CD94}{DB8F}{920}\GC{CD95}{DB90}{920}\GC{CD9C}{DB97}{920}\GC{CDA9}{DBA4}{920}%
\GC{CDE8}{DBE3}{920}\GC{CE21}{DC1C}{920}\GC{CE58}{DC53}{920}\GC{CE59}{DC54}{920}\GC{CE6D}{DC68}{920}%
\GC{CEE8}{DCE3}{920}\GC{CF1C}{DD17}{920}\GC{CF24}{DD1F}{920}\GC{D06C}{DE67}{920}\GC{D070}{DE6B}{920}%
\GC{D07C}{DE77}{920}\GC{D0A4}{DE9F}{920}\GC{D0AC}{DEA7}{920}\GC{D0C0}{DEBB}{920}\GC{D0D5}{DED0}{920}%
\GC{D0DC}{DED7}{920}\GC{D0DD}{DED8}{920}\GC{D130}{DF2B}{920}\GC{D14C}{DF47}{920}\GC{D1A0}{DF9B}{920}%
\GC{D1B5}{DFB0}{920}\GC{D2B8}{E0B3}{920}\GC{D2B9}{E0B4}{920}\GC{D310}{E10B}{920}\GC{D37C}{E177}{920}%
\GC{D399}{E194}{920}\GC{D3B8}{E1B3}{920}\GC{D3C9}{E1C4}{920}\GC{D3D0}{E1CB}{920}\GC{D3EC}{E1E7}{920}%
\GC{D45C}{E257}{920}\GC{D544}{E33F}{920}\GC{D558}{E353}{920}\GC{D559}{E354}{920}\GC{D55C}{E357}{920}%
\GC{D560}{E35B}{920}\GC{D568}{E363}{920}\GC{D569}{E364}{920}\GC{D56D}{E368}{920}\GC{D574}{E36F}{920}%
\GC{D588}{E383}{920}\GC{D589}{E384}{920}\GC{D5C8}{E3C3}{920}\GC{D5CC}{E3C7}{920}\GC{D600}{E3FB}{920}%
\GC{D604}{E3FF}{920}\GC{D615}{E410}{920}\GC{D638}{E433}{920}\GC{D63C}{E437}{920}\GC{D654}{E44F}{920}%
\GC{D655}{E450}{920}\GC{D658}{E453}{920}\GC{D69F}{E49A}{920}\GC{D6C4}{E4BF}{920}\GC{D788}{E583}{920}%
\GC{D78C}{E587}{920}\GC{D798}{E593}{920}%

\GlyphSourceBegin{KRS}{0}{FAHYEB+NotoSansCJKsc-Regular}{-1002 -1048 2928 1808}{880}{-120}{47611 [920] 47976 [920] 48171 [920] 48175 [920] 49015 [920] 49600 [920] 50663 [920] 51364 [920] 51507 [920] 51843 [920] 53463 [920] 54079 [920] 54136 [920] 54191 [920] 54248 [920] 54313 [920] 54415 [920] 54436 [920] 54475 [920] 54611 [920] 54647 [920] 55244 [920] 55480 [920] 55843 [920] 58199 [920] 58419 [920]}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
26 beginbfchar
<B9FB> <AC00>
<BB68> <AD6D>
<BC2B> <AE30>
<BC2F> <AE34>
<BF77> <B17C>
<C1C0> <B3C5>
<C5E7> <B7EC>
<C8A4> <BAA9>
<C933> <BB38>
<CA83> <BC88>
<D0D7> <C2DC>
<D33F> <C544>
<D378> <C57D>
<D3AF> <C5B4>
<D3E8> <C5ED>
<D429> <C62E>
<D48F> <C694>
<D4A4> <C6A9>
<D4CB> <C6D0>
<D553> <C758>
<D577> <C77C>
<D7CC> <C9D1>
<D8B8> <CABD>
<DA23> <CC28>
<E357> <D55C>
<E433> <D638>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{AC00}{B9FB}{920}\GC{AD6D}{BB68}{920}\GC{AE30}{BC2B}{920}\GC{AE34}{BC2F}{920}\GC{B17C}{BF77}{920}%
\GC{B3C5}{C1C0}{920}\GC{B7EC}{C5E7}{920}\GC{BAA9}{C8A4}{920}\GC{BB38}{C933}{920}\GC{BC88}{CA83}{920}%
\GC{C2DC}{D0D7}{920}\GC{C544}{D33F}{920}\GC{C57D}{D378}{920}\GC{C5B4}{D3AF}{920}\GC{C5ED}{D3E8}{920}%
\GC{C62E}{D429}{920}\GC{C694}{D48F}{920}\GC{C6A9}{D4A4}{920}\GC{C6D0}{D4CB}{920}\GC{C758}{D553}{920}%
\GC{C77C}{D577}{920}\GC{C9D1}{D7CC}{920}\GC{CABD}{D8B8}{920}\GC{CC28}{DA23}{920}\GC{D55C}{E357}{920}%
\GC{D638}{E433}{920}%

\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\Pre}{}
\hypersetup{pdflinkmargin=0pt,pdftitle={Emmy Noether, Selected Mathematical Papers, 1907–1930},
pdfsubject={Thirty-three papers in German, with the Russian summary of paper 35, and in translation. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Emmy Noether, with the work of Kurt Hentzelt edited by Emmy Noether},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\PanelTarget}[1]{\pdfdest name {\Pre#1} fit\relax\zref@labelbyprops{#1}{abspage}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\RecordNote}{}\newcommand{\RecordCall}{}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\Pre#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}

\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}

\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{German}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\newcommand{\Language}[6]{\csdef{L@#1@name}{#2}\csdef{L@#1@code}{#3}\csdef{L@#1@pattern}{#4}\csdef{L@#1@setup}{#5}\csdef{L@#1@words}{#6}}
\newcommand{\Words}[8]{\def\WContents{#1}\def\WGlossary{#2}\def\WNotation{#3}\def\WPaper{#4}\def\WOriginal{#5}\def\WSummary{#6}\def\WSummaryOther{#7}\def\WPage{#8}}
\newcommand{\ListKey}{list-1}\newcommand{\GlossaryKey}{glossary}\newcommand{\SymbolsKey}{symbols}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.42em plus .2em\relax}\unskip}
\newcommand{\EnterLanguage}[1]{\renewcommand{\Here}{#1}\renewcommand{\Other}{de}%
 \edef\HereName{\noexpand\csname L@#1@name\noexpand\endcsname}\expandafter\let\expandafter\HereCode\csname L@#1@code\endcsname
 \renewcommand{\ListKey}{#1-list}\renewcommand{\GlossaryKey}{#1-glossary}\renewcommand{\SymbolsKey}{#1-symbols}%
 \csname L@#1@setup\endcsname\csname L@#1@words\endcsname
 \renewcommand{\OtherName}{\WOriginal}}
\newcommand{\ReaderLanguage}[1]{%
 \ifcsname l@\csname L@#1@pattern\endcsname\endcsname\language\csname l@\csname L@#1@pattern\endcsname\endcsname\else
 \ifcsname l@nohyphenation\endcsname\language\csname l@nohyphenation\endcsname\else\language255 \fi\fi
 \typeout{Reader language #1, hyphenation \csname L@#1@pattern\endcsname: \ifcsname l@\csname L@#1@pattern\endcsname\endcsname patterns \the\language\else none\fi}%
 \lefthyphenmin=2 \righthyphenmin=2 \frenchspacing}
\makeatother

\makeatletter
\newcommand{\UA@i}{\leavevmode\pdfliteral direct{/Span<</ActualText<FEFF0456>>>BDC}\char105\pdfliteral direct{EMC}}
\newcommand{\UA@I}{\leavevmode\pdfliteral direct{/Span<</ActualText<FEFF0406>>>BDC}\char73\pdfliteral direct{EMC}}
\newcommand{\UkrainianLetters}{\expandafter\let\csname T2A\string\cyrii\endcsname\UA@i\expandafter\let\csname T2A\string\CYRII\endcsname\UA@I}
\makeatother
\input{t5letters}

\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Emmy Noether}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\Current%
 \hfil\Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Emmy Noether}\quad\HereName\hfil
 \Go{\ListKey}{\WContents}\quad\Go{\GlossaryKey}{\WGlossary}\quad\Go{\SymbolsKey}{\WNotation}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\PaperStart}[3]{%
 \par\addvspace{21pt plus 2pt minus 3pt}\Needspace{13\baselineskip}%
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#1. #3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries
 \WPaper\enspace #1\quad\textcolor{Hairline}{/}\quad #2\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\makeatletter
\newcommand{\PlacePrint}[5]{\csgappto{NoeSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\fontencoding{T1}\fontfamily{lmss}\selectfont\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname NoeSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\newcommand{\Historic}[2]{\Go{\Here-s-#1}{#2}}
\newcommand{\HistoryTarget}[1]{\leavevmode\AtKey{\Here-s-#1}}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\PairedNote}[3]{\hyperlink{#1}{\srcfnmark{#2}}\srcfntext{#2}{\hypertarget{#1}{}#3}}
\newcommand{\TableHead}[2]{\PanelTarget{\Here-table-#1}\noindent{\sffamily\small\color{Ink}\Go{cover}{\bfseries Emmy Noether}\quad\HereName\quad 2\hfill #2\hfill\Go{\ListKey}{\WContents}\quad\Go{\Here-f-2-90}{90}\quad\Go{\Other-table-#1}{\OtherName\enspace\(\rightarrow\)}\quad\thepage}\par\vskip4pt\Rule}
\newcommand{\SummaryStart}{\clearpage\marks\PaperMarks{35}%
 \AtKey{\Here-summary-35}\noindent{\small\sffamily\color{Ochre}35\quad\WSummary
 \hfill\Go{\Other-summary-35}{\WSummaryOther\enspace\(\rightarrow\)}}\par\nobreak}

\newcommand{\LHead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\hfill\makebox[.109\linewidth][r]{\HereCode}\makebox[.109\linewidth][r]{DE}}\par\vskip 6pt\Rule}
\newcommand{\LRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{\Here-#1}{\strut#3}\par\vskip 1pt\Go{de-#1}{\normalfont\fontencoding{T1}\fontfamily{lmr}\itshape\strut#4}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{\Here-#1}{\PageFor{\Here-#1}}}\makebox[.109\linewidth][r]{\sffamily\Go{de-#1}{\PageFor{de-#1}}}}\par\vfil\Rule}

\makeatletter
\newcommand{\srcnumdisplay}[3][3.4em]{%
 \ifvmode
  \medskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}%
  \begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering\(\displaystyle #3\)\end{minipage}\par\medskip\@doendpe
 \else
  \begingroup\tagsleft@true\let\veqno\@@leqno\begin{equation*}#3\tag*{#2}\end{equation*}\endgroup
 \fi\ignorespaces}
\@ifundefined{T2A/cmr/m/n}{\DeclareFontFamily{T2A}{cmr}{}%
 \DeclareFontShape{T2A}{cmr}{m}{n}{<->ssub * LibertinusSerif-LF/m/n}{}%
 \DeclareFontShape{T2A}{cmr}{m}{it}{<->ssub * LibertinusSerif-LF/m/it}{}%
 \DeclareFontShape{T2A}{cmr}{bx}{n}{<->ssub * LibertinusSerif-LF/b/n}{}%
 \DeclareFontShape{T2A}{cmr}{bx}{it}{<->ssub * LibertinusSerif-LF/b/it}{}}{}
\@ifundefined{T2A/lmr/m/n}{\DeclareFontFamily{T2A}{lmr}{}%
 \DeclareFontShape{T2A}{lmr}{m}{n}{<->ssub * LibertinusSerif-LF/m/n}{}%
 \DeclareFontShape{T2A}{lmr}{m}{it}{<->ssub * LibertinusSerif-LF/m/it}{}%
 \DeclareFontShape{T2A}{lmr}{bx}{n}{<->ssub * LibertinusSerif-LF/b/n}{}%
 \DeclareFontShape{T2A}{lmr}{bx}{it}{<->ssub * LibertinusSerif-LF/b/it}{}}{}
\@ifundefined{T2A/lmss/m/n}{\DeclareFontFamily{T2A}{lmss}{}%
 \DeclareFontShape{T2A}{lmss}{m}{n}{<->ssub * LibertinusSans-LF/m/n}{}%
 \DeclareFontShape{T2A}{lmss}{m}{it}{<->ssub * LibertinusSans-LF/m/it}{}%
 \DeclareFontShape{T2A}{lmss}{bx}{n}{<->ssub * LibertinusSans-LF/b/n}{}%
 \DeclareFontShape{T2A}{lmss}{bx}{it}{<->ssub * LibertinusSans-LF/b/it}{}}{}
\@ifundefined{T2A/cmss/m/n}{\DeclareFontFamily{T2A}{cmss}{}%
 \DeclareFontShape{T2A}{cmss}{m}{n}{<->ssub * LibertinusSans-LF/m/n}{}%
 \DeclareFontShape{T2A}{cmss}{m}{it}{<->ssub * LibertinusSans-LF/m/it}{}%
 \DeclareFontShape{T2A}{cmss}{bx}{n}{<->ssub * LibertinusSans-LF/b/n}{}%
 \DeclareFontShape{T2A}{cmss}{bx}{it}{<->ssub * LibertinusSans-LF/b/it}{}}{}
\@ifundefined{T5/cmr/m/n}{\DeclareFontFamily{T5}{cmr}{\hyphenchar\font45 }%
 \DeclareFontShape{T5}{cmr}{m}{n}{<->ssub * lmr/m/n}{}\DeclareFontShape{T5}{cmr}{m}{it}{<->ssub * lmr/m/it}{}%
 \DeclareFontShape{T5}{cmr}{bx}{n}{<->ssub * lmr/bx/n}{}\DeclareFontShape{T5}{cmr}{bx}{it}{<->ssub * lmr/bx/it}{}}{}
\makeatother

\newcommand{\GloHead}[5]{\noindent{\footnotesize\sffamily\bfseries\color{Ochre}\makebox[.05\linewidth][l]{}\makebox[.29\linewidth][l]{#1}\makebox[.30\linewidth][l]{#2}\makebox[.055\linewidth][r]{#3}\makebox[.055\linewidth][r]{#4}\hfill\makebox[.225\linewidth][l]{#5}}\par\smallskip\Rule}
\newcommand{\GloRow}[4]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.2pt\footnotesize
 \AtKey{\Here-g-#1}\makebox[.05\linewidth][l]{\sffamily\color{Ochre}#1}%
 \parbox[t]{.285\linewidth}{\raggedright\Go{de-example-#1}{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont\strut #2}}\hspace{.005\linewidth}%
 \parbox[t]{.295\linewidth}{\raggedright\Go{\Here-example-#1}{\strut #3}}\hspace{.005\linewidth}%
 \makebox[.055\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
 \makebox[.055\linewidth][r]{\sffamily\Go{\Here-example-#1}{\PageFor{\Here-example-#1}}}\hfill
 \parbox[t]{.225\linewidth}{\raggedright\scriptsize\strut #4\strut}\vskip 2.2pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\GloRef}[2]{\Go{\Here-w-#1}{#2}}
\newcommand{\GloWork}[3]{\par\addvspace{3.2pt}\noindent\hangindent=1.2em\hangafter=1 {\small\AtKey{\Here-w-#1}#2\enspace\href{#3}{\sffamily\footnotesize [Online]}\par}}
\newcommand{\GloSym}[5]{\par\addvspace{3.5pt}\noindent\begin{minipage}{\linewidth}\small\raggedright
 {\normalsize\color{Ink}#3}\hfill{\sffamily\footnotesize #5\ #1\quad\Go{de-f-#1-#2}{DE\ #2}\quad\Go{\Here-f-#1-#2}{\csname L@\Here @code\endcsname\ #2}}\par\vskip 1pt #4\par\vskip 2.5pt\Rule\end{minipage}\par}
\newcommand{\WPageOf}[1]{\WPage~#1}
\newcommand{\PageBehind}[2]{\renewcommand{\WPageOf}[1]{#1##1#2\WPage}}
\newcommand{\F}[2]{\Go{\Here-f-#1-#2}{\WPageOf{#2}}}
\newcommand{\Gl}[2]{\Go{\Here-g-#1}{#2}}

\Language{de}{German}{DE}{ngerman}{}{\Words{Contents}{Glossary}{Notation}{ARBEIT}{English}{Russian summary}{English}{p.}}
\Language{en}{English}{EN}{english}{}{\Words{Contents}{Glossary}{Notation}{PAPER}{German}{English translation of the Russian summary}{Russian}{p.}}
\Language{zh}{简体中文}{{\GlyphFace{SC}简}}{nohyphenation}{\GlyphFace{SC}\WideSigns\PageBehind{第~}{~}}{\Words{目录}{术语表}{记号}{论文}{德文原文}{俄文摘要的中文译文}{俄文原文}{页}}
\Language{zt}{繁體中文}{{\GlyphFace{TC}繁}}{nohyphenation}{\GlyphFace{TC}\WideSigns\PageBehind{第~}{~}}{\Words{目錄}{術語表}{記號}{論文}{德文原文}{俄文摘要的中文譯文}{俄文原文}{頁}}
\Language{ja}{日本語}{{\GlyphFace{JP}日}}{nohyphenation}{\GlyphFace{JP}\PageBehind{}{~}}{\Words{目次}{用語集}{記号}{論文}{ドイツ語原文}{ロシア語要約の日本語訳}{ロシア語原文}{頁}}
\Language{ko}{한국어}{{\GlyphFace{KR}한}}{nohyphenation}{\GlyphFace{KR}\KeepSpaces\PageBehind{}{}}{\Words{목차}{용어집}{기호}{논문}{독일어 원문}{러시아어 요약의 한국어 번역}{러시아어 원문}{쪽}}
\renewcommand{\Languages}{de,en,zh,zt,ja,ko}
\hypersetup{pdftitle={Emmy Noether, Selected Mathematical Papers, 1907–1930. Original texts with AI translations into English, Chinese, Japanese and Korean}}

\makeatletter
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=11mm\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\scriptsize\color{Ink}#2\par}}%
\parbox[t]{\TitleCol}{\raggedright\small\Go{de-#1}{\strut#3}\par\vskip 1pt\Go{en-#1}{\itshape\strut#4}}%
\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\sffamily\footnotesize\Go{\LC-#1}{\PageFor{\LC-#1}}}}}\par\vfil\Rule}
\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-14mm\relax}\@for\LC:=\Languages\do{\addtolength{\TitleCol}{-\PageCol}}}
\makeatother
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{1–11}\qquad\Go{list-2}{12–23}\qquad\Go{list-3}{24–36}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{edition}{Edition}\hfill\thepage}\par}

\usepackage{onepass}
\begin{document}
\Drop{cover}{0}{Emmy Noether}
\noindent\Series{READING EDITION IN SEVERAL LANGUAGES}\hfill{\sffamily\small\color{Sea}1907\enspace–\enspace1930}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Emmy Noether}\par
\vskip 5mm
\noindent{\fontsize{29}{34}\selectfont\color{Ink}Selected Mathematical Papers\par}
\vskip 4mm
\noindent{\Large\color{Ink}1907–1930}\par
\vskip 5mm\Rule\vskip 5mm
\noindent{\large Thirty-three papers on invariants, the calculus of variations, ideal theory and representations, including Kurt Hentzelt's work edited by Noether.\par}
\vskip 8mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{17}{20}\selectfont #2}\kern 3pt\hbox{\normalsize\color{Ink}#3}}\hfil\raisebox{8pt}{\normalsize\sffamily PDF p.~\PageFor{#1}\enspace{\large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\newcommand{\LanguageChoice}[3]{\Go{#1}{\hbox to.47\linewidth{\vrule width 0pt height 17pt depth 8pt{\fontsize{14}{17}\selectfont #2}\enspace{\small\color{Ink}#3}\hfil{\small\sffamily p.~\PageFor{#1}}}}}
\noindent\Series{READ THE TEXTS}\par\vskip 5pt\Rule
\ReadingChoice{de-1}{AI-transcribed original texts}{German, with the Russian summary of paper 35}
\ReadingChoice{en-1}{English translations}{AI translations of the selected texts}
\vskip 9pt\noindent\Series{AI TRANSLATIONS INTO OTHER LANGUAGES}\par\vskip 5pt\Rule
\noindent\LanguageChoice{zh-list}{{\GlyphFace{SC}简体中文}}{Chinese, simplified}\hfill\LanguageChoice{zt-list}{{\GlyphFace{TC}繁體中文}}{Chinese, traditional}\par\Rule
\noindent\LanguageChoice{ja-list}{{\GlyphFace{JP}日本語}}{Japanese}\hfill\LanguageChoice{ko-list}{{\GlyphFace{KR}한국어}}{Korean}\par\Rule
\endgroup
\vskip 8mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS IN ALL LANGUAGES}\par\vskip 6pt
\raggedright
\Go{list-1}{Papers 1–11}\enspace\textcolor{Hairline}{/}\enspace\Go{list-2}{12–23}\enspace\textcolor{Hairline}{/}\enspace\Go{list-3}{24–36}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation in the papers}\par\smallskip
\Go{edition}{Texts, sources and credits}\par\smallskip
\Go{further}{The translations into other languages}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.94\linewidth}
\raggedright\small Paper numbers follow the collected edition. The selection comprises 1–16, 18–31, 33, 35 and 36. Each language opens with its own contents and ends with its own glossary and notation guide. The letters at the top of a page lead to the same paper in the other languages. The papers in Spanish, French, Russian, Ukrainian and Vietnamese form \href{https://hexagonmath.org/2612.03292}{a volume of their own}.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Papers 1–11}
\Banner{CONTENTS\quad / \quad 1}{Papers 1–11}
\THead
\TRow{1}{1907}{Über die Bildung des Formensystems der ternären biquadratischen Form}{On the Formation of the Form System of the Ternary Biquadratic Form}
\TRow{2}{1908}{Über die Bildung des Formensystems der ternären biquadratischen Form}{On the Formation of the Form System of the Ternary Biquadratic Form}
\TRow{3}{1910}{Zur Invariantentheorie der Formen von \(n\) Variabeln}{On the Invariant Theory of Forms in \(n\) Variables}
\TRow{4}{1911}{Zur Invariantentheorie der Formen von \(n\) Variabeln}{On the Invariant Theory of Forms in \(n\) Variables}
\TRow{5}{1913}{Rationale Funktionenkörper}{Rational Function Fields}
\TRow{6}{1915}{Körper und Systeme rationaler Funktionen}{Fields and Systems of Rational Functions}
\TRow{7}{1916}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}{The Finiteness Theorem for the Invariants of Finite Groups}
\TRow{8}{1916}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}{On the Polynomial Representation of the Invariants of a System of Arbitrarily Many Ground Forms}
\TRow{9}{1916}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}{The Most General Domains of Integral Transcendental Numbers}
\TRow{10}{1916}{Die Funktionalgleichungen der isomorphen Abbildung}{The Functional Equations of the Isomorphic Mapping}
\TRow{11}{1918}{Gleichungen mit vorgeschriebener Gruppe}{Equations with Prescribed Group}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Papers 12–23}
\Banner{CONTENTS\quad / \quad 2}{Papers 12–23}
\THead
\TRow{12}{1918}{Invarianten beliebiger Differentialausdrücke}{Invariants of Arbitrary Differential Expressions}
\TRow{13}{1918}{Invariante Variationsprobleme}{Invariant Variational Problems}
\TRow{14}{1919}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}{The Arithmetic Theory of Algebraic Functions of One Variable in Its Relation to the Other Theories and to the Theory of Number Fields}
\TRow{15}{1919}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}{The Finiteness of the System of Integral Invariants of Binary Forms}
\TRow{16}{1920}{Zur Reihenentwicklung in der Formentheorie}{On Series Expansion in Form Theory}
\TRow{18}{1921}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}{On a Work on Elimination Theory by K. Hentzelt, Who Fell in the War}
\TRow{19}{1921}{Idealtheorie in Ringbereichen}{Ideal Theory in Ring Domains}
\TRow{20}{1922}{Ein algebraisches Kriterium für absolute Irreduzibilität}{An Algebraic Criterion for Absolute Irreducibility}
\TRow{21}{1922}{Formale Variationsrechnung und Differentialinvarianten}{Formal Calculus of Variations and Differential Invariants}
\TRow{22}{1923}{Bearbeitung von K. Hentzelt \(\dagger\): Zur Theorie der Polynomideale und Resultanten}{K. Hentzelt, On the Theory of Polynomial Ideals and Resultants, edited by Emmy Noether}
\TRow{23}{1923}{Algebraische und Differentialinvarianten}{Algebraic and Differential Invariants}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Papers 24–36}
\Banner{CONTENTS\quad / \quad 3}{Papers 24–36}
\THead
\TRow{24}{1923}{Eliminationstheorie und allgemeine Idealtheorie}{Elimination Theory and General Ideal Theory}
\TRow{25}{1924}{Eliminationstheorie und Idealtheorie}{Elimination Theory and Ideal Theory}
\TRow{26}{1924}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}{Abstract Construction of Ideal Theory in the Algebraic Number Field}
\TRow{27}{1925}{Hilbertsche Anzahlen in der Idealtheorie}{Hilbert Numbers in Ideal Theory}
\TRow{28}{1925}{Gruppencharaktere und Idealtheorie}{Group Characters and Ideal Theory}
\TRow{29}{1926}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik \(p\)}{The Finiteness Theorem for the Invariants of Finite Linear Groups of Characteristic \(p\)}
\TRow{30}{1927}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}{Abstract Construction of Ideal Theory in Algebraic Number and Function Fields}
\TRow{31}{1927}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}{The Discriminant Theorem for Orders of an Algebraic Number Field or Function Field}
\TRow{33}{1930}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}{Hypercomplex Quantities and Representation Theory from an Arithmetic Point of View}
\TRow{35}{1929}{Über Maximalbereiche aus ganzzahligen Funktionen}{On Maximal Domains of Integral Functions}
\TRow{36}{1930}{Idealdifferentiation und Differente}{Ideal Differentiation and the Different}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\csname L@de@words\endcsname
\bookmark[dest=\Pre de-1,level=0]{AI-transcribed original texts}
\setcounter{footnote}{0}\selectlanguage{ngerman}
\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\providecommand{\srcdisplay}[2]{%
  \par\smallskip\noindent
  \makebox[3.2em][l]{#1}%
  \makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2$}%
  \par\smallskip}
\providecommand{\srcdisplaytwo}[3]{%
  \par\smallskip\noindent
  \makebox[3.2em][l]{#1}%
  \makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2\qquad #3$}%
  \par\smallskip}
\providecommand{\srcdisplayblock}[2]{%
  \par\smallskip\noindent
  \begin{minipage}[c]{3.2em}\raggedright #1\end{minipage}%
  \begin{minipage}[c]{\dimexpr\linewidth-3.2em\relax}\centering
    \(\displaystyle\begin{aligned}#2\end{aligned}\)%
  \end{minipage}%
  \par\smallskip}
\makeatother
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\makeatletter
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\rcdots}{\,\cdots\,}
\providecommand{\srcfn}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnote{#2}%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfnmark}[1]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotemark%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfntext}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotetext{#2}%
  \endgroup}
\makeatother
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\srcnumdisplay}[3][3.4em]{%
  \par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}%
  \begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\srcspaced}[1]{\leavevmode{\lsstyle\hyphenchar\font=-1 #1}}\providecommand{\srcspacedit}[1]{\leavevmode{\itshape\lsstyle\hyphenchar\font=-1 #1}}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mRprime}{\mathfrak{R}'}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\texorpdfstring}[2]{#1}
\PaperStart{1}{1907}{Über die Bildung des Formensystems der ternären biquadratischen Form}\NFolio{1}{176}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\begin{center}
{\Large\bfseries 1. Über die Bildung des Formensystems der ternären\ biquadratischen Form.}\par
\vspace{1.2em}
Von \srcspaced{Emmy Noether}.\par
\vspace{0.8em}
(Auszug aus der Dissertation der Verfasserin.)\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907), S. 176--179
\end{center}

Mit dem Formensystem der ternären biquadratischen Form beschäftigen sich Arbeiten von \srcspaced{Gordan}, \srcspaced{Maisano} und \srcspaced{Pascal}\srcfn{1)}{\srcspaced{P. Gordan}, Über das volle Formensystem der ternären biquadratischen Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen Bd. XVII, S. 217 bis 233. 1880); \srcspaced{G. Maisano}, 1. Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado (Giorn. di Battaglini XIX). 2. Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria (Rend. Circ. Mat. di Palermo I. 1887); \srcspaced{E. Pascal}, Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905).}. Herr \srcspaced{Gordan} stellt das vollständige, aus 54 Bildungen bestehende, Formensystem der speziellen automorphen Form: $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ unter Zugrundelegung ähnlicher Prinzipien auf, wie er sie für die Formensysteme im binären Gebiet gegeben hat.

Bei Herrn \srcspaced{Maisano} sind für die allgemeine biquadratische \protect\Example{24}Form die Formen bis zur 5. Ordnung\srcfn{2)}{Unter \glqq{}Ordnung\grqq{} soll die Dimension in den Koeffizienten, unter \glqq{}Grad\grqq{} die in den Variablen verstanden werden.} einschließlich aufgestellt, sowie einige Invarianten, Kovarianten und Kontravarianten höherer Ordnung, nach der von Herrn \srcspaced{Gordan} in Band I der Math. Annalen für die ternäre kubische Form angewandten Methode. Herr \srcspaced{Pascal} beschäftigt sich, unter Benützung der \NFolio{1}{177}Maisanoschen Resultate hauptsächlich mit der Frage nach dem Zerfallen der biquadratischen Form in Faktoren\srcfn{1)}{In der zweiten kurzen Note versucht Herr \srcspaced{Maisano} eine lineare Abhängigkeit der 3 Kovarianten 6. Ordnung und 6. Grades nachzuweisen. Im Gegensatz zu diesem nicht ganz vollständigen Beweis glaubt Herr \srcspaced{Pascal} die lineare Unabhängigkeit der 3 Kovarianten 6. Ordnung, ebenso wie diejenige der 3 Invarianten 9. Ordnung bewiesen zu haben. Daß aber in der Tat eine lineare Relation zwischen den 3 Kovarianten einerseits, den 3 Invarianten andererseits existiert, hat sich im Laufe meiner Rechnungen ergeben; und zwar lauten die expliziten Formeln in der Bezeichnungsweise \srcspaced{Pascal}'s:
\[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta.
\]
\[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}.

\srcspaced{Das Ziel meiner Untersuchungen ist die Aufstellung des Formensystems für die allgemeine ternäre biquadratische Form; und zwar werden zunächst nur die Hauptgrundlagen gegeben, ein sogenanntes \glqq{}relativ vollständiges System\grqq{}}\srcfn{2)}{Für die Bezeichnung vgl. \srcspaced{Gordan-Kerschensteiner}, Vorlesungen über Invariantentheorie, Bd. II, S. 227.}\srcspaced{ aufgestellt.}

Der Grundgedanke der Systembildung ternärer Formen ist derselbe wie im binären Gebiet. Ausgehend von einem ersten relativ vollständigen System --- dem System der aus dem Binären übernommenen Formen --- gelangt man nach bestimmter Gesetzmäßigkeit zu Systemen mit immer höherem Modul, solange bis das System eines Moduls --- der Modul als Grundform genommen --- endlich und bekannt wird, oder auch bis ein Modul sich reduzieren läßt auf Formen, die Invarianten zum Faktor haben. Durch Überschiebung des relativ vollständigen Systems über das System des Moduls entsteht im ersten Fall das absolut vollständige System, während im zweiten Fall relativ vollständiges und absolut vollständiges System identisch werden. Infolge der durch Herrn \srcspaced{Hilbert} allgemein bewiesenen Endlichkeit der Formensysteme muß dies Verfahren notwendig zu einem Abschluß führen.

In unserm Fall läßt sich der Modul $(abc)$ des ersten relativ vollständigen Systems zurückführen auf die Moduln
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{und}\quad \nu=(abu)^4;
\]
daraus ergibt sich leicht das relativ vollständige System mod $\nu$. Als Reihe der Moduln wählen wir nun die Formen:
\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\]
\[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots
\]
und adjungieren als weitere Moduln zwei bei der Bildung des relativ vollständigen Systems mod $s$ auftretende quadratische Formen, $u_\varrho^2$ und $t_x^2$. Es läßt sich dann zeigen, daß der auf $s$ folgende Modul $(ss'u)^4$ reduzibel ist auf den Modul $(\varrho,t)$. Da aber das simultane System zweier quadratischer Formen endlich und bekannt ist, ist damit der oben gekennzeichnete Abschluß erreicht. Als relativ vollständiges System mod $(\varrho,t)$ ergeben sich 331 Bildungen. ---

Noch mache ich einige Angaben bezüglich der angewandten Methode.

Der Grundprozeß zur Erzeugung von Formen, der \srcspaced{Faltungsprozeß}, läßt sich im ternären Gebiet folgendermaßen definieren:

Ersetzt man in einem symbolischen Produkt
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\]
die Faktorenpaare
\[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{oder}\ s_xu_\tau & t_xu_\tau\ \text{oder}\ t_xu_\sigma\\[0.45em]
\text{resp. durch} & (stu) & (\sigma\tau x) & s_\sigma\ \text{oder}\ s_\tau & t_\tau\ \text{oder}\ t_\sigma\\[0.45em]
\text{Faltung} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\]
so sind die entstehenden Formen durch Faltung aus der ursprünglichen hervorgegangen\srcfn{1)}{\srcspaced{Gordan}. Math. Annalen, Bd. XVII, S. 219.}.

Dabei kann noch stets: $s_\sigma=0;\ t_\tau=0$ gesetzt werden. Für den Zusammenhang der einzelnen Faltungen gilt dabei der Satz:

\srcspaced{Die Faltungen I und II sind Grundfaltungen, aus denen sich, unabhängig von der Reihenfolge der Zusammensetzung, die Faltungen III und IV zusammensetzen lassen. In anderen Worten: Um alle aus einem gegebenen Ausdruck durch Faltung entstehenden Formen zu bilden, hat man nur die Faltungen I und II anzuwenden}\srcfn{2)}{Eine Ausnahme erleidet der Satz in dem Fall, wo $n$ und $\mu$, resp. $m$ und $\nu$ gleichzeitig verschwinden; die \glqq{}Formenreihe\grqq{} reduziert sich dann auf das Diagonalglied.}.

Als \glqq{}Formenreihe\grqq{} definieren wir eine Anfangsform mit allen durch Faltung in sich aus dieser hervorgehenden Formen. Nach dem Satze läßt sich eine Formenreihe $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ in ein rechteckiges Schema anordnen. Man erhält beim Fortschreiten:
\begin{enumerate}
\item \NFolio{1}{179}um eine Kolonne nach rechts, alle durch Faltung I aus den nebenstehenden Formen entstehenden Formen,
\item um eine Zeile nach unten, alle durch Faltung II aus den obenstehenden Formen entstehenden Formen, und somit alle durch Faltung entstehenden Formen.
\end{enumerate}

Unter diesen Voraussetzungen lassen sich die Sätze über Reduzenten in ihrer allgemeinsten Form und unter der Definition
\begin{center}
\glqq{}Ein Reduzent ist eine reduzible Formenreihe\grqq{}
\end{center}
so aussprechen:

\begin{center}
\srcspaced{Ist die Anfangsform einer Formenreihe reduzibel dadurch, daß eines ihrer Glieder durch Faltung mit einem Reduzenten hervorgegangen ist, und ist die Schlußform der Formenreihe aus eben diesem Glied durch Faltung entstanden, so ist die Gesamtformenreihe reduzibel.}
\end{center}

Als weitere Reduktionsmethoden sind zu nennen:
\begin{enumerate}
\item Die sogenannte \glqq{}doppelte Reduktion\grqq{}; d. h. die Reduktion einer Form auf doppelte Art zur Erzielung einer Relation zwischen den höheren Formen,
\item die \glqq{}Faltung mit zerfallenden Formen\grqq{}, die teilweise den Charakter der Reduktion durch Reduzenten, teilweise den der \glqq{}doppelten Reduktion\grqq{} zeigt.
\end{enumerate}

\PaperStart{2}{1908}{Über die Bildung des Formensystems der ternären biquadratischen Form}\NFolio{2}{23}
\setcounter{footnote}{0}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}
\providecommand{\qtext}[1]{\glqq #1\grqq{}}
\begin{center}
{\Large\bfseries 2. Über die Bildung des Formensystems der ternären\ biquadratischen Form\srcfn{*)}{Ein kurzer Auszug aus Einleitung und Kapitel I ist in den \glqq{}Sitzungsber. der phys.-med. Sozietät Erlangen 1907\grqq{}, S. 176 bis 179, erschienen.}.}\par
\vspace{0.8em}
Von Fräulein \emph{Emmy Noether} in Erlangen.\par
\vspace{1.2em}
Journal f. d. reine u. angew. Math. 134 (1908), S. 23--90 u. zwei Tabellen
\end{center}

\vspace{3em}

\begin{center}
\textbf{Einleitung.}
\end{center}

Mit dem Formensystem der \protect\Example{102}ternären biquadratischen Form beschäftigen sich Arbeiten von \emph{Gordan}, \emph{Maisano} und \emph{Pascal}\srcfn{**)}{\emph{P. Gordan}, über das volle Formensystem der ternären biquadratischen Form
\[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\]
(Math. Annalen, Bd. XVII (1880), S. 217--233.)
\emph{G. Maisano}, 1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}. (Giorn. di Battaglini XIX.)
2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}. (Rend. Circ. Mat. di Palermo I, 1887.)
\emph{E. Pascal}, \emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}. (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905.)}. Herr \emph{Gordan} stellt das vollständige, aus 54 Bildungen bestehende, \protect\Example{27}Formensystem der speziellen automorphen Form: \(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\) unter Zugrundelegung ähnlicher Prinzipien auf, wie er sie für die Formensysteme im binären Gebiet gegeben hat.

Bei Herrn \emph{Maisano} sind für die allgemeine biquadratische Form die Formen bis zur 5. \protect\Example{71}Ordnung\srcfn{***)}{Unter \glqq{}Ordnung\grqq{} soll die Dimension in den Koeffizienten, unter \glqq{}\protect\Example{36}Grad\grqq{} die in den Variablen verstanden werden.} einschließlich aufgestellt, sowie einige \protect\Example{51}Invarianten, \protect\Example{61}Kovarianten und \protect\Example{60}Kontravarianten höherer Ordnung, nach der von Herrn \emph{Gordan} in Band I der Math. Annalen für die ternäre kubische Form angewandten Methode. Herr \emph{Pascal} beschäftigt sich, unter Benutzung der \emph{Maisanoschen} Resultate, hauptsächlich mit der Frage nach dem Zerfallen der biquadratischen Form in Faktoren\srcfn{*)}{In der zweiten kurzen Note versucht Herr \emph{Maisano} eine lineare Abhängigkeit der drei Kovarianten 6. Ordnung und 6. Grades nachzuweisen. Im Gegensatz zu diesem nicht ganz vollständigen Beweis glaubt Herr \emph{Pascal} die lineare Unabhängigkeit der drei Kovarianten 6. Ordnung, ebenso wie diejenige der drei Invarianten 9. Ordnung bewiesen zu haben. Daß aber in der Tat eine lineare Relation zwischen den drei Kovarianten einerseits, den drei Invarianten andererseits existiert, zeigen die Formeln (13), § 11 und (22), § 17 Anmerkung, der vorliegenden Arbeit, wo diese Relationen explizit gegeben sind. Nach einer Mitteilung des Herrn \emph{Pascal} erklärt sich der Widerspruch durch einen numerischen Fehler im Ausdruck seiner Kontravariante $p$ (hier $\varrho$ genannt) S. 46 seiner Abhandlung.}.

\emph{Das Ziel der folgenden Untersuchungen ist die Aufstellung des Formensystems für die allgemeine ternäre biquadratische Form; und zwar werden in dieser Arbeit nur die Hauptgrundlagen gegeben, ein sogenanntes \glqq{}\protect\Example{88}relativ vollständiges System\grqq{}}\srcfn{**)}{Für die Bezeichnung vgl. § 3a.}\emph{ aufgestellt.}

Die Arbeit schließt sich eng an die \emph{Gordansche} \NFolio{2}{24}Arbeit an; doch waren die dort nur ganz im allgemeinen gegebenen Prinzipien erst im einzelnen auszuarbeiten. Mit Hilfe eines Satzes über den Zusammenhang der Faltungen und durch Einführung der \glqq{}Formenreihe\grqq{} (§ 1) werden die Reduktionssätze scharf formuliert und vervollständigt (§ 3), während die rekurrierende Aufstellung spezieller Reihenentwicklungen (§ 2) das rechnerische Mittel zur wirklichen Durchführung der Reduktionen gibt.

Der Grundgedanke der Systembildung ternärer Formen ist derselbe wie im binären Gebiet. Ausgehend von einem ersten relativ vollständigen System --- dem System der aus dem Binären übernommenen Formen ---, gelangt man nach bestimmter Gesetzmäßigkeit zu Systemen mit immer höherem \protect\Example{65}Modul, solange bis das System eines Moduls --- der Modul als Grundform genommen --- endlich und bekannt wird, oder auch bis ein Modul sich reduzieren läßt auf Formen, die Invarianten zum Faktor haben. Durch \protect\Example{104}Überschiebung des relativ vollständigen Systems über das System des Moduls entsteht im ersten Fall das absolut vollständige System, während im zweiten Fall relativ vollständiges und \protect\Example{2}absolut vollständiges System identisch werden. Infolge der durch Herrn \emph{Hilbert} allgemein bewiesenen Endlichkeit der Formensysteme muß dies Verfahren notwendig zu einem Abschluß führen.

In unserm Fall wird der Modul $(abc)$ des ersten relativ vollständigen Systems (§ 4) zurückgeführt auf die Moduln
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{und}\quad \nu=(abu)^4
\]
(§ 5), und sodann das relativ vollständige System mod $\nu$ gefunden (§ 6). Diese Resultate sind schon in der \emph{Gordanschen} Arbeit für \NFolio{2}{25}die allgemeine biquadratische Form gegeben; unsere Art der Ableitung läßt sich jedoch leichter auf Formen höheren Grades übertragen.

Als Reihe der Moduln wählen wir nun die Formen (§ 7):
\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

Bei der Bildung des relativ vollständigen Systems mod $s$ werden zwei im System auftretende quadratische Formen, $u_\varrho^2$ und $t_x^2$, als Moduln adjungiert (§ 9 und 10) und demzufolge das relativ vollständige System mod $(s,\varrho,t)$ gebildet; es wird sodann gezeigt (§ 17), daß der Modul $(ss'u)^4$ reduzibel ist auf die Moduln $\varrho$ und $t$. Dadurch geht das nächsthöhere System über in ein relativ vollständiges System mod $(\varrho,t)$. Da aber das \protect\Example{94}simultane System zweier quadratischen Formen endlich und bekannt ist, im allgemeinen Fall aus 20 Bildungen besteht\srcfn{*)}{Vgl. \emph{Clebsch-Lindemann}, Vorlesungen über Geometrie. (Bd. I, S. 288 ff.). System zweier kogredienter Formen. \emph{Gordan}, Über Büschel von Kegelschnitten. (Math. Ann. Bd. XIX. S. 530). System zweier kontragredienter Formen.}, ist mit der Aufstellung des relativ vollständigen Systems mod $(\varrho,t)$ der oben gekennzeichnete Abschluß erreicht. Die Überschiebung dieses Systems über das System von $(\varrho,t)$ zur Bildung des absolut vollständigen Systems bleibt vorbehalten.

Als relativ vollständiges System mod $(\varrho,t)$ werden 331 Bildungen gefunden, die in der beigefügten Tabelle nach ihrem Grad in den Variablen $x$ und $u$ geordnet sind.

Zum Schluß geben wir noch eine Übersicht über die eingeführten Symbole:
\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel I. \quad Allgemeine Sätze über ternäre Formen.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 1.}\quad \emph{Faltungsprozeß. Formenreihen.}
\end{center}\nopagebreak[4]

Der Grundprozeß zur Erzeugung von Formen ist der \emph{\protect\Example{23}Faltungsprozeß}, der sich im ternären Gebiet folgendermaßen definieren läßt. Gegeben sei ein symbolisches Produkt:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\]
\NFolio{2}{26}Ersetzt man die Faktorenpaare
\[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{oder}\ s_xu_\tau
\qquad t_xu_\tau\ \text{oder}\ t_xu_\sigma
\]
bzw. durch
\[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{oder}\ s_\tau
\qquad t_\tau\ \text{oder}\ t_\sigma,
\]
Faltung
\[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\]
so sind die entstehenden Formen durch Faltung aus der ursprünglichen hervorgegangen\srcfn{*)}{\emph{Gordan}, Math. Annalen Bd. XVII S. 219.}.

Dabei läßt sich der Ausdruck $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ entweder als wirkliches Produkt zweier Formen $S\cdot T$ auffassen, oder auch als einzige Form mit mehreren Reihen von Symbolen:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\]
Im ersten Fall sprechen wir von der Faltung der Form $S$ mit $T$, im zweiten Fall von der \glqq{}Faltung der Form $\Lambda$ in sich\grqq{}. Der Kürze halber nehmen wir im folgenden immer an (was in der Tat bei allen später zu betrachtenden Formen der Fall ist)
\srcnumdisplay{(a)}{\begin{gathered}
s_\sigma^\lambda=0,\\
t_\tau^\varkappa=0
\end{gathered}}
für beliebiges von 0 verschiedenes $\lambda$ und $\varkappa$ und vereinigt mit beliebigen anderen Faltungen. Es sagt dies aus, daß die Form $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ eine sogenannte \glqq{}Normalform\grqq{} ist, d. h. bei Anwendung des $\Omega$-Prozesses, sowohl nach den Variablen $x$ und $u$, wie nach den Variablen $y$ und $v$, verschwindet.

Die Bedingung (a) stellt also keine Einschränkung dar, sondern läßt sich stets erreichen\srcfn{*)}{Vgl. \emph{Gordan}, Math. Annalen Bd. V S. 104.}.

Für \NFolio{2}{27}den Zusammenhang der einzelnen Faltungen gilt nun folgender Satz:

\emph{Satz I. Die Faltungen I und II sind Grundfaltungen, aus denen sich, unabhängig von der Reihenfolge der Zusammensetzung, die Faltungen III und IV zusammensetzen lassen. In anderen Worten: Um alle aus einem gegebenen Ausdruck durch Faltung entstehenden Formen zu bilden, hat man nur die Faltung I und II anzuwenden.}

\textbf{Beweis:} Nach dem Identitätssatz, bzw. Produktsatz für Matrizen, folgt unter Berücksichtigung von (a):
\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\]
\[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\]
\[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\]
Durch Zusammensetzung von Faltung I und II entstehen also Faltung III und IV, und zwar ebenso bei Anwendung von Faltung II auf Faltung I, d. h. auf die Faktoren $(stu)u_\sigma u_\tau$, wie bei Anwendung von Faltung I auf Faltung II, auf die Faktoren $(\sigma\tau x)s_xt_x$.

Als \emph{\protect\Example{26}Formenreihe}\srcfn{**)}{Vgl. \emph{Clebsch}, Über eine Fundamentalaufgabe der Invariantentheorie (Abh. der Gött. Ges. d. Wiss. Bd. XVII): § 17 und § 18 Schluß. Die \glqq{}Formenreihe\grqq{} unterscheidet sich von dem dort eingeführten \glqq{}eigentlich reduzierten äquivalenten System\grqq{} durch das Prinzip der Anordnung nach höheren Formen.} definieren wir eine Anfangsform mit allen durch Faltung in sich aus dieser hervorgegangenen Formen und bezeichnen die Formenreihe durch die Anfangsform. Als \glqq{}höhere Form\grqq{} soll hierbei jede Form mit mehr Faltung in sich gelten, während unter den gleichberechtigten Faltungen $s_\tau$ und $t_\sigma$ eine als höher normiert werden muß. Nach dem Bildungsgesetz der Formenreihe folgt:

1) Jede Form der Formenreihe ist linear in den Symbolen der Anfangsform.

2) Die Formenreihe ist bei Anfangsformen mit je zwei Reihen kontragredienter Symbole eindeutig bestimmt; bei Anfangsformen mit mehr Symbolreihen ist sie eindeutig zu normieren durch Auszeichnung spezieller unter den durch den Identitätssatz verbundenen Faltungen.

Nach Satz I. läßt sich eine Formenreihe $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ ($m>n;\ \mu>\nu$) \NFolio{2}{28}nach folgendem rechteckigen Schema anordnen:
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{Hier, und ähnlich im folgenden, ist der mit \noethpIIrosette bezeichnete unten stehende Teil an die ebenso bezeichnete rechts oben befindliche Stelle des Schemas anzusetzen.}

Man erhält hier, wenn man

1) um eine Kolonne nach rechts fortschreitet, alle durch Faltung I aus den nebenstehenden Formen entstehenden Formen,

2) um eine Zeile nach unten fortschreitet, alle durch Faltung II aus den obenstehenden Formen entstehenden Formen,

und somit alle durch Faltung entstehenden Formen.

Eine beliebige Form der Gesamtformenreihe: $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ oder $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ bildet den Anfang einer neuen Formenreihe, die aus all denjenigen Formen des rechteckigen Schemas mit der Form $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ oder $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ als linkem oberem Eckpunkt besteht, die den Faktor $t_\sigma^\varkappa s_\tau^\lambda$ haben.

Nachbemerkung. Eine Ausnahme erleidet Satz I in dem Fall, wo die Zahlen $n$ und $\mu$ (bzw. $m$ und $\nu$) gleich Null werden, Faltung I, II und IV also nicht mehr existieren, wohl aber Faltung III (bzw. IV). Als Formenreihe bezeichnen wir in diesem Fall das Diagonalglied des Schemas:
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{bzw.}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\]
In \NFolio{2}{29}Übereinstimmung mit dem Fehlen von Faltung I und II reduziert sich in diesem Fall die Reihenentwicklung nach Polaren der Formenreihe stets auf das Anfangsglied; es gelten aber die Sätze über Reduzenten.

\begin{center}
\textbf{§ 2.}\quad \emph{Reihenentwicklungen nach Polaren der Formenreihe}\srcfn{*)}{Vgl. Study, Methoden zur Theorie der ternären Formen (Teubner 1889) II. § 7. Unsere Ableitung gibt im Unterschied von der dortigen die Methode zur raschen rechnerischen Bestimmung der numerischen Koeffizienten $C_{pr\varrho}$. Die Clebsch-Studysche Entwicklung würde bei Spezialisierung a), a') lauten:
\[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\]
läßt also nicht die Vereinfachung zu, die bei unserer Entwicklung schon im Laufe der Rechnung eintritt, wenn man weiß, daß alle Glieder mit dem Faktor $u_x$ auszulassen sind.}.
\end{center}

Für Formen mit $n$ Variablen sind zwei Arten von Reihenentwicklungen explizit aufgestellt\srcfn{**)}{Vgl. Gordan, Über Kombinanten. § 2 und 5 (Math. Ann. Bd. V).}:

1) für Formen mit je einer Reihe kontragredienter Variablen: $s_x^m u_\tau^\nu$ eine nach Potenzen von $u_x$ fortschreitende Reihe, deren Koeffizienten \glqq{}Normalformen\grqq{} sind;

2) für Formen mit zwei Reihen kogredienter Variablen $s_x^m t_x^{n-\lambda}t_y^\lambda$ eine Entwicklung nach \protect\Example{74}Polaren der Elementarkovarianten (Polaren der Formenreihe $s_x^m t_x^n$), die ternär folgendermaßen lautet:
\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
 {\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

Wir kombinieren beide Entwicklungen, indem wir für Formen mit je zwei Reihen kontragredienter Variablen:
\[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
\]
Entwicklungen nach Potenzen von $u_x$ \NFolio{2}{30}aufstellen, deren Koeffizienten zusammengesetzte Polaren der Formenreihe $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ sind, genommen nach den Variablen $x$ und $u$.

Es genügt, die Reihe für je zwei kontragrediente Symbol- (bzw. Variablen-) reihen aufzustellen, da sich durch Zusammenfassen von je zwei Symbol- (Variablen-) reihen zu einer einzigen neuen Reihe Formen mit mehr Symbol- (Variablen-) reihen auf diesen Fall zurückführen lassen.

Um zu erreichen, daß alle Formen der Formenreihe nur je zwei Symbol- bzw. Variablenreihen enthalten, spezialisieren wir:
\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\]
und führen die Entwicklung für die Spezialisierung a), a') durch.

Durch direkte Übertragung der Entwicklung I erhält man zusammengesetzte Polaren für Formen $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$, während für Formen $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$ anstatt zusammengesetzter Polaren Glieder solcher entstehen, deren Auswertung die Einführung immer neuer, erst am Schlusse gleichzusetzender Hilfsvariablen nötig macht, wodurch die Rechnung unnötig kompliziert wird.

Wir schlagen deshalb einen indirekten Weg ein, indem wir die zusammengesetzten Polaren aller Formen der Formenreihe, also Ausdrücke
\[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa}
\]
darstellen durch die Anfangsglieder dieser Polaren und durch Umkehrung des entstehenden rekurrierenden Gleichungssystems die gewünschte Entwicklung nach Polaren erhalten.

Nach dem Übertragungsprinzip gilt für die $\lambda$-te Polare einer Form $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$ ($\lambda\le n$) folgende Entwicklung\srcfn{*)}{Gordan, Die Resultante binärer Formen (Kap. I, § 5). Rend. Circ. Mat. di Palermo XXII. 1906.} (der Fall $\lambda>n$ führt durch die Entwicklung von $[s_y^m t_y^n]_{x^{m+n-\lambda}}$ auf den ersten zurück):
\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\]
und entsprechend für die $\varkappa$-te Polare von $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$
\[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

Durch Multiplikation folgt, unter Einführung von Spezialisierung a) und a')
\[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\]
und daraus, durch Entwicklung nach Potenzen von $u_x$ unter Auszeichnung des ersten Gliedes ($\sum'_{r,\varrho}$ bedeutet, daß das Glied $r=0$, $\varrho=0$ auszulassen ist) und Berücksichtigung von (a) S. 26
\[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\]
\[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\text{für }\lambda\le n,\\
\varkappa\le\nu.
\end{array}
\]
und entsprechend für die übrigen Zusammenstellungen der Zahlen
\[\lambda,n;\varkappa,\nu.\]
Der Ausdruck
\[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\]
ist also zurückgeführt auf eine zusammengesetzte Polare, und, unter Anwendung der Identität
\[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\]
auf eine Summe von analog gebildeten Ausdrücken, die höheren Formen der Formenreihe entsprechen.

Durch Iteration gelangt man zu der Entwicklung:
\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\]
\NFolio{2}{32}Die numerischen Koeffizienten $C_{pr\varrho}$ berechnen sich eindeutig und rekurrierend aus den Koeffizienten $c_{r\varrho}$, $c'_{r\varrho}$ des durch Iteration von (II.) entstehenden Gleichungssystems (vgl. das Beispiel S. 42). Analoge Entwicklungen ergeben sich bei den übrigen Spezialisierungen.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 3.}\quad \emph{Reduktionssätze.}
\end{center}\nopagebreak[4]

Die bekannten Sätze über die Reduktion von Formen und Formensystemen sollen nun mit den Paragraphen 1 und 2 in Zusammenhang gebracht werden, wozu einige aus der Theorie der binären Formen übernommene Definitionen nötig sind.

a) Wir bezeichnen als \emph{relativ vollständiges System} modulo einer vorgegebenen Reihe von Formen, ein System von Formen von der Eigenschaft, daß alle durch Faltung eines beliebigen Produktes dieser Formen entstehenden Bildungen sich ausdrücken lassen als ganze rationale Funktionen der Formen des Systems, bis auf ein additives Glied von Ausdrücken, die durch Faltung der Systemformen mit dem System des Moduls entstanden sind\srcfn{*)}{Gordan-Kerschensteiner, Vorlesungen über Invariantentheorie. Bd. II. S. 227.}.

b) Wir nennen eine Form dann \emph{reduzibel}, wenn sie sich ausdrücken läßt durch Formen, die Invarianten zum Faktor haben oder durch \glqq{}höhere Formen\grqq{}; d. h. durch höhere Formen der Gesamtformenreihe, der die Form angehört, oder durch Formen, die die Symbole des Moduls in höherer Ordnung enthalten.

Die Sätze über Reduzenten\srcfn{**)}{Gordan, Math. Annalen Bd. XVII. S. 222.} lassen sich nun in ihrer allgemeinsten Form in folgender Weise aussprechen:

\textbf{Definition:} \emph{Ein \protect\Example{86}Reduzent ist eine \protect\Example{87}reduzible Formenreihe.}

\textbf{Satz II.} \emph{Ist die Anfangsform einer Formenreihe reduzibel dadurch, daß eines ihrer Glieder durch Faltung mit einem Reduzenten hervorgegangen ist (einen Reduzenten zum Faktor hat), und ist die Schlußform der Formenreihe aus eben diesem Glied durch Faltung entstanden, so ist die Gesamtformenreihe reduzibel}\srcfn{*)}{Die Vereinfachung, die durch Satz II eintritt, läßt sich an folgendem Beispiel zeigen: Für die spezielle Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ ist $a_\nu^2a_x^2u_\nu^2$ Reduzent. Daraus folgt nach Satz II die Reduktion der Formenreihe
\[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\]
da $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ aus dem Glied $a_\nu^2(abu)$ durch Faltung entstanden. Bei Gordan, a. a. O. S. 231, wird hingegen die Reduktion der Formen
\[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\]
einzeln durchgeführt.}.

\textbf{Beweis:} Die Formenreihe entsteht aus dem Anfangsglied durch Faltung in sich, also durch höhere Faltung mit dem Reduzenten einerseits, durch Faltung des Reduzenten in sich andererseits. In beiden Fällen lassen sich, nach § 2, alle Formen der Formenreihe darstellen als Polaren (Überschiebungen) über die Formenreihe des Reduzenten.

Der Schluß \NFolio{2}{33}von der Anfangsform auf die Gesamtformenreihe hat nicht mehr statt bei den übrigen Reduktionsmethoden. Es sind dies

1) die sogenannte \emph{\glqq{}doppelte Reduktion\grqq{}}.

Wir verstehen darunter die Reduktion eines Ausdrucks, der zwei voneinander unabhängige Reduzenten zum Faktor hat, auf doppelte Art, wodurch Relationen zwischen den höheren Formen entstehen, auf die reduziert wurde.

Durch systematische Anwendung der \glqq{}doppelten Reduktion\grqq{} muß man einerseits alle Relationen erhalten\srcfn{**)}{So wurden beispielsweise durch \glqq{}doppelte Reduktion\grqq{} gefunden: die Reduktion der Form $a_\eta^3$ (§ 10), der einzigen bei Maisano überflüssig ins System aufgenommenen Form; sodann die in der Anmerkung zur Einleitung erwähnten Relationen zwischen den 3 Kovarianten und den 3 Invarianten.}, andrerseits hat man, wenn die \glqq{}doppelte Reduktion\grqq{}, auf verschiedene Ausdrücke angewandt, keine neuen Relationen liefert, sowohl ein Kriterium für die Unabhängigkeit der höheren Formen wie eine Kontrolle der Rechnung.

2) \emph{Faltung mit zerfallenden Formen.}

Unter \glqq{}zerfallenden Formen\grqq{} sollen --- mit geringer Verallgemeinerung des gebräuchlichen Begriffs --- Formen verstanden werden, die sich ausdrücken lassen durch Produkte von Formen niedrigeren Grades und durch \glqq{}höhere\grqq{} Formen. Produkte von Formen gehen bei einmaliger Faltung in Produkte über; ebenso Produkte von \emph{nichtlinearen} \NFolio{2}{34}Formen bei zweimaliger Faltung bei den Spezialisierungen a') und b') (§ 2) nach dem Produktsatz:
\[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\]
Erste Polaren (Überschiebungen) und gewisse zweite Polaren zerfallender Formen sind also wieder zerfallende Formen. Es folgt:

Ein durch einmalige (bzw. zweimalige) Faltung mit einer zerfallenden Form entstandenes \emph{Glied} einer einmaligen (zweimaligen) Überschiebung über eine zerfallende Form wird selbst eine zerfallende Form:

a) wenn die nächsthöheren Formen in der Formenreihe der zerfallenden Form zerfallen oder reduzibel werden, oder auch wenn bei einmaliger Faltung die Spezialisierungen $y=\widehat{uv}$ oder $v=\widehat{xy}$ eintreten;

b) wenn die übrigen einmaligen Faltungen auf höhere Formen führen (vgl. § 12, B. $H_k$ und $H_k(k\eta x)$).

Ein solches Glied einer Überschiebung kann auch zerfallen:

c) wenn die übrigen einmaligen Faltungen auf niedrigere Formen führen, die unabhängig von der Faltung mit der zerfallenden Form zerfallen, d. h. sich ausdrücken lassen durch Produkte und durch die zu reduzierende Form, wobei man sich aber jeweils erst durch Rechnung überzeugen muß, daß der numerische Koeffizient des betreffenden Gliedes nicht identisch verschwindet. Es ist dies nichts weiter als \glqq{}doppelte Reduktion\grqq{} der niederen Form (vgl. § 23, C. $H_\vartheta(\theta H u)(\theta s u)$).

Zerfallende Formen entstehen durch alle einmaligen Faltungen mit Funktionaldeterminanten\srcfn{*)}{vgl. Gordan, a. a. O. § 3.}, außerdem durch gewisse höhere Faltungen. Es wird
\[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\]
\[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\]
Analoge Formeln gelten für die dualistischen Formen
\[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{und}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\]

Nach den Sätzen dieses Paragraphen ergibt sich für \NFolio{2}{35}die Aufstellung aller irreduziblen Formen, die aus der Faltung von $S$ mit $T$ entstehen, folgende Regel:

Man gehe, bei den niedrigsten Faltungen beginnend, auf beliebigem, vorher festgelegtem Wege (z. B. zeilenweise oder symmetrisch zum Diagonalglied) so weit in der Bildung der Formenreihe $ST$ voran, bis man an eine Form gelangt, die einen Reduzenten zum Faktor hat. Die durch diese Form definierte Formenreihe ist auszulassen, sobald die Schlußform die in Satz II aufgestellte Bedingung erfüllt. Nach Ausscheidung aller reduziblen Formenreihen sind durch Anwendung der doppelten Reduktion alle übrigen reduziblen, ebenso alle zerfallenden Formen zu entfernen. Stellen der Gesamtformenreihe, die durch unabhängig voneinander reduzible Formenreihen doppelt überdeckt sind, geben Anlaß zur Reduktion von höheren Formen (vgl. § 11, D).

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel II. \quad Relativ vollständige Grundsysteme.}

\textbf{§ 4.}\quad\emph{Erstes relativ vollständiges System.}
\end{center}\nopagebreak[4]

Wir beschränken uns im folgenden auf die biquadratische Form, mit Ausnahme des ersten Satzes. Doch lassen sich, bei passender Wahl der Moduln, die Resultate der §§ 5 und 6 leicht auf Formen höheren Grades übertragen, ebenso wie sie für die kubische Form gelten\srcfn{*)}{Für die kubische Form lauten die entsprechenden, analog abgeleiteten Formeln:
\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\]
\[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3.
\end{gathered}
\]
\[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\]
\[ a_s^2a_xu_s=\frac13a_s^3\cdot u_x=\frac13S\cdot u_x. \tag{2.} \] \[ \left. \begin{aligned} (a\Delta u)^2&=a_s-\frac{S}{6}u_x^2,\\ (a\Delta u)^3&=0. \end{aligned} \right\} \tag{3.} \] \[ \left. \begin{aligned} \theta(s)=(ss_1x)^2&=2a_t+\frac13S\cdot\theta-\frac13Tu_x^2,\\ \theta(t)=(tt_1x)^2&=-\frac13S\cdot a_t+\frac23T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T. \end{aligned} \right\} \tag{4.} \] Reihe der Moduln: $(abc)$; $\Delta$; $s$; $t$ (das System des Moduls $t$ besteht aus der einzigen Form $t$).}.

Man erhält ein erstes relativ vollständiges System für Formen beliebigen Grades nach dem bekannten Satze:

\noindent\NFolio{2}{36}\textbf{Satz III.}
\emph{Die aus dem binären Gebiet übernommenen Formen, d. h. diejenigen Formen, die aus den Systemformen der entsprechenden binären Form nach dem Clebschschen Übertragungsprinzip durch Ränderung entstehen, bilden ein relativ vollständiges System mod $(abc)$.}

\noindent\textbf{Beweis:}
Einer binären Relation, die aussagt, daß die Formen $Q'_1,\ldots Q'_n$ ein vollständiges System einer binären Grundform bilden:
\[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\]
\srcfntext{*)}{Gordan--Kerschensteiner, a. a. O. S. 134.}
entspricht durch Ränderung die ternäre Relation:
\[
Q-F(Q_i)=\sum_\lambda u_x\cdot(abc)\varphi_\lambda .
\]
Dies ist aber die Definitionsgleichung für ein relativ vollständiges System mod $(abc)$. Für die biquadratische Form besteht das System der übernommenen Formen aus folgenden Formen:
\[
\begin{gathered}
f=a_x^4;\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,
\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\]
unter denen die vier ersten ein relativ vollständiges System mod $((abc),\nu)$ bilden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 5.}\quad\emph{Zurückführung des Moduls $(abc)$ auf die Moduln $\Delta$ und $\nu$.}
\end{center}\nopagebreak[4]

Der nur durch einen Klammerfaktor gegebene Modul $(abc)$ ist in Übereinstimmung mit der Definition (§ 3, a) auf Formen des Systems zurückzuführen. In anderen Worten: die Formenreihe $(abc)$ ist eindeutig zu normieren (vgl. § 1).

Es wird sich zeigen, daß die Formen:
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\]
als Modul genügen, d. h. daß die Formen
\[
\begin{gathered}
\Delta=(abc)^2a_x^2b_x^2c_x^2,
\qquad a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,
\qquad i=a_\nu^4=(abc)^4
\end{gathered}
\]
die Formenreihe $(abc)$ \NFolio{2}{37}definieren. In der Formenreihe $a_\nu$ fehlt die Form $a_\nu^3$ nach der Identität:
\[
a_\nu^3=(abc)^3a_x(bcu)=\frac13u_x\cdot(abc)^4=\frac13i\cdot u_x.
\]

Zur Zurückführung eines Moduls auf einen höheren haben wir nach der Definition die allgemeinsten Faltungen oder auch alle speziellen in Betracht kommenden Faltungen mit dem Modul auf Faltungen mit dem höheren Modul zurückzuführen.

Die allgemeinsten Faltungen entstehen in unserm Fall aus den Ausdrücken:
\[
(abc)a_x^3b_y^3c_z^3,
\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\]
(aus den kubischen Formen übernommen),
\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\]
(aus den quadratischen Formen übernommen) und durch Polarisation dieser Ausdrücke.

Zur Berechnung dieser Ausdrücke durch die Polaren von $\Delta$ und der Formenreihe $a_\nu$, bzw. deren Anfangsglieder, schlagen wir, wie in § 2, den indirekten Weg ein. Wir entwickeln die Polarenglieder
\[
(abc)^2a_x^2b_y^2c_z^2,
\qquad
 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{usw.}
\]
als lineare Aggregate von Ausdrücken mit dem symbolischen Faktor $(abc)$ und erhalten durch Umkehrung des Gleichungssystems die gesuchten Relationen, sowie eine Relation zwischen den nach verschiedenen Kombinationen \NFolio{2}{38}der Variablen genommenen Polaren. Zur Auswertung dient der Identitätssatz und der Produktsatz für Determinanten.

Das Gleichungssystem lautet für $(abc)a_x^3b_y^3c_z^3$:
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)-\frac12\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3a_\nu(\nu yz)^3a_x^3-\frac32\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)+\frac16i\cdot(xyz)^3
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$ bezieht sich auf die durch zyklische Vertauschung der Variablen aus dem Anfangsglied entstehende Summe über drei Glieder. Die Gleichungen gelten auch einzeln für jedes Glied der Summe.}

Daraus folgt für $(abc)a_x^3b_y^3c_z^3$, und durch analoge Rechnung für $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$, $(abc)a_xb_yc_za_x^2b_x^2c_x^2$:
\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)
+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3\\
&\quad-\frac16a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

Wir haben somit ein relativ vollständiges System mod $(\Delta,\nu)$ erhalten, bestehend aus den vier Formen: $f,\theta,K,j$.

Es folgt daraus: Alle nicht aus dem binären Gebiet übernommenen Überschiebungen von $f$ über $\theta$, ebenso wie die im Binären auf $(ab)^4$ reduzible Überschiebung $(a\theta u)^2$ lassen sich ausdrücken durch Symbole $\Delta$ und $\nu$.

Wir erhalten die für \NFolio{2}{39}das Folgende grundlegenden Reduktionsformeln, durch Spezialisierung von Entwicklung IV, oder kürzer durch direkte Rechnung (Vertauschen der Symbole), für $a_\vartheta(a\theta u)^2$, $a_\vartheta^2(a\theta u)^2$, $(a\theta u)^2$ nach folgendem Ansatz:
\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\]
für $(a\theta u)^2$\srcfn{*)}{Gordan--Kerschensteiner, a. a. O. S. 92.}:
\[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

Wir nehmen dazu die ebenfalls aus der Reduktion des Moduls $(abc)$ entstandene Formel:
\[
\begin{array}{r@{\qquad}l}
(2.) & a_\nu^3a_xu_\nu=\frac13i\cdot u_x.
\end{array}
\]

\emph{Aus den Formeln (1.) und (2.) und den für die Grundform $\nu$ analog gebildeten Formeln leiten sich alle späteren Reduktionsformeln durch Polarisation ab}, ausgenommen die Relationen für die zerfallenden Formen. Aus den Formeln (1.) sehen wir:

Es führt die Formenreihe:
\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\text{auf}& \text{Symbole }\nu\text{ allein},\\[0.2em]
a_\vartheta &\text{auf}& \text{Symbole }\Delta\text{ und }\nu,\\[0.2em]
(a\theta u)^2 &\text{auf}& \text{Symbole }j,\Delta\text{ und }\nu,\\[0.2em]
(a\theta u)^2\text{ bei Faltung I} &\text{auf}& \text{Symbole }j\text{ und }\nu,\\[0.2em]
(a\theta u)^2\text{ bei Faltung II} &\text{auf}& \text{Symbole }\Delta\text{ und }\nu.
\end{array}
\]

Wir können also ersetzen:
\begingroup
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\begin{enumerate}
\item mod $(\Delta,\nu)$: Faltungen mit $j$ durch entsprechende mit $(a\theta u)^2$ oder $(a\theta u)^3$;
\item \NFolio{2}{40}mod $(\nu)$: Faltungen mit $\Delta$ durch entsprechende mit $a_\vartheta$ oder $a_\vartheta(a\theta u)$ oder auch durch spezielle mit $(a\theta u)^2$ (die nur zu einmaliger Faltung I führen).
\end{enumerate}
\endgroup
Es wird insbesondere:
\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 6.}\quad\emph{Zurückführung des Moduls $(\Delta,\nu)$ auf den Modul $(\nu)$.}
\end{center}\nopagebreak[4]

Die Reduktionsformeln des letzten Paragraphen geben uns das Mittel, direkt das relativ vollständige System mod $\nu$ aufzustellen; wir werden sehen, daß wir dem System der übernommenen Formen nur die Formen $\Delta$ und $(a\Delta u)=N$ beizufügen haben (analog wie bei der kubischen Form und überhaupt allgemein gültig).

Wir betrachten zur Reduktion des Moduls $\Delta$ alle speziellen in Betracht kommenden Faltungen, d. h. die Faltungen des relativ vollständigen Systems mod $(\Delta,\nu)$ mit dem System von $\Delta$, und gehen aus von den in den Koeffizienten niedrigsten Formen, den Faltungen von $f$ mit $\Delta$.

\NFolio{2}{41}Zur Reduktion der Formen $(a\Delta u)^2$, $(a\Delta u)^3$, $(a\Delta u)^4$ ersetzen wir nach § 5 die Symbole $\Delta$ durch niedrigere Formen der Formenreihe, d. h. wir entwickeln die Ausdrücke
\[
a_\vartheta b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\]
1) nach Polaren der Formenreihe $a_\vartheta$ (Symbole $\Delta$ und $\nu$),

2) nach Polaren der Formenreihe $b_\vartheta(b\theta u)^2$ (Symbole $\nu$)

und erhalten die Reduktionsformeln (Rechnung siehe unten):
\[
\begin{aligned}
\text{a)}\quad \underline{(a\Delta u)^2}
&=\frac12(\vartheta \nu x)^2-\frac25f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta \nu x)^2
+u_x^2\left\{\frac16i f-\frac1{40}s\right\},\\
(3.)\quad\text{b)}\quad \underline{(a\Delta u)^3}
&=-\frac3{10}\theta_\nu(\vartheta \nu x),\\
\text{c)}\quad \underline{(a\Delta u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho.
\end{aligned}
\]

(Zu den gleichen Resultaten führt auch die doppelte Reduktion der Ausdrücke $a_\vartheta^2(b\theta u)^2$, $a_\vartheta^2(b\theta u)^3$, $a_\vartheta^2(a\theta u)^2(b\theta u)^2$ und $a_\vartheta^2(a\theta u)(b\theta u)^3$ nach Elimination von $a_j^2$).
Aus den Formeln (3.) folgt, daß $(a\Delta u)^2$ Reduzent ist in bezug auf den Modul $\nu$. Daraus ergibt sich:

1) Die Reduktion des Systems von $\Delta$: Die Formenreihe $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$ hat den Reduzenten $(a\Delta u)^2$ zum Faktor.

2) Die Reduktion des durch Faltung mit dem Modul $\Delta$ entstandenen Systems:

Die Formenreihe $(\theta\Delta u)^2$ hat den Reduzenten $(a\Delta u)^2$ zum Faktor.

Für die Formen $(\theta\Delta u)$ und $\Delta_\vartheta$ ergibt sich:
\[
(a\Delta u)^2(abu)=(\theta\Delta u)-u_x\cdot\Delta_\vartheta(\theta\Delta u),
\]
\[
(a\Delta u)(a\Delta b)=-\frac12\Delta_\vartheta+\frac12u_x\cdot\Delta_\vartheta^2.
\]

Aus dem Reduzenten $(\theta\Delta u)$ folgt aber die Reduktion des durch Faltung mit dem Modul $\Delta$ entstehenden Systems.

\bigskip

Das relativ vollständige System mod $\nu$ besteht also aus den sechs Formen:
\[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

Als \NFolio{2}{42}Beispiel zur Reihenentwicklung in \S\ 2 geben wir die Ableitung der Formel (3.)a ausführlich, bei späteren Rechnungen soll direkt die Schlußformel III aufgestellt werden. (Polaren verschwindender Formen sind schon während der Rechnung ausgelassen; die erste Zeile gibt die nach Entwicklung II eingetragenen Werte, die zweite Zeile die, mit der letzten Gleichung des Systems beginnend, rekurrierend gefundenen Schlußwerte.)

Es folgt nach Entwicklung II:
\[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\]
\[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{Nach Entwicklung I}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{Entwicklung I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{Entwicklung I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

Aus 1) und 4) folgt:
\[
\begin{aligned}
(a\A u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\[0.4em]
(a\A u)^2&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

(Zur Umrechnung in Symbole $\theta$ vgl. \S\ 8 und 9.)
Formel (3.)a ließe sich noch kürzer durch direkte Übertragung von Entwicklung I unter Einführung der Hilfsvariablen $w=x\widehat{ub}$ berechnen, während \NFolio{2}{44}schon bei Formel (3.)b und (3.)c der von uns eingeschlagene Weg der einfachere wird; bei (3.)b weiß man im voraus, nach \S\ 9, daß alle Glieder mit dem Faktor $u_x$ auszulassen sind. Man erhält zur Berechnung von (3.)b und (3.)c:
\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\A u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[0.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\A u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

Nachbemerkung: Analog berechnen sich die nach \S\ 5 reduziblen Überschiebungen von $f$ über $j$. Es wird
\[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

Aus (3.) und (4.) folgt, durch Übertragung aus dem binären Gebiet,
\[
(\theta\theta'u)^2=\frac13 j\cdot f\modu{\nu}\srcfn{*)}{Gordan--Kerschensteiner, a. a. O. S. 181.}.
\]
Die übrigen Formen der Formenreihe $(\theta\theta'u)^2$ und die Form $\theta'_\vartheta$ sind reduzibel auf Symbole $\nu$. Wir können also ersetzen:
\[
\modu{\nu}:\quad \text{Faltungen mit } f\cdot j \text{ durch entsprechende mit }(\theta\theta'u)^2.
\]
Es wird ferner:
\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A.\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel III.\quad Das relativ vollständige System mod $(s,\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 7.}\quad\emph{Überblick über die Bildung des Systems.}
\end{center}\nopagebreak[4]

Um von dem relativ vollständigen System mod $\nu$ zu dem relativ vollständigen System mit nächsthöherem Modul überzugehen, hat man nach der Definition \S\ 3 das System von $\nu$ in bezug auf diesen höheren Modul zu bilden und mit den Formen des relativ vollständigen Systems mod $\nu$ zu falten. Nun aber steht $\nu=u_\nu^4$ als Kontravariante 4. Grades der Form $f$ dualistisch gegenüber. Betrachten wir daher $\nu$ als Grundform, so erhalten wir ein relativ vollständiges System von sechs Formen mod $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$.

Wir haben also zur Bildung des relativ vollständigen Systems mod $s$ (System III) zu überschieben
\[
\begin{array}{ll}
\text{System I:} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{über}\vphantom{\dfrac11}\\[0.3em]
\text{System II:} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\]
Es wird sich zeigen (Formel (13.)), daß die Form $g$ reduzibel ist, daß also System II nur aus fünf Formen besteht.

Im \NFolio{2}{46}Laufe der Rechnung werden die quadratischen Formen
\[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\qquad t=t_x^2=a_\eta^4H_x^2
\]
als Moduln adjungiert, sodaß man ein relativ vollständiges System mod $(s,\varrho,t)$ erhält; und zwar soll der Modul $(\varrho,t)$ als höherer Modul als der Modul $s$ gelten.

Die Anordnung der einzelnen Formen soll nach der Ordnung in den Koeffizienten erfolgen.

Wir normieren die Faltung
\[
\theta_\eta(K_\eta,\theta_l,\ldots)
\]
höher als die Faltung
\[
H_\vartheta(H_k,L_\vartheta,\ldots).
\]
Dadurch ist nach \S\ 1 und \S\ 3b die Reihenfolge der einzelnen Formen gleicher Ordnung eindeutig bestimmt.

Die Bildung der Formen gleicher Ordnung wird tabellarisch durchgeführt:

I. Angabe, welche Formen von System I und II miteinander zu falten sind, um die bestimmte Ordnung in den Koeffizienten zu erzielen.

II. Aufstellung der irreduziblen Formen nach dem Schema der Formenreihe.

III. Reduktion der reduziblen oder zerfallenden Formenreihen oder Formen, d. h. derjenigen Stellen, wo die Gesamtformenreihe abbricht, und dadurch der Nachweis, daß alle irreduziblen Bildungen mit den angegebenen erschöpft sind.

IV. Folgerungen, und zwar 1) Angabe neu entstandener Reduzenten, 2) Angabe derjenigen Formen, die nicht in Produkten mit Formen des gleichen Systems in Faltung mit Formen des andern Systems eingehen.

Es wird sich zeigen, daß nur auftreten:

1) Faltungen von je einer Form von System I mit einer Form von System II.

2) Faltungen von Potenzen von $\theta$, bzw. $H$, oder von zwei Formen des einen Systems mit je einer Form des zweiten Systems.

Wir \NFolio{2}{47}werden folgendes Schema zur Faltung erhalten:
\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{System I}} & \text{gefaltet mit} & \multicolumn{3}{c}{\text{System II}}\\[0.25em]
1. & \text{Ordnung} & f & & 2. & \text{Ordnung} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

Zur Kontrolle der Rechnung dienen, außer der \glqq{}doppelten Reduktion\grqq{}, die beiden speziellen Formen:
\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\dfrac{i}{6}u_x^2,& s&=\dfrac{i}{3}f,\\
a_\eta^2&=-\dfrac19i\theta,& \A_\nu^2&=\dfrac{i}{6}\theta,& \sigma&=-\dfrac{i}{6}j,\\
g&=-\dfrac23i\A,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\dfrac43if,& a_\eta^2&=\dfrac29i\theta,\\
\A_\nu^2&=\dfrac1{15}i\theta,& \sigma&=\dfrac43ij,& g&=\dfrac43i\A,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

Nachbemerkung: Den Formeln (1.), (2.), (3.), (4.) entsprechen für die Grundform $\nu$ die folgenden:
\[
\tag{5.}
\begin{array}{@{}c|c|c@{}}
\cdot & \underline{H_\nu}=\dfrac13u_x\cdot\sigma & \cdot\\[0.45em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.45em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.45em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\]
\[
\begin{aligned}
A&=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,\\
B&=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,\\
C&=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\end{aligned}
\]
\[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-\frac45u_x\cdot s_\eta(Hsu)^2+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 8.}\quad\emph{Formen dritter Ordnung (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Faltung von $f$ mit $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{Reduktion:}
\[
a_\nu^3=\frac13iu_x\qquad\text{(Formel (2.)).}
\]
\noindent\emph{Folgerungen:} 1) $a_\nu^3$ \NFolio{2}{48}ist Reduzent. 2) $f$ tritt nur in Produkten mit kontragredienten Formen $(j)$ in Faltung mit $\nu$ ein. Das Gleiche gilt für $\nu$ in bezug auf $f$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 9.}\quad\emph{Formen vierter Ordnung (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Faltung von $\theta$ mit $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{Reduktionen:} Aus dem Reduzenten $a_\nu^3$ durch doppelte Reduktion der Ausdrücke
$a_\nu^3(abu)$, $a_\nu^3b_\nu$, $a_\nu^3b_\nu(abu)$ nach dem Ansatz:
\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3
=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4
=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s
=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s
=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

Es entstehen die Formeln:
\[
\tag{9}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
&\underline{\theta_\nu^3(\vartheta\nu x)}=0
&\underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{adj. Modul, \S\ 7}).\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
&&
\end{array}
\]

\noindent\emph{Folgerungen:} 1) $\theta_\nu^2(\vartheta\nu x)^2$ \NFolio{2}{49}ist Reduzent.
2) $\nu$ tritt nur in Produkten mit kontragredienten Formen $(g)$ in Faltung mit $\theta$ ein.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 10.}\quad\emph{Formen fünfter Ordnung (System III).}
\end{center}\nopagebreak[4]

\[
\text{Faltung von }\left\{\begin{array}{l}
K,j,\A \text{ mit }\nu,\\
f\text{ mit }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\]
\[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) Formenreihe $K_\nu^3$: Reduzent $a_\nu^3$.

Form $K_\nu^2(k\nu x)^2$: Reduzent $\theta_\nu^2(\vartheta\nu x)^2$.
\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\]
\NFolio{2}{50}sind zerfallende Formen nach \S\ 3.

\noindent B) Form
\[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\]
\[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{vgl. \S\ 5 Schluß}).
\]

\noindent C) Form $\A_\nu^4$: Reduzent $\theta_\nu^4$.

Formen $\A_\nu^2$ und $\A_\nu^3$: Reduzent $a_\nu^3$ oder $\theta_\nu^4$ durch Ersetzen der Form $\A$ durch niedere Formen der Formenreihe (\S\ 5 Schluß), d. h. durch doppelte Reduktion der Ausdrücke
\[
a_\vartheta a_\nu^3,\qquad
a_\vartheta a_\nu^3\theta_\nu\ \text{und}\
a_\vartheta\theta_\nu^4.
\]
Die doppelte Berechnung von $\A_\nu^3$ gibt Anlaß zur Reduktion der höheren Form $a_\eta^3$.

\noindent\NFolio{2}{51}\emph{Reduktionsformeln:}
\[
\tag{10}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{Ableitung der Formeln:}
\[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\]
\[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) Reduktion von $a_\eta^3$ durch doppelte Reduktion von $\A_\nu^3$ (C).

Die übrigen \NFolio{2}{52}Reduktionen durch Rechnung, die der in \S\ 9 dualistisch entgegengesetzt ist.

\noindent\emph{Reduktionsformeln:}
\[
\tag{11}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3&
\underline{a_\eta^2(aHu)^2}&=\dfrac49 i \nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
&\underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{als Modul adjungiert}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $(j\nu x)^4$, $\A_\nu^2$, $a_\eta^2(aHu)$ sind Reduzenten.

2) $\nu$ tritt nur in Produkten mit kontragredienten Formen in Faltung mit $K,j,\A$ ein; das gleiche gilt von $f$ in bezug auf $H$ und von $j$ in bezug auf $\nu$, da $\theta_\nu(\vartheta\cdot j,\nu,x)^3$ nach \S\ 11 B reduzibel wird.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 11.\quad Formen sechster Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta^2,\ f\cdot j,\ N \text{ mit }\nu,\\
\theta\text{ mit }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) $(\vartheta^2\nu x)^4$ zerfällt nach Formel (3.)a:
\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}zerfällt nach Formel (9.)a, indem wir nach \S\ 6 Schluß $f\cdot j$ durch $(\theta\theta'u)^2$ ersetzen, und die Reduzibilität von $\theta_\vartheta'$ beachten:
\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\]
Formen $a_\nu(j\nu x)^3$ und $a_\nu^2(j\nu x)^2$: Reduzent $a_j$ und $(j\nu x)^4$:
\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\]
\[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) Formenreihe $N_\nu^2$; Reduzent $\A_\nu^2$.
$(n\nu x)$ und $N_\nu(n\nu x)$ zerfallen als Überschiebung über Funktionaldeterminanten nach \S\ 3.

\noindent D) \emph{Übersicht über die Reduktionen:}

a) Formenreihe $\theta_\eta^2H_\vartheta$: Reduzent $a_\eta^2(aHu)$. (Führt auf Formen mit höheren Symbolen.)

b) Formenreihe $\theta_\eta H_\vartheta$: Reduzent $a_\eta^2(aHu)$ durch doppelte Reduktion.
(Führt auf Formen mit höheren Symbolen und auf höhere Formen der Gesamtformenreihe, d. h. auf die Formenreihe $\theta_\eta^2$.) Wir betrachten an Stelle von $\theta_\eta H_\vartheta$ die Formenreihe
\[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\]
ersetzen darin die Symbole $\theta$ durch die niedere Form $(abu)$, gelangen so zur doppelten Reduktion der Formenreihe
\[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\]
bis zur Endform
\[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\]

c) Formenreihe $\theta_\eta^3$: Durch doppelte Reduktion derjenigen Formen, die zugleich den Formenreihen $\theta_\eta H_\vartheta$ und $\theta_\eta^2H_\vartheta$ angehören -- d. h. der Formen der Formenreihe $\theta_\eta^2H_\vartheta$ -- auf Formen mit höheren Symbolen einerseits, auf Formen mit höheren Symbolen und auf die höhere Formenreihe $\theta_\eta^3$ andererseits.

d) Formen $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\vartheta\eta x)^2$, $\theta_\eta^3(\vartheta\eta x)$: Durch doppelte Reduktion mittelst des Reduzenten $a$ analog der Rechnung von \S\ 9.

e) Formen $\theta_\eta^2(\theta Hu)^2$ und $\theta_\eta^2(\vartheta\eta x)^2$: Durch doppelte Reduktion der Ausdrücke $\A_\nu^2(a\A u)^4$ und $(a\A\widehat{\nu x})^4$ mittelst der Reduzenten $\A_\nu^2$ und $(a\A u)^4$.

f) Formen $H_\vartheta$ und $H_\vartheta^2$: Zerfallende Formen. Ergibt sich bei $H_\vartheta^2$ durch doppelte Reduktion des Ausdrucks $\A_\nu^2(a\A u)^2$ oder auch durch direkte Berechnung der Produkte $(a_\nu^2)^2$, $a_\nu^2\cdot b_{\nu_1}$ durch Formen des Systems. (Die \NFolio{2}{54}analoge Berechnung von $(a_\nu)^2$ gibt eine Relation zwischen zerfallenden Formen.)

g) Reduktion höherer Formen dadurch, daß Formen der Formenreihe $\theta\cdot H$ zwei Reduktionsmöglichkeiten zulassen (zwei reduziblen Formenreihen angehören) und zwar:
\[
\begin{array}{rl}
g&\text{durch doppelte Reduktion von }\theta_\eta^2(\vartheta\eta x)^2:\text{ läßt Reduktion d) und e) zu;}\\[0.3em]
s_\vartheta^2(\theta s u)&\text{durch doppelte Reduktion von }\theta_\eta^3(\vartheta\eta x):\text{ läßt Reduktion c) und d) zu}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\text{durch doppelte Reduktion von }\theta_\eta^2H_\vartheta^2:\text{ läßt Reduktion a) zu und hat}\\
&\text{Reduzent }\theta_\nu^2(\vartheta\nu x)^2\text{ zum Faktor;}\\[0.3em]
s_\nu^2&\text{durch doppelte Reduktion von }\theta_\eta^3H_\vartheta:\text{ läßt Reduktion a) und c) zu.}
\end{array}
\]
Der Nachweis der Unabhängigkeit der übrigen Formen ergibt sich durch doppelte Reduktion der Formenreihe $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$.

\noindent\emph{Ausführung der Reduktionen:}

Die Existenz der Reduktionen a), b), c), d) ist a priori klar, da nach dem angegebenen Bildungsgesetz die bei der doppelten Reduktion entstehenden Relationen von einander unabhängig sind. Bei den Reduktionen e), f), g) ist durch Rechnung nachzuweisen, daß keine Identitäten entstehen.

Wir geben, symmetrisch zum Diagonalglied in der Formenreihe $\theta\cdot H$ bis zur Form $\theta_\eta$ vorangehend, teilweise mit Andeutung der Rechnung, auch die durch Reduktion a), b), c), d) gewonnenen Formeln, da sie zum Teil bei Reduktion e), f), g), zum Teil später Anwendung finden.

\noindent 1) $H_\vartheta$ und $H_\vartheta^2$ nach f). Nach dem Ansatz\srcfn{*)}{Das Zeichen $\sim$ an Stelle des Gleichheitszeichens bedeutet, daß Produkte aus $u_x$ mit höheren Formen, als die durch Faltung III und IV entstehenden, ausgelassen sind.}
\[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\]
entstehen unter Eintragung \NFolio{2}{55}des Wertes von $\theta_\eta H_\vartheta$ die Formeln:
\[
\tag{12}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2+\frac1{12}s\cdot\nu-\frac19 i f\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) $\theta_\eta H_\vartheta$ nach b):
\[
\begin{aligned}
a_\eta^2(aHu)(abu)
&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)\sim\theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\]
Nach den Formeln (5.) und (11.) folgt:
\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) $\theta_\eta H_\vartheta(\theta Hu)$ berechnet sich nach b) analog wie $\theta_\eta H_\vartheta$:
\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) $\theta_\eta H_\vartheta(\vartheta\eta x)$ nach b); $\theta_\eta^2(\vartheta\eta x)$ nach d) (vgl. \S\ 9):
\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\]
\[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{ccc}
\theta_\eta H_\vartheta^2\text{ nach b)},&
\theta_\eta^2H_\vartheta\text{ nach a)},&
\theta_\eta^2H_\vartheta\text{ nach b) und dadurch }\theta_\eta^3\text{ nach c)},\\
\text{aus }a_\eta^2(aHb)(bHu);&
\text{aus }a_\eta^2(Hab)(abu);&
\text{aus }a_\eta^3(bHu)(abu):
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\varrho-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{und daraus}
\]
\[
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) $\theta_\eta^2(\theta Hu)^2$ nach e):
\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4+\nu\cdot\varrho
\quad(\text{nach Formel (3.) c}),
\]
\[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{nach Formel (10.) a}),
\]
\[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) $\theta_\eta^2(\vartheta\eta x)^2$ nach d) und e). Daraus Reduktion der höheren Form $g$.

Nach \NFolio{2}{56}analoger Rechnung wie in \S\ 9 folgt:
\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta-\frac1{12}g=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\varrho x)^2+\frac4{15}f\cdot a_\varrho^2+\frac8{15}f\cdot t\quad(\text{nach Formel (11.)}).
\end{aligned}
\]
\NFolio{2}{57}Nach entsprechender Rechnung wie oben folgt:
\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{nach Formel (3.) c}),
\]
\[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&=-\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{nach Formel (10.)}):
\end{aligned}
\]
\[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\]
und durch Vergleichen der beiden Werte von $\theta_\eta^2(\vartheta\eta x)^2$ nach g):
\srcnumdisplay{(13.)\srcfnmark{*)}}{%
0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{Es ist dies die in der Anmerkung zur Einleitung erwähnte Relation zwischen den drei Kovarianten 6. Ordnung und 6. Grades.}

\noindent 8) $\theta_\eta^2H_\vartheta(\theta Hu)$ nach a) und b), daraus $\theta_\eta^3(\theta Hu)$ nach c) (Formen mit dem Faktor $u_x$ verschwinden):
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\varrho x),
\]
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\varrho x),
\]
\[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) $\theta_\eta^2H_\vartheta(\vartheta\eta x)$ nach a) und b), daraus $\theta_\eta^3(\vartheta\eta x)$ nach c). $\theta_\eta^3(\vartheta\eta x)$ nach d), daraus Reduktion der höheren Form $s_\vartheta^2(\theta su)$ nach g) (Formen mit dem Faktor $u_x$ verschwinden):
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\]
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\]
\[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\]
\[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\varrho(\vartheta\varrho x)+\frac15(atu):
\]
\srcnumdisplay{(14.)}{%
s_\vartheta^2(\theta su)=\frac45\theta_\varrho(\vartheta\varrho x)+\frac25(atu).
}

\noindent \NFolio{2}{58}10) $\theta_\eta^2H_\vartheta^2$ nach a) und durch Reduzent $\theta_\nu^2(\vartheta\nu x)^2$, $\theta_\eta^3H_\vartheta$ nach a) und c), $\theta_\eta^4$ nach c), daraus Reduktion der höheren Formen $s_\vartheta^2(\theta su)^2$ und $s_\nu^2$ nach g):
\[
\begin{aligned}
\text{Nach a)}\quad
\theta_\eta^2H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{Durch }\theta_\nu^2(\vartheta\nu x)^2.\quad
\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\varrho x)^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{Nach a)}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{Nach c)}\quad
\theta_\eta^3H_\vartheta:\quad a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\varrho x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\]
Nach c)
\[
\theta_\eta^4=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\varrho^2-\frac{14}{45}(\nu\varrho x)^2+\frac2{15}(atu)^2.
\]
Nach g) aus den zwei Werten für $\theta_\eta^2H_\vartheta^2$:
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (15.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\varrho x)^2-\frac19J\cdot u_x^2\\
&=\frac89i\cdot a_\nu^2+\frac8{15}\theta_\varrho^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\varrho x)^2-\frac4{27}i^2\cdot u_x^2.
\end{aligned}
\)
\end{minipage}
\par\smallskip
Nach g) aus den zwei Werten für $\theta_\eta^3H_\vartheta$:
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (16.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
s_\nu^2=\frac43i\cdot a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-\frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2.
\)
\end{minipage}
\par\smallskip
Formel (16.) gibt die Grundlage zur Reduktion des Moduls $(ss'u)^4$, \NFolio{2}{59}Formel (13.) zur Reduktion des Systems von $s$. (\S\ 17.)

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $a_\nu(j\nu x)^3$, $\theta_\eta H_\vartheta$, $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\theta Hu)^2$ sind Reduzenten, $a_\nu(j\nu x)^2$, $H_\vartheta$ und $H_\vartheta^2$ zerfallende Formen.

2) Die Form des Systems II: $j(\nu)=g=(\nu\eta x)^4H_x^2$ ist reduzibel.

3) $\nu$ tritt, da die einzige kontragrediente Form $g$ reduzibel wird, überhaupt nicht in Potenzen oder in Produkten mit Formen des gleichen Systems in Faltung mit System I ein.

$\theta$ tritt nur als Kontravariante betrachtet in Produkten oder Potenzen in Faltung ein, und entsprechend $H$ als Kovariante betrachtet (vgl. \S\ 13 B).

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 12.}\quad\emph{Formen siebenter Ordnung.}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta\cdot K\text{ mit }\nu,\\
K,j,\A\text{ mit }H,\\
f\text{ mit }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ zerfällt als einmalige Überschiebung über die zerfallende Form $(\vartheta^2\nu x)^4$.

\noindent B) Formenreihe $H_kK_\eta$: Reduzent $H_\vartheta\theta_\eta$.

Formenreihe $K_\eta^2(KHu)$: Reduzent $a_\eta^2(aHu)$.

Formenreihe $K_\eta^2(k\eta x)$: Reduzent $\theta_\eta^2(\vartheta\eta x)$.

Die \NFolio{2}{60}daraus sich ergebende doppelte Reduktion der Formenreihe $K_\eta^3$ gibt Anlaß zur Reduktion der höheren Formenreihe $(j\eta x)^3$.

$(KHu)$, $(k\eta x)$, $K_\eta(k\eta x)$ zerfallende Formen nach \S\ 3.

$H_k(KHu)$, $K_\eta(KHu)$ zerfallen als entstanden durch einmalige Faltung mit der zerfallenden Form $K_\nu(k\nu x)$ und der Funktionaldeterminante
\[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\]
Der doppelten Darstellung von $K_\nu^2$ entspricht eine Relation zwischen zerfallenden Formen. Es wird:
\[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{Produktsatz})\modu{(\nu^3)},\end{aligned}
\]
\[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu:
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{Produkte von Formen, unter denen eine Kontravariante ist, wie in diesem Fall $f\cdot\theta_\nu^3\cdot \nu$, sind bei allen Relationen zwischen zerfallenden Formen weggelassen, da sie bei der Anwendung der Formeln bei System $s_{IV}$ keine Bedeutung haben.}
Die Formen $H_k$, $H_k(k\eta x)$, $H_k^2$, $H_k^2(k\eta x)$ zerfallen als entstanden durch einmalige Faltung mit den zerfallenden Formen $H_\vartheta$ und $H_\vartheta^2$ (vgl. \S\ 3. 2), a) und b)).

Es ist
\[
H_k=H_\vartheta(a\theta u)\sim[H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu).\qquad(\text{Spezialisierung }y=\widehat{uv}\text{ von 2) a}).
\]
\[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S\ 3. 2)b).
\]
\[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent C) \NFolio{2}{61}Formenreihe $(j\eta x)^3$: Reduzibel durch doppelte Reduktion der Formenreihe $K_\eta^3$ nach B); nach dem Ansatz:
\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{Vgl. \S\ 5 Schluß.})
\end{aligned}
\]
Der analoge Ansatz gilt bis zur Schlußform der Formenreihe:
\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\]
Form $(j\eta x)^2$: Zerfällt 1) durch zweimalige \protect\Example{75}Polarisation der Relation für die zerfallende Form $H_\vartheta^2$ ((12.) b);

2) durch direkte Berechnung des Produktes $a_\nu\cdot\theta_\nu^3$; dadurch Zerfallen der höheren Form $(\A Hu)^2$. Es wird:
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (18.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2\cdot a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3\cdot a_{\nu_1}
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}
\)
\end{minipage}
\par\smallskip
nach dem Ansatz:
\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{Produktsatz})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\]
\[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) Formenreihe $\A_\eta(\A Hu)$: Reduzent $\A_\nu^2$.

$(\A Hu)^2$ zerfallende Form \NFolio{2}{62}nach C).

\noindent E) Formenreihe $a_l^2(aLu)$: Reduzent $a_\eta^2(aHu)$.
Formen $(aLu)$ und $a_l(aLu)$: Zerfallen als Überschiebungen über Funktionaldeterminanten nach \S\ 3.

\noindent F) Formenreihe $a_\sigma^3$: Reduzent $a_\eta^3$.

Formen $a_\sigma^2$ und $a_\sigma^3$: Reduzent $a_\nu^3$ und $a_\eta^3$ durch doppelte Reduktion der entsprechenden Ausdrücke
\[
H_\nu a_\nu^3\quad\text{und}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{und}\quad H_\nu a_\eta^4
\]
(vgl. \S\ 10. C) Reduktion von $\A_\nu^2$ und $\A_\nu^3$).

Daraus Reduktion für die höheren Formen $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu(asu)^2$ und für Formen in Symbolen $\R,t$ ($a_\nu a_\varrho^2$) unter Berücksichtigung von (16.):
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (19.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0.
\end{array}\right\}\modu{(\R,t)}
\)
\end{minipage}
\par\smallskip
Form $a_\sigma$: Zerfällt durch Polarisation von (12.)b oder kürzer durch direkte Entwicklung des Produktes $a_\nu^2\cdot\theta_\nu^3$ nach dem Ansatz:
\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\]
\NFolio{2}{63}und unter Berücksichtigung der Reduktion von $H_j(j\eta x)^2$ (C):
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (20.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.\)
\end{minipage}
\par\smallskip

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $(j\eta x)^3$, $\A_\eta(\A Hu)$, $a_\sigma^2$ sind Reduzenten, $(j\eta x)^2$, $(\A Hu)^2$, $a_\sigma$ zerfallende Formen.

2) $f$ tritt nur in Produkten mit kontragredienten Formen in Faltung mit $L$ ein, $f$ und daher auch $K$ und $N$ überhaupt nicht in Faltung mit $\sigma$ und folglich auch $(\nu\sigma x)$. $j$ tritt nur in Produkten mit kontragredienten Formen, $\A$ überhaupt nicht in Produkten in Faltung mit $H$ und $L$ ein (folgt aus $\A_\eta(\A Hu)$ und $(\A Hu)^2$). Ebenso tritt $\sigma$ und folglich $(\nu\sigma x)$ nicht in Produkten in Faltung mit irgendeiner Form von System I ein. Es bleiben an Produkten in System II, unter Berücksichtigung der Folgerungen in \S\ 11, nur Potenzen von $H$ und Produkte von $H$ mit $L$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 13.}\quad\emph{Formen achter Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\A\cdot j\text{ mit }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ mit }H,\\
\theta\text{ mit }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) $\A_\nu(j\nu x)^3$: Reduzent $a_\nu(j\nu x)^3$.

$\A_\nu(j\nu x)^2$ reduzibel durch die zerfallende Form $a_\nu(j\nu x)^2$ nach \S\ 3. 2)b unter Berücksichtigung des Reduzenten $\theta_{\vartheta'}$. Denn nach \S\ 11 B) wird:
\[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\]
(Reduzent $a_j$ \NFolio{2}{64}und $\theta_{\vartheta'}$).

\noindent B) Die Formen $H_\vartheta(\vartheta'\eta x)^2$, $H_\vartheta^2(\vartheta'\eta x)$, $H_\vartheta^2(\vartheta'\eta x)^2$ zerfallen als entstanden durch sukzessive einmalige Faltung mit den zerfallenden Formen $H_\vartheta$ und $H_\vartheta^2$, bzw. $H_\vartheta a_\eta$ und $H_\vartheta^2a_\eta$ nach \S\ 3. 2)b) und nach der Relation:
\[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) Formenreihe $a_\eta(j\eta x)^2$: Reduzenten $a_j$ und $(j\eta x)^3$.

Form $a_\eta(j\eta x)$ zerfällt: Reduzent $a_j$ und einmalige Faltung mit der zerfallenden Form $(j\eta x)^2$ nach \S\ 3, 2)a (Spezialisierung $y=uv$).

Form $a_\eta H_j$ zerfällt: 1) durch einmalige Faltung mit der zerfallenden Form $a_\nu(j\nu x)^2$;

2) durch spezielle zweimalige Faltung mit der zerfallenden Form $(j\eta x)^2$; daraus eine Relation zwischen zerfallenden Formen.

Aus $a_\nu(j\nu x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\]
Aus $(j\eta x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\]
(Produkte mit Kontravarianten sind ausgelassen), nach dem Ansatz:
\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\]
und Vertauschung der Symbole in $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$.

\noindent D) Formenreihe $N_\eta(NHu)$: Reduzent $\A_\nu^2$.

$(NHu)$, $(n\eta x)$, $N_\eta(n\eta x)$, $H_n(NHu)$ zerfallende Formen (vgl. \S\ 12 B), $(NHu)^2$ zerfällt durch einmalige Faltung mit der Form $(\A Hu)^2$.

\noindent E) Formenreihen $\theta_lL_\vartheta$, $\theta_l^2(\theta Lu)^2$, $\theta_l^2(\vartheta lx)$:

Reduzenten: $\theta_\eta H_\vartheta$, $\theta_\eta^2(\theta Hu)^2$, $\theta_\eta^2(\vartheta\eta x)$.

Formen $(\theta Lu)$, $(\vartheta lx)$, $L_\vartheta$, $L_\vartheta(\theta Lu)$, $\theta_l(\theta Lu)$, $L_\vartheta(\vartheta lx)$, $\theta_l(\vartheta lx)$, $L_\vartheta^2$, $L_\vartheta^2(\theta Lu)$, $\theta_l^2(\theta Lu)$ zerfallen. (Den zerfallenden Formen von \S\ 12 B) dualistisch entgegengesetzt).

\noindent F) Formenreihe $\theta_\sigma(\vartheta\sigma x)$: Reduzent $a_\sigma^2$.

Formen $(\vartheta\sigma x)$ und $(\vartheta\sigma x)^2$ zerfallen, als entstanden durch einmalige Faltung mit der zerfallenden Form $a_\sigma$; $\theta_\sigma$ durch zweimalige Faltung entstanden, zerfällt, da die Formenreihe
\[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{modulo }(s,\R,t,i,J):
\]
\[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$\theta^3$ oder $\theta^2K$ \NFolio{2}{65}tritt nicht in Faltung mit $H$ ein; $\theta$ nur als Kontravariante betrachtet in Potenzen oder Produkten in Faltung mit $L$, überhaupt nicht in Faltung mit $\sigma$ und $(\nu\sigma x)$.

$N$ tritt nicht in Produkten in Faltung mit irgend einer Form von System II ein, ebensowenig wie mit Potenzen oder Produkten von Formen von System II. Es bleiben an Produkten in System I, unter Berücksichtigung der Folgerungen der letzten Paragraphen, nur Produkte $f\cdot j$, $\A\cdot j$, Potenzen von $\theta$ und Produkte von $\theta\cdot K$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 14.}\quad\emph{Formen neunter Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta\cdot K\text{ mit }H,\\
K,j,\A\text{ mit }L,\\
j,\A\text{ mit }\sigma,\\
f\text{ mit }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) die Formen $H_\vartheta(k\eta x)^3$, $H_\vartheta^2(k\eta x)^2$, $H_\vartheta^2(k\eta x)^3$ zerfallen als entstanden durch sukzessive einmalige Faltung mit zerfallenden Formen.

B) Formenreihen $K_lL_k$, $K_l^2(KLu)$, $K_l^2(klx)$:

Reduzenten: $\theta_\eta H_\vartheta$, $a_\eta^2(aHu)$, $\theta_\eta^2(\vartheta\eta x)$.

Formen $K_l$, $K_l(KLu)$, $K_l(klx)$, $(KLu)^2$, $(klx)^2$ zerfallen als Überschiebungen über Funktionaldeterminanten (\S\ 3).

Formen $L_k$, $L_k(KLu)$, $L_k(KLu)^2$, $L_k(klx)$, $L_k(klx)^2$, $L_k^2$, $L_k^2(KLu)$, $L_k^2(klx)$, $L_k^3$, $K_l(KLu)^2$, $K_l(klx)^2$ zerfallen als entstanden durch einmalige Faltung mit den zerfallenden Formen:
\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\]
nach \S\ 3. 2), a) und b).

C) Formenreihe $(jlx)^3$: Reduzent $(j\eta x)^3$.

Formen $(jlx)^2$ und $L_j(jlx)$: Entstanden durch einmalige Faltung mit der zerfallenden Form $(j\eta x)^2$.

D) Formenreihe $\A_l(\A Lu)$: Reduzent $\A_\nu^2$.

Formen $(\A Lu)^2$, $(\A Lu)^3$: Einmalige Faltung mit der zerfallenden Form $(\A Hu)^2$.

E) Formenreihe $(j\sigma x)^2$: Reduzent $a_\sigma^2$ durch Ersetzen von $j$ durch niedrigere Formen der Formenreihe (\S\ 5):
\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots
\qquad
 a_\sigma^2(a\theta\sigma x)^2=\frac13(j\sigma x)^4.
\]
F) Formenreihe $\A_\sigma^2$: Reduzent $a_\sigma^2$.

Form $\A_\sigma$: Reduzent $a_\sigma^2$ durch Ersetzen von $\A$ durch niedrigere Formen der Formenreihe:
\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{Folgerungen:} Nur die Form $j$ tritt in Faltung mit $\sigma$ und $(\nu\sigma x)$ \NFolio{2}{67}ein.

$N$ tritt nicht in Faltung mit $L$ ein, da die $\A_l$ entsprechende Form $N_l$ zerfällt.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 15.}\quad\emph{Formen zehnter Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ mit }L,\\
\theta\text{ mit }H^2.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) und B): Zerfallen der übrigen Formen durch einmalige Faltung mit zerfallenden Formen.

C) Zerfallen der übrigen Formen nach \S\ 13 B) durch dualistisch entgegengesetzte Betrachtung.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$\theta^2\cdot K$ tritt nicht in Faltung mit $L$ ein; entsprechend $H^2L$ nicht in Faltung mit $K$. $H^3$ und $H^2L$ treten nicht in Faltung mit $\theta$ ein. Das Schema zur Faltung \S\ 7 ist somit bewiesen.

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S\ 16.}\quad\emph{Formen 11., 12., 13., 15. Ordnung (System III).}
\end{center}\nopagebreak[4]

\noindent\emph{11. Ordnung.}
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta\cdot K\text{ mit }L,\\
K,j\text{ mit }H^2,\\
j\text{ mit }(\nu\sigma x),\\
f\text{ mit }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{12. Ordnung.}
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta^3\text{ mit }L,\\
\theta\text{ mit }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4.\end{array}
\]

\noindent\emph{13. Ordnung.}
\[
\text{Faltung von }K\text{ mit }H\cdot L.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{15. Ordnung.}
\[
\text{Faltung von }K\text{ mit }H^3.
\]
\noindent\emph{Irreduzible Form:}
\[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Formen $H_{j^3}^2$, $H_{j^4}^2$. Reduzent $L_j^3$ aus der Relation:
\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\]
Zerfallen oder Reduzibilität der übrigen Formen nach den Betrachtungen der früheren Paragraphen.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

Nach dem Schema \NFolio{2}{69}zur Faltung \S\ 7 und den Folgerungen der \S\S\ 8 bis 15 sind hiermit die irreduziblen Formen des Systems III (117 Formen) erschöpft.

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel IV.\quad Das relativ vollständige System mod $(\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 17.}\quad\emph{Reduktion des Moduls $(ss'u)^4$ und des Systems von $s$.}
\end{center}\nopagebreak[4]

Zur Bildung des nächsthöheren relativ vollständigen Systems hat man nach Analogie von \S\ 7 das System von $s$ in bezug auf den nächsten Modul
\[
\nu(s)=(ss'u)^4
\]
zu bilden und mit den Formen des relativ vollständigen Systems mod $s$ zu falten. Es soll gezeigt werden, daß bei Einführung des Moduls $(\varrho,t)$ als höheren Moduls
\[
\begin{array}{ll}
\text{A)}&\text{der Modul }(ss'u)^4\text{ reduzibel wird,}\vphantom{\dfrac11}\\
\text{B)}&\text{das System von }s\text{ aus der einzigen Form }s\text{ besteht.}
\end{array}
\]

A) Die Reduktion des Moduls $(ss'u)^4$ ergibt sich sofort aus dem durch Formel (16.) \S\ 11 gefundenen Reduzenten $s_\nu^2$. Aus
\[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\]
folgt durch Polarisation von $x$ nach $\nu_1$:
\srcnumdisplay{(21.)\srcfnmark{*)}}{%
\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
}
und damit die Reduktion des Moduls $(ss'u)^4$.

\srcfntext{*)}{Aus Formel (21.) folgt die in der Anmerkung zur Einleitung erwähnte Relation zwischen den drei Invarianten 9. Ordnung, unter Anwendung von Formel (10.)c
\srcnumdisplay{(22.)}{%
\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) Die Reduktion von
\[
Z=(ss'u)^2=\theta(s)
\]
und daraus die Reduktion des Systems von $s$ ergibt sich durch Ersetzen der Form $Z$ durch die niedrigere Form $g_\nu^2$ nach Formel (8.)b, \S\ 7 unter Berücksichtigung der Relation
\[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\]
\NFolio{2}{70}Die Form $g_\nu^2$ hat nach Formel (13.), \S\ 11 den Reduzenten $s_\nu^2$ zum Faktor. Es wird, nach Formel (8.) und (16.):
\[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\]
nach Formel (13.), (14.), (15.), (16.):
\[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\]
\srcnumdisplay{(23.)}{%
Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
}

Das relativ vollständige System mod $((ss'u)^4,\varrho,t)$ geht also über in ein relativ vollständiges System mod $(\varrho,t)$, und aus diesem entsteht durch Überschiebung über das bekannte System zweier quadratischen Formen das absolut vollständige. Zur Bildung des relativ vollständigen Systems mod $(\varrho,t)$ haben wir, da nach Formel (23.) das System von $s$ sich reduziert auf die Form $s$, das relativ vollständige System mod $(s,\varrho,t)$ über $s$ und Potenzen von $s$ zu überschieben. Es wird sich zeigen, daß Potenzen von $s$ nur mit System I in Faltung eingehen.

Als \glqq{}höhere \NFolio{2}{71}Formen\grqq{} definieren wir unter den Formen gleicher Ordnung und gleichen Grades diejenigen, die aus höheren Formen des relativ vollständigen Systems mod $(s,\varrho,t)$ durch Faltung mit $s$ hervorgegangen sind, indem wir die Faltung mit $s$ nur als Polarisation der ursprünglichen Formen betrachten. Dadurch ist die Anordnung der einzelnen Formen eindeutig bestimmt [vgl. \S\ 1. Formenreihen 2)]. Es wird beispielsweise:
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{ höher als }s_\eta((\theta Hu)^2,s,u)\srcfnmark{*)},
\]\srcfntext{*)}{Der kürzeren Schreibart willen nehmen wir das Glied der Überschiebung an Stelle der vollständigen Überschiebung $[(\theta Hu)^2]_{\widehat{su}}s$ als Form des Systems auf. Bei Aufstellung von Formeln werden alle Überschiebungen durch ihre Anfangsglieder ersetzt; z. B.: $(\theta_\eta(\theta Hu),s,u)^2$ durch $\theta_\eta(\theta Hu)(\theta su)^2$.}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ höher als }(\theta_\eta(\theta Hu),s,u)^2.
\]

Wir teilen das entstehende System in die vier Teilsysteme:
\[
\begin{array}{ll}
\text{System }s_I:&\text{Entstanden durch Faltung von }s\text{ und Potenzen von }s\text{ mit System I.}\\
\text{System }s_{II}:&\text{Entstanden durch Faltung von }s\text{ mit System II.}\\
\text{System }s_{III}:&\text{Entstanden durch Faltung von }s\text{ mit den einzelnen Formen}\\
&\text{(ohne Produkte) von System III und mit Produkten von je}\\
&\text{einer Form von System I und II.}\\
\text{System }s_{IV}:&\text{Entstanden durch Faltung von }s\text{ mit Produkten von je einer}\\
&\text{Form von System I und III, II und III, III und III.}
\end{array}
\]
Bemerkt sei noch, daß von jetzt an alle Formeln mod $(\varrho,t)$ zu verstehen sind, von Formel (27.) an mod $(\varrho,t,i,J,\text{ höhere Formen})$, ohne daß dies jedesmal ausdrücklich angegeben wird.

Zur Reduktion stellen wir die früher gewonnenen Formeln zusammen:
\srcnumdisplay{(24.)}{%
\begin{aligned}
s_\nu^2&=\frac43i\,a_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,\\
s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\
g&=2s_\vartheta^2-\frac43i\Delta,\\
s_\vartheta^2(\theta su)&=0,\\
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,\quad g_\nu^4=0.
\end{aligned}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}
\[
 s_\nu^2,\quad s_\vartheta^2(\theta su),\quad s_\vartheta^2s_\nu,\quad s_\vartheta^2\theta_\nu
\]
sind Reduzenten.

\begingroup
\abovedisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S\ 18.}\quad\emph{System $s_I$.}
\end{center}\nopagebreak[4]

\[
\text{Faltung von }\left\{\begin{array}{l}
s\text{ mit } f;\ \theta;\ K,j,\Delta;\ f\cdot j,N;\ \Delta\cdot j,\\
s^2\text{ mit }\theta,K.
\end{array}\right.
\]

\noindent\emph{Irreduzible Formen.}

\noindent 5. Ordnung.
\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent 6. Ordnung.
\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent 7. Ordnung.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\qquad}l}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4&\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3&
\text{B)}\ s_j,\\
\cdot&s_k^2&\cdot&\cdot,&
\text{C)}\ (\Delta su),\ (\Delta su)^2.
\end{array}
\]

\noindent 8. Ordnung.
\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent 10. Ordnung.
\[
\text{A)}\ s_j(\Delta su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent 11. Ordnung.
\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Die Formenreihen
\[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\Delta su)^3,\quad (Nsu)^3
\]
haben den Reduzenten $s_\vartheta^2(\theta su)$ \NFolio{2}{73}zum Faktor, $s_j^2$ und $(\Delta su)^3$ durch Zurückgehen von $j$ und $\Delta$ auf niedrigere Formen der Formenreihe:
\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\Delta su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\Delta su)^4+\frac13s_j^2.
\end{aligned}
\]
Formen $s_\vartheta^2s_{\vartheta'}$ und $s_\vartheta^2s_{\vartheta'}^2$: Reduzenten $s_\vartheta^2(\theta su)$ und $\theta_{\vartheta'}$:
\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\]
Formenreihe $s_j(\Delta su)^2$: Reduzenten $\Delta_j$ und $(\Delta su)^3$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$s$ tritt nicht in Potenzen in Faltung mit $f,j,\Delta,N$ ein. $f,j,\Delta,N$ treten nur in Produkten mit kontragredienten Formen in Faltung ein, die aber bei den Produkten mit $f$ noch quadratisch in $x$, bei den Produkten mit $\Delta$ noch linear in $x$ sein können; d. h. folgende Produkte von Formen sind zu betrachten:
\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{und}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\]
wobei $(\mu,\lambda)$ eine Form $\mu$ten Grades in $x$, $\lambda$ten Grades in $u$ \NFolio{2}{74}bedeutet.

$\theta$ oder $K$ treten nicht in Potenzen oder Produkten mit beliebigen Formen in Faltung mit $s$ oder $s^2$ ein. Für Produkte mit der Funktionaldeterminante $K$, $K\cdot\varphi_x$ ($\varphi\ne f$ oder $\theta$) gilt nämlich die Relation zwischen zerfallenden Formen:
\[
K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi a u).
\]
Das oben stehende Schema zur Faltung von System $s_I$ ist somit bewiesen.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 19.}\quad\emph{System $s_{II}$.}
\end{center}\nopagebreak[4]

Faltung von $s$ mit $\nu;\ H;\ L;\ H^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{6. Ordnung} & \text{8. Ordnung} & \text{10. Ordnung} & \text{12. Ordnung}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Formenreihen $s_\eta(Hsu)$ und $s_l(Lsu)$: Reduzent $s_\nu^2$.

Formenreihe $s_\sigma$: Reduzent $s_\nu^2$ aus $H_\nu s_\nu^2=\dfrac23s_\sigma$.

$(H^2su)^4$ zerfällt aus Formel (7.)a. (vgl. \S\ 11. A). Daraus: Zerfallen von $(H\cdot L,s,u)^4$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$s^2$ tritt nicht in Faltung mit System II ein.

$\nu$ tritt nur in Produkten mit kontragredienten Formen, $H$ in Produkten mit Formen $(1,\lambda)$, $(2,\lambda)$, $(3,\lambda)$ ($\lambda$ beliebig), als Kovariante betrachtet, in Faltung ein.

$\sigma$ und $(\nu\sigma x)$ treten überhaupt \NFolio{2}{75}nicht, $L$ als Funktionaldeterminante nicht in Produkten in Faltung ein (die vollen Überschiebungen über Kovarianten von System III werden reduzibel).

Als Produkte von System I und II bleiben:
\[
f\cdot \nu,\qquad \Delta\cdot \nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 20.}\quad\emph{Formen 7. Ordnung (System $s_{III}$).}
\end{center}\nopagebreak[4]

Faltung von $s$ mit $f\cdot \nu$, $a_\nu$, $a_\nu^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,\quad
s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,\qquad a_\nu s_\nu(asu),\qquad a_\nu^2(asu),\qquad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Die selbstverständlichen, aus direkter Faltung mit den Reduzenten $s_\nu^2$ und $s_\eta(Hsu)$ hervorgehenden Reduktionen sollen nicht erwähnt werden, ebenso wenig das Zerfallen von Überschiebungen mit Funktionaldeterminanten.

Form $a_\nu s_\nu(asu)^2$ und $a_\nu^2s_\nu(asu)^2$: siehe Formel (19.), \S\ 12;
\[
a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\]
Formenreihe $a_\nu^2s_\nu$: Reduzent $s_\vartheta^2(\theta su)$ durch Zurückgehen von $a_\nu^2$ auf niedrigere Formen, d. h. durch doppelte Reduktion der Ausdrücke
\[
s_\vartheta^2(a\theta s)(a\theta u),\qquad
s_\vartheta^2(a\theta s)(a\theta u)^2
\]
nach dem Ansatz:
\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\]
$(a_\nu^2b_\nu(abu)=0)$.

Es entstehen die Formeln:
\srcnumdisplay{(25.)}{%
\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu$ sind Reduzenten.

2) Es ergeben sich die Werte der in \S\ 19 als reduzibel erkannten Formen $(\Delta su)^3$, $(\Delta su)^4$; ebenso für die entsprechende Formenreihe $(agu)^2$, \NFolio{2}{76}die bei Faltung mit $\nu$ durch den Reduzenten $g_\nu$ Anlaß zur doppelten Reduktion gibt.
\srcnumdisplay{(26.)}{%
\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\Delta su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
}

Aus Formel (24.) und (26.), mod $(i,J)$ (vgl. S. 71):
\srcnumdisplay{(27.)}{%
\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\Delta su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 21.}\quad\emph{Formen 8. Ordnung (System $s_{III}$).}
\end{center}\nopagebreak[4]

Faltung von $s$ mit den Formen 4. Ordnung (System III). (\S\ 9).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2,s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

$((\vartheta \nu x),s,u)s_\nu$ \NFolio{2}{77}zerfällt als Überschiebung über Funktionaldeterminanten nach \S\ 3.

Formenreihe $((\vartheta \nu x),s,u)^2s_\nu$: Reduzent $s_\nu^2$ und $s_\vartheta^2\theta_\nu$:
\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\]
\[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{(Produktsatz.)}
\]
Formenreihe $\theta_\nu s_\nu(\theta su)$: Reduzent $a_\nu s_\nu(asu)^2$ durch doppelte Reduktion der Ausdrücke:
\[
a_\nu s_\nu(asu)^2(abu)\quad\text{und}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\]
$\theta_\nu s_\nu(\theta su)^3$ durch doppelte Reduktion von $(agu)^3(abu)(bgu)^3$.

Formenreihe $\theta_\nu(\vartheta \nu x)s_\nu$: Reduzent $a_\nu^2s_\nu$ aus $\theta_\nu(\vartheta \nu x)s_\nu=a_\nu^2(abu)s_\nu$.

Formenreihe $(\theta_\nu(\vartheta \nu x)^2,s,u)$: Doppelte Reduktion der Formen der Formenreihe $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$, die zugleich den Formenreihen $((\vartheta \nu x)su)^2s_\nu$ und $\theta_\nu(\vartheta \nu x)s_\nu$ angehören.

Form $(\theta_\nu(\vartheta \nu x),s,u)$ zerfällt als einmalige Überschiebung über die Funktionaldeterminante $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$.

Form $((\vartheta \nu x)^2,s,u)^4$: doppelte Reduktion des Ausdrucks $(a\A u)^2(\A su)^4$ oder auch von $(\theta gu)^4$ aus den Formeln (27.) und analog der Reduktion von $(j\eta x)^4$ (\S\ 12 C)).

Durch doppelte Reduktion entstehen die Formeln:
\srcnumdisplay{(28.)}{%
\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2,\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
}
(entspricht $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$).

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $\theta_\nu(\vartheta \nu x)s_\nu$, $(\widehat{\vartheta \nu}su)(\theta su)s_\nu$, $\theta_\nu(\widehat{\vartheta \nu}su)^2$, $(\widehat{\vartheta \nu}su)^2(\theta su)^2$ sind Reduzenten.

2) Die Formen vierter Ordnung $(5,\lambda)$, $(6,\lambda)$ \NFolio{2}{78}usw. treten nicht in Faltung mit $s^2$ ein.

3) Für die Formenreihe $(\theta gu)^2$ ergeben sich nach (27.) unter Berücksichtigung der Reduktionen dieses Paragraphen folgende Formeln:
\srcnumdisplay{(29.)}{%
\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4=0.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 22.}\quad\emph{Formen neunter Ordnung (System $s_{III}$).}
\end{center}\nopagebreak[4]

Faltung von $s$ mit den Formen fünfter Ordnung (System III) und dem Produkt $\A\cdot \nu$ (\S\ 10).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3,s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\]
\[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2,s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) \NFolio{2}{79}Die Reduktionen folgen direkt aus den Reduktionen von \S\ 21 durch einmalige Faltung. Die Formenreihe $K_\nu s_\nu(Ksu)^2$ hat die Reduzenten $a_\nu s_\nu(asu)^2$ und $\theta_\nu s_\nu(\theta su)^2$ zu Faktoren. Daraus Zerfallen der höheren Formen $K_\nu^2(Ksu)^2$, $K_\nu^2(Ksu)^3$ nach dem Ansatz:
\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) Formenreihe $(j\nu x)^2s_\nu$: Reduzent $a_\nu^2s_\nu$ aus
\[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\]
$((j\nu x)^3,s,u)^2$: Reduzent $a_\nu^2s_\nu$ aus
\[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) Formen $\A_\nu(\A su)^2$ und $s_\nu(\A su)^2$: Reduzent $g_\nu$ aus Formel (27.)a.

Form $\A_\nu s_\nu$: 1) Reduzent $a_\nu^2s_\nu$ aus $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$;

2) zerfällt nach Formel (27.)a durch doppelte Reduktion des Ausdrucks $(\A s\widehat{\nu x})^2$.

Daraus: Zerfallen der höheren Form $a_\eta s_\eta$.

D) Formenreihe $(aHu)^2s_\eta(asu)$: Reduzent $a_\nu s_\nu(asu)^2$ durch doppelte Reduktion der Formenreihe $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$; Reduktion von $(aHu)^2s_\eta(asu)^2$ aus $a_\nu s_\nu(asu)^2$ und $a_\nu s_\nu(asu)^3$. Daraus Reduktion von $(a_\eta,s,u)^4$.

Formenreihe $a_\eta(aHu)s_\eta$: Reduzent $a_\nu^2s_\nu$. $a_\eta^2s_\eta$ durch doppelte Reduktion des Ausdrucks $(\A s\widehat{\nu x})^3$, da $a_\eta^2s_\eta$ nicht aus dem reduziblen Glied $a_\nu^2s_\nu(\nu\nu_1x)$ der Form $a_\eta(aHu)s_\eta$ durch Faltung entsteht.

Formenreihe $(a_\eta^2su)^2$: Reduzent $a_\nu^2s_\nu$ aus
\[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\]
Form $(a_\eta(aHu),s,u)$ zerfällt als Überschiebung über eine Funktionaldeterminante.

Es entstehen die Reduktionsformeln:
\srcnumdisplay{(30.)}{%
\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots
\quad 0=a_\eta^2s_\eta.
\end{aligned}
}

\noindent\NFolio{2}{80}\emph{Folgerungen:}

1) $(j\nu x)^2s_\nu$, $\A_\nu s_\nu$, $\A_\nu(\A su)^2$ und folglich $N_\nu(Nsu)^2$, $(aHu)^2(asu)s_\eta$, $a_\eta(aHu)s_\eta$, $a_\eta^2(Hsu)^2$ sind Reduzenten; $a_\eta s_\eta$ ist zerfallende Form, die bei allen ein- und zweimaligen Faltungen in zerfallende Formen übergeht.

2) Die Formen 5. Ordnung $(5,\lambda)$, $(6,\lambda)$ usw. treten nicht in Faltung mit $s^2$ ein.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 23.}\quad\emph{Formen zehnter Ordnung (System $s_{III}$).}\end{center}\nopagebreak[4]
Faltung von $s$ mit den Formen sechster Ordnung (System III). (\S\ 11).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\]
\[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\]
\[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) die Formen $((\vartheta^2\nu x)^3,s,u)^2$, $((\vartheta^2\nu x)^3,s,u)^3$ zerfallen:
\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\]
Übrige Formen: entweder Reduzenten zum Faktor oder einmalige Faltung mit zerfallenden Formen.

B) Reduzent $a_\nu^2s_\nu$ und $(\widehat{j\nu}su)s_\nu$.

C) 1. Formenreihe $(\theta Hu)^2s_\eta$: a) Reduzent $(aHu)^2(asu)s_\eta$; b) doppelte Reduktion der Formenreihen $(\theta gu)^3g_\nu$ und $g_\nu(agu)^3(bgu)^2(abu)$.

Daraus Reduktion der höheren Formen $(\theta_\eta su)^3$, $(H_\vartheta(\theta Hu),s,u)^3$ und $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$ [letztere Form an Stelle von $(H_\vartheta su)^4$].

2. $((\vartheta\eta x),s,u)^4$: Reduzent $(a_\eta su)^4$.

3. $((\vartheta\eta x)^2,s,u)^3$: Reduzent $s_\vartheta^2s_\nu$ aus $(\widehat{\vartheta\eta}su)^2(Hsu)$.
Formen $(\vartheta\eta x)s_\eta$, $(\vartheta\eta x)^2s_\eta$, $((\vartheta\eta x)^2,s,u)^2$, $\theta_\eta s_\eta$ \NFolio{2}{81}zerfallen durch Faltung mit der zerfallenden Form $a_\eta s_\eta$.

4. Formenreihen $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$:
Reduzenten $a_\eta(aHu)s_\eta$ und $a_\eta^2s_\eta$.

Formenreihe $(\theta_\eta(\vartheta\eta x),s,u)^2$: Reduzent $a_\eta^2(Hsu)^2$ [mit Ausnahme von $(\theta_\eta^2(\theta Hu),s,u)^2$, das aus dem Glied $a_\eta^2(bsu)(Hsu)$ durch Faltung entsteht].

5. $(H_\vartheta(\vartheta\eta x),s,u)$, $(H_\vartheta(\vartheta\eta x),s,u)^2$: doppelte Reduktion von $a_\eta(aHu)s_\eta(abu)$ und $g_\vartheta(\theta gu)g_\nu$.

Formenreihe $(H_\vartheta(\vartheta\eta x),s,u)^3$: Reduzent $((\vartheta \nu x)^2,s,u)^2s_\nu$.

6. $(H_\vartheta(\theta Hu),s,u)$ zerfällt durch einmalige Faltung mit der zerfallenden Form $(\theta_\nu(\vartheta \nu x),s,u)$ nach \S\ 3. 2), c); d. h. durch doppelte Reduktion der niedrigeren zerfallenden Form $(H_\vartheta su)^2$:\srcfn{*)}{Das Zeichen $\equiv$ bedeutet, daß Produkte von Formen niedrigeren Grades ausgelassen sind.}
\[
\begin{aligned}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{aligned}
\]
Durch \NFolio{2}{82}doppelte Reduktion entstehen nach 1. und 5. die Formeln:
\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle
\begin{aligned}
0={}&\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)\\
&-\frac54\theta_\eta(\theta Hu)^2(\theta su)-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2,
\end{aligned}\\[0.55em]
(31.)&\displaystyle 0=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad
0\equiv H_\vartheta(\widehat{\vartheta\eta}su)(Hsu)-4\theta_\eta^2(Hsu).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $(\theta Hu)^2s_\eta$, $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$, $(H_\vartheta(\vartheta\eta x),s,u)$, $(\theta_\eta(\vartheta\eta x),s,u)^2$ sind Reduzenten.

2) $s^2$ tritt nicht in Faltung mit den Formen $(5,\lambda)$ usw. 6. Ordnung.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 24.}\quad\emph{Formen 11. Ordnung (System $s_{III}$).}\end{center}\nopagebreak[4]
Faltung von $s$ mit den Formen 7. Ordnung (System III) (\S\ 12).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\]
\[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\]
\[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) \NFolio{2}{83}Reduktion oder Zerfallen durch einmalige Faltung mit den entsprechenden Formen in Symbolen $\theta\cdot H$.

$(K_\eta(KHu)^2,s,u)$ und $(K_\eta(KHu)^2,s,u)^2$: Zerfallen nach \S\ 3. 2), a), durch Faltung mit $K_\nu^2(Ksu)$, $K_\nu^2(Ksu)^2$.

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$: Zerfallen nach \S\ 3. 2), b), aus der zerfallenden Form $K_\nu^2(Ksu)^3$.

B) Formenreihe $(j\eta x)s_\eta$: Reduzent $(j\nu x)^2s_\nu$.

Form $H_j(\widehat{j\eta}su)(Hsu)$: Reduzent $(j\nu x)(\widehat{j\nu}su)^2$.

Form $H_j(j\eta x)(Hsu)$: Zerfällt durch Reduktion der zerfallenden Form $((j\eta x)^2,s,u)^2$ durch den Reduzenten $(j\nu x)^2s_\nu$ (Formel (18.)a):
\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\]
C) Reduzenten $\D_\nu s_\nu$ und $\D_\nu(\D su)^2$.

D) Reduktion und Zerfallen durch einmalige Faltung mit den entsprechenden Formen in Symbolen $f\cdot H$.

E) Aus (30.)c ergibt sich die Reduktion der zerfallenden Formenreihe $(a_\sigma su)^2$:
\[
\begin{aligned}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{aligned}
\]
\noindent\emph{Folgerung:} $s^2$ tritt nicht in Faltung mit den Formen 7. Ordnung ein.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 25.}\quad\emph{Formen 12., 13., 14., 15. Ordnung (System $s_{III}$).}\end{center}\nopagebreak[4]
Faltung von $s$ mit den Formen 8., 9., 10., 11. Ordnung (System III) (\S\ 13--16).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}

\noindent 12. Ordnung.
\[
\begin{adjustbox}{max width=0.98\linewidth}
$\displaystyle
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{A)}&
\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
&
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\\[1.0em]
\text{C)}&
\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
&
\end{array}$
\end{adjustbox}
\]
\noindent\emph{Reduktionen:} \NFolio{2}{84}Die durch direkte Faltung mit Reduzenten oder zerfallenden Formen entstehenden Reduktionen sollen nicht mehr erwähnt werden.

B) Zerfallen von $((aHu)H_j,s,u)$ und $(a_\eta(aHu)H_j,s,u)$ als Überschiebung über Funktionaldeterminanten.

Zerfallen von $(a_\eta(aHu)H_j,s,u)^2$: Doppelte Reduktion der zerfallenden Form $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$ (\S\ 13. C)
\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) Aus den Formeln (31.) ergibt sich die Reduktion der zerfallenden Formen
\[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{und}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\]
d. h. der Produkte $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ und $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$:
\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle 0\equiv\theta_\nu^2(\theta su)^2(Hsu),\qquad
0\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\[0.55em]
&\displaystyle 0\equiv a_\nu^2(asu)^2(bHu)^2(bsu)+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\[0.55em]
(32.)&\displaystyle 0\equiv\theta_\nu^3(\theta su)(Hsu)^2
\quad\hbox{aus }0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\\[-0.05em]
&\displaystyle\hfill(\hbox{Reduzent }a_\eta^2(Hsu)^2).
\end{array}
\]

\noindent\emph{Irreduzible Formen.}

\noindent 13. Ordnung.
\[
\begin{array}{rl}
\text{A)}&((KLu)^3,s,u)^2;\ ((KLu)^3,s,u)^3,\\[0.25em]
\text{B)}&(L_jsu)^2,\\[0.25em]
\text{C)}&((aH^2u)^3,s,u)^2.
\end{array}
\]
\noindent 14. Ordnung.
\[
\begin{array}{rl}
\text{A)}&((aLu)^2L_j,s,u)^2,\\[0.25em]
\text{B)}&((\theta H^2u)^3,s,u)^2.
\end{array}
\]
\noindent 15. Ordnung.
\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{Reduktionen:} Zerfallen von $(K_l(KLu)^3,s,u)^2$, $(H_\vartheta(\theta H^2u)^3,s,u)$, $((K,H\cdot L,u)^5,s,u)$ nach \S\ 3. 2), c); d. h. unter gleichzeitiger Betrachtung der zerfallenden Formen $(K_l(KLu)^2,s,u)^3$, $(H_\vartheta(\theta H'u)^2,s,u)^2$, $((K,H\cdot L,u)^4,s,u)^2$.

\noindent\emph{Folgerung:} $s^2$ tritt nicht mit einzelnen Formen von System III in Faltung ein.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 26.}\quad\emph{System $s_{IV}$.}\end{center}\nopagebreak[4]
\noindent 1) \emph{Faltung von $s$ mit System I$\cdot$III.}

\noindent\emph{Reduktionen:} Nach den Reduktionen der letzten Paragraphen $(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}usw.) lassen die Formen $(0,\lambda)$, $(1,\lambda)$, $(2,\lambda)$ nicht die Faltungen I und III gleichzeitig zu; $f,\D,N$ tritt also nach \S\ 18, zur Bildung von System $s_{IV}$, nicht in Produkten in Faltung ein.

$j$ tritt nicht in Faltung ein, da nach den gleichen Reduktionen den zu $j$ kontragredienten Faltungen
\[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{usw.}
\]
die zu $j$ kogredienten Faltungen entsprechen:
\[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{usw.}
\]

\noindent 2) \emph{Faltung von $s$ mit System II$\cdot$III}
d. h. von $s$ mit $H\cdot(1,\lambda)$, $H\cdot(2,\lambda)$, $H\cdot(3,\lambda)$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\[0.25em]
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4.\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4.\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\[0.25em]
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\[0.25em]
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{Reduktionen:} $\nu$ \NFolio{2}{86}tritt analog wie $j$ nicht in Faltung ein.

B) und D). $(a_\nu^2\cdot H,s,u)^4$ und $(\theta_\nu^2\cdot H,s,u)^4$ zerfallen aus Formel (27.)c) und (29.)c) unter Berücksichtigung von $(gHu)^2=-\frac13s\cdot\sigma$:
\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\]
daraus Zerfallen von $(a_\eta(aHu)\cdot H,s,u)^4$, $(\theta_\eta(\theta Hu)\cdot H,s,u)^4$.

$(\theta_\nu^2\cdot H,s,u)^3$, $(\theta_\nu^3\cdot H,s,u)^3$ und daraus $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$ zerfallen nach \S\ 25, Formen 12. Ordnung C).

\noindent 3) \emph{Faltung von $s$ mit System III$\cdot$III}, d. h. von $s$ mit Formen von System \NFolio{2}{87}III:
\[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad
(1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.45em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,\\[0.25em]
&((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Produkte II$\cdot$III sollen, bei gleicher Ordnung in Symbolen $\nu$ und $f$, als höher gelten wie Produkte III$\cdot$III.

Die Reduktionen entstehen zum Teil durch Relationen zwischen Produkten (Syzygien), zum Teil durch Ersetzen der Produkte durch die entsprechenden zerfallenden Formen und Reduktion der Faltung dieser Formen mit $s$. (Produkte, die Kontravarianten enthalten, sind stets ausgelassen, da sie in Produkte übergehen.)

A) $f$ quadratisch, Symbole $\nu$ in beliebiger Ordnung. Nach \S\ 11, Formeln (12.) und durch analoge Rechnung gilt:
\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*}
Daraus folgt:
\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(\text{aus }3)),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(\text{aus }2)),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(\text{aus }1)),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(\text{aus }1)),\\
\end{align*}
\[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{(aus 7)),}
\]
\begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(\text{aus }5)\text{ und }6)),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{aus Formel (30.)b)}).
\end{align*}
Die Reduktionen von
\[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\]
(Formeln (31.) \NFolio{2}{88}und (32.)) geben zusammen mit den Formeln 1) bis 11) die Reduktion aller Faltungen von $s$ mit Produkten, die in den Symbolen $f$ quadratisch, $\nu$ beliebig sind.

B) Produkte von je zwei der Symbole $f,\theta,j$; $\nu$ in beliebiger Ordnung. Nach den Formeln (17.), (18.), (20.) und durch direkte Rechnung gelten die Relationen:
\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{(direkte Rechnung analog A 1)).}
\]
Daraus folgt:
\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{(aus 1) und A 6)),}
\]
\begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{(aus 3), 4) und A 8)),}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{Formel (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\text{analoge Ableitung wie von }6)\text{ aus }\theta_\nu^2(\theta\theta'\widehat{\nu_1x})].
\end{align*}
Daraus folgt:
\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(\text{aus }6)),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(\text{aus }8)),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(\text{aus }7)\text{ und }8)),
\end{align*}
\[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{(Formel (18.)),}
\]
\begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{Formel (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S\ 13. C)).
\end{align*}
Die Formeln sind so weit geführt, \NFolio{2}{89}bis die Produkte polarisierbar werden; d. h. daß durch Faltung nur \emph{ein} neues Produkt entsteht dadurch, daß
\begin{center}
\begin{tabular}{rl}
a)&die Faltung des Produktes in sich reduzibel wird,\\
b)&die übrigen durch Faltung entstehenden Produkte reduzibel werden
\end{tabular}
\end{center}
oder auf Kontravarianten führen (vgl. \S\ 3. 2), a) und b)).

Formeln 1) bis 5) geben die Reduktion aller Faltungen von $s$ mit Produkten, die aus $a_\nu\cdot\theta_\nu$ durch Faltung entstehen,

Formeln 6) bis 10) die Reduktion derjenigen Produkte, die aus $a_\nu\cdot\theta_\nu^2$ durch Faltung entstehen.

Nach \S\ 24 A) zerfallen, unter Berücksichtigung von Formeln 6) bis 10), die Faltungen von $s$ mit Produkten, die aus $a_\nu^2\cdot\theta_\nu$ entstehen.

Es wird:
\begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*}
Die Reduzenten:
\[
 ((j\eta x)^2,s,u)^3
 \ [\hbox{aus }(\vartheta\eta\widehat{su})^2(Hsu).\ \S\ 23.\ C\ 3)],
\]
\[
(H_j(j\eta x),s,u)^2\ [\S\ 24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S\ 24,\ C],
\]
\[
(a_\sigma su)^2\ [\S\ 24,\ E]
\]
geben zusammen mit den Formeln 11) bis 14) die Reduktion aller aus
$a_\nu\cdot\theta_{\nu_1}^3$, $a_\nu^2\cdot\theta_{\nu_1}^2$, $a_\nu^2\cdot\theta_{\nu_1}^3$ entstehenden Produkte.

Unsere bisherigen Rechnungen lassen sich zusammenfassen in der
\emph{Schlußfolgerung}:

Das relativ vollständige System $\modu{(\R,t)}$ besteht aus folgenden 331 Formen und Teilsystemen, die wir anschließend auch tabellarisch geordnet wiedergeben:
\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{Form}\\
\text{System I}&6\ \text{Formen}\\
\text{System II}&5\ \text{Formen}\\
\text{System III}&117\ \text{Formen}
\end{array}
\right\}
\quad
\begin{gathered}
\text{Relativ vollständiges System mod }(s,\varrho,t)\\
[\text{\Go{\Here-table-1}{s. Tabelle I}}].
\end{gathered}
\]
\[
\left.
\begin{array}{lr}
s&1\ \text{Form}\\
\text{System }s_I&35\ \text{Formen}\\
\text{System }s_{II}&9\ \text{Formen}\\
\text{System }s_{III}&125\ \text{Formen}\\
\text{System }s_{IV}&32\ \text{Formen}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{s. Tabelle II}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries TABELLE I (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries TABELLE I (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}

\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries TABELLE II (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries TABELLE II (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries TABELLE II (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\PaperStart{3}{1910}{Zur Invariantentheorie der Formen von n Variabeln}\NFolio{3}{101}

\setcounter{footnote}{0}

\begin{center}
{\Large\bfseries 3. Zur Invariantentheorie der Formen von $n$ Variabeln.\srcfn{1)}{Vortrag, gehalten auf der Salzburger Naturforscherversammlung 1909.}}\par
\vspace{1.2em}
Von \textsc{Emmy Noether} in Erlangen.\par
\medskip
Jahresbericht d. DMV 19 (1910), S. 101--104
\end{center}

\vspace{1em}
In der projektiven Invariantentheorie der Formen von $n$ Variabeln ist das Hauptproblem gelöst, die Endlichkeit des Formensystems bewiesen. Eine Reihe weiterer Fragen aber sind nicht behandelt, nämlich solche, die sich auf Methoden zur Erforschung des Formenzusammenhangs beziehen. Die Resultate, die ich in bezug auf solche Fragen erhalten habe, möchte ich kurz mitteilen, der Deutlichkeit halber aber die Fragestellungen erst im ternären Gebiet, wo sie bekannt sind, skizzieren.

\leavevmode\NFolio{3}{102}Ich denke zuerst an die beiden Fundamentalsätze der \protect\Example{97}symbolischen Methode, den Satz, daß sich alle invarianten Bildungen symbolisch darstellen lassen, und den zweiten, daß man alle zwischen Invarianten bestehenden Relationen erhält durch sukzessive Anwendung einer kleinen Anzahl von symbolischen Identitäten; daß also die symbolische Methode alle Relationen gibt, ohne aus dem Gebiet des Invarianten herauszutreten.\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. \S\ 6. (Leipzig, Teubner 1889.)} Darauf aufbauend kommen dann die Prozesse zur Erzeugung der Formen, der symbolische Faltungsprozeß und die unsymbolischen Differentiationsprozesse, die Theorie der Reihenentwicklungen u. ä. Hierzu gehörig möchte ich noch einen in meiner Dissertation\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. \S\ 1. (Crelle's Journal Bd. 134. 1908.)} bewiesenen Satz nennen, daß alle Faltungen erzeugt werden können durch sukzessive Anwendung der zwei möglichen \glqq{}kogredienten\grqq{} Faltungen; darunter verstehe ich bei einem symbolischen Produkt $s_x t_x u_\sigma u_\tau$ die beiden Faltungen $(stu)$ und $(\sigma\tau x)$. Auf diesen Satz läßt sich die Theorie der Reduzenten und der Reduktion der Formensysteme aufbauen, analog wie im binären Gebiet, wie ich in meiner Dissertation gezeigt habe.

Wenn wir nun zum $n$-ären Gebiet übergehen, so gilt schon der erste Satz der symbolischen Methode nur in bedingtem Maße. Bekanntlich treten schon bei den quaternären Formen außer den Punkt- und Ebenenkoordinaten $x$ und $u$ Linienkoordinaten $p_{ik}$ auf, die Unterdeterminanten aus zwei Reihen von Punktkoordinaten. Analog haben wir im $n$-ären Gebiet Variablenreihen $p_\varrho$, deren einzelne Elemente die Unterdeterminanten aus $\varrho$ Reihen $x$ sind, und Symbolreihen $S^\varrho$, deren Elemente sich verhalten wie Unterdeterminanten aus $\varrho$ Reihen $s$, die den $u$ kogredient sind. Die symbolische Darstellung durch Determinanten gilt nun bekanntlich nur, wenn die Symbolreihen $S^\varrho$ in die Reihen $s$ aufgelöst und diese in verschiedene Determinanten verteilt werden; eine reale Bedeutung haben dann nur solche Aggregate von Determinanten, die von den $S^\varrho$ abhängen. Welche Determinantenaggregate das leisten, läßt sich aber nicht übersehen; und es gehen dadurch alle übrigen der im ternären Gebiete genannten Sätze verloren.

Ich möchte nun ein einfaches Prinzip angeben, um eine \emph{in den Reihen $S^\varrho$ explizite symbolische Darstellung} zu gewinnen und damit auch die übrigen Sätze wieder zu erhalten. Es ist dies eine Anwendung des bekannten Satzes über die korrespondierenden Matrizen: \glqq{}Einer jeden Variablenreihe $p_\varrho$ läßt sich ein-eindeutig eine andere $q_{n-\varrho}$ zuordnen, deren einzelne Elemente Unterdeterminanten aus $n-\varrho$ Reihen $u$ sind, die mit den $\varrho$ Reihen $x$ durch Gleichungen $(u\mid x)=0$ verbunden \NFolio{3}{103}sind.\grqq{} Entsprechend ist jeder Symbolreihe $S^\varrho$ eine andere $S_{n-\varrho}$ zugeordnet, die sich verhält wie aus $n-\varrho$ den $x$ kogredienten Reihen zusammengesetzt.
Der Satz läßt noch eine zweite, für Anwendungen geeignete Fassung zu: \glqq{}Einem jeden Matrizenprodukt $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$,\srcfn{1)}{D. h. der Summe über die Produkte entsprechender Determinanten, gebildet aus der Matrix der $\varrho$ Reihen $v$ und derjenigen der $\varrho$ Reihen $y$.} wo die Reihen der zweiten Matrix denjenigen der ersten \protect\Example{59}kontragredient sind, ist eine Determinante zugeordnet; und umgekehrt läßt sich jede Determinante in ein Matrizenprodukt von vorgegebener Reihenanzahl $\varrho$ verwandeln.\grqq{} Damit erscheinen aber Determinante und Matrizenprodukt als vollständig äquivalent, und der erste Satz der symbolischen Methode nimmt die Form an: \glqq{}Alle invarianten Bildungen lassen sich durch Matrizenprodukte symbolisch darstellen.\grqq{} Aus zwei Symbolreihen $S^\sigma$, $T^\tau$ läßt sich nun mit Hilfe von Variablenreihen sehr leicht ein diese Symbolreihen \emph{explizit} enthaltendes Matrizenprodukt bilden, das also eine invariante Bildung der Form $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ darstellt, nämlich das folgende:
\srcnumdisplay[3.2em]{(1)}{%
  \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
  \qquad (\lambda=1,2\ldots\tau\ \text{oder}\ n-\sigma).
}

\noindent Wichtiger ist die Umkehrung: \emph{daß sich alle invarianten Bildungen explizit durch Matrizenprodukte darstellen lassen}, daß also der obige Prozeß die Erweiterung des binären und ternären Faltungsprozesses bedeutet. Zum Beweise dieser Umkehrung ist es nötig, den zweiten Satz der symbolischen Methode auf das $n$-äre Gebiet zu übertragen, nämlich die Gesamtheit der unabhängigen unzerlegbaren Identitäten aufzustellen, bei denen alle Reihen $S^\varrho$, $p_\varrho$ als unzerlegbar betrachtet werden. Diese Identitäten ergeben sich aus den bekannten, nur Reihen $x$ und $u$ enthaltenden,\srcfn{2)}{E. Pascal in Memorie d. R. Acc. d. Lincei. (4) 5 (1888), p. 375.} durch Ersetzen des Produktsatzes für Determinanten durch ein System von Produktsätzen für Matrizen, und Zusammenziehen verschiedener Matrizenprodukte zu einem einzigen durch eben diese Produktsätze. Man gelangt so zu zwei dualistischen Formeln, von denen nur eine angeführt sei:
\srcnumdisplay[3.2em]{(2)}{%
\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
}

Die einzige Spezialisierung, die in diesen Formeln enthalten ist, daß eine Reihe $x$ eintritt, läßt sich nicht umgehen; bei ganz allgemeinen Symbol- und Variablenreihen gelangen wir zu einer \glqq{}Zerlegungsidentität,\grqq{} einer Identität, bei der eine Reihe $p_\varrho$ in die einzelnen Reihen $x$ zerlegt wird. Den einfachsten Spezialfall der Zerlegungsidentität benutzte schon Clebsch in seiner \glqq{}Fundamentalaufgabe der Invariantentheorie\grqq{} \NFolio{3}{104}zur Ableitung der Elementarkovarianten bei den Reihenentwicklungen. Mit Hilfe dieser Identitäten, die den Übergang von den nicht expliziten Determinantenausdrücken zum Matrizenprodukt vermitteln, läßt sich nun in der Tat nachweisen, daß mit der Matrizendarstellung die gewünschte explizite symbolische Darstellung gewonnen ist.

Für den Faltungsprozeß aber gilt ein ganz analoger Satz wie im ternären Gebiet, auf den sich auch analog die Reduktionssätze aufbauen lassen. Bezeichnet man in (1) die Zahl $\lambda$ als Defekt der Faltung, und Faltungen, für die $\sigma=\tau$, als kogredient, \emph{so lassen sich alle Faltungen erzeugen durch sukzessive Anwendung der kogredienten Faltungen vom Defekt 1}. Der Beweis dieses Satzes beruht wesentlich darauf, daß man die allgemeinsten Formen durch \glqq{}Normalformen\grqq{} ersetzen kann, d. h. durch Formen, die bei Anwendung aller invarianten Differentialoperationen identisch verschwinden. Im quaternären Gebiet hat diese letztere Tatsache Herr Mertens\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. Bd. 98. 1889.} bewiesen; unsere Kenntnis der allgemeinsten Differentialoperationen --- die bekanntlich aus den Faltungsprozessen durch Ersetzen der Symbolreihen durch Differentialsymbole hervorgehen --- gestattet uns, unter Anwendung der Zerlegungsidentität den Mertensschen Beweis fast wörtlich auf das $n$-äre Gebiet zu übertragen.

\PaperStart{4}{1911}{Zur Invariantentheorie der Formen von n Variabeln}\NFolio{4}{118}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Zur Invariantentheorie\\
der Formen von $n$ Variabeln\footnote{Vgl. eine kurze Mitteilung an die Salzburger Naturforscherversammlung. Jahresbericht d. deutsch. Math.-Vereinigung. Bd.\ 19, S.\ 101.}}\par
\vspace{0.5em}
Von Frl.\ \emph{Emmy Noether} in Erlangen.\par
\medskip
\rule{0.22\linewidth}{0.4pt}\par
\vspace{0.7em}
Journal f.\ d.\ reine u.\ angew.\ Math.\ 139 (1911), S.\ 118--154
\end{center}

\begin{center}
\textbf{Einleitung.}
\end{center}
In der projektiven Invariantentheorie der Formen von $n$ Variabeln sind die an das Hauptproblem -- den Endlichkeitsnachweis des Formensystems -- sich anschließenden Fragen kaum behandelt, wenn man über das binäre und ternäre Gebiet hinausgeht. Es sind dies die Fragen nach der gegenseitigen Abhängigkeit der Formen und nach den Methoden zur Beherrschung dieses Formenzusammenhangs. Diese Methoden beruhen wesentlich -- wie dies im binären und ternären Gebiet vollständig nachgewiesen ist -- auf zwei von Herrn Study als ``Fundamentalsätze der symbolischen Methode'' bezeichneten Sätzen, nämlich dem Satz von der symbolischen Darstellbarkeit der Formen und dem Satz von den symbolischen Identitäten.\footnote{E. Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. \S\ 6. -- Über das Auftreten dieser Fundamentalsätze auch in der Invariantentheorie spezieller Transformationsgruppen vgl. Study, \emph{Das Apollonische Problem} (Math. Ann. Bd. 49 [1897]) und \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, Bd.~\href{https://doi.org/10.1090/S0002-9947-1909-1500824-2}{10} [Druck~1] [1909]).} Der letztere Satz sagt aus, daß man alle zwischen ganzen invarianten Bildungen bestehenden Relationen erhält durch sukzessive Anwendung einer kleinen Anzahl von symbolischen Identitäten; daß also die symbolische Methode, und nur diese, die Kenntnis des Formenzusammenhangs gibt, ohne aus dem Gebiet des Invarianten herauszutreten.

Auf den Grund der Schwierigkeit beim Übergang zu $n$ Variabeln \NFolio{4}{119}hat schon Herr Gordan in seinem Erlanger Programm\footnote{P. Gordan, über das Formensystem binärer Formen. S. 46. (Leipzig, Teubner, 1875).} hingewiesen; er liegt darin, daß der erste Satz der symbolischen Methode in seiner allgemeinen Fassung nicht mehr gilt. Es treten im $n$-nären Gebiet bekanntlich Variabelnreihen höherer Stufe $p_\rho$\footnote{Für die Bezeichnung vgl. \S\ 1.} auf und analog Symbolreihen höherer Stufe $S^\rho$; und zwar gelangt man zu diesen Reihen sowohl, wenn man, wie ursprünglich Clebsch\footnote{A. Clebsch, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, Bd. XVII, 1872).}, ausgeht von Formen mit beliebig vielen Reihen $p_\rho$, als auch wenn man ausgeht von Formen, die nur beliebig viele kogrediente Reihen $x$ enthalten, nach dem Vorgang von F. Deruyts und A. Capelli.\footnote{Vgl. A. Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), \S\ 22--24, und die dort angeführte Literatur.} Eine symbolische Darstellung, die die Reihen $p_\rho$, $S^\rho$ explizit\footnote{Genauere Definition der ``expliziten Darstellung'' in \S\ 2.} enthielte, existiert nun nicht; es ist nötig, die $p_\rho$, $S^\rho$ in die einzelnen Reihen $x$ und die dazu kontragredienten $s$ aufzulösen und diese in verschiedene Determinanten zu verteilen. Nun läßt sich allerdings mittels Differentialbedingungen (vgl. Formel (19.)) verifizieren, daß ein gegebenes Determinantenaggregat die Eigenschaft besitzt, nur von den Reihen $p_\rho$, $S^\rho$ abzuhängen; ein Überblick aber über die Gesamtheit der invarianten Bildungen und über die Prozesse zu ihrer Erzeugung läßt sich auf diese Art nicht gewinnen.\footnote{Auch eine von Herrn Study herrührende rechnerisch sehr wertvolle Weiterbildung der Symbolik (mitgeteilt von F. Engel, Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, S. 126, und für das quaternäre Gebiet von E. Study, \emph{Geometrie der Dynamen}, S. 135) ist keine explizite Darstellung in unserm Sinne. Sie dürfte z. B. schwerlich zu den unsymbolischen Differentiationsprozessen zur Erzeugung der Formen führen.}

Wir zeigen nun in \S\S\ 2 und 6, wie man unter Anwendung des ``Satzes von den korrespondierenden Matrizen''\footnote{Abgesehen von Graßmanns Ausdehnungslehre von 1862, Nr. 112 zuerst bei A. Brill, über zwei Berührungsprobleme, \S\ 2 (Math. Ann. Bd. 4. 1871).} den ersten Fundamentalsatz in seiner Allgemeinheit wieder erhält, indem man die Darstellung durch Determinanten ersetzt durch eine Darstellung durch ``Matrizenprodukte''. In \S\ 2 wird gezeigt, daß ein jedes die Reihen $S^\rho,p_\rho$ \NFolio{4}{120}explizit enthaltende Matrizenprodukt eine invariante Bildung der Grundform ist; die in \S\ 6 gegebene Umkehrung, daß sich jede invariante Bildung explizit durch Matrizenprodukte darstellen läßt, gelingt erst durch Übertragung des zweiten Fundamentalsatzes (\S\S\ 3--5).

Dieser Satz ist bekannt für Formen, die nur Variabelnreihen $x$ enthalten.\footnote{E. Pascal, Giorn. di mat. 26 (1888), S. 33, 102; Rendic. d. Accad. d. Linc. (4) 4 (1888), S. 119; ib. Mem. (4) 5 (1888), S. 375.} Das allgemeine Problem, die Gesamtheit der unzerlegbaren Identitäten aufzustellen, bei denen alle Reihen $S^\rho,p_\rho$ als unzerlegbar betrachtet werden, ist von Herrn Study formuliert;\footnote{``Methoden \dots'', S. 204, Anmerkung 17).} er sieht zugleich in der Anzahl der auftretenden Identitäten ein Maß für die Schwierigkeit der Methoden im $n$-nären Gebiet. Indem es nun gelingt, die Gesamtheit der Identitäten in eine einzige Formel (36.) zusammenzufassen, ist diese Schwierigkeit wenigstens auf ein Mindestmaß herabgedrückt. Bei der Anwendung werden allerdings häufig gewisse ausgezeichnete Spezialfälle von (36.) auftreten, wie (20.), (21.), die dadurch charakterisiert sind, daß sie die explizite Darstellung zulassen, ohne Substitution neuer Reihen; oder Formel (31.), die als ``Zerlegungsidentität'' bezeichnet wird, da eine Reihe $p_\rho$ scheinbar in die Reihen $y$ zerlegt auftritt.

Auf den beiden Fundamentalsätzen läßt sich nun leicht die weitere Theorie aufbauen. Der erste Satz gibt direkt die Prozesse zur Erzeugung der Formen, den \protect\Example{96}symbolischen Faltungsprozeß und die unsymbolischen Differentiationsprozesse,\footnote{In der Arbeit ``Invariante Gebilde von Nullsystemen'' (Sitzungsber. d. Ak. d. Wiss. Wien, Bd. 97, Abt. IIa, 1888) ist Herr Mertens auf anderem, nicht direkt verallgemeinerungsfähigem Wege zum quaternären Faltungsprozeß gelangt. Die dort auftretende alternierende Invariante von 6 Reihen $S^2$ unterscheidet sich von der bei uns bei einmaliger Anwendung der Substitution (11.) entstehenden durch ein Aggregat gerader Invarianten. Für einen Spezialfall findet sich der quaternäre Faltungsprozeß auch bei Herrn P. Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. Bd. 56. 1903).} während die Zerlegungsidentität unter diesen Prozessen alle äquivalenten ausschaltet (\S\ 6). Die Kenntnis der Differentiationsprozesse ergibt weiter die Übertragung des Begriffes der ``Normalform'' auf das $n$-näre \NFolio{4}{121}Gebiet, und mittels eines im quaternären Gebiet von Herrn Mertens\footnote{F. Mertens, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. Bd. 98. Abt. IIa. 1889.)} angegebenen Beweisverfahrens den Satz, daß sich ein System von invarianten Bildungen ersetzen läßt durch ein äquivalentes System von Normalformen (\S\ 7). Unter dieser letzteren Voraussetzung habe ich in meiner Dissertation\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (Dieses Journal, Bd. 134. 1908.)} gezeigt, daß sich der ternäre Faltungsprozeß erzeugen läßt durch sukzessive Anwendung von zwei Grundfaltungen. Auf Grund dieses Satzes und der Theorie der Reihenentwicklung habe ich dann unter Einführung des Begriffes der ``Formenreihe'' die hauptsächlichsten Reduktionssätze für Formensysteme entwickelt. Ganz analog läßt sich im $n$-nären Gebiet der Faltungsprozeß aus $n-1$ Grundfaltungen erzeugen (\S\ 8) und lassen sich die Reduktionssätze aufstellen (\S\ 9).

\paragraph{Nachbemerkung.} Gelegentlich der Salzburger Mitteilung wurde ich durch Herrn Prof. E. Müller, Wien, darauf aufmerksam gemacht, daß das dieser Arbeit zugrundeliegende Rechnen mit Matrizenprodukten im Prinzip identisch ist mit dem Kalkül von Graßmanns Ausdehnungslehre.\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Ersten Bandes zweiter Teil: Die Ausdehnungslehre von 1862. In Gemeinschaft mit H. Graßmann d. Jüngeren herausgegeben v. Fr. Engel (Leipzig, Teubner 1896).} In der Tat läßt sich Graßmanns ``kombinatorisches Produkt'' $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ auffassen als eine durch diese Reihen gegebene Matrix (vgl. \S\ 2), und zwar das ``progressive Produkt'' als die Matrix der Reihen selbst, das ``regressive'' als die Matrix der zugeordneten Reihen $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$, während die dem ``gemischten Produkt'' entsprechende Matrix entsteht, indem man mehrere Reihen $S$ durch die Substitution (9.) zu neuen Reihen $P,Q$ zusammenfaßt. Unsere ``zugeordnete Reihe'' entspricht dabei Graßmanns ``Ergänzung'', unser ``Matrizenprodukt'' einem ``gemischten Produkt von der Stufenzahl 0''.

Nach dieser Zuordnung wird die in der Ausdehnungslehre 1862, Nr. 113, gegebene Entwicklung identisch mit einer zu unserer Formel (32.) dualistischen Formel. Im Spezialfall $\rho=1$ geht (32.) in (17.), die dualistische Formel in (16.) über. Aus diesen Spezialfällen der Graßmannschen \NFolio{4}{122}Entwicklung hat neuerdings Herr Müller\footnote{E. Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; Bd. 118. Abt. IIa. Juli 1909), Satz 16 und 18.} die oben erwähnten Identitäten (20.), (21.) abgeleitet.

Unsere Ableitung gibt im Unterschied von der Graßmann-Müllerschen zugleich den Nachweis der Vollständigkeit der Identitäten, was für die hier in Betracht kommenden Fragen als das Wesentlichste erscheint, und sie geht von (20.), (21.) weiter zu den allgemeinsten unzerlegbaren Identitäten (36.), die bis jetzt noch nicht bemerkt zu sein scheinen.

\section*{\S\ 1. Bezeichnungen und Definitionen. Zusammenfassung bekannter Resultate.}
Wir bezeichnen, wie üblich, als Variabelnreihe $x$ die Reihe der Elemente $x_1,x_2,\ldots,x_n$ und analog als Variabelnreihe $p_\rho$ ($\rho=1,2,\ldots,n-1$) die Reihe der $\binom n\rho$ Elemente $p_{i_1i_2\ldots i_\rho}$, wobei $p_{i_1i_2\ldots i_\rho}$ die aus der Matrix der $\rho$ Reihen $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$ gebildeten $\binom n\rho$ Determinanten
\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n)
\]
bedeuten. Nach dem Satze über die korrespondierenden Matrizen\footnote{Vgl. etwa: Gordan-Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, Bd. I, S. 99.} ist einer jeden Reihe $p_\rho$ eine zweite $q_{n-\rho}$ ein-eindeutig zugeordnet durch die für jedes Element der Reihe geltende Beziehung:
\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1}
\end{equation}
worin die $i$ und $j$ unter sich gut geordnet sind und zusammen eine volle Permutation der Zahlen 1 bis $n$ ergeben. Die Reihe $q_{n-\rho}$ besteht aus den $\binom n\rho$ Determinanten $(n-\rho)$-ten Grades $q_{j_1j_2\ldots j_{n-\rho}}$, die gebildet sind aus der Matrix von $n-\rho$ den $x$ kontragredienten Reihen $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$. Diese Reihen erfüllen die $\rho\cdot(n-\rho)$ Bedingungsgleichungen:
\begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2}
\end{equation}
Wir wollen sie (mit Clebsch\footnote{a. a. O. \S\ 5.}) so normiert annehmen, \NFolio{4}{123}daß der in (1.) sonst eingehende Proportionalitätsfaktor gleich Eins gesetzt ist.

Die allgemeinsten Formen lassen sich nach Clebsch\footnote{a. a. O. \S\ 12.} (und ebenso nach den späteren Untersuchungen von F. Deruyts und A. Capelli, vgl. Einleitung) zurückführen auf solche, die von jeder der $n-1$ Reihen $p_\rho$ höchstens eine enthalten, die sich also symbolisch folgendermaßen darstellen lassen:
\begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3}
\end{equation}
wobei wir in Analogie mit (2.) gesetzt haben:
\[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\]
Die Symbolreihen $S^\rho$ lassen sich infolge der zwischen den Elementen einer Reihe $p_\rho$ bestehenden nichtlinearen identischen Beziehungen so normieren, daß sie ebendenselben Identitäten genügen, daß sie sich also verhalten wie die Determinanten einer $\rho$-reihigen Matrix, deren Reihen $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ zu den $x$ kontragredient sind.\footnote{Clebsch, a. a. O. \S\ 4.} Es läßt sich also einer jeden Reihe $S^\rho$ eine andere $S_{n-\rho}$ ein-eindeutig zuordnen durch die Beziehung:
\begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4}
\end{equation}
wo wieder die $i$ und $j$ unter sich gut geordnet sind und zusammen die Zahlen 1 bis $n$ gerade erschöpfen. Die Elemente $S_{i_1i_2\ldots i_{n-\rho}}$ der Reihe $S_{n-\rho}$ verhalten sich wie die aus $(n-\rho)$ -- den $x$ kogredienten -- Reihen $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ gebildeten Determinanten, und die Reihen $s$ und $\sigma$ sind durch die $\rho\cdot(n-\rho)$ Bedingungen verknüpft:
\begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho)
\tag{5}
\end{equation}
Infolge der Beziehungen (1.) und (4.) ist ein jeder Faktor von (3.) der äquivalenten vierfachen symbolischen Darstellung fähig:
\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6}
\end{equation}
\footnotetext{Vgl. Clebsch, a. a. O. \S\ 5.}
wobei, wie stets im folgenden, $(S^\rho q_{n-\rho})$ und $(S_{n-\rho}p_\rho)$ abkürzend für die Determinanten $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ und $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$ gesetzt sind; durch Laplacesche Entwicklung erweisen sich diese als nur abhängig von den Reihen $S^\rho,q_{n-\rho}$ \NFolio{4}{124}bzw. $S_{n-\rho},p_\rho$, was die obige Schreibweise andeuten soll. Die Ausdrücke $(S^\rho\mid p_\rho)$ und $(q_{n-\rho}\mid S_{n-\rho})$ bedeuten nach den obigen Ausführungen die Produkte der Matrizen der Reihen $s$ und $x$, bzw. der Reihen $u$ und $\sigma$, wobei unter Matrizenprodukt die Summe über die Produkte entsprechender Determinanten, also der Wert der Determinante der Produktmatrix, verstanden ist.

Die einer Symbol- (bzw. Variabeln-) reihe zukommende charakteristische Zahl $\rho\cdot(n-\rho)$ bezeichnen wir nach Clebsch als Gewicht der Reihe,\footnote{a. a. O. \S\ 11.} die Zahl $\rho$, die die Anzahl der Reihen $s$ angibt, als oberen Gewichtsindex, die Zahl $n-\rho$, die die Anzahl der Reihen $\sigma$ angibt, als unteren Gewichtsindex. Aus den Beziehungen (4.) folgt, daß eine Symbolreihe in ein und derselben Relation einmal mit oberem, einmal mit unterem Gewichtsindex auftreten kann; dasselbe gilt für das Auftreten der zusammengehörigen Reihen $p_\rho$ und $q_{n-\rho}$. Es sei noch bemerkt, daß wir allgemein bezeichnen: Variabelnreihen höherer Stufe, deren zugehörige Matrix aus Reihen $x$ besteht, durch $p$, solche, deren Matrix aus Reihen $u$ besteht, durch $q$; die den $x$ kogredienten Symbolreihen durch kleine griechische Buchstaben: $\sigma,\tau,\alpha,\beta$; die den $u$ kogredienten Symbolreihen durch kleine lateinische Buchstaben: $s,t,a,b$; alle übrigen Symbolreihen durch große lateinische Buchstaben mit Gewichtsindex: $S^\sigma$, $T^\tau$, $A^\rho$ bzw. $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$. Entsprechend oberem oder unterem Gewichtsindex schreiben wir auch die einzelnen Elemente einer Reihe mit oberen oder unteren Indizes, wie z. B. in (4.).

\section*{\S\ 2. Darstellung durch Matrizenprodukte.}
Wir verstehen im folgenden stets unter ``Matrizenprodukt'' die Summe über die Produkte entsprechender Determinanten zweier Matrizen von gleicher Reihenzahl, wo die Reihen der zweiten Matrix denjenigen der ersten kontragredient sind. Dabei können die Reihen jeder Matrix: 1. einzeln gegeben sein, 2. wie in (6.) zu einer Reihe $S^\rho$ zusammengefaßt, 3. zu verschiedenen Reihen $S^{\rho_1},S^{\rho_2}\ldots$ vereinigt sein. Bezeichnet soll das Matrizenprodukt durch das in (6.) angewandte Symbol $(\ \mid\ )$ werden. Die Darstellung (6.) \NFolio{4}{125}ist eine spezielle Anwendung einer zweiten Fassung des Satzes über die korrespondierenden Matrizen: ``Einem jeden $\rho$-reihigen Matrizenprodukt $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ ist eine Determinante zugeordnet; und umgekehrt läßt sich jeder Determinante ein Matrizenprodukt von vorgegebener Reihenanzahl $\rho$ ($\rho=1,2,\ldots,n-1$) zuordnen''.\footnote{Für $\rho>n$ verschwindet bekanntlich das Matrizenprodukt; für $\rho=n$ geht es in das Produkt zweier Determinanten über.} In der Tat hat man nur die Reihen $y$ zu einer Reihe $p_\rho$ zusammenzufassen (bzw. die Reihen $v$ zu einer Reihe $q_\rho$) und die durch (1.) gegebenen Substitutionen auszuführen, um bei gegebenem Matrizenprodukt zur Determinante zu gelangen und umgekehrt. Der Wert der Determinante ist dabei allerdings nicht durch ihre einzelnen Elemente gegeben, sondern ergibt sich erst durch Laplacesche Entwicklung. Da sich also Determinante und Matrizenprodukt als äquivalent erweisen, drückt sich der Satz von der symbolischen Darstellbarkeit der Formen (erster Fundamentalsatz) auch so aus:

\emph{Satz I:} ``Alle invarianten Bildungen lassen sich symbolisch durch Matrizenprodukte darstellen, und umgekehrt sind alle Matrizenprodukte invariante Bildungen''.\footnote{Invariante Bildungen vorgegebener Grundformen sind natürlich nur solche Aggregate von Matrizenprodukten, die von den Symbolreihen $S^\rho\ldots$ abhängen.}

Die Darstellung durch Matrizenprodukte erlaubt, die durch die Determinantendarstellung bedingte wesentliche Schwierigkeit der nicht expliziten Darstellung zu überwinden.\footnote{Vgl. die Einleitung.} Wir verstehen dabei unter ``expliziter Darstellung'' eine solche, in die nur die Reihen $S^\sigma,T^\tau,\ldots$ selbst eingehen, oder eindeutig aus diesen ableitbare Reihen $R^\rho$, in der aber die einzelnen Teilreihen $s,t,\ldots$ nicht mehr auftreten. Wir werden in \S\ 6 für alle invarianten Bildungen, die nur von den Symbolreihen $S^\sigma,T^\tau,\ldots$ abhängen, eine in diesen Symbolreihen explizite Darstellung erhalten, und damit die Übertragung der erzeugenden Prozesse, Faltungsprozeß und Differentiationsprozesse, auf das $n$-näre Gebiet. Die Möglichkeit der expliziten Darstellung erhellt daraus, daß nur die einfachsten Matrizenprodukte gerade den bei der Determinantendarstellung auftretenden Determinanten zugeordnet werden können, daß also alle übrigen Matrizenprodukte Zusammenfassungen verschiedener Determinanten zu einem einzigen Ausdruck sind. Denn löst man die Symbol- und Variabelnreihen in die einzelnen Reihen $s,u,x$ auf, so muß nach dem ersten Fundamentalsatz in seiner gewöhnlichen \NFolio{4}{126}Form notwendig ein Aggregat von Determinanten entstehen. Der Beweis dafür, daß umgekehrt alle Determinantenaggregate, die invariante Bildungen vorgegebener Grundformen darstellen, sich zu expliziten Matrizenprodukten zusammenfassen lassen, ergibt sich unter Benutzung des zweiten Fundamentalsatzes (\S\ 6).

Um nun aus zwei Symbolreihen $S^\sigma,T^\tau$ unter Zuhilfenahme von Variabelnreihen eine alle Reihen explizit enthaltende invariante Bildung der Grundform $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ zu erhalten (Faltungsprozeß), haben wir nur ein Matrizenprodukt dritter Art nach der am Anfang des Paragraphen gegebenen Definition zu bilden:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7}
\end{equation}
\footnotetext{Die Zahl $\lambda$ läuft stets bis zu der kleineren der beiden zuletzt angegebenen Zahlen.}
Entwickelt gibt (7.):
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8}
\end{equation}
\endgroup
d. h. einen nur von den Reihen $S,T,q,p$ abhängigen Ausdruck. Es ist dabei $\eps=\pm1$\footnote{Diese Bezeichnung soll durchweg beibehalten werden.} und die Summe so zu verstehen, daß die Indizes einer jeden Reihe $S\ldots$ unter sich gut geordnet sind, und für jede Kombination $i_1i_2\ldots i_{n-\lambda}$ die $k$ sowohl wie die $l$ einzeln alle dann noch möglichen Permutationen der Zahlen $i$ durchlaufen. Die in (7.) eingehende Zahl $\lambda$ bezeichnen wir als Defekt der Faltung im Falle $\sigma\geqq\tau$; der Grund dieser letzteren Einschränkung ergibt sich in \S\ 6.

Die Determinanten der beiden in (7.) eingehenden Matrizen lassen sich als Elemente neuer Reihen $Q^{n-\lambda},P_{n-\lambda}$ betrachten, deren zugeordnete $Q_\lambda,P^\lambda$ seien. Diese Reihen $Q,P$ lassen sich nach (8.) durch die ursprünglichen $S$ \NFolio{4}{127}und $q$, bzw. $T$ und $p$ ausdrücken. Wir deuten dies an durch die Gleichungen:
\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{oder auch}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{oder auch}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9}
\end{equation}
Unter Berücksichtigung von (4.) gilt dann, analog (6.), für das Matrizenprodukt (7.) die äquivalente vierfache symbolische Darstellung:
\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10}
\end{equation}
Eine weitere Substitution neuer Reihen läßt sich an (7.) vornehmen, indem man setzt:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11}
\end{equation}
Auch hier zeigt (8.), daß die Produkte der Elemente der Reihen $R$ sich eindeutig durch die Reihen $S$ und $T$ ausdrücken lassen. Die Substitutionen (9.) und (11.) werden insbesondere dann anzuwenden sein, wenn mit (7.) eine weitere Faltung mit anderen Reihen vorgenommen wird.

Die Matrizendarstellung setzt uns instand, die quadratischen Relationen zwischen den Elementen einer Reihe $p_\rho$ (aus denen bekanntlich alle übrigen folgen), also nach \S\ 1 die in den Koeffizienten der Grundform linearen Beziehungen, denen die Reihen $S^\rho$ genügen, invariant aufzustellen. Es sind die Identitäten:
\begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12}
\end{equation}
\footnotetext{Vgl. einen Nachtrag von Study in Graßmanns Werken, ersten Bandes zweiter Teil, S. 510 (Bedingung, daß eine Größe $S^\rho$ einfach ist).}
wo die $p$ und $q$ als willkürliche Größen zu betrachten sind. Wir werden in \S\ 5 sehen, daß die Identitäten mit ungerader Defektzahl $\lambda$ eine Folge derjenigen von höherem Defekt sind. Die Beziehungen (12.) sind eine direkte Folge der Relationen (5.); denn man hat:
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\]
und die Anwendung des Produktsatzes gibt infolge von (5.) eine verschwindende $(n-\lambda)$-reihige Determinante. Die Identitäten (12.) sagen aus, daß es zur Aufsuchung aller Typen von Faltungen genügt, das Produkt von in jeder Variabelnreihe linearen Formen zu falten; oder auch, nach \S\ 6, daß die normierte Form $(S^\rho\mid p_\rho)^m$ keine in den Koeffizienten lineare invariante Bildung besitzt.

Die \NFolio{4}{128}Bedingungen (12.) sind auch hinreichend zur Charakterisierung der Reihen $p_\rho$. Da nämlich die Eigenschaft, daß die einzelnen Elemente von $p_\rho$ Determinanten einer Matrix sind, eine invariante ist, muß sie sich auch invariant ausdrücken lassen; die Bedingungen (12.) stellen aber nach Satz VI die größtmögliche invariante Einschränkung für die $p_\rho$ dar, nämlich die, daß die aus der Reihe $p_\rho$ als Koeffizienten gebildete Linearform überhaupt keine invarianten Bildungen besitzt.

\section*{\S\ 3. Die symbolischen Identitäten\footnote{Für Formulierung und Literatur der Aufgabe vgl. die Einleitung.}.}
Wir haben nun den zweiten Fundamentalsatz der symbolischen Methode zu übertragen, nämlich die Gesamtheit der irreduziblen unzerlegbaren Identitäten aufzustellen, bei denen alle Reihen $S^\rho,p_\rho$ als unzerlegbar angesehen werden. Wir setzen dabei noch folgendes fest: Entsprechend der Bedeutung von Symbol- und Variabelnreihen sollen solche Identitäten als zusammengesetzt betrachtet werden, die entstehen, wenn man die Variabelnreihe $p_\rho$ zu $p_{\rho-1}y$ spezialisiert und auf die entstehenden Ausdrücke eine der Identitäten des Systems anwendet; während andrerseits Identitäten, die $k$ Symbolreihen enthalten, als unzerlegbar gelten sollen, auch wenn sie durch den obigen Prozeß aus Identitäten mit weniger Symbolreihen hervorgehen. Die Reihen $S^\rho,p_\rho$ brauchen nicht notwendig explizit in die Identitäten einzugehen; zu ihrer Auffassung als unzerlegbare Größen genügt der Nachweis, daß die auftretenden Matrizenprodukte nur von diesen Reihen abhängen. Wir werden aber zeigen, daß in diesem Falle, teilweise unter Anwendung der Substitution (11.), sich stets eine explizite Darstellung erzielen läßt. Die allgemeinen Identitäten erhalten wir mittels des Prinzipes der Matrizendarstellung aus den von Herrn Pascal gegebenen speziellen, die nur Reihen $x$ und $u$ enthalten und eine direkte Übertragung der von Herrn Study für das ternäre Gebiet gegebenen darstellen:
\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15}
\end{align}
Zwei \NFolio{4}{129}weitere Identitäten gehen aus (13.) und (15.) durch die Substitutionen $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$, bzw. $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$ hervor, sind also nach unserer Auffassung nicht als wesentlich verschieden zu betrachten. (14.) stellt den Produktsatz für Determinanten dar; wir wollen zeigen, wie man (13.) und (14.) (und dualistisch (15.) und (14.)) ersetzen kann durch das System der in geeigneter Weise gebildeten Produktsätze für Matrizen. Der Produktsatz, einmal für $\rho$-reihige, einmal für $(\rho-1)$-reihige Matrizen gebildet, lautet:
\[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\]
\[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1});\end{aligned}
\]
und daraus folgt das System von Produktsätzen, wo $\rho=2,3,\ldots n$:
\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16}
\end{equation}
\footnotetext{Die Identitäten (16.) lassen sich auch auffassen als die aus dem Gebiet von $\rho$ Variabeln übernommenen Identitäten (13.).}
Für $\rho=n$ geht (16.) in (13.) über; spezialisieren wir weiter: $p_{n-1}=y^{(2)}p_{n-2}$, $p_{n-2}=y^{(3)}p_{n-3}$ usf., und wenden die Identitäten (16.) auf die Ausdrücke $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$, $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$ usf. an, so gelangen wir von (13.) zu (14.). Die Identität (14.) ist also nach unserer Definition aus den Identitäten (16.) zusammengesetzt; oder das System (16.) ist den Identitäten (13.) und (14.) äquivalent. Das System (16.) erfüllt eine der für die allgemeinen Identitäten geforderten Bedingungen; es enthält die Reihe $p_{\rho-1}$ als unzerlegbare Größe und zugleich in expliziter Form. Es ist das einzige System, das diese und nur diese Forderung erfüllt. Denn wir können aus den Reihen $a,x,p$ keine weiteren Determinanten oder Matrizenprodukte bilden; zwischen diesen können aber keine von (16.) unabhängigen Relationen bestehen, da sonst durch Elimination von $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$ eine Relation zwischen $\rho$ ($\rho\leqq n$) Ausdrücken $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1})$ entstände, nach (13.) aber mindestens $n+1$ solcher Ausdrücke in eine Relation eingehen müssen. Aus analogen Betrachtungen ergibt sich das (15.) und (14.) äquivalente System:
\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17}
\end{equation}
Um \NFolio{4}{130}von (16.) zu Identitäten zwischen beliebigen Reihen $A^{\rho_1},B^{\rho_2},\ldots,x,p$ zu gelangen, bedenken wir, daß diese Identitäten mit (16.) identisch werden müssen, sobald wir auflösen: $A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$, $B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$ usf., und daß sie sich auch nur durch die durch (16.) bestimmten Operationen zu Schlußausdrücken zusammenfassen lassen, sobald die einzelnen Ausdrücke vom Typus der in (16.) eingehenden sind. Wir erhalten so, wenn wir noch
\begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\leqq n
\tag{18}
\end{equation}
setzen:
\begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*}
Jede einzelne Summe (aber nicht schon ein Teil der Summe) enthält nun in der Tat die Reihen $A^{\rho_1},B^{\rho_2}\ldots$ als unzerlegbare Größe; denn sie erfüllt die dazu notwendigen und hinreichenden Bedingungen:\footnote{Capelli, a. a. O. \S\ 23, gibt hinreichende Bedingungen: $\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$. Daraus folgen am einfachsten die notwendigen und hinreichenden Bedingungen durch Anwendung des Poissonschen Klammerprozesses nach Wellstein, Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) \S\ 3.}
\begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19}
\end{equation}
Wir zeigen, daß sie alle Reihen auch explizit enthält. Denn setzen wir $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$, so kommt nach (16.) und (10.):
\begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*}
Berechnen \NFolio{4}{131}wir analog die übrigen Summen und setzen nachträglich, da die Reihen durch die Gewichtsindizes schon als verschieden charakterisiert sind, $B^{\rho_2}=A^{\rho_2}$, $C^{\rho_3}=A^{\rho_3},\ldots$, so erhalten wir die gewünschten Identitäten:
\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20}
\end{equation}
und aus (17.) die dualistischen:
\begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21}
\end{equation}
\emph{Satz II.} Mit (20.) und (21.) ist die Gesamtheit der unzerlegbaren Identitäten zwischen den Reihen $A^{\rho_i},x,p$, bzw. $A_{\sigma_i},u,q$ erschöpft, und zugleich die Gesamtheit derjenigen unzerlegbaren Identitäten, die explizite Darstellung ohne Vornahme der Substitution (11.) zulassen.

Der erste Teil des Satzes ergibt sich aus den Betrachtungen zur Ableitung von (20.) und (21.); der zweite Teil aus der Unmöglichkeit einer Identität zwischen zwei Symbolreihen:
\[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\]
wo $\rho\leqq\tau\leqq\sigma$ und keine der Reihen vom Gewicht $1\cdot(n-1)$ ist. (Andere Annahmen über $\rho,\tau,\sigma$ lassen sich durch Vertauschen der Reihenbezeichnungen auf diese zurückführen.) Diese Unmöglichkeit folgt z. B. durch Entwicklung (8.) bei der Spezialisierung $q_\rho=lM^{\rho-1}$, $q_{n-\tau}=lN^{n-\tau-1}$, wenn man $l_1=1$; $M^{2,3,\ldots\rho}=1$; $A^{\rho+1,\ldots\rho+\sigma}=1$, alle anderen Elemente der Reihen $l,M,A$ gleich Null setzt, während $N$ und $B$ beliebig sind. Da nun Identitäten zwischen beliebigen Reihen durch Auflösen einer Reihe $p_\tau$ in $y^{(1)}y^{(2)}\cdots y^{(\tau)}$ in solche übergehen, die aus (20.) zusammengesetzt sind, ist der zweite Teil der Behauptung fertig bewiesen, sobald sich (20.) aus Identitäten mit nur zwei Symbolreihen erzeugen läßt. Man erhält in der Tat aus
\begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{wo }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a}
\end{equation}
durch die Spezialisierung $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$, d. h. durch
\[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{wo } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\]
eine Identität (20.) in drei Symbolreihen; und durch weitere Spezialisierungen von $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ usf. die allgemeinen Identitäten (20.). Die Nichtexistenz \NFolio{4}{132}der expliziten Darstellung einer Identität zwischen zwei Symbolreihen und zwei beliebigen Variabelnreihen läßt somit auf die Nichtexistenz bei beliebig viel Symbolreihen schließen, wenn unter den Variabelnreihen keine Reihe $x$ oder $u$ enthalten ist.

\section*{\S\ 4. Die Zerlegungsidentit\"aten.}
Wir betrachten nun den allgemeinsten Fall der Identit\"aten zwischen beliebigen Symbol- und Variabelnreihen, in deren Schlu\ss ausdr\"ucken ohne Vornahme der Substitution (11.) eine Reihe $p_\tau$ in ihre einzelnen Reihen $y^{(1)}\cdots y^{(\tau)}$ zerlegt auftritt, und bezeichnen diese Identit\"aten als ,,Zerlegungsidentit\"aten.`` Im Anschlu\ss\ an die Bemerkung am Schlu\ss\ des vorigen Paragraphen bestimmen wir sie vorerst f\"ur den Fall nur zweier Symbolreihen, entwickeln also den Ausdruck $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$. Wir setzen dabei:
\begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22}
\end{equation}
Inbezug auf die Zahlen $\rho,\sigma,\tau$ sind vier F\"alle zu unterscheiden:
\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma,
\end{array}
\]
von denen wir den ersten herausgreifen wollen, um danach die \"ubrigen kurz zu charakterisieren. Nach (20.), (10.) und (9.) kommt, wenn wir die Reihe $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ in $y^{(1)}$ und $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ zerlegen:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23}
\end{equation}
Das letzte Glied in (23.) hat nun genau die Form des urspr\"unglichen Ausdrucks -- es ist nur $\sigma$ durch $\sigma-1$, $\tau$ durch $\tau-1$ ersetzt -- l\"a\ss t also wieder die Gleichung (23.) zu. Wir k\"onnen also, da $\tau\leqq\sigma$, die Operation (23.) $\tau$-mal anwenden und gelangen unter Ber\"ucksichtigung von (10.) zu der Relation:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24}
\end{equation}
Ein jedes Glied unter dem Summenzeichen ist nun wieder vom Typus des urspr\"unglichen Ausdrucks; es ist $\rho$ durch $\rho-1$, $\sigma$ durch $\sigma-i_1+1$, $\tau$ durch $\tau-i_1$ \NFolio{4}{133}ersetzt, die Bedingung 1) also noch st\"arker erf\"ullt. Wir k\"onnen deshalb, da $\tau\leqq\rho$, die Operation (24.) $\tau$-mal anwenden und erhalten die gew\"unschte Zerlegungsidentit\"at:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25}
\end{equation}
F\"ur den Modul $\eps$ ergibt sich aus (24.):
\begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26}
\end{equation}
wo $i_0=0$ zu setzen ist. Das Summenzeichen in (25.) ist so zu verstehen, da\ss\ jeder Kombination $i_1i_2\ldots i_{\alpha-1}$, wo $i_1<i_2\cdots<i_{\alpha-1}$, alle Werte $i_\alpha$, f\"ur die $i_{\alpha-1}<i_\alpha\leqq\tau$, zugef\"ugt werden. Die einzelnen Summen in (25.) gen\"ugen, wie man sich unter Ber\"ucksichtigung von (26.) leicht \"uberzeugt, den (19.) analogen Differentialgleichungen:
\begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1)
\tag{27}
\end{equation}
h\"angen also nur von der Reihe $p_\tau$ ab. Die Zerlegungsidentit\"at ist also eine unzerlegbare Identit\"at zwischen den Reihen $A,B,q,p$; auf die explizite Darstellung kommen wir im n\"achsten Paragraphen zur\"uck.

Im Fall 2) l\"a\ss t sich die Operation (23.) ebenfalls $\tau$-mal anwenden, die Operation (24.) aber bricht nach dem $\rho$-ten Male ab. Es ist also im Schlu\ss ausdruck von (25.) das erste Summenzeichen zu ersetzen durch $\sum_{\alpha=0}^{\rho}$. Im Fall 3) und 4) l\"a\ss t sich die Operation (23.) nur $\sigma$-mal ausf\"uhren; an Stelle von (24.) tritt dann die Relation:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28}
\end{equation}
die $(\tau-\sigma)$-malige Wiederholung von (28.), wobei das Summenzeichen in $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$ \"ubergeht -- wie die $(\sigma-i_1+1)$-malige \NFolio{4}{134}Anwendung von (23.) auf die Glieder unter dem Summenzeichen in (28.) zeigt --, gibt alle Glieder der dem Index $\alpha=\tau-\sigma$ entsprechenden Einzelsumme von (25.) mit entsprechendem Vorzeichen. Dann aber geht Fall 3) und 4) in Fall 1) und 2) \"uber, denn die $\sigma,\tau$ entsprechenden Zahlen werden: $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$, $\tau'=\tau-i_{\tau-\sigma}=\sigma'$; und bei Fortsetzung des Verfahrens wird $\tau'<\sigma'$. Es ist also im Schlu\ss ausdruck von (25.) das erste Summenzeichen zu ersetzen durch $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$.

Analog ergibt sich aus (21.) die dualistische Zerlegungsidentit\"at, bei der eine Reihe $q_\rho$ in die einzelnen Reihen $v^{(1)},\ldots,v^{(\rho)}$ zerlegt wird. Setzen wir
\begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29}
\end{equation}
so kommt:
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30}
\end{equation}
wo der Summationsindex $\beta$ vom gr\"o\ss eren der unteren Werte bis zum kleineren der oberen l\"auft. Alle Glieder einer Einzelsumme in (25.) und (30.) sind Polaren einer einzigen Form, entstanden durch die Polarprozesse
\[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\]
Um dies zum Ausdruck zu bringen, bezeichnen wir mit $\Pi$ ein Aggregat solcher Polaroperationen, multipliziert mit Konstanten, und erhalten dann an Stelle von (25.) und (30.) die Relation:
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31}
\end{equation}

\section*{\S\ 5. Die Zerlegungsidentit\"aten in expliziter Form.}
Spezialisieren wir in (25.) im Falle 4) $\tau$ zu $\sigma+\rho$, so kommt:
\begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32}
\end{equation}
wo $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$, $\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$ wird. Dies ist eine allgemeinere Form des Produktsatzes f\"ur Matrizen als (16.) und (17.) und ergibt sich durch Laplacesche Entwicklung der Determinante der Produktenmatrix:
\[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\]
Der allgemeinere Produktsatz ist also aus den Identit\"aten (20.), bzw. (21.) zusammengesetzt, und das Herausgreifen der speziellen Form (16.), (17.) ist dadurch erkl\"art.

Die \NFolio{4}{135}Relation (32.) gibt nun das Mittel zur expliziten Darstellung der Zerlegungsidentit\"aten. Wir betrachten dazu die in (31.) auftretenden Formen als Grundformen; d. h. wir f\"uhren die Substitution (11.) aus, die an der expliziten Darstellung in den Reihen $A,B$ nichts \"andert, da nach (8.) die neu eingef\"uhrten Reihen $R$ sich durch die Reihen $A,B$ selbst und nicht durch deren Teilreihen $a^{(1)}a^{(2)}\ldots$, $b^{(1)}b^{(2)}\ldots$ ausdr\"ucken lassen. Sei also
\begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33}
\end{equation}
so kommt f\"ur die dem Index $\alpha$ entsprechende Einzelsumme von (25.):
\begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34}
\end{equation}
Damit ist nun in der Tat ein expliziter Schlu\ss ausdruck gegeben, und die symmetrische Form, in der $q_\rho$ und $p_\tau$ eingehen, zeigt, da\ss\ (30.) zum gleichen Schlu\ss ausdruck f\"uhrt, der also unabh\"angig ist von der urspr\"unglichen Zerlegung. Ein Unterschied zwischen (25.) und (30.) besteht nur, solange die Reihen $y$ und $v$ selbst\"andige Bedeutung haben, die Zerlegungsidentit\"at also nach unserer Definition in eine zerlegbare Identit\"at \"ubergeht. Um zu Identit\"aten mit mehr Symbolreihen zu gelangen, hat man nach \S\ 3 (Schlu\ss) nur eine Reihe $q_\rho$ in $q_{\rho_1}C^{\sigma_1}$, bzw. $p_\tau$ in $p_{\tau_1}C_{\tau-\tau_1}$ aufzul\"osen. Die dann entstehenden Ausdr\"ucke:
\begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35}
\end{equation}
sind nun genau vom Typus der bei zwei Symbolreihen auftretenden, lassen also bei einer (33.) entsprechenden Substitution wieder explizite Darstellung zu, so da\ss\ sich durch Wiederholung explizite Darstellung bei beliebig vielen Reihen ergibt. Bemerkt mag noch werden, da\ss\ je die erste und letzte Summe in (25.) bzw. (30.) die explizite Darstellung ohne Anwendung von (33.) allein durch die Formel (32.) ergibt, oder sich \"uberhaupt auf ein einziges, alle Reihen explizit enthaltendes Glied beschr\"ankt. Die durch Aufl\"osung von $q_\rho$ in $q_{\rho_1}C^{\sigma_1}$ usf. aus (32.) entstehende Relation kann als der Produktsatz in seiner allgemeinsten Form aufgefa\ss t werden.

Zusammenfassend werden wir zeigen:

\emph{Satz III:} Mit den Identit\"aten
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36}
\end{equation}
wo die Reihen $R$ durch (33.) bestimmt sind, und mit den durch Aufl\"osung von $q_\rho,p_\tau$ in $q_{\rho_1}C^{\sigma_1}$ usf. daraus entstehenden ist die Gesamtheit der unzerlegbaren Identit\"aten ersch\"opft.

In der Tat sind die entstehenden Identit\"aten die allgemeinsten ihrer Art, da die einzelnen Reihen in bezug auf Gewicht und Anzahl keiner Beschr\"ankung \NFolio{4}{136}mehr unterliegen, wie dies noch bei (20.), (21.) der Fall war. Es existieren aber auch keine weiteren Identit\"aten zwischen diesen Reihen; denn bei Aufl\"osung einer Reihe $p_\tau$ in $y^{(1)}\cdots y^{(\tau)}$ sind die allgemeinsten Identit\"aten aus (20.), also nach \S\ 3 (Schlu\ss) aus (20a.) zusammengesetzt; und zwar ist die im Anschlu\ss\ an (16.) diskutierte Zusammensetzung genau die in \S\ 4 durchgef\"uhrte. Den \"Ubergang zu beliebig vielen Reihen liefert aber, wie die Diskussion von (20a.) zeigt, die Anwendung immer derselben Operation auf die durch Aufl\"osung von $q_\rho$ in $q_{\rho_1}C^{\sigma_1}$ usf. entstehenden Ausdr\"ucke. Es folgt daraus auch, da\ss\ der direkte \"Ubergang von (20.) an Stelle von (20a.) nichts Neues liefert; dies l\"a\ss t sich rechnerisch leicht best\"atigen, indem man einmal eine Reihe $q_\rho$ in (25.) spezialisiert, das andere Mal nach der Methode von \S\ 4 den \"Ubergang von (20.) macht; es entstehen beide Male die gleichen Summen, die durch Anwendung des allgemeinen Produktsatzes (siehe oben) in die aus (36.) sich ergebenden Identit\"aten \"ubergehen. Die Identit\"aten (20.), (21.) entsprechen den Spezialf\"allen $\tau=1$, $\rho=1$; es treten dann nur je zwei Einzelsummen auf, also einer obigen Bemerkung entsprechend explizite Darstellung ohne die Substitution (33.), was mit dem fr\"uheren \"ubereinstimmt.

Zum Schlu\ss\ seien noch zwei Spezialf\"alle der Zerlegungsidentit\"at kurz erw\"ahnt. Setzen wir in (31.): $\tau=\sigma$, $\rho=n-\sigma$ und bezeichnen die Reihe $p_\tau$ als $p'_\sigma\sim q'_{n-\sigma}$, so kommt:
\begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37}
\end{equation}
Das ist die Clebschsche Formel\footnote{Clebsch, a. a. O., S. 25--32. Clebsch weist nach, da\ss\ die einzelnen Glieder der rechten Seiten nur von den Reihen $A,B$ abh\"angen; die explizite Darstellung w\"urde sich durch Anwendung von (32.) auf seine Ausdr\"ucke $\Phi_h$ ergeben.} zur Entwicklung einer Form mit zwei kogredienten Reihen $p_\sigma,p'_\sigma$ nach Elementarkovarianten. Die zu einer Form $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ geh\"orenden Elementarkovarianten sind dann die folgenden:
\begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho}.
 \qquad (\rho=0,1,\ldots m,n)
\tag{38}
\end{equation}
Sie \NFolio{4}{137}gehen, wie wir kurz sagen wollen, aus der Grundform durch ,,kogrediente Faltung vom Defekt $\alpha$`` (vgl. \S\ 2) hervor. ---

Setzen wir zweitens: $\tau=\sigma-\lambda$, $\rho=n-\sigma-\lambda$; $B^\sigma=A^\sigma$, so kommt:
\begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}.
\end{aligned}
\tag{39}
\end{equation}
Es sind also, wie in \S\ 2 bemerkt, die die Symbolreihen charakterisierenden Bedingungen (12.) f\"ur ungeraden Defekt $\lambda$ eine Folge der Bedingungen von h\"oherem Defekt. F\"ur eine Linearform $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$ ergibt sich aus (39.), da\ss\ sich ihre irreduzibeln invarianten Bildungen, die in den Koeffizienten quadratisch sind, auf solche von geradem Defekt reduzieren; das stimmt mit der bekannten Tatsache \"uberein, da\ss\ eine Linearform im bin\"aren und tern\"aren Gebiet keine invarianten Bildungen besitzt.

Bemerkt sei, da\ss\ die allgemeinen Identit\"aten urspr\"unglich abgeleitet sind unter der Annahme, da\ss\ die einzelnen Reihen den Bedingungen (12.) gen\"ugen. Da indes diese einzelnen Reihen nur linear in die Identit\"aten eingehen, so gelten letztere auch f\"ur die allgemeineren, den Bedingungen (12.) nicht gen\"ugenden Reihen.

\section*{\S\ 6. Explizite Darstellung der invarianten Bildungen.\\Faltungs- und Differentiationsprozesse.}
Die Resultate der vorigen Paragraphen erlauben uns, den in \S\ 2 ausgesprochenen Satz von der symbolischen Darstellbarkeit (1. Fundamentalsatz) durch Zuf\"ugung der expliziten Darstellbarkeit zum Abschlu\ss\ zu bringen, indem wir zeigen:

\emph{Satz IV:} ,,Alle invarianten Bildungen beliebiger Grundformen lassen sich explizit durch Matrizenprodukte darstellen; d. h. in die Schlu\ss{}ausdr\"ucke gehen au\ss er Variabelnreihen $p_\rho$ nur die Reihen $S^\sigma,\ldots T^\tau$ der urspr\"unglichen Formen oder die durch Substitution (9.) oder (11.) aus ihnen abgeleiteten Reihen $P,Q,R$ ein.``

Zum Beweise nehmen wir an, eine invariante Bildung m\"oge au\ss er von Variabelnreihen von den Reihen $S^\sigma,\ldots T^\tau$ abh\"angen; und zwar seien diese Reihen gen\"ugend weit in einzelne Reihen: $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$ aufgel\"ost, um eine Darstellung durch Determinanten zu erm\"oglichen. Die Reihen seien in einer an sich willk\"urlichen, aber bestimmt festgelegten Reihenfolge $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}geordnet. Wir greifen nun ein solches Aggregat von Determinanten heraus, das von der ersten Gesamtreihe $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$, nicht nur von einzelnen der Teilreihen, abh\"angt. Diese Abh\"angigkeit ist aber nach \S\ 3--\S\ 5 eine Folge der allgemeinen Identit\"aten. L\"osen wir nun eine Variabelnreihe $p_\rho$ in die Reihen $y,v$, oder eine der sp\"ateren Reihen $T$ in die einzelnen Reihen $t$, bzw. $\tau$ auf, so sind die allgemeinsten Identit\"aten aus (20.), (21.) zusammengesetzt. Diese letzteren Identit\"aten f\"uhren aber immer zu einem die Reihe $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ explizit enthaltenden Ausdruck, der linken Seite von (20.), (21.); man \"uberzeugt sich n\"amlich durch (19.), da\ss\ erst die vollst\"andige rechts stehende Summe -- nicht aber ein Teil derselben, der einem Gliede von (20a.) entspricht -- die Eigenschaft besitzt, nur von $S^\sigma$ abzuh\"angen. Bei Fortsetzung des Verfahrens bleiben alle einmal explizit eingehenden Reihen auch explizit erhalten; die Anwendung der Identit\"aten kann nur m\"oglicherweise ein Zusammenfassen mehrerer Reihen zu einer einzigen, d. h. die Substitution (9.), verlangen. Ist schlie\ss lich nur noch eine einzige Reihe $T^\tau$ auf die explizite Form zu bringen, so sind zwei F\"alle m\"oglich. Es kann noch eine freie, d. h. nicht durch Substitution (9.) mit andern Reihen verbundene, Variabelnreihe auftreten; durch deren Zerlegung in Teilreihen $y$ oder $v$ l\"a\ss t sich das Verfahren zum Abschlu\ss\ bringen; es entstehen, wie in (31.), Polaren einer oder mehrerer, alle Reihen explizit enthaltenden Formen. Tritt keine freie Variabelnreihe mehr auf, so erkennen wir nach der Art, wie sie entstanden sind, in der Gesamtheit der Ausdr\"ucke, die die einzelnen Reihen $t$ oder $\tau$ enthalten, aber von der Reihe $T^\tau$ abh\"angen, die Glieder einer Zerlegungsidentit\"at; diese aber lassen nach \S\ 5 unter Anwendung der Substitution (11.) stets die explizite Darstellung in allen Reihen zu. \emph{Damit ist der obige Satz allgemein bewiesen.} Bemerkt mag noch werden, da\ss\ dann, wenn nur zwei Symbolreihen auftreten, die Substitution (11.) nie eintritt; es k\"onnen n\"amlich -- wegen $\sigma,n-\sigma,\tau,n-\tau<n$ -- nur dann keine Variabelnreihen eingehen, wenn die beiden Symbolreihen in einer einzigen Determinante vereinigt, also explizit auftreten; sobald aber Variabelnreihen eingehen, zeigen (34.) und (33.), da\ss\ die Substitution (11.) \"uberfl\"ussig wird.

Aus dem eben Gesagten folgt, da\ss\ es zur Erzeugung aller invarianten Bildungen gen\"ugt, die Symbolreihen unter Zuf\"ugung von Variabelnreihen zu allen m\"oglichen Matrizenprodukten zu vereinigen. Das allgemeinste Matrizenprodukt ist nun von der Form:
\begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40}
\end{equation}
wo \NFolio{4}{139}die $P$ und $Q$ Reihen der urspr\"unglichen Formen sein k\"onnen, oder durch eine Reihenfolge von Substitutionen (9.) oder (11.) aus den urspr\"unglichen Reihen hervorgegangen, oder endlich Variabelnreihen. Die Ausdr\"ucke (40.) aber lassen sich erzeugen durch sukzessive Vereinigung je zweier Symbolreihen zu einem Matrizenprodukt, unter Zuhilfenahme von Variabelnreihen; denn man erh\"alt aus
\[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\]
durch Vereinigung mit der Reihe $Q_{\nu_2}$ einen Ausdruck
\[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\]
also durch Fortsetzung des Verfahrens einen Ausdruck (40.). Sind dabei $P$ und $Q$ nicht die Reihen der urspr\"unglichen Formen, so zeigt (9.) und (11.) in Verbindung mit dem eben Gezeigten, da\ss\ sie gleichfalls durch eine Reihenfolge von Vereinigungen je zweier Symbolreihen entstanden sind. Es folgt daraus:

\emph{Satz V:} Der Proze\ss\ zur Erzeugung aller invarianten Bildungen, der Faltungsproze\ss, besteht in der sukzessiven Vereinigung je zweier Symbolreihen zu einem Matrizenprodukt, unter Zuhilfenahme von Variabelnreihen.

Aus zwei Symbolreihen $S^\sigma,T^\tau$, wo $\sigma\geqq\tau$, lassen sich nun die folgenden Matrizenprodukte bilden:
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43}
\end{align}
Aus (31.) ergeben sich aber f\"ur (42.) und (43.) die Werte:
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a}
\end{align}
Es lassen sich also die Formen (42.) linear ausdr\"ucken durch (41.) und Polaren von (41.), die Formen (43.) durch Polaren der Grundform und der Formen (41.). Ebenso ergibt sich aus (31.) die lineare Abh\"angigkeit der Formen (41.) von (42.) und Polaren von (42.). Danach sind aber nach der Clebschschen Definition\footnote{Clebsch, a. a. O. \S\ 7.} die Formen (42.) den Formen (41.) \"aquivalent, w\"ahrend (43.) auf die Grundform zur\"uckf\"uhrt. Der erzeugende Proze\ss\ ist also gleichberechtigt durch (41.) oder (42.) gegeben; wir wollen den in bezug auf die Zahl $\lambda$ einfacheren Proze\ss\ (41.) als Faltungsproze\ss\ definieren. Die Zahl $\lambda$, der Defekt der Faltung (vgl. \S\ 2) \NFolio{4}{140}gibt die Anzahl der zum Determinantenprodukt fehlenden Reihen an, und zwar in demjenigen Matrizenprodukt, das bei gegebener Faltung die Maximalzahl von Reihen enth\"alt. Da $\lambda$ nur bis zum kleineren der beiden Werte $\tau,n-\sigma$ l\"auft, wo $\sigma\geqq\tau$, so ist:
\begin{equation}
 \lambda\leqq\frac n2,\ n\text{ gerade};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ ungerade}.
\tag{44}
\end{equation}
Die Zur\"uckf\"uhrung von (42.) und (43.) auf (41.) gilt auch dann noch, wenn durch weitere Faltung die Reihen $p,q$ in Symbolreihen \"ubergegangen sind; denn nach (36.) kommt:
\[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\]
wo die Reihen $R$ nach (33.) aus $S$ und $T$ hervorgegangen sind. Man erh\"alt also diese nur Symbolreihen enthaltenden Formen durch Faltung von $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ bzw. $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$, -- je nachdem $\sigma-\tau\gtreqless 2\varkappa$ -- mit der Grundform und den Formen (41.).

Aus dem symbolischen Faltungsproze\ss\ gewinnt man in bekannter Weise die invarianten Differentiationsprozesse, wenn man nur die Symbolreihen $S^\sigma,T_{n-\tau}$ durch die Reihen von Differentiationssymbolen $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$ ersetzt, wobei bekanntlich jedem Produkte $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ die reale Bedeutung $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$ zukommt. Da die Reihen $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$ den Reihen $S^\sigma,T_{n-\tau}$ kogredient sind, gen\"ugen sie denselben Identit\"aten wie diese, also speziell auch den zwischen (42.) und (42a.), (43.) und (43a.) bestehenden. Zusammenfassend erhalten wir:

\emph{Satz VI:} Alle invarianten Bildungen beliebiger Grundformen entstehen aus diesen durch wiederholte Anwendung des symbolischen Faltungsprozesses (41.) oder auch der invarianten Differentiationsprozesse:
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma).
\tag{45}
\end{equation}
Es ist noch zu bemerken, da\ss\ bei jeder Faltung (41.) das Gesamtgewicht \NFolio{4}{141}der Form, d. h. die Summe der Gewichte der einzelnen Variabelnreihen (vgl. \S\ 1), abnimmt um die positive Zahl $2(\lambda^2+\lambda(\sigma-\tau))$. Daraus folgt, unabh\"angig vom allgemeinen Endlichkeitsbeweis, die Endlichkeit der Formenreihe, d. h. der Gesamtheit der in den Koeffizienten linearen invarianten Bildungen einer gegebenen Grundform.\footnote{Vgl. Clebsch, a. a. O. \S\ 11 u. 12. Endlichkeit des Systems von Elementarkovarianten.}

Bemerkt sei weiter, da\ss\ Satz VI auch noch gilt f\"ur Formen, die den Bedingungen (12.) nicht gen\"ugen. Es l\"a\ss t sich n\"amlich jeder Faktor von (3.): $\pair{S^\rho}{p_\rho}^{m_\rho}$ ersetzen durch ein Produkt von $m_\rho$ Linearfaktoren $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$, wodurch die invarianten Bildungen \"ubergehen in solche eines Systems von Linearformen, die erst nachtr\"aglich einander gleich gesetzt zu werden brauchen. F\"ur jede einzelne Linearform aber sind die Bedingungen (12.), die bei Einf\"uhrung von Differentialsymbolen nur Differentialquotienten 2. Ordnung enthalten, stets erf\"ullt.

\section*{\S\ 7. Entwicklung der allgemeinen Formen nach Normalformen.}
Wir werden im folgenden (\S\ 8) eine Haupteigenschaft des Faltungsprozesses (41.) ableiten, seine Zusammensetzbarkeit aus Grundfaltungen, bed\"urfen dazu aber der \"Ubertragung eines wichtigen, von Herrn Mertens\footnote{F. Mertens, \emph{\"Uber invariante Gebilde quatern\"arer Formen} (siehe Einleitung), zitiert als ,,Mertens``.} im quatern\"aren Gebiete gegebenen Satzes auf das $n$-n\"are Gebiet. Dieser Satz sagt aus, da\ss\ sich ein beliebiges endliches System von Formen ersetzen l\"a\ss t durch ein \"aquivalentes System von Normalformen. Unter ,,Normalform`` verstehen wir dabei -- in Verallgemeinerung der bin\"aren und tern\"aren Definition\footnote{Study, a. a. O. S. 54.} -- eine Form, deren s\"amtliche in den Koeffizienten lineare invariante Bildungen identisch verschwinden mit Ausnahme der Grundform selbst. Nach Satz VI (\S\ 6) gen\"ugt also eine Normalform $\varphi$ dem System von Differentialgleichungen:
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma)
\tag{46}
\end{equation}
wo die Reihen $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ als willk\"urliche Gr\"o\ss en zu betrachten sind. Diese Differentialgleichungen stimmen im quatern\"aren Gebiet -- unter Ber\"ucksichtigung von (39.) f\"ur $\sigma=\tau=2$ -- mit den von Herrn Mertens ohne Einf\"uhrung der willk\"urlichen Reihen $p,q$ gegebenen 10 Differentialgleichungen (a. a. O., Formel 28)) vollst\"andig \"uberein; \NFolio{4}{142}ihre Kenntnis, zusammen mit Satz VI, erlaubt uns, das dortige Beweisverfahren fast w\"ortlich auf $n$ Variable zu \"ubertragen. Hinzuzuf\"ugen ist einzig der mittels der Zerlegungsidentit\"at (30.) erbrachte Nachweis, da\ss\ die konstruierten Formen Normalformen sind; im quatern\"aren Gebiet ergibt sich dieser Nachweis noch ohne weitere Umformung. Es gen\"ugt deshalb auch eine kurze Darlegung des Beweises, und zwar der Einfachheit halber in dem f\"ur das folgende nur in Betracht kommenden Fall einer einzigen Grundform $f$ und ihrer Formenreihe (vgl. \S\ 6 Schlu\ss), da f\"ur invariante Bildungen beliebigen Grades in den Koeffizienten beliebig vieler Grundformen der Beweis derselbe bleibt.

Der Grundgedanke des Beweises ist, durch Einf\"uhrung der transformierten Koeffizienten eine Form mit $n-1$ Reihen $p_\rho$ zu ersetzen durch Formen mit $n$ den $x$ kogredienten Reihen $\xi$, den Reihen der Transformationsgr\"o\ss en. Aus diesen Formen leiten sich durch invariante Differentiationsprozesse direkt die gesuchten Normalformen ab. Die Entwicklung der allgemeinen Formen nach Normalformen wird vermittelt durch eine Reihenentwicklung f\"ur Formen mit $\rho$ ($\rho\leqq n$) kogredienten Reihen $\xi$; invariante Differentiationsprozesse f\"uhren zu den Formen in den urspr\"unglichen Reihen $p_\rho$ zur\"uck.

Es seien $\xi^{(1)},\ldots\xi^{(n)}$ die Reihen der Transformationsgr\"o\ss en, so da\ss\ man hat:
\begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47}
\end{equation}
Die transformierten Koeffizienten der Formen $f,\varphi,\ldots$ seien mit $(f),(\varphi),\ldots$ bezeichnet, und es sei
\[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\]
Es wird dann:
\begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48}
\end{equation}
wo $m_{11}+\cdots+m_{1n}=m_1$ usf. Aus jedem Koeffizienten $(f)$, f\"ur den
\begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49}
\end{equation}
ergibt sich durch den die Reihen $\xi$ genau ersch\"opfenden Differentiationsproze\ss:
\begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50}
\end{equation}
die Form
\begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51}
\end{equation}
Die Formen $\varphi$ sind die gesuchten Normalformen. Sie haben n\"amlich \NFolio{4}{143}die folgenden, die Normalformen definierenden Eigenschaften:

1. Sie sind in den Koeffizienten lineare invariante Bildungen der Grundform $f$. Dies folgt daraus, da\ss\ sie aus $f$ durch die invarianten Differentiationsprozesse $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ und (50.) hervorgehen. Sie lassen sich also (nach \S\ 6 Schlu\ss) linear ausdr\"ucken durch Polaren der endlichen Formenreihe von $f$. Man erh\"alt diese Polaren, indem man die in $\varphi$ eingehenden Variabeln $p_\rho$ auffa\ss t als Koeffizienten einer in Linearformen zerfallenden Form mit den Variabelnreihen $\mathfrak{p}_\sigma$:
\begin{equation}
 H=(q_{n-1}\mid\mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid\mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid\mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52}
\end{equation}
Die Simultaninvarianten der Formenreihen $f$ und $H$ ergeben alle in Betracht kommenden Polaren, da diese letzteren in den einzelnen Reihen $p_\rho$ von gleicher Dimension sein m\"ussen wie $\varphi$ selbst.

2. Sie gen\"ugen den Differentialgleichungen (46.). Wendet man n\"amlich auf $\varphi$ den Differentialproze\ss\ (45.) an, so kommt:
\[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau)
\]
Aus der Zerlegungsidentit\"at (30.) folgt, wenn man die aus den Reihen $s$ gebildeten Reihen $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$, $p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ mit den dortigen $q_\rho,p_\tau$ identifiziert:
\[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\]
Es wird dabei:
\[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\]
wo $i_1,\ldots i_\beta$ irgendwelche $\beta$, aus den Zahlen 1 bis $\sigma$ herausgegriffene, voneinander verschiedene Zahlen bedeuten. Da nun $\beta>\sigma-\tau$, so folgt, da\ss\ sich unter diesen Zahlen $i_1,\ldots i_\beta$ notwendig solche zwischen 1 bis $\tau$ befinden; damit verschwindet aber $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ identisch, folglich jedes einzelne Matrizenprodukt und damit auch $\varphi'$.

Zur \"Aquivalenz des Systems der Normalformen mit der Formenreihe $f$ bleibt jetzt nur noch zu zeigen, da\ss\ sich alle Formen der Formenreihe \NFolio{4}{144}nach Polaren der Normalformen in dem unter 1. festgelegten Sinne entwickeln lassen. Es sei $\Pi$ ein Aggregat von Polaroperationen
\srcnumdisplay[4.2em]{(53.)}{%
 \left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho)}
und $\Pi^\sigma$ ein Aggregat der speziellen Operationen (53.), f\"ur die $i=\sigma$ und $k<\sigma$. F\"ur eine Form $F$ der $\rho$ Reihen $\xi^{(1)},\ldots,\xi^{(\rho)}$, die in der Reihe $\xi^{(\rho)}$ vom Grade $k_\rho$ sei, gilt dann die Entwicklung\srcfn{*)}{F. Mertens, \emph{\"Uber eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., Bd. 91. 2. Abt. (1885). Formel 20).}:
\srcnumdisplay[4.2em]{(54.)}{%
 F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n)}
wo $F_\alpha$ in der letzten Reihe $\xi^{(\rho)}$ vom $\alpha$-ten Grade ist und aus $F$ durch die invarianten Differentialoperationen
\srcnumdisplay[4.2em]{(55.)}{%
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha}
und $\Pi^\rho$ hervorgeht. Ersetzt man bei der Erzeugung von $F_\alpha$ den Proze\ss\ (55.) durch
\srcnumdisplay[4.2em]{(56.)}{%
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,}
so entsteht eine Form $F_\alpha(p_\rho)$ mit nur $\rho-1$ Reihen $\xi^{(1)},\ldots,\xi^{(\rho-1)}$, auf die sich wieder (54.) anwenden l\"a\ss t. Die Fortsetzung des Verfahrens f\"uhrt zu Formen $G(p_\rho,p_{\rho-1},\ldots,p_1)$. Um aus diesen die Entwicklung von $F$ nach (54.) zu erhalten, hat man die einzelnen Reihen $p_\sigma$ durch $\xi^{(1)},\ldots,\xi^{(\sigma)}$ zu ersetzen und auf die entstehenden Formen den Polarproze\ss\ $\Pi$ (53.) anzuwenden; dies gibt (vgl. (48.)) eine Summe von transformierten Koeffizienten $(G)$. F\"ur $\rho=n$ bleibt beim ersten Schritt der Proze\ss\ (55.) erhalten. Bedeuten $c$ numerische Konstanten und wird noch abk\"urzend gesetzt
\srcnumdisplay[4.2em]{(57.)}{%
 (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,}
so kommt im Falle $\rho=n$:
\srcnumdisplay[4.2em]{(58.)}{%
 F=\sum c\Delta^\alpha(G),}
w\"ahrend f\"ur $\rho<n$ nur $\alpha=0$, also $\sum c(G)$ rechts eintritt.

Wenden wir (58.) auf einen transformierten Koeffizienten $(f)$ (48.) an, so wird, wegen der Vertauschbarkeit der Polarprozesse $\Pi^\sigma$ mit allen Operationen (56.), f\"ur die $\rho\geqq\sigma$, und da Polaren transformierter Koeffizienten wieder transformierte Koeffizienten ergeben:
\[
\begin{aligned}
 G={}&\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)\\
 ={}&\sum c\varphi
\end{aligned}
\]
und aus (58.) folgt:
\srcnumdisplay[4.2em]{(59.)}{%
 (f)=\sum c\Delta^\alpha(\varphi)\qquad\text{(Mertens, Formel 23)).}}
Um von (59.) zur Entwicklung von $f$ selbst \"uberzugehen, betrachten wir wieder die Variabeln $p_\rho$ als Koeffizienten einer Form $H$ (52.) mit den $f$ entsprechenden Gradzahlen $m_1,\ldots m_{n-1}$, \NFolio{4}{145}und es sei $m=m_1+\cdots+m_{n-1}$. Es wird dann, nach der Definition der Invarianten:
\[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\]
und die Anwendung des die Reihen $\xi$ genau ersch\"opfenden Prozesses $\nabla^m$ ergibt:
\srcnumdisplay[4.2em]{(60.)}{%
 f=\sum c\Phi,}
wo die Formen $\Phi$ aus $\varphi$ und $H$ durch invariante Differentiationsprozesse nach den Variabeln abgeleitet, also Simultaninvarianten der Formenreihen $\varphi$ und $H$ sind\srcfn{*)}{An Stelle des direkten Schlusses werden bei Mertens, \S\ 7 eine Reihe weiterer Differentialprozesse eingef\"uhrt, die wesentlich die Bildung der Formenreihe $H$ bezwecken, was unser Satz VI leistet.}. Nun beschr\"ankt sich aber, da $\varphi$ Normalform, die Formenreihe $\varphi$ auf die Form $\varphi$ selbst; die Formenreihe $H$ enth\"alt alle \"uberhaupt m\"oglichen invarianten Variabelnverbindungen; die Simultaninvarianten von $\varphi$ und $H$ sind also die Polaren von $\varphi$ in dem unter 1. angegebenen Sinne; d. h. (60.) stellt die Entwicklung von $f$ nach Polaren der Normalformen dar. Wir haben jetzt noch die gleiche Entwicklung f\"ur eine beliebige Form $\theta$ der Formenreihe $f$ nachzuweisen. Es seien $\Gamma$ die aus $(\theta)$ durch (50.) abgeleiteten Normalformen, so da\ss\ man hat:
\srcnumdisplay[4.2em]{(61.)}{%
 (\theta)=\sum c\Delta^\beta(\Gamma).}
Die Formen $\theta$ sind charakterisiert durch die f\"ur jeden transformierten Koeffizienten geltende Relation:
\[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{(Mertens, Formel 9)).}
\]
Da aber eine jede Form $F$ der $n$ Reihen $\xi$, die den Faktor $\Delta^\sigma$ enth\"alt, auch den zweiten $\nabla^\sigma\Pi F$ enth\"alt (Mertens, Formel 20)), so folgt:
\[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{also}\qquad \Gamma=\sum c\varphi,
\]
und daraus nach (61.) die (59.) entsprechende Relation:
\[
 (\theta)=\sum c\Delta^\beta(\varphi),
\]
die f\"ur $\theta$ \NFolio{4}{146}die Entwicklung (60.) nach Polaren der Normalformen $\varphi$ nach sich zieht. Zusammenfassend haben wir:

\emph{Satz VII. Eine jede Formenreihe $f$ l\"a\ss t sich ersetzen durch ein \"aquivalentes System von Normalformen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\emph{\S\ 8. Zur\"uckf\"uhrung des Faltungsprozesses auf Grundfaltungen.}
\end{center}\nopagebreak[4]
Im Anschlu\ss\ an Satz VII f\"uhren wir jetzt die am Anfang vom \S\ 7 erw\"ahnte Zur\"uckf\"uhrung des Faltungsprozesses auf Grundfaltungen durch. Wir bezeichnen dabei (vgl. \S\ 5) jede Faltung zweier kogredienter Reihen $S^\rho,T^\rho$ als ,,\emph{kogrediente Faltung}``, und speziell die kogrediente Faltung vom Defekt 1 zweier Reihen $S^\rho,T^\rho$ als ,,\emph{Grundfaltung vom Typus $\rho$}``. Dann beweisen wir, in Vervollst\"andigung von Satz VI, den

\emph{Satz VIII: Der allgemeine Faltungsproze\ss\ (41.) l\"a\ss t sich zusammensetzen aus den $(n-1)$ Grundfaltungen vom Typus $\rho$, wo $\rho=1,2,\ldots n-1$. Mit anderen Worten: Zur Erzeugung aller invarianten Bildungen gen\"ugt die sukzessive Anwendung der $n-1$ Grundfaltungen.}

Im bin\"aren Gebiet f\"allt der Faltungsproze\ss\ (41.) direkt mit der einzigen m\"oglichen Grundfaltung zusammen; im tern\"aren Gebiet habe ich Satz VIII in \S\ 1 meiner Dissertation (vgl. Einleitung) bewiesen. Es sind dort, wegen (44.), die allgemeinen kogredienten Faltungen noch identisch mit den Grundfaltungen, und es ist bemerkenswert, da\ss\ Satz VIII f\"ur $n$ Variable die Reduktion auf Grundfaltungen leistet, und nicht nur die viel schw\"achere auf kogrediente Faltungen. Der Beweis ist im Prinzip dem tern\"aren nachgebildet, indem die allgemeinsten Faltungen aus den Grundfaltungen konstruiert werden, unter Anwendung der symbolischen Identit\"aten. Wir werden erzeugen:
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item beliebige Faltungen vom Defekt 1 durch kogrediente vom Defekt 1, d. h. durch Grundfaltungen (Analogon zum tern\"aren Fall),
\item beliebige Faltungen vom Defekt $\lambda$ durch kogrediente vom Defekt $\lambda$ und durch beliebige Faltungen vom Defekt 1,
\item kogrediente Faltungen vom Defekt $\lambda$ durch kogrediente vom Defekt $\lambda-1$ und durch beliebige Faltungen vom Defekt 1.
\end{enumerate}
Dabei setzen \NFolio{4}{147}wir, was wesentlich ist, nach Satz VII die beiden zu faltenden Formen $S$ und $T$ als Normalformen voraus. Es gelten also, nach (46.), die Relationen:
\srcnumdisplay[4.2em]{\raisebox{-1.7ex}{(62.)}}{%
\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\geqq\sigma_2,\ \lambda=1,2,\ldots\sigma_2,n-\sigma_1)\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0.
&& (\tau_1\geqq\tau_2,\ \lambda=1,2,\ldots\tau_2,n-\tau_1)
\end{aligned}}
Es gen\"ugt weiter, nach \S\ 2 (Schlu\ss) die Formen $S$ und $T$ in allen Variabelnreihen linear anzunehmen; d. h. die konstruierten Formen geh\"oren der Formenreihe an:
\[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\]
\emph{1) Erzeugung von $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$, wo $\sigma>\tau$, aus Grundfaltungen vom Typus $\tau+\alpha$; $\alpha=0,1,\ldots\sigma-\tau$.} Aus der Grundfaltung vom Typus $\tau$
\[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\]
erhalten wir durch die Substitution
\[
 w\sim T_{n-\tau}p_{\tau-1}
\]
eine Form der Formenreihe $f$, mit drei Reihen vom oberen Gewichtsindex (vgl. \S\ 1) $\tau+1$:
\srcnumdisplay[4.2em]{(63.)}{%
 \pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.}
Eine Grundfaltung vom Typus $\tau+1$, angewandt auf (63.), ergibt:
\[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\]
aus (31.) ergibt sich daraus, durch die Substitution $q_{n-\tau-2}w=q'_{n-\tau-1}$, der Wert:
\[
 \eps(q_{n-\tau-2}wS^{\tau+1})\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\]
Der Ausdruck unter dem Summenzeichen verschwindet nach (62.) identisch; wir sind also zu einer Form gelangt:
\[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\]
die aus (63.) durch Verwandlung von $\tau$ in $\tau+1$ hervorgeht. Die $(\sigma-\tau)$-fache Wiederholung des Prozesses f\"uhrt also zu der gesuchten Faltung:
\[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\]
Wir deuten den durchgef\"uhrten Proze\ss\ kurz an durch die Formel:
\srcnumdisplay[4.2em]{(64.)}{%
 T^\tau S^\tau,\quad S^{\tau+1},\quad S^{\tau+2},\ldots S^\sigma;}
wir sehen, da\ss\ nur die Normalformeigenschaft von $S$, nicht aber die von $T$, benutzt wird. Ein zu (64.) dualistischer Proze\ss\ l\"a\ss t sich unter alleiniger Benutzung der Normalformeigenschaft von $T$ in umgekehrter Reihenfolge durchf\"uhren, n\"amlich der folgende:
\srcnumdisplay[4.2em]{(65.)}{%
 S^\sigma T^\sigma,\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots T^\tau}
nach \NFolio{4}{148}den Relationen:
\begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{wo }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*}
Es mag noch auf den Zusammenhang mit der in \S\ 6 (Schlu\ss) angegebenen Abnahme des Gesamtgewichtes hingewiesen werden, die f\"ur Faltungen vom Defekt 1 den Wert $2(1+(\sigma-\tau))$, f\"ur Grundfaltungen den Wert $2\cdot1$ hat. Wenn also die Zusammensetzbarkeit aus Grundfaltungen \"uberhaupt m\"oglich ist, so sind notwendig $\sigma-\tau+1$ solcher dazu erforderlich, wie oben durchgef\"uhrt.

\emph{2) Erzeugung allgemeiner Faltungen aus kogredienten und Grundfaltungen.} Die Gewichtsabnahme betr\"agt f\"ur eine allgemeine Faltung (41.): $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$, ergibt also die M\"oglichkeit einer Zerlegung in eine kogrediente Faltung vom Defekt $\lambda$ (Gewichtsabnahme $2\lambda^2$) und $\sigma-\tau$ Faltungen vom Defekt 1 und der Differenz der Gewichtsindizes $\lambda-1$ (Gewichtsabnahme $2\{1+(\lambda-1)\}$). Diese Zerlegung stimmt im Falle $\lambda=1$ mit der unter 1) angegebenen \"uberein; wir zeigen, da\ss\ sie sich in der Tat realisieren l\"a\ss t.

Aus der kogredienten Faltung vom Defekt $\lambda$
\[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\]
erhalten wir durch die Substitution: $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$ eine Form mit den beiden Reihen vom oberen Gewichtsindex $\tau+\lambda$ und $\tau+1$:
\srcnumdisplay[4.2em]{(66.)}{%
 \pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.}
Die Reihe mit dem niedrigeren Gewichtsindex $\tau+1$ geh\"ort einer Normalform an; (66.) l\"a\ss t also eine aus $\lambda$ Grundfaltungen zusammengesetzte Faltung vom Defekt 1 zu, in der Reihenfolge von (65.):
\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\]
Dies ergibt, unter Ber\"ucksichtigung von (31.) und (62.):
\[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\]
also eine Form, die aus (66.) durch Verwandlung von $\tau$ in $\tau+1$ hervorgeht, \NFolio{4}{149}analog wie dies unter 1) mit (63.) der Fall war. Die $(\sigma-\tau)$-fache Wiederholung des Prozesses f\"uhrt zu der gesuchten Faltung:
\[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\]
Bei dem ganzen Proze\ss\ war allein die Normalformeigenschaft von $S$ benutzt; die Betrachtung von $T$ als Normalform f\"uhrt auf den dualistischen Proze\ss, mit vollst\"andiger Umkehrung der Reihenfolge, nach den Formeln:
\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{wo }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*}
\emph{3) Erzeugung kogredienter Faltungen vom Defekt $\lambda$ aus kogredienten vom Defekt $\lambda-1$ und Grundfaltungen.} Die Gewichtsabnahme f\"ur kogrediente Faltungen vom Defekt $\lambda$ betr\"agt: $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$, l\"a\ss t also die M\"oglichkeit einer Zerlegung in eine kogrediente Faltung vom Defekt $\lambda-1$ und $2\lambda-1$ Grundfaltungen zu. Wir finden dieselbe am einfachsten, wenn wir erst speziell setzen: $n=2\lambda$. Die einzig m\"ogliche kogrediente Faltung vom Defekt $\lambda$ wird: $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$; sie enth\"alt eine Reihe $u$ und $x$ weniger als die Faltung vom Defekt $\lambda-1$ ebenderselben Reihen $\pair{uS^\lambda}{T_\lambda x}$. Wir setzen umgekehrt die Faltung vom Defekt $\lambda$ aus Grundfaltungen, die das Verschwinden einer Reihe $u$ und $x$ bewirken (Gewichtsabnahme $2(n-1)=2(2\lambda-1)$) und zugleich eine neue Symbolreihe $R^\lambda$ erzeugen, und aus einer kogredienten Faltung vom Defekt $\lambda-1$ zusammen. Die einfachste Faltung, die das leistet, ist die folgende vom Defekt 1:
\[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\]
wo gesetzt ist:
\[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\]
Sie ist nach (65.) und (64.) zusammengesetzt aus den $2\lambda-1$ Grundfaltungen:
\srcnumdisplay[4.2em]{(67.)}{%
 T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.}
Eine Faltung vom Defekt $\lambda-1$ ergibt, unter Ber\"ucksichtigung von (21.) und (62.):
\[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}=\eps\pair{S^\lambda}{T_\lambda}.
\]
Der allgemeine Fall, f\"ur zwei Reihen $S^\rho,T^\rho$ und beliebiges $n$, l\"a\ss t sich nun direkt aus dem speziellen \"ubertragen. An Stelle von (67.) treten die folgenden $2\lambda-1$ Grundfaltungen:
\srcnumdisplay[4.2em]{(68.)}{%
 T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.}
Die erste H\"alfte \NFolio{4}{150}der Faltungen ergibt die Form:
\[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\]
aus der durch die Substitutionen
\[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\]
und Anwendung der zweiten H\"alfte der Faltungen hervorgeht:
\[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\]
Substituiert man:
\[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\]
so kommt durch eine kogrediente Faltung vom Defekt $\lambda-1$:
\srcnumdisplay[4.2em]{(69.)}{%
 \pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.}
Wir zeigen, da\ss\ dies die gesuchte Faltung vom Defekt $\lambda$ ist. Substituiert man
\[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\]
und beachtet, da\ss\ durch Aufl\"osen von $y$
\[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0
\]
kommt, so ergibt sich nach (20.) f\"ur (69.) der Wert:
\[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\]
Diese Faltung ist aber vom Typus (43.), also \"aquivalent
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{wo }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\]
Hier ist $R_\lambda$ schon von der gew\"unschten Schlu\ss{}form; der Ausdruck entspricht der Form $\pair{sT^\lambda}{S_\lambda x}$ im Spezialfall. Beachtet man nun, da\ss\ durch Aufl\"osen von $w$ und $R_\lambda$ sich ergibt:
\[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\]
so kommt nach (21.) der Wert:
\[
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \;\text{\"aquivalent}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\]
Bei dem ganzen Proze\ss\ war nur die Normalformeigenschaft von $S$, nicht die von $T$ benutzt; die kogrediente Faltung vom Defekt $\lambda-1$ zur Erzeugung von (69.) l\"a\ss t sich also ersetzen durch $2\lambda-3$ Grundfaltungen und eine kogrediente Faltung vom Defekt $\lambda-2$, die ihrerseits wieder eine Zerlegung in Grundfaltungen zul\"a\ss t usf. Analog ergibt sich die Erzeugung bei Benutzung der Normalformeigenschaft von $T$ und Anwendung des dualistischen Prozesses, d. h. der Grundfaltungen:
\[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\]
\NFolio{4}{151}und einer zu (69.) dualistischen Faltung. Es entsteht jetzt die der vorigen \"aquivalente Faltung
\[
 \pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\]

Nimmt man die unter 2) erhaltene Zerlegung hinzu, so hat man in der Tat eine \emph{Erzeugung der allgemeinsten Faltungen aus Grundfaltungen} erhalten. Es bleibt noch nachzuweisen, da\ss\ diese Erzeugung, abgesehen von der Vertauschung der Reihenfolge, \emph{eindeutig} ist, d. h., da\ss\ jeder Faltung eine und nur eine Zahl $\alpha_\rho$ von Grundfaltungen vom Typus $\rho$, wo $\rho=1,2,\ldots n-1$, zukommt.

Es seien $m_\rho$ die Gradzahlen in den Variabelnreihen $p_\rho$ der Ausgangsform $f$, $l_\rho$ die Gradzahlen der durch Faltung entstandenen Form. Eine jede Grundfaltung vom Typus $\rho$ verwandelt die Gradzahlen $m_{\rho-1},m_\rho,m_{\rho+1}$ bzw. in $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$. Die $\alpha$ gen\"ugen also dem Gleichungssystem:
\srcnumdisplay[4.2em]{(70.)}{%
 m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1)}
wo $\alpha_0$ und $\alpha_n=0$ zu setzen ist und dessen Determinante den Wert $n$ hat\srcfn{*)}{Bezeichnet $\Delta_n$ die $n$-reihige Determinante, so gilt die Rekursionsformel: $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$; d. h. $\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$, da $\Delta_2=3$, $\Delta_1=2$.}. Es sind dadurch die $\alpha$ also eindeutig bestimmt, und zwar nach Satz VIII als positive ganze Zahlen, was Bedingungen f\"ur die Differenzen $m_\rho-l_\rho$ ergibt.

Die Ergebnisse dieses Paragraphen gelten \emph{verm\"oge der Relationen (62.)}; es sind aber nicht etwa in dem Falle, da\ss\ die Relationen (62.) nicht gelten, die Schlu\ss{}ausdr\"ucke den Anfangsausdr\"ucken \"aquivalent. Die in \S\ 6 gegebene Definition der \"Aquivalenz l\"a\ss t n\"amlich auch die Fassung zu\srcfn{**)}{Vgl. dazu die \"Uberlegung am Schlusse des n\"achsten Paragraphen.}: ,,Zwei Formen sind dann und nur dann \"aquivalent, wenn sie sich unterscheiden durch Formen von h\"oherer Faltung, d. h. durch Formen, die eine h\"ohere Gewichtsabnahme aufweisen.`` Diese h\"ohere Gewichtsabnahme hat stets statt, wenn die beiden in die Faltung eingehenden Reihen $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ wirklich Variabelnreihen sind, wie dies bei (41.), (42.), bei den in diesem Paragraphen als \"aquivalent auftretenden Faltungen, oder auch bei den \"aquivalenten Formen des Satz VII der Fall war. Sie braucht aber nicht stattzuhaben, wenn diese Reihen durch Substitution aus Symbolreihen abgeleitet sind, wie dies der Fall war bei den Formen dieses Paragraphen, die verm\"oge (62.) durch einander ausdr\"uckbar waren. Man sieht leicht, da\ss\ \NFolio{4}{152}die verschwindenden Formen zum Teil sogar ein h\"oheres Gesamtgewicht aufweisen.

\begin{center}
\emph{\S\ 9. Formenreihen. Reduktionss\"atze}\srcfn{*)}{Vgl. die entsprechenden Betrachtungen im tern\"aren Gebiet. Diss. \S\S\ 1--3.}.
\end{center}
Die in \S\ 6 (Schlu\ss) eingef\"uhrte \emph{Formenreihe} definieren wir jetzt etwas sch\"arfer als ,,die Gesamtheit der in den Koeffizienten linearen invarianten Bildungen einer gegebenen Ausgangsform, d. h. die Gesamtheit der durch Faltung in sich aus der Ausgangsform entstandenen Formen, \emph{in der Anordnung nach h\"oheren Formen}``.

Zur Erkl\"arung der h\"oheren Formen sei die Ausgangsform nach Satz VII als Produkt zweier Normalformen $S\cdot T$ gegeben; als \emph{h\"ohere Form} bezeichnen wir dann Formen mit h\"oherer Faltung in sich, unter den Formen mit gleicher Faltung in sich speziell normierte. Genauer ausgedr\"uckt hei\ss t das: Es sei die Form $A$ durch $\alpha_\rho$, die Form $B$ durch $\beta_\rho$ Grundfaltungen vom Typus $\rho$ entstanden. $B$ ist h\"oher als $A$:
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item wenn in dem System von Ungleichungen: $\beta_\rho\geqq\alpha_\rho$, $\rho=1,2,\ldots n-1$, mindestens f\"ur einen Wert $\rho$ das Ungleichheitszeichen gilt\srcfn{**)}{Gilt in dem System von Ungleichungen zum Teil das Zeichen $>$, zum Teil das Zeichen $<$, so sind die Formen nicht miteinander vergleichbar, da einer Form, die aus einer anderen durch Faltung hervorgegangen, stets ein positives Wertesystem von Grundfaltungen zukommt, also in unserem Fall positive oder verschwindende Werte $\beta_\rho-\alpha_\rho$.};
\item wenn f\"ur alle Werte $\rho$ das Gleichheitszeichen gilt, aber weniger Symbolreihen zu einem einzigen Matrizenprodukt zusammengefa\ss t sind. Diese Normierung erweist sich als notwendig wegen der Reduktionen in \S\ 8. Danach wird z. B.: $\pair{S^{n-1}}{T_{n-1}}$ h\"oher als $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$.
\item Wenn f\"ur alle Werte $\rho$ das Gleichheitszeichen gilt und die Anzahl der zu einem Matrizenprodukt zusammengefa\ss ten Symbolreihen die gleiche ist, wird $B$ h\"oher als $A$ durch eine an sich willk\"urliche, aber ein f\"ur allemal festgelegte Normierung. Diese Normierung ist wegen der endlichen Anzahl der zu einem Wertesystem $\alpha$ geh\"orenden Formen stets m\"oglich, l\"a\ss t sich z. B. erreichen durch Auszeichnung der einen Form $S$ (gr\"o\ss ere Anzahl von Symbolreihen $S$, h\"ohere Summe der oberen Gewichtsindizes der Reihen $S$ usf.).
\end{enumerate}
Wir k\"onnen uns zweckm\"a\ss ig die Formenreihe als $(n-1)$-dimensionale Mannigfaltigkeit von Gitterpunkten angeordnet denken, wobei die $n-1$ Richtungen \NFolio{4}{153}den $n-1$ Grundfaltungen entsprechen. Einer jeden Form ist dann ein und nur ein Wertesystem $\alpha$, d. h. ein positiv ganzzahliger Gitterpunkt zugeordnet, w\"ahrend die verschiedenen Formen, die zu einem Wertesystem $\alpha$ geh\"oren, durch die obige Normierung in ihrer Anordnung eindeutig bestimmt sind. Eine beliebige Form der Formenreihe gibt die Ausgangsform einer neuen Formenreihe, die als Teil in der Gesamtformenreihe enthalten ist; und zwar als Teil enthalten in denjenigen Formen, die man von der neuen Ausgangsform aus, in den $n-1$ positiven Richtungen fortschreitend, erh\"alt.

Verm\"oge Satz VIII und der allgemeinen Theorie der Reihenentwicklungen gelten nun f\"ur Formenreihen genau die Reduktionss\"atze des bin\"aren und tern\"aren Gebiets (vgl. Diss. \S\ 3), von denen wir den Hauptsatz noch kurz ableiten wollen. Wir schicken die Definition voraus:

,,In einem gegebenen System von Formen sei eine gewisse endliche Anzahl von Formen zu einem Modul zusammengefa\ss t; als \emph{reduzibel} bezeichnen wir eine Form, die sich ausdr\"ucken l\"a\ss t durch Formen, die Invarianten zum Faktor haben, oder durch ,,h\"ohere Formen``; d. h. durch h\"ohere Formen der Gesamtformenreihe, der die Form angeh\"ort, oder durch Formen, die die Symbole des Moduls in h\"oherer Ordnung enthalten. Eine reduzible Formenreihe nennen wir \emph{Reduzent}.`` Es gilt dann

\emph{Satz IX: Ist die Ausgangsform einer Formenreihe reduzibel dadurch, da\ss\ sie durch Faltung mit einem Reduzenten hervorgegangen ist, so ist die gesamte, aus dieser Ausgangsform entstehende Formenreihe reduzibel.}

Zum Beweise bedenken wir, da\ss\ eine durch Faltung einer Form $f$ mit einer zweiten $g$ entstandene Form $h$ sich wegen (45.) auffassen l\"a\ss t als eine mehrere kogrediente Variabelnreihen $p_\rho,p'_\rho$ enthaltende Form $f$. Solche Formen lassen sich aber nach der allgemeinen Theorie der Reihenentwicklung darstellen als Polaren der Elementarkovarianten von $f$, dadurch da\ss\ man die Reihenentwicklung sukzessive auf je zwei kogrediente Variabelnreihen $p_\rho,p'_\rho$ anwendet. Dabei sind nach (38.) die auftretenden Elementarkovarianten die durch kogrediente Faltung erzeugten Formen. Da aber die Reihenfolge in der Anwendung der Reihenentwicklung noch willk\"urlich ist, k\"onnen wir insbesondere eine solche Reihenfolge nehmen, die der Erzeugung der allgemeinen Faltungen aus Grundfaltungen entspricht. Das entstehende System von Elementarkovarianten wird dann identisch mit der Formenreihe $f$; \NFolio{4}{154}und zwar ordnen sich die durch kogrediente Faltung von h\"oherem Defekt entstandenen Formen in die durch Grundfaltungen entstandenen ein. Zu Polaren der Formenreihe $f$ gelangt man aber auch bei beliebiger Reihenfolge der Reihenentwicklung, der ein zweites System von Elementarkovarianten entsprechen m\"oge. Da n\"amlich die Formenreihe die Gesamtheit der invarianten Bildungen ersch\"opft, l\"a\ss t sich jede Form des zweiten Systems linear ausdr\"ucken durch Polaren der Formenreihe, und zwar Polaren derjenigen Formen, die gleiche oder h\"ohere Gewichtsabnahme zeigen. Dies letztere folgt daraus, da\ss\ sich (vgl. \S\ 7) die Polaren auffassen lassen als Simultaninvarianten einer Formenreihe $H$ (52.), mit der Form $h$ entsprechenden Gradzahlen, und der Formenreihe $f$. Jeder Faltung von $H$ in sich entspricht eine Gewichtsabnahme, die sich nach Vornahme von Substitution (11.) auf die Symbolreihen und damit auf die Formen von $f$ \"ubertr\"agt\srcfn{*)}{Diese Betrachtung liegt auch der zweiten Fassung des \"Aquivalenzbegriffes (\S\ 8 Schlu\ss) zugrunde. Weitere Ausf\"uhrungen \"uber die verschiedenen Systeme von Elementarkovarianten finden sich im tern\"aren Gebiet bei Study, a. a. O., II. \S\ 7. Satz 7) und 8). Verm\"oge unseres Satz VII gelten dieselben auch f\"ur $n$ Variable.}.

Eine beliebige Form der Formenreihe $h$ ist entstanden durch Faltung von $h$ in sich; d. h. durch h\"ohere Faltung von $g$ mit $f$ einerseits, durch Faltung von $f$ oder $g$ in sich andererseits. In beiden F\"allen f\"uhrt die Reihenentwicklung, ebenso wie oben bei der Ausgangsform $h$ gezeigt, auf Polaren der Formenreihe $f$. Ist insbesondere $f$ Reduzent, so ergibt sich eine Entwicklung nach Polaren des Reduzenten; die Formenreihe $h$ wird also reduzibel.

Anwendungen des Satzes auf die Reduktion vollst\"andiger Formensysteme ergeben sich analog wie im bin\"aren und tern\"aren Gebiet.

\PaperStart{5}{1913}{Rationale Funktionenkörper}\NFolio{5}{316}
\setcounter{footnote}{0}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}
{\Large\bfseries 5. Rationale Funktionenkörper.\srcfn{1)}{Vortrag, gehalten auf der Naturforscherversammlung Wien 1913.}}\par
\vspace{1.2em}
Von \textsc{Emmy Noether} in Erlangen.\par
\medskip
J. Ber. d. DMV 22 (1913), S. 316--319
\end{center}

\vspace{2em}

Die folgenden Fragestellungen gehen ursprünglich auf Gespräche mit E. \srcspaced{Fischer} zurück. Einige der Fragen sind übrigens für den speziellen Fall \srcspaced{einer} Unbestimmten --- und zwar unter allgemeineren Voraussetzungen über den Koeffizientenbereich --- schon von E. \srcspaced{Steinitz} aufgeworfen und erledigt.\srcfn{2)}{E. \srcspaced{Steinitz}: Algebraische Theorie der Körper (besonders \S\ 24). Crelles Journal 137. 1910.}

Unter einem \glqq{}\srcspaced{rationalen Funktionenkörper}\grqq{} verstehe ich einen Körper, dessen Elemente rationale Funktionen von $n$ Unbestimmten sind, mit Koeffizienten aus einem vorgegebenen Zahlkörper, der insbesondere auch alle komplexen Zahlen umfassen kann. Beispiele solcher Körper bilden der Körper der symmetrischen Funktionen von $n$ Größen, oder allgemeiner die Gesamtheit der rationalen Funktionen von $n$ Unbestimmten, die die Permutationen einer gewissen Gruppe gestatten (\srcspaced{Lagrangesche} Gattungsbereiche); ferner der Invariantenkörper.

Zwischen den beiden erstgenannten Körpern und dem letzteren besteht ein charakteristischer Unterschied: die ersteren enthalten $n$ \srcspaced{algebraisch unabhängige Funktionen}, die symmetrischen Elementarfunktionen; während die Anzahl der algebraisch unabhängigen Invarianten stets kleiner ist als die Anzahl der Unbestimmten. Es ist deshalb wichtig, daß man allgemein solche Körper zweiter Art eineindeutig den Körpern erster Art zuordnen kann, indem man einige der Unbestimmten durch Zahlen ersetzt. Ich will mich also im folgenden auf \srcspaced{Körper erster Art}, d. h. auf \srcspaced{Körper mit} $n$ \srcspaced{algebraisch unabhängigen Funktionen} beschränken; die Resultate gelten vermöge der Zuordnung dann allgemein.

Die Fragestellungen gruppieren sich um drei Basisbegriffe: \srcspaced{Rationalbasis, Minimalbasis und Integritätsbasis}.

\textbf{1.} Unter einer \glqq{}\srcspaced{\protect\Example{84}Rationalbasis}\grqq{} verstehe ich eine endliche Anzahl von Funktionen des Körpers derart, daß jede Funktion des Körpers sich als \srcspaced{rationale Verbindung} dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus dem vorgegebenen Koeffizientenbereich. Man zeigt durch einfache Überlegungen --- die im Fall \srcspaced{einer} Unbestimmten sich auch bei E. \srcspaced{Steinitz} a. a. O. finden --- die Existenz der Rationalbasis für jeden rationalen Funktionenkörper. Beispielsweise bilden nach dem \srcspaced{Lagrangeschen} \NFolio{5}{317}Satz die symmetrischen Elementarfunktionen und eine Funktion, die zur Gruppe gehört, eine Rationalbasis für die früher erwähnten \srcspaced{Lagrangeschen} Gattungsbereiche.

\textbf{2.} Jede Rationalbasis muß (für Körper erster Art) \srcspaced{mindestens} $n$ Funktionen enthalten; enthält sie \srcspaced{genau} $n$ Funktionen, die dann algebraisch unabhängig sein müssen, so bezeichne ich sie als \glqq{}\srcspaced{Minimalbasis}\grqq{}. Die Frage nach der Existenz der Minimalbasis läßt sich teilweise beantworten durch Sätze von \srcspaced{Lüroth}, \srcspaced{Castelnuovo} und \srcspaced{Enriques}.\srcfn{1)}{J. \srcspaced{Lüroth}: Beweis eines Satzes über rationale Kurven. Math. Ann. 9. 1875. --- G. \srcspaced{Castelnuovo}: Sulla razionalità delle involuzioni piane. Math. Ann. 44. 1893. --- F. \srcspaced{Enriques}: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. vol. 21. 21. Jan. 1912.} Danach existiert für Körper \srcspaced{einer} Unbestimmten stets eine Minimalbasis: die bis auf lineargebrochene Transformation eindeutig bestimmte \srcspaced{Lürothsche} Funktion des Körpers (vgl. \srcspaced{Steinitz} \S\ 24). Für Körper von zwei Unbestimmten existiert eine Minimalbasis stets dann und im allgemeinen nur dann, wenn man algebraische Erweiterung des Koeffizientenbereichs zuläßt, während für drei und mehr Unbestimmte eine Minimalbasis im allgemeinen überhaupt nicht existiert. Die speziellen Körper mit Minimalbasis zu charakterisieren, ist noch nicht versucht worden.

Ich habe nun die Frage nach der Minimalbasis bei den \srcspaced{Lagrangeschen} Gattungsbereichen weiter verfolgt. Hier gewinnt sie die folgende Bedeutung: \glqq{}\srcspaced{Wenn der zur Gruppe} $G$ \srcspaced{gehörende Lagrangesche Gattungsbereich eine Minimalbasis besitzt, so kann man die} \textbf{Gesamtheit} \srcspaced{der Gleichungen mit vorgeschriebener Gruppe} $G$ \srcspaced{rational durch Parameterdarstellung konstruieren; und zwar für jeden Zahlkörper, der den Koeffizientenbereich der Minimalbasis enthält} --- \srcspaced{also insbesondere für jeden beliebigen Zahlkörper, wenn dieser Koeffizientenbereich der Körper der rationalen Zahlen ist.}\grqq{}

Das einfachste Beispiel bietet die symmetrische Gruppe; hier bilden die symmetrischen Elementarfunktionen eine Minimalbasis mit rationalen Zahlkoeffizienten. Daraus ergibt sich als Parameterdarstellung einfach die Gleichung mit unbestimmten Koeffizienten. Wie man von dieser zu beliebig vielen affektlosen Gleichungen für jeden Zahlkörper übergeht, zeigt der \srcspaced{Hilbertsche} Irreduzibilitätssatz.

Nun ergibt sich direkt aus den Sätzen von \srcspaced{Lüroth} und \srcspaced{Castelnuovo} die Existenz der Minimalbasis für alle bei den Gleichungen 3. und 4. Grades auftretenden Gruppen; wobei sich weiter zeigt, daß diese \NFolio{5}{318}Minimalbasis rationale Zahlkoeffizienten besitzt. Man kann also \srcspaced{für jeden beliebigen Zahlkörper die Gesamtheit der Gleichungen 3. und 4. Grades mit vorgeschriebener Gruppe rational konstruieren}. Für die zyklischen und Diedergruppen existiert eine Minimalbasis mit dem Körper der $n$ten Einheitswurzeln als Koeffizientenbereich; das gleiche gilt für einige weitere metazyklische Gruppen. Die Frage, ob die Minimalbasis überhaupt für gewisse Gruppen charakteristisch ist, muß unentschieden bleiben.

\textbf{3.} Um zu dem letzten Basisbegriff zu gelangen, betrachte ich die Gesamtheit der in dem Körper enthaltenen Polynome. Unter einer \glqq{}\srcspaced{\protect\Example{47}Integritätsbasis}\grqq{} verstehe ich eine endliche Anzahl dieser Polynome derart, daß jedes Polynom des Körpers sich als \srcspaced{ganze rationale Verbindung} dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus dem vorgegebenen Koeffizientenbereich. Die Frage nach der Existenz der Integritätsbasis --- die z. B. als Spezialfall die Endlichkeit des Invariantensystems in sich schließt --- ist in etwas anderer Fassung von \srcspaced{Hilbert} in seinen \glqq{}Mathematischen Problemen\grqq{}\srcfn{1)}{D. \srcspaced{Hilbert}: Mathematische Probleme. Vortrag Paris 1900. Problem 14. Göttinger Nachr. 1900.} als Problem der relativ ganzen Funktionen aufgeworfen.

Ich kann einstweilen nur eine Klasse von Körpern angeben, für die eine Integritätsbasis existiert. Enthält nämlich der Körper \srcspaced{ein System von} $n$ \srcspaced{Polynomen derart, daß die homogene Resultante der Glieder höchster Dimension dieser Polynome von Null verschieden ist, so existiert eine Integritätsbasis; diese ist gegeben durch die Koeffizienten aller} $u$ \srcspaced{der im Körper irreduzibeln Gleichung für die Linearform}:
\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\]
\srcfntext{2)}{Diese irreduzible Gleichung findet sich im Falle \srcspaced{einer} Unbestimmten bei E. \srcspaced{Steinitz} zum Beweis des \srcspaced{Lürothschen} Satzes.}
Ist insbesondere der Wert der Resultante gleich einer \srcspaced{Einheit} des Koeffizientenbereichs, so ist auch die \srcspaced{Ganzzahligkeit} der Darstellung gesichert. Ein Beispiel zu dieser Klasse von Körpern bilden die \srcspaced{Lagrangeschen} Gattungsbereiche, da die Resultante der symmetrischen Elementarfunktionen den Wert $\pm 1$ hat. Ein weiteres Beispiel (ohne Ganzzahligkeit) ist gegeben durch alle Körper, die nur \srcspaced{ein} algebraisch unabhängiges Polynom enthalten; die Integritätsbasis ist hier identisch mit der \srcspaced{Lürothschen} Funktion des kleinsten, alle Polynome enthaltenden Teilkörpers. So sind bekanntlich alle ganzen rationalen, projektiven Invarianten einer quadratischen Form von $n$ Variabeln ganze Funktionen der Diskriminante.

Die angegebene Bedingung ist nur hinreichend, keineswegs notwendig \NFolio{5}{319}für die Existenz der Integritätsbasis. Man kann leicht Körper konstruieren, bei denen die Resultante von je $n$ Polynomen verschwindet, und die dennoch eine durch die Koeffizienten jener irreduzibeln Gleichung gegebene Integritätsbasis besitzen. Es entsteht die Frage, ob etwa auch im allgemeinsten Fall die Koeffizienten jener Gleichung die Integritätsbasis liefern.

\PaperStart{6}{1915}{Körper und Systeme rationaler Funktionen}\NFolio{6}{161}

\begin{center}
{\Large\bfseries 6. Körper und Systeme rationaler Funktionen}\par
\vspace{0.6em}
Von Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 76 (1915), S. 161--196
\end{center}

\vspace{2em}

Die vorliegende Arbeit behandelt Basisfragen bei beliebigen Systemen rationaler und ganzer rationaler Funktionen; und zwar lassen die angewandten Methoden der Körpertheorie die Erledigung dieser Fragen bei Körpern aus rationalen Funktionen --- \protect\Example{85}rationalen Funktionenkörpern\srcfn{*)}{Vgl. eine vorläufige Mitteilung gelegentlich der Wiener Naturforscherversammlung: Rationale Funktionenkörper --- Jahresber. d. D. Math.-Ver. 22 (1913) ---, wo ein Überblick über die Fragestellungen und die die Funktionenkörper betreffenden Resultate gegeben ist.} --- als das Wesentliche erscheinen, während die Verallgemeinerung der Resultate auf beliebige Systeme sich als Folgerung ergibt.

Von Basisfragen bei allgemeinen Systemen ist bis jetzt nur die durch das Hilbertsche Theorem (Math. Ann. 36) gewährleistete Existenz der Modulbasis bekannt. Im folgenden wird die Frage der rationalen Darstellbarkeit mit der Existenz der Rationalbasis für jedes beliebige System vollständig beantwortet (\S\ 7); die Rationalbasis der Körper ergibt sich schon in \S\ 4. Diese Existenz der Rationalbasis erlaubt es, durchweg von dem abstrakt definierten Körper oder System auszugehen und dadurch solche Schwierigkeiten zu vermeiden, die nur durch die spezielle Wahl der Rationalbasis und nicht durch das System an sich bedingt sind, wie etwa Auftreten von speziellen Nennern oder von Fundamentalpunkten der Basisfunktionen.

Für Körper wird noch die Frage der Minimalbasis, d. h. einer Rationalbasis aus algebraisch unabhängigen Funktionen, behandelt (\S\ 6). Die Methoden der Körpertheorie führen ferner zu einer ausgezeichneten Rationalbasis, der Involutionsbasis\srcfn{**)}{Der Name wurde gewählt, weil der rationale Funktionenkörper in geometrischer Deutung die allgemeinste Involution in einem linearen Raum darstellt.} (\S\ 5), die insbesondere bei Integritätsbereichen aus Polynomen wesentlich wird (\S\ 8). Sie gibt hier eine Darstellung mit festem Nenner (Potenz einer durch den Integritätsbereich bestimmten Funktion), wie sie etwa im Spezialfall der typischen Darstellung der Invarianten bekannt ist.

Aus der rationalen Darstellbarkeit werden nun möglichst weitgehende Folgerungen für ganze rationale Darstellbarkeit, d. h. für die Frage der Endlichkeit im engeren Sinn, gezogen.

Die bis jetzt bekannten Endlichkeitssätze beruhen alle auf der Tatsache, daß das Hilbertsche Theorem von der Modulbasis die Endlichkeit für alle solchen Systeme garantiert, bei denen eine Darstellung
\[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\]
\NFolio{6}{162}eine zweite Darstellung
\[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k
\]
nach sich zieht, wo die $B_i$ dem System angehören und von niedrigerem Grad als $F$ sind.

Der Satz von der Rationalbasis und die Methoden der Körpertheorie erlauben es dagegen, bei Voraussetzungen ganz anderer Art auf die Endlichkeit zu schließen.

So ergibt sich in teilweiser Beantwortung eines Hilbertschen Problems (Math. Probleme 14) eine Klasse von relativ-ganzen Funktionen (relativ-ganze Bereiche erster Art), die \protect\Example{50}endliche Integritätsbereiche sind und deren Integritätsbasis durch die vorerwähnte Involutionsbasis gegeben ist (\S\ 10). In Analogie mit dem Hilbertschen Beweis des Kroneckerschen Satzes vom Fundamentalsystem der algebraisch-ganzen Größen (Volle Invariantensysteme, \S\ 2; Math. Ann. 42) läßt sich ferner zeigen, daß alle regulären Systeme aus Polynomen --- d. h. alle Systeme, die sich auf fundamentalpunktlose abbilden lassen --- eine Integritätsbasis besitzen (\S\ 12), während sich leicht nichtreguläre Systeme ohne Integritätsbasis angeben lassen. Als einfaches Beispiel zu dieser Tatsache sei der Satz erwähnt: \glqq{}In jedem beliebigen System von unendlich vielen Polynomen einer Unbestimmten existiert eine endliche Anzahl dieser Polynome derart, daß jedes Polynom des Systems sich als ganze rationale Verbindung dieser endlichen Anzahl darstellen läßt.\grqq{} Weitere Beispiele finden sich in \S\ 13.

Die letzten Paragraphen (\S\S\ 14 und 15) bringen endlich eine Verschärfung der Basissätze in bezug auf Ganzzahligkeit.

Ein wesentliches Hilfsmittel der Untersuchung bietet das Übertragungsprinzip des \S\ 3, wonach es genügt, alle hier aufgeworfenen Basisfragen bei solchen Systemen zu betrachten, bei denen die Zahl der \protect\Example{105}Unbestimmten mit der Zahl der \protect\Example{3}algebraisch unabhängigen Funktionen des Systems übereinstimmt.

Den Anstoß zu der vorliegenden Arbeit gaben Gespräche mit Herrn E. Fischer, insbesondere eine Frage des letzteren nach der Minimalbasis der Lagrangeschen Gattungsbereiche. Die diesbezüglichen Untersuchungen, die auf die Konstruktion von Gleichungen mit vorgeschriebener Gruppe führten (vgl. die zitierte Mitteilung über \glqq{}Rationale Funktionenkörper\grqq{}, Teil 2), sind einer weiteren Veröffentlichung vorbehalten.

Die wesentliche Erweiterung der jetzigen Arbeit gegenüber der ursprünglichen \NFolio{6}{163}Mitteilung liegt darin, daß die dort nur für Körper oder spezielle Integritätsbereiche ausgesprochenen Basissätze auf beliebige Systeme übertragen sind. Diese Übertragung gelingt auf einfache Art vermöge des Begriffs des kleinsten enthaltenden Körpers eines beliebigen Systems als Verallgemeinerung des Quotientenkörpers eines Integritätsbereichs (\S\ 7). Ich wurde zur Bildung dieses Begriffs dadurch veranlaßt, daß Herr K. Hentzelt nach Kenntnis der Rationalbasis der Körper auf dem Umweg über die Hilbertsche Modulbasis die Existenz der Rationalbasis für beliebige Systeme beweisen konnte. Auch zu dem Satz über die Integritätsbasis der regulären Systeme führte mich die Bemerkung von K. Hentzelt, daß die von mir auf Integritätsbereiche angewandten Schlüsse für beliebige Systeme, die denselben Voraussetzungen unterliegen, gültig seien; und ebenso verdanke ich noch vereinzelte kleinere Bemerkungen Herrn Hentzelt.

Schließlich sei erwähnt, daß im Fall einer Unbestimmten Rationalbasis und Minimalbasis der Körper bei E. Steinitz in seiner \glqq{}Algebraischen Theorie der Körper\grqq{}, \S\ 24 (Crelles Journ. 137) sich finden; und zwar ist dort der Koeffizientenbereich als Körper im allgemeinsten Sinn angenommen. Die Frage, wie weit bei diesen allgemeineren Voraussetzungen die hier gegebenen Sätze erhalten bleiben, ist im folgenden nicht berührt; die Beweise verlangen jedenfalls eine Modifikation, da z. B. schon die Hilfsmittel aus der Theorie der Funktionaldeterminanten bei Körpern von der Charakteristik $p$ versagen.

\section*{\S\ 1. Körper $\Kfield_{n\rho}$ und Systeme $\Ssys_{n\rho}$.}

Es handelt sich im folgenden um die Untersuchung von Systemen rationaler Funktionen von $n$ Unbestimmten, speziell um Körper rationaler Funktionen.

Unter $f(x_1\cdots x_n)$, $g(x_1\cdots x_n)$, \ldots\ oder abkürzend $f(x)$, $g(x)$, \ldots\ sind daher stets rationale Funktionen von $x_1\cdots x_n$ zu verstehen; diese sind in reduzierter Darstellung --- d. h. Zähler und Nenner teilerfremd --- vorausgesetzt. \protect\Example{33}Ganze rationale Funktionen (Polynome) sollen mit großen Buchstaben, $F(x)$, $G(x)$, \ldots\ bezeichnet werden. Der Koeffizientenbereich $\Omega$ ist als irgendein Zahlkörper vorausgesetzt, kann also insbesondere auch alle komplexen Zahlen umfassen; $\Omega$ kann auch noch eine endliche Anzahl von Parametern enthalten.

Die Größen aus $\Omega$, \NFolio{6}{164}also alle Funktionen nullten Grades, sind stets mit zum System gehörig gerechnet.

Nach diesen Festsetzungen läßt sich der Körper aus rationalen Funktionen --- der rationale Funktionenkörper --- abstrakt definieren.

\emph{Definition I: Ein System rationaler Funktionen heißt \protect\Example{62}Körper, wenn es die Bedingungen erfüllt:}
\begin{enumerate}
\item \emph{Es enthält neben $f(x)$ und für jede Größe $c$ aus $\Omega$ auch $c\cdot f(x)$.}
\item \emph{Es enthält neben $f(x)$ und $g(x)$ stets auch $f(x)+g(x)$, $f(x)\cdot g(x)$ und --- für $g(x)\ne0$ --- den Quotienten $f(x):g(x)$.}\srcfn{*)}{Dabei können $f(x)$ und $g(x)$ auch nullten Grades, d. h. Größen aus $\Omega$ sein.}
\end{enumerate}
Spezielle Körper sind diejenigen, die durch Adjunktion einer endlichen Anzahl rationaler Funktionen
\[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\]
zu $\Omega$ entstehen; sie sollen mit
\[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{oder}\quad
  \Omega(f_1\cdots f_k)
\]
bezeichnet werden.\srcfn{**)}{Daß mit diesen \glqq{}speziellen Körpern\grqq{} schon die Gesamtheit aller erschöpft ist, ergibt sich in \S\ 4.} Unter diesen speziellen Körpern sei noch der durch Adjunktion von $x_1\cdots x_n$ zu $\Omega$ entstehende Körper
\[
  \Omega(x_1\cdots x_n)
\]
erwähnt, der identisch ist mit der Gesamtheit der rationalen Funktionen von $x_1\cdots x_n$, mit Koeffizienten aus $\Omega$.

Wir führen noch (nach E. Steinitz) den Begriff des Zwischenkörpers ein:
\begin{quote}
\glqq{}Ein Körper $\Mfield$ liegt zwischen $\mathfrak{L}_1$ und $\mathfrak{L}_2$, wenn er $\mathfrak{L}_1$ enthält und in $\mathfrak{L}_2$ enthalten ist\grqq{};
\end{quote}
dann läßt die Definition I auch die Fassung zu:

Der Körper rationaler Funktionen von $n$ Unbestimmten ist ein Zwischenkörper von $\Omega$ und $\Omega(x_1\cdots x_n)$, der in mindestens einer Funktion die $n$ Unbestimmten wirklich enthält.

Neben der Zahl der Unbestimmten ergibt sich für Systeme rationaler Funktionen eine weitere charakteristische Zahl, die Zahl der algebraisch unabhängigen Funktionen oder der algebraische Rang durch die

\emph{Definition II: Ein System rationaler Funktionen hat den algebraischen Rang $\rho$, wenn sich $\rho$ Funktionen des Systems angeben lassen, die algebraisch unabhängig sind; wenn aber je $(\rho+1)$ Funktionen des Systems algebraisch abhängig sind.}\srcfn{***)}{$\rho$ Funktionen $f_1(x)\cdots f_\rho(x)$ heißen algebraisch unabhängig, wenn aus jeder Relation
\[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad\text{identisch in }x_1\cdots x_n
\]
folgt:
\[
F(\lambda_1\cdots \lambda_\rho)=0\quad\text{identisch in }\lambda_1\cdots \lambda_\rho.
\]
Im entgegengesetzten Fall heißen sie algebraisch abhängig.}

Systeme von (endlich oder unendlich vielen) rationalen Funktionen von $n$ Unbestimmten und \NFolio{6}{165}vom algebraischen Rang $\rho$ sollen durch Doppelindex
\[
  \Ssys_{n\rho}
\]
bezeichnet werden. Speziell ist unter
\[
  \Kfield_{n\rho}
\]
ein Körper von $n$ Unbestimmten und vom algebraischen Rang $\rho$ zu verstehen. Es gilt die Ungleichung:
\[
  1\leq \rho\leq n.
\]

Wir geben noch einige Beispiele von Körpern $\Kfield_{nn}$ und $\Kfield_{n\rho}$:

1. Körper $\Kfield_{nn}$ sind die Lagrangeschen Gattungsbereiche, die sich definieren lassen als
\begin{quote}
\glqq{}die Gesamtheit der rationalen (und ganzen rationalen) Funktionen von $x_1\cdots x_n$, die die Permutationen einer Permutationsgruppe $G$ von $x_1\cdots x_n$ gestatten.\grqq{}
\end{quote}
Sie enthalten stets den Körper der symmetrischen Funktionen, also auch die $n$ algebraisch unabhängigen symmetrischen Elementarfunktionen.

2. Körper $\Kfield_{n\rho}$ sind die projektiven Invariantenkörper, die gebildet sind aus der Gesamtheit der rationalen (und ganzen rationalen) Invarianten einer oder mehrerer Grundformen.\srcfn{*)}{Es ist zweckmäßig, nur Transformationen von der Determinante $1$ zu betrachten; dann gestattet jede rationale Verbindung von beliebig vielen Invarianten wieder die Transformation, und man erhält in der Tat einen Körper. Die homogenen, isobaren Invarianten für sich allein genommen bilden keinen Körper, wohl aber ein System $\Ssys_{n\rho}$.} Es ist $\rho<n$, da die Anzahl der algebraisch unabhängigen Invarianten stets kleiner ist als die Anzahl der Koeffizienten.

Entsprechendes gilt für die Invariantenkörper gegenüber Untergruppen der projektiven Gruppe.

\section*{\S\ 2. Hilfssatz über algebraisch abhängige Funktionen.}

Durch den Hilfssatz dieses Paragraphen wird sich in \S\ 3 der algebraische Rang eines Systems als die eigentlich charakteristische Zahl ergeben. Der Hilfssatz zeigt nämlich, daß durch solche sukzessive zahlenmäßige Spezialisierung einiger Unbestimmten, durch welche $\rho$ algebraisch unabhängige Funktionen algebraisch unabhängig bleiben, eine beliebige von diesen $\rho$ Funktionen algebraisch abhängige Funktion weder identisch verschwinden noch unbestimmt werden kann.

Sei also das System
\[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\]
vom algebraischen Rang $\rho$ --- wo $\rho<n$ --- und $h(x)$ eine von den Funktionen (1) \NFolio{6}{166}algebraisch abhängige rationale Funktion. Nach bekannten Sätzen ist der Rang der Funktionalmatrix von (1) gleich $\rho$. Die Unbestimmten seien daher etwa so bezeichnet, daß
\[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\]
wobei $G(x)$ bekanntlich den gemeinsamen Nenner der Funktionen (1) bedeutet.

\emph{Die Zahl $a$ sei nun so gewählt, daß das Produkt $G(x)\cdot\Gamma(x)$ nicht durch $(x_i-a)$ teilbar}, unter $i$ eine der Zahlen $\rho+1,\rho+2,\ldots,n$ verstanden. Es kann also für $x_i=a$ der gemeinsame Nenner der Funktionen (1) nicht verschwinden, und die $\rho$ Funktionen
\[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\]
sind ebenfalls algebraisch unabhängig. Der algebraische Rang des Systems (1) bleibt, wie wir sagen wollen, durch die Substitution $x_i=a$ erhalten.

Die irreduzible Gleichung, der $h(x)$ in bezug auf die Funktionen (1) genügt, sei gegeben durch
\[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\]
wobei $A_0(g_1\cdots g_\rho)$ und $A_\tau(g_1\cdots g_\rho)$ nicht identisch verschwinden. Um daraus zu einer Identität zwischen Polynomen zu gelangen, setzen wir:
\[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\]
und bemerken, daß --- wegen der vorausgesetzten reduzierten Darstellung von $h(x)$ --- $H_1(x)$ und $H_2(x)$ teilerfremd sind. Vermöge (5) geht (4) über in:
\[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\]
wo die $B_k$ homogene Formen von $G,G_i$ sind und mindestens einer der nichtnegativen Exponenten $\sigma_k$ gleich Null sein muß.

Angenommen nun, $H_1(x)$ wäre durch $(x_i-a)$ teilbar, so wäre nach (6) auch
\[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\]
durch $(x_i-a)$ teilbar. Das ist nach Voraussetzung für $G(x)$ ausgeschlossen; aus der Teilbarkeit von $B_\tau$ würde also auch die Teilbarkeit von
\[
  A_\tau=B_\tau:G^\lambda
\]
folgen und es bestände zwischen den Funktionen (3) die Beziehung $A_\tau=0$, entgegen der vorausgesetzten algebraischen Unabhängigkeit.
Schließlich kann auch $H_2(x)$, als teilerfremd zu $H_1(x)$, \NFolio{6}{167}nicht durch $(x_i-a)$ teilbar sein\srcfn{*)}{Dieser letzte, auf der reduzierten Darstellung beruhende Schluß wäre nicht mehr möglich bei einer Substitution: $x_i=a$, $x_k=b$ unter Wahrung der übrigen Voraussetzungen. Es könnten dann $H_1(x)$ und $H_2(x)$ gleichzeitig verschwinden, der Quotient würde durch die Substitution unbestimmt $=\frac00$; wie z. B.
\[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\]
bei der Substitution $x_3=0$, $x_4=0$.}; und die Annahme, daß $H_1(x)$ durch $(x_i-a)$ teilbar, führt also zu einem Widerspruch. Ebenso zeigt man, daß auch $H_2(x)$ nicht durch $(x_i-a)$ teilbar sein kann. Die Funktion $[h(x)]_{x_i=a}=k(x)$ kann also weder identisch verschwinden, noch unbestimmt werden.

Auf das System (3) und die Funktion $k(x)$, die wieder in reduzierter Darstellung vorausgesetzt wird, läßt sich der obige Schluß wieder anwenden, und die Fortsetzung des Verfahrens führt schließlich zu dem

\emph{Hilfssatz: Die beiden Systeme}
\[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\]
\emph{seien je vom algebraischen Rang $\rho$ --- wo $\rho<n$ --- und es sei etwa}
\[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\]
\emph{Die Zahlen}
\[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\]
\emph{seien so gewählt, daß durch die Substitution}
\[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\]
\emph{das Produkt $G(x)\cdot\Gamma(x)$ nicht verschwindet --- d. h. daß der algebraische Rang des Systems (1) erhalten bleibt. In den sukzessiven Substitutionen}
\[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\]
\emph{seien die Funktionen $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ je in reduzierte Darstellung gebracht. Unter diesen Voraussetzungen kann in der Funktion $h^*(x_1\cdots x_\rho)$ weder Zähler noch Nenner identisch verschwinden, und die Funktion kann auch nicht $\frac00$ werden.}\srcfn{**)}{Die sukzessive Substitution gibt z. B. in der Funktion $h(x)$ der vorigen Anmerkung:
\[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{\S\ 3. Ein-eindeutige Abbildung von Systemen $\Ssys_{n\rho}$ auf Systeme $\Ssys^*_{\rho\rho}$.}

Aus dem Hilfssatz \NFolio{6}{168}werden wir unmittelbar eine Abbildung der Systeme $\Ssys_{n\rho}$ auf Systeme $\Ssys^*_{\rho\rho}$ erhalten dadurch, daß einige der Unbestimmten durch Zahlen ersetzt werden; der algebraische Rang $\rho$ ergibt sich so als eigentlich charakteristische Zahl.

Da $\Ssys_{n\rho}$ vom algebraischen Rang $\rho$, existieren $\rho$ Funktionen aus $\Ssys_{n\rho}$
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& g_1(x)\cdots g_\rho(x),
\end{array}
\]
die algebraisch-unabhängig sind. Bedeutet ferner $f(x)$ eine beliebige Funktion aus $\Ssys_{n\rho}$, so hat das System
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1(x)\cdots g_\rho(x),\ f(x)
\end{array}
\]
ebenfalls den algebraischen Rang $\rho$; und die Systeme (1) und (2) erfüllen die Bedingungen des Hilfssatzes.\srcfn{*)}{Wenn nötig, sind die Unbestimmten umzunumerieren.}

Bestimmt man daher die Zahlen
\[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\]
nach dem Hilfssatz derart, daß der algebraische Rang $\rho$ des Systems (1) durch die Substitution erhalten bleibt --- was auf beliebig viele Arten möglich --- so kann in der durch
\[
\begin{array}{c}
[f(x)]_{(x_n=a_n)}=f^{(n-1)}(x);\quad
[f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x);\\[0.25em]
[f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}=f^*(x_1\cdots x_\rho)
\end{array}
\]
definierten Funktion
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& f^*(x_1\cdots x_\rho)
\end{array}
\]
weder Zähler noch Nenner identisch verschwinden.

Es durchlaufe nun $f(x)$ alle (endlich oder unendlich vielen) Funktionen aus $\Ssys_{n\rho}$. Wir betrachten das aus der Gesamtheit aller Funktionen (3) bestehende System, das folgende Eigenschaften hat:

1. Es hat den algebraischen Rang $\rho$; denn es enthält die aus (1) entstehenden Funktionen
\[
g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\]
die wegen der Wahl von $a_n,a_{n-1},\ldots,a_{\rho+1}$ algebraisch-unabhängig sind. Das System soll deshalb mit
\[
\Ssys^*_{\rho\rho}
\]
bezeichnet werden.\srcfn{**)}{Unter $f^*(x)$, $g^*(x)$, \ldots sollen entsprechend durchweg Abbildungsfunktionen, also Funktionen von $x_1\cdots x_\rho$ zu verstehen sein.}

2. Die Zuordnung der Funktionen $f(x)$ und $f^*(x)$ ist ausnahmslos ein-eindeutig.

Denn gehören $f_1(x)$ und $f_2(x)$ zu $\Ssys_{n\rho}$, so ist auch die Differenz
\[
d(x)=f_1(x)-f_2(x)
\]
algebraisch-abhängig von dem System (1); es gilt ferner:
\[
d^*(x)=f_1^*(x)-f_2^*(x).
\]
Da $d(x)$ zusammen mit System (1) die Bedingungen des Hilfssatzes erfüllt, so folgt aus
\[
d(x)\ne0
\]
notwendig:
\[
d^*(x)\ne0;
\]
d. h. verschiedenen Funktionen aus $\Ssys_{n\rho}$ entsprechen verschiedene Funktionen aus $\Ssys^*_{\rho\rho}$.

3. Aus jeder Relation zwischen Funktionen aus $\Ssys^*_{\rho\rho}$:
\[
F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
\quad\text{identisch in }x_1\cdots x_\rho
\]
folgt für die eindeutig entsprechenden Funktionen aus $\Ssys_{n\rho}$:
\[
F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
\quad\text{identisch in }x_1\cdots x_n.
\]
\NFolio{6}{169}Denn mit $f_1(x),f_2(x),\ldots,f_k(x)$ ist auch jede rationale Verbindung dieser Funktionen algebraisch-abhängig von dem System (1).

Es folgt ferner aus
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& h(x)=F\bigl(f_1(x)\cdots f_k(x)\bigr):\\
& h^*(x)=F\bigl(f_1^*(x)\cdots f_k^*(x)\bigr).
\end{array}
\]
Nach dem Hilfssatz folgt also aus:
\[
h(x)\ne0\quad\text{auch}\quad h^*(x)\ne0;
\]
q. e. d.

Zusammenfassend erhalten wir den

\emph{Satz I: Jedem System $\Ssys_{n\rho}$ von (endlich oder unendlich vielen) rationalen Funktionen läßt sich --- auf beliebig viele Arten --- ein-eindeutig ein System $\Ssys^*_{\rho\rho}$ zuordnen derart, daß alle zwischen Funktionen aus $\Ssys^*_{\rho\rho}$ bestehenden Relationen auch in $\Ssys_{n\rho}$ erhalten bleiben und umgekehrt. Einem Körper $\Kfield_{n\rho}$ entspricht dabei nach (4) speziell wieder ein Körper $\Kfield^*_{\rho\rho}$.}

Aus Satz I ziehen wir noch die alle weiteren Beweise vereinfachende Folgerung: \emph{Eigenschaften von Systemen $\Ssys_{n\rho}$, die charakterisiert sind durch endlich oder unendlich viele Relationen zwischen Funktionen des Systems, gelten für die Systeme $\Ssys_{n\rho}$, sobald sie für ein Abbildungssystem $\Ssys^*_{\rho\rho}$ gelten.}

Wir bezeichnen diese Folgerung kurz als \glqq{}Übertragungsprinzip\grqq{}.

Das einfachste Beispiel dieser Abbildung bildet die Theorie der algebraischen \NFolio{6}{170}Invarianten. In der Tat kann man stets durch lineare Transformation einige Koeffizienten der Grundform derart zahlenmäßig festlegen, daß alle für die spezielle Form geltenden Relationen auch allgemein erhalten bleiben.

\section*{\S\ 4. Rationalbasis der Körper $\Kfield_{n\rho}$.}

In den folgenden, um Basisbegriffe sich gruppierenden Untersuchungen machen wir durchweg von dem \glqq{}Übertragungsprinzip\grqq{} des \S\ 3 Gebrauch. Wir beweisen die Existenz der Basis vorerst für Körper, geben aber die Definitionen allgemein:

\emph{Definition III: Eine endliche Anzahl von Funktionen aus $\Ssys_{n\rho}$ heißt Rationalbasis, wenn jede Funktion aus $\Ssys_{n\rho}$ sich als rationale Verbindung dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus $\Omega$.}

Die Rationalbasis muß $\rho$ algebraisch-unabhängige Funktionen enthalten, da der algebraische Rang eines aus einer Rationalbasis abgeleiteten Systems gleich ist dem algebraischen Rang der Rationalbasis.

Wir zeigen zuerst, daß der Existenzbeweis der Rationalbasis das Übertragungsprinzip zuläßt. Die Definition III läßt nämlich die Fassung zu:

Die Funktionen aus $\Ssys_{n\rho}$
\[
g_1(x),\ g_2(x),\ldots,g_k(x)
\]
bilden dann und nur dann eine Rationalbasis, wenn die unendlich vielen Relationen erfüllt sind:
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& f(x)=\gamma\bigl(g_1(x)\cdots g_k(x)\bigr),
\end{array}
\]
wo $f(x)$ alle Funktionen aus $\Ssys_{n\rho}$ durchläuft und $\gamma$ eine --- mit $f$ sich ändernde --- rationale Funktion von $k$ Argumenten bedeutet.

Ist daher in dem Abbildungssystem $\Ssys^*_{\rho\rho}$ eine Rationalbasis gegeben durch
\[
g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\]
was die Relationen
\[
f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\]
zur Folge hat, so sind nach Satz I für $\Ssys_{n\rho}$ die Relationen (1) erfüllt; d. h. das \emph{Übertragungsprinzip für die Rationalbasis} lautet:

\emph{Aus der Existenz der Rationalbasis für ein Abbildungssystem $\Ssys^*_{\rho\rho}$ folgt die Rationalbasis für das ursprüngliche System $\Ssys_{n\rho}$.}\srcfn{*)}{Entsprechend formuliert sich das Übertragungsprinzip für jede hier behandelte Basisfrage.}

Um die Existenz der Rationalbasis aller Körper $\Kfield_{n\rho}$ zu beweisen, können wir uns also auf Körper $\Kfield^*_{\rho\rho}$ beschränken; hier führt eine direkte Verallgemeinerung einer von E. Steinitz angewandten Schlußweise zum Ziel.\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, \S\ 24, Crelles Journ. 137 (1909).}

Es sei
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1^*(x_1\cdots x_\rho),\ldots,g_\rho^*(x_1\cdots x_\rho)
\end{array}
\]
ein System von $\rho$ \NFolio{6}{171}algebraisch unabhängigen Funktionen aus $\Kfield^*_{\rho\rho}$. Durch Elimination von $x_1\cdots x_\rho$ ergeben sich $\rho$ Relationen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& F_1\bigl(g_1^*(x)\cdots g_\rho^*(x),x_1\bigr)=0,\ldots,
F_\rho\bigl(g_1^*(x)\cdots g_\rho^*(x),x_\rho\bigr)=0,
\end{array}
\]
wobei in jeder Relation $F_i=0$ die Unbestimmte $x_i$ wirklich auftritt, da sonst entgegen der Annahme eine algebraische Abhängigkeit zwischen den Funktionen (2) statt hätte. Die Relationen (3) sagen aus, daß
\[
x_1,x_2,\ldots,x_\rho
\]
algebraische Elemente in bezug auf
\[
\Omega\bigl(g_1^*(x)\cdots g_\rho^*(x)\bigr)
\]
sind; der durch die Adjunktion von $x_1\cdots x_\rho$ entstehende Körper:
\[
\Omega\bigl(g_1^*\cdots g_\rho^*;\ x_1\cdots x_\rho\bigr)=\Omega(x_1\cdots x_\rho)
\]
ist also (endlicher) algebraischer Körper über $\Omega(g_1^*\cdots g_\rho^*)$. Nach einem bekannten Satze\srcfn{**)}{Vgl. etwa Weber, Lehrbuch d. Algebra I, \S\ 144 (1. Aufl.) oder \S\ 55 (kleine Ausgabe).} ist $\Kfield^*_{\rho\rho}$ als Zwischenkörper von $\Omega(g_1^*\cdots g_\rho^*)$ und $\Omega(x_1\cdots x_\rho)$ selbst algebraischer Körper über $\Omega(g_1^*\cdots g_\rho^*)$, während $\Omega(x_1\cdots x_\rho)$ algebraischer Körper über $\Kfield^*_{\rho\rho}$ ist. $\Kfield^*_{\rho\rho}$ entsteht also aus $\Omega(g_1^*\cdots g_\rho^*)$ durch Adjunktion einer endlichen Anzahl von Elementen aus $\Kfield^*_{\rho\rho}$, oder auch durch Adjunktion \emph{einer} geeignet gewählten Funktion; d. h. es gilt
\[
\Kfield^*_{\rho\rho}
=\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
=\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

Nach dem Übertragungsprinzip haben wir somit

\emph{Satz II: Jeder Körper $\Kfield_{n\rho}$ besitzt eine Rationalbasis vom algebraischen Rang $\rho$; die Rationalbasis läßt sich speziell so wählen, daß sie höchstens $\rho+1$ Funktionen enthält.}

Es sei ein beliebiges System von $\rho$ algebraisch unabhängigen Funktionen aus $\Kfield_{n\rho}$ gegeben durch $h_1(x)\cdots h_\rho(x)$, das sich nach der obigen Methode zu einer Rationalbasis:
\[
h_1(x)\cdots h_\rho(x);\ h_{\rho+1}(x)\cdots h_\sigma(x)
\]
erweitern läßt. Nach der Definitionseigenschaft existieren Relationen:
\[
\begin{array}{ll}
h_i(x)=\chi_i\bigl(g_1(x)\cdots g_k(x)\bigr)&(i=1,2,\ldots,\sigma),\\
g_j(x)=\psi_j\bigl(h_1(x)\cdots h_\sigma(x)\bigr)&(j=1,2,\ldots,k),
\end{array}
\]
wobei $\chi_i$, $\psi_j$ rationale Funktionen ihrer Argumente bedeuten; d. h.:

Aus einer beliebigen Rationalbasis ergibt sich jede weitere durch birationale Transformation; und

Ist
\[
h_1(x)\cdots h_\rho(x)
\]
ein beliebiges System von $\rho$ algebraisch unabhängigen Funktionen aus $\Kfield_{n\rho}$, so ist $\Kfield_{n\rho}$ (endlicher) algebraischer Körper über
\[
\Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\]

\section*{\S\ 5. Involutionsform und Involutionsbasis der Körper $\Kfield_{n\rho}$.}

Während jede in \S\ 4 konstruierte Rationalbasis den Nachteil hatte, von den willkürlich \NFolio{6}{172}gewählten Ausgangsfunktionen abhängig zu sein, zeigen wir jetzt die Existenz einer \emph{durch den Körper eindeutig bestimmten Rationalbasis}.

Nach \S\ 4 ist $\Omega(x_1\cdots x_\rho)$ algebraischer Körper --- etwa vom Grade $i$ --- über $\Kfield^*_{\rho\rho}$ und entsteht wegen
\[
\Kfield^*_{\rho\rho}(x_1\cdots x_\rho)=\Omega(x_1\cdots x_\rho)
\]
durch Adjunktion der in bezug auf $\Kfield^*_{\rho\rho}$ algebraischen Elemente $x_1\cdots x_\rho$. Wir betrachten daher die in bezug auf $\Kfield^*_{\rho\rho}$ irreduzible ganze Funktion $\Phi^*(z,u)$ mit der Nullstelle
\[
z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\]
die vom $i^{\text{ten}}$ Grade in $z$ ist. $\Phi^*(z,u)$ ist ferner als Produkt der mit $[z-u(x)]$ konjugierten Größen eine homogene Form $i^{\text{ter}}$ Dimension in $z,u_1\cdots u_\rho$; enthält also als Koeffizient von $z^i$ eine von $u$ freie Funktion aus $\Kfield^*_{\rho\rho}$. Machen wir diesen höchsten Koeffizienten durch Division zu $1$, so ist die irreduzible Funktion $\Phi^*(z,u)$ eindeutig bestimmt. Diese so definierte homogene Form
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle \Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\]
soll als \emph{Involutionsform}\srcfn{*)}{Der Grund für die Bezeichnung ergibt sich am Schluß des Paragraphen; $\sum'$ bedeutet, daß die Summation über alle Glieder mit Ausnahme von $z^i$ zu erstrecken ist.} von $\Kfield^*_{\rho\rho}$ bezeichnet werden; aus (1) ergibt sich
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \Phi(z,u)=z^i+\sum{}'g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\]
als eine \emph{Involutionsform} von $\Kfield_{n\rho}$.

Die Koeffizienten der Involutionsform $\Phi^*(z,u)$ werden sich als Rationalbasis von $\Kfield^*_{\rho\rho}$ ergeben; d. h. es besteht die Beziehung
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\bigr)=\Kfield^*_{\rho\rho}\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{array}
\]
Zum Beweise bemerken wir, daß $\Phi^*(z,u)$ \NFolio{6}{173}Koeffizienten aus $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ besitzt und wegen der Irreduzibilität in bezug auf $\Kfield^*_{\rho\rho}$ um so mehr irreduzibel in bezug auf diesen Teilkörper ist. $\Phi^*(z,u)$ stellt also die irreduzible Gleichung von $u(x)$ in bezug auf $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ dar. Daraus folgt, daß $\Omega(x_1\cdots x_\rho)$ algebraischer Körper --- vom Grade $i$ --- über $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ ist. Da $\Kfield^*_{\rho\rho}$ zwischen $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ und $\Omega(x_1\cdots x_\rho)$ liegt, folgt bekanntlich aus der Identität der Grade die Identität der Körper, also die Beziehung (3). Nach dem Übertragungsprinzip ergeben entsprechend die Koeffizienten von $\Phi(z,u)$ eine Rationalbasis von $\Kfield_{n\rho}$; d. h. wir haben den

\emph{Satz III: Die Koeffizienten der Involutionsform bilden eine durch den Körper bestimmte Rationalbasis, die Involutionsbasis; für Körper $\Kfield_{\rho\rho}$ ist diese Basis eindeutig bestimmt.}\srcfn{*)}{Für Körper $\Kfield_{n\rho}$ kann die Involutionsform von der Abbildung abhängig sein; Eindeutigkeit läßt sich durch Abbildung mit unbestimmten Koeffizienten erzielen.}

Wir geben noch eine irrationale Deutung dieser Tatsache, die den Zusammenhang mit der geometrischen Theorie der Involution herstellt.

Die Zerlegung von $\Phi^*(z,u)$ in Linearfaktoren sei in einem Erweiterungskörper gegeben durch:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \Phi^*(z,u)=(z-u_1x_1-\cdots-u_\rho x_\rho)(z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\[0.25em]
& \qquad\qquad\quad (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{array}
\]
Der Vergleich mit (1) zeigt, daß die Funktionen
\[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
identisch sind mit den symmetrischen Elementarfunktionen der Größenreihen:
\[
\begin{array}{@{}l@{\quad}cccc@{}}
(5)&x_1&x_2&\cdots&x_\rho\\
&x_1^{(1)}&x_2^{(1)}&\cdots&x_\rho^{(1)}\\
&\vdots&&&\\
&x_1^{(i-1)}&x_2^{(i-1)}&\cdots&x_\rho^{(i-1)}.
\end{array}
\]
Es ist also jede Funktion aus $\Kfield^*_{\rho\rho}$ als rationale Verbindung dieser Elementarfunktionen, symmetrisch in den Größenreihen (5), und umgekehrt gehört jede symmetrische Funktion der Größenreihen (5) zu $\Kfield^*_{\rho\rho}$.

Durchläuft somit
\[
f^*(x)=\frac{F^*(x)}{H^*(x)}
\]
\NFolio{6}{174}alle Funktionen aus $\Kfield^*_{\rho\rho}$, so besteht das System von unendlich vielen Relationen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(6)&\displaystyle \frac{F^*(x)}{H^*(x)}=\frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=\frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})};
\end{array}
\]
oder zusammenfassend:
\[
F^*(x^{(k)})H^*(x^{(l)})-F^*(x^{(l)})H^*(x^{(k)})=0\qquad\Bigl(\genfrac{}{}{0pt}{}{k}{l}=0,1,\cdots,(i-1)\Bigr);
\]
wobei weder $F^*(x^{(k)})$, noch $H^*(x^{(k)})$ --- als konjugiert zu $F^*(x)$, $H^*(x)$ und formal symmetrisch --- identisch verschwinden.

Umgekehrt ergibt sich für jede Größenreihe $\xi$, die den unendlich vielen Relationen
\[
\begin{array}{@{}l@{\quad}c@{}}
(7)&F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,\qquad H^*(\xi)\ne0
\end{array}
\]
genügt, die Zugehörigkeit zu den Größenreihen (5).

Denn bedeutet $G^*(x)$ den gemeinsamen Nenner der Koeffizienten von $\Phi^*(z,u)$, so verschwindet nach Voraussetzung (7) die auch in $\xi$ ganze Funktion
\[
G^*(\xi)\cdot\Phi^*(z,u;\xi)
\]
nicht identisch --- d. h. die Koeffizienten von $\Phi^*(z,u;\xi)$ werden nicht unbestimmt --- und besitzt die Nullstelle
\[
z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho
\]
Wegen (7) hat daher auch $\Phi^*(z,u;x)$ die Nullstelle $z=u(\xi)$; d. h. $\xi$ gehört zu den Größenreihen (5). Entsprechendes gilt nach (6), wenn $\xi$ einem Gleichungssystem in bezug auf eine konjugierte Größenreihe genügt:
\[
F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\]
d. h.: die Größenreihen (5) sind definiert als die Lösungen $\xi$ des Gleichungssystems
\[
F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\]
wobei $\frac{F^*(x)}{H^*(x)}$ alle Funktionen aus $\Kfield^*_{\rho\rho}$ durchläuft; dabei läßt sich die Reihe $x$ auch durch irgendeine konjugierte Reihe ersetzen.

Geometrisch besagt das, indem man jede Reihe $x$ als Punkt deutet: Die Lösungen von (7) stellen in einem $\rho$ dimensionalen linearen Raum $\infty^\rho$ Gruppen von je $i$ Punkten dar derart, daß durch irgendeinen Punkt der Gruppe die einzelne Gruppe eindeutig bestimmt ist. Ein solches System von Punktgruppen wird als \glqq{}\emph{Involution in einem linearen Raum}\grqq{} bezeichnet.\srcfn{*)}{Die ausgeschlossenen Lösungen von (7), für die $F^*(\xi)=0$, $H^*(\xi)=0$ wird, --- und ebenso die ausgeschlossenen Lösungen des Gleichungssystems, das der Involutionsbasis entspricht --- bezeichnet man als Fundamentalpunkte der Involution, und zwar sind dabei auch die durch Homogenisierung sich ergebenden, \glqq{}im Unendlichen liegenden\grqq{}, mitzuzählen.}

Entsprechend ist durch einen Körper $\Kfield_{n\rho}$ \NFolio{6}{175}eine aus Kurven, Flächen usw. bestehende Involution in einem linearen Raum charakterisiert.

Da nach dem Obigen der Grad $i$ von $\Omega(x_1\cdots x_\rho)$ in bezug auf $\Kfield^*_{\rho\rho}$ gleich der Anzahl der Lösungssysteme von (7) mit der Nebenbedingung $H^*(\xi)\ne0$ ist --- die wir als Lösungssysteme von $\Kfield^*_{\rho\rho}$ bezeichnen können ---, so läßt der zum Existenzbeweis der Involutionsbasis benutzte Schluß auch die irrationale Fassung zu:

\glqq{}Ist $\Lsys^*$ ein Teiler von $\Kfield^*_{\rho\rho}$ und ist jedes Lösungssystem des Körpers $\Lsys^*$ auch Lösungssystem von $\Kfield^*_{\rho\rho}$, so sind $\Lsys^*$ und $\Kfield^*_{\rho\rho}$ identisch.\grqq{}

Das Entsprechende gilt nach dem Übertragungsprinzip für Teiler $\Lsys$ von $\Kfield_{n\rho}$.

\section*{\S\ 6. Minimalbasis der Körper $\Kfield_{n\rho}$.}

Dieser Paragraph bringt eine Übersicht über bekannte Sätze, aber in einer erweiterten Fassung, die durch das Übertragungsprinzip und die Existenz der Rationalbasis ermöglicht ist.

\emph{Definition IV: Eine Rationalbasis von $\Kfield_{n\rho}$ heißt Minimalbasis, wenn sie nur die Mindestzahl $\rho$ von Funktionen enthält, die dann algebraisch unabhängig sein müssen.}

Aus Sätzen von Lüroth, Castelnuovo und Enriques\srcfn{*)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc., Vol. 21, 21. Jan. 1912.} ergeben sich die Tatsachen:

I. Jeder Körper $\Kfield_{n1}$ besitzt eine Minimalbasis, die bis auf lineargebrochene Transformation eindeutig bestimmte Lürothsche Funktion des Körpers.

II. Für Körper $\Kfield_{n2}$ existiert eine Minimalbasis stets dann und im allgemeinen nur dann, wenn man algebraische Erweiterung des Koeffizientenbereichs $\Omega$ zuläßt.

III. Für Körper $\Kfield_{n\rho}$ ($\rho\ge3$) existiert im allgemeinen keine Minimalbasis. Eine Charakterisierung der speziellen Körper $\Kfield_{n\rho}$ mit Minimalbasis ist noch nicht versucht.

Wir deuten kurz den von E. Steinitz\srcfn{**)}{A. a. O. \S\ 24.} gegebenen Beweis des Lürothschen Satzes für Körper $\Kfield^*_{11}$ an:

Sei $\Phi^*(z,u)$ die Involutionsform von $\Kfield^*_{11}$ und $\psi^*(x)$ irgendein die Unbestimmte $x$ wirklich enthaltender Koeffizient von $\Phi^*(z,u)$. Es zeigt sich, daß der Grad von $\Omega(x)$ in bezug auf $\Omega(\psi^*(x))$ gleich ist dem Grad von $\Omega(x)$ in bezug auf $\Kfield^*_{11}$, woraus \NFolio{6}{176}die Identität der Körper folgt. Sei ferner $\Omega(\chi^*(x))$ gleich $\Omega(\psi^*(x))$, so folgt wegen der gegenseitig rationalen Abhängigkeit von $\chi^*(x)$ und $\psi^*(x)$ die lineargebrochene Abhängigkeit der beiden Funktionen.

Nach dem Übertragungsprinzip läßt der Lürothsche Satz also auch die Fassung zu:

\emph{Die Minimalbasis der Körper $\Kfield_{n1}$ besteht aus irgendeiner Funktion der Involutionsbasis; und je zwei Funktionen der Involutionsbasis von $\Kfield_{n1}$ hängen linear gebrochen voneinander ab.}

Den Beweis der Tatsache II führt G. Castelnuovo mittels der geometrischen Theorie der Involution für Körper $\Kfield^*_{22}$, die aus einer Rationalbasis von drei Funktionen abgeleitet sind. Da das Übertragungsprinzip auch bei endlicher algebraischer Erweiterung des Koeffizientenbereichs $\Omega$ erhalten bleibt, ist wegen der Existenz der Rationalbasis der Beweis damit für alle Körper $\Kfield_{n2}$ erbracht.

Zu III ist zu bemerken, daß Enriques eine nichtrationale Involution im dreidimensionalen Raum konstruiert; d. h. einen Körper $\Kfield_{33}$, der keine Minimalbasis besitzt.

\section*{\S\ 7. Beliebiges System $\Ssys_{n\rho}$, lineare Schar $\Lsys_{n\rho}$ und Integritätsbereich $\Jdom_{n\rho}$ rationaler Funktionen. Existenz der Rationalbasis.}

Aus der Existenz der Rationalbasis der Körper $\Kfield_{n\rho}$ wird sich jetzt die Rationalbasis für beliebige Systeme rationaler und ganzer rationaler Funktionen ergeben. Wir ordnen diese Systeme so an, wie sie sukzessive durch die elementaren Operationen der Addition, Multiplikation und Division auseinander hervorgehen.

I. Es bezeichne, wie immer, $\Ssys_{n\rho}$ ein beliebiges System rationaler (oder ganzer rationaler) Funktionen von $n$ Unbestimmten, vom algebraischen Rang $\rho$. Die Größen aus $\Omega$ sind mit zum System gehörig gerechnet.

II. Das System $\Lsys_{n\rho}$ heißt \emph{lineare Schar}, wenn es die Bedingungen erfüllt:

1. $\Lsys_{n\rho}$ enthält neben $f(x)$ stets auch $c\cdot f(x)$, wo $c$ eine beliebige Größe aus $\Omega$;

2. $\Lsys_{n\rho}$ enthält neben $f(x)$ und $g(x)$ stets auch $f(x)+g(x)$.

III. Die lineare Schar $\Jdom_{n\rho}$ heißt \emph{Integritätsbereich} unter der weiteren Bedingung:

3. $\Jdom_{n\rho}$ enthält neben $f(x)$ und $g(x)$ stets auch $f(x)\cdot g(x)$.

IV. Der Integritätsbereich $\Kfield_{n\rho}$ heißt \emph{Körper} unter der weiteren Bedingung:

4. $\Kfield_{n\rho}$ enthält neben $f(x)$ und $g(x)$ --- wo $g(x)\ne0$ --- stets auch den Quotienten $f(x):g(x)$.

Die Bedingungen 1 bis 4 sind die in \S\ 1 für den Körper angegebenen.\srcfn{*)}{$f(x)$ und $g(x)$ können auch nullten Grades, d. h. Größen aus $\Omega$ sein.}

Diese \NFolio{6}{177}Bereiche sollen nun sukzessive auseinander hergeleitet werden.

a) Ein beliebiges System $\Ssys_{n\rho}$ wird zu einer linearen Schar $\Lsys_{n\rho}$ erweitert durch die Forderung:

$\Lsys_{n\rho}$ enthält neben $\Ssys_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich linear mit Koeffizienten aus $\Omega$ durch eine endliche Anzahl von Funktionen aus $\Ssys_{n\rho}$ darstellen lassen:
\[
h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\]
wobei $f_1(x)\cdots f_k(x)$ alle Funktionen aus $\Ssys_{n\rho}$, $c_1\cdots c_k$ alle Größen aus $\Omega$ durchlaufen.

Denn durch Hinzufügung rationaler Verbindungen von Funktionen des Systems bleibt der algebraische Rang eines Systems erhalten. $\Lsys_{n\rho}$ erfüllt die Bedingungen 1 und 2, ist also eine lineare Schar. Da ferner jede lineare Schar, die $\Ssys_{n\rho}$ enthält, nach 1 und 2 auch $\Lsys_{n\rho}$ enthält, ist $\Lsys_{n\rho}$ die kleinste $\Ssys_{n\rho}$ enthaltende lineare Schar.

b) Entsprechend entsteht aus einer linearen Schar $\Lsys_{n\rho}$ der kleinste enthaltende Integritätsbereich $\Jdom_{n\rho}$ durch die Forderung:

$\Jdom_{n\rho}$ enthält neben $\Lsys_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich als \emph{ganze rationale Verbindung} --- mit Koeffizienten aus $\Omega$ --- einer endlichen Anzahl von Funktionen aus $\Lsys_{n\rho}$, $f_1(x)\cdots f_k(x)$ darstellen lassen, wobei $f_1(x)\cdots f_k(x)$ alle Funktionen aus $\Lsys_{n\rho}$ durchlaufen.

c) Endlich entsteht aus einem Integritätsbereich $\Jdom_{n\rho}$ der kleinste enthaltende Körper $\Kfield_{n\rho}$ durch die Forderung: $\Kfield_{n\rho}$ enthält neben $\Jdom_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich als Quotienten zweier Funktionen aus $\Jdom_{n\rho}$ darstellen lassen.

Faßt man die drei Erweiterungen in einen Schritt zusammen, so kommt:

\emph{Jedes System $\Ssys_{n\rho}$ läßt sich zu einem kleinsten enthaltenden Körper $\Kfield_{n\rho}$ erweitern durch die Forderung:}

\emph{$\Kfield_{n\rho}$ enthält neben $\Ssys_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich als rationale Verbindung --- mit Koeffizienten aus $\Omega$ --- einer endlichen Anzahl von Funktionen aus $\Ssys_{n\rho}$, $f_1(x)\cdots f_k(x)$ darstellen lassen, wobei $f_1(x)\cdots f_k(x)$ alle Funktionen aus $\Ssys_{n\rho}$ durchlaufen.}

Aus der letzteren Tatsache ergibt sich unmittelbar die Existenz der Rationalbasis \NFolio{6}{178}für beliebige Bereiche:

Es sei $\Kfield_{n\rho}$ der kleinste $\Ssys_{n\rho}$ enthaltende Körper und eine Rationalbasis von $\Kfield_{n\rho}$ gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)&h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\end{array}
\]
Nach der Definition von $\Kfield_{n\rho}$ existieren Relationen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)&h_1(x)=\gamma_1(g_1(x)\cdots g_\lambda(x));\quad\ldots;\quad h_\sigma(x)=\gamma_\sigma(g_\mu(x)\cdots g_\nu(x)),
\end{array}
\]
wobei $\gamma_1\cdots\gamma_\sigma$ rationale Funktionen ihrer Argumente sind, und
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)&g_1(x)\cdots g_\lambda(x),\ldots,g_\mu(x)\cdots g_\nu(x)
\end{array}
\]
sämtlich zu $\Ssys_{n\rho}$ gehören. Wegen der Relationen (2) stellt neben (1) auch (3) eine Rationalbasis von $\Kfield_{n\rho}$ dar; wegen der Zugehörigkeit der Funktionen (3) zu $\Ssys_{n\rho}$ ist diese zugleich Rationalbasis von $\Ssys_{n\rho}$; wir haben also

\emph{Satz IV: Ein beliebiges System $\Ssys_{n\rho}$ von rationalen (oder ganzen rationalen) Funktionen besitzt eine aus einer endlichen Anzahl von Funktionen des Systems bestehende Rationalbasis vom algebraischen Rang $\rho$.}

Es sei nun speziell $\Lsys_{n\rho}$ eine lineare Schar und
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&g_1(x)\cdots g_\rho(x),\ g_{\rho+1}(x)\cdots g_\nu(x)
\end{array}
\]
eine Rationalbasis von $\Lsys_{n\rho}$. Seien etwa
\[
g_1(x)\cdots g_\rho(x)
\]
algebraisch unabhängig. Setzt man dann
\[
g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\]
so lassen sich die $c_i$ so als Zahlen aus $\Omega$ wählen, daß
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)&g_1(x)\cdots g_\rho(x),\ g(x)
\end{array}
\]
eine Rationalbasis des kleinsten enthaltenden Körpers $\Kfield_{n\rho}$ wird. Da aber $\Lsys_{n\rho}$ eine lineare Schar, gehört $g(x)$ zu $\Lsys_{n\rho}$ und (5) stellt eine Rationalbasis von $\Lsys_{n\rho}$ dar; d. h.

\emph{Satz V: Die Rationalbasis jeder linearen Schar $\Lsys_{n\rho}$ von rationalen (oder ganzen rationalen) Funktionen, also insonderheit die Rationalbasis jedes Integritätsbereichs $\Jdom_{n\rho}$ und jeden Körpers $\Kfield_{n\rho}$ läßt sich speziell so wählen, daß sie höchstens $\rho+1$ Funktionen enthält (und mindestens $\rho$).}

Die in \S\ 4 für den Körper gefundene Anzahlbeschränkung der Funktionen der Rationalbasis beruht also auf der Eigenschaft des Körpers, eine lineare Schar zu sein; während die Beschränkung auf $\rho$ Funktionen im Falle der Existenz der Minimalbasis alle Voraussetzungen des Körpers benutzt.

Es sei noch bemerkt, daß nach \S\ 3 (4) alle charakteristischen Eigenschaften der Systeme und kleinsten enthaltenden Systeme bei der Abbildung erhalten bleiben.

\section*{\S\ 8. Involutionsbasis der Integritätsbereiche $\Jdom_{n\rho}$ aus Polynomen.}

In \NFolio{6}{179}den folgenden Paragraphen handelt es sich um Systeme $\Ssys_{n\rho}$, deren Elemente ganze rationale Funktionen (Polynome) sind; zunächst um Integritätsbereiche $\Jdom_{n\rho}$ aus Polynomen. Für diese Bereiche $\Jdom_{n\rho}$ sollen vorerst Teilbarkeitsbegriffe festgelegt werden.

Es seien $F(x),G(x)$ zwei Polynome aus $\Jdom_{n\rho}$ und $L(x)$ ein gemeinsamer Teiler dieser Polynome, so daß man hat:
\[
F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\]
$L(x)$ heißt dann und nur dann \emph{gemeinsamer Teiler in $\Jdom_{n\rho}$}, wenn die drei Polynome $L(x),F_1(x),G_1(x)$ zu $\Jdom_{n\rho}$ gehören.

Zwei Polynome aus $\Jdom_{n\rho}$ heißen \emph{teilerfremd in $\Jdom_{n\rho}$}, wenn sie keinen gemeinsamen Teiler in $\Jdom_{n\rho}$ besitzen.

Sei $\Kfield_{n\rho}$ der kleinste $\Jdom_{n\rho}$ enthaltende Körper. Dann ergibt sich aus der Definition für jede Funktion aus $\Kfield_{n\rho}$ eine Darstellung:
\[
f(x)=F_1(x):F_2(x),
\]
wobei $F_1(x),F_2(x)$ zu $\Jdom_{n\rho}$ gehören und in $\Jdom_{n\rho}$ teilerfremd sind. Entsprechend lassen sich mehrere Funktionen aus $\Kfield_{n\rho}$ auf gemeinsamen Nenner in $\Jdom_{n\rho}$ bringen:
\[
f_1(x)=\frac{F_1(x)}{F(x)}\cdots f_k(x)=\frac{F_k(x)}{F(x)}.
\]
$F(x)$ heißt dann und nur dann \emph{ein kleinster gemeinsamer Nenner in $\Jdom_{n\rho}$}, wenn die Polynome aus $\Jdom_{n\rho}$: $F(x),F_1(x),\ldots,F_k(x)$ teilerfremd in $\Jdom_{n\rho}$ sind.

Eine solche Darstellung kann auf verschiedene Weise möglich sein, da in $\Jdom_{n\rho}$ im allgemeinen nicht die Gesetze der eindeutigen Zerlegbarkeit in irreduzible Funktionen gelten.

Wir untersuchen jetzt die Bedeutung der Involutionsbasis von $\Kfield_{n\rho}$ für $\Jdom_{n\rho}$, indem wir die Begriffe der Involutionsform und Involutionsbasis auf Integritätsbereiche übertragen. Es sei
\[
\begin{gathered}
\Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\]
eine Involutionsform von $\Kfield_{n\rho}$ und $G(x)$ ein kleinster gemeinsamer Nenner in $\Jdom_{n\rho}$ der Koeffizienten von $\Phi(z,u)$. Durch Multiplikation mit $G(x)$ geht $\Phi(z,u)$ in eine Form $\Psi(z,u)$ über, deren Koeffizienten Polynome aus $\Jdom_{n\rho}$ und in $\Jdom_{n\rho}$ teilerfremd sind:
\[
\begin{gathered}
G(x)\cdot\Phi(z,u)=\Psi(z,u)=G(x)z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{gathered}
\]

\emph{Jede Form $\Psi(z,u)$, die aus einer Involutionsform $\Phi(z,u)$ von $\Kfield_{n\rho}$ durch Multiplikation mit einem Polynom aus $\Jdom_{n\rho}$ hervorgeht derart, daß die Koeffizienten von $\Psi(z,u)$ Polynome aus $\Jdom_{n\rho}$ und in $\Jdom_{n\rho}$ teilerfremd sind, soll als eine Involutionsform von $\Jdom_{n\rho}$ und die Koeffizienten von $\Psi(z,u)$ sollen als eine zugehörige Involutionsbasis bezeichnet werden.}

Zunächst \NFolio{6}{180}ist aus der Bedeutung der Involutionsbasis von $\Kfield_{n\rho}$ klar, daß jede Involutionsbasis von $\Jdom_{n\rho}$ zugleich Rationalbasis ist. Zur weiteren Untersuchung betrachten wir einen Abbildungsbereich $\Jdom^*_{\rho\rho}$, für dessen kleinsten enthaltenden Körper $\Kfield^*_{\rho\rho}$ die irreduzible Gleichung mit der Nullstelle
\[
z=u_1x_1+\cdots+u_\rho x_\rho
\]
durch $\Phi^*(z,u)=0$ gegeben ist.

Nach \S\ 5 stellen die Koeffizienten von
\[
\begin{gathered}
\Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\]
die symmetrischen Elementarfunktionen der in bezug auf $\Kfield^*_{\rho\rho}$ konjugierten Größenreihen
\[
x,\ x^{(1)}\cdots x^{(i-1)}
\]
dar. Sei $F^*(x)$ ein beliebiges Polynom aus $\Kfield^*_{\rho\rho}$, so folgt wegen
\[
F^*(x)=\frac1i\left(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\right),
\]
daß $F^*(x)$ eine ganze symmetrische Funktion dieser Größenreihen ist; und sich folglich als ganze rationale Verbindung der symmetrischen Elementarfunktionen, d. h. der Funktionen
\[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
\]
ausdrücken läßt. Ist nun
\[
\begin{gathered}
G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)=G^*(x)z^i+
\sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\]
eine Involutionsform von $\Jdom^*_{\rho\rho}$, so wird demnach jedes Polynom aus $\Kfield^*_{\rho\rho}$, also insbesondere jedes Polynom aus $\Jdom^*_{\rho\rho}$, eine ganze rationale Verbindung der Quotienten
\[
G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\]

Unter Berücksichtigung des Übertragungsprinzips ergibt sich so

\emph{Satz VI: Zu jedem Integritätsbereich aus Polynomen $\Jdom_{n\rho}$ existiert mindestens eine ausgezeichnete Rationalbasis, die Involutionsbasis derart, daß in der rationalen Darstellung aller Polynome aus $\Jdom_{n\rho}$ durch die Funktionen der Involutionsbasis nur die Potenz einer festen Funktion (des höchsten Koeffizienten der zugehörigen Involutionsform) im Nenner auftritt.}

\section*{\protect\NFolio{6}{181}\S\ 9. Relativ-ganze Bereiche $\Gdom_{n\rho}$ aus Polynomen.}

Wir betrachten im folgenden spezielle Integritätsbereiche aus Polynomen, die eine Zwischenstufe zwischen Integritätsbereich und Körper bilden.

Ein Integritätsbereich aus Polynomen $\Gdom_{n\rho}$ heißt \glqq{}relativ-ganzer Bereich\grqq{} unter der Bedingung:

\emph{4a) $\Gdom_{n\rho}$ enthält neben $F(x)$ und $G(x)$ --- wo $G(x)\ne0$ --- stets dann und nur dann den Quotienten $F(x):G(x)$, wenn dieser Quotient ganz in den Unbestimmten, also ein Polynom ist.}

Es ist zunächst die Identität der relativ-ganzen Bereiche mit der Gesamtheit der Polynome eines Körpers $\Kfield_{n\sigma}$ ($\sigma\ge \rho$) rationaler Funktionen nachzuweisen.

Sei $\Kfield_{n\rho}$ der kleinste $\Gdom_{n\rho}$ enthaltende Körper. Für jede Funktion $f(x)$ aus $\Kfield_{n\rho}$ gilt eine Darstellung als Quotient zweier Polynome aus $\Gdom_{n\rho}$:
\[
f(x)=F_1(x):F_2(x),
\]
wobei auch Polynome nullten Grades zugelassen sind. Sobald $f(x)$ ein Polynom wird, gehört es nach Bedingung 4a) zu $\Gdom_{n\rho}$ und da $\Gdom_{n\rho}$ auch keine weiteren Polynome enthalten kann, ist \emph{jeder relativ-ganze Bereich $\Gdom_{n\rho}$ identisch mit der Gesamtheit der Polynome des kleinsten enthaltenden Körpers.}

Sei umgekehrt $\Kfield_{n\sigma}$ ein beliebiger Körper rationaler Funktionen (also nicht kleinster enthaltender eines gegebenen Systems) und sei $\mathfrak J$ die Gesamtheit der in $\Kfield_{n\sigma}$ enthaltenen Polynome. $\mathfrak J$ erfüllt die Bedingungen 1, 2, 3 des Integritätsbereichs und Bedingung 4a), ist also relativ-ganzer Bereich; d. h. \emph{die Gesamtheit der in einem Körper $\Kfield_{n\sigma}$ enthaltenen Polynome bildet einen relativ-ganzen Bereich $\Gdom_{n\rho}$ ($\rho\le\sigma$).}\srcfn{*)}{Es kann auch $\rho=0$ sein; d. h. die Gesamtheit der Polynome aus $\Kfield_{n\sigma}$ aus dem Koeffizientenbereich $\Omega$ bestehen.}

Wir zeigen ferner die Identität der relativ-ganzen Bereiche mit den von Hilbert eingeführten \glqq{}Integritätsbereichen aus relativ-ganzen Funktionen.\grqq{}\srcfn{**)}{D. Hilbert: Mathematische Probleme. Vortrag Paris 1900. Problem 14 (Göttinger Nachrichten 1900).}

Es sei
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1(x)\cdots G_k(x)
\end{array}
\]
eine Rationalbasis von $\Gdom_{n\rho}$; nach den Bedingungen 1, 2, 3, 4a gehört jede rationale Verbindung der Polynome (1), die ganz in den Unbestimmten, also ein Polynom wird, zu $\Gdom_{n\rho}$. Da umgekehrt auch jedes Polynom aus $\Gdom_{n\rho}$ \NFolio{6}{182}sich nach dem Begriff der Rationalbasis rational durch die Polynome (1) ausdrücken läßt, ist $\Gdom_{n\rho}$ \emph{identisch mit der Gesamtheit derjenigen rationalen Verbindungen der Polynome (1), die ganz in den Unbestimmten, also Polynome sind.} Wir haben die von der speziellen Rationalbasis ausgehende Definition Hilberts, während unsere Definition nur abstrakte Eigenschaften des Bereichs benutzt.

Für relativ-ganze Bereiche vereinfacht sich die in \S\ 8 für allgemeine Integritätsbereiche gegebene Definition eines gemeinsamen Teilers:

Seien $F(x),G(x)$ zwei Polynome aus $\Gdom_{n\rho}$ und $L(x)$ ein gemeinsamer Teiler dieser Polynome. $L(x)$ heißt dann und nur dann ein \emph{gemeinsamer Teiler in $\Gdom_{n\rho}$}, wenn $L(x)$ zu $\Gdom_{n\rho}$ gehört.

Denn die Zugehörigkeit der Quotienten $F(x):L(x)$, $G(x):L(x)$ folgt dann aus der Bedingung 4a).

Eine wesentliche Eigenschaft der relativ-ganzen Bereiche ist ferner, daß sich der Begriff des \glqq{}Algebraisch-ganzen in bezug auf $\Gdom_{n\rho}$\grqq{} genau so an einer beliebigen Gleichung definieren läßt, wie dies in bezug auf algebraische Zahlkörper oder auf den Körper $\Omega(x_1\cdots x_n)$ bekannt ist.

\emph{Definition V: Eine Größe $\xi$ heißt algebraisch-ganz in bezug auf $\Gdom_{n\rho}$ --- oder auch relativ-algebraisch-ganz ---, wenn sie irgendeiner Gleichung genügt, deren höchster Koeffizient die Einheit, deren übrige Polynome aus $\Gdom_{n\rho}$ sind.}

Es möge nämlich die relativ-algebraisch-ganze Größe $\xi$ etwa der Gleichung
\[
L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0
\]
genügen. $L(z)$ ist durch die in bezug auf den kleinsten enthaltenden Körper $\Kfield_{n\rho}$ irreduzible ganze Funktion
\[
M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x)
\]
teilbar. Aus dieser Teilbarkeit folgt aber nach der bekannten Erweiterung des Gaußschen Satzes\srcfn{*)}{Vgl. etwa J. König: Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, B. G. Teubner, 1903), Kap. IX, \S\ 2 oder Weber (kleine Ausgabe), \S\ 20.}, daß die rationalen Funktionen $H_1(x)\cdots H_\mu(x)$ Polynome aus $\Kfield_{n\rho}$ sind, und also zu $\Gdom_{n\rho}$ gehören. Damit ist die Definition der relativ-algebraisch-ganzen Größe $\xi$ an der irreduziblen Gleichung gewonnen. Insbesondere ist jedes Polynom $F(x)$ aus $\Gdom_{n\rho}$ auch algebraisch-ganz in bezug auf $\Gdom_{n\rho}$, da es der Gleichung $z-F(x)=0$ genügt.

Weiter sei erwähnt, daß zu einem Integritätsbereich $\Jdom_{n\rho}$ aus Polynomen analog wie der kleinste enthaltende Körper auch der kleinste enthaltende relativ-ganze Bereich $\Gdom_{n\rho}$ definiert ist durch die Forderung:

$\Gdom_{n\rho}$ enthält neben $\Jdom_{n\rho}$ alle Polynome $H(x)$ und nur diese, die sich als Quotienten zweier Polynome aus $\Jdom_{n\rho}$ darstellen lassen.

Aus dieser Definition folgt weiter: Aus jeder Involutionsform \NFolio{6}{183}und Involutionsbasis von $\Jdom_{n\rho}$ entsteht eine zugehörige von $\Gdom_{n\rho}$ dadurch, daß höchstens ein gemeinsamer Teiler in $\Gdom_{n\rho}$ aller Polynome der Basis abzuspalten ist.

Denn $\Jdom_{n\rho}$ und $\Gdom_{n\rho}$ besitzen denselben kleinsten enthaltenden Körper $\Kfield_{n\rho}$; und jede Involutionsform von $\Jdom_{n\rho}$ entsteht aus einer Involutionsform von $\Kfield_{n\rho}$ durch Multiplikation mit einem Polynom aus $\Jdom_{n\rho}$; besitzt also Koeffizienten aus $\Gdom_{n\rho}$, die aber in $\Gdom_{n\rho}$ einen gemeinsamen Teiler haben können.\srcfn{*)}{Z. B. ergibt sich für den aus allen ganzen rationalen Verbindungen von $x_1^2$ und $x_1x_2$ bestehenden Integritätsbereich $\Jdom_{22}$ als Involutionsform:
\[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\]
Da $x_1^2$ zu $\Jdom_{22}$, also umsomehr zu dem kleinsten enthaltenden relativ-ganzen Bereiche $\Gdom_{22}$ gehört und folglich gemeinsamer Teiler in $\Gdom_{22}$ ist, ergibt sich als Involutionsform von $\Gdom_{22}$:
\[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

Schließlich sei bemerkt, daß der \emph{Abbildungsbereich} eines relativ-ganzen Bereichs $\Gdom_{n\rho}$, der nach \S\ 7 wieder ein Integritätsbereich $\Jdom^*_{\rho\rho}$ aus Polynomen ist, nicht notwendig relativ-ganzer Bereich zu sein braucht. Denn sind $F(x)$ und $G(x)$ zwei Polynome aus $\Gdom_{n\rho}$, deren Quotient kein Polynom ist und folglich nicht zu $\Gdom_{n\rho}$ gehört, so gehört auch der Quotient $F^*(x):G^*(x)$ nicht zu $\Jdom^*_{\rho\rho}$. Dieser durch Spezialisierung einiger Unbestimmten entstehende Quotient kann aber sehr wohl ein Polynom sein, und für $\Jdom^*_{\rho\rho}$ ist dann Bedingung 4a) nicht erfüllt.\srcfn{**)}{Bestehe $\Gdom_{32}$ z. B. aus allen Polynomen, die rationale Verbindungen von $F=x_1^2x_2$, $G=x_1^2(1+x_3)$ sind. Die zulässige Spezialisierung $x_3=0$ gibt $F^*:G^*=x_2$, während $F:G$ kein Polynom ist. $\Jdom^*_{22}$ ist also kein relativ-ganzer Bereich.}

\section*{\S\ 10. Relativ-ganze Bereiche erster Art und ihre Integritätsbasis.}

Der in \S\ 9 (Definition V) eingeführte Begriff des \glqq{}Relativ-algebraisch-Ganzen\grqq{} gestattet es, eine Klasse von relativ-ganzen Bereichen anzugeben, die endliche Integritätsbereiche sind; und damit eine von D. Hilbert aufgeworfene Frage (Math. Probleme, Probl. 14) wenigstens für diese Klasse positiv zu beantworten. Wir geben die

\emph{Definition VI: Eine endliche Anzahl von Polynomen aus $\Ssys_{n\rho}$ heißt Integritätsbasis, wenn sich jedes Polynom aus $\Ssys_{n\rho}$ als ganze rationale Verbindung dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus $\Omega$. Ein Integritätsbereich aus Polynomen, der eine Integritätsbasis besitzt, heißt endlicher Integritätsbereich.}

Die zu betrachtende Klasse von relativ-ganzen Bereichen, für die sich die Involutionsbasis als Integritätsbasis erweisen wird, bezeichnen wir als relativ-ganze Bereiche erster Art nach der

\emph{Definition VII: Ein relativ-ganzer Bereich $\Gdom_{n\rho}$ heißt erster Art, wenn er als Abbildungsbereich einen relativ-ganzen Bereich $\Gdom^*_{\rho\rho}$ besitzt derart, daß jedes beliebige Polynom von $x_1\cdots x_\rho$ (mit Koeffizienten aus $\Omega$) algebraisch ganz von $\Gdom^*_{\rho\rho}$ abhängt.}

Nach \NFolio{6}{184}dieser Definition hängen nämlich die Unbestimmten $x_1\cdots x_\rho$ und folglich auch die Linearform $u(x)=u_1x_1+\cdots+u_\rho x_\rho$ algebraisch ganz von $\Gdom^*_{\rho\rho}$ ab. Die irreduzible ganze Funktion mit der Nullstelle $z=u(x)$ --- die Involutionsform des kleinsten enthaltenden Körper $\Kfield^*_{\rho\rho}$ --- besitzt also als höchsten Koeffizienten die Einheit, als weitere Koeffizienten Polynome aus $\Gdom^*_{\rho\rho}$, ist daher gleichzeitig Involutionsform von $\Gdom^*_{\rho\rho}$ und es kann in $\Gdom^*_{\rho\rho}$ keine weitere Involutionsform existieren. Nach dem Übertragungsprinzip besitzt also auch $\Gdom_{n\rho}$ eine Involutionsform, deren höchster Koeffizient die Einheit ist; und da nach Satz VI in der rationalen Darstellung aller Polynome aus $\Gdom_{n\rho}$ durch die zugehörige Involutionsbasis nur dieser höchste Koeffizient in den Nenner tritt, wird die Involutionsbasis Integritätsbasis; d. h.

\emph{Satz VII. Jeder relativ-ganze Bereich erster Art ist endlicher Integritätsbereich; die Integritätsbasis ist gegeben durch die aus dem charakterisierenden Abbildungsbereich gewonnene Involutionsbasis. Insbesondere ist die Integritätsbasis der relativ-ganzen Bereiche erster Art $\Gdom_{\rho\rho}$ durch die eindeutig definierte Involutionsbasis von $\Gdom_{\rho\rho}$ gegeben.}

Wir geben noch ein Kriterium für relativ-ganze Bereiche erster Art. Sei $\Gdom_{n\rho}$ erster Art und eine Integritätsbasis von $\Gdom_{n\rho}$ gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& F_1(x),F_2(x),\ldots,F_k(x).
\end{array}
\]
Dann existieren nach einem Hilbertschen Hilfssatz\srcfn{*)}{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), \S\ 1. (Der dort nur für homogene Polynome ausgesprochene Hilfssatz gilt ebenso für inhomogene.)} $\rho$ algebraisch unabhängige Polynome aus $\Gdom_{n\rho}$:
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x),G_2(x),\ldots,G_\rho(x)
\end{array}
\]
derart, daß die Polynome (1) und mithin jedes Polynom aus $\Gdom_{n\rho}$ algebraisch ganz von den Polynomen (2) abhängt. Das Gleiche gilt für jedes Polynom des Abbildungsbereichs $\Gdom^*_{\rho\rho}$ in bezug auf die entsprechenden Polynome:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\end{array}
\]

Nach Definition VII hängt also auch jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch ganz von den Polynomen (3) ab.

Es enthalte nun umgekehrt ein Abbildungsbereich $\Jdom^*_{\rho\rho}$ eines beliebigen relativ-ganzen \NFolio{6}{185}Bereichs $\Gdom_{n\rho}$ $\rho$ Polynome (3), von denen jedes Polynom von $x_1\rcdots x_\rho$ algebraisch ganz abhängt. Dann zeigen wir, daß daraus $\Jdom^*_{\rho\rho}$ sich als relativ-ganzer Bereich $\Gdom^*_{\rho\rho}$ ergibt, und weiter, daß $\Gdom^*_{\rho\rho}$ und folglich $\Gdom_{n\rho}$ erster Art sind.

In der Tat sei $F^*(x)$ ein Polynom aus dem kleinsten $\Jdom^*_{\rho\rho}$ enthaltenden Körper $\Kfield^*_{\rho\rho}$, das also nach Voraussetzung algebraisch-ganz von den Polynomen (3) abhängt. Da die entsprechende Funktion aus $\Kfield_{n\rho}$ dann algebraisch-ganz von $\rho$ Polynomen aus $\Gdom_{n\rho}$ abhängt, ist sie ein Polynom $F(x)$ und gehört folglich zu $\Gdom_{n\rho}$; somit gehört $F^*(x)$ zu $\Jdom^*_{\rho\rho}$. Der Abbildungsbereich $\Jdom^*_{\rho\rho}$ enthält also alle Polynome von $\Kfield^*_{\rho\rho}$, ist relativ-ganzer Bereich $\Gdom^*_{\rho\rho}$. Für $\Gdom^*_{\rho\rho}$ und daher auch für $\Gdom_{n\rho}$ folgt aber nach Definition V und VII aus der Voraussetzung unmittelbar, daß sie erster Art sind, d. h.

\emph{Die relativ-ganzen Bereiche erster Art $\Gdom_{n\rho}$ sind dadurch charakterisiert, daß in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ $\rho$ Polynome existieren, von denen jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch ganz abhängt. Der Abbildungsbereich ergibt sich aus dieser Voraussetzung als relativ-ganzer Bereich.}\srcfn{*)}{Z. B. ergibt in dem in der Schlußanmerkung zu \S\ 9 erwähnten Bereich $\Gdom_{32}$ die zulässige Spezialisierung $x_1=1$ die beiden Polynome $F^*=x_2$, $G^*=1+x_3$, von denen jedes beliebige Polynom von $x_2,x_3$ algebraisch-ganz abhängt. $\Gdom_{32}$ ist somit erster Art und zwar mit $F(x)$ und $G(x)$ als Integritätsbasis.}

\section*{\S\ 11. Hilfssatz über algebraisch-ganze Abhängigkeit.}

Wir geben nunmehr ein Kriterium dafür, daß jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch ganz von $\rho$ Polynomen von $x_1\rcdots x_\rho$
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x)
\end{array}
\]
abhängt.

Sind die Polynome (1) speziell homogene Formen, so verschwinden für jedes spezielle Wertsystem, das (1) zum Verschwinden bringt, gleichzeitig auch alle algebraisch-ganz abhängigen Formen; also insbesondere auch $x_1\rcdots x_\rho$.

Die Formen (1) können also für kein Wertsystem außer
\[
x_1=0,\ldots,x_\rho=0
\]
verschwinden; ihre Resultante muß von Null verschieden sein.

Umgekehrt \NFolio{6}{186}ist diese Bedingung auch hinreichend und läßt eine Erweiterung auf inhomogene Polynome zu nach dem

\emph{Hilfssatz: Eine hinreichende Bedingung dafür, daß jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch-ganz von $\rho$ Polynomen von $x_1\rcdots x_\rho$
\[
\tag{1} G_1^*(x)\rcdots G_\rho^*(x)
\]
abhängt, ist das Nichtverschwinden der nach $x_1\rcdots x_\rho$ genommenen Resultante der Glieder höchster Dimension}
\[
H_1^*(x)\rcdots H_\rho^*(x)
\]
\emph{der Polynome (1):}
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& \displaystyle R_0=\left[\begin{array}{c} H_1^*\rcdots H_\rho^*\\ x_1\rcdots x_\rho\end{array}\right]\ne0.
\end{array}
\]
\emph{Für homogene Formen (1) ist die Bedingung (2) notwendig.}\srcfn{*)}{Zur Resultantentheorie vgl. F. Mertens, Zur Theorie der Elimination (I. u. II. Teil), Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. Abt. IIa, Bd. 108 (1899). (Teilweise wiedergegeben bei J. König, Theorie d. algebr. Größen, Kap. VI).}

Zum Beweise bilden wir die Polynome
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \begin{gathered}
\bar G_1^*(x)=G_1^*(x)-\lambda_1,\ldots,\bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
\bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\end{array}
\]
wo $\lambda_1\rcdots\lambda_\rho,\mu$ Unbestimmte, $\Phi^*(x)$ ein beliebiges Polynom von $x_1\rcdots x_\rho$ bedeuten. Die Resultante der Polynome (3) nach $x_1\rcdots x_\rho,1$\srcfn{**)}{D. h. die homogene Resultante nach $x_1\rcdots x_\rho x_0$, wenn man die Polynome (3) mittels einer weiteren Unbestimmten $x_0$ homogenisiert, so daß der Grad in den $x$ erhalten bleibt.} sei gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)& \displaystyle R(\lambda,\mu)=\left[\begin{array}{cc} \bar G_1^*\rcdots \bar G_\rho^*\bar\Phi^*\\ x_1\rcdots x_\rho\quad 1\end{array}\right];
\end{array}
\]
sie ist eine ganze rationale Funktion von $\lambda_1\rcdots\lambda_\rho,\mu$. Nun läßt sich nach F. Mertens in der Entwicklung von (4) nach Potenzen von $\mu$ der höchste Koeffizient explizit angeben\srcfn{***)}{A. a. O. \S\ 3 (Beweis von Satz I) und explizit \S\ 6 (Bestimmung des Inbegriffs aller Glieder der Resultante $R$, welche ein gegebenes Potenzprodukt $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ als Faktor enthalten). In unserem Fall ist $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, $a_{\sigma\sigma}=(-\mu)$ gesetzt. Wiedergegeben bei König, Kap. VI, \S\ 9.}; es wird
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)& (-1)^\tau\cdot R(\lambda,\mu)=R_0^\sigma\cdot\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\end{array}
\]
wo $A_1(\lambda)\rcdots A_\tau(\lambda)$ ganze ganzzahlige Funktionen von $\lambda_1\rcdots\lambda_\rho$ und den Koeffizienten der Polynome (3) bedeuten. Diese Entwicklung zeigt vorerst, daß unter der Annahme (2) $R_0\ne0$ auch $R(\lambda,\mu)$ nicht identisch verschwinden kann. Die Identität in $x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$:
\[
R(\lambda,\mu)\equiv0\pmod{\bar G_1^*(x),\ldots,\bar G_\rho^*(x),\bar\Phi^*(x)}
\]
geht ferner durch die Substitution:
\[
\lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x)
\]
über in:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle R(G_i^*(x),\Phi^*(x))=R_0^\sigma\cdot\Phi^{*\tau}(x)+A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots\\
& \displaystyle\qquad +A_\tau(G_i(x))=0,
\end{array}
\]
womit der Hilfssatz bewiesen ist, da $R_0$ nach Annahme eine Zahl aus $\Omega$.

\section*{\S\ 12. Die Integritätsbasis der regulären Systeme $\Ssys_{n\rho}$ aus Polynomen.}

Der Hilfssatz \NFolio{6}{187}des \S\ 11 liefert zusammen mit dem Schluß von \S\ 10 unmittelbar die Tatsache:

\emph{Existieren in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ von $\Gdom_{n\rho}$ $\rho$ Polynome derart, daß die homogene Resultante der Glieder höchster Dimension nicht identisch verschwindet --- $R_0\ne0$ --- so ist $\Gdom_{n\rho}$ erster Art und folglich endlicher Integritätsbereich, mit der Involutionsbasis als Integritätsbasis.}

Die Bedingung $R_0\ne0$ läßt nun vermöge des Hilfssatzes einen zweiten, wesentlich von D. Hilbert angegebenen Existensbeweis der Integritätsbasis zu\srcfn{*)}{Über die vollen Invariantensysteme, \S\ 2. Bei Hilbert handelt es sich unter Voraussetzung der anderweitig gewonnenen Existenz der Integritätsbasis des Invariantenkörpers nur um eine Deutung dieser Basis durch das Kroneckersche Fundamentalsystem der algebraisch-ganzen Größen eines Körpers.}, der zwar nicht die Involutionsbasis als solche erkennen läßt, dafür aber gleichmäßig für alle Systeme $\Ssys_{n\rho}$ mit der angegebenen Eigenschaft gilt.

Seien nämlich die $\rho$ Polynome aus $\Ssys^*_{\rho\rho}$, für die $R_0\ne0$ und die folglich algebraisch unabhängig sind, gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x).
\end{array}
\]
Nach dem Hilfssatz ist jedes beliebige Polynom von $x_1\rcdots x_\rho$, also insbesondere auch jedes Polynom des kleinsten $\Ssys^*_{\rho\rho}$ enthaltenden Körpers $\Kfield^*_{\rho\rho}$ algebraisch-ganz von den Polynomen (1) abhängig. Entsprechen diesen daher in $\Ssys_{n\rho}$ die Polynome:
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x)\rcdots G_\rho(x),
\end{array}
\]
so ist nach dem Übertragungsprinzip jedes Polynom des kleinsten $\Ssys_{n\rho}$ enthaltenden Körpers $\Kfield_{n\rho}$, mithin insonderheit jedes Polynom aus $\Ssys_{n\rho}$, algebraisch-ganz von den Polynomen (2) abhängig. Umgekehrt ist auch jede Funktion aus $\Kfield_{n\rho}$, die algebraisch-ganz von den Polynomen (2) abhängt, ein Polynom. Betrachtet man daher (nach \S\ 4) $\Kfield_{n\rho}$ als algebraischen Körper über $\Omega(G_1\rcdots G_\rho)$, so ist die Gesamtheit der Polynome aus $\Kfield_{n\rho}$ --- der relativ-ganze Bereich $\Gdom_{n\rho}$ --- identisch mit den algebraisch-ganzen \NFolio{6}{188}Größen dieses Körpers. Es sei $G(x)$ ein Polynom aus $\Kfield_{n\rho}$, das (2) zu einer Rationalbasis ergänzt, und $D(x)$ die Diskriminante der irreduzibeln Gleichung $k$ten Grades, der $G(x)$ in bezug auf $\Omega(G_1\rcdots G_\rho)$ genügt. Dann läßt jedes Polynom aus $\Kfield_{n\rho}$, insonderheit jedes Polynom $F(x)$ aus $\Ssys_{n\rho}$, als algebraisch-ganze Größe die Darstellung zu:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \displaystyle F(x)=\frac{\Gamma_1(G_i)\cdot G(x)^{k-1}+\Gamma_2(G_i)\cdot G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\end{array}
\]

Es durchlaufe nun $F(x)$ alle Polynome aus $\Ssys_{n\rho}$; dann zeigt die Anwendung des Hilbertschen Theorems I von der Modulbasis (Math. Ann. 36) auf das aus den zugehörigen Funktionen $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$ zu bildende System die Existenz einer endlichen Anzahl von Polynomen aus $\Ssys_{n\rho}$:
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)& F_1(x),F_2(x),\ldots,F_\lambda(x)
\end{array}
\]
derart, daß jedes Polynom aus $\Ssys_{n\rho}$ eine Darstellung zuläßt:
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)& F(x)=A_1(G_i)F_1(x)+A_2(G_i)\cdot F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\end{array}
\]
wo $A_1\rcdots A_\lambda$ Polynome der $G_i(x)$ bedeuten. Die Polynome (2) und (4) bilden somit eine Integritätsbasis von $\Ssys_{n\rho}$; d. h.

\emph{Satz VIII: Existieren in einem Abbildungssystem $\Ssys^*_{\rho\rho}$ des Systems aus Polynomen $\Ssys_{n\rho}$ $\rho$ Polynome derart, daß die Resultante der Glieder höchster Dimension nicht identisch verschwindet --- $R_0\ne0$ ---, so besitzt $\Ssys_{n\rho}$ eine Integritätsbasis.}

Dieser Satz läßt noch eine leichte Verallgemeinerung zu. Es genügt, daß die $\rho$ Polynome (1), für die $R_0\ne0$, dem kleinsten $\Ssys^*_{\rho\rho}$ enthaltenden Integritätsbereich $\Jdom^*_{\rho\rho}$ angehören. In der Tat zeigen die zu Satz VIII führenden Schlüsse, daß auch dann noch die Darstellung (5) gilt. Nun läßt aber nach der Definition sich jedes Polynom $L(x)$ des kleinsten enthaltenden Integritätsbereichs $\Jdom_{n\rho}$ ganz und rational durch eine endliche Anzahl von --- mit $L(x)$ sich ändernden --- Polynomen aus $\Ssys_{n\rho}$ darstellen, und es existieren somit $\sigma$ Polynome aus $\Ssys_{n\rho}$
\[
\begin{array}{@{}l@{\quad}c@{}}
(6)& K_1(x),K_2(x),\ldots,K_\sigma(x)
\end{array}
\]
derart, daß die Polynome $G_i(x)$ ganze rationale Verbindungen von (6) werden. Durch (6) und (4) ist somit eine Integritätsbasis gegeben. Unter Einführung von:

\emph{Definition VIII: Ein System $\Ssys_{n\rho}$ von Polynomen heißt regulär, wenn in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ des kleinsten enthaltenden Integritätsbereichs $\rho$ Polynome existieren derart, daß die Resultante der Glieder höchster Dimension nicht identisch verschwindet --- $R_0\ne0$ ---}

gilt somit:

\emph{Satz IX: Jedes reguläre System $\Ssys_{n\rho}$ aus Polynomen besitzt eine Integritätsbasis.}\srcfn{*)}{Daß es nichtreguläre Systeme ohne Integritätsbasis gibt, hat Hilbert an einem Beispiel gezeigt (Gött. Nachr. 1891, S. 233). Noch etwas einfacher ist das folgende:
\[
\Ssys_{22}=x_1,
x_1x_2,
x_1x_2^2,
\ldots,
x_1x_2^\nu
\ldots\quad\text{in inf.}
\]
Die Existenz der Integritätsbasis wäre hier gleichbedeutend mit der Existenz einer ganzen positiven Zahl $\nu$, so daß die Identitäten bestehen:
\[
x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\cdots(x_1x_2^\nu)^{i_\nu}.
\qquad(\sigma=1,2,\ldots).
\]
Das Vergleichen der Dimension in $x_1,x_2$ führt aber schon für $\sigma=1$ zu den beiden Bedingungsgleichungen für die Exponenten:
\[
1=i_0+i_1+i_2+\cdots+i_\nu,
\qquad
\nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\]
die ersichtlich keine Lösung in nichtnegativen ganzen Zahlen haben. $\Ssys_{22}$ besitzt also keine Integritätsbasis.}

Wir geben noch, analog wie in \S\ 5 für die Involution, eine geometrische \NFolio{6}{189}Deutung der regulären Systeme. Dazu betrachten wir, wie dort in (7), das Gleichungssystem
\[
\begin{array}{@{}l@{\quad}c@{}}
(7)& L^*(x)-L^*(\xi)=0,
\end{array}
\]
wobei $L^*(x)$ alle Polynome aus $\Jdom^*_{\rho\rho}$ durchlaufe. Homogenisiert man mittelst $x_0,\xi_0$, so möge (7) in das Gleichungssystem zwischen homogenen Formen übergehen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(8)& \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\end{array}
\]
wobei, wenn $H^*(x)$ die Glieder höchster Dimension von $L^*(x)$ bezeichnet, die Beziehung besteht:
\[
\begin{array}{@{}l@{\quad}c@{}}
(9)& H^*(x)\equiv M^*(x)\ \text{mod.}\ x_0.
\end{array}
\]

Als \emph{Fundamentalpunkte} von $\Jdom^*_{\rho\rho}$ bezeichnen wir (vgl. \S\ 5, Anmerkung) die von $x$ unabhängigen --- also von den zu $x$ konjugierten Reihen verschiedenen --- Lösungen von (8). Fundamentalpunkte sind also die von $\xi_1=0,\ldots,\xi_\rho=0$ verschiedenen Wertesysteme, für die gleichzeitig gilt:
\[
\xi_0^m=0,
\qquad M^*(\xi)=0
\]
oder wegen (9):
\[
\xi_0=0,
\qquad H^*(\xi)=0.
\]

Existieren nun $\rho$ Formen $H^*(\xi)$, für die $R_0\ne0$, die also kein gemeinsames Lösungssystem besitzen, so kann $\Jdom^*_{\rho\rho}$ keinen Fundamentalpunkt besitzen. Besteht speziell $\Ssys^*_{\rho\rho}$ aus homogenen Formen, so kann bei $R_0\ne0$ auch $\Ssys^*_{\rho\rho}$ keinen Fundamentalpunkt besitzen, da dieser zugleich Fundamentalpunkt von $\Jdom^*_{\rho\rho}$ wäre. Es gilt aber auch das Umgekehrte. Dazu betrachten wir das aus \NFolio{6}{190}der Gesamtheit der Formen $H^*(x)$ gebildete System $\Jdom(H^*)$, das wieder einen Integritätsbereich bildet.

Aus dem Hilbertschen Theorem I von der Modulbasis und dem Hilbertschen Hilfssatz (vgl. \S\ 10, Zitat) folgt deshalb die Existenz von $\rho$ Formen aus $\Jdom(H^*)$, deren Verschwinden das Verschwinden aller Formen aus $\Jdom(H^*)$ zur Folge hat. Besitzt nun $\Jdom^*_{\rho\rho}$ keinen Fundamentalpunkt, so können diese $\rho$ Formen nicht gleichzeitig verschwinden, ihre Resultante $R_0\ne0$.

Es gilt also:

\emph{Die regulären Systeme $\Ssys_{n\rho}$ aus Polynomen sind dadurch charakterisiert, daß ein Abbildungsbereich $\Jdom^*_{\rho\rho}$ des kleinsten enthaltenden Integritätsbereichs keinen Fundamentalpunkt besitzt. Bei regulären Systemen $\Ssys^*_{\rho\rho}$ aus homogenen Formen besitzt schon das System selbst keinen Fundamentalpunkt.}\srcfn{*)}{Das in der vorigen Anmerkung angegebene nichtreguläre System $\Ssys_{22}$ besitzt den Fundamentalpunkt:
\[
\xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{\S\ 13. Beispiele von relativ-ganzen Bereichen erster Art und von regulären Systemen.}

1. Als erstes Beispiel eines relativ-ganzen Bereichs erster Art $\Gdom_{nn}$ betrachten wir die \emph{Gesamtheit der Polynome von $x_1\rcdots x_n$, die eine gegebene Permutationsgruppe $G$ gestatten} --- also die Gesamtheit der Polynome eines Lagrangeschen Gattungsbereiches. Da $x_1\rcdots x_n$ vermöge der Identität
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0\quad(k=1,2,\ldots,n)
\end{array}
\]
algebraisch ganz von den zu $\Gdom_{nn}$ gehörigen symmetrischen Elementarfunktionen, also nach Definition V algebraisch ganz von $\Gdom_{nn}$ abhängen, ist $\Gdom_{nn}$ erster Art. $\Gdom_{nn}$ bildet ferner als Bereich erster Art, da seine Elemente homogene Formen und $n=\rho$ ist, (nach \S\ 10 Schluß) ein reguläres System. In der Tat kann wegen (1) die Resultante $R_0$ der symmetrischen Elementarfunktionen nicht identisch verschwinden; $R_0$ berechnet sich nach den Rechnungsregeln der Resultantentheorie zu $\pm1$. Die \emph{Involutionsform} von $\Gdom_{nn}$ ist --- da $\Gdom_{nn}$ erster Art und $n=\rho$ ist --- eindeutig bestimmt als die Involutionsform des zugehörigen Lagrangeschen Gattungsbereichs. Da die zu $x_1\rcdots x_n$ in bezug auf diesen konjugierten Größen durch die Permutationen der Gruppe $G$ entstehen, ist also diese Involutionsform gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\end{array}
\]
wobei das Produkt über alle Permutationen von $G$ zu \NFolio{6}{191}erstrecken ist. (2) stellt die \glqq{}Galoissche Form der Gruppe $G$\grqq{} dar, und es gilt also die Tatsache:

\emph{Alle Polynome von $x_1\rcdots x_n$, die eine Permutationsgruppe $G$ gestatten, sind ganze rationale Verbindungen der Koeffizienten $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ der Galoisschen Form der Gruppe.}

2. Als Beispiel \emph{regulärer Systeme} seien die Systeme $\Ssys_{n1}$ aus Polynomen betrachtet, also Systeme die nur ein algebraisch-unabhängiges Polynom enthalten.

In der Tat sei $\Ssys^*_{11}$ ein Abbildungssystem von $\Ssys_{n1}$ und
\[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0),
\]
ein Polynom aus $\Ssys^*_{11}$, so wird
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& R_0=a_0\ne0\text{\srcfnmark{*)}}
\end{array}
\]
\srcfntext{*)}{Mertens, a. a. O. \S\ 5.}
$\Ssys_{n1}$ ist also nach Definition VIII regulär und es gilt somit:

\emph{Jedes System $\Ssys_{n1}$ aus Polynomen, insonderheit jedes System von unendlich vielen Polynomen einer Unbestimmten, besitzt eine Integritätsbasis.}\srcfn{**)}{Die einfachsten möglichen nichtregulären Systeme ohne Integritätsbasis sind also Systeme $\Ssys_{22}$. Daß solche tatsächlich existieren, zeigt das Hilbertsche und das in der Anmerkung zu \S\ 12 gegebene Beispiel.}

3. Wir spezialisieren jetzt die Systeme $\Ssys_{n1}$ zu relativ-ganzen Bereichen $\Gdom_{n1}$, die als reguläre Systeme nach \S\ 12 relativ-ganze Bereiche erster Art sind. Ihre Integritätsbasis ist also gegeben durch eine Involutionsbasis, die zugleich Involutionsbasis des kleinsten enthaltenden Körpers $\Kfield_{n1}$ ist. Nun ist nach \S\ 6 eine beliebige Funktion der Involutionsbasis von $\Kfield_{n1}$ zugleich Minimalbasis --- wir bezeichneten sie als Lürothsche Funktion des Körpers --- und jede Funktion der Involutionsbasis hängt linear gebrochen von dieser Lürothschen Funktion ab. In unserem Fall wird die Lürothsche Funktion, da sie zu $\Gdom_{n1}$ gehört, ein Polynom; jedes weitere Polynom der Involutionsbasis hängt also linear gebrochen und wegen (3) algebraisch ganz, also ganz und linear von dieser Lürothschen Funktion $L(x)$ ab, die somit Integritätsbasis wird. Die Involutionsform von $\Gdom^*_{11}$ ergibt sich, noch $(u_1=1)$ gesetzt, zu:
\[
  \Psi^*(z)=L^*(z)-L^*(x),
\]
woraus wieder $L(x)$ als Integritätsbasis erhellt. Somit gilt:

\emph{Die relativ-ganzen Bereiche $\Gdom_{n1}$ sind erster Art; ihre Integritätsbasis besteht aus einem Polynom, der Lürothschen Funktion des kleinsten enthaltenden Körpers.}

4. Als Beispiel eines relativ-ganzen Bereichs $\Gdom_{n1}$ seien noch speziell die ganzen rationalen projektiven Invarianten einer quadratischen Form von $s$ Veränderlichen erwähnt. In Übereinstimmung mit dem Vorhergehenden lassen sich \NFolio{6}{192}dieselben bekanntlich als ganze rationale Verbindung der Determinante $|a_{ik}|$ der Form darstellen; und diese Determinante ist zugleich Lürothsche Funktion des zugehörigen Invariantenkörpers.

\section*{\S\ 14. Systeme aus ganzzahligen Polynomen.}

Die gewonnenen Basissätze sollen nun in bezug auf Ganzzahligkeit verschärft werden.

Der Koeffizientenbereich $\Omega$ sei daher im folgenden als (endlicher) algebraischer Zahlkörper angenommen; und es bezeichne $[\Omega]$ die Gesamtheit der algebraisch-ganzen Zahlen aus $\Omega$, die wir kurz ganze Zahlen nennen wollen. Unter einem ganzzahligen Polynom sei ein Polynom mit Koeffizienten aus $[\Omega]$ verstanden; $F(x),G(x),\ldots$ sollen von jetzt an nur ganzzahlige Polynome bedeuten.

Wir betrachten in Analogie zu \S\ 7 die verschiedenen Systeme aus ganzzahligen Polynomen:

Ein beliebiges System aus ganzzahligen Polynomen soll als ganzzahliges System $\Ssys_{n\rho}$ bezeichnet werden.

Die ganzzahlige lineare Schar $\Lsys_{n\rho}$ ist ein ganzzahliges System, das neben $F_1(x)$ und $F_2(x)$ stets auch $c_1F_1(x)+c_2F_2(x)$ enthält, wo $c_1,c_2$ beliebige ganze Zahlen aus $[\Omega]$.

Der ganzzahlige Integritätsbereich $\Jdom_{n\rho}$ ist eine ganzzahlige lineare Schar, die neben $F(x)$ und $G(x)$ stets auch $F(x)\cdot G(x)$ enthält.

Der ganzzahlige relativ-ganze Bereich $\Gdom_{n\rho}$ ist ein Integritätsbereich, der neben $F(x)$ und $G(x)$ --- wo $G(x)\ne0$ --- stets dann und nur dann den Quotienten $F(x):G(x)$ enthält, wenn dieser Quotient ein ganzzahliges Polynom ist.

Entsprechend wie in \S\ 7 besteht der kleinste enthaltende ganzzahlige Integritätsbereich $\Jdom_{n\rho}$ eines ganzzahligen Systems $\Ssys_{n\rho}$ aus allen Polynomen $H(x)$, die ganze rationale, ganzzahlige Verbindungen einer endlichen Anzahl von Polynomen aus $\Ssys_{n\rho}$ sind;

der kleinste enthaltende ganzzahlige relativ-ganze Bereich $\Gdom_{n\rho}$ aus allen ganzzahligen Polynomen $H(x)$, die rationale Verbindungen einer endlichen Anzahl von Polynomen aus $\Ssys_{n\rho}$ sind.

Wir gehen nun zur Übertragung der Basissätze über. In bezug auf die Rationalbasis ist zu bemerken, daß die nur auf \glqq{}Rationalem\grqq{} beruhenden Begriffe des Körpers, kleinsten enthaltenden Körpers und der Rationalbasis keine Veränderung erfahren. Es läßt sich ferner das Abbildungssystem $\Ssys^*_{\rho\rho}$ eines ganzzahligen \NFolio{6}{193}Systems $\Ssys_{n\rho}$ auf beliebig viele Arten wieder als ganzzahliges System wählen. Da auch bei der ganzzahligen linearen Schar die zur Anzahlbeschränkung führenden Schlüsse erhalten bleiben, so gilt:

\emph{Satz V$'$. Jedes ganzzahlige System $\Ssys_{n\rho}$ besitzt eine Rationalbasis; die Rationalbasis einer ganzzahligen linearen Schar $\Lsys_{n\rho}$ läßt sich speziell so wählen, daß sie höchstens $\rho+1$ Polynome enthält.}

Wir untersuchen nun das Analogon zu der Involutionsbasis der Integritätsbereiche aus Polynomen (\S\ 8). Dazu ist der Satz über die \emph{symmetrischen Funktionen von Größenreihen} in bezug auf \emph{Ganzzahligkeit} zu erweitern durch den

\emph{Hilfssatz. Die ganzen ganzzahligen symmetrischen Funktionen von $n$ Größenreihen $(yz\cdots t)$:}
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)&
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1,\\
  y_2&z_2&\cdots&t_2,\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\end{array}
\]
\emph{sind ganze ganzzahlige Funktionen einer endlichen Zahl unter ihnen; nämlich der symmetrischen Elementarfunktionen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\end{array}
\]
\emph{und der Funktionen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)&
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\end{array}
\]
\emph{die algebraisch ganz und ganzzahlig von den Funktionen (2) abhängen.}

In der Tat hängen die $n$ Größen $y_1\cdots
y_n$ algebraisch ganz und ganzzahlig von $\sigma_1(y)\cdots
\sigma_n(y)$ ab; entsprechendes gilt für $z_1\cdots
z_n$ in bezug auf $\sigma_1(z)\cdots
\sigma_n(z)$ usw. Der Körper der symmetrischen Funktionen der Größenreihen (1) bildet also einen algebraischen Körper über dem durch die Funktionen (2) bestimmten Körper derart daß die algebraisch-ganzen und ganzzahligen Größen dieses Körpers identisch sind mit den ganzen ganzzahligen symmetrischen Funktionen der Größenreihen (1). Bestimmt man daher (3) als Kroneckersches Fundamentalsystem, so ist der Hilfssatz bewiesen.

Es sei nun $\Jdom_{n\rho}$ ein ganzzahliger Integritätsbereich, $\Jdom^*_{\rho\rho}$ ein ganzzahliger Abbildungsbereich und
\[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\]
eine Involutionsform von $\Jdom^*_{\rho\rho}$; dabei kann $G^*(x)$ auch nullter Dimension, d.~h. eine Zahl aus $[\Omega]$ sein. Die den Funktionen (2) entsprechenden symmetrischen Elementarfunktionen sind dann gegeben durch \NFolio{6}{194}gewisse unter den Quotienten:
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\end{array}
\]
Da nach dem Hilfssatz die Funktionen (3) algebraisch ganz und ganzzahlig von (2) abhängen, so sind --- nach der Erweiterung des Gaußschen Satzes auf Polynome mit algebraisch-ganzzahligen Koeffizienten --- die (3) entsprechenden Funktionen aus $\Kfield^*_{\rho\rho}$ gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)&
  K_\lambda^*(x):(G^*(x))^\sigma,
\end{array}
\]
wo $K_\lambda^*(x)$ ganzzahlige Polynome aus $\Kfield^*_{\rho\rho}$ sind. $K_\lambda^*(x)$ gehören also, wenn es sich um relativ-ganze Bereiche handelt, dem Bereich an; sind im allgemeinen Quotienten von Polynomen aus $\Jdom^*_{\rho\rho}$.

Ist nun $F^*(x)$ ein beliebiges ganzzahliges Polynom aus $\Jdom^*_{\rho\rho}$, so hat man
\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr)
\]
und es wird also $i\cdot F^*(x)$ eine ganze, ganzzahlige symmetrische Funktion der Größenreihen $x,x^{(1)},\ldots,x^{(i-1)}$.

Nach dem Hilfssatz und dem Übertragungsprinzip gilt somit:

\emph{Satz VI$'$: Für die ganzzahligen Integritätsbereiche $\Jdom_{n\rho}$ ist durch jede Involutionsform eine ausgezeichnete Rationalbasis bestimmt derart, daß jedes Polynom $F(x)$ aus $\Jdom_{n\rho}$ eine Darstellung zuläßt:}
\[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\]
\emph{wo $\Gamma$ eine ganze, ganzzahlige Funktion bedeutet. Für ganzzahlige relativ-ganze Bereiche $\Gdom_{n\rho}$, mit ganzzahligem relativ-ganzen Bereich $\Gdom^*_{\rho\rho}$ als Abbildungsbereich, ist der Nenner $H(x)$ durch den höchsten Koeffizienten der zugehörigen Involutionsform gegeben.}

\section*{\S\ 15. Ganzzahlige relativ-ganze Bereiche erster Art und reguläre Systeme.}

An Stelle der Integritätsbasis tritt bei ganzzahligen Systemen die ganzzahlige Integritätsbasis, d.~h. eine endliche Anzahl von ganzzahligen Polynomen des Systems derart, daß jedes ganzzahlige Polynom des Systems sich als ganze ganzzahlige Verbindung dieser endlichen Anzahl darstellen läßt.

Die Sätze über die ganzzahlige Integritätsbasis laufen den früheren im wesentlichen parallel, und nur die Beweise verlangen geringe Modifikationen.

Zunächst läßt sich die Definition V (\S\ 9) direkt übertragen.

\emph{\NFolio{6}{195}Definition V$'$: Eine Größe $\xi$ heißt algebraisch-ganz und ganzzahlig in bezug auf den ganzzahligen relativ-ganzen Bereich $\Gdom_{n\rho}$, wenn sie irgendeiner Gleichung genügt, deren höchster Koeffizient eine Einheit aus $[\Omega]$, deren übrige Polynome aus $\Gdom_{n\rho}$ sind.}

Die Erweiterung des Gaußschen Satzes auf Polynome mit algebraisch-ganzzahligen Koeffizienten zeigt nämlich wie in \S\ 9, daß sich hieraus die Definition an der irreduzibeln Gleichung gewinnen läßt.

Aus der Definition V$'$ ergibt sich weiter die Übertragung von Definition VII.

\emph{Definition VII$'$: Ein ganzzahliger relativ-ganzer Bereich $\Gdom_{n\rho}$ heißt erster Art, wenn er als Abbildungsbereich einen relativ-ganzen Bereich $\Gdom^*_{\rho\rho}$ besitzt derart, daß jedes beliebige ganzzahlige Polynom von $x_1\rcdots x_\rho$ algebraisch-ganz und ganzzahlig von $\Gdom^*_{\rho\rho}$ abhängt.}

Um die Endlichkeit dieser Bereiche erster Art zu zeigen, bedenken wir vorerst, daß wie in \S\ 10 aus der Definition folgt, daß der höchste Koeffizient der Involutionsform eine Einheit aus $[\Omega]$ ist.

Nach Satz VI$'$ (\S\ 14) läßt also jedes Polynom $F(x)$ aus $\Gdom_{n\rho}$ eine Darstellung zu:
\[
  F(x)=\frac{\Gamma(H_1(x)\rcdots H_\sigma(x))}{i}.
\]
Wendet man hier auf das aus den ganzzahligen Polynomen $\Gamma(H_1\rcdots H_\sigma)$ gebildete System das --- für ganze rationale Zahlkoeffizienten ausgesprochene --- Hilbertsche Theorem II von der ganzzahligen Modulbasis (Math. Ann. 36) in seiner Ausdehnung auf algebraisch-ganzzahlige Polynome\srcfn{*)}{Bezeichnet $w_1\rcdots w_k$ ein Fundamentalsystem der algebraisch-ganzen Zahlen aus $\Omega$, und setzt man
\[
  \Gamma(H_1\rcdots H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\]
so haben $\Gamma_1(H)\rcdots \Gamma_k(H)$ ganze rationale Zahlkoeffizienten. Die Anwendung des Theorems II auf das aus den Formen $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ gebildete System zeigt unmittelbar die Gültigkeit der Ausdehnung.} an, so erhellt daraus die Existenz der ganzzahligen Integritätsbasis, d.~h.

\emph{Satz VII$'$: Jeder ganzzahlige relativ-ganze Bereich erster Art besitzt eine ganzzahlige Integritätsbasis.}

Wir übertragen weiter die Definition der regulären Systeme:

\emph{Definition VIII$'$: Ein ganzzahliges System $\Ssys_{n\rho}$ heißt ganzzahlig-regulär, wenn in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ des kleinsten enthaltenden ganzzahligen Integritätsbereichs $\rho$ Polynome existieren derart, daß die Resultante der Glieder höchster Dimension eine Einheit aus $[\Omega]$ ist --- $R_0=\eps$.}

Um den Existenzbeweis der Integritätsbasis zu \NFolio{6}{196}übertragen, bemerken wir, daß der Hilfssatz des \S\ 11 die folgende schärfere Fassung zuläßt ---, die sich aus Gleichung (5) und (6) in \S\ 11 und dem Umstand ergibt daß $A_1(\lambda)\rcdots A_\tau(\lambda)$ ganze ganzzahlige Funktionen von $\lambda_1\rcdots\lambda_\rho$ sind:

\emph{Eine hinreichende Bedingung dafür, daß jedes beliebige ganzzahlige Polynom von $x_1\rcdots x_\rho$ algebraisch-ganz und ganzzahlig von $\rho$ ganzzahligen Polynomen abhängt, ist, daß die Resultante der Glieder höchster Dimension dieser Polynome eine Einheit aus $[\Omega]$ ist --- $R_0=\eps$.}

Aus diesem Hilfssatz folgt genau wie in \S\ 12 für jedes Polynom $F(x)$ eines ganzzahlig-regulären Systems die Darstellung (3), \S\ 12, wo nun $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$ ganzzahlige Polynome der $G_i$ sind. Und weiter ergibt wie in \S\ 12 die Anwendung des Hilbertschen Theorems II (Math. Ann. 36) in seiner Ausdehnung auf algebraisch-ganzzahlige Polynome, verbunden mit der Definition des kleinsten enthaltenden ganzzahligen Integritätsbereichs, die Existenz der ganzzahligen Integritätsbasis; d.~h.

\emph{Satz IX$'$: Jedes ganzzahlig-reguläre System besitzt eine ganzzahlige Integritätsbasis.}

Als Beispiel eines ganzzahligen, relativ-ganzen Bereichs erster Art sei --- in Analogie mit Beispiel 1 in \S\ 13 --- auf die Gesamtheit $\Gdom_{nn}$ der ganzzahligen Polynome eines Lagrangeschen Gattungsbereichs verwiesen. Daß $\Gdom_{nn}$ ganzzahlig-erster Art, ergibt sich aus der Identität:
\[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\]
da die Resultante der symmetrischen Elementarfunktionen den Wert $\pm1$ hat, ist $\Gdom_{nn}$ auch ein ganzzahliges reguläres System.

Ein weiteres Beispiel ist nach dem Hilfssatz des \S\ 14 durch die Gesamtheit der ganzen ganzzahligen symmetrischen Funktionen von $n$ Größenreihen gegeben.

Erlangen, Mai 1914.

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}
\providecommand{\NoetherSrcNote}[2]{\textsuperscript{#1}\RecordCall\begingroup\NoetherNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{#1}~#2}\endgroup}

\PaperStart{7}{1916}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}\NFolio{7}{89}
\setcounter{footnote}{0}
\section*{7. Der \protect\Example{19}Endlichkeitssatz der Invarianten endlicher Gruppen}
\begin{center}
Math. Ann. 77 (1916), S. 89--92
\end{center}

\begin{center}
{\Large Der Endlichkeitssatz der Invarianten endlicher Gruppen.}\par
\vspace{1.2em}
Von\par
\vspace{0.8em}
{\scshape Emmy Noether} in Erlangen.
\end{center}

Im folgenden soll ein ganz elementarer --- nur auf der Theorie der symmetrischen Funktionen beruhender --- Endlichkeitsbeweis der Invarianten \emph{endlicher} Gruppen gebracht werden, der zugleich eine \emph{wirkliche Angabe des vollen Systems} liefert; während der gewöhnliche, auf das Hilbertsche Theorem von der \protect\Example{67}Modulbasis (Ann. 36) sich stützende Beweis nur Existenzbeweis ist.\NoetherSrcNote{*)}{Vgl. etwa Weber, Lehrbuch der Algebra (2. Aufl.) 2. Band, \S\ 57.}

Die endliche Gruppe $\Hgrp$ bestehe aus den $h$ linearen Transformationen (von nichtverschwindender Determinante) $A_1\cdots A_h$, wobei durch $A_k$ die lineare Transformation
\[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\]
oder abkürzend: $(x^{(k)})=A_k(x)$ dargestellt sei. Die Gruppe $\Hgrp$ führt also die Reihe $(x)$ mit den Elementen $x_1\cdots x_n$ über in die Reihen $(x^{(k)})$ mit den Elementen $x_1^{(k)}\cdots x_n^{(k)}$. Da unter $A_1\cdots A_h$ die Identität enthalten sein muß, ist auch unter den Reihen $(x^{(k)})$ die Reihe $(x)$ enthalten. --- Unter einer \protect\Example{35}ganzen rationalen (absoluten) Invariante der Gruppe sei eine solche ganze rationale Funktion von $x_1\cdots x_n$ verstanden, die bei Anwendung von $A_1\cdots A_h$ identisch ungeändert bleibt; für eine solche Invariante $f(x)$ gilt also:
\srcdisplay{(1)}{%
  f(x)=f(x^{(1)})=\cdots=f(x^{(k)})=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}

1. %
Formel (1) drückt aus, daß $f(x)$ eine ganze rationale, \emph{symmetrische} Funktion der Größenreihen $(x^{(1)})\cdots(x^{(h)})$ ist --- und zwar handelt es sich, da jeder Summand $f(x^{(k)})$ nur die \emph{eine} Reihe $(x^{(k)})$ enthält, um den einfachsten, gewöhnlich als \emph{einförmigen} bezeichneten Fall. Nach dem bekannten Satz über die symmetrischen Funktionen von Größen\emph{reihen}\NoetherSrcNote{*)}{Vgl. die Anmerkung zu 2.} ist also $f(x)$ \NFolio{7}{90}ganz und rational durch die symmetrischen Elementarfunktionen dieser Reihen darstellbar, d. h. durch die Koeffizienten $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ der \glqq{}Galoisschen Resolvente\grqq{}:
\[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n}
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+\cdots+\alpha_n=h)\\
\alpha\ne h
\end{array}\right)
\]
wo die $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ Invarianten vom Grade $\alpha_1+\cdots+\alpha_n$ in den $x$ sind. Somit ist bewiesen:

\emph{Die Koeffizienten $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ der Galoisschen Resolvente bilden ein volles Invariantensystem der Gruppe derart, daß jede Invariante sich ganz und rational durch diese endlich vielen Invarianten darstellen läßt.}

2. %
Man kann auch, von (1) ausgehend, die folgende noch elementarere Betrachtung anstellen,\NoetherSrcNote{**)}{Es kommt dies auf einen Beweis des Satzes über die symmetrischen Funktionen von Größenreihen im oben erwähnten \emph{einförmigen} Fall hinaus.} die zugleich zu einem zweiten vollen System führt. Sei gesetzt
\[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\]
wo $a,b,\cdots,c$ Konstanten bedeuten, so hat man nach (1):
\[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\]
Jede Invariante läßt sich also ganz und linear aus den speziellen:
\[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
\]
zusammensetzen, und es genügt daher der Nachweis für diese speziellen. $J_{\mu_1\cdots\mu_n}$ bildet aber, abgesehen von einem Zahlenfaktor, den Koeffizient von $u_1^{\mu_1}\cdots u_n^{\mu_n}$ in dem Ausdruck
\[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\]
wo $\mu=\mu_1+\cdots+\mu_n$ gesetzt ist, und der die $\mu^{\mathrm{te}}$ Potenzsumme der $h$ Linearformen
\[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}
\]
darstellt. Nun sind bekanntlich die unendlich vielen Potenzsummen $S_\mu$ \NFolio{7}{91}ganze rationale Verbindungen von
\[
  S_1,S_2,\cdots,S_h,
\]
deren Koeffizienten durch die Invarianten
\[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h)
\]
gegeben sind; somit ist ein zweites volles System gewonnen:

\emph{Ein volles Invariantensystem der Gruppe ist gegeben durch alle Invarianten $J_{\mu_1\cdots\mu_n}$, wo $\mu_1+\cdots+\mu_n\leqq h$ und $h$ die \protect\Example{73}Ordnung der Gruppe bedeutet.}

Der Zusammenhang mit 1. wird hergestellt durch die Bemerkung, daß die Potenzsummen $S_1\cdots S_h$ sich durch die elementaren \protect\Example{98}symmetrischen Funktionen von $\xi_1\cdots\xi_h$ ersetzen lassen, was auf das dort gegebene volle System der $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ führt. Beide Resultate zeigen, daß sich \emph{alle Invarianten ganz und rational durch diejenigen ausdrücken lassen, deren Grad in den $x$ die Ordnung $h$ der Gruppe nicht übersteigt}.

3. %
Aus dem eben Bewiesenen lassen sich Folgerungen für rationale Darstellung ziehen. Jede \emph{rationale} absolute Invariante läßt sich --- wie durch Erweiterung von Zähler und Nenner mit den in bezug auf die Gruppe Konjugierten des Nenners unmittelbar einzusehen --- darstellen als Quotient von zwei, nicht notwendig teilerfremden, ganzen rationalen absoluten Invarianten. Daraus folgt, daß \emph{jede rationale absolute Invariante sich rational durch die Koeffizienten $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ der \protect\Example{29}Galoisschen Resolvente $\Phi(z,u)$ ausdrücken läßt}. Dieser Satz läßt sich auch ohne Durchgang durch den Endlichkeitssatz auf verschiedene Art leicht beweisen; er findet sich schon formuliert in Weber II, \S\ 58.\NoetherSrcNote{*)}{Der dort gegebene Beweis ist allerdings nicht stichhaltig; es ist nämlich nur gezeigt, daß die Funktion $\Psi(t)$ in Formel (7) Invarianten zu Koeffizienten hat, nicht aber daß diese Invarianten rational durch die Koeffizienten von $\Phi(t)$ ausdrückbar sind. Diese Lücke wird vermieden, wenn man zur Darstellung der $x_i^{(k)}$ durch $\xi_k$ statt der Lagrangeschen Interpolationsformel ein bekanntes Differentiationsverfahren anwendet. Es ist dies die durch Differentiation der Identität $\Phi(-\xi_k,u)=0$ nach allen $u$ gewonnene Relation:
\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\]
Danach hat an Stelle von Formel (7) und (8) bei Weber für jede rationale Funktion $\omega(x)$ die folgende Formel zu treten:
\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
 \omega\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)_{z=-\xi_k},
\]
die nur noch Koeffizienten von $\Phi(z,u)$ enthält, und deren Summation über alle $k$ für Invarianten $\omega(x)$ die gewünschte Darstellung gibt.}

4. %
Schließlich \NFolio{7}{92}sei erwähnt, daß die hier abgeleiteten Resultate implizit enthalten sind in meiner Arbeit \glqq{}Körper und Systeme rationaler Funktionen\grqq{}\NoetherSrcNote{*)}{Math. Ann. 76, S. 161 (1915).}; und zwar das in 1. gegebene volle System in Satz VI und VII, ein von diesem Endlichkeitssatz unabhängiger Beweis der rationalen Darstellung in Satz III.\NoetherSrcNote{**)}{Für \emph{relative} Invarianten ist in Satz VIII und IX ein Endlichkeitsbeweis enthalten, der ebenfalls auf anderer Grundlage beruht als der gewöhnliche, aber auch nur Existenzbeweis ist; es rührt dies daher, daß die relativen Invarianten keinen Körper bilden.} Beweisgang und Resultat vereinfachen sich aber in dem hier vorliegenden speziellen Fall erheblich gegenüber der allgemeinen Theorie. Darauf, die allgemeinen Untersuchungen auf die Invarianten endlicher Gruppen anzuwenden, kam ich durch Gespräche mit Herrn E. Fischer, von dem auch dem Inhalt nach der unter 2. gegebene Beweis --- im allgemeinen Fall ist das dort auftretende volle System nicht rational definierbar --- und die Anmerkung zu 3. herrührt.

\srcspaced{Erlangen}, Mai 1915.

\PaperStart{8}{1916}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}\NFolio{8}{93}
\section*{8. Über \protect\Example{32}ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}
\begin{center}
Math. Ann. 77 (1916), S. 93--102
\end{center}

\begin{center}
{\Large Über ganze rationale Darstellung der Invarianten eines Systems\\
von beliebig vielen Grundformen.}\par
\vspace{1.2em}
Von\par
\vspace{0.8em}
{\scshape Emmy Noether} in Erlangen.
\end{center}

Am Schluß seines Beitrags zur Schwarz-Festschrift ``Über die Invarianten eines Systems von beliebig vielen Grundformen'' spricht D. Hilbert die Vermutung aus, daß sich \emph{diese Invarianten ganz und rational durch die endlich vielen Invarianten des Systems $(J,PJ)$ darstellen lassen}, wo $J$ das volle Invariantensystem von den linear unabhängigen der Grundformen bedeutet, und die Invarianten $PJ$ aus $J$ durch Polarprozesse hervorgehen.

Ich zeige im folgenden in I., daß diese Vermutung tatsächlich zutrifft, und zwar als einfache Folge des Reduktionssatzes, \emph{daß jede Form von beliebig vielen Reihen von je $n$ Variabeln sich darstellen läßt als Summe von Polaren von Formen, die nur $n$ feste Reihen enthalten und ihrerseits aus der Ausgangsform durch Polarprozesse abgeleitet sind}. Dieser Reduktionssatz ist ein zuerst von F. Mertens formulierter Spezialfall der von A. Capelli, F. Mertens und J. Deruyts gegebenen Verallgemeinerung der Clebsch-Gordanschen Reihenentwicklung auf Formen von beliebig vielen Reihen von je $n$ Variabeln; eine Verallgemeinerung, die durch formale Umformung der Differentiationsprozesse bewiesen ist.\NoetherSrcNote{*)}{F. Mertens: ``Über eine Formel der Determinantentheorie.'' (Formel 5) Sitzb. d. Ak. d. Wiss. Wien, Bd. 91, II. Abt. (1885), und ausführlicher (mit Anwendungen) in: ``Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten''. Monatsh. f. Math. u. Phys. 4. Jahrg. (1893). Für einige der Capellischen Beweise (seit 1882) vgl. etwa: Math. Ann. 37 oder die (autographierten) ``Lezioni sulla teoria delle forme algebriche'' (1902). J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

Ich gebe noch in II. einen mehr begrifflichen Beweis des Reduktionssatzes, indem ich die Frage als ein Problem der Äquivalenz von linearen Formenscharen auffasse. Diese Auffassung und ebenso einen wesentlichen Teil der benutzten Überlegungen entnehme ich einer Arbeit ``Über algebraische Modulsysteme''\NoetherSrcNote{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, \S\ 1--4, J. f. M. 140 (1911).} und daran anschließenden unveröffentlichten Sätzen von E. Fischer, deren Verwendung mir dieser freundlichst gestattete.

Schließlich zeige ich noch in III., wie die entsprechenden Überlegungen auch zu den allgemeinsten Reihenentwicklungen führen.

\subsection*{I.}
Es sei $\theta$ \NFolio{8}{94}eine in jeder der $N>n$ Reihen
\[
  A_1,A_2,\ldots,A_N
\]
homogene Form, wobei allgemein die Reihe $A_k$ aus den $n$ Elementen
\[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}
\]
bestehen möge. Die Koeffizienten von $\theta$ können Unbestimmte oder Größen eines gegebenen Rationalitätsbereichs sein. Es bezeichne ferner $P$ eine ganze rationale Funktion --- mit \emph{rationalen} Zahlkoeffizienten --- der Polarprozesse:
\[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\]
wobei unter dem Produkt $P_{hk}P_{ij}\theta$ die Anwendung von $P_{hk}$ auf $P_{ij}\theta$ zu verstehen ist.

Dann ist der erwähnte \emph{Reduktionssatz} gegeben durch die Identität:
\begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation}
wo die Formen $Z$ nur noch die Reihen
\[
  A_1,A_2,\ldots,A_n
\]
enthalten, und aus $\theta$ durch Polarprozesse $P$ abgeleitet sind.

Wir betrachten nun das Grundformensystem $(F)$, bestehend aus den $N$ Formen gleicher Ordnung und gleicher Variabelnzahl
\[
  F_1,F_2,\ldots,F_N,
\]
deren Koeffizienten bzw. als die $N$ Reihen
\[
  A_1,A_2,\ldots,A_N
\]
genommen werden. Mit $(J)$ sei das --- aus endlich vielen Invarianten bestehende --- volle Systeme von $F_1,\ldots,F_n$ bezeichnet, derart, daß jede Invariante von $F_1,\ldots,F_n$ sich ganz und rational durch die Invarianten $(J)$ ausdrücken läßt. \emph{Die zu beweisende Hilbertsche Vermutung besteht dann darin, daß für die Simultaninvarianten $S$ von $F_1,\ldots,F_N$ ein volles System durch die endlich vielen Invarianten $(J,PJ)$ gegeben ist, wo $PJ$ alle durch Polarprozesse $P$ aus $J$ ableitbaren Invarianten bedeutet.}

In \NFolio{8}{95}der Tat wird jede rationalzahlige Simultaninvariante $S$ von $(F)$ eine in jeder der $N$ Reihen $A_1,\ldots,A_N$ homogene Form --- mit rationalen Zahlenkoeffizienten ---, auf die sich somit die Identität (1) anwenden läßt. Da die Anwendung der Polarprozesse $P$ auf $S$ bekanntlich wieder Invarianten erzeugt, werden auch die Formen $Z$ wieder Invarianten, und zwar Simultaninvarianten von $F_1,
\ldots,F_n$, da sie nur noch die Reihen $A_1,
\ldots,A_n$ enthalten; sie sind also nach Voraussetzung ganze rationale Funktionen der Invarianten $(J)$. Somit geht die Identität (1) über in:
\[
  S=\sum PY
\]
wo die $Y$ Potenzprodukte der Invarianten $(J)$ bedeuten. Die wirkliche Ausführung der Prozesse $P$ auf $Y$ besteht aber nach der Definition von $P$ in der sukzessiven, endlich oft wiederholten Ausführung der einfachen Polaroperationen $P_{hk}$, die nach der Differentiationsregel für Produkte auf Summen von Produkten aus Invarianten $(J)$ und $(PJ)$ führen. Das gleiche gilt für die Anwendung von $P_{hk}$ auf ein Produkt aus $(J)$ und $(PJ)$, und somit liefert auch $PY$ nur ganze rationale Verbindungen von $(J,PJ)$. \emph{Die ganze rationale Darstellbarkeit aller Invarianten $S$ durch $(J,PJ)$ ist damit bewiesen.}

\subsection*{II.}
Dem Beweis des Reduktionssatzes schicken wir einiges über lineare Formenscharen voraus. Unter einer \emph{linearen Formenschar in $K$} verstehen wir dabei ein System von Formen gleicher Dimension von der Vollständigkeit, daß neben $\theta_1$ und $\theta_2$ stets auch $c_1\theta_1+c_2\theta_2$ zum System gehört, wo $c_1,c_2$ Größen eines vorgegebenen Rationalitätsbereichs $K$ sind, und $K$ den Koeffizientenbereich der $\theta$ enthält. Unter diesen Formen gibt es stets eine endliche Anzahl --- etwa $\rho$ --- linear unabhängige in $K$, während je $\rho+1$ Formen einer linearen Relation mit Koeffizienten aus $K$ genügen; die Schar hat den \emph{Rang $\rho$} in bezug auf $K$.\NoetherSrcNote{*)}{Allgemeinere lineare Formenscharen --- deren Rang nicht endlich zu sein braucht --- erhält man, indem man die Beschränkung der gleichen Dimension fallen läßt, oder auch die Beschränkung daß $K$ den Koeffizientenbereich der $\theta$ enthält.} Es gilt die leicht einzusehende \emph{Tatsache}: Sind $\mathfrak L$ und $\mathfrak T$ zwei lineare Scharen in $K$ von gleichem Rang $\rho$, und ist $\mathfrak T$ eine Teilschar von $\mathfrak L$, so sind $\mathfrak L$ und $\mathfrak T$ identisch (äquivalent).

Dies vorausgeschickt, gehen wir zum Reduktionssatz über. Nun geht die Identität (in I)
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
in eine analoge \NFolio{8}{96}für $P\theta$ über, wenn man auf beiden Seiten denselben Polarprozeß $P$ anwendet; der Reduktionssatz gibt also gleichzeitig eine Darstellung \emph{aller} Polaren von $\theta$ durch Summen der speziellen Polaren $PZ$. Da andererseits diese speziellen Polaren sicher in der Gesamtheit aller enthalten sind, \emph{sagt also der Reduktionssatz die Äquivalenz dieser beiden linearen Formenscharen aus}; insbesondere auch die Äquivalenz derjenigen Teilscharen, deren Formen in jeder \emph{einzelnen} Reihe gleicher Dimension wie $\theta$ sind. Zum Nachweis dieser Äquivalenz fügen wir noch eine durch die Formen $Z$ bedingte Zwischenschar ein. Wir geben der Einfachheit halber den \emph{Beweis zunächst im Falle dreier binärer Reihen $(N=3,n=2)$}, um dann den parallel laufenden allgemeinen Beweis kurz anzudeuten.

Sei also $\theta(x,y,z)$ bzw. von den Dimensionen $\alpha,\beta,p$ in den Reihen
\[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\]
die Koeffizienten von $\theta$ sollen vorerst Unbestimmte $a$ (oder auch rationale Zahlen) sein. Dann betrachten wir die drei linearen Formenscharen:

1. Die Schar $\mathfrak L$, bestehend aus allen Formen $f(x,y,z)$, die aus $\theta$ durch Polarprozesse $P$ hervorgegangen und in den einzelnen Reihen $x,y,z$ von gleicher Dimension wie $\theta$ sind; $\mathfrak L$ enthält insbesondere auch $\theta$. Indem man $f(x,y,z)$ als Formen von $x,y,z$ und den Unbestimmten $a$ betrachtet, ist der Koeffizientenbereich durch den Körper $R$ der rationalen Zahlen gegeben; auch für $K$ muß $R$ genommen werden, da nur bei rationalzahligem $c_1,c_2$ auch $c_1P_1+c_2P_2$ wieder ein Prozeß $P$ wird; $\mathfrak L$ sei vom Rang $\rho$ in bezug auf $R$.

2. Die Schar $\mathfrak S$, bestehend aus allen Formen $g(\lambda;x,y)$, die definiert sind durch
\[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\]
oder, durch Polarprozesse ausgedrückt:
\[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p
\end{aligned}
\]
wobei man hat:
\[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\]
\srcfntext{*)}{Es bedeutet wie in I:
\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\]
also speziell:
\[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2};
\]
\[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]}
Durch die $g_i(xy)$ sind somit Formen $Z$ der Identität (1) gegeben: Die $g$ sind \NFolio{8}{97}rationalzahlige Formen in $x,y,\lambda$ und den Unbestimmten $a$; $\mathfrak S$ sei vom Rang $\sigma$ in bezug auf $R$.

3. Die Schar $\mathfrak T$, die aus $\mathfrak S$ durch den inversen Polarprozeß hervorgeht, wie $\mathfrak S$ aus $\mathfrak L$; die Formen $h$ von $\mathfrak T$ sind definiert durch
\[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\]
wobei nach 2. gilt:
\[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\]
Die einzelnen $h_i$ und folglich auch $h$ sind also Formen $PZ$ und deren Summen; $\mathfrak T$ sei vom Rang $\tau$ in bezug auf $R$.

Wie die Konstruktion der Formen $h(x,y,z)$ von $\mathfrak T$ zeigt, sind diese durch Polarprozesse $P$ aus $\theta$ hervorgegangen, und in den Reihen $x,y,z$ einzeln gleicher Dimension wie $\theta$; \emph{die Schar $\mathfrak T$ bildet somit eine Teilschar von $\mathfrak L$}, und nach der oben erwähnten \emph{Tatsache} ist zum Nachweis der Äquivalenz nur noch die Gleichheit des Ranges nachzuweisen. Bei diesem Nachweis wird von der speziellen Struktur der $f(xyz)$ --- Polaren ein und derselben Form $\theta$ --- nicht mehr Gebrauch gemacht.

\emph{a) Zum Vergleich des Ranges von $\mathfrak L$ und $\mathfrak S$ dient der Hilfssatz a): Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ folgt notwendig $f(x,y,z)=0$.} Dies ergibt sich unmittelbar aus der zwischen drei binären Reihen bestehenden identischen Relation:
\[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{wo }(xy)=(x_1y_2-x_2y_1)\cdots,
\]
die zur Folge hat:
\[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\]
Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ (identisch in $\lambda$) ergibt sich somit, wie die Substitution $\lambda_1=(zy)$, $\lambda_2=(xz)$ zeigt, da $(xy)\ne0$ --- notwendig $f(x,y,z)=0$.

Nach diesem Hilfssatz \emph{herrscht zwischen den Formen aus $\mathfrak S$ und aus $\mathfrak L$ ein-eindeutiges Entsprechen}. Aus
\[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy);\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\]
folgt nämlich notwendig:
\[
  f_1(xyz)=f_2(xyz).
\]
Es bleibt weiter \emph{jede Relation in $\mathfrak S$ auch zwischen den eindeutig entsprechenden Formen in $\mathfrak L$ erhalten (und umgekehrt)}. Denn aus
\[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\]
folgt nach dem Hilfssatz notwendig:
\[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\]
\emph{Damit ist die Gleichheit des Ranges von $\mathfrak L$ und $\mathfrak S$ bewiesen; $\rho=\sigma$.}

\emph{b) Zum Vergleich des Ranges von $\mathfrak S$ und $\mathfrak T$ dient entsprechend der Hilfssatz b): Aus $h(x,y,z)=0$ folgt notwendig $g(\lambda;xy)=0$.} Zum Beweise \NFolio{8}{98}bedenken wir, daß nach 3. $h(x,y,z)=0$ gleichbedeutend ist mit dem Verschwinden der einzelnen Potenzprodukte
\[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p)
\]
woraus durch weiteres Differenzieren auch das Verschwinden der Potenzprodukte
\[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\]
folgt. Mithin verschwindet auch jede lineare Kombination dieser Potenzprodukte, daher jede Form
\[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\]
Wählt man $f$ speziell so, daß man hat:
\[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\]
so kommt also auch:
\[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\]
oder --- wenn man setzt:
\[
  g(\lambda,xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\]
wo also die $G_i$ rationalzahlige Linearformen der Unbestimmten $a$ sind ---
\[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0
\]
und folglich $g(\lambda;xy)=0$.

Aus Hilfssatz b) folgt genau wie in a) \emph{die Gleichheit des Ranges von $\mathfrak S$ und $\mathfrak T$; $\sigma=\tau$.}

Mithin hat man nach a) und b): $\rho=\tau$; und damit ist --- da $\mathfrak T$ Teilschar von $\mathfrak L$ --- die Äquivalenz dieser beiden linearen Scharen bewiesen. Es läßt sich also jede Form aus $\mathfrak L$, insbesondere auch $\theta$, darstellen als lineare, rationalzahlige Kombination von $\rho$ linearunabhängigen Formen $h(x,y,z)$:
\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\]
Diese für unbestimmte Koeffizienten $a$ von $\theta$ abgeleitete Identität bleibt aber erhalten, wenn man die Unbestimmten $a$ durch Größen irgendeines Rationalitätsbereichs ersetzt, und \emph{der Reduktionssatz ist somit im Falle dreier binären Reihen allgemein bewiesen.}

Der allgemeine Beweis, für $N$ Reihen von je $n$ Variabeln, \NFolio{8}{99}läuft nun völlig parallel. Es sei $\theta(A)$ bzw. von der Dimension $\alpha_i$ in der Reihe $A_i$. Dann betrachten wir wieder die drei linearen Formenscharen:

1. die Schar $\mathfrak L$, bestehend aus allen Formen $f(A)$, die aus $\theta(A)$ durch Polarprozesse $P$ hervorgegangen, und in jeder einzelnen Reihe $A_i$ von gleicher Dimension wie $\theta(A)$ sind;

2. die Schar $\mathfrak S$, bestehend aus allen Formen $g(\lambda;A_1\cdots A_n)$, die aus $f(A)$ durch die Substitutionen:
\[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\]
hervorgehen; dabei sind durch die Koeffizienten der einzelnen Potenzprodukte der $\lambda$ in $g(\lambda;A_1\cdots A_n)$ Formen $Z$ der Identität (1) gegeben;

3. die Schar $\mathfrak T$, bestehend aus allen Formen $h(A)$, die definiert sind durch:
\[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n);
\end{aligned}
\]
$h(A)$ ist eine Summe von Formen $PZ$.

Nun bleibt wegen der zwischen je $n+1$ Reihen bestehenden identischen Relation Hilfssatz a) erhalten; ebenso gilt Hilfssatz b), bei dessen Beweis die Variabelnzahl gar nicht in Betracht kam. $\mathfrak L$ und $\mathfrak T$ sind also von gleichem Rang, und --- da $\mathfrak T$ Teilschar von $\mathfrak L$ --- identisch. Somit gilt die Identität
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
für unbestimmte Koeffizienten, und folglich für Größen eines beliebigen Rationalitätsbereichs als Koeffizienten; \emph{der Reduktionssatz ist damit allgemein bewiesen.}

\subsection*{III.}
Wir zeigen noch kurz, wie durch analoge Überlegungen auch die \emph{allgemeine Reihenentwicklung} (für $N\le n$) gewonnen wird. Es sei $Z$ eine einzeln homogene Form der $n$ Reihen $A_1\cdots
A_n$ von je $n$ Größen; und $\Delta$ die Determinante dieser Reihen. Dann beweisen wir vorerst die (1) entsprechende Identität:
\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation}
wo die Formen $H$ nur noch die Reihen $A_1\cdots A_{n-1}$ enthalten, und aus $Z$ durch Prozesse $P$ abgeleitet sind.

Der Beweis beruht in der Umwandlung der in II. abgeleiteten Relationen in Kongruenzen mod $\Delta$. Der Einfachheit halber seien \emph{drei ternäre Reihen} $x,y,z$ \NFolio{8}{100}zugrunde gelegt; die Koeffizienten seien als Unbestimmte vorausgesetzt.

Die drei linearen Scharen $\mathfrak L,\mathfrak S,\mathfrak T$ seien wie in II. im Fall der binären Reihen definiert; ihr Rang sei $\rho,\sigma,\tau$; während $\rho^*$ und $\tau^*$ den Rang von $\mathfrak L$ und $\mathfrak T$ mod $\Delta$ bezeichnen (d. h. es gibt $\rho^*$, aber nicht $\rho^*+1$ Formen aus $\mathfrak L$, die linearunabhängig mod $\Delta$ sind). Dann gilt wie in II. der

\emph{Hilfssatz a): Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ folgt notwendig $f(xyz)\equiv0\pmod{\Delta}$ (und umgekehrt).} Es herrscht nämlich vermöge der zwischen vier ternären Reihen bestehenden Relation:
\[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{wo }\Delta_1=(yzt)\cdots,
\]
stets zwischen drei ternären Reihen eine lineare Relation mod $\Delta$:
\[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta};
\]
und man hat folglich wie in II:
\[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\]
Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ (ident. in $\lambda$) folgt somit --- da $\Delta$ irreduzibel und $\Delta_3$ nicht durch $\Delta$ teilbar --- notwendig $f(x,y,z)\equiv0\pmod{\Delta}$. Die Umkehrung ist wegen $\Delta(x,y,\lambda_1x+\lambda_2y)=0$ klar. Hieraus schließt man wie in II.: $\rho^*=\sigma$.

Hilfssatz b) bleibt mit Beweis erhalten und man hat somit: $\sigma=\tau$.

Zum Nachweis $\tau=\tau^*$ dient der

\emph{Hilfssatz c): Aus $h(x,y,z)\equiv0\pmod{\Delta}$ folgt notwendig $h(x,y,z)=0$.}
$h(x,y,z)$ verschwindet nämlich als Polare bei Anwendung des bekannten $\Omega$-Prozesses, was sich ausdrückt durch die Differentialgleichung:
\[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(xyz)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\]
\srcfntext{*)}{Man hat nach 3.:
\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta)
\]
und $\Omega(h)$ verschwindet also wegen des Verschwindens des Determinantenfaktors.}
Hat man nun: $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$, so verschwindet durch weiteres Differenzieren auch:
\[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z),
\]
und folglich $h(x,y,z)$. Somit hat man $\rho^*=\sigma=\tau=\tau^*$, und da $\mathfrak T$ Teilschar von $\mathfrak L$, \emph{ist die Identität (2) bewiesen}; eine entsprechende Überlegung ergibt den Beweis bei $n$ Variabeln.

Indem man die Identität (2) \NFolio{8}{101}auf den Multiplikator von $\Delta$ anwendet, kommt eine Entwicklung:
\[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\]
wo die $\varphi_i$ einzeln bei Anwendung des $\Omega$-Prozesses verschwinden. Die $i$malige Wiederholung des Prozesses ergibt somit --- da man allgemein hat: $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ ---:
\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\]
andererseits hat man nach (2):
\[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\]
wo die $H_i$ ebenso aus der Form $\Omega^i(Z)$ abgeleitet sind wie $H$ aus $Z$. Nach Hilfssatz c) (in der Ausdehnung auf $n$ Variable) kommt somit: $\varphi_i=\sum PH_i$, und folglich:
\begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation}
\emph{als allgemeinste Reihenentwicklung einer Form von $n$ Reihen von je $n$ Variabeln nach Polaren von Formen von nur $n-1$ Reihen.}

Die Reihenentwicklung für Formen von $N$ Reihen von $n$ Variabeln $(N<n)$ gewinnt man daraus bekanntlich durch eine einfache Substitution. Wir setzen (für $N=3$, $n>3$):
\[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z
\]
und entwickeln $H(u,v,w)=Z(\xi,\eta,\zeta)$ nach (3). Man hat dann, da $\xi,\eta,\zeta$ nur in den Verbindungen $u,v,w$ auftreten:
\[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots;
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\]
Vermöge der Spezialisierung: $\xi_1=\eta_2=\zeta_3=1$; $\xi_2=\xi_3=\cdots=\zeta_2=0$ geht $H(u,v,w)$ über in $H(x,y,z)$, $\nabla_{uvw}(xyz)$ bis auf einen Zahlfaktor in $\nabla_{xyz}(xyz)=\nabla_{xyz}$, da die Anwendung von $(y\partial/\partial x)$ usw. auf die Determinanten $(xyz)_{ikl}$ diese zum Verschwinden bringt. Da Entsprechendes auch bei $N$ Reihen gilt, folgt somit aus (3) eine Entwicklung:
\begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation}
wo die $\Phi_i$ aus $\nabla^i_{A_1\ldots A_N}H$ durch Prozesse $P$ hervorgegangen und nur noch die Reihen $A_1\cdots
A_{N-1}$ enthalten, abgesehen von den in $\nabla^i$ auftretenden Determinantenverbindungen --- die wie erwähnt bei der Polarisation nicht in Betracht kommen.

Ersetzt \NFolio{8}{102}man daher diese Determinanten in $\nabla^i$ durch Unbestimmte $p$, so kann man die entstehenden Formen wieder nach (4) entwickeln; und erhält so schließlich eine Entwicklung
\begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=\text{Determinanten der }A_1\cdots A_N},
\tag{5}
\end{equation}
wo die $\psi$ aus der Ausgangsform durch Prozesse $P$ und $\nabla_{A_1\ldots A_N}(p)$, $\nabla_{A_1\ldots A_{N-1}}(p)$ usw. hervorgehen. Mit diesen Entwicklungen und ihren Kombinationen --- indem man etwa auf die in (1) auftretenden Formen $Z$ (3) und hierauf (4) und (5) anwendet --- \emph{sind alle bekannten Entwicklungen für Formen von beliebig vielen Reihen von je $n$ kogredienten Variabeln erschöpft}.

Erlangen, 5. Januar 1915.

\PaperStart{9}{1916}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}\NFolio{9}{103}
\setcounter{footnote}{0}

\section*{9. Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}
\begin{center}
Von Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 77 (1916), S. 103--128
\end{center}

Vermöge des Wohlordnungssatzes hat E. Zermelo einen Bereich von
\glqq{}ganzen transzendenten Zahlen\grqq{} konstruiert, d. h. einen Zahlbereich
$\mathfrak G$, dem die folgenden \emph{abstrakten} Eigenschaften zukommen:
\begin{enumerate}
\item[I.] Summe, Differenz und Produkt zweier Zahlen aus $\mathfrak G$ ist wieder
eine Zahl aus $\mathfrak G$.
\item[II.] Jede reelle oder komplexe Zahl ist Quotient zweier Zahlen aus $\mathfrak G$.
\item[III.] Jede ganze rationale (bzw. algebraische) Zahl ist Element von $\mathfrak G$.
\item[IV.] Keine nicht-ganze rationale (bzw. algebraische) Zahl gehört zu
$\mathfrak G$.\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen,
Math. Ann. 75, S. [434] (1914).}
\end{enumerate}

Die Konstruktion beruht darauf, daß der Wohlordnungssatz die Existenz
einer \emph{algebraischen Basis} aller Zahlen erkennen läßt; d. h. eines
\emph{Systems} $\mathsf{H}$ \emph{von Zahlen} $\eta$, \emph{zwischen denen keine
algebraischen Beziehungen bestehen, welche aber alle übrigen Zahlen algebraisch
auszudrücken gestatten}. Diese Basiszahlen $\eta$ lassen sich wegen der
algebraischen Unabhängigkeit als \emph{Unbestimmte} auffassen, und der gesuchte
Bereich geht somit über in einen \emph{Integritätsbereich aus rationalen und
algebraischen Funktionen von Unbestimmten} $\eta$\srcfn{**)}{Aus diesem Grunde
laufen die Überlegungen der vorliegenden Arbeit teilweise parallel denjenigen
der früheren Arbeit der Verf.: Körper und Systeme rationaler Funktionen,
Math. Ann. 76, S. 161 (1915).}, deren Koeffizienten dem Körper $\mathsf{K}$ aller
algebraischen Zahlen angehören. Der spezielle, von Zermelo konstruierte
Bereich $\mathfrak G_\eta$ ist dann durch die folgenden \emph{Basiseigenschaften}
charakterisiert:

$\mathfrak G_\eta$ enthält:
\begin{enumerate}
\item[1)] alle Basiszahlen $\eta$,
\item[2)] alle Polynome der $\eta$ mit ganzzahligen\srcfn{***)}{Unter
\glqq{}ganzzahlig\grqq{} soll durchweg verstanden werden, daß die Koeffizienten dem
Integritätsbereich $[\mathsf{K}]$ \emph{aller \protect\Example{34}ganzen algebraischen Zahlen} angehören. Zur
Definition von $\mathfrak G_\eta$ würde es bei 1) bis 5) auch genügen, nur
ganze rationale Zahlkoeffizienten in Betracht zu ziehen; für allgemeinere
Bereiche würden aber dann die Basiseigenschaften weniger einfach werden.}
Koeffizienten,
\item[3)] alle ganzen algebraischen Funktionen der $\eta$ mit ganzzahligen
Koeffizienten.
\end{enumerate}
$\mathfrak G_\eta$ schließt aus:
\begin{enumerate}
\item[4)] alle rational-gebrochenen Funktionen der $\eta$ mit ganzzahligen
Koeffizienten,
\item[5)] alle algebraisch-gebrochenen Funktionen der $\eta$ mit ganzzahligen
Koeffizienten.\srcfn{*)}{Zermelo, a. a. O., § 3.}
\end{enumerate}

Nun zeigt sich leicht (vgl. \NFolio{9}{104}die Beispiele in § 2 und 3), daß es von dem
Zermeloschen Bereich $\mathfrak G_\eta$ \emph{wesentlich verschiedene}
Bereiche $\mathfrak G$ gibt --- d. h. Bereiche $\mathfrak G$, denen bei
\emph{keiner Wohlordnung} alle Basiseigenschaften 1) bis 5) zukommen, und die
sich folglich bei keiner Wohlordnung durch die Zermelosche Konstruktion
erzeugen lassen; mit andern Worten: es gibt Bereiche $\mathfrak G$, die sich
\emph{nicht} eineindeutig und isomorph auf $\mathfrak G_\eta$ abbilden lassen.
Somit entsteht die Frage nach den \emph{allgemeinsten Bereichen aus ganzen
transzendenten Zahlen}, die im folgenden vollständig beantwortet wird.

Hierzu ist vorerst festzustellen, welche der Basiseigenschaften Folgen der
abstrakten Definitionseigenschaften, und welche durch die spezielle Konstruktion
bedingt sind. Es zeigt sich (§ 1), daß zu jedem vorgegebenen Bereich
$\mathfrak G$ eine Wohlordnung existiert, so daß die Basiseigenschaften 1) und
2) erfüllt sind; \emph{jeder Bereich $\mathfrak G$ läßt sich somit vermöge
einer algebraischen Basis aller Zahlen konstruieren}. Von den weiteren
Basiseigenschaften braucht keine erfüllt zu sein (§ 2 und 3). Daraus folgt
insbesondere, daß eine weitere abstrakte Eigenschaft des Zermeloschen Bereichs
nicht allen Bereichen $\mathfrak G$ zukommt: Die \emph{algebraisch-ganze
Abgeschlossenheit}. Sie läßt sich so formulieren:
\begin{enumerate}
\item[V.] Jede von endlich vielen Zahlen aus $\mathfrak G$ algebraisch-ganz
und ganzzahlig abhängende Zahl gehört zu $\mathfrak G$.
\end{enumerate}

Die speziellen Bereiche, denen neben I---IV auch V zukommt, seien als Bereiche
$\mathfrak H$ aus \emph{algebraisch-ganzen transzendenten} Zahlen bezeichnet.
Für die allgemeinsten Bereiche $\mathfrak H$ ergeben sich die einfachen
Resultate (§ 4):
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller vermöge der gleichen Basis $\mathsf{H}$
konstruierbaren Bereiche $\mathfrak H$ ist gegeben durch alle ganzen
algebraischen Funktionen der Basis --- also durch den Zermeloschen Bereich
$\mathfrak G_\eta$, der selbst ein Bereich $\mathfrak H$ ist.} (Damit ist
zugleich eine abstrakte Charakterisierung des Zermeloschen Bereichs gewonnen.)
\item[b)] \emph{Jeder Bereich $\mathfrak H$ entsteht durch algebraisch-ganze
Adjunktion\srcfn{**)}{Erklärung des Ausdrucks in § 4.} eines beliebigen Systems
$\mathfrak S(\eta)$ zu $\mathfrak G_\eta$, wobei $\mathfrak S(\eta)$ nur der
einen Bedingung zu genügen hat, daß durch die Adjunktion keine
algebraisch-gebrochene Zahl in den Bereich eintritt.}
\end{enumerate}

Weniger einfach sind die Resultate für die allgemeinsten Bereiche $\mathfrak G$
\NFolio{9}{105}bei Zugrundelegung einer algebraischen Basis. Hier ist der Durchschnitt aller
Bereiche $\mathfrak G$ selbst kein Bereich $\mathfrak G$; und auch die
Konstruktion der allgemeinsten Bereiche ist infolgedessen schwieriger zu
übersehen (§ 5).

Um analoge Resultate wie für die Bereiche $\mathfrak H$ zu erhalten, wird die
algebraische Basis ersetzt durch eine \emph{rationale Basis} $\Theta$ --- d. h.
durch ein \emph{System} $\Theta$ \emph{von Zahlen} $\vartheta$, \emph{welche
alle Zahlen rational auszudrücken gestatten, während bei mindestens einer
Wohlordnung keine Basiszahl sich rational durch endlich viele vorangehende
darstellen läßt}. Dieser rationalen Basis $\Theta$ muß noch die Nebenbedingung
auferlegt werden, daß der aus allen ganzzahligen Polynomen der $\vartheta$
bestehende Integritätsbereich $[\Theta]$ keine algebraisch-gebrochene Zahl
enthält. (Die Konstruktion einer solchen Basis mit Nebenbedingung wird in § 7
gezeigt.) Dann ergeben sich für die allgemeinsten Bereiche $\mathfrak G$ ---
die man auch als Bereiche aus \emph{rational-ganzen transzendenten} Zahlen
bezeichnen könnte --- wieder die einfachen Resultate (§ 6):
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller vermöge der gleichen rationalen Basis
$\Theta$ konstruierbaren Bereiche $\mathfrak G$ ist gegeben durch alle ganzen
rationalen Funktionen der Basis --- also durch den Bereich $[\Theta]$, der selbst
ein Bereich $\mathfrak G$ ist.}
\item[b)] \emph{Jeder Bereich $\mathfrak G$ entsteht durch rational-ganze
Adjunktion eines beliebigen Systems $\mathfrak S(\vartheta)$ zu $[\Theta]$,
wobei $\mathfrak S(\vartheta)$ nur der einen Bedingung zu genügen hat, daß durch
die Adjunktion keine algebraisch-gebrochene Zahl in den Bereich eintritt.}
\end{enumerate}

Um vollständige Analogie mit den Bereichen $\mathfrak H$ zu haben, müßte man
in die Definitionseigenschaften III und IV für die Bereiche $\mathfrak G$ die
\emph{algebraischen} Zahlen nicht mit aufnehmen. Bei dieser Modifikation von III und
IV ist die Konstruktion der ganzen Elemente mittels einer rationalen Basis auf
jeden \emph{beliebigen} Körper übertragbar (§ 10), während die Zermelosche
Konstruktion die algebraische Abgeschlossenheit des Körpers zur Voraussetzung
hat.

\emph{Durchläuft $\mathsf{H}$ jede algebraische, bzw. $\Theta$ jede der Nebenbedingung
genügende rationale Basis, so ergeben die Resultate} a) \emph{und} b) \emph{die Gesamtheit
aller Bereiche $\mathfrak H$ und $\mathfrak G$.} Faßt man alle isomorphen
Bereiche zu einer Klasse zusammen, so läßt sich aus dieser Gesamtheit eine
Teilmenge herausgreifen, die die Gesamtheit aller --- nach § 9 mindestens
abzählbar unendlich vielen --- Klassen repräsentiert (§ 8).

\par\Needspace{5.8\baselineskip}\begin{center}§ 1.\\[0.3em]\textbf{Nachweis der Basiseigenschaften 1) und 2) für alle Bereiche
$\mathfrak G$.}\end{center}\nopagebreak[4]

Es \NFolio{9}{106}sei $\mathfrak G$ irgend ein vorgegebener Bereich aus ganzen transzendenten
Zahlen, dem also die abstrakten Eigenschaften I---IV zukommen. Nach dem von
E. Zermelo --- auf den Körper aller komplexen Zahlen --- angewandten Verfahren
greifen wir aus $\mathfrak G$ eine \emph{algebraische Basis} $\mathsf{H}$ \emph{aller
Zahlen aus $\mathfrak G$} heraus. Da nach II sich \emph{jede} reelle oder
komplexe Zahl als Quotient zweier Zahlen aus $\mathfrak G$ darstellen läßt, ist
$\mathsf{H}$ zugleich eine algebraische Basis \emph{aller} Zahlen. Zu jedem vorgegebenen
Bereich $\mathfrak G$ läßt sich also die algebraische Basis aller Zahlen so
wählen, daß sie zu $\mathfrak G$ gehört, daß somit die \emph{Basiseigenschaft} 1) \emph{%
erfüllt ist.} $\mathfrak G$ enthält ferner nach III den Integritätsbereich $[\mathsf{K}]$
aller ganzen algebraischen Zahlen, und somit nach I auch alle Polynome der
Basisgrößen $\eta$ mit Koeffizienten aus $[\mathsf{K}]$, d. h. alle ganzzahligen Polynome
der $\eta$, die den Integritätsbereich $[\mathsf{H}]$ bilden. Es ist also auch die
\emph{Basiseigenschaft} 2) \emph{immer erfüllt;} d. h. \emph{jeder Bereich
$\mathfrak G$ läßt sich vermöge einer algebraischen Basis $\mathsf{H}$ aller Zahlen
konstruieren derart, daß $\mathfrak G$ den Integritätsbereich $[\mathsf{H}]$ als Teiler
enthält.}

\srcspaced{Bemerkung:} Natürlich kann man trotzdem, ausgehend von einer Basis $\mathsf{H}$,
einen Bereich $\mathfrak G$ konstruieren, dem die Basiseigenschaften 1) und 2)
nicht gerade in bezug auf $\mathsf{H}$ zukommen, sondern in bezug auf irgend eine andere
Basis $\mathsf{H}'$. Es gehe etwa $\mathfrak G'$ aus dem Zermeloschen Bereich
$\mathfrak G_\eta$ dadurch hervor, daß man in der ganzen Konstruktion irgend
eine Basisgröße $\eta$ durch ein Polynom $f(\eta)$ ersetzt. $\mathfrak G'$
enthält weder $\eta$, noch $[\mathsf{H}]$; ersetzt man aber in der Basis $\mathsf{H}$ die
Basisgröße $\eta$ durch $\zeta=f(\eta)$ --- wobei $\mathsf{H}$ wieder in eine algebraische
Basis $\mathsf{H}'$ übergeht ---, so sind die Basiseigenschaften 1) und 2) für
$\mathfrak G'$ in bezug auf $\mathsf{H}'$ erfüllt.

\par\Needspace{5.8\baselineskip}\begin{center}§ 2.\\[0.3em]\textbf{Ausschluß der Basiseigenschaften 4) und 5).}\end{center}\nopagebreak[4]

Es soll nun gezeigt werden, daß die Bereiche $\mathfrak G$ keiner der weiteren
Basiseigenschaften zu genügen brauchen. \srcspaced{Vorerst} sei 4) und 5) ausgeschlossen
dadurch, daß in der Zermeloschen Konstruktion der Integritätsbereich $[\mathsf{H}]$ durch
einen Bereich aus ganzen rationalen \glqq{}Funktionalen\grqq{} ersetzt wird.

Nach Weber\srcfn{*)}{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe § 96 und
97.} versteht man unter einem \emph{rationalen Funktional} jede rationale
Funktion mit rationalen Zahlkoeffizienten, in der folgenden eindeutig bestimmten
Darstellung:
\[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\]
wo $E_1$, $E_2$ zueinander teilerfremde, primitive Polynome mit ganzen
rationalen Zahlkoeffizienten, und $a$ eine positive rationale Zahl (der absolute
Betrag von $A$) bedeuten. Ist $a$ insbesondere eine \emph{ganze rationale} Zahl,
so heißt $A$ ein \emph{ganzes rationales Funktional}. \NFolio{9}{107}Als Spezialfall sind unter
den ganzen rationalen Funktionalen die ganzen rationalen Zahlen und die Polynome
mit ganzen rationalen Zahlkoeffizienten enthalten, während die rational
gebrochenen Zahlen und die Polynome mit rational gebrochenen Koeffizienten zu
den gebrochenen rationalen Funktionalen zu zählen sind.

\emph{Der Bereich $\mathfrak G$ möge nun aus der Gesamtheit $\mathfrak J$ aller
ganzen rationalen Funktionale von je endlich vielen Basisgrößen $\eta$ bestehen,
und aus allen Funktionen die algebraisch-ganz von $\mathfrak J$ abhängen} ---
d. h. die \emph{irgend} einer Gleichung genügen, deren höchster Koeffizient die Einheit,
deren übrige Koeffizienten ganze rationale Funktionale sind.

Der Nachweis der Eigenschaften I---IV für $\mathfrak G$ läuft dem entsprechenden
bei Zermelo genau parallel und sei kurz angedeutet. Vorerst ist II und III klar,
da $\mathfrak G$ den Zermeloschen Bereich $\mathfrak G_\eta$ als Teiler
enthält. Nach dem Gaußschen Satze über Polynome mit ganzen rationalen
Zahlkoeffizienten sind ferner Summe, Differenz und Produkt von ganzen rationalen
Funktionalen wieder \emph{ganze} rationale Funktionale; $\mathfrak J$ bildet
somit einen Integritätsbereich; nach bekannten Schlüssen\srcfn{*)}{Vgl. etwa
Weber, § 97, 8.} wird daher auch $\mathfrak G$ ein Integritätsbereich, womit I
erfüllt ist. Ferner folgen aus dem erweiterten Gaußschen Satze\srcfn{**)}{Weber,
§ 20, 5.} die beiden Hilfssätze: \glqq{}Hängt $z$ algebraisch-ganz von $\mathfrak J$
vermöge \emph{irgend} einer Gleichung ab, so auch vermöge der
\emph{irreduziblen} Gleichung, der $z$ in bezug auf den Körper aller rationalen
Funktionale genügt\grqq{}\srcfn{***)}{Vgl. Weber, § 97, 4.} und \glqq{}die in bezug auf den
Körper aller rationalen Zahlen irreduzible Gleichung, der eine algebraische Zahl
genügt, ist auch irreduzibel in bezug auf den Körper aller rationalen
Funktionale.\grqq{} Somit kann $\mathfrak G$ keine gebrochene algebraische Zahl
enthalten; womit IV und also alle abstrakten Eigenschaften I---IV als erfüllt
nachgewiesen sind.

\emph{Dagegen läßt sich bei keiner Wohlordnung eine Basis aus $\mathfrak G$
herausgreifen derart, daß $\mathfrak G$ alle rational- und
algebraisch-gebrochenen Funktionen der Basisgrößen ausschließt.} Denn sei
$z(\eta)$ irgend eine als Basisgröße zu wählende Funktion des Bereichs, also
definiert durch eine Gleichung:
\[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\]
wo
$A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$
ganze rationale Funktionale sind, so gehört die Funktion
$\frac{a_k}{z}$ zu $\mathfrak G$, und ebenso
$\frac{a_k}{\sqrt z}$, $\frac{a_k}{\sqrt[3]z}$ usw.\srcfn{*)}{Ganz analog läßt
sich \emph{jede} algebraische Funktion der $\eta$ durch Multiplikation mit einer ganzen
rationalen Zahl in eine Größe des Funktionalbereichs $\mathfrak G$ verwandeln.
Diesem Bereich kommt also die Eigenschaft zu, daß sich \emph{jede komplexe Zahl
als Quotient einer Größe aus $\mathfrak G$ und einer ganzen rationalen Zahl
darstellen läßt} --- in Analogie mit den algebraischen Zahlen.} Damit sind also
die \emph{Basiseigenschaften} 4) \emph{und} 5) \emph{für die Gesamtheit der Bereiche
$\mathfrak G$ ausgeschlossen.}

\srcspaced{Bemerkung:} \NFolio{9}{108}Ein Beispiel in § 3 wird zeigen, daß $\mathfrak G$ auch bei
jeder Wohlordnung \emph{rational-gebrochene Funktionale} enthalten kann, ohne eine
rational- oder algebraisch-gebrochene Zahl zu enthalten.

\par\Needspace{5.8\baselineskip}\begin{center}§ 3.\\[0.3em]\textbf{Ausschluß der Basiseigenschaft 3).}\end{center}\nopagebreak[4]

Zum Ausschluß der Basiseigenschaft 3) dient ein verallgemeinerter
\emph{Modulbereich}, bei dem als Argumente der Polynome des Bereichs nicht mehr
die Unbestimmten, sondern alle ganzen algebraischen Funktionen der
Unbestimmten\srcfn{**)}{Unter \glqq{}ganzen algebraischen Funktionen\grqq{} seien immer solche
mit \emph{ganzzahligen} Koeffizienten verstanden; also Funktionen, die irgend
einer Gleichung genügen, deren höchster Koeffizient die Einheit, deren übrige
Koeffizienten Polynome der $\eta$ mit algebraisch-ganzen Zahlkoeffizienten ---
Polynome aus $[\mathsf{H}]$ --- sind. Insonderheit gehören alle Polynome aus $[\mathsf{H}]$ zu
den ganzen algebraischen Funktionen.} auftreten, während die Unbestimmten selbst
die Rolle der Modulbasis übernehmen.

\emph{$\mathfrak G$ bestehe aus allen Größen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\end{array}
\]
\emph{wobei $\alpha$ alle algebraisch-ganzen Zahlen,
$\eta_1\cdots \eta_t$ alle Basisgrößen und $g_1(\eta)\cdots g_t(\eta)$ bei
jeder festen Kombination $\eta_1\cdots\eta_t$ einzeln alle ganzen algebraischen
Funktionen der $\eta$ durchlaufen.}\srcfn{***)}{Die Moduleigenschaft kommt den
Größen $z-\alpha$ zu.}

Daß die Eigenschaften I---IV für diesen Modulbereich erfüllt sind, ist leicht
nachzuweisen. Vorerst ist I erfüllt, da Summe, Differenz und Produkt zweier
Größen $z$ wieder von der Form (1) wird. $\mathfrak G$ enthält ferner alle
Basisgrößen $\eta$, außerdem alle Größen $\eta\cdot g(\eta)$, wo $g(\eta)$ alle
ganzen algebraischen Funktionen der $\eta$ durchläuft. Es lassen sich also alle
\emph{ganzen} algebraischen Funktionen der $\eta$, und somit alle algebraischen
Funktionen der $\eta$ überhaupt, als Quotienten zweier Größen aus $\mathfrak G$
darstellen, womit II nachgewiesen ist. In der Darstellung (1) sind weiter
insbesondere --- für $g_1=0\cdots g_t=0$ --- alle ganzen algebraischen Zahlen
enthalten; aber $z$ kann keiner gebrochenen algebraischen Zahl gleich werden.
Denn stellt $z$ eine algebraische Zahl $\beta$ dar, so folgt aus
\[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\]
\NFolio{9}{109}identisch in den $\eta$, notwendig $\beta=\alpha$. Dies zeigt die Spezialisierung
\[
 \eta_1=0\cdots \eta_t=0,
\]
bei der die Multiplikatoren $g_1(\eta)\cdots g_t(\eta)$ als \emph{ganze} algebraische
Funktionen endlich bleiben, da sie in \emph{ganze} algebraische Funktionen oder Zahlen
übergehen.\srcfn{*)}{Dieser ausführlichere Beweis für IV ist wegen des erweiterten
Beispiels am Schluß des Paragraphen gegeben. Hier würde die Bemerkung genügen,
daß $z$ nach Konstruktion eine \emph{ganze} algebraische Funktion ist.} Die Bedingungen
I---IV sind somit für $\mathfrak G$ erfüllt.

\emph{Dagegen läßt sich bei keiner Wohlordnung eine Basis aus $\mathfrak G$
herausgreifen derart, daß alle ganzen algebraischen Funktionen der Basisgrößen zu
$\mathfrak G$ gehörten.} Denn sei $z(\eta)$ irgend eine als Basisgröße zu
wählende Funktion des Bereichs --- die also die Unbestimmten $\eta$ wirklich
enthalten muß ---, so zeigen wir, daß die Funktionen
\(%
 \zeta=\sqrt[\nu]{z-\alpha}
\)
von einem gewissen endlichen, mit $z$ sich ändernden $\nu$ ab nicht mehr zu
$\mathfrak G$ gehören können.

Angenommen nämlich, $\zeta$ gehöre zu $\mathfrak G$, so wird es nach (1) von der
Form:
\[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\]
wo wieder $h_1(\eta)\cdots h_\tau(\eta)$ \emph{ganze} algebraische Funktionen der
$\eta$ sind; und $\eta_{i_1}\cdots\eta_{i_\tau}$ irgend welche Basisgrößen, die
insbesondere auch mit $\eta_1\cdots\eta_t$ übereinstimmen können. Hier ist
vorerst die ganze algebraische Zahl $\gamma$ gleich Null nachzuweisen. Es wird
nämlich --- da $h_1(\eta)\cdots h_\tau(\eta)$ \emph{ganze} algebraische Funktionen ---
$\zeta$ gleich $\gamma$ für
$\eta_{i_1}=0\cdots\eta_{i_\tau}=0$ bei beliebigen Werten der übrigen $\eta$;
insbesondere hat man also $\zeta$ gleich $\gamma$ für
\[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\]
Für diese Spezialisierung verschwindet aber nach (1) die Funktion $(z-\alpha)$
und mithin $\zeta$; folglich wird $\gamma=0$ und man hat:
\[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\]
Durch Erheben auf die $\nu^{\text{te}}$ Potenz ergibt sich hieraus:
\[
 \zeta^\nu=z-\alpha=F_\nu(\eta)
\]
wo $F_\nu(\eta)$ eine homogene --- nicht identisch verschwindende --- Form
$\nu^{\text{ter}}$ Dimension von $\eta_{i_1}\cdots\eta_{i_\tau}$ bedeutet, deren
Koeffizienten ganze algebraische Funktionen der $\eta$ sind. Nun genügt
$z-\alpha$, das nach (1) eine \emph{ganze} algebraische Funktion der $\eta$,
einer in bezug auf $[\mathsf{H}]$ irreduzibeln Gleichung
\[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\]
wo der letzte Koeffizient $C(\eta)$ --- das Produkt von $(z-\alpha)$ mit seinen
Konjugierten --- ein Polynom ist, dessen \emph{Grad} $\lambda$ sei. Andererseits
ergibt \NFolio{9}{110}sich aus $z-\alpha=F_\nu(\eta)$ durch Multiplikation von $F_\nu(\eta)$
mit den entsprechenden Konjugierten:
\[
 C(\eta)=G_{\nu\varkappa}(\eta),
\]
wo $G_{\nu\varkappa}(\eta)$ eine homogene Form $\nu\varkappa^{\text{ter}}$ Dimension von
$\eta_{i_1}\cdots\eta_{i_\tau}$ bedeutet, deren Koeffizienten Polynome der
$\eta$ sind. $G_{\nu\varkappa}$ ist also \emph{mindestens vom Grade} $\nu\varkappa$ in $\eta$
oder $\lambda\geqq\nu\varkappa$; d. h. \emph{die Funktionen
$\sqrt[\nu]{z-\alpha}$, für die $\nu>\frac{\lambda}{\varkappa}$, gehören nicht zu
$\mathfrak G$. Die Basiseigenschaft} 3) \emph{ist somit für die Gesamtheit der
Bereiche $\mathfrak G$ ausgeschlossen.}

\srcspaced{Bemerkung:} Eine geringfügige Verallgemeinerung des eben konstruierten
Bereichs führt zu einem Bereich $\mathfrak G$, der bei jeder Wohlordnung auch
\emph{gebrochene} Funktionale enthält. $\mathfrak G$ bestehe aus allen Größen
\[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\]
wo aber jetzt $\gamma(\eta)$ alle algebraisch-ganzen, aber \emph{nicht
notwendig ganzzahligen} Funktionen der $\eta$ durchlaufen. Der Nachweis der
Eigenschaften I---IV bleibt der gleiche wie oben. Da $\mathfrak G$ aber neben
jeder Funktion $z$ auch $a\cdot(z-\alpha)$ enthält, nur $a$ eine beliebige
rationale oder algebraisch-gebrochene Zahl bedeutet, treten bei jeder Wohlordnung
auch gebrochene Funktionale auf.

\par\Needspace{5.8\baselineskip}\begin{center}§ 4.\\[0.3em]\textbf{Die allgemeinsten Bereiche aus algebraisch-ganzen
transzendenten Zahlen.}\end{center}\nopagebreak[4]

Zur bequemeren Formulierung des folgenden sei die Ausdrucksweise eingeführt:
\glqq{}\emph{Eine Größe $z$ hängt algebraisch-ganz von $\mathfrak T$ ab}\grqq{}, die besagt:
$z$ genügt \emph{irgend} einer Gleichung, deren höchster Koeffizient die Einheit,
deren übrige Koeffizienten ganzzahlige Polynome der Größen aus $\mathfrak T$
sind, wo $\mathfrak T$ irgend einen vorgegebenen Bereich bedeutet.\srcfn{*)}{Für
einen Integritätsbereich $\mathfrak T$ wird der höchste Koeffizient die Einheit,
die übrigen Koeffizienten Größen aus $\mathfrak T$.}

Ein Bereich $\mathfrak T$ heißt \emph{algebraisch-ganz abgeschlossen}, wenn er
die Bedingung erfüllt (vgl. Einleitung):
\begin{enumerate}
\item[V.] Jede Größe, die algebraisch-ganz von $\mathfrak T$ abhängt, gehört zu
$\mathfrak T$.
\end{enumerate}

Wir zeigen vorerst, daß die \emph{abstrakte Eigenschaft} V dem Zermeloschen
Bereich $\mathfrak G_\eta$ zukommt. Es möge eine Größe $z$ vermöge einer
Gleichung $f(z)=0$ algebraisch-ganz von $\mathfrak G_\eta$ abhängen; dann zeigt
die Multiplikation von $f(z)$ mit seinen in bezug auf $[\mathsf{H}]$ Konjugierten, daß
$z$ auch algebraisch-ganz von $[\mathsf{H}]$ abhängt und folglich zu $\mathfrak G_\eta$
gehört. Ebenso zeigt sich die algebraisch-ganze Abgeschlossenheit des in § 2
betrachteten Funktionalbereichs.

Daß die Eigenschaft V nicht jedem Bereich $\mathfrak G$ zukommt, zeigt der in
§ 3 betrachtete Modulbereich, der ja die Basiseigenschaft 3) nicht besitzt. \NFolio{9}{111}Noch
genauer hat sich in § 3 gezeigt, daß der Modulbereich in bezug auf \emph{kein
transzendentes} Element des Bereichs algebraisch-ganz abgeschlossen ist, während
dies natürlich nach III und IV in bezug auf \emph{jedes algebraische} Element des
Bereichs der Fall ist.

Dies führt dazu, aus der Gesamtheit der Bereiche $\mathfrak G$ vorerst
diejenigen herauszugreifen, denen auch noch die abstrakte Eigenschaft V zukommt
und die als \glqq{}\emph{Bereiche $\mathfrak H$ aus algebraisch-ganzen
transzendenten Zahlen}\grqq{} bezeichnet werden sollen.

Sei $\mathfrak H$ ein solcher Bereich, und $\mathsf{H}$ eine algebraische Basis aller
Zahlen aus $\mathfrak H$; nach II ist $\mathsf{H}$ zugleich eine algebraische Basis
\emph{aller} Zahlen. $\mathfrak H$ enthält nach III, I und V neben $\mathsf{H}$ auch alle
ganzen algebraischen Funktionen der $\eta$ --- den Zermeloschen Bereich
$\mathfrak G_\eta$ --- und es gilt somit in Analogie mit § 1: \emph{Jeder
Bereich $\mathfrak H$ aus algebraisch-ganzen transzendenten Zahlen läßt sich
vermöge einer algebraischen Basis aller Zahlen konstruieren derart, daß
$\mathfrak H$ den Zermeloschen Bereich $\mathfrak G_\eta$ als Teiler enthält.}

Sei nun $\mathsf{H}$ irgend eine algebraische Basis aller Zahlen und bezeichne
$\mathfrak M(\mathfrak H)$ die Gesamtheit aller Bereiche $\mathfrak H$, die $\mathsf{H}$ enthalten.
Jeder Bereich $\mathfrak H$ aus $\mathfrak M(\mathfrak H)$ enthält, wie eben bewiesen, den
Zermeloschen Bereich $\mathfrak G_\eta$ als Teiler; und da $\mathfrak G_\eta$
selbst ein Bereich $\mathfrak H$, ist $\mathfrak G_\eta$ \emph{größter
gemeinsamer Teiler oder Durchschnitt aller Bereiche $\mathfrak H$ aus
$\mathfrak M(\mathfrak H)$}. Damit ist $\mathfrak G_\eta$ abstrakt definiert; zugleich
folgt direkt, daß $\mathfrak M(\mathfrak H)$ abgeschlossen ist in bezug auf
Durchschnittsbildung, d. h. daß auch der Durchschnitt aller Bereiche
$\mathfrak H$ eines jeden Teilsystems aus $\mathfrak M(\mathfrak H)$ zu $\mathfrak M(\mathfrak H)$
gehört. Denn als Durchschnitt ist I und V erfüllt; II und III folgt daraus, daß
$\mathfrak G_\eta$ Teiler ist; IV folgt, da der Durchschnitt ein Teiler von
$\mathfrak H$.

Wie das Beispiel des Funktionalbereichs in § 2 zeigt, enthalten die Bereiche
$\mathfrak H$ im allgemeinen noch weitere Funktionen außer $\mathfrak G_\eta$.
Sei $\psi(\eta)$ eine solche (rationale oder algebraische) Funktion der $\eta$;
dann gehören nach I zu $\mathfrak H$ auch alle ganzen rationalen Verbindungen
von $\psi$ und je endlich vielen Funktionen aus $\mathfrak G_\eta$; der so
entstehende Integritätsbereich --- der aus allen Polynomen von $\psi$ mit
Koeffizienten aus $\mathfrak G_\eta$ besteht --- sei mit $[\mathfrak G_\eta,\psi]$
bezeichnet und der dazu führende Prozeß als \glqq{}\emph{rational-ganze Adjunktion
von $\psi$ zu $\mathfrak G_\eta$.}\grqq{} Nach V gehören ferner zu $\mathfrak H$ alle
Funktionen, die algebraisch-ganz von $[\mathfrak G_\eta,\psi]$ abhängen; der so
entstehende Bereich sei mit $\{\mathfrak G_\eta,\psi\}$ bezeichnet und der dazu
führende Prozeß als \glqq{}\emph{algebraisch-ganze Adjunktion von $\psi$ zu
$\mathfrak G_\eta$.}\grqq{} $\{\mathfrak G_\eta,\psi\}$ besteht aus allen ganzen
algebraischen Funktionen von $\psi$ mit Koeffizienten aus $\mathfrak G_\eta$ und
ist folglich nach bekannten Schlüssen\srcfn{*)}{Vgl. etwa Weber, § 97, 6 und 7.}
Integritätsbereich.

Wir zeigen, daß $\{\mathfrak G_\eta,\psi\}$ auch algebraisch-ganz abgeschlossen
ist, d. h. die Bedingung V erfüllt. In der Tat, es möge $z$ algebraisch-ganz von
$\{\mathfrak G_\eta,\psi\}$ abhängen vermöge einer Gleichung:
\[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\]
wo $a\cdots c$ als Größen aus $\{\mathfrak G_\eta,\psi\}$ Gleichungen mit
Koeffizienten aus $[\mathfrak G_\eta,\psi]$ genügen:
\[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\]
\NFolio{9}{112}deren Wurzeln durch $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$
gegeben seien. Bildet man nun das Produkt über alle Kombinationen der Wurzeln:
\[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\]
so hat $g(z)$ als höchsten Koeffizienten die Einheit, als übrige Koeffizienten
Größen aus $[\mathfrak G_\eta,\psi]$, und $z$ gehört folglich zu
$\{\mathfrak G_\eta,\psi\}$.\srcfn{*)}{Durch die Definition des
Algebraisch-ganzen an \emph{irgend} einer Gleichung wird also für den Nachweis
von I und V der Irreduzibilitätsbegriff in bezug auf einen Grundkörper
entbehrlich. Vgl. auch § 2, wo nur zum Nachweis von IV der Hilfssatz benötigt
wird, der von der Definition des Algebraisch-ganzen an einer beliebigen Gleichung
zu der irreduzibeln übergeht. Da dieser Hilfssatz im vorliegenden Fall im
allgemeinen nicht mehr gilt, ist IV der Funktion $\psi$ als besondere Bedingung
aufzuerlegen.}

Dem Bereich $\{\mathfrak G_\eta,\psi\}$ kommen somit die Eigenschaften I und V
zu; und da $\mathfrak G_\eta$ ein Teiler des Bereichs, auch II und III. Ob IV
erfüllt ist, hängt von der Wahl von $\psi$ ab; IV ist z. B. nicht erfüllt für
$\psi=\frac{1}{n\cdot\eta}$, da hier $\frac1n$ zum Bereich gehört; wohl aber
nach § 2 für $\psi=\frac1\eta$ oder auch für $\psi=\frac{\eta}{n}$. Stellt
nämlich in diesem letzteren Fall eine Funktion aus $\{\mathfrak G_\eta,\psi\}$
eine algebraische Zahl dar, so bleibt ihr Wert erhalten für $\eta=0$; dadurch
geht sie aber in eine Funktion aus $\mathfrak G_\eta$ und folglich in eine ganze
algebraische Zahl über.

\emph{$\{\mathfrak G_\eta,\psi\}$ wird also ein Bereich $\mathfrak H$, sobald
man $\psi$ die Bedingung auferlegt, daß durch die algebraisch-ganze Adjunktion
keine algebraisch-gebrochene Zahl in den Bereich eintritt.}

Ganz analog ist die \emph{rational-ganze}, bzw. \emph{algebraisch-ganze Adjunktion eines
beliebigen Systems} $\mathfrak S$ von rationalen oder algebraischen Funktionen der
$\eta$ \emph{zu} $\mathfrak G_\eta$ zu definieren. Die rational-ganze Adjunktion führt
zu dem Integritätsbereich $[\mathfrak G_\eta,\mathfrak S]$, der aus allen
ganzzahligen Polynomen von je endlich vielen Größen aus $\mathfrak G_\eta$ und
$\mathfrak S$ besteht. Die algebraisch-ganze Adjunktion ergibt den Bereich
$\{\mathfrak G_\eta,\mathfrak S\}$, der aus allen von
$[\mathfrak G_\eta,\mathfrak S]$ algebraisch-ganz \NFolio{9}{113}abhängenden Größen besteht.
Es zeigt sich wörtlich wie oben, daß der Integritätsbereich
$\{\mathfrak G_\eta,\mathfrak S\}$ algebraisch-ganz abgeschlossen ist, ferner II
und III erfüllt sind, und es gilt somit wie oben:

\emph{$\{\mathfrak G_\eta,\mathfrak S\}$ wird ein Bereich $\mathfrak H$, sobald
man $\mathfrak S$ die Bedingung auferlegt, daß durch die algebraisch-ganze
Adjunktion keine algebraisch-gebrochene Zahl in den Bereich eintritt} --- (daß
$\mathfrak S$ ein zulässiges System wird).\srcfn{*)}{Allgemein zeigt sich analog:
Ist $\mathfrak T$ ein beliebiger Bereich, und bezeichnet $\{\mathfrak T\}$ die
Gesamtheit der von $\mathfrak T$ algebraisch-ganz abhängenden Größen, so ist
$\{\mathfrak T\}$ algebraisch-ganz abgeschlossen.}

Es ist nun wichtig, daß auch die Umkehrung gilt, so daß die Bereiche
$\{\mathfrak G_\eta,\mathfrak S\}$ tatsächlich alle Bereiche $\mathfrak H$ aus
$\mathfrak M(\mathfrak H)$ erschöpfen, wenn $\mathfrak S$ alle zulässigen Systeme
durchläuft. Sei nämlich $\mathfrak H$ irgend ein Bereich aus $\mathfrak M(\mathfrak H)$
und bezeichne $\mathfrak L=\mathfrak H-\mathfrak G_\eta$ das System, das aus
allen nicht zu $\mathfrak G_\eta$ gehörigen Funktionen aus $\mathfrak H$ gebildet
wird. Nach V enthält $\mathfrak H$ den Bereich $\{\mathfrak G_\eta,\mathfrak L\}$
als Teiler; $\{\mathfrak G_\eta,\mathfrak L\}$ ist aber auch durch $\mathfrak H$
teilbar, denn er enthält $\mathfrak G_\eta$ und $\mathfrak L$ und da diese kein
gemeinsames Element besitzen, auch $\mathfrak H$. Mithin kommt:
$\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$; und da IV für $\mathfrak H$
erfüllt ist, ist $\mathfrak L$ natürlich ein zulässiges System.\srcfn{**)}{Es kann
schon die Adjunktion eines Teilsystems von $\mathfrak L$ genügen; z. B. entsteht
der Funktionalbereich des § 2 durch algebraisch-ganze Adjunktion aller ganzen
rationalen Funktionale --- mit Ausnahme der Polynome --- zu $\mathfrak G_\eta$.}

Durchläuft $\mathsf{H}$ jede mögliche algebraische Basis, so durchläuft --- wie anfangs
bewiesen --- $\mathfrak M(\mathfrak H)$ die Gesamtheit aller Bereiche $\mathfrak H$; die
Frage nach den allgemeinsten Bereichen $\mathfrak H$ aus algebraisch-ganzen
transzendenten Zahlen ist somit vollständig beantwortet durch die Resultate dieses
Paragraphen:
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller Bereiche $\mathfrak H$ aus
$\mathfrak M(\mathfrak H)$ ist gegeben durch den Zermeloschen Bereich $\mathfrak G_\eta$,
der selbst ein Bereich $\mathfrak H$ ist; $\mathfrak M(\mathfrak H)$ ist abgeschlossen in
bezug auf die Durchschnittbildung.}
\item[b)] \emph{Jeder Bereich $\mathfrak H$ aus $\mathfrak M(\mathfrak H)$ entsteht durch
algebraisch-ganze Adjunktion eines zulässigen Systems $\mathfrak S$ zu
$\mathfrak G_\eta$. Durchläuft $\mathsf{H}$ jede mögliche algebraische Basis, so
durchläuft $\mathfrak M(\mathfrak H)$ die Gesamtheit aller Bereiche $\mathfrak H$.}\srcfn{***)}{Die
zulässigen Systeme $\mathfrak S$ lassen sich folgendermaßen finden. Man
unterwerfe alle algebraisch-gebrochenen Funktionen der $\eta$ irgend einer
Wohlordnung $\Omega$, und nehme zu $\mathfrak S$ alle Funktionen mit Ausnahme
derjenigen, die zu $\mathfrak G_\eta$ und den vorangehenden aufgenommenen
algebraisch-ganz adjungiert, eine algebraisch-gebrochene Zahl erzeugen. Mit
diesem Verfahren kann an jeder beliebigen Stelle abgebrochen werden. Durchläuft
$\Omega$ jede Wohlordnung, und wird zu jedem festen $\Omega$ an jeder beliebigen
Stelle abgebrochen, so sind damit alle zulässigen Systeme $\mathfrak S$
erschöpft.}
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}§ 5.\\[0.3em]\textbf{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen bei Zugrundelegung einer algebraischen Basis.}\end{center}\nopagebreak[4]

Es sei $\mathsf{H}$ \NFolio{9}{114}irgend eine algebraische Basis aller Zahlen, und es bezeichne
$\mathfrak M(\mathfrak G)$ die Gesamtheit aller Bereiche $\mathfrak G$, die $\mathsf{H}$
und folglich $[\mathsf{H}]$ enthalten. Durchläuft $\mathsf{H}$ jede beliebige Basis, so
durchläuft $\mathfrak M(\mathfrak G)$ die Gesamtheit aller Bereiche
$\mathfrak G$; wir können uns deshalb wie in § 4 auf die Betrachtung der
Bereiche $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$ beschränken.

Die Bereiche $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$ enthalten alle
$[\mathsf{H}]$ zum Teiler; da aber $[\mathsf{H}]$ selbst kein Bereich $\mathfrak G$, läßt sich
nicht wie in § 4 schließen, daß $[\mathsf{H}]$ größter gemeinsamer Teiler ist. Daß dies
trotzdem der Fall, zeigt eine abzählbare Menge von Bereichen $\mathfrak G$ aus
$\mathfrak M(\mathfrak G)$, die durch geringe Verallgemeinerung aus dem
Modulbereich in § 3 hervorgehen und die tatsächlich außer $[\mathsf{H}]$ kein weiteres
Element gemein haben.

\emph{Die Bereiche $\mathfrak G_\nu$} $(\nu=1,2\cdots$ in inf.$)$ \emph{mögen
für jedes feste $\nu$ bestehen aus allen Größen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\end{array}
\]
\emph{wobei $f(\eta)$ alle ganzzahligen Polynome der $\eta$;
$\eta_1\cdots\eta_t$ alle Basisgrößen und $g_1(\eta)\cdots g_t(\eta)$ bei
jeder festen Kombination $\eta_1^\nu\cdots\eta_t^\nu$ einzeln alle ganzen
algebraischen Funktionen der $\eta$ durchlaufen mögen.}

Es zeigt sich analog wie in § 3, daß den Bereichen $\mathfrak G_\nu$ die
abstrakten Eigenschaften I---IV zukommen; $\mathfrak G_\nu$ enthält nur ganze
algebraische Funktionen und ist für $\nu=1$ mit dem Bereich des § 3 identisch.
Wir zeigen nun, daß die Bereiche $\mathfrak G_\nu$ außer den Polynomen
$f(\eta)$ aus $[\mathsf{H}]$ kein weiteres Element gemein haben. Sei nämlich $z$ eine
beliebige ganze algebraische --- nicht rationale --- Funktion der $\eta$, die der
in bezug auf $[\mathsf{H}]$ irreduzibeln Gleichung
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0
\end{array}
\]
genügen möge, wo also $\varkappa>1$; und sei $\lambda$ die größte unter den
Gradzahlen der Polynome $a_1(\eta)\cdots a_\varkappa(\eta)$. Gehört $z$ zu
$\mathfrak G_\nu$, so genügt die Größe $\zeta=z-f(\eta)$ der --- in bezug auf
$[\mathsf{H}]$ --- ebenfalls irreduzibeln Gleichung:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0,
\end{array}
\]
wobei $b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$ --- als symmetrische Funktionen
der $\zeta$ --- nach (1) als Glieder niedrigster Dimension solche von mindestens
der Dimension $\nu,2\nu,\cdots,\varkappa\nu$ enthalten. Der Vergleich von (2) und
(3) ergibt:
\[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\]
Genügt daher die Größe $\xi=z+\frac{a_1(\eta)}{\varkappa}$ der Gleichung:
\srcnumdisplay[3.2em]{(4)}{%
\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
}
so wird:
\srcnumdisplay[3.2em]{(5)}{%
\xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};\qquad
c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}
}
wo also $b_1(\eta)$ \NFolio{9}{115}mit Gliedern von mindestens der Dimension $\nu$ beginnt.
Nun sind die $c_i(\eta)$, wie der Vergleich von (2) mit (4) zeigt, vom Grade
$\varkappa$ in den Koeffizienten $a_i(\eta)$ von (2), also \emph{höchstens} vom Grade
$\varkappa\cdot\lambda$ in $\eta$; andererseits beginnen alle $b_i(\eta)$ mit Gliedern
von mindestens der Dimension $\nu$. Wählt man daher
$\nu>\varkappa\cdot\lambda$, so ergibt sich aus (5):
\[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{oder}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\]
d. h. $z$ wird gegen die Annahme rational in den $\eta$. Es folgt also:

Ist $z$ eine ganze algebraische, nicht rationale Funktion der $\eta$, so
kann $z$ zu keinem Bereich $\mathfrak G_\nu$ gehören für den
$\nu>\varkappa\lambda$, oder:

\emph{Der Durchschnitt aller Bereiche $\mathfrak G$ aus
$\mathfrak M(\mathfrak G)$ ist gegeben durch den Integritätsbereich $[\mathsf{H}]$, der
selbst kein Bereich $\mathfrak G$; $\mathfrak M(\mathfrak G)$ ist also nicht
abgeschlossen in bezug auf Durchschnittbildung.}

Infolgedessen ist auch die Konstruktion der allgemeinsten Bereiche $\mathfrak G$
vermöge einer algebraischen Basis schwieriger zu übersehen als die der Bereiche
$\mathfrak H$. Dem Bereiche $[\mathsf{H}]$ kommen die Eigenschaften I, III und IV zu;
adjungiert man daher ein beliebiges System $\mathfrak S$ rational-ganz, so
bleiben für den entstehenden Integritätsbereich $[\mathsf{H},\mathfrak S]$ die
Eigenschaften I und III erhalten, während IV eine besondere Bedingung für
$\mathfrak S$ bildet. Damit ein Bereich $\mathfrak G$ entsteht, ist auch II noch
$\mathfrak S$ als Bedingung aufzuerlegen, oder anders ausgedrückt: Zu jedem in
bezug auf $(\mathsf{H})$\srcfn{*)}{$(\mathsf{H})$ bedeutet den aus allen rationalen Funktionen der
$\eta$, mit algebraischen Zahlkoeffizienten, bestehenden Körper.} endlichen
Körper $\mathfrak K$ über $(\mathsf{H})$ muß es einen in bezug auf $\mathfrak K$
endlichen Körper $\mathfrak L$ über $\mathfrak K$ geben, so daß
$[\mathsf{H},\mathfrak S]$ ein primitives Element aus $\mathfrak L$ enthält.\srcfn{**)}{Vgl.
dazu § 7.} Umgekehrt läßt sich auch jeder Bereich $\mathfrak G$ aus
$\mathfrak M(\mathfrak G)$ in der Form $[\mathsf{H},\mathfrak S]$ darstellen; und man
erhält somit alle Bereiche $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$, wenn
$\mathfrak S$ alle derart eingeschränkten Systeme durchläuft. Die Struktur der
Systeme $\mathfrak S$ wird sich einfacher im nächsten Paragraphen vermöge der
\glqq{}rationalen Basis\grqq{} ergeben; wodurch zugleich eine vollständige Analogie zu den
Sätzen des § 4 gewonnen wird.

\par\Needspace{5.8\baselineskip}\begin{center}§ 6.\\[0.3em]\textbf{%
Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen bei\\
Zugrundelegung einer rationalen Basis.}\end{center}\nopagebreak[4]

In Analogie mit der algebraischen Basis ist die rationale Basis zu definieren:
\glqq{}Ein System $\Theta$ von \NFolio{9}{116}Zahlen $\vartheta$ heißt eine rationale Basis aller
Zahlen, wenn $\Theta$ jede Zahl rational --- mit Koeffizienten aus
$\mathsf{K}$\srcfn{*)}{Unter rationalen Funktionen sollen immer solche mit algebraischen
Zahlkoeffizienten verstanden werden; diese \emph{algebraischen} Zahlkoeffizienten sind
wegen III und IV in die Definition aufgenommen. Entsprechender wäre es,
\emph{rationale} Zahlkoeffizienten sowohl in III und IV wie bei der Definition der
rationalen Basis zu verlangen. Die Schlüsse von § 6 und 7 bleiben dabei wörtlich
erhalten, wenn man nur den Körper $\mathsf{K}$ aller algebraischen Zahlen durch den
Körper aller rationalen Zahlen ersetzt.} --- auszudrücken gestattet, während
bei mindestens einer Wohlordnung keine Basiszahl sich rational --- mit
Koeffizienten aus $\mathsf{K}$ --- durch endlich viele vorangehende Basiszahlen
ausdrücken läßt.\grqq{}\srcfn{**)}{Im Gegensatz zu der linearen und algebraischen Basis
spielt hier die Anordnung der Elemente eine Rolle. In der Anordnung
$\eta,\sqrt{\eta}$ sind z. B. beide Elemente aufzunehmen, in der umgekehrten
nur $\sqrt{\eta}$.}

Es sei ein Bereich $\mathfrak G$ aus ganzen transzendenten Zahlen einer
Wohlordnung $\Omega$ unterworfen. Dann kann es vorkommen, daß eine Größe $z$
aus $\mathfrak G$ rational durch endlich viel vorangehende Größen aus
$\mathfrak G$ ausdrückbar ist; d. h. einer Gleichung genügt:
$z=\varphi(\zeta)$, wo $\varphi(\zeta)$ eine rationale Funktion, mit Koeffizienten
aus $\mathsf{K}$, von $\zeta_1\cdots\zeta_t$ ist; insonderheit genügt jede algebraische
Zahl $\alpha$ des Bereichs der Gleichung $z=\alpha$. Die übrigen Größen
$\vartheta$ aus $\mathfrak G$ bilden ein System $\Theta$, das als eine rationale
Basis aller Größen aus $\mathfrak G$ nachgewiesen werden soll. Denn nach
Voraussetzung ist jede Größe $\vartheta$ von den vorangehenden Größen aus
$\Theta$ rational unabhängig. Der Induktionsschluß\srcfn{***)}{Vgl. Zermelo, a.
a. O., § 1.} zeigt ferner, daß jede Relation $z=\varphi(\zeta)$ eine Relation
$z=\psi(\vartheta)$ nach sich zieht; denn sonst müßte es ein \emph{erstes} Element
geben, $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$ das sich nicht rational durch die
$\vartheta$ ausdrücken läßt, während die vorangehenden
$\zeta_1\cdots\zeta_t$ rationale Funktionen der $\vartheta$ sind; wodurch also ein
Widerspruch abgeleitet ist. $\Theta$ ist nach II zugleich eine rationale Basis
aller Zahlen; nach III und I enthält $\mathfrak G$ neben $\Theta$ den aus allen
ganzzahligen Polynomen der $\vartheta$ bestehenden Integritätsbereich $[\Theta]$
als Teiler, während $[\Theta]$ nach IV keine algebraisch-gebrochene Zahl
enthält. Die rationale Basis aller Zahlen $\Theta$ genügt also der
Nebenbedingung, daß der aus $\Theta$ abgeleitete Integritätsbereich $[\Theta]$
keine algebraisch-gebrochene Zahl enthält\srcfn{*)}{Daß dies tatsächlich eine
Bedingung darstellt, zeigt sich etwa daraus, daß die beiden Größen
$\eta,\frac1{2\sqrt{\eta}}$ nicht als Basiselemente zulässig sind, wohl aber die
Größen $\eta,\frac1{\sqrt{\eta}}$.}; $\Theta$ ist eine \emph{rationale Basis mit
Nebenbedingung} \NFolio{9}{117}für alle Zahlen. Somit gilt in Analogie mit § 2: \emph{Jeder
Bereich $\mathfrak G$ läßt sich vermöge einer rationalen Basis mit
Nebenbedingung konstruieren, derart daß $\mathfrak G$ den Integritätsbereich
$[\Theta]$ als Teiler enthält.}

Es sei $\Theta$ irgend eine rationale Basis mit Nebenbedingung für alle Zahlen
--- deren Existenz also durch die Existenz der Bereiche $\mathfrak G$
sichergestellt ist. Es bezeichne $\mathfrak N(\mathfrak G)$ die Gesamtheit aller
Bereiche $\mathfrak G$, die $\Theta$ und folglich $[\Theta]$ enthalten.
Durchläuft $\Theta$ jede beliebige Basis mit Nebenbedingung, so durchläuft
$\mathfrak N(\mathfrak G)$ nach dem obigen die Gesamtheit aller Bereiche
$\mathfrak G$; wir können uns also wieder auf die Bereiche $\mathfrak G$ aus
$\mathfrak N(\mathfrak G)$ beschränken.

Nun ist $[\Theta]$ selbst ein Bereich $\mathfrak G$; denn jede Zahl läßt sich
rational durch $\Theta$, also als Quotient zweier Polynome aus $[\Theta]$
darstellen; und $[\Theta]$ erfüllt nach seiner Konstruktion auch die übrigen
Bedingungen I, III, IV. \emph{$[\Theta]$ ist also größter gemeinsamer Teiler
oder Durchschnitt aller Bereiche $\mathfrak G$ aus $\mathfrak N(\mathfrak G)$;
$\mathfrak N(\mathfrak G)$ ist ferner abgeschlossen in bezug auf
Durchschnittbildung; d. h. auch der Durchschnitt aller Bereiche $\mathfrak G$
eines jeden Teilsystems aus $\mathfrak N(\mathfrak G)$ gehört zu
$\mathfrak N(\mathfrak G)$.} Denn für den Durchschnitt ist I erfüllt; II und
III folgen daraus, daß $[\Theta]$ Teiler ist; IV daraus, daß der
Durchschnittsbereich in einem Bereich $\mathfrak G$ als Teiler enthalten ist.

Die rational-ganze Adjunktion eines beliebigen Systems $\mathfrak S$ von
rationalen Funktionen der $\vartheta$ zu $[\Theta]$ --- jede algebraische
Funktion der $\vartheta$ läßt sich vermöge der Eigenschaft der rationalen Basis
rational durch gewisse andere $\vartheta$ darstellen --- ergibt einen
Integritätsbereich $[\Theta,\mathfrak S]$, dem die Eigenschaften I, II, III
zukommen und der also ein Bereich $\mathfrak G$ wird, sobald $\mathfrak S$ ein
\glqq{}zulässiges System\grqq{} ist, d. h. der Bedingung genügt, daß durch die
rational-ganze Adjunktion keine algebraisch-gebrochene Zahl in den Bereich
eintritt. Umgekehrt läßt jeder Bereich $\mathfrak G$ aus
$\mathfrak N(\mathfrak G)$ die Darstellung $[\Theta,\mathfrak S]$ zu, wenn nur
$\mathfrak S$ das Restsystem $\mathfrak G-[\Theta]$ bedeutet. Somit gelten für
die allgemeinsten Bereiche $\mathfrak G$ in voller Analogie mit § 4 die
Resultate:
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller Bereiche $\mathfrak G$ aus
$\mathfrak N(\mathfrak G)$ ist gegeben durch den Integritätsbereich $[\Theta]$,
der selbst ein Bereich $\mathfrak G$ ist; $\mathfrak N(\mathfrak G)$ ist
abgeschlossen in bezug auf Durchschnittbildung.}
\item[b)] \emph{Jeder Bereich $\mathfrak G$ aus $\mathfrak N(\mathfrak G)$
entsteht durch rational-ganze Adjunktion eines zulässigen Systems $\mathfrak S$
zu $[\Theta]$. Durchläuft $\Theta$ jede mögliche rationale Basis mit
Nebenbedingung, so durchläuft $\mathfrak N(\mathfrak G)$ die Gesamtheit aller
Bereiche $\mathfrak G$.}\srcfn{*)}{Über die allgemeinsten zulässigen Systeme
$\mathfrak S$ gilt das in § 4 Gesagte, wenn man nur \glqq{}algebraisch\grqq{} durch
\glqq{}rational\grqq{} ersetzt.}
\end{enumerate}

\srcspaced{Bemerkung:} Greift man aus $\Theta$ eine algebraische Basis $\mathsf{H}$ aller
Größen aus $\Theta$ \NFolio{9}{118}heraus, so wird $\mathsf{H}$ zugleich algebraische Basis aller Zahlen;
umgekehrt läßt sich jede algebraische Basis zu einer rationalen ergänzen, indem
man $\mathsf{H}$ in der Wohlordnung voranstellt. Danach läßt sich die in § 5 gegebene
Konstruktion der Bereiche $\mathfrak G$ vermöge einer algebraischen Basis so
deuten: Man zerlege das zu $[\mathsf{H}]$ zu adjungierende System $\mathfrak S$ in zwei
Teilsysteme $\mathfrak S_1$ und $\mathfrak S_2$; die Adjunktion von
$\mathfrak S_1$ kommt auf die Ergänzung von $\mathsf{H}$ zu einer rationalen Basis mit
Nebenbedingung hinaus, der dann noch ein zulässiges System $\mathfrak S_2$
rational-ganz adjungiert wird.

\par\Needspace{5.8\baselineskip}\begin{center}§ 7.\\[0.3em]\textbf{%
Konstruktion der allgemeinsten rationalen Basis mit\\
Nebenbedingung.}\end{center}\nopagebreak[4]

Die Resultate des vorigen Paragraphen bedürfen insofern einer Ergänzung, als
zwar dort die \emph{Existenz} einer rationalen Basis mit Nebenbedingung für alle
Zahlen nachgewiesen war, nicht aber eine Methode zu ihrer Konstruktion --- nach
vorgegebener Wohlordnung. Diese Konstruktion gestaltet sich wegen der
Nebenbedingung komplizierter, wenn anstelle eines Bereiches $\mathfrak G$ der
Körper aller komplexen Zahlen vorliegt.\srcfn{**)}{Es würde in § 6, b) genügen,
$\Theta$ nur jede solche spezielle rationale Basis durchlaufen zu lassen, die aus
einer algebraischen Basis und algebraisch-\emph{ganzen} Funktionen der Basisgrößen
besteht, wodurch die Nebenbedingung von selbst erfüllt ist. Um dies einzusehen,
hat man nur nach § 6 eine algebraische Basis aus $\mathfrak G$ zu einer
rationalen zu ergänzen und in der entstehenden Basis jede algebraisch-gebrochene
Funktion der $\eta$ mit einem geeignet gewählten Polynom der $\eta$ zu
multiplizieren, wodurch die Basiseigenschaft erhalten bleibt. Diese Konstruktion
läßt sich unverändert auf den Körper aller komplexen Zahlen übertragen. Die aus
§ 6 entstehende Frage nach der \emph{allgemeinsten} rationalen Basis mit Nebenbedingung
hat aber auch selbständiges Interesse.}

Es sei der Körper aller komplexen Zahlen einer Wohlordnung $\Omega$
unterworfen. Dann können Größen von dreierlei Verhalten auftreten:
\begin{enumerate}
\item[1.] Größen $y$, deren rational-ganze Adjunktion zu den vorangehenden ---
in 3. rekurrierend definierten --- Basisgrößen\srcfn{***)}{Wie der Induktionsschluß
zeigt, ist eine solche rekurrierende Definition möglich.} das Eintreten einer
algebraisch-gebrochenen Zahl in den entstehenden Integritätsbereich bedingt;
dieser Bereich besteht aus allen ganzzahligen Polynomen von $y$, wenn keine
Basisgröße vorangeht. Insonderheit sind alle algebraisch-gebrochenen \NFolio{9}{119}Zahlen
Größen $y$, da der entstehende Integritätsbereich die Größen $y=\beta$ enthält.
\item[2.] Größen $z$, denen die Eigenschaft 1. nicht zukommt, die sich aber
rational durch endlich viele vorangehende, von den $y$ verschiedene Zahlen
ausdrücken lassen, die also einer Relation genügen:
$z=\varphi(\zeta_1\cdots\zeta_t)$, wo $\varphi$ eine rationale Funktion mit
Koeffizienten aus $\mathsf{K}$ ist und unter den $\zeta$ sich keine $y$ befinden.
Insbesondere gehören hierzu alle ganzen algebraischen Zahlen $\alpha$, da ihnen
1. nicht zukommt und sie der Relation $z=\alpha$ genügen.
\item[3.] Größen $\vartheta$, für die weder 1. noch 2. gilt und die als
Basisgrößen bezeichnet werden sollen. Insonderheit ist die in der Wohlordnung
erste transzendente Zahl $\vartheta_0$ eine solche Basisgröße; denn die
ganzzahligen Polynome von $\vartheta_0$ können keine algebraisch-gebrochene
Zahl darstellen, und $\vartheta_0$ kann auch nicht von den vorangehenden
algebraischen Zahlen rational abhängig sein.
\end{enumerate}

\emph{Das System $\Theta$ aller Basisgrößen $\vartheta$ soll nun als eine
rationale Basis mit Nebenbedingung für alle Zahlen nachgewiesen werden.}

Da unter den $\vartheta$ keine Größe $y$, kann der Integritätsbereich $[\Theta]$
keine algebraisch-gebrochene Zahl enthalten; die Nebenbedingung ist somit
erfüllt; da ferner unter den $\vartheta$ keine Größe $z$, ist auch jedes
$\vartheta$ von den vorangehenden Basisgrößen rational-unabhängig. Der
Induktionsschluß zeigt weiter genau wie in § 6, daß jede Relation
$z=\varphi(\zeta)$ --- wo unter den $\zeta$ keine Größen $y$ --- eine Relation
$z=\psi(\vartheta)$ nach sich zieht, so daß also alle Größen $z$ rational durch
die $\vartheta$ ausdrückbar sind.

Es bleibt nur noch der mehr Mühe erfordernde Nachweis, daß auch die $y$ rational
durch die $\vartheta$ ausdrückbar sind. Wir zeigen vorerst, daß die $y$
\emph{algebraisch} von den $\vartheta$ abhängen. Nach Voraussetzung existiert nämlich
zu jedem $y$ mindestens eine algebraisch-gebrochene Zahl $\beta$, die die
Darstellung zuläßt:
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& \beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\end{array}
\]
wo $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ Polynome aus $[\Theta]$ sind und
folglich keine algebraisch-gebrochene Zahl darstellen können. Wäre nun $y$ von
den $\vartheta$ algebraisch-unabhängig, so wäre (1) identisch in $y$ erfüllt und
man hätte: $\beta=f_0(\vartheta)$ im Widerspruch zu den Eigenschaften von
$[\Theta]$.

Um aus der algebraischen Abhängigkeit die \emph{rationale} zu erschließen, greifen wir
aus $\Theta$ eine algebraische Basis $\mathsf{H}$ aller Größen aus $\Theta$ heraus. Dann
wird jedes $y$, als algebraische Funktion der $\vartheta$, auch
algebraisch-abhängig von den $\eta$; durch $y=y(\eta)$ wird also ein
algebraischer Körper $(\mathsf{H},y(\eta))$ über $(\mathsf{H})$ bestimmt. Der Nachweis der
rationalen Abhängigkeit kommt --- da alle $\eta$ zugleich Größen $\vartheta$
sind --- darauf hinaus zu zeigen, \NFolio{9}{120}daß es zu jedem solchen Körper primitive
Elemente gibt, die rationale Funktionen der $\vartheta$ sind; genauer wird sich
zeigen, daß $y(\eta)$ durch Multiplikation mit einem Polynom der $\eta$ die
Eigenschaft 1. verliert und folglich in ein solches Element übergeht.

Bekanntlich liegen zwischen $(\mathsf{H})$ und $(\mathsf{H},y)$ nur \emph{endlich viele} Zwischenkörper.
Seien $\mathfrak L_0=(\mathsf{H})$, $\mathfrak L_1\cdots\mathfrak L_\sigma$ diejenigen unter ihnen, die
ein durch die $\vartheta$ rational ausdrückbares primitives Element besitzen, so
daß also \emph{jedes} Element des Körpers eine rationale Funktion der $\vartheta$ wird;
eine Bedingung, die wenigstens für $\mathfrak L_0=(\mathsf{H})$ immer erfüllt ist. Die zu
$\mathfrak L_i$ gehörige primitive Funktion sei gegeben durch
$\frac{g_i(\vartheta)}{h_i(\vartheta)}$, wo $g_i,h_i$ Polynome aus $[\Theta]$.
Dann wird --- unter $\alpha_i$ eine geeignet gewählte ganze Zahl verstanden ---
das Polynom aus $[\Theta]$:
\[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta),
\]
eine primitive Funktion von $\mathfrak L_i$ oder einem algebraischen Körper über
$\mathfrak L_i$\srcfn{*)}{Vgl. dazu § 5 Schluß.} und jede Funktion $\psi(\eta)$ aus
$\mathfrak L_i$ läßt also die Darstellung zu:
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)}
\end{array}
\]
wo $a(\eta)$, $a_1(\eta)\cdots a_\varkappa(\eta)$ ganzzahlige Polynome der $\eta$
und folglich $A(\eta,\zeta_i)$ und $a(\eta)$ Größen aus $[\Theta]$ sind.

Die irreduzible Gleichung, der $y$ in bezug auf $\mathfrak L_i$ genügt, sei vermöge
(2) von der Form:
\[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\]
und es gehören alle Koeffizienten dieser Gleichung zu $[\Theta]$. Dann genügt
die Funktion $y_i=f^{(i)}(\eta)\cdot y$ der in bezug auf $\mathfrak L_i$ gleichfalls
irreduzibeln Gleichung:
\[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)=0
\]
vermöge deren sie zugleich algebraisch-ganz von $[\mathsf{H},\zeta_i]$ abhängt; das
gleiche gilt von dem Produkt $y_i$ mit einem beliebigen Polynom der $\eta$.
Insbesondere hängt also die Funktion
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\end{array}
\]
algebraisch-ganz von allen Bereichen $[\mathsf{H},\zeta_i]$ ab vermöge der jeweils in bezug
auf $\mathfrak L_i$ irreduzibeln Gleichung:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\end{array}
\]
Wir zeigen jetzt, daß $Y$ das gesuchte, durch die $\vartheta$ rational
ausdrückbare primitive Element darstellt. Durch $Y$ und $[\Theta]$ sei etwa die
algebraische Zahl $\gamma$ dargestellt:
\srcnumdisplay[3.2em]{(5)}{%
\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu
}
wo also $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}Polynome aus $[\Theta]$. Wir
bestimmen jetzt die irreduzible Gleichung, der $Y$ in bezug auf den aus dem
Koeffizientenbereich von (5) entstehenden Körper
$\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$ genügt; diese ist
bekanntlich gegeben durch die irreduzible Gleichung von $Y$ in bezug auf den
--- zwischen $(\mathsf{H})$ und $(\mathsf{H},Y)$ liegenden --- Durchschnittskörper von
$\mathfrak K$ und $(\mathsf{H},Y)$. Nun ist $(\mathsf{H},Y)$ nach (3) mit $(\mathsf{H},y)$ identisch; da
ferner alle Elemente aus $\mathfrak K$, also auch alle Elemente des
Durchschnittskörpers sich rational durch endlich viele $\vartheta$ ausdrücken
lassen, ist dieser letztere notwendig durch einen der Körper
$\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ gegeben, etwa durch $\mathfrak L_\tau$.
Die gesuchte irreduzible Gleichung wird somit nach (4) vom Grade
$\lambda_\tau$ und ergibt sich als:
\srcnumdisplay[3.2em]{(6)}{%
Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
}
mit Polynomen aus $[\Theta]$ als Koeffizienten. Vermöge (6) läßt sich (5)
umformen in:
\srcnumdisplay[3.2em]{(7)}{%
\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
}
wo $K_0(\vartheta),K_1(\vartheta),\cdots$ zu $\mathfrak K$ gehören und
andererseits Polynome aus $[\Theta]$ sind. Da aber $\gamma$ eine algebraische
Zahl, erreicht die Relation (7) in $Y$ den Grad $\lambda_\tau$ nicht und ist
also \emph{identisch} in $Y$ erfüllt. Somit wird
\[
 \gamma=K_0(\vartheta),
\]
d. h. $\gamma$ gehört zu $[\Theta]$ und ist folglich eine \emph{ganze} algebraische
Zahl.

Durchläuft nun $\gamma$ alle durch $Y$ und $[\Theta]$ darstellbaren
algebraischen Zahlen, so durchläuft der Durchschnittskörper von $(\mathsf{H},Y)$ und dem
zugehörigen Körper $\mathfrak K$ immer nur die Körper
$\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ und alle obigen Schlüsse bleiben
erhalten; d. h. \emph{durch rational-ganze Adjunktion von $Y$ zu $[\Theta]$ kann
keine algebraisch-gebrochene Zahl dargestellt werden}. $Y$ hat also die
Eigenschaft 1) nicht mehr; ist nach 2) oder 3) eine Größe $z$ oder $\vartheta$
und folglich rational durch endlich viele $\vartheta$ darstellbar; dasselbe gilt
nach (3) für $y$: \emph{$\Theta$ ist als rationale Basis aller Zahlen erwiesen.}
Da umgekehrt, durch Voranstellung von $\Theta$ in der Wohlordnung, jede
rationale Basis mit Nebenbedingung sich nach 1), 2), 3) konstruieren läßt, ist
somit bewiesen: \emph{Die durch} 1), 2), 3) \emph{gegebene Konstruktion führt zu der
allgemeinsten rationalen Basis mit Nebenbedingung für alle Zahlen.}

\par\Needspace{9\baselineskip}\begin{center}§ 8.\\[0.3em]\textbf{Die Einteilung der Bereiche $\mathfrak G$ und $\mathfrak H$ in Klassen.\srcfn{*)}{Vgl. E. Steinitz, Algebraische Theorie der Körper. Crelles Journal 137 (1910). Besonders § 23 und 24. (In § 23 wird schon die Existenz der algebraischen Basis bewiesen.)}}\end{center}\nopagebreak[4]

Neben die Frage nach den allgemeinsten Bereichen $\mathfrak G$ \NFolio{9}{122}und $\mathfrak H$
tritt die weitere Frage nach den \emph{wesentlich verschiedenen} Bereichen, die
sich --- in unten näher zu präzisierendem Sinne --- nicht durch das gleiche
Konstruktionsprinzip erzeugen lassen. Dies führt zu einer Einteilung dieser
Bereiche in Klassen.

\emph{Zwei Bereiche sollen als zu der gleichen Klasse gehörig oder isomorph
bezeichnet werden, wenn sich ihre Elemente derart ein-eindeutig aufeinander
beziehen lassen, daß der Summe und dem Produkt irgend zweier Elemente des einen
Bereichs immer Summe und Produkt der entsprechenden Elemente zugeordnet sind.}
Aus dieser Definition folgt, daß bei jeder isomorphen Beziehung die Null und die
Einheit sich selbst entsprechen, und daß alle algebraischen Relationen zwischen
endlich vielen Elementen für die entsprechenden Elemente erhalten bleiben und
umgekehrt. Insbesondere entsprechen also neben der Einheit auch alle rationalen
Zahlen sich selbst, während die Gesamtheit der algebraischen Zahlen --- und
ebenso die Gesamtheit der algebraisch-ganzen Zahlen --- in sich übergeht, aber
sehr wohl einer einzelnen algebraischen Zahl die konjugierte entsprechen kann.

Vorerst sei bemerkt daß jeder Bereich aus der Gesamtheit
$\mathfrak M(\mathfrak G)$ aller Bereiche $\mathfrak G$, die eine feste
algebraische Basis $\mathsf{H}$ enthalten, einem Bereich aus der zu einer anderen
algebraischen Basis $\mathsf{H}^*$ gehörigen Gesamtheit $\mathfrak M^*(\mathfrak G)$
isomorph ist. Denn der Körper aller komplexen Zahlen geht aus jeder algebraischen
Basis durch \emph{algebraische} Erweiterung hervor, und ist folglich von gleicher
Mächtigkeit wie die Basis\srcfn{**)}{Steinitz, § 23 und 24.}; $\mathsf{H}$ und $\mathsf{H}^*$ sind
also von gleicher Mächtigkeit und durch Zuordnung der Basisgrößen $\eta_i$ und
$\eta_i^*$ ist die gewünschte isomorphe Abbildung hergestellt.\srcfn{***)}{Dieser
Schluß gilt natürlich nicht für zu zwei \emph{rationalen} Basen $\Theta$ und
$\Theta^*$ gehörigen Mengen $\mathfrak N(\mathfrak G)$ und
$\mathfrak N^*(\mathfrak G)$; auch aus der gegenseitig rationalen
Ausdrückbarkeit von $\Theta$ und $\Theta^*$ kann noch nicht auf die Isomorphie
von $\mathfrak N(\mathfrak G)$ und $\mathfrak N^*(\mathfrak G)$ geschlossen
werden, wohl aber ist dadurch eine isomorphe Beziehung zwischen den Körpern
$(\Theta)$ und $(\Theta^*)$ hergestellt.} Hingegen enthält
$\mathfrak M(\mathfrak G)$ \emph{nicht-isomorphe} oder \emph{wesentlich verschiedene} Bereiche
$\mathfrak G$, wie aus den Beispielen in § 2, 3 und 5 folgt; denn da bei der
isomorphen Abbildung alle algebraischen Relationen erhalten bleiben, muß einer
algebraischen Basis wieder eine algebraische Basis entsprechen, in § 2 und 3 \NFolio{9}{123}war
aber gezeigt, daß Funktional- und Modulbereich keine algebraische Basis besitzen,
derart, daß alle Basiseigenschaften des Zermeloschen Bereichs erfüllt wären. Da
der Funktionalbereich des § 2 algebraisch-ganz abgeschlossen ist, enthält also
auch die Teilmenge $\mathfrak M(\mathfrak H)$ wesentlich verschiedene Bereiche
$\mathfrak H$.

Es soll nun --- analog der Basiskonstruktion --- gezeigt werden, wie man aus
$\mathfrak M(\mathfrak G)$ eine solche Teilmenge $\mathfrak L(\mathfrak G)$
herausgreifen kann, daß alle Bereiche $\mathfrak G$ aus
$\mathfrak L(\mathfrak G)$ wesentlich verschieden, aber jeder Bereich aus
$\mathfrak M(\mathfrak G)$ --- und folglich jeder Bereich $\mathfrak G$
überhaupt --- einem Bereich aus $\mathfrak L(\mathfrak G)$ isomorph ist. Es sei
$\mathfrak M(\mathfrak G)$ einer Wohlordnung $\Omega$ unterworfen; dann kann
ein Bereich $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$ irgend einem
vorangehenden isomorph sein oder auch nicht. Die Bereiche $\mathfrak G$, die
keinem vorangehenden isomorph sind, bilden eine Menge $\mathfrak L(\mathfrak G)$,
die nach ihrer Konstruktion nur wesentlich verschiedene Bereiche $\mathfrak G$
enthält. Der Induktionsschluß zeigt ferner, daß jeder Bereich aus
$\mathfrak M(\mathfrak G)$ einem Bereich aus $\mathfrak L(\mathfrak G)$ isomorph
ist. Denn sei $\mathfrak G_1$ der erste Bereich für den dies nicht erfüllt;
$\mathfrak G_1$ gehört entweder zu $\mathfrak L(\mathfrak G)$ oder ist einem
vorangehenden Bereich $\mathfrak G_0$ isomorph, der nach Voraussetzung einem
Bereich aus $\mathfrak L(\mathfrak G)$ isomorph ist, was folglich auch für
$\mathfrak G_1$ gilt. Da jeder Bereich $\mathfrak G$ zu einer Menge
$\mathfrak M^*(\mathfrak G)$ gehört und folglich einem Bereich aus
$\mathfrak M(\mathfrak G)$ isomorph ist, \emph{ist somit durch
$\mathfrak L(\mathfrak G)$ die Gesamtheit der Klasse von Bereichen
$\mathfrak G$ repräsentiert.}

Ersetzt man in einem Bereich $\mathfrak G$ aus $\mathfrak L(\mathfrak G)$ die
Basisgrößen $\eta$ durch diejenigen $\eta^*$ irgend einer anderen Basis, so
entsteht --- wie oben gezeigt --- ein zu $\mathfrak G$ isomorpher Bereich. Sei
umgekehrt $\mathfrak G^*$ ein beliebiger Bereich und also einem Bereich
$\mathfrak G$ aus $\mathfrak L(\mathfrak G)$ isomorph. Entsprechen dabei den
Basisgrößen $\eta$ die Größen $\eta^*$ aus $\mathfrak G^*$, so bilden diese
wieder eine algebraische Basis, und $\mathfrak G^*$ enthält dieselben
algebraischen Funktionen von $\eta^*$ wie $\mathfrak G$ von $\eta$ --- oder
deren Konjugierte. \emph{Jeder zu $\mathfrak G$ isomorphe Bereich} entsteht also,
indem man in $\mathfrak G$ und seinen in bezug auf $(\mathsf{H})$ Konjugierten\srcfn{*)}{Die
Elemente dieser zu $\mathfrak G$ konjugierten Bereiche lassen sich sicher nach
II \emph{rational} durch die Elemente von $\mathfrak G$ ausdrücken, aber nicht
notwendig \emph{ganz und rational}, und die Konjugierten können somit von $\mathfrak G$
verschieden sein.} --- falls diese von $\mathfrak G$ verschieden --- die
algebraische Basis $\mathsf{H}$ jede mögliche algebraische Basis durchlaufen läßt. Aus
jedem festen Bereich $\mathfrak G_i$ aus $\mathfrak L(\mathfrak G)$ entsteht auf
diese Weise die Klasse $\mathfrak K_i$, die alle und nur die Bereiche
$\mathfrak G$ enthält die $\mathfrak G_i$ isomorph sind, aber möglicherweise
jeden Bereich mehrmals oder auch unendlich oft. Aus $\mathfrak K_i$ läßt sich
nach dem obigen Verfahren eine Teilmenge $\mathfrak K_i^*$ herausgreifen, die
jeden zu $\mathfrak G_i$ isomorphen Bereich einmal und nur einmal enthält.
Durchläuft $\mathfrak K_i^*$ alle Klassen, so erhält man also die Gesamtheit
aller Bereiche $\mathfrak G$, jeden Bereich \NFolio{9}{124}einmal und nur einmal. Zur
Charakterisierung der Klasse $\mathfrak K_i$ kann natürlich an Stelle von
$\mathfrak G_i$ irgend ein anderer Bereich der Klasse treten, aus dem sich wie
oben alle Bereiche aus $\mathfrak K_i$ ableiten lassen. Zusammenfassend erhalten
wir:

\emph{Aus $\mathfrak M(\mathfrak G)$ läßt sich eine Teilmenge
$\mathfrak L(\mathfrak G)$ herausgreifen, derart, daß die Bereiche $\mathfrak G$
aus $\mathfrak L(\mathfrak G)$ der Gesamtheit der Klassen (ohne Wiederholung)
eineindeutig zugeordnet sind. Dabei entsteht aus $\mathfrak G_i$ die zugehörige
Klasse $\mathfrak K_i$ dadurch, daß in $\mathfrak G_i$ und seinen in bezug auf
$(\mathsf{H})$ Konjugierten $\mathsf{H}$ jede mögliche algebraische Basis durchläuft. Bedeutet
$\mathfrak K_i^*$ alle voneinander verschiedenen Bereiche aus $\mathfrak K_i$,
und durchläuft $\mathfrak K_i^*$ alle Klassen, so entsteht die Gesamtheit aller
Bereiche $\mathfrak G$, jeder Bereich einmal und nur einmal.}\srcfn{*)}{$\mathfrak
M(\mathfrak G)$ ist dabei nach § 6 und 7 zu konstruieren: man ergänze nach § 7
eine algebraische Basis $\mathsf{H}$ zu jeder aus ihr hervorgehenden rationalen Basis
$\Theta$, mit Nebenbedingung, und bilde zu jedem $\Theta$ nach § 6$^{\mathrm b}$ die
Gesamtheit $\mathfrak N(\mathfrak G)$ aller Bereiche $\mathfrak G$ die $\Theta$
enthalten.}

Analoges gilt für die Bereiche $\mathfrak H$ aus algebraisch-ganzen
transzendenten Zahlen.

\par\Needspace{5.8\baselineskip}\begin{center}§ 9.\\[0.3em]\textbf{Ein Beispiel von abzählbar unendlich vielen Klassen von Bereichen $\mathfrak G$.}\end{center}\nopagebreak[4]

Die Mächtigkeit der in § 4$^{\mathrm b}$ und § 6$^{\mathrm b}$ angegebenen Konstruktionen läßt sich
aus den Anmerkungen dazu ablesen als gleich der Mächtigkeit aller Wohlordnungen,
also gleich $2^c$, wenn $c$ die Mächtigkeit des Kontinuums bedeutet. Daraus läßt
sich aber kein Rückschluß ziehen auf die Mächtigkeit der Gesamtheit aller
Bereiche $\mathfrak G$, jeden Bereich einmal und nur einmal gezählt, und noch
weniger auf die Mächtigkeit aller Klassen. Daß die Anzahl der Klassen sicher
nicht endlich ist, sei noch an einem Beispiel von abzählbar unendlich vielen
Bereichen $\mathfrak G$ --- analog denen des § 5 --- gezeigt, die sich alle als
wesentlich verschieden erweisen werden und somit abzählbar unendlich viele
Klassen liefern.\srcfn{**)}{Ebenso liefern die Bereiche $\mathfrak G$ des § 5
abzählbar unendlich viele Klassen; der Nachweis ist aber etwas komplizierter.}

Analog § 5, (1) bestehe der \emph{Bereich $\mathfrak G_\sigma$ aus der Gesamtheit der
Größen}
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\end{array}
\]
\emph{wo $a_i(\eta)$ homogene Formen $i^{\mathrm{ter}}$ Dimension der $\eta$ bedeuten; und
der Modul $\mathfrak M_\sigma$ als Basis alle Potenzprodukte $\sigma^{\mathrm{ter}}$
Dimension der $\eta$\srcfn{***)}{Natürlich treten bei jedem einzelnen $z$ nur
\emph{endlich} viele Potenzprodukte der $\eta$ im Modul auf.} und als Multiplikatoren
alle ganzen algebraischen Funktionen der $\eta$ enthält.} Wir zeigen, daß bei
einer isomorphen Beziehung zwischen zwei Bereichen $\mathfrak G_\sigma$ und
$\mathfrak G_\tau$ $(\sigma\ne\tau)$ notwendig auch die Moduln
$\mathfrak M_\sigma$ und $\mathfrak M_\tau$ sich isomorph entsprechen, woraus
leicht die Unmöglichkeit folgt.
Die Unbestimmten in $\mathfrak G_\tau$ \NFolio{9}{125}seien mit $\zeta$ bezeichnet; durch die
isomorphe Beziehung seien diesen $\zeta$ die Größen $f(\eta)$ aus
$\mathfrak G_\sigma$ zugeordnet. Da die isomorphe Beziehung auch bei
Quotientenbildung erhalten bleibt, entspricht dadurch dem Bereich
$\mathfrak G_\zeta$ aller ganzen algebraischen Funktionen der $\zeta$ ein
\emph{algebraisch-ganz abgeschlossener Bereich} $\mathfrak T$, bestehend aus allen
Funktionen, die algebraisch-ganz von den $f(\eta)$ abhängen, also auch in den
$\eta$ algebraisch-ganz sind.

Es entspreche (1) einer Größe aus $\mathfrak M_\tau$; dann muß wegen der
Moduleigenschaft von $\mathfrak M_\tau$ auch das Produkt von (1) mit einer
beliebigen Größe $\psi(\eta)$ aus $\mathfrak T$ zu $\mathfrak G_\sigma$
gehören, in Formeln:
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\]
Da durch Nullsetzen aller $\eta$ sich $a_0\cdot\psi(0)=b_0$ ergibt, schreibt (2) sich
um in
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\]
Da nun neben $\psi(\eta)$ auch die Funktionen
\[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\]
für jedes $\nu$ zu $\mathfrak T$ gehören, und da $\chi_\nu(0)=0$ ist, gelten
analog (3) die Formeln:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\end{array}
\]
Es bezeichne $A(\eta)$ vom Grade $\lambda$ das Produkt von
$\chi_1=\psi(\eta)-\psi(0)$ mit seinen $\varkappa-1$ Konjugierten; wegen
$\chi_1(0)=0$ muß $A(\eta)$ mit Gliedern mindestens erster Dimension beginnen.
Aus (4) ergibt sich:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\end{array}
\]
und also, für $a_0\ne0$ analog wie in § 3: $\lambda>\nu\varkappa$. Da aber
$\nu<\frac{\lambda}{\varkappa}$ im Widerspruch zu der algebraisch-ganzen
Abgeschlossenheit von $\mathfrak T$ steht, wird notwendig $a_0=0$. Aus (4)
ergibt sich jetzt:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1};
\end{array}
\]
und daraus, da $A(\eta)$ mit Gliedern mindestens erster Dimension beginnt,
$c_1^{(\nu)}(\eta)=0$. Also hat man in voller Analogie zu (5) für jedes $\nu$:
\[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa}
\]
und daraus $a_1(\eta)=0$. So fortfahrend gibt die abwechselnde Anwendung von
(5) und (6):
\[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\]
d. h. da die analoge Betrachtung auch in bezug auf $\mathfrak G_\tau$ gilt:
\emph{Bei jeder isomorphen Beziehung zwischen $\mathfrak G_\sigma$ und
$\mathfrak G_\tau$ $(\sigma\ne\tau)$ entsprechen die Moduln $\mathfrak M_\sigma$
und $\mathfrak M_\tau$ sich isomorph.}

Sei etwa $\sigma>\tau$: den Unbestimmten $\zeta$ hatten die Größen $f(\eta)$ aus
$\mathfrak G_\sigma$ entsprochen; und da sich alle Größen aus $\mathfrak G_\tau$
durch Polynome der $\zeta$ mod. $\mathfrak M_\tau$ \NFolio{9}{126}darstellen lassen, ergeben sich
wegen des Entsprechens von $\mathfrak M_\tau$ und $\mathfrak M_\sigma$ alle
Größen aus $\mathfrak G_\sigma$ als Polynome der $f(\eta)$ mod.
$\mathfrak M_\sigma$. Da wegen $\sigma>\tau\geqq1$ die Unbestimmten $\eta$ sicher
nicht zu $\mathfrak M_\sigma$ gehören, und also ganz und rational durch die
$f(\eta)$ mod. $\mathfrak M_\sigma$ ausdrückbar sind, muß es $f(\eta)$ mit
nicht verschwindenden linearen Gliedern geben. Es entspreche also:
\[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\]
\[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad\text{für }a_0\ne0;
\]
\[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad\text{für }a_0=0.
\]
$\zeta^\tau$ gehört zu $\mathfrak M_\tau$; $[f(\eta)]^\tau$ beginnt mit nicht
verschwindenden Gliedern $0^{\mathrm{ter}}$ oder $\tau^{\mathrm{ter}}$ Dimension und kann wegen
$\tau<\sigma$ nicht zu $\mathfrak M_\sigma$ gehören, im Widerspruch zu dem
abgeleiteten Entsprechen von $\mathfrak M_\sigma$ und $\mathfrak M_\tau$. Da der
Fall $\tau>\sigma$ durch Vertauschen von $\eta$ mit $\zeta$ miterledigt ist, ist
somit gezeigt, daß \emph{die Bereiche $\mathfrak G_\sigma$ und $\mathfrak G_\tau$}
\emph{nicht-isomorph oder wesentlich verschieden sind.} \emph{Durch die
Bereiche $\mathfrak G_i$} $(i=1,2,\cdots$ in inf.$)$ \emph{ist somit ein Beispiel
von abzählbar unendlich vielen Klassen von Bereichen $\mathfrak G$ gegeben.}

\srcspaced{Bemerkung.} Obwohl also je zwei Bereiche $\mathfrak G_i$ nicht-isomorph
sind, kann sehr wohl \emph{von zwei Bereichen} jeder einem Teil des andern isomorph
sein.\srcfn{*)}{Dies Verhalten kann auch bei Körpern auftreten, vgl. Steinitz,
a. a. O. Schluß.} Sei etwa $\tau=1$, $\sigma$ beliebig:
\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\]
Durch die Zuordnung $\zeta=\eta$ wird $\mathfrak G_\sigma$ ein echter Teiler von
$\mathfrak G_1$; durch die in $\mathfrak G_1$ und $\mathfrak G_\sigma$
gegenseitig eindeutige Zuordnung: $\zeta=\eta^\sigma$, $\eta=\sqrt[\sigma]{\zeta}$
wird umgekehrt $\mathfrak G_1$ ein echter Teiler von $\mathfrak G_\sigma$; jedes
$\mathfrak G_\sigma$ ist also auch einem echten Teiler von sich selbst isomorph. Im
Gegensatz zu dem Durchschnittsbegriff existiert also der Begriff der
Durchschnittsklasse --- d. h. einer Klasse derart, daß jeder ihrer Bereiche einem
\emph{echten} Teiler jedes Bereiches jeder anderen Klasse isomorph wäre --- nicht,
wenigstens nicht als eindeutig bestimmter.

\par\Needspace{5.8\baselineskip}\begin{center}§ 10.\\[0.3em]\textbf{Die ganzen Größen eines beliebigen Körpers.}\end{center}\nopagebreak[4]

Die Entwicklungen der vorhergehenden Paragraphen haben --- sofern man in die
Definitionseigenschaften III und IV für die Bereiche $\mathfrak G$ die
\emph{algebraischen} Zahlen nicht mit aufnimmt --- für die Bereiche $\mathfrak G$ sich
nur auf die Tatsache gestützt, daß die Gesamtheit aller komplexen Zahlen einen
Körper bildet\srcfn{**)}{Nur in § 7 wurde die weitere Voraussetzung benutzt, daß
der \glqq{}Primkörper\grqq{} der rationalen Zahlen unendlich viele Elemente enthält; im Falle
eines Primkörpers von nur endlich vielen Elementen fällt aber --- wie wir sehen
werden --- dieser Paragraph einfach fort.}; für die Bereiche $\mathfrak H$ auf
die weitere, daß dieser \NFolio{9}{127}Körper algebraisch abgeschlossen ist. Die gewonnenen
Resultate lassen daher direkt die \emph{Verallgemeinerung auf den allgemeinsten
Körper} zu, der nach Weber und E. Steinitz\srcfn{*)}{a. a. O., Einleitung.}
abstrakt definiert ist als \glqq{}ein System von Elementen mit zwei Operationen;
Addition und Multiplikation, welche dem assoziativen und kommutativen Gesetz
unterworfen, durch das distributive Gesetz verbunden sind, und unbeschränkte und
eindeutige Umkehrungen zulassen.\grqq{}\srcfn{**)}{Nur die Division durch Null ist
auszuschließen.}

Jeder solche Körper enthält ein Einheitselement, und folglich den durch die
Operationen der Addition und Multiplikation und ihrer Umkehrungen daraus
abgeleiteten \glqq{}Primkörper\grqq{}, der entweder vom Typus der rationalen Zahlen
(Charakteristik 0) oder vom Typus des Restklassensystems einer Primzahl $p$
(Charakteristik $p$) ist.\srcfn{***)}{Steinitz, § 4.} Die \emph{ganzen Größen des
Primkörpers} sind dann wohldefiniert als die durch Addition und Subtraktion aus
dem Einheitselement hervorgehenden Größen; für Primkörper von der
Charakteristik $p$ erschöpfen die ganzen Größen schon den Primkörper, es gibt
keine gebrochenen Größen des Primkörpers. Jeder algebraisch abgeschlossene
Körper enthält einen \glqq{}absolut algebraischen Körper\grqq{}, der aus dem Primkörper
durch Adjunktion aller in bezug auf den Primkörper algebraischen Elemente
hervorgeht; der also für Körper von der Charakteristik 0 vom Typus des Körpers
aller algebraischen Zahlen ist. Die \emph{algebraisch-ganzen Größen des absolut
algebraischen Körpers} sind dann wohldefiniert als alle Größen, die
algebraisch-ganz von den ganzen Größen des Primkörpers abhängen (oder --- was
dasselbe ist --- von der Einheit); für Körper von der Charakteristik $p$
existieren also auch keine algebraisch-gebrochenen Größen des absolut
algebraischen Körpers. Nach diesen Vorbemerkungen läßt sich die Definition der
\glqq{}ganzen\grqq{} und \glqq{}algebraisch-ganzen\grqq{} Größen auf beliebige Körper, bzw. auf
algebraisch abgeschlossene übertragen: Die \emph{ganzen Größen eines Körpers
$\mathfrak K$} sind definiert als ein \emph{Integritätsbereich $\mathfrak G$ von Größen
aus $\mathfrak K$, dessen Quotientenkörper\srcfn{$\dagger$)}{D. h. der aus allen
Quotienten von je zwei Größen aus $\mathfrak G$ bestehende Körper.}
$\mathfrak K$ erschöpft und der das Einheitselement, aber keine gebrochene Größe
des Primkörpers enthält.}

Die \emph{algebraisch-ganzen Größen eines algebraisch-abgeschlossenen Körpers
$\mathfrak L$} sind definiert als ein \emph{algebraisch-ganz abgeschlossener
Integritätsbereich $\mathfrak H$ von Größen aus $\mathfrak L$, dessen
Quotientenkörper $\mathfrak L$ erschöpft und der das Einheitselement, aber keine
algebraisch-gebrochene Größe des absolut algebraischen Körpers enthält.}

Für \NFolio{9}{128}Körper von der Charakteristik Null gelten wörtlich die in den vorangehenden
Paragraphen gewonnenen Resultate, wenn man nur die \glqq{}algebraischen Zahlen\grqq{} durch
die Größen des Primkörpers, bzw. absolut algebraischen Körpers ersetzt. Für
Körper von der Charakteristik $p$ vereinfachen die Resultate sich noch
wesentlich dadurch, daß der Primkörper keine gebrochenen Größen enthält und die
Nebenbedingung für die rationale Basis und die zu adjungierenden Systeme also
einfach wegfällt.\srcfn{*)}{Vgl. die erste Anmerkung zu diesem Paragraphen.}
Somit lautet das Resultat: \emph{Die abstrakte Definition läßt als ganze Größen
eines Körpers von der Charakteristik $p$ zu: jeden aus einer beliebigen
rationalen Basis abgeleiteten Integritätsbereich, den Körper selbst und jeden
zwischen diesen Bereichen und dem Körper liegenden Integritätsbereich.}
Entsprechend gelten als \emph{algebraisch-ganze Größen eines algebraisch
abgeschlossenen Körpers von Primzahlcharakteristik: jeder algebraisch-ganz
abgeschlossene Integritätsbereich, der zwischen dem aus einer algebraischen Basis
abgeleiteten und dem Körper selbst liegt --- mit Einschluß der beiden
Grenzbereiche.} Für die allgemeinsten Körper von Primzahlcharakteristik ist also
wie bei den zugehörigen Primkörpern der Unterschied zwischen Ganz und Gebrochen
verwischt.

\medskip
\srcspaced{Erlangen}, 30. März 1915.

\PaperStart{10}{1916}{Die Funktionalgleichungen der isomorphen Abbildung}\NFolio{10}{536}
\setcounter{footnote}{0}

\relax
\begin{center}
{\Large\bfseries 10. Die Funktionalgleichungen der isomorphen\\ Abbildung.}\par
\vspace{0.75em}
Von\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Math. Ann. 77 (1916), S. 536--545
\end{center}

\vspace{3em}

Nach Dedekind\srcfn{*)}{Vgl. etwa: Dirichlet-Dedekind, Vorlesungen über Zahlentheorie (4. Aufl.). Supplement XI, § 161. Die der Gruppentheorie nachgebildete Bezeichnung \qtext{\protect\Example{55}isomorphe Abbildung} oder \qtext{Isomorphismus} findet sich erst in der späteren Literatur; Dedekind spricht von den \qtext{Permutationen eines Körpers}.} versteht man unter einer \emph{isomorphen Abbildung des Körpers} \(\Afield\) \emph{auf ein System} \(\Bfield\) --- das sich nachträglich ebenfalls als Körper ergibt --- \emph{eine solche eindeutige Zuordnung, daß jedem Element aus} \(\Afield\) \emph{ein und nur ein Element aus} \(\Bfield\) \emph{entspricht; und daß der Summe, der Differenz, dem Produkt und dem Quotienten irgend zweier Elemente aus} \(\Afield\) \emph{immer wieder Summe, Differenz, Produkt und Quotient der eindeutig entsprechenden Elemente aus} \(\Bfield\) \emph{zugeordnet sind.}

Eine solche Abbildung sei durch eine --- nach dem Obigen eindeutige --- Funktion \(f(z)\) vermittelt. Durchläuft dann \(z\) alle Elemente \(x,y,\cdots\) des Körpers \(\Afield\), so ist also \(f(z)\) charakterisiert durch die Funktionalgleichungen:
\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\]
\emph{Im folgenden sollen die allgemeinsten eindeutigen Lösungen} \(f(z)\) \emph{dieser Funktionalgleichungen angegeben werden, wenn} \(x,y,\cdots\) \emph{alle reellen und komplexen Zahlen durchläuft; also die allgemeinste Funktion} \(f(z)\), \emph{die eine isomorphe Abbildung des Körpers aller komplexen Zahlen leistet.}\srcfn{**)}{Diese Frage wurde mir gegenüber gelegentlich von Herrn Landau aufgeworfen. Wie ich nachträglich bemerke, findet sich ein \emph{Teil} der Lösungen schon bei H. Lebesgue: Sur les transformations ponctuelles, transformant les plans en plans. Atti Acad. Torino, 1906/07; und ebenso implizit bei A. Ostrowski: Über einige Fragen der allgemeinen Körpertheorie. Crelles Journal 143 (1913), § 2.} Ganz analog ergibt sich die Lösung für beliebige Körper.

Die allgemeinsten Lösungen der Funktionalgleichung (1) hat G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, S. 459 (1905).} vermöge einer \emph{linearen} \NFolio{10}{537}Basis aller Zahlen konstruiert. Die hier gegebene Konstruktion der Lösungen von (1) bis (4) --- also der Abbildungsfunktion, der gegenüber die rationalen und algebraischen Operationen invariant sind --- bedient sich der \emph{rationalen} und \emph{algebraischen} Basis aller Zahlen. Nachdem in 1. die isomorphe Abbildung genauer diskutiert wird, werden in 2. notwendige Bedingungen für \(f(z)\) gegeben, die in 3., als hinreichend erkannt, zur wirklichen Konstruktion führen.\srcfn{**)}{Vgl. parallel verlaufende Betrachtungen in meiner Arbeit: Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen. Math. Ann. 77, S. 103 (1915), besonders § 8 und § 10.} --- Die Lösungen von (1) bis (4) sind bekanntlich mit Ausnahme von \(f(z)=z\) oder \(\overline z\) unstetig; in 4. wird weitergehend gezeigt, daß sie \qtext{extrem unstetig} sind --- eine Tatsache, die G. Hamel für die reellen Lösungen von (1) nachgewiesen hat, die aber dort im Komplexen nicht erfüllt zu sein braucht.\srcfn{***)}{Die Hamelsche Bezeichnung \qtext{total unstetig} wird in der sonstigen Literatur in anderem Sinne gebraucht.}

\medskip
1. Wir ziehen zunächst einige Folgerungen aus den Funktionalgleichungen (1) bis (4), und zwar direkt für allgemeine Körper \(\Afield\). Nach (1) folgt aus der Eindeutigkeit: \(f(0)=0\). Bei nicht verschwindendem \(f(y)\) kann also auch das ursprüngliche \(y\) nicht verschwinden, und die Funktionalgleichungen (1) bis (4) zeigen somit, daß \emph{das Abbildungssystem} \(\Bfield\) \emph{aller Werte} \(f(z)\) \emph{wieder einen Körper bildet.} Schreibt man umgekehrt die Anfangsbedingung \(f(0)=0\) vor, so folgt aus (2) die Eindeutigkeit der Funktion \(f(z)\): \emph{Eindeutigkeitsforderung oder Anfangsbedingung} \(f(0)=0\) \emph{sind also gleichwertig.} Aus (4) folgt, daß \(f(z)\) nicht identisch verschwinden kann; aus (3) weiter, daß \(f(z)\) nur verschwindet für \(z=0\). Denn aus \(f(y)=0\) und \(y\ne0\) würde folgen, da \(\frac{z}{y}\) auch zu \(\Afield\) gehört:
\[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\]
also im Widerspruch zu (4) identisches Verschwinden von \(f(z)\). Aus \(f(x)=f(y)\) folgt somit \(x=y\); d. h. jedem Wert von \(f(z)\) entspricht auch ein und nur ein Wert von \(z\): \emph{\(f(z)\) ist eine umkehrbar eindeutige Funktion von} \(z\). Wie die Funktionalgleichungen zeigen, ist die durch die Umkehrfunktion vermittelte Abbildung wieder eine isomorphe. Da jede rationale Operation aus einer endlichen Anzahl von Additionen, Multiplikationen und ihrer Umkehrungen zusammengesetzt ist, kann man also auch sagen: \emph{Durch die isomorphe Abbildung ist eine eineindeutige Beziehung zwischen den Elementen aus} \(\Afield\) \emph{und aus} \(\Bfield\) \emph{hergestellt, derart, daß alle zwischen je endlich vielen Elementen aus} \(\Afield\) \emph{bestehenden rationalen Relationen:}
\[
F(x,y,\cdots,t)=0
\]
\emph{in} \(\Bfield\) \emph{erhalten bleiben und umgekehrt.}

Es sei noch bemerkt, daß \(f(z)\) für einen Körper schon charakterisiert \NFolio{10}{538}ist durch die Funktionalgleichungen (1) und (3), die Forderung daß \(f(z)\) nicht identisch verschwindet und die Anfangsbedingung \(f(0)=0\). Es folgt nämlich (2) aus (1), indem man \(x\) durch das zu \(\Afield\) gehörige \((x-y)\) ersetzt; und dann ergibt (2) und \(f(0)=0\) die Eindeutigkeit von \(f(z)\); wie oben gezeigt, folgt aus (3) weiter, indem man \(x\) durch das zu \(\Afield\) gehörige \(\frac{x}{y}\) ersetzt, daß \(f(y)\) für \(y\ne0\) nicht verschwinden kann, also die Gültigkeit von (4) und zugleich die Eineindeutigkeit. Legt man statt eines Körpers einen Integritätsbereich \(\Jdom\) zugrunde, so braucht \(\frac{x}{y}\) nicht zu \(\Jdom\) zu gehören, und man kann aus (3) nicht auf Eineindeutigkeit schließen. Hier genügt aber die folgende, bekannteste Fassung: Eine isomorphe Abbildung ist eine \emph{eineindeutige} Zuordnung zwischen den Elementen aus \(\Jdom\) und \(\Jdom'\), derart, daß der Summe und dem Produkt immer Summe und Produkt entsprechen.\srcfn{*)}{Vgl. zu Nr. 1: Dedekind a. a. O. § 161.}

\medskip
2. Von jetzt an sei der Einfachheit halber an Stelle von \(\Afield\) der Körper \(\Cfield\) aller reellen und komplexen Zahlen zugrunde gelegt. Es handelt sich zunächst um die Diskussion der Wertsysteme, die \(f(z)\) annimmt. Aus (3) oder (4) folgt: \(f(1)=1\), und daraus vermöge der Funktionalgleichungen für jede \emph{rationale} Zahl \(\alpha\): \(f(\alpha)=\alpha\); \emph{jede rationale Zahl entspricht also bei der Abbildung sich selbst.} Da eine \emph{algebraische} Zahl \(\beta\) einer irreduziblen Gleichung mit rationalen Zahlkoeffizienten \(F(\beta,\alpha)=0\) genügt, folgt nach 1. und dem eben Bemerkten für \(f(\beta)\): \(F(f(\beta),\alpha)=0\); \emph{jede algebraische Zahl geht also in sich oder eine ihrer Konjugierten über}, und der Gesamtheit der algebraischen Zahlen entspricht wegen der Eineindeutigkeit wieder der Körper aller algebraischen Zahlen. Um das Verhalten der \emph{transzendenten} Zahlen zu erkennen und zugleich die konjugierten Werte zu trennen, legen wir eine \emph{rationale Basis aller Zahlen}\srcfn{**)}{Vgl. meine zitierte Arbeit über \qtext{ganze transzendente Zahlen}, § 6.} zugrunde, d. h. ein System \(\Theta\) von Zahlen \(\vartheta\), die alle Zahlen rational --- mit rationalen Zahlkoeffizienten\srcfn{***)}{Unter \qtext{rationaler Funktion} soll immer eine solche, deren Koeffizienten auch \emph{rationale} Zahlen sind, verstanden sein.} --- auszudrücken gestatten, während bei mindestens einer Wohlordnung keine Basiszahl rational durch endlich viel vorangehende ausdrückbar ist. Die Existenz dieser Basis folgt genau analog wie lineare und algebraische Basen aus dem Wohlordnungssatz.
Es sei \(\Cfield\) \NFolio{10}{539}einer Wohlordnung \(\Omega\) unterworfen; dann ist jede Zahl entweder rational durch endlich viele vorangehende ausdrückbar --- oder von den vorangehenden rational unabhängig. Diese letzteren Zahlen bilden die Basis \(\Theta\), und der Induktionsschluß zeigt, daß wirklich jede Zahl rational durch endlich viele \(\vartheta\) ausdrückbar ist.

Zu jeder Basiszahl \(\vartheta\) ist der \qtext{Abschnittskörper \(\Kfield(\vartheta)\)} definiert, bestehend aus allen rationalen Verbindungen derjenigen Basiszahlen, die \(\vartheta\) in der Wohlordnung vorangehen. Als Abschnittskörper der ersten Basiszahl ist der Körper \(\Rfield\) aller rationalen Zahlen zu betrachten. \(\vartheta\) kann zweierlei Verhalten in bezug auf \(\Kfield(\vartheta)\) zeigen: es kann von \(\Kfield(\vartheta)\) algebraisch-abhängig oder algebraisch-unabhängig sein. Da nach 1. alle in \(\Cfield\) geltenden Relationen auch im Abbildungskörper gelten und umgekehrt, bildet die Gesamtheit der den \(\vartheta\) entsprechenden Werte \(f(\vartheta)\) eine Basis des Abbildungsbereichs, die vermöge der Wohlordnung von \(\Theta\) selbst wohlgeordnet ist. Dem Abschnittskörper \(\Kfield(\vartheta)\) entspricht also insbesondere der Abschnittskörper \(\Kfield(f(\vartheta))\); und je nachdem \(\vartheta\) von \(\Kfield(\vartheta)\) algebraisch-abhängig oder unabhängig ist, gilt das gleiche von \(f(\vartheta)\) in bezug auf \(\Kfield(f(\vartheta))\); und im Fall der Abhängigkeit entsprechen sich auch die irreduzibeln Gleichungen für \(\vartheta\) und \(f(\vartheta)\). Die Gesamtheit der Werte \(\vartheta\), die jeweils von \(\Kfield(\vartheta)\) algebraisch-unabhängig sind, bilden --- wie wieder der Induktionsschluß zeigt --- eine \emph{algebraische Basis aller Zahlen}\srcfn{*)}{Vgl. E. Zermelo: Über ganze transzendente Zahlen, § 1, Math. Ann. 75 (1914).}, d. h. ein System \(\mathsf{H}\) von Zahlen \(\eta\), die alle Zahlen algebraisch auszudrücken gestatten, zwischen denen selbst aber keine algebraischen Relationen bestehen. Dieser algebraischen Basis \(\mathsf{H}\) entspricht im Abbildungsbereich wieder eine algebraische Basis \(\mathsf{Z}\), die wegen der Eineindeutigkeit von gleicher Mächtigkeit wie \(\mathsf{H}\) ist --- und zwar von der Mächtigkeit des Kontinuums, da durch algebraische Erweiterung die Mächtigkeit bekanntlich nicht vergrößert wird.\srcfn{**)}{Vgl. E. Steinitz: Algebraische Theorie der Körper. Crelles Journal 137 (1910), § 24.} Aus der Kenntnis der Werte \(f(\vartheta)\) ergibt sich aber \(f(z)\) unmittelbar für alle Wertsysteme, da aus \(z=\psi(\vartheta)\) stets folgt: \(f(z)=\psi(f(\vartheta))\).

\medskip
3. Wir zeigen jetzt, daß die gefundenen notwendigen Bedingungen tatsächlich auch die Konstruktion von \(f(z)\) leisten. Die der algebraischen Basis \(\mathsf{H}\) eineindeutig entsprechende Basis \(\mathsf{Z}\) werde folgendermaßen konstruiert und \(\mathsf{H}\) zugeordnet: Man lege eine zweite Wohlordnung \(\Omega'\) zugrunde, die eine algebraische Basis \(\mathsf{Z}'\) aller Zahlen liefert; es sei \(\mathsf{Z}\) --- mit den Elementen \(\zeta\) --- eine Teilmenge von \(\mathsf{Z}'\) von gleicher Mächtigkeit wie \(\mathsf{Z}'\), und folglich wie \(\mathsf{H}\). Jedem Element \(\eta_i\) von \(\mathsf{H}\) sei nun ein (gleich \NFolio{10}{540}numeriertes) \(\zeta_i\) eineindeutig zugeordnet durch die Bestimmung: \(\zeta_i\) sei das in der Wohlordnung \(\Omega'\) \emph{erste} aller derjenigen Elemente aus \(\mathsf{Z}\), die keinem \(\eta_i\) vorangehenden Element aus \(\mathsf{H}\) zugeordnet sind.

Nun sei \(f(z)\) \emph{definiert:}
\begin{enumerate}
\item[a)] \emph{für alle rationalen Zahlen} \(\alpha\) \emph{durch} \(f(0)=0\), \(f(\alpha)=\alpha\);
\item[b)] \emph{für alle Größen der algebraischen Basis} \(\mathsf{H}\) \emph{durch} \(f(\eta_i)=\zeta_i\);
\item[c)] \emph{für alle übrigen Größen} \(\vartheta\) \emph{der rationalen Basis} \(\Theta\) --- \emph{die vom Abschnittskörper} \(\Kfield(\vartheta)\) \emph{algebraisch abhängen und folglich einer in} \(\Kfield(\vartheta)\) \emph{irreduzibeln Gleichung} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\) \emph{genügen} --- \emph{als Nullstelle der Gleichung} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\);
\item[d)] \emph{für alle übrigen Werte} \(z\), \emph{die nach der Definition von} \(\Theta\) \emph{als} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\) \emph{darstellbar sind durch} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\).\srcfn{*)}{In (d) ist (a) als Spezialfall enthalten.}
\end{enumerate}
Um zu zeigen, daß das so definierte \(f(z)\) tatsächlich den Funktionalgleichungen (1) bis (4) genügt, genügt nach Nr. 1 der Nachweis für (1) und (3), da \(\Cfield\) ein Körper ist und \(f(z)\) wegen (a) und (b) nicht identisch verschwinden kann und überdies die Anfangsbedingung \(f(0)=0\) erfüllt. Vermöge der rationalen Basis \(\Theta\) drücke sich \(x,y,x+y\) aus durch:
\[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\]
der Nachweis, daß \(f(z)\) der Funktionalgleichung (1):
\[
f(x)+f(y)-f(x+y)=0
\]
genügt, ist also nach (d) identisch damit, daß aus
\[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\]
stets folgt:
\[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\]
wo \(H_1,H_2\) \emph{ganze} rationale Funktionen ihrer Argumente bedeuten. Auf genau die gleiche Form der Bedingung führt aber auch die Funktionalgleichung (3); und das Erfülltsein aller Funktionalgleichungen ist also identisch mit dem Bestehen der --- nach Nr. 1 und 2 auch notwendigen --- Bedingung, daß für \emph{jede} ganze rationale Funktion \(H(\vartheta)\) stets folgt: \emph{aus} \(H(\vartheta)=0\) \emph{auch} \(H(f(\vartheta))=0\); \emph{aus} \(H(\vartheta)\ne0\) \emph{auch} \(H(f(\vartheta))\ne0\), letzteres wegen des Auftretens des Nenners.

Daß dies tatsächlich der Fall, zeigt der Induktionsschluß. Sei etwa in \(H(\vartheta_1\cdots\vartheta_t)\) die Basisgröße \(\vartheta_t\), die in der Wohlordnung letzte unter \(\vartheta_1\cdots\vartheta_t\);\srcfn{**)}{Die Ausdrücke \(H(\vartheta)\), die \emph{nullten} Grades in den \(\vartheta\) sind, gehen durch die Abbildung in sich über, brauchen also nicht weiter untersucht zu werden.} dann läßt sich \(H(\vartheta_1\cdots\vartheta_t)=0\) auffassen als eine Relation, der \(\vartheta_t\) in \NFolio{10}{541}bezug auf den Abschnittskörper \(\Kfield(\vartheta_t)\) genügt, und ebenso \(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) als Relation von \(f(\vartheta_t)\) in bezug auf \(\Kfield(f(\vartheta_t))\). Wären nun nicht alle Relationen \(H(\vartheta)=0\) auch für \(f(\vartheta)\) erfüllt und umgekehrt, so müßte es eine erste Basisgröße --- etwa \(\vartheta_0\) --- geben, für die mindestens eine in bezug auf \(\Kfield(\vartheta_0)\) geltende Relation nicht für den Abbildungskörper erhalten bliebe oder umgekehrt, während die vorangehenden Abschnittskörper \(\Kfield(\vartheta_0)\) und \(\Kfield(f(\vartheta_0))\) isomorph wären. Insbesondere ist nach (a) der Abschnittskörper der ersten Basisgröße von \(\Theta\), der Körper \(\Rfield\) aller rationalen Zahlen, seinem Abbildungskörper isomorph. Sei nun \(H(\vartheta_0)\) von der Form:
\[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\]
wo \(a_i(\vartheta)\) Größen aus \(\Kfield(\vartheta_0)\). Dann sind zwei Möglichkeiten:

1) \(\vartheta_0\) ist von \(\Kfield(\vartheta_0)\) algebraisch unabhängig: Dann ist \(H(\vartheta_0)=0\) identisch in \(\vartheta_0\) erfüllt,\srcfn{*)}{Vermöge der Ausdrückbarkeit der \(x,y,\cdots\) durch die \(\vartheta\) kann diese Form der Relation sehr wohl auftreten.}, man hat \(a_i(\vartheta)=0\) für alle Koeffizienten und folglich wegen des Isomorphismus von \(\Kfield(\vartheta_0)\) und \(\Kfield(f(\vartheta_0))\) auch \(a_i(f(\vartheta))=0\); aus \(H(\vartheta_0)=0\) folgt also stets \(H(f(\vartheta_0))=0\). Sei umgekehrt \(H(f(\vartheta_0))=0\); da \(\vartheta_0\) --- als von \(\Kfield(\vartheta_0)\) algebraisch-unabhängig --- zu der algebraischen Basis \(\mathsf{H}\) gehört, gehört \(f(\vartheta_0)\) nach (b) zu der algebraischen Basis \(\mathsf{Z}\) und ist von \(\Kfield(f(\vartheta_0))\) algebraisch-unabhängig. Es verschwinden also alle \(a_i(f(\vartheta))\) und wegen des Isomorphismus alle \(a_i(\vartheta)\); aus \(H(f(\vartheta_0))=0\) folgt \(H(\vartheta_0)=0\) oder aus \(H(\vartheta_0)\ne0\) auch \(H(f(\vartheta_0))\ne0\).

2) \(\vartheta_0\) ist von \(\Kfield(\vartheta_0)\) algebraisch-abhängig: Dann ist \(H(\vartheta_0)\) durch die in bezug auf \(\Kfield(\vartheta_0)\) irreduzible Gleichung \(F(\vartheta_0)\) teilbar, d. h. es gilt identisch in \(t\):
\[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\]
Da aber alle auftretenden Koeffizienten zu \(\Kfield(\vartheta_0)\) gehören, ist in dem isomorphen Körper \(\Kfield(f(\vartheta_0))\) die entsprechende Relation erfüllt:
\[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\]
Nach (c) war aber \(f(\vartheta_0)\) so gewählt, daß es Nullstelle von \(F(t;f(\vartheta))\); aus \(H(\vartheta_0)=0\) folgt also \(H(f(\vartheta_0))=0\).

Hat man umgekehrt \(H(f(\vartheta_0))=0\), so folgt ebenso aus der Teilbarkeit von \(H(t;a_i(f(\vartheta)))\) durch die in bezug auf \(\Kfield(f(\vartheta_0))\) irreduzible Funktion \(F(t;f(\vartheta))\) für den isomorphen Körper \(\Kfield(\vartheta_0)\) die Teilbarkeit von \(H(t;a_i(\vartheta))\) durch \(F(t;\vartheta)\); und da \(F(t;f(\vartheta))\) aus der irreduziblen Gleichung für \(\vartheta_0\) durch isomorphe Beziehung entstanden ist, und diese Beziehung eineindeutig ist, stellt \(F(t;\vartheta)\) notwendig die irreduzible Funktion dar, deren Nullstelle \(\vartheta_0\) ist. Aus \(H(f(\vartheta_0))=0\) folgt also \(H(\vartheta_0)=0\) oder aus \(H(\vartheta_0)\ne0\) auch \(H(f(\vartheta_0))\ne0\).

Aus \NFolio{10}{542}isomorphen Abschnittskörpern \(\Kfield(\vartheta_0)\) und \(\Kfield(f(\vartheta_0))\) gehen also durch Adjunktion von \(\vartheta_0\), bzw. \(f(\vartheta_0)\) auch isomorphe Körper hervor; die Annahme, daß dies für ein \(\vartheta_0\) nicht der Fall, führt zu einem Widerspruch. Somit ist bewiesen, daß \emph{die durch} (a) \emph{bis} (d) \emph{definierte Funktion} \(f(z)\) \emph{tatsächlich eine Lösung der Funktionalgleichungen} (1) \emph{bis} (4) \emph{darstellt, und zwar nach} 2. \emph{die allgemeinste.}

Alle zur Konstruktion von \(f(z)\) benutzten Überlegungen haben nur die Tatsache benutzt, daß die Gesamtheit \(\Cfield\) aller Zahlen einen \emph{Körper} bildet, und gelten somit für jeden abstrakt definierten Körper \(\Afield\); wobei zu bemerken ist, daß dem Körper \(\Rfield\) der rationalen Zahlen der \qtext{Primkörper} von \(\Afield\) entspricht, d. h. der aus dem Einheitselement von \(\Afield\) durch die Operationen der Addition und Multiplikation und ihrer Umkehrungen abgeleitete Körper. Ersetzt man daher in (a) bis (d) die rationalen Zahlen durch die Elemente des Primkörpers, so \emph{leistet die so entstehende Funktion} \(f(z)\) \emph{die allgemeinste isomorphe Abbildung eines beliebigen abstrakt definierten Körpers.}

\medskip
4. Es sei nun noch gezeigt, daß die für den Körper \(\Cfield\) aller reellen und komplexen Zahlen definierten Funktionen \(f(z)\) --- die bekanntlich mit Ausnahme von \(f(z)=z\) oder \(\overline z\) unstetig sind --- \emph{extrem unstetig} sind, d. h. daß es in der Umgebung jeder reellen oder komplexen Zahl \(z_0\) Werte \(z\) gibt, für die \(f(z)\) einem beliebig vorgegebenen Wert \(Z_0\) beliebig nahe kommt. Diese extreme Unstetigkeit kommt, wie G. Hamel a. a. O. nachgewiesen hat, den für alle \emph{reellen} Zahlen definierten \emph{reellen} Lösungen \(\varphi(x)\) der Funktionalgleichung (1) zu; aber --- wie die unten gegebenen Beispiele zeigen --- nicht notwendig den für das Komplexe definierten Lösungen. Hamel schließt folgendermaßen: Ist \(\varphi(x)\) von \(C\cdot x\) verschieden, so gibt es mindestens zwei Werte der linearen Basis\srcfn{*)}{Die lineare Basis aller (reellen) Zahlen ist gegeben durch ein System von (reellen) Zahlen, das alle (reellen) Zahlen linear, mit rationalen Koeffizienten, auszudrücken gestattet, während zwischen je endlich vielen Basiszahlen keine lineare Relation mit rationalen Koeffizienten besteht.}, etwa \(x_1\) und \(x_2\), so daß \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\); dann haben die beiden Gleichungen
\[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\]
eine Lösung in reellen Zahlen \(\alpha,\beta\); und folglich läßt sich \(a\) und \(b\) durch \emph{rationale} Zahlen \(\alpha,\beta\) beliebig approximieren; wegen der \emph{rationalen} Zahlen \(\alpha,\beta\) stellt aber \(\alpha\varphi(x_1)+\beta\varphi(x_2)\) wirklich \(\varphi(\alpha x_1+\beta x_2)\) dar. Dieser Schluß versagt bei komplexen Wertsystemen; tatsächlich lassen sich auch im \NFolio{10}{543}Komplexen definierte Lösungen von (1) angeben, die unstetig, aber nicht extrem unstetig sind, etwa:
\[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x));
\]
wo \(\varphi(x)\) eine reelle, im Reellen extrem unstetige Lösung bedeutet; oder noch einfacher \(\varphi(z)=\varphi(x)\). Der reelle Teil von \(\varphi(z)\) ist beidemal extrem unstetig, während der imaginäre durch den reellen mitbestimmt ist.

Dies Verhalten, und zugleich das Verhalten der Funktion \(f(z)\), wird vollständig klar, wenn man den Begriff des Rangs einführt. Wir setzen \(z=x+iy\), \(\varphi(z)=X+iY\), und nennen \(\varphi(z)\) bzw. vom Rang vier, drei, zwei oder eins, je nachdem keine, eine, zwei oder drei linear unabhängige Relationen existieren:
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
wo die \(c\) natürlich reelle Zahlen sind.

1) Sei \(\varphi(z)\) vom \emph{Rang vier}. Dann existieren mindestens vier Werte der linearen Basis, etwa \(z_1,z_2,z_3,z_4\), so daß die Determinante
\[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\]
nicht verschwindet. Die Gleichungen
\[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\]
haben somit eine Lösung in reellen Zahlen \(\alpha,\cdots,\delta\), und \(a,b,A,B\) lassen sich durch \emph{rationale} Zahlen \(\alpha,\beta,\gamma,\delta\) beliebig approximieren. Man hat zudem:
\[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\]
\qtext{Im allgemeinen} sind also die Lösungen \(\varphi(z)\) auch im Komplexen extrem unstetig; die \emph{Unstetigkeitswerte} von \(\varphi(z)\) in der Umgebung von \(z_0=a+ib\) \emph{bilden eine zweidimensionale lineare Mannigfaltigkeit.}

2) \(\varphi(z)\) vom \emph{Rang drei}. Dann gibt es mindestens drei Wertsysteme der linearen Basis, etwa \(z_1,z_2,z_3\), so daß die obige Determinante den Rang drei hat. Die Werte \(a,b,A,B\), die der Relation
\[
c_1a+c_2b+c_3A+c_4B=0
\]
genügen, und nur diese, lassen sich beliebig approximieren; die \emph{Unstetigkeitswerte} bilden eine durch \(z_0=a+ib\) bestimmte \emph{eindimensionale lineare Mannigfaltigkeit}. \NFolio{10}{544}Wie die angegebenen Beispiele zeigen, kann dieser Fall wirklich eintreten.

3) \(\varphi(z)\) vom \emph{Rang zwei}. Da man stets zwei komplexe Zahlen \(z_1,z_2\) wählen kann, so daß
\(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\),
haben die Relationen die Form:
\[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\]
Das daraus sich ergebende
\[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\]
stellt aber die allgemeinste \emph{stetige} Lösung der Funktionalgleichung (1) im Gebiet der komplexen Zahlen dar.

4) \(\varphi(z)\) vom \emph{Rang eins}. Dieser Fall kann im Gebiet der komplexen Zahlen nicht eintreten, bedeutet im Gebiet der \emph{reellen} Zahlen die \emph{stetige} Lösung \(\varphi(x)=C\cdot x\).

Wir zeigen nun, daß die für alle reellen und komplexen Zahlen definierten \emph{Lösungen} \(f(z)\) \emph{der Funktionalgleichungen} (1) \emph{bis} (4) \emph{nur den Rang zwei oder vier} haben können. Dabei ergibt der Rang zwei nur die beiden \emph{stetigen} Funktionen \(f(z)=z\) oder \(\overline z\), wie die Spezialisierung \(f(1)=1\) und \(f(i)=\pm i\) in Verbindung mit 3) zeigt. Da der Rang eins schon oben ausgeschlossen, ist noch der Rang drei auszuschließen. Wir nehmen also an, daß mindestens eine Relation existiert:
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
so daß \(f(z)\) vom Rang drei, eventuell von niedrigerem ist, und zeigen, daß unter dieser Annahme stets der letztere Fall statt hat. Wie wieder die Spezialisierung \(f(1)=1\); \(f(i)=\pm i\) zeigt, geht die Relation über in:
\[
c_3(X-x)+c_4(Y\mp y)=0,
\]
wo \(c_3\) und \(c_4\) nicht gleichzeitig verschwinden. Sei vorerst etwa \(c_4=0\). Die Relation \((X-x)=0\) bedeutet aber, daß einem rein imaginären \(z\) auch ein rein imaginäres \(f(z)\) entspricht. Es gilt also für jedes reelle \(\mathfrak{y}\): \(f(i\mathfrak{y})=i\cdot\Yreal\), wo \(\Yreal\) wieder reell ist. Daraus folgt aber wegen
\[
f(i\mathfrak{y})=\pm i f(\mathfrak{y})\quad\text{auch}\quad f(\mathfrak{y})=\pm\Yreal;
\]
es entspricht also jedem reellen \(z\) auch ein reelles \(f(z)\); und wegen \((X-x)\) gehen alle reellen Werte in sich über. Man hat somit nur \(f(z)=z\) oder \(\overline z\), also tatsächlich Rang zwei. Ganz analog schließt man, wenn \(c_3=0\), \(c_4\ne0\).

Sei nun \(c_3\) und \(c_4\) von Null verschieden, so daß die Relation in der Form geschrieben werden kann:
\[
(Y\mp y)=c\cdot(X-x)
\]
mit \emph{reellem}, \NFolio{10}{545}von Null verschiedenen, endlichen \(c\). Dies bedeutet aber, daß für \(y=\pm cx\) auch \(Y=c\cdot X\) wird. Somit gilt, unter Berücksichtigung der Funktionalgleichungen, für jedes reelle \(\mathfrak{x}\):
\[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\]
wo \(\Xreal\) wieder reell ist. Hier kann aber nach Nr. 1 der Faktor von \(f(\mathfrak{x})\) nicht identisch verschwinden, und die Division ergibt:
\[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\]
mit reellen, von \(\mathfrak{x}\) und \(\Xreal\) unabhängigen \(\sigma\) und \(\tau\). Es gehört also insbesondere auch zu \(\mathfrak{x}=1\) ein reelles \(\mathfrak{X}_0\), und die Bedingung: \(1=\mathfrak{X}_0(\sigma+i\tau)\) zeigt, daß notwendig \(\tau=0\), also \(f(\mathfrak{x})=\sigma\cdot\Xreal\) wird. Es entspricht also jedem reellen \(z\) auch ein reelles \(f(z)\); oder aus \(y=0\) folgt notwendig \(Y=0\). Damit geht aber die lineare Relation für \emph{reelle} \(z\) über in \(X-x=0\);\srcfn{*)}{Hier wird die Tatsache benutzt, daß \(c\ne0\), daß also weder \(c_3\) noch \(c_4\) verschwindet, während vorher nur \(c_4\ne0\) benutzt war; deshalb mußte der Fall, daß eines dieser beiden verschwindet, vorweg genommen werden.} jeder reelle Wert entspricht sich selbst; man hat nur \(f(z)=z\) oder \(\overline z\), also tatsächlich Rang zwei. Damit ist der Rang drei in allen Fällen ausgeschlossen. Da aber --- wie die Untersuchungen der ersten Nummern zeigen --- unstetige Lösungen tatsächlich existieren und diese also notwendig vom Rang vier sein müssen, so gilt nach 1) der Satz: \emph{\glqq{}Alle Lösungen \(f(z)\) der Funktionalgleichungen \textup{(1)} bis \textup{(4)} --- mit Ausnahme der stetigen Lösungen \(f(z)=z\) oder \(\overline z\) --- sind im Reellen und im Komplexen extrem unstetig.}\srcfn{**)}{Lebesgue zeigt a. a. O., daß Real- und Imaginärteil von \(f(z)\) beide \qtext{nichtmeßbare} Funktionen von \(x\) und \(y\) sind; wie das Beispiel am Anfang von Nr. 4 \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\) zeigt, folgt daraus noch nicht die extreme Unstetigkeit im Komplexen.}

\medskip
\srcspaced{Erlangen}, 30. Oktober 1915.

\PaperStart{11}{1918}{Gleichungen mit vorgeschriebener Gruppe}\NFolio{11}{221}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 11. Gleichungen mit vorgeschriebener Gruppe.}\par
\vspace{0.75em}
Von\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1.5em}
Math. Ann. 78 (1918), S. 221--229
\end{center}

\vspace{4em}

Das Problem der Konstruktion von Gleichungen mit vorgeschriebener Gruppe läßt sich in zwei Richtungen angreifen, die man kurz als die \glqq{}irrationale\grqq{} oder die Wurzeln charakterisierende, und die \glqq{}rationale\grqq{} oder die Koeffizienten charakterisierende, bezeichnen kann.

In der \glqq{}irrationalen\grqq{} Richtung, die funktionentheoretisch-arithmetisch arbeitet, liegt der Kroneckersche Satz, daß alle Abelschen Körper im Gebiet der rationalen Zahlen Kreiskörper sind, und die entsprechenden Sätze für relativ-Abelsche Körper in bezug auf quadratische Zahlkörper. Diese Sätze geben einerseits die Realisierbarkeit aller Abelschen Gruppen in bezug auf diese speziellen Rationalitätsbereiche; anderseits liefern sie die \emph{Gesamtheit} der Gleichungen und geben zugleich einen tieferen Einblick in die Struktur der dadurch definierten Zahlkörper. Jeder einzelne Satz ist aber auf einen speziellen Rationalitätsbereich beschränkt; und jeder neue Rationalitätsbereich erfordert eine ganz neue Behandlung.

Die \glqq{}rationale\grqq{}, algebraisch arbeitende Richtung stützt sich auf den \protect\Example{43}Hilbertschen Irreduzibilitätssatz, demzufolge man sich in der Koeffizientendarstellung auf Parameterdarstellung beschränken kann. Hierher gehört z. B. die Existenz von beliebig vielen Gleichungen mit alternierender Gruppe in bezug auf jeden beliebigen Rationalitätsbereich. Es fehlt hier naturgemäß der oben gekennzeichnete Einblick in die Struktur der durch die Gleichungen definierten Körper; der Vorzug dieser \glqq{}rationalen\grqq{} Richtung liegt aber darin, daß die Realisierbarkeit der Gruppen für \emph{alle Rationalitätsbereiche gleichzeitig} bewiesen wird; doch ergeben die bis jetzt bekannten Parameterdarstellungen im allgemeinen nicht die Gesamtheit der Gleichungen.\srcfn{*)}{Für \emph{auflösbare} Gleichungen läßt sich die Parameterdarstellung der Koeffizienten ersetzen durch diejenige der Wurzeln. Hier hat neuerdings F. Mertens für gewisse Gruppen 8. Grades allgemeinste Wurzeldarstellungen gegeben: \glqq{}Gleichungen 8\textsuperscript{ten} Grades mit Quaternionengruppen\grqq{}, Sitzb. d. Ak. d. Wiss., Wien, Abt. IIa, Bd. 125, S. 735. Wie ich dieser Note entnehme, hat schon vorher G. Bucht für stets herstellbare Normalformen der Gleichungen 3. und 4. Grades und der Gleichungen 8. Grades mit den erwähnten Gruppen die allgemeinsten Wurzelausdrücke angegeben: \glqq{}Über einige algebraische Körper achten Grades\grqq{}, Arkiv for Math., Astron. och Physik, Bd. 6, Nr. 30. [Zusatz bei der Korrektur.]}

Das Folgende ist ein Beitrag zu der \glqq{}rationalen\grqq{} Richtung; es werden \emph{hinreichende Bedingungen} angegeben für die \emph{Existenz von Parameterdarstellungen, die bei beliebigem Rationalitätsbereich die \srcspacedit{Gesamtheit} der Gleichungen mit vorgeschriebener Gruppe liefern}. \NFolio{11}{222}Diese Bedingungen bestehen darin, daß der zur Gruppe gehörige \protect\Example{52}Invariantenkörper --- Lagrangesche Gattungsbereich --- sich rational durch \emph{unabhängige} Funktionen des Bereichs darstellen läßt, eine \glqq{}Minimalbasis\grqq{} besitzt; oder anders ausgedrückt, dem Körper aller rationalen Funktionen von $n$ Unbestimmten isomorph ist. Dies ist, wie noch in § 2 gezeigt wird, beispielsweise erfüllt bei allen bei den Gleichungen 3. und 4. Grades auftretenden Gruppen. Die wirkliche Aufstellung und genauere Diskussion dieser Gleichungen 3. und 4. Grades findet sich in der Dissertation von F. Seidelmann\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.}, von der ein Auszug dieser Mitteilung unmittelbar folgt.

Die Frage nach der Minimalbasis der Lagrangeschen Gattungsbereiche wurde --- wie schon in der Arbeit \glqq{}Körper und Systeme rationaler Funktionen\grqq{} (Math. Ann. 76) erwähnt --- unabhängig von dem dargelegten Zusammenhang mir gegenüber von E. Fischer aufgeworfen und gab den Anstoß zu den vorliegenden Untersuchungen.\srcfn{**)}{Vgl. Teil 2. der vorläufigen Mitteilung über \glqq{}Rationale Funktionenkörper\grqq{}, Jahresb. d. d. Math. Vereinig., Bd. 22, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 1.\\[0.75em]
\textbf{Hinreichende Bedingungen für die Parameterdarstellung.}
\end{center}\nopagebreak[4]

1. Die Möglichkeit, die Konstruktion von Gleichungen mit vorgeschriebener Gruppe auf Parameterdarstellung zurückzuführen, folgt aus dem Hilbertschen Irreduzibilitätssatz, der folgendes aussagt: Es habe die Gleichung
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\]
--- wo $F_i(\lambda_1\cdots\lambda_r)$ rationale Funktionen der unabhängigen Parameter $\lambda_1\cdots\lambda_r$, mit Koeffizienten aus einem Zahlkörper\srcfn{***)}{Anstelle des Zahlkörpers könnte auch ein allgemeiner Rationalitätsbereich treten.} $\Omega$ bedeuten --- in bezug auf den Körper $\Omega(\lambda_1\cdots\lambda_r)$ aller rationalen Funktionen von $\lambda_1\cdots\lambda_r$ mit Koeffizienten aus $\Omega$, die Gruppe $\Gamma$; dann kann man die Parameter $\lambda$ durch \NFolio{11}{223}beliebig viele rationale Zahlen ersetzen, so daß die entstehende numerische Gleichung
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\]
in bezug auf $\Omega$ eben die Gruppe $\Gamma$ besitzt. Ein solches $g(x)$ soll genauer durch $g_\Gamma$ bezeichnet werden.

Es fragt sich nun, ob sich eine \emph{solche Parameterdarstellung} (1) \emph{angeben läßt, daß die entstehende numerische Gleichung} (2) \emph{die \srcspacedit{Gesamtheit} aller $g_\Gamma$ durchläuft, wenn $\lambda_1\cdots\lambda_r$ alle Größen aus $\Omega$ durchlaufen} --- mit Ausschluß derjenigen Größen aus $\Omega$, die eine Reduktion der Gruppe bedingen.\srcfn{*)}{Hierher ist auch das Auftreten einer Doppelwurzel von $g(x)=0$ zu rechnen.} Mit anderen Worten: das nichtlineare Gleichungssystem:
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\]
soll für jedes Wertsystem $a_1\cdots a_n$, das einem $g_\Gamma$ entspricht, eine Lösung besitzen und zwar in Größen $\lambda_1\cdots\lambda_r$ aus $\Omega$. Da das Gleichungssystem (3) nichtlinear ist, muß von vornherein bei der Forderung, die \emph{Gesamtheit} der $g_\Gamma$ durch \emph{eine} Parameterdarstellung zu erhalten, eine Einschränkung gemacht werden. Es können nämlich bei solchen nichtlinearen Systemen immer singuläre, einer algebraischen Relation $H(a_1\cdots a_n)=0$ genügende, Wertsysteme $a_1\cdots a_n$ auftreten, für die \emph{keine} Lösung existiert\srcfn{**)}{Dies soll demnächst allgemein ausgeführt werden in einer Arbeit über die \glqq{}Alternative bei nichtlinearen Gleichungssystemen.\grqq{}}; die Parameterdarstellung (1) also versagt und eine Ergänzungsdarstellung notwendig wird. Diese singulären Werte von $a_1\cdots a_n$ lassen sich aber im vorliegenden Fall, wie sich zeigen wird, einfach charakterisieren.

2. Um eine solche Parameterdarstellung zu gewinnen, fordern wir weitergehend, daß die $\lambda_i$ \emph{identisch in den als Unbestimmten aufgefaßten Wurzeln natürliche zur Gruppe gehörige Irrationalitäten} sind. Darunter verstehen wir folgendes: Ersetzt man in (1) die Parameter $\lambda_1\cdots\lambda_r$ durch geeignet gewählte \emph{rationale} Funktionen $\varphi_1(x)\cdots\varphi_r(x)$ der Unbestimmten $x_1\cdots x_n$ --- mit Koeffizienten aus $\Omega$ ---, so soll dadurch (1) übergehen in
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\]
--- wo $\sigma_1(x)\ldots\sigma_n(x)$ die symmetrischen Elementarfunktionen von $x_1\ldots x_n$ bedeuten ---; und es soll $h(x)$ in bezug auf den dabei aus $\Omega(\lambda_1\ldots\lambda_r)$ entstehenden Rationalitätsbereich $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ die Gruppe $\Gamma$ besitzen; $\varphi_1(x)\ldots\varphi_r(x)$ seien dabei wegen der Unabhängigkeit der Parameter auch algebraisch-unabhängige Funktionen.

Zur Präzisierung dieser Forderung ist der Zusammenhang von $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ mit der Gruppe $\Gamma$ klarzulegen. Dazu bestimmen wir zunächst den allgemeinsten Rationalitätsbereich $K$, in bezug auf welchen $h(x)$ zu $h_\Gamma$ wird. Es bezeichne $\mathfrak L_\Gamma$ den Körper aller rationalen, rationalzahligen Funktionen von $x_1\ldots x_n$, die $\Gamma$ gestatten --- auch als der zu $\Gamma$ gehörige \glqq{}Lagrangesche Gattungsbereich\grqq{} \NFolio{11}{224}oder als Invariantenkörper von $\Gamma$ bezeichnet ---; $\Omega(\mathfrak L_\Gamma)$ den entsprechenden, durch Adjunktion von $\mathfrak L_\Gamma$ zu $\Omega$ entstehenden Körper. $\mathfrak L_\Gamma$ ist also ein Teiler des Körpers $\mathfrak R(x_1\ldots x_n)$ aller rationalen, rationalzahligen Funktionen von $x_1\ldots x_n$. Dann ist nach der Definition der Gruppe der allgemeinste Bereich $K$ gegeben durch \emph{jeden Körper, der $\mathfrak L_\Gamma$ als Teiler enthält und dessen Durchschnitt mit $\mathfrak R(x_1\ldots x_n)$ genau $\mathfrak L_\Gamma$ wird}. Entsprechend ist für jeden Bereich $K$, der $\Omega$ enthält, der Durchschnitt mit $\Omega(x_1\ldots x_n)$ durch $\Omega(\mathfrak L_\Gamma)$ gegeben. Es ist also insbesondere, da nach unserer Forderung $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ ein Bereich $K$ wird, der Durchschnitt von $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ mit $\Omega(x_1\ldots x_n)$ durch $\Omega(\mathfrak L_\Gamma)$ gegeben; da andererseits $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ ein Teiler von $\Omega(x_1\ldots x_n)$, so wird $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ genau gleich $\Omega(\mathfrak L_\Gamma)$. Die Forderung besagt also, daß der \emph{Lagrangesche Gattungsbereich $\Omega(\mathfrak L_\Gamma)$ durch Adjunktion der algebraisch-unabhängigen Funktionen $\varphi_1(x)\ldots\varphi_r(x)$ zu $\Omega$ entstehen soll}; dabei muß $r=n$ werden, da $\mathfrak L_\Gamma$ die $n$ algebraisch-unabhängigen Elementarfunktionen enthält, andererseits nicht mehr als $n$ Funktionen algebraisch-unabhängig sein können. $\varphi_1(x)\ldots\varphi_n(x)$ sollen, wie wir noch sagen wollen, eine \emph{Minimalbasis} von $\Omega(\mathfrak L_\Gamma)$ bilden; oder auch $\mathfrak L_\Gamma$ besitze eine Minimalbasis mit Koeffizienten aus $\Omega$.

3. Es ist nun wesentlich, daß diese ganze Betrachtung sich umkehren läßt; und so tatsächlich zu hinreichenden Bedingungen\srcfn{*)}{Die Forderung war in 2. gegenüber 1. erweitert, so daß die Bedingungen nicht notwendig zu sein brauchen.} für die gesuchte Parameterdarstellung führt. Wir nehmen also an, es sei $\varphi_1(x)\ldots\varphi_n(x)$ eine Minimalbasis von $\Omega(\mathfrak L_\Gamma)$; und zwar sei $\Omega$ der kleinste, die Koeffizienten von $\varphi_1(x)\ldots\varphi_n(x)$ enthaltende Körper; $\Omega$ wird dabei notwendig ein algebraischer Zahlkörper, kann insbesondere der Körper $\mathfrak R$ aller rationalen Zahlen sein. Da $\sigma_1(x),\ldots,\sigma_n(x)$ zu $\Omega(\mathfrak L_\Gamma)$ gehören, bestehen Identitäten in $x_1\ldots x_n$ --- wo $F_i$ rationale Funktionen ihrer Argumente bedeuten:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\]
während umgekehrt $\varphi_1(x)\ldots\varphi_n(x)$ und folglich auch $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$ algebraisch von $\sigma_1(x)\ldots\sigma_n(x)$ abhängen vermöge der in bezug auf $\Omega(\sigma_1(x)\ldots\sigma_n(x))$ irreduzibeln Gleichung:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\]
die wieder eine Identität in den $x$ darstellt.

Vermöge (5) geht diese Identität (6) über in
\[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\]
und wegen der algebraischen Unabhängigkeit von $\varphi_1(x)\ldots\varphi_n(x)$ ist (7) nicht nur identisch in $x$, sondern auch in den $\varphi_i$ erfüllt; d. h. es gilt identisch in unabhängigen \emph{Parametern} $\lambda$:
\[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\]
\NFolio{11}{225}Aus der Identität (8) läßt sich folgern, daß die Gleichung
\[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\]
\emph{in bezug auf} $\Omega(\lambda_1\ldots\lambda_n)$ \emph{die Gruppe} $\Gamma$ besitzt. Denn diese Identität zeigt, daß das rational bekannte $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ eine zu $\Gamma$ gehörige Funktion der Wurzeln ist; es kann aber weiter keine zu einer Untergruppe von $\Gamma$ gehörige Funktion rational bekannt sein, wie die Substitution $\lambda_i=\varphi_i(x)$ zeigt; während nach der gleichen Substitution auch $\lambda$ von all seinen Konjugierten verschieden ist. Ist ferner $\Omega^*$ ein beliebiger $\Omega$ enthaltender Zahlkörper, so besitzt $f(x)$ \emph{die Gruppe} $\Gamma$ \emph{in bezug auf} $\Omega^*(\lambda_1\ldots\lambda_n)$; denn nach 2. wird bei der Substitution $\lambda_i=\varphi_i(x)$ auch bei Adjunktion von $\Omega^*$ die Gruppe nicht reduziert.

Es ist jetzt noch nachzuweisen, daß in dem in 1. modifizierten Sinn $f(x)$ tatsächlich die \emph{Gesamtheit} aller $g_\Gamma$ durchläuft. Dazu bedenken wir, daß wegen (5) die $F_i(\lambda)$ algebraisch-unabhängige Funktionen ihrer Argumente $\lambda$ sind. Das Gleichungssystem
\[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\]
besitzt daher Lösungen für jedes beliebige Wertsystem $a_1\ldots a_n$ --- mit Ausnahme der noch anzugebenden singulären. Für jedes Wertsystem $a_1\ldots a_n$, das einem $g_\Gamma$ in bezug auf $\Omega^*$ entspricht, werden aber dabei die zugehörigen $\lambda_i$, als zur Gruppe gehörige natürliche Irrationalitäten\srcfn{*)}{Vgl. auch weiter unten!}, \emph{Größen aus} $\Omega^*$. Durchlaufen somit $\lambda_1\ldots\lambda_n$ alle Wertsysteme, so durchläuft $g(x)$ die Gesamtheit aller Gleichungen (im modifizierten Sinn); darunter ist aber die \emph{Gesamtheit} $g_\Gamma$ enthalten, der \emph{Werte aus} $\Omega^*$ entsprechen. Da umgekehrt den Werten $\lambda$ aus $\Omega^*$ nach dem Hilbertschen Irreduzibilitätssatz \glqq{}im allgemeinen\grqq{} auch Gleichungen $g_\Gamma$ entsprechen, erhält man also in dem in 1. modifizierten Sinn tatsächlich \emph{durch die Parameterdarstellung} (9) \emph{die Gesamtheit aller $g_\Gamma$ in bezug auf $\Omega^*$}.

Es bleibt jetzt noch die Ermittlung der singulären Wertsysteme, für welche die Parameterdarstellung versagt. Es seien, in Zähler und Nenner gespalten, die Funktionen der Minimalbasis gegeben durch
\[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\]
Setzt man dies in die Identitäten (5) ein, so mögen diese (ohne Kürzung) übergehen in:
\[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{oder}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\]
wo also das Produkt über alle $H_k(x)$ durch das Produkt \NFolio{11}{226}aller Nenner $\chi_i(x)$ teilbar ist. Für alle Wurzelsysteme $\alpha_1\ldots\alpha_n$, für die das Produkt
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\]
und für die folglich auch kein Nenner $\chi_i(\alpha)$ verschwindet, kann man in (11) durch $H_k(\alpha)$ dividieren und erhält so
\[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\]
wobei die $\varphi_i(\alpha)$ wegen des Nichtverschwindens der Nenner \emph{endliche} Werte annehmen --- und bei Gleichungen $g_\Gamma$ Größen aus $\Omega^*$ werden. (12) stellt das Lösungssystem von (10) dar, sobald man die $\alpha_1\ldots\alpha_n$ so bestimmt, daß $a_k=(-1)^k\sigma_k(\alpha)$ wird.\srcfn{*)}{Die Auflösung der Gleichung ist dadurch zurückgeführt auf die Auflösung des aus unabhängigen Funktionen bestehenden Systems:
\[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\]}

\emph{Singulär} können also nur solche Koeffizientensysteme $a_k=(-1)^k\sigma_k(\alpha)$ werden, für die
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\]
für die also (11) statt in die Darstellung in $0=0$ übergeht. Es ist dann eine besondere Untersuchung nötig, ob unter den so definierten singulären $a_1\ldots a_n$ auch solche enthalten sind, denen Gleichungen $g_\Gamma$ entsprechen und für welche Zahlkörper.\srcfn{**)}{Z. B. treten, wie F. Seidelmann a. a. O. gezeigt hat, nur bei der \emph{alternierenden} Gruppe der Gleichungen 3. und 4. Grades solche --- singulären Wertsystemen entsprechende --- Gleichungen auf, und zwar nur für solche Zahlkörper $\Omega^*$, die den Körper der dritten Einheitswurzeln enthalten. Es läßt sich hier jedesmal eine einfache Ergänzungsdarstellung angeben.} Zusammenfassend ergibt sich der

\srcspaced{Satz:} \emph{Besitzt der zur Gruppe $\Gamma$ gehörende Lagrangesche Gattungsbereich eine Minimalbasis}\srcfn{***)}{Aus der Existenz \emph{einer} Minimalbasis folgt sofort die Existenz von beliebig vielen, die sich aus der ursprünglichen durch umkehrbar-rationale Transformation ableiten lassen.} \emph{mit Koeffizienten aus $\Omega$, so läßt sich für jeden Zahlkörper $\Omega^*$, der $\Omega$ enthält, die \srcspacedit{Gesamtheit} der Gleichungen mit vorgeschriebener Gruppe $\Gamma$ in bezug auf $\Omega^*$ rational durch die Parameterdarstellung \textup{(9)} konstruieren --- eventuell mit Ausnahme der in bezug auf die Parameterdarstellung singulären, die sich gesondert angeben lassen. Die Parameter haben dabei alle Werte aus $\Omega^*$ zu durchlaufen, die keine Reduktion der Gruppe bedingen. Die Konstruktion ist für jeden beliebigen Zahlkörper möglich, wenn der Koeffizientenbereich $\Omega$ der Minimalbasis gleich dem Körper $\mathfrak R$ aller rationalen Zahlen wird.}

Da nach dem Hilbertschen Irreduzibilitätssatz die Parameter-Mannigfaltigkeit durch Ausscheiden derjenigen Werte aus $\Omega^*$, \NFolio{11}{227}die eine Reduktion der Gruppe bedingen, nicht erniedrigt wird, so gilt noch: \emph{Aus der Existenz einer Minimalbasis folgt, daß die Mannigfaltigkeit der Gleichungen mit der Gruppe $\Gamma$ in bezug auf $\Omega^*$ gleich der Mannigfaltigkeit der affektlosen Gleichungen ist; die Mannigfaltigkeit wird durch den Affekt nicht erniedrigt.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 2.\\[0.75em]
\textbf{Anwendung auf spezielle Gleichungen.}
\end{center}\nopagebreak[4]

Wir weisen nun die Existenz der Minimalbasis für alle bei den Gleichungen 3. und 4. Grades auftretenden Gruppen nach; und zwar zeigen wir dazu vorerst ganz allgemein, daß sich für Gleichungen $n^{\text{ten}}$ Grades das Problem auf ein solches von $n-2$ Unbestimmten reduzieren läßt. Die erste Reduktion entspricht der linearen Tschirnhausentransformation zur Wegschaffung des zweithöchsten Gliedes. Wir nehmen als erste Basisfunktion $\varphi_1(x)=\sigma_1(x)$; und beachten weiter, daß $\mathfrak L_\Gamma$ sich rational aus allen \emph{homogenen}, $\Gamma$ gestattenden Formen von $x_1\ldots x_n$ ableiten läßt. Sei $p(x_1\ldots x_n)$ eine solche Form; dann gehört auch
\[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\]
da es $\Gamma$ gestattet, zu $\mathfrak L_\Gamma$ und man hat überdies:
\[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x)
\]
oder:
\[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x)
\]
mit zu $\mathfrak L_\Gamma$ gehörigen $p_1(x)$; das überdies von geringerer Dimension als $p(x)$ ist. Die Fortsetzung des Verfahrens zeigt somit, daß sich alle homogenen Formen aus $\mathfrak L_\Gamma$ --- und folglich überhaupt alle rationalen Funktionen aus $\mathfrak L_\Gamma$ rational ausdrücken lassen durch $\varphi_1(x)=\sigma_1(x)$ und durch homogene Formen
\[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\]
Zwischen diesen Verbindungen $y_i$ besteht aber die lineare Relation: $\sum y_i=0$; \emph{die $q(x)$ hängen somit nur von $(n-1)$ Argumenten ab.}

Die zweite Reduktion beruht darauf, daß die $q(x)$ \emph{homogene} Formen ihrer Argumente sind. Wir nehmen als zweite Basisfunktion
\[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)};\quad \text{wo }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i);\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\]
$\varphi_2(x)$ ist also eine homogen-gebrochene Funktion ersten Grades von $(n-1)$ Argumenten, \NFolio{11}{228}nämlich den $y_i$ mit $\sum y_i=0$. Vermöge $\varphi_2(x)$ lassen sich aber alle $q(x)$ rational ausdrücken durch die ebenfalls zu $\mathfrak L_\Gamma$ gehörigen
\[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\]
wo $\lambda$ den Grad von $q(x)$ bezeichnet. $r(x)$ wird also homogen vom nullten Grade, hängt somit nur von $(n-2)$ \emph{Argumenten} ab, den Verhältnissen $y_1:y_2:\cdots:y_n$ mit $\sum y_i=0$. $\mathfrak L_\Gamma$ läßt sich also rational ausdrücken durch
$
\varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
$
und den \emph{Körper aller von diesen $(n-2)$ Argumenten abhängenden Funktionen $r(x)$ aus $\mathfrak L_\Gamma$},\srcfn{*)}{Für die Gleichung $n^{\text{ten}}$ Grades ohne zweites Glied:
\[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0
\]
entspricht diese zweite Reduktion der --- für $a_2\neq0$, $a_3\neq0$ immer möglichen --- Substitution $y=\frac{x\cdot a_2}{a_3}$, wodurch $f(x)$, bis auf einen Faktor, übergeht in
\[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\]
also in eine nur noch $n-2$ Parameter enthaltende Gleichung:
\[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\]} womit die gewünschte Reduktion geleistet ist.

Für Gleichungen 3. und 4. Grades hat man hierdurch insbesondere eine Reduktion auf Funktionenkörper von ein bzw. zwei Argumenten. Für diese existiert aber stets eine Minimalbasis nach den Sätzen von Lüroth und Castelnuovo.\srcfn{**)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875); G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). Daß für Körper von mehr als zwei Unbestimmten keine Minimalbasis zu existieren braucht, hat F. Enriques an einem Gegenbeispiel gezeigt, Rend. Acc. Linc., Vol. 21, 21. Jan. 1912.} Und zwar läßt sich im Fall \emph{einer} Unbestimmten die Minimalbasis durch \emph{rationale} Operationen ableiten, enthält also speziell für $\mathfrak L_\Gamma$ nur \emph{rationale Zahlkoeffizienten}. Bei zwei Unbestimmten könnte es sich nach Castelnuovo noch um eine Basis mit Koeffizienten aus einem algebraischen Zahlkörper $\Omega$ handeln; die tatsächliche Untersuchung (vgl. F. Seidelmann a. a. O.) zeigt, daß man auch hier für jedes $\mathfrak L_\Gamma$ eine rationalzahlige Basis erhält. Man sieht dies fast ohne Rechnung schon daraus ein, daß für die Vierergruppe sich eine solche rationalzahlige Basis wählen läßt, nämlich
\[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\]
wo
\[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\]
daß die alternierende Gruppe in die zyklische der drei Basisfunktionen $\varphi_2,\varphi_3,\varphi_4$; jede Achtergruppe in die symmetrische von je zwei dieser \NFolio{11}{229}Funktionen übergeht, wodurch eine Reduktion auf die Gruppen der Gleichungen 3. und 2. Grades bewirkt ist. Für die zyklische Gruppe aber ist eine rationalzahlige Basis schon durch Abel bekannt, wenn auch nicht als solche formuliert.\srcfn{*)}{Vgl. Weber Algebra (kleine Ausgabe), § 93, Formel (12).} Somit ist bewiesen: \emph{Die Gesamtheit der Gleichungen 3. und 4. Grades mit vorgeschriebener Gruppe --- eventuell mit Ausnahme der in bezug auf die Parameterdarstellung singulären --- läßt sich für jeden beliebigen Rationalitätsbereich rational durch Parameterdarstellung konstruieren: ihre Mannigfaltigkeit ist gleich der Mannigfaltigkeit der affektlosen Gleichungen.}

Die tatsächliche Untersuchung zeigt (vgl. F. Seidelmann a. a. O.), daß nur je für die alternierende Gruppe in bezug auf Rationalitätsbereiche, die den Körper der dritten Einheitswurzeln enthalten, eine Ergänzungsdarstellung nötig wird, während in allen anderen Fällen die Parameterdarstellung die Gesamtheit schlechthin liefert.

Es sei noch bemerkt, daß die Minimalbasis auch bekannt ist für alle \emph{Abelschen Gruppen}.\srcfn{**)}{E. Fischer: Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen. Gött. Nachr. 1915, und Zur Theorie der endlichen Abelschen Gruppen. Math. Ann. 77 (1915).} Hier handelt es sich aber um eine Basis mit Koeffizienten aus dem aus den Gruppencharakteren abgeleiteten Kreiskörper. Für die Konstruktion der Gleichungen mit vorgeschriebener Gruppe lassen sich somit in diesem Fall keine neuen Resultate erzielen.

\srcspaced{Göttingen}, Juli 1916.

\PaperStart{12}{1918}{Invarianten beliebiger Differentialausdrücke}\Example{10}\NFolio{12}{37}
\setcounter{footnote}{0}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries 12. Invarianten beliebiger Differentialausdrücke.}\par
\vspace{0.8em}
Von\par
\vspace{0.8em}
\textbf{Emmy Noether} in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, S. 37--44
\end{center}

\vspace{3em}
\begin{center}
Vorgelegt in der Sitzung vom 25. Januar 1918 durch F. \srcspaced{Klein}.
\end{center}

Unter einem Differentialausdruck verstehe ich eine Funktion
\(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\) der \(n\)
Variabeln \(x_1\ldots x_n\) und ihrer Differentiale
\(dx_1\ldots dx_n\), die analytisch in beiden Systemen von je
\(n\) Argumenten, aber nicht notwendig reell vorausgesetzt wird.
Ich lege nun zugrunde die Gruppe aller analytischen Transformationen
der Variabeln, der die Gruppe aller linearen Transformationen der
Differentiale entspricht:
\srcnumdisplay{(1)}{%
x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
}
wodurch \(f(x,dx)\) übergehen möge in \(g(y,dy)\). Unter einer
\srcspaced{Invariante} von \(f(x,dx)\) verstehe ich eine Invariante gegenüber
dieser Gruppe, und der dadurch für die höheren Differentiale
\(d^2x,d\delta x\ldots\) und für die Ableitungen von \(f(x,dx)\)
induzierten Gruppe; also eine solche (analytische) Funktion \(J\),
daß für \srcspaced{beliebige} \(f\), und vermöge (1) identisch in Variabeln und
allen auftretenden Differentialen gilt:
\[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\]
\srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\)
soll durchweg abkürzend gesetzt werden für
\[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\]
wo die Indizes irgend welche der Zahlen \(1\) bis \(n\) bedeuten.}
Ganz entsprechend ist die Invariante eines simultanen Systems von
Differentialausdrücken zu definieren. Enthält eine solche Invariante
insbesondere nur erste Differentiale \(dx,\delta x\) und nur Ableitungen
nach diesen Differentialen, nicht nach den Variabeln, so kommt das
Auftreten der Variabeln in \NFolio{12}{38}den Funktionen und der linearen
Transformation der Differentiale nicht in betracht; diese speziellen
Invarianten werden Invarianten gegenüber der Gruppe aller linearen
Transformationen der Differentiale \(dx,\delta x\) mit unbestimmten
Koeffizienten, und sollen als \srcspaced{projektive} Invarianten des simultanen
Systems bezeichnet werden.

Für quadratische, homogene Differentialformen haben nun \srcspaced{Christoffel}
(Crelle 70) und \srcspaced{Ricci} (Math. Annalen 54) ein solches System von
invarianten Bildungen aufgestellt, daß alle Invarianten projektive
Invarianten dieses simultanen Systems werden, womit die Fragen nach
der Gesamtheit der Invarianten und nach der Äquivalenz auf Fragen der
linearen Invariantentheorie zurückgeführt sind, was ich als
,,Reduktionssatz`` bezeichnen möchte. Das vollständige System besteht
aus abzählbar unendlich vielen Formen; aber für Invarianten jeder
endlichen Ordnung \(\varrho\) (d.~h. solche, die keine höheren als
\(\varrho\)te Ableitungen nach den Variabeln enthalten) nur aus endlich
vielen Formen.

Ich zeige im folgenden die \srcspaced{Giltigkeit des \glqq{}Reduktionssatzes\grqq{} für}
\srcspaced{beliebige Differentialausdrücke}; und zwar handelt es sich wieder um
ein vollständiges System von abzählbar unendlich vielen, aber für jede
endliche Ordnung nur endlich vielen invarianten Bildungen. Während
aber Christoffel und Ricci sich zur Erzeugung der Invarianten und zum
Beweise des Reduktionssatzes auf schwer übersehbare Eliminationen
stützen, erzeuge ich die Invarianten direkt durch invariante
Differentiations- und Variationsprozesse (welch letztere sich einfach
als Differentiationsprozesse nach anderen Parametern auffassen lassen).
Den Algorithmus dieser invarianten Differentiationsprozesse haben ---
im Anschluß an \srcspaced{Lagrange} (Mécanique analytique, 2. Teil, Abschn. IV)
--- \srcspaced{Riemann} (Werke XXII) und \srcspaced{Lipschitz} (Crelle 70, 72) für
quadratische Differentialformen entwickelt, ohne indes bis zum
Reduktionssatz vorzudringen. Das Hilfsmittel zum Beweis des
Reduktionssatzes bieten die für quadratische Formen von \srcspaced{Riemann}
eingeführten ,,Normalkoordinaten`` (Werke XIII), die die von einem
Punkte auslaufenden Extremalen des zugehörigen Variationsproblems in
Gerade transformieren, aber nur für homogene Differentialausdrücke:
--- \(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{Es
zeigt sich leicht, daß \(\varPhi(\varkappa)=\varkappa^c\) wird, wo \(c\)
irgend eine reelle oder komplexe Größe bedeutet.} --- \NFolio{12}{39}existieren. Der
inhomogene Fall läßt sich indes auf diesen zurückführen.

\begin{center}
\textbf{I. Erzeugung von Invarianten.}
\end{center}

Eine im allgemeinen nicht abbrechende Reihe von projektiven Invarianten
von \(f(x,dx)\) wird durch die Polaren geliefert. Wegen der Linearität
der Transformation der Differentiale folgt aus
\(f(x,dx)=g(y,dy)\) auch:
\(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\); und daraus ergeben
sich durch Entwicklung nach \(\lambda\) die für die Invarianz
charakteristischen Relationen:
\srcnumdisplay{(2)}{%
\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma.\\
\vdots
\end{gathered}
}

Jede Polare gibt durch Anwendung eines Variationsprozesses \(\bdelta\)
Veranlassung zu einer nicht abbrechenden Reihe allgemeiner Invarianten:
\srcnumdisplay{(3)}{%
\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma.\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
}
Die Relationen (2) und (3) lassen vermöge (1) die Transformationsgesetze
für die Ableitungen von \(f(x,dx)\) ablesen, was aber im folgenden
nicht gebraucht wird. Aus den Invarianten (3) läßt sich nun durch
lineare Kombination die ,,Normalform der \(\varrho\)ten Variation``
gewinnen, die sich für \(\varrho=1\) bei \srcspaced{Lagrange}, für \(\varrho=2\) bei
\srcspaced{Riemann} findet; und die dadurch charakterisiert ist, daß die gemischten
Differentiale \((\varrho+1)\)ter Ordnung: \(d^\varrho\delta\),
\(d^{\varrho-1}\delta^2\ldots\) eliminiert sind. Man erhält für sie:
\srcnumdisplay{(4)}{%
\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho}.\\
\vdots
\end{gathered}
}

Aus den Invarianten (4) läßt sich nun durch Verallgemeinerung eines
\srcspaced{Riemann}schen Ansatzes zu Invarianten gelangen, die nur erste
Differentiale enthalten; solche Invarianten sollen als
,,Grundfunktionen`` bezeichnet werden. Ersetzt man nämlich in
\(\varOmega_1\) \NFolio{12}{40}die Differentiale durch die Differentialquotienten, so gibt
\(\varOmega_1=0\) (identisch in \(\delta x\)) genau die \srcspaced{Lagrange}schen
Gleichungen des zu
$
f\!\left(\frac{dx}{dt}\right)
$
gehörigen Variationsproblems. Ich stelle nun die invariante Bedingung
auf, daß die Richtung \((d+\lambda\delta)\) diesen \srcspaced{Lagrange}schen
Gleichungen genügt:
\srcnumdisplay{(5)}{%
\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\text{identisch in }\bdelta x),
\end{gathered}
}
woraus durch die Substitution \(\bdelta=d+\lambda\delta\) für
\srcspaced{homogenes} \(f(dx)\) noch folgt:
\srcnumdisplay{(6)}{%
(d+\lambda\delta)f(dx+\lambda\delta x)=0,
}
mit Ausnahme des Falles der Homogenität erster Ordnung. Im letzteren
Falle soll (6) als neue Bedingung zugefügt werden, da dann das
Gleichungssystem (5) nur \((n-1)\) unabhängige Bedingungen darstellt.
Setzt man in (5), bezw. (5) und (6) die Koeffizienten der nullten,
ersten und zweiten Potenz von \(\lambda\) gleich Null, so erhält man
also drei invariante Gleichungssysteme
\(\varphi=0\), \(\psi=0\), \(\chi=0\) (identisch in \(\bdelta x\)),
vermöge deren sich \(d^2x,d\delta x,\delta^2x\) durch erste Differentiale
ausdrücken lassen. Die weiteren invarianten Gleichungssysteme:
\srcnumdisplay{(7)}{%
\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
}
genügen dann gerade, um alle höheren Differentiale durch erste
auszudrücken\srcfn{1)}{Nur die Linearform \(\sum A_i\,dx_i\) bedarf
einer besonderen Behandlung, da hier das Gleichungssystem (5) keine
zweiten Differentiale enthält.}. Die Funktionen (4), verbunden mit dem
invarianten Gleichungssystem (7), führen also zu Grundfunktionen
\([\varOmega_\varrho]\) mit nur ersten Differentialen, wobei noch
\([\varOmega_1]\) identisch verschwindet.

Ebenso läßt sich aus dem Differential \(\delta h(dx,\delta x)\) einer
Grundfunktion \(h\) vermöge (7) wieder eine Grundfunktion erhalten, die
als ,,kovariante Ableitung`` \([h^{(1)}]\) von \(h\) bezeichnet werden
soll; allgemein bezeichne \([h^{(\sigma)}]\) die kovariante Ableitung von
\([h^{(\sigma-1)}]\). Diese beiden Prozesse führen so zu einer doppelt
unendlichen Reihe von Grundfunktionen:
\srcnumdisplay{(8)}{%
\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

Es \NFolio{12}{41}zeigt sich ferner, daß die linken Seiten der Gleichungen, die die
höheren Differentiale durch erste ausdrücken, den ersten Differentialen
kogredient sind (d.~h. denselben linearen Transformationen unterliegen).
Führt man also statt der höheren Differentiale diese linken Seiten
\(p,q,r\ldots\) als Argumente der Invariante ein, so hängt diese außer
von den Ableitungen nur von zu einander kogredienten Größen ab. Die
oben angegebene Bildung der Funktionen (8) kommt einfach auf die
Einführung dieser neuen Größen hinaus; jede Invariante geht dadurch in
eine Summe von Invarianten über, und man greift daraus diejenige heraus,
die gerade \(dx,\delta x\), nicht aber \(p,q,r\ldots\) enthält.

Im folgenden wird gezeigt, daß unter der Homogenitäts-Voraussetzung
---
$f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$
---
die \srcspaced{Grundfunktionen} (8) \srcspaced{das gesuchte vollständige System erschöpfen}.

\begin{center}
\textbf{II. Normalkoordinaten, Äquivalenz und Reduktionssatz.}
\end{center}

Zu den Normalkoordinaten gelange ich durch Integration des zu
\(f\!\left(\frac{dx}{dt}\right)\) gehörigen Variationsproblems:
\srcnumdisplay{(9)}{%
\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\text{identisch in }\delta x),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{als Folge oder Zusatzbedingung}).
\end{gathered}
}
Wegen der vorausgesetzten Homogenität von \(f(dx)\) geht dieses
Gleichungssystem in sich über bei der Parameter-Substitution
\(t=\varkappa\cdot\tau\); drückt man also vermöge (9)
\(\frac{d^\varrho x_i}{dt^\varrho}\) als Funktion
\(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\) der ersten
Ableitungen aus, so wird \(\varphi_\varrho^{(i)}\) homogen \(\varrho\)ter
Ordnung:
\srcnumdisplay{(10)}{%
\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
}
Gibt man nun bei der Integration von (9) für \(t=t_0\) die Anfangswerte
$
x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
$
vor, und setzt man:
\srcnumdisplay{(11)}{%
u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
}
--- wo der Parameter \((t-t_0)\) vermöge
\(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\) der ,,Länge \NFolio{12}{42}der
Extremale`` proportional wird --- so gibt die Entwicklung nach Potenzen
von \((t-t_0)\) vermöge (10):
\srcnumdisplay{(12)}{%
x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
}
Diese Entwicklung läßt sich auffassen als Variabelntransformation
\(x_i=x_i(u)\), wobei die Größen \(u\) gerade die \srcspaced{Riemann}schen
Normalkoordinaten sind. Diese Koordinaten transformieren also nach
(11) und (12) die durch \((x_0)\) gehenden Extremalen in Gerade. Einer
beliebigen Variabelntransformation \(x=x(y)\) entspricht ferner nach
(11) eine \srcspaced{lineare} Transformation \(u=u(v)\) der zugehörigen
Normalkoordinaten, wobei die Koeffizienten nur von dem willkürlichen
Wertsystem \((x)_0\) abhängen, die Differentiale \(du,\delta u\) also
derselben Transformation wie die \(u\) selbst unterliegen.

Vermöge (12) gehe \(f(x,dx)\) über in \(F(u,du)\); oder nach Potenzen
der \(u\) entwickelt:
\srcnumdisplay{(13)}{%
F(u,du)=F_0(u,du)+F_1(u,du)+\cdots F_\varrho(u,du)+\cdots
}
wo also \(F_\varrho(u,du)\) eine homogene Form \(\varrho\)ter Dimension in
\(u\) bezeichnet. Wegen der Linearität der Transformation \(u=u(v)\)
gehen vermöge \(F(u,du)=G(v,dv)\) auch die einzelnen homogenen
Bestandteile in die entsprechenden über:
\srcnumdisplay{(14)}{%
F_\varrho(u,du)=G_\varrho(v,dv).
}
Nimmt man somit für \((x)_0\) irgend ein festes, konstantes
Wertsystem, so zeigt (13) und (14), daß die Äquivalenz von \(f(dx)\)
mit \(g(dy)\) gleichbedeutend ist mit der Äquivalenz der zugehörigen
Funktionensysteme \(F_\varrho(u,du)\) gegenüber \srcspaced{linearer} Transformation.
Die \(F_\varrho(u,du)\) oder die entsprechenden \(F_\varrho(\delta u,du)\)
stellen ferner Invarianten von \(f(dx)\) dar, genommen an der Stelle
\(x=(x)_0\), und zwar bilden sie ein vollständiges System von
Grundfunktionen für diese Stelle \(x=(x)_0\). Man hat nämlich:
\[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\]
und diese letztere Ableitung läßt sich vermöge (12) gerade so durch
Ableitungen von \(f(dx)\), genommen für \(x=(x)_0\), ausdrücken; wie
die entsprechend gebildete von \(G(dv)\) durch Ableitungen von \(g(dy)\)
ausdrückbar ist. Wegen
\[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\]
\NFolio{12}{43}wird ferner jede Invariante von \(f(dx)=F(du)\), genommen an der Stelle
\(x=(x)_0\) eine projektive Invariante der \(F(\delta u,du)\),
sobald man nur die höheren Differentiale durch die zu den \(dx,\delta x\)
kogredienten \(p,q,r\ldots\) ersetzt hat. Nun läßt sich aber \((x)_0\)
als Parameter auffassen; jeder Invariante an der Stelle \(x=(x)_0\)
entspricht eine Invariante von \(f(dx)\), wenn man nur \((x)_0\) wieder
durch \(x\) ersetzt. Werden also die \(F_\varrho(\delta u,du)\) Invarianten
\(\varPsi_\varrho(\delta x,dx)\), genommen für \(x=(x)_0\) --- für \(x=(x)_0\)
gehen \(du,\delta u\) über in \(dx,\delta x\) ---, so bilden die
\(\varPsi_\varrho\) selbst die Grundfunktionen eines vollständigen Systems.
Es handelt sich noch darum, dieses System von Grundfunktionen durch
explizite Invarianten von \(f(dx)\), und zwar durch die Funktionen (8),
auszudrücken. Daß dies möglich, zeigt deren Erzeugung durch
Differentiationsprozesse. Für die Glieder höchster Ordnung gehen
nämlich diese Prozesse in einfache Polarprozesse über, und eine der
\srcspaced{Clebsch-Gordan}schen Reihenentwicklung analoge Umformung, verbunden mit
Induktionsschluß wegen der vernachlässigten Glieder, beweist die
Behauptung. Handelt es sich um Invarianten eines simultanen Systems, so
sind den Grundfunktionen (8) noch die kovarianten Ableitungen der
übrigen Differentialausdrücke zuzufügen, wie die Einführung der zu
\(f(dx)\) gehörigen Normalkoordinaten in diese Ausdrücke zeigt.

Die Äquivalenz von \(f(dx)\) mit \(g(dy)\), die auf (14) zurückgeführt
war, wird somit auch gleichbedeutend mit der Äquivalenz der \(\varPsi_\varrho\)
oder auch der Funktionen (8) gegenüber linearer Transformation der
Differentiale, ohne daß dabei besondere Integrabilitätsbedingungen
erforderlich wären, wie aus der Möglichkeit der Zurückführung auf (14)
folgt. Damit ist aber der \srcspaced{Reduktionssatz in allen Teilen bewiesen}.
Insbesondere wird noch das identische Verschwinden der Funktionenreihe
\([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) notwendig und
hinreichend dafür, daß sich \(f(dx)\) in einen Ausdruck mit konstanten
Koeffizienten transformieren läßt.

Legt man schließlich statt der Gruppe aller analytischer Transformationen
eine Untergruppe zugrunde, so geht auch die Gruppe der zugehörigen
linearen Transformationen der \(u\) in eine Untergruppe der projektiven
Gruppe über; die Invarianten von \(f(dx)\) werden wieder Invarianten der
Funktionen (8) gegenüber linearer Transformation, aber jetzt gegenüber
dieser Untergruppe. So läßt sich durch Homogenisieren der Fall
\srcspaced{nichthomogener Funktionen} \(f(dx)\) auf die affine Gruppe zurückführen;
das vollständige \NFolio{12}{44}System läßt sich hier aus den für eine Variable mehr
gebildeten Funktionen (8) ableiten.

Aus dem Reduktionssatz ergibt sich der Spezialfall der quadratischen
Formen, allgemeiner der Formen \(p\)ter Dimension, dadurch, daß hier das
Funktionensystem mit \([\varOmega_2]\), allgemeiner mit \([\varOmega_p]\) und
seinen kovarianten Ableitungen abbricht, indem alle späteren
Grundfunktionen projektive Invarianten dieser werden. Daraus erklärt
sich die ausgezeichnete Stellung der \srcspaced{Riemann}schen Krümmungsform
\([\varOmega_2]\) bei den quadratischen Formen. Die Frage nach der
Äquivalenz von quadratischen Formen, bezw. Formen \(p\)ter Dimension,
kommt eben auf die Äquivalenz von \([\varOmega_2]\), bezw.
\([\varOmega_2]\ldots[\varOmega_p]\) und deren kovarianten Ableitungen
gegenüber linearer Transformation zurück; und das identische Verschwinden
von \([\varOmega_2]\), bezw. \([\varOmega_2]\ldots[\varOmega_p]\) ist notwendig
und hinreichend zur Transformation in Formen mit konstanten Koeffizienten,
womit für quadratische Formen eines der bekanntesten Resultate
ausgesprochen ist.

Eine ausführlichere Darstellung soll demnächst in den Math. Annalen
erscheinen.

\PaperStart{13}{1918}{Invariante Variationsprobleme}\NFolio{13}{235}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 13. Invariante Variationsprobleme.}\par
\vspace{0.6em}
(F. Klein zum fünfzigjährigen Doktorjubiläum.)\par
\vspace{0.6em}
Von\par
\vspace{0.8em}
\textbf{Emmy Noether} in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, S. 235--257
\end{center}

\vspace{3em}
\begin{center}
Vorgelegt von F. \srcspaced{Klein} in der Sitzung vom 26. Juli 1918\srcfn{1)}{Die endgiltige Fassung des Manuskriptes wurde erst Ende September eingereicht.}.
\end{center}

Es handelt sich um \protect\Example{107}Variationsprobleme, die eine kontinuierliche Gruppe (im Lieschen Sinne) gestatten; die daraus sich ergebenden Folgerungen für die zugehörigen Differentialgleichungen finden ihren allgemeinsten Ausdruck in den in \S{}1 formulierten, in den folgenden Paragraphen bewiesenen Sätzen. Über diese aus Variationsproblemen entspringenden Differentialgleichungen lassen sich viel präzisere Aussagen machen als über beliebige, eine Gruppe gestattende Differentialgleichungen, die den Gegenstand der Lieschen Untersuchungen bilden. Das folgende beruht also auf einer Verbindung der Methoden der formalen \protect\Example{108}Variationsrechnung mit denen der Lieschen Gruppentheorie. Für spezielle Gruppen und Variationsprobleme ist diese Verbindung der Methoden nicht neu; ich erwähne Hamel und Herglotz für spezielle endliche, Lorentz und seine Schüler (z.\,B. Fokker), Weyl und Klein für spezielle unendliche Gruppen\srcfn{2)}{Hamel: Math. Ann. Bd. 59 und Zeitschrift f. Math. u. Phys. Bd. 50. Herglotz: Ann. d. Phys. (4) Bd. 36, bes. \S{}9, S. 511. Fokker, Verslag d. Amsterdamer Akad., 27./1. 1917. Für die weitere Litteratur vergl. die zweite Note von Klein: Göttinger Nachrichten 19. Juli 1918.\par In einer eben erschienenen Arbeit von Kneser (Math. Zeitschrift Bd. 2) handelt es sich um Aufstellung von Invarianten nach ähnlicher Methode.}. Insbesondere sind die zweite Kleinsche Note und die vorliegenden Ausführungen gegenseitig durch einander beeinflußt, \NFolio{13}{236}wofür ich auf die Schlußbemerkungen der Kleinschen Note verweisen darf.

\section*{\S{}1. Vorbemerkungen und Formulierung der Sätze.}

Alle im folgenden auftretenden Funktionen sollen als analytisch oder wenigstens als stetig und endlich oft stetig differenzierbar, und im betrachteten Bereich eindeutig angenommen werden.

Unter einer \glqq{}Transformationsgruppe\grqq{} versteht man bekanntlich ein System von Transformationen derart, daß zu jeder Transformation eine im System enthaltene Umkehrung existiert, und daß die Zusammensetzung irgend zweier Transformationen des Systems wieder dem System angehören. Die Gruppe heißt eine \srcspaced{endliche kontinuierliche} \(\G_\varrho\), wenn ihre Transformationen enthalten sind in einer allgemeinsten, die analytisch von \(\varrho\) \srcspaced{wesentlichen} Parametern \(\eps\) abhängt (d.\,h. die \(\varrho\) Parameter sollen sich nicht als \(\varrho\) Funktionen von weniger Parametern darstellen lassen). Entsprechend versteht man unter einer \srcspaced{unendlichen kontinuierlichen} \(\G_{\infty\varrho}\) eine Gruppe, deren allgemeinste Transformationen von \(\varrho\) wesentlichen willkürlichen Funktionen \(p(x)\) und ihren Ableitungen analytisch oder wenigstens stetig und endlich oft stetig differentiierbar abhängen. Als Zwischenglied zwischen beiden steht die von unendlich vielen Parametern, aber nicht von willkürlichen Funktionen abhängende Gruppe. Schließlich bezeichnet man als \srcspaced{gemischte Gruppe} eine solche, die sowohl von willkürlichen Funktionen, als von Parametern abhängt\srcfn{1)}{Lie definiert in den \glqq{}Grundlagen für die Theorie der unendlichen kontinuierlichen Transformationsgruppen\grqq{} (Ber. d. K. Sächs. Ges. der Wissensch. 1891) [zitiert \glqq{}Grundlagen\grqq{}] die unendliche \protect\Example{58}kontinuierliche Gruppe als Transformationsgruppe, deren Transformationen durch die allgemeinsten Lösungen eines Systems partieller Differentialgleichungen gegeben sind, sobald diese Lösungen nicht nur von einer endlichen Anzahl von Parametern abhängen. Dadurch erhält man also einen der oben angegebenen, von der endlichen Gruppe verschiedenen Typen; während umgekehrt der Grenzfall von unendlich vielen Parametern nicht notwendig einem Differentialgleichungssystem zu genügen braucht.}.

Es seien \(x_1,\ldots,x_n\) unabhängige Veränderliche, \(u_1(x),\ldots,u_\mu(x)\) von diesen abhängige Funktionen. Unterwirft man die \(x\) und \(u\) den Transformationen einer Gruppe, so müssen wegen der vorausgesetzten Umkehrbarkeit der Transformationen unter den transformierten Größen wieder genau \(n\) unabhängige --- \(y_1,\ldots,y_n\) --- enthalten sein; die übrigen davon abhängigen seien mit \(v_1(y),\ldots,v_\mu(y)\) bezeichnet. In den Transformationen können auch die Ableitungen der \(u\) \NFolio{13}{237}nach den \(x\), also \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\) auftreten\srcfn{1)}{Ich lasse --- soweit möglich auch bei Summationen --- die Indices weg; also etwa \(\frac{\p^2u}{\p x^2}\) für \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\) u.\,s.\,w.}. Eine Funktion heißt eine \srcspaced{Invariante} der Gruppe, wenn eine Relation besteht:
\[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\]
Insbesondere wird also ein Integral \(I\) eine Invariante der Gruppe wenn eine Relation besteht:
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\[0.5em]
&\displaystyle\quad
=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{array}
\]
\srcfntext{2)}{Ich schreibe abkürzend \(d x,d y\) für \(d x_1\ldots d x_n,d y_1\ldots d y_n\).}
integriert über ein \srcspaced{beliebiges} reelles \(x\)-Gebiet und das entsprechende \(y\)-Gebiet\srcfn{3)}{Alle in den Transformationen auftretenden Argumente \(x,u,\eps,p(x)\) sollen als reell angenommen werden, während die Koeffizienten komplex sein dürfen. Da es sich aber in den Schlußresultaten um \srcspaced{Identitäten} in den \(x,u\), Parametern und willkürlichen Funktionen handelt, gelten diese auch für komplexe Werte, sobald nur alle auftretenden Funktionen als analytisch angenommen werden. Ein großer Teil der Resultate läßt sich übrigens integralfrei begründen, sodaß hier die Beschränkung auf das Reelle auch bei der Begründung nicht notwendig ist. Dagegen scheinen die Betrachtungen am Schlusse von \S{}2 und Anfang von \S{}5 nicht integralfrei durchführbar zu sein.}.

Anderseits bilde ich für ein beliebiges, nicht notwendig invariantes Integral \(I\) die erste Variation \(\delta I\) und forme sie nach den Regeln der Variationsrechnung durch partielle Integration um. Es kommt bekanntlich, sobald man \(\delta u\) mit allen auftretenden Ableitungen am Rande als verschwindend, sonst aber beliebig annimmt:
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)&\displaystyle
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\end{array}
\]
wo \(\psi\) die \srcspaced{\protect\Example{64}Lagrangeschen Ausdrücke} bedeuten; d.\,h. die linken Seiten der Lagrangeschen Gleichungen des zugehörigen Variationsproblems \(\delta I=0\). Dieser Integralrelation entspricht eine integralfreie \srcspaced{Identität} in \(\delta u\) und seinen Ableitungen, die dadurch entsteht, daß man die Randglieder mit anschreibt. Wie die partielle Integration zeigt, sind diese Randglieder Integrale über \srcspaced{Divergenzen}, d.\,h. über Ausdrücke
\[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\]
\NFolio{13}{238}wobei \(A\) linear in \(\delta u\) und seinen Ableitungen ist. Somit kommt:
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)&\displaystyle \sum\psi_i\,\delta u_i=\delta f+\Div A.
\end{array}
\]
Enthält \(f\) insbesondere nur \srcspaced{erste} Ableitungen der \(u\), so ist im Fall des einfachen Integrals die Identität (3) identisch mit der von Heun sogenannten \glqq{}Lagrangeschen Zentralgleichung\grqq{}:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\end{array}
\]
während für das \(n\)-fache Integral (3) übergeht in:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)&\displaystyle
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_1}}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_n}}\,\delta u_i\right).
\end{array}
\]
Für das einfache Integral und \(\varkappa\) Ableitungen der \(u\) ist (3) gegeben durch:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f -\\[0.25em]
&\displaystyle
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}+\\[0.25em]
&\displaystyle
+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}+\cdots\\[0.25em]
&\displaystyle
\phantom{{}+{}}\vdots\qquad\vdots\qquad\vdots\\[0.15em]
&\displaystyle
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}
\end{array}
\]
und eine entsprechende Identität gilt beim \(n\)-fachen Integral; \(A\) enthält insbesondere \(\delta u\) bis zur \((\varkappa-1)\)ten Ableitung. Daß durch (4), (5), (6) tatsächlich die Lagrangeschen Ausdrücke \(\psi_i\) definiert sind, folgt daraus, daß durch die Kombinationen der rechten Seiten alle höheren Ableitungen der \(\delta u\) eliminiert sind, während andererseits die Relation (2) erfüllt ist, zu der die partielle Integration \srcspaced{eindeutig} führt.

Es handelt sich nun im folgenden um die beiden Sätze:

I. \srcspaced{Ist das Integral \(I\) invariant gegenüber einer \(\G_\varrho\), so werden \(\varrho\) linear-unabhängige Verbindungen der Lagrangeschen Ausdrücke zu Divergenzen \textemdash{} umgekehrt folgt daraus die Invarianz von \(I\) gegenüber einer \(\G_\varrho\). Der Satz gilt auch noch im Grenzfall von unendlich vielen Parametern.}

II. \srcspaced{Ist das Integral \(I\) invariant gegenüber einer \(\G_{\infty\varrho}\), in der die willkürlichen Funktionen bis zur \(\sigma\)ten Ableitung auftreten, so bestehen \(\varrho\) identische Relationen zwischen den Lagrangeschen Ausdrücken und ihren Ableitungen bis zur \(\sigma\)ten Ordnung; auch hier gilt die Umkehrung}\srcfn{1)}{Für gewisse triviale Ausnahmefälle vergl. \S{}2, 2. Anmerkung.}.

Für \NFolio{13}{239}die gemischten Gruppen gelten die Aussagen beider Sätze; es treten also sowohl Abhängigkeiten wie davon unabhängige Divergenzrelationen auf.

Geht man von diesen Identitäten zu dem zugehörigen Variations\srcspaced{problem} über, setzt also \(\psi=0\)\srcfn{2)}{Etwas allgemeiner kann man auch \(\psi_i=T_i\) setzen, vergl. \S{}3, erste Anmerkung.}, so sagt Satz I im eindimensionalen Fall --- wo die Divergenz in ein totales Differential übergeht --- die Existenz von \(\varrho\) ersten Integralen aus, zwischen denen allerdings nichtlineare Abhängigkeiten bestehen können\srcfn{3)}{Vergl. den Schluß von \S{}3.}; im mehrdimensionalen Fall erhält man die neuerdings oft als \glqq{}Erhaltungssätze\grqq{} bezeichneten Divergenzgleichungen; Satz II sagt aus, daß \(\varrho\) der Lagrangeschen Gleichungen eine Folge der übrigen sind.

Das einfachste Beispiel zu Satz II --- ohne Umkehrung --- bildet die Weierstraßsche Parameterdarstellung; hier ist das Integral bei Homogenität erster Ordnung bekanntlich invariant, wenn man die unabhängige Variable \(x\) durch eine willkürliche Funktion von \(x\) ersetzt, die \(u\) ungeändert läßt \((y=p(x);\ v_i(y)=u_i(x))\). Es tritt also \srcspaced{eine} willkürliche Funktion, aber ohne Ableitungen auf; und dem entspricht die bekannte lineare Relation zwischen den Lagrangeschen Ausdrücken selbst:
$
\sum \psi_i\,\frac{d u_i}{d x}=0.
$
Ein weiteres Beispiel bietet die \glqq{}allgemeine Relativitätstheorie\grqq{} der Physiker; es handelt sich hier um die Gruppe \srcspaced{aller} Transformationen der \(x\): \(y_i=p_i(x)\), während die \(u\) (als \(g_{\mu\nu}\) und \(q\) bezeichnet) den dadurch für die Koeffizienten einer quadratischen und linearen Differentialform induzierten Transformationen unterworfen werden, Transformationen, die die ersten Ableitungen der willkürlichen Funktionen \(p(x)\) enthalten. Dem entsprechen die bekannten \(n\) Abhängigkeiten zwischen den Lagrangeschen Ausdrücken und ihren ersten Ableitungen\srcfn{4)}{Vergl. etwa die Kleinsche Darstellung.}.

Spezialisiert \NFolio{13}{240}man insbesondere die Gruppe dadurch, daß man keine Ableitungen der \(u(x)\) in den Transformationen zuläßt, und außerdem die transformierten unabhängigen Größen nur von den \(x\), nicht von den \(u\) abhängen läßt, so folgt (wie in \S{}5 gezeigt wird) aus der Invarianz von \(I\) die relative Invarianz von \(\sum\psi_i\delta u_i\)\srcfn{1)}{D.\,h. \(\sum \psi_i\delta u_i\) nimmt bei Transformation einen Faktor an.} und ebenso der in Satz I auftretenden Divergenzen, sobald die Parameter geeigneten Transformationen unterworfen werden. Daraus folgt noch, daß auch die oben erwähnten ersten Integrale die Gruppe gestatten. Für Satz II ergibt sich ebenso die relative Invarianz der mittelst der willkürlichen Funktionen zusammengefaßten linken Seiten der Abhängigkeiten; und als Folge davon noch eine Funktion, deren Divergenz identisch verschwindet und die Gruppe gestattet --- die in der Relativitätstheorie der Physiker den Zusammenhang zwischen Abhängigkeiten und Energiesatz vermittelt\srcfn{2)}{Vergl. die zweite Kleinsche Note.}. Satz II gibt schließlich noch in gruppentheoretischer Fassung den Beweis einer hiermit zusammenhängenden Hilbertschen Behauptung über das Versagen eigentlicher Energiesätze bei \glqq{}allgemeiner Relativität\grqq{}. Mit diesen Zusatz-Bemerkungen enthält Satz I alle in Mechanik u.\,s.\,w. bekannten Sätze über erste Integrale, während Satz II als größtmögliche gruppentheoretische Verallgemeinerung der \glqq{}allgemeinen Relativitätstheorie\grqq{} bezeichnet werden kann.

\section*{\S{}2. Divergenzrelationen und Abhängigkeiten.}

Es sei \(\G\) eine --- endliche oder unendliche --- kontinuierliche Gruppe; dann läßt sich immer erreichen, daß der identischen Transformation die Werte Null der Parameter \(\eps\), bezw. der willkürlichen Funktionen \(p(x)\) entsprechen\srcfn{3)}{Vergl. etwa Lie: \glqq{}Grundlagen\grqq{}, S. 331. Handelt es sich um willkürliche Funktionen, so sind die speziellen Werte \(a^\sigma\) der Parameter durch feste Funktionen \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\) zu ersetzen; und entsprechend die Werte \(a^\sigma+\eps\) durch \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\) u.\,s.\,w.}. Die allgemeinste Transformation wird also von der Form:
\[\begin{aligned}
y_i&=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots\\
v_i(y)&=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots
\end{aligned}\]
wo \(\varDelta x_i,\varDelta u_i\) die Glieder niedrigster Dimension in \(\eps\), bezw. \(p(x)\) und seinen Ableitungen, bedeuten; und zwar sollen sie \srcspaced{linear} \NFolio{13}{241}darin angenommen werden. Wie sich später zeigen wird, ist das keine Einschränkung der Allgemeinheit.

Sei nun das Integral \(I\) eine Invariante gegenüber \(\G\), also die Relation (1) erfüllt. Insbesondere ist dann \(I\) auch invariant gegenüber der in \(\G\) enthaltenen infinitesimalen Transformation:
\[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i;
\]
und dafür geht die Relation (1) über in:
\srcnumdisplay[3.8em]{(7)}{%
\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
}
wo das erste Integral über das dem \(x\)-Gebiet entsprechende \(x+\varDelta x\)-Gebiet zu erstrecken ist. Diese Integration läßt sich aber auch in eine Integration über das \(x\)-Gebiet verwandeln vermöge der für infinitesimale \(\varDelta x\) geltenden Umformung
\srcnumdisplay[3.8em]{(8)}{%
\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
}
Führt man somit an Stelle der infinitesimalen Transformation \(\varDelta u\) die Variation ein:
\srcnumdisplay[3.8em]{(9)}{%
\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
}
so geht (7) und (8) über in:
\srcnumdisplay[3.8em]{(10)}{%
0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
}
\par Die rechte Seite ist die bekannte Formel für gleichzeitige Variation der abhängigen und unabhängigen Variabeln. Da die Beziehung (10) bei Integration über jedes \srcspaced{beliebige} Gebiet erfüllt ist, so muß der Integrand identisch verschwinden; die Lieschen Differentialgleichungen für die Invarianz von \(I\) gehen also über in die Relation:
\srcnumdisplay[3.8em]{(11)}{%
\bd f+\Div(f\cdot\varDelta x)=0.
}
Drückt man hierin nach (3) \(\bd f\) durch die Lagrangeschen Ausdrücke aus, so kommt:
\srcnumdisplay[3.8em]{(12)}{%
\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
}
und diese Relation stellt also für jedes \srcspaced{invariante} Integral \(I\) \NFolio{13}{242}eine Identität in allen auftretenden Argumenten dar; es ist die gesuchte Form der Lieschen Differentialgleichungen für \(I\)\srcfn{1)}{(12) geht über in \(0=0\) für den trivialen Fall --- der nur auftreten kann, wenn \(\varDelta x,\varDelta u\) auch von Ableitungen der \(u\) abhängen --- wenn \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\); diese infinitesimalen Transformationen sind also stets von den Gruppen abzuspalten; und nur die Anzahl der übrigen Parameter oder willkürlichen Funktionen bei den Formulierungen der Sätze zu zählen. Ob die übrigen infinitesimalen Transformationen noch stets eine Gruppe bilden, muß dahingestellt bleiben.}.

Sei nun vorerst \(\G\) als \srcspaced{endliche kontinuierliche Gruppe} \(\G_\varrho\) \srcspaced{angenommen}; da nach Annahme \(\varDelta u\) und \(\varDelta x\) linear in den Parametern \(\eps_1,\ldots,\eps_\varrho\), so gilt nach (9) das gleiche für \(\bd u\) und seine Ableitungen; somit sind \(A\) und \(B\) linear in den \(\eps\). Setze ich daher
\[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\]
wo also \(\bd u^{(1)},\ldots\) Funktionen von \(x,u,\frac{\p u}{\p x},\cdots\), so folgen aus (12) die gesuchten \protect\Example{13}Divergenzrelationen:
\srcnumdisplay[3.8em]{(13)}{%
\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
}
\srcspaced{Es werden also} \(\varrho\) \srcspaced{linear-unabhängige Verbindungen der Lagrangeschen Ausdrücke zu Divergenzen}; die lineare Unabhängigkeit folgt daraus, daß nach (9) aus \(\bd u=0,\ \varDelta x=0\) auch \(\varDelta u=0,\ \varDelta x=0\) folgen würde, also eine Abhängigkeit zwischen den infinitesimalen Transformationen. Eine solche ist aber nach Voraussetzung für keinen Parameterwert erfüllt; da sonst die aus den infinitesimalen Transformationen durch Integration wieder entstehende \(\G_\varrho\) von weniger als \(\varrho\) wesentlichen Parametern abhinge. Die weitere Möglichkeit \(\bd u=0,\ \Div(f\varDelta x)=0\) war aber ausgeschlossen. Diese Schlüsse gelten auch noch im Grenzfall von unendlich vielen Parametern.

Sei nun \(\G\) \srcspaced{eine unendliche kontinuierliche Gruppe} \(\G_{\infty\varrho}\); dann werden wieder \(\bd u\) und seine Ableitungen, also auch \(B\), linear in den willkürlichen Funktionen \(p(x)\) und ihren Ableitungen\srcfn{2)}{Daß es keine Einschränkung bedeutet, die \(p\) von den \(u,\frac{\p u}{\p x},\cdots\) frei anzunehmen, zeigt die Umkehrung.}; sei durch Einsetzen der Werte von \(\bd u\), noch unabhängig von (12):
\[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\]
Nun \NFolio{13}{243}lassen sich, analog der Formel der partiellen Integration nach der Identität:
\[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ Divergenzen}
\]
die Ableitungen von \(p\) ersetzen durch \(p\) selbst und durch Divergenzen, die linear in \(p\) und seinen Ableitungen werden; somit kommt:
\srcnumdisplay[3.8em]{(14)}{%
\begin{aligned}
\sum\psi_i\bd u_i
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}+\Div\varGamma
\end{aligned}
}
und in Verbindung mit (12):
\srcnumdisplay[3.8em]{(15)}{%
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
}
Ich bilde nun das \(n\)-fache Integral über (15), erstreckt über irgend ein Gebiet; und wähle die \(p(x)\) so, daß sie mit allen in \((B-\varGamma)\) auftretenden Ableitungen am Rande verschwinden. Da das Integral über eine Divergenz sich auf ein Randintegral reduziert, verschwindet also auch das Integral über die linke Seite von (15) für willkürliche, nur am Rande mit genügend vielen Ableitungen verschwindende \(p(x)\); und daraus folgt nach bekannten Schlüssen das Verschwinden des Integranden für jedes \(p(x)\), also die \(\varrho\) Relationen:
\srcnumdisplay[3.8em]{(16)}{%
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho)
}
\srcspaced{Das sind die gesuchten Abhängigkeiten zwischen den Lagrangeschen Ausdrücken und ihren Ableitungen bei Invarianz von \(I\) gegenüber} \(\G_{\infty\varrho}\); die lineare Unabhängigkeit zeigt sich wie oben, da die Umkehrung auf (12) zurückführt; und da man wieder von den infinitesimalen Transformationen auf die endlichen zurückschließen kann, wie in \S{}4 näher ausgeführt wird. Danach treten also bei einer \(\G_{\infty\varrho}\) schon in den infinitesimalen Transformationen immer \(\varrho\) willkürliche Transformationen auf. Aus (15) und (16) folgt noch \(\Div(B-\varGamma)=0\).

Setzt man entsprechend einer \glqq{}gemischten Gruppe\grqq{} \(\varDelta x\) und \(\varDelta u\) linear in den \(\eps\) und den \(p(x)\) an, so sieht man, indem man einmal die \(p(x)\), einmal die \(\eps\) Null setzt, daß sowohl Divergenzrelationen (13), wie Abhängigkeiten (16) bestehen.

\section*{\S{}3. Umkehrung im Fall der endlichen Gruppe.}

Um die Umkehrung zu zeigen, \NFolio{13}{244}sind zuerst im wesentlichen die vorhergehenden Überlegungen in umgekehrter Reihenfolge zu durchlaufen. Aus dem Bestehen von (13) folgt durch Multiplikation mit den \(\eps\) und Addition das Bestehen von (12); und vermöge der Identität (3) daraus eine Beziehung:
$
\bd f+\Div(A-B)=0.
$
Setzt man also: \(\varDelta x=\frac{1}{f}\cdot(A-B)\), so ist man dadurch zu (11) gelangt; daraus folgt durch Integration schließlich (7): \(\varDelta I=0\), also die Invarianz von \(I\) gegenüber der durch \(\varDelta x,\varDelta u\) bestimmten infinitesimalen Transformation, wobei die \(\varDelta u\) sich vermöge (9) aus \(\varDelta x\) und \(\bd u\) bestimmen, und \(\varDelta x\) und \(\varDelta u\) \srcspaced{linear} in den Parametern werden. \(\varDelta I=0\) zieht aber in bekannter Weise die Invarianz von \(I\) gegenüber den endlichen Transformationen nach sich, die durch Integration des simultanen Systems entstehen:
\srcnumdisplay[3.8em]{(17)}{%
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{für }t=0\right).
}
Diese endlichen Transformationen enthalten \(\varrho\) Parameter \(a_1\ldots a_\varrho\) nämlich die Verbindungen \(t\eps_1,\ldots,t\eps_\varrho\). Aus der Annahme, daß es \(\varrho\) und nur \(\varrho\) linear unabhängige Divergenzrelationen (13) geben soll, folgt ferner, daß die endlichen Transformationen, sobald sie die Ableitungen \(\frac{\p u}{\p x}\) nicht enthalten, stets eine Gruppe bilden. Im entgegengesetzten Fall wäre nämlich mindestens eine durch den Lieschen Klammerprozeß entstehende \protect\Example{46}infinitesimale Transformation keine lineare Verbindung der \(\varrho\) übrigen; und da \(I\) auch diese Transformation gestattet, würde es mehr als \(\varrho\) linear-unabhängige Divergenzrelationen geben; oder diese infinitesimale Transformation wäre von der speziellen Form, daß \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\), dann aber wäre \(\varDelta x\) oder \(\varDelta u\) gegen Voraussetzung von Ableitungen abhängig. Ob dieser Fall eintreten kann, wenn Ableitungen in \(\varDelta x\) oder \(\varDelta u\) auftreten, muß dahingestellt bleiben; es sind dann dem oben bestimmten \(\varDelta x\) noch alle Funktionen \(\varDelta x\) hinzuzufügen, für welche \(\Div(f\cdot\varDelta x)=0\), um wieder Gruppeneigenschaft zu erhalten; die dadurch hinzutretenden Parameter sollen aber nach Verabredung nicht mitgezählt werden. \srcspaced{Damit ist die Umkehrung bewiesen}.

Aus dieser Umkehrung folgt noch, daß tatsächlich \(\varDelta x\) und \(\varDelta u\) \srcspaced{linear} in den Parametern angenommen werden dürfen. Wären nämlich \(\varDelta u\) und \(\varDelta x\) Formen höheren Grades in \(\eps\), so würden wegen der Linearunabhängigkeit der Potenzprodukte der \(\eps\) ganz entsprechende \NFolio{13}{245}Relationen (13), nur in größerer Anzahl folgen, aus denen nach der Umkehrung Invarianz von \(I\) folgt gegenüber einer Gruppe, deren infinitesimale Transformationen die Parameter \srcspaced{linear} enthalten. Soll diese Gruppe genau \(\varrho\) Parameter enthalten, so müssen zwischen den ursprünglich durch die Glieder höheren Grades in \(\eps\) erhaltenen Divergenzrelationen lineare Abhängigkeiten bestehen.

Es sei noch bemerkt, daß in dem Fall, wo \(\varDelta x\) und \(\varDelta u\) auch Ableitungen der \(u\) enthalten, die endlichen Transformationen von unendlich vielen Ableitungen der \(u\) abhängen können; denn die Integration von (17) führt in diesem Fall bei der Bestimmung von
$
\frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2}
$
auf
$
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
$
so daß die Anzahl der Ableitungen von \(u\) im allgemeinen bei jedem Schritt wächst. Ein Beispiel bietet etwa:
\[
f=\frac12 u'^2;\qquad
\psi=-u'';\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps;
\]
\[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\]
Da die Lagrangeschen Ausdrücke einer Divergenz identisch verschwinden, zeigt die Umkehrung schließlich noch das folgende: Gestattet \(I\) eine \(\G_\varrho\), so gestattet jedes Integral, das sich von \(I\) nur um ein Randintegral, d.\,h. ein Integral über eine Divergenz unterscheidet, ebenfalls eine \(\G_\varrho\) mit denselben \(\bd u\), deren infinitesimalen Transformationen im allgemeinen Ableitungen der \(u\) enthalten werden. So gestattet etwa entsprechend dem obigen Beispiel:
$
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
$
die infinitesimale Transformation \(\varDelta u=x\eps,\ \varDelta x=0\); während in den \(f\) entsprechenden infinitesimalen Transformationen Ableitungen der \(u\) auftreten.

Geht man zum Variations\srcspaced{problem} über; d.\,h. setzt man \(\psi_i=0\)\srcfn{1)}{\(\psi_i=0\) oder etwas allgemeiner \(\psi_i=T_i\), wo \(T_i\) neu hinzutretende Funktionen sind, werden in der Physik als \glqq{}Feldgleichungen\grqq{} bezeichnet. Im Fall \(\psi_i=T_i\) gehen die Identitäten (13) in Gleichungen: \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\) über, die in der Physik auch noch als Erhaltungssätze bezeichnet werden.}, so geht (13) über in die Gleichungen:
$
\Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0,
$
die vielfach als \glqq{}Erhaltungssätze\grqq{} bezeichnet werden. Im eindimensionalen Fall folgt daraus:
$
B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const};
$
und hierbei enthalten die \(B\) höchstens \((2\varkappa-1)\)te Ableitungen der \(u\) (nach (6)), sobald \(\varDelta u\) und \(\varDelta x\) keine höheren Ableitungen als die in \(f\) auftretenden \(\varkappa\)-ten enthalten. Da in \(\psi\) im allgemeinen \(2\varkappa\)-te \NFolio{13}{246}Ableitungen auftreten\srcfn{1)}{Sobald \(f\) nichtlinear in den \(\varkappa\)-ten Ableitungen ist.}, hat man also die \srcspaced{Existenz von} \(\varrho\) \srcspaced{ersten Integralen}. Daß unter diesen nicht-lineare Abhängigkeiten bestehen können, zeigt wieder das obige \(f\). Den linear-unabhängigen \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) entsprechen die linear-unabhängigen Relationen:
$
u''=\frac{d}{d x}u';\
u''\cdot u'=\frac12\frac{d}{d x}(u')^2;
$
während zwischen den ersten Integralen \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\) eine nichtlineare Abhängigkeit besteht. Dabei handelt es sich um den elementaren Fall, daß \(\varDelta u,\varDelta x\) keine Ableitungen der \(u\) enthalten\srcfn{2)}{Sonst hat man noch \(u'^\lambda=\mathrm{const.}\) für jedes \(\lambda\), entsprechend:
\[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\]}.

\section*{\S{}4. Umkehrung im Fall der unendlichen Gruppe.}

Vorerst sei gezeigt, daß die Annahme der Linearität von \(\varDelta x\) und \(\varDelta u\) keine Einschränkung vorstellt, was sich hier schon ohne Umkehrung aus der Tatsache ergibt, daß \(\G_{\infty\varrho}\) von \(\varrho\) \srcspaced{und nur} \(\varrho\) willkürlichen Funktionen formal abhängt. Es zeigt sich nämlich, daß im nichtlinearen Fall bei Zusammensetzung der Transformationen, wobei die Glieder niedrigster Ordnung sich addieren, die Anzahl der willkürlichen Funktionen zunehmen würde. In der Tat, sei etwa
\[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)
=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}\\
&\qquad+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots\qquad\left(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\right);
\end{aligned}
\]
und entsprechend \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\), so kommt durch Zusammensetzung mit \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\) für die Glieder niedrigster Ordnung:
\[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\]
Ist hier irgend ein von \(a\) und \(b\) verschiedener Koeffizient von Null verschieden, kommt also ein Term:
$
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
$
wirklich für \(\sigma>1\) vor, so läßt sich dieser nicht als Differentialquotient einer \srcspaced{einzigen} Funktion oder Potenzprodukt eines solchen schreiben; \NFolio{13}{247}die Zahl der willkürlichen Funktionen hat also gegen die Voraussetzung zugenommen. Verschwinden alle von \(a\) und \(b\) verschiedenen Koeffizienten, so wird je nach den Werten der Exponenten \(\nu_1\ldots\nu_\varrho\) der zweite Term der Differentialquotient des ersten (wie z.\,B. immer für eine \(\G_{\infty1}\)), so daß also tatsächlich Linearität eintritt; oder aber die Anzahl der willkürlichen Funktionen nimmt auch hier zu. --- Die infinitesimalen Transformationen genügen also wegen der \srcspaced{Linearität} der \(p(x)\) einem System linearer partieller Differentialgleichungen; und da die Gruppeneigenschaft erfüllt ist, bilden sie eine \glqq{}unendliche Gruppe infinitesimaler Transformationen\grqq{} nach der Definition von Lie (Grundlagen, \S{}10).

Die \srcspaced{Umkehrung} ergibt sich nun ähnlich wie im Fall der endlichen Gruppe. Das Bestehen der Abhängigkeiten (16) führt durch Multiplikation mit \(p^{(\lambda)}(x)\) und Addition vermöge der identischen Umformung (14) auf
$
\sum\psi_i\bd u_i=\Div\varGamma;
$
und daraus folgt wie in \S{}3 die Bestimmung von \(\varDelta x\) und \(\varDelta u\) und die Invarianz von \(I\) gegenüber diesen infinitesimalen Transformationen, die tatsächlich linear von \(\varrho\) willkürlichen Funktionen und ihren Ableitungen bis zur \(\sigma\)-ten Ordnung abhängen. Daß diese infinitesimalen Transformationen, wenn sie keine Ableitungen \(\frac{\p u}{\p x},\cdots\) enthalten, sicher eine Gruppe bilden, folgt wie in \S{}3 daraus, daß sonst durch Zusammensetzung \srcspaced{mehr} willkürliche Funktionen auftreten würden, während es nach Annahme nur \(\varrho\) Abhängigkeiten (16) geben soll; sie bilden also eine \glqq{}unendliche Gruppe von infinitesimalen Transformationen\grqq{}. Eine solche besteht aber (Grundlagen, Theorem VII, S. 391) aus den allgemeinsten infinitesimalen Transformationen einer gewissen dadurch definierten im Lieschen Sinne \glqq{}unendlichen Gruppe \(\G\) von endlichen Transformationen\grqq{}. Jede endliche Transformation wird dabei aus infinitesimalen erzeugt (Grundlagen, \S{} 7)\srcfn{1)}{Daraus folgt insbesondere, daß die aus den infinitesimalen Transformationen \(\varDelta x,\varDelta u\) einer \(\G_{\infty\varrho}\) erzeugte Gruppe \(\G\) wieder auf \(\G_{\infty\varrho}\) zurückführt. Denn \(\G_{\infty\varrho}\) enthält keine von \(\varDelta x,\varDelta u\) verschiedenen, von willkürlichen Funktionen abhängenden infinitesimalen Transformationen, und kann auch keine davon unabhängigen, von Parametern abhängenden enthalten, da es sonst eine gemischte Gruppe wäre. Durch die infinitesimalen Transformationen sind aber nach dem obigen die endlichen bestimmt.}, entsteht also durch Integration des simultanen Systems:
\[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{für }t=0\right),
\]
wobei es aber nötig sein kann, die willkürlichen \(p(x)\) \NFolio{13}{248}noch von \(t\) abhängig anzunehmen. \(\G\) \srcspaced{hängt also tatsächlich von} \(\varrho\) \srcspaced{willkürlichen Funktionen ab}; genügt es insbesondere, \(p(x)\) von \(t\) frei anzunehmen, so wird diese Abhängigkeit analytisch in den willkürlichen Funktionen \(q(x)=t\cdot p(x)\)\srcfn{1)}{Die Frage, ob etwa immer dieser letztere Fall eintritt, ist in anderer Formulierung von Lie aufgeworfen worden (Grundlagen, \S{} 7 und \S{} 13 Schluß).}. Treten Ableitungen \(\frac{\p u}{\p x},\cdots\) auf, so kann es nötig sein, noch infinitesimale Transformation \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) zuzufügen, ehe man dieselben Schlüsse macht.

Es sei im Anschluß an ein Liesches Beispiel (Grundlagen, \S{} 7) noch ein ziemlich allgemeiner Fall angegeben, wo man bis zu expliziten Formeln vordringen kann, die zugleich zeigen, daß die Ableitungen der willkürlichen Funktionen bis zur \(\sigma\)-ten Ordnung auftreten; wo die Umkehrung also vollständig ist. Es sind das solche Gruppen infinitesimaler Transformationen, denen die Gruppe \srcspaced{aller} Transformationen der \(x\) und dadurch \glqq{}induzierter\grqq{} Transformationen der \(u\) entspricht; d.\,h. solche Transformationen der \(u\), bei denen \(\varDelta u\) und folglich \(u\) nur von den in \(\varDelta x\) auftretenden willkürlichen Funktionen abhängen; wobei noch angenommen sei, daß die Ableitungen \(\frac{\p u}{\p x},\cdots\) in \(\varDelta u\) nicht auftreten. Man hat also:
\[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\]
Da die infinitesimale Transformation \(\varDelta x=p(x)\) jede Transformation \(x=y+g(y)\) mit willkürlichem \(g(y)\) erzeugt, läßt sich insbesondere \(p(x)\) so von \(t\) abhängig bestimmen, daß die eingliedrige Gruppe erzeugt wird:
\srcnumdisplay[3.8em]{(18)}{%
x_i=y_i+t\cdot g_i(y),
}
die für \(t=0\) in die Identität, für \(t=1\) in die gesuchte \(x=y+g(y)\) übergeht. Durch Differentiation von (18) folgt nämlich:
\srcnumdisplay[3.8em]{(19)}{%
\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
}
wo sich \(p(x,t)\) aus \(g(y)\) durch Umkehrung von (18) bestimmt; und umgekehrt entsteht (18) aus (19) vermöge der Nebenbedingung \(x_i=y_i\) für \(t=0\), durch die das Integral eindeutig festgelegt ist. Vermöge (18) lassen sich in \(\varDelta u\) die \(x\) durch die \glqq{}Integrationskonstanten\grqq{} \(y\) und durch \(t\) ersetzen; dabei treten die \(g(y)\) genau bis zur \(\sigma\)-ten Ableitung auf, indem man in
$
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
$
die \(\frac{\p y}{\p x}\) durch \(\frac{\p x}{\p y}\) \NFolio{13}{249}ausdrückt, allgemein \(\frac{\p^\sigma p}{\p x^\sigma}\) durch seinen Wert in
$
\frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma}
$
ersetzt. Zur Bestimmung der \(u\) ergibt sich also das Gleichungssystem:
\[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right)
\qquad (u_i=v_i\ \text{für }t=0)
\]
in dem nur \(t\) und \(u\) Variable sind, die \(g(y),\ldots\) aber dem Koeffizientenbereich angehören, sodaß die Integration ergibt:
\[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\]
also Transformationen, die \srcspaced{genau von} \(\sigma\) \srcspaced{Ableitungen der willkürlichen Funktionen abhängen}. Die Identität ist darin nach (18) für \(g(y)=0\) enthalten; und die Gruppeneigenschaft folgt daraus, daß das angegebene Verfahren \srcspaced{jede} Transformation \(x=y+g(y)\) liefert, wodurch die induzierte der \(u\) eindeutig festgelegt ist, die Gruppe \(\G\) also erschöpft wird.

Aus der Umkehrung folgt noch nebenbei, daß es keine Einschränkung bedeutet, die willkürlichen Funktionen nur von den \(x\), nicht von den \(u,\frac{\p u}{\p x},\cdots\) abhängig anzunehmen. In letzterem Falle würden nämlich in der identischen Umformung (14), also auch in (15), außer den \(p^{(\lambda)}\) noch \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\) auftreten. Nimmt man nun sukzessive die \(p^{(\lambda)}\) als nullten, ersten, \(\ldots\) Grades in \(u,\frac{\p u}{\p x},\cdots\) an, mit willkürlichen Funktionen von \(x\) als Koeffizienten, so kommen wieder Abhängigkeiten (16), nur in größerer Anzahl; die aber nach der obigen Umkehrung durch Zusammenfassung mit nur von \(x\) abhängigen willkürlichen Funktionen auf den früheren Fall zurückführen. Ebenso zeigt man, daß gleichzeitigem Auftreten von Abhängigkeiten und davon unabhängigen Divergenzrelationen gemischte Gruppen entsprechen\srcfn{1)}{Wie in \S{}3 folgt auch hier aus der Umkehrung, daß neben \(I\) auch jedes um ein Integral über eine Divergenz verschiedene Integral \(I^*\) ebenfalls eine unendliche Gruppe gestattet, mit denselben \(\bd u\), wobei aber \(\varDelta x\) und \(\varDelta u\) im allgemeinen Ableitungen der \(u\) enthalten werden. Ein solches Integral \(I^*\) hat Einstein in die allgemeine Relativitätstheorie eingeführt, um eine einfachere Fassung der Energiesätze zu erhalten; ich gebe die infinitesimalen Transformationen an, die dieses \(I^*\) gestattet, indem ich mich in der Bezeichnung genau an die zweite Kleinsche Note halte. Das Integral \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) gestattet die Gruppe \srcspaced{aller} Transformationen der \(w\) und die dadurch induzierte für die \(g_{\mu\nu}\); dem entsprechen die Abhängigkeiten ((30) bei Klein):
\[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}=0.
\]
Nun wird: \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\), wo \(\mathfrak{K}^*=\mathfrak{K}+\Div\), und folglich wird: \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\), wo \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) jeweils die Lagrangeschen Ausdrücke bedeuten. Die angegebenen Abhängigkeiten sind also auch solche für \(\mathfrak{K}_{\mu\nu}^*\); und nach Multiplikation mit \(p^\tau\) und Addition ergibt sich durch die Umformungen der Produktdifferentiation rückwärts:
\[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0;
\]
\[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\]
Durch Vergleichen mit der Lieschen Differentialgleichung:
\(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) folgt daraus:
\[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right);
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma
\]
als infinitesimale Transformationen, die \(I^*\) gestattet. Diese infinitesimalen Transformationen hängen also von den ersten und zweiten Ableitungen der \(g^{\mu\nu}\) ab, und enthalten die willkürlichen \(p\) bis zur ersten Ableitung.}.

\section*{\S{} 5. Invarianz der einzelnen Bestandteile der Relationen.}

Spezialisiert man die Gruppe \(\G\) auf den einfachsten, gewöhnlich \NFolio{13}{250}betrachteten Fall dadurch, daß man in den Transformationen keine Ableitungen der \(u\) zuläßt, und daß die transformierten unabhängigen Variabeln nur von den \(x\), nicht von den \(u\) abhängen, so kann man auf Invarianz der einzelnen Bestandteile in den Formeln schließen. Vorerst ergibt sich nach bekannten Schlüssen die Invarianz von
$
\int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x;
$
also die relative Invarianz von \(\sum\psi_i\delta u_i\)\srcfn{1)}{D.\,h. \(\sum\psi_i\delta u_i\) nimmt bei Transformationen einen Faktor an, was in der algebraischen Invariantentheorie immer als relative Invarianz bezeichnet wurde.}, unter \(\delta\) irgend eine Variation verstanden. Man hat nämlich einerseits:
\[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y,
\]
anderseits für am Rande verschwindendes \(\delta u,\delta\frac{\p u}{\p x},\cdots\), dem wegen der linearen, homogenen Transformation der \(\delta u,\delta\frac{\p u}{\p x},\cdots\) auch am Rande verschwindendes \(\delta v,\delta\frac{\p v}{\p y},\cdots\) entspricht:
\[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x;
\]
\[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y,
\]
folglich für am Rande verschwindendes \(\delta u,\delta\frac{\p u}{\p x},\cdots\):
\[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\]
\[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\]
Drückt man im dritten Integral \(y,v,\delta v\) durch \(x,u,\delta u\) aus, und \NFolio{13}{251}setzt es dem ersten gleich, so hat man also eine Relation
\[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\]
für am Rande verschwindendes, sonst willkürliches \(\delta u\), und hieraus folgt bekanntlich das Verschwinden des Integranden für beliebiges \(\delta u\); \srcspaced{es gilt also identisch in} \(\delta u\) \srcspaced{die Relation}:
\[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\]
\srcspaced{die die relative Invarianz von} \(\sum\psi_i\delta u_i\) \srcspaced{und folglich die Invarianz von}
$
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x
$
\srcspaced{aussagt}\srcfn{1)}{Diese Schlüsse versagen, wenn \(y\) auch von den \(u\) abhängt, da dann \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\) auch Glieder \(\sum\frac{\p f}{\p y}\delta y\) enthält, die Divergenzumformung also nicht auf die Lagrangeschen Ausdrücke führt, ebenso wenn man Ableitungen der \(u\) zuläßt; dann werden nämlich die \(\delta v\) lineare Kombinationen von \(\delta u,\delta\frac{\p u}{\p x},\cdots\), führen also erst nach einer weiteren Divergenzumformung auf eine Identität \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\), sodaß rechts wieder nicht die Lagrangeschen Ausdrücke auftreten.\par Die Frage, ob aus der Invarianz von \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) auch schon auf das Bestehen von Divergenzrelationen geschlossen werden kann, ist nach der Umkehrung gleichbedeutend damit, ob daraus auf die Invarianz von \(I\) geschlossen werden kann gegenüber einer Gruppe, die nicht notwendig auf dieselben \(\varDelta u,\varDelta x\), wohl aber auf dieselben \(\bd u\) führt. Im Spezialfall des einfachen Integrals und nur erster Ableitungen in \(f\) kann man bei der endlichen Gruppe aus der Invarianz der Lagrangeschen Ausdrücke auf die Existenz erster Integrale schließen (vergl. z.\,B. Engel, Gött. Nachr. 1916, S. 270).}.

Um dies auf die abgeleiteten Divergenzrelationen und Abhängigkeiten anzuwenden, ist zuerst nachzuweisen, daß das aus den \(\varDelta u,\varDelta x\) abgeleitete \(\bd u\) tatsächlich den Transformationsgesetzen für die Variation \(\delta u\) genügt, sobald nur die Parameter, bezw. willkürlichen Funktionen in \(\bd v\) so bestimmt werden, wie sie der ähnlichen Gruppe der infinitesimalen Transformationen in \(y,v\) entsprechen. Bezeichnet \(\frakT_q\) die Transformation, die \(x,u\) überführt in \(y,v\); \(\frakT_p\) eine infinitesimale in \(x,u\), so ist die dazu ähnliche in \(y,v\) gegeben durch \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\), wo also die Parameter, bezw. willkürlichen Funktionen \(r\) \NFolio{13}{252}sich aus \(p\) und \(q\) bestimmen. In Formeln drückt sich das so aus:
\[
\frakT_p:\ \xi=x+\varDelta x(x,p);\qquad u^*=u+\varDelta u(x,u,p);
\]
\[
\frakT_q:\ y=A(x,q);\qquad v=B(x,u,q);
\]
\[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q);\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\]
Hieraus entsteht aber \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\), also
\[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\]
indem man vermöge der Umkehrung von \(\frakT_q\) die \(x\) als Funktionen der \(y\) betrachtet und nur die infinitesimalen Glieder berücksichtigt; also hat man die Identität:
\srcnumdisplay[3.8em]{(20)}{%
\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
}
Ersetzt man hierin \(\xi=x+\varDelta x\) durch \(\xi-\varDelta \xi\), wodurch also \(\xi\) wieder in \(x\) übergeht, also \(\varDelta x\) verschwindet; so geht nach der ersten Formel (20) auch \(\eta\) wieder in \(y=\eta-\varDelta\eta\) über; geht durch diese Substitution \(\varDelta u(p)\) über in \(\bd u(p)\), so geht also auch \(\varDelta v(r)\) über in \(\bd v(r)\), und die zweite Formel (20) gibt:
\[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\]
\[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\]
\srcspaced{so daß also tatsächlich die Transformationsformeln für Variationen erfüllt sind, sobald nur} \(\bd v\) \srcspaced{von den Parametern, bezw. willkürlichen Funktionen} \(r\) \srcspaced{abhängig angenommen wird}\srcfn{1)}{Es zeigt sich wieder, daß \(y\) von \(u\) unabhängig angenommen werden muß usw., damit die Schlüsse gelten. Als Beispiel seien etwa die von Klein angegebenen \(\delta g^{\mu\nu}\) und \(\delta q_\varrho\) genannt, die den Transformationen für Variationen genügen sobald die \(p\) einer Vektortransformation unterworfen werden.}.

Es folgt also insbesondere die relative Invarianz von \(\sum\psi_i\bd u_i\); also auch nach (12), da die Divergenzrelationen auch in \(y,v\) erfüllt sind, die relative Invarianz von \(\Div B\); und weiter nach (14) und (13) die relative Invarianz von \(\Div\varGamma\) und der mit den \(p^{(\lambda)}\) zusammengefaßten linken Seiten der Abhängigkeiten, wo immer in den transformierten Formeln die willkürlichen \(p(x)\) (bezw. die Parameter) durch die \(r\) zu ersetzen sind. Daraus ergibt sich noch die relative Invarianz von \(\Div(B-\varGamma)\), also einer Divergenz eines \NFolio{13}{253}nicht identisch verschwindenden Funktionensystems \(B-\varGamma\), dessen Divergenz identisch verschwindet.

Aus der relativen Invarianz von \(\Div B\) läßt sich im eindimensionalen Fall und bei endlicher Gruppe noch ein Schluß auf die Invarianz der ersten Integrale ziehen. Die der infinitesimalen Transformation entsprechende Parametertransformation wird nach (20) linear und homogen, und wegen der Umkehrbarkeit aller Transformationen werden auch die \(\eps\) linear und homogen in den transformierten Parametern \(\eps^*\). Diese Umkehrbarkeit bleibt sicher erhalten, wenn man \(\psi=0\) setzt, da in (20) keine Ableitungen der \(u\) auftreten. Durch Gleichsetzen der Koeffizienten der \(\eps^*\) in
\[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\]
werden somit auch die \(\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)\) lineare, homogene Funktionen der \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\), sodaß aus
$
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\ \text{oder}\ B^{(\lambda)}(x,u)=\mathrm{const.}
$
auch folgt:
$
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\ \text{oder}\ B^{(\lambda)}(y,v)=\mathrm{const.}
$
\srcspaced{Die} \(\varrho\) \srcspaced{ersten Integrale, die einer} \(\G_\varrho\) \srcspaced{entsprechen, gestatten also jeweils die Gruppe}, so daß sich auch die weitere Integration vereinfacht. Das einfachste Beispiel hierzu ist, daß \(f\) von \(x\) oder einem \(u\) frei ist, was den infinitesimalen Transformationen \(\varDelta x=\eps,\varDelta u=0\) bezw. \(\varDelta x=0,\varDelta u=\eps\) entspricht. Es wird \(\bd u=-\eps\frac{d u}{d x}\) bezw. \(\eps\), und da \(B\) sich aus \(f\) und \(\bd u\) durch Differentiation und rationale Verbindungen ableitet, ist es also auch frei von \(x\) bezw. \(u\) und gestattet die entsprechenden Gruppen\srcfn{1)}{In den Fällen, wo schon aus der Invarianz von \(\int(\sum\psi_i\delta u_i)d x\) die Existenz erster Integrale folgt, gestatten diese nicht die vollständige Gruppe \(\G_\varrho\); z.\,B. gestattet \(\int(u''\delta u)d x\) die infinitesimale Transformation: \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\); während das erste Integral \(u-u'x=\mathrm{const}\), das \(\varDelta x=0,\varDelta u=x\eps_3\) entspricht, die beiden andern infinitesimalen Transformationen nicht gestattet, da es sowohl \(u\) wie \(x\) explizit enthält. Diesem ersten Integral entsprechen eben infinitesimale Transformationen für \(f\), die Ableitungen enthalten. Man sieht also, daß die Invarianz von \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) jedenfalls weniger leistet als die Invarianz von \(I\), was zu der in einer vorangehenden Anmerkung aufgeworfenen Frage zu bemerken ist.}.

\section*{\S{} 6. Eine Hilbertsche Behauptung.}

Aus dem Vorhergehenden ergibt sich schließlich noch der Beweis einer Hilbertschen Behauptung über den Zusammenhang des Versagens eigentlicher Energiesätze mit \glqq{}allgemeiner Relativität\grqq{} (erste Kleinsche Note, Göttinger Nachr. 1917, Antwort, 1. Absatz), und zwar in verallgemeinerter gruppentheoretischer Fassung.

Es gestatte das Integral \(I\) \NFolio{13}{254}eine \(\G_{\infty\varrho}\), und \(\G_\sigma\) sei irgend eine durch Spezialisierung der willkürlichen Funktionen entstehende endliche Gruppe, also Untergruppe von \(\G_{\infty\varrho}\). Der unendlichen Gruppe \(\G_{\infty\varrho}\) entsprechen dann Abhängigkeiten (16), der endlichen \(\G_\sigma\) Divergenzrelationen (13); und umgekehrt folgt aus dem Bestehen irgend welcher Divergenzrelationen die Invarianz von \(I\) gegenüber einer endlichen Gruppe, die dann und nur dann mit \(\G_\sigma\) identisch ist, wenn die \(\bd u\) lineare Kombinationen der sich aus \(\G_\sigma\) ergebenden sind. Die Invarianz gegenüber \(\G_\sigma\) kann also zu keinen von (13) verschiedenen Divergenzrelationen führen. Da aber aus dem Bestehen von (16) die Invarianz von \(I\) gegenüber den infinitesimalen Transformationen \(\varDelta u,\varDelta x\) von \(\G_{\infty\varrho}\) bei \srcspaced{beliebigem} \(p(x)\) folgt, so folgt daraus insbesondere schon die Invarianz gegenüber den daraus durch Spezialisierung entstehenden infinitesimalen Transformationen von \(\G_\sigma\), und folglich gegenüber \(\G_\sigma\). Die Divergenzrelationen
$
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
$
müssen also Folgen der Abhängigkeiten (16) sein, welch letztere sich auch schreiben lassen:
$
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
$
wo die \(\chi^{(\lambda)}\) lineare Verbindungen der Lagrangeschen Ausdrücke und ihrer Ableitungen sind. Da die \(\psi\) sowohl in (13) wie in (16) linear eingehen, müssen die Divergenzrelationen also insbesondere \srcspaced{lineare} Kombinationen der Abhängigkeiten (16) sein; somit kommt
$
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right);
$
und die \(B^{(\lambda)}\) selbst setzen sich also linear aus den \(\chi\), d.\,h. den Lagrangeschen Ausdrücken und ihren Ableitungen zusammen, und aus Funktionen, deren Divergenz identisch verschwindet, wie etwa die am Schluß von \S{}2 auftretenden \(B-\varGamma\), für welche \(\Div(B-\varGamma)=0\), und wo die Divergenz zugleich Invarianteneigenschaft hat. Divergenzrelationen, bei denen sich die \(B^{(\lambda)}\) auf die angegebene Art aus den Lagrangeschen Ausdrücken und ihren Ableitungen zusammensetzen lassen, will ich als \glqq{}uneigentliche\grqq{}, alle übrigen als \glqq{}eigentliche\grqq{} bezeichnen.

Sind umgekehrt die Divergenzrelationen lineare Verbindungen der Abhängigkeiten (16), also \glqq{}uneigentliche\grqq{}, so folgt die Invarianz gegenüber \(\G_\sigma\) aus der gegenüber \(\G_{\infty\varrho}\); \(\G_\sigma\) wird Untergruppe von \(\G_{\infty\varrho}\). \srcspaced{Die einer endlichen Gruppe} \(\G_\sigma\) \srcspaced{entsprechenden Divergenzrelationen werden also dann und nur dann uneigentliche, wenn} \(\G_\sigma\) \srcspaced{Untergruppe einer unendlichen Gruppe ist, der gegenüber} \(I\) \srcspaced{invariant ist}.

Durch Spezialisierung der Gruppen ergibt sich hieraus die ursprüngliche Hilbertsche Behauptung. Unter \glqq{}Verschiebungsgruppe\grqq{} sei die endliche Gruppe verstanden:
\[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\]
also:
\[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\]
Die Invarianz gegenüber der Verschiebungsgruppe sagt bekanntlich aus, daß in
$
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
$
die \(x\) \NFolio{13}{255}nicht explizit in \(f\) auftreten. Die zugehörigen \(n\) Divergenzrelationen
\[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\]
seien als \glqq{}Energierelationen\grqq{} bezeichnet, da die dem Variationsproblem entsprechenden \glqq{}\protect\Example{21}Erhaltungssätze\grqq{} \(\Div B^{(\lambda)}=0\) den \glqq{}Energiesätzen\grqq{}, die \(B^{(\lambda)}\) den \glqq{}Energiekomponenten\grqq{} entsprechen. Dann gilt also: \srcspaced{Gestattet} \(I\) \srcspaced{die Verschiebungsgruppe, so werden die Energierelationen dann und nur dann uneigentliche, wenn} \(I\) \srcspaced{invariant ist gegenüber einer unendlichen Gruppe, die die Verschiebungsgruppe als Untergruppe enthält}\srcfn{1)}{Die Energiesätze der klassischen Mechanik und ebenso die der alten \glqq{}Relativitätstheorie\grqq{} (wo \(\sum d x^2\) in sich übergeht), sind \glqq{}eigentliche\grqq{}, da hier keine unendlichen Gruppen auftreten.}.

Ein Beispiel von solchen unendlichen Gruppen ist gegeben durch die Gruppe \srcspaced{aller} Transformationen der \(x\) und solcher induzierter Transformationen der \(u(x)\), in denen nur \srcspaced{Ableitungen} der willkürlichen Funktionen \(p(x)\) auftreten; die Verschiebungsgruppe entsteht durch die Spezialisierung \(p^{(i)}(x)=\eps_i\); doch muß unentschieden bleiben, ob damit --- und durch die durch Abänderung von \(I\) um ein Randintegral entstehenden Gruppen --- schon die allgemeinsten dieser Gruppen gegeben sind. Induzierte Transformationen der angegebenen Art entstehen etwa, indem man die \(u\) den Koeffiziententransformationen einer \glqq{}totalen Differentialform\grqq{} unterwirft, d.\,h. einer Form
$
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
$
die außer den \(d x\) noch höhere Differentiale enthält; speziellere induzierte Transformationen, bei denen die \(p(x)\) nur in erster Ableitung auftreten, sind durch die Koeffiziententransformationen gewöhnlicher Differentialformen \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\) gegeben, und diese hat man gewöhnlich nur betrachtet.

Eine weitere Gruppe der angegebenen Art --- die wegen des Auftretens des logarithmischen Gliedes keine Koeffiziententransformation sein kann --- ist etwa die folgende:
\[
y=x+p(x);\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\]
\[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\]
\srcfntext{1)}{Aus diesen infinitesimalen Transformationen berechnen sich die endlichen rückwärts nach der in \S{}4, Schluß angegebenen Methode.}
Die Abhängigkeiten (16) werden hier:
\[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\]
die uneigentlichen Energierelationen werden:
\[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\]
\NFolio{13}{256}Ein einfachstes invariantes Integral der Gruppe ist:
\[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\]
Das allgemeinste \(I\) bestimmt sich durch Integration der Lieschen Differentialgleichung (11):
\[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\]
die durch Einsetzen der Werte für \(\varDelta x\) und \(\bd u\), sobald man \(f\) als von nur ersten Ableitungen der \(u\) abhängig annimmt, übergeht in
\[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}p''(x)=0
\]
(identisch in \(p(x),p'(x),p''(x)\)). Dieses Gleichungssystem besitzt schon für zwei Funktionen \(u(x)\) Lösungen, die die Ableitungen wirklich enthalten, nämlich:
\[
f=(u_1'-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\]
wo \(\varPhi\) eine willkürliche Funktion der angegebenen Argumente bedeutet.

Hilbert spricht seine Behauptung so aus, daß das Versagen eigentlicher Energiesätze ein charakterisches Merkmal der \glqq{}allgemeinen Relativitätstheorie\grqq{} sei. Damit diese Behauptung wörtlich gilt, ist also die Bezeichnung \glqq{}allgemeine Relativität\grqq{} weiter als gewöhnlich zu fassen, auch auf die vorangehenden von \(n\) willkürlichen \NFolio{13}{257}Funktionen abhängenden Gruppen auszudehnen\srcfn{1)}{Hiermit ist wieder die Richtigkeit einer Bemerkung von Klein bestätigt, daß die in der Physik übliche Bezeichnung \glqq{}Relativität\grqq{} zu ersetzen sei durch \glqq{}Invarianz relativ zu einer Gruppe\grqq{}. (Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. Bd. 19, S. 287, 1910; abgedruckt in der phys. Zeitschrift.)}.

\PaperStart{14}{1919}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 14. Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen, in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie.}\par
\vspace{1em}
Bericht von \textsc{Emmy Noether} in Göttingen.\par
\vspace{0.5em}
Jahresber. d. D. Math.-Verein. 28 (1919), S. 182--203
\end{center}

Der folgende Bericht ist aus dem Wunsche entstanden, ein verbindendes Glied zwischen den einzelnen Theorien der algebraischen Funktionen zu haben; zugleich kann er als eine Ergänzung zu dem Bericht von \srcspaced{Brill-Noether}\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D. Math. Verein. Bd. \textbf{3} (1894) [zitiert Brill-Noether].} angesehen werden, in dem die Besprechung der arithmetischen Theorie im wesentlichen fehlt.\srcfn{2)}{Mit Ausnahme einer Besprechung der Kroneckerschen Untersuchung über die Diskriminante. (J. f. M. Bd. 91.)}

An Besprechungen der einzelnen Theorien kommen außer \srcspaced{Brill-Noether} noch die folgenden Enzyklopädie-Artikel mit der darin angegebenen Literatur in Betracht:

Für die Theorie von \srcspaced{Riemann}: \srcspaced{Wirtinger} (II B 2), Nr. 1---19;

für die Theorie von \srcspaced{Weierstraß}: \srcspaced{Wirtinger} (II B 2), Nr. 23, 32, 33, 34;

für die algebraisch-geometrische Theorie von \srcspaced{Brill-Noether}: \srcspaced{Wirtinger} (II B 2), Nr. 21---31; \srcspaced{Berzolari} (III C 4), Nr. 23---38;

für die arithmetische Theorie von \srcspaced{Dedekind-Weber} und \srcspaced{Hensel-Landsberg}: Hensel (II C 5), [zitiert Hensel]\srcfn{3)}{Die auf \srcspaced{Dedekind-Weber} bezüglichen Teile rühren von A. \srcspaced{Ostrowski} her.};

allgemeiner für die arithmetische Theorie der algebraischen Größen: \srcspaced{Landsberg} (I C 5) und für die arithmetische Theorie der algebraischen Funktionen von mehr Veränderlichen: \srcspaced{Jung} (II C 6).

Für die Zahlkörpertheorie vergleiche den \glqq{}Zahlbericht\grqq{} von \srcspaced{Hilbert}\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D. Math. Verein. Bd. \textbf{4} (1894/95).} und die Vorlesungen über Zahlentheorie von \srcspaced{Dirichlet-Dedekind} [zitiert Dedekind-Zahlentheorie].\srcfn{5)}{Braunschweig, Vieweg, 4. Aufl. 1894.}

\par\medskip\begin{center}\srcspaced{Inhaltsverzeichnis.}\end{center}\par\smallskip
\begin{enumerate}
\item \Historic{14-1}{Grundlagen der verschiedenen Theorien.}
\item \Historic{14-2}{Parallelismus zwischen algebraischen Zahlen und algebraischen Funktionen (Konjugierte Elemente, Basissätze, Modulbegriff).}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{Parallelismus und Verschiedenheiten in der Idealtheorie der algebraischen Zahlen und Funktionen.}
\item \Historic{14-4}{Zusammenhang der arithmetischen Begründung der Reihenentwicklung mit der Idealtheorie.}
\item \Historic{14-5}{Vergleich der arithmetischen Theorie der algebraischen Funktionen mit der geometrischen Theorie. Verschiedener Invarianzbegriff.}
\item \Historic{14-6}{Fortsetzung des Vergleichs. Singuläre Punkte.}
\item \Historic{14-7}{Vergleich zwischen Restsatz und Sätzen der Idealtheorie.}
\item \Historic{14-8}{Transzendente Fragen bei algebraischen Funktionen und algebraischen Zahlen.}
\end{enumerate}

\par\medskip\textbf{\protect\HistoryTarget{14-1}1. Grundlagen der verschiedenen Theorien.}
Die Theorie von \srcspaced{Riemann} ist die einzige \emph{rein transzendente}, auf \emph{Existenzsätzen} (Dirichletsches Prinzip, Schwarz-Neumannsche Methoden) beruhende. Die \emph{Integrale} der \protect\Example{4}algebraischen Funktionen sind hier das Primäre, die algebraischen Funktionen selbst das Sekundäre. Die Funktionen sind auf der \protect\Example{92}Riemannschen Fläche durch ihre Null- und Unendlichkeitsstellen charakterisiert, was den Polygonen (bzw. Divisoren) der arithmetischen Theorie entspricht; während \srcspaced{Weierstraß} auch von den Funktionen selbst mit ihren Null- und Unendlichkeitsstellen spricht. Das Hauptproblem ist außer den Existenzsätzen die Aufstellung aller Funktionen mit gegebenen Unendlichkeitsstellen, was durch die Integrale erster und zweiter Gattung geleistet wird; und weiter die Frage nach der Anzahl der willkürlichen Konstanten, die bei vorgegebenen Unendlichkeitspunkten noch eingehen. Diese letztere Frage wird beantwortet durch den Riemann-Rochschen Satz; ihr entspricht in der arithmetischen Theorie die Frage nach der Dimension einer Polygonklasse (bzw. Divisorenklasse), in der algebraisch-geometrischen Theorie die Frage nach der Dimension einer linearen Vollschar, deren Beantwortung auch hier durch den Riemann-Rochschen Satz geleistet wird. Die wirkliche Bildung der Funktionen geschieht in der arithmetischen Theorie mittels der Basissätze; in der algebraisch-geometrischen Theorie durch den Restsatz. Insbesondere entspricht den Nullstellen der Integranden erster Gattung die Differentialklasse in der arithmetischen Theorie, die Lehre von den Spezialgruppen (d. h. die durch die adjungierten Kurven \((n-3)\). Ordnung, die \(\varphi\)-Kurven, ausgeschnittene Schar von Punktgruppen) in der algebraisch-geometrischen Theorie.

Wie die Riemannsche Theorie historisch den übrigen Theorien voranging, wenn auch der strenge Nachweis der Existenzsätze erst später gelang, so sind auch später mit ihren transzendenten Hilfsmitteln algebraische Fragen erledigt worden, die einer rein algebraischen oder arithmetischen Behandlung bis heute noch nicht zugänglich sind; hier ist vor allem die Hurwitzsche Theorie der singulären Korrespondenzen zu erwähnen.\srcfn{1)}{A. \srcspaced{Hurwitz}, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. Bd. 28. (Vgl. Brill-Noether, 10. Abschnitt.)}

Analogien zu \NFolio{14}{184}den transzendenten Fragestellungen in der Theorie der algebraischen Zahlkörper werden in der letzten Nummer besprochen.

Für die übrigen Theorien sind die \emph{algebraischen Funktionen} das Primäre, die Integrale das Sekundäre. Dabei beruht die \emph{Weierstraßsche Theorie} auf den transzendenten Grundlagen der Potenzreihenentwicklung und des Residuensatzes; geht aber dann algebraisch weiter, durch explizite Angabe aller in Betracht kommenden Funktionen.

Auch die \emph{arithmetische Theorie} in der Fassung von \srcspaced{Hensel-Landsberg} benutzt \emph{die transzendenten Grundlagen der Reihenentwicklung}. Indem aber auf dieser Grundlage den einzelnen Punkten Divisoren zugeordnet werden, geht sie dann rein arithmetisch weiter und kann somit als eine Verschmelzung von \srcspaced{Weierstraß} und \srcspaced{Dedekind-Weber} betrachtet werden. Im Gegensatz zu letzteren liefert sie zugleich Methoden zur wirklichen Bildung aller in Betracht kommenden Basisfunktionen. Im einzelnen weist sie eine Reihe von Vereinfachungen gegenüber \srcspaced{Dedekind-Weber} auf; wesentlich durch Einführung der \glqq{}gebrochenen\grqq{} Divisoren. Neuerdings hat \srcspaced{Hensel}\srcfn{1)}{Mathematische Zeitschrift Bd. 4; die Begründung ist auch seinem Bericht zugrunde gelegt.} die Theorie der Reihenentwicklung arithmetisch begründet (bis auf eine Majorantenmethode zum Konvergenzbeweis), wodurch die Theorie fast rein arithmetisch geworden ist.

Die \emph{algebraisch-geometrische Theorie} von \srcspaced{Brill-Noether} setzt nur den Begriff \glqq{}aufeinanderfolgender Punkte\grqq{} eines Zweiges voraus, der auf die Reihenentwicklung in einem \emph{gewöhnlichen} Punkt zurückgeführt wird\srcfn{2)}{Für aufeinanderfolgende \glqq{}singuläre\grqq{} Punkte vergleiche \srcspaced{Brill-Noether}, 6. Abschnitt, insbes. Nr. 10 und 11. Gewöhnliche aufeinanderfolgende Punkte sind etwa die Schnittpunkte der Tangente mit der Kurve oder höhere Berührungspunkte (Verzweigungspunkte).} und dem Weierstraßschen Elementbegriff entspricht; sie arbeitet dann mit algebraisch-rationalen Methoden, wesentlich denen der ternären Eliminationstheorie weiter; auch sie dringt bis zu expliziten Darstellungen vor.

Die ursprüngliche, \emph{rein arithmetische Theorie} von \srcspaced{Dedekind-Weber}\srcfn{3)}{J. f. M. 92 (zitiert D.-W.).} ist insofern der Riemannschen verwandt, als ihre Sätze wieder den Charakter von Existenzbeweisen tragen; sie wahrt volle Reinheit der Methode.\srcfn{4)}{Aus diesem Grunde ist sie auch geeigneter zum Vergleich mit den übrigen Theorien als etwa die Theorie von \srcspaced{Hensel-Landsberg}, die nur gelegentlich bei den folgenden Vergleichen auftreten wird. --- Die Theorie der Abelschen Integrale und ihrer Umkehrung ist allerdings, soweit sie Stetigkeit voraussetzt, bei D.-W. und auch in der Weiterentwicklung der algebraischen Theorie (M. \srcspaced{Noether}, Ann. 37) nicht behandelt.} Die arithmetische Begründung der Theorie, wo die Variabeln nur die Rolle von Unbestimmten spielen, läuft der Theorie der \emph{algebraischen Zahlen} parallel, wie in 2. näher ausgeführt werden wird.\srcfn{1)}{Ein Vergleich der Theorie von \srcspaced{Hensel-Landsberg} mit der Zahlentheorie, insbesondere der Theorie der \(p\)-adischen Zahlen, findet sich bei \srcspaced{Hensel}.} \NFolio{14}{185}Diese Begründung gibt das Mittel, den Punktbegriff arithmetisch einzuführen (vgl. \srcspaced{Hensel} Nr. 10a) und so den Begriff der absoluten Riemannschen Fläche ohne jede Stetigkeitsbetrachtung aufzustellen. Die Theorie erhält dadurch einen formalen Charakter; es wird z. B. auch der Begriff des Differentials rein formal eingeführt. Auf der durch den Punktbegriff gewonnenen Grundlage läßt sich die nahe Verwandtschaft mit den Methoden und Begriffen der algebraisch-geometrischen Theorie nachweisen, die ja auch, abgesehen vom Elementbegriff, von transzendenten Hilfsmitteln frei ist; dies soll in den folgenden Nummern geschehen.

\par\medskip\textbf{\protect\HistoryTarget{14-2}2. Parallelismus zwischen algebraischen Zahlen und algebraischen Funktionen. (Konjugierte Elemente, Basissätze, Modulbegriff).}
Ein algebraischer Zahlkörper ist definiert als ein Körper \(n\)-ten Grades über dem Körper \(R\) der rationalen Zahlen; ein Körper algebraischer Funktionen einer Veränderlichen als ein Körper \(n\)-ten Grades über dem Körper \(K(z)\) aller rationalen Funktionen einer Unbestimmten \(z\) mit beliebigen komplexen Koeffizienten. Es gelten also für beide Körper alle Sätze gemeinsam, die von der speziellen Natur des Grundkörpers völlig abstrahieren; das sind die Sätze über Basis, Normen, Spuren und Diskriminanten.\srcfn{2)}{D.-W., § 1 und 2; \srcspaced{Hensel} Nr. 4 (mit Anmerkung 5).} All diese Begriffe werden bei \srcspaced{Dedekind-Weber} ohne Benutzung konjugierter Elemente eingeführt. Es sei aber bemerkt, daß sich der \emph{Begriff des konjugierten Körpers völlig formal definieren} läßt, wie \srcspaced{Steinitz} im Anschluß an \srcspaced{Kronecker} gezeigt hat.\srcfn{3)}{\srcspaced{Steinitz}, Algebraische Theorie der Körper. (J. f. M. 137, § 6 und 8.)} Ist nämlich \(K\) ein beliebiger Körper und \(\varphi(x)\) ein in \(K\) irreduzibles Polynom von \(x\), so bildet das System der Restklassen modulo \(\varphi(x)\) einen Körper. Ordnet man der Restklasse von \(x\) ein Element \(j\) zu, so entspricht bei isomorpher Zuordnung der durch das Polynom \(f(x)\) repräsentierten Restklasse das Element \(f(j)\). Da alle durch \(\varphi(x)\) teilbaren Polynome die Restklasse Null repräsentieren, wird \(\varphi(j)\) der Nullklasse zugeordnet; das Element \(j\) kann somit symbolisch als Nullstelle von \(\varphi(x)=0\) betrachtet werden und erzeugt den algebraischen Körper \(K(j)\). Die Wiederholung des Verfahrens führt zu den \(n\) konjugierten Körpern \(K(j), K(j'),\ldots,K(j^{(n-1)})\). Man kann also insbesondere auch bei den algebraischen Funktionen von \emph{konjugierten Elementen} sprechen, \emph{ohne die rein arithmetische Theorie zu verlassen}.

Die beiden Grundkörper \(R\) und \(K(z)\) haben die Eigenschaft gemein, daß in ihnen das System aller \emph{ganzen} \NFolio{14}{186}Größen definiert ist, als ganze rationale Zahlen bzw. ganze rationale Funktionen einer Unbestimmten. Diese ganzen Größen haben die charakteristische Eigenschaft, daß je zwei \(a\) und \(b\) einen \emph{größten gemeinsamen Teiler} \(d\) besitzen, der in der Form \(ma+nb\) darstellbar ist, wo auch \(d,m,n\) ganze Größen aus \(R\) bzw. \(K(z)\) sind; und zwar ist \(d\) die absolut kleinste Zahl bzw. das Polynom niedrigsten Grades, das in dieser Form darstellbar ist. Aus dieser Eigenschaft allein, die die \emph{eindeutige Zerlegbarkeit in Primfaktoren für die ganzen} rationalen Zahlen bzw. Funktionen einer Unbestimmten nach sich zieht, beruhen die Sätze über die ganzen Größen des algebraischen oder Oberkörpers. Die Überlegung, die die Existenz des größten gemeinsamen Teilers nachweist, ergibt auch die Existenz eines \emph{Fundamentalsystems} oder einer \emph{Basis der ganzen Größen} des algebraischen Körpers. Betrachtet man nämlich nur solche Basen des Körpers, die aus \emph{ganzen} Größen bestehen, so wird ihre Diskriminante eine ganze rationale Zahl bzw. ganze rationale Funktion einer Unbestimmten. Jede Basis, die der absolut kleinsten Zahl bzw. Funktion niedrigsten Grades entspricht, bildet ein Fundamentalsystem.

Genaueren Einblick in die Basisfragen, auch für allgemeinere Körper, gibt die Einführung des \emph{Modulbegriffes}, der so gefaßt werden soll, daß er die je nach der Natur der Elemente in der Literatur verschieden auftretenden Definitionen umfaßt. Als \emph{Modul --- in bezug auf einen Grundintegritätsbereich \(\mathfrak J\) ---} wird ein \emph{System von Elementen} bezeichnet derart, daß die \emph{Differenz zweier Elemente wieder dem System angehört, ebenso das Produkt eines Elements mit einer beliebigen Größe aus \(\mathfrak J\)}. (Besteht \(\mathfrak J\) aus den ganzen rationalen Zahlen, so ist die zweite Forderung eine Folge der ersten.)\srcfn{1)}{Der Modulbegriff rührt von \srcspaced{Dedekind} her, der den Zahlmodul (\(\mathfrak J=\) ganze rationale Zahlen) zuerst in der 2. Aufl. der Zahlentheorie einführte; auch der Modul aus ganzzahligen Linearformen ist hier implizit enthalten. Bei \srcspaced{Dedekind-Weber} treten dann die \glqq{}Funktionenmoduln\grqq{} auf, deren Elemente aus algebraischen Funktionen bestehen, während \(\mathfrak J\) aus allen ganzen rationalen Funktionen einer Unbestimmten besteht. --- Der Modul aus homogenen Formen von \(n\) Unbestimmten, allgemeiner aus Polynomen, tritt zuerst bei \srcspaced{Hilbert} (Annalen 36) auf; \(\mathfrak J\) besteht aus allen Polynomen, und da auch die Elemente Polynome sind, fällt dieser Modul unter unsere Idealdefinition. Die Kroneckerschen \glqq{}Modulsysteme\grqq{} aus Polynomen gehen von der Basis, nicht von der abstrakten Definition aus.}

Jeder Modul, der eine Basis aus endlich vielen Elementen besitzt, durch die sich jedes Element linear mit Koeffizienten aus \(\mathfrak J\) darstellen läßt, wird als ein \emph{endlicher} (endlichgliedriger) bezeichnet; insbesondere ist also jeder eingliedrige Modul von der Form \(c\cdot\alpha\), wo \(\alpha\) das Basiselement bedeutet, \(c\) alle Größen aus \(\mathfrak J\) durchläuft. \emph{Ein Modul, dessen Elemente selbst \(\mathfrak J\) angehören, heißt ein Ideal in \(\mathfrak J\);} woraus der Begriff des endlichen Ideals, insbesondere des eingliedrigen (Hauptideals) folgt.

Nun \NFolio{14}{187}beruhen alle Basissätze für ganze Größen und Ideale auf dem folgenden Satz:

\emph{Ist \(M\) ein Modul in bezug auf \(\mathfrak J\), dessen Elemente aus Linearformen von \(n\) Unbestimmten mit Koeffizienten aus \(\mathfrak J\) bestehen, und ist jedes Ideal in \(\mathfrak J\) ein endliches, so ist auch \(M\) ein endlicher Modul. Ist insbesondere jedes Ideal in \(\mathfrak J\) ein Hauptideal, so besitzt \(M\) eine Basis aus linearunabhängigen Formen.}\srcfn{1)}{Der Satz tritt in der Literatur für die verschiedenen Koeffizientenbereiche \(\mathfrak J\) gesondert auf. Für ganze rationale Zahlen vgl. etwa \srcspaced{Hilbert}, Zahlbericht § 3 u. 4; für Polynome von mehreren Unbestimmten: \srcspaced{Hilbert}, Über die vollen Invariantensysteme: § 2 Schluß (Math. Ann. 42).}

Sind nämlich die Elemente von \(M\) gegeben durch \(l(x)=a_1x_1+\cdots+a_nx_n\), so durchläuft die Gesamtheit der Koeffizienten \(a_n\) ein Ideal in \(\mathfrak J\), das nach Voraussetzungen von der Form: \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\) ist. Die zu \(M\) gehörige Linearform
$
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x)
$
hängt also nur von \((n-1)\) Unbestimmten ab, woraus durch endlich oftmalige Wiederholung die Behauptung folgt. Wird jeweils \(\varrho=1\), so besteht die Basis aus \(n\) Formen von bzw. \(n,\ n-1\ldots1\) Unbestimmten, was die lineare Unabhängigkeit der nichtverschwindenden Formen ergibt.

Der Satz vom Fundamentalsystem ergibt sich daraus in den verschiedenen Fällen wie folgt:

Entsteht der algebraische Körper durch Adjunktion des ganzen algebraischen Elements \(\delta\) zum Grundkörper, und bedeutet \(\mathfrak J\) die Gesamtheit aller ganzen Größen des Grundkörpers, so läßt jede ganze Größe des Oberkörpers die Darstellung zu (vgl. etwa Zahlbericht § 3):
\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\]
wo \(a_i\) Größen aus \(\mathfrak J\) und \(\Delta(\delta)\) die Diskriminante von \(\delta\) bedeutet. Durch die Substitution
$
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
$
geht also der Modul aller ganzen Größen in einen Modul aus Linearformen über; somit ergibt sich die Existenz des Fundamentalsystems in allen Fällen, wo jedes Ideal in \(\mathfrak J\) ein endliches ist. Die gleiche Überlegung zeigt, daß allgemeiner jedes Ideal im Bereich der ganzen Größen des Oberkörpers ein endliches ist. Nun ist insbesondere für die ganzen rationalen Zahlen bzw. Funktionen einer Unbestimmten jedes Ideal ein Hauptideal; woraus also folgt, daß die Fundamentalsysteme in algebraischen Zahlkörpern bzw. Körpern von algebraischen Funktionen einer Unbestimmten aus \emph{genau \(n\) Größen} bestehen, \NFolio{14}{188}wenn \(n\) den Grad angibt. Und da in diesen Körpern nach dem obigen jedes Ideal ein endliches ist, ergibt sich also zugleich das Fundamentalsystem für Relativkörper, das im allgemeinen aus mehr Größen bestehen wird, als der Relativgrad angibt.\srcfn{1)}{Nach den Untersuchungen von \srcspaced{Steinitz} über Moduln aus Linearformen, wo \(\mathfrak J\) aus den ganzen Zahlen eines (endlichen) algebraischen Zahlkörpers besteht, genügen \(\nu+1\) Basiselemente, wenn \(\nu\) den Relativgrad angibt (Math. Ann. 71, § 4).} Da ferner auch, wenn \(\mathfrak J\) den Bereich aller Polynome von mehreren Unbestimmten bedeutet, in \(\mathfrak J\) jedes Ideal ein endliches ist,\srcfn{2)}{Nach dem Hilbertschen Theorem von der Modulbasis (Math. Ann. 36). Die hier der Konsequenz halber als Ideale bezeichneten Moduln aus Polynomen werden gewöhnlich als \glqq{}Formenmoduln\grqq{} oder einfach \glqq{}Moduln\grqq{} bezeichnet. Auch der Hilbertsche Satz, daß ein solcher Modul \(N\) ein endlicher ist, läßt sich auf den Linearformensatz zurückführen. Sei nämlich \(f\) ein in \(N\) enthaltenes Polynom \(n\)-ten Grades der \(\varrho+1\) Unbestimmten \(\xi_1\ldots\xi_\varrho,\eta\), das den Term \(\eta^n\) enthält (was durch lineare Transformation stets erreichbar), so sind alle Polynome aus \(N\) mod. \(f\) denjenigen kongruent, die sich in der Form: \(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\) darstellen lassen; also vermöge \(\eta^{n-i}=x_i\) einen Modul von Linearformen bilden, für den jedes Ideal im Bereich von \(\varrho\) Unbestimmten als endlich angenommen werden darf, da dies für \emph{eine} Unbestimmte der Fall ist.} so ergibt sich die Existenz des Fundamentalsystems auch für algebraische Funktionenkörper von mehreren Unbestimmten, das wieder aus mehr Größen bestehen wird, als der Grad angibt.

\par\medskip\textbf{\protect\HistoryTarget{14-3}3. Parallelismus und Verschiedenheiten in der Idealtheorie der algebraischen Zahlen und Funktionen.}
Der Beweis des Fundamentalsatzes der Idealtheorie, daß jedes Ideal sich eindeutig als Potenzprodukt von Primidealen darstellen läßt, läßt sich für algebraische Zahlen und Funktionen gemeinsam führen; allein auf Grund der Eigenschaft, daß für ganze rationale Zahlen bzw. Funktionen einer Unbestimmten jedes Ideal ein Hauptideal wird.\srcfn{3)}{Vgl. eine Bemerkung in der Einleitung von \srcspaced{Hurwitz}: Über die Theorie der Ideale (Gött. Nachr. 1894). Im Weberschen Lehrbuch der Algebra ist der Beweis im Anschluß an \srcspaced{Kronecker} vermöge Einführung der Funktionale für beide Körper parallellaufend erbracht. [Den Zusammenhang zwischen der Kroneckerschen Theorie und der Idealtheorie vermittelt der \glqq{}erweiterte Gaußsche Satz\grqq{}; \srcspaced{Hurwitz} a. a. O.]} Der Hauptpunkt des Beweises liegt in dem Nachweis, daß aus der Teilbarkeit eines Ideals \(\frc\) durch ein Ideal \(\fra\) (d. h. jedes Element von \(\frc\) ist in \(\fra\) enthalten) die Produktdarstellung: \(\frc=\fra\cdot\frb\) folgt.\srcfn{4)}{Besonders hervorgehoben bei \srcspaced{Dedekind} (Zahlentheorie); Supplement XI, Satz VII, § 177; vgl. die Anmerkung S. 554. Der Satz benutzt die Tatsache, daß es sich um \emph{algebraische} Körper handelt; gilt nicht mehr für Ideale (Moduln) aus Polynomen, wo das kleinste gemeinsame Vielfache an Stelle des Produktes tritt.} Dieser Nachweis stützt sich bei \srcspaced{Hurwitz} auf den \glqq{}erweiterten Gaußschen Satz\grqq{}, der aussagt, daß eine ganze Größe \(\omega\), die in jedem \NFolio{14}{189}Koeffizienten des Produktes zweier Polynome \(\varphi\) und \(\psi\) aufgeht, auch in dem Produkt aller Koeffizienten von \(\varphi\) und \(\psi\) aufgeht, bei \srcspaced{Dedekind} auf einen diesem Satz äquivalenten Modulsatz.\srcfn{1)}{Zahlentheorie, Suppl. XI; Satz VI, § 173. Auf die Äquivalenz der beiden Sätze weist \srcspaced{Dedekind} hin (Über die Begründung der Idealtheorie, Göttinger Nachr. 1895).}

Weitergehend läßt sich gemeinsam der Begriff des komplementären Moduls (\srcspaced{Hensel} Nr. 12) und daraus das Verzweigungsideal (Grundideal, Differente) \(\mathfrak z\) definieren (dessen Norm die Körperdiskriminante \(D\) wird); und es gilt der Fundamentalsatz, daß \emph{das Verzweigungsideal der größte gemeinsame Teiler aller Hauptideale \(F'(\delta)\) ist}; wo \(\delta\) alle ganzen Größen des Körpers durchläuft und \(F(\delta)=0\) jeweils die zugehörige irreduzible Gleichung bedeutet. Hieraus folgt, daß die \emph{Körperdiskriminante alle und nur solche rationale Primzahlen bzw. Linearfaktoren in \(z\) enthält, die durch das Quadrat eines Primideals teilbar sind}. Für \(F'(\delta)\) selbst ergibt sich die Darstellung: \(F'(\delta)=\frf\cdot\mathfrak z\), und durch Normbildung \(\Delta(\delta)=R^2\cdot D\);
dabei bedeutet \(\frf\) den Führer des aus \(\delta\) abgeleiteten Ringes, (Ordnung, Integritätsbereich), d. h. \(\frf\) besteht aus der Gesamtheit der (ganzen) Größen, die mit jeder ganzen Größe multipliziert durch den Modul \([1,\delta,\ldots\delta^{n-1}]\) teilbar sind. \(R^2=\operatorname{Norm}\frf\) stellt das Quadrat der Substitutionsdeterminante dar, die die Basis \(1,\delta\ldots\delta^{n-1}\) in eine Basis der ganzen Größen überführt.\srcfn{2)}{\srcspaced{Dedekind}, Über die Diskriminante endlicher Körper (Abhandl. der Gött. Ges. d. Wissensch. Bd. 29, 1882). Die dort für algebr. Zahlen gegebenen Definitionen lassen sich direkt auf algebr. Funktionen übertragen; auch die Beweise lassen sich fast genau übertragen. Die Beweisanordnung bei D.-W. ist davon verschieden; siehe unten. Für die angeführten Sätze vergleiche auch Zahlbericht, § 31 und 32. (\(F'(\delta)\) wird dort als \glqq{}Differente\grqq{} der ganzen Zahl \(\delta\) bezeichnet.)}

\emph{Verschiedenheiten} in der weiteren Entwicklung werden durch spezielle Eigenschaften der Grundkörper bedingt. So führt die Tatsache, daß im Fall der algebraischen Zahlen die \emph{Elemente des Grundkörpers zugleich Exponenten} sind, dazu, daß das Verzweigungsideal durch eine höhere als die \((e-1)\)te Potenz eines Primideals \(\frp\) teilbar sein kann, das in \(p\) zur \(e\)-ten Potenz aufgeht (wenn nämlich \(e\) durch \(p\) teilbar ist); und führt dadurch auf die weiteren Begriffe des Trägheits- und Verzweigungskörpers\srcfn{3)}{Vgl. Zahlbericht, § 39---45.}, die kein Analogon in der Theorie der algebraischen Funktionen besitzen. Vor allem aber fällt, wegen der \emph{Existenz der unendlich vielen Konstanten} im Grundkörper, bei den algebraischen Funktionen die Endlichkeit der Anzahl der Idealklassen fort und damit alle mit der Bestimmung der Klassenanzahl zusammenhängenden Fragestellungen. Indessen läßt sich in gewissem Sinne als transzendentes Analogon zum Klassenkörper der Bereich aller (transzendenten) Primformen\srcfn{1)}{\srcspaced{Klein}, Zur Theorie der Abelschen Funktionen (Ann. 36, 1890).} \NFolio{14}{190}ansehen; da hier jeder Punkt durch eine einzige Form, ein Hauptideal, erzeugt wird.

Auf der andern Seite führt die \emph{Existenz der unendlich vielen Konstanten} im Grundkörper \(K(z)\) bei den algebraischen Funktionen zu Sätzen und Fragestellungen, die kein Analogon bei den algebraischen Zahlen besitzen. Vorerst ergibt sich daraus eine gewisse Vereinfachung in der Beweisanordnung; so etwa in dem von D.-W. gegebenen Beweis der eindeutigen Zerlegbarkeit der Ideale in Primideale, wo sich der \glqq{}erweiterte Gaußsche Satz\grqq{} oder ein diesem äquivalenter Satz umgehen läßt durch Benutzung der Tatsache, daß jede Linearform \((z-c)\) unendlich viele Restklassen besitzt, nämlich alle Konstanten (während die Anzahl der Restklassen mod. einer Primzahl endlich ist).\srcfn{2)}{D.-W. § 9. Vgl. die Anmerkungen S. 212 u. 213.}

Zu wirklich neuen Resultaten führt die weitere Tatsache, daß jedes Polynom mit ganzen rationalen Funktionen von \(z\) als Koeffizienten, mod.\((z-c)\) in Linearfaktoren zerfällt (was für ein ganzzahliges Polynom mod. \(p\) nicht statthat); eine Tatsache, die auch noch gilt, wenn statt aller Konstanten nur alle algebraischen Zahlen genommen werden.\srcfn{3)}{Daß in diesem Fall die ganze Theorie erhalten bleibt, bemerken D.-W. in der Einleitung.} Hieraus folgt nämlich, daß \emph{jedes Primideal ein Ideal ersten Grades ist}\srcfn{4)}{D.-W., § 9, Nr. 7.}; und daraus weiter, daß die \emph{Körperdiskriminante \(D\) der Durchschnitt aller Diskriminanten \(\Delta(\delta)\)} wird, wo \(\delta\) alle ganzen Größen durchläuft\srcfn{5)}{D.-W., S. 224.}; beides im Gegensatz zu den algebraischen Zahlen. Hinterher ergibt sich daraus wieder, daß das Verzweigungsideal der Durchschnitt aller Hauptideale \(F'(\delta)\) wird.

Weitere Verschiedenheiten werden dadurch bedingt, daß für die algebraischen Zahlen der Grundkörper \(R\) der \emph{rationalen Zahlen} etwas \emph{absolut Ausgezeichnetes} ist, nämlich der im Körper enthaltene \emph{Primkörper}, (d. h. der aus der Einheit abgeleitete Körper); während der \emph{Grundkörper \(K(z)\)} etwas \emph{Relatives} ist. Es läßt sich jede nichtkonstante Funktion \(\xi\) als unabhängige \emph{Veränderliche} wählen; der Körper wird dann ein algebraischer Körper über \(K(\xi)\). Der Satz, daß jedes Primideal \(\frp\) ein Ideal ersten Grades ist, also jede Funktion mod. \(\frp\) einer Konstanten kongruent ist, verbunden mit der Möglichkeit, eine beliebige Funktion als unabhängige Veränderliche zu nehmen, führt zu dem wichtigsten, über die algebraischen Zahlen hinausgehenden Begriff, zu dem \emph{Punktbegriff} in rein arithmetischer Fassung. (Vgl. \srcspaced{Hensel} 10a.) \emph{Jeder Punkt ist dabei repräsentiert durch einen dem Funktionenkörper isomorphen Körper von Konstanten.}\srcfn{1)}{Zwei Körper heißen bekanntlich \glqq{}isomorph\grqq{}, wenn sie derart ein-eindeutig aufeinander bezogen werden können, daß auch Summe, Differenz, Produkt und Quotient sich entsprechen.} Die Gesamtheit der so definierten Punkte bildet die \glqq{}absolute Riemannsche Fläche\grqq{}. Diese Punktdefinition hängt nur vom Körper ab, nicht von einer speziellen Veränderlichen. Dagegen wird der Existenzbeweis unter Auszeichnung irgendeiner Funktion als unabhängigen Veränderlichen \(z\) geführt; ein Punkt \(P\) wird durch ein Primideal \(\frp\) \NFolio{14}{191}erzeugt, indem jeder Funktion ihr konstanter Rest modulo \(\frp\) zugeordnet wird; es verschwinden also insbesondere die durch \(\frp\) teilbaren Funktionen in \(P\) und umgekehrt. Durchläuft \(\frp\) alle Primideale in \(z\), so werden dadurch alle Punkte erhalten, in denen \(z\) endlich ist; die übrigen Punkte entstehen durch Einführung der unabhängigen Veränderlichen \(\zeta=\frac{1}{z}\) und entsprechen den Primidealen, die im Hauptideal \(\zeta\) aufgehen. Naturgemäß können auch die an den Punktbegriff anschließenden Begriffe kein Analogon bei den algebraischen Zahlen haben; wie der Begriff des Polygons, der Polygonklasse, der Dimension einer Polygonklasse usw.

Es sei noch bemerkt, daß die freie Wahl der unabhängigen Veränderlichen zu einer weiteren Deutung der Zerlegung: \(F'(\vartheta)=\frf\cdot\mathfrak z\) führt. Betrachtet man nämlich \(\vartheta\) als unabhängige Veränderliche, so ergibt sich entsprechend: \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\), da ja der aus \(\vartheta\) abgeleitete Ring symmetrisch in bezug auf \(z\) und \(\vartheta\) definiert war; und es wird \(\frf\) der größte gemeinsame Teiler der beiden Hauptideale \(\frac{\p F}{\p z}\) und \(\frac{\p F}{\p\vartheta}\); \emph{der Führer \(\frf\) wird zugleich das \glqq{}Doppelpunktsideal\grqq{} in bezug auf \(\vartheta,z\).}\srcfn{2)}{D.-W. S. 263.}

\par\medskip\textbf{\protect\HistoryTarget{14-4}4. Zusammenhang der arithmetischen Begründung der Reihenentwicklung mit der Idealtheorie.} Bei \srcspaced{Hensel-Landsberg} tritt das transzendente Hilfsmittel der Reihenentwicklung und der der Funktionentheorie entnommene Punktbegriff an Stelle der Idealtheorie. Die neuerdings von \srcspaced{Hensel} gegebene arithmetische Begründung der Reihenentwicklung für algebraische Zahlen und Funktionen\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (Math. Zeitschr. Bd. 2, 1918) und Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (Math. Zeitschr. Bd. 4, 1919). Für eine ausführlichere Darlegung vgl. \srcspaced{Hensel} Nr. 44ff.} kann somit als ein Äquivalent der Idealtheorie angesehen werden. Tatsächlich kommt diese arithmetische Begründung darauf hinaus, für jedes Primideal zu einem solchen (transzendenten) Erweiterungskörper überzugehen, wo dies Primideal zu einem Hauptideal wird, also die gewöhnlichen Zerlegungssätze gelten; und zwar genügt es, diese Überlegung für alle in einer Primzahl \(p\) bzw. Linearfunktion \(z-a\) aufgehenden Primideale \NFolio{14}{192}durchzuführen.

Es handelt sich zuerst um die Einführung eines transzendenten Erweiterungskörpers, der gebildet ist durch alle Reihenentwicklungen nach ganzen Potenzen von \(z-a\) bzw. \(p\) (\(p\)-adischen Zahlen), mit jeweils höchstens endlich vielen negativen Potenzen. In diesem Körper zerfällt die den algebraischen Zahl- bzw. Funktionenkörper definierende irreduzible Gleichung in das Produkt von \(\varrho\) irreduziblen Faktoren, was der Zerlegung von \(p\) bzw. \(z-a\) in das Produkt der \(\varrho\) \glqq{}primären\grqq{} Ideale \(\mathfrak q_1,\ldots\mathfrak q_\varrho\) entspricht. Der weiteren Darstellung jedes primären Ideals als Potenz eines Primideals: \(\mathfrak q_i=\frp_i^{\,l_i}\), entspricht bei \srcspaced{Hensel} die Einführung eines weiteren, in bezug auf den transzendenten Erweiterungskörper algebraischen Körpers. Und zwar läßt sich dieser im Fall der algebraischen Funktionen durch eine reine Gleichung definieren; im Fall der algebraischen Zahlen allgemeiner durch eine algebraisch-auflösbare Gleichung. Die Vereinfachung bei den algebraischen Funktionen ist darauf zurückzuführen, daß hier keine Trägheits- und Verzweigungskörper (vgl. Nr. 3) auftreten.

Die bei diesen Untersuchungen auftretende \glqq{}abbrechende Reihe\grqq{} nach einem Primelement \(\pi\)\srcfn{1)}{Neue Begründung \(\ldots\), Formel (11).} (die noch keinen transzendenten Konvergenzbeweis verlangt)
\[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\]
wo \(c_0\ldots c_{\sigma-1}\) Konstante, \(v_\sigma\) ein ganzes Element des Körpers bedeuten, findet sich ganz entsprechend bei D.-W.\srcfn{2)}{D.-W., S. 231 und § 15.} Hier wird sie aus der Idealtheorie abgeleitet und ergibt die Grundlage für die Definition der Ordnung des Verschwindens (bzw. Unendlichwerdens) einer Funktion in einem Punkt.

\par\medskip\textbf{\protect\HistoryTarget{14-5}5. Vergleich der arithmetischen Theorie der algebraischen Funktionen mit der geometrischen Theorie. Verschiedener Invarianzbegriff.} \glqq{}Invariant\grqq{} ist jeder \emph{allein durch den Körper charakterisierte} Begriff. Diese Invarianz wird in der arithmetischen Theorie im allgemeinen schon in der Definition gegeben, die in bezug auf \emph{alle} Elemente des Körpers, nicht in bezug auf irgendeine Basis oder ausgezeichnete Variable, ausgesprochen wird; ein Beispiel bietet der oben angegebene Punktbegriff. Dagegen gehen die übrigen Theorien von irgendeiner speziellen Variabeln oder Basis aus und zeigen nachträglich die Unabhängigkeit des Begriffes von dieser speziellen Wahl; die Invarianz wird hier eine \emph{Invarianz gegenüber birationaler Transformation.}

Es möge nämlich der Körper einerseits entstehen durch Adjunktion des algebraischen Elements \(s\) zu \(K(z)\), andererseits durch Adjunktion von \(\sigma\) zu \(K(\zeta)\), wobei \(f(z,s)=0\) bzw. \(F(\zeta,\sigma)=0\) jeweils die irreduzibeln \NFolio{14}{193}Gleichungen für \(s\) bzw. \(\sigma\) bedeuten; oder noch allgemeiner durch Adjunktion einer endlichen Anzahl von Elementen zu \(K(\eta)\), mit den zugehörigen irreduzibeln Gleichungen \(g(\eta,\tau_1)=0; g_2(\eta\tau_1\tau_2)=0\ldots\).
Dann lassen sich nach Definition alle Elemente rational ausdrücken durch \(z\) und \(s\) sowohl wie durch \(\zeta\) und \(\sigma\) wie auch durch \(\eta,\tau_1,\tau_2\ldots\). Insbesondere sind also \(z\) und \(s\) rational durch \(\zeta\) und \(\sigma\) ausdrückbar und umgekehrt; ebenso \(z\) und \(s\) rational durch \(\eta,\tau_1,\tau_2\ldots\) und umgekehrt. Die ebene Kurve \(f(z,s)=0\) geht also durch \glqq{}birationale Transformation\grqq{} in die ebene Kurve \(F(\zeta,\sigma)=0\) über oder auch in die durch \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\) definierte Kurve im Raume der Variabeln \(\eta,\tau_1,\tau_2\ldots\). Die Invarianz zeigt sich also so, daß die für eine spezielle Kurve ausgesprochene Definition für alle durch birationale Transformation daraus hervorgehenden Kurven (im Raum von beliebig vielen Dimensionen) erhalten bleibt; für alle Kurven der \glqq{}Klasse\grqq{} nach \srcspaced{Riemann}. Als \glqq{}Punkt\grqq{} wird hier ein zusammengehöriges Wertsystem \(z=a,s=b\) definiert, so daß also \(f(a,b)=0\); dieser Punkt geht durch birationale Transformation im allgemeinen wieder in \emph{ein} zusammengehöriges Wertsystem \(\alpha,\beta\) von \(F(\zeta,\sigma)=0\) über, kann in besonderen Fällen, wenn \(a,b\) ein \glqq{}singulärer\grqq{} Punkt war, mehreren \glqq{}Punkten\grqq{} auf \(F(\zeta,\sigma)=0\) entsprechen, und es lassen sich immer Kurven angeben, auf denen ein \glqq{}singulärer\grqq{} Punkt von \(f(z,s)=0\) einer endlichen Anzahl einfacher, getrennt oder benachbart liegender Punkte entspricht (Auflösung der Singularitäten).\srcfn{1)}{\hypertarget{de-noeth-p14-repeat-note}{}Vgl. etwa \srcspaced{Brill-Noether}, 6. Abschnitt. Genaueres über \glqq{}singuläre\grqq{} Punkte in der nächsten Nummer.} Ebenso geht eine Punktgruppe wieder in eine Punktgruppe über; und zwar ist die Anzahl ihrer Punkte invariant, sobald man einen singulären Punkt als so viel Punkte zählt, wie ihm einfache bei einer geeigneten Transformation entsprechen. Da sich jede Kurve birational in eine solche mit \glqq{}gewöhnlichen vielfachen\grqq{} Punkten transformieren läßt\hyperlink{de-noeth-p14-repeat-note}{\textsuperscript{1)}}, entwickelt die geometrische Theorie ihre Begriffe nur für solche speziellen Kurven und zeigt nachträglich die Invarianz gegenüber jeder birationalen Transformation, auch einer solchen, die zu den allgemeinsten singulären Punkten führt.

Insbesondere läßt sich als ausgezeichnete Kurve der \glqq{}Klasse\grqq{} --- den hyperelliptischen Fall ausgenommen --- die sogenannte \glqq{}Normalkurve der \(\varphi\)\grqq{} im Raum von \((p-1)\) Dimensionen einführen, die keine singulären Punkte besitzt; wo die \(\varphi\) die \(p\) \glqq{}adjungierten Kurven \((n-3)\)-ter Ordnung\grqq{} für das homogen gemachte \(f(z,s)=0\) sind. Einer birationalen Transformation von \(f(z,s)=0\) in \(F(\zeta,\sigma)=0\) entspricht eine lineare \NFolio{14}{194}Transformation der \(\varphi\), so daß es sich hier um Invarianz im projektiven Sinn handelt. Die Darstellung aller Funktionen des Körpers als rationale Funktionen der \(\varphi\) wird als \glqq{}invariante Darstellung\grqq{} in der geometrischen Theorie bezeichnet.\srcfn{1)}{Vgl. etwa \srcspaced{Brill-Noether}. 8. Abschnitt. Für algebraische Funktionen von mehr Veränderlichen ist die Frage, ob sich die Invarianz auf eine solche gegenüber linearer Transformation zurückführen läßt, nicht behandelt.}

Die \emph{lineare Schar} der \(\varphi\) oder auch der von ihnen ausgeschnittenen \glqq{}Spezialgruppen\grqq{} geht also bei jeder birationalen Transformation in sich über, ist somit allein durch den Körper charakterisiert. Sie entspricht der Differentialklasse in der arithmetischen Theorie, bei der sich die Invarianz wieder direkt in der Definition zeigt, die durch Eigenschaften in bezug auf \emph{jede} Funktion des Körpers als unabhängige Veränderliche, gegeben wird.

\par\medskip\textbf{\protect\HistoryTarget{14-6}6. Fortsetzung des Vergleichs. Singuläre Punkte.} Mit der verschiedenen Auffassung des Punktbegriffes hängt es zusammen, daß die \glqq{}singulären Punkte\grqq{} der Kurven, die in der algebraisch-geometrischen Theorie besondere Schwierigkeiten bereiten, in der Begründung der arithmetischen Theorie überhaupt nicht auftreten; und daß folglich auch die \glqq{}adjungierten Funktionen\grqq{} nicht zum Aufbau der arithmetischen Theorie erforderlich sind, wie dies in der geometrischen Theorie der Fall ist, sondern speziellen höheren Teilen der Theorie angehören. Andererseits treten in der Grundlegung der geometrischen Theorie die Verzweigungspunkte nicht auf; tatsächlich fallen diese auch bei der Darstellung der Integrale in der Aronholdschen Normalform (\srcspaced{Hensel} Nr. 27, Formel 80) heraus.

Die in 5. gegebene Definition des singulären Punktes läßt sich so fassen: \(f(z,s)=0\) (bzw. eine Kurve in einem höheren Raum) besitzt in \(z=a,s=b\) (bzw. \(z=a; s_i=b_i\)) \emph{einen singulären Punkt, wenn dies Wertesystem von mehr als einem Punkt der absoluten Riemannschen Fläche} (Punkt im arithmetischen Sinn) \emph{angenommen wird; oder in einem oder mehreren Punkten in höherer Ordnung angenommen wird.} Im letzteren Fall handelt es sich um einen Punkt des Verzweigungspolygons von \(z\) sowohl wie von \(s\); es entspricht das den \glqq{}aufeinanderfolgenden Punkten\grqq{} der geometrischen Theorie; der Punkt wird ein (höherer) Rückkehrpunkt von \(f(z,s)=0\) (bzw. der Kurve im höheren Raum).

Da sich jede beliebige Funktion \(\eta\) des Körpers nach Voraussetzung rational durch \(z\) und \(s\) darstellen läßt, entsteht wegen der Isomorphie jeder Punkt der absoluten Riemannschen Fläche, wo \(z=a,s=b\) wird, dadurch, daß jeder Funktion \(\eta\), dargestellt durch \(z\) und \(s\), ihr Wert für \(z=a,s=b\) zugeordnet wird. Damit der Punkt ein \emph{singulärer} ist, muß es also mindestens \emph{eine} \NFolio{14}{195}Funktion \(\eta\) geben, die für \(z=a,s=b\) mehrere Werte oder ein Wertsystem mehrmals annimmt. Und das kann wegen der rationalen Ausdrückbarkeit durch \(z\) und \(s\) nur dann der Fall sein, wenn in dieser Darstellung für \(z=a,s=b\) \emph{Zähler und Nenner gleichzeitig verschwinden.} Daraus folgt, daß die \emph{obige Definition identisch ist mit der üblichen, daß \(f\), \(\frac{\p f}{\p z}\) und \(\frac{\p f}{\p s}\) für \(z=a,s=b\) verschwinden. Denn} in diesem Fall ist \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) eine Funktion der angegebenen Art, die für \(z=a,s=b\) mehrwertig ist, während im entgegengesetzten Fall jede Funktion, auch wenn sie \(0/0\) wird, nur einen Wert annimmt.

Bei dem arithmetischen Punktbegriff kann der singuläre Punkt nicht auftreten, da zwei Punkte als verschieden gelten, sobald nur \emph{einer} Funktion verschiedene Wertsysteme zugeordnet sind. Aber auch bei der zur Begründung des arithmetischen Punktbegriffs dienenden Idealtheorie tritt der Begriff des singulären Punktes nicht auf dadurch, daß immer zugleich die \emph{Gesamtheit} aller ganzen Größen des Körpers betrachtet wird. Alle im Endlichen gelegenen singulären Punkte von \(F(z,\delta)=0\), wo \(\delta\) algebraisch-ganz in bezug auf \(z\) ist, werden nämlich (nach der zweiten Definition und Nr. 3 Schluß) durch das \glqq{}Doppelpunktsideal\grqq{} \(\frf\) erzeugt. Da nun nach dem Fundamentalsatz das Verzweigungsideal \(\mathfrak z\) größter gemeinsamer Teiler aller Hauptideale \(F'(\delta)\) ist, so läßt sich zu jedem Primideal \(\frp\) ein \(\delta\) angeben, daß das zugehörige \(\frf\) nicht durch \(\frp\) teilbar, und folglich, --- da \(\frf\) größter gemeinsamer Teiler von \(F'(\delta)\) und \(F'(z)\) --- mindestens eines der beiden Hauptideale \(F'(\delta)\) und \(F'(z)\) nicht durch \(\frp\) teilbar ist. Es gibt also \emph{kein Wertsystem, für das gleichzeitig alle \(F'(\delta)\) und \(F'(z)\) verschwinden}, und folglich wird das Wertsystem \(z=a,\delta_i=b_i\) nur in \emph{einem} Punkt der absoluten Riemannschen Fläche angenommen; die \emph{Gesamtheit der ganzen algebraischen Funktionen des Körpers} (die man als Kurve im Raum von unendlich vielen Dimensionen deuten kann) \emph{besitzt keinen singulären Punkt im Endlichen}; nur endliche Werte kommen aber bei der Idealtheorie in Betracht.

Aber auch die Basisfunktionen \(\omega_1\ldots\omega_n\) aller ganzen Größen besitzen keine singulären Punkte im Endlichen. Nach dem Obigen ist nämlich durch ein allen \emph{ganzen} Funktionen isomorph zugeordnetes Konstantensystem schon jeder Punkt im arithmetischen Sinn \emph{eindeutig} bestimmt. Besitzt somit eine durch irgendwelche \emph{ganze} Funktionen \(s_i\) definierte \glqq{}Raumkurve\grqq{} für \(s_i=\alpha_i\) einen singulären Punkt im Endlichen, so muß es mindestens \emph{eine ganze} Funktion \(\eta\) geben, die für \(s_i=\alpha_i\) mehrere Wertsysteme annimmt. Bedeutet nun \(\omega_1\ldots\omega_n\) eine Basis aller ganzen Größen, so entspricht wegen \(\delta=a_1\omega_1\ldots+a_n\omega_n\) mit \emph{ganzen} rationalen \(a_i\), jedem Wertsystem der \(\omega\) nur \emph{ein} \NFolio{14}{196}Wertsystem der \(\delta\); folglich kann die durch \(\omega_1\ldots\omega_n\) definierte Raumkurve keinen singulären Punkt im Endlichen besitzen; und \emph{jeder Punkt der absoluten Riemannschen Fläche}, in dem \(z\) endlich ist, ist schon \emph{eindeutig definiert durch ein den \(\omega\) isomorph zugeordnetes Konstantensystem. Die Basisfunktionen sind gerade die Funktionen \(\eta\), die für \(s_i=\alpha_i\) mehrwertig werden.} Durch die Einführung der Basis der ganzen Größen, etwa an Stelle einer Basis \(1,\delta\ldots\delta^{n-1}\), wird also die Schwierigkeit der singulären Punkte umgangen.

In der geometrischen Theorie wird die Aufgabe, alle Punkte der absoluten Riemannschen Fläche eindeutig zu erzeugen --- allgemeiner alle Funktionen zu bilden, die in gegebenen Punkten unendlich werden --- vermöge der adjungierten Formen und ihrer Quotienten, geleistet. Eine Form \(\psi\) heißt dabei adjungiert, wenn \(\psi=0\) in jedem \(i\)-fachen Punkt der Grundkurve \(f(z,s)=0\) mindestens einen \((i-1)\)fachen Punkt besitzt; ein höherer singulärer Punkt ist dabei erst in gewöhnliche vielfache Punkte aufzulösen. Daß für \emph{die allgemeinste Funktion \(\eta=\frac{\psi}{\chi}\) in einem singulären Punkt von \(f(z,s)=0\) Zähler und Nenner überhaupt verschwinden müssen}, wurde oben gezeigt; daß sie adjungiert sein müssen, zeigt die Betrachtung der überall endlichen Differentiale. Daß umgekehrt die Bedingungen des Adjungiertseins zur Bildung der allgemeinsten Funktion auch hinreichend ist, zeigt der \glqq{}Restsatz\grqq{}, auf den noch näher eingegangen werden wird. Die adjungierten Funktionen vertreten also die Stelle der Basisfunktionen der arithmetischen Theorie.

Arithmetisch entspricht einer \emph{adjungierten Form} der Zähler einer durch das \emph{\glqq{}Doppelpunktsideal\grqq{} \(\frf\) teilbaren Funktion} des Körpers, sobald man die singulären Punkte --- was durch Transformation immer erreichbar --- alle im Endlichen gelegen annimmt. Daraus zeigt sich formal die \emph{Darstellung der Basisgrößen \(\omega_1\ldots\omega_n\) als Quotienten adjungierter Formen}, und daraus der \emph{Zusammenhang der verschiedenen Darstellungsweisen} wie folgt:

Bedeutet \(R(z)\) die Substitutionsdeterminante einer Basis \(1,\delta\ldots\delta^{n-1}\) in eine Basis \(\omega_1\ldots\omega_n\), so drückt sich umgekehrt jedes \(\omega\) als Quotient einer ganzen Funktion von \(z\) und \(\delta\) durch \(R(z)\) aus; \(\omega_i=\frac{G_i(z,\delta)}{R(z)}\). Da also \(R(z)\omega_i\) dem aus \(\delta\) abgeleiteten Ringe angehört, so ist nach der Definition des Führers \(R(z)\) durch \(\frf\) teilbar [aus \((R(z))^2=\operatorname{Norm}\frf\) folgt diese Teilbarkeit nur für \((R(z))^2\)]. Da nun \(\omega_i\) als ganze Funktion für alle endlichen \(z\) endlich bleibt, muß auch die Zählerfunktion \(G_i(z,\delta)\) durch \(\frf\) teilbar sein; \emph{Zähler und Nenner aller \(\omega_i\) sind also adjungiert.} \NFolio{14}{197}Aus dieser Darstellung der \(\omega\) folgt aber die Darstellung aller Funktionen des Körpers durch Quotienten adjungierter.

Nach dem Vorangehenden läßt sich die \emph{geometrische Theorie} charakterisieren als die \emph{Theorie des aus einer Größe \(\delta\) abgeleiteten Ringes} (Ordnung), im Gegensatz zu der \emph{alle} ganzen Größen gleichzeitig betrachtenden arithmetischen Theorie. So ist es klar, daß der Führer des Ringes --- die singulären Punkte --- eine entscheidende Rolle spielt. Es lassen sich noch weitere Analogien zwischen der arithmetischen Theorie der Ringe (Ordnungen) und der geometrischen Theorie angeben. So zählt die geometrische Theorie die bei dem Schnitt mit adjungierten Kurven in die singulären Punkte fallenden Schnittpunkte nirgends mit, sondern betrachtet nur die davon verschiedenen Punktgruppen. Dem entspricht, daß \srcspaced{Dedekind}\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers. (Festschrift Braunschweig 1877); § 3---5. (Die in diesen Paragraphen für algebraische Zahlen ausgesprochenen Sätze gelten wörtlich für algebraische Funktionen einer Veränderlichen.)} nur solche Ringideale betrachtet, die zu dem Führerideal \(\frf\) teilerfremd sind, und für diesen Bereich von Idealen alle Teilbarkeitsgesetze, einschließlich der eindeutigen Zerlegbarkeit in Primideale, aufstellt.

Auch der der geometrischen Theorie zugrunde liegende \glqq{}Fundamentalsatz der algebraischen Funktionen\grqq{}\srcfn{2)}{M. \srcspaced{Noether}, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. Bd. 6 (1873).}, oder wenigstens eine unmittelbare Folge davon, findet in gewissem Sinn ein Analogon in der arithmetischen Theorie der Ringe. Dieser Satz gibt die Bedingungen an für eine Darstellbarkeit:
\[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\]
wo alle auftretenden Größen ganz rational in \(s,z\) sind (allgemeiner ganz und homogen in \(x_1x_2x_3\)). Aus diesen Bedingungen folgt\srcfn{3)}{\srcspaced{Brill-Noether}, Nr. 55.}, daß vermöge \(f(z,s)=0\) der Quotient \(\frac{\psi}{\varphi}\) stets dann gleich einer ganzen rationalen Funktion \(B(z,s)\) wird, wenn er zu \(f\) adjungiert ist. Dem entspricht der Satz aus Nr. 3, der all diesen Vergleichen zugrunde liegt, daß der Führer \(\frf\) eines aus \(\delta\) abgeleiteten Ringes gleich dem Doppelpunktsideal von \(f(z,\delta)=0\) ist. Denn nach der Definition des Führers gehört jede durch \(\frf\) teilbare algebraische ganze Größe dem Ring an, ist also ganz und rational durch \(z\) und \(\delta\) darstellbar; während der erwähnte Satz aussagt daß eine solche Größe eine adjungierte Funktion ist.\srcfn{4)}{Es ist hier im Anschluß an \srcspaced{Dedekind} stets die Voraussetzung gemacht daß \(\delta\) eine \emph{ganze} algebraische Größe (was durch Transformation stets erreichbar). Den der Geometrie genauer entsprechenden Fall \(f(z,s)=0\), wo \(s\) auch algebraisch gebrochen von \(z\) abhängen kann, behandeln \srcspaced{Hensel-Landsberg}; vgl. \srcspaced{Hensel} Nr. 26 u 29.}

\par\medskip\textbf{\protect\HistoryTarget{14-7}7. Vergleich zwischen Restsatz und Sätzen der Idealtheorie.} Die eben erwähnte Folgerung des \glqq{}Fundamentalsatzes der algebraischen Funktionen\grqq{} führt in der geometrischen Theorie direkt zum \glqq{}Restsatz\grqq{}, \NFolio{14}{198}und damit zu der Grundlage, auf der die ganze geometrische Theorie sich aufbaut. In gewisser Hinsicht hat aber der Restsatz wieder elementareren Charakter als die übrigen Grundlagen, insofern als er sich arithmetisch als direkte Folgerung der eindeutigen Zerlegbarkeit der Ideale in Primideale oder vielmehr der diesem Zerlegungssatz zugrunde liegenden Tatsachen, aussprechen läßt, also nicht auf der höheren Theorie der Ringe beruht. Zu dieser arithmetischen Fassung wird man so geführt:

Die Grundkurve \(f(z,\delta)=0\) sei so angenommen --- was durch lineargebrochene Transformation der Variabeln stets erreichbar --- daß die singulären Punkte sowohl wie die endlich vielen, in Betracht kommenden Punktgruppen im Endlichen gelegen sind; und daß ferner \(\delta\) algebraisch-ganz von \(z\) abhängt, was durch eine nachträgliche, in den Variabeln ganze lineare Transformation, stets erreichbar ist. Dann entspricht einem Primideal \(\frp\), das einen Punkt \(P\) der absoluten Riemannschen Fläche erzeugt, wo \(z=a,\delta=b\) wird, der Punkt \(z=a,\delta=b\) von \(f(z,\delta)=0\); allgemeiner erzeugt ein Ideal \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) die Punktgruppe, die aus den Punkten \(z=a_i,\delta=b_i\) in der entsprechenden Vielfachheit besteht; und alle im Endlichen gelegenen Punkte von \(f(z,\delta)=0\) werden so erzeugt. Da in einem Punkt \(P\) alle durch \(\frp\) teilbaren Funktionen \(g_1,g_2\ldots\) verschwinden, und da umgekehrt diese Gesamtheit von Funktionen \(g\) das Ideal \(\frp\) erzeugt, so wird der entsprechende Punkt auf \(f\) der Schnitt von \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\) mit \(f=0\); das gleiche gilt für die einem Ideal \(\fra\) entsprechende Punktgruppe; und zwar genügen nach dem Satz, daß jedes Ideal größter gemeinsamer Teiler von zwei Hauptidealen ist, stets zwei solcher Kurven zum Ausschneiden einer Punktgruppe. Insbesondere wird die einem Hauptideal entsprechende Punktgruppe durch \emph{eine} Kurve \(g(z,\delta)=0\) ausgeschnitten und umgekehrt; das Hauptideal entspricht dem vollständigen Schnitt.

Zwei Punktgruppen \(A\) und \(B\) werden in der geometrischen Theorie \emph{korresidual} genannt, wenn sie sich mit derselben Punktgruppe \(R\) zu einem vollen Schnitt ergänzen. Werden diese Punktgruppen bzw. durch die Ideale \(\fra,\frb,\frr\) erzeugt, so besteht also zwischen diesen Idealen die Beziehung: \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\), die zeigt, daß die Ideale \(\fra\) und \(\frb\) \emph{äquivalent} sind. Umgekehrt folgt aus der Äquivalenz zweier Ideale: \(\fra=\eta\frb\), stets diese Beziehung auf Grund des Satzes, daß jedes Ideal sich durch \NFolio{14}{199}Multiplikation mit einem andern in ein Hauptideal verwandeln läßt\srcfn{1)}{Vgl. \srcspaced{Dedekind}, Zahlentheorie § 181; ist nämlich \(\frr\) so gewählt, daß \(\fra\frr\) gleich einem Hauptideal \((\alpha)\) wird, so kommt \(\frb\frr=\eta^{-1}\cdot(\alpha)\); und da \(\frb\frr\) nur ganze Größen enthält, gilt dies auch für \(\eta^{-1}\cdot(\alpha)\), das also auch ein Hauptideal \((\beta)\) wird.}; \emph{äquivalente Ideale und korresiduale Punktgruppen sind also identische Begriffe.}

Der \emph{Restsatz} sagt nun aus: \emph{Sind \(A\) und \(B\) korresidual, so lassen sie sich durch adjungierte Kurven mit gleichem Rest (außerhalb der singulären Punkte) ausschneiden.} Da die Null- und Unendlichkeitspunkte einer Funktion immer korresidual sind, ist damit zugleich bewiesen, daß die allgemeinsten Funktionen des Körpers als Quotienten adjungierter Formen darstellbar sind. In der Sprache der Idealtheorie kommt der Restsatz einfach daraus hinaus, daß neben \(\fra\) und \(\frb\) auch \(\fra\frf\) und \(\frb\frf\) äquivalent sind; wo \(\frf\) das Doppelpunktsideal bedeutet. Denn dann existiert nach dem obigen stets ein Ideal \(\frm\), so daß \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) Hauptideale werden; \(\alpha=0\) und \(\beta=0\) sind die adjungierten Kurven, die die Punktgruppen \(A\) und \(B\) bzw. deren von den singulären Punkten verschiedenen Teilgruppen \(A'\) und \(B'\) ausschneiden.\srcfn{2)}{Ist \(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\), wo \(\fra_1,\frb_1,\frf_1\) teilerfremd; so werden schon \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) Hauptideale; wo \(\mathfrak n\) zu \(\frf\) teilerfremd. Denn jedes Ideal läßt sich in ein Hauptideal verwandeln durch Multiplikation mit einem Ideal, das zu einem gegebenen teilerfremd ist (D.-W. S. 214; oder Zahlentheorie, § 178, Satz XI.)} Der Beweis des Restsatzes liegt also arithmetisch in der Möglichkeit, den Primidealen Punkte zuzuordnen, und in dem Nachweis, daß äquivalente Ideale sich durch Multiplikation mit ein und demselben Ideal in ein Hauptideal verwandeln lassen.

Korresiduale Punktgruppen brauchen nicht aus der gleichen Anzahl von Punkten zu bestehen; ebenso wie äquivalente Ideale nicht gleichen Grades zu sein brauchen. So sind etwa alle Hauptideale äquivalent, alle durch vollen Schnitt erzeugten Punktgruppen korresidual. Dieser Unterschied gegenüber äquivalenten Polygonen (Divisoren)\srcfn{3)}{Ein Polygon \(A\) besteht aus endlich vielen Punkten der absoluten Riemannschen Fläche; zwei Polygone \(A\) und \(B\) heißen äquivalent, wenn sie die Null- und Unendlichkeitspunkte einer Funktion \(\eta\) sind; \(\eta\) läßt dann die Darstellung durch Polygonquotienten \(\eta=\frac{A}{B}\) zu. (D.-W. § 17 u. 18.)} erklärt sich daraus, daß diejenigen Punkte, in denen \(z\) unendlich wird, nicht durch Primideale in \(z\) erzeugt werden. In der Darstellung einer Funktion als Idealbruch; \(\eta=\frac{\fra}{\frb}\), die die Äquivalenz von \(\fra\) und \(\frb\) aussagt, treten also die Null- oder Unendlichkeitsstellen von \(\eta\), wo \(z\) unendlich wird, nicht in Erscheinung. So wird etwa das Hauptideal \((\alpha)\) \NFolio{14}{200}das Produkt der Primideale, die den \emph{Nullstellen} der ganzen Funktion \(\alpha\) entsprechen; die Unendlichkeitsstellen von \(\alpha\) treten nicht auf, da \(\alpha\) nur in Punkten unendlich wird, wo \(z\) unendlich wird. Insofern ist die Idealtheorie das genaue Analogon zur \emph{Formentheorie} in der geometrischen Theorie, bei der es auch nur Nullstellen und keine Unendlichkeitsstellen gibt.

Der Übergang von den Formen zu den Funktionen geschieht im geometrischen durch Quotientenbildung von Formen gleicher Ordnung; dem entspricht im arithmetischen der Übergang von den Idealklassen zu den invariant definierten Polygon-(Divisoren)-Klassen. Denn da hier keine Veränderliche mehr ausgezeichnet ist, gibt die Darstellung einer Funktion durch Polygonquotienten \emph{alle} Null- und Unendlichkeitsstellen an. Das Verhältnis von Idealklasse (Klasse korresidualer Punktgruppen) zur Polygonklasse ist das folgende: Sind \(\mA\) und \(\mB\) die durch die Ideale \(\fra\) und \(\frb\) erzeugten Polygone; \(\mN\) das Polygon der Punkte, wo \(z\) unendlich wird (das Nennerpolygon von \(z\) und der ganzen Funktionen von \(z\)), so folgt aus der Äquivalenz von \(\fra\) und \(\frb\) die von \(\mA\) und \(\mB\) dann und nur dann, wenn \(\fra\) und \(\frb\) gleichen Grades sind; allgemein folgt daraus nur die Äquivalenz von \(\mA\mN^\varrho\) mit \(\mB\mN^\sigma\) \((\varrho\ne\sigma)\). Die Einteilung der Ideale (bzw. der korresidualen Punktgruppen) in Klassen ist also eine Zusammenfassung von unendlich vielen Polygonklassen zu einer Klasse, läßt sich auch auffassen als eine Einteilung der Polygone in Klassen modulo einer Potenz von \(\mN\).\srcfn{1)}{\srcspaced{Hensel-Landsberg}, 25. Vorlesung, S. 438. --- Stellt man die beiden Variabeln \(z\) und \(s\) durch Polygonquotienten dar, so läßt sich das auffassen als binäres Homogenisieren jeder dieser Variabeln; wählt man insbesondere \(z\) und \(s\) so, daß sie dasselbe Nennerpolygon besitzen, so entsteht das in der Geometrie übliche ternäre Homogenisieren.}

Der Restsatz für den Fall korresidualer Punktgruppen, die aus verschieden vielen Punkten bestehen, tritt nur in rein geometrischen Fragen auf. Bei der Anwendung auf die algebraischen Funktionen tritt tatsächlich nur der den Polygonklassen entsprechende Fall von korresidualen Punkten gleicher Anzahl auf. Die durch eine Punktgruppe erzeugte \glqq{}lineare Vollschar\grqq{}, d. h. die Gesamtheit der dieser Punktgruppe korresidualen Punktgruppen von gleicher Anzahl von Punkten, entspricht genau der durch das entsprechende Polygon erzeugten Polygonklasse; auch die Begriffe \glqq{}Summe zweier Vollscharen\grqq{} und \glqq{}Produkt zweier Polygonklassen\grqq{} decken sich. Daß eine solche Vollschar nur endlich viele linear-unabhängige Punktgruppen enthält, ist eine direkte Folge des Restsatzes, der die Dimension der Schar (die Anzahl der linear-unabhängigen Punktgruppen) auf die Dimension aller adjungierten \NFolio{14}{201}Kurven einer beliebigen, aber festen Ordnung, die durch die Restgruppe gehen, zurückführt. Um zu der wirklichen Bestimmung dieser Dimension, dem Riemann-Rochschen Satz, zu gelangen, folgert die geometrische Theorie aus dem Restsatz erst den \glqq{}Reduktionssatz\grqq{} (Satz über die festen Punkte)\srcfn{1)}{\srcspaced{Brill-Noether}, Nr. 58.}; und daraus den Riemann-Rochschen Satz.

Ganz entsprechend zeigt die arithmetische Theorie, daß jede Klasse von Polygonen von endlicher Dimension ist, und bestimmt deren Dimension durch eine spezielle Basis der ganzen Größen, eine normale Basis, die vermöge des komplementären Moduls definiert ist; erhält so den Riemann-Rochschen Satz als Folgerung des Zusammenhangs des komplementären Moduls mit dem Verzweigungspolygon. Dabei tritt in der Darstellung von D.-W. auch der Reduktionssatz auf\srcfn{2)}{D.-W., § 30, Nr. 2.}, allerdings nicht als Grundlage wie in der geometrischen Theorie. Infolge des in Nr. 6 erwähnten Entsprechens von Basis und adjungierten Funktionen läßt sich also auch hier ein gewisses Entsprechen der Hilfsmittel bei den Theorien konstatieren. Zusammenfassend läßt sich sagen, daß die Begriffsbildungen in den beiden Theorien sich im wesentlichen decken, wenn sie auch, abgesehen von der Formulierung, in der Anordnung abweichen. Entstanden sind die beiden Theorien unabhängig voneinander, die geometrische um ein Jahrzehnt früher. Es sei noch bemerkt, daß der Riemann-Rochsche Satz ursprünglich, bei \srcspaced{Riemann} und \srcspaced{Roch} und auch bei \srcspaced{Weierstraß}, als Rangsatz auftritt; es handelt sich um den Rang der Matrix \((\varphi_i(x_\varkappa))\), wo die \(\varphi\) die \(p\) adjungierten Kurven \(n-3\)ter Ordnung durchlaufen; die \(x\) die Punkte der Restgruppe.

\par\medskip\textbf{\protect\HistoryTarget{14-8}8. Transzendente Fragen bei algebraischen Funktionen und algebraischen Zahlen.} Auf Analogien zwischen transzendenten Fragestellungen bei algebraischen Funktionen und algebraischen Zahlen hat besonders \srcspaced{Hilbert} hingewiesen\srcfn{3)}{Mathematische Probleme, Problem 12. (Göttinger Nachrichten 1900).}; es handelt sich wesentlich um Existenzfragen. So entspricht der Riemannschen Fragestellung nach der Existenz einer algebraischen Funktion bei gegebener Riemannschen Fläche (also auch bei gegebenen Verzweigungspunkten) die Frage nach der Existenz algebraischer Zahlkörper mit vorgeschriebener Gruppe und Diskriminante.\srcfn{4)}{Die dadurch nahegelegte Behandlung der algebraischen Funktionen von der Gruppe aus hat R. \srcspaced{König} als Spezialfall von allgemeineren Fragestellungen durchgeführt; vgl. besonders: Riemannsche Funktionen- und Differentialsysteme in der Ebene (J. f. M. Bd. 148) und Math. Ann. 78, 79. An Stelle des algebraischen Körpers tritt bei \srcspaced{König} ein spezieller endlicher Modul in bezug auf \(K(z)\); es besteht nur \glqq{}Klasseneigenschaft\grqq{}.} Während aber im Fall der algebraischen Funktionen der Existenzbeweis sich allgemein führen läßt, ist er im Bereich der algebraischen Zahlkörper nur für spezielle Grundkörper (rationale \NFolio{14}{202}Zahlen, quadratische Zahlkörper) und nur für Abelsche Gruppen gelungen.\srcfn{1)}{Nur der einfache Fall der bei den Gleichungen dritten und vierten Grades auftretenden Gruppen und einiger ganz spezieller Gruppen bei Gleichungen 8. Grades läßt sich für beliebige Grundkörper erledigen: G. \srcspaced{Bucht}, Über einige algebraische Körper 8. Grades (Arkiv f. Math., Astron. och Physik, Bd. 6. Nr. 30.) Vgl. auch E. \srcspaced{Noether}, Gleichungen mit vorgeschriebener Gruppe und die dort zitierte Diss. \srcspaced{Seidelmann}. (Math. Ann. 78).} Es handelt sich um den Kroneckerschen Satz, daß jeder Abelsche Zahlkörper im Bereich der rationalen Zahlen sich aus Körpern von Einheitswurzeln zusammensetzen läßt, und um die entsprechenden Sätze von \srcspaced{Fuëter}\srcfn{2)}{Math. Ann. 75.} und \srcspaced{Hecke}\srcfn{3)}{Math. Ann. 76.} für relativ Abelsche Zahlkörper. Die gesuchten Zahlkörper werden also durch ein transzendentes Mittel, Exponentialfunktion, Modulfunktionen, wirklich geliefert; im Gegensatz zu dem reinen Existenzbeweis bei den algebraischen Funktionen.

Dem Existenzbeweis der algebraischen Funktionen geht die Existenz der überall endlichen Integrale voraus. Ein Analogon dazu ist die Existenz der in bezug auf eine Primzahl \(l\) definierten \glqq{}singulären Primärzahlen\grqq{} eines algebraischen Zahlkörpers, deren \(l\)-te Wurzeln relativ unverzweigt sind und die ersten Bausteine zum Klassenkörper liefern.\srcfn{4)}{\srcspaced{Furtwängler}, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67 und 72.} Dieser Existenzbeweis wird mit wesentlicher Hilfe des Satzes geführt, daß es im Zahlkörper stets Primideale mit vorgeschriebenen Restcharakteren gibt; dieser Satz kann also als Analogon zum Randwertproblem gelten, auf dem die Existenz der überall endlichen Integrale beruht.

Die überall endlichen Integrale liefern ein transzendentes Kriterium zur Bestimmung, ob zwei Polygone derselben Klasse angehören (zwei Punktgruppen von gleicher Anzahl korresidual sind), und zwar durch das Abelsche Theorem, das aussagt, daß die Integrale erster Gattung, erstreckt über \glqq{}korresiduale Wege\grqq{}, verschwinden; oder das entsprechende Differentialtheorem mit seiner Umkehrung.\srcfn{5)}{Vgl. etwa die Fassung bei M. \srcspaced{Noether} (Ann. 37). Da der Restsatz historisch aus dem Abelschen Theorem erwachsen ist, spricht die geometrische Theorie von der \glqq{}Summe\grqq{} von Punktgruppen und linearen Scharen, in Anlehnung an die Integralsummen; im Gegensatz zu dem \glqq{}Produkt\grqq{} der Klassen in der arithmetischen Theorie.}

Als Analogon des Abelschen Theorems für algebraische Zahlkörper hat das \glqq{}Reziprozitätsgesetz für \(l\)-te Potenzreste\grqq{} zu gelten, das für den Körper selbst oder wenigstens für einen geeigneten Oberkörper ein \NFolio{14}{203}Kriterium gibt, daß zwei Ideale zu derselben Klasse gehören. Sein Inhalt läßt sich auch so fassen, daß in diesem Oberkörper die singulären Primärzahlen in bezug auf alle Ideale derselben Klasse denselben Restcharakter haben. Diese letztere Tatsache gilt auch im Körper selbst, deckt sich aber dort nicht mit dem Reziprozitätsgesetz.\srcfn{1)}{\srcspaced{Furtwängler}, a. a. O. Annalen 67, (vgl. die Einleitung).}

Schließlich liefert die Henselsche Theorie der \(p\)-adischen Zahlen das Analogon zur Potenzreihenentwicklung der algebraischen Funktionen, wofür auf den Henselschen Bericht verwiesen sei.

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\PaperStart{15}{1919}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}\NFolio{15}{138}
\setcounter{footnote}{0}
\Example{5}
\begin{center}
{\Large\bfseries 15. Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen.}\par
\vspace{1em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1919, S. 138--156
\end{center}

\vspace{6em}
\begin{center}
Von\par
\vspace{0.5em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Vorgelegt von F. Klein in der Sitzung vom 27. März 1919.
\end{center}

\makeatletter\tagsleft@true\makeatother

Im folgenden wird, als Erweiterung des bekannten Endlichkeitssatzes, der Satz bewiesen:
\srcspaced{Alle ganzen ganzzahligen Invarianten eines binären Grundformensystems sind ganze rationale, ganzzahlige Funktionen einer endlichen Anzahl unter ihnen.}
Dabei ist wie üblich, unter \glqq Invariante\grqq{} immer eine ganze rationale Invariante einer Grundform oder eines Grundformensystems zu verstehen, und zwar eine Invariante gegenüber der durch die Gruppe aller linearen Transformationen induzierten Koeffiziententransformation.

Der Beweis beruht auf einer Ganzzahligkeits-Verschärfung des Mertens-Hilbertschen Endlichkeitsbeweises\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889; D. Hilbert, \emph{Math. Ann.} Bd. 33 (1889) [datiert März 1888]. Die beiden, unabhängig von einander im Anschluß an Mertens, Crelle Bd. 100 entstandenen Beweise stimmen inhaltlich überein.}.
Dieser Endlichkeitsbeweis läßt sich so charakterisieren: Man zerlegt die Grundformen in ihre Linearfaktoren --- präziser ausgedrückt: man ordnet jeder Grundform ein Produkt von Linearformen zu ---, wodurch jede Invariante \(I\) in eine Invariante dieser Linearformen, also in eine Funktion der homogen gemachten Wurzeln übergeht. Diese Funktion hat drei Bedingungen zu genügen: 1) Der Bedingung der Invarianz, 2) Gewichtsbedingungen, 3) Symmetriebedingungen. Die Bedingungen 2) und 3) sind notwendig, damit \(I\) ganz und rational in den Koeffizienten der Grundformen wird. Der Bedingung 1) \NFolio{15}{139}wird dadurch genügt, daß \(I\) als ganze rationale Funktion der Determinanten der Linearformen dargestellt wird; der Bedingung 2) dadurch, daß statt der einzelnen Determinanten gewisse ihrer Potenzprodukte als neue Argumente genommen werden. Die Bedingung 3) sagt jetzt einfach aus, daß \(I\) eine ganze rationale, symmetrische Funktion von Größenreihen wird, und daß umgekehrt jede solche symmetrische Funktion von Größenreihen eine Invariante der Grundformen wird. \srcspaced{Die symmetrischen Elementarfunktionen dieser Größenreihen ergeben also das vollständige System.}

Betrachtet man nun nur ganzzahlige Invarianten, so läßt sich der Bedingung 1) ebenso wie oben genügen, sobald für Invarianten von Linearformen der schärfere Satz bewiesen ist, daß \srcspaced{alle ganzzahligen Invarianten binärer Linearformen ganze ganzzahlige Funktionen der Determinanten dieser Linearformen sind}. Daß dies tatsächlich zutrifft, zeige ich in § 3, und zwar in der Fassung, daß die Gesamtheit aller modulo irgend einer Primzahl zwischen diesen Determinanten bestehenden Relationen übereinstimmt mit der Gesamtheit aller identischen Relationen; daß also der diesen Relationen entsprechende Modul ein Primmodul modulo jeder Primzahl bleibt. Dieser Nachweis geschieht durch Normierung der Restklassen inbezug auf den Modul der quadratischen Formen, die den quadratischen Relationen zwischen den Determinanten entsprechen; diese quadratischen Formen ergeben sich dabei als ganzzahlige Basis des Moduls, und zwar modulo jeder Primzahl; während sie bisher nur unter Vernachlässigung der Ganzzahligkeit als Modulbasis bekannt waren.

Um der Bedingung 2) zu genügen, ist keine Abänderung nötig, da die Einführung der Potenzprodukte die Zahlkoeffizienten nicht beeinflußt. Die Bedingung 3) sagt jetzt aus, daß \(n_1!\ldots n_\mu! I\) (wo \(n_1,\ldots n_\mu\) die Gradzahlen der einzelnen Grundformen bedeuten) eine ganzzahlige symmetrische Funktion von Größenreihen wird, und daß umgekehrt jede ganzzahlige symmetrische Funktion dieser Reihen eine ganzzahlige Invariante wird. Nun besitzen aber, wie sich leicht zeigen läßt, diese ganzzahligen symmetrischen Funktionen von Reihen eine ganzzahlige Basis, zu der allerdings die Elementarfunktionen nicht mehr ausreichen. Die Anwendung des Hilbertschen Theorems von der ganzzahligen Modulbasis ergibt daraus auch für die \(I\) selbst eine ganzzahlige Basis.

§ 1 stellt die den Bedingungen 1), 2), 3) entsprechenden speziellen Endlichkeitssätze zusammen, woraus dann in § 2 der Endlichkeitsbeweis folgt. Die der Bedingung 3) entsprechenden speziellen Endlichkeitssätze ergeben zugleich die \srcspaced{Endlichkeit der ganzzahligen Invarianten endlicher Gruppen ganzzahliger oder algebraisch-ganzzahliger Substitutionen}, wie in § 4 noch kurz ausgeführt wird.

\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§ 1. Spezielle Endlichkeitssätze.}\end{center}\nopagebreak[4]\par\smallskip

Ich \NFolio{15}{140}schicke die folgenden speziellen Endlichkeitssätze voraus, die dazu dienen werden, den in der Einleitung erwähnten Bedingungen der Invarianz, des Gewichts und der Symmetrie zu genügen:

\textbf{I.} \srcspaced{Jede ganzzahlige Invariante eines Systems binärer Linearformen ist eine ganze rationale, ganzzahlige Funktion der Determinanten dieser Linearformen} (der Beweis wird in § 3 erbracht werden).

\textbf{II.} \srcspaced{Jedes System \(\frS\) von Potenzprodukten von \(n\) Variabeln mit nichtnegativen Exponenten, das neben irgend zwei Potenzprodukten \(f\) und \(g\) auch deren Quotienten enthält, sobald dieser Quotient ganz in den Variabeln ist, besitzt eine endliche multiplikative Basis \(f_1,\ldots,f_k\) von Funktionen aus \(\frS\), derart daß für jedes \(f\) aus \(\frS\) eine Darstellung gilt: \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\), mit nicht-negativen Exponenten \(\lambda_1,\ldots,\lambda_k\).}

Nach dem Hilbertschen Satz von der Modulbasis existiert nämlich eine endliche Anzahl von Funktionen aus \(\frS\): \(f_1,\ldots,f_k\), die sämtlich die \(x\) wirklich enthalten, derart daß jedes nicht-konstante \(f\) aus \(\frS\) dem daraus abgeleiteten Modul angehört: \(f\equiv0\modu{(f_1,\ldots,f_k)}\).
Daraus folgt, daß zu jedem \(f=x_1^{i_1}\cdots x_n^{i_n}\) mindestens ein \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) existiert derart daß \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\). In der Darstellung:
\[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\]
\srcfntext{1)}{Diese Darstellung läßt sich auch direkt beweisen, und daraus folgt dann umgekehrt wieder der Hilbertsche Satz: vergl. P. Gordan: Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899. Ein anderer direkter Beweis dieser Darstellung, aus der dann auch Satz II abgeleitet wird, bei A. Ostrowski: Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen (\emph{Math. Ann.} 78, 1916) § 2,1 und § 3,2. Der in § 2 benutzte Spezialfall von Satz II, wo die Exponenten alle nichtnegativen Lösungen eines Diophantischen Gleichungssystems durchlaufen, findet sich schon bei Gordan-Kerschensteiner: \emph{Vorlesungen über Invariantentheorie}, Bd. I, S. 199.}
gehört nach Voraussetzung \(A\) zu \(\frS\), hat aber niedrigeren Grad in den Variabeln \NFolio{15}{141}als \(f\), so daß durch endlich oftmalige Wiederholung der Schlußweise die Behauptung folgt (damit die Darstellung auch noch für \(f=1\) gilt, sind nur alle Exponenten \(\lambda\) gleich Null zu setzen).

\textbf{III.} \srcspaced{Alle ganzen ganzzahligen symmetrischen Funktionen von \(n\) Größenreihen sind ganze, ganzzahlige Funktionen einer endlichen Anzahl unter ihnen.}

Denn bezeichnen \(\tau_1(x),\ldots,\tau_n(x)\) die elementaren symmetrischen Funktionen der Unbestimmten \(x_1,\ldots,x_n\), so gilt für jeden Exponenten \(k\) eine Identität:
\[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\]
wo \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) ganze, ganzzahlige Funktionen der \(\tau(x)\) bedeuten. Es seien nun \(x_i,y_i,\ldots,z_i\) die Elemente der \(i\)-ten Reihe; dann werden vermöge dieser Identitäten und entsprechender für die \(y,\ldots,z\) alle speziellen (einförmigen) symmetrischen Funktionen:
\[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\]
ganze ganzzahlige Funktionen der endlich vielen:
\[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n;\;0\le b<n;\;\ldots\;0\le c<n)
\]
und der elementaren symmetrischen Funktionen \(\tau(x),\tau(y),\ldots,\tau(z)\).\srcfn{1)}{Hilbert nimmt a. a. O. anstelle der \(\tau(x),\ldots,\tau(z)\) die Potenzsummen in die Basis auf, wodurch auch diese nur aus einförmigen Funktionen besteht, aber die Ganzzahligkeit der Darstellung verloren geht.}
Hat man den im folgenden nicht auftretenden Fall der allgemeinsten symmetrischen Funktionen der \(n\) Reihen, so zeigt sich ebenso, daß die Funktionen
\[
\begin{gathered}
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
        \\
        (0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots\;0\le c_\lambda<n),
\end{gathered}
\]
wo \(i_1,i_2,\ldots,i_n\) alle Permutationen durchläuft, zusammen mit den \(\tau(x),\tau(y),\ldots,\tau(z)\) eine ganzzahlige Basis bilden.

\textbf{IV.} \srcspaced{Es seien \(F_1(x),\ldots,F_k(x)\) ganze ganzzahlige Funktionen von \(x_1,\ldots,x_n\); \(a\) eine feste ganze Zahl. Dann sind alle Funktionen \(\frac{G(F)}{a}\), wo \(G\) eine ganze ganzzahlige Funktion bedeutet, die ganzzahlig in den \(x\) werden, ganze ganzzahlige Funktionen einer endlichen Anzahl unter ihnen.}

Denn nach dem Hilbertschen Satz von der ganzzahligen Modulbasis \NFolio{15}{142}gilt für jedes solche \(\frac{G(F)}{a}\) eine Darstellung:
\[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\]
wo \(A_1,\ldots,A_\varrho\) ganze ganzzahlige Funktionen der \(F\) bedeuten, und \(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) zum System gehören. Die Funktionen
\[
        F_1=\frac{aF_1}{a};\ldots;F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\]
bilden also die gewünschte Basis.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§ 2. Endlichkeit der ganzzahligen binären Invarianten.}\end{center}\nopagebreak[4]\par\smallskip

Es seien \(x,y\) binäre Veränderliche, die einer Transformation mit unbestimmten Koeffizienten
\srcnumdisplay[3.6em]{(1)}{%
        x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y'
}
unterworfen werden; \(f\) eine binäre Grundform, deren Koeffizienten Unbestimmte seien. Dann gilt vermöge (1):
\srcnumdisplay[3.6em]{(2)}{%
        f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
}
Unter einer ganzzahligen Invariante von \(f\) versteht man bekanntlich eine ganze ganzzahlige Funktion \(I(a)\), derart daß
\srcnumdisplay[3.6em]{(3)}{%
        I(a')=|s_{ik}|^\varrho I(a),\qquad \text{(identisch in \(a,s_{ik}\))}\srcfnmark{1)};
}
\srcfntext{1)}{Schreibt man, wie vielfach in der Invariantentheorie üblich, \(f\) mit Binomialkoeffizienten: \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\), so wird der Bereich aller ganzzahligen Invarianten \(I(b)\) gegenüber dem der \(I(a)\) erweitert, und die angewandten Endlichkeitsschlüsse versagen; \(I(b)\) wird keine ganzzahlige Funktion der Wurzeln mehr.}
entsprechend sind die ganzzahligen Invarianten eines Grundformensystems zu definieren, wobei noch die Homogenität in den Koeffizienten der einzelnen Grundformen mit in die Definition aufgenommen werden kann, da aus solchen einzeln-homogenen Invarianten sich die übrigen ganzzahlig-linear zusammensetzen lassen.

Ich betrachte nun neben (2) noch eine \emph{spezielle} binäre Form \(g\), nämlich das Produkt von \(n\) Linearformen, deren Koeffizienten wieder \emph{Unbestimmte} seien:
\srcnumdisplay[3.6em]{(4)}{%
\begin{aligned}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n(\alpha,\beta)y^n\notag\\
         &=(\alpha'_1x'+\beta'_1y')(\alpha'_2x'+\beta'_2y')\cdots(\alpha'_nx'+\beta'_ny')\notag\\
         &=\sigma'_0x'^n+\sigma'_1x'^{\,n-1}y'+\cdots+\sigma'_ny'^n,
\end{aligned}
}
wo also \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) die homogen gemachten symmetrischen \NFolio{15}{143}Elementarfunktionen bedeuten, und die transformierten Koeffizienten \(\sigma'_i\) gleich \(\sigma_i(\alpha',\beta')\) werden.

Wegen der algebraischen Unabhängigkeit dieser Elementarfunktionen entspricht jeder Relation:
\srcnumdisplay[3.6em]{(5)}{%
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identisch in \(\alpha,\beta\)}]
}
eine weitere:
\srcnumdisplay[3.6em]{(6)}{%
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identisch in \(\sigma_0,\ldots,\sigma_n\)}],
}
und somit für Unbestimmte \(a_0,\ldots,a_n\):
\srcnumdisplay[3.6em]{(7)}{%
        G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{identisch in \(a_0,\ldots,a_n\)}].
}

Nun entspricht jeder ganzzahligen Invariante \(I(a)\) von \(f\) durch die Substitution \(a_i=\sigma_i(\alpha,\beta)\) eine ganzzahlige Invariante \(I(\sigma)=H(\alpha,\beta)\) von \(g\), wo \(H\) eine ganzzahlige Funktion von \(\alpha,\beta\) wird, für diese Invariante geht die Relation (3) über in:
\srcnumdisplay[3.6em]{(8)}{%
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identisch in \(\sigma,s_{ik}\)}],
}
und wegen \(\sigma'=\sigma(\alpha',\beta')\) folgt aus (8):
\srcnumdisplay[3.6em]{(9)}{%
        H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{identisch in \(\alpha,\beta;s_{ik}\)}];
}
\(I(\sigma)=H(\alpha,\beta)\) wird also eine ganzzahlige Invariante der \(n\) Linearformen \((\alpha_i x+\beta_i y)\). Es sei nun umgekehrt \(H(\alpha,\beta)\) eine ganzzahlige Invariante dieser \(n\) Linearformen, also (9) erfüllt, und es sei zugleich \(H(\alpha,\beta)\) gleich einer ganzzahligen Funktion \(I(\sigma)\) der \(\sigma\). Da dann auch
\[
        H(\alpha',\beta')=I(\sigma(\alpha',\beta'))=I(\sigma')
\]
wird, schreibt sich (9) auch:
\srcnumdisplay[3.6em]{(9a)}{%
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identisch in \(\alpha,\beta;s_{ik}\)}];
}
und daraus folgt nach (5) und (6) auch (8); und nach (7) auch (3). \srcspaced{Es entspricht somit jeder ganzzahligen Invariante \(I(a)\) eine ganzzahlige Invariante \(H(\alpha,\beta)=I(\sigma)\) der \(n\) Linearformen, und umgekehrt.} Bedeutet ferner \(I_1(a),\ldots,I_k(a)\) eine ganzzahlige Basis aller \(I(\alpha)\), so wird \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) eine ganzzahlige Basis aller \(H(\alpha,\beta)\), die zugleich ganzzahlige Funktionen \(I(\sigma)\) \NFolio{15}{144}sind; und auch hier gilt nach (5), (6), (7) die Umkehrung. \srcspaced{Um also die Existenz einer ganzzahligen Basis für alle \(I(a)\) nachzuweisen, genügt der Nachweis für alle ganzzahligen Invarianten \(H(\alpha,\beta)\), die zugleich ganzzahlige Funktionen \(I(\sigma)\) sind; und die Basis
\(
        H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma)
\)
liefert für die \(I(a)\) die Basis \(I_1(a),\ldots I_k(a)\).}

Es durchlaufe nun \(H(\alpha,\beta)=I(\sigma)\) die Gesamtheit aller ganzzahligen Invarianten von (4). Da wegen (3) jede Invariante homogen in den \(\sigma\) wird, und nach (4) jedes \(\sigma\) homogen und linear in den Koeffizienten jeder Linearform ist, wird also \(H(\alpha,\beta)\) homogen in jeder Reihe \(\alpha_i\beta_i\) und in jeder Reihe von gleicher Dimension; außerdem natürlich eine symmetrische Funktion der \(n\) Reihen. Umgekehrt wird jede ganzzahlige symmetrische Funktion \(H(\alpha,\beta)\) der \(n\) Reihen, die einzeln homogen und gleicher Dimension in jeder Reihe ist, nach dem Fundamentalsatz über die symmetrischen Funktionen eine ganze, ganzzahlige Funktion der \(\sigma\); also nach dem obigen eine Invariante \(I(\sigma)\), sobald \(H(\alpha,\beta)\) invariant ist. Die Gesamtheit der ganzzahligen Invarianten von (4) ist also charakterisiert als Gesamtheit der ganzzahligen Funktionen \(H(\alpha,\beta)\) mit folgenden Eigenschaften:
\[
\begin{array}{ll}
1) & \text{Ganzzahlige Invariante der \(n\) Linearformen \(\alpha_i x+\beta_i y\);}\\
2) & \text{Einzeln homogen und gleicher Dimension in jeder der \(n\) Reihen \(\alpha_i,\beta_i\);}\\
3) & \text{Symmetrisch in den \(n\) Reihen \(\alpha_i,\beta_i\).}
\end{array}
\]
Nach dem speziellen Endlichkeits-Satz I wird \(H(\alpha,\beta)\) wegen 1) eine ganze, ganzzahlige Funktion der Determinanten
\[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\]
also
\[
        H(\alpha,\beta)=G((ik)).
\]
In dieser Darstellung läßt sich die Symmetrie auch formal zum Ausdruck bringen, indem man auf \(G((ik))\) alle Permutationen der \(n\) Reihen anwendet:
\srcnumdisplay[3.6em]{(10)}{%
        n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
}
\(G^*\) enthält also neben jedem Potenzprodukt \(P\) der \((ik)\) auch die Summe \(Q=P^{(1)}+\cdots+P^{(n!)}\) über alle Permutationen von \(P\); und zwar wird \(G^*\) eine ganzzahlige, lineare Kombination endlich vieler \(Q\), \(G^*=\sum cQ\). Da die \(Q\) den Bedingungen 1), 2), 3) genügen, also selbst Invarianten werden, genügt es die \(Q\) anstelle von \(G^*((ik))\) zu betrachten.

Es durchlaufe nun \(P\) das System \(\frS\) aller in den \(Q\) auftretenden, d. h. der Bedingung 2) genügenden Potenzprodukte der \((ik)\). Ist der Quotient zweier \(P\) \srcspaced{ganz} in den \((ik)\), so genügt er ebenfalls der Bedingung 2), gehört also zu \(\frS\). Nach \NFolio{15}{145}Satz II gibt es somit eine endliche Anzahl derartiger \(P\), etwa \(P_1,\ldots,P_\varrho\), derart, daß jedes \(P\) sich darstellen läßt in der Form
\[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\]
mit nicht-negativen Exponenten \(\lambda\). Durch Anwendung aller Permutationen erhält man daraus:
\[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho};
\]
\(Q\) wird also eine ganzzahlige symmetrische Funktion der \(n!\) Größenreihen von je \(\varrho\) Elementen:
\[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\]
also nach Satz III eine ganze ganzzahlige Funktion endlich vieler symmetrischer Funktionen dieser Reihen. Diese Basisfunktionen werden selbst Größen \(Q\) oder symmetrische Elementarfunktionen der \(n!\) Elemente \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\), genügen somit den Bedingungen 1) 2) 3) und werden ganzzahlige Invarianten
\srcnumdisplay[3.6em]{(11)}{%
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
}
Nach (10) wird somit wegen \(G^*=\sum cQ\) jedes \(H(\alpha,\beta)=I(\sigma)\) von der Form:
\[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\]
wo \(\Phi\) eine ganze ganzzahlige Funktion bedeutet; und umgekehrt wird \(\frac1{n!}\Phi\) eine ganzzahlige Invariante, sobald es ganz in \(\alpha,\beta\) wird. Es lassen sich also nach Satz IV den Invarianten (11) noch endlich viele \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\) zufügen, derart daß
\[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\]
\srcspaced{eine ganzzahlige Basis aller Invarianten \(H(\alpha,\beta)=I(\sigma)\) bilden, womit der Satz für den Fall einer Grundform bewiesen ist.}

Handelt es sich um ein Grundformensystem, so kann, wie oben bemerkt, Homogenität der Invarianten in den Koeffizienten jeder Grundform vorausgesetzt werden. Man ersetzt nun wieder die allgemeinen Grundformen durch solche, die jeweils das Produkt von Linearformen sind. Deren Invarianten werden dann: 1) Invarianten \NFolio{15}{146}dieser Linearformen; 2) einzeln homogen in den aus den Koeffizienten der Linearformen gebildeten Reihen, und gleicher Dimension in den Reihen jeder einzelnen Grundform; 3) symmetrisch in den Reihen jeder einzelnen Grundform. Umgekehrt entspricht wieder jeder ganzzahligen Invariante aller Linearformen, die diesen Bedingungen genügt, eine ganzzahlige Invariante des Grundformensystems. Der Beweis verläuft dem angegebenen absolut parallel; auf jedes, den Gewichtsbedingungen genügende Potenzprodukt \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\) der einzelnen Determinanten (Satz I und II) sind alle \(N=n_1!n_2!\cdots n_\mu!\) Permutationen anzuwenden, wo \(n_1,\ldots n_\mu\) die Gradzahlen der Grundformen bedeuten. Dadurch geht \(N\cdot I\) über in eine ganzzahlige symmetrische Funktion von \(N\) Reihen aus je \(\varrho\) Elementen, woraus die ganzzahlige Basis für alle \(N\cdot I\) und folglich nach Satz IV die ganzzahlige Basis für alle \(I\) sich ergibt.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§ 3. Die Basis der ganzzahligen Invarianten binärer Linearformen.}\end{center}\nopagebreak[4]\par\smallskip

Es ist jetzt noch der Beweis des speziellen Endlichkeitssatzes I nachzutragen. Nach einem bekannten, zuerst von Clebsch bewiesenen Satz sind alle ganzen rationalen Invarianten der \(n\) Linearformen \(\alpha_i x+\beta_i y\) ganze rationale Funktionen der Determinanten \((ik)\). Insbesondere werden also alle \srcspaced{ganzzahligen} Invarianten dieser Linearformen ganze rationale, aber nicht notwendig ganzzahlige Funktionen dieser Determinanten.

\srcspaced{Im folgenden wird gezeigt, daß vermöge der zwischen den \((ik)\) bestehenden identischen Relationen diese Darstellung auch stets ganzzahlig möglich ist.}

In Formeln und in der Sprache der Modultheorie drückt sich das so aus: Es seien \(\xi_{ik}\), wo \(i<k\), Unbestimmte; dann bildet die Gesamtheit aller ganzzahligen Polynome \(F(\xi_{ik})\) von der Eigenschaft, daß \(F((ik))\) identisch in \(\alpha,\beta\) verschwindet, einen Modul \(\frM\); da die Summe zweier \(F\) und ebenso das Produkt eines \(F\) mit einem beliebigen ganzzahligen Polynom der \(\xi_{ik}\) auch dieser Gesamtheit angehört. In Formeln: aus
\[
        F((ik))=0\quad [\text{identisch in \(\alpha,\beta\)}]
\]
folgt
\[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{identisch in \(\xi_{ik}\)}],
\]
und umgekehrt.

Ich zeige nun, \NFolio{15}{147}daß ganz entsprechend gilt: Aus
\[
        F((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]
\]
\srcnumdisplay[3.6em]{(1)}{%
        \text{folgt}\qquad
        F(\xi_{ik})\equiv0\pmod{(\frM,p)}\quad [\text{identisch in \(\xi_{ik}\)}],
}
und umgekehrt, und zwar für \srcspaced{jede} Primzahl \(p\). \srcspaced{Dadurch ist \(\frM\) also auch identisch mit dem der Gesamtheit aller Relationen der \((ik)\) modulo \(p\) entsprechenden Modul \(\frM_p\),} der aus allen ganzzahligen Polynomen \(F(\xi_{ik})\) besteht, für die \(F((ik))\) modulo \(p\) identisch in \(\alpha,\beta\) verschwindet.

Daß (1) \srcspaced{die ganzzahlige Darstellbarkeit aussagt}, zeigt sich so: (1) läßt sich auch in der Form schreiben: Aus \(F((ik))=p\cdot H(\alpha,\beta)\) [identisch in \(\alpha,\beta\)] folgt:
\[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{identisch in \(\xi_{ik}\)}],
\]
also nach der Definition von \(\frM\):
\[
        F((ik))=p\cdot G((ik))\quad [\text{identisch in \(\alpha,\beta\)}]\srcfnmark{1)}.
\]
\srcfntext{1)}{Dieser letztere Schluß beweist zugleich die Umkehrung von (1).}
Somit ergibt sich: \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\) oder:
\[
        H(\alpha,\beta)=G((ik)).
\]
Liegt also eine Darstellung vor:
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\]
wo \(p_1,\ldots p_\varrho\) Primzahlen bedeuten, so folgt daraus auch:
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\]
woraus durch endlich oftmalige Wiederholung sich die Ganzzahligkeit der Darstellung ergibt.

Zum Nachweis von (1) bezeichne
\[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\]
die den quadratischen Relationen zwischen den \((ik)\):
\[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0
\]
entsprechenden Formen der Unbestimmten \(\xi_{ik}\); \(\frN=(f_{ik,rs})\) den aus ihnen abgeleiteten Modul aus ganzzahligen Polynomen. Aus
\[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{folgt also:}\quad
        F((ik))=0\quad [\text{identisch in \(\alpha,\beta\)}],
\]
\srcnumdisplay[3.6em]{(2)}{%
\begin{array}{rcl}
        \text{Aus }F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{folgt }F((ik))&\equiv&0\pmod p\quad[\text{identisch in \(\alpha,\beta\)}].
\end{array}
}
Ich zeige nun, vermöge einer Normierung der Restklassen inbezug auf \(\frN\), daß auch die Umkehrung von (2) gilt, womit \(\frN=\frM=\frM_p\) und \NFolio{15}{148}damit (1) bewiesen sein wird. Dabei ergibt sich \(\frN=\frM\) als Spezialfall von \(\frN=\frM_p\) für \(p=0\); \srcspaced{der Fall \(p=0\) ist in den folgenden Überlegungen stets mit enthalten.} Anders ausgedrückt: \srcspaced{Die \(f_{ik,rs}\) bilden eine ganzzahlige Modulbasis von \(\frM_p\), insbesondere auch von \(\frM_0=\frM\).}

\noindent \srcspaced{a) Fall von zwei oder drei Reihen \(\alpha_i\beta_i\).} Da noch keine vier verschiedenen Indices auftreten, wird \(\frN\) der Nullmodul. Es ist also zu zeigen, daß aus
\srcnumdisplay[3.6em]{(3)}{%
\begin{array}{c}
        F((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]\quad\text{folgt:}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\end{array}
}
womit (1) mit \(\frM=\frM_p=0\) bewiesen sein wird.

Da die Bedingung \(F(ik)=p\cdot H(\alpha,\beta)\) für die in den einzelnen Reihen \srcspaced{homogenen} Bestandteile einzeln erfüllt sein muß, genügt es durchweg, \srcspaced{\(F((ik))\) in jeder einzelnen Reihe homogen, also \(F(\xi_{ik})\) in jedem Index homogen,} anzunehmen. Nun gibt es im Fall von zwei Reihen nur die \srcspaced{eine} Determinante \((12)\) und die entsprechende Unbestimmte \(\xi_{12}\). Wegen der angenommenen Homogenität wird also: \(F=c\cdot\xi_{12}^{\varkappa}\). Aus
\[
        c\cdot(12)^{\varkappa}\equiv0\pmod p\quad[\text{identisch in \(\alpha,\beta\)}]
\]
folgt aber wegen \((12)\not\equiv0\pmod p\) [identisch in \(\alpha,\beta\)] stets \(c\equiv0\pmod p\): also
\[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\]
womit (3) und somit (1) bewiesen ist.

Im Fall von drei Reihen gibt es die Determinanten \((12),(13),(23)\), denen die Unbestimmten \(\xi_{12},\xi_{13},\xi_{23}\) entsprechen; es wird also
\[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\]
Sei nun \(F\) bezw. von den Gradzahlen \(\sigma_1,\sigma_2,\sigma_3\) in den Indices \(1,2,3\); dann gilt also das Gleichungssystem
\[
        \sigma_1=\tau_{12}+\tau_{13};\qquad
        \sigma_2=\tau_{12}+\tau_{23};\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\]
mit der eindeutigen Umkehrung:
\[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3);\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3);\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3);
\]
sodaß jedes \srcspaced{einzeln homogene} \(F\) höchstens \srcspaced{einen} Term enthält;
\(
        F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}},
\)
woraus wie oben das Erfülltsein von (3) und folglich (1) sich ergibt.

\noindent \srcspaced{b) Fall von 4 Reihen \(\alpha_i,\beta_i\).} Es treten die sechs Unbestimmten \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\) und die entsprechenden Determinanten auf; und es wird \(\frN=(f_{12,34})\). Wegen
\srcnumdisplay[3.6em]{(4)}{%
        \xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN}
}
ist jedes Potenzprodukt der \(\xi_{ik}\) modulo \(\frN\) einer linearen ganzzahligen Kombination solcher Potenzprodukte kongruent, in denen das Produkt \(\xi_{14}\xi_{23}\) nicht auftritt. Für jedes Polynom \(F(\xi_{ik})\) gilt also:
\srcnumdisplay[3.6em]{(5)}{%
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
}
wo \(F_0\) das Produkt \(\xi_{14}\xi_{23}\) nicht enthält; \srcspaced{\(F_0\) soll als das normierte Polynom der Restklasse von \(F\) bezeichnet werden.} \NFolio{15}{149}Dabei entspricht einem einzeln homogenen \(F\), da (4) einzeln homogen ist, wieder ein einzeln homogenes \(F_0\).

Ich setze nun:
\srcnumdisplay[3.6em]{(6)}{%
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
}
wo \(G\) kein durch \(\xi_{34}\) teilbares Potenzprodukt enthält, und weiter:
\srcnumdisplay[3.6em]{(7)}{%
        [G]_{(\xi_{i4}=\xi_{i3})}
        =K(\xi_{12},\xi_{13},\xi_{23}).
}
Aus
\[
        F((ik))\equiv0\pmod p\quad[\text{identisch in \(\alpha,\beta\)}]
\]
folgt nun nach (5) unter Berücksichtigung von (2):
\srcnumdisplay[3.6em]{(8)}{%
        F_0((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}];
}
und daraus durch die Spezialisierung \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\) nach (6) und (7):
\[
        K((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}].
\]
Also gilt nach dem unter a) Bewiesenen:
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\]
und hieraus folgt, was noch unten zu zeigen ist:
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}].
\]
Es wird also nach (6):
\[
        F_0(\xi_{ik})\equiv\xi_{34}\cdot F_1(\xi_{ik})\pmod p\quad [\text{identisch in \(\xi_{ik}\)}];
\]
und wegen \((34)\not\equiv0\pmod p\) [identisch in \(\alpha,\beta\)] folgt aus (8) auch:
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}];
\]
wo \(F_1(\xi_{ik})\) wieder normiert und von niedrigerem Grad in \(\xi_{34}\) ist. Die endlich oftmalige Wiederholung des Verfahrens führt somit zu:
\[
        F_0(\xi_{ik})\equiv\xi_{34}^\lambda F_\lambda(\xi_{ik})\pmod p,
\]
wo \(F_\lambda\) nullten Grades in \(\xi_{34}\) ist, also nach dem eben Bewiesenen modulo \(p\) verschwindet. Somit ergibt sich:
\srcnumdisplay[3.6em]{(9)}{%
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],\quad\text{oder}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identisch in \(\xi_{ik}\)}],
\end{array}
}
\srcspaced{womit die Umkehrung von (2) und damit (1) bewiesen ist;} \NFolio{15}{150}zugleich in der schärferen Aussage für \(F_0(\xi_{ik})\)\srcfn{1)}{Diese schärfere Aussage bedeutet, daß jede Restklasse nur ein einziges normiertes Polynom enthält.}.

Es ist noch nachzutragen, daß aus \(K(\xi_{ik})\equiv0\pmod p\) auch \(G(\xi_{ik})\equiv0\pmod p\) folgt; d. h. aus \(G(\xi_{ik})\not\equiv0\pmod p\) auch \(K(\xi_{ik})\not\equiv0\pmod p\); \srcspaced{nur zu diesem Teil des Induktionsschlusses wird die Normierung gebraucht.} Da durch die Substitution \(\xi_{i4}=\xi_{i3}\) die einzelnen Potenzprodukte von \(G\) nicht verschwinden, könnte ein Verschwinden von \(K\) nur dadurch eintreten, daß verschiedenen Potenzprodukten in \(G\) gleiche in \(K\) entsprechen; und das kann wieder nur dann der Fall sein, wenn diese Potenzprodukte sich nur um eine Vertauschung der Indices 3 und 4 unterscheiden. Sei nun ein solches, nach Voraussetzung normiertes, Potenzprodukt etwa gegeben durch
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\]
Wegen der vorausgesetzten Einzelhomogenität in jedem Index muß einem Ersetzen von 3 durch 4 in einem \(\xi_{ik}\) ein Ersetzen von 4 durch 3 in einem andern entsprechen; ein inbetrachtkommendes Glied würde also statt \(\xi_{13}\xi_{24}\) das Produkt \(\xi_{14}\xi_{23}\) enthalten, was durch die Normierung ausgeschlossen ist. Ganz entsprechend könnte gegen
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\]
wieder nur ein Glied sich aufheben, das den Faktor \(\xi_{14}\xi_{23}\) enthält, was durch die Normierung ausgeschlossen ist. \srcspaced{Somit folgt aus \(K(\xi_{ik})\equiv0\pmod p\) auch \(G(\xi_{ik})\equiv0\pmod p\).}

\noindent \srcspaced{c) Der Fall von \(n\) Reihen \(\alpha_i,\beta_i\)} läßt sich nun durch volle Induktion erledigen, in genauer Verallgemeinerung des eben behandelten Falles von vier Reihen\srcfn{2)}{Der Beweis gilt auch noch für \(n=3\).}.
Ich zeige zuerst wieder, daß für jedes Polynom \(F\) eine Kongruenz statthat:
\srcnumdisplay[3.6em]{(10)}{%
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}\quad [\text{identisch in \(\xi_{ik}\)}],
}
wo also \(\frN=(f_{ik,rs})\) und wo \(F_0(\xi_{ik})\) normiert ist. Die Normierung soll dabei in folgendem bestehen: \srcspaced{Sind \(i,k,r,s\) vier verschiedene Indices, und \(i<k<r<s\), so soll \(F_0\) das Produkt \(\xi_{is}\xi_{kr}\) nicht enthalten; d. h. es sollen die Indices des einen \(\xi\) nicht beide zwischen denen des andern liegen.} Diese Normierung stellt noch keine Einschränkung dar für den Fall von zwei und drei Reihen, wo also jedes Polynom normiert \NFolio{15}{151}ist; auch im Fall von vier Reihen existiert, wie gezeigt, ein normiertes Polynom für jede Restklasse. \srcspaced{Die Existenz eines normierten Polynoms für jede Restklasse kann also für \((n-1)\) Reihen als bewiesen angenommen werden.}

Ein beliebiges Potenzprodukt von \(F\) sei in der Form geschrieben:
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\]
wo \(P\) den Index \(n\) nicht mehr enthält. Nach Voraussetzung ist also \(P\) einem ganzzahligen normierten Polynom \(P_0\) mod \(\frN\) kongruent:
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\]
Enthält nun \(P_0\) kein \(\xi_{rs}\) derart, daß für mindestens einen Index \(i\) dies \(r,s\) zwischen \(i_\lambda\) und \(n\) liegt (\(i_\lambda<r<s<n\)), so ist die Normierung schon erreicht, da für das Produkt irgend zweier \(\xi\) aus \(P_0\) die Voraussetzungen erfüllt sind. Andernfalls sei \(i_\lambda\) ein solcher Index, daß \(i_\lambda<r<s<n\); und \(P_0^*\) das \(\xi_{rs}\) enthaltende Potenzprodukt aus \(P_0\); wegen
\[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN}
\]
kommt dann:
\begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN},\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*}
wo \(Q_0\) und \(R_0\) wieder die normierten Polynome der Restklassen von \(Q\) und \(R\) bedeuten; \(Q_0\) und \(R_0\) existieren nach Voraussetzung, da \(Q\) und \(R\) den Index \(n\) nicht enthalten, und sind sicher ganzzahlige Polynome, da \(Q\) und \(R\) einfach Potenzprodukte sind. Wegen \(i_\lambda<r<s<n\) folgt aber auch:
\[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\]
\[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\]
Durch den Übergang von \(P_0^*\) zu \(Q_0,R_0\) hat also diese Differenzensumme abgenommen; und da diese Summe notwendig \(\ge \sigma\) ist, muß das Verfahren für jedes Potenzprodukt \(P_0^*\) nach endlich vielen Schritten abbrechen. Somit kommt:
\[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\]
wo das \srcspaced{ganzzahlige} Polynom \(F_0(\xi_{ik})\) notwendig normiert ist, da sich sonst die Differenzensumme noch weiter erniedrigen ließe; damit ist (10) bewiesen. Da weiter nach Voraussetzung bei \((n-1)\) Indices jedem \srcspaced{einzeln homogenen} \(F\) ein \srcspaced{einzeln homogenes} normiertes \(F_0\) \NFolio{15}{152}entspricht, zeigt das angegebene Verfahren, daß dies auch für \(n\) Indices der Fall ist; es handelt sich daher im folgenden nur um einzeln homogene Polynome.

Ich setze nun wieder, analog wie unter b):
\srcnumdisplay[3.6em]{(11)}{%
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
}
\srcfntext{1)}{Die (10) und (11) entsprechende Identität:
        \[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)\cdot F_1((ik))
        \]
        stellt ein Analogon zu der Clebsch-Gordanschen Reihenentwicklung dar, sobald man die beiden Reihen \((n-1)\) und \((n)\) durch Variabelnreihen \(x,y\), also \((n-1,n)\) durch \((xy)\) ersetzt. Während es sich aber bei Clebsch-Gordan um Entwicklung nach Polaren handelt, entspricht die Normierung von \(F_0\) \glqq Anfangsgliedern\grqq{} von Polaren, und dadurch läßt sich die bei Clebsch-Gordan nicht geltende Ganzzahligkeit erzwingen. Der bekannte Beweis, daß unter Vernachlässigung der Ganzzahligkeit die \(f_{ik,rs}\) eine Basis von \(\frM\) bilden, wird gerade vermöge der Clebsch-Gordanschen Reihenentwicklung geführt (Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie S. 132).}
wo \(G\) kein durch \(\xi_{n-1,n}\) teilbares Potenzprodukt enthält, und weiter:
\srcnumdisplay[3.6em]{(12)}{%
        [G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik});
}
wie die Definition der Normierung zeigt, ist neben \(G\) auch \(K\) normiert.

Dann besteht wieder zwischen \(G\) und \(K\) \srcspaced{ein-eindeutiges Entsprechen}; denn es können nur solchen verschiedenen Potenzprodukten aus \(G\) gleiche in \(K\) entsprechen, die sich nur um eine Vertauschung der Indices \(n\) und \((n-1)\) unterscheiden. Sei nun etwa \(G\) vom Grade \(\varrho\) im Index \((n-1)\), vom Grade \(\sigma\) im Index \(n\), und seien
\[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\]
die in einem Potenzprodukt von \(G\) mit \((n-1)\) und \(n\) verbundenen Indices, deren Anzahl \(\varrho+\sigma\) sein muß, da nach (11) die Unbestimmte \(\xi_{n-1,n}\) in \(G\) nicht auftritt. Dann ist wegen der Normierung das Potenzprodukt von der Form:
\[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\]
wo \(P(\xi_{ik})\) die Indices \(n\) und \((n-1)\) nicht mehr enthält. Jede Vertauschung von \(n\) mit \((n-1)\) gibt für \(i\ne j\) den Faktor: \(\xi_{in}\xi_{j,n-1}\) mit \(i<j\); so daß also \(j,n-1\) zwischen \(i\) und \(n\) liegt, das Glied nicht normiert wäre. \(G\) enthält somit \srcspaced{zu festen \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\) und festem \(P\) nur ein} Potenzprodukt, womit gezeigt ist, daß verschiedenen Potenzprodukten aus \(G\) verschiedene in \(K\) entsprechen.
\srcnumdisplay[3.6em]{(13)}{%
        \text{Aus }K(\xi_{ik})\equiv0\pmod p\text{ folgt somit }G(\xi_{ik})\equiv0\pmod p.
}

Aus
\[
        F((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]
\]
folgt nun nach (10) unter Berücksichtigung von (2):
\srcnumdisplay[3.6em]{(14)}{%
        F_0((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]
}
und daraus durch die Spezialisierung: \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\) nach (11) und (12):
\srcnumdisplay[3.6em]{(15)}{%
        K((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}].
}
Da \(K(\xi_{ik})\) \NFolio{15}{153}normiert ist und nur \((n-1)\) Indices enthält, kann nach dem unter a) und unter b) (9) Bewiesenen wegen (15) vorausgesetzt werden:
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}]
\]
und daraus folgt nach (13):
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}].
\]
Nach (11) kommt also:
\[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}F_1(\xi_{ik})\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\]
und wegen \((n,n-1)\not\equiv0\pmod p\) [identisch in \(\alpha,\beta\)] folgt aus (14) auch:
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}];
\]
wo \(F_1(\xi_{ik})\) wieder normiert und von niedrigerem Grad in \(\xi_{n-1,n}\) als \(F_0\) ist. Die endlich oftmalige Wiederholung des Verfahrens führt somit zu:
\[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\]
wo \(F_\lambda\) nullten Grades in \(\xi_{n-1,n}\) ist, also nach dem eben Bewiesenen modulo \(p\) verschwindet. Somit ergibt sich:
\srcnumdisplay[3.6em]{(16)}{%
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}]\quad \text{oder}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identisch in \(\xi_{ik}\)}].
\end{array}
}
Damit ist aber die Umkehrung von (2) und folglich (1) bewiesen; und zugleich für \(F_0(\xi_{ik})\) die beim Induktionsschluß benutzte schärfere Aussage auch im Falle von \(n\) Indices, also allgemein-gültig, bewiesen.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§ 4. Die Endlichkeit der ganzzahligen Invarianten endlicher Gruppen.}\end{center}\nopagebreak[4]\par\smallskip

Der in \NFolio{15}{154}meiner Note \glqq der Endlichkeitssatz der Invarianten endlicher Gruppen\grqq{}\srcfn{1)}{\emph{Math. Ann.} 77, S. 89 (1915).} gegebene elementare Endlichkeitsbeweis läßt vermöge der speziellen Endlichkeitssätze III und IV des § 1 die Verschärfung auf Ganzzahligkeit zu; während der gewöhnliche, auf den Hilbertschen Satz von der Modulbasis sich stützende Beweis diese Ganzzahligkeit nicht liefert. Denn auch die Heranziehung der ganzzahligen Modulbasis gibt nur eine Darstellung, bei der eine beliebig hohe Potenz der ganzen Zahl \(h\) --- der Ordnung der Gruppe --- in den Nenner tritt.

Ich schließe mich durchweg den Bezeichnungen der erwähnten Note an. Die endliche Gruppe \(\frH\) bestehe aus den \(h\) linearen Transformationen (von nicht verschwindender Determinante)\srcfn{2)}{Es würde genügen, vorauszusetzen, daß \(\frH\) einer abstrakten endlichen Gruppe einstufig isomorph ist; d. h. wenn eine Transformationsdeterminante der \(A\) verschwindet, soll \(\frH\) einer Gruppe \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\) ähnlich sein, wo die Determinanten der Substitutionen von \(\mathfrak{G}\) nicht verschwinden. Die Invarianten von \(\frH\) decken sich aber in diesem Fall mit den Invarianten von \(\mathfrak{G}\), sodaß die Bedingung des Nichtverschwindens der Determinanten tatsächlich keine Beschränkung der Allgemeinheit vorstellt.} \(A_1,\ldots,A_h\), wobei durch \(A_k\) die lineare Transformation:
\[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\]
oder abkürzend \((x^{(k)})=A_k(x)\) dargestellt sei. Die Gruppe \(\frH\) führt also die Reihe \((x)\) mit den Elementen \(x_1,\ldots,x_n\) über in die Reihen \((x^{(k)})\) mit den Elementen \(x_1^{(k)},\ldots,x_n^{(k)}\). Dabei seien die Koeffizienten \(a_{i\nu}^{(k)}\) als \srcspaced{ganze algebraische Zahlen} vorausgesetzt; das bedeutet insofern keine Beschränkung der Allgemeinheit, als nach einem Satz von J. Schur\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. Satz VII. \emph{Math. Ann.} 71. S. 355 (1912).} jede endliche Gruppe linearer Transformationen einer solchen ähnlich ist, für die die \(a_{i\nu}^{(k)}\) ganze algebraische Zahlen werden.

Unter einer \srcspaced{ganzzahligen (absoluten) Invariante} der Gruppe sei eine solche ganze rationale Funktion von \(x_1,\ldots,x_n\) verstanden, mit \srcspaced{ganzen Zahlen des aus den \(a_{i\nu}^{(k)}\) abgeleiteten algebraischen Zahlkörpers} \(\frK\) als Koeffizienten, die bei Anwendung von \(A_1,\ldots,A_h\) identisch ungeändert bleibt; für eine solche Invariante \(f(x)\) gilt also:
\srcnumdisplay[3.6em]{(1)}{%
        f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}
Umgekehrt wird auch jede ganzzahlige symmetrische Funktion der \(h\) Größenreihen \((x^{(k)})\) eine ganzzahlige Invariante der Gruppe.

Es bezeichne nun \(\omega_1,\omega_2,\ldots,\omega_\varrho\) \NFolio{15}{155}eine Basis aller ganzen Zahlen aus \(\frK\), so daß jede Invariante sich darstellen läßt als
\[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\]
wo \(f_1(x),\ldots,f_\varrho(x)\) ganze rationale Zahlkoeffizienten besitzen. Nach (1) kommt somit:
\[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\]
Hier sind die einzelnen Summen symmetrische Funktionen der \(h\) Größenreihen \((x^{(k)})\), und zwar mit ganzen rationalen Zahlkoeffizienten; also nach Satz III ganz und rational, mit ganzen rationalen Zahlkoeffizienten, durch endlich viele ganzrationalzahlige symmetrische Funktionen dieser Reihen ausdrückbar. Diese Basisfunktionen \(I_1(x),\ldots,I_\sigma(x)\) werden dabei nach dem obigen ganzzahlige Invarianten der Gruppe, mit im allgemeinen \srcspaced{ganzen algebraischen} Zahlkoeffizienten, da \(\frH\) neben \(A\) nicht alle algebraisch-konjugierten Transformationen enthalten wird.

Es gilt somit eine Darstellung
\srcnumdisplay[3.6em]{(2)}{%
        h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
}
wo \(G_1,\ldots,G_\varrho\) ganze rationale Zahlkoeffizienten besitzen.

Sind nun \(w_1,\ldots,w_\varrho\) Unbestimmte, und durchläuft
\[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\]
alle Linearformen der \(w\), denen durch die Substitution \(w_i=\omega_i/h\) Invarianten \(f(x)\) in der Darstellung (2) entsprechen, so ergibt sich nach dem Hilbertschen Satz von der ganzzahligen Modulbasis
\srcnumdisplay[3.6em]{(3)}{%
        L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
}
wo die \(A_i\) ganze rationale Zahlkoeffizienten besitzen und wo wegen der Linearität aller \(L\) in den \(w\) die \(A_i\) die \(w\) nicht mehr enthalten. Entsprechen nun durch die Substitution: \(w_i=\frac{\omega_i}{h}\) den \(L_1,\ldots,L_\tau\) die Invarianten \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\), so geht (3) durch diese Substitution über in:
\srcnumdisplay[3.6em]{(4)}{%
        f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
}
Diese Darstellung (4) zeigt, daß \(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \srcspaced{eine Basis aller ganzzahligen Invarianten der Gruppe \(\frH\) bilden, derart, daß jede Invariante sich ganz und rational, mit ganzen rationalen Zahlkoeffizienten, durch diese endlich vielen darstellen läßt.}

Hat die Gruppe \(\frH\) \NFolio{15}{156}insbesondere die Eigenschaft, daß sie neben jeder Transformation \(A\) auch alle \(A',A'',\ldots\) mit algebraisch-konjugierten Zahlkoeffizienten enthält, so werden die ganzrationalzahligen symmetrischen Funktionen der \(h\) Reihen \((x^{(k)})\) Funktionen von \(x\) mit \srcspaced{ganzen rationalen} Zahlkoeffizienten; dies gilt insbesondere auch von den Basisfunktionen der symmetrischen Funktionen. Beschränkt man sich also auf Invarianten \(f(x)\) mit \srcspaced{ganzen rationalen} Zahlkoeffizienten, so besitzen auch die Basisfunktionen
\[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\]
ganze rationale Zahlkoeffizienten. Es gilt also unter dieser speziellen, im allgemeinen für die Gruppen \(\frH\) nicht erfüllten Voraussetzung, die ganzzahlige Endlichkeit auch für den Teilbereich der ganzrationalzahligen Invarianten.

\makeatletter\tagsleft@false\makeatother

\PaperStart{16}{1920}{Zur Reihenentwicklung in der Formentheorie}\NFolio{16}{25}
\setcounter{footnote}{0}
\relax
\begin{center}
{\large Zur Reihenentwicklung in der Formentheorie.}\\[0.5em]
\textbf{(Zusatz und Berichtigung zu Nr. III der Arbeit ,,Über ganze rationale\\
Darstellung der Invarianten eines Systems von beliebig vielen Grundformen``,\\
Math. Ann. 77, S. 93.)}\\[0.65em]
Von\\[0.25em]
Emmy Noether in Göttingen.\\[0.65em]
Math. Ann. 81 (1920), S. 25--30
\end{center}

Unter ,,Reihenentwicklung der Formentheorie`` versteht man bekanntlich einerseits die Verallgemeinerung der Clebsch-Gordanschen Reihenentwicklung -- d. h. der Entwicklung einer zwei binäre Reihen enthaltenden Form nach Potenzen der Determinante dieser Reihen, wobei die Koeffizienten Polaren von Formen von nur \emph{einer} Variabelnreihe sind, oder, was damit identisch ist, bei Anwendung des $\Omega$-Prozesses verschwinden -- auf Formen von beliebig vielen Serien von je $n$ Variabeln; anderseits als Verallgemeinerung der bei ,,Komplexkoordinaten`` $t_{ik}$ auftretenden Normalformen eine Entwicklung nach Normalformen für Formen, die die Größen verschiedener Stufen $t_i, t_{ik}, t_{ikl}\ldots$ gleichzeitig enthalten. Diese zweite Art der Entwicklung läßt sich aber aus der ersten durch invariante Differentiationsprozesse gewinnen, wie dies vor allem Mertens und Deruyts ausgeführt haben.\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, Abt. IIa (1889)) für den quaternären Fall. Die allgemeinen Normalformen finden sich bei J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892). Ohne Kenntnis dieser Arbeit habe ich in genauer Anlehnung an Mertens die allgemeine Entwicklung nach Normalformen angegeben in \S~7 der Arbeit: Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910).}

Die verschiedenen Entwicklungen erster Art ergeben sich alle -- wie dies etwa Math. Ann. 77 a. a. O. III kurz skizziert -- als Folgerung der Entwicklung einer Form von $n$ Reihen von je $n$ Variabeln nach Potenzen der Determinante dieser Reihen, wobei die Koeffizienten \emph{Polaren von Formen von nur $(n-1)$ Reihen sind, die selbst aus der Ausgangsform durch Polarenbildung und $\Omega$-Prozeß abgeleitet sind}.\srcfn{2)}{Vgl. die Literaturangaben a. a. O. Seitdem erschienen und auch auf der formalen Methode beruhend: Schouten, Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), S. 1481.} Die ursprüngliche Clebsch-Gordansche \NFolio{16}{26}Entwicklung $(n=2)$ war noch einen Schritt weiter gegangen; die speziellen auftretenden Polarprozesse sind dort \emph{explizite} angegeben, sogar unter Einschluß der numerischen Koeffizienten.

Was ich nun der angegebenen Note -- wo die Reihenentwicklung mehr begrifflich, als ein Problem der linearen Formenscharen aufgefaßt ist -- zufügen möchte, ist eine bis auf Zahlenkoeffizienten \emph{explizite Darstellung}, die sich durch Spezialisierung der auf allgemeine Modulsysteme bezüglichen Untersuchungen von E. Fischer\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).} ergibt.

Zu dieser Einordnung führt die Deutung der Normalform in den $t_{ik}$. Ersetzt man nämlich die ,,Komplexkoordinaten`` $t_{ik}$ durch die ,,Linienkoordinaten``
$
        p_{ik}=(x_i y_k-x_k y_i),
$
so ist vermöge der zwischen den $p_{ik}$ bestehenden identischen Relationen die Darstellung einer Form $F(p_{ik})$ nicht mehr eindeutig. Eindeutigkeit läßt sich erzielen, wenn man verlangt, daß zwischen den Koeffizienten von $F$ dieselben linearen Relationen bestehen wie zwischen den in $F$ auftretenden Potenzprodukten der $p_{ik}$.\srcfn{4)}{Vgl. Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, \S~4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872).} Für diese Normalform $\Phi$ gilt also:
\srcnumdisplay[4.0em]{[1]}{%
\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[\text{identisch in }x,y],\quad\text{oder}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}}
wo $M$ den Modul aller identischen Relationen zwischen den $p_{ik}$ bedeutet, d. h. aus der Gesamtheit aller Formen $G(t_{ik})$ besteht, für die $G(p_{ik})$ identisch in $x,y$ verschwindet. $\Phi(t_{ik})$ ist die ,,Normalform`` in Komplexkoordinaten, während die Basisfunktionen von $M$ quadratische Formen in den $t_{ik}$ werden. Durch Iteration des Verfahrens in bezug auf die Faktoren dieser Basisfunktionen entsteht die vollständige Reihenentwicklung. Entsprechende Überlegungen gelten bei gleichzeitigem Auftreten der $t_i,t_{ik},t_{ikl},\ldots$.

Auf einen analogen Gedankengang läßt sich die \protect\Example{20}Entwicklung nach Polaren zurückführen. Ersetzt man nämlich etwa in einer Form $F(x,y,z)$ die drei ternären Reihen $x=(x_1,x_2,x_3),y,z$ durch solche Reihen $\xi,\eta,\zeta$, die sich linear aus nur zwei zusammensetzen lassen (etwa $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$), so wird die Darstellung von $F(\xi,\eta,\zeta)$ wieder nicht eindeutig. Man kann wieder für die Koeffizienten dieselben linearen Relationen vorschreiben, wie für die in $F$ auftretenden Potenzprodukte der $\xi,\eta,\zeta$. Da nun hier der Modul $M$ aller identischen Relationen als Basisfunktion die Determinante $\Delta=(xyz)$ \NFolio{16}{27}der drei Reihen besitzt (a. a. O. III, Hilfssatz a)), so tritt hier an Stelle von [1]:
\srcnumdisplay[4.0em]{[2]}{%
\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[\text{identisch in }x,y],\quad\text{oder}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}}
Es zeigt sich, daß $\Phi$ durch Polarenbildung entsteht (vgl. Formel (2) a. a. O.); die vollständige Reihenentwicklung ergibt sich wieder durch Iteration.

Die Bildung der Normalformen $\Phi$ ordnet sich also beidemal folgendem Problem unter: Ersetzt man in $F(z)$ die Unbestimmten $z_i$ durch Polynome $f_i(\xi)$ von Parametern $\xi$, so daß also die Darstellung $F(f_i(\xi))$ nicht mehr eindeutig wird, so soll die Eindeutigkeit dadurch festgelegt werden, daß zwischen den Koeffizienten dieselben linearen Relationen bestehen wie zwischen den in $F$ auftretenden Potenzprodukten der $f_i(\xi)$. Es wird also
\srcnumdisplay[4.0em]{[3]}{%
\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\text{identisch in }\xi],\quad\text{oder}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}}
wo $M$ den Modul aller identischen Relationen zwischen den $f_i(\xi)$ bedeutet.

Für diese Normalform $\Phi(z)$ hat nun E. Fischer in \S~11, I seiner zitierten Arbeit eine bis auf Zahlkoeffizienten \emph{explizite} Entwicklung, und zwar vermöge linearer Operationen angegeben. Zugleich hat er aber auch in der Einleitung III und in \S~6 II für die zu $M$ gehörige Differenz $F-\Phi$ -- unter Voraussetzung der Kenntnis einer Modulbasis -- einen im selben Sinn expliziten Ausdruck angegeben; und in Verbindung dieser Entwicklungen in \S~11 II die Formel [3] somit durch eine explizite Darstellung ersetzt. Dabei ist die noch offene Frage nach den Zahlkoeffizienten nach \S~12 derselben Arbeit identisch mit dem Aufsuchen der Eigenwerte und Eigenfunktionen der linearen Operationen (Formel 82).

Ich spezialisiere nun in 1. die Fischerschen Formeln auf den Fall der Reihenentwicklung nach Polaren und gewinne daraus durch Iteration die Reihenentwicklung. Die Operation zur Bestimmung von $\Phi$ geht dabei in \emph{bestimmte} Polarprozesse über, was erheblich genauer ist als die oben angegebene, bisher bekannte Fassung. Bei der Operation zur Bestimmung von $F-\Phi$ tritt die Multiplikation mit der Determinante $\Delta$ und der $\Omega$-Prozeß gemischt auf. Um auf die gewöhnliche, nicht explizite Form zu kommen, ist noch die Bemerkung zu machen, daß $\Omega\Delta$ sich durch Polarprozesse ausdrücken läßt.

An dieser Stelle sei noch eine Berichtigung zugefügt. Ich habe a. a. O. (S. 101, Z. 6 v. o.) versehentlich die nur im binären Gebiet geltende identische Umformung
        -- $\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ --
\NFolio{16}{28}als allgemeingültig angenommen und damit den Übergang von der Fundamentalformel (2), die den Ausdruck für die Normalform $\Phi$ in [2] gibt, auf die Reihenentwicklung (3) gemacht. Die dortigen Überlegungen ergeben also nur die Formel (2), und als Spezialfall davon den Reduktionssatz (1); reichen aber, da ein expliziter Ausdruck für die Differenz $F-\Phi$ fehlt, zur Begründung der Reihenentwicklung nicht aus.

In 2. erhalte ich ebenso durch Spezialisierung die Normalform $\Phi(t_{ik})$ von [1]; allgemeiner die Normalform $\Phi(t_i,t_{ik},t_{ikl},\ldots)$, was auf bekannte explizite Formeln führt. Da aber die Aufstellung der vollständigen Reihenentwicklung die Kenntnis einer Modulbasis von $M$ verlangt, ist hier der invariantentheoretische Weg (vgl. die angeführte Literatur) vorzuziehen, der diese Kenntnis nicht verlangt, sondern im Gegenteil vermöge der Reihenentwicklung eine Modulbasis liefert.

1. Nach Fischer, \S~11 (Formel (19) und folgende Zeilen) wird die Normalform $\Phi(z)$ von [3] -- (dort $N(\zeta)$) -- gegeben durch:
\srcnumdisplay[4.0em]{[4]}{%
        \Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),}
wo die Konstanten $a_1\ldots a_r$ dem Koeffizientenbereich der $f(\xi)$ angehören und nur vom Grade von $F(z)$ abhängen; der Operator $S$ ist definiert durch
\srcnumdisplay[4.0em]{[5]}{%
\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}}
\srcfntext{5)}{Vgl. Formel (75). Im Falle von [3] läuft die Summe $\alpha$ über alle Potenzprodukte $p$-ter Dimensionen, und (75) spezialisiert sich daher zu [5].}
Faßt man in [2] $F$ als Form $p$-ter Dimension in $z$ allein auf, so spezialisiert sich $f_i(\xi)$ zu $\lambda_1x_i+\lambda_2y_i$; somit kommt:
\[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y);\quad
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\]
oder in Polarprozessen geschrieben (vgl. a. a. O. II, 2. u. 3.; auch für die abkürzende Bezeichnung):
\srcnumdisplay[4.0em]{[6]}{%
        SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p F(x,y,z),}
\emph{Durch} [4] \emph{und} [6] \emph{ist der gewünschte explizite Ausdruck für} $\Phi(x,y,z)$ \emph{gegeben}; $\Phi(x,y,z)$ ordnet sich zugleich der am Anfang erwähnten allgemeinen Form ($\sum PH$ in (2), a. a. O.) -- Polaren von Ausdrücken, die nur von 2 Reihen abhängen und aus $F$ durch Polarprozesse gewonnen werden -- unter. Die noch unbestimmten Koeffizienten $a_i$ sind rationale Zahlen; da hier die $f_i(\xi)$ ganzrationale Zahlkoeffizienten besitzen. Schreibt man [2] in der Form:
\srcnumdisplay[4.0em]{[2a]}{%
        F=\Phi+\Delta F_1,}
so kommt durch Spezialisierung der bei Fischer in der Einleitung III und in \S~6 II (S. 41) angegebenen Formel
\srcnumdisplay[4.0em]{[7]}{%
        F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],}
\srcfntext{6)}{Diese spezialisierte Formel benutzt Kerim in seiner demnächst erscheinenden Erlanger Dissertation in der Anwendung auf ,,Trägheitsformen``.}
wo wieder die $\alpha_i$ \NFolio{16}{29}rationale, nur vom Grad von $F$ abhängende Zahlen sind.

Die Iteration führt zu:
\[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\]
wo jeweils die $\Phi_i$ die den $F_i$ entsprechenden Normalformen sind. Da die $F_i$ in $z$ vom Grade $(p-i)$ sind, kommt nach [4] und [6]:
\srcnumdisplay[4.0em]{\vspace*{1.45em}[8]}{%
\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i;\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}F_i.
\end{gathered}}
Der Formel [7] entspricht:
\[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{und durch Iteration}
\]
\srcnumdisplay[4.0em]{[9]}{%
\begin{gathered}
{}=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F\\
(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\end{gathered}}
\emph{Vermöge} [8] \emph{und} [9] \emph{ist in der Reihenentwicklung}
\[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p
\]
\emph{die im angegebenen Sinn explizite Darstellung erreicht.}

Wendet man auf [7] die identische Umformung: --- $\Omega\Delta F=PF$ --- an, wo $P$ Polarprozesse bedeuten,\srcfn{7)}{Vgl. etwa F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, Formel (5).} so kommt, wegen der Vertauschbarkeit dieser Prozesse mit dem $\Omega$-Prozeß, die bekannte Formel:
\[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF,
\]
und daraus folgt in Verbindung mit [8] oder mit den Überlegungen a. a. O. die bekannte Fassung der Reihenentwicklung, wie etwa in (3) a. a. O. Handelt es sich um $n$ Reihen von $n$ Variabeln, $x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$; so wird entsprechend:
$
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
$
und ebenso ist $\Delta$ und $\Omega$ für $n$ Reihen zu definieren.

2. Für die Normalform der $F(t_i,t_{ik},t_{ikl},\ldots)$ sind die $f_i(\xi),f_{ik}(\xi),\ldots$ gegeben durch die ein-, zwei- bis $(n-1)$-reihigen Determinanten
\[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\]
Somit kommt als Spezialisierung von [5]:
\[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr);\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\]
wo $\lambda_1,\lambda_2\ldots$ die Gradzahlen in $t_i,t_{ik},\ldots$ bedeuten.

Aus \NFolio{16}{30}invariantentheoretischen Überlegungen (es lassen sich nämlich alle Invarianten von $F$, die linear in den Koeffizienten sind, linear zusammensetzen aus $F$ und aus Formen aus $M$, also insbesondere auch das nicht zu $M$ gehörende $SF$)\srcfn{8)}{Dies folgt etwa aus \S~6 und \S~7, 2. meiner zitierten Arbeit ,,Zur Invariantentheorie der Formen von $n$ Variabeln``.} folgt hier die Kongruenz: $\Phi\equiv a_1SF\modu{M}$, und wegen der Normalformeigenschaft daraus anstelle von [4] die einfache Relation:
\srcnumdisplay[4.0em]{[10]}{\Phi=a_1SF=a_1S\Phi.}
Die zweite Gleichung gilt, da die Anwendung von $S$ jede Form aus $M$ zum Verschwinden bringt. Formel [10] zeigt, daß die Normalform $\Phi$ selbst zugleich Eigenfunktion ist; und zwar gibt es nach der obigen Invariantenüberlegung keine weiteren Eigenfunktionen, die zugleich Invarianten von $F$ sind (vgl. zu [10] Deruyts, Formel (10) und (10')).

\begin{center}
\textbf{Berichtigungen.}
\end{center}

1. In der Arbeit ,,Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen`` (Math. Ann. 77) ist Seite 121, Zeile 8 von oben, Z. 9 v. o. und Z. 11 v. u. der Körper $(H,Y)$ zu ersetzen durch den ,,Körper $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$, wo $Y',\ldots,Y^{(\lambda_0-1)}$ die Konjugierten von $Y$ inbezug auf $H$ bedeuten.`` Entsprechend ist S. 120, Z. 5 v. o. u. S. 121, Z. 9 von o. $(H,y)$ zu ersetzen durch $(H,y,y',\ldots,y^{(\lambda_0-1)})$.

2. In der Arbeit ,,Gleichungen mit vorgeschriebener Gruppe`` (Math. Ann. 78) muß es bei der Formulierung des Hilbertschen Irreduzibilitätssatzes -- S. 222, Z. 3 v. u. -- anstatt ,,Zahlkörper $\Omega$`` genauer heißen: ,,\emph{endlicher algebraischer} Zahlkörper $\Omega$``, worauf mich Herr Ostrowski aufmerksam macht. In der Tat ist ja etwa in bezug auf den Körper \emph{aller} algebraischen Zahlen die Gruppe jeder Gleichung mit algebraischen Zahlkoeffizienten die identische. -- Entsprechend ist in der Einleitung unter ,,beliebiger Rationalitätsbereich`` zu verstehen ein endlicher algebraischer Zahlkörper, dem noch endlich viele Parameter adjungiert werden können, oder einer der so entstehenden Zwischenkörper.

\begin{center}
(Angenommen September 1919.)
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{11. Sitzung Freitag, den 23. September 1921, vormittags 11 Uhr.}\\
(Vorsitz Loewy.)
\end{center}

\begin{center}
\textbf{1. E. Noether: Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie.}
\end{center}

Kurt Hentzelt ist seit Oktober 1914 vor Dixmuiden vermißt und muß zu den Toten gezählt werden. Die wesentlichsten Teile seiner Erlanger Dissertation -- die er lückenlos aufgebaut, aber fast unverständlich dargestellt, hinterlassen hat -- will ich demnächst in freier Bearbeitung in den Mathematischen Annalen veröffentlichen.

Es handelt sich um das \srcspaced{allgemeine Problem der Eliminationstheorie}, die gemeinsamen Nullstellen aller Polynome eines Ideals $\mathfrak M$ aus Polynomen zu bestimmen. Unterwirft man die Veränderlichen vorher einer linearen Transformation mit unbestimmten Koeffizienten, so läßt das Hauptresultat sich so aussprechen:

\srcspaced{Dem Ideal $\mathfrak M$ läßt sich eindeutig eine Resultantenform zuordnen:
$
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots R^{(i)}(x_i\ldots x_n)\ldots R^{(n)}(x_n)\equiv 0(\mathfrak M)$,
derart, daß $R_{\mathfrak M}$ für alle Nullstellen von $\mathfrak M$ und nur für diese verschwindet. Ist $\mathfrak N$ ein Teiler von $\mathfrak M$, und stimmen $R_{\mathfrak N}$ und $R_{\mathfrak M}$ überein, so stimmen auch $\mathfrak N$ und $\mathfrak M$ selbst überein.}

Der zweite Teil des Satzes zeigt, daß die Resultantenform die Nullstellen in \srcspaced{charakteristischer Multiplizität} liefert. Er beruht darauf, daß sich $\mathfrak M$ als Linearformenmodul in den Potenzprodukten von $x_1,\ldots x_{i-1}$ auffassen läßt; die einzelnen Faktoren $R^{(i)}(x_i\ldots x_n)$ von $R_{\mathfrak M}$ werden dann die Normen des jeweiligen \glqq{}Grundmoduls\grqq{} nach diesem Modul, wenn $x_{i+1},\ldots x_n$ dem Koeffizientenbereich adjungiert ist. Zieht man die abstrakte Idealtheorie heran, so ergibt sich hierfür die folgende Deutung: Ist $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$ eine Zerlegung von $\mathfrak M$ in primäre Ideale $\mathfrak Q_\lambda$, $\mathfrak L$ das Komplement von $\mathfrak Q$, so entspricht dem Ideal $\mathfrak Q$ ein primärer Faktor $Q^{(i)}(x_i\ldots x_n)$ von $R^{(i)}(x_i\ldots x_n)$, der im oben angegebenen Sinn die Norm von $\mathfrak L$ nach $\mathfrak Q$ darstellt.

\PaperStart{19}{1921}{Idealtheorie in Ringbereichen}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Idealtheorie in Ringbereichen.}\par
\vspace{0.7em}
Von\par
\vspace{0.25em}
Emmy Noether in Göttingen.\par\smallskip\emph{Math. Ann. 83 (1921), S.~24--66}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries Inhaltsverzeichnis.}
\end{center}
\noindent \Historic{19-0}{Einleitung.}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{\S~1. \textbf{Ringbereich, Ideal, Endlichkeitsbedingung.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{\S~2. \textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{\S~3. \textbf{Anzahlgleichheit der Komponenten bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{\S~4. \textbf{\protect\Example{78}Primäre Ideale. Eindeutigkeit der zugehörigen \protect\Example{77}Primideale bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{\S~5. \textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen. Eindeutigkeit der zugehörigen Primideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{\S~6. \textbf{Eindeutige Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von relativprim-irreduziblen Idealen.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{\S~7. \textbf{Eindeutigkeit der isolierten Ideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{\S~8. \textbf{Eindeutige Darstellung eines Ideals als Produkt von teilerfremd-irreduziblen Idealen.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{\S~9. \textbf{Ausdehnung der Untersuchung auf Moduln. Anzahlgleichheit der Komponenten bei Zerlegungen in irreduzible Moduln.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{\S~10. \textbf{Spezialfall des Polynombereiches.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{\S~11. \textbf{Beispiele aus der Zahlentheorie und der Theorie der Differentialausdrücke.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{\S~12. \textbf{Beispiel aus der Elementarteilertheorie.}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}Einleitung.}\end{center}\nopagebreak[4]
Den Inhalt der vorliegenden Arbeit bildet die \emph{Übertragung der Zerlegungssätze der ganzen rationalen Zahlen, bzw. der Ideale in algebraischen Zahlkörpern, auf Ideale in beliebigen Integritäts-, allgemeiner Ringbereichen}. Zum Verständnis \NFolio{19}{25}dieser Übertragung seien vorerst für die ganzen rationalen Zahlen die Zerlegungssätze etwas abweichend von der üblichen Formulierung angegeben.

Faßt man in
\[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\]
die Primzahlpotenzen $q_i$ als Komponenten der Zerlegung auf, so kommen diesen Komponenten die folgenden charakteristischen Eigenschaften zu:

1. Sie sind \emph{paarweise teilerfremd}; aber kein $q$ ist als Produkt paarweise teilerfremder Zahlen darstellbar, also besteht in diesem Sinne Irreduzibilität. Aus der paarweisen Teilerfremdheit folgt noch, daß das Produkt $q_1\cdots q_\sigma$ gleich dem kleinsten gemeinsamen Vielfachen $[q_1\cdots q_\sigma]$ wird.

2. Je zwei der Komponenten, $q_i$ und $q_k$, sind \emph{relativprim}; d.~h. ist $b\cdot q_i$ durch $q_k$ teilbar, so ist $b$ durch $q_k$ teilbar. Auch in diesem Sinne besteht Irreduzibilität.

3. Jedes $q$ ist \emph{primär}; d.~h. ist ein Produkt $b\cdot c$ durch $q$ teilbar, aber $b$ nicht teilbar, so ist eine Potenz\footnote{Ist diese Potenz stets die erste, so handelt es sich bekanntlich um Primzahlen.} von $c$ teilbar. Die Darstellung ist ferner eine solche durch \emph{größte primäre Komponenten}, da das Produkt zweier verschiedener $q$ nicht mehr primär ist. Auch in bezug auf die Zerlegung in größte primäre Komponenten sind die $q$ irreduzibel.

4. Jedes $q$ ist \emph{irreduzibel} in dem Sinne, daß es sich nicht als kleinstes gemeinsames Vielfaches von zwei echten Teilern darstellen läßt.

Der Zusammenhang dieser primären Zahlen $q$ mit den Primzahlen $p$ besteht darin, daß es zu jedem $q$ ein und (vom Vorzeichen abgesehen) nur ein $p$ gibt, das \protect\Example{99}Teiler von $q$ ist und von dem eine Potenz durch $q$ teilbar ist: die zugehörige Primzahl. Ist $p^\varrho$ die niedrigste derartige Potenz -- $\varrho$ der Exponent von $q$ --, so wird hier insbesondere $p^\varrho$ gleich $q$. Der \emph{Eindeutigkeitssatz} läßt sich nun so aussprechen:

\emph{Bei zwei verschiedenen Zerlegungen einer ganzen rationalen Zahl in die irreduziblen, größten \protect\Example{79}primären Komponenten $q$ stimmen die Anzahl der Komponenten, die zugehörigen Primzahlen (bis auf das Vorzeichen) und die Exponenten überein. Wegen $p^\varrho=q$ folgt hieraus auch das Übereinstimmen der $q$ selbst (bis auf das Vorzeichen).}

Die durch das Vorzeichen gegebene Unbestimmtheit wird bekanntlich aufgehoben, wenn man statt der Zahlen die aus ihnen abgeleiteten Ideale (alle \NFolio{19}{26}durch $a$ teilbaren Zahlen) betrachtet; dann gilt die Formulierung genau so für die eindeutige Zerlegung der Ideale der (endlichen) algebraischen Zahlkörper in Primidealpotenzen.

Im folgenden wird nun (\S~1) ein allgemeiner Ringbereich zugrunde gelegt, der nur der \emph{Endlichkeitsbedingung} genügen muß, daß jedes Ideal des Bereichs eine endliche Idealbasis besitzt. Ohne eine solche Endlichkeitsbedingung brauchten nämlich keine irreduziblen und Prim-Ideale zu existieren, wie der Bereich \emph{aller ganzen algebraischen Zahlen} zeigt, in dem es \emph{keine Zerlegung in Primideale} gibt.

Es zeigt sich, daß -- entsprechend den vier charakteristischen Eigenschaften der Komponenten $q$ -- im allgemeinen \emph{vier getrennte Zerlegungen existieren, die jeweils durch Unterspaltung auseinander hervorgehen}. Dabei handelt es sich bei der Zerlegung in teilerfremd-irreduzible Ideale um eine Produktdarstellung, bei den übrigen drei Zerlegungen um eine reduzierte (\S~2) Darstellung als kleinstes gemeinsames Vielfaches. Auch der \emph{Zusammenhang} zwischen primärem Ideal -- auch die irreduziblen Ideale sind primär -- und zugehörigem Primideal bleibt erhalten: Zu jedem primären Ideal $\ideal Q$ ist eindeutig ein zugehöriges Primideal $\ideal P$ bestimmt, das Teiler von $\ideal Q$ ist, und von dem eine Potenz durch $\ideal Q$ teilbar wird. Ist $\ideal P^\varrho$ die niedrigste derartige Potenz -- $\varrho$ der Exponent von $\ideal Q$ --, so braucht aber hier $\ideal P^\varrho$ nicht mit $\ideal Q$ übereinzustimmen. Der \emph{Eindeutigkeitssatz} spricht sich nun so aus:

\emph{Die Zerlegungen 1 und 2 sind eindeutig; bei zwei verschiedenen Zerlegungen 3 oder 4 stimmen die Anzahl der Komponenten und die zugehörigen Primideale überein}\footnote{Vermutlich gilt darüber hinaus auch das Übereinstimmen der Exponenten, und noch allgemeiner die Isomorphie entsprechender Komponenten.}\emph{; die unter den Komponenten auftretenden isolierten Ideale (\S~7) sind eindeutig bestimmt.}

Zum Beweise der Zerlegungssätze wird aus der Endlichkeitsbedingung der zuerst von Dedekind für endliche Zahlenmoduln ausgesprochene ,,Satz von der endlichen Kette`` gefolgert und daraus die Darstellung 4 eines jeden Ideals als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen abgeleitet. Durch Umformung des Begriffs der Reduzibilität einer Komponente ergibt sich daraus der grundlegende \emph{Eindeutigkeitssatz für die Zerlegung 4 in irreduzible Ideale}. Durch Zusammenfassen von je endlich vielen Komponenten wird zu den übrigen Zerlegungen aufgestiegen, deren Eindeutigkeitssätze sich als Folge von Eindeutigkeitssatz 4 ergeben.

Schließlich wird gezeigt (\S~9), daß die Darstellung durch endlich viele irreduzible \NFolio{19}{27}Komponenten auch unter geringeren Voraussetzungen statthat; die Kommutativität des Ringbereiches ist nicht erforderlich, und es genügt, an Stelle eines Ideals einen \protect\Example{66}Modul in bezug auf den Bereich zu betrachten. In diesem allgemeineren Fall gilt noch die Anzahlgleichheit der Komponenten bei zwei verschiedenen Zerlegungen, während die Begriffe prim und primär an Kommutativität und Idealbegriff gebunden sind; dagegen bleibt der Begriff teilerfremd bei Idealen in nichtkommutativen Bereichen erhalten.

Der einfachste Ringbereich, für den tatsächlich die vier getrennten Zerlegungen auftreten, ist der Bereich aller Polynome von $n$ Variablen mit beliebigen komplexen Koeffizienten. Die einzelnen Zerlegungen lassen sich hier irrational durch das Verhalten der algebraischen Gebilde deuten, und der Eindeutigkeitssatz für die zugehörigen Primideale entspricht dem Fundamentalsatz der Eliminationstheorie von der eindeutigen Zerlegbarkeit der algebraischen Gebilde in irreduzible. Weitere Beispiele sind gegeben durch alle endlichen Integritätsbereiche aus Polynomen (\S~10). Aber auch der einfache Bereich aller geraden Zahlen, allgemeiner aller durch eine feste Zahl teilbaren Zahlen, bietet schon ein Beispiel von teilweise getrennten Zerlegungen (\S~11). Ein Beispiel der Idealtheorie in nichtkommutativen Bereichen liefert die Elementarteilertheorie (\S~12), wo eindeutige Zerlegung in irreduzible Ideale, bzw. Klassen besteht. Diese irreduziblen Klassen charakterisieren vollständig die irreduziblen Bestandteile der Elementarteiler, können vielleicht für Bereiche, wo die gewöhnliche Elementarteilertheorie versagt, als deren Äquivalent angesehen werden.

Über die vorhandene Literatur ist das Folgende zu bemerken: Die Zerlegung in größte primäre Ideale ist für den Polynombereich mit beliebigen komplexen bzw. ganzzahligen Koeffizienten von Lasker gegeben, von Macaulay in einzelnen Punkten weitergeführt.\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), S. 20, Satz VII und XIII. -- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), S. 66.} Beide stützen sich auf die Eliminationstheorie, benutzen also die Tatsache, daß ein Polynom sich eindeutig als Produkt von irreduziblen Polynomen darstellen läßt. Tatsächlich sind die Zerlegungssätze für Ideale von dieser Voraussetzung unabhängig, wie die Idealtheorie in algebraischen Zahlkörpern vermuten läßt und wie die vorliegende Arbeit zeigt. Auch das primäre Ideal ist bei Lasker und Macaulay unter Zugrundelegung von Begriffen aus der Eliminationstheorie definiert.

Die Zerlegung in irreduzible Ideale und die in relativprim-irreduzible \NFolio{19}{28}scheint in der Literatur auch für den Polynombereich nicht bemerkt; nur bei Macaulay findet sich eine Bemerkung über die Eindeutigkeit der isolierten primären Ideale.

Die Zerlegung in teilerfremd-irreduzible Ideale ist für den Polynombereich von Schmeidler\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), S. 29.} gegeben, unter Benutzung der Eliminationstheorie für den Endlichkeitsnachweis. Doch ist hier der Eindeutigkeitssatz nur für Klassen von Idealen, nicht für die Ideale selbst ausgesprochen. Dieser letztere Eindeutigkeitssatz findet sich in einer gemeinsamen Arbeit,\footnote{E. Noether -- W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), S. 1.} wo es sich um Ideale in nichtkommutativen Polynombereichen handelt. Hier wird nur von der endlichen Idealbasis Gebrauch gemacht, Sätze und Methoden bleiben also für allgemeine Ringbereiche bestehen, lassen sich durch die vorliegende Arbeit in bezug auf die Anzahlgleichheit verschärfen (\S~11). Die vorliegenden Untersuchungen stellen eine starke Verallgemeinerung und Weiterentwicklung der diesen beiden Arbeiten zugrunde liegenden Begriffsbildungen dar. Das Wesentliche der beiden Arbeiten ist der Übergang von der Darstellung als kleinstes gemeinsames Vielfaches zu einer additiven Zerlegung des Systems der Restklassen. Hier wird der einfacheren Darstellung halber wieder beim kleinsten gemeinsamen Vielfachen geblieben; der additiven Zerlegung entspricht dann die Umformung des Begriffs der Reduzibilität in eine Eigenschaft des Komplements (\S~3). Doch lassen sich nach Überlegungen, die wesentlich denen der gemeinsamen Arbeit entsprechen, alle angegebenen Sätze auch als additive Zerlegungssätze für das System der Restklassen und gewisser Teilsysteme auffassen. Dieses System der Restklassen bildet einen Ring von gleicher Allgemeinheit wie der ursprünglich zugrunde gelegte; es kann nämlich jeder Ring aufgefaßt werden als System der Restklassen desjenigen Ideals, das der Gesamtheit der identischen Relationen zwischen den Ringelementen entspricht; oder auch einem Teilsystem dieser Relationen, indem man die übrigen Relationen auch im Bereich als erfüllt annimmt.

Diese Bemerkung gibt auch die Einordnung der Arbeiten von Fraenkel.\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), S. 139. Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), S. 121.} Fraenkel betrachtet additive Zerlegungen von Ringen, die solchen einschränkenden Bedingungen unterworfen werden (Existenz regulärer Elemente, Division durch diese, Zerlegbarkeitsbedingung), daß für das entsprechende Ideal die vier Zerlegungen zusammenfallen. Wegen dieses Zusammenfallens \NFolio{19}{29}bedeutet auch seine Endlichkeitsbedingung, daß das Ideal nur endlich viele echte Teiler besitzen soll -- von der übrigens teilweise abgesehen wird --, keine stärkere Einschränkung als unsere. Der Ausgangspunkt Fraenkels ist durch die andersartigen, im wesentlichen algebraischen Ziele seiner Arbeiten bedingt; durch algebraische Erweiterung gelangt er dann zu allgemeineren Ringen mit weniger einschränkenden Bedingungen.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{Ringbereich, Ideal, Endlichkeitsbedingung.}
\end{center}\nopagebreak[4]

\textbf{1.} Der zugrunde gelegte Bereich $\Sigma$ sei ein (kommutativer) \emph{Ring} in abstrakter Definition\footnote{Die Definition ist der Fraenkelschen Habilitationsschrift entnommen, unter Weglassung dessen einschränkender Bedingungen 6, I und II; dafür mußte das kommutative Gesetz der Addition mit aufgenommen werden. Es handelt sich also um die den Körper definierenden Gesetze unter Weglassung der Umkehrbarkeit der Multiplikation.}; d.~h. $\Sigma$ bestehe aus einem System von Elementen $a,b,c,\ldots,f,g,h,\ldots$, in dem eine den üblichen Bedingungen genügende Relation als \emph{Gleichheit} definiert ist; und in dem durch zwei Operationen (Verknüpfungsarten), \emph{Addition} und \emph{Multiplikation}, aus je zwei Ringelementen $a$ und $b$ stets eindeutig je ein drittes als Summe $a+b$ und als Produkt $a\cdot b$ gewonnen wird. Der Ring und die sonst ganz willkürlichen Operationen müssen dabei den folgenden Gesetzen genügen:
\begin{enumerate}
\item \emph{Dem assoziativen Gesetz der Addition: $(a+b)+c=a+(b+c)$.}
\item \emph{Dem kommutativen Gesetz der Addition: $a+b=b+a$.}
\item \emph{Dem assoziativen Gesetz der Multiplikation: $(a\cdot b)\cdot c=a\cdot(b\cdot c)$.}
\item \emph{Dem kommutativen Gesetz der Multiplikation: $a\cdot b=b\cdot a$.}
\item \emph{Dem distributiven Gesetz: $a\cdot(b+c)=a\cdot b+a\cdot c$.}
\item \emph{Dem Gesetz der unbeschränkten und eindeutigen Subtraktion.} Es gibt in $\Sigma$ ein einziges Element $x$, das die Gleichung $a+x=b$ befriedigt. (Man bezeichnet $x=b-a$.)
\end{enumerate}
Aus diesen Eigenschaften folgt die Existenz der Null; ein Ring braucht aber keine Einheit zu besitzen; und es kann das Produkt zweier Elemente verschwinden, ohne daß ein Faktor verschwindet. Ringe, für die aus dem Verschwinden eines Produktes stets das Verschwinden eines Faktors folgt, und die außerdem eine Einheit besitzen, werden als \emph{eigentliche Integritätsbereiche} bezeichnet. Für die endliche Summe $a+a\ldots+a$ führen wir die übliche abkürzende Bezeichnung $na$ ein, wobei die ganzen Zahlen $n$ lediglich als abkürzende Zeichen, nicht als Ringelemente zu betrachten sind, und durch $a=1\cdot a$, $na+a=(n+1)a$ rekurrierend definiert sind.

\textbf{2.} Unter einem \emph{Ideal} $\ideal M$\footnote{Ideale werden mit großen deutschen Buchstaben bezeichnet. $\ideal M$ soll an das Beispiel des gewöhnlich als ,,Modul`` oder Formenmodul bezeichneten Ideals aus Polynomen erinnern. Übrigens benutzen die \S\S~1--3 nur die Modul- und nicht die Idealeigenschaft; vgl. dazu \S~9.} in $\Sigma$ \NFolio{19}{30}werde ein System von Elementen aus $\Sigma$ verstanden, das den beiden Bedingungen genügt:
\begin{enumerate}
\item \emph{$\ideal M$ enthält neben $f$ auch $a\cdot f$, wo $a$ ein beliebiges Element aus $\Sigma$ ist.}
\item \emph{$\ideal M$ enthält neben $f$ und $g$ auch die Differenz $f-g$}; also neben $f$ auch $nf$ für jede ganze Zahl $n$.
\end{enumerate}
Ist $f$ Element von $\ideal M$, so drücken wir das wie üblich durch $f\equiv0(\ideal M)$ aus; und sagen, \emph{$f$ ist durch $\ideal M$ teilbar}. Ist jedes Element von $\ideal N$ zugleich Element von $\ideal M$, also teilbar durch $\ideal M$, so sagen wir: \emph{$\ideal N$ ist durch $\ideal M$ teilbar}; in Zeichen: $\ideal N\equiv0(\ideal M)$. $\ideal M$ heißt \emph{echter Teiler} von $\ideal N$, wenn es von $\ideal N$ verschiedene Elemente enthält, also nicht umgekehrt durch $\ideal N$ teilbar ist. Aus $\ideal N\equiv0(\ideal M)$; $\ideal M\equiv0(\ideal N)$ folgt $\ideal N=\ideal M$.

Auch die übrigen bekannten Begriffe bleiben wörtlich erhalten. Unter dem \emph{\protect\Example{40}größten gemeinsamen Teiler} zweier Ideale $\ideal A$ und $\ideal B$ -- $\ideal D=(\ideal A,\ideal B)$ -- verstehen wir die Gesamtheit der Elemente, die sich in der Form $a+b$ darstellen lassen, wo $a$ alle Elemente aus $\ideal A$, $b$ alle aus $\ideal B$ durchläuft; $\ideal D$ wird wieder ein Ideal. Ebenso ist der größte gemeinsame Teiler von unendlich vielen Idealen -- $\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$ -- definiert als Gesamtheit der Elemente $d$, die sich darstellen lassen als Summe der Elemente von jeweils endlich vielen Idealen: $d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$; auch hier wird $\ideal D$ wieder ein Ideal.

Enthält das Ideal $\ideal M$ insbesondere eine endliche Anzahl von Elementen $f_1,f_2,\ldots,f_\varrho$ derart, daß
\[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{d. h.}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\]
wird für jedes $f\equiv0(\ideal M)$, wobei die $a_i$ Größen des \emph{Ringbereiches}, die $n_i$ ganze Zahlen sind, so wird $\ideal M$ als \emph{endliches Ideal} bezeichnet; $f_1,\ldots,f_\varrho$ als eine \emph{\protect\Example{45}Idealbasis}.

Wir legen nun im folgenden nur \emph{solche Ringe $\Sigma$ zugrunde, die die {\textls[25]{Endlichkeitsbedingung}} erfüllen: Jedes Ideal in $\Sigma$ ist ein endliches, besitzt also eine Idealbasis.}

\textbf{3.} Aus der Endlichkeitsbedingung folgt direkt der allen folgenden Überlegungen zugrunde liegende

\textbf{Satz I} (\emph{\protect\Example{93}Satz von der endlichen Kette})\footnote{Zuerst ausgesprochen für Zahlenmoduln von Dedekind: Zahlentheorie, Suppl. XI, \S~172, Satz VIII (4. Auflage); unser Beweis und die Bezeichnung ,,Kette`` ist von dort übernommen. Für Ideale aus Polynomen bei Lasker, a.~a.~O. S. 56 (Hilfssatz). Der Satz findet aber in beiden Fällen nur vereinzelte Anwendung. Unsere Anwendungen beruhen durchweg auf dem \emph{Auswahlpostulat}.}: \emph{Ist $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ ein abzählbar unendliches System von Idealen in $\Sigma$, von denen jedes durch das folgende teilbar ist, so sind von einem endlichen Index $n$ an alle Ideale identisch, $\ideal M_n=\ideal M_{n+1}=\cdots$. \textup{M.~a.~W.:} Bildet $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ eine einfach geordnete Kette von Idealen derart, daß jedes Ideal ein echter Teiler des unmittelbar vorangehenden ist, so bricht die Kette im Endlichen ab.}

Es sei nämlich $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ \NFolio{19}{31}der größte gemeinsame Teiler des Systems und $f_1\ldots f_k$ eine infolge der Endlichkeitsbedingung stets existierende Basis von $\ideal D$. Dann folgt aus der Teilbarkeitsvoraussetzung, daß jedes Element von $\ideal D$ zugleich Element eines Ideals der Kette ist; denn aus
\[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\]
folgt $g\equiv0(\ideal M_s)$ und also $f\equiv0(\ideal M_s)$. Entsprechendes gilt, wenn $f$ Summe von mehreren Bestandteilen ist. Es gibt also auch einen endlichen Index $n$, derart, daß
\[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\]
Da umgekehrt $\ideal M_n\equiv0(\ideal D)$, so wird $\ideal M_n=\ideal D$; und da weiter
\[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\]
so wird auch $\ideal M_{n+i}=\ideal D=\ideal M_n$ für jedes $i$, womit der Satz bewiesen ist.

Es sei bemerkt, daß aus diesem Satz umgekehrt wieder die Existenz der Idealbasis folgt, so daß die \emph{Endlichkeitsbedingung auch in dieser basisfreien Form} hätte ausgesprochen werden können.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen.}
\end{center}\nopagebreak[4]

Das \emph{\protect\Example{56}kleinste gemeinsame Vielfache} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$ der Ideale $\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ sei wie üblich definiert als Gesamtheit der Elemente, die sowohl durch $\ideal B_1$, wie durch $\ideal B_2$, $\ldots$ wie durch $\ideal B_k$ teilbar sind; in Zeichen:
\[
 \text{aus } f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{folgt: }\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k])
\]
und umgekehrt. Das kleinste gemeinsame Vielfache wird wieder ein Ideal; die Ideale $\ideal B_i$ bezeichnen wir auch als \emph{Komponenten der Zerlegung}.

\textbf{Definition I.} \emph{Eine Darstellung $\ideal M=[\ideal B_1\cdots\ideal B_k]$ heißt reduzierte Darstellung, wenn kein $\ideal B_i$ im kleinsten gemeinsamen Vielfachen $\ideal A_i$ der übrigen Ideale aufgeht, und wenn kein $\ideal B_i$ sich durch einen echten Teiler ersetzen läßt\footnote{Ein Beispiel einer nicht reduzierten Darstellung ist: $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ für jeden Exponenten $\lambda\ge2$; die $\lambda=1$ entsprechende Darstellung $[(x),(x^2,y)]$ ist eine zugehörige reduzierte. (Diese Darstellung gab mir der im Krieg gefallene K. Hentzelt als einfachstes Beispiel einer nicht eindeutigen Zerlegung in primäre Ideale an.)}. Sind die Bedingungen nur für das Ideal $\ideal B_i$ erfüllt, so \NFolio{19}{32}heißt die Darstellung reduziert in bezug auf $\ideal B_i$. Das kleinste gemeinsame Vielfache $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ wird als Komplement von $\ideal B_i$ bezeichnet. Darstellungen, bei denen nur die erste Bedingung erfüllt ist, heißen kürzeste Darstellungen.}

Es genügt nun, sich bei der Darstellung eines Ideals als kleinstes gemeinsames Vielfaches auf reduzierte Darstellungen zu beschränken, nach

\textbf{Hilfssatz I.} \emph{Jede Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich vielen Idealen läßt sich auf mindestens eine Art durch eine reduzierte Darstellung ersetzen; eine solche Darstellung läßt sich insbesondere erreichen durch sukzessive Zerlegung.}

Sei nämlich $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ eine beliebige Darstellung von $\ideal M$, so lassen wir der Reihe nach diejenigen $\ideal B_i^*$ fort, die im kleinsten gemeinsamen Vielfachen der stehen gelassenen aufgehen. Da die übrigen Ideale noch $\ideal M$ ergeben, ist in der so entstehenden Darstellung:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\]
dann die erste Bedingung erfüllt, sie ist also eine kürzeste Darstellung; und diese Bedingung bleibt erfüllt, wenn man irgendein $\ideal B_i$ durch einen echten Teiler ersetzt. Die zweite Bedingung aber ist nach dem Satz von der endlichen Kette (Satz I) stets erfüllbar. Denn sei gesetzt:
\[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\]
wo jedes $\ideal B_i^{(\nu)}$ ein echter Teiler des unmittelbar vorangehenden ist, so muß nach diesem Satz die Kette $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ im Endlichen abbrechen; in der Darstellung: $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ läßt sich also $\ideal B_i^{(n)}$ durch keinen echten Teiler ersetzen; und dies gilt a fortiori, wenn man $\ideal A_i$ durch einen echten Teiler ersetzt. Wendet man also das Verfahren der Reihe nach auf jedes $\ideal B_i$ an, indem man jeweils das Komplement mit den schon reduzierten $\ideal B$ bildet, so entsteht eine reduzierte Darstellung.\footnote{Daß eine solche durch die gegebene Darstellung nicht eindeutig definiert ist, zeigt das vorige Beispiel. Für $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$, wo $\lambda\ge2$, ist neben $[(x),(x^2,y)]$ auch $[(x),(x^2,\mu x+y)]$ für beliebiges $\mu$ eine reduzierte Darstellung.}

Um eine solche Darstellung sukzessiv zu gewinnen, ist zu zeigen, daß aus den einzelnen reduzierten Darstellungen:
\[
 \ideal M=[\ideal B_1,\ideal C_1],\quad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\]
folgt, daß auch die daraus entstehende Darstellung: $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$ reduziert ist. Dazu genügt es zu zeigen, daß mit den reduzierten Darstellungen:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C];\qquad
 \ideal C=[\ideal C_1,\ideal C_2]
\]
auch $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$ reduziert ist. In der Tat geht hier nach Voraussetzung kein $\ideal B$ in \NFolio{19}{33}seinem Komplement auf; wäre dies für ein $\ideal C_i$ der Fall, so wäre gegen die Voraussetzung in der ersten Darstellung $\ideal C$ durch einen echten Teiler ersetzbar, da wegen der zweiten reduzierten Darstellung $\ideal C_1$ und $\ideal C_2$ echte Teiler von $\ideal C$ sind; die Darstellung wird also eine kürzeste. Ferner läßt sich nach Voraussetzung kein $\ideal B$ durch einen echten Teiler ersetzen; wäre dies für ein $\ideal C_i$ der Fall, so entspräche dies gegen Voraussetzung dem Ersetzen von $\ideal C$ durch einen echten Teiler, da die Darstellung für $\ideal C$ reduziert ist. Somit ist der \emph{Hilfssatz bewiesen}.

\textbf{Definition II.} \emph{Ein Ideal $\ideal M$ heißt reduzibel, wenn es als kleinstes gemeinsames Vielfaches von zwei echten Teilern darstellbar ist; im entgegengesetzten Fall heißt $\ideal M$ irreduzibel.}

Wir beweisen jetzt vermöge des Satzes I von der endlichen Kette unter Benutzung der reduzierten Darstellung

\textbf{Satz II.} \emph{Jedes Ideal ist darstellbar als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen.}\footnote{Daß eine solche Darstellung im allgemeinen nicht eindeutig ist, zeigt das vorige Beispiel: $(x^2,xy)=[(x),(x^2,\mu x+y)]$. Die beiden Komponenten sind bei beliebigem $\mu$ irreduzibel. Alle Teiler von $(x)$ sind nämlich von der Form $(x,g(y))$, wo $g(y)$ ein Polynom in $y$ bedeutet; also hat auch das kleinste gemeinsame Vielfache von zweien diese Form, wird also ein echter Teiler von $(x)$; $(x^2,\mu x+y)$ besitzt nur den \emph{einen} Teiler $(x,y)$, ist also notwendigerweise ebenfalls irreduzibel.}

Es ist nämlich ein beliebiges Ideal $\ideal M$ entweder irreduzibel; dann ist $\ideal M=[\ideal M]$ eine Darstellung, wie Satz II verlangt; oder aber es wird $\ideal M=[\ideal B_1,\ideal C_1]$, wo $\ideal B_1,\ideal C_1$ echte Teiler von $\ideal M$ sind, und wo die Darstellung nach Hilfssatz I als reduziert angenommen werden kann. Für $\ideal C_1$ gilt die gleiche Alternative; entweder es ist irreduzibel oder es gibt eine reduzierte Darstellung: $\ideal C_1=[\ideal B_2,\ideal C_2]$.

So fortfahrend erhält man die Reihe reduzierter Darstellungen:
\srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}}
In der Kette $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$ ist also jeweils $\ideal C_i$ ein echter Teiler des unmittelbar vorangehenden, und folglich bricht die Kette im Endlichen ab; es gibt einen Index $n$, so daß $\ideal C_n$ irreduzibel wird. Nach Hilfssatz I ist ferner die Darstellung $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ reduziert; $\ideal C_n$ kann also nicht in seinem Komplement $\ideal A_n$ aufgehen, und in der Darstellung: $\ideal M=[\ideal A_n,\ideal C_n]$ ist $\ideal C_n$ durch keinen echten Teiler ersetzbar. Ersetzt man \NFolio{19}{34}nötigenfalls $\ideal A_n$ durch einen echten Teiler\footnote{Tatsächlich ist die Darstellung auch in bezug auf $\ideal A_n$ reduziert, wie in \S~3 (Hilfssatz IV) als Umkehrung von Hilfssatz I gezeigt werden wird.}, so daß die Darstellung reduziert wird, so ist damit gezeigt, daß jedes \emph{reduzible Ideal eine reduzierte Darstellung als kleinstes gemeinsames Vielfaches eines irreduziblen und eines dazu komplementären Ideals zuläßt}. In der Reihe (1) können also ohne Beschränkung der Allgemeinheit alle $\ideal B_i$ als irreduzibel angenommen werden; die Wiederholung der obigen Schlußweise ergibt die Existenz eines irreduziblen $\ideal C_n$, womit \emph{Satz} II \emph{bewiesen ist}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{Anzahlgleichheit der Komponenten bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}
\end{center}\nopagebreak[4]

Zum Beweise der Anzahlgleichheit ist vorerst die Reduzibilität bzw. Irreduzibilität eines Ideals durch Eigenschaften seines Komplementes auszudrücken nach

\textbf{Satz III}\footnote{Satz III entspricht dem Übergang von den Moduln zu den Restgruppen in den Arbeiten von Schmeidler und Noether-Schmeidler (vgl. die Einleitung). Es entspricht $\ideal A$ der Restgruppe, $\ideal N_1$ und $\ideal N_2$ den Untergruppen, in welche die Restgruppe zerlegt wird.}. \emph{Die kürzeste Darstellung $\ideal M=[\ideal A,\ideal C]$ sei reduziert in bezug auf $\ideal C$. Dann ist die notwendige und hinreichende Bedingung dafür, daß $\ideal C$ reduzibel ist, die Existenz von zwei Idealen $\ideal N_1$ und $\ideal N_2$, die echte Teiler von $\ideal M$ sind, derart, daß}
\srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.}
Hieraus folgt noch: \emph{Sind die Bedingungen (2) erfüllt, und $\ideal C$ irreduzibel, so ist mindestens ein $\ideal N_i$ kein echter Teiler von $\ideal M$; $\ideal N_i=\ideal M$.}

Es sei $\ideal C=[\ideal C_1,\ideal C_2]$, wo $\ideal C_1,\ideal C_2$ echte Teiler von $\ideal C$ seien. Dann kommt:
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\]
Hier sind die Ideale $[\ideal A,\ideal C_i]$ echte Teiler von $\ideal M$, da sonst $[\ideal A,\ideal C]$ nicht reduziert in bezug auf $\ideal C$ wäre. Da auch die Teilbarkeit durch $\ideal A$ erfüllt ist, ist die \emph{Bedingung} (2) \emph{als notwendig erwiesen}. (Die Darstellung (2) ist nicht reduziert, da ein $[\ideal A,\ideal C_i]$ durch $\ideal C_i$ ersetzbar ist.)

Sei nun umgekehrt (2) erfüllt. Wir bilden die Ideale:
\[
 \ideal C_1=(\ideal C,\ideal N_1);\qquad
 \ideal C_2=(\ideal C,\ideal N_2);\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\]
Dann ist $\ideal C$ sowohl durch $\ideal C_1$, wie durch $\ideal C_2$, also auch durch das kleinste gemeinsame Vielfache $\ideal C^*$ teilbar. Um die Teilbarkeit von $\ideal C^*$ durch $\ideal C$ zu zeigen, sei
\[
 f\equiv0(\ideal C^*);\ \text{also}\ f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2)
 \quad\text{oder auch}\quad f=c+n_1;\quad f=\bar c+n_2,
\]
wo $c,\bar c,n_1,n_2$ Größen aus $\ideal C,\ideal N_1,\ideal N_2$ sind, also insbesondere $n_i$ durch $\ideal A$ teilbar ist. Somit ist die Differenz
\[
 g=c-\bar c=n_2-n_1
\]
\NFolio{19}{35}sowohl durch $\ideal C$ wie durch $\ideal A$, also durch $\ideal M$ teilbar. Wegen $n_1=n_2+m$ ist ferner $n_1$ (ebenso $n_2$) sowohl durch $\ideal N_1$ wie durch $\ideal N_2$, also durch $\ideal M$ teilbar. Also wird
\[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\]
$\ideal C_1$ und $\ideal C_2$ sind dabei echte Teiler von $\ideal C$; denn für $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$ wäre $\ideal N_i$ durch $\ideal C$ teilbar, also wäre $\ideal N_i$ wegen der Teilbarkeit durch $\ideal A$ gleich $\ideal M$ gegen die Voraussetzung. Somit ist $\ideal C=[\ideal C_1,\ideal C_2]$ als reduzibel erkannt; \emph{Satz} III \emph{bewiesen}.

Es sei bemerkt, daß fast die gleiche Überlegung noch das folgende zeigt:

\textbf{Hilfssatz II.} \emph{Läßt sich in einer kürzesten Darstellung $\ideal M=[\ideal A,\ideal C]$, das Ideal $\ideal C$ durch einen echten Teiler ersetzen, so ist $\ideal C$ reduzibel.}

Sei also:
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\]
und sei gesetzt:
\[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\]
dann ist wieder $\ideal C$ durch $\ideal C^*$ teilbar. Aus $f\equiv0(\ideal C^*)$ folgt ferner:
\[
 f=c_1=a+c.
\]
Die Differenz $a=c_1-c$ ist also sowohl durch $\ideal A$, wie durch $\ideal C_1$, folglich durch $\ideal M$ teilbar; also wird $c_1=c+m$; $f\equiv0(\ideal C)$; $\ideal C^*=\ideal C$.\par Da sowohl $\ideal C_1$ wie $(\ideal A,\ideal C)$ nach Voraussetzung echte Teiler von $\ideal C$ sind, ist somit $\ideal C=\ideal C^*$ als reduzibel erkannt.

Ein \emph{irreduzibles} $\ideal C$ läßt sich also nicht durch einen echten Teiler ersetzen.

Es seien jetzt \emph{zwei verschiedene kürzeste Darstellungen von $\ideal M$ als kleinstes gemeinsames Vielfaches von} (\emph{endlich}) \emph{vielen irreduziblen Idealen gegeben}:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\]
Diese Darstellungen sind nach der Bemerkung zu Hilfssatz II zugleich \emph{reduziert}. Dann beweisen wir vorerst

\textbf{Hilfssatz III.} \emph{Zu jedem Komplement $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$ gibt es ein Ideal $\ideal D_j$ derart, daß $\ideal M=[\ideal A_i,\ideal D_j]$ wird.}

Setzt man nämlich: $\ideal M=[\ideal D_1,\ideal C_1]$, $\ideal C_1=[\ideal D_2,\ideal C_{12}]$ usf., so kommt:
\[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\]
\NFolio{19}{36}Hier sind für $\ideal N_1=[\ideal A_i,\ideal D_1]$, $\ideal N_2=[\ideal A_i,\ideal C_1]$ die Bedingungen (2) von Satz III erfüllt, da $\ideal M=[\ideal A_i,\ideal B_i]$ reduziert in bezug auf $\ideal B_i$ ist und die Darstellung eine kürzeste ist. Da nun $\ideal B_i$ als \emph{irreduzibel} vorausgesetzt war, muß notwendig ein $\ideal N_i$ gleich $\ideal M$ werden.

Für $\ideal N_1=\ideal M$ wäre der Hilfssatz bewiesen; für $\ideal N_2=\ideal M$ kommt entsprechend: $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$, wo nach dem gleichen Schluß wieder eine Komponente gleich $\ideal M$ werden muß. So fortfahrend, kommt entweder: $\ideal M=[\ideal A_i,\ideal D_j]$, wo $j<l$; oder es wird $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$; wegen $\ideal C_{1\ldots l-1}=\ideal D_l$ ist damit der \emph{Hilfssatz bewiesen}.

Hieraus ergibt sich nun

\textbf{Satz IV.} \emph{Bei zwei verschiedenen kürzesten Darstellungen eines Ideals als kleinstes gemeinsames Vielfaches von irreduziblen ist die Anzahl der Komponenten die gleiche.}

Aus dem Hilfssatz ergibt sich nämlich für $i=1$:
\[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 =[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\]
Betrachtet man nun die beiden Zerlegungen:
\[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\]
und wiederholt den obigen Schluß in bezug auf das Komplement $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ von $\ideal B_2$, so kommt:
\[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
           =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k];
\]
und durch Fortsetzung des Verfahrens:
\[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\]
Da nun nach Voraussetzung die Darstellung $\ideal M=[\ideal D_1\cdots\ideal D_l]$ eine kürzeste ist, also kein $\ideal D$ weggelassen werden kann, müssen die \emph{verschiedenen} unter den $\ideal D_{j_i}$ alle $\ideal D$ erschöpfen; somit kommt: $k\ge l$. Vertauscht man im Hilfssatz und den anschließenden Schlüssen durchweg die $\ideal B$ mit den $\ideal D$, so kommt entsprechend: $l\ge k$, und somit $k=l$, womit die \emph{Anzahlgleichheit} bewiesen ist. -- Daraus ergibt sich noch, daß die Ideale $\ideal D_{j_i}$ alle untereinander verschieden sind, da sonst in einer kürzesten Darstellung durch die $\ideal D_{j_i}$ weniger als $k$ Komponenten auftreten würden; man kann also die Bezeichnung so wählen, daß $\ideal D_{j_i}=\ideal D_i$ wird. Aus dem gleichen Grunde sind auch alle Zwischendarstellungen $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ kürzeste und nach der Bemerkung zu Hilfssatz II somit reduzierte.

Die Anzahlgleichheit führt zu einer Umkehrung von Hilfssatz I durch

\textbf{Hilfssatz IV.} \emph{Faßt man in einer reduzierten Darstellung die Komponenten zu Gruppen zusammen und bildet deren kleinstes gemeinsames Vielfaches, so wird die entstehende Darstellung reduziert. \textup{M.~a.~W.:} Aus einer reduzierten Darstellung}
\[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\]
\emph{folgt, daß auch $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ reduziert ist, wenn $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$ gesetzt ist.}

Zuerst ist zu bemerken, daß $\ideal N_i$ nicht in seinem Komplement $\ideal L_i$ aufgehen \NFolio{19}{37}kann, da dies für keinen seiner Teiler $\ideal C_{ij}$ der Fall ist; die Darstellung ist also eine kürzeste. Um zu zeigen, daß $\ideal N_i$ durch keinen echten Teiler ersetzbar ist, lösen wir die $\ideal C$ in ihre irreduziblen Ideale $\ideal B$ auf\footnote{Darunter ist immer eine kürzeste, also reduzierte Darstellung durch die $\ideal B$ zu verstehen.}, so daß die (nach Hilfssatz I) reduzierten Darstellungen entstehen:
\[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\]
Es sei nun $\ideal M=[\ideal N_i^*,\ideal L_i]$ reduziert in bezug auf $\ideal N_i^*$, und $\ideal N_i^*$ ein \emph{echter} Teiler von $\ideal N_i$. Nach Hilfssatz II wird:
\[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)];
\]
und diese Darstellung ist notwendig reduziert in bezug auf $\ideal N_i^*$, da sich sonst $\ideal N_i^*$ auch in $\ideal M$ durch einen echten Teiler ersetzen ließe. Man ersetze nun gegebenenfalls auch $(\ideal N_i,\ideal L_i)$ durch einen echten Teiler, so daß eine reduzierte Darstellung für $\ideal N_i$ entsteht. Löst man jetzt die beiden Komponenten von $\ideal N_i$ in irreduzible Ideale auf, so setzt sich die Anzahl $\lambda_i$ der irreduziblen Ideale von $\ideal N_i$ additiv aus der der Komponenten zusammen; die Anzahl der dem echten Teiler $\ideal N_i^*$ entsprechenden irreduziblen Ideale wird also notwendig kleiner als $\lambda_i$. Dann führt aber auch die Auflösung von $\ideal M=[\ideal N_i^*,\ideal L_i]$ in irreduzible Ideale zu weniger als $\sum_i\lambda_i$ Idealen, im \emph{Widerspruch mit der Anzahlgleichheit}. Als Spezialfall $\sigma=2$ folgt noch, daß die Darstellung $\ideal M=[\ideal N_i,\ideal L_i]$ auch in bezug auf das Komplement $\ideal L_i$ reduziert ist.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{Primäre Ideale. Eindeutigkeit der zugehörigen Primideale bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}
\end{center}\nopagebreak[4]

Es handelt sich im folgenden um den Zusammenhang zwischen primären und irreduziblen Idealen.

\textbf{Definition III.} \emph{Ein Ideal $\ideal Q$ heißt primär, wenn aus $a\cdot b\equiv0(\ideal Q)$; $a\not\equiv0(\ideal Q)$ notwendig folgt: $b^\varkappa\equiv0(\ideal Q)$, wo der Exponent $\varkappa$ eine endliche Zahl ist.}

Die Definition läßt sich auch so aussprechen: Ist ein Produkt $a\cdot b$ durch $\ideal Q$ teilbar, so ist entweder ein Faktor teilbar oder eine Potenz jedes Faktors. \emph{Ist insbesondere $\varkappa$ stets gleich 1, so heißt das Ideal ein Primideal.}

Aus der Definition des primären (bzw. \NFolio{19}{38}Prim-) Ideals folgt vermöge der Basisexistenz die nur von Produkten von Idealen\footnote{Unter dem Produkte $\ideal A\cdot\ideal B$ zweier Ideale wird, wie üblich, das aus der Gesamtheit der Größen $a\cdot b$ und ihren endlichen Summen bestehende Ideal verstanden.} handelnde

\textbf{Definition IIIa.} \emph{Ein Ideal $\ideal Q$ heißt primär, wenn aus $\ideal A\cdot\ideal B\equiv0(\ideal Q)$; $\ideal A\not\equiv0(\ideal Q)$ notwendig folgt: $\ideal B^\lambda\equiv0(\ideal Q)$. Ist $\lambda$ stets gleich 1, so heißt das Ideal ein Primideal. Für ein Primideal $\ideal P$ folgt also aus $\ideal A\cdot\ideal B\equiv0(\ideal P)$, $\ideal A\not\equiv0(\ideal P)$ stets $\ideal B\equiv0(\ideal P)$.}

Da nämlich in IIIa für $\ideal A=(a)$, $\ideal B=(b)$ die Definition III als Spezialfall enthalten ist, ist jedes nach IIIa primäre Ideal auch primär nach III. Sei umgekehrt $\ideal Q$ primär nach III, und sei die Voraussetzung von IIIa erfüllt: $\ideal A\cdot\ideal B\equiv0(\ideal Q)$, so daß also entweder $\ideal A\equiv0(\ideal Q)$ folgt, oder aber daß es mindestens eine Größe $a\equiv0(\ideal A)$ gibt, so daß $a\cdot\ideal B\equiv0(\ideal Q)$, $a\not\equiv0(\ideal Q)$ wird. Ist nun $b_1\ldots b_r$ eine Idealbasis von $\ideal B$, so kommt nach Definition III, da $a\cdot b_i\equiv0(\ideal Q)$ wird:
\[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\]
Wegen
$
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r
$
wird also für $\lambda=\varkappa_1+\cdots+\varkappa_r$ das Produkt von je $\lambda$ Größen $b$ durch $\ideal Q$ teilbar, womit für nach III primäre Ideale das Erfülltsein der Definition IIIa bewiesen ist. Speziell für Primideale $\ideal P$ folgt aber aus: $a\cdot\ideal B\equiv0(\ideal P)$, also auch $a\cdot b\equiv0(\ideal P)$ für jedes $b\equiv0(\ideal B)$ und $a\not\equiv0(\ideal P)$, daß $b\equiv0(\ideal P)$ und damit $\ideal B\equiv0(\ideal P)$. Damit ist die Äquivalenz der beiden Definitionen gezeigt.

Der Zusammenhang zwischen primären und Prim-Idealen wird hergestellt durch die Bemerkung, daß die Gesamtheit $\ideal P$ aller Elemente $p$ von der Eigenschaft, daß eine Potenz von $p$ durch $\ideal Q$ teilbar ist, ein \emph{Primideal} bildet. Zunächst ist klar, daß $\ideal P$ ein Ideal ist; da neben $p_1$ und $p_2$ auch $a p_1$ und $(p_1-p_2)$ die genannte Eigenschaft zukommt. Nach dem bei der Definition von IIIa angewandten Basisschluß ergibt sich ferner die Existenz einer Zahl $\lambda$, derart, daß $\ideal P^\lambda\equiv0(\ideal Q)$ wird.

Sei jetzt:
\[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P),
\]
so kommt nach der Definition von $\ideal P$:
\[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q);
\]
also nach der Definition von $\ideal Q$:
\[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{und folglich}\qquad b\equiv0(\ideal P),
\]
womit $\ideal P$ \emph{als Primideal nachgewiesen ist}. $\ideal P$ ist auch definiert als größter gemeinsamer Teiler aller Ideale $\ideal B$ von der Eigenschaft, daß eine Potenz von $\ideal B$ durch $\ideal Q$ teilbar ist. Denn jedes solche $\ideal B$ ist nach Definition durch $\ideal P$ teilbar; also auch der größte gemeinsame Teiler $\ideal D$ dieser $\ideal B$. Umgekehrt ist $\ideal P$ selbst ein Ideal $\ideal B$, also durch $\ideal D$ teilbar, womit $\ideal P=\ideal D$ erwiesen ist. $\ideal P$ ist also \NFolio{19}{39}ein Primideal, das Teiler von $\ideal Q$ ist und von dem eine Potenz durch $\ideal Q$ teilbar ist; durch diese Eigenschaft ist es eindeutig definiert. Denn aus:
\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q);
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\]
folgt:
\[
 \ideal P^\lambda\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P);
\]
also nach der Eigenschaft der Primideale:
\[
 \ideal P\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}\equiv0(\ideal P);\qquad
 \ideal P=\bar{\ideal P}.
\]
Zusammenfassend haben wir

\textbf{Satz V.} \emph{Zu jedem primären Ideal $\ideal Q$ existiert ein und nur ein Primideal $\ideal P$, das Teiler von $\ideal Q$ ist und von dem eine Potenz durch $\ideal Q$ teilbar ist; $\ideal P$ soll als ,,zugehöriges Primideal`` bezeichnet werden}\footnote{Daß die Umkehrung nicht gilt, zeigt das Beispiel $\ideal M=(x^2,xy)$. Das Primideal $(x)$ erfüllt alle Bedingungen, aber $\ideal M$ ist nicht primär.}. \emph{$\ideal P$ ist definiert als größter gemeinsamer Teiler aller Ideale $\ideal B$ von der Eigenschaft, daß eine Potenz von $\ideal B$ durch $\ideal Q$ teilbar ist. Ist $\varrho$ die kleinste Zahl derart, daß $\ideal P^\varrho\equiv0(\ideal Q)$, so soll $\varrho$ als Exponent von $\ideal Q$ bezeichnet werden}\footnote{Daß im allgemeinen nicht, wie im Bereich der ganzen rationalen, bzw. algebraischen Zahlen, $\ideal P^\varrho=\ideal Q$ wird, zeigt das Beispiel: $\ideal Q=(x^2,y)$; $\ideal P=(x,y)$; $\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$; aber $\ideal Q\not\equiv0(\ideal P^2)$; also $\ideal Q$ von $\ideal P^2$ verschieden.}.

Wir beweisen jetzt, als Zusammenhang zwischen primär und irreduzibel:

\textbf{Satz VI.} \emph{Jedes nichtprimäre Ideal ist reduzibel; m.~a.~W.: jedes irreduzible Ideal ist primär}\footnote{Daß hier die Umkehrung nicht gilt, zeigt etwa das Beispiel: $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, wo $\lambda\ge2$. Hier ist $\ideal Q$ primär, aber reduzibel. (Daß $\ideal Q$ primär ist, folgt daraus, daß es alle Potenzprodukte $\lambda$-ter Dimension von $x,y$ enthält; für jedes Polynom ohne konstantes Glied ist also eine Potenz durch $\ideal Q$ teilbar. Enthält aber in $a\cdot b\equiv0(\ideal Q)$ das Polynom $b$ ein konstantes Glied -- also $b^\varkappa\not\equiv0(\ideal Q)$ für jedes $\varkappa$ --, so muß, da wegen der Homogenität der Basispolynome von $\ideal Q$ jeder homogene Bestandteil von $a\cdot b$ durch $\ideal Q$ teilbar ist, $a$ durch $\ideal Q$ teilbar sein.)}.

Es sei $\ideal K$ ein \emph{nichtprimäres} Ideal, so daß nach Definition III mindestens ein Größenpaar $a,b$ existiert, derart, daß
\srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{für jedes }\varkappa.}
Wir bilden nun die beiden Ideale:
\[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\]
die nach (3) echte Teiler von $\ideal K$ sind und für die nach (3) gilt:
\srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).}
Für die Elemente $f$ des kleinsten gemeinsamen Vielfachen $\ideal K_0=[\ideal L_0,\ideal N_0]$ gilt nun die Alternative:

\emph{Entweder} es folgt aus
\[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{d. h.}\qquad f\equiv a_1\cdot b\;(\ideal K)
\]
\NFolio{19}{40}stets eine Darstellung:
\[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\]
also nach (4): $f\equiv0(\ideal K)$, somit $\ideal K_0\equiv0(\ideal K)$, und wegen $\ideal K\equiv0(\ideal K_0)$ auch $\ideal K=\ideal K_0$, womit $\ideal K$ als \emph{reduzibel} nachgewiesen ist.

\emph{Oder} es gibt mindestens ein $f\equiv0(\ideal K_0)$, für das kein solches $l_0$ existiert. Wir bilden dann mit dem zu diesem $f$ gehörigen $a_1$:
\[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\]
Dann wird wegen $a_1\cdot b\equiv0(\ideal L_0)$ nach (4) auch:
\srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);}
und $\ideal L_1$ wird ein \emph{echter} Teiler von $\ideal L_0$.

Für die Elemente $f$ von $\ideal K_1=[\ideal L_1,\ideal N_1]$ gilt die gleiche Alternative:

\emph{Entweder} es folgt aus
\[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\]
\[
 \text{d. h.:}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{stets:}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\]
und damit nach (4'): $\ideal K=\ideal K_1$.

\emph{Oder} für mindestens ein $f$ gibt es kein solches $l_1$, was zur Bildung von $\ideal L_2=(\ideal L_1,a_2)$, $\ideal N_2=(\ideal K,b^{2^2})$ führt; mit $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$, wo $\ideal L_2$ ein \emph{echter} Teiler von $\ideal L_1$ ist. -- So fortfahrend, definieren wir allgemein:
\[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots;
\]
\[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\]
wo die $a_i$ dadurch definiert sind, daß es ein $f$ gibt, derart, daß
\[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\]
\[
 \text{d. h.}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{aber}\qquad a_i\not\equiv0(\ideal L_{i-1})
\]
wird. Danach wird allgemein $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$, $\ideal N_i$ nach (3) ein \emph{echter} Teiler von $\ideal K$, und $\ideal L_i$ ein \emph{echter} Teiler von $\ideal L_{i-1}$. Nach Satz I von der endlichen Kette muß also die \emph{Kette der $\ideal L$ im Endlichen, etwa mit $\ideal L_n$, abbrechen}. Für jedes $f\equiv0(\ideal L_n)$; $f\equiv0(\ideal N_n)$ wird also $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}mit $l_n\equiv0(\ideal L_n)$, und folglich kommt nach dem obigen Schluß: $\ideal K=[\ideal L_n,\ideal N_n]$, \emph{womit $\ideal K$ als reduzibel nachgewiesen ist}.

Aus dem eben Bewiesenen ergibt sich die \emph{Eindeutigkeit der zugehörigen Primideale} wie folgt:

Es seien
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\]
zwei kürzeste, also reduzierte Darstellungen von $\ideal M$ als kleinstes gemeinsames Vielfaches von irreduziblen Idealen, deren Anzahl nach Satz IV übereinstimmt. Dann sind nach diesem Satz auch die dort auftretenden Zwischendarstellungen (wo, wie dort bemerkt, der Index $j_i=i$ gesetzt werden kann):
\[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\]
kürzeste Darstellungen. Es kommt also:
\[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i);
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\]
Da nun nach Satz VI die irreduziblen Ideale $\ideal B_i$ und $\ideal D_i$ primär sind, folgt daraus die Existenz zweier Zahlen $\lambda_i$ und $\mu_i$, derart, daß
\srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).}
Bezeichnen nun $\ideal P_i$ bzw. $\bar{\ideal P}_i$ die zugehörigen Primideale von $\ideal B_i$ bzw. $\ideal D_i$; also $\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$; $\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$, so kommt nach (5):
\[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\]
und daraus nach der Eigenschaft der Primideale:
\[
 \ideal P_i\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i);
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\]
Damit ist bewiesen:

\textbf{Satz VII.} \emph{Bei zwei verschiedenen kürzesten Darstellungen eines Ideals als kleinstes gemeinsames Vielfaches von irreduziblen Idealen stimmen die zugehörigen Primideale, unter denen auch gleiche\footnote{Das zeigt etwa das Beispiel von ${}^{19})$: $(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, wo $\lambda\ge2$. Die beiden zugehörigen Primideale sind hier: $(x,y)$.} und zwar bei jeder Zerlegung gleich oft auftreten können, überein. Die Ideale selbst lassen sich folglich auf mindestens eine Art derart paarweise zuordnen, daß jeweils eine Potenz des einen Ideals $\ideal B_i$ durch das zugeordnete $\ideal D_i$ \NFolio{19}{42}teilbar ist und umgekehrt. Ihre Anzahl stimmt nach Satz IV überein}\footnote{Für die Eindeutigkeit der unter den irreduziblen Idealen enthaltenen ,,isolierten`` Ideale vgl. \S~7.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen. Eindeutigkeit der zugehörigen Primideale.}
\end{center}\nopagebreak[4]

\textbf{Definition IV.} \emph{Eine kürzeste Darstellung $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ soll als kleinstes gemeinsames Vielfaches von größten primären Idealen bezeichnet werden, wenn alle $\ideal Q$ primär sind, aber das kleinste gemeinsame Vielfache zweier $\ideal Q$ nicht mehr primär ist.}

Daß mindestens eine solche Darstellung stets existiert, folgt aus der Darstellung von $\ideal M$ als kleinstes gemeinsames Vielfaches von irreduziblen Idealen. Denn diese Ideale sind primär; entweder liegt nun schon eine Darstellung durch größte primäre vor, oder aber das kleinste gemeinsame Vielfache irgend zweier Ideale wird wieder primär. Da hier die Anzahl der Ideale um eins abgenommen hat, führt die Wiederholung des Verfahrens nach endlich vielen Schritten zu der gewünschten Darstellung.

Diese Darstellung ist nach Hilfssatz IV reduziert. Umgekehrt entsteht jede reduzierte Darstellung durch größte primäre Ideale auf diese Art, wie die Auflösung der $\ideal Q$ in irreduzible Ideale zeigt.

Um hier aus Satz VII einen entsprechenden Eindeutigkeitssatz zu folgern, ist der Zusammenhang mit den zugehörigen Primidealen zu untersuchen nach

\textbf{Satz VIII.} \emph{Besitzen die primären Ideale $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ alle dasselbe zugehörige Primideal $\ideal P$, so ist auch ihr kleinstes gemeinsames Vielfaches $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ primär und hat $\ideal P$ zum zugehörigen Primideal. Ist umgekehrt $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ eine reduzierte Darstellung für das primäre Ideal $\ideal Q$, so sind alle $\ideal N_i$ primär und besitzen als zugehöriges Primideal das zugehörige Primideal $\ideal P$ von $\ideal Q$.}

Zum Nachweis des ersten Teiles der Behauptung sei zunächst bemerkt, daß aus $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$ für jedes $i$ auch folgt: $\ideal P^\tau\equiv0(\ideal Q)$, wo $\tau$ den größten der Indizes $\varrho_i$ bedeutet. Da $\ideal P$ ferner auch Teiler von $\ideal Q$ ist, ist $\ideal P$ notwendig das zugehörige Primideal, wenn $\ideal Q$ primär ist. Aus
\[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);\qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{(für jedes }k)
\]
folgt somit
\[
 \ideal B\not\equiv0(\ideal P);
 \quad\text{also}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\quad\text{(für jedes }k);
\]
und somit $\ideal A\equiv0(\ideal N_i)$; also $\ideal A\equiv0(\ideal Q)$, womit $\ideal Q$ als primär, $\ideal P$ als zugehöriges Primideal erwiesen ist.

Sei umgekehrt vorerst
\[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\]
eine kürzeste Darstellung von $\ideal Q$ durch \emph{primäre} Ideale $\ideal N_i$ und seien jeweils $\ideal P_i$ die zugehörigen Primideale. Aus
\[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q);\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\]
(wegen der kürzesten Darstellung) kommt dann:
\[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q);\qquad
 \text{oder}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\]
Da $\ideal P_i$ \NFolio{19}{43}zugleich Teiler von $\ideal Q$ ist, stimmt also $\ideal P_i$ für jedes $i$ mit dem zugehörigen Primideal $\ideal P$ von $\ideal Q$ überein.

Es ist noch zu zeigen, daß bei \emph{jeder reduzierten} Darstellung $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ die $\ideal N_i$ primär sind\footnote{Daß hier die reduzierte Darstellung wesentlich ist, zeigt das Beispiel der nicht-reduzierten Darstellung: $\ideal Q=[x^2,xy,y^\lambda]=[(x^2,xy,y^2,yz),(x,y^\lambda)]$, wo $\lambda\ge2$. Hier ist $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ nach dem oben Bewiesenen nicht primär; denn letztere Darstellung ist eine kürzeste durch primäre Ideale, aber die zugehörigen Primideale $(x,y)$ und $(x,y,z)$ sind verschieden. ($\ideal Q$ ist nach ${}^{19})$ primär.)}. Dazu löse man die $\ideal N_i$ in ihre irreduziblen Ideale $\ideal B$ auf; in der so entstehenden \emph{kürzesten} Darstellung $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$ ist dann jedes Ideal primär und besitzt nach dem eben Bewiesenen $\ideal P$ als zugehöriges Primideal. Dann gilt aber nach dem oben bewiesenen ersten Teil des Satzes das gleiche für jedes $\ideal N_i$, womit \emph{Satz} VIII \emph{vollständig bewiesen ist}.

\textbf{Zusatz.} Hieraus folgt noch, daß ein \emph{Primideal notwendig irreduzibel} ist. Denn aus der reduzierten Darstellung $\ideal P=[\ideal N,\ideal L]$ kommt nach Satz VIII: $\ideal N\equiv0(\ideal P)$; also wegen $\ideal P\equiv0(\ideal N)$ auch $\ideal P=\ideal N$ und ebenso $\ideal P=\ideal L$. Die Irreduzibilität von $\ideal P$ ergibt sich auch direkt: denn aus $\ideal P=[\ideal N,\ideal L]$ folgt: $\ideal N\cdot\ideal L\equiv0(\ideal P)$; $\ideal N\not\equiv0(\ideal P)$; $\ideal L\not\equiv0(\ideal P)$ im Widerspruch zu der Definitionseigenschaft des Primideals.

Seien jetzt
\[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\]
zwei reduzierte Darstellungen von $\ideal M$ als kleinstes gemeinsames Vielfaches von größten primären Idealen. Indem man die $\ideal Q$ in ihre irreduziblen Ideale $\ideal B$, die $\bar{\ideal Q}$ entsprechend in die irreduziblen Ideale $\ideal D$ auflöst, kommen zwei reduzierte Darstellungen für $\ideal M$ als kleinstes gemeinsames Vielfaches von irreduziblen Idealen, bei denen nach Satz VII sowohl die Anzahl der Komponenten wie die zugehörigen Primideale übereinstimmen. Nach Satz VIII besitzen dabei alle bei einem festen $\ideal Q_i$ auftretenden irreduziblen Ideale $\ideal B$ \emph{dasselbe zugehörige Primideal} $\ideal P_i$; während das zu $\ideal Q_k$ gehörige $\ideal P_k$ notwendig davon verschieden ist, da sonst nach Satz VIII keine Darstellung durch größte primäre Ideale vorläge. Die Anzahl $\alpha$ der $\ideal Q$ ist also gleich der Anzahl der verschiedenen zugehörigen Primideale $\ideal P$ der $\ideal B$; diese verschiedenen $\ideal P$ \NFolio{19}{44}bilden die zugehörigen Primideale der $\ideal Q$. Das gleiche gilt von den $\bar{\ideal Q}$ in bezug auf ihre Auflösung in die $\ideal D$. Aus Satz VII folgt also die \emph{Anzahlgleichheit der $\ideal Q$ und $\bar{\ideal Q}$}, und das \emph{Übereinstimmen ihrer zugehörigen Primideale}. Zugleich zeigt sich, daß die am Anfang des Paragraphen angegebene Zusammenfassung der irreduziblen Ideale zu größten primären darin besteht, alle mit demselben zugehörigen Primideal, und nur diese, zusammenzufassen. Satz VIII zeigt weiter die Irreduzibilitätseigenschaft der größten primären Ideale: Sie lassen keine reduzierte Darstellung als kleinstes gemeinsames Vielfaches von größten primären zu.

Zusammenfassend ist bewiesen:

\textbf{Satz IX.} \emph{Bei zwei reduzierten Darstellungen eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen stimmen die Anzahl der Komponenten und die zugehörigen Primideale, die alle voneinander verschieden sind, überein. \textup{M.~a.~W.:} Jedem $\ideal Q$ läßt sich eineindeutig ein $\bar{\ideal Q}$ zuordnen, derart, daß eine Potenz von $\ideal Q$ durch $\bar{\ideal Q}$ teilbar ist, und umgekehrt}\footnote{Ein Beispiel verschiedener Darstellungen ist das in ${}^{12})$ zu Satz II gegebene: $(x^2,xy)=[(x),(x^2,\mu x+y)]$ für beliebiges $\mu$. Da die zugehörigen Primideale $\ideal P_1=(x)$; $\ideal P_2=(x,y)$ voneinander verschieden sind, handelt es sich um größte primäre Ideale. -- Für die Eindeutigkeit der ,,isolierten`` größten primären Ideale vgl. \S~7.}. \emph{-- Die $\ideal Q$ und $\bar{\ideal Q}$ haben Irreduzibilitätseigenschaft in bezug auf die Zerlegung in größte primäre Ideale.}

\textbf{Zusatz.} Es sei bemerkt, daß Satz IX im wesentlichen erhalten bleibt, wenn man anstatt reduzierter nur \emph{kürzeste} Darstellung voraussetzt. Ist dann etwa
$
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
$
reduziert in bezug auf $\ideal Q_i^*$, und $\ideal Q_i^*$ ein echter Teiler von $\ideal Q_i$, $\ideal L_i$ das Komplement von $\ideal Q_i$, so kommt nach Hilfssatz IV:
$
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)];
$
und diese Darstellung ist reduziert in bezug auf $\ideal Q_i^*$. Nach Satz VIII, bei dessen Anwendung nötigenfalls $(\ideal L_i,\ideal Q_i)$ durch einen echten Teiler zu ersetzen ist, ist also $\ideal Q_i^*$ primär und hat dasselbe zugehörige Primideal $\ideal P_i$ wie $\ideal Q_i$. Die Fortsetzung des Verfahrens zeigt, daß jeder solchen Darstellung eine reduzierte durch größte primäre Ideale zugeordnet werden kann, derart, daß die Anzahl der Komponenten und die zugehörigen Primideale übereinstimmen. \emph{Es gilt also auch bei kürzester Darstellung, daß bei zwei verschiedenen Darstellungen die Anzahl der Komponenten und die zugehörigen Primideale übereinstimmen.}

Die derart \emph{eindeutig} definierten zugehörigen, voneinander verschiedenen Primideale sollen kurz als ,,\emph{die zugehörigen Primideale von $\ideal M$}`` bezeichnet werden.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{Eindeutige Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von relativprim-irreduziblen Idealen.}
\end{center}\nopagebreak[4]

\textbf{Definition V.} \emph{Ein Ideal $\ideal R$ heißt relativprim zu $\ideal S$, wenn aus $\ideal T\cdot\ideal R\equiv0(\ideal S)$ notwendig folgt: $\ideal T\equiv0(\ideal S)$. Ist sowohl $\ideal R$ zu $\ideal S$, wie $\ideal S$ zu $\ideal R$ relativprim, so heißen $\ideal R$ und $\ideal S$ gegenseitig relativprim}\footnote{Die Bedingung des Relativprimseins ist nicht symmetrisch. Z. B. ist $\ideal R=(x^2,y)$ relativprim zu $\ideal S=(x)$; aber $\ideal S$ ist nicht relativprim zu $\ideal R$, da $\ideal S^2\equiv0(\ideal R)$, aber $\ideal T=\ideal S\not\equiv0(\ideal R)$ wird.}.
\emph{Ein Ideal heißt relativprim-irreduzibel, wenn es sich nicht als kleinstes gemeinsames Vielfaches von gegenseitig relativprimen echten Teilern darstellen läßt.}

Nimmt man insbesondere anstatt $\ideal T$ \NFolio{19}{45}den größten gemeinsamen Teiler $\ideal T_0$ aller $\ideal T$, für die $\ideal T\cdot\ideal R\equiv0(\ideal S)$, so wird auch $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ und $\ideal S\equiv0(\ideal T_0)$. Es wird also $\ideal T_0=\ideal S$, wenn $\ideal R$ relativprim zu $\ideal S$; $\ideal T_0$ ein echter Teiler von $\ideal S$, wenn $\ideal R$ nicht relativprim zu $\ideal S$\footnote{Dieses so definierte $\ideal T_0$ stimmt überein mit dem \glqq{}Residualmodul\grqq{} von Lasker; und in seiner Ausdehnung auf Zahlenmoduln statt Ideale mit dem \glqq{}Quotient\grqq{} zweier Moduln bei Dedekind. Lasker, a. a. O. S. 49, Dedekind (Zahlentheorie), S. 504.}.

Dem Eindeutigkeitsbeweis liegt zugrunde

\textbf{Satz X.} 1. \emph{Ist $\ideal R$ relativprim zu den Idealen $\ideal S_1\ldots\ideal S_\lambda$, so ist $\ideal R$ auch relativprim zu ihrem kleinsten gemeinsamen Vielfachen $\ideal S$.}

2. \emph{Sind die Ideale $\ideal S_1,
\ldots\ideal S_\lambda$ relativprim zu $\ideal R$, so ist auch ihr kleinstes gemeinsames Vielfaches $\ideal S$ relativprim zu $\ideal R$.}

3. \emph{Ist $\ideal R$ relativprim zu $\ideal S$ und ist $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ eine reduzierte Darstellung für $\ideal S$, so ist $\ideal R$ auch relativprim zu jedem $\ideal S_i$.}

4. \emph{Ist $\ideal S$ relativprim zu $\ideal R$, so ist auch jeder Teiler $\ideal S_i$ von $\ideal S$ relativprim zu $\ideal R$.}

1. Da aus $\ideal T\cdot\ideal R\equiv0(\ideal S)$ notwendig folgt: $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$, so wird nach Voraussetzung: $\ideal T\equiv0(\ideal S_i)$ und damit $\ideal T\equiv0(\ideal S)$.

2. Es sei
\[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda];
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots;
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda
\]
gesetzt. Aus $\ideal T\cdot\ideal S\equiv0(\ideal R)$ folgt dann $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$; also nach Voraussetzung: $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$. Daraus folgt wieder: $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$; also nach Voraussetzung $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$, und schließlich: $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$; also $\ideal T\equiv0(\ideal R)$.

3. Es bedeute $\ideal C_i$ das Komplement von $\ideal S_i$; aus $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$ folgt dann wegen $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$ auch $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$.\par Wäre nun $\ideal T_0$ ein echter Teiler von $\ideal S_i$, so wäre wegen der reduzierten Darstellung $\ideal S=[\ideal S_i,\ideal C_i]$ auch $[\ideal T_0,
\ideal C_i]$ ein echter Teiler von $\ideal S$ gegen die Voraussetzung.

4. Aus $\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$, wo $\ideal T_0$ \NFolio{19}{46}ein echter Teiler von $\ideal R$, folgt auch $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$; also wäre $\ideal T_0$ echter Teiler von $\ideal R$ gegen die Voraussetzung.

Definition V zeigt insbesondere, daß jedes Ideal relativprim zu dem aus allen Elementen von $\Sigma$ bestehenden Einheitsideal $\ideal O$ wird;\footnote{$\ideal O$ spielt nur in bezug auf Teilbarkeit und kleinstes gemeinsames Vielfaches, nicht in bezug auf Produktbildung die Rolle der Einheit. Es wird etwa $\ideal O=(x)$ für den Bereich aller ganzzahligen Polynome von $x$ ohne konstantes Glied; $\ideal O=(2)$ für den Bereich aller geraden Zahlen.} die folgenden Sätze gelten aber nur für von $\ideal O$ verschiedene Ideale.

Aus dem eben bewiesenen Satz X ergibt sich zunächst

\textbf{Hilfssatz V.} \emph{Jede Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von gegenseitig relativprimen, von $\ideal O$ verschiedenen Idealen ist reduziert.}

Sei
\[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,\ideal L_i]
\]
eine solche Darstellung. Nach Satz X, 2 ist dann auch $\ideal L_i$ relativprim zu $\ideal R_i$; $\ideal R_i$ kann also nicht in $\ideal L_i$ aufgehen; die Darstellung wird eine kürzeste. Denn aus $\ideal L_i\equiv0(\ideal R_i)$, wo $\ideal L_i$ relativprim zu $\ideal R_i$, würde wegen $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$ auch folgen: $\ideal O\equiv0(\ideal R_i)$; also $\ideal R_i=\ideal O$, was nach Voraussetzung ausgeschlossen ist.

Sei nun $\ideal R_i$ durch den echten Teiler $\ideal R_i^*$ ersetzbar, dann wird nach Hilfssatz II $\ideal R_i$ reduzibel und es kommt:
\[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,\ideal L_i)].
\]
Ersetzt man hier gegebenenfalls $(\ideal R_i,\ideal L_i)$ durch einen echten Teiler $(\ideal R_i,\ideal L_i)^*$, ebenso $\ideal R_i^*$ durch einen echten Teiler, so daß eine reduzierte Darstellung für $\ideal R_i$ entsteht, so zeigt Satz X, 3, daß $\ideal L_i$ auch relativprim zu $(\ideal R_i,\ideal L_i)^*$ wird, und dieses ist wegen der kürzesten Darstellung von $\ideal O$ verschieden. Da aber $(\ideal R_i,\ideal L_i)^*$ in $(\ideal R_i,\ideal L_i)$ und $(\ideal R_i,\ideal L_i)$ in $\ideal L_i$ aufgeht, ist damit ein Widerspruch nachgewiesen.

Aus Satz X ergibt sich ferner der den Zusammenhang mit den zugehörigen Primidealen vermittelnde

\textbf{Satz XI.} \emph{Ist $\ideal R$ relativprim zu $\ideal S$ und $\ideal S$ von $\ideal O$ verschieden, so ist kein zugehöriges Primideal von $\ideal R$\footnote{Definition der zugehörigen Primideale von $\ideal R$ in \S~5, Schluß.} durch ein zugehöriges Primideal von $\ideal S$ teilbar. Findet umgekehrt keine solche Teilbarkeit statt, so ist $\ideal R$ relativprim zu $\ideal S$, und natürlich $\ideal S$ von $\ideal O$ verschieden.}

Seien
\[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],\qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\]
reduzierte Darstellungen von $\ideal R$ und $\ideal S$ durch größte primäre Ideale; $\ideal P_1
\ldots\ideal P_\alpha$, $\ideal P_1^*
\ldots\ideal P_\beta^*$ die zugehörigen Primideale. Wir zeigen die Behauptung in der Form: Ist ein $\ideal P$ durch ein $\ideal P^*$ teilbar, so kann $\ideal R$ nicht relativprim zu $\ideal S$ sein, und umgekehrt.

Sei also $\ideal P_\mu\equiv0(\ideal P_\nu^*)$ und folglich auch: $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$, woraus nach Definition von $\ideal P_\nu^*$ folgt: $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$, also auch $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$. Es sei nun $\ideal R^\tau$ die niedrigste Potenz von $\ideal R$, die durch $\ideal Q_\nu^*$ teilbar ist. Für $\tau=1$ wird $\ideal R$ durch $\ideal Q_\nu^*$ teilbar; da aber nach Voraussetzung $\ideal S$ von $\ideal O$ verschieden, wird $\ideal R$ also nicht relativprim zu $\ideal Q_\nu^*$. Für $\tau\ge2$ wird $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$, $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$, also $\ideal R$ nicht relativprim zu $\ideal Q_\nu^*$;\footnote{$\ideal R^0$ ist nicht definiert, da $\Sigma$ die Einheit nicht zu enthalten braucht; daher mußte der Fall $\tau=1$ vorweggenommen werden. $\tau=0$ ist auch in dem Fall, wo $\Sigma$ eine Einheit enthält, durch die Voraussetzung über $\ideal S$ ausgeschlossen.} und folglich ist in beiden Fällen nach Satz X, 3 auch $\ideal R$ nicht relativprim zu $\ideal S$.

Ist umgekehrt $\ideal R$ \NFolio{19}{47}nicht relativprim zu $\ideal S$, so ist nach Satz X, 1 auch $\ideal R$ nicht relativprim zu mindestens einem $\ideal Q_\nu^*$. Es gilt also:
\[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*);
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\]
und daraus, da $\ideal Q_\nu^*$ primär ist:
\[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{also auch}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\]
Daraus folgt aber für die zugehörigen Primideale:
\[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*);
\]
und nach der Eigenschaft der Primideale geht folglich $\ideal P_\nu^*$ in mindestens einem $\ideal P$ auf, womit Satz XI bewiesen ist.

Aus Satz X und XI ergibt sich nun die Existenz\footnote{Die Existenz der Zerlegung läßt sich auch direkt beweisen, in genauer Analogie mit der in \S~2 nachgewiesenen Existenz der Zerlegung in endlich viele irreduzible Ideale.} und Eindeutigkeit der Zerlegung in relativprim-irreduzible Ideale wie folgt:

Sei $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ eine reduzierte (oder wenigstens kürzeste) Darstellung von $\ideal M$ durch größte primäre Ideale; $\ideal P_1,
\ldots,\ideal P_\alpha$ die zugehörigen Primideale. Wir fassen die $\ideal P$ derart in Gruppen zusammen, daß kein Ideal einer Gruppe teilbar wird durch ein Ideal einer davon verschiedenen Gruppe, während die einzelne Gruppe sich nicht in zwei Teilgruppen spalten läßt, denen beiden diese Eigenschaft zukommt.

Um eine solche Gruppeneinteilung zu konstruieren, ist zu bemerken, daß nach Definition die einzelne Gruppe $G$ neben jedem Ideal $\ideal P$ auch alle seine in $\ideal P_1,
\ldots,\ideal P_\alpha$ vorkommenden Teiler und Vielfachen (d. h. durch $\ideal P$ teilbaren) enthalten muß. Seien etwa $\ideal P^{(i_1)}$ alle Vielfachen von $\ideal P$, $\ideal P_{j_1}^{(i_1)}$ alle Teiler von $\ideal P^{(i_1)}$, $\ideal P_{j_1}^{(i_1 i_2)}$ alle Vielfachen von $\ideal P_{j_1}^{(i_1)}$ usf.; allgemein $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ alle Vielfachen von $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ alle Teiler von $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$. Da es sich im ganzen nur um endlich viele Ideale $\ideal P$ handelt, muß das Verfahren nach endlich vielen Schritten abbrechen; d. h. kein von allen vorangehenden verschiedenes Ideal liefern. Der so gewonnene Inbegriff von Idealen $\ideal P$ bildet nun tatsächlich eine Gruppe $G$ von den gewünschten Eigenschaften.

Denn nach Definition enthält $G$ neben jedem $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ auch alle Vielfachen $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$, neben jedem $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ auch alle Teiler $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$. Darunter sind aber auch alle Teiler der $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ enthalten, während die Vielfachen der $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ selbst wieder $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ sind. Die nicht in $G$ enthaltenen Ideale können also \NFolio{19}{48}weder Teiler noch Vielfache der in $G$ enthaltenen sein.

$G$ erfüllt aber auch die Irreduzibilitätsbedingung. Denn liegt eine Einteilung in zwei Teilgruppen $G^{(1)}$ und $G^{(2)}$ vor, und enthält $G^{(1)}$ etwa $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (bzw. $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$), so enthält es auch alle vorangehenden, da diese abwechselnd Vielfache und Teiler (bzw. Teiler und Vielfache) sind, also auch $\ideal P$ und damit die ganze Gruppe $G$. Verfährt man mit den nicht in $G$ enthaltenen Idealen entsprechend, so kommt damit eine Gruppeneinteilung $G_1
\ldots G_\sigma$ aller $\ideal P$, der die gewünschten Eigenschaften zukommen. Eine solche Gruppeneinteilung ist eindeutig; denn sei $G'_1
\ldots G'_\tau$ eine zweite Einteilung und $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (bzw. $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$) ein Element von $G'_i$, so enthält nach dem obigen $G'_i$ die ganze Gruppe $G$ und ist also wegen der Irreduzibilitätseigenschaft mit $G$ identisch.

Bedeuten nun $\ideal P_{i\mu}$ (wo $\mu$ von $1$ bis $\lambda_i$ läuft), die in einer Gruppe $G_i$ zusammengefaßten Ideale $\ideal P$, so sind, da die $\ideal P$ alle voneinander verschieden sind, die einer kürzesten Darstellung entsprechenden primären Ideale $\ideal Q_{i\mu}$ eindeutig bestimmt. Setzen wir
\[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{so kommt}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma];
\]
wir zeigen, daß dadurch eine Zerlegung von $\ideal M$ in relativprim-irreduzible Ideale erreicht ist. Zunächst ist zu bemerken, daß Satz XI anwendbar bleibt, auch wenn $\ideal R_i=[\ideal Q_{i_1}\cdots\ideal Q_{i\lambda_i}]$ nur eine kürzeste Darstellung ist, da nach dem Zusatz zu Satz IX die zugehörigen Primideale dadurch schon eindeutig definiert sind. Da nun kein zugehöriges Primideal $\ideal P_{i\mu}$ von $\ideal R_i$ durch ein zugehöriges Primideal $\ideal P_{j\nu}$ von $\ideal R_j$ teilbar ist, und umgekehrt, sind nach Satz XI $\ideal R_i$ und $\ideal R_j$ gegenseitig relativprim; und jedes einzelne $\ideal R_i$ ist nach Satz XI wegen der Irreduzibilitätseigenschaft der Gruppe $G_i$ relativprim-irreduzibel, da bei Reduzibilität stets von $\ideal O$ verschiedene Ideale in Betracht kommen. Nach Hilfssatz V handelt es sich ferner um eine reduzierte Darstellung, auch wenn man ursprünglich nur von einer kürzesten Darstellung durch die $\ideal Q$ ausgegangen war. Umgekehrt führt nach Satz XI jede Zerlegung in relativprim-irreduzible Ideale auf die angegebene Gruppeneinteilung der $\ideal P_{i\mu}$.

Sei nun
\[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\]
eine zweite Darstellung von $\ideal M$ durch relativprim-irreduzible Ideale, die nach Hilfssatz V reduziert ist. Da dann, wie die Auflösung der $\bar{\ideal R}$ in größte primäre Ideale zeigt, die zugehörigen Primideale übereinstimmen, stimmen also auch die Gruppeneinteilungen dieser Primideale, deren Eindeutigkeit oben bewiesen, überein. Es wird somit $\tau=\sigma$; und die Bezeichnung läßt sich so wählen, daß $\ideal R_i,
\bar{\ideal R}_i$ zu \NFolio{19}{49}derselben Gruppe gehören. Sei dann
\[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\]
die Darstellung durch Ideal und Komplement. Dann wird, da $\bar{\ideal R}_i$ derselben Gruppe zugeordnet ist wie $\ideal R_i$, nach Satz XI auch $\ideal L_i$ relativprim zu $\bar{\ideal R}_i$, und $\bar{\ideal L}_i$ relativprim zu $\ideal R_i$. Wegen
\[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\]
kommt somit
\[
 \ideal R_i\equiv0(\bar{\ideal R}_i);
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i);
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\]
Damit ist bewiesen:

\textbf{Satz XII.} \emph{Jedes Ideal läßt sich eindeutig darstellen als kleinstes gemeinsames Vielfaches von endlich vielen gegenseitig relativprimen und relativprim-irreduziblen Idealen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{Eindeutigkeit der isolierten Ideale.}
\end{center}\nopagebreak[4]

\textbf{Definition VI.} \emph{Ist die kürzeste Darstellung $\ideal M=[\ideal R,\ideal L]$ reduziert in bezug auf $\ideal L$, so heißt $\ideal R$ isoliertes Ideal, wenn kein zugehöriges Primideal von $\ideal R$ in einem zugehörigen Primideal von $\ideal L$ aufgeht, m.~a.~W., wenn $\ideal L$ relativprim zu $\ideal R$ ist.}

Danach erfüllt die Darstellung $\ideal M=[\ideal R,\ideal L]$ die Bedingungen der Darstellung $\ideal M=[\ideal R_i,\ideal L_i]$ in Hilfssatz V, und mit Hilfssatz V ist bewiesen:

\textbf{Hilfssatz VI.} \emph{Ist $\ideal R$ isoliertes Ideal der in bezug auf $\ideal L$ reduzierten, kürzesten Darstellung $\ideal M=[\ideal R,\ideal L]$, so ist die Darstellung auch reduziert in bezug auf $\ideal R$.}

Da es sich also bei isolierten Idealen um reduzierte Darstellung handelt, ergänzen sich die bei der Zerlegung von $\ideal R$ und $\ideal L$ in irreduzible Ideale auftretenden zugehörigen Primideale zu den eindeutig bestimmten, bei der entsprechenden Zerlegung von $\ideal M$ auftretenden zugehörigen Primidealen. Es geht somit kein zu der Zerlegung in irreduzible Ideale gehöriges Primideal von $\ideal R$ in den übrigen, zu der entsprechenden Zerlegung von $\ideal M$ gehörigen Primidealen auf. Ist umgekehrt diese Bedingung erfüllt, und tritt $\ideal R$ in mindestens einer in bezug auf $\ideal R$ reduzierten Darstellung $\ideal M=[\ideal R,\ideal L]$, also auch in einer reduzierten Darstellung $\ideal M=[\ideal R,\ideal L^*]$ auf, so ist $\ideal R$ nach Definition VI isoliert. Daraus ergibt sich die von dem speziellen Komplement $\ideal L$ unabhängige

\textbf{Definition VIa.} \emph{$\ideal R$ heißt isoliertes Ideal, wenn die zu der Zerlegung in irreduzible Ideale gehörigen Primideale von $\ideal R$ nicht in den übrigen, zu der entsprechenden Zerlegung von $\ideal M$ gehörigen Primidealen aufgehen, und wenn $\ideal R$ in mindestens einer in bezug auf $\ideal R$ reduzierten Darstellung $\ideal M=[\ideal R,\ideal L]$ auftritt.}\footnote{Würde man gewöhnliche zugehörige Primideale (\S~5 Schluß) einführen, so wäre als besondere Bedingung zuzufügen, daß diejenigen von $\ideal L$ alle von denen von $\ideal R$ verschieden sind. Nach der Definition VIa braucht also die Darstellung nicht mehr reduziert in bezug auf das Komplement vorausgesetzt zu werden.}

Seien nun
\[
 \ideal M=[\ideal R,\ideal L]=[\bar{\ideal R},\bar{\ideal L}]
\]
zwei Darstellungen von $\ideal M$ durch isolierte Ideale $\ideal R$ und $\bar{\ideal R}$ und Komplemente $\ideal L$ \NFolio{19}{50}und $\bar{\ideal L}$; derart, daß die zugehörigen Primideale von $\ideal R$ und $\bar{\ideal R}$ übereinstimmen. Ersetzt man $\ideal L$ und $\bar{\ideal L}$ durch solche Teiler $\ideal L^*$ und $\bar{\ideal L}^{*}$, daß die Darstellungen reduziert werden, so stimmen also auch die zugehörigen Primideale von $\ideal L^*$ und $\bar{\ideal L}^{*}$ überein; nach Satz XI wird also $\ideal L^*$ relativprim zu $\bar{\ideal R}$, $\bar{\ideal L}^{*}$ relativprim zu $\ideal R$. Wegen
\[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\]
kommt somit
\[
 \ideal R\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\equiv0(\ideal R);
 \qquad
 \ideal R=\bar{\ideal R};
\]
isolierte Ideale sind also eindeutig durch die zugehörigen Primideale bestimmt. Dies ergibt insbesondere eine Verschärfung der Sätze VII und IX über die Zerlegung in irreduzible bzw. größte primäre Ideale, wobei nach dem Zusatz zu Satz IX nur kürzeste Darstellung vorausgesetzt zu werden braucht. Zusammenfassend kommt:

\textbf{Satz XIII.} \emph{Bei jeder kürzesten Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von irreduziblen bzw. größten primären Idealen sind die isolierten irreduziblen bzw. größten primären Ideale eindeutig bestimmt; die Vieldeutigkeit bezieht sich nur auf die nicht-isolierten irreduziblen bzw. größten primären Ideale.}\footnote{Dieser Satz ist für Ideale aus Polynomen im Fall der Zerlegung in größte primäre schon ohne Beweis von Macaulay mitgeteilt; seine Definition der isolierten und nicht-isolierten (imbedded) primären Ideale kann als irrationale Fassung der unten mitgeteilten angesehen werden.} \emph{Allgemein sind die isolierten Ideale eindeutig durch die zugehörigen Primideale bestimmt.}

Sind in einer solchen kürzesten Darstellung durch irreduzible, bzw. größte primäre Ideale die Ideale $\ideal B_i$ bzw. $\ideal Q_j$ nicht-isoliert, so sind nach Definition die Komplemente $\ideal A_i$ bzw. $\ideal L_j$ durch $\ideal P_i$ bzw. $\ideal P_j$ teilbar. Es kommt also
\[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{bzw.} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\]
Aus dem Erfülltsein dieser Relationen folgt umgekehrt, daß $\ideal P_i$ bzw. $\ideal P_j$ in mindestens einem zugehörigen Primideal des Komplements, also nach Zusatz zu Satz IX auch in einem zugehörigen Primideal des eine reduzierte Darstellung in bezug auf $\ideal L_j^*$ vermittelnden Teilers $\ideal L_j^*$ von $\ideal L_j$, aufgeht; $\ideal B_i$ bzw. $\ideal Q_j$ sind also nicht-isoliert. \NFolio{19}{51}Insbesondere sind irreduzible Ideale $\ideal B_i$, deren zugehöriges Primideal öfter als einmal bei der Zerlegung von $\ideal M$ auftritt, stets nicht-isoliert. \emph{Nicht-isolierte primäre Ideale sind also auch dadurch charakterisiert, daß eine Potenz jedes Komplements durch sie teilbar wird; isolierte primäre dadurch, daß dies nicht erfüllt sein kann.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{Eindeutige Darstellung eines Ideals als Produkt von teilerfremd-irreduziblen Idealen.}
\end{center}\nopagebreak[4]

Besitzt der zugrunde gelegte Ringbereich $\Sigma$ eine Einheit, d. h. ein Element $\varepsilon$, derart, daß $\varepsilon\cdot a=a$ wird für jedes Element aus $\Sigma$\footnote{$\Sigma$ kann bekanntlich wegen der Kommutativität der Multiplikation nicht mehr als eine Einheit besitzen, denn für irgend zwei Einheiten, $\varepsilon_1$ und $\varepsilon_2$, gilt: $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$.}, so lassen sich die teilerfremden Ideale definieren durch

\textbf{Definition VIII.} \emph{Zwei Ideale $\ideal R$ und $\ideal S$ heißen teilerfremd, wenn ihr größter gemeinsamer Teiler gleich dem aus allen Elementen von $\Sigma$ bestehenden \protect\Example{16}Einheitsideal $\ideal O=(\varepsilon)$ ist. Ein Ideal heißt teilerfremd-irreduzibel, wenn es sich nicht als kleinstes gemeinsames Vielfaches von paarweise teilerfremden Idealen darstellen läßt.}

Es sei bemerkt, daß zwei teilerfremde Ideale immer gegenseitig relativprim sind. Nach Definition gibt es nämlich zwei Elemente: $r\equiv0(\ideal R)$, $s\equiv0(\ideal S)$ derart, daß $\varepsilon=r+s$ wird. Aus $\ideal T\cdot\ideal R\equiv0(\ideal S)$ folgt aber: $\ideal T\cdot r\equiv0(\ideal S)$, also $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$; und entsprechend kommt aus $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ auch $\bar{\ideal T}\equiv0(\ideal R)$\footnote{Die Umkehrung gilt dagegen nicht; z. B. sind die Ideale $\ideal R=(x)$, $\ideal S=(y)$ gegenseitig relativprim, aber nicht teilerfremd.}. Aus Hilfssatz V folgt also, daß jede Darstellung durch paarweise teilerfremde Ideale zugleich reduziert ist.

Dem Eindeutigkeitsbeweise liegt zugrunde der Satz X entsprechende

\textbf{Satz XIV.} \emph{Ist $\ideal R$ teilerfremd zu jedem der Ideale $\ideal S_1
\ldots\ideal S_\lambda$, so ist $\ideal R$ auch teilerfremd zu $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$. Umgekehrt folgt aus der Teilerfremdheit von $\ideal R$ und $\ideal S$ auch die von $\ideal R$ mit jedem $\ideal S_j$. Ist $\ideal R=[\ideal R_1\ldots\ideal R_\mu]$ und jedes $\ideal R_i$ teilerfremd zu jedem $\ideal S_j$, so sind $\ideal R$ und $\ideal S$ teilerfremd; auch hier gilt die Umkehrung.}

Ist nämlich $\ideal R$ teilerfremd zu jedem $\ideal S_j$, so existieren Elemente $s_j$, derart, daß
\[
 s_j\equiv0(\ideal S_j);
 \qquad
 s_j\equiv\varepsilon(\ideal R)
\]
wird. Folglich wird
\[
 s_1\cdot s_2\cdots s_\lambda\equiv0(\ideal S);
 \qquad
 s_1\cdot s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,\ideal S)=(\varepsilon).
\]
Da aber $(\ideal R,\ideal S)$ \NFolio{19}{52}durch jedes $(\ideal R,\ideal S_j)$ teilbar ist, gilt auch die Umkehrung. Die mehrfache Anwendung des Schlusses ergibt den zweiten Teil der Behauptung. Ist nämlich $\ideal R_i$ für festes $i$ teilerfremd zu $\ideal S_1,
\ldots,\ideal S_\lambda$, so wird $\ideal R_i$ teilerfremd zu $\ideal S$. Gilt dies für jedes $i$, so wird, da der Begriff der Teilerfremdheit ein gegenseitiger ist, $\ideal S$ teilerfremd zu $\ideal R$. Umgekehrt folgt aus der Teilerfremdheit von $\ideal R$ und $\ideal S$ die Teilerfremdheit von $\ideal S$ zu $\ideal R_i$, und folglich von $\ideal R_i$ zu $\ideal S_j$.

Der Beweis für Existenz und Eindeutigkeit\footnote{Die Existenz der Zerlegung läßt sich wieder in Analogie zu \S~2 direkt beweisen; auch der Eindeutigkeitsbeweis läßt sich direkt führen (vgl. das in der Einleitung über Schmeidler und Noether-Schmeidler Gesagte). Der hier gegebene Beweis gibt zugleich Einblick in die Struktur der teilerfremd-irreduziblen Ideale.} der Zerlegung in teilerfremd-irreduzible Ideale kommt, wie der entsprechende Beweis bei den relativprimen Idealen, auf eine eindeutige Gruppeneinteilung heraus. Da aber die relativprim-irreduziblen Ideale $\ideal R_1,
\ldots,\ideal R_\sigma$ von $\ideal M$ nach Satz XII eindeutig definiert sind, ist hier ein Zurückgehen auf die zugehörigen Primideale unnötig.

Wir fassen die eindeutig definierten relativprim-irreduziblen Ideale $\ideal R_1,
\ldots,\ideal R_\sigma$ von $\ideal M$ derart in Gruppen zusammen, daß \emph{jedes Ideal einer Gruppe teilerfremd zu jedem Ideal einer davon verschiedenen Gruppe wird, während die einzelne Gruppe sich nicht in zwei Teilgruppen spalten läßt, derart daß jedes Ideal einer Teilgruppe teilerfremd zu jedem Ideal der andern Teilgruppe wird}. Eine solche Gruppeneinteilung ergibt sich wie folgt: Nach Definition muß die einzelne Gruppe $G$ neben jedem Ideal $\ideal R$ auch alle zu $\ideal R$ nicht teilerfremden Ideale enthalten. Seien diese etwa gegeben durch $\ideal R_{i_1}$; zu diesen seien $\ideal R_{i_1i_2}$ nicht teilerfremd; sei allgemein $\ideal R_{i_1\ldots i_\lambda}$ nicht teilerfremd zu $\ideal R_{i_1\ldots i_{\lambda-1}}$. Da es sich im ganzen nur um endlich viele Ideale handelt, muß das Verfahren nach endlich vielen Schritten abbrechen, d. h. keine von allen vorangehenden verschiedenen Ideale liefern; der so gewonnene Inbegriff von Idealen bildet eine Gruppe $G$ von den gewünschten Eigenschaften. Denn alle nicht in $G$ enthaltenen Ideale sind nach Konstruktion von $G$ teilerfremd zu allen in $G$ enthaltenen. Liegt ferner eine Einteilung in zwei Teilgruppen $G^{(1)}$ und $G^{(2)}$ vor; und sei etwa $\ideal R_{i_1\ldots i_\lambda}$ Element von $G^{(1)}$. Da die Eigenschaft der Teilerfremdheit eine gegenseitige ist, muß $G^{(1)}$ dann auch $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$, also auch $\ideal R$ und folglich die ganze Gruppe $G$ enthalten, womit die Irreduzibilität bewiesen ist. Verfährt man mit den nicht in $G$ enthaltenen Gruppen entsprechend, so kommt somit eine Gruppeneinteilung $G_1,
\ldots G_\tau$ aller $\ideal R$.

Diese \NFolio{19}{53}Gruppeneinteilung ist eindeutig; denn sei $G'_1,
\ldots G'_{\tau'}$ eine zweite Einteilung und $\ideal R_{i_1\ldots i_\lambda}$ ein Element von $G'_i$. Dann enthält $G'_i$ auch $\ideal R$ und folglich $G_1$ und kann wegen der Irreduzibilitätsbedingung keine von $G_1$ verschiedenen Elemente enthalten; es wird $G'_i$ gleich $G_1$.

Es sei jetzt $\ideal T_i$ das kleinste gemeinsame Vielfache der in einer Gruppe $G_i$ vereinigten Ideale $\ideal R$. Wir zeigen, daß
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\]
eine Darstellung von $\ideal M$ durch teilerfremd-irreduzible Ideale wird. Vorerst zeigt die Auflösung der $\ideal T$ in die $\ideal R$, daß $[\ideal T_1\cdots\ideal T_\tau]$ wirklich $\ideal M$ darstellt. Nach Satz XIV sind ferner die $\ideal T$ paarweise teilerfremd, und jedes $\ideal T$ ist teilerfremd-irreduzibel. Damit ist also die Existenz einer solchen Darstellung bewiesen.

Zum Eindeutigkeitsbeweis sei $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ eine zweite derartige Darstellung. Löst man die $\bar{\ideal T}$ in ihre relativprim-irreduziblen Ideale $\ideal R$ auf, so sind die bei verschiedenen $\bar{\ideal T}$ auftretenden $\ideal R$ nach Satz XIV zueinander teilerfremd, also auch gegenseitig relativprim; sie stimmen also mit den eindeutig definierten relativprim-irreduziblen Idealen $\ideal R$ von $\ideal M$ überein. Die $\bar{\ideal T}_i$ erzeugen ferner nach Satz XIV eine Gruppeneinteilung $G'_i$ der $\ideal R$ mit den angegebenen Eigenschaften. Da aber diese Gruppeneinteilung eindeutig ist und jedes $\bar{\ideal T}_i$ durch die Gruppe $G'_i=G_i$ eindeutig bestimmt ist, wird $\bar{\ideal T}_i=\ideal T_i$, womit die Eindeutigkeit bewiesen ist.

Für paarweise teilerfremde Ideale wird ferner das kleinste gemeinsame Vielfache gleich dem Produkt. Denn nach Satz XIV ist für $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$ auch das Komplement $\ideal L_i$ teilerfremd zu $\ideal T_i$; es gibt also Elemente
\[
 t_i\equiv0(\ideal T_i);
 \qquad
 l_i\equiv0(\ideal L_i);
 \qquad
 \varepsilon=t_i+l_i.
\]
Aus $f\equiv0(\ideal T_i)$; $f\equiv0(\ideal L_i)$ folgt also wegen
\[
 f=f\varepsilon=ft_i+fl_i
 \quad\text{auch}\quad
 f\equiv0(\ideal L_i\cdot\ideal T_i).
\]
Da umgekehrt $\ideal L_i\cdot\ideal T_i$ durch $[\ideal L_i,\ideal T_i]$ teilbar, kommt $[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$; und durch Fortsetzung des Verfahrens auf $\ideal L_i$ schließlich:
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\]
Damit ist bewiesen:

\textbf{Satz XV.} \emph{Jedes Ideal läßt sich eindeutig darstellen als Produkt von endlich vielen paarweise teilerfremden und teilerfremd-irreduziblen Idealen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{Ausdehnung der Untersuchung auf Moduln. Anzahlgleichheit der Komponenten bei Zerlegungen in irreduzible Moduln.}
\end{center}\nopagebreak[4]

Wir zeigen jetzt, \NFolio{19}{54}daß der Inhalt der drei ersten Paragraphen, der sich auf \emph{irreduzible}, nicht auf primäre und Prim-Ideale bezieht, unter geringeren Voraussetzungen bestehen bleibt. Diese Paragraphen benutzen nämlich das kommutative Gesetz der Multiplikation nicht und beziehen sich nur auf die Eigenschaft der Ideale, Moduln zu sein, bleiben also erhalten für Moduln in bezug auf nicht-kommutative Bereiche, die jetzt zu definieren sind. Der Definition der Moduln ist ein \emph{Doppelbereich $(\Sigma,T)$} zugrunde zu legen von folgenden Eigenschaften:

\emph{$\Sigma$ ist ein abstrakt-definierter nicht-kommutativer Ring}, d. h. $\Sigma$ ist ein System von Elementen $a,b,c,\ldots$, für die zwei Verknüpfungsarten definiert sind, die Ringaddition $(\#)$ und die Ringmultiplikation $(\times)$, die den in \S~1 aufgestellten Gesetzen genügen, mit Ausnahme des kommutativen Gesetzes 4. der Ringmultiplikation.

$T$ ist ein System von Elementen $\alpha,\beta,\gamma,\ldots$, für das in Verbindung mit $\Sigma$ ebenfalls zwei Verknüpfungen definiert sind, die \emph{Addition}, die aus je zwei Elementen $\alpha,\beta$ eindeutig ein drittes $\alpha+\beta$ erzeugt; die \emph{Multiplikation eines Elementes $\alpha$ aus $T$ mit einem Element $c$ aus $\Sigma$}, die eindeutig ein Element $c\cdot\alpha$ aus $T$ erzeugt.\footnote{Es handelt sich also hier um eine ``rechtsseitige'' Multiplikation, einen ``rechtsseitigen'' Bereich $T$ und folglich um ``rechtsseitige'' Moduln und Ideale. Würde man für $T$ eine linksseitige Multiplikation $\alpha\cdot c$ zugrunde legen, so käme eine entsprechende Theorie der linksseitigen Moduln und Ideale; $M$ enthält neben $\alpha$ auch $\alpha\cdot c$. Das assoziative Gesetz wäre hier von der Form $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$.}

Für diese Verknüpfungen gelten die folgenden Gesetze:
\begin{enumerate}
\item Das assoziative Gesetz der Addition: $(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$.
\item Das kommutative Gesetz der Addition: $\alpha+\beta=\beta+\alpha$.
\item Das Gesetz der unbeschränkten und eindeutigen Subtraktion: es gibt in $T$ ein und nur ein Element $\xi$, das die Gleichung $\alpha+\xi=\beta$ befriedigt (man bezeichnet $\xi=\beta-\alpha$).
\item Das assoziative Gesetz der Multiplikation: $a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$.
\item Das distributive Gesetz:
\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
Aus diesen Bedingungen folgt bekanntlich die Existenz des Nullelements, und die Gültigkeit des distributiven Gesetzes auch für die Verknüpfung von Subtraktion und Multiplikation:
\[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta;
\]
wo $(\dot{-})$ die Subtraktion in $\Sigma$ bedeutet. \emph{Enthält $\Sigma$ eine Einheit $\varepsilon$, so soll $\varepsilon\cdot\alpha=\alpha$ gelten für jedes Element $\alpha$ aus $T$.}

Unter einem Modul $M$ in $(\Sigma,T)$ \NFolio{19}{55}sei ein System von Elementen aus $T$ verstanden, das den beiden Bedingungen genügt:
\begin{enumerate}
\item \emph{$M$ enthält neben $\alpha$ auch $c\cdot\alpha$, wo $c$ ein beliebiges Element aus $\Sigma$ ist.}
\item \emph{$M$ enthält neben $\alpha$ und $\beta$ auch die Differenz $\alpha-\beta$}; also neben $\alpha$ auch $n\alpha$ für jede ganze Zahl $n$.\footnote{Die ganzen Zahlen sind wieder als abkürzende Zeichen, nicht als Ringelemente zu betrachten.}
\end{enumerate}
Nach dieser Definition \emph{bildet $T$ selbst einen Modul in $(\Sigma,T)$}. Fällt insbesondere der Bereich $T$ und die dort festgelegten Verknüpfungen mit dem Bereich $\Sigma$ und den dort geltenden Verknüpfungen zusammen, so geht der Modul $M$ über in ein (rechtsseitiges) Ideal $\ideal M$ in $\Sigma$. Wird $\Sigma$ noch als kommutativ angenommen, so entsteht der gewöhnliche Idealbegriff, der sich somit als Spezialfall des Modulbegriffs ergibt.\footnote{Das einfachste Beispiel eines Moduls bildet der Modul aus ganzzahligen Linearformen; $\Sigma$ besteht hier aus allen ganzen rationalen Zahlen, $T$ aus allen ganzzahligen Linearformen. Ein etwas allgemeinerer Modul entsteht, wenn man in $\Sigma$ und $T$ ganze algebraische Zahlen statt der ganzrationalen Zahlen nimmt, oder etwa alle geraden Zahlen. Betrachtet man statt der Linearformen jeweils den Komplex aller Koeffizienten als ein Element, so sind die Verknüpfungen in $\Sigma$ und $T$ tatsächlich verschiedene. Ideale in nicht-kommutativen Ringbereichen aus Polynomen bilden den Gegenstand der gemeinsamen Arbeit Noether-Schmeidler. Von Idealen in weiteren speziellen nichtkommutativen Bereichen handeln die Vorlesungen über die Zahlentheorie der Quaternionen von Hurwitz (Berlin, Springer 1919) und die dort zitierten Arbeiten von Du Pasquier.}

Für Moduln bleiben alle Definitionen des \S~1 erhalten: So bedeutet $\alpha\eqzero{M}$ bzw. $N\eqzero{M}$, daß $\alpha$ bzw. jedes Element von $N$ Element von $M$ ist; anders ausgedrückt, $\alpha$ bzw. $N$ ist durch $M$ teilbar. $M$ wird ein echter Teiler von $N$, wenn $M$ von $N$ verschiedene Elemente enthält; aus $N\eqzero{M}$, $M\eqzero{N}$ folgt $M=N$. Auch die Definition des größten gemeinsamen Teilers und des kleinsten gemeinsamen Vielfachen bleibt wörtlich erhalten. Enthält der Modul $M$ insbesondere eine endliche Anzahl von Elementen $\alpha_1\ldots\alpha_\varrho$, derart, daß $M=(\alpha_1\ldots\alpha_\varrho)$, d. h.
\[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\]
wird für jedes $\alpha\eqzero{M}$, wobei die $c_i$ Größen aus $\Sigma$, die $n_i$ ganze Zahlen sind, so heißt $M$ ein \emph{endlicher Modul}, $\alpha_1\ldots\alpha_\varrho$ eine \emph{Modulbasis}.

\emph{Wir legen nun im folgenden, analog wie in \S~1, nur solche Bereiche $(\Sigma,T)$ zugrunde, die die Endlichkeitsbedingung erfüllen: Jeder Modul in $(\Sigma,T)$ ist ein endlicher, besitzt also eine Modulbasis.}

Dann gilt für diesen Bereich $(\Sigma,T)$ Satz I von der endlichen Kette auch für Moduln, wie der dortige Beweis zeigt, und damit sind alle Voraussetzungen für die \S\S~2 und 3 erfüllt. Es läßt sich Definition I und Hilfssatz I über kürzeste und reduzierte Darstellung direkt übertragen; ebenso Satz II über die Darstellbarkeit jedes Moduls als kleinstes gemeinsames Vielfaches von endlich \NFolio{19}{56}vielen irreduziblen Moduln, wobei Hilfssatz II zeigt, daß jede solche kürzeste Darstellung zugleich reduziert ist. Weiter bleibt Satz III erhalten, der die Reduzibilität eines Moduls durch Eigenschaften seines Komplements ausdrückt; und daraus folgt Hilfssatz III und schließlich Satz IV, der die \emph{Anzahlgleichheit der Komponenten bei zwei verschiedenen kürzesten Darstellungen eines Moduls als kleinstes gemeinsames Vielfaches von irreduziblen Moduln} aussagt. Satz IV ergibt noch den Hilfssatz IV als Umkehrung von Hilfssatz I über reduzierte Darstellung.

\emph{Zusatz.} Dieselbe Überlegung zeigt, daß alle diese Sätze und Definitionen erhalten bleiben, wenn man für zweiseitige Bereiche $T$, d. h. solche, die sowohl rechts- wie linksseitig sind, unter Modul durchweg einen \emph{zweiseitigen Modul} versteht, d. h. einen solchen, der neben $\alpha$ auch $c\cdot\alpha$ und $\alpha\cdot c$ enthält; neben $\alpha$ und $\beta$ auch $\alpha-\beta$.

Während all diese Sätze sich nur auf den Begriff der \emph{Teilbarkeit} und des \emph{kleinsten gemeinsamen Vielfachen} stützen, beruhen die weiteren Eindeutigkeitssätze wesentlich auf dem \emph{Produktbegriff} und lassen deshalb eine direkte Übertragung nicht zu. So läßt sich die Definition des primären und Prim-Ideals nicht auf Moduln übertragen, da das Produkt zweier Größen aus $T$ nicht definiert ist. Die formal mögliche Übertragung auf nicht-kommutative Ringe verliert aber ihren Sinn, da hier die Existenz des zugehörigen Primideals sich nicht beweisen läßt\footnote{Es folgt nämlich aus $p_1^{\lambda_1}\eqzero{\ideal Q}$; $p_2^{\lambda_2}\eqzero{\ideal Q}$ hier nicht: $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$, und ebenso folgt aus $(a\cdot b)^\lambda\eqzero{\ideal Q}$ nicht: $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$. Dadurch läßt sich also $\ideal P$ weder als Ideal nachweisen, noch kommt ihm die Eigenschaft der Primideale zu. --- Für zweiseitige Ideale läßt $\ideal P$ sich zwar als Ideal, nicht aber als Primideal nachweisen.} und auch der Beweis, daß ein \protect\Example{54}irreduzibles Ideal primär ist, versagt. Diese beiden Tatsachen bilden aber die Grundlage der folgenden Eindeutigkeitssätze. --- Dagegen lassen sich, wenn der nichtkommutative Ring eine Einheit besitzt, die teilerfremden und teilerfremd-irreduziblen Ideale definieren, und die zum Beweise von Satz II benutzten Überlegungen lassen erkennen, daß jedes Ideal sich als kleinstes gemeinsames Vielfaches von \emph{endlich vielen} paarweise teilerfremden und teilerfremd-irreduziblen Idealen darstellen läßt\footnote{Für spezielle, \glqq{}vollständig reduzible\grqq{} Ideale lassen sich auch hier Eindeutigkeitssätze aufstellen; vgl. gemeinsame Arbeit Noether-Schmeidler.}.

Schließlich sei noch ein hinreichendes Kriterium dafür erwähnt, daß in $(\Sigma,T)$ die Endlichkeitsbedingung erfüllt ist: \emph{Enthält $\Sigma$ eine Einheit und erfüllt die Endlichkeitsbedingung, und ist $T$ selbst ein endlicher Modul in $(\Sigma,T)$, so ist jeder Modul in $(\Sigma,T)$ ein endlicher.}

Aus \NFolio{19}{57}der Existenz der Einheit in $\Sigma$ folgt nämlich für
\[
 \ideal M=(f_1
 \ldots f_\varrho);\qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\]
wo $\bar b_i$ Elemente aus $\Sigma$, $n_i$ ganze Zahlen sind, auch eine Darstellung:
\[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\]
wo $b_i$ Elemente aus $\Sigma$ sind. Denn wegen $f_i=\varepsilon f_i$ wird $n_if_i=n_i\varepsilon f_i$, und da $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ zu $\Sigma$ gehört, wird $b_i=\bar b_i+n_i\varepsilon$ ein Element aus $\Sigma$. Die Voraussetzung über $T$ sagt nun aus, daß jedes Element $\alpha$ aus $T$ eine Darstellung zuläßt:
\[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\]
und folglich:
\[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\]
wo die zweite Darstellung wegen $\varepsilon\tau_i=\tau_i$ sich wie oben aus der ersten ergibt.

Durchlaufen nun die $\alpha$ die Elemente eines Moduls $M$ aus $(\Sigma,T)$, so durchlaufen die Koeffizienten $a_k$ von $\tau_k$ ein Ideal $\ideal M_k$ aus $\Sigma$; nach dem Obigen wird also für jedes $a_k\eqzero{\ideal M_k}$ auch
\[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\]
Bezeichnet $\alpha^{(i)}$ ein Element aus $M$, für das der Koeffizient von $\tau_k$ gleich $a_k^{(i)}$ wird, so wird $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ ein zu $M$ gehöriges Element, das nur von $\tau_1,
\ldots,\tau_{k-1}$ abhängt. Auf die Gesamtheit dieser $\tau_k$ nicht mehr enthaltenden Elemente, die einen Modul $M'$ bilden, läßt sich das Verfahren wiederholen, so daß durch endlich oftmalige Wiederholung die Behauptung bewiesen ist.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{Spezialfall des Polynombereichs.}
\end{center}\nopagebreak[4]

1. Der zugrunde gelegte Ringbereich $\Sigma$ bestehe aus allen Polynomen von $x_1
\ldots x_n$ mit beliebigen komplexen Koeffizienten, für den nach dem Hilbertschen Theorem von der Modulbasis (Ann. 36) die Endlichkeitsbedingung erfüllt ist. Es handelt sich um den \emph{Zusammenhang unserer Sätze mit den bekannten Sätzen der Eliminations- und Modultheorie}.

Dieser Zusammenhang wird hergestellt durch den folgenden Spezialfall eines bekannten Hilbertschen Satzes\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), \S~3, S. 313.}:

Verschwindet $f$ für jedes (endliche) Wertsystem von $x_1
\ldots x_n$, das Nullstelle aller Polynome eines Primideals $\ideal P$ (Nullstelle von $\ideal P$) ist, so ist $f$ durch $\ideal P$ teilbar. M. a. W.: Ein Primideal $\ideal P$ besteht aus der \emph{Gesamtheit} der Polynome, die in seinen Nullstellen verschwinden\footnote{Dieser Spezialfall läßt sich, wie Lasker [Math. Ann. 60 (1905), S. 607] gezeigt hat, im Fall homogener Formen auch direkt beweisen, und es folgt dann umgekehrt hieraus wieder der Hilbertsche Satz (im homogenen und inhomogenen Fall), den wir so aussprechen können: Verschwindet ein Ideal $\ideal R$ in allen Nullstellen von $\ideal M$, so ist eine Potenz von $\ideal R$ durch $\ideal M$ teilbar. Dieser Satz, und ebenso der Spezialfall, gilt aber nur, wenn der Wertevorrat der $x$ \emph{algebraisch abgeschlossen} ist, kann daher aus unsern Sätzen allein nicht folgen, sondern muß die Wurzelexistenz benutzen; etwa an der Stelle, daß ein Ideal, dessen Nullstellen nur aus $x_1=0,
\ldots,x_n=0$ bestehen, alle Potenzprodukte der $x$ von einer gewissen Dimension an enthält. Der übrige Beweis läßt sich unter Benutzung unserer Sätze gegenüber Lasker etwas vereinfachen. Lasker muß nämlich auch zum Nachweis der Zerlegung eines Ideals in größte primäre den Hilbertschen Satz heranziehen.}.

Verschwindet somit ein Produkt $f\cdot g$ für alle Nullstellen von $\ideal P$, so verschwindet mindestens ein Faktor; die Nullstellen bilden ein \emph{irreduzibles algebraisches Gebilde}. Legt man umgekehrt diese Definition des irreduziblen \NFolio{19}{58}Gebildes zugrunde, so zeigt sich, daß die Gesamtheit der in einem irreduziblen Gebilde verschwindenden Polynome ein Primideal bilden; Primideal und irreduzibles Gebilde entsprechen sich somit eineindeutig. Wegen $\ideal Q\eqzero{\ideal P}$, $\ideal P^\varrho\eqzero{\ideal Q}$ stimmen ferner die Nullstellen eines primären Ideals mit denen seines zugehörigen Primideals überein\footnote{Diese Eigenschaft eines primären Ideals, ein irreduzibles Gebilde zu besitzen, nimmt Macaulay (vgl. Einleitung) zur Definition, während Lasker nur den Begriff der \emph{Mannigfaltigkeit} eines Gebildes in die Definition aufnimmt, im übrigen \emph{abstrakt} definiert. Die nur für $x_1=0,
\ldots,x_n=0$ verschwindenden primären Ideale nehmen bei Lasker eine Sonderstellung ein.}. Die Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen ergibt also eine Auflösung aller Nullstellen des Ideals in irreduzible Gebilde; und wie Lasker gezeigt hat, gilt auch das Umgekehrte. \emph{Der Eindeutigkeitsnachweis der zugehörigen Primideale entspricht also hier dem Fundamentalsatz der Eliminationstheorie von der eindeutigen Zerlegbarkeit eines algebraischen Gebildes in irreduzible Gebilde}; kann für spezielle Polynombereiche, wo keine eindeutige Produktdarstellung der Polynome durch irreduzible Polynome des Bereichs und folglich auch keine Eliminationstheorie besteht, als Äquivalent dieses Satzes der Eliminationstheorie gelten.

Die den isolierten primären Idealen entsprechenden irreduziblen Gebilde sind genau die bei der \glqq{}Minimalresolvente\grqq{}\footnote{Vgl. etwa J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), S. 235.} auftretenden; denn die Nullstellen jedes nicht-isolierten größten primären Ideals sind zugleich Nullstellen mindestens eines isolierten; nämlich eines solchen, dessen zugehöriges Primideal durch das des nicht-isolierten Ideals teilbar ist. Die Eindeutigkeit der isolierten primären Ideale ergibt also in den Exponenten neue invariante Multiplizitätszahlen. Auch die Eindeutigkeitssätze bei der Auflösung der primären Ideale in irreduzible können als Ergänzung der Eliminationstheorie im Sinn der Multiplizität angesehen werden.

Nach \NFolio{19}{59}diesen Bemerkungen lassen sich die verschiedenen Zerlegungen in ihrem Verhalten zu den algebraischen Gebilden deuten. Den paarweise teilerfremden Idealen entsprechen solche Gebilde, die keine gemeinsame Nullstelle besitzen; bei den gegenseitig relativprimen Idealen ist kein irreduzibles Gebilde des einen Ideals zugleich gemeinsame Nullstelle; die größten primären Ideale verschwinden nur in irreduzibeln Gebilden, die alle voneinander verschieden sind; bei der Zerlegung in irreduzible Ideale können dieselben irreduziblen Gebilde auch mehrfach auftreten.

Bemerkt sei noch, daß an Stelle des allgemeinen Polynombereichs auch der Bereich aller homogenen Formen zugrunde gelegt werden kann, denn man überzeugt sich leicht, daß auch bei den dort geltenden Verknüpfungen --- die Addition ist nur für Formen gleicher Dimensionen definiert --- die allgemeinen Sätze erhalten bleiben\footnote{Daß hier aber im Falle der Mehrdeutigkeit neben homogenen auch inhomogene Zerlegungen existieren können, zeigt das Beispiel: $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$.}.

Ein einfachstes Beispiel der vier verschiedenen Zerlegungen --- für das die Formeln unten folgen --- ist nach dem obigen etwa gegeben durch eine Gerade und zwei dazu windschiefe, sich schneidende Gerade, von denen eine einen vom Schnittpunkt verschiedenen Punkt in höherer Multiplizität enthält. Der Zerlegung in teilerfremd-irreduzible Ideale entspricht die Zerlegung in die Gerade und das dazu windschiefe Gebilde; dies Gebilde zerfällt bei der Zerlegung in relativprim-irreduzible Ideale in die beiden Geraden; der Zerlegung in größte primäre Ideale entspricht eine Ablösung des Punktes höherer Multiplizität, während die Zerlegung in irreduzible Ideale eine Auflösung dieses Punktes bedingt.

Nimmt man diesen Punkt zum Anfangspunkt, die durchlaufende Gerade zur $y$-Achse, die diese schneidende Gerade der $x$-Achse parallel, die dazu windschiefe Gerade der $z$-Achse parallel, so wird eine solche Konfiguration etwa dargestellt durch die folgenden \emph{irreduziblen Ideale}\footnote{Davon sind die drei ersten als Primideale irreduzibel; $\ideal B_4$ da es nur die Teiler $(x^2,y,z)$ und $(x,y,z)$ besitzt; $\ideal B_5$ da \emph{jeder} Teiler das Polynom $xy$ enthält.}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
Die \emph{zugehörigen Primideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
Die \emph{größten primären Ideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
Die \emph{relativprim-irreduziblen Ideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
Die \emph{teilerfremd-irreduzibeln Ideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
Daraus kommt das \emph{Gesamtideal}:
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
wobei & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
Dabei sind die Ideale $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ \NFolio{19}{60}isolierte, also auch bei den Zerlegungen in irreduzible und größte primäre Ideale eindeutig bestimmt. Die Ideale $\ideal B_4$ und $\ideal B_5$ bzw. $\ideal Q_4$ sind nicht-isolierte; sie sind nicht eindeutig bestimmt, sondern etwa ersetzbar durch
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z),\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z);
\)}\par
 ebenso ist $\ideal Q_4$ ersetzbar durch
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. Ebenso wie der allgemeine (und der ganzzahlige) Polynombereich erfüllt auch jeder \emph{endliche Integritätsbereich aus Polynomen} --- wie das Hilbertsche Theorem von der Modulbasis zeigt --- die Endlichkeitsbedingung\footnote{Ist umgekehrt für einen Polynombereich die Endlichkeitsbedingung erfüllt, und läßt jedes Polynom mindestens eine Darstellung zu, wo die Multiplikatoren von geringerem Grad in $x$ sind, so ist der Bereich ein endlicher Integritätsbereich.}, wobei die Koeffizienten einem beliebigen Körper zugewiesen werden können. Wir geben noch ein Beispiel für den \emph{Bereich aller geraden Polynome}, als dem einfachsten Bereich, wo wegen $x^2\cdot y^2=(xy)^2$ keine eindeutige Produktdarstellung der Polynome durch irreduzible Polynome des Bereichs existiert. Es handelt sich um die gleiche Konfiguration wie in dem obigen Beispiel, die jetzt gegeben wird durch die \emph{irreduziblen Ideale}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x^2-1,xy,y^2,yz);\qquad
 \ideal B_2=(y^2-1,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\)}\par\medskip
Die \emph{zugehörigen Primideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\)}\par\medskip
Daß $\ideal P_1$ Primideal wird, folgt daraus, daß jedes Polynom des Bereichs von der Form wird:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)}\par\smallskip
Sei also
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\)}\par\smallskip
\NFolio{19}{61}so folgt aus $f_1\cdot f_2\eqzero{\ideal P_1}$ das Bestehen der Gleichungen:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0
\)}\par
und daraus $f_1\eqzero{\ideal P_1}$ oder $f_2\eqzero{\ideal P_1}$. Genau so zeigt sich, daß $\ideal P_2$ Primideal wird; $\ideal P_3$ wird Primideal, da jedes Polynom des Bereichs mod $\ideal P_3$ einem Polynom von $y^2$ kongruent wird; $\ideal P_4$ besteht aus allen Polynomen des Bereichs. Es werden also auch $\ideal B_1$; $\ideal B_2$ und $\ideal B_3$ als Primideale irreduzibel; $\ideal B_4$ und $\ideal B_5$ besitzen aber je nur den einzigen echten Teiler $\ideal P_4$, sind also notwendig irreduzibel.

Aus den irreduziblen Idealen ergeben sich die \emph{größten primären}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2);
\)}\par\medskip
 die \emph{relativprim-irreduziblen Ideale}:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\)}\par\medskip
 die \emph{teilerfremd-irreduziblen Ideale}:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2).
\)}\par\medskip
Es wird wie im ersten Beispiel:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5];
\)}\par
\noindent wo \(\displaystyle
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad
 \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1;
\)\par
\noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad
wo \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par
Die übrigen irreduziblen bzw. größten primären Ideale $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ sind als isolierte Ideale eindeutig bestimmt.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{Beispiele aus der Zahlentheorie und der Theorie der Differentialausdrücke.}
\end{center}\nopagebreak[4]

1. Der zugrunde gelegte Bereich $\Sigma$ bestehe aus allen \emph{geraden, ganzen rationalen Zahlen}. $\Sigma$ läßt sich also eineindeutig dem Bereich aller ganzen rationalen Zahlen zuordnen, indem man jeder Zahl $2a$ aus $\Sigma$ die Zahl $a$ entsprechen läßt. Daraus folgt sofort, daß jedes Ideal in $\Sigma$ ein Hauptideal $(2a)$ ist, wobei in der Basisdarstellung $2c=n\cdot2a$ für jedes Element $2c$ des Ideals die ungeraden $n$ nur Abkürzungen für die endlichen Summen bedeuten.

Die \emph{Primideale} des Bereichs sind gegeben durch $\ideal P_0=\ideal O=(2)$ und $\ideal P=(2p)$, wo $p$ eine ungerade Primzahl bedeutet; es ist also jedes Primideal durch $\ideal P_0$, aber durch kein weiteres Primideal teilbar. Die \emph{primären Ideale} sind gegeben durch
\[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{und}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\]
sie sind zugleich \emph{irreduzible Ideale}, und nach dem über die Primideale Gesagten sind je zwei zu verschiedenen ungeraden Primzahlen gehörige gegenseitig relativprim, aber kein $\ideal Q$ ist zu irgendeinem $\ideal Q_{\varrho_0}$ relativprim\footnote{In der Tat folgt aus: $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ für ungerade $p_1\ne p_2$ stets: $2b\eqzero{2p_2^{\varrho_2}}$; aus $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ aber nur $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$.}, die $\ideal Q_{\varrho_0}$ sind also die einzigen nicht-isolierten primären Ideale. Der eindeutigen Zerlegung von $a$ in Primzahlpotenzen entspricht die \emph{eindeutige} Darstellung \NFolio{19}{62}des Ideals $(2a)$ durch größte primäre, zugleich irreduzible Ideale:
\[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1},\ldots,(2p_\alpha)^{\varrho_\alpha}];
\]
es sind also hier im Gegensatz zu den Beispielen aus dem Polynombereich auch die \emph{nicht-isolierten} größten primären Ideale \emph{eindeutig} bestimmt. Für $\varrho_0=0$ handelt es sich zugleich um eine Darstellung durch gegenseitig relativprime Ideale, während für $\varrho_0>0$ das Ideal relativprim-irreduzibel ist.

Während also im Bereich aller ganzen Zahlen die vier verschiedenen Zerlegungen zusammenfallen, ist dies hier nur der Fall für die beiden Zerlegungen in größte primäre und irreduzible einerseits, und bei $\varrho_0>0$ für teilerfremd-irreduzible (jedes Ideal ist teilerfremd-irreduzibel, da der Bereich keine Einheit besitzt) und relativprim-irreduzible andererseits, während bei $\varrho_0=0$ die teilerfremd-irreduziblen und relativprim-irreduziblen Zerlegungen voneinander verschieden werden. Zugleich bietet sich hier schon ein Beispiel dafür, daß ein Primideal durch ein anderes teilbar sein kann, ohne damit identisch zu sein; allgemeiner dafür, daß \emph{aus der Teilbarkeit nicht die Produktdarstellung folgt}. Das letztere --- eine Folge davon, daß der Bereich keine Einheit enthält --- ist auch der Grund dafür, daß keine eindeutige Produktdarstellung der Zahlen des Bereichs durch irreduzible Zahlen des Bereichs existiert, obwohl jedes Ideal ein Hauptideal wird; die Einführung des kleinsten gemeinsamen Vielfachen erweist sich also hier als notwendig. Es sei noch bemerkt, daß die Verhältnisse genau die \emph{gleichen} bleiben, wenn statt aller geraden Zahlen alle durch eine \emph{feste Primzahl oder Primzahlpotenz teilbaren Zahlen} zugrunde gelegt werden.

Dagegen werden auch noch \emph{irreduzible und primäre Ideale verschieden}, wenn $\Sigma$ aus \emph{allen durch eine zusammengesetzte Zahl} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$ \emph{teilbaren Zahlen} besteht. Es wird wieder jedes Ideal ein Hauptideal $(g\cdot a)$, und die \emph{Primideale} sind wieder gegeben durch $\ideal P_0=\ideal O=(g)$; $\ideal P=(g\cdot p)$, wo $p$ eine von den in $g$ aufgehenden Primzahlen $\mathfrak p$ verschiedene Primzahl bedeutet. Dagegen sind die \emph{irreduziblen Ideale} gegeben durch $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$; $\ideal B_\varrho=(g\cdot p^\varrho)$; die \emph{primären Ideale} durch $\ideal Q_\varrho=\ideal B_\varrho$ und durch die von den irreduziblen verschiedenen
$
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu})
$,
wobei die $\ideal B_{\lambda_i}$ und $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ alle dasselbe zugehörige Primideal $\ideal P_0=(g)$ besitzen. Auch hier besteht Eindeutigkeit der Zerlegung in irreduzible Ideale, und folglich auch für die Zerlegung in größte primäre Ideale, es sind also wieder auch die nicht-isolierten Ideale eindeutig bestimmt.

2. Ein Beispiel eines \emph{nicht-kommutativen Ringbereichs} bietet die in der Arbeit Noether-Schmeidler behandelte Idealtheorie in nicht-kommutativen Polynombereichen. Es handelt sich insbesondere um \glqq{}vollständig-reduzible\grqq{} \NFolio{19}{63}Ideale, d. h. solche, bei denen die Komponenten der Zerlegung paarweise teilerfremd sind und keine echten Teiler besitzen; die Komponenten sind also a fortiori irreduzibel. Es ergibt sich somit in Ergänzung der dort bewiesenen Isomorphie nach \S~9 noch die \emph{Anzahlgleichheit der Komponenten} bei zwei verschiedenen Zerlegungen. Damit ist für die als Spezialfall der Arbeit sich ergebende Zerlegung der Systeme partieller oder gewöhnlicher linearer Differentialausdrücke ein Resultat gewonnen, das selbst in dem bekannten Fall eines gewöhnlichen linearen Differentialausdrucks nicht bemerkt gewesen zu sein scheint.

Zugleich liefert das System $T$ aller Restklassen eines festen Ideals $\ideal M$ zusammen mit dem nicht-kommutativen Polynombereich $\Sigma$ einen Doppelbereich $(\Sigma,T)$, wo $T$ Moduleigenschaft in bezug auf $\Sigma$ hat. Denn die Differenz zweier Restklassen ist wieder eine Restklasse, und ebenso das Produkt einer Restklasse mit einem beliebigen Polynom, während das Produkt zweier Restklassen nicht existiert (a. a. O. \S~3). Die dort als \glqq{}Untergruppen\grqq{} bezeichneten Systeme von Restklassen bilden somit Beispiele von Moduln in Doppelbereichen $(\Sigma,T)$, wo der zugrunde gelegte Ringbereich $\Sigma$ nicht-kommutativ ist.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{Beispiel aus der Elementarteilertheorie.}
\end{center}\nopagebreak[4]

Es handelt sich um eine durch die allgemeinen Entwicklungen bedingte Auffassung der Elementarteilertheorie, die aber selbst als \emph{bekannt} vorausgesetzt wird.

Sei $\Sigma$ der Bereich aller ganzzahligen Matrizen aus $n^2$ Elementen, für die Addition und Multiplikation in dem für Matrizen gebräuchlichen Sinn definiert sei. $\Sigma$ wird also ein \emph{nicht-kommutativer Ringbereich}; die Ideale sind somit im allgemeinen einseitig, die zweiseitigen nur als Spezialfall darin enthalten\footnote{Die Idealtheorie dieser Bereiche bildet den Gegenstand der Arbeiten von Du Pasquier: Zahlentheorie der Tettarionen, Dissertation Zürich, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906). Zur Theorie der Tettarionenideale, ibid., 52 (1907). Der Inhalt der zweiten Arbeit ist der Nachweis, daß jedes Ideal ein Hauptideal wird.}.

Wir zeigen zuerst, daß \emph{jedes Ideal ein Hauptideal wird}. Dazu ordnen wir (bei rechtsseitigen Idealen) jeder Matrix $A=(a_{ik})$ \NFolio{19}{64}einen Modul
\[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,\ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\]
aus ganzzahligen Linearformen zu. Umgekehrt entspricht diesem Modul jede Matrix, die eine Basis von $\mathsf{A}$ liefert, also neben $A$ auch $UA$, wo $U$ unimodular ist. Allgemeiner entspricht dem Produkt $PA$ ein Modul $\mathsf{B}$, der Vielfaches von $\mathsf{A}$ wird. Eine einzelne Linearform aus $\mathsf{A}$ wird durch solche $P$ gegeben, die nur eine von Null verschiedene Zeile enthalten.

Seien nun $A_1,A_2,\ldots,A_\nu,\ldots$ alle Elemente eines Ideals $\ideal M$; $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ die ihnen zugeordneten Moduln, $\mathsf{A}$ deren größter gemeinsamer Teiler und $UA$ die allgemeinste, diesem Modul $\mathsf{A}$ zugeordnete Matrix. Jeder einzelnen Linearform aus $\mathsf{A}$ entspricht dann nach der Definition des größten gemeinsamen Teilers eine Matrix $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$, wo nach dem obigen die $P$ nur eine von Null verschiedene Zeile besitzen. Daraus folgt, daß auch die einer Basis von $\mathsf{A}$ entsprechende Matrix $A$ eine solche Darstellung, jetzt mit allgemeinem $P$, zuläßt und folglich ein Element aus $\ideal M$ wird. Da ferner jeder Modul $\mathsf{A}_i$ durch $\mathsf{A}$ teilbar ist, wird jede Matrix $A_i$ durch $A$ teilbar; \emph{$A$ und allgemein $UA$ bildet eine Basis von $\ideal M$.} Handelt es sich um linksseitige Ideale, so sind entsprechend die Spalten jeder Matrix als Basis eines Moduls zu betrachten; jedes Ideal wird ein Hauptideal, für das neben $A$ auch $AV$ eine Basis wird, unter $V$ eine beliebige unimodulare Matrix verstanden.

Wir legen nun im folgenden zum Zusammenhang mit der Elementarteilertheorie \emph{zweiseitige Ideale} zugrunde, bei denen also insbesondere neben $A$ auch $PAQ$ zum Ideal gehört. Dann ist die allgemeinste Basis eines solchen Ideals nach dem obigen gegeben durch $UAV$, wo $U$ und $V$ unimodular sind. Die Basiselemente erschöpfen also eine \emph{Klasse äquivalenter Matrizen}\footnote{Den Basiselementen der einseitigen Ideale entsprechen Rechts- bzw. Linksklassen.}, und es besteht eineindeutige Beziehung zwischen Ideal und Klasse, folglich auch zwischen Ideal und Elementarteilersystem $(a_1\mid a_2\mid\cdots\mid a_n)$ der Klasse, wo die $a_i$ bekanntlich nicht-negative ganze Zahlen sind, von denen jede in der folgenden aufgeht. Die in der durch die Elementarteiler bedingten Normalform auftretende Matrix der Klasse läßt sich somit als spezielle Basis des Ideals auffassen; aus der Teilbarkeit der Ideale, bzw. Klassen folgt die der Elementarteiler, und umgekehrt.

Nun hat aber Du Pasquier a. a. O. \S~11 gezeigt, daß bei jedem zweiseitigen Ideal der Rang $n$ ist und alle Elementarteiler übereinstimmen. Um den Fall allgemeiner Elementarteiler betrachten zu können, müssen wir daher nicht von den Idealen, sondern direkt von den zweiseitigen Klassen ausgehen (die ebenfalls durch große deutsche Buchstaben bezeichnet werden sollen). Eine Klasse $\mathfrak A=UAV$ \NFolio{19}{65}ist dabei also durch eine andere $\mathfrak B$ teilbar, wenn $A=PBQ$ wird.

Allgemein gilt: \emph{Das kleinste gemeinsame Vielfache (der größte gemeinsame Teiler) zweier Klassen wird erhalten durch Bildung des kleinsten gemeinsamen Vielfachen (des größten gemeinsamen Teilers) der entsprechenden Elementarteilersysteme}\footnote{In der Arbeit: Zur Theorie der Moduln, Math. Ann. 52 (1899), S. 1 definiert E. Steinitz das kleinste gemeinsame Vielfache (den größten gemeinsamen Teiler) von Klassen durch kleinste gemeinsame Vielfache und größte gemeinsame Teiler der Elementarsysteme. Unabhängig davon findet sich das kleinste gemeinsame Vielfache von Klassen als \glqq{}Kongruenzkomposition\grqq{} bei H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), S. 1.}. Denn seien $(a_1\mid a_2\mid\cdots\mid a_n)$; $(b_1\mid b_2\mid\cdots\mid b_n)$; $(c_1\mid c_2\mid\cdots\mid c_n)$, wo $c_i=[a_i,b_i]$, bzw.\ die Elementarteilersysteme von $\mathfrak A$, $\mathfrak B$, $\mathfrak C^*$, und sei $\mathfrak C=[\mathfrak A,\mathfrak B]$. Dann ist $\mathfrak C^*$ durch $\mathfrak A$ und $\mathfrak B$, also durch $\mathfrak C$ teilbar, umgekehrt sind die Elementarteiler von $\mathfrak C$ durch die von $\mathfrak C^*$ teilbar, also ist $\mathfrak C$ durch $\mathfrak C^*$ teilbar und somit $\mathfrak C=\mathfrak C^*$. Entsprechend ergibt sich der Beweis für den größten gemeinsamen Teiler,

Der eindeutigen Darstellung der \protect\Example{17}Elementarteiler $a_i$ als kleinstes gemeinsames Vielfaches von Primzahlpotenzen entspricht somit eine Darstellung von $\mathfrak A$ als kleinstes gemeinsames Vielfaches von Klassen $\mathfrak Q$, deren Elementarteiler gegeben sind durch die Potenzen einer Primzahl, in Zeichen
\[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0);
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\]
Ist insbesondere der Rang $\varrho$ gleich $n$, so hat man hier eine Zerlegung in teilerfremde und teilerfremd-irreduzible Klassen, die trotz des nicht-kommutativen Bereichs eindeutig ist.

Die Klassen $\mathfrak Q$ lassen sich weiter zerlegen in Klassen, die dem Elementarteilersystem entsprechen:
\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1});\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots;\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\]
wo in $\mathfrak B_\nu$ jeweils $(\nu-1)$-mal die Zahl $1$ auftritt. Ist dabei etwa $r_1=r_2=\cdots=r_\mu=0$, so werden $\mathfrak B_1\ldots \mathfrak B_\mu$ gleich der Einheitsklasse und sind folglich bei der Zerlegung wegzulassen; das gleiche gilt für $\mathfrak B_{\varrho+1}$, wenn $\varrho=n$ ist. Ist ferner etwa $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$, so werden $\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$ echte Teiler von $\mathfrak B_\nu$, sind also gleichfalls auszuscheiden. Bezeichnen $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$ die übrigbleibenden, die jetzt eine kürzeste Darstellung ergeben, so wird $\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ \emph{die eindeutige Zerlegung von $\mathfrak Q$ in irreduzible Klassen.} Sei nämlich $\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ darstellbar als kleinstes gemeinsames Vielfaches von $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ und $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$: dann muß im Elementarteilersystem von $\mathfrak C$ und $\mathfrak D$ an den ersten $(\nu-1)$ Stellen die Zahl $1$ stehen; an $\nu$-ter \NFolio{19}{66}Stelle muß der Exponent $s_1$ oder $t_1$, etwa $s_1$, gleich $r_\nu$ werden. Da aber $r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu$ wird, so kommt $\mathfrak C=\mathfrak B_\nu$, also ist $\mathfrak B_\nu$ \emph{irreduzibel}\footnote{Dagegen sind die $\mathfrak B$ noch in einseitige Klassen reduzibel; hier besteht keine eindeutige Beziehung mehr zwischen Elementarteilern und Klasse, und damit auch keine eindeutige Zerlegung in irreduzible einseitige Klassen. Das zeigt etwa das folgende mir von H. Brandt angegebene Beispiel der Zerlegung in rechtsseitige Klassen (wo die Klassen durch eine Basismatrix dargestellt sind, bzw. durch den entsprechenden Modul):
\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\]
In der Tat besitzen die Moduln $(\xi,p\eta)$; $(p\xi,\eta)$; $(p\xi,(p-1)\xi+\eta)$ jeweils als echten Teiler nur den Modul $(\xi,\eta)$, sind also irreduzibel und sind ferner voneinander verschieden.}. Dasselbe gilt für $\mathfrak B_{\varrho+1}$, wo $p$ durch $0$ zu ersetzen ist. Jede dieser irreduziblen Klassen gibt aber, wie die Bildung des kleinsten gemeinsamen Vielfachen zeigt, einen bestimmten Exponenten, und die Stelle, wo dieser Exponent im Elementarteilersystem von $\mathfrak Q$, bzw. $\mathfrak A$ zum erstenmal auftritt, während $\mathfrak B_{\varrho+1}$ den Rang angibt. Da diese Zahlen durch das Elementarteilersystem von $\mathfrak Q$, bzw. $\mathfrak A$ eindeutig festgelegt sind, und da die Beziehung zwischen Elementarteilern und Klasse eineindeutig ist, ist somit die Zerlegung von $\mathfrak Q$, und ebenso die einer beliebigen Klasse, in irreduzible Klassen, \emph{eindeutig}.

Zusammenfassend läßt sich sagen: \emph{Jede zweiseitige Klasse $\mathfrak A$ aus ganzzahligen Matrizen von beschränkter Elementenzahl läßt sich eindeutig darstellen als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen zweiseitigen Klassen. Jede irreduzible Klasse repräsentiert dabei einen festen Primteiler des Elementarteilersystems von $\mathfrak A$, einen zugehörigen Exponenten und die Stelle, wo dieser Exponent zum erstenmal auftritt. Die dem Teiler $0$ entsprechende irreduzible Klasse gibt den Rang von $\mathfrak A$ an.}

\begin{flushleft}
Erlangen, Oktober 1920.
\end{flushleft}
\begin{center}
(Eingegangen am 16. 10. 1920.)
\end{center}

\PaperStart{20}{1922}{Ein algebraisches Kriterium für absolute Irreduzibilität}\NFolio{20}{26}
\setcounter{footnote}{0}
\section*{20. Ein algebraisches Kriterium für absolute Irreduzibilität.}
\begin{center}
Von\\[0.25em]
Emmy Noether in Göttingen.\\[0.6em]
Math. Ann. 85 (1922), S. 26--33
\end{center}

Ein Polynom --- mit Koeffizienten aus einem beliebigen, abstrakt definierten Körper --- heißt \emph{\protect\Example{1}absolut irreduzibel}, wenn es irreduzibel bleibt in dem algebraisch-abgeschlossenen Körper, zu dem der Koeffizientenbereich sich erweitern läßt\srcfnmark{1)}.\srcfntext{1)}{Daß sich jeder Körper, und zwar im wesentlichen eindeutig, zu einem algebraisch-abgeschlossenen erweitern läßt, d.~h. zu einem solchen, in dem jedes Polynom \emph{einer} Veränderlichen in Linearfaktoren zerfällt, hat E. Steinitz in seiner „Algebraischen Theorie der Körper“ (J. f. M. \textbf{137} (1910), S.~167) gezeigt; und hat damit das rationale Äquivalent für den Fundamentalsatz der Algebra gegeben.}\addtocounter{footnote}{1} Ich zeige im folgenden, daß die absolute Irreduzibilität, im Gegensatz zu der Irreduzibilität in bezug auf einen vorgegebenen Körper, sich \emph{algebraisch} fassen läßt; genauer gilt der Satz:

\emph{Jedem Polynom von $n\geqq2$ Veränderlichen mit unbestimmten Koeffizienten läßt sich eine ganze rationale, ganzzahlige Funktion dieser Koeffizienten und weiterer Unbestimmten zuordnen, die Reduzibilitätsform; derart, daß für jedes spezielle Polynom gleichen Grades die notwendige und hinreichende Bedingung für absolute Irreduzibilität im Nichtverschwinden der Reduzibilitätsform gegeben ist.} Mit anderen Worten: \emph{Für jedes spezielle Wertsystem der Koeffizienten, für das die Reduzibilitätsform identisch in den Unbestimmten verschwindet und das keine Graderniedrigung bedingt, wird das spezielle Polynom reduzibel, und umgekehrt.}

Betrachtet man statt der Polynome homogene Formen in einer Veränderlichen mehr, so tritt an Stelle der Gradbedingung die einfachere, daß das Koeffizientensystem nicht identisch verschwindet.

Als direkte Folgerung des Satzes ergibt sich noch der zuerst von A. Ostrowski aufgestellte\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, S.~279 (Hilfssatz S.~296). --- Für den Fall der aus gewöhnlichen Zahlen bestehenden Körper ist Ostrowski, wie mir bekannt ist, auch auf den obigen Hauptsatz gekommen; er wird seine diesbezüglichen Untersuchungen demnächst veröffentlichen. Daß bei meiner Beweisanordnung der Hauptsatz für beliebige, abstrakt definierte Körper gilt, beruht darauf, daß die für Unbestimmte gebildete Reduzibilitätsform von dem \emph{speziell zugrunde gelegten Körper unabhängige Zahlkoeffizienten} besitzt.}:

\emph{\leavevmode\NFolio{20}{27}Jedes absolut irreduzible Polynom mit algebraischen Zahlen als Koeffizienten bleibt irreduzibel modulo jedes Primideals eines endlichen algebraischen Körpers $\frK$, der den Koeffizientenbereich enthält, mit Ausnahme höchstens einer endlichen Anzahl von Primidealen aus $\frK$. Insbesondere kann $\frK$ auch der Körper der rationalen Zahlen sein.}

Auf weitere Anwendungen zur Theorie der relativ ganzen Funktionen\srcfn{3)}{D. Hilbert, Mathematische Probleme. Gött. Nachr. 1900, S.~253, Problem 14.} gedenke ich an anderer Stelle einzugehen.

1. Es sei vorerst gezeigt, daß \emph{jedes Polynom von $n\geqq2$ Veränderlichen mit unbestimmten Koeffizienten absolut irreduzibel} ist. Sei nämlich gesetzt:
\srcnumdisplay{(1)}{%
\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
}
wo die $A$ und $B$ Unbestimmte bedeuten, und die $C(A,B)$ ganzzahlige, bilineare Verbindungen der $A$ und $B$ werden. Es werden daher die Quotienten $D=C(A,B)/C_{0\ldots0}(A,B)$
rationale Funktionen der Quotienten $A/A_{0\ldots0}$ und $B/B_{0\ldots0}$; die Anzahl dieser Funktionen wird aber größer als die ihrer Argumente; denn sie beträgt bzw.\ $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ und es gilt.
\[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad\text{für } n\geqq2,\ l>0,\ m>0.
\]
Somit besteht mindestens \emph{eine} algebraische Relation zwischen den $D(A,B)$ und folglich auch zwischen den $C(A,B)$:
\srcnumdisplay{(2)}{%
\varPhi(Z)\ne0\quad[\text{identisch in }Z_{k_1\ldots k_n}],\
\varPhi(C(A,B))=0\quad[\text{identisch in }A,B],
}
wo $\varPhi$ ein ganzzahliges Polynom bedeutet.

Ein Polynom mit \emph{Unbestimmten $Z$} als Koeffizienten:
\srcnumdisplay{(3)}{%
E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m)
}
ist also für $n\geqq2$ notwendig \emph{absolut irreduzibel}\srcfnmark{4)}.\srcfntext{4)}{Denn die Unbestimmten $Z$ sind nach der Ausdrucksweise von 2. nicht Nullstellen von $\mathfrak P$.}\addtocounter{footnote}{1}

2. Die Gesamtheit dieser Polynome $\varPhi(Z)$, die bei der Substitution $Z=C(A,B)$ identisch in $A,B$ verschwinden, bildet ein \emph{Ideal aus Polynomen}\srcfnmark{5)},\srcfntext{5)}{Diese Gesamtheiten werden gewöhnlich als Moduln bezeichnet; tatsächlich ist aber die sie charakterisierende Eigenschaft --- sie enthalten neben $\varPhi_1$ und $\varPhi_2$ auch $\varPhi_1-\varPhi_2$, neben $\varPhi$ auch $\varPsi\cdot\varPhi$, wo $\varPsi$ ein beliebiges ganzzahliges Polynom in $Z$ bedeutet --- die Idealeigenschaft.}\addtocounter{footnote}{1} genauer ein \emph{Primideal $\mathfrak P$}; denn verschwindet vermöge der Substitution ein Produkt $\varPhi_1\varPhi_2$, so verschwindet mindestens ein Faktor. Da (2) identisch in $A,B$ erfüllt \NFolio{20}{28}ist, bleibt es bestehen für jedes spezielle Wertsystem $\mathsf{A},\mathsf{B}$; wo $\mathsf{A},\mathsf{B}$ und folglich auch $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ Größen irgendeines Körpers bedeuten. \emph{Die Koeffizienten $\mathsf{\Gamma}$ jedes in einem Erweiterungskörper reduziblen Polynoms genügen also den Bedingungen $\varPhi(\mathsf{\Gamma})=0$}, sind Nullstellen von $\mathfrak P$, oder auch der endlich vielen Basispolynome von $\mathfrak P$; es handelt sich jetzt um den \emph{Nachweis der Umkehrung}.

Dazu ist zu bemerken, daß alle Beziehungen zwischen $A,B,C$ erhalten bleiben, wenn man die Polynome (1) durch Einführung einer neuen Veränderlichen $y$ in \emph{homogene Formen} $F(x,y)$, $G(x,y)$, $H(x,y)$ der Dimensionen $l,m,l+m$ verwandelt. Es werden also auch solche Koeffizienten $\mathsf{\Gamma}$ Nullstellen von $\mathfrak P$, bei denen etwa $F(x,y)$\srcfn{6)}{Polynome und Formen, die dadurch entstehen, daß die Unbestimmten in $F,G,\ldots,f,g,\ldots$ durch spezielle Wertsysteme ersetzt werden, bezeichne ich durchweg durch \emph{Überstreichen}: $\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$.} eine Potenz von $y$ wird, denen also durch den Übergang zu inhomogenen Polynomen eine Graderniedrigung von $\bar H(x)$ und kein Zerfallen entspricht. Es wird sich zeigen, daß mit Ausnahme dieser Graderniedrigung die Umkehrung immer gilt; daß also insbesondere für \emph{homogene Formen die Umkehrung ausnahmslos gilt}, sobald nicht alle $\mathsf{\Gamma}$ verschwinden; mit anderen Worten, daß \emph{jede Nullstelle von $\mathfrak P$ durch die Parameterdarstellung $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ mit Größen $\mathsf{A},\mathsf{B}$ eines Erweiterungskörpers geliefert wird}\srcfnmark{7)}.\srcfntext{7)}{Daß „im allgemeinen“ die Nullstellen von $\mathfrak P$ durch die Parameterdarstellung geliefert werden, folgt aus der Eigenschaft des Primideals $\mathfrak P$, ein irreduzibles algebraisches Gebilde zu definieren. Daraus folgt aber bekanntlich nicht --- was ich ursprünglich übersehen hatte und worauf mich A. Ostrowski vor längerer Zeit aufmerksam machte ---, daß die Parameterdarstellung für kein spezielles Wertsystem versagt. --- Der hier gegebene Beweis stützt sich auf elementarere Begriffe.}\addtocounter{footnote}{1}

Diesen Nachweis führe ich durch direkte Bildung von endlich vielen Funktionen $\varPhi(Z)$; ich ordne nämlich vermöge der Kroneckerschen Substitution
\begingroup\postdisplaypenalty=10000\relax\[
 x_\lambda=\xi^{d^{\,n-\lambda}}\text{\srcfnmark{8)}}
\]\srcfntext{8)}{Festschrift, S.~11.}\endgroup
den Polynomen (1) solche von \emph{einer} Veränderlichen zu; zeige, daß hier Lücken in den Exponenten auftreten, und komme durch Bildung der Norm der entsprechenden Koeffizienten zu den Funktionen $\varPhi(Z)$ und zu dem gesuchten Kriterium.

\addtocounter{footnote}{1}

3. Es sei gesetzt:
\srcnumdisplay{(4)}{%
\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
}
Dann entsprechen vermöge \NFolio{20}{29}der Kroneckerschen Substitution den Polynomen $F,G,H$ in (1) bzw. die Polynome
\srcnumdisplay{(5)}{%
\begin{aligned}
 f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
 g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
 h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
}
Dies Entsprechen ist bekanntlich \emph{ein-eindeutig}, da für alle in (5) auftretenden \emph{(induzierten)} Exponenten aus $k=0$ auch $k_1=0,\ldots,k_n=0$ folgt; und somit aus $i+j=i'+j'$ auch: $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$. Es können also nur dann verschiedene Produkte $\xi^i\xi^j$ den gleichen Exponenten $\xi^k$ liefern, wenn auch die entsprechenden $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ zum gleichen Exponenten führen. Somit kommt:
\srcnumdisplay{(6)}{%
h(\xi)=f(\xi)g(\xi),
}
und aus dem Erfülltsein einer Relation (6), derart daß in $f(\xi)$ und $g(\xi)$ keine von den induzierten Exponenten verschiedene auftreten, folgt rückwärts
\srcnumdisplay{(7)}{%
H(x)=F(x)G(x).
}
Dabei \emph{treten bei den induzierten Exponenten in $f(\xi)$ und $g(\xi)$ tatsächlich Lücken auf}. Denn es wird der höchste Exponent von $f(\xi)$ gleich $l\cdot d^{n-1}$, der zweithöchste gleich $(l-1)d^{n-1}+d^{n-2}$; die Differenz $d^{n-2}\cdot(d-1)>1$ wegen $d=l+m+1\geqq3$; $n\geqq2$; und dasselbe gilt für $g(\xi)$.

Die für die Unbestimmten $A,B$ geltenden Relationen (6) und (7) bleiben erhalten für jedes spezielle Wertsystem $\mathsf{A},\mathsf{B}$. Damit dabei die Gradzahlen erhalten bleiben, homogenisiere ich (6) und (7) vermöge der Veränderlichen $\eta$ und $y$. \emph{Eine homogene Form $\bar{H}(x,y)$ zerfällt also dann und nur dann in einem algebraischen Erweiterungskörper, wenn in diesem die entsprechende binäre Form $\bar{h}(\xi,\eta)$ sich so in zwei Faktoren spalten läßt, daß keine von den induzierten Exponenten verschiedene in den Faktoren auftreten.}

4. Um die am Schluß von 2. erwähnte Bildung der Norm durchzuführen, mögen
\[
 a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\]
neue Unbestimmte bedeuten. Es sei gesetzt
\srcnumdisplay{(8)}{%
\begin{aligned}
 \varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
     =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
 \psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
     =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
 \chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
     =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
}
wo also $r,s,t$ jeweils die homogen gemachten symmetrischen Elementarfunktionen bedeuten; d.~h. diejenigen in jeder einzelnen Reihe linearen symmetrischen Funktionen der Reihen $a,b$, aus denen sich jeweils alle ganzzahligen \NFolio{20}{30}symmetrischen Funktionen, die in jeder einzelnen Reihe homogen und gleicher Dimension sind, ganz und ganzzahlig --- und zwar nur auf eine Art --- zusammensetzen lassen.

Ich bilde nun mit weiteren Unbestimmten $u_{\mu\nu}$ die Linearform
\srcnumdisplay{(9)}{%
\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
}
die Summation über vorgegebene Indizes $\mu$ und $\nu$ erstreckt. Das Produkt von $\zeta(u)$ mit allen, durch die Permutation der Reihe $a,b$ entstehenden, von $\zeta(u)$ und unter sich verschiedenen Konjugierten --- die Norm $N(\zeta(u))$ von $\zeta(u)$ in bezug auf den Körper der $t(a,b)$, wenn $\zeta(u)$ als Funktion des Körpers der $r_\mu(a,b)$ und $s_\nu(a,b)$ aufgefaßt wird --- wird dann eine ganzzahlige symmetrische Funktion aller Reihen $a,b$, in jeder Reihe homogen und gleicher Dimension, also nach dem obigen eine eindeutig bestimmte, ganze ganzzahlige Funktion der $t(a,b)$ und $u_{\mu\nu}$:
\srcnumdisplay{(10)}{%
N(\zeta(u,a,b))=T(t(a,b),u)\qquad[\text{identisch in }a,b,u].
}
Dieselbe Überlegung zeigt, daß auch
\[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[\text{identisch in }a,b,u,z]
\]
wird, wo alle $T$ ganze, ganzzahlige Funktionen der $t$ und $u$ bedeuten. Beide Seiten dieser Identität verschwinden für $z=\zeta(u)$; und zwar wegen der algebraischen Unabhängigkeit der symmetrischen Elementarfunktionen $r(a,b)$, $s(a,b)$ identisch in $r,s$, wenn man $t(a,b)$ nach (8) gleich einer ganzzahligen bilinearen Verbindung $w(r,s)$ der $r$ und $s$ setzt, und $\zeta(u)$ als Funktion von $r$ und $s$ auffaßt. Somit kommt
\srcnumdisplay{(11)}{%
\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[\text{identisch in }r,s,u].\ \text{\srcfnmark{9)}}\end{gathered}
}
\srcfntext{9)}{(11) stellt, wenn die Summation in (9) über alle Indizes erstreckt wird, die Kroneckersche Erweiterung des Gaußschen Satzes dar, und zwar im wesentlichen in der Kroneckerschen Beweisanordnung (Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke, 2, S.~417).}
\addtocounter{footnote}{1}

Die Identitäten (10) und (11) bleiben erhalten für alle speziellen Wertsysteme $\alpha,\beta$ von $a,b$; bzw. $\varrho,\sigma$ von $r,s$. Sind $\varrho,\sigma$ insbesondere so gewählt, daß alle Produkte $\varrho_\mu\sigma_\nu$ verschwinden --- wo $\mu,\nu$ die in (9) auftretenden Indizes bedeuten --- so daß also $\zeta(u)$ durch die Substitution verschwindet, so kommt, wenn $w(\varrho,\sigma)=\tau$ gesetzt wird, nach (11):
\srcnumdisplay{(12)}{%
T(\tau,u)=0\qquad[\text{identisch in }u].
}

Seien umgekehrt $\tau_0,\ldots,\tau_{p+q}$ solche nicht sämtlich verschwindende \emph{Wertsysteme, daß} (12) \emph{erfüllt ist.} Da in einem algebraischen Erweiterungskörper eine Zerlegung existiert
\srcnumdisplay{(12)}{%
\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
}
wo in keinem Faktor $\alpha$ \NFolio{20}{31}und $\beta$ gleichzeitig verschwinden\srcfnmark{10)},\srcfntext{10)}{Dieser (rationale) „Fundamentalsatz der Algebra“ ist der Existenzsatz, auf dem die am Schlusse von 2. ausgesprochene ausnahmslose Gültigkeit der Umkehrung beruht.}\addtocounter{footnote}{1} wohl aber einige $\alpha$ oder $\beta$ verschwinden können, wird $\tau=t(\alpha,\beta)$. Das Einsetzen dieser Werte in (10) zeigt vermöge (12), daß $\zeta(u,\alpha,\beta)$ oder ein konjugierter Faktor identisch in $u$ verschwindet. Setzt man also, nach geeigneter Numerierung von $\alpha,\beta$, jetzt $r(\alpha,\beta)=\varrho$, $s(\alpha,\beta)=\sigma$, so heißt das, daß $\bar\chi(\xi,\eta)$ \emph{mindestens eine Zerlegung zuläßt.}
\srcnumdisplay{(13)}{%
\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
}
\emph{derart daß alle in $\zeta(u)$ auftretenden Produkte $\varrho_\mu\sigma_\nu$ verschwinden, nicht aber sämtliche} $\varrho$ oder $\sigma$.

5. Die Gradzahlen $p,q$ in (8) seien jetzt gleich $ld^{n-1}$ und $md^{n-1}$; d.~h. gleich den Graden von $f(\xi)$ und $g(\xi)$ in (5). Die Indizes $\mu,\nu$ seien zerlegt in $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$; dabei durchlaufe $\mu^{(1)}$ alle in $f(\xi)$ fehlenden Exponenten, $\nu^{(1)}$ alle Exponenten von $\xi$ in $\psi(\xi,\eta)$; und entsprechend $\nu^{(2)}$ alle in $g(\xi)$ fehlenden Exponenten, $\mu^{(2)}$ alle Exponenten von $\xi$ in $\varphi(\xi,\eta)$. Es bedeute ferner
\[
 e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\]
das dem Polynom (3) entsprechende Polynom in einer Veränderlichen;
\[
 S(Z,u)
\]
das ganzzahlige Polynom in $Z$ und $u$, das aus $T(t,u)$ --- der eindeutig bestimmten rechten Seite von (10), wo die Summation in (9) über die angegebenen Indizes $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$ erstreckt wird --- dadurch entsteht, daß die $t$ durch die Koeffizienten $Z$ und die entsprechenden Nullen von $e(\xi)$ ersetzt werden.

Ersetzt man jetzt die $r,s$ durch die Koeffizienten $A,B$ und die entsprechenden Nullen von $f(\xi)$ und $g(\xi)$, so \emph{verschwindet} durch diese Substitution $\zeta(u)$ bei der angegebenen Summation. Es geht ferner $t=w(r,s)$ über in die Koeffizienten $C(A,B)$ und die entsprechenden Nullen von $h(\xi)$; also geht $T(t,u)$ über in $S(C(A,B),u)$. Nach der Identität (11) kommt somit
\srcnumdisplay{(14)}{%
S(C(A,B),u)=0\qquad[\text{identisch in }A,B,u].
}
Da (14) \NFolio{20}{32}erhalten bleibt für jedes spezielle Wertsystem, genügen also die Koeffizienten $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ solcher spezieller $\bar H(x)$ oder allgemeiner $\bar H(x,y)$, die in einem \emph{Erweiterungskörper in zwei Faktoren zerfallen}, der Bedingung
\srcnumdisplay{(15)}{%
S(\mathsf{\Gamma},u)=0\qquad[\text{identisch in }u].
}

Ist umgekehrt für die, nicht sämtlich verschwindenden Koeffizienten $\mathsf{\Gamma}$ eines Polynoms $\bar H(x)$, bzw. Form $\bar H(x,y)$, die Bedingung (15) erfüllt, so ist das nach dem obigen gleichbedeutend mit $T(\tau,u)=0$, unter $\tau$ alle Koeffizienten von $\bar h(\xi,\eta)$ verstanden. Nach (13) existiert somit in einem Erweiterungskörper der $\mathsf{\Gamma}$ eine Zerlegung:
\[
 \bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\]
wo in $\bar f$ und $\bar g$ wegen der angegebenen Summation keine von den induzierten Exponenten verschiedene auftreten; und folglich besteht eine Relation
\[
 \bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\]
Hieraus folgt, sobald für $y=1$ kein Faktor nullten Grades wird, also insbesondere, wenn die $\mathsf{\Gamma}$ keine Graderniedrigung von $\bar H(x)$ bedingen, die weitere Relation
\[
 \bar H(x)=\bar F(x)\cdot\bar G(x).
\]

\emph{Die Bedingung} (15) \emph{ist also notwendig und hinreichend dafür, daß $\bar H(x,y)$, und bei Ausschluß von Graderniedrigung auch $\bar H(x)$, in einem Erweiterungskörper in zwei Faktoren zerfällt.}

Daraus folgt noch, daß $S(Z,u)$ nicht identisch in $Z$ und $u$ verschwinden kann, da in 1. gezeigt ist, daß für $n\geqq2$ die Polynome mit Unbestimmten als Koeffizienten, also auch die entsprechenden homogenen Formen in einer Veränderlichen mehr, absolut irreduzibel sind. Es kommt also, unter $U$ Potenzprodukte der $u$ verstanden:
\[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\]
wo die $\varPhi_\lambda(Z)$ nach (14) Polynome aus $\mathfrak P$ werden. Damit ist \emph{gezeigt, daß $\mathfrak P$ keine weiteren Nullstellen besitzt als die durch die Parameterdarstellung $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ gegebenen, wo $\mathsf{A}$ und $\mathsf{B}$ einem algebraischen Erweiterungskörper der $\mathsf{\Gamma}$ angehören.} Die am Schluß von 2. ausgesprochene Umkehrung ist somit bewiesen.

6. \emph{Die Bedingung der absoluten Irreduzibilität} läßt sich nun direkt formulieren. Dazu ist die Gradzahl von $E(x)$ in (3) nur auf alle möglichen Arten in zwei positive Summanden $l+m$ zu zerlegen, und zu jeder Zerlegung die Form $S(Z,u)$ zu bilden. Das Produkt über diese Formen
\srcnumdisplay{(16)}{%
R(Z,u)=\prod S(Z,u)
}
bildet dann die \emph{Reduzibilitätsform von $E(x)$}; \NFolio{20}{33}denn nach dem obigen entspricht jedem Zerfallen von $\bar E(x)$ bzw. $\bar E(x,y)$ das Verschwinden eines Faktors von (16), und umgekehrt. Damit ist der \emph{in der Einleitung aufgestellte Hauptsatz bewiesen} und zugleich gezeigt, wie die Reduzibilitätsform sich in endlich vielen Schritten wirklich aufstellen läßt.

7. Aus der \emph{Existenz der Reduzibilitätsform} (16) ergibt sich unmittelbar der in der Einleitung erwähnte \emph{Satz von Ostrowski}. Es sei
\[
 \bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
 \qquad(k_1+\ldots+k_n\leqq v)
\]
ein absolut irreduzibles Polynom mit ganzen algebraischen Zahlen $\mathsf{\Gamma}$ als Koeffizienten; $\frK$ bezeichne einen endlichen algebraischen Zahlkörper, der alle $\mathsf{\Gamma}$ enthält, $\mathfrak p$ ein Primideal aus $\frK$.

Dann bleibt die für den genauen Grad von $\bar E(x)$ gebildete Reduzibilitätsform $R(Z,u)$ von $E(x)$ bei der Substitution $Z=\mathsf{\Gamma}$ \emph{von Null verschieden}; es wird
\[
 R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[\text{identisch in }u].
\]
Das Ideal $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ wird also nur durch eine \emph{endliche} Anzahl von Primidealen aus $\frK$ teilbar. Ist somit $\mathfrak p$ von diesen endlich vielen verschieden, so verschwindet $R(\mathsf{\Gamma},u)$ modulo $\mathfrak p$ nicht identisch; und da die Restklassen modulo $\mathfrak p$ wieder einen Körper bilden, so folgt, daß $\bar E(x)$ \emph{modulo $\mathfrak p$ irreduzibel}, genauer absolut irreduzibel ist. Dasselbe gilt von $\bar E(x,y)$, so daß auch keine Graderniedrigung modulo $\mathfrak p$ eintritt.

Sind die Koeffizienten von $\bar E(x)$ algebraisch gebrochene Zahlen, so ist $\mathfrak p$ auch von den endlich vielen, im gemeinsamen Nenner $\varDelta$ aufgehenden Primidealen verschieden anzunehmen; modulo aller übrigen Primideale kann $\bar E(x)$ durch $\varDelta\cdot\bar E(x)$ ersetzt werden, so daß die obigen Voraussetzungen erfüllt sind. Damit ist der Satz bewiesen.

\medskip
\srcspaced{Erlangen}, August 1921.

\begin{center}
(Eingegangen am 28. 8. 1921.)
\end{center}

\PaperStart{21}{1922}{Formale Variationsrechnung und Differentialinvarianten}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922), S. 68--71 (in: R. Weitzenböck, Differentialinvarianten)
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. Formale Variationsrechnung und Differentialinvarianten.\footnote{Diese Nr. rührt von E. Noether her.}}

Die Erzeugung aller Differentialinvarianten und die Ableitung der Hauptsätze läßt sich am einheitlichsten mit den formalen Methoden der Variationsrechnung durchführen. Dieses Prinzip geht auf Riemann\textsuperscript{78)} zurück und hat seine hauptsächlichste formentheoretische Durchbildung durch Lipschitz\textsuperscript{73)} erfahren.

Geht man aus von dem zu einer homogenen Form $f(dx)$ -- wo
\[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\]
sei -- gehörigen Variationsproblem:
\srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right)}
so wird man durch partielle Integration zu dem invarianten Gleichungssystem geführt:
\[
 2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\]
wo die Lagrangeschen Ausdrücke $\psi_i$ zu den $dx$ kontragredient sind. Dies zeigt sich formal am einfachsten, wenn man die $\psi_i$ durch die der partiellen Integration entsprechende integralfreie formale Identität definiert (Lagrangesche Zentralgleichung\footnote{Die Bezeichnung rührt für spezielles $f$ von Heun her; vgl. dessen Artikel IV, 1 II, p. 447.})
\[
 \delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
 \qquad
 \left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right)
\]
wo sowohl $f$ wie $df_\delta$ Invarianten sind, und folglich auch die rechte Seite. Speziell für eine quadratische Form kommt:
\[
 \delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
 =-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\]
Ersetzt man hier $d$ durch das kogrediente $(d+\lambda\delta)$ und vergleicht die Potenzen in $\lambda$, so kommt das entsprechende System von Identitäten:
\srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.}
woraus $\psi_\mu(d,\delta)$, also speziell auch $\psi_\mu(d,d)$ und $\psi_\mu(\delta,\delta)$ sich als kontragrediente Vektoren ergeben. Aus (141) berechnet sich $\psi_\mu(d,\delta)$ zu
\[
 \psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
 \sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\]
und daraus ergibt sich der kogrediente Vektor:
\srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.}
$p^\sigma(d,d)=0$ \NFolio{21}{69}gesetzt stellt ersichtlich die Gleichungen der geodätischen Linien dar.

Die Kenntnis des kogredienten Vektors $p^\sigma(d,\delta)$ führt direkt zur kovarianten Ableitung (vgl. Nr. 19). Ist etwa $h(d,\delta)$ eine Form der beiden Reihen $dx$ und $\delta x$, so wird der Ausdruck
\srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)}
als Differenz von Invarianten selbst eine Invariante, die so gebildet ist, daß die zweiten Differentiale sich wegheben. $h^{(1)}(dx,\delta x)$ stellt also eine Form mit nur ersten Differentialen dar, die kovariante Ableitung von $h$. Entsprechendes gilt, wenn $h$ mehr Reihen $d^{(1)}x,\ldots,d^{(\lambda)}x$ enthält.\footnote{Lipschitz, J. f. Math. 72 (1870), p. 17.}

Auf demselben Prinzip beruht die Bildung der Krümmungsform bei Riemann und Lipschitz. Man geht von $\delta^2 f$ über zu der \glqq{}Normalform der zweiten Variation\grqq{}
\srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,}
die als Aggregat von Invarianten selbst wieder eine Invariante darstellt, und bei der jetzt, in Verallgemeinerung der Lagrangeschen Zentralgleichung, die dritten Differentiale eliminiert sind. Die Elimination der zweiten Differentiale geschieht in Analogie mit der kovarianten Ableitung durch Bildung der Differenz
\srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},}
was sich auch schreiben läßt als\footnote{Lipschitz, J. f. Math. 82 (1876), § 1.}
\srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}}
Das Bildungsgesetz von $K$ läßt sich auch so aussprechen, daß in $\Omega$ durch Nullsetzen von $p(d,\delta)$ und $p(\delta,\delta)$ -- bzw. der rechten Seiten von (141) -- die zweiten Differentiale eliminiert werden. Das ist die Definition der Krümmungsform durch Riemann (vgl. Nr. 21), wobei aber ausdrücklich zu bemerken ist -- was (146) besonders deutlich zeigt --, daß erst nach erfolgter Differentiation dies Nullsetzen \NFolio{21}{70}geschehen darf; die formale Bildungsweise von Lipschitz umgeht diese Schwierigkeit. Entsprechend ließe sich auch die kovariante Ableitung $h^{(1)}$ (143) dadurch definieren, daß in $\delta h$ die zweiten Differentiale durch Nullsetzen von $p(d,\delta)\ldots$ eliminiert sind.

Aus der Krümmungsform ergibt sich durch sukzessive Bildung der kovarianten Ableitungen eine Formenreihe $[\Phi_4,\Phi_5,\ldots\text{ bei Christoffel}]$, deren projektive Invarianten nach Zufügung von $f$ nach Christoffel und Ricci die Gesamtheit der Differentialinvarianten der quadratischen Form erschöpfen, und deren Äquivalenz gegenüber linearen Transformationen ohne weitere Integrabilitätsbedingung die Äquivalenz zweier quadratischer Differentialformen aussagt (vgl. Nr. 22). Der innere Grund dieses Reduktionssatzes beruht auf der Existenz der aus dem Variationsproblem (140) entspringenden Riemannschen Normalkoordinaten (vgl. Nr. 20), welche die durch einen Punkt laufenden geodätischen Linien in Gerade transformieren, und sich folglich bei beliebiger Transformation der $x$ linear transformieren. Die Bildung aller Invarianten und die Äquivalenzfrage sind daher zurückgeführt auf die entsprechende Frage für die einzelnen homogenen Bestandteile in der Entwicklung von $f$ nach Normalkoordinaten, und man zeigt, daß diese Bestandteile sich aus $f,\Phi_4,\Phi_5,\ldots$ linear zusammensetzen. Für quadratische Formen ist das im einzelnen bei Vermeil\textsuperscript{92)} durchgeführt, in Anlehnung an eine Note von E. Noether\textsuperscript{93)}. Nach dieser Note bleiben Sätze und Methoden bei Zugrundelegung eines beliebigen Differentialausdruckes erhalten (vgl. Nr. 22 u. 23); es zeigt sich somit die Tragweite der Methoden der formalen Variationsrechnung gegenüber denjenigen der reinen Eliminationstheorie.\footnote{Vgl. zu diesen Ausführungen und für weitere geometrische Deutungen die unter \glqq{}Literatur\grqq{} angegebenen Seminarvorträge von F. Klein.}

Das Nullsetzen von $p(d,\delta)$ hat Levi-Civit\`a\textsuperscript{134)} geometrisch gedeutet als \glqq{}Parallelverschiebung eines Vektors\grqq{} (vgl. auch Hessenberg\textsuperscript{133)}). Dieser von Weyl axiomatisch gefaßte Begriff ist im wesentlichen auf quadratische Formen beschränkt, läßt aber eine Verallgemeinerung anderer Art zu. Er bleibt bei Erweiterung der Gruppe (Multiplikation der $g_{ik}$ mit willkürlicher Funktion) erhalten, sobald außer der quadratischen noch eine Linearform zugrunde gelegt wird. $p(d,\delta)$ ist dann eindeutig bestimmt, und es lassen sich Invariantenbildungen entsprechend den obigen durchführen und geodätische Koordinaten definieren; $p(d,d)=0$ entspringt aber jetzt nicht mehr aus einem Variationsproblem\footnote{H. Weyl, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), p. 384 bis 411 und Raum, Zeit, Materie (3. u. 4. Aufl.).}. Fragen nach Reduktionssatz und Äquivalenz \NFolio{21}{71}sind hier noch nicht allgemein angegriffen; nur für Invarianten niedrigster Ordnung hat R. Weitzenböck einen Reduktionssatz gegeben.\footnote{Wien. Ber. 129 (1920), p. 683 u. 697.}

Schließlich sei hingewiesen auf die allgemeinen \glqq{}invarianten Variationsprobleme\grqq{}, d.~h. auf solche, bei denen das (einfache oder mehrfache) Integral $J$ invariant ist gegenüber irgendeiner Gruppe im Lieschen Sinne. Mit speziellen, physikalisch interessanten Fällen beschäftigen sich Arbeiten von Hamel\footnote{Math. Ann. 59 (1904), p. 416--434; Ztschr. Math. Phys. 50 (1904), p. 1--54.}, Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), p. 511, bes. § 9.}, Lorentz\footnote{Verslag der Amsterd. Akad., April, Sept. 1916, Okt. 1916, Mai 1917.}, Fokker\footnote{Ebenda, Jan. 1917.}, Weyl\footnote{Ann. d. Phys. (4) 54 (1917), p. 117, § 2.} und Klein\footnote{Gött. Nachr. 1917, p. 469--482; ebenda 1918, p. 171--189.}. Die prinzipielle Fassung bei E. Noether\footnote{Gött. Nachr. 1918, p. 235--257.} zeigt, daß der Invarianz von $J$ gegenüber einer $G_\varrho$ (endliche Gruppe mit $\varrho$ wesentlichen Parametern) $\varrho$ linear-unabhängige Divergenzen entsprechen; der Invarianz gegenüber einer unendlichen Gruppe, die $\varrho$ willkürliche Funktionen bis zur $\sigma^{\text{ten}}$ Ableitung enthält, entsprechen $\varrho$ Abhängigkeiten zwischen den Lagrangeschen Ausdrücken und ihren Ableitungen bis zur $\sigma^{\text{ten}}$ Ordnung. In beiden Fällen gilt die Umkehrung. Da die Lagrangeschen Ausdrücke (relative) Invarianten der Gruppe werden, hat man zugleich einen Invarianten erzeugenden Prozeß.

\begin{center}
(Abgeschlossen im März 1921.)
\end{center}
\endgroup

\PaperStart{22}{1923}{Bearbeitung von K. Hentzelt : Zur Theorie der Polynomideale und Resultanten}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923), S. 53--79\\[0.9em]
{\Large\bfseries Zur Theorie der Polynomideale und Resultanten.}\\[1.0em]
Von\\[0.45em]
Kurt Hentzelt \(\dagger\).\\[0.8em]
Bearbeitet von Emmy Noether in Göttingen\srcfnmark{1)}.\\[0.6em]
\rule{4em}{0.4pt}
\end{center}\srcfntext{1)}{Kurt Hentzelt ist seit Oktober 1914 vor Dixmuiden vermißt und muß zu den Toten gezählt werden. Die hier gegebene Abhandlung ist eine vollständig freie Bearbeitung des wesentlichsten Teiles seiner Dissertation \glqq{}Zur Theorie der Formenmoduln und Resultanten\grqq{}, mit der er im Sommer 1914 bei E. Fischer in Erlangen promovierte. Diese ganz auf Grund eigener Ideen verfaßte Dissertation ist lückenlos aufgebaut; aber Hilfssatz reiht sich an Hilfssatz, alle Begriffe sind durch Formeln mit vier und fünf Indizes umschrieben, der Text fehlt fast vollständig, so daß dem Verständnis die größten Schwierigkeiten bereitet werden. Zu der geplanten Umarbeitung ist er selbst nicht mehr gekommen.\par Ich gebe die Arbeit in rein begrifflicher Fassung wieder, wodurch eine große Vereinfachung der durchweg in den Grundgedanken auf Hentzelt zurückgehenden Beweise erzielt wird, und, wie ich hoffe, die Schönheit der Arbeit offenbar wird. -- Die Teile der Dissertation, die sich -- bei gegebener Basis -- auf die Frage der Bildung der auftretenden Funktionen durch endlich viele Schritte beziehen, sollen einer gesonderten Veröffentlichung vorbehalten bleiben. (E. N.)}

Es handelt sich im folgenden um das \emph{allgemeine Problem der Eliminationstheorie, die gemeinsamen Nullstellen aller Polynome eines Ideals aus Polynomen zu bestimmen}; oder was damit identisch ist, die Nullstellen irgendeiner endlichen Anzahl von Polynomen, die eine Basis des Ideals bilden; dabei wird sich zugleich eine begriffliche Deutung der auftretenden Multiplizitäten ergeben. Die Koeffizienten der Polynome können irgendeinem Körper zugewiesen werden, die Nullstellen gehören dann dem daraus abgeleiteten algebraisch abgeschlossenen Körper an. Außerdem kann das Ideal ohne Beschränkung der Allgemeinheit als transformiertes (§~3) angenommen werden. Dann ist das wesentliche Resultat das folgende:

\emph{Jedem Ideal $\mideal$ aus Polynomen läßt sich eine Resultantenform zuordnen:}
\[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal}
\]

\emph{derart, daß $R_{\mideal}$ für alle Nullstellen von $\mideal$ und nur für diese verschwindet. Ist $\nideal$ ein Teiler von $\mideal$, und stimmen die Resultantenformen $R_{\nideal}$ und $R_{\mideal}$ überein, so stimmen auch die Ideale $\nideal$ und $\mideal$ überein.}

Der zweite Teil des Hauptsatzes zeigt, daß \NFolio{22}{54}die Resultantenform die Nullstellen in charakteristischer Multiplizität liefert. Dieser zweite Teil ist ein Analogon dazu, daß zwei Ideale eines algebraischen Zahlkörpers, von denen eines ein Teiler des andern ist, dann und nur dann übereinstimmen, wenn ihre \emph{Normen} übereinstimmen; auch der innere Grund beider Sätze ist der gleiche.

Es läßt sich nämlich $\mideal$ als Linearformenmodul $\mathfrak M_{i-1}$ auffassen, indem man jedes Polynom als Linearform in den Potenzprodukten von $x_1\ldots x_{i-1}$ auffaßt und $x_{i+1}\ldots x_n$ dem Koeffizientenbereich adjungiert. Der Resultantenfaktor $R^{(i)}$ wird dann gleich der \emph{Norm} des zugehörigen Grundmoduls (§~1) $\Gmod_{i-1}$ nach $\mathfrak M_{i-1}$, wodurch sich auch sofort eine \emph{Deutung der Multiplizität -- Produkt von Grad und Exponent eines Faktors von $R^{(i)}$ -- durch die Anzahl linear unabhängiger Restklassen} ergibt\srcfn{2)}{Diese letzteren Resultate zeigen ihre eigentliche Bedeutung, wenn man die Zerlegung der Ideale in primäre heranzieht; die einem primären Ideal entsprechende Multiplizität ist dann definiert als Anzahl der linear unabhängigen Restklassen des Komplements nach diesem Ideal; darauf soll an anderer Stelle eingegangen werden. (E. N.)}, eine Tatsache, die bis jetzt nur in dem speziellen Fall bekannt war, wo die Resultante sich für unbestimmte Koeffizienten definieren läßt\srcfn{3)}{Vgl. Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916); Nr. 67; auch Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), S. 20--116; S. 98. Daß in diesem Fall Resultante und Resultantenform übereinstimmt, ist in den unter 1) erwähnten, noch nicht veröffentlichten Sätzen von Hentzelt gezeigt. (E. N.)}.

Zur Ableitung dieser Resultate werden in §~1 und 2 Sätze über Moduln aus Linearformen gegeben, deren Koeffizienten ganze rationale Zahlen oder Polynome einer Unbestimmten sind. Den Zusammenhang mit den in §~3 eingeführten Idealen aus Polynomen vermittelt der Isomorphiesatz des §~4. §~5 gibt den oben erwähnten zweiten Teil des Hauptsatzes, §~7 den Satz über die Nullstellen, dem in §~6 eine allgemeine Eliminationstheorie vorausgeht. Hier wird zugleich, bei Einführung neuer Unbestimmten, die Zerlegung der Resolvente in Linearformen dieser Unbestimmten bewiesen; und damit bei der hier gegebenen Elimination ein einwandfreier Beweis für eine Kroneckersche Behauptung erbracht\srcfn{4)}{Der versuchte Beweis bei König, Algebraische Größen (Leipzig 1903, Teubner), V, §~4 -- für die Kroneckersche Eliminationstheorie -- ist bekanntlich nicht gelungen. Daß auch bei den von König in die Kroneckersche Eliminationstheorie eingeführten Multiplizitäten der zweite Teil des Hentzeltschen Hauptsatzes nicht gilt, zeigt Macaulay a. a. O. S. 23, wo weiter gezeigt wird, daß die Kroneckersche Eliminationstheorie nicht der Zerlegung in primäre Ideale entspricht. (E. N.)}.

\section*{§ 1. Moduln aus Linearformen.}

Unter ganzen Größen $a,b,c,\ldots$ \NFolio{22}{55}werden in den beiden ersten Paragraphen ganze rationale Zahlen oder Polynome einer Unbestimmten mit Koeffizienten aus einem beliebigen, abstrakt definierten Körper $\mathsf{P}$ verstanden; unter Linearformen $a(\xi),b(\xi),\ldots$ solche in endlich viel Unbestimmten $\xi_1\ldots\xi_k$ mit ganzen Größen als Koeffizienten.

Ein \emph{Modul $\Amod$ aus Linearformen} ist definiert durch die Bedingungen: $\Amod$ enthält neben $a(\xi)$ und $b(\xi)$ auch die Differenz $a(\xi)-b(\xi)$; neben $a(\xi)$ auch $c\cdot a(\xi)$, unter $c$ eine beliebige ganze Größe verstanden.

Unter dem \emph{Rang von $\Amod$} verstehen wir, wie üblich, die Maximalzahl von linear unabhängigen Linearformen aus $\Amod$; unter dem \emph{$\lambda$-ten Determinantenteiler $d_\lambda$ von} $\Amod$ den größten gemeinsamen Teiler aller Determinanten $\lambda$-ten Grades aus $\Amod$ (d. h. aller Determinanten $\lambda$-ten Grades, die sich aus der Koeffizientenmatrix von je $\lambda$ Linearformen aus $\Amod$ bilden lassen). Ist $\varrho$ der Rang von $\Amod$, also $d_1,\ldots,d_\varrho$ die von Null verschiedenen Determinantenteiler, so sind die \emph{Elementarteiler von} $\Amod$ definiert durch $e_1=d_1$; $e_2=d_2/d_1$; \ldots; $e_\varrho=d_\varrho/d_{\varrho-1}$; $e_{\varrho+i}=0$. $\Amod$ ist bekanntlich ein endlicher Modul, der eine Modulbasis aus genau $\varrho$ Linearformen $a_1(\xi),\ldots,a_\varrho(\xi)$ besitzt, durch die sich jede Linearform aus $\Amod$ linear, mit ganzen Größen als Koeffizienten, darstellen läßt: $\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$. Bedeutet $A$ die Koeffizientenmatrix dieser Linearformen, so stimmen daher die Determinanten- und Elementarteiler von $\Amod$ mit denen von $A$ überein, woraus zunächst folgt, daß \emph{jeder Elementarteiler $e_\lambda$ im folgenden $e_{\lambda+1}$ aufgeht}. Die nach der Elementarteilertheorie bestehende Matrizengleichung
\[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
 \end{pmatrix}
\]
zeigt weiter -- wenn durch unimodulare Transformation $\xi=Q(\eta)$ neue Unbestimmten $\eta_1\ldots\eta_k$ eingeführt werden -- das Bestehen der Modulgleichung:
\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

Der für das folgende wesentlichste Begriff ist der des Grundmoduls\srcfn{5)}{Vgl. Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II. Math. Ann. 72 (1912), S. 297--345, Nr. 36. Hentzelt scheint aber jedenfalls unabhängig von Steinitz, mit dem sich auch sonst Berührpunkte finden, für seinen einfacheren Fall zu dem Begriff, in der Fassung von Formel (4), gekommen zu sein. (E. N.)}, nach

\medskip
\noindent\textbf{Definition I.} \emph{Ein Modul $\Gmod$ heißt Grundmodul, wenn er keinen echten Teiler gleichen Ranges besitzt}\srcfn{6)}{Teiler im Modulsinn verstanden: $\Amod$ ist teilbar durch $\Bmod$, $\Amod\zero{\Bmod}$, wenn jedes Element aus $\Amod$ in $\Bmod$ enthalten ist; $\Bmod$ heißt echter Teiler, wenn es von $\Amod$ verschiedene Elemente enthält.}.

$\Gmod$ \NFolio{22}{56}ist also dann und nur dann Grundmodul, wenn aus
\begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{stets folgt:}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation}

Der Zusammenhang zwischen beliebigem Modul und Grundmodul wird gegeben durch

\medskip
\noindent\textbf{Satz I.} \emph{Jeder Modul $\Amod$ ist durch einen und nur einen Grundmodul $\Gmod$ gleichen Ranges teilbar; $\Gmod$ ist definiert als kleinster Teiler gleichen Ranges von $\Amod$ und dargestellt durch}
\begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation}
\emph{$\Gmod$ soll als Grundmodul von $\Amod$ bezeichnet werden.}

Die Bedingung, daß $\Gmod$ der kleinste Teiler gleichen Ranges sein soll, drückt sich nämlich so aus: $\Gmod$ enthält alle und nur die Linearformen $g(\xi)$, die einer Relation genügen
\begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation}
Daraus ergibt sich zunächst, daß $\Gmod$ Modul ist, da neben
\[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\]
auch
\[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\]
erfüllt ist; und natürlich auch $b_1\cdot c g_1(\xi)\zero{\Amod}$. $\Gmod$ ist aber auch Grundmodul; denn aus
\[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\]
folgt nach (4):
\[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\]
also wieder nach (4) auch $g(\xi)\zero{\Gmod}$.

Es gibt ferner keinen von dem kleinsten Teiler gleichen Ranges $\Gmod$ verschiedenen Grundmodul $\Gmod_1$, der den Bedingungen genügt. Denn $\Gmod_1$ müßte durch $\Gmod$ teilbar sein, besitzt aber als Grundmodul keinen echten Teiler gleichen Ranges, und ist somit mit $\Gmod$ identisch. Schließlich ist der durch die rechte Seite von (3) dargestellte Modul Grundmodul, da jeder echte Teiler eine weitere Unbestimmte $\eta$ enthalten muß, also höheren Rang besitzt; und somit ergibt (3) den eindeutig definierten Grundmodul von $\Amod$, womit \emph{Satz} I \emph{in allen Teilen bewiesen} ist.

Ein weiterer für \NFolio{22}{57}das folgende wesentlicher Begriff ist der Dedekindsche Begriff des Quotienten zweier Moduln\srcfn{7)}{Bei Dedekind handelt es sich um Zahlenmoduln, für die auch eine \emph{Multiplikation} definiert ist, so daß der Dedekindsche Quotient nicht mit dem hier definierten Quotienten übereinstimmt. (E. N.)} nach

\medskip
\noindent\textbf{Definition II.} \emph{Der Quotient $\cc=\Amod/\Bmod$ zweier Moduln aus Linearformen ist definiert als Gesamtheit der ganzen Größen $c$, die der Bedingung}
\[
 c\cdot\Bmod\zero{\Amod}
\]
\emph{genügen. $\cc$ stellt ein Ideal aus ganzen Größen, also ein Hauptideal dar. Entsprechend ist der Quotient $\mathfrak C=\Amod/\bb$ eines Moduls $\Amod$ aus Linearformen durch ein Ideal $\bb$ aus ganzen Größen definiert als Gesamtheit der Linearformen $c(\xi)$, die der Bedingung}
\[
 c(\xi)\cdot\bb\zero{\Amod}
\]
\emph{genügen. $\mathfrak C$ stellt wieder einen Modul aus Linearformen dar, und zwar, sobald $\bb$ vom Nullideal verschieden ist, einen Modul gleichen Ranges wie $\Amod$.}

Dazu ist nur zu bemerken, daß es nach der Definition klar ist, daß dem Quotienten jeweils die Moduleigenschaft zukommt; Systeme aus ganzen Größen mit Moduleigenschaft sind aber Ideale.

Der Quotientenbegriff führt zu einem Zusammenhang zwischen Grundmodul und höchstem Elementarteiler, nach

\medskip
\noindent\textbf{Satz II.} \emph{Zwischen Grundmodul und höchstem Elementarteiler von $\Amod$ besteht die reziproke Beziehung}
\begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation}
\emph{wo $(e_\varrho)$ das aus $e_\varrho$ abgeleitete Hauptideal bedeutet.}

Denn da jeder Elementarteiler in $e_\varrho$ aufgeht, so kommt nach (1) und (3):
\begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{und folglich}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation}
es wird also $(e_\varrho)$ durch den Quotienten $\Amod/\Gmod$ teilbar. Es gilt aber auch das Umgekehrte; denn aus
\[
 b\Gmod\zero{\Amod}
 \quad\text{folgt}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{und somit}\quad b\equiv 0(e_\varrho),
\]
womit die erste Formel (5) bewiesen ist\srcfn{8)}{Setzt man $\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$, wo also jeweils $\Amod_\lambda$ den höchsten Elementarteiler $e_{\varrho-\lambda}$ besitzt, so kommt nach denselben Schlüssen:
\[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\]
Sei allgemeiner: $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$ gesetzt, sei $(b_{\lambda\lambda},e_\lambda)=1$ und bedeute
\[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}),
\]
so besitzt auch $\Bmod_\lambda$ den höchsten Elementarteiler $e_{\varrho-\lambda}$, und es kommt somit:
\[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
 \]}. (6) zeigt weiter, daß $\Gmod$ durch \NFolio{22}{58}den Quotienten $\Amod/(e_\varrho)$ teilbar ist; dieser Quotient ist ein Teiler gleichen Ranges von $\Amod$, also nach der Definition des Grundmoduls von $\Amod$ auch umgekehrt durch $\Gmod$ teilbar, womit auch die zweite Formel (5) bewiesen ist.

Bedeutet $d$ irgendeine nicht identisch verschwindende Determinante $\varrho$-ten Grades aus $\Amod$, so wird $d$ durch den $\varrho$-ten Determinantenteiler $d_\varrho$ und folglich durch $e_\varrho$ teilbar; es kommt also $d\Gmod\zero{\Amod}$ und nach dem obigen Schluß folgt daraus $\Gmod=\Amod/(d)$. Es ist aber für das Spätere wesentlich, daß diese letztere Quotientendarstellung für $\Gmod$ sich auch ohne Zurückgehen auf die Elementarteiler beweisen läßt, und daher allgemeinere Gültigkeit besitzt, nach

\medskip
\noindent\textbf{Satz III.} \emph{Versteht man unter ganzen Größen Polynome in mehreren Unbestimmten}\srcfn{9)}{Tatsächlich wird nur benutzt, daß die ganzen Größen sich durch Addition, Subtraktion und Multiplikation reproduzieren, unter Gültigkeit der gewöhnlichen Rechnungsregeln, daß sie also einen Ring bilden; und weiter, daß in diesem Ring ein Produkt nur verschwindet, wenn ein Faktor verschwindet, daß der Ring sich also durch Quotientenbildung (Adjunktion von Elementenpaaren) zu einem Körper erweitern läßt. Dagegen wird keine Basisdarstellung des Moduls benutzt, (7) gilt also z. B. auch für den Bereich aller ganzen algebraischen Zahlen als Koeffizienten. (E. N.)}, \emph{so gilt noch die Quotientendarstellung}
\begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation}
\emph{unter $d$ irgendeine nicht identisch verschwindende Determinante $\varrho$-ten Grades aus $\Amod$ verstanden.}

Vorerst ist klar, daß die Begriffe des Ranges, des Grundmoduls und des Modulquotienten -- der nur jetzt kein Hauptideal wird -- bei dieser Erweiterung erhalten bleiben, ferner Satz I mit Ausnahme der Basisdarstellung.

Es seien jetzt
\[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\]
$\varrho$ linear unabhängige Linearformen aus $\Amod$, die im allgemeinen keine Modulbasis bilden werden; die Unbestimmten $\xi$ seien so bezeichnet, daß
\[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\]
Hieraus folgt, daß $\varrho$ Linearformen von spezieller Gestalt zu $\Amod$ gehören:
\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation}
$\Amod$ kann aber keine nur von $\xi_{\varrho+1}\ldots\xi_k$ abhängige Linearform $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$ enthalten, da sonst mindestens eine $(\varrho+1)$-reihige Determinante $d\cdot c_\sigma$ von Null verschieden wäre.

Nun ist der Quotient $\Amod/(d)$ als Teiler gleichen Ranges von $\Amod$ durch $\Gmod$ teilbar; es gilt aber auch das Umgekehrte. Denn für jedes $g(\xi)\zero{\Gmod}$ gilt nach Definition:
\[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{und folglich}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\]
Nach (8) wird aber
\[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\]
folglich kommt
\[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod},
\]
\NFolio{22}{59}also nach dem eben Bemerkten $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$ und damit, wegen $c\ne0$, auch $g_{\varrho+1}=0,\ldots,g_k=0$, also $d\cdot g(\xi)\zero{\Amod}$, womit (7) bewiesen ist.

Es sei bemerkt, daß $d\cdot g(\xi)\zero{\Amod}$ auch direkt daraus folgt, daß die beiden Moduln $(a_1(\xi),\ldots,a_\varrho(\xi))$ und $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ gleichen Rang $\varrho$ besitzen, so daß also -- $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$ gesetzt -- die $(\varrho+1)$-reihige Determinante
\[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\]
verschwindet. Der oben gegebene Beweis kehrt aber in §~4, im Anschluß an Formel (30), wieder.

\section*{§ 2. Zerlegungssätze für Normen und Moduln.}

Es handelt sich jetzt wieder um Linearformen-Moduln in bezug auf ganze rationale Zahlen oder Polynome einer Unbestimmten mit Koeffizienten aus $\mathsf{P}$.

\medskip
\noindent\textbf{Definition III.} \emph{Faßt man, wie üblich, alle diejenigen Linearformen in $\xi$, die \textup{modulo} $\Amod$ einander kongruent sind, in eine Restklasse zusammen, so bezeichne das Symbol $\Gmod\mid\Amod$ das System der Restklassen von $\Gmod$ nach $\Amod$, d. h. das System all derjenigen Restklassen nach $\Amod$, die aus Elementen von $\Gmod$ bestehen. Die Norm von $\Gmod$ nach $\Amod$ -- in Zeichen $\Norm(\Gmod\mid\Amod)$ -- ist definiert als Determinante der Übergangssubstitution von $\Gmod$ nach $\Amod$, d. h. als Determinante der Substitution, die irgendeine linear unabhängige Modulbasis von $\Amod$ durch eine ebensolche des Grundmoduls $\Gmod$ von $\Amod$ ausdrückt.}

Aus (1) und (3) bzw. der Bemerkung zu Satz II ergibt sich:
\begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

Aus (1), (3) und (9) folgt in bekannter Weise, daß $\Norm(\Gmod\mid\Amod)$ im \NFolio{22}{60}Fall ganzer rationaler Zahlen die Anzahl der Restklassen von $\Gmod$ nach $\Amod$ darstellt, während im Fall von Polynomen einer Unbestimmten -- wo die Anzahl der Restklassen im allgemeinen unendlich wird -- der Grad von $\Norm(\Gmod\mid\Amod)$ gleich der \emph{Anzahl der in bezug auf $\mathsf{P}$ linear unabhängigen Restklassen} wird. Ist $\Bmod$ ein Teiler gleichen Ranges von $\Amod$, so enthält $\Bmod$ neben einem Repräsentanten irgendeiner solchen Restklasse zugleich alle Elemente der Restklasse, entsteht also durch Zufügung von endlich vielen Restklassen bzw. ihrer linearen Verbindungen zu $\Amod$. Daraus folgt sofort:

\medskip
\noindent\textbf{Satz IV.} \emph{Ist $\Bmod$ ein Teiler gleichen Ranges von $\Amod$, so daß also die Grundmoduln übereinstimmen, und wird außerdem $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$, so wird auch $\Bmod=\Amod$.}

Über den Zusammenhang der Zerlegung von Normen und Moduln gilt

\medskip
\noindent\textbf{Satz V.} \emph{Es sei}
\begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation}
\emph{dann existiert ein und nur ein Modul $\Rmod$, ebenso ein und nur ein Modul $\Smod$, die beide Teiler gleichen Ranges von $\Amod$ sind, derart, daß}
\[
 r=\Norm(\Gmod\mid\Rmod),\qquad s=\Norm(\Gmod\mid\Smod)
\]
\emph{wird. $\Rmod$ und $\Smod$ sind definiert als}
\[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\]
\emph{und es wird $\Amod$ gleich dem kleinsten gemeinsamen Vielfachen von $\Rmod$ und $\Smod$.}\srcfn{10)}{Kleinstes gemeinsames Vielfaches $[\Rmod,\Smod]$ im Modulsinn verstanden: Gesamtheit der Linearformen, die sowohl durch $\Rmod$ wie durch $\Smod$ teilbar sind. Entsprechend ist der größte gemeinsame Teiler $(\Rmod,\Smod)$ im Modulsinn zu verstehen als Gesamtheit der Linearformen, die sich darstellen lassen als Summe eines Elementes aus $\Rmod$ und eines Elementes aus $\Smod$.}
\emph{Setzt man $r_\varrho=(r,e_\varrho)$; $s_\varrho=(s,e_\varrho)$, so gelten die Reziprozitäten}
\begin{equation}
 (s_\varrho)=\Amod/(\Rmod);\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

Setzt man nämlich allgemein $r_i=(r,e_i)$, $s_i=(s,e_i)$, so kommt nach (9) und (10):
\[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\]
und jedes $r_i$ bzw. $s_i$ geht im folgenden $r_{i+1}$ bzw. $s_{i+1}$ auf. Setzt man also
\[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\]
so werden $\Rmod$ und $\Smod$ Teiler gleichen Ranges von $\Amod$; $\Amod$ wird wegen der Teilerfremdheit von $r_i$ und $s_i$ gleich dem kleinsten gemeinsamen Vielfachen von $\Rmod$ und $\Smod$, und es kommt ferner
\[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\]
\NFolio{22}{61}Weiter gilt
\[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\]
aus $c\Rmod\zero{\Amod}$ folgt $cr_\varrho\eta_\varrho\zero{\Amod}$, also $c\zero{(s_\varrho)}$, womit $(s_\varrho)=\Amod/\Rmod$ und entsprechend $(r_\varrho)=\Amod/\Smod$ bewiesen ist. Aus
\[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\]
folgt wegen der Teilerfremdheit aller $r_i$ zu $s_\varrho$ ferner $b_i\zero{(r_i)}$, also $\Rmod=\Amod/(s_\varrho)$ und entsprechend $\Smod=\Amod/(r_\varrho)$, womit die Reziprozitäten (11) bewiesen sind, die für den Spezialfall $r=1$ in (5) übergehen.

Es ist noch die \emph{eindeutige Bestimmtheit} von $\Rmod$ und $\Smod$ zu zeigen. Seien $\overline{\Rmod}$ und $\overline{\Smod}$ den Bedingungen von Satz V genügende Moduln, $\bar r_i$ und $\bar s_i$ ihre Elementarteiler. Da $\bar r_i$ und $\bar s_i$ Teiler von $e_i$ sind, kommt wegen
\[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\]
auch
\[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i,
\]
$\overline{\Rmod}$ und $\overline{\Smod}$ stimmen also mit $\Rmod$ und $\Smod$ in Elementarteiler und Grundmodul überein. Führt man daher vermöge einer unimodularen Substitution $\eta=Q(\zeta)$ neue Unbestimmte $\zeta$ ein, so wird
\[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\]
\[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\]
Aus $\Amod\zero{\overline{\Rmod}}$ kommt somit
\[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\]
also $r_is_iq_{ij}\zero{(r_j)}$. Wegen $(r,s)=1$ ergibt das $r_iq_{ij}\zero{(r_j)}$ oder $\Rmod\zero{\overline{\Rmod}}$. Da aber $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$ ist, so kommt $\Rmod=\overline{\Rmod}$ nach Satz IV, und entsprechend $\Smod=\overline{\Smod}$, womit Satz V in \emph{allen Teilen bewiesen} ist.

\section*{§ 3. Ideale aus Polynomen.}

Es sei $\overline{\mideal}$ ein \emph{Ideal aus Polynomen} der $n$ Unbestimmten $y_1\ldots y_n$, mit Koeffizienten aus einem beliebigen, abstrakt definierten Körper $\mathsf{P}$; d. h. $\overline{\mideal}$ enthält neben $\Phi_1(y)$ und $\Phi_2(y)$ auch die Differenz $\Phi_1(y)-\Phi_2(y)$, neben $\Phi(y)$ auch $A(y)\cdot\Phi(y)$, unter $A(y)$ ein beliebiges Polynom mit Koeffizienten aus $\mathsf{P}$ verstanden\srcfn{11)}{Die begrifflich sich ergebende Bezeichnung \glqq{}Ideal\grqq{} anstatt des früher allgemein üblichen \glqq{}Modul\grqq{} oder \glqq{}Formenmodul\grqq{} erweist sich hier schon zur Unterscheidung von den Moduln aus Linearformen als notwendig. (E. N.)}.

Die $y$ seien einer Transformation mit Unbestimmten als Koeffizienten unterworfen,
\begin{equation}
 y=U(x);\quad \text{etwa}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation}
und \NFolio{22}{62}die Unbestimmten $u_{\mu\nu}$ dem Koeffizientenbereich der Polynome adjungiert, der somit in einen Körper $\mathsf{P}(u)$ übergeht. Durch diese Adjunktion gehe $\overline{\mideal}$ über in $\overline{\mideal}_{(u)}$; $\overline{\mideal}_{(u)}$ enthält also neben den Polynomen $\Phi_\lambda(y)$ aus $\overline{\mideal}$ auch alle linearen Verbindungen $\sum \alpha_\lambda(u)\Phi_\lambda(y)$ je endlich vieler $\Phi_\lambda$, unter $\alpha_\lambda(u)$ rationale Funktionen der $u_{\mu\nu}$ mit Koeffizienten aus $\mathsf{P}$ verstanden. Die $\alpha_\lambda(u)$ können, durch Multiplikation mit einem geeigneten Polynom in $u$, ohne Beschränkung der Allgemeinheit als Potenzprodukte in $u$ angenommen werden. Es gilt also:
\begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{und umgekehrt}.
\tag{13}
\end{equation}
Vermöge (12) geht $\overline{\mideal}_{(u)}$ über in ein Ideal $\mideal$ aus Polynomen in $x_1\ldots x_n$; mit Koeffizienten aus $\mathsf{P}(u)$:
\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{vermöge}\quad y=U(x).
\tag{14}
\end{equation}
Die Verbindung der Relationen (14) und (13) sagen das folgende aus:
\begin{equation}
 \text{Aus } F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ folgt } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation}
während aus (14) und (15) sich rückwärts wieder (13) ergibt.

\medskip
\noindent\textbf{Definition IV.} \emph{Ideale $\mideal$ aus Polynomen in $x_1\ldots x_n$ mit Koeffizienten aus $\mathsf{P}(u)$, die den Relationen (15) genügen, also vermöge $y=U(x)$ aus $\overline{\mideal}_{(u)}$ entstehen, seien als transformierte Ideale bezeichnet.}

Die transformierten Ideale sind durch die Existenz regulärer Polynome ausgezeichnet; \emph{ein Polynom vom Grade $r$ heißt regulär in bezug auf $x_i$, wenn es den Term $x_i^r$ mit von Null verschiedenem Koeffizienten enthält}; man sieht, daß die Polynome $F_\lambda(x)$ regulär in bezug auf $x_1$ sind. Es wird sich im folgenden wesentlich darum handeln, diese transformierten Ideale als Moduln aus Linearformen in gewissen Potenzprodukten der $x$ aufzufassen. Dazu ist der Begriff des Grundideals festzulegen, der später in den Grundmodul übergehen wird. Wir schicken eine von jetzt an durchweg festgehaltene Bezeichnung voraus:

\medskip
\noindent\textbf{Bezeichnung.} \emph{Unter $F^{(i)},f^{(i)},a^{(i)},\ldots$ seien durchweg Polynome der $x$ verstanden, die von $x_1
\ldots x_{i-1}$ frei sind.}

\medskip
\noindent\textbf{Definition V.} \emph{Zu jedem Ideal $\mideal$ sind $n$ Grundideale $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ definiert durch die Festsetzung: das Grundideal $(i-1)$-ter Stufe $\gideal_{i-1}$ enthält alle und nur die Polynome $G(x)$, für die es ein -- im allgemeinen mit $G(x)$ sich änderndes -- Polynom $b^{(i)}$ gibt, derart, daß}
\begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation}

Daß die $\gideal$ tatsächlich Ideale sind, entspricht genau dem Nachweis der Moduleigenschaft für $\Gmod$ im Anschluß an Formel (4), wozu (16) das \NFolio{22}{63}Analogon bedeutet. Es wird $\gideal_i$ \emph{durch} $\gideal_{i-1}$ \emph{teilbar}, da jedes Polynom $b^{(i+1)}$ zugleich ein $b^{(i)}$ ist.

Für die Grundideale gilt:

\medskip
\noindent\textbf{Satz VI.} \emph{Die Grundideale von transformierten Idealen sind transformierte Ideale}\srcfn{12)}{Satz VI wird erst in §~7 benützt.}.

Der Beweis beruht auf einem bekannten \emph{Dedekind-Mertensschen Satze}\srcfn{13)}{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), S. 1560--1566. -- Die Kroneckersche Erweiterung des Gaußschen Satzes auf Polynome mit unbestimmten Koeffizienten ist eine unmittelbare Folgerung dieses Satzes.}: \emph{Seien $a$ und $b$ Unbestimmte, sei gesetzt}
\[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\]
\[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu;
\]
\emph{bedeuten ferner $\Amod,\Bmod,\mathfrak C$ die jeweils aus den $a,b,c$ vermöge ganzer rationaler Zahlen abgeleiteten Moduln, so existiert ein Exponent $q$ derart, daß die Identität gilt}:
\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation}
Dabei besteht $\Amod^q$ aus den Potenzprodukten $q$-ter Dimension der $a$ und deren ganzzahligen linearen Verbindungen.

Zum Beweise von Satz VI sei jetzt gesetzt:
\begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation}
wo also $\alpha_\lambda(u)$ und $\beta_\mu(u)$ Potenzprodukte der $u$ bedeuten. Dann gilt nach (16), (14) und (18):
\begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation}
Hier steht links das Produkt zweier Polynome in $u$, deren Koeffizienten die Polynome $\varphi_\mu(y)$ und $\Gamma_\lambda(y)$ sind; die Koeffizienten des Produktpolynoms in $u$ sind nach der rechten Seite von (19) Polynome aus $\overline{\mideal}$. Ersetzt man also in (17) die $a,b,c$ durch diese Polynome in $y$, so ergibt sich
\[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\cdot \Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}},
\]
was nach (18) gleichbedeutend ist mit:
\begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation}
Die Relationen (16), (18) und (20) zeigen, daß die \emph{Grundideale $\gideal_{i-1}$ tatsächlich transformierte Ideale} sind.

\section*{\S 4. Zusammenhang zwischen Idealen aus Polynomen und Moduln aus Linearformen.}

Um ein Ideal $\mideal$ \NFolio{22}{64}aus Polynomen, das stets als transformiertes vorausgesetzt wird, als Modul $\Mmod_{i-1}$ $(i=1\ldots n)$ aus Linearformen aufzufassen, sind die einzelnen Polynome $F(x)$ als Linearformen in den Potenzprodukten $\xi_\lambda$ von $x_1\ldots x_{i-1}$ zu betrachten:
\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\]
unter $a^{(i)}_\lambda$ nach der Bezeichnung von \S 3 Polynome in $x_i\ldots x_n$ verstanden. Aus der Definition des Ideals folgt sofort, daß $\Mmod_{i-1}$ Moduleigenschaft in bezug auf diese ganzen Größen $a^{(i)}, b^{(i)},\ldots$ zukommt; da ferner die unendlich vielen Potenzprodukte $\xi$ der $x_1\ldots x_{i-1}$ nur \emph{linear} auftreten, spielen sie wegen ihrer linearen Unabhängigkeit für $\Mmod_{i-1}$ die Rolle von Unbestimmten. Jeder Modul $\Mmod_{i-1}$ enthält unendlich viele Unbestimmte $\xi$, aber in jeder einzelnen Linearform treten nur endlich viele Unbestimmte auf. Ebenso soll jedes Grundideal $\gideal_{i-1}$ als Linearformenmodul $\Gmod_{i-1}$ aufgefaßt werden, wo die Unbestimmten wieder die Potenzprodukte von $x_1\ldots x_{i-1}$ sind. Für $i=1$ handelt es sich nur um \emph{eine} Unbestimmte $\xi_0$, die der Einheit entspricht.

Man kann sich nun, worauf alles folgende beruht, trotz dieser unendlich vielen Unbestimmten $\xi$ auf Linearformenmoduln in endlich vielen Unbestimmten beschränken nach

\medskip
\noindent\textbf{Satz VII.} \emph{Das Restklassensystem $\Gmod_{i-1}\mid \Mmod_{i-1}$ ist isomorph einem Restklassensystem $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$, wo $\Mmod^*_{i-1}$ einen Modul in endlich vielen Unbestimmten und $\Gmod^*_{i-1}$ seinen Grundmodul bedeutet. Der Modul $\Mmod_{i-1}$ besitzt -- bei Adjunktion von $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ -- nur endlich viele von $1$ verschiedene Elementarteiler, die von $1$ verschiedenen Elementarteiler von $\Mmod^*_{i-1}$.}

Dabei sind die Elementarteiler von $\Mmod_{i-1}$ wie in Anmerkung~\textsuperscript{8)} zu definieren.\par Die in Satz VII auftretende Isomorphie beruht auf

\medskip
\noindent\textbf{Definition V.} \emph{Zwei Restklassensysteme heißen isomorph, wenn sie sich derart eineindeutig zuordnen lassen, daß der Differenz zweier Klassen die Differenz der entsprechenden Klassen zugeordnet ist; und dem Produkt einer Klasse mit einer ganzen Größe das Produkt der entsprechenden Klasse mit derselben ganzen Größe.}

Der Beweis von Satz VII ergibt sich durch \emph{volle Induktion}. Für $i=1$ ist Satz VII offenbar richtig; denn $\Mmod_0$ ist ein Linearformenmodul in \emph{einer} Unbestimmten $\xi_0$, \NFolio{22}{65}die dem Potenzprodukt nullter Dimension der $x$, also der Einheit entspricht; ganze Größen sind alle Polynome von $x_1\ldots x_n$. Das Grundideal $\gideal_0$ wird gleich dem aus allen Polynomen von $x_1\ldots x_n$ bestehenden Einheitsideal, $\Gmod_0$ also gleich dem Modul $(\xi_0)$, dem Grundmodul von $\Mmod_0$, so daß hier $\Gmod^*_0\mid\Mmod^*_0$ mit $\Gmod_0\mid\Mmod_0$ zusammenfällt. Schließlich kann $\Mmod_0$, als vom Rang $1$, höchstens einen von $1$ verschiedenen Elementarteiler besitzen.

Wir gehen vorerst von $i=1$ zu $i=2$ über, um mit der hier gewonnenen Einsicht in den Bau von $\Gmod_1\mid\Mmod_1$ den Induktionsschluß allgemein zu führen. Dazu zeigen wir zunächst, daß für $\Gmod_0\mid\Mmod_0$ ein \emph{in $x_1$ beschränktes Repräsentantensystem} genommen werden darf, was dann wegen der Teilbarkeit von $\gideal_1$ durch $\gideal_0$ zu den endlich vielen Unbestimmten von $\Gmod^*_1$ führen wird.

$\mideal$ besitzt nach \S 3 als transformiertes Ideal mindestens ein in $x_1$ reguläres Polynom $C^{(1)}(x)$, das etwa $k$-ter Dimension sei; also enthält $\Mmod_0$ die Linearform $C^{(1)}\xi_0$. Wegen der Regularität von $C^{(1)}(x)$ läßt jedes Polynom $H(x)$ eine Darstellung zu:
\begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation}
so daß sich also, wegen der Zugehörigkeit von $C^{(1)}\xi_0$ zu $\Mmod_0$, für $\Gmod_0\mid\Mmod_0$ tatsächlich ein Repräsentantensystem wählen läßt, das die $k$-te Dimension in $x_1$ nicht erreicht.

Wird jetzt insbesondere für die Polynome $G(x)$ aus $\gideal_1$ und $F(x)$ aus $\mideal$ gesetzt:
\begin{equation}
 \left\{\begin{aligned}
  G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
  F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation}
bedeutet ferner $\Gmod^*_1$ das System aller Linearformen $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$, entsprechend $\Mmod^*_1$ dasjenige der Linearformen $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$; so folgt aus der Idealeigenschaft von $\gideal_1$ und $\mideal$, daß $\Gmod^*_1$ \emph{und} $\Mmod^*_1$ \emph{Moduln aus Linearformen in} $\xi_0\ldots\xi_{k-1}$ in bezug auf die ganzen Größen $b^{(2)}, c^{(2)}\ldots$ sind. Ebenso ergibt das aus $C^{(1)}(x)$ abgeleitete Hauptideal einen Modul in bezug auf diese ganzen Größen:
\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\]
wo $\zeta_\nu=x_1^\nu C^{(1)}(x)$ gesetzt ist. Die $\zeta_\nu$ \emph{sind linear unabhängig in bezug auf diese ganzen Größen $b^{(2)}, c^{(2)},\ldots$, und zwar sowohl unter sich wie von den endlich vielen} $\xi$. Aus der Teilbarkeit von $\mathfrak C_1$ durch $\Mmod_1$ und folglich durch $\Gmod_1$ folgt, daß auch $\Gmod^*_1$ durch $\Gmod_1$ bzw. $\Mmod^*_1$ durch $\Mmod_1$ teilbar ist. Unter Berücksichtigung von (22) kommt somit:
\begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation}

Aus (23) \NFolio{22}{66}und der Linearunabhängigkeit der $\xi$ und $\zeta$ ergibt sich Satz VII für $i=2$ wie folgt. Wegen der Teilbarkeit von $\mathfrak C_1$ durch $\Mmod_1$ kommt vorerst: $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$. Um die Isomorphie mit $\Gmod^*_1\mid\Mmod^*_1$ nachzuweisen, möge durch gewisse Linearformen $g^*(\xi)$ aus $\Gmod^*_1$ ein Repräsentantensystem von $\Gmod^*_1\mid\Mmod^*_1$ gegeben sein. Wegen der Linearunabhängigkeit der $\xi$ und $\zeta$ folgt nun aus $g^*(\xi)\equiv 0(\Mmod_1)$ auch $g^*(\xi)\equiv 0(\Mmod^*_1)$; die $g^*(\xi)$ sind somit auch modulo $\Mmod_1$ inkongruent, bilden ein Repräsentantensystem von $\Gmod^*_1\mid\Mmod_1$; und die durch dieses Repräsentantensystem vermittelte \emph{Zuordnung von} $\Gmod^*_1\mid\Mmod_1$ \emph{zu} $\Gmod^*_1\mid\Mmod^*_1$ \emph{ist isomorph} nach Definition V.

Ganz entsprechend kommt:\par Aus $b^{(2)}g(\xi)\equiv0(\Mmod_1)$; $b^{(2)}\ne0$ folgt $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$, $b^{(2)}\ne0$.\par\noindent Da dies für alle $g(\xi)$ aus $\Gmod^*_1$ und nur für diese erfüllt ist -- denn $\Gmod^*_1$ besteht nach (23) aus der Gesamtheit der Polynome des Grundideals $\gideal_1$, die zugleich Linearformen in $\xi$ sind -- ist somit $\Gmod^*_1$ als Grundmodul von $\Mmod^*_1$ charakterisiert.

Adjungiert man schließlich $x_3\ldots x_n$ zu $\mathsf{P}(u)$, so kommt:
\begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho);\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots);
\end{aligned}\right.
\tag{24}
\end{equation}
und somit:
\[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho);\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{usw.}
\]
womit unter Berücksichtigung von Anmerkung~\textsuperscript{8)} $e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ als Elementarteiler von $\Mmod_1$ erkannt sind.\par Damit ist für $i=2$ \emph{Satz} VII \emph{in allen Teilen bewiesen}.

Es sei bemerkt, daß (22) und (23) nur benutzen, daß $C^{(1)}(x)$ in $x_1$ regulär ist. Diese Formeln und die daran geknüpften, zu Satz VII führenden Überlegungen bleiben somit erhalten, wenn an Stelle von (12) die spezielle Transformation
\begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation}
zugrunde gelegt wird, die durch Zusammensetzen mit
\begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{oder}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n
\end{array}\right.
\tag{26}
\end{equation}
wieder (12) ergibt. Geht $\overline{\mideal}_{(u)}$ vermöge (25) in $\widetilde{\mideal}$ über und haben $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ die entsprechende Bedeutung für $\widetilde{\mideal}$ wie $\gideal_1,\Gmod_1\ldots$ für $\mideal$, so gilt also:
\begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation}

Dabei \emph{entsteht} (27) \emph{aus} (23) \emph{einfach vermöge der Umkehrung von} (26). Denn dies ist offenbar erfüllt für $\mideal$ und $C^{(1)}(x)$, also auch für $\widetilde{\mathfrak C}_1$ und $\widetilde\Mmod_1$. Es gilt aber auch für $\gideal_1$, denn
\[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{und}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\]
bedingen sich vermöge $z=U_1(x)$ \NFolio{22}{67}gegenseitig. Somit wird $\widetilde\gideal_1=\gideal_1$ vermöge (26); also auch $\widetilde\Gmod_1=\Gmod_1$, und damit gilt nach der durch (22) gegebenen Definition für $\Gmod_1^*$ und $\Mmod_1^*$ das gleiche für $\widetilde\Gmod_1^*$ und $\widetilde\Mmod_1^*$ und somit für die ganze Darstellung (27).

Zum \emph{allgemeinen Induktionsschluß} mögen die \emph{Voraussetzungen} gelten:
\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{\glqq{}(28)}
\end{equation}
wo $\Gmod^*_{i-1}$ und $\Mmod^*_{i-1}$ Moduln -- in bezug auf die ganzen Größen $b^{(i)},c^{(i)},\ldots$ -- aus Linearformen in endlich vielen Unbestimmten $\xi$, gewissen Potenzprodukten von $x_1,\ldots,x_{i-1}$, bedeuten; und wo die $\zeta$ linear unabhängig sowohl unter sich wie von den $\xi$ in bezug auf diese ganzen Größen seien. Eine (28) entsprechende Darstellung und die Linearunabhängigkeit der $\xi$ und $\zeta$ soll auch gelten, wenn statt (12) die spezielle Transformation
\begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n
\end{aligned}
\tag{29}
\end{equation}
zugrunde gelegt wird, die sich zu (12) zusammensetzen läßt vermöge
\[
 z=U_{i-1}(x)\quad\hbox{oder}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n,
\]
und zwar soll diese spezielle Darstellung aus (28) einfach durch Umkehrung von $z=U_{i-1}(x)$ hervorgehen.\grqq{}

Aus den Voraussetzungen (28) und der Linearunabhängigkeit der $\xi$ und $\zeta$ folgt die Isomorphie von $\Gmod_{i-1}\mid\Mmod_{i-1}$ mit $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, vermöge Zuordnung zu dem gleichen Repräsentantensystem, durch genau die gleichen Überlegungen, die oben an (23) anknüpften; ebenso ergibt sich, daß $\Gmod^*_{i-1}$ Grundmodul von $\Mmod^*_{i-1}$ wird und daß $\Mmod_{i-1}$ nur endlich viele von 1 verschiedene Elementarteiler besitzt, die von 1 verschiedenen Elementarteiler von $\Mmod^*_{i-1}$.

Zur \emph{Durchführung des Induktionsschlusses} ist vorerst wieder zu zeigen, daß für $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, also auch für $\Gmod_{i-1}\mid\Mmod_{i-1}$, ein \emph{in $x_i$ beschränktes Repräsentantensystem} genommen werden darf. Dies ergibt sich aus der in (7), Satz III bewiesenen Quotientendarstellung:
\begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation}
unter $C^{(i)}$ irgendeine nicht identisch verschwindende Determinante $\rho$-ten Grades aus $\Mmod^*_{i-1}$ verstanden, wo $\rho$ den Rang von $\Mmod^*_{i-1}$ bedeutet. Aus dem auf die spezielle Transformation (29) bezüglichen Teil der Voraussetzungen ergibt sich, daß $C^{(i)}$ \emph{immer regulär in bezug auf $x_i$ angenommen werden darf}. Danach \NFolio{22}{68}hat nämlich der $\Mmod^*_{i-1}$ entsprechende Modul $\widetilde\Mmod^*_{i-1}$ gleichen Rang; bedeutet somit $\widetilde C^{(i)}$ irgendeine nicht identisch verschwindende Determinante $\rho$-ten Grades aus $\widetilde\Mmod^*_{i-1}$, die durch $z=U_{i-1}(x)$ in ein reguläres $C^{(i)}$ übergeht, so wird nach der Voraussetzung $C^{(i)}$ eine Determinante $\rho$-ten Grades aus $\Mmod^*_{i-1}$.

Aus der Existenz von $C^{(i)}$ folgt entsprechend (8), bei passender Numerierung der $\xi$, die Zugehörigkeit von $\rho$ Linearformen der speziellen Gestalt
\[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\]
zu $\Mmod^*_{i-1}$. Nun kann jede Linearform in $\xi$ auf die Form gebracht werden:
\begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation}
wo $a^{(i)}_1\ldots a^{(i)}_\rho$ in $x_i$ beschränkt sind, den Grad $k$ von $C^{(i)}$ nicht erreichen. Diese Darstellung ist \emph{eindeutig}; denn aus
\[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\]
folgt durch Koeffizientenvergleichen in $\xi_1\ldots\xi_\rho$ unter Berücksichtigung der Grade in $x_i$ das identische Verschwinden aller $a^{(i)}$ und $b^{(i)}$.

Sei nun insbesondere
\[
 H(\xi)\equiv0(\Gmod^*_{i-1});\qquad\hbox{also}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{nach (30).}
\]
Daraus kommt wie beim Beweis von Satz III:
\[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1})
\]
und somit, da wie bei Satz III die Koeffizienten von $\xi_{\rho+1}\ldots\xi_s$ verschwinden müssen:
\[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\]
woraus folgt, daß auch die $b^{(i)}_\tau$ beschränkt sind, den Maximalgrad der $c^{(i)}_{\lambda,\tau}$ nicht erreichen. Die \emph{Existenz eines in $x_i$ beschränkten Repräsentantensystems} für $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, d. h. für $\Gmod_{i-1}\mid\Mmod_{i-1}$, das einen gewissen festen Grad $r$ nicht erreicht, ist damit \emph{bewiesen}.

Bezeichnet man jetzt mit $\vartheta_1\ldots\vartheta_t$ die endlich vielen Potenzprodukte
\[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho);\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\]
und ordnet man die abzählbar unendlich vielen Ausdrücke
\[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ in inf.}\ldots;\ \lambda=1,2,\ldots,\rho);
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,\nu=0,1\ldots\text{ in inf.}\ldots)
\]
in eine einfach unendliche Reihe $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$, so sind die $\vartheta$ \emph{und} $\omega$ \emph{linear unabhängig, sowohl einzeln unter sich wie voneinander}, \emph{in bezug auf die ganzen Größen} $b^{(i+1)},c^{(i+1)},\ldots$. Denn aus
\[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\]
jede Summe erstreckt über \NFolio{22}{69}endlich viele Glieder, folgt wegen der vorausgesetzten Linearunabhängigkeit der $\xi$ und $\zeta$, und der $\zeta$ unter sich in bezug auf die ganzen Größen $b^{(i)},\ldots$, das Verschwinden aller $e^{(i+1)}_{\gamma\nu}$. Aus der Eindeutigkeit der Darstellung (31) ergibt sich weiter das Verschwinden der $c^{(i+1)}_{\alpha\lambda}$ und der $c^{(i+1)}_{\beta\tau}$, und daraus schließlich wegen der Linearunabhängigkeit der $L_\lambda(\xi)$ das Verschwinden der $d^{(i+1)}_{\gamma\lambda}$.

Faßt man jetzt den Modul $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ auf als Modul $\mathfrak C_i$ in bezug auf die ganzen Größen $b^{(i+1)}$, so wird $\mathfrak C_i$ durch $\Mmod_i$ teilbar, wegen der Teilbarkeit von $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ durch $\Mmod_{i-1}$, und es kommt
\[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\]
Für jedes $H(x)\equiv0(\gideal_{i-1})$ gilt somit nach (28), (31) und dem oben Bewiesenen:
\[
 H(x)\equiv b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\]
als Modulgleichung in bezug auf die ganzen Größen $b^{(i+1)},c^{(i+1)}$. Nun ist aber $\gideal_i$ durch $\gideal_{i-1}$ teilbar, $\mideal$ teilbar durch $\gideal_i$; wird somit insbesondere für jedes $G(x)$ aus $\Gmod_i$ und jedes $F(x)$ aus $\Mmod_i$ gesetzt:
\[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),\qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
\]
und wird der aus allen $g(\vartheta)$ bestehende Modul mit $\Gmod_i^*$, der aus allen $a(\vartheta)$ bestehende mit $\Mmod_i^*$ bezeichnet, so kommt durch genau die Überlegungen, die zu (23) führten:
\begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation}
Dabei war bei der Herleitung von (32) wieder nur die Regularität von $C^{(i)}$ in $x_i$ benutzt, die ganze Überlegung bleibt also erhalten, wenn die spezielle Transformation (29) für einen Index höher zugrunde gelegt wird. Dabei zeigen genau die gleichen Überlegungen, die an (27) anknüpften, daß diese spezielle Darstellung aus (32) einfach durch die Umkehrung von $z=U_i(x)$ hervorgeht.

Dadurch sind alle Voraussetzungen (28) usw. des allgemeinen Induktionsschlusses für einen Index höher bewiesen, und da aus diesen Voraussetzungen, wie dort gezeigt ist, unmittelbar Satz VII folgt, ist \emph{Satz} VII \emph{somit allgemein bewiesen}. Damit ist zugleich gezeigt, daß die durch die Willkürlichkeit der $C^{(i)}$ gegebene Willkür \NFolio{22}{70}der $\Gmod^*_{i-1},\Mmod^*_{i-1}$ durch die Isomorphie des Restklassensystems $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ wieder aufgehoben wird.

Ist insbesondere der in \S 3 als Koeffizientenbereich zugrunde gelegte Körper $\mathsf{P}$ von der Charakteristik Null -- d. h. ist der in $\mathsf{P}$ enthaltene, aus der Einheit abgeleitete Primkörper vom Typus der rationalen Zahlen --, so lassen sich die Unbestimmten $u_{\mu\nu}$ so zu Größen $\bar u_{\mu\nu}$ aus $\mathsf{P}$ spezialisieren, daß für $i=1\ldots n$ jeweils $C^{(i)}$ regulär in $x_i$ bleibt. Die obigen Überlegungen zeigen, daß \emph{Satz} VII \emph{auch bei dieser Spezialisierung erhalten bleibt}\srcfn{14)}{Hentzelt nimmt statt eines beliebigen $\mathsf{P}$ nur den Körper aller komplexen Zahlen und betrachtet hauptsächlich diesen letzteren Fall, während er nur bei der eigentlichen Eliminationstheorie Unbestimmte zugrunde legt. Hentzelt zeigt dann weiter, und zwar wesentlich mit den hier gegebenen Schlüssen, daß es zur Bildung der Resultantenform genügt, jeweils in $\Mmod_{i-1}$ bis zu irgendeinem endlichen, eine feste Grenze überschreitenden Grad in den $x$ zu gehen. Es fehlt aber die in Satz VII gegebene Isomorphie von $\Gmod_{i-1}\mid\Mmod_{i-1}$ mit $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, die den Grund für diese Unabhängigkeit von den Gradzahlen darlegt. (E. N.)}. Grundmodul und Elementarteiler brauchen dabei aber nicht notwendig durch die Spezialisierung $u_{\mu\nu}=\bar u_{\mu\nu}$ aus dem allgemeinen Fall hervorzugehen\srcfn{15)}{Für $\mideal=(x^2,ux+y)$ kommt $\gideal_0=(1)$, $\gideal_1=(1)$. Wählt man $C^{(1)}=x^2$, so wird $\Gmod_1^*=(1,x)$; $\Mmod_1^*=(ux+y,xy)$, wobei $\Mmod_1^*$ die Elementarteiler $y^2$ und $1$ besitzt und $C^{(2)}=y^2$ gewählt werden kann. Für $u=0$ bleiben $C^{(1)}$ und $C^{(2)}$ regulär in $x$ bzw. $y$; aber $\widetilde{\Mmod}_1^*=(y,xy)$ besitzt die Elementarteiler $y,y$. Es wird also auch $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ dem Restklassensystem eines endlichen Moduls isomorph, aber nicht isomorph zu $\Gmod_1\mid\Mmod_1$. Hätte man dagegen $C^{(1)}=ux+y$ gewählt und so spezialisiert, daß $C^{(1)}$ regulär geblieben wäre, so wäre auch die Isomorphie erhalten geblieben. (E. N.)}.

\section*{\S 5. Resultantenform und Elementarteilerform eines Ideals aus Polynomen.}

Es seien $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ adjungiert, so daß also $\Gmod_{i-1}$ und $\Mmod_{i-1}$ und folglich auch $\Gmod^*_{i-1}$ und $\Mmod^*_{i-1}$ in Linearformenmoduln übergehen, wo die ganzen Größen sich als Polynome \emph{einer} Unbestimmten $x_i$ auffassen lassen. Nach Satz VII stimmen in diesem Fall die von $1$ verschiedenen Elementarteiler von $\Mmod_{i-1}$, und höchstens endlich viele Elementarteiler $1$ von $\Mmod_{i-1}$ mit denen von $\Mmod^*_{i-1}$ überein. Das Produkt dieser Elementarteiler, der $\rho$-te Determinantenteiler von $\Mmod^*_{i-1}$, war gleich der Determinante der Übergangssubstitution von $\Gmod^*_{i-1}$ nach $\Mmod^*_{i-1}$, also gleich $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$ nach Definition III. Nach (24) bzw. der aus (28) sich ergebenden analogen Formel für allgemeines $i$ zeigt sich, daß das Produkt dieser Elementarteiler auch gleich der Determinante der Übergangssubstitution von $\Gmod_{i-1}$ nach $\Mmod_{i-1}$ \NFolio{22}{71}wird, also mit $N(\Gmod_{i-1}\mid\Mmod_{i-1})$ zu bezeichnen ist. Es kommt also
\[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\]
wo das Polynom $R^{(i)}(x)$, also der größte gemeinsame Teiler im Polynomsinne aller $\rho$-reihigen Determinanten aus $\Mmod^*_{i-1}$, als ganz und primitiv in $x_{i+1}\ldots x_n$ angenommen werden darf und folglich als Teiler von $C^{(i)}$ \emph{regulär} in $x_i$ wird. Ebenso darf der höchste Elementarteiler $E^{(i)}(x)$ von $\Mmod_{i-1}$ bzw. $\Mmod^*_{i-1}$ als ganz und primitiv in $x_{i+1}\ldots x_n$ und folglich als regulär in $x_i$ angenommen werden. Dies führt zu

\medskip
\noindent\textbf{Definition VI.} \emph{Das Polynom $R^{(i)}(x)$ wird als Resultante $i$-ter Stufe von $\mideal$ bezeichnet; $E^{(i)}(x)$ als Elementarteiler $i$-ter Stufe. Die Resultante $i$-ter Stufe wird also die Norm des Grundideals $\gideal_{i-1}$ nach $\mideal$, aufgefaßt als Norm des Moduls $\Gmod_{i-1}$ nach $\Mmod_{i-1}$, wobei $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ adjungiert sind; ebenso wird $(E^{(i)}(x))$ bei derselben Adjunktion gleich dem Quotienten $\Mmod_{i-1}/\Gmod_{i-1}$. Als Resultantenform bzw. Elementarteilerform von $\mideal$ werden die Produkte}
\[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\]
\emph{bezeichnet.}

Für Resultanten- und Elementarteilerform gilt

\medskip
\noindent\textbf{Satz VIII.} \emph{Die Resultantenform ist durch die Elementarteilerform teilbar; umgekehrt ist eine Potenz von $E_\mideal$ durch $R_\mideal$ teilbar. $E_\mideal$ und $R_\mideal$ sind durch $\mideal$ teilbar; allgemeiner wird $E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$ und folglich $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$.}

Da nämlich die Norm durch den höchsten Elementarteiler teilbar ist und umgekehrt eine Potenz dieses höchsten Elementarteilers durch die Norm teilbar ist, folgt diese Teilbarkeit für $R^{(i)}(x)$ und $E^{(i)}(x)$ bei Adjunktion von $x_{i+1}\ldots x_n$. Da aber $R^{(i)}(x)$ und $E^{(i)}(x)$ als primitive Polynome in bezug auf $x_{i+1}\ldots x_n$ vorausgesetzt sind, gilt die Teilbarkeit in bezug auf alle Unbestimmten $x_i,x_{i+1},\ldots,x_n$, und somit gilt die Teilbarkeit von $R_\mideal$ durch $E_\mideal$ und einer Potenz von $E_\mideal$ durch $R_\mideal$ nach der Definition dieser Ausdrücke in bezug auf alle Unbestimmten $x$.

Der höchste Elementarteiler $E^{(i)}(x)$ ist ferner nach Satz VII und Satz II, bei Adjunktion von $x_{i+1}\ldots x_n$, definiert als Quotient $\Mmod_{i-1}/\Gmod_{i-1}$. Folglich gibt es, wenn man wieder zu Polynomen in allen Unbestimmten $x$ zurückgeht, zu jedem
\begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{ein}\quad b^{(i+1)}\ne0,
 \quad\hbox{so daß}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal)
\tag{33}
\end{equation}
wird. Nun wird insbesondere $\gideal_0$ gleich dem Einheitsideal, also kommt:
\[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0
 \qquad\hbox{und somit}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\]
Allgemein gibt es nach (33) zu
\[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\]
ein $b^{(i+1)}\ne0$, so daß $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$; also $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$ wird. Wegen $\gideal_n=\mideal$ ergibt sich also
\begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{und folglich}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

Läßt \NFolio{22}{72}man $G(x)$ in (33) die endlich vielen Polynome einer Idealbasis von $\gideal_{i-1}$ durchlaufen und bedeutet $c^{(i+1)}(x)$ das Produkt der diesen entsprechenden $b^{(i+1)}(x)$, so kommt
\[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0
 \quad\hbox{und also}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i)
\]
und daraus wie oben durch endlich oftmalige Wiederholung:
\[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\]
und folglich auch
\[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\]
womit \emph{Satz} VIII \emph{in allen Teilen bewiesen ist}.

Satz VIII beruht wesentlich auf Eigenschaften der Elementarteilerform; daß aber die \emph{Resultantenform eine charakteristische Bedeutung} für $\mideal$ hat, zeigt

\medskip
\noindent\textbf{Satz IX.} \emph{Ist $\nideal$ ein Teiler von $\mideal$ -- Teiler im Idealsinn verstanden -- und stimmen die Resultantenformen $R_\nideal$ und $R_\mideal$ überein, so stimmen die Ideale $\nideal$ und $\mideal$ überein.}

Bedeuten nämlich $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ und $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ die Grundideale von $\mideal$ und $\nideal$, so werden vorerst $\gideal_0$ und $\hideal_0$ gleich dem Einheitsideal, also $\gideal_0=\hideal_0$. Setzt man jetzt $\gideal_{i-1}=\hideal_{i-1}$ voraus, so daß also $\Mmod_{i-1}$ und $\Nmod_{i-1}$ beide denselben Grundmodul $\Gmod_{i-1}$ besitzen, so läßt die Voraussetzung $R_\nideal=R_\mideal$ bei Adjunktion von $x_{i+1}\ldots x_n$ die Fassung zu:
\[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{oder auch}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}),
\]
dabei ist entsprechend (32) gesetzt: $\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$, so daß $\Nmod^*_{i-1}$ also auch ein Linearformenmodul in $\xi$ wird und $\Gmod^*_{i-1}$ sein Grundmodul. Wegen der Teilbarkeit von $\Mmod_{i-1}$ durch $\Nmod_{i-1}$, die die Teilbarkeit von $\Mmod^*_{i-1}$ durch $\Nmod^*_{i-1}$ nach sich zieht, folgt daraus nach Satz IV, daß bei dieser Adjunktion die beiden Moduln $\Nmod^*_{i-1}$ und $\Mmod^*_{i-1}$ und folglich auch $\Nmod_{i-1}$ und $\Mmod_{i-1}$ übereinstimmen. Die Adjunktion von $x_{i+1}\ldots x_n$ bedeutet aber, daß zu $\Mmod_{i-1}$ bzw. $\mideal$ noch alle solche Polynome $G(x)$ hinzugefügt werden, für die
\[
 b^{(i+1)}(x)G(x)\equiv0(\mideal);
 \qquad b^{(i+1)}\ne0
\]
wird, d. h. durch die Adjunktion geht $\Mmod_{i-1}$ bzw. $\mideal$ in $\gideal_i$, entsprechend $\nideal$ in $\hideal_i$ über; somit ist $\gideal_i=\hideal_i$ und folglich $\gideal_n=\hideal_n$, also $\mideal=\nideal$ bewiesen.

\NFolio{22}{73}Schließlich ergibt dasselbe Übertragungsprinzip, angewandt auf Satz V, noch

\medskip
\noindent\textbf{Satz X.} \emph{Es sei $R^{(i)}=S^{(i)}T^{(i)}$ eine Zerlegung von $R^{(i)}$ in -- im Polynomsinn -- teilerfremde Polynome $S^{(i)}$ und $T^{(i)}$. Dann existiert ein und nur ein Ideal $\fraks$, ebenso ein und nur ein Ideal $\tideal$, die beide Teiler von $\mideal$ mit gleichem Grundideal $(i-1)$-ter Stufe $\gideal_{i-1}$ sind, derart daß $S^{(i)}$ gleich $N(\Gmod_{i-1}\mid\Smod_{i-1})$, $T^{(i)}$ gleich $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$ wird. $\fraks$ und $\tideal$ sind definiert als Gesamtheit der Polynome $S(x)$ bzw. $T(x)$ derart, daß}
\[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0
\]
\[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\]
\emph{wird und es wird $\gideal_i$ gleich dem kleinsten Vielfachen von $\fraks$ und $\tideal$,}
\[
 \gideal_i=[\fraks,\tideal].
\]

Dazu ist nur zu bemerken, daß $s^{(i+1)},t^{(i+1)}$ für $\fraks$ und $\tideal$ fest gewählt werden können, als Produkt der den Basiselementen von $\fraks$ bzw. $\tideal$ entsprechenden $s^{(i+1)},t^{(i+1)}$, und daß, wie oben bemerkt, bei Adjunktion von $x_{i+1}\ldots x_n$ sich $\mideal$ in $\gideal_i$ verwandelt. Insbesondere läßt sich die Zerlegung von $R^{(i)}$ bis auf Potenzen irreduzibler Polynome -- primäre Faktoren -- fortsetzen, was eine entsprechende Darstellung für $\gideal_i$ als kleinstes gemeinsames Vielfaches nach sich zieht.

\section*{\S 6. Eigentliche Eliminationstheorie.}

Nach Satz VIII bzw. Formel (34) sind \emph{Resultanten- und Elementarteilerform durch} $\mideal$ \emph{teilbar, verschwinden also für alle Nullstellen von} $\mideal$; dabei sind unter ,,Nullstellen von $\mideal$`` solche -- dem aus $\mathsf{P}(u;x_{i+1}\ldots x_n)$ abgeleiteten algebraisch-abgeschlossenen Körper angehörigen\srcfn{16)}{Daß jeder Körper, und zwar im wesentlichen eindeutig, sich zu einem algebraisch-abgeschlossenen erweitern läßt, hat Steinitz in seiner Algebraischen Theorie der Körper (J. f. M. 137 (1910), S. 167--309) gezeigt und damit das rationale Äquivalent für den Fundamentalsatz der Algebra gegeben. Tatsächlich handelt es sich jeweils für $i=1,\ldots,n$ um einen endlichen Erweiterungskörper von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. (E. N.)} -- Wertsysteme von $x_1\ldots x_i$ verstanden, daß für diese Wertsysteme jedes Polynom aus $\mideal$ verschwindet, wobei man sich $x_{i+1}\ldots x_n$ dem Koeffizientenbereich adjungiert denkt $(i=1,\ldots,n)$. Diese adjungierten $x_{i+1}\ldots x_n$ können, wie gezeigt werden wird, auch durch Größen aus $\mathsf{P}(u)$ ersetzt werden. \emph{Inhalt der Eliminationstheorie ist umgekehrt die Ableitung der Nullstellen von} $\mideal$ \emph{aus denjenigen der Resultantenform}. Diese Umkehrung beruht auf der in diesem Paragraphen zu entwickelnden \emph{sukzessiven Elimination}; indem im \NFolio{22}{74}nächsten Paragraphen die Teilbarkeit der dabei auftretenden Form $D^{(i)}(x)$ durch $E^{(i)}(x)$ nachgewiesen wird, folgt aus der Teilbarkeit einer Potenz von $E^{(i)}(x)$ durch $R^{(i)}(x)$ die gewünschte Umkehrung.

Die hier zu gebende Theorie der sukzessiven Elimination beruht auf

\medskip
\noindent\textbf{Satz XI.} \emph{Es bedeute $\bideal$ ein Ideal aus Polynomen in einer Unbestimmten $t$ mit Koeffizienten aus $\mathsf{P}$, also ein Hauptideal; $h(t)$ ein Polynom aus $\bideal$ vom Grade $k$, $\Bmod$ den Linearformenmodul in $1,t,\ldots,t^{k-1}$, in den $\bideal$ modulo $h(t)$ übergeht. Dann ist $\Bmod$ vom Range $k-p$, wenn $p$ den Grad des Basispolynoms $f(t)$ von $\bideal$ bedeutet.}

Nach Voraussetzung wird $h(t)=h_1(t)\cdot f(t)$, wo $h_1(t)$ vom Grade $k-p$ ist. Die durch die Polynome $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ repräsentierten Restklassen von $\bideal$ nach $h(t)$ sind also linear unabhängig; und jede Restklasse von $\bideal$ nach $h(t)$ läßt sich linear, mit Koeffizienten aus $\mathsf{P}$, durch diese $k-p$ speziellen darstellen. $\bideal$ geht aber modulo $h(t)$ in einen Linearformenmodul in $1,t,\ldots,t^{k-1}$ über, dessen Rang somit genau $k-p$ ist.

Sei jetzt $\aideal=\aideal_1$ ein transformiertes Ideal aus Polynomen, $A^{(1)}(x)$ ein in $x_1$ reguläres Polynom aus $\aideal_1$ vom Grade $k_1$; und $\mathfrak A_1$ der Linearformenmodul in $1,x_1,\ldots,x_1^{k_1-1}$, mit Polynomen $a^{(2)}(x)$ als Koeffizienten, in den $\aideal_1$ modulo $A^{(1)}(x)$ übergeht. Es bedeute ferner $\aideal_2$ \emph{das aus allen $k_1$-reihigen Determinanten aus $\mathfrak A_1$ abgeleitete Ideal in $x_2\ldots x_n$}. Nach Satz XI ist $\aideal_2$ \emph{dann und nur dann gleich dem Nullideal, wenn die Polynome aus} $\aideal_1$ \emph{einen gemeinsamen Teiler} -- Teiler im Polynomsinn verstanden -- \emph{vom Grade $p_1>0$ in $x_1$ besitzen}. Ist $\aideal_2$ vom Nullideal verschieden, so enthält es, da $\aideal$ als transformiertes Ideal vorausgesetzt war, ein in $x_2$ reguläres Polynom $A^{(2)}(x)$ vom Grade $k_2$, wie man durch Zusammensetzen der Transformation (12) aus den speziellen Transformationen (25) und (26) direkt sieht. Es bedeute wieder $\mathfrak A_2$ den Linearformenmodul in $1,x_2,\ldots,x_2^{k_2-1}$, in den $\aideal_2$ modulo $A^{(2)}(x)$ übergeht, $\aideal_3$ das aus allen $k_2$-reihigen Determinanten aus $\mathfrak A_2$ abgeleitete Ideal in $x_3\ldots x_n$, das ein in $x_3$ reguläres Polynom $A^{(3)}(x)$ enthalten muß.

Auf diese Art setze man das Verfahren fort, bis man zu einem Nullideal kommt oder bis $\aideal_{n+1}$ gleich dem Einheitsideal wird; denn da $\aideal_{n+1}$ von den $x$ frei ist, kann es nur das Nullideal oder Einheitsideal sein. Es zeigt sich, daß \emph{die Ideale $\aideal_1,\aideal_2,\ldots$ eindeutig durch $\aideal$ bestimmt} sind, unabhängig von den zugrunde gelegten Polynomen $A^{(\lambda)}(x)$. Das ist klar für $\aideal_1=\aideal$, kann also für $\aideal_1,\ldots,\aideal_\lambda$ vorausgesetzt werden. Geht jetzt $\aideal_\lambda$ modulo $A^{(\lambda)}(x)$ über in den Linearformenmodul $\mathfrak A_\lambda$, so läßt sich $\mathfrak A_\lambda$ auch charakterisieren als Gesamtheit der Polynome aus $\aideal_\lambda$, die in $x_\lambda$ den Grad $k_\lambda$ nicht erreichen; $\mathfrak A_\lambda$ hängt also nur vom \emph{Grade} $k_\lambda$ von $A^{(\lambda)}(x)$ ab. Sei jetzt $\bar A^{(\lambda)}(x)$ vom Grade $\bar k_\lambda>k_\lambda$ ein in $x_\lambda$ reguläres \NFolio{22}{75}Polynom aus $\aideal_\lambda$, $\overline{\mathfrak A}_\lambda$ der entsprechende Linearformenmodul, $\bar\aideal_{\lambda+1}$ das aus den $\bar k_\lambda$-reihigen Determinanten aus $\overline{\mathfrak A}_\lambda$ abgeleitete Ideal. Dann gilt die Modulgleichung
\[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}).
\]
Da nun wegen der Regularität von $A^{(\lambda)}(x)$ in $x_\lambda$ sich die Polynome $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$ als neue Unbestimmte der Linearformen einführen lassen, folgt daraus das Übereinstimmen der $k_\lambda$-reihigen Determinanten aus $\mathfrak A_\lambda$ mit den $\bar k_\lambda$-reihigen aus $\overline{\mathfrak A}_\lambda$; und somit kommt $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$.\srcfn{17)}{Es ist das im Prinzip derselbe Schluß, auf dem die Isomorphie von $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ mit $\Gmod_{i-1}\mid\Mmod_{i-1}$ beruhte.}

Es ist ferner stets $\aideal_{\lambda+1}$ \emph{durch} $\aideal_\lambda$ \emph{teilbar}. Das ist klar, wenn $\aideal_{\lambda+1}$ das Nullideal ist; im entgegengesetzten Fall ist $\mathfrak A_\lambda$ vom Range $k_\lambda$; also ist $\aideal_{\lambda+1}$, das nach Definition aus den $k_\lambda$-reihigen Determinanten aus $\mathfrak A_\lambda$ besteht, durch $\mathfrak A_\lambda$ und folglich durch $\aideal_\lambda$ teilbar. Jedes $\aideal_{\lambda+1}$ ist somit durch $\aideal$ teilbar; \emph{wird also $\aideal_{n+1}$ gleich dem Einheitsideal, so ist auch $\aideal$ gleich dem Einheitsideal}.

Es sei jetzt $\aideal$ \emph{vom Einheitsideal verschieden}; $\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$. $D^{(i)}(x)$ sei der nach Satz XI existierende größte gemeinsame Teiler -- Teiler im Polynomsinn verstanden -- aller Polynome aus $\aideal_i$; als Teiler von $A^{(i)}(x)$ wird $D^{(i)}(x)$ selbst regulär in $x_i$, vom Grade $p_i>0$. Man adjungiere $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$; dann läßt $D^{(i)}(x)$ in einem algebraischen Erweiterungskörper von $\mathsf{P}(u;x_{i+1}\ldots x_n)$ eine Zerlegung in $p_i$ Linearfaktoren zu. Sei $x_i-\bar x_i$ ein solcher Linearfaktor, so daß für $x_i=\bar x_i$ alle Polynome aus $\aideal_i$ verschwinden und daß folglich nach Satz XI die Polynome aus $\aideal_{i-1}$ für diese Spezialisierung einen größten gemeinsamen Teiler $D^{(i-1)}(x)$ erhalten. Als Teiler von $A^{(i-1)}(x)$ wird $D^{(i-1)}(x)$ selbst wieder regulär in $x_{i-1}$ vom Grade $p_{i-1}>0$; kann also insbesondere nicht identisch verschwinden und läßt in einem Erweiterungskörper von $\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$ eine Zerlegung in $p_{i-1}$ Linearfaktoren zu. Ist $x_{i-1}-\bar x_{i-1}$ ein solcher Linearfaktor, so entspricht diesem ein größter gemeinsamer Teiler aus $\aideal_{i-2}$. So fortfahrend gelangt man zu \emph{endlich vielen} gemeinsamen Nullstellen von $\aideal$, die in einem algebraischen Erweiterungskörper von $\mathsf{P}(u;x_{i+1}\ldots x_n)$ liegen. Umgekehrt ist wegen der Teilbarkeit von $\aideal_\lambda$ durch $\aideal$ jede Nullstelle von $\aideal$ auch eine solche von $\aideal_\lambda$. Ist also insbesondere $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ Nullstelle von $\aideal$, so folgt daraus $\aideal_{i+1}=0$; und die Polynome aus $\aideal_i$ erhalten einen größten gemeinsamen Teiler mit dem Linearfaktor $x_i-\bar x_i$. Zusammenfassend kommt:

\medskip
\noindent\textbf{Satz XII.} \emph{Sei $\aideal$ vom Einheitsideal verschieden, $\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$, dann existieren bei Adjunktion von $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ \NFolio{22}{76}endlich viele zusammengehörige Wertsysteme $\bar x_1\ldots\bar x_i$, die in einem algebraischen Erweiterungskörper von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ liegen, derart, daß alle Polynome aus $\aideal$ für $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ verschwinden. Liegt umgekehrt eine solche Nullstelle von $\aideal$ vor, so folgt daraus $\aideal_{i+1}=0$, und das Auftreten eines gemeinsamen Teilers $D^{(i)}(x)$ aller Polynome aus $\aideal_i$, der den Linearfaktor $x_i-\bar x_i$ besitzt.}

Satz XII zeigt insbesondere, daß jedes Ideal $\aideal$, das \emph{keine Nullstelle} besitzt, gleich dem \emph{Einheitsideal} wird.

Um eine Zerlegung durchzuführen, welche die Zusammengehörigkeit der Wertsysteme auch explizit zeigt, führt man neue Unbestimmte $v$ ein, die $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ adjungiert werden mögen. Sei gesetzt:
\begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation}
so daß die Zusammensetzung von (12) mit (35) wieder eine Substitution vom Typus (12) ergibt, wo jetzt nur die $u_{i\kappa}$ ersetzt sind durch $w_{i\kappa}=u_{i\kappa}-v_\kappa$, und allgemeiner $u_{i+\lambda,\kappa}$ durch $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$. Führt somit die Substitution (35) das nach Voraussetzung transformierte Ideal $\aideal$ über in $\bideal$, so entsteht $\bideal$ einfach aus $\aideal$ durch Ersetzen der $u_{\mu\nu}$ durch $w_{\mu\nu}$ und Adjunktion der $v$; und durch den gleichen Prozeß entstehen die vermöge $\bideal$ definierten Ideale $\bideal_1,\bideal_2,\ldots$ aus $\aideal_1,\aideal_2,\ldots$. Umgekehrt geht $\aideal_\lambda$ aus $\bideal_\lambda$ vermöge $v=0$ hervor; die Ideale $\aideal_\lambda$ und $\bideal_\lambda$ sind also gleichzeitig Nullideale, oder gleichzeitig vom Nullideal verschieden.

Sei jetzt wieder $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$; also auch $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$; sei $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ ein zusammengehöriges Nullstellensystem von $\aideal$. Definiert man $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$, so wird $\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ vermöge (35) Nullstelle von $\bideal$. Bedeutet also $H^{(i)}(z,x)$ den größten gemeinsamen Teiler aller Polynome aus $\bideal_i$, der als ganz und primitiv in den $v$ vorausgesetzt werden darf -- so erhält $H^{(i)}(z,x)$ nach dem letzten Teil von Satz XII den Faktor
$
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})
$,
und jeder Nullstelle von $\aideal$, die bei Adjunktion von $x_{i+1},\ldots,x_n$ auftritt, entspricht ein solcher Faktor. Es ist zu zeigen, daß damit die \emph{Zerlegung von $H^{(i)}(z,x)$ erschöpft} ist; d. h. daß sich aus $H^{(i)}$ kein Faktor $H^{(i)}_1$ abspalten läßt, der sich nicht in Linearfaktoren in $z$ \emph{und} $v$ zerlegen läßt. Sei dies der Fall, so enthält $H^{(i)}_1$ wegen der vorausgesetzten Primitivität in $v$ mindestens einen Linearfaktor $z_i-\bar{\bar z}_i$, wo $\bar{\bar z}_i$ einem algebraischen Erweiterungskörper von $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$ angehört. Ist $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ die entsprechende Nullstelle von $\aideal$, so muß diese mit einer der \emph{endlich} vielen Nullstellen von $\aideal$ zusammenfallen, die bei Adjunktion von $x_{i+1}\ldots x_n$ auftreten, also von $v$ unabhängig sein. Somit enthält $\bar{\bar z}_i$ die $v$ notwendig linear, nicht algebraisch oder rational-nichtlinear; aus $H^{(i)}_1$ läßt sich gegen die Annahme ein weiterer Linearfaktor $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})$ in $z$ \emph{und} $v$ abspalten. Somit kommt als explizite Zerlegung:
\[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\]
Da \NFolio{22}{77}der Grad von $H^{(i)}$ und die einzelnen Exponenten $\alpha_\lambda$ mit den entsprechenden von $D^{(i)}(x)$ übereinstimmen müssen -- denn $H^{(i)}$ entsteht aus $D^{(i)}$ durch die Spezialisierung $u_{\mu\nu}=w_{\mu\nu}$, $D^{(i)}$ aus $H^{(i)}$ durch die Spezialisierung $v=0$ --, so zeigt diese Zerlegung noch, daß wegen der Adjunktion der Unbestimmten $u_{\mu\nu}$ zu $\mathsf{P}$ auch bei der von $\aideal$ ausgehenden Elimination jeder Nullstelle $\bar x_i$ von $D^{(i)}$ ein jeweils \emph{linearer} größter gemeinsamer Teiler aus $\aideal_{i-1}\ldots\aideal_1$ oder die Potenz eines solchen entspricht, sich also jeweils nur \emph{ein} zusammengehöriges Nullstellensystem $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ von $\aideal$ ergibt\srcfn{18)}{Es sei darauf hingewiesen, daß die hier gegebene sukzessive Elimination -- im Gegensatz zu der Kroneckerschen Methode -- nur von dem gegebenen Ideal $\aideal$ abhängt, unabhängig von jeder Idealbasis ist, was also insbesondere auch für die Exponenten $\alpha_\lambda$ gilt. Die vollständige Durchführung der Elimination nach dieser Methode würde nach Hentzelt die Fortsetzung des Verfahrens auf den Quotienten $\aideal_i/D^{(i)}$ verlangen, was mit Rücksicht auf den nächsten Paragraphen unterbleiben mag. (E. N.)}.

\section*{\S 7. Resultantenform und Eliminationstheorie.}

Zur Herstellung des Zusammenhanges zwischen Resultantenform und Eliminationstheorie werde die in \S 6 gegebene sukzessive Elimination speziell auf den \emph{Quotienten} $\aideal=\mideal/\gideal_{i-1}$ \emph{von Ideal durch Grundideal $i-1$-ter Stufe} angewandt. Es ist zuerst zu zeigen, daß dieser Quotient ein transformiertes Ideal darstellt. Nun ist $\mideal$ transformiert und folglich nach Satz VI, \S 3, auch $\gideal_{i-1}$. Aus
\[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\]
folgt also:
\[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)});
 \quad\hbox{also auch}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\]
oder
\[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{also}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal),
\]
womit die Teilbarkeit von $H_\lambda(x)$ durch $\mideal/\gideal_{i-1}$ und damit dieses Ideal als transformiert nachgewiesen ist, so daß die Eliminationsmethode des \S 6 anwendbar wird.

Nun zeigt aber (30), unter Berücksichtigung von (28) -- \S 4 --, daß $C^{(i)}(x)$ durch $\mideal/\gideal_{i-1}$ teilbar ist, unter $C^{(i)}(x)$ irgendeine nicht identisch verschwindende Determinante $\rho$-ten Grades aus $\Mmod^*_{i-1}$ verstanden. Da $C^{(i)}$ für $i>1$ \NFolio{22}{78}nullten Grades in $x_1$ ist, enthält also der dem Ideal $\aideal=\aideal_1$ entsprechende Modul $\mathfrak A_1$ die Polynome $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$, und folglich ist $(C^{(i)})^{k_1}$ durch $\aideal_2$ teilbar; ebenso wird $(C^{(i)})^{k_1k_2}$ durch $\aideal_3$ teilbar, und schließlich $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ teilbar durch $\aideal_i$. Somit werden $\aideal_1,\ldots,\aideal_i$ \emph{vom Nullideal verschieden}, was auch für $i=1$ gilt. Sei jetzt $D^{(i)}(x)$ der größte gemeinsame Teiler aller Polynome aus $\aideal_i$, also nur dann von einem Grade $p_i>0$, wenn $\aideal_{i+1}$ gleich dem Nullideal wird. Nach der Definition von $D^{(i)}(x)$ kommt unter Berücksichtigung der Teilbarkeit von $\aideal_i$ durch $\aideal$:
\[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0;
\]
es wird also $d^{(i+1)}D^{(i)}$ ein von $x_1\ldots x_{i-1}$ freies Polynom aus $\mideal/\gideal_{i-1}$. Nun war aber $E^{(i)}(x)$ als höchster Elementarteiler von $\Mmod_{i-1}$ bzw. $\Mmod^*_{i-1}$ definiert (Satz II und \S 4) als größter gemeinsamer Teiler -- im Polynomsinn -- aller von $x_1\ldots x_{i-1}$ freien Polynome aus $\mideal/\gideal_{i-1}$. Somit wird $d^{(i+1)}D^{(i)}$, und wegen der Regularität von $E^{(i)}(x)$ in $x_i$, auch $D^{(i)}(x)$ \emph{durch} $E^{(i)}(x)$ \emph{teilbar}.

Dieselbe Überlegung läßt sich durchführen, wenn von vornherein die Transformation (12) mit (35) zusammengesetzt war, d. h. wenn die Unbestimmten $u_{\mu\nu}$ durch $w_{\mu\nu}$ ersetzt waren, was die Teilbarkeit von $H^{(i)}(z,x)$ durch das entsprechende $\bar E^{(i)}(z,x)$ ergibt. Da ebenso wie $D^{(i)}(x)$ und $H^{(i)}(z,x)$ auch $E^{(i)}(x)$ und $\bar E^{(i)}(z,x)$ und ebenso $R^{(i)}(x)$ und $\bar R^{(i)}(z,x)$ gegenseitig durch Spezialisierung auseinander hervorgehen, so müssen auch hier die Vielfachheitszahlen bei der Zerlegung in Linearfaktoren gegenseitig übereinstimmen. Berücksichtigt man noch, daß eine Potenz von $E^{(i)}(x)$ durch $R^{(i)}(x)$ teilbar ist, so kommt zusammenfassend:

\medskip
\noindent\textbf{Satz XIII.} \emph{Zerlegt man $R^{(i)}(x)$ in einem algebraischen Erweiterungskörper von $\mathsf{P}(u,x_{i+1}\ldots x_n)$ in Linearfaktoren $x_i-\bar x_i$, so läßt sich $\bar x_i$ auf eine und nur eine Art zu einem zusammengehörigen Wertsystem $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ ergänzen, das Nullstelle von $\mideal/\gideal_{i-1}$ und folglich von $\mideal$ wird. Die derart aus den Linearfaktoren von $R^{(i)}$ entspringenden, endlich vielen Nullstellen von $\mideal$ -- endlich viele nach Adjunktion von $x_{i+1}\ldots x_n$ -- werden zusammengefaßt durch die explizite Zerlegung:}
\begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation}
\emph{Diese Zerlegung bleibt wegen der Regularität von $\bar R^{(i)}(z,x)$ in $z_i$ erhalten, wenn die zu $\mathsf{P}(u)$ adjungierten $x_{i+1}\ldots x_n$ durch irgendwelche speziellen Wertsysteme $\bar x_{i+1}\ldots\bar x_n$ aus $\mathsf{P}(u)$ oder dem daraus abgeleiteten algebraisch-abgeschlossenen Körper ersetzt werden.}

Damit ist zugleich eine \emph{Trennung der Nullstellen von} $\mideal$ \emph{nach den einzelnen Faktoren der Resultantenform} durchgeführt; die Anzahl der zu $\mathsf{P}(u)$ adjungierten Unbestimmten $x$ wird auch als \emph{Dimension} des entsprechenden algebraischen Gebildes bezeichnet.

Faßt man in der Zerlegung von $\bar R^{(i)}(z,x)$ oder der entsprechenden von $R^{(i)}(x)$ \NFolio{22}{79}die in bezug auf $\mathsf{P}(u,x_{i+1}\ldots x_n)$ konjugierten Faktoren zusammen, die bei allgemeinem $\mathsf{P}$ ganz oder teilweise identisch sein können, so kommt eine Zerlegung von $R^{(i)}(x)$ in Potenzen von in bezug auf $\mathsf{P}(u,x_{i+1}\ldots x_n)$ irreduziblen Polynomen:
\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\]
Dieser Zerlegung entspricht nach Satz X eine Darstellung $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$, derart, daß $S^{(i)}_\mu(x)^{\beta_\mu}$ gleich der Norm von $\gideal_{i-1}$ nach dem Ideal $\fraks_\mu$ wird, bzw. gleich der Norm des Moduls $\Gmod_{i-1}$ nach dem $\fraks_\mu$ entsprechenden Modul. Damit ist also auch die \emph{Bedeutung der Exponenten} $\beta_\mu$ klargelegt; insbesondere wird -- unter $\gamma_\mu$ den Grad von $S^{(i)}_\mu$ verstanden -- die Multiplizität $\beta_\mu\gamma_\mu$ gleich der \emph{Anzahl der in bezug auf} $\mathsf{P}(u,x_{i+1}\ldots x_n)$ \emph{linear unabhängigen Restklassen von} $\gideal_{i-1}$ \emph{nach} $\fraks_\mu$.

Es sei noch kurz der spezielle Fall betrachtet, wo $\mathsf{P}$ von der Charakteristik Null ist. Spezialisiert man hier die $u_{\mu\nu}$ so zu Größen $\bar u_{\mu\nu}$ aus $\mathsf{P}$, daß die $n$ Determinanten $C^{(i)}(x)$ $(i=1,2,\ldots,n)$ jeweils in $x_i$ regulär bleiben\srcfn{19)}{Hentzelt nimmt von vornherein diese Spezialisierung für die $u_{\mu\nu}$ vor und muß deshalb auch zum Nachweis der Zerlegbarkeit von $H^{(i)}(z,x)$, bzw. $\bar R^{(i)}(z,x)$ in Linearfaktoren in $z$ \emph{und} $v$ viel kompliziertere Betrachtungen zu Hilfe nehmen. Die dabei auftretenden Exponenten brauchen nicht notwendig mit den obigen übereinzustimmen. (E. N.)}, so bleibt auch die Regularität von $R^{(i)}$ erhalten. Es wird $R^{(i)}$ und ebenso $\bar R^{(i)}(z,x)$ bei dieser Spezialisierung ein gemeinsamer Teiler aller $\rho$-reihigen Determinanten aus $\Mmod^*_{i-1}$, aber nicht notwendig der größte gemeinsame Teiler. Man kann aber die Spezialisierung immer so vornehmen, daß auch diese letztere Eigenschaft erhalten bleibt. Denn $\bar R^{(i)}(z,x)$ läßt sich -- wie die Existenz der Modulbasis zeigt -- auch charakterisieren als größter gemeinsamer Teiler von endlich vielen $\rho$-reihigen Determinanten aus $\Mmod^*_{i-1}$. Die Zerlegung des so spezialisierten $\bar R^{(i)}(z,x)$ ergibt sich dann einfach durch Ersetzen der $u_{\mu\nu}$ durch $\bar u_{\mu\nu}$ in (36), so daß die ganze Eliminationstheorie erhalten bleibt.

\begin{center}
(Eingegangen am 17.3.1922.)
\end{center}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}
\providecommand{\dd}{\mathrm d}
\providecommand{\D}{\Delta}
\providecommand{\Om}{\Omega}
\providecommand{\dx}{\dd x}
\providecommand{\dy}{\dd y}

\PaperStart{23}{1923}{Algebraische und Differentialinvarianten}\Example{11}\NFolio{23}{177}
\setcounter{footnote}{0}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923), S. 177--184
\end{center}

\begin{center}
{\Large\bfseries Algebraische und Differentialinvarianten.}\par
\vspace{0.45em}
Bericht nach dem Vortrag, Leipzig, 18. September 1922.\par
\vspace{1.0em}
Von \textsc{Emmy Noether} in Göttingen.
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

Wenn ich über die Entwicklung der algebraischen und Differentialinvarianten berichten soll, so möchte ich mich in beiden Gebieten auf die kritische Periode beschränken, die nach einer Bemerkung von \textsc{Hilbert} der naiven und formalen Periode folgt. Und diese kritische Periode ist für die algebraischen Invarianten charakterisiert durch den Namen \textsc{Hilbert} selbst, für die Differentialinvarianten durch den Namen \textsc{Riemann} --- oder in sachlicher Hinsicht: für die algebraischen Invarianten durch die arithmetischen Methoden der Algebra, die sich an diesen Fragestellungen im wesentlichen entwickelt haben und hier auch ihre ganze Schärfe zeigen konnten, für die Differentialinvarianten durch die Methoden der formalen Variationsrechnung. So möchte ich denn über die arithmetischen Methoden mit ihrer über den speziellen Gegenstand hinausgehenden Bedeutung berichten, während ich mich im zweiten Teil auf die Unterordnung der Differentialinvarianten unter die algebraischen beschränken kann, was gerade im Anschluß an die Methoden der Variationsrechnung geleistet wird.

\textbf{1.} Den \emph{algebraischen Invarianten} liegt bekanntlich die \emph{allgemeine lineare Gruppe} in $x_1,\ldots,x_n$ zugrunde:
\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{oder kurz:}\qquad x=S(x'),}
wo die $s_{ik}$ Unbestimmte bedeuten, $\D=|s_{ik}|$ also von Null verschieden ist. Sind nun $f(a,x)$, $g(b,x),\ldots$ Formen in $x$, von den Dimensionen $\alpha,\beta,\ldots$, mit Unbestimmten $a,b,\ldots$ als Koeffizienten, so entsteht vermöge (1) die \emph{induzierte Transformation} der $a,b,\ldots$; denn aus
\[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\]
ergibt sich, daß die $a',b',\ldots$ lineare homogene Funktionen der $a,b,\ldots$ werden, deren Koeffizienten von den Graden $\alpha,\beta,\ldots$ in den $s_{ik}$ sind:
\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .}
Unter einer \emph{Invariante} versteht man nun eine Invariante gegenüber den Transformationen (1) und (2); d.\,h. eine ganze rationale Funktion der Unbestimmten $a,b,\ldots,x,y,\ldots$ --- wo \NFolio{23}{178}auch $y=S(y')$ wird ---, die sich bei Anwendung der Transformationen bis auf einen Faktor, eine Potenz der Substitutionsdeterminante, reproduziert:
\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).}
Die Koeffizienten von $I$ können als rationale oder auch ganze rationale Zahlen vorausgesetzt werden, da jede Invariante mit Koeffizienten aus einem beliebigen Zahlkörper $P$ sich linear, mit Koeffizienten aus $P$, durch endlichviele solcher speziellen ausdrücken läßt. Ebenso bedeutet es keine Einschränkung, $I$ als einzeln homogen in jeder Reihe anzunehmen, da auch hier wieder jede Invariante sich als Summe von endlichvielen solcher speziellen zusammensetzen läßt.

Es sei bemerkt, daß durch die Forderung (3) umgekehrt wieder (1) und (2) rückbestimmt sind. Wie \textsc{Ostrowski} und \textsc{Schur} neuerdings gezeigt haben\footnote{A. \textsc{Ostrowski} und I. \textsc{Schur}, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922), und daran anschließende, noch nicht veröffentlichte Arbeiten von \textsc{Ostrowski}.}, lassen sich die induzierten Transformationen auch charakterisieren als Gesamtheit der in jeder einzelnen Reihe getrennten, linearen Transformationen, die --- von gewissen angebbaren Ausnahmen abgesehen --- eine beliebige, von den $x,y,\ldots$ freie Invariante $I$ gestattet.

Das Produkt zweier Invarianten wird wieder eine Invariante, die Summe aber dann und nur dann, wenn das Gewicht --- der Exponent $\varrho$ in (3) --- übereinstimmt. Beschränkt man sich aber auf Transformationen von der Determinante Eins, so wird auch eine beliebige Summe wieder eine Invariante und erschöpft auch alle Invarianten gegenüber der so eingeschränkten Gruppe. Man erhält also einen Integritätsbereich, und zwar einen \emph{homogenen Integritätsbereich}, d.\,h. einen Bereich, bei dem aus der Zugehörigkeit eines Polynoms die Zugehörigkeit der homogenen Bestandteile einzeln folgt --- was hier also wieder auf die einzeln homogenen Invarianten nach (3) zurückkommt.

Hier entsteht nun das fundamentale Problem, an dem sich die Invariantentheorie und die arithmetische Algebra überhaupt entwickelt hat: \emph{Ist dieser Integritätsbereich ein endlicher, d.\,h. besitzt er eine endliche Integritätsbasis $I_1,\ldots,I_k$ derart, daß jede Invariante sich ganz und rational durch $I_1,\ldots,I_k$ darstellen läßt, $I=G(I_1,\ldots,I_k)$.} Die \textsc{Hilbert}sche Lösung des Problems --- der \textsc{Gordan}sche Beweis für den binären Fall läßt wegen der unübersehbaren symbolischen Rechnungen eine Ausdehnung nicht zu, der \textsc{Mertens-Hilbert}sche wegen seiner Verwendung der Zerlegung einer binären Form in Linearformen --- beruht darauf, daß die Frage \NFolio{23}{179}der Integritätsbasis auf die der Idealbasis zurückgeführt wird. Ich möchte den Gedankengang hier kurz skizzieren, unter Betonung der arithmetischen Grundgedanken, und dann noch auf drei anschließende Fragenkreise eingehen: Wirkliche Bildung der Basis durch endlichviele Schritte, Endlichkeitsfragen bei Untergruppen, Endlichkeitsfragen unter Berücksichtigung der Ganzzahligkeit.

\textbf{2.} Ich erinnere an die \emph{Idealdefinition} bei (endlichen) algebraischen Zahlkörpern. Ein System $\ma$ von Zahlen des Körpers heißt Ideal, wenn
\PXXIIIitem{1}{$\ma$ dem Bereich $\mo$ aller ganzen Zahlen des Körpers angehört,}
\PXXIIIitem{2}{wenn neben $\alpha$ und $\beta$ auch die Differenz $\alpha-\beta$ zu $\ma$ gehört,}
\PXXIIIitem{3}{wenn neben $\alpha$ auch $\lambda\alpha$ zu $\ma$ gehört, unter $\lambda$ ein beliebiges Element aus $\mo$ verstanden.}
Und es gilt bekanntlich der Satz, daß jedes Ideal eine \emph{Idealbasis} besitzt, $\ma=(\alpha_1,\ldots,\alpha_k)$ wird; d.\,h. daß es endlichviele Elemente $\alpha_1,\ldots,\alpha_k$ aus $\ma$ gibt, derart, daß $\ma$ vermöge 2. und 3. aus $\alpha_1,\ldots,\alpha_k$ ableitbar wird; daß also $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ alle Elemente aus $\ma$ erschöpft.\footnote{Daß sich $k$ auf zwei herabdrücken läßt, kommt für das Folgende nicht in Betracht.}

Diese Idealdefinition beruht nur darauf, daß $\mo$ einen Integritätsbereich bildet; der Idealbegriff und ebenso der Begriff der Idealbasis bleibt also wörtlich erhalten, wenn $\mo$ durch einen beliebigen Integritätsbereich ersetzt wird.

Nun zerfällt der \textsc{Hilbert}sche Endlichkeitsbeweis in die drei Sätze:
\PXXIIIitem{1}{Im Bereich aller Polynome von $n$ Unbestimmten mit Koeffizienten aus einem Rationalitätsbereich gilt der Satz von der Idealbasis für jedes Ideal --- und folglich auch für jedes beliebige System $\mS$.}
\PXXIIIitem{2}{Ein homogener Integritätsbereich $\mJ$ aus Polynomen ist dann und nur dann ein endlicher, wenn in $\mJ$ der Satz von der Idealbasis gilt.}
\PXXIIIitem{3}{Für den Invariantenbereich $\mJ$ gilt der Satz von der Idealbasis in der verschärften Fassung, daß jede in bezug auf den Bereich aller Polynome gebildete Idealbasis zugleich Idealbasis in $\mJ$ ist, daß also neben}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{stets}\qquad
 I=i_1I_1+\cdots+i_kI_k
\]
erfüllt ist, wo die $A$ Polynome der $a,b,\ldots,x,y,\ldots$, die $i$ Invarianten bedeuten.

Dabei beruht der Beweis von 1. im Prinzip auf denselben Schlüssen wie im algebraischen Zahlkörper; die Existenz der Idealbasis ergibt sich beidemal als direkte Folge eines allgemeinen Satzes über Moduln aus \NFolio{23}{180}Linearformen.\footnote{Vgl. dazu meinen vergleichenden Bericht über die arithmetische Theorie der algebraischen Funktionen. Jahresber. 28 (1920), S. 187 und Anm. 2), S. 188.} Aus 1. folgt direkt die Existenz der Idealbasis für jeden endlichen Integritätsbereich aus Polynomen; daß für homogene Bereiche auch die Umkehrung gilt, ist leicht einzusehen. Nur bei 3. werden spezielle Eigenschaften der Invarianten benutzt; und zwar ergibt sich 3. bei \textsc{Hilbert} als Folgerung eines bekannten Satzes über den $\Omega$-Prozeß, während neuerdings E. \textsc{Fischer} gezeigt hat, daß 3. sich --- unter Zugrundelegung anderer allgemeiner Sätze --- schon aus der Eigenschaft der allgemeinen linearen Gruppe entnehmen läßt, neben jeder Transformation auch die dazu kontragrediente bzw. deren konjugiert-komplexe zu enthalten.\footnote{E. \textsc{Fischer}, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915, und Leipziger Vortrag.}

\textbf{3.} Die \emph{wirkliche Bildung der Basis} beruht auf einer weiteren arithmetischen Umformung des Endlichkeitsbegriffes durch Heranziehen der Theorie der \emph{Funktionenkörper}. Es gilt:
\PXXIIIitem{4}{Ein Integritätsbereich $\mJ$ aus Polynomen ist dann und nur dann ein endlicher, wenn in $\mJ$ ein endlicher Teilbereich $\mJ'$ enthalten ist, derart, daß $\mJ$ algebraisch ganz von $\mJ'$ abhängt; jede Integritätsbasis von $\mJ'$ wird dann durch ein Fundamentalsystem dieser algebraisch ganzen Größen zu einer Basis von $\mJ$ ergänzt.\footnote{\textsc{Hilbert} zeigt (Über die vollen Invariantensysteme, Math. Annalen 42 (1893), § 1 und 2), daß aus der vorausgesetzten Endlichkeit diese Tatsachen folgen; daß umgekehrt aus der algebraisch-ganzen Abhängigkeit die Endlichkeit folgt, ergibt sich aus der Existenz der Rationalbasis (E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), § 12).}}
Handelt es sich speziell, wie im Fall der Invarianten, um homogene Bereiche $\mJ$, für die der Satz von der Idealbasis in der schärferen Fassung 3. gilt, so ist ein solcher Bereich $\mJ'$ ableitbar aus irgendsolchen, stets existierenden endlichvielen Polynomen $I_1,\ldots,I_s$ als Integritätsbasis, aus deren Verschwinden das Verschwinden aller Polynome aus $\mJ$ folgt. Diese Tatsache gründet sich wieder auf einen allgemeinen Satz der Idealtheorie:
\PXXIIIitem{5}{Zu jedem Ideal $\ma$ aus Polynomen gehört eine ganze rationale Zahl $r$ derart, daß für jedes Ideal $\mb$, das in allen Nullstellen von $\ma$ verschwindet, $\mb^r$ durch $\ma$ teilbar wird.}

Im Fall der Invarianten läßt sich eine \emph{obere Grenze für die Gradzahlen} von $I_1,\ldots,I_s$, und somit auch für ihre Anzahl $s$ bestimmen, die allein von den Gradzahlen der zugrunde gelegten Grundformen abhängen. Und zwar werden an dieser Stelle wieder spezielle Eigenschaften der Invarianten \NFolio{23}{181}herangezogen; es handelt sich um den Satz, daß ein zahlenmäßig spezialisiertes Grundformensystem dann und nur dann eine von Null verschiedene Invariante besitzt, wenn $\D=|s_{ik}|$ algebraisch ganz von den transformierten Koeffizienten abhängt.

Aus dieser oberen Grenze hat K. \textsc{Hentzelt}\footnote{Ich werde die Arbeit demnächst aus dem Nachlaß herausgeben.} eine \emph{obere Grenze für die Gradzahlen der Invarianten der Integritätsbasis} bestimmt, die wieder nur von den Gradzahlen der Grundformen abhängt. Und zwar gelingt ihm das dadurch, daß er für den \emph{Exponenten} $r$ in 5. eine \emph{obere Grenze} angibt, die allein abhängt von der Anzahl und dem Höchstgrad der Polynome einer Idealbasis von $\ma$, unabhängig von den Koeffizienten dieser Polynome ist; und die sich aus den angegebenen Zahlen in endlichvielen Schritten berechnen läßt. Prinzipiell ist damit das aufgestellte Problem vollständig erledigt; allerdings ist die angegebene Schranke reichlich hoch; so kommt man etwa bei einer ternären quadratischen Form, wo die Diskriminante, also eine Invariante 3. Grades, schon die Basis aller von den $x$ freien Invarianten bildet, nach \textsc{Hilbert} und \textsc{Hentzelt} hoch in die Millionen.

\textbf{4.} In der Endlichkeitsfrage der Invarianten von \emph{Untergruppen} der allgemeinen linearen Gruppe ist man erst zu Teilresultaten vorgedrungen. Die Methode beruht fast ausschließlich darauf, nach dem von \textsc{Study} für die orthogonale Gruppe eingeschlagenen Verfahren, die Invarianten von Untergruppen auf Simultaninvarianten der allgemeinen linearen Gruppe zurückzuführen. Das haben \textsc{Weitzenböck} für Bewegungsinvarianten und affine Invarianten, \textsc{Deruyts} für Semiinvarianten und Schiebungsinvarianten durchgeführt\footnote{Für Literaturangaben vgl. den Encyklopädieartikel von \textsc{Weitzenböck} zur Invariantentheorie; III E 1.}; die Frage nach der Tragweite dieser Methode ist noch unentschieden. Die am Schlusse von 2. erwähnte \textsc{Fischer}sche Bemerkung löst ebenfalls das Endlichkeitsproblem für eine Reihe von Untergruppen; insbesondere ist damit für die orthogonale Gruppe der einfachste Beweis geliefert. Das Beispiel der Semiinvarianten zeigt aber --- worauf \textsc{Fischer} neuerdings hingewiesen hat\footnote{Leipziger Vortrag und Math. Zeitschrift.} --- daß bei Untergruppen trotz Endlichkeit die schärfere Fassung 3. für die Idealbasis nicht erfüllt zu sein braucht.

Die hier vorliegende Endlichkeitsfrage im Sinn der Körpertheorie gefaßt, führt zu der \textsc{Hilbert}schen Fragestellung der \emph{relativ-ganzen Funktionen}, d.\,h. zu der Frage, ob solche Integritätsbereiche, die aus der Gesamtheit der Polynome eines Körpers rationaler Funktionen bestehen, stets endliche seien. In dieser Richtung liegt die --- elementar beweisbare --- \NFolio{23}{182}Tatsache, daß für die Invarianten endlicher Gruppen eine ausgezeichnete Integritätsbasis direkt angebbar ist --- das System der Koeffizienten der Galoischen Resolvente.\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} Auch die Frage, ob der Endlichkeitssatz der Invarianten sich in bezug auf \emph{Ganzzahligkeit} verschärfen läßt, ist allgemein noch nicht erledigt. Zwar gilt der Satz von der Idealbasis, wie \textsc{Hilbert} gezeigt hat, auch für den Bereich aller ganzzahligen Polynome; und ebenso bleibt der Zusammenhang 2. zwischen Idealbasis und Integritätsbasis erhalten\footnote{Aus diesem Zusammenhang folgt insbesondere, daß für alle endlichen Integritätsbereiche die Zerlegungssätze der allgemeinen Idealtheorie gelten, wie ich sie Math. Ann. 83 (1921) entwickelt habe.}; aber der Beweis für die --- nicht notwendige --- verschärfte Fassung 3. versagt. Für den Fall der \emph{binären Invarianten} läßt die \emph{ganzzahlige Endlichkeit} sich beweisen\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.}; der Beweis, der eine Ganzzahligkeitsverschärfung des binären \textsc{Mertens-Hilbert}schen Endlichkeitsbeweises darstellt, benützt aber neben dem Satz von der ganzzahligen Idealbasis auch die Zerlegung der binären Formen in Linearformen und läßt somit eine Übertragung auf mehr Unbestimmte nicht zu. Dagegen ergibt sich auf ähnlichen Grundlagen die \emph{ganzzahlige Endlichkeit} für die \emph{Invarianten endlicher Gruppen}, als Verschärfung des oben erwähnten Beweises, wobei allerdings jetzt wieder nur ein Existenzbeweis und keine wirkliche Angabe der Basis entsteht.\footnote{§ 4 der unter 11) zitierten Arbeit.} Auch hier wird wohl nur eine weitere Fortentwicklung der Theorie der Funktionenkörper und der allgemeinen Idealtheorie zum Ziele führen.

\textbf{6.} Ich gehe jetzt auf die \emph{Differentialinvarianten} und die in der Einleitung aufgeworfene Fragestellung ihrer Zurückführung auf die Theorie der algebraischen Invarianten über.\par Die zugrunde gelegte Gruppe ist hier bekanntlich vermöge $x_i=x_i(y)$ definiert als:
\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .}
Um zu den durch (4) induzierten Transformationen überzugehen, kann man eine beliebige Funktion $f(x,d x)=g(y,d y)$ zugrunde legen; indem man die Invarianz von $\delta f,\delta^2f,\ldots$ gegenüber (4) verlangt, erhält man die Transformationen für die Ableitungen von $f$ nach $x$ und $d x$. Beschränkt man sich etwa auf in den $d x$ homogene Formen:
\[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\]
so werden die $a'$ linear in den $a$, die $\frac{\partial a'}{\partial y}$ linear in den $a$ \NFolio{23}{183}und $\frac{\partial a}{\partial x}$, \ldots:
\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right),\ldots}
und es handelt sich um Invarianz gegenüber den Transformationen (4) und (5). Dabei sind alle auftretenden Größen
$
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$
als Unbestimmte zu betrachten, die Determinante der einzelnen Transformationen ist also sicher von Null verschieden. Erst bei der Anwendung der formal fertigen Theorie auf spezielle Funktionen tritt die Frage der Beschränkung auf solche Funktionen auf, daß die Transformationen in einem gewissen Gebiet eindeutig umkehrbar bleiben, und daß eine genügende Anzahl von Differentialquotienten existiert, ganz entsprechend wie im algebraischen Fall bei zahlenmäßiger Spezialisierung die Determinante $|s_{ik}|$ von Null verschieden vorausgesetzt werden muß.

Bei dieser Betrachtung aller auftretenden Argumente als Unbestimmte handelt es sich also um eine spezielle, den gewöhnlichen algebraischen Methoden nicht direkt zugängliche lineare Gruppe, bei der die Transformationen von $d x$ und $a'=A_0(a)$ mit (1) und der induzierten (2) übereinstimmen. Es entsteht die Frage, ob etwa allgemein durch \emph{Einführung neuer Argumente} sich die Transformationen (4) und (5) auf die allgemeine lineare Gruppe (1) und die dadurch \emph{induzierten Transformationen} (2) \emph{zurückführen} lassen.

Dies ist in der Tat der Fall; die höheren Differentiale $d^2x,\ d\delta x\ldots$ sind zu ersetzen durch die Lagrangeschen Ableitungen, die aus dem zu $f(x,d x)$ gehörigen Variationsproblem entspringen, und durch weitere, durch Polarenbildung daraus entstehende Verbindungen (Übertragungen nach \textsc{Weyl} und \textsc{Schouten}), die alle zu den $d x$ kogredient sind, deren Transformation also durch die allgemeine lineare Gruppe (1) gegeben ist. Die $\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$ (oder allgemeiner die Ableitungen des homogen angenommenen $f$ nach $x$ und $d x$) aber sind zu ersetzen durch die Koeffizienten gewisser aus den \glqq{}Normalformen der höheren Variationen\grqq{} durch die oben angegebene Elimination der $d^2x,\ d\delta x\ldots$ entspringenden Formen und ihrer \glqq{}kovarianten Ableitungen\grqq{}
\[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\]
und da die $[\Omega_i^{(k)}]$ Invarianten gegenüber (4) und (5) sind, die nur von den $d x$ und $\delta x$ abhängen, genügen diese Koeffizienten den algebraisch induzierten Transformationen (2).\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten. 1918.} Durch diesen \emph{Reduktionssatz} \NFolio{23}{184}ist die Theorie der Differentialinvarianten der algebraischen Invariantentheorie untergeordnet.

Die Reihe der $[\Omega_i]$ bricht mit $[\Omega_\alpha]$ ab, wenn $f(x,d x)$ eine homogene Form $\alpha$-ter Dimension der $d x$ wird. Für quadratische Formen wird $[\Omega_2]$ identisch mit der \textsc{Riemann}schen Krümmungsform, und der hier angegebene Bildungsprozeß ist genau der von \textsc{Riemann} in der lateinischen Preisarbeit angegebene, den unabhängig davon im Anschluß an den \textsc{Riemann}schen Habilitationsvortrag auch \textsc{Lipschitz} entwickelt hat.\footnote{Vgl. auch meine Darstellung von \textsc{Riemann} und \textsc{Lipschitz} in Nr. 28 des zweiten Teils des unter 7) erwähnten Encyklopädieartikels von \textsc{Weitzenböck}.} Der Beweis des Reduktionssatzes, den \textsc{Christoffel} und \textsc{Ricci} für quadratische Differentialformen rechnerisch geführt hatten, beruht auf der Einführung der \glqq{}\textsc{Riemann}schen Normalkoordinaten\grqq{}, welche die von einem Punkt ausgehenden Extremalen in Gerade transformieren; da dadurch einer beliebigen Transformation der $x$ eine lineare Transformation der Normalkoordinaten entspricht, bedingen diese den Übergang zu der allgemeinen linearen Gruppe.

Es entsteht die Frage, ob auch ein solcher Reduktionssatz besteht, wenn nach dem Vorgang von \textsc{Weyl} und \textsc{Schouten} zur Definition der Gruppe kein Variationsproblem, sondern nur eine \emph{Übertragung} zugrunde gelegt wird; d.\,h. wenn entsprechend den Lagrangeschen Ableitungen Ausdrücke $\psi_i(d\delta x,d x,\delta x)$ aufgestellt werden, durch welche die Elimination der höheren Differentiale erreicht wird, wobei in Analogie mit den quadratischen Differentialformen die an sich unnötige Beschränkung zugefügt wird, daß die $\psi_i$ linear in den $d x$ sein sollen (bei beliebigem homogenen $f(x,d x)$ werden die polarisierten Lagrangeschen Ableitungen nur homogen erster Ordnung in $d x$). Durch die Forderung der Kogredienz der $\psi$ zu den $d x$ wird die Transformation ihrer Koeffizienten induziert und damit in Analogie zu (5) die Gruppe festgelegt. Für Invarianten der niedrigsten Ordnungen hat \textsc{Weitzenböck} im \textsc{Weyl}schen Fall den Reduktionssatz rechnerisch bestätigt; ein allgemeiner Ansatz fehlt noch.\footnote{Vgl. hierzu: \textsc{Weyl}, Raum, Zeit, Materie; \textsc{Schouten}, Math. Zeitschr. 13 (1922); \textsc{Weitzenböck}, Sitzungsber. d. Wiener Akademie, 1920 u. 1921.}

\begin{center}
(Eingegangen am 26. 10. 22.)
\end{center}
\endgroup

\PaperStart{24}{1923}{Eliminationstheorie und allgemeine Idealtheorie}\NFolio{24}{229}
\setcounter{footnote}{0}

\relax
\begin{center}
Math. Ann. 90 (1923), S. 229--261\\[0.9em]
{\Large\bfseries Eliminationstheorie und allgemeine Idealtheorie.}\\[1.0em]
Von\\[0.45em]
Emmy Noether in Göttingen\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

Es handelt sich im folgenden um eine Einordnung der Eliminationstheorie -- in der arithmetischen Fassung, die ich der Hentzeltschen Darstellung gegeben habe\footnote{Hentzelt, Kurt: Zur Theorie der Polynomideale und Resultanten. Bearbeitet von E. Noether. Math. Ann. 88 (1922), S. 53--79; zitiert H.-N.} und die sich als eine Idealtheorie im Polynombereich bezeichnen läßt -- in die allgemeine Idealtheorie\footnote{Noether, E.: Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), S. 24--66; zitiert Idealtheorie.}, zugleich um eine Neubegründung der auf die Nullstellen bezüglichen Teile. Die Grundbegriffe beider Theorien sind in § 1 kurz zusammengestellt, ebenso die der Körpertheorie\footnote{Steinitz, E.: Algebraische Theorie der Körper, J. f. M. 137 (1910), S. 167--309; zitiert Steinitz.}, so daß ich mich hier darauf beziehen kann.

Einordnung und Neubegründung gruppieren sich um vier Fragestellungen: Arithmetische Fassung des Dimensionsbegriffes; Theorie der Nullstellen; Zusammenhang der Zerlegungssätze für Normen und Elementarteiler mit denen der allgemeinen Idealtheorie; Charakterisierung der Primideale und \protect\Example{81}Primärideale durch Norm und Elementarteilerform.

Die arithmetische Fassung des \emph{Dimensionsbegriffes} (§ 4) geschieht durch Ketten von Primidealen, das arithmetische Äquivalent dafür, daß es auf Flächen Kurven, auf Kurven Punkte gibt. Diese arithmetische Fassung, die mit der Parameterdefinition der Eliminationstheorie als identisch nachgewiesen wird, läßt sich mit leichter Modifikation auf beliebige Ringbereiche übertragen und gibt dort zusammen mit der Übertragung gewisser Teile der übrigen Fragestellungen eine genaue Einsicht in den Aufbau der Ideale, wie ich an anderer Stelle zeigen werde.

Die Frage der \emph{Nullstellen} wird bei H.-N. wie üblich für das gegebene Ideal direkt in Angriff genommen, und zwar durch Zurückgehen auf sukzessive \NFolio{24}{230}Elimination, wobei der Charakter des Verifizierens nicht ganz vermieden wird. Im Gegensatz dazu steht der für Polynome einer Veränderlichen stets begangene Weg; man stellt das gegebene Polynom als Produkt von Potenzen von Primfunktionen (Primärfunktionen) dar und konstruiert für jede einzelne Primfunktion den Nullstellenkörper als einen dem Restklassenkörper isomorphen Körper. Der Grad der Primfunktion gibt den Grad dieses Körpers; der Grad der Primärfunktion aber, deren Nullstellen mit denen der Primfunktion übereinstimmen, gibt den Grad des Ringes der Restklassen nach dieser Primärfunktion. Geht man bei jeder Primfunktion zum Galoisschen Körper über, so kommt die Zerlegung in Linearfaktoren; und damit ist für das ursprünglich gegebene Polynom die Frage der Nullstellen, Zerlegung in Linearfaktoren und Multiplizität erledigt. Ganz entsprechend wird hier (§ 3) das System der Restklassen nach einem Primideal durch Quotientenbildung zum Restklassenkörper erweitert und ein dazu isomorpher Nullstellenkörper konstruiert. Dieser Nullstellenkörper enthält einen durch Adjunktion von Unbestimmten -- etwa $x_{i+1},\ldots,x_n$ -- erzeugten Teilkörper; der Grad der Norm gibt den Grad in bezug auf diesen Teilkörper; zugleich ergibt sich durch Übergang zum Galoisschen Körper die Zerlegung der Elementarteilerform und damit der Norm in Linearfaktoren. Für das zugehörige Primärideal aber sind die Nullstellen die gleichen; die Zerlegung ist ebenfalls mitgegeben, da die Norm eine Potenz der Elementarteilerform des Primideals wird (§ 2); der Grad der Norm gibt den Grad des Ringes der Restklassen nach dem Primärideal in bezug auf den aus den Unbestimmten abgeleiteten Teilkörper.

Damit ist aber die Frage der Nullstellen eines beliebigen Ideals zurückgeführt auf den \emph{Zusammenhang der Zerlegungssätze für Normen und Elementarteiler mit denen der allgemeinen Idealtheorie} (§ 5). Der Tatsache, daß die Nullstellen des Ideals sich aus denen seiner einzelnen zugehörigen Primideale zusammensetzen, entspricht die Zerlegung der Norm in größte primäre Faktoren, die gleich Potenzen der Elementarteilerform der einzelnen zugehörigen Primideale werden\footnote{Dieses Parallelgehen der Eliminationstheorie mit der allgemeinen Idealtheorie ist bei der Kroneckerschen Eliminationstheorie nicht erfüllt; vgl. dazu H.-N., Anm. 4).}; damit ist die Zerlegung in Linearfaktoren für die Norm allgemein geleistet. Die Multiplizität aber findet bei H.-N. ihre Deutung vermöge der Grundideale und ihrer Komponenten; es wird der Grad eines größten primären Faktors der Norm gleich der Anzahl linear unabhängiger Restklassen -- bei Adjunktion von $x_{i+1},\ldots,x_n$ -- des Grundideals $(i-1)$-ter Stufe nach einer Komponente des Grundideals $i$-ter Stufe. Nun wird das Grundideal $(i-1)$-ter Stufe als \NFolio{24}{231}identisch nachgewiesen mit der isolierten Komponente der Zerlegung, die eindeutig definiert ist durch alle Primideale von höherer als der $(n-i)$-ten Dimension; eine Komponente des Grundideals $i$-ter Stufe aber als identisch mit der isolierten Komponente der Zerlegung, die definiert ist durch das dem Faktor der Norm entsprechende Primideal und alle Primideale höherer Dimension. Und der Grad des entsprechenden Faktors der Norm wird -- bei Adjunktion von $x_{i+1},\ldots,x_n$ -- gleich dem Grad desjenigen Teilringes der Restklassen dieser Komponente, der nur aus Klassen des Grundideals $(i-1)$-ter Stufe besteht.

Die \emph{Charakterisierung der Primideale und eigentlichen Primärideale} (§ 6) ergibt sich als direkte Folgerung der Betrachtung der Restklassenkörper. Ist der ursprüngliche Koeffizientenbereich ein vollkommener Körper, so entsprechen den Primidealen als Norm und Elementarteilerform Primfunktionen, den eigentlichen Primäridealen eigentliche Primärfunktionen, und umgekehrt. Bei unvollkommenem Körper als Koeffizientenbereich lassen sich nur Bedingungen angeben, die entweder notwendig oder hinreichend sind; es kann, wie an Beispielen gezeigt wird, die Norm eines Primideals eigentlich primär werden, die Elementarteilerform eines eigentlichen Primärideals eine Primfunktion. Genauer wird hier bei Charakteristik $p$ die Norm eines Primideals die $p^g$-te Potenz ($g\geqq0$) seiner Elementarteilerform; während bei eigentlichen Primäridealen, deren Elementarteilerform eine Primfunktion ist, die Norm eine beliebige Potenz werden kann, wie wieder Beispiele zeigen. Es werden schließlich noch \emph{absolute Primideale} betrachtet (§ 7), d. h. solche, die Primideale bleiben bei Erweiterung des Koeffizientenbereiches zu einem algebraisch abgeschlossenen Körper. Bei absoluten Primidealen mit Koeffizienten aus einem (endlichen) algebraischen Zahlkörper führt die Charakterisierung zur Übertragung eines zuerst von A. Ostrowski für absolute Primfunktionen aufgestellten Satzes: Es bleibt die Eigenschaft, Primideal zu sein, erhalten modulo jedes Primideals des Zahlkörpers, höchstens mit endlich vielen Ausnahmen.

Es sei noch auf die Analogie der letzten Fragestellung mit der Idealtheorie in algebraischen Zahlkörpern hingewiesen. Als Elementarteilerform eines solchen Ideals ist die kleinste durch das Ideal teilbare ganze rationale Zahl aufzufassen (Anm.~$^{10)}$), die also für ein Primideal stets Primzahl wird, während umgekehrt ein Ideal Primideal wird, sobald seine Norm Primzahl ist; auch die Beweise laufen ganz parallel. Die oben angeführten Beispiele zeigen also, daß bei unvollkommenem Körper das Analogon zu Primidealen höheren Grades und zu Verzweigungsidealen auftritt, während es bei vollkommenem Körper nur Primideale ersten Grades und keine Verzweigungsideale gibt.

\subsection*{§ 1. Grundbegriffe der Eliminationstheorie, allgemeinen Idealtheorie und Körpertheorie}

1. \srcspaced{Der Bereich.} Es bezeichne $\bar{\mathfrak{J}}$ \NFolio{24}{232}den Integritätsbereich aller Polynome in $y_1,\ldots,y_n$ mit Koeffizienten aus einem abstrakt definierten Körper $\mathsf{P}$. Die $y$ seien einer Transformation mit Unbestimmten $u_{\mu\nu}$ als Koeffizienten unterworfen\footnote{Die Transformation ist im Hinblick auf § 3 usw. etwas allgemeiner als bei H.-N., wodurch alle dortigen Resultate um so mehr erhalten bleiben.}:
\srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n}
mit der Umkehrung
\srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,}
und die $u_{\mu\nu}$ oder -- was wegen der gegenseitig rationalen Ausdrückbarkeit damit gleichbedeutend ist -- die $t_{\mu\nu}$ zu $\mathsf{P}$ adjungiert, so daß der Koeffizientenbereich $\mathsf{P}(u)=\mathsf{P}(t)$ entsteht; $\mathfrak{J}$ bezeichne den Integritätsbereich aller Polynome in $x_1,\ldots,x_n$ mit Koeffizienten aus $\mathsf{P}(u)$. Die Bereiche $\mathfrak{J}$ und $\bar{\mathfrak{J}}$ liegen der Eliminationstheorie zugrunde; es werden Ideale $\fraka,\frakb,\ldots$ in $\mathfrak{J}$ und $\bar{\fraka},\bar{\frakb},\ldots$ in $\bar{\mathfrak{J}}$ betrachtet. Ein Ideal in einem beliebigen Ring ist dabei wie üblich dadurch definiert, daß es neben $\alpha$ und $\beta$ auch $\alpha-\beta$ enthält, neben $\alpha$ auch $\lambda\alpha$, unter $\lambda$ ein beliebiges Ringelement verstanden; $\frako$ bedeute stets das aus allen Elementen bestehende Einheitsideal.

2. \srcspaced{Transformierte Ideale.} Ein Ideal $\frakm$ in $\mathfrak{J}$ heißt transformiert, wenn es aus einem Ideal $\barfrakm$ in $\bar{\mathfrak{J}}$ vermöge (1) bei Adjunktion der $u_{\mu\nu}$ oder $t_{\mu\nu}$ entsteht. $\frakm$ besteht also, wenn $\bar f(y)$ oder $\bar g(y)$ alle Polynome aus $\barfrakm$ durchlaufen, aus allen linearen Verbindungen
\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\]
oder auch
\[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\]
hierin sind insbesondere alle $f_\lambda(x)=\bar f_\lambda(y)$ enthalten, oder, was auf dasselbe hinauskommt, alle $g_\lambda(x)=\bar g_\lambda(y)$. Da $f(x)$ bzw. $g(x)$ nur bis auf Größen aus $\mathsf{P}(u)=\mathsf{P}(t)$ festgelegt sind, dürfen die $U_\lambda,T_\lambda$ ohne Beschränkung der Allgemeinheit als Potenzprodukte der $u$ bzw. $t$ angenommen werden. $f(x),g(x)$ gehen wieder in Polynome aus $\frakm$ über, wenn $U,T$ durch irgendwelche anderen Potenzprodukte ersetzt werden, also insbesondere durch Vertauschen der Spalten von (1) bzw. der Zeilen von (1'); somit enthält $\frakm$ neben irgendeinem Polynom auch alle durch Vertauschung der $x$ daraus entstehenden, sofern nur in den von $u$ bzw. $t$ abhängenden \NFolio{24}{233}Koeffizienten die entsprechenden Vertauschungen vorgenommen werden. Alle im folgenden auftretenden Ideale sollen -- wenn nicht ausdrücklich das Gegenteil bemerkt ist -- als transformiert angenommen werden. Nichttransformierte Ideale gehen durch Zusammensetzen von (1) mit $x_i=v_{i1}z_1+\cdots+v_{in}z_n$ in transformierte im Polynombereich der $z$ mit Koeffizienten aus $\mathsf{P}(u,v)$ über, während dieses Zusammensetzen bei transformierten Idealen nur auf ein Ersetzen der $u_{\mu\nu}$ durch bilineare Verbindungen der $u,v$ herauskommt.

3. \srcspaced{Bezeichnung.} Unter $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ seien durchweg Polynome in $\mathfrak{J}$ verstanden, die von $x_1,\ldots,x_{i-1}$ frei sind.

4. \srcspaced{Grundideale.} Jedem Ideal $\frakm$ sind $n$ Grundideale $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$ zugeordnet durch die Festsetzung: Das Grundideal $(i-1)$-ter Stufe $\frakg_{i-1}$ enthält alle und nur die Polynome $G(x)$, für die es ein -- im allgemeinen mit $G(x)$ sich änderndes -- Polynom $b^{(i)}\ne 0$ gibt, derart, daß $b^{(i)}G(x)\equiv0(\frakm)$ wird. Aus der Existenz der Idealbasis folgt daraus auch die Existenz mindestens eines für alle $G(x)$ festen $B^{(i)}$, so daß also
{\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 \tag{2}
\end{equation}}
wird. Die Grundideale transformierter Ideale werden selbst transformierte Ideale (H.-N. Satz VI). Das Grundideal $i$-ter Stufe $\frakg_i$ ist auch definiert als das Ideal, in das $\frakm$ bei Adjunktion von $x_{i+1},\ldots,x_n$ zu $\mathsf{P}(u)$ übergeht, wenn man sich -- was dann keine Beschränkung der Allgemeinheit bedeutet -- auf in $x_{i+1},\ldots,x_n$ ganze Polynome beschränkt; $\frakg_0$ wird stets gleich dem Einheitsideal $\frako$.

5. \srcspaced{Moduldarstellung der Ideale, Elementarteiler und Einzelnormen.} Faßt man jedes Polynom $f(x)$ auf als Linearform in den Potenzprodukten $\xi$ von $x_1,\ldots,x_{i-1}$, mit Polynomen $a^{(i)}$ als Koeffizienten, so geht das Ideal $\frakm$ über in einen Modul $\frakM_{i-1}$ aus Linearformen in bezug auf den Bereich der $a^{(i)}$; d. h. $\frakM_{i-1}$ enthält neben irgend zwei Linearformen auch ihre Differenz, neben einer Linearform $l(\xi)$ auch $a^{(i)}l(\xi)$ bei beliebigem $a^{(i)}$. Als Grundmodul eines solchen Moduls $\frakM$ wird die Gesamtheit der Linearformen $g(\xi)$ bezeichnet, für die $b^{(i)}g(\xi)\equiv0(\frakM)$, $b^{(i)}\ne0$ wird; das Grundideal $\frakg_{i-1}$ geht also bei der Moduldarstellung in den Grundmodul $\frakG_{i-1}$ von $\frakM_{i-1}$ über. $\frakM_{i-1}$ und $\frakG_{i-1}$ hängen von unendlich vielen Unbestimmten $\xi$ ab, derart, daß in jeder einzelnen Linearform nur endlich viele dieser Unbestimmten auftreten. $\frakM_{i-1}$ hat die charakteristische Eigenschaft, bei Adjunktion von $x_{i+1},\ldots,x_n$ zu $\mathsf{P}(u)$ nur \emph{endlich viele von der Einheit verschiedene Elementarteiler} zu besitzen; d. h. $\frakG_{i-1}$ und $\frakM_{i-1}$ lassen bei dieser Adjunktion eine Basisdarstellung zu -- unter $\zeta$ neue Unbestimmte verstanden, die mit den $\xi$ durch umkehrbar lineare, in $x_i$ ganze Transformation zusammenhängen, derart, daß in $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}nur jeweils endlich viele dieser Unbestimmten auftreten --
{\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}}
wo jedes $E_\mu^{(i)}$ im vorangehenden aufgeht (H.-N. (24) und (28)).

Der \emph{höchste Elementarteiler} $E^{(i)}$ ist auch definiert als größter gemeinsamer Teiler -- im Polynomsinn -- aller in (2) auftretenden $B^{(i)}$; er kann als ganz und primitiv in $x_{i+1},\ldots,x_n$ angenommen werden und wird dann regulär in $x_i$, d. h. $E^{(i)}$ enthält den Term $x_i^\lambda$ mit von Null verschiedenem Koeffizienten, wenn es vom Grade $\lambda$ in den $x$ ist.

Das Produkt $R^{(i)}$ aller in (3) auftretenden Elementarteiler wird als Norm von $\frakG_{i-1}$ nach $\frakM_{i-1}$ oder auch als \emph{Einzelnorm} des Ideals $\frakm$ bezeichnet; in Zeichen und unter Berücksichtigung, daß $\frakm$ bei der Adjunktion von $x_{i+1},\ldots,x_n$ in $\frakg_i$ übergeht:
\begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*}
Wie (3) zeigt, wird $R^{(i)}$ bei Adjunktion von $x_{i+1},\ldots,x_n$ gleich der Determinante der Übergangssubstitution von $\frakG_{i-1}$ nach $\frakM_{i-1}$, und der Grad von $R^{(i)}$ gibt die Anzahl der in bezug auf $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ linear unabhängigen Restklassen von $\frakG_{i-1}$ nach $\frakM_{i-1}$, also von $\frakg_{i-1}$ nach $\frakg_i$ an; $R^{(i)}$ kann als ganz und primitiv in $x_{i+1},\ldots,x_n$ angenommen werden und wird dann regulär in $x_i$. $R^{(i)}$ läßt sich berechnen als größter gemeinsamer Teiler -- im Polynomsinn -- aller $\varrho$-reihigen Determinanten irgendeines stets existierenden Moduls $\frakM^*_{i-1}$ vom Range $\varrho$ von der Eigenschaft, daß das Restklassensystem $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ isomorph wird zu $\frakG_{i-1}\mid\frakM_{i-1}$, unter $\frakG^*_{i-1}$ den Grundmodul von $\frakM^*_{i-1}$ verstanden (H.-N. Satz VII und § 5).

6. \srcspaced{Elementarteilerform und Norm (Resultantenform) der Ideale.} Das Produkt $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ aller höchsten Elementarteiler wird als \emph{Elementarteilerform}, das Produkt $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ aller Einzelnormen als \emph{Norm} (Resultantenform)\footnote{Bei H.-N. wird nur die Bezeichnung Resultantenform gebraucht; die Bezeichnung Norm entspricht den arithmetischen Eigenschaften.} von $\frakm$ bezeichnet. Elementarteilerform und Norm werden durch das Ideal teilbar; die Norm wird durch die Elementarteilerform, eine Potenz der letzteren durch die Norm teilbar. Allgemeiner gilt noch:
{\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm)\quad\text{und folglich}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{(H.-N. Satz VIII),} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}}
und weiter: Ist $\frakm$ teilbar durch $\frakn$, und stimmen die Normen $R_\frakm$ und $R_\frakn$ überein, so \emph{stimmen auch die Ideale $\frakm$ und $\frakn$ überein} (H.-N. Satz IX). Beachtet man, daß für einen Teiler von $\frakm$ aus dem Übereinstimmen von $R^{(1)},R^{(2)},\ldots$ das Übereinstimmen der Grundideale $\frakg_1,\frakg_2,\ldots$ folgt und daß \NFolio{24}{235}stets $\frakg_0=\frako$ ist, so kommt ganz entsprechend: Ist $\frakn$ ein \emph{echter Teiler} von $\frakm$, so wird die erste Einzelnorm von $\frakn$, die von der entsprechenden von $\frakm$ verschieden ist, ein \emph{echter Teiler}\footnote{Dagegen können spätere Faktoren von $R_\frakn$ Vielfache der entsprechenden Faktoren von $R_\frakm$ werden; z. B. immer, wenn $\frakm$ Primideal ist und $\frakn$ nicht das Einheitsideal.}. \emph{Enthält $\frakm$ ein Polynom $G^{(i)}\ne0$}, so werden nach Definition $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ gleich dem \emph{Einheitsideal}; und somit werden $R^{(1)},\ldots,R^{(i-1)}$ nach der in 5. angegebenen Eigenschaft der Einzelnormen, die Anzahl linear unabhängiger Restklassen zu bestimmen, gleich der \emph{Einheit}; folglich werden auch $E^{(1)},\ldots,E^{(i-1)}$ gleich der \emph{Einheit}.

7. \srcspaced{Zerlegung der Einzelnormen und Elementarteiler; Komponenten der Grundideale.} Unter einer Primfunktion wird ein in bezug auf $\mathsf{P}(u)$ irreduzibles Polynom verstanden, unter Primärfunktion die Potenz einer Primfunktion; eine eigentliche Primärfunktion ist eine solche, die nicht zugleich Primfunktion ist, wo es sich also um höhere als erste Potenz handelt. Eine Zerlegung eines Polynoms in größte primäre Faktoren ist eine solche, wo jeder Faktor Primärfunktion ist, das Produkt irgend zweier Faktoren aber nicht mehr primär\footnote{Die Definition von Primfunktion und Primärfunktion ließe sich auch in genauer Analogie mit 11. fassen, indem man nur das Wort Ideal durch Polynom ersetzt. Die größten primären Faktoren sind das Analogon zu den größten primären Komponenten der Zerlegung in 12.}. Der Zerlegung der Einzelnorm $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ in größte primäre Faktoren $Q_\lambda^{(i)}$ entspricht eine Darstellung von $\frakg_i$ als kleinstes gemeinsames Vielfaches
$
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha]
$,
derart, daß $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$ wird; $\frakr_\lambda$ besitzt dabei $\frakg_{i-1}$ als Grundideal $(i-1)$-ter Stufe, und stimmt mit seinem Grundideal $i$-ter Stufe überein; die $\frakr_\lambda$ werden als die \emph{Komponenten der Grundideale} bezeichnet. Der höchste Elementarteiler von $\frakr_\lambda$ wird gleich dem größten gemeinsamen Teiler -- im Polynomsinn -- von $Q_\lambda^{(i)}$ und $E^{(i)}$, also gleich einem größten primären Faktor von $E^{(i)}$. Die $\frakr_\lambda$ sind eindeutig bestimmt durch ihr oben angegebenes Verhalten in bezug auf die Grundideale und durch die Forderung, daß entweder Einzelnorm oder höchster Elementarteiler ein größter primärer Faktor von $R^{(i)}$ bzw. $E^{(i)}$ werden soll (H.-N. Satz X).

8. \srcspaced{Dimensionsbegriff.} Dem Ideal $\frakm$ wird die Höchstdimension $n-i$ zugeschrieben, wenn $R^{(i)}$ die erste von der Einheit verschiedene Einzelnorm ist -- oder was nach 6. damit gleichbedeutend ist, wenn $\frakg_i$ das erste vom Einheitsideal verschiedene Grundideal ist; dem Einheitsideal $\frako$ wird die Dimension $-1$ zugeschrieben. Ist nur \emph{eine} von der Einheit verschiedene Einzelnorm $R^{(i)}$ \NFolio{24}{236}vorhanden, wird also $\frakg_i=\frakg_{i+1}=\cdots=\frakm$, so wird die Höchstdimension auch als Dimension von $\frakm$ bezeichnet. Enthält $\frakm$ ein Polynom $G^{(i)}\ne0$, so ist es höchstens von der Höchstdimension $n-i$, wie die Bemerkung am Schluß von 6. zeigt. Ist $\frakm$ von der Höchstdimension $n-i$, $\frakn$ ein Teiler $\frakm$, so ist $\frakn$ also höchstens von der Höchstdimension $n-i$.

9. \srcspaced{Norm (Resultantenform) und Nullstellen.} Unter Nullstellen eines Ideals $\frakm$ werden alle einem geeigneten algebraischen Erweiterungskörper von $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ angehörigen Wertsysteme von $x_1,\ldots,x_i$ verstanden ($i=1,2,\ldots,n$), für welche -- unter Adjunktion von $x_{i+1},\ldots,x_n$ zum Koeffizientenbereich -- alle Polynome aus $\frakm$ verschwinden. Jedem Faktor $R^{(i)}$ der Norm (Resultantenform) entsprechen bei dieser Adjunktion so viele Nullstellen von $\frakm$, wie der Grad von $R^{(i)}$ angibt; und es läßt $R^{(i)}$, geschrieben in bilinearen Verbindungen $w_{\mu\nu}$ der $u_{\mu\nu}$ und weiterer Unbestimmten $v$, die explizite Zerlegung zu:
\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\}^{\lambda_\nu}, \notag
\end{equation}
wo $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ ein System zusammengehöriger Nullstellen bedeutet (H.-N. Satz XIII; eine neue Begründung wird in § 3 gegeben werden). Unter den Nullstellen eines Ideals von der Höchstdimension $n-i$ gibt es also solche, die von $(n-i)$ Parametern abhängen, aber keine, die von mehr Parametern abhängen; damit ist aber die Übereinstimmung des unter 8. gegebenen Dimensionsbegriffs mit der gewöhnlich üblichen Fassung gezeigt.

10. \srcspaced{Der Ringbereich der allgemeinen Idealtheorie.} Der zugrunde gelegte Bereich sei ein kommutativer Ring, in dem der \emph{Satz von der endlichen Kette} gilt: Jede Kette von Idealen $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$, wo jedes $\fraka_\lambda$ ein echter Teiler -- Teiler im Idealsinn -- des unmittelbar vorangehenden ist, bricht im Endlichen ab. Diese Forderung ist äquivalent mit der anderen, daß jedes Ideal eine Idealbasis besitzt (Idealtheorie, Satz I), ist also insbesondere für den Polynombereich erfüllt. In den folgenden Nummern 11., 12., 13. wird dieser allgemeine Ringbereich zugrunde gelegt.

11. \srcspaced{Primideale und Primärideale.} Ein Ideal $\frakp$ heißt Primideal, wenn aus der Teilbarkeit eines Produktes durch $\frakp$ die Teilbarkeit mindestens eines Faktors folgt; $\frakq$ heißt Primärideal -- oder primär --, wenn aus der Teilbarkeit eines Produktes durch $\frakq$ die Teilbarkeit eines Faktors oder einer Potenz jedes Faktors folgt. In Zeichen:
\[
 \hbox{aus }\quad \fraka\not\equiv0(\frakp),\quad \frakb\not\equiv0(\frakp)\quad\hbox{folgt}\quad \fraka\frakb\not\equiv0(\frakp);
\]
\[
 \hbox{aus }\quad \fraka\not\equiv0(\frakq),\quad \frakb^\varkappa\not\equiv0(\frakq)\ \hbox{für jede Potenz }\varkappa\quad\hbox{folgt}\quad \fraka\frakb\not\equiv0(\frakq).
\]
Zu jedem Primärideal $\frakq$ gibt es ein und nur ein zugehöriges Primideal $\frakp$, das Teiler von $\frakq$ ist und von dem eine Potenz durch $\frakq$ teilbar wird, $\frakq\equiv0(\frakp)$; $\frakp^\rho\equiv0(\frakq)$; dabei besteht $\frakp$ aus allen Ringelementen, von denen eine Potenz durch $\frakq$ teilbar wird. Wie die Definition zeigt, ist jedes Primideal zugleich Primärideal; unter eigentlichen Primäridealen werden solche verstanden, die nicht zugleich Primideal sind, für die also $\rho>1$ wird.

12. \srcspaced{Der Zerlegungssatz.} \NFolio{24}{237}Eine Darstellung $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$ eines Ideals als kleinstes gemeinsames Vielfaches heißt eine kürzeste, wenn kein $\frakq$ im kleinsten gemeinsamen Vielfachen der übrigen -- in seinem Komplement -- aufgeht; sie heißt eine solche durch größte primäre Komponenten, wenn jedes $\frakq$ primär ist, aber das kleinste gemeinsame Vielfache irgend zweier $\frakq$ nichtprimär ist. Jedes Ideal läßt eine kürzeste Darstellung durch \emph{endlich viele größte primäre Komponenten} zu; bei zwei verschiedenen solchen Darstellungen \emph{stimmen die Anzahl der Komponenten} und die \emph{zugehörigen Primideale}, die alle voneinander \emph{verschieden} sind, \emph{überein}. Die derart eindeutig bestimmten Primideale sollen als die Primideale oder zugehörigen Primideale des Ideals bezeichnet werden (Idealtheorie, Satz IX).

13. \srcspaced{Isolierte Komponenten der Zerlegung.} Ein Ideal $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ wird isolierte Komponente der Zerlegung von $\fraka$ genannt, wenn die $\frakq_{i_\lambda}$ in mindestens einer kürzesten Darstellung von $\fraka$ durch größte primäre Komponenten auftreten und die Bedingung erfüllen, daß keines ihrer zugehörigen Primideale in einem der übrigen Primideale von $\fraka$ aufgeht. Die \emph{isolierten Komponenten} der Zerlegung sind \emph{eindeutig durch ihre Primideale bestimmt}; insbesondere sind also die isolierten größten primären Komponenten eindeutig bestimmt (Idealtheorie, Satz XIII).

14. \srcspaced{Charakteristik, vollkommene und unvollkommene Körper, Erweiterung erster Art.} Ein Körper $\Omega$ heißt von der Charakteristik Null, wenn der in $\Omega$ enthaltene, aus der Einheit abgeleitete Primkörper vom Typus des Körpers der rationalen Zahlen ist; von der Charakteristik $p$, wenn dieser Primkörper vom Typus des Restklassensystems nach einer Primzahl $p$ ist. Ein Körper $\Omega$ heißt vollkommen, wenn jede Primfunktion mit Koeffizienten aus $\Omega$ in einem geeigneten Erweiterungskörper in getrennte Linearfaktoren zerfällt, im entgegengesetzten Falle unvollkommen. Jeder Körper von der Charakteristik Null ist vollkommen; ein Körper von der Charakteristik $p$ aber dann und nur dann, wenn er neben jedem Element auch dessen $p$-te Wurzel enthält. Eine Primfunktion in einem unvollkommenen Körper ist eine ganze Funktion $r$-ten Grades von $x^{p^f}$, und zerfällt in einem geeigneten Erweiterungskörper in $p^f$-te Potenzen von $r$ verschiedenen Linearfaktoren; $f$ wird als Exponent bezeichnet. Eine Primfunktion heißt von erster Art, wenn sie in einem geeigneten Erweiterungskörper in \NFolio{24}{238}getrennte Linearfaktoren zerfällt, der Exponent $f$ Null wird; eine Erweiterung heißt erster Art, wenn jedes Element erster Art, d. h. Nullstelle einer Primfunktion erster Art wird. Jede Erweiterung, die durch Adjunktion eines Elementes erster Art entsteht, ist erster Art; bei vollkommenen Körpern gibt es nur Erweiterungen erster Art (Steinitz, § 11 und § 13).

15. \srcspaced{Reduzierter Grad und Exponent einer endlichen Erweiterung.} Ist $\mathfrak{L}$ eine endliche Erweiterung eines unvollkommenen Körpers $\Omega$, so ist in $\mathfrak{L}$ ein Teilkörper $\mathfrak{L}_0$ vom Grade $r$ enthalten, der erster Art in bezug auf $\Omega$ wird und der aus allen und nur den Elementen erster Art aus $\mathfrak{L}$ besteht. Die $p^f$-te Potenz jedes Elementes aus $\mathfrak{L}$ gehört zu $\mathfrak{L}_0$, und es gibt Elemente in $\mathfrak{L}$, die genau vom Grade $rp^f$ sind. $r$ wird als reduzierter Grad, $f$ als Exponent der endlichen Erweiterung bezeichnet (Steinitz, § 14, 1 und § 14, 5).

\subsection*{§ 2. Elementarteilerform und Norm der Primideale und Primärideale. Teiler der Primideale}

Es handelt sich von jetzt an durchweg um den in § 1, 1. definierten Polynombereich. Vorerst ist zu zeigen, daß man sich auch bei Primidealen und Primäridealen auf transformierte Ideale beschränken kann, nach

\srcspaced{Hilfssatz I.} \emph{Das transformierte Ideal $\frakp$ eines Primideals $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ wird Primideal, das transformierte $\frakq$ eines Primärideals $\bar{\frakq}$ in $\bar{\mathfrak{J}}$ wird Primärideal. \textup{M. a. W.} die Eigenschaft, Primideal oder Primärideal zu sein, bleibt bei Adjunktion der $u_{\mu\nu}$ zu $\mathsf{P}$ erhalten.}

Sei nämlich vorausgesetzt: $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, wo $\fraka$ und $\frakb$ nicht notwendig transformierte Ideale zu sein brauchen; sei etwa $a(x)\not\equiv0(\frakp)$, $b(x)\not\equiv0(\frakp)$, wo $a(x)$ und $b(x)$ Polynome aus $\fraka$ und $\frakb$ bedeuten. Durch Umkehrung von (1) nach (1') kommt -- unter $T$ ohne Beschränkung der Allgemeinheit Potenzprodukte der $t_{\mu\nu}$ verstanden --
\[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\]
und es muß mindestens ein $\bar a_j(y)$ und ein $\bar b_j(y)$ nicht durch $\bar{\frakp}$ teilbar sein. Seien etwa $\bar a_r(y)\not\equiv0(\bar{\frakp})$; $\bar b_s(y)\not\equiv0(\bar{\frakp})$ die jeweils höchsten Glieder bei irgendeiner lexikographischen Anordnung der $T$; dann wird auch $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$ und somit kommt $a(x)b(x)\not\equiv0(\frakp)$ und also $\fraka\frakb\not\equiv0(\frakp)$, womit $\frakp$ als Primideal nachgewiesen ist. Der Beweis beruht offenbar darauf, daß das System der Restklassen nach einem Primideal einen Ring ohne Nullteiler bildet, eine Eigenschaft, die bei Adjunktion von Unbestimmten erhalten bleibt.

Sei entsprechend $\fraka\not\equiv0(\frakq)$, $\frakb^\varkappa\not\equiv0(\frakq)$ für \NFolio{24}{239}jede Potenz $\varkappa$; dann folgt aus der Existenz der Idealbasis, daß wieder ein $a(x)$ aus $\fraka$ und ein $b(x)$ aus $\frakb$ existieren muß, so daß $a(x)\not\equiv0(\frakq)$, $b(x)^\varkappa\not\equiv0(\frakq)$ für jede Potenz $\varkappa$ wird; denn bei der entgegengesetzten Annahme würde eine Potenz von $\frakb$ durch $\frakq$ teilbar.

Setzt man $a(x)b(x)=c(x)$, so mögen $\fraka^*,\frakb^*,\frakc^*$ die bzw. aus den Koeffizienten $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ von $a(x),b(x),c(x)$ abgeleiteten Ideale bedeuten. Dann wird $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$ für jede Potenz $\varkappa$, da sonst $b(x)^\varkappa$ durch $\frakq$ teilbar würde; wegen $\fraka^*\not\equiv0(\bar{\frakq})$ muß daher auch $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$ für jede Potenz $\lambda$ werden. Nun existiert aber nach dem Dedekind-Mertensschen Satze\footnote{Vgl. H.-N., S. 63 und Anm. 13).} ein Exponent $h$ derart, daß $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$ wird; also muß $\frakc^*\not\equiv0(\bar{\frakq})$ werden. Das ergibt aber $c(x)\not\equiv0(\frakq)$ und somit $\fraka\frakb\not\equiv0(\frakq)$, womit $\frakq$ als primär nachgewiesen ist.

Auch bei der Darstellung eines Ideals als kleinstes gemeinsames Vielfaches kann man sich auf transformierte Ideale beschränken, nach

\srcspaced{Hilfssatz II.} \emph{Aus einer Darstellung $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ in $\bar{\mathfrak{J}}$ folgt eine Darstellung $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$ in $\mathfrak{J}$, wo $\frakc_\lambda$ die transformierten von $\bar{\frakc}_\lambda$ bedeuten. Insbesondere können also in jeder kürzesten Darstellung durch größte primäre Komponenten \textup{(§ 1, 12.)} diese als transformiert angenommen werden.}

Es wird nämlich $\frakm$ durch $[\frakc_1,\ldots,\frakc_\alpha]$ teilbar, da jedes Polynom $f(x)$ aus $\frakm$ -- eventuell nach Multiplikation mit einer geeigneten Potenz von $u_{\mu\nu}$ -- von der Form $\sum U_i\bar f_i(y)$ ist, wo jedes $\bar f_i(y)$ als Polynom aus $\barfrakm$ nach Voraussetzung durch alle $\bar{\frakc}_\lambda$ teilbar ist. Ist umgekehrt $f(x)$ durch jedes $\frakc_\lambda$ teilbar, so wird es von obiger Form, und somit durch $\frakm$ teilbar. Geht man also von einer Zerlegung in größte primäre Komponenten in $\bar{\mathfrak{J}}$ aus, so ergibt dies eine Zerlegung $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ in $\mathfrak{J}$; hier sind die $\frakq$ als transformierte von primären Idealen nach Hilfssatz I primär, und zwar handelt es sich um größte primäre Komponenten, da verschiedenen zugehörigen Primidealen $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ auch verschiedene $\frakp$ in $\mathfrak{J}$ entsprechen.

Es handelt sich jetzt um eine erste Charakterisierung von Primidealen und Primäridealen durch Elementarteilerform und Norm, noch ohne vollständige Trennung von prim und primär, und zwar gilt in genauer Analogie zu der Idealtheorie in algebraischen Zahlkörpern\footnote{Als höchsten Elementarteiler der Ideale in algebraischen Zahlkörpern hat man die kleinste durch das Ideal teilbare ganze rationale Zahl aufzufassen, also insbesondere die durch ein Primideal teilbare Primzahl oder die durch ein Primärideal (Primidealpotenz) teilbare Primzahlpotenz. In der Tat ist ja jedes Ideal $\fraka^*$ zugleich ein Modul $\mathfrak{A}^*$ aus Linearformen in den Elementen $\omega_1,\ldots,\omega_n$ einer Körperbasis, $(\omega_1,\ldots,\omega_n)$ Grundmodul von $\mathfrak{A}^*$; die kleinste durch $\fraka^*$ teilbare ganze rationale Zahl wird also der höchste Elementarteiler dieses Moduls $\mathfrak{A}^*$; die Norm von $\fraka^*$ aber wird das Produkt aller Elementarteiler von $\mathfrak{A}^*$.}

\NFolio{24}{240}\srcspaced{Satz I.} \emph{Die Elementarteilerform eines Primideals wird gleich einer Primfunktion, die Norm gleich einer Potenz dieser Primfunktion. Bei Primäridealen werden Elementarteilerform und Norm gleich Primärfunktionen, und zwar gleich Potenzen derselben Primfunktion, die selbst Elementarteilerform des zugehörigen Primideals ist. Bei Primidealen und Primäridealen fällt die Höchstdimension mit der Dimension schlechthin zusammen; diese Dimension stimmt für Primärideal und zugehöriges Primideal überein.}

Satz I ist offenbar erfüllt für das Einheitsideal, dessen Elementarteilerform und Norm gleich der Einheit werden. Sei jetzt das Primideal $\frakp$ von der Höchstdimension $(n-i)$; nach (4), § 1, 6. kommt
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp);\quad\hbox{aber}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\]
da $\frakp$ sonst nach § 1, 8. höchstens von der Höchstdimension $n-i-1$ würde. Somit wird $\frakg_i\equiv0(\frakp)$, also $\frakp$ mit seinem Grundideal $i$-ter Stufe und folglich auch mit $\frakg_{i+1},\frakg_{i+2},\ldots$ identisch. Es werden also $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$, $R^{(i+2)},\ldots$ gleich der Einheit, mithin auch $E^{(i+1)},E^{(i+2)},\ldots$ als Teiler von $R^{(i+1)},R^{(i+2)},\ldots$; und somit wird die Elementarteilerform gleich $E^{(i)}$, das gleich einer Primfunktion $P^{(i)}$ werden muß. Denn nach § 1, 5. und unter Berücksichtigung, daß $\frakg_{i-1}$ gleich dem Einheitsideal wird, ist $E^{(i)}$ definiert als größter gemeinsamer Teiler -- im Polynomsinn -- aller durch $\frakp$ teilbaren $B^{(i)}$; aus $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$ würde also folgen, daß $E^{(i)}$ in einem seiner Faktoren $C_1^{(i)}$ oder $C_2^{(i)}$ aufgehen muß. Da aber eine Potenz von $E^{(i)}$ durch $R^{(i)}$ teilbar wird, wird $R^{(i)}$ gleich einer Potenz -- die auch die erste sein kann -- dieser Primfunktion $P^{(i)}$; zugleich wird $R^{(i)}$ Norm von $\frakp$. Da nur eine von der Einheit verschiedene Einzelnorm $R^{(i)}$ auftritt, stimmt schließlich die Höchstdimension von $\frakp$ mit der Dimension schlechthin überein.

Sei entsprechend das Primärideal $\frakq$ von der Höchstdimension $n-i$; dann kommt wie oben
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq);\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\]
für jede Potenz $\varkappa$; und folglich wird wie oben $\frakq=\frakg_i$, seine Elementarteilerform gleich $E^{(i)}$, seine Norm gleich $R^{(i)}$, die Höchstdimension gleich der Dimension schlechthin. Diese Dimension stimmt mit der des zugehörigen Primideals überein; denn aus $\frakp^\rho\equiv0(\frakq)$; $\frakq\equiv0(\frakp)$ folgt, daß \NFolio{24}{241}die Dimension $(n-i)$ von $\frakp$ höchstens gleich der von $\frakq$, die von $\frakq$ höchstens gleich der von $\frakp^\rho$ ist; aus $(P^{(i)})^\rho\equiv0(\frakp^\rho)$, wo $P^{(i)}$ die Elementarteilerform von $\frakp$ bedeutet, ergibt sich letztere Höchstdimension als höchstens $n-i$, und somit wird $n-i$ die Dimension von $\frakp$ und $\frakq$. Aus $(P^{(i)})^\rho\equiv0(\frakq)$ folgt ferner, daß $E^{(i)}$ -- als größter gemeinsamer Teiler aller $B^{(i)}$ aus $\frakq$ -- eine Potenz von $P^{(i)}$ wird, die auch die erste sein kann, und daß somit das gleiche für $R^{(i)}$ gilt, womit Satz I in allen Teilen bewiesen ist.

Eine Charakterisierung der Primideale vermöge des Dimensionsbegriffs wird gegeben durch

\srcspaced{Satz II.} \emph{Ein Primideal besitzt keinen echten Teiler gleicher Höchstdimension; und umgekehrt wird jedes solche Ideal Primideal.}

Der Beweis beruht auf

\srcspaced{Hilfssatz III.} \emph{Besitzt ein Primideal $\frakp$ aus Polynomen mit Koeffizienten aus einem Körper $\Omega$ nur endlichviele in bezug auf $\Omega$ linear unabhängige Restklassen, so hat $\frakp$ keinen vom Einheitsideal verschiedenen echten Teiler; \textup{m. a. W.} das Restklassensystem nach $\frakp$ bildet einen Körper.}

Die Voraussetzung besagt, daß es eine endliche Zahl $k$ gibt derart, daß zwischen je $(k+1)$ Restklassen eine lineare Abhängigkeit mit Koeffizienten aus $\Omega$ besteht -- genauer mit Koeffizienten aus dem durch alle Elemente von $\Omega$ repräsentierten Restklassenkörper $(\Omega)$, daß aber mindestens ein System von $k$ in bezug auf $(\Omega)$ linear unabhängigen Restklassen existiert; daraus folgt sofort, daß sich alle Restklassen linear durch ein beliebiges System von $k$ linear unabhängigen ausdrücken lassen. -- Sei jetzt $\fraka$ ein echter Teiler von $\frakp$, $a(z)\not\equiv0(\frakp)$ ein Polynom aus $\fraka$; aus $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ folgt dann auch
$
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp)
$;
das heißt aber, daß neben den Restklassen von $f_1,\ldots,f_k$ auch die von $af_1,\ldots,af_k$ ein System von $k$ linear unabhängigen bilden, durch die sich also insbesondere die Einheitsklasse linear darstellen läßt. Es wird also $\fraka$ gleich dem Einheitsideal; anders ausgedrückt, das Restklassensystem bildet einen Körper, da es zu $a(z)\not\equiv0(\frakp)$ immer ein $f(z)$ gibt, so daß $1\equiv a(z)f(z)(\frakp)$ wird.

Zum Beweise des ersten Teiles von Satz II ist jetzt nur zu bemerken, daß jedes Primideal von der Dimension $(n-i)$ -- allgemeiner jedes Ideal von der Höchstdimension $(n-i)$ -- nur endlich viele in bezug auf $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ linear unabhängige Restklassen besitzt, nämlich (§ 1, 5.) so viele wie der Grad von $R^{(i)}$ angibt, da $\frakg_{i-1}$ hier gleich dem Einheitsideal wird. Jeder echte Teiler $\fraka$ von $\frakp$ geht also bei Adjunktion von $x_{i+1},\ldots,x_n$ zu $\mathsf{P}(u)$ in das Einheitsideal über; anders ausgedrückt, das Grundideal $i$-ter Stufe von $\fraka$ wird gleich dem Einheitsideal; das heißt aber, daß die Höchstdimension von $\fraka$ höchstens gleich $n-i-1$ wird. Damit die Aussage auch für \NFolio{24}{242}ein nichttransformiertes Ideal $\fraka$ als Teiler gilt, hat man nur nach § 1, 2. zu einem neuen transformierten Bereich überzugehen.

Besitze jetzt umgekehrt $\frakp$ keinen echten Teiler gleicher Höchstdimension $n-i$; und sei $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, wo $\fraka$ und $\frakb$ wieder als transformierte Ideale angenommen sind. Dann kommt nach Voraussetzung, da $(\fraka,\frakp)$ und $(\frakb,\frakp)$ als größte gemeinsame Teiler -- im Idealsinn -- echte Teiler von $\frakp$ werden:
\[
 G^{(i+1)}\equiv0(\fraka,\frakp);\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp);\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\]
Das ergibt aber
\[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp);\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\]
und somit folgt notwendig $\fraka\frakb\not\equiv0(\frakp)$, da sonst $\frakp$ von geringerer Höchstdimension als $n-i$ wäre. Da $\fraka,\frakb$ transformierte Ideale sind, ergibt sich also $\bar{\frakp}$ und nach Hilfssatz I auch $\frakp$ als Primideal, womit Satz II bewiesen ist.

\subsection*{§ 3. Nullstellen der Primideale und Primärideale}

Den Übergang zu einer direkten Begründung der Theorie der Nullstellen (§ 1, 9.), vorerst für Primideale, bildet der eine Erweiterung von Hilfssatz III darstellende und für Primideale in beliebigen Ringen gültige

\srcspaced{Hilfssatz IV.} \emph{Das Restklassensystem nach jedem vom Einheitsideal verschiedenen Primideal läßt sich durch Quotientenbildung zu einem Körper erweitern, dem Restklassenkörper des Primideals.}

Das Restklassensystem nach einem beliebigen Ideal bildet einen Ring, da Summe, Differenz und Produkt wieder dem System angehören, und assoziatives, kommutatives und distributives Gesetz beim Übergang zu den Restklassen erhalten bleiben. Handelt es sich speziell um Primideale, so besitzt dieser Ring keine Nullteiler; denn die Definition der Primideale (§ 1, 11.) sagt aus, daß das Produkt nicht verschwindender Restklassen ebenfalls nicht verschwindet. Ist das Primideal vom Einheitsideal verschieden, so enthält dieser Ring mindestens ein vom Nullelement verschiedenes Element, und läßt sich daher durch Quotientenbildung -- Adjunktion von Elementenpaaren -- zum Körper erweitern\footnote{Steinitz, § 3. Die Annahme \emph{eines} von Null verschiedenen Elementes im ursprünglichen Integritätsbereich genügt, da dann die Existenz der Einheit durch Quotientenbildung gesichert ist, und somit der ursprüngliche Bereich ein Teilbereich des Körpers wird; Steinitz setzt Existenz der Einheit im Integritätsbereich voraus.}; somit ist der Restklassenkörper definiert.

Dem folgenden vorausgeschickt sei die durchweg festgehaltene

\srcspaced{Bezeichnung:} Restklassen sollen allgemein durch Klammersetzen irgendeines Elementes der Klasse bezeichnet werden, $(x)\ldots$, $(a(x))\ldots$; ebenso sollen Körper aus Restklassen durch Klammern bezeichnet werden. Insbesondere bezeichne $(\mathsf{P})$, $(\mathsf{P}(u))$, $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ \NFolio{24}{243}die Restklassenkörper, die aus allen und nur den Restklassen bestehen, die durch Elemente aus $\mathsf{P}$, $\mathsf{P}(u)$, $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ repräsentiert werden können.

Weiter vorausgeschickt sei noch das folgende: Ein Körper $\mathfrak{K}$ heißt vom \emph{algebraischen Rang (Transzendenzgrad)} $k$ in bezug auf einen Grundkörper $\Omega$, wenn $\mathfrak{K}$ mindestens ein System von $k$ in bezug auf $\Omega$ algebraisch unabhängigen Größen -- transzendenten Größen -- enthält, wenn aber je $k+1$ Größen aus $\mathfrak{K}$ algebraisch abhängig in bezug auf $\Omega$ sind. Läßt sich $\mathfrak{K}$ als algebraischer Erweiterungskörper eines Teilkörpers $\Omega(z_1,\ldots,z_s)$ darstellen, wo die $z$ algebraisch unabhängig -- transzendent -- in bezug auf $\Omega$ sind, so wird notwendig $s$ gleich $k$;\footnote{Für einen bei beliebiger Charakteristik gültigen Beweis dieser bekannten Tatsache vgl. Steinitz, § 22, 9. -- Bei Adjunktion der $u$ kann der algebraische Rang nicht zunehmen, da es sich um rationale Verbindungen der ursprünglichen Elemente mit Koeffizienten aus $\Omega(u)$ handelt; nicht abnehmen, da jede Relation zwischen Elementen aus $\mathfrak{K}$ mit Koeffizienten aus $\Omega(u)$ in endlich viele Relationen mit Koeffizienten aus $\Omega$ zerfällt.} ebenso wird der algebraische Rang von $\mathfrak{K}(u)$ in bezug auf $\Omega(u)$ gleich $k$, wenn $u$ nicht in $\mathfrak{K}$ enthaltene Unbestimmte bedeuten.

Die Konstruktion des Nullstellenkörpers geschieht jetzt in voller Analogie mit dem bei Primfunktionen einer Unbestimmten üblichen Weg\footnote{Steinitz, § 6.} nach

\srcspaced{Satz III.} \emph{Dem Restklassenkörper $(\mathfrak{K})$ eines Primideals $\frakp$ von der Dimension $n-i$ läßt sich isomorph ein Nullstellenkörper $\mathfrak{K}$ von $\frakp$ zuordnen, der vom algebraischen Rang $n-i$ wird -- von $n-i$ Parametern abhängt -- und insbesondere als endlicher Erweiterungskörper von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ aufgefaßt werden kann. Der Isomorphismus zwischen $(\mathfrak{K})$ und $\mathfrak{K}$ umfaßt denjenigen zwischen $(\mathsf{P})$ und $\mathsf{P}$, $(\mathsf{P}(u))$ und $\mathsf{P}(u)$ und bei Zugrundelegung der $x_{i+1},\ldots,x_n$ als Parameter auch den zwischen $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ und $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. Umgekehrt ist jeder Nullstellenkörper vom algebraischen Rang $n-i$ -- von $n-i$ Parametern abhängend -- dem Restklassenkörper $(\mathfrak{K})$ isomorph.}

Satz III ergibt als \emph{Korollar} den bekannten Satz: \emph{Verschwindet ein Ideal $\fraka$ in allen Nullstellen eines Primideals $\frakp$, so wird $\fraka$ durch $\frakp$ teilbar.}

Zum Beweise ist vorerst zu bemerken, daß der Restklassenkörper $(\mathfrak{K})$ vom algebraischen Rang $n-i$ in bezug auf $(\mathsf{P}(u))$ wird. Denn die \NFolio{24}{244}Klassen $(x_{i+1}),\ldots,(x_n)$ sind in bezug auf $(\mathsf{P}(u))$ algebraisch unabhängig, da $\frakp$ als von der Dimension $n-i$ kein von $x_1,\ldots,x_i$ freies Polynom enthält; jede weitere Klasse aber ist von diesen abhängig. Denn aus der Zugehörigkeit der Elementarteilerform $P^{(i)}$ zu $\frakp$ folgt nach § 1, 2. auch für $\lambda=1,2,\ldots,i$ die Zugehörigkeit von Polynomen, die jeweils von $x_\lambda,x_{i+1},\ldots,x_n$ abhängig sind. $(\mathfrak{K})$ wird also ein endlicher Erweiterungskörper von $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; der Grad in bezug auf diesen Teilkörper wird nach § 1, 5. -- unter Berücksichtigung, daß $\frakg_{i-1}$ gleich dem Einheitsideal, $\frakg_i$ nach Satz I gleich $\frakp$ wird -- gleich dem Grad der Norm.

Um zu einem isomorphen Nullstellenkörper überzugehen, ist weiter zu bemerken, daß $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ isomorph aufeinander bezogen sind dadurch, daß jedem Element aus $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ die durch das Element repräsentierte Restklasse zugeordnet wird. Denn vorerst entsprechen sich bei dieser Zuordnung die aus den Polynomen in $x_{i+1},\ldots,x_n$ bzw. in $(x_{i+1}),\ldots,(x_n)$ bestehenden Integritätsbereiche isomorph, da in $\frakp$ kein von $x_1,\ldots,x_i$ freies Polynom enthalten ist, verschiedenen Polynomen aus $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ also auch verschiedene Klassen entsprechen; aus isomorphen Integritätsbereichen gehen aber durch Quotientenbildung isomorphe Körper hervor. Die isomorphe Beziehung zwischen $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ umfaßt diejenige zwischen $\mathsf{P}$ und $(\mathsf{P})$, $\mathsf{P}(u)$ und $(\mathsf{P}(u))$. Um diesen Isomorphismus zu einem solchen zwischen $(\mathfrak{K})$ und einem Nullstellenkörper $\mathfrak{K}$ zu erweitern, seien den Klassen $(x_1),\ldots,(x_i)$ gewisse neue Elemente $\bar{x}_1,\ldots,\bar{x}_i$ isomorph zugeordnet; d. h. jedem Polynom $(a(x))$ entspreche ein Polynom $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$; Summe und Produkt entspreche Summe und Produkt. Durch Quotientenbildung -- wobei man sich auf Nenner aus dem Teilkörper $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ bzw. $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ beschränken kann -- entspricht dann dem Restklassenkörper $(\mathfrak{K})$ ein Körper $\mathfrak{K}$, der endliche Erweiterung von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ vom Grade der Norm wird, und der als Nullstellenkörper bezeichnet werden kann; denn die Zuordnung sagt aus, daß $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ verschwindet, sobald $f(x)\equiv0(\frakp)$ wird. An Stelle von $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ könnte bei der ganzen Überlegung auch irgendein anderer, durch Adjunktion von $n-i$ algebraisch unabhängigen Größen entstehender Teilkörper von $(\mathfrak{K})$ treten.

Umgekehrt ist leicht zu zeigen, daß jeder Nullstellenkörper $\mathfrak{K}$ vom algebraischen Rang $n-i$ dem Restklassenkörper isomorph wird. Da sich $\mathfrak{K}$ rational, mit Koeffizienten aus $\mathsf{P}(u)$, aus den Größen $\bar{x}_1,\ldots,\bar{x}_n$ ableiten läßt, müssen unter diesen Größen $n-i$ algebraisch unabhängige, also in bezug auf $\mathsf{P}(u)$ transzendente Elemente enthalten sein. Insbesondere muß dies für $\bar{x}_{i+1},\ldots,\bar{x}_n$ erfüllt sein, da wegen $P^{(i)}\equiv0(\frakp)$ wie oben folgt, daß $\mathfrak{K}$ ein algebraischer Erweiterungskörper von $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ wird. Da nach Voraussetzung $f(\bar{x})$ verschwindet für jedes Polynom $f(x)$ aus $\frakp$, entspricht jeder Klasse des in $(\mathfrak{K})$ enthaltenen Polynombereichs der $(x)$ ein und nur ein Element aus $\mathfrak{K}$, das ein \NFolio{24}{245}Polynom in den $\bar{x}$ wird; und Summe und Produkt entsprechen Summe und Produkt. Es entsprechen aber verschiedenen Klassen auch verschiedene Elemente aus $\mathfrak{K}$; denn sonst würde einer von Null verschiedenen Klasse, also nach geeigneter Multiplikation auch einer durch ein Polynom repräsentierten Klasse aus $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ das Element Null in $\mathfrak{K}$ entsprechen, zwischen den Größen $\bar{x}_{i+1},\ldots,\bar{x}_n$ bestünde entgegen der Voraussetzung eine algebraische Abhängigkeit. Durch diese Zuordnung werden alle in $\mathfrak{K}$ enthaltene Polynome der $\bar{x}$ erschöpft; durch Quotientenbildung -- wobei man sich wieder auf Nenner aus $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, bzw. $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ beschränken kann -- gehen aber aus diesen isomorphen Integritätsbereichen isomorphe Körper hervor.

Das Ideal $\fraka$ verschwinde jetzt in allen Nullstellen von $\frakp$, also insbesondere auch in allen von $n-i$ Parametern abhängigen. Ist dann $a(x)$ ein beliebiges Polynom aus $\fraka$, so verschwindet also $a(\bar{x})$; wegen des Isomorphismus zwischen $\mathfrak{K}$ und $(\mathfrak{K})$ wird somit $(a(x))$ die Nullklasse, $a(x)$ und somit $\fraka$ durch $\frakp$ teilbar. Damit ist Satz III und Korollar bewiesen.

Um von Satz III zu der in § 1, 9. gegebenen Zerlegung zunächst für Primideale überzugehen, und um genauere Aussagen über die Exponenten machen zu können, bedarf es einer weiteren Untersuchung der Elementarteilerform nach

\srcspaced{Hilfssatz V.} \emph{Ist bei Charakteristik $p$ die Elementarteilerform $E^{(i)}$ eines Primideals oder Primärideals -- allgemeiner eines Ideals $\fraka$, bei dem die Höchstdimension mit der Dimension schlechthin zusammenfällt -- vom Exponenten $f$ in bezug auf $x_i$, also ganze Funktion von $x_i^{p^f}$, so ist sie auch vom Exponenten $f$ in bezug auf $x_{i+1},\ldots,x_n$ und auf die in $E^{(i)}$ auftretenden Unbestimmten $u_{\mu\nu}$ bzw. $t_{\mu\nu}$. Insbesondere ist also bei vollkommenem Körper als Koeffizientenbereich die Elementarteilerform $P^{(i)}$ eines Primideals stets vom Exponenten Null in bezug auf $x_i$, also eine Primfunktion erster Art.}

Dazu ist zu bemerken, daß $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ unvollkommen wird, sobald $\mathsf{P}$ ein vollkommener Körper von der Charakteristik $p$ ist, so daß aus § 1, 14. nicht direkt folgt, daß $P^{(i)}$ erster Art wird. Sei jetzt $E^{(i)}$ vom Exponenten $f$ in bezug auf $x_i$, enthalte aber eine andere Unbestimmte $x_{i+\lambda}$ zum Exponenten $f'<f$. Dann gibt es -- durch Vertauschen der $u_{\mu\nu}$ bzw. $t_{\mu\nu}$ -- nach § 1, 2. auch ein von Null verschiedenes durch das Ideal teilbares Polynom $G^{(i)}$, das ganze Funktion von $x_i^{p^{f'}}$ wird, und das nach Definition der Elementarteilerform durch $E^{(i)}$ teilbar wird. Da aber $G^{(i)}$ von gleichem Grad wie $E^{(i)}$ wird, muß es bis auf eine Größe aus $\mathsf{P}(u)$ als Faktor mit $E^{(i)}$ übereinstimmen, und somit wird notwendig $f'$ gleich $f$. Damit wird aber $E^{(i)}$ -- das als ganz und primitiv in den $t_{\mu\nu}$ vorausgesetzt werden darf -- von der Form
\[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\]
wo \NFolio{24}{246}die $T_\mu$ Potenzprodukte der $t$ bedeuten, und die $\bar h$ durch $\bar{\fraka}$ teilbar werden. Daher erhält man ein ebenfalls zu $\fraka$ gehörendes Polynom, wenn in den $T_\mu$ jeder Exponent der einzelnen $t$ durch das größte darin enthaltene Vielfache von $p^f$ ersetzt wird; das kommt aber, wie die obige Darstellung ablesen läßt, darauf hinaus, in $c_\lambda(t)$ jeden Exponenten der $t$ durch das größte darin enthaltene Vielfache von $p^f$ zu ersetzen. Durch diese Substitution geht $E^{(i)}$ über in ein Polynom der $t,x_i,\ldots,x_n$, das nach Definition durch $E^{(i)}$ teilbar wird, und zwar wegen der vorausgesetzten Primitivität auch in bezug auf die $t$; es muß also mit $E^{(i)}$ identisch werden, da der Grad in keinem Argumente zugenommen hat. Ist insbesondere $\mathsf{P}$ ein vollkommener Körper, so wird also $E^{(i)}$ als ganze Funktion von $x^{p^f},t^{p^f}$ eine $p^f$-te Potenz; handelt es sich daher um ein Primideal, so muß notwendig $f$ gleich Null werden; die Elementarteilerform $P^{(i)}$ wird eine Primfunktion erster Art.

Die Zerlegung wird jetzt gegeben durch

\srcspaced{Satz IV.} \emph{Die Elementarteilerform $P^{(i)}$ eines Primideals läßt in dem aus dem Nullstellenkörper abgeleiteten Galoisschen Körper die explizite Zerlegung zu:}
\[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\]
\emph{wo $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ je ein zusammengehöriges von $t_{1i},\ldots,t_{ni}$ unabhängiges Nullstellensystem der ursprünglichen Unbestimmten $y$ darstellt, verschiedenen $\nu$ verschiedene Linearfaktoren entsprechen und wo der Exponent $\delta$ bei vollkommenem Körper $\mathsf{P}$ den Wert Eins, bei unvollkommenem den Wert $p^f$ ($f\geqq0$) hat. Dadurch ist bei Adjunktion neuer Unbestimmten $v$ die Zerlegung der in bilinearen Verbindungen der $u$ und $v$ an Stelle der $u_{\mu\nu}$ geschriebenen Elementarteilerform mitbestimmt:}
\[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\]
\emph{wo $\delta$ die gleiche Bedeutung wie oben hat. Ebenso ist die Zerlegung der Norm eines Primideals oder eines Primärideals mit $\frakp$ als zugehörigem Primideal -- als Potenz von $P^{(i)}$ -- mitgegeben.}

Als \emph{Korollar} aus Satz IV kommt noch: \emph{Stimmen zwei Primideale in ihrer Elementarteilerform $P^{(i)}$ überein, so sind sie identisch.}

Der \NFolio{24}{247}Beweis von Satz IV wird auf den Nachweis hinauskommen, daß die Elementarteilerform $P^{(i)}$ mit der Fundamentalgleichung des Erweiterungskörpers $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ von $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ identisch ist. Vorerst gehe man -- um Einblick in die Abhängigkeit von den Unbestimmten $u_{\mu\nu}$ bzw. $t_{\mu\nu}$ zu gewinnen -- auf den Restklassenkörper $(\bar{\mathfrak{K}})$ von $\bar{\frakp}$ über, der nach dem bei der Definition des algebraischen Rangs Gesagten vom algebraischen Rang $n-i$ in bezug auf $(\bar{\mathsf{P}})$ werden muß, wo $(\bar{\mathsf{P}})$ den durch Elemente aus $\mathsf{P}$ repräsentierten Teilkörper bedeutet. Denn $(\mathfrak{K})$ entsteht durch Adjunktion der Unbestimmten $u$ bzw. $t$ zu einem $(\bar{\mathfrak{K}})$ isomorphen Teilkörper, der durch Quotientenbildung aus allen und nur den Klassen hervorgeht, die durch Polynome aus $\bar{\mathfrak{J}}$ repräsentiert werden können, wobei $(\bar{\mathsf{P}})$ und $(\mathsf{P})$ einander entsprechen. Der algebraische Rang von $(\mathfrak{K})$ in bezug auf $(\mathsf{P}(u))$ ist also gleich dem dieses Teilkörpers in bezug auf $(\mathsf{P})$, und somit wegen des Isomorphismus gleich dem von $(\bar{\mathfrak{K}})$ in bezug auf $(\bar{\mathsf{P}})$. Da $(\bar{\mathfrak{K}})$ sich rational, mit Koeffizienten aus $(\bar{\mathsf{P}})$, aus den Klassen $(y_1),\ldots,(y_n)$ ableiten läßt, müssen also unter diesen Klassen $(n-i)$ algebraisch unabhängige sein, und $(\bar{\mathfrak{K}})$ entsteht als endlicher algebraischer Erweiterungskörper dieses durch Adjunktion der $(n-i)$ Klassen zu $(\bar{\mathsf{P}})$ erzeugten Teilkörpers\footnote{Diese Bemerkung zeigt, daß Satz III mit Korollar direkt für den Nullstellenkörper $\bar{\mathfrak{K}}$ von $\bar{\frakp}$ hätte ausgesprochen und bewiesen werden können. Durch den Übergang zum transformierten Ideal wird aber erst erreicht, daß in den größten primären Komponenten gleicher Dimension eines beliebigen Ideals bei den Nullstellen die gleichen Parameter auftreten; und damit ergibt sich erst der Zusammenhang mit Norm und Elementarteilerform eines beliebigen Ideals.}.

Adjungiert man nur die in $x_{i+1},\ldots,x_n$ auftretenden Unbestimmten $t_{\sigma\tau}$, so entsteht wieder ein Restklassenkörper, der die Klassen $(y_1),\ldots,(y_n)$ und $(x_{i+1}),\ldots,(x_n)$ enthält und endlicher algebraischer Erweiterungskörper von $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ wird -- es handelt sich dabei um Körper, die zu Teilkörpern von $(\mathfrak{K})$ isomorph sind, nicht damit identisch; da bei verschiedenen Unbestimmten die Restklassen zwar durch dieselben Elemente repräsentiert werden, aber nicht identisch sind, da sie nicht die gleichen Elemente enthalten. Bei der Abhängigkeit der Klassen $(y)$ von $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ gehen also nur die Unbestimmten $t_{\sigma\tau}$ ein; man bilde jetzt, durch Adjunktion von $t_{1i},\ldots,t_{ni}$, die Klasse $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$, und es seien $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ die $r$ verschiedenen konjugierten Werte, welche in dem in bezug auf $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$ Galoisschen Körper gelegen sind. Dann wird -- je nachdem es sich um Erweiterungen erster Art handelt oder nicht -- das Produkt über die Faktoren $t-(x_{i\nu})$ oder über ihre $p^f$-ten Potenzen eine Primfunktion $(G)$ in bezug auf $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$; denn da es Elemente vom Grade $r\cdot p^f$ gibt (§ 1, 15.), muß notwendig $(x_i)$ ein \NFolio{24}{248}solches sein, da jedes Element durch Spezialisierung der $t_{1i},\ldots,t_{ni}$ entsteht; $(x_i)$ wird aber Nullstelle von $(G)$. Geht man zu dem isomorphen Nullstellenkörper von $\frakp$ und dem daraus abgeleiteten Galoisschen Körper über, so läßt also hier $G$ eine Zerlegung in Linearfaktoren $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$ bzw. ihre $p^f$-ten Potenzen zu. Nun wird aber, da $(G)$ für $t=(x_i)$ verschwindet, $G(x_i)$ durch $\frakp$ und somit durch $P^{(i)}$ teilbar, und als Primfunktion in bezug auf $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ und als primitiv in $x_{i+1},\ldots,x_n$ mit $P^{(i)}$ identisch; somit ist die erste Zerlegung von Satz IV bewiesen.

Um zu der zweiten Zerlegung überzugehen, ist zu bemerken, daß die Eigenschaft, Erweiterung erster Art zu sein oder nicht, bei Adjunktion von Unbestimmten erhalten bleibt. Bildet man also, nach Adjunktion von $v_1,\ldots,v_i$ und aller $t_{\mu\nu}$, die Klasse $(z)=(v_1x_1+\cdots+v_ix_i)$ und die konjugierten Klassen $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$, so wird das Produkt über alle $t-(z_\nu)$ bzw. ihre $p^f$-ten Potenzen wieder eine Primfunktion $(H)$, die für $t=(z)$ verschwindet. Somit wird $H$ wie oben als Produkt von Linearfaktoren darstellbar und mit der Elementarteilerform des aus $\frakp$ durch Zusammensetzen der Transformation (1) mit $z=v_1x_1+\cdots+v_ix_i$ abgeleiteten Primideals identisch; diese Elementarteilerform entsteht aber -- wegen der gegenseitigen Spezialisierung -- aus $P^{(i)}$ dadurch, daß die $u_{\mu\nu}$ durch gewisse bilineare Verbindungen der $u$ und $v$ ersetzt werden\footnote{Vgl. H.-N., § 7.}. Mit diesen Zerlegungen ist aber auch die Zerlegung der Norm als Potenz von $P^{(i)}$ mitgegeben\footnote{Es handelt sich bei Erweiterungen erster Art, also insbesondere bei vollkommenen Körpern, um die erste Potenz; bei unvollkommenen Körpern aber um die $p^g$-te Potenz, wie in § 6, Satz XIII und XIV, gezeigt werden wird.}, ebenso die von Norm und Elementarteilerform eines Primärideals mit $\frakp$ als zugehörigem Primideal.

Stimmen schließlich zwei Primideale in der Elementarteilerform $P^{(i)}$ überein, so stimmen sie als Folge der obigen Zerlegung in ihren Nullstellen überein, sind also gegenseitig durch einander teilbar und somit identisch.

\subsection*{§ 4. Arithmetische Fassung des Dimensionsbegriffes.}

Eine erste von der Einführung transformierter Ideale unabhängige Fassung des Dimensionsbegriffes ist gegeben durch

\srcspaced{Satz V.} \emph{Die Dimension eines Primideals ist gegeben durch den algebraischen Rang seines Restklassenkörpers. Die Höchstdimension eines Ideals ist gleich der höchsten der Dimensionszahlen seiner zugehörigen Primideale.}

Der \NFolio{24}{249}erste Teil von Satz V war bewiesen in der ersten Bemerkung zu Satz IV, wo gezeigt war, daß der algebraische Rang des Restklassenkörpers $(\bar{\mathfrak{K}})$ von $\bar{\frakp}$ gleich dem des Restklassenkörpers $(\mathfrak{K})$ von $\frakp$ wird, also gleich der Dimension von $\frakp$ in Übereinstimmung mit § 1, 8. Zum Beweis des zweiten Teiles sei $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ eine kürzeste Darstellung durch größte primäre Komponenten; dann kann vorerst kein $\frakq$, als Teiler von $\frakm$, höhere Dimension besitzen als $\frakm$. Das Produkt aller $\frakq$ wird aber durch $\frakm$ teilbar, und somit auch das Produkt aller Elementarteilerformen der einzelnen $\frakq$; ist somit $(n-i)$ die höchste der Dimensionszahlen der $\frakq$, so enthält $\frakm$ ein Polynom $G^{(i)}\ne0$, kann also auch nicht von höherer Dimension sein als $n-i$. Die Dimensionszahlen der $\frakq$ stimmen aber nach Satz I mit denen ihrer zugehörigen Primideale überein. Definiert man ohne Einführung transformierter Ideale die Dimension eines Primideals durch den algebraischen Rang des Restklassenkörpers, so gibt der zweite Teil von Satz V die Definition der Höchstdimension eines beliebigen Ideals.

Um den Dimensionsbegriff andererseits durch Ketten von Primidealen fassen zu können, was wieder unabhängig von der Einführung transformierter Ideale wird, ist in Ergänzung von Satz II zu zeigen:

\srcspaced{Satz VI.} \emph{Jedes vom Einheitsideal verschiedene Primideal besitzt -- nach eventueller Adjunktion von Unbestimmten -- mindestens ein Primideal als Teiler, dessen Dimension um genau eine Einheit abgenommen hat.}

Ist nämlich $\frakp$ von der Dimension $(n-i)>0$ und bedeutet $v$ eine neue Unbestimmte, so wird
$
 \frakc=(\frakp,x_i-v)
$
ein Ideal von der gesuchten Eigenschaft. Das folgt aus einer isomorphen Zuordnung; es kommt $\frakc=(\frakp^*,x_i-v)$, wo $\frakp^*$ aus $\frakp$ dadurch entstanden ist, daß $x_i$ durch die Unbestimmte $v$ ersetzt ist und $v$ dem Koeffizientenbereich adjungiert wird; ebenso entstehen die Restklassen durch Ersetzen der Klasse $(x_i)$ durch $(v)$. Nun geht aber $\frakp$ in sich über, wenn $x_i$ zu $\mathsf{P}(u)$ adjungiert wird; aus
$
 h(x_i)f(x)\equiv0(\frakp)$, $h(x_i)\ne0
$
folgt nämlich notwendig $f(x)\equiv0(\frakp)$; denn enthielte $\frakp$ ein nur von $x_i$ abhängiges Polynom, so enthielte es auch ein nur von $x_n$ abhängiges, wäre also gegen Voraussetzung höchstens von der Dimension Null. Bei der Zuordnung $v\sim x_i$ entspricht also der Nullklasse nach $\frakc$ notwendig die Nullklasse nach $\frakp$, und natürlich gilt auch das Umgekehrte. Somit ergibt sich eine isomorphe Zuordnung zwischen dem Restklassensystem nach $\frakp$ und $\frakc$; letzteres besitzt also keine Nullteiler, $\frakc$ wird Primideal. Vermöge dieser isomorphen Zuordnung entspricht der algebraischen Abhängigkeit zwischen $(x_i)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ eine Relation zwischen $(x_{i+1}),\ldots,(x_n)$ in bezug auf $(\mathsf{P}(u,v))$, während für $\lambda=1,\ldots,i-1$ \NFolio{24}{250}die Abhängigkeiten zwischen $(x_\lambda)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ als solche erhalten bleiben und daher den algebraischen Rang nicht weiter erniedrigen; der algebraische Rang hat um genau eine Einheit abgenommen. War $\frakp$ von der Dimension Null, so wird $\frakc$ das Einheitsideal; das obige Resultat bleibt also erhalten. Im ursprünglichen Bereich $\bar{\mathfrak{J}}$ wird somit
$
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n)
$,
wo $v_\lambda$ für $-t_{\lambda i}$ gesetzt ist, ein Ideal von der gesuchten Beschaffenheit. Enthält $\mathsf{P}$ insbesondere unendlich viele Elemente, so lassen sich $v,v_1,\ldots,v_n$ immer so zu Elementen aus $\mathsf{P}$ spezialisieren, daß Norm und Elementarteilerform und somit die Dimension von $\bar{\fraka}$ gleich wird der des spezialisierten Ideals $\frakb$\footnote{Vgl. H.-N., letzter Absatz von § 7.}, wobei die Elementarteilerform allerdings nicht Primfunktion zu bleiben braucht. Nach Satz V besitzt aber $\frakb$ mindestens ein zugehöriges Primideal der gesuchten Dimension; geht man wieder zu $\bar{\mathfrak{J}}$ zurück, so gilt hier also Satz VI ohne Adjunktion irgendwelcher Unbestimmten.

Satz II und Satz VI ergeben unmittelbar die gewünschte Fassung nach

\srcspaced{Satz VII.} \emph{Ein Primideal $\frakp$ ist von der Dimension $n-i$, wenn es -- bei eventueller Adjunktion von Unbestimmten -- mindestens eine Kette von $1+(n-i)+1$ Primidealen gibt}
\[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\]
\emph{von denen jedes ein echter Teiler des unmittelbar vorangehenden ist, wenn aber keine derartige Kette von größerer Gliederzahl existiert. Diese Definition gilt auch im ursprünglichen Bereich, und zwar ohne Einführung irgendwelcher Unbestimmten, wenn $\mathsf{P}$ unendlich viele Elemente enthält}\footnote{Diese Kettendefinition der Dimension ergibt im Fall des algebraischen Zahlkörpers die Dimension Null für die gewöhnlichen Primideale, die Dimension $-1$ für das Einheitsideal und die Dimension $1$ für das Nullideal; tatsächlich genügt ja auch letzteres der Definition der Primideale -- im Körper ist ein Produkt von nicht verschwindenden Größen stets von Null verschieden. Satz II bleibt bei dieser Definition der Dimension im algebraischen Zahlkörper erhalten.}.

Vorerst ist klar, daß das letzte Element der Kette gleich dem Einheitsideal werden muß -- das der Definition des Primideals genügt --, da sich sonst die Kette durch Zufügung von $\frako$ verlängern ließe; für $\frako$ selbst ergibt sich nach Satz VII die Dimension $-1$ in Übereinstimmung mit § 1, 8. Sei jetzt $\frakp$ von $\frako$ verschieden und von der Dimension $n-i$, so kann die Gliederzahl der Kette höchstens $1+(n-i)+1$ betragen, da nach Satz II nicht zwei Primideale gleicher Dimension auftreten können. Es existiert aber nach Satz VI -- bei eventueller Adjunktion neuer Unbestimmten -- mindestens eine Kette dieser Gliederzahl, indem die Dimension \NFolio{24}{251}bei jedem Glied der Kette um genau eine Einheit abgenommen hat. Legt man Satz VII als Definition der Dimension zugrunde -- eine Definition, die sich offenbar genau gerade so im ursprünglichen Bereich aussprechen läßt und bei der nach Satz VI die Einführung von Unbestimmten unnötig wird, wenn $\mathsf{P}$ unendlich viele Elemente besitzt --, so ist die Definition der Höchstdimension eines beliebigen Ideals wieder durch den zweiten Teil von Satz V gegeben.

\subsection*{§ 5. Einordnung der Grundideale und ihrer Komponenten in die allgemeine Idealtheorie. Nullstellen der Ideale.}

Es handelt sich um die Charakterisierung der Grundideale und ihrer Komponenten (§ 1, 7.) durch isolierte Komponenten der Zerlegung (§ 1, 13.) im Sinne der allgemeinen Idealtheorie. Diese Charakterisierung wird das Parallelgehen der Zerlegungssätze der Normen mit denen der allgemeinen Idealtheorie zeigen und wird gestatten, die in § 3 für Primideale und Primärideale gegebene Theorie der Nullstellen für beliebige Ideale auszusprechen. Für die Grundideale gilt

\srcspaced{Satz VIII.} \emph{Die Grundideale $i$-ter Stufe $\frakg_i$ sind die isolierten Komponenten der Zerlegung, die eindeutig bestimmt sind durch die Gesamtheit der zugehörigen Primideale der Dimensionen $n-1,n-2,\ldots,n-i$. Sind alle zugehörigen Primideale von derselben Dimension, so wird auch das Ideal von dieser Dimension; d. h. es tritt nur ein Faktor $R^{(i)}$ der Norm auf; allgemein besitzt die Norm so viele von der Einheit verschiedene Faktoren $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$, als verschiedene Dimensionszahlen unter den zugehörigen Primidealen auftreten.}

Dem Beweise vorausgeschickt sei

\srcspaced{Hilfssatz VI.} \emph{Ist ein Ideal dargestellt als kleinstes gemeinsames Vielfaches, $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$, so wird sein Grundideal $\frakg_i$ kleinstes gemeinsames Vielfaches der Grundideale $i$-ter Stufe $\frakh_i$ der $\fraka$.}

Denn aus
\[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\qquad\hbox{folgt}\qquad
 b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\]
es wird also $\frakg_i$ durch $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$ teilbar. Umgekehrt folgt aus
\[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\ne0
\]
auch
\[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\]
und damit die umgekehrte Teilbarkeit, womit der Hilfssatz bewiesen ist.

Seien jetzt die zugehörigen Primideale von $\frakm$ nach der Dimension angeordnet (wo natürlich gewisse Dimensionen auch fehlen können, $j_\lambda=0$)
\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\]
wo \NFolio{24}{252}allgemein $\frakp_{\lambda,\kappa}$ ein Primideal der Dimension $n-\lambda$ bezeichnet; $\frakq_{\lambda,\kappa}$ sei das in einer festen gegebenen Zerlegung von $\frakm$ auftretende entsprechende primäre Ideal. Dann wird das Grundideal $i$-ter Stufe nach Definition gleich dem Einheitsideal für alle $\frakq_{\lambda,\kappa}$, für die $\lambda>i$ ist; für $\lambda\leqq i$ aber wird nach Satz I dieses Grundideal gleich $\frakq_{\lambda,\kappa}$. Somit kommt nach Hilfssatz VI:
{\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}}
und diese Darstellung läßt $\frakg_i$ als isolierte Komponente der Zerlegung erkennen, da keines der zu $\frakg_i$ gehörigen Primideale in einem der übrigen Primideale, die sämtlich von niedrigerer Dimension sind, aufgehen kann.

Treten speziell unter den zugehörigen Primidealen nur solche der Dimension $n-i$ auf, so wird $\frakg_0,\ldots,\frakg_{i-1}$ nach (5) gleich dem Einheitsideal, $\frakg_i=\frakg_{i+1}=\cdots=\frakm$; es wird also $R_\frakm=R^{(i)}$. Sind aber Primideale verschiedener Dimension vorhanden, ist etwa $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ von Null verschieden, so wird nach (5):
\[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\]
aber
\[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\]
es werden also die Faktoren $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$ und nur diese von der Einheit verschieden\footnote{Aus Satz VIII ergibt sich wieder unter Beachtung von Hilfssatz II, daß die Grundideale -- als kleinste gemeinsame Vielfache von transformierten Idealen -- transformierte Ideale werden. Da Satz VIII nur auf Sätzen aus H.-N. beruht, wo diese Tatsache nicht benutzt wird, so ergibt sich damit ein neuer Beweis, der zugleich den inneren Grund aufdeckt. Der Satz wird bei H.-N. nur bei der Theorie der Nullstellen verwendet, die ja hier neu entwickelt ist.}.

Vermöge Satz VIII läßt sich Satz I verschärfen zu

\srcspaced{Satz IX.} \emph{Ein Ideal ist dann und nur dann primär, wenn seine Elementarteilerform -- und folglich seine Norm -- eine Primärfunktion ist.}

Daß die Bedingung für primäre Ideale erfüllt ist, war in Satz I gezeigt. Sei jetzt umgekehrt die Elementarteilerform von $\frakm$ gegeben durch $Q^{(i)}=(P^{(i)})^\rho$, wo $P^{(i)}$ eine Primfunktion bedeutet. Dann sind nach Satz VIII alle Primideale von $\frakm$ von derselben Dimension $n-i$. Aus $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ ergibt sich:
\[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{also}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{und somit}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\]
Da nun alle $\frakp_\lambda$ von der Dimension $n-i$ sind, und $P^{(i)}$ eine Primfunktion bedeutet, so wird $P^{(i)}$ gleich der Elementarteilerform von jedem $\frakp_\lambda$. Somit stimmen nach dem Korollar zu Satz IV alle $\frakp_\lambda$ überein; es kann also, da es sich um größte primäre Komponenten handelt, nur ein $\frakp$ auftreten; $\frakm$ wird primär, wobei für $\rho=1$ \NFolio{24}{253}der Spezialfall prim nicht ausgeschlossen ist. Satz VIII und Satz IX führen zur Einordnung der Komponenten der Grundideale nach

\srcspaced{Satz X.} \emph{Die Komponente $\frakr_\lambda$ des Grundideals $\frakg_i$, die dem größten primären Faktor $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ von $R^{(i)}$ entspricht, ist gegeben durch die isolierte Komponente der Zerlegung, die eindeutig bestimmt ist durch die zugehörigen Primideale der Dimensionen $n-1,\ldots,n-i+1$ und durch dasjenige Primideal von der Dimension $n-i$, dessen Elementarteilerform gleich $P_\lambda^{(i)}$ wird. Zugehörige Primideale und größte primäre Faktoren der Norm entsprechen sich eineindeutig.}

Nach § 1, 7. stimmen die $\frakr_\lambda$ mit ihrem Grundideal $i$-ter Stufe überein, und besitzen $\frakg_{i-1}$ als Grundideal $(i-1)$-ter Stufe; sie lassen also nach Satz VIII bzw. (5) eine kürzeste Darstellung zu:
$
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}]
$,
wo alle $\frakq$ von der Dimension $n-i$ sind und zu verschiedenen Primidealen gehören. Nach der Definition von $Q_\lambda^{(i)}$ kommt -- unter Berücksichtigung, daß $\frakr_\lambda$ mit seinem Grundideal $i$-ter Stufe übereinstimmt --:
\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa});
 \quad(\kappa=1,\ldots,t_\lambda)
\quad\hbox{und folglich}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{also}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})
 \quad\hbox{und somit}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\]
woraus wie beim Beweise von Satz IX folgt, daß in der Darstellung von $\frakr_\lambda$ nur \emph{ein} $\frakq_\lambda$ und zugehöriges $\frakp_\lambda$ der Dimension $n-i$ auftreten kann; und daß die Elementarteilerform von $\frakp_\lambda$ durch $P_\lambda^{(i)}$ gegeben ist. Es ist $\frakp_\lambda$ als zugehöriges Primideal von $\frakm$ nachzuweisen und zu zeigen, daß $\frakq_\lambda$ in mindestens einer Darstellung von $\frakm$ durch größte primäre Komponenten wirklich auftritt; dann ist damit auch $\frakr_\lambda$ als isolierte Komponente der Zerlegung erkannt, da kein Primideal in einem von gleicher oder niedrigerer Dimension aufgehen kann und zwar als Komponente, die bestimmt ist durch $\frakp_\lambda$ und alle zugehörigen Primideale höherer Dimension. Zu diesem Nachweis ist nur zu zeigen, daß $\frakq_\lambda$ in einer kürzesten Darstellung von $\frakg_i$ auftritt, da sich eine solche nach Satz VIII immer zu einer kürzesten Darstellung von $\frakm$ ergänzen läßt; es ist also nur zu zeigen, daß die Darstellung
$
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
$
eine kürzeste wird. Ginge nun etwa $\frakq_\lambda$ in seinem Komplement auf, wäre also $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ durch $\frakq_\lambda$ teilbar, so würde daraus wegen $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$ die Teilbarkeit einer Potenz von $\frakq_\mu$ durch $\frakq_\lambda$ folgen für $\mu\ne\lambda$; es würden also, da die zugehörigen Primideale $\frakp_\mu$ und $\frakp_\lambda$ beide gleicher Dimension sind, diese Primideale nach Satz II übereinstimmen; das ist aber unmöglich, da ihre Elementarteilerformen $P_\mu^{(i)}$ \NFolio{24}{254}und $P_\lambda^{(i)}$ nach Definition verschieden sind. Die Darstellung von $\frakg_i$, der nach Satz VIII \emph{alle} zugehörigen Primideale der Dimension $n-i$ entsprechen, zeigt weiter, daß jedem solchen Primideal auch wirklich ein größter primärer Faktor der Norm entspricht; das eineindeutige Entsprechen ist somit bewiesen.

Satz X ergibt unmittelbar die Übertragung von Satz IV nach

\srcspaced{Satz XI.} \emph{Die einzelnen größten primären Faktoren $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ der Norm lassen eine Produktdarstellung zu:}
\[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\]
\emph{wo $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ je ein zusammengehöriges, von $t_{1i},\ldots,t_{ni}$ unabhängiges Nullstellensystem des zugehörigen Primideals $\frakp_\lambda$ in den ursprünglichen Unbestimmten $y$ darstellt, und $\delta_\lambda$ den Wert Eins oder $p^{f_\lambda}$ besitzt; dadurch ist die Zerlegung der Norm in Linearfaktoren vollständig gegeben. Der Grad von $Q_\lambda^{(i)}$ gibt den Grad des durch Restklassen aus $\frakg_{i-1}$ repräsentierten Teilrings der Restklassen nach der isolierten Komponente $\frakr_\lambda$, und zwar in bezug auf den durch Quotientenbildung abgeleiteten Restklassenteilkörper $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; bei primären Idealen handelt es sich also um den Ring aller Restklassen. Bei Adjunktion neuer Unbestimmten $v$ kommt noch die Zerlegung:}
\[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

Es handelt sich, da $P_\lambda^{(i)}$ nach Satz X als Elementarteilerform von $\frakp_\lambda$ erkannt, tatsächlich nur um das Einsetzen der Zerlegung von Satz IV; die Bemerkung über den Grad aber ist nur eine andere Fassung des in § 1, 5. und 7. Gesagten\footnote{Ebenso ist auch die in Anm. 2) von H.-N. erwähnte Fassung der Multiplizität eine unmittelbare Folge von Satz X. Denn das Restklassensystem $\frakg_{i-1}\mid\frakr_\lambda$ ist -- bei Adjunktion von $x_{i+1},\ldots,x_n$ -- isomorph zu $\frakt_\lambda\mid\frakr_\lambda$, wo $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$ gesetzt ist, wie das Zurückgehen auf Moduln aus Linearformen (H.-N., Satz V) in Anbetracht der Teilerfremdheit der $Q_\mu^{(i)}$ unmittelbar zeigt; $\frakt_\lambda\mid\frakr_\lambda$ wird isomorph zu $\frakt_\lambda\mid\frakq_\lambda$. Dabei entsteht $\frakt_\lambda$ aus dem Komplement von $\frakq_\lambda$ bei Adjunktion von $x_{i+1},\ldots,x_n$.}.

\subsection*{§ 6. Charakterisierung der Primideale und eigentlichen Primärideale durch Elementarteilerform und Norm.}

In Satz IX waren die Primärideale durch Elementarteilerform und Norm charakterisiert, aber nur in der Art, daß prim als Spezialfall von \NFolio{24}{255}primär zu betrachten war. Es handelt sich jetzt um die Trennung von Primidealen und eigentlichen Primäridealen; die Überlegungen werden denen von § 3 parallel laufen. Bedingungen, die entweder notwendig oder hinreichend sind, lassen sich leicht angeben nach

\srcspaced{Satz XII.} \emph{Eine notwendige Bedingung für ein Primideal ist, daß die Elementarteilerform Primfunktion ist, eine hinreichende, daß die Norm Primfunktion ist. \textup{M. a. W.} die Elementarteilerform eines Primideals ist stets eine Primfunktion, die Norm eines eigentlichen Primärideals stets eine eigentliche Primärfunktion.}

Daß die Elementarteilerform eines Primideals eine Primfunktion wird, war schon in Satz I gezeigt. Sei jetzt die Norm $R_\frakq$ gleich einer Primfunktion; es ist zu zeigen, daß bei dieser Voraussetzung jeder echte Teiler $\fraka$ von $\frakq$ von niedrigerer Höchstdimension wird, wodurch $\frakq$ nach Satz II als Primideal erkannt ist. In der Tat wird nach § 1, 6. der erste Faktor der Norm $R_\fraka$, der von dem entsprechenden von $R_\frakq$ verschieden ist, ein echter Teiler; wegen $R_\frakq=P^{(i)}$ muß somit der Faktor $R^{(i)}$ von $R_\fraka$ gleich einem echten Teiler von $P^{(i)}$, also gleich der Einheit werden; $\fraka$ wird von niedrigerer Höchstdimension.

Ein zweiter einfacher Beweis beruht auf dem auch dem folgenden Satz zugrunde liegenden

\srcspaced{Hilfssatz VII.} \emph{Das durch Polynome $H^{(i)}$ repräsentierte System der Restklassen nach der Elementarteilerform $E^{(i)}$ eines Primärideals -- allgemeiner eines Ideals, das nur zugehörige Primideale der Dimension $n-i$ besitzt -- ist isomorph einem Teilsystem der Restklassen nach diesem Ideal. Der Grad der Elementarteilerform gibt den Grad dieses Restklassensystems in bezug auf den Quotientenkörper $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ an.}

In der Tat läßt sich eine Zuordnung herstellen dadurch, daß die durch gleiche Polynome $H^{(i)}$ repräsentierten Klassen einander zugeordnet werden; Summe und Produkt entsprechen dabei Summe und Produkt. Die Zuordnung ist aber auch eineindeutig; denn alle der Nullklasse nach dem Ideal angehörenden Polynome $H^{(i)}$ sind nach Definition durch $E^{(i)}$ teilbar; der Nullklasse entspricht also die Nullklasse nach $E^{(i)}$, und natürlich gilt auch das Umgekehrte.

Sei jetzt die Norm eines Ideals eine Primfunktion $P^{(i)}$, also mit der Elementarteilerform identisch. Folglich stimmen die Grade der Restklassensysteme nach der Elementarteilerform $P^{(i)}$ und nach $\frakq$ in bezug auf $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ überein; das dem Restklassensystem nach $P^{(i)}$ isomorphe Teilsystem erschöpft also die Restklassen nach $\frakq$; und da dies System keine Nullteiler besitzen kann, wird $\frakq$ Primideal.

Im allgemeinen läßt Satz XII \NFolio{24}{256}sich nicht zu notwendigen und hinreichenden Bedingungen verschärfen, wie weiter unten an Beispielen gezeigt werden wird. Dagegen ist dies der Fall, wenn der Koeffizientenbereich $\mathsf{P}$ ein vollkommener Körper (§ 1, 14.) ist, nach

\srcspaced{Satz XIII.} \emph{Ist der Koeffizientenbereich $\mathsf{P}$ ein vollkommener Körper, so werden Norm und Elementarteilerform eines Primideals Primfunktionen und folglich identisch, Norm und Elementarteilerform eines eigentlichen Primärideals eigentliche Primärfunktionen. Die Bedingung, daß die Elementarteilerform Primfunktion ist, ist also bei vollkommenem Körper eine notwendige und hinreichende für ein Primideal; statt der Elementarteilerform kann in der Bedingung auch die Norm stehen.}

Unter Berücksichtigung von Satz XII wird Satz XIII bewiesen sein, wenn gezeigt ist, daß bei vollkommenem Körper das Ideal Primideal wird, sobald die Elementarteilerform Primfunktion ist; und daß dann die Norm gleich dieser Primfunktion wird. Nun war in Hilfssatz V, § 3 gezeigt, daß bei vollkommenem Körper die Elementarteilerform eine Primfunktion \emph{erster Art} wird, sobald sie überhaupt Primfunktion ist. Bedeutet daher $(\mR)$ den durch Adjunktion von $(x_i)$ zu $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ entstandenen Restklassenkörper $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ nach $P^{(i)}$, so wird $(x_i)$ Nullstelle der Primfunktion erster Art $(P^{(i)})$, und folglich sind, wie etwa die Lagrangesche Formel zeigt, $(y_1),\ldots,(y_n)$ in $(\mR)$ enthalten. Das nach Hilfssatz VII zu $(\mR)$ isomorphe Teilsystem der Restklassen nach dem betrachteten Ideal $\frakq$ -- wobei es sich nur um Auftreten von Nennern aus $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ handelt -- enthält also die Restklassen $(y_1),\ldots,(y_n)$ und erschöpft folglich das Restklassensystem nach $\frakq$; da es aber als zu $(\mR)$ isomorph keine Nullteiler besitzen kann, wird $\frakq$ Primideal. Der Grad dieses Restklassenkörpers $(\mathfrak{K})$ von $\frakq$ in bezug auf $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ wird gleich dem Grad der Norm von $\frakq$; andererseits wegen des Isomorphismus zu $(\mR)$ gleich dem Grad der Elementarteilerform $P^{(i)}$; somit müssen Norm und Elementarteilerform übereinstimmen.

Bei unvollkommenem Körper läßt Satz XII immerhin noch die Verschärfung zu:

\srcspaced{Satz XIV.} \emph{Ist der Koeffizientenbereich $\mathsf{P}$ ein unvollkommener Körper von der Charakteristik $p$, so wird die Norm eines Primideals die $p^g$-te Potenz der Elementarteilerform; es wird $0\leqq g\leqq(i-1)f$, wo $f$ den Exponenten der Elementarteilerform, $n-i$ die Dimension des Primideals bedeutet.}

Satz XIV kommt auf die Behauptung hinaus, daß der Restklassenkörper $(\mathfrak{K})$ von $\frakp$ vom Grade $p^g$ ($g\geqq0$) in bezug auf den zu $(\mR)$ isomorphen Teilkörper $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ wird. Das wird aber unmittelbar aus den in § 1, 15. angegebenen Steinitzschen Sätzen folgen, genauer aus

\srcspaced{Hilfssatz VIII.} \emph{Ist $\mathfrak L$ eine endliche Erweiterung des unvollkommenen Körpers $\Omega$ vom reduzierten Grade $r$ und Exponenten $f$, $\mathfrak L_0$ der in $\mathfrak L$ enthaltene Körper erster Art, $\mathfrak M$ ein Zwischenkörper von $\mathfrak L_0$ und $\mathfrak L$, so wird der Grad jedes Elementes aus $\mathfrak L$ in bezug auf $\mathfrak M$ eine Potenz von $p$, wo $p$ die Charakteristik von $\Omega$ bedeutet.}

Denn es gehört die $p^{f'}$-te Potenz ($f'\leqq f$) jedes Elementes $z$ aus $\mathfrak L$ zu $\mathfrak L_0$; somit wird $z$ Nullstelle einer Primfunktion $G(t)=(t-z)^{p^{f'}}$ mit Koeffizienten aus $\mathfrak L_0$. Sei $H(t)=(t-z)^\delta$ die Primfunktion in $\mathfrak M$ mit \NFolio{24}{257}der Nullstelle $z$; dann hat $H(t)$ auch Koeffizienten aus $\mathfrak L_0(z)$ und somit gehören die Koeffizienten von $H(t)$ dem Durchschnittskörper von $\mathfrak M$ und $\mathfrak L_0(z)$ an, also einem Zwischenkörper von $\mathfrak L_0$ und $\mathfrak L_0(z)$. Der Grad von $z$ in bezug auf $\mathfrak M$ wird also gleich dem Grad in bezug auf diesen Zwischenkörper, somit als Teiler von $p^{f'}$ eine Potenz von $p$.

Zum Beweise von Satz XIV ist jetzt nur zu bemerken, daß der Körper $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ vom Grad $r\cdot p^f$ in bezug auf $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ sein muß, wenn $r$ den reduzierten Grad, $f$ den Exponenten von $(\mathfrak{K})$ bedeutet; und daß folglich der in $(\mathfrak{K})$ enthaltene Körper erster Art $(\mathfrak{K}_0)$ Teilkörper von $(\mR')$ sein muß. Denn da es Elemente vom Grade $r\cdot p^f$ in $(\mathfrak{K})$ gibt (§ 1, 15.), muß notwendig $(x_i)$ von diesem Grad sein, da alle Elemente aus $(\mathfrak{K})$ durch Spezialisierung der $t_{\mu\nu}$ in $(x_i)$ entstehen; der Exponent von $(\mathfrak{K})$ stimmt also mit dem Exponenten der Elementarteilerform überein und $(x_i)^{p^f}$ wird vom Grade $r$ und Element von $(\mathfrak{K}_0)$, somit primitives Element von $(\mathfrak{K}_0)$. Da aber $(\mathfrak{K})$ durch Adjunktion endlichvieler Elemente -- etwa $(x_1),\ldots,(x_{i-1})$ -- zu $(\mR')$ entsteht, ergibt die endlich oftmalige Anwendung von Hilfssatz VIII den gewünschten Beweis und zugleich die Abschätzung für $g$.\footnote{Vgl. hierzu die parallel laufenden Überlegungen bei A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, S. 279--298; insbesondere S. 288, wo der entsprechende Satz ohne Beweis ausgesprochen ist.}

Es seien jetzt noch die Beispiele nachgetragen, die zeigen, daß Satz XII sich im allgemeinen nicht über Satz XIV hinaus verschärfen läßt; es handelt sich um ein Primideal, dessen Norm gleich dem Quadrat der Elementarteilerform wird ($g>0$), und um eigentliche Primärideale, deren Elementarteilerform Primfunktionen werden; letzteres Beispiel zeigt zugleich, daß hier kein Analogon zu Satz XIV besteht, sondern daß die Norm eine beliebige Potenz der Elementarteilerform werden kann.

Der Koeffizientenbereich $\mathsf{P}$ entstehe durch Adjunktion zweier Unbestimmten $\lambda,\mu$ zu dem Körper der Restklassen modulo $2$, sei also ein unvollkommener Körper von der Charakteristik zwei. Es handle sich um das Ideal
$
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu)
$,
das Primideal sein muß, da das Restklassensystem $(\bar{\mathfrak{K}})$ dem Körper $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$ \NFolio{24}{258}isomorph wird. $(\bar{\mathfrak{K}})$ wird vom vierten Grad in bezug auf $(\bar{\mathsf{P}})$, vom reduzierten Grad $r=1$, vom Exponenten $f=2$; die Elementarteilerform $P^{(2)}$ wird also zweiten Grades, die Norm vierten Grades und somit Quadrat von $P^{(2)}$, wie auch die Moduldarstellung (3), § 1, 5. leicht nachrechnen läßt; es kommt
$
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
$
oder auch nach geeigneter Multiplikation:
$
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu)
$.

Es entstehe jetzt $\mathsf{P}$ durch Adjunktion der einen Unbestimmten $\lambda$ zu dem Körper der Restklassen modulo $2$, und es werde das Ideal
$
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
$
zugrunde gelegt. Als Elementarteilerform kommt durch die Spezialisierung $\mu=\lambda$ aus der oben angegebenen:
$
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2)
$,
also eine Primfunktion, da $t_{12}=(0)$, $t_{22}=(1)$ zu der Primfunktion $x_2^2+\lambda$ führt. $\bar{\frakq}$ wird aber eigentlich primär, da es $(y_1+y_2)^2$, aber nicht $(y_1+y_2)$ enthält. Die Norm muß gleich dem Quadrat, also gleich der $p$-ten Potenz, von $P^{(2)}$ werden, da die Anzahl der in bezug auf $\mathsf{P}$ linear unabhängigen Restklassen von $\bar{\frakq}$ gleich vier beträgt.

Daß dies letztere Analogon zu Satz XIV nicht immer erfüllt ist, zeige folgendes Beispiel: $\mathsf{P}$ entstehe durch Adjunktion der Unbestimmten $\lambda$ zu dem Restklassenkörper modulo $3$; es werde
$
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
$
zugrunde gelegt, so daß es sich also wie oben um ein eigentliches Primärideal handelt. Die Elementarteilerform wird -- unter Berücksichtigung, daß auch $y_2^3+\lambda$ durch $\bar{\frakq}$ teilbar -- gleich
$
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3
$,
 also Primfunktion; die Norm wird aber gleich dem Quadrat von $P^{(2)}$, da es sich um sechs linear unabhängige Restklassen nach $\bar{\frakq}$ handelt. Es tritt hier also nicht die $p^g$-te Potenz der Elementarteilerform auf.

Das erste Beispiel zeigt, daß bei unvollkommenem Körper als Koeffizientenbereich genau wie in algebraischen Zahlkörpern Primideale von höherem als dem ersten Grad auftreten können, wo $p^g$ als Grad des Primideals zu bezeichnen ist. Die weiteren Beispiele sind als Analogon zu Verzweigungsidealen aufzufassen, also dazu, daß eine Primzahl durch eine höhere Potenz eines Primideals, durch ein Primärideal teilbar wird; denn wie in Anmerkung~$^{10)}$ gezeigt, entspricht die Elementarteilerform der kleinsten ganzen rationalen Zahl, die durch ein Ideal in einem algebraischen Zahlkörper teilbar wird.

\subsection*{§ 7. Absolute Primideale.}

Ein Primideal mit Koeffizienten aus $\mathsf{P}$ wird als \emph{absolutes Primideal} bezeichnet, wenn es Primideal bleibt in dem algebraisch abgeschlossenen Körper $\mathsf{A}$, zu dem $\mathsf{P}$ sich erweitern läßt\footnote{Ein algebraisch abgeschlossener Körper ist bekanntlich ein solcher, in dem jedes Polynom \emph{einer} Unbestimmten in Linearfaktoren zerfällt. Existenz und wesentliche Eindeutigkeit des zu einem beliebigen Körper gehörenden algebraisch abgeschlossenen Körpers bei Steinitz.}. Entsprechend heißt eine Primfunktion ${P}$ mit Koeffizienten aus $\mathsf{P}$ \emph{absolute Primfunktion -- absolut irreduzibles Polynom} --, wenn ${P}$ \NFolio{24}{259}Primfunktion in $\mathsf{A}$ bleibt. Die Charakterisierung der absoluten Primideale wird geleistet durch

\srcspaced{Satz XV.} \emph{Eine notwendige und hinreichende Bedingung für ein absolutes Primideal besteht darin, daß seine Elementarteilerform -- die als ganz und primitiv in den $u$ vorausgesetzt werden darf -- eine absolute Primfunktion als Polynom der $x$ und $u$ wird. Die Elementarteilerform wird mit der Norm identisch, so daß die Bedingung sich auch für die Norm aussprechen läßt.}

Zum Beweise ist vorerst zu bemerken, daß allgemein Norm und Elementarteilerform bei algebraischer Erweiterung des Koeffizientenbereichs erhalten bleiben. Denn die einzelnen Faktoren $R^{(i)}$ bzw. $E^{(i)}$ sind definiert als größte gemeinsame Teiler im Polynomsinn, eine Eigenschaft, die bei algebraischer Erweiterung des Koeffizientenbereichs erhalten bleibt. Es bleibt also $P^{(i)}$ auch Elementarteilerform von $\frakp$ beim Übergang von $\mathsf{P}$ zu $\mathsf{A}$, also beim Übergang zu einem vollkommenen Körper als Koeffizientenbereich; denn jeder algebraisch abgeschlossene Körper ist vollkommen, wie die Definition unmittelbar zeigt. Nach Satz XIII ist daher eine notwendige und hinreichende Bedingung für $\frakp$ als absolutes Primideal, daß $P^{(i)}$ Primfunktion in bezug auf $\mathsf{A}(u)$ wird; also absolute Primfunktion als Polynom der $x$ und $u$, wenn $P^{(i)}$ als ganz und primitiv in den $u$ vorausgesetzt wird. Zugleich wird $P^{(i)}$ nach Satz XIII auch mit der Norm von $\frakp$ identisch, sobald $\mathsf{A}$ als Koeffizientenbereich zugrunde gelegt wird; also gilt nach dem oben Bemerkten das gleiche auch bei Zugrundelegung von $\mathsf{P}$, womit Satz XV bewiesen ist.

Für \emph{absolute Primfunktionen} ${P}$ mit Koeffizienten aus einem (endlichen) algebraischen Zahlkörper $\mathfrak K$ gilt nun der Satz\footnote{A. Ostrowski: a. a. O. (Anm.~$^{21)}$); Hilfssatz S. 296. -- Einfacherer Beweis bei E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), S. 26--33, Nr. 7.}, daß ${P}$ \emph{Primfunktion bleibt, genauer absolute Primfunktion modulo jedes Primideals aus} $\mathfrak K$, \emph{höchstens mit Ausnahme von endlich vielen Primidealen aus} $\mathfrak K$. Die Übertragung dieses Satzes auf absolute Primideale stützt sich auf

\srcspaced{Satz XVI.} \emph{Wird als Koeffizientenbereich an Stelle eines Körpers der Ring $\mathfrak o^*$ aller ganzen algebraischen Zahlen eines (endlichen) algebraischen Zahlkörpers $\mathfrak K$ zugrunde gelegt, so bleibt Norm und Elementarteilerform eines Polynomideals als Norm und Elementarteilerform erhalten modulo jedes Primideals aus $\mathfrak K$, höchstens mit Ausnahme von endlich vielen Primidealen aus $\mathfrak K$.}

Zum Beweise ist der zugrunde gelegte Polynombereich gegenüber § 1, 1. zu modifizieren. Es bestehe $\bar{\mathfrak{J}}$ \NFolio{24}{260}aus allen Polynomen in $y_1,\ldots,y_n$ mit Koeffizienten aus $\mathfrak o^*$, also ganzen algebraischen Zahlen aus $\mathfrak K$; der Koeffizientenbereich von $\mathfrak{J}$ sei $\mathfrak o^*[u]$, d. h. alle Polynome in $u$ mit Koeffizienten aus $\mathfrak o^*$. Ist $\bar{\frakm}$ ein Ideal in $\bar{\mathfrak{J}}$, so geht es vermöge (1) in ein transformiertes Ideal $\frakm$ in $\mathfrak{J}$ über. Es ist nachzuweisen, daß zur Bildung der Norm nur eine endliche Anzahl von Polynomen aus $\mathfrak o^*[u]$ im Nenner auftritt, woraus Satz XVI direkt folgen wird.

Dazu ist vorerst zu bemerken, daß die Moduldarstellung (3) in § 1, 5. zur Bildung der Einzelnorm hinauskommt auf eine Reduktion der Potenzen von $x_{i-1}$ modulo einem in $x_{i-1}$ regulären Polynom $C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{niedrigere Glieder}$\footnote{Vgl. dazu H.-N. § 4.}; dabei dürfen alle Koeffizienten von $C^{(i-1)}$, insbesondere also $U_{i-1}$, als Größen aus $\mathfrak o^*[u]$ angenommen werden. Da es sich um sukzessive Reduktion von $x_1,\ldots,x_{i-1}$ handelt, wird also die in den $x$ ganze Moduldarstellung auch ganz in $\mathfrak o^*[u]$ bis auf Potenzprodukte $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ im Nenner. Das Produkt $U_1U_2\cdots U_n$, aufgefaßt als Polynom in den $u$, definiert aber durch seine Koeffizienten ein Ideal $\mathfrak r^*$ aus $\mathfrak K$, das mithin nur durch endlich viele Primideale aus $\mathfrak K$ teilbar wird. Nimmt man $\frakp^*$ verschieden von diesen endlich vielen an, und legt als Koeffizientenbereich den Restklassenkörper nach $\frakp^*$ zugrunde, so bleibt also die ursprüngliche Moduldarstellung erhalten, indem nur jede Zahl aus $\mathfrak o^*$ durch ihre Restklasse nach $\frakp^*$ ersetzt wird.

Es lassen sich ferner Norm und Elementarteilerform, da sie nur bis auf Faktoren aus $\mathfrak o^*[u]$ bestimmt sind, auch in bezug auf $\mathfrak o^*[u]$ durch $\frakm$ teilbar annehmen. Sei bei dieser Annahme etwa $R^{(i)}=V_i(u)x_i^{l}+\hbox{niedrigere Glieder}$, so daß bei der Teilbarkeit aller $\rho$-reihigen Determinanten des durch $C^{(i-1)}$ bestimmten Moduls $\mathfrak M_{i-1}^*$ vom Rang $\rho$ nur Potenzen von $V_i$ außer den $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ im Nenner auftreten. Wählt man daher $\frakp^*$ auch noch verschieden von den endlich vielen Primidealen aus $\mathfrak K$, die in dem durch $V_1V_2\cdots V_n$ bestimmten Ideal aus $\mathfrak K$ aufgehen, so bleibt $R^{(i)}$ gemeinsamer Teiler dieser Determinanten bei Zugrundelegung des Restklassenkörpers nach $\frakp^*$ als Koeffizientenbereich und der Rang von $\mathfrak M_{i-1}^*$ bleibt erhalten, da $C^{(i)}$ eine $\rho$-reihige Determinante aus $\mathfrak M_{i-1}^*$ war.
Schließlich ist $\frakp^*$ noch so zu wählen, daß $R^{(i)}$ jeweils größter gemeinsamer Teiler bleibt. Es durchlaufe $D^{(i)}$ alle $\rho$-reihigen Determinanten aus $\mathfrak M_{i-1}^*$, so daß nach Voraussetzung $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$ kommt, wo also \NFolio{24}{261}die $T^{(i)}$ keinen gemeinsamen, $x$ enthaltenden Teiler im Polynomsinn besitzen. Folglich enthält das aus allen $T^{(i)}$ abgeleitete Ideal ein Polynom $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{niedrigere Glieder},\ W_i\ne0$; daß dabei $G^{(i+1)}$ als regulär in $x_{i+1}$ angenommen werden darf, zeigt die Zusammensetzung der Transformation (1) mit einer solchen von $x_{i+1},\ldots,x_n$ mit neuen Unbestimmten als Koeffizienten. Wählt man also $\frakp^*$ auch noch verschieden von den endlich vielen Primidealen, die in dem durch $W_1W_2\cdots W_n$ bestimmten Ideal aus $\mathfrak K$ aufgehen, so bleibt bei Zugrundelegung des Restklassenkörpers nach $\frakp^*$ als Koeffizientenbereich tatsächlich $R_\frakm$ als Norm erhalten. Ganz entsprechend läßt sich $\frakp^*$ weiter noch so wählen, daß auch $E_\frakm$ als Elementarteilerform erhalten bleibt; Satz XVI ist damit bewiesen.

Aus Satz XV und XVI folgt als \emph{Verallgemeinerung des Satzes über die absoluten Primfunktionen} und unter Benutzung dieses Satzes

\srcspaced{Satz XVII.} \emph{Ist $\frakp$ ein absolutes Primideal mit ganzen Zahlen aus einem (endlichen) algebraischen Zahlkörper $\mathfrak K$ als Koeffizienten, so bleibt $\frakp$ Primideal, genauer absolutes Primideal modulo jedes Primideals aus $\mathfrak K$, höchstens mit Ausnahme von endlich vielen Primidealen aus $\mathfrak K$.}

Zum Beweise sei die Norm $R_\frakp$ von $\frakp$ wie in Satz XVI so gewählt, daß sie auch in bezug auf $\mathfrak o^*[u]$ durch $\frakp$ teilbar wird; es wird dann
$R_\frakp=T(u)P^{(i)}(x)$, wo $P^{(i)}(x)$ als ganz und primitiv in den $u$ angenommen werden darf. $P^{(i)}$ wird folglich nach Satz XV, aufgefaßt als Polynom in $u$ und $x$ mit Koeffizienten aus $\mathfrak K$, eine absolute Primfunktion. Nach dem Satz über die absoluten Primfunktionen behält $P^{(i)}$ diese Eigenschaft modulo jedes Primideals aus $\mathfrak K$, höchstens mit Ausnahme von endlich vielen Primidealen aus $\mathfrak K$. Wählt man also $\frakp^*$ verschieden von diesen endlich vielen Primidealen, und nach Satz XVI noch verschieden von endlich vielen weiteren Primidealen aus $\mathfrak K$, so wird $P^{(i)}$ -- dessen Koeffizienten aus $\mathfrak o^*$ durch die entsprechenden Restklassen nach $\frakp^*$ zu ersetzen sind -- Norm von $\frakp$ bei Zugrundelegung des Restklassenkörpers nach $\frakp^*$ als Koeffizientenbereich $\mathsf{P}$, und diese Norm wird absolute Primfunktion. Bei Zugrundelegung von $\mathsf{P}$ als Koeffizientenbereich bleibt also $\frakp$ nach Satz XV absolutes Primideal, womit Satz XVII bewiesen ist.

\begin{center}
Göttingen, 8. Mai 1923.\\[1em]
(Eingegangen am 9. 3. 1923.)
\end{center}

\PaperStart{25}{1924}{Eliminationstheorie und Idealtheorie}\NFolio{25}{116}
\section*{25. Eliminationstheorie und Idealtheorie.}

\begin{center}
J. Ber. d. DMV 33 (1924), S. 116--120
\end{center}

\setcounter{footnote}{0}

\begin{center}
Vortrag, gehalten in Marburg am 25. September 1923.\srcfn{1)}{Ausführliche Darstellung und Literaturangaben Math. Ann. 90 und in einer demnächst erscheinenden Arbeit.}\\[0.5em]
Von \textsc{Emmy Noether} in Göttingen.
\end{center}

Ich möchte im folgenden zeigen, wie sich die Eliminationstheorie ganz parallellaufend der Theorie der Nullstellen bei Polynomen einer Veränderlichen aufbauen läßt; und zwar beruht dieser Aufbau auf einer Verbindung der von \emph{Hentzelt} gegebenen Eliminationstheorie mit den Methoden der Körpertheorie, wie sie \emph{Steinitz}, und der Idealtheorie, wie ich sie selbst entwickelt habe.

Ich will die Fragestellung zuerst im Fall der Polynome einer Veränderlichen skizzieren. Als Koeffizientenbereich sei ein für allemal ein fester Körper $P$ zugrunde gelegt, auf den sich die Begriffe Primfunktion usw. beziehen. Dabei darf $P$ als abstrakt definiert im Steinitzschen Sinn angenommen werden, kann aber natürlich im Spezialfall mit dem Körper der rationalen Zahlen oder dem Körper aller komplexen Zahlen -- nach der in der Eliminationstheorie früher allgemein üblichen Annahme -- zusammenfallen. Die Theorie der Nullstellen zerfällt nun bei Polynomen einer Veränderlichen in vier Schritte:

1. \emph{Der Zerlegungssatz}, der die Zurückführung der Fragestellung auf eine solche für Primfunktionen -- in $P$ irreduzible Polynome -- gestattet. Denn aus
\[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\]
-- wo die $p(x)$ verschiedene Primfunktionen, die $q(x)$ also \glqq{}größte Primärfunktionen\grqq{} bedeuten -- folgt, daß $a(x)$ in allen und nur den Nullstellen der Primfunktionen $p(x)$ verschwindet.

2. \emph{Die Konstruktion des Nullstellenkörpers für eine Primfunktion $p(x)$.} Ein solcher Nullstellenkörper $\mathfrak K=P(\alpha)$ -- wo $\alpha$ eine Nullstelle von $p(x)$ bedeutet -- läßt sich nach \emph{Steinitz} stets konstruieren als ein dem Restklassenkörper $(\mathfrak K)$ von $p(x)$ isomorpher Erweiterungskörper von $P$. \NFolio{25}{117}Umgekehrt wird jeder in einem Erweiterungskörper von $P$ gelegene Nullstellenkörper dem Restklassenkörper $(\mathfrak K)$ isomorph; Nullstellenkörper und Restklassenkörper sind also abstrakt identisch.

3. \emph{Die Zerlegung von $p(x)$ in Linearfaktoren in dem durch $p(x)$ bestimmten Galoisschen Körper.} Durch Wiederholung der unter 2. gegebenen Konstruktion kommt man zu dem im wesentlichen eindeutig bestimmten Galoisschen Körper $P(\alpha_1,\ldots,\alpha_m)$, der gerade ausreicht, damit $p(x)$ in Linearfaktoren zerfällt.

4. \emph{Die Bedeutung der Multiplizität für das ursprüngliche Polynom $a(x)$.} Nach 1., 2., 3. ist für ein beliebiges Polynom $a(x)$ die Frage nach den Nullstellen und die entsprechende Zerlegung in Linearfaktoren erledigt. Als Multiplizität kann dabei der Grad der einzelnen Primärfunktion $q(x)$ -- also die Anzahl der inbezug auf $P$ linear unabhängigen Restklassen nach $q(x)$ -- angesehen werden; denn im Falle des algebraisch abgeschlossenen Koeffizientenbereichs $P$, wo die $p(x)$ linear werden, kommt diese Anzahl gerade auf die Vielfachheit der Nullstellen hinaus.

Ich gehe jetzt zur allgemeinen Eliminationstheorie über, lege also den Bereich $\mathfrak{J}$ aller Polynome in $x_1,\ldots,x_n$ mit Koeffizienten aus $P$ zugrunde; die Eliminationstheorie läßt sich dann definieren als die \emph{Theorie der Nullstellen eines Ideals} aus diesem Polynombereich. Unter einem Ideal $\mathfrak a$ verstehe ich dabei wie üblich ein System von Polynomen derart, daß neben $f$ und $g$ auch $f-g$, neben $f$ auch $Af$ zu $\mathfrak a$ gehört, unter $A$ ein beliebiges Polynom aus $\mathfrak{J}$ verstanden. Unter Nullstelle von $\mathfrak a$ verstehe ich jedes einem Erweiterungskörper von $P$ angehörige Wertsystem $\alpha_1,\ldots,\alpha_n$ derart, daß $f(\alpha)$ verschwindet für jedes dem Ideal angehörende Polynom $f$. Bedeutet $f_1,\ldots,f_t$ eine stets existierende Idealbasis von $\mathfrak a$ -- gilt also $f=A_1f_1+\cdots+A_tf_t$ für jedes $f$ aus $\mathfrak a$ --, so sind die Nullstellen von $\mathfrak a$ offenbar identisch mit den Nullstellen von $f_1,\ldots,f_t$; da sich umgekehrt jedes System von endlich vielen Polynomen als Basis des daraus abgeleiteten Ideals auffassen läßt, so ist die oben für die Eliminationstheorie gegebene Definition der Nullstellen identisch mit der gewöhnlich üblichen, vermeidet aber die Schwierigkeit, die in der willkürlichen Auszeichnung einer Basis liegt. Für Polynome einer Veränderlichen, wo es sich nur um Hauptideale handelt, tritt diese Schwierigkeit nicht auf, da das Basispolynom bis auf eine Einheit -- Größe aus $P$ als Faktor -- eindeutig bestimmt ist; doch wird die Idealauffassung auch dort eine genauere Einsicht ergeben.

Die Eliminationstheorie zerfällt nun entsprechend dem Fall einer Veränderlichen in vier Schritte:

I. \emph{Der Zerlegungssatz} -- \NFolio{25}{118}die Darstellung eines Ideals durch größte primäre Komponenten --, der die Zurückführung der Fragestellung auf eine solche für Primideale gestattet. Dabei heißt ein Ideal Primideal, wenn es nur dann in einem Produkt aufgeht, wenn es in mindestens einem Faktor aufgeht; \protect\Example{80}Primärideal, wenn es in mindestens einem Faktor oder einer Potenz jedes Faktors aufgeht. Zu jedem Primärideal $\mathfrak q$ gibt es ein und nur ein zugehöriges Primideal $\mathfrak p$, das Teiler von $\mathfrak q$ ist und von dem eine Potenz durch $\mathfrak q$ teilbar wird. Es gilt die Darstellung als kleinstes gemeinsames Vielfaches:
\[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\]
Dabei sind die $\mathfrak q$ größte primäre Komponenten; d. h. jedes $\mathfrak q$ ist primär, aber das kleinste gemeinsame Vielfache irgendzweier $\mathfrak q$ ist nichtprimär. Außerdem darf ohne Beschränkung der Allgemeinheit angenommen werden, daß kein $\mathfrak q$ im kleinsten gemeinsamen Vielfachen der übrigen aufgeht, daß also kein $\mathfrak q$ einfach weggelassen werden kann; die $\mathfrak p$ sind die zugehörigen Primideale der $\mathfrak q$. Nun sind zwar nicht die $\mathfrak q$, wohl aber -- und darin liegt das Analogon zum Fall einer Veränderlichen -- ihre zugehörigen Primideale $\mathfrak p$ eindeutig durch $\mathfrak a$ bestimmt; und da jedes $\mathfrak p$ ein Teiler von $\mathfrak a$ ist, und umgekehrt ein Potenzprodukt der $\mathfrak p$ durch $\mathfrak a$ teilbar wird, so stimmen also die Nullstellen des Ideals mit denen seiner zugehörigen Primideale überein.

II. \emph{Die Konstruktion des Nullstellenkörpers für ein Primideal $\mathfrak p$.} Die Restklassen nach einem Primideal bilden nach Definition einen Ring ohne Nullteiler, der mindestens ein vom Nullelement verschiedenes Element enthält, sobald $\mathfrak p$ vom Einheitsideal verschieden ist; durch Quotientenbildung kann dieser Ring also zum Restklassenkörper $(\mathfrak K)$ von $\mathfrak p$ erweitert werden. Es läßt sich stets ein zu $(\mathfrak K)$ isomorpher Erweiterungskörper $\mathfrak K$ von $P$ konstruieren, der Nullstellenkörper von $\mathfrak p$ wird; d. h. es wird $\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$, wo $\alpha_1,\ldots,\alpha_n$ eine Nullstelle von $\mathfrak p$ bedeutet. $\mathfrak K$ ist dabei vom Transzendenzgrad $k(0\leqq k<n)$ inbezug auf $P$, enthält also $k$ inbezug auf $P$ algebraisch unabhängige Elemente, während je $(k+1)$ Elemente algebraisch abhängig inbezug auf $P$ werden. Umgekehrt wird jeder in einem Erweiterungskörper von $P$ gelegene Nullstellenkörper vom Transzendenzgrad $k$ dem Restklassenkörper $(\mathfrak K)$ isomorph; Nullstellenkörper vom Transzendenzgrad $k$ und Restklassenkörper sind also abstrakt identisch.

III. \emph{Zerlegung der Norm von $\mathfrak p$ in Linearfaktoren in dem durch $\mathfrak p$ bestimmten Galoisschen Körper.} Nimmt man die Veränderlichen $x_1,\ldots,x_n$ aus ursprünglichen Veränderlichen $y_1,\ldots,y_n$ durch lineare Transformation mit Unbestimmten als Koeffizienten erzeugt an, so kann man den Nullstellenkörper $\mathfrak K$ vom Transzendenzgrad $k$ als endlichen algebraischen Erweiterungskörper von $P(x_{i+1},\ldots,x_n)$ auffassen $(k=n-i)$. \NFolio{25}{119}Man kann somit zum Galoisschen Körper $\overline{\mathfrak K}$ inbezug auf $P(x_{i+1},\ldots,x_n)$ übergehen, in dem die Primfunktion $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ mit der Nullstelle $\alpha_i$ in Linearfaktoren zerfällt. Diese Primfunktion $P^{(i)}$ spielt, wenn man zu den ursprünglichen Veränderlichen $y$ zurückgeht, die Rolle der Fundamentalgleichung; denn $\alpha_i$ wird gleich der Fundamentalform $u_1\beta_1+\cdots+u_n\beta_n$, wo $\beta$ ein Nullstellensystem in den $y$ bedeutet, das von den Parametern $x_{i+1},\ldots,x_n$ algebraisch abhängt; die Zerlegung in Linearfaktoren ergibt also das Produkt über alle Nullstellen. Die Primfunktion $P^{(i)}$ oder eine Potenz davon läßt sich aber auch als Norm $N(\mathfrak p)$ von $\mathfrak p$ auffassen, indem man $\mathfrak p$ als Modul aus Linearformen in den Potenzprodukten von $x_1,\ldots,x_{i-1}$ betrachtet, $P(x_{i+1},\ldots,x_n)$ an Stelle von $P$ als Koeffizientenbereich zugrundelegt und die Norm als Produkt über alle Elementarteiler -- von denen nur endlich viele von der Einheit verschieden sind -- definiert. Bei vollkommenem Körper $P$ als Koeffizientenbereich wird dabei stets $N(\mathfrak p)$ gleich $P^{(i)}$, bei unvollkommenem Körper kann als Norm eine Potenz von $P^{(i)}$ auftreten.

IV. \emph{Die Norm des ursprünglichen Ideals und die Bedeutung der Multiplizität.} Faßt man entsprechend das Ideal $\mathfrak a$ sukzessive als Modul aus Linearformen in den Potenzprodukten von $x_1,\ldots,x_{i-1}$ auf $(i=1,2,\ldots n)$, so läßt sich zeigen, daß dieser Modul bei Zugrundelegung von $P(x_{i+1},\ldots,x_n)$ jeweils nur endlich viele von der Einheit verschiedene Elementarteiler besitzt, eine Endlichkeitsbedingung, die sich als Folge der Existenz der Idealbasis ergibt. Das Produkt über diese jeweils endlich vielen Elementarteiler ergibt die Einzelnormen; die Norm $N(\mathfrak a)$ ist als Produkt aller Einzelnormen definiert. Die größten primären Faktoren $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ von $N(\mathfrak a)$ entsprechen eineindeutig den zugehörigen Primidealen $\mathfrak p$ von $\mathfrak a$, derart, daß $Q^{(i)}$ eine Potenz von $P^{(i)}$ wird, wo $P^{(i)}$ (oder gegebenenfalls eine Potenz von $P^{(i)}$) die Norm $N(\mathfrak p)$ von $\mathfrak p$ bedeutet. Somit kommt eine Zerlegung
\[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\]
-- wo gegebenenfalls $N(\mathfrak p)$ durch den höchsten Elementarteiler $E(\mathfrak p)=P^{(i)}$ zu ersetzen ist -- und damit ist nach I, II, III für alle Nullstellen von $\mathfrak a$ die Zerlegung der Norm in Linearfaktoren geleistet. Als Multiplizität der dem einzelnen Primideal $\mathfrak p$ von $\mathfrak a$ entsprechenden Nullstellen kann der Grad von $Q^{(i)}$ angesehen werden, der sich als Anzahl von inbezug auf $P(x_{i+1},\ldots,x_n)$ linear unabhängigen Restklassen deuten läßt. Und zwar handelt es sich um die Restklassen gewisser durch $\mathfrak p$ und die Primideale höherer Dimension eindeutig bestimmten isolierten Komponenten der Zerlegung, nämlich die Restklassen des Grundideals $(i-1)$-ter Stufe nach der durch $\mathfrak p$ bestimmten Komponente des Grundideals $i$-ter \NFolio{25}{120}Stufe; letztere Komponente besitzt $\mathfrak p$ und alle Primideale höherer Dimension als zugehörige Primideale, ersteres nur die Primideale höherer Dimension.

Eine volle \emph{Einordnung des Falles einer Veränderlichen} ergibt sich, wenn man auch hier zum Hauptideal übergeht. Die unter 1. gegebene Zerlegung zerfällt dann -- je nach der Auffassung von $a(x)$ als Basispolynom oder Norm -- in zwei getrennte: in die Darstellung des Hauptideals als kleinstes gemeinsames Vielfaches größter primärer Komponenten nach I, was hier auf eine Darstellung als Potenzprodukt von Primidealen hinauskommt; oder in die Zerlegung der Norm als Potenzprodukt der Normen der einzelnen Primideale nach IV. Bei der Konstruktion des Nullstellenkörpers nach 2. handelt es sich in Wirklichkeit um den Nullstellenkörper des durch $p(x)$ definierten Primideals, während in 3. die Norm in Linearfaktoren zerlegt wird. Die Definition der Multiplizität nach 4. ordnet sich der in IV. gegebenen unter, da das Grundideal nullter Stufe gleich dem Einheitsideal, das Grundideal erster Stufe aber bei einer Veränderlichen schon gleich dem Ideal selbst wird.

Die \emph{Einordnung in die übliche Eliminationstheorie} ist dadurch gegeben, daß der Norm des Ideals Resultantenbedeutung zukommt; bei dieser Auffassung wird somit das alte Problem der Eliminationstheorie zu einem Teil der Idealtheorie des Polynombereichs, und zwar zu demjenigen Teil, der neben den Zerlegungssätzen der Ideale auch die Zerlegung ihrer Normen und den Zusammenhang beider Zerlegungen behandelt.

\begin{center}
(Eingegangen am 19. 10. 1923.)
\end{center}

\PaperStart{26}{1924}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}\NFolio{26}{102}
\section*{26. Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper.}

\begin{center}
J. Ber. d. DMV 33 (1924), S. 102
\end{center}

4. E. \srcspaced{Noether}, Göttingen: \srcspaced{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper.}

Es wurden die abstrakten Eigenschaften angegeben, die der Idealtheorie im algebraischen Zahlkörper vollständig äquivalent sind und die somit alle Ringe charakterisieren, welche eine solche Idealtheorie besitzen. Es sind das die Ringe mit \protect\Example{15}Einheitselement und ohne Nullteiler, in denen der \protect\Example{14}Doppelkettensatz gilt -- jede \protect\Example{100}Teilerkette aus Idealen bricht im Endlichen ab, ebenso jede \protect\Example{109}Vielfachenkette modulo jedem vom Nullideal verschiedenen Ideal -- und die algebraisch ganz abgeschlossen in bezug auf ihren Quotientenkörper sind. Läßt man die letztere Annahme fallen, so ergeben sich Sätze über die Idealtheorie in einer endlichen Ordnung, die sich zum Teil schon ohne Beweis bei \srcspaced{Dedekind} (3. Aufl.) finden.

Eine ausführliche Darstellung wird in den Mathematischen Annalen erscheinen.

\PaperStart{27}{1925}{Hilbertsche Anzahlen in der Idealtheorie}\NFolio{27}{101}
\section*{27. Hilbertsche Anzahlen in der Idealtheorie.}

\begin{center}
J. Ber. d. DMV 34 (1925), S. 101
\end{center}

--- E. \srcspaced{Noether}: Hilbertsche Anzahlen in der Idealtheorie. Unter Hilbertschen Anzahlen werden allgemein solche Zahlen verstanden, die sich auf die Abzählung von Restklassen der Ideale beziehen. Hilbert selbst hat in seiner \glqq{}\protect\Example{7}charakteristischen Funktion\grqq{} eine Funktion gegeben, die für die Ideale des Polynombereichs jeweils von einer gewissen Schranke an die genaue Anzahl linear unabhängiger Restklassen liefert. Für die niedrigeren Gradzahlen hat Macaulay diese Funktion durch eine erzeugende Funktion ergänzt, die Ostrowski explizit auswerten konnte. Macaulay hat aber auch noch Anzahlen anderer Art angegeben, die sich als für die allgemeine Idealtheorie am wesentlichsten erwiesen haben, da sie sich abstrakt fassen lassen. Entsprechend den allgemeinen Zerlegungssätzen genügt die Definition für Primärideale $\mq$. Es handelt sich um die Anzahl linear unabhängiger Restklassen in bezug auf den Restklassenkörper des zugehörigen Primideals $\mpideal$. Diese Anzahlen zerfallen in Teilsysteme, die jeweils durch die Zahl der irreduziblen Komponenten von $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$ gegeben sind. Die Anzahl des $i$-ten Teilsystems ist auch charakterisiert durch die Gliederanzahl einer Kompositionsreihe, die von $\mq/\mpideal^i$ nach $\mq/\mpideal^{i-1}$ läuft. Die Gesamtkompositionsreihe und ihre Hilbertschen Anzahlen bilden das Äquivalent für die im allgemeinen Fall -- z. B. in den endlichen Ordnungen eines algebraischen Zahlkörpers -- nicht mehr gültige Darstellung der Primärideale als Potenzen von Primidealen.

\PaperStart{28}{1925}{Gruppencharaktere und Idealtheorie}\Example{38}\NFolio{28}{144}
\section*{28. Gruppencharaktere und Idealtheorie.}

\begin{center}
J. Ber. d. DMV 34 (1925), S. 144
\end{center}

3. E. \srcspaced{Noether}, Göttingen: \srcspaced{Gruppencharaktere und Idealtheorie.}

Die Frobeniussche Theorie der Gruppencharaktere -- also der Darstellung endlicher Gruppen -- wird aufgefaßt als Idealtheorie eines vollständig reduzibeln Ringes, des Gruppenringes. Es werden daher allgemein die Isomorphiesätze bei der additiven Zerlegung eines vollständig reduzibeln Ringes entwickelt; die Darstellung als direkte Summe direkt unzerlegbarer, einfacher Ideale ist bis auf Isomorphie eindeutig, und die zu demselben zweiseitigen Ideal gehörigen unzerlegbaren einseitigen Ideale sind unter sich isomorph. Faßt man daher isomorphe Ideale in eine Klasse zusammen, so gibt es soviel verschiedene unzerlegbare Idealklassen wie zweiseitig unzerlegbare Ideale.

In der Spezialisierung auf vollständig reduzible Systeme hyperkomplexer Größen -- insbesondere auf den Gruppenring -- entsprechen unzerlegbare Idealklassen und irreduzible Darstellungsklassen sich gegenseitig eindeutig. Es entsprechen sich weiter zweiseitig unzerlegbare Ideale und Charaktere; und die Anzahl der additiven unzerlegbaren Komponenten eines zweiseitigen Ideals ist gleich dem Rang der unzerlegbaren Ideale. Damit ist aber die Frobeniussche Theorie eingeordnet.

Eine ausführliche Darstellung soll in den Math. Ann. erscheinen.

\PaperStart{29}{1926}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik p}\NFolio{29}{28}
\section*{29. Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik $p$.}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926, S. 28--35
\end{center}

\setcounter{footnote}{0}

\begin{center}
Von\\[0.5em]
\textbf{Emmy Noether} in Göttingen.\\[1em]
Vorgelegt von R. \srcspaced{Courant} in der Sitzung vom 30. Juli 1926.
\end{center}

Ich zeige im folgenden, daß der bekannte Endlichkeitssatz der Invarianten endlicher Gruppen linearer Substitutionen\PairedNote{de-p29-p28-n1}{1)}{Für einen elementaren Endlichkeitsbeweis vergl. E. \srcspaced{Noether}, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann., 77 (1916), S. 89--92.} erhalten bleibt, wenn als Koeffizientenbereich statt eines gewöhnlichen Zahlkörpers ein beliebiger Körper -- also insbesondere der Charakteristik $p$\PairedNote{de-p29-p28-n2}{2)}{Für die Begriffe der Körpertheorie vergl. E. \srcspaced{Steinitz}, Algebraische Theorie der Körper. J. f. M., 137 (1910), S. 167--309. Charakteristik in § 4, Wurzelkörper in § 12, Quotientenkörper in § 3.} zugrunde gelegt wird. Dabei versagen aber die bekannten Endlichkeitsbeweise, sobald die Ordnung der Gruppe durch $p$ teilbar wird; es müssen tieferliegende arithmetische Tatsachen herangezogen werden, nämlich das folgende bisher nur für Charakteristik Null bekannte

\srcspaced{Endlichkeitskriterium}\PairedNote{de-p29-p28-n3}{3)}{Vergl. E. \srcspaced{Noether}, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver., 32 (1923), S. 177--184, Nr. 3, Satz 4 und die dort angegebene Literatur. Im letzten Satz des Kriteriums steht dort fälschlich ,,Modulbasis inbezug auf $\mathfrak R$`` (Fundamentalsystem der ganzen Größen) statt ,,inbezug auf einen gewissen Unterring von $\mathfrak R$``.}: Ein Integritätsbereich $\mathfrak J$ aus Polynomen -- allgemeiner aus rationalen Funktionen -- mit Koeffizienten aus einem Körper, ist dann und nur dann ein endlicher, wenn in $\mathfrak J$ ein endlicher Unterring $\mathfrak R$ enthalten ist derart, daß $\mathfrak J$ algebraisch ganz von $\mathfrak R$ abhängt. Jede Integritätsbasis von $\mathfrak R$ wird dann durch eine Modulbasis von $\mathfrak J$ inbezug auf einen gewissen Unterring von $\mathfrak R$ zu einer Integritätsbasis von $\mathfrak J$ ergänzt.

Dieses Kriterium -- das an sich von selbständigem Interesse ist -- beruht auf der Existenz der Rationalbasis und auf der Tatsache, daß der \protect\Example{101}Teilerkettensatz erhalten \NFolio{29}{29}bleibt beim Übergang zu den ganzen Größen einer endlichen Erweiterung. Dieser zweite Satz ist in der vorangehenden Note von \srcspaced{Artin} und v. d. \srcspaced{Waerden} für beliebige Charakteristik bewiesen nur unter Zugrundelegung einer gewissen, im Fall der endlichen Gruppen erfüllten Endlichkeitsvoraussetzung für den ursprünglichen Bereich (der Wurzelring stellt eine endliche Erweiterung dar). Für die Existenz der Rationalbasis gebe ich einen für beliebige Körper als Koeffizientenbereich giltigen Beweis; damit kann ich das Endlichkeitskriterium unter der obigen Einschränkung beweisen.

Daß für Invarianten endlicher Gruppen das Endlichkeitskriterium erfüllt ist, beruht auf dem Prinzip der symmetrischen Funktionen. Während aber bei Charakteristik Null die Koeffizienten der \srcspaced{Galois}'schen Resolvente schon die Integritätsbasis liefern, erzeugen sie im allgemeinen Fall nur den im Endlichkeitskriterium verlangten endlichen Unterring. Aus der Existenz dieses endlichen Unterrings folgt nach denselben Schlüssen die Endlichkeit der ,,Relativ``-Invarianten und der ,,Modular``-Invarianten.

Unter die hier betrachteten Invarianten fallen als Spezialfälle die von \srcspaced{Dickson} und seiner Schule\PairedNote{de-p29-p29-n1}{1)}{Vergl. \srcspaced{Dickson}, On Invariants and the theory of Numbers. The Madison Colloquium 1913. Neuere Literatur in den seitdem erschienenen Bänden der Transactions of the American Mathematical Society.} behandelten ,,projektiven Invarianten mod $p$``. Hier war zwar für Modular-Invarianten, nicht aber für allgemeine ,,formale`` Invarianten, der Endlichkeitssatz bekannt.

\subsection*{§ 1. Das Endlichkeitskriterium.}

1. \srcspaced{Satz von der Existenz der Rationalbasis. Erste Fassung:} Jedes System $S$ rationaler Funktionen von $n$ Unbestimmten, mit Koeffizienten aus einem Körper $\mathsf{P}$, besitzt eine \srcspaced{endliche Rationalbasis}; d. h. es gibt endlich viele Funktionen des Systems derart, daß jede Funktion des Systems sich rational, mit Koeffizienten aus \(\mathsf{P}\), durch diese endlich vielen ausdrücken läßt.

\srcspaced{Zweite Fassung:} Sei $\mathfrak K$ \protect\Example{112}Zwischenkörper von $\mathsf{P}$ und $\mathsf{P}(x_1,\ldots,x_n)$ -- wo $x_1,\ldots,x_n$ Unbestimmte bedeuten -- von einem \protect\Example{103}Transzendenzgrad $t\leqq n$; sei $y_1,\ldots,y_t$ ein irreduzibles System\PairedNote{de-p29-p29-n2}{2)}{Ein System heißt nach \srcspaced{Steinitz} irreduzibel, wenn es aus algebraisch unabhängigen Funktionen besteht. Ein System heißt vom Transzendenzgrad $t$, wenn es mindestens ein irreduzibles System aus $t$ Elementen, aber keines aus mehr Elementen enthält. Für die im folgenden benutzten einfachen Sätze über irreduzible Systeme vergl. \srcspaced{Steinitz}, § 22.} aus $\mathfrak K$. Dann wird $\mathfrak K$ \srcspaced{endliche} algebraische Erweiterung von $\mathsf{P}(y_1,\ldots,y_t)$.

Die beiden Fassungen sind tatsächlich äquivalent. Es genügt nämlich die Existenz der Rationalbasis für alle Zwischenkörper zu beweisen; denn der aus einem System $S$ \NFolio{29}{30}abgeleitete Körper wird ein solcher Zwischenkörper $\mathfrak K$, dessen Rationalbasis unmittelbar eine Rationalbasis von $S$ ergibt, da jedes Element aus $\mathfrak K$ rationale Verbindung von endlich vielen Funktionen aus $S$ wird. Aus der zweiten Fassung folgt aber, daß ein beliebiges irreduzibles System $y_1,\ldots,y_t$ aus $\mathfrak K$, vermehrt um die endlich vielen Funktionen, die $\mathfrak K$ als endliche Erweiterung von $\mathsf{P}(y_1,\ldots,y_t)$ charakterisieren, eine solche Rationalbasis ergibt. Ist umgekehrt nach der ersten Fassung eine Rationalbasis von $\mathfrak K$ gegeben, so muß nach Definition des Transzendenzgrades jedes Basiselement algebraisch abhängig von $\mathsf{P}(y_1,\ldots,y_t)$ sein; also wird dadurch $\mathfrak K$ als endliche algebraische Erweiterung von $\mathsf{P}(y_1,\ldots,y_t)$ charakterisiert.

Der Satz soll in der \srcspaced{zweiten Fassung} bewiesen werden. Sei vorerst $\mathfrak K$ vom selben Transzendenzgrad $n$ wie $\mathsf{P}(x_1,\ldots,x_n)$; sei $y_1,\ldots,y_n$ ein irreduzibles System aus $\mathfrak K$ und folglich aus $\mathsf{P}(x_1,\ldots,x_n)$. Wegen des Transzendenzgrades $n$ von $y_1,\ldots,y_n$ wird jedes $x_i$ algebraisch über $\mathsf{P}(y_1,\ldots,y_n)$; also wird $\mathsf{P}(x_1,\ldots,x_n)$ und damit $\mathfrak K$ als Zwischenkörper endliche algebraische Erweiterung von $\mathsf{P}(y_1,\ldots,y_n)$.

Sei jetzt $t<n$; sei die Numerierung der $x$ so gewählt, daß $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ ein irreduzibles System aus $\mathsf{P}(x_1,\ldots,x_n)$ bilden. Es wird also $x_{t+1},\ldots,x_n$ irreduzibel inbezug auf $\mathsf{P}(y_1,\ldots,y_t)$ und damit nach dem transitiven Gesetz der algebraischen Abhängigkeit auch irreduzibel inbezug auf $\mathfrak K$ und auf jeden Zwischenkörper $\mathfrak M$ von $\mathsf{P}(y_1,\ldots,y_t)$ und $\mathfrak K$. Das heißt aber, daß $\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$ bezw. $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$ rein transzendente Erweiterung von $\mathfrak K$ bezw. $\mathfrak M$ wird; daß also jedes nicht zu $\mathfrak K$ gehörige Element aus $\overline{\mathfrak K}$ transzendent inbezug auf $\mathfrak K$ wird, ebenso jedes nicht zu $\mathfrak M$ gehörige Element aus $\overline{\mathfrak M}$ transzendent inbezug auf $\mathfrak M$. Ebenso sei $\overline{\mathsf{P}}$ gleich der rein transzendenten Erweiterung $\mathsf{P}(x_{t+1},\ldots,x_n)$ gesetzt; dann wird $y_1,\ldots,y_t$ irreduzibel inbezug auf $\overline{\mathsf{P}}$.

Der Beweis wird sich jetzt auf den oben erledigten zurückführen lassen dadurch, daß $\overline{\mathsf{P}}$ als Koeffizientenbereich zugrunde gelegt wird. Aus $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$\PairedNote{de-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ heißt: $\mathsf{P}$ ist in $\mathfrak K$ enthalten, also Unterkörper von $\mathfrak K$.} folgt nämlich: $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$, wobei $\overline{\mathfrak K}$ vom gleichen Transzendenzgrad $t$ inbezug auf $\overline{\mathsf{P}}$ wird wie $\overline{\mathsf{P}}(x_1,\ldots,x_t)$. Somit besitzt $\overline{\mathfrak K}$ inbezug auf $\overline{\mathsf{P}}$ als Koeffizientenbereich eine endliche Rationalbasis, etwa $y_1,\ldots,y_t; z_1,\ldots,z_s$. Dabei können die $z$ aus $\mathfrak K$ gewählt werden, da $\overline{\mathfrak K}$ Vereinigungskörper von $\mathfrak K$ und $\overline{\mathsf{P}}$ ist. Es ist zu zeigen, daß $\mathfrak K$ gleich $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$ wird. Es wird $\mathfrak M$ Zwischenkörper von $\mathsf{P}(y_1,\ldots,y_t)$ und $\mathfrak K$; also ist jedes Element von $\mathfrak K$ algebraisch inbezug \NFolio{29}{31}auf $\mathfrak M$. Andererseits wird $\overline{\mathfrak M}$ gleich $\overline{\mathfrak K}$ und somit ist $\mathfrak K$ in $\overline{\mathfrak M}$ enthalten. Es wird also $\mathfrak K$ Zwischenkörper von $\mathfrak M$ und $\overline{\mathfrak M}$, und da jedes nicht zu $\mathfrak M$ gehörige Element aus $\overline{\mathfrak M}$ transzendent inbezug auf $\mathfrak M$ ist, so wird notwendig $\mathfrak K$ mit $\mathfrak M$ identisch.

\srcspaced{Folgerung:} Ist $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$, und ist $\mathfrak L$ algebraisch inbezug auf $\mathfrak K$, so ist $\mathfrak L$ \srcspaced{endliche algebraische Erweiterung von \(\mathfrak K\)}. Denn jedes Element einer Rationalbasis von $\mathfrak L$ ist dann algebraisch inbezug auf $\mathfrak K$; somit wird $\mathfrak L$ als endliche Erweiterung von $\mathfrak K$ charakterisiert.

2. \srcspaced{Beweis des Endlichkeitskriteriums.} Die Bedingung ist offenbar notwendig; denn wenn $\mathfrak J$ endlicher \protect\Example{49}Integritätsbereich ist, so läßt sich $\mathfrak J$ selbst als der im Kriterium auftretende endliche Unterring $\mathfrak R$ auffassen.

Die Bedingung ist hinreichend unter der \srcspaced{Voraussetzung, daß der Wurzelkörper \(\mathsf{P}^{1/p}\) endliche Erweiterung des Koeffizientenkörpers}\PairedNote{de-p29-p31-n1}{1)}{\hyperlink{de-p29-p28-n2}{Siehe S. 28, Fußnote 2.}}, sobald dieser von Charakteristik $p$; für Charakteristik Null ist keine einschränkende Voraussetzung nötig. Zum Nachweis ist zu zeigen, daß $\mathfrak J$ eine endliche Modulbasis inbezug auf einen Unterring von $\mathfrak R$ besitzt.

Es bedeute $\mathfrak K$ den Quotientenkörper\hyperlink{de-p29-p31-n1}{\srcfnmark{1)}} von $\mathfrak R$ und $\mathfrak L$ den Quotientenkörper von $\mathfrak J$. Diese Quotientenkörper existieren, da es sich um Ringe ohne Nullteiler handelt; und es wird $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$. Also wird $\mathfrak L$ nach der Folgerung unter 1. \srcspaced{endlicher} algebraischer Erweiterungskörper von $\mathfrak K$; es ist weiter nach Voraussetzung jedes Element aus $\mathfrak J$ ganz inbezug auf $\mathfrak R$, und es wird somit $\mathfrak J$ Unterring des aus allen $\mathfrak R$-ganzen Elementen aus $\mathfrak L$ bestehenden Ringes $\mathfrak S$. Da aber nichts über die ganze Abgeschlossenheit von $\mathfrak R$ in $\mathfrak K$ vorausgesetzt ist, kann die Tatsache, daß bei endlicher Erweiterung der Teilerkettensatz erhalten bleibt, nicht direkt herangezogen werden. Es muß vielmehr erst zu einem gleichfalls endlichen Unterring $\mathfrak T$ von $\mathfrak R$ übergegangen werden, für den diese ganze Abgeschlossenheit erfüllt ist.

Es sei vorerst vorausgesetzt, daß der Koeffizientenbereich $\mathsf{P}$ unendlich viele Elemente enthält. Dann läßt sich aus $\mathfrak R$ ein irreduzibles System $g_1(x),\ldots,g_t(x)$ auswählen derart, daß $\mathfrak R$ und damit $\mathfrak J$ algebraisch ganz von $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$ abhängt. Bedeutet nämlich $f_1(x),\ldots,f_k(x)$ die nach Voraussetzung existierende Integritätsbasis von $\mathfrak R$, und bildet \NFolio{29}{32}diese kein irreduzibles System, so sei -- nach etwaiger Umnumerierung der Indizes -- $F(f_k;f_1,\ldots,f_{k-1})=0$ eine Relation, der $f_k$ genügt. Ersetzt man $f_1,\ldots,f_{k-1}$ durch
\[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\]
so hängt $f_k$ und damit auch $f_1,\ldots,f_{k-1}$ algebraisch ganz von diesen neuen Funktionen ab, wenn die $t_i$ als Unbestimmte gewählt werden; da $\mathsf{P}$ unendlich viele Elemente besitzt, lassen die $t_i$ sich so zu Elementen aus $\mathsf{P}$ spezialisieren, daß diese ganze Abhängigkeit erhalten bleibt. Nach endlich vielen Schritten gelangt man also unter Beachtung des transitiven Gesetzes der ganzen Abhängigkeit zu dem gesuchten Ring $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{de-p29-p32-n1}{1)}{Vergl. \srcspaced{Hilbert}, Über die vollen Invariantensysteme, § 1. Math. Ann., 42 (1893), S. 313--373.}. Es wird $\mathfrak L$ endlicher Erweiterungskörper des Quotientenkörpers $\mathsf{P}(g_1(x),\ldots,g_t(x))$ von $\mathfrak T$, und der aus allen $\mathfrak R$-ganzen Elementen aus $\mathfrak L$ bestehende Ring $\mathfrak S$ wird identisch mit dem aller $\mathfrak T$-ganzen Elemente aus $\mathfrak L$.

In $\mathfrak T$ gilt der Teilerkettensatz für das System aller Ideale und $\mathfrak T$ ist ganz abgeschlossen in seinem Quotientenkörper, beides da $\mathfrak T$ dem Polynombereich von $t$ Unbestimmten isomorph ist. Aus der Voraussetzung, daß $\mathsf{P}^{1/p}$ endlich inbezug auf $\mathsf{P}$, folgt weiter daß $\mathfrak T^{1/p}$ endlich inbezug auf $\mathfrak T$\PairedNote{de-p29-p32-n2}{2)}{Vergl. die in der Einleitung zitierte Note von \srcspaced{Artin}-v. d. \srcspaced{Waerden}.}. Somit gilt in $\mathfrak S$ der Teilerkettensatz für das System aller $\mathfrak T$-Moduln -- insbesondere besitzt $\mathfrak J$ als $\mathfrak T$ umfassenden Unterring von $\mathfrak S$ eine endliche $\mathfrak T$-Modulbasis\hyperlink{de-p29-p32-n2}{\srcfnmark{2)}}. Die Existenz der endlichen $\mathfrak T$-Modulbasis für $\mathfrak J$ gilt weiter ohne irgend einschränkende Voraussetzung über den Koeffizientenbereich $\mathsf{P}$, wenn $\mathfrak L$ Erweiterung erster Art von $\mathsf{P}(g_1(x),\ldots,g_t(x))$ wird, also insbesondere immer wenn $\mathsf{P}$ von der Charakteristik Null ist\PairedNote{de-p29-p32-n3}{3)}{Vergl. etwa E. \srcspaced{Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, § 3. Math. Ann., 96 (1926), S. 26--61.}.

Es bedeute $h_1(x),\ldots,h_s(x)$ eine $\mathfrak T$-Modulbasis von $\mathfrak J$; dann zeigt die Darstellung: $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$ für beliebiges $f(x)$ aus $\mathfrak J$ -- wo die $A$ als Elemente aus $\mathfrak T$ Polynome in den $g$ bedeuten -- daß $g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ die gesuchte Integritätsbasis bilden.

Enthält der Körper $\mathsf{P}$ nur endlich viele Elemente, so enthält doch der durch Adjunktion einer Unbestimmten $u$ -- d. h. eines inbezug auf $\mathfrak J$ transzendenten Elementes -- entstandene Körper $\mathsf{P}(u)$ unendlich viele Elemente. Also besitzt der Ring $\mathfrak J(u)$ eine \protect\Example{48}endliche Integritätsbasis inbezug auf $\mathsf{P}(u)$ als Koeffizientenbereich; und da $\mathfrak J(u)$ Vereinigungsring von $\mathfrak J$ und $\mathsf{P}(u)$ ist, kann diese Basis -- \NFolio{29}{33}durch Aufspalten nach den Potenzen von $u$ -- aus $\mathfrak J$ gewählt werden, wobei die Basiselemente $g_i$ von $\mathfrak T$ jetzt kein irreduzibles System mehr bilden werden. Damit läßt jedes Polynom $f(x)$ aus $\mathfrak J$ eine Darstellung zu: $C(u)f(x)=G(u,g_i,h_i)$, wo $C(u)$ ein von Null verschiedenes Polynom aus $\mathsf{P}[u]$ bedeutet und $G$ ganz in $u,g_i,h_i$ wird. Der Vergleich der Koeffizienten einer geeigneten Potenz von $u$ zeigt, daß in $g_i(x)$ und $h_i(x)$ eine Integritätsbasis von $\mathfrak J$ gegeben ist. Damit ist das \srcspaced{Endlichkeitskriterium allgemein bewiesen}.

\subsection*{§ 2. Die Invariantenendlichkeit.}

1. Unter einer \srcspaced{endlichen linearen Gruppe der Charakteristik \(p\)} sei verstanden eine Gruppe $\mathfrak H$ von $h$ linearen Substitutionen $A_1,\ldots,A_h$ (von nicht verschwindender Determinante) mit Koeffizienten aus einem Körper $\mathsf{P}$ der Charakteristik $p$. Dabei sei durch $A_k$ die lineare Substitution
\[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n
\]
oder abkürzend: $(x^{(k)})=A_k(x)$ dargestellt. Die Gruppe $\mathfrak H$ führt also die Reihe $(x)$ mit den Elementen $x_1,\ldots,x_n$ über in die Reihen $(x^{(k)})$ mit den Elementen $x_1^{(k)},\ldots,x_n^{(k)}$. Da unter $A_1,\ldots,A_h$ die Identität enthalten sein muß, ist auch unter den Reihen $(x^{(k)})$ die Reihe $(x)$ enthalten.

Unter einer \srcspaced{ganzen rationalen (absoluten) Invariante der Gruppe} sei verstanden eine solche ganze rationale Funktion von $x_1,\ldots,x_n$ -- mit Koeffizienten aus $\mathsf{P}$\PairedNote{de-p29-p33-n1}{1)}{Das stellt insofern keine Einschränkung der Allgemeinheit dar, als jede Invariante mit Koeffizienten aus einem Körper der Charakteristik $p$ -- der mit $\mathsf{P}$ einen gemeinsamen Umfassungskörper besitzen muß, damit die Invarianten definiert sind -- sich linear aus endlich vielen Invarianten mit Koeffizienten aus $\mathsf{P}$ zusammensetzen läßt. Man braucht im allgemeinen Fall nur die Koeffizienten durch solche auszudrücken, die inbezug auf $\mathsf{P}$ linear unabhängig sind; dann ist die Eigenschaft der Invarianz identisch in diesen unabhängigen erfüllt.}, -- die bei Anwendung von $A_1,\ldots,A_h$ identisch ungeändert bleibt. Zu diesen Invarianten gehören also alle symmetrischen Funktionen -- mit Koeffizienten aus $\mathsf{P}$ -- der Reihen $(x^{(k)})$. Umgekehrt gilt für jede solche Invariante:
\[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{oder}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\]
Hieraus folgt, daß für den Fall, wo die Ordnung $h$ der Gruppe nicht durch die Charakteristik teilbar ist -- also insbesondere im Fall der Charakteristik Null -- die symmetrischen Funktionen der Reihen $(x^{(k)})$, \NFolio{29}{34}mit Koeffizienten aus $\mathsf{P}$, auch die Gesamtheit der Invarianten erschöpfen. Da nun diese symmetrischen Funktionen eine endliche Integritätsbasis besitzen, ist in diesem Fall der Endlichkeitsbeweis erbracht; zugleich ergibt sich die Integritätsbasis als das System $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ der Koeffizienten der \srcspaced{Galois}schen Resolvente\PairedNote{de-p29-p34-n1}{1)}{\hyperlink{de-p29-p28-n1}{Siehe S. 28, Fußnote 1.}}:
\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. Für den Fall, daß $h$ durch $p$ teilbar, braucht nicht notwendig jede Invariante der Gruppe eine symmetrische Funktion der Reihen $(x^{(k)})$ zu sein, da man jetzt von $h\cdot f(x)$ nicht mehr auf $f(x)$ schließen kann. Es bildet aber der aus den endlich vielen Invarianten $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ -- den Koeffizienten der \srcspaced{Galois}schen Resolvente -- abgeleitete Ring $\mathfrak R$ einen endlichen Unterring des Systems $\mathfrak J$ aller Invarianten, und es ist zu zeigen, daß $\mathfrak J$ inbezug auf $\mathfrak R$ die Voraussetzungen des Endlichkeitskriteriums erfüllt.

Vorerst kann ohne Beschränkung der Allgemeinheit\PairedNote{de-p29-p34-n2}{2)}{\hyperlink{de-p29-p33-n1}{Siehe S. 33, Fußnote.}} als Koeffizientenbereich der aus allen Substitutionskoeffizienten $a_{\mu\nu}^{(k)}$ abgeleitete Unterkörper $\overline{\mathsf{P}}$ von $\mathsf{P}$ zugrunde gelegt werden. Dieser aus endlich vielen Elementen abgeleitete Körper entsteht also durch Adjunktion endlich vieler algebraischer oder transzendenter Elemente zum Primkörper; und da der Primkörper vollkommen, so folgt daß $\overline{\mathsf{P}}^{1/p}$ endlich inbezug auf $\overline{\mathsf{P}}$ ist\PairedNote{de-p29-p34-n3}{3)}{\hyperlink{de-p29-p32-n2}{Siehe S. 32, Fußnote 2.}}.

Es ist weiter zu zeigen, daß $\mathfrak J$ algebraisch ganz von $\mathfrak R$ abhängt. Nach 1. tritt unter den $h$ Reihen $x^{(k)}$ auch die ursprüngliche $x_1,\ldots,x_n$ auf; also verschwindet die \srcspaced{Galois}sche Resolvente $\Phi(z,u)$ für $z=u_1x_1+\cdots+u_nx_n$ identisch in $u$. Spezialisiert man jeweils alle $u$ zu Null bis auf $u_i$, das gleich der Einheit gesetzt wird, so ergibt sich eine Relation:
\[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\]
die zeigt, daß jedes $x_i$ algebraisch ganz von $\mathfrak R$ abhängt. Damit aber gilt das gleiche für jedes beliebige Polynom in $x$; insbesondere hängt also $\mathfrak J$ algebraisch ganz von $\mathfrak R$ ab. Damit sind die Voraussetzungen des Endlichkeitskriteriums erfüllt, die \srcspaced{Invariantenendlichkeit ist bewiesen}.

3. Es sei bemerkt, daß die gleichen Schlüsse die \srcspaced{Endlichkeit der Relativ- und der Modularinvarianten} ergeben. Ein Polynom $f(x)$ heißt \srcspaced{Relativinvariante} \NFolio{29}{35}der Gruppe, wenn alle $f(x^{(k)})$ sich von $f(x)$ nur durch einen von Null verschiedenen Faktor aus $\overline{\mathsf{P}}$ unterscheiden. Das System der absoluten Invarianten -- insbesondere also der aus den $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ abgeleitete Ring $\mathfrak R$ -- bildet also einen endlichen Unterring des aus allen Relativinvarianten abgeleiteten Rings; und wie oben sind die Voraussetzungen des Endlichkeitskriteriums inbezug auf $\mathfrak R$ erfüllt.

Ein Polynom $f(x)$ heißt \srcspaced{Modularinvariante} der Gruppe, wenn $f(x)$ gleich $f(x^{(k)})$ wird für jedes spezielle Wertsystem $x_1=\alpha_1,\ldots,x_n=\alpha_n$ aus $\overline{\mathsf{P}}$. Jede absolute Invariante ist zugleich Modularinvariante; wenn aber $\overline{\mathsf{P}}$ nur endlich viele Elemente enthält, so braucht das Umgekehrte nicht zu gelten. Auch hier sind die Voraussetzungen des Endlichkeitskriteriums inbezug auf den aus den $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ abgeleiteten Unterring $\mathfrak R$ erfüllt.

\PaperStart{30}{1927}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}\NFolio{30}{26}

\section*{30. Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern.}
\noindent\emph{Math. Ann. 96 (1927), S. 26--61.}

\setcounter{footnote}{0}

\begin{center}
Von\\[0.5em]
Emmy Noether in Göttingen.
\end{center}

Im folgenden wird eine abstrakte Charakterisierung all derjenigen Ringe gegeben,
deren Idealtheorie übereinstimmt mit der Idealtheorie aller ganzen Größen des
algebraischen \protect\Example{111}Zahlkörpers --- deren Ideale sich also eindeutig als Potenzprodukte
von Primidealen darstellen lassen. Zu diesen Ringen gehören als bekannteste
Beispiele noch der Ring aller ganzen Größen eines algebraischen \protect\Example{28}Funktionenkörpers
von einer Unbestimmten --- allgemeiner von mehr Unbestimmten, sobald man sich
mit Kronecker auf Ideale höchster Dimension beschränkt, also den Übergang zu
einem gewissen \protect\Example{83}Quotientenring, dem Funktionalbereich, macht.

Die Axiome, die dieser Idealtheorie vollständig äquivalent sind, sind für den
zugrunde gelegten kommutativen Ring die folgenden\footnote{Für die Definition
der Grundbegriffe der Idealtheorie vgl. etwa E. Noether, Idealtheorie in
Ringbereichen, Math. Ann. \textbf{83} (1921), S. 24--66 (zitiert Idealtheorie).
Übrigens werden die wesentlichsten Begriffe auch in der vorliegenden Arbeit,
besonders in §§ 1, 4 und 5, kurz formuliert. Der Vollständigkeit halber ist dabei
manches aufgenommen, was für die unmittelbaren Zwecke dieser Arbeit nicht
erforderlich ist.}:

\begin{description}
\item[\textmd{I. Teilerkettensatz:}] Jede Kette von Idealen, bei der jedes Ideal ein
echter Teiler des vorangehenden ist, bricht im Endlichen ab --- m.\,a.\,W.:
zu jeder Teilerkette von Idealen gibt es einen Index, von dem an alle Ideale
gleich werden.
\item[\textmd{II. Vielfachen-Kettensatz modulo jedem vom Nullideal verschiedenen Ideal:}]
Jede Kette von Idealen --- die sämtlich Teiler eines festen, vom Nullideal
verschiedenen Ideals sind ---, bei der jedes Ideal ein echtes Vielfaches des
vorangehenden ist, bricht im Endlichen ab.
\item[\textmd{III.}] Existenz des Einheitselementes der Multiplikation.
\item[\textmd{IV.}] Ring ohne Nullteiler.
\item[\textmd{V. Ganze Abgeschlossenheit im \protect\Example{82}Quotientenkörper:}] Jedes Element des
Quotientenkörpers, das \protect\Example{31}ganz in bezug auf den Ring ist, gehört dem Ring an.
\end{description}

Aus \NFolio{30}{27}diesen Axiomen entwickle ich schrittweise eine immer stärker eingeschränkte
Idealtheorie bis hin zu der gesuchten; und zeige umgekehrt, daß hier auch alle
Axiome tatsächlich erfüllt sind.

Aus dem Teilerkettensatz I folgt, wie ich (Idealtheorie § 4) gezeigt habe,
die Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich
vielen, zu verschiedenen Primidealen gehörigen Primäridealen. Ich wiederhole
hier kurz diesen Beweis (§ 6), weil er sich unter Verwendung des Begriffs des
Idealquotienten vereinfachen läßt, und weil ich ein Versehen berichtigen will;
der ursprüngliche Beweis benutzt nämlich an einer Stelle die nicht vorausgesetzte
Existenz des Einheitselementes der Multiplikation\footnote{Auf dieses Versehen
machte mich P. Urysohn aufmerksam; meine Abänderung des Beweises war aber
etwas umständlicher als die hier mitgeteilte, die von E. Artin stammt. Dieser
hatte schon früher für sich die Lücke ausgefüllt und sich auch unabhängig von mir
die Vereinfachung mit dem Idealquotienten überlegt. --- Eine weitere Vereinfachung,
die die Einführung der \glqq{}reduzierten Darstellung\grqq{} vermeidet, entnehme ich einer
verwandten Fragestellung bei W. Krull: Algebraische Theorie der Ringe III,
Math. Ann. \textbf{92} (1924), S. 181--213, Satz I.}.

Die Voraussetzung des Vielfachen-Kettensatzes bewirkt (§ 7), daß im
Restklassenring nach jedem vom Nullideal verschiedenen Ideal ein Primideal keinen
echten Teiler besitzen kann, mit Ausnahme des alle Elemente umfassenden
Einheitsideales. Damit aber werden die Primärkomponenten dieser Ideale eindeutig
bestimmt, mit Ausnahme der zum Einheitsideal gehörigen. In etwas weniger
scharfer Fassung findet sich dies Resultat schon bei Masazo Sono\footnote{On the Reduction of Ideals. Memoirs of the College of Science,
Kyoto University, Series A, 7 (1924), S. 191--204.}; seine Voraussetzung der
Existenz einer Kompositionsreihe im Restklassenring ist dem \glqq{}Doppelkettensatz\grqq{}
in diesem Ring gleichwertig, wie ich zum Schluß (§ 10) kurz zeige. Dabei verstehe
ich unter Doppelkettensatz die Gültigkeit von Teilerketten- und Vielfachenkettensatz
ohne Beschränkung auf vom Nullideal verschiedene Ideale.

Ist noch Axiom III --- Existenz des Einheitselementes --- erfüllt, so tritt das
Einheitsideal nicht als zugehöriges Primideal auf; die Primärkomponenten sind also
eindeutig bestimmt; sie werden paarweise teilerfremd und ihr kleinstes gemeinsames
Vielfaches gleich dem Produkt. Die Axiome I, II, III sind für alle endlichen
Ordnungen eines algebraischen Zahlkörpers erfüllt; hier hat schon Dedekind
(Dirichlet-Dedekind, Zahlentheorie, 3. Aufl., 11. Suppl., § 172) ohne
vollständig ausgeführten Beweis die eindeutige Darstellung eines Ideals als Produkt
von paarweise teilerfremden einartigen Idealen (Primärkomponenten) ausgesprochen.

Aus Voraussetzung IV --- Nichtauftreten von Nullteilern --- folgt, daß die
verschiedenen Potenzen eines von Null- und Einheitsideal verschiedenen Ideals alle
verschieden sind, und daß der Quotientenkörper existiert.\par Ist schließlich noch
Axiom V der ganzen Abgeschlossenheit im Quotientenkörper erfüllt, \NFolio{30}{28}so werden die
Primärideale --- wegen IV eindeutig bestimmte --- Potenzen von Primidealen,
womit der übliche Zerlegungssatz gewonnen ist (§ 8). Dieser letztere Nachweis beruht
auf einer, im Fall des Zahlkörpers schon von Dedekind (3. Aufl., § 172) gezogenen
Folgerung aus der ganzen Abgeschlossenheit: Man kann ein echt gebrochenes Element
so als Quotient ganzer darstellen, daß auch das Quadrat des Zählers nicht durch
den Nenner teilbar wird. An Stelle dieser Folgerung tritt in den späteren
Darstellungen --- auch als Folge der ganzen Abgeschlossenheit --- der viel weniger
durchsichtige verallgemeinerte Gaußsche Satz oder entsprechende, etwas mehr
aussagende Modulsätze; alles Sätze, die zur Anwendung Basiselemente voraussetzen,
während hier mit den Idealen selbst gearbeitet wird.

In der Umkehrung (\S 9) ergeben sich die von Axiom V verschiedenen Axiome fast
direkt; letzteres aus dem Nachweis, daß ein echt gebrochenes Element sich stets so
darstellen läßt, daß keine Potenz des Zählers durch den Nenner teilbar wird, was
also noch eine Verschärfung der ursprünglich aus V gezogenen Folgerung bedeutet.
Dieser Nachweis gelingt aber erst, indem aus der Idealdarstellung die üblichen
Schlüsse gezogen werden, \protect\Example{41}Hauptidealdarstellung modulo einem festen Ideal und
Theorie der gebrochenen Ideale, also der Idealquotienten im Körper. Auch die
Tatsache, daß aus der Darstellung durch Primidealpotenzen die ganze
Abgeschlossenheit folgt, war schon Dedekind bekannt, wie eine Bemerkung
(3. Aufl., § 172, S. 522 unten) zeigt.

Die Axiome I bis V ergeben, daß die vier im allgemeinen getrennten Zerlegungen
in kleinste paarweise teilerfremde Ideale, gegenseitig prime Ideale, größte
Primärkomponenten und irreduzible Ideale zusammenfallen; und umgekehrt ergibt
sich aus diesem Zusammenfallen und den Axiomen I--IV die ganze Abgeschlossenheit.
Für Ringe mit Nullteilern folgt aus dem Erfülltsein der übrigen Axiome --- wobei
V als ganze Abgeschlossenheit im Quotientenring zu definieren ist --- nicht notwendig
das Zusammenfallen der Zerlegungen, wie das Beispiel des Restklassenringes nach
gewissen Idealen einer endlichen Ordnung zeigt (\S 9).

In § 1 skizziere ich die Theorie der in bezug auf einen Ring ganzen Größen, bis hin
zu der Dedekindschen Folgerung aus der ganzen Abgeschlossenheit. In § 2 zeige ich,
wie die Kettensätze sich vom Ring übertragen auf Moduln aus Linearformen, mit
diesem Ring als \NFolio{30}{29}Koeffizienten- und Multiplikatorenbereich\footnote{Diese Fassung
der Modulsätze rührt von Prüfer her (Neue Begründung der algebraischen
Zahlentheorie, § 2, Math. Ann. \textbf{94} (1924), S. 198--243) und ist durchsichtiger
als die übliche Übertragung der Basissätze.}. Hieraus ziehe ich (§ 3) die Folgerung,
daß beim Übergang zu den ganzen Größen eines algebraischen Erweiterungskörpers
(erster Art) die Axiome I bis IV für jede Ordnung erhalten bleiben, während für
die aus allen ganzen Größen bestehende Ordnung auch V gilt. Diese --- für den
algebraischen Zahlkörper natürlich bekannte --- Tatsache erlaubt die Unterordnung
der am Anfang erwähnten Funktionenkörper; insbesondere ist durch den einfachen
Nachweis, daß der aus den ganzzahligen Polynomen mehrerer Unbestimmter abgeleitete
Funktionalbereich den Axiomen genügt, auch die Kroneckersche Idealtheorie voll
eingeordnet\footnote{Die Verschiedenheit tritt also erst bei den Diskriminantensätzen
auf, dadurch bedingt, daß der Restklassenring des Funktionalbereiches nach einer
Primzahl ein unvollkommener Körper wird, und somit Erweiterungen zweiter Art
auftreten können.}.

Die dann entwickelte Idealtheorie setzt diese nur der Einordnung dienenden §§ 2
und 3 nicht voraus. In § 4 und § 5 werden die von den Axiomen I bis V unabhängigen
Grundlagen gegeben; dadurch tritt schärfer als in der ursprünglichen Begründung
hervor, welche Teile der Theorie von Endlichkeitsvoraussetzungen unabhängig sind.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 1.\par}
\vspace{0.35em}
{\bfseries\large Theorie der ganzen Größen.\par}
\end{center}\nopagebreak[4]

Zugrunde gelegt sei ein kommutativer Ring\footnote{Ein Ring ist bekanntlich
definiert, wenn in einer Menge eine Gleichheitsrelation gegeben ist, und außerdem
zwei Verknüpfungen, Addition und Multiplikation, die den üblichen Gesetzen genügen:
die Addition ist assoziativ, kommutativ und eindeutig umkehrbar, die Multiplikation
ist assoziativ --- kommutativ, wenn es sich um einen kommutativen Ring handelt ---
und gegenüber der Addition distributiv.\par Ist dabei die zugrunde gelegte
Gleichheitsdefinition nicht die mengentheoretische Identität, so muß --- damit in
jedem Untersystem dieselbe Gleichheitsdefinition erhalten bleibt --- ein solches
Untersystem (Unterring, Modul, Ideal) neben irgendeinem Element auch alle ihm
gleichen enthalten. Ebenso muß bei jeder Erweiterung vorausgesetzt werden, daß
die neue Gleichheitsdefinition die alte umfaßt.\par Alle Begriffe wie \glqq{}endlich viele
Elemente\grqq{}, \glqq{}eindeutige Zuordnung\grqq{}, \dots{} sind im Sinne der Gleichheitsdefinition
gemeint; es gibt \glqq{}ein und nur ein Element\grqq{} heißt also beispielsweise, es gibt bis
auf gleiche nur ein Element. Übrigens kann man von der Gleichheit immer zu einer
mengentheoretischen Identität übergehen, indem man gleiche Elemente in eine Klasse
zusammenfaßt und diese Klassen als neue Elemente einführt.\par Die hier gegebenen
Bemerkungen zur Gleichheitsdefinition stammen von R. Hölzer.} $\mT$ \emph{ohne Nullteiler},
mit \emph{Einheitselement $e$ der Multiplikation} (Axiom III und IV); in $\mT$ sei ein
fester, das Einheitselement enthaltender \emph{Unterring} $\mR$ \NFolio{30}{30}ausgezeichnet. Die Begriffe
Modul, Ordnung, ganz sollen sich durchweg auf diesen festen Ring $\mR$ beziehen,
was der Kürze halber später in der Bezeichnung weggelassen wird\footnote{Die
Theorie der ganzen Größen bleibt bestehen, wenn Nullteiler zugelassen werden, und
wenn dafür in $\mR$ der Teilerkettensatz vorausgesetzt wird, was nach § 2 auch den
Beweis des Hilfssatzes ermöglicht. Da diese Fassung der ganzen Größen aber später
nicht benutzt wird, soll nur in Fußnoten darauf hingewiesen werden. Alle in Rede
stehenden Definitionen bleiben bei Existenz von Nullteilern erhalten; die meisten
benötigen --- wie bekannt und leicht ersichtlich --- noch geringere Voraussetzungen.
Nicht erhalten bleibt die Dedekindsche Fassung: \glqq{}Eine Zahl ist ganz, wenn sie eine
Hülle besitzt.\grqq{} Denn beim Auftreten von Nullteilern braucht der Quotient zweier
endlicher Moduln nicht endlich zu bleiben; deshalb ist hier auch die Ordnung direkt
und nicht als Modulquotient definiert.}. (Die Elemente aus $\mR$ seien mit lateinischen,
die aus $\mT$ allgemein mit griechischen Buchstaben bezeichnet.)

1. Ein System $\mM$ von Elementen aus $\mT$ heißt wie üblich \emph{$\mR$-Modul} --- kurz
\emph{Modul} ---, wenn es neben zwei Elementen $\alpha$ und $\beta$ auch die Differenz,
neben $\alpha$ auch $r\alpha$ enthält, unter $r$ ein beliebiges Element aus $\mR$
verstanden. $\mM$ heißt durch $\mN$ teilbar,
$
        \mM\equiv 0(\mN)
$
und $\mM$ ein Vielfaches, $\mN$ ein Teiler, wenn jedes Element von $\mM$ auch in $\mN$
enthalten ist. $\mR$-Moduln, deren Elemente alle zu $\mR$ gehören, heißen \emph{Ideale} in $\mR$.

Offenbar ist der Durchschnitt --- das kleinste gemeinsame Vielfache $[\ldots\mM_i\ldots]$
--- beliebig vieler Moduln aus $\mT$ wieder ein Modul; ebenso ist $\mT$ Modul. Somit
existiert eindeutig der aus einem beliebigen System $\Sigma$ von Elementen aus $\mT$
\emph{abgeleitete Modul} als Durchschnitt aller Moduln, die $\Sigma$ umfassen. Die Summe
--- der größte gemeinsame Teiler $(\ldots\mM_i\ldots)$ --- eines beliebigen Systems von
Moduln ist der aus der Vereinigungsmenge abgeleitete Modul. Das Produkt $\mM\mN$
zweier Moduln ist definiert als der aus den Elementen $\mu\nu$ abgeleitete Modul,
wo $\mu$ alle Elemente aus $\mM$, $\nu$ alle aus $\mN$ durchläuft. Das Produkt genügt
also dem assoziativen und kommutativen Gesetz, da dies für die Ringelemente gilt.
Aus dem distributiven Gesetz in $\mT$ folgt weiter für Moduln das distributive Gesetz
$
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots)
$,
da es sich nach eben diesem Gesetz in $\mT$ rechts und links um den aus allen
Elementen $\mu_i\alpha$ abgeleiteten Modul handelt.

Da $\mR$ selbst Modul ist, läßt sich die Bedingung, daß $\mR$ Multiplikatorenbereich
ist, ausdrücken durch $\mR\mM\equiv0(\mM)$. Da $\mR$ nach Voraussetzung das
Einheitselement enthält, gilt auch $\mM\equiv0(\mR\mM)$ und damit $\mM=\mR\mM$.

Ein Modul $\mM$ heißt \emph{endlich}, wenn es mindestens ein aus \emph{endlich} vielen Elementen
bestehendes System $\Sigma$ gibt, aus dem $\mM$ abgeleitet ist; die Elemente
$\mu_1,\ldots,\mu_r$ von $\Sigma$ heißen eine Modulbasis von
$
        \mM=(\mu_1,\ldots,\mu_r)
$.
\NFolio{30}{31}Summe und Produkt von zwei --- und damit von endlich vielen --- endlichen Moduln
sind wieder endlich, da sie aus der Vereinigungsmenge bzw. den Produkten der
Basiselemente abgeleitet sind. Letzteres folgt aus der Darstellung
$r_1\mu_1+\ldots+r_k\mu_k$ aller Elemente $\mu$ aus $\mM$ durch die Basis\footnote{Enthält
$\mR$ kein Einheitselement, so wird die Basisdarstellung von der Form
$r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$, wo die ganzen Zahlen $n$
nicht Ringelemente, sondern Symbole für die wiederholte Addition bzw. Subtraktion
bedeuten.} und aus dem kommutativen Gesetz der Multiplikation in $\mT$, was beides
an dieser Stelle zum erstenmal benutzt wird.

2. Ein in $\mT$ gelegener Erweiterungsring von $\mR$ --- der also alle Elemente von
$\mR$ umfaßt --- heißt eine \emph{$\mR$-Ordnung}, kurz \emph{Ordnung}. Der Durchschnitt beliebig
vieler Ordnungen aus $\mT$ ist wieder eine Ordnung, ebenso ist $\mT$ Ordnung; es
existiert also eindeutig die aus einem beliebigen System $\Sigma$ von Elementen
aus $\mT$ abgeleitete Ordnung. Summe und Produkt von Ordnungen lassen sich
entsprechend wie für Moduln definieren; insbesondere wird $\mO^2=\mO$ für jede
Ordnung.

Jede Ordnung ist zugleich $\mR$-Modul; eine Ordnung heißt endlich, wenn sie
endlicher Modul ist. Da Summe und Produkt durch Bildung von Modulsumme
bzw. Produkt entstehen, werden nach 1. Summe und Produkt endlicher Ordnungen
wieder endliche Ordnungen; weiter gilt das \emph{transitive Gesetz}: Ist $\mA$ endliche
$\mR$-Ordnung, $\mB$ endliche $\mA$-Ordnung, so ist $\mB$ auch endliche $\mR$-Ordnung.
Denn $\mB$ wird zugleich $\mR$-Ordnung, also $\mR$-Modul. Bildet aber
$\alpha_1,\ldots,\alpha_r$ eine Modulbasis von $\mA$ in bezug auf $\mR$, und
$\beta_1,\ldots,\beta_s$ eine solche von $\mB$ in bezug auf $\mA$, so bilden
ersichtlich die Produkte $\alpha_i\beta_k$ eine Modulbasis von $\mB$ in bezug auf $\mR$.

3. Ein Element $\alpha$ aus $\mT$ heißt \emph{ganz in bezug auf} $\mR$, kurz \emph{ganz}, wenn die
\emph{aus $\alpha$ abgeleitete Ordnung $\mR_\alpha$ endlich} ist --- anders ausgedrückt, wenn
die Teilerkette der Moduln
$
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
$
im Endlichen abbricht, $\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$.
Die Definition läßt auch die in 4. zu benutzende \emph{zweite Fassung} zu: Ein Element
$\alpha$ aus $\mT$ heißt \emph{ganz}, wenn es mindestens einen vom Nullmodul verschiedenen
Hauptmodul $\mC$ --- d.\,h. $\mC$ ist aus \emph{einem} Element $\gamma\ne0$ abgeleitet --- gibt,
so daß das Produkt der Ordnung $\mR_\alpha$ mit $\mC$ ein endlicher Modul ist; anders
ausgedrückt, daß die Kette der Moduln $\mC\mA_\mu$ im Endlichen abbricht\footnote{Sind
in $\mR$ Nullteiler zugelassen, so muß die Existenz eines regulären Hauptmoduls
gefordert werden; d.\,h. $\gamma$ muß als Nicht-Nullteiler, als reguläres Element
vorausgesetzt werden, was für Ringe ohne Nullteiler auf $\gamma\ne0$ zurückkommt.}.

Schließlich ist die Definition auch identisch mit der \emph{üblichen Fassung}: Ein Element
$\alpha$ aus $\mT$ heißt ganz, wenn es mindestens einer Gleichung genügt:
$
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$,
wo die $r$ Elemente aus $\mR$ sind.

Die verschiedenen Definitionen sind tatsächlich identisch. Denn da $\mR_\alpha$
übereinstimmt mit dem aus allen Potenzen von $\alpha$ abgeleiteten Modul, läßt
sich für \NFolio{30}{32}endliches $\mR_\alpha$ immer eine Modulbasis aus diesen Potenzen wählen.
Ist eine solche etwa gegeben durch $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$, so
bedeutet das, daß die Kette der $\mA_\mu$ mit $\mA_n$ abbricht, und umgekehrt ergibt
sich aus $\mA_n=\mA_{n+\nu}\ldots$ diese Basis. Das Abbrechen der Kette der $\mA_\mu$
ist aber auch identisch mit dem Bestehen der Gleichung
$
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$.
Mit $\mR_\alpha$ ist auch $\mC\mR_\alpha$ endlich, also bricht die Kette der $\mC\mA_\mu$ ab;
anderseits folgt aus der Endlichkeit von $\mC\mR_\alpha$, also dem Abbrechen der
$\mC\mA_\mu$, auch das Abbrechen der $\mA_\mu$ und damit die Endlichkeit von $\mR_\alpha$.
Denn da $\mC$ als vom Nullmodul verschiedener Hauptmodul vorausgesetzt,
ergibt $\mC\mA_n=\mC\mA_{n+\nu}$ stets $\mA_n=\mA_{n+\nu}$.

Die Ringeigenschaft der ganzen Größen und das transitive Gesetz der ganzen
Abhängigkeit beruhen auf dem

\medskip
\srcspaced{Hilfssatz.} \emph{Ist $\mS$ eine endliche Ordnung aus $\mT$, $\alpha$ ein
beliebiges Element aus $\mS$, so ist die aus $\alpha$ abgeleitete Ordnung $\mR_\alpha$
endlich --- m.\,a.\,W.: alle Elemente einer endlichen Ordnung sind ganz.}

Der Beweis ergibt sich nach den üblichen Schlüssen. Ist $\sigma_1,\ldots,\sigma_n$
eine Modulbasis von $\mS$, so gehört wegen der Ringeigenschaft auch
$\alpha\sigma_i$ zu $\mS$. Also kommt
$
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n
$
und daraus
$
        \left|r_{ik}-\alpha e_{ik}\right|=0
$,
mit $e_{ik}=0$ für $i\ne k$; $e_{ii}=e$, womit $\alpha$ als ganz nachgewiesen ist.
Für das Verschwinden der Determinante wird benutzt, daß $\mT$ und damit $\mS$ ohne
Nullteiler vorausgesetzt ist\footnote{Ist in $\mR$ der Teilerkettensatz vorausgesetzt,
sind aber Nullteiler zugelassen, so wird der Hilfssatz eine unmittelbare Folge des
Modulsatzes in §2, demzufolge sich der Kettensatz auf die Moduln aus $\mS$
überträgt. Auch dieser Beweis stammt für den Zahlkörper von Dedekind
(4. Aufl., §173, III) und stellt die erste Anwendung von Kettensätzen in der
Literatur dar. In den unter 4. zu gebenden Folgerungen benutzt Dedekind statt
dessen noch die speziellere Tatsache, daß die Anzahl der Restklassen nach einem
Ideal im algebraischen Zahlkörper endlich ist.}.

\emph{Das System $\mS$ aller ganzen Größen aus $\mT$ bildet eine Ordnung.} $\mS$ umfaßt
$\mR$; denn die Elemente aus $\mR$ sind ganz, da $\mR$ einen endlichen $\mR$-Modul mit
dem Einheitselement als Basis bildet. $\mS$ hat aber auch Ringeigenschaft; denn die
aus zwei beliebigen ganzen Größen $\alpha,\beta$ abgeleitete Ordnung $\mR_{\alpha,\beta}$
wird gleich dem Produkt $\mR_\alpha\cdot\mR_\beta$, also endlich. Somit sind nach dem
Hilfssatz $\alpha\pm\beta$ und $\alpha\beta$ als Elemente einer endlichen Ordnung ganz.

\medskip
\srcspaced{Transitives Gesetz der ganzen Abhängigkeit:} Ist $\mS$ eine aus
ganzen Größen bestehende Ordnung, so ist jedes \emph{in bezug auf $\mS$ ganze Element
aus $\mT$} auch \emph{ganz in bezug auf} $\mR$. Nach Definition genügt $\alpha$ einer Gleichung:
$
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0
$,
ist also auch ganz in bezug auf die aus $\sigma_1,\ldots,\sigma_m$ abgeleitete
Ordnung $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$, die als \NFolio{30}{33}Produkt
$\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$ endlich wird.
Nach dem unter 2. gegebenen
transitiven Gesetz wird somit die aus $\alpha$ abgeleitete endliche $\overline{\mS}$-Ordnung
$\overline{\mS}_\alpha$ auch eine endliche $\mR$-Ordnung, und $\alpha$ wird nach dem Hilfssatz
ganz als Element einer endlichen Ordnung.

4. Der Ring $\mR$ heißt \emph{ganz-abgeschlossen in $\mT$}, wenn jedes in bezug auf $\mR$ ganze
Element aus $\mT$ zu $\mR$ gehört. Nach der zweiten Fassung der Definition der ganzen
Größen in 3. gehört also ein Element $\alpha$ aus $\mT$ dann und nur dann zu $\mR$,
wenn es mindestens einen vom Nullmodul verschiedenen Hauptmodul $\mC$ gibt, so
daß $\mC\cdot\mR_\alpha$ einen endlichen Modul bildet\footnote{Sind in $\mR$ Nullteiler
zugelassen, so muß $\mC$ wieder als regulärer Hauptmodul vorausgesetzt werden;
ebenso muß das Element $c$ in Folgerung I als regulär vorausgesetzt werden.}.

Aus dem Begriff des ganz-abgeschlossenen Ringes hat Dedekind (3. Aufl., § 172)
zwei wichtige Folgerungen gezogen, die es ermöglichen, diesen Begriff für die
Idealtheorie zu verwerten:

\medskip
\srcspaced{Dedekindsche Folgerung I.} \emph{$\mR$ sei ganz-abgeschlossen in $\mT$,
und außerdem sei als weitere Voraussetzung in $\mR$ der Teilerkettensatz für Ideale
(Axiom \textup{I}) erfüllt. Ist $\beta$ ein nichtganzes Element aus $\mT$, $c\ne0$ ein Element
aus $\mR$, so gibt es einen Exponenten $\sigma\geqq0$ derart, daß in der Reihe der Elemente
$
        c,\;c\beta,\ldots,c\beta^r,\ldots
$
die Elemente $c,\ldots,c\beta^\sigma$ ganz, alle übrigen nichtganz sind.}

Wären alle Elemente $c\beta^r$ ganz, so gehörten sie wegen der ganzen
Abgeschlossenheit von $\mR$ zu $\mR$. Damit aber ginge die Kette der Moduln
$\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$ --- wo $\mC$ den aus $c$, $\mB_r$ den aus
$\beta^0,\ldots,\beta^{r-1}$ abgeleiteten Modul bezeichnet --- über in eine Kette von
Idealen $\mc_1,\ldots,\mc_r,\ldots,$ mit $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$, die nach Voraussetzung im Endlichen
abbricht. Damit aber wäre gegen die Voraussetzung $\mR_\beta$ endlich und $\beta$
ganz; es gibt somit nichtganze unter den Elementen $c\beta^r$. Weiter sind mit
irgendeinem nichtganzen Element auch alle folgenden nichtganz; denn ist
$c\beta^\tau$ ganz, also in $\mR$, so genügt $c\beta^\varrho$ für $\varrho<\tau$ der Gleichung
$
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
$
und ist also auch ganz. Ist somit $c\beta^{\sigma+1}$ das erste nichtganze Element,
so wird --- da $c$ ganz --- $\sigma\geqq0$ und ist der gesuchte Exponent.

Spezialisiert man den Erweiterungsring $\mT$ zu dem Quotientenkörper von $\mR$ ---
d.\,h. zu dem durch Adjunktion aller Elementenpaare entstehenden Körper\footnote{
In bekannter Steinitzscher Fassung, J. f. M. \textbf{137}. Sind in $\mR$ Nullteiler zugelassen,
so muß an Stelle des Quotientenkörpers der Quotientenring treten, durch Adjunktion
aller Quotientenpaare, bei denen der Nenner ein reguläres Element aus $\mR$ ist.
Hier ist die \emph{Dedekindsche Folgerung II nicht mehr erfüllt}; denn $n$ wird im
allgemeinen kein reguläres Element sein.} ---, so folgt daraus die

\medskip
\srcspaced{Dedekindsche Folgerung II.} \emph{$\mR$ sei ganz abgeschlossen in seinem
Quotientenkörper $\mK$, und in $\mR$ sei der Teilerkettensatz für Ideale erfüllt. Ist
$\beta$ ein nichtganzes Element aus $\mK$, so läßt $\beta$ eine Darstellung als
Quotient von Elementen aus $\mR$ zu:
$
        \beta=m/n
$
derart, daß auch $m^2/n$ nichtganz ist.}

Setzt man $\beta=b/c$ \NFolio{30}{34}mit $c\ne0$, so werden in der Reihe
$c,c\beta=b,c\beta^2\ldots$ die beiden ersten Elemente sicher ganz, also $\sigma\geqq1$,
wo $\sigma$ den Exponenten aus Folgerung I bedeutet. Setzt man
$m=c\beta^\sigma$, $n=c\beta^{\sigma-1}$ --- wegen $\sigma\geqq1$ sind das
ganze Größen der Reihe ---, so werden $m/n=\beta$ und
$m^2/n=c\beta^{\sigma+1}$ nichtganz.

Das \emph{transitive Gesetz der ganzen Abgeschlossenheit} besteht in der Form: Ist $\mR$
ein beliebiger Ring aus $\mT$, bezeichnet $\mS$ das System aller in bezug auf $\mR$
ganzen Größen aus $\mT$, so besteht $\mS$ auch aus allen in bezug auf $\mS$ ganzen
Größen aus $\mT$. --- Denn jede in bezug auf $\mS$ ganze Größe ist auch ganz in bezug
auf $\mR$, nach dem transitiven Gesetz in 3., gehört also zu $\mS$.

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 2.\par}\vspace{0.35em}{\bfseries\large Kettensätze in endlichen Modulbereichen.\par}\end{center}\nopagebreak[4]

Der Modulsatz, demzufolge sich die Kettensätze übertragen, tritt in der hier zu
gebenden Anwendung nur für Moduln eines Erweiterungsringes auf. Da der Beweis
aber im Fall eines allgemeinen Modulbereichs derselbe bleibt, soll ein solcher
zugrunde gelegt werden.

Ein System $\mathsf{M}$ von Elementen $\alpha,\beta\ldots$ heißt \emph{Modulbereich in bezug
auf einen Ring $\mR$}, wenn in $\mathsf{M}$ zwei Operationen gegeben sind, die eindeutig zu
Elementen aus $\mathsf{M}$ führen: eine additive Verknüpfung der Elemente und eine
Multiplikation der Elemente mit den Elementen aus $\mR$; wenn $\mathsf{M}$ gegenüber der
Addition eine Abelsche Gruppe bildet, während für die Multiplikation das
assoziative Gesetz erfüllt ist, und wenn das distributive Gesetz in beiden Fassungen
gilt.\footnote{Vgl. Idealtheorie, § 9.}

Für einen Modulbereich bleiben offenbar alle unter §1, 1. gegebenen
Moduldefinitionen erhalten, die sich nicht auf die Multiplikation beziehen.
Insbesondere heißt $\mathsf{M}$ ein \emph{endlicher Modulbereich}, wenn es endlich viele Elemente
$\xi_1,\ldots,\xi_k$ aus $\mathsf{M}$ gibt derart, daß $\mathsf{M}$ gleich dem aus
$\xi_1,\ldots,\xi_k$ abgeleiteten Modul wird, also gleich dem System aller
Linearformen $r_1\xi_1+\ldots+r_k\xi_k$, wenn in $\mR$ ein Einheitselement
existiert, während sonst noch Zusatzglieder $n_\lambda\xi_\lambda$ hinzukommen (vgl. Anm.~$^{8)}$).

\medskip
\srcspaced{Modulsatz.} \emph{Ist $\mathsf{M}$ ein endlicher Modulbereich in bezug auf
einen kommutativen Ring $\mR$ mit Einheitselement, und gilt in $\mR$ der Teiler- bzw.
Vielfachenkettensatz der Ideale, so gilt in $\mathsf{M}$ Teiler- bzw.
Vielfachenkettensatz der Moduln.}

Der Beweis beruht darauf, daß jedem Modul aus $\mathsf{M}$ \NFolio{30}{35}eindeutig ein System von
endlich vielen Idealen aus $\mR$ zugeordnet wird derart, daß einem echten Teiler
bzw. Vielfachen des Moduls jeweils mindestens ein echtes Teiler- bzw.
Vielfachenideal entspricht.

Ein Element aus $\mathsf{M}$ heißt \emph{von der Länge $i$}, wenn es sich auf mindestens eine
Art als Linearform in $\xi_1,\ldots,\xi_i$ darstellen läßt, während es keine
Darstellung als Linearform in $\xi_1,\ldots,\xi_{i-1}$ zuläßt. Einem beliebigen
Modul $\mA$ aus $\mathsf{M}$ seien jetzt $k$ Ideale $\mathfrak a_1,\ldots,\mathfrak a_k$
aus $\mR$ zugeordnet: unter $\mA_i$ sei der Modul aller Elemente aus $\mA$ verstanden
von der Länge $\leqq i$, und $\mathfrak a_i$ bezeichne das System aller Koeffizienten
von $\xi_i$ in $\mA_i$. Dann folgt vorerst:
Ist $\mB$ ein \emph{echter Teiler} von $\mA$, sind $\mathfrak b_1,\ldots,\mathfrak b_k$ die
$\mB$ zugeordneten Ideale, so ist unter den $\mathfrak b$ mindestens ein \emph{echter
Teiler} des entsprechenden $\mathfrak a$. Aus $\mA\equiv0(\mB)$ folgt nämlich
$\mA_\lambda\equiv0(\mB_\lambda)$ und damit $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$ für
$\lambda=1,2,\ldots,k$. Nach Voraussetzung muß es in $\mB$ nicht in $\mA$ enthaltene
Elemente geben, also auch solche kleinster Länge $i$. Dann aber wird
$\mathfrak b_i$ ein echter Teiler von $\mathfrak a_i$; denn es wird
$b_i\equiv0(\mathfrak b_i)$, $\not\equiv0(\mathfrak a_i)$, wenn
$
        \beta=b_1\xi_1+\ldots+b_i\xi_i
$
ein solches Element kleinster Länge aus $\mB$ ist. Aus
$b_i\equiv0(\mathfrak a_i)$ folgt nämlich die Existenz eines Elementes
$
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA)
$,
und damit die Existenz eines Elementes $\beta-\alpha\equiv0(\mB)$, $\not\equiv0(\mA)$
von kleinerer Länge als $\beta$.

Sei jetzt eine Teiler- bzw. Vielfachenkette
$
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
$
vorgelegt; sei in $\mR$ der Teiler- bzw. Vielfachenkettensatz erfüllt. Bezeichnen
$\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ die $\mA_r$ zugeordneten
Ideale, so bilden die Reihen
$
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots
$
Teiler- bzw. Vielfachenketten für $\lambda=1,\ldots,k$; es gibt also nach Voraussetzung
einen Index $\mu$ derart, daß das Ideal $\mathfrak a_{\mu\lambda}$ gleich allen
folgenden wird für jedes $\lambda$. Dann aber wird der Modul $\mA_\mu$ nach dem
oben Bewiesenen gleich allen folgenden, womit die \emph{Kettensätze übertragen} sind.

Unmittelbar ergibt sich jetzt die

\medskip
\srcspaced{Folgerung des Modulsatzes.} \emph{Gilt in $\mR$ der
Vielfachenkettensatz modulo jedem vom Nullideal verschiedenen Ideal, so gilt in
$\mathsf{M}$ der Vielfachenkettensatz modulo jedem Modul $\mC$, dessen zugeordnete Ideale
$\mathfrak c_1,\ldots,\mathfrak c_k$ sämtlich vom Nullideal verschieden sind.}
\par Denn unter diesen Annahmen brechen die Vielfachenketten
$\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ im Endlichen ab.

\medskip
\srcspaced{Zusatzbemerkung.} Ist $\mR$ ein Ring ohne Einheitselement, so
überträgt sich noch der Teilerkettensatz und der Vielfachenkettensatz modulo den
vom Nullideal verschiedenen Idealen. Man betrachte nämlich an Stelle von $\mA$ das
System $\overline{\mA}$ aller Elemente der Form
$
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k}
$,
das wieder in $\mA$ übergeht, \NFolio{30}{36}wenn man $\xi_{k+\lambda}$ durch $\xi_\lambda$ ersetzt. Diesem $\overline{\mA}$ lassen sich entsprechend
wie oben $2k$ Ideale $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$
zuordnen, wobei die $\mathfrak a_\lambda$ Ideale aus $\mR$, die
$\mathfrak n_\lambda$ Ideale aus ganzen Zahlen bedeuten. Da für die
$\mathfrak n_\lambda$ Teilerkettensatz und Vielfachenkettensatz modulo jedem
vom Nullideal verschiedenen Ideal erfüllt ist, bleibt für $\overline{\mA}$ und damit für $\mA$
der Beweis für den Teilerkettensatz erhalten, während man beim
Vielfachenkettensatz fordern muß, daß die $\mC$ bzw. $\overline{\mC}$ zugeordneten $2k$ Ideale
alle vom Nullideal verschieden sind.

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 3.\par}\vspace{0.35em}{\bfseries\large Übergang zu endlichen Erweiterungskörpern.\par}\end{center}\nopagebreak[4]

Zur Einordnung der Zahl- und Funktionenkörper ist zu zeigen, wie die in der Einleitung formulierten Axiome I bis V sich beim Übergang zu endlichen Erweiterungskörpern übertragen.

1. \emph{In $\mR$ seien alle Axiome \textup{I} bis \textup{V} mit Ausnahme des Axioms \textup{II} -- Vielfachenkettensatz -- erfüllt. Es bedeute $\mK$ den Quotientenkörper von $\mR$, und $\mL$ einen endlichen Erweiterungskörper erster Art von $\mK$\footnote{Ein algebraischer Erweiterungskörper heißt nach Steinitz \glqq{}erster Art\grqq{}, wenn jedes Element Nullstelle einer Primfunktion ist, die in einem geeigneten Erweiterungskörper in lauter verschiedene Linearfaktoren zerfällt.}. Dann sind in dem System $\mS$ aller in bezug auf $\mR$ ganzen Größen aus $\mL$ dieselben Axiome erfüllt, in jeder Ordnung aus $\mS$ noch alle diese Axiome mit Ausnahme der ganzen Abgeschlossenheit.}

Nach §1, 3. bildet $\mS$ einen Ring, für den die Axiome III und IV -- Existenz des Einheitselementes und Ring ohne Nullteiler -- erfüllt sind. Nach §1, 4. Schluß ist $\mS$ \protect\Example{30}ganz abgeschlossen in $\mL$; zugleich wird $\mL$ Quotientenkörper von $\mS$, da jedes Element aus $\mL$ durch Multiplikation mit einem geeigneten Element aus $\mR$ in ein Element aus $\mS$ übergeht; Axiom V ist also erfüllt.

Der Nachweis von I ergibt sich nach bekannten Schlüssen: Als Erweiterung erster Art entsteht $\mL$ durch Adjunktion eines einzigen Elementes $\alpha$ zu $\mK$, das nach dem obigen als ganz in bezug auf $\mR$ angenommen werden darf. Neben $\alpha$ sind auch die im Galoisschen Körper von $\mL$ in bezug auf $\mK$ enthaltenen konjugierten Größen $\alpha',\alpha'',\ldots$ ganz; und somit auch ihr Differenzenprodukt und das Quadrat $D$ dieses Differenzenproduktes. Da $\alpha,\alpha',\ldots$ alle verschieden sind, wird $D$ eine von Null verschiedene Größe aus $\mK$, also wegen der ganzen Abgeschlossenheit von $\mR$ in $\mK$ eine Größe aus $\mR$. Nach den üblichen Schlüssen ist $\mS$ infolge der ganzen Abgeschlossenheit von $\mR$ enthalten in dem durch die Elemente $\xi_i=\alpha^i/D$ erzeugten in bezug auf $\mR$ endlichen Modulbereich $\mathsf{M}$; man hat dazu nur in der Darstellung eines Elementes aus $\mS$ durch die $\xi_i$ zu den konjugierten Elementen überzugehen und das lineare Gleichungssystem für die Koeffizienten der Darstellung aufzulösen. Nach dem Modulsatz in §2 gilt für alle $\mR$-Moduln aus $\mathsf{M}$, also insonderheit für \NFolio{30}{37}alle Ideale aus $\mS$, der Teilerkettensatz. Ebenso gilt der Teilerkettensatz für die Ideale einer beliebigen Ordnung aus $\mS$, da es sich auch hier um $\mR$-Moduln aus $\mathsf{M}$ handelt; für jede Ordnung ist aber auch Axiom III und IV erfüllt.

2. \emph{Sind in $\mR$ alle Axiome \textup{I} bis \textup{V} erfüllt, so gilt das gleiche für $\mS$. In jeder Ordnung aus $\mS$ sind noch alle Axiome mit Ausnahme der ganzen Abgeschlossenheit erfüllt.}

Unter Berücksichtigung von 1. ist nur noch das Erfülltsein von Axiom II nachzuweisen. Nach der Folgerung aus dem Modulsatz in §2 genügt der folgende Nachweis: Wird ein vom Nullideal verschiedenes Ideal aus $\mS$ als $\mR$-Modul $\mC$ in $\mathsf{M}$ aufgefaßt, so sind die $\mC$ zugeordneten Ideale $\mc_i$ aus $\mR$ alle vom Nullideal verschieden. Nun ist $\mC$ von gleichem endlichen linearen Rang in bezug auf $\mK$ wie $\mathsf{M}$; denn $\mC$ enthält neben irgendeinem Element $\gamma$ auch $\gamma\alpha^i$. Zu jedem $\xi_i$ gibt es also ein Element $c_i\ne0$ aus $\mR$, so daß $c_i\xi_i$ zu $\mC$ gehört; wegen der Eindeutigkeit der Darstellung durch die $\xi_i$ -- der Index soll nur die Werte kleiner als der Grad des Körpers durchlaufen -- gehört $c_i$ zu $\mc_i$, das somit vom Nullideal verschieden wird. Diese Überlegung bleibt erhalten für alle Ordnungen von gleichem Rang wie $\mathsf{M}$; für eine Ordnung von niedrigerem Rang geht man zum Quotientenkörper über, der als Zwischenkörper von $\mK$ und $\mL$ auch erster Art wird und dessen Grad in bezug auf $\mK$ mit dem linearen Rang der Ordnung übereinstimmt; für den somit die Überlegungen erhalten bleiben. Schließlich sei bemerkt, daß eine von $\mS$ verschiedene Ordnung aus $\mS$ nie ganz abgeschlossen ist; denn da jede Ordnung auch $\mR$ umfaßt, muß sie bei ganzer Abgeschlossenheit auch $\mS$ umfassen.

Zur Unterordnung von Zahl- und Funktionenkörpern genügt es somit das Erfülltsein der Axiome I bis V für die Grundbereiche -- ganze Zahlen, Polynome einer Unbestimmten, Funktionalbereich der Polynome mehrerer Unbestimmter -- nachzuweisen.

3. \emph{Für den Ring $\mR$ der ganzen rationalen Zahlen bzw. der Polynome einer Unbestimmten mit Koeffizienten aus einem Körper sind die Axiome \textup{I} bis \textup{V} erfüllt.} Dabei folgt I und II entweder daraus, daß es nach jeder von Null verschiedenen Zahl bzw. nach einem solchen Polynom einer Unbestimmten nur endlich viele bzw. endlich viele linear-unabhängige Restklassen gibt -- oder auch aus der Tatsache, daß jedes Ideal Hauptideal wird; denn daraus ergibt sich die eindeutige Zerlegbarkeit der Ideale als Potenzprodukt von Primidealen, demzufolge ein vom Nullideal verschiedenes \NFolio{30}{38}Ideal nur durch endlich viele teilbar wird. Axiom III und IV ist offenbar erfüllt, letzteres eine Folge der Gleichheitsdefinition; die ganze Abgeschlossenheit V folgt daraus, daß vermöge der bis auf Einheiten -- Teiler der Eins -- eindeutigen Zerlegbarkeit der Elemente aus $\mR$ in unzerlegbare jedes nicht in $\mR$ enthaltene Element des Quotientenkörpers sich als Quotient zweier teilerfremder Elemente aus $\mR$ darstellen läßt, so daß also keine Potenz des Zählers durch den Nenner teilbar wird. Ein solches Element kann mithin keiner Gleichung genügen, die es als ganz in bezug auf $\mR$ charakterisiert.

4. \emph{Es bedeute jetzt $\mR$ den Ring aller Polynome in mehreren Unbestimmten mit Koeffizienten aus einem Körper oder mit ganzen rationalen Zahlkoeffizienten.} Dann sind die Axiome III, IV, V wie unter 3. erfüllt; denn auch hier gilt die bis auf Einheiten eindeutige Zerlegbarkeit der Elemente in unzerlegbare. Daß der Teilerkettensatz I erfüllt ist, ist eine unmittelbare Folge des Hilbertschen Satzes von der Existenz der Idealbasis; während der Vielfachenkettensatz II hier nicht gilt.

Man kann aber durch Übergang zum \emph{Funktionalbereich}, was einer Beschränkung auf Ideale höchster Dimension entspricht, auch noch die Gültigkeit von Axiom II erreichen; die Gültigkeit von I läßt sich dann wie unter 3., ohne Heranziehung des Hilbertschen Satzes, nachweisen. Man adjungiere nämlich zu $\mR$ eine Unbestimmte $u$, betrachte also den \emph{Ring $\mR^*$ aller Polynome in $u$ mit Koeffizienten aus} $\mR$, wobei Gleichheit als Koeffizientengleichheit definiert ist. Bezeichnet man wie üblich ein Polynom aus $\mR^*$ als primitiv (in bezug auf $\mR$), wenn der größte gemeinsame Teiler seiner Koeffizienten -- Teiler im Sinn von Polynom aus $\mR$, nicht Idealteiler -- eine Einheit aus $\mR$ wird, so wird jedes Polynom aus $\mR^*$ Produkt eines Elementes aus $\mR$ mit einem primitiven Polynom aus $\mR^*$, und das Produkt primitiver Polynome aus $\mR^*$ wird wieder primitiv.

\emph{Die Gesamtheit der Elemente des Quotientenkörpers von $\mR^*$, deren Nenner primitive Polynome aus $\mR^*$ sind, bildet somit einen Ring, den Funktionalbereich $\mF$ von $\mR$.} In diesem Funktionalbereich $\mF$ sind alle und nur die Elemente Einheiten, deren Zähler und Nenner primitive Polynome aus $\mR^*$ sind; jedes Element aus $\mF$ läßt sich somit eindeutig als Produkt eines Elementes aus $\mR$ und einer Einheit aus $\mF$ darstellen. Damit überträgt sich der Zerlegungssatz der Elemente aus $\mR$ auf die Elemente aus $\mF$; für $\mF$ ist somit neben den Axiomen III und IV auch V wie unter 3. erfüllt.

In $\mF$ wird ferner jedes Ideal \emph{Hauptideal}. Ein Ideal enthält nämlich neben irgendeinem Element aus $\mF$ auch das durch Multiplikation mit einer Einheit daraus hervorgehende aus $\mR$; und neben irgend zwei Elementen aus $\mR$ auch ihren größten gemeinsamen Teiler. Denn neben $f(x)=t(x)\overline f(x)$ und $g(x)=t(x)\overline g(x)$ gehört \NFolio{30}{39}auch $t(x)(\overline f(x)+u\overline g(x))$ zum Ideal, also auch $t(x)$, wenn $\overline f$ und $\overline g$ teilerfremd sind und ihre lineare Kombination somit eine Einheit wird. Geht man also von einem beliebigen Element $f(x)$ des Ideals aus, und gibt es im Ideal ein durch dieses nicht teilbares $g(x)$, so gehört auch der größte gemeinsame Teiler $t(x)$ zum Ideal und wird ein echter Teiler von $f(x)$, so daß die endlich oftmalige Wiederholung auf ein Basiselement des Ideals führt, das Ideal also als Hauptideal erkannt ist. Damit gilt aber in $\mF$ die eindeutige Zerlegbarkeit der Ideale als Potenzprodukte von Primidealen, die der Zerlegung der Elemente aus $\mR$ entspricht; und hieraus folgt wie unter 3. das Erfülltsein der Axiome I und II. Bei den in Betracht kommenden Erweiterungskörpern des Quotientenkörpers von $\mF$ handelt es sich dabei nur um solche, die durch Adjunktion eines Elementes aus $\mS$ erzeugt werden können\footnote{Das System der in bezug auf $\mF$ ganzen Größen dieser Erweiterungskörper gewinnt man auch, indem man von $\mS$ entsprechend zu einem Funktionalbereich übergeht, wie von $\mR$ zu $\mF$. Vgl. etwa J. König, Algebraische Größen, Leipzig 1903, S. 468/69.}. Damit ist unter Berücksichtigung von 1. und 2. für \emph{Zahl- und Funktionenkörper die Gültigkeit der Axiome \textup{I} bis \textup{V} erkannt}.

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 4.\par}\vspace{0.35em}{\bfseries\large Isomorphiesätze. Direkte Summen.\par}\end{center}\nopagebreak[4]

Im folgenden wird nur Ring- bzw. Moduleigenschaft aber kein weiteres Axiom vorausgesetzt.

1. Sind $\mathsf{M}$ und $\overline{\mathsf{M}}$ Modulbereiche in bezug auf $\mR$ (§2), so heißt $\mathsf{M}$ zu $\overline{\mathsf{M}}$ \emph{homomorph} (genauer: \emph{modul-homomorph}), $\mathsf{M}\sim\overline{\mathsf{M}}$, wenn jedem Element aus $\mathsf{M}$ ein und nur ein Element aus $\overline{\mathsf{M}}$ entspricht, derart, daß dadurch $\overline{\mathsf{M}}$ erschöpft wird\footnote{Alles im Sinne der in $\overline{\mathsf{M}}$ herrschenden Gleichheitsdefinition, vgl. Anmerkung~$^{6)}$.}; und wenn bei dieser Zuordnung die Differenz und die Multiplikation mit demselben Element aus $\mR$ sich entsprechen; wenn also aus $\beta\sim\overline\beta$ und $\gamma\sim\overline\gamma$ stets folgt: $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ und $r\beta\sim r\overline\beta$.

Einem $\mR$-Modul $\mB$ aus $\mathsf{M}$ entspricht also homomorph ein $\mR$-Modul $\overline{\mB}$ aus $\overline{\mathsf{M}}$; und die \emph{Gesamtheit} $\mC^*$ der Elemente aus $\mathsf{M}$, denen Elemente eines $\mR$-Moduls $\overline{\mC}$ aus $\overline{\mathsf{M}}$ entsprechen, bildet einen durch $\overline{\mC}$ eindeutig bestimmten $\mR$-Modul in $\mathsf{M}$, den $\overline{\mC}$ zugeordneten Modul $\mC^*$ mit $\mC^*\sim\overline{\mC}$. Ist insbesondere $\mA$ der dem Nullelement aus $\overline{\mathsf{M}}$ zugeordnete Modul, so wird $\mC^*$ ein Teiler von $\mA$ und zerfällt in Klassen von modulo $\mA$ kongruenten Elementen aus $\mathsf{M}$, derart daß diese Klassen den Elementen aus $\overline{\mC}$ ein-eindeutig entsprechen. Geht man von $\mB$ in $\mathsf{M}$ über zu $\overline{\mB}$ in $\overline{\mathsf{M}}$, und von da zurück zu $\mB^*$, so wird $\mB^*=(\mB,\mA)$; also gleich dem größten \NFolio{30}{40}gemeinsamen Teiler von $\mB$ und $\mA$; es wird also $\mB^*=\mB$, wenn $\mB$ Teiler von $\mA$.

Ist das Entsprechen der Elemente aus $\mathsf{M}$ und $\overline{\mathsf{M}}$ umkehrbar eindeutig, so heißen die Bereiche \emph{isomorph} (genauer \emph{modul-isomorph}) $\mathsf{M}\simeq\overline{\mathsf{M}}$.

Ist $\mA$ ein beliebiger $\mR$-Modul aus $\mathsf{M}$, so entsteht ein zu $\mathsf{M}$ homomorpher Modulbereich $\overline{\mathsf{M}}$ -- der \emph{Restklassenmodul} $\mathsf{M}\mid\mA$ --, indem man die Kongruenz nach $\mA$ als neue Gleichheitsbeziehung auffaßt. Jedem Element aus $\mathsf{M}$ sind dabei alle und nur die ihm gleichen aus $\overline{\mathsf{M}}$ zugeordnet. Geht man in $\overline{\mathsf{M}}$ von der Gleichheitsdefinition zur Identität über, so heißt das, daß man alle in $\overline{\mathsf{M}}$ gleichen Elemente in einer Klasse -- \emph{Restklasse} -- zusammenfaßt und diese Restklassen als neue Elemente von $\overline{\mathsf{M}}$ auffaßt\footnote{Vgl. dazu Anmerkung~$^{6)}$.}.

Durch den \emph{Übergang zum Restklassenmodul wird jeder Homomorphismus erzeugt}; denn ist $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$, und ist $\mA$ der dem Nullelement aus $\overline{\overline{\mathsf{M}}}$ zugeordnete Modul, so wird, wie oben gezeigt, $\overline{\overline{\mathsf{M}}}$ \emph{isomorph dem Restklassenmodul} $\mathsf{M}\mid\mA$.

2. \srcspaced{Erster Isomorphiesatz.} \emph{Bedeutet $\overline{\mathsf{M}}$ den Restklassenmodul $\mathsf{M}\mid\mA$, und ist $\mC$ Teiler von $\mA$, so gilt der Isomorphismus: $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$.} Denn die Kongruenz nach $\mA$ ist zugleich eine Kongruenz nach $\mC$; nach $\mA$ gleiche Elemente bleiben also gleich nach $\mC$, und man kann mithin den Restklassenmodul $\mathsf{M}\mid\mC$ -- also die Gleichheit nach $\mC$ -- bilden, indem man zuerst die Elemente nach $\mA$ gleichsetzt, also zu $\overline{\mathsf{M}}$ übergeht, und unter diesen die nach $\mC$ gleichen zusammenfaßt, was in $\overline{\mathsf{M}}$ dem Gleichsetzen nach $\overline{\mC}$, also der Bildung von $\overline{\mathsf{M}}\mid\overline{\mC}$ entspricht.

\srcspaced{Zweiter Isomorphiesatz.} \emph{Sind $\mB$ und $\mA$ Moduln aus $\mathsf{M}$, so gilt der Isomorphismus: $(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$.} Denn nach 1. wird $\mB$ homomorph zu $\overline{\mB}$, wenn $(\mB,\mA)\mid\mA$ gleich $\overline{\mB}$ gesetzt wird; und da hierbei allen Elementen aus $[\mB,\mA]$ und nur diesen das Nullelement in $\overline{\mB}$ entspricht, so kommt wieder nach 1. der obige Isomorphismus.

3. Sind $\mR$ und $\overline{\mR}$ (kommutative) Ringe, so heißt $\mR$ \emph{homomorph} zu $\overline{\mR}$ (genauer \emph{ring-homomorph}), $\mR\sim\overline{\mR}$, wenn jedem Element aus $\mR$ ein und nur ein Element aus $\overline{\mR}$ entspricht derart, daß dadurch $\overline{\mR}$ erschöpft wird; und wenn bei dieser Zuordnung Differenz und Produkt sich entsprechen. Ist das Entsprechen der Elemente umkehrbar eindeutig, so heißen die Ringe \emph{isomorph} (genauer \emph{ring-isomorph}), $\mR\simeq\overline{\mR}$.

Alle Überlegungen unter 1. und 2. bleiben erhalten, wenn man die Moduln durch Ideale in $\mR$ ersetzt\footnote{Bei nichtkommutativen Ringen müssen zweiseitige Ideale zugrunde gelegt werden.}, und wenn der Begriff des Modul-Homomorphismus und Modul-Isomorphismus durch Ring-Homomorphismus und Ring-Isomorphismus ersetzt wird. Insbesondere entsteht, wenn $\mc$ \NFolio{30}{41}ein Teiler von $\ma$ ist, der \emph{Restklassenring} $\mc\mid\ma$, indem die Kongruenz nach $\ma$ als neue Gleichheitsbeziehung eingeführt wird, wobei zu beachten ist, daß jetzt noch die Produkte von Restklassen definiert sind.

Es wird $\mc$ homomorph zu $\mc\mid\ma$; jeder Homomorphismus ist auf diese Art erzeugt, und es gelten wie unter 2. die Isomorphiesätze:

\srcspaced{Erster Isomorphiesatz.} Bedeutet $\overline{\mR}$ den Restklassenring $\mR\mid\ma$, und ist $\mc$ Teiler von $\ma$, so wird $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$ im Sinne des Ring-Isomorphismus.

\srcspaced{Zweiter Isomorphiesatz.} Sind $\mb$ und $\ma$ Ideale aus $\mR$, so gilt der Ring-Isomorphismus: $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$\footnote{Diese aus der Gruppentheorie bekannten Isomorphiesätze finden sich für Moduln in etwas speziellerer Fassung zuerst bei Dedekind (vgl. 3. Aufl., S. 484). Die obige Fassung für Ideale findet sich bei Masazo Sono: On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919). Vgl. 2, S. 215. Explizit ausgesprochen ist jeweils nur der zweite Isomorphiesatz.}.

4. Im folgenden sollen die Rechenregeln über \emph{teilerfremde Ideale} zusammengestellt werden\footnote{Und zwar in der auf Dedekind zurückgehenden Form (4. Aufl., §178, III bis VIII). Das in neueren Darstellungen durchweg auftretende Rechnen mit dem Einheitselement ist viel umständlicher.}, aus denen sich in 5. die Sätze über direkte Summen ergeben werden. In dem kommutativen Ring $\mR$ werde die \emph{Existenz des Einheitselementes $e$} der Multiplikation vorausgesetzt. Es wird also $\ma=\mo\ma$ für jedes Ideal aus $\mR$, unter $\mo$ das Einheitsideal verstanden. Zwei Ideale $\ma,\mb$ heißen teilerfremd, wenn ihr größter gemeinsamer Teiler $(\ma,\mb)$ gleich $\mo$ wird.

4$\alpha$. \emph{Ist $(\ma,\mb)=\mo$, so wird $(\ma,\mb\mc)=(\ma,\mc)$.} Denn $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ wird durch $(\ma,\mb\mc)$ teilbar und umgekehrt. Daraus folgt:

4$\beta$. \emph{Aus $\mc\mb\equiv0(\ma)$ und $(\ma,\mb)=\mo$ folgt $\mc\equiv0(\ma)$.} Denn $\mc\mb\equiv0(\ma)$ ist gleichbedeutend mit $(\ma,\mb\mc)=\ma$; also wird wegen $(\ma,\mb)=\mo$ auch $(\ma,\mc)=\ma$ oder $\mc\equiv0(\ma)$. Es folgt weiter:

4$\gamma$. \emph{Ist jedes der Ideale $\ma_1,\ldots,\ma_r$ teilerfremd zu jedem der Ideale $\mb_1,\ldots,\mb_s$, so wird das Produkt der $\ma_i$ teilerfremd zu dem Produkt der $\mb_i$.} Denn aus $(\ma,\mb)=\mo$ und $(\ma,\mc)=\mo$ kommt $(\ma,\mb\mc)=\mo$, woraus durch endlich oftmalige Wiederholung die Behauptung folgt.

Aus 4$\alpha$ und 4$\gamma$ ergibt sich:

4$\delta$. \emph{Sind die Ideale $\mb_1,\ldots,\mb_r$ paarweise teilerfremd, also $(\mb_i,\mb_k)=\mo$ für $i\ne k$, so wird ihr kleinstes gemeinsames Vielfaches gleich ihrem Produkt.} Sei $(\ma,\mb)=\mo$, $\mv=[\ma,\mb]$; dann wird $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma,\mb)$; \NFolio{30}{42}wegen $\ma\mb\equiv0(\mv)$ kommt also $\mv=\ma\mb$, woraus durch endlich oftmalige Wiederholung unter Beachtung von 4$\gamma$ die Behauptung folgt.

4$\varepsilon$. \emph{Sind die Ideale $\mb_1,\ldots,\mb_r$ paarweise teilerfremd, wird $\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$ gesetzt, so wird $(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$ und also $(\ma_1,
\ldots,\ma_r)=\mo$.} Denn nach dem distributiven Gesetz wird $(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$; und also $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$, woraus durch endlich oftmalige Wiederholung bei passender Numerierung die Behauptung folgt.

Es wird $\ma_i$ als Komplement von $\mb_i$ in der Darstellung $\mm=[\mb_1,\ldots,\mb_r]$ bezeichnet.

5. In dem kommutativen Ring $\mR$ sei wieder die Existenz des Einheitselementes der Multiplikation vorausgesetzt. Der Ring $\mR$ heißt \emph{direkte Summe} der Ideale $\ma_1,\ldots,\ma_r$, -- in Zeichen: $\mR=\ma_1+\ma_2+\ldots+\ma_r$ -- wenn jedes Element $c$ aus $\mR$ sich auf eine und nur eine Art darstellen läßt in der Form: $c=a_1+a_2+\ldots+a_r$, wo jeweils $a_i$ Element aus $\ma_i$.

\emph{Ist das Nullideal kleinstes gemeinsames Vielfaches der paarweise teilerfremden Ideale $\mb_1,\ldots,\mb_r$, und ist $\ma_i$ das Komplement von $\mb_i$, so wird $\mR$ direkte Summe der Ideale $\ma_1,\ldots,\ma_r$.} Denn wegen $\mo=(\ma_1,\ldots,\ma_r)$ läßt jedes Element aus $\mR$ mindestens eine additive Darstellung durch die $\ma_i$ zu; wegen $[\ma_i,\mb_i]=(0)$ ist diese Darstellung eindeutig; denn aus $0=a_1+a_2+\ldots+a_r=a_i+b_i$ kommt $a_i=0$. Nach dem zweiten Isomorphiesatz werden die $\ma_i$ \emph{isomorph dem Restklassenring $\mR\mid\mb_i$}. Es gelten die \glqq{}Orthogonalitätsrelationen\grqq{} $\ma_i\ma_k=(0)$ für $i\ne k$ und $\ma_i^2=\ma_i$, letzteres wegen $\ma_i=\mo\ma_i$.

\emph{Existiert umgekehrt eine Darstellung von $\mR$ als direkte Summe -- $\mR=\ma_1+\ma_2+\ldots+\ma_r$ -- und setzt man $\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$, so werden die $\mb_i$ paarweise teilerfremd und ihr kleinstes gemeinsames Vielfaches gleich dem Nullideal.} Denn aus $\mo=(\ma_i,\mb_i)$ folgt $\mo=(\mb_k,\mb_i)$ für $k\ne i$, da $\mb_k$ Teiler von $\ma_i$. Sei weiter $c$ teilbar durch alle $\mb_i$, so kommt
$
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)}
$,
wo jeweils $a_i^{(\lambda)}\equiv0(\ma_i)$. Aus der Eindeutigkeit der Darstellung folgt also, da jeweils eine Komponente zu Null wird: $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$ für jedes $\lambda$ und damit $c=0$.\footnote{Die unter 5. gegebenen Sätze sind Spezialfälle eines allgemeinen Satzes über den Zusammenhang zwischen direkter Summe und direktem Durchschnitt. Vgl. H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. \textbf{20} (1924), S. 165--187, §6. Die dort gegebenen Überlegungen bleiben auch bei so allgemeiner Fassung des Gruppenbegriffs erhalten, daß Moduln und Ideale sich als Spezialfall unterordnen.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 5.\par}
\vspace{0.35em}
{\bfseries\large Primideale und Primärideale.\par}
\end{center}\nopagebreak[4]

Es sei wieder $\mR$ ein kommutativer Ring, für \NFolio{30}{43}den kein weiteres Axiom -- auch nicht Existenz des Einheitselementes -- vorausgesetzt werde. Es sollen die Grundtatsachen über Primideale und Primärideale zusammengestellt werden\footnote{In Idealtheorie, § 4, ist Axiom I des Teilerkettensatzes vorausgesetzt, und es tritt deshalb nicht scharf hervor, welche Eigenschaften der Prim- und Primärideale von diesem Axiom unabhängig sind.}.

1. Ein Ideal $\mpideal$ aus $\mR$ heißt \emph{schwaches Primideal}, wenn der Restklassenring $\mR\mid\mpideal$ ein Ring ohne Nullteiler ist; wenn also aus $a\not\equiv0(\mpideal)$ und $b\not\equiv0(\mpideal)$ stets folgt $ab\not\equiv0(\mpideal)$. Ein Ideal $\mpideal^*$ aus $\mR$ heißt \emph{starkes Primideal}, wenn der Restklassenring $\mR\mid\mpideal^*$ ein Ring ohne Nullteiler\emph{ideale} ist; wenn also aus $\ma\not\equiv0(\mpideal^*)$ und $\mb\not\equiv0(\mpideal^*)$ stets folgt $\ma\mb\not\equiv0(\mpideal^*)$.
\emph{Jedes starke Primideal ist zugleich schwaches Primideal}, wie die Spezialisierung von $\ma,\mb$ zu Hauptidealen zeigt. Umgekehrt ist auch \emph{jedes schwache Primideal zugleich starkes Primideal}; man kann also von \emph{Primidealen} schlechthin sprechen. Denn sei $\mpideal$ schwaches Primideal; sei $\ma\not\equiv0(\mpideal)$ und $\mb\not\equiv0(\mpideal)$; seien weiter $a$ und $b$ Elemente aus $\ma$ und $\mb$, so daß $a\not\equiv0(\mpideal)$ und $b\not\equiv0(\mpideal)$. Dann kommt $ab\not\equiv0(\mpideal)$ und damit $\ma\mb\not\equiv0(\mpideal)$; also ist $\mpideal$ auch starkes Primideal.

2. Ein Ideal $\mq$ aus $\mR$ heißt \emph{schwaches Primärideal}, wenn im Restklassenring $\mR\mid\mq$ eine Potenz jedes Nullteilers verschwindet; wenn also aus $a\not\equiv0(\mq)$ und $b^\varkappa\not\equiv0(\mq)$ für jedes $\varkappa$ stets folgt $ab\not\equiv0(\mq)$. Das System $\mpideal$ aller Elemente aus $\mR$, die Nullteiler aus $\mR\mid\mq$ werden, bildet ein Ideal, und zwar ein Primideal, das Teiler von $\mq$ wird, das \emph{zugehörige Primideal}. Denn neben $a$ wird auch $ra$ Nullteiler, neben $a$ und $b$ auch $a-b$; letzteres da mit $a^\varkappa$ und $b^\lambda$ stets $(a-b)^{\varkappa+\lambda}$ durch $\mq$ teilbar wird. Ist ferner $a$ kein Nullteiler, so wird nach Definition auch keine Potenz von $a$ Nullteiler; aus $a\not\equiv0(\mpideal)$ und $b\not\equiv0(\mpideal)$ folgt also $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$ und damit $ab\not\equiv0(\mpideal)$.

Ein Ideal $\mq^*$ aus $\mR$ heißt \emph{starkes Primärideal}, wenn im Restklassenring $\mR\mid\mq^*$ eine Potenz jedes Nullteiler\emph{ideals} verschwindet; wenn also aus $\ma\not\equiv0(\mq^*)$ und $\mb^\varkappa\not\equiv0(\mq^*)$ für jedes $\varkappa$ stets folgt $\ma\mb\not\equiv0(\mq^*)$. Wie bei schwachen Primäridealen zeigt man: Der größte gemeinsame Teiler aller Ideale aus $\mR$, die Nullteilerideale aus $\mR\mid\mq^*$ werden, bildet ein Primideal, das Teiler von $\mq^*$ wird, das \emph{zugehörige Primideal}. Umgekehrt sagt man von allen Primäridealen, die dasselbe zugehörige Primideal $\mpideal$ besitzen, sie \glqq{}gehören zu $\mpideal$\grqq{}.

\emph{Jedes starke Primärideal ist zugleich schwaches Primärideal}, \NFolio{30}{44}wie die Spezialisierung von $\ma,\mb$ zu Hauptidealen zeigt. Im allgemeinen \emph{gilt aber nicht die Umkehrung}\footnote{Das zeigt das folgende, mir von R. Hölzer mitgeteilte Beispiel. Sei $\mR$ der Polynombereich von abzählbar vielen Unbestimmten $x_i$ mit Koeffizienten aus einem Körper; sei $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$. Nullteiler im Restklassenring sind alle und nur die durch $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$ teilbaren Polynome, und es wird jeweils eine Potenz dieser Nullteiler durch $\mq$ teilbar; $\mq$ ist also \emph{schwaches Primärideal} mit $\mpideal$ als zugehörigem Primideal. Dagegen ist $\mq$ \emph{kein starkes Primärideal}; denn setzt man $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ und $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$, so wird $\ma\mb\equiv0(\mq)$, aber keine Potenz von $\ma$ oder $\mb$ durch $\mq$ teilbar.}. \emph{Wird jedoch in $\mR$ das Axiom \textup{I} des Teilerkettensatzes vorausgesetzt, so wird jedes schwache Primärideal zugleich starkes Primärideal;} man kann also von \emph{Primäridealen} schlechthin sprechen. Dann sei $\mq$ schwaches Primärideal; sei $\ma\not\equiv0(\mq)$ und $\mb^\varkappa\not\equiv0(\mq)$ für jedes $\varkappa$. Dann \emph{gibt es Elemente} $a$ aus $\ma$ und $b$ aus $\mb$, so daß $a\not\equiv0(\mq)$ und $b^\varkappa\not\equiv0(\mq)$ für jedes $\varkappa$; mithin kommt $ab\not\equiv0(\mq)$ und damit $\ma\mb\not\equiv0(\mq)$. Denn wenn zu jedem $b$ aus $\mb$ ein Exponent $\lambda$ existiert, so daß $b^\lambda\equiv0(\mq)$ wird, so wird $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$ unter $\lambda_1,\ldots,\lambda_r$ die Exponenten der endlich vielen Basiselemente verstanden\footnote{Um von Axiom I auf die endliche Idealbasis schließen zu können, muß eine feste Wohlordnung in $\mR$ zugrunde gelegt werden (vgl. §6).}. Diese letztere Überlegung zeigt noch: Es gibt einen (kleinsten) Exponenten $\varrho$ derart, daß $\mpideal^\varrho\equiv0(\mq)$ wird, wo $\mpideal$ das zugehörige Primideal bedeutet; $\varrho$ heißt der \emph{Exponent von $\mq$}.

3. Im folgenden sei der Teilerkettensatz wieder \emph{nicht vorausgesetzt}. Das kleinste gemeinsame Vielfache $[\ma_1,\ldots,\ma_r]$ von endlich vielen Idealen heißt eine \emph{kürzeste Darstellung}, wenn kein $\ma_i$ im kleinsten gemeinsamen Vielfachen der übrigen aufgeht, wenn also kein $\ma_i$ weggelassen werden kann.

\emph{Das kleinste gemeinsame Vielfache von endlich vielen, zu demselben Primideal $\mpideal$ gehörigen schwachen bzw. starken Primäridealen ist wieder schwaches Primärideal mit $\mpideal$ als zugehörigem Primideal. Eine kürzeste Darstellung durch endlich viele, zu verschiedenen Primidealen gehörigen schwache bzw. starke Primärideale ist kein schwaches bzw. starkes Primärideal.} Sei $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$ und $\mpideal$ zugehöriges Primideal der schwachen Primärideale $\mq_i$; dann besteht $\mpideal$ auch aus der Gesamtheit der Elemente, von denen eine Potenz durch $\mathfrak{k}$ teilbar wird. Aus $a\not\equiv0(\mathfrak{k})$ und $b^\varkappa\not\equiv0(\mathfrak{k})$ für jedes $\varkappa$ folgt also $b\not\equiv0(\mpideal)$ und $a\not\equiv0(\mq_i)$ für mindestens einen Index $i$; also $ab\not\equiv0(\mq_i)$ und damit $ab\not\equiv0(\mathfrak{k})$. Ersetzt man durchweg die Elemente durch Ideale, so läßt sich nicht mehr $\mb\not\equiv0(\mpideal)$ schließen.

Sei jetzt $\mm=[\mq_1,
\ldots,\mq_r]$ mit $\mpideal_i\ne\mpideal_k$ für $i\ne k$ eine kürzeste Darstellung durch schwache Primärideale und sei $r\geqq2$. Dann gibt es mindestens ein zugehöriges Primideal, etwa $\mpideal_1$, das in keinem der übrigen aufgeht; denn jede echte Vielfachenkette der $\mpideal$ muß nach höchstens $r$ Schritten abbrechen. Somit gibt es Elemente $a_i$ aus $\mpideal_i$, derart, daß $a_i^{\varrho_i}\equiv0(\mq_i)$ \NFolio{30}{45}und $a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$ wird. Ist weiter $q_1\not\equiv0(\mm)$ ein Element aus $\mq_1$, so wird $q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$, aber keine Potenz von $(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$ durch $\mm$ teilbar, da sonst Teilbarkeit durch $\mpideal_1$ folgen würde; $\mm$ ist also kein schwaches Primärideal. Ersetzt man durchweg die Elemente durch Ideale, also $q_1$ durch $\mq_1$ und $a_i$ durch $\ma_i[\not\equiv0(\mpideal_1)$, aber $\ma_i^{\varrho_i}\equiv0(\mq_i)]$, so ergibt sich der Beweis für starke Primärideale\footnote{Diese Modifikation meines ursprünglichen Beweises, durch die der Teilerkettensatz entbehrlich wird, verdanke ich B. L. van der Waerden.}.

4. \emph{Modul- und Idealquotient.} Sei $\mT$ ein Erweiterungsring von $\mR$, seien $\mA,\mB,\mC,\ldots,$ $\mR$-Moduln in $\mT$. Der \emph{Quotient} $\mC=\mA:\mB$ ist definiert als ein Modul, der den Bedingungen genügt: $\mC\mB\equiv0(\mA)$ und aus $\mD\mB\equiv0(\mA)$ folgt $\mD\equiv0(\mC)$ -- es ist also $\mC$ der \glqq{}kleinste\grqq{} Modul, für den $\mC\mB\equiv0(\mA)$ wird. Dadurch ist der Quotient eindeutig bestimmt als größter gemeinsamer Teiler aller Moduln $\mD$, für die $\mD\mB\equiv0(\mA)$ gilt; solche $\mD$ existieren, da der Nullmodul sicher ein solcher Modul ist.

Aus der Definition folgt: Ist $\mB$ ein Vielfaches von $\overline{\mB}$, so wird $\mA:\overline{\mB}$ ein Vielfaches von $\mA:\mB$. Ist $\mA$ ein Vielfaches von $\overline{\mA}$, so wird $\mA:\mB$ ein Vielfaches von $\overline{\mA}:\mB$. Es wird
$
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB
$.
Fällt der Erweiterungsring $\mT$ mit $\mR$ zusammen, so geht der Modulquotient in den \emph{Idealquotient} $\ma:\mb$ über, für den somit auch die obigen Rechenregeln gelten. Wegen $\ma\mb\equiv0(\ma)$ folgt hier noch $\ma\equiv0(\ma:\mb)$.

5. \emph{Ist $\ma:\mb=\ma$, so heißt $\mb$ prim zu $\ma$.} Ein Ideal $\mb$ ist also dann und nur dann prim zu $\ma$, wenn aus $\md\mb\equiv0(\ma)$ stets folgt $\md\equiv0(\ma)$. Aus den Rechenregeln unter 4. folgt: \emph{Sind $\mb$ und $\mc$ prim zu $\ma$, so ist auch ihr Produkt und ihr kleinstes gemeinsames Vielfaches prim zu $\ma$.} Ist sowohl $\mb$ prim zu $\ma$, wie $\ma$ prim zu $\mb$, so heißen $\ma$ und $\mb$ gegenseitig prim. Aus §4, 4$\beta$ folgt: Sind $\ma$ und $\mb$ teilerfremd, so sind sie auch gegenseitig prim.

\setcounter{footnote}{25}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 6.\par}
\vspace{0.35em}
{\bfseries\large Idealtheorie bei Voraussetzung des Teilerkettensatzes.\par}
\end{center}\nopagebreak[4]

Zugrunde gelegt sei ein (kommutativer) Ring $\mR$, für den \emph{Axiom I des Teilerkettensatzes erfüllt} ist; weiter sei im folgenden stets eine feste \emph{Wohlordnung aller Elemente} aus $\mR$ zugrunde gelegt. Damit ist aber zugleich auch eine \emph{Wohlordnung aller Ideale} aus $\mR$ gegeben. Denn die beiden Voraussetzungen ergeben sofort, daß jedes Ideal aus $\mR$ eine aus endlich vielen Elementen bestehende Idealbasis besitzt. Geht man also von der Wohlordnung der Elemente aus $\mR$ über zu einer quasi-lexikographischen Anordnung \NFolio{30}{46}aller endlichen Untermengen von $\mR$%
\footnote{Darunter ist folgendes zu verstehen: die Elemente $a_1,\ldots,a_n$ einer endlichen Untermenge $\mathfrak A_n$ seien so bezeichnet, daß die Anordnung der Indizes mit der in $\mR$ gegebenen Wohlordnung übereinstimmt. Jede Untermenge $\mathfrak A_n$ gehe einer solchen mit $m>n$ Elementen voran. Sind $\mathfrak A_n$ und $\mathfrak B_n$ Untermengen von gleich vielen Elementen, so heiße $\mathfrak A_n$ früher als $\mathfrak B_n$, wenn das erste Element $a_i$, das von dem entsprechenden $b_i$ verschieden ist, in der Wohlordnung von $\mR$ dem $b_i$ vorangeht. Damit ist jedem System endlicher Untermengen ein erstes Element $\mathfrak A_n$ zugeordnet.\par Bei gegebener Wohlordnung von $\mR$ bedarf es also keines weiteren Auswahlpostulats; ist insbesondere $\mR$ abzählbar --- wie etwa im Fall des algebraischen Zahlkörpers ---, so liegt überhaupt kein Auswahlpostulat zugrunde.\par Auf die Rolle des Auswahlpostulats in der Idealtheorie ist ohne nähere Ausführungen in Idealtheorie, Anmerkung~$^{9)}$, hingewiesen.},
und ordnet jedem Ideal als ausgezeichnete Basis die unter den verschiedenen möglichen Basen erste in der Wohlordnung der endlichen Untermengen zu, so sind mit den endlichen Untermengen auch die Ideale wohlgeordnet.

\srcspaced{Satz I.} \emph{Jedes Ideal aus $\mR$ läßt -- bei Voraussetzung des Teilerkettensatzes -- eine Darstellung als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen zu, d. h. von Idealen die sich nicht als kleinstes gemeinsames Vielfaches von zwei echten Teilern darstellen lassen.}

Zum Beweis ist zu zeigen: Ist Satz I für ein Ideal $\mm$ nicht erfüllt, so besitzt $\mm$ einen echten Teiler, für den Satz I ebenfalls nicht erfüllt ist; daraus läßt sich entgegen dem vorausgesetzten Teilerkettensatz eine nicht im Endlichen abbrechende Teilerkette konstruieren. In der Tat muß $\mm$ reduzibel sein, da sonst $\mm=[\mm]$ die gewünschte Darstellung liefern würde. Wird $\mm=[\ma,\mb]$, so kann Satz I nicht für $\ma$ und $\mb$ gleichzeitig erfüllt sein, da sonst eine entsprechende Darstellung für $\mm$ folgen würde. Es gibt also echte Teiler von $\mm$, für die Satz I nicht erfüllt ist; sei $\ma_1$ der in der Wohlordnung der Ideale erste. Indem man entsprechend zu $\ma_1$ einen echten Teiler $\ma_2$ konstruiert, und allgemein zu $\ma_i$ einen echten Teiler $\ma_{i+1}$, kommt man zu einer wohlbestimmten, nicht im Endlichen abbrechenden Teilerkette, gegen die Voraussetzung%
\footnote{Satz I gilt offenbar genau so für Modulbereiche, wenn der Teilerkettensatz für das System aller Moduln vorausgesetzt wird. Satz I trägt nämlich rein mengentheoretischen Charakter --- er ist zugleich der einzige, bei dessen Beweis die Wohlordnung der Ideale benutzt wird. Es handelt sich, unabhängig von allen Verknüpfungen, um die folgenden mengentheoretischen Begriffe:\par In einer Menge \(\mathfrak M\) sei eine Untermenge \(\Sigma\) der Potenzmenge --- also ein System von Untermengen --- ausgezeichnet. \(\Sigma\) sei als wohlgeordnet angenommen; die Elemente von \(\Sigma\) seien etwa als \(\Sigma\)-Mengen bezeichnet. In \(\Sigma\) sei der \emph{Kettensatz} vorausgesetzt: Jede Kette von \(\Sigma\)-Mengen, \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\), derart, daß \(\mathfrak A_\nu\) eine echte Obermenge von \(\mathfrak A_{\nu-1}\) ist, bricht im Endlichen ab. Eine \(\Sigma\)-Menge \(\mathfrak A\) heiße \emph{reduzibel}, wenn sie Durchschnitt von zwei \(\Sigma\)-Mengen ist, die beide echte Obermengen von \(\mathfrak A\) werden, im entgegengesetzten Fall irreduzibel. Dann ergeben die obigen Überlegungen: \emph{Jede \(\Sigma\)-Menge läßt sich als Durchschnitt von endlich vielen irreduziblen \(\Sigma\)-Mengen darstellen.}}.

Wegen \NFolio{30}{47}des vorausgesetzten Teilerkettensatzes kann nach § 5, 2. von Primäridealen schlechthin gesprochen werden. Den Zusammenhang zwischen primär und irreduzibel ergibt

\srcspaced{Satz II.} \emph{Bei Voraussetzung des Teilerkettensatzes ist jedes irreduzible Ideal primär, m. a. W. jedes nichtprimäre Ideal ist reduzibel.}

Da beim Übergang zum Restklassenring $\mR\mid\mm$ wegen der Homomorphie der Teilerkettensatz erhalten bleibt, da der Darstellung von $\mm$ als kleinstem gemeinsamen Vielfachen die Darstellung des Nullideals entspricht und da wegen des ersten Isomorphiesatzes (§4, 3.) den primären Teilern von $\mm$ wieder solche in $\mR\mid\mm$ entsprechen und umgekehrt, kann man sich auf die Zerlegung des Nullideals im Restklassenring beschränken. Da dieser ein Ring gleicher Allgemeinheit ist, kann man von vornherein das zu zerlegende Ideal als Nullideal von $\mR$ voraussetzen.

Sei also das Nullideal von $\mR$ nichtprimär, so daß es mindestens ein Paar von Idealen $\ma,\mb$ gibt --- wobei noch $\mb$ als Hauptideal vorausgesetzt werden darf --- derart, daß $\ma\ne(0)$, $\mb^\varkappa\ne(0)$ für jedes $\varkappa$, aber $\ma\mb=(0)$. Es sei die --- nach Voraussetzung im Endlichen abbrechende --- Teilerkette der Idealquotienten gebildet: $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$
sei etwa $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$ gleich allen folgenden Idealen der Kette; also $\mt=\mt:\mb$ oder $\mb$ prim zu $\mt$. Weiter ist $\mt$ als Teiler von $\ma$ vom Nullideal verschieden, ebenso $\mb^\varkappa$ für jeden Exponenten $\varkappa$. Zum Beweise von Satz II genügt es also, eine Darstellung
$
(0)=[\mt,\mb^{m+1}]
$
nachzuweisen.\par Nach Definition ist:
\[
\mb^{m-1}\mt\equiv0(\ma),\qquad\text{also}\qquad \mb^m\mt=(0),
\]
es ist also nur zu zeigen:
\[
\mc=[\mt,\mb^{m+1}]\equiv0(\mb^m\mt).
\]
Dies folgt aus den Voraussetzungen, daß $\mb$ Hauptideal und zu $\mt$ prim ist. Jedes Element $c$ aus $\mc$ läßt wegen der Teilbarkeit durch $\mb^{m+1}$ eine Darstellung zu --- unter $n$ Symbol einer ganzen Zahl verstanden ---:
\[
 c=k b^{m+1}+n b^{m+1}=r b^m,
\]
wo $r$ jetzt wieder ein Element aus $\mR$ bedeutet. Aus $c\equiv0(\mt)$ folgt also $r b^m\equiv0(\mt)$ und damit $r\equiv0(\mt)$ wegen $\mt:\mb=\mt$. Damit ist aber $c\equiv0(\mt\mb^m)$ und Satz II bewiesen.

\srcspaced{Satz III.} \emph{Bei Voraussetzung des Teilerkettensatzes läßt jedes Ideal eine kürzeste Darstellung als kleinstes gemeinsames Vielfaches von endlich vielen, zu verschiedenen Primidealen gehörigen, also größten Primärkomponenten zu\footnote{Dabei sind die zugehörigen Primideale und die isolierten Komponenten eindeutig bestimmt. Vgl. Idealtheorie oder auch W. Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. \textbf{90} (1923), S. 55--64. In §7 wird ein direkter Beweis der Eindeutigkeit für den dort auftretenden einfachen Spezialfall gegeben werden. Die dort als eindeutig erkannten Primärideale sind isolierte Komponenten.}.}

Um zu \NFolio{30}{48}einer solchen Darstellung zu gelangen, hat man nur, was immer möglich, die nach Satz I existierende Darstellung durch irreduzible, also nach Satz II primäre Ideale durch eine kürzeste zu ersetzen. Faßt man die zu gleichen Primidealen gehörigen Primärideale zusammen, so ergibt sich die gesuchte Darstellung nach §5, 3. Die Primärkomponenten können als größte bezeichnet werden, da das kleinste gemeinsame Vielfache von irgendwelchen unter ihnen nicht mehr primär ist.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 7.\par}
\vspace{0.35em}
{\bfseries\large Idealtheorie bei Voraussetzung des Doppelkettensatzes.\par}
\end{center}\nopagebreak[4]

Die Vereinfachungen gegenüber der bis jetzt entwickelten Theorie beruhen auf den unter 1. und 2. zu gebenden Hilfssätzen.

1. \emph{Ist in einem kommutativen Ring ohne Nullteiler der Vielfachenkettensatz erfüllt, so ist der Ring zugleich Körper.} Es ist zu zeigen, daß für $a\ne0$ die Gleichung $ax=b$ stets eine Lösung im Ring besitzt; daß sie nicht mehr als eine Lösung besitzen kann, folgt daraus, daß der Ring ohne Nullteiler vorausgesetzt ist.

Sei $\ma$ das aus $a$ abgeleitete Hauptideal; nach Voraussetzung bricht die Reihe der Potenzen im Endlichen ab; sei etwa $\ma^m$ gleich allen folgenden. Bezeichnet $\mb$ das aus $b$ abgeleitete Hauptideal, so kommt also:
\[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{mit}\quad \ma^{m+1}\mb=(a^{m+1}b).
\]
Das ergibt insbesondere für das Element $a^m b$ eine Darstellung --- unter $n$ Symbol für eine ganze Zahl verstanden ---
\[
 a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\]
wo $c$ wieder Element aus $\mR$. Da nach Voraussetzung keine Nullteiler existieren, kommt daraus $b=ac$, womit die Körpereigenschaft bewiesen ist.

2. Aus 1. folgt unmittelbar der\par \srcspaced{Hilfssatz:} \emph{Ist in einem kommutativen Ring der Vielfachenkettensatz erfüllt, so besitzt ein Primideal keinen von $\mo$ verschiedenen echten Teiler.}

Ebenso folgt der \srcspaced{Zusatz}. \emph{Ist nur Axiom \textup{II} erfüllt --- Vielfachenkettensatz modulo jedem vom Nullideal verschiedenen Ideal ---, so besitzt jedes vom Nullideal verschiedene Primideal keinen von $\mo$ verschiedenen echten Teiler.}

Denn \NFolio{30}{49}der Restklassenring nach einem Primideal $\mpideal$ wird nach Definition ein Ring ohne Nullteiler; und da wegen der Homomorphie auch hier der Vielfachenkettensatz erfüllt ist, nach 1. ein Körper. Wegen des eineindeutigen Entsprechens der Teiler von $\mpideal$ und der Ideale im Restklassenring besitzt also $\mpideal$ keinen von $\mo$ verschiedenen echten Teiler\footnote{Dabei braucht in $\mR$ und damit in $\mo$ -- dem aus allen Elementen von $\mR$ bestehenden Einheitsideal -- kein Einheitselement zu existieren, obwohl es nach 1. im Restklassenring eine Einheitsklasse gibt. Das einfachste Beispiel dieser Art -- wo es sich um den schwächeren Fall des Zusatzes handelt -- bildet das System aller geraden Zahlen.}.

\srcspaced{Satz IV.} \emph{Ist in einem kommutativen Ring der Doppelkettensatz erfüllt, so sind in jeder kürzesten Darstellung eines Ideals diejenigen primären Komponenten, die nicht zum Einheitsideal $\mo$ gehören, eindeutig bestimmt.}

\srcspaced{Zusatz.} \emph{Bei Voraussetzung von Axiom \textup{I} und \textup{II} gilt Satz \textup{IV} für jedes vom Nullideal verschiedene Ideal.}

Seien
$
\mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
$
kürzeste Darstellungen von $\mm$ durch größte Primärkomponenten, seien $\mo,\mpideal_1,\ldots,\mpideal_r$ bzw. $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}$ die zugehörigen Primideale. Dabei soll $\mq$ bzw. $\mbar\mq$ fortgelassen werden, wenn kein zu $\mo$ gehöriges Primärideal auftritt. Wegen
$
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm)
$
muß jedes $\mbar\mpideal_i$ in einem $\mpideal_i$ aufgehen, also nach dem Hilfssatz mit diesem identisch sein. Da ebenso jedes $\mpideal_k$ mit einem $\mbar\mpideal_k$ übereinstimmen muß, stimmen also die von $\mo$ verschiedenen Primideale überein, $\mpideal_\lambda=\mbar\mpideal_\lambda$. Es wird weiter $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$ und daraus $\mq_\lambda\equiv0(\mbar\mq_\lambda)$, da die übrigen Komponenten nicht durch $\mpideal_\lambda$ teilbar, also prim zu $\mbar\mq_\lambda$ sind. Da ebenso $\mbar\mq_\lambda\equiv0(\mq_\lambda)$ folgt, ist also die Eindeutigkeit der nicht zu $\mo$ gehörigen Primärkomponenten gezeigt. Tritt schließlich $\mq$ wirklich auf, so muß wegen der kürzesten Darstellung auch $\mbar\mq$ wirklich auftreten, womit noch die Eindeutigkeit der zugehörigen Primideale gezeigt ist. Weiter zeigt der Eindeutigkeitsbeweis noch, daß jede Darstellung, die keine zu $\mo$ gehörige Primärkomponente enthält, zugleich kürzeste ist.

3. Fügt man zu der Voraussetzung des Doppelkettensatzes noch die Existenz des Einheitselementes hinzu, so verschärft sich Satz IV zu

\srcspaced{Satz V.} \emph{Ist in einem kommutativen Ring mit Einheitselement der Doppelkettensatz erfüllt, so läßt sich jedes Ideal eindeutig als Produkt von endlich vielen, paarweise teilerfremden Primäridealen darstellen.}

\srcspaced{Zusatz.} \emph{Bei Voraussetzung von Axiom \textup{I}, \textup{II}, \textup{III} gilt Satz \textup{V} für jedes vom Nullideal verschiedene Ideal.}

Wegen der Existenz des Einheitselementes wird $\mo^2=\mo$, und damit wird jedes zu $\mo$ gehörige Primärideal gleich $\mo$, kann also in einer kürzesten Darstellung \NFolio{30}{50}eines von $\mo$ verschiedenen Ideals nicht auftreten; somit sind nach Satz IV die Primärkomponenten eindeutig bestimmt. Zugleich wird jede Darstellung durch Fortlassen von $\mo$ zu einer kürzesten. Zwei verschiedene Primideale werden ferner nach dem Hilfssatz unter 2. stets teilerfremd; also gilt nach den Rechenregeln aus §4, 4. dasselbe für die Primärkomponenten; das kleinste gemeinsame Vielfache wird somit zum Produkt.

Aus den Voraussetzungen folgt weiter der

\srcspaced{Hilfssatz.} \emph{In einem kommutativen Ring mit Einheitselement und Doppelkettensatz sind außer dem Einheitsideal alle und nur die Primideale prim zu einem Ideal $\mm$, die nicht in $\mm$ aufgehen. Die Begriffe prim und teilerfremd fallen zusammen.}

\srcspaced{Zusatz.} \emph{Bei Voraussetzung der Axiome \textup{I}, \textup{II}, \textup{III} muß $\mm$ vom Nullideal verschieden angenommen werden.}

Geht $\mpideal$ nicht in $\mm$ auf, so ist es von allen zu $\mm$ gehörigen Primidealen verschieden, also nach dem Hilfssatz unter 2. durch keines dieser -- von $\mo$ verschiedenen -- Primideale teilbar; somit wird $\mpideal$ prim zu jeder Primärkomponente und damit zu $\mm$. Zugleich wird $\mpideal$ teilerfremd zu jeder Primärkomponente und damit zu $\mm$.

Geht $\mpideal\ne\mo$ in $\mm$ auf, so muß es mit einem der zugehörigen Primideale übereinstimmen. Gehört es etwa zur Komponente $\mq=\mq_1$, so wird demnach $\mq:\mpideal$ ein echter Teiler von $\mq$ -- wegen $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$; $\not\equiv0(\mq)$. Zugleich wird $\mq:\mpideal$ als Teiler von $\mpideal^{\varrho-1}$ nur durch ein Primideal $\ne\mo$ teilbar und also primär. Wegen der eindeutigen Zerlegbarkeit wird daher auch das durch $\mm:\mpideal$ teilbare Produkt $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$ ein echter Teiler von $\mm$; es wird also $\mpideal$ nicht prim zu $\mm$.

Somit wird ein Ideal $\mt\ne\mo$ dann und nur dann prim zu $\mm$, wenn keines der zu $\mt$ gehörigen Primideale in $\mm$ aufgeht; in diesem Fall wird aber $\mt$ auch teilerfremd zu $\mm$. Da umgekehrt zwei teilerfremde Ideale stets gegenseitig prim sind (§5, 5.), so fallen also unter den obigen Voraussetzungen die beiden Begriffe zusammen.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 8.\par}
\vspace{0.35em}
{\bfseries\large Idealtheorie bei ganzer Abgeschlossenheit im Quotientenkörper.\par}
\end{center}\nopagebreak[4]

Die bis hierher entwickelte Idealtheorie soll jetzt durch Hinzunahme der beiden letzten Axiome zu der üblichen verschärft werden.

1. \srcspaced{Hilfssatz.} \emph{Ist $\mR$ ein kommutativer Ring ohne Nullteiler mit Einheitselement, und wird in $\mR$ der Teilerkettensatz vorausgesetzt (Axiom \textup{\NFolio{30}{51}I, III, IV}), so folgt aus $\ma=\ma\mb$ und $\ma\ne(0)$ stets $\mb=\mo$. Es wird also
$
        \mc^\varrho\ne\mc^{\varrho+1}
$
für alle von Null- und Einheitsideal verschiedenen Ideale}%
\footnote{Dagegen kann bei den gleichen Voraussetzungen \emph{nicht} von $\ma\mb=\ma\mc$ auf $\mb=\mc$ geschlossen werden, wie das folgende Beispiel zeigt, wo $\mR$ als Polynombereich in $x,y$ mit Koeffizienten aus einem Körper angenommen ist: $\ma=(x,y)$; $\mb=(x^2,xy,y^2)$; $\mc=(x^2,y^2)$. Tatsächlich wird $\ma\mb=\ma\mc=\ma^3$; aber $\mb\ne\mc$.}.
\par Der Beweis ergibt sich wie bei dem Hilfssatz § 1, 3., da man $\ma\mb$ als endlichen Modul in bezug auf $\mb$ auffassen kann. Bedeutet $\alpha_1,\ldots,\alpha_n$ eine wegen I existierende Idealbasis von $\ma$, so folgt aus $\ma=\ma\mb$ das Gleichungssystem
$
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$
        mit $b_{ik}\equiv0(\mb)$ für $i=1,\ldots,n$.

Da $\mR$ ohne Nullteiler vorausgesetzt, folgt daraus $|b_{ik}-e_{ik}|=0$; mit $e_{ik}=0$ für $i\ne k$; $e_{ii}=e$. Aus der Gleichung
$
        e^n+b_1e^{n-1}+\ldots+b_n=0
$
mit $b_i\equiv0(\mb)$ folgt aber $e\equiv0(\mb)$ und damit $\mb=\mo$.

2. Es ist jetzt nur noch zu zeigen, daß durch Hinzunahme der Voraussetzung der \emph{ganzen Abgeschlossenheit im Quotientenkörper} (Axiom V) zu den Axiomen I bis IV folgt, daß jedes vom Nullideal verschiedene \emph{Primärideal eine Potenz seines zugehörigen Primideals} wird. Die \emph{Eindeutigkeit} der daraus folgenden Darstellung
$
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
$
für alle vom Nullideal verschiedenen Ideale ist schon durch Satz V und den Hilfssatz unter 1. bewiesen; zugleich ist gezeigt, daß diese Primideale keinen vom Einheitsideal verschiedenen echten Teiler besitzen. Der Beweis soll für den Exponenten zwei unter Heranziehung der Dedekindschen Folgerung II (§ 1, 4.) geführt werden, allgemein durch volle Induktion.

\srcspaced{Hilfssatz.} \emph{Bei Voraussetzung der Axiome \textup{I} bis \textup{V} gibt es keine weiteren Primärideale vom Exponenten zwei als $\mq=\mpideal^2$.}

Zum Beweis ist zu zeigen, daß aus
$
        \mpideal^2\equiv0(\mq);
        \ \mq\equiv0(\mpideal);
        \ \text{aber }\mq\not\equiv0(\mpideal^2)
$
notwendig $\mq$ gleich $\mpideal$ folgt. Sei also
\[
        c\equiv0(\mq);
        \qquad\text{mithin } c\equiv0(\mpideal);
        \qquad\text{aber } c\not\equiv0(\mpideal^2).
\]
Dann folgt aus dem Hilfssatz § 7, 3., daß $\mo c:\mpideal$ echter Teiler von $\mo c$ wird; also gibt es ein Element $b$, derart, daß
\[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{aber }b\not\equiv0(\mo c);
\]
mithin $\gamma=b/c$ nicht ganz wird, d. h. zum Quotientenkörper, aber nicht zu $\mR$ gehört.

Es ist $b\not\equiv0(\mpideal)$ nachzuweisen, woraus -- da $\mq$ primär und zu $\mpideal$ gehörig -- $\mpideal\equiv0(\mq)$ folgt.

Nach der Dedekindschen Folgerung II gibt es Elemente $m,n$ aus $\mR$ derart, daß
$
        \gamma=b/c=m/n
$
wird und auch $m^2/n$ nicht ganz; daß also
\[
        bn=mc;
        \qquad m\not\equiv0(\mo n);
        \qquad m^2\not\equiv0(\mo n)
\]
wird. Durch Multiplikation von $b\mpideal$ mit $m$ folgt:
\[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{also}\qquad \equiv0(\mo nb)
        \qquad\text{und daraus}\qquad m\mpideal\equiv0(\mo n),
\]
\NFolio{30}{52}letzteres, da es sich um einen Ring ohne Nullteiler handelt. Hieraus folgt
\[
        m\not\equiv0(\mpideal)\quad\text{wegen}\quad m^2\not\equiv0(\mo n)\quad\text{und}\quad n\equiv0(\mpideal);
\]
letzteres nach dem Hilfssatz § 7, 3; da $\mo n:\mpideal$ echter Teiler von $\mo n$ wegen $m\not\equiv0(\mo n)$. Die vier Relationen
\[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\]
ergeben aber $b\not\equiv0(\mpideal)$. Denn da $\mpideal^2$ primär, kommt vorerst $mc\not\equiv0(\mpideal^2)$, und damit folgt $b\not\equiv0(\mpideal)$ wegen $bn=mc$. Damit ist der Hilfssatz bewiesen.

3. \srcspaced{Hilfssatz.} \emph{Bei Voraussetzung der Axiome \textup{I} bis \textup{V} gibt es keine weiteren Primärideale vom Exponenten $\varrho$ als $\mq=\mpideal^\varrho$.}

Der Hilfssatz ergibt sich aus dem Hilfssatz unter 2. ohne Anwendung der Axiome\footnote{Der Beweis von Hilfssatz 3. unter Voraussetzung der Gültigkeit von Hilfssatz 2. findet sich bei Masazo Sono, On Congruences II, §§ 9 und 10. Vgl. Anm.~$^{19)}$.}. Zum Beweise ist vorerst zu zeigen:

        \emph{Ist} $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$, \emph{so wird}
        $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$ \emph{für jedes} $\sigma$.

Es wird $\mpideal=(\mo c,\mpideal^2)$ nach dem Hilfssatz unter 2. Setzt man also voraus
$
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma)
$,
so folgt durch Multiplikation mit $\mpideal$ nach dem distributiven Gesetz:
\[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\]
Der zu beweisende Hilfssatz kann auf die folgende zweite Fassung gebracht werden:

        \emph{Ist} $\mq\equiv0(\mpideal^\sigma);
        \ \not\equiv0(\mpideal^{\sigma+1})$
        \emph{und ist}
        $\mpideal^{\sigma+\lambda}\equiv0(\mq)$
        \emph{mit} $\lambda\geqq1$, \emph{so wird}
\emph{auch}
        $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$.

Denn wegen $\mq\equiv0(\mpideal)$; $\not\equiv0(\mpideal^{\varrho+1})$ existiert für jedes Primärideal ein solcher Exponent $\sigma\geqq1$; dabei folgt $\mq\not\equiv0(\mpideal^{\varrho+1})$ aus $\mpideal^\varrho\equiv0(\mq)$ und $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ nach dem Hilfssatz unter 1. Die endlich oftmalige Anwendung der zweiten Fassung ergibt aber $\mpideal^\sigma\equiv0(\mq)$ und damit $\mq=\mpideal^\sigma$.

Aus der Voraussetzung der zweiten Fassung folgt unter Berücksichtigung der Darstellung von $\mpideal^\sigma$ für jedes Element $q$ aus $\mq$:
\[
        q\equiv bc^\sigma(\mpideal^{\sigma+1})
        \qquad\text{mit } b\not\equiv0(\mpideal)
        \quad\text{oder}\quad
        bc^\sigma\equiv0(\mq,\mpideal^{\sigma+1}).
\]
Da $(\mq,\mpideal^{\sigma+1})$ primär, folgt daraus
$
        c^\sigma\equiv0(\mq,\mpideal^{\sigma+1})$ oder
        \[
        c^{\sigma+\lambda-1}\equiv0(\mq,\mpideal^{\sigma+\lambda})\quad\text{und damit}\quad\mpideal^{\sigma+\lambda-1}\equiv0(\mq).
\]

4. Zusammenfassend kommt

\srcspaced{Satz VI.} \emph{Sind in einem kommutativen Ring die Axiome \textup{I} bis \textup{V} erfüllt, so läßt sich jedes von Null- und Einheitsideal verschiedene Ideal eindeutig darstellen als Potenzprodukt von endlich vielen, von Null- und Einheitsideal verschiedenen Primidealen; diese Primideale besitzen keinen vom Einheitsideal verschiedenen echten Teiler.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 9.\par}
\vspace{0.35em}
{\bfseries\large Die Axiome als Folge der vorausgesetzten Zerlegung.\par}
\end{center}\nopagebreak[4]

Um aus der Existenz der üblichen Idealzerlegung --- \NFolio{30}{53}die nach Satz VI aus den Axiomen I bis V folgt --- auch umgekehrt diese Axiome erschließen zu können, ist die Zerlegung in der folgenden Fassung vorauszusetzen:

\srcspaced{Voraussetzung.} \emph{In dem kommutativen Ring $\mR$ ist jedes nicht vom Null- oder Einheitselement abgeleitete Ideal eindeutig als Potenzprodukt von Primidealen darstellbar. Diese Primideale sind nicht vom Einheitselement abgeleitete einfache Ideale --- d. h. sie besitzen keinen von $\mo$ verschiedenen echten Teiler; umgekehrt sind alle einfachen Ideale Primideale. Die Eindeutigkeit gilt in der scharfen Fassung, daß
$
        \ma^\varrho\ne\ma^{\varrho+1}
$
wird für jedes nicht vom Null- oder Einheitselement abgeleitete Ideal.}

Die Existenz des Einheitselementes ist dabei nicht vorausgesetzt; gibt es kein Einheitselement, so stellt die Bedingung \glqq{}nicht vom Einheitselement abgeleitet\grqq{} keine Einschränkung dar.

1. \srcspaced{Nachweis von Axiom III (Existenz des Einheitselementes).} Sei Axiom III nicht erfüllt; es ist zu zeigen, daß $\mo^2$ einfaches Ideal wird, ohne Primideal zu sein, gegen die Voraussetzung. Nach der Eindeutigkeitsvoraussetzung wird $\mo\ne\mo^2$; es wird also $\mo\not\equiv0(\mo^2)$, aber $\mo^2\equiv0(\mo^2)$, und mithin $\mo^2$ kein Primideal. Es wird aber $\mo^2$ einfach; denn $\mo^2$ kann durch kein von $\mo$ verschiedenes Primideal teilbar sein, besitzt also wegen der vorausgesetzten Produktdarstellung keine von $\mo$ oder $\mo^2$ verschiedenen Teiler.

2. \srcspaced{Nachweis von Axiom IV (Ring ohne Nullteiler).} Ist $a$ Nullteiler, also $ab=0$, aber $a\ne0$ und $b\ne0$, so kommt durch Multiplikation der Darstellungen der aus $a$ und $b$ abgeleiteten Hauptideale:
$
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k}
$,
wo die $\mpideal$ von Null- und Einheitsideal verschieden sind -- letzteres wegen Existenz des Einheitselementes. Die Darstellung soll als kürzeste vorausgesetzt werden in dem Sinne, daß durch Weglassen irgendeines Faktors ein echter Teiler der Null entsteht -- eine Bedingung, die nicht von selbst erfüllt zu sein braucht, da über das Nullideal keine Voraussetzung über \NFolio{30}{54}eindeutige Darstellung gemacht ist. Tritt in dieser Darstellung nur ein Primideal auf, so wird
$
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1}
$,
entgegen der scharfen Eindeutigkeitsforderung. Tritt aber mehr als ein Primideal auf, so kommt
\[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\]
denn wegen der Existenz des Einheitselementes wird $\mpideal_1$ zu allen übrigen Primidealen teilerfremd; also ergibt sich auch hier ein Widerspruch gegen die scharfe Eindeutigkeitsforderung.

3. \srcspaced{Nachweis der Axiome I und II (Kettensätze).} Die Voraussetzungen ergeben für jedes vom Nullideal verschiedene Ideal: \emph{Aus Teilbarkeit folgt Produktdarstellung}; d. h. aus $\mm\equiv0(\ma)$ und $\ma\ne\mo$ folgt $\mm=\ma\mb$ mit $\mb\not\equiv0(\mm)$. Sei
\[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\quad\text{und}
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\]
dann folgt, daß jedes $\mbar\mpideal$ mit einem $\mpideal$ identisch ist, und daß $\sigma_i\leqq\varrho_i$ wird, also die Behauptung mit $\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$, wo natürlich einige der $\sigma_i$ Null werden können. Es gibt also nur die endlich vielen, den Kombinationen $0\leqq\sigma_i\leqq\varrho_i$ entsprechenden Teiler von $\mm$; somit gilt im Restklassenring nach $\mm$ der Doppelkettensatz. Damit ist aber Axiom I und II nachgewiesen: der Teilerkettensatz gilt auch in $\mR$ selbst, da jeder echte Teiler des Nullideals vom Nullideal verschieden ist.

\emph{Der Nachweis des Axioms} V \emph{der ganzen Abgeschlossenheit im Quotientenkörper} setzt die üblichen Folgerungen aus der Idealzerlegung voraus, die daher erst abzuleiten sind.

4. \emph{Der Restklassenring nach jedem vom Nullideal verschiedenen Ideal ist Hauptidealring.} Das Ideal darf vom Einheitsideal verschieden angenommen werden, da hier für den nur aus dem Nullelement bestehenden Restklassenring die Bedingung sicher erfüllt ist.

Ist das Ideal vorerst primär, $\mq=\mpideal^\varrho$, und ist $c\equiv0(\mpideal)$; $\not\equiv0(\mpideal^2)$, so folgt aus 3., daß $\mo c=\mpideal\ma$ wird mit $(\ma,\mpideal)=\mo$. Es kommt also
$
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$
        für jedes $\sigma\leqq\varrho$;
im Restklassenring nach einem Primärideal wird somit jedes Ideal Hauptideal. Sei jetzt allgemein
\[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{mit }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{sei}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\]
die entsprechende Darstellung des Restklassenringes als direkter Summe (§ 4, 5.).
Es wird $\mbar\ma_i$ isomorph zu $\mR\mid\mq_i$, und folglich wird jedes Ideal aus $\mbar\ma_i$ Hauptideal. Ist $\mbar\mc$ ein beliebiges Ideal des Restklassenringes, so wird also $\mbar\ma_i\mbar\mc$ Hauptideal $\mbar\ma_i\mbar c_i$; es kommt
\[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\]
\NFolio{30}{55}wobei $\mbar c=\mbar c_1+\ldots+\mbar c_r$ gesetzt ist. Denn wegen $\mbar\ma_i\mbar\ma_k=(0)$ und wegen $\mbar c_i\equiv0(\mbar\ma_i)$ stimmen die Hauptideale $\mbar\ma_i\mbar c_i$ und $\mbar\ma_i\mbar c$ aus $\mbar\ma_i$ überein.

Der Satz vom Hauptidealring läßt bekanntlich noch die folgende Fassung zu:

\emph{Ist $\mc$ ein beliebiges Ideal, so läßt es sich in ein Hauptideal verwandeln durch Multiplikation mit einem zu einem gegebenen Ideal $\mb$ teilerfremden Ideal.}

Denn setzt man $\mm=\mb\mc$, so wird $\mc$ modulo $\mm$ zum Hauptideal, d. h. es wird
$
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$;
somit wird $\mo c=\mc\ma$ und $(\ma,\mb)=\mo$.

5. \srcspaced{Theorie der gebrochenen Ideale.} Als \emph{gebrochenes Ideal} bezeichnet man jeden endlichen $\mR$-Modul im Quotientenkörper $\mK$.

\srcspaced{Satz.} \emph{Die vom Nullmodul verschiedenen endlichen $\mR$-Moduln aus $\mK$ bilden gegenüber der Multiplikation eine Abelsche Gruppe.}

Das Produkt zweier endlicher $\mR$-Moduln ist wieder ein endlicher $\mR$-Modul; die Multiplikation ist assoziativ und kommutativ; wegen $\mA=\mo\mA$ wird das Einheitsideal Einheitselement des Systems. Es ist also nur noch zu zeigen, daß die Gleichung $\mathfrak A\mX=\mo$ stets eine Lösung im System der endlichen $\mR$-Moduln besitzt.

\srcspaced{Vorbemerkung.} Wenn die Gleichung $\mathfrak A\mT=\mathfrak B$ eine und nur eine Lösung hat, so wird $\mT$ gleich dem Modulquotient $\mathfrak B:\mathfrak A$ (§ 5, 4.). Denn es wird
\[
        \mT\equiv0(\mathfrak B:\mathfrak A);\quad
        \text{also }\mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A\cdot(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{oder}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\]
Sei jetzt vorerst $\mathfrak A$ \emph{Hauptmodul}, $\mathfrak A=(\alpha)$, so kommt $\mX=(e/\alpha)$ als Lösung von $\mathfrak A\mX=\mo$; es ist $\mX$ wieder endlicher $\mR$-Modul. Daraus folgt: \emph{Jeder endliche $\mR$-Modul ist Modulquotient zweier Ideale aus $\mR$}, wodurch sich die Bezeichnung gebrochenes Ideal rechtfertigt. Denn sei $\tau_1,\ldots,\tau_r$ eine Modulbasis von $\mT$, sei $\tau_i=t_i/a$ und sei $\mt$ das aus den $t_i$ abgeleitete Ideal in $\mR$. Dann wird $\mo a\cdot\mT=\mt$, woraus nach der Vorbemerkung $\mT=(\mt:\mo a)$ folgt, der Quotient in $\mK$ genommen.

Die Lösung von $\mathfrak A\mX=\mo$ läßt sich jetzt allgemein angeben. Sei gesetzt: $\mathfrak A=\ma:\mo c$ und sei $\mb$ so bestimmt, daß $\ma\mb$ gleich einem Hauptideal $\mo a$ wird. Dann kommt:
$
        \mathfrak A c=\ma$
        und daraus $
        \mathfrak A\mb c=\mo a$
        oder $
        \mathfrak A\cdot(\mb c:\mo a)=\mo$;
dabei wird $\mX$ als Quotient eines Ideals durch ein Hauptideal wieder endlicher $\mR$-Modul. Aus der damit \emph{bewiesenen Gruppeneigenschaft} folgt noch, daß der \emph{Modulquotient irgend zweier Ideale $\ma:\mb$} als Lösung der Gleichung $\mb\mX=\ma$ \emph{endlicher $\mR$-Modul} wird.

6. Aus der Gruppeneigenschaft ergeben sich die weiteren Folgerungen:

\NFolio{30}{56}6$\alpha$. \emph{Man kann kürzen}, d. h. aus $\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ folgt $\mathfrak T=\mathfrak A:\mathfrak B$ und umgekehrt. Denn aus $\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M$ kommt $\mathfrak T\mathfrak B=\mathfrak A$ und umgekehrt.

6$\beta$. Jedes \emph{gebrochene Ideal} (endlicher $\mR$-Modul) \emph{läßt eine Darstellung zu}: $\mathfrak C=\ma:\mb$, \emph{wo} $\ma$ \emph{und} $\mb$ \emph{teilerfremd}; durch diese Bedingung sind $\ma$ und $\mb$ \emph{eindeutig bestimmt}. Die Möglichkeit der Darstellung ergibt sich aus 5. und 6$\alpha$; aus $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ ergibt sich aber $\ma\mbar\mb=\mb\mbar\ma$ und damit Eindeutigkeit, wenn sowohl $\ma,\mb$, wie $\mbar\ma,\mbar\mb$ als zueinander teilerfremd vorausgesetzt werden.

6$\gamma$. Jeder \emph{aus einem nichtganzen} (d. h. zu $\mK$ und nicht zu $\mR$ gehörigen) \emph{Element abgeleitete Hauptmodul} $\mo\eta$ \emph{läßt eine Darstellung als Quotient von Hauptidealen zu derart, daß keine Potenz des Zählers durch den Nenner teilbar wird}. Sei in gekürzter Darstellung $\mo\eta=\mb:\mc$, wo also $(\mb,\mc)=\mo$; sei (nach 4.) $\mo b=\mb\ma$ und $(\ma,\mc)=\mo$. Dann kommt
$
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc
$,
und wegen $\ma\mc=\mo b:\mo\eta$ wird auch $\ma\mc$ Hauptideal, also
$
        \mo\eta=\mo b:\mo c
$.
Es wird aber keine Potenz von $\ma\mb$ durch $\mc$ teilbar, wegen $(\ma,\mc)=\mo$ und $(\mb,\mc)=\mo$.

7. \emph{Nachweis des Axioms} V \emph{der ganzen Abgeschlossenheit im Quotientenkörper}. Aus 6$\gamma$ folgt, daß jedes \emph{nichtganze Element aus $\mK$ eine Quotientendarstellung} zuläßt,
$
        \eta=a/c
$
derart, daß in $\mR$ \emph{keine Potenz des Zählers durch den Nenner teilbar} wird. Denn aus $\mo\eta=\mo b:\mo c$ folgt, daß $\eta$ sich nur bis auf eine Einheit aus $\mR$ von dem Quotienten $b/c$ unterscheidet. Ein solches Element $\eta$ kann mithin keiner Gleichung genügen, die es als ganz in bezug auf $\mR$ charakterisiert; denn aus
$
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
$
folgt $a^n\equiv0(\mo c)$ in $\mR$.

8. Folgerung: \emph{Sind in einem kommutativen Ring $\mR$ die Axiome \textup{I} bis \textup{IV} erfüllt, und ist jedes primäre Ideal irreduzibel, so ist auch Axiom \textup{V} der ganzen Abgeschlossenheit im Quotientenkörper erfüllt.} Wegen der Axiome I bis III ist jede Primidealpotenz $\mpideal^\varrho$ zugleich Primärideal; das gilt insbesondere für $\mpideal^2$; es wird somit $\mpideal^2$ nach Voraussetzung ein irreduzibles Ideal. Hieraus ist die Darstellung
$
        \mpideal=(\mo c,\mpideal^2)
$
nachzuweisen; denn damit folgt nach dem Hilfssatz § 8, 3, daß jedes Primärideal Primidealpotenz wird, was zusammen mit den andern Voraussetzungen nach 7. die ganze Abgeschlossenheit nach sich zieht.

Wegen des Teilerkettensatzes kommt
$
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2)
$,
wobei als Multiplikatoren der $c$ nur die Restklassen nach $\mpideal$ in Betracht kommen, und wobei die $c$ als linear unabhängig in bezug auf den Restklassenkörper nach $\mpideal$ vorausgesetzt werden dürfen. Aus dieser Linearunabhängigkeit folgt aber für $k>1$ eine Darstellung:
$
        \mpideal^2=[\mq_1,\mq_2]$,
        wo $\mq_1=(\mo c_1,\mpideal^2)$
        und $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$ gesetzt ist;
es werden somit $\mq_1$ und $\mq_2$ echte Teiler von $\mpideal^2$, und es wird $\mpideal^2$ gegen Voraussetzung reduzibel. Damit ist $\mpideal=(\mo c,\mpideal^2)$ mit der sich daraus ergebenden Folgerung bewiesen.

Daß umgekehrt als Folge der Axiome I bis V jedes Primärideal \NFolio{30}{57}irreduzibel wird, ist unmittelbar klar, da eine Primidealpotenz $\mpideal^\varrho$ sich nicht als kleinstes gemeinsames Vielfaches echter Teiler der Form $\mpideal^\sigma$ und $\mpideal^\tau$ darstellen lassen kann.

9. \emph{Sind Nullteiler im Ring zugelassen, so folgt aus den Axiomen \textup{I} bis \textup{III} und der ganzen Abgeschlossenheit im Quotientenring nicht, daß jedes Primärideal irreduzibel wird}\footnote{Vgl. Anm.~$^{12)}$.}. Denn es bedeute $\mT$ einen Ring, in dem alle Axiome I bis IV außer der ganzen Abgeschlossenheit erfüllt sind; solche Ringe gibt es, z.\,B. sind die vom System aller in bezug auf $\mR$ ganzen Größen verschiedenen endlichen Ordnungen eines endlichen Erweiterungskörpers des Quotientenkörpers von $\mR$ solche Ringe, wenn in $\mR$ die Axiome I bis V gelten (\S~3, 2.). Nach der Folgerung 8. gibt es in $\mT$ \emph{reduzible} Primärideale $\mq$; es bedeute $\mpideal^\sigma$ ein echtes Vielfaches von $\mq$ und $\mbar\mR$ den Restklassenring $\mT|\mpideal^\sigma$, in dem also das $\mq$ zugeordnete Ideal $\mbar\mq$ ein vom Nullideal verschiedenes \emph{reduzibles} Primärideal wird. In $\mbar\mR$ sind die Axiome I bis III erfüllt, aber es gilt auch die ganze Abgeschlossenheit im Quotientenring. Denn da in $\mT$ jedes nicht durch $\mpideal$ teilbare Element zu $\mpideal^\sigma$ teilerfremd wird, sind in $\mbar\mR$ alle regulären Elemente Einheiten; es ist also $\mbar\mR$ mit seinem Quotientenring identisch.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 10.\par}
\vspace{0.35em}
{\bfseries\large Doppelkettensatz und Kompositionsreihe.\par}
\end{center}\nopagebreak[4]

Im folgenden soll gezeigt werden, daß für beliebige, als wohlgeordnet angenommene Modulbereiche (§ 2) die \emph{Voraussetzung der Gültigkeit des Doppelkettensatzes} --- jede Teilerkette und jede Vielfachenkette von Moduln bricht im Endlichen ab --- identisch ist mit der \emph{Voraussetzung, daß eine Kompositionsreihe existiert}\footnote{Die Moduln des Bereichs sind Abelsche Gruppen gegenüber der Addition, und zwar handelt es sich um \emph{verallgemeinerte} Abelsche Gruppen, da der Multiplikatorenbereich aus den Elementen aus $\mR$ besteht. Da es sich um Abelsche Gruppen handelt, fällt der Begriff der Kompositionsreihe mit dem der Hauptreihe zusammen. Die Sätze dieses Paragraphen bleiben bestehen, wenn unter \glqq{}Moduln\grqq{} die Gesamtheit der Normalteiler einer beliebigen nicht kommutativen, auch verallgemeinerten Gruppe verstanden wird. An die Gruppentheorie soll die von der früheren etwas abweichende Bezeichnung erinnern.}. Die Spezialisierung des Modulbereichs zu einem kommutativen Ring ergibt dann die entsprechenden Tatsachen für das System aller Ideale des Ringes; dabei ist unter 2. durchweg der Modulisomorphismus durch Ringisomorphismus zu ersetzen.

Ein Modulbereich $\mG$ heißt \emph{einfach}, wenn es in $\mG$ keine weiteren
$\mR$-Moduln \NFolio{30}{58}als $\mG$ selbst und den Nullmodul $\mE$ gibt. Ein Modul $\mA$ heißt
\emph{einfach in} $\mG$, wenn $\mG|\mA$ einfach ist (größter Normalteiler).

Eine \emph{Vielfachenkette}
$
        \mG,\mA_1,\ldots,\mA_r,\mE
$
\emph{heißt Kompositionsreihe von $\mG$ von der Länge $r$}, wenn alle Moduln der Kette
verschieden, und wenn jeder \emph{Modul einfach in dem vorangehenden} ist, wenn also die
Restklassenmoduln (die Quotientengruppen) $\mA_{i-1}|\mA_i$ einfache
Modulbereiche sind, ebenso $\mG|\mA_1$ und $\mA_r$. Durch Bildung des
Restklassenmoduls $\mG|\mA$ läßt sich der Fall, daß eine Kompositionsreihe von
$\mG$ bis $\mA\ne\mE$ existiert, auf den Fall der Kompositionsreihe schlechthin
zurückführen.

1. \emph{Wird in $\mG$ die Gültigkeit des Doppelkettensatzes vorausgesetzt, so
existiert in $\mG$ eine Kompositionsreihe} --- dabei ist $\mG\ne\mE$
vorausgesetzt. Aus der vorausgesetzten Wohlordnung von $\mG$ und aus der Existenz
des Teilerkettensatzes ergibt sich, wie in § 6, durch quasi-lexikographische
Anordnung eine Wohlordnung des Systems aller Moduln. Vermöge dieser Wohlordnung
folgt aus der Voraussetzung des Teilerkettensatzes die Existenz von mindestens
einem \emph{in $\mG$ einfachen Modul}. Ist nämlich $\mE_1$ der in der Wohlordnung erste
echte Teiler von $\mE$, allgemein $\mE_i$ der erste echte Teiler von
$\mE_{i-1}$, so bricht die wohlbestimmte Kette
$
        \mE,\mE_1,\ldots,\mE_i,\ldots
$
im Endlichen ab, führt also notwendig zu einem in $\mG$ einfachen Modul $\mA_1$.
Ist $\mA_1\ne\mE$, so gibt es nach demselben Verfahren einen in $\mA_1$ einfachen
Modul $\mA_2$; ist allgemein $\mA_{i-1}\ne\mE$, so gibt es einen in
$\mA_{i-1}$ einfachen Modul $\mA_i$. Man kommt auf diese Art zu einer
wohlbestimmten Vielfachenkette
$
        \mG,\mA_1,\ldots,\mA_i,\ldots
$,
die nach der Voraussetzung des Vielfachenkettensatzes im Endlichen abbricht und
somit eine \emph{Kompositionsreihe von} $\mG$ ergibt.

2. \emph{Wird in $\mG$ die Existenz einer Kompositionsreihe vorausgesetzt, so
gilt in $\mG$ der Doppelkettensatz.} Der Beweis erfolgt durch volle Induktion,
wobei die Wohlordnung für $\mG$ \emph{nicht vorausgesetzt} zu werden braucht. Im Laufe
des Induktionsschlusses ergibt sich zugleich ein Beweis des Jordan-Hölderschen
Satzes unter alleiniger Voraussetzung der Existenz einer
Kompositionsreihe\footnote{Vgl. Masazo Sono (Anm.~$^{19)}$), On Congruences I,
§ 11--13, für den Fall der Ringe. Es wird dort auch das Analogon zur
Kompositionsreihe in nicht kommutativen Gruppen behandelt, nämlich Reihen
$\mR,\mA_1,\ldots,\mA_r,\mE$, wo jeweils $\mA_i$ Ideal und einfach in
$\mA_{i-1}$ ist, nicht Ideal in $\mR$ zu sein braucht. Tatsächlich bleiben alle
obigen Überlegungen für nichtkommutative Gruppen erhalten, wenn man unter
Vielfachenkette eine solche $\mG,\mA_1,\ldots,\mA_i,\ldots$ versteht, wo jeweils
$\mA_i$ normal in $\mA_{i-1}$, und wenn Teilerketten entsprechend definiert
werden. Vgl. ferner Dedekind, Über die von drei Moduln erzeugte Dualgruppe
(Math. Ann. \textbf{53} (1900), S. 371--403). Hier ist für viel allgemeinere Bereiche
(Modulgruppen) ebenfalls nur unter der Existenzvoraussetzung der
Jordan-Höldersche Satz bewiesen (§ 6, XVI). An Stelle des zweiten
Isomorphiesatzes tritt hier eine etwas schwächere Zuordnungsbeziehung, und
infolgedessen ist auch die Aussage des Satzes etwas schwächer; der Beweis ist
aber im Prinzip mit dem oben gegebenen identisch.}.

Sei vorerst $\mG$ einfach, also $r=0$, so daß nur die einzige Kompositionsreihe
$\mG,\mE$ existiert. Es sind hier die Voraussetzungen erfüllt:

$\alpha$) Durch jeden in $\mG$ einfachen Modul läßt sich eine Kompositionsreihe ziehen.\par
$\beta$) Jordan-Hölderscher \NFolio{30}{59}Satz: Jede Kompositionsreihe ist von gleicher
        Länge und das System der Quotientengruppen (Restklassenmoduln) stimmt
        bis auf die Anordnung überein, d. h. entsprechende Quotientengruppen
        sind isomorph.\par
$\gamma$) Durch jeden beliebigen, von $\mG$ verschiedenen Modul läßt sich eine
        Kompositionsreihe ziehen.\par
$\delta$) Gültigkeit des Vielfachenkettensatzes.\par
$\varepsilon$) Gültigkeit des Teilerkettensatzes.

Die Voraussetzungen $\alpha)$ bis $\varepsilon)$ dürfen also für jeden
Modulbereich, der eine Kompositionsreihe von der Länge $\bar r<r+1$ besitzt, als
erfüllt angenommen werden. Sie sollen als erfüllt nachgewiesen werden unter der
\emph{Annahme, daß in $\mG$ eine Kompositionsreihe}
$
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
$
\emph{von der Länge $r+1$ existiert.}

2$\alpha$. Gibt es keinen von $\mA$ verschiedenen in $\mG$ einfachen
Modul, so ist nichts zu beweisen. Sei also $\mB$ ein in $\mG$ einfacher
Modul $\ne\mA$; es ist zu zeigen, daß in $\mG$ eine \emph{durch $\mB$ laufende
Kompositionsreihe} existiert. Da $\mA$ und $\mB$ beide in $\mG$ einfach und
voneinander verschieden, so wird notwendig $(\mA,\mB)=\mG$; setzt man noch
$\mM=[\mA,\mB]$, so kommt nach dem zweiten Isomorphiesatz (\S~4, 2.):
\[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{und}\qquad
        \mG|\mA\simeq\mB|\mM:
\]
es wird also $\mM$ einfach in $\mA$ und $\mB$. Da $\mA$ eine
Kompositionsreihe der Länge $r<r+1$ besitzt, gibt es somit nach den
Voraussetzungen $\alpha)$ und $\beta)$ in $\mA$ eine durch $\mM$ laufende
Kompositionsreihe der Länge $r$, etwa
$
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$;
damit wird aber
$
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
$
eine durch $\mB$ laufende Kompositionsreihe von $\mG$.

2$\beta$. Zum \emph{Nachweis des Jordan-Hölderschen Satzes} seien
\[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{und}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE
 \quad\text{mit } s\geqq r
\]
zwei Kompositionsreihen von $\mG$. Wird hier $\mA$ gleich $\mB$, so ist nach der
für $r<r+1$ geltenden Voraussetzung alles erledigt. Im andern Fall zeigt der
Vergleich mit den unter 2$\alpha$ konstruierten Reihen
\[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{und}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\]
das Folgende: Nach der für $r<r+1$ \NFolio{30}{60}gemachten Voraussetzung stimmt das System der
Quotientengruppen von (1) und (3) überein; ebenso von (2) und (4), da die in (4)
durch $\mB$ laufende Kompositionsreihe von der Länge $r$ ist; es wird also $s$
gleich $r$. Wegen der unter 2$\alpha$ angegebenen Isomorphie besteht weiter
Übereinstimmung zwischen (3) und (4), womit die Übereinstimmung zwischen (1) und
(2) und damit der \emph{Jordan-Höldersche Satz bewiesen ist}.

2$\gamma$. \srcspaced{Vorbemerkung.} \emph{Seien $\mA,\mB,\mH$ Moduln aus $\mG$; sei
$\mB$ einfach in $\mA$; dann stimmen die Moduln} $(\mB,\mH)$ und $(\mA,\mH)$ \emph{
entweder überein, oder} $(\mB,\mH)$ \emph{ist einfach in} $(\mA,\mH)$. Nach dem zweiten
Isomorphiesatz (\S~4, 2.) kommt:
\[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{oder --- wegen }\mB\equiv0(\mA)\text{ ---}\\
        (\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{für}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\]
Dabei wird $\mC\equiv0(\mA)$; andererseits wird $\mB\equiv0(\mC)$ wegen
$\mB\equiv0(\mA)$ und $\mB\equiv0((\mB,\mH))$; es liegt also $\mC$ zwischen
$\mA$ und $\mB$ und ist somit nach Voraussetzung mit $\mA$ oder $\mB$ identisch,
woraus die Vorbemerkung folgt.

Sei jetzt wieder $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$ eine Kompositionsreihe von
$\mG$ und $\mH$ ein beliebiger, von $\mG$ verschiedener Modul aus $\mG$. Um zu
zeigen, daß \emph{durch $\mH$ eine Kompositionsreihe} läuft, sei die Reihe der Moduln
$
        \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH
$
gebildet. Nach der Vorbemerkung bilden die verschiedenen unter diesen Moduln
$\mG,\mC,\mC_1,\ldots,\mC_s,\mH$ eine Kompositionsreihe von $\mG$ nach $\mH$;
es wird also $\mC$ --- was im Spezialfall 2$\alpha$ mit $\mH$ zusammenfällt ---
ein in $\mG$ einfacher Modul. Somit existiert nach 2$\alpha$ in $\mC$ eine
Kompositionsreihe der Länge $r<r+1$, und folglich läßt sich in $\mC$ nach
Voraussetzung eine Kompositionsreihe durch $\mH$ ziehen, was durch Zufügung von
$\mG$ \emph{in $\mG$ eine Kompositionsreihe durch $\mH$} ergibt. Die wiederholte
Anwendung dieser Überlegung zeigt noch, daß man eine solche Kompositionsreihe
insbesondere als Verlängerung der von $\mG$ nach $\mH$ konstruierten annehmen
kann.

2$\delta$. \srcspaced{Nachweis des Vielfachenkettensatzes.} Sei wieder in $\mG$ die
Existenz einer Kompositionsreihe der Länge $r+1$ vorausgesetzt, und sei
$\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ eine Vielfachenkette; dabei sei jeder
Modul als echtes Vielfaches des vorangehenden vorausgesetzt. Daß die Kette mit
$\mG$ beginnt, ist keine Beschränkung der Allgemeinheit, da man immer $\mG$ als
erstes Glied zufügen kann. Nach 2$\gamma$ gibt es eine durch $\mB$ laufende
Kompositionsreihe in $\mG$, und somit besitzt $\mB$ eine Kompositionsreihe von
kürzerer Länge. Also bricht nach Voraussetzung die Kette
$\mB,\mB_1,\ldots,\mB_\nu,\ldots$ im Endlichen ab; es gilt also auch das gleiche
für die durch Hinzufügung von $\mG$ verlängerte.

2$\varepsilon$. \srcspaced{Nachweis des Teilerkettensatzes.} \NFolio{30}{61}Sei wieder in $\mG$ die
Existenz einer Kompositionsreihe der Länge $r+1$ vorausgesetzt, und sei
$\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ eine Teilerkette; dabei sei jeder Modul
als echter Teiler des vorangehenden vorausgesetzt. Daß die Kette mit $\mE$
beginnt, ist wieder keine Beschränkung der Allgemeinheit. Nach 2$\gamma$ gibt
es eine durch $\mC$ laufende Kompositionsreihe in $\mG$, somit gibt es in
$\mG|\mC$ eine Kompositionsreihe von kürzerer Länge. Also bricht nach
Voraussetzung in $\mG|\mC$ die Teilerkette
$\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ im endlichen ab. Wegen des
eineindeutigen Entsprechens --- nach dem ersten Isomorphiesatz (\S~4, 2.) ---
gilt das gleiche für die ursprüngliche, mit $\mC$ beginnende Kette, und damit
auch für die durch Hinzufügung von $\mE$ verlängerte.

\emph{Die Äquivalenz der Voraussetzungen --- Kompositionsreihe oder
Doppelkettensatz --- ist damit bewiesen.}

\begin{center}
(Eingegangen am 13. 8. 1925.)
\end{center}

\PaperStart{31}{1927}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}\NFolio{31}{82}
\setcounter{footnote}{0}

\section*{31. Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers.}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927), S. 82--104

Von \emph{Emmy Noether} in Göttingen.\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

Der \emph{Dedekindsche} Diskriminantensatz sagt bekanntlich aus: Eine Primzahl geht dann und nur dann in der Körperdiskriminante auf, wenn sie mindestens durch das Quadrat eines Primideals teilbar ist.

Ich zeige im folgenden, daß dieser Satz für alle endlichen \protect\Example{72}Ordnungen eines (endlichen) algebraischen Zahlkörpers --- d. h. für alle solchen Ringe aus ganzen Zahlen, die den Ring der ganzen rationalen Zahlen umfassen --- erhalten bleibt in der folgenden Fassung: \emph{Eine Primzahl $p$ geht dann und nur dann in der \protect\Example{12}Diskriminante einer Ordnung auf, wenn in der --- in der Ordnung geltenden --- Idealzerlegung}\srcfn{1)}{Vergl. hierzu \emph{E. Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern. Math. Ann. 96, (1926), S. 26--61. Für alle Definitionen sei auf diese, als „Idealtheorie“ zitierte Arbeit verwiesen. Unter „Ordnung“ sei im folgenden stets „endliche Ordnung“ verstanden, unter „Ring“ ein kommutativer Ring.} \emph{des Hauptideals $(p)$ in größte primäre Komponenten mindestens ein eigentliches Primärideal auftritt, d. h. ein solches das nicht Primideal ist.}

Da es für die \protect\Example{42}Hauptordnung --- das System aller ganzen Zahlen des Körpers --- keine weiteren Primärideale gibt als Potenzen von Primidealen, so ergibt sich durch Spezialisierung der \emph{Dedekindsche} Satz.

Der Beweis des Satzes wird durch Übergang zum \protect\Example{90}Restklassenring der Ordnung nach $(p)$ zurückgeführt auf die Zerlegungstheorie derjenigen Ringe, die von endlichem Range inbezug auf einen im Ring enthaltenen Körper sind, die also ein kommutatives System hyperkomplexer Größen mit Haupteinheit und Koeffizienten aus eben diesem Körper bilden. Als Koeffizientenkörper tritt hier speziell der \protect\Example{89}Restklassenkörper der ganzen rationalen Zahlen modulo $p$ auf, und der Zerlegung von $(p)$ entspricht im Restklassenring die Zerlegung des Nullideals.

Nennt man also einen solchen Ring endlichen Ranges \emph{vollständig reduzibel}, wenn sein \protect\Example{69}Nullideal sich als kleinstes gemeinsames Vielfaches von (endlich vielen) Primidealen darstellen läßt, so handelt es sich um Kriterien für die vollständige Reduzibilität. Als ein solches Kriterium ergibt sich zunächst, daß bei \emph{\protect\Example{110}vollkommenem} Körper als Koeffizientenbereich der Ring dann und nur dann vollständig reduzibel ist, wenn der Erweiterungsring mit algebraisch-abgeschlossenem Koeffizientenbereich vollständig reduzibel ist. Für diesen Erweiterungsring aber läßt sich sehr \NFolio{31}{83}einfach das Nichtverschwinden der Diskriminante als ein notwendiges und hinreichendes Kriterium der vollständigen Reduzibilität erkennen\srcfn{1)}{In einem Spezialfall schließt \emph{Hilbert} ähnlich: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1896.}; und da die Diskriminante der Ordnung modulo jeder Primzahl in die Diskriminante des Restklassenrings übergeht, ist damit der Diskriminantensatz bewiesen\srcfn{2)}{Verwandte Untersuchungen, auch im nichtkommutativen Fall, die sich aber auf die \emph{Hauptordnung} (Maximalbereich) beschränken und ganze rationale Zahlkoeffizienten voraussetzen, finden sich in der eben erschienenen Arbeit von \emph{A. Speiser}: Allgemeine Zahlentheorie. Naturf. Gesellschaft Zürich, 71, (1926), S. 8--48. Vergl. auch die dort angegebene amerikanische Literatur.}.

Betrachtet man Funktionenkörper statt Zahlkörper --- die Ordnung muß jetzt den Grundbereich aller ganzen rationalen Funktionen, bzw., bei algebraischen Funktionen von mehr Unbestimmten oder bei ganzzahligen algebraischen Funktionen, den Grundbereich aller ganzen Funktionale mit ganzrationalen Koeffizienten umfassen --- so kann auch der Fall des \emph{unvollkommenen} Koeffizientenbereichs im Restklassenring auftreten; z. B. wenn es sich im Fall des ganzzahligen Funktionalbereichs um den Restklassenring nach einer Primzahl handelt. Bei unvollkommenem Körper als Koeffizientenbereich muß zwischen Primidealen erster und zweiter Art --- je nachdem der Restklassenkörper nach dem Primideal Erweiterungskörper erster oder zweiter Art ist\srcfn{3)}{In bekannter \emph{Steinitz}scher Fassung, J. f. M. 137. Vergl. Anmerkung zu \S 2, 4 dieser Arbeit.} --- und entsprechend zwischen vollständiger Reduzibilität erster und zweiter Art unterschieden werden. Die oben angegebenen Kriterien beziehen sich alle auf die im vollkommenen Fall allein auftretende vollständige Reduzibilität erster Art; und damit sagt im allgemeinsten Fall der \emph{Diskriminantensatz} aus, daß \emph{eine Primgröße des Grundbereichs dann und nur dann in der Diskriminante einer Ordnung aufgeht, wenn in der Idealzerlegung von $(p)$ mindestens eine eigentlich primäre Komponente oder ein Primideal zweiter Art auftritt.}

Diese Tatsache ist für die Hauptordnung zuerst von \emph{Kronecker} an Beispielen bemerkt worden, nachdem sich in der Festschrift noch irrtümlicherweise die für die Hauptordnung des Zahlkörpers geltende Fassung findet, allerdings ohne durchgeführten Beweis. Für die Hauptordnung hat \emph{Ostrowski}\srcfn{4)}{\emph{A. Ostrowski}: Zur arithmetischen Theorie der algebraischen Größen. Nachr. Gött. Ges. d. Wissensch. 1919.} einen Beweis des obigen Diskriminantensatzes und daran anknüpfende weitere Verzweigungssätze gegeben; zugleich findet sich dort ein ausführlicher Literaturnachweis. Schließlich ergibt sich als direkte Folge der \emph{Diskriminantensatz für alle Ordnungen von Relativkörpern}, und zwar durch Übergang zum Quotientenring inbezug auf jedes Primideal des Grundbereichs. Der Gedanke dieses Überganges --- der im Spezialfall bekannt ist --- ist prinzipiell von \emph{W. Krull}\srcfn{5)}{Vergl. dessen Danziger Vortrag: Jhrbr. d. D. Math. Ver. 34, S. \emph{121}.} betont worden, eine systematische Theorie des Quotientenringes im Rahmen allgemeinerer Untersuchungen gibt \emph{H. Grell}\PairedNote{de-p31-p83-n6}{6)}{Beziehungen zwischen den Idealen verschiedener Ringe (wird in den Math. Annalen erscheinen).}.

Die hier gegebene gleichmäßige Behandlung aller Ordnungen --- und des vollkommenen \NFolio{31}{84}und unvollkommenen Koeffizientenbereichs --- beruht neben der Kenntnis der Idealtheorie darauf, daß von vornherein die Theorie der Ringe endlichen Ranges und damit der allgemeine Begriff der endlichen Erweiterung zugrunde gelegt ist, und nicht der Begriff der durch ein primitives Element erzeugten Erweiterung. Die Modulbasis einer Ordnung --- mit den Relationen zwischen ihren Elementen --- vertritt also die Stelle der Potenzen eines primitiven Elementes des Körpers und der definierenden Gleichung\srcfn{1)}{Diese Auffassung berührt sich nahe mit der von \emph{Dedekind} über die höheren komplexen Zahlen vertretenen: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1885.}, bzw. die Stelle der Potenzen der Fundamentalform und der Fundamentalgleichung.

Eine solche Modulbasis geht modulo jeder Primgröße des Grundbereichs in eine Basis des Restklassenrings über, während dies schon für die Hauptordnung nicht der Fall zu sein braucht bei einer aus den Potenzen eines primitiven Elementes bestehenden Basis; auch nicht bei der Basis aus den Potenzen der Fundamentalform, sobald es sich um ganzzahlige algebraische Funktionen mehrerer Unbestimmten handelt\srcfn{2)}{Vergl. \emph{Ostrowski}, a. a. O. „Irregularität erster Art.“}. Anders ausgedrückt: Der Restklassenring des Polynombereichs einer Unbestimmten --- mit Koeffizienten aus dem Grundbereich --- nach einer beliebigen definierenden Gleichung oder auch nach der Fundamentalgleichung braucht modulo $p$ nicht isomorph zu sein dem Restklassenring der Hauptordnung nach $(p)$ --- und in diesem Aufhören des Isomorphismus liegen die Hauptschwierigkeiten bei den üblichen Darstellungen. Da dieser Hilfspolynombereich hier nicht auftritt, sind diese Schwierigkeiten damit von selbst umgangen; zugleich läßt die additive Zerlegungstheorie des Restklassenrings sich auffassen als Äquivalent der multiplikativen Zerlegung der Gleichung, der auch hier bei Zerlegung in teilerfremde Faktoren eine additive Zerlegung im Polynom-Restklassenring entspricht.

Es sei bemerkt, daß der Diskriminantensatz nur den ersten Satz einer allgemeinen Verzweigungstheorie der Ordnungen darstellen kann, ebenso wie in der Hauptordnung dem Diskriminantensatz sich die feinere Theorie des Verzweigungsideals an die Seite stellt, die dort eine genauere Exponentenbestimmung gestattet. Diese Exponentenbestimmung --- die auf der Potenzdarstellung der primären Faktoren der Gleichungen beruht --- läßt sich deuten als Bestimmung der Länge einer Kompositionsreihe (von $\mathfrak p$ nach $\mathfrak q=\mathfrak p^\varrho$) und wird voraussichtlich in dieser Form in der allgemeinen Verzweigungstheorie auftreten.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 1. Erweiterungsringe von Körpern.}
\end{center}\nopagebreak[4]

1. Vorausgeschickt seien einige \srcspaced{Bemerkungen über beliebige Ringe}. Ist $\mT$ ein Ring, $S$ ein System von Elementen aus $\mT$, so wird unter dem ,,aus $S$ in $\mT$ abgeleiteten Ring`` der Durchschnitt aller Ringe aus $\mT$ verstanden, die $S$ umfassen. Entsprechend ist das ,,aus $S$ in $\mT$ abgeleitete Ideal`` definiert, oder der ,,aus $S$ in $\mT$ abgeleitete $\mathsf{P}$-Modul``, wenn $\mathsf{P}$ Unterring von $\mT$\srcfn{3)}{Vergl. dazu Idealtheorie \S 1.}.

Ist $\mR$ \NFolio{31}{85}Unterring von $\mT$ und $S$ ein System von Elementen aus $\mT$, so wird der \emph{aus $\mR$ und $S$ in $\mT$ abgeleitete} Ring als der \emph{durch Ring-Adjunktion von $S$ zu $\mR$ entstandene Ring} $\mR[S]$ bezeichnet. Dieser Ring besteht aus allen Polynomen der Elemente aus $S$ mit Koeffizienten aus $\mR$, wobei die Gleichheits- und Verknüpfungsbeziehungen durch die Gleichheits- und Verknüpfungsbeziehungen in $\mT$ festgelegt sind. Vermöge dieser schon festgelegten Gleichheits- und Verknüpfungsbeziehungen wird es im Spezialfall genügen, nur ein Untersystem aller Polynome --- etwa nur alle Linearformen in $S$ mit Koeffizienten aus $\mR$ --- zu bilden. Ein solcher Spezialfall liegt beispielsweise vor (vgl. 2.), wenn $\mR$ ein Ring mit Einheitselement, $S$ ein Körper mit gleichem Einheitselement; alle linearen Kombinationen $\sum c_i\gamma_i$, wo $c_i$ aus $S$ und $\gamma_i$ aus $\mR$, bilden den Ring $\mR[S]$.

Man kann aber auch, wenn nur der Ring $\mR$ gegeben ist, und außerdem ein System $S$ von nicht in $\mR$ enthaltenen Elementen mit Gleichheits- oder auch gegenseitigen Verknüpfungsbeziehungen, \emph{den durch Adjunktion von $S$ zu $\mR$ entstandenen Erweiterungsring} $\mR[S]$ konstruieren, indem man zeigt, daß es immer einen $\mR$ und $S$ umfassenden Ring gibt, nämlich den formal aus allen Polynomen in $S$ mit Koeffizienten aus $\mR$ gebildeten, unter Festsetzung der üblichen Verknüpfungsregeln. Für die Gleichheitsdefinition ist dabei --- abgesehen von den Verknüpfungsregeln --- noch volle Freiheit möglich bis auf die Beschränkung, daß die in $\mR$ und $S$ geltenden Gleichheitsdefinitionen umfaßt werden. Es müssen also nur notwendig diejenigen Polynome gleich gesetzt werden, die sich --- vermöge der Gleichheit in $\mR$ und $S$ und vermöge der Verknüpfungen --- aus gleichen Elementen von $\mR$ und $S$ auf gleiche Art bilden lassen. Der solchermaßen konstruierte, $\mR$ und $S$ umfassende Ring $\mT$ wird dann identisch mit dem in $\mT$ aus $\mR$ und $S$ abgeleiteten\srcfn{1)}{Vergl. die \emph{Steinitz}sche Konstruktion des Quotientenkörpers.}.

2. \srcspaced{Erweiterungsringe von Körpern.} Von jetzt an seien \emph{Ringe $\mathfrak R$ mit Einheitselement vorausgesetzt}, die einen \emph{Körper} $\mathsf{P}$ \emph{als Unterring} enthalten, die also Oberringe von Körpern sind. Das Einheitselement $e$ von $\mathfrak R$ wird dann zugleich Einheitselement von $\mathsf{P}$; und der Ring wird $\mathsf{P}$-Modul.

Ist $\overline{\mathsf{P}}$ ein Oberkörper von $\mathsf{P}$, so soll der \emph{durch Ring-Adjunktion von} $\overline{\mathsf{P}}$ \emph{zu} $\mathfrak R$ \emph{entstandene Erweiterungsring} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ folgendermaßen erklärt werden:

\emph{Vorausgesetzt} sei, daß der mengentheoretische \emph{Durchschnitt} $[\mathfrak R,\overline{\mathsf{P}}]$ \emph{von} $\mathfrak R$ \emph{und} $\overline{\mathsf{P}}$ \emph{durch} $\mathsf{P}$ \emph{gegeben} ist und weiter, daß \emph{zwischen den nicht zu} $\mathsf{P}$ \emph{gehörigen Elementen von} $\mathfrak R$ \emph{und} $\overline{\mathsf{P}}$ \emph{keine Verknüpfungen} bestehen. Diese Voraussetzung kann immer erreicht werden, indem $\overline{\mathsf{P}}$ durch einen äquivalenten Erweiterungskörper von $\mathsf{P}$ ersetzt wird, oder auch $\mathfrak R$ durch einen äquivalenten Erweiterungsring\srcfn{2)}{Zwei Erweiterungskörper von $\mathsf{P}$ heißen nach \emph{Steinitz} ,,äquivalent``, wenn sie sich derart isomorph aufeinander beziehen lassen, daß $\mathsf{P}$ elementweise sich selbst entspricht, entsprechend sind äquivalente Erweiterungsringe von $\mathsf{P}$ zu definieren. Durch Einführung neuer Symbole lassen sich immer äquivalente Erweiterungen erzeugen; diese Freiheit in der Verwendung äquivalenter Erweiterungen ist für das folgende wesentlich.}.

Als \emph{Elemente von} $\overline{\mathfrak R}$ werden alle formal gebildeten linearen Verbindungen
$
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
$
erklärt, wobei $\bar c_{i_\lambda}$ \NFolio{31}{86}alle Elemente aus $\overline{\mathsf{P}}$ durchläuft, $\gamma_{i_\lambda}$ alle Elemente aus $\mathfrak R$\srcfn{1)}{Allgemein sollen Elemente aus $\mathfrak R$ oder $\overline{\mathfrak R}$ mit griechischen Buchstaben, Elemente aus $\mathsf{P}$ oder $\overline{\mathsf{P}}$ mit lateinischen Buchstaben bezeichnet werden.}. Die Definition soll eindeutig sein, d. h. werden die $\gamma$ durch ihnen gleiche in $\mathfrak R$, die $\bar c$ durch ihnen gleiche in $\overline{\mathsf{P}}$ ersetzt, so soll auch das Element in $\overline{\mathfrak R}$ als gleich erklärt werden.

Als \emph{Summe} wird eindeutig --- d. h. wird ein Summand in der festzulegenden Gleichheitsdefinition durch einen gleichen ersetzt, so sei das Resultat das gleiche --- erklärt:
$
   \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
   =\sum(\bar c_i+\bar d_i)\gamma_i
$.
(Unter den $\bar c$ und $\bar d$ können Nullen auftreten, wodurch formal dieselben $\gamma_i$ auftreten).

Als \emph{Produkt} wird im gleichen Sinn eindeutig erklärt:
$
   \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
   =\sum \bar c_i\bar d_k\gamma_i\gamma_k
$.\par
Zur \emph{Gleichheitsdefinition} wird erklärt: Sind $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ \emph{linear unabhängig} in bezug auf $\mathsf{P}$, so sollen zwei Elemente
$
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   $ und $
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
$
nur dann (und stets dann) gleich sein, wenn $\bar c_{i_\lambda}$ gleich $\bar d_{i_\lambda}$ in $\overline{\mathsf{P}}$ wird. Anders ausgedrückt: In bezug auf $\mathsf{P}$ linear unabhängige Elemente aus $\mathfrak R$ werden als linear unabhängig in bezug auf $\overline{\mathsf{P}}$ erklärt.

Vermöge der Summen- und Produktdefinition ist damit die Gleichheitsdefinition für alle Elemente aus $\overline{\mathfrak R}$ gegeben; es folgt nämlich ihre Ausdrückbarkeit durch linear unabhängige Elemente aus $\mathfrak R$. Denn aus einer Relation
$
   \mu=c_1\gamma_1+\cdots+c_s\gamma_s$ in $\mathfrak R
$
kommt durch Multiplikation mit $\bar b=\bar b e$ nach der Produktdefinition:
$
   \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
      =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s
$,
und damit vermöge der Summendefinition die Ausdrückbarkeit aller Elemente durch linear unabhängige aus $\mathfrak R$.

Die Gleichheitsdefinition wird somit --- wenn alle Elemente durch linear unabhängige aus $\mathfrak R$ ausgedrückt sind --- zur Koeffizientengleichheit in $\overline{\mathsf{P}}$ und stimmt daher für die gleichzeitig zu $\mathfrak R$ und $\overline{\mathfrak R}$ oder zu $\overline{\mathsf{P}}$ und $\overline{\mathfrak R}$ gehörenden Elemente mit der dort gültigen überein, während die in $\mathfrak R$ und $\overline{\mathsf{P}}$ geltende Gleichheit für die übrigen Elemente aus $\overline{\mathfrak R}$ nichts weiter aussagt als die bei der Definition dieser Elemente geforderte Eindeutigkeit (wegen der Durchschnittsvoraussetzung und der weiteren Bestimmung)\srcfn{2)}{Ohne diese Voraussetzung gäbe es mindestens ein nicht zu $\mathsf{P}$ gehörendes Element $\bar c$ aus $\overline{\mathsf{P}}$, für das $\bar c=\bar c e=\gamma$ gilt. Es wären also --- vermöge der Gleichheitsdefinition in $\mathfrak R$ --- zwar $e$ und $\gamma$ linear unabhängig in bezug auf $\mathsf{P}$, aber abhängig in bezug auf $\overline{\mathsf{P}}$. Wegen der Relationen zwischen Elementen aus $\overline{\mathsf{P}}$ und $\mathfrak R$ wäre also die obige Gleichheitsdefinition nicht möglich; man denke etwa an die Graderniedrigung eines endlichen Erweiterungskörpers, wenn der Grundkörper durch einen Zwischenkörper ersetzt wird.\par Die obige Erweiterung ist dagegen gekennzeichnet durch die Möglichkeit des Auftretens neuer \protect\Example{70}Nullteiler; so ist etwa der Restklassenring des Polynombereichs mit rationalen Koeffizienten $\mathsf{P}$ nach $x^2+1$ ein Ring ohne Nullteiler --- dem Körper $\mathsf{P}(\sqrt{-1})$ isomorph --- während beim Übergang zum Polynombereich mit Koeffizienten aus $\mathsf{P}(\sqrt{-1})$ Nullteiler auftreten, entsprechend daß $(x+i)(x-i)=(x^2+1)$, aber kein Faktor teilbar durch $x^2+1$.\par Entsprechendes gilt etwa für jeden endlichen Zahlkörper; es ist das die zuerst von \emph{Dedekind} für die höheren komplexen Zahlen ausgesprochene Auffassung. Vergl. hierzu \S 6, 4. Schluß.}. Ebenso zieht auch die Forderung der Eindeutigkeit \NFolio{31}{87}von Summe und Produkt keine weiteren Relationen nach sich, da gleiche Elemente als koeffizientengleich angenommen werden dürfen, und somit formal die gleichen Summen- und Produktsausdrücke ergeben.

Man bestätigt jetzt sofort, daß alle Axiome der Ring-Verknüpfung erfüllt sind; es \emph{existiert also stets der durch Ring-Adjunktion erzeugte Erweiterungsring} $\mathfrak R[\overline{\mathsf{P}}]$.

3. \srcspaced{Ideale in $\mathfrak R$ und $\overline{\mathfrak R}$.} Ist $\mathfrak a$ ein Ideal in $\mathfrak R$, so wird das Modulprodukt $\overline{\mathfrak R}\mathfrak a$ ein Ideal $\overline{\mathfrak a}$ in $\overline{\mathfrak R}$, das \emph{Erweiterungsideal} von $\mathfrak a$. Zugleich wird $\overline{\mathfrak a}$ das aus $\mathfrak a$ in $\overline{\mathfrak R}$ abgeleitete Ideal; es besteht aus allen linearen Verbindungen $\sum \bar c_i \alpha_i$, die Summe jeweils über endlich viele Elemente genommen, wobei die $\alpha_i$ alle Elemente aus $\mathfrak a$, die $\bar c_i$ alle Elemente aus $\overline{\mathsf{P}}$ durchlaufen.

Ist $\overline{\mathfrak b}$ Ideal in $\overline{\mathfrak R}$, so wird der Durchschnitt $[\overline{\mathfrak b},\mathfrak R]$ ein Ideal $\mathfrak b$ in $\mathfrak R$, das \emph{Verengungsideal} von $\overline{\mathfrak b}$\srcfn{1)}{In der Bezeichnung von \emph{H. Grell} (in der \hyperlink{de-p31-p83-n6}{Anmerkung~\textsuperscript{6)}, S. 83} zitierten Arbeit).}. \emph{Jedes Ideal} $\mathfrak a$ \emph{aus} $\mathfrak R$ \emph{ist Verengungsideal}, und zwar seines Erweiterungsideals $\overline{\mathfrak a}$. Denn jedes Element $\alpha$ aus $[\mathfrak R,\overline{\mathfrak a}]$ ist von der Form $\sum \bar c_i \alpha_i$, wo die $\alpha_i$ als linear unabhängig in bezug auf $\mathsf{P}$ oder $\overline{\mathsf{P}}$ vorausgesetzt werden dürfen. Es werden also die Elemente $\alpha,\alpha_i$ linear abhängig in $\overline{\mathfrak R}$, und damit nach der Gleichheitsdefinition auch in $\mathfrak R$; somit gehört $\alpha$ \emph{zu} $\mathfrak a$. Da auch das Umgekehrte gilt, wird $\mathfrak a$ gleich $[\mathfrak R,\overline{\mathfrak a}]$.

\emph{Ist} $\overline{\mathfrak p}$ \emph{Primideal in} $\overline{\mathfrak R}$, \emph{so wird} $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ \emph{Primideal in} $\mathfrak R$. Denn nach dem zweiten Isomorphiesatz\srcfn{2)}{Idealtheorie, \S 4, 3. Der Satz ist dort nur für Ideale des gleichen Rings ausgesprochen; dieselbe Überlegung zeigt aber die Gültigkeit in der obigen Form, für beliebige Ideale $\overline{\mathfrak a}$ aus $\overline{\mathfrak R}$. Denn durch den Ring-Homomorphismus $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ wird für den Unterring $\mathfrak R$ von $\overline{\mathfrak R}$ der Ring-Homomorphismus $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$ induziert. Bei diesem Homomorphismus entspricht allen und nur den Elementen aus $[\mathfrak R,\overline{\mathfrak a}]$ das Nullelement, und somit kommt der Ring-Isomorphismus: $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$. Die Klassen können dabei rechts und links durch dieselben Elemente aus $\mathfrak R$ repräsentiert werden; denn bei jedem Schritt des Beweises werden den Elementen die durch sie repräsentierten Klassen zugeordnet.} wird der Restklassenring $\mathfrak R\,|\,\mathfrak p$ einem Unterring von $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$ isomorph, und somit ein Ring ohne Nullteiler. Es gilt nämlich die Ringisomorphie:
$
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
     \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}]
$,
unter $(\mathfrak R,\overline{\mathfrak p})$ die Summe --- der größte gemeinsame Teiler --- der Moduln $\mathfrak R$ und $\overline{\mathfrak p}$ verstanden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 2. Ringe endlichen Ranges. Darstellung als direkte Summe.}
\end{center}\nopagebreak[4]

1. \srcspaced{Ringe endlichen Ranges.} Ist $\mathfrak A$ ein endlicher $\mathsf{P}$-Modul, so wird $\mathfrak A$ von endlichem Rang, etwa $k$ in bezug auf $\mathsf{P}$, d. h. es gibt $k$ und nicht mehr in bezug auf $\mathsf{P}$ linear unabhängige Elemente in $\mathfrak A$, und jedes System von $k$ in bezug auf $\mathsf{P}$ linear unabhängigen Elementen aus $\mathfrak A$ bildet folglich eine Modulbasis von $\mathfrak A$. Ist ein $\mathsf{P}$-Modul $\mathfrak B$ endlichen Ranges durch einen anderen $\mathfrak A$ \emph{gleichen} endlichen Ranges teilbar, $\mathfrak B\equiv0\,(\mathfrak A)$, so sind sie also identisch.

\emph{Von jetzt an sei} $\mathfrak R$ \emph{als vom endlichen Rang} $n$ \emph{in bezug auf} $\mathsf{P}$ \emph{vorausgesetzt}. Dann wird jeder $\mathsf{P}$-Modul aus $\mathfrak R$ von endlichem Rang; es muß also in jeder echten Teiler- oder Vielfachenkette von $\mathsf{P}$-Moduln aus $\mathfrak R$ der Rang jedes Moduls größer, \NFolio{31}{88}bzw. kleiner sein als der Rang des unmittelbar vorangehenden; die Ketten brechen im Endlichen ab. Insbesondere \emph{gilt also der ,,Doppelkettensatz`` für das System aller Ideale aus} $\mathfrak R$.

Hieraus folgt\srcfn{1)}{Idealtheorie, \S 7, 2.}, daß ein Primideal $\mathfrak p$ aus $\mathfrak R$ keinen vom Einheitsideal verschiedenen echten Teiler besitzt, daß also der \emph{Restklassenring} $\mathfrak R\,|\,\mathfrak p$ \emph{nach einem vom Einheitsideal verschiedenen Primideal ein Körper wird}. Ist $\mathfrak q$ ein zu $\mathfrak p$ gehöriges Primärideal, also $\mathfrak q\equiv0\,(\mathfrak p)$ und $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$, so wird der \emph{Restklassenring} $\mathfrak R\,|\,\mathfrak q$ \emph{ein primärer Ring} --- d. h. ein Ring, in dem eine Potenz (und zwar hier jedenfalls schon die $\varrho$-te) jedes Nullteilers verschwindet, und \emph{es enthält} $\mathfrak R\,|\,\mathfrak q$ \emph{nur Nullteiler und Einheiten}. Letzteres folgt unmittelbar daraus, daß jedes nicht durch $\mathfrak p$ teilbare Ideal zu $\mathfrak p$, und damit zu $\mathfrak q$ teilerfremd wird.

Aus dem Doppelkettensatz und der Existenz des Einheitselementes folgt weiter\srcfn{2)}{Idealtheorie, \S 7, 3. Satz V.}, daß \emph{jedes Ideal} $\mathfrak a$ \emph{aus} $\mathfrak R$ \emph{sich eindeutig als Produkt von endlich vielen paarweise teilerfremden Primäridealen darstellen läßt}. Dies Produkt wird wegen der Teilerfremdheit gleich dem kleinsten gemeinsamen Vielfachen und entspricht einer Darstellung des Restklassenrings $\mathfrak R\,|\,\mathfrak a$ als direkter Summe von primären Ringen ---\srcfn{3)}{Idealtheorie, \S 4, 5. Was in der jetzigen Zusammenstellung zugefügt ist, findet sich vielfach zerstreut in der Literatur.}, d. h. $\mathfrak R\,|\,\mathfrak a$ wird der größte gemeinsame Teiler dieser Ringe, und die Summendarstellung jedes Elements aus $\mathfrak R\,|\,\mathfrak a$ ist eindeutig.

2. \srcspaced{Darstellung der Ringe endlichen Ranges als direkte Summe primärer Ringe.} Sei die Darstellung des Nullideals von $\mathfrak R$ gegeben durch
\[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
      =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r];
\]
und sei die entsprechende Darstellung als direkte Summe:
\[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\quad\hbox{für } i\ne k,
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i.
\]
Dabei wird $\mathfrak R_i$ Ideal aus $\mathfrak R$, und zwar wird
\[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\]
\[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r,
\]
und es wird $\mathfrak R_i$ \emph{isomorph dem Restklassenring} $\mathfrak R\,|\,\mathfrak q_i$; und zwar entspricht jedem Element $\gamma_i$ aus $\mathfrak R_i$ die durch $\gamma_i$ repräsentierte Klasse in $\mathfrak R\,|\,\mathfrak q_i$\srcfn{4)}{Idealtheorie, \S 4, 5.}. Ist $\mathfrak a$ ein beliebiges Ideal aus $\mathfrak R$, so kommt nach dem distributiven Gesetz:
\[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\]
dabei sind wegen $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$ die \emph{Komponenten} $\mathfrak a_i$ Ideale, sowohl in $\mathfrak R_i$ wie in $\mathfrak R$. Als Ideale sind die $\mathfrak a_i$ wie $\mathfrak R_i$ selbst endliche $\mathsf{P}$-Moduln; wegen der \emph{direkten} Summe addieren sich ihre Rangzahlen zum Rang von $\mathfrak a$ bzw. $\mathfrak R$.

Ist \NFolio{31}{89}die Summendarstellung des Einheitselementes gegeben durch
\[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\quad\hbox{für } i\ne k,
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\]
so ergibt sich die Darstellung jedes beliebigen Elementes $\gamma$ aus $\mathfrak R$ eindeutig durch
\[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
      =\gamma_1+\cdots+\gamma_r,
\]
wo also die \emph{Komponente} $\gamma_i=\gamma_i\varepsilon_i$ Element aus $\mathfrak R_i$; zugleich folgt $\mathfrak R_i=\mathfrak R\varepsilon_i$. Aus den ,,Orthogonalitätsrelationen`` kommt:
\[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r;
\]
es wird also $\gamma_i\delta_i$ die $i$-te Komponente des Produktes, und ebenso $\gamma_i+\delta_i$ die $i$-te Komponente der Summe, Tatsachen, die auch aus dem Homomorphismus von $\mathfrak R$ zu $\mathfrak R_i$ folgen.

Der Ring $\mathfrak R_i$ \emph{enthält einen zu} $\mathsf{P}$ \emph{isomorphen Unterkörper} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$ und ist von \emph{endlichem Rang in bezug auf} $\mathsf{P}_i$; dieser Rang ist \emph{gleich dem Rang}, den $\mathfrak R_i$ \emph{als} $\mathsf{P}$\emph{-Modul} besitzt. Denn für jedes Element $c$ aus $\mathsf{P}$ wird $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$; also wird $c\varepsilon_i\ne 0$, sobald $c\ne0$; der Homomorphismus zwischen $\mathsf{P}$ und $\mathsf{P}_i$ wird zum Isomorphismus. Da weiter jede lineare Abhängigkeit in bezug auf $\mathsf{P}$ von Elementen aus $\mathfrak R_i$ durch Multiplikation mit $\varepsilon_i$ in eine solche in bezug auf $\mathsf{P}_i$ übergeht, und da umgekehrt --- wegen $\mathsf{P}_i=\mathsf{P}\varepsilon_i$ --- jede Relation in bezug auf $\mathsf{P}_i$ zugleich eine solche in bezug auf $\mathsf{P}$ darstellt, so stimmen die Rangzahlen in bezug auf $\mathsf{P}$ und $\mathsf{P}_i$ überein.

3. \srcspaced{Direkte Summendarstellung von Erweiterungsringen.} Ist
$
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r
$,
so gilt \emph{für} $\overline{\mathfrak R}$ \emph{eine Darstellung}:
$
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
$,
wo $\overline{\mathfrak R}_i$ \emph{das Erweiterungsideal von} $\mathfrak R_i$ \emph{in} $\overline{\mathfrak R}$ bedeutet, zugleich den \emph{aus} $\mathfrak R_i$ \emph{in} $\overline{\mathfrak R}$ \emph{abgeleiteten Ring}. Denn aus $(0)=\mathfrak q_1\cdots\mathfrak q_r$ folgt durch Multiplikation mit $\overline{\mathfrak R}$ die Produktdarstellung: $(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$, wo somit die $\overline{\mathfrak q}_i$ wieder paarweise teilerfremd werden. Also ergibt sich eine Darstellung als direkte Summe für $\overline{\mathfrak R}$; und da die $i$-te Komponente dieser Darstellung durch
$
   \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r
$
gegeben ist, wird sie gleich dem Erweiterungsideal von $\mathfrak R_i$. Dieses Erweiterungsideal ist aber nach \S 1, 3 identisch mit dem aus $\mathfrak R_i$ in bezug auf $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$ gebildeten Erweiterungsring $\mathfrak R_i[\overline{\mathsf{P}}_i]$; es \emph{genügt also bei Erweiterungen die einzelnen Komponenten zu erweitern}. Dabei wird $\overline{\mathfrak R}_i$ im allgemeinen kein primärer Ring mehr sein.

4. \srcspaced{Primideale erster und zweiter Art.} Nach 1. wird der Restklassenring $\mathfrak R\,|\,\mathfrak p$ nach jedem vom Einheitsideal verschiedenen Primideal ein Körper; dieser besitzt einen zu $\mathsf{P}$ isomorphen Unterkörper $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$, da $\mathfrak p$ kein von Null verschiedenes Element aus $\mathsf{P}$ enthalten kann; es besteht also $(\mathsf{P})$ aus allen und nur den Klassen, die durch Elemente aus $\mathsf{P}$ repräsentiert werden können\srcfn{1)}{Vgl. die Anmerkung zu \S 1, 3 über den zweiten Isomorphiesatz.}. Es wird $\mathfrak R\,|\,\mathfrak p$ von endlichem Rang in bezug auf $(\mathsf{P})$, also endlicher algebraischer Erweiterungskörper. Je nachdem diese Erweiterung erster oder zweiter Art ist\srcfn{2)}{In bekannter \emph{Steinitz}scher Bezeichnung: eine algebraische Erweiterung heißt erster Art, wenn jedes Element Nullstelle einer Primfunktion ist, die in einem geeigneten Erweiterungskörper in lauter verschiedene Linearfaktoren zerfällt, sonst zweiter Art.}, soll $\mathfrak p$ als Primideal erster oder zweiter Art bezeichnet werden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 3. Vollständig reduzible Ringe.}
\end{center}\nopagebreak[4]

1. Der Ring $\mR$ heißt \emph{vollständig reduzibel}, wenn in der Produktdarstellung seines Nullideals (\S 2, 2) alle Primärkomponenten \emph{Primideale} werden; oder --- \NFolio{31}{90}was nach \S 2, 1. und 2. damit identisch ist --- wenn $\mR$ sich darstellen läßt als \emph{direkte Summe von endlich vielen Körpern}. Der vollständig reduzible Ring heißt \emph{vollständig reduzibel erster Art}, wenn \emph{alle} Primideale von \emph{erster Art} (\S 2, 4.); im entgegengesetzten Fall \emph{vollständig reduzibel zweiter Art}.

Ist $\mathsf{P}$ ein vollkommener Körper, so gibt es also nur vollständige Reduzibilität erster Art; insbesondere ist dies stets der Fall bei algebraisch-abgeschlossenem Körper. Im folgenden bedeute speziell $\overline{\mathsf{P}}$ den aus $\mathsf{P}$ abgeleiteten algebraisch-abgeschlossenen Körper; und $\bR$ sei gleich $\mR[\overline{\mathsf{P}}]$.

2. \srcspaced{Satz. Der Ring $\mR$ ist dann und nur dann vollständig reduzibel erster Art, wenn der Erweiterungsring $\bR=\mR[\overline{\mathsf{P}}]$ mit algebraisch-abgeschlossenem $\overline{\mathsf{P}}$ vollständig reduzibel (erster Art) ist.}

Der Beweis erfolgt in drei Schritten:

2 a. \srcspaced{Aus vollständiger Reduzibilität von $\bR$ --- allgemeiner irgendeines Erweiterungsringes --- folgt vollständige Reduzibilität (erster oder zweiter Art) von $\mR$.}\par Denn nach Voraussetzung gilt für das Nullideal von $\bR$ eine Darstellung als kleinstes gemeinsames Vielfaches von Primidealen:
$
        (\overline{0})=[\bp_1,\ldots,\bp_s]
$.
Durch Durchschnittsbildung kommt in $\mR$ als Darstellung des Nullideals:
$
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]]
$;
die Ideale $[\mR,\bp_i]$ sind aber nach \S 1, 3. Primideale.

2 b. \srcspaced{Aus vollständiger Reduzibilität erster Art von $\mR$ folgt vollständige Reduzibilität (erster Art) von $\bR$, allgemeiner vollständige Reduzibilität erster Art jedes Zwischenrings von $\mR$ und $\bR$.}

Da nach \S 2, 3. der Darstellung von $\mR$ als direkter Summe eine solche von $\bR$ entspricht, derart, daß jede Komponente $\bR_i$ Erweiterungsring $\mR_i[\overline{\mathsf{P}}_i]$ wird --- wo $\overline{\mathsf{P}}_i$ zu $\overline{\mathsf{P}}$ isomorpher Erweiterungskörper des zu $\mathsf{P}$ isomorphen Unterkörpers $\mathsf{P}_i$ der Komponente $\mR_i$ ist --- so genügt die Betrachtung der \emph{einzelnen} Komponente $\mR_i$. Es kann also ohne Beschränkung der Allgemeinheit angenommen werden, daß $\mR$ \emph{Körper}, und zwar \emph{endlicher Erweiterungskörper erster Art seines Unterkörpers} $\mathsf{P}$, ist. Somit wird $\mR$ erzeugt durch Adjunktion \emph{eines} primitiven Elementes (erster Art) zu $\mathsf{P}$; anders ausgedrückt: es wird $\mR$ \emph{isomorph dem Restklassenring} $\mathsf{P}[x]\,|\,f(x)$, wo $f(x)$ \emph{eine Primfunktion erster Art} in dem Polynombereich $\mathsf{P}[x]$ einer Unbestimmten $x$ bedeutet. Ist $\Omega$ ein Erweiterungskörper von $\mathsf{P}$, so wird $\Omega[x]\,|\,f(x)$ isomorph zu $\mR[\Omega]$; denn da beim Übergang von $\mathsf{P}[x]$ zu $\Omega[x]$ der Rang des Restklassenrings erhalten bleibt --- gleich dem Grad von $f(x)$ --- so handelt es sich genau um die in \S 1, 2. angegebene Konstruktion des Erweiterungsringes. In $\Omega[x]$ zerfällt $f(x)$ in paarweise teilerfremde Primfunktionen erster Art, deren jede ein Primideal in $\Omega[x]$ erzeugt; das heißt aber, daß $\Omega[x]\,|\,f(x)$ und damit \emph{wegen des Isomorphismus auch} $\mR[\Omega]$ \emph{vollständig reduzibel erster Art} wird. Da dies für jeden Erweiterungskörper $\Omega$, insbesondere auch für den algebraisch-abgeschlossenen $\overline{\mathsf{P}}$ gilt, ist damit 2 b. bewiesen.

2 c. \srcspaced{Ist $\mR$ vollständig reduzibel zweiter Art, so ist $\bR$ nicht vollständig reduzibel.}

Wie unter 2 b. genügt es, $\mR$ \emph{als Körper} und zwar als \emph{endlichen Erweiterungskörper zweiter Art} von $\mathsf{P}$ anzunehmen. Es ist zu zeigen, daß in \NFolio{31}{91}der Darstellung von $\bR$ als direkte Summe primärer Ringe mindestens \emph{eine eigentlich primäre Komponente} auftritt. Dazu genügt der Nachweis eines von Null verschiedenen Elementes aus $\bR$, von dem eine Potenz verschwindet. Denn wenn $\bar\beta\ne0$, muß mindestens \emph{eine} Komponente $\bar\beta_\lambda\ne0$ sein; wenn $\bar\beta^\sigma=0$, muß $\bar\beta_\lambda^\sigma=0$ sein (\S 2, 2., Homomorphismus von $\bR$ zu $\bR_\lambda$); und also wird $\bR_\lambda$ kein Körper.

Sei $\gamma$ ein Element zweiter Art aus $\mR$, vom Exponenten $f\geqq 1$; sei
$
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
$
die Gleichung niedrigsten Grades, der $\gamma$ in bezug auf $\mathsf{P}$ genügt, wo $p$ die \protect\Example{6}Charakteristik von $\mathsf{P}$ bedeutet; die Elemente
$
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
$
aus $\mR$ sind also linear unabhängig in bezug auf $\mathsf{P}$ und bleiben folglich nach der Gleichheitsdefinition auch in $\bR$ linear unabhängig in bezug auf $\overline{\mathsf{P}}$. Setzt man daher
$
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k}
$,
so wird $G(\gamma)$ ein \emph{von Null verschiedenes} Element aus $\bR$; denn wegen $p>1$ und $f\geqq1$ wird $kp^{f-1}$ stets kleiner als $kp^f$; es kann also keine Abhängigkeit zwischen den in $G(\gamma)$ auftretenden Potenzen von $\gamma$ bestehen. Es wird aber $(G(\gamma))^p$ gleich $F(\gamma)$ und verschwindet somit; damit ist 2 c. bewiesen.

Aus 2 a. und 2 c. folgt, daß die vollständige Reduzibilität (erster Art) von $\bR$ die vollständige Reduzibilität erster Art von $\mR$ nach sich zieht; aus 2 b. folgt die Umkehrung; damit ist der \emph{Satz} unter 2. \emph{bewiesen}.

3. \srcspaced{Folgerung. Ist $\mR$ vollständig reduzibel erster Art, so wird $\bR$ direkte Summe von Ringen vom Range eins, also von zu $\overline{\mathsf{P}}$ isomorphen Körpern. Eine solche Zerlegung in Ringe vom Rang eins existiert schon in einem Ring $\mR[\Omega]$, wo $\Omega$ endlicher Erweiterungskörper von $\mathsf{P}$.}

Denn $\bR$ wird nach 2 b. direkte Summe von \emph{Körpern}, die als endliche Erweiterungen von zu $\overline{\mathsf{P}}$ isomorphen Unterkörpern (\S 2, 2.) --- wegen der algebraischen Abgeschlossenheit von $\overline{\mathsf{P}}$ --- mit diesen Unterkörpern identisch werden. Es kommt somit
\[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n
        \quad\hbox{mit}\quad e=\bar\varepsilon_1+\cdots+\bar\varepsilon_n;
\]
die Komponenten $\bar\varepsilon_\lambda$ von $e$ bilden zugleich eine (linear unabhängige) Modulbasis von $\bR$.

Werden die $\bar\varepsilon_\lambda$ nach \S 1, 2. als lineare Kombinationen der $\gamma$ aus $\mR$ mit Koeffizienten aus $\overline{\mathsf{P}}$ dargestellt, so bestimmt das System aller Koeffizienten einen \emph{endlichen} Erweiterungskörper $\Omega$ von $\mathsf{P}$; es gehören also die $\bar\varepsilon_\lambda$ zu $\mR[\Omega]$ und aus der \NFolio{31}{92}Eigenschaft der Modulbasis kommt:
$
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
$.
Es gilt somit schon in $\mR[\Omega]$ eine Zerlegung in Ringe vom Range eins, und in jedem Zwischenring von $\mR[\Omega]$ und $\bR$ entstehen die unzerlegbaren Komponenten als Erweiterungsringe von $\Omega\bar\varepsilon_\lambda$\srcfn{1)}{Man kann den kleinsten derartigen Erweiterungskörper $\Omega$ charakterisieren als Vereinigungskörper der durch die Komponenten $\mR_i=\mR\varepsilon_i$ von $\mR$ bestimmten \emph{Galois}schen Körper. Sei nämlich $f_i(x)$ nach 2 b. so gewählt, daß $\mathsf{P}[x]\,|\,f_i(x)$ jeweils zu der Komponente $\mR_i$ isomorph wird; sei $\Omega^{(i)}$ der in $\overline{\mathsf{P}}$ gelegene \emph{Galois}sche Erweiterungskörper, der zur Zerlegung von $f_i(x)$ in Linearfaktoren gerade hinreicht; und sei $\Omega$ der Vereinigungskörper aller $\Omega^{(i)}$. Der Zerfällung von $f_i(x)$ in Linearfaktoren entspricht eine Darstellung von $\Omega^{(i)}[x]\,|\,f_i(x)$ als direkte Summe von Körpern vom Rang eins; und zwar ist $\Omega^{(i)}$ der kleinste Erweiterungskörper, wo dies statthat. Somit gilt wegen der Isomorphie das gleiche für $\mR_i[\Omega^{(i)}\varepsilon_i]$ und damit für $\mR[\Omega]$.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 4. Matrizendarstellung,}\\
\textbf{Spuren und Diskriminanten bei Ringen endlichen Ranges.}
\end{center}\nopagebreak[4]

Die Voraussetzungen über den zugrunde liegenden Ring seien in diesem und dem nächsten Paragraphen etwas allgemeiner als bisher, um auch die Ordnungen in Zahl- und Funktionenkörpern zu umfassen. Es handelt sich um eine allgemeine und gleichmäßige Formulierung von im wesentlichen bekannten Dingen.

\emph{Voraussetzung:} $\mR$ sei Erweiterungsring eines Ringes $\Sigma$ ohne Nullteiler; das Einheitselement von $\mR$ sei schon in $\Sigma$ gelegen. Für jeden $\Sigma$-Modul aus $\mR$ --- also insbesondere für $\mR$ selbst --- existiere wenigstens eine endliche Modulbasis, die aus in bezug auf $\Sigma$ linear unabhängigen Elementen besteht. --- Neben $\alpha_1,\ldots,\alpha_s$ wird $\beta_1,\ldots,\beta_s$ dann und nur dann linear unabhängige Modulbasis desselben $\Sigma$-Moduls, wenn die Transformationsdeterminante eine Einheit aus $\Sigma$ ist.

Die Voraussetzung ist offenbar erfüllt für die bis jetzt betrachteten Ringe endlichen Ranges, wo $\Sigma$ zum Körper $\mathsf{P}$ wird. Sie ist ebenfalls erfüllt für die Ordnungen in Zahl- und Funktionenkörpern, wo $\Sigma$ der Ring der ganzen rationalen Zahlen, bzw. der Funktionalbereich wird\srcfn{2)}{Vergl. Idealtheorie, \S 3.}.

1. \srcspaced{Zu $\mR$ homomorphe Matrizenringe.} Sei $\alpha_1,\ldots,\alpha_s$ eine (linear unabhängige) $\Sigma$-Modulbasis des Ideals $\ma$, und $\gamma$ ein beliebiges Element aus $\mR$. Dann gehört auch $\gamma\alpha_i$ zu $\ma$, und es bestehen somit Gleichungen, mit Koeffizienten aus $\Sigma$\srcfn{3)}{Elemente aus $\Sigma$ werden mit lateinischen Buchstaben bezeichnet.}:
\[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\]
oder in Matrizenform, wenn jeweils $(\tau_1,\ldots,\tau_s)$ die aus diesen Elementen bestehende einzeilige Matrix bedeutet:
\[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\]

\emph{Durchläuft $\gamma$ alle Elemente aus $\mR$, so bildet die Gesamtheit der vermöge der Basis $\alpha_i$ zugeordneten Matrizen $C$ einen homomorphen Ring $R_\alpha$; es wird $R_\alpha$ isomorph dem Restklassenring $\mR\,|\,((0):\ma)$, wo $(0):\ma$ den Idealquotienten des Nullideals durch $\ma$ bedeutet.} \NFolio{31}{93}Denn die Differenz $\beta-\gamma$ ist offenbar $B-C$ zugeordnet; dasselbe gilt vom Produkt. Denn es kommt:
\[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\text{\hyperlink{de-p31-p93-n1}{\textsuperscript{1)}}}.
\]
\srcfntext{1)}{\hypertarget{de-p31-p93-n1}{}Die Schreibweise ist so angeordnet, daß sie erhalten bleibt bei nichtkommutativen Ringen $\mR$, für die $\Sigma$ als mit allen Elementen vertauschbar vorausgesetzt ist.}
Den Elementen $c$ aus $\Sigma$ sind insbesondere die Diagonalmatrizen $cE$ zugeordnet, wo $E$ die dem Einheitselement $e$ entsprechende Matrix $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$ bedeutet. Da ferner allen und nur den Elementen $\gamma$, für die $\gamma\ma$ gleich dem Nullideal wird, die Nullmatrix zugeordnet ist, so kommt der angegebene Isomorphismus.

\emph{Eine Basis $\bar\alpha$ von $\ma$ erzeugt einen zu $R_\alpha$ isomorphen und zwar äquivalenten Matrizenring $R_{\bar\alpha}=P^{-1}R_\alpha P$.} Sei $\bar\alpha_1,\ldots,\bar\alpha_s$ eine weitere (linear unabhängige) $\Sigma$-Modulbasis; also
$
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P
$,
wo die Determinante der Matrix $P$ eine Einheit aus $\Sigma$ wird. Somit kommt:
\[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar\alpha_1,\ldots,\bar\alpha_s)P^{-1}CP\text{\hyperlink{de-p31-p93-n1}{\textsuperscript{1)}}}\quad\hbox{oder}\quad R_{\bar\alpha}=P^{-1}R_\alpha P.
\]

2. \srcspaced{Idealklassen und Darstellungsklassen.} Zwei Ideale $\ma$ und $\mb$ aus $\mR$ gehören \emph{derselben Idealklasse} an, wenn sie --- \emph{aufgefaßt als} $\mR$\emph{-Moduln} --- \emph{isomorph} sind, wenn also ihre Elemente sich derartig eineindeutig zuordnen lassen, daß Differenz und Multiplikation mit demselben Element aus $\mR$ sich entsprechen, so daß aus $\alpha\simeq\beta$ stets $\gamma\alpha\simeq\gamma\beta$ folgt für beliebiges $\gamma$ aus $\mR$.

Zwei durch Matrizendarstellung nach 1. erzeugte Ringe $R_\alpha$ und $R_{\bar\alpha}$ gehören \emph{derselben Darstellungsklasse} an, wenn sie \emph{äquivalent} sind, wenn es also eine (unimodulare) Matrix $P$ gibt, so daß $R_{\bar\alpha}=P^{-1}R_\alpha P$ wird\srcfn{2)}{Die in speziellen Fällen erledigte Frage, ob \emph{jeder} homomorphe Matrizenring durch ein Ideal aus $\mR$ nach 1. zu erzeugen ist --- eventuell bei Zulassung linear abhängiger Basen --- wird hier nicht berührt. Die Darstellungsklassen bestehen nach Definition nur aus Matrizenringen, die durch Ideale aus $\mR$ nach 1. erzeugt sind.}.

\emph{Die Idealklassen und die Darstellungsklassen entsprechen sich eineindeutig.} In 1. war gezeigt, daß die verschiedenen Modulbasen ein und desselben Ideals Ringe $R_\alpha$, $R_{\bar\alpha}$ erzeugen, die derselben Darstellungsklasse angehören; weiter erzeugen aber auch verschiedene Ideale $\ma$, $\mb$ derselben Idealklasse Ringe derselben Darstellungsklasse. Denn sei $\beta_1,\ldots,\beta_s$ die vermöge des Isomorphismus der Basis $\alpha_1,\ldots,\alpha_s$ von $\ma$ zugeordnete Basis von $\mb$; dann entsprechen sich $\gamma\alpha_i$ und $\gamma\beta_i$ und ebenso $c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ und $c_{1i}\beta_1+\cdots+c_{si}\beta_s$; somit werden die Ringe $R_\alpha$ und $R_\beta$ identisch.

Gehören umgekehrt $R_\alpha$ und $R_{\bar\beta}$ derselben Darstellungsklasse an, wird also $R_{\bar\beta}=P^{-1}R_\alpha P$ --- wobei die $\alpha_i$ eine Basis von $\ma$, die $\bar\beta_i$ eine Basis von $\mb$ bilden --- so wird auch durch
$
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
$
eine Basis von $\mb$ gebildet, und es wird $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$. Ordnet man also jedem Element $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ aus $\ma$ das Element $\beta=c_1\beta_1+\cdots+c_s\beta_s$ aus $\mb$ zu, so ist die Zuordnung eineindeutig, und Summe und Differenz entsprechen sich. Aus $R_\alpha=R_\beta$ folgt aber weiter, daß $\gamma\alpha_i$ \NFolio{31}{94}und $\gamma\beta_i$ sich entsprechen, da sie sich durch dieselben Linearformen in den $\alpha_i$ bzw. $\beta_i$ ausdrücken lassen; somit entsprechen sich allgemein $\gamma\alpha$ und $\gamma\beta$; die Ideale $\ma$ und $\mb$ gehören derselben Idealklasse an. Als \emph{Hauptklasse} wird die Klasse des Einheitsideals bezeichnet; jede Basis von $\mR$ ergibt also als Darstellungsklasse die Hauptklasse.

3. \srcspaced{Spur eines Elementes bezüglich einer Klasse.} Sei $C$ die dem Element $\gamma$ aus $\mR$ in $R_\alpha$ zugeordnete Matrix; der Übergang von $R_\alpha$ zu $R_{\bar\alpha}$ zeigt, daß die Determinante $|C|$ und allgemeiner $|tE-C|$, wo $t$ eine Unbestimmte bedeutet, eine Invariante der Darstellungsklasse ist. Damit handelt es sich nach 2. zugleich um eine Invariante der Idealklasse, also um eine \emph{Klasseninvariante}, wie kurz gesagt werden soll. Es werden also die einzelnen Koeffizienten von $t$ in $|tE-C|$ Klasseninvarianten; insbesondere soll der Koeffizient von $(-t^{s-1})$ als \emph{Spur von $\gamma$ in bezug auf die Klasse} bezeichnet werden; in Zeichen: $S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$. Der von $t$ freie Koeffizient $\pm|C|$ wird als \emph{Norm} von $\gamma$ in bezug auf die Klasse bezeichnet.

\emph{Die Spuren $S_{(\ma)}(\gamma)$ in bezug auf eine feste Klasse $(\ma)$ bilden einen $\Sigma$-Modul, zu dem $\mR$ --- aufgefaßt als $\Sigma$-Modul --- homomorph wird.} Denn nach dem unter 1. bewiesenen Ringhomomorphismus von $\mR$ zu $R_\alpha$ kommt: $(\beta-\gamma)\sim(B-C)$ und $c\beta\sim cEB=cB$. Daraus folgt aber für die Spuren: $S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$ und $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$, also Moduleigenschaft und Homomorphismus.

\emph{Bemerkung: Ist $\mR$ ein Ring ohne Nullteiler, so ist die Spur eines Elementes unabhängig von der Klasse definiert; man kann also von Spur schlechthin reden; dasselbe gilt von der Norm.} Denn wenn es sich um Ringe ohne Nullteiler handelt, so ist jedes (vom Nullideal verschiedene) Ideal vom Range des Rings; somit wird jede Basis eines Ideals zugleich Basis des Einheitsideals im Quotientenkörper. Alle Spuren und Normen werden also zugleich im Quotientenkörper durch das Einheitsideal erzeugt und sind somit unabhängig von der Klasse in $\mR$.

4. \srcspaced{Diskriminante eines Ideals bezüglich einer Klasse.} Es wird sich nicht die Diskriminante selbst, sondern erst das daraus in $\Sigma$ abgeleitete Hauptideal als Invariante von Ideal und Klasse ergeben.

Denn seien $\varrho_1,\ldots,\varrho_r$ und $\bar\varrho_1,\ldots,\bar\varrho_r$ zwei (linear unabhängige) $\Sigma$-Modulbasen eines Ideals $\mathfrak r$ aus $\mR$. Die \emph{Determinanten} $|S_{(\ma)}(\varrho_i\varrho_k)|$ und $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ \emph{unterscheiden sich nur um das Quadrat einer Einheit aus} $\Sigma$ \emph{als Faktor}. Dies gilt nämlich für die beiden Determinanten $|(\varrho_i\varrho_k)|$ und $|(\bar\varrho_i\bar\varrho_k)|$, die sich um das Quadrat der Transformationsdeterminante zwischen $\varrho$ und $\bar\varrho$ unterscheiden. Wegen des unter 3. bewiesenen Modulhomomorphismus bestehen zwischen $S_{(\ma)}(\varrho_i\varrho_k)$ und $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ dieselben linearen Beziehungen wie zwischen $\varrho_i\varrho_k$ und $\bar\varrho_i\bar\varrho_k$; also nimmt wegen der kogredienten Transformation die Determinante den gleichen Faktor an.

Als bis auf das Quadrat einer Einheit bestimmte \emph{Diskriminante von $\mathfrak r$ bezüglich der Klasse $(\ma)$} wird jede Determinante $|S_{(\ma)}(\varrho_i\varrho_k)|$ bezeichnet; als \emph{Diskriminantenideal} das daraus in $\Sigma$ abgeleitete Hauptideal.

\emph{Bemerkung: Ist $\mR$ ein Ring ohne Nullteiler, so wird die Diskriminante eines Ideals unabhängig von der zugrundegelegten Klasse.}

Denn diese Unabhängigkeit ist nach 3. für jedes einzelne Element der Determinante erfüllt.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 5. Direkte Summen der Klassen.}
\end{center}\nopagebreak[4]

1. \srcspaced{Direkte Summe der Idealklasse oder Darstellungsklasse.} Ist das Ideal $\ma$ direkte Summe, $\ma=\mb+\mc$, so folgt aus dem Isomorphismus, daß \NFolio{31}{95}jedes Ideal $\bar\ma$ der Klasse direkte Summe wird, $\bar\ma=\bar\mb+\bar\mc$. Dabei wird jeweils $\bar\mb$ zu $\mb$ und $\bar\mc$ zu $\mc$ isomorph, die Ideale als $\mR$-Moduln aufgefaßt; man kann also von \emph{direkter Summe der Idealklasse} und von den \emph{Komponentenklassen} reden.

Ist ein Ring $R_\alpha$ einer Darstellungsklasse direkte Summe von Unterringen, die zugleich Ideale in $R_\alpha$ sind, so gilt das wegen des Isomorphismus für jeden Ring $R_{\bar\alpha}$ der Darstellungsklasse, und zwar werden die Komponenten äquivalente Ringe. Man kann also von \emph{direkter Summe der Darstellungsklasse} und von den \emph{Komponentenklassen} reden.

\emph{Der direkten Summe der Idealklasse entspricht die direkte Summe der Darstellungsklasse; in diesem Sinn soll von direkter Summe der Klasse gesprochen werden}\srcfn{1)}{Auf die Frage, inwieweit alle direkten Summen der Darstellungsklassen durch direkte Summen der Idealklassen erzeugt werden können, soll wieder nicht eingegangen werden.}. Sei $\beta_1,\ldots,\beta_l$ eine Basis von $\mb$ und $\gamma_1,\ldots,\gamma_m$ eine Basis von $\mc$; wegen der direkten Summe bilden dann die $\beta$ und $\gamma$ zusammen eine (linear unabhängige) Basis $\alpha$ von $\ma$. Ist $R_\alpha$ der vermöge dieser Basis erzeugte Matrizenring, so wird die einem beliebigen Element $\delta$ aus $\mR$ in $R_\alpha$ zugeordnete Matrix von der Form $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$. Definiert man daher als $R^{(\beta)}$ das System aller Matrizen $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$ und ist $R^{(\gamma)}$ entsprechend definiert, so ist zu zeigen, daß $R^{(\beta)}$ und $R^{(\gamma)}$ Unterringe von $R_\alpha$ bilden, und daß $R_\alpha$ \emph{direkte Summe dieser} wird; zugleich werden $R^{(\beta)}$ bzw. $R^{(\gamma)}$ zu den aus $\mb$ bzw. $\mc$ erzeugten Ringen $R_\beta$ und $R_\gamma$ \emph{isomorph}.

Denn $R^{(\beta)}$ entspricht durch Homomorphie allen solchen Elementen $\delta$ aus $\mR$, für die $\delta\mc$ verschwindet, die also dem Quotientenideal $(0):\mc$ angehören; wegen des Homomorphismus wird somit $R^{(\beta)}$ Ideal in $R_\alpha$, und das gleiche gilt für $R^{(\gamma)}$. Es wird $R_\alpha$ Summe dieser Ideale, und zwar direkte, da das Produkt $R^{(\beta)}R^{(\gamma)}$ der beiden Ringe verschwindet. Schließlich ergibt die Zuordnung der Matrix $D^{(\beta)}$ zu der $D^{(\beta)}$ und Nullen enthaltenden Matrix aus $R^{(\beta)}$ einen Isomorphismus zwischen $R^{(\beta)}$ und $R_\beta$; den Komponentenklassen $(\mb)$ und $(\mc)$ der Idealklasse von $\ma$ entsprechen in diesem Sinn die Komponentenklassen von $R_\alpha$.

2. \srcspaced{Verhalten von Spur und Diskriminante bei direkter Summe der Klassen.} Ist $\ma=\mb+\mc$ und legt man zur Bestimmung der Spur $S_{(\ma)}(\delta)$ die Matrix $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ zugrunde, so liest man daraus unter Berücksichtigung von 1. ab:

\emph{Die Spur eines Elementes, genommen in bezug auf eine Klasse, ist die Summe der Spuren, genommen in bezug auf die Komponentenklassen.}

Wegen des Verschwindens des Produktes $\mb\mc$ liest man weiter ab:

\emph{\NFolio{31}{96}Ist $\beta$ Element aus $\mb$, so wird $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$; die Spur von $\beta$ genommen in bezug auf die Klasse $(\ma)$ ist gleich der Spur genommen in bezug auf die Klasse $(\mb)$.}

Daraus folgt unter Berücksichtigung von \S 4, 4. weiter:

\emph{Das Diskriminantenideal des Komponentenideals $\mb$, genommen in bezug auf die Klasse $(\ma)$, ist gleich dem Diskriminantenideal von $\mb$, genommen in bezug auf die Komponentenklasse $(\mb)$.}

Und schließlich kommt:

\emph{Das Diskriminantenideal von $\ma$, genommen in bezug auf die Klasse $(\ma)$, ist gleich dem Produkt der Diskriminantenideale der Komponenten, genommen in bezug auf die Komponentenklassen.} Denn legt man sowohl zur Diskriminantenbildung wie zur Bildung der Spur die der direkten Summe entsprechende Basis der $\beta,\gamma$ zugrunde, so ist eine Basis des Diskriminantenideals von $\ma$, genommen in bezug auf $(\ma)$, gegeben durch
\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

3. \srcspaced{Übergang zu Erweiterungsringen.} Sei $\overline{\Sigma}$ ein Erweiterungsring ohne Nullteiler von $\Sigma$ derart, daß der Durchschnitt von $\mR$ und $\overline{\Sigma}$ durch $\Sigma$ gegeben ist; sei der durch Adjunktion von $\overline{\Sigma}$ entstandene Erweiterungsring $\bR=\mR[\overline{\Sigma}]$ wie in \S 1, 2. als Ring gleichen Ranges definiert.

\emph{Sind $\ma$ und $\mathfrak r$ Ideale in $\mR$ und $\bar\ma$ und $\bar{\mathfrak r}$ ihre Erweiterungsideale in $\bR$, so wird auch das Diskriminantenideal von $\bar{\mathfrak r}$, genommen in bezug auf $(\bar\ma)$, Erweiterungsideal in $\overline{\Sigma}$ des von $\mathfrak r$ in bezug auf $(\ma)$ genommenen.} Denn da jede Basis von $\ma$ oder $\mathfrak r$ auch $\overline{\Sigma}$-Modulbasis von $\bar\ma$ oder $\bar{\mathfrak r}$ ist, kann zur Diskriminantenkonstruktion von $\bar{\mathfrak r}$ in bezug auf $(\bar\ma)$ eine Basis von $\ma$ und $\mathfrak r$ zugrunde gelegt werden. Insbesondere wird also das Diskriminantenideal von $\bR$ in bezug auf die Hauptklasse $(\bR)$ Erweiterungsideal desjenigen von $\mR$ in bezug auf die Hauptklasse $(\mR)$; dieses so definierte Ideal in $\Sigma$, bzw. $\overline{\Sigma}$ soll kurz als das \emph{Diskriminantenideal des Ringes} bezeichnet werden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 6. Diskriminantenkriterium der vollständigen Reduzibilität erster Art.}
\end{center}\nopagebreak[4]

Von jetzt an sei $\mR$ \emph{wieder als Erweiterungsring eines Körpers} $\mathsf{P}$ \emph{vorausgesetzt} und $\overline{\mathsf{P}}$ sei \emph{Erweiterungskörper} von $\mathsf{P}$. Als notwendige und hinreichende Bedingung für vollständige Reduzibilität erster Art wird sich das Nichtverschwinden der Diskriminante ergeben. Nach \S 5, 3. läßt sich das Diskriminantenideal von $\mR$ vermöge des Erweiterungsringes $\bR=\mR[\overline{\mathsf{P}}]$ bestimmen; und zwar genügt es nach \S 5, 2., sich auf die primären Ringe zu beschränken, aus denen sich $\bR$ additiv zusammensetzt. Es sollen daher vorerst Diskriminantenideale primärer Ringe betrachtet werden.

1. \srcspaced{Spezielle $\mathsf{P}$-Modulbasen.} Sind $\ma$ und $\mt$ Ideale aus $\mR$ und ist $\ma$ \emph{teilbar durch} $\mt$, so läßt sich \emph{jede Basis} $\alpha_1,\ldots,\alpha_s$ \emph{von} $\ma$ durch Hinzufügung von Elementen $\tau_{s+1},\ldots,\tau_t$ \emph{zu einer} (linear unabhängigen) \emph{Modulbasis von} $\mt$ \emph{ergänzen}\srcfn{1)}{Die durch diese Basis vermittelte Matrizendarstellung eines beliebigen Elementes $\gamma$ wird dann von der Form $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$, und umgekehrt folgt aus einer solchen, durch $\mt$ vermittelten Matrizendarstellung die Existenz eines Vielfachen $\ma$ von $\mt$. Da bei vollständiger Reduzibilität die unzerlegbaren Komponenten kein vom Null- oder Einheitsideal verschiedenes Ideal besitzen, kann in der Darstellungsklasse dieser Komponentenideale eine solche Darstellung nicht auftreten. Nimmt man den in \S 5, 1. gegebenen Zusammenhang zwischen direkter Summe der Klassen hinzu, so \emph{kommt man auf die in der Literatur übliche Definition der vollständigen Reduzibilität}.}. Es ist das eine unmittelbare Folge des vorausgesetzten endlichen Ranges in bezug auf den Körper $\mathsf{P}$.

Es sei jetzt $\mR$ als \emph{primärer Ring vorausgesetzt}; sei $\mpideal$ das zum Nullideal gehörige Primideal, $\varrho$ der Exponent; also $\mpideal^{\varrho}=(0)$; $\mpideal^{\varrho-1}\ne(0)$. Dann ergibt sich eine spezielle $\mathsf{P}$-Modulbasis \NFolio{31}{97}von $\mR$, indem man sukzessive eine Basis von $\mpideal^{\varrho-1}$ zu einer solchen von $\mpideal^{\varrho-2}$ ergänzt, allgemein eine solche von $\mpideal^{\lambda}$ zu einer Basis von $\mpideal^{\lambda-1}$, wobei $\mR$ als $\mpideal^0$ zu zählen ist. Vermöge einer solchen Basis läßt sich zeigen:

Ist $\mR$ \emph{primärer Ring, so verschwindet die in bezug auf die Hauptklasse} (\S 4, 2.) \emph{genommene Spur jedes durch das zugehörige Primideal} $\mpideal$ \emph{teilbaren Elementes}. Sei nämlich $\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$ eine solche spezielle $\mathsf{P}$-Modulbasis mit $\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$. Aus $\pi\equiv0\;(\mpideal)$ folgt $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$; also enthält die $\pi$ vermöge dieser Basis zugeordnete Matrix in der Diagonale nur Nullen; die Spur von $\pi$ verschwindet.

2. \srcspaced{Diskriminantenideale primärer Ringe mit algebraisch-abgeschlossenem Unterring $\mathsf{P}$.} Ist das Nullideal von $\mR$ \emph{Primideal} und $\mathsf{P}$ algebraisch abgeschlossen, so wird $\mR$ vom Range eins, also mit $\mathsf{P}$ identisch (\S 3, 3.); das Einheitselement $e$ kann als Modulbasis genommen werden. Damit kommt aber: $S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$; das \emph{Diskriminantenideal wird gleich dem Einheitsideal}.

Es läßt sich weiter zeigen, daß das \emph{Diskriminantenideal eines eigentlich primären Rings} mit algebraisch abgeschlossenem Unterring $\mathsf{P}$ \emph{gleich dem Nullideal} wird. Legt man für $\mR$ die unter 1. gegebene spezielle Modulbasis zugrunde --- oder ergänzt man nur irgendeine Basis von $\mpideal$ zu einer Basis von $\mR$ ---, so wird $i_0$ gleich eins, da der Restklassenring $\mR\,|\,\mpideal$ ein Ring vom Rang eins wird; als $\pi_{0,1}$ kann etwa das Einheitselement $e$ genommen werden. Damit werden aber alle von $e^2$ verschiedenen Basisprodukte durch $\mpideal$ teilbar, und ihre in bezug auf die Hauptklasse genommene Spur verschwindet. Damit verschwindet aber auch die Diskriminante als mindestens zweireihige Determinante --- $\mR$ war als eigentlich primär vorausgesetzt, muß also mindestens ein von $e$ verschiedenes Basiselement besitzen ---, für die alle von $S_{(\mR)}(e^2)$ verschiedenen Elemente verschwinden.

3. \srcspaced{Satz. Der Ring $\mR$ von endlichem Rang in bezug auf einen Unterkörper $\mathsf{P}$ ist dann und nur dann vollständig reduzibel erster Art, wenn sein Diskriminantenideal das Einheitsideal in $\mathsf{P}$ ist --- m. a. W. wenn die bis auf das Quadrat einer Einheit bestimmte Diskriminante von Null verschieden ist.}

Die vollständige Reduzibilität erster Art ist nach dem Satz \S 3, 2. identisch damit, daß der Erweiterungsring $\bR=\mR[\overline{\mathsf{P}}]$ vollständig reduzibel ist, daß also dessen unzerlegbare Komponenten zu $\overline{\mathsf{P}}$ isomorphe Körper werden. Nach \S 5, 3. ist das Diskriminantenideal von $\mR$ und $\bR$ gleichzeitig Null- bzw. \NFolio{31}{98}Einheitsideal, und es wird das Diskriminantenideal von $\bR$ nach \S 5, 2. das Produkt der Diskriminantenideale der Komponenten, genommen in bezug auf diese Komponenten. Diese einzelnen Diskriminantenideale entstehen aber aus den unter 2. betrachteten --- wo die Komponenten als für sich betrachtete Ringe und nicht als Ideale von $\bR$ auftreten --- indem jeweils der zu $\overline{\mathsf{P}}$ isomorphe Körper $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$ durch $\overline{\mathsf{P}}$ selbst ersetzt wird. Daraus folgt, daß bei vollständiger Reduzibilität von $\bR$ das Diskriminantenideal von $\bR$ als Produkt von Einheitsidealen selbst das Einheitsideal wird, während, wenn $\bR$ nicht vollständig reduzibel, für mindestens eine Komponente das Diskriminantenideal gleich dem Nullideal wird, wodurch auch für das Diskriminantenideal von $\bR$ sich das Nullideal ergibt. Damit ist der Satz bewiesen.

4. \srcspaced{Darstellung von Spur, Norm und Diskriminante durch konjugierte Elemente im Fall der vollständigen Reduzibilität erster Art.} Sei nach \S 3, 3. bei vollständiger Reduzibilität erster Art $\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$ eine Darstellung als direkte Summe von Ringen vom Rang eins --- also von zu $\Omega$ isomorphen Körpern --- und sei $\Omega$ der kleinste Erweiterungskörper, in dem eine solche Darstellung möglich. Die $n$ Komponenten von $\mR$ sind dann gegeben durch $K_i\bar\varepsilon_i$, wo jeweils $K_i$ Unterkörper von $\Omega$ und wo $\mR$ homomorph zu $K_i$; es sollen Spur, Norm und Diskriminante (inbezug auf die Hauptklasse) durch \emph{Elemente aus} $K_i$ \emph{ausgedrückt} werden.

Legt man $\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ als Modulbasis zugrunde, so wird jedem Element $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$ die Matrix $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$ zugeordnet, wobei also $c_\lambda$ Element aus $K_\lambda$, wenn $\gamma$ Element aus $\mR$. Somit kommt: $S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$, unter $S(\gamma)$ die Spur, $N(\gamma)$ die Norm in bezug auf die Hauptklasse verstanden.

Bedeutet weiter $\alpha_1,\ldots,\alpha_n$ eine aus Elementen aus $\mR$ bestehende Modulbasis von $\mR$, so ist die Diskriminante $|S(\alpha_i\alpha_k)|$ durch Elemente aus allen $K_\lambda$ auszudrücken. Sei $\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$, also $\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$ und $S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$, so kommt
\[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2.
\]

Ist insbesondere $\mR$ \emph{selbst Körper}, also Erweiterungskörper erster Art des Unterkörpers $\mathsf{P}$, so geht der Homomorphismus von $\mR$ zu $K_i$ in einen \emph{Isomorphismus} über, wobei die Elemente aus $\mathsf{P}$ sich selbst entsprechen --- denn die Komponente von $\mathsf{P}$ ist gegeben durch $\mathsf{P}\bar\varepsilon_i$. Die $K_i$ werden somit --- da sie alle in dem gemeinsamen Umfassungskörper $\Omega$ gelegen sind --- in bezug auf $\mathsf{P}$ konjugierte Körper; und zwar sind die $n$ Isomorphismen alle unter sich verschieden, wie die obige Determinantendarstellung der von Null verschiedenen Diskriminante $|S(\alpha_i\alpha_k)|$ zeigt.

\emph{\NFolio{31}{99}Ist $\mR$ Körper, so ergibt also die Darstellung als direkte Summe in $K_1,\ldots,K_n$ die $n$ konjugierten, im Galoisschen Erweiterungskörper gelegenen und zu $\mR$ isomorphen Erweiterungskörper $n$-ten Grades über $\mathsf{P}$. Die Darstellung von \protect\Example{95}Spur, \protect\Example{68}Norm und Diskriminante geht in die bekannte Darstellung durch konjugierte Elemente über.} Dabei sei nochmals darauf hingewiesen, daß $\mR$ nur als zu den $K_i$ äquivalenter und nicht im Galoisschen Erweiterungskörper $\Omega$ gelegener Körper vorausgesetzt ist\srcfn{1)}{Vergl. hierzu letzte Anmerkung zu \S 1, 2.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 7. Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl-}\\
\textbf{oder Funktionenkörpers.}
\end{center}\nopagebreak[4]

1. Die in Betracht kommenden Zahl- und Funktionenkörper --- wobei es sich bei algebraischen Funktionen von mehr als einer Unbestimmten und bei ganzzahligen algebraischen Funktionen um Erweiterung des Funktionalbereichs handelt --- ordnen sich alle dem folgenden Körpertypus mit Festlegung der ganzen Elemente unter\srcfn{2)}{Idealtheorie, \S 3, 3. und 4.}:

Sei $\mH$ ein \emph{Hauptidealring ohne Nullteiler} und \emph{mit Einheitselement} (Ring der ganzen rationalen Zahlen, Polynombereich einer Unbestimmten mit Koeffizienten aus einem Körper, Funktionalbereich) und $\mathfrak{K}$ sein \emph{Quotientenkörper}; sei $\mL$ eine \emph{endliche Erweiterung erster Art} von $\mathfrak{K}$ und $\mS$ der \emph{Ring aller in bezug auf $\mH$ ganzen Größen} aus $\mL$\srcfn{3)}{Zur Definition der in bezug auf einen Ring ganzen Größen vergl. Idealtheorie, \S 1, 3.}. \emph{Jeder Unterring von $\mS$, der $\mH$ umfaßt, wird eine Ordnung genannt; $\mS$ selbst wird als Hauptordnung bezeichnet.}

Jeder $\mH$-Modul in $\mS$, insbesondere alle Ideale einer Ordnung und die Ordnung selbst, besitzen eine \emph{linear unabhängige Modulbasis} in bezug auf $\mH$\srcfn{4)}{Idealtheorie, \S 3, 1.}. Ist $\mL$ vom Grade $n$ in bezug auf $\mathfrak{K}$, so genügt es sich auf Ordnungen vom Range $n$ in bezug auf $\mH$ zu beschränken, da jede Ordnung von niedrigerem Rang durch Quotientenbildung einen Zwischenkörper von $\mathfrak{K}$ und $\mL$ von eben diesem Grad erzeugt, für den alle Voraussetzungen erhalten bleiben.

Jede \emph{Ordnung} $\mT$ ist also ein Ring, für den die \emph{allgemeineren Voraussetzungen} von \S 4 und \S 5 \emph{zutreffen}, und zwar ein Ring ohne Nullteiler; somit ist die \emph{Diskriminante} $D_\mT$ \emph{der Ordnung} bis auf das Quadrat einer Einheit aus $\mH$ als Faktor \emph{eindeutig definiert}. Diese Diskriminante ist zugleich bis auf eine Einheit aus $\mathfrak{K}$ als Faktor mit der Diskriminante des Körpers $\mL$, dieser aufgefaßt als $\mathfrak{K}$-Modul, identisch und somit \emph{von Null verschieden}, da $\mL$ als Erweiterung erster Art vorausgesetzt war (\S 6, 3.). Die Diskriminante läßt zugleich die in \S 6, 4. gegebene Darstellung durch das Determinantenquadrat konjugierter Basiselemente zu.

Die Idealtheorie in $\mT$ ist gegeben durch den Satz\srcfn{5)}{Idealtheorie, \S 7, 3.}: \emph{In $\mT$ läßt sich jedes vom Nullideal verschiedene Ideal eindeutig darstellen als Produkt von endlich vielen paarweise teilerfremden Primäridealen, deren zugehörige Primideale keinen vom Einheitsideal verschiedenen echten Teiler besitzen.}

2. \srcspaced{Übergang von der Ordnung zu den Ringen endlichen Ranges in bezug auf einen Körper.} Sei $p$ eine Primgröße aus $\mH$, also das aus $p$ in $\mH$ abgeleitete Hauptideal ein von Null- und \NFolio{31}{100}Einheitsideal verschiedenes Primideal $\mH p$ aus $\mH$; bezeichne entsprechend $\mT p$ das aus $p$ in $\mT$ abgeleitete Hauptideal\srcfn{1)}{Diese Bezeichnung der Hauptideale wird von jetzt an gewählt, um zugleich den Ring anzugeben, in dem sie betrachtet werden.}. \emph{Der Restklassenring $\mR=\mT\,|\,\mT p$ wird ein Ring vom Range $n$ in bezug auf einen zu dem Körper $\mH\,|\,\mH p$ isomorphen Unterkörper $\mathsf{P}$; es wird $\mT$ homomorph zu $\mT\,|\,\mT p$.}
Die Homomorphie $\mT\sim\mT\,|\,\mT p$ gilt allgemein für jeden Restklassenring; daß $\mR$ einen zu $\mH\,|\,\mH p$ isomorphen Unterkörper $\mathsf{P}$ enthält, folgt aus dem zweiten Isomorphiesatz\srcfn{2)}{Vergl. letzte Anmerkung zu \S 1.}; denn der Unterring $(\mH,\mT p)\,|\,\mT p$ wird isomorph zu $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$.
Schließlich wird $\mR$ auch vom Range $n$ in bezug auf $\mathsf{P}$. Denn sei etwa $\alpha_1,\ldots,\alpha_n$ eine linear unabhängige Modulbasis von $\mT$ in bezug auf $\mH$ und seien $(\alpha_1),\ldots,(\alpha_n)$ die durch die Elemente $\alpha_i$ bestimmten Restklassen nach $\mT p$. Dann entsteht jede in bezug auf $\mathsf{P}$ lineare Abhängigkeit zwischen den $(\alpha_i)$ durch den Homomorphismus aus einer Kongruenz:
$c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$, also aus einer Relation: $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$, wo $\gamma$ Element aus $\mT$. Aus der Darstellbarkeit von $\gamma$ durch die Basis der $\alpha_i$ und aus der Eindeutigkeit dieser Darstellung folgt aber, daß jedes $c_i$ durch $p$ teilbar wird, daß also das Element $(c_i)$ aus $\mathsf{P}$ verschwindet, womit die Linearunabhängigkeit der $(\alpha_i)$ in bezug auf $\mathsf{P}$ gezeigt ist.

\emph{Durch den Homomorphismus geht die Diskriminante $D_\mT$ von $\mT$ in die Diskriminante von $\mR$ über, die Idealzerlegung von $\mT p$ in die Zerlegung des Nullideals von $\mR$.} Denn wegen der eben bewiesenen Linearunabhängigkeit der $(\alpha_i)$ kann die Diskriminante von $\mR$ vermöge dieser Basis und als $|S((\alpha_i)(\alpha_k))|$ gebildet werden, entsteht also vermöge des Homomorphismus aus der vermöge der Basis der $\alpha_i$ gebildeten Diskriminante $|S(\alpha_i\alpha_k)|$ von $\mT$. Zur Definition der Spur ist dabei die Matrizendarstellung zugrunde gelegt und nicht die für $\mT$, nicht aber notwendig für $\mR$ gültige Darstellung durch konjugierte Elemente; die Spur und damit die Diskriminante entsteht also durch Ringverknüpfungen aus Ringelementen.

Ist $\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ die Darstellung von $\mT p$ in $\mT$, so geht diese durch den Homomorphismus über in $(0)=[(\mq_1),\ldots,(\mq_r)]$ in $\mR$. Dabei wird nach dem ersten Isomorphiesatz\srcfn{3)}{Vergl. Idealtheorie, \S 4, 3 und \S 6 (nach Satz II).} $\mR\,|\,(\mq_i)$ isomorph zu $\mT\,|\,\mq_i$; es sind also gleichzeitig $\mq_i$ und $(\mq_i)$ eigentliche Primärideale oder Primideale; wegen des Homomorphismus sind die $(\mq_i)$ paarweise teilerfremd.

3. \srcspaced{Diskriminantensatz.} \emph{Eine Primgröße $p$ aus $\mH$ geht dann und nur dann in der Diskriminante $D_\mT$ einer Ordnung $\mT$ auf, wenn in der Zerlegung des Hauptideals $\mT p$ in paarweise teilerfremde Primärkomponenten aus $\mT$ mindestens eine eigentliche Primärkomponente oder mindestens ein Primideal zweiter Art auftritt}\srcfn{4)}{Ein Beispiel für das Auftreten von Primidealen zweiter Art ist das folgende: Sei $\mH$ der aus allen Polynomen in $x$ mit ganzen rationalen Zahlkoeffizienten abgeleitete Funktionalbereich, $\mathfrak{K}$ der Quotientenkörper und $\mL$ der durch Adjunktion von $\sqrt{x}$ entstehende Erweiterungskörper. Betrachtet wird die Ordnung $\mT$ mit der Modulbasis $1,\sqrt{x}$ in bezug auf $\mH$ (es handelt sich, wie die Substitution $x=y^2$ zeigt, um die Hauptordnung). Die Diskriminante ergibt sich zu $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$; das Hauptideal $\mT2$ bleibt Primideal in $\mT$, aber zweiter Art. Denn die Ordnung $\mT$ ist --- wegen der Modulbasis $1,\sqrt{x}$ --- isomorph dem Restklassenring $\mH[t]\,|\,t^2-x$, wo $t$ eine neue Unbestimmte bedeutet; damit aber wird $\mT\,|\,\mT2=\mR$ isomorph zu $\mathsf{P}[t]\,|\,t^2-x$, wo $\mathsf{P}$ den Körper aller rationalen Funktionen von $x$ und der im Funktionalbereich auftretenden Unbestimmten $u$ mit Koeffizienten modulo 2 bedeutet. Da $t^2-x$ Primfunktion in $\mathsf{P}[t]$ und zwar Primfunktion zweiter Art ist, wird $\mR$ Körper und zwar Erweiterungskörper zweiter Art von $\mathsf{P}$; somit wird $\mT2$ Primideal zweiter Art; dagegen wird $\mT x=(\mT\sqrt{x})^2$ eigentlich primär.\par Daß $\mR$ durch Adjunktion \emph{eines} Elementes zu $\mathsf{P}$ erzeugt wird, trifft im allgemeinen nicht zu; man braucht nur die eine Unbestimmte $x$ durch $x$ und $y$ zu ersetzen, um in der aus $1,\sqrt{x},\sqrt{y},\sqrt{xy}$ abgeleiteten Ordnung --- die wieder die Hauptordnung wird --- das Hauptideal $\mT2$ als Primideal zweiter Art zu erkennen, für das $\mR$ erst durch Adjunktion von zwei Elementen zu $\mathsf{P}$ erzeugt wird (vergl. zu den Beispielen \emph{Ostrowski}, a. a. O.).}.

\emph{\NFolio{31}{101}Ist der Restklassenkörper $\mH\,|\,\mH p$ ein vollkommener Körper, so besitzt also jede in $D_\mT$ aufgehende Primgröße $p$ (und nur diese) mindestens eine eigentliche Primärkomponente. Ist $\mH\,|\,\mH p$ vollkommen und wird für $\mT$ die Hauptordnung $\mS$ gewählt, so geht also $p$ dann und nur dann in der Diskriminante auf, wenn es mindestens durch das Quadrat eines Primideals aus $\mS$ teilbar ist.}

Denn wegen des Entsprechens der Idealzerlegung des Hauptideals $\mT p$ in $\mT$ und des Nullideals in $\mR=\mT\,|\,\mT p$ (vgl. 2.) bedeutet das Auftreten einer eigentlichen Primärkomponente oder eines Primideals zweiter Art von $\mT p$, daß $\mR$ \emph{nicht} vollständig reduzibel erster Art ist. Das ist aber nach dem Satz \S 6, 3. dann und nur dann der Fall, wenn die Diskriminante von $\mR$ verschwindet, was wegen des Homomorphismus nach 2. die Teilbarkeit von $D_\mT$ durch $p$ aussagt.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 8. Der Diskriminantensatz für die Ordnungen von Relativkörpern.}
\end{center}\nopagebreak[4]

Legt man statt des Hauptidealrings $\mH$ schon als \emph{Ausgangsring die Hauptordnung eines Zahl- oder Funktionenkörpers zugrunde} --- allgemeiner einen \emph{Multiplikationsring}\srcfn{1)}{Die kurze Bezeichnung \,\glqq{}Multiplikationsring\grqq{} entnehme ich der Note von \emph{W. Krull}: Über Multiplikationsringe. Heidelberger Berichte, 1925, 5. Abhandlung, Nr. 3. \emph{Krull} bezeichnet allerdings die hier auftretenden Ringe ohne Nullteiler als \,\glqq{}reguläre Multiplikationsringe\grqq{}.}, d. h. einen Ring, in dem die Idealtheorie der Hauptordnung gilt --- so tritt an Stelle der Diskriminante $D_\mT$ das \emph{Diskriminantenideal} von $\mT$ in bezug auf $\mH$\srcfn{2)}{In der Literatur tritt im Fall der \,\glqq{}Relativzahlkörper\grqq{} nur das Diskriminantenideal der Hauptordnung auf, die \,\glqq{}Relativdiskriminante\grqq{}. Vergl. \emph{Hilbert}, Zahlbericht, \S 14 und \emph{Hecke}, Theorie der algebraischen Zahlen, \S 38.}; der Diskriminantensatz überträgt sich vollständig vermöge der folgenden Überlegungen.

1. Sei $\mH$ ein \emph{Multiplikationsring}, also ein Ring ohne Nullteiler und mit Einheitselement, in dem jedes von Null- und Einheitsideal verschiedene Ideal sich eindeutig als Potenzprodukt von Primidealen darstellen läßt, und wo diese Primideale keinen vom Einheitsideal verschiedenen echten Teiler besitzen\srcfn{3)}{Zur Axiomatik der Multiplikationsringe vergl. Idealtheorie, etwa Einleitung.}. Seien weiter $\mathfrak{K},\mL,\mS,\mT$ wie unter \S 7, 1. definiert; dann gilt in $\mT$ die unter \S 7, 1. angegebene Idealtheorie\srcfn{4)}{Idealtheorie, \S 3, 2. und \S 7, 3.}.

Besitzt insbesondere ein \emph{Multiplikationsring} $\mH$ nur \emph{ein} vom Null- und Einheitsideal verschiedenes \emph{Primideal}, so wird $\mH$ \emph{Hauptidealring}. \NFolio{31}{102}Denn sei $\mpideal$ dieses Primideal; sei $p\equiv0\;(\mpideal)$, $\not\equiv0\;(\mpideal^2)$. Da nach Voraussetzung jedes vom Null- und Einheitsideal verschiedene Ideal eine Potenz von $\mpideal$ wird, gilt dies insbesondere für das Hauptideal $\mH p$. Somit wird wegen $p\not\equiv0\;(\mpideal^2)$ notwendig $\mH p$ gleich $\mpideal$, und damit auch jede Potenz von $\mpideal$ Hauptideal; ebenso sind Null- und Einheitsideal Hauptideale.

2. \srcspaced{Spur und Diskriminantenideal.} Die Spur jedes Elementes $\gamma$ aus $\mT$ ist \emph{definiert als Spur von $\gamma$ aus $\mL$}, wobei $\mL$ \emph{aufgefaßt ist als} $\mathfrak{K}$\emph{-Modul}; jedes System von $n$ in bezug auf $\mathfrak{K}$ linear unabhängigen Elementen aus $\mL$ kann somit als Basis zur Erzeugung einer die Spur definierenden Matrizendarstellung gewählt werden. Ist $\alpha_1,\ldots,\alpha_n$ ein solches System, so wird --- da $\mL$ als Erweiterung erster Art vorausgesetzt --- $|S(\alpha_i\alpha_k)|$ ein von Null verschiedenes Element aus $\mathfrak{K}$, und zwar das Determinantenquadrat der konjugierten Basiselemente (\S 6, 4.). Aus der ganzen Abgeschlossenheit von $\mH$ in $\mathfrak{K}$\srcfn{1)}{Idealtheorie, \S 9, 7.} folgt daraus, daß $|S(\alpha_i\alpha_k)|$ Element aus $\mH$, sobald alle $\alpha$ zu $\mS$ gehören.

\emph{Diskriminantenideal:} Es durchlaufe $\tau_1,\ldots,\tau_n$ alle Systeme von je $n$ Elementen aus $\mT$; zu jedem System sei die Determinante $|S(\tau_i\tau_k)|$ gebildet, die also Element aus $\mH$ wird, und zwar von Null verschieden, sobald die $\tau$ linear unabhängig. Das \emph{aus der Gesamtheit dieser Determinanten in} $\mH$ \emph{abgeleitete Ideal} wird als das \emph{Diskriminantenideal der Ordnung} $\mT$ \emph{in bezug auf} $\mH$ bezeichnet; es wird also vom Nullideal verschieden.

Bedeutet ferner $\beta_1,\ldots,\beta_m$ mit $m\geqq n$ eine (stets existierende)\srcfn{2)}{Idealtheorie, \S 9. und \S 3, 1.} $\mH$-Modulbasis von $\mT$, so ergeben die endlich vielen Determinanten, die je $n$ Elementen $\beta$ entsprechen, eine Idealbasis des Diskriminantenideals. Das folgt aus der Modulhomomorphie von $\mT$ zum System der Spuren aus $\mT$ (\S 4, 3.). Denn die aus den Produkten $\tau_i\tau_k$ gebildeten Determinanten $|(\tau_i\tau_k)|$ sind linear, mit Koeffizienten aus $\mH$, darstellbar durch die endlich vielen Determinanten $|(\beta_i\beta_k)|$, die je $n$ Elementen $\beta$ entsprechen; also gilt das gleiche für die $|S(\tau_i\tau_k)|$ in bezug auf die $|S(\beta_i\beta_k)|$. Besitzt insbesondere die Ordnung eine linear unabhängige Modulbasis $\alpha_1,\ldots,\alpha_n$, so kann die Determinante $|S(\alpha_i\alpha_k)|$ als Basis des Diskriminantenideals genommen werden; die Definition deckt sich mit der in \S 7, 1.

3. \srcspaced{Übergang zum Quotientenring}\srcfn{3)}{Für die Beweise aller angeführten Sätze dieser Nummer vergl. \emph{H. Grell} (in der \hyperlink{de-p31-p83-n6}{Anmerkung~\textsuperscript{6)}, S. 83} zitierten Arbeit).}. Ist $\ma$ ein beliebiges Ideal aus $\mT$, so ist der Quotientenring $\mT_\ma$ definiert als Gesamtheit der Elemente des Quotientenkörpers $\mL$ von $\mT$, die ein zu $\ma$ primes Element aus $\mT$ im Nenner haben\srcfn{4)}{Da die Primideale aus $\mT$ keinen vom Einheitsideal verschiedenen echten Teiler besitzen, wird hier prim mit teilerfremd --- im Idealsinn --- identisch.}. Der Ring $\mT_\ma$ besitzt außer Null- und Einheitsideal keine weiteren Primideale als die Erweiterungsideale der zu $\ma$ gehörigen Primideale. Es besteht eineindeutiges Entsprechen und Isomorphismus der Restklassenringe zwischen allen --- vom Null- und \NFolio{31}{103}Einheitsideal verschiedenen --- Idealen aus $\mT_\ma$ und denjenigen Idealen aus $\mT$, deren zugehörige Primideale unter den zu $\ma$ gehörigen enthalten sind; außerdem entsprechen Null- und Einheitsideal sich eineindeutig.

Dieselben Überlegungen gelten für den Multiplikationsring $\mH$. Ist insbesondere $\mpideal$ ein Primideal, so besitzt $\mH_\mpideal$ nur \emph{ein} von Null- und Einheitsideal verschiedenes Primideal; wegen des Isomorphismus der Restklassenringe ist mit $\mH$ auch $\mH_\mpideal$ Multiplikationsring, und nach 1. wird somit $\mH_\mpideal$ \emph{Hauptidealring}; die Basis des aus $\mpideal$ abgeleiteten Primideals wird eine Primgröße $p$ aus $\mH_\mpideal$. Das Erweiterungsideal eines beliebigen Ideals $\mc$ aus $\mH$ wird erzeugt durch die zu $\mpideal$ gehörige Primärkomponente von $\mc$, wird also gleich $(p)^\varrho$ oder dem Einheitsideal, je nachdem $\mpideal$ in $\mc$ aufgeht --- und zwar zur $\varrho$-ten Potenz --- oder nicht aufgeht. Daraus folgt noch: Stimmen die Erweiterungen zweier Ideale $\mb$ und $\mc$ aus $\mH$ in \emph{allen Quotientenringen} $\mH_\mpideal$ \emph{überein}, so sind $\mb$ und $\mc$ \emph{identisch}; denn sie sind durch dieselben Primideale $\mpideal$ und zur gleichen Potenz teilbar.

4. \srcspaced{Das Diskriminantenideal beim Übergang zum Quotientenring.} Sei $\mpideal$ ein Primideal aus $\mH$ und bezeichne $\mP=\mT\mpideal$ das Erweiterungsideal in $\mT$. \emph{Der Quotientenring $\mT_\mP$ besitzt eine aus linear unabhängigen Elementen bestehende Modulbasis in bezug auf den Hauptidealring $\mH_\mpideal$}; zugleich ist $\mT_\mP$ eine endliche $\mH_\mpideal$-Ordnung in dem Erweiterungskörper $\mL$ des Quotientenkörpers $\mathfrak{K}$ von $\mH_\mpideal$\srcfn{1)}{Zum Beweis vergl. \emph{H. Grell}.}. Somit ist in $\mT_\mP$ in bezug auf $\mH_\mpideal$ der \emph{Diskriminantensatz} (\S 7, 3.) \emph{erfüllt}.

Die Diskriminante $D_{\mT_\mP}$ bildet dabei eine Basis des in $\mH_\mpideal$ genommenen Erweiterungsideals des Diskriminantenideals von $\mT$ in bezug auf $\mH$. Man nehme nämlich, was immer möglich, als $\mH_\mpideal$-Modulbasis von $\mT_\mP$ Elemente $\alpha_1,\ldots,\alpha_n$ aus $\mT$; dann gehört $|S(\alpha_i \alpha_k)|$ zum Diskriminantenideal, und nach 2. wird jede Determinante $|S(\tau_i\tau_k)|$ in $\mH_\mpideal$ durch $|S(\alpha_i\alpha_k)|$ teilbar\srcfn{2)}{Hieraus ergibt sich --- wenn $\mH$ die Hauptordnung eines algebraischen Zahlkörpers --- die Übereinstimmung mit der von \emph{Hilbert} definierten Relativdiskriminante (die mit der von \emph{Hecke} definierten bekanntlich übereinstimmt). Bedeutet nämlich $\omega_1,\ldots,\omega_m$ eine $\mH$-Modulbasis der Hauptordnung des Relativkörpers --- \emph{Hilbert} wählt insbesondere eine Modulbasis in bezug auf den Ring der ganzen rationalen Zahlen --- so bilde man nach \emph{Hilbert} alle Determinanten aus je $n$ Basiselementen und ihren Konjugierten; die \,\glqq{}Relativdiskriminante\grqq{} ist das aus dem Produkt je zwei (gleicher oder verschiedener) dieser Determinanten in $\mH$ abgeleitete Ideal.\par Somit geht die Relativdiskriminante in $\mH_\mpideal$ über in das Determinantenquadrat der Basis $\alpha_1,\ldots,\alpha_n$ und ihrer konjugierten Elemente, also in $|S(\alpha_i\alpha_k)|$. Es stimmen also die Erweiterungen von Relativdiskriminante und Diskriminantenideal (der Relativhauptordnung) in allen Quotientenringen $\mH_\mpideal$ überein; die beiden Ideale werden nach 3. Schluß identisch.}.

5. \srcspaced{Allgemeiner Diskriminantensatz.} \emph{Ein Primideal $\mpideal$ aus einem Multiplikationsring $\mH$ geht dann und nur dann in dem Diskriminantenideal einer Ordnung in bezug auf $\mH$ auf, wenn in der Idealzerlegung von $\mT\mpideal$ in paarweise teilerfremde Primärkomponenten aus $\mT$ mindestens eine eigentliche Primärkomponente oder mindestens ein Primideal zweiter Art auftritt.}

Aus 3. und 4. folgt, daß ein Primideal $\mpideal$ aus $\mH$ dann und nur dann in dem Diskriminantenideal von $\mT$ aufgeht, wenn $p$ aus $\mH_\mpideal$ in der Diskriminante $D_{\mT_\mP}$ aufgeht. Das ist aber identisch damit, daß \NFolio{31}{104}der Restklassenring $\mT_\mP\,|\,\mT_\mP p$ nicht vollständig reduzibel erster Art ist; da nach 3. dieser Restklassenring isomorph ist zu $\mT\,|\,\mT\mpideal$, ist damit der allgemeine Diskriminantensatz bewiesen.

Als Spezialisierung auf Relativdiskriminanten von Zahlkörpern kommt:
\emph{Ein Primideal $\mpideal$ der Hauptordnung eines Zahlkörpers geht dann und nur dann in der Relativdiskriminante eines Erweiterungskörpers auf, wenn $\mpideal$ in der Hauptordnung des Erweiterungskörpers durch das Quadrat eines Primideals teilbar wird.}

Göttingen, 30. März 1926.

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{13}

\PaperStart{33}{1930}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}\NFolio{33}{71}
\setcounter{footnote}{0}

\relax
\emph{Atti, Bologna 1928, II (1930), S. 71--73.}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
\textsc{Emmy Noether} (Göttingen - Germania)\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
HYPERKOMPLEXE GRÖSSEN UND DARSTELLUNGSTHEORIE\\
IN ARITHMETISCHER AUFFASSUNG\footnote{Eine ausführliche Darstellung wird in der Math. Zeitschr. erscheinen, wo in einer Fortsetzung auch auf nichtkommutative Galoissche Theorie eingegangen werden wird. Vgl. auch für \guillemotleft Zerfällungskörper\guillemotright: R. \textsc{Brauer} u. E. \textsc{Noether}, Ber. Berl. Ak. 1927 und für allgemeine Struktursätze den Vortrag von G. \textsc{Köthe} in diesen Atti.}
\end{center}

Ich möchte Ihnen zeigen, wie sich die \protect\Example{8}Darstellungstheorie --- insbesondere also die Darstellung der Gruppen --- auffassen lässt als eine Theorie der Modul- und Idealklassen; und wie diese letzteren sich wieder einem verallgemeinerten Gruppenbegriff unterordnen, den Gruppen mit Operatoren\footnote{Die Gruppen mit Operatoren gehen auf W. \textsc{Krull} (Math. Zeitschr. 23) und O. \textsc{Schmidt} (Math. Zeitschr. 29) zurück. Auch die hier gebrachte Behandlung des Problems der Reduktion einer gegebenen Darstellung rührt --- in der Beschränkung auf kommutative Darstellungskörper --- von W. \textsc{Krull} her (Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926).}.

Unter der \emph{Darstellung einer Gruppe} --- in einem vorgegebenen Körper $P$ --- versteht man bekanntlich das Folgende: Den Elementen $a,b,....$ der Gruppe $\mathfrak{G}$ werden Matrizen $A,B,....$ mit Koeffizienten aus $P$ zugeordnet, derart dass dem Produkt $ab$ das Produkt $AB$ entspricht; das System der Matrizen wird ein homomorphes Bild der Gruppe. Mit dieser Darstellung ist zugleich eine Darstellung des \guillemotleft \protect\Example{39}Gruppenrings\guillemotright{} gegeben, der aus allen \guillemotleft Gruppenzahlen\guillemotright, d. h. allen linearen Verbindungen $a\alpha+b\beta+....+c\gamma$ besteht, wo $a,b,....,c$ alle Kombinationen von je endlich vielen Gruppenelementen, $\alpha,\beta,....,\gamma$ entsprechend von je endlich vielen Elementen aus $P$ durchlaufen (wobei die $a,b,....,c$ als linear unabhängig betrachtet werden und die Multiplikation durch Gruppenmultiplikation und Rechengesetze definiert ist). Die Darstellung des Gruppenrings wird zugleich homomorph inbezug auf Addition; die Darstellung der Gruppen ordnet sich so dem allgemeinen Problem der \emph{Darstellung der Ringe} unter, wobei Homomorphie inbezug auf Addition und Multiplikation verlangt wird.

Zwei Probleme sind hier wesentlich: das erste ist das der \emph{Reduktion} einer \emph{gegebenen} Darstellung, und die Frage nach der Eindeutigkeit der dabei auftretenden irreduziblen Bestandteile; das zweite besteht in der Frage nach der \emph{Gesamtheit} der möglichen Darstellungen --- etwa nur der irreduzibeln --- eines gegebenen Ringes in einem gegebenen, nicht notwendig kommutativen \protect\Example{63}Körper.

Das \emph{erste Problem} ist das weitaus einfachere, was sich schon darin zeigt, dass über den darzustellenden Ring und über den --- im allgemeinen nichtkommutativen --- Darstellungskörper keinerlei spezielle Voraussetzungen nötig sind; die Tatsache, dass es sich bei der Darstellung um Matrizen eines festen Grades handelt, ergibt alle nötigen Endlichkeitsvoraussetzungen. Das Problem lässt sich vollständig behandeln vermöge der Theorie der Gruppen mit Operatoren, auf die ich daher kurz eingehen will:

Eine \NFolio{33}{72}Gruppe $\mathfrak{H}$ heisst eine \emph{Gruppe mit Operatorenbereich}, wenn zugleich ein System von Symbolen $\varTheta,H,....$ --- die Operatoren --- gegeben ist, derart dass die Verknüpfung $\varTheta(a),H(a),....$ für jedes $a$ aus $\mathfrak{H}$ eindeutig definiert ist und ein Element aus $\mathfrak{H}$ ergibt, und dass das distributive Gesetz erfüllt ist: $\varTheta(ab)=\varTheta(a)\varTheta(b)$. Zwei Gruppen mit gleichem Operatorenbereich heissen operatorisomorph, wenn sie isomorph im üblichen Sinn sind, und wenn ausserdem aus dem Entsprechen von $a$ und $\bar a$ auch dasjenige von $\varTheta(a)$ und $\varTheta(\bar a)$, $H(a)$ und $H(\bar a)....$ folgt. Werden dann als Untergruppen nur solche zugelassen, die selbst den Operatorenbereich gestatten (so dass eine Gruppe also einfach heisst, wenn sie keinen zulässigen echten Normalteiler ausser der Einheit besitzt), so bleibt der Jordan-Höldersche Satz von der \protect\Example{57}Kompositionsreihe bestehen in der Fassung: Besitzt eine Gruppe mit Operatorenbereich überhaupt eine Kompositionsreihe, so ist das System der Faktorgruppen im Sinn der Operatorisomorphie bis auf die Anordnung eindeutig bestimmt. Und unter derselben Voraussetzung gilt der Satz von der im Sinn der Operatorisomorphie eindeutigen Zerlegung in direkt \protect\Example{106}unzerlegbare Faktoren.

Der \emph{Zusammenhang mit dem Darstellungsproblem} ist dadurch gegeben, dass zu den \protect\Example{37}Gruppen mit Operatoren insbesondere Ideale und Moduln gehören, diese aufgefasst als Abelsche Gruppen gegenüber der Addition, während die Operatoren durch die Multiplikation mit den Ringelementen gegeben sind. Jede Darstellung aber wird durch einen Darstellungsmodul erzeugt, d. h. durch einen Modul inbezug auf Ring und Darstellungskörper. Genauer erzeugt jede Modulklasse, d. h. Klasse von unter sich operatorisomorphen Darstellungsmoduln, dieselbe Darstellung. Damit aber wird die Frage nach der Eindeutigkeit der Reduktion einer Darstellung durch den Kompositionsreihensatz und den Satz über das direkte Produkt beantwortet. Die Kompositionsreihe ergibt, angewandt auf den Darstellungsmodul, für jede Matrix eine Reduktion der Form:
\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\]
wobei die den Faktorgruppen entsprechenden Diagonalmatrizen eine \guillemotleft \protect\Example{53}irreduzible\guillemotright{} Darstellung erzeugen, d. h. nicht mehr selbst eine solche Reduktion zulassen.

Da \NFolio{33}{73}aber die Klassen dieser Faktorgruppen eindeutig bestimmt sind, gilt das gleiche von den Diagonaldarstellungen (eindeutig im Sinn der Aequivalenz von Darstellungen). Analog ergibt der Satz vom direkten Produkt die Eindeutigkeit des \guillemotleft Zerfallens\guillemotright{} in \guillemotleft unzerfällbare\guillemotright{} Bestandteile:
\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\]
wobei dann jedes $C_i$ sich noch nach dem Kompositionsreihensatz eindeutig reduzieren lässt.

Das \emph{zweite Problem} möchte ich skizzieren im Fall der Darstellung von \protect\Example{44}hyperkomplexen Systemen, allgemeiner von Ringen, die dem \guillemotleft Doppelkettensatz\guillemotright{} genügen. Das Resultat ist, dass jede irreduzible (einfache) Modulklasse Idealklasse ist, dass also die Kompositionsreihen aus (einseitigen) Idealen durch ihre Faktorgruppen schon alle irreduzibeln Darstellungen liefern. Und zwar genügen genauer die Kompositionsreihen im Restklassenring nach dem Radikal, welch letzterer ein \guillemotleft vollständig reduzibler\guillemotright{} Ring wird. Das Problem ist damit zurückgeführt auf die Strukturuntersuchung der vollständig reduzibeln Ringe; und damit erweist es sich als dem Problem entsprechend, die Darstellungen in den Automorphismenkörpern als Ausgangspunkt zu nehmen. Darunter ist das Folgende zu verstehen: Alle einfachen (Rechts) Ideale einer zweiseitig einfachen Komponente eines solchen Ringes gehören derselben Klasse an, besitzen also denselben Automorphismenring, der wegen der Einfachheit der Ideale zum Körper wird, zugleich Automorphismenring der einfachen Linksideale ist. Der einfache Ring selbst wird dem System aller Matrizen im Automorphismenkörper isomorph; und aus dieser Darstellung entspringen alle Darstellungen inbezug auf einen Unterkörper, also insbesondere inbezug auf den Koeffizientenbereich des hyperkomplexen Systems, indem man die Elemente des Automorphismenkörpers selbst durch zugeordnete Matrizen ersetzt. So wird hier der im Fall der hyperkomplexen Systeme bekannte Wedderburnsche Struktursatz durch den der allgemeinen Gruppentheorie entstammenden Begriff des Automorphismenkörpers neu gedeutet, und zugleich als Quelle der Darstellungstheorie der hyperkomplexen Systeme erkannt. Es entstehen die neuen Fragen der Galoisschen Theorie nichtkommutativer Körper, die eng mit der Frage der \guillemotleft Zerfällungskörper\guillemotright{} zusammenhängen. Zugleich ergibt sich ein Ausblick auf Struktursätze allgemeiner, nicht vollständig reduzibler Ringe vermöge der Automorphismenringe der unzerlegbaren Ideale. Die Gruppentheorie erweist sich, in ihrer Ausdehnung auf allgemeinste Gruppen mit Operatoren, auch hier wieder als ordnendes Prinzip.

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{13}

\PaperStart{35}{1929}{Über Maximalbereiche aus ganzzahligen Funktionen}\NFolio{35}{65}
\section*{35. Über Maximalbereiche aus ganzzahligen Funktionen.}

\begin{center}
Von Emmy Noether (Göttingen).\par
\emph{Rec. Soc. Math. Moscou 36 (1929), S. 65--72}
\end{center}

Die folgenden Untersuchungen berühren sich nahe mit dem \srcspaced{Hilbert}'schen Problem der relativ-ganzen Funktionen \hyperlink{de-p35-note-1}{\textsuperscript{1)}}; sie gehen auf eine gelegentliche Frage von E.\ \srcspaced{Hecke} zurück, der einen Spezialfall --- den er als Hilfssatz brauchte --- direkt rechnerisch erledigen konnte \hyperlink{de-p35-note-2}{\textsuperscript{2)}}.

Die Fragestellung ist die folgende: Unter einem \textit{Maximalbereich} aus ganzzahligen Funktionen in $x_1,\ldots,x_n$ --- Polynomen, Potenzreihen oder Quotienten solcher --- innerhalb eines gegebenen Bereiches $\mathfrak{Z}$ verstehe ich einen solchen, der sich durch Zufügung von ganzzahligen Nennern nicht mehr erweitern lässt, bei dem also aus der Zugehörigkeit von $a \cdot g(x)$ --- wo $g(x)$ in $\mathfrak{Z}$ --- stets die Zugehörigkeit von $g(x)$ folgt, unter $a$ eine von Null verschiedene ganze rationale Zahl verstanden. Durch jeden Integritätsbereich $\mathfrak{I}$ in $\mathfrak{Z}$ wird eindeutig ein \textit{maximaler} $\mathfrak{M}(\mathfrak{I})$ \textit{erzeugt}, der aus allen Funktionen $g(x)$ aus $\mathfrak{Z}$ besteht, für die es mindestens ein $a \neq 0$ gibt, so dass $a \cdot g(x)$ zu $\mathfrak{I}$ gehört.

Es handelt sich um die \textit{Frage, was sich über die Nenner $a$ dieses maximalen $\mathfrak{M}(\mathfrak{I})$ aussagen lässt, wenn der ursprüngliche Integritätsbereich $\mathfrak{I}$ ein endlicher war} --- d.\,h.\ aus allen ganzzahligen Polynomen endlich vieler Funktionen $f_1(x),\ldots,f_r(x)$ aus $\mathfrak{I}$ bestand. Dabei sollen für $\mathfrak{Z}$ \textit{alle} ganzzahligen Polynome oder Potenzreihen in $x_1,\ldots,x_n$ genommen werden, bezw. solche Quotienten, die keine andern als die in den $f(x)$ auftretenden Nenner und deren Potenzen enthalten.

Ich zeige --- unter der im Fall von Potenzreihen oder ihren Quotienten zusätzlichen Voraussetzung von nur \textit{algebraischen} Abhängigkeiten zwischen den $f(x)$ ---, dass \textit{die $a$ sich dann stets so wählen lassen, dass nur eine endliche Anzahl verschiedener Primzahlen in ihnen aufgehen}, diese allerdings im allgemeinen zu jeder Potenz.
Dies letztere ist unmittelbar klar: wenn $a\cdot g(x)$ zu $\mathfrak{I}$ gehört, aber $a^{\varrho-1}g(x)^{\varrho}$ für keinen Exponenten $\varrho$, so treten alle Potenzen $a^{\varrho}$ auf (z.\,B. $\mathfrak{I}=[2x]$; $x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$).
Die Frage nach der Beschränktheit lässt sich nur so fassen: Lässt sich ein, im allgemeinen unendliches, \protect\Example{22}Erzeugendensystem von $\mathfrak{M}(\mathfrak{I})$ angeben, derart dass in den zugehörigen Nennern die Exponenten der Primzahlen beschränkt bleiben? Diese Frage ist --- da es sich um endlich viele Primzahlen handelt --- nach bekannten Schlüssen \hyperlink{de-p35-note-3}{\textsuperscript{3)}} identisch mit derjenigen nach der Endlichkeit von $\mathfrak{M}(\mathfrak{I})$, also mit dem \srcspaced{Hilbert}'schen Problem der relativ-ganzen Funktionen in der ganzzahligen Fassung --- eine Frage, die ich mit den angewandten Methoden nicht entscheiden kann \hyperlink{de-p35-note-4}{\textsuperscript{4)}}.

Der Nachweis dafür, dass nur \textit{endlich} viele verschiedene Primzahlen $p$ in den Nennern $a$ aufgehen, beruht darauf, dass jedem solchen $p$ mindestens eine Relation modulo $p$ zwischen den $\mathfrak{I}$ erzeugenden $f(x)$ entspricht, eine Relation, die mit ganzzahligen Koeffizienten nicht identisch in $x$ erfüllt ist. Anders ausgedrückt: Bedeutet $\mathfrak{o}$ den ganzzahligen Polynombereich in Unbestimmten $u_1,\ldots,u_r$, so wird $\mathfrak{I}$ vermöge der Zuordnung $u_i \to f_i(x)$ homomorphes Bild von $\mathfrak{o}$; dieser Homomorphismus wird durch ein \NFolio{35}{66}Primideal $\mathfrak{a}$ aus $\mathfrak{o}$ vermittelt (d.\,h. $\mathfrak{I}$ wird isomorph dem Restklassenring $\mathfrak{o}/\mathfrak{a}$). Entsprechend wird $\mathfrak{I}_p$ homomorphes Bild von $\mathfrak{o}_p$ --- der Index bedeutet den Übergang zu den Restklassen mod.\ $p$, der möglich ist mit Ausnahme der endlich vielen in den Nennern von $\mathfrak{I}$ auftretenden Primzahlen. --- Dieser Homomorphismus wird wieder durch ein Primideal $\mathfrak{c}_p$ aus $\mathfrak{o}_p$ vermittelt, das $\mathfrak{a}_p$ umfasst. Dann und nur dann tritt $p$ im Nenner von $\mathfrak{M}(\mathfrak{I})$ auf, wenn $\mathfrak{c}_p$ echtes Oberideal (echter Teiler im Idealsinn) von $\mathfrak{a}_p$ wird. Das kann nur eintreten, wenn sich entweder der Transzendenzgrad von $\mathfrak{I}_p$ gegenüber $\mathfrak{I}$ erniedrigt oder $\mathfrak{a}_p$ seine Primidealeigenschaft verliert \hyperlink{de-p35-note-5}{\textsuperscript{5)}}. Dass dies nur für \textit{endlich} viele $p$ eintritt, folgt daraus, dass auch modulo $p$ eine algebraische Abhängigkeit das Verschwinden der Funktionaldeterminante nach sich zieht (\S\,1) und dass sich weiter $\mathfrak{a}$ als absolutes Primideal ergibt und damit nur modulo endlich vieler $p$ seine Primidealeigenschaft verliert \hyperlink{de-p35-note-6}{\textsuperscript{6)}}.

Es sei noch bemerkt, dass alle Überlegungen mit geringen Modifikationen erhalten bleiben, wenn an Stelle der ganzen rationalen Zahlen ganze Zahlen eines (endlichen) algebraischen Zahlkörpers und dessen Primideale treten (\S\,4).

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~1.
Funktionaldeterminanten bei Koeffizientenbereichen der\\ Charakteristik p.}}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.}
Es seien $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ rationale Funktionen oder allgemeiner formal definierte Potenzreihen oder Quotienten solcher, mit Koeffizienten aus einem Körper $\mathrm{P}$ der Charakteristik $p$. Die Ableitungen $\partial f_i/\partial x_k$ seien ebenfalls formal definiert, wobei alle üblichen Rechengesetze erhalten bleiben. Unter $\varOmega$ sei ein algebraisch abgeschlossener Erweiterungskörper von $\mathrm{P}$ verstanden.
Dann gilt ebenso wie bei Charakteristik Null:

\textit{Wenn zwischen den $f(x)$ eine algebraische Abhängigkeit mit Koeffizienten aus $\varOmega$ besteht, so wird der Rang der Funktionalmatrix $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$ kleiner als $t$} \hyperlink{de-p35-note-7}{\textsuperscript{7)}}.

Im Polynombereich $\varOmega[u_1,\ldots,u_t]$ bedeute $\mathfrak{m}$ das Primideal aller derjenigen Polynome $G(u)$, für die $G(f) = 0$ identisch in $x$. Nach Voraussetzung ist $\mathfrak{m}$ vom Nullideal verschieden; sei $G(u) \neq 0$ (und folglich $\neq \mathrm{const.}$) ein Polynom \textit{niedrigsten} Grades aus $\mathfrak{m}$, woraus insbesondere folgt, dass $G(u)$ unzerlegbar ist. Dann ergibt sich wie üblich:
\[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\]
woraus folgt, dass entweder der Rang der Funktionalmatrix kleiner als $t$ ist oder aber alle $\left(\partial G/\partial u_i\right)_{f}$ verschwinden. Da aber $G(u)$ als ein Polynom niedrigsten Grades vorausgesetzt war, folgt daraus das Verschwinden aller $\partial G/\partial u_i$.
Somit kommt: $G(u)=H(u_1^p,\ldots,u_t^p)$; und da der Koeffizientenbereich $\varOmega$ als algebraisch abgeschlossener, also vollkommener Körper vorausgesetzt war, weiter: $G(u)=H(u_i^p)=(T(u))^p$; entgegen der Wahl von $G(u)$. --- Der Beweis gilt natürlich auch für Charakteristik Null, wobei der letzte Schluss fortfällt.

\textbf{2.} \srcspaced{Folgerung.}
\textit{Es seien $F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ --- ganzzahlige Funktionen} (Polynome, Potenzreihen oder Quotienten solcher) \textit{mit einer Funktionalmatrix genau vom Rang $t$. Die Primzahl $p$ sei so gewählt, dass sie nicht in den Nennern der $F_i(x)$ und nicht in allen $t$-reihigen Determinanten der Funktionalmatrix aufgeht.
Dann bleiben $F_1(x),\ldots,F_t(x)$ auch modulo $p$ algebraisch unabhängig.}

Denn es bedeute $\mathrm{P}$ den Restklassenkörper \NFolio{35}{67}nach $p$ und $f_1(x),\ldots,f_t(x)$ die Funktionen aus $\mathrm{P}$, die aus $F_1(x),\ldots,F_t(x)$ entstehen, wenn die ganzzahligen Koeffizienten durch ihre Restklassen nach $p$ ersetzt werden. Die $f_i(x)$ sind definiert, da $p$ nicht im Nenner der $F_i(x)$ aufging; ihre Funktionalmatrix $(\partial f_i/\partial x_k)$ entsteht aus $(\partial F_i/\partial x_k)$ ebenfalls durch Ersetzen der ganzzahligen Koeffizienten durch ihre Restklassen nach $p$ --- in $(\partial F_i/\partial x_k)$ treten keine andern Nenner als in den $F_i(x)$ auf ---. Wegen der Wahl von $p$ behält $(\partial f_i/\partial x_k)$ den Rang $t$; die $f_i(x)$ sind algebraisch unabhängig in $\varOmega$ und umsomehr in $\mathrm{P}$.

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~2.
Formulierung des Satzes.}}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.}
Wie in der Einleitung bezeichne $\mathfrak{I}$ einen Integritätsbereich (Ring ohne Nullteiler) aus ganzzahligen Funktionen in $x_1,\ldots,x_n$ --- Polynomen oder Potenzreihen mit ganzen rationalen Koeffizienten oder Quotienten solcher ---. Im Fall der Potenzreihen kann es sich um formal definierte handeln oder um solche, die in einem gewissen Bereich konvergieren; benutzt wird nur, dass die auftretenden Funktionen einen Integritätsbereich bilden.

Unter $\mathfrak{Q}$ sei der Quotientenkörper von $\mathfrak{I}$ verstanden; $\mathfrak{Z}$ bedeute einen Integritätsbereich zwischen $\mathfrak{I}$ und $\mathfrak{Q}$. Wie in der Einleitung heisse $\mathfrak{M}$ \textit{maximal} in $\mathfrak{Z}$, wenn aus der Zugehörigkeit von $a \cdot g(x)$ --- $a$ eine ganze Zahl $\neq 0$, $g(x)$ in $\mathfrak{Z}$ --- stets diejenige von $g(x)$ folgt. Zu $\mathfrak{I}$ existiert eindeutig der durch $\mathfrak{I}$ in $\mathfrak{Z}$ erzeugte Maximalbereich $\mathfrak{M}(\mathfrak{I})$ als Durchschnitt aller $\mathfrak{I}$ umfassenden Maximalbereiche in $\mathfrak{Z}$ --- denn $\mathfrak{Z}$ selbst ist ein solcher, und mit beliebig vielen ist auch der Durchschnitt maximal und $\mathfrak{I}$ umfassend. $\mathfrak{M}(\mathfrak{I})$ besteht aus allen Funktionen $g(x)$ aus $\mathfrak{Z}$, für die es mindestens ein $a \neq 0$ gibt, so dass $a \cdot g(x)$ in $\mathfrak{I}$ liegt.
Denn diese $g(x)$ bilden einen $\mathfrak{I}$ umfassenden Maximalbereich $\mathfrak{N}$ in $\mathfrak{Z}$, da für $b \cdot h(x)$ in $\mathfrak{N}$ mit $b \neq 0$ und $h(x)$ in $\mathfrak{Z}$ folgt, dass $ab \cdot h(x)$ in $\mathfrak{I}$ liegt und $ab \neq 0$ ist, also $h(x)$ in $\mathfrak{N}$ liegt. Jeder $\mathfrak{I}$ umfassende Maximalbereich $\mathfrak{M}$ in $\mathfrak{Z}$ aber umfasst $\mathfrak{N}$; denn liegt $a \cdot g(x)$ in $\mathfrak{I}$, so liegt $a \cdot g(x)$ in $\mathfrak{M}$, da $\mathfrak{I}$ in $\mathfrak{M}$ liegt; also $g(x)$ in $\mathfrak{M}$.

\textbf{2.}
Sei jetzt $\mathfrak{I}$ als \textit{endlicher Integritätsbereich} mit Einheitselement vorausgesetzt, mit $f_1(x),\ldots,f_r(x)$ als Integritätsbasis; d.\,h.\ $\mathfrak{I}$ bestehe aus allen ganzzahligen Polynomen der $f_i(x)$. Weiter bestehe $\mathfrak{Z}$ aus \textit{allen ganzzahligen Polynomen oder Potenzreihen} aus $\mathfrak{Q}$, bezw.\ aus solchen Quotienten, die \textit{keine andern als die in den endlich vielen $f_i(x)$ auftretenden Nenner} enthalten; diese natürlich zu jeder Potenz.
Ferner sei \textit{angenommen}, dass in mindestens einem $f_i(x)$ --- im allgemeinen in allen --- die \textit{$x$ wirklich auftreten}, da sonst einfach $\mathfrak{I}$ und $\mathfrak{Z}$ aus allen ganzzahligen Polynomen einer gebrochenen Zahl $1/c$ bestehen und nichts zu beweisen ist.

Handelt es sich um Polynome oder rationale Funktionen, so wird also der Quotientenkörper $\mathfrak{Q}$ vom Transzendenzgrad $t$ mit $1 \leqq t \leqq r$ in bezug auf den Körper $\mathbf{K}$ der rationalen Zahlen; und wenn etwa $f_1(x),\ldots,f_t(x)$ ein irreduzibles System (Anmerkung \hyperlink{de-p35-note-5}{\textsuperscript{5)}}\,) bilden, so wird $\mathfrak{Q}$ endliche algebraische Erweiterung der rein transzendenten $\mathbf{K}(f_1(x),\ldots,f_t(x))$. Zugleich hat die \textit{Funktionalmatrix} von $f_1(x),\ldots,f_r(x)$ und ebenso die von $f_1(x),\ldots,f_t(x)$ genau den \textit{Rang $t$} \hyperlink{de-p35-note-8}{\textsuperscript{8)}}.

Damit auch im Fall von Potenzreihen oder ihren Quotienten diese Struktur von $\mathfrak{Q}$ erhalten bleibt, ist eine \textit{Zusatzvoraussetzung} zu \NFolio{35}{68}machen: Ist $t$ der Rang der Funktionalmatrix der $f_i(x)$ und etwa zugleich der Rang der Funktionalmatrix von $f_1(x),\ldots,f_t(x)$ --- sodass diese nach \S\,1, 1.\ ein irreduzibles System bilden ---, so soll wieder $\mathfrak{Q}$ endliche algebraische Erweiterung der rein transzendenten $\mathbf{K}(f_1(x),\ldots,f_t(x))$ sein; d.\,h.\ $f_{t+1}(x),\ldots,f_r(x)$ sollen \textit{algebraisch} in bezug auf $\mathbf{K}(f_1(x),\ldots,f_t(x))$ sein \hyperlink{de-p35-note-9}{\textsuperscript{9)}}. Dabei wird wieder $t \geqq 1$, da --- Charakteristik Null! --- nicht alle $\partial f_i/\partial x_k$ verschwinden.

Zugleich folgt die Bedingung für jedes System von $t$ Funktionen der Integritätsbasis, deren Funktionalmatrix genau vom Rang $t$ ist; denn diese bilden ein irreduzibles System, von dem also die übrigen algebraisch abhängen.

\textbf{3.}
Es bedeute jetzt $\mathfrak{o}$ den ganzzahligen Polynombereich in Unbestimmten $u_1,\ldots,u_r$; dann wird $\mathfrak{I}$ ringhomomorphes Bild von $\mathfrak{o}$, wie die Zuordnung $u_i \to f_i(x)$ unmittelbar zeigt. Also wird $\mathfrak{I}$ ringisomorph zu $\mathfrak{o}/\mathfrak{a}$, wo $\mathfrak{a}$ Primideal, da $\mathfrak{I}$ Ring ohne Nullteiler; $\mathfrak{a}$ besteht aus allen Polynomen $G(u)$, für welche $G(f)$ identisch in $x$ verschwindet.

Wie schon in der Einleitung erwähnt, handelt es sich um den

\srcspaced{Satz}:
\textit{Unter der Zusatzvoraussetzung von 2.\ mögen $\mathfrak{o}_p$, $\mathfrak{a}_p$, $\mathfrak{I}_p$ die Bereiche bedeuten, die aus $\mathfrak{o}$, $\mathfrak{a}$, $\mathfrak{I}$ dadurch hervorgehen, dass die ganzzahligen Koeffizienten durch ihre Restklassen modulo $p$ ersetzt werden. Dann folgt auch jetzt mit Ausnahme von höchstens endlich vielen Primzahlen --- zu denen die in den Nennern der $f_i(x)$ auftretenden gehören, damit $\mathfrak{I}_p$ definiert ist --- dass der Homomorphismus von $\mathfrak{o}_p$ zu $\mathfrak{I}_p$ durch $\mathfrak{a}_p$ vermittelt wird, also $\mathfrak{I}_p$ ringisomorph zu $\mathfrak{o}_p/\mathfrak{a}_p$ und damit zu $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$ wird.}

Aus dem Satz ergibt sich die Tatsache der nur endlich vielen Primzahlen in den Nennern $a$ von $\mathfrak{M}(\mathfrak{I})$ vermöge der

\srcspaced{Folgerung}:
\textit{Ist $p$ so gewählt, dass $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}_p/\mathfrak{a}_p$ ist, so liegt, wenn $p \cdot g(x)$ in $\mathfrak{I}$ und $g(x)$ in $\mathfrak{Z}$ liegt, stets $g(x)$ in $\mathfrak{I}$.
Anders ausgedrückt: $\mathfrak{I}$ ist maximal in $\mathfrak{Z}$ in bezug auf alle von den endlich vielen Ausnahmeprimzahlen verschiedenen Primzahlen.}

Es wird $\mathfrak{o}_p/\mathfrak{a}_p$ isomorph zu $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$. Denn nach Definition ist $\mathfrak{o}_p$ gleich dem Restklassenring $\mathfrak{o}/p\mathfrak{o}$, entsprechend $\mathfrak{a}_p$ gleich $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$. Also wird --- erster Isomorphiesatz --- $\mathfrak{o}_p/\mathfrak{a}_p$ und damit nach Voraussetzung auch $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$.
Das bedeutet aber:\par
Aus $H(f_i(x))\equiv0\ (p)$ in $\mathfrak{Z}$
folgt
$H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$ in $\mathfrak{o}$.

Das lässt sich umformen zu:\par Aus $H(f_i(x)) = pg(x)$ [$H(f_i(x))$ in $\mathfrak{I}$; $g(x)$ in $\mathfrak{Z}$] folgt $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$, also auch $H(f_i(x)) = pF(f_i(x))$ und damit $g(x) = F(f_i(x))$; also $g(x)$ in $\mathfrak{I}$.

Endlich oftmalige Wiederholung ergibt: \textit{Ist $a$ durch keine der Ausnahmeprimzahlen teilbar, so folgt für $a \cdot g(x)$ in $\mathfrak{I}$ und $g(x)$ in $\mathfrak{Z}$ stets, dass $g(x)$ in $\mathfrak{I}$ liegt, womit die Folgerung bewiesen ist.}

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~3.
Beweis des Satzes.}}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} \srcspaced{Hilfssatz}:
\textit{Das Primideal $\mathfrak{a}$, das den Homomorphismus zwischen $\mathfrak{I}$ und $\mathfrak{o}$ vermittelt} (\S\,2, 3.), \textit{ist absolutes Primideal.}

Es bedeute $\mathfrak{o}^*$ den Polynombereich in $u_1,\ldots,u_r$ mit beliebigen --- auch gebrochenen --- algebraischen Zahlen als Koeffizienten, $\mathfrak{a}^*$ das in $\mathfrak{o}^*$ durch $\mathfrak{a}$ erzeugte Ideal; es besteht also $\mathfrak{a}^*$ aus allen linearen Verbindungen $a_1 G_1(u) + \cdots + a_s G_s(u)$, wo die $a_i$ beliebige algebraische Zahlen, die $G_i(u)$ Polynome aus $\mathfrak{a}$ sind. Es ist zu \textit{beweisen}, dass $\mathfrak{a}^*$ \textit{Primideal} ist.
Das wird bewiesen sein, wenn gezeigt ist, dass durch $\mathfrak{a}^*$ der Homomorphismus von $\mathfrak{o}^*$ zu $\mathfrak{I}^*$ vermittelt wird --- unter $\mathfrak{I}^*$ den Integritätsbereich \NFolio{35}{69}verstanden, der aus allen Polynomen der $f_i(x)$ mit beliebigen algebraischen Zahlen als Koeffizienten besteht ---, d.\,h.\ dass $H(u)$ zu $\mathfrak{a}^*$ gehört ($H(u)$ aus $\mathfrak{o}^*$), wenn $H(f_i(x))$ verschwindet.

Es bedeute $\omega_1,\ldots,\omega_s$ eine linear-unabhängige Basis des aus den endlich vielen Koeffizienten von $H(u)$ erzeugten endlichen Zahlkörpers. Es kommt dann:
\[
a \cdot H(u) = \omega_1 H_1(u) + \cdots + \omega_s H_s(u),
\]
wo $H_1(u),\ldots,H_s(u)$ in $\mathfrak{o}$ liegen und $a \neq 0$ eine ganze rationale Zahl ist. Aus $H(f) = 0$ folgt also $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$ und damit $H_1(f) = 0,\ldots, H_s(f) = 0$. Also gehören $H_1(u),\ldots,H_s(u)$ zu $\mathfrak{a}$ und mithin $H(u)$ zu $\mathfrak{a}^*$.

\textbf{2.}
Der \textit{Beweis} des Satzes lässt sich jetzt in der folgenden Fassung erbringen:

\textit{Ist $p$ so gewählt, dass}
\begin{itemize}
\item[I.] $\mathfrak{I}_p$ \textit{definiert ist},
\item[II.] $\mathfrak{a}_p$ \textit{Primideal} (\textit{und zwar absolutes}) \textit{bleibt},
\item[III.] \textit{der Transzendenzgrad von $\mathfrak{I}_p$ gegenüber dem von $\mathfrak{I}$ nicht abgenommen hat},
\end{itemize}
\textit{so wird der Homomorphismus von $\mathfrak{o}_p$ zu $\mathfrak{I}_p$ durch $\mathfrak{a}_p$ vermittelt. Diese Bedingungen sind, abgesehen von höchstens endlich vielen Ausnahmeprimzahlen, für alle Primzahlen erfüllt.}

\smallskip Dass es sich nur um \textit{endlich viele} Ausnahmeprimzahlen in bezug auf die Bedingungen I, II, III handelt, folgt aus dem Vorangehenden unmittelbar.
I ist klar: Ausnahmeprimzahlen sind nur die endlich vielen in den Nennern der $f_i(x)$ aufgehenden; II ergibt sich daraus, dass $\mathfrak{a}$ nach dem Hilfssatz absolutes Primideal ist, diese Eigenschaft also modulo aller Primzahlen mit Ausnahme von höchstens endlich vielen behält (vergl.\ Anmerkung \hyperlink{de-p35-note-6}{\textsuperscript{6)}}\,). III schliesslich ist in der Folgerung \S\,1, 2.\ gezeigt, da die Funktionalmatrix von $f_1(x),\ldots,f_t(x)$ nach \S\,2, 2.\ genau vom Rang $t$ ist.

Sei jetzt $p$ von diesen Ausnahmeprimzahlen verschieden gewählt. Der Homomorphismus von $\mathfrak{o}_p$ zu $\mathfrak{I}_p$ wird durch ein Ideal $\mathfrak{c}_p$ vermittelt, das Primideal ist --- da auch $\mathfrak{I}_p$ Ring ohne Nullteiler --- und dessen Transzendenzgrad durch den von $\mathfrak{I}_p$ gegeben ist, also mindestens $t$ beträgt. Denn da $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}_p/\mathfrak{c}_p$, so wird der Restklassenkörper von $\mathfrak{c}_p$ dem Quotientenkörper von $\mathfrak{I}_p$ isomorph.

Da auch $\mathfrak{a}_p$ Primideal und Vielfaches (Unterideal) von $\mathfrak{c}_p$ ist, so stimmen $\mathfrak{a}_p$ und $\mathfrak{c}_p$ dann und nur dann überein, wenn ihr Transzendenzgrad übereinstimmt \hyperlink{de-p35-note-10}{\textsuperscript{10)}}. Der Transzendenzgrad von $\mathfrak{a}_p$ als einem Vielfachen von $\mathfrak{c}_p$ ist ebenfalls mindestens gleich $t$, und zwar bilden die Klassen modulo $\mathfrak{a}_p$ von $u_1,\ldots,u_t$ ein irreduzibles System. Es ist zu zeigen, dass dieser Transzendenzgrad genau gleich $t$ wird, womit alles bewiesen sein wird.

Hier wird im Fall der Potenzreihen oder ihrer Quotienten die \textit{Zusatzvoraussetzung} über die Struktur des Quotientenkörpers $\mathfrak{Q}$ von $\mathfrak{I}$ benutzt (\S\,2, 2.). Danach war das Primideal $\mathfrak{a}$ in jedem Fall vom Transzendenzgrad $t$; und zwar war die Numerierung so gewählt, dass die Klassen modulo $\mathfrak{a}$ von $u_1,\ldots,u_t$ ein irreduzibles System bildeten, von dem die Klassen von $u_{t+1},\ldots,u_r$ algebraisch abhingen. In $\mathfrak{a}$ waren also --- ganzzahlige und primitive --- Polynome
\[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\]
enthalten, die in --- wegen Primitivität nicht verschwindende --- Polynome
\[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\]
von $\mathfrak{a}_p$ übergehen. Hier muss aber in $G^*_\lambda$ \NFolio{35}{70}jeweils $u_{t+\lambda}$ wirklich auftreten, da sonst --- entgegen der Wahl von $p$ --- eine algebraische Abhängigkeit zwischen den Klassen modulo $\mathfrak{a}_p$ von $u_1,\ldots,u_t$ statthätte. Damit ist aber $\mathfrak{a}_p$ \textit{als vom Transzendenzgrad $t$ nachgewiesen}; es ist somit mit $\mathfrak{c}_p$ identisch und \textit{vermittelt den Homomorphismus}, womit alles bewiesen ist.

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~4.
Ausdehnung auf ganz algebraische Koeffizienten.}}\end{center}\nopagebreak[4]

\smallskip

Wie schon am Schluss der Einleitung bemerkt, bleiben alle Überlegungen mit geringen Modifikationen erhalten, wenn statt der ganzen rationalen Zahlen ganze Zahlen eines (endlichen) algebraischen Zahlkörpers $\mathbf{K}$ und statt der Primzahlen $p$ Primideale $\mathfrak{p}$ dieses Zahlkörpers zugrunde gelegt werden. Dabei bleibt \S\,1 vollständig erhalten, ebenso die zur Formulierung des Satzes in \S\,2 führenden Überlegungen; beim Beweis (\S\,3, 2.) und bei der Folgerung in \S\,2, 3.\ sind einige Zufügungen nötig.

\textbf{1.}
In \S\,3, 2.\ sind als Ausnahme-Primideale noch die endlich vielen hinzuzufügen, die in den Polynomen $G_1(u),\ldots,G_{r-t}(u)$ aufgehen (\S\,3, 2., (1)), da diese jetzt nicht mehr als primitiv vorausgesetzt werden können. Damit ist dann das Nichtverschwinden der Polynome $G^*_1(u),\ldots,G^*_{r-t}(u)$ (\S\,3, 2., (2)) gewährleistet; es stellt dies eine Verschärfung der Bedingung III dar. Die Bedingung II bleibt erhalten, da der Satz über die absolute Irreduzibilität sich nicht ändert; ebenso bleibt natürlich I erhalten.

\textbf{2.}
Die das \textit{Schlussresultat} darstellende \textit{Folgerung} aus \S\,2, 3.\ ist entsprechend der dortigen Schlussfassung so zu formulieren:

\textit{Ist die ganze Zahl $\alpha$ aus $\mathbf{K}$ durch keines der endlich vielen Ausnahme-Primideale teilbar, so folgt für $\alpha \cdot g(x)$ in $\mathfrak{I}$ und $g(x)$ in $\mathfrak{Z}$ stets, dass $g(x)$ in $\mathfrak{I}$ liegt.
Sind $\lambda_1,\ldots,\lambda_s$ als ganze Zahlen aus $\mathbf{K}$ so gewählt, dass sie jeweils durch ein Ausnahme-Primideal, aber nicht durch dessen Quadrat und nicht durch die übrigen teilbar werden, so genügen als Nenner $\alpha$ die Potenzprodukte dieser $\lambda$.}

\smallskip
Sei $(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$ die Primidealzerlegung von $\alpha$ und $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ von den Ausnahme-Primidealen \textit{verschieden}, also $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}_p/\mathfrak{a}_p$ für jedes der $\mathfrak{p}_i$. Vom Ring aller ganzen Zahlen aus $\mathbf{K}$ gehe man über zu dem durch $(\alpha)$ definierten Quotientenring $\mathfrak{R}$, durch Hinzunahme aller und nur der ganzen Zahlen im Nenner, die zu $(\alpha)$ prim, also durch keines der Primideale $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ teilbar sind. In $\mathfrak{R}$ bleiben die Primideale $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ Primideale, werden aber zu Hauptidealen; alle übrigen werden gleich dem Einheitsideal; die Zerlegung von $(\alpha)$ bleibt die gleiche \hyperlink{de-p35-note-11}{\textsuperscript{11)}}. Daher bleiben beim Übergang zu $\mathfrak{R}$ als Koeffizientenbereich die Folgerung und ihr Beweis genau in der Form von \S\,2, 3.\ bestehen.
Das heisst aber: Liegt $\alpha \cdot g(x)$ in $\mathfrak{I}$, so folgt $g(x) = F(f_i(x))$, wo das Polynom $F(u)$ Koeffizienten aus $\mathfrak{R}$ hat. Ist $\delta$ ein gemeinsamer Nenner dieser Koeffizienten --- also $\delta$ prim zu $\alpha$ ---, so lässt das auch die Fassung zu: Für $\alpha \cdot g(x)$ in $\mathfrak{I}$ liegt $\delta \cdot g(x)$ in $\mathfrak{I}$ mit zu $\alpha$ primem $\delta$. Also wird $(\delta, \alpha)$ gleich dem Einheitsideal, und somit ergibt sich: Für $\alpha \cdot g(x)$ in $\mathfrak{I}$ folgt, dass $g(x)$ in $\mathfrak{I}$ liegt. Damit ist die erste Behauptung der obigen Schlussfolgerung bewiesen.

Zum \NFolio{35}{71}Beweis der zweiten Behauptung sei $\mathfrak{R}^*$ der durch die endlich vielen Ausnahme-Primideale definierte Quotientenring in $\mathbf{K}$, und $\lambda_1,\ldots,\lambda_s$ seien Basiselemente dieser Primideale in $\mathfrak{R}^*$, die als ganze Zahlen angenommen werden dürfen. In $\mathfrak{R}^*$ wird $\alpha$ bis auf eine Einheit aus $\mathfrak{R}^*$ ein Potenzprodukt der $\lambda$. Durch Zurückgehen zu ganzen Zahlen ergibt sich also $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}$, wo $\gamma$ und $\beta$ durch keines der Ausnahme-Primideale teilbar sind. Für $\alpha \cdot g(x)$ in $\mathfrak{I}$ folgt also, dass $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ und damit nach der ersten Behauptung der Folgerung auch $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ in $\mathfrak{I}$ liegt.

\begin{center}
\rule{4cm}{0.4pt}\\[0.6em]
\textsf{\textbf{Anmerkungen.}}
\end{center}

{\small

\hypertarget{de-p35-note-1}{\textsuperscript{1)}} D. \srcspaced{Hilbert}, Mathematische Probleme (Gött. Nachr. 1900, S. 253--297), Problem 14.

\hypertarget{de-p35-note-2}{\textsuperscript{2)}} E. \srcspaced{Hecke}, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln (Math. Ann. 74 (1913), S. 465--510), \S\,2. Bei \srcspaced{Hecke} wird der endliche Integritätsbereich $\mathfrak{I}$ durch drei Quotienten von Potenzreihen in zwei Variabeln erzeugt, zwischen denen eine algebraische Relation statthat.

\hypertarget{de-p35-note-3}{\textsuperscript{3)}} Vergl. \srcspaced{Hilbert} a.\,a.\,O. oder die ausführlichere Darstellung bei E. \srcspaced{Noether}, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, S. 138--156), \S\,1, IV.

\hypertarget{de-p35-note-4}{\textsuperscript{4)}} Es ist also z.\,B. im Fall der ganzzahligen (projektiven) Invarianten eines Grundformensystems gezeigt, dass sie sich durch ein volles Invariantensystem im üblichen Sinn darstellen lassen, mit nur \emph{endlich} vielen verschiedenen Primzahlen im Nenner --- ein Resultat, das aus der üblichen Methode des $\varOmega$-Prozesses nicht folgt ---; es ist aber nichts über die ganzzahlige Endlichkeit selbst ausgesagt, die bisher nur im Fall binärer Grundformen bekannt ist. (Vergl. die unter \hyperlink{de-p35-note-3}{\textsuperscript{3)}} zitierte Note.)

\hypertarget{de-p35-note-5}{\textsuperscript{5)}} Unter dem «Transzendenzgrad» eines Systems versteht man bekanntlich die --- invariante --- Anzahl algebraisch-unabhängiger Funktionen, von denen das System algebraisch abhängt; ein aus algebraisch-unabhängigen Funktionen bestehendes System wird als irreduzibles bezeichnet. Unter dem Transzendenzgrad (der Dimension) eines Primideals wird derjenige seines Restklassenkörpers verstanden. Ein Primideal besitzt keinen echten Primteiler vom gleichen Transzendenzgrad (vergl. etwa B.\,L.\,v.\,d. \srcspaced{Waerden}, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), S. 183--208).

\hypertarget{de-p35-note-6}{\textsuperscript{6)}} E. \srcspaced{Noether}, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), S. 229--261, \S\,7. Der Satz folgt vermöge Eliminationstheorie \hyperlink{de-p35-note-star}{*)} aus dem einfacheren Satz, dass ein absolut irreduzibles Polynom diese Eigenschaft nur modulo endlich vieler Primzahlen verliert (A. \srcspaced{Ostrowski}, Zur arithmetischen Theorie der algebraischen Grössen, Gött. Nachr. 1919, S. 279--298, dort S. 296. Einfacherer Beweis bei E. \srcspaced{Noether}, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), S. 26--33, № 7.) Besitzt $\mathfrak{I}$ eine Integritätsbasis, die genau \emph{eine} Funktion mehr enthält, als ihr Transzendenzgrad beträgt --- wie etwa in dem von \srcspaced{Hecke} (Anm. \hyperlink{de-p35-note-2}{\textsuperscript{2)}}) betrachteten Fall --- so dass $\mathfrak{a}$ Hauptideal wird, so genügt schon die Heranziehung dieses einfacheren Satzes unter Vermeidung der Eliminationstheorie. An Stelle der Primzahlen können überall Primideale eines (endlichen) algebraischen Zahlkörpers treten. Der Satz gilt offenbar auch, wenn $\mathfrak{a}$ das Nullideal ist.

\hypertarget{de-p35-note-7}{\textsuperscript{7)}} In der ursprünglichen Fassung hatte ich den Koeffizientenbereich $\mathrm{P}$ als vollkommenen Körper vorausgesetzt; die Ausdehnung auf beliebige, auch nicht vollkommene Körper --- durch Übergang von $\mathrm{P}$ zu $\varOmega$ --- verdanke ich B.\,L.\,v.\,d. \srcspaced{Waerden}. Dass die Umkehrung bei Charakteristik $p$ auch bei vollkommenem $\mathrm{P}$ nicht gilt, zeigt das Beispiel $f=x^p$, $df/dx=0$.

\medskip
\hrule width 2.7cm
\smallskip
\hypertarget{de-p35-note-star}{*)} Und zwar, da $\mathfrak{a}$ Koeffizienten der Charakteristik Null hat, unabhängig von Hilfssatz V dieser Arbeit. Der Beweis dieses Hilfssatzes ist nämlich nicht in Ordnung (bei der angegebenen Substitution könnte alles identisch verschwinden); ein richtiger Beweis findet sich erst bei B.\,L.\,v.\,d. \srcspaced{Waerden}: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), S. 497--541. Vergl. dort Anmerk. \textsuperscript{37)}.

Eine weitere, leicht ersichtliche Korrektur ist auf S. 257 der Arbeit nötig (Satz XIV wird in \S\,7 ebenfalls nicht benutzt). Dort steht, dass alle Elemente aus $(\mathfrak{R})$ durch Spezialisierung --- zu Elementen aus $(\mathfrak{R}')$ --- der $t_{\mu,\nu}$ in $(x_i)$ entstehen; in Wirklichkeit entstehen sie durch Spezialisierung aus einer allgemeineren Linearform
$
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$,
deren Exponent aber der gleiche wie der von $(x_i)$ ist.

\leavevmode\NFolio{35}{72}\hypertarget{de-p35-note-8}{\textsuperscript{8)}} Für einen rein algebraischen Beweis dieses Funktionaldeterminantensatzes --- es handelt sich um Charakteristik Null --- vergl. B.\,L.\,v.\,d. \srcspaced{Waerden}, Algebraische Theorie der Differentiation, Nieuw Archief v. Wiskunde (2) 15 (1926), S. 111--120.

\hypertarget{de-p35-note-9}{\textsuperscript{9)}} Diese Zusatzvoraussetzung ist erfüllt, wenn es sich --- wie in dem von \srcspaced{Hecke} betrachteten Fall (Anmerkung \hyperlink{de-p35-note-2}{\textsuperscript{2)}}\,) --- um analytische Funktionen handelt und $f_1(x),\ldots,f_t(x)$ \textit{analytisch unabhängig}, $f_{t+1}(x),\ldots,f_r(x)$ aber algebraisch von diesen abhängig sind. Die Voraussetzung ist aber absichtlich formal gefasst --- Rang einer Funktionalmatrix ---, damit sie auch im Fall formal definierter Potenzreihen einen klaren Sinn hat. Damit ist erreicht, dass alle Überlegungen im rein formal-Algebraischen bleiben und Sätze über analytische Funktionen nur nötig sind, um im Spezialfall nachzuweisen, dass die Voraussetzung erfüllt ist.

\hypertarget{de-p35-note-10}{\textsuperscript{10)}} Vergl. z.\,B. B.\,L.\,v.\,d. \srcspaced{Waerden}, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), S. 183--208, \S\,3.

\hypertarget{de-p35-note-11}{\textsuperscript{11)}} Vergl. z.\,B. H. \srcspaced{Grell}, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), S. 524--558, \S\,2, 1.
}

\SummaryStart
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup

\begin{center}
{\Large\bfseries \textcyr{О максимальных областях целочисленных функций}.}\par
\vspace{0.7em}
{\bfseries \textcyr{Эмми Нетер}} (\textcyr{Геттинген}).\par
\vspace{0.5em}
\emph{(\textcyr{Резюме}.)}
\end{center}

\textcyr{Всякое кольцо без} «\textcyr{делителей нуля}» (Integritätsbereich) $\mathfrak{I}$ \textcyr{определяет некоторую максимальную область} $\mathfrak{M}(\mathfrak{I})$ \textcyr{того же типа}, \textcyr{которая состоит из всех функций} $g(x)$, \textcyr{для которых существует по крайней мере одно} $a\ne0$ \textcyr{такое}, \textcyr{что} $a\cdot g(x)$ \textcyr{содержится в} $\mathfrak{I}$.

\textcyr{В работе исследуется вопрос о} «\textcyr{знаменателях}» $a$ \textcyr{этой максимальной области} $\mathfrak{M}(\mathfrak{I})$ \textcyr{в предположении}, \textcyr{что область} $\mathfrak{I}$ \textcyr{была конечной}. \textcyr{В работе доказывается}, \textcyr{что эти} $a$ \textcyr{могут быть всегда выбраны таким образом}, \textcyr{что в них входит} (\textcyr{во всей совокупности}) \textcyr{лишь конечное число простых чисел в качестве множителей}. \textcyr{При этом в случае}, \textcyr{если} $g(x)$ \textcyr{суть степенные ряды или частные таких рядов}, \textcyr{предполагается}, \textcyr{что функции} $f_1(x),\ldots,f_r(x)$, \textcyr{определяющие область} $\mathfrak{I}$, \textcyr{могут быть связаны между собою лишь алгебраическими соотношениями}.

\textcyr{Доказательство основывается на свед\'{е}нии проблемы к некоторым вопросам общей теории идеалов}. \textcyr{Это свед\'{е}ние осуществляется тем}, \textcyr{что появление множителя} $p$ \textcyr{в знаменателе} $a$ \textcyr{рассматривается как соотношение по модулю} $p$ \textcyr{между функциями} $f_i$.

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{Idealdifferentiation und Differente}\NFolio{36}{17}

\section*{36. Idealdifferentiation und Differente}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930), S. 17}
\end{center}

2. E. \srcspaced{Noether}, Göttingen: \srcspaced{Idealdifferentiation und Differente.}

Es wird gezeigt, wie die \protect\Example{9}Differente eines algebraischen Zahlkörpers sich als \emph{Differentialquotient} eines definierenden \emph{Ideals} auffassen läßt. Daß diese Definition mit der üblichen übereinstimmt, folgt aus an sich interessanten Struktursätzen, die in analogem Sinn die Verallgemeinerung der \srcspaced{Lagrange}schen Interpolationsformel bedeuten.

Eine ausführliche Darstellung soll in den Math. Ann. erscheinen.

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}\csname L@en@words\endcsname
\bookmark[dest=\Pre en-1,level=0]{English AI translations}
\setcounter{footnote}{0}\selectlanguage{english}
\ifPDFTeX
\fi
\ifPDFTeX\else
\fi

\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\makeatother
\providecommand{\srcfn}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnote{#2}%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfnmark}[1]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotemark%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfntext}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotetext{#2}%
  \endgroup}
\NoetherNewcommand{\NoetherRosetteGlyph}{%
  \begin{tikzpicture}[x=0.1363584905660377pt,y=-0.1363584905660377pt,baseline=(current bounding box.south)]
    \path[use as bounding box] (0,0) rectangle (108,108);
    \fill[even odd rule]
    (33.5,84) -- (32.5,83) -- (30.5,83) -- (29,81.5) -- (29,76.5) -- (30.5,75) -- (31.5,75) -- (32.5,74) -- (34.5,74) -- (36,72.5) -- (36,71.5) -- (35.5,71) -- (33.5,71) -- (33,70.5) -- (33,69.5) -- (30.5,67) -- (28.5,69) -- (26.5,69) -- (24.5,71) -- (23.5,71) -- (22.5,72) -- (21.5,72) -- (20.5,73) -- (18.5,73) -- (17.5,72) -- (16.5,73) -- (16,72.5) -- (16,68.5) -- (18.5,66) -- (19.5,66) -- (20,65.5) -- (20,64.5) -- (26,58.5) -- (26,56.5) -- (24,54.5) -- (24,53.5) -- (17,46.5) -- (17,45.5) -- (16.5,45) -- (15.5,45) -- (15,44.5) -- (15,42.5) -- (15.5,42) -- (17.5,42) -- (19.5,44) -- (20.5,44) -- (21,44.5) -- (20,45.5) -- (21,46.5) -- (21,47.5) -- (22,48.5) -- (22,49.5) -- (29,56.5) -- (29,57.5) -- (27,59.5) -- (27,60.5) -- (26,61.5) -- (26,62.5) -- (24,64.5) -- (24,65.5) -- (22,67.5) -- (22.5,68) -- (24.5,68) -- (25.5,67) -- (28.5,67) -- (29.5,66) -- (31.5,66) -- (32.5,65) -- (33.5,65) -- (34.5,64) -- (36.5,64) -- (37.5,63) -- (38.5,63) -- (39.5,62) -- (41.5,62) -- (42.5,61) -- (44.5,61) -- (45.5,60) -- (46.5,60) -- (47.5,59) -- (48.5,59) -- (49,58.5) -- (49,57.5) -- (49.5,57) -- (51.5,57) -- (52,56.5) -- (50.5,55) -- (49.5,55) -- (48.5,54) -- (47.5,54) -- (46.5,53) -- (45.5,53) -- (43,50.5) -- (43,49.5) -- (42,48.5) -- (42,47.5) -- (41.5,47) -- (40.5,47) -- (39.5,48) -- (33.5,48) -- (32,46.5) -- (32,44.5) -- (34,42.5) -- (34,40.5) -- (33.5,40) -- (32.5,40) -- (31.5,39) -- (26.5,39) -- (26,38.5) -- (26,35.5) -- (27.5,34) -- (31.5,34) -- (33,35.5) -- (33,36.5) -- (34.5,38) -- (37.5,38) -- (38,37.5) -- (38,36.5) -- (41,33.5) -- (41,31.5) -- (40,30.5) -- (40,27.5) -- (39,26.5) -- (39,25.5) -- (38,24.5) -- (38,23.5) -- (37,22.5) -- (37,19.5) -- (37.5,19) -- (38.5,20) -- (39.5,20) -- (41,21.5) -- (41,24.5) -- (42,25.5) -- (42,27.5) -- (43,28.5) -- (43,30.5) -- (44,31.5) -- (44,35.5) -- (45,36.5) -- (45,37.5) -- (45.5,38) -- (46.5,38) -- (47,38.5) -- (47,40.5) -- (48,41.5) -- (48,42.5) -- (49,43.5) -- (49,44.5) -- (50,45.5) -- (50,48.5) -- (53,51.5) -- (52,52.5) -- (52,55.5) -- (53.5,57) -- (56.5,57) -- (58.5,59) -- (59.5,59) -- (60.5,60) -- (61.5,60) -- (62,60.5) -- (62,61.5) -- (63,62.5) -- (63,64.5) -- (63.5,65) -- (64.5,65) -- (65.5,64) -- (68.5,64) -- (69.5,65) -- (73.5,65) -- (74,65.5) -- (74,66.5) -- (75,67.5) -- (75,68.5) -- (75.5,69) -- (76,68.5) -- (76,66.5) -- (76.5,66) -- (78.5,68) -- (80.5,68) -- (81.5,69) -- (84.5,69) -- (85,68.5) -- (84,67.5) -- (84,65.5) -- (83.5,65) -- (82.5,65) -- (82,64.5) -- (82.5,64) -- (84.5,64) -- (86,65.5) -- (86,66.5) -- (88.5,69) -- (89.5,69) -- (90,69.5) -- (90,70.5) -- (91,71.5) -- (91,72.5) -- (93,74.5) -- (91.5,76) -- (90.5,76) -- (88.5,74) -- (87.5,74) -- (86.5,73) -- (85.5,73) -- (83.5,71) -- (82.5,71) -- (81.5,70) -- (80.5,70) -- (79.5,69) -- (77.5,69) -- (74.5,72) -- (73.5,72) -- (73,72.5) -- (73,74.5) -- (73.5,75) -- (78.5,75) -- (79.5,74) -- (80.5,74) -- (81,74.5) -- (81,78.5) -- (80,79.5) -- (80,80.5) -- (78.5,82) -- (73.5,82) -- (73,81.5) -- (73,79.5) -- (72,78.5) -- (72,77.5) -- (71.5,77) -- (70.5,77) -- (69.5,76) -- (68.5,76) -- (68,76.5) -- (68,77.5) -- (67,78.5) -- (67,79.5) -- (66.5,80) -- (65.5,80) -- (65,80.5) -- (66,81.5) -- (64.5,83) -- (63,81.5) -- (63,79.5) -- (62,78.5) -- (62,77.5) -- (61,76.5) -- (61,74.5) -- (60,73.5) -- (60,72.5) -- (59,71.5) -- (59,68.5) -- (58,67.5) -- (58,64.5) -- (56,62.5) -- (56,61.5) -- (55.5,61) -- (54.5,62) -- (53.5,62) -- (52,63.5) -- (52,64.5) -- (51,65.5) -- (51,66.5) -- (50,67.5) -- (50,68.5) -- (49,69.5) -- (49,70.5) -- (48,71.5) -- (48,75.5) -- (46,77.5) -- (46,79.5) -- (44.5,81) -- (42.5,81) -- (42,80.5) -- (44,78.5) -- (44,77.5) -- (43.5,77) -- (41.5,77) -- (39.5,75) -- (38.5,76) -- (37.5,76) -- (37,76.5) -- (37,78.5) -- (36,79.5) -- (38,81.5) -- (38,82.5) -- (37.5,83) -- (34.5,83) -- cycle
    (65.5,22) -- (63.5,22) -- (63,21.5) -- (63.5,21) -- (65.5,21) -- (66,21.5) -- cycle
    (55.5,28) -- (53.5,28) -- (53,27.5) -- (53.5,27) -- (54.5,27) -- (57.5,24) -- (59.5,24) -- (60,24.5) -- (57.5,27) -- (56.5,27) -- cycle
    (64.5,26) -- (64,25.5) -- (64.5,25) -- (65,25.5) -- cycle
    (63.5,29) -- (63,28.5) -- (63,27.5) -- (63.5,27) -- (64.5,27) -- (65,27.5) -- cycle
    (58.5,55) -- (57,53.5) -- (57,52.5) -- (56,51.5) -- (56,49.5) -- (57,48.5) -- (57,46.5) -- (60,43.5) -- (60,42.5) -- (59.5,42) -- (58.5,42) -- (58,41.5) -- (59,40.5) -- (59,39.5) -- (61.5,37) -- (62.5,37) -- (63.5,36) -- (65.5,36) -- (66.5,37) -- (68.5,37) -- (70,35.5) -- (69,34.5) -- (69,32.5) -- (68,31.5) -- (68.5,31) -- (74.5,31) -- (75,31.5) -- (75,32.5) -- (76,33.5) -- (76,35.5) -- (75,36.5) -- (75,37.5) -- (72,40.5) -- (72,41.5) -- (71,42.5) -- (72,43.5) -- (72,44.5) -- (72.5,45) -- (73.5,45) -- (74.5,46) -- (75.5,46) -- (76.5,45) -- (78.5,45) -- (79.5,44) -- (80,44.5) -- (80,47.5) -- (79.5,48) -- (77.5,48) -- (76.5,49) -- (74.5,49) -- (73.5,50) -- (71.5,50) -- (70.5,51) -- (68.5,51) -- (67.5,52) -- (65.5,52) -- (64.5,53) -- (63.5,53) -- (62.5,54) -- (59.5,54) -- cycle
    (86.5,50) -- (85.5,50) -- (85,49.5) -- (86,48.5) -- (86,46.5) -- (85.5,46) -- (82.5,46) -- (81.5,47) -- (81,46.5) -- (82,45.5) -- (82,44.5) -- (82.5,44) -- (84.5,44) -- (86.5,42) -- (88.5,42) -- (89.5,41) -- (92.5,41) -- (93,41.5) -- (93,42.5) -- (94,43.5) -- (94,44.5) -- (93.5,45) -- (92.5,45) -- (88.5,49) -- (87.5,49) -- cycle
    (44,42.5) -- (43.5,42) -- (43,42.5) -- (43.5,43) -- cycle
    (45,43.5) -- (44.5,43) -- (44,43.5) -- (44.5,44) -- cycle
    (80.5,60) -- (79.5,60) -- (79,59.5) -- (79,56.5) -- (81,54.5) -- (81,53.5) -- (82.5,52) -- (83,52.5) -- (83,53.5) -- (82,54.5) -- (82,55.5) -- (81.5,56) -- (80.5,56) -- (80,56.5) -- (80,57.5) -- (81,58.5) -- (81,59.5) -- cycle
    (55.5,54) -- (55,53.5) -- (55.5,53) -- (56,53.5) -- cycle
    (43,65.5) -- (42.5,65) -- (42,65.5) -- (42.5,66) -- cycle
    (61,67.5) -- (60.5,67) -- (60,67.5) -- (60.5,68) -- cycle
    (47,69.5) -- (47,68.5) -- (46.5,68) -- (46,68.5) -- (46,69.5) -- (46.5,70) -- cycle
    (62,68.5) -- (61.5,68) -- (61,68.5) -- (61.5,69) -- cycle
    (67.5,97) -- (65.5,97) -- (64,95.5) -- (64,94.5) -- (61.5,92) -- (60.5,92) -- (54.5,86) -- (53.5,86) -- (49.5,90) -- (48.5,90) -- (47.5,91) -- (46.5,91) -- (45.5,92) -- (45,91.5) -- (45,90.5) -- (45.5,90) -- (46.5,90) -- (48.5,88) -- (49.5,88) -- (54.5,83) -- (55.5,83) -- (60.5,88) -- (61.5,88) -- (62.5,89) -- (63.5,89) -- (64,89.5) -- (64,90.5) -- (64.5,91) -- (66.5,91) -- (67,90.5) -- (66,89.5) -- (67,88.5) -- (65,86.5) -- (65,85.5) -- (65.5,85) -- (66.5,85) -- (67,85.5) -- (67,86.5) -- (68,87.5) -- (68,90.5) -- (69,91.5) -- (69,94.5) -- (70,95.5) -- (69.5,96) -- (68.5,96) -- cycle
    (40.5,96) -- (36.5,96) -- (36,95.5) -- (37,94.5) -- (37,91.5) -- (40.5,88) -- (41.5,88) -- (42,88.5) -- (41,89.5) -- (41,92.5) -- (42,93.5) -- (42,94.5) -- cycle;
  \end{tikzpicture}%
}
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\NoetherRosetteInline}{\makebox[17.72671698pt][c]{\raisebox{-3.85pt}[10.87671698pt][3.85pt]{\NoetherRosetteGlyph}}}
\providecommand{\srcnumdisplay}[3][3.4em]{%
  \par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}%
  \begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\qtext}[1]{``#1''}
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\providecommand{\editionentry}[2]{}\providecommand{\editionpartentry}[2]{}\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\PaperStart{1}{1907}{On the Formation of the Form System of the Ternary Biquadratic Form}\NFolio{1}{176}

\begin{center}
{\Large\bfseries 1. On the Formation of the Form System of the Ternary Biquadratic Form.}\par
\vspace{1.2em}
By Emmy Noether.\par
\vspace{0.8em}
(Extract from the author's dissertation.)\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907), pp. 176--179
\end{center}

Work by Gordan, Maisano, and Pascal\srcfn{1)}{P. Gordan, ``Über das volle Formensystem der ternären biquadratischen Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$'' (Math. Annalen vol. XVII, pp. 217--233, 1880); G. Maisano, 1. ``Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado'' (Giorn. di Battaglini XIX). 2. ``Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria'' (Rend. Circ. Mat. di Palermo I, 1887); E. Pascal, ``Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori'' (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli, 1905).} deals with the form system of the ternary biquadratic form. Gordan sets up the complete form system, consisting of 54 formations, for the special automorphic form
\(
f=x_1^3x_2+x_2^3x_3+x_3^3x_1,
\)
on the basis of principles similar to those which he had given for form systems in the binary domain.

In Maisano's work, for the general biquadratic \protect\Example{24}form, the forms up to and including the fifth order\srcfn{2)}{By ``order'' the dimension in the coefficients is to be understood, and by ``degree'' the dimension in the variables.} are set up, together with some invariants, covariants, and contravariants of higher order, according to the method used by Gordan in volume I of the \emph{Mathematische Annalen} for the ternary cubic form. \NFolio{1}{177}Pascal, using Maisano's results, is chiefly concerned with the question of the decomposition of the biquadratic form into factors\srcfn{1)}{In his second short note Maisano attempts to prove a linear dependence among the three covariants of order 6 and degree 6. In contrast to this not quite complete proof, Pascal believes he has proved the linear independence of the three covariants of order 6, as well as that of the three invariants of order 9. That, however, there is in fact a linear relation among the three covariants and likewise among the three invariants emerged in the course of my computations; in Pascal's notation the explicit formulas are
\[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta,
\]
\[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}.

\textbf{The aim of my investigations is to set up the form system for the general ternary biquadratic form; to begin with, only the main foundations are given, and a so-called ``relatively complete system''\srcfn{2)}{For the terminology, see Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, vol. II, p. 227.} is established.}

The basic idea for forming systems of ternary forms is the same as in the binary domain. Starting from a first relatively complete system --- the system of forms taken over from the binary case --- one passes, according to a definite law, to systems with ever higher modulus, until either the system of a modulus --- taking the modulus as ground form --- becomes finite and known, or until a modulus can be reduced to forms having invariants as factors. By transvection of the relatively complete system with the system of the modulus, in the first case one obtains the absolutely complete system, while in the second case the relatively complete and absolutely complete systems coincide. By Hilbert's general proof of the finiteness of form systems, this procedure must necessarily come to an end.

In our case, the modulus $(abc)$ of the first relatively complete system can be reduced to the moduli
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{and}\quad \nu=(abu)^4;
\]
from this the relatively complete system modulo $\nu$ is readily obtained. As the sequence of moduli we now choose the forms
\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\]
\[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots,
\]
and adjoin, as further moduli, two quadratic forms occurring in the formation of the relatively complete system modulo $s$, namely $u_\varrho^2$ and $t_x^2$. One can then show that the modulus following $s$, namely $(ss'u)^4$, is reducible to the modulus $(\varrho,t)$. Since, however, the simultaneous system of two quadratic forms is finite and known, the termination described above has thereby been reached. As the relatively complete system modulo $(\varrho,t)$ one obtains 331 formations. ---

I add a few details concerning the method used.

The fundamental process for producing forms, the Faltung (folding) process, can be defined in the ternary domain as follows:

If in a symbolic product
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\]
one replaces the pairs of factors
\[
\begin{array}{@{}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{or}\ s_xu_\tau & t_xu_\tau\ \text{or}\ t_xu_\sigma\\
\text{respectively by} & (stu) & (\sigma\tau x) & s_\sigma\ \text{or}\ s_\tau & t_\tau\ \text{or}\ t_\sigma\\
\text{folding} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\]
then the forms so arising have been obtained from the original form by folding\srcfn{1)}{Gordan, Math. Annalen, vol. XVII, p. 219.}.

Here one may still always put $s_\sigma=0;\ t_\tau=0$. For the relation among the individual foldings, the following theorem holds:

\textbf{The foldings I and II are fundamental foldings, from which, independently of the order of composition, the foldings III and IV can be composed. In other words: to form all forms arising from a given expression by folding, one need only apply foldings I and II}\srcfn{2)}{The theorem has an exception in the case where $n$ and $\mu$, respectively $m$ and $\nu$, vanish simultaneously; the ``form sequence'' then reduces to the diagonal term.}.

By a ``form sequence'' we mean an initial form together with all forms arising from it by folding into itself. By the theorem, a form sequence $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ can be arranged in a rectangular scheme. In proceeding, one obtains:
\begin{enumerate}
\item \NFolio{1}{179}by moving one column to the right, all forms arising by folding I from the adjacent forms;
\item by moving one row downward, all forms arising by folding II from the forms standing above, and hence all forms arising by folding.
\end{enumerate}

Under these assumptions, the theorems on reducers can be stated in their most general form, under the definition
\begin{center}
``A reducer is a reducible form sequence,''
\end{center}
as follows:

\begin{center}
\textbf{If the initial form of a form sequence is reducible because one of its terms has arisen by folding with a reducer, and if the final form of the form sequence has arisen from this same term by folding, then the whole form sequence is reducible.}
\end{center}

Further reduction methods to be mentioned are:
\begin{enumerate}
\item the so-called ``double reduction,'' that is, the reduction of a form in two ways in order to obtain a relation between the higher forms;
\item ``folding with decomposable forms,'' which partly has the character of reduction by reducers and partly that of ``double reduction.''
\end{enumerate}

\PaperStart{2}{1908}{On the Formation of the Form System of the Ternary Biquadratic Form}\NFolio{2}{23}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries 2. On the Formation of the Form System of the Ternary Biquadratic Form\srcfn{*)}{A short extract from the Introduction and Chapter I appeared in the \emph{Sitzungsber. der phys.-med. Sozietät Erlangen 1907}, pp. 176--179.}.}\par
\vspace{0.8em}
By Miss \emph{Emmy Noether} in Erlangen.\par
\vspace{1.5em}
Journal f. d. reine u. angew. Math. 134 (1908), pp. 23--90 and two tables
\end{center}

\vspace{3em}

\begin{center}
\textbf{Introduction.}
\end{center}

Work by Gordan, Maisano, and Pascal\srcfn{**)}{P. Gordan, über das volle Formensystem der ternären biquadratischen Form
\[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\]
(\emph{Math. Annalen}, vol. XVII (1880), pp. 217--233.)
G. Maisano, 1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}. (Giorn. di Battaglini XIX.)
2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}. (Rend. Circ. Mat. di Palermo I, 1887.)
E. Pascal, \emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}. (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905.)} deals with the \protect\Example{27}form system of the \protect\Example{102}ternary biquadratic form. Gordan sets up the complete form system, consisting of 54 formations, of the special automorphic form
\(
f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1
\)
on the basis of principles similar to those that he had given for form systems in the binary domain.

In Maisano's work, for the general biquadratic form, the forms up to and including the fifth \protect\Example{71}order\srcfn{***)}{By ``order'' the dimension in the coefficients is to be understood, and by ``\protect\Example{36}degree'' the dimension in the variables.} are set up, together with some \protect\Example{51}invariants, \protect\Example{61}covariants, and \protect\Example{60}contravariants of higher order, according to the method used by Gordan in volume I of the \emph{Mathematische Annalen} for the ternary cubic form. Pascal, using Maisano's results, is chiefly concerned with the question of the decomposition of the biquadratic form into factors\srcfn{*)}{In his second short note, Maisano attempts to prove a linear dependence of the three covariants of order 6 and degree 6. In contrast to this not quite complete proof, Pascal believes he has proved the linear independence of the three covariants of order 6, and likewise that of the three invariants of order 9. That, however, there is in fact a linear relation among the three covariants and likewise among the three invariants is shown by formulas (13), § 11, and (22), § 17 note, of the present work, where these relations are given explicitly. According to a communication from Pascal, the contradiction is explained by a numerical error in the expression for his contravariant $p$ (called $\varrho$ here), p. 46 of his paper.}.

\emph{The aim of the following investigations is to set up the form system for the general ternary biquadratic form; in this work, namely, only the principal foundations are given, and a so-called ``\protect\Example{88}relatively complete system''\srcfn{**)}{For the terminology see § 3a.} is established.}

The work is closely connected with Gordan's work; however, \NFolio{2}{24}the principles that were stated there only quite generally first had to be worked out in detail. With the aid of a theorem on the connection among the foldings and by introducing the ``form sequence'' (§ 1), the reduction theorems are sharply formulated and completed (§ 3), while the recursive establishment of special series expansions (§ 2) gives the computational means for actually carrying out the reductions.

The basic idea for forming systems of ternary forms is the same as in the binary domain. Starting from a first relatively complete system -- the system of forms taken over from the binary case -- one passes, according to a definite law, to systems with ever higher \protect\Example{65}modulus, until either the system of a modulus -- the modulus taken as ground form -- becomes finite and known, or until a modulus can be reduced to forms having invariants as factors. By \protect\Example{104}transvection of the relatively complete system with the system of the modulus, in the first case the \protect\Example{2}absolutely complete system arises, while in the second case the relatively complete and absolutely complete systems coincide. By Hilbert's general proof of the finiteness of form systems, this procedure must necessarily come to an end.

In our case the modulus $(abc)$ of the first relatively complete system (§ 4) is reduced to the moduli
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{and}\quad \nu=(abu)^4
\]
(§ 5), and then the relatively complete system modulo $\nu$ is found (§ 6). These results are already given in Gordan's work for the \NFolio{2}{25}general biquadratic form; our manner of deriving them, however, is more easily transferred to forms of higher degree.

As the sequence of moduli we now choose the forms (§ 7)
\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

In forming the relatively complete system modulo $s$, two quadratic forms occurring in the system, $u_\varrho^2$ and $t_x^2$, are adjoined as moduli (§§ 9 and 10), and accordingly the relatively complete system modulo $(s,\varrho,t)$ is formed. It is then shown (§ 17) that the modulus $(ss'u)^4$ is reducible to the moduli $\varrho$ and $t$. The next higher system thereby passes over into a relatively complete system modulo $(\varrho,t)$. Since, however, the \protect\Example{94}simultaneous system of two quadratic forms is finite and known, and in the general case consists of 20 formations\srcfn{*)}{Cf. Clebsch--Lindemann, \emph{Vorlesungen über Geometrie}. (Vol. I, p. 288 ff.) System of two cogredient forms. Gordan, ``Über Büschel von Kegelschnitten.'' (\emph{Math. Ann.} vol. XIX, p. 530.) System of two contragredient forms.}, the termination described above is reached with the establishment of the relatively complete system modulo $(\varrho,t)$. The transvection of this system with the system of $(\varrho,t)$ in order to form the absolutely complete system is reserved.

As the relatively complete system modulo $(\varrho,t)$ one finds 331 formations, which in the appended table are ordered according to their degree in the variables $x$ and $u$.

Finally we give an overview of the symbols introduced:
\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter I. \quad General Theorems on Ternary Forms.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 1.}\quad\emph{The folding process. Form sequences.}
\end{center}\nopagebreak[4]

The fundamental process for producing forms is the \protect\Example{23}folding process, which in the ternary domain can be defined as follows. Let there be given a symbolic product
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\]
If \NFolio{2}{26}one replaces the pairs of factors
\[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{or}\ s_xu_\tau
\qquad t_xu_\tau\ \text{or}\ t_xu_\sigma
\]
respectively by
\[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{or}\ s_\tau
\qquad t_\tau\ \text{or}\ t_\sigma,
\]
folding
\[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\]
then the resulting forms have arisen from the original one by folding\srcfn{*)}{Gordan, \emph{Math. Annalen} vol. XVII, p. 219.}.

Here the expression $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ can be regarded either as an actual product of two forms $S\cdot T$, or as a single form with several rows of symbols:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\]
In the first case we speak of the folding of the form $S$ with $T$, in the second case of the ``folding of the form $\Lambda$ in itself.'' For brevity we always assume in what follows, as indeed is the case for all forms later to be considered, that
\[
\tag{a}
s_\sigma^\lambda=0,\qquad t_\tau^\varkappa=0
\]
for arbitrary nonzero $\lambda$ and $\varkappa$, also when combined with any other foldings. This says that the form $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ is a so-called ``normal form,'' that is, it vanishes under application of the $\Omega$-process, both with respect to the variables $x$ and $u$ and with respect to the variables $y$ and $v$.

Thus condition (a) represents no restriction, but can always be achieved\srcfn{*)}{Cf. Gordan, \emph{Math. Annalen} vol. V, p. 104.}.

For the connection \NFolio{2}{27}among the individual foldings the following theorem holds:

\emph{Theorem I. Foldings I and II are fundamental foldings from which, independently of the order of composition, foldings III and IV can be composed. In other words: in order to form all forms arising by folding from a given expression, one has to apply only foldings I and II.}

Proof: By the identity theorem, respectively the product theorem for matrices, taking (a) into account, one obtains
\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\]
\[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\]
\[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\]
Thus by composing foldings I and II one obtains foldings III and IV, and this holds both when applying folding II to folding I, i.e. to the factors $(stu)u_\sigma u_\tau$, and when applying folding I to folding II, to the factors $(\sigma\tau x)s_xt_x$.

By a \emph{\protect\Example{26}form sequence}\srcfn{**)}{Cf. Clebsch, ``Über eine Fundamentalaufgabe der Invariantentheorie'' (Abh. der Gött. Ges. d. Wiss. vol. XVII): § 17 and end of § 18. The ``form sequence'' differs from the ``properly reduced equivalent system'' introduced there by the principle of ordering according to higher forms.} we mean an initial form together with all forms that have arisen from it by folding in itself, and we denote the form sequence by the initial form. A ``higher form'' is to mean here any form with more folding in itself, while among the equally entitled foldings $s_\tau$ and $t_\sigma$ one has to be normalized as higher. According to the law of formation of the form sequence it follows that:

1) Each form of the form sequence is linear in the symbols of the initial form.

2) The form sequence is uniquely determined for initial forms with two rows each of contragredient symbols; for initial forms with more rows of symbols it is to be uniquely normalized by distinguishing special foldings among those connected by the identity theorem.

By Theorem I, a form sequence $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ ($m>n;\ \mu>\nu$) \NFolio{2}{28}can be arranged according to the following rectangular scheme:
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup

\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{Here, and similarly in what follows, the lower part marked with \NoetherRosetteInline{} is to be set at the correspondingly marked place at the upper right of the scheme.}

Here one obtains, when one moves

1) one column to the right, all forms arising by folding I from the adjacent forms,

2) one row downward, all forms arising by folding II from the forms above,

and hence all forms arising by folding.

An arbitrary form of the total form sequence, $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ or $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$, forms the beginning of a new form sequence, consisting of all those forms of the rectangular scheme with $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ or $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ as left upper corner, which have the factor $t_\sigma^\varkappa s_\tau^\lambda$.

Supplementary remark. Theorem I has an exception in two symmetric cases: when $n=\mu=0$, foldings I, II, and IV are unavailable while folding III may still be formed; when $m=\nu=0$, foldings I, II, and III are unavailable while folding IV may still be formed. In this case we designate as the form sequence the diagonal member of the scheme:
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{respectively}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\]
In \NFolio{2}{29}accordance with the absence of foldings I and II, the series expansion according to polars of the form sequence in this case always reduces to the initial member; however, the theorems on reducers remain valid.

\begin{center}
\textbf{§ 2.}\quad\emph{Series expansions according to polars of the form sequence}\srcfn{*)}{Cf. Study, \emph{Methoden zur Theorie der ternären Formen} (Teubner 1889) II. § 7. In distinction to the derivation there, ours gives the method for the rapid computational determination of the numerical coefficients $C_{pr\varrho}$. The Clebsch--Study expansion, upon specialization a), a'), would read
\[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\]
and therefore does not permit the simplification that occurs already in the course of our calculation, once one knows that all terms with the factor $u_x$ are to be omitted.}.
\end{center}

For forms with $n$ variables two kinds of series expansions have been set up explicitly\srcfn{**)}{Cf. Gordan, ``Über Kombinanten,'' §§ 2 and 5 (\emph{Math. Ann.} vol. V).}:

1) for forms with one row each of contragredient variables, $s_x^m u_\tau^\nu$, a series progressing by powers of $u_x$, whose coefficients are ``normal forms'';

2) for forms with two rows of cogredient variables, $s_x^m t_x^{n-\lambda}t_y^\lambda$, an expansion according to \protect\Example{74}polars of the elementary covariants (polars of the form sequence $s_x^m t_x^n$), which in the ternary case reads as follows:

\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
{\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

We combine the two expansions by setting up, for forms with two rows each of contragredient variables,
\[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa,
\]
expansions according to powers of $u_x$, \NFolio{2}{30}whose coefficients are composite polars of the form sequence $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$, taken with respect to the variables $x$ and $u$.

It is enough to set up the series for two rows each of contragredient symbols (respectively variables), since, by combining each two rows of symbols (variables) into a single new row, forms with more rows of symbols (variables) can be reduced to this case.

In order to ensure that all forms of the form sequence contain only two rows of symbols, respectively variables, we specialize:
\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\]
and carry out the expansion for the specialization a), a').

By direct transfer of expansion I one obtains composite polars for forms $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$, whereas for forms $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$, instead of composite polars, individual terms of such polars arise whose evaluation makes necessary the introduction of ever new auxiliary variables that are to be set equal only at the end, thereby complicating the calculation unnecessarily.

We therefore take an indirect route, by representing the composite polars of all forms of the form sequence, that is, expressions
\[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa},
\]
by the initial members of these polars, and by inversion of the resulting recursive system of equations obtaining the desired expansion according to polars.

By the transfer principle, for the $\lambda$-th polar of a form $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$ ($\lambda\le n$) the following expansion\srcfn{*)}{Gordan, \emph{Die Resultante binärer Formen} (Chap. I, § 5). Rend. Circ. Mat. di Palermo XXII. 1906.} holds (the case $\lambda>n$ is reduced to the first by the expansion of $[s_y^m t_y^n]_{x^{m+n-\lambda}}$):
\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\]
and correspondingly for the $\varkappa$-th polar of $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$
\[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

By multiplication it follows, with introduction of the specialization a) and a'),
\[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\]
and from this, by expansion according to powers of $u_x$ with the first member distinguished ($\sum'_{r,\varrho}$ means that the member $r=0$, $\varrho=0$ is to be omitted) and taking account of (a) on p. 26,
\[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\]
where
\[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\text{for }\lambda\le n,\\
\varkappa\le\nu.
\end{array}
\]
and correspondingly for the remaining combinations of the numbers $\lambda,n;\varkappa,\nu$. Thus the expression $s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa$ is reduced to a composite polar, and, by applying the identity
\[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\]
to a sum of analogously formed expressions corresponding to higher forms of the form sequence.

By iteration one arrives at the expansion
\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\]
\NFolio{2}{32}The numerical coefficients $C_{pr\varrho}$ are computed uniquely and recursively from the coefficients $c_{r\varrho}$, $c'_{r\varrho}$ of the system of equations arising by iteration of (II.) (cf. the example on p. 42). Analogous expansions arise for the other specializations.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 3.}\quad\emph{Reduction theorems.}
\end{center}\nopagebreak[4]

The known theorems on the reduction of forms and form systems shall now be brought into connection with §§ 1 and 2, for which some definitions taken over from the theory of binary forms are necessary.

a) We call a system of forms a \emph{relatively complete system} modulo a prescribed sequence of forms if it has the property that all formations arising by folding an arbitrary product of these forms can be expressed as integral rational functions of the forms of the system, up to an additive term consisting of expressions that have arisen by folding the system forms with the system of the modulus\srcfn{*)}{Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}. Vol. II. p. 227.}.

b) We call a form \emph{reducible} when it can be expressed by forms having invariants as factors or by ``higher forms,'' that is, by higher forms of the total form sequence to which the form belongs, or by forms containing the symbols of the modulus in higher order.

The theorems on reducers\srcfn{**)}{Gordan, \emph{Math. Annalen} vol. XVII, p. 222.} can now be stated in their most general form as follows:

Definition: \emph{A \protect\Example{86}reducer is a \protect\Example{87}reducible form sequence.}

\emph{Theorem II. If the initial form of a form sequence is reducible because one of its members has arisen by folding with a reducer (has a reducer as factor), and if the final form of the form sequence has arisen from exactly this member by folding, then the total form sequence is reducible}\srcfn{*)}{The simplification that results from Theorem II can be seen in the following example. For the special form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$, $a_\nu^2a_x^2u_\nu^2$ is a reducer. It follows by Theorem II that the form sequence
\[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\]
is reduced, since $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ has arisen from the member $a_\nu^2(abu)$ by folding. In Gordan, loc. cit., p. 231, by contrast, the reduction of the forms
\[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\]
is carried out individually.}.

Proof: The form sequence arises from the initial member by folding in itself, hence by higher folding with the reducer on the one hand, and by folding the reducer in itself on the other hand. In both cases, by § 2, all forms of the form sequence can be represented as polars (transvections) over the form sequence of the \NFolio{2}{33}reducer.

The inference from the initial form to the total form sequence no longer holds for the remaining reduction methods. These are:

1) so-called ``double reduction.''

By this we mean the reduction, in two different ways, of an expression that has two mutually independent reducers as factors, whereby relations arise between the higher forms to which one has reduced.

By systematic application of ``double reduction'' one must, on the one hand, obtain all relations\srcfn{**)}{Thus, for example, the following were found by ``double reduction'': the reduction of the form $a_\eta^3$ (§ 10), the only form included superfluously in Maisano's system; and also the relations mentioned in the note to the Introduction among the three covariants and among the three invariants.}; on the other hand, if ``double reduction'' applied to different expressions supplies no new relations, one has both a criterion for the independence of the higher forms and a check on the calculation.

2) \emph{Folding with decomposable forms.}

By ``decomposable forms'' are to be understood -- with a slight generalization of the usual concept -- forms that can be expressed by products of forms of lower degree and by ``higher'' forms. Products of forms pass into products under one folding; likewise products of nonlinear forms under twofold \NFolio{2}{34}folding in the specializations a') and b') (§ 2), according to the product theorem:
\[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\]
First polars (transvections) and certain second polars of decomposable forms are therefore again decomposable forms. It follows that:

A member of a onefold (respectively twofold) transvection over a decomposable form, arising by onefold (respectively twofold) folding with a decomposable form, itself becomes a decomposable form:

a) if the next-higher forms in the form sequence of the decomposable form decompose or become reducible, or also if, under onefold folding, the specializations $y=\widehat{uv}$ or $v=\widehat{xy}$ occur;

b) if the remaining onefold foldings lead to higher forms (cf. § 12, B. $H_k$ and $H_k(k\eta x)$).

Such a member of a transvection can also decompose:

c) if the remaining onefold foldings lead to lower forms that decompose independently of the folding with the decomposable form, that is, that can be expressed by products and by the form to be reduced, although in each case one must first verify by calculation that the numerical coefficient of the member concerned does not vanish identically. This is nothing other than ``double reduction'' of the lower form (cf. § 23, C. $H_\vartheta(\theta H u)(\theta s u)$).

Decomposable forms arise by all onefold foldings with functional determinants\srcfn{*)}{cf. Gordan, loc. cit. § 3.}, and moreover by certain higher foldings. One has
\[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\]
\[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\]
Analogous formulas hold for the dualistic forms
\[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{and}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\]

From the theorems of this section the following rule \NFolio{2}{35}follows for setting up all irreducible forms that arise from the folding of $S$ with $T$:

Beginning with the lowest foldings, proceed along any previously fixed path (for example row by row, or symmetrically with respect to the diagonal member) in the formation of the form sequence $ST$ until one reaches a form that has a reducer as factor. The form sequence defined by this form is to be omitted as soon as the final form satisfies the condition stated in Theorem II. After all reducible form sequences have been eliminated, double reduction is to be applied to remove all the remaining reducible forms, as well as all decomposable forms. Places in the total form sequence that are covered twice by independently reducible form sequences give rise to the reduction of higher forms (cf. § 11, D).

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter II.\quad Relatively complete fundamental systems.}

\textbf{\S\ 4.}\quad\emph{First relatively complete system.}
\end{center}\nopagebreak[4]

In what follows we restrict ourselves to the biquadratic form, except for the first theorem. However, with a suitable choice of moduli, the results of §§ 5 and 6 can readily be extended to forms of higher degree, just as they hold for the cubic form\srcfn{*)}{For the cubic form, the corresponding formulas, derived in the same way, are:
\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\]
\[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3,
\end{gathered}
\]
\[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\]
\[
a_s^2a_xu_s=\frac13 a_s^3u_x=\frac13 S\cdot u_x. \tag{2.}
\]
\[
\left.
\begin{aligned}
(a\A u)^2&=a_s-\frac{S}{6}u_x^2,\\
(a\A u)^3&=0.
\end{aligned}
\right\} \tag{3.}
\]
\[
\left.
\begin{aligned}
\theta(s)=(ss_1x)^2&=2a_t+\frac13 S\cdot\theta-\frac13 Tu_x^2,\\
\theta(t)=(tt_1x)^2&=-\frac13 S\cdot a_t+\frac23 T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T.
\end{aligned}
\right\} \tag{4.}
\]

Sequence of moduli: $(abc)$; $\A$; $s$; $t$ (the system of the modulus $t$ consists of the single form $t$).}.

A first relatively complete system for forms of arbitrary degree follows from the known theorem:

\noindent\NFolio{2}{36}\textbf{Theorem III.}
\emph{The forms taken over from the binary domain, that is, those forms which arise from the system forms of the corresponding binary form by bordering according to Clebsch's transfer principle, form a relatively complete system modulo $(abc)$.}

\noindent\textbf{Proof.}
To a binary relation asserting that the forms $Q'_1,\ldots,Q'_n$ form a complete system of a binary ground form,
\begingroup\postdisplaypenalty=10000\relax\[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\]\srcfntext{*)}{Gordan--Kerschensteiner, loc. cit., p. 134.}\endgroup
there corresponds, by bordering, the ternary relation
\[
Q-F(Q_i)=\sum_\lambda  u_x\cdot(abc)\varphi_\lambda  .
\]
This is precisely the defining equation for a relatively complete system modulo $(abc)$. For the biquadratic form, the system of the forms taken over consists of the following forms:
\[
\begin{gathered}
f=a_x^4,\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\]
among which the first four form a relatively complete system modulo $((abc),\nu)$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 5.}\quad\emph{Reduction of the modulus $(abc)$ to the moduli $\A$ and $\nu$.}
\end{center}\nopagebreak[4]

The modulus $(abc)$, given only by a bracket factor, is to be reduced, in agreement with the definition (§ 3, a), to forms of the system. In other words, the form sequence $(abc)$ is to be normalized uniquely (cf. § 1).

It will be shown that the forms
\[
\A=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\]
suffice as moduli, that is, that the forms
\[
\begin{gathered}
\A=(abc)^2a_x^2b_x^2c_x^2,\qquad
a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,\qquad
i=a_\nu^4=(abc)^4
\end{gathered}
\]
define the form sequence $(abc)$. In \NFolio{2}{37}the form sequence $a_\nu$, the form $a_\nu^3$ is missing according to the identity
\[
a_\nu^3=(abc)^3a_x(bcu)=\frac13 u_x\cdot(abc)^4=\frac13 i\cdot u_x.
\]

For reducing a modulus to a higher one, according to the definition, we have to reduce the most general foldings, or all special foldings coming into consideration, with the modulus to foldings with the higher modulus.

In the present case the most general foldings arise from the expressions
\[
(abc)a_x^3b_y^3c_z^3,\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\]
(taken over from the cubic forms),
\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\]
(taken over from the quadratic forms), and from the polarisation of these expressions.

For the calculation of these expressions by the polars of $\A$ and of the form sequence $a_\nu$, respectively of their initial terms, we take the indirect route, as in § 2. We expand the polar terms
\[
(abc)^2a_x^2b_y^2c_z^2,\qquad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{etc.}
\]
as linear aggregates of expressions with the symbolic factor $(abc)$ and obtain, by inverting the system of equations, the desired relations, as well as a relation between the polars taken according to different \NFolio{2}{38}combinations of the variables. The identity theorem and the product theorem for determinants are used in the evaluation.

The system of equations is, for $(abc)a_x^3b_y^3c_z^3$:
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3 a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3
-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
-\frac12\sum_3 a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3 a_\nu(\nu yz)^3a_x^3
-\frac32\sum_3 a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
+\frac16 i\cdot(xyz)^3
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$ refers to the sum of three terms obtained from the initial term by cyclic interchange of the variables. The equations also hold individually for each term of the sum.}
It follows for
\(
(abc)a_x^3b_y^3c_z^3,
\)
and by analogous calculation for
\[
(abc)a_x^2b_y^2c_z^2a_xb_xc_x,\qquad
(abc)a_xb_yc_za_x^2b_x^2c_x^2:
\]
\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z\\
&\quad-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)\\
&\quad+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3
-\frac16 a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

We have therefore obtained a relatively complete system modulo $(\A,\nu)$, consisting of the four forms $f,\theta,K,j$. It follows from this that all transvections of $f$ over $\theta$ not taken over from the binary domain, as well as the transvection $(a\theta u)^2$ reducible in the binary case to $(ab)^4$, can be expressed by the symbols $\A$ and $\nu$.

We obtain the reduction \NFolio{2}{39}formulas fundamental for what follows by specializing expansion IV, or more shortly by direct calculation (interchanging the symbols), for $a_\vartheta(a\theta u)^2$, $a_\vartheta^2(a\theta u)^2$, $(a\theta u)^2$, according to the following ansatz:
\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\]
for $(a\theta u)^2$\srcfn{*)}{Gordan--Kerschensteiner, loc. cit., p. 92.}:
\[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

We add the formula, likewise obtained from the reduction of the modulus $(abc)$:
\[
a_\nu^3a_xu_\nu=\frac13 i\cdot u_x. \tag{2.}
\]

\emph{From formulas (1.) and (2.) and from the formulas formed analogously for the ground form $\nu$, all later reduction formulas are derived by polarisation}, except for the relations for the decomposable forms. From formulas (1.) we see:

The form sequences lead as follows:
\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\text{to}& \text{symbols }\nu\text{ alone},\\[0.2em]
a_\vartheta &\text{to}& \text{symbols }\A\text{ and }\nu,\\[0.2em]
(a\theta u)^2 &\text{to}& \text{symbols }j,\A\text{ and }\nu,\\[0.2em]
(a\theta u)^2\text{ under folding I} &\text{to}& \text{symbols }j\text{ and }\nu,\\[0.2em]
(a\theta u)^2\text{ under folding II} &\text{to}& \text{symbols }\A\text{ and }\nu.
\end{array}
\]

We can therefore replace:
\begin{enumerate}
\item modulo $(\A,\nu)$: foldings with $j$ by corresponding foldings with $(a\theta u)^2$ or $(a\theta u)^3$;
\item \NFolio{2}{40}modulo $(\nu)$: foldings with $\A$ by corresponding foldings with $a_\vartheta$ or $a_\vartheta(a\theta u)$, or also by special foldings with $(a\theta u)^2$ (which lead only to a single folding I).
\end{enumerate}
In particular:
\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 6.}\quad\emph{Reduction of the modulus $(\A,\nu)$ to the modulus $(\nu)$.}
\end{center}\nopagebreak[4]

The reduction formulas of the preceding paragraph give us the means to set up the relatively complete system modulo $\nu$ directly; we shall see that to the system of the transferred forms one has only to add the forms $\A$ and $(a\A u)=N$ (analogously as for the cubic form, and indeed valid in general).

For the reduction of the modulus $\A$ we consider all special foldings coming into consideration, that is, the foldings of the relatively complete system modulo $(\A,\nu)$ with the system of $\A$, and begin with the forms lowest in the coefficients, the foldings of $f$ with $\A$.

\NFolio{2}{41}For the reduction of the forms $(a\A u)^2$, $(a\A u)^3$, $(a\A u)^4$, we replace the symbols $\A$ by lower forms of the form sequence according to § 5; that is, we develop the expressions
\[
a_\vartheta b_\vartheta(b\theta u)^2,\qquad
a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,\qquad
a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\]
1) by polars of the form sequence $a_\vartheta$ (symbols $\A$ and $\nu$),

2) by polars of the form sequence $b_\vartheta(b\theta u)^2$ (symbols $\nu$),

and obtain the reduction formulas (calculation below):
\begin{align}
\text{a)}\quad \underline{(a\A u)^2}
&=\frac12(\vartheta\nu x)^2-\frac25 f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta\nu x)^2 \notag\\
&\quad+u_x^2\left\{\frac16 i\cdot f-\frac1{40}s\right\},\notag\\
\text{b)}\quad \underline{(a\A u)^3}
&=-\frac3{10}\theta_\nu(\vartheta\nu x),\tag{3.}\\
\text{c)}\quad \underline{(a\A u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho .\notag
\end{align}

(The same results are also reached by the double reduction of the expressions $a_\vartheta^2(b\theta u)^2$, $a_\vartheta^2(b\theta u)^3$, $a_\vartheta^2(a\theta u)^2(b\theta u)^2$ and $a_\vartheta^2(a\theta u)(b\theta u)^3$ after elimination of $a_j^2$.)

From formulas (3.) it follows that $(a\A u)^2$ is a reducer with respect to the modulus $\nu$. Hence:

1) The reduction of the system of $\A$: the form sequence $(\A\A' u)^2\equiv a_\vartheta^2(a\A u)^2$ has the reducer $(a\A u)^2$ as a factor.

2) The reduction of the system arising by folding with the modulus $\A$:

The form sequence $(\theta\A u)^2$ has the reducer $(a\A u)^2$ as a factor.

For the forms $(\theta\A u)$ and $\A_\vartheta$ one obtains:
\[
(a\A u)^2(abu)=(\theta\A u)-u_x\cdot\A_\vartheta(\theta\A u),
\]
\[
(a\A u)(a\A b)=-\frac12\A_\vartheta+\frac12u_x\cdot\A_\vartheta^2.
\]

From the reducer $(\theta\A u)$, however, follows the reduction of the system arising by folding with the modulus $\A$.

\bigskip

The relatively complete system modulo $\nu$ therefore consists of the six forms:
\[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

As an \NFolio{2}{42}example of the series expansion in \S\ 2 we give the derivation of formula (3.)a in full; in later calculations the final formula III will be set down directly. (Polars of vanishing forms have already been omitted during the calculation; the first line gives the values inserted according to Expansion II, and the second line gives the final values found recursively, beginning with the last equation of the system.) It follows, according to Expansion II:

\begin{align*}
\text{1)}\quad&m=3,\quad n=4,\quad \lambda=2,\quad \mu=0,\quad \nu=\varkappa=1,\\
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\Delta u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[.6em]
\text{2)}\quad&m=2,\quad n=3,\quad \lambda=1,\quad \mu=1,\quad \nu=\varkappa=1,\\
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\Delta u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[.6em]
\text{3)}\quad&m=2,\quad n=3,\quad \lambda=1,\quad \mu=1,\quad \nu=1,\quad \varkappa=2,\\
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[.6em]
\NFolio{2}{43}\text{4)}\quad&m=1,\quad n=2,\quad \lambda=0,\quad \mu=2,\quad \nu=\varkappa=1,\\
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1,\quad n=2,\quad \lambda=0,\quad \mu=2,\quad \nu=1,\quad \varkappa=2\quad(\varkappa>\nu),\\
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[.6em]
\text{6)}\quad&m=1,\quad n=2,\quad \lambda=0,\quad \mu=2,\quad \nu=1,\quad \varkappa=3,\\
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[.6em]
\text{7)}\quad&m=2,\quad n=4,\quad \lambda=2,\quad \mu=\nu=\varkappa=0,\quad (\text{according to Expansion I}),\\
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[.6em]
\text{8)}\quad&m=1,\quad n=3,\quad \lambda=1,\quad \mu=1,\quad \nu=\varkappa=0,\quad (\text{Expansion I}),\\
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[.6em]
\text{9)}\quad&m=1,\quad n=3,\quad \lambda=1,\quad \mu=\varkappa=1,\quad \nu=0,\quad (\text{Expansion I}),\\
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{align*}

From 1) and 4) it follows:
\[
\begin{aligned}
(a\Delta u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\
(a\Delta u)^2
&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

(For conversion into the symbols $\theta$ cf. \S\ 8 and \S\ 9.) Formula (3.)a can be computed still more briefly by direct transfer of Expansion I, introducing the auxiliary variable $w=x\widehat{ub}$, whereas already \NFolio{2}{44}for formulas (3.)b and (3.)c the path taken here becomes the simpler one; for (3.)b one knows in advance, by \S\ 9, that all terms with factor $u_x$ are to be omitted. For the calculation of (3.)b and (3.)c one obtains:
\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\Delta u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\Delta u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

Supplementary remark: the transvectants of $f$ over $j$ that are reducible according to \S\ 5 are computed analogously. One obtains
\[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\left(\frac92\theta_\nu^2-\frac12H\right)-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

From (3.) and (4.) it follows, by transfer from the binary domain, that
\[
(\theta\theta'u)^2=\frac13\,j\cdot f\modu{\nu}\srcfnmark{*)}.
\]
\srcfntext{*)}{Gordan--Kerschensteiner, loc. cit., p. 181.}
The remaining forms of the form sequence $(\theta\theta'u)^2$ and the form $\theta'_\vartheta$ are reducible to symbols $\nu$. We can therefore replace:
\[
\bmod\ \nu:\quad \text{foldings with } f\cdot j
\text{ by the corresponding foldings with }(\theta\theta'u)^2.
\]
Furthermore,
\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A,
\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter III.\quad The relatively complete system modulo $(s,\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 7.\quad Overview of the formation of the system.}
\end{center}\nopagebreak[4]

In order to pass from the relatively complete system modulo $\nu$ to the relatively complete system with the next higher modulus, one has, by Definition \S\ 3, to form the system of $\nu$ with respect to this higher modulus and to fold it with the forms of the relatively complete system modulo $\nu$. But $\nu=u_\nu^4$, as a contravariant of the fourth degree, is dual to the form $f$. If therefore we regard $\nu$ as the ground form, we obtain a relatively complete system of six forms modulo $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$.

Thus, for the formation of the relatively complete system modulo $s$ (System III), we have to transvect
\[
\begin{array}{ll}
\text{System I:} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{over}\vphantom{\dfrac11}\\[0.3em]
\text{System II:} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\]
It will be shown (formula (13.)) that the form $g$ is reducible, and hence that System II consists of only five forms.

In \NFolio{2}{46}the course of the calculation the quadratic forms
\[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,
\qquad
 t=t_x^2=a_\eta^4H_x^2
\]
are adjoined as moduli, so that one obtains a relatively complete system modulo $(s,\varrho,t)$; and the modulus $(\varrho,t)$ is to be regarded as a higher modulus than the modulus $s$.

The arrangement of the individual forms is to follow the order in the coefficients. We normalize the folding
\[
\theta_\eta(K_\eta,\theta_l,\ldots)
\]
as higher than the folding
\[
H_\vartheta(H_k,L_\vartheta,\ldots).
\]
Consequently, by \S\ 1 and \S\ 3b, the ordering of the individual forms of the same order is uniquely determined.

The formation of the forms of the same order is carried out in tabular form:

I. Indication of which forms of Systems I and II are to be folded with each other in order to obtain the prescribed order in the coefficients.

II. Listing of the irreducible forms according to the scheme of the form sequence.

III. Reduction of the reducible or decomposable form sequences or forms, that is, of those places where the total form sequence breaks off, thereby proving that all irreducible constructions have been exhausted by those indicated.

IV. Consequences: 1) indication of newly arising reducers; 2) indication of those forms which do not enter, in products with forms of the same system, into folding with forms of the other system.

It will be shown that only the following occur:

1) foldings of one form of System I with one form of System II;

2) foldings of powers of $\theta$, respectively $H$, or of two forms of one system with one form of the second system.

We shall \NFolio{2}{47}obtain the following scheme for folding:
\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{System I}} & \text{folded with} & \multicolumn{3}{c}{\text{System II}}\\[0.25em]
1. & \text{order} & f & & 2. & \text{order} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

For checking the calculation, besides the ``double reduction'', the two special forms serve:

\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\frac{i}{6}u_x^2,& s&=\frac{i}{3}f,\\
a_\eta^2&=-\frac19 i\theta,& \A_\nu^2&=\frac{i}{6}\theta,& \sigma&=-\frac{i}{6}j,\\
g&=-\frac23i\Delta,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\frac43if,& a_\eta^2&=\frac29i\theta,\\
\Delta_\nu^2&=\frac1{15}i\theta,& \sigma&=\frac43ij,& g&=\frac43i\Delta,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

Supplementary remark: for the ground form $\nu$, formulas (1.), (2.), (3.), (4.) correspond to the following:
\[
\tag{5.}
\begin{array}{c|c|c}\cdot & \underline{H_\nu}=\frac13u_x\cdot\sigma & \cdot\\[0.4em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.4em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.4em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\]
\[
A=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,
\quad B=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,
\quad C=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\]
\[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-
\frac45u_x\cdot\,s_\eta(Hsu)^2
+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-
\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 8.\quad Forms of the third order (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Folding of $f$ with $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{Reduction:}
\[
a_\nu^3=\frac13 i u_x\qquad\text{(formula (2.)).}
\]
\noindent\emph{Consequences:} 1) $a_\nu^3$ is a \NFolio{2}{48}reducer. 2) $f$ enters into folding with $\nu$ only in products with contragredient forms $(j)$. The same holds for $\nu$ with respect to $f$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 9.\quad Forms of the fourth order (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Folding of $\theta$ with $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{Reductions:} From the reducer $a_\nu^3$, by double reduction of the expressions $a_\nu^3(abu)$, $a_\nu^3b_\nu$, $a_\nu^3b_\nu(abu)$ according to the ansatz:

\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

The formulas obtained are:
\[
\tag{9.}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
& \underline{\theta_\nu^3(\vartheta\nu x)}=0
& \underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{adjoined modulus, \S\ 7}),\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
& &
\end{array}
\]

\noindent\emph{Consequences:} 1) $\theta_\nu^2(\vartheta\nu x)^2$ is a \NFolio{2}{49}reducer. 2) $\nu$ enters into folding with $\theta$ only in products with contragredient forms $(g)$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 10.\quad Forms of the fifth order (System III).}
\end{center}\nopagebreak[4]

\[
\text{Folding of }\left\{\begin{array}{l}
K,j,\A \text{ with }\nu,\\
f\text{ with }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\]
\[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) Form sequence $K_\nu^3$: reducer $a_\nu^3$.

Form $K_\nu^2(k\nu x)^2$: reducer $\theta_\nu^2(\vartheta\nu x)^2$.
\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\]
\NFolio{2}{50}are decomposable forms according to \S\ 3.

\noindent B) Form
\[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\]

\[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{cf. \S\ 5 end}).
\]

\noindent C) Form $\A_\nu^4$: reducer $\theta_\nu^4$.

Forms $\A_\nu^2$ and $\A_\nu^3$: reducer $a_\nu^3$ or $\theta_\nu^4$ by replacing the form $\A$ by lower forms of the form sequence (\S\ 5 end), i.e. by double reduction of the expressions
\[
a_\vartheta a_\nu^3,
\qquad a_\vartheta a_\nu^3\theta_\nu,
\qquad a_\vartheta\theta_\nu^4.
\]
The double calculation of $\A_\nu^3$ gives rise to the reduction of the higher form $a_\eta^3$.

\noindent\NFolio{2}{51}\emph{Reduction formulas:}
\[
\tag{10}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{Derivation of the formulas:}
\[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\]
\[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) reduction of $a_\eta^3$ by double reduction of $\A_\nu^3$ (C).

The remaining \NFolio{2}{52}reductions are obtained by a computation dualistically opposite to that of \S\ 9.

\noindent\emph{Reduction formulas:}
\[
\tag{11}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3,&
 \underline{a_\eta^2(aHu)^2}&=\dfrac49 i\nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
& \underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{adjoined as a modulus}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $(j\nu x)^4$, $\A_\nu^2$, $a_\eta^2(aHu)$ are reducers.

2) $\nu$ enters only in products with contragredient forms in foldings with $K,j,\A$; the same holds for $f$ in relation to $H$, and for $j$ in relation to $\nu$, since $\theta_\nu(\vartheta\cdot j,\nu,x)^3$ becomes reducible according to \S\ 11 B.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 11.\quad Forms of the sixth order (System III).}
\end{center}\nopagebreak[4]
\[
\text{Folding of }\left\{\begin{array}{l}
\theta^2,
 f\cdot j,
 N \text{ with }\nu,\\
\theta\text{ with }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) $(\vartheta^2\nu x)^4$ decomposes according to formula (3.)a:
\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}decomposes according to formula (9.)a if, following the end of \S\ 6, we replace $f\cdot j$ by $(\theta\theta'u)^2$ and take account of the reducibility of $\theta_\vartheta'$:
\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\]
Forms $a_\nu(j\nu x)^3$ and $a_\nu^2(j\nu x)^2$: reducer $a_j$ and $(j\nu x)^4$:
\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\]
\[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) Form sequence $N_\nu^2$; reducer $\A_\nu^2$. $(n\nu x)$ and $N_\nu(n\nu x)$ decompose as a transvection over functional determinants according to \S\ 3.

\noindent D) \emph{Overview of the reductions:}

a) Form sequence $\theta_\eta^2H_\vartheta$: reducer $a_\eta^2(aHu)$. (Leads to forms with higher symbols.)

b) Form sequence $\theta_\eta H_\vartheta$: reducer $a_\eta^2(aHu)$ by double reduction. (Leads to forms with higher symbols and to higher forms of the total form sequence, i.e. to the form sequence $\theta_\eta^2$.) Instead of $\theta_\eta H_\vartheta$ we consider the form sequence
\[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\]
replace in it the symbols $\theta$ by the lower form $(abu)$, and thus arrive at the double reduction of the form sequence
\[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\]
up to the terminal form
\[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\]

c) Form sequence $\theta_\eta^3$: By double reduction of those forms which simultaneously belong to the form sequences $\theta_\eta H_\vartheta$ and $\theta_\eta^2H_\vartheta$ - i.e. the forms of the form sequence $\theta_\eta^2H_\vartheta$ - to forms with higher symbols on the one hand, and to forms with higher symbols and to the higher form sequence $\theta_\eta^3$ on the other hand.

d) Forms $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\vartheta\eta x)^2$, $\theta_\eta^3(\vartheta\eta x)$: By double reduction by means of the reducer $a$ analogous to the computation of \S\ 9.

e) Forms $\theta_\eta^2(\theta Hu)^2$ and $\theta_\eta^2(\vartheta\eta x)^2$: By double reduction of the expressions $\A_\nu^2(a\A u)^4$ and $(a\A\widehat{\nu x})^4$ by means of the reducers $\A_\nu^2$ and $(a\A u)^4$.

f) Forms $H_\vartheta$ and $H_\vartheta^2$: Decomposable forms. This follows for $H_\vartheta^2$ by double reduction of the expression $\A_\nu^2(a\A u)^2$ or also by direct calculation of the products $(a_\nu^2)^2$, $a_\nu^2\cdot b_{\nu_1}$ by forms of the system. (The \NFolio{2}{54}analogous calculation of $(a_\nu)^2$ gives a relation between decomposable forms.)

g) Reduction of higher forms by the fact that forms of the form sequence $\theta\cdot H$ admit two reduction possibilities (belong to two reducible form sequences), namely:
\begin{quote}\small
$g$: by double reduction of $\theta_\eta^2(\vartheta\eta x)^2$; allows reduction d) and e).\par
$s_\vartheta^2(\theta su)$: by double reduction of $\theta_\eta^3(\vartheta\eta x)$; allows reduction c) and d).\par
$s_\vartheta^2(\theta su)^2$: by double reduction of $\theta_\eta^2H_\vartheta^2$; allows reduction a) and has the reducer $\theta_\nu^2(\vartheta\nu x)^2$ as a factor.\par
$s_\nu^2$: by double reduction of $\theta_\eta^3H_\vartheta$; allows reduction a) and c).
\end{quote}
The proof of the independence of the remaining forms is obtained by double reduction of the form sequence $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$.

\noindent\emph{Execution of the reductions:}

The existence of reductions a), b), c), d) is clear a priori, since according to the stated law of formation the relations arising from double reduction are independent of one another. For reductions e), f), g), it must be shown by computation that no identities arise.

Proceeding symmetrically with the diagonal term in the form sequence $\theta\cdot H$ up to the form $\theta_\eta$, and partly indicating the calculation, we also give the formulas obtained by reductions a), b), c), d), since they are used partly in reductions e), f), g), and partly later.

\noindent 1) $H_\vartheta$ and $H_\vartheta^2$ according to f). According to the ansatz\srcfn{*)}{The sign $\sim$ in place of the equality sign means that products of $u_x$ with forms higher than those arising by foldings III and IV are omitted.}
\[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\]
after substitution of \NFolio{2}{55}the value of $\theta_\eta H_\vartheta$, the formulas arise:
\[
\tag{12}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2
+\frac1{12}s\cdot\nu-\frac19if\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) $\theta_\eta H_\vartheta$ according to b):
\[
\begin{aligned}
a_\eta^2(aHu)(abu)&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)
\sim \theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\]
From formulas (5.) and (11.) it follows:
\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) $\theta_\eta H_\vartheta(\theta Hu)$ is computed according to b), analogously to $\theta_\eta H_\vartheta$:
\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) $\theta_\eta H_\vartheta(\vartheta\eta x)$ according to b); $\theta_\eta^2(\vartheta\eta x)$ according to d) (cf. \S\ 9):
\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\]
\[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{@{}c@{\quad}c@{\quad}c@{}}
\theta_\eta H_\vartheta^2\text{ according to b)}&
\theta_\eta^2H_\vartheta\text{ according to a)}&
\begin{array}{c}\theta_\eta^2H_\vartheta\text{ according to b)}\\[-0.2em]\text{and thereby }\theta_\eta^3\text{ according to c)}\end{array}\\
\text{from }a_\eta^2(aHb)(bHu)&
\text{from }a_\eta^2(Hab)(abu);&
\text{from }a_\eta^3(bHu)(abu)
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\R-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\R-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\R-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{and hence}
\qquad
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) $\theta_\eta^2(\theta Hu)^2$ according to e):
\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}
=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4+\nu\R
\quad(\text{according to formula (3.)c}),
\]
\[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{according to formula (10.)a}),
\]
\[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) $\theta_\eta^2(\vartheta\eta x)^2$ according to d) and e). From this reduction of the higher form $g$.

By a \NFolio{2}{56}computation analogous to that in \S\ 9, it follows:
\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta-\frac1{12}g
=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\R x)^2+\frac4{15}f\cdot a_\R^2+\frac8{15}f\cdot t
\quad(\text{according to formula (11.)}).
\end{aligned}
\]
By the \NFolio{2}{57}corresponding computation as above it follows:
\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4
=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{according to formula (3.)c}),
\]
\[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&= -\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\R x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{according to formula (10.)}).
\end{aligned}
\]

\[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\R x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\]
and by comparing the two values of $\theta_\eta^2(\vartheta\eta x)^2$ according to g):
\srcnumdisplay{(13.)\srcfnmark{*)}}{%
0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}
\srcfntext{*)}{This is the relation, mentioned in the note to the introduction, among the three covariants of order 6 and degree 6.}

\noindent 8) $\theta_\eta^2H_\vartheta(\theta Hu)$ according to a) and b), from this $\theta_\eta^3(\theta Hu)$ according to c) (forms with the factor $u_x$ vanish):
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\R x),
\]
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\R x),
\]
\[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) $\theta_\eta^2H_\vartheta(\vartheta\eta x)$ according to a) and b), from this $\theta_\eta^3(\vartheta\eta x)$ according to c). $\theta_\eta^3(\vartheta\eta x)$ according to d), from this reduction of the higher form $s_\vartheta^2(\theta su)$ according to g) (forms with the factor $u_x$ vanish):
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\]
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\]
\[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\]
\[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\R(\vartheta\R x)+\frac15(atu),
\]
\[
\tag{14}
s_\vartheta^2(\theta su)=\frac45\theta_\R(\vartheta\R x)+\frac25(atu).
\]

\noindent \NFolio{2}{58}10) $\theta_\eta^2H_\vartheta^2$ according to a) and by reducer $\theta_\nu^2(\vartheta\nu x)^2$, $\theta_\eta^3H_\vartheta$ according to a) and c), $\theta_\eta^4$ according to c), from this reduction of the higher forms $s_\vartheta^2(\theta su)^2$ and $s_\nu^2$ according to g):
\[
\begin{aligned}
\text{According to a)}\quad
\theta_\eta^2H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{By }\theta_\nu^2(\vartheta\nu x)^2:
\quad\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\R x)^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{According to a)}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{According to c)}\quad
\theta_\eta^3H_\vartheta:
 a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\R x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\]
According to c)
\[
\begin{aligned}
\theta_\eta^4&=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\R^2\\
&\quad-\frac{14}{45}(\nu\R x)^2+\frac2{15}(atu)^2.
\end{aligned}
\]
According to g), from the two values for $\theta_\eta^2H_\vartheta^2$:
\[
\tag{15}
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\R x)^2-\frac19Ju_x^2\\
&=\frac89ia_\nu^2+\frac8{15}\theta_\R^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\R x)^2-\frac4{27}i^2u_x^2.
\end{aligned}
\]
According to g), from the two values for $\theta_\eta^3H_\vartheta$:
\[
\tag{16}
s_\nu^2=\frac43ia_\nu^2+\frac45\theta_\R^2+\frac85(atu)^2-\frac{26}{15}(\nu\R x)^2+\frac16Ju_x^2-\frac29i^2u_x^2.
\]
Formula (16.) gives the basis for the reduction of the modulus $(ss'u)^4$, \NFolio{2}{59}and formula (13.) gives the basis for the reduction of the system of $s$. (\S\ 17.)

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $a_\nu(j\nu x)^3$, $\theta_\eta H_\vartheta$, $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\theta Hu)^2$ are reducers, $a_\nu(j\nu x)^2$, $H_\vartheta$ and $H_\vartheta^2$ decomposable forms.

2) The form of the system II: $j(\nu)=g=(\nu\eta x)^4H_x^2$ is reducible.

3) Since the only contragredient form $g$ becomes reducible, $\nu$ does not enter at all in powers or in products with forms of the same system in folding with System I.

$\theta$ enters into foldings only as a contravariant in products or powers; correspondingly, $H$ enters only as a covariant (cf. \S\ 13 B).

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 12.\quad Forms of the seventh order.}
\end{center}\nopagebreak[4]
\[
\text{Folding of }\left\{\begin{array}{l}
\theta\cdot K\text{ with }\nu,\\
K,j,\A\text{ with }H,\\
f\text{ with }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ decomposes as a single transvection over the decomposable form $(\vartheta^2\nu x)^4$.

\noindent B) Form sequence $H_kK_\eta$: reducer $H_\vartheta\theta_\eta$.

Form sequence $K_\eta^2(KHu)$: reducer $a_\eta^2(aHu)$.

Form sequence $K_\eta^2(k\eta x)$: reducer $\theta_\eta^2(\vartheta\eta x)$.

The \NFolio{2}{60}resulting double reduction of the form sequence $K_\eta^3$ gives rise to the reduction of the higher form sequence $(j\eta x)^3$.

$(KHu)$, $(k\eta x)$, $K_\eta(k\eta x)$ decomposable forms according to \S\ 3.

$H_k(KHu)$, $K_\eta(KHu)$ decompose as arising by single folding with the decomposable form $K_\nu(k\nu x)$ and the functional determinant
\[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\]
A relation between decomposable forms corresponds to the double representation of $K_\nu^2$. One obtains:
\[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{product theorem})\modu{(\nu^3)},\end{aligned}
\]
\[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)
=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu.
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{Products in which one of the forms is a contravariant, as in this case $f\cdot\theta_\nu^3\cdot\nu$, are omitted in all relations between decomposable forms, since they are of no significance in the application of the formulas to system $s_{IV}$.}
The forms $H_k$, $H_k(k\eta x)$, $H_k^2$, $H_k^2(k\eta x)$ decompose as arising by single folding with the decomposable forms $H_\vartheta$ and $H_\vartheta^2$ (cf. \S\ 3. 2), a) and b)).

We have
\[
H_k=H_\vartheta(a\theta u)\sim [H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu)
\]
(specialization $y=\widehat{uv}$ of 2)a).
\[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S\ 3. 2)b),
\]
\[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent C) \NFolio{2}{61}Form sequence $(j\eta x)^3$: Reducible by double reduction of the form sequence $K_\eta^3$ according to B); according to the ansatz:
\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{Cf. \S\ 5 end.})
\end{aligned}
\]
The analogous ansatz holds up to the terminal form of the form sequence:
\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\]
Form $(j\eta x)^2$: decomposes 1) by twofold \protect\Example{75}polarization of the relation for the decomposable form $H_\vartheta^2$ ((12.) b);

2) by direct calculation of the product $a_\nu\cdot\theta_\nu^3$; thereby obtaining the decomposition of the higher form $(\A Hu)^2$. One obtains:
\[
\tag{18}
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3a_{\nu_1},
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}.
\]
according to the ansatz:
\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{product theorem})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\]
\[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) Form sequence $\A_\eta(\A Hu)$: reducer $\A_\nu^2$.

$(\A Hu)^2$ decomposable form \NFolio{2}{62}according to C).

\noindent E) Form sequence $a_l^2(aLu)$: reducer $a_\eta^2(aHu)$. Forms $(aLu)$ and $a_l(aLu)$: They decompose as transvections over functional determinants according to \S\ 3.

\noindent F) Form sequence $a_\sigma^3$: reducer $a_\eta^3$.

Forms $a_\sigma^2$ and $a_\sigma^3$: reducer $a_\nu^3$ and $a_\eta^3$ by double reduction of the corresponding expressions
\[
H_\nu a_\nu^3\quad\text{and}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{and}\quad H_\nu a_\eta^4
\]
(cf. \S\ 10. C) reduction of $\A_\nu^2$ and $\A_\nu^3$).

From this reduction for the higher forms $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu(asu)^2$ and for forms in symbols $\R,t$ ($a_\nu a_\varrho^2$) taking account of (16.):
\[
\tag{19}
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0,
\end{array}\right\}\modu{(\R,t)}.
\]
Form $a_\sigma$: decomposes by polarization of (12.)b or, more briefly, by direct expansion of the product $a_\nu^2\cdot\theta_\nu^3$ according to the ansatz:
\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\]
\NFolio{2}{63}and taking account of the reduction of $H_j(j\eta x)^2$ (C):
\[
\tag{20}a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $(j\eta x)^3$, $\A_\eta(\A Hu)$, $a_\sigma^2$ are reducers, $(j\eta x)^2$, $(\A Hu)^2$, $a_\sigma$ decomposable forms.

2) $f$ enters into folding with $L$ only in products with contragredient forms; and $f$, hence also $K$ and $N$, do not enter at all into folding with $\sigma$ and consequently with $(\nu\sigma x)$. The form $j$ enters only in products with contragredient forms; $\A$ does not enter at all in products in folding with $H$ and $L$ (this follows from $\A_\eta(\A Hu)$ and $(\A Hu)^2$). Likewise $\sigma$, and consequently $(\nu\sigma x)$, do not enter in products in folding with any form of System I. Thus, among products in System II, taking account of the consequences of \S\ 11, there remain only powers of $H$ and products of $H$ with $L$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 13.\quad Forms of the eighth order (System III).}
\end{center}\nopagebreak[4]
\[
\text{Folding of }\left\{\begin{array}{l}
\A\cdot j\text{ with }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ with }H,\\
\theta\text{ with }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) $\A_\nu(j\nu x)^3$: reducer $a_\nu(j\nu x)^3$.

$\A_\nu(j\nu x)^2$ is reducible by the decomposable form $a_\nu(j\nu x)^2$ according to \S\ 3. 2)b, taking account of the reducer $\theta_{\vartheta'}$. Indeed, according to \S\ 11 B), one obtains:
\[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\]
(reducer $a_j$ \NFolio{2}{64}and $\theta_{\vartheta'}$).

\noindent B) The forms $H_\vartheta(\vartheta'\eta x)^2$, $H_\vartheta^2(\vartheta'\eta x)$, $H_\vartheta^2(\vartheta'\eta x)^2$ decompose as arising by successive single folding with the decomposable forms $H_\vartheta$ and $H_\vartheta^2$, respectively $H_\vartheta a_\eta$ and $H_\vartheta^2a_\eta$ according to \S\ 3. 2)b) and according to the relation:
\[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) Form sequence $a_\eta(j\eta x)^2$: reducers $a_j$ and $(j\eta x)^3$.

Form $a_\eta(j\eta x)$ decomposes: reducer $a_j$ and single folding with the decomposable form $(j\eta x)^2$ according to \S\ 3, 2)a (specialization $y=uv$).

Form $a_\eta H_j$ decomposes: 1) by single folding with the decomposable form $a_\nu(j\nu x)^2$;

2) by a special twofold folding with the decomposable form $(j\eta x)^2$; from this one obtains a relation between decomposable forms.

From $a_\nu(j\nu x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\]
From $(j\eta x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\]
(products with contravariants are omitted), according to the ansatz:
\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\]
and by interchanging the symbols in $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$.

\noindent D) Form sequence $N_\eta(NHu)$: reducer $\A_\nu^2$.

$(NHu)$, $(n\eta x)$, $N_\eta(n\eta x)$, $H_n(NHu)$ decomposable forms (cf. \S\ 12 B), $(NHu)^2$ decomposes by single folding with the form $(\A Hu)^2$.

\noindent E) Form sequences $\theta_lL_\vartheta$, $\theta_l^2(\theta Lu)^2$, $\theta_l^2(\vartheta lx)$:

Reducers: $\theta_\eta H_\vartheta$, $\theta_\eta^2(\theta Hu)^2$, $\theta_\eta^2(\vartheta\eta x)$.

Forms $(\theta Lu)$, $(\vartheta lx)$, $L_\vartheta$, $L_\vartheta(\theta Lu)$, $\theta_l(\theta Lu)$, $L_\vartheta(\vartheta lx)$, $\theta_l(\vartheta lx)$, $L_\vartheta^2$, $L_\vartheta^2(\theta Lu)$, $\theta_l^2(\theta Lu)$ decompose. (Dualistically opposite to the decomposable forms of \S\ 12 B).

\noindent F) Form sequence $\theta_\sigma(\vartheta\sigma x)$: reducer $a_\sigma^2$.

Forms $(\vartheta\sigma x)$ and $(\vartheta\sigma x)^2$ decompose, as arising by single folding with the decomposable form $a_\sigma$; $\theta_\sigma$, which arises by twofold folding, decomposes, since the form sequence
\[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{modulo }(s,\R,t,i,J):
\]
\[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

$\theta^3$ or $\theta^2K$ \NFolio{2}{65}does not enter into folding with $H$; $\theta$ enters into folding with $L$ only as a contravariant in powers or products, and not at all into folding with $\sigma$ and $(\nu\sigma x)$.

$N$ does not enter, in products, into folding with any form of System II, nor with powers or products of forms of System II. Taking into account the consequences of the preceding sections, the only products remaining in System I are $f\cdot j$, $\A\cdot j$, powers of $\theta$, and products of $\theta\cdot K$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 14.\quad Forms of the ninth order (System III).}
\end{center}\nopagebreak[4]
\[
\text{Folding of }\left\{\begin{array}{l}
\theta\cdot K\text{ with }H,\\
K,j,\A\text{ with }L,\\
j,\A\text{ with }\sigma,\\
f\text{ with }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) the forms $H_\vartheta(k\eta x)^3$, $H_\vartheta^2(k\eta x)^2$, $H_\vartheta^2(k\eta x)^3$ decompose as arising by successive single folding with decomposable forms.

B) Form sequences $K_lL_k$, $K_l^2(KLu)$, $K_l^2(klx)$:

Reducers: $\theta_\eta H_\vartheta$, $a_\eta^2(aHu)$, $\theta_\eta^2(\vartheta\eta x)$.

Forms $K_l$, $K_l(KLu)$, $K_l(klx)$, $(KLu)^2$, $(klx)^2$ decompose as transvectants involving functional determinants (\S\ 3).

Forms $L_k$, $L_k(KLu)$, $L_k(KLu)^2$, $L_k(klx)$, $L_k(klx)^2$, $L_k^2$, $L_k^2(KLu)$, $L_k^2(klx)$, $L_k^3$, $K_l(KLu)^2$, $K_l(klx)^2$ decompose as arising by single folding with the decomposable forms:
\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\]
according to \S\ 3. 2), a) and b).

C) Form sequence $(jlx)^3$: reducer $(j\eta x)^3$.

Forms $(jlx)^2$ and $L_j(jlx)$: arising by single folding with the decomposable form $(j\eta x)^2$.

D) Form sequence $\A_l(\A Lu)$: reducer $\A_\nu^2$.

Forms $(\A Lu)^2$, $(\A Lu)^3$: Single folding with the decomposable form $(\A Hu)^2$.

E) Form sequence $(j\sigma x)^2$: reducer $a_\sigma^2$ by replacing $j$ by lower forms of the form sequence (\S\ 5):
\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots,
\qquad
a_\sigma^2(a\theta\sigma x)^2=\frac13(j\sigma x)^4.
\]
F) Form sequence $\A_\sigma^2$: reducer $a_\sigma^2$.

Form $\A_\sigma$: reducer $a_\sigma^2$ by replacing $\A$ by lower forms of the form sequence:
\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{Consequences:} Only the form $j$ enters into folding with $\sigma$ and $(\nu\sigma x)$.

$N$ \NFolio{2}{67}does not enter into folding with $L$, since the form $N_l$ corresponding to $\A_l$ decomposes.

\Needspace{11\baselineskip}
\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 15.\quad Forms of the tenth order (System III).}
\end{center}\nopagebreak[4]
\[
\text{Folding of }\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ with }L,\\
\theta\text{ with }H^2.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) and B): Decomposition of the remaining forms by single folding with decomposable forms.

C) Decomposition of the remaining forms according to \S\ 13 B) by the dualistically opposite consideration.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

$\theta^2\cdot K$ does not enter into folding with $L$; correspondingly, $H^2L$ does not enter into folding with $K$. The forms $H^3$ and $H^2L$ do not enter into folding with $\theta$. The folding scheme of \S\ 7 is therefore proved.

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S\ 16.\quad Forms of the 11th, 12th, 13th, and 15th orders (System III).}
\end{center}\nopagebreak[4]

\noindent\emph{11th order.}
\[
\text{Folding of }\left\{\begin{array}{l}
\theta\cdot K\text{ with }L,\\
K,j\text{ with }H^2,\\
j\text{ with }(\nu\sigma x),\\
f\text{ with }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{12th order.}
\[
\text{Folding of }\left\{\begin{array}{l}
\theta^3\text{ with }L,\\
\theta\text{ with }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4.\end{array}
\]

\noindent\emph{13th order.}
\[
\text{Folding of }K\text{ with }H\cdot L.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{15th order.}
\[
\text{Folding of }K\text{ with }H^3.
\]
\noindent\emph{Irreducible form:}
\[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

The forms $H_{j^3}^2$, $H_{j^4}^2$ have reducer $L_j^3$, from the relation:
\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\]
Decomposition or reducibility of the remaining forms follows from the considerations of the earlier sections.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

According to \NFolio{2}{69}the folding scheme of \S\ 7 and the consequences of \S\S\ 8--15, the irreducible forms of System III (117 forms) are thereby exhausted.

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter IV.\quad The relatively complete system mod $(\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 17.\quad Reduction of the modulus $(ss'u)^4$ and of the system of $s$.}
\end{center}\nopagebreak[4]

For the formation of the next higher relatively complete system, one must, in analogy with \S\ 7, form the system of $s$ with respect to the next modulus
\[
\nu(s)=(ss'u)^4
\]
and fold it with the forms of the relatively complete system mod $s$. It will be shown that, after introduction of the modulus $(\varrho,t)$ as the higher modulus,
\[
\begin{array}{ll}
\text{A)}&\text{the modulus }(ss'u)^4\text{ becomes reducible,}\vphantom{\dfrac11}\\
\text{B)}&\text{the system of }s\text{ consists of the single form }s.
\end{array}
\]

A) The reduction of the modulus $(ss'u)^4$ follows at once from the reducer $s_\nu^2$ found by formula (16.), \S\ 11. From
\[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\]
there follows, by polarization from $x$ to $\nu_1$,
\srcnumdisplay{(21.)\srcfnmark{*)}}{%
\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
}

and with this the reduction of the modulus $(ss'u)^4$.

\srcfntext{*)}{From formula (21.) there follows the relation, mentioned in the note to the introduction, among the three invariants of order 9, using formula (10.)c:
\srcnumdisplay{(22.)}{%
\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) The reduction of
\[
Z=(ss'u)^2=\theta(s)
\]
and hence the reduction of the system of $s$ is obtained by replacing the form $Z$ by the lower form $g_\nu^2$, according to formula (8.)b, \S\ 7, taking into account the relation
\[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\]
\NFolio{2}{70}The form $g_\nu^2$ has, by formula (13.), \S\ 11, the reducer $s_\nu^2$ as a factor. By formula (8.) and (16.) one obtains
\[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\]
and by formulas (13.), (14.), (15.), (16.),
\[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\]
Thus
\[
\tag{23}
 Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
\]

The relatively complete system mod $((ss'u)^4,\varrho,t)$ therefore passes into a relatively complete system mod $(\varrho,t)$, and from this, by transvection over the known system of two quadratic forms, the absolutely complete system arises. In order to form the relatively complete system mod $(\varrho,t)$, since by formula (23.) the system of $s$ reduces to the form $s$, we must transvect the relatively complete system mod $(s,\varrho,t)$ over $s$ and over powers of $s$. It will be shown that powers of $s$ enter into folding only with System I.

Among \NFolio{2}{71}forms of the same order and the same degree, we define as ``higher forms'' those which have arisen from higher forms of the relatively complete system mod $(s,\varrho,t)$ by folding with $s$, regarding the folding with $s$ merely as a polarization of the original forms. Thus the order of the individual forms is uniquely determined (cf. \S\ 1, form sequences 2). For instance,
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{ is higher than }s_\eta((\theta Hu)^2,s,u)\srcfnmark{*)},
\]\srcfntext{*)}{For brevity of notation, we include the term of the transvectant, rather than the complete transvectant $[(\theta Hu)^2]_{\widehat{su}}s$, as a form of the system. In writing formulas, we replace every transvectant by its initial term; for example, we replace $(\theta_\eta(\theta Hu),s,u)^2$ by $\theta_\eta(\theta Hu)(\theta su)^2$.}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ is higher than }(\theta_\eta(\theta Hu),s,u)^2.
\]

We divide the resulting system into the four subsystems
\[
\begin{array}{ll}
\text{System }s_I:&\text{obtained by folding }s\text{ and powers of }s\text{ with System I;}\vphantom{\dfrac11}\\
\text{System }s_{II}:&\text{obtained by folding }s\text{ with System II;}\vphantom{\dfrac11}\\
\text{System }s_{III}:&\text{obtained by folding }s\text{ with the individual forms}\\
&\text{(without products) of System III and with products of one}\\
&\text{form each from Systems I and II;}\vphantom{\dfrac11}\\
\text{System }s_{IV}:&\text{obtained by folding }s\text{ with products of one form each}\\
&\text{from Systems I and III, II and III, III and III.}
\end{array}
\]
It should also be noted that from now on all formulas are to be understood mod $(\varrho,t)$; from formula (27.) on, they are to be understood mod $(\varrho,t,i,J,\text{ higher forms})$, without this being expressly stated each time.

For the reduction we collect the formulas obtained earlier:
\[
\tag{24}
\begin{aligned}
s_\nu^2&=\frac43ia_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,
& s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\[0.3em]
g&=2s_\vartheta^2-\frac43i\A,
& s_\vartheta^2(\theta su)&=0,\\[0.3em]
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\[0.3em]
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\[0.3em]
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\[0.3em]
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,
&g_\nu^4&=0.
\end{aligned}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}
\[
 s_\nu^2,
\quad s_\vartheta^2(\theta su),
\quad s_\vartheta^2s_\nu,
\quad s_\vartheta^2\theta_\nu
\]
are reducers.

\begingroup
\abovedisplayskip=6.7pt plus 2pt minus 3pt
\belowdisplayskip=6.7pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S\ 18.\quad System $s_I$.}
\end{center}\nopagebreak[4]

\[
\text{Folding of}\quad
\left\{\begin{array}{l}
s\text{ with } f;\ \theta;\ K,j,\A;\ f\cdot j,N;\ \A\cdot j,\\
s^2\text{ with }\theta,K.
\end{array}\right.
\]

\noindent\emph{Irreducible forms.}

\noindent Order 5:
\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent Order 6:
\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent Order 7:
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3\\
\cdot&s_k^2&\cdot&\cdot
\end{array}
\qquad
\begin{array}{l}
\text{B)}\ s_j,\\[0.4em]
\text{C)}\ (\A su),\ (\A su)^2.
\end{array}
\]

\noindent Order 8:
\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent Order 10:
\[
\text{A)}\ s_j(\A su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent Order 11:
\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

The form sequences
\[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\A su)^3,
 \quad (Nsu)^3
\]
have the reducer $s_\vartheta^2(\theta su)$ as a \NFolio{2}{73}factor; $s_j^2$ and $(\A su)^3$ are obtained by going back from $j$ and $\A$ to lower forms of the form sequence:
\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\A su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\A su)^4+\frac13s_j^2.
\end{aligned}
\]
Forms $s_\vartheta^2s_{\vartheta'}$ and $s_\vartheta^2s_{\vartheta'}^2$: reducers $s_\vartheta^2(\theta su)$ and $\theta_{\vartheta'}$:
\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\]
Form sequence $s_j(\A su)^2$: reducers $\A_j$ and $(\A su)^3$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

Powers of $s$ do not enter into folding with $f,j,\A,N$. The forms $f,j,\A,N$ enter into folding only in products with contragredient forms; however, in products with $f$ those forms may still be quadratic in $x$, and in products with $\A$ they may still be linear in $x$. Thus the following products of forms are to be considered:
\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{and}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\]
where $(\mu,\lambda)$ denotes a form of degree $\mu$ in $x$ and of degree $\lambda$ in $u$.

Neither \NFolio{2}{74}powers of $\theta$ or $K$ nor their products with arbitrary forms enter into folding with $s$ or $s^2$. For products with the functional determinant $K$, $K\cdot\varphi_x$ ($\varphi\ne f$ or $\theta$), the relation between decomposable forms is
\[
 K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi au).
\]
The above scheme for folding System $s_I$ is thereby proved.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 19.\quad System $s_{II}$.}
\end{center}\nopagebreak[4]

Folding of $s$ with $\nu;\ H;\ L;\ H^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{Order 6} & \text{Order 8} & \text{Order 10} & \text{Order 12}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

Form sequences $s_\eta(Hsu)$ and $s_l(Lsu)$: reducer $s_\nu^2$.

Form sequence $s_\sigma$: reducer $s_\nu^2$ from $H_\nu s_\nu^2=\dfrac23s_\sigma$.

$(H^2su)^4$ decomposes by formula (7.)a (cf. \S\ 11 A). Hence $(H\cdot L,s,u)^4$ also decomposes.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

$s^2$ does not enter into folding with System II. The form $\nu$ enters only in products with contragredient forms. The form $H$, regarded as a covariant, enters into folding in products with forms $(1,\lambda)$, $(2,\lambda)$, $(3,\lambda)$, with arbitrary $\lambda$. The forms $\sigma$ and $(\nu\sigma x)$ do not enter at \NFolio{2}{75}all, and $L$, as a functional determinant, does not enter into products in folding; the full transvections over covariants of System III become reducible. The products of Systems I and II that remain are
\[
 f\cdot\nu,\qquad \A\cdot\nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 20.\quad Forms of order 7 (System $s_{III}$).}
\end{center}\nopagebreak[4]

Folding of $s$ with $f\cdot\nu$, $a_\nu$, $a_\nu^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,
\quad s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,
\quad a_\nu s_\nu(asu),
\quad a_\nu^2(asu),
\quad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

The evident reductions that arise by direct folding with the reducers $s_\nu^2$ and $s_\eta(Hsu)$ will not be mentioned, nor will the decomposition of transvections with functional determinants.

For the forms $a_\nu s_\nu(asu)^2$ and $a_\nu^2s_\nu(asu)^2$, see formula (19.), \S\ 12; moreover,
\[
 a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\]
Form sequence $a_\nu^2s_\nu$: reducer $s_\vartheta^2(\theta su)$, obtained by going back from $a_\nu^2$ to lower forms, i.e. by double reduction of the expressions
\[
 s_\vartheta^2(a\theta s)(a\theta u),
 \qquad s_\vartheta^2(a\theta s)(a\theta u)^2
\]
according to the Ansatz
\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\]
Here $(a_\nu^2b_\nu(abu)=0)$.

The formulas obtained are
\[
\tag{25}
\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $a_\nu s_\nu(asu)^2$ and $a_\nu^2s_\nu$ are reducers.

2) The values of the forms $(\A su)^3$, $(\A su)^4$, already recognized as reducible in \S\ 19, are thereby obtained; likewise for the corresponding form sequence $(agu)^2$, \NFolio{2}{76}which, when folded with $\nu$, gives rise to double reduction through the reducer $g_\nu$:
\[
\tag{26}
\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\A su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
\]
From formula (24.) and (26.), mod $(i,J)$ (cf. p. 71),
\[
\tag{27}
\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\A su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 21.\quad Forms of 8th order (System $s_{III}$).}
\end{center}\nopagebreak[4]

Folding of $s$ with the forms of 4th order (System III). (\S\ 9.)

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2,s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

$((\vartheta\nu x),s,u)s_\nu$ \NFolio{2}{77}decomposes as a transvection over functional determinants, by \S\ 3.

Form sequence $((\vartheta\nu x),s,u)^2s_\nu$: reducers $s_\nu^2$ and $s_\vartheta^2\theta_\nu$:
\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\]
\[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{(product theorem.)}
\]
Form sequence $\theta_\nu s_\nu(\theta su)$: reducer $a_\nu s_\nu(asu)^2$ by double reduction of the expressions
\[
a_\nu s_\nu(asu)^2(abu)\quad\text{and}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\]
$\theta_\nu s_\nu(\theta su)^3$ by double reduction of $(agu)^3(abu)(bgu)^3$.

Form sequence $\theta_\nu(\vartheta\nu x)s_\nu$: reducer $a_\nu^2s_\nu$ from $\theta_\nu(\vartheta\nu x)s_\nu=a_\nu^2(abu)s_\nu$.

Form sequence $(\theta_\nu(\vartheta\nu x)^2,s,u)$: double reduction of the forms of the sequence $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$, which at the same time belong to the form sequences $((\vartheta\nu x)su)^2s_\nu$ and $\theta_\nu(\vartheta\nu x)s_\nu$.

The form $(\theta_\nu(\vartheta\nu x),s,u)$ decomposes as a single transvection over the functional determinant $\theta_\nu(\vartheta\nu x)=a_\nu^2(abu)$.

The form $((\vartheta\nu x)^2,s,u)^4$: double reduction of the expression $(a\A u)^2(\A su)^4$, or also of $(\theta gu)^4$, from formulas (27.) and analogously to the reduction of $(j\eta x)^4$ (\S\ 12 C)).

Double reduction gives the formulas:
\[
\tag{28}
\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2,\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
\]
The last group corresponds to $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $\theta_\nu(\vartheta\nu x)s_\nu$, $(\widehat{\vartheta \nu}su)(\theta su)s_\nu$, $\theta_\nu(\widehat{\vartheta \nu}su)^2$, $(\widehat{\vartheta \nu}su)^2(\theta su)^2$ are reducers.

2) The forms of 4th order $(5,\lambda)$, $(6,\lambda)$ \NFolio{2}{78}etc. do not enter into folding with $s^2$.

3) For the form sequence $(\theta gu)^2$, formulas (27.), with the reductions of this paragraph taken into account, give the following formulas:
\[
\tag{29}
\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4=0.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 22.\quad Forms of 9th order (System $s_{III}$).}
\end{center}\nopagebreak[4]

Folding of $s$ with the forms of 5th order (System III) and the product $\A\cdot\nu$ (\S\ 10).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3,s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\]
\[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2,s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) \NFolio{2}{79}The reductions follow directly from the reductions of \S\ 21 by single folding. The form sequence $K_\nu s_\nu(Ksu)^2$ has the reducers $a_\nu s_\nu(asu)^2$ and $\theta_\nu s_\nu(\theta su)^2$ as factors. Hence the higher forms $K_\nu^2(Ksu)^2$, $K_\nu^2(Ksu)^3$ decompose according to the Ansatz:
\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) Form sequence $(j\nu x)^2s_\nu$: reducer $a_\nu^2s_\nu$ from
\[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\]
$((j\nu x)^3,s,u)^2$: reducer $a_\nu^2s_\nu$ from
\[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) Forms $\A_\nu(\A su)^2$ and $s_\nu(\A su)^2$: reducer $g_\nu$ from formula (27.)a.

Form $\A_\nu s_\nu$:
1) reducer $a_\nu^2s_\nu$ from $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$;
2) decomposes by formula (27.)a through double reduction of the expression $(\A s\widehat{\nu x})^2$.

Hence the higher form $a_\eta s_\eta$ decomposes.

D) Form sequence $(aHu)^2s_\eta(asu)$: reducer $a_\nu s_\nu(asu)^2$ by double reduction of the form sequence $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$; reduction of $(aHu)^2s_\eta(asu)^2$ from $a_\nu s_\nu(asu)^2$ and $a_\nu s_\nu(asu)^3$. Hence the reduction of $(a_\eta,s,u)^4$.

Form sequence $a_\eta(aHu)s_\eta$: reducer $a_\nu^2s_\nu$. The form $a_\eta^2s_\eta$ is reduced by double reduction of the expression $(\A s\widehat{\nu x})^3$, since $a_\eta^2s_\eta$ does not arise by folding from the reducible term $a_\nu^2s_\nu(\nu\nu_1x)$ of the form $a_\eta(aHu)s_\eta$.

Form sequence $(a_\eta^2su)^2$: reducer $a_\nu^2s_\nu$ from
\[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\]
The form $(a_\eta(aHu),s,u)$ decomposes as a transvection over a functional determinant.

The reduction formulas obtained are:
\[
\tag{30}
\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots,
\quad 0=a_\eta^2s_\eta.
\end{aligned}
\]

\noindent\NFolio{2}{80}\emph{Consequences:}

1) $(j\nu x)^2s_\nu$, $\A_\nu s_\nu$, $\A_\nu(\A su)^2$, and consequently $N_\nu(Nsu)^2$, $(aHu)^2(asu)s_\eta$, $a_\eta(aHu)s_\eta$, $a_\eta^2(Hsu)^2$, are reducers; $a_\eta s_\eta$ is a decomposable form that passes into decomposable forms under all single and double foldings.

2) The forms of 5th order $(5,\lambda)$, $(6,\lambda)$ etc. do not enter into folding with $s^2$.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 23.\quad Forms of the tenth order (System $s_{III}$).}\end{center}\nopagebreak[4]
Folding of $s$ with the forms of the sixth order (System III) (\S\ 11).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\]
\[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\]
\[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}
A) The forms $((\vartheta^2\nu x)^3,s,u)^2$, $((\vartheta^2\nu x)^3,s,u)^3$ decompose:
\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\]
The remaining forms either have reducers as factors or are single foldings with decomposable forms.

B) Reducer $a_\nu^2s_\nu$ and $(\widehat{j\nu}su)s_\nu$.

C) 1. The form sequence $(\theta Hu)^2s_\eta$: a) reducer $(aHu)^2(asu)s_\eta$; b) double reduction of the form sequences $(\theta gu)^3g_\nu$ and $g_\nu(agu)^3(bgu)^2(abu)$. Hence reduction of the higher forms $(\theta_\eta su)^3$, $(H_\vartheta(\theta Hu),s,u)^3$ and $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$ [the latter form replacing $(H_\vartheta su)^4$].

2. $((\vartheta\eta x),s,u)^4$: reducer $(a_\eta su)^4$.

3. $((\vartheta\eta x)^2,s,u)^3$: reducer $s_\vartheta^2s_\nu$ from $(\widehat{\vartheta\eta}su)^2(Hsu)$. The forms $(\vartheta\eta x)s_\eta$, $(\vartheta\eta x)^2s_\eta$, $((\vartheta\eta x)^2,s,u)^2$, $\theta_\eta s_\eta$ \NFolio{2}{81}decompose by folding with the decomposable form $a_\eta s_\eta$.

4. Form sequences $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$: reducers $a_\eta(aHu)s_\eta$ and $a_\eta^2s_\eta$.

The form sequence $(\theta_\eta(\vartheta\eta x),s,u)^2$: reducer $a_\eta^2(Hsu)^2$ [except for $(\theta_\eta^2(\theta Hu),s,u)^2$, which arises from the term $a_\eta^2(bsu)(Hsu)$ by folding].

5. $(H_\vartheta(\vartheta\eta x),s,u)$, $(H_\vartheta(\vartheta\eta x),s,u)^2$: double reduction of $a_\eta(aHu)s_\eta(abu)$ and $g_\vartheta(\theta gu)g_\nu$.

The form sequence $(H_\vartheta(\vartheta\eta x),s,u)^3$: reducer $((\vartheta\nu x)^2,s,u)^2s_\nu$.

6. $(H_\vartheta(\theta Hu),s,u)$ decomposes by single folding with the decomposable form $(\theta_\nu(\vartheta\nu x),s,u)$ according to \S\ 3. 2), c), that is, by double reduction of the lower decomposable form $(H_\vartheta su)^2$:\srcfn{*)}{The sign $\equiv$ means that products of forms of lower degree have been omitted.}
\begin{align*}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{align*}
By \NFolio{2}{82}double reduction, according to 1. and 5., the following formulae arise:
\begin{equation}
\tag{31}
\begin{aligned}
0&=\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2\\
&\quad-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)-\frac54\theta_\eta(\theta Hu)^2(\theta su)\\
&\quad-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2,\\
0&=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\
0&=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2\\
&\quad+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\
0&\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad 0\equiv H_\vartheta(\widehat{\vartheta\eta} su)(Hsu)-4\theta_\eta^2(Hsu).
\end{aligned}
\end{equation}
\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}
\begin{enumerate}
\item $(\theta Hu)^2s_\eta$, $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$, $(H_\vartheta(\vartheta\eta x),s,u)$, $(\theta_\eta(\vartheta\eta x),s,u)^2$ are reducers.
\item $s^2$ does not enter into folding with the forms $(5,\lambda)$, etc., of order 6.
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 24.\quad Forms of the 11th order (System $s_{III}$).}\end{center}\nopagebreak[4]
Folding of $s$ with the forms of the 7th order (System III) (\S\ 12).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\]
\[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\]
\[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) \NFolio{2}{83}Reduction or decomposition by single folding with the corresponding forms in the symbols $\theta\cdot H$.

$(K_\eta(KHu)^2,s,u)$ and $(K_\eta(KHu)^2,s,u)^2$: decomposition according to \S\ 3. 2), a), by folding with $K_\nu^2(Ksu)$, $K_\nu^2(Ksu)^2$.

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$: decomposition according to \S\ 3. 2), b), from the decomposable form $K_\nu^2(Ksu)^3$.

B) Form sequence $(j\eta x)s_\eta$: reducer $(j\nu x)^2s_\nu$.

Form $H_j(\widehat{j\eta}su)(Hsu)$: reducer $(j\nu x)(\widehat{j\nu}su)^2$.

Form $H_j(j\eta x)(Hsu)$: decomposes by reducing the decomposable form $((j\eta x)^2,s,u)^2$ by the reducer $(j\nu x)^2s_\nu$ (formula (18.)a):
\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\]
C) Reducers $\D_\nu s_\nu$ and $\D_\nu(\D su)^2$.

D) Reduction and decomposition by single folding with the corresponding forms in the symbols $f\cdot H$.

E) From (30.)c one obtains the reduction of the decomposable form sequence $(a_\sigma su)^2$:
\begin{align*}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{align*}
\noindent\emph{Consequence:} $s^2$ does not enter into folding with the forms of order 7.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 25.\quad Forms of the 12th, 13th, 14th, and 15th orders (System $s_{III}$).}\end{center}\nopagebreak[4]
Folding of $s$ with the forms of orders 8, 9, 10, 11 (System III) (\S\S\ 13--16).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}

\noindent 12th order.
\[
\text{A)}\quad\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
\]
\[
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\]
\[
\text{C)}\quad\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
\]
\noindent\emph{Reductions:} The reductions \NFolio{2}{84}arising by direct folding with reducers or decomposable forms are no longer to be mentioned.

B) Decomposition of $((aHu)H_j,s,u)$ and $(a_\eta(aHu)H_j,s,u)$ as transvections over functional determinants.

Decomposition of $(a_\eta(aHu)H_j,s,u)^2$: double reduction of the decomposable form $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$ (\S\ 13. C):
\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) From formulae (31.) follows the reduction of the decomposable forms
\[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{and}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\]
that is, of the products $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ and $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$:
\begin{equation}
\tag{32}
\begin{aligned}
0&\equiv\theta_\nu^2(\theta su)^2(Hsu),\\
0&\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\
0&\equiv a_\nu^2(asu)^2(bHu)^2(bsu)\\
&\quad+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\
0&\equiv\theta_\nu^3(\theta su)(Hsu)^2\\
&\quad\hbox{from }0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\\
&\quad(\hbox{reducer }a_\eta^2(Hsu)^2).
\end{aligned}
\end{equation}

\noindent \emph{Irreducible forms.}\par
\noindent 13th order.
\[
\text{A)}\ ((KLu)^3,s,u)^2,\ ((KLu)^3,s,u)^3,\qquad
\text{B)}\ (L_jsu)^2,
\qquad
\text{C)}\ ((aH^2u)^3,s,u)^2.
\]
\noindent 14th order.
\[
\text{A)}\ ((aLu)^2L_j,s,u)^2,
\qquad
\text{B)}\ ((\theta H^2u)^3,s,u)^2.
\]
\noindent 15th order.
\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{Reductions:} Decomposition of $(K_l(KLu)^3,s,u)^2$, $(H_\vartheta(\theta H^2u)^3,s,u)$, $((K,H\cdot L,u)^5,s,u)$ according to \S\ 3. 2), c); that is, with simultaneous consideration of the decomposable forms $(K_l(KLu)^2,s,u)^3$, $(H_\vartheta(\theta H'u)^2,s,u)^2$, $((K,H\cdot L,u)^4,s,u)^2$.

\noindent\emph{Consequence:} $s^2$ does not enter into folding with individual forms of System III.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 26.\quad System $s_{IV}$.}\end{center}\nopagebreak[4]
\noindent 1) \emph{Folding of $s$ with System I$\cdot$III.}

\noindent\emph{Reductions:} According to the reductions of the last paragraphs $(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}etc.), the forms $(0,\lambda)$, $(1,\lambda)$, $(2,\lambda)$ do not permit foldings I and III simultaneously; hence, by \S\ 18, the forms $f,\D,N$ do not enter in products in folding to form System $s_{IV}$.

The form $j$ does not enter into folding, since, by the same reductions, the foldings contragredient to $j$,
\[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{etc.},
\]
correspond to the foldings cogredient to $j$:
\[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{etc.}
\]

\noindent 2) \emph{Folding of $s$ with System II$\cdot$III}, that is, of $s$ with $H\cdot(1,\lambda)$, $H\cdot(2,\lambda)$, $H\cdot(3,\lambda)$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4,\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{Reductions:} $\nu$ \NFolio{2}{86}does not enter into folding, analogously to $j$.

B) and D). $(a_\nu^2\cdot H,s,u)^4$ and $(\theta_\nu^2\cdot H,s,u)^4$ decompose by formula (27.)c) and (29.)c), taking into account $(gHu)^2=-\frac13s\cdot\sigma$:
\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\]
hence decomposition of $(a_\eta(aHu)\cdot H,s,u)^4$, $(\theta_\eta(\theta Hu)\cdot H,s,u)^4$.

$(\theta_\nu^2\cdot H,s,u)^3$, $(\theta_\nu^3\cdot H,s,u)^3$, and hence $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$, decompose according to \S\ 25, forms of order 12, C).

\noindent 3) \emph{Folding of $s$ with System III$\cdot$III}, that is, of $s$ with forms of System \NFolio{2}{87}III:
\[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad (1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.3em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,
((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

Products II$\cdot$III, for the same order in the symbols $\nu$ and $f$, are to be considered higher than products III$\cdot$III.

The reductions arise partly from relations between products (syzygies), partly by replacing the products by the corresponding decomposable forms and reducing the folding of these forms with $s$. Products containing contravariants are always omitted, since they pass into products.

A) $f$ quadratic, symbols $\nu$ of arbitrary order. By \S\ 11, formulae (12.), and by analogous computation, one has:
\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*}
It follows that
\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(\text{from }3)),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(\text{from }2)),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(\text{from }1)),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(\text{from }1)),\\
\end{align*}
\[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{(from 7)),}
\]
\begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(\text{from }5)\text{ and }6)),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{from formula (30.)b)}).
\end{align*}
The reductions of
\[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\]
(formulae (31.) \NFolio{2}{88}and (32.)) together with formulae 1) to 11) give the reduction of all foldings of $s$ with products that are quadratic in the symbols $f$ and arbitrary in $\nu$.

B) Products of two of the symbols $f,\theta,j$; $\nu$ in arbitrary order. By formulae (17.), (18.), (20.), and by direct computation, the relations are:
\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{(direct computation analogous to A 1)).}
\]
It follows that:
\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{(from 1) and A 6)),}
\]
\begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{(from 3), 4) and A 8)),}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{formula (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\text{derived analogously to }6)\text{ from }\theta_\nu^2(\theta\theta'\widehat{\nu_1x})].
\end{align*}
It follows that:
\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(\text{from }6)),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(\text{from }8)),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(\text{from }7)\text{ and }8)),
\end{align*}
\[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{(formula (18.)),}
\]
\begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{formula (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S\ 13. C)).
\end{align*}
The formulae have been carried \NFolio{2}{89}far enough for the products to become polarizable: that is, by folding only one new product arises, because a) the folding of the product into itself becomes reducible, and b) the remaining products arising by folding become reducible or lead to contravariants (cf. \S\ 3. 2), a) and b)).

Formulae 1) to 5) give the reduction of all foldings of $s$ with products arising from $a_\nu\cdot\theta_\nu$ by folding. Formulae 6) to 10) give the reduction of those products arising from $a_\nu\cdot\theta_\nu^2$ by folding. By \S\ 24 A), taking formulae 6) to 10) into account, the foldings of $s$ with products arising from $a_\nu^2\cdot\theta_\nu$ decompose.

\par\Needspace{25\baselineskip}One has:
\begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*}
The reducers
\[
 ((j\eta x)^2,s,u)^3\ [\hbox{from }(\vartheta\eta\widehat{su})^2(Hsu),\ \S\ 23.\ C3],
\]
\[
(H_j(j\eta x),s,u)^2\ [\S\ 24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S\ 24,\ C],
\quad (a_\sigma su)^2\ [\S\ 24,\ E]
\]
together with formulae 11) to 14) give the reduction of all products arising from $a_\nu\cdot\theta_{\nu_1}^3$, $a_\nu^2\cdot\theta_{\nu_1}^2$, $a_\nu^2\cdot\theta_{\nu_1}^3$.

Our preceding computations can be summarized in the following \emph{conclusion}:

The relatively complete system modulo $(\R,t)$ consists of the following 331 forms and subsystems, which are also reproduced below in tabular order:
\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{form}\\
\text{System I}&6\ \text{forms}\\
\text{System II}&5\ \text{forms}\\
\text{System III}&117\ \text{forms}
\end{array}
\right\}
\quad
\begin{gathered}
\text{Relatively complete system modulo }(s,\varrho,t)\\
[\text{\Go{\Here-table-1}{see Table I}}].
\end{gathered}
\]
\[
\left.
\begin{array}{lr}
s&1\ \text{form}\\
\text{System }s_I&35\ \text{forms}\\
\text{System }s_{II}&9\ \text{forms}\\
\text{System }s_{III}&125\ \text{forms}\\
\text{System }s_{IV}&32\ \text{forms}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{see Table II}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries Table I (cf. p. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the uppermost horizontal row denote the degree in the $x$ variables; the numbers in the first column denote the degree in the $u$ variables.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries Table I (cf. p. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the uppermost horizontal row denote the degree in the $x$ variables; the numbers in the first column denote the degree in the $u$ variables.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries Table II (cf. p. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the uppermost horizontal row denote the degree in the $x$ variables; the numbers in the first column denote the degree in the $u$ variables.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries Table II (cf. p. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the uppermost horizontal row denote the degree in the $x$ variables; the numbers in the first column denote the degree in the $u$ variables.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries Table II (cf. p. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the uppermost horizontal row denote the degree in the $x$ variables; the numbers in the first column denote the degree in the $u$ variables.)\end{center}
\endgroup
\end{landscape}
\PaperStart{3}{1910}{On the Invariant Theory of Forms in n Variables}\NFolio{3}{101}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries 3. On the Invariant Theory of Forms in $n$ Variables\srcfn{1)}{Lecture delivered at the Salzburg meeting of natural scientists, 1909.}}\par
\vspace{1.2em}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Jahresbericht der DMV 19 (1910), pp. 101--104
\end{center}

\vspace{1em}
In the projective invariant theory of forms in $n$ variables the main problem has been solved: the finiteness of the system of forms has been proved. A series of further questions, however, have not been treated, namely those concerned with methods for investigating the connection among forms. I would like briefly to communicate the results that I have obtained with respect to such questions, but for the sake of clarity I shall first sketch the questions in the ternary domain, where they are known.

\leavevmode\NFolio{3}{102}I have first in mind the two fundamental theorems of the \protect\Example{97}symbolic method: the theorem that all invariant formations can be represented symbolically, and the second theorem that all relations existing among invariants are obtained by successive application of a small number of symbolic identities; thus the symbolic method gives all relations without leaving the domain of invariants.\srcfn{1)}{Study: \emph{Methoden zur Theorie der ternären Formen}. II. \S\ 6. (Leipzig, Teubner, 1889.)} Built upon this are the processes for generating the forms, the symbolic folding process and the nonsymbolic differentiation processes, the theory of series expansions, and the like. In this connection I should also mention a theorem proved in my dissertation,\srcfn{2)}{\emph{Über die Bildung des Formensystems der ternären biquadratischen Form}. \S\ 1. (Crelle's Journal vol. 134. 1908.)} namely that all foldings can be generated by successive application of the two possible ``cogredient'' foldings; by this, for a symbolic product $s_x t_x u_\sigma u_\tau$, I mean the two foldings $(stu)$ and $(\sigma\tau x)$. On this theorem one can build the theory of reducers and of the reduction of systems of forms, in analogy with the binary domain, as I showed in my dissertation.

When we now pass to the $n$-ary domain, even the first theorem of the symbolic method holds only to a limited extent. It is well known that already for quaternary forms there occur, besides the point and plane coordinates $x$ and $u$, line coordinates $p_{ik}$, the subdeterminants from two rows of point coordinates. Analogously, in the $n$-ary domain we have rows of variables $p_\varrho$, whose individual elements are the subdeterminants from $\varrho$ rows $x$, and rows of symbols $S^\varrho$, whose elements behave like subdeterminants from $\varrho$ rows $s$ cogredient to the $u$. The symbolic representation by determinants is known to hold only when the symbol rows $S^\varrho$ are resolved into the rows $s$ and these are distributed among different determinants; only such aggregates of determinants as depend on the $S^\varrho$ then have real meaning. But which aggregates of determinants accomplish this cannot be surveyed, and thereby all the other theorems mentioned in the ternary domain are lost.

I would now like to state a simple principle by which one obtains a \emph{symbolic representation explicit in the rows $S^\varrho$}, and thereby also recovers the remaining theorems. This is an application of the familiar theorem on corresponding matrices: ``To each row of variables $p_\varrho$ there corresponds one-to-one another row $q_{n-\varrho}$ whose individual elements are subdeterminants from $n-\varrho$ rows $u$ connected with the $\varrho$ rows $x$ by equations $(u\mid x)=0$.'' \NFolio{3}{103}Correspondingly, to each symbol row $S^\varrho$ there is assigned another $S_{n-\varrho}$, behaving as if it were composed from $n-\varrho$ rows cogredient to the $x$.
\relax
The theorem also permits a second formulation, suited for applications: ``To every matrix product $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$,\srcfn{1)}{That is, the sum over the products of corresponding determinants, formed from the matrix of the $\varrho$ rows $v$ and that of the $\varrho$ rows $y$.} where the rows of the second matrix are \protect\Example{59}contragredient to those of the first, there is assigned a determinant; and conversely each determinant can be transformed into a matrix product with a prescribed number $\varrho$ of rows.'' Thus determinant and matrix product appear as fully equivalent, and the first theorem of the symbolic method assumes the form: ``All invariant formations can be represented symbolically by matrix products.'' From two symbol rows $S^\sigma$, $T^\tau$ one can now, with the aid of rows of variables, very easily form a matrix product \emph{explicitly} containing these symbol rows and hence representing an invariant formation of the form $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$, namely the following:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
 \qquad (\lambda=1,2\ldots\tau\ \text{or}\ n-\sigma).
\tag{1}
\end{equation}

More important is the converse: \emph{that all invariant formations can be represented explicitly by matrix products}, so that the above process is the extension of the binary and ternary folding process. To prove this converse it is necessary to transfer the second theorem of the symbolic method to the $n$-ary domain, namely to set up the totality of the independent indecomposable identities in which all rows $S^\varrho$, $p_\varrho$ are regarded as indecomposable. These identities arise from the known ones containing only rows $x$ and $u$,\srcfn{2)}{E. Pascal in \emph{Memorie d. R. Acc. d. Lincei}. (4) 5 (1888), p. 375.} by replacing the product theorem for determinants by a system of product theorems for matrices, and by contracting different matrix products into a single one by means of precisely these product theorems. One obtains in this way two dualistic formulas, of which only one is given:
\begin{equation}
\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
\tag{2}
\end{equation}

The only specialization contained in these formulas, namely that a row $x$ enters, cannot be avoided; for completely general symbol and variable rows we arrive at a ``decomposition identity,'' an identity in which a row $p_\varrho$ is decomposed into the individual rows $x$. The simplest special case of the decomposition identity was already used by Clebsch in his ``fundamental problem of invariant theory'' to derive the \NFolio{3}{104}elementary covariants in the theory of series expansions. With the aid of these identities, which mediate the transition from the non-explicit determinant expressions to the matrix product, one can in fact show that the desired explicit symbolic representation is obtained with the matrix representation.

For the folding process, however, a theorem entirely analogous to that in the ternary domain holds, and the reduction theorems can likewise be built upon it analogously. If in (1) one denotes the number $\lambda$ as the defect of the folding, and calls foldings for which $\sigma=\tau$ cogredient, \emph{then all foldings can be generated by successive application of the cogredient foldings of defect 1}. The proof of this theorem rests essentially on the fact that the most general forms can be replaced by ``normal forms,'' that is, by forms that vanish identically under the application of all invariant differential operations. In the quaternary domain this latter fact was proved by Mertens;\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. vol. 98. 1889.} our knowledge of the most general differential operations --- which, as is well known, arise from the folding processes by replacing the symbol rows by differential symbols --- allows us, using the decomposition identity, to transfer Mertens's proof almost verbatim to the $n$-ary domain.

\PaperStart{4}{1911}{On the Invariant Theory of Forms in n Variables}\NFolio{4}{118}
\begin{center}\setcounter{footnote}{0}
{\Large\bfseries 4. On the Invariant Theory of Forms in $n$ Variables\footnote{Cf. a short communication to the Salzburg meeting of natural scientists. Jahresbericht d. deutsch. Math.-Vereinigung. Vol.\ 19, p.\ 101.}}\par
\vspace{1.2em}
By Miss \emph{Emmy Noether} in Erlangen.\par
\medskip
Journal für die reine und angewandte Mathematik 139 (1911), pp. 118--154
\end{center}

\section*{Introduction.}
In the projective invariant theory of forms in $n$ variables, the questions adjoining the main problem--the proof of finiteness of the system of forms--have scarcely been treated when one goes beyond the binary and ternary domains. These are the questions concerning the mutual dependence of the forms and the methods for controlling this connection among forms. These methods rest essentially--as has been completely proved in the binary and ternary domains--on two theorems designated by Study as the ``fundamental theorems of the symbolic method,'' namely the theorem on the symbolic representability of the forms and the theorem on symbolic identities.\footnote{E. Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. \S\ 6. For the occurrence of these fundamental theorems also in the invariant theory of special transformation groups, cf. Study, \emph{Das Apollonische Problem} (Math. Ann. Vol.\ 49 [1897]) and \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, Vol.~\href{https://doi.org/10.1090/S0002-9947-1909-1500824-2}{10} [printed~1] [1909]).} The latter theorem says that all relations existing among polynomial invariant formations are obtained by successive application of a small number of symbolic identities; thus the symbolic method, and only it, gives knowledge of the connection among forms without leaving the domain of invariants.

Gordan, in his Erlangen program,\footnote{P. Gordan, \emph{Über das Formensystem binärer Formen}. p.\ 46. (Leipzig, Teubner, 1875).} already pointed to the reason for the difficulty in passing to $n$ \NFolio{4}{119}variables: it lies in the fact that the first theorem of the symbolic method is no longer valid in its general form. In the $n$-ary domain there occur, as is well known, variable rows of higher level $p_\rho$\footnote{For the notation see \S\ 1.} and analogously symbol rows of higher level $S^\rho$; one arrives at these rows both when, as originally with Clebsch,\footnote{A. Clebsch, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, Vol.\ XVII, 1872).} one starts from forms with arbitrarily many rows $p_\rho$, and when one starts, following F. Deruyts and A. Capelli,\footnote{Cf. A. Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), \S\ 22--24, and the literature cited there.} from forms containing only arbitrarily many cogredient rows $x$. A symbolic representation that would contain the rows $p_\rho$, $S^\rho$ explicitly\footnote{More precise definition of ``explicit representation'' in \S\ 2.} does not exist; it is necessary to resolve the $p_\rho$, $S^\rho$ into the individual rows $x$ and the $s$ contragredient to them, and to distribute these among different determinants. It is indeed possible, by means of differential conditions (cf. formula (19.)), to verify that a given aggregate of determinants has the property of depending only on the rows $p_\rho$, $S^\rho$; but in this way one obtains no overview of the totality of invariant formations and of the processes for their generation.\footnote{A computationally very valuable development of the symbolism due to Study (communicated by F. Engel, Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, p. 126, and for the quaternary domain by E. Study, \emph{Geometrie der Dynamen}, p. 135) is also not an explicit representation in our sense. It would, for example, hardly lead to the nonsymbolic differentiation processes for generating the forms.}

We shall now show in \S\S\ 2 and 6 how, using the ``theorem on corresponding matrices,''\footnote{Apart from Grassmann's \emph{Ausdehnungslehre} of 1862, no. 112, first in A. Brill, über zwei Berührungsprobleme, \S\ 2 (Math. Ann. Vol.\ 4. 1871).} the first fundamental theorem is recovered in its generality by replacing representation by determinants with representation by ``matrix products.'' In \S\ 2 it is shown that every matrix product explicitly containing the rows $S^\rho,p_\rho$ is an \NFolio{4}{120}invariant formation of the ground form; the converse given in \S\ 6, that every invariant formation can be represented explicitly by matrix products, succeeds only through the transfer of the second fundamental theorem (\S\S\ 3--5).

This theorem is known for forms that contain only variable rows $x$.\footnote{E. Pascal, Giorn. di mat. 26 (1888), pp. 33, 102; Rendic. d. Accad. d. Linc. (4) 4 (1888), p. 119; ib. Mem. (4) 5 (1888), p. 375.} The general problem, to set up the totality of the indecomposable identities in which all rows $S^\rho,p_\rho$ are regarded as indecomposable, was formulated by Study;\footnote{``Methoden \dots'', p. 204, note 17).} at the same time he sees in the number of identities that occur a measure of the difficulty of the methods in the $n$-ary domain. Since it is now possible to combine the totality of the identities in a single formula (36.), this difficulty is at least pressed down to a minimum. In applications, however, certain distinguished special cases of (36.) will often occur, such as (20.), (21.), characterized by the fact that they admit explicit representation without substitution of new rows; or formula (31.), designated as the ``decomposition identity,'' since a row $p_\rho$ appears to be decomposed into the rows $y$.

Upon the two fundamental theorems the further theory can now easily be built. The first theorem gives directly the processes for generating the forms, the \protect\Example{96}symbolic folding process and the nonsymbolic differentiation processes,\footnote{In the paper ``Invariante Gebilde von Nullsystemen'' (Sitzungsber. d. Ak. d. Wiss. Wien, Vol.\ 97, Sec.\ IIa, 1888), Mertens arrived by another path, not directly generalizable, at the quaternary folding process. The alternating invariant of 6 rows $S^2$ occurring there differs from the one arising with us by a single application of substitution (11.) by an aggregate of even invariants. For a special case the quaternary folding process is also found in P. Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. Vol.\ 56. 1903).} while the decomposition identity eliminates, among these processes, all equivalent ones (\S\ 6). Knowledge of the differentiation processes further yields the transfer of the concept of ``normal form'' to the $n$-ary \NFolio{4}{121}domain and, by means of a proof procedure given by Mertens\footnote{F. Mertens, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. Vol.\ 98. Sec.\ IIa. 1889.)} in the quaternary domain, the theorem that a system of invariant formations can be replaced by an equivalent system of normal forms (\S\ 7). Under this latter assumption I showed in my dissertation\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (This journal, Vol.\ 134. 1908.)} that the ternary folding process can be generated by successive application of two fundamental foldings. On the basis of this theorem and the theory of series expansions, I then developed, by introducing the concept of the ``form row,'' the principal reduction theorems for systems of forms. Entirely analogously, in the $n$-ary domain the folding process can be generated from $n-1$ fundamental foldings (\S\ 8), and the reduction theorems can be set up (\S\ 9).

\paragraph{Afterword.} On the occasion of the Salzburg communication, Prof. E. Müller of Vienna drew my attention to the fact that the calculation with matrix products underlying this paper is, in principle, identical with the calculus of Grassmann's theory of extension.\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Second part of volume one: Die Ausdehnungslehre von 1862. Edited by Fr. Engel in collaboration with H. Graßmann the Younger (Leipzig, Teubner 1896).} Indeed, Grassmann's ``combinatorial product'' $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ can be regarded as a matrix given by these rows (cf. \S\ 2), specifically the ``progressive product'' as the matrix of the rows themselves, the ``regressive'' as the matrix of the assigned rows $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$, while the matrix corresponding to the ``mixed product'' arises when several rows $S$ are combined by substitution (9.) into new rows $P,Q$. Our ``assigned row'' corresponds to Grassmann's ``complement,'' our ``matrix product'' to a ``mixed product of level number 0.''

Under this correspondence, the development given in the \emph{Ausdehnungslehre} of 1862, no. 113, becomes identical with a formula dualistic to our formula (32.). In the special case $\rho=1$, (32.) goes over into (17.), the dualistic formula into (16.). From these special cases of Grassmann's \NFolio{4}{122}development, Müller\footnote{E. Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; Vol.\ 118. Sec.\ IIa. July 1909), Theorems 16 and 18.} has recently derived the identities (20.), (21.) mentioned above.

In contrast to the Grassmann--Müller derivation, our derivation at the same time gives the proof of completeness of the identities, which appears to be the essential point for the questions considered here, and it proceeds from (20.), (21.) further to the most general indecomposable identities (36.), which do not seem to have been noticed before now.

\section*{\S\ 1. Notations and definitions. Summary of known results.}
We denote, as usual, by the variable row $x$ the row of elements $x_1,x_2,\ldots,x_n$, and analogously by the variable row $p_\rho$ ($\rho=1,2,\ldots,n-1$) the row of the $\binom n\rho$ elements $p_{i_1i_2\ldots i_\rho}$, where $p_{i_1i_2\ldots i_\rho}$ denotes the $\binom n\rho$ determinants formed from the matrix of the $\rho$ rows $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$,
\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n).
\]
According to the theorem on corresponding matrices,\footnote{Cf. for example Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, Vol.\ I, p. 99.} to every row $p_\rho$ there is assigned one-to-one a second row $q_{n-\rho}$ by the relation, valid for each element of the row,
\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1}
\end{equation}
where the $i$ and $j$ are each in good order and together form a complete permutation of the numbers 1 through $n$. The row $q_{n-\rho}$ consists of the $\binom n\rho$ determinants of degree $n-\rho$, $q_{j_1j_2\ldots j_{n-\rho}}$, formed from the matrix of $n-\rho$ rows $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$ contragredient to the $x$. These rows satisfy the $\rho\cdot(n-\rho)$ condition equations
\begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2}
\end{equation}
We shall assume them normalized (with Clebsch\footnote{loc. cit., \S\ 5.}) so that \NFolio{4}{123}the proportionality factor otherwise entering in (1.) is set equal to one.

According to Clebsch\footnote{loc. cit., \S\ 12.} (and likewise according to the later investigations of F. Deruyts and A. Capelli, cf. the Introduction), the most general forms can be reduced to those that contain at most one of each of the $n-1$ rows $p_\rho$, and hence can be represented symbolically as follows:
\begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3}
\end{equation}
where, in analogy with (2.), we have set
\[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\]
In consequence of the nonlinear identical relations existing between the elements of a row $p_\rho$, the symbol rows $S^\rho$ can be normalized so that they satisfy the very same identities, hence so that they behave like the determinants of a $\rho$-rowed matrix whose rows $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ are contragredient to the $x$.\footnote{Clebsch, loc. cit., \S\ 4.} Thus to each row $S^\rho$ there can be assigned one-to-one another $S_{n-\rho}$ through the relation
\begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4}
\end{equation}
where again the $i$ and $j$ are each in good order and together exactly exhaust the numbers 1 through $n$. The elements $S_{i_1i_2\ldots i_{n-\rho}}$ of the row $S_{n-\rho}$ behave like the determinants formed from $(n-\rho)$ rows $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ cogredient to the $x$, and the rows $s$ and $\sigma$ are linked by the $\rho\cdot(n-\rho)$ conditions
\begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho).
\tag{5}
\end{equation}
In consequence of the relations (1.) and (4.), each factor of (3.) is capable of the equivalent fourfold symbolic representation
\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6}
\end{equation}
\footnotetext{Cf. Clebsch, loc. cit., \S\ 5.}
where, as always in what follows, $(S^\rho q_{n-\rho})$ and $(S_{n-\rho}p_\rho)$ are abbreviations for the determinants $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ and $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$; by Laplace expansion these prove to depend only on the rows $S^\rho,q_{n-\rho}$ \NFolio{4}{124}and respectively $S_{n-\rho},p_\rho$, as the above notation is meant to indicate. The expressions $(S^\rho\mid p_\rho)$ and $(q_{n-\rho}\mid S_{n-\rho})$ mean, according to the preceding discussion, the products of the matrices of the rows $s$ and $x$, respectively of the rows $u$ and $\sigma$, where by matrix product is meant the sum over the products of corresponding determinants, that is, the value of the determinant of the product matrix.

The characteristic number $\rho\cdot(n-\rho)$ belonging to a symbol row (respectively variable row) will be called, following Clebsch, the weight of the row;\footnote{Clebsch, loc. cit., \S\ 11.} the number $\rho$, which gives the number of rows $s$, the upper weight index; the number $n-\rho$, which gives the number of rows $\sigma$, the lower weight index. It follows from the relations (4.) that a symbol row can occur in one and the same relation once with upper and once with lower weight index; the same holds for the occurrence of the corresponding rows $p_\rho$ and $q_{n-\rho}$. It remains to note that we generally denote variable rows of higher level whose associated matrix consists of rows $x$ by $p$, those whose matrix consists of rows $u$ by $q$; symbol rows cogredient to the $x$ by small Greek letters $\sigma,\tau,\alpha,\beta$; symbol rows cogredient to the $u$ by small Latin letters $s,t,a,b$; all other symbol rows by capital Latin letters with weight index: $S^\sigma$, $T^\tau$, $A^\rho$ or $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$. Corresponding to an upper or lower weight index, we also write the individual elements of a row with upper or lower indices, as for instance in (4.).

\section*{\S\ 2. Representation by matrix products.}
In what follows we always understand by ``matrix product'' the sum over the products of corresponding determinants of two matrices with the same number of rows, where the rows of the second matrix are contragredient to those of the first. The rows of each matrix may be: 1. individually given; 2. combined, as in (6.), into a row $S^\rho$; 3. united into different rows $S^{\rho_1},S^{\rho_2}\ldots$. The matrix product is to be denoted by the symbol $(\ \mid\ )$ used in (6.). The \NFolio{4}{125}representation (6.) is a special application of a second formulation of the theorem on corresponding matrices: ``To every $\rho$-rowed matrix product $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ there is assigned a determinant; and conversely to every determinant there can be assigned a matrix product with prescribed number $\rho$ of rows ($\rho=1,2,\ldots,n-1$).''\footnote{For $\rho>n$ the matrix product is known to vanish; for $\rho=n$ it goes into the product of two determinants.} Indeed, one has only to combine the rows $y$ into a row $p_\rho$ (respectively the rows $v$ into a row $q_\rho$) and to carry out the substitutions given by (1.) in order to pass from a given matrix product to the determinant and conversely. The value of the determinant is, however, not given by its individual elements, but first results from Laplace expansion. Since determinant and matrix product therefore prove to be equivalent, the theorem on the symbolic representability of the forms (the first fundamental theorem) is expressed also as follows:

\emph{Theorem I.} ``All invariant formations can be represented symbolically by matrix products, and conversely all matrix products are invariant formations.''\footnote{Invariant formations of prescribed ground forms are, of course, only those aggregates of matrix products that depend on the symbol rows $S^\rho\ldots$.}

Representation by matrix products allows us to overcome the essential difficulty of the non-explicit representation caused by the determinant representation.\footnote{Cf. the Introduction.} By ``explicit representation'' we mean a representation into which only the rows $S^\sigma,T^\tau,\ldots$ themselves enter, or rows $R^\rho$ uniquely derivable from these, but in which the individual component rows $s,t,\ldots$ no longer occur. We shall obtain in \S\ 6, for all invariant formations that depend only on the symbol rows $S^\sigma,T^\tau,\ldots$, a representation explicit in these symbol rows, and thereby the transfer to the $n$-ary domain of the generating processes, the folding process and the differentiation processes. The possibility of explicit representation is evident from the fact that only the simplest matrix products can be assigned precisely to the determinants occurring in the determinant representation, so that all other matrix products are combinations of different determinants into a single expression. For if one resolves the symbol and variable rows into the individual rows $s,u,x$, then, according to the first fundamental theorem in its usual \NFolio{4}{126}form, an aggregate of determinants must necessarily arise. The proof that, conversely, all determinant aggregates that represent invariant formations of prescribed ground forms can be combined into explicit matrix products follows by using the second fundamental theorem (\S\ 6).

In order to obtain from two symbol rows $S^\sigma,T^\tau$, with the help of variable rows, an invariant formation of the ground form $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ that explicitly contains all rows (the folding process), we need only form a matrix product of the third kind according to the definition given at the beginning of the section:
\begingroup\postdisplaypenalty=10000\relax\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7}
\end{equation}
\footnotetext{The number $\lambda$ always runs up to the smaller of the two last indicated numbers.}\endgroup
Expanded, (7.) gives:
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8}
\end{equation}
\endgroup
that is, an expression depending only on the rows $S,T,q,p$. Here $\eps=\pm1$\footnote{This notation is to be retained throughout.} and the sum is to be understood in such a way that the indices of each row $S\ldots$ are in good order, and that for each combination $i_1i_2\ldots i_{n-\lambda}$ the $k$ as well as the $l$ individually run through all then possible permutations of the numbers $i$. The number $\lambda$ entering into (7.) will be called the defect of the folding in the case $\sigma\geqq\tau$; the reason for this latter restriction appears in \S\ 6.

The determinants of the two matrices entering in (7.) can be regarded as elements of new rows $Q^{n-\lambda},P_{n-\lambda}$ whose associated rows are $Q_\lambda,P^\lambda$. According to (8.), these rows $Q,P$ can be expressed through the original $S$ \NFolio{4}{127}and $q$, respectively $T$ and $p$. We indicate this by the equations
\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{or also}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{or also}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9}
\end{equation}
Taking (4.) into account, one then has, analogously to (6.), the equivalent fourfold symbolic representation for the matrix product (7.):
\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10}
\end{equation}
A further substitution of new rows can be performed on (7.) by setting
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11}
\end{equation}
Here too (8.) shows that the products of the elements of the rows $R$ can be expressed uniquely through the rows $S$ and $T$. The substitutions (9.) and (11.) will be used especially when a further folding with other rows is performed with (7.).

The matrix representation enables us to state invariantly the quadratic relations between the elements of a row $p_\rho$ (from which, as is known, all the others follow), hence, according to \S\ 1, the relations linear in the coefficients of the ground form that the rows $S^\rho$ satisfy. These are the identities
\begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12}
\end{equation}
\footnotetext{Cf. an addendum by Study in Grassmann's works, first volume, second part, p. 510 (condition that a quantity $S^\rho$ is simple).}
where the $p$ and $q$ are to be regarded as arbitrary quantities. We shall see in \S\ 5 that the identities with odd defect number $\lambda$ are consequences of those with higher defect. The relations (12.) are a direct consequence of the relations (5.); for one has
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\]
and the application of the product theorem gives, in consequence of (5.), a vanishing $(n-\lambda)$-rowed determinant. The identities (12.) say that in order to find all types of foldings it suffices to fold the product of forms linear in each variable row; or also, by \S\ 6, that the normalized form $(S^\rho\mid p_\rho)^m$ possesses no invariant formation linear in the coefficients.

The \NFolio{4}{128}conditions (12.) are also sufficient to characterize the rows $p_\rho$. For the property that the individual elements of $p_\rho$ are determinants of a matrix is an invariant property, and therefore it must be expressible invariantly; but by Theorem VI, the conditions (12.) give the greatest possible invariant restriction for the $p_\rho$, namely that the linear form formed from the row $p_\rho$ as coefficients possesses no invariant formations at all.

\section*{\S\ 3. The symbolic identities\footnotemark.}
\footnotetext{For formulation and literature of the problem, cf. the Introduction.}
We now have to transfer the second fundamental theorem of the symbolic method, namely to set up the totality of the irreducible indecomposable identities in which all rows $S^\rho,p_\rho$ are regarded as indecomposable. We also stipulate the following. Corresponding to the meaning of symbol and variable rows, those identities are to be regarded as composite that arise when one specializes the variable row $p_\rho$ to $p_{\rho-1}y$ and applies one of the identities of the system to the resulting expressions; while, on the other hand, identities containing $k$ symbol rows are to count as indecomposable even if they arise from identities with fewer symbol rows by the above process. The rows $S^\rho,p_\rho$ need not necessarily enter the identities explicitly; for their interpretation as indecomposable quantities it suffices to show that the matrix products that occur depend only on these rows. We shall show, however, that in this case, partly by applying substitution (11.), an explicit representation can always be obtained. The general identities are obtained, by means of the principle of matrix representation, from the special identities given by Pascal, which contain only rows $x$ and $u$ and constitute a direct transfer of those given by Study for the ternary domain:
\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15}
\end{align}
Two \NFolio{4}{129}further identities arise from (13.) and (15.) through the substitutions $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$ and respectively $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$, and so by our interpretation they are not to be regarded as essentially different. (14.) represents the product theorem for determinants; we shall show how (13.) and (14.) (and, dualistically, (15.) and (14.)) can be replaced by the system of suitably formed product theorems for matrices. The product theorem, formed once for $\rho$-rowed matrices and once for $(\rho-1)$-rowed matrices, reads
\[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\]
\[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1});\end{aligned}
\]
and from this follows the system of product theorems, where $\rho=2,3,\ldots n$:
\begingroup\postdisplaypenalty=10000\relax\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16}
\end{equation}
\footnotetext{The identities (16.) can also be regarded as the identities (13.) taken over from the domain of $\rho$ variables.}\endgroup
For $\rho=n$, (16.) goes over into (13.); if we further specialize $p_{n-1}=y^{(2)}p_{n-2}$, $p_{n-2}=y^{(3)}p_{n-3}$, etc., and apply the identities (16.) to the expressions $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$, $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$, etc., then we pass from (13.) to (14.). Thus the identity (14.) is, by our definition, composite from the identities (16.); equivalently, the system (16.) is equivalent to the identities (13.) and (14.). The system (16.) satisfies one of the conditions required for the general identities: it contains the row $p_{\rho-1}$ as an indecomposable quantity and at the same time in explicit form. It is the only system satisfying this condition and only this condition. For we can form no further determinants or matrix products from the rows $a,x,p$; and between these no relations independent of (16.) can exist, since otherwise, by eliminating $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$, there would arise a relation between $\rho$ ($\rho\leqq n$) expressions $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1})$, whereas by (13.) at least $n+1$ such expressions must enter into a relation. From analogous considerations one obtains the system equivalent to (15.) and (14.):
\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17}
\end{equation}
In \NFolio{4}{130}order to pass from (16.) to identities between arbitrary rows $A^{\rho_1},B^{\rho_2},\ldots,x,p$, we observe that these identities must become identical with (16.) as soon as we resolve
$A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$, $B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$, etc., and that they can also be combined into final expressions only by the operations determined by (16.) as soon as the individual expressions are of the type entering into (16.). Thus we obtain, if we also set
\begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\leqq n,
\tag{18}
\end{equation}
\begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*}
Each individual sum (but not already a part of the sum) does in fact contain the rows $A^{\rho_1},B^{\rho_2}\ldots$ as indecomposable quantities; for it satisfies the necessary and sufficient conditions\footnote{Capelli, loc. cit., \S\ 23, gives sufficient conditions: $\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$. These most simply imply the necessary and sufficient conditions by application of the Poisson bracket process after Wellstein, Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) \S\ 3.}
\begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19}
\end{equation}
We show that it also contains all rows explicitly. For if we set $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$, then by (16.) and (10.) we obtain
\begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*}
If we \NFolio{4}{131}compute the remaining sums analogously and subsequently set, since the rows are already characterized as distinct by the weight indices, $B^{\rho_2}=A^{\rho_2}$, $C^{\rho_3}=A^{\rho_3},\ldots$, then we obtain the desired identities:
\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20}
\end{equation}
and from (17.) the dualistic identities:
\begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21}
\end{equation}
\emph{Theorem II.} With (20.) and (21.) the totality of the indecomposable identities between the rows $A^{\rho_i},x,p$, respectively $A_{\sigma_i},u,q$, is exhausted, and at the same time the totality of those indecomposable identities that admit explicit representation without carrying out substitution (11.).

The first part of the theorem follows from the considerations leading to (20.) and (21.); the second part from the impossibility of an identity between two symbol rows:
\[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\]
where $\rho\leqq\tau\leqq\sigma$ and none of the rows has weight $1\cdot(n-1)$. (Other assumptions about $\rho,\tau,\sigma$ can be reduced to this one by interchanging the row designations.) This impossibility follows, for example, by expanding (8.) under the specialization $q_\rho=lM^{\rho-1}$, $q_{n-\tau}=lN^{n-\tau-1}$, if one sets $l_1=1$, $M^{2,3,\ldots\rho}=1$, $A^{\rho+1,\ldots\rho+\sigma}=1$, all other elements of the rows $l,M,A$ equal to zero, while $N$ and $B$ are arbitrary. Since identities between arbitrary rows, by resolving a row $p_\tau$ into $y^{(1)}y^{(2)}\cdots y^{(\tau)}$, pass into identities composite from (20.), the second part of the assertion is proved as soon as (20.) can be generated from identities with only two symbol rows. In fact, from
\begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{where }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a}
\end{equation}
by specializing $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$, that is, by
\[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{where } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\]
one obtains an identity (20.) in three symbol rows; and by further specializations of $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$, etc., the general identities (20.). The nonexistence of \NFolio{4}{132}the explicit representation of an identity between two symbol rows and two arbitrary variable rows thus implies the nonexistence in the case of arbitrarily many symbol rows, provided that among the variable rows no row $x$ or $u$ is contained.

\section*{\S\ 4. The decomposition identities.}
We now consider the most general case of identities among arbitrary symbol and variable rows in whose final expressions, without performing substitution (11.), a row $p_\tau$ occurs resolved into its individual rows $y^{(1)}\cdots y^{(\tau)}$; we call these identities ``decomposition identities.'' Following the remark at the end of the preceding section, we first determine them for the case of only two symbol rows, that is, we expand the expression $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$. We set:
\begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22}
\end{equation}
With respect to the numbers $\rho,\sigma,\tau$ four cases must be distinguished:
\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma.
\end{array}
\]
We shall single out the first case, and then briefly characterize the others from it. By (20.), (10.) and (9.) we obtain, when we decompose the row $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ into $y^{(1)}$ and $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23}
\end{equation}
The last term in (23.) now has exactly the form of the original expression--only $\sigma$ is replaced by $\sigma-1$, and $\tau$ by $\tau-1$--and therefore again admits equation (23.). Thus, since $\tau\leqq\sigma$, we can apply operation (23.) $\tau$ times and, taking account of (10.), obtain the relation:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24}
\end{equation}
Every term under the summation sign is again of the type of the original expression; $\rho$ is replaced by $\rho-1$, $\sigma$ by $\sigma-i_1+1$, and $\tau$ by $\tau-i_1$, so \NFolio{4}{133}that condition 1) is even more strongly satisfied. Since $\tau\leqq\rho$, we can therefore apply operation (24.) $\tau$ times and obtain the desired decomposition identity:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25}
\end{equation}
For the sign factor $\eps$ one obtains from (24.):
\begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26}
\end{equation}
where $i_0=0$ is to be put. The summation sign in (25.) is to be understood as follows: to each combination $i_1i_2\ldots i_{\alpha-1}$, where $i_1<i_2\cdots<i_{\alpha-1}$, all values $i_\alpha$ for which $i_{\alpha-1}<i_\alpha\leqq\tau$ are adjoined. Taking (26.) into account, one easily verifies that the individual sums in (25.) satisfy the differential equations analogous to (19.):
\begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1),
\tag{27}
\end{equation}
and hence depend only on the row $p_\tau$. Thus the decomposition identity is an indecomposable identity among the rows $A,B,q,p$; we shall return to its explicit representation in the next section.

In case 2), operation (23.) can likewise be applied $\tau$ times, but operation (24.) stops after the $\rho$-th application. Thus in the final expression of (25.) the first summation sign must be replaced by $\sum_{\alpha=0}^{\rho}$. In cases 3) and 4), operation (23.) can be carried out only $\sigma$ times; in place of (24.) one then has the relation:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28}
\end{equation}
repeating (28.) $(\tau-\sigma)$ times, where the summation sign becomes $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$--as the $(\sigma-i_1+1)$-fold \NFolio{4}{134}application of (23.) to the terms under the summation sign in (28.) shows--gives all terms of the individual sum in (25.) corresponding to the index $\alpha=\tau-\sigma$, with the corresponding sign. Then cases 3) and 4) pass over into cases 1) and 2), for the numbers corresponding to $\sigma,\tau$ become $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$, $\tau'=\tau-i_{\tau-\sigma}=\sigma'$; and as the procedure continues, $\tau'<\sigma'$. Thus in the final expression of (25.) the first summation sign must be replaced by $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$.

Analogously, from (21.) one obtains the dual decomposition identity, in which a row $q_\rho$ is resolved into the individual rows $v^{(1)},\ldots,v^{(\rho)}$. If we put
\begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29}
\end{equation}
then
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30}
\end{equation}
where the summation index $\beta$ runs from the larger of the lower values to the smaller of the upper values. All terms of an individual sum in (25.) and (30.) are polars of a single form, produced by the polar processes
\[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\]
To express this, we denote by $\Pi$ an aggregate of such polar operations, multiplied by constants, and obtain, in place of (25.) and (30.), the relation
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31}
\end{equation}

\section*{\S\ 5. The decomposition identities in explicit form.}
If in (25.), in case 4), we specialize $\tau$ to $\sigma+\rho$, we obtain
\begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32}
\end{equation}
where $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$ and $\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$. This is a more general form of the product theorem for matrices than (16.) and (17.), and follows by Laplace expansion of the determinant of the product matrix
\[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\]
Thus the more general product theorem is composed out of the identities (20.) and (21.), respectively, and the selection of the special form (16.), (17.) is thereby explained.

Relation (32.) \NFolio{4}{135}now gives the means for explicitly representing the decomposition identities. For this purpose we regard the forms occurring in (31.) as ground forms; that is, we perform substitution (11.), which changes nothing in the explicit representation in the rows $A,B$, since by (8.) the newly introduced rows $R$ can be expressed through the rows $A,B$ themselves and not through their component rows $a^{(1)}a^{(2)}\ldots$, $b^{(1)}b^{(2)}\ldots$. Thus let
\begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33}
\end{equation}
Then, for the individual sum of (25.) corresponding to the index $\alpha$, we get
\begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34}
\end{equation}
Thus an explicit final expression is in fact obtained, and the symmetric form in which $q_\rho$ and $p_\tau$ occur shows that (30.) leads to the same final expression, which is therefore independent of the original decomposition. There is a difference between (25.) and (30.) only as long as the rows $y$ and $v$ have independent meaning, so that the decomposition identity passes, by our definition, into a decomposable identity. To arrive at identities with more symbol rows, one need only, according to \S\ 3 (end), resolve a row $q_\rho$ into $q_{\rho_1}C^{\sigma_1}$, or $p_\tau$ into $p_{\tau_1}C_{\tau-\tau_1}$. The resulting expressions
\begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35}
\end{equation}
are exactly of the type that occurs for two symbol rows, and therefore again admit explicit representation after a substitution corresponding to (33.). Repetition therefore gives explicit representation for arbitrarily many rows. It may also be noted that the first and last sums in (25.) and (30.), respectively, give the explicit representation without applying (33.), solely by formula (32.), or else reduce altogether to a single term containing all rows explicitly. The relation obtained from (32.) by resolving $q_\rho$ into $q_{\rho_1}C^{\sigma_1}$ and so forth can be regarded as the product theorem in its most general form.

In summary we shall show:

\emph{Theorem III:} With the identities
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36}
\end{equation}
where the rows $R$ are determined by (33.), together with those obtained from them by resolving $q_\rho,p_\tau$ into $q_{\rho_1}C^{\sigma_1}$, etc., the totality of indecomposable identities is exhausted.

Indeed, the resulting identities are the most general of their kind, since the individual rows are no longer subject to any \NFolio{4}{136}restriction as to weight or number, as was still the case in (20.) and (21.). Nor do any further identities among these rows exist; for when a row $p_\tau$ is resolved into $y^{(1)}\cdots y^{(\tau)}$, the most general identities are composed out of (20.), hence by \S\ 3 (end) out of (20a.); and the composition discussed following (16.) is precisely the one carried out in \S\ 4. The transition to arbitrarily many rows is supplied, as the discussion of (20a.) shows, by applying always the same operation to the expressions that arise from resolving $q_\rho$ into $q_{\rho_1}C^{\sigma_1}$, and so on. It also follows that the direct transition from (20.) instead of from (20a.) gives nothing new. This is easily verified by calculation, by specializing once a row $q_\rho$ in (25.), and another time carrying out the transition from (20.) by the method of \S\ 4. In both cases the same sums arise, which pass by application of the general product theorem (see above) into the identities obtained from (36.). The identities (20.), (21.) correspond to the special cases $\tau=1$, $\rho=1$; only two individual sums then occur, and hence, in accordance with an earlier remark, explicit representation without the substitution (33.), agreeing with what was found before.

At the end let us briefly mention two special cases of the decomposition identity. Put in (31.): $\tau=\sigma$, $\rho=n-\sigma$, and denote the row $p_\tau$ by $p'_\sigma\sim q'_{n-\sigma}$. Then
\begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37}
\end{equation}
This is Clebsch's formula\footnote{Clebsch, loc. cit., pp. 25--32. Clebsch proves that the individual terms on the right-hand sides depend only on the rows $A,B$; the explicit representation would be obtained by applying (32.) to his expressions $\Phi_h$.} for expanding a form with two cogredient rows $p_\sigma,p'_\sigma$ into elementary covariants. The elementary covariants belonging to a form $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ are then the following:
\begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho},
 \qquad (\rho=0,1,\ldots m,n).
\tag{38}
\end{equation}
They \NFolio{4}{137}arise, as we shall briefly say, from the ground form by ``cogredient folding of defect $\alpha$'' (cf. \S\ 2).

Second, put $\tau=\sigma-\lambda$, $\rho=n-\sigma-\lambda$, $B^\sigma=A^\sigma$. Then
\begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}.
\end{aligned}
\tag{39}
\end{equation}
Thus, as noted in \S\ 2, the conditions (12.) characterizing the symbol rows for odd defect $\lambda$ are consequences of the conditions of higher defect. For a linear form $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$, (39.) implies that its irreducible invariant formations that are quadratic in the coefficients reduce to ones of even defect; this agrees with the known fact that a linear form in the binary and ternary domains has no invariant formations.

It should be noted that the general identities were originally derived under the assumption that the individual rows satisfy conditions (12.). Since, however, these individual rows enter the identities only linearly, the latter also hold for the more general rows that do not satisfy conditions (12.).

\section*{\S\ 6. Explicit representation of the invariant formations.\\Folding and differentiation processes.}
The results of the preceding sections allow us to complete the theorem stated in \S\ 2 on symbolic representability (the first fundamental theorem) by adding \emph{explicit} representability; namely, we show:

\emph{Theorem IV: ``All invariant formations of arbitrary ground forms can be represented explicitly by matrix products; that is, aside from variable rows $p_\rho$, only the rows $S^\sigma,\ldots T^\tau$ of the original forms, or the rows $P,Q,R$ derived from them by substitution (9.) or (11.), enter the final expressions.''}

For the proof, suppose that an invariant formation depends, besides variable rows, on the rows $S^\sigma,\ldots T^\tau$; and suppose that these rows have been resolved sufficiently far into individual rows $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$ to make representation by determinants possible. Let the rows be ordered in a sequence $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}that is arbitrary in itself but fixed once and for all. We pick out an aggregate of determinants that depends on the first total row $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$, not merely on individual component rows. This dependence, however, is by \S\ 3--\S\ 5 a consequence of the general identities. If we now resolve a variable row $p_\rho$ into the rows $y,v$, or one of the later rows $T$ into the individual rows $t$, respectively $\tau$, then the most general identities are composed out of (20.) and (21.). But these latter identities always lead to an expression containing the row $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ explicitly, namely the left-hand side of (20.) and (21.); for by (19.) one verifies that only the complete sum on the right--not a part of it corresponding to a term of (20a.)--has the property of depending only on $S^\sigma$. As the procedure continues, all rows that have once entered explicitly remain explicit; application of the identities can at most require the combining of several rows into a single one, i.e. substitution (9.). If finally only a single row $T^\tau$ remains to be brought to explicit form, two cases are possible. There may still occur a free variable row, that is, one not connected with other rows by substitution (9.); resolving it into component rows $y$ or $v$ completes the procedure and gives, as in (31.), polars of one or more forms containing all rows explicitly. If no free variable row remains, then from the manner in which they arose we recognize, in the totality of the expressions that contain the individual rows $t$ or $\tau$ but depend on the row $T^\tau$, the terms of a decomposition identity; by \S\ 5, however, these always admit explicit representation in all rows after applying substitution (11.). This proves the theorem in full generality. It should also be noted that when only two symbol rows occur, substitution (11.) never appears. For, since $\sigma,n-\sigma,\tau,n-\tau<n$, no variable rows can enter only when the two symbol rows are united in a single determinant and thus occur explicitly; but as soon as variable rows enter, (34.) and (33.) show that substitution (11.) becomes unnecessary.

It follows from what has just been said that, in order to generate all invariant formations, it suffices to unite the symbol rows, after adjoining variable rows, into all possible matrix products. The most general matrix product is now of the form
\begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40}
\end{equation}
where \NFolio{4}{139}the $P$ and $Q$ may be rows of the original forms, or may have arisen from the original rows by a sequence of substitutions (9.) or (11.), or finally may be variable rows. But the expressions (40.) can be generated by successively uniting two symbol rows at a time into a matrix product, with the help of variable rows; for from
\[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\]
one obtains, by uniting with the row $Q_{\nu_2}$, an expression
\[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\]
and hence, by continuing the procedure, an expression (40.). If $P$ and $Q$ are not rows of the original forms, then (9.) and (11.), in conjunction with what was just shown, imply that they too arose through a sequence of unions of two symbol rows at a time. Thus:

\emph{Theorem V: The process for generating all invariant formations, the folding process, consists in successively uniting two symbol rows at a time into a matrix product, with the help of variable rows.}

From two symbol rows $S^\sigma,T^\tau$, where $\sigma\geqq\tau$, the following matrix products can be formed:
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43}
\end{align}
From (31.), however, the following values are obtained for (42.) and (43.):
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a}
\end{align}
Thus the forms (42.) can be expressed linearly by (41.) and polars of (41.), and the forms (43.) by polars of the ground form and of the forms (41.). Likewise (31.) gives the linear dependence of the forms (41.) on (42.) and polars of (42.). Hence, according to Clebsch's definition,\footnote{Clebsch, loc. cit., \S\ 7.} the forms (42.) are equivalent to the forms (41.), while (43.) leads back to the ground form. The generating process is therefore given with equal right by (41.) or (42.); we shall \emph{define the process (41.)}, which is simpler with respect to the number $\lambda$, \emph{as the folding process}. The number $\lambda$, the \emph{defect of the folding} (cf. \S\ 2), \NFolio{4}{140}gives the number of rows missing from the determinant product, namely in that matrix product which, for the given folding, contains the maximal number of rows. Since $\lambda$ runs only up to the smaller of the two values $\tau,n-\sigma$, where $\sigma\geqq\tau$, we have
\begin{equation}
 \lambda\leqq\frac n2,\ n\text{ even};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ odd}.
\tag{44}
\end{equation}
The reduction of (42.) and (43.) to (41.) remains valid even when, through further folding, the rows $p,q$ have passed into symbol rows; for by (36.) one has
\[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\]
where the rows $R$ have arisen from $S$ and $T$ according to (33.). Thus these forms containing symbol rows only are obtained by folding $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ or $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$--according as $\sigma-\tau\gtreqless 2\varkappa$--with the ground form and the forms (41.).

From the symbolic folding process one obtains, in the usual way, the \emph{invariant differentiation processes} if one merely replaces the symbol rows $S^\sigma,T_{n-\tau}$ by the rows of differentiation symbols $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$; as is well known, the product $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ then has the real meaning $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$. Since the rows $\frac{\partial}{\partial p_\sigma}$ and $\frac{\partial}{\partial q_{n-\tau}}$ are cogredient with the rows $S^\sigma,T_{n-\tau}$, they satisfy the same identities as these, in particular also the ones existing between (42.) and (42a.), and between (43.) and (43a.). In summary we obtain:

\emph{Theorem VI: All invariant formations of arbitrary ground forms arise from these by repeated application of the symbolic folding process (41.), or also of the invariant differentiation processes:}
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma).
\tag{45}
\end{equation}
It remains to note that in every folding (41.) the total weight of the form, \NFolio{4}{141}that is, the sum of the weights of the individual variable rows (cf. \S\ 1), decreases by the positive number $2(\lambda^2+\lambda(\sigma-\tau))$. This implies, independently of the general finiteness proof, the finiteness of the \emph{form row}, that is, of the totality of invariant formations of a given ground form that are linear in the coefficients.\footnote{Cf. Clebsch, loc. cit., \S\ 11 and 12: finiteness of the system of elementary covariants.}

It should further be noted that Theorem VI still holds for forms that do not satisfy conditions (12.). For each factor in (3.), $\pair{S^\rho}{p_\rho}^{m_\rho}$, can be replaced by a product of $m_\rho$ linear factors $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$; the invariant formations thereby pass into those of a system of linear forms, which need only afterwards be set equal to one another. For every single linear form, however, conditions (12.)--which, when differential symbols are introduced, contain only second-order differential quotients--are always satisfied.

\section*{\S\ 7. Expansion of the general forms according to normal forms.}
In what follows (\S\ 8) we shall derive a principal property of the folding process (41.), namely its composability from fundamental foldings. For this we need the transfer to the $n$-ary domain of an important theorem given by Mertens\footnote{F. Mertens, \emph{\"Uber invariante Gebilde quatern\"arer Formen} (see the Introduction), cited as ``Mertens.''} in the quaternary domain. This theorem says that any finite system of forms can be replaced by an equivalent system of normal forms. By a ``normal form'' we mean--generalizing the binary and ternary definition\footnote{Study, loc. cit., p. 54.}--a form all of whose invariant formations linear in the coefficients vanish identically, with the exception of the ground form itself. Thus by Theorem VI (\S\ 6) a normal form $\varphi$ satisfies the system of differential equations
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma),
\tag{46}
\end{equation}
where the rows $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ are to be regarded as arbitrary quantities. In the quaternary domain--taking (39.) into account for $\sigma=\tau=2$--these differential equations agree completely with the ten differential equations given by Mertens without introduction of the arbitrary rows $p,q$ (loc. cit., formula 28). Their knowledge, together with \NFolio{4}{142}Theorem VI, allows us to transfer his proof almost word for word to $n$ variables. The only thing to add is the verification, obtained by the decomposition identity (30.), that the constructed forms are normal forms; in the quaternary domain this verification still follows without further transformation. It is therefore enough to give a short exposition of the proof, and for simplicity in the case relevant below, namely that of a single ground form $f$ and its form row (cf. \S\ 6, end); for invariant formations of arbitrary degree in the coefficients of arbitrarily many ground forms, the proof remains the same.

The basic idea of the proof is to replace, by introducing the transformed coefficients, a form with $n-1$ rows $p_\rho$ by forms with $n$ rows $\xi$ cogredient to the $x$, namely the rows of the transformation quantities. From these forms the sought normal forms are obtained directly by invariant differentiation processes. The expansion of the general forms according to normal forms is mediated by a series expansion for forms with $\rho$ ($\rho\leqq n$) cogredient rows $\xi$; invariant differentiation processes lead back to the forms in the original rows $p_\rho$.

Let $\xi^{(1)},\ldots\xi^{(n)}$ be the rows of transformation quantities, so that
\begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47}
\end{equation}
The transformed coefficients of the forms $f,\varphi,\ldots$ will be denoted by $(f),(\varphi),\ldots$, and let
\[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\]
Then
\begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48}
\end{equation}
where $m_{11}+\cdots+m_{1n}=m_1$, and so on. From each coefficient $(f)$ for which
\begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49}
\end{equation}
the differentiation process exhausting exactly the rows $\xi$,
\begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50}
\end{equation}
gives the form
\begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51}
\end{equation}
The forms $\varphi$ are the sought normal forms. Indeed, they \NFolio{4}{143}have the following properties defining normal forms.

1. They are invariant formations of the ground form $f$ that are linear in the coefficients. This follows from the fact that they arise from $f$ by the invariant differentiation processes $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ and (50.). Thus (by \S\ 6, end) they can be expressed linearly by polars of the finite form row of $f$. These polars are obtained by regarding the variables $p_\rho$ entering $\varphi$ as coefficients of a form decomposed into linear forms with the variable rows $\mathfrak{p}_\sigma$:
\begin{equation}
 H=(q_{n-1}\mid \mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid \mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid \mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52}
\end{equation}
The simultaneous invariants of the form rows $f$ and $H$ give all relevant polars, since the latter must be of the same degree with respect to the variables in each row $p_\rho$ as $\varphi$ itself.

2. They satisfy the differential equations (46.). If the differential process (45.) is applied to $\varphi$, then
\[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau).
\]
From the decomposition identity (30.) it follows, if the rows $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$, $p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ formed out of the rows $s$ are identified with the $q_\rho,p_\tau$ occurring there, that
\[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\]
Here
\[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\]
where $i_1,
\ldots,i_\beta$ denote any $\beta$ distinct numbers chosen from the numbers 1 to $\sigma$. Since $\beta>\sigma-\tau$, it follows that among these numbers $i_1,
\ldots,i_\beta$ there must be some between 1 and $\tau$; hence $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ vanishes identically, and therefore every individual matrix product, and with it $\varphi'$, vanishes.

For the equivalence of the system of normal forms with the form row $f$, it remains only to show that all forms of the form row can be \NFolio{4}{144}expanded in polars of the normal forms in the sense fixed under 1. Let $\Pi$ be an aggregate of polar operations
\begin{equation}
 \left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho),
\tag{53}
\end{equation}
and let $\Pi^\sigma$ be an aggregate of the special operations (53.) for which $i=\sigma$ and $k<\sigma$. For a form $F$ of the $\rho$ rows $\xi^{(1)},\ldots,\xi^{(\rho)}$ that has degree $k_\rho$ in the row $\xi^{(\rho)}$, the expansion\footnote{F. Mertens, \emph{\"Uber eine Formel der Determinantentheorie}. Sitzungsberichte der Akademie der Wissenschaften, Vienna, Math.-Naturw. Kl., vol. 91, 2nd section (1885), formula 20).} holds:
\begin{equation}
 F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n),
\tag{54}
\end{equation}
where $F_\alpha$ has degree $\alpha$ in the last row $\xi^{(\rho)}$ and arises from $F$ by the invariant differential operations
\begin{equation}
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha
\tag{55}
\end{equation}
and $\Pi^\rho$. If, in constructing $F_\alpha$, one replaces process (55.) by
\begin{equation}
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,
\tag{56}
\end{equation}
then a form $F_\alpha(p_\rho)$ with only $\rho-1$ rows $\xi^{(1)},\ldots,\xi^{(\rho-1)}$ is obtained, to which (54.) can again be applied. Continuing the procedure leads to forms $G(p_\rho,p_{\rho-1},\ldots,p_1)$. In order to obtain from these the expansion of $F$ according to (54.), one replaces the individual rows $p_\sigma$ by $\xi^{(1)},\ldots,\xi^{(\sigma)}$ and applies to the resulting forms the polar process $\Pi$ (53.); this gives (cf. (48.)) a sum of transformed coefficients $(G)$. For $\rho=n$, the process (55.) remains at the first step. If $c$ denotes numerical constants and we put, for brevity,
\begin{equation}
 (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,
\tag{57}
\end{equation}
then, in the case $\rho=n$,
\begin{equation}
 F=\sum c\Delta^\alpha(G),
\tag{58}
\end{equation}
whereas for $\rho<n$ only $\alpha=0$, and hence $\sum c(G)$, appears on the right.

Applying (58.) to a transformed coefficient $(f)$ (48.), and using the commutativity of the polar processes $\Pi^\sigma$ with all operations (56.) for which $\rho\ge\sigma$, as well as the fact that polars of transformed coefficients again give transformed coefficients, one obtains
\[
 G=\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)=\sum c\varphi,
\]
and from (58.) it follows that
\begin{equation}
 (f)=\sum c\Delta^\alpha(\varphi)\qquad\text{(Mertens, formula 23)).}
\tag{59}
\end{equation}
To pass from (59.) to the expansion of $f$ itself, we again regard the variables $p_\rho$ as coefficients of a form $H$ (52.) with the degrees $m_1,
\ldots,m_{n-1}$ corresponding to $f$, \NFolio{4}{145}and put $m=m_1+\cdots+m_{n-1}$. Then, by the definition of invariants,
\[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\]
and application of the process $\nabla^m$ that exactly exhausts the rows $\xi$ gives
\begin{equation}
 f=\sum c\Phi,
\tag{60}
\end{equation}
where the forms $\Phi$ are derived from $\varphi$ and $H$ by invariant differentiation processes with respect to the variables, and hence are simultaneous invariants of the form rows $\varphi$ and $H$.\footnote{Instead of the direct conclusion, Mertens, \S\ 7, introduces a series of further differential processes that essentially serve to form the form row $H$; this is done by our Theorem VI.} But since $\varphi$ is a normal form, the form row $\varphi$ reduces to the form $\varphi$ itself; the form row $H$ contains all possible invariant variable combinations. Thus the simultaneous invariants of $\varphi$ and $H$ are the polars of $\varphi$ in the sense indicated under 1.; in other words, (60.) gives the expansion of $f$ in polars of the normal forms. It remains to verify the same expansion for an arbitrary form $\theta$ of the form row $f$. Let $\Gamma$ be the normal forms derived from $(\theta)$ by (50.), so that
\begin{equation}
 (\theta)=\sum c\Delta^\beta(\Gamma).
\tag{61}
\end{equation}
The forms $\theta$ are characterized by the relation, valid for every transformed coefficient,
\[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{(Mertens, formula 9)).}
\]
But every form $F$ of the $n$ rows $\xi$ which contains the factor $\Delta^\sigma$ also contains the second factor $\nabla^\sigma\Pi F$ (Mertens, formula 20)); hence
\[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{therefore}\qquad \Gamma=\sum c\varphi,
\]
and from (61.) we obtain the relation corresponding to (59.),
\[
 (\theta)=\sum c\Delta^\beta(\varphi),
\]
which implies for $\theta$ \NFolio{4}{146}the expansion (60.) in polars of the normal forms $\varphi$. Thus:

\emph{Theorem VII.} Every form row $f$ can be replaced by an equivalent system of normal forms.

\section*{\S\ 8. Reduction of the folding process to fundamental foldings.}
Following Theorem VII, we now carry out the reduction of the folding process to fundamental foldings mentioned at the beginning of \S\ 7. We call (cf. \S\ 5) every folding of two cogredient rows $S^\rho,T^\rho$ a ``cogredient folding'', and specifically the cogredient folding of defect 1 of two rows $S^\rho,T^\rho$ a ``fundamental folding of type $\rho$''. We then prove, completing Theorem VI:

\emph{Theorem VIII:} The general folding process (41.) can be composed from the $(n-1)$ fundamental foldings of type $\rho$, where $\rho=1,2,\ldots n-1$. In other words, to generate all invariant formations it suffices to apply successively the $n-1$ fundamental foldings.

In the binary domain the folding process (41.) coincides directly with the only possible fundamental folding; in the ternary domain I proved Theorem VIII in \S\ 1 of my dissertation (cf. the Introduction). There, because of (44.), the general cogredient foldings are still identical with the fundamental foldings, and it is noteworthy that Theorem VIII for $n$ variables gives the reduction to fundamental foldings, not merely the much weaker reduction to cogredient foldings. The proof is modeled in principle on the ternary proof: the most general foldings are constructed from the fundamental foldings, using the symbolic identities. We shall generate:
\begin{enumerate}
\item arbitrary foldings of defect 1 by cogredient foldings of defect 1, that is, by fundamental foldings (the analogue of the ternary case),
\item arbitrary foldings of defect $\lambda$ by cogredient foldings of defect $\lambda$ and arbitrary foldings of defect 1,
\item cogredient foldings of defect $\lambda$ by cogredient foldings of defect $\lambda-1$ and arbitrary foldings of defect 1.
\end{enumerate}
As is \NFolio{4}{147}essential, we assume by Theorem VII that the two forms $S$ and $T$ to be folded are normal forms. Thus, by (46.), the relations hold:
\begin{equation}
\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\ge\sigma_2,\ \lambda=1,2,\ldots,\sigma_2,n-\sigma_1),\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0,
&& (\tau_1\ge\tau_2,\ \lambda=1,2,\ldots,\tau_2,n-\tau_1).
\end{aligned}
\tag{62}
\end{equation}
It is further sufficient, by \S\ 2 (end), to suppose that the forms $S$ and $T$ are linear in all variable rows; that is, the constructed forms belong to the form row
\[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\]
\emph{1) Generation of $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$, where $\sigma>\tau$, from fundamental foldings of type $\tau+\alpha$, $\alpha=0,1,\ldots\sigma-\tau$.} From the fundamental folding of type $\tau$
\[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\]
we obtain by the substitution
\[
 w\sim T_{n-\tau}p_{\tau-1}
\]
 a form of the form row $f$ with three rows of upper weight index (cf. \S\ 1) $\tau+1$:
\begin{equation}
 \pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.
\tag{63}
\end{equation}
A fundamental folding of type $\tau+1$ applied to (63.) gives
\[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\]
from (31.), by the substitution $q_{n-\tau-2}w=q'_{n-\tau-1}$, this has the value
\[
 \eps\bigl(q_{n-\tau-2}wS^{\tau+1}\bigr)\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\]
The expression under the summation sign vanishes identically by (62.); thus we have reached a form
\[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\]
which is obtained from (63.) by changing $\tau$ into $\tau+1$. Repeating the process $(\sigma-\tau)$ times therefore leads to the desired folding:
\[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\]
We indicate the process just carried out by the formula
\begin{equation}
 T^\tau S^\tau,
\quad S^{\tau+1},\quad S^{\tau+2},\ldots,S^\sigma;
\tag{64}
\end{equation}
and see that only the normal-form property of $S$, not that of $T$, is used. A process dual to (64.) can be performed, using only the normal-form property of $T$, in the reverse order, namely:
\begin{equation}
 S^\sigma T^\sigma,
\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots,T^\tau,
\tag{65}
\end{equation}
according to \NFolio{4}{148}the relations:
\begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{where }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*}
We should also point out the connection with the decrease of total weight given in \S\ 6 (end): for foldings of defect 1 this decrease has the value $2(1+(\sigma-\tau))$, and for fundamental foldings the value $2\cdot1$. Therefore, if composition out of fundamental foldings is possible at all, exactly $\sigma-\tau+1$ such foldings are necessarily required, as was carried out above.

\emph{2) Generation of general foldings from cogredient and fundamental foldings.} The weight decrease for a general folding (41.) is $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$. This gives the possibility of decomposing it into a cogredient folding of defect $\lambda$ (weight decrease $2\lambda^2$) and $\sigma-\tau$ foldings of defect 1 with difference of weight indices $\lambda-1$ (weight decrease $2\{1+(\lambda-1)\}$). In the case $\lambda=1$ this decomposition agrees with the one given under 1); we show that it can indeed be realized.

From the cogredient folding of defect $\lambda$
\[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\]
we obtain, by the substitution $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$, a form with the two rows of upper weight indices $\tau+\lambda$ and $\tau+1$:
\begin{equation}
 \pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.
\tag{66}
\end{equation}
The row with the lower weight index $\tau+1$ belongs to a normal form; hence (66.) admits a folding of defect 1 composed out of $\lambda$ fundamental foldings, in the order (65.):
\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\]
Taking account of (31.) and (62.), this gives
\[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\]
that is, a form obtained from (66.) by replacing $\tau$ by $\tau+1$, just as in 1) \NFolio{4}{149}for (63.). Repeating the process $(\sigma-\tau)$ times leads to the desired folding:
\[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\]
In the whole process only the normal-form property of $S$ was used. Viewing $T$ as a normal form gives the dual process, with complete reversal of the order, according to the formulas
\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{where }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*}
\emph{3) Generation of cogredient foldings of defect $\lambda$ from cogredient foldings of defect $\lambda-1$ and fundamental foldings.} The weight decrease for cogredient foldings of defect $\lambda$ is $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$, giving the possibility of a decomposition into a cogredient folding of defect $\lambda-1$ and $2\lambda-1$ fundamental foldings. This is most easily found by first putting $n=2\lambda$. The only possible cogredient folding of defect $\lambda$ is $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$; it contains one row $u$ and one row $x$ fewer than the folding of defect $\lambda-1$ of the same rows, $\pair{uS^\lambda}{T_\lambda x}$. Conversely, we compose the folding of defect $\lambda$ out of fundamental foldings which effect the disappearance of a row $u$ and a row $x$ (weight decrease $2(n-1)=2(2\lambda-1)$) and at the same time generate a new symbol row $R^\lambda$, together with a cogredient folding of defect $\lambda-1$. The simplest folding that does this is the following one of defect 1:
\[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\]
where
\[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\]
By (65.) and (64.) it is composed out of the $2\lambda-1$ fundamental foldings
\begin{equation}
 T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.
\tag{67}
\end{equation}
A folding of defect $\lambda-1$, taking account of (21.) and (62.), gives
\[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}=\eps\pair{S^\lambda}{T_\lambda}.
\]
The general case, for two rows $S^\rho,T^\rho$ and arbitrary $n$, is obtained directly from the special one. In place of (67.) one has the following $2\lambda-1$ fundamental foldings:
\begin{equation}
 T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.
\tag{68}
\end{equation}
The first \NFolio{4}{150}half of the foldings gives the form
\[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\]
from which, by the substitutions
\[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1},
\]
and application of the second half of the foldings, one obtains
\[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\]
Substituting
\[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\]
one obtains, by a cogredient folding of defect $\lambda-1$,
\begin{equation}
 \pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.
\tag{69}
\end{equation}
We show that this is the desired folding of defect $\lambda$. Substitute
\[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\]
and observe that resolving $y$ gives
\[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0.
\]
Thus by (20.) the value of (69.) is
\[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\]
This folding is of type (43.), hence equivalent to
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{where }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\]
Here $R_\lambda$ is already of the desired final form; the expression corresponds to the form $\pair{sT^\lambda}{S_\lambda x}$ in the special case. Now, observing that resolving $w$ and $R_\lambda$ gives
\[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\]
we get by (21.) the value
\[
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \;\text{equivalent to}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\]
In the whole process only the normal-form property of $S$, not that of $T$, was used. Thus the cogredient folding of defect $\lambda-1$ used to generate (69.) can be replaced by $2\lambda-3$ fundamental foldings and a cogredient folding of defect $\lambda-2$, which in turn admits a decomposition into fundamental foldings, and so on. Analogously, the generation is obtained by using the normal-form property of $T$ and applying the dualistic process, that is, the fundamental foldings
\[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\]
\NFolio{4}{151}and a folding dual to (69.). The folding
\[
\pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}},
\]
equivalent to the preceding one, is then obtained.

Adding the decomposition obtained under 2), we have indeed obtained a \emph{generation of the most general foldings from fundamental foldings}. It remains to show that this generation is \emph{unique}, apart from permutation of the order, i.e. that to each folding there corresponds one and only one number $\alpha_\rho$ of fundamental foldings of type $\rho$, where $\rho=1,2,\ldots n-1$.

Let $m_\rho$ be the degrees in the variable rows $p_\rho$ of the initial form $f$, and $l_\rho$ the degrees of the form produced by folding. Each fundamental folding of type $\rho$ transforms the degrees $m_{\rho-1},m_\rho,m_{\rho+1}$ respectively into $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$. Thus the $\alpha$ satisfy the system of equations
\begin{equation}
 m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1),
\tag{70}
\end{equation}
where $\alpha_0$ and $\alpha_n=0$ are to be put, and whose determinant has value $n$.\footnote{If $\Delta_n$ denotes the $n$-rowed determinant, then the recurrence formula holds: $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$; that is, $\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$, since $\Delta_2=3$, $\Delta_1=2$.} The $\alpha$ are thereby uniquely determined, and indeed, by Theorem VIII, as positive integers [here including zero]; this gives conditions for the differences $m_\rho-l_\rho$.

The results of this section hold \emph{by virtue of relations (62.)}; however, if the relations (62.) do not hold, the final expressions are by no means equivalent to the initial expressions. The definition of equivalence given in \S\ 6 also admits the formulation:\footnote{Cf. the consideration at the end of the next section.} ``Two forms are equivalent if and only if they differ by forms of higher folding, i.e. by forms that exhibit a greater weight decrease.'' This greater weight decrease always occurs when the two rows $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ entering the folding are really variable rows, as happens in (41.), (42.), in the foldings appearing in this section as equivalent, and also in the equivalent forms of Theorem VII. But it need not occur when these rows are derived from symbol rows by substitution, as was the case for the forms of this section which could be expressed in terms of one another by virtue of (62.). One easily sees that \NFolio{4}{152}the vanishing forms even have, in part, a higher total weight.

\section*{\S\ 9. Form rows. Reduction theorems.\footnote{Cf. the corresponding considerations in the ternary domain. Diss. \S\S\ 1--3.}}
We now define the \emph{form row} introduced in \S\ 6 (end) somewhat more sharply as ``the totality of invariant formations of a given initial form that are linear in the coefficients, i.e. the totality of forms that arise from the initial form by folding in itself, \emph{arranged according to higher forms}.''

To explain the higher forms, suppose by Theorem VII that the initial form is given as a product of two normal forms $S\cdot T$. By a \emph{higher form} we mean forms with higher folding in itself, and among forms with the same folding in itself, specially normalized ones. More precisely: suppose the form $A$ has arisen by $\alpha_\rho$ fundamental foldings of type $\rho$, and the form $B$ by $\beta_\rho$ such foldings. Then $B$ is higher than $A$:
\begin{enumerate}
\item if, in the system of inequalities $\beta_\rho\geqq\alpha_\rho$, $\rho=1,2,\ldots n-1$, the inequality sign holds for at least one value of $\rho$;\footnote{If in the system of inequalities the sign $>$ holds in part and the sign $<$ in part, then the forms are not comparable, since a form arising from another by folding always has a positive value system of fundamental foldings, hence in our case positive or vanishing values $\beta_\rho-\alpha_\rho$.}
\item if the equality sign holds for all values $\rho$, but fewer symbol rows have been combined into a single matrix product. This normalization proves necessary because of the reductions in \S\ 8. Accordingly, for example, $\pair{S^{n-1}}{T_{n-1}}$ is higher than $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$;
\item if the equality sign holds for all values $\rho$ and the number of symbol rows combined into one matrix product is the same, then $B$ is made higher than $A$ by a normalization arbitrary in itself but fixed once and for all. This normalization is always possible because of the finite number of forms belonging to a value system $\alpha$; it can be achieved, for instance, by privileging the one form $S$ (larger number of symbol rows $S$, larger sum of the upper weight indices of the rows $S$, and so on).
\end{enumerate}
It is useful to think of the form row as arranged as an $(n-1)$-dimensional manifold of lattice points, where the $n-1$ directions correspond to \NFolio{4}{153}the $n-1$ fundamental foldings. To every form there then corresponds one and only one value system $\alpha$, i.e. a positive integral lattice point [here including zero coordinates], while the different forms belonging to a value system $\alpha$ are uniquely determined in their order by the above normalization. An arbitrary form of the form row gives the initial form of a new form row, contained as a part of the total form row; indeed it is contained as the part consisting of the forms obtained from the new initial form by proceeding in the $n-1$ positive directions.

By virtue of Theorem VIII and the general theory of series expansions, exactly the reduction theorems of the binary and ternary domains (cf. dissertation, \S\ 3) hold for form rows. We shall briefly derive the principal theorem. We first state the definition:

``In a given system of forms, suppose a certain finite number of forms has been combined into a module. We call a form \emph{reducible} if it can be expressed by forms that have invariants as factors, or by `higher forms'; that is, by higher forms of the total form row to which the form belongs, or by forms that contain the symbols of the module in higher order. A reducible form row is called a \emph{reducer}.'' Then:

\emph{Theorem IX: If the initial form of a form row is reducible by having arisen through folding with a reducer, then the entire form row arising from this initial form is reducible.}

For the proof, observe that a form $h$ arising by folding a form $f$ with a second form $g$ can, because of (45.), be regarded as a form $f$ containing several cogredient variable rows $p_\rho,p'_\rho$. Such forms can, by the general theory of series expansion, be represented as polars of the elementary covariants of $f$, by applying the series expansion successively to each pair of cogredient variable rows $p_\rho,p'_\rho$. By (38.), the elementary covariants that occur are the forms generated by cogredient folding. Since, however, the order in which the series expansion is applied is still arbitrary, we may in particular choose an order corresponding to the generation of the general foldings from fundamental foldings. The resulting system of elementary covariants is then identical with the form row $f$; \NFolio{4}{154}the forms that arise by cogredient folding of higher defect are arranged among those that arise by fundamental foldings. But one also obtains polars of the form row $f$ for any order of the series expansion, to which a second system of elementary covariants may correspond. Since the form row exhausts the totality of invariant formations, every form of the second system can be expressed linearly by polars of the form row, and indeed by polars of those forms that show the same or a greater weight decrease. The latter follows because (cf. \S\ 7) the polars can be regarded as simultaneous invariants of a form row $H$ (52.), with the degree numbers corresponding to the form $h$, and of the form row $f$. Every folding of $H$ in itself corresponds to a weight decrease which, after substitution (11.) is performed, is transferred to the symbol rows and hence to the forms of $f$.\footnote{This consideration also underlies the second formulation of the equivalence concept (\S\ 8, end). Further explanations of the different systems of elementary covariants in the ternary domain are found in Study, loc. cit., II, \S\ 7, Theorems 7) and 8). By our Theorem VII the same results also hold for $n$ variables.}

An arbitrary form of the form row $h$ has arisen by folding $h$ in itself; that is, on the one hand by a higher folding of $g$ with $f$, and on the other by folding $f$ or $g$ in itself. In both cases the series expansion leads to polars of the form row $f$, just as was shown above for the initial form $h$. If in particular $f$ is a reducer, then an expansion in polars of the reducer results; hence the form row $h$ becomes reducible.

Applications of the theorem to the reduction of complete systems of forms follow analogously to the binary and ternary domains.

\PaperStart{5}{1913}{Rational Function Fields}\NFolio{5}{316}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries 5. Rational Function Fields\srcfn{1)}{Lecture delivered at the meeting of natural scientists in Vienna in 1913.}}\par
\vspace{1.2em}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Jahresbericht der DMV 22 (1913), pp. 316--319
\end{center}

\vspace{2em}

The following questions originally go back to conversations with E. Fischer. Some of the questions, moreover, were already raised and settled by E. Steinitz for the special case of one indeterminate --- and indeed under more general assumptions on the coefficient domain.\srcfn{2)}{E. Steinitz: Algebraische Theorie der Körper, especially \S\ 24. Crelle's Journal 137. 1910.}

By a ``rational function field'' I understand a field whose elements are rational functions of $n$ indeterminates, with coefficients from a prescribed number field, which in particular may also comprise all complex numbers. Examples of such fields are the field of symmetric functions of $n$ quantities, or more generally the totality of rational functions of $n$ indeterminates that allow the permutations of a certain group (Lagrange's \emph{Gattungsbereiche}); furthermore, the invariant field.

Between the first two fields just mentioned and the latter there is a characteristic difference: the former contain $n$ algebraically independent functions, the elementary symmetric functions; whereas the number of algebraically independent invariants is always smaller than the number of indeterminates. It is therefore important that, in general, one can associate such fields of the second kind one-to-one with fields of the first kind, by replacing some of the indeterminates by numbers. In what follows I shall therefore restrict myself to fields of the first kind, i.e. to fields with $n$ algebraically independent functions; by virtue of the association, the results then hold in general.

The questions group themselves around three basis concepts: rational basis, minimal basis, and integrity basis.

\textbf{1.} By a ``\protect\Example{84}rational basis'' I understand a finite number of functions of the field such that every function of the field can be represented as a rational combination of this finite number, with coefficients from the prescribed coefficient domain. By simple considerations --- which in the case of one indeterminate are also found in E. Steinitz, loc. cit. --- one proves the existence of a rational basis for every rational function field. For example, by Lagrange's theorem, the elementary \NFolio{5}{317}symmetric functions and one function belonging to the group form a rational basis for the Lagrange \emph{Gattungsbereiche} mentioned earlier.

\textbf{2.} Every rational basis must contain (for fields of the first kind) at least $n$ functions; if it contains exactly $n$ functions, which then must be algebraically independent, I call it a ``minimal basis.'' The question of the existence of a minimal basis can be answered in part by theorems of Lüroth, Castelnuovo, and Enriques.\srcfn{1)}{J. Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9. 1875. --- G. Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44. 1893. --- F. Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. vol. 21. 21 Jan. 1912.} According to these, for fields of one indeterminate there always exists a minimal basis: the Lüroth function of the field, uniquely determined up to fractional linear transformation (cf. Steinitz \S\ 24). For fields of two indeterminates, a minimal basis exists always, and in general only, if one permits an algebraic extension of the coefficient domain, whereas for three and more indeterminates a minimal basis in general does not exist at all. No attempt has yet been made to characterize the special fields with minimal basis.

I have pursued further the question of the minimal basis for Lagrange's \emph{Gattungsbereiche}. Here it acquires the following meaning: ``\emph{If the Lagrange \emph{Gattungsbereich} belonging to the group $G$ possesses a minimal basis, then one can construct rationally, by a parametric representation, the \textbf{totality} of equations with prescribed group $G$; and indeed for every number field that contains the coefficient domain of the minimal basis --- hence in particular for any arbitrary number field if this coefficient domain is the field of rational numbers.}''

The simplest example is provided by the symmetric group; here the elementary symmetric functions form a minimal basis with rational numerical coefficients. From this one obtains as parametric representation simply the equation with indeterminate coefficients. Hilbert's irreducibility theorem shows how one passes from this to arbitrarily many equations with the full symmetric group over every number field.

Now the existence of the minimal basis for all groups occurring in equations of degrees 3 and 4 follows directly from the theorems of Lüroth and Castelnuovo; at the same time it further appears that this minimal basis \NFolio{5}{318}has rational numerical coefficients. Thus, \emph{for every arbitrary number field, one can rationally construct the totality of equations of degrees 3 and 4 with prescribed group}. For the cyclic and dihedral groups there exists a minimal basis with the field of the $n$th roots of unity as coefficient domain; the same holds for a few further metacyclic groups. The question whether the minimal basis is at all characteristic for certain groups must remain undecided.

\textbf{3.} To arrive at the last basis concept, I consider the totality of polynomials contained in the field. By an ``\protect\Example{47}integrity basis'' I understand a finite number of these polynomials such that every polynomial of the field can be represented as a polynomial expression in this finite number, with coefficients from the prescribed coefficient domain. The question of the existence of an integrity basis --- which, for example, contains as a special case the finiteness of the invariant system --- was posed by Hilbert in his ``Mathematical Problems''\srcfn{1)}{D. Hilbert: Mathematische Probleme. Lecture, Paris 1900. Problem 14. Göttinger Nachr. 1900.} in a somewhat different formulation, as the problem of relatively integral functions.

For the moment I can indicate only one class of fields for which an integrity basis exists. Namely, if the field contains \emph{a system of $n$ polynomials such that the homogeneous resultant of the terms of highest degree of these polynomials is different from zero, then an integrity basis exists; it is given by the coefficients of all $u$ in the equation, irreducible in the field, for the linear form}:
\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\]
\srcfntext{2)}{This irreducible equation is found, in the case of one indeterminate, in E. Steinitz's proof of Lüroth's theorem.}
If, in particular, the value of the resultant is equal to a unit of the coefficient domain, then the integrality of the representation is also secured. An example of this class of fields is furnished by Lagrange's \emph{Gattungsbereiche}, since the resultant of the elementary symmetric functions has the value $\pm 1$. A further example (without integrality) is given by all fields that contain only one algebraically independent polynomial; here the integrity basis is identical with the Lüroth function of the smallest subfield containing all polynomials. Thus, as is well known, all polynomial projective invariants of a quadratic form in $n$ variables are polynomial functions of the discriminant.

The condition just given is only sufficient, by no means \NFolio{5}{319}necessary, for the existence of an integrity basis. One can easily construct fields in which the resultant of every $n$ polynomials vanishes, and which nevertheless possess an integrity basis given by the coefficients of that irreducible equation. The question arises whether perhaps even in the most general case the coefficients of that equation furnish the integrity basis.

\PaperStart{6}{1915}{Fields and Systems of Rational Functions}\NFolio{6}{161}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries 6. Fields and Systems of Rational Functions}\par
\vspace{0.6em}
Emmy Noether (Erlangen).\par
\vspace{1.2em}
Math. Ann. 76 (1915), pp. 161--196
\end{center}

\vspace{2em}

The present paper treats basis questions for arbitrary systems of rational and integral rational functions. The methods of field theory used here make the settlement of these questions for fields of rational functions --- \protect\Example{85}rational function fields\footnote{Cf. a preliminary communication on the occasion of the Vienna meeting of natural scientists: Rationale Funktionenkörper, Jahresber. d. D. Math.-Ver. 22 (1913), where an overview is given of the questions and of the results concerning function fields.} --- appear as the essential matter, while the generalization of the results to arbitrary systems arises as a consequence.

Among basis questions for general systems, up to now only the existence of a module basis, guaranteed by Hilbert's theorem (Math. Ann. 36), has been known. In what follows, the question of rational representability is answered completely by the existence of a rational basis for every arbitrary system (\S\ 7); the rational basis of fields is already obtained in \S\ 4. This existence of the rational basis permits us throughout to start from the abstractly defined field or system, and thereby to avoid difficulties that are caused only by the special choice of the rational basis and not by the system itself, such as the occurrence of special denominators or of fundamental points of the basis functions.

For fields the question of the minimal basis is also treated, i.e. of a rational basis consisting of algebraically independent functions (\S\ 6). The methods of field theory further lead to a distinguished rational basis, the involution basis\footnote{The name was chosen because, in its geometric interpretation, the rational function field represents the most general involution in a linear space.} (\S\ 5), which becomes especially important for integral domains consisting of polynomials (\S\ 8). In that setting it gives a representation with a fixed denominator (a power of a function determined by the integral domain), as is known for example in the special case of the typical representation of invariants.

From rational representability we now draw, as far as possible, consequences for integral rational representability, i.e. for the question of finiteness in the narrower sense.

The finiteness theorems known up to now all rest on the fact that Hilbert's theorem on module bases guarantees finiteness for all systems in which a representation
\[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\]
\NFolio{6}{162}entails a second representation
\[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k,
\]
where the $B_i$ belong to the system and are of lower degree than $F$.

By contrast, the rational-basis theorem and the methods of field theory allow finiteness to be deduced under hypotheses of an entirely different kind.

Thus, as a partial answer to one of Hilbert's problems (\emph{Mathematical Problems}, no.~14), one obtains a class of relatively integral functions (relatively integral domains of the first kind) that are \protect\Example{50}finite integral domains and whose integrity basis is furnished by the involution basis mentioned above (\S\ 10). By analogy with Hilbert's proof of Kronecker's theorem on a fundamental system of algebraic integers (\emph{Complete Systems of Invariants}, \S\ 2; Math. Ann. 42), one can further show that every regular system of polynomials --- that is, every system that can be mapped onto a system without fundamental points --- possesses an integrity basis (\S\ 12), whereas it is easy to give nonregular systems having no integrity basis. As a simple example of this fact, we mention the theorem: ``In any system whatsoever of infinitely many polynomials in one indeterminate, there is a finite number of these polynomials such that every polynomial of the system can be represented as an integral rational expression in these finitely many polynomials.'' Further examples occur in \S\ 13.

Finally, the last sections (\S\S\ 14 and 15) sharpen the basis theorems with respect to integer coefficients.

An essential tool in the investigation is the transfer principle of \S\ 3, according to which it is enough to consider all the basis questions raised here for systems in which the number of \protect\Example{105}indeterminates equals the number of \protect\Example{3}algebraically independent functions in the system.

The present paper was prompted by conversations with E. Fischer, especially by his question concerning the minimal basis of Lagrange genus domains. The investigations occasioned by it, which led to the construction of equations with prescribed group (cf. the cited communication on ``Rational Function Fields,'' part 2), are reserved for a later publication.

The essential extension of the present \NFolio{6}{163}paper beyond the original communication is that the basis theorems stated there only for fields or special integral domains are transferred here to arbitrary systems. This transfer is achieved in a simple way by means of the concept of the smallest field containing an arbitrary system, as a generalization of the field of fractions of an integral domain (\S\ 7). I was led to form this concept when K. Hentzelt, after becoming acquainted with the rational basis for fields, was able to prove the existence of a rational basis for arbitrary systems by way of Hilbert's module basis. I was likewise led to the theorem on the integrity basis of regular systems by K. Hentzelt's observation that the arguments I had applied to integral domains remained valid for arbitrary systems satisfying the same hypotheses; I also owe Hentzelt several individual minor remarks.

Finally, it should be mentioned that, in the case of one indeterminate, the rational basis and minimal basis of fields are found in E. Steinitz's ``Algebraische Theorie der Körper,'' \S\ 24 (Crelle's Journal 137); there the coefficient domain is taken to be a field in the most general sense. The question of how far the theorems given here persist under these more general hypotheses is not addressed below; in any event the proofs require modification, since, for example, even the tools from the theory of functional determinants fail over fields of characteristic $p$.

\section*{\S\ 1. Fields $\Kfield_{n\rho}$ and systems $\Ssys_{n\rho}$.}

In what follows we investigate systems of rational functions in $n$ indeterminates, and in particular fields of rational functions.

By $f(x_1\cdots x_n)$, $g(x_1\cdots x_n)$, \ldots, or, in abbreviated form, $f(x)$, $g(x)$, \ldots, we shall therefore always mean rational functions of $x_1\cdots x_n$; these are assumed to be in reduced form --- that is, with numerator and denominator relatively prime. \protect\Example{33}Integral rational functions (polynomials) will be denoted by capital letters, $F(x)$, $G(x)$, \ldots. The coefficient domain $\Omega$ is assumed to be an arbitrary field of numbers and may in particular comprise all complex numbers; $\Omega$ may also contain a finite number of parameters.

The elements of $\Omega$, \NFolio{6}{164}hence all functions of degree zero, are always counted as belonging to the system.

With these conventions, a field consisting of rational functions --- a rational function field --- can be defined abstractly.

\emph{Definition I: A system of rational functions is called a \protect\Example{62}field if it satisfies the following conditions:}
\begin{enumerate}
\item \emph{Together with $f(x)$, it also contains $c\cdot f(x)$ for every element $c$ of $\Omega$.}
\item \emph{Together with $f(x)$ and $g(x)$, it always contains $f(x)+g(x)$, $f(x)\cdot g(x)$ and --- for $g(x)\ne0$ --- the quotient $f(x):g(x)$.}\footnote{Here $f(x)$ and $g(x)$ may also be of degree zero, that is, elements of $\Omega$.}
\end{enumerate}
Special fields are those obtained by adjoining a finite number of rational functions
\[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\]
to $\Omega$; they will be denoted by
\begingroup\postdisplaypenalty=10000\relax\[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{or}\quad
  \Omega(f_1\cdots f_k).\footnotemark
\]
\footnotetext{That these ``special fields'' already exhaust all fields follows in \S\ 4.}\endgroup
Among these special fields, we also mention the field obtained by adjoining $x_1\cdots x_n$ to $\Omega$,
\[
  \Omega(x_1\cdots x_n),
\]
which is identical with the totality of rational functions of $x_1\cdots x_n$ with coefficients in $\Omega$.

We also introduce (following E. Steinitz) the concept of an intermediate field:
\begin{quote}
``A field $\Mfield$ lies between $\mathfrak{L}_1$ and $\mathfrak{L}_2$ if it contains $\mathfrak{L}_1$ and is contained in $\mathfrak{L}_2$;''
\end{quote}
Definition I may then also be formulated as follows:

A field of rational functions in $n$ indeterminates is an intermediate field between $\Omega$ and $\Omega(x_1\cdots x_n)$ and contains at least one function that genuinely involves all $n$ indeterminates.

Besides the number of indeterminates, systems of rational functions have a further characteristic number: the number of algebraically independent functions, or the algebraic rank, defined as follows.

\emph{Definition II: A system of rational functions has algebraic rank $\rho$ if one can specify $\rho$ functions of the system that are algebraically independent, whereas every $(\rho+1)$ functions of the system are algebraically dependent.}\footnote{$\rho$ functions $f_1(x)\cdots f_\rho(x)$ are called algebraically independent if every relation
\[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad\text{identically in }x_1\cdots x_n
\]
implies
\[
F(\lambda_1\cdots \lambda_\rho)=0\quad\text{identically in }\lambda_1\cdots \lambda_\rho.
\]
Otherwise they are called algebraically dependent.}

Systems of finitely or infinitely many rational functions in $n$ indeterminates \NFolio{6}{165}and of algebraic rank $\rho$ will be denoted by the double index
\[
  \Ssys_{n\rho}.
\]
In particular, by
\[
  \Kfield_{n\rho}
\]
we shall mean a field in $n$ indeterminates and of algebraic rank $\rho$. We have the inequality
\[
  1\leq \rho\leq n.
\]

We give a few examples of fields $\Kfield_{nn}$ and $\Kfield_{n\rho}$:

1. Fields $\Kfield_{nn}$ include the Lagrange genus domains, which may be defined as
\begin{quote}
``the totality of rational (and integral rational) functions of $x_1\cdots x_n$ that admit the permutations of a permutation group $G$ on $x_1\cdots x_n$.''
\end{quote}
They always contain the field of symmetric functions and hence also the $n$ algebraically independent elementary symmetric functions.

2. Examples of fields $\Kfield_{n\rho}$ are the projective invariant fields, formed from the totality of the rational (and integral rational) invariants of one or more ground forms.\footnote{It is useful to consider only transformations of determinant $1$; then every rational expression in arbitrarily many invariants again admits the transformation, and one indeed obtains a field. The homogeneous isobaric invariants taken by themselves do not form a field, but they do form a system $\Ssys_{n\rho}$.} Here $\rho<n$, since the number of algebraically independent invariants is always smaller than the number of coefficients.

The corresponding statement holds for invariant fields with respect to subgroups of the projective group.

\section*{\S\ 2. Lemma on algebraically dependent functions.}

The lemma of this section will show in \S\ 3 that the algebraic rank is the true characteristic number of a system. More precisely, it shows that if some of the indeterminates are successively specialized to numerical values in such a way that $\rho$ algebraically independent functions remain algebraically independent, then any function algebraically dependent on those $\rho$ functions can neither vanish identically nor become indeterminate.

Let the system
\[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\]
have algebraic rank $\rho$, where $\rho<n$, and let $h(x)$ be a rational function \NFolio{6}{166}algebraically dependent on the functions (1). By familiar theorems, the Jacobian matrix of (1) has rank $\rho$. We may therefore label the indeterminates so that
\[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\]
where $G(x)$ denotes, as usual, the common denominator of the functions (1).

\emph{Now choose the number $a$ so that the product $G(x)\cdot\Gamma(x)$ is not divisible by $(x_i-a)$}, where $i$ is one of the numbers $\rho+1,\rho+2,\ldots,n$. After setting $x_i=a$, the common denominator of the functions (1) therefore cannot vanish identically, and the $\rho$ functions
\[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\]
are likewise algebraically independent. We shall say that the substitution $x_i=a$ preserves the algebraic rank of the system (1).

Let the irreducible equation satisfied by $h(x)$ over the functions (1) be
\[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\]
where $A_0(g_1\cdots g_\rho)$ and $A_\tau(g_1\cdots g_\rho)$ do not vanish identically. To obtain from this an identity between polynomials, set
\[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\]
and observe that $H_1(x)$ and $H_2(x)$ are relatively prime because $h(x)$ is assumed to be in reduced form. By (5), equation (4) becomes
\[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\]
where the $B_k$ are homogeneous forms in $G,G_i$, and at least one of the nonnegative exponents $\sigma_k$ must be zero.

Suppose now that $H_1(x)$ were divisible by $(x_i-a)$. By (6), the expression
\[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\]
would then also be divisible by $(x_i-a)$. Divisibility of $G(x)$ is excluded by hypothesis; divisibility of $B_\tau$ would in turn imply divisibility of
\[
  A_\tau=B_\tau:G^\lambda,
\]
and hence the relation $A_\tau=0$ among the functions (3), contrary to their assumed algebraic independence. Finally, since $H_2(x)$ is relatively prime to $H_1(x)$, it \NFolio{6}{167}too cannot be divisible by $(x_i-a)$;\footnote{This last conclusion, which rests on the reduced form, would no longer be possible for a substitution $x_i=a$, $x_k=b$ even if the remaining hypotheses were preserved. The functions $H_1(x)$ and $H_2(x)$ could then vanish simultaneously, and the quotient would become indeterminate under the substitution, taking the form $\frac00$; for example,
\[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\]
under the substitution $x_3=0$, $x_4=0$.} thus the assumption that $H_1(x)$ is divisible by $(x_i-a)$ leads to a contradiction. The same argument shows that $H_2(x)$ cannot be divisible by $(x_i-a)$ either. Consequently the function $[h(x)]_{x_i=a}=k(x)$ can neither vanish identically nor become indeterminate.

The preceding argument can be applied again to the system (3) and the function $k(x)$, again put into reduced form. Continuing in this way yields the following lemma.

\emph{Lemma: Let the two systems}
\[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\]
\emph{each have algebraic rank $\rho$, where $\rho<n$, and suppose, for instance, that}
\[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\]
\emph{Choose the numbers}
\[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\]
\emph{so that the substitution}
\[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\]
\emph{does not make the product $G(x)\cdot\Gamma(x)$ vanish --- that is, so that it preserves the algebraic rank of the system (1). In the successive substitutions}
\[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\]
\emph{put each of the functions $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ into reduced form. Under these hypotheses, neither the numerator nor the denominator of $h^*(x_1\cdots x_\rho)$ can vanish identically, and the function cannot become $\frac{0}{0}$.}\footnote{For example, for the function $h(x)$ in the preceding note, successive substitution gives
\[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{\S\ 3. One-to-one mapping of systems $\Ssys_{n\rho}$ onto systems $\Ssys^*_{\rho\rho}$.}

The lemma \NFolio{6}{168}immediately gives a mapping of systems $\Ssys_{n\rho}$ onto systems $\Ssys^*_{\rho\rho}$ by replacing some of the indeterminates with numbers; the algebraic rank $\rho$ thereby emerges as the true characteristic number.

Since $\Ssys_{n\rho}$ has algebraic rank $\rho$, it contains $\rho$ algebraically independent functions,
\begin{equation}
  g_1(x),\ldots,g_\rho(x).
\tag{1}
\end{equation}
If, further, $f(x)$ denotes an arbitrary function of $\Ssys_{n\rho}$, then the system
\begin{equation}
  g_1(x),\ldots,g_\rho(x),\ f(x)
\tag{2}
\end{equation}
also has algebraic rank $\rho$; the systems (1) and (2) therefore satisfy the hypotheses of the lemma.\footnote{If necessary, the indeterminates are to be renumbered.}

Choose the numbers
\[
  a_n,\ a_{n-1},\ldots,a_{\rho+1}
\]
according to the lemma so that the substitution preserves the algebraic rank $\rho$ of the system (1) --- which can be done in arbitrarily many ways. Then, in the function defined by
\[
\begin{aligned}
 [f(x)]_{(x_n=a_n)}&=f^{(n-1)}(x),\qquad
 [f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x),\\
 [f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}&=f^*(x_1,\ldots,x_\rho),
\end{aligned}
\]
namely
\begin{equation}
  f^*(x_1,\ldots,x_\rho),
\tag{3}
\end{equation}
neither the numerator nor the denominator can vanish identically.

Now let $f(x)$ range over all the finitely or infinitely many functions of $\Ssys_{n\rho}$. Consider the system consisting of all functions (3). It has the following properties:

1. It has algebraic rank $\rho$, for it contains the functions arising from (1),
\[
  g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\]
which are algebraically independent by the choice of $a_n,a_{n-1},\ldots,a_{\rho+1}$. We shall therefore denote the system by
\begingroup\postdisplaypenalty=10000\relax\[
  \Ssys^*_{\rho\rho}.\footnotemark
\]
\footnotetext{Correspondingly, $f^*(x)$, $g^*(x)$, \ldots\ will always denote image functions, that is, functions of $x_1\cdots x_\rho$.}\endgroup

2. The correspondence $f(x)\longleftrightarrow f^*(x)$ is one-to-one without exception.

Indeed, if $f_1(x)$ and $f_2(x)$ belong to $\Ssys_{n\rho}$, then their difference
\[
  d(x)=f_1(x)-f_2(x)
\]
is also algebraically dependent on the system (1), and
\[
  d^*(x)=f_1^*(x)-f_2^*(x).
\]
Since $d(x)$ together with the system (1) satisfies the hypotheses of the lemma,
\[
  d(x)\ne0
\]
necessarily implies
\[
  d^*(x)\ne0;
\]
that is, distinct functions of $\Ssys_{n\rho}$ correspond to distinct functions of $\Ssys^*_{\rho\rho}$.

3. Every relation among functions of $\Ssys^*_{\rho\rho}$,
\[
  F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
  \quad\text{identically in }x_1\cdots x_\rho,
\]
implies, for the uniquely corresponding functions of $\Ssys_{n\rho}$,
\[
  F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
  \quad\text{identically in }x_1\cdots x_n.
\]
For \NFolio{6}{169}every rational expression in $f_1(x),f_2(x),\ldots,f_k(x)$ is likewise algebraically dependent on the system (1).

Moreover, it follows from
\begin{equation}
\begin{aligned}
 h(x)&=F\bigl(f_1(x),\ldots,f_k(x)\bigr)\quad\text{that}\\
 h^*(x)&=F\bigl(f_1^*(x),\ldots,f_k^*(x)\bigr).
\end{aligned}
\tag{4}
\end{equation}
By the lemma, therefore,
\[
  h(x)\ne0\quad\text{implies}\quad h^*(x)\ne0;
\]
q.e.d.

In summary, we obtain

\emph{Theorem I: With every system $\Ssys_{n\rho}$ of (finitely or infinitely many) rational functions one may associate --- in arbitrarily many ways --- a system $\Ssys^*_{\rho\rho}$ in one-to-one correspondence with it, so that every relation among functions of $\Ssys^*_{\rho\rho}$ is preserved in $\Ssys_{n\rho}$, and conversely. In particular, by (4), a field $\Kfield_{n\rho}$ again corresponds to a field $\Kfield^*_{\rho\rho}$.}

From Theorem I we also draw the consequence that simplifies all subsequent proofs: \emph{properties of systems $\Ssys_{n\rho}$ that are characterized by finitely or infinitely many relations among functions of the system hold for the systems $\Ssys_{n\rho}$ as soon as they hold for an image system $\Ssys^*_{\rho\rho}$.}

We shall refer to this consequence briefly as the ``transfer principle.''

\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}

The simplest example of this \NFolio{6}{170}mapping is furnished by the theory of algebraic invariants. Indeed, a linear transformation can always be used to assign numerical values to some coefficients of the ground form in such a way that every relation valid for the specialized form remains valid in general.

\section*{\S\ 4. Rational basis of the fields $\Kfield_{n\rho}$.}

Throughout the investigations that follow, which center on concepts of a basis, we make use of the ``transfer principle'' of \S\ 3. We first prove the existence of a basis for fields, but formulate the definitions in general:

\emph{Definition III: A finite set of functions of $\Ssys_{n\rho}$ is called a rational basis if every function of $\Ssys_{n\rho}$ can be expressed rationally in terms of this finite set, with coefficients in $\Omega$.}

The rational basis must contain $\rho$ algebraically independent functions, since the algebraic rank of a system derived from a rational basis is equal to the algebraic rank of the rational basis.

We first show that the proof of existence of a rational basis admits the transfer principle. Indeed, Definition III may be recast as follows:

The functions of $\Ssys_{n\rho}$
\[
  g_1(x),\ g_2(x),\ldots, g_k(x)
\]
form a rational basis if and only if the infinitely many relations
\begin{equation}
  f(x)=\gamma\bigl(g_1(x),\ldots,g_k(x)\bigr)
\tag{1}
\end{equation}
hold, where $f(x)$ ranges over all functions of $\Ssys_{n\rho}$ and $\gamma$ denotes a rational function of $k$ arguments that varies with $f$.

Thus, if the image system $\Ssys^*_{\rho\rho}$ has the rational basis
\[
  g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\]
and consequently satisfies the relations
\[
  f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr),
\]
then, by Theorem I, the relations (1) hold for $\Ssys_{n\rho}$. Thus the \emph{transfer principle for the rational basis} reads:

\emph{The existence of a rational basis for an image system $\Ssys^*_{\rho\rho}$ implies the existence of a rational basis for the original system $\Ssys_{n\rho}$.}\footnote{The transfer principle is formulated correspondingly for every basis question treated here.}

To prove the existence of a rational basis for all fields $\Kfield_{n\rho}$, we may therefore restrict ourselves to fields $\Kfield^*_{\rho\rho}$; here a direct generalization of an argument used by E. Steinitz yields the result.\footnote{E. Steinitz, Algebraische Theorie der Körper, \S\ 24, Crelle's Journal 137 (1909).}

Let
\begin{equation}
  g_1^*(x_1,\ldots,x_\rho),\ldots,
  g_\rho^*(x_1,\ldots,x_\rho)
\tag{2}
\end{equation}
be a system of $\rho$ \NFolio{6}{171}algebraically independent functions of $\Kfield^*_{\rho\rho}$. Eliminating $x_1,
\ldots,x_\rho$ yields $\rho$ relations:
\begin{equation}
\begin{aligned}
  F_1\bigl(g_1^*(x),\ldots,g_\rho^*(x),x_1\bigr)&=0,\ldots,\\
  F_\rho\bigl(g_1^*(x),\ldots,g_\rho^*(x),x_\rho\bigr)&=0,
\end{aligned}
\tag{3}
\end{equation}
where the indeterminate $x_i$ genuinely occurs in each relation $F_i=0$; otherwise, contrary to the assumption, there would be an algebraic dependence among the functions (2). The relations (3) state that
\[
  x_1,x_2,\ldots,x_\rho
\]
are algebraic elements over
\[
  \Omega\bigl(g_1^*(x),\ldots,g_\rho^*(x)\bigr).
\]
Thus the field obtained by adjoining $x_1,
\ldots,x_\rho$,
\[
  \Omega\bigl(g_1^*,\ldots,g_\rho^*;\ x_1,
  \ldots,x_\rho\bigr)=\Omega(x_1,
  \ldots,x_\rho),
\]
is a finite algebraic extension of $\Omega(g_1^*,\ldots,g_\rho^*)$. By a known theorem,\footnote{Compare, for example, Weber, Lehrbuch d. Algebra I, \S\ 144 (1st ed.) or \S\ 55 (small edition).} $\Kfield^*_{\rho\rho}$, as an intermediate field between $\Omega(g_1^*,\ldots,g_\rho^*)$ and $\Omega(x_1,
\ldots,x_\rho)$, is itself algebraic over $\Omega(g_1^*,\ldots,g_\rho^*)$, while $\Omega(x_1,
\ldots,x_\rho)$ is algebraic over $\Kfield^*_{\rho\rho}$. Thus $\Kfield^*_{\rho\rho}$ is obtained from $\Omega(g_1^*,\ldots,g_\rho^*)$ by adjoining a finite number of elements of $\Kfield^*_{\rho\rho}$, or indeed by adjoining \emph{one} suitably chosen function; that is,
\[
  \Kfield^*_{\rho\rho}
  =\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
  =\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

By the transfer principle, therefore,

\emph{Theorem II: Every field $\Kfield_{n\rho}$ possesses a rational basis of algebraic rank $\rho$; in particular, the rational basis may be chosen to contain at most $\rho+1$ functions.}

Let an arbitrary system of $\rho$ algebraically independent functions of $\Kfield_{n\rho}$ be given by $h_1(x),\ldots,h_\rho(x)$. By the method above it can be extended to a rational basis
\[
  h_1(x),\ldots,h_\rho(x);
  h_{\rho+1}(x),\ldots,h_\sigma(x).
\]
By the defining property there are relations
\[
\begin{aligned}
  h_i(x)&=\chi_i\bigl(g_1(x),\ldots,g_k(x)\bigr)
    &&(i=1,2,\ldots,\sigma),\\
  g_j(x)&=\psi_j\bigl(h_1(x),\ldots,h_\sigma(x)\bigr)
    &&(j=1,2,\ldots,k),
\end{aligned}
\]
where $\chi_i$ and $\psi_j$ denote rational functions of their arguments; that is:

Every other rational basis is obtained from any given rational basis by a birational transformation; and:

If
\[
  h_1(x)\cdots h_\rho(x)
\]
is any system of $\rho$ algebraically independent functions of $\Kfield_{n\rho}$, then $\Kfield_{n\rho}$ is a finite algebraic extension of
\[
  \Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\]

\section*{\S\ 5. Involution form and involution basis of the fields $\Kfield_{n\rho}$.}

Whereas every rational basis constructed in \S\ 4 had the disadvantage of depending on \NFolio{6}{172}the arbitrarily chosen initial functions, we now prove the existence of a \emph{rational basis uniquely determined by the field}.

By \S\ 4, $\Omega(x_1,
\ldots,x_\rho)$ is an algebraic extension --- say of degree $i$ --- of $\Kfield^*_{\rho\rho}$ and, because
\[
  \Kfield^*_{\rho\rho}(x_1,
  \ldots,x_\rho)=\Omega(x_1,
  \ldots,x_\rho),
\]
is obtained by adjoining the elements $x_1,
\ldots,x_\rho$, which are algebraic over $\Kfield^*_{\rho\rho}$. We therefore consider the polynomial $\Phi^*(z,u)$ irreducible over $\Kfield^*_{\rho\rho}$ and having the root
\[
  z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\]
and which has degree $i$ in $z$. Moreover, as the product of the factors conjugate to $[z-u(x)]$, $\Phi^*(z,u)$ is a homogeneous form of degree $i$ in $z,u_1,
\ldots,u_\rho$; its coefficient of $z^i$ is therefore an element of $\Kfield^*_{\rho\rho}$ independent of $u$. Dividing by this leading coefficient to make it $1$ uniquely determines the irreducible polynomial $\Phi^*(z,u)$. The homogeneous form so defined,
\begin{equation}
\begin{aligned}
  \Phi^*(z,u)
  &=z^i+
    \sum{}' g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1,
    \ldots,x_\rho)
    z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},\\
  &\hspace{8em}(\alpha+\alpha_1+\cdots+\alpha_\rho=i),
\end{aligned}
\tag{1}
\end{equation}
will be called the \emph{involution form}\footnote{The reason for this name emerges at the end of the section; $\sum'$ means that the summation extends over all terms except $z^i$.} of $\Kfield^*_{\rho\rho}$; from (1) one obtains
\begin{equation}
\begin{aligned}
  \Phi(z,u)
  &=z^i+
    \sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
    z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},\\
  &\hspace{8em}(\alpha+\alpha_1+\cdots+\alpha_\rho=i),
\end{aligned}
\tag{2}
\end{equation}
as an \emph{involution form} of $\Kfield_{n\rho}$.

The coefficients of the involution form $\Phi^*(z,u)$ will prove to be a rational basis of $\Kfield^*_{\rho\rho}$; that is, the relation
\begin{equation}
  \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1,
  \ldots,x_\rho)\bigr)=\Kfield^*_{\rho\rho}
  \quad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\tag{3}
\end{equation}
holds. For the proof, observe that $\Phi^*(z,u)$ \NFolio{6}{173}has coefficients in $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ and, being irreducible over $\Kfield^*_{\rho\rho}$, is certainly irreducible over this subfield. Thus $\Phi^*(z,u)$ is the irreducible equation of $u(x)$ over $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$. It follows that $\Omega(x_1,
\ldots,x_\rho)$ is an algebraic extension --- of degree $i$ --- of $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$. Since $\Kfield^*_{\rho\rho}$ lies between $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ and $\Omega(x_1,
\ldots,x_\rho)$, equality of the degrees is known to imply equality of the fields, and hence relation (3). By the transfer principle, the coefficients of $\Phi(z,u)$ correspondingly give a rational basis of $\Kfield_{n\rho}$; thus we have

\emph{Theorem III: The coefficients of the involution form constitute a rational basis determined by the field, the involution basis; for fields $\Kfield_{\rho\rho}$ this basis is uniquely determined.}\footnote{For fields $\Kfield_{n\rho}$ the involution form may depend on the mapping; uniqueness can be obtained by using a mapping with indeterminate coefficients.}

We give also an irrational interpretation of this fact, which establishes the connection with the geometric theory of involutions.

Suppose the factorization of $\Phi^*(z,u)$ into linear factors in an extension field is
\begin{equation}
\begin{aligned}
 \Phi^*(z,u)&=(z-u_1x_1-\cdots-u_\rho x_\rho)
 (z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\
 &\qquad\cdot
 (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{aligned}
\tag{4}
\end{equation}
Comparison with (1) shows that the functions
\[
  g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1,
  \ldots,x_\rho)\quad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
are precisely the elementary symmetric functions of the rows of quantities
\begin{equation}
\begin{array}{cccc}
  x_1 & x_2 & \cdots & x_\rho\\
  x_1^{(1)} & x_2^{(1)} & \cdots & x_\rho^{(1)}\\
  \vdots & & & \\
  x_1^{(i-1)} & x_2^{(i-1)} & \cdots & x_\rho^{(i-1)}.
\end{array}
\tag{5}
\end{equation}
Thus every function of $\Kfield^*_{\rho\rho}$ is a rational expression in these elementary functions and is symmetric in the rows (5); conversely, every symmetric function of the rows (5) belongs to $\Kfield^*_{\rho\rho}$.

Thus, as
\[
  f^*(x)=\frac{F^*(x)}{H^*(x)}
\]
\NFolio{6}{174}ranges over all functions of $\Kfield^*_{\rho\rho}$, the following infinite system of relations holds:
\begin{equation}
  \frac{F^*(x)}{H^*(x)}=
  \frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=
  \frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})},
\tag{6}
\end{equation}
or, collectively,
\[
  F^*(x^{(k)})H^*(x^{(l)})-
  F^*(x^{(l)})H^*(x^{(k)})=0
  \quad(k,l=0,1,\cdots,i-1),
\]
where $H^*(x^{(k)})$ does not vanish identically, and the same holds for $F^*(x^{(k)})$ [if $f^*\ne0$]; the expressions are conjugate to $H^*(x)$ and $F^*(x)$, respectively, and are formally symmetric.

Conversely, every row of quantities $\xi$ satisfying the infinitely many relations
\begin{equation}
  F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,
  \qquad H^*(\xi)\ne0,
\tag{7}
\end{equation}
must belong to the rows of quantities (5).

Indeed, let $G^*(x)$ denote the common denominator of the coefficients of $\Phi^*(z,u)$. By assumption (7), the polynomial
\[
  G^*(\xi)\cdot\Phi^*(z,u;\xi),
\]
which is also polynomial in $\xi$, does not vanish identically --- that is, the coefficients of $\Phi^*(z,u;\xi)$ do not become indeterminate --- and has the root
\[
  z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho.
\]
By (7), $\Phi^*(z,u;x)$ therefore also has the root $z=u(\xi)$; thus $\xi$ belongs to the rows of quantities (5). By (6), the corresponding assertion holds if $\xi$ satisfies a system of equations with respect to a conjugate row of quantities:
\[
  F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;
  \qquad H^*(\xi)\ne0.
\]
Thus the rows of quantities (5) are characterized as the solutions $\xi$ of the system of equations
\[
  F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;
  \qquad H^*(\xi)\ne0,
\]
where $\frac{F^*(x)}{H^*(x)}$ ranges over all functions of $\Kfield^*_{\rho\rho}$; here the row $x$ may also be replaced by any conjugate row.

Geometrically, interpreting each row $x$ as a point, this says: in a $\rho$-dimensional linear space, the solutions of (7) form $\infty^\rho$ groups of $i$ points each, in such a way that any point of a group uniquely determines that group. Such a system of point groups is called an ``\emph{involution in a linear space}.''\footnote{The excluded solutions of (7), for which $F^*(\xi)=0$ and $H^*(\xi)=0$, as well as the excluded solutions of the system of equations corresponding to the involution basis, are called fundamental points of the involution; those ``lying at infinity'' that arise upon homogenization are to be counted as well.}

Correspondingly, a field $\Kfield_{n\rho}$ \NFolio{6}{175}characterizes an involution in a linear space consisting of curves, surfaces, and so forth.

By the preceding, the degree $i$ of $\Omega(x_1,
\ldots,x_\rho)$ over $\Kfield^*_{\rho\rho}$ equals the number of solution systems of (7) satisfying the side condition $H^*(\xi)\ne0$ --- which we may call the solution systems of $\Kfield^*_{\rho\rho}$. Thus the argument used to prove the existence of the involution basis also admits the following irrational formulation:

``If $\Lsys^*$ is a subfield of $\Kfield^*_{\rho\rho}$ and every solution system of the field $\Lsys^*$ is also a solution system of $\Kfield^*_{\rho\rho}$, then $\Lsys^*$ and $\Kfield^*_{\rho\rho}$ are identical.''

By the transfer principle, the corresponding statement holds for subfields $\Lsys$ of $\Kfield_{n\rho}$.

\section*{\S\ 6. Minimal basis of the fields $\Kfield_{n\rho}$.}

This section surveys known theorems, but in an extended form made possible by the transfer principle and the existence of the rational basis.

\emph{Definition IV: A rational basis of $\Kfield_{n\rho}$ is called a minimal basis if it contains only the minimum number $\rho$ of functions, which must then be algebraically independent.}

Theorems of Lüroth, Castelnuovo, and Enriques\footnote{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc., Vol. 21, 21 Jan. 1912.} yield the following facts:

I. Every field $\Kfield_{n1}$ possesses a minimal basis: the Lüroth function of the field, uniquely determined up to a linear fractional transformation.

II. For fields $\Kfield_{n2}$, a minimal basis always exists --- and in general exists only --- if an algebraic extension of the coefficient field $\Omega$ is allowed.

III. For fields $\Kfield_{n\rho}$ ($\rho\ge3$), no minimal basis exists in general. No characterization of the special fields $\Kfield_{n\rho}$ possessing a minimal basis has yet been attempted.

We briefly outline E. Steinitz's\footnote{Loc. cit., \S\ 24.} proof of Lüroth's theorem for fields $\Kfield^*_{11}$:

Let $\Phi^*(z,u)$ be the involution form of $\Kfield^*_{11}$, and let $\psi^*(x)$ be any coefficient of $\Phi^*(z,u)$ in which the indeterminate $x$ genuinely occurs. The degree of $\Omega(x)$ over $\Omega(\psi^*(x))$ proves to equal the degree of $\Omega(x)$ over $\Kfield^*_{11}$, from \NFolio{6}{176}which equality of the fields follows. Moreover, if $\Omega(\chi^*(x))=\Omega(\psi^*(x))$, then the mutual rational dependence of $\chi^*(x)$ and $\psi^*(x)$ implies that the two functions are related by a linear fractional transformation.

By the transfer principle, Lüroth's theorem therefore also admits the formulation:

\emph{The minimal basis of a field $\Kfield_{n1}$ consists of any function of the involution basis; any two functions of the involution basis of $\Kfield_{n1}$ are related by a linear fractional transformation.}

G. Castelnuovo proves Fact II by means of the geometric theory of involutions for fields $\Kfield^*_{22}$ derived from a rational basis of three functions. Since the transfer principle remains valid under a finite algebraic extension of the coefficient field $\Omega$, the existence of the rational basis makes this a proof for all fields $\Kfield_{n2}$.

Regarding III, it should be noted that Enriques constructs a nonrational involution in three-dimensional space; that is, a field $\Kfield_{33}$ possessing no minimal basis.

\section*{\S\ 7. Arbitrary system $\Ssys_{n\rho}$, linear family $\Lsys_{n\rho}$, and integral domain $\Jdom_{n\rho}$ of rational functions. Existence of the rational basis.}

From the existence of a rational basis for the fields $\Kfield_{n\rho}$ we shall now deduce the existence of a rational basis for arbitrary systems of rational functions and polynomials. We arrange these systems in the order in which they arise successively from one another through the elementary operations of addition, multiplication, and division.

I. As always, let $\Ssys_{n\rho}$ denote an arbitrary system of rational functions (or polynomials) in $n$ indeterminates and of algebraic rank $\rho$. The elements of $\Omega$ are counted as belonging to the system.

II. The system $\Lsys_{n\rho}$ is called a \emph{linear family} if it satisfies the conditions:

1. Together with $f(x)$, $\Lsys_{n\rho}$ always contains $c\cdot f(x)$, where $c$ is an arbitrary element of $\Omega$;

2. Together with $f(x)$ and $g(x)$, $\Lsys_{n\rho}$ always contains $f(x)+g(x)$.

III. The linear family $\Jdom_{n\rho}$ is called an \emph{integral domain} under the further condition:

3. Together with $f(x)$ and $g(x)$, $\Jdom_{n\rho}$ always contains $f(x)\cdot g(x)$.

IV. The integral domain $\Kfield_{n\rho}$ is called a \emph{field} under the further condition:

4. Together with $f(x)$ and $g(x)$ --- where $g(x)\ne0$ --- $\Kfield_{n\rho}$ always contains the quotient $f(x):g(x)$.

Conditions 1 through 4 are those stated for fields in \S\ 1.\footnote{$f(x)$ and $g(x)$ may also have degree zero, that is, they may be elements of $\Omega$.}

These \NFolio{6}{177}domains are now to be derived successively from one another.

a) An arbitrary system $\Ssys_{n\rho}$ is extended to a linear family $\Lsys_{n\rho}$ by requiring that:

$\Lsys_{n\rho}$ contains, in addition to $\Ssys_{n\rho}$, all and only those functions $h(x)$ that can be expressed linearly, with coefficients in $\Omega$, in terms of finitely many functions of $\Ssys_{n\rho}$:
\[
  h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\]
where $f_1(x)\cdots f_k(x)$ range over all functions of $\Ssys_{n\rho}$, and $c_1,
\ldots,c_k$ over all elements of $\Omega$.

For adjoining rational expressions in functions of a system preserves its algebraic rank. The system $\Lsys_{n\rho}$ satisfies conditions 1 and 2 and is therefore a linear family. Moreover, by 1 and 2 every linear family containing $\Ssys_{n\rho}$ also contains $\Lsys_{n\rho}$; hence $\Lsys_{n\rho}$ is the smallest linear family containing $\Ssys_{n\rho}$.

b) Correspondingly, the smallest integral domain $\Jdom_{n\rho}$ containing a linear family $\Lsys_{n\rho}$ is obtained by requiring that:

$\Jdom_{n\rho}$ contains, in addition to $\Lsys_{n\rho}$, all and only those functions $h(x)$ that can be expressed as a \emph{polynomial expression} --- with coefficients in $\Omega$ --- in finitely many functions $f_1(x),\ldots,f_k(x)$ of $\Lsys_{n\rho}$, where $f_1(x),\ldots,f_k(x)$ range over all functions of $\Lsys_{n\rho}$.

c) Finally, the smallest field $\Kfield_{n\rho}$ containing an integral domain $\Jdom_{n\rho}$ is obtained by requiring that $\Kfield_{n\rho}$ contain, in addition to $\Jdom_{n\rho}$, all and only those functions $h(x)$ that can be expressed as quotients of two functions of $\Jdom_{n\rho}$.

Combining the three extensions into a single step gives:

\emph{Every system $\Ssys_{n\rho}$ can be extended to a smallest field $\Kfield_{n\rho}$ containing it by requiring that:}

\emph{$\Kfield_{n\rho}$ contains, in addition to $\Ssys_{n\rho}$, all and only those functions $h(x)$ that can be expressed as rational expressions --- with coefficients in $\Omega$ --- in finitely many functions $f_1(x),\ldots,f_k(x)$ of $\Ssys_{n\rho}$, where $f_1(x),\ldots,f_k(x)$ range over all functions of $\Ssys_{n\rho}$.}

The existence of a rational basis for arbitrary domains follows immediately \NFolio{6}{178}from this fact:

Let $\Kfield_{n\rho}$ be the smallest field containing $\Ssys_{n\rho}$, and let a rational basis of $\Kfield_{n\rho}$ be given by
\begin{equation}
  h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\tag{1}
\end{equation}
By the definition of $\Kfield_{n\rho}$, there are relations
\begin{equation}
\begin{aligned}
 h_1(x)&=\gamma_1\bigl(g_1(x),\ldots,g_\lambda(x)\bigr);\ldots;\\
 h_\sigma(x)&=\gamma_\sigma\bigl(g_\mu(x),\ldots,g_\nu(x)\bigr),
\end{aligned}
\tag{2}
\end{equation}
where $\gamma_1,
\ldots,\gamma_\sigma$ are rational functions of their arguments, and
\begin{equation}
  g_1(x),\ldots,g_\lambda(x),\ldots,
  g_\mu(x),\ldots,g_\nu(x)
\tag{3}
\end{equation}
all belong to $\Ssys_{n\rho}$. By the relations (2), the functions (3), as well as those in (1), form a rational basis of $\Kfield_{n\rho}$; because the functions (3) belong to $\Ssys_{n\rho}$, they are at the same time a rational basis of $\Ssys_{n\rho}$. We therefore have

\emph{Theorem IV: Every system $\Ssys_{n\rho}$ of rational functions (or polynomials) possesses a rational basis of algebraic rank $\rho$ consisting of finitely many functions of the system.}

Now suppose in particular that $\Lsys_{n\rho}$ is a linear family and that
\begin{equation}
  g_1(x),\ldots,g_\rho(x),\ g_{\rho+1}(x),\ldots,g_\nu(x)
\tag{4}
\end{equation}
is a rational basis of $\Lsys_{n\rho}$. Suppose, for instance, that
\[
  g_1(x)\cdots g_\rho(x)
\]
are algebraically independent. If one then sets
\[
  g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\]
then the $c_i$ can be chosen as elements of $\Omega$ in such a way that
\begin{equation}
  g_1(x),\ldots,g_\rho(x),\ g(x)
\tag{5}
\end{equation}
is a rational basis of the smallest field $\Kfield_{n\rho}$ containing $\Lsys_{n\rho}$. But because $\Lsys_{n\rho}$ is a linear family, $g(x)$ belongs to $\Lsys_{n\rho}$, and (5) is a rational basis of $\Lsys_{n\rho}$; that is,

\emph{Theorem V: A rational basis of every linear family $\Lsys_{n\rho}$ of rational functions (or polynomials) --- and hence, in particular, a rational basis of every integral domain $\Jdom_{n\rho}$ and every field $\Kfield_{n\rho}$ --- may be chosen to contain at most $\rho+1$ functions (and at least $\rho$).}

The bound found in \S\ 4 on the number of functions in a rational basis of a field therefore rests on the fact that a field is a linear family, whereas the restriction to $\rho$ functions when a minimal basis exists uses all the defining conditions of a field.

It should also be noted that, by \S\ 3 (4), all characteristic properties of the systems and of the smallest systems containing them are preserved under the mapping.

\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\eps}{\varepsilon}

\section*{\S\ 8. Involution basis of the integral domains $\Jdom_{n\rho}$ consisting of polynomials.}

In \NFolio{6}{179}the following sections we consider systems $\Ssys_{n\rho}$ whose elements are polynomials; first, integral domains $\Jdom_{n\rho}$ consisting of polynomials. For these domains $\Jdom_{n\rho}$ we shall first establish the notions of divisibility.

Let $F(x),G(x)$ be two polynomials of $\Jdom_{n\rho}$, and let $L(x)$ be a common divisor of these polynomials, so that
\[
  F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\]
$L(x)$ is called a \emph{common divisor in $\Jdom_{n\rho}$} if and only if all three polynomials $L(x),F_1(x),G_1(x)$ belong to $\Jdom_{n\rho}$.

Two polynomials of $\Jdom_{n\rho}$ are called \emph{relatively prime in $\Jdom_{n\rho}$} if they have no common divisor in $\Jdom_{n\rho}$.

Let $\Kfield_{n\rho}$ be the smallest field containing $\Jdom_{n\rho}$. It follows from the definition that every function of $\Kfield_{n\rho}$ has a representation
\[
  f(x)=F_1(x):F_2(x),
\]
where $F_1(x),F_2(x)$ belong to $\Jdom_{n\rho}$ and are relatively prime in $\Jdom_{n\rho}$. Correspondingly, several functions of $\Kfield_{n\rho}$ can be brought to a common denominator in $\Jdom_{n\rho}$:
\[
  f_1(x)=\frac{F_1(x)}{F(x)},\ldots,
  f_k(x)=\frac{F_k(x)}{F(x)}.
\]
$F(x)$ is called \emph{a least common denominator in $\Jdom_{n\rho}$} if and only if the polynomials of $\Jdom_{n\rho}$
\(
  F(x),F_1(x),\ldots,F_k(x),
\)
are relatively prime in $\Jdom_{n\rho}$.

Such a representation may be possible in different ways, since the laws of unique factorization into irreducible polynomials do not hold in $\Jdom_{n\rho}$ in general.

We now investigate the significance of the involution basis of $\Kfield_{n\rho}$ for $\Jdom_{n\rho}$ by extending the notions of involution form and involution basis to integral domains. Let
\[
  \Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
be an involution form of $\Kfield_{n\rho}$, and let $G(x)$ be a least common denominator in $\Jdom_{n\rho}$ of the coefficients of $\Phi(z,u)$. Multiplication by $G(x)$ transforms $\Phi(z,u)$ into a form $\Psi(z,u)$ whose coefficients are polynomials of $\Jdom_{n\rho}$ and are relatively prime in $\Jdom_{n\rho}$:
\[
  G(x)\cdot\Phi(z,u)=\Psi(z,u)
  =G(x)z^i+
  \sum{}' G_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\]

\emph{Every form $\Psi(z,u)$ obtained from an involution form $\Phi(z,u)$ of $\Kfield_{n\rho}$ by multiplication by a polynomial of $\Jdom_{n\rho}$, in such a way that the coefficients of $\Psi(z,u)$ are polynomials of $\Jdom_{n\rho}$ and are relatively prime in $\Jdom_{n\rho}$, will be called an involution form of $\Jdom_{n\rho}$; the coefficients of $\Psi(z,u)$ will be called a corresponding involution basis.}

It is immediately clear \NFolio{6}{180}from the significance of the involution basis of $\Kfield_{n\rho}$ that every involution basis of $\Jdom_{n\rho}$ is also a rational basis. For the further investigation, consider an image domain $\Jdom^*_{\rho\rho}$ for whose smallest containing field $\Kfield^*_{\rho\rho}$ the irreducible equation having the root
\[
  z=u_1x_1+\cdots+u_\rho x_\rho
\]
is $\Phi^*(z,u)=0$.

By \S\ 5, the coefficients of
\[
  \Phi^*(z,u)=z^i+\sum{}' g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
are the elementary symmetric functions of the rows of quantities conjugate over $\Kfield^*_{\rho\rho}$,
\[
  x,\ x^{(1)}\cdots x^{(i-1)}.
\]
Let $F^*(x)$ be any polynomial of $\Kfield^*_{\rho\rho}$. Since
\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+
  \cdots+F^*(x^{(i-1)})\Bigr),
\]
it follows that $F^*(x)$ is a polynomial symmetric function of these rows of quantities and can consequently be expressed as a polynomial in the elementary symmetric functions, that is, in the functions
\[
  g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x).
\]
If now
\[
  G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)
  =G^*(x)z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
is an involution form of $\Jdom^*_{\rho\rho}$, then every polynomial of $\Kfield^*_{\rho\rho}$, and in particular every polynomial of $\Jdom^*_{\rho\rho}$, is a polynomial expression in the quotients
\[
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\]

Taking the transfer principle into account, we obtain

\emph{Theorem VI: Every integral domain of polynomials $\Jdom_{n\rho}$ possesses at least one distinguished rational basis, the involution basis, such that in the rational representation of all polynomials of $\Jdom_{n\rho}$ in terms of the functions of the involution basis, only powers of one fixed function (the leading coefficient of the corresponding involution form) occur in the denominator.}

\section*{\protect\NFolio{6}{181}\S\ 9. Relatively integral domains $\Gdom_{n\rho}$ consisting of polynomials.}

In what follows we consider special integral domains of polynomials that form an intermediate stage between integral domains and fields.

An integral domain of polynomials $\Gdom_{n\rho}$ is called a ``relatively integral domain'' if it satisfies the condition:

\emph{4a) Together with $F(x)$ and $G(x)$ --- where $G(x)\ne0$ --- $\Gdom_{n\rho}$ contains the quotient $F(x):G(x)$ if and only if this quotient is polynomial in the indeterminates, that is, is a polynomial.}

We first establish that relatively integral domains are precisely the totalities of polynomials in rational function fields $\Kfield_{n\sigma}$ ($\sigma\ge \rho$).

Let $\Kfield_{n\rho}$ be the smallest field containing $\Gdom_{n\rho}$. Every function $f(x)$ of $\Kfield_{n\rho}$ can be represented as the quotient of two polynomials of $\Gdom_{n\rho}$:
\[
  f(x)=F_1(x):F_2(x),
\]
where polynomials of degree zero are also allowed. Whenever $f(x)$ is a polynomial, it belongs to $\Gdom_{n\rho}$ by condition 4a); and since $\Gdom_{n\rho}$ cannot contain any other polynomials, \emph{every relatively integral domain $\Gdom_{n\rho}$ is identical with the totality of the polynomials in the smallest field containing it.}

Conversely, let $\Kfield_{n\sigma}$ be any field of rational functions (thus not necessarily the smallest field containing a given system), and let $\Jdom$ be the totality of the polynomials contained in $\Kfield_{n\sigma}$. The system $\Jdom$ satisfies conditions 1, 2, and 3 for an integral domain as well as condition 4a), and is therefore a relatively integral domain; that is, \emph{the totality of the polynomials contained in a field $\Kfield_{n\sigma}$ forms a relatively integral domain $\Gdom_{n\rho}$ ($\rho\le\sigma$).}\footnote{One may also have $\rho=0$; that is, the totality of the polynomials in $\Kfield_{n\sigma}$ may consist of elements of the coefficient field $\Omega$.}

We further show that relatively integral domains are identical with Hilbert's ``integral domains of relatively integral functions.''\footnote{D. Hilbert: Mathematische Probleme. Lecture, Paris 1900. Problem 14 (Göttinger Nachrichten 1900).}

Let
\begin{equation}
  G_1(x),\ldots,G_k(x)
\tag{1}
\end{equation}
be a rational basis of $\Gdom_{n\rho}$. By conditions 1, 2, 3, and 4a), every rational expression in the polynomials (1) that is polynomial in the indeterminates belongs to $\Gdom_{n\rho}$. Conversely, by the definition of a rational basis, every polynomial of $\Gdom_{n\rho}$ \NFolio{6}{182}can be expressed rationally in terms of the polynomials (1); hence $\Gdom_{n\rho}$ is \emph{identical with the totality of those rational expressions in the polynomials (1) that are polynomial in the indeterminates.} This is Hilbert's definition, which starts from a particular rational basis, whereas our definition uses only abstract properties of the domain.

For relatively integral domains, the definition of a common divisor given in \S\ 8 for general integral domains takes a simpler form:

Let $F(x),G(x)$ be two polynomials of $\Gdom_{n\rho}$ and let $L(x)$ be a common divisor of these polynomials. Then $L(x)$ is called a \emph{common divisor in $\Gdom_{n\rho}$} if and only if $L(x)$ belongs to $\Gdom_{n\rho}$.

For then the membership of the quotients $F(x):L(x)$ and $G(x):L(x)$ follows from condition 4a).

Another essential property of relatively integral domains is that the notion of being ``algebraically integral over $\Gdom_{n\rho}$'' can be defined by means of an arbitrary equation, just as is familiar for algebraic number fields or for the field $\Omega(x_1,
\ldots,x_n)$.

\emph{Definition V: A quantity $\xi$ is called algebraically integral over $\Gdom_{n\rho}$ --- or relatively algebraically integral --- if it satisfies an equation whose leading coefficient is $1$ and whose remaining coefficients are polynomials of $\Gdom_{n\rho}$.}

Suppose, for instance, that the relatively algebraically integral quantity $\xi$ satisfies the equation
\[
  L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0.
\]
$L(z)$ is divisible by the polynomial irreducible over the smallest containing field $\Kfield_{n\rho}$,
\[
  M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x).
\]
By the familiar extension of Gauss's theorem,\footnote{Compare, for instance, J. König: Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, B.~G. Teubner, 1903), Kap. IX, \S\ 2, or Weber (small edition), \S\ 20.} this divisibility implies that the rational functions $H_1(x)\cdots H_\mu(x)$ are polynomials of $\Kfield_{n\rho}$ and therefore belong to $\Gdom_{n\rho}$. The relatively algebraically integral quantity $\xi$ is thus characterized by its irreducible equation. In particular, every polynomial $F(x)$ of $\Gdom_{n\rho}$ is algebraically integral over $\Gdom_{n\rho}$, since it satisfies the equation $z-F(x)=0$.

It should further be mentioned that, for an integral domain $\Jdom_{n\rho}$ of polynomials, the smallest relatively integral domain $\Gdom_{n\rho}$ containing it is defined, in analogy with the smallest containing field, by the requirement:

$\Gdom_{n\rho}$ contains, in addition to $\Jdom_{n\rho}$, all and only those polynomials $H(x)$ that can be represented as quotients of two polynomials of $\Jdom_{n\rho}$.

This definition further implies that every involution form and \NFolio{6}{183}involution basis of $\Jdom_{n\rho}$ gives rise to a corresponding one of $\Gdom_{n\rho}$ by removing, at most, a common divisor in $\Gdom_{n\rho}$ of all the polynomials in the basis.

For $\Jdom_{n\rho}$ and $\Gdom_{n\rho}$ possess the same smallest containing field $\Kfield_{n\rho}$; and every involution form of $\Jdom_{n\rho}$ is obtained from an involution form of $\Kfield_{n\rho}$ by multiplication by a polynomial of $\Jdom_{n\rho}$. Its coefficients therefore belong to $\Gdom_{n\rho}$, although they may have a common divisor in $\Gdom_{n\rho}$.\footnote{For example, for the integral domain $\Jdom_{22}$ consisting of all polynomial expressions in $x_1^2$ and $x_1x_2$, one obtains the involution form
\[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\]
Since $x_1^2$ belongs to $\Jdom_{22}$, and hence also to the smallest relatively integral domain $\Gdom_{22}$ containing it, it is a common divisor in $\Gdom_{22}$; the resulting involution form of $\Gdom_{22}$ is
\[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

Finally, it should be noted that the \emph{image domain} of a relatively integral domain $\Gdom_{n\rho}$, which by \S\ 7 is again an integral domain $\Jdom^*_{\rho\rho}$ of polynomials, need not itself be relatively integral. Indeed, if $F(x)$ and $G(x)$ are two polynomials of $\Gdom_{n\rho}$ whose quotient is not a polynomial and consequently does not belong to $\Gdom_{n\rho}$, then the quotient $F^*(x):G^*(x)$ likewise does not belong to $\Jdom^*_{\rho\rho}$. Yet this quotient, obtained by specializing some of the indeterminates, may very well be a polynomial; condition 4a) then fails for $\Jdom^*_{\rho\rho}$.\footnote{For example, let $\Gdom_{32}$ consist of all polynomials that are rational expressions in $F=x_1^2x_2$ and $G=x_1^2(1+x_3)$. The admissible specialization $x_3=0$ gives $F^*:G^*=x_2$, whereas $F:G$ is not a polynomial. Thus $\Jdom^*_{22}$ is not a relatively integral domain.}

\section*{\S\ 10. Relatively integral domains of the first kind and their integrity basis.}

The notion of ``relative algebraic integrality'' introduced in \S\ 9 (Definition V) makes it possible to specify a class of relatively integral domains that are finite integral domains, and thus to answer affirmatively, at least for this class, a question raised by D. Hilbert (Mathematical Problems, Problem 14). We give

\emph{Definition VI: A finite set of polynomials of $\Ssys_{n\rho}$ is called an integrity basis if every polynomial of $\Ssys_{n\rho}$ can be expressed as a polynomial in this finite set, with coefficients in $\Omega$. An integral domain of polynomials that possesses an integrity basis is called a finite integral domain.}

We call the class of relatively integral domains under consideration, for which the involution basis will prove to be an integrity basis, relatively integral domains of the first kind, in accordance with

\emph{Definition VII: A relatively integral domain $\Gdom_{n\rho}$ is called of the first kind if it has a relatively integral image domain $\Gdom^*_{\rho\rho}$ such that every polynomial in $x_1,
\ldots,x_\rho$ (with coefficients from $\Omega$) is algebraically integral over $\Gdom^*_{\rho\rho}$.}

By this \NFolio{6}{184}definition, the indeterminates $x_1,
\ldots,x_\rho$, and consequently also the linear form $u(x)=u_1x_1+\cdots+u_\rho x_\rho$, are algebraically integral over $\Gdom^*_{\rho\rho}$. The irreducible polynomial having the root $z=u(x)$ --- the involution form of the smallest containing field $\Kfield^*_{\rho\rho}$ --- therefore has leading coefficient $1$ and all its other coefficients are polynomials of $\Gdom^*_{\rho\rho}$. It is thus simultaneously an involution form of $\Gdom^*_{\rho\rho}$, and no other involution form can exist in $\Gdom^*_{\rho\rho}$. By the transfer principle, $\Gdom_{n\rho}$ likewise possesses an involution form whose leading coefficient is $1$; and because, by Theorem VI, only this leading coefficient enters the denominator when all polynomials of $\Gdom_{n\rho}$ are rationally represented in terms of the corresponding involution basis, the involution basis is an integrity basis. Thus:

\emph{Theorem VII. Every relatively integral domain of the first kind is a finite integral domain; its integrity basis is the involution basis obtained from the characterizing image domain. In particular, the integrity basis of a relatively integral domain of the first kind $\Gdom_{\rho\rho}$ is its uniquely determined involution basis.}

We add a criterion for relatively integral domains of the first kind. Let $\Gdom_{n\rho}$ be of the first kind, with an integrity basis
\begin{equation}
  F_1(x),F_2(x),\ldots,F_k(x).
\tag{1}
\end{equation}
Then, by a lemma of Hilbert,\footnote{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), \S\ 1. The lemma stated there only for homogeneous polynomials holds equally for inhomogeneous ones.} there exist $\rho$ algebraically independent polynomials of $\Gdom_{n\rho}$,
\begin{equation}
  G_1(x),G_2(x),\ldots,G_\rho(x),
\tag{2}
\end{equation}
such that the polynomials (1), and hence every polynomial of $\Gdom_{n\rho}$, are algebraically integral over the polynomials (2). The same holds for every polynomial of the image domain $\Gdom^*_{\rho\rho}$ with respect to the corresponding polynomials
\begin{equation}
  G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\tag{3}
\end{equation}

By Definition VII, therefore, every polynomial in $x_1,
\ldots,x_\rho$ is also algebraically integral over the polynomials (3).

Conversely, suppose that an image domain $\Jdom^*_{\rho\rho}$ of an arbitrary relatively integral \NFolio{6}{185}domain $\Gdom_{n\rho}$ contains $\rho$ polynomials (3) over which every polynomial in $x_1,
\ldots,x_\rho$ is algebraically integral. We shall show that $\Jdom^*_{\rho\rho}$ is then a relatively integral domain $\Gdom^*_{\rho\rho}$, and moreover that $\Gdom^*_{\rho\rho}$, and consequently $\Gdom_{n\rho}$, are of the first kind.

Indeed, let $F^*(x)$ be a polynomial of the smallest field $\Kfield^*_{\rho\rho}$ containing $\Jdom^*_{\rho\rho}$. By assumption, it is algebraically integral over the polynomials (3). The corresponding function of $\Kfield_{n\rho}$ is then algebraically integral over $\rho$ polynomials of $\Gdom_{n\rho}$; it is therefore a polynomial $F(x)$ and belongs to $\Gdom_{n\rho}$, so $F^*(x)$ belongs to $\Jdom^*_{\rho\rho}$. Thus the image domain $\Jdom^*_{\rho\rho}$ contains every polynomial of $\Kfield^*_{\rho\rho}$ and is a relatively integral domain $\Gdom^*_{\rho\rho}$. Under the hypothesis, Definitions V and VII now imply immediately that $\Gdom^*_{\rho\rho}$, and hence also $\Gdom_{n\rho}$, are of the first kind; that is:

\emph{The relatively integral domains of the first kind $\Gdom_{n\rho}$ are characterized by the existence, in an image domain $\Jdom^*_{\rho\rho}$, of $\rho$ polynomials over which every polynomial in $x_1,
\ldots,x_\rho$ is algebraically integral. This hypothesis itself makes the image domain relatively integral.}\footnote{For example, in the domain $\Gdom_{32}$ mentioned in the closing remark to \S\ 9, the admissible specialization $x_1=1$ gives the two polynomials $F^*=x_2$, $G^*=1+x_3$, over which every polynomial in $x_2,x_3$ is algebraically integral. Thus $\Gdom_{32}$ is of the first kind, with $F(x)$ and $G(x)$ as an integrity basis.}

\section*{\S\ 11. Lemma on algebraically integral dependence.}

We now give a criterion for every polynomial in $x_1,
\ldots,x_\rho$ to be algebraically integral over $\rho$ polynomials in $x_1,
\ldots,x_\rho$,
\begin{equation}
  G_1^*(x),\ldots,G_\rho^*(x).
\tag{1}
\end{equation}

If the polynomials (1) are homogeneous forms, then at every particular system of values for which (1) vanish, all forms algebraically integral over them vanish simultaneously; hence, in particular, so do $x_1,
\ldots,x_\rho$.

The forms (1) can therefore vanish for no system of values other than
\[
  x_1=0,
  \ldots,
  x_\rho=0;
\]
their resultant must be nonzero.

Conversely, \NFolio{6}{186}this condition is also sufficient and extends to inhomogeneous polynomials by the following

\emph{Lemma: A sufficient condition for every polynomial in $x_1,
\ldots,x_\rho$ to be algebraically integral over $\rho$ polynomials in $x_1,
\ldots,x_\rho$}
\[
  \tag{1} G_1^*(x),\ldots,G_\rho^*(x)
\]
\emph{is the nonvanishing of the resultant, taken with respect to $x_1,
\ldots,x_\rho$, of the highest-degree homogeneous parts}
\[
  H_1^*(x),\ldots,H_\rho^*(x)
\]
\emph{of the polynomials (1):}
\begin{equation}
  R_0=\left[
  \begin{array}{ccc}
    H_1^*&\cdots&H_\rho^*\\
    x_1&\cdots&x_\rho
  \end{array}
  \right]\ne0.
\tag{2}
\end{equation}
\emph{For homogeneous forms (1), condition (2) is necessary.}\footnote{For the theory of resultants, compare F. Mertens, Zur Theorie der Elimination (Parts I and II), Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. Abt. IIa, Bd. 108 (1899). Partly reproduced in J. König, Theorie d. algebr. Größen, Kap. VI.}

For the proof, form the polynomials
\begin{equation}
\begin{gathered}
  \bar G_1^*(x)=G_1^*(x)-\lambda_1,
  \ldots,
  \bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
  \bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\tag{3}
\end{equation}
where $\lambda_1,
\ldots,\lambda_\rho,\mu$ are indeterminates and $\Phi^*(x)$ is an arbitrary polynomial in $x_1,
\ldots,x_\rho$. Let the resultant of the polynomials (3) with respect to $x_1,
\ldots,x_\rho,1$\footnote{That is, the homogeneous resultant with respect to $x_1,
\ldots,x_\rho,x_0$, after homogenizing the polynomials (3) by means of an additional indeterminate $x_0$ so that their degree in the $x$ is preserved.} be
\begin{equation}
  R(\lambda,\mu)=\left[
  \begin{array}{cccc}
   \bar G_1^*&\cdots&\bar G_\rho^*&\bar\Phi^*\\
   x_1&\cdots&x_\rho&1
  \end{array}
  \right];
\tag{4}
\end{equation}
it is a polynomial in $\lambda_1,
\ldots,\lambda_\rho,
\mu$. According to F. Mertens, the leading coefficient in the expansion of (4) in powers of $\mu$ can be given explicitly;\footnote{Loc. cit., \S\ 3 (proof of Theorem I), and explicitly \S\ 6 (determination of the totality of all terms of the resultant $R$ that contain a given power product $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ as a factor). In our case one sets $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, and $a_{\sigma\sigma}=(-\mu)$. Reproduced in König, Kap. VI, \S\ 9.} one obtains
\begin{equation}
  (-1)^\tau R(\lambda,\mu)
  =R_0^\sigma\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\tag{5}
\end{equation}
where $A_1(\lambda),\ldots,A_\tau(\lambda)$ are polynomials with integer coefficients in $\lambda_1,
\ldots,\lambda_\rho$ and in the coefficients of the polynomials (3). This expansion first shows that, under assumption (2), $R_0\ne0$, the polynomial $R(\lambda,
\mu)$ cannot vanish identically either. The identity in $x_1,
\ldots,x_\rho,
\lambda_1,
\ldots,
\lambda_\rho,
\mu$,
\[
  R(\lambda,
\mu)\equiv 0\pmod{\bar G_1^*(x),\ldots,
\bar G_\rho^*(x),\bar\Phi^*(x)},
\]
is transformed, under the substitution
\[
  \lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x),
\]
into
\begin{equation}
\begin{aligned}
  R(G_i^*(x),\Phi^*(x))
  &=R_0^\sigma\cdot\Phi^{*\tau}(x)
    +A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots \\
  &\qquad +A_\tau(G_i(x))=0,
\end{aligned}
\tag{6}
\end{equation}
and this proves the lemma, since $R_0$ is, by assumption, an element of $\Omega$.

\section*{\S\ 12. The integrity basis of regular systems $\Ssys_{n\rho}$ consisting of polynomials.}

The \NFolio{6}{187}lemma of \S\ 11, together with the conclusion of \S\ 10, immediately yields the following fact:

\emph{If an image domain $\Jdom^*_{\rho\rho}$ of $\Gdom_{n\rho}$ contains $\rho$ polynomials such that the homogeneous resultant of their highest-degree homogeneous parts does not vanish identically --- $R_0\ne0$ --- then $\Gdom_{n\rho}$ is of the first kind and consequently is a finite integral domain, with the involution basis as its integrity basis.}

By means of the lemma, the condition $R_0\ne0$ now permits a second proof of the existence of an integrity basis, essentially due to D. Hilbert;\footnote{Über die vollen Invariantensysteme, \S\ 2. Hilbert, assuming the existence of the integrity basis of the invariant field as established by other means, is concerned only with interpreting this basis through Kronecker's fundamental system of the algebraically integral quantities of a field.} although this proof does not identify the involution basis as such, it applies uniformly to every system $\Ssys_{n\rho}$ having the stated property.

Indeed, let the $\rho$ polynomials of $\Ssys^*_{\rho\rho}$ for which $R_0\ne0$, and which are consequently algebraically independent, be
\begin{equation}
  G_1^*(x),\ldots,G_\rho^*(x).
\tag{1}
\end{equation}
By the lemma, every polynomial in $x_1,
\ldots,x_\rho$, and hence in particular every polynomial of the smallest field $\Kfield^*_{\rho\rho}$ containing $\Ssys^*_{\rho\rho}$, is algebraically integral over the polynomials (1). Let the corresponding polynomials in $\Ssys_{n\rho}$ be
\begin{equation}
  G_1(x),\ldots,G_\rho(x),
\tag{2}
\end{equation}
Then, by the transfer principle, every polynomial of the smallest field $\Kfield_{n\rho}$ containing $\Ssys_{n\rho}$, and hence in particular every polynomial of $\Ssys_{n\rho}$, is algebraically integral over the polynomials (2). Conversely, every function of $\Kfield_{n\rho}$ that is algebraically integral over the polynomials (2) is a polynomial. Thus, regarding $\Kfield_{n\rho}$ by \S\ 4 as an algebraic extension of $\Omega(G_1,
\ldots,G_\rho)$, the totality of the polynomials in $\Kfield_{n\rho}$ --- the relatively integral domain $\Gdom_{n\rho}$ --- is identical with the algebraically \NFolio{6}{188}integral elements of this field. Let $G(x)$ be a polynomial of $\Kfield_{n\rho}$ that completes (2) to a rational basis, and let $D(x)$ be the discriminant of the irreducible equation of degree $k$ satisfied by $G(x)$ over $\Omega(G_1,
\ldots,G_\rho)$. Then every polynomial in $\Kfield_{n\rho}$, and in particular every polynomial $F(x)$ of $\Ssys_{n\rho}$, admits, as an algebraically integral element, the representation
\begin{equation}
  F(x)=\frac{\Gamma_1(G_i)G(x)^{k-1}+\Gamma_2(G_i)G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\tag{3}
\end{equation}

Now let $F(x)$ range over all polynomials of $\Ssys_{n\rho}$. Applying Hilbert's Theorem I on the module basis (Math. Ann. 36) to the system formed from the corresponding functions
\(
  v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)
\)
shows that there are finitely many polynomials of $\Ssys_{n\rho}$,
\begin{equation}
  F_1(x),F_2(x),\ldots,F_\lambda(x),
\tag{4}
\end{equation}
such that every polynomial of $\Ssys_{n\rho}$ admits a representation
\begin{equation}
  F(x)=A_1(G_i)F_1(x)+A_2(G_i)F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\tag{5}
\end{equation}
where $A_1,
\ldots,A_\lambda$ are polynomials in the $G_i(x)$. Thus the polynomials (2) and (4) form an integrity basis of $\Ssys_{n\rho}$; that is:

\emph{Theorem VIII: If an image system $\Ssys^*_{\rho\rho}$ of a system of polynomials $\Ssys_{n\rho}$ contains $\rho$ polynomials such that the resultant of their highest-degree homogeneous parts does not vanish identically --- $R_0\ne0$ --- then $\Ssys_{n\rho}$ possesses an integrity basis.}

This theorem admits a slight generalization. It is enough that the $\rho$ polynomials (1) for which $R_0\ne0$ belong to the smallest integral domain $\Jdom^*_{\rho\rho}$ containing $\Ssys^*_{\rho\rho}$. Indeed, the arguments leading to Theorem VIII show that representation (5) still holds. By definition, however, every polynomial $L(x)$ of the smallest integral domain $\Jdom_{n\rho}$ containing $\Ssys_{n\rho}$ can be expressed as a polynomial in finitely many polynomials of $\Ssys_{n\rho}$ --- which may vary with $L(x)$; hence there are $\sigma$ polynomials of $\Ssys_{n\rho}$,
\begin{equation}
  K_1(x),K_2(x),\ldots,K_\sigma(x),
\tag{6}
\end{equation}
such that the polynomials $G_i(x)$ are polynomial expressions in (6). Thus (6) and (4) give an integrity basis. We now introduce the following definition:

\emph{Definition VIII: A system $\Ssys_{n\rho}$ of polynomials is called regular if an image domain $\Jdom^*_{\rho\rho}$ of the smallest integral domain containing it contains $\rho$ polynomials such that the resultant of their highest-degree homogeneous parts does not vanish identically --- $R_0\ne0$.}

We therefore have:

\emph{Theorem IX: Every regular system $\Ssys_{n\rho}$ of polynomials possesses an integrity basis.}\footnote{Hilbert showed by an example that there are nonregular systems without an integrity basis (Gött. Nachr. 1891, p. 233). The following example is even simpler:
\[
  \Ssys_{22}=x_1,
  x_1x_2,
  x_1x_2^2,
  \ldots,
  x_1x_2^\nu,
  \ldots\quad\text{in inf.}
\]
The existence of the integrity basis here would be equivalent to the existence of a positive integer $\nu$ such that the identities
\[
  x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\cdots(x_1x_2^\nu)^{i_\nu}
  \quad(\sigma=1,2,\ldots)
\]
hold. Comparing the degrees in $x_1,x_2$ already for $\sigma=1$ gives the two equations for the exponents
\[
  1=i_0+i_1+i_2+\cdots+i_\nu,
  \qquad
  \nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\]
which plainly have no solution in non-negative integers. Thus $\Ssys_{22}$ possesses no integrity basis.}

We also give a geometric interpretation of regular systems, analogous to that given \NFolio{6}{189}for the involution in \S\ 5. For this purpose, consider, as in equation (7) there, the system of equations
\begin{equation}
  L^*(x)-L^*(\xi)=0,
\tag{7}
\end{equation}
where $L^*(x)$ ranges over all polynomials of $\Jdom^*_{\rho\rho}$. On homogenizing by means of $x_0,
\xi_0$, let (7) become the following system of equations among homogeneous forms:
\begin{equation}
  \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\tag{8}
\end{equation}
where, if $H^*(x)$ denotes the highest-degree homogeneous part of $L^*(x)$, the relation
\begin{equation}
  H^*(x)\equiv M^*(x)\pmod{x_0}
\tag{9}
\end{equation}
holds.

We call the solutions of (8) that are independent of $x$ --- and hence distinct from the rows conjugate to $x$ --- the \emph{fundamental points} of $\Jdom^*_{\rho\rho}$ (compare the note to \S\ 5). Fundamental points are therefore the systems of values other than $\xi_1=0,
\ldots,
\xi_\rho=0$ for which
\[
  \xi_0^m=0,
  \qquad M^*(\xi)=0
\]
hold simultaneously, or, by (9),
\[
  \xi_0=0,
  \qquad H^*(\xi)=0.
\]

If there are $\rho$ forms $H^*(\xi)$ for which $R_0\ne0$, and which therefore have no common system of solutions, then $\Jdom^*_{\rho\rho}$ can have no fundamental point. If, in particular, $\Ssys^*_{\rho\rho}$ consists of homogeneous forms, then for $R_0\ne0$ the system $\Ssys^*_{\rho\rho}$ itself can have no fundamental point, since such a point would also be a fundamental point of $\Jdom^*_{\rho\rho}$. The converse holds as well. To see this, consider the system $\Jdom(H^*)$ \NFolio{6}{190}formed by all the forms $H^*(x)$; this system is again an integral domain.

Hilbert's Theorem I on the module basis and Hilbert's lemma (compare the citation in \S\ 10) imply the existence of $\rho$ forms of $\Jdom(H^*)$ whose vanishing forces every form of $\Jdom(H^*)$ to vanish. If $\Jdom^*_{\rho\rho}$ has no fundamental point, these $\rho$ forms cannot vanish simultaneously, and their resultant satisfies $R_0\ne0$.

Thus:

\emph{Regular systems $\Ssys_{n\rho}$ of polynomials are characterized by the fact that an image domain $\Jdom^*_{\rho\rho}$ of the smallest integral domain containing the system has no fundamental point. For regular systems $\Ssys^*_{\rho\rho}$ of homogeneous forms, the system itself has no fundamental point.}\footnote{The nonregular system $\Ssys_{22}$ given in the preceding note has the fundamental point
\[
  \xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{\S\ 13. Examples of relatively integral domains of the first kind and of regular systems.}

1. As a first example of a relatively integral domain of the first kind $\Gdom_{nn}$, consider the \emph{totality of the polynomials in $x_1,
\ldots,x_n$ that admit a given permutation group $G$} --- thus the totality of the polynomials of a Lagrange genus domain. Since $x_1,
\ldots,x_n$, by virtue of the identity
\begin{equation}
  x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n),
\tag{1}
\end{equation}
are algebraically integral over the elementary symmetric functions belonging to $\Gdom_{nn}$, and hence, by Definition V, are algebraically integral over $\Gdom_{nn}$, the domain $\Gdom_{nn}$ is of the first kind. Moreover, because its elements are homogeneous forms and $n=\rho$, the domain $\Gdom_{nn}$, being of the first kind, forms a regular system (by the conclusion of \S\ 10). Indeed, by (1), the resultant $R_0$ of the elementary symmetric functions cannot vanish identically; the rules of resultant theory give $R_0=\pm1$. Since $\Gdom_{nn}$ is of the first kind and $n=\rho$, its \emph{involution form} is uniquely determined as the involution form of the corresponding Lagrange genus domain. The quantities conjugate to $x_1,
\ldots,x_n$ over this domain arise by applying the permutations of the group $G$; hence this involution form is
\begin{equation}
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\tag{2}
\end{equation}
where the product extends over all permutations in $G$. \NFolio{6}{191}Formula (2) is the ``Galois form of the group $G$,'' and hence:

\emph{All polynomials in $x_1,
\ldots,x_n$ that admit a permutation group $G$ are polynomial expressions in the coefficients $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ of the Galois form of the group.}

2. As examples of \emph{regular systems}, consider systems $\Ssys_{n1}$ of polynomials, that is, systems containing only one algebraically independent polynomial.

Indeed, let $\Ssys^*_{11}$ be an image system of $\Ssys_{n1}$ and let
\[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0)
\]
be a polynomial of $\Ssys^*_{11}$. Then
\begingroup\postdisplaypenalty=10000\relax\begin{equation}
  R_0=a_0\ne0.\footnotemark
\tag{3}
\end{equation}
\footnotetext{Mertens, loc. cit., \S\ 5.}\endgroup
Thus $\Ssys_{n1}$ is regular by Definition VIII, and consequently:

\emph{Every system $\Ssys_{n1}$ of polynomials, in particular every system of infinitely many polynomials in one indeterminate, possesses an integrity basis.}\footnote{The simplest possible nonregular systems without an integrity basis are therefore systems $\Ssys_{22}$. Their existence is shown by Hilbert's example and by the example in the note to \S\ 12.}

3. We now specialize the systems $\Ssys_{n1}$ to relatively integral domains $\Gdom_{n1}$, which, as regular systems, are relatively integral domains of the first kind by \S\ 12. Their integrity basis is therefore an involution basis, which is also the involution basis of the smallest containing field $\Kfield_{n1}$. By \S\ 6, however, any function of the involution basis of $\Kfield_{n1}$ is itself a minimal basis --- we called it the Lüroth function of the field --- and every function of the involution basis depends on this Lüroth function by a linear fractional transformation. In the present case the Lüroth function belongs to $\Gdom_{n1}$ and is therefore a polynomial. Every other polynomial of the involution basis thus depends linearly fractionally and, by (3), algebraically integrally on this Lüroth function $L(x)$; it is consequently affine-linear in $L(x)$, which therefore forms an integrity basis. On setting $u_1=1$, the involution form of $\Gdom^*_{11}$ becomes
\[
  \Psi^*(z)=L^*(z)-L^*(x),
\]
which again exhibits $L(x)$ as an integrity basis. Thus:

\emph{The relatively integral domains $\Gdom_{n1}$ are of the first kind; their integrity basis consists of a single polynomial, the Lüroth function of the smallest containing field.}

4. As a particular example of a relatively integral domain $\Gdom_{n1}$, consider the polynomial projective invariants of a quadratic form in $s$ variables. In agreement with the preceding result, they are \NFolio{6}{192}known to be polynomial expressions in the determinant $|a_{ik}|$ of the form; this determinant is also the Lüroth function of the corresponding invariant field.

\section*{\S\ 14. Systems of integer polynomials.}

We now sharpen the basis theorems obtained above with respect to integer coefficients.

The coefficient field $\Omega$ will therefore be assumed below to be a finite algebraic number field; let $[\Omega]$ denote the totality of algebraic integers in $\Omega$, which we shall call integers for short. An integer polynomial means a polynomial with coefficients in $[\Omega]$; from now on, $F(x),G(x),\ldots$ will denote only integer polynomials.

In analogy with \S\ 7, we consider the various systems of integer polynomials:

An arbitrary system of integer polynomials will be called an integer system $\Ssys_{n\rho}$.

An integer linear family $\Lsys_{n\rho}$ is an integer system that, together with $F_1(x)$ and $F_2(x)$, always contains $c_1F_1(x)+c_2F_2(x)$, where $c_1,c_2$ are arbitrary integers in $[\Omega]$.

An integer integral domain $\Jdom_{n\rho}$ is an integer linear family that, together with $F(x)$ and $G(x)$, always contains $F(x)\cdot G(x)$.

An integer relatively integral domain $\Gdom_{n\rho}$ is an integral domain that, together with $F(x)$ and $G(x)$ --- where $G(x)\ne0$ --- contains the quotient $F(x):G(x)$ if and only if that quotient is an integer polynomial.

As in \S\ 7, the smallest integer integral domain $\Jdom_{n\rho}$ containing an integer system $\Ssys_{n\rho}$ consists of all polynomials $H(x)$ that are polynomial expressions, with coefficients in $[\Omega]$, in finitely many polynomials of $\Ssys_{n\rho}$;

the smallest integer relatively integral domain $\Gdom_{n\rho}$ containing it consists of all integer polynomials $H(x)$ that are rational expressions in finitely many polynomials of $\Ssys_{n\rho}$.

We now turn to the transfer of the basis theorems. For the rational basis, observe that the notions of a field, the smallest containing field, and a rational basis, which rest only on ``rationality,'' remain unchanged. Moreover, an image system $\Ssys^*_{\rho\rho}$ of an integer \NFolio{6}{193}system $\Ssys_{n\rho}$ can again be chosen as an integer system in arbitrarily many ways. Since the arguments leading to the bound on the number of generators also remain valid for integer linear families, we obtain:

\emph{Theorem V$'$: Every integer system $\Ssys_{n\rho}$ possesses a rational basis; a rational basis of an integer linear family $\Lsys_{n\rho}$ may in particular be chosen to contain at most $\rho+1$ polynomials.}

We now investigate the analogue of the involution basis for integral domains of polynomials (\S\ 8). For this purpose, the theorem on \emph{symmetric functions of rows of quantities} must be extended to \emph{integer coefficients} by the following

\emph{Lemma. The symmetric integer polynomials in $n$ rows of quantities $(yz\cdots t)$:}
\begin{equation}
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1\\
  y_2&z_2&\cdots&t_2\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\tag{1}
\end{equation}
\emph{are integer-polynomial expressions in finitely many of them, namely the elementary symmetric functions}
\begin{equation}
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\tag{2}
\end{equation}
\emph{and the functions}
\begin{equation}
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\tag{3}
\end{equation}
\emph{that are algebraically integral with integer coefficients over the functions (2).}

Indeed, the $n$ quantities $y_1,
\ldots,y_n$ are algebraically integral with integer coefficients over $\sigma_1(y),
\ldots,\sigma_n(y)$; the corresponding statement holds for $z_1,
\ldots,z_n$ with respect to $\sigma_1(z),
\ldots,\sigma_n(z)$, and so forth. The field of symmetric functions of the rows (1) is therefore algebraic over the field generated by the functions (2), and the quantities of this field that are algebraically integral with integer coefficients over the functions (2) are precisely the symmetric integer polynomials in the rows (1). Choosing (3) as Kronecker's fundamental system proves the lemma.

Now let $\Jdom_{n\rho}$ be an integer integral domain, let $\Jdom^*_{\rho\rho}$ be an integer image domain, and let
\[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\]
be an involution form of $\Jdom^*_{\rho\rho}$; here $G^*(x)$ may also have degree zero, that is, it may be an element of $[\Omega]$. The elementary symmetric functions corresponding to the functions (2) \NFolio{6}{194}are then certain quotients among
\begin{equation}
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\tag{4}
\end{equation}
Since, by the lemma, the functions (3) are algebraically integral with integer coefficients over (2), the corresponding functions of $\Kfield^*_{\rho\rho}$ are, by the extension of Gauss's theorem to polynomials with algebraic-integer coefficients, of the form
\begin{equation}
  K_\lambda^*(x):(G^*(x))^\sigma,
\tag{5}
\end{equation}
where $K_\lambda^*(x)$ are integer polynomials of $\Kfield^*_{\rho\rho}$. Thus $K_\lambda^*(x)$ belong to the domain when it is relatively integral; in general they are quotients of polynomials of $\Jdom^*_{\rho\rho}$.

If $F^*(x)$ is any integer polynomial of $\Jdom^*_{\rho\rho}$, then
\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr),
\]
and therefore $i\cdot F^*(x)$ is a symmetric integer polynomial in the rows $x,x^{(1)},\ldots,x^{(i-1)}$.

The lemma and the transfer principle therefore give:

\emph{Theorem VI$'$: For integer integral domains $\Jdom_{n\rho}$, every involution form determines a distinguished rational basis such that every polynomial $F(x)$ of $\Jdom_{n\rho}$ admits a representation}
\[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\]
\emph{where $\Gamma$ is an integer polynomial. For integer relatively integral domains $\Gdom_{n\rho}$ having an integer relatively integral image domain $\Gdom^*_{\rho\rho}$, the denominator $H(x)$ is the leading coefficient of the corresponding involution form.}

\section*{\S\ 15. Integer relatively integral domains of the first kind and regular systems.}

For integer systems, the integrity basis is replaced by an integer integrity basis: a finite set of integer polynomials of the system such that every integer polynomial of the system can be expressed as an integer polynomial in this finite set.

The theorems on the integer integrity basis run essentially parallel to the earlier ones, and only the proofs require slight modifications.

First, Definition V (\S\ 9) carries over directly.

\emph{\NFolio{6}{195}Definition V$'$: A quantity $\xi$ is called algebraically integral with integer coefficients over the integer relatively integral domain $\Gdom_{n\rho}$ if it satisfies an equation whose leading coefficient is a unit of $[\Omega]$ and whose remaining coefficients are polynomials of $\Gdom_{n\rho}$.}

As in \S\ 9, the extension of Gauss's theorem to polynomials with algebraic-integer coefficients shows that this notion can equivalently be defined by the irreducible equation.

Definition V$'$ in turn gives the analogue of Definition VII.

\emph{Definition VII$'$: An integer relatively integral domain $\Gdom_{n\rho}$ is called of the first kind if it has a relatively integral image domain $\Gdom^*_{\rho\rho}$ such that every integer polynomial in $x_1,
\ldots,x_\rho$ is algebraically integral with integer coefficients over $\Gdom^*_{\rho\rho}$.}

To prove the finiteness of these domains of the first kind, first observe that, as in \S\ 10, the definition implies that the leading coefficient of the involution form is a unit of $[\Omega]$.

By Theorem VI$'$ (\S\ 14), every polynomial $F(x)$ of $\Gdom_{n\rho}$ therefore admits a representation
\[
  F(x)=\frac{\Gamma(H_1(x),\ldots,H_\sigma(x))}{i}.
\]
Applying to the system formed by the integer polynomials $\Gamma(H_1,
\ldots,H_\sigma)$ Hilbert's Theorem II on the integer module basis (Math. Ann. 36), stated for ordinary integer coefficients, in its extension to polynomials with algebraic-integer coefficients\footnote{If $w_1,
\ldots,w_k$ is a fundamental system of the algebraic integers in $\Omega$, and one sets
\[
  \Gamma(H_1,
\ldots,H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\]
then $\Gamma_1(H),
\ldots,\Gamma_k(H)$ have ordinary integer coefficients. Applying Theorem II to the system formed by the forms $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ immediately proves the validity of the extension.} proves the existence of an integer integrity basis; that is:

\emph{Theorem VII$'$: Every integer relatively integral domain of the first kind possesses an integer integrity basis.}

We next carry over the definition of regular systems:

\emph{Definition VIII$'$: An integer system $\Ssys_{n\rho}$ is called integer-regular if an image domain $\Jdom^*_{\rho\rho}$ of the smallest integer integral domain containing it contains $\rho$ polynomials such that the resultant of their highest-degree homogeneous parts is a unit of $[\Omega]$ --- $R_0=\eps$.}

To carry over the proof of existence of an \NFolio{6}{196}integrity basis, observe that the lemma of \S\ 11 admits the following sharper form, which follows from equations (5) and (6) there and from the fact that $A_1(\lambda),
\ldots,A_\tau(\lambda)$ are integer polynomials in $\lambda_1,
\ldots,
\lambda_\rho$:

\emph{A sufficient condition for every integer polynomial in $x_1,
\ldots,x_\rho$ to be algebraically integral with integer coefficients over $\rho$ integer polynomials is that the resultant of the highest-degree homogeneous parts of these polynomials be a unit of $[\Omega]$ --- $R_0=\eps$.}

From this lemma, exactly as in \S\ 12, representation (3) there follows for every polynomial $F(x)$ of an integer-regular system, where now $\Gamma_1(G_i),
\ldots,
\Gamma_k(G_i)$ are integer polynomials in the $G_i$. Furthermore, as in \S\ 12, Hilbert's Theorem II (Math. Ann. 36), extended to polynomials with algebraic-integer coefficients, together with the definition of the smallest containing integer integral domain, gives the existence of an integer integrity basis; that is:

\emph{Theorem IX$'$: Every integer-regular system possesses an integer integrity basis.}

As an example of an integer relatively integral domain of the first kind, analogous to Example 1 in \S\ 13, consider the totality $\Gdom_{nn}$ of the integer polynomials in a Lagrange genus domain. That $\Gdom_{nn}$ is of the first kind in the integer sense follows from the identity
\[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\]
since the resultant of the elementary symmetric functions has the value $\pm1$, $\Gdom_{nn}$ is also an integer-regular system.

By the lemma of \S\ 14, a further example is the totality of the symmetric integer polynomials in $n$ rows of quantities.

Erlangen, May 1914.

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}

\par\setcounter{footnote}{0}
\PaperStart{7}{1916}{The Finiteness Theorem for the Invariants of Finite Groups}\NFolio{7}{89}
\section*{7. The \protect\Example{19}finiteness theorem for the invariants of finite groups}
\setcounter{footnote}{0}
\begin{center}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Math. Ann. 77 (1916), pp. 89--92
\end{center}

In what follows, we give an entirely elementary finiteness proof for the invariants of \emph{finite} groups --- based only on the theory of symmetric functions --- that also \emph{explicitly specifies a complete system}; the usual proof, based on Hilbert's theorem on \protect\Example{67}module bases (Ann. 36), proves only existence.\srcfn{*)}{See, for example, Weber, \emph{Lehrbuch der Algebra} (2nd ed.), vol. 2, \S\ 57.}

Let the finite group $\Hgrp$ consist of the $h$ linear transformations (of nonzero determinant) $A_1\cdots A_h$, where $A_k$ denotes the transformation
\[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu,
\]
or, briefly, $(x^{(k)})=A_k(x)$. Thus $\Hgrp$ carries the row $(x)$ with entries $x_1,
\ldots,x_n$ into the rows $(x^{(k)})$ with entries $x_1^{(k)},
\ldots,x_n^{(k)}$. Since $A_1,
\ldots,A_h$ must include the identity, the rows $(x^{(k)})$ also include $(x)$. A \protect\Example{35}polynomial (absolute) invariant of the group means a polynomial in $x_1,
\ldots,x_n$ that remains identically unchanged under $A_1,
\ldots,A_h$; hence every such invariant $f(x)$ satisfies
\begin{equation}
  f(x)=f(x^{(1)})=\cdots=f(x^{(k)})=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
\tag{1}
\end{equation}

\subsection*{1.}
Formula (1) says that $f(x)$ is a \emph{symmetric} polynomial in the rows $(x^{(1)}),
\ldots,(x^{(h)})$. Since each summand $f(x^{(k)})$ contains only the \emph{single} row $(x^{(k)})$, this is the simplest case, usually called the \emph{one-row} case. By the familiar theorem on symmetric functions of \emph{rows} of quantities,\srcfn{*)}{See the note to 2.} $f(x)$ \NFolio{7}{90}can therefore be expressed polynomially in the elementary symmetric functions of these rows, that is, in the coefficients $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ of the ``Galois resolvent''
\[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+
\cdots+
\alpha_n=h)\\
\alpha\ne h
\end{array}\right),
\]
where the $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ are invariants of degree $\alpha_1+\cdots+\alpha_n$ in the $x$'s. We have thus proved:

\emph{The coefficients $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ of the Galois resolvent form a complete system of invariants of the group: every invariant is a polynomial expression in these finitely many invariants.}

\subsection*{2.}
Starting from (1), one may give the following still more elementary argument,\srcfn{**)}{This amounts to a proof of the theorem on symmetric functions of rows of quantities in the \emph{one-row} case just mentioned.} which also leads to a second complete system. Put
\[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\]
where $a,b,\cdots,c$ denote constants. Then by (1) one has
\[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\]
Every invariant is therefore a linear combination of the special invariants
\[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}},
\]
and it therefore suffices to prove the assertion for these special invariants. Apart from a numerical factor, however, $J_{\mu_1\cdots\mu_n}$ is the coefficient of $u_1^{\mu_1}
\cdots u_n^{\mu_n}$ in the expression
\[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\]
where $\mu=\mu_1+\cdots+\mu_n$; this is the $\mu$th power sum of the $h$ linear forms
\[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}.
\]
It is well known that the infinitely many power sums $S_\mu$ \NFolio{7}{91}are polynomial expressions in
\[
  S_1,S_2,\cdots,S_h,
\]
whose coefficients are the invariants
\[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h).
\]
Thus we obtain a second complete system:

\emph{A complete system of invariants of the group is given by all invariants $J_{\mu_1\cdots\mu_n}$ for which $\mu_1+\cdots+\mu_n\leqq h$, where $h$ is the \protect\Example{73}order of the group.}

The connection with 1 is obtained by observing that the power sums $S_1,
\ldots,S_h$ can be replaced by the elementary \protect\Example{98}symmetric functions of $\xi_1,
\ldots,
\xi_h$, which leads to the complete system of the $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ given there. Both results show that \emph{every invariant is a polynomial expression in invariants whose degree in the $x$'s does not exceed the order $h$ of the group}.

\subsection*{3.}
The result just proved has consequences for rational representation. Every \emph{rational} absolute invariant can be represented --- as follows immediately by multiplying its numerator and denominator by the conjugates of the denominator under the group --- as the quotient of two polynomial absolute invariants, which need not be relatively prime. Hence \emph{every rational absolute invariant can be expressed rationally in the coefficients $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ of the \protect\Example{29}Galois resolvent $\Phi(z,u)$}. This theorem can also be proved easily in several ways without using the finiteness theorem; it is already stated in Weber II, \S\ 58.\srcfn{*)}{The proof given there, however, is not valid. It shows only that the function $\Psi(t)$ in formula (7) has invariants as coefficients, not that these invariants can be expressed rationally in the coefficients of $\Phi(t)$. This gap is avoided by using a familiar differentiation procedure, instead of Lagrange's interpolation formula, to express the $x_i^{(k)}$ in terms of $\xi_k$. Differentiating the identity $\Phi(-\xi_k,u)=0$ with respect to all the $u$ gives
\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\]
Accordingly, for every rational function $\omega(x)$, the following formula must replace Weber's formulas (7) and (8):
\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
 \left.
 \omega\!\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)\right|_{z=-\xi_k}.
\]
This contains only coefficients of $\Phi(z,u)$, and summing it over all $k$ gives the desired representation when $\omega(x)$ is invariant.}

\subsection*{4.}
Finally, the \NFolio{7}{92}results derived here are implicitly contained in my paper ``Fields and Systems of Rational Functions'':\srcfn{*)}{Math. Ann. 76, p. 161 (1915).} the complete system given in 1 appears in Theorems VI and VII, while Theorem III gives a proof of rational representation independent of the present finiteness theorem.\srcfn{**)}{For \emph{relative} invariants, Theorems VIII and IX contain a finiteness proof that likewise rests on a different foundation from the usual proof, but again establishes only existence; this is because the relative invariants do not form a field.} In the present special case, however, both the argument and the result simplify considerably compared with the general theory. Conversations with E. Fischer led me to apply the general investigations to the invariants of finite groups; the substance of the proof in 2 --- in the general case, the complete system occurring there cannot be defined rationally --- and the note to 3 are also due to him.

Erlangen, May 1915.

\PaperStart{8}{1916}{On the Polynomial Representation of the Invariants of a System of Arbitrarily Many Ground Forms}\NFolio{8}{93}
\section*{8. On the \protect\Example{32}polynomial representation of the invariants of a system of arbitrarily many ground forms}
\begin{center}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Math. Ann. 77 (1916), pp. 93--102
\end{center}

At the end of his contribution to the Schwarz Festschrift, ``On the Invariants of a System of Arbitrarily Many Ground Forms,'' D. Hilbert conjectures that \emph{these invariants can be expressed polynomially in the finitely many invariants of the system $(J,PJ)$}, where $J$ denotes a complete system of invariants of the linearly independent ground forms, and the invariants $PJ$ arise from $J$ by polar processes.

In I below, I show that this conjecture is indeed correct, as a simple consequence of the \emph{reduction theorem} asserting \emph{that every form in arbitrarily many rows of $n$ variables each can be represented as a sum of polars of forms that contain only $n$ fixed rows and are themselves derived from the original form by polar processes}. This reduction theorem, first formulated by F. Mertens, is a special case of the generalization by A. Capelli, F. Mertens, and J. Deruyts of the Clebsch--Gordan series expansion to forms in arbitrarily many rows of $n$ variables each; that generalization was proved by formally transforming the differentiation processes.\srcfn{*)}{F. Mertens: ``Über eine Formel der Determinantentheorie'' (formula 5), Sitzb. d. Ak. d. Wiss. Wien, vol. 91, II. Abt. (1885), and, more fully and with applications, ``Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten,'' Monatsh. f. Math. u. Phys., vol. 4 (1893). For some of Capelli's proofs (beginning in 1882), see, for example, Math. Ann. 37 or the autographed ``Lezioni sulla teoria delle forme algebriche'' (1902). J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

In II, I give a more conceptual proof of the reduction theorem by treating the question as a problem concerning the equivalence of linear families of forms. This viewpoint, and an essential part of the arguments used, are taken from a paper ``On Algebraic Module Systems''\srcfn{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, \S\S\ 1--4, J. f. M. 140 (1911).} and from related unpublished theorems of E. Fischer, whose use he kindly permitted.

Finally, in III, I show how the corresponding considerations lead also to the most general series expansions.

\subsection*{I.}
Let $\theta$ be a \NFolio{8}{94}form homogeneous in each of the $N>n$ rows
\[
  A_1,A_2,\ldots,A_N,
\]
where in general the row $A_k$ consists of the $n$ elements
\[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}.
\]
The coefficients of $\theta$ may be indeterminates or elements of a given field of rationality. Let $P$ further denote a polynomial --- with \emph{rational-number} coefficients --- in the polar processes
\[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\]
where $P_{hk}P_{ij}\theta$ means that $P_{hk}$ is applied to $P_{ij}\theta$.

The \emph{reduction theorem} just mentioned is then expressed by the identity
\begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation}
where the forms $Z$ contain only the rows
\[
  A_1,A_2,\ldots,A_n
\]
and are derived from $\theta$ by polar processes $P$.

Now consider the system of ground forms $(F)$, consisting of the $N$ forms of equal order and equal number of variables
\[
  F_1,F_2,\ldots,F_N,
\]
whose coefficients are taken respectively as the $N$ rows
\[
  A_1,A_2,\ldots,A_N.
\]
Let $(J)$ denote a complete system --- consisting of finitely many invariants --- for $F_1,
\ldots,F_n$, such that every invariant of $F_1,
\ldots,F_n$ is a polynomial expression in the invariants $(J)$. \emph{Hilbert's conjecture then says that a complete system for the simultaneous invariants $S$ of $F_1,
\ldots,F_N$ is given by the finitely many invariants $(J,PJ)$, where $PJ$ denotes all invariants derivable from $J$ by polar processes $P$.}

Indeed, \NFolio{8}{95}every simultaneous invariant $S$ of $(F)$ with rational-number coefficients is a form homogeneous in each of the $N$ rows $A_1,
\ldots,A_N$, so identity (1) applies to it. Since applying polar processes $P$ to $S$ is known to produce invariants again, the forms $Z$ are likewise invariants; because they contain only the rows $A_1,
\ldots,A_n$, they are simultaneous invariants of $F_1,
\ldots,F_n$ and hence, by hypothesis, polynomial functions of the invariants $(J)$. Thus identity (1) becomes
\[
  S=\sum PY,
\]
where the $Y$ are monomials in the invariants $(J)$. By definition, carrying out the processes $P$ on $Y$ consists of successively applying the simple polar operations $P_{hk}$ a finite number of times. The product rule for differentiation turns these into sums of products of invariants in $(J)$ and $(PJ)$. The same is true when $P_{hk}$ is applied to a product of elements of $(J)$ and $(PJ)$; hence $PY$ is likewise a polynomial expression in $(J,PJ)$. \emph{This proves the polynomial representability of all invariants $S$ in terms of $(J,PJ)$.}

\subsection*{II.}
Before proving the reduction theorem, we recall some facts about linear families of forms. A \emph{linear family of forms over $K$} means a system of forms of equal degree, complete in the sense that, together with $\theta_1$ and $\theta_2$, it always contains $c_1\theta_1+c_2\theta_2$, where $c_1,c_2$ are elements of a prescribed field of rationality $K$, and $K$ contains the coefficient field of the $\theta$'s. Among these forms there are always finitely many --- say $\rho$ --- linearly independent over $K$, while every $\rho+1$ forms satisfy a linear relation with coefficients in $K$; the family has \emph{rank $\rho$} over $K$.\srcfn{*)}{More general linear families of forms --- whose rank need not be finite --- are obtained by dropping either the restriction of equal degree or the requirement that $K$ contain the coefficient field of the $\theta$'s.} We shall use the immediate \emph{fact} that if $\mathfrak L$ and $\mathfrak T$ are two linear families over $K$ of the same rank $\rho$, and $\mathfrak T$ is a subfamily of $\mathfrak L$, then $\mathfrak L$ and $\mathfrak T$ are identical (equivalent).

With these preliminaries, we turn to the reduction theorem. The identity from I,
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
becomes an analogous identity \NFolio{8}{96}for $P\theta$ when the same polar process $P$ is applied to both sides. Thus the reduction theorem simultaneously represents \emph{every} polar of $\theta$ as a sum of the special polars $PZ$. Conversely, these special polars certainly belong to the totality of all polars, so \emph{the reduction theorem asserts that the two linear families of forms are equivalent}; in particular, the same holds for the subfamilies whose forms have the same degree as $\theta$ in each \emph{individual} row. To prove this equivalence, we insert an intermediate family determined by the forms $Z$. For simplicity, we \emph{first give the proof for three binary rows $(N=3,n=2)$} and then briefly indicate the parallel general proof.

Thus let $\theta(x,y,z)$ have degrees $\alpha,\beta,p$, respectively, in the rows
\[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\]
and initially let the coefficients of $\theta$ be indeterminates $a$ (or rational numbers). We consider the following three linear families of forms.

1. The family $\mathfrak L$, consisting of all forms $f(x,y,z)$ that arise from $\theta$ by polar processes $P$ and have the same degree as $\theta$ in each of the rows $x,y,z$; in particular, $\mathfrak L$ contains $\theta$. Regarding $f(x,y,z)$ as a form in $x,y,z$ and the indeterminates $a$, its coefficient field is the field $R$ of rational numbers. One must also take $K=R$, since $c_1P_1+c_2P_2$ is again a process $P$ only when $c_1,c_2$ are rational numbers. Let $\mathfrak L$ have rank $\rho$ over $R$.

2. The family $\mathfrak S$, consisting of all forms $g(\lambda;x,y)$ defined by
\[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\]
or, in terms of polar processes,
\[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p,
\end{aligned}
\]
where
\[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\]
\srcfntext{*)}{As in I,
\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\]
and hence in particular
\[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2},
\]
\[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]}
Thus the $g_i(xy)$ provide the forms $Z$ in identity (1). The $g$ are forms \NFolio{8}{97}with rational-number coefficients in $x,y,\lambda$ and the indeterminates $a$; let $\mathfrak S$ have rank $\sigma$ over $R$.

3. The family $\mathfrak T$, obtained from $\mathfrak S$ by the inverse polar process, just as $\mathfrak S$ is obtained from $\mathfrak L$; the forms $h$ of $\mathfrak T$ are defined by
\[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\]
where, by 2,
\[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\]
The individual $h_i$, and consequently also $h$, are thus forms $PZ$ or sums of such forms; let $\mathfrak T$ have rank $\tau$ over $R$.

The construction of the forms $h(x,y,z)$ of $\mathfrak T$ shows that they arise from $\theta$ by polar processes $P$ and have the same degree as $\theta$ in each of the rows $x,y,z$. \emph{Thus $\mathfrak T$ is a subfamily of $\mathfrak L$}, and by the fact noted above it remains only to prove equality of their ranks. This proof makes no further use of the special structure of the $f(xyz)$ as polars of one and the same form $\theta$.

\emph{a) To compare the ranks of $\mathfrak L$ and $\mathfrak S$, we use Lemma a): $f(x,y,\lambda_1x+\lambda_2y)=0$ necessarily implies $f(x,y,z)=0$.} This follows immediately from the identity among three binary rows
\[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{where }(xy)=(x_1y_2-x_2y_1)\cdots,
\]
which gives
\[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\]
Thus, substituting $\lambda_1=(zy)$ and $\lambda_2=(xz)$ into $f(x,y,\lambda_1x+\lambda_2y)=0$ (identically in $\lambda$), and using $(xy)\ne0$, gives necessarily $f(x,y,z)=0$.

By this lemma, \emph{the forms of $\mathfrak S$ and $\mathfrak L$ correspond one-to-one}. Indeed,
\[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\]
necessarily implies
\[
  f_1(xyz)=f_2(xyz).
\]
Moreover, \emph{every relation in $\mathfrak S$ is preserved among the uniquely corresponding forms in $\mathfrak L$, and conversely}. For
\[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\]
necessarily implies, by the lemma,
\[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\]
\emph{This proves that $\mathfrak L$ and $\mathfrak S$ have equal rank: $\rho=\sigma$.}

\emph{b) To compare the ranks of $\mathfrak S$ and $\mathfrak T$, we use the corresponding Lemma b): $h(x,y,z)=0$ necessarily implies $g(\lambda;xy)=0$.} By 3, \NFolio{8}{98}the equation $h(x,y,z)=0$ is equivalent to the vanishing of the individual differential monomials
\[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p).
\]
Further differentiation also yields the vanishing of the differential monomials
\[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy).
\end{aligned}
\]
Consequently every linear combination of these differential monomials vanishes, and hence so does every form
\[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\]
Choose $f$ in particular so that
\[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy).
\]
Then one also obtains
\[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\]
or, on writing
\[
  g(\lambda;xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\]
where the $G_i$ are linear forms with rational-number coefficients in the indeterminates $a$, one has
\[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0,
\]
and hence $g(\lambda;xy)=0$.

Exactly as in a), Lemma b) implies that \emph{$\mathfrak S$ and $\mathfrak T$ have equal rank: $\sigma=\tau$.}

Thus a) and b) give $\rho=\tau$; since $\mathfrak T$ is a subfamily of $\mathfrak L$, this proves that the two linear families are equivalent. Hence every form of $\mathfrak L$, and in particular $\theta$, can be represented as a linear combination with rational-number coefficients of $\rho$ linearly independent forms $h(x,y,z)$:
\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\]
This identity, derived for indeterminate coefficients $a$ of $\theta$, remains valid when the indeterminates $a$ are replaced by elements of any field of rationality. Thus \emph{the reduction theorem is proved in full generality for three binary rows.}

The general proof for $N$ rows of $n$ variables \NFolio{8}{99}each is entirely parallel. Let $\theta(A)$ have degree $\alpha_i$ in the row $A_i$. We again consider three linear families of forms:

1. the family $\mathfrak L$, consisting of all forms $f(A)$ that arise from $\theta(A)$ by polar processes $P$ and have the same degree as $\theta(A)$ in each row $A_i$;

2. the family $\mathfrak S$, consisting of all forms $g(\lambda;A_1\cdots A_n)$ obtained from $f(A)$ by the substitutions
\[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\]
the coefficients of the individual monomials in the $\lambda$'s in $g(\lambda;A_1\cdots A_n)$ give the forms $Z$ in identity (1);

3. the family $\mathfrak T$, consisting of all forms $h(A)$ defined by
\[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n).
\end{aligned}
\]
The form $h(A)$ is a sum of forms $PZ$.

The identity among every $n+1$ rows ensures that Lemma a) remains valid; Lemma b) remains valid as well, since the number of variables played no role in its proof. Thus $\mathfrak L$ and $\mathfrak T$ have the same rank and, since $\mathfrak T$ is a subfamily of $\mathfrak L$, are identical. Consequently,
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
holds for indeterminate coefficients and therefore for coefficients in any field of rationality; \emph{this proves the reduction theorem in general.}

\subsection*{III.}
We briefly show how analogous arguments also yield the \emph{general series expansion} (for $N\le n$). Let $Z$ be a form separately homogeneous in the $n$ rows $A_1,
\ldots,A_n$ of $n$ quantities each, and let $\Delta$ be the determinant of these rows. We first prove the identity corresponding to (1):
\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation}
where the forms $H$ contain only the rows $A_1,
\ldots,A_{n-1}$ and are derived from $Z$ by processes $P$.

The proof converts the relations derived in II into congruences modulo $\Delta$. For simplicity, take \emph{three ternary rows} $x,y,z$ \NFolio{8}{100}and assume the coefficients to be indeterminates.

Define the three linear families $\mathfrak L,\mathfrak S,\mathfrak T$ as in II for binary rows, and let their ranks be $\rho,\sigma,\tau$. Let $\rho^*$ and $\tau^*$ denote the ranks of $\mathfrak L$ and $\mathfrak T$ modulo $\Delta$; that is, $\mathfrak L$ contains $\rho^*$, but not $\rho^*+1$, forms linearly independent modulo $\Delta$. Then, as in II, we have

\emph{Lemma a): $f(x,y,\lambda_1x+\lambda_2y)=0$ necessarily implies $f(xyz)\equiv0\pmod{\Delta}$, and conversely.} Indeed, the identity among four ternary rows,
\[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{where }\Delta_1=(yzt)\cdots,
\]
always gives a linear relation modulo $\Delta$ among three ternary rows:
\[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta},
\]
and hence, as in II,
\[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\]
Since $\Delta$ is irreducible and does not divide $\Delta_3$, the identity $f(x,y,\lambda_1x+\lambda_2y)=0$ (identically in $\lambda$) therefore necessarily implies $f(x,y,z)\equiv0\pmod{\Delta}$. The converse is clear from $\Delta(x,y,\lambda_1x+\lambda_2y)=0$. Thus, as in II, $\rho^*=\sigma$.

Lemma b), with its proof, remains valid; hence $\sigma=\tau$.

To prove $\tau=\tau^*$, we use

\emph{Lemma c): $h(x,y,z)\equiv0\pmod{\Delta}$ necessarily implies $h(x,y,z)=0$.} As a polar, $h(x,y,z)$ is annihilated by the familiar $\Omega$-process; this is expressed by the differential equation:
\[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\]
\srcfntext{*)}{By 3 one has
\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta),
\]
and $\Omega(h)$ therefore vanishes because the determinant factor vanishes.}
If $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$, then further differentiation shows that
\[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z)
\]
also vanishes, and hence so does $h(x,y,z)$. Thus $\rho^*=\sigma=\tau=\tau^*$; because $\mathfrak T$ is a subfamily of $\mathfrak L$, \emph{identity (2) is proved}. The same argument proves the result for $n$ variables.

Applying identity (2) to \NFolio{8}{101}the multiplier of $\Delta$ gives an expansion
\[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\]
where each $\varphi_i$ is annihilated by the $\Omega$-process. Repeating the process $i$ times gives --- since, in general, $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ ---
\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\]
while (2) gives
\[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\]
where the $H_i$ are derived from $\Omega^i(Z)$ in the same way as $H$ is derived from $Z$. Lemma c), extended to $n$ variables, therefore gives $\varphi_i=\sum PH_i$, and consequently
\begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation}
\emph{as the most general expansion of a form in $n$ rows of $n$ variables each in terms of polars of forms in only $n-1$ rows.}

The expansion for forms in $N$ rows of $n$ variables $(N<n)$ is then obtained, as is well known, by a simple substitution. Put, for $N=3$ and $n>3$,
\[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z,
\]
and expand $H(u,v,w)=Z(\xi,\eta,\zeta)$ by (3). Since $\xi,\eta,\zeta$ occur only in the combinations $u,v,w$, one then has
\[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots,
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\]
Under the specialization $\xi_1=\eta_2=\zeta_3=1$ and $\xi_2=\xi_3=\cdots=\zeta_2=0$, the form $H(u,v,w)$ becomes $H(x,y,z)$, while $\nabla_{uvw}(xyz)$ becomes, up to a numerical factor, $\nabla_{xyz}(xyz)=\nabla_{xyz}$, since applying $(y\partial/\partial x)$ and the analogous operators to the determinants $(xyz)_{ikl}$ makes them vanish. The corresponding statement holds for $N$ rows, so (3) yields the expansion
\begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation}
where the $\Phi_i$ are obtained from $\nabla^i_{A_1\ldots A_N}H$ by processes $P$ and contain only the rows $A_1,
\ldots,A_{N-1}$, apart from the determinant combinations occurring in $\nabla^i$, which, as noted, play no role in polarization.

Replacing these \NFolio{8}{102}determinants in $\nabla^i$ by indeterminates $p$, one can again expand the resulting forms by (4), finally obtaining
\begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=\text{determinants of }A_1\cdots A_N},
\tag{5}
\end{equation}
where the $\psi$ are obtained from the original form by the processes $P$, $\nabla_{A_1\ldots A_N}(p)$, $\nabla_{A_1\ldots A_{N-1}}(p)$, and so forth. These expansions and their combinations --- for example, applying (3), followed by (4) and (5), to the forms $Z$ occurring in (1) --- \emph{exhaust all known expansions for forms in arbitrarily many rows of $n$ cogredient variables each}.

Erlangen, 5 January 1915.

\PaperStart{9}{1916}{The Most General Domains of Integral Transcendental Numbers}\NFolio{9}{103}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries 9. The Most General Domains of Integral Transcendental Numbers}\par
\vspace{0.75em}
By Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 77 (1916), pp. 103--128
\end{center}

Using the well-ordering theorem, E. Zermelo constructed a domain of
``integral transcendental numbers,'' that is, a numerical domain $\mathfrak G$
with the following \emph{abstract} properties:
\begin{enumerate}
\item[I.] The sum, difference, and product of two numbers of $\mathfrak G$ are
again numbers of $\mathfrak G$.
\item[II.] Every real or complex number is the quotient of two numbers from
$\mathfrak G$.
\item[III.] Every rational integer (respectively algebraic integer) is an element
of $\mathfrak G$.
\item[IV.] No non-integral rational (respectively algebraic) number belongs to
$\mathfrak G$.\footnote{E. Zermelo, Über ganze transzendente Zahlen,
Math. Ann. 75, p. [434] (1914).}
\end{enumerate}

The construction rests on the fact that the well-ordering theorem establishes the
existence of an \emph{algebraic basis} of all numbers: a \emph{system} $\mathsf{H}$
\emph{of numbers} $\eta$ among which there are no algebraic relations, but in
terms of which every other number can be expressed algebraically. Because they
are algebraically independent, the basis numbers $\eta$ may be regarded as
indeterminates; the desired domain thus becomes an integral domain of rational
and algebraic functions of the indeterminates $\eta$,\footnote{For this reason,
the arguments of the present paper partly parallel those of the author's earlier
paper, Körper und Systeme rationaler Funktionen, Math. Ann. 76, p. 161 (1915).}
with coefficients in the field $\mathsf{K}$ of all algebraic numbers. The particular domain
$\mathfrak G_\eta$ constructed by Zermelo is then characterized by the following
\emph{basis properties}:

$\mathfrak G_\eta$ contains:
\begin{enumerate}
\item[1)] all basis numbers $\eta$,
\item[2)] all polynomials in the $\eta$ with integral\footnote{Throughout,
``integral'' means that the coefficients belong to the integral domain $[\mathsf{K}]$
of all \protect\Example{34}algebraic integers. To define $\mathfrak G_\eta$, it would also suffice in
1)--5) to consider only ordinary integer coefficients; for more general domains,
however, the basis properties would then be less simple.}
coefficients,
\item[3)] all algebraically integral functions of the $\eta$ with integral
coefficients.
\end{enumerate}
$\mathfrak G_\eta$ excludes:
\begin{enumerate}
\item[4)] all fractional rational functions of the $\eta$ with integral
coefficients,
\item[5)] all nonintegral algebraic functions of the $\eta$ with integral
coefficients.\footnote{Zermelo, loc. cit., § 3.}
\end{enumerate}

It is easy to see (compare the examples in §§ 2 and 3) \NFolio{9}{104}that there are domains
$\mathfrak G$ essentially different from Zermelo's domain $\mathfrak G_\eta$:
domains for which no well-ordering makes all basis properties 1)--5) hold and
which therefore cannot be produced by Zermelo's construction under any
well-ordering. In other words, there are domains $\mathfrak G$ that cannot be
mapped one-to-one and isomorphically onto $\mathfrak G_\eta$. This raises the
question of the \emph{most general domains of integral transcendental numbers},
which will be answered completely below.

For this purpose, one must first determine which basis properties follow from the
abstract defining properties and which depend on the particular construction. It
is shown in § 1 that, for every prescribed domain $\mathfrak G$, there is a
well-ordering for which basis properties 1) and 2) hold; hence \emph{every domain
$\mathfrak G$ can be constructed by means of an algebraic basis of all numbers}.
None of the remaining basis properties need hold (§§ 2 and 3). In particular,
another abstract property of Zermelo's domain fails for some domains $\mathfrak
G$: \emph{algebraic integral closedness}. It may be formulated as follows:
\begin{enumerate}
\item[V.] Every number integral, with algebraic-integer coefficients, over
finitely many numbers of $\mathfrak G$ belongs to $\mathfrak G$.
\end{enumerate}

The special domains satisfying V in addition to I--IV will be called domains
$\mathfrak H$ of \emph{algebraically integral transcendental numbers}. For the
most general domains $\mathfrak H$, one obtains the simple results of § 4:
\begin{enumerate}
\item[a)] \emph{The intersection of all domains $\mathfrak H$ constructible from
the same basis $\mathsf{H}$ consists of all algebraically integral functions of the basis;
it is therefore Zermelo's domain $\mathfrak G_\eta$, which is itself a domain
$\mathfrak H$.} (This also gives an abstract characterization of Zermelo's
domain.)
\item[b)] \emph{Every domain $\mathfrak H$ arises by algebraically integral
adjunction\footnote{This expression is explained in § 4.} of an arbitrary system
$\mathfrak S(\eta)$ to $\mathfrak G_\eta$, where $\mathfrak S(\eta)$ need satisfy
only the condition that the adjunction introduce no nonintegral algebraic number
into the domain.}
\end{enumerate}

The results for the most general domains $\mathfrak G$ \NFolio{9}{105}based on an algebraic
basis are less simple. Here the intersection of all domains $\mathfrak G$ is not
itself a domain $\mathfrak G$, and the construction of the most general domains
is consequently harder to describe (§ 5).

To obtain results analogous to those for the domains $\mathfrak H$, replace the
algebraic basis by a \emph{rational basis} $\Theta$: a \emph{system} $\Theta$
\emph{of numbers} $\vartheta$ in terms of which every number can be expressed
rationally, while under at least one well-ordering no basis number can be
expressed rationally in terms of finitely many preceding basis numbers. The
rational basis $\Theta$ must also satisfy the side condition that the integral
domain $[\Theta]$ consisting of all integral polynomials in the $\vartheta$
contain no nonintegral algebraic number. (The construction of such a basis with
this side condition is given in § 7.) For the most general domains $\mathfrak G$
--- which might also be called domains of \emph{rationally integral transcendental
numbers} --- one again obtains the simple results of § 6:
\begin{enumerate}
\item[a)] \emph{The intersection of all domains $\mathfrak G$ constructible from
the same rational basis $\Theta$ consists of all integral polynomial functions of the
basis; it is therefore the domain $[\Theta]$, which is itself a domain $\mathfrak
G$.}
\item[b)] \emph{Every domain $\mathfrak G$ arises by rationally integral
adjunction of an arbitrary system $\mathfrak S(\vartheta)$ to $[\Theta]$, where
$\mathfrak S(\vartheta)$ need satisfy only the condition that the adjunction
introduce no nonintegral algebraic number into the domain.}
\end{enumerate}

To obtain complete analogy with the domains $\mathfrak H$, one would have to
omit the algebraic numbers from defining properties III and IV for the domains
$\mathfrak G$. With this modification, the construction of integral elements by
means of a rational basis extends to every arbitrary field (§ 10), whereas
Zermelo's construction presupposes that the field is algebraically closed.

\emph{As $\mathsf{H}$ ranges over all algebraic bases, and $\Theta$ over all rational
bases satisfying the side condition, results a) and b) yield the totality of all
domains $\mathfrak H$ and $\mathfrak G$.} Grouping all isomorphic domains into
a class, one can select from this totality a subset representing all the classes
(§ 8), of which there are, by § 9, at least countably infinitely many.

\section*{§ 1. Proof of basis properties 1) and 2) for all domains
$\mathfrak G$.}

Let $\mathfrak G$ be \NFolio{9}{106}any given domain of integral transcendental numbers, so that
it possesses the abstract properties I--IV. Following the procedure that E.
Zermelo applied to the field of all complex numbers, we select from $\mathfrak G$
an \emph{algebraic basis} $\mathsf{H}$ \emph{of all the numbers in $\mathfrak G$}. Since,
by II, every real or complex number can be represented as the quotient of two
numbers in $\mathfrak G$, $\mathsf{H}$ is at the same time an algebraic basis of
\emph{all} numbers. For every given domain $\mathfrak G$, the algebraic basis of
all numbers can therefore be chosen to belong to $\mathfrak G$, so that
\emph{basis property 1) holds.} Moreover, by III, $\mathfrak G$ contains the
integral domain $[\mathsf{K}]$ of all algebraic integers, and hence, by I, all
polynomials in the basis elements $\eta$ with coefficients in $[\mathsf{K}]$; that is, all
integral polynomials in the $\eta$, which form the integral domain $[\mathsf{H}]$.
Thus \emph{basis property 2) always holds}; in other words, \emph{every domain
$\mathfrak G$ can be constructed by means of an algebraic basis $\mathsf{H}$ of all
numbers in such a way that $\mathfrak G$ contains the integral domain $[\mathsf{H}]$
as a subdomain.}

\textbf{Remark.} Starting from a basis $\mathsf{H}$, one can of course nevertheless
construct a domain $\mathfrak G$ for which basis properties 1) and 2) hold not
with respect to $\mathsf{H}$ itself, but with respect to some other basis $\mathsf{H}'$. For
example, let $\mathfrak G'$ be obtained from the Zermelo domain
$\mathfrak G_\eta$ by replacing some basis element $\eta$ throughout the
construction by a polynomial $f(\eta)$. Then $\mathfrak G'$ contains neither
$\eta$ nor $[\mathsf{H}]$; but if the basis element $\eta$ in $\mathsf{H}$ is replaced by
$\zeta=f(\eta)$ --- whereupon $\mathsf{H}$ again becomes an algebraic basis $\mathsf{H}'$ --- then
basis properties 1) and 2) hold for $\mathfrak G'$ with respect to $\mathsf{H}'$.

\section*{§ 2. Exclusion of basis properties 4) and 5).}

We now show that the domains $\mathfrak G$ need satisfy none of the remaining
basis properties. First, properties 4) and 5) will be excluded by replacing the
integral domain $[\mathsf{H}]$ in Zermelo's construction with a domain of integral
rational ``functionals.''

According to Weber,\footnote{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe,
§§ 96 and 97.} a \emph{rational functional} is any rational function with
rational-number coefficients in the following uniquely determined representation:
\[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\]
where $E_1$ and $E_2$ are relatively prime primitive polynomials with
rational-integer coefficients, and $a$ is a positive rational number (the
absolute value of $A$). If, in particular, $a$ is a \emph{rational integer}, then
$A$ is called an \emph{integral rational functional}. \NFolio{9}{107}The integral rational
functionals thus include, as special cases, the rational integers and the
polynomials with rational-integer coefficients, whereas nonintegral rational
numbers and polynomials with nonintegral rational coefficients count as
fractional rational functionals.

\emph{Let the domain $\mathfrak G$ now consist of the totality $\mathfrak J$ of
all integral rational functionals of finitely many basis elements $\eta$ at a
time, together with all functions algebraically integral over $\mathfrak J$} ---
that is, functions satisfying some equation whose leading coefficient is unity
and whose remaining coefficients are integral rational functionals.

The verification of properties I--IV for $\mathfrak G$ is exactly parallel to
the corresponding argument for Zermelo's domain and will only be indicated
briefly. First, II and III are immediate, since $\mathfrak G$ contains the
Zermelo domain $\mathfrak G_\eta$ as a subdomain. By Gauss's theorem for
polynomials with rational-integer coefficients, sums, differences, and products
of integral rational functionals are again \emph{integral} rational functionals;
hence $\mathfrak J$ forms an integral domain, and familiar
arguments\footnote{Compare, for example, Weber, § 97, 8.} then show that
$\mathfrak G$ is likewise an integral domain, establishing I. The extended
Gauss theorem\footnote{Weber, § 20, 5.} further yields the two lemmas: ``If $z$
is algebraically integral over $\mathfrak J$ by virtue of \emph{any} equation,
then it is so also by virtue of the \emph{irreducible} equation satisfied by $z$
over the field of all rational functionals,''\footnote{Compare Weber, § 97, 4.}
and ``the equation satisfied by an algebraic number and irreducible over the field
of all rational numbers remains irreducible over the field of all rational
functionals.'' Thus $\mathfrak G$ can contain no nonintegral algebraic number;
this proves IV and hence all the abstract properties I--IV.

\emph{Under no well-ordering, however, can a basis be selected from
$\mathfrak G$ in such a way that $\mathfrak G$ excludes all nonintegral rational
and algebraic functions of the basis elements.} For let $z(\eta)$ be any function
of the domain chosen as a basis element, and hence defined by an equation
\[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\]
where
\(
 A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}
\)
are integral rational functionals. Then $\frac{a_k}{z}$ belongs to
$\mathfrak G$, as do $\frac{a_k}{\sqrt z}$, $\frac{a_k}{\sqrt[3]z}$, and so
forth.\footnote{Quite analogously, every algebraic function of the $\eta$ can be
turned into an element of the functional domain $\mathfrak G$ by multiplication
by a rational integer. Thus this domain has the property that \emph{every complex
number can be represented as the quotient of an element of $\mathfrak G$ by a
rational integer} --- in analogy with the algebraic numbers.} Thus \emph{basis
properties 4) and 5) are excluded for the totality of the domains $\mathfrak G$.}

\textbf{Remark.} An example in § 3 will \NFolio{9}{108}show that, under every well-ordering,
$\mathfrak G$ may also contain fractional rational functionals without containing
a nonintegral rational or algebraic number.

\section*{§ 3. Exclusion of basis property 3).}

To exclude basis property 3), we use a generalized \emph{module domain} in which
the arguments of the polynomials belonging to the domain are no longer the
indeterminates themselves, but all integral algebraic functions of those
indeterminates,\footnote{By ``integral algebraic functions'' we shall always mean
functions with \emph{integral} coefficients; that is, functions satisfying some
equation whose leading coefficient is unity and whose remaining coefficients are
polynomials in the $\eta$ with algebraic-integer coefficients --- polynomials
from $[\mathsf{H}]$. In particular, all polynomials from $[\mathsf{H}]$ are integral algebraic
functions.} while the indeterminates themselves serve as a module basis.

Let $\mathfrak G$ consist of \emph{all elements}
\begin{equation}
 z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\tag{1}
\end{equation}
\emph{where $\alpha$ ranges over all algebraic integers,
$\eta_1\cdots\eta_t$ over all basis elements, and, for each fixed combination
$\eta_1\cdots\eta_t$, each of the functions
$g_1(\eta)\cdots g_t(\eta)$ independently ranges over all integral algebraic
functions of the $\eta$.}\footnote{The module property applies to the elements
$z-\alpha$.}

It is easy to verify properties I--IV for this module domain. First, I holds
because the sum, difference, and product of two elements $z$ again have the form
(1). The domain $\mathfrak G$ also contains all basis elements $\eta$, as well as
all elements $\eta\cdot g(\eta)$, where $g(\eta)$ ranges over all integral
algebraic functions of the $\eta$. Hence all integral algebraic functions of the
$\eta$, and therefore all algebraic functions of the $\eta$ whatsoever, can be
represented as quotients of two elements of $\mathfrak G$, which proves II. The
representation (1) includes, in particular, all algebraic integers --- take
$g_1=0\cdots g_t=0$ --- but $z$ cannot equal a nonintegral algebraic number. For
if $z$ represents an algebraic number $\beta$, the identity
\[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\]
in \NFolio{9}{109}the $\eta$ necessarily implies $\beta=\alpha$. This follows upon making the
specialization
\[
 \eta_1=0\cdots \eta_t=0,
\]
under which the multipliers $g_1(\eta)\cdots g_t(\eta)$ remain finite, since as
integral algebraic functions they specialize to integral algebraic functions or
numbers.\footnote{This more detailed proof of IV is given because of the
generalized example at the end of the section. Here it would suffice to observe
that, by construction, $z$ is an integral algebraic function.} Thus conditions
I--IV hold for $\mathfrak G$.

\emph{Under no well-ordering, however, can a basis be selected from
$\mathfrak G$ in such a way that all integral algebraic functions of the basis
elements belong to $\mathfrak G$.} For let $z(\eta)$ be any function in the
domain selected as a basis element --- and thus one that genuinely involves the
indeterminates $\eta$. We shall show that the functions
\(
 \zeta=\sqrt[\nu]{z-\alpha}
\)
cannot belong to $\mathfrak G$ once $\nu$ exceeds some finite bound depending on
$z$.

Indeed, suppose that $\zeta$ belongs to $\mathfrak G$. By (1), it then has the form
\[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\]
where again $h_1(\eta)\cdots h_\tau(\eta)$ are integral algebraic functions of
the $\eta$, while $\eta_{i_1}\cdots\eta_{i_\tau}$ are arbitrary basis elements
and may, in particular, coincide with $\eta_1\cdots\eta_t$. We must first show
that the algebraic integer $\gamma$ is zero. Since
$h_1(\eta)\cdots h_\tau(\eta)$ are integral algebraic functions, setting
$\eta_{i_1}=0\cdots\eta_{i_\tau}=0$ makes $\zeta$ equal to $\gamma$, whatever the
values of the remaining $\eta$. In particular, $\zeta$ equals $\gamma$ under the
specialization
\[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\]
Under this specialization, however, the function $(z-\alpha)$ vanishes by (1),
and hence so does $\zeta$. Consequently $\gamma=0$, and
\[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\]
Raising this equation to the $\nu$-th power gives
\[
 \zeta^\nu=z-\alpha=F_\nu(\eta),
\]
where $F_\nu(\eta)$ denotes a homogeneous, nonzero form of degree $\nu$ in
$\eta_{i_1}\cdots\eta_{i_\tau}$ whose coefficients are integral algebraic
functions of the $\eta$. Now $z-\alpha$, which by (1) is an \emph{integral}
algebraic function of the $\eta$, satisfies an equation irreducible over $[\mathsf{H}]$:
\[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\]
where the final coefficient $C(\eta)$ --- the product of $(z-\alpha)$ and its
conjugates --- is a polynomial of some degree $\lambda$. On the other hand,
multiplying $F_\nu(\eta)$ by the \NFolio{9}{110}corresponding conjugates in
$z-\alpha=F_\nu(\eta)$ gives
\[
 C(\eta)=G_{\nu\varkappa}(\eta),
\]
where $G_{\nu\varkappa}(\eta)$ is a homogeneous form of degree $\nu\varkappa$ in
$\eta_{i_1}\cdots\eta_{i_\tau}$ whose coefficients are polynomials in the
$\eta$. Thus $G_{\nu\varkappa}$ has degree at least $\nu\varkappa$ in the $\eta$, so that
$\lambda\geqq\nu\varkappa$. In other words, \emph{the functions
$\sqrt[\nu]{z-\alpha}$ for which $\nu>\frac{\lambda}{\varkappa}$ do not belong to
$\mathfrak G$. Basis property 3) is therefore excluded for the totality of the
domains $\mathfrak G$.}

\textbf{Remark.} A slight generalization of the domain just constructed yields a
domain $\mathfrak G$ that also contains \emph{fractional functionals} under every
well-ordering. Let $\mathfrak G$ consist of all elements
\[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\]
where $\gamma(\eta)$ now ranges over all algebraically integral functions of the
$\eta$, \emph{not necessarily having integral coefficients}. The verification of properties
I--IV remains the same as above. But along with every function $z$,
$\mathfrak G$ also contains $a\cdot(z-\alpha)$, where $a$ is an arbitrary
rational or fractional algebraic number; hence fractional functionals occur under
every well-ordering.

\section*{§ 4. The most general domains of algebraically integral
transcendental numbers.}

For convenience in formulating what follows, we introduce the expression
``\emph{an element $z$ is algebraically integral over $\mathfrak T$}.'' This
means that $z$ satisfies \emph{some} equation whose leading coefficient is unity
and whose remaining coefficients are integral polynomials in elements of
$\mathfrak T$, where $\mathfrak T$ is any given domain.\footnote{When
$\mathfrak T$ is an integral domain, the leading coefficient is unity and the
remaining coefficients are elements of $\mathfrak T$.}

A domain $\mathfrak T$ is called \emph{closed under algebraic integrality} if it
satisfies the following condition (compare the introduction):
\begin{enumerate}
\item[V.] Every element algebraically integral over $\mathfrak T$ belongs to
$\mathfrak T$.
\end{enumerate}

We first show that the \emph{abstract property} V belongs to the Zermelo domain
$\mathfrak G_\eta$. Suppose that an element $z$ is algebraically integral over
$\mathfrak G_\eta$ by virtue of an equation $f(z)=0$. Multiplying $f(z)$ by its
conjugates over $[\mathsf{H}]$ shows that $z$ is also algebraically integral over $[\mathsf{H}]$ and
hence belongs to $\mathfrak G_\eta$. The functional domain considered in § 2 is
shown in the same way to be closed under algebraic integrality.

The module domain considered in § 3, which lacks basis property 3), shows that
property V does not belong to every domain $\mathfrak G$. More precisely, § 3
showed that the module domain is not closed under algebraic \NFolio{9}{111}integrality with
respect to \emph{any transcendental} element of the domain, whereas by III and IV
it is, of course, so closed with respect to \emph{every algebraic} element of the
domain.

This leads us to single out from the totality of domains $\mathfrak G$ those that
also possess abstract property V; they will be called ``\emph{domains
$\mathfrak H$ of algebraically integral transcendental numbers}.''

Let $\mathfrak H$ be such a domain, and let $\mathsf{H}$ be an algebraic basis of all the
numbers in $\mathfrak H$; by II, $\mathsf{H}$ is at the same time an algebraic basis of
\emph{all} numbers. By III, I, and V, $\mathfrak H$ contains, besides $\mathsf{H}$, all
integral algebraic functions of the $\eta$ --- the Zermelo domain
$\mathfrak G_\eta$. Thus, in analogy with § 1: \emph{Every domain $\mathfrak H$
of algebraically integral transcendental numbers can be constructed by means of
an algebraic basis of all numbers in such a way that $\mathfrak H$ contains the
Zermelo domain $\mathfrak G_\eta$ as a subdomain.}

Now let $\mathsf{H}$ be any algebraic basis of all numbers, and let
$\mathfrak M(\mathfrak H)$ denote the totality of all domains $\mathfrak H$ that
contain $\mathsf{H}$. Every domain $\mathfrak H$ in $\mathfrak M(\mathfrak H)$ contains,
as just proved, the Zermelo domain $\mathfrak G_\eta$ as a subdomain; and since
$\mathfrak G_\eta$ is itself a domain $\mathfrak H$, it is the \emph{greatest
common subdomain, or intersection, of all domains $\mathfrak H$ in
$\mathfrak M(\mathfrak H)$}. This defines $\mathfrak G_\eta$ abstractly. It also
follows directly that $\mathfrak M(\mathfrak H)$ is closed under intersections;
that is, the intersection of all the domains $\mathfrak H$ in any subsystem of
$\mathfrak M(\mathfrak H)$ again belongs to $\mathfrak M(\mathfrak H)$. Indeed,
I and V hold for the intersection; II and III follow because
$\mathfrak G_\eta$ is a subdomain, and IV because the intersection is a subdomain
of each $\mathfrak H$.

As the functional-domain example in § 2 shows, domains $\mathfrak H$ generally
contain functions in addition to those in $\mathfrak G_\eta$. Let $\psi(\eta)$
be one such rational or algebraic function of the $\eta$. By I, $\mathfrak H$
then also contains every integral rational combination of $\psi$ and finitely
many functions from $\mathfrak G_\eta$. The resulting integral domain ---
consisting of all polynomials in $\psi$ with coefficients in
$\mathfrak G_\eta$ --- will be denoted by $[\mathfrak G_\eta,\psi]$, and the
process producing it will be called the ``\emph{rationally integral adjunction of
$\psi$ to $\mathfrak G_\eta$}.'' By V, $\mathfrak H$ also contains all functions
algebraically integral over $[\mathfrak G_\eta,\psi]$. The resulting domain will
be denoted by $\{\mathfrak G_\eta,\psi\}$, and the process producing it will be
called the ``\emph{algebraically integral adjunction of $\psi$ to
$\mathfrak G_\eta$}.'' The domain $\{\mathfrak G_\eta,\psi\}$ consists of all
integral algebraic functions of $\psi$ with coefficients in
$\mathfrak G_\eta$, and is therefore an integral domain by familiar
arguments.\footnote{Compare, for example, Weber, § 97, 6 and 7.}

We show that $\{\mathfrak G_\eta,\psi\}$ is also closed under algebraic
integrality, and hence satisfies condition V. Indeed, suppose $z$ is
algebraically integral over $\{\mathfrak G_\eta,\psi\}$ by virtue of an equation
\[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\]
where $a\cdots c$, being elements of $\{\mathfrak G_\eta,\psi\}$, satisfy
equations with coefficients in $[\mathfrak G_\eta,\psi]$:
\[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0.
\end{gathered}
\]
Let the roots of \NFolio{9}{112}these equations be
$a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$. Forming the product
over all combinations of these roots gives
\[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}).
\]
The leading coefficient of $g(z)$ is unity, and its remaining coefficients are
elements of $[\mathfrak G_\eta,\psi]$; consequently $z$ belongs to
$\{\mathfrak G_\eta,\psi\}$.\footnote{Thus, defining algebraic integrality by
\emph{some} equation makes the notion of irreducibility over a base field
unnecessary for the proofs of I and V. Compare § 2, where the lemma that passes
from the definition by an arbitrary equation to the irreducible equation is
needed only to prove IV. Since that lemma no longer holds in general here, IV
must be imposed on the function $\psi$ as a separate condition.}

Thus the domain $\{\mathfrak G_\eta,\psi\}$ has properties I and V and, because
$\mathfrak G_\eta$ is a subdomain, also II and III. Whether IV holds depends on
the choice of $\psi$. For example, IV fails for
$\psi=\frac{1}{n\cdot\eta}$, since $\frac1n$ then belongs to the domain; but by
§ 2 it holds for $\psi=\frac1\eta$, and also for $\psi=\frac{\eta}{n}$. Indeed,
in the latter case, if a function in $\{\mathfrak G_\eta,\psi\}$ represents an
algebraic number, its value is unchanged upon setting $\eta=0$; it thereby
specializes to a function in $\mathfrak G_\eta$, and hence to an algebraic
integer.

\emph{Thus $\{\mathfrak G_\eta,\psi\}$ becomes a domain $\mathfrak H$ as soon as
$\psi$ is required to ensure that no nonintegral algebraic number enters the
domain through the algebraically integral adjunction.}

In precisely the same way, one defines the rationally integral and,
respectively, algebraically integral adjunction to $\mathfrak G_\eta$ of an
arbitrary system $\mathfrak S$ of rational or algebraic functions of the $\eta$.
The rationally integral adjunction produces the integral domain
$[\mathfrak G_\eta,\mathfrak S]$, consisting of all integral polynomials in
finitely many elements of $\mathfrak G_\eta$ and $\mathfrak S$ at a time. The
algebraically integral adjunction produces the domain
$\{\mathfrak G_\eta,\mathfrak S\}$, consisting of all elements algebraically
integral over $[\mathfrak G_\eta,\mathfrak S]$. Exactly as \NFolio{9}{113}above, one shows that
the integral domain $\{\mathfrak G_\eta,\mathfrak S\}$ is closed under
algebraic integrality and also satisfies II and III. Thus, as above:

\emph{$\{\mathfrak G_\eta,\mathfrak S\}$ becomes a domain $\mathfrak H$ as soon
as $\mathfrak S$ is required to ensure that no nonintegral algebraic number
enters the domain through the algebraically integral adjunction} --- that is, as
soon as $\mathfrak S$ is an admissible system.\footnote{More generally, the same
argument shows that if $\mathfrak T$ is any domain and $\{\mathfrak T\}$ denotes
the totality of elements algebraically integral over $\mathfrak T$, then
$\{\mathfrak T\}$ is closed under algebraic integrality.}

It is important that the converse also holds: as $\mathfrak S$ ranges over all
admissible systems, the domains $\{\mathfrak G_\eta,\mathfrak S\}$ actually
exhaust all domains $\mathfrak H$ in $\mathfrak M(\mathfrak H)$. Indeed, let
$\mathfrak H$ be any domain in $\mathfrak M(\mathfrak H)$, and let
$\mathfrak L=\mathfrak H-\mathfrak G_\eta$ denote the system of all functions in
$\mathfrak H$ that do not belong to $\mathfrak G_\eta$. By V, $\mathfrak H$
contains $\{\mathfrak G_\eta,\mathfrak L\}$ as a subdomain. Conversely,
$\{\mathfrak G_\eta,\mathfrak L\}$ contains both $\mathfrak G_\eta$ and
$\mathfrak L$ and, since these are disjoint and together comprise
$\mathfrak H$, it contains $\mathfrak H$. Hence
$\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$; and since $\mathfrak H$ satisfies
IV, $\mathfrak L$ is of course an admissible system.\footnote{It may already
suffice to adjoin a subsystem of $\mathfrak L$. For example, the functional
domain of § 2 is obtained by algebraically integral adjunction to
$\mathfrak G_\eta$ of all integral rational functionals except the polynomials.}

As $\mathsf{H}$ ranges over every possible algebraic basis,
$\mathfrak M(\mathfrak H)$ ranges, as proved at the outset, over the totality of
all domains $\mathfrak H$. The results of this section therefore give a complete
answer to the question of the most general domains $\mathfrak H$ of
algebraically integral transcendental numbers:
\begin{enumerate}
\item[a)] \emph{The intersection of all domains $\mathfrak H$ in
$\mathfrak M(\mathfrak H)$ is the Zermelo domain $\mathfrak G_\eta$, which is
itself a domain $\mathfrak H$; $\mathfrak M(\mathfrak H)$ is closed under
intersections.}
\item[b)] \emph{Every domain $\mathfrak H$ in $\mathfrak M(\mathfrak H)$ is
obtained by algebraically integral adjunction of an admissible system
$\mathfrak S$ to $\mathfrak G_\eta$. As $\mathsf{H}$ ranges over every possible algebraic
basis, $\mathfrak M(\mathfrak H)$ ranges over the totality of all domains
$\mathfrak H$.}\footnote{The admissible systems $\mathfrak S$ can be found as
follows. Place all nonintegral algebraic functions of the $\eta$ under some
well-ordering $\Omega$, and admit to $\mathfrak S$ every function except those
that, when algebraically integrally adjoined to $\mathfrak G_\eta$ and the
previously admitted functions, produce a nonintegral algebraic number. The
procedure may be stopped at any point. As $\Omega$ ranges over all well-orderings
and, for each fixed $\Omega$, the procedure is stopped at every possible point,
all admissible systems $\mathfrak S$ are exhausted.}
\end{enumerate}

\section*{§ 5. The most general domains of integral transcendental numbers, based on an algebraic basis.}

Let $\mathsf{H}$ be \NFolio{9}{114}any algebraic basis of all numbers, and let
$\mathfrak M(\mathfrak G)$ denote the totality of all domains $\mathfrak G$ that
contain $\mathsf{H}$, and hence $[\mathsf{H}]$. As $\mathsf{H}$ ranges over all possible bases,
$\mathfrak M(\mathfrak G)$ ranges over the totality of all domains
$\mathfrak G$; as in § 4, we may therefore restrict attention to the domains
$\mathfrak G$ in $\mathfrak M(\mathfrak G)$.

All domains $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ contain $[\mathsf{H}]$ as a
subdomain; but since $[\mathsf{H}]$ is not itself a domain $\mathfrak G$, one cannot
conclude as in § 4 that $[\mathsf{H}]$ is their greatest common subdomain. That it is so
nevertheless is shown by a countable family of domains $\mathfrak G$ in
$\mathfrak M(\mathfrak G)$, obtained by a slight generalization of the module
domain in § 3, which in fact have no common element outside $[\mathsf{H}]$.

\emph{For each fixed $\nu$, let the domains $\mathfrak G_\nu$
$(\nu=1,2,\ldots)$ consist of all elements}
\begin{equation}
z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\tag{1}
\end{equation}
\emph{where $f(\eta)$ ranges over all integral polynomials in the $\eta$;
$\eta_1\cdots\eta_t$ range over all basis elements; and, for each fixed
combination $\eta_1^\nu\cdots\eta_t^\nu$, each of the functions
$g_1(\eta)\cdots g_t(\eta)$ independently ranges over all integral algebraic
functions of the $\eta$.}

As in § 3, one sees that the domains $\mathfrak G_\nu$ possess the abstract
properties I--IV; $\mathfrak G_\nu$ contains only integral algebraic functions
and, when $\nu=1$, is identical with the domain of § 3. We now show that the
domains $\mathfrak G_\nu$ have no common elements apart from the polynomials
$f(\eta)$ in $[\mathsf{H}]$. Let $z$ be any integral algebraic, nonrational function of
the $\eta$ satisfying the following equation, irreducible over $[\mathsf{H}]$:
\begin{equation}
z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0,
\tag{2}
\end{equation}
where $\varkappa>1$, and let $\lambda$ be the largest of the degrees of the
polynomials $a_1(\eta)\cdots a_\varkappa(\eta)$. If $z$ belongs to
$\mathfrak G_\nu$, then $\zeta=z-f(\eta)$ satisfies the following equation,
which is likewise irreducible over $[\mathsf{H}]$:
\begin{equation}
\zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0.
\tag{3}
\end{equation}
By (1), the symmetric functions
$b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$ of the $\zeta$ have lowest-degree
terms of degrees at least $\nu,2\nu,\cdots,\varkappa\nu$, respectively. Comparing (2)
and (3) gives
\[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\]
Thus, if $\xi=z+\frac{a_1(\eta)}{\varkappa}$ satisfies
\begin{equation}
\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
\tag{4}
\end{equation}
then
\begin{equation}
 \xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};
 \qquad
 c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa},
\tag{5}
\end{equation}
where $b_1(\eta)$ \NFolio{9}{115}begins with terms of degree at least $\nu$. Comparison of (2)
and (4) shows that the $c_i(\eta)$ have degree $\varkappa$ in the coefficients
$a_i(\eta)$ of (2), and hence degree at most $\varkappa\lambda$ in the $\eta$; on the
other hand, all the $b_i(\eta)$ begin with terms of degree at least $\nu$. Thus,
choosing $\nu>\varkappa\lambda$, equation (5) gives
\[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{or}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\]
that is, contrary to our assumption, $z$ is rational in the $\eta$. It follows
that:

If $z$ is an integral algebraic, nonrational function of the $\eta$, then
$z$ cannot belong to any domain $\mathfrak G_\nu$ for which
$\nu>\varkappa\lambda$, or:

\emph{The intersection of all domains $\mathfrak G$ in
$\mathfrak M(\mathfrak G)$ is the integral domain $[\mathsf{H}]$, which is not itself
a domain $\mathfrak G$; consequently $\mathfrak M(\mathfrak G)$ is not closed
under intersections.}

Consequently, the construction of the most general domains $\mathfrak G$ by
means of an algebraic basis is less transparent than the construction of the
domains $\mathfrak H$. The domain $[\mathsf{H}]$ has properties I, III, and IV. If an
arbitrary system $\mathfrak S$ is adjoined rationally integrally, properties I
and III remain valid for the resulting integral domain
$[\mathsf{H},\mathfrak S]$, while IV becomes a separate condition on $\mathfrak S$. For
a domain $\mathfrak G$ to result, II must also be imposed as a condition on
$\mathfrak S$. Equivalently, for every field $\mathfrak K$ finite over
$(\mathsf{H})$\footnote{$(\mathsf{H})$ denotes the field of all rational functions of the $\eta$
with algebraic-number coefficients.}, there must exist a field $\mathfrak L$
finite over $\mathfrak K$ such that $[\mathsf{H},\mathfrak S]$ contains a primitive
element of $\mathfrak L$.\footnote{Compare § 7.} Conversely, every domain
$\mathfrak G$ in $\mathfrak M(\mathfrak G)$ can be represented in the form
$[\mathsf{H},\mathfrak S]$; hence all domains $\mathfrak G$ in
$\mathfrak M(\mathfrak G)$ are obtained as $\mathfrak S$ ranges over all systems
subject to these restrictions. The next section will reveal the structure of the
systems $\mathfrak S$ more simply by means of the ``rational basis,'' while also
giving a complete analogy with the theorems of § 4.

\section*{§ 6. The most general domains of integral transcendental numbers, based on a rational basis.}

In analogy with the algebraic basis, the rational basis is defined as follows:
``A system $\Theta$ of \NFolio{9}{116}numbers $\vartheta$ is called a rational basis of all
numbers if every number can be expressed rationally in $\Theta$ --- with
coefficients in $\mathsf{K}$\footnote{Rational functions are always to be understood as
having algebraic-number coefficients; these coefficients are included in the
definition because of III and IV. It would be more appropriate to require
rational-number coefficients both in III and IV and in the definition of the
rational basis. The arguments of §§ 6 and 7 remain literally unchanged if the
field $\mathsf{K}$ of all algebraic numbers is simply replaced by the field of all rational
numbers.} --- while, under at least one well-ordering, no basis number can be
expressed rationally --- with coefficients in $\mathsf{K}$ --- in terms of finitely many
preceding basis numbers.''\footnote{In contrast to linear and algebraic bases,
the ordering of the elements matters here. For example, in the ordering
$\eta,\sqrt{\eta}$ both elements must be admitted, whereas in the reverse
ordering only $\sqrt{\eta}$ need be admitted.}

Let a domain $\mathfrak G$ of integral transcendental numbers be placed under a
well-ordering $\Omega$. An element $z$ of $\mathfrak G$ may then be rationally
expressible in terms of finitely many preceding elements of $\mathfrak G$; that
is, it may satisfy an equation $z=\varphi(\zeta)$, where $\varphi(\zeta)$ is a
rational function of $\zeta_1,\ldots,\zeta_t$ with coefficients in $\mathsf{K}$. In
particular, every algebraic number $\alpha$ in the domain satisfies the equation
$z=\alpha$. The remaining elements $\vartheta$ of $\mathfrak G$ form a system
$\Theta$, which we shall show to be a rational basis of all elements of
$\mathfrak G$. By construction, each $\vartheta$ is rationally independent of
the preceding elements of $\Theta$. The induction argument\footnote{Compare
Zermelo, loc. cit., § 1.} further shows that every relation
$z=\varphi(\zeta)$ entails a relation $z=\psi(\vartheta)$. Otherwise there would be
a first element $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$ that could not be expressed
rationally in the $\vartheta$, although the preceding
$\zeta_1,\ldots,\zeta_t$ were rational functions of the $\vartheta$ --- a
contradiction. By II, $\Theta$ is at the same time a rational basis of all
numbers. By III and I, $\mathfrak G$ contains, besides $\Theta$, the integral
domain $[\Theta]$ of all integral polynomials in the $\vartheta$ as a subdomain,
whereas by IV, $[\Theta]$ contains no nonintegral algebraic number. Thus the
rational basis $\Theta$ of all numbers satisfies the side condition that the
integral domain $[\Theta]$ derived from it contain no nonintegral algebraic
number;\footnote{That this is a genuine condition follows, for example, because
the two elements $\eta,\frac1{2\sqrt{\eta}}$ are not admissible as basis
elements, whereas $\eta,\frac1{\sqrt{\eta}}$ are.} $\Theta$ is a \emph{rational
basis with side condition} \NFolio{9}{117}for all numbers. Thus, in analogy with § 2:
\emph{Every domain $\mathfrak G$ can be constructed by means of a rational basis
with side condition in such a way that $\mathfrak G$ contains the integral
domain $[\Theta]$ as a subdomain.}

Let $\Theta$ be any rational basis with side condition for all numbers --- its
existence being assured by the existence of the domains $\mathfrak G$. Let
$\mathfrak N(\mathfrak G)$ denote the totality of all domains $\mathfrak G$ that
contain $\Theta$, and hence $[\Theta]$. As $\Theta$ ranges over all possible
bases with side condition, $\mathfrak N(\mathfrak G)$ ranges, by the preceding,
over the totality of all domains $\mathfrak G$; we may therefore again restrict
attention to the domains $\mathfrak G$ in $\mathfrak N(\mathfrak G)$.

Now $[\Theta]$ is itself a domain $\mathfrak G$: every number can be expressed
rationally in terms of $\Theta$, and hence as the quotient of two polynomials in
$[\Theta]$; by construction, $[\Theta]$ also satisfies the remaining conditions
I, III, and IV. \emph{Thus $[\Theta]$ is the greatest common subdomain, or
intersection, of all domains $\mathfrak G$ in $\mathfrak N(\mathfrak G)$.
Moreover, $\mathfrak N(\mathfrak G)$ is closed under intersections; that is, the
intersection of all domains $\mathfrak G$ in any subsystem of
$\mathfrak N(\mathfrak G)$ also belongs to $\mathfrak N(\mathfrak G)$.} Indeed,
I holds for the intersection; II and III follow because $[\Theta]$ is a
subdomain, and IV because the intersection is a subdomain of a domain
$\mathfrak G$.

The rationally integral adjunction to $[\Theta]$ of an arbitrary system
$\mathfrak S$ of rational functions of the $\vartheta$ --- every algebraic
function of the $\vartheta$ can, by the property of the rational basis, be
expressed rationally in terms of certain other $\vartheta$ --- produces an
integral domain $[\Theta,\mathfrak S]$ with properties I, II, and III. It is
therefore a domain $\mathfrak G$ as soon as $\mathfrak S$ is an ``admissible
system,'' meaning that no nonintegral algebraic number enters the domain through
the rationally integral adjunction. Conversely, every domain $\mathfrak G$ in
$\mathfrak N(\mathfrak G)$ admits a representation $[\Theta,\mathfrak S]$ if
$\mathfrak S$ is taken to be the residual system $\mathfrak G-[\Theta]$. Thus,
in complete analogy with § 4, the following results hold for the most general
domains $\mathfrak G$:
\begin{enumerate}
\item[a)] \emph{The intersection of all domains $\mathfrak G$ in
$\mathfrak N(\mathfrak G)$ is the integral domain $[\Theta]$, which is itself
a domain $\mathfrak G$; $\mathfrak N(\mathfrak G)$ is closed under
intersections.}
\item[b)] \emph{Every domain $\mathfrak G$ in $\mathfrak N(\mathfrak G)$ is
obtained by rationally integral adjunction of an admissible system $\mathfrak S$
to $[\Theta]$. As $\Theta$ ranges over all possible rational bases with side
condition, $\mathfrak N(\mathfrak G)$ ranges over the totality of all domains
$\mathfrak G$.}\footnote{For the most general admissible systems $\mathfrak S$,
the statement in § 4 applies with ``rational'' in place of ``algebraic.''}
\end{enumerate}

\textbf{Remark.} If an algebraic basis $\mathsf{H}$ of all elements of $\Theta$ is
selected from $\Theta$, \NFolio{9}{118}then $\mathsf{H}$ is at the same time an algebraic basis of all
numbers. Conversely, every algebraic basis can be extended to a rational basis by
placing $\mathsf{H}$ first in the well-ordering. Accordingly, the construction in § 5 of
the domains $\mathfrak G$ by means of an algebraic basis can be interpreted as
follows: divide the system $\mathfrak S$ to be adjoined to $[\mathsf{H}]$ into two
subsystems, $\mathfrak S_1$ and $\mathfrak S_2$. Adjoining $\mathfrak S_1$
amounts to extending $\mathsf{H}$ to a rational basis with side condition, after which an
admissible system $\mathfrak S_2$ is adjoined rationally integrally.

\section*{§ 7. Construction of the most general rational basis with side condition.}

The results of the preceding section require a supplement. Although the
\emph{existence} of a rational basis with side condition for all numbers was
proved there, no method was given for constructing one from a prescribed
well-ordering. Because of the side condition, the construction is more involved
when one starts with the field of all complex numbers rather than with a domain
$\mathfrak G$.\footnote{In § 6 b), it would suffice to let $\Theta$ range only
over those special rational bases that consist of an algebraic basis together
with algebraically integral functions of the basis elements; the side condition
is then satisfied automatically. To see this, one need only use § 6 to extend an
algebraic basis selected from $\mathfrak G$ to a rational basis, and then multiply
each nonintegral algebraic function of the $\eta$ in the resulting basis by a
suitably chosen polynomial in the $\eta$; this preserves the basis property. The
same construction transfers unchanged to the field of all complex numbers. The
question arising from § 6 concerning the most general rational basis with side
condition is, however, also of independent interest.}

Place the field of all complex numbers under a well-ordering $\Omega$. Elements
of three kinds may then occur:
\begin{enumerate}
\item[1.] Elements $y$ whose rationally integral adjunction to the preceding
basis elements --- recursively defined in 3. ---\footnote{The induction argument
shows that such a recursive definition is possible.} causes a nonintegral
algebraic number to enter the resulting integral domain. If no basis element
precedes $y$, this domain consists of all integral polynomials in $y$. In
particular, every nonintegral algebraic number is an \NFolio{9}{119}element $y$, since the
resulting integral domain contains $y=\beta$.
\item[2.] Elements $z$ that do not have property 1 but can be expressed
rationally in terms of finitely many preceding numbers other than the $y$; thus
they satisfy a relation $z=\varphi(\zeta_1\cdots\zeta_t)$, where $\varphi$ is a
rational function with coefficients in $\mathsf{K}$ and none of the $\zeta$ is a $y$. In
particular, all algebraic integers $\alpha$ belong here, since they do not have
property 1 and satisfy the relation $z=\alpha$.
\item[3.] Elements $\vartheta$ for which neither 1 nor 2 holds; these will be
called basis elements. In particular, the first transcendental number
$\vartheta_0$ in the well-ordering is such a basis element: the integral
polynomials in $\vartheta_0$ cannot represent a nonintegral algebraic number, and
$\vartheta_0$ cannot depend rationally on the preceding algebraic numbers.
\end{enumerate}

\emph{We shall now prove that the system $\Theta$ of all basis elements
$\vartheta$ is a rational basis with side condition for all numbers.}

Since no element $y$ occurs among the $\vartheta$, the integral domain
$[\Theta]$ cannot contain a nonintegral algebraic number; thus the side condition
is satisfied. Since no element $z$ occurs among the $\vartheta$ either, every
$\vartheta$ is rationally independent of the preceding basis elements. Exactly
as in § 6, the induction argument further shows that every relation
$z=\varphi(\zeta)$ in which none of the $\zeta$ is a $y$ entails a relation
$z=\psi(\vartheta)$. Hence all elements $z$ can be expressed rationally in the
$\vartheta$.

It remains to prove the more difficult assertion that the $y$ can likewise be
expressed rationally in the $\vartheta$. We first show that the $y$ depend
algebraically on the $\vartheta$. By assumption, for each $y$ there is at least
one nonintegral algebraic number $\beta$ admitting a representation
\begin{equation}
\beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\tag{1}
\end{equation}
where $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ are polynomials in $[\Theta]$ and
hence cannot represent nonintegral algebraic numbers. If $y$ were algebraically
independent of the $\vartheta$, equation (1) would be an identity in $y$, giving
$\beta=f_0(\vartheta)$ in contradiction to the properties of $[\Theta]$.

To deduce rational dependence from algebraic dependence, select from $\Theta$ an
algebraic basis $\mathsf{H}$ of all elements of $\Theta$. Since every $y$ is an algebraic
function of the $\vartheta$, it is then also algebraically dependent on the
$\eta$; thus $y=y(\eta)$ determines an algebraic extension field
$(\mathsf{H},y(\eta))$ of $(\mathsf{H})$. Because every $\eta$ is also an element $\vartheta$, the
proof of rational dependence \NFolio{9}{120}reduces to showing that every such field has a
primitive element that is a rational function of the $\vartheta$. More
precisely, we shall show that multiplying $y(\eta)$ by a polynomial in the
$\eta$ makes it lose property 1, and hence turns it into such an element.

As is well known, only finitely many intermediate fields lie between $(\mathsf{H})$ and
$(\mathsf{H},y)$. Let $\mathfrak L_0=(\mathsf{H}),\mathfrak L_1,\ldots,\mathfrak L_\sigma$ be those among them
that possess a primitive element expressible rationally in the $\vartheta$, so
that every element of the field is a rational function of the $\vartheta$. This
condition is always satisfied at least for $\mathfrak L_0=(\mathsf{H})$. Write the primitive
function belonging to $\mathfrak L_i$ as
$\frac{g_i(\vartheta)}{h_i(\vartheta)}$, where $g_i$ and $h_i$ are polynomials in
$[\Theta]$. Then, for a suitably chosen integer $\alpha_i$, the polynomial in
$[\Theta]$
\[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta)
\]
is a primitive function of $\mathfrak L_i$, or of an algebraic field over
$\mathfrak L_i$,\footnote{Compare the end of § 5.} and every function $\psi(\eta)$ in
$\mathfrak L_i$ admits a representation
\begin{equation}
\psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)},
\tag{2}
\end{equation}
where $a(\eta),a_1(\eta),\ldots,a_\varkappa(\eta)$ are integral polynomials in the
$\eta$; consequently $A(\eta,\zeta_i)$ and $a(\eta)$ are elements of $[\Theta]$.

By (2), the irreducible equation satisfied by $y$ over $\mathfrak L_i$ has the form
\[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\]
and all its coefficients belong to $[\Theta]$. The function
$y_i=f^{(i)}(\eta)\cdot y$ then satisfies the following equation, likewise
irreducible over $\mathfrak L_i$:
\[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)=0.
\]
It follows that $y_i$ is algebraically integral over $[\mathsf{H},\zeta_i]$; the same holds
for the product of $y_i$ with any polynomial in the $\eta$. In particular, the
function
\begin{equation}
Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\tag{3}
\end{equation}
is algebraically integral over every domain $[\mathsf{H},\zeta_i]$, by virtue in each case
of the following equation, irreducible over $\mathfrak L_i$:
\begin{equation}
Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\tag{4}
\end{equation}
We now show that $Y$ is the desired primitive element expressible rationally in
the $\vartheta$. Suppose that an algebraic number $\gamma$ is represented by $Y$
and $[\Theta]$:
\begin{equation}
\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu,
\tag{5}
\end{equation}
where $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}are polynomials in $[\Theta]$.
Consider the irreducible equation satisfied by $Y$ over the field generated by
the coefficient domain in (5),
$\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$. As is well known, this
is the irreducible equation of $Y$ over the intersection of $\mathfrak K$ and
$(\mathsf{H},Y)$, an intermediate field between $(\mathsf{H})$ and $(\mathsf{H},Y)$. By (3), $(\mathsf{H},Y)$ is
identical with $(\mathsf{H},y)$. Moreover, every element of $\mathfrak K$, and hence every
element of the intersection field, is expressible rationally in finitely many
$\vartheta$; the intersection field must therefore be one of
$\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$, say $\mathfrak L_\tau$. By (4), the desired
irreducible equation consequently has degree $\lambda_\tau$ and is
\begin{equation}
Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
\tag{6}
\end{equation}
with coefficients that are polynomials from $[\Theta]$. By means of (6), equation
(5) can be rewritten as
\begin{equation}
\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
\tag{7}
\end{equation}
where $K_0(\vartheta),K_1(\vartheta),\cdots$ belong to $\mathfrak K$ and are at
the same time polynomials in $[\Theta]$. Since $\gamma$ is an algebraic number,
(7) is a relation in $Y$ of degree less than $\lambda_\tau$ and must therefore
hold \emph{identically} in $Y$. Hence
\[
 \gamma=K_0(\vartheta),
\]
so $\gamma$ belongs to $[\Theta]$ and is consequently an algebraic integer.

As $\gamma$ ranges over all algebraic numbers representable by $Y$ and
$[\Theta]$, the intersection of $(\mathsf{H},Y)$ with the corresponding field
$\mathfrak K$ can range only over the fields
$\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$, so all the preceding arguments remain
valid. Thus \emph{the rationally integral adjunction of $Y$ to $[\Theta]$ cannot
represent any nonintegral algebraic number}. Hence $Y$ no longer has property 1;
by 2 or 3, it is an element $z$ or $\vartheta$ and is therefore expressible
rationally in finitely many $\vartheta$. By (3), the same holds for $y$:
\emph{$\Theta$ has been proved to be a rational basis of all numbers.}
Conversely, placing $\Theta$ first in the well-ordering shows that every rational
basis with side condition can be constructed according to 1, 2, and 3. We have
therefore proved: \emph{The construction given by 1, 2, and 3 yields the most
general rational basis with side condition for all numbers.}

\section*{§ 8. Classification of the domains $\mathfrak G$ and $\mathfrak H$ into classes.\footnote{Compare E. Steinitz, Algebraische Theorie der Körper, Crelle's Journal 137 (1910), especially §§ 23 and 24. (Section 23 already proves the existence of an algebraic basis.)}}

Alongside the question of the most general domains $\mathfrak G$ \NFolio{9}{122}and
$\mathfrak H$ arises the further question of the \emph{essentially different}
domains, which --- in a sense to be made more precise below --- cannot be
generated by the same principle of construction. This leads to a classification
of these domains into classes.

\emph{Two domains will be said to belong to the same class, or to be isomorphic,
if their elements can be placed in one-to-one correspondence so that the sum and
product of any two elements of one domain correspond to the sum and product of
the corresponding elements of the other.} It follows from this definition that
under every isomorphism zero and unity correspond to themselves, and that every
algebraic relation among finitely many elements is preserved for the
corresponding elements, and conversely. Thus all rational numbers, as well as
unity, correspond to themselves. The totality of the algebraic numbers --- and
likewise the totality of the algebraic integers --- maps into itself, although an
individual algebraic number may well correspond to one of its conjugates.

First observe that every domain in $\mathfrak M(\mathfrak G)$, the totality of
all domains $\mathfrak G$ containing a fixed algebraic basis $\mathsf{H}$, is isomorphic
to a domain in the totality $\mathfrak M^*(\mathfrak G)$ associated with any
other algebraic basis $\mathsf{H}^*$. Indeed, the field of all complex numbers is obtained
from every algebraic basis by algebraic extension and consequently has the same
cardinality as the basis.\footnote{Steinitz, §§ 23 and 24.} Thus $\mathsf{H}$ and $\mathsf{H}^*$
have the same cardinality, and the desired isomorphism is obtained by matching
the basis elements $\eta_i$ with $\eta_i^*$.\footnote{This conclusion does not,
of course, hold for the sets $\mathfrak N(\mathfrak G)$ and
$\mathfrak N^*(\mathfrak G)$ associated with two rational bases $\Theta$ and
$\Theta^*$. Nor does the mutual rational expressibility of $\Theta$ and
$\Theta^*$ imply that $\mathfrak N(\mathfrak G)$ and
$\mathfrak N^*(\mathfrak G)$ are isomorphic; it does, however, establish an
isomorphism between the fields $(\Theta)$ and $(\Theta^*)$.} On the other hand,
$\mathfrak M(\mathfrak G)$ contains nonisomorphic, or essentially different,
domains $\mathfrak G$, as the examples in §§ 2, 3, and 5 show. Since an
isomorphism preserves all algebraic relations, an algebraic basis must correspond
to an algebraic basis; yet §§ 2 and 3 showed \NFolio{9}{123}that the functional and module
domains possess no algebraic basis for which all the basis properties of the
Zermelo domain hold. Since the functional domain of § 2 is closed under algebraic
integrality, the subset $\mathfrak M(\mathfrak H)$ likewise contains essentially
different domains $\mathfrak H$.

We now show, in analogy with the basis construction, how to select from
$\mathfrak M(\mathfrak G)$ a subset $\mathfrak L(\mathfrak G)$ whose domains
$\mathfrak G$ are all essentially different, while every domain in
$\mathfrak M(\mathfrak G)$ --- and hence every domain $\mathfrak G$ whatsoever
--- is isomorphic to a domain in $\mathfrak L(\mathfrak G)$. Place
$\mathfrak M(\mathfrak G)$ under a well-ordering $\Omega$. A domain
$\mathfrak G$ in $\mathfrak M(\mathfrak G)$ may then be isomorphic to a
preceding domain, or it may not. The domains isomorphic to no preceding domain
form a set $\mathfrak L(\mathfrak G)$ which, by construction, contains only
essentially different domains $\mathfrak G$. The induction argument further
shows that every domain in $\mathfrak M(\mathfrak G)$ is isomorphic to a domain
in $\mathfrak L(\mathfrak G)$. For if $\mathfrak G_1$ were the first domain for
which this failed, then either $\mathfrak G_1$ would itself belong to
$\mathfrak L(\mathfrak G)$, or it would be isomorphic to a preceding domain
$\mathfrak G_0$, which by hypothesis is isomorphic to a domain in
$\mathfrak L(\mathfrak G)$; the same would then hold for $\mathfrak G_1$. Since
every domain $\mathfrak G$ belongs to some set $\mathfrak M^*(\mathfrak G)$ and
is therefore isomorphic to a domain in $\mathfrak M(\mathfrak G)$,
\emph{$\mathfrak L(\mathfrak G)$ represents the totality of the classes of
domains $\mathfrak G$.}

Replacing the basis elements $\eta$ in a domain $\mathfrak G$ in
$\mathfrak L(\mathfrak G)$ by the elements $\eta^*$ of any other basis produces,
as shown above, a domain isomorphic to $\mathfrak G$. Conversely, let
$\mathfrak G^*$ be any domain isomorphic to some domain $\mathfrak G$ in
$\mathfrak L(\mathfrak G)$. If the basis elements $\eta$ correspond to elements
$\eta^*$ of $\mathfrak G^*$, then the latter again form an algebraic basis, and
$\mathfrak G^*$ contains the same algebraic functions of the $\eta^*$ that
$\mathfrak G$ contains of the $\eta$ --- or their conjugates. \emph{Thus every
domain isomorphic to $\mathfrak G$ is obtained by replacing the algebraic basis $\mathsf{H}$
in $\mathfrak G$ and in its conjugate
domains over $(\mathsf{H})$}\footnote{By II, the elements of these domains conjugate to
$\mathfrak G$ can certainly be expressed rationally in the elements of
$\mathfrak G$, but not necessarily as integral rational functions; the conjugate
domains may therefore differ from $\mathfrak G$.} \emph{--- whenever these
conjugate domains differ from $\mathfrak G$ --- by every possible algebraic basis.} From each fixed domain
$\mathfrak G_i$ in $\mathfrak L(\mathfrak G)$ one obtains in this way the class
$\mathfrak K_i$, containing all and only the domains isomorphic to
$\mathfrak G_i$, although each domain may occur more than once, or even
infinitely often. By the procedure above, one can select from $\mathfrak K_i$ a
subset $\mathfrak K_i^*$ that contains every domain isomorphic to
$\mathfrak G_i$ exactly once. As $\mathfrak K_i^*$ ranges over all classes, one
obtains the totality of all domains $\mathfrak G$, each \NFolio{9}{124}exactly once. To
characterize the class $\mathfrak K_i$, one may of course replace
$\mathfrak G_i$ by any other member of the class from which all domains in
$\mathfrak K_i$ can be derived as above. In summary:

\emph{A subset $\mathfrak L(\mathfrak G)$ can be selected from
$\mathfrak M(\mathfrak G)$ so that its domains $\mathfrak G$ correspond
one-to-one, without repetition, to the totality of the classes. The class
$\mathfrak K_i$ associated with $\mathfrak G_i$ is obtained by replacing $\mathsf{H}$
in $\mathfrak G_i$ and in its conjugates over
$(\mathsf{H})$ by every possible algebraic basis. If $\mathfrak K_i^*$ denotes all mutually distinct domains in
$\mathfrak K_i$, then, as $\mathfrak K_i^*$ ranges over all classes, the totality
of all domains $\mathfrak G$ is obtained, each domain exactly once.}\footnote{Here
$\mathfrak M(\mathfrak G)$ is to be constructed according to §§ 6 and 7: by § 7,
extend an algebraic basis $\mathsf{H}$ to every rational basis $\Theta$ with side condition
arising from it, and for each $\Theta$ form, by § 6 b), the totality
$\mathfrak N(\mathfrak G)$ of all domains $\mathfrak G$ containing $\Theta$.}

The analogous statement holds for the domains $\mathfrak H$ of algebraically
integral transcendental numbers.

\section*{§ 9. An example of a countably infinite collection of classes of domains $\mathfrak G$.}

The remarks on the constructions given in § 4 b) and § 6 b) show their
cardinality to be that of all well-orderings, hence $2^c$, where $c$ is the
cardinality of the continuum. This, however, gives no information about the
cardinality of the totality of all domains $\mathfrak G$ when each domain is
counted exactly once, and still less about the cardinality of all classes. To
show at least that the number of classes is not finite, we give an example ---
analogous to those in § 5 --- of countably infinitely many domains
$\mathfrak G$ that will prove to be essentially different and therefore yield
countably infinitely many classes.\footnote{The domains $\mathfrak G$ of § 5
likewise yield countably infinitely many classes, but the proof is somewhat more
complicated.}

In analogy with § 5, (1), let the \emph{domain $\mathfrak G_\sigma$ consist of all
elements}
\begin{equation}
 z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\tag{1}
\end{equation}
\emph{where the $a_i(\eta)$ are homogeneous forms of degree $i$ in the $\eta$,
and the module $\mathfrak M_\sigma$ has as a basis all power products of degree
$\sigma$ in the $\eta$\footnote{Naturally, only finitely many power products of
the $\eta$ occur in the module for any individual $z$.}, and as multipliers all
integral algebraic functions of the $\eta$.} We show that under any isomorphism
between two domains $\mathfrak G_\sigma$ and $\mathfrak G_\tau$
$(\sigma\ne\tau)$, the modules $\mathfrak M_\sigma$ and $\mathfrak M_\tau$ must
also correspond isomorphically; the impossibility will then follow readily.

Denote the indeterminates in $\mathfrak G_\tau$ by $\zeta$, \NFolio{9}{125}and let the elements
$f(\eta)$ of $\mathfrak G_\sigma$ correspond to them under the isomorphism.
Because the isomorphism is preserved under quotient formation, the domain
$\mathfrak G_\zeta$ of all integral algebraic functions of the $\zeta$ corresponds
to a domain $\mathfrak T$ closed under algebraic integrality. This domain consists
of all functions algebraically integral over the $f(\eta)$, and hence also
integral algebraic in the $\eta$.

Suppose that the element (1) corresponds to an element of
$\mathfrak M_\tau$. By the module property of $\mathfrak M_\tau$, the product of
(1) with any element $\psi(\eta)$ of $\mathfrak T$ must then also belong to
$\mathfrak G_\sigma$; in formulas:
\begin{equation}
(a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\tag{2}
\end{equation}
Setting all the $\eta$ equal to zero gives $a_0\cdot\psi(0)=b_0$, so (2) can be
rewritten as
\begin{equation}
(a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\tag{3}
\end{equation}
Along with $\psi(\eta)$, the functions
\[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\]
belong to $\mathfrak T$ for every $\nu$. Since $\chi_\nu(0)=0$, the formulas
analogous to (3) are
\begin{equation}
(a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\tag{4}
\end{equation}
Let $A(\eta)$, of degree $\lambda$, be the product of
$\chi_1=\psi(\eta)-\psi(0)$ and its $\varkappa-1$ conjugates. Since
$\chi_1(0)=0$, $A(\eta)$ must begin with terms of degree at least one. Equation
(4) gives
\begin{equation}
a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\tag{5}
\end{equation}
and therefore, if $a_0\ne0$, the argument of § 3 gives
$\lambda>\nu\varkappa$. But the resulting inequality
$\nu<\frac{\lambda}{\varkappa}$ for arbitrarily large $\nu$ contradicts the closure
of $\mathfrak T$ under algebraic integrality. Hence necessarily $a_0=0$.
Equation (4) now gives
\begin{equation}
a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1}.
\tag{6}
\end{equation}
Since $A(\eta)$ begins with terms of degree at least one, this implies
$c_1^{(\nu)}(\eta)=0$. Thus, in complete analogy with (5), for every $\nu$,
\[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa},
\]
and hence $a_1(\eta)=0$. Continuing in this way, alternating applications of (5)
and (6) give
\[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0.
\]
Since the analogous argument also applies to $\mathfrak G_\tau$, it follows that
\emph{under every isomorphism between $\mathfrak G_\sigma$ and
$\mathfrak G_\tau$ $(\sigma\ne\tau)$, the modules $\mathfrak M_\sigma$ and
$\mathfrak M_\tau$ correspond isomorphically.}

Suppose, for example, that $\sigma>\tau$. The elements $f(\eta)$ of
$\mathfrak G_\sigma$ correspond to the indeterminates $\zeta$. Since every element
of $\mathfrak G_\tau$ can be represented by a polynomial in the $\zeta$ modulo
$\mathfrak M_\tau$, \NFolio{9}{126}the correspondence between $\mathfrak M_\tau$ and
$\mathfrak M_\sigma$ implies that every element of $\mathfrak G_\sigma$ is a
polynomial in the $f(\eta)$ modulo $\mathfrak M_\sigma$. Because
$\sigma>\tau\geqq1$, the indeterminates $\eta$ certainly do not belong to
$\mathfrak M_\sigma$. They are therefore expressible as integral rational
functions of the $f(\eta)$ modulo $\mathfrak M_\sigma$, so at least one
$f(\eta)$ must have nonvanishing linear terms. Thus suppose
\[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\]
\[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad\text{for }a_0\ne0,
\]
\[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad\text{for }a_0=0.
\]
Now $\zeta^\tau$ belongs to $\mathfrak M_\tau$, whereas $[f(\eta)]^\tau$ begins
with nonvanishing terms of degree zero or $\tau$ and, since $\tau<\sigma$, cannot
belong to $\mathfrak M_\sigma$. This contradicts the correspondence between
$\mathfrak M_\sigma$ and $\mathfrak M_\tau$ derived above. The case
$\tau>\sigma$ follows by interchanging $\eta$ and $\zeta$. We have therefore shown
that $\mathfrak G_\sigma$ and $\mathfrak G_\tau$ are \emph{nonisomorphic, or
essentially different}. Thus \emph{the domains $\mathfrak G_i$
$(i=1,2,\cdots)$ provide an example of countably infinitely many classes of
domains $\mathfrak G$.}

\textbf{Remark.} Although every two domains $\mathfrak G_i$ are nonisomorphic, two
such domains may nevertheless each be isomorphic to a subdomain of the
other.\footnote{This behavior can also occur for fields; compare Steinitz, loc.
cit., conclusion.} For example, let $\tau=1$ and let $\sigma$ be arbitrary:
\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\]
The assignment $\zeta=\eta$ makes $\mathfrak G_\sigma$ a proper subdomain of
$\mathfrak G_1$. Conversely, the one-to-one correspondence in $\mathfrak G_1$ and $\mathfrak G_\sigma$ given by
$\zeta=\eta^\sigma$ and $\eta=\sqrt[\sigma]{\zeta}$ makes $\mathfrak G_1$ a proper
subdomain of $\mathfrak G_\sigma$. Thus every $\mathfrak G_\sigma$ is also isomorphic
to a proper subdomain of itself. In contrast to the notion of intersection, there
is therefore no notion of an intersection class --- that is, a class such that
each of its domains is isomorphic to a proper subdomain of every domain in every
other class --- at least not a uniquely determined one.

\section*{§ 10. The integral elements of an arbitrary field.}

Provided that algebraic numbers are omitted from defining properties III and IV for the domains $\mathfrak G$,
the developments of the preceding sections have relied, for the domains
$\mathfrak G$, only on the fact that the totality of the complex numbers forms a
field.\footnote{Only § 7 used the further assumption that the ``prime field'' of
the rational numbers has infinitely many elements. When the prime field has only
finitely many elements, however, that section simply drops out, as we shall see.}
For the domains $\mathfrak H$, they relied additionally on \NFolio{9}{127}the algebraic
closedness of this field. The results therefore admit a direct
\emph{generalization to the most general field}, abstractly defined, following
Weber and E. Steinitz,\footnote{Loc. cit., introduction.} as ``a system of
elements with two operations, addition and multiplication, subject to the
associative and commutative laws, connected by the distributive law, and
admitting unrestricted and unique inverse operations.''\footnote{Only division
by zero is excluded.}

Every such field contains a unity element and hence the ``prime field'' generated
from it by addition, multiplication, and their inverse operations. This prime
field is either of the type of the rational numbers (characteristic $0$) or of
the type of the residue-class system modulo a prime $p$ (characteristic
$p$).\footnote{Steinitz, § 4.} The \emph{integral elements of the prime field}
are then well defined as those obtained from unity by addition and subtraction.
For a prime field of characteristic $p$, these integral elements already exhaust
the prime field, so the prime field has no fractional elements. Every
algebraically closed field contains an ``absolutely algebraic field,'' obtained
from the prime field by adjoining all elements algebraic over it; in
characteristic $0$, this is therefore of the type of the field of all algebraic
numbers. The \emph{algebraically integral elements of the absolutely algebraic
field} are then well defined as all elements algebraically integral over the
integral elements of the prime field, or equivalently over unity. Thus in
characteristic $p$, the absolutely algebraic field likewise has no nonintegral
algebraic elements. After these preliminary remarks, the definitions of
``integral'' and ``algebraically integral'' elements can be extended to arbitrary
fields and, respectively, to algebraically closed fields: \emph{The integral
elements of a field $\mathfrak K$ are defined as an integral domain $\mathfrak G$
of elements of $\mathfrak K$ whose quotient field\footnote{That is, the field of all
quotients of pairs of elements of $\mathfrak G$.} exhausts $\mathfrak K$, and which
contains unity but no fractional element of the prime field.}

\emph{The algebraically integral elements of an algebraically closed field
$\mathfrak L$ are defined as an integral domain $\mathfrak H$ of elements of
$\mathfrak L$ that is closed under algebraic integrality, whose quotient field
exhausts $\mathfrak L$, and which contains unity but no nonintegral algebraic element
of the absolutely algebraic field.}

For fields of \NFolio{9}{128}characteristic zero, the results obtained in the preceding
sections apply verbatim, with the ``algebraic numbers'' replaced by the elements
of the prime field or, respectively, of the absolutely algebraic field. In
characteristic $p$, the results simplify considerably further: since the prime
field has no fractional elements, the side condition on the rational basis and
on the systems to be adjoined disappears entirely.\footnote{Compare the first
note to this section.} Thus: \emph{The abstract definition admits as the integral
elements of a field of characteristic $p$ every integral domain derived from
an arbitrary rational basis, the field itself, and every integral domain lying
between such a domain and the field. Correspondingly, the algebraically integral
elements of an algebraically closed field of prime characteristic may be any
integral domain closed under algebraic integrality that lies between the
domain derived from an algebraic basis and the field itself --- including both
boundary domains.} Thus, for the most general fields of prime characteristic, as
for their prime fields, the distinction between integral and fractional is
blurred.

\medskip
\noindent Erlangen, March 30, 1915.

\PaperStart{10}{1916}{The Functional Equations of the Isomorphic Mapping}\NFolio{10}{536}

\relax
\begin{center}
{\Large\bfseries 10. The Functional Equations of the Isomorphic\\ Mapping.}\par
\vspace{0.75em}
By\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Math. Ann. 77 (1916), pp. 536--545
\end{center}

\vspace{3em}

Following Dedekind\srcfn{*)}{Cf., for example, Dirichlet--Dedekind, \emph{Lectures on Number Theory} (4th ed.), Supplement XI, § 161. The term \qtext{\protect\Example{55}isomorphic mapping} or \qtext{isomorphism}, modeled on group theory, occurs only in the later literature; Dedekind speaks of the \qtext{permutations of a field}.}, by an \emph{isomorphic mapping of the field} \(\Afield\) \emph{onto a system} \(\Bfield\)---which subsequently also proves to be a field---one means \emph{a single-valued correspondence such that to every element of} \(\Afield\) \emph{there corresponds one and only one element of} \(\Bfield\); \emph{and such that to the sum, difference, product, and quotient of any two elements of} \(\Afield\) \emph{there are always assigned the sum, difference, product, and quotient of the uniquely corresponding elements of} \(\Bfield\).

Let such a mapping be effected by a function \(f(z)\), which by the preceding is single-valued. If \(z\) then runs through all the elements \(x,y,\cdots\) of the field \(\Afield\), the function \(f(z)\) is characterized by the functional equations
\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\]
\emph{In what follows, the most general single-valued solutions} \(f(z)\) \emph{of these functional equations are to be given when} \(x,y,\cdots\) \emph{run through all real and complex numbers; that is, the most general function} \(f(z)\) \emph{that effects an isomorphic mapping of the field of all complex numbers.}\srcfn{**)}{This question was raised to me on one occasion by Mr. Landau. As I subsequently noticed, part of the solutions already appears in H. Lebesgue, Sur les transformations ponctuelles, transformant les plans en plans, Atti Acad. Torino, 1906/07; and likewise implicitly in A. Ostrowski, Über einige Fragen der allgemeinen Körpertheorie, Crelle's Journal 143 (1913), § 2.} The solution for arbitrary fields follows in complete analogy.

G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, p. 459 (1905).} constructed the most general \NFolio{10}{537}solutions of the functional equation (1) by means of a \emph{linear} basis of all numbers. The construction given here for the solutions of (1) to (4)---and hence for the mapping function under which rational and algebraic operations are invariant---uses a \emph{rational} and an \emph{algebraic} basis of all numbers. After the isomorphic mapping is discussed more closely in 1, necessary conditions for \(f(z)\) are given in 2; in 3 they are recognized as sufficient and lead to the actual construction.\srcfn{**)}{Cf. the parallel considerations in my paper: Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen. Math. Ann. 77, p. 103 (1915), especially § 8 and § 10.}---The solutions of (1) to (4), with the familiar exceptions \(f(z)=z\) or \(\overline z\), are discontinuous; in 4 it is further shown that they are \qtext{extremely discontinuous}---a fact that G. Hamel proved for the real solutions of (1), but that need not hold there in the complex domain.\srcfn{***)}{Hamel's term \qtext{totally discontinuous} is used in a different sense in the rest of the literature.}

\medskip
\noindent\textbf{1.}\quad We first draw several consequences from the functional equations (1) to (4), directly for general fields \(\Afield\). By (1), single-valuedness implies \(f(0)=0\). If \(f(y)\) does not vanish, then the original \(y\) cannot vanish either; the functional equations (1) to (4) therefore show that \emph{the mapping system} \(\Bfield\) \emph{of all values} \(f(z)\) \emph{again forms a field.} Conversely, if the initial condition \(f(0)=0\) is prescribed, then (2) implies the single-valuedness of the function \(f(z)\): \emph{the requirement of single-valuedness and the initial condition} \(f(0)=0\) \emph{are therefore equivalent.} From (4) it follows that \(f(z)\) cannot vanish identically; from (3), further, that \(f(z)\) vanishes only for \(z=0\). For from \(f(y)=0\) and \(y\ne0\), since \(\frac{z}{y}\) also belongs to \(\Afield\), it would follow that
\[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\]
and hence, in contradiction with (4), that \(f(z)\) vanishes identically. Thus \(f(x)=f(y)\) implies \(x=y\); that is, to each value of \(f(z)\) there also corresponds one and only one value of \(z\): \emph{\(f(z)\) is a one-to-one function of} \(z\). As the functional equations show, the mapping effected by the inverse function is again isomorphic. Since every rational operation is composed of a finite number of additions, multiplications, and their inverses, one may also say: \emph{The isomorphic mapping establishes a one-to-one correspondence between the elements of} \(\Afield\) \emph{and those of} \(\Bfield\), \emph{such that all rational relations holding among any finite number of elements of} \(\Afield\),
\[
F(x,y,\cdots,t)=0,
\]
\emph{are preserved in} \(\Bfield\), \emph{and conversely.}

It should also be noted that for a field the function \(f(z)\) is already characterized by the \NFolio{10}{538}functional equations (1) and (3), the requirement that \(f(z)\) not vanish identically, and the initial condition \(f(0)=0\). Indeed, (2) follows from (1) by replacing \(x\) by the element \((x-y)\) belonging to \(\Afield\); then (2) and \(f(0)=0\) give the single-valuedness of \(f(z)\). As shown above, it follows further from (3), on replacing \(x\) by the element \(\frac{x}{y}\) belonging to \(\Afield\), that \(f(y)\) cannot vanish for \(y\ne0\); this gives the validity of (4) and, at the same time, one-to-oneness. If instead of a field one starts from an integral domain \(\Jdom\), then \(\frac{x}{y}\) need not belong to \(\Jdom\), and one cannot infer one-to-oneness from (3). Here, however, the following most familiar formulation suffices: an isomorphic mapping is a \emph{one-to-one} correspondence between the elements of \(\Jdom\) and \(\Jdom'\) such that sums always correspond to sums and products to products.\srcfn{*)}{Cf., for no. 1, Dedekind, loc. cit., § 161.}

\medskip
\noindent\textbf{2.}\quad From now on, for simplicity, in place of \(\Afield\) let the underlying field be the field \(\Cfield\) of all real and complex numbers. We must first discuss the systems of values assumed by \(f(z)\). From (3) or (4) it follows that \(f(1)=1\), and thence, by the functional equations, for every \emph{rational number} \(\alpha\), that \(f(\alpha)=\alpha\); \emph{thus every rational number corresponds to itself under the mapping.} Since an \emph{algebraic number} \(\beta\) satisfies an irreducible equation with rational numerical coefficients \(F(\beta,\alpha)=0\), no. 1 and the preceding observation give \(F(f(\beta),\alpha)=0\); \emph{every algebraic number therefore goes into itself or into one of its conjugates}, and by one-to-oneness the totality of algebraic numbers again corresponds to the field of all algebraic numbers. To determine the behavior of the \emph{transcendental} numbers and at the same time separate the conjugate values, we take as basis a \emph{rational basis of all numbers}\srcfn{**)}{Cf. my cited paper on \qtext{integral transcendental numbers}, § 6.}, that is, a system \(\Theta\) of numbers \(\vartheta\) that permits all numbers to be expressed rationally---with rational numerical coefficients\srcfn{***)}{By a \qtext{rational function} I shall always mean one whose coefficients are themselves rational numbers.}---while under at least one well-ordering no basis number is rationally expressible in terms of finitely many preceding ones. The existence of this basis follows from the well-ordering theorem in exactly the same way as that of linear and algebraic bases.
\relax
Let \(\Cfield\) be \NFolio{10}{539}subjected to a well-ordering \(\Omega\). Then every number is either rationally expressible in terms of finitely many preceding ones, or is rationally independent of the preceding ones. The latter numbers form the basis \(\Theta\), and induction shows that every number is indeed rationally expressible in terms of finitely many \(\vartheta\)'s.

For every basis number \(\vartheta\), the \qtext{segment field \(\Kfield(\vartheta)\)} is defined as the set of all rational combinations of those basis numbers that precede \(\vartheta\) in the well-ordering. The field \(\Rfield\) of all rational numbers is to be regarded as the segment field of the first basis number. The number \(\vartheta\) can behave in two ways with respect to \(\Kfield(\vartheta)\): it can be algebraically dependent on \(\Kfield(\vartheta)\), or algebraically independent of it. Since, by no. 1, all relations valid in \(\Cfield\) are also valid in the mapping field, and conversely, the totality of values \(f(\vartheta)\) corresponding to the \(\vartheta\)'s forms a basis of the mapping range, well-ordered by the well-ordering of \(\Theta\) itself. In particular, the segment field \(\Kfield(\vartheta)\) corresponds to the segment field \(\Kfield(f(\vartheta))\); according as \(\vartheta\) is algebraically dependent on, or independent of, \(\Kfield(\vartheta)\), the same holds for \(f(\vartheta)\) with respect to \(\Kfield(f(\vartheta))\); and in the dependent case the irreducible equations for \(\vartheta\) and \(f(\vartheta)\) also correspond. The totality of those values \(\vartheta\) that are in each case algebraically independent of \(\Kfield(\vartheta)\) form---as induction again shows---an \emph{algebraic basis of all numbers}\srcfn{*)}{Cf. E. Zermelo: Über ganze transzendente Zahlen, § 1, Math. Ann. 75 (1914).}, that is, a system \(\mathsf{H}\) of numbers \(\eta\) that permits all numbers to be expressed algebraically, while no algebraic relations hold among the \(\eta\)'s themselves. To this algebraic basis \(\mathsf{H}\) there corresponds in the mapping range another algebraic basis \(\mathsf{Z}\), which by one-to-oneness has the same cardinality as \(\mathsf{H}\)---namely, the cardinality of the continuum, since algebraic extension is known not to increase cardinality.\srcfn{**)}{Cf. E. Steinitz: Algebraische Theorie der Körper. Crelle's Journal 137 (1910), § 24.} Once the values \(f(\vartheta)\) are known, however, \(f(z)\) is immediately obtained for every system of values, since \(z=\psi(\vartheta)\) always implies \(f(z)=\psi(f(\vartheta))\).

\medskip
\noindent\textbf{3.}\quad We now show that the necessary conditions found above actually provide the construction of \(f(z)\). The basis \(\mathsf{Z}\), corresponding one-to-one to the algebraic basis \(\mathsf{H}\), is to be constructed and assigned to \(\mathsf{H}\) as follows. Choose a second well-ordering \(\Omega'\), which supplies an algebraic basis \(\mathsf{Z}'\) of all numbers; let \(\mathsf{Z}\), with elements \(\zeta\), be a subset of \(\mathsf{Z}'\) having the same cardinality as \(\mathsf{Z}'\), and hence as \(\mathsf{H}\). To each element \(\eta_i\) of \(\mathsf{H}\), assign one and only one \NFolio{10}{540}correspondingly numbered \(\zeta_i\) by stipulating that \(\zeta_i\) be the \emph{first}, in the well-ordering \(\Omega'\), of all those elements of \(\mathsf{Z}\) that have not been assigned to any element of \(\mathsf{H}\) preceding \(\eta_i\).

\par\Needspace{4\baselineskip}Now let \(f(z)\) \emph{be defined:}
\begin{enumerate}
\item[(a)] \emph{for all rational numbers} \(\alpha\) \emph{by} \(f(0)=0\), \(f(\alpha)=\alpha\);
\item[(b)] \emph{for all quantities of the algebraic basis} \(\mathsf{H}\) \emph{by} \(f(\eta_i)=\zeta_i\);
\item[(c)] \emph{for all remaining quantities} \(\vartheta\) \emph{of the rational basis} \(\Theta\)---\emph{those algebraically dependent on the segment field} \(\Kfield(\vartheta)\), \emph{and hence satisfying an equation} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\) \emph{irreducible in} \(\Kfield(\vartheta)\)---\emph{as a root of the equation} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\);
\item[(d)] \emph{for all remaining values} \(z\), \emph{which by the definition of} \(\Theta\) \emph{can be represented as} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\), \emph{by} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\).\srcfn{*)}{In (d), (a) is contained as a special case.}
\end{enumerate}
To show that the function \(f(z)\) so defined actually satisfies the functional equations (1) to (4), by no. 1 it suffices to prove this for (1) and (3), since \(\Cfield\) is a field and \(f(z)\), because of (a) and (b), cannot vanish identically and moreover satisfies the initial condition \(f(0)=0\). By means of the rational basis \(\Theta\), let \(x,y,x+y\) be expressed as
\[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\]
the proof that \(f(z)\) satisfies the functional equation (1),
\[
f(x)+f(y)-f(x+y)=0,
\]
is therefore, by (d), identical with showing that from
\[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\]
there always follows
\[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\]
where \(H_1,H_2\) denote polynomial functions of their arguments. The functional equation (3) leads to exactly the same form of condition; hence the satisfaction of all the functional equations is identical with the following condition---which by nos. 1 and 2 is also necessary: for \emph{every} polynomial function \(H(\vartheta)\), from \(H(\vartheta)=0\) there always follows \(H(f(\vartheta))=0\), and from \(H(\vartheta)\ne0\) there follows \(H(f(\vartheta))\ne0\), the latter because a denominator occurs.

That this is indeed the case is shown by induction. Suppose that in \(H(\vartheta_1\cdots\vartheta_t)\), the basis quantity \(\vartheta_t\) is the last in the well-ordering among \(\vartheta_1\cdots\vartheta_t\);\srcfn{**)}{The expressions \(H(\vartheta)\) that are of degree zero in the \(\vartheta\)'s go into themselves under the mapping and therefore need not be investigated further.} then \(H(\vartheta_1\cdots\vartheta_t)=0\) may be regarded as a relation satisfied by \(\vartheta_t\) with \NFolio{10}{541}respect to the segment field \(\Kfield(\vartheta_t)\), and likewise \(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) as a relation satisfied by \(f(\vartheta_t)\) with respect to \(\Kfield(f(\vartheta_t))\). If not all relations \(H(\vartheta)=0\) were also satisfied by \(f(\vartheta)\), and conversely, then there would have to be a first basis quantity---say \(\vartheta_0\)---for which at least one relation valid with respect to \(\Kfield(\vartheta_0)\) failed to be preserved in the mapping field, or conversely, while the preceding segment fields \(\Kfield(\vartheta_0)\) and \(\Kfield(f(\vartheta_0))\) were isomorphic. In particular, by (a), the segment field of the first basis quantity of \(\Theta\), the field \(\Rfield\) of all rational numbers, is isomorphic to its mapping field. Now suppose that \(H(\vartheta_0)\) has the form
\[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\]
where the \(a_i(\vartheta)\) are quantities from \(\Kfield(\vartheta_0)\). There are then two possibilities.

1) \(\vartheta_0\) is algebraically independent of \(\Kfield(\vartheta_0)\). Then \(H(\vartheta_0)=0\) is satisfied identically in \(\vartheta_0\),\srcfn{*)}{Because \(x,y,\cdots\) can be expressed in terms of the \(\vartheta\)'s, this form of relation can very well occur.} so that \(a_i(\vartheta)=0\) for all coefficients and hence, by the isomorphism of \(\Kfield(\vartheta_0)\) and \(\Kfield(f(\vartheta_0))\), also \(a_i(f(\vartheta))=0\). Thus \(H(\vartheta_0)=0\) always implies \(H(f(\vartheta_0))=0\). Conversely, suppose that \(H(f(\vartheta_0))=0\). Since \(\vartheta_0\), being algebraically independent of \(\Kfield(\vartheta_0)\), belongs to the algebraic basis \(\mathsf{H}\), the number \(f(\vartheta_0)\) belongs by (b) to the algebraic basis \(\mathsf{Z}\) and is algebraically independent of \(\Kfield(f(\vartheta_0))\). Thus all the \(a_i(f(\vartheta))\) vanish, and by the isomorphism all the \(a_i(\vartheta)\) vanish. It follows that \(H(f(\vartheta_0))=0\) implies \(H(\vartheta_0)=0\), or that \(H(\vartheta_0)\ne0\) implies \(H(f(\vartheta_0))\ne0\).

2) \(\vartheta_0\) is algebraically dependent on \(\Kfield(\vartheta_0)\). Then \(H(\vartheta_0)\) is divisible by the equation \(F(\vartheta_0)\) irreducible with respect to \(\Kfield(\vartheta_0)\); that is, identically in \(t\),
\[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\]
Since all the coefficients that occur belong to \(\Kfield(\vartheta_0)\), the corresponding relation holds in the isomorphic field \(\Kfield(f(\vartheta_0))\):
\[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\]
But by (c), \(f(\vartheta_0)\) was chosen to be a root of \(F(t;f(\vartheta))\); hence \(H(\vartheta_0)=0\) implies \(H(f(\vartheta_0))=0\).

Conversely, if \(H(f(\vartheta_0))=0\), then the divisibility of \(H(t;a_i(f(\vartheta)))\) by the function \(F(t;f(\vartheta))\), irreducible with respect to \(\Kfield(f(\vartheta_0))\), implies for the isomorphic field \(\Kfield(\vartheta_0)\) the divisibility of \(H(t;a_i(\vartheta))\) by \(F(t;\vartheta)\). And since \(F(t;f(\vartheta))\) arose from the irreducible equation for \(\vartheta_0\) by the isomorphic relation, and this relation is one-to-one, \(F(t;\vartheta)\) necessarily represents the irreducible function whose root is \(\vartheta_0\). Thus \(H(f(\vartheta_0))=0\) implies \(H(\vartheta_0)=0\), or \(H(\vartheta_0)\ne0\) implies \(H(f(\vartheta_0))\ne0\).

Thus, \NFolio{10}{542}from isomorphic segment fields \(\Kfield(\vartheta_0)\) and \(\Kfield(f(\vartheta_0))\), isomorphic fields again arise by adjoining \(\vartheta_0\) and \(f(\vartheta_0)\), respectively; the assumption that this fails for some \(\vartheta_0\) leads to a contradiction. It is therefore proved that \emph{the function} \(f(z)\) \emph{defined by (a) to (d) actually represents a solution of the functional equations (1) to (4), and, by 2, the most general one.}

All the arguments used in constructing \(f(z)\) have used only the fact that the totality \(\Cfield\) of all numbers forms a field; hence they hold for every abstractly defined field \(\Afield\). Here one should note that the field \(\Rfield\) of rational numbers is replaced by the \qtext{prime field} of \(\Afield\), that is, by the field derived from the unit element of \(\Afield\) by the operations of addition and multiplication and their inverses. If, therefore, in (a) to (d) one replaces the rational numbers by the elements of the prime field, then \emph{the function} \(f(z)\) \emph{so obtained effects the most general isomorphic mapping of an arbitrary abstractly defined field.}

\medskip
\noindent\textbf{4.}\quad It remains to show that the functions \(f(z)\) defined for the field \(\Cfield\) of all real and complex numbers---which, except for \(f(z)=z\) or \(\overline z\), are known to be discontinuous---are \emph{extremely discontinuous}; that is, in every neighborhood of any real or complex number \(z_0\) there are values \(z\) for which \(f(z)\) comes arbitrarily close to any prescribed value \(Z_0\). As G. Hamel proved loc. cit., this extreme discontinuity belongs to the \emph{real} solutions \(\varphi(x)\), defined for all \emph{real} numbers, of the functional equation (1); but, as the examples below show, it need not belong to solutions defined on the complex numbers. Hamel argues as follows. If \(\varphi(x)\) differs from \(C\cdot x\), then there are at least two values of the linear basis\srcfn{*)}{The linear basis of all (real) numbers is given by a system of (real) numbers that permits all (real) numbers to be expressed linearly, with rational coefficients, while no linear relation with rational coefficients holds among any finite number of basis numbers.}, say \(x_1\) and \(x_2\), such that \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\); then the two equations
\[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\]
have a solution in real numbers \(\alpha,\beta\), and consequently \(a\) and \(b\) can be approximated arbitrarily closely by rational numbers \(\alpha,\beta\); because \(\alpha,\beta\) are rational, however, \(\alpha\varphi(x_1)+\beta\varphi(x_2)\) actually represents \(\varphi(\alpha x_1+\beta x_2)\). This argument fails for complex systems of values. In fact, one can also give solutions of (1) \NFolio{10}{543}defined on the complex numbers that are discontinuous but not extremely discontinuous, for example
\[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x)),
\]
where \(\varphi(x)\) denotes a real solution that is extremely discontinuous in the real domain; or, still more simply, \(\varphi(z)=\varphi(x)\). In both cases the real part of \(\varphi(z)\) is extremely discontinuous, while the imaginary part is determined in part by the real part.

This behavior, and at the same time the behavior of the function \(f(z)\), becomes completely clear when one introduces the concept of rank. Put \(z=x+iy\), \(\varphi(z)=X+iY\), and call \(\varphi(z)\) of rank four, three, two, or one, respectively, according as there exist no, one, two, or three linearly independent relations
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
where, of course, the \(c\)'s are real numbers.

1) Let \(\varphi(z)\) have \emph{rank four}. Then there exist at least four values of the linear basis, say \(z_1,z_2,z_3,z_4\), such that the determinant
\[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\]
does not vanish. The equations
\[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\]
therefore have a solution in real numbers \(\alpha,\cdots,\delta\), and \(a,b,A,B\) can be approximated arbitrarily closely by rational numbers \(\alpha,\beta,\gamma,\delta\). Moreover,
\[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\]
Thus, \qtext{in general}, the solutions \(\varphi(z)\) are extremely discontinuous also in the complex domain; the \emph{discontinuity values} of \(\varphi(z)\) in the neighborhood of \(z_0=a+ib\) \emph{form a two-dimensional linear manifold.}

2) Let \(\varphi(z)\) have \emph{rank three}. Then there are at least three systems of values of the linear basis, say \(z_1,z_2,z_3\), such that the above determinant has rank three. The values \(a,b,A,B\) satisfying the relation
\[
c_1a+c_2b+c_3A+c_4B=0
\]
and only these can be approximated arbitrarily closely; the \emph{discontinuity values} form a \emph{one-dimensional linear manifold} determined by \(z_0=a+ib\). As the examples given show, \NFolio{10}{544}this case can actually occur.

3) Let \(\varphi(z)\) have \emph{rank two}. Since one can always choose two complex numbers \(z_1,z_2\) such that
\(
\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0
\),
the relations have the form
\[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\]
The resulting expression
\[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\]
is precisely the most general \emph{continuous} solution of the functional equation (1) in the domain of complex numbers.

4) Let \(\varphi(z)\) have \emph{rank one}. This case cannot occur in the domain of complex numbers; in the domain of \emph{real} numbers it gives the \emph{continuous} solution \(\varphi(x)=C\cdot x\).

We now show that the \emph{solutions} \(f(z)\) \emph{of the functional equations (1) to (4), defined for all real and complex numbers, can have only rank two or rank four}. Here rank two gives only the two \emph{continuous} functions \(f(z)=z\) or \(\overline z\), as follows by combining 3) with the specializations \(f(1)=1\) and \(f(i)=\pm i\). Since rank one has already been excluded, it remains to exclude rank three. We therefore assume that at least one relation exists,
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
so that \(f(z)\) has rank three, or possibly lower rank, and show that under this assumption the latter case always occurs. As again follows from the specializations \(f(1)=1\), \(f(i)=\pm i\), the relation becomes
\[
c_3(X-x)+c_4(Y\mp y)=0,
\]
where \(c_3\) and \(c_4\) do not both vanish. First suppose, say, that \(c_4=0\). The relation \((X-x)=0\) then means that to a purely imaginary \(z\) there also corresponds a purely imaginary \(f(z)\). Thus for every real \(\mathfrak{y}\), \(f(i\mathfrak{y})=i\cdot\Yreal\), where \(\Yreal\) is again real. From this it follows, by virtue of
\[
f(i\mathfrak{y})=\pm i f(\mathfrak{y}),\quad\text{that also}\quad f(\mathfrak{y})=\pm\Yreal;
\]
thus to every real \(z\) there also corresponds a real \(f(z)\); and because of \((X-x)\), all real values go into themselves. Thus one has only \(f(z)=z\) or \(\overline z\), and hence actually rank two. The conclusion is entirely analogous when \(c_3=0\), \(c_4\ne0\).

Now let \(c_3\) and \(c_4\) both be nonzero, so that the relation can be written in the form
\[
(Y\mp y)=c\cdot(X-x)
\]
with real, \NFolio{10}{545}nonzero, finite \(c\). This means that for \(y=\pm cx\), one also has \(Y=c\cdot X\). Hence, taking account of the functional equations, for every real \(\mathfrak{x}\),
\[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\]
where \(\Xreal\) is again real. But by no. 1 the factor of \(f(\mathfrak{x})\) cannot vanish identically, and division gives
\[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\]
with real \(\sigma\) and \(\tau\), independent of \(\mathfrak{x}\) and \(\Xreal\). In particular, to \(\mathfrak{x}=1\) there also belongs a real \(\mathfrak{X}_0\), and the condition \(1=\mathfrak{X}_0(\sigma+i\tau)\) shows that necessarily \(\tau=0\), so that \(f(\mathfrak{x})=\sigma\cdot\Xreal\). Thus to every real \(z\) there also corresponds a real \(f(z)\); equivalently, \(y=0\) necessarily implies \(Y=0\). Hence the linear relation for real \(z\) becomes \(X-x=0\);\srcfn{*)}{Here one uses the fact that \(c\ne0\), so that neither \(c_3\) nor \(c_4\) vanishes, whereas above only \(c_4\ne0\) was used; therefore the case in which one of these two vanishes had to be dealt with first.} every real value corresponds to itself. One again has only \(f(z)=z\) or \(\overline z\), and hence actually rank two. Rank three is thereby excluded in all cases. Since, however---as the investigations of the first sections show---discontinuous solutions do in fact exist, and must therefore necessarily have rank four, the following theorem holds by 1): \emph{\qtext{All solutions \(f(z)\) of the functional equations \textup{(1)} to \textup{(4)}---with the exception of the continuous solutions \(f(z)=z\) or \(\overline z\)---are extremely discontinuous in the real and in the complex domain.}}\srcfn{**)}{Lebesgue shows loc. cit. that the real and imaginary parts of \(f(z)\) are both \qtext{non-measurable} functions of \(x\) and \(y\); as the example at the beginning of no. 4, \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\), shows, this does not yet imply extreme discontinuity in the complex domain.}

\medskip
\noindent Erlangen, 30 October 1915.

\PaperStart{11}{1918}{Equations with Prescribed Group}\NFolio{11}{221}
\relax
\begin{center}
{\Large\bfseries 11. Equations with Prescribed Group.}\par
\vspace{0.75em}
By\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1.5em}
Math. Ann. 78 (1918), pp. 221--229
\end{center}

\vspace{4em}

The problem of constructing equations with prescribed group can be attacked in two directions, which may briefly be called the \qtext{irrational} direction, characterizing the roots, and the \qtext{rational} direction, characterizing the coefficients.

In the \qtext{irrational} direction, which proceeds by function-theoretic and arithmetic methods, lies Kronecker's theorem that all Abelian fields in the domain of the rational numbers are cyclotomic fields, together with the corresponding theorems for relatively Abelian fields over quadratic number fields. On the one hand, these theorems establish the realizability of all Abelian groups over these special domains of rationality; on the other hand, they supply the totality of the equations and at the same time give a deeper insight into the structure of the number fields thereby defined. Each individual theorem, however, is restricted to a special domain of rationality, and every new domain of rationality requires an entirely new treatment.

The \qtext{rational}, algebraic direction rests on \protect\Example{43}Hilbert's irreducibility theorem, according to which, in representing the coefficients, one may restrict oneself to a parametric representation. To this direction belongs, for example, the existence of arbitrarily many equations with alternating group over any prescribed domain of rationality. Here the insight described above into the structure of the fields defined by the equations is naturally absent; but the advantage of this \qtext{rational} direction lies in the fact that the realizability of the groups is proved for \emph{all domains of rationality simultaneously}. Nevertheless, the parametric representations known up to now do not in general yield the totality of the equations.\srcfn{*)}{For solvable equations, the parametric representation of the coefficients can be replaced by one of the roots. Recently F. Mertens has given, for certain groups of degree 8, the most general root representations: \qtext{Gleichungen 8ten Grades mit Quaternionengruppen}, Sitzb. d. Ak. d. Wiss., Wien, Abt. IIa, vol. 125, p. 735. As I gather from this note, G. Bucht had already given the most general root expressions for always constructible normal forms of equations of degrees 3 and 4 and of equations of degree 8 with the groups mentioned: \qtext{Über einige algebraische Körper achten Grades}, Arkiv for Math., Astron. och Physik, vol. 6, no. 30. [Addition in proof.]}

What follows is a contribution to the \qtext{rational} direction. \emph{Sufficient conditions} are given for the \emph{existence of parametric representations that, for an arbitrary domain of rationality, supply the totality of equations with prescribed group}. These conditions consist in \NFolio{11}{222}the requirement that the \protect\Example{52}invariant field belonging to the group---Lagrange's genus domain---be rationally representable by \emph{independent} functions of the domain, that it possess a \qtext{minimal basis}; or, expressed otherwise, that it be isomorphic to the field of all rational functions in $n$ indeterminates. As will be shown in § 2, this condition is satisfied, for example, by all the groups occurring in equations of degrees 3 and 4. The actual construction and more detailed discussion of these equations of degrees 3 and 4 are found in the dissertation of F. Seidelmann,\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.} an extract from which immediately follows this communication.

The question of the minimal basis of Lagrange's genus domains was raised to me by E. Fischer---as already mentioned in the paper \qtext{Körper und Systeme rationaler Funktionen} (Math. Ann. 76)---independently of the connection just described, and provided the impetus for the present investigations.\srcfn{**)}{Cf. Part 2 of the preliminary communication on \qtext{Rationale Funktionenkörper}, Jahresb. d. d. Math. Vereinig., vol. 22, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 1.\\[0.75em]
\textbf{Sufficient Conditions for the Parametric Representation.}
\end{center}\nopagebreak[4]

1. The possibility of reducing the construction of equations with prescribed group to a parametric representation follows from Hilbert's irreducibility theorem, which says the following. Suppose the equation
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\]
---where $F_i(\lambda_1\cdots\lambda_r)$ denotes rational functions of the independent parameters $\lambda_1\cdots\lambda_r$, with coefficients from a number field\srcfn{***)}{In place of the number field, a general domain of rationality could also occur.} $\Omega$---has, over the field $\Omega(\lambda_1\cdots\lambda_r)$ of all rational functions of $\lambda_1\cdots\lambda_r$ with coefficients from $\Omega$, the group $\Gamma$. Then the parameters $\lambda$ can be \NFolio{11}{223}replaced by arbitrarily many rational numbers in such a way that the resulting numerical equation
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\]
has, over $\Omega$, precisely the group $\Gamma$. Such a $g(x)$ will be denoted more precisely by $g_\Gamma$.

The question now is whether \emph{such a parametric representation} (1) \emph{can be given that the resulting numerical equation} (2) \emph{runs through the totality of all $g_\Gamma$ when $\lambda_1\cdots\lambda_r$ run through all quantities from $\Omega$}---with the exclusion of those quantities from $\Omega$ that cause a reduction of the group.\srcfn{*)}{The occurrence of a double root of $g(x)=0$ is also to be included here.} In other words, the nonlinear system of equations
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\]
should have, for every system of values $a_1\cdots a_n$ corresponding to a $g_\Gamma$, a solution in quantities $\lambda_1\cdots\lambda_r$ from $\Omega$. Since the system (3) is nonlinear, a restriction must be introduced from the outset when one requires the \emph{totality} of the $g_\Gamma$ to be obtained through \emph{a single} parametric representation. Indeed, in such nonlinear systems there can always occur singular systems of values $a_1\cdots a_n$, satisfying an algebraic relation $H(a_1\cdots a_n)=0$, for which \emph{no} solution exists;\srcfn{**)}{This will shortly be developed in general in a paper on the \qtext{alternative in nonlinear systems of equations.}} for them the parametric representation (1) fails and a supplementary representation becomes necessary. In the present case, however, these singular values of $a_1\cdots a_n$ can, as will be shown, be characterized simply.

2. To obtain such a parametric representation, we impose the stronger requirement that the $\lambda_i$ be \emph{natural irrationalities belonging to the group, identically in the roots regarded as indeterminates}. By this we mean the following. If, in (1), the parameters $\lambda_1\cdots\lambda_r$ are replaced by suitably chosen \emph{rational} functions $\varphi_1(x)\cdots\varphi_r(x)$ of the indeterminates $x_1\cdots x_n$---with coefficients from $\Omega$---then (1) is to pass into
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\]
---where $\sigma_1(x)\ldots\sigma_n(x)$ denote the elementary symmetric functions of $x_1\ldots x_n$---and $h(x)$ is to have the group $\Gamma$ over the domain of rationality $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ thereby arising from $\Omega(\lambda_1\ldots\lambda_r)$. Because of the independence of the parameters, $\varphi_1(x)\ldots\varphi_r(x)$ are also to be algebraically independent functions.

To make this requirement precise, the connection between $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ and the group $\Gamma$ must be clarified. For this purpose, we first determine the most general domain of rationality $K$ over which $h(x)$ becomes $h_\Gamma$. Let $\mathfrak L_\Gamma$ denote the field of all rational functions of $x_1\ldots x_n$ with rational-number coefficients that admit $\Gamma$---also called the \qtext{Lagrange genus domain} belonging to $\Gamma$, or the invariant \NFolio{11}{224}field of $\Gamma$---and let $\Omega(\mathfrak L_\Gamma)$ denote the corresponding field arising by adjoining $\mathfrak L_\Gamma$ to $\Omega$. Thus $\mathfrak L_\Gamma$ is a subfield of the field $\mathfrak R(x_1\ldots x_n)$ of all rational functions of $x_1\ldots x_n$ with rational-number coefficients. According to the definition of the group, the most general domain $K$ is then given by \emph{any field that contains $\mathfrak L_\Gamma$ as a subfield and whose intersection with $\mathfrak R(x_1\ldots x_n)$ is exactly $\mathfrak L_\Gamma$}. Correspondingly, for every domain $K$ containing $\Omega$, its intersection with $\Omega(x_1\ldots x_n)$ is $\Omega(\mathfrak L_\Gamma)$. In particular, since by our requirement $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ is a domain $K$, its intersection with $\Omega(x_1\ldots x_n)$ is $\Omega(\mathfrak L_\Gamma)$. On the other hand, since $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ is a subfield of $\Omega(x_1\ldots x_n)$, it is exactly equal to $\Omega(\mathfrak L_\Gamma)$. The requirement therefore says that \emph{Lagrange's genus domain $\Omega(\mathfrak L_\Gamma)$ is to arise by adjoining the algebraically independent functions $\varphi_1(x)\ldots\varphi_r(x)$ to $\Omega$}; here one must have $r=n$, since $\mathfrak L_\Gamma$ contains the $n$ algebraically independent elementary functions, while on the other hand no more than $n$ functions can be algebraically independent. We shall say that $\varphi_1(x)\ldots\varphi_n(x)$ form a \emph{minimal basis} of $\Omega(\mathfrak L_\Gamma)$; or also that $\mathfrak L_\Gamma$ possesses a minimal basis with coefficients from $\Omega$.

3. It is now essential that this whole argument can be reversed, and thus actually leads to sufficient conditions\srcfn{*)}{The requirement in 2 was strengthened relative to 1, so that the conditions need not be necessary.} for the desired parametric representation. We therefore assume that $\varphi_1(x)\ldots\varphi_n(x)$ is a minimal basis of $\Omega(\mathfrak L_\Gamma)$; and let $\Omega$ be the smallest field containing the coefficients of $\varphi_1(x)\ldots\varphi_n(x)$. Then $\Omega$ is necessarily an algebraic number field and can in particular be the field $\mathfrak R$ of all rational numbers. Since $\sigma_1(x),\ldots,\sigma_n(x)$ belong to $\Omega(\mathfrak L_\Gamma)$, there exist identities in $x_1\ldots x_n$---where the $F_i$ denote rational functions of their arguments:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\]
whereas conversely $\varphi_1(x)\ldots\varphi_n(x)$, and hence also $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$, depend algebraically on $\sigma_1(x)\ldots\sigma_n(x)$ by means of the equation irreducible over $\Omega(\sigma_1(x)\ldots\sigma_n(x))$,
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\]
which is again an identity in the $x$.

By virtue of (5), this identity (6) becomes
\[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\]
and because of the algebraic independence of $\varphi_1(x)\ldots\varphi_n(x)$, (7) holds not only identically in $x$, but also identically in the $\varphi_i$; that is, identically in independent parameters $\lambda$,
\[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\]
\NFolio{11}{225}From the identity (8) it follows that the equation
\[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\]
\emph{has the group} $\Gamma$ \emph{over} $\Omega(\lambda_1\ldots\lambda_n)$. For this identity shows that the rationally known $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ is a function of the roots belonging to $\Gamma$; but no further function belonging to a subgroup of $\Gamma$ can be rationally known, as the substitution $\lambda_i=\varphi_i(x)$ shows, while under the same substitution $\lambda$ is also distinct from all its conjugates. If, further, $\Omega^*$ is any number field containing $\Omega$, then $f(x)$ \emph{has the group} $\Gamma$ \emph{over} $\Omega^*(\lambda_1\ldots\lambda_n)$; for by 2 the group is not reduced under the substitution $\lambda_i=\varphi_i(x)$ even after $\Omega^*$ is adjoined.

It remains to prove that, in the sense modified in 1, $f(x)$ actually runs through the totality of all $g_\Gamma$. For this, observe that by (5) the $F_i(\lambda)$ are algebraically independent functions of their arguments $\lambda$. The system of equations
\[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\]
therefore possesses solutions for every arbitrary system of values $a_1\ldots a_n$---with the exception of the singular ones still to be specified. For every system of values $a_1\ldots a_n$ corresponding to a $g_\Gamma$ over $\Omega^*$, the corresponding $\lambda_i$, as natural irrationalities belonging to the group,\srcfn{*)}{Cf. also below!} become quantities from $\Omega^*$. Thus, as $\lambda_1\ldots\lambda_n$ run through all systems of values, $g(x)$ runs through the totality of all equations (in the modified sense); and this totality contains the totality of the $g_\Gamma$ to which values from $\Omega^*$ correspond. Conversely, since by Hilbert's irreducibility theorem values $\lambda$ from $\Omega^*$ \qtext{in general} also correspond to equations $g_\Gamma$, the parametric representation (9) actually yields, in the sense modified in 1, the totality of all $g_\Gamma$ over $\Omega^*$.

It remains to determine the singular systems of values for which the parametric representation fails. Split into numerator and denominator, let the functions of the minimal basis be given by
\[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\]
On substituting this into the identities (5), suppose that these identities become, without cancellation,
\[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{or}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\]
so that the product over all $H_k(x)$ is divisible by the product of \NFolio{11}{226}all denominators $\chi_i(x)$. For all root systems $\alpha_1\ldots\alpha_n$ for which the product
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\]
and consequently no denominator $\chi_i(\alpha)$ vanishes either, one can divide (11) by $H_k(\alpha)$ and obtains
\[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\]
where, because the denominators do not vanish, the $\varphi_i(\alpha)$ assume finite values---and for equations $g_\Gamma$ become quantities from $\Omega^*$. Equation (12) represents the solution system of (10) as soon as $\alpha_1\ldots\alpha_n$ are chosen so that $a_k=(-1)^k\sigma_k(\alpha)$.\srcfn{*)}{The solution of the equation is thereby reduced to the solution of the system consisting of independent functions:
\[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\]}

Thus only such coefficient systems $a_k=(-1)^k\sigma_k(\alpha)$ can become \emph{singular} for which
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\]
for these, (11), instead of becoming a representation, passes into $0=0$. A special investigation is then needed to determine whether among the singular $a_1\ldots a_n$ so defined there are also some that correspond to equations $g_\Gamma$, and for which number fields.\srcfn{**)}{For example, as F. Seidelmann has shown loc. cit., equations corresponding to such singular systems of values occur only for the alternating group of equations of degrees 3 and 4, and only for those number fields $\Omega^*$ that contain the field of the third roots of unity. In each case a simple supplementary representation can be given.} In summary, we obtain the

Theorem: \emph{If the Lagrange genus domain belonging to the group $\Gamma$ possesses a minimal basis}\srcfn{***)}{From the existence of one minimal basis there follows immediately the existence of arbitrarily many, derivable from the original one by reversible rational transformations.} \emph{with coefficients from $\Omega$, then for every number field $\Omega^*$ containing $\Omega$, the totality of equations with prescribed group $\Gamma$ over $\Omega^*$ can be constructed rationally by the parametric representation \textup{(9)}---possibly with the exception of those singular with respect to the parametric representation, which can be given separately. The parameters are to run through all values from $\Omega^*$ that do not cause a reduction of the group. The construction is possible for every number field if the coefficient field $\Omega$ of the minimal basis is equal to the field $\mathfrak R$ of all rational numbers.}

Since, by Hilbert's irreducibility theorem, the parameter manifold is not lowered by excluding those values from $\Omega^*$ \NFolio{11}{227}that cause a reduction of the group, it follows further: \emph{From the existence of a minimal basis it follows that the manifold of equations with group $\Gamma$ over $\Omega^*$ is equal to the manifold of the affect-free equations; the manifold is not lowered by the affect.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 2.\\[0.75em]
\textbf{Application to Special Equations.}
\end{center}\nopagebreak[4]

We now prove the existence of the minimal basis for all groups occurring in equations of degrees 3 and 4; for this purpose we first show quite generally that, for equations of degree $n$, the problem can be reduced to one in $n-2$ indeterminates. The first reduction corresponds to the linear Tschirnhaus transformation for removing the second-highest term. We take as our first basis function $\varphi_1(x)=\sigma_1(x)$, and further observe that $\mathfrak L_\Gamma$ can be obtained rationally from all \emph{homogeneous} forms in $x_1\ldots x_n$ that admit $\Gamma$. Let $p(x_1\ldots x_n)$ be such a form. Then
\[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\]
also belongs to $\mathfrak L_\Gamma$, since it admits $\Gamma$, and moreover
\[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x),
\]
or
\[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x),
\]
with $p_1(x)$ belonging to $\mathfrak L_\Gamma$ and moreover of lower degree than $p(x)$. Continuing this procedure shows that all homogeneous forms from $\mathfrak L_\Gamma$---and hence all rational functions from $\mathfrak L_\Gamma$ whatsoever---can be rationally expressed in terms of $\varphi_1(x)=\sigma_1(x)$ and homogeneous forms
\[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\]
The quantities $y_i$, however, satisfy the linear relation $\sum y_i=0$; thus the $q(x)$ \emph{depend on only $(n-1)$ arguments.}

The second reduction rests on the fact that the $q(x)$ are homogeneous forms in their arguments. We take as our second basis function
\[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)},\quad \text{where }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i),\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\]
thus $\varphi_2(x)$ is a homogeneous fractional function of first degree in $(n-1)$ arguments, \NFolio{11}{228}namely the $y_i$ with $\sum y_i=0$. By means of $\varphi_2(x)$, however, all $q(x)$ can be rationally expressed in terms of the functions, likewise belonging to $\mathfrak L_\Gamma$,
\[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\]
where $\lambda$ denotes the degree of $q(x)$. Thus $r(x)$ is homogeneous of degree zero and therefore depends only on $(n-2)$ arguments, the ratios $y_1:y_2:\cdots:y_n$ with $\sum y_i=0$. Hence $\mathfrak L_\Gamma$ can be expressed rationally in terms of
\(
\varphi_1(x)=\sigma_1(x);\  \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
\)
and the \emph{field of all functions $r(x)$ from $\mathfrak L_\Gamma$ depending on these $(n-2)$ arguments},\srcfn{*)}{For an equation of degree $n$ without a second term,
\[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0,
\]
this second reduction corresponds to the substitution $y=\frac{x\cdot a_2}{a_3}$, which is always possible when $a_2\neq0$, $a_3\neq0$ and by which $f(x)$, up to a factor, becomes
\[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\]
that is, an equation containing only $n-2$ parameters:
\[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\]} whereby the desired reduction is accomplished.

For equations of degrees 3 and 4, this yields in particular a reduction to function fields in one and two arguments, respectively. But for these a minimal basis always exists by the theorems of Lüroth and Castelnuovo.\srcfn{**)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875); G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). That a minimal basis need not exist for fields in more than two indeterminates was shown by F. Enriques by a counterexample, Rend. Acc. Linc., vol. 21, 21 Jan. 1912.} In fact, in the case of one indeterminate, the minimal basis can be obtained by rational operations and therefore, specifically for $\mathfrak L_\Gamma$, contains only rational-number coefficients. In the case of two indeterminates, according to Castelnuovo, one might still have a basis with coefficients from an algebraic number field $\Omega$; the actual investigation (cf. F. Seidelmann, loc. cit.) shows that here too, for every $\mathfrak L_\Gamma$, one obtains a basis with rational-number coefficients. This can be seen almost without calculation from the fact that for the four-group such a rational-number basis can be chosen, namely
\[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\]
where
\[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\]
and from the fact that the alternating group passes into the cyclic group of the three basis functions $\varphi_2,\varphi_3,\varphi_4$, while each group of order eight passes into the symmetric \NFolio{11}{229}group of two of these functions, thereby effecting a reduction to the groups of equations of degrees 3 and 2. For the cyclic group, however, a rational-number basis is already known from Abel, although not formulated as such.\srcfn{*)}{Cf. Weber, Algebra (small edition), § 93, formula (12).} Thus it is proved: \emph{The totality of equations of degrees 3 and 4 with prescribed group---possibly with the exception of those singular with respect to the parametric representation---can be constructed rationally by parametric representation over any prescribed domain of rationality; their manifold is equal to the manifold of the affect-free equations.}

The actual investigation shows (cf. F. Seidelmann, loc. cit.) that a supplementary representation is needed only for the alternating group and only over domains of rationality containing the field of third roots of unity, whereas in all other cases the parametric representation supplies the totality without qualification.

It should also be noted that the minimal basis is known for all \emph{Abelian groups}.\srcfn{**)}{E. Fischer: Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen. Gött. Nachr. 1915, and Zur Theorie der endlichen Abelschen Gruppen. Math. Ann. 77 (1915).} Here, however, the basis has coefficients from the cyclotomic field derived from the group characters. Thus, in this case, no new results can be obtained for the construction of equations with prescribed group.

Göttingen, July 1916.

\PaperStart{12}{1918}{Invariants of Arbitrary Differential Expressions}\Example{10}\NFolio{12}{37}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries 12. Invariants of Arbitrary Differential Expressions.}\par
\vspace{0.8em}
By\par
\vspace{0.8em}
Emmy Noether in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, pp. 37--44
\end{center}

\vspace{3em}
\begin{center}
Presented in the session of 25 January 1918 by F. Klein.
\end{center}

By a differential expression I mean a function
\(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\) of the \(n\)
variables \(x_1\ldots x_n\) and their differentials
\(dx_1\ldots dx_n\), which is assumed to be analytic in both systems
of \(n\) arguments, but not necessarily real. I now take as underlying
group the group of all analytic transformations of the variables, to
which corresponds the group of all linear transformations of the
differentials:
\srcnumdisplay{(1)}{%
x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
}
under which \(f(x,dx)\) is to pass into \(g(y,dy)\). By an invariant of
\(f(x,dx)\) I mean an invariant with respect to this group and the group
thereby induced for the higher differentials
\(d^2x,d\delta x\ldots\) and for the derivatives of \(f(x,dx)\); that
is, an (analytic) function \(J\) such that, for arbitrary \(f\), and by
virtue of (1), the following identity holds in the variables and in all
the differentials that occur:
\[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\]
\srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\)
will throughout be used as an abbreviation for
\[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\]
where the indices denote any of the numbers \(1\) to \(n\).}
In precisely the same way one defines the invariant of a simultaneous
system of differential expressions. If, in particular, such an invariant
contains only first differentials \(dx,\delta x\), and only derivatives
with respect to these differentials, not with respect to the variables,
then the occurrence of the \NFolio{12}{38}variables in the functions and in the linear
transformation of the differentials does not enter into consideration;
these special invariants are invariants with respect to the group of all
linear transformations of the differentials \(dx,\delta x\) with
indeterminate coefficients, and will be called projective invariants of
the simultaneous system.

For quadratic homogeneous differential forms, Christoffel (Crelle 70)
and Ricci (Math. Annalen 54) have constructed a system of invariant
formations such that all invariants become projective invariants of this
simultaneous system. The questions concerning the totality of the
invariants and concerning equivalence are thereby reduced to questions
of linear invariant theory; this is what I shall call the ``reduction
theorem.'' The complete system consists of countably infinitely many
forms; but for invariants of any finite order \(\varrho\) (that is, those
containing no derivatives with respect to the variables higher than the
\(\varrho\)-th), it consists only of finitely many forms.

In what follows I prove the validity of the ``reduction theorem'' for
arbitrary differential expressions. Here again one has a complete system
of countably infinitely many invariant formations, but only finitely many
of them for each finite order. Whereas Christoffel and Ricci base the
generation of the invariants and the proof of the reduction theorem on
eliminations that are difficult to survey, I generate the invariants
directly by invariant differentiation and variation processes (the
latter can simply be regarded as differentiation processes with respect
to other parameters). Following Lagrange (\emph{Mécanique analytique},
part 2, section IV), Riemann (Works XXII) and Lipschitz (Crelle 70, 72)
developed the algorithm of these invariant differentiation processes for
quadratic differential forms, without, however, advancing as far as the
reduction theorem. The auxiliary tool for proving the reduction theorem
is furnished by the ``normal coordinates'' introduced by Riemann for
quadratic forms (Works XIII), which transform the extremals of the
associated variational problem emanating from a point into straight
lines, but exist only for homogeneous differential expressions
\(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{It
is easy to see that \(\varPhi(\varkappa)=\varkappa^c\), where \(c\)
denotes an arbitrary real or complex quantity.}. \NFolio{12}{39}The inhomogeneous case,
however, can be reduced to this one.

\begin{center}
\textbf{I. Generation of Invariants.}
\end{center}

A generally nonterminating sequence of projective invariants of
\(f(x,dx)\) is furnished by the polars. Because the transformation of the
differentials is linear, from \(f(x,dx)=g(y,dy)\) it also follows that
\(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\); expansion in
\(\lambda\) then gives the relations characteristic of invariance:
\srcnumdisplay{(2)}{%
\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma,\\
\vdots
\end{gathered}
}

Each polar, by application of a variation process \(\bdelta\), gives rise
to a nonterminating sequence of general invariants:
\srcnumdisplay{(3)}{%
\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma,\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
}
By virtue of (1), the relations (2) and (3) allow one to read off the
transformation laws for the derivatives of \(f(x,dx)\), although these
will not be needed below. From the invariants (3), by linear combination,
one can now obtain the ``normal form of the \(\varrho\)-th variation,'' which
is found for \(\varrho=1\) in Lagrange and for \(\varrho=2\) in Riemann. It is
characterized by the elimination of the mixed differentials of order
\(\varrho+1\), namely \(d^\varrho\delta,d^{\varrho-1}\delta^2\ldots\). One
obtains:
\srcnumdisplay{(4)}{%
\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho},\\
\vdots
\end{gathered}
}

From the invariants (4), by generalizing an ansatz of Riemann, one can
now obtain invariants that contain only first differentials; such
invariants will be called ``fundamental functions.'' Namely, if in
\(\varOmega_1\) \NFolio{12}{40}the differentials are replaced by the differential
quotients, then \(\varOmega_1=0\) (identically in \(\delta x\)) gives
exactly the Lagrange equations of the variational problem associated with
\(
f\!\left(\frac{dx}{dt}\right)
\).
I now impose the invariant condition that the direction
\((d+\lambda\delta)\) satisfy these Lagrange equations:
\srcnumdisplay{(5)}{%
\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\text{identically in }\bdelta x),
\end{gathered}
}
from which, by the substitution \(\bdelta=d+\lambda\delta\), there also
follows for homogeneous \(f(dx)\):
\srcnumdisplay{(6)}{%
(d+\lambda\delta)f(dx+\lambda\delta x)=0,
}
except in the case of homogeneity of first order. In the latter case,
(6) is to be added as a new condition, since then the system of equations
(5) represents only \((n-1)\) independent conditions. If in (5), or in
(5) and (6), respectively, one sets the coefficients of the zeroth,
first, and second powers of \(\lambda\) equal to zero, one obtains three
invariant systems of equations
\(\varphi=0\), \(\psi=0\), \(\chi=0\) (identically in \(\bdelta x\)),
by means of which \(d^2x,d\delta x,\delta^2x\) can be expressed in terms
of first differentials. The further invariant systems of equations
\srcnumdisplay{(7)}{%
\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
}
then suffice precisely to express all higher differentials in terms of
first ones.\srcfn{1)}{Only the linear form \(\sum A_i\,dx_i\) requires
special treatment, since here the system of equations (5) contains no
second differentials.} Thus the functions (4), combined with the
invariant system of equations (7), lead to fundamental functions
\([\varOmega_\varrho]\) containing only first differentials; moreover,
\([\varOmega_1]\) vanishes identically.

Similarly, from the differential \(\delta h(dx,\delta x)\) of a
fundamental function \(h\), one can by means of (7) again obtain a
fundamental function, which will be called the ``covariant derivative''
\([h^{(1)}]\) of \(h\); in general, let \([h^{(\sigma)}]\) denote the
covariant derivative of \([h^{(\sigma-1)}]\). These two processes thus lead
to a doubly infinite sequence of fundamental functions:
\srcnumdisplay{(8)}{%
\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

It further turns \NFolio{12}{41}out that the left-hand sides of the equations expressing
the higher differentials in terms of first ones are cogredient to the
first differentials (that is, they undergo the same linear
transformations). Thus, if instead of the higher differentials one
introduces these left-hand sides \(p,q,r\ldots\) as arguments of the
invariant, then, apart from the derivatives, it depends only on quantities
cogredient to one another. The formation of the functions (8) indicated
above amounts simply to introducing these new quantities; every invariant
thereby becomes a sum of invariants, from which one selects the one that
contains precisely \(dx,\delta x\), but not \(p,q,r\ldots\).

It will be shown below that, under the homogeneity assumption
---\(
f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)
\)---
the fundamental functions (8) exhaust the complete system sought.

\begin{center}
\textbf{II. Normal Coordinates, Equivalence, and the Reduction Theorem.}
\end{center}

I arrive at the normal coordinates by integrating the variational problem
associated with \(f\!\left(\frac{dx}{dt}\right)\):
\srcnumdisplay{(9)}{%
\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\text{identically in }\delta x),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{as a consequence or additional condition}).
\end{gathered}
}
Because of the assumed homogeneity of \(f(dx)\), this system of equations
goes into itself under the parameter substitution
\(t=\varkappa\cdot\tau\). Thus, if by means of (9) one expresses
\(\frac{d^\varrho x_i}{dt^\varrho}\) as a function
\(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\) of the first
derivatives, then \(\varphi_\varrho^{(i)}\) is homogeneous of order \(\varrho\):
\srcnumdisplay{(10)}{%
\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
}
If, in integrating (9), one now prescribes for \(t=t_0\) the initial
values
\(
x=(x)_0,\  \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
\)
and sets
\srcnumdisplay{(11)}{%
u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
}
---where, by virtue of
\(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\), the parameter
\((t-t_0)\) becomes proportional to the ``length of \NFolio{12}{42}the extremal''---then
the expansion in powers of \((t-t_0)\), by (10), gives
\srcnumdisplay{(12)}{%
x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
}
This expansion can be regarded as a transformation of variables
\(x_i=x_i(u)\), where the quantities \(u\) are precisely the Riemann
normal coordinates. Thus, by (11) and (12), these coordinates transform
the extremals passing through \((x_0)\) into straight lines. Moreover,
to an arbitrary transformation of variables \(x=x(y)\) there corresponds,
by (11), a linear transformation \(u=u(v)\) of the associated normal
coordinates, where the coefficients depend only on the arbitrary system
of values \((x)_0\); hence the differentials \(du,\delta u\) undergo the
same transformation as the \(u\) themselves.

By means of (12), let \(f(x,dx)\) pass into \(F(u,du)\); or, expanded in
powers of the \(u\),
\srcnumdisplay{(13)}{%
F(u,du)=F_0(u,du)+F_1(u,du)+\cdots F_\varrho(u,du)+\cdots
}
where \(F_\varrho(u,du)\) denotes a homogeneous form of degree \(\varrho\)
in \(u\). Because the transformation \(u=u(v)\) is linear, the identity
\(F(u,du)=G(v,dv)\) also carries the individual homogeneous components
into the corresponding ones:
\srcnumdisplay{(14)}{%
F_\varrho(u,du)=G_\varrho(v,dv).
}
Thus, if one takes any fixed constant system of values for \((x)_0\),
(13) and (14) show that the equivalence of \(f(dx)\) with \(g(dy)\) is
equivalent to the equivalence of the associated systems of functions
\(F_\varrho(u,du)\) under linear transformation. Furthermore, the
\(F_\varrho(u,du)\), or the corresponding \(F_\varrho(\delta u,du)\), represent
invariants of \(f(dx)\), taken at the point \(x=(x)_0\); indeed, they
form a complete system of fundamental functions for this point
\(x=(x)_0\). Namely,
\[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\]
and this latter derivative can, by means of (12), be expressed in just
the same way through derivatives of \(f(dx)\), taken for \(x=(x)_0\), as
the correspondingly formed derivative of \(G(dv)\) can be expressed
through derivatives of \(g(dy)\). Because
\[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\]
\NFolio{12}{43}every invariant of \(f(dx)=F(du)\), taken at the point \(x=(x)_0\),
becomes a projective invariant of the \(F(\delta u,du)\), once the
higher differentials have been replaced by the \(p,q,r\ldots\)
cogredient to \(dx,\delta x\). But \((x)_0\) can now be regarded as a
parameter; to every invariant at the point \(x=(x)_0\) there corresponds
an invariant of \(f(dx)\), if only \((x)_0\) is replaced again by \(x\).
Thus, if the \(F_\varrho(\delta u,du)\) become invariants
\(\varPsi_\varrho(\delta x,dx)\), taken for \(x=(x)_0\)---for \(x=(x)_0\),
\(du,\delta u\) pass into \(dx,\delta x\)---then the \(\varPsi_\varrho\)
themselves form the fundamental functions of a complete system. It
remains to express this system of fundamental functions by explicit
invariants of \(f(dx)\), namely by the functions (8). Their generation by
differentiation processes shows that this is possible. For the terms of
highest order, these processes become simple polarization processes, and
a transformation analogous to the Clebsch--Gordan series expansion,
combined with induction on account of the neglected terms, proves the
assertion. If one is dealing with invariants of a simultaneous system,
then the covariant derivatives of the remaining differential expressions
must be added to the fundamental functions (8), as is shown by introducing
into these expressions the normal coordinates belonging to \(f(dx)\).

The equivalence of \(f(dx)\) with \(g(dy)\), which had been reduced to
(14), is therefore also equivalent to the equivalence of the \(\varPsi_\varrho\),
or equally of the functions (8), under linear transformation of the
differentials, without any special integrability conditions being
required, as follows from the possibility of reduction to (14). Thus the
reduction theorem is proved in all its parts. In particular, the identical
vanishing of the sequence of functions
\([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) is necessary and
sufficient for \(f(dx)\) to be transformable into an expression with
constant coefficients.

Finally, if instead of the group of all analytic transformations one
takes a subgroup as the basis, then the group of the corresponding linear
transformations of the \(u\) also becomes a subgroup of the projective
group; the invariants of \(f(dx)\) again become invariants of the functions
(8) under linear transformation, but now with respect to this subgroup.
Thus, by homogenizing, the case of nonhomogeneous functions \(f(dx)\) can
be reduced to the affine group; the complete system \NFolio{12}{44}can here be derived
from the functions (8) formed for one additional variable.

From the reduction theorem one obtains the special case of quadratic
forms, and more generally of forms of degree \(p\), from the fact
that here the system of functions terminates with \([\varOmega_2]\), more
generally with \([\varOmega_p]\) and its covariant derivatives, since all
later fundamental functions become projective invariants of these. This
explains the distinguished position of the Riemannian curvature form
\([\varOmega_2]\) for quadratic forms. The question of the equivalence of
quadratic forms, or of forms of degree \(p\), comes down precisely
to the equivalence of \([\varOmega_2]\), or of
\([\varOmega_2]\ldots[\varOmega_p]\), and of their covariant derivatives under
linear transformation; and the identical vanishing of \([\varOmega_2]\),
or of \([\varOmega_2]\ldots[\varOmega_p]\), is necessary and sufficient for
transformation into forms with constant coefficients, which, for
quadratic forms, states one of the best-known results.

A more detailed presentation is to appear shortly in the
\emph{Mathematische Annalen}.
\PaperStart{13}{1918}{Invariant Variational Problems}\NFolio{13}{235}

\relax
\begin{center}
{\Large\bfseries 13. Invariant Variational Problems.}\par
\vspace{0.6em}
(For F. Klein on the fiftieth anniversary of his doctorate.)\par
\vspace{0.6em}
By\par
\vspace{0.8em}
\textbf{Emmy Noether} in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, pp. 235--257
\end{center}

\vspace{3em}
\begin{center}
Presented by F. Klein in the session of 26 July 1918\srcfn{1)}{The final version of the manuscript was submitted only at the end of September.}.
\end{center}

The subject is \protect\Example{107}variational problems that admit a continuous group (in Lie's sense); the consequences which arise from this for the corresponding differential equations find their most general expression in the theorems formulated in \S{}1 and proved in the following sections. For these differential equations arising from variational problems, much more precise assertions can be made than for arbitrary differential equations admitting a group, which form the subject of Lie's investigations. What follows therefore rests on a combination of the methods of the formal \protect\Example{108}calculus of variations with those of Lie group theory. For special groups and variational problems this combination of methods is not new; I mention Hamel and Herglotz for special finite groups, Lorentz and his students (for example Fokker), Weyl and Klein for special infinite groups.\srcfn{2)}{Hamel: \emph{Math. Ann.} vol. 59 and \emph{Zeitschrift f. Math. u. Phys.} vol. 50. Herglotz: \emph{Ann. d. Phys.} (4) vol. 36, especially \S{}9, p. 511. Fokker, Verslag d. Amsterdamer Akad., 27 Jan. 1917. For the further literature compare the second note of Klein: Göttinger Nachrichten, 19 July 1918.\par In a paper by Kneser that has just appeared (\emph{Math. Zeitschrift} vol. 2), the issue is the construction of invariants by a similar method.} In particular, the second note of Klein and the present developments have mutually influenced one another; \NFolio{13}{236}for this I may refer to the closing remarks of Klein's note.

\section*{\S{}1. Preliminaries and formulation of the theorems}

All functions occurring below are to be assumed analytic, or at least continuous and continuously differentiable a finite number of times, and single-valued in the domain under consideration.

By a ``transformation group'' one understands, as usual, a system of transformations such that for each transformation there exists an inverse transformation contained in the system, and such that the composition of any two transformations of the system again belongs to the system. The group is called a finite continuous \(\G_\varrho\) when its transformations are contained in a most general transformation depending analytically on \(\varrho\) essential parameters \(\eps\) (that is, the \(\varrho\) parameters are not to be representable as \(\varrho\) functions of fewer parameters). Correspondingly, by an infinite continuous \(\G_{\infty\varrho}\) one understands a group whose most general transformations depend on \(\varrho\) essential arbitrary functions \(p(x)\) and their derivatives, analytically or at least continuously and with a finite number of continuous derivatives. An intermediate case between the two is the group depending on infinitely many parameters but not on arbitrary functions. Finally, a mixed group denotes one that depends both on arbitrary functions and on parameters.\srcfn{1)}{Lie defines, in \emph{Grundlagen für die Theorie der unendlichen kontinuierlichen Transformationsgruppen} (Reports of the Royal Saxon Society of Sciences, 1891) [cited as ``Grundlagen''], the infinite \protect\Example{58}continuous group as a transformation group whose transformations are given by the most general solutions of a system of partial differential equations, once these solutions do not depend only on a finite number of parameters. This gives one of the types indicated above, different from the finite group; conversely, however, the limiting case of infinitely many parameters need not necessarily satisfy a system of differential equations.}

Let \(x_1,\ldots,x_n\) be independent variables, and let \(u_1(x),\ldots,u_\mu(x)\) be functions depending on them. If one subjects the \(x\)'s and \(u\)'s to the transformations of a group, then, because the transformations are assumed invertible, among the transformed quantities there must again be exactly \(n\) independent ones, denoted \(y_1,\ldots,y_n\); the remaining quantities depending on these are denoted \(v_1(y),\ldots,v_\mu(y)\). The transformations may also contain the derivatives of the \(u\)'s \NFolio{13}{237}with respect to the \(x\)'s, thus \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\).\srcfn{1)}{I suppress the indices, as far as possible also in summations; thus, for example, \(\frac{\p^2u}{\p x^2}\) denotes \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\), and so on.} A function is called an invariant of the group if a relation holds:
\[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\]
In particular, an integral \(I\) is therefore an invariant of the group if a relation holds:
\begin{equation}
\begin{aligned}
I&=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\
 &=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{aligned}
\tag{1}
\end{equation}
\srcfntext{2)}{I write \(d x,d y\), for short, for \(d x_1\ldots d x_n,d y_1\ldots d y_n\).}
where the integration is over an arbitrary real \(x\)-domain and the corresponding \(y\)-domain\srcfn{3)}{All arguments \(x,u,\eps,p(x)\) occurring in the transformations are to be taken as real, whereas the coefficients may be complex. But since the final results are identities in the \(x,u\), the parameters, and the arbitrary functions, they also hold for complex values as soon as all occurring functions are assumed analytic. Moreover, a large part of the results can be founded without integrals, so that the restriction to the real is not necessary even for the justification. By contrast, the considerations at the end of \S{}2 and the beginning of \S{}5 do not seem to be feasible without integrals.}.

On the other hand, for an arbitrary integral \(I\), not necessarily invariant, I form the first variation \(\delta I\), and transform it by partial integration according to the rules of the calculus of variations. As is well known, once \(\delta u\), together with all its derivatives that occur, is taken to vanish at the boundary, but is otherwise arbitrary, one obtains:
\begin{equation}
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\tag{2}
\end{equation}
where the \(\psi\)'s denote the \protect\Example{64}Lagrange expressions, that is, the left-hand sides of the Lagrange equations of the corresponding variational problem \(\delta I=0\). This integral relation corresponds to an identity free of integrals in \(\delta u\) and its derivatives, which arises when one writes the boundary terms as well. As partial integration shows, these boundary terms are integrals over divergences, that is, over expressions
\[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\]
\NFolio{13}{238}where \(A\) is linear in \(\delta u\) and its derivatives. Thus one obtains:
\begin{equation}
\sum\psi_i\,\delta u_i=\delta f+\Div A.
\tag{3}
\end{equation}
In particular, if \(f\) contains only first derivatives of the \(u\)'s, then, in the case of the simple integral, the identity (3) is identical with Heun's so-called ``Lagrangian central equation'':
\begin{equation}
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\tag{4}
\end{equation}
whereas for the \(n\)-fold integral (3) becomes:
\begin{equation}
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \left(\frac{\p u_i}{\p x_1}\right)}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \left(\frac{\p u_i}{\p x_n}\right)}\,\delta u_i\right).
\tag{5}
\end{equation}
For the simple integral and \(\varkappa\) derivatives of the \(u\)'s, (3) is given by:
\begin{equation}
\begin{aligned}
\sum\psi_i\,\delta u_i
={}&\delta f
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}\\
&+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}\\
&+\cdots
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}.
\end{aligned}
\tag{6}
\end{equation}
A corresponding identity holds for the \(n\)-fold integral; in particular \(A\) contains \(\delta u\) up to the \((\varkappa-1)\)-st derivative. That (4), (5), and (6) do in fact define the Lagrange expressions \(\psi_i\) follows from the fact that, in the combinations on the right-hand sides, all higher derivatives of \(\delta u\) are eliminated, whereas the relation (2) is fulfilled, to which partial integration leads uniquely.

In what follows the issue is the two theorems:

I. \emph{If the integral \(I\) is invariant with respect to a \(\G_\varrho\), then \(\varrho\) linearly independent combinations of the Lagrange expressions become divergences; conversely, from this follows the invariance of \(I\) with respect to a \(\G_\varrho\). The theorem also holds in the limiting case of infinitely many parameters.}

II. \emph{If the integral \(I\) is invariant with respect to a \(\G_{\infty\varrho}\) in which the arbitrary functions occur up to the \(\sigma\)-th derivative, then there exist \(\varrho\) identical relations between the Lagrange expressions and their derivatives up to order \(\sigma\); here too the converse holds}.\srcfn{1)}{For certain trivial exceptional cases compare \S{}2, second note.}

For \NFolio{13}{239}mixed groups, the assertions of both theorems apply; hence there occur both dependencies and divergence relations independent of them.

Passing from these identities to the corresponding variational problem, and thus setting \(\psi=0\),\srcfn{2)}{Somewhat more generally one may also set \(\psi_i=T_i\); compare \S{}3, first note.} Theorem I says in the one-dimensional case --- where the divergence becomes a total differential --- that \(\varrho\) first integrals exist, although nonlinear dependencies may occur among them;\srcfn{3)}{Compare the end of \S{}3.} in the multidimensional case one obtains the divergence equations that recently have often been called ``conservation laws''. Theorem II says that \(\varrho\) of the Lagrange equations are consequences of the remaining ones.

The simplest example of Theorem II --- without the converse --- is the Weierstrass parameter representation; here, under homogeneity of first order, the integral is known to be invariant if one replaces the independent variable \(x\) by an arbitrary function of \(x\), while leaving \(u\) unchanged \((y=p(x);\ v_i(y)=u_i(x))\). Thus one arbitrary function occurs, but without derivatives; and to this corresponds the well-known linear relation between the Lagrange expressions themselves:
\(
\sum \psi_i\,\frac{d u_i}{d x}=0.
\)
A further example is offered by the physicists' ``general theory of relativity''. Here one is dealing with the group of all transformations of the \(x\)'s, \(y_i=p_i(x)\), while the \(u\)'s (denoted \(g_{\mu\nu}\) and \(q\)) are subjected to the transformations thereby induced for the coefficients of a quadratic and a linear differential form, transformations that contain the first derivatives of the arbitrary functions \(p(x)\). To this correspond the known \(n\) dependencies between the Lagrange expressions and their first derivatives.\srcfn{4)}{Compare, for example, Klein's presentation.}

If, in \NFolio{13}{240}particular, one specializes the group by admitting no derivatives of \(u(x)\) in the transformations, and in addition by letting the transformed independent quantities depend only on the \(x\)'s and not on the \(u\)'s, then, as will be shown in \S{}5, the invariance of \(I\) implies the relative invariance of \(\sum\psi_i\delta u_i\),\srcfn{1)}{That is, \(\sum \psi_i\delta u_i\) acquires a factor under transformations.} and likewise of the divergences occurring in Theorem I, as soon as the parameters are subjected to suitable transformations. It follows further that the first integrals mentioned above also admit the group. For Theorem II one similarly obtains the relative invariance of the left-hand sides of the dependencies, combined by means of the arbitrary functions; and, as a consequence, also a function whose divergence vanishes identically and which admits the group --- the function that in the physicists' theory of relativity mediates the connection between dependencies and energy theorem.\srcfn{2)}{Compare the second note of Klein.} Finally, in group-theoretic form, Theorem II gives the proof of a related assertion of Hilbert concerning the failure of proper energy theorems in ``general relativity''. With these supplementary remarks Theorem I contains all the theorems on first integrals known in mechanics and so forth, whereas Theorem II can be described as the greatest possible group-theoretic generalization of the ``general theory of relativity''.

\section*{\S{}2. Divergence relations and dependencies}

Let \(\G\) be a continuous group, finite or infinite. It can always be arranged that the identical transformation corresponds to the value zero of the parameters \(\eps\), respectively of the arbitrary functions \(p(x)\).\srcfn{3)}{Compare, for example, Lie, \emph{Grundlagen}, p. 331. If arbitrary functions are involved, then the special values \(a^\sigma\) of the parameters are to be replaced by fixed functions \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\); and correspondingly the values \(a^\sigma+\eps\) by \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\), and so on.} Thus the most general transformation will be of the form
\[
y_i=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots,\qquad
v_i(y)=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots,
\]
where \(\varDelta x_i,\varDelta u_i\) denote the terms of lowest degree in \(\eps\), respectively in \(p(x)\) and its derivatives; they are to be assumed linear in these \NFolio{13}{241}quantities. As will be shown later, this is no restriction of generality.

Now let the integral \(I\) be an invariant with respect to \(\G\), so that relation (1) is fulfilled. In particular, \(I\) is then also invariant with respect to the infinitesimal transformation contained in \(\G\):
\[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i.
\]
For this, relation (1) becomes:
\begin{equation}
\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x.
\end{aligned}
\tag{7}
\end{equation}
The first integral is to be extended over the \(x+\varDelta x\)-domain corresponding to the \(x\)-domain. But this integration can also be transformed into an integration over the \(x\)-domain by means of the transformation valid for infinitesimal \(\varDelta x\):
\begin{equation}
\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
\tag{8}
\end{equation}
If one therefore introduces, in place of the infinitesimal transformation \(\varDelta u\), the variation
\begin{equation}
\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
\tag{9}
\end{equation}
then (7) and (8) become:
\begin{equation}
0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
\tag{10}
\end{equation}
The right-hand side is the familiar formula for simultaneous variation of the dependent and independent variables. Since the relation (10) is fulfilled when integrating over every arbitrary domain, the integrand must vanish identically. Thus the Lie differential equations for the invariance of \(I\) pass over into the relation
\begin{equation}
\bd f+\Div(f\cdot\varDelta x)=0.
\tag{11}
\end{equation}
If one expresses \(\bd f\) here, by (3), in terms of the Lagrange expressions, one obtains
\begin{equation}
\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
\tag{12}
\end{equation}
and this relation therefore represents, for every invariant integral \(I\), an \NFolio{13}{242}identity in all occurring arguments; it is the desired form of the Lie differential equations for \(I\).\srcfn{1)}{(12) becomes \(0=0\) for the trivial case --- which can occur only if \(\varDelta x,\varDelta u\) also depend on derivatives of \(u\) --- when \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\). These infinitesimal transformations must therefore always be split off from the groups, and in the formulation of the theorems only the number of the remaining parameters or arbitrary functions is to be counted. Whether the remaining infinitesimal transformations still always form a group must be left open.}

First assume \(\G\) to be a finite continuous group \(\G_\varrho\). Since, by assumption, \(\varDelta u\) and \(\varDelta x\) are linear in the parameters \(\eps_1,\ldots,\eps_\varrho\), by (9) the same holds for \(\bd u\) and its derivatives; hence \(A\) and \(B\) are linear in the \(\eps\). I therefore put
\[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\]
where \(\bd u^{(1)},\ldots\) are functions of \(x,u,\frac{\p u}{\p x},\cdots\). From (12) follow the desired \protect\Example{13}divergence relations:
\begin{equation}
\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
\tag{13}
\end{equation}
Thus \(\varrho\) linearly independent combinations of the Lagrange expressions become divergences. The linear independence follows from the fact that, by (9), \(\bd u=0,\ \varDelta x=0\) would imply \(\varDelta u=0,\ \varDelta x=0\), and hence a dependency between the infinitesimal transformations. But by hypothesis no such dependency holds for any parameter value; otherwise the \(\G_\varrho\) arising again by integration from the infinitesimal transformations would depend on fewer than \(\varrho\) essential parameters. The further possibility \(\bd u=0,\ \Div(f\varDelta x)=0\) has been excluded. These conclusions remain valid in the limiting case of infinitely many parameters.

Now let \(\G\) be an infinite continuous group \(\G_{\infty\varrho}\). Then again \(\bd u\) and its derivatives, hence also \(B\), are linear in the arbitrary functions \(p(x)\) and their derivatives.\srcfn{2)}{That it is no restriction to assume the \(p\)'s independent of \(u,\frac{\p u}{\p x},\cdots\) is shown by the converse.} Substitution of the values of \(\bd u\), still independently of (12), gives:
\[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\]
Now, \NFolio{13}{243}analogously to the formula for partial integration, by means of the identity
\[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ divergences},
\]
the derivatives of \(p\) can be replaced by \(p\) itself and by divergences that are linear in \(p\) and its derivatives. Thus:
\begin{equation}
\begin{aligned}
\sum\psi_i\bd u_i
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}+\Div\varGamma,
\end{aligned}
\tag{14}
\end{equation}
In combination with (12) this gives:
\begin{equation}
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
\tag{15}
\end{equation}
I now form the \(n\)-fold integral over (15), extended over an arbitrary domain, and choose the \(p(x)\)'s so that they, together with all derivatives occurring in \((B-\varGamma)\), vanish at the boundary. Since the integral over a divergence reduces to a boundary integral, the integral over the left-hand side of (15) also vanishes for arbitrary \(p(x)\)'s that vanish at the boundary with sufficiently many derivatives. From the usual arguments it follows that the integrand vanishes for every \(p(x)\), giving the \(\varrho\) relations
\begin{equation}
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho).
\tag{16}
\end{equation}
These are the desired dependencies between the Lagrange expressions and their derivatives when \(I\) is invariant with respect to \(\G_{\infty\varrho}\). The linear independence follows as above, since the converse leads back to (12); and since one can again conclude from the infinitesimal transformations to the finite ones, as is carried out more fully in \S{}4. Accordingly, for a \(\G_{\infty\varrho}\), \(\varrho\) arbitrary transformations already occur in the infinitesimal transformations. From (15) and (16) it follows further that \(\Div(B-\varGamma)=0\).

If, corresponding to a ``mixed group'', one takes \(\varDelta x\) and \(\varDelta u\) to be linear in the \(\eps\)'s and the \(p(x)\)'s, then by setting once the \(p(x)\)'s and once the \(\eps\)'s equal to zero, one sees that both the divergence relations (13) and the dependencies (16) exist.

\section*{\S{}3. The converse in the case of the finite group}

To \NFolio{13}{244}prove the converse, the preceding considerations must first be run through, in essence, in reverse order. From the validity of (13), multiplying by the \(\eps\)'s and adding gives the validity of (12); and by means of the identity (3) one obtains a relation
\(
\bd f+\Div(A-B)=0.
\)
Thus, if one sets \(\varDelta x=\frac1f(A-B)\), one thereby arrives at (11); by integration this finally gives (7), \(\varDelta I=0\), hence the invariance of \(I\) with respect to the infinitesimal transformation determined by \(\varDelta x,\varDelta u\), where the \(\varDelta u\)'s are determined by (9) from \(\varDelta x\) and \(\bd u\), and \(\varDelta x,\varDelta u\) become linear in the parameters. But \(\varDelta I=0\) implies, in the known way, the invariance of \(I\) with respect to the finite transformations arising by integration of the simultaneous system:
\begin{equation}
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{for }t=0\right).
\tag{17}
\end{equation}
These finite transformations contain \(\varrho\) parameters \(a_1\ldots a_\varrho\), namely the combinations \(t\eps_1,\ldots,t\eps_\varrho\). From the assumption that there are to be \(\varrho\), and only \(\varrho\), linearly independent divergence relations (13), it follows further that the finite transformations, as soon as they do not contain the derivatives \(\frac{\p u}{\p x}\), always form a group. In the contrary case, at least one \protect\Example{46}infinitesimal transformation arising by Lie's bracket process would not be a linear combination of the remaining \(\varrho\); and since \(I\) also admits this transformation, there would be more than \(\varrho\) linearly independent divergence relations. Or else this infinitesimal transformation would be of the special form \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\). But then \(\varDelta x\) or \(\varDelta u\) would depend on derivatives, contrary to the assumption. Whether this case can occur when derivatives appear in \(\varDelta x\) or \(\varDelta u\) must be left open; then all functions \(\varDelta x\) for which \(\Div(f\cdot\varDelta x)=0\) must still be added to the \(\varDelta x\) determined above in order to obtain the group property again, but by agreement the parameters thereby added are not to be counted. This proves the converse.

It also follows from this converse that \(\varDelta x\) and \(\varDelta u\) may indeed be assumed linear in the parameters. If \(\varDelta u\) and \(\varDelta x\) were forms of higher degree in \(\eps\), then, because of the linear independence of the power products of the \(\eps\)'s, entirely corresponding \NFolio{13}{245}relations (13), only in larger number, would follow; by the converse, these imply invariance of \(I\) with respect to a group whose infinitesimal transformations contain the parameters linearly. If this group is to contain exactly \(\varrho\) parameters, then there must be linear dependencies among the divergence relations originally obtained from the terms of higher degree in \(\eps\).

It should also be noted that, in the case where \(\varDelta x\) and \(\varDelta u\) also contain derivatives of the \(u\)'s, the finite transformations may depend on infinitely many derivatives of the \(u\)'s; for in this case the integration of (17), when determining
\(
\frac{d^2x_i}{d t^2},\quad \frac{d^2u_i}{d t^2},
\)
leads to
\[
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
\]
so that in general the number of derivatives of \(u\) grows at every step. An example is:
\[
f=\frac12 u'^2,\qquad
\psi=-u'',\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps,
\]
\[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\]
Since the Lagrange expressions of a divergence vanish identically, the converse finally shows the following: if \(I\) admits a \(\G_\varrho\), then every integral that differs from \(I\) only by a boundary integral, that is, by an integral over a divergence, also admits a \(\G_\varrho\) with the same \(\bd u\)'s, while its infinitesimal transformations will in general contain derivatives of the \(u\)'s. Thus, corresponding to the preceding example,
\(
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
\)
admits the infinitesimal transformation \(\varDelta u=x\eps,\ \varDelta x=0\); whereas derivatives of \(u\) occur in the infinitesimal transformations corresponding to \(f\).

If one passes to the variational problem, that is, if one sets \(\psi_i=0\),\srcfn{1)}{\(\psi_i=0\), or somewhat more generally \(\psi_i=T_i\), where the \(T_i\)'s are newly adjoined functions, are called ``field equations'' in physics. In the case \(\psi_i=T_i\), the identities (13) pass into the equations \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\), which in physics are also still called conservation laws.} then (13) becomes the equations
\(
\Div B^{(1)}=0,\ldots,\qquad \Div B^{(\varrho)}=0,
\)
which are often called ``conservation laws''. In the one-dimensional case this gives:
\[
B^{(1)}=\mathrm{const.},\ldots,\qquad B^{(\varrho)}=\mathrm{const.}.
\]
Here the \(B\)'s contain at most \((2\varkappa-1)\)-st derivatives of \(u\) (by (6)), as soon as \(\varDelta u\) and \(\varDelta x\) contain no derivatives higher than the \(\varkappa\)-th derivatives occurring in \(f\). Since \(\psi\) contains, in general, \(2\varkappa\)-th \NFolio{13}{246}derivatives,\srcfn{1)}{As soon as \(f\) is nonlinear in the \(\varkappa\)-th derivatives.} one thus has the existence of \(\varrho\) first integrals. That nonlinear dependencies may exist among them is shown again by the above \(f\). To the linearly independent \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) correspond the linearly independent relations
\[
u''=\frac{d}{d x}u',\qquad
u''u'=\frac12\frac{d}{d x}(u')^2,
\]
whereas among the first integrals \(u'=\mathrm{const.},\ u'^2=\mathrm{const.}\) there is a nonlinear dependency. This is the elementary case in which \(\varDelta u,\varDelta x\) contain no derivatives of \(u\).\srcfn{2)}{Otherwise one has additionally \(u'^\lambda=\mathrm{const.}\) for every \(\lambda\), corresponding to
\[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\]}

\section*{\S{}4. The converse in the case of the infinite group}

First it is to be shown that the assumption of linearity of \(\varDelta x\) and \(\varDelta u\) is no restriction. Here this follows, even without the converse, from the fact that \(\G_{\infty\varrho}\) depends formally on \(\varrho\), and only \(\varrho\), arbitrary functions. Namely, in the nonlinear case, when transformations are composed, the terms of lowest order add and the number of arbitrary functions would increase. Indeed, suppose for instance that
\[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\\
&=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}
+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots,
\end{aligned}
\]
where
\[
p^\nu=(p^{(1)})^{\nu_1}\cdots(p^{(\varrho)})^{\nu_\varrho},
\]
and correspondingly
\(
v=B\!\left(x,u,\frac{\p u}{\p x},\ldots;p\right).
\)
Then, by composition with
\(
z=A\!\left(y,v,\frac{\p v}{\p y},\ldots;q\right),
\)
the terms of lowest order give
\[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\]
If here some coefficient other than \(a\) and \(b\) is different from zero, so that a term
\[
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
\]
actually occurs for \(\sigma>1\), then it cannot be written as the differential quotient of a single function, nor as a product of powers of such a quotient. Thus \NFolio{13}{247}the number of arbitrary functions has increased against the hypothesis. If all coefficients other than \(a\) and \(b\) vanish, then, depending on the values of the exponents \(\nu_1\ldots\nu_\varrho\), the second term is the differential quotient of the first (as, for example, always for a \(\G_{\infty1}\)), so that linearity actually occurs; or else the number of arbitrary functions increases here as well. Hence, because of linearity in \(p(x)\), the infinitesimal transformations satisfy a system of linear partial differential equations; and, since the group property is fulfilled, they form an ``infinite group of infinitesimal transformations'' in Lie's sense (Grundlagen, \S{}10).

The converse now results similarly to the case of the finite group. The existence of the dependencies (16), after multiplication by \(p^{(\lambda)}(x)\) and addition, leads by means of the identical transformation (14) to
\(
\sum\psi_i\bd u_i=\Div\varGamma.
\)
From this, as in \S{}3, one obtains the determination of \(\varDelta x\) and \(\varDelta u\), and the invariance of \(I\) with respect to these infinitesimal transformations, which in fact depend linearly on \(\varrho\) arbitrary functions and their derivatives up to order \(\sigma\). That these infinitesimal transformations, when they contain no derivatives \(\frac{\p u}{\p x},\cdots\), certainly form a group follows as in \S{}3, since otherwise more arbitrary functions would occur by composition, whereas by assumption there are to be only \(\varrho\) dependencies (16). Thus they form an ``infinite group of infinitesimal transformations''. But such a group consists (Grundlagen, Theorem VII, p. 391) of the most general infinitesimal transformations of a certain thereby defined ``infinite group \(\G\) of finite transformations'' in Lie's sense. Every finite transformation is thereby generated from infinitesimal ones (Grundlagen, \S{}7),\srcfn{1)}{From this it follows in particular that the group \(\G\) generated from the infinitesimal transformations \(\varDelta x,\varDelta u\) of a \(\G_{\infty\varrho}\) leads back again to \(\G_{\infty\varrho}\). For \(\G_{\infty\varrho}\) contains no infinitesimal transformations depending on arbitrary functions and different from \(\varDelta x,\varDelta u\), and cannot contain independent transformations depending on parameters either, since otherwise it would be a mixed group. But by the preceding argument the finite transformations are determined by the infinitesimal ones.} and therefore arises by integration of the simultaneous system:
\[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{for }t=0\right).
\]
It may be necessary, however, to let the arbitrary \(p(x)\)'s \NFolio{13}{248}still depend on \(t\). Thus \(\G\) in fact depends on \(\varrho\) arbitrary functions. In particular, if it is sufficient to take \(p(x)\) free of \(t\), then this dependency is analytic in the arbitrary functions \(q(x)=t\cdot p(x)\).\srcfn{1)}{The question whether this latter case perhaps always occurs was raised by Lie in another formulation (Grundlagen, \S{}7 and \S{}13, end).} If derivatives \(\frac{\p u}{\p x},\cdots\) occur, it may be necessary to adjoin infinitesimal transformations \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) before drawing the same conclusions.

Following an example of Lie (Grundlagen, \S{}7), I now indicate a rather general case in which one can get as far as explicit formulae, which also show that the derivatives of the arbitrary functions occur up to order \(\sigma\); in this case the converse is therefore complete. These are groups of infinitesimal transformations to which there corresponds the group of all transformations of the \(x\)'s and the transformations of the \(u\)'s thereby ``induced''; that is, transformations of the \(u\)'s in which \(\varDelta u\), and hence \(u\), depends only on the arbitrary functions occurring in \(\varDelta x\). It is still assumed that the derivatives \(\frac{\p u}{\p x},\cdots\) do not occur in \(\varDelta u\). Thus:
\[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\]
Since the infinitesimal transformation \(\varDelta x=p(x)\) generates every transformation \(x=y+g(y)\) with arbitrary \(g(y)\), one can in particular determine \(p(x)\) as a function of \(t\) so that the one-parameter group is generated:
\begin{equation}
x_i=y_i+t\cdot g_i(y),
\tag{18}
\end{equation}
which for \(t=0\) becomes the identity and for \(t=1\) becomes the desired \(x=y+g(y)\). Differentiation of (18) gives
\begin{equation}
\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
\tag{19}
\end{equation}
where \(p(x,t)\) is determined from \(g(y)\) by inversion of (18); conversely, (18) arises from (19) by means of the side condition \(x_i=y_i\) for \(t=0\), by which the integral is uniquely fixed. By means of (18), the \(x\)'s in \(\varDelta u\) can be replaced by the integration constants \(y\) and by \(t\); the \(g(y)\)'s then occur exactly up to their \(\sigma\)-th derivatives, since in
\(
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
\)
the \(\frac{\p y}{\p x}\) are expressed by \(\frac{\p x}{\p y}\), \NFolio{13}{249}and in general \(\frac{\p^\sigma p}{\p x^\sigma}\) is replaced by its value in
\[
\frac{\p g}{\p y},\ldots,\frac{\p x}{\p y},\ldots\frac{\p^\sigma x}{\p y^\sigma}.
\]
For the determination of the \(u\)'s one therefore obtains the system of equations
\[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right),
\qquad (u_i=v_i\ \text{for }t=0),
\]
in which only \(t\) and \(u\) are variables, while \(g(y),\ldots\) belong to the coefficient domain; hence integration gives
\[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1}.
\]
Thus one obtains transformations that depend exactly on \(\sigma\) derivatives of the arbitrary functions. The identity is contained in this for \(g(y)=0\), by (18); and the group property follows from the fact that the procedure just described yields every transformation \(x=y+g(y)\), whereby the induced transformation of the \(u\)'s is uniquely determined, so that the group \(\G\) is exhausted.

It also follows incidentally from the converse that it is no restriction to assume that the arbitrary functions depend only on the \(x\)'s, and not on \(u,\frac{\p u}{\p x},\cdots\). In the latter case, in the identical transformation (14), and hence also in (15), besides the \(p^{(\lambda)}\)'s there would occur the derivatives \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\). If one now successively takes the \(p^{(\lambda)}\)'s to be of zeroth, first, and higher degrees in \(u,\frac{\p u}{\p x},\cdots\), with arbitrary functions of \(x\) as coefficients, then dependencies (16) again arise, only in greater number. But by the preceding converse they can be brought back to the earlier case by being combined with arbitrary functions depending only on \(x\). Similarly one shows that mixed groups correspond to the simultaneous occurrence of dependencies and independent divergence relations.\srcfn{1)}{As in \S{}3, it follows here too from the converse that besides \(I\), every integral \(I^*\) differing from it by an integral over a divergence also admits an infinite group with the same \(\bd u\)'s; here, however, \(\varDelta x\) and \(\varDelta u\) will in general contain derivatives of the \(u\)'s. Einstein introduced such an integral \(I^*\) into general relativity in order to obtain a simpler formulation of the energy theorems. I give the infinitesimal transformations admitted by this \(I^*\), using exactly the notation of Klein's second note. The integral \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) admits the group of all transformations of the \(w\)'s and the group thereby induced for the \(g_{\mu\nu}\)'s. To this correspond the dependencies ((30) in Klein):
\[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}=0.
\]
Now \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\), where \(\mathfrak{K}^*=\mathfrak{K}+\Div\), and consequently \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\), where \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) denote the Lagrange expressions respectively. The given dependencies are therefore also dependencies for \(\mathfrak{K}_{\mu\nu}^*\); and after multiplication by \(p^\tau\) and addition, by reversing the transformations of product differentiation, one obtains
\[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0,
\]
\[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\]
Comparison with the Lie differential equation
\(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) gives
\[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right),
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma,
\]
as infinitesimal transformations admitted by \(I^*\). These infinitesimal transformations therefore depend on the first and second derivatives of the \(g^{\mu\nu}\)'s, and contain the arbitrary \(p\)'s up to the first derivative.}

\section*{\S{}5. Invariance of the individual components of the relations}

If the group \(\G\) is specialized to the simplest \NFolio{13}{250}case, the one ordinarily considered, by admitting no derivatives of the \(u\)'s in the transformations and by letting the transformed independent variables depend only on the \(x\)'s and not on the \(u\)'s, then one can infer the invariance of the individual components in the formulae. First, by familiar arguments, one obtains the invariance of
\(
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x,
\)
hence the relative invariance of \(\sum\psi_i\delta u_i\)\srcfn{1)}{That is, \(\sum\psi_i\delta u_i\) acquires a factor under transformations; in algebraic invariant theory this has always been called relative invariance.}, where \(\delta\) denotes any variation. Namely, on the one hand,
\[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y.
\]
On the other hand, for \(\delta u,\delta\frac{\p u}{\p x},\cdots\) vanishing at the boundary, to which, because of the linear homogeneous transformation of \(\delta u,\delta\frac{\p u}{\p x},\cdots\), there corresponds \(\delta v,\delta\frac{\p v}{\p y},\cdots\) also vanishing at the boundary, one has
\[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x,
\]
\[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y.
\]
Thus, for \(\delta u,\delta\frac{\p u}{\p x},\cdots\) vanishing at the boundary,
\[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\]
\[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\]
If one expresses \(y,v,\delta v\) in the third integral by \(x,u,\delta u\), and \NFolio{13}{251}sets it equal to the first, then one obtains a relation
\[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\]
for \(\delta u\) vanishing at the boundary but otherwise arbitrary. From this it follows, as is known, that the integrand vanishes for arbitrary \(\delta u\); hence the relation
\[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\]
holds identically in \(\delta u\). This expresses the relative invariance of \(\sum\psi_i\delta u_i\), and consequently the invariance of
\[
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x\srcfnmark{1)}.
\]
\srcfntext{1)}{These arguments fail if \(y\) also depends on the \(u\)'s, because then \(\delta f(y,v,\p v/\p y,\ldots)\) also contains terms \(\sum(\p f/\p y)\delta y\), so that the divergence transformation does not lead to the Lagrange expressions. They likewise fail if derivatives of the \(u\)'s are admitted; then the \(\delta v\)'s become linear combinations of \(\delta u,\delta(\p u/\p x),\ldots\), and hence only after a further divergence transformation lead to an identity \(\int\!\cdots\!\int(\sum\chi_i(u,\ldots)\delta u)d x=0\), so that on the right the Lagrange expressions again do not occur.\par The question whether the invariance of \(\int\!\cdots\!\int(\sum\psi_i\delta u_i)d x\) already allows one to conclude the existence of divergence relations is, by the converse, equivalent to the question whether it implies invariance of \(I\) with respect to a group that need not lead to the same \(\varDelta u,\varDelta x\), but does lead to the same \(\bd u\). In the special case of the simple integral and only first derivatives in \(f\), for the finite group one can infer the existence of first integrals from the invariance of the Lagrange expressions (compare, for example, Engel, Gött. Nachr. 1916, p. 270).}

To apply this to the derived divergence relations and dependencies, one must first show that the \(\bd u\) derived from \(\varDelta u,\varDelta x\) actually satisfies the transformation laws for the variation \(\delta u\), provided only that the parameters, respectively arbitrary functions, in \(\bd v\) are determined as they correspond to the similar group of infinitesimal transformations in \(y,v\). Let \(\frakT_q\) denote the transformation that carries \(x,u\) into \(y,v\); and let \(\frakT_p\) be an infinitesimal transformation in \(x,u\). Then the similar one in \(y,v\) is given by \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\), where the parameters, respectively arbitrary functions, \(r\) \NFolio{13}{252}are determined by \(p\) and \(q\). In formulae this is expressed as follows:
\[
\frakT_p:\ \xi=x+\varDelta x(x,p),\qquad u^*=u+\varDelta u(x,u,p);
\]
\[
\frakT_q:\ y=A(x,q),\qquad v=B(x,u,q);
\]
\[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q),\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\]
But from this arises \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\), hence
\[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\]
where, by means of the inverse of \(\frakT_q\), one regards the \(x\)'s as functions of the \(y\)'s and retains only the infinitesimal terms. Thus one has the identity
\begin{equation}
\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
\tag{20}
\end{equation}

If, in this, one replaces \(\xi=x+\varDelta x\) by \(\xi-\varDelta \xi\), so that \(\xi\) goes back into \(x\) and hence \(\varDelta x\) vanishes, then by the first formula (20) \(\eta\) also goes back into \(y=\eta-\varDelta\eta\). If under this substitution \(\varDelta u(p)\) goes over into \(\bd u(p)\), then \(\varDelta v(r)\) also goes over into \(\bd v(r)\), and the second formula (20) gives
\[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\]
\[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p).
\]
Thus the transformation formulae for variations are indeed satisfied, provided only that \(\bd v\) is taken to depend on the parameters, respectively arbitrary functions, \(r\).\srcfn{1)}{It is again seen that \(y\) must be assumed independent of \(u\), and so on, if the conclusions are to hold. As an example, one may cite the \(\delta g^{\mu\nu}\) and \(\delta q_\varrho\) indicated by Klein, which satisfy the transformations for variations as soon as the \(p\)'s are subjected to a vector transformation.}

It follows in particular that \(\sum\psi_i\bd u_i\) is relatively invariant; hence also, by (12), since the divergence relations are also fulfilled in \(y,v\), the relative invariance of \(\Div B\); and further, by (14) and (13), the relative invariance of \(\Div\varGamma\) and of the left-hand sides of the dependencies combined with the \(p^{(\lambda)}\)'s, where in the transformed formulae the arbitrary \(p(x)\)'s (respectively the parameters) are everywhere to be replaced by the \(r\)'s. From this follows also the relative invariance of \(\Div(B-\varGamma)\), that is, of the \NFolio{13}{253}divergence of a system of functions \(B-\varGamma\) that does not vanish identically, but whose divergence vanishes identically.

From the relative invariance of \(\Div B\), in the one-dimensional case and for a finite group, one can draw a further conclusion about the invariance of the first integrals. The transformation of the parameters corresponding to the infinitesimal transformation becomes, by (20), linear and homogeneous; and because all transformations are invertible, the \(\eps\)'s are also linear and homogeneous in the transformed parameters \(\eps^*\). This invertibility is certainly preserved when one sets \(\psi=0\), since no derivatives of \(u\) occur in (20). By equating the coefficients of the \(\eps^*\) in
\[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\]
the quantities \(\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)\) also become linear homogeneous functions of the \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\). Thus from
\[
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\quad\text{or}\quad B^{(\lambda)}(x,u)=\mathrm{const.}
\]
it follows that
\[
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\quad\text{or}\quad B^{(\lambda)}(y,v)=\mathrm{const.}
\]
The \(\varrho\) first integrals corresponding to a \(\G_\varrho\) therefore each admit the group, so that the further integration is also simplified. The simplest example of this is that \(f\) is free of \(x\) or of a \(u\), corresponding to the infinitesimal transformations \(\varDelta x=\eps,\varDelta u=0\), respectively \(\varDelta x=0,\varDelta u=\eps\). Then \(\bd u=-\eps\frac{d u}{d x}\), respectively \(\eps\); and since \(B\) is derived from \(f\) and \(\bd u\) by differentiation and rational operations, it is also free of \(x\), respectively \(u\), and admits the corresponding groups.\srcfn{1)}{In those cases where the existence of first integrals already follows from the invariance of \(\int(\sum\psi_i\delta u_i)d x\), these do not admit the complete group \(\G_\varrho\). For example, \(\int(u''\delta u)d x\) admits the infinitesimal transformation \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\); whereas the first integral \(u-u'x=\mathrm{const.}\), corresponding to \(\varDelta x=0,\varDelta u=x\eps_3\), does not admit the two other infinitesimal transformations, since it contains both \(u\) and \(x\) explicitly. To this first integral there correspond infinitesimal transformations for \(f\) that contain derivatives. Thus one sees that the invariance of \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) in any case accomplishes less than the invariance of \(I\), a point relevant to the question raised in a preceding note.}

\section*{\S{}6. An assertion of Hilbert}

From the foregoing there finally results the proof of an assertion of Hilbert concerning the connection between the failure of proper energy theorems and ``general relativity'' (Klein's first note, Göttinger Nachr. 1917, Reply, first paragraph), in a generalized group-theoretic formulation.

Suppose the integral \(I\) \NFolio{13}{254}admits a \(\G_{\infty\varrho}\), and let \(\G_\sigma\) be any finite group arising by specialization of the arbitrary functions, thus a subgroup of \(\G_{\infty\varrho}\). To the infinite group \(\G_{\infty\varrho}\) there correspond dependencies (16), to the finite group \(\G_\sigma\) divergence relations (13); conversely, from the existence of any divergence relations follows the invariance of \(I\) with respect to a finite group, which is identical with \(\G_\sigma\) if and only if the \(\bd u\)'s are linear combinations of those arising from \(\G_\sigma\). Hence the invariance with respect to \(\G_\sigma\) can lead to no divergence relations different from (13). But since from the existence of (16) follows the invariance of \(I\) with respect to the infinitesimal transformations \(\varDelta u,\varDelta x\) of \(\G_{\infty\varrho}\) for arbitrary \(p(x)\), it follows in particular that \(I\) is already invariant with respect to the infinitesimal transformations of \(\G_\sigma\) arising from these by specialization, and hence with respect to \(\G_\sigma\). The divergence relations
\(
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
\)
must therefore be consequences of the dependencies (16), which can also be written
\(
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
\)
where the \(\chi^{(\lambda)}\)'s are linear combinations of the Lagrange expressions and their derivatives. Since the \(\psi\)'s enter linearly both in (13) and in (16), the divergence relations must in particular be linear combinations of the dependencies (16). Thus
\(
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right),
\)
and the \(B^{(\lambda)}\)'s themselves are thus composed linearly from the \(\chi\)'s, that is, from the Lagrange expressions and their derivatives, and from functions whose divergence vanishes identically, as for instance the \(B-\varGamma\) occurring at the end of \S{}2, for which \(\Div(B-\varGamma)=0\), and where the divergence has at the same time the character of an invariant. I shall call divergence relations in which the \(B^{(\lambda)}\)'s can be composed in the indicated way from the Lagrange expressions and their derivatives ``improper'', and all the remaining ones ``proper''.

Conversely, if the divergence relations are linear combinations of the dependencies (16), hence ``improper'', then the invariance with respect to \(\G_\sigma\) follows from that with respect to \(\G_{\infty\varrho}\); \(\G_\sigma\) becomes a subgroup of \(\G_{\infty\varrho}\). Thus the divergence relations corresponding to a finite group \(\G_\sigma\) become improper if and only if \(\G_\sigma\) is a subgroup of an infinite group with respect to which \(I\) is invariant.

By specialization of the groups, Hilbert's original assertion follows from this. By the ``translation group'' one means the finite group
\[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\]
hence
\[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\]
Invariance with respect to the translation group says, as is known, that in
\(
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\ldots\right)d x
\)
the \(x\)'s do \NFolio{13}{255}not occur explicitly in \(f\). The associated \(n\) divergence relations
\[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\]
are to be called ``energy relations'', since the ``\protect\Example{21}conservation laws'' \(\Div B^{(\lambda)}=0\) corresponding to the variational problem correspond to the ``energy theorems'', and the \(B^{(\lambda)}\)'s to the ``energy components''. Thus one obtains: if \(I\) admits the translation group, then the energy relations become improper if and only if \(I\) is invariant with respect to an infinite group containing the translation group as a subgroup.\srcfn{1)}{The energy theorems of classical mechanics, and likewise those of the old ``theory of relativity'' (where \(\sum d x^2\) goes over into itself), are ``proper'', since no infinite groups occur here.}

An example of such infinite groups is given by the group of all transformations of the \(x\)'s and of the induced transformations of the \(u(x)\)'s in which only derivatives of the arbitrary functions \(p(x)\) occur. The translation group arises by the specialization \(p^{(i)}(x)=\eps_i\). It must remain undecided, however, whether by this means --- and by the groups arising through changing \(I\) by a boundary integral --- the most general such groups have already been given. Induced transformations of the indicated kind arise, for example, by subjecting the \(u\)'s to the coefficient transformations of a ``total differential form'', that is, of a form
\(
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
\)
which contains, besides the \(d x\)'s, also higher differentials. More special induced transformations, in which the \(p(x)\)'s occur only in first derivatives, are given by the coefficient transformations of ordinary differential forms \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\); these are the ones that have usually been considered.

A further group of the indicated kind --- which, because of the occurrence of the logarithmic term, cannot be a coefficient transformation --- is, for example, the following:
\[
y=x+p(x),\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\]
\[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\]
\srcfntext{1)}{The finite transformations can be recovered from these infinitesimal transformations by the method indicated at the end of \S{}4.}
Here the dependencies (16) become
\[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\]
and the improper energy relations become
\[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\]
A \NFolio{13}{256}simplest invariant integral of the group is
\[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\]
The most general \(I\) is determined by integration of the Lie differential equation (11)
\[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\]
which, after substituting the values for \(\varDelta x\) and \(\bd u\), becomes, as soon as one assumes \(f\) to depend on only first derivatives of the \(u\)'s,
\[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}p''(x)=0
\]
(identically in \(p(x),p'(x),p''(x)\)). Already for two functions \(u(x)\), this system of equations has solutions that actually contain the derivatives, namely
\[
f=(u_1'-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\]
where \(\varPhi\) denotes an arbitrary function of the indicated arguments.

Hilbert states his assertion by saying that the failure of proper energy theorems is a characteristic feature of the ``general theory of relativity''. For this assertion to hold literally, therefore, the designation ``general relativity'' must be taken in a wider sense than usual and extended also to the preceding groups depending on \(n\) arbitrary \NFolio{13}{257}functions\srcfn{1)}{This again confirms the correctness of a remark by Klein, namely that the designation ``relativity'' customary in physics should be replaced by ``invariance relative to a group''. (Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. Vol. 19, p. 287, 1910; reprinted in the phys. Zeitschrift.)}.

\PaperStart{14}{1919}{The Arithmetic Theory of Algebraic Functions of One Variable in Its Relation to the Other Theories and to the Theory of Number Fields}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 14. The Arithmetic Theory of Algebraic Functions of One Variable in Its Relation to the Other Theories and to the Theory of Number Fields}\par
\vspace{1em}
Report by \textsc{Emmy Noether} in Göttingen.\par
\vspace{0.5em}
\emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} 28 (1919), pp. 182--203
\end{center}

The following report arose from the wish to have a connecting link between the individual theories of algebraic functions; at the same time it may be regarded as a supplement to the report by Brill--Noether,\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} vol. 3 (1894) [cited as Brill--Noether].} in which the discussion of the arithmetic theory is essentially absent.\srcfn{2)}{With the exception of a discussion of Kronecker's investigation of the discriminant. (\emph{J. f. M.} vol. 91.)}

For discussions of the individual theories, besides Brill--Noether, the following encyclopedia articles, with the literature indicated there, come into consideration:

For the theory of Riemann: Wirtinger (II B 2), nos. 1--19;

for the theory of Weierstrass: Wirtinger (II B 2), nos. 23, 32, 33, 34;

for the algebraic-geometric theory of Brill--Noether: Wirtinger (II B 2), nos. 21--31; Berzolari (III C 4), nos. 23--38;

for the arithmetic theory of Dedekind--Weber and Hensel--Landsberg: Hensel (II C 5), [cited as Hensel]\srcfn{3)}{The parts concerning Dedekind--Weber are due to A. Ostrowski.};

more generally, for the arithmetic theory of algebraic quantities: Landsberg (I C 5), and for the arithmetic theory of algebraic functions of several variables: Jung (II C 6).

For the theory of number fields compare Hilbert's ``Zahlbericht''\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} vol. 4 (1894/95).} and the lectures on number theory by Dirichlet--Dedekind [cited as Dedekind--Zahlentheorie].\srcfn{5)}{Braunschweig, Vieweg, 4th ed. 1894.}

\subsection*{Contents}
\begin{enumerate}
\item \Historic{14-1}{Foundations of the various theories.}
\item \Historic{14-2}{Parallelism between algebraic numbers and algebraic functions (conjugate elements, basis theorems, module concept).}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{Parallelism and differences in the ideal theory of algebraic numbers and functions.}
\item \Historic{14-4}{Connection of the arithmetic foundation of series expansion with ideal theory.}
\item \Historic{14-5}{Comparison of the arithmetic theory of algebraic functions with the geometric theory. Different concept of invariance.}
\item \Historic{14-6}{Continuation of the comparison. Singular points.}
\item \Historic{14-7}{Comparison between the residuation theorem and theorems of ideal theory.}
\item \Historic{14-8}{Transcendental questions for algebraic functions and algebraic numbers.}
\end{enumerate}

\subsection*{\protect\HistoryTarget{14-1}1. Foundations of the various theories}
Riemann's theory is the only \emph{purely transcendental} one, resting on \emph{existence theorems} (Dirichlet's principle, Schwarz--Neumann methods). The \emph{integrals} of \protect\Example{4}algebraic functions are here primary, the algebraic functions themselves secondary. The functions on the \protect\Example{92}Riemann surface are characterized by their zeros and poles, corresponding to the polygons (respectively divisors) of the arithmetic theory; whereas Weierstrass also speaks of the functions themselves together with their zeros and poles. The main problem, apart from the existence theorems, is the setting up of all functions with given poles, which is accomplished by integrals of the first and second kind; and, further, the question of the number of arbitrary constants that still enter when the poles are prescribed. This latter question is answered by the Riemann--Roch theorem; corresponding to it in the arithmetic theory is the question of the dimension of a polygon class (respectively divisor class), and in the algebraic-geometric theory the question of the dimension of a complete linear system, whose answer is also provided here by the Riemann--Roch theorem. The actual construction of the functions is carried out in the arithmetic theory by means of the basis theorems; in the algebraic-geometric theory, by the residuation theorem. In particular, the zeros of the integrands of the first kind correspond to the differential class in the arithmetic theory, and to the doctrine of special groups (that is, the linear system of point groups cut out by the adjoint curves of order \((n-3)\), the \(\varphi\)-curves) in the algebraic-geometric theory.

Just as Riemann's theory historically preceded the other theories, even though the rigorous proof of the existence theorems was obtained only later, so also later, with its transcendental aids, algebraic questions were settled which to this day are not yet accessible to a purely algebraic or arithmetic treatment; here above all Hurwitz's theory of singular correspondences is to be mentioned.\srcfn{1)}{A. Hurwitz, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. \emph{Math. Ann.} vol. 28. (Compare Brill--Noether, section 10.)}

Analogies with the \NFolio{14}{184}transcendental questions in the theory of algebraic number fields will be discussed in the last section.

For the remaining theories the \emph{algebraic functions} are primary, the integrals secondary. In this respect the \emph{Weierstrass theory} rests on the transcendental foundations of power-series expansion and the residue theorem; but it then proceeds algebraically, by explicit specification of all functions under consideration.

The \emph{arithmetic theory} in the form of Hensel--Landsberg also uses \emph{the transcendental foundations of series expansion}. But by assigning divisors to the individual points on this foundation, it then proceeds purely arithmetically and can thus be viewed as a fusion of Weierstrass and Dedekind--Weber. In contrast with the latter, it simultaneously supplies methods for the actual construction of all basis functions in question. In detail it exhibits a number of simplifications compared with Dedekind--Weber, essentially by the introduction of ``fractional'' divisors. Recently Hensel\srcfn{1)}{\emph{Mathematische Zeitschrift} vol. 4; the foundation is also used as the basis of his report.} has given an arithmetic foundation for the theory of series expansions (apart from a majorant method for the convergence proof), whereby the theory has become almost purely arithmetic.

The \emph{algebraic-geometric theory} of Brill--Noether presupposes only the concept of ``successive points'' of a branch, which is reduced to the series expansion at an \emph{ordinary} point\srcfn{2)}{For successive ``singular'' points compare Brill--Noether, section 6, especially nos. 10 and 11. Ordinary successive points are, for example, the points of intersection of the tangent with the curve or higher points of contact (branch points).} and corresponds to the Weierstrass element concept; it then continues with algebraic-rational methods, essentially those of ternary elimination theory; it too reaches explicit representations.

The original, \emph{purely arithmetic theory} of Dedekind--Weber\srcfn{3)}{\emph{J. f. M.} 92 (cited as D.--W.).} is akin to Riemann's in that its theorems again have the character of existence proofs; it preserves complete purity of method.\srcfn{4)}{For this reason it is also more suitable for comparison with the other theories than, for instance, the theory of Hensel--Landsberg, which will occur only occasionally in the following comparisons. --- The theory of Abelian integrals and their inversion, insofar as it presupposes continuity, is however not treated in D.--W. nor in the further development of the algebraic theory (M. Noether, \emph{Ann.} 37).} The arithmetic foundation of the theory, where the variables play only the role of indeterminates, runs parallel to the theory of \emph{algebraic numbers}, as will be explained more closely in 2.\srcfn{1)}{A comparison of the theory of Hensel--Landsberg with number theory, especially the theory of \(p\)-adic numbers, is found in Hensel.} This foundation \NFolio{14}{185}gives the means of introducing the point concept arithmetically (compare Hensel no. 10a) and thus of setting up the concept of the absolute Riemann surface without any consideration of continuity. The theory thereby acquires a formal character; for example, the concept of the differential is also introduced purely formally. On the basis obtained by the point concept, the close kinship with the methods and concepts of the algebraic-geometric theory can be demonstrated, since the latter too, apart from the element concept, is free of transcendental aids; this is to be done in the following sections.

\subsection*{\protect\HistoryTarget{14-2}2. Parallelism between algebraic numbers and algebraic functions. (Conjugate elements, basis theorems, module concept)}
An algebraic number field is defined as a field of degree \(n\) over the field \(R\) of rational numbers; a field of algebraic functions of one variable as a field of degree \(n\) over the field \(K(z)\) of all rational functions of one indeterminate \(z\) with arbitrary complex coefficients. Thus for both fields all theorems hold in common which abstract completely from the special nature of the ground field; these are the theorems on bases, norms, traces, and discriminants.\srcfn{2)}{D.--W., § 1 and 2; Hensel no. 4 (with note 5).} All these concepts are introduced by Dedekind--Weber without the use of conjugate elements. It should be noted, however, that \emph{the concept of the conjugate field can be defined in an entirely formal way}, as Steinitz showed following Kronecker.\srcfn{3)}{Steinitz, Algebraische Theorie der Körper. (\emph{J. f. M.} 137, § 6 and 8.)} Namely, if \(K\) is an arbitrary field and \(\varphi(x)\) a polynomial in \(x\) irreducible over \(K\), then the system of residue classes modulo \(\varphi(x)\) forms a field. If one assigns to the residue class of \(x\) an element \(j\), then under the isomorphic assignment the element \(f(j)\) corresponds to the residue class represented by the polynomial \(f(x)\). Since all polynomials divisible by \(\varphi(x)\) represent the zero class, \(\varphi(j)\) is assigned to the zero class; the element \(j\) can thus symbolically be regarded as a zero of \(\varphi(x)=0\) and generates the algebraic field \(K(j)\). Repetition of the procedure leads to the \(n\) conjugate fields \(K(j), K(j'),\ldots,K(j^{(n-1)})\). Thus one may in particular speak of \emph{conjugate elements} also for algebraic functions, \emph{without leaving the purely arithmetic theory.}

The two ground fields \(R\) and \(K(z)\) have the property in common that in them the system of all integral \NFolio{14}{186}quantities is defined, as rational integers and as polynomials in one indeterminate, respectively. These integral quantities have the characteristic property that any two \(a\) and \(b\) possess a \emph{greatest common divisor} \(d\) that is representable in the form \(ma+nb\), where \(d,m,n\) are also integral quantities from \(R\) or \(K(z)\); and indeed \(d\) is the absolutely smallest number, respectively the polynomial of lowest degree, representable in this form. On this property alone, which entails the \emph{unique decomposition into prime factors for rational integers and for polynomials in one indeterminate}, rest the theorems on the integral quantities of the algebraic or extension field. The argument proving the existence of the greatest common divisor also gives the existence of a \emph{fundamental system} or a \emph{basis of the integral quantities} of the algebraic field. If one considers only such bases of the field as consist of \emph{integral} quantities, then their discriminant becomes a rational integer, respectively a polynomial in one indeterminate. Every basis that corresponds to the absolutely smallest number, respectively to the function of lowest degree, forms a fundamental system.

A more precise insight into the basis questions, also for more general fields, is given by the introduction of the \emph{module concept}, which shall be formulated so as to include the definitions that occur differently in the literature according to the nature of the elements. \emph{A module --- with respect to a basic integral domain \(\mathfrak J\) ---} is \emph{a system of elements} such that \emph{the difference of two elements again belongs to the system, and likewise the product of an element with an arbitrary quantity from \(\mathfrak J\)}. (If \(\mathfrak J\) consists of the rational integers, then the second requirement is a consequence of the first.)\srcfn{1)}{The module concept is due to Dedekind, who first introduced the number module (\(\mathfrak J=\) rational integers) in the second edition of the \emph{Zahlentheorie}; the module of integral linear forms is also implicitly contained there. In Dedekind--Weber the ``function modules'' occur, whose elements consist of algebraic functions, whereas \(\mathfrak J\) consists of all polynomials in one indeterminate. --- The module of homogeneous forms in \(n\) indeterminates, more generally of polynomials, occurs first in Hilbert (\emph{Annalen} 36); \(\mathfrak J\) consists of all polynomials, and since the elements are also polynomials, this module falls under our ideal definition. Kronecker's ``module systems'' of polynomials start from the basis, not from the abstract definition.}

Every module that has a basis of finitely many elements through which every element can be represented linearly with coefficients from \(\mathfrak J\) is called \emph{finite} (finitely generated); in particular, every one-term module is therefore of the form \(c\cdot\alpha\), where \(\alpha\) denotes the basis element and \(c\) runs through all quantities from \(\mathfrak J\). \emph{A module whose elements themselves belong to \(\mathfrak J\) is called an ideal in \(\mathfrak J\);} whence follows the concept of a finite ideal, and in particular of a one-term ideal (principal ideal).

Now \NFolio{14}{187}all basis theorems for integral quantities and ideals rest on the following theorem:

\emph{If \(M\) is a module with respect to \(\mathfrak J\), whose elements consist of linear forms in \(n\) indeterminates with coefficients from \(\mathfrak J\), and if every ideal in \(\mathfrak J\) is finite, then \(M\) is also a finite module. If in particular every ideal in \(\mathfrak J\) is a principal ideal, then \(M\) possesses a basis of linearly independent forms.}\srcfn{1)}{The theorem appears in the literature separately for the different coefficient domains \(\mathfrak J\). For rational integers compare, for instance, Hilbert, Zahlbericht § 3 and 4; for polynomials in several indeterminates: Hilbert, Über die vollen Invariantensysteme: end of § 2 (\emph{Math. Ann.} 42).}

Indeed, if the elements of \(M\) are given by \(l(x)=a_1x_1+\cdots+a_nx_n\), then the totality of the coefficients \(a_n\) runs through an ideal in \(\mathfrak J\), which by hypothesis is of the form \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\). The linear form belonging to \(M\),
\(
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x),
\)
therefore depends only on \((n-1)\) indeterminates, from which the assertion follows by finitely many repetitions. If in each case \(\varrho=1\), then the basis consists of \(n\) forms in respectively \(n,\ n-1\ldots1\) indeterminates, which gives the linear independence of the non-vanishing forms.

The theorem on the fundamental system follows from this in the various cases as follows:

If the algebraic field is obtained by adjoining the integral algebraic element \(\delta\) to the ground field, and if \(\mathfrak J\) denotes the totality of all integral quantities of the ground field, then every integral quantity of the extension field admits the representation (compare, for instance, Zahlbericht § 3)
\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\]
where the \(a_i\) are quantities from \(\mathfrak J\) and \(\Delta(\delta)\) denotes the discriminant of \(\delta\). By the substitution
\(
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
\)
the module of all integral quantities is transformed into a module of linear forms; hence the existence of the fundamental system follows in all cases where every ideal in \(\mathfrak J\) is finite. The same argument shows more generally that every ideal in the domain of integral quantities of the extension field is finite. Now in particular for rational integers and for polynomials in one indeterminate every ideal is a principal ideal; hence it follows that the fundamental systems in algebraic number fields and in fields of algebraic functions of one indeterminate consist of \emph{exactly \(n\) quantities}, \NFolio{14}{188}when \(n\) denotes the degree. And since, in these fields, every ideal is finite by the preceding argument, this at the same time yields the fundamental system for relative fields, which in general will consist of more quantities than the relative degree indicates.\srcfn{1)}{According to Steinitz's investigations on modules of linear forms, where \(\mathfrak J\) consists of the integers of a (finite) algebraic number field, \(\nu+1\) basis elements suffice when \(\nu\) denotes the relative degree (\emph{Math. Ann.} 71, § 4).} Further, if \(\mathfrak J\) denotes the domain of all polynomials in several indeterminates, every ideal in \(\mathfrak J\) is also finite;\srcfn{2)}{By Hilbert's theorem on the module basis (\emph{Math. Ann.} 36). The modules of polynomials here called ideals for the sake of consistency are usually called ``form modules'' or simply ``modules''. Hilbert's theorem that such a module \(N\) is finite can also be reduced to the theorem on linear forms. Namely, let \(f\) be a polynomial of degree \(n\) contained in \(N\) in the \(\varrho+1\) indeterminates \(\xi_1\ldots\xi_\varrho,\eta\), containing the term \(\eta^n\) (which can always be achieved by a linear transformation); then all polynomials from \(N\) are congruent mod. \(f\) to those representable in the form \(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\); hence, by \(\eta^{n-i}=x_i\), they form a module of linear forms for which every ideal in the domain of \(\varrho\) indeterminates may be assumed finite, since this is the case for \emph{one} indeterminate.} hence the existence of the fundamental system is obtained also for algebraic function fields of several indeterminates, and it will again consist of more quantities than the degree indicates.

\subsection*{\protect\HistoryTarget{14-3}3. Parallelism and differences in the ideal theory of algebraic numbers and functions}
The proof of the fundamental theorem of ideal theory, that every ideal can be represented uniquely as a product of powers of prime ideals, can be carried out jointly for algebraic numbers and functions; solely on the basis of the property that, for rational integers and for polynomials in one indeterminate, every ideal is a principal ideal.\srcfn{3)}{Compare a remark in the introduction to Hurwitz: Über die Theorie der Ideale (\emph{Gött. Nachr.} 1894). In Weber's textbook of algebra the proof, following Kronecker, is carried out in parallel for both fields by means of the introduction of functionals. [The connection between Kronecker's theory and ideal theory is mediated by the ``extended Gauss theorem''; Hurwitz, loc. cit.]} The main point of the proof lies in showing that, from the divisibility of an ideal \(\frc\) by an ideal \(\fra\) (that is, every element of \(\frc\) is contained in \(\fra\)), the product representation \(\frc=\fra\cdot\frb\) follows.\srcfn{4)}{Emphasized especially by Dedekind (Zahlentheorie); Supplement XI, theorem VII, § 177; compare the note on p. 554. The theorem uses the fact that \emph{algebraic} fields are involved; it no longer holds for ideals (modules) of polynomials, where the least common multiple takes the place of the product.} In Hurwitz this proof rests on the ``extended Gauss theorem'', which says that an integral quantity \(\omega\) which divides \NFolio{14}{189}every coefficient of the product of two polynomials \(\varphi\) and \(\psi\) also divides the product of all coefficients of \(\varphi\) and \(\psi\); in Dedekind it rests on a module theorem equivalent to this theorem.\srcfn{1)}{Zahlentheorie, Suppl. XI; theorem VI, § 173. Dedekind points out the equivalence of the two theorems (Über die Begründung der Idealtheorie, \emph{Göttinger Nachr.} 1895).}

Going further, the concept of the complementary module (Hensel no. 12), and from it the ramification ideal (ground ideal, different) \(\mathfrak z\), can be defined jointly (its norm becomes the field discriminant \(D\)); and the fundamental theorem holds that the ramification ideal \(\mathfrak z\) is the \emph{greatest common divisor of all principal ideals \(F'(\delta)\)}; here \(\delta\) runs through all integral quantities of the field and \(F(\delta)=0\) denotes in each case the corresponding irreducible equation. From this it follows that the \emph{field discriminant contains all and only those rational primes, respectively linear factors in \(z\), which are divisible by the square of a prime ideal}. For \(F'(\delta)\) itself one obtains the representation
\(
F'(\delta)=\frf\cdot\mathfrak z,
\)
and by taking norms
\(
\Delta(\delta)=R^2\cdot D;
\)
here \(\frf\) denotes the conductor of the ring derived from \(\delta\) (order, integral domain), that is, \(\frf\) consists of the totality of the (integral) quantities which, after multiplication by any integral quantity, are divisible by the module \([1,\delta,\ldots\delta^{n-1}]\). \(R^2=\operatorname{Norm}\frf\) represents the square of the determinant of substitution that carries the basis \(1,\delta\ldots\delta^{n-1}\) into a basis of the integral quantities.\srcfn{2)}{Dedekind, Über die Diskriminante endlicher Körper (\emph{Abhandl. der Gött. Ges. d. Wissensch.} vol. 29, 1882). The definitions given there for algebraic numbers can be transferred directly to algebraic functions; the proofs too can be transferred almost exactly. The order of proof in D.--W. is different: see below. For the cited theorems compare also Zahlbericht, § 31 and 32. (\(F'(\delta)\) is there called the ``different'' of the integer \(\delta\).)}

\emph{Differences} in the further development are conditioned by special properties of the ground fields. Thus, in the case of algebraic numbers, the fact that the \emph{elements of the ground field are at the same time exponents} leads to the possibility that the ramification ideal may be divisible by a higher power than the \((e-1)\)-st power of a prime ideal \(\frp\) which occurs in \(p\) to the \(e\)-th power (namely when \(e\) is divisible by \(p\)); and this leads to the further concepts of the inertia field and ramification field,\srcfn{3)}{Compare Zahlbericht, § 39--45.} which have no analogue in the theory of algebraic functions. Above all, however, because of the \emph{existence of infinitely many constants} in the ground field, the finiteness of the number of ideal classes disappears for algebraic functions, and with it all questions connected with determining the class number. Nevertheless, in a certain sense the domain of all (transcendental) prime forms\srcfn{1)}{Klein, Zur Theorie der Abelschen Funktionen (\emph{Ann.} 36, 1890).} may be regarded as a transcendental analogue of the \NFolio{14}{190}class field; for here every point is generated by a single form, a principal ideal.

On the other hand, the \emph{existence of infinitely many constants} in the ground field \(K(z)\) leads, for algebraic functions, to theorems and questions which have no analogue for algebraic numbers. First, a certain simplification in the arrangement of the proof follows from this; for example in the proof given by D.--W. of the unique factorization of ideals into prime ideals, where the ``extended Gauss theorem'' or a theorem equivalent to it can be avoided by using the fact that every linear form \((z-c)\) has infinitely many residue classes, namely all constants (whereas the number of residue classes modulo a prime number is finite).\srcfn{2)}{D.--W. § 9. Compare the notes on pp. 212 and 213.}

The further fact that every polynomial with integral rational functions of \(z\) as coefficients decomposes into linear factors mod. \((z-c)\) (which is not the case for an integral polynomial mod. \(p\)) leads to genuinely new results; this fact also still holds if, instead of all constants, one takes only all algebraic numbers.\srcfn{3)}{D.--W. note in the introduction that in this case the whole theory remains intact.} From this it follows, namely, that \emph{every prime ideal is an ideal of first degree};\srcfn{4)}{D.--W., § 9, no. 7.} and further, that \emph{the field discriminant \(D\) becomes the greatest common divisor of all discriminants \(\Delta(\delta)\)}, where \(\delta\) runs through all integral quantities;\srcfn{5)}{D.--W., p. 224.} both are in contrast to algebraic numbers. Subsequently it again follows from this that the ramification ideal is the greatest common divisor of all principal ideals \(F'(\delta)\).

Further differences are conditioned by the fact that, for algebraic numbers, the ground field \(R\) of \emph{rational numbers} is something \emph{absolutely distinguished}, namely the \emph{prime field} contained in the field (that is, the field derived from the unit); whereas the \emph{ground field \(K(z)\)} is something \emph{relative}. Every nonconstant function \(\xi\) may be chosen as independent \emph{variable}; the field then becomes an algebraic field over \(K(\xi)\). The theorem that every prime ideal \(\frp\) is an ideal of first degree, hence every function is congruent modulo \(\frp\) to a constant, combined with the possibility of taking an arbitrary function as independent variable, leads to the most important concept going beyond algebraic numbers, the \emph{point concept} in purely arithmetic form. (Compare Hensel 10a.) \emph{Every point is represented here by a field of constants isomorphic to the function field.}\srcfn{1)}{Two fields are, as is well known, called ``isomorphic'' if they can be put in one-to-one correspondence in such a way that sum, difference, product, and quotient also correspond.} The totality of points so defined forms the ``absolute Riemann surface''. This definition of point depends only on the field, not on a special variable. The existence proof, however, is carried out by distinguishing some function as independent variable \(z\); a point \(P\) is generated by a prime ideal \(\frp\) by \NFolio{14}{191}assigning to every function its constant residue modulo \(\frp\); thus in particular the functions divisible by \(\frp\) vanish at \(P\), and conversely. As \(\frp\) runs through all prime ideals in \(z\), all points in which \(z\) is finite are thereby obtained; the remaining points arise by introducing the independent variable \(\zeta=\frac{1}{z}\) and correspond to the prime ideals which divide the principal ideal \(\zeta\). Naturally, the concepts attached to the point concept also can have no analogue for algebraic numbers; such as the concept of a polygon, of a polygon class, of the dimension of a polygon class, and so on.

It should also be noted that the free choice of the independent variable leads to a further interpretation of the decomposition \(F'(\vartheta)=\frf\cdot\mathfrak z\). Namely, if one considers \(\vartheta\) as independent variable, then correspondingly one obtains
\(
\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra,
\)
since the ring derived from \(\vartheta\) was defined symmetrically with respect to \(z\) and \(\vartheta\); and \(\frf\) becomes the greatest common divisor of the two principal ideals \(\frac{\p F}{\p z}\) and \(\frac{\p F}{\p\vartheta}\); \emph{the conductor \(\frf\) becomes at the same time the ``double-point ideal'' with respect to \(\vartheta,z\).}\srcfn{2)}{D.--W. p. 263.}

\subsection*{\protect\HistoryTarget{14-4}4. Connection of the arithmetic foundation of series expansion with ideal theory}
In Hensel--Landsberg the transcendental aid of series expansion and the point concept borrowed from function theory take the place of ideal theory. Hensel's recently given arithmetic foundation of series expansion for algebraic numbers and functions\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (\emph{Math. Zeitschr.} vol. 2, 1918) and Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (\emph{Math. Zeitschr.} vol. 4, 1919). For a more detailed exposition compare Hensel no. 44ff.} can therefore be regarded as an equivalent of ideal theory. In fact this arithmetic foundation amounts to passing, for each prime ideal, to such a (transcendental) extension field in which this prime ideal becomes a principal ideal, so that the usual decomposition theorems hold; and it suffices to carry out this consideration for all prime ideals occurring in one prime number \(p\), respectively one linear function \(z-a\).

First one \NFolio{14}{192}introduces a transcendental extension field formed by all series expansions in integral powers of \(z-a\), respectively \(p\) (\(p\)-adic numbers), with in each case at most finitely many negative powers. In this field the irreducible equation defining the algebraic number field or function field decomposes into the product of \(\varrho\) irreducible factors, corresponding to the decomposition of \(p\), respectively \(z-a\), into the product of the \(\varrho\) ``primary'' ideals \(\mathfrak q_1,\ldots\mathfrak q_\varrho\). The further representation of each primary ideal as a power of a prime ideal,
\(
\mathfrak q_i=\frp_i^{\,l_i},
\)
corresponds in Hensel to the introduction of a further field, algebraic with respect to the transcendental extension field. And in the case of algebraic functions this field can be defined by a pure equation; in the case of algebraic numbers, more generally, by an algebraically solvable equation. The simplification for algebraic functions is due to the fact that here no inertia and ramification fields (compare no. 3) occur.

The ``terminating series'' in a prime element \(\pi\)\srcfn{1)}{Neue Begründung \(\ldots\), formula (11).} that occurs in these investigations (and which does not yet require a transcendental convergence proof)
\[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\]
where \(c_0\ldots c_{\sigma-1}\) are constants and \(v_\sigma\) denotes an integral element of the field, is found in exactly corresponding form in D.--W.\srcfn{2)}{D.--W., p. 231 and § 15.} There it is derived from ideal theory and gives the basis for defining the order of vanishing (respectively becoming infinite) of a function at a point.

\subsection*{\protect\HistoryTarget{14-5}5. Comparison of the arithmetic theory of algebraic functions with the geometric theory. Different concept of invariance}
``Invariant'' means any concept \emph{characterized by the field alone}. In the arithmetic theory this invariance is in general already given in the definition, which is stated with respect to \emph{all} elements of the field, not with respect to some basis or distinguished variable; the point concept given above is an example. By contrast, the remaining theories start from some special variable or basis and show afterwards the independence of the concept from this special choice; invariance here becomes \emph{invariance under birational transformation.}

Namely, suppose that the field arises on the one hand by adjoining the algebraic element \(s\) to \(K(z)\), and on the other by adjoining \(\sigma\) to \(K(\zeta)\), where \(f(z,s)=0\), respectively \(F(\zeta,\sigma)=0\), denote the irreducible \NFolio{14}{193}equations for \(s\), respectively \(\sigma\); or, still more generally, by adjoining a finite number of elements to \(K(\eta)\), with the corresponding irreducible equations
\(
g(\eta,\tau_1)=0;\quad g_2(\eta\tau_1\tau_2)=0\ldots .
\)
Then, by definition, all elements can be expressed rationally by \(z\) and \(s\), just as by \(\zeta\) and \(\sigma\), and also by \(\eta,\tau_1,\tau_2\ldots\). In particular \(z\) and \(s\) are therefore rationally expressible by \(\zeta\) and \(\sigma\), and conversely; likewise \(z\) and \(s\) rationally by \(\eta,\tau_1,\tau_2\ldots\), and conversely. The plane curve \(f(z,s)=0\) thus goes by ``birational transformation'' into the plane curve \(F(\zeta,\sigma)=0\), or also into the curve in the space of variables \(\eta,\tau_1,\tau_2\ldots\) defined by \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0,\ldots\). Invariance therefore appears in the fact that a definition stated for one special curve remains valid for all curves obtained from it by birational transformation (in a space of arbitrarily many dimensions); for all curves of the ``class'' in Riemann's sense. A ``point'' is here defined as a coherent system of values \(z=a,s=b\), so that \(f(a,b)=0\); under birational transformation this point generally goes again into \emph{one} coherent system of values \(\alpha,\beta\) of \(F(\zeta,\sigma)=0\), but in special cases, when \(a,b\) was a ``singular'' point, it can correspond to several ``points'' on \(F(\zeta,\sigma)=0\); and one can always specify curves on which a ``singular'' point of \(f(z,s)=0\) corresponds to a finite number of simple points lying separately or successively (resolution of singularities).\srcfn{1)}{\hypertarget{en-noeth-p14-repeat-note}{}Compare, for instance, Brill--Noether, section 6. More precise information on ``singular'' points appears in the next section.} Likewise a point group again goes into a point group; and the number of its points is invariant as soon as one counts a singular point as as many points as the simple points corresponding to it under a suitable transformation. Since every curve can be transformed birationally into one with ``ordinary multiple'' points,\hyperlink{en-noeth-p14-repeat-note}{\textsuperscript{1)}} the geometric theory develops its concepts only for such special curves and then proves the invariance under every birational transformation, including one which leads to the most general singular points.

In particular, as a distinguished curve of the ``class'' --- excluding the hyperelliptic case --- one can introduce the so-called ``normal curve of the \(\varphi\)'s'' in the space of \((p-1)\) dimensions, which has no singular points; here the \(\varphi\)'s are the \(p\) ``adjoint curves of order \((n-3)\)'' for the homogenized \(f(z,s)=0\). A birational transformation of \(f(z,s)=0\) into \(F(\zeta,\sigma)=0\) corresponds to a linear \NFolio{14}{194}transformation of the \(\varphi\)'s, so that this is invariance in the projective sense. The representation of all functions of the field as rational functions of the \(\varphi\)'s is called the ``invariant representation'' in the geometric theory.\srcfn{1)}{Compare, for instance, Brill--Noether, section 8. For algebraic functions of several variables the question whether invariance can be reduced to such invariance under linear transformation is not treated.}

The \emph{linear system} of the \(\varphi\)'s, or also of the ``special groups'' cut out by them, therefore goes into itself under every birational transformation, and is consequently characterized by the field alone. It corresponds to the differential class in the arithmetic theory, where the invariance is again shown directly in the definition, which is given by properties with respect to \emph{every} function of the field as independent variable.

\subsection*{\protect\HistoryTarget{14-6}6. Continuation of the comparison. Singular points}
The different conception of the point concept is connected with the fact that the ``singular points'' of curves, which cause special difficulties in the algebraic-geometric theory, do not occur at all in the foundations of the arithmetic theory; and consequently the ``adjoint functions'' are not required for the construction of the arithmetic theory, as they are in the geometric theory, but belong to special higher parts of the theory. On the other hand, the branch points do not occur in the foundations of the geometric theory; in fact, they also drop out in the representation of the integrals in Aronhold's normal form (Hensel no. 27, formula 80).

The definition of singular point given in 5 can be formulated as follows: \(f(z,s)=0\) (respectively a curve in a higher-dimensional space) has at \(z=a,s=b\) (respectively \(z=a; s_i=b_i\)) \emph{a singular point if this system of values is assumed by more than one point of the absolute Riemann surface} (point in the arithmetic sense), \emph{or if it is assumed at one or several points with higher order.} In the latter case one has a point of the ramification polygon of \(z\) as well as of \(s\); this corresponds to the ``successive points'' of the geometric theory; the point becomes a (higher) cusp point of \(f(z,s)=0\) (respectively of the curve in the higher-dimensional space).

Since by hypothesis every arbitrary function \(\eta\) of the field can be represented rationally by \(z\) and \(s\), because of the isomorphism every point of the absolute Riemann surface at which \(z=a,s=b\) is obtained by assigning to every function \(\eta\), represented by \(z\) and \(s\), its value for \(z=a,s=b\). Thus, for the point to be \emph{singular}, there must be at least \emph{one} \NFolio{14}{195}function \(\eta\) which assumes several values or one system of values several times for \(z=a,s=b\). And because of rational representability by \(z\) and \(s\), this can be the case only when in this representation \emph{numerator and denominator vanish simultaneously} for \(z=a,s=b\). It follows that \emph{the above definition is identical with the usual one, namely that}
\[
f,\quad \frac{\p f}{\p z},\quad \frac{\p f}{\p s}
\]
\emph{vanish for \(z=a,s=b\). For} in this case
\(
\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}
\)
is a function of the indicated kind which is multivalued for \(z=a,s=b\), whereas in the opposite case every function, even if it becomes \(0/0\), assumes only one value.

With the arithmetic point concept the singular point cannot occur, since two points are regarded as different as soon as only \emph{one} function is assigned different systems of values. But even in the ideal theory serving to found the arithmetic point concept, the concept of a singular point does not occur, precisely because the \emph{totality} of all integral quantities of the field is always considered at the same time. All singular points in the finite part of \(F(z,\delta)=0\), where \(\delta\) is algebraically integral with respect to \(z\), are generated (according to the second definition and the end of no. 3) by the ``double-point ideal'' \(\frf\). Now, since by the fundamental theorem the ramification ideal \(\mathfrak z\) is the greatest common divisor of all principal ideals \(F'(\delta)\), for every prime ideal \(\frp\) one can specify a \(\delta\) such that the corresponding \(\frf\) is not divisible by \(\frp\), and consequently --- since \(\frf\) is the greatest common divisor of \(F'(\delta)\) and \(F'(z)\) --- at least one of the two principal ideals \(F'(\delta)\) and \(F'(z)\) is not divisible by \(\frp\). Thus there is \emph{no system of values for which all \(F'(\delta)\) and \(F'(z)\) vanish simultaneously}, and consequently the system of values \(z=a,\delta_i=b_i\) is assumed at only \emph{one} point of the absolute Riemann surface; the \emph{totality of integral algebraic functions of the field} (which may be interpreted as a curve in a space of infinitely many dimensions) \emph{has no singular point in the finite part}; only finite values enter into consideration in ideal theory.

But the basis functions \(\omega_1\ldots\omega_n\) of all integral quantities also have no singular points in the finite part. By the preceding, each point in the arithmetic sense is already uniquely determined by a system of constants isomorphically assigned to all integral functions. If, therefore, a ``space curve'' defined by any integral functions \(s_i\) has a singular point in the finite part for \(s_i=\alpha_i\), then there must be at least \emph{one integral} function \(\eta\) which assumes several systems of values for \(s_i=\alpha_i\). If now \(\omega_1\ldots\omega_n\) denotes a basis of all integral quantities, then, because \(\delta=a_1\omega_1\ldots+a_n\omega_n\) with integral rational \(a_i\), each system of values of the \(\omega\)'s corresponds to only \emph{one} \NFolio{14}{196}system of values of \(\delta\); hence the space curve defined by \(\omega_1\ldots\omega_n\) can possess no singular point in the finite part; and \emph{every point of the absolute Riemann surface} at which \(z\) is finite is already \emph{uniquely defined by a system of constants isomorphically assigned to the \(\omega\)'s. The basis functions are precisely the functions \(\eta\) which become multivalued for \(s_i=\alpha_i\).} Thus by introducing the basis of integral quantities, for example in place of a basis \(1,\delta\ldots\delta^{n-1}\), the difficulty of singular points is avoided.

In the geometric theory the task of generating all points of the absolute Riemann surface uniquely --- more generally, of forming all functions which become infinite at given points --- is accomplished by means of adjoint forms and their quotients. A form \(\psi\) is called adjoint if \(\psi=0\) has at least an \((i-1)\)-fold point at each \(i\)-fold point of the base curve \(f(z,s)=0\); a higher singular point must first be resolved into ordinary multiple points. It was shown above that, for \emph{the most general function \(\eta=\frac{\psi}{\chi}\), numerator and denominator must both vanish in the first place at a singular point of \(f(z,s)=0\)}; that they must be adjoint is shown by considering the everywhere finite differentials. That, conversely, the conditions of adjointness are also sufficient for forming the most general function is shown by the ``residuation theorem'', which will be discussed more closely below. Thus the adjoint functions take the place of the basis functions of the arithmetic theory.

Arithmetically, an \emph{adjoint form} corresponds to the numerator of a function of the field \emph{divisible by the ``double-point ideal'' \(\frf\)}, as soon as one assumes the singular points --- which can always be achieved by transformation --- all to lie in the finite part. From this \emph{the representation of the basis quantities \(\omega_1\ldots\omega_n\) as quotients of adjoint forms}, and hence \emph{the connection among the various ways of representing them}, is shown formally as follows:

Let \(R(z)\) denote the determinant of substitution of a basis \(1,\delta\ldots\delta^{n-1}\) into a basis \(\omega_1\ldots\omega_n\). Conversely, every \(\omega\) can then be expressed as a quotient of an integral function of \(z\) and \(\delta\) by \(R(z)\):
\(
\omega_i=\frac{G_i(z,\delta)}{R(z)}.
\)
Since \(R(z)\omega_i\) belongs to the ring derived from \(\delta\), by the definition of the conductor \(R(z)\) is divisible by \(\frf\) [from \((R(z))^2=\operatorname{Norm}\frf\) this divisibility follows only for \((R(z))^2\)]. Since now \(\omega_i\), as an integral function, remains finite for all finite \(z\), the numerator function \(G_i(z,\delta)\) must also be divisible by \(\frf\); \emph{numerator and denominator of all \(\omega_i\) are therefore adjoint.} \NFolio{14}{197}From this representation of the \(\omega\)'s follows, however, the representation of all functions of the field by quotients of adjoints.

According to the preceding, the \emph{geometric theory} can be characterized as the \emph{theory of the ring derived from a quantity \(\delta\)} (order), in contrast with the arithmetic theory, which considers \emph{all integral quantities} simultaneously. Thus it is clear that the conductor of the ring --- the singular points --- plays a decisive role. Further analogies between the arithmetic theory of rings (orders) and the geometric theory can also be given. Thus the geometric theory does not count the intersection points that fall into the singular points in the intersection with adjoint curves, but considers only the point groups different from these. Corresponding to this is that Dedekind\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers. (Festschrift Braunschweig 1877); § 3--5. (The theorems stated in these paragraphs for algebraic numbers hold literally for algebraic functions of one variable.)} considers only such ring ideals as are prime to the conductor ideal \(\frf\), and for this domain of ideals sets up all divisibility laws, including unique decomposition into prime ideals.

Also the ``fundamental theorem of algebraic functions''\srcfn{2)}{M. Noether, Über einen Satz aus der Theorie der algebraischen Funktionen. \emph{Math. Ann.} vol. 6 (1873).} underlying the geometric theory, or at least an immediate consequence of it, has in a certain sense an analogue in the arithmetic theory of rings. This theorem gives the conditions for a representability
\[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\]
where all quantities occurring are integral rational in \(s,z\) (more generally integral and homogeneous in \(x_1x_2x_3\)). From these conditions it follows,\srcfn{3)}{Brill--Noether, no. 55.} by virtue of \(f(z,s)=0\), that the quotient \(\frac{\psi}{\varphi}\) is always equal to an integral rational function \(B(z,s)\) when it is adjoint to \(f\). Corresponding to this is the theorem from no. 3, which underlies all these comparisons, that the conductor \(\frf\) of a ring derived from \(\delta\) is equal to the double-point ideal of \(f(z,\delta)=0\). For, by the definition of the conductor, every algebraic integral quantity divisible by \(\frf\) belongs to the ring, and is therefore integral and rationally representable by \(z\) and \(\delta\); whereas the cited theorem says that such a quantity is an adjoint function.\srcfn{4)}{Following Dedekind, the assumption is made here throughout that \(\delta\) is an \emph{integral} algebraic quantity (which can always be achieved by transformation). The case more exactly corresponding to geometry, \(f(z,s)=0\), where \(s\) may also depend algebraically fractionally on \(z\), is treated by Hensel--Landsberg; compare Hensel no. 26 and 29.}

\subsection*{\protect\HistoryTarget{14-7}7. Comparison between the residuation theorem and theorems of ideal theory}
The just mentioned consequence of the ``fundamental theorem of algebraic functions'' leads in the geometric theory directly to the ``residuation theorem'', and thus to the \NFolio{14}{198}foundation on which the whole geometric theory is built. In a certain respect, however, the residuation theorem again has a more elementary character than the remaining foundations, insofar as it can be stated arithmetically as a direct consequence of the unique factorization of ideals into prime ideals, or rather of the facts underlying this decomposition theorem, and therefore does not rest on the higher theory of rings. One is led to this arithmetic formulation as follows:

Assume the base curve \(f(z,\delta)=0\) --- as can always be achieved by a linear fractional transformation of the variables --- to be such that the singular points and the finitely many point groups under consideration lie in the finite part; and further that \(\delta\) depends algebraically integrally on \(z\), which can always be achieved by a subsequent linear transformation integral in the variables. Then to a prime ideal \(\frp\) generating a point \(P\) of the absolute Riemann surface at which \(z=a,\delta=b\), there corresponds the point \(z=a,\delta=b\) of \(f(z,\delta)=0\); more generally, an ideal \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) generates the point group consisting of the points \(z=a_i,\delta=b_i\) with the corresponding multiplicity; and all points of \(f(z,\delta)=0\) lying in the finite part are so generated. Since at a point \(P\) all functions \(g_1,g_2\ldots\) divisible by \(\frp\) vanish, and since conversely this totality of functions \(g\) generates the ideal \(\frp\), the corresponding point on \(f\) is the intersection of
\(
g_1(z,\delta)=0,\quad g_2(z,\delta)=0,\ldots
\)
with \(f=0\); the same holds for the point group corresponding to an ideal \(\fra\). Indeed, by the theorem that every ideal is the greatest common divisor of two principal ideals, two such curves always suffice to cut out a point group. In particular, the point group corresponding to a principal ideal is cut out by \emph{one} curve \(g(z,\delta)=0\) and conversely; the principal ideal corresponds to the complete intersection.

Two point groups \(A\) and \(B\) are called \emph{corresidual} in the geometric theory if they can be completed with the same point group \(R\) to a full intersection. If these point groups are generated respectively by the ideals \(\fra,\frb,\frr\), then between these ideals one has the relation
\(
\fra\cdot\frr=(\alpha),\qquad \frb\cdot\frr=(\beta),
\)
which shows that the ideals \(\fra\) and \(\frb\) are \emph{equivalent}. Conversely, from the equivalence of two ideals, \(\fra=\eta\frb\), this relation always follows on the basis of the theorem that every ideal \NFolio{14}{199}can be transformed into a principal ideal by multiplication by another ideal;\srcfn{1)}{Compare Dedekind, Zahlentheorie § 181; namely, if \(\frr\) is chosen so that \(\fra\frr\) becomes a principal ideal \((\alpha)\), then \(\frb\frr=\eta^{-1}\cdot(\alpha)\); and since \(\frb\frr\) contains only integral quantities, the same holds for \(\eta^{-1}\cdot(\alpha)\), which is therefore also a principal ideal \((\beta)\).} \emph{equivalent ideals and corresidual point groups are therefore identical concepts.}

The \emph{residuation theorem} now says: \emph{If \(A\) and \(B\) are corresidual, then they can be cut out by adjoint curves with the same residual group (outside the singular points).} Since the zeros and poles of a function are always corresidual, this proves at the same time that the most general functions of the field are representable as quotients of adjoint forms. In the language of ideal theory the residuation theorem simply amounts to saying that, besides \(\fra\) and \(\frb\), \(\fra\frf\) and \(\frb\frf\) are also equivalent, where \(\frf\) denotes the double-point ideal. For then, by the above, there always exists an ideal \(\frm\) such that
\(
\fra\frf\frm=(\alpha),\qquad \frb\frf\frm=(\beta)
\)
become principal ideals; \(\alpha=0\) and \(\beta=0\) are the adjoint curves which cut out the point groups \(A\) and \(B\), respectively their subgroups \(A'\) and \(B'\) different from the singular points.\srcfn{2)}{If \(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\), where \(\fra_1,\frb_1,\frf_1\) are relatively prime, then already \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) become principal ideals, where \(\mathfrak n\) is prime to \(\frf\). For every ideal can be transformed into a principal ideal by multiplication with an ideal that is prime to a given one (D.--W. p. 214; or Zahlentheorie, § 178, theorem XI).} The proof of the residuation theorem is therefore arithmetically contained in the possibility of assigning points to prime ideals, and in the proof that equivalent ideals can be transformed into principal ideals by multiplication by one and the same ideal.

Corresidual point groups need not consist of the same number of points; just as equivalent ideals need not be of the same degree. Thus, for example, all principal ideals are equivalent, and all point groups generated by complete intersections are corresidual. This difference as against equivalent polygons (divisors)\srcfn{3)}{A polygon \(A\) consists of finitely many points of the absolute Riemann surface; two polygons \(A\) and \(B\) are called equivalent if they are the zeros and poles of a function \(\eta\); \(\eta\) then admits the representation by polygon quotients \(\eta=\frac{A}{B}\). (D.--W. § 17 and 18.)} is explained by the fact that those points at which \(z\) becomes infinite are not generated by prime ideals in \(z\). In the representation of a function as an ideal quotient \(\eta=\frac{\fra}{\frb}\), which states the equivalence of \(\fra\) and \(\frb\), the zeros or poles of \(\eta\) at which \(z\) becomes infinite therefore do not appear. For instance, the principal ideal \((\alpha)\) \NFolio{14}{200}becomes the product of the prime ideals corresponding to the \emph{zeros} of the integral function \(\alpha\); the poles of \(\alpha\) do not occur, since \(\alpha\) becomes infinite only at points where \(z\) becomes infinite. In this respect ideal theory is the exact analogue of \emph{form theory} in the geometric theory, where there are likewise only zeros and no poles.

The passage from forms to functions is made geometrically by forming quotients of forms of the same order; arithmetically, this corresponds to the passage from ideal classes to the invariantly defined polygon (divisor) classes. For, since no variable is distinguished here any longer, the representation of a function by polygon quotients gives \emph{all} zeros and poles. The relation of ideal class (class of corresidual point groups) to polygon class is the following: if \(\mA\) and \(\mB\) are the polygons generated by the ideals \(\fra\) and \(\frb\), and \(\mN\) is the polygon of the points at which \(z\) becomes infinite (the denominator polygon of \(z\) and of the integral functions of \(z\)), then from the equivalence of \(\fra\) and \(\frb\) follows the equivalence of \(\mA\) and \(\mB\) if and only if \(\fra\) and \(\frb\) have the same degree; in general only the equivalence of \(\mA\mN^\varrho\) with \(\mB\mN^\sigma\) \((\varrho\ne\sigma)\) follows. The division of ideals (respectively of corresidual point groups) into classes is thus a gathering together of infinitely many polygon classes into one class; it may also be viewed as a division of the polygons into classes modulo a power of \(\mN\).\srcfn{1)}{Hensel--Landsberg, 25th lecture, p. 438. --- If one represents the two variables \(z\) and \(s\) by polygon quotients, then this can be understood as binary homogenizing of each of these variables; if one chooses in particular \(z\) and \(s\) so that they have the same denominator polygon, then the ternary homogenizing customary in geometry arises.}

The residuation theorem for the case of corresidual point groups consisting of different numbers of points occurs only in purely geometric questions. In the application to algebraic functions, in fact only the case corresponding to polygon classes occurs, that of corresidual point groups of the same number. The ``complete linear system'' generated by a point group, that is, the totality of point groups corresidual to this point group and of the same number of points, corresponds exactly to the polygon class generated by the corresponding polygon; the concepts ``sum of two complete systems'' and ``product of two polygon classes'' also coincide. That such a complete system contains only finitely many linearly independent point groups is a direct consequence of the residuation theorem, which reduces the dimension of the system (the number of linearly independent point \NFolio{14}{201}groups) to the dimension of all adjoint curves of arbitrary but fixed order passing through the residual group. In order to arrive at the actual determination of this dimension, the Riemann--Roch theorem, the geometric theory first derives from the residuation theorem the ``reduction theorem'' (theorem on the fixed points);\srcfn{1)}{Brill--Noether, no. 58.} and from this the Riemann--Roch theorem.

Quite correspondingly, the arithmetic theory shows that every class of polygons is of finite dimension, and determines its dimension by a special basis of the integral quantities, a normal basis defined by means of the complementary module; thus it obtains the Riemann--Roch theorem as a consequence of the connection of the complementary module with the ramification polygon. In the presentation of D.--W. the reduction theorem also occurs,\srcfn{2)}{D.--W., § 30, no. 2.} though not as a foundation as in the geometric theory. In consequence of the correspondence mentioned in no. 6 between basis and adjoint functions, a certain correspondence of the auxiliary means in the two theories can also be established here. In summary, one may say that the formations of concepts in the two theories essentially coincide, even though, apart from formulation, they differ in their arrangement. The two theories arose independently of one another, the geometric one a decade earlier. It should also be noted that the Riemann--Roch theorem originally, in Riemann and Roch and also in Weierstrass, occurs as a rank theorem; what is at issue is the rank of the matrix \((\varphi_i(x_\varkappa))\), where the \(\varphi\)'s run through the \(p\) adjoint curves of order \(n-3\), and the \(x\)'s through the points of the residual group.

\subsection*{\protect\HistoryTarget{14-8}8. Transcendental questions for algebraic functions and algebraic numbers}
Hilbert in particular pointed out analogies between transcendental questions for algebraic functions and for algebraic numbers;\srcfn{3)}{Mathematische Probleme, problem 12. (\emph{Göttinger Nachrichten} 1900).} these are essentially existence questions. Thus Riemann's question concerning the existence of an algebraic function for a given Riemann surface (hence also for given branch points) corresponds to the question of the existence of algebraic number fields with prescribed group and discriminant.\srcfn{4)}{The treatment of algebraic functions suggested thereby, starting from the group, was carried out by R. König as a special case of more general questions; compare especially: Riemannsche Funktionen- und Differentialsysteme in der Ebene (\emph{J. f. M.} vol. 148) and \emph{Math. Ann.} 78, 79. In place of the algebraic field, König has a special finite module with respect to \(K(z)\): there is only ``class property''.} Whereas in the case of algebraic functions the existence proof can be carried out in general, in the domain of algebraic number fields it has been achieved only for special ground fields (rational \NFolio{14}{202}numbers, quadratic number fields) and only for Abelian groups.\srcfn{1)}{Only the simple case of the groups occurring for equations of third and fourth degree, and some quite special groups for equations of degree 8, can be handled for arbitrary ground fields: G. Bucht, Über einige algebraische Körper 8. Grades (\emph{Arkiv f. Math., Astron. och Physik}, vol. 6, no. 30.) Compare also E. Noether, Gleichungen mit vorgeschriebener Gruppe and the Seidelmann dissertation cited there. (\emph{Math. Ann.} 78).} This concerns Kronecker's theorem that every Abelian number field over the rational numbers can be assembled from fields of roots of unity, and the corresponding theorems of Fueter\srcfn{2)}{\emph{Math. Ann.} 75.} and Hecke\srcfn{3)}{\emph{Math. Ann.} 76.} for relatively Abelian number fields. Thus the desired number fields are actually supplied by a transcendental means, exponential functions, modular functions; in contrast with the pure existence proof for algebraic functions.

The existence proof of algebraic functions is preceded by the existence of everywhere finite integrals. An analogue of this is the existence of the ``singular primary numbers'' of an algebraic number field defined with respect to a prime number \(l\), whose \(l\)-th roots are relatively unramified and supply the first building blocks for the class field.\srcfn{4)}{Furtwängler, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. \emph{Math. Ann.} 67 and 72.} This existence proof is carried out with essential help from the theorem that in the number field there always exist prime ideals with prescribed residue characters; this theorem may therefore be regarded as an analogue of the boundary-value problem on which the existence of the everywhere finite integrals rests.

The everywhere finite integrals provide a transcendental criterion for determining whether two polygons belong to the same class (two point groups of the same number are corresidual), namely by Abel's theorem, which says that the integrals of the first kind, extended over ``corresidual paths'', vanish; or by the corresponding differential theorem together with its converse.\srcfn{5)}{Compare, for example, the formulation in M. Noether (\emph{Ann.} 37). Since the residuation theorem historically grew out of Abel's theorem, the geometric theory speaks of the ``sum'' of point groups and linear systems, following the integral sums; in contrast to the ``product'' of the classes in the arithmetic theory.}

As the analogue of Abel's theorem for algebraic number fields one must take the ``reciprocity law for \(l\)-th power residues'', which gives, for the field itself or at least for a suitable extension field, a \NFolio{14}{203}criterion that two ideals belong to the same class. Its content can also be formulated by saying that in this extension field the singular primary numbers have the same residue character with respect to all ideals of the same class. This latter fact also holds in the field itself, but there it does not coincide with the reciprocity law.\srcfn{1)}{Furtwängler, loc. cit., Annalen 67 (cf. the introduction).}

Finally, Hensel's theory of \(p\)-adic numbers supplies the analogue of the power-series expansion of algebraic functions; for this, see Hensel's report.

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\setcounter{footnote}{0}
\PaperStart{15}{1919}{The Finiteness of the System of Integral Invariants of Binary Forms}\NFolio{15}{138}
\Example{5}
\begin{center}
{\Large\bfseries 15. The Finiteness of the System of Integral Invariants of Binary Forms}\par
\vspace{1em}
\emph{Nachrichten von der Gesellschaft der Wissenschaften zu Göttingen} 1919, pp. 138--156
\end{center}

\vspace{6em}
\begin{center}
By\par
\vspace{0.5em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Presented by F. Klein in the session of 27 March 1919.
\end{center}

\makeatletter\tagsleft@true\makeatother

In what follows, as an extension of the known finiteness theorem, the following theorem is proved:
\emph{All polynomial integral invariants of a binary system of ground forms are polynomial rational functions, with integral coefficients, of a finite number among them.}
Here, as usual, by an ``invariant'' one always means a polynomial rational invariant of a ground form or of a system of ground forms, namely an invariant with respect to the coefficient transformation induced by the group of all linear transformations.

The proof rests on an integrality sharpening of the Mertens-Hilbert proof of finiteness.\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889; D. Hilbert, \emph{Math. Ann.} vol. 33 (1889) [dated March 1888]. The two proofs, which arose independently of one another following Mertens, Crelle vol. 100, agree in content.}
This proof of finiteness may be characterized as follows. One decomposes the ground forms into their linear factors --- more precisely, one associates to each ground form a product of linear forms ---, whereby each invariant \(I\) is changed into an invariant of these linear forms, hence into a function of the homogenized roots. This function has to satisfy three conditions: 1) the condition of invariance, 2) weight conditions, and 3) symmetry conditions. Conditions 2) and 3) are necessary for \(I\) to become polynomial and rational in the coefficients of the ground forms. Condition 1) is \NFolio{15}{139}satisfied by representing \(I\) as a polynomial rational function of the determinants of the linear forms; condition 2) by taking, instead of the individual determinants, certain products of powers of them as new arguments. Condition 3) then simply says that \(I\) becomes a polynomial rational symmetric function of rows of quantities, and that conversely every such symmetric function of rows of quantities becomes an invariant of the ground forms. \emph{The elementary symmetric functions of these rows of quantities therefore give the complete system.}

If one considers only integral invariants, condition 1) can be satisfied just as above as soon as, for invariants of linear forms, the sharper theorem is proved that \emph{all integral invariants of binary linear forms are polynomial integral functions of the determinants of these linear forms}. I show that this is in fact the case in § 3, in the form that the totality of all relations modulo any prime between these determinants coincides with the totality of all identical relations; that is, the module corresponding to these relations remains a prime module modulo every prime number. This verification is carried out by normalizing the residue classes with respect to the module of quadratic forms corresponding to the quadratic relations between the determinants; these quadratic forms thereby turn out to form an integral basis of the module, modulo every prime, whereas previously they were known as a module basis only when integrality was disregarded.

To satisfy condition 2) no alteration is needed, since the introduction of products of powers does not affect the integer coefficients. Condition 3) now says that \(n_1!\ldots n_\mu! I\) (where \(n_1,\ldots n_\mu\) are the degrees of the individual ground forms) becomes an integral symmetric function of rows of quantities, and conversely every integral symmetric function of these rows becomes an integral invariant. But, as is easily shown, these integral symmetric functions of rows possess an integral basis, for which the elementary functions alone no longer suffice. The application of Hilbert's theorem on the integral module basis then also yields an integral basis for the \(I\) themselves.

Section 1 collects the special finiteness theorems corresponding to conditions 1), 2), and 3), from which the proof of finiteness follows in § 2. The special finiteness theorems corresponding to condition 3) also yield \emph{the finiteness of the integral invariants of finite groups of integral or algebraic-integral substitutions}, as is briefly carried out in § 4.

\section*{§ 1. Special Finiteness Theorems}

I first state the following special \NFolio{15}{140}finiteness theorems, which will serve to satisfy the conditions of invariance, weight, and symmetry mentioned in the introduction.

\textbf{I.} \emph{Every integral invariant of a system of binary linear forms is a polynomial rational function, with integral coefficients, of the determinants of these linear forms.} The proof will be given in § 3.

\textbf{II.} \emph{Every system \(\frS\) of products of powers of \(n\) variables with nonnegative exponents, which together with any two products of powers \(f\) and \(g\) also contains their quotient whenever this quotient is polynomial in the variables, has a finite multiplicative basis \(f_1,\ldots,f_k\) consisting of functions from \(\frS\), such that for every \(f\) in \(\frS\) one has a representation}
\(
        f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}
\)
\emph{with nonnegative exponents \(\lambda_1,\ldots,\lambda_k\).}

Indeed, by Hilbert's theorem on the module basis there exists a finite number of functions from \(\frS\), say \(f_1,\ldots,f_k\), each of which really contains the \(x\)'s, such that every nonconstant \(f\) from \(\frS\) belongs to the module generated by them:
\[
        f\equiv0\pmod{(f_1,\ldots,f_k)}.
\]
It follows that for every \(f=x_1^{i_1}\cdots x_n^{i_n}\) there is at least one \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) such that \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\). In the representation
\[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\]
\srcfntext{1)}{This representation can also be proved directly, and conversely Hilbert's theorem follows from it: compare P. Gordan, Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899. Another direct proof of this representation, from which Theorem II is also derived, is in A. Ostrowski, Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen, \emph{Math. Ann.} 78 (1916), § 2,1 and § 3,2. The special case of Theorem II used in § 2, where the exponents run through all nonnegative solutions of a Diophantine system of equations, is already found in Gordan-Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, vol. I, p. 199.}
the factor \(A\) belongs to \(\frS\) by hypothesis, but it has lower degree in the variables \NFolio{15}{141}than \(f\). Hence by repeating the argument finitely many times the assertion follows. In order that the representation also hold for \(f=1\), one need only put all exponents \(\lambda\) equal to zero.

\textbf{III.} \emph{All polynomial integral symmetric functions of \(n\) rows of quantities are polynomial integral functions of a finite number among them.}

Let \(\tau_1(x),\ldots,\tau_n(x)\) denote the elementary symmetric functions of the indeterminates \(x_1,\ldots,x_n\). Then for every exponent \(k\) there is an identity
\[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\]
where \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) are polynomial integral functions of the \(\tau(x)\). If \(x_i,y_i,\ldots,z_i\) are the elements of the \(i\)-th row, then by these identities and the corresponding ones for \(y,\ldots,z\), all special, one-rowed symmetric functions
\[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\]
become polynomial integral functions of the finitely many
\[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n,\;0\le b<n,\;\ldots,\;0\le c<n)
\]
and of the elementary symmetric functions \(\tau(x),\tau(y),\ldots,\tau(z)\).\srcfn{1)}{Hilbert, loc. cit., takes the power sums instead of the \(\tau(x),\ldots,\tau(z)\) into the basis; this makes the basis consist only of one-rowed functions, but the integrality of the representation is then lost.}
If one has the most general symmetric functions of the \(n\) rows --- a case not occurring below --- it is shown in the same way that the functions
\[
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
\]
\[
        (0\le a_\lambda<n,\;0\le b_\lambda<n,\;\ldots,\;0\le c_\lambda<n),
\]
where \(i_1,i_2,\ldots,i_n\) runs through all permutations, together with \(\tau(x),\tau(y),\ldots,\tau(z)\), form an integral basis.

\textbf{IV.} \emph{Let \(F_1(x),\ldots,F_k(x)\) be polynomial integral functions of \(x_1,\ldots,x_n\), and let \(a\) be a fixed integer. Then all functions}
\(
        \frac{G(F)}{a},
\)
\emph{where \(G\) denotes a polynomial integral function, which become integral in the \(x\)'s, are polynomial integral functions of a finite number among them.}

Indeed, by Hilbert's theorem on the integral module basis, \NFolio{15}{142}for each such \(G(F)/a\) one has a representation
\[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\]
where \(A_1,\ldots,A_\varrho\) are polynomial integral functions of the \(F\)'s, and
\(
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\)
belong to the system. The functions
\[
        F_1=\frac{aF_1}{a},\ldots,F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\]
therefore form the required basis.

\setcounter{equation}{0}
\section*{§ 2. Finiteness of the Integral Binary Invariants}

Let \(x,y\) be binary variables subjected to a transformation with indeterminate coefficients
\begin{equation}
        x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y',
\end{equation}
and let \(f\) be a binary ground form whose coefficients are indeterminates. Then by (1),
\begin{equation}
        f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
\end{equation}
By an integral invariant of \(f\) one understands, as is well known, a polynomial integral function \(I(a)\) such that
\begin{equation}
        I(a')=|s_{ik}|^\varrho I(a),\qquad \text{(identically in \(a,s_{ik}\))}\srcfnmark{1)};
\end{equation}
\srcfntext{1)}{If, as is often done in invariant theory, one writes \(f\) with binomial coefficients, \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\), then the domain of all integral invariants \(I(b)\) is enlarged relative to that of the \(I(a)\), and the finiteness arguments used here fail; \(I(b)\) is no longer an integral function of the roots.}
The integral invariants of a system of ground forms are defined correspondingly; one may include homogeneity in the coefficients of the individual ground forms in the definition, since from such individually homogeneous invariants the remaining ones are composed in an integral-linear way.

In addition to (2), consider a \emph{special} binary form \(g\), namely the product of \(n\) linear forms whose coefficients are again \emph{indeterminates}:
\begin{align}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n(\alpha,\beta)y^n\notag\\
         &=(\alpha_1'x'+\beta_1'y')(\alpha_2'x'+\beta_2'y')\cdots(\alpha_n'x'+\beta_n'y')\notag\\
         &=\sigma_0'x'^n+\sigma_1'x'^{\,n-1}y'+\cdots+\sigma_n'y'^n.
\end{align}
Thus \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) denote the homogenized elementary \NFolio{15}{143}symmetric functions, and the transformed coefficients \(\sigma'_i\) become equal to \(\sigma_i(\alpha',\beta')\).

Because of the algebraic independence of these elementary functions, to every relation
\begin{equation}
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identically in \(\alpha,\beta\)}]
\end{equation}
there corresponds a further relation
\begin{equation}
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identically in \(\sigma_0,\ldots,\sigma_n\)}],
\end{equation}
and hence, for indeterminates \(a_0,\ldots,a_n\),
\begin{equation}
        G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{identically in \(a_0,\ldots,a_n\)}].
\end{equation}

Now every integral invariant \(I(a)\) of \(f\), by the substitution \(a_i=\sigma_i(\alpha,\beta)\), gives an integral invariant \(I(\sigma)=H(\alpha,\beta)\) of \(g\), where \(H\) becomes an integral function of \(\alpha,\beta\). For this invariant the relation (3) becomes
\begin{equation}
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identically in \(\sigma,s_{ik}\)}],
\end{equation}
and since \(\sigma'=\sigma(\alpha',\beta')\), (8) gives
\begin{equation}
        H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{identically in \(\alpha,\beta;s_{ik}\)}].
\end{equation}
Thus \(I(\sigma)=H(\alpha,\beta)\) becomes an integral invariant of the \(n\) linear forms \((\alpha_i x+\beta_i y)\). Conversely, suppose \(H(\alpha,\beta)\) is an integral invariant of these \(n\) linear forms, hence satisfies (9), and is at the same time equal to an integral function \(I(\sigma)\) of the \(\sigma\)'s. Since then
\[
        H(\alpha',\beta')=I(\sigma(\alpha',\beta'))=I(\sigma'),
\]
equation (9) can also be written
\begin{equation*}
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identically in \(\alpha,\beta;s_{ik}\)}].\tag{9a}
\end{equation*}
It follows from (5) and (6) that (8) holds, and from (7) that (3) holds. \emph{Therefore to every integral invariant \(I(a)\) there corresponds an integral invariant \(H(\alpha,\beta)=I(\sigma)\) of the \(n\) linear forms, and conversely.} Moreover, if \(I_1(a),\ldots,I_k(a)\) is an integral basis of all \(I(\alpha)\), then \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) is an integral basis of all \(H(\alpha,\beta)\) which are at the same time integral functions \(I(\sigma)\); \NFolio{15}{144}here too the converse holds by (5), (6), and (7). \emph{Thus, to prove the existence of an integral basis for all \(I(a)\), it suffices to prove it for all integral invariants \(H(\alpha,\beta)\) which are at the same time integral functions \(I(\sigma)\); and the basis}
\[
        H_1(\alpha,\beta)=I_1(\sigma),\ldots,H_k(\alpha,\beta)=I_k(\sigma)
\]
\emph{then supplies the basis \(I_1(a),\ldots,I_k(a)\) for the \(I(a)\).}

Let \(H(\alpha,\beta)=I(\sigma)\) run through the totality of all integral invariants of (4). Since by (3) every invariant is homogeneous in the \(\sigma\)'s, and by (4) each \(\sigma\) is homogeneous and linear in the coefficients of each linear form, \(H(\alpha,\beta)\) is homogeneous in each row \(\alpha_i\beta_i\) and of the same degree in each row; moreover it is of course a symmetric function of the \(n\) rows. Conversely, by the fundamental theorem on symmetric functions, every integral symmetric function \(H(\alpha,\beta)\) of the \(n\) rows, homogeneous separately and of the same degree in each row, is a polynomial integral function of the \(\sigma\)'s. Thus, by the preceding argument, it is an invariant \(I(\sigma)\) as soon as \(H(\alpha,\beta)\) is invariant. The totality of the integral invariants of (4) is therefore characterized as the totality of integral functions \(H(\alpha,\beta)\) with the following properties:
\[
\begin{array}{ll}
1) & \text{integral invariant of the \(n\) linear forms \(\alpha_i x+\beta_i y\);}\\
2) & \text{separately homogeneous and of the same degree in each of the \(n\) rows \(\alpha_i,\beta_i\);}\\
3) & \text{symmetric in the \(n\) rows \(\alpha_i,\beta_i\).}
\end{array}
\]
By the special finiteness theorem I, \(H(\alpha,\beta)\), because of 1), becomes a polynomial integral function of the determinants
\[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\]
hence
\[
        H(\alpha,\beta)=G((ik)).
\]
In this representation the symmetry can also be expressed formally by applying all permutations of the \(n\) rows to \(G((ik))\):
\begin{equation}
        n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
\end{equation}
Along with each product of powers \(P\) of the \((ik)\), \(G^*\) therefore also contains the sum \(Q=P^{(1)}+\cdots+P^{(n!)}\) over all permutations of \(P\). In fact \(G^*\) becomes an integral linear combination of finitely many \(Q\)'s, \(G^*=\sum cQ\). Since the \(Q\)'s satisfy conditions 1), 2), and 3), and hence themselves become invariants, it suffices to consider the \(Q\)'s in place of \(G^*((ik))\).

Now let \(P\) run through the system \(\frS\) of all products of powers of the \((ik)\) occurring in the \(Q\)'s, i.e. satisfying condition 2). If the quotient of two \(P\)'s \emph{is polynomial} in the \((ik)\), then it also satisfies condition 2), and hence belongs to \(\frS\). \NFolio{15}{145}Therefore, by Theorem II, there are finitely many such \(P\)'s, say \(P_1,\ldots,P_\varrho\), such that every \(P\) is representable in the form
\[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\]
with nonnegative exponents \(\lambda\). Applying all permutations gives
\[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho}.
\]
Thus \(Q\) becomes an integral symmetric function of the \(n!\) rows of quantities, each with \(\varrho\) elements:
\[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\]
hence, by Theorem III, it is a polynomial integral function of finitely many symmetric functions of these rows. These basis functions are themselves quantities \(Q\) or elementary symmetric functions of the \(n!\) elements \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\), and therefore satisfy conditions 1), 2), and 3) and become integral invariants
\begin{equation}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
\end{equation}
By (10), since \(G^*=\sum cQ\), every \(H(\alpha,\beta)=I(\sigma)\) is therefore of the form
\[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\]
where \(\Phi\) denotes a polynomial integral function; conversely, \(\frac1{n!}\Phi\) is an integral invariant as soon as it has integer coefficients as a polynomial in \(\alpha,\beta\). Hence by Theorem IV finitely many further invariants \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\) can be adjoined to (11) in such a way that
\[
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
\]
\[
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\]
\emph{form an integral basis of all invariants \(H(\alpha,\beta)=I(\sigma)\). This proves the theorem for the case of one ground form.}

If one is dealing with a system of ground forms, then, as noted above, one may assume homogeneity of the invariants in the coefficients of each ground form. One again replaces the general ground forms by ones which are respectively products of linear forms. Their invariants then become: 1) invariants of these \NFolio{15}{146}linear forms; 2) separately homogeneous in the rows formed from the coefficients of the linear forms, and of equal degree in the rows belonging to each individual ground form; 3) symmetric in the rows belonging to each individual ground form. Conversely, each integral invariant of all the linear forms satisfying these conditions again corresponds to an integral invariant of the system of ground forms. The proof is absolutely parallel to that just given. To each product of powers \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\) of the individual determinants satisfying the weight conditions (Theorems I and II) one must apply all
\(
        N=n_1!n_2!\cdots n_\mu!
\)
permutations, where \(n_1,\ldots n_\mu\) denote the degrees of the ground forms. In this way \(N\cdot I\) is converted into an integral symmetric function of \(N\) rows, each with \(\varrho\) elements. From this one obtains the integral basis for all \(N\cdot I\), and consequently, by Theorem IV, the integral basis for all \(I\).

\setcounter{equation}{0}
\section*{§ 3. The Basis of the Integral Invariants of Binary Linear Forms}

It remains to supply the proof of the special finiteness theorem I. By a known theorem, first proved by Clebsch, all polynomial rational invariants of the \(n\) linear forms \(\alpha_i x+\beta_i y\) are polynomial rational functions of the determinants \((ik)\). In particular, therefore, all \emph{integral} invariants of these linear forms become polynomial rational, though not necessarily integral, functions of these determinants.

\emph{It will be shown below that, in view of the identical relations existing between the \((ik)\), this representation is always possible integrally.}

In formulas, and in the language of module theory, this is expressed as follows. Let \(\xi_{ik}\), \(i<k\), be indeterminates. Then the totality of all integral polynomials \(F(\xi_{ik})\) with the property that \(F((ik))\) vanishes identically in \(\alpha,\beta\) forms a module \(\frM\); the sum of two such \(F\)'s, and also the product of such an \(F\) with an arbitrary integral polynomial in the \(\xi_{ik}\), again belongs to this totality. In formulas:
\[
        F((ik))=0\quad [\text{identically in \(\alpha,\beta\)}]
\]
implies
\[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{identically in \(\xi_{ik}\)}],
\]
and conversely.

I now show that the following \NFolio{15}{147}completely analogous statement holds. From
\[
        F((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
\begin{equation}
        \text{it follows that}\qquad
        F(\xi_{ik})\equiv0\pmod{(\frM,p)}
        \quad [\text{identically in \(\xi_{ik}\)}],
\end{equation}
and conversely, for \emph{every} prime number \(p\). \emph{Hence \(\frM\) is also identical with the module \(\frM_p\) corresponding to the totality of all relations modulo \(p\) among the \((ik)\);} this module consists of all integral polynomials \(F(\xi_{ik})\) for which \(F((ik))\) vanishes identically modulo \(p\) in \(\alpha,\beta\).

That (1) \emph{asserts the integral representability} is seen as follows. It can also be written in the form: from \(F((ik))=p\cdot H(\alpha,\beta)\) [identically in \(\alpha,\beta\)] it follows that
\[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{identically in \(\xi_{ik}\)}],
\]
and hence, by the definition of \(\frM\),
\[
        F((ik))=p\cdot G((ik))\quad [\text{identically in \(\alpha,\beta\)}]\srcfnmark{1)}.
\]
\srcfntext{1)}{This latter conclusion simultaneously proves the converse of (1).}
Thus \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\), or
\[
        H(\alpha,\beta)=G((ik)).
\]
If, therefore, a representation is given
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\]
where \(p_1,\ldots p_\varrho\) are prime numbers, then it follows also that
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\]
and by repeating this finitely many times one obtains the integrality of the representation.

For the proof of (1), denote by
\[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s,
\]
the forms in the indeterminates \(\xi_{ik}\) corresponding to the quadratic relations between the \((ik)\),
\[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0,
\]
and denote by \(\frN=(f_{ik,rs})\) the module of integral polynomials generated from them. From
\[
        F(\xi_{ik})\equiv0\pmod{\frN}
\]
it follows that
\[
        F((ik))=0\quad [\text{identically in \(\alpha,\beta\)}],
\]
and
\begin{equation}
\begin{array}{rcl}
        \text{from }F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{it follows that }F((ik))&\equiv&0\pmod p\quad[\text{identically in \(\alpha,\beta\)}].
\end{array}
\end{equation}
I shall now show, by normalizing the residue classes with respect to \(\frN\), that the converse of (2) also holds. Then \(\frN=\frM=\frM_p\), \NFolio{15}{148}and (1) will be proved. The equality \(\frN=\frM\) is obtained as the special case \(\frN=\frM_p\) for \(p=0\); \emph{the case \(p=0\) is always included in the following considerations.} In other words, \emph{the \(f_{ik,rs}\) form an integral module basis of \(\frM_p\), and in particular also of \(\frM_0=\frM\).}

\subsection*{a) The case of two or three rows \(\alpha_i\beta_i\)}

Since no four different indices occur, \(\frN\) is the zero module. It must therefore be shown that from
\begin{equation}
\begin{gathered}
        F((ik))\equiv0\pmod p\quad\text{[identically in \(\alpha,\beta\)]}\quad\text{implies:}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad\text{[identically in \(\xi_{ik}\)]},
\end{gathered}
\end{equation}

This proves (1) with \(\frM=\frM_p=0\).

Since the condition \(F(ik)=p\cdot H(\alpha,\beta)\) must be satisfied separately by the \emph{components homogeneous} in the individual rows, it is enough throughout to assume \emph{\(F((ik))\) homogeneous in each individual row, and hence \(F(\xi_{ik})\) homogeneous in each index.} In the case of two rows there is only \emph{the one determinant} \((12)\) and the corresponding indeterminate \(\xi_{12}\). By the assumed homogeneity,
\(
        F=c\cdot\,\xi_{12}^{\varkappa}.
\)
From
\[
        c\cdot\,(12)^\varkappa\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
it follows, since \((12)\not\equiv0\pmod p\) identically in \(\alpha,\beta\), that \(c\equiv0\pmod p\); hence
\[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
This proves (3), and hence (1).

In the case of three rows there are the determinants \((12),(13),(23)\), corresponding to the indeterminates \(\xi_{12},\xi_{13},\xi_{23}\). Thus
\[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\]
Let \(F\) have respectively the degrees \(\sigma_1,\sigma_2,\sigma_3\) in the indices \(1,2,3\). Then
\[
        \sigma_1=\tau_{12}+\tau_{13},\qquad
        \sigma_2=\tau_{12}+\tau_{23},\qquad
        \sigma_3=\tau_{13}+\tau_{23},
\]
with the unique inverse
\[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3),\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3),\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3).
\]
Thus each \emph{separately homogeneous} \(F\) contains at most \emph{one term},
\[
        F=c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}},
\]
from which, as above, (3), and consequently (1), follows.

\subsection*{b) The case of four rows \(\alpha_i,\beta_i\)}

The six indeterminates \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\), and the corresponding determinants, occur; and \(\frN=(f_{12,34})\). Since
\begin{equation}
        \xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN},
\end{equation}
every product of powers of the \(\xi_{ik}\) is congruent modulo \(\frN\) to an integral linear combination of such products of powers in which the product \(\xi_{14}\xi_{23}\) does not occur. Thus for every polynomial \(F(\xi_{ik})\),
\begin{equation}
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
\end{equation}
where \(F_0\) contains no product \(\xi_{14}\xi_{23}\). \emph{The polynomial \(F_0\) will be called the normalized polynomial of the residue class of \(F\).} Since (4) is separately \NFolio{15}{149}homogeneous, a separately homogeneous \(F\) again corresponds to a separately homogeneous \(F_0\).

Now put
\begin{equation}
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
\end{equation}
where \(G\) contains no product of powers divisible by \(\xi_{34}\), and further put
\begin{equation}
        [G]_{(\xi_{i4}=\xi_{i3})}=K(\xi_{12},\xi_{13},\xi_{23}).
\end{equation}
From
\[
        F((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
it follows by (5), taking account of (2), that
\begin{equation}
        F_0((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}].
\end{equation}
By specializing \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\), (6) and (7) give
\[
        K((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}].
\]
By the result proved under a), therefore,
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
From this follows what remains to be shown below:
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
Thus (6) gives
\[
        F_0(\xi_{ik})\equiv \xi_{34}\cdot F_1(\xi_{ik})\pmod p
        \quad [\text{identically in \(\xi_{ik}\)}].
\]
Since \((34)\not\equiv0\pmod p\) identically in \(\alpha,\beta\), it follows from (8) that
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}],
\]
where \(F_1(\xi_{ik})\) is again normalized and of lower degree in \(\xi_{34}\). Repeating the procedure finitely many times yields
\[
        F_0(\xi_{ik})\equiv\xi_{34}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\]
where \(F_\lambda\) is of degree zero in \(\xi_{34}\), and hence vanishes modulo \(p\) by what has just been proved. Therefore
\begin{equation}
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identically in \(\xi_{ik}\)}],\quad\text{or}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identically in \(\xi_{ik}\)}].
\end{array}
\end{equation}
\emph{This proves the converse of (2), and hence (1),} at the \NFolio{15}{150}same time in the sharper assertion for \(F_0(\xi_{ik})\).\srcfn{1)}{This sharper assertion means that each residue class contains only one normalized polynomial.}

It remains only to add that \(G(\xi_{ik})\equiv0\pmod p\) follows from \(K(\xi_{ik})\equiv0\pmod p\); equivalently, from \(G(\xi_{ik})\not\equiv0\pmod p\) it follows that \(K(\xi_{ik})\not\equiv0\pmod p\). \emph{The normalization is needed only for this part of the induction.} Under the substitution \(\xi_{i4}=\xi_{i3}\), the individual products of powers of \(G\) do not vanish. A vanishing of \(K\) could therefore occur only because distinct products of powers in \(G\) correspond to equal products in \(K\); and that in turn can happen only when these products of powers differ merely by an interchange of the indices 3 and 4. Suppose that such a normalized product of powers is, for example,
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\]
Because of the assumed separate homogeneity in each index, a replacement of 3 by 4 in one \(\xi_{ik}\) must be accompanied by a replacement of 4 by 3 in another; a relevant term would therefore contain, instead of \(\xi_{13}\xi_{24}\), the product \(\xi_{14}\xi_{23}\), which is excluded by the normalization. In exactly the same way, against
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\]
only a term containing the factor \(\xi_{14}\xi_{23}\) could cancel, which is again excluded by the normalization. \emph{Hence \(K(\xi_{ik})\equiv0\pmod p\) implies \(G(\xi_{ik})\equiv0\pmod p\).}

\subsection*{c) The case of \(n\) rows \(\alpha_i,\beta_i\)}

The case of \(n\) rows is now settled by complete induction, as an exact generalization of the just treated case of four rows.\srcfn{2)}{The proof still applies for \(n=3\).}
First I again show that for every polynomial \(F\) there is a congruence
\begin{equation}
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}
        \quad [\text{identically in \(\xi_{ik}\)}],
\end{equation}
where \(\frN=(f_{ik,rs})\) and where \(F_0(\xi_{ik})\) is normalized. The normalization is to consist in the following: \emph{if \(i,k,r,s\) are four different indices and \(i<k<r<s\), then \(F_0\) is not to contain the product \(\xi_{is}\xi_{kr}\); that is, the indices of one \(\xi\) are not both to lie between those of the other.} This normalization imposes no restriction in the case of two and three rows, where every polynomial is already normalized; in the \NFolio{15}{151}case of four rows, as shown, there also exists a normalized polynomial for every residue class. \emph{The existence of a normalized polynomial for every residue class may therefore be assumed proved for \((n-1)\) rows.}

Let an arbitrary product of powers in \(F\) be written in the form
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\]
where \(P\) no longer contains the index \(n\). By the induction hypothesis, \(P\) is congruent modulo \(\frN\) to an integral normalized polynomial \(P_0\):
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\]
If \(P_0\) contains no \(\xi_{rs}\) such that for at least one index \(i\) the two indices \(r,s\) lie between \(i_\lambda\) and \(n\), i.e. \(i_\lambda<r<s<n\), then the normalization has already been reached, since the hypotheses are fulfilled for the product of any two \(\xi\)'s from \(P_0\). Otherwise let \(i_\lambda\) be such an index, \(i_\lambda<r<s<n\), and let \(P_0^*\) be the product of powers from \(P_0\) containing \(\xi_{rs}\). Since
\[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN},
\]
one obtains
\begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN}\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*}
where \(Q_0\) and \(R_0\) again denote the normalized polynomials of the residue classes of \(Q\) and \(R\). These exist by the induction hypothesis, since \(Q\) and \(R\) do not contain the index \(n\), and they are certainly integral polynomials, since \(Q\) and \(R\) are simply products of powers. Since \(i_\lambda<r<s<n\), one also has
\[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\]
\[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\]
Thus, in passing from \(P_0^*\) to \(Q_0,R_0\), this sum of differences has decreased; since the sum is necessarily \(\ge \sigma\), the procedure must terminate after finitely many steps for each product of powers \(P_0^*\). Hence
\[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\]
where the \emph{integral polynomial} \(F_0(\xi_{ik})\) is necessarily normalized, since otherwise the difference sum could be lowered further. This proves (10). Since, by the induction hypothesis for \((n-1)\) indices, \emph{every separately homogeneous \(F\) has a separately homogeneous normalized \(F_0\)}, \NFolio{15}{152}the procedure just given shows that this is also the case for \(n\) indices. Hence in what follows only separately homogeneous polynomials need be considered.

As in b), set
\begin{equation}
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
\end{equation}
\srcfntext{1)}{The identity corresponding to (10) and (11),
        \[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)F_1((ik)),
        \]
        is an analogue of the Clebsch-Gordan series expansion, as soon as the two rows \((n-1)\) and \((n)\) are replaced by rows of variables \(x,y\), so that \((n-1,n)\) is replaced by \((xy)\). But whereas Clebsch-Gordan involves an expansion by polars, the normalization of \(F_0\) corresponds to ``initial terms'' of polars, and thereby forces the integrality which does not hold for Clebsch-Gordan. The known proof that, when integrality is disregarded, the \(f_{ik,rs}\) form a basis of \(\frM\) is carried out precisely by means of the Clebsch-Gordan series expansion (Gordan-Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, p. 132).}
where \(G\) contains no product of powers divisible by \(\xi_{n-1,n}\), and put further
\begin{equation}
        [G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik}).
\end{equation}
As the definition of normalization shows, \(K\), as well as \(G\), is normalized.

Again there is a \emph{one-to-one correspondence} between \(G\) and \(K\). Distinct products of powers from \(G\) can correspond to the same product in \(K\) only if they differ merely by an interchange of the indices \(n\) and \((n-1)\). Suppose, for instance, that \(G\) is of degree \(\varrho\) in the index \((n-1)\) and of degree \(\sigma\) in the index \(n\), and that
\[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\]
are the indices connected with \((n-1)\) and \(n\) in a product of powers of \(G\). Their number must be \(\varrho+\sigma\), since by (11) the indeterminate \(\xi_{n-1,n}\) does not occur in \(G\). By the normalization, the product of powers is therefore of the form
\[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\]
where \(P(\xi_{ik})\) no longer contains the indices \(n\) and \((n-1)\). Each interchange of \(n\) with \((n-1)\) would, for \(i\ne j\), give the factor \(\xi_{in}\xi_{j,n-1}\) with \(i<j\); hence \(j,n-1\) lies between \(i\) and \(n\), and the term would not be normalized. Thus, \emph{for fixed \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\) and fixed \(P\), \(G\) contains only one} product of powers. This proves that different products of powers from \(G\) correspond to different products in \(K\). Therefore
\begin{equation}
        K(\xi_{ik})\equiv0\pmod p\quad\Longrightarrow\quad
        G(\xi_{ik})\equiv0\pmod p.
\end{equation}

From
\[
        F((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
it follows now from (10), taking account of (2), that
\begin{equation}
        F_0((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}].
\end{equation}
Specializing \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\), (11) and (12) give
\begin{equation}
        K((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}].
\end{equation}
Since \(K(\xi_{ik})\) is \NFolio{15}{153}normalized and contains only \((n-1)\) indices, by what was proved under a) and under b), formula (9), it can be assumed, by (15), that
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
Then by (13)
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
Hence (11) gives
\[
        F_0(\xi_{ik})\equiv \xi_{n-1,n}F_1(\xi_{ik})\pmod p
        \quad [\text{identically in \(\xi_{ik}\)}].
\]
Since \((n,n-1)\not\equiv0\pmod p\) identically in \(\alpha,\beta\), it follows from (14) that
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}],
\]
where \(F_1(\xi_{ik})\) is again normalized and has lower degree in \(\xi_{n-1,n}\) than \(F_0\). Repeating the process finitely many times yields
\[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\]
where \(F_\lambda\) is of degree zero in \(\xi_{n-1,n}\), and hence vanishes modulo \(p\) by what has just been proved. Thus one obtains
\begin{equation}
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identically in \(\xi_{ik}\)}],\quad\text{or}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identically in \(\xi_{ik}\)}].
\end{array}
\end{equation}
\emph{This proves the converse of (2), and hence (1).} At the same time, it proves in the case of \(n\) indices, and therefore in general, the sharper assertion used in the induction step for \(F_0(\xi_{ik})\).

\setcounter{equation}{0}
\section*{§ 4. Finiteness of the Integral Invariants of Finite Groups}

The elementary proof of finiteness given in my note ``The finiteness theorem for invariants of finite \NFolio{15}{154}groups''\srcfn{1)}{\emph{Math. Ann.} 77, p. 89 (1915).} admits, by means of the special finiteness theorems III and IV of § 1, the sharpening to integrality, whereas the usual proof based on Hilbert's theorem on the module basis does not supply this integrality. Even the use of the integral module basis only gives a representation in which an arbitrarily high power of the integer \(h\), the order of the group, appears in the denominator.

I use throughout the notation of the note just mentioned. Let the finite group \(\frH\) consist of the \(h\) linear transformations \(A_1,\ldots,A_h\) of nonzero determinant,\srcfn{2)}{It would suffice to suppose that \(\frH\) is simply isomorphic to an abstract finite group; that is, if a transformation determinant of the \(A\)'s vanishes, then \(\frH\) should be similar to a group \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\), where the determinants of the substitutions of \(\mathfrak{G}\) do not vanish. In this case the invariants of \(\frH\) coincide with the invariants of \(\mathfrak{G}\), so the condition of the nonvanishing of the determinants is in fact no restriction of generality.} where \(A_k\) denotes the linear transformation
\[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu,
\]
or, briefly, \((x^{(k)})=A_k(x)\). Thus the group \(\frH\) sends the row \((x)\) with elements \(x_1,\ldots,x_n\) into the rows \((x^{(k)})\) with elements \(x_1^{(k)},\ldots,x_n^{(k)}\). The coefficients \(a_{i\nu}^{(k)}\) \emph{are assumed to be algebraic integers}; this is no restriction of generality, since by a theorem of J. Schur\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. Satz VII. \emph{Math. Ann.} 71, p. 355 (1912).} every finite group of linear transformations is similar to one for which the \(a_{i\nu}^{(k)}\) become algebraic integers.

By an \emph{integral absolute invariant} of the group is meant a polynomial rational function of \(x_1,\ldots,x_n\), with \emph{algebraic integers of the number field \(\frK\) generated by the \(a_{i\nu}^{(k)}\)} as coefficients, which remains identically unchanged under application of \(A_1,\ldots,A_h\). For such an invariant \(f(x)\) one has
\begin{equation}
        f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
\end{equation}
Conversely, every integral symmetric function of the \(h\) rows of quantities \((x^{(k)})\) also becomes an integral invariant of the group.

Let \(\omega_1,\omega_2,\ldots,\omega_\varrho\) \NFolio{15}{155}denote a basis of all integers of \(\frK\). Then every invariant can be represented as
\[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\]
where \(f_1(x),\ldots,f_\varrho(x)\) have rational integer coefficients. Thus by (1)
\[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\]
Here the individual sums are symmetric functions of the \(h\) rows of quantities \((x^{(k)})\), and indeed with rational integer coefficients. By Theorem III they can therefore be expressed as polynomials with rational integer coefficients in finitely many symmetric functions with rational integer coefficients of these rows. By the preceding argument, these basis functions \(I_1(x),\ldots,I_\sigma(x)\) become integral invariants of the group, in general with \emph{algebraic-integral coefficients}, since \(\frH\) need not contain together with \(A\) all of its algebraically conjugate transformations.

There is therefore a representation
\begin{equation}
        h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
\end{equation}
where \(G_1,\ldots,G_\varrho\) have rational integer coefficients.

Now let \(w_1,\ldots,w_\varrho\) be indeterminates, and let
\[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\]
run through all linear forms in the \(w\)'s which, by the substitution \(w_i=\omega_i/h\), correspond to invariants \(f(x)\) in the representation (2). Hilbert's theorem on the integral module basis gives
\begin{equation}
        L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
\end{equation}
where the \(A_i\) have rational integer coefficients, and where, since all \(L\)'s are linear in the \(w\)'s, the \(A_i\) no longer contain the \(w\)'s. If the substitution \(w_i=\frac{\omega_i}{h}\) sends \(L_1,\ldots,L_\tau\) to the invariants \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\), then (3) becomes
\begin{equation}
        f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
\end{equation}
This representation (4) shows that \(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \emph{form a basis of all integral invariants of the group \(\frH\), such that every invariant can be represented as a polynomial with rational integer coefficients in these finitely many invariants.}

If, in particular, the group \(\frH\) \NFolio{15}{156}has the property that with each transformation \(A\) it also contains all \(A',A'',\ldots\) with algebraically conjugate number coefficients, then the integral-rational symmetric functions of the \(h\) rows \((x^{(k)})\) become functions of \(x\) with \emph{rational integer} coefficients. This holds in particular also for the basis functions of the symmetric functions. Thus, if one restricts oneself to invariants \(f(x)\) with \emph{rational integer} coefficients, then the basis functions
\[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\]
also have rational integer coefficients. Under this special assumption, which is in general not satisfied by the groups \(\frH\), integral finiteness therefore also holds for the subdomain of invariants with rational integer coefficients.

\makeatletter\tagsleft@false\makeatother

\par\setcounter{footnote}{0}
\PaperStart{16}{1920}{On Series Expansion in Form Theory}\NFolio{16}{25}
\relax
\begin{center}
{\large On Series Expansion in Form Theory.}\\[0.5em]
\textbf{(Addendum and Correction to No. III of the paper ``On the Polynomial\\
Representation of the Invariants of a System of Arbitrarily Many Ground Forms'',\\
Math. Ann. 77, p. 93.)}\\[0.65em]
By\\[0.25em]
Emmy Noether in Göttingen.\\[0.65em]
Math. Ann. 81 (1920), pp. 25--30
\end{center}

By the ``series expansion of form theory'' one understands, as is well known, on the one hand the generalization of the Clebsch--Gordan series expansion -- that is, the expansion of a form containing two binary rows according to powers of the determinant of these rows, where the coefficients are polars of forms in only \emph{one row} of variables, or, what is identical with this, vanish under application of the $\Omega$-process -- to forms in arbitrarily many series of $n$ variables each; and, on the other hand, as a generalization of the normal forms occurring for the ``complex coordinates'' $t_{ik}$, an expansion according to normal forms for forms which contain simultaneously the quantities of different levels $t_i, t_{ik}, t_{ikl}\ldots$. This second kind of expansion can, however, be obtained from the first by invariant differentiation processes, as was carried out above all by Mertens and Deruyts.\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, Abt. IIa (1889)) for the quaternary case. The general normal forms are found in J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892). Without knowing this work, and in close dependence on Mertens, I gave the general expansion according to normal forms in \S~7 of the paper: Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910).}

The various expansions of the first kind all arise -- as is briefly sketched, for instance, in Math. Ann. 77, loc. cit. III -- as consequences of the expansion of a form in $n$ rows of $n$ variables each according to powers of the determinant of these rows, where the coefficients are \emph{polars of forms in only $(n-1)$ rows, which themselves are derived from the initial form by polar formation and the $\Omega$-process}.\srcfn{2)}{Compare the bibliographical references loc. cit. Since then there has appeared, also based on the formal method: Schouten, Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), p. 1481.} The original Clebsch--Gordan \NFolio{16}{26}expansion $(n=2)$ had gone one step further: the special polar processes which occur there are given \emph{explicitly}, even including the numerical coefficients.

What I now wish to add to the indicated note -- where the series expansion is conceived more conceptually, as a problem of linear systems of forms -- is an \emph{explicit representation} up to numerical coefficients, obtained by specializing E. Fischer's investigations concerning general module systems.\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).}

The interpretation of the normal form in the $t_{ik}$ leads to this classification. Namely, if one replaces the ``complex coordinates'' $t_{ik}$ by the ``line coordinates''
\(
        p_{ik}=(x_i y_k-x_k y_i),
\)
then, because of the identical relations existing among the $p_{ik}$, the representation of a form $F(p_{ik})$ is no longer unique. Uniqueness can be obtained by requiring that among the coefficients of $F$ there hold the same linear relations as among the power products of the $p_{ik}$ occurring in $F$.\srcfn{4)}{Compare Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, \S~4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872).} Thus for this normal form $\Phi$ one has:
\begin{equation}
\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[\text{identically in }x,y],\quad\text{or}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}
\tag*{[1]}
\end{equation}
where $M$ denotes the module of all identical relations among the $p_{ik}$, that is, consists of the totality of all forms $G(t_{ik})$ for which $G(p_{ik})$ vanishes identically in $x,y$. $\Phi(t_{ik})$ is the ``normal form'' in complex coordinates, while the basis functions of $M$ become quadratic forms in the $t_{ik}$. By iterating the procedure with respect to the factors of these basis functions, the complete series expansion arises. Corresponding considerations hold when $t_i,t_{ik},t_{ikl},\ldots$ occur simultaneously.

The \protect\Example{20}expansion according to polars can be traced back to an analogous line of thought. If, for example, in a form $F(x,y,z)$ one replaces the three ternary rows $x=(x_1,x_2,x_3),y,z$ by rows $\xi,\eta,\zeta$ which are linearly composed of only two of them (for instance $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$), then the representation of $F(\xi,\eta,\zeta)$ is again not unique. One can again prescribe for the coefficients the same linear relations as for the power products of $\xi,\eta,\zeta$ occurring in $F$. Since here the module $M$ of all identical relations has as basis function the determinant $\Delta=(xyz)$ of \NFolio{16}{27}the three rows (loc. cit. III, auxiliary lemma a)), [1] is replaced by:
\begin{equation}
\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[\text{identically in }x,y],\quad\text{or}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}
\tag*{[2]}
\end{equation}
It follows that $\Phi$ arises by polar formation (compare formula (2) loc. cit.); the complete series expansion is again obtained by iteration.

The formation of the normal forms $\Phi$ is therefore subordinated in both cases to the following problem: if in $F(z)$ the indeterminates $z_i$ are replaced by polynomials $f_i(\xi)$ in parameters $\xi$, so that the representation $F(f_i(\xi))$ is therefore no longer unique, then the uniqueness is to be fixed by requiring that among the coefficients there hold the same linear relations as among the power products of the $f_i(\xi)$ occurring in $F$. Thus one has
\begin{equation}
\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\text{identically in }\xi],\quad\text{or}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}
\tag*{[3]}
\end{equation}
where $M$ denotes the module of all identical relations among the $f_i(\xi)$.

For this normal form $\Phi(z)$, E. Fischer, in \S~11, I of the cited paper, gave an explicit expansion up to numerical coefficients, namely by means of linear operations. At the same time, however, in Introduction III and in \S~6 II, he also gave, for the difference $F-\Phi$ belonging to $M$ -- assuming knowledge of a module basis -- an explicit expression in the same sense; and, by combining these developments in \S~11 II, he thereby replaced formula [3] by an explicit representation. The question of the numerical coefficients, still open here, is according to \S~12 of the same paper identical with the determination of the eigenvalues and eigenfunctions of the linear operations (formula 82).

I now specialize Fischer's formulas, in 1., to the case of the series expansion according to polars, and obtain from them, by iteration, the series expansion. The operation for determining $\Phi$ thereby passes into \emph{definite} polar processes, which is considerably more precise than the previously known formulation given above. In the operation for determining $F-\Phi$, multiplication by the determinant $\Delta$ and the $\Omega$-process occur in combination. To get to the usual, non-explicit form, one must also note that $\Omega\Delta$ can be expressed by polar processes.

At this point a correction should also be added. In the work cited above (p. 101, line 6 from the top) I inadvertently assumed as generally valid the identical transformation
\(
        \Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi),
\)
which holds only in \NFolio{16}{28}the binary domain, and thereby made the passage from the fundamental formula (2), which gives the expression for the normal form $\Phi$ in [2], to the series expansion (3). The considerations there therefore yield only formula (2), and as a special case of it the reduction theorem (1); but, since an explicit expression for the difference $F-\Phi$ is missing, they do not suffice to justify the series expansion.

In 2. I similarly obtain, by specialization, the normal form $\Phi(t_{ik})$ of [1]; more generally, the normal form $\Phi(t_i,t_{ik},t_{ikl},\ldots)$, which leads to known explicit formulas. But since setting up the complete series expansion requires knowing a module basis of $M$, the invariant-theoretic route (compare the cited literature) is preferable here; it does not require this knowledge, but on the contrary supplies a module basis by means of the series expansion.

1. According to Fischer, \S~11 (formula (19) and the following lines), the normal form $\Phi(z)$ of [3] -- there denoted $N(\zeta)$ -- is given by:
\begin{equation}
        \Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),
\tag*{[4]}
\end{equation}
where the constants $a_1\ldots a_r$ belong to the coefficient domain of the $f(\xi)$ and depend only on the degree of $F(z)$; the operator $S$ is defined by
\begin{equation}
\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}
\tag*{[5]}
\end{equation}
\srcfntext{5)}{Compare formula (75). In the case of [3], the sum $\alpha$ runs over all power products of degree $p$, and (75) therefore specializes to [5].}
If in [2] one regards $F$ as a form of degree $p$ in $z$ alone, then $f_i(\xi)$ specializes to $\lambda_1x_i+\lambda_2y_i$; consequently one obtains:
\[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y),\\
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\]
or, written in polar processes (compare loc. cit. II, 2 and 3; also for the abbreviated notation):
\begin{equation}
        SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p F(x,y,z).
\tag*{[6]}
\end{equation}
\emph{Equations} [4] \emph{and} [6] \emph{give the desired explicit expression for} $\Phi(x,y,z)$; at the same time $\Phi(x,y,z)$ falls under the general form mentioned at the start ($\sum PH$ in (2), loc. cit.) -- polars of expressions which depend on only 2 rows and are obtained from $F$ by polar processes. The still undetermined coefficients $a_i$ are rational numbers, since here the $f_i(\xi)$ have integer coefficients. If [2] is written in the form
\begin{equation}
        F=\Phi+\Delta F_1,
\tag*{[2a]}
\end{equation}
then specialization of the formula given by Fischer in Introduction III and in \S~6 II (p. 41) gives
\begin{equation}
        F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],
\tag*{[7]}
\end{equation}
\srcfntext{6)}{Kerim uses this specialized formula in his Erlangen dissertation, soon to appear, in the application to ``inertia forms''.}
where the $\alpha_i$ \NFolio{16}{29}are again rational numbers depending only on the degree of $F$.

The iteration leads to:
\[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\]
where in each case the $\Phi_i$ are the normal forms corresponding to the $F_i$. Since the $F_i$ have degree $(p-i)$ in $z$, [4] and [6] give:
\begin{equation}
\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i,\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}F_i.
\end{gathered}
\tag*{[8]}
\end{equation}
Formula [7] corresponds to
\[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{and by iteration}
\]
\begin{equation}
        F_i=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F,
        \quad(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\tag*{[9]}
\end{equation}
\emph{By means of} [8] \emph{and} [9], \emph{the expansion}
\[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p
\]
\emph{has reached an explicit representation in the stated sense.}

If one applies to [7] the identical transformation $\Omega\Delta F=PF$, where $P$ denotes polar processes,\srcfn{7)}{Compare, for example, F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, formula (5).} then, since these processes commute with the $\Omega$-process, one obtains the known formula
\[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF;
\]
and from this, in conjunction with [8] or with the considerations loc. cit., follows the known formulation of the series expansion, as for instance in (3) loc. cit. If one is dealing with $n$ rows of $n$ variables, $x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$, then correspondingly
\(
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
\)
and likewise $\Delta$ and $\Omega$ are to be defined for $n$ rows.

2. For the normal form of $F(t_i,t_{ik},t_{ikl},\ldots)$, the functions $f_i(\xi),f_{ik}(\xi),\ldots$ are given by the one-row, two-row, up to $(n-1)$-row determinants
\[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\]
Thus, as a specialization of [5], one obtains:
\[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\]
where $\lambda_1,\lambda_2\ldots$ denote the degrees in $t_i,t_{ik},\ldots$.

From \NFolio{16}{30}invariant-theoretic considerations (namely, all invariants of $F$ which are linear in the coefficients can be linearly composed from $F$ and from forms in $M$, thus in particular also the $SF$ not belonging to $M$)\srcfn{8)}{This follows, for instance, from \S~6 and \S~7, 2. of my cited paper ``Zur Invariantentheorie der Formen von $n$ Variabeln''.} the congruence follows here: $\Phi\equiv a_1SF\modu{M}$; and because of the normal-form property one obtains from this, instead of [4], the simple relation
\begin{equation}
        \Phi=a_1SF=a_1S\Phi.
\tag*{[10]}
\end{equation}
The second equality holds because applying $S$ makes every form from $M$ vanish. Formula [10] shows that the normal form $\Phi$ is itself at the same time an eigenfunction; and indeed, by the invariant-theoretic consideration above, there are no further eigenfunctions which are at the same time invariants of $F$ (compare, concerning [10], Deruyts, formulas (10) and (10')).

\begin{center}
\textbf{Corrections.}
\end{center}

1. In the paper ``Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen'' (Math. Ann. 77), on p. 121, line 8 from the top, line 9 from the top, and line 11 from the bottom, the field $(H,Y)$ is to be replaced by the ``field $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$, where $Y',\ldots,Y^{(\lambda_0-1)}$ denote the conjugates of $Y$ with respect to $H$.'' Correspondingly, on p. 120, line 5 from the top, and p. 121, line 9 from the top, $(H,y)$ is to be replaced by $(H,y,y',\ldots,y^{(\lambda_0-1)})$.

2. In the paper ``Gleichungen mit vorgeschriebener Gruppe'' (Math. Ann. 78), in the formulation of Hilbert's irreducibility theorem -- p. 222, line 3 from the bottom -- instead of ``number field $\Omega$'' it must more precisely say ``\emph{finite algebraic} number field $\Omega$'', as Mr. Ostrowski has pointed out to me. In fact, with respect to the field of \emph{all} algebraic numbers, for instance, the group of every equation with algebraic numerical coefficients is the identity group. -- Correspondingly, in the introduction, ``arbitrary domain of rationality'' is to be understood as a finite algebraic number field to which finitely many parameters can still be adjoined, or as one of the intermediate fields which arise in this way.

\begin{center}
(Accepted September 1919.)
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{On a Work on Elimination Theory by K. Hentzelt, Who Fell in the War}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{11th Session, Friday, September 23, 1921, at 11 a.m.}\\
(Chair: Loewy.)
\end{center}

\begin{center}
\textbf{1. E. Noether: On a Work in Elimination Theory by K. Hentzelt, Who Fell in the War.}
\end{center}

Kurt Hentzelt has been missing near Dixmude since October 1914 and must be
counted among the dead. I intend shortly to publish in the
\emph{Mathematische Annalen}, in a free reworking, the most essential parts of
his Erlangen dissertation, which he left behind fully developed but presented in
an almost incomprehensible form.

The subject is the \emph{general problem of elimination theory}: to determine
the common zeroes of all polynomials in an ideal $\mathfrak M$ of polynomials.
If the variables are first subjected to a linear transformation with
indeterminate coefficients, the principal result can be stated as follows:

\emph{A resultant form can be uniquely assigned to the ideal $\mathfrak M$:}
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\cdots R^{(i)}(x_i\ldots x_n)\cdots R^{(n)}(x_n)\equiv 0(\mathfrak M),
\)}
\par\smallskip\noindent
\emph{in such a way that $R_{\mathfrak M}$ vanishes at all the zeroes of
$\mathfrak M$, and only at those zeroes. If $\mathfrak N$ is a divisor of
$\mathfrak M$, and $R_{\mathfrak N}$ and $R_{\mathfrak M}$ agree, then
$\mathfrak N$ and $\mathfrak M$ themselves also agree.}

The second part of the theorem shows that the resultant form gives the zeroes
with their \emph{characteristic multiplicities}. It rests on the fact that
$\mathfrak M$ can be regarded as a module of linear forms in the power products
of $x_1,\ldots x_{i-1}$; the individual factors
$R^{(i)}(x_i\ldots x_n)$ of $R_{\mathfrak M}$ then become the norms of the
respective ``base module'' modulo this module, after
$x_{i+1},\ldots x_n$ have been adjoined to the coefficient domain. Invoking
abstract ideal theory gives the following interpretation. If
$\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots,\mathfrak Q_r]
=[\mathfrak Q,\mathfrak L]$ is a decomposition of $\mathfrak M$ into primary
ideals $\mathfrak Q_\lambda$, with $\mathfrak L$ the complement of $\mathfrak Q$, then
the ideal $\mathfrak Q$ corresponds to a primary factor
$Q^{(i)}(x_i\ldots x_n)$ of $R^{(i)}(x_i\ldots x_n)$ which, in the sense given
above, represents the norm of $\mathfrak L$ modulo $\mathfrak Q$.

\PaperStart{19}{1921}{Ideal Theory in Ring Domains}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Ideal Theory in Ring Domains.}\par
\vspace{0.7em}
By\par
\vspace{0.25em}
Emmy Noether in Göttingen.\par\smallskip\emph{Math. Ann. 83 (1921), pp.~24--66}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries Table of Contents.}
\end{center}
\noindent \Historic{19-0}{Introduction.}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{\S~1. \textbf{Ring Domain, Ideal, Finiteness Condition.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{\S~2. \textbf{Representation of an Ideal as the Least Common Multiple of Finitely Many Irreducible Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{\S~3. \textbf{Equality of the Number of Components in Two Different Decompositions into Irreducible Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{\S~4. \textbf{\protect\Example{78}Primary Ideals. Uniqueness of the Associated \protect\Example{77}Prime Ideals in Two Different Decompositions into Irreducible Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{\S~5. \textbf{Representation of an Ideal as the Least Common Multiple of Greatest Primary Ideals. Uniqueness of the Associated Prime Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{\S~6. \textbf{Unique Representation of an Ideal as the Least Common Multiple of Relatively-Prime Irreducible Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{\S~7. \textbf{Uniqueness of the Isolated Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{\S~8. \textbf{Unique Representation of an Ideal as a Product of Coprime-Irreducible Ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{\S~9. \textbf{Extension of the Investigation to Modules. Equality of the Number of Components in Decompositions into Irreducible Modules.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{\S~10. \textbf{Special Case of the Polynomial Domain.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{\S~11. \textbf{Examples from Number Theory and from the Theory of Differential Expressions.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{\S~12. \textbf{Example from Elementary-Divisor Theory.}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}Introduction.}\end{center}\nopagebreak[4]
The content of the present paper is the \emph{transfer of the decomposition theorems for the rational integers, respectively of the ideals in algebraic number fields, to ideals in arbitrary integral domains, and more generally ring domains}. To \NFolio{19}{25}understand this transfer, let us first state the decomposition theorems for the rational integers in a form somewhat different from the usual formulation.

If in
\[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\]
one regards the prime-power factors $q_i$ as the components of the decomposition, then these components have the following characteristic properties:

1. They are \emph{pairwise coprime}; but no $q$ can be represented as a product of pairwise coprime numbers, so that in this sense irreducibility holds. From the pairwise coprimeness it further follows that the product $q_1\cdots q_\sigma$ is equal to the least common multiple $[q_1\cdots q_\sigma]$.

2. Any two of the components, $q_i$ and $q_k$, are \emph{relatively prime}; that is, if $b\cdot q_i$ is divisible by $q_k$, then $b$ is divisible by $q_k$. In this sense too irreducibility holds.

3. Every $q$ is \emph{primary}; that is, if a product $b\cdot c$ is divisible by $q$, but $b$ is not divisible, then a power\footnote{If this power is always the first, then one is, as is well known, dealing with prime numbers.} of $c$ is divisible. The representation is moreover one by \emph{greatest primary components}, since the product of two distinct $q$ is no longer primary. Also with respect to decomposition into greatest primary components the $q$ are irreducible.

4. Every $q$ is \emph{irreducible} in the sense that it cannot be represented as the least common multiple of two proper divisors.

The connection of these primary numbers $q$ with the prime numbers $p$ consists in this: to each $q$ there exists one, and apart from sign only one, $p$ which is a \protect\Example{99}divisor of $q$ and a power of which is divisible by $q$: the associated prime number. If $p^\varrho$ is the lowest power of this kind -- $\varrho$ the exponent of $q$ -- then here, in particular, $p^\varrho$ is equal to $q$. The uniqueness theorem may now be stated as follows:

\emph{For two different decompositions of a rational integer into the irreducible, greatest \protect\Example{79}primary components $q$, the number of components, the associated prime numbers (up to sign), and the exponents coincide. Since $p^\varrho=q$, it follows from this also that the $q$ themselves coincide (up to sign).}

The indeterminacy arising from the sign is, as is well known, removed when one considers, instead of the numbers, the ideals derived from them (all numbers \NFolio{19}{26}divisible by $a$); then the formulation holds in exactly the same way for the unique decomposition of the ideals of finite algebraic number fields into powers of prime ideals.

In what follows (\S~1), the basis will be a general ring domain satisfying only the \emph{finiteness condition} that each ideal of the domain possess a finite ideal basis. Without such a finiteness condition, irreducible and prime ideals need not exist at all, as is shown by the domain of all algebraic integers, in which there is no decomposition into prime ideals.

It turns out that -- corresponding to the four characteristic properties of the components $q$ -- in general \emph{four separate decompositions exist, which arise from one another by successive subdivision}. The decomposition into coprime-irreducible ideals is a product representation; the other three decompositions are reduced (\S~2) representations as least common multiples. The connection between a primary ideal -- the irreducible ideals too are primary -- and the associated prime ideal also persists: to every primary ideal $\ideal Q$ there is uniquely determined an associated prime ideal $\ideal P$ which is a divisor of $\ideal Q$ and a power of which is divisible by $\ideal Q$. If $\ideal P^\varrho$ is the lowest such power -- $\varrho$ the exponent of $\ideal Q$ -- then here $\ideal P^\varrho$ need not coincide with $\ideal Q$. The uniqueness theorem is expressed as follows:

\emph{Decompositions 1 and 2 are unique; in two different decompositions 3 or 4 the number of components and the associated prime ideals coincide}\footnote{Presumably, beyond this, the exponents also coincide, and still more generally corresponding components are isomorphic.}\emph{; the isolated ideals occurring among the components (\S~7) are uniquely determined.}

For the proof of the decomposition theorems, the finiteness condition first yields the ``theorem on the finite chain'', first stated by Dedekind for finite number modules; from it the representation 4 of each ideal as the least common multiple of finitely many irreducible ideals is derived. By transforming the concept of reducibility of a component, one obtains from this the fundamental uniqueness theorem for decomposition 4 into irreducible ideals. By combining finitely many components at a time one rises to the remaining decompositions, whose uniqueness theorems then follow from the uniqueness theorem 4.

Finally it is shown (\S~9) that the representation by finitely many irreducible components \NFolio{19}{27}still holds under weaker hypotheses; commutativity of the ring domain is not required, and it is enough to consider, in place of an ideal, a \protect\Example{66}module with respect to the domain. In this more general case the \emph{equality of the number of components} in two different decompositions still holds, whereas the notions prime and primary are tied to commutativity and to the ideal concept; by contrast, the notion coprime remains valid for ideals in noncommutative domains.

The simplest ring domain for which the four separate decompositions actually occur is the domain of all polynomials in $n$ variables with arbitrary complex coefficients. Here each decomposition admits an irrational interpretation in terms of the behavior of algebraic varieties, and the uniqueness theorem for the associated prime ideals corresponds to the fundamental theorem of elimination theory on the unique decomposability of algebraic varieties into irreducible ones. Further examples are given by all finite integral domains made of polynomials (\S~10). But even the simple domain of all even numbers, more generally of all numbers divisible by a fixed number, already gives an example of partially separated decompositions (\S~11). An example of ideal theory in noncommutative domains is provided by elementary-divisor theory (\S~12), where unique decomposition into irreducible ideals, respectively classes, holds. These irreducible classes completely characterize the irreducible constituents of the elementary divisors, and may perhaps be viewed as their equivalent for domains in which the usual elementary-divisor theory fails.

On the existing literature the following is to be said. The decomposition into greatest primary ideals for the polynomial domain with arbitrary complex, respectively integral, coefficients was given by Lasker, and in individual points further developed by Macaulay.\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), p. 20, Theorems VII and XIII. -- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), p. 66.} Both rely on elimination theory, and hence use the fact that a polynomial can be represented uniquely as a product of irreducible polynomials. In fact the decomposition theorems for ideals are independent of this prerequisite, as ideal theory in algebraic number fields suggests and as the present paper shows. The primary ideal is also defined by Lasker and Macaulay on the basis of concepts from elimination theory.

The decomposition into irreducible \NFolio{19}{28}ideals and the decomposition into relatively-prime irreducible ideals do not seem to have been noticed in the literature even for the polynomial domain; only in Macaulay is there a remark on the uniqueness of isolated primary ideals.

The decomposition into coprime-irreducible ideals was given for the polynomial domain by Schmeidler,\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), p. 29.} using elimination theory for the proof of finiteness. There, however, the uniqueness theorem is stated only for classes of ideals, not for the ideals themselves. This latter uniqueness theorem appears in a joint paper,\footnote{E. Noether--W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), p. 1.} where ideals in noncommutative polynomial domains are involved. Only the finite ideal basis is used there; hence theorems and methods remain valid for general ring domains, and are sharpened in the present paper with respect to equality of number (\S~11). The present investigations are a strong generalization and further development of the conceptual formations underlying those two papers. The essential feature of the two papers is the passage from representation as a least common multiple to an additive decomposition of the system of residue classes. Here, for simplicity of presentation, we remain with the least common multiple; the additive decomposition is then matched by the transformation of the notion of reducibility into a property of the complement (\S~3). Yet by considerations essentially corresponding to those of the joint paper, all the theorems stated here can also be understood as additive decomposition theorems for the system of residue classes and certain partial systems. This system of residue classes forms a ring of the same generality as the ring originally taken as basis; indeed every ring may be regarded as the system of residue classes of the ideal corresponding to the totality of identical relations among the ring elements; or also of a partial system of these relations, if the remaining relations are assumed to be satisfied already in the domain.

This remark also gives the place of Fraenkel's papers.\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), p. 139. Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), p. 121.} Fraenkel considers additive decompositions of rings that are subjected to such restrictive conditions (existence of regular elements, division by these, decomposability condition) that, for the corresponding ideal, the four \NFolio{19}{29}decompositions coincide. Because of this coincidence, his finiteness condition, that the ideal should have only finitely many proper divisors -- from which he in part departs -- also means no stronger restriction than ours. Fraenkel's starting point is conditioned by the different, essentially algebraic, aims of his papers; by algebraic extension he then arrives at more general rings with less restrictive conditions.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{Ring Domain, Ideal, Finiteness Condition.}
\end{center}\nopagebreak[4]

\textbf{1.} The domain $\Sigma$ taken as basis is to be a (commutative) ring in the abstract definition;\footnote{The definition is taken from Fraenkel's habilitation thesis, omitting his restrictive conditions 6, I and II; for this the commutative law of addition had to be included. Thus these are the laws defining a field with the invertibility of multiplication omitted.} that is, $\Sigma$ consists of a system of elements $a,b,c,\ldots,f,g,h,\ldots$ in which a relation satisfying the usual conditions is defined as equality; and in which by two operations (modes of composition), addition and multiplication, from any two ring elements $a$ and $b$ a third is always uniquely obtained, respectively as sum $a+b$ and as product $a\cdot b$. The ring and the otherwise wholly arbitrary operations must satisfy the following laws:
\begin{enumerate}
\item \emph{The associative law of addition: $(a+b)+c=a+(b+c)$.}
\item \emph{The commutative law of addition: $a+b=b+a$.}
\item \emph{The associative law of multiplication: $(a\cdot b)\cdot c=a\cdot(b\cdot c)$.}
\item \emph{The commutative law of multiplication: $a\cdot b=b\cdot a$.}
\item \emph{The distributive law: $a\cdot(b+c)=a\cdot b+a\cdot c$.}
\item \emph{The law of unrestricted and unique subtraction.} There is in $\Sigma$ a single element $x$ satisfying the equation $a+x=b$. (One denotes $x=b-a$.)
\end{enumerate}
From these properties follows the existence of zero; but a ring need not possess a multiplicative identity; and the product of two elements can vanish without one of the factors vanishing. Rings for which, from the vanishing of a product, the vanishing of a factor always follows, and which in addition possess a multiplicative identity, will be called \emph{proper integral domains}. For the finite sum $a+a\ldots+a$ we introduce the usual abbreviated notation $na$, where the integers $n$ are to be regarded merely as abbreviating signs, not as ring elements, and are defined recursively by $a=1\cdot a$, $na+a=(n+1)a$.

\textbf{2.} By an ideal $\ideal M$\footnote{Ideals are denoted by capital Fraktur letters. $\ideal M$ is meant to recall the example of the ideal in polynomials usually called a ``module'' or form module. Incidentally, \S\S~1--3 use only the module property and not the ideal property; compare \S~9.} in $\Sigma$ is \NFolio{19}{30}meant a system of elements from $\Sigma$ satisfying the two conditions:
\begin{enumerate}
\item $\ideal M$ contains, together with $f$, also $a\cdot f$, where $a$ is an arbitrary element of $\Sigma$.
\item $\ideal M$ contains, together with $f$ and $g$, also the difference $f-g$; hence with $f$ also $nf$ for every integer $n$.
\end{enumerate}
If $f$ is an element of $\ideal M$, we express this as usual by $f\equiv0(\ideal M)$ and say that $f$ is divisible by $\ideal M$. If every element of $\ideal N$ is at the same time an element of $\ideal M$, and hence divisible by $\ideal M$, we say: $\ideal N$ is divisible by $\ideal M$; in symbols, $\ideal N\equiv0(\ideal M)$. $\ideal M$ is called a proper divisor of $\ideal N$ when it contains elements different from those of $\ideal N$, and hence is not conversely divisible by $\ideal N$. From $\ideal N\equiv0(\ideal M)$ and $\ideal M\equiv0(\ideal N)$ follows $\ideal N=\ideal M$.

The other familiar notions are also retained word for word. By the \protect\Example{40}greatest common divisor of two ideals $\ideal A$ and $\ideal B$ -- $\ideal D=(\ideal A,\ideal B)$ -- we mean the totality of elements that can be represented in the form $a+b$, where $a$ runs through all elements of $\ideal A$ and $b$ through all elements of $\ideal B$; $\ideal D$ is again an ideal. Likewise, the greatest common divisor of infinitely many ideals -- $\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$ -- is defined as the totality of elements $d$ representable as sums of elements from finitely many of the ideals at a time: $d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$; here too $\ideal D$ is again an ideal.

If, in particular, the ideal $\ideal M$ contains a finite number of elements $f_1,f_2,\ldots,f_\varrho$ such that
\[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{that is,}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\]
for every $f\equiv0(\ideal M)$, where the $a_i$ are quantities of the ring domain and the $n_i$ are integers, then $\ideal M$ is called a finite ideal; $f_1,
\ldots,f_\varrho$ an \protect\Example{45}ideal basis.

In what follows we take as basis only rings $\Sigma$ satisfying the finiteness condition: \emph{Every ideal in $\Sigma$ is finite, hence possesses an ideal basis.}

\textbf{3.} From the finiteness condition there follows directly the result on which all subsequent considerations rest.

\textbf{Theorem I (\protect\Example{93}theorem on the finite chain).}\footnote{First stated for number modules by Dedekind: Zahlentheorie, Suppl. XI, \S~172, Theorem VIII (4th ed.); our proof and the designation ``chain'' are taken from there. For ideals in polynomials, see Lasker, loc. cit., p. 56 (lemma). But in both cases the theorem finds only isolated application. Our applications rest throughout on the principle of choice.} \emph{Let $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ be a countably infinite system of ideals in $\Sigma$, each of which is divisible by the following one. Then from some finite index $n$ onward all ideals are identical, $\ideal M_n=\ideal M_{n+1}=\cdots$. In other words: if $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,
\ldots$ form a simply ordered chain of ideals such that every ideal is a proper divisor of the one immediately preceding it, then the chain breaks off after finitely many steps.}

Indeed, let $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ be \NFolio{19}{31}the greatest common divisor of the system, and let $f_1\ldots f_k$ be a basis of $\ideal D$, which always exists by the finiteness condition. From the divisibility assumption it follows that every element of $\ideal D$ is at the same time an element of one ideal of the chain; for from
\[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\]
one gets $g\equiv0(\ideal M_s)$ and hence $f\equiv0(\ideal M_s)$. The same holds when $f$ is a sum of several constituents. Hence there is a finite index $n$ such that
\[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\]
Since conversely $\ideal M_n\equiv0(\ideal D)$, we have $\ideal M_n=\ideal D$; and since further
\[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\]
we also have $\ideal M_{n+i}=\ideal D=\ideal M_n$ for every $i$, proving the theorem.

We note that conversely the existence of an ideal basis again follows from this theorem, so that the finiteness condition could also have been stated in this basis-free form.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{Representation of an Ideal as the Least Common Multiple of Finitely Many Irreducible Ideals.}
\end{center}\nopagebreak[4]

The \protect\Example{56}least common multiple $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$ of the ideals $\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ is defined as usual as the totality of the elements divisible by $\ideal B_1$, by $\ideal B_2$, $\ldots$, and by $\ideal B_k$; in symbols,
\[
 \text{from } f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{follows}\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k]),
\]
and conversely. The least common multiple is again an ideal; the ideals $\ideal B_i$ are also called the components of the decomposition.

\textbf{Definition I.} \emph{A representation $\ideal M=[\ideal B_1\cdots\ideal B_k]$ is called a reduced representation if no $\ideal B_i$ divides the least common multiple $\ideal A_i$ of the remaining ideals, and if no $\ideal B_i$ can be replaced by a proper divisor.\footnote{An example of a non-reduced representation is $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ for every exponent $\lambda\ge2$; the representation $[(x),(x^2,y)]$ corresponding to $\lambda=1$ is an associated reduced one. (This representation was given to me by K. Hentzelt, who was killed in the war, as the simplest example of a nonunique decomposition into primary ideals.)} If the conditions are satisfied only for the ideal $\ideal B_i$, the \NFolio{19}{32}representation is called reduced with respect to $\ideal B_i$. The least common multiple $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ is called the complement of $\ideal B_i$. Representations in which only the first condition is satisfied are called shortest representations.}

For representing an ideal as a least common multiple it therefore suffices to restrict to reduced representations, by the following result.

\textbf{Lemma I.} \emph{Every representation of an ideal as the least common multiple of finitely many ideals can be replaced, in at least one way, by a reduced representation; such a representation can in particular be attained by successive decomposition.}

Indeed, let $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ be an arbitrary representation of $\ideal M$. We omit, in order, those $\ideal B_i^*$ which divide the least common multiple of the ideals retained. Since the remaining ideals still yield $\ideal M$, in the resulting representation
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\]
the first condition is satisfied, hence it is a shortest representation; and this condition remains satisfied if any $\ideal B_i$ is replaced by a proper divisor. The second condition, however, is always attainable by the theorem on the finite chain (Theorem I). For if
\[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\]
where every $\ideal B_i^{(\nu)}$ is a proper divisor of the one immediately preceding, then by that theorem the chain $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ must terminate after finitely many steps; hence in the representation $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ the ideal $\ideal B_i^{(n)}$ can no longer be replaced by a proper divisor; and this holds a fortiori if $\ideal A_i$ is replaced by a proper divisor. Applying the procedure successively to each $\ideal B_i$, always forming the complement with the already reduced $\ideal B$, gives a reduced representation.\footnote{That such a representation is not uniquely defined by the given representation is shown by the previous example. For $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$, $\lambda\ge2$, besides $[(x),(x^2,y)]$ also $[(x),(x^2,\mu x+y)]$, for arbitrary $\mu$, is a reduced representation.}

In order to obtain such a representation successively, it remains to show that from the individual reduced representations
\[
 \ideal M=[\ideal B_1,\ideal C_1],\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\]
it follows that the resulting representation $\ideal M=[\ideal B_1\cdots\ideal B_l,\ideal C_l]$ is reduced. For this it suffices to show that from reduced representations
\[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho,\ideal C],\qquad \ideal C=[\ideal C_1,\ideal C_2]
\]
one obtains a reduced representation $\ideal M=[\ideal B_1\cdots\ideal B_\varrho,\ideal C_1,\ideal C_2]$. In fact, by hypothesis no $\ideal B$ \NFolio{19}{33}divides its complement; if this happened for a $\ideal C_i$, then, contrary to the hypothesis in the first representation, $\ideal C$ would be replaceable by a proper divisor, since by the second reduced representation $\ideal C_1$ and $\ideal C_2$ are proper divisors of $\ideal C$; so the representation is shortest. Moreover, by hypothesis no $\ideal B$ can be replaced by a proper divisor; if this were possible for a $\ideal C_i$, it would, contrary to the hypothesis, correspond to replacing $\ideal C$ by a proper divisor, since the representation for $\ideal C$ is reduced. Thus the lemma is proved.

\textbf{Definition II.} An ideal $\ideal M$ is called reducible if it can be represented as the least common multiple of two proper divisors; in the contrary case $\ideal M$ is called irreducible.

We now prove, by means of Theorem I on the finite chain and using reduced representations:

\textbf{Theorem II.} \emph{Every ideal is representable as the least common multiple of finitely many irreducible ideals.}\footnote{That such a representation is not unique in general is shown by the previous example: $(x^2,xy)=[(x),(x^2,\mu x+y)]$. The two components are irreducible for arbitrary $\mu$. Indeed, all divisors of $(x)$ are of the form $(x,g(y))$, where $g(y)$ denotes a polynomial in $y$; the least common multiple of any two therefore also has this form, hence is a proper divisor of $(x)$. The ideal $(x^2,\mu x+y)$ possesses only the single divisor $(x,y)$, and therefore is necessarily irreducible as well.}

For an arbitrary ideal $\ideal M$ is either irreducible; then $\ideal M=[\ideal M]$ is a representation of the kind required by Theorem II; or else $\ideal M=[\ideal B_1,\ideal C_1]$, where $\ideal B_1$ and $\ideal C_1$ are proper divisors of $\ideal M$, and the representation may, by Lemma I, be assumed reduced. For $\ideal C_1$ the same alternative holds: either it is irreducible, or there is a reduced representation $\ideal C_1=[\ideal B_2,\ideal C_2]$.

Continuing in this way, one obtains the series of reduced representations
\srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}}
In the chain $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$ each $\ideal C_i$ is a proper divisor of the one immediately preceding, and therefore the chain terminates after finitely many steps; there is an index $n$ such that $\ideal C_n$ is irreducible. By Lemma I, moreover, the representation $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ is reduced; $\ideal C_n$ therefore cannot divide its complement $\ideal A_n$, and in the representation $\ideal M=[\ideal A_n,\ideal C_n]$ the ideal $\ideal C_n$ cannot be replaced by a proper divisor. Replacing, if \NFolio{19}{34}necessary, $\ideal A_n$ by a proper divisor,\footnote{In fact the representation is also reduced with respect to $\ideal A_n$, as will be shown in \S~3 (Lemma IV) as the converse of Lemma I.} so that the representation becomes reduced, shows that every reducible ideal admits a reduced representation as the least common multiple of an irreducible ideal and a complementary ideal. In the series (1), therefore, all $\ideal B_i$ may be assumed irreducible without loss of generality; repeating the preceding argument gives the existence of an irreducible $\ideal C_n$, proving Theorem II.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{Equality of the Number of Components in Two Different Decompositions into Irreducible Ideals.}
\end{center}\nopagebreak[4]

To prove equality of number, the reducibility or irreducibility of an ideal must first be expressed in terms of properties of its complement, as follows.

\textbf{Theorem III.}\footnote{Theorem III corresponds to the passage from modules to residue groups in the works of Schmeidler and Noether--Schmeidler (cf. the Introduction). The residue group corresponds to $\ideal A$, and the subgroups into which the residue group is decomposed correspond to $\ideal N_1$ and $\ideal N_2$.} \emph{Let the shortest representation $\ideal M=[\ideal A,\ideal C]$ be reduced with respect to $\ideal C$. Then the necessary and sufficient condition for $\ideal C$ to be reducible is the existence of two ideals $\ideal N_1$ and $\ideal N_2$ that are proper divisors of $\ideal M$, such that}
\srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.}
\emph{It follows further: if conditions (2) are satisfied and $\ideal C$ is irreducible, then at least one $\ideal N_i$ is not a proper divisor of $\ideal M$; $\ideal N_i=\ideal M$.}

Let $\ideal C=[\ideal C_1,\ideal C_2]$, where $\ideal C_1,\ideal C_2$ are proper divisors of $\ideal C$. Then
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\]
Here the ideals $[\ideal A,\ideal C_i]$ are proper divisors of $\ideal M$, since otherwise $[\ideal A,\ideal C]$ would not be reduced with respect to $\ideal C$. Since divisibility by $\ideal A$ is also satisfied, condition (2) has been proved necessary. (The representation (2) is not reduced, since one $[\ideal A,\ideal C_i]$ can be replaced by $\ideal C_i$.)

Conversely, suppose (2) is satisfied. We form the ideals
\[
 \ideal C_1=(\ideal C,\ideal N_1),\qquad
 \ideal C_2=(\ideal C,\ideal N_2),\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\]
Then $\ideal C$ is divisible both by $\ideal C_1$ and by $\ideal C_2$, and hence also by their least common multiple $\ideal C^*$. To show that $\ideal C^*$ is divisible by $\ideal C$, let
\[
 f\equiv0(\ideal C^*);\quad f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2),
 \quad\text{or equivalently}\quad f=c+n_1;\quad f=\bar c+n_2,
\]
where $c,\bar c$ are elements of $\ideal C$ and $n_1,n_2$ are elements of $\ideal N_1,\ideal N_2$, respectively; in particular, $n_i$ is divisible by $\ideal A$. Thus the difference
\[
 g=c-\bar c=n_2-n_1
\]
is \NFolio{19}{35}divisible both by $\ideal C$ and by $\ideal A$, hence by $\ideal M$. Since $n_1=n_2+m$, moreover, $n_1$ (and similarly $n_2$) is divisible both by $\ideal N_1$ and by $\ideal N_2$, hence by $\ideal M$. Therefore
\[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\]
The ideals $\ideal C_1$ and $\ideal C_2$ are proper divisors of $\ideal C$; for if $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$, then $\ideal N_i$ would be divisible by $\ideal C$ and hence, because it is also divisible by $\ideal A$, would equal $\ideal M$, contrary to the hypothesis. Thus $\ideal C=[\ideal C_1,\ideal C_2]$ has been shown to be reducible; Theorem III is proved.

It may be noted that almost the same argument also proves the following.

\textbf{Lemma II.} \emph{If, in a shortest representation $\ideal M=[\ideal A,\ideal C]$, the ideal $\ideal C$ can be replaced by a proper divisor, then $\ideal C$ is reducible.}

Indeed, suppose
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\]
and put
\[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\]
Again $\ideal C$ is divisible by $\ideal C^*$. From $f\equiv0(\ideal C^*)$ it follows that
\[
 f=c_1=a+c.
\]
The difference $a=c_1-c$ is therefore divisible both by $\ideal A$ and by $\ideal C_1$, hence by $\ideal M$; thus $c_1=c+m$, $f\equiv0(\ideal C)$, and $\ideal C^*=\ideal C$. Since, by hypothesis, both $\ideal C_1$ and $(\ideal A,\ideal C)$ are proper divisors of $\ideal C$, the ideal $\ideal C=\ideal C^*$ has thereby been shown to be reducible.

An irreducible $\ideal C$ therefore cannot be replaced by a proper divisor.

Now let two different shortest representations of $\ideal M$ as the least common multiple of finitely many irreducible ideals be given:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\]
By the remark following Lemma II, these representations are at the same time reduced. We first prove:

\textbf{Lemma III.} \emph{For every complement $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$ there is an ideal $\ideal D_j$ such that $\ideal M=[\ideal A_i,\ideal D_j]$.}

Indeed, put $\ideal M=[\ideal D_1,\ideal C_1]$, $\ideal C_1=[\ideal D_2,\ideal C_{12}]$, and so on. Then
\[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\]
\NFolio{19}{36}Here, for $\ideal N_1=[\ideal A_i,\ideal D_1]$ and $\ideal N_2=[\ideal A_i,\ideal C_1]$, the conditions (2) of Theorem III are satisfied, since $\ideal M=[\ideal A_i,\ideal B_i]$ is reduced with respect to $\ideal B_i$ and the representation is a shortest one. Since $\ideal B_i$ was assumed irreducible, one $\ideal N_i$ must necessarily equal $\ideal M$.

If $\ideal N_1=\ideal M$, the lemma is proved. If $\ideal N_2=\ideal M$, then correspondingly
$\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$, where the same argument again shows that one component must equal $\ideal M$. Continuing in this way, either $\ideal M=[\ideal A_i,\ideal D_j]$ with $j<l$, or $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$; since $\ideal C_{1\ldots l-1}=\ideal D_l$, the lemma is proved.

It now follows that:

\textbf{Theorem IV.} \emph{In two different shortest representations of an ideal as the least common multiple of irreducible ideals, the number of components is the same.}

Indeed, the lemma gives, for $i=1$,
\[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 = [\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\]
Now consider the two decompositions
\[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\]
and repeat the preceding argument with respect to the complement $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ of $\ideal B_2$. This gives
\[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
          =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k],
\]
and, by continuing the procedure,
\[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\]
Since by hypothesis the representation $\ideal M=[\ideal D_1\cdots\ideal D_l]$ is a shortest one, so that no $\ideal D$ can be omitted, the distinct ideals among the $\ideal D_{j_i}$ must exhaust all the $\ideal D$; hence $k\ge l$. Interchanging the $\ideal B$ and $\ideal D$ throughout the lemma and the subsequent arguments gives correspondingly $l\ge k$, and therefore $k=l$, proving equality of number. It follows further that the ideals $\ideal D_{j_i}$ are all mutually distinct, since otherwise a shortest representation by the $\ideal D_{j_i}$ would have fewer than $k$ components; the notation may therefore be chosen so that $\ideal D_{j_i}=\ideal D_i$. For the same reason, all the intermediate representations $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ are shortest and hence, by the remark following Lemma II, reduced.

Equality of number yields a converse of Lemma I:

\textbf{Lemma IV.} \emph{If, in a reduced representation, the components are combined into groups and their least common multiples are formed, then the resulting representation is reduced. In other words: from a reduced representation}
\[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\]
\emph{it follows that $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ is also reduced, if $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$.}

First, $\ideal N_i$ cannot divide its complement $\ideal L_i$, since \NFolio{19}{37}this is true of none of its divisors $\ideal C_{ij}$; the representation is therefore a shortest one. To show that $\ideal N_i$ cannot be replaced by a proper divisor, decompose the $\ideal C$ into their irreducible ideals $\ideal B$,\footnote{This always means a shortest, and therefore reduced, representation by the $\ideal B$.} so that the representations, reduced by Lemma I, become
\[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\]
Now let $\ideal M=[\ideal N_i^*,\ideal L_i]$ be reduced with respect to $\ideal N_i^*$, and let $\ideal N_i^*$ be a proper divisor of $\ideal N_i$. By Lemma II,
\[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)],
\]
and this representation is necessarily reduced with respect to $\ideal N_i^*$, since otherwise $\ideal N_i^*$ could also be replaced in $\ideal M$ by a proper divisor. If necessary, also replace $(\ideal N_i,\ideal L_i)$ by a proper divisor so that a reduced representation of $\ideal N_i$ results. If the two components of $\ideal N_i$ are now decomposed into irreducible ideals, the number $\lambda_i$ of irreducible ideals of $\ideal N_i$ is the sum of the numbers belonging to the components; the number of irreducible ideals corresponding to the proper divisor $\ideal N_i^*$ is therefore necessarily smaller than $\lambda_i$. But then the decomposition of $\ideal M=[\ideal N_i^*,\ideal L_i]$ into irreducible ideals would also yield fewer than $\sum_i\lambda_i$ ideals, contradicting equality of number. As the special case $\sigma=2$, it follows further that the representation $\ideal M=[\ideal N_i,\ideal L_i]$ is also reduced with respect to the complement $\ideal L_i$.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{Primary Ideals. Uniqueness of the Associated Prime Ideals in Two Different Decompositions into Irreducible Ideals.}
\end{center}\nopagebreak[4]

What follows concerns the connection between primary and irreducible ideals.

\textbf{Definition III.} \emph{An ideal $\ideal Q$ is called primary if $a\cdot b\equiv0(\ideal Q)$ and $a\not\equiv0(\ideal Q)$ necessarily imply $b^\varkappa\equiv0(\ideal Q)$, where the exponent $\varkappa$ is finite.}

The definition may also be stated as follows: if a product $a\cdot b$ is divisible by $\ideal Q$, then either one factor is divisible by $\ideal Q$, or a power of each factor is. \emph{In particular, if $\varkappa$ is always equal to 1, the ideal is called a prime ideal.}

By virtue of the existence of bases, the definition of a \NFolio{19}{38}primary (respectively prime) ideal yields the following formulation, which involves only products of ideals\footnote{As usual, the product $\ideal A\cdot\ideal B$ of two ideals means the ideal consisting of all elements $a\cdot b$ and their finite sums.}:

\textbf{Definition IIIa.} \emph{An ideal $\ideal Q$ is called primary if $\ideal A\cdot\ideal B\equiv0(\ideal Q)$ and $\ideal A\not\equiv0(\ideal Q)$ necessarily imply $\ideal B^\lambda\equiv0(\ideal Q)$. If $\lambda$ is always equal to 1, the ideal is called a prime ideal. Thus, for a prime ideal $\ideal P$, $\ideal A\cdot\ideal B\equiv0(\ideal P)$ and $\ideal A\not\equiv0(\ideal P)$ always imply $\ideal B\equiv0(\ideal P)$.}

Indeed, since Definition III is contained in IIIa as the special case $\ideal A=(a)$, $\ideal B=(b)$, every ideal primary according to IIIa is also primary according to III. Conversely, let $\ideal Q$ be primary according to III and suppose the hypothesis of IIIa is satisfied: $\ideal A\cdot\ideal B\equiv0(\ideal Q)$. Then either $\ideal A\equiv0(\ideal Q)$, or there is at least one element $a\equiv0(\ideal A)$ such that $a\cdot\ideal B\equiv0(\ideal Q)$ and $a\not\equiv0(\ideal Q)$. If $b_1\ldots b_r$ is an ideal basis of $\ideal B$, then Definition III, since $a\cdot b_i\equiv0(\ideal Q)$, gives
\[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\]
Since
\(
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r,
\)
the product of any $\lambda=\varkappa_1+\cdots+\varkappa_r$ elements $b$ is therefore divisible by $\ideal Q$, proving that ideals primary according to III satisfy Definition IIIa. In the special case of prime ideals $\ideal P$, however, $a\cdot\ideal B\equiv0(\ideal P)$, and hence $a\cdot b\equiv0(\ideal P)$ for every $b\equiv0(\ideal B)$, together with $a\not\equiv0(\ideal P)$, imply $b\equiv0(\ideal P)$ and thus $\ideal B\equiv0(\ideal P)$. This proves the equivalence of the two definitions.

The connection between primary and prime ideals is established by observing that the totality $\ideal P$ of all elements $p$ having the property that some power of $p$ is divisible by $\ideal Q$ forms a prime ideal. First, it is clear that $\ideal P$ is an ideal, since, along with $p_1$ and $p_2$, the elements $ap_1$ and $(p_1-p_2)$ also have the stated property. By the same basis argument used in Definition IIIa, there is furthermore a number $\lambda$ such that $\ideal P^\lambda\equiv0(\ideal Q)$.

Now let
\[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P).
\]
Then, by the definition of $\ideal P$,
\[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q),
\]
and therefore, by the definition of $\ideal Q$,
\[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{and consequently}\qquad b\equiv0(\ideal P),
\]
which proves that $\ideal P$ is a prime ideal. The ideal $\ideal P$ is also characterized as the greatest common divisor of all ideals $\ideal B$ having the property that some power of $\ideal B$ is divisible by $\ideal Q$. For every such $\ideal B$ is divisible by $\ideal P$, and hence so is their greatest common divisor $\ideal D$. Conversely, $\ideal P$ itself is one of these ideals $\ideal B$, and hence is divisible by $\ideal D$, proving $\ideal P=\ideal D$. Thus $\ideal P$ is a prime \NFolio{19}{39}ideal that is a divisor of $\ideal Q$ and some power of which is divisible by $\ideal Q$; this property determines it uniquely. For from
\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q),
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\]
it follows that
\[
 \ideal P^\lambda\equiv0(\bar{\ideal P}),\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P),
\]
and hence, by the property of prime ideals,
\[
 \ideal P\equiv0(\bar{\ideal P}),\qquad
 \bar{\ideal P}\equiv0(\ideal P),\qquad
 \ideal P=\bar{\ideal P}.
\]
In summary, we have:

\textbf{Theorem V.} \emph{For every primary ideal $\ideal Q$ there exists one and only one prime ideal $\ideal P$ that is a divisor of $\ideal Q$ and some power of which is divisible by $\ideal Q$; $\ideal P$ will be called the ``associated prime ideal''.}\footnote{That the converse does not hold is shown by the example $\ideal M=(x^2,xy)$. The prime ideal $(x)$ satisfies all the conditions, but $\ideal M$ is not primary.} \emph{$\ideal P$ is characterized as the greatest common divisor of all ideals $\ideal B$ having the property that some power of $\ideal B$ is divisible by $\ideal Q$. If $\varrho$ is the least number such that $\ideal P^\varrho\equiv0(\ideal Q)$, then $\varrho$ will be called the exponent of $\ideal Q$.}\footnote{That in general $\ideal P^\varrho=\ideal Q$ need not hold, as it does in the domain of rational integers and in that of algebraic integers, is shown by the example $\ideal Q=(x^2,y)$; $\ideal P=(x,y)$; $\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$, but $\ideal Q\not\equiv0(\ideal P^2)$; thus $\ideal Q$ differs from $\ideal P^2$.}

We now prove, as the connection between primary and irreducible ideals:

\textbf{Theorem VI.} \emph{Every nonprimary ideal is reducible; in other words, every irreducible ideal is primary.}\footnote{That the converse does not hold here is shown, for example, by $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, where $\lambda\ge2$. Here $\ideal Q$ is primary but reducible. That $\ideal Q$ is primary follows from the fact that it contains all power products of degree $\lambda$ in $x,y$; thus, for every polynomial without a constant term, some power is divisible by $\ideal Q$. But if, in $a\cdot b\equiv0(\ideal Q)$, the polynomial $b$ contains a constant term---so that $b^\varkappa\not\equiv0(\ideal Q)$ for every $\varkappa$---then, since every homogeneous component of $a\cdot b$ is divisible by $\ideal Q$ because the basis polynomials of $\ideal Q$ are homogeneous, $a$ must be divisible by $\ideal Q$.}

Let $\ideal K$ be a nonprimary ideal, so that by Definition III there is at least one pair of elements $a,b$ such that
\srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{for every }\varkappa.}
We now form the two ideals
\[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\]
which by (3) are proper divisors of $\ideal K$ and for which, again by (3),
\srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).}
For the elements $f$ of the least common multiple $\ideal K_0=[\ideal L_0,\ideal N_0]$, the following alternative holds.

\emph{Either} from
\[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{i.e.}\qquad f\equiv a_1\cdot b\;(\ideal K)
\]
\NFolio{19}{40}there always follows a representation
\[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\]
then by (4), $f\equiv0(\ideal K)$, hence $\ideal K_0\equiv0(\ideal K)$, and, since also $\ideal K\equiv0(\ideal K_0)$, $\ideal K=\ideal K_0$, which shows that $\ideal K$ is reducible.

\emph{Or} there is at least one $f\equiv0(\ideal K_0)$ for which no such $l_0$ exists. With the $a_1$ belonging to this $f$, we then form
\[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\]
Then, since $a_1\cdot b\equiv0(\ideal L_0)$, (4) also gives
\srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);}
and $\ideal L_1$ is a proper divisor of $\ideal L_0$.

The same alternative holds for the elements $f$ of $\ideal K_1=[\ideal L_1,\ideal N_1]$.

\emph{Either} from
\[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\]
\[
 \text{i.e.}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{there always follows}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\]
and therefore by (4'), $\ideal K=\ideal K_1$.

\emph{Or} for at least one $f$ there is no such $l_1$, which leads to the formation of $\ideal L_2=(\ideal L_1,a_2)$ and $\ideal N_2=(\ideal K,b^{2^2})$, with $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$, where $\ideal L_2$ is a proper divisor of $\ideal L_1$. Continuing in this way, we define in general
\[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots,
\]
\[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\]
where the $a_i$ are defined by the existence of an $f$ such that
\[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\]
\[
 \text{i.e.}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{but}\qquad a_i\not\equiv0(\ideal L_{i-1}).
\]
It then follows in general that $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$, that $\ideal N_i$ is a proper divisor of $\ideal K$ by (3), and that $\ideal L_i$ is a proper divisor of $\ideal L_{i-1}$. By Theorem I on the finite chain, the chain of the $\ideal L$ must therefore terminate after finitely many steps, say with $\ideal L_n$. Thus, for every $f\equiv0(\ideal L_n)$ and $f\equiv0(\ideal N_n)$, one has $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}with $l_n\equiv0(\ideal L_n)$, and consequently the preceding argument gives $\ideal K=[\ideal L_n,\ideal N_n]$, which shows that $\ideal K$ is reducible.

The \emph{uniqueness of the associated prime ideals} follows from what has just been proved, as follows.

Let
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\]
be two shortest, hence reduced, representations of $\ideal M$ as the least common multiple of irreducible ideals, whose numbers of components agree by Theorem IV. By that theorem the intermediate representations occurring there (where, as noted there, the index $j_i=i$ may be put)
\[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\]
are also shortest representations. Hence
\[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i),
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\]
Since by Theorem VI the irreducible ideals $\ideal B_i$ and $\ideal D_i$ are primary, it follows that there are two numbers $\lambda_i$ and $\mu_i$ such that
\srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).}
Let $\ideal P_i$ and $\bar{\ideal P}_i$ denote the associated prime ideals of $\ideal B_i$ and $\ideal D_i$, respectively; thus $\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$ and $\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$. Then (5) gives
\[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i),
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\]
and hence, by the property of prime ideals,
\[
 \ideal P_i\equiv0(\bar{\ideal P}_i),
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i),
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\]
This proves:

\textbf{Theorem VII.} \emph{In two different shortest representations of an ideal as the least common multiple of irreducible ideals, the associated prime ideals agree; equal prime ideals may occur among them,\footnote{This is shown, for example, by the example in footnote 19: $(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, where $\lambda\ge2$. The two associated prime ideals here are $(x,y)$.} and occur equally often in every decomposition. Consequently, the ideals themselves can be paired in at least one way so that, in each pair, a power of one ideal $\ideal B_i$ is divisible by the assigned ideal $\ideal D_i$, \NFolio{19}{42}and conversely. Their numbers agree by Theorem IV.}\footnote{For the uniqueness of the ``isolated'' ideals among the irreducible ideals, cf. \S~7.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{Representation of an ideal as the least common multiple of greatest primary ideals. Uniqueness of the associated prime ideals.}
\end{center}\nopagebreak[4]

\textbf{Definition IV.} \emph{A shortest representation $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ will be called a least common multiple of greatest primary ideals if all $\ideal Q$ are primary, but the least common multiple of two $\ideal Q$ is no longer primary.}

That at least one such representation always exists follows from the representation of $\ideal M$ as a least common multiple of irreducible ideals. These ideals are primary; either there is already a representation by greatest primary ideals, or the least common multiple of some two ideals is again primary. Since the number of ideals has thereby decreased by one, repetition of the procedure leads after finitely many steps to the desired representation.

This representation is reduced by Lemma IV. Conversely, every reduced representation by greatest primary ideals arises in this way, as the decomposition of the $\ideal Q$ into irreducible ideals shows.

In order to derive here from Theorem VII a corresponding uniqueness theorem, the connection with the associated prime ideals has to be investigated.

\textbf{Theorem VIII.} \emph{If the primary ideals $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ all possess the same associated prime ideal $\ideal P$, then their least common multiple $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ is also primary and has $\ideal P$ as associated prime ideal. Conversely, if $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ is a reduced representation of the primary ideal $\ideal Q$, then all $\ideal N_i$ are primary and have, as associated prime ideal, the associated prime ideal $\ideal P$ of $\ideal Q$.}

For the proof of the first part, first observe that from $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$ for every $i$ it also follows that $\ideal P^\tau\equiv0(\ideal Q)$, where $\tau$ denotes the largest of the indices $\varrho_i$. Since $\ideal P$ is also a divisor of $\ideal Q$, $\ideal P$ is necessarily the associated prime ideal if $\ideal Q$ is primary. From
\[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);
 \qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{(for every }k)
\]
it follows that
\[
 \ideal B\not\equiv0(\ideal P),
 \quad\text{hence}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\quad\text{(for every }k),
\]
and consequently $\ideal A\equiv0(\ideal N_i)$; hence $\ideal A\equiv0(\ideal Q)$. Thus $\ideal Q$ is proved primary, and $\ideal P$ the associated prime ideal.

Conversely, let first
\[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\]
be a shortest representation of $\ideal Q$ by primary ideals $\ideal N_i$, and let $\ideal P_i$ denote the corresponding associated prime ideals. From
\[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q),\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\]
(because the representation is shortest) it follows that
\[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q),\qquad
 \text{or}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\]
Since $\ideal P_i$ is at \NFolio{19}{43}the same time a divisor of $\ideal Q$, $\ideal P_i$ therefore agrees, for every $i$, with the associated prime ideal $\ideal P$ of $\ideal Q$.

It remains to show that in every reduced representation $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ the $\ideal N_i$ are primary.\footnote{That the reduced representation is essential here is shown by the example of the non-reduced representation $\ideal Q=[x^2,xy,y^\lambda]=[(x^2,xy,y^2,yz),(x,y^\lambda)]$, where $\lambda\ge2$. Here $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ is not primary by what has just been proved; for the latter representation is a shortest one by primary ideals, but the associated prime ideals $(x,y)$ and $(x,y,z)$ are different. ($\ideal Q$ is primary by footnote 19.)} To this end, decompose the $\ideal N_i$ into their irreducible ideals $\ideal B$; in the resulting shortest representation $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$, every ideal is primary and, by what has just been proved, has $\ideal P$ as associated prime ideal. Then by the first part of the theorem proved above the same holds for each $\ideal N_i$, completing the proof of Theorem VIII.

\textbf{Addendum.} It also follows that a prime ideal is necessarily irreducible. For from the reduced representation $\ideal P=[\ideal N,\ideal L]$ one obtains by Theorem VIII $\ideal N\equiv0(\ideal P)$; hence, since $\ideal P\equiv0(\ideal N)$, also $\ideal P=\ideal N$, and similarly $\ideal P=\ideal L$. The irreducibility of $\ideal P$ also follows directly: for from $\ideal P=[\ideal N,\ideal L]$ follows $\ideal N\cdot\ideal L\equiv0(\ideal P)$, $\ideal N\not\equiv0(\ideal P)$, $\ideal L\not\equiv0(\ideal P)$, contrary to the defining property of a prime ideal.

Now let
\[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\]
be two reduced representations of $\ideal M$ as the least common multiple of greatest primary ideals. Decomposing the $\ideal Q$ into irreducible ideals $\ideal B$, and the $\bar{\ideal Q}$ correspondingly into irreducible ideals $\ideal D$, gives two reduced representations of $\ideal M$ as the least common multiple of irreducible ideals; by Theorem VII, both the number of components and the associated prime ideals coincide. By Theorem VIII, all irreducible ideals $\ideal B$ occurring for a fixed $\ideal Q_i$ have the same associated prime ideal $\ideal P_i$; whereas the $\ideal P_k$ associated to $\ideal Q_k$ is necessarily different from this, since otherwise, by Theorem VIII, there would be no representation by greatest primary ideals. Hence the number $\alpha$ of the $\ideal Q$ is equal to the number of different associated prime ideals $\ideal P$ of the $\ideal B$; these different $\ideal P$ \NFolio{19}{44}form the associated prime ideals of the $\ideal Q$. The same holds for the $\bar{\ideal Q}$ with respect to their decomposition into the $\ideal D$. Theorem VII therefore gives equality of number for the $\ideal Q$ and $\bar{\ideal Q}$, and agreement of their associated prime ideals. At the same time it is seen that the grouping of the irreducible ideals into greatest primary ideals described at the beginning of the paragraph consists in combining all, and only those, with the same associated prime ideal. Theorem VIII further shows the irreducibility property of the greatest primary ideals: they admit no reduced representation as the least common multiple of greatest primary ideals.

In summary:

\textbf{Theorem IX.} \emph{In two reduced representations of an ideal as the least common multiple of greatest primary ideals, the number of components and the associated prime ideals, all of which are distinct from each other, coincide. In other words, to each $\ideal Q$ there can be assigned one and only one $\bar{\ideal Q}$ such that a power of $\ideal Q$ is divisible by $\bar{\ideal Q}$, and conversely.}\footnote{An example of different representations is the one given in footnote 12 for Theorem II: $(x^2,xy)=[(x),(x^2,\mu x+y)]$ for arbitrary $\mu$. Since the associated prime ideals $\ideal P_1=(x)$ and $\ideal P_2=(x,y)$ are distinct, these are greatest primary ideals. -- For the uniqueness of the ``isolated'' greatest primary ideals, compare \S~7.} \emph{The $\ideal Q$ and $\bar{\ideal Q}$ have the irreducibility property with respect to decomposition into greatest primary ideals.}

\textbf{Addendum.} It should be noted that Theorem IX remains essentially valid if one assumes only a shortest representation instead of a reduced one. If, say,
\(
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
\)
is reduced with respect to $\ideal Q_i^*$, and $\ideal Q_i^*$ is a proper divisor of $\ideal Q_i$, while $\ideal L_i$ is the complement of $\ideal Q_i$, then by Lemma IV
\(
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)],
\)
and this representation is reduced with respect to $\ideal Q_i^*$. By Theorem VIII -- replacing $(\ideal L_i,\ideal Q_i)$ by a proper divisor if necessary when applying the theorem -- $\ideal Q_i^*$ is therefore primary and has the same associated prime ideal $\ideal P_i$ as $\ideal Q_i$. Continuing the procedure shows that to every such representation there can be assigned a reduced representation by greatest primary ideals in such a way that the number of components and the associated prime ideals coincide. Thus even for shortest representations it holds that in two different representations the number of components and the associated prime ideals coincide.

The associated, mutually distinct prime ideals thereby uniquely defined will be called simply ``the associated prime ideals of $\ideal M$.''

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{Unique representation of an ideal as the least common multiple of relatively-prime irreducible ideals.}
\end{center}\nopagebreak[4]

\textbf{Definition V.} \emph{An ideal $\ideal R$ is called relatively prime to $\ideal S$ if $\ideal T\cdot\ideal R\equiv0(\ideal S)$ necessarily implies $\ideal T\equiv0(\ideal S)$. If both $\ideal R$ is relatively prime to $\ideal S$ and $\ideal S$ is relatively prime to $\ideal R$, then $\ideal R$ and $\ideal S$ are called mutually relatively prime.}\footnote{The condition of being relatively prime is not symmetric. For example, $\ideal R=(x^2,y)$ is relatively prime to $\ideal S=(x)$; but $\ideal S$ is not relatively prime to $\ideal R$, since $\ideal S^2\equiv0(\ideal R)$, whereas $\ideal T=\ideal S\not\equiv0(\ideal R)$.}

\emph{An ideal is called relatively-prime irreducible if it cannot be represented as the least common multiple of mutually relatively prime proper divisors.}

In particular, if instead of $\ideal T$ \NFolio{19}{45}one takes the greatest common divisor $\ideal T_0$ of all $\ideal T$ for which $\ideal T\cdot\ideal R\equiv0(\ideal S)$, then also $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ and $\ideal S\equiv0(\ideal T_0)$. Thus $\ideal T_0=\ideal S$ when $\ideal R$ is relatively prime to $\ideal S$; and $\ideal T_0$ is a proper divisor of $\ideal S$ when $\ideal R$ is not relatively prime to $\ideal S$.\footnote{The $\ideal T_0$ so defined agrees with Lasker's ``residual module''; and, in its extension to number modules in place of ideals, with Dedekind's ``quotient'' of two modules. Lasker, loc. cit., p. 49; Dedekind (Zahlentheorie), p. 504.}

The uniqueness proof rests on:

\textbf{Theorem X.} \emph{1. If $\ideal R$ is relatively prime to the ideals $\ideal S_1,
\ldots,\ideal S_\lambda$, then $\ideal R$ is also relatively prime to their least common multiple $\ideal S$.}

\emph{2. If the ideals $\ideal S_1,
\ldots,\ideal S_\lambda$ are relatively prime to $\ideal R$, then their least common multiple $\ideal S$ is also relatively prime to $\ideal R$.}

\emph{3. If $\ideal R$ is relatively prime to $\ideal S$ and $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ is a reduced representation for $\ideal S$, then $\ideal R$ is also relatively prime to each $\ideal S_i$.}

\emph{4. If $\ideal S$ is relatively prime to $\ideal R$, then every divisor $\ideal S_i$ of $\ideal S$ is also relatively prime to $\ideal R$.}

1. Since $\ideal T\cdot\ideal R\equiv0(\ideal S)$ necessarily gives $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$, the hypothesis gives $\ideal T\equiv0(\ideal S_i)$, and hence $\ideal T\equiv0(\ideal S)$.

2. Put
\[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda],\quad
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda.
\]
From $\ideal T\cdot\ideal S\equiv0(\ideal R)$ it follows that $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$; hence, by the hypothesis, $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$. It follows in turn that $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$, hence $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$, and finally $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$; hence $\ideal T\equiv0(\ideal R)$.

3. Let $\ideal C_i$ denote the complement of $\ideal S_i$. From $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$, together with $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$, it follows that $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$. If $\ideal T_0$ were a proper divisor of $\ideal S_i$, then, since $\ideal S=[\ideal S_i,\ideal C_i]$ is reduced, $[\ideal T_0,\ideal C_i]$ would be a proper divisor of $\ideal S$, contrary to the hypothesis.

4. From $\ideal T_0\ideal S_i\equiv0(\ideal R)$, where $\ideal T_0$ is a \NFolio{19}{46}proper divisor of $\ideal R$, it follows also that $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$; hence $\ideal T_0$ would be a proper divisor of $\ideal R$, contrary to the hypothesis.

Definition V shows in particular that every ideal is relatively prime to the unit ideal $\ideal O$ consisting of all elements of $\Sigma$;\footnote{$\ideal O$ plays the role of the unit only with respect to divisibility and least common multiple, not with respect to product formation. For instance, $\ideal O=(x)$ for the domain of all integral polynomials in $x$ without constant term; and $\ideal O=(2)$ for the domain of all even numbers.} the following theorems, however, apply only to ideals distinct from $\ideal O$.

From Theorem X one first obtains:

\textbf{Lemma V.} \emph{Every representation of an ideal as the least common multiple of mutually relatively prime ideals distinct from $\ideal O$ is reduced.}

Let
\[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,
\ideal L_i]
\]
be such a representation. By Theorem X, 2, $\ideal L_i$ is also relatively prime to $\ideal R_i$; hence $\ideal R_i$ cannot divide $\ideal L_i$, and the representation is shortest. For from $\ideal L_i\equiv0(\ideal R_i)$, with $\ideal L_i$ relatively prime to $\ideal R_i$, it would follow from $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$ that $\ideal O\equiv0(\ideal R_i)$, hence $\ideal R_i=\ideal O$, contrary to the hypothesis.

If now $\ideal R_i$ could be replaced by a proper divisor $\ideal R_i^*$, then by Lemma II $\ideal R_i$ would be reducible and
\[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,
\ideal L_i)].
\]
If necessary, replace $(\ideal R_i,
\ideal L_i)$ by a proper divisor $(\ideal R_i,
\ideal L_i)^*$ and likewise replace $\ideal R_i^*$ by a proper divisor so that a reduced representation of $\ideal R_i$ is obtained. Then Theorem X, 3 shows that $\ideal L_i$ is also relatively prime to $(\ideal R_i,
\ideal L_i)^*$, and this ideal is distinct from $\ideal O$ because the representation is shortest. But $(\ideal R_i,\ideal L_i)^*$ divides $(\ideal R_i,\ideal L_i)$, which in turn divides $\ideal L_i$, giving the contradiction.

Theorem X further gives the following theorem, which mediates the connection with the associated prime ideals.

\textbf{Theorem XI.} \emph{If $\ideal R$ is relatively prime to $\ideal S$ and $\ideal S$ is distinct from $\ideal O$, then no associated prime ideal of $\ideal R$\footnote{The associated prime ideals of $\ideal R$ were defined at the end of \S~5.} is divisible by an associated prime ideal of $\ideal S$. Conversely, if no such divisibility holds, then $\ideal R$ is relatively prime to $\ideal S$, and of course $\ideal S$ is distinct from $\ideal O$.}

Let
\[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],
 \qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\]
be reduced representations of $\ideal R$ and $\ideal S$ by greatest primary ideals, and let $\ideal P_1,
\ldots,\ideal P_\alpha$ and $\ideal P_1^*,
\ldots,\ideal P_\beta^*$ be their associated prime ideals. We prove the assertion in the form: if some $\ideal P$ is divisible by some $\ideal P^*$, then $\ideal R$ cannot be relatively prime to $\ideal S$, and conversely.

Suppose then that $\ideal P_\mu\equiv0(\ideal P_\nu^*)$, and consequently also $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$. By the definition of $\ideal P_\nu^*$ this gives $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$, hence also $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$. Let $\ideal R^\tau$ be the lowest power of $\ideal R$ divisible by $\ideal Q_\nu^*$. If $\tau=1$, then $\ideal R$ is divisible by $\ideal Q_\nu^*$; but since $\ideal S\ne\ideal O$, $\ideal R$ is not relatively prime to $\ideal Q_\nu^*$. If $\tau\ge2$, then $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$ while $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$, so again $\ideal R$ is not relatively prime to $\ideal Q_\nu^*$;\footnote{$\ideal R^0$ is not defined, because $\Sigma$ need not contain a multiplicative identity; hence the case $\tau=1$ had to be dealt with first. The case $\tau=0$ is also excluded, if $\Sigma$ has a multiplicative identity, by the hypothesis on $\ideal S$.} in both cases Theorem X, 3 then implies that $\ideal R$ is not relatively prime to $\ideal S$.

Conversely, if $\ideal R$ is \NFolio{19}{47}not relatively prime to $\ideal S$, then by Theorem X, 1 it is not relatively prime to at least one $\ideal Q_\nu^*$. Thus
\[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*),
 \qquad
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\]
and since $\ideal Q_\nu^*$ is primary,
\[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{hence also}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\]
For the associated prime ideals this implies
\[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*),
\]
and therefore, by the property of prime ideals, $\ideal P_\nu^*$ divides at least one of the $\ideal P$. This proves Theorem XI.

Theorems X and XI now give the existence\footnote{The existence of the decomposition can also be proved directly, in exact analogy with the proof in \S~2 of the existence of a decomposition into finitely many irreducible ideals.} and uniqueness of decomposition into relatively-prime irreducible ideals as follows.

Let $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ be a reduced (or at least shortest) representation of $\ideal M$ by greatest primary ideals, and let $\ideal P_1,
\ldots,\ideal P_\alpha$ be the associated prime ideals. We collect the $\ideal P$ into groups so that no ideal of one group is divisible by an ideal of a different group, while a single group cannot be split into two subgroups both having this property.

To construct such a grouping, note that by definition an individual group $G$ must contain, together with each ideal $\ideal P$, all its divisors and multiples (the latter are ideals divisible by $\ideal P$) occurring among $\ideal P_1,\ldots,\ideal P_\alpha$. Let $\ideal P^{(i_1)}$ denote all multiples of $\ideal P$, $\ideal P_{j_1}^{(i_1)}$ all divisors of $\ideal P^{(i_1)}$, $\ideal P_{j_1}^{(i_1i_2)}$ all multiples of $\ideal P_{j_1}^{(i_1)}$, and so on; in general, let $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ denote all multiples of $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, and $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ all divisors of $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$. Since only finitely many ideals $\ideal P$ are involved altogether, the procedure must terminate after finitely many steps, that is, must cease to produce an ideal different from all preceding ones. The totality of ideals $\ideal P$ so obtained does indeed form a group $G$ with the required properties.

For by definition $G$ contains, together with each $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, all multiples $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$, and, together with each $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$, all divisors $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$. These include all divisors of $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, while the multiples of $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ are themselves again among the $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$. Thus the ideals not contained in $G$ can be neither divisors nor \NFolio{19}{48}multiples of those contained in $G$.

The group $G$ also satisfies the irreducibility condition. For if a division into two subgroups $G^{(1)}$ and $G^{(2)}$ were possible, and $G^{(1)}$ contained, say, $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (respectively $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$), it would also contain all preceding ideals, since these are alternately multiples and divisors (respectively divisors and multiples), hence also $\ideal P$ and therefore the entire group $G$. Applying the same procedure to the ideals not contained in $G$ yields a grouping $G_1,\ldots,G_\sigma$ of all the $\ideal P$ with the required properties. Such a grouping is unique: for if $G'_1,\ldots,G'_\tau$ were a second grouping and $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (respectively $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$) were an element of $G'_i$, then by the preceding argument $G'_i$ would contain the entire group $G$ and hence, by the irreducibility property, would be identical with $G$.

Let $\ideal P_{i\mu}$, where $\mu$ runs from $1$ to $\lambda_i$, denote the ideals $\ideal P$ collected in a group $G_i$. Since the $\ideal P$ are all distinct, the primary ideals $\ideal Q_{i\mu}$ belonging to a shortest representation are uniquely determined. Put
\[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{then}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma].
\]
We show that this gives a decomposition of $\ideal M$ into relatively-prime irreducible ideals. First, it should be noted that Theorem XI remains applicable even if $\ideal R_i=[\ideal Q_{i_1}\cdots\ideal Q_{i\lambda_i}]$ is only a shortest representation, since by the addendum to Theorem IX the associated prime ideals are thereby already uniquely defined. Because no associated prime ideal $\ideal P_{i\mu}$ of $\ideal R_i$ is divisible by an associated prime ideal $\ideal P_{j\nu}$ of $\ideal R_j$, and conversely, Theorem XI shows that $\ideal R_i$ and $\ideal R_j$ are mutually relatively prime; and by Theorem XI each $\ideal R_i$ itself is relatively-prime irreducible on account of the irreducibility property of the group $G_i$, since in the case of reducibility only ideals distinct from $\ideal O$ come into consideration. By Lemma V the representation is moreover reduced, even if we originally started only from a shortest representation by the $\ideal Q$. Conversely, by Theorem XI every decomposition into relatively-prime irreducible ideals leads to the indicated grouping of the $\ideal P_{i\mu}$.

Now let
\[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\]
be a second representation of $\ideal M$ by relatively-prime irreducible ideals. It is reduced by Lemma V. Decomposing the $\bar{\ideal R}$ into greatest primary ideals shows that the associated prime ideals agree, and hence the groupings of these prime ideals, whose uniqueness was proved above, also agree. Thus $\tau=\sigma$, and the notation may be chosen so that $\ideal R_i$ and $\bar{\ideal R}_i$ \NFolio{19}{49}belong to the same group. If
\[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\]
is the representation by ideal and complement, then, since $\bar{\ideal R}_i$ is assigned to the same group as $\ideal R_i$, Theorem XI gives that $\ideal L_i$ is relatively prime to $\bar{\ideal R}_i$, and $\bar{\ideal L}_i$ is relatively prime to $\ideal R_i$. From
\[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\]
therefore follows
\[
 \ideal R_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i),
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\]
Thus:

\textbf{Theorem XII.} \emph{Every ideal can be represented uniquely as the least common multiple of finitely many mutually relatively prime and relatively-prime irreducible ideals.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{Uniqueness of the Isolated Ideals.}
\end{center}\nopagebreak[4]

\textbf{Definition VI.} \emph{If the shortest representation $\ideal M=[\ideal R,
\ideal L]$ is reduced with respect to $\ideal L$, then $\ideal R$ is called an isolated ideal if no associated prime ideal of $\ideal R$ divides an associated prime ideal of $\ideal L$; equivalently, if $\ideal L$ is relatively prime to $\ideal R$.}

Then the representation $\ideal M=[\ideal R,
\ideal L]$ satisfies the conditions of the representation $\ideal M=[\ideal R_i,
\ideal L_i]$ in Lemma V, and Lemma V proves:

\textbf{Lemma VI.} \emph{If $\ideal R$ is an isolated ideal of the shortest representation $\ideal M=[\ideal R,
\ideal L]$, reduced with respect to $\ideal L$, then the representation is also reduced with respect to $\ideal R$.}

Thus isolated ideals occur only in reduced representations. The associated prime ideals arising in the decompositions of $\ideal R$ and $\ideal L$ into irreducible ideals complement one another to the uniquely determined associated prime ideals arising in the corresponding decomposition of $\ideal M$. Hence no associated prime ideal belonging to the decomposition of $\ideal R$ into irreducible ideals divides any of the remaining associated prime ideals of $\ideal M$. Conversely, if this condition is satisfied and $\ideal R$ occurs in at least one representation $\ideal M=[\ideal R,
\ideal L]$ reduced with respect to $\ideal R$, and hence also in a reduced representation $\ideal M=[\ideal R,
\ideal L^*]$, then $\ideal R$ is isolated by Definition VI. This gives the following definition, independent of the particular complement $\ideal L$.

\textbf{Definition VIa.} \emph{$\ideal R$ is called an isolated ideal if the prime ideals belonging to its decomposition into irreducible ideals do not divide any of the other associated prime ideals belonging to the corresponding decomposition of $\ideal M$, and if $\ideal R$ occurs in at least one representation $\ideal M=[\ideal R,
\ideal L]$ reduced with respect to $\ideal R$.}\footnote{If one introduced ordinary associated prime ideals (end of \S~5), then one would have to add the special condition that those of $\ideal L$ are all distinct from those of $\ideal R$. With Definition VIa, the representation no longer has to be assumed reduced with respect to the complement.}

Suppose
\[
 \ideal M=[\ideal R,
\ideal L]=[\bar{\ideal R},
\bar{\ideal L}]
\]
are two representations of $\ideal M$ by isolated ideals $\ideal R$ and $\bar{\ideal R}$, with complements $\ideal L$ \NFolio{19}{50}and $\bar{\ideal L}$, such that the associated prime ideals of $\ideal R$ and $\bar{\ideal R}$ agree. Replace $\ideal L$ and $\bar{\ideal L}$ by divisors $\ideal L^*$ and $\bar{\ideal L}^{*}$ so that the representations become reduced. Then the associated prime ideals of $\ideal L^*$ and $\bar{\ideal L}^{*}$ also agree; by Theorem XI, $\ideal L^*$ is relatively prime to $\bar{\ideal R}$ and $\bar{\ideal L}^{*}$ is relatively prime to $\ideal R$. Since
\[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R}),
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R),
\]
we obtain
\[
 \ideal R\equiv0(\bar{\ideal R}),
 \qquad
 \bar{\ideal R}\equiv0(\ideal R),
 \qquad
 \ideal R=\bar{\ideal R}.
\]
Thus isolated ideals are uniquely determined by their associated prime ideals. This sharpens Theorems VII and IX on decompositions into irreducible, respectively greatest primary, ideals; by the addendum to Theorem IX it is enough to assume a shortest representation. In summary:

\textbf{Theorem XIII.} \emph{In every shortest representation of an ideal as the least common multiple of irreducible, respectively greatest primary, ideals, the isolated irreducible, respectively greatest primary, ideals are uniquely determined; the ambiguity concerns only the non-isolated irreducible, respectively greatest primary, ideals.}\footnote{For ideals in polynomial domains, this theorem was already stated without proof by Macaulay in the case of decomposition into greatest primary ideals; his definition of isolated and non-isolated (imbedded) primary ideals can be regarded as an irrational form of the one given below.} \emph{In general, isolated ideals are uniquely determined by their associated prime ideals.}

If in such a shortest representation by irreducible, respectively greatest primary, ideals the ideals $\ideal B_i$, respectively $\ideal Q_j$, are non-isolated, then by definition their complements $\ideal A_i$, respectively $\ideal L_j$, are divisible by $\ideal P_i$, respectively $\ideal P_j$. Hence
\[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{respectively} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\]
Conversely, if these relations hold, then $\ideal P_i$, respectively $\ideal P_j$, divides at least one associated prime ideal of the complement, and hence, by the addendum to Theorem IX, an associated prime ideal of the divisor $\ideal L_j^*$ of $\ideal L_j$ that supplies a representation reduced with respect to $\ideal L_j^*$. Thus $\ideal B_i$, respectively $\ideal Q_j$, is non-isolated. In \NFolio{19}{51}particular, irreducible ideals $\ideal B_i$ whose associated prime ideal occurs more than once in the decomposition of $\ideal M$ are always non-isolated. \emph{Non-isolated primary ideals are therefore also characterized by the fact that a power of every complement is divisible by them; isolated primary ideals by the fact that this cannot occur.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{Unique Representation of an Ideal as a Product of Coprime-Irreducible Ideals.}
\end{center}\nopagebreak[4]

If the underlying ring domain $\Sigma$ has a multiplicative identity, that is, an element $\varepsilon$ such that $\varepsilon\cdot a=a$ for every element of $\Sigma$,\footnote{Because multiplication is commutative, $\Sigma$ can of course have at most one multiplicative identity: for any two such identities $\varepsilon_1$ and $\varepsilon_2$, one has $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$.} then coprime ideals can be defined as follows.

\textbf{Definition VIII.} \emph{Two ideals $\ideal R$ and $\ideal S$ are called coprime if their greatest common divisor is the \protect\Example{16}unit ideal $\ideal O=(\varepsilon)$ consisting of all elements of $\Sigma$. An ideal is called coprime-irreducible if it cannot be represented as the least common multiple of pairwise coprime ideals.}

Note that two coprime ideals are always mutually relatively prime. By definition there are elements $r\equiv0(\ideal R)$ and $s\equiv0(\ideal S)$ with $\varepsilon=r+s$. From $\ideal T\cdot\ideal R\equiv0(\ideal S)$ it follows that $\ideal T\cdot r\equiv0(\ideal S)$, hence $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$; correspondingly, from $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ it follows that $\bar{\ideal T}\equiv0(\ideal R)$.\footnote{The converse is false: for example, $\ideal R=(x)$ and $\ideal S=(y)$ are mutually relatively prime, but not coprime.} Thus Lemma V implies that every representation by pairwise coprime ideals is also reduced.

The uniqueness proof rests on the analogue of Theorem X:

\textbf{Theorem XIV.} \emph{If $\ideal R$ is coprime to each of the ideals $\ideal S_1,
\ldots,\ideal S_\lambda$, then $\ideal R$ is also coprime to $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$. Conversely, if $\ideal R$ and $\ideal S$ are coprime, then $\ideal R$ is coprime to each $\ideal S_j$. If $\ideal R=[\ideal R_1\cdots\ideal R_\mu]$ and every $\ideal R_i$ is coprime to every $\ideal S_j$, then $\ideal R$ and $\ideal S$ are coprime; here too the converse holds.}

Indeed, if $\ideal R$ is coprime to every $\ideal S_j$, then there are elements $s_j$ such that
\[
 s_j\equiv0(\ideal S_j),
 \qquad
 s_j\equiv\varepsilon(\ideal R).
\]
Consequently
\[
 s_1s_2\cdots s_\lambda\equiv0(\ideal S),
 \qquad
 s_1s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,
\ideal S)=(\varepsilon).
\]
Since $(\ideal R,
\ideal S)$ is \NFolio{19}{52}divisible by each $(\ideal R,
\ideal S_j)$, the converse follows. Repeated application of the same argument gives the second part. For if $\ideal R_i$ is coprime to $\ideal S_1,
\ldots,\ideal S_\lambda$ for a fixed $i$, then $\ideal R_i$ is coprime to $\ideal S$; if this holds for every $i$, then, since coprimeness is mutual, $\ideal S$ is coprime to $\ideal R$. Conversely, coprimeness of $\ideal R$ and $\ideal S$ gives coprimeness of $\ideal S$ with $\ideal R_i$, and hence of $\ideal R_i$ with $\ideal S_j$.

The proof of existence and uniqueness\footnote{The existence of the decomposition can again be proved directly in analogy with \S~2; the uniqueness proof too can be carried out directly (compare what was said in the introduction about Schmeidler and Noether--Schmeidler). The proof given here also gives insight into the structure of coprime-irreducible ideals.} of the decomposition into coprime-irreducible ideals is, as in the corresponding proof for relatively-prime ideals, a matter of a unique grouping. Since, however, the relatively-prime irreducible ideals $\ideal R_1,
\ldots,\ideal R_\sigma$ of $\ideal M$ are uniquely defined by Theorem XII, it is unnecessary here to go back to the associated prime ideals.

We collect the uniquely defined relatively-prime irreducible ideals $\ideal R_1,
\ldots,\ideal R_\sigma$ of $\ideal M$ into groups so that \emph{every ideal of one group is coprime to every ideal of any different group, while a single group cannot be split into two subgroups such that every ideal of one subgroup is coprime to every ideal of the other subgroup}. Such a grouping is obtained as follows. By definition a group $G$ must contain, together with every ideal $\ideal R$, all ideals not coprime to $\ideal R$. Let these be $\ideal R_{i_1}$; let $\ideal R_{i_1i_2}$ be the ideals not coprime to these; in general let $\ideal R_{i_1\ldots i_\lambda}$ be not coprime to $\ideal R_{i_1\ldots i_{\lambda-1}}$. Since only finitely many ideals occur, this process terminates after finitely many steps, that is, it stops yielding ideals different from all preceding ones. The set of ideals so obtained forms a group $G$ with the desired properties: all ideals outside $G$ are, by construction, coprime to all ideals in $G$. If $G$ were split into two subgroups $G^{(1)}$ and $G^{(2)}$, and if $\ideal R_{i_1\ldots i_\lambda}$ belonged to $G^{(1)}$, then, because coprimeness is mutual, $G^{(1)}$ would also have to contain $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$, hence also $\ideal R$ and therefore the whole group $G$. This proves irreducibility. Repeating the construction with the remaining ideals gives a grouping $G_1,
\ldots,G_\tau$ of all $\ideal R$.

The \NFolio{19}{53}grouping is unique: if $G'_1,
\ldots,G'_{\tau'}$ is a second grouping and $\ideal R_{i_1\ldots i_\lambda}$ is an element of $G'_i$, then $G'_i$ contains $\ideal R$ and hence $G_1$, and, by the irreducibility condition, cannot contain elements different from $G_1$; therefore $G'_i=G_1$.

Let $\ideal T_i$ be the least common multiple of the ideals $\ideal R$ united in a group $G_i$. We show that
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\]
is a representation of $\ideal M$ by coprime-irreducible ideals. Decomposing the $\ideal T$ into the $\ideal R$ first shows that $[\ideal T_1\cdots\ideal T_\tau]$ really represents $\ideal M$. By Theorem XIV the $\ideal T$ are pairwise coprime, and each $\ideal T$ is coprime-irreducible. This proves the existence of such a representation.

For uniqueness, let $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ be a second representation of this type. Decomposing the $\bar{\ideal T}$ into relatively-prime irreducible ideals $\ideal R$, Theorem XIV shows that ideals $\ideal R$ occurring in different $\bar{\ideal T}$ are coprime to one another, hence also mutually relatively prime; therefore they agree with the uniquely defined relatively-prime irreducible ideals $\ideal R$ of $\ideal M$. The ideals $\bar{\ideal T}_i$ also induce, by Theorem XIV, a grouping $G'_i$ of the $\ideal R$ with the stated properties. Since this grouping is unique and each $\bar{\ideal T}_i$ is uniquely determined by the group $G'_i=G_i$, one has $\bar{\ideal T}_i=\ideal T_i$; uniqueness is proved.

For pairwise coprime ideals, the least common multiple is moreover equal to the product. For by Theorem XIV, if $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$, the complement $\ideal L_i$ is also coprime to $\ideal T_i$; hence there are elements
\[
 t_i\equiv0(\ideal T_i),
 \qquad
 l_i\equiv0(\ideal L_i),
 \qquad
 \varepsilon=t_i+l_i.
\]
From $f\equiv0(\ideal T_i)$ and $f\equiv0(\ideal L_i)$ it follows that
\[
 f=f\varepsilon=ft_i+fl_i,
 \qquad
 f\equiv0(\ideal L_i\ideal T_i).
\]
Conversely $\ideal L_i\ideal T_i$ is divisible by $[\ideal L_i,
\ideal T_i]$, whence $[\ideal L_i,
\ideal T_i]=\ideal L_i\ideal T_i$; continuing the procedure on $\ideal L_i$ gives
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\]
Therefore:

\textbf{Theorem XV.} \emph{Every ideal can be represented uniquely as a product of finitely many pairwise coprime and coprime-irreducible ideals.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{Extension of the investigation to modules. Equality of the number of components in decompositions into irreducible modules.}
\end{center}\nopagebreak[4]

We \NFolio{19}{54}now show that the content of the first three paragraphs, which concerns irreducible ideals and not primary and prime ideals, remains valid under weaker hypotheses. Those paragraphs do not use the commutative law of multiplication and refer only to the property of ideals of being modules. They therefore remain valid for modules with respect to non-commutative domains, which are now to be defined. The definition of modules is to be based on a double domain $(\Sigma,T)$ with the following properties.

\emph{$\Sigma$ is an abstractly defined non-commutative ring}; that is, $\Sigma$ is a system of elements $a,b,c,\ldots$ for which two modes of combination are defined, ring addition $(\#)$ and ring multiplication $(\times)$, satisfying the laws stated in \S~1, with the exception of the commutative law 4 for ring multiplication.

$T$ is a system of elements $\alpha,\beta,\gamma,\ldots$, for which, in connection with $\Sigma$, two combinations are likewise defined: addition, which from any two elements $\alpha,\beta$ produces a unique third element $\alpha+\beta$; and multiplication of an element $\alpha$ of $T$ by an element $c$ of $\Sigma$, which uniquely produces an element $c\cdot\alpha$ of $T$.\footnote{Thus here one is dealing with a ``right-sided'' multiplication, a ``right-sided'' domain $T$, and consequently with ``right-sided'' modules and ideals. If one were to base $T$ instead on a left-sided multiplication $\alpha\cdot c$, a corresponding theory of left-sided modules and ideals would result; $M$ would contain $\alpha\cdot c$ along with $\alpha$. The associative law would then have the form $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$.}

For these combinations the following laws hold:
\begin{enumerate}
\item The associative law of addition: $(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$.
\item The commutative law of addition: $\alpha+\beta=\beta+\alpha$.
\item The law of unrestricted and unique subtraction: there is in $T$ one and only one element $\xi$ satisfying the equation $\alpha+\xi=\beta$ (one writes $\xi=\beta-\alpha$).
\item The associative law of multiplication: $a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$.
\item The distributive law:
\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
From these conditions there follow, as is well known, the existence of the zero element and the validity of the distributive law also for the combination of subtraction and multiplication:
\[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta,
\]
where $(\dot{-})$ denotes subtraction in $\Sigma$. \emph{If $\Sigma$ contains a multiplicative identity $\varepsilon$, then $\varepsilon\cdot\alpha=\alpha$ is to hold for every element $\alpha$ of $T$.}

By a module $M$ in $(\Sigma,T)$ we \NFolio{19}{55}mean a system of elements of $T$ satisfying the two conditions:
\begin{enumerate}
\item \emph{Along with $\alpha$, $M$ contains $c\cdot\alpha$, where $c$ is any element of $\Sigma$.}
\item \emph{Along with $\alpha$ and $\beta$, $M$ contains the difference $\alpha-\beta$}; hence also $n\alpha$ for every integer $n$.\footnote{The integers are again to be understood as abbreviating symbols, not as ring elements.}
\end{enumerate}
By this definition, $T$ itself forms a module in $(\Sigma,T)$. If in particular the domain $T$ and the combinations established there coincide with the domain $\Sigma$ and the combinations valid there, then the module $M$ becomes a right ideal $\ideal M$ in $\Sigma$. If $\Sigma$ is also assumed commutative, the ordinary concept of ideal results, and is thus a special case of the concept of module.\footnote{The simplest example of a module is the module of integral linear forms: here $\Sigma$ consists of all rational integers and $T$ of all integral linear forms. A somewhat more general module arises when, in $\Sigma$ and $T$, one takes algebraic integers instead of rational integers, or for instance all even integers. If, instead of the linear forms, one considers each complex of coefficients as an element, then the combinations in $\Sigma$ and $T$ are in fact different. Ideals in non-commutative polynomial ring domains are the subject of the joint paper of Noether--Schmeidler. Ideals in other special non-commutative domains are treated in Hurwitz's lectures on the number theory of quaternions (Berlin, Springer 1919) and in the works of Du Pasquier cited there.}

For modules all definitions of \S~1 remain valid. Thus $\alpha\eqzero{M}$, respectively $N\eqzero{M}$, means that $\alpha$, respectively every element of $N$, is an element of $M$; in other words, $\alpha$, respectively $N$, is divisible by $M$. $M$ is a proper divisor of $N$ if $M$ contains elements different from those of $N$; from $N\eqzero{M}$ and $M\eqzero{N}$ follows $M=N$. The definitions of greatest common divisor and least common multiple likewise remain literally the same. If, in particular, the module $M$ contains a finite number of elements $\alpha_1\ldots\alpha_\varrho$ such that $M=(\alpha_1\ldots\alpha_\varrho)$, that is,
\[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\]
for every $\alpha\eqzero{M}$, where the $c_i$ are elements of $\Sigma$ and the $n_i$ are integers, then $M$ is called a \emph{finite module}, and $\alpha_1\ldots\alpha_\varrho$ a \emph{module basis}.

In what follows we assume, just as in \S~1, only those domains $(\Sigma,T)$ that satisfy the finiteness condition: every module in $(\Sigma,T)$ is finite, and hence has a module basis.

For such a domain $(\Sigma,T)$, Theorem I on finite chains holds also for modules, as the proof given there shows, and therefore all hypotheses for \S\S~2 and 3 are satisfied. Definition I and Lemma I on shortest and reduced representations carry over directly; likewise Theorem II on the representability of every module as the least common multiple of \NFolio{19}{56}finitely many irreducible modules, where Lemma II shows that every shortest representation of this kind is at the same time reduced. Theorem III also remains valid, expressing reducibility of a module through properties of its complement; from it follows Lemma III, and finally Theorem IV, which asserts equality of the number of components in two different shortest representations of a module as the least common multiple of irreducible modules. Theorem IV also gives Lemma IV as the converse of Lemma I on reduced representations.

\emph{Addendum.} The same argument shows that all these theorems and definitions remain valid if, for two-sided domains $T$, that is, domains which are both right- and left-sided, one everywhere understands by a module a two-sided module: one which, along with $\alpha$, also contains $c\cdot\alpha$ and $\alpha\cdot c$, and along with $\alpha$ and $\beta$ also contains $\alpha-\beta$.

While all these theorems rest only on the concept of divisibility and of least common multiple, the further uniqueness theorems rest essentially on the product concept and therefore do not admit a direct transfer. Thus the definition of a primary ideal and of a prime ideal cannot be transferred to modules, since the product of two elements of $T$ is not defined. The formally possible transfer to non-commutative rings loses its meaning, since here the existence of the associated prime ideal cannot be proved\footnote{For from $p_1^{\lambda_1}\eqzero{\ideal Q}$ and $p_2^{\lambda_2}\eqzero{\ideal Q}$ it does not follow here that $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$; likewise, from $(a\cdot b)^\lambda\eqzero{\ideal Q}$ it does not follow that $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$. Thus $\ideal P$ can be proved neither to be an ideal nor to have the property of a prime ideal. For two-sided ideals $\ideal P$ can indeed be proved to be an ideal, but not a prime ideal.} and the proof that an \protect\Example{54}irreducible ideal is primary also fails. These two facts form the basis of the following uniqueness theorems. By contrast, if the non-commutative ring has a multiplicative identity, coprime and coprime-irreducible ideals can be defined, and the arguments used in the proof of Theorem II show that every ideal can be represented as the least common multiple of finitely many pairwise coprime and coprime-irreducible ideals.\footnote{For special, ``completely reducible'' ideals, uniqueness theorems can be set up here too; compare the joint paper Noether--Schmeidler.}

Finally, we mention a sufficient criterion for the finiteness condition to hold in $(\Sigma,T)$: if $\Sigma$ contains a multiplicative identity and satisfies the finiteness condition, and if $T$ itself is a finite module in $(\Sigma,T)$, then every module in $(\Sigma,T)$ is finite.

Indeed, from the \NFolio{19}{57}existence of the multiplicative identity in $\Sigma$, for
\[
 \ideal M=(f_1,
\ldots f_\varrho);
 \qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\]
where the $\bar b_i$ are elements of $\Sigma$ and the $n_i$ are integers, there follows also a representation
\[
 f=b_1f_1+\cdots+b_\varrho f_\varrho
\]
with the $b_i$ in $\Sigma$. For since $f_i=\varepsilon f_i$, one has $n_if_i=n_i\varepsilon f_i$, and since $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ belongs to $\Sigma$, $b_i=\bar b_i+n_i\varepsilon$ is an element of $\Sigma$. The hypothesis on $T$ says that every element $\alpha$ of $T$ admits a representation
\[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\]
and hence
\[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\]
the second representation following from the first just as above because $\varepsilon\tau_i=\tau_i$.

As $\alpha$ runs through the elements of a module $M$ in $(\Sigma,T)$, the coefficients $a_k$ of $\tau_k$ run through an ideal $\ideal M_k$ of $\Sigma$; by the preceding, for every $a_k\eqzero{\ideal M_k}$ one has
\[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\]
Let $\alpha^{(i)}$ be an element of $M$ for which the coefficient of $\tau_k$ is $a_k^{(i)}$. Then $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ is an element belonging to $M$ which depends only on $\tau_1,
\ldots,\tau_{k-1}$. The procedure can be repeated for the totality of these elements, which no longer contain $\tau_k$ and which form a module $M'$, and the assertion is proved by finitely many repetitions.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{Special case of the polynomial domain.}
\end{center}\nopagebreak[4]

1. Let the underlying ring domain $\Sigma$ consist of all polynomials in $x_1,
\ldots,x_n$ with arbitrary complex coefficients. By Hilbert's basis theorem (Ann. 36) the finiteness condition holds for it. The issue is the relation of our theorems to the known theorems of elimination theory and module theory.

This relation is established by the following special case of a known theorem of Hilbert:\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), \S~3, p. 313.}

If $f$ vanishes for every finite system of values of $x_1,
\ldots,x_n$ that is a zero of all polynomials of a prime ideal $\ideal P$ (a zero of $\ideal P$), then $f$ is divisible by $\ideal P$. In other words, a prime ideal $\ideal P$ consists of the totality of polynomials which vanish at its zeros.\footnote{As Lasker showed [Math. Ann. 60 (1905), p. 607], this special case can also be proved directly for homogeneous forms; conversely, Hilbert's theorem follows again from it in the homogeneous and inhomogeneous cases. We can express that theorem as follows: if an ideal $\ideal R$ vanishes at all zeros of $\ideal M$, then a power of $\ideal R$ is divisible by $\ideal M$. This theorem, and also the special case, holds only if the range of values of the $x$ is algebraically closed; hence it cannot follow from our theorems alone, but must use the existence of roots, for example at the point where one uses that an ideal whose zeros consist only of $x_1=0,
\ldots,x_n=0$ contains all products of powers of the $x$ from some degree onwards. The remaining proof can be somewhat simplified in comparison with Lasker by using our theorems. For Lasker must also appeal to Hilbert's theorem to prove the decomposition of an ideal into greatest primary ideals.}

Thus, if a product $fg$ vanishes for all zeros of $\ideal P$, at least one factor vanishes; the zeros form an irreducible algebraic variety. Conversely, if this definition of irreducible variety is \NFolio{19}{58}adopted, then the totality of polynomials vanishing on an irreducible variety forms a prime ideal. Prime ideal and irreducible variety therefore correspond one-to-one. Since $\ideal Q\eqzero{\ideal P}$ and $\ideal P^\varrho\eqzero{\ideal Q}$, the zeros of a primary ideal coincide with those of its associated prime ideal.\footnote{Macaulay (compare the introduction) takes this property of a primary ideal, namely to possess an irreducible variety, as the definition; Lasker includes only the concept of the manifold of a variety in the definition and otherwise defines abstractly. The primary ideals vanishing only for $x_1=0,
\ldots,x_n=0$ occupy a special position for Lasker.} Therefore the representation of an ideal as the least common multiple of greatest primary ideals gives a resolution of all zeros of the ideal into irreducible varieties; and, as Lasker showed, the converse also holds. The proof of uniqueness of the associated prime ideals thus corresponds here to the fundamental theorem of elimination theory on the unique decomposability of an algebraic variety into irreducible varieties, and for special polynomial domains, where no unique product representation of the polynomials by irreducible polynomials of the domain and consequently no elimination theory exists, it can serve as an equivalent of that theorem of elimination theory.

The irreducible varieties corresponding to the isolated primary ideals are exactly those which occur in the ``minimal resolvent'';\footnote{Compare, for example, J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), p. 235.} for the zeros of every non-isolated greatest primary ideal are at the same time zeros of at least one isolated one, namely one whose associated prime ideal is divisible by that of the non-isolated ideal. The uniqueness of isolated primary ideals therefore gives, in the exponents, new invariant multiplicity numbers. The uniqueness theorems for the resolution of primary ideals into irreducible ones can likewise be regarded as supplements to elimination theory in the sense of \NFolio{19}{59}multiplicity.

After these remarks the different decompositions can be interpreted in terms of their behavior with respect to algebraic varieties. Pairwise coprime ideals correspond to varieties having no common zero; for mutually relatively prime ideals, no irreducible variety of one ideal is at the same time a common zero; the greatest primary ideals vanish only on irreducible varieties which are all distinct from one another; in the decomposition into irreducible ideals the same irreducible varieties may occur with multiplicity.

It should also be noted that, instead of the general polynomial domain, the domain of all homogeneous forms may also be taken as the basis; for one readily verifies that the general theorems remain valid for the combinations there in force, where addition is defined only for forms of the same degree.\footnote{That in the ambiguous case inhomogeneous decompositions can exist beside homogeneous ones is shown by the example $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$.}

A simplest example of the four different decompositions - for which the formulas follow below - is given, according to the preceding, by a line and two intersecting lines skew to it, one of the latter containing, with higher multiplicity, a point different from the point of intersection. The decomposition into coprime-irreducible ideals corresponds to the decomposition into the line and the variety skew to it; in the decomposition into relatively-prime irreducible ideals this variety splits into the two lines; the decomposition into greatest primary ideals corresponds to separating off the point of higher multiplicity, while the decomposition into irreducible ideals forces a resolution of that point.

Taking this point as the origin, the line passing through it as the $y$-axis, the line intersecting it parallel to the $x$-axis, and the line skew to it parallel to the $z$-axis, such a configuration is represented, for example, by the following \emph{irreducible ideals}\footnote{Of these, the first three are irreducible as prime ideals; $\ideal B_4$ because it has only the divisors $(x^2,y,z)$ and $(x,y,z)$; $\ideal B_5$ because every divisor contains the polynomial $xy$.}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
The \emph{associated prime ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
The \emph{greatest primary ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
The \emph{relatively-prime irreducible ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
The \emph{coprime-irreducible ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
This gives the \emph{total ideal}:
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
where & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
Here the ideals $\ideal B_1$, $\ideal B_2$, and $\ideal B_3$ \NFolio{19}{60}are isolated, and hence uniquely determined also in the decompositions into irreducible and greatest primary ideals. The ideals $\ideal B_4$ and $\ideal B_5$, respectively $\ideal Q_4$, are non-isolated; they are not uniquely determined, but can, for example, be replaced by
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z);\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z).
\)}\par
Likewise, $\ideal Q_4$ can be replaced by
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. Just as the general, and the integral, polynomial domains satisfy the finiteness condition, so does every finite integral domain of polynomials, by Hilbert's theorem on module bases;\footnote{Conversely, if a polynomial domain satisfies the finiteness condition and every polynomial has at least one representation in which the multipliers are of lower degree in $x$, then the domain is a finite integral domain.} the coefficients may be assigned to an arbitrary field. We give one more example, for the domain of all even polynomials, the simplest domain in which, because $x^2y^2=(xy)^2$, no unique product representation of the polynomials by irreducible polynomials of the domain exists. It is the same configuration as in the preceding example, now given by the irreducible ideals
\[
\begin{gathered}
 \ideal B_1=(x^2-1,xy,y^2,yz),\quad
 \ideal B_2=(y^2-1,xz,yz,z^2),\\
 \ideal B_3=(x^2,xy,xz,yz,z^2),\quad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2),\\
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\end{gathered}
\]
The associated prime ideals are
\[
 \ideal P_1=\ideal B_1,
 \quad \ideal P_2=\ideal B_2,
 \quad \ideal P_3=\ideal B_3,
 \quad \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\]
That $\ideal P_1$ is a prime ideal follows from the fact that every polynomial of the domain has the form
\(
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)
Thus if
\[
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2),
 \qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\]
\NFolio{19}{61}then from $f_1f_2\eqzero{\ideal P_1}$ one obtains the equations
\[
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0,
 \qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0,
\]
and hence $f_1\eqzero{\ideal P_1}$ or $f_2\eqzero{\ideal P_1}$. In exactly the same way one sees that $\ideal P_2$ is a prime ideal; $\ideal P_3$ is a prime ideal because every polynomial of the domain modulo $\ideal P_3$ is congruent to a polynomial in $y^2$; $\ideal P_4$ consists of all polynomials of the domain. Thus $\ideal B_1$, $\ideal B_2$, and $\ideal B_3$ are irreducible as prime ideals, while $\ideal B_4$ and $\ideal B_5$ each have only the single proper divisor $\ideal P_4$, and hence are necessarily irreducible.

From the irreducible ideals one obtains the greatest primary ideals
\[
\begin{gathered}
 \ideal Q_1=\ideal B_1,
 \quad \ideal Q_2=\ideal B_2,
 \quad \ideal Q_3=\ideal B_3,
 \quad \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2),
\end{gathered}
\]
the relatively-prime irreducible ideals
\[
 \ideal R_1=\ideal Q_1,
 \quad \ideal R_2=\ideal Q_2,
 \quad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\]
and the coprime-irreducible ideals
\[
 \ideal S_1=\ideal R_1,
 \quad \ideal S_2=[\ideal R_2,\ideal R_3]
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,
 (y^2-1)xy^3,xz,yz,z^2).
\]
As in the first example,
\[
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5],
 \qquad
 [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,
\overline{\ideal Q}_4],
\]
where
\[
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots),
 \qquad
 \ideal D_5=(x^2+\mu xy,\ldots),
 \qquad \lambda\mu\ne1,
\]
and
\(
 \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).
\)
The remaining irreducible, respectively greatest primary, ideals $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ are uniquely determined as isolated ideals.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{Examples from Number Theory and the Theory of Differential Expressions.}
\end{center}\nopagebreak[4]

1. Let the underlying domain $\Sigma$ consist of all even rational integers. Thus $\Sigma$ can be put in one-to-one correspondence with the domain of all rational integers, by assigning to each number $2a$ in $\Sigma$ the number $a$. It follows at once that every ideal in $\Sigma$ is a principal ideal $(2a)$, where in the basis representation $2c=n\cdot2a$ for every element $2c$ of the ideal, the odd integers $n$ are only abbreviations for finite sums.

The prime ideals of the domain are $\ideal P_0=\ideal O=(2)$ and $\ideal P=(2p)$, where $p$ denotes an odd prime number; every prime ideal is therefore divisible by $\ideal P_0$, but by no further prime ideal. The primary ideals are
\[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{and}\qquad
 \ideal Q_\varrho=(2p^\varrho).
\]
They are at the same time irreducible ideals, and by what was said about the prime ideals, two ideals belonging to different odd prime numbers are mutually relatively prime, but no $\ideal Q$ is relatively prime to any $\ideal Q_{\varrho_0}$.\footnote{Indeed, from $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ for odd $p_1\ne p_2$ one always obtains $2b\eqzero{2p_2^{\varrho_2}}$; but from $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ one obtains only $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$.} Thus the $\ideal Q_{\varrho_0}$ are the only non-isolated primary ideals. The unique decomposition of $a$ into prime powers corresponds to the unique representation of \NFolio{19}{62}the ideal $(2a)$ by greatest primary, at the same time irreducible, ideals:
\[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1},\ldots,(2p_\alpha)^{\varrho_\alpha}].
\]
Thus here, in contrast to the examples from the polynomial domain, even the non-isolated greatest primary ideals are uniquely determined. If $\varrho_0=0$ this is at the same time a representation by mutually relatively prime ideals, while if $\varrho_0>0$ the ideal is relatively-prime-irreducible.

Thus, while in the domain of all integers the four different decompositions coincide, here this happens only for the two decompositions into greatest primary and into irreducible ideals on the one hand, and, for $\varrho_0>0$, for coprime-irreducible (every ideal is coprime-irreducible, since the domain has no multiplicative identity) and relatively-prime-irreducible ideals on the other; for $\varrho_0=0$, however, the coprime-irreducible and relatively-prime-irreducible decompositions become different. At the same time one already obtains here an example in which one prime ideal can be divisible by another without being identical with it; more generally, one sees that product representation does not follow from divisibility. The latter fact - a consequence of the absence of a multiplicative identity in the domain - is also why no unique product representation of the numbers of the domain by irreducible numbers of the domain exists, even though every ideal is a principal ideal; the introduction of least common multiples therefore proves necessary. It should also be noted that the situation remains exactly the same if, instead of all even integers, one takes all integers divisible by a fixed prime number or power of a prime.

Irreducible and primary ideals also become different, however, if $\Sigma$ consists of all numbers divisible by a composite number $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$. Again every ideal is a principal ideal $(g\cdot a)$, and the prime ideals are again $\ideal P_0=\ideal O=(g)$ and $\ideal P=(g\cdot p)$, where $p$ is a prime different from the primes $\mathfrak p$ dividing $g$. But the irreducible ideals are $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$ and $\ideal B_\varrho=(g\cdot p^\varrho)$; the primary ideals are $\ideal Q_\varrho=\ideal B_\varrho$ and the ideals, different from the irreducible ones,
\[
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu}),
\]
where the $\ideal B_{\lambda_i}$ and $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ all have the same associated prime ideal $\ideal P_0=(g)$. Here too the decomposition into irreducible ideals is unique, and consequently so is the decomposition into greatest primary ideals; thus here again the non-isolated ideals are uniquely determined.

2. An example of a non-commutative ring domain is supplied by the ideal theory in non-commutative polynomial domains treated in the paper of Noether--Schmeidler. In particular one has ``completely reducible'' ideals, \NFolio{19}{63}that is, ideals for which the components of the decomposition are pairwise coprime and have no proper divisors; the components are therefore a fortiori irreducible. Thus, in addition to the isomorphism proved there, one obtains by \S~9 equality of the number of components in two different decompositions. For the decomposition of systems of partial or ordinary linear differential expressions, which arises as a special case of that paper, this gives a result which does not seem to have been noticed even in the known case of a single ordinary linear differential expression.

At the same time the system $T$ of all residue classes of a fixed ideal $\ideal M$, together with the non-commutative polynomial domain $\Sigma$, supplies a double domain $(\Sigma,T)$, where $T$ has the module property with respect to $\Sigma$. For the difference of two residue classes is again a residue class, and likewise the product of a residue class by an arbitrary polynomial; whereas the product of two residue classes does not exist (loc. cit., \S~3). Thus the systems of residue classes called ``subgroups'' there furnish examples of modules in double domains $(\Sigma,T)$, where the underlying ring domain $\Sigma$ is non-commutative.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{Example from Elementary-Divisor Theory.}
\end{center}\nopagebreak[4]

This is a conception of elementary divisor theory dictated by the general developments, but the theory itself is assumed as known.

Let $\Sigma$ be the domain of all integral matrices with $n^2$ elements, with addition and multiplication defined in the usual sense for matrices. Then $\Sigma$ is a non-commutative ring domain; the ideals are therefore in general one-sided, with two-sided ideals only as a special case.\footnote{The ideal theory of these domains is the subject of the works of Du Pasquier: Zahlentheorie der Tettarionen, dissertation, Zürich, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906); Zur Theorie der Tettarionenideale, ibid., 52 (1907). The content of the second paper is the proof that every ideal is a principal ideal.}

We first show that every ideal is principal. For this purpose, in the case of right ideals, to each matrix $A=(a_{ik})$ we \NFolio{19}{64}assign the module
\[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,
 \ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\]
of integral linear forms. Conversely, to this module there corresponds every matrix that supplies a basis of $\mathsf{A}$, hence, beside $A$, also $UA$, where $U$ is unimodular. More generally, to the product $PA$ there corresponds a module $\mathsf{B}$ which is a multiple of $\mathsf{A}$. A single linear form from $\mathsf{A}$ is given by such matrices $P$ as contain only one non-zero row.

Let now $A_1,A_2,\ldots,A_\nu,\ldots$ be all elements of an ideal $\ideal M$; let $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ be the modules assigned to them; let $\mathsf{A}$ be their greatest common divisor and $UA$ the most general matrix assigned to this module $\mathsf{A}$. To each single linear form in $\mathsf{A}$ there then corresponds, by the definition of greatest common divisor, a matrix $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$, where, as above, the $P$ have only one non-zero row. It follows that the matrix $A$ corresponding to a basis of $\mathsf{A}$ also admits such a representation, now with general $P$, and hence becomes an element of $\ideal M$. Since, furthermore, every module $\mathsf{A}_i$ is divisible by $\mathsf{A}$, every matrix $A_i$ is divisible by $A$; $A$, and in general $UA$, forms a basis of $\ideal M$. If one is dealing with left ideals, then correspondingly the columns of each matrix are to be regarded as the basis of a module; every ideal is a principal ideal, for which, beside $A$, also $AV$ is a basis, with $V$ an arbitrary unimodular matrix.

For the connection with elementary divisor theory, we now base the following on two-sided ideals; hence in particular $PAQ$ belongs to the ideal whenever $A$ does. By the preceding, the most general basis of such an ideal is $UAV$, where $U$ and $V$ are unimodular. The basis elements therefore exhaust a class of equivalent matrices,\footnote{The basis elements of one-sided ideals correspond to right or left classes.} and there is a one-to-one relation between ideal and class, hence also between ideal and the elementary divisor system $(a_1\mid a_2\mid\cdots\mid a_n)$ of the class, where the $a_i$ are, as is well known, non-negative integers, each dividing the following one. Thus the matrix of the class that occurs in the normal form determined by the elementary divisors may be regarded as a special basis of the ideal; divisibility of ideals, respectively of classes, implies divisibility of the elementary divisors, and conversely.

But Du Pasquier has shown, loc. cit. \S~11, that for every two-sided ideal the rank is $n$ and all elementary divisors agree. To be able to consider the case of general elementary divisors, we must therefore start not from the ideals but directly from the two-sided classes (which are likewise to be denoted by capital Fraktur letters). A class $\mathfrak A=UAV$ is \NFolio{19}{65}divisible by another class $\mathfrak B$ if $A=PBQ$.

In general: \emph{the least common multiple (the greatest common divisor) of two classes is obtained by forming the least common multiple (the greatest common divisor) of the corresponding elementary divisor systems}.\footnote{In the paper Zur Theorie der Moduln, Math. Ann. 52 (1899), p. 1, E. Steinitz defines the least common multiple (the greatest common divisor) of classes by the least common multiples and greatest common divisors of the elementary systems. Independently, the least common multiple of classes occurs as ``congruence composition'' in H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), p. 1.} For let
\[
 (a_1\mid a_2\mid\cdots\mid a_n),\quad
 (b_1\mid b_2\mid\cdots\mid b_n),\quad
 (c_1\mid c_2\mid\cdots\mid c_n),
\]
where $c_i=[a_i,b_i]$, be respectively the elementary divisor systems of $\mathfrak A$, $\mathfrak B$, and $\mathfrak C^*$, and let $\mathfrak C=[\mathfrak A,\mathfrak B]$. Then $\mathfrak C^*$ is divisible by $\mathfrak A$ and $\mathfrak B$, hence by $\mathfrak C$; conversely, the elementary divisors of $\mathfrak C$ are divisible by those of $\mathfrak C^*$, so $\mathfrak C$ is divisible by $\mathfrak C^*$ and therefore $\mathfrak C=\mathfrak C^*$. The proof for the greatest common divisor is obtained correspondingly.

The unique representation of the \protect\Example{17}elementary divisors $a_i$ as least common multiples of prime powers therefore corresponds to a representation of $\mathfrak A$ as the least common multiple of classes $\mathfrak Q$ whose elementary divisors are given by powers of one prime number, in symbols
\[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0),
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\]
If in particular the rank $\varrho$ is equal to $n$, then one has here a decomposition into coprime and coprime-irreducible classes which is unique despite the non-commutative domain.

The classes $\mathfrak Q$ can be further decomposed into classes corresponding to the elementary divisor systems
\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1}),\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots,\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\]
where in $\mathfrak B_\nu$ the number $1$ occurs $(\nu-1)$ times. If, for example, $r_1=r_2=\cdots=r_\mu=0$, then $\mathfrak B_1,
\ldots,\mathfrak B_\mu$ are equal to the unit class and are to be omitted from the decomposition; the same holds for $\mathfrak B_{\varrho+1}$ if $\varrho=n$. If, furthermore, say $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$, then $\mathfrak B_{\nu+1},
\ldots,\mathfrak B_{\nu+\lambda}$ are proper divisors of $\mathfrak B_\nu$, and are likewise to be discarded. Denote by $\mathfrak B_{i_1},
\ldots,\mathfrak B_{i_k}$ those that remain and now give a shortest representation. Then
\[
 \mathfrak Q=[\mathfrak B_{i_1},
\ldots,\mathfrak B_{i_k}]
\]
is the unique decomposition of $\mathfrak Q$ into irreducible classes. Indeed, suppose
\(
 \mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})
\)
can be represented as the least common multiple of
\[
 \mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})
 \quad\text{and}\quad
 \mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu}).
\]
Then in the elementary divisor systems of $\mathfrak C$ and $\mathfrak D$ the number $1$ must stand in the first $(\nu-1)$ places; in the $\nu$-th \NFolio{19}{66}place one of the exponents $s_1$ or $t_1$, say $s_1$, must become equal to $r_\nu$. But since
\(
 r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu,
\)
one obtains $\mathfrak C=\mathfrak B_\nu$, and $\mathfrak B_\nu$ is therefore irreducible.\footnote{The $\mathfrak B$ are still reducible into one-sided classes; here there is no longer a unique relation between elementary divisors and class, and hence no unique decomposition into irreducible one-sided classes. The following example, supplied to me by H. Brandt, shows this for decomposition into right-sided classes (where the classes are represented by a basis matrix, or by the corresponding module):
\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\]
Indeed, the modules $(\xi,p\eta)$, $(p\xi,\eta)$, and $(p\xi,(p-1)\xi+\eta)$ each have as their only proper divisor the module $(\xi,\eta)$, and are therefore irreducible and mutually distinct.} The same holds for $\mathfrak B_{\varrho+1}$, where $p$ is to be replaced by $0$. But, as the formation of the least common multiple shows, each of these irreducible classes gives a definite exponent and the place where this exponent first occurs in the elementary divisor system of $\mathfrak Q$, respectively $\mathfrak A$, while $\mathfrak B_{\varrho+1}$ gives the rank. Since these numbers are uniquely determined by the elementary divisor system of $\mathfrak Q$, respectively $\mathfrak A$, and since the relation between elementary divisors and class is one-to-one, the decomposition of $\mathfrak Q$, and likewise of any class, into irreducible classes is unique.

In summary: \emph{Every two-sided class $\mathfrak A$ of integral matrices with bounded number of entries can be represented uniquely as the least common multiple of finitely many irreducible two-sided classes. Each irreducible class represents a fixed prime divisor of the elementary divisor system of $\mathfrak A$, an associated exponent, and the place where that exponent first occurs. The irreducible class corresponding to the divisor $0$ gives the rank of $\mathfrak A$.}

\begin{flushleft}
Erlangen, October 1920.
\end{flushleft}
\begin{center}
(Received 16. 10. 1920.)
\end{center}

\PaperStart{20}{1922}{An Algebraic Criterion for Absolute Irreducibility}\NFolio{20}{26}

\setcounter{footnote}{0}
\section*{20. An Algebraic Criterion for Absolute Irreducibility.}
\begin{center}
By\\[0.25em]
Emmy Noether in Göttingen.\\[0.6em]
Math. Ann. 85 (1922), pp.~26--33
\end{center}

A polynomial---with coefficients in an arbitrary abstractly defined field---is called \emph{\protect\Example{1}absolutely irreducible} if it remains irreducible in the algebraically closed field to which the coefficient field can be extended\srcfnmark{1)}.\srcfntext{1)}{E. Steinitz showed in his ``Algebraische Theorie der Körper'' (J. f. M. \textbf{137} (1910), p.~167) that every field can be extended, in an essentially unique way, to an algebraically closed field, that is, to one in which every polynomial in \emph{one} variable decomposes into linear factors; he thereby gave the rational equivalent of the fundamental theorem of algebra.}\addtocounter{footnote}{1} In what follows I show that absolute irreducibility, in contrast to irreducibility with respect to a prescribed field, admits an \emph{algebraic} formulation; more precisely, the following theorem holds:

\emph{To every polynomial in $n\geqq2$ variables with indeterminate coefficients one can associate a polynomial with integer coefficients in these coefficients and in further indeterminates, the reducibility form, in such a way that for every particular polynomial of the same degree the necessary and sufficient condition for absolute irreducibility is the nonvanishing of the reducibility form.} In other words: \emph{For every particular system of coefficient values for which the reducibility form vanishes identically in the indeterminates and which entails no lowering of degree, the particular polynomial is reducible, and conversely.}

If, instead of polynomials, one considers homogeneous forms in one more variable, the degree condition is replaced by the simpler condition that the coefficient system not vanish identically.

As a direct consequence of the theorem one also obtains the following result, first stated by A. Ostrowski\srcfn{2)}{\emph{Zur arithmetischen Theorie der algebraischen Größen}. Gött. Nachr. 1919, p.~279 (lemma on p.~296).---For the case of fields consisting of ordinary numbers, Ostrowski, as I know, has also arrived at the main theorem above; he will shortly publish his investigations concerning it. That in my arrangement of the proof the main theorem holds for arbitrary abstractly defined fields rests on the fact that the reducibility form constructed for indeterminates has \emph{numerical coefficients independent of the particular underlying field}.}\addtocounter{footnote}{1}:

\emph{\leavevmode\NFolio{20}{27}Every absolutely irreducible polynomial with algebraic numbers as coefficients remains irreducible modulo every prime ideal of a finite algebraic number field $\frK$ containing the coefficient field, with the exception of at most a finite number of prime ideals of $\frK$. In particular, $\frK$ may also be the field of rational numbers.}

I intend to discuss elsewhere further applications to the theory of relatively integral functions\srcfn{3)}{D. Hilbert, \emph{Mathematische Probleme}. Gött. Nachr. 1900, p.~253, Problem 14.}\addtocounter{footnote}{1}.

1. We first show that \emph{every polynomial in $n\geqq2$ variables with indeterminate coefficients is absolutely irreducible}. Put
\srcnumdisplay{(1)}{%
\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
}
where the $A$ and $B$ denote indeterminates and the $C(A,B)$ are bilinear combinations of the $A$ and $B$ with integer coefficients. The quotients $D=C(A,B)/C_{0\ldots0}(A,B)$ are therefore rational functions of the quotients $A/A_{0\ldots0}$ and $B/B_{0\ldots0}$; but the number of these functions is greater than the number of their arguments, for the respective numbers are
$\binom{l+m+n}{n}-1$, $\binom{l+n}{n}-1$, and $\binom{m+n}{n}-1$, and
\[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad\text{for } n\geqq2,\ l>0,\ m>0.
\]
Thus there exists at least \emph{one} algebraic relation among the $D(A,B)$, and consequently also among the $C(A,B)$:
\srcnumdisplay{(2)}{%
\varPhi(Z)\ne0\quad[\text{identically in }Z_{k_1\ldots k_n}],\
\varPhi(C(A,B))=0\quad[\text{identically in }A,B],
}
where $\varPhi$ denotes a polynomial with integer coefficients.

A polynomial having \emph{indeterminates $Z$} as coefficients,
\srcnumdisplay{(3)}{%
E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m),
}
is therefore necessarily \emph{absolutely irreducible} for $n\geqq2$\srcfnmark{4)}.\srcfntext{4)}{For, in the terminology of 2, the indeterminates $Z$ are not zeros of $\mathfrak P$.}\addtocounter{footnote}{1}

2. The totality of these polynomials $\varPhi(Z)$ which vanish identically in $A,B$ upon the substitution $Z=C(A,B)$ forms an \emph{ideal of polynomials}\srcfnmark{5)},\srcfntext{5)}{These totalities are usually called modules; in fact, however, the property characterizing them---that together with $\varPhi_1$ and $\varPhi_2$ they contain $\varPhi_1-\varPhi_2$, and together with $\varPhi$ they contain $\varPsi\cdot\varPhi$, where $\varPsi$ denotes an arbitrary polynomial with integer coefficients in $Z$---is the ideal property.}\addtocounter{footnote}{1} more precisely a \emph{prime ideal $\mathfrak P$}; for if a product $\varPhi_1\varPhi_2$ vanishes by virtue of the substitution, then at least one factor vanishes. Since (2) is satisfied identically in $A,B$, it \NFolio{20}{28}remains valid for every particular system of values $\mathsf{A},\mathsf{B}$, where $\mathsf{A},\mathsf{B}$, and consequently also $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$, denote elements of an arbitrary field. \emph{The coefficients $\mathsf{\Gamma}$ of every polynomial reducible in an extension field therefore satisfy the conditions $\varPhi(\mathsf{\Gamma})=0$}; they are zeros of $\mathfrak P$, or equivalently of the finitely many basis polynomials of $\mathfrak P$. It remains to \emph{prove the converse}.

For this purpose it should be noted that all relations among $A,B,C$ remain valid if, by introducing a new variable $y$, one transforms the polynomials (1) into \emph{homogeneous forms} $F(x,y)$, $G(x,y)$, $H(x,y)$ of degrees $l,m,l+m$. Thus coefficient systems $\mathsf{\Gamma}$ for which, for example, $F(x,y)$\srcfn{6)}{Polynomials and forms obtained by replacing the indeterminates in $F,G,\ldots,f,g,\ldots$ by particular systems of values will throughout be denoted by \emph{bars}: $\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$.}\addtocounter{footnote}{1} becomes a power of $y$ are also zeros of $\mathfrak P$; on passing to inhomogeneous polynomials, these correspond to a lowering of the degree of $\bar H(x)$ and not to a factorization. It will be shown that, apart from this lowering of degree, the converse always holds; in particular, for \emph{homogeneous forms the converse holds without exception} as soon as not all $\mathsf{\Gamma}$ vanish; in other words, \emph{every zero of $\mathfrak P$ is supplied by the parametric representation $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ with elements $\mathsf{A},\mathsf{B}$ of an extension field}\srcfnmark{7)}.\srcfntext{7)}{That ``in general'' the zeros of $\mathfrak P$ are supplied by the parametric representation follows from the property of the prime ideal $\mathfrak P$ of defining an irreducible algebraic variety. But, as is well known, this does not imply---as I originally overlooked, and as A. Ostrowski pointed out to me some time ago---that the parametric representation fails for no particular system of values. The proof given here is based on more elementary concepts.}\addtocounter{footnote}{1}

I establish this result by directly constructing finitely many functions $\varPhi(Z)$. By means of the Kronecker substitution
\[
x_\lambda=\xi^{d^{\,n-\lambda}}\text{\hyperlink{en-noeth-p20-fn8}{\textsuperscript{8)}}}
\]
I associate with the polynomials (1) polynomials in \emph{one} variable; I show that gaps occur in their exponents and, by forming the norm of the corresponding coefficients, obtain the functions $\varPhi(Z)$ and the desired criterion.

\srcfntext{8)}{\hypertarget{en-noeth-p20-fn8}{}\emph{Festschrift}, p.~11.}

\addtocounter{footnote}{1}

3. Put
\srcnumdisplay{(4)}{%
\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
}
Under \NFolio{20}{29}the Kronecker substitution, the polynomials $F,G,H$ in (1) correspond respectively to the polynomials
\srcnumdisplay{(5)}{%
\begin{aligned}
f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
}
This correspondence is, as is well known, \emph{one-to-one}: for all the \emph{(induced)} exponents occurring in (5), $k=0$ implies $k_1=0,\ldots,k_n=0$; and consequently $i+j=i'+j'$ implies
$i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$. Thus distinct products $\xi^i\xi^j$ can yield the same exponent $\xi^k$ only when the corresponding products
$x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ also yield the same exponent. Hence
\srcnumdisplay{(6)}{%
h(\xi)=f(\xi)g(\xi),
}
and conversely, from the satisfaction of a relation (6) in which no exponents other than the induced exponents occur in $f(\xi)$ and $g(\xi)$, there follows
\srcnumdisplay{(7)}{%
H(x)=F(x)G(x).
}
Moreover, \emph{gaps actually occur among the induced exponents in $f(\xi)$ and $g(\xi)$}. For the highest exponent of $f(\xi)$ is $l\cdot d^{n-1}$ and the second highest is $(l-1)d^{n-1}+d^{n-2}$; their difference is $d^{n-2}\cdot(d-1)>1$, since $d=l+m+1\geqq3$ and $n\geqq2$; the same holds for $g(\xi)$.

The relations (6) and (7), which hold for the indeterminates $A,B$, remain valid for every particular system of values $\mathsf{A},\mathsf{B}$. To preserve the degrees in doing so, I homogenize (6) and (7) by means of the variables $\eta$ and $y$. \emph{A homogeneous form $\bar{H}(x,y)$ therefore decomposes in an algebraic extension field if and only if the corresponding binary form $\bar{h}(\xi,\eta)$ can there be split into two factors in such a way that no exponents other than the induced exponents occur in the factors.}

4. To carry out the formation of the norm mentioned at the end of 2, let
\[
a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\]
denote new indeterminates. Put
\srcnumdisplay{(8)}{%
\begin{aligned}
\varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
    =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
\psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
    =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
\chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
    =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q};
\end{aligned}
}
thus $r,s,t$ are respectively the homogenized elementary symmetric functions, that is, the symmetric functions of the pairs $a,b$ which are linear in each individual pair and from \NFolio{20}{30}which all symmetric polynomials with integer coefficients that are homogeneous and of the same degree in every individual pair can be expressed as polynomials with integer coefficients---and in only one way.

With further indeterminates $u_{\mu\nu}$ I now form the linear form
\srcnumdisplay{(9)}{%
\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
}
where the summation extends over prescribed indices $\mu$ and $\nu$. The product of $\zeta(u)$ with all its mutually distinct conjugates, distinct also from $\zeta(u)$ itself, arising from permutation of the pairs $a,b$---the norm $N(\zeta(u))$ of $\zeta(u)$ with respect to the field of the $t(a,b)$, when $\zeta(u)$ is regarded as a function in the field of the $r_\mu(a,b)$ and $s_\nu(a,b)$---is then a symmetric polynomial in all the pairs $a,b$ with integer coefficients, homogeneous and of the same degree in every pair. By the preceding discussion it is therefore a uniquely determined polynomial with integer coefficients in the $t(a,b)$ and $u_{\mu\nu}$:
\srcnumdisplay{(10)}{%
N(\zeta(u,a,b))=T(t(a,b),u)\qquad[\text{identically in }a,b,u].
}
The same argument shows that
\[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[\text{identically in }a,b,u,z],
\]
where all the $T$ are polynomials with integer coefficients in $t$ and $u$. Both sides of this identity vanish for $z=\zeta(u)$; and, because the elementary symmetric functions $r(a,b)$ and $s(a,b)$ are algebraically independent, they do so identically in $r,s$ if one puts $t(a,b)$, according to (8), equal to the bilinear combination $w(r,s)$ of $r$ and $s$ with integer coefficients and regards $\zeta(u)$ as a function of $r$ and $s$. Thus
\srcnumdisplay{(11)}{%
\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[\text{identically in }r,s,u].\ \text{\srcfnmark{9)}}\end{gathered}
}
\srcfntext{9)}{When the summation in (9) is extended over all indices, (11) represents Kronecker's extension of Gauss's theorem, essentially in Kronecker's arrangement of the proof (\emph{Zur Theorie der Formen höherer Stufen}, Berliner Ber. 1883, Werke, vol.~2, p.~417).}
\addtocounter{footnote}{1}

The identities (10) and (11) remain valid for all particular systems of values $\alpha,\beta$ of $a,b$, respectively $\varrho,\sigma$ of $r,s$. If $\varrho,\sigma$ are chosen in particular so that all products $\varrho_\mu\sigma_\nu$ vanish---where $\mu,\nu$ denote the indices occurring in (9)---and hence $\zeta(u)$ vanishes under the substitution, then, on putting $w(\varrho,\sigma)=\tau$, (11) gives
\srcnumdisplay{(12)}{%
T(\tau,u)=0\qquad[\text{identically in }u].
}

Conversely, let $\tau_0,\ldots,\tau_{p+q}$ be \emph{systems of values, not all zero, for which (12) is satisfied}. Since in an algebraic extension field there exists a decomposition
\srcnumdisplay{(12)}{%
\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
}
in which $\alpha$ \NFolio{20}{31}and $\beta$ do not vanish simultaneously in any factor\srcfnmark{10)},\srcfntext{10)}{This (rational) ``fundamental theorem of algebra'' is the existence theorem on which the unrestricted validity of the converse stated at the end of 2 is based.}\addtocounter{footnote}{1} although some of the $\alpha$ or $\beta$ may vanish, we have $\tau=t(\alpha,\beta)$. Substitution of these values in (10) shows, by virtue of (12), that $\zeta(u,\alpha,\beta)$ or one of its conjugate factors vanishes identically in $u$. Thus, after a suitable numbering of $\alpha,\beta$, put $r(\alpha,\beta)=\varrho$ and $s(\alpha,\beta)=\sigma$. This means that $\bar\chi(\xi,\eta)$ \emph{admits at least one decomposition}
\srcnumdisplay{(13)}{%
\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
}
\emph{such that all products $\varrho_\mu\sigma_\nu$ occurring in $\zeta(u)$ vanish, but not all $\varrho$ or all $\sigma$ vanish.}

5. Let the degrees $p,q$ in (8) now be equal to $ld^{n-1}$ and $md^{n-1}$, that is, to the degrees of $f(\xi)$ and $g(\xi)$ in (5). Split the indices $\mu,\nu$ into $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$ as follows: $\mu^{(1)}$ runs through all exponents missing from $f(\xi)$, and $\nu^{(1)}$ through all exponents of $\xi$ in $\psi(\xi,\eta)$; correspondingly, $\nu^{(2)}$ runs through all exponents missing from $g(\xi)$, and $\mu^{(2)}$ through all exponents of $\xi$ in $\varphi(\xi,\eta)$. Further, let
\[
e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\]
denote the polynomial in one variable corresponding to the polynomial (3), and let
\[
S(Z,u)
\]
denote the polynomial with integer coefficients in $Z$ and $u$ obtained from $T(t,u)$---the uniquely determined right-hand side of (10), where the summation in (9) is extended over the indicated indices $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$---by replacing the $t$ by the coefficients $Z$ and the corresponding zero coefficients of $e(\xi)$.

If the $r,s$ are now replaced by the coefficients $A,B$ and the corresponding zero coefficients of $f(\xi)$ and $g(\xi)$, then $\zeta(u)$ \emph{vanishes} under this substitution for the indicated summation. Further, $t=w(r,s)$ goes over into the coefficients $C(A,B)$ and the corresponding zero coefficients of $h(\xi)$; hence $T(t,u)$ goes over into $S(C(A,B),u)$. The identity (11) therefore gives
\srcnumdisplay{(14)}{%
S(C(A,B),u)=0\qquad[\text{identically in }A,B,u].
}
Since (14) \NFolio{20}{32}remains valid for every particular system of values, the coefficients $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ of those particular $\bar H(x)$, or, more generally, $\bar H(x,y)$, which \emph{decompose into two factors in an extension field} satisfy the condition
\srcnumdisplay{(15)}{%
S(\mathsf{\Gamma},u)=0\qquad[\text{identically in }u].
}

Conversely, suppose that condition (15) is satisfied for the coefficients $\mathsf{\Gamma}$, not all zero, of a polynomial $\bar H(x)$, respectively a form $\bar H(x,y)$. By the preceding discussion this is equivalent to $T(\tau,u)=0$, where $\tau$ denotes all the coefficients of $\bar h(\xi,\eta)$. By (13) there consequently exists, in an extension field of the $\mathsf{\Gamma}$, a decomposition
\[
\bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\]
in which, by the choice of summation, no exponents other than the induced exponents occur in $\bar f$ and $\bar g$; consequently there is a relation
\[
\bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\]
As soon as neither factor becomes of degree zero for $y=1$, and hence in particular when the $\mathsf{\Gamma}$ entail no lowering of the degree of $\bar H(x)$, there follows the further relation
\[
\bar H(x)=\bar F(x)\cdot\bar G(x).
\]

\emph{Condition (15) is therefore necessary and sufficient for $\bar H(x,y)$, and, when a lowering of degree is excluded, also $\bar H(x)$, to decompose into two factors in an extension field.}

It also follows that $S(Z,u)$ cannot vanish identically in $Z$ and $u$, since it was shown in 1 that for $n\geqq2$ the polynomials with indeterminates as coefficients, and hence also the corresponding homogeneous forms in one more variable, are absolutely irreducible. Thus, with $U$ denoting power products of the $u$,
\[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\]
where by (14) the $\varPhi_\lambda(Z)$ are polynomials belonging to $\mathfrak P$. \emph{It has thereby been shown that $\mathfrak P$ has no zeros other than those given by the parametric representation $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$, where $\mathsf{A}$ and $\mathsf{B}$ belong to an algebraic extension field of the $\mathsf{\Gamma}$.} The converse stated at the end of 2 is thus proved.

6. \emph{The condition for absolute irreducibility} can now be formulated directly. One need only split the degree of $E(x)$ in (3), in all possible ways, into two positive summands $l+m$ and form the expression $S(Z,u)$ for each splitting. The product of these forms,
\srcnumdisplay{(16)}{%
R(Z,u)=\prod S(Z,u),
}
is then the \emph{reducibility form of $E(x)$}; \NFolio{20}{33}for, by the preceding argument, every factorization of $\bar E(x)$, respectively $\bar E(x,y)$, corresponds to the vanishing of one factor of (16), and conversely. This proves the \emph{main theorem stated in the introduction} and shows at the same time how the reducibility form can actually be constructed in finitely many steps.

7. The \emph{existence of the reducibility form} (16) immediately yields \emph{Ostrowski's theorem} mentioned in the introduction. Let
\[
\bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq v)
\]
be an absolutely irreducible polynomial whose coefficients $\mathsf{\Gamma}$ are algebraic integers; let $\frK$ denote a finite algebraic number field containing all the $\mathsf{\Gamma}$, and let $\mathfrak p$ be a prime ideal of $\frK$.

Then the reducibility form $R(Z,u)$ of $E(x)$, constructed for the exact degree of $\bar E(x)$, remains \emph{nonzero} after the substitution $Z=\mathsf{\Gamma}$; thus
\[
R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[\text{identically in }u].
\]
The ideal $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ is therefore divisible by only a \emph{finite number} of prime ideals of $\frK$. If $\mathfrak p$ is distinct from these finitely many prime ideals, then $R(\mathsf{\Gamma},u)$ does not vanish identically modulo $\mathfrak p$; and since the residue classes modulo $\mathfrak p$ again form a field, it follows that $\bar E(x)$ is \emph{irreducible modulo $\mathfrak p$}, more precisely absolutely irreducible. The same holds for $\bar E(x,y)$, so that no lowering of degree occurs modulo $\mathfrak p$ either.

If the coefficients of $\bar E(x)$ are algebraic fractions, $\mathfrak p$ must also be chosen distinct from the finitely many prime ideals dividing the common denominator $\varDelta$; modulo all the remaining prime ideals, $\bar E(x)$ may be replaced by $\varDelta\cdot\bar E(x)$, so that the preceding hypotheses are satisfied. This proves the theorem.

\begin{flushleft}
Erlangen, August 1921.
\end{flushleft}
\begin{center}
(Received 28 August 1921.)
\end{center}

\PaperStart{21}{1922}{Formal Calculus of Variations and Differential Invariants}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyclopedia of Mathematical Sciences III, 3 (1922), pp.~68--71 (in: R. Weitzenböck, \emph{Differential Invariants})
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. Formal Calculus of Variations and Differential Invariants.\footnote{This section is by E. Noether.}}

The construction of all differential invariants and the derivation of the principal theorems can be carried out most uniformly by the formal methods of the calculus of variations. This principle goes back to Riemann\textsuperscript{78)} and received its principal development in the theory of forms from Lipschitz\textsuperscript{73)}.

Begin with the variational problem belonging to a homogeneous form $f(dx)$---where
\[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\]
is assumed---namely,
\srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right).}
Integration by parts leads to the invariant system of equations
\[
2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\]
where the Lagrangian expressions $\psi_i$ are contragredient to the $dx$. Formally, this is seen most simply by defining the $\psi_i$ through the integral-free formal identity corresponding to integration by parts (Lagrange's central equation\footnote{For a particular $f$, this designation is due to Heun; cf. his article IV, 1 II, p.~447.})
\[
\delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
\qquad
\left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right),
\]
where both $f$ and $df_\delta$ are invariants and hence so is the right-hand side. In particular, for a quadratic form one obtains
\[
\delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
=-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\]
If $d$ is here replaced by the cogredient operator $(d+\lambda\delta)$ and powers of $\lambda$ are compared, the corresponding system of identities is obtained:
\srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu,\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu,\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.}
from which $\psi_\mu(d,\delta)$, and therefore in particular also $\psi_\mu(d,d)$ and $\psi_\mu(\delta,\delta)$, are seen to be contragredient vectors. From (141), $\psi_\mu(d,\delta)$ is calculated as
\[
\psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
\sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\]
and this gives the cogredient vector
\srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.}
The equations $p^\sigma(d,d)=0$ \NFolio{21}{69}evidently represent the equations of geodesic lines.

Knowledge of the cogredient vector $p^\sigma(d,\delta)$ leads directly to covariant differentiation (cf. No.~19). If, for example, $h(d,\delta)$ is a form in the two sets $dx$ and $\delta x$, then the expression
\srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)}
is itself an invariant, as a difference of invariants, and is constructed so that the second differentials cancel. Thus $h^{(1)}(dx,\delta x)$ is a form involving only first differentials: the covariant derivative of $h$. The same applies when $h$ contains several sets $d^{(1)}x,\ldots,d^{(\lambda)}x$.\footnote{Lipschitz, J. f. Math. 72 (1870), p.~17.}

Riemann's and Lipschitz's construction of the curvature form is based on the same principle. From $\delta^2f$ one passes to the ``normal form of the second variation''
\srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,}
which, being an aggregate of invariants, is itself again an invariant and in which, as a generalization of Lagrange's central equation, the third differentials have now been eliminated. The second differentials are eliminated, analogously to covariant differentiation, by forming the difference
\srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},}
which may also be written as\footnote{Lipschitz, J. f. Math. 82 (1876), \S~1.}
\srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}}
The rule for forming $K$ may also be expressed by saying that the second differentials in $\Omega$ are eliminated by setting $p(d,\delta)$ and $p(\delta,\delta)$---respectively, the right-hand sides of (141)---equal to zero. This is Riemann's definition of the curvature form (cf. No.~21). It must, however, be expressly noted---as (146) makes particularly clear---that this setting equal to zero may be performed only after \NFolio{21}{70}differentiation has taken place; Lipschitz's formal method avoids this difficulty. Correspondingly, the covariant derivative $h^{(1)}$ in (143) could also be defined by eliminating the second differentials from $\delta h$ through setting $p(d,\delta)\ldots$ equal to zero.

Successive formation of covariant derivatives from the curvature form gives a sequence of forms $[\Phi_4,\Phi_5,\ldots\text{ in Christoffel's notation}]$. According to Christoffel and Ricci, their projective invariants, together with $f$, exhaust the totality of the differential invariants of the quadratic form; and their equivalence under linear transformations, without any further integrability condition, expresses the equivalence of two quadratic differential forms (cf. No.~22). The underlying reason for this reduction theorem rests on the existence of the Riemannian normal coordinates arising from the variational problem (140) (cf. No.~20). These transform the geodesic lines passing through a point into straight lines and consequently transform linearly under an arbitrary transformation of the $x$. The construction of all invariants and the equivalence problem are thus reduced to the corresponding problem for the individual homogeneous components in the expansion of $f$ in normal coordinates, and one shows that these components are linear combinations of $f,\Phi_4,\Phi_5,\ldots$. For quadratic forms this is carried out in detail by Vermeil\textsuperscript{92)}, following a note by E. Noether\textsuperscript{93)}. According to that note, the theorems and methods remain valid when an arbitrary differential expression is taken as basis (cf. Nos.~22 and 23); this demonstrates the scope of the methods of the formal calculus of variations as compared with those of pure elimination theory.\footnote{For these remarks and further geometric interpretations, cf. the seminar lectures of F. Klein listed under ``Literature.''}

Levi-Civit\`a\textsuperscript{134)} interpreted the setting of $p(d,\delta)$ equal to zero geometrically as the ``parallel displacement of a vector'' (cf. also Hessenberg\textsuperscript{133)}). This concept, axiomatized by Weyl, is essentially restricted to quadratic forms, but admits a generalization of another kind. It is preserved under enlargement of the group (multiplication of the $g_{ik}$ by an arbitrary function), provided that a linear form is taken as basis in addition to the quadratic form. Then $p(d,\delta)$ is uniquely determined, and invariant constructions corresponding to those above can be carried out and geodesic coordinates defined; but $p(d,d)=0$ no longer arises from a variational problem.\footnote{H. Weyl, \emph{Pure Infinitesimal Geometry}, Math. Ztschr. 2 (1918), pp.~384--411, and \emph{Space, Time, Matter} (3rd and 4th eds.).} Questions concerning a reduction theorem \NFolio{21}{71}and equivalence have not yet been treated here in general; R. Weitzenböck has given a reduction theorem only for invariants of lowest order.\footnote{Wien. Ber. 129 (1920), pp.~683 and 697.}

Finally, mention should be made of the general ``invariant variational problems,'' that is, those in which the (simple or multiple) integral $J$ is invariant under some group in Lie's sense. Papers by Hamel\footnote{Math. Ann. 59 (1904), pp.~416--434; Ztschr. Math. Phys. 50 (1904), pp.~1--54.}, Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), p.~511, especially \S~9.}, Lorentz\footnote{Verslag der Amsterd. Akad., April, September 1916, October 1916, May 1917.}, Fokker\footnote{Ibid., January 1917.}, Weyl\footnote{Ann. d. Phys. (4) 54 (1917), p.~117, \S~2.}, and Klein\footnote{Gött. Nachr. 1917, pp.~469--482; ibid. 1918, pp.~171--189.} deal with particular cases of physical interest. E. Noether's general formulation\footnote{Gött. Nachr. 1918, pp.~235--257.} shows that invariance of $J$ under a $G_\varrho$ (a finite group with $\varrho$ essential parameters) corresponds to $\varrho$ linearly independent divergences; invariance under an infinite group involving $\varrho$ arbitrary functions and their derivatives through order $\sigma$ corresponds to $\varrho$ dependencies among the Lagrangian expressions and their derivatives through order $\sigma$. In both cases the converse holds. Since the Lagrangian expressions become (relative) invariants of the group, this also gives a process for generating invariants.

\begin{center}
(Completed in March 1921.)
\end{center}
\endgroup

\PaperStart{22}{1923}{K. Hentzelt, On the Theory of Polynomial Ideals and Resultants, edited by Emmy Noether}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923), pp.~53--79\\[0.9em]
{\Large\bfseries On the Theory of Polynomial Ideals and Resultants.}\\[1.0em]
By\\[0.45em]
Kurt Hentzelt \(\dagger\).\\[0.8em]
Edited by Emmy Noether in Göttingen\footnotemark.\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

In what follows the question is the \emph{general problem of elimination theory, namely to determine the common zeros of all polynomials of an ideal of polynomials}; or, what is identical with this, the zeros of any finite number of polynomials that form a basis of the ideal. At the same time a conceptual interpretation of the multiplicities that occur will emerge. The coefficients of the polynomials may be assigned to any field; the zeros then belong to the algebraically closed field derived from it. Moreover, the ideal may be assumed, without restriction of generality, to be transformed (§~3). Then the essential result is the following:

\emph{To every ideal $\mideal$ of polynomials one can assign a resultant form:}
\[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal},
\]
\footnotetext{Kurt Hentzelt has been missing near Dixmuiden since October 1914 and must be counted among the dead. The present article is a completely free reworking of the most essential part of his dissertation ``Zur Theorie der Formenmoduln und Resultanten,'' with which he received his doctorate under E. Fischer in Erlangen in the summer of 1914. This dissertation, composed entirely on the basis of his own ideas, is built up without gaps; but lemma follows lemma, all concepts are expressed by formulas with four and five indices, and the text is almost wholly absent, so that the greatest difficulties are presented to understanding. He did not himself get to the planned reworking. \par I present the work anew in a purely conceptual form, by which a great simplification is obtained of proofs whose fundamental ideas throughout go back to Hentzelt, and by which, as I hope, the beauty of the work becomes evident. -- The parts of the dissertation that -- for a given basis -- concern the question of forming the functions that occur by finitely many steps are to remain reserved for a separate publication. (E. N.)}
\emph{in such a way that $R_{\mideal}$ vanishes for all zeros of $\mideal$ and only for these. If $\nideal$ is a divisor of $\mideal$, and if the resultant forms $R_{\nideal}$ and $R_{\mideal}$ agree, then the ideals $\nideal$ and $\mideal$ also agree.}

The second part of the main theorem \NFolio{22}{54}shows that the resultant form supplies the zeros in characteristic multiplicity. This second part is analogous to the fact that two ideals of an algebraic number field, one of which is a divisor of the other, agree if and only if their \emph{norms} agree; the inner reason for the two theorems is also the same.

Namely, $\mideal$ may be conceived as a module of linear forms $\mathfrak M_{i-1}$, by regarding each polynomial as a linear form in the power products of $x_1\ldots x_{i-1}$ and adjoining $x_{i+1}\ldots x_n$ to the coefficient domain. The resultant factor $R^{(i)}$ then becomes equal to the \emph{norm} of the corresponding fundamental module (§~1) $\Gmod_{i-1}$ with respect to $\mathfrak M_{i-1}$; this also immediately gives an \emph{interpretation of the multiplicity -- product of degree and exponent of a factor of $R^{(i)}$ -- by the number of linearly independent residue classes}\footnote{These latter results show their true significance when the decomposition of ideals into primary ideals is brought in; the multiplicity corresponding to a primary ideal is then defined as the number of linearly independent residue classes of the complement modulo this ideal. This is to be taken up elsewhere. (E. N.)}, a fact that until now was known only in the special case in which the resultant can be defined for indeterminate coefficients\footnote{Cf. Macaulay, \emph{The algebraic theory of modular systems}, Cambridge Tracts 19 (Cambridge University Press, 1916), No. 67; also Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), pp. 20--116; p. 98. That in this case the resultant and the resultant form coincide is shown in the still unpublished theorems of Hentzelt mentioned under 1). (E. N.)}.

For the derivation of these results, §§~1 and 2 give theorems on modules of linear forms whose coefficients are rational integers or polynomials in one indeterminate. The connection with the ideals of polynomials introduced in §~3 is supplied by the isomorphism theorem of §~4. Section~5 gives the above-mentioned second part of the main theorem; §~7 gives the theorem on the zeros, preceded in §~6 by a general elimination theory. There, at the same time, when new indeterminates are introduced, the decomposition of the resolvent into linear forms in these indeterminates is proved; and thus, for the elimination given here, an unobjectionable proof is supplied for an assertion of Kronecker\footnote{The attempted proof in König, \emph{Algebraische Größen} (Leipzig 1903, Teubner), V, §~4 -- for Kronecker's elimination theory -- is known not to have succeeded. That even for the multiplicities introduced by König into Kronecker's elimination theory the second part of Hentzelt's main theorem does not hold is shown by Macaulay, loc. cit., p. 23; there it is further shown that Kronecker's elimination theory does not correspond to decomposition into primary ideals. (E. N.)}.

\section*{§ 1. Modules of Linear Forms.}

By integral quantities $a,b,c,\ldots$ in \NFolio{22}{55}the first two sections we shall mean rational integers or polynomials in one indeterminate with coefficients from an arbitrary, abstractly defined field $\mathsf{P}$; by linear forms $a(\xi),b(\xi),\ldots$ we shall mean such forms in finitely many indeterminates $\xi_1\ldots\xi_k$ with integral quantities as coefficients.

A \emph{module $\Amod$ of linear forms} is defined by the conditions: together with $a(\xi)$ and $b(\xi)$, $\Amod$ contains the difference $a(\xi)-b(\xi)$; together with $a(\xi)$ it contains $c\cdot a(\xi)$, where $c$ denotes an arbitrary integral quantity.

By the \emph{rank of $\Amod$} we mean, as usual, the maximal number of linearly independent linear forms from $\Amod$; by the $\lambda$-th \emph{determinantal divisor} $d_\lambda$ of $\Amod$, the greatest common divisor of all determinants of order $\lambda$ from $\Amod$ (that is, all determinants of order $\lambda$ formed from the coefficient matrix of any $\lambda$ linear forms from $\Amod$). If $\varrho$ is the rank of $\Amod$, so that $d_1,\ldots,d_\varrho$ are the non-zero determinantal divisors, then the \emph{elementary divisors} of $\Amod$ are defined by $e_1=d_1$, $e_2=d_2/d_1,\ldots,e_\varrho=d_\varrho/d_{\varrho-1}$, $e_{\varrho+i}=0$. It is known that $\Amod$ is a finite module having a module basis of exactly $\varrho$ linear forms $a_1(\xi),\ldots,a_\varrho(\xi)$, by which every linear form from $\Amod$ can be represented linearly, with integral quantities as coefficients: $\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$. If $A$ denotes the coefficient matrix of these linear forms, then the determinantal and elementary divisors of $\Amod$ agree with those of $A$; hence first it follows that \emph{each elementary divisor $e_\lambda$ divides the following one $e_{\lambda+1}$}. The matrix equation furnished by the elementary-divisor theory,
\[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
 \end{pmatrix}
\]
further shows -- if new indeterminates $\eta_1\ldots\eta_k$ are introduced by the unimodular transformation $\xi=Q(\eta)$ -- that the module equation holds:
\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

The concept most essential for what follows is that of the fundamental module\footnote{Cf. Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II. Math. Ann. 72 (1912), pp. 297--345, No. 36. Hentzelt seems in any case, independently of Steinitz -- with whom points of contact are also found elsewhere -- to have reached, for his simpler case, the concept in the form of formula (4). (E. N.)}, according to

\medskip
\noindent\textbf{Definition I.} \emph{A module $\Gmod$ is called a fundamental module if it has no proper divisor of the same rank}\footnote{Divisor understood in the module sense: $\Amod$ is divisible by $\Bmod$, $\Amod\zero{\Bmod}$, if every element of $\Amod$ is contained in $\Bmod$; $\Bmod$ is called a proper divisor if it contains elements different from those of $\Amod$.}.

Thus $\Gmod$ is a \NFolio{22}{56}fundamental module if and only if from
\begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{there always follows:}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation}

The connection between an arbitrary module and a fundamental module is given by

\medskip
\noindent\textbf{Theorem I.} \emph{Every module $\Amod$ is divisible by one and only one fundamental module $\Gmod$ of the same rank; $\Gmod$ is defined as the smallest divisor of $\Amod$ having the same rank, and is represented by}
\begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation}
\emph{$\Gmod$ shall be called the fundamental module of $\Amod$.}

The condition that $\Gmod$ is to be the smallest divisor of the same rank is expressed as follows: $\Gmod$ contains all and only the linear forms $g(\xi)$ that satisfy a relation
\begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation}
It follows first that $\Gmod$ is a module, since together with
\[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\]
also
\[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\]
is fulfilled; and of course also $b_1\cdot c g_1(\xi)\zero{\Amod}$. But $\Gmod$ is also a fundamental module; for from
\[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\]
there follows, by (4),
\[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\]
and hence again by (4) also $g(\xi)\zero{\Gmod}$.

There is moreover no fundamental module $\Gmod_1$ different from the smallest divisor $\Gmod$ of the same rank that satisfies the conditions. For $\Gmod_1$ would have to be divisible by $\Gmod$, but as a fundamental module it has no proper divisor of the same rank, and hence is identical with $\Gmod$. Finally, the module represented by the right hand side of (3) is a fundamental module, since every proper divisor must contain a further indeterminate $\eta$, and so has higher rank. Thus (3) gives the uniquely defined fundamental module of $\Amod$, and \emph{Theorem I is proved in all its parts}.

A further concept \NFolio{22}{57}essential for what follows is Dedekind's concept of the quotient of two modules\footnote{In Dedekind the matter concerns modules of numbers, for which \emph{multiplication} is also defined, so that Dedekind's quotient does not agree with the quotient defined here. (E. N.)}:

\medskip
\noindent\textbf{Definition II.} \emph{The quotient $\cc=\Amod/\Bmod$ of two modules of linear forms is defined as the totality of the integral quantities $c$ satisfying the condition}
\[
 c\cdot\Bmod\zero{\Amod}.
\]
\emph{$\cc$ is an ideal of integral quantities, hence a principal ideal. Correspondingly, the quotient $\mathfrak C=\Amod/\bb$ of a module $\Amod$ of linear forms by an ideal $\bb$ of integral quantities is defined as the totality of the linear forms $c(\xi)$ satisfying the condition}
\[
 c(\xi)\cdot\bb\zero{\Amod}.
\]
\emph{$\mathfrak C$ is again a module of linear forms, and indeed, as soon as $\bb$ is different from the zero ideal, a module of the same rank as $\Amod$.}

One need only remark that by definition it is clear that the module property belongs to the quotient in each case; systems of integral quantities with the module property, however, are ideals.

The quotient concept leads to a connection between the fundamental module and the highest elementary divisor, namely:

\medskip
\noindent\textbf{Theorem II.} \emph{Between the fundamental module and the highest elementary divisor of $\Amod$ there is the reciprocal relation}
\begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation}
\emph{where $(e_\varrho)$ denotes the principal ideal derived from $e_\varrho$.}

For since every elementary divisor divides $e_\varrho$, from (1) and (3) we have
\begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{and consequently}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation}
hence $(e_\varrho)$ is divisible by the quotient $\Amod/\Gmod$. But the converse also holds; for from
\[
 b\Gmod\zero{\Amod}
 \quad\text{there follows}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{and hence}\quad b\equiv 0(e_\varrho),
\]
which proves the first formula (5)\footnote{Set $\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$, where in each case $\Amod_\lambda$ has highest elementary divisor $e_{\varrho-\lambda}$. Then by the same conclusions one obtains
\[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\]
More generally, set $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$, assume $(b_{\lambda\lambda},e_\lambda)=1$, and let
\[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}).
\]
Then $\Bmod_\lambda$ also has highest elementary divisor $e_{\varrho-\lambda}$, and hence
\[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
\]}. Formula (6) further shows that $\Gmod$ is \NFolio{22}{58}divisible by the quotient $\Amod/(e_\varrho)$; this quotient is a divisor of $\Amod$ of the same rank, hence, by the definition of the fundamental module of $\Amod$, conversely divisible by $\Gmod$. Thus the second formula (5) is also proved.

If $d$ denotes any determinant of order $\varrho$ from $\Amod$ which does not vanish identically, then $d$ is divisible by the $\varrho$-th determinantal divisor $d_\varrho$, and hence by $e_\varrho$; consequently $d\Gmod\zero{\Amod}$, and by the preceding conclusion $\Gmod=\Amod/(d)$. For what follows, however, it is essential that this latter quotient representation for $\Gmod$ can be proved without going back to the elementary divisors, and hence has a more general validity, according to

\medskip
\noindent\textbf{Theorem III.} \emph{If by integral quantities one understands polynomials in several indeterminates}\footnote{In fact only this is used: that the integral quantities reproduce themselves under addition, subtraction and multiplication, with the usual rules of calculation holding, so that they form a ring; and further, that in this ring a product vanishes only when one factor vanishes, so that the ring may be extended to a field by quotient formation (adjunction of pairs of elements). On the other hand no basis representation of the module is used; thus (7) holds for example also for the domain of all algebraic integers as coefficients. (E. N.)}, \emph{then the quotient representation still holds}
\begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation}
\emph{where $d$ denotes any determinant of order $\varrho$ from $\Amod$ which does not vanish identically.}

First it is clear that the notions of rank, fundamental module and module quotient -- which now is just no longer a principal ideal -- are preserved under this extension, and so is Theorem I, with the exception of the basis representation.

Let now
\[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\]
be $\varrho$ linearly independent linear forms from $\Amod$, which in general will not form a module basis. Let the indeterminates $\xi$ be so designated that
\[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\]
It follows that $\varrho$ linear forms of special shape belong to $\Amod$:
\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation}
But $\Amod$ can contain no linear form depending only on $\xi_{\varrho+1}\ldots\xi_k$, say $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$, since otherwise at least one determinant of order $(\varrho+1)$, namely $d\cdot c_\sigma$, would be non-zero.

Now the quotient $\Amod/(d)$, as a divisor of $\Amod$ of the same rank, is divisible by $\Gmod$; but the converse also holds. For every $g(\xi)\zero{\Gmod}$ satisfies, by definition,
\[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{and consequently}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\]
By (8), however,
\[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\]
and consequently
\[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod}.
\]
By what has \NFolio{22}{59}just been observed this implies $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$, and because $c\ne0$, also $g_{\varrho+1}=0,\ldots,g_k=0$; hence $d\cdot g(\xi)\zero{\Amod}$, proving (7).

It should be noted that $d\cdot g(\xi)\zero{\Amod}$ also follows directly from the fact that the two modules $(a_1(\xi),\ldots,a_\varrho(\xi))$ and $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ have the same rank $\varrho$, so that -- putting $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$ -- the determinant of order $(\varrho+1)$
\[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\]
vanishes. The proof given above, however, recurs in §~4 following formula (30).

\section*{§ 2. Decomposition Theorems for Norms and Modules.}

We now return to modules of linear forms with respect to rational integers or polynomials in one indeterminate with coefficients from $\mathsf{P}$.

\medskip
\noindent\textbf{Definition III.} \emph{If, as usual, all linear forms in $\xi$ that are congruent to one another modulo $\Amod$ are collected into one residue class, then the symbol $\Gmod\mid\Amod$ shall denote the system of residue classes of $\Gmod$ modulo $\Amod$, that is, the system of all residue classes modulo $\Amod$ that consist of elements of $\Gmod$. The norm of $\Gmod$ with respect to $\Amod$ -- in symbols $\Norm(\Gmod\mid\Amod)$ -- is defined as the determinant of the transition substitution from $\Gmod$ to $\Amod$, that is, as the determinant of the substitution which expresses any linearly independent module basis of $\Amod$ by such a basis of the fundamental module $\Gmod$ of $\Amod$.}

From (1) and (3), respectively from the remark to Theorem II, one obtains:
\begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

From (1), (3) and (9) it follows in the familiar way that, in the case of rational integers, $\Norm(\Gmod\mid\Amod)$ \NFolio{22}{60}represents the number of residue classes of $\Gmod$ modulo $\Amod$, whereas in the case of polynomials in one indeterminate -- where the number of residue classes is in general infinite -- the degree of $\Norm(\Gmod\mid\Amod)$ becomes equal to the \emph{number of residue classes linearly independent with respect to $\mathsf{P}$}. If $\Bmod$ is a divisor of $\Amod$ of the same rank, then, together with a representative of any such residue class, $\Bmod$ also contains all elements of the residue class; hence $\Bmod$ arises from $\Amod$ by adjoining finitely many residue classes, or their linear combinations. It follows at once that:

\medskip
\noindent\textbf{Theorem IV.} \emph{If $\Bmod$ is a divisor of $\Amod$ of the same rank, so that the fundamental modules agree, and if moreover $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$, then also $\Bmod=\Amod$.}

On the connection between the decomposition of norms and modules one has

\medskip
\noindent\textbf{Theorem V.} \emph{Let}
\begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation}
\emph{then there exists one and only one module $\Rmod$, and likewise one and only one module $\Smod$, both divisors of $\Amod$ of the same rank, such that}
\[
 r=\Norm(\Gmod\mid\Rmod),\qquad s=\Norm(\Gmod\mid\Smod)
\]
\emph{holds. $\Rmod$ and $\Smod$ are defined by}
\[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\]
\emph{and $\Amod$ is equal to the least common multiple of $\Rmod$ and $\Smod$.}\footnote{Least common multiple $[\Rmod,\Smod]$ understood in the module sense: the totality of linear forms that are divisible both by $\Rmod$ and by $\Smod$. Correspondingly, the greatest common divisor $(\Rmod,\Smod)$ in the module sense is to be understood as the totality of linear forms that can be represented as the sum of an element from $\Rmod$ and an element from $\Smod$.}
\emph{If one sets $r_\varrho=(r,e_\varrho)$, $s_\varrho=(s,e_\varrho)$, then the reciprocities hold}
\begin{equation}
 (s_\varrho)=\Amod/(\Rmod);\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

Indeed, setting generally $r_i=(r,e_i)$, $s_i=(s,e_i)$, one obtains from (9) and (10):
\[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\]
and each $r_i$ respectively $s_i$ divides the following $r_{i+1}$ respectively $s_{i+1}$. Thus, if one sets
\[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\]
then $\Rmod$ and $\Smod$ are divisors of $\Amod$ of the same rank; owing to the relative primeness of $r_i$ and $s_i$, $\Amod$ becomes the least common multiple of $\Rmod$ and $\Smod$, and moreover
\[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\]
\NFolio{22}{61}Furthermore
\[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\]
and from $c\Rmod\zero{\Amod}$ follows $cr_\varrho\eta_\varrho\zero{\Amod}$, hence $c\zero{(s_\varrho)}$, proving $(s_\varrho)=\Amod/\Rmod$, and similarly $(r_\varrho)=\Amod/\Smod$. From
\[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\]
it further follows, because all $r_i$ are relatively prime to $s_\varrho$, that $b_i\zero{(r_i)}$; hence $\Rmod=\Amod/(s_\varrho)$ and similarly $\Smod=\Amod/(r_\varrho)$. Thus the reciprocities (11) are proved; in the special case $r=1$ they pass into (5).

It remains to show the \emph{unique determination} of $\Rmod$ and $\Smod$. Let $\overline{\Rmod}$ and $\overline{\Smod}$ be modules satisfying the conditions of Theorem V, and let $\bar r_i$ and $\bar s_i$ be their elementary divisors. Since $\bar r_i$ and $\bar s_i$ are divisors of $e_i$, it follows, because
\[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1,
\]
that also
\[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i.
\]
Thus $\overline{\Rmod}$ and $\overline{\Smod}$ agree with $\Rmod$ and $\Smod$ in elementary divisors and in fundamental module. If therefore, by a unimodular substitution $\eta=Q(\zeta)$, new indeterminates $\zeta$ are introduced, then
\[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\]
\[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\]
From $\Amod\zero{\overline{\Rmod}}$ one thus obtains
\[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\]
therefore $r_is_iq_{ij}\zero{(r_j)}$. Since $(r,s)=1$, this gives $r_iq_{ij}\zero{(r_j)}$, or $\Rmod\zero{\overline{\Rmod}}$. But since $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$, Theorem IV gives $\Rmod=\overline{\Rmod}$, and correspondingly $\Smod=\overline{\Smod}$. Theorem V is thereby proved in all its parts.

\section*{§ 3. Ideals of Polynomials.}

Let $\overline{\mideal}$ be an \emph{ideal of polynomials} in the $n$ indeterminates $y_1\ldots y_n$, with coefficients from an arbitrary, abstractly defined field $\mathsf{P}$; that is, together with $\Phi_1(y)$ and $\Phi_2(y)$, $\overline{\mideal}$ also contains the difference $\Phi_1(y)-\Phi_2(y)$, and together with $\Phi(y)$ it also contains $A(y)\cdot\Phi(y)$, where $A(y)$ denotes an arbitrary polynomial with coefficients from $\mathsf{P}$\footnote{The conceptually resulting designation ``ideal'' instead of the formerly generally customary ``module'' or ``module of forms'' already proves necessary here in order to distinguish these from the modules of linear forms. (E. N.)}.

Let the $y$ be subjected to a transformation with indeterminates as coefficients,
\begin{equation}
 y=U(x);\quad \text{for instance}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation}
and \NFolio{22}{62}adjoin the indeterminates $u_{\mu\nu}$ to the coefficient domain of the polynomials, which thereby passes into a field $\mathsf{P}(u)$. By this adjunction let $\overline{\mideal}$ pass into $\overline{\mideal}_{(u)}$; hence $\overline{\mideal}_{(u)}$ contains, besides the polynomials $\Phi_\lambda(y)$ from $\overline{\mideal}$, all linear combinations $\sum \alpha_\lambda(u)\Phi_\lambda(y)$ of finitely many $\Phi_\lambda$, where $\alpha_\lambda(u)$ denotes rational functions of the $u_{\mu\nu}$ with coefficients from $\mathsf{P}$. By multiplication with a suitable polynomial in $u$, the $\alpha_\lambda(u)$ may, without restriction of generality, be assumed to be power products in $u$. Thus one has
\begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{and conversely}.
\tag{13}
\end{equation}
By means of (12), $\overline{\mideal}_{(u)}$ passes into an ideal $\mideal$ of polynomials in $x_1\ldots x_n$ with coefficients from $\mathsf{P}(u)$:
\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{by means of}\quad y=U(x).
\tag{14}
\end{equation}
The combination of the relations (14) and (13) says the following:
\begin{equation}
 \text{From } F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ follows } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation}
whereas (14) and (15) conversely yield (13) again.

\medskip
\noindent\textbf{Definition IV.} \emph{Ideals $\mideal$ of polynomials in $x_1\ldots x_n$ with coefficients from $\mathsf{P}(u)$ which satisfy the relations (15), and hence arise from $\overline{\mideal}_{(u)}$ by means of $y=U(x)$, shall be called transformed ideals.}

Transformed ideals are distinguished by the existence of regular polynomials; \emph{a polynomial of degree $r$ is called regular with respect to $x_i$ if it contains the term $x_i^r$ with non-zero coefficient}. One sees that the polynomials $F_\lambda(x)$ are regular with respect to $x_1$. In what follows the main point will be to regard these transformed ideals as modules of linear forms in certain power products of the $x$. For this the concept of the fundamental ideal must be fixed; later it will pass into the fundamental module. We first give a notation that will be maintained throughout from now on:

\medskip
\noindent\textbf{Notation.} \emph{By $F^{(i)},f^{(i)},a^{(i)},\ldots$ we shall always mean polynomials in the $x$ that are free of $x_1,\ldots,x_{i-1}$.}

\medskip
\noindent\textbf{Definition V.} \emph{To every ideal $\mideal$ there are defined $n$ fundamental ideals $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ by the following stipulation: the fundamental ideal of stage $(i-1)$, $\gideal_{i-1}$, contains all and only the polynomials $G(x)$ for which there is a polynomial $b^{(i)}$ -- in general varying with $G(x)$ -- such that}
\begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation}

That the $\gideal$ are in fact ideals corresponds exactly to the proof of the module property for $\Gmod$ following formula (4), with (16) playing the \NFolio{22}{63}analogous role. The ideal $\gideal_i$ is divisible by $\gideal_{i-1}$, since every polynomial $b^{(i+1)}$ is at the same time a $b^{(i)}$.

For the fundamental ideals one has:

\medskip
\noindent\textbf{Theorem VI.} \emph{The fundamental ideals of transformed ideals are transformed ideals}\footnote{Theorem VI is used only in §~7.}.

The proof rests on a known \emph{theorem of Dedekind--Mertens}\footnote{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), pp. 1560--1566. -- Kronecker's extension of Gauss's theorem to polynomials with indeterminate coefficients is an immediate consequence of this theorem.}: \emph{let $a$ and $b$ be indeterminates, and set}
\[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\]
\[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu.
\]
\emph{If $\Amod,\Bmod,\mathfrak C$ denote the modules derived respectively from the $a,b,c$ by means of rational integers, then there exists an exponent $q$ such that the identity holds}:
\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation}
Here $\Amod^q$ consists of the power products of $q$-th dimension in the $a$ and their integral linear combinations.

For the proof of Theorem VI, now put
\begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation}
where $\alpha_\lambda(u)$ and $\beta_\mu(u)$ are power products in the $u$. Then, by (16), (14) and (18),
\begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation}
On the left stands the product of two polynomials in $u$ whose coefficients are the polynomials $\varphi_\mu(y)$ and $\Gamma_\lambda(y)$; the coefficients of the product polynomial in $u$ are, by the right hand side of (19), polynomials from $\overline{\mideal}$. If, therefore, in (17) one replaces the $a,b,c$ by these polynomials in $y$, one obtains
\[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\cdot \Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}},
\]
which by (18) is equivalent to:
\begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation}
The relations (16), (18) and (20) show that the \emph{fundamental ideals $\gideal_{i-1}$ are indeed transformed ideals.}

\section*{§ 4. Connection between ideals of polynomials and modules of linear forms.}

To regard an ideal $\mideal$ of \NFolio{22}{64}polynomials, which is always assumed transformed, as a module $\Mmod_{i-1}$ $(i=1,
\ldots,n)$ of linear forms, the individual polynomials $F(x)$ are to be considered as linear forms in the power products $\xi_\lambda$ of $x_1\ldots x_{i-1}$:
\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\]
where, according to the notation of §~3, the $a^{(i)}_\lambda$ are polynomials in $x_i\ldots x_n$. From the definition of the ideal it follows at once that $\Mmod_{i-1}$ has the module property with respect to these integral quantities $a^{(i)},b^{(i)},\ldots$; and since the infinitely many power products $\xi$ of $x_1\ldots x_{i-1}$ occur only \emph{linearly}, by reason of their linear independence they play for $\Mmod_{i-1}$ the role of indeterminates. Each module $\Mmod_{i-1}$ contains infinitely many indeterminates $\xi$, but in each individual linear form only finitely many indeterminates occur. Likewise each fundamental ideal $\gideal_{i-1}$ is to be regarded as a module $\Gmod_{i-1}$ of linear forms, where the indeterminates are again the power products of $x_1\ldots x_{i-1}$. For $i=1$ there is only \emph{one indeterminate} $\xi_0$, corresponding to the unit.

One can now, and this is the basis of everything that follows, restrict oneself, despite these infinitely many indeterminates $\xi$, to modules of linear forms in finitely many indeterminates, according to the following theorem.

\medskip
\noindent\textbf{Theorem VII.} \emph{The residue-class system $\Gmod_{i-1}\mid\Mmod_{i-1}$ is isomorphic to a residue-class system $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, where $\Mmod^*_{i-1}$ is a module in finitely many indeterminates and $\Gmod^*_{i-1}$ is its fundamental module. The module $\Mmod_{i-1}$ has -- after adjoining $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$ -- only finitely many elementary divisors different from $1$, namely the elementary divisors of $\Mmod^*_{i-1}$ that are different from $1$.}

The elementary divisors of $\Mmod_{i-1}$ are to be defined as in note 8). The isomorphism occurring in Theorem VII rests on the following definition.

\medskip
\noindent\textbf{Definition V.} \emph{Two residue-class systems are called isomorphic if they can be put in one-to-one correspondence in such a way that the difference of two classes is assigned to the difference of the corresponding classes, and the product of a class by an integral quantity to the product of the corresponding class by the same integral quantity.}

The proof of Theorem VII is obtained by \emph{complete induction}. For $i=1$ the theorem is evident: $\Mmod_0$ is a module of linear forms in \emph{one indeterminate} $\xi_0$, \NFolio{22}{65}corresponding to the power product of dimension zero of the $x$, that is, to the unit; the integral quantities are all polynomials in $x_1\ldots x_n$. The fundamental ideal $\gideal_0$ is the unit ideal consisting of all polynomials in $x_1\ldots x_n$, and hence $\Gmod_0$ is the module $(\xi_0)$, the fundamental module of $\Mmod_0$; thus here $\Gmod^*_0\mid\Mmod^*_0$ coincides with $\Gmod_0\mid\Mmod_0$. Finally, since $\Mmod_0$ has rank $1$, it can have at most one elementary divisor different from $1$.

We first pass from $i=1$ to $i=2$, in order to use the insight thereby obtained into the structure of $\Gmod_1\mid\Mmod_1$ for the general induction step. For this purpose we first show that for $\Gmod_0\mid\Mmod_0$ an \emph{$x_1$-bounded system of representatives} may be chosen; because of the divisibility of $\gideal_1$ by $\gideal_0$, this will then lead to the finitely many indeterminates of $\Gmod^*_1$.

As a transformed ideal, $\mideal$ possesses by §~3 at least one polynomial $C^{(1)}(x)$ regular in $x_1$, say of dimension $k$; hence $\Mmod_0$ contains the linear form $C^{(1)}\xi_0$. By the regularity of $C^{(1)}(x)$, every polynomial $H(x)$ admits a representation
\begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation}
therefore, since $C^{(1)}\xi_0$ belongs to $\Mmod_0$, one can indeed choose for $\Gmod_0\mid\Mmod_0$ a system of representatives that does not reach the $k$-th dimension in $x_1$.

If now, in particular, for the polynomials $G(x)$ from $\gideal_1$ and $F(x)$ from $\mideal$ one writes
\begin{equation}
 \left\{\begin{aligned}
 G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
 F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation}
and if $\Gmod^*_1$ denotes the system of all linear forms $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$, and correspondingly $\Mmod^*_1$ the system of the linear forms $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$, then the ideal property of $\gideal_1$ and $\mideal$ shows that $\Gmod^*_1$ \emph{and $\Mmod^*_1$ are modules of linear forms in} $\xi_0\ldots\xi_{k-1}$ with respect to the integral quantities $b^{(2)}, c^{(2)}\ldots$. Likewise the principal ideal derived from $C^{(1)}(x)$ gives a module with respect to these integral quantities,
\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\]
where $\zeta_\nu=x_1^\nu C^{(1)}(x)$. The $\zeta_\nu$ \emph{are linearly independent with respect to these integral quantities $b^{(2)},c^{(2)},\ldots$, both among themselves and from the finitely many} $\xi$. From the divisibility of $\mathfrak C_1$ by $\Mmod_1$, and hence by $\Gmod_1$, it follows that $\Gmod^*_1$ is divisible by $\Gmod_1$ and $\Mmod^*_1$ by $\Mmod_1$. Taking (22) into account, one obtains
\begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation}

From (23) \NFolio{22}{66}and from the linear independence of the $\xi$ and $\zeta$, Theorem VII for $i=2$ follows as follows. Because $\mathfrak C_1$ is divisible by $\Mmod_1$, one first has $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$. To prove the isomorphism with $\Gmod^*_1\mid\Mmod^*_1$, let certain linear forms $g^*(\xi)$ from $\Gmod^*_1$ give a system of representatives of $\Gmod^*_1\mid\Mmod^*_1$. Because of the linear independence of the $\xi$ and $\zeta$, from $g^*(\xi)\equiv0(\Mmod_1)$ it follows also that $g^*(\xi)\equiv0(\Mmod^*_1)$; the $g^*(\xi)$ are therefore also incongruent modulo $\Mmod_1$, form a system of representatives of $\Gmod^*_1\mid\Mmod_1$, and the \emph{correspondence from $\Gmod^*_1\mid\Mmod_1$ to $\Gmod^*_1\mid\Mmod^*_1$ mediated by this system of representatives is isomorphic} in the sense of Definition V.

In exactly the same way one obtains: from $b^{(2)}g(\xi)\equiv0(\Mmod_1)$, $b^{(2)}\ne0$, follows $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$, $b^{(2)}\ne0$. Since this is satisfied for all $g(\xi)$ from $\Gmod^*_1$, and only for these -- for by (23) $\Gmod^*_1$ consists of all polynomials of the fundamental ideal $\gideal_1$ that are at the same time linear forms in $\xi$ -- $\Gmod^*_1$ is thereby characterized as the fundamental module of $\Mmod^*_1$.

Adjoining finally $x_3\ldots x_n$ to $\mathsf{P}(u)$, one gets
\begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho),\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots),
\end{aligned}\right.
\tag{24}
\end{equation}
and hence
\[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho),\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{etc.}
\]
Thus, taking note 8) into account, $e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ are recognized as the elementary divisors of $\Mmod_1$. This \emph{proves all parts of Theorem VII} for $i=2$.

It should be noted that (22) and (23) use only that $C^{(1)}(x)$ is regular in $x_1$. These formulae, and the arguments attached to them leading to Theorem VII, therefore remain valid if, in place of (12), the special transformation
\begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation}
is taken as the basis; by composition with
\begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{or}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n,
\end{array}\right.
\tag{26}
\end{equation}
this again gives (12). If $\overline{\mideal}_{(u)}$ passes by means of (25) into $\widetilde{\mideal}$, and if $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ have for $\widetilde{\mideal}$ the same meaning as $\gideal_1,\Gmod_1\ldots$ have for $\mideal$, then
\begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation}

Here (27) \emph{arises from} (23) \emph{simply by inversion of} (26). This is evident for $\mideal$ and $C^{(1)}(x)$, and hence also for $\widetilde{\mathfrak C}_1$ and $\widetilde\Mmod_1$. It is also true for $\gideal_1$, since
\[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{and}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\]
mutually condition one another through $z=U_1(x)$. \NFolio{22}{67}Thus $\widetilde\gideal_1=\gideal_1$ by means of (26); hence also $\widetilde\Gmod_1=\Gmod_1$. Consequently, by the definition of $\Gmod_1^*$ and $\Mmod_1^*$ given through (22), the same holds for $\widetilde\Gmod_1^*$ and $\widetilde\Mmod_1^*$, and so for the whole representation (27).

For the \emph{general induction step}, suppose the following \emph{hypotheses} hold:
\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{``(28)}
\end{equation}
where $\Gmod^*_{i-1}$ and $\Mmod^*_{i-1}$ are modules, with respect to the integral quantities $b^{(i)},c^{(i)},\ldots$, of linear forms in finitely many indeterminates $\xi$, certain power products of $x_1,
\ldots,x_{i-1}$; and where the $\zeta$ are linearly independent, both among themselves and from the $\xi$, with respect to these integral quantities. A representation corresponding to (28), and the linear independence of the $\xi$ and $\zeta$, is also to hold when, instead of (12), one uses the special transformation
\begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n,
\end{aligned}
\tag{29}
\end{equation}
which can be composed to give (12) by means of
\[
 z=U_{i-1}(x)\quad\hbox{or}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n.
\]
Moreover this special representation is to arise from (28) simply by inversion of $z=U_{i-1}(x)$.''

From the hypotheses (28) and the linear independence of the $\xi$ and $\zeta$, the isomorphism of $\Gmod_{i-1}\mid\Mmod_{i-1}$ with $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ follows by assignment to the same system of representatives, by exactly the same arguments as those attached above to (23). Likewise it follows that $\Gmod^*_{i-1}$ becomes the fundamental module of $\Mmod^*_{i-1}$, and that $\Mmod_{i-1}$ has only finitely many elementary divisors different from $1$, namely those elementary divisors of $\Mmod^*_{i-1}$ that are different from $1$.

To \emph{carry out the induction step} it remains first to show again that for $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, and hence also for $\Gmod_{i-1}\mid\Mmod_{i-1}$, an \emph{$x_i$-bounded system of representatives} may be chosen. This follows from the quotient representation proved in (7), Theorem III:
\begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation}
where $C^{(i)}$ means any non-identically vanishing determinant of order $\rho$ from $\Mmod^*_{i-1}$, $\rho$ being the rank of $\Mmod^*_{i-1}$. From the part of the hypotheses referring to the special transformation (29), it follows that $C^{(i)}$ \emph{may always be assumed regular with respect to $x_i$}. For the module $\widetilde\Mmod^*_{i-1}$ \NFolio{22}{68}corresponding to $\Mmod^*_{i-1}$ has the same rank; if $\widetilde C^{(i)}$ denotes any non-identically vanishing determinant of order $\rho$ from $\widetilde\Mmod^*_{i-1}$ which passes by $z=U_{i-1}(x)$ into a regular $C^{(i)}$, then by hypothesis $C^{(i)}$ is a determinant of order $\rho$ from $\Mmod^*_{i-1}$.

From the existence of $C^{(i)}$ it follows, as in (8), with a suitable numbering of the $\xi$, that $\rho$ linear forms of the special shape
\[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\]
belong to $\Mmod^*_{i-1}$. Every linear form in $\xi$ can now be brought into the form
\begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation}
where $a^{(i)}_1\ldots a^{(i)}_\rho$ are bounded in $x_i$ and do not reach the degree $k$ of $C^{(i)}$. This representation is \emph{unique}; for from
\[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\]
it follows, by comparing coefficients in $\xi_1\ldots\xi_\rho$ and considering the degrees in $x_i$, that all $a^{(i)}$ and $b^{(i)}$ vanish identically.

Let now in particular
\[
 H(\xi)\equiv0(\Gmod^*_{i-1});\qquad\hbox{hence}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{by (30).}
\]
As in the proof of Theorem III one obtains
\[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1}),
\]
and therefore, since as in Theorem III the coefficients of $\xi_{\rho+1}\ldots\xi_s$ must vanish,
\[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho).
\]
Thus the $b^{(i)}_\tau$ are also bounded and do not reach the maximal degree of the $c^{(i)}_{\lambda,\tau}$. The \emph{existence of an $x_i$-bounded system of representatives} for $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, that is for $\Gmod_{i-1}\mid\Mmod_{i-1}$, not reaching a certain fixed degree $r$, is thereby \emph{proved}.

Let $\vartheta_1\ldots\vartheta_t$ denote the finitely many power products
\[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho),\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\]
and arrange the countably infinite expressions
\[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ in inf.}\ldots;\ \lambda=1,2,\ldots,\rho),
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,
\nu=0,1\ldots
\text{ in inf.}\ldots)
\]
in a simply infinite sequence $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$. Then the $\vartheta$ \emph{and $\omega$ are linearly independent, both each among themselves and from one another, with respect to the integral quantities} $b^{(i+1)},c^{(i+1)},\ldots$. For from
\[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\]
each sum extending \NFolio{22}{69}over finitely many terms, the assumed linear independence of the $\xi$ and $\zeta$, and of the $\zeta$ among themselves with respect to the integral quantities $b^{(i)},\ldots$, gives the vanishing of all $e^{(i+1)}_{\gamma\nu}$. The uniqueness of the representation (31) further gives the vanishing of the $c^{(i+1)}_{\alpha\lambda}$ and $c^{(i+1)}_{\beta\tau}$, and finally, because of the linear independence of the $L_\lambda(\xi)$, the vanishing of the $d^{(i+1)}_{\gamma\lambda}$.

If the module $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ is now regarded as a module $\mathfrak C_i$ with respect to the integral quantities $b^{(i+1)}$, then $\mathfrak C_i$ is divisible by $\Mmod_i$, because $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ are divisible by $\Mmod_{i-1}$, and
\[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\]
For each $H(x)\equiv0(\gideal_{i-1})$, (28), (31), and what has just been proved give
\[
 H(x)\equiv b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\]
as a module equation with respect to the integral quantities $b^{(i+1)},c^{(i+1)}$. Since $\gideal_i$ is divisible by $\gideal_{i-1}$ and $\mideal$ is divisible by $\gideal_i$, if one now sets, in particular, for every $G(x)$ from $\Gmod_i$ and every $F(x)$ from $\Mmod_i$,
\[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
 \qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
\]
and denotes by $\Gmod_i^*$ the module consisting of all $g(\vartheta)$, and by $\Mmod_i^*$ the module consisting of all $a(\vartheta)$, then exactly the arguments leading to (23) give
\begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation}
In deriving (32), again only the regularity of $C^{(i)}$ in $x_i$ was used, so the whole argument remains valid if the special transformation (29) is taken with the index increased by one. The same considerations as those attached to (27) then show that this special representation arises from (32) simply by the inversion of $z=U_i(x)$.

Thus all hypotheses (28), etc., of the general induction step have been proved for the next index; and since, as shown there, Theorem VII follows directly from these hypotheses, \emph{Theorem VII is proved in general}. At the same time it has been shown that the arbitrariness in $\Gmod^*_{i-1},\Mmod^*_{i-1}$ caused by the arbitrary choice of $C^{(i)}$ is again \NFolio{22}{70}removed by the isomorphism of the residue-class system $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$.

In particular, if the field $\mathsf{P}$ used in §~3 as coefficient domain has characteristic zero -- that is, if the prime field contained in $\mathsf{P}$ and derived from the unit is of the type of the rational numbers -- then the indeterminates $u_{\mu\nu}$ can be specialized to quantities $\bar u_{\mu\nu}$ from $\mathsf{P}$ in such a way that for $i=1\ldots n$ each $C^{(i)}$ remains regular in $x_i$. The above arguments show that \emph{Theorem VII remains valid under this specialization as well}.\footnote{Hentzelt takes, instead of an arbitrary $\mathsf{P}$, only the field of all complex numbers and treats chiefly this latter case, whereas he uses indeterminates only in the actual elimination theory. Hentzelt then further shows, essentially by the arguments given here, that in order to form the resultant form it suffices to go, in each $\Mmod_{i-1}$, only up to some finite degree in the $x$ that exceeds a fixed bound. What is missing is the isomorphism of $\Gmod_{i-1}\mid\Mmod_{i-1}$ with $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ given in Theorem VII, which explains the independence from the degree numbers. (E. N.)} The fundamental module and elementary divisors need not, however, arise necessarily from the general case by the specialization $u_{\mu\nu}=\bar u_{\mu\nu}$.\footnote{For $\mideal=(x^2,ux+y)$ one has $\gideal_0=(1)$, $\gideal_1=(1)$. If $C^{(1)}=x^2$ is chosen, then $\Gmod_1^*=(1,x)$, $\Mmod_1^*=(ux+y,xy)$; this $\Mmod_1^*$ has elementary divisors $y^2$ and $1$, and $C^{(2)}=y^2$ can be chosen. For $u=0$, $C^{(1)}$ and $C^{(2)}$ remain regular in $x$ and $y$ respectively; but $\widetilde{\Mmod}_1^*=(y,xy)$ has elementary divisors $y,y$. Thus $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ is still isomorphic to the residue-class system of a finite module, but is not isomorphic to $\Gmod_1\mid\Mmod_1$. If instead one had chosen $C^{(1)}=ux+y$ and specialized so that $C^{(1)}$ remained regular, the isomorphism would also have been preserved. (E. N.)}

\section*{§ 5. Resultant form and elementary-divisor form of an ideal of polynomials.}

Let $x_{i+1}\ldots x_n$ be adjoined to $\mathsf{P}(u)$, so that $\Gmod_{i-1}$ and $\Mmod_{i-1}$, and therefore also $\Gmod^*_{i-1}$ and $\Mmod^*_{i-1}$, pass into modules of linear forms in which the integral quantities can be regarded as polynomials in \emph{one indeterminate} $x_i$. By Theorem VII, in this case the elementary divisors different from $1$ of $\Mmod_{i-1}$, together with at most finitely many elementary divisors equal to $1$, agree with those of $\Mmod^*_{i-1}$. The product of these elementary divisors, the $\rho$-th determinantal divisor of $\Mmod^*_{i-1}$, was equal to the determinant of the transition substitution from $\Gmod^*_{i-1}$ to $\Mmod^*_{i-1}$, hence to $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$ by Definition III. Formula (24), or the analogous formula following from (28) for general $i$, shows that the product of these elementary divisors is also equal to the determinant of the transition substitution from $\Gmod_{i-1}$ to $\Mmod_{i-1}$, \NFolio{22}{71}and is therefore to be denoted by $N(\Gmod_{i-1}\mid\Mmod_{i-1})$. Thus
\[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\]
where the polynomial $R^{(i)}(x)$, that is, the greatest common divisor, in the polynomial sense, of all $\rho$-rowed determinants from $\Mmod^*_{i-1}$, may be assumed integral and primitive in $x_{i+1}\ldots x_n$, and consequently, as a divisor of $C^{(i)}$, \emph{becomes regular} in $x_i$. Likewise the highest elementary divisor $E^{(i)}(x)$ of $\Mmod_{i-1}$, respectively of $\Mmod^*_{i-1}$, may be assumed integral and primitive in $x_{i+1}\ldots x_n$ and hence regular in $x_i$. This leads to the following definition.

\medskip
\noindent\textbf{Definition VI.} \emph{The polynomial $R^{(i)}(x)$ is called the resultant of the $i$-th stage of $\mideal$, and $E^{(i)}(x)$ the elementary divisor of the $i$-th stage. Thus the resultant of the $i$-th stage is the norm of the fundamental ideal $\gideal_{i-1}$ with respect to $\mideal$, interpreted as the norm of the module $\Gmod_{i-1}$ with respect to $\Mmod_{i-1}$, where $x_{i+1}\ldots x_n$ are adjoined to $\mathsf{P}(u)$; likewise $(E^{(i)}(x))$, under the same adjunction, becomes equal to the quotient $\Mmod_{i-1}/\Gmod_{i-1}$. The following products are called the resultant form and elementary-divisor form of $\mideal$, respectively:}
\[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}.
\]

For resultant form and elementary-divisor form one has:

\medskip
\noindent\textbf{Theorem VIII.} \emph{The resultant form is divisible by the elementary-divisor form; conversely, a power of $E_\mideal$ is divisible by $R_\mideal$. The forms $E_\mideal$ and $R_\mideal$ are divisible by $\mideal$; more generally, $E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$ and consequently $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$.}

Indeed, since the norm is divisible by the highest elementary divisor and conversely a power of this highest elementary divisor is divisible by the norm, this divisibility follows for $R^{(i)}(x)$ and $E^{(i)}(x)$ after adjoining $x_{i+1}\ldots x_n$. But $R^{(i)}(x)$ and $E^{(i)}(x)$ are assumed primitive polynomials with respect to $x_{i+1}\ldots x_n$; hence the divisibility holds with respect to all indeterminates $x_i,x_{i+1},\ldots,x_n$. Thus $R_\mideal$ is divisible by $E_\mideal$, and some power of $E_\mideal$ by $R_\mideal$, according to the definition of these expressions in all indeterminates $x$.

Furthermore, by Theorems VII and II, after adjoining $x_{i+1}\ldots x_n$, the highest elementary divisor $E^{(i)}(x)$ is defined as the quotient $\Mmod_{i-1}/\Gmod_{i-1}$. Thus, returning to polynomials in all indeterminates $x$, for every
\begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{there is a}\quad b^{(i+1)}\ne0
 \quad\hbox{such that}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal).
\tag{33}
\end{equation}
In particular $\gideal_0$ is the unit ideal, whence
\[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0,
 \qquad\hbox{and thus}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\]
In general, from (33), applied to
\[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1}),
\]
there exists $b^{(i+1)}\ne0$ such that $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$; hence $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$. Since $\gideal_n=\mideal$, one obtains
\begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{and consequently}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

If in (33) $G(x)$ \NFolio{22}{72}runs through the finitely many polynomials of an ideal basis of $\gideal_{i-1}$, and if $c^{(i+1)}(x)$ denotes the product of the corresponding $b^{(i+1)}(x)$, then
\[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0,
 \quad\hbox{and hence}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i),
\]
and from this, as above, by finite repetition,
\[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\]
and consequently also
\[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal).
\]
This \emph{proves all parts of Theorem VIII}.

Theorem VIII depends essentially on properties of the elementary-divisor form; the \emph{characteristic significance of the resultant form} for $\mideal$ is shown by

\medskip
\noindent\textbf{Theorem IX.} \emph{If $\nideal$ is a divisor of $\mideal$ -- divisor understood in the ideal sense -- and if the resultant forms $R_\nideal$ and $R_\mideal$ agree, then the ideals $\nideal$ and $\mideal$ agree.}

Let $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ and $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ denote the fundamental ideals of $\mideal$ and $\nideal$. First $\gideal_0$ and $\hideal_0$ are both the unit ideal, hence $\gideal_0=\hideal_0$. Assume now that $\gideal_{i-1}=\hideal_{i-1}$, so that $\Mmod_{i-1}$ and $\Nmod_{i-1}$ have the same fundamental module $\Gmod_{i-1}$. The hypothesis $R_\nideal=R_\mideal$, after adjoining $x_{i+1}\ldots x_n$, may be written as
\[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{or}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}).
\]
Here, in accordance with (32), $\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$, so that $\Nmod^*_{i-1}$ is likewise a module of linear forms in $\xi$, with $\Gmod^*_{i-1}$ as its fundamental module. Since $\Mmod_{i-1}$ is divisible by $\Nmod_{i-1}$, which entails the divisibility of $\Mmod^*_{i-1}$ by $\Nmod^*_{i-1}$, Theorem IV shows that, under this adjunction, the two modules $\Nmod^*_{i-1}$ and $\Mmod^*_{i-1}$ agree, and consequently so do $\Nmod_{i-1}$ and $\Mmod_{i-1}$. But adjoining $x_{i+1}\ldots x_n$ means that one adds to $\Mmod_{i-1}$, respectively to $\mideal$, all polynomials $G(x)$ for which
\[
 b^{(i+1)}(x)G(x)\equiv0(\mideal),\qquad b^{(i+1)}\ne0.
\]
Thus, by the adjunction, $\Mmod_{i-1}$, respectively $\mideal$, passes into $\gideal_i$, and correspondingly $\nideal$ into $\hideal_i$; therefore $\gideal_i=\hideal_i$. Hence finally $\gideal_n=\hideal_n$, i.e. $\mideal=\nideal$.

\NFolio{22}{73}Finally the same transfer principle, applied to Theorem V, gives the following.

\medskip
\noindent\textbf{Theorem X.} \emph{Let $R^{(i)}=S^{(i)}T^{(i)}$ be a decomposition of $R^{(i)}$ into relatively prime polynomials $S^{(i)}$ and $T^{(i)}$ in the polynomial sense. Then there exists one and only one ideal $\fraks$, and likewise one and only one ideal $\tideal$, both divisors of $\mideal$ with the same fundamental ideal of the $(i-1)$-st stage, $\gideal_{i-1}$, such that $S^{(i)}=N(\Gmod_{i-1}\mid\Smod_{i-1})$ and $T^{(i)}=N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$. The ideals $\fraks$ and $\tideal$ are defined as the totality of polynomials $S(x)$ and $T(x)$, respectively, such that}
\[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0,
\]
\[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0,
\]
\emph{and $\gideal_i$ becomes the least common multiple of $\fraks$ and $\tideal$,}
\[
 \gideal_i=[\fraks,\tideal].
\]

It remains only to note that $s^{(i+1)}$ and $t^{(i+1)}$ can be chosen fixed for $\fraks$ and $\tideal$, as the product of the $s^{(i+1)}$ and $t^{(i+1)}$ corresponding to the basis elements of $\fraks$ and $\tideal$, and that, as remarked above, by adjoining $x_{i+1}\ldots x_n$ the ideal $\mideal$ is transformed into $\gideal_i$. In particular, the decomposition of $R^{(i)}$ can be continued up to powers of irreducible polynomials -- primary factors -- which entails a corresponding representation of $\gideal_i$ as a least common multiple.

\section*{§ 6. Proper elimination theory.}

By Theorem VIII, respectively formula (34), \emph{the resultant form and the elementary-divisor form are divisible by $\mideal$, and therefore vanish at all zeros of $\mideal$}. Here by ``zeros of $\mideal$'' are meant value systems of $x_1\ldots x_i$ belonging to the algebraically closed field derived from $\mathsf{P}(u;x_{i+1}\ldots x_n)$\footnote{Steinitz showed, in his Algebraische Theorie der Körper (J. f. M. 137 (1910), pp. 167--309), that every field can be extended, essentially uniquely, to an algebraically closed one, thus giving the rational equivalent of the fundamental theorem of algebra. In fact, for each $i=1,\ldots,n$ one is dealing with a finite extension field of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. (E. N.)}, such that every polynomial from $\mideal$ vanishes at these value systems, while $x_{i+1}\ldots x_n$ are thought of as adjoined to the coefficient field $(i=1,
\ldots,n)$. These adjoined $x_{i+1}\ldots x_n$ can, as will be shown, also be replaced by quantities from $\mathsf{P}(u)$. \emph{The content of elimination theory, conversely, is the derivation of the zeros of $\mideal$ from those of the resultant form}. This converse rests on the \emph{successive elimination} to be developed in this section; \NFolio{22}{74}since in the next section the divisibility of the form $D^{(i)}(x)$ occurring in it by $E^{(i)}(x)$ will be proved, the desired converse follows from the divisibility of a power of $E^{(i)}(x)$ by $R^{(i)}(x)$.

The theory of successive elimination to be given here rests on the following result.

\medskip
\noindent\textbf{Theorem XI.} \emph{Let $\bideal$ be an ideal of polynomials in one indeterminate $t$ with coefficients in $\mathsf{P}$, hence a principal ideal; let $h(t)$ be a polynomial from $\bideal$ of degree $k$, and let $\Bmod$ be the module of linear forms in $1,t,\ldots,t^{k-1}$ into which $\bideal$ passes modulo $h(t)$. Then $\Bmod$ has rank $k-p$, where $p$ is the degree of the basis polynomial $f(t)$ of $\bideal$.}

By hypothesis $h(t)=h_1(t)\cdot f(t)$, where $h_1(t)$ has degree $k-p$. The residue classes of $\bideal$ modulo $h(t)$ represented by $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ are therefore linearly independent; and every residue class of $\bideal$ modulo $h(t)$ can be represented linearly by these $k-p$ special classes, with coefficients in $\mathsf{P}$. But modulo $h(t)$ the ideal $\bideal$ passes into a module of linear forms in $1,t,
\ldots,t^{k-1}$, whose rank is therefore exactly $k-p$.

Now let $\aideal=\aideal_1$ be a transformed ideal of polynomials, and let $A^{(1)}(x)$ be a polynomial from $\aideal_1$, regular in $x_1$, of degree $k_1$. Let $\mathfrak A_1$ be the module of linear forms in $1,x_1,
\ldots,x_1^{k_1-1}$, with polynomials $a^{(2)}(x)$ as coefficients, into which $\aideal_1$ passes modulo $A^{(1)}(x)$. Let $\aideal_2$ denote the \emph{ideal in $x_2\ldots x_n$ derived from all $k_1$-rowed determinants from $\mathfrak A_1$}. By Theorem XI, $\aideal_2$ \emph{is the zero ideal if and only if the polynomials from $\aideal_1$ have a common divisor}, in the polynomial sense, \emph{of degree $p_1>0$ in $x_1$}. If $\aideal_2$ is different from the zero ideal, then, since $\aideal$ is assumed transformed, it contains a polynomial $A^{(2)}(x)$ regular in $x_2$, of degree $k_2$, as is seen directly by composing the transformation (12) from the special transformations (25) and (26). Let $\mathfrak A_2$ again denote the module of linear forms in $1,x_2,
\ldots,x_2^{k_2-1}$ into which $\aideal_2$ passes modulo $A^{(2)}(x)$, and $\aideal_3$ the ideal in $x_3\ldots x_n$ derived from all $k_2$-rowed determinants from $\mathfrak A_2$; this ideal must contain a polynomial $A^{(3)}(x)$ regular in $x_3$.

In this way one continues the process until one reaches a zero ideal, or until $\aideal_{n+1}$ becomes the unit ideal; for since $\aideal_{n+1}$ is free of the $x$, it can only be the zero ideal or the unit ideal. It is seen that the ideals $\aideal_1,\aideal_2,
\ldots$ \emph{are uniquely determined by $\aideal$}, independently of the chosen polynomials $A^{(\lambda)}(x)$. This is clear for $\aideal_1=\aideal$, and can therefore be assumed for $\aideal_1,
\ldots,\aideal_\lambda$. If $\aideal_\lambda$ passes modulo $A^{(\lambda)}(x)$ into the module of linear forms $\mathfrak A_\lambda$, then $\mathfrak A_\lambda$ can also be characterized as the totality of the polynomials from $\aideal_\lambda$ that do not reach degree $k_\lambda$ in $x_\lambda$; thus $\mathfrak A_\lambda$ depends only on \emph{the degree $k_\lambda$} of $A^{(\lambda)}(x)$. Let $\bar A^{(\lambda)}(x)$ be a polynomial from $\aideal_\lambda$, regular in $x_\lambda$, of degree $\bar k_\lambda>k_\lambda$, \NFolio{22}{75}let $\overline{\mathfrak A}_\lambda$ be the corresponding module of linear forms, and let $\bar\aideal_{\lambda+1}$ be the ideal derived from the $\bar k_\lambda$-rowed determinants from $\overline{\mathfrak A}_\lambda$. Then the module equation holds:
\[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}).
\]
Since, by the regularity of $A^{(\lambda)}(x)$ in $x_\lambda$, the polynomials $A^{(\lambda)},x_\lambda A^{(\lambda)},
\ldots$ can be introduced as new indeterminates of the linear forms, it follows that the $k_\lambda$-rowed determinants from $\mathfrak A_\lambda$ agree with the $\bar k_\lambda$-rowed determinants from $\overline{\mathfrak A}_\lambda$, and therefore $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$.\footnote{This is in principle the same inference on which the isomorphism of $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ with $\Gmod_{i-1}\mid\Mmod_{i-1}$ rested.}

Furthermore $\aideal_{\lambda+1}$ is always \emph{divisible by $\aideal_\lambda$}. This is clear if $\aideal_{\lambda+1}$ is the zero ideal; in the opposite case $\mathfrak A_\lambda$ has rank $k_\lambda$, so that $\aideal_{\lambda+1}$ is the ideal which by definition consists of the $k_\lambda$-rowed determinants from $\mathfrak A_\lambda$, and is divisible by $\mathfrak A_\lambda$ and hence by $\aideal_\lambda$. Thus every $\aideal_{\lambda+1}$ is divisible by $\aideal$; \emph{if therefore $\aideal_{n+1}$ becomes the unit ideal, then $\aideal$ itself is the unit ideal}.

Let now $\aideal$ be \emph{different from the unit ideal}, with $\aideal_1\ne0,
\ldots,\aideal_i\ne0$, and $\aideal_{i+1}=0$. Let $D^{(i)}(x)$ be the greatest common divisor, existing by Theorem XI, of all polynomials from $\aideal_i$, where divisor is understood in the polynomial sense; as a divisor of $A^{(i)}(x)$, $D^{(i)}(x)$ is itself regular in $x_i$ of degree $p_i>0$. Adjoin $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$; then $D^{(i)}(x)$ has, in an algebraic extension field of $\mathsf{P}(u;x_{i+1}\ldots x_n)$, a decomposition into $p_i$ linear factors. Let $x_i-\bar x_i$ be one such linear factor, so that all polynomials from $\aideal_i$ vanish for $x_i=\bar x_i$; then, by Theorem XI, the polynomials from $\aideal_{i-1}$ acquire for this specialization a greatest common divisor $D^{(i-1)}(x)$. As a divisor of $A^{(i-1)}(x)$, $D^{(i-1)}(x)$ is again regular in $x_{i-1}$ of degree $p_{i-1}>0$; in particular it cannot vanish identically, and in an extension field of $\mathsf{P}(u,
\bar x_i,x_{i+1},
\ldots,x_n)$ it decomposes into $p_{i-1}$ linear factors. If $x_{i-1}-\bar x_{i-1}$ is such a linear factor, there corresponds to it a greatest common divisor from $\aideal_{i-2}$. Continuing in this way, one reaches \emph{finitely many} common zeros of $\aideal$ lying in an algebraic extension field of $\mathsf{P}(u;x_{i+1}\ldots x_n)$. Conversely, because $\aideal_\lambda$ is divisible by $\aideal$, every zero of $\aideal$ is also a zero of $\aideal_\lambda$. If, in particular, $x_1=\bar x_1,
\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},
\ldots,x_n=x_n$ is a zero of $\aideal$, then $\aideal_{i+1}=0$ follows, and the polynomials from $\aideal_i$ acquire a greatest common divisor with the linear factor $x_i-\bar x_i$. Summarizing:

\medskip
\noindent\textbf{Theorem XII.} \emph{Let $\aideal$ be different from the unit ideal, with $\aideal_1\ne0,
\ldots,\aideal_i\ne0$ and $\aideal_{i+1}=0$. Then, after adjoining $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$, there exist \NFolio{22}{76}finitely many associated value systems $\bar x_1\ldots\bar x_i$, lying in an algebraic extension field of $\mathsf{P}(u,x_{i+1},
\ldots,x_n)$, such that all polynomials from $\aideal$ vanish for $x_1=\bar x_1,
\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},
\ldots,x_n=x_n$. Conversely, if such a zero of $\aideal$ is present, then $\aideal_{i+1}=0$ follows, as does the occurrence of a common divisor $D^{(i)}(x)$ of all polynomials from $\aideal_i$ that has the linear factor $x_i-\bar x_i$.}

Theorem XII shows in particular that every ideal $\aideal$ having \emph{no zero} is the \emph{unit ideal}.

To carry out a decomposition that also explicitly exhibits the association of the value systems, introduce new indeterminates $v$, which may be adjoined to $\mathsf{P}(u,x_{i+1},
\ldots,x_n)$. Put
\begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation}
Then the composition of (12) with (35) is again a substitution of type (12), in which now only the $u_{i\kappa}$ are replaced by $w_{i\kappa}=u_{i\kappa}-v_\kappa$, and more generally $u_{i+\lambda,\kappa}$ by $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$. If the substitution (35) carries the, by hypothesis transformed, ideal $\aideal$ into $\bideal$, then $\bideal$ is obtained from $\aideal$ simply by replacing the $u_{\mu\nu}$ by $w_{\mu\nu}$ and adjoining the $v$; and by the same process the ideals $\bideal_1,\bideal_2,
\ldots$ defined by $\bideal$ arise from $\aideal_1,
\aideal_2,
\ldots$. Conversely $\aideal_\lambda$ is obtained from $\bideal_\lambda$ by $v=0$; therefore the ideals $\aideal_\lambda$ and $\bideal_\lambda$ are simultaneously zero ideals or simultaneously different from the zero ideal.

Now again let $\aideal_1\ne0;
\ldots;\aideal_i\ne0;\aideal_{i+1}=0$, and hence also $\bideal_1\ne0;
\ldots;\bideal_i\ne0;\bideal_{i+1}=0$. Let $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ be an associated zero-system of $\aideal$. Define $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$. Then $\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ is, by (35), a zero of $\bideal$. Hence if $H^{(i)}(z,x)$ denotes the greatest common divisor of all polynomials from $\bideal_i$, which may be assumed integral and primitive in the $v$, then by the last part of Theorem XII, $H^{(i)}(z,x)$ has the factor
\(
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}),
\)
and to every zero of $\aideal$ occurring after adjoining $x_{i+1},\ldots,x_n$ there corresponds such a factor. It must be shown that this \emph{exhausts the factorization of $H^{(i)}(z,x)$}, i.e. that no factor $H^{(i)}_1$ can be separated from $H^{(i)}$ which does not decompose into linear factors in \emph{$z$ and $v$}. If this were the case, then because of the assumed primitivity in $v$, $H^{(i)}_1$ would contain at least one linear factor $z_i-\bar{\bar z}_i$, where $\bar{\bar z}_i$ belongs to an algebraic extension field of $\mathsf{P}(u,v,x_{i+1},
\ldots,x_n)$. If $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ is the corresponding zero of $\aideal$, then it must coincide with one of the \emph{finitely} many zeros of $\aideal$ that occur after adjoining $x_{i+1}\ldots x_n$, and so it must be independent of $v$. Hence $\bar{\bar z}_i$ necessarily contains the $v$ linearly, not algebraically or rationally non-linearly; contrary to the assumption, another linear factor $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})$ in \emph{$z$ and $v$} can be split from $H^{(i)}_1$. Thus the explicit decomposition is
\[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\]
Since \NFolio{22}{77}the degree of $H^{(i)}$ and the individual exponents $\alpha_\lambda$ must agree with the corresponding ones for $D^{(i)}(x)$ -- for $H^{(i)}$ arises from $D^{(i)}$ by the specialization $u_{\mu\nu}=w_{\mu\nu}$, and $D^{(i)}$ from $H^{(i)}$ by the specialization $v=0$ -- this decomposition also shows that, because the indeterminates $u_{\mu\nu}$ are adjoined to $\mathsf{P}$, every zero $\bar x_i$ of $D^{(i)}$ occurring in the elimination starting from $\aideal$ corresponds to a greatest common divisor from $\aideal_{i-1}\ldots\aideal_1$ \emph{that is respectively linear}, or to a power of such; hence in each case \emph{only one} associated zero-system $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ of $\aideal$ is obtained.\footnote{It should be pointed out that the successive elimination given here, in contrast to Kronecker's method, depends only on the given ideal $\aideal$ and is independent of every ideal basis; in particular this also holds for the exponents $\alpha_\lambda$. A complete execution of the elimination by this method would, according to Hentzelt, require the continuation of the procedure on the quotient $\aideal_i/D^{(i)}$, which may be omitted in view of the next section. (E. N.)}

\section*{§ 7. Resultant form and elimination theory.}

To establish the connection between the resultant form and elimination theory, apply the successive elimination of §~6 specifically to the \emph{quotient $\aideal=\mideal/\gideal_{i-1}$ of ideal by fundamental ideal of the $i-1$-st stage}. It must first be shown that this quotient is a transformed ideal. Now $\mideal$ is transformed and hence, by Theorem VI of §~3, so is $\gideal_{i-1}$. From
\[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\]
one obtains
\[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)}),
 \quad\hbox{hence also}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\]
or
\[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{hence}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal).
\]
This proves the divisibility of $H_\lambda(x)$ by $\mideal/\gideal_{i-1}$ and hence that this ideal is transformed, so that the elimination method of §~6 applies.

But (30), taking account of (28) -- §~4 -- shows that $C^{(i)}(x)$ is divisible by $\mideal/\gideal_{i-1}$, where $C^{(i)}(x)$ denotes any non-identically vanishing determinant of order $\rho$ from $\Mmod^*_{i-1}$. Since for $i>1$ this $C^{(i)}$ has \NFolio{22}{78}degree zero in $x_1$, the module $\mathfrak A_1$ corresponding to the ideal $\aideal=\aideal_1$ contains the polynomials $C^{(i)},x_1C^{(i)},
\ldots,x_1^{k_1-1}C^{(i)}$, and therefore $(C^{(i)})^{k_1}$ is divisible by $\aideal_2$; similarly $(C^{(i)})^{k_1k_2}$ is divisible by $\aideal_3$, and finally $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ by $\aideal_i$. Thus $\aideal_1,
\ldots,\aideal_i$ are \emph{different from the zero ideal}, as also holds for $i=1$. Let $D^{(i)}(x)$ now be the greatest common divisor of all polynomials from $\aideal_i$, which has degree $p_i>0$ only when $\aideal_{i+1}$ is the zero ideal. By the definition of $D^{(i)}(x)$, and taking into account the divisibility of $\aideal_i$ by $\aideal$, one obtains
\[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0.
\]
Thus $d^{(i+1)}D^{(i)}$ is a polynomial, free of $x_1\ldots x_{i-1}$, belonging to $\mideal/\gideal_{i-1}$. But $E^{(i)}(x)$ was defined (Theorem II and §~4), as the highest elementary divisor of $\Mmod_{i-1}$ or $\Mmod^*_{i-1}$, to be the greatest common divisor, in the polynomial sense, of all polynomials from $\mideal/\gideal_{i-1}$ that are free of $x_1\ldots x_{i-1}$. Therefore $d^{(i+1)}D^{(i)}$, and because of the regularity of $E^{(i)}(x)$ in $x_i$ also $D^{(i)}(x)$, is \emph{divisible by $E^{(i)}(x)$}.

The same argument can be carried out if the transformation (12) had from the beginning been composed with (35), that is, if the indeterminates $u_{\mu\nu}$ had been replaced by $w_{\mu\nu}$; this gives the divisibility of $H^{(i)}(z,x)$ by the corresponding $\bar E^{(i)}(z,x)$. Since, just as $D^{(i)}(x)$ and $H^{(i)}(z,x)$ pass into one another by specialization, so too do $E^{(i)}(x)$ and $\bar E^{(i)}(z,x)$, and also $R^{(i)}(x)$ and $\bar R^{(i)}(z,x)$, the multiplicity numbers in the decomposition into linear factors must also agree mutually. Taking into account, furthermore, that a power of $E^{(i)}(x)$ is divisible by $R^{(i)}(x)$, one obtains the following summary.

\medskip
\noindent\textbf{Theorem XIII.} \emph{If $R^{(i)}(x)$ is decomposed in an algebraic extension field of $\mathsf{P}(u,x_{i+1},
\ldots,x_n)$ into linear factors $x_i-\bar x_i$, then $\bar x_i$ can be completed in one and only one way to an associated value system $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ that is a zero of $\mideal/\gideal_{i-1}$ and consequently of $\mideal$. The finitely many zeros of $\mideal$ arising in this way from the linear factors of $R^{(i)}$ -- finitely many after adjoining $x_{i+1}\ldots x_n$ -- are collected by the explicit decomposition}
\begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation}
\emph{Because of the regularity of $\bar R^{(i)}(z,x)$ in $z_i$, this decomposition is preserved if the $x_{i+1}\ldots x_n$ adjoined to $\mathsf{P}(u)$ are replaced by arbitrary special value systems $\bar x_{i+1}\ldots\bar x_n$ from $\mathsf{P}(u)$ or from the algebraically closed field derived from it.}

This also accomplishes a \emph{separation of the zeros of $\mideal$ according to the individual factors of the resultant form}; the number of indeterminates $x$ adjoined to $\mathsf{P}(u)$ is also called the \emph{dimension} of the corresponding algebraic object.

If, in the decomposition of $\bar R^{(i)}(z,x)$ or of the corresponding $R^{(i)}(x)$, \NFolio{22}{79}the factors conjugate over $\mathsf{P}(u,x_{i+1}\ldots x_n)$ are collected together -- factors that for general $\mathsf{P}$ may be wholly or partially identical -- one obtains a decomposition of $R^{(i)}(x)$ into powers of polynomials irreducible over $\mathsf{P}(u,x_{i+1}\ldots x_n)$:
\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\]
By Theorem X, this decomposition corresponds to a representation $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$ such that $S^{(i)}_\mu(x)^{\beta_\mu}$ is equal to the norm of $\gideal_{i-1}$ with respect to the ideal $\fraks_\mu$, respectively to the norm of the module $\Gmod_{i-1}$ with respect to the module corresponding to $\fraks_\mu$. This clarifies the \emph{meaning of the exponents} $\beta_\mu$: in particular, if $\gamma_\mu$ is the degree of $S^{(i)}_\mu$, then the multiplicity $\beta_\mu\gamma_\mu$ is equal to the \emph{number of residue classes of $\gideal_{i-1}$ modulo $\fraks_\mu$ that are linearly independent over $\mathsf{P}(u,x_{i+1}\ldots x_n)$}.

Finally consider briefly the special case where $\mathsf{P}$ has characteristic zero. If the $u_{\mu\nu}$ are specialized to quantities $\bar u_{\mu\nu}$ from $\mathsf{P}$ in such a way that the $n$ determinants $C^{(i)}(x)$ $(i=1,2,
\ldots,n)$ remain regular in $x_i$,\footnote{Hentzelt assumes this specialization of the $u_{\mu\nu}$ from the start and therefore has to call upon much more complicated considerations to prove the decomposability of $H^{(i)}(z,x)$ and $\bar R^{(i)}(z,x)$ into \emph{linear factors in $z$ and $v$}. The exponents that occur there need not necessarily agree with the ones above. (E. N.)} then the regularity of $R^{(i)}$ is also preserved. Under this specialization, $R^{(i)}$ and likewise $\bar R^{(i)}(z,x)$ become a common divisor of all $\rho$-rowed determinants from $\Mmod^*_{i-1}$, though not necessarily the greatest common divisor. But the specialization can always be chosen so that this latter property also remains true. For, as the existence of the module basis shows, $\bar R^{(i)}(z,x)$ can also be characterized as the greatest common divisor of finitely many $\rho$-rowed determinants from $\Mmod^*_{i-1}$. The decomposition of the so specialized $\bar R^{(i)}(z,x)$ is then obtained simply by replacing the $u_{\mu\nu}$ by $\bar u_{\mu\nu}$ in (36), so that the whole elimination theory is preserved.

\begin{center}
(Received March 17, 1922.)
\end{center}
\PaperStart{23}{1923}{Algebraic and Differential Invariants}\Example{11}\NFolio{23}{177}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}

\providecommand{\D}{\Delta}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923), pp.~177--184
\end{center}

\begin{center}
{\Large\bfseries Algebraic and Differential Invariants.}\par
\vspace{0.45em}
Report following the lecture, Leipzig, September 18, 1922.\par
\vspace{1.0em}
By \textsc{Emmy Noether} in Göttingen.
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

If I am to report on the development of algebraic and differential invariants, then in both areas I should like to restrict myself to the critical period which, according to a remark of \textsc{Hilbert}, follows the naive and formal period. This critical period is characterized, for the algebraic invariants, by the name of \textsc{Hilbert} himself; for the differential invariants, by the name of \textsc{Riemann} --- or, in substantive terms: for the algebraic invariants by the arithmetical methods of algebra, which essentially developed around these questions and were able here to show their full sharpness; for the differential invariants by the methods of the formal calculus of variations. Thus I should like to report on the arithmetical methods with their significance beyond the special subject, while in the second part I can restrict myself to the subordination of the differential invariants to the algebraic ones, which is accomplished precisely in connection with the methods of the calculus of variations.

\textbf{1.} The \emph{algebraic invariants} are, as is well known, based on the \emph{general linear group} in $x_1,\ldots,x_n$:
\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{or briefly:}\qquad x=S(x'),}
where the $s_{ik}$ denote indeterminates, so that $\D=|s_{ik}|$ is non-zero. If now $f(a,x)$, $g(b,x),\ldots$ are forms in $x$, of degrees $\alpha,\beta,\ldots$, with indeterminates $a,b,\ldots$ as coefficients, then by means of (1) the \emph{induced transformation} of the $a,b,\ldots$ arises; for from
\[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\]
it follows that the $a',b',\ldots$ become linear homogeneous functions of the $a,b,\ldots$, whose coefficients are of degrees $\alpha,\beta,\ldots$ in the $s_{ik}$:
\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .}
By an \emph{invariant} one now understands an invariant with respect to the transformations (1) and (2); that is, a polynomial in the indeterminates $a,b,\ldots,x,y,\ldots$ --- where \NFolio{23}{178}also $y=S(y')$ --- which, under application of the transformations, reproduces itself up to a factor, a power of the substitution determinant:
\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).}
The coefficients of $I$ may be assumed to be rational, or even rational integers, since every invariant with coefficients in an arbitrary number field $P$ can be expressed linearly, with coefficients from $P$, by finitely many such special ones. Likewise it is no restriction to assume $I$ separately homogeneous in each series, since here again every invariant can be assembled as a sum of finitely many such special ones.

It should be noted that conversely (1) and (2) are again determined by the requirement (3). As \textsc{Ostrowski} and \textsc{Schur} have recently shown,\footnote{A. \textsc{Ostrowski} and I. \textsc{Schur}, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922), and related, not yet published work of \textsc{Ostrowski}.} the induced transformations can also be characterized as the totality of the linear transformations, separated in each individual series, which --- apart from certain specifiable exceptions --- are admitted by an arbitrary invariant $I$ free of the $x,y,\ldots$.

The product of two invariants is again an invariant, but the sum is one if and only if the weight --- the exponent $\varrho$ in (3) --- agrees. If, however, one restricts oneself to transformations of determinant one, then any sum is again an invariant and also exhausts all invariants with respect to the so restricted group. One therefore obtains an integral domain, indeed a \emph{homogeneous integral domain}, that is, a domain for which membership of a polynomial implies membership of its homogeneous components separately --- which here again amounts to the separately homogeneous invariants according to (3).

Here arises the fundamental problem around which invariant theory, and arithmetical algebra in general, has developed: \emph{Is this integral domain finite, that is, does it possess a finite integrity basis $I_1,\ldots,I_k$ such that every invariant can be expressed as a polynomial in $I_1,\ldots,I_k$, $I=G(I_1,\ldots,I_k)$.} \textsc{Hilbert}'s solution of the problem --- \textsc{Gordan}'s proof for the binary case does not admit an extension because of its unmanageable symbolic computations, and the \textsc{Mertens-Hilbert} proof does not do so because of its use of the decomposition of a binary form into linear forms --- rests on reducing \NFolio{23}{179}the question of the integrity basis to that of the ideal basis. I should like to sketch the train of thought briefly here, emphasizing the arithmetical fundamental ideas, and then to go on to three connected circles of questions: actual construction of the basis by finitely many steps; finiteness questions for subgroups; finiteness questions taking integer coefficients into account.

\textbf{2.} I recall the \emph{definition of an ideal} for (finite) algebraic number fields. A system $\ma$ of numbers of the field is called an ideal if
\PXXIIIitem{1}{$\ma$ is contained in the domain $\mo$ of all integers of the field,}
\PXXIIIitem{2}{together with $\alpha$ and $\beta$, the difference $\alpha-\beta$ also belongs to $\ma$,}
\PXXIIIitem{3}{together with $\alpha$, $\lambda\alpha$ also belongs to $\ma$, where $\lambda$ is understood to be any element of $\mo$.}
And, as is well known, the theorem holds that every ideal has an \emph{ideal basis}: $\ma=(\alpha_1,\ldots,\alpha_k)$; that is, there are finitely many elements $\alpha_1,\ldots,\alpha_k$ from $\ma$ such that, by means of 2. and 3., $\ma$ is derivable from $\alpha_1,\ldots,\alpha_k$; thus $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ exhausts all elements from $\ma$.\footnote{That $k$ can be reduced to two is irrelevant for what follows.}

This definition of an ideal rests only on the fact that $\mo$ forms an integral domain; the concept of ideal, and likewise that of ideal basis, therefore remains literally the same when $\mo$ is replaced by an arbitrary integral domain.

\textsc{Hilbert}'s finiteness proof now decomposes into the following three theorems:
\PXXIIIitem{1}{In the domain of all polynomials in $n$ indeterminates with coefficients in a field of rationality, the ideal-basis theorem holds for every ideal --- and consequently also for every arbitrary system $\mS$.}
\PXXIIIitem{2}{A homogeneous integral domain $\mJ$ of polynomials is finite if and only if the ideal-basis theorem holds in $\mJ$.}
\PXXIIIitem{3}{For the domain of invariants $\mJ$, the ideal-basis theorem holds in the sharpened form that every ideal basis formed with respect to the domain of all polynomials is at the same time an ideal basis in $\mJ$, so that beside}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{one always has}\qquad
 I=i_1I_1+\cdots+i_kI_k
\]
where the $A$ denote polynomials in the $a,b,\ldots,x,y,\ldots$, and the $i$ denote invariants.

The proof of 1. rests, in principle, on the same arguments as in the algebraic number field; in both cases the existence of the ideal basis follows directly from a general theorem on \NFolio{23}{180}modules of linear forms.\footnote{Compare my comparative report on the arithmetical theory of algebraic functions. Jahresber. 28 (1920), p. 187 and note 2), p. 188.} From 1. the existence of the ideal basis follows directly for every finite integral domain of polynomials; for homogeneous domains, the converse is also easy to see. Only in 3. are special properties of invariants used; namely, in \textsc{Hilbert}, 3. follows from a known theorem on the $\Omega$-process, whereas recently E. \textsc{Fischer} has shown that 3. can --- on the basis of other general theorems --- already be obtained from the property of the general linear group that, along with every transformation, it also contains the contragredient one, or its complex conjugate.\footnote{E. \textsc{Fischer}, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915, and Leipzig lecture.}

\textbf{3.} The \emph{actual construction of the basis} rests on a further arithmetical transformation of the notion of finiteness by drawing on the theory of \emph{function fields}. The following holds:
\PXXIIIitem{4}{An integral domain $\mJ$ of polynomials is finite if and only if there is contained in $\mJ$ a finite subdomain $\mJ'$ such that $\mJ$ is integral over $\mJ'$; every integrity basis of $\mJ'$ is then supplemented by a fundamental system of these algebraically integral quantities to a basis of $\mJ$.\footnote{\textsc{Hilbert} shows (Über die vollen Invariantensysteme, Math. Annalen 42 (1893), § 1 and 2) that these facts follow from the assumed finiteness; conversely, that finiteness follows from algebraically integral dependence follows from the existence of the rational basis (E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), § 12).}}
If, specifically, as in the case of the invariants, one deals with homogeneous domains $\mJ$ for which the ideal-basis theorem holds in the sharper form 3., then such a domain $\mJ'$ is derivable from some always-existing finitely many polynomials $I_1,\ldots,I_s$ as an integrity basis, from whose vanishing the vanishing of all polynomials from $\mJ$ follows. This fact is again based on a general theorem of ideal theory:
\PXXIIIitem{5}{To every ideal $\ma$ of polynomials there belongs an ordinary rational integer $r$ such that for every ideal $\mb$ which vanishes at all zeros of $\ma$, $\mb^r$ is divisible by $\ma$.}

In the case of invariants, one can determine an \emph{upper bound for the degrees} of $I_1,\ldots,I_s$, and thus also for their number $s$, depending only on the degrees of the basic forms under consideration. At this point, again, special properties of invariants \NFolio{23}{181}are used; the relevant theorem says that a numerically specialized system of basic forms has a non-zero invariant if and only if $\D=|s_{ik}|$ is integral over the transformed coefficients.

From this upper bound K. \textsc{Hentzelt}\footnote{I shall shortly publish the work from his posthumous papers.} has determined an \emph{upper bound for the degrees of the invariants of the integrity basis}, again depending only on the degrees of the basic forms. He succeeds in doing this by giving, for the \emph{exponent} $r$ in 5., an \emph{upper bound} depending only on the number and the highest degree of the polynomials of an ideal basis of $\ma$, independent of the coefficients of these polynomials, and computable from the given numbers in finitely many steps. In principle the problem posed is thereby completely settled; admittedly the bound given is quite high. Thus, for a ternary quadratic form, where the discriminant --- that is, an invariant of degree 3 --- already forms the basis of all invariants free of the $x$, according to \textsc{Hilbert} and \textsc{Hentzelt} one reaches high into the millions.

\textbf{4.} In the finiteness question for invariants of \emph{subgroups} of the general linear group, only partial results have so far been reached. The method rests almost exclusively on reducing the invariants of subgroups to simultaneous invariants of the general linear group, according to the procedure used by \textsc{Study} for the orthogonal group. This has been carried out by \textsc{Weitzenböck} for motion invariants and affine invariants, and by \textsc{Deruyts} for semi-invariants and shear invariants;\footnote{For literature references, compare \textsc{Weitzenböck}'s encyclopedia article on invariant theory; III E 1.} the question of the reach of this method is still undecided. \textsc{Fischer}'s remark mentioned at the end of 2. likewise solves the finiteness problem for a series of subgroups; in particular, it thereby gives the simplest proof for the orthogonal group. But the example of semi-invariants shows --- as \textsc{Fischer} has recently pointed out\footnote{Leipzig lecture and Math. Zeitschrift.} --- that for subgroups, despite finiteness, the sharper form 3. for the ideal basis need not be fulfilled.

Interpreted in the sense of field theory, the finiteness question present here leads to \textsc{Hilbert}'s problem of \emph{relatively integral functions}, that is, to the question whether such integral domains as consist of the totality of the polynomials of a field of rational functions are always finite. In this direction lies the fact, provable by elementary means, that for the invariants of finite \NFolio{23}{182}groups a distinguished integrity basis can be given directly --- the system of coefficients of the Galois resolvent.\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} The question whether the finiteness theorem for invariants can be sharpened with respect to \emph{integer coefficients} is also not yet settled in general. To be sure, as \textsc{Hilbert} showed, the ideal-basis theorem also holds for the domain of all polynomials with integer coefficients; and likewise the connection 2. between ideal basis and integrity basis remains valid;\footnote{From this connection it follows in particular that the decomposition theorems of general ideal theory hold for all finite integral domains, as I developed them in Math. Ann. 83 (1921).} but the proof for the sharpened version 3. --- which is not necessary --- fails. For the case of \emph{binary invariants}, \emph{finiteness over the integers} can be proved;\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.} the proof, which represents a strengthening to integer coefficients of the binary \textsc{Mertens-Hilbert} finiteness proof, uses, besides the theorem on ideal bases with integer coefficients, also the decomposition of binary forms into linear forms, and therefore does not permit transfer to more indeterminates. On similar foundations, by contrast, \emph{finiteness over the integers} for the \emph{invariants of finite groups} follows, as a sharpening of the proof mentioned above, although now again only an existence proof and no actual specification of the basis results.\footnote{§ 4 of the work cited under 11).} Here too, only a further development of the theory of function fields and of general ideal theory will presumably lead to the goal.

\textbf{6.} I now pass to the \emph{differential invariants} and to the question raised in the introduction concerning their reduction to the theory of algebraic invariants.\par The underlying group is, as is well known, defined by means of $x_i=x_i(y)$ as:
\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .}
To pass to the transformations induced by (4), one may begin with an arbitrary function $f(x,d x)=g(y,d y)$; by requiring the invariance of $\delta f,\delta^2f,\ldots$ with respect to (4), one obtains the transformations for the derivatives of $f$ with respect to $x$ and $d x$. If one restricts oneself, for instance, to forms homogeneous in the $d x$:
\[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\]
then the $a'$ are linear in the $a$, the $\frac{\partial a'}{\partial y}$ are linear in the $a$ \NFolio{23}{183}and $\frac{\partial a}{\partial x}$, and so on:
\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right),\ldots}
and the question is one of invariance with respect to the transformations (4) and (5). Here all the quantities occurring,
$
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$
are to be regarded as indeterminates, so the determinant of each individual transformation is certainly non-zero. Only when the formally completed theory is applied to special functions does the question arise of restriction to such functions that the transformations remain uniquely reversible in a certain domain and that a sufficient number of differential quotients exist, exactly as in the algebraic case, under numerical specialization, the determinant $|s_{ik}|$ must be assumed non-zero.

Under this treatment of all arguments occurring as indeterminates, one is thus dealing with a special linear group, not directly accessible to the ordinary algebraic methods, in which the transformations of $d x$ and $a'=A_0(a)$ agree with (1) and the induced (2). The question arises whether, perhaps quite generally, by the \emph{introduction of new arguments}, the transformations (4) and (5) can be \emph{reduced} to the general linear group (1) and the thereby \emph{induced transformations} (2).

This is in fact the case. The higher differentials $d^2x,\ d\delta x\ldots$ are to be replaced by the Lagrange derivatives arising from the variational problem belonging to $f(x,d x)$, and by further combinations formed from them by polarization (connections in the sense of \textsc{Weyl} and \textsc{Schouten}), all of which are cogredient to the $d x$, so that their transformation is given by the general linear group (1). The quantities $\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$ (or, more generally, the derivatives of the homogeneously assumed $f$ with respect to $x$ and $d x$), however, are to be replaced by the coefficients of certain forms arising from the ``normal forms of the higher variations'' by the above elimination of the $d^2x,\ d\delta x\ldots$, and of their ``covariant derivatives''
\[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\]
and since the $[\Omega_i^{(k)}]$ are invariants with respect to (4) and (5) which depend only on the $d x$ and $\delta x$, these coefficients satisfy the algebraically induced transformations (2).\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten. 1918.} Through this \emph{reduction theorem}, \NFolio{23}{184}the theory of differential invariants is subordinated to algebraic invariant theory.

The series of the $[\Omega_i]$ breaks off with $[\Omega_\alpha]$ if $f(x,d x)$ is a homogeneous form of degree $\alpha$ in the $d x$. For quadratic forms, $[\Omega_2]$ becomes identical with \textsc{Riemann}'s curvature form, and the formation process indicated here is exactly the one given by \textsc{Riemann} in the Latin prize essay, which \textsc{Lipschitz}, independently of this and in connection with \textsc{Riemann}'s habilitation lecture, also developed.\footnote{Compare also my account of \textsc{Riemann} and \textsc{Lipschitz} in no. 28 of the second part of \textsc{Weitzenböck}'s encyclopedia article mentioned under 7).} The proof of the reduction theorem, which \textsc{Christoffel} and \textsc{Ricci} had carried out computationally for quadratic differential forms, rests on the introduction of ``\textsc{Riemann} normal coordinates'', which transform the extremals emanating from a point into straight lines; since thereby to an arbitrary transformation of the $x$ there corresponds a linear transformation of the normal coordinates, these determine the passage to the general linear group.

The question arises whether such a reduction theorem also exists when, following \textsc{Weyl} and \textsc{Schouten}, the group is defined not by a variational problem but only by a \emph{connection}; that is, when, corresponding to the Lagrange derivatives, expressions $\psi_i(d\delta x,d x,\delta x)$ are set up through which the elimination of the higher differentials is achieved, with the restriction, unnecessary in itself, that the $\psi_i$ should be linear in the $d x$ being added in analogy with quadratic differential forms (for arbitrary homogeneous $f(x,d x)$, the polarized Lagrange derivatives are merely homogeneous of first degree in $d x$). By the requirement of cogredience of $\psi$ to the $d x$, the transformation of their coefficients is induced, and thus, in analogy with (5), the group is fixed. For invariants of the lowest orders, \textsc{Weitzenböck} has confirmed the reduction theorem computationally in the \textsc{Weyl} case; a general approach is still lacking.\footnote{Compare: \textsc{Weyl}, Raum, Zeit, Materie; \textsc{Schouten}, Math. Zeitschr. 13 (1922); \textsc{Weitzenböck}, Sitzungsber. d. Wiener Akademie, 1920 and 1921.}

\begin{center}
(Received October 26, 1922.)
\end{center}
\endgroup

\PaperStart{24}{1923}{Elimination Theory and General Ideal Theory}\NFolio{24}{229}

\relax
\begin{center}
Math. Ann. 90 (1923), pp. 229--261\\[0.9em]
{\Large\bfseries Elimination Theory and General Ideal Theory.}\\[1.0em]
By\\[0.45em]
Emmy Noether in Göttingen\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

In what follows the question is the placement of elimination theory -- in the arithmetical form that I gave to Hentzelt's presentation\footnote{Kurt Hentzelt, Zur Theorie der Polynomideale und Resultanten. Edited by E. Noether. Math. Ann. 88 (1922), pp. 53--79; cited H.-N.} and that may be described as an ideal theory in the polynomial domain -- within general ideal theory,\footnote{E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), pp. 24--66; cited Ideal Theory.} and, at the same time, a new foundation of the parts referring to zeroes. The basic concepts of both theories are briefly assembled in § 1, as are those of field theory,\footnote{E. Steinitz, Algebraische Theorie der Körper, J. f. M. 137 (1910), pp. 167--309; cited Steinitz.} so that I can refer to them here.

The classification and the new foundation group themselves around four questions: the arithmetical formulation of the concept of dimension; the theory of zeroes; the connection between the decomposition theorems for norms and elementary divisors and those of general ideal theory; the characterization of prime ideals and \protect\Example{81}primary ideals by norm and elementary-divisor form.

The arithmetical formulation of the \emph{concept of dimension} (§ 4) is given by chains of prime ideals, the arithmetical equivalent of the fact that on surfaces there are curves, and on curves there are points. This arithmetical formulation, which is proved identical with the parameter definition of elimination theory, can be transferred with a slight modification to arbitrary ring domains and, together with the transfer of certain parts of the other questions, gives there an exact insight into the structure of ideals, as I shall show elsewhere.

In H.-N. the question of \emph{zeroes} is, as usual, attacked directly for the given ideal, namely by going back to \NFolio{24}{230}successive elimination, whereby the character of verification is not entirely avoided. In contrast stands the route always taken for polynomials in one variable: one represents the given polynomial as a product of powers of prime functions (primary functions) and constructs, for each individual prime function, the field of zeroes as a field isomorphic to the residue-class field. The degree of the prime function gives the degree of this field; the degree of the primary function, however, whose zeroes coincide with those of the prime function, gives the degree of the ring of residue classes modulo this primary function. If, for each prime function, one passes to the Galois field, one obtains the decomposition into linear factors; and with this, for the originally given polynomial, the question of zeroes, decomposition into linear factors, and multiplicity is settled. Quite correspondingly, here (§ 3) the system of residue classes modulo a prime ideal is extended, by forming quotients, to the residue-class field, and a field of zeroes is constructed that is isomorphic to it. This field of zeroes contains a subfield generated by adjoining indeterminates -- say $x_{i+1},\ldots,x_n$; the degree of the norm gives the degree with respect to this subfield; at the same time, by passage to the Galois field, the decomposition of the elementary-divisor form and hence of the norm into linear factors is obtained. For the corresponding primary ideal, however, the zeroes are the same; the decomposition is also given along with it, since the norm becomes a power of the elementary-divisor form of the prime ideal (§ 2); the degree of the norm gives the degree of the ring of residue classes modulo the primary ideal with respect to the subfield derived from the indeterminates.

Thus the question of zeroes of an arbitrary ideal is reduced to the \emph{connection between the decomposition theorems for norms and elementary divisors and those of general ideal theory} (§ 5). The fact that the zeroes of the ideal are composed from those of its individual associated prime ideals corresponds to the decomposition of the norm into greatest primary factors, which become equal to powers of the elementary-divisor form of the individual associated prime ideals;\footnote{This parallelism between elimination theory and general ideal theory is not fulfilled in Kronecker's elimination theory; compare H.-N., note 4).} thereby the decomposition into linear factors is accomplished for the norm in general. Multiplicity, however, receives its interpretation in H.-N. by means of the fundamental ideals and their components; the degree of a greatest primary factor of the norm is made equal to the number of linearly independent residue classes -- after adjoining $x_{i+1},\ldots,x_n$ -- of the fundamental ideal of $(i-1)$-st stage modulo a component of the fundamental ideal of $i$-th stage. Now the fundamental ideal of $(i-1)$-st stage is \NFolio{24}{231}proved identical with the isolated component of the decomposition that is uniquely defined by all prime ideals of dimension higher than the $(n-i)$-th; and a component of the fundamental ideal of $i$-th stage is proved identical with the isolated component of the decomposition defined by the prime ideal corresponding to the factor of the norm and by all prime ideals of higher dimension. The degree of the corresponding factor of the norm becomes -- after adjoining $x_{i+1},\ldots,x_n$ -- equal to the degree of that subring of the residue classes of this component that consists only of classes of the fundamental ideal of $(i-1)$-st stage.

The \emph{characterization of the prime ideals and proper primary ideals} (§ 6) results as a direct consequence of the consideration of the residue-class fields. If the original coefficient domain is a perfect field, then prime functions correspond to the prime ideals as norm and elementary-divisor form, proper primary functions to the proper primary ideals, and conversely. For an imperfect field as coefficient domain only conditions can be given that are either necessary or sufficient; as examples show, the norm of a prime ideal can become properly primary, and the elementary-divisor form of a proper primary ideal can become a prime function. More precisely, in characteristic $p$ the norm of a prime ideal becomes the $p^g$-th power ($g\geqq0$) of its elementary-divisor form; whereas, for proper primary ideals whose elementary-divisor form is a prime function, the norm can become an arbitrary power, as examples again show. Finally, \emph{absolute prime ideals} are considered (§ 7), that is, those that remain prime ideals when the coefficient domain is extended to an algebraically closed field. For absolute prime ideals with coefficients from a (finite) algebraic number field, the characterization leads to the transfer of a theorem first stated by A. Ostrowski for absolute prime functions: the property of being a prime ideal is preserved modulo every prime ideal of the number field, with at most finitely many exceptions.

Let the analogy of the last question with ideal theory in algebraic number fields also be pointed out. As the elementary-divisor form of such an ideal one has to regard the least integral rational number divisible by the ideal (note 10), which for a prime ideal therefore always becomes a prime number, whereas conversely an ideal becomes a prime ideal as soon as its norm is a prime number; the proofs also run quite in parallel. The examples mentioned above thus show that, over an imperfect field, the analogue of prime ideals of higher degree and ramification ideals occurs, whereas over a perfect field there are only prime ideals of first degree and no ramification ideals.

\subsection*{§ 1. Basic Concepts of Elimination Theory, General Ideal Theory, and Field Theory}

\textbf{1. The domain.} Let $\bar{\mathfrak{J}}$ \NFolio{24}{232}denote the integral domain of all polynomials in $y_1,\ldots,y_n$ with coefficients from an abstractly defined field $\mathsf{P}$. Let the $y$ be subjected to a transformation with indeterminates $u_{\mu\nu}$ as coefficients:\footnote{The transformation is, with a view to § 3 and so on, somewhat more general than in H.-N.; all results there are thereby retained all the more.}
\srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n}
with inverse
\srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,}
and the $u_{\mu\nu}$, or -- what is equivalent because of mutual rational expressibility -- the $t_{\mu\nu}$, are adjoined to $\mathsf{P}$, so that the coefficient domain $\mathsf{P}(u)=\mathsf{P}(t)$ arises; let $\mathfrak{J}$ denote the integral domain of all polynomials in $x_1,\ldots,x_n$ with coefficients from $\mathsf{P}(u)$. The domains $\mathfrak{J}$ and $\bar{\mathfrak{J}}$ underlie elimination theory; ideals $\fraka,\frakb,\ldots$ in $\mathfrak{J}$ and $\bar{\fraka},\bar{\frakb},\ldots$ in $\bar{\mathfrak{J}}$ are considered. An ideal in an arbitrary ring is here defined in the usual way by the requirement that, together with $\alpha$ and $\beta$, it also contain $\alpha-\beta$, and, together with $\alpha$, also $\lambda\alpha$, where $\lambda$ is an arbitrary ring element; $\frako$ will always denote the unit ideal consisting of all elements.

\textbf{2. Transformed ideals.} An ideal $\frakm$ in $\mathfrak{J}$ is called transformed if it arises from an ideal $\barfrakm$ in $\bar{\mathfrak{J}}$ by means of (1) after adjoining the $u_{\mu\nu}$, or the $t_{\mu\nu}$. Thus $\frakm$ consists, when $\bar f(y)$ or $\bar g(y)$ runs through all polynomials in $\barfrakm$, of all linear combinations
\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\]
or also
\[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\]
in particular all $f_\lambda(x)=\bar f_\lambda(y)$ are contained, or, what amounts to the same thing, all $g_\lambda(x)=\bar g_\lambda(y)$. Since $f(x)$ respectively $g(x)$ are fixed only up to quantities from $\mathsf{P}(u)=\mathsf{P}(t)$, the $U_\lambda,T_\lambda$ may, without loss of generality, be assumed to be power products of the $u$, respectively the $t$. The polynomials $f(x),g(x)$ again pass into polynomials of $\frakm$ if $U,T$ are replaced by arbitrary other power products, in particular by interchanging the columns of (1), respectively the rows of (1'); hence $\frakm$ contains, together with any polynomial, all those arising from it by interchanging the $x$, provided only that the corresponding interchanges are carried out in the coefficients depending on $u$, respectively $t$. All \NFolio{24}{233}ideals occurring in what follows are to be assumed transformed unless the contrary is expressly stated. Non-transformed ideals pass, by composing (1) with $x_i=v_{i1}z_1+\cdots+v_{in}z_n$, into transformed ideals in the polynomial domain of the $z$ with coefficients from $\mathsf{P}(u,v)$, whereas for transformed ideals this composition amounts merely to replacing the $u_{\mu\nu}$ by bilinear combinations of the $u,v$.

\textbf{3. Notation.} By $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ we shall throughout understand polynomials in $\mathfrak{J}$ that are free of $x_1,\ldots,x_{i-1}$.

\textbf{4. Fundamental ideals.} To every ideal $\frakm$ there are assigned $n$ fundamental ideals $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$ by the following stipulation: the fundamental ideal of $(i-1)$-st stage, $\frakg_{i-1}$, contains all and only those polynomials $G(x)$ for which there exists a polynomial $b^{(i)}\ne 0$ -- in general varying with $G(x)$ -- such that $b^{(i)}G(x)\equiv0(\frakm)$. From the existence of the ideal basis follows also the existence of at least one $B^{(i)}$, fixed for all $G(x)$, so that
{\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 . \tag{2}
\end{equation}}
The fundamental ideals of transformed ideals themselves become transformed ideals (H.-N., Theorem VI). The fundamental ideal of $i$-th stage $\frakg_i$ is also defined as the ideal into which $\frakm$ passes when $x_{i+1},\ldots,x_n$ are adjoined to $\mathsf{P}(u)$, provided one restricts oneself -- which then means no loss of generality -- to polynomials integral in $x_{i+1},\ldots,x_n$; $\frakg_0$ is always equal to the unit ideal $\frako$.

\textbf{5. Module representation of ideals, elementary divisors and individual norms.} If every polynomial $f(x)$ is regarded as a linear form in the power products $\xi$ of $x_1,\ldots,x_{i-1}$, with polynomials $a^{(i)}$ as coefficients, then the ideal $\frakm$ passes into a module $\frakM_{i-1}$ of linear forms with respect to the domain of the $a^{(i)}$; that is, $\frakM_{i-1}$ contains, together with any two linear forms, also their difference, and, together with a linear form $l(\xi)$, also $a^{(i)}l(\xi)$ for arbitrary $a^{(i)}$. As fundamental module of such a module $\frakM$ one denotes the totality of linear forms $g(\xi)$ for which $b^{(i)}g(\xi)\equiv0(\frakM)$, $b^{(i)}\ne0$; hence the fundamental ideal $\frakg_{i-1}$ passes, under the module representation, into the fundamental module $\frakG_{i-1}$ of $\frakM_{i-1}$. $\frakM_{i-1}$ and $\frakG_{i-1}$ depend on infinitely many indeterminates $\xi$, in such a way that in each individual linear form only finitely many of these indeterminates occur. $\frakM_{i-1}$ has the characteristic property that, after adjoining $x_{i+1},\ldots,x_n$ to $\mathsf{P}(u)$, it has only \emph{finitely many elementary divisors different from unity}; that is, after this adjunction $\frakG_{i-1}$ and $\frakM_{i-1}$ admit a basis representation -- with $\zeta$ denoting new indeterminates, connected with the $\xi$ by invertible linear transformations integral in $x_i$, in such a way that in $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}only finitely many of these indeterminates occur at a time --
{\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}}
where each $E_\mu^{(i)}$ divides the preceding one (H.-N. (24) and (28)).

The \emph{highest elementary divisor} $E^{(i)}$ is also defined as the greatest common divisor -- in the polynomial sense -- of all $B^{(i)}$ occurring in (2); it can be assumed integral and primitive in $x_{i+1},\ldots,x_n$, and is then regular in $x_i$, that is, $E^{(i)}$ contains the term $x_i^\lambda$ with non-zero coefficient, if it is of degree $\lambda$ in the $x$.

The product $R^{(i)}$ of all elementary divisors occurring in (3) is called the norm of $\frakG_{i-1}$ with respect to $\frakM_{i-1}$, or also the \emph{individual norm} of the ideal $\frakm$; in symbols, taking account of the fact that $\frakm$ passes into $\frakg_i$ when $x_{i+1},\ldots,x_n$ are adjoined:
\begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*}
As (3) shows, after adjoining $x_{i+1},\ldots,x_n$, $R^{(i)}$ becomes equal to the determinant of the transition substitution from $\frakG_{i-1}$ to $\frakM_{i-1}$, and the degree of $R^{(i)}$ gives the number of residue classes, linearly independent over $\mathsf{P}(u,x_{i+1},\ldots,x_n)$, of $\frakG_{i-1}$ modulo $\frakM_{i-1}$, hence of $\frakg_{i-1}$ modulo $\frakg_i$; $R^{(i)}$ can be assumed integral and primitive in $x_{i+1},\ldots,x_n$, and is then regular in $x_i$. $R^{(i)}$ can be computed as the greatest common divisor -- in the polynomial sense -- of all $\varrho$-rowed determinants of a module $\frakM^*_{i-1}$, always existing, of rank $\varrho$, having the property that the residue-class system $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ is isomorphic to $\frakG_{i-1}\mid\frakM_{i-1}$, where $\frakG^*_{i-1}$ is understood as the fundamental module of $\frakM^*_{i-1}$ (H.-N., Theorem VII and § 5).

\textbf{6. Elementary-divisor form and norm (resultant form) of ideals.} The product $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ of all highest elementary divisors is called the \emph{elementary-divisor form}, and the product $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ of all individual norms the \emph{norm} (resultant form)\footnote{In H.-N. only the term resultant form is used; the term norm corresponds to the arithmetical properties.} of $\frakm$. The elementary-divisor form and the norm are divisible by the ideal; the norm is divisible by the elementary-divisor form, and a power of the latter by the norm. More generally one still has:
{\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i),
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{and consequently}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i),
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{(H.-N., Theorem VIII),} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}}
and further: if $\frakm$ is divisible by $\frakn$, and the norms $R_\frakm$ and $R_\frakn$ agree, then \emph{the ideals $\frakm$ and $\frakn$ also agree} (H.-N., Theorem IX). Taking into account that, for a divisor of $\frakm$, agreement of $R^{(1)},R^{(2)},\ldots$ entails agreement of the fundamental ideals $\frakg_1,\frakg_2,\ldots$, and that \NFolio{24}{235}always $\frakg_0=\frako$, one obtains correspondingly: if $\frakn$ is a \emph{proper divisor} of $\frakm$, then the first individual norm of $\frakn$ that differs from the corresponding one of $\frakm$ becomes a \emph{proper divisor}.\footnote{On the other hand, later factors of $R_\frakn$ can become multiples of the corresponding factors of $R_\frakm$; for instance always when $\frakm$ is a prime ideal and $\frakn$ is not the unit ideal.} \emph{If $\frakm$ contains a polynomial $G^{(i)}\ne0$}, then by definition $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ are equal to the unit ideal; consequently, by the property of individual norms stated in 5, namely to determine the number of linearly independent residue classes, $R^{(1)},\ldots,R^{(i-1)}$ become equal to \emph{unity}; hence also $E^{(1)},\ldots,E^{(i-1)}$ become equal to \emph{unity}.

\textbf{7. Decomposition of the individual norms and elementary divisors; components of the fundamental ideals.} By a prime function one understands a polynomial irreducible with respect to $\mathsf{P}(u)$; by a primary function, the power of a prime function. A proper primary function is one that is not at the same time a prime function, where therefore powers higher than the first are involved. A decomposition of a polynomial into greatest primary factors is one in which every factor is a primary function, but the product of any two factors is no longer primary.\footnote{The definition of prime function and primary function could also be formulated in exact analogy with 11 by replacing only the word ideal by polynomial. The greatest primary factors are the analogue of the greatest primary components of the decomposition in 12.} To the decomposition of the individual norm $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ into greatest primary factors $Q_\lambda^{(i)}$ there corresponds a representation of $\frakg_i$ as a least common multiple
\(
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha],
\)
such that $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$; here $\frakr_\lambda$ possesses $\frakg_{i-1}$ as its fundamental ideal of $(i-1)$-st stage, and agrees with its fundamental ideal of $i$-th stage; the $\frakr_\lambda$ are called the \emph{components of the fundamental ideals}. The highest elementary divisor of $\frakr_\lambda$ becomes equal to the greatest common divisor -- in the polynomial sense -- of $Q_\lambda^{(i)}$ and $E^{(i)}$, hence equal to a greatest primary factor of $E^{(i)}$. The $\frakr_\lambda$ are uniquely determined by their behavior, stated above, with respect to the fundamental ideals and by the requirement that either the individual norm or the highest elementary divisor should be a greatest primary factor of $R^{(i)}$ respectively $E^{(i)}$ (H.-N., Theorem X).

\textbf{8. Concept of dimension.} To the ideal $\frakm$ the highest dimension $n-i$ is assigned if $R^{(i)}$ is the first individual norm different from unity -- or, what by 6 is equivalent, if $\frakg_i$ is the first fundamental ideal different from the unit ideal; the dimension $-1$ is assigned to the unit ideal $\frako$. If there is only \emph{one} individual norm $R^{(i)}$ \NFolio{24}{236}different from unity, so that $\frakg_i=\frakg_{i+1}=\cdots=\frakm$, then the highest dimension is also called simply the dimension of $\frakm$. If $\frakm$ contains a polynomial $G^{(i)}\ne0$, then it is of highest dimension at most $n-i$, as the remark at the end of 6 shows. If $\frakm$ has highest dimension $n-i$ and $\frakn$ is a divisor of $\frakm$, it follows that $\frakn$ has highest dimension at most $n-i$.

\textbf{9. Norm (resultant form) and zeroes.} By zeroes of an ideal $\frakm$ one understands all systems of values of $x_1,\ldots,x_i$ belonging to a suitable algebraic extension field of $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ ($i=1,2,\ldots,n$) for which -- after adjoining $x_{i+1},\ldots,x_n$ to the coefficient domain -- all polynomials from $\frakm$ vanish. To each factor $R^{(i)}$ of the norm (resultant form), under this adjunction, there correspond as many zeroes of $\frakm$ as the degree of $R^{(i)}$ indicates; and $R^{(i)}$, written in bilinear combinations $w_{\mu\nu}$ of the $u_{\mu\nu}$ and further indeterminates $v$, admits the explicit decomposition:
\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\}^{\lambda_\nu}, \notag
\end{equation}
where $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ denotes a system of associated zeroes (H.-N., Theorem XIII; a new foundation will be given in § 3). Thus among the zeroes of an ideal of highest dimension $n-i$ there are zeroes depending on $(n-i)$ parameters, but none depending on more parameters; this proves the agreement of the concept of dimension given in 8 with the usual formulation.

\textbf{10. The ring domain of general ideal theory.} The underlying domain is to be a commutative ring in which the \emph{theorem of the finite chain} holds: every chain of ideals $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$, where each $\fraka_\lambda$ is a proper divisor -- divisor in the ideal sense -- of the immediately preceding one, breaks off after finitely many terms. This requirement is equivalent to the other, that every ideal possesses an ideal basis (Ideal Theory, Theorem I), and is therefore fulfilled in particular for the polynomial domain. In the following numbers 11, 12, 13, this general ring domain is assumed.

\textbf{11. Prime ideals and primary ideals.} An ideal $\frakp$ is called a prime ideal if from the divisibility of a product by $\frakp$ follows the divisibility of at least one factor; $\frakq$ is called a primary ideal -- or primary -- if from the divisibility of a product by $\frakq$ follows the divisibility of one factor or of a power of every factor. In symbols:
\[
 \mathfrak{a}\not\equiv0(\frakp),\quad \mathfrak{b}\not\equiv0(\frakp)\quad\hbox{implies}\quad \mathfrak{a}\mathfrak{b}\not\equiv0(\frakp);
\]
\[
 \mathfrak{a}\not\equiv0(\frakq),\quad \mathfrak{b}^\varkappa\not\equiv0(\frakq)\ \hbox{for every power }\varkappa\quad\hbox{implies}\quad \mathfrak{a}\mathfrak{b}\not\equiv0(\frakq).
\]
To every primary ideal $\frakq$ there is one and only one associated prime ideal $\frakp$, which is a divisor of $\frakq$ and a power of which is divisible by $\frakq$, $\frakq\equiv0(\frakp)$, $\frakp^\rho\equiv0(\frakq)$; here $\frakp$ consists of all ring elements of which a power is divisible by $\frakq$. As the definition shows, every prime ideal is at the same time a primary ideal; proper primary ideals mean those that are not at the same time prime ideals, so that $\rho>1$.

\textbf{12. The decomposition theorem.} A \NFolio{24}{237}representation $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$ of an ideal as a least common multiple is called shortest if no $\frakq$ divides the least common multiple of the others -- its complement; it is called a representation by greatest primary components if every $\frakq$ is primary, but the least common multiple of any two $\frakq$'s is not primary. Every ideal admits a shortest representation by \emph{finitely many greatest primary components}; for two different such representations, \emph{the number of components and the associated prime ideals, all of which are mutually distinct, agree}. The prime ideals thus uniquely determined are to be called the prime ideals, or associated prime ideals, of the ideal (Ideal Theory, Theorem IX).

\textbf{13. Isolated components of the decomposition.} An ideal $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ is called an isolated component of the decomposition of $\fraka$ if the $\frakq_{i_\lambda}$ occur in at least one shortest representation of $\fraka$ by greatest primary components and satisfy the condition that none of their associated prime ideals divides one of the other prime ideals of $\fraka$. The \emph{isolated components} of the decomposition are \emph{uniquely determined by their prime ideals}; in particular the isolated greatest primary components are uniquely determined (Ideal Theory, Theorem XIII).

\textbf{14. Characteristic, perfect and imperfect fields, extension of the first kind.} A field $\Omega$ is said to have characteristic zero if the prime field contained in $\Omega$ and derived from the unit is of the type of the field of rational numbers; it has characteristic $p$ if this prime field is of the type of the residue-class system modulo a prime number $p$. A field $\Omega$ is called perfect if every prime function with coefficients from $\Omega$ decomposes in a suitable extension field into distinct linear factors; otherwise it is called imperfect. Every field of characteristic zero is perfect; a field of characteristic $p$ is perfect if and only if, together with every element, it also contains its $p$-th root. A prime function in an imperfect field is an integral function of degree $r$ in $x^{p^f}$, and decomposes in a suitable extension field into $p^f$-th powers of $r$ distinct linear factors; $f$ is called the exponent. A prime function is said to be of the first kind if it decomposes in a suitable extension field \NFolio{24}{238}into distinct linear factors, so that the exponent $f$ is zero; an extension is called of the first kind if every element is of the first kind, that is, is a zero of a prime function of the first kind. Every extension that arises by adjoining an element of the first kind is of the first kind; over perfect fields there are only extensions of the first kind (Steinitz, § 11 and § 13).

\textbf{15. Reduced degree and exponent of a finite extension.} If $\mathfrak{L}$ is a finite extension of an imperfect field $\Omega$, then $\mathfrak{L}$ contains a subfield $\mathfrak{L}_0$ of degree $r$ that is of the first kind with respect to $\Omega$ and consists of all and only the elements of the first kind in $\mathfrak{L}$. The $p^f$-th power of every element of $\mathfrak{L}$ belongs to $\mathfrak{L}_0$, and there are elements in $\mathfrak{L}$ that are exactly of degree $rp^f$. $r$ is called the reduced degree, $f$ the exponent of the finite extension (Steinitz, § 14, 1 and § 14, 5).

\subsection*{§ 2. Elementary-Divisor Form and Norm of the Prime Ideals and Primary Ideals. Divisors of the Prime Ideals}

From now on we shall throughout be concerned with the polynomial domain defined in § 1, 1. First it is to be shown that, also for prime ideals and primary ideals, one may restrict oneself to transformed ideals, according to

\textbf{Lemma I.} \emph{The transformed ideal $\frakp$ of a prime ideal $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ becomes a prime ideal; the transformed $\frakq$ of a primary ideal $\bar{\frakq}$ in $\bar{\mathfrak{J}}$ becomes a primary ideal. In other words, the property of being a prime ideal or a primary ideal is preserved when the $u_{\mu\nu}$ are adjoined to $\mathsf{P}$.}

Indeed suppose that $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, where $\fraka$ and $\frakb$ need not be transformed ideals; say $a(x)\not\equiv0(\frakp)$ and $b(x)\not\equiv0(\frakp)$, with $a(x)$ and $b(x)$ polynomials from $\fraka$ and $\frakb$. By inversion of (1) according to (1') one obtains -- with $T$ understood, without loss of generality, as power products of the $t_{\mu\nu}$ --
\[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\]
and at least one $\bar a_j(y)$ and one $\bar b_j(y)$ must fail to be divisible by $\bar{\frakp}$. Let, for example, $\bar a_r(y)\not\equiv0(\bar{\frakp})$ and $\bar b_s(y)\not\equiv0(\bar{\frakp})$ be the respective highest terms under some lexicographic ordering of the $T$'s; then also $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$, and consequently $a(x)b(x)\not\equiv0(\frakp)$ and hence $\fraka\frakb\not\equiv0(\frakp)$, proving that $\frakp$ is prime. The proof evidently rests on the fact that the residue-class system modulo a prime ideal forms a ring without zero divisors, a property preserved by adjoining indeterminates.

Correspondingly suppose that $\fraka\not\equiv0(\frakq)$ and $\frakb^\varkappa\not\equiv0(\frakq)$ for \NFolio{24}{239}every power $\varkappa$; then from the existence of the ideal basis it follows that there must exist an $a(x)$ from $\fraka$ and a $b(x)$ from $\frakb$ such that $a(x)\not\equiv0(\frakq)$ and $b(x)^\varkappa\not\equiv0(\frakq)$ for every power $\varkappa$; for under the contrary assumption, a power of $\frakb$ would be divisible by $\frakq$.

Putting $a(x)b(x)=c(x)$, let $\fraka^*,\frakb^*,\frakc^*$ denote the ideals respectively derived from the coefficients $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ of $a(x),b(x),c(x)$. Then $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$ for every power $\varkappa$, since otherwise $b(x)^\varkappa$ would be divisible by $\frakq$; because $\fraka^*\not\equiv0(\bar{\frakq})$, one must also have $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$ for every power $\lambda$. But by the Dedekind-Mertens theorem\footnote{Compare H.-N., p. 63 and note 13).} there exists an exponent $h$ such that $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$; hence $\frakc^*\not\equiv0(\bar{\frakq})$. This gives $c(x)\not\equiv0(\frakq)$ and consequently $\fraka\frakb\not\equiv0(\frakq)$, proving that $\frakq$ is primary.

Also in representing an ideal as a least common multiple one may restrict oneself to transformed ideals, according to

\textbf{Lemma II.} \emph{From a representation $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ in $\bar{\mathfrak{J}}$ follows a representation $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$ in $\mathfrak{J}$, where $\frakc_\lambda$ denotes the transformed ideal of $\bar{\frakc}_\lambda$. In particular, therefore, in every shortest representation by greatest primary components (§ 1, 12.) these may be assumed transformed.}

Indeed $\frakm$ is divisible by $[\frakc_1,\ldots,\frakc_\alpha]$, since every polynomial $f(x)$ from $\frakm$ -- after multiplication, if necessary, by a suitable power of $u_{\mu\nu}$ -- is of the form $\sum U_i\bar f_i(y)$, where each $\bar f_i(y)$, as a polynomial from $\barfrakm$, is by assumption divisible by all the $\bar{\frakc}_\lambda$. Conversely, if $f(x)$ is divisible by every $\frakc_\lambda$, then it has the above form and is therefore divisible by $\frakm$. Thus if one starts from a decomposition into greatest primary components in $\bar{\mathfrak{J}}$, one obtains a decomposition $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ in $\mathfrak{J}$; here the $\frakq$, as transformed ideals of primary ideals, are primary by Lemma I, and they are greatest primary components, since distinct associated prime ideals $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ correspond to distinct $\frakp$ in $\mathfrak{J}$.

We now need a first characterization of prime ideals and primary ideals by elementary-divisor form and norm, still without complete separation of prime and primary. In exact analogy with ideal theory in algebraic number fields,\footnote{As the highest elementary divisor of ideals in algebraic number fields one has to regard the least integral rational number divisible by the ideal, hence in particular the prime number divisible by a prime ideal or the prime-power divisible by a primary ideal (a power of a prime ideal). In fact every ideal $\fraka^*$ is also a module $\mathfrak{A}^*$ of linear forms in the elements $\omega_1,\ldots,\omega_n$ of a field basis, with $(\omega_1,\ldots,\omega_n)$ the fundamental module of $\mathfrak{A}^*$; the least integral rational number divisible by $\fraka^*$ therefore becomes the highest elementary divisor of this module $\mathfrak{A}^*$, whereas the norm of $\fraka^*$ becomes the product of all elementary divisors of $\mathfrak{A}^*$.}

\NFolio{24}{240}\textbf{Theorem I.} \emph{The elementary-divisor form of a prime ideal becomes equal to a prime function, and the norm to a power of this prime function. For primary ideals, elementary-divisor form and norm become primary functions, namely powers of the same prime function, which itself is the elementary-divisor form of the associated prime ideal. For prime ideals and primary ideals, highest dimension coincides with dimension simpliciter; this dimension agrees for a primary ideal and its associated prime ideal.}

Theorem I is evidently fulfilled for the unit ideal, whose elementary-divisor form and norm become unity. Now let the prime ideal $\frakp$ have highest dimension $(n-i)$; by (4), § 1, 6, one obtains
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp),\quad\hbox{but}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\]
since otherwise $\frakp$ would, by § 1, 8, have highest dimension at most $n-i-1$. Hence $\frakg_i\equiv0(\frakp)$, so that $\frakp$ is identical with its fundamental ideal of $i$-th stage and consequently also with $\frakg_{i+1},\frakg_{i+2},\ldots$. Thus $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$, $R^{(i+2)},\ldots$ become equal to unity, and hence also $E^{(i+1)},E^{(i+2)},\ldots$, as divisors of $R^{(i+1)},R^{(i+2)},\ldots$; therefore the elementary-divisor form becomes equal to $E^{(i)}$, which must be equal to a prime function $P^{(i)}$. For by § 1, 5 and taking into account that $\frakg_{i-1}$ becomes the unit ideal, $E^{(i)}$ is defined as the greatest common divisor -- in the polynomial sense -- of all $B^{(i)}$ divisible by $\frakp$; from $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$ it would follow that $E^{(i)}$ must divide one of its factors $C_1^{(i)}$ or $C_2^{(i)}$. Since, however, a power of $E^{(i)}$ is divisible by $R^{(i)}$, $R^{(i)}$ becomes a power -- possibly the first power -- of this prime function $P^{(i)}$; at the same time $R^{(i)}$ becomes the norm of $\frakp$. Since only one individual norm $R^{(i)}$ different from unity occurs, the highest dimension of $\frakp$ finally agrees with its dimension simpliciter.

Correspondingly, let the primary ideal $\frakq$ have highest dimension $n-i$; then, as above,
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq),\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\]
for every power $\varkappa$; and consequently, as above, $\frakq=\frakg_i$, its elementary-divisor form is $E^{(i)}$, its norm is $R^{(i)}$, and its highest dimension is its dimension simpliciter. This dimension agrees with that of the associated prime ideal; for from $\frakp^\rho\equiv0(\frakq)$, $\frakq\equiv0(\frakp)$ it follows that \NFolio{24}{241}the dimension $(n-i)$ of $\frakp$ is at most equal to that of $\frakq$, and that of $\frakq$ at most equal to that of $\frakp^\rho$; from $(P^{(i)})^\rho\equiv0(\frakp^\rho)$, where $P^{(i)}$ denotes the elementary-divisor form of $\frakp$, the latter highest dimension is found to be at most $n-i$, and thus $n-i$ is the dimension of $\frakp$ and $\frakq$. From $(P^{(i)})^\rho\equiv0(\frakq)$ it follows further that $E^{(i)}$ -- as the greatest common divisor of all $B^{(i)}$ from $\frakq$ -- becomes a power of $P^{(i)}$, which may also be the first power, and that the same holds for $R^{(i)}$. This proves Theorem I in all its parts.

A characterization of prime ideals by means of the concept of dimension is given by

\textbf{Theorem II.} \emph{A prime ideal has no proper divisor of the same highest dimension; conversely, every ideal with this property is prime.}

The proof rests on

\textbf{Lemma III.} \emph{If a prime ideal $\frakp$ of polynomials with coefficients from a field $\Omega$ has only finitely many residue classes linearly independent over $\Omega$, then $\frakp$ has no proper divisor different from the unit ideal; in other words, the residue-class system modulo $\frakp$ forms a field.}

The hypothesis says that there is a finite number $k$ such that among any $(k+1)$ residue classes there is a linear dependence with coefficients from $\Omega$ -- more precisely, with coefficients from the residue-class field $(\Omega)$ represented by all elements of $\Omega$ -- but that at least one system of $k$ residue classes linearly independent over $(\Omega)$ exists. It follows immediately that all residue classes can be expressed linearly by any chosen system of $k$ linearly independent ones. Now let $\fraka$ be a proper divisor of $\frakp$, and let $a(z)\not\equiv0(\frakp)$ be a polynomial from $\fraka$; from $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ it follows that
\(
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp);
\)
that means that, together with the residue classes of $f_1,\ldots,f_k$, the residue classes of $af_1,\ldots,af_k$ also form a system of $k$ linearly independent ones, through which in particular the unit class can be linearly represented. Hence $\fraka$ is the unit ideal; expressed differently, the residue-class system forms a field, since for $a(z)\not\equiv0(\frakp)$ there is always an $f(z)$ such that $1\equiv a(z)f(z)(\frakp)$.

For the proof of the first part of Theorem II it remains only to observe that every prime ideal of dimension $(n-i)$ -- more generally every ideal of highest dimension $(n-i)$ -- has only finitely many residue classes linearly independent over $\mathsf{P}(u;x_{i+1},\ldots,x_n)$, namely, by § 1, 5, as many as the degree of $R^{(i)}$ indicates, since here $\frakg_{i-1}$ becomes the unit ideal. Every proper divisor $\fraka$ of $\frakp$ therefore becomes the unit ideal when $x_{i+1},\ldots,x_n$ are adjoined to $\mathsf{P}(u)$; expressed differently, the fundamental ideal of $i$-th stage of $\fraka$ becomes the unit ideal, which means that the highest dimension of $\fraka$ is at most $n-i-1$. In order that the assertion also \NFolio{24}{242}hold for a non-transformed ideal $\fraka$ as divisor, one has only to pass, according to § 1, 2, to a new transformed domain.

Conversely suppose now that $\frakp$ has no proper divisor of the same highest dimension $n-i$, and let $\fraka\not\equiv0(\frakp)$ and $\frakb\not\equiv0(\frakp)$, with $\fraka$ and $\frakb$ again assumed to be transformed ideals. Then, by hypothesis, since $(\fraka,\frakp)$ and $(\frakb,\frakp)$, as greatest common divisors -- in the ideal sense -- become proper divisors of $\frakp$, one has
\[
 G^{(i+1)}\equiv0(\fraka,\frakp),\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp),\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\]
This gives
\[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp),\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\]
and consequently necessarily $\fraka\frakb\not\equiv0(\frakp)$, since otherwise $\frakp$ would have smaller highest dimension than $n-i$. Since $\fraka,\frakb$ are transformed ideals, $\bar{\frakp}$, and by Lemma I also $\frakp$, are prime ideals. This proves Theorem II.

\subsection*{§ 3. Zeroes of the Prime Ideals and Primary Ideals}

The passage to a direct foundation of the theory of zeroes (§ 1, 9.), at first for prime ideals, is formed by the following lemma, which extends Lemma III and is valid for prime ideals in arbitrary rings:

\textbf{Lemma IV.} \emph{The residue-class system modulo every prime ideal different from the unit ideal can be extended by quotient formation to a field, the residue-class field of the prime ideal.}

The residue-class system modulo an arbitrary ideal forms a ring, since sum, difference and product again belong to the system, and the associative, commutative and distributive laws are preserved on passage to residue classes. If the ideal is specifically prime, this ring has no zero divisors; for the definition of prime ideals (§ 1, 11.) says that the product of non-vanishing residue classes likewise does not vanish. If the prime ideal is different from the unit ideal, then this ring contains at least one element different from the zero element, and can therefore be extended to a field by quotient formation -- adjunction of pairs of elements;\footnote{Steinitz, § 3. The assumption of \emph{one} non-zero element in the original integral domain suffices, since then the existence of the unit is secured by quotient formation, and hence the original domain becomes a subdomain of the field; Steinitz assumes the existence of the unit in the integral domain.} thus the residue-class field is defined.

We first fix the notation that will be kept throughout what follows:

\textbf{Notation:} Residue classes shall generally be denoted by putting any representative of the class in parentheses, $(x),\ldots,(a(x)),\ldots$; similarly, fields of residue classes shall be denoted by parentheses. In particular, $(\mathsf{P})$, $(\mathsf{P}(u))$, $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ \NFolio{24}{243}denote the residue-class fields consisting of all and only those residue classes that can be represented by elements from $\mathsf{P}$, $\mathsf{P}(u)$, $\mathsf{P}(u,x_{i+1},\ldots,x_n)$.

We also recall the following: A field $\mathfrak{K}$ is said to have \emph{algebraic rank (transcendence degree)} $k$ with respect to a base field $\Omega$ if $\mathfrak{K}$ contains at least one system of $k$ quantities algebraically independent over $\Omega$ -- transcendental quantities -- but every $k+1$ quantities from $\mathfrak{K}$ are algebraically dependent over $\Omega$. If $\mathfrak{K}$ can be represented as an algebraic extension field of a subfield $\Omega(z_1,\ldots,z_s)$, where the $z$ are algebraically independent -- transcendental -- over $\Omega$, then necessarily $s=k$;\footnote{For a proof of this familiar fact valid in arbitrary characteristic, compare Steinitz, § 22, 9. -- On adjoining the $u$, the algebraic rank cannot increase, since only rational combinations of the original elements with coefficients from $\Omega(u)$ are involved; nor can it decrease, since every relation between elements of $\mathfrak{K}$ with coefficients from $\Omega(u)$ decomposes into finitely many relations with coefficients from $\Omega$.} likewise the algebraic rank of $\mathfrak{K}(u)$ over $\Omega(u)$ is equal to $k$ when $u$ denotes indeterminates not contained in $\mathfrak{K}$.

The construction of the field of zeroes now proceeds in complete analogy with the usual route for prime functions of one indeterminate,\footnote{Steinitz, § 6.} according to

\textbf{Theorem III.} \emph{To the residue-class field $(\mathfrak{K})$ of a prime ideal $\frakp$ of dimension $n-i$ there can be assigned, isomorphically, a field of zeroes $\mathfrak{K}$ of $\frakp$, which has algebraic rank $n-i$ -- depends on $n-i$ parameters -- and in particular can be regarded as a finite extension field of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. The isomorphism between $(\mathfrak{K})$ and $\mathfrak{K}$ includes that between $(\mathsf{P})$ and $\mathsf{P}$, $(\mathsf{P}(u))$ and $\mathsf{P}(u)$, and, when $x_{i+1},\ldots,x_n$ are taken as parameters, also that between $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ and $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. Conversely, every field of zeroes of algebraic rank $n-i$ -- depending on $n-i$ parameters -- is isomorphic to the residue-class field $(\mathfrak{K})$.}

Theorem III yields as a corollary the familiar theorem: \emph{If an ideal $\fraka$ vanishes in all zeroes of a prime ideal $\frakp$, then $\fraka$ is divisible by $\frakp$.}

For the proof, first note that the residue-class field $(\mathfrak{K})$ has algebraic rank $n-i$ with respect to $(\mathsf{P}(u))$. Indeed, the \NFolio{24}{244}classes $(x_{i+1}),\ldots,(x_n)$ are algebraically independent with respect to $(\mathsf{P}(u))$, since $\frakp$, being of dimension $n-i$, contains no polynomial free of $x_1,\ldots,x_i$; every further class, however, is dependent on these. For from the membership of the elementary-divisor form $P^{(i)}$ in $\frakp$ it follows, by § 1, 2., also for $\lambda=1,2,\ldots,i$ that polynomials belong to $\frakp$ which depend respectively on $x_\lambda,x_{i+1},\ldots,x_n$. Thus $(\mathfrak{K})$ becomes a finite extension field of $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; by § 1, 5. -- taking into account that $\frakg_{i-1}$ is equal to the unit ideal and $\frakg_i$, by Theorem I, to $\frakp$ -- the degree over this subfield is equal to the degree of the norm.

To pass to an isomorphic field of zeroes, one further observes that $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ are related isomorphically by assigning to each element of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ the residue class represented by that element. First, under this assignment, the integral domains consisting of polynomials in $x_{i+1},\ldots,x_n$ and respectively in $(x_{i+1}),\ldots,(x_n)$ correspond isomorphically, since $\frakp$ contains no polynomial free of $x_1,\ldots,x_i$, and therefore distinct polynomials from $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ correspond to distinct classes; from isomorphic integral domains, however, isomorphic fields arise by quotient formation. The isomorphic relation between $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ includes that between $\mathsf{P}$ and $(\mathsf{P})$, $\mathsf{P}(u)$ and $(\mathsf{P}(u))$. To extend this isomorphism to one between $(\mathfrak{K})$ and a field of zeroes $\mathfrak{K}$, let certain new elements $\bar{x}_1,\ldots,\bar{x}_i$ be assigned isomorphically to the classes $(x_1),\ldots,(x_i)$; that is, to each polynomial $(a(x))$ there corresponds a polynomial $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$, and sums and products correspond to sums and products. By quotient formation -- where one may restrict oneself to denominators from the subfield $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ respectively $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ -- to the residue-class field $(\mathfrak{K})$ there then corresponds a field $\mathfrak{K}$, a finite extension of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ of the degree of the norm; it can be called the field of zeroes. For the assignment says that $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ vanishes as soon as $f(x)\equiv0(\frakp)$. In place of $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, any other subfield of $(\mathfrak{K})$ arising by adjoining $n-i$ algebraically independent quantities could occur throughout the argument.

Conversely it is easy to show that every field of zeroes $\mathfrak{K}$ of algebraic rank $n-i$ is isomorphic to the residue-class field. Since $\mathfrak{K}$ can be derived rationally, with coefficients from $\mathsf{P}(u)$, from the quantities $\bar{x}_1,\ldots,\bar{x}_n$, among these quantities there must be $n-i$ algebraically independent, hence transcendental, elements with respect to $\mathsf{P}(u)$. In particular this must hold for $\bar{x}_{i+1},\ldots,\bar{x}_n$, since, because $P^{(i)}\equiv0(\frakp)$, it follows as above that $\mathfrak{K}$ is an algebraic extension field of $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$. Since by hypothesis $f(\bar{x})$ vanishes for every polynomial $f(x)$ in $\frakp$, to every class of the polynomial domain of the $(x)$ contained in $(\mathfrak{K})$ there corresponds one and only one element of $\mathfrak{K}$ which is a \NFolio{24}{245}polynomial in the $\bar{x}$; and sums and products correspond to sums and products. But different classes correspond to different elements of $\mathfrak{K}$; otherwise a non-zero class, and hence after suitable multiplication also a class represented by a polynomial from $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, would correspond to the element zero in $\mathfrak{K}$, and contrary to the hypothesis the quantities $\bar{x}_{i+1},\ldots,\bar{x}_n$ would satisfy an algebraic dependence. This assignment exhausts all polynomials in the $\bar{x}$ contained in $\mathfrak{K}$; by quotient formation -- where one may again restrict oneself to denominators from $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ respectively $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ -- isomorphic fields arise from these isomorphic integral domains.

Now let the ideal $\fraka$ vanish in all zeroes of $\frakp$, in particular also in all zeroes depending on $n-i$ parameters. If $a(x)$ is any polynomial from $\fraka$, then $a(\bar{x})$ vanishes; because of the isomorphism between $\mathfrak{K}$ and $(\mathfrak{K})$, the class $(a(x))$ is thus the zero class, and $a(x)$, hence $\fraka$, is divisible by $\frakp$. This proves Theorem III and its corollary.

To pass from Theorem III to the decomposition given in § 1, 9., first for prime ideals, and in order to be able to make more precise statements about the exponents, a further investigation of the elementary-divisor form is needed, according to

\textbf{Lemma V.} \emph{If in characteristic $p$ the elementary-divisor form $E^{(i)}$ of a prime ideal or primary ideal -- more generally, of an ideal $\fraka$ for which highest dimension and dimension simpliciter coincide -- has exponent $f$ with respect to $x_i$, hence is an integral function of $x_i^{p^f}$, then it also has exponent $f$ with respect to $x_{i+1},\ldots,x_n$ and with respect to the indeterminates $u_{\mu\nu}$ respectively $t_{\mu\nu}$ occurring in $E^{(i)}$. In particular, if the coefficient domain is a perfect field, the elementary-divisor form $P^{(i)}$ of a prime ideal always has exponent zero with respect to $x_i$, hence is a prime function of the first kind.}

For this it is to be observed that $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ becomes imperfect as soon as $\mathsf{P}$ is a perfect field of characteristic $p$, so that it does not follow directly from § 1, 14. that $P^{(i)}$ is of the first kind. Let $E^{(i)}$ have exponent $f$ with respect to $x_i$, but let it contain another indeterminate $x_{i+\lambda}$ with exponent $f'<f$. Then -- by interchanging the $u_{\mu\nu}$ respectively $t_{\mu\nu}$ -- there also exists, by § 1, 2., a non-zero polynomial $G^{(i)}$, divisible by the ideal, that is an integral function of $x_i^{p^{f'}}$, and which, by definition of the elementary-divisor form, is divisible by $E^{(i)}$. But since $G^{(i)}$ has the same degree as $E^{(i)}$, it must agree with $E^{(i)}$ up to a factor from $\mathsf{P}(u)$; hence necessarily $f'=f$. Thus $E^{(i)}$ -- which may be assumed integral and primitive in the $t_{\mu\nu}$ -- is of the form
\[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\]
where \NFolio{24}{246}the $T_\mu$ are power products of the $t$, and the $\bar h$ are divisible by $\bar{\fraka}$. Therefore one obtains a polynomial again belonging to $\fraka$ if in the $T_\mu$ every exponent of the individual $t$ is replaced by the greatest multiple of $p^f$ contained in it; as the displayed representation shows, this amounts to replacing, in $c_\lambda(t)$, every exponent of the $t$ by the greatest multiple of $p^f$ contained in it. By this substitution $E^{(i)}$ passes into a polynomial in $t,x_i,\ldots,x_n$ which, by definition, is divisible by $E^{(i)}$, and, because of the assumed primitivity, also with respect to the $t$; hence it must be identical with $E^{(i)}$, since the degree has increased in no argument. In particular, if $\mathsf{P}$ is perfect, then $E^{(i)}$, as an integral function of $x^{p^f},t^{p^f}$, is a $p^f$-th power; hence, if a prime ideal is involved, necessarily $f$ is zero, and the elementary-divisor form $P^{(i)}$ becomes a prime function of the first kind.

The decomposition is now given by

\textbf{Theorem IV.} \emph{The elementary-divisor form $P^{(i)}$ of a prime ideal admits, in the Galois field derived from the field of zeroes, the explicit decomposition:}
\[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\]
\emph{where $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ denotes in each case an associated system of zeroes of the original indeterminates $y$, independent of $t_{1i},\ldots,t_{ni}$; distinct $\nu$ correspond to distinct linear factors; and the exponent $\delta$ has the value one when $\mathsf{P}$ is perfect and the value $p^f$ ($f\geqq0$) when it is imperfect. Thereby, after adjoining new indeterminates $v$, the decomposition of the elementary-divisor form written in bilinear combinations of the $u$ and $v$ in place of the $u_{\mu\nu}$ is also determined:}
\[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\]
\emph{where $\delta$ has the same meaning as above. Likewise the decomposition of the norm of a prime ideal, or of a primary ideal with $\frakp$ as associated prime ideal -- as a power of $P^{(i)}$ -- is also given.}

As a corollary of Theorem IV one also obtains: \emph{If two prime ideals agree in their elementary-divisor form $P^{(i)}$, then they are identical.}

The \NFolio{24}{247}proof of Theorem IV will amount to proving that the elementary-divisor form $P^{(i)}$ is identical with the fundamental equation of the extension field $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ over $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$. First, to gain insight into the dependence on the indeterminates $u_{\mu\nu}$ respectively $t_{\mu\nu}$, pass to the residue-class field $(\bar{\mathfrak{K}})$ of $\bar{\frakp}$, which, by what was said in the definition of algebraic rank, must have algebraic rank $n-i$ with respect to $(\bar{\mathsf{P}})$, where $(\bar{\mathsf{P}})$ denotes the subfield represented by elements of $\mathsf{P}$. For $(\mathfrak{K})$ arises by adjoining the indeterminates $u$ respectively $t$ to a subfield isomorphic to $(\bar{\mathfrak{K}})$, obtained by quotient formation from all and only those classes representable by polynomials from $\bar{\mathfrak{J}}$, with $(\bar{\mathsf{P}})$ and $(\mathsf{P})$ corresponding to one another. The algebraic rank of $(\mathfrak{K})$ with respect to $(\mathsf{P}(u))$ is therefore equal to that of this subfield with respect to $(\mathsf{P})$, and hence, by the isomorphism, to that of $(\bar{\mathfrak{K}})$ with respect to $(\bar{\mathsf{P}})$. Since $(\bar{\mathfrak{K}})$ can be derived rationally, with coefficients from $(\bar{\mathsf{P}})$, from the classes $(y_1),\ldots,(y_n)$, there must be among these classes $(n-i)$ algebraically independent ones, and $(\bar{\mathfrak{K}})$ arises as a finite algebraic extension field of the subfield generated by adjoining these $(n-i)$ classes to $(\bar{\mathsf{P}})$.\footnote{This remark shows that Theorem III with its corollary could have been stated and proved directly for the field of zeroes $\bar{\mathfrak{K}}$ of $\bar{\frakp}$. Only by passing to the transformed ideal is it achieved that in the greatest primary components of equal dimension of an arbitrary ideal the same parameters occur among the zeroes; and only thereby does the connection with norm and elementary-divisor form of an arbitrary ideal result.}

If one adjoins only the indeterminates $t_{\sigma\tau}$ occurring in $x_{i+1},\ldots,x_n$, then again a residue-class field arises which contains the classes $(y_1),\ldots,(y_n)$ and $(x_{i+1}),\ldots,(x_n)$ and becomes a finite algebraic extension field of $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$; these are fields isomorphic to subfields of $(\mathfrak{K})$, not identical with them, since for different indeterminates the residue classes are represented by the same elements but are not identical, because they do not contain the same elements. Thus in the dependence of the classes $(y)$ on $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ only the indeterminates $t_{\sigma\tau}$ enter. Now form, by adjoining $t_{1i},\ldots,t_{ni}$, the class $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$; let $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ be the $r$ distinct conjugate values lying in the Galois field with respect to $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$. Then -- according as one is dealing with extensions of the first kind or not -- the product over the factors $t-(x_{i\nu})$, or over their $p^f$-th powers, is a prime function $(G)$ with respect to $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$; for, since there are elements of degree $r\cdot p^f$ (§ 1, 15.), $(x_i)$ must \NFolio{24}{248}necessarily be one such element, since every element arises by specializing the $t_{1i},\ldots,t_{ni}$; but $(x_i)$ is a zero of $(G)$. Passing to the isomorphic field of zeroes of $\frakp$ and to the Galois field derived from it, $G$ therefore admits a decomposition into linear factors $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$ respectively their $p^f$-th powers. Now, since $(G)$ vanishes for $t=(x_i)$, $G(x_i)$ is divisible by $\frakp$ and hence by $P^{(i)}$; and, as a prime function with respect to $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ and as primitive in $x_{i+1},\ldots,x_n$, $G(x_i)$ must become identical with $P^{(i)}$. Thus the first decomposition of Theorem IV is proved.

To pass to the second decomposition, note that the property of being, or not being, an extension of the first kind is preserved when indeterminates are adjoined. Therefore, after adjoining $v_1,\ldots,v_i$ and all the $t_{\mu\nu}$, form the class $(z)=(v_1x_1+\cdots+v_ix_i)$ and the conjugate classes $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$. Then the product over all $t-(z_\nu)$, or over their $p^f$-th powers, is again a prime function $(H)$ that vanishes for $t=(z)$. Hence $H$ is representable as a product of linear factors, as above, and is identical with the elementary-divisor form of the prime ideal derived from $\frakp$ by composing the transformation (1) with $z=v_1x_1+\cdots+v_ix_i$; this elementary-divisor form, however -- because of the mutual specialization -- is obtained from $P^{(i)}$ by replacing the $u_{\mu\nu}$ by certain bilinear combinations of the $u$ and $v$.\footnote{Compare H.-N., § 7.} With these decompositions, the decomposition of the norm as a power of $P^{(i)}$ is also given,\footnote{For extensions of the first kind, hence in particular over perfect fields, the first power is involved; over imperfect fields the $p^g$-th power is involved, as will be shown in § 6, Theorems XIII and XIV.} and likewise that of the norm and elementary-divisor form of a primary ideal with $\frakp$ as associated prime ideal.

Finally, if two prime ideals agree in their elementary-divisor form $P^{(i)}$, then, as a consequence of the above decomposition, they agree in their zeroes; hence they are mutually divisible by one another and are therefore identical.

\subsection*{§ 4. Arithmetical Formulation of the Concept of Dimension.}

A first formulation of the concept of dimension that is independent of the introduction of transformed ideals is given by

\textbf{Theorem V.} \emph{The dimension of a prime ideal is given by the algebraic rank of its residue-class field. The highest dimension of an ideal is equal to the highest of the dimension numbers of its associated prime ideals.}

The \NFolio{24}{249}first part of Theorem V was proved in the first remark to Theorem IV, where it was shown that the algebraic rank of the residue-class field $(\bar{\mathfrak{K}})$ of $\bar{\frakp}$ is equal to that of the residue-class field $(\mathfrak{K})$ of $\frakp$, hence equal to the dimension of $\frakp$, in agreement with § 1, 8. For the proof of the second part, let $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ be a shortest representation by greatest primary components. Then, first of all, no $\frakq$ as a divisor of $\frakm$ can possess higher dimension than $\frakm$. But the product of all $\frakq$ is divisible by $\frakm$, and therefore so is the product of all elementary-divisor forms of the individual $\frakq$'s. If, then, $n-i$ is the highest of the dimension numbers of the $\frakq$, then $\frakm$ contains a polynomial $G^{(i)}\ne0$ and can therefore not have dimension higher than $n-i$. The dimension numbers of the $\frakq$ agree, by Theorem I, with those of their associated prime ideals. Thus if, without introducing transformed ideals, one defines the dimension of a prime ideal by the algebraic rank of its residue-class field, then the second part of Theorem V gives the definition of the highest dimension of an arbitrary ideal.

In order, on the other hand, to grasp the concept of dimension by chains of prime ideals -- again independently of the introduction of transformed ideals -- one has, supplementing Theorem II, to show:

\textbf{Theorem VI.} \emph{Every prime ideal different from the unit ideal possesses -- after possible adjunction of indeterminates -- at least one prime ideal as divisor whose dimension has decreased by exactly one unit.}

Indeed, if $\frakp$ has dimension $(n-i)>0$ and $v$ denotes a new indeterminate, then
\(
 \frakc=(\frakp,x_i-v)
\)
is an ideal with the required property. This follows from an isomorphic correspondence. One has $\frakc=(\frakp^*,x_i-v)$, where $\frakp^*$ arises from $\frakp$ by replacing $x_i$ by the indeterminate $v$ and adjoining $v$ to the coefficient domain; the residue classes are likewise obtained by replacing the class $(x_i)$ by $(v)$. But $\frakp$ passes into itself when $x_i$ is adjoined to $\mathsf{P}(u)$; for from
\(
 h(x_i)f(x)\equiv0(\frakp),\quad h(x_i)\ne0
\)
one necessarily obtains $f(x)\equiv0(\frakp)$. Otherwise $\frakp$ would contain a polynomial depending only on $x_i$, and therefore also one depending only on $x_n$, and would thus, contrary to the supposition, have dimension at most zero. Under the assignment $v\sim x_i$, therefore, the zero class modulo $\frakc$ necessarily corresponds to the zero class modulo $\frakp$, and of course conversely as well. Hence there is an isomorphism between the residue-class system modulo $\frakp$ and that modulo $\frakc$; the latter has no zero divisors, so $\frakc$ is a prime ideal. Under this isomorphism the algebraic dependence between $(x_i)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ corresponds to a relation between $(x_{i+1}),\ldots,(x_n)$ with respect to $(\mathsf{P}(u,v))$, whereas for $\lambda=1,\ldots,i-1$ \NFolio{24}{250}the dependences between $(x_\lambda)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ remain as such, and hence do not further lower the algebraic rank. The algebraic rank has decreased by exactly one unit. If $\frakp$ was of dimension zero, $\frakc$ becomes the unit ideal; the above result therefore remains valid. In the original domain $\bar{\mathfrak{J}}$, consequently,
\(
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n),
\)
where $v_\lambda$ is put for $-t_{\lambda i}$, is an ideal of the required kind. If, in particular, $\mathsf{P}$ contains infinitely many elements, then $v,v_1,\ldots,v_n$ can always be specialized to elements of $\mathsf{P}$ in such a way that norm and elementary-divisor form, and hence the dimension of $\bar{\fraka}$, become equal to those of the specialized ideal $\frakb$;\footnote{Compare H.-N., the last paragraph of § 7.} the elementary-divisor form need not, however, remain a prime function. By Theorem V, $\frakb$ nevertheless possesses at least one associated prime ideal of the desired dimension; passing back again to $\bar{\mathfrak{J}}$, Theorem VI therefore holds there without adjoining any indeterminates.

Theorem II and Theorem VI immediately give the desired formulation according to

\textbf{Theorem VII.} \emph{A prime ideal $\frakp$ has dimension $n-i$ if -- after possible adjunction of indeterminates -- there exists at least one chain of $1+(n-i)+1$ prime ideals}
\[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\]
\emph{each of which is a proper divisor of the immediately preceding one, whereas no such chain with a larger number of members exists. This definition also holds in the original domain, and without introducing any indeterminates, when $\mathsf{P}$ contains infinitely many elements.}\footnote{This chain definition of dimension gives, in the case of an algebraic number field, dimension zero for the ordinary prime ideals, dimension $-1$ for the unit ideal, and dimension $1$ for the zero ideal. Indeed the latter also satisfies the definition of prime ideals: in a field a product of non-vanishing quantities is always different from zero. Theorem II remains valid, with this definition of dimension, in algebraic number fields.}

First it is clear that the last member of the chain must be equal to the unit ideal -- which satisfies the definition of a prime ideal -- since otherwise the chain could be lengthened by adjoining $\frako$; for $\frako$ itself Theorem VII gives dimension $-1$, in agreement with § 1, 8. Now let $\frakp$ be different from $\frako$ and of dimension $n-i$. Then the number of members of the chain can be at most $1+(n-i)+1$, since by Theorem II two prime ideals of the same dimension cannot occur. Conversely, by Theorem VI, after possible adjunction of new indeterminates, there exists at least one chain of this length, since the dimension has decreased by \NFolio{24}{251}exactly one unit at every member of the chain. If one takes Theorem VII as the definition of dimension -- a definition which plainly can be stated in exactly the same way in the original domain, and for which, by Theorem VI, the introduction of indeterminates becomes unnecessary when $\mathsf{P}$ contains infinitely many elements -- then the definition of the highest dimension of an arbitrary ideal is again given by the second part of Theorem V.

\subsection*{§ 5. Classification of the Fundamental Ideals and of Their Components in General Ideal Theory. Zeroes of Ideals.}

The question is the characterization of the fundamental ideals and their components (§ 1, 7.) by isolated components of the decomposition (§ 1, 13.) in the sense of general ideal theory. This characterization will show the parallelism between the decomposition theorems for norms and those of general ideal theory, and will make it possible to state, for arbitrary ideals, the theory of zeroes given in § 3 for prime ideals and primary ideals. For the fundamental ideals one has

\textbf{Theorem VIII.} \emph{The fundamental ideals $\frakg_i$ of $i$-th stage are the isolated components of the decomposition that are uniquely determined by the totality of the associated prime ideals of dimensions $n-1,n-2,\ldots,n-i$. If all associated prime ideals have the same dimension, then the ideal also has this dimension; that is, only one factor $R^{(i)}$ of the norm occurs. In general the norm has as many factors $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$ different from unity as different dimension numbers occur among the associated prime ideals.}

Precede the proof by

\textbf{Lemma VI.} \emph{If an ideal is represented as a least common multiple, $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$, then its fundamental ideal $\frakg_i$ is the least common multiple of the fundamental ideals $\frakh_i$ of $i$-th stage of the $\fraka$.}

For from
\[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\quad
\text{one obtains}
\quad
 b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\]
therefore $\frakg_i$ is divisible by $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$. Conversely, from
\[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\ne0
\]
one obtains
\[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\]
and hence the converse divisibility, proving the lemma.

Now let the associated prime ideals of $\frakm$ be ordered by dimension (some dimensions may of course be absent, $j_\lambda=0$):
\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\]
\NFolio{24}{252}where in general $\frakp_{\lambda,\kappa}$ denotes a prime ideal of dimension $n-\lambda$; let $\frakq_{\lambda,\kappa}$ be the corresponding primary ideal occurring in a fixed given decomposition of $\frakm$. Then by definition the fundamental ideal of $i$-th stage is equal to the unit ideal for all $\frakq_{\lambda,\kappa}$ for which $\lambda>i$, whereas for $\lambda\leqq i$ it is, by Theorem I, equal to $\frakq_{\lambda,\kappa}$. Therefore, by Lemma VI:
{\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}}
and this representation recognizes $\frakg_i$ as an isolated component of the decomposition, since none of the prime ideals belonging to $\frakg_i$ can divide one of the remaining prime ideals, all of which have lower dimension.

If, in particular, only associated prime ideals of dimension $n-i$ occur, then by (5) one has $\frakg_0,\ldots,\frakg_{i-1}$ equal to the unit ideal, while $\frakg_i=\frakg_{i+1}=\cdots=\frakm$; hence $R_\frakm=R^{(i)}$. If, however, prime ideals of different dimensions occur, say $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ are non-zero, then by (5):
\[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\]
whereas
\[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\]
therefore the factors $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$, and only these, are different from unity.\footnote{Taking Lemma II into account, Theorem VIII again implies that the fundamental ideals -- as least common multiples of transformed ideals -- become transformed ideals. Since Theorem VIII rests only on theorems from H.-N. where this fact is not used, this gives at the same time a new proof which reveals the internal reason. In H.-N. the theorem is used only in the theory of zeroes, which is newly developed here.}

By means of Theorem VIII, Theorem I sharpens to

\textbf{Theorem IX.} \emph{An ideal is primary if and only if its elementary-divisor form -- and therefore its norm -- is a primary function.}

That the condition is fulfilled for primary ideals was shown in Theorem I. Conversely, let the elementary-divisor form of $\frakm$ be given by $Q^{(i)}=(P^{(i)})^\rho$, where $P^{(i)}$ denotes a prime function. By Theorem VIII all prime ideals of $\frakm$ then have the same dimension $n-i$. From $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ one obtains:
\[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{hence}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{and therefore}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\]
Since all $\frakp_\lambda$ have dimension $n-i$ and $P^{(i)}$ is a prime function, $P^{(i)}$ becomes the elementary-divisor form of each $\frakp_\lambda$. Thus, by the corollary to Theorem IV, all $\frakp_\lambda$ coincide. Hence, since greatest primary components are involved, only one $\frakp$ can occur; $\frakm$ is primary, the special prime case for $\rho=1$ \NFolio{24}{253}not being excluded. Theorems VIII and IX lead to the classification of the components of the fundamental ideals as follows:

\textbf{Theorem X.} \emph{The component $\frakr_\lambda$ of the fundamental ideal $\frakg_i$ corresponding to the greatest primary factor $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ of $R^{(i)}$ is given by the isolated component of the decomposition which is uniquely determined by the associated prime ideals of dimensions $n-1,\ldots,n-i+1$ and by that prime ideal of dimension $n-i$ whose elementary-divisor form becomes equal to $P_\lambda^{(i)}$. Associated prime ideals and greatest primary factors of the norm correspond one-to-one.}

By § 1, 7. the $\frakr_\lambda$ agree with their fundamental ideal of $i$-th stage and possess $\frakg_{i-1}$ as fundamental ideal of $(i-1)$-st stage. Hence, by Theorem VIII respectively (5), they admit a shortest representation:
\(
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}],
\)
where all $\frakq$ have dimension $n-i$ and belong to distinct prime ideals. By the definition of $Q_\lambda^{(i)}$ -- taking into account that $\frakr_\lambda$ agrees with its fundamental ideal of $i$-th stage -- one has:
\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa}),
 \quad(\kappa=1,\ldots,t_\lambda)
\quad
\text{and consequently}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{hence}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})\\
 &\hbox{and therefore}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\]
from which, as in the proof of Theorem IX, it follows that in the representation of $\frakr_\lambda$ only \emph{one} $\frakq_\lambda$ and associated $\frakp_\lambda$ of dimension $n-i$ can occur, and that the elementary-divisor form of $\frakp_\lambda$ is given by $P_\lambda^{(i)}$. It remains to prove that $\frakp_\lambda$ is an associated prime ideal of $\frakm$ and that $\frakq_\lambda$ actually occurs in at least one representation of $\frakm$ by greatest primary components. Then $\frakr_\lambda$ is also recognized as the isolated component of the decomposition, since no prime ideal can divide another prime ideal of equal or lower dimension, namely as the component determined by $\frakp_\lambda$ and by all associated prime ideals of higher dimension. For this proof it suffices to show that $\frakq_\lambda$ occurs in a shortest representation of $\frakg_i$, since such a representation can always, by Theorem VIII, be completed to a shortest representation of $\frakm$. Thus it is enough to show that the representation
\(
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
\)
becomes a shortest one. If, for instance, $\frakq_\lambda$ divided its complement, so that $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ were divisible by $\frakq_\lambda$, then, because $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$, it would follow that a power of some $\frakq_\mu$ is divisible by $\frakq_\lambda$ for $\mu\ne\lambda$. Thus the associated prime ideals $\frakp_\mu$ and $\frakp_\lambda$, both of the same dimension, would have to coincide by Theorem II; but this is impossible, since their elementary-divisor forms $P_\mu^{(i)}$ \NFolio{24}{254}and $P_\lambda^{(i)}$ are distinct by definition. The representation of $\frakg_i$, to which by Theorem VIII all associated prime ideals of dimension $n-i$ correspond, further shows that to every such prime ideal there really corresponds a greatest primary factor of the norm. The one-to-one correspondence is therefore proved.

Theorem X immediately gives the transfer of Theorem IV according to

\textbf{Theorem XI.} \emph{The individual greatest primary factors $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ of the norm admit a product representation:}
\[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\]
\emph{where $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ represents in each case an associated system of zeroes of the associated prime ideal $\frakp_\lambda$, in the original indeterminates $y$, independent of $t_{1i},\ldots,t_{ni}$, and $\delta_\lambda$ has the value one or $p^{f_\lambda}$. Thus the decomposition of the norm into linear factors is completely given. The degree of $Q_\lambda^{(i)}$ gives the degree, over the residue-class subfield $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ obtained by quotient formation, of the subring of residue classes, represented by residue classes from $\frakg_{i-1}$, modulo the isolated component $\frakr_\lambda$; for primary ideals this is therefore the ring of all residue classes. When new indeterminates $v$ are adjoined, one further obtains the decomposition:}
\[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

Since $P_\lambda^{(i)}$ has been recognized by Theorem X as the elementary-divisor form of $\frakp_\lambda$, this is in fact only the substitution of the decomposition of Theorem IV. The remark on the degree is only another formulation of what was said in § 1, 5. and 7.\footnote{Likewise the formulation of multiplicity mentioned in note 2) of H.-N. is an immediate consequence of Theorem X. For, after adjoining $x_{i+1},\ldots,x_n$, the residue-class system $\frakg_{i-1}\mid\frakr_\lambda$ is isomorphic to $\frakt_\lambda\mid\frakr_\lambda$, where $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$ is put, as follows immediately from returning to modules of linear forms (H.-N., Theorem V), in view of the relative primality of the factors $Q_\mu^{(i)}$. Furthermore, $\frakt_\lambda\mid\frakr_\lambda$ is isomorphic to $\frakt_\lambda\mid\frakq_\lambda$; here $\frakt_\lambda$ arises from the complement of $\frakq_\lambda$ after adjoining $x_{i+1},\ldots,x_n$.}

\subsection*{§ 6. Characterization of Prime Ideals and Proper Primary Ideals by Elementary-Divisor Form and Norm.}

In Theorem IX primary ideals were characterized by elementary-divisor form and norm, but only in such a way that the prime case was to be \NFolio{24}{255}regarded as a special case of primary. We now need to separate prime ideals from proper primary ideals; the considerations will run parallel to those of § 3. Conditions that are either necessary or sufficient are easily stated according to

\textbf{Theorem XII.} \emph{A necessary condition for a prime ideal is that its elementary-divisor form be a prime function; a sufficient condition is that its norm be a prime function. In other words, the elementary-divisor form of a prime ideal is always a prime function, and the norm of a proper primary ideal is always a proper primary function.}

That the elementary-divisor form of a prime ideal is a prime function was already shown in Theorem I. Suppose now that the norm $R_\frakq$ is equal to a prime function. It is to be shown that, under this hypothesis, every proper divisor $\fraka$ of $\frakq$ has lower highest dimension; then $\frakq$ is recognized as a prime ideal by Theorem II. Indeed, by § 1, 6. the first factor of the norm $R_\fraka$ that differs from the corresponding one of $R_\frakq$ is a proper divisor. Since $R_\frakq=P^{(i)}$, the factor $R^{(i)}$ of $R_\fraka$ must therefore be equal to a proper divisor of $P^{(i)}$, hence to unity; $\fraka$ has lower highest dimension.

A second simple proof rests on the following lemma, on which the next theorem also rests:

\textbf{Lemma VII.} \emph{The system of residue classes represented by polynomials $H^{(i)}$ modulo the elementary-divisor form $E^{(i)}$ of a primary ideal -- more generally, of an ideal that has only associated prime ideals of dimension $n-i$ -- is isomorphic to a subsystem of the residue classes modulo this ideal. The degree of the elementary-divisor form gives the degree of this residue-class system with respect to the quotient field $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$.}

Indeed, one defines a correspondence by assigning to one another the classes represented by the same polynomials $H^{(i)}$; sums and products correspond to sums and products. The assignment is also one-to-one. For all polynomials $H^{(i)}$ belonging to the zero class modulo the ideal are, by definition, divisible by $E^{(i)}$; hence the zero class corresponds to the zero class modulo $E^{(i)}$, and conversely as well.

Now let the norm of an ideal be a prime function $P^{(i)}$, hence identical with the elementary-divisor form. The degrees of the residue-class systems modulo the elementary-divisor form $P^{(i)}$ and modulo $\frakq$ therefore agree with respect to $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; the subsystem isomorphic to the residue-class system modulo $P^{(i)}$ therefore exhausts the residue classes modulo $\frakq$, and since this system can have no zero divisors, $\frakq$ is a prime ideal.

In general Theorem \NFolio{24}{256}XII cannot be sharpened to necessary and sufficient conditions, as will be shown below by examples. This is possible, however, when the coefficient domain $\mathsf{P}$ is a perfect field (§ 1, 14.), according to

\textbf{Theorem XIII.} \emph{If the coefficient domain $\mathsf{P}$ is a perfect field, then norm and elementary-divisor form of a prime ideal become prime functions and consequently identical; norm and elementary-divisor form of a proper primary ideal become proper primary functions. Thus, over a perfect field, the condition that the elementary-divisor form be a prime function is necessary and sufficient for a prime ideal; in the condition the norm may also stand in place of the elementary-divisor form.}

Taking Theorem XII into account, Theorem XIII will be proved once it is shown that over a perfect field the ideal becomes prime as soon as its elementary-divisor form is a prime function, and that then the norm is equal to this prime function. In Lemma V, § 3, it was shown that, over a perfect field, the elementary-divisor form becomes a prime function of the first kind as soon as it is a prime function at all. Therefore let $(\mR)$ denote the residue-class field obtained by adjoining $(x_i)$ to $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, that is, $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ modulo $P^{(i)}$. Then $(x_i)$ is a zero of the prime function of the first kind $(P^{(i)})$, and hence, as for example Lagrange's formula shows, $(y_1),\ldots,(y_n)$ are contained in $(\mR)$. The subsystem of the residue classes modulo the ideal $\frakq$ under consideration that is isomorphic, by Lemma VII, to $(\mR)$ -- where only denominators from $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ occur -- therefore contains the residue classes $(y_1),\ldots,(y_n)$ and hence exhausts the residue-class system modulo $\frakq$. Since, being isomorphic to $(\mR)$, it can have no zero divisors, $\frakq$ is a prime ideal. The degree of this residue-class field $(\mathfrak{K})$ of $\frakq$ with respect to $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ is equal to the degree of the norm of $\frakq$; on the other hand, by the isomorphism with $(\mR)$, it is equal to the degree of the elementary-divisor form $P^{(i)}$. Thus norm and elementary-divisor form must agree.

For imperfect coefficient domains Theorem XII still allows the following sharpening:

\textbf{Theorem XIV.} \emph{If the coefficient domain $\mathsf{P}$ is an imperfect field of characteristic $p$, then the norm of a prime ideal is the $p^g$-th power of the elementary-divisor form; one has $0\leqq g\leqq(i-1)f$, where $f$ denotes the exponent of the elementary-divisor form and $n-i$ the dimension of the prime ideal.}

Theorem XIV amounts to the assertion that the residue-class field $(\mathfrak{K})$ of $\frakp$ has degree $p^g$ ($g\geqq0$) with respect to the subfield $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ isomorphic to $(\mR)$. This follows directly from the Steinitz theorems stated in § 1, 15., more precisely from

\textbf{Lemma VIII.} \emph{Let $\mathfrak L$ be a finite extension of the imperfect field $\Omega$ of reduced degree $r$ and exponent $f$; let $\mathfrak L_0$ be the field of the first kind contained in $\mathfrak L$, and let $\mathfrak M$ be an intermediate field between $\mathfrak L_0$ and $\mathfrak L$. Then the degree of every element of $\mathfrak L$ with respect to $\mathfrak M$ is a power of $p$, where $p$ denotes the characteristic of $\Omega$.}

For the $p^{f'}$-th power ($f'\leqq f$) of every element $z$ of $\mathfrak L$ belongs to $\mathfrak L_0$; hence $z$ is a zero of a prime function $G(t)=(t-z)^{p^{f'}}$ with coefficients in $\mathfrak L_0$. Let $H(t)=(t-z)^\delta$ be the prime function in $\mathfrak M$ \NFolio{24}{257}with zero $z$. Then $H(t)$ also has coefficients in $\mathfrak L_0(z)$, and therefore the coefficients of $H(t)$ belong to the intersection field of $\mathfrak M$ and $\mathfrak L_0(z)$, hence to an intermediate field between $\mathfrak L_0$ and $\mathfrak L_0(z)$. The degree of $z$ with respect to $\mathfrak M$ is therefore equal to the degree with respect to this intermediate field, and hence, as a divisor of $p^{f'}$, is a power of $p$.

For the proof of Theorem XIV it remains only to observe that the field $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ must have degree $r\cdot p^f$ with respect to $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, if $r$ denotes the reduced degree and $f$ the exponent of $(\mathfrak{K})$; and consequently the field of the first kind $(\mathfrak{K}_0)$ contained in $(\mathfrak{K})$ must be a subfield of $(\mR')$. Since there are elements of degree $r\cdot p^f$ in $(\mathfrak{K})$ (§ 1, 15.), $(x_i)$ must necessarily be of this degree, since all elements of $(\mathfrak{K})$ arise by specializing the $t_{\mu\nu}$ in $(x_i)$. The exponent of $(\mathfrak{K})$ agrees with the exponent of the elementary-divisor form, and $(x_i)^{p^f}$ has degree $r$ and is an element of $(\mathfrak{K}_0)$, hence a primitive element of $(\mathfrak{K}_0)$. Since $(\mathfrak{K})$ arises by adjoining finitely many elements -- say $(x_1),\ldots,(x_{i-1})$ -- to $(\mR')$, repeated finite application of Lemma VIII gives the desired proof and at the same time the estimate for $g$.\footnote{Compare the parallel considerations in A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, pp. 279--298, especially p. 288, where the corresponding theorem is stated without proof.}

We now add the examples which show that Theorem XII cannot in general be sharpened beyond Theorem XIV. They concern a prime ideal whose norm is equal to the square of the elementary-divisor form ($g>0$), and proper primary ideals whose elementary-divisor forms are prime functions. The latter example also shows that no analogue of Theorem XIV exists here, but that the norm can become an arbitrary power of the elementary-divisor form.

Let the coefficient domain $\mathsf{P}$ arise by adjoining two indeterminates $\lambda,\mu$ to the field of residue classes modulo $2$, and therefore let $\mathsf{P}$ be an imperfect field of characteristic two. Consider the ideal
\(
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu),
\)
which must be a prime ideal, since the residue-class system $(\bar{\mathfrak{K}})$ is isomorphic to the field $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$. \NFolio{24}{258}The field $(\bar{\mathfrak{K}})$ has degree four with respect to $(\bar{\mathsf{P}})$, reduced degree $r=1$, and exponent $f=2$. Therefore the elementary-divisor form $P^{(2)}$ is of the second degree, and the norm is of the fourth degree and consequently the square of $P^{(2)}$, as can also be checked directly from the module representation (3), § 1, 5. One obtains
\(
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
\)
or, after a suitable multiplication:
\(
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu).
\)

Let $\mathsf{P}$ now arise by adjoining the one indeterminate $\lambda$ to the field of residue classes modulo $2$, and consider the ideal
\(
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
\).
As elementary-divisor form, by specializing $\mu=\lambda$ in the one just given, one obtains:
\(
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2),
\)
hence a prime function, since $t_{12}=(0)$, $t_{22}=(1)$ leads to the prime function $x_2^2+\lambda$. But $\bar{\frakq}$ is proper primary, since it contains $(y_1+y_2)^2$ but not $(y_1+y_2)$. The norm must be equal to the square, hence to the $p$-th power, of $P^{(2)}$, since the number of residue classes of $\bar{\frakq}$ linearly independent over $\mathsf{P}$ is four.

That this last analogue of Theorem XIV is not always fulfilled is shown by the following example. Let $\mathsf{P}$ arise by adjoining the indeterminate $\lambda$ to the residue-class field modulo $3$, and consider the ideal
\(
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
\)
so that, as above, $\bar{\frakq}$ is a proper primary ideal. The elementary-divisor form becomes -- taking into account that $y_2^3+\lambda$ is also divisible by $\bar{\frakq}$ --
\(
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3,
\)
a prime function; but the norm is equal to the square of $P^{(2)}$, since there are six linearly independent residue classes modulo $\bar{\frakq}$. Thus the $p^g$-th power of the elementary-divisor form does not occur here.

The first example shows that, over an imperfect field as coefficient domain, just as in algebraic number fields, prime ideals of degree higher than the first may occur, where $p^g$ is to be called the degree of the prime ideal. The further examples are to be understood as analogues of ramification ideals: a prime number may be divisible by a higher power of a prime ideal, by a primary ideal. For, as shown in note 10), the elementary-divisor form corresponds to the least integral rational number divisible by an ideal in an algebraic number field.

\subsection*{§ 7. Absolute Prime Ideals.}

A prime ideal with coefficients in $\mathsf{P}$ is called an \emph{absolute prime ideal} if it remains a prime ideal in the algebraically closed field $\mathsf{A}$ to which $\mathsf{P}$ can be extended.\footnote{An algebraically closed field is, as is well known, a field in which every polynomial in \emph{one} indeterminate decomposes into linear factors. For the existence and essential uniqueness of the algebraically closed field belonging to an arbitrary field, see Steinitz.} Correspondingly, a prime function $P$ with coefficients in $\mathsf{P}$ is called an \emph{absolute prime function -- absolutely irreducible polynomial} -- if $P$ \NFolio{24}{259}remains a prime function in $\mathsf{A}$. The characterization of absolute prime ideals is given by

\textbf{Theorem XV.} \emph{A necessary and sufficient condition for an absolute prime ideal is that its elementary-divisor form -- which may be assumed integral and primitive in the $u$ -- become an absolute prime function as a polynomial in the $x$ and $u$. The elementary-divisor form becomes identical with the norm, so that the condition may also be stated for the norm.}

For the proof, observe first that in general norm and elementary-divisor form are preserved under algebraic extension of the coefficient domain. Indeed the individual factors $R^{(i)}$ respectively $E^{(i)}$ are defined as greatest common divisors in the polynomial sense, a property preserved by algebraic extension of the coefficient domain. Thus $P^{(i)}$ remains the elementary-divisor form of $\frakp$ when passing from $\mathsf{P}$ to $\mathsf{A}$, hence when passing to a perfect field as coefficient domain, since every algebraically closed field is perfect, as the definition immediately shows. By Theorem XIII, a necessary and sufficient condition for $\frakp$ to be an absolute prime ideal is that $P^{(i)}$ become a prime function with respect to $\mathsf{A}(u)$; that is, an absolute prime function as a polynomial in the $x$ and $u$, if $P^{(i)}$ is assumed integral and primitive in the $u$. At the same time, by Theorem XIII, $P^{(i)}$ becomes identical with the norm of $\frakp$ as soon as $\mathsf{A}$ is taken as coefficient domain. Hence, by what was just noted, the same holds over $\mathsf{P}$. This proves Theorem XV.

For \emph{absolute prime functions} $P$ with coefficients in a (finite) algebraic number field $\mathfrak K$, one now has the theorem\footnote{A. Ostrowski, loc. cit. (note 21)); lemma p. 296. -- A simpler proof is in E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), pp. 26--33, no. 7.} that $P$ \emph{remains a prime function, more precisely an absolute prime function, modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted}. The transfer of this theorem to absolute prime ideals rests on

\textbf{Theorem XVI.} \emph{If, as coefficient domain, one takes, in place of a field, the ring $\mathfrak o^*$ of all algebraic integers of a (finite) algebraic number field $\mathfrak K$, then norm and elementary-divisor form of a polynomial ideal are preserved as norm and elementary-divisor form modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted.}

For the proof the polynomial domain on which everything is based is to be modified relative to § 1, 1. Let $\bar{\mathfrak{J}}$ \NFolio{24}{260}consist of all polynomials in $y_1,\ldots,y_n$ with coefficients in $\mathfrak o^*$, hence algebraic integers of $\mathfrak K$; let the coefficient domain of $\mathfrak{J}$ be $\mathfrak o^*[u]$, that is, all polynomials in $u$ with coefficients in $\mathfrak o^*$. If $\bar{\frakm}$ is an ideal in $\bar{\mathfrak{J}}$, it passes by (1) into a transformed ideal $\frakm$ in $\mathfrak{J}$. It is to be shown that only finitely many polynomials from $\mathfrak o^*[u]$ occur in the denominators in forming the norm; then Theorem XVI follows directly.

First note that the module representation (3) in § 1, 5. for the formation of the individual norm amounts to reducing powers of $x_{i-1}$ modulo a polynomial regular in $x_{i-1}$, $C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{lower terms}$\footnote{Compare H.-N. § 4.}; here all coefficients of $C^{(i-1)}$, in particular $U_{i-1}$, may be assumed to be elements of $\mathfrak o^*[u]$. Since this is a matter of successive reduction of $x_1,\ldots,x_{i-1}$, the module representation integral in the $x$ is also integral in $\mathfrak o^*[u]$ except for power products $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ in the denominator. The product $U_1U_2\cdots U_n$, considered as a polynomial in the $u$, defines by its coefficients an ideal $\mathfrak r^*$ of $\mathfrak K$, which is therefore divisible by only finitely many prime ideals of $\mathfrak K$. If $\frakp^*$ is chosen different from these finitely many, and if the residue-class field modulo $\frakp^*$ is used as coefficient domain, the original module representation is preserved by replacing each number of $\mathfrak o^*$ by its residue class modulo $\frakp^*$.

Furthermore, since norm and elementary-divisor form are determined only up to factors from $\mathfrak o^*[u]$, they may also be assumed divisible by $\frakm$ with respect to $\mathfrak o^*[u]$. Suppose, under this convention, that for instance $R^{(i)}=V_i(u)x_i^{l}+\hbox{lower terms}$, so that, in the divisibility of all $\rho$-rowed determinants of the module $\mathfrak M_{i-1}^*$ of rank $\rho$ determined by $C^{(i-1)}$, only powers of $V_i$ occur in the denominator besides the $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$. Choose $\frakp^*$ further distinct from the finitely many prime ideals of $\mathfrak K$ that divide the ideal of $\mathfrak K$ determined by $V_1V_2\cdots V_n$. Then $R^{(i)}$ remains a common divisor of these determinants when the residue-class field modulo $\frakp^*$ is taken as coefficient domain, and the rank of $\mathfrak M_{i-1}^*$ is preserved, since $C^{(i)}$ was a $\rho$-rowed determinant from $\mathfrak M_{i-1}^*$.
\relax
Finally $\frakp^*$ is to be chosen so that $R^{(i)}$ remains the greatest common divisor in each case. Let $D^{(i)}$ run through all $\rho$-rowed determinants from $\mathfrak M_{i-1}^*$, so that by hypothesis $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$, with \NFolio{24}{261}the $T^{(i)}$ having no common divisor containing $x$ in the polynomial sense. Consequently the ideal derived from all $T^{(i)}$ contains a polynomial $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{lower terms},\ W_i\ne0$; that $G^{(i+1)}$ may be assumed regular in $x_{i+1}$ follows from composing the transformation (1) with one of $x_{i+1},\ldots,x_n$ having new indeterminates as coefficients. If, then, $\frakp^*$ is also chosen distinct from the finitely many prime ideals dividing the ideal of $\mathfrak K$ determined by $W_1W_2\cdots W_n$, then when the residue-class field modulo $\frakp^*$ is used as coefficient domain, $R_\frakm$ is in fact preserved as norm. Quite correspondingly $\frakp^*$ can be chosen still further so that $E_\frakm$ also remains the elementary-divisor form. This proves Theorem XVI.

From Theorems XV and XVI, as a generalization of the theorem on absolute prime functions and using that theorem, one obtains

\textbf{Theorem XVII.} \emph{If $\frakp$ is an absolute prime ideal with algebraic integers from a (finite) algebraic number field $\mathfrak K$ as coefficients, then $\frakp$ remains a prime ideal, more precisely an absolute prime ideal, modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted.}

For the proof, let the norm $R_\frakp$ of $\frakp$ be chosen, as in Theorem XVI, so that it is divisible by $\frakp$ also with respect to $\mathfrak o^*[u]$. Then
$R_\frakp=T(u)P^{(i)}(x)$, where $P^{(i)}(x)$ may be assumed integral and primitive in the $u$. By Theorem XV, $P^{(i)}$, regarded as a polynomial in $u$ and $x$ with coefficients in $\mathfrak K$, is an absolute prime function. By the theorem on absolute prime functions it retains this property modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted. Thus choose $\frakp^*$ different from these finitely many prime ideals and, by Theorem XVI, also different from finitely many further prime ideals of $\mathfrak K$. Then $P^{(i)}$ -- its coefficients from $\mathfrak o^*$ being replaced by the corresponding residue classes modulo $\frakp^*$ -- becomes the norm of $\frakp$ when the residue-class field modulo $\frakp^*$ is taken as coefficient domain $\mathsf{P}$, and this norm is an absolute prime function. Taking $\mathsf{P}$ as coefficient domain, $\frakp$ therefore remains an absolute prime ideal by Theorem XV. This proves Theorem XVII.

\begin{center}
Göttingen, May 8, 1923.\\[1em]
(Received March 9, 1923.)
\end{center}

\PaperStart{25}{1924}{Elimination Theory and Ideal Theory}\NFolio{25}{116}
\section*{25. Elimination Theory and Ideal Theory.}

\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 33 (1924), pp.~116--120
\end{center}

\setcounter{footnote}{0}

\begin{center}
Lecture delivered in Marburg on September 25, 1923.\srcfn{1)}{Detailed presentation and literature references are in Math. Ann. 90 and in a forthcoming paper.}\\[0.5em]
By \textsc{Emmy Noether} in Göttingen.
\end{center}

In what follows I would like to show how elimination theory can be built up in exact parallel with the theory of zeros for polynomials in one variable. This construction rests on a combination of \emph{Hentzelt}'s elimination theory with the methods of field theory, as developed by \emph{Steinitz}, and of ideal theory, as I myself have developed it.

I first want to sketch the question in the case of polynomials in one variable. As coefficient domain let a fixed field $P$ be taken once for all, to which the concepts prime function, etc., refer. Here $P$ may be assumed to be abstractly defined in the sense of Steinitz, but in the special case it may naturally coincide with the field of rational numbers or the field of all complex numbers -- according to the assumption formerly usual in elimination theory. The theory of zeros for polynomials in one variable now splits into four steps:

1. \emph{The decomposition theorem}, which permits the reduction of the question to one for prime functions -- polynomials irreducible in $P$. For from
\[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\]
-- where the $p(x)$ denote distinct prime functions and the $q(x)$ therefore denote ``largest primary functions'' -- it follows that $a(x)$ vanishes at all and only the zeros of the prime functions $p(x)$.

2. \emph{The construction of the zero field for a prime function $p(x)$.} Such a zero field $\mathfrak K=P(\alpha)$ -- where $\alpha$ denotes a zero of $p(x)$ -- can always, by \emph{Steinitz}, be constructed as an extension field of $P$ isomorphic to the residue-class field $(\mathfrak K)$ of $p(x)$. Conversely, every zero \NFolio{25}{117}field lying in an extension field of $P$ is isomorphic to the residue-class field $(\mathfrak K)$; zero field and residue-class field are thus abstractly identical.

3. \emph{The decomposition of $p(x)$ into linear factors in the Galois field determined by $p(x)$.} By repeating the construction given under 2. one arrives at the essentially uniquely determined Galois field $P(\alpha_1,\ldots,\alpha_m)$, which is precisely sufficient for $p(x)$ to split into linear factors.

4. \emph{The meaning of multiplicity for the original polynomial $a(x)$.} By 1., 2., 3., the question of the zeros, and the corresponding decomposition into linear factors, is settled for an arbitrary polynomial $a(x)$. The multiplicity may be regarded as the degree of the individual primary function $q(x)$ -- that is, the number of residue classes modulo $q(x)$ linearly independent with respect to $P$; for in the case of the algebraically closed coefficient domain $P$, where the $p(x)$ become linear, this number is precisely the multiplicity of the zeros.

I now pass to general elimination theory, and therefore take as our underlying domain $\mathfrak{J}$ of all polynomials in $x_1,\ldots,x_n$ with coefficients from $P$; elimination theory can then be defined as the \emph{theory of the zeros of an ideal} from this polynomial domain. By an ideal $\mathfrak a$ I understand, as usual, a system of polynomials such that together with $f$ and $g$ also $f-g$, and together with $f$ also $Af$, belongs to $\mathfrak a$, where $A$ is understood to be an arbitrary polynomial from $\mathfrak{J}$. By a zero of $\mathfrak a$ I understand every value system $\alpha_1,\ldots,\alpha_n$, belonging to an extension field of $P$, such that $f(\alpha)$ vanishes for every polynomial $f$ belonging to the ideal. If $f_1,\ldots,f_t$ denotes an always existing ideal basis of $\mathfrak a$ -- so that $f=A_1f_1+\cdots+A_tf_t$ holds for every $f$ from $\mathfrak a$ -- then the zeros of $\mathfrak a$ are plainly identical with the zeros of $f_1,\ldots,f_t$. Since, conversely, every system of finitely many polynomials can be regarded as a basis of the ideal derived from it, the definition of zeros just given for elimination theory is identical with the customary one, but avoids the difficulty lying in the arbitrary singling out of a basis. For polynomials in one variable, where only principal ideals are involved, this difficulty does not arise, since the basis polynomial is uniquely determined up to a unit -- a quantity from $P$ as factor -- but even there the ideal-theoretic conception will give a more exact insight.

Elimination theory now splits, correspondingly to the case of one variable, into four steps:

I. \emph{The decomposition theorem} -- the \NFolio{25}{118}representation of an ideal by largest primary components -- which permits the reduction of the question to one for prime ideals. Here an ideal is called a prime ideal if it divides a product only when it divides at least one factor; it is called a \protect\Example{80}primary ideal if it divides a product only when it divides at least one factor or a power of each factor. To every primary ideal $\mathfrak q$ there belongs one and only one associated prime ideal $\mathfrak p$, which is a divisor of $\mathfrak q$ and a power of which is divisible by $\mathfrak q$. One has the representation as least common multiple:
\[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\]
Here the $\mathfrak q$ are largest primary components; that is, each $\mathfrak q$ is primary, but the least common multiple of any two $\mathfrak q$'s is not primary. Moreover, without loss of generality it may be assumed that no $\mathfrak q$ divides the least common multiple of the remaining ones, so that no $\mathfrak q$ can simply be omitted; the $\mathfrak p$ are the associated prime ideals of the $\mathfrak q$. Now it is not the $\mathfrak q$, but -- and herein lies the analogue to the case of one variable -- their associated prime ideals $\mathfrak p$ that are uniquely determined by $\mathfrak a$; and since each $\mathfrak p$ is a divisor of $\mathfrak a$, and conversely a product of powers of the $\mathfrak p$ is divisible by $\mathfrak a$, the zeros of the ideal therefore coincide with those of its associated prime ideals.

II. \emph{The construction of the zero field for a prime ideal $\mathfrak p$.} By definition the residue classes modulo a prime ideal form a ring without zero divisors, containing at least one element distinct from the zero element as soon as $\mathfrak p$ is different from the unit ideal; by forming quotients this ring can therefore be extended to the residue-class field $(\mathfrak K)$ of $\mathfrak p$. One can always construct an extension field $\mathfrak K$ of $P$ isomorphic to $(\mathfrak K)$ which becomes the zero field of $\mathfrak p$; that is, $\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$, where $\alpha_1,\ldots,\alpha_n$ denotes a zero of $\mathfrak p$. Here $\mathfrak K$ has transcendence degree $k$ $(0\leqq k<n)$ over $P$, hence contains $k$ elements algebraically independent over $P$, whereas any $(k+1)$ elements become algebraically dependent over $P$. Conversely, every zero field of transcendence degree $k$ lying in an extension field of $P$ is isomorphic to the residue-class field $(\mathfrak K)$; zero field of transcendence degree $k$ and residue-class field are therefore abstractly identical.

III. \emph{Decomposition of the norm of $\mathfrak p$ into linear factors in the Galois field determined by $\mathfrak p$.} If the variables $x_1,\ldots,x_n$ are regarded as generated from original variables $y_1,\ldots,y_n$ by a linear transformation with indeterminates as coefficients, then the zero field $\mathfrak K$ of transcendence degree $k$ can be regarded as a finite algebraic extension field of $P(x_{i+1},\ldots,x_n)$ $(k=n-i)$. \NFolio{25}{119}One can therefore pass to the Galois field $\overline{\mathfrak K}$ over $P(x_{i+1},\ldots,x_n)$, in which the prime function $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ with the zero $\alpha_i$ splits into linear factors. This prime function $P^{(i)}$, when one returns to the original variables $y$, plays the role of the fundamental equation; for $\alpha_i$ becomes equal to the fundamental form $u_1\beta_1+\cdots+u_n\beta_n$, where $\beta$ denotes a zero system in the $y$ algebraically dependent on the parameters $x_{i+1},\ldots,x_n$. The decomposition into linear factors thus gives the product over all zeros. But the prime function $P^{(i)}$, or a power of it, may also be regarded as the norm $N(\mathfrak p)$ of $\mathfrak p$, by considering $\mathfrak p$ as a module of linear forms in the power products of $x_1,\ldots,x_{i-1}$, taking $P(x_{i+1},\ldots,x_n)$ instead of $P$ as coefficient domain, and defining the norm as the product over all elementary divisors -- of which only finitely many are distinct from the unit. For a perfect field $P$ as coefficient domain one always obtains $N(\mathfrak p)=P^{(i)}$; for an imperfect field a power of $P^{(i)}$ may occur as the norm.

IV. \emph{The norm of the original ideal and the meaning of multiplicity.} If correspondingly one regards the ideal $\mathfrak a$ successively as a module of linear forms in the power products of $x_1,\ldots,x_{i-1}$ $(i=1,2,\ldots n)$, then it can be shown that, over the coefficient field $P(x_{i+1},\ldots,x_n)$, this module has in each case only finitely many elementary divisors distinct from the unit; this is a finiteness condition following from the existence of an ideal basis. The product over these finitely many elementary divisors gives the individual norms; the norm $N(\mathfrak a)$ is defined as the product of all individual norms. The largest primary factors $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ of $N(\mathfrak a)$ correspond one-to-one to the associated prime ideals $\mathfrak p$ of $\mathfrak a$, in such a way that $Q^{(i)}$ becomes a power of $P^{(i)}$, where $P^{(i)}$ (or, if necessary, a power of $P^{(i)}$) denotes the norm $N(\mathfrak p)$ of $\mathfrak p$. Thus there arises a decomposition
\[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\]
-- where if necessary $N(\mathfrak p)$ is to be replaced by the highest elementary divisor $E(\mathfrak p)=P^{(i)}$ -- and thus, by I, II, III, the decomposition of the norm into linear factors has been effected for all zeros of $\mathfrak a$. The multiplicity of the zeros corresponding to the individual prime ideal $\mathfrak p$ of $\mathfrak a$ can be regarded as the degree of $Q^{(i)}$, which can be interpreted as the number of residue classes linearly independent over $P(x_{i+1},\ldots,x_n)$. More precisely, these are the residue classes of certain isolated components of the decomposition uniquely determined by $\mathfrak p$ and by the prime ideals of higher dimension, namely the residue classes of the ground ideal of the $(i-1)$-st stage modulo the component, determined by $\mathfrak p$, of the ground ideal of the $i$-th \NFolio{25}{120}stage; the latter component has $\mathfrak p$ and all prime ideals of higher dimension as associated prime ideals, while the former has only the prime ideals of higher dimension.

A complete \emph{subsumption of the case of one variable} is obtained when one passes here too to the principal ideal. The decomposition given under 1. then splits -- according to whether $a(x)$ is regarded as basis polynomial or norm -- into two separate decompositions: into the representation of the principal ideal as the least common multiple of largest primary components according to I, which here amounts to a representation as a product of powers of prime ideals; or into the decomposition of the norm as a product of powers of the norms of the individual prime ideals according to IV. In the construction of the zero field according to 2., what is in question in reality is the zero field of the prime ideal defined by $p(x)$, while in 3. the norm is decomposed into linear factors. The definition of multiplicity according to 4. is subordinated to that given in IV, since the ground ideal of the zeroth stage is equal to the unit ideal, while for one variable the ground ideal of the first stage already equals the ideal itself.

The \emph{incorporation into the usual elimination theory} is given by the fact that the norm of the ideal has the meaning of a resultant. In this interpretation, the old problem of elimination theory thus becomes a part of the ideal theory of the polynomial domain, namely that part which, alongside the decomposition theorems for ideals, also treats the decomposition of their norms and the connection between the two decompositions.

\begin{center}
(Received 19 October 1923.)
\end{center}

\PaperStart{26}{1924}{Abstract Construction of Ideal Theory in the Algebraic Number Field}\NFolio{26}{102}
\section*{26. Abstract Construction of Ideal Theory in the Algebraic Number Field}

\begin{center}
J. Ber. d. DMV 33 (1924), p.~102
\end{center}

4. E. Noether, Göttingen: \emph{Abstract construction of ideal theory in the algebraic number field.}

The abstract properties were stated that are completely equivalent to ideal theory in the algebraic number field, and that therefore characterize all rings which possess such an ideal theory. They are the rings with \protect\Example{15}identity element and without zero divisors in which the \protect\Example{14}double chain condition holds---every \protect\Example{100}divisor chain of ideals terminates after finitely many steps, and likewise every \protect\Example{109}multiple chain modulo every ideal different from the zero ideal---and which are integrally closed with respect to their quotient field. If the latter assumption is dropped, one obtains theorems concerning ideal theory in a finite order, some of which are already found without proof in Dedekind (3rd edition).

A detailed presentation will appear in the Mathematische Annalen.

\PaperStart{27}{1925}{Hilbert Numbers in Ideal Theory}\NFolio{27}{101}
\section*{27. Hilbert Numbers in Ideal Theory}

\begin{center}
J. Ber. d. DMV 34 (1925), p.~101
\end{center}

--- \textsc{E. Noether}: Hilbert numbers in ideal theory. By Hilbert numbers one generally understands numbers that refer to the enumeration of residue classes of ideals. Hilbert himself, in his ``\protect\Example{7}characteristic function,'' gave a function which, for the ideals of the polynomial domain, gives from a certain bound onward the exact number of linearly independent residue classes. For the lower degree numbers Macaulay supplemented this function by a generating function, which Ostrowski was able to evaluate explicitly. But Macaulay also gave numbers of another kind, which have proved to be the most essential ones for general ideal theory, since they can be formulated abstractly. In accordance with the general decomposition theorems, it is enough to give the definition for primary ideals $\mathfrak q$. What is involved is the number of residue classes linearly independent over the residue field of the associated prime ideal $\mathfrak p$. These numbers split into partial systems, each given by the number of irreducible components of $\mathfrak q,\mathfrak q/\mathfrak p,\mathfrak q/\mathfrak p^2,\ldots$. The number of the $i$-th partial system is also characterized by the number of terms in a composition series running from $\mathfrak q/\mathfrak p^i$ to $\mathfrak q/\mathfrak p^{i-1}$. The total composition series and its Hilbert numbers form the equivalent of the representation of primary ideals as powers of prime ideals, which is no longer valid in the general case---for instance, in finite orders of an algebraic number field.

\PaperStart{28}{1925}{Group Characters and Ideal Theory}\Example{38}\NFolio{28}{144}
\section*{28. Group Characters and Ideal Theory}

\begin{center}
J. Ber. d. DMV 34 (1925), p.~144
\end{center}

3. \textsc{E. Noether}, Göttingen: \emph{Group characters and ideal theory.}

The Frobenius theory of group characters---that is, of representations of finite groups---is conceived as the ideal theory of a completely reducible ring, the group ring. Therefore the isomorphism theorems for the additive decomposition of a completely reducible ring are developed in general: the representation as a direct sum of directly indecomposable simple ideals is unique up to isomorphism, and the indecomposable one-sided ideals belonging to the same two-sided ideal are mutually isomorphic. Thus, if isomorphic ideals are combined into one class, there are as many distinct indecomposable ideal classes as there are two-sided indecomposable ideals.

Upon specialization to completely reducible systems of hypercomplex quantities---in particular, to the group ring---indecomposable ideal classes and irreducible representation classes correspond one-to-one. Furthermore, ideals indecomposable as two-sided ideals correspond to characters, and the number of indecomposable additive components of a two-sided ideal equals the rank of the indecomposable ideals. The Frobenius theory is thereby placed within this framework.

A detailed presentation is to appear in the Math. Ann.

\PaperStart{29}{1926}{The Finiteness Theorem for the Invariants of Finite Linear Groups of Characteristic p}\NFolio{29}{28}
\section*{29. The Finiteness Theorem for the Invariants of Finite Linear Groups of Characteristic $p$.}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926, pp. 28--35
\end{center}

\setcounter{footnote}{0}

\begin{center}
By Emmy Noether in Göttingen.\\[0.5em]
Presented by R. Courant in the session of 30 July 1926.
\end{center}

I show in what follows that the well-known finiteness theorem for the invariants of finite groups of linear substitutions\PairedNote{en-p29-p28-n1}{1)}{For an elementary proof of finiteness see E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916), pp. 89--92.} remains valid when, as coefficient domain, instead of an ordinary number field one takes an arbitrary field -- hence in particular one of characteristic $p$.\PairedNote{en-p29-p28-n2}{2)}{For the concepts of field theory see E. Steinitz, Algebraische Theorie der Körper. J. f. M., 137 (1910), pp. 167--309. Characteristic in § 4, root field in § 12, quotient field in § 3.} However, the known proofs of finiteness fail as soon as the order of the group is divisible by $p$; deeper arithmetical facts must be brought in, namely the following criterion, previously known only for characteristic zero:

\textbf{Finiteness criterion}\PairedNote{en-p29-p28-n3}{3)}{Compare E. Noether, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver. 32 (1923), pp. 177--184, no. 3, Theorem 4, and the literature cited there. In the last sentence of the criterion there it incorrectly says ``module basis with respect to $\mathfrak R$'' (fundamental system of integral quantities) instead of ``with respect to a certain subring of $\mathfrak R$''.}: An integral domain $\mathfrak J$ of polynomials -- more generally of rational functions -- with coefficients from a field is finitely generated if and only if $\mathfrak J$ contains a finitely generated subring $\mathfrak R$ such that $\mathfrak J$ depends algebraically and integrally on $\mathfrak R$. Each integrity basis of $\mathfrak R$ is then completed, by a module basis of $\mathfrak J$ with respect to a certain subring of $\mathfrak R$, to an integrity basis of $\mathfrak J$.

This criterion -- which is of independent interest in itself -- rests on the existence of the rational basis and on the fact that the \NFolio{29}{29}\protect\Example{101}divisor-chain theorem is preserved in passing to the integral quantities of a finite extension. This second theorem was proved in the preceding note of Artin and van der Waerden for arbitrary characteristic, only under a certain finiteness assumption on the original domain, an assumption fulfilled in the case of finite groups (the root ring represents a finite extension). For the existence of the rational basis I give a proof valid for arbitrary fields as coefficient domain; hence I can prove the finiteness criterion under the above restriction.

That, for invariants of finite groups, the finiteness criterion is fulfilled rests on the principle of symmetric functions. Whereas in characteristic zero the coefficients of the Galois resolvent already furnish the integrity basis, in the general case they generate only the finitely generated subring required in the finiteness criterion. From the existence of this finitely generated subring the finiteness of the ``relative'' invariants and of the ``modular'' invariants follows by the same arguments.

The invariants considered here include, as special cases, the ``projective invariants mod $p$'' treated by Dickson and his school.\PairedNote{en-p29-p29-n1}{1)}{Compare Dickson, On Invariants and the theory of Numbers. The Madison Colloquium 1913. More recent literature is in the volumes of the Transactions of the American Mathematical Society that have appeared since then.} Here the finiteness theorem was known for modular invariants, but not for general ``formal'' invariants.

\subsection*{§ 1. The Finiteness Criterion}

1. \textbf{Theorem on the existence of the rational basis.} First formulation: Every system $S$ of rational functions of $n$ indeterminates, with coefficients from a field $\mathsf{P}$, possesses a finite rational basis; that is, there are finitely many functions of the system such that every function of the system can be expressed rationally, with coefficients from $\mathsf{P}$, through these finitely many.

Second formulation: Let $\mathfrak K$ be an \protect\Example{112}intermediate field between $\mathsf{P}$ and $\mathsf{P}(x_1,\ldots,x_n)$ -- where $x_1,\ldots,x_n$ denote indeterminates -- of \protect\Example{103}transcendence degree $t\leqq n$; let $y_1,\ldots,y_t$ be an irreducible system\PairedNote{en-p29-p29-n2}{2)}{A system is called irreducible, according to Steinitz, if it consists of algebraically independent functions. A system is said to have transcendence degree $t$ if it contains at least one irreducible system of $t$ elements, but none of more elements. For the simple theorems on irreducible systems used below, see Steinitz, § 22.} from $\mathfrak K$. Then $\mathfrak K$ becomes a finite algebraic extension of $\mathsf{P}(y_1,\ldots,y_t)$.

The two formulations are in fact equivalent. It is enough to prove the existence of the rational basis for all intermediate fields; for the field derived from a system $S$ \NFolio{29}{30}becomes such an intermediate field $\mathfrak K$, whose rational basis immediately gives a rational basis of $S$, since every element of $\mathfrak K$ becomes a rational combination of finitely many functions from $S$. From the second formulation it follows, however, that an arbitrary irreducible system $y_1,\ldots,y_t$ from $\mathfrak K$, enlarged by the finitely many functions that characterize $\mathfrak K$ as a finite extension of $\mathsf{P}(y_1,\ldots,y_t)$, gives such a rational basis. Conversely, if according to the first formulation a rational basis of $\mathfrak K$ is given, then by the definition of transcendence degree each basis element must be algebraically dependent on $\mathsf{P}(y_1,\ldots,y_t)$; hence $\mathfrak K$ is thereby characterized as a finite algebraic extension of $\mathsf{P}(y_1,\ldots,y_t)$.

The theorem will be proved in the second formulation. First let $\mathfrak K$ have the same transcendence degree $n$ as $\mathsf{P}(x_1,\ldots,x_n)$; let $y_1,\ldots,y_n$ be an irreducible system from $\mathfrak K$ and consequently from $\mathsf{P}(x_1,\ldots,x_n)$. Because the transcendence degree of $y_1,\ldots,y_n$ is $n$, each $x_i$ becomes algebraic over $\mathsf{P}(y_1,\ldots,y_n)$; thus $\mathsf{P}(x_1,\ldots,x_n)$, and hence $\mathfrak K$ as an intermediate field, becomes a finite algebraic extension of $\mathsf{P}(y_1,\ldots,y_n)$.

Now let $t<n$; let the numbering of the $x$ be chosen so that $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ form an irreducible system from $\mathsf{P}(x_1,\ldots,x_n)$. Then $x_{t+1},\ldots,x_n$ are irreducible with respect to $\mathsf{P}(y_1,\ldots,y_t)$ and hence, by the transitive law of algebraic dependence, also irreducible with respect to $\mathfrak K$ and to every intermediate field $\mathfrak M$ between $\mathsf{P}(y_1,\ldots,y_t)$ and $\mathfrak K$. This means that $\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$, respectively $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$, becomes a purely transcendental extension of $\mathfrak K$, respectively $\mathfrak M$; hence every element of $\overline{\mathfrak K}$ not belonging to $\mathfrak K$ is transcendental with respect to $\mathfrak K$, and similarly every element of $\overline{\mathfrak M}$ not belonging to $\mathfrak M$ is transcendental with respect to $\mathfrak M$. Likewise let $\overline{\mathsf{P}}$ be set equal to the purely transcendental extension $\mathsf{P}(x_{t+1},\ldots,x_n)$; then $y_1,\ldots,y_t$ are irreducible with respect to $\overline{\mathsf{P}}$.

The proof can now be reduced to the case already settled by taking $\overline{\mathsf{P}}$ as coefficient domain. From $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$\PairedNote{en-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ means: $\mathsf{P}$ is contained in $\mathfrak K$, hence is a subfield of $\mathfrak K$.} it follows that $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$, where $\overline{\mathfrak K}$ has the same transcendence degree $t$ over $\overline{\mathsf{P}}$ as $\overline{\mathsf{P}}(x_1,\ldots,x_t)$. Hence $\overline{\mathfrak K}$ has a finite rational basis with respect to $\overline{\mathsf{P}}$ as coefficient domain, say $y_1,\ldots,y_t; z_1,\ldots,z_s$. Here the $z$ can be chosen from $\mathfrak K$, since $\overline{\mathfrak K}$ is the compositum of $\mathfrak K$ and $\overline{\mathsf{P}}$. It remains to show that $\mathfrak K$ equals $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$. Now $\mathfrak M$ is an intermediate field between $\mathsf{P}(y_1,\ldots,y_t)$ and $\mathfrak K$; hence every element of $\mathfrak K$ is algebraic with \NFolio{29}{31}respect to $\mathfrak M$. On the other hand, $\overline{\mathfrak M}$ equals $\overline{\mathfrak K}$, and hence $\mathfrak K$ is contained in $\overline{\mathfrak M}$. Thus $\mathfrak K$ is an intermediate field between $\mathfrak M$ and $\overline{\mathfrak M}$; since every element of $\overline{\mathfrak M}$ not belonging to $\mathfrak M$ is transcendental with respect to $\mathfrak M$, it necessarily follows that $\mathfrak K$ is identical with $\mathfrak M$.

Corollary: If $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$ and $\mathfrak L$ is algebraic with respect to $\mathfrak K$, then $\mathfrak L$ is a finite algebraic extension of $\mathfrak K$. For every element of a rational basis of $\mathfrak L$ is then algebraic with respect to $\mathfrak K$; hence $\mathfrak L$ is characterized as a finite extension of $\mathfrak K$.

2. \textbf{Proof of the finiteness criterion.} The condition is plainly necessary; for if $\mathfrak J$ is a finitely generated \protect\Example{49}integral domain, then $\mathfrak J$ itself can be regarded as the finitely generated subring $\mathfrak R$ occurring in the criterion.

The condition is sufficient under the assumption that the root field $\mathsf{P}^{1/p}$ is a finite extension of the coefficient field\PairedNote{en-p29-p31-n1}{1)}{\hyperlink{en-p29-p28-n2}{See p. 28, note 2.}} whenever the latter has characteristic $p$; for characteristic zero no restrictive assumption is needed. To prove this one has to show that $\mathfrak J$ has a finite module basis with respect to a subring of $\mathfrak R$.

Let $\mathfrak K$ denote the quotient field\hyperlink{en-p29-p31-n1}{\srcfnmark{1)}} of $\mathfrak R$, and let $\mathfrak L$ denote the quotient field of $\mathfrak J$. These quotient fields exist since the rings involved have no zero divisors; and one has $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$. Hence by the corollary under 1., $\mathfrak L$ becomes a finite algebraic extension field of $\mathfrak K$. Moreover, by hypothesis every element of $\mathfrak J$ is integral with respect to $\mathfrak R$, and thus $\mathfrak J$ becomes a subring of the ring $\mathfrak S$ consisting of all elements of $\mathfrak L$ integral over $\mathfrak R$. But since nothing is assumed about the integral closedness of $\mathfrak R$ in $\mathfrak K$, the fact that the divisor-chain theorem is preserved under finite extension cannot be applied directly. Rather, one must first pass to a likewise finitely generated subring $\mathfrak T$ of $\mathfrak R$ for which this integral closedness is fulfilled.

First suppose that the coefficient domain $\mathsf{P}$ contains infinitely many elements. Then one can select from $\mathfrak R$ an irreducible system $g_1(x),\ldots,g_t(x)$ in such a way that $\mathfrak R$, and hence $\mathfrak J$, is integral over $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$. Namely, let $f_1(x),\ldots,f_k(x)$ be the integrity basis of $\mathfrak R$ existing by \NFolio{29}{32}hypothesis; if this does not form an irreducible system, then -- after a possible renumbering of the indices -- let $F(f_k;f_1,
\ldots,f_{k-1})=0$ be a relation satisfied by $f_k$. If one replaces $f_1,
\ldots,f_{k-1}$ by
\[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\]
then $f_k$, and hence also $f_1,
\ldots,f_{k-1}$, is integral over these new functions when the $t_i$ are chosen as indeterminates. Since $\mathsf{P}$ has infinitely many elements, the $t_i$ can be specialized to elements of $\mathsf{P}$ in such a way that this integral dependence is preserved. After finitely many steps, using the transitive law of integral dependence, one therefore arrives at the required ring $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{en-p29-p32-n1}{1)}{Compare Hilbert, Über die vollen Invariantensysteme, § 1. Math. Ann. 42 (1893), pp. 313--373.}. Then $\mathfrak L$ is a finite extension field of the quotient field $\mathsf{P}(g_1(x),\ldots,g_t(x))$ of $\mathfrak T$, and the ring $\mathfrak S$ of all elements of $\mathfrak L$ integral over $\mathfrak R$ is identical with the ring of all elements of $\mathfrak L$ integral over $\mathfrak T$.

In $\mathfrak T$ the divisor-chain theorem holds for the system of all ideals, and $\mathfrak T$ is integrally closed in its quotient field, both because $\mathfrak T$ is isomorphic to the polynomial domain in $t$ indeterminates. From the assumption that $\mathsf{P}^{1/p}$ is finite over $\mathsf{P}$ it follows further that $\mathfrak T^{1/p}$ is finite over $\mathfrak T$.\PairedNote{en-p29-p32-n2}{2)}{Compare the note of Artin and van der Waerden cited in the introduction.} Hence in $\mathfrak S$ the divisor-chain theorem holds for the system of all $\mathfrak T$-modules; in particular, $\mathfrak J$, as a subring of $\mathfrak S$ containing $\mathfrak T$, has a finite $\mathfrak T$-module basis\hyperlink{en-p29-p32-n2}{\srcfnmark{2)}}. The existence of the finite $\mathfrak T$-module basis for $\mathfrak J$ continues to hold without any restrictive assumption on the coefficient domain $\mathsf{P}$ if $\mathfrak L$ is an extension of the first kind of $\mathsf{P}(g_1(x),\ldots,g_t(x))$, hence in particular always when $\mathsf{P}$ has characteristic zero.\PairedNote{en-p29-p32-n3}{3)}{Compare, for example, E. Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, § 3. Math. Ann. 96 (1926), pp. 26--61.}

Let $h_1(x),\ldots,h_s(x)$ be a $\mathfrak T$-module basis of $\mathfrak J$. Then the representation
\(
 f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)
\)
for an arbitrary $f(x)$ from $\mathfrak J$ -- where the $A$, as elements of $\mathfrak T$, denote polynomials in the $g$ -- shows that $g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ form the required integrity basis.

If the field $\mathsf{P}$ contains only finitely many elements, then the field $\mathsf{P}(u)$ obtained by adjoining an indeterminate $u$ -- that is, an element transcendental over $\mathfrak J$ -- contains infinitely many elements. Thus the ring $\mathfrak J(u)$ has a \protect\Example{48}finite integrity basis with respect to $\mathsf{P}(u)$ as coefficient domain; and since $\mathfrak J(u)$ is the ring generated by $\mathfrak J$ and $\mathsf{P}(u)$, this basis can be \NFolio{29}{33}chosen from $\mathfrak J$ by splitting according to powers of $u$, although the basis elements $g_i$ of $\mathfrak T$ will now no longer form an irreducible system. Accordingly every polynomial $f(x)$ from $\mathfrak J$ admits a representation $C(u)f(x)=G(u,g_i,h_i)$, where $C(u)$ denotes a nonzero polynomial from $\mathsf{P}[u]$ and $G$ is a polynomial in $u,g_i,h_i$. Comparing the coefficients of a suitable power of $u$ shows that $g_i(x)$ and $h_i(x)$ give an integrity basis of $\mathfrak J$. Hence the \textbf{finiteness criterion is proved in full generality}.

\subsection*{§ 2. Finiteness of the Invariants}

1. By a \textbf{finite linear group of characteristic $p$} is meant a group $\mathfrak H$ of $h$ linear substitutions $A_1,\ldots,A_h$ (of nonzero determinant) with coefficients from a field $\mathsf{P}$ of characteristic $p$. Here $A_k$ is the linear substitution
\[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n,
\]
or, in abbreviated form, $(x^{(k)})=A_k(x)$. Thus the group $\mathfrak H$ carries the row $(x)$ with elements $x_1,
\ldots,x_n$ into the rows $(x^{(k)})$ with elements $x_1^{(k)},
\ldots,x_n^{(k)}$. Since the identity must be contained among $A_1,
\ldots,A_h$, the row $(x)$ is also contained among the rows $(x^{(k)})$.

By an \textbf{integral rational (absolute) invariant of the group} is meant such an integral rational function of $x_1,
\ldots,x_n$ -- with coefficients from $\mathsf{P}$\PairedNote{en-p29-p33-n1}{1)}{This is not a restriction of generality inasmuch as every invariant with coefficients from a field of characteristic $p$ -- which must possess a common overfield with $\mathsf{P}$ in order for the invariants to be defined -- can be expressed as a linear combination of finitely many invariants with coefficients from $\mathsf{P}$. In the general case one need only express the coefficients through ones that are linearly independent over $\mathsf{P}$; then the property of invariance is satisfied identically in these independent coefficients.} -- that remains identically unchanged under application of $A_1,
\ldots,A_h$. Thus all symmetric functions, with coefficients from $\mathsf{P}$, of the rows $(x^{(k)})$ belong to these invariants. Conversely, for every such invariant one has
\[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{or}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\]
It follows that in the case where the order $h$ of the group is not divisible by the characteristic -- in particular in characteristic zero -- the symmetric functions of the rows $(x^{(k)})$, \NFolio{29}{34}with coefficients from $\mathsf{P}$, exhaust the totality of invariants. Since these symmetric functions possess a finite integrity basis, the proof of finiteness is accomplished in this case; at the same time the integrity basis is obtained as the system $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ of coefficients of the Galois resolvent:\PairedNote{en-p29-p34-n1}{1)}{\hyperlink{en-p29-p28-n1}{See p. 28, note 1.}}
\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. In the case where $h$ is divisible by $p$, it is not necessary that every invariant of the group be a symmetric function of the rows $(x^{(k)})$, since one can no longer conclude from $h\cdot f(x)$ to $f(x)$. But the ring $\mathfrak R$ derived from the finitely many invariants $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ -- the coefficients of the Galois resolvent -- forms a finitely generated subring of the system $\mathfrak J$ of all invariants, and it remains to show that $\mathfrak J$, with respect to $\mathfrak R$, satisfies the hypotheses of the finiteness criterion.

First, without loss of generality,\PairedNote{en-p29-p34-n2}{2)}{\hyperlink{en-p29-p33-n1}{See p. 33, note.}} the subfield $\overline{\mathsf{P}}$ of $\mathsf{P}$ derived from all substitution coefficients $a_{\mu\nu}^{(k)}$ may be taken as coefficient domain. This field, derived from finitely many elements, is thus obtained by adjoining finitely many algebraic or transcendental elements to the prime field; and since the prime field is perfect, it follows that $\overline{\mathsf{P}}^{1/p}$ is finite with respect to $\overline{\mathsf{P}}$.\PairedNote{en-p29-p34-n3}{3)}{\hyperlink{en-p29-p32-n2}{See p. 32, note 2.}}

It remains to show that $\mathfrak J$ depends algebraically and integrally on $\mathfrak R$. By 1., among the $h$ rows $x^{(k)}$ there also occurs the original $x_1,
\ldots,x_n$; hence the Galois resolvent $\Phi(z,u)$ vanishes identically in $u$ for $z=u_1x_1+\cdots+u_nx_n$. If one specializes in each case all $u$ to zero except $u_i$, which is set equal to one, one obtains a relation
\[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\]
which shows that each $x_i$ depends algebraically and integrally on $\mathfrak R$. But then the same holds for every polynomial in $x$; in particular $\mathfrak J$ is integral over $\mathfrak R$. Thus the hypotheses of the finiteness criterion are fulfilled, and the \textbf{finiteness of the invariants is proved}.

3. It should be noted that the same arguments give the \textbf{finiteness of the relative and modular invariants}. A polynomial $f(x)$ is called a \textbf{relative invariant} of \NFolio{29}{35}the group if all $f(x^{(k)})$ differ from $f(x)$ only by a nonzero factor from $\overline{\mathsf{P}}$. The system of absolute invariants -- in particular the ring $\mathfrak R$ derived from the $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ -- therefore forms a finitely generated subring of the ring derived from all relative invariants; and, as above, the hypotheses of the finiteness criterion with respect to $\mathfrak R$ are fulfilled.

A polynomial $f(x)$ is called a \textbf{modular invariant} of the group if $f(x)$ becomes equal to $f(x^{(k)})$ for every special value system $x_1=\alpha_1,
\ldots,x_n=\alpha_n$ from $\overline{\mathsf{P}}$. Every absolute invariant is at the same time a modular invariant; if, however, $\overline{\mathsf{P}}$ contains only finitely many elements, the converse need not hold. Here too the hypotheses of the finiteness criterion are fulfilled with respect to the subring $\mathfrak R$ derived from the $G_{\alpha\alpha_1\ldots\alpha_n}(x)$.

\PaperStart{30}{1927}{Abstract Construction of Ideal Theory in Algebraic Number and Function Fields}\NFolio{30}{26}
\section*{30. Abstract Construction of Ideal Theory in Algebraic Number and Function Fields.}
\noindent\emph{Math. Ann. 96 (1927), pp.~26--61.}

\setcounter{footnote}{0}

\begin{center}
By\\[0.5em]
Emmy Noether in Göttingen.
\end{center}

In what follows an abstract characterization is given of all those rings whose ideal
theory agrees with the ideal theory of all integers of an algebraic \protect\Example{111}number field:
that is, whose ideals can be represented uniquely as products of powers of prime
ideals. Among the best-known examples of such rings are also the ring of all
integral elements of an algebraic \protect\Example{28}function field in one indeterminate, and, more generally,
in several indeterminates as soon as, following Kronecker, one restricts to ideals
of highest dimension, i.e. passes to a certain \protect\Example{83}quotient ring, the functional domain.

For the underlying commutative ring, the axioms completely equivalent to this ideal
theory are the following:\footnote{For the definition of the basic concepts of ideal
theory, compare for instance E. Noether, \emph{Idealtheorie in Ringbereichen},
Math. Ann. 83 (1921), pp. 24--66 (cited below as \emph{Ideal Theory}). Incidentally,
the most essential concepts are also formulated briefly in the present paper,
especially in §§1, 4, and 5. For completeness, some material is included that is not
needed for the immediate purposes of this paper.}

\begin{description}
\item[I. Divisor-chain condition:] Every chain of ideals in which each ideal is a
proper divisor of the preceding one terminates after finitely many steps; in other
words, in every divisor chain of ideals there is an index from which on all ideals
are equal.
\item[II. Multiple-chain condition modulo every nonzero ideal.] Every chain of ideals
— all of which are divisors of a fixed ideal different from the zero ideal — in which
each ideal is a proper multiple of the preceding one terminates after finitely many
steps.
\item[III.] Existence of the identity element for multiplication.
\item[IV.] Ring without zero divisors.
\item[V. Integral closedness in the \protect\Example{82}quotient field:] Every element of the quotient
field that is \protect\Example{31}integral with respect to the ring belongs to the ring.
\end{description}

From \NFolio{30}{27}these axioms I develop, step by step, an increasingly restricted ideal theory
up to the desired one; conversely, I show that all these axioms are in fact satisfied
there.

From the divisor-chain condition I it follows, as I showed in \emph{Ideal Theory}
§4, that an ideal is representable as the least common multiple of finitely many
primary ideals belonging to distinct prime ideals. I recall this proof briefly here
(§6), both because it can be simplified by using the concept of the ideal quotient,
and because I want to correct an oversight: the original proof uses, at one point,
the not-assumed existence of the identity element of multiplication.\footnote{P.
Urysohn called my attention to this oversight; my own alteration of the proof was
somewhat more cumbersome than the one given here, which is due to E. Artin.
He had already filled the gap for himself earlier, and, independently of me, had also
observed the simplification with the ideal quotient. — I take a further simplification,
which avoids the introduction of the “reduced representation,” from a related question
in W. Krull, \emph{Algebraische Theorie der Ringe III}, Math. Ann. 92 (1924),
pp. 181--213, Theorem I.}

The assumption of the multiple-chain condition has the effect (§7) that, in the residue
class ring modulo every ideal different from the zero ideal, a prime ideal cannot have
a proper divisor, except for the unit ideal containing all elements. Consequently the
primary components of these ideals are determined uniquely, except for those
belonging to the unit ideal. In a somewhat less sharp form this result is already
found in Masazo Sono;\footnote{Masazo Sono, \emph{On the Reduction of Ideals},
Memoirs of the College of Science, Kyoto University, Series A, 7 (1924),
pp. 191--204.} his assumption of the existence of a composition series in the residue
class ring is equivalent to the “double chain condition” in this ring, as I show briefly
at the end (§10). By double chain condition I mean the validity of both the divisor-chain
and multiple-chain conditions without restriction to ideals different from the zero ideal.

If axiom III — existence of the identity element — is also satisfied, the unit ideal
does not occur as an associated prime ideal. The primary components are therefore
uniquely determined; they are pairwise coprime, and their least common multiple
equals their product. Axioms I, II, III hold for all finite orders of an algebraic
number field; already Dedekind (Dirichlet--Dedekind, \emph{Zahlentheorie}, 3rd ed.,
11th supplement, §172), without giving the proof in full detail, stated here the
unique representation of an ideal as a product of pairwise coprime one-kind ideals
(primary components).

From assumption IV — absence of zero divisors — it follows that the different
powers of an ideal distinct from both the zero ideal and the unit ideal are all distinct,
and that the quotient field exists. If finally axiom V of integral closedness in the
quotient field is also satisfied, \NFolio{30}{28}the primary ideals become powers of prime ideals
(with the powers uniquely determined by IV), and the usual factorization theorem is
obtained (§8). This latter proof rests on a consequence of integral closedness already
drawn by Dedekind (3rd ed., §172) in the case of number fields: a genuinely
fractional element can be represented as a quotient of integral elements in such a way that
even the square of the numerator is not divisible by the denominator. In later
presentations this consequence is replaced — likewise as a consequence of integral
closedness — by the much less transparent generalized Gauss theorem or by
corresponding module theorems that say somewhat more; all of these are theorems
whose application presupposes basis elements, whereas here one works directly with
the ideals themselves.

In the converse direction (\S~9), the axioms distinct from axiom V follow almost
directly; V follows from the proof that a genuinely fractional element can always
be represented so that no power of the numerator is divisible by the denominator,
which is therefore a strengthening of the consequence originally derived from V.
This proof succeeds only after one draws from the ideal representation the usual
conclusions: representation by \protect\Example{41}principal ideals modulo a fixed ideal, and the theory
of fractional ideals, i.e. of ideal quotients in the field. The fact that integral closedness
follows from the representation by powers of prime ideals was also already known
to Dedekind, as is shown by a remark in the 3rd edition, §172, p. 522, bottom.

Axioms I through V imply that the four decompositions which are generally distinct
— into least pairwise coprime ideals, into mutually prime ideals, into largest primary
components, and into irreducible ideals — coincide; conversely, from this coincidence
and axioms I--IV, integral closedness follows. For rings with zero divisors, fulfillment
of the remaining axioms — with V defined as integral closedness in the quotient ring
— does not necessarily imply that the decompositions coincide, as the example of the
residue class ring modulo certain ideals of a finite order shows (\S~9).

In §1 I sketch the theory of quantities integral with respect to a ring, up to
Dedekind's consequence from integral closedness. In §2 I show how the chain
conditions are transferred from the ring to modules consisting of linear forms, with
this ring as \NFolio{30}{29}coefficient and multiplier domain.\footnote{This form of the module
theorems is due to Prüfer (Neue Begründung der algebraischen Zahlentheorie, §2,
Math. Ann. 94 (1924), pp. 198--243) and is more transparent than the customary
transfer of the basis theorems.} From this I draw (§3) the conclusion that, on
passing to the integral elements of an algebraic extension field of the first kind,
axioms I to IV remain valid for every order, while for the order consisting of all
integral elements, V is also valid. This fact — of course familiar for the algebraic
number field — permits the subordination of the function fields mentioned at the
beginning; in particular, by the simple proof that the functional domain derived from
polynomials in several indeterminates with integer coefficients satisfies the axioms, Kronecker's
ideal theory is fully subsumed.\footnote{The difference appears only in the discriminant
theorems, because the residue class ring of the functional domain modulo a prime
number becomes an imperfect field, and hence extensions of the second kind can occur.}

The ideal theory subsequently developed does not presuppose these §§2 and 3, which
serve only for classification. In §4 and §5 the foundations independent of axioms I
through V are given; this brings out more sharply than in the original foundation
which parts of the theory are independent of finiteness assumptions.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 1.\par}
\vspace{0.35em}
{\bfseries\large Theory of Integral Quantities.\par}
\end{center}\nopagebreak[4]

Let there be given a commutative ring\footnote{As is known, a ring is defined once
an equality relation is given in a set, and in addition two operations, addition and
multiplication, are given satisfying the usual laws: addition is associative,
commutative, and uniquely reversible; multiplication is associative — commutative
when the ring is commutative — and distributive with respect to addition. If the
underlying definition of equality is not set-theoretic identity, then, so that the same
definition of equality is retained in every subsystem, such a subsystem (subring,
module, ideal) must contain with any element all elements equal to it. Likewise,
in every extension it must be assumed that the new definition of equality includes
the old one. All concepts such as “finitely many elements,” “unique assignment,”
etc. are meant in the sense of the equality definition; for example, “there is one and
only one element” means that there is only one element up to equality. Incidentally,
one can always pass from equality to set-theoretic identity by collecting equal
elements into a class and introducing these classes as the new elements. The remarks
given here on the definition of equality are due to R. Hölzer.} $\mT$ without zero
divisors, with identity element $e$ for multiplication (axioms III and IV); in $\mT$
a fixed subring $\mR$ \NFolio{30}{30}containing the identity element is distinguished. The concepts
module, order, integral are throughout to refer to this fixed ring $\mR$, which later
will be omitted from the notation for brevity.\footnote{The theory of integral
quantities remains valid if zero divisors are admitted, provided that instead
one assumes the divisor-chain condition in $\mR$, which by §2 also makes the proof
of the lemma possible. Since this form of the theory of integral quantities is not
used later, I only point to it in footnotes. All definitions under discussion remain
valid in the presence of zero divisors; most of them require — as is known and
easy to see — even weaker assumptions. What is not retained is Dedekind's formulation:
“A number is integral when it has a hull.” For with zero divisors present, the
quotient of two finite modules need not remain finite; hence here the order is
defined directly and not as a module quotient.} (Elements of $\mR$ will be denoted
by Latin letters, elements of $\mT$ in general by Greek letters.)

1. A system $\mM$ of elements of $\mT$ is called, as usual, an $\mR$-module — briefly,
a module — if, together with two elements $\alpha$ and $\beta$, it also contains their
difference, and with $\alpha$ also $r\alpha$, where $r$ is any element of $\mR$.
$\mM$ is said to be divisible by $\mN$,
\(
        \mM\equiv 0(\mN),
\)
and $\mM$ is called a multiple, $\mN$ a divisor, if every element of $\mM$ is also contained
in $\mN$. $\mR$-modules all of whose elements belong to $\mR$ are called ideals in $\mR$.

Clearly the intersection — the least common multiple $[\ldots\mM_i\ldots]$ — of
any number of modules from $\mT$ is again a module; likewise $\mT$ itself is a module.
Thus the module derived from any system $\Sigma$ of elements of $\mT$ exists uniquely
as the intersection of all modules containing $\Sigma$. The sum — the greatest
common divisor $(\ldots\mM_i\ldots)$ — of any system of modules is the module
derived from their union. The product $\mM\mN$ of two modules is defined as the
module derived from the elements $\mu\nu$, where $\mu$ runs through all elements
of $\mM$ and $\nu$ through all elements of $\mN$. The product therefore satisfies the
associative and commutative laws, since these hold for the ring elements. The
distributive law in $\mT$ further gives, for modules, the distributive law
\(
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots),
\)
since by exactly this law in $\mT$ both sides are the module derived from all elements
$\mu_i\alpha$.

Since $\mR$ itself is a module, the condition that $\mR$ is the multiplier domain can
be expressed by $\mR\mM\equiv0(\mM)$. Since by hypothesis $\mR$ contains the identity
element, one also has $\mM\equiv0(\mR\mM)$, and hence $\mM=\mR\mM$.

A module $\mM$ is called finite if there is at least one system $\Sigma$ consisting
of finitely many elements from which $\mM$ is derived; the elements
$\mu_1,\ldots,\mu_r$ of $\Sigma$ are called a module basis of
\(
        \mM=(\mu_1,\ldots,\mu_r).
\)
\NFolio{30}{31}The sum and product of two — and hence of finitely many — finite modules are
again finite, since they are derived from the union, respectively from the products,
of the basis elements. The latter assertion follows from the representation
$r_1\mu_1+\ldots+r_k\mu_k$ of all elements $\mu$ of $\mM$ by the basis\footnote{If
$\mR$ contains no identity element, the basis representation takes the form
$r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$, where the integers $n$
are not ring elements but symbols for repeated addition or subtraction.} and from
the commutative law of multiplication in $\mT$, both of which are used here for
the first time.

2. An extension ring of $\mR$ lying in $\mT$ — hence one that contains all elements
of $\mR$ — is called an $\mR$-order, briefly an order. The intersection of arbitrarily
many orders in $\mT$ is again an order, and likewise $\mT$ is an order; hence the order
derived from any system $\Sigma$ of elements of $\mT$ exists uniquely. Sums and
products of orders are defined correspondingly as for modules; in particular
$\mO^2=\mO$ for every order.

Every order is at the same time an $\mR$-module; an order is called finite when it is
a finite module. Since sums and products arise by forming module sums and products,
sums and products of finite orders are again finite orders by 1.; further, the following
transitive law holds: if $\mA$ is a finite $\mR$-order and $\mB$ is a finite $\mA$-order,
then $\mB$ is also a finite $\mR$-order. For $\mB$ is at the same time an $\mR$-order,
hence an $\mR$-module. If $\alpha_1,\ldots,\alpha_r$ form a module basis of $\mA$
with respect to $\mR$, and $\beta_1,\ldots,\beta_s$ one of $\mB$ with respect to
$\mA$, then the products $\alpha_i\beta_k$ plainly form a module basis of $\mB$ with
respect to $\mR$.

3. An element $\alpha$ of $\mT$ is called integral with respect to $\mR$, briefly integral,
if the order $\mR_\alpha$ derived from $\alpha$ is finite — equivalently, if the divisor
chain of modules
\(
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
\)
terminates after finitely many steps,
$\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$.

The definition also admits a second formulation, to be used in 4.: an element
$\alpha$ of $\mT$ is called integral if there is at least one principal module $\mC$
different from the zero module — i.e. $\mC$ is derived from an element $\gamma\ne0$
— such that the product of the order $\mR_\alpha$ with $\mC$ is a finite module; in
other words, such that the chain of modules $\mC\mA_\mu$ terminates after finitely
many steps.\footnote{If zero divisors are admitted in $\mR$, then the existence of a regular
principal module must be required; that is, $\gamma$ must be assumed to be a
non-zero-divisor, a regular element, which in rings without zero divisors is simply
$\gamma\ne0$.}

Finally the definition is also identical with the usual formulation: an element
$\alpha$ of $\mT$ is called integral if it satisfies at least one equation
\(
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0,
\)
where the $r$'s are elements of $\mR$.

These definitions are in fact identical. Since $\mR_\alpha$ agrees with the module
derived from all powers of $\alpha$, \NFolio{30}{32}when $\mR_\alpha$ is finite one can always choose
a module basis from these powers. If such a basis is given, for instance, by
$e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$, this means that the chain of the $\mA_\mu$
terminates at $\mA_n$; conversely, $\mA_n=\mA_{n+\nu}\ldots$ gives this basis. But the
termination of the chain of the $\mA_\mu$ is also identical with the existence of the
equation
\(
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0.
\)
If $\mR_\alpha$ is finite, then $\mC\mR_\alpha$ is finite, so the chain $\mC\mA_\mu$
terminates; conversely, from the finiteness of $\mC\mR_\alpha$, hence from the
termination of the $\mC\mA_\mu$, it follows that the $\mA_\mu$ also terminate and
hence that $\mR_\alpha$ is finite. Indeed, since $\mC$ is assumed to be a principal
module distinct from the zero module, $\mC\mA_n=\mC\mA_{n+\nu}$ always gives
$\mA_n=\mA_{n+\nu}$.

The ring property of the integral quantities and the transitive law of integral
dependence rest on the following

\medskip
\noindent\textbf{Lemma.} Let $\mS$ be a finite order in $\mT$, and let $\alpha$ be any
element of $\mS$. Then the order $\mR_\alpha$ derived from $\alpha$ is finite; in other
words, all elements of a finite order are integral.

The proof follows by the usual arguments. Let $\sigma_1,\ldots,\sigma_n$ be a
module basis of $\mS$. Since $\mS$ is a ring, $\alpha\sigma_i$ belongs to $\mS$. Thus
\(
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n,
\)
and hence
\(
        \left|r_{ik}-\alpha e_{ik}\right|=0,
\)
where $e_{ik}=0$ for $i\ne k$ and $e_{ii}=e$; this proves that $\alpha$ is integral.
For the vanishing of the determinant one uses the hypothesis that $\mT$, and hence
$\mS$, has no zero divisors.\footnote{If the divisor-chain condition is assumed in
$\mR$ but zero divisors are admitted, then the lemma is an immediate consequence of
the module theorem in §2, according to which the chain condition transfers to the
modules from $\mS$. This proof too is due, for the number field, to Dedekind
(4th ed., §173, III) and is the first application of chain conditions in the literature.
In the consequences to be given under 4., Dedekind instead uses the more special
fact that the number of residue classes modulo an ideal in an algebraic number
field is finite.}

The system $\mS$ of all integral quantities in $\mT$ forms an order. It contains $\mR$,
for the elements of $\mR$ are integral, since $\mR$ is a finite $\mR$-module with the
identity element as basis. But $\mS$ also has the ring property: for the order
$\mR_{\alpha,\beta}$ derived from two arbitrary integral quantities $\alpha,\beta$ is equal
to the product $\mR_\alpha\cdot\mR_\beta$, and is therefore finite. Hence, by the lemma,
$\alpha\pm\beta$ and $\alpha\beta$ are integral as elements of a finite order.

\medskip
\noindent\textbf{Transitive law of integral dependence.} If $\mS$ is an order consisting
of integral quantities, then every element of $\mT$ integral with respect to $\mS$ is also
integral with respect to $\mR$. By definition $\alpha$ satisfies an equation
\(
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0,
\)
and is therefore also integral with respect to the order
$\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$ derived from
$\sigma_1,\ldots,\sigma_m$, which is finite as the \NFolio{30}{33}product
$\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$. By the transitive law
given in 2., the finite $\overline{\mS}$-order $\overline{\mS}_\alpha$ derived from
$\alpha$ is therefore also a finite $\mR$-order, and $\alpha$ is integral by the lemma
as an element of a finite order.

4. The ring $\mR$ is called integrally closed in $\mT$ if every element of $\mT$ integral
with respect to $\mR$ belongs to $\mR$. According to the second formulation of the
definition of integral quantities in 3., an element $\alpha$ of $\mT$ belongs to $\mR$ if
and only if there is at least one principal module $\mC$ different from the zero module
such that $\mC\cdot\mR_\alpha$ is a finite module.\footnote{If zero divisors are admitted in
$\mR$, $\mC$ must again be assumed to be a regular principal module; likewise the
element $c$ in Consequence I must be assumed regular.}

From the concept of an integrally closed ring Dedekind (3rd ed., §172) drew two
important consequences, which make it possible to use this concept for ideal theory:

\medskip
\noindent\textbf{Dedekind consequence I.} Let $\mR$ be integrally closed in $\mT$, and
assume further that the divisor-chain condition for ideals (axiom I) holds in $\mR$.
If $\beta$ is a nonintegral element of $\mT$, and $c\ne0$ an element of $\mR$, then
there is an exponent $\sigma\geqq0$ such that in the sequence of elements
\(
        c,\;c\beta,\ldots,c\beta^r,\ldots
\)
the elements $c,\ldots,c\beta^\sigma$ are integral, and all the remaining ones are
nonintegral.

If all elements $c\beta^r$ were integral, then by the integral closedness of $\mR$
they would belong to $\mR$. Then the chain of modules
$\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$ — where $\mC$ denotes the module
derived from $c$, and $\mB_r$ the one derived from
$\beta^0,\ldots,\beta^{r-1}$ — would become a chain of ideals
$\mc_1,\ldots,\mc_r,\ldots$, with
$\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$, which terminates by hypothesis. But then,
contrary to the assumption, $\mR_\beta$ would be finite and $\beta$ integral; hence
some of the elements $c\beta^r$ are nonintegral. Furthermore, with any one
nonintegral element all subsequent ones are nonintegral: for if $c\beta^\tau$ is
integral, hence belongs to $\mR$, then for $\varrho<\tau$ the element $c\beta^\varrho$ satisfies
\(
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
\)
and is therefore integral. Thus if $c\beta^{\sigma+1}$ is the first nonintegral element,
then — since $c$ is integral — $\sigma\geqq0$, and this is the required exponent.

Specializing the extension ring $\mT$ to the quotient field of $\mR$ — that is, to the
field obtained by adjoining all pairs of elements\footnote{In Steinitz's familiar
formulation, J. f. M. 137. If zero divisors are admitted in $\mR$, then the quotient
ring must replace the quotient field, by adjoining all quotient pairs whose denominator
is a regular element of $\mR$. Here Dedekind consequence II is no longer valid, for
$n$ will not in general be a regular element.} — gives the following:

\medskip
\noindent\textbf{Dedekind consequence II.} Let $\mR$ be integrally closed in its
quotient field $\mK$, and let the divisor-chain condition for ideals hold in $\mR$. If
$\beta$ is a nonintegral element of $\mK$, then $\beta$ admits a representation as
a quotient of elements of $\mR$,
\(
        \beta=m/n,
\)
such that $m^2/n$ is also nonintegral.

Put $\beta=b/c$ \NFolio{30}{34}with $c\ne0$. Then in the sequence
$c,c\beta=b,c\beta^2\ldots$ the first two elements are certainly integral, so
$\sigma\geqq1$, where $\sigma$ is the exponent of Consequence I. If one sets
$m=c\beta^\sigma$, $n=c\beta^{\sigma-1}$ — because $\sigma\geqq1$, these are integral
quantities of the sequence — then $m/n=\beta$, and
$m^2/n=c\beta^{\sigma+1}$ is nonintegral.

The transitive law of integral closedness has the following form: if $\mR$ is any
ring in $\mT$ and $\mS$ denotes the system of all quantities in $\mT$ integral with respect
to $\mR$, then $\mS$ also consists of all quantities of $\mT$ integral with respect to $\mS$.
For every quantity integral with respect to $\mS$ is also integral with respect to $\mR$,
by the transitive law in 3., and hence belongs to $\mS$.
\subsection*{§2. Chain Conditions in Finite Module Domains}

The module theorem by which the chain conditions are transferred occurs, in the
application given here, only for modules of an extension ring. Since the proof is
the same in the case of a general module domain, such a domain will be taken as
the starting point.

A system $\mathsf{M}$ of elements $\alpha,\beta\ldots$ is called a module domain with
respect to a ring $\mR$ if two operations are given in $\mathsf{M}$, each leading uniquely to
elements of $\mathsf{M}$: an additive combination of the elements and a multiplication of
the elements by elements of $\mR$; if $\mathsf{M}$ is an Abelian group with respect to addition,
while multiplication satisfies the associative law; and if the distributive law holds
in both forms.\footnote{Compare \emph{Ideal Theory}, §9.}

For a module domain, all module definitions given in §1, 1. that do not refer to
multiplication plainly remain valid. In particular, $\mathsf{M}$ is called a finite module
domain if there are finitely many elements $\xi_1,\ldots,\xi_k$ of $\mathsf{M}$ such that
$\mathsf{M}$ equals the module derived from $\xi_1,\ldots,\xi_k$, hence equals the system
of all linear forms $r_1\xi_1+\ldots+r_k\xi_k$ when $\mR$ has an identity element;
otherwise additional terms $n_\lambda\xi_\lambda$ occur (compare note~8).

\medskip
\noindent\textbf{Module theorem.} \emph{Let $\mathsf{M}$ be a finite module domain with respect
to a commutative ring $\mR$ with identity element, and suppose that in $\mR$ the
divisor- respectively multiple-chain condition for ideals holds. Then in $\mathsf{M}$ the
divisor- respectively multiple-chain condition for modules holds.}

The proof rests on assigning uniquely to every module in $\mathsf{M}$ a \NFolio{30}{35}system of finitely
many ideals from $\mR$ in such a way that to a proper divisor respectively proper
multiple of the module there corresponds each time at least one proper divisor
respectively multiple ideal.

An element of $\mathsf{M}$ is said to have length $i$ if it can be written in at least one
way as a linear form in $\xi_1,\ldots,\xi_i$, while it has no representation as a
linear form in $\xi_1,\ldots,\xi_{i-1}$. To an arbitrary module $\mA$ in $\mathsf{M}$ assign
now $k$ ideals $\mathfrak a_1,\ldots,\mathfrak a_k$ from $\mR$: let $\mA_i$ mean
the module of all elements of $\mA$ of length $\leqq i$, and let $\mathfrak a_i$ denote
the system of all coefficients of $\xi_i$ in $\mA_i$. First one obtains:

If $\mB$ is a proper divisor of $\mA$, and if $\mathfrak b_1,\ldots,\mathfrak b_k$ are
the ideals assigned to $\mB$, then among the $\mathfrak b$ there is at least one
proper divisor of the corresponding $\mathfrak a$. For from
$\mA\equiv0(\mB)$ it follows that $\mA_\lambda\equiv0(\mB_\lambda)$, and hence
$\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$ for $\lambda=1,2,\ldots,k$. By hypothesis
there must be elements in $\mB$ not contained in $\mA$, and hence such elements of
smallest length $i$. Then $\mathfrak b_i$ is a proper divisor of
$\mathfrak a_i$; indeed
$b_i\equiv0\pmod{\mathfrak b_i}$ but
$b_i\not\equiv0\pmod{\mathfrak a_i}$ when
\(
        \beta=b_1\xi_1+\ldots+b_i\xi_i
\)
is such an element of smallest length in $\mB$. If
$b_i\equiv0\pmod{\mathfrak a_i}$, there exists an element
\[
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0\pmod{\mA},
\]
and therefore an element $\beta-\alpha\equiv0\pmod{\mB}$,
$\beta-\alpha\not\equiv0\pmod{\mA}$, of smaller length than $\beta$.

Now let a divisor or multiple chain
\(
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
\)
be given; suppose the corresponding chain condition holds in $\mR$. If
$\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ are the ideals assigned to
$\mA_r$, then the sequences
\(
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,
        \mathfrak a_{r\lambda},\ldots
\)
are divisor respectively multiple chains for $\lambda=1,\ldots,k$. Hence by hypothesis
there is an index $\mu$ such that the ideal $\mathfrak a_{\mu\lambda}$ is equal to
all subsequent ideals for every $\lambda$. But then, by what was just proved, the module
$\mA_\mu$ is equal to all subsequent modules; thus the chain conditions are
transferred.

This immediately gives the following:

\medskip
\noindent\textbf{Consequence of the module theorem.} \emph{If in $\mR$ the multiple-chain
condition holds modulo every ideal different from the zero ideal, then in $\mathsf{M}$ the
multiple-chain condition holds modulo every module $\mC$ whose assigned ideals
$\mathfrak c_1,\ldots,\mathfrak c_k$ are all different from the zero ideal.}
Under
these hypotheses the multiple chains
$\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ terminate after finitely many
steps.

\medskip
\noindent\textbf{Additional remark.} If $\mR$ is a ring without identity element, then
the divisor-chain condition and the multiple-chain condition modulo ideals different
from the zero ideal are still transferred. Namely, instead of $\mA$ one considers the
system $\overline{\mA}$ of all elements of the form
\(
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k},
\)
which again passes into $\mA$ \NFolio{30}{36}when $\xi_{k+\lambda}$ is replaced by $\xi_\lambda$.
To this $\overline{\mA}$ one can assign, correspondingly as
above, $2k$ ideals $\mathfrak a_1,\ldots,\mathfrak a_k,
\mathfrak n_1,\ldots,\mathfrak n_k$, where the $\mathfrak a_\lambda$ are ideals from $\mR$ and the
$\mathfrak n_\lambda$ are ideals of the rational integers. Since for the $\mathfrak n_\lambda$
both the divisor-chain condition and the multiple-chain condition modulo every
nonzero ideal are satisfied, the proof for the divisor-chain condition remains valid
for $\overline{\mA}$ and hence for $\mA$; for the multiple-chain condition, however, one must
require that the $2k$ ideals assigned to $\mC$ respectively $\overline{\mC}$ are all different
from the zero ideal.

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}
\subsection*{§3. Passage to finite extension fields}

For the classification of number fields and function fields it remains to show how the axioms I through V formulated in the introduction are transferred on passing to finite extension fields.

1. \emph{Suppose that in $\mR$ all axioms I through V are satisfied except axiom II -- the multiple-chain condition. Let $\mK$ denote the quotient field of $\mR$, and let $\mL$ be a finite extension field of the first kind over $\mK$.\footnote{Following Steinitz, an algebraic extension field is called ``of the first kind'' if every element is a zero of a prime function which, in a suitable extension field, splits into pairwise distinct linear factors.} Then in the system $\mS$ of all elements of $\mL$ integral with respect to $\mR$ the same axioms are satisfied, and in every order from $\mS$ all these axioms are still satisfied with the exception of integral closedness.}

By §1, 3, $\mS$ forms a ring for which axioms III and IV -- existence of the identity element and absence of zero divisors -- are satisfied. By the conclusion of §1, 4, $\mS$ is \protect\Example{30}integrally closed in $\mL$; at the same time $\mL$ becomes the quotient field of $\mS$, since every element of $\mL$ is carried into an element of $\mS$ by multiplication with a suitable element of $\mR$. Thus axiom V is satisfied.

The proof of I follows by familiar arguments. As an extension of the first kind, $\mL$ is obtained by adjoining to $\mK$ a single element $\alpha$, which by the preceding may be assumed integral with respect to $\mR$. Besides $\alpha$, the conjugate quantities $\alpha',\alpha'',\ldots$ contained in the Galois field of $\mL$ over $\mK$ are also integral; hence so is their product of differences, and so is the square $D$ of this product of differences. Since $\alpha,\alpha',\ldots$ are all distinct, $D$ is a nonzero quantity of $\mK$, hence, by the integral closedness of $\mR$ in $\mK$, an element of $\mR$. By the usual argument, because $\mR$ is integrally closed, $\mS$ is contained in the finite $\mR$-module domain $\mathsf{M}$ generated by the elements $\xi_i=\alpha^i/D$; for this one need only pass, in the representation of an element of $\mS$ by the $\xi_i$, to the conjugate elements and solve the resulting system of linear equations for the coefficients of the representation. By the module theorem of §2, the divisor-chain condition holds for all $\mR$-modules from $\mathsf{M}$, hence in particular \NFolio{30}{37}for all ideals of $\mS$. The divisor-chain condition likewise holds for the ideals of any order in $\mS$, since here too one is dealing with $\mR$-modules in $\mathsf{M}$; for every order, moreover, axioms III and IV are satisfied.

2. \emph{If all axioms I through V are satisfied in $\mR$, the same is true in $\mS$. In every order from $\mS$ all axioms still hold except integral closedness.}

In view of 1, it remains only to prove axiom II. By the corollary to the module theorem in §2 it is enough to prove the following. If a nonzero ideal of $\mS$ is regarded as an $\mR$-module $\mC$ in $\mathsf{M}$, then the ideals $\mc_i$ of $\mR$ associated with $\mC$ are all different from the zero ideal. Now $\mC$ has the same finite linear rank over $\mK$ as $\mathsf{M}$; for along with any element $\gamma$, $\mC$ contains also $\gamma\alpha^i$. Thus for each $\xi_i$ there is an element $c_i\ne0$ of $\mR$ such that $c_i\xi_i$ belongs to $\mC$; by the uniqueness of the representation by the $\xi_i$ -- where the index is to run only through the values less than the degree of the field -- $c_i$ belongs to $\mc_i$, and therefore $\mc_i$ is not the zero ideal. This argument remains valid for all orders of the same rank as $\mathsf{M}$; for an order of smaller rank one passes to its quotient field, which as an intermediate field between $\mK$ and $\mL$ is also of the first kind, and whose degree over $\mK$ agrees with the linear rank of the order. The same argument is therefore preserved. Finally, it should be noted that an order in $\mS$ different from $\mS$ is never integrally closed: since every order also contains $\mR$, integral closedness would force it to contain $\mS$.

For the subordination of number fields and function fields, it is therefore enough to verify axioms I through V for the basic domains: the rational integers, polynomials in one indeterminate, and the functional domain of polynomials in several indeterminates.

3. \emph{For the ring $\mR$ of rational integers, respectively of polynomials in one indeterminate with coefficients in a field, axioms I through V are satisfied.} Here I and II follow either from the fact that, modulo any nonzero number or any such polynomial in one indeterminate, there are only finitely many, respectively finitely many linearly independent, residue classes; or from the fact that every ideal is principal. For from this follows the unique decomposition of ideals as a product of powers of prime ideals, and hence a \NFolio{30}{38}nonzero ideal is divisible by only finitely many ideals. Axioms III and IV are plainly satisfied, the latter as a consequence of the definition of equality. Integral closedness V follows from the fact that, by unique factorization of elements of $\mR$ into irreducibles up to units -- divisors of one -- every element of the quotient field not contained in $\mR$ can be written as a quotient of two relatively prime elements of $\mR$; hence no power of the numerator is divisible by the denominator. Such an element can therefore satisfy no equation characterizing it as integral with respect to $\mR$.

4. \emph{Let $\mR$ now denote the ring of all polynomials in several indeterminates with coefficients in a field, or with rational integer coefficients.} Then axioms III, IV, V are satisfied as in 3, for here too the factorization of elements into irreducibles is unique up to units. The divisor-chain condition I is an immediate consequence of Hilbert's theorem on the existence of an ideal basis, whereas the multiple-chain condition II does not hold here.

However, by passing to the \emph{functional domain}, which amounts to restricting to ideals of highest dimension, one can obtain the validity of axiom II as well; the validity of I can then be proved as in 3, without using Hilbert's theorem. Namely, adjoin to $\mR$ an indeterminate $u$ and consider the ring $\mR^*$ of all polynomials in $u$ with coefficients in $\mR$, equality being defined coefficientwise. As usual, call a polynomial in $\mR^*$ primitive (with respect to $\mR$) if the greatest common divisor of its coefficients -- divisor in the sense of a polynomial in $\mR$, not an ideal divisor -- is a unit of $\mR$. Then every polynomial in $\mR^*$ is the product of an element of $\mR$ and a primitive polynomial in $\mR^*$, and the product of primitive polynomials in $\mR^*$ is again primitive.

\emph{The totality of elements of the quotient field of $\mR^*$ whose denominators are primitive polynomials in $\mR^*$ therefore forms a ring, the functional domain $\mF$ of $\mR$.} In this functional domain $\mF$, the units are exactly those elements whose numerator and denominator are primitive polynomials in $\mR^*$; every element of $\mF$ is therefore uniquely representable as the product of an element of $\mR$ and a unit of $\mF$. Hence the factorization theorem for the elements of $\mR$ transfers to the elements of $\mF$; for $\mF$, therefore, in addition to axioms III and IV, axiom V is also satisfied as in 3.

Moreover, in $\mF$ every ideal is principal. For together with any element of $\mF$ an ideal contains also the element of $\mR$ obtained from it by multiplying by a unit; and together with any two elements of $\mR$ it contains their greatest common divisor. Indeed, with $f(x)=t(x)\overline f(x)$ and $g(x)=t(x)\overline g(x)$ it also \NFolio{30}{39}contains $t(x)(\overline f(x)+u\overline g(x))$, and hence $t(x)$, if $\overline f$ and $\overline g$ are relatively prime and their linear combination is consequently a unit. Thus, starting from an arbitrary element $f(x)$ of the ideal, if there is in the ideal an element $g(x)$ not divisible by it, then the greatest common divisor $t(x)$ also belongs to the ideal and is a proper divisor of $f(x)$. Repeating this finitely many times leads to a basis element of the ideal, and so the ideal is recognized as principal. Thus in $\mF$ the unique decomposition of ideals as products of powers of prime ideals holds, corresponding to the factorization of the elements of $\mR$; as in 3, it follows that axioms I and II are satisfied. The extension fields of the quotient field of $\mF$ that come into consideration here are only those that can be generated by adjoining an element of $\mS$.\footnote{The system of quantities integral with respect to $\mF$ in these extension fields is also obtained by passing from $\mS$ to a corresponding functional domain, just as one passes from $\mR$ to $\mF$. Compare J. König, \emph{Algebraische Größen}, Leipzig 1903, pp. 468/69.} Taking 1 and 2 into account, this establishes the validity of axioms I through V for number fields and function fields.

\subsection*{§ 4. Isomorphism theorems. Direct sums}

In what follows only the ring property, respectively the module property, is assumed; no further axiom is presupposed.

1. If $\mathsf{M}$ and $\overline{\mathsf{M}}$ are module domains with respect to $\mR$ (§2), $\mathsf{M}$ is called homomorphic to $\overline{\mathsf{M}}$ (more precisely, module-homomorphic), $\mathsf{M}\sim\overline{\mathsf{M}}$, if to every element of $\mathsf{M}$ there corresponds one and only one element of $\overline{\mathsf{M}}$, in such a way that $\overline{\mathsf{M}}$ is exhausted\footnote{All this is to be understood in the sense of the definition of equality prevailing in $\overline{\mathsf{M}}$; compare note 6.}; and if, under this correspondence, difference and multiplication by the same element of $\mR$ correspond. Thus from $\beta\sim\overline\beta$ and $\gamma\sim\overline\gamma$ it always follows that $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ and $r\beta\sim r\overline\beta$.

An $\mR$-module $\mB$ in $\mathsf{M}$ therefore corresponds homomorphically to an $\mR$-module $\overline{\mB}$ in $\overline{\mathsf{M}}$; and the totality $\mC^*$ of elements in $\mathsf{M}$ corresponding to elements of an $\mR$-module $\overline{\mC}$ in $\overline{\mathsf{M}}$ forms an $\mR$-module in $\mathsf{M}$ uniquely determined by $\overline{\mC}$, the module $\mC^*$ associated with $\overline{\mC}$, with $\mC^*\sim\overline{\mC}$. If in particular $\mA$ is the module in $\mathsf{M}$ associated with the zero element of $\overline{\mathsf{M}}$, then $\mC^*$ is a divisor of $\mA$ and splits into classes of elements of $\mathsf{M}$ congruent modulo $\mA$, in such a way that these classes correspond one-to-one to the elements of $\overline{\mC}$. If one passes from $\mB$ in $\mathsf{M}$ to $\overline{\mB}$ in $\overline{\mathsf{M}}$ and then back to $\mB^*$, one obtains $\mB^*=(\mB,\mA)$, the greatest \NFolio{30}{40}common divisor of $\mB$ and $\mA$; thus $\mB^*=\mB$ if $\mB$ is a divisor of $\mA$.

If the correspondence between the elements of $\mathsf{M}$ and $\overline{\mathsf{M}}$ is reversible one-to-one, the domains are called isomorphic (more precisely, module-isomorphic), $\mathsf{M}\simeq\overline{\mathsf{M}}$.

If $\mA$ is an arbitrary $\mR$-module in $\mathsf{M}$, then a module domain $\overline{\mathsf{M}}$ homomorphic to $\mathsf{M}$ arises -- the residue-class module $\mathsf{M}\mid\mA$ -- by taking congruence modulo $\mA$ as the new equality relation. To every element of $\mathsf{M}$ there are associated all and only the elements equal to it in $\overline{\mathsf{M}}$. Passing in $\overline{\mathsf{M}}$ from the equality definition to identity means collecting all equal elements in $\overline{\mathsf{M}}$ into one class -- a residue class -- and taking these residue classes as the new elements of $\overline{\mathsf{M}}$.\footnote{Compare note 6.}

\emph{Every homomorphism is produced by passage to a residue-class module;} for if $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$ and if $\mA$ is the module associated with the zero element of $\overline{\overline{\mathsf{M}}}$, then, as shown above, $\overline{\overline{\mathsf{M}}}$ is isomorphic to the residue-class module $\mathsf{M}\mid\mA$.

2. \textbf{First isomorphism theorem.} \emph{Let $\overline{\mathsf{M}}$ be the residue-class module $\mathsf{M}\mid\mA$, and let $\mC$ be a divisor of $\mA$. Then there is an isomorphism $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$.} Indeed, congruence modulo $\mA$ is at the same time congruence modulo $\mC$; elements equal modulo $\mA$ remain equal modulo $\mC$. Thus one may form the residue-class module $\mathsf{M}\mid\mC$ -- that is, equality modulo $\mC$ -- by first identifying elements modulo $\mA$, passing to $\overline{\mathsf{M}}$, and then collecting in $\overline{\mathsf{M}}$ those elements that are equal modulo $\mC$; this is the same as identifying modulo $\overline{\mC}$ in $\overline{\mathsf{M}}$, i.e. forming $\overline{\mathsf{M}}\mid\overline{\mC}$.

\textbf{Second isomorphism theorem.} \emph{If $\mB$ and $\mA$ are modules in $\mathsf{M}$, then $(\mB,\mA)\mid\mA\simeq\mB\mid[\mB,\mA]$.} For by 1, $\mB$ becomes homomorphic to $\overline{\mB}$ when $(\mB,\mA)\mid\mA$ is put equal to $\overline{\mB}$; and since precisely the elements of $[\mB,\mA]$ correspond to the zero element in $\overline{\mB}$, the asserted isomorphism again follows from 1.

3. If $\mR$ and $\overline{\mR}$ are (commutative) rings, $\mR$ is called homomorphic to $\overline{\mR}$ (more precisely, ring-homomorphic), $\mR\sim\overline{\mR}$, if to each element of $\mR$ there corresponds one and only one element of $\overline{\mR}$ in such a way that $\overline{\mR}$ is exhausted, and if differences and products correspond under this assignment. If the correspondence of elements is reversible one-to-one, the rings are called isomorphic (more precisely, ring-isomorphic), $\mR\simeq\overline{\mR}$.

All the arguments in 1 and 2 remain valid when the modules are replaced by ideals in $\mR$,\footnote{For noncommutative rings, two-sided ideals must be used.} and when module-homomorphism and module-isomorphism are replaced by ring-homomorphism and ring-isomorphism. In particular, if $\mc$ is a \NFolio{30}{41}divisor of $\ma$, the residue-class ring $\mc\mid\ma$ is obtained by introducing congruence modulo $\ma$ as the new equality relation; here one must note that products of residue classes are now also defined.

Thus $\mc$ is homomorphic to $\mc\mid\ma$; every homomorphism is produced in this way, and the isomorphism theorems hold as in 2:

\textbf{First isomorphism theorem.} If $\overline{\mR}$ denotes the residue-class ring $\mR\mid\ma$, and $\mc$ is a divisor of $\ma$, then $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$ in the sense of ring isomorphism.

\textbf{Second isomorphism theorem.} If $\mb$ and $\ma$ are ideals of $\mR$, then the ring-isomorphism $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$ holds.\footnote{These isomorphism theorems, familiar from group theory, occur for modules in a somewhat more special form first in Dedekind (compare 3rd ed., p. 484). The above form for ideals occurs in Masazo Sono, \emph{On Congruences. I, II, III, IV}, Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919), compare 2, p. 215. In each case only the second isomorphism theorem is stated explicitly.}

4. I now collect the calculation rules for coprime ideals\footnote{In the form going back to Dedekind (4th ed., §178, III to VIII). The calculation with the identity element that appears throughout more recent accounts is much more cumbersome.} from which the theorems on direct sums in 5 follow. In the commutative ring $\mR$, assume the existence of a multiplicative identity element $e$. Thus $\ma=\mo\ma$ for every ideal of $\mR$, where $\mo$ denotes the unit ideal. Two ideals $\ma,\mb$ are called coprime if their greatest common divisor $(\ma,\mb)$ is $\mo$.

\emph{4$\alpha$. If $(\ma,\mb)=\mo$, then $(\ma,\mb\mc)=(\ma,\mc)$.} For $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ is divisible by $(\ma,\mb\mc)$ and conversely. Hence:

\emph{4$\beta$. From $\mc\mb\equiv0(\ma)$ and $(\ma,\mb)=\mo$ it follows that $\mc\equiv0(\ma)$.} Indeed, $\mc\mb\equiv0(\ma)$ is equivalent to $(\ma,\mb\mc)=\ma$; because $(\ma,\mb)=\mo$, this also gives $(\ma,\mc)=\ma$, or $\mc\equiv0(\ma)$. Furthermore:

\emph{4$\gamma$. If each of the ideals $\ma_1,
\ldots,\ma_r$ is coprime to each of the ideals $\mb_1,\ldots,\mb_s$, then the product of the $\ma_i$ is coprime to the product of the $\mb_i$.} For from $(\ma,\mb)=\mo$ and $(\ma,\mc)=\mo$ one obtains $(\ma,\mb\mc)=\mo$, and finite repetition gives the assertion.

From 4$\alpha$ and 4$\gamma$ follows:

\emph{4$\delta$. If the ideals $\mb_1,
\ldots,\mb_r$ are pairwise coprime, i.e. $(\mb_i,\mb_k)=\mo$ for $i\ne k$, then their least common multiple equals their product.} Let $(\ma,\mb)=\mo$ and $\mv=[\ma,\mb]$. Then $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0\pmod{(\ma,\mb)}$; \NFolio{30}{42}since $\ma\mb\equiv0\pmod{\mv}$, it follows that $\mv=\ma\mb$. Finite repetition, using 4$\gamma$, gives the claim.

\emph{4$\varepsilon$. If the ideals $\mb_1,
\ldots,\mb_r$ are pairwise coprime and $\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\cdots\mb_{i-1}\mb_{i+1}\cdots\mb_r$, then $(\ma_1,
\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$, and hence $(\ma_1,
\ldots,\ma_r)=\mo$.} For by the distributive law $(\ma_1,\ma_2)=\mb_3\cdots\mb_r(\mb_2,\mb_1)=\mb_3\cdots\mb_r$; hence $(\ma_1,\ma_2,\ma_3)=\mb_4\cdots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\cdots\mb_r$, and finite repetition, after a suitable numbering, proves the assertion.

The ideal $\ma_i$ is called the complement of $\mb_i$ in the representation $\mm=[\mb_1,
\ldots,\mb_r]$.

5. Again let the commutative ring $\mR$ have a multiplicative identity element. The ring $\mR$ is called the direct sum of the ideals $\ma_1,
\ldots,\ma_r$, in symbols $\mR=\ma_1+\ma_2+\cdots+\ma_r$, if each element $c$ of $\mR$ can be represented in one and only one way in the form $c=a_1+a_2+\cdots+a_r$, with $a_i$ an element of $\ma_i$.

\emph{If the zero ideal is the least common multiple of the pairwise coprime ideals $\mb_1,
\ldots,\mb_r$, and if $\ma_i$ is the complement of $\mb_i$, then $\mR$ is the direct sum of the ideals $\ma_1,
\ldots,\ma_r$.} Since $\mo=(\ma_1,
\ldots,\ma_r)$, every element of $\mR$ admits at least one additive representation by the $\ma_i$. Since $[\ma_i,\mb_i]=(0)$, this representation is unique: from $0=a_1+a_2+\cdots+a_r=a_i+b_i$ one obtains $a_i=0$. By the second isomorphism theorem the $\ma_i$ are isomorphic to the residue-class rings $\mR\mid\mb_i$. The orthogonality relations $\ma_i\ma_k=(0)$ for $i\ne k$, and $\ma_i^2=\ma_i$, hold; the latter because $\ma_i=\mo\ma_i$.

\emph{Conversely, if there is a representation of $\mR$ as a direct sum, $\mR=\ma_1+\ma_2+\ldots+\ma_r$, and if one sets $\mb_i=(\ma_1,
\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\cdots+\ma_{i-1}+\ma_{i+1}+\cdots+\ma_r$, then the $\mb_i$ are pairwise coprime and their least common multiple is the zero ideal.} For from $\mo=(\ma_i,\mb_i)$ follows $\mo=(\mb_k,\mb_i)$ for $k\ne i$, since $\mb_k$ is a divisor of $\ma_i$. If, moreover, $c$ is divisible by all $\mb_i$, then
\[
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)},
\]
where in each case $a_i^{(\lambda)}\equiv0\pmod{\ma_i}$. By the uniqueness of the representation, since in each representation one component is zero, it follows that $0=a_1^{(\lambda)},
\ldots,0=a_r^{(\lambda)}$ for every $\lambda$, and hence $c=0$.\footnote{The theorems given under 5 are special cases of a general theorem on the connection between direct sum and direct intersection. Compare H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. 20 (1924), pp. 165--187, §6. The arguments given there remain valid also for such a general formulation of the concept of group that modules and ideals fall under it as special cases.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 5.\par}
\vspace{0.35em}
{\bfseries\large Prime Ideals and Primary Ideals.\par}
\end{center}\nopagebreak[4]

Let $\mR$ again be a commutative \NFolio{30}{43}ring for which no further axiom, not even the existence of an identity element, is assumed. We collect the basic facts about prime ideals and primary ideals.\footnote{In \emph{Idealtheorie}, §4, axiom I, the divisor-chain condition, is assumed; therefore it is not made sharp there which properties of prime and primary ideals are independent of this axiom.}

1. An ideal $\mpideal$ of $\mR$ is called a \emph{weak prime ideal} if the residue-class ring $\mR\mid\mpideal$ is a ring without zero divisors; that is, if from $a\not\equiv0(\mpideal)$ and $b\not\equiv0(\mpideal)$ it always follows that $ab\not\equiv0(\mpideal)$. An ideal $\mpideal^*$ of $\mR$ is called a \emph{strong prime ideal} if the residue-class ring $\mR\mid\mpideal^*$ is a ring without zero-divisor ideals; that is, if from $\ma\not\equiv0(\mpideal^*)$ and $\mb\not\equiv0(\mpideal^*)$ it always follows that $\ma\mb\not\equiv0(\mpideal^*)$.

\emph{Every strong prime ideal is at the same time a weak prime ideal}, as the specialization of $\ma,\mb$ to principal ideals shows. Conversely, \emph{every weak prime ideal is also a strong prime ideal}; one can therefore simply speak of prime ideals. For let $\mpideal$ be a weak prime ideal; let $\ma\not\equiv0(\mpideal)$ and $\mb\not\equiv0(\mpideal)$; choose elements $a$ and $b$ in $\ma$ and $\mb$ such that $a\not\equiv0(\mpideal)$ and $b\not\equiv0(\mpideal)$. Then $ab\not\equiv0(\mpideal)$, hence $\ma\mb\not\equiv0(\mpideal)$, so $\mpideal$ is also a strong prime ideal.

2. An ideal $\mq$ of $\mR$ is called a \emph{weak primary ideal} if in the residue-class ring $\mR\mid\mq$ some power of every zero divisor vanishes; equivalently, if from $a\not\equiv0(\mq)$ and $b^\varkappa\not\equiv0(\mq)$ for every $\varkappa$ it always follows that $ab\not\equiv0(\mq)$. The system $\mpideal$ of all elements of $\mR$ that become zero divisors in $\mR\mid\mq$ forms an ideal, indeed a prime ideal; it is a divisor of $\mq$ and is called the associated prime ideal. For along with $a$, also $ra$ is a zero divisor; along with $a$ and $b$, so is $a-b$, since with $a^\varkappa$ and $b^\lambda$ the element $(a-b)^{\varkappa+\lambda}$ is always divisible by $\mq$. If furthermore $a$ is not a zero divisor, then by definition no power of $a$ is a zero divisor; from $a\not\equiv0(\mpideal)$ and $b\not\equiv0(\mpideal)$ follows $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$, hence $ab\not\equiv0(\mpideal)$.

An ideal $\mq^*$ of $\mR$ is called a \emph{strong primary ideal} if in the residue-class ring $\mR\mid\mq^*$ some power of every zero-divisor ideal vanishes; that is, if from $\ma\not\equiv0(\mq^*)$ and $\mb^\varkappa\not\equiv0(\mq^*)$ for every $\varkappa$ it always follows that $\ma\mb\not\equiv0(\mq^*)$. As for weak primary ideals one shows: the greatest common divisor of all ideals of $\mR$ that become zero-divisor ideals in $\mR\mid\mq^*$ forms a prime ideal, a divisor of $\mq^*$, the associated prime ideal. Conversely, all primary ideals with the same associated prime ideal $\mpideal$ are said to belong to $\mpideal$.

\emph{Every strong primary ideal is at the same time a weak primary ideal}, as \NFolio{30}{44}the specialization of $\ma,\mb$ to principal ideals shows. In general, however, the converse is false.\footnote{This is shown by the following example communicated to me by R. Hölzer. Let $\mR$ be the polynomial domain in countably many indeterminates $x_i$ with coefficients in a field, and let $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$. The zero divisors in the residue-class ring are exactly the polynomials divisible by $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$, and in each case a power of such a zero divisor is divisible by $\mq$; therefore $\mq$ is a weak primary ideal with associated prime ideal $\mpideal$. But $\mq$ is not a strong primary ideal: putting $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ and $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$, one has $\ma\mb\equiv0(\mq)$, but no power of $\ma$ or $\mb$ is divisible by $\mq$.} \emph{If, however, axiom I, the divisor-chain condition, is assumed in $\mR$, then every weak primary ideal is also a strong primary ideal;} one can therefore simply speak of primary ideals. Let $\mq$ be a weak primary ideal; suppose $\ma\not\equiv0(\mq)$ and $\mb^\varkappa\not\equiv0(\mq)$ for every $\varkappa$. Then there exist elements $a$ of $\ma$ and $b$ of $\mb$ such that $a\not\equiv0(\mq)$ and $b^\varkappa\not\equiv0(\mq)$ for every $\varkappa$; hence $ab\not\equiv0(\mq)$ and therefore $\ma\mb\not\equiv0(\mq)$. For if to every $b$ in $\mb$ there were an exponent $\lambda$ such that $b^\lambda\equiv0(\mq)$, then $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$, with $\lambda_1,\ldots,\lambda_r$ the exponents of the finitely many basis elements.\footnote{In order to infer the finite ideal basis from axiom I, a fixed well-ordering in $\mR$ must be used; compare §6.} The same argument also shows that there is a smallest exponent $\varrho$ such that $\mpideal^\varrho\equiv0(\mq)$, where $\mpideal$ is the associated prime ideal; $\varrho$ is called the exponent of $\mq$.

3. In what follows the divisor-chain condition is again \emph{not} assumed. The least common multiple $[\ma_1,
\ldots,\ma_r]$ of finitely many ideals is called a \emph{shortest representation} if no $\ma_i$ divides the least common multiple of the remaining ideals, i.e. if no $\ma_i$ can be omitted.

\emph{The least common multiple of finitely many weak, respectively strong, primary ideals belonging to the same prime ideal $\mpideal$ is again a weak primary ideal with $\mpideal$ as associated prime ideal. A shortest representation by finitely many weak, respectively strong, primary ideals belonging to distinct prime ideals is not a weak, respectively strong, primary ideal.} Let $\mathfrak{k}=[\mq_1,
\ldots,\mq_r]$, and let $\mpideal$ be the associated prime ideal of the weak primary ideals $\mq_i$. Then $\mpideal$ also consists exactly of the elements of which some power is divisible by $\mathfrak{k}$. From $a\not\equiv0(\mathfrak{k})$ and $b^\varkappa\not\equiv0(\mathfrak{k})$ for every $\varkappa$ it follows that $b\not\equiv0(\mpideal)$ and $a\not\equiv0(\mq_i)$ for at least one index $i$; hence $ab\not\equiv0(\mq_i)$, and therefore $ab\not\equiv0(\mathfrak{k})$. If one replaces elements throughout by ideals, one can no longer infer $\mb\not\equiv0(\mpideal)$.

Now let $\mm=[\mq_1,
\ldots,\mq_r]$ be a shortest representation by weak primary ideals with $\mpideal_i\ne\mpideal_k$ for $i\ne k$, and let $r\ge2$. There is then at least one associated prime ideal, say $\mpideal_1$, which divides none of the others; for every proper multiple-chain of the $\mpideal$'s must terminate after at most $r$ steps. Hence there are elements $a_i$ of $\mpideal_i$ such that $a_i^{\varrho_i}\equiv0(\mq_i)$, \NFolio{30}{45}while $a_2\not\equiv0(\mpideal_1),
\ldots,a_r\not\equiv0(\mpideal_1)$. If further $q_1\not\equiv0(\mm)$ is an element of $\mq_1$, then $q_1a_2^{\varrho_2}\cdots a_r^{\varrho_r}\equiv0(\mm)$, but no power of $a_2^{\varrho_2}\cdots a_r^{\varrho_r}$ is divisible by $\mm$, since otherwise divisibility by $\mpideal_1$ would follow. Thus $\mm$ is not a weak primary ideal. If elements are replaced throughout by ideals, that is $q_1$ by $\mq_1$ and $a_i$ by $\ma_i[\not\equiv0(\mpideal_1)$, but $\ma_i^{\varrho_i}\equiv0(\mq_i)]$, the proof for strong primary ideals is obtained.\footnote{I owe this modification of my original proof, which makes the divisor-chain condition unnecessary, to B. L. van der Waerden.}

4. \emph{Module quotient and ideal quotient.} Let $\mT$ be an extension ring of $\mR$, and let $\mA,\mB,\mC,
\ldots$ be $\mR$-modules in $\mT$. The quotient $\mC=\mA:\mB$ is defined as a module satisfying the conditions $\mC\mB\equiv0(\mA)$ and, if $\mD\mB\equiv0(\mA)$, then $\mD\equiv0(\mC)$; thus $\mC$ is the ``smallest'' module for which $\mC\mB\equiv0(\mA)$ holds. This determines the quotient uniquely as the greatest common divisor of all modules $\mD$ for which $\mD\mB\equiv0(\mA)$; such $\mD$ exist, since the zero module is certainly one of them.

From the definition it follows: if $\mB$ is a multiple of $\overline{\mB}$, then $\mA:\overline{\mB}$ is a multiple of $\mA:\mB$. If $\mA$ is a multiple of $\overline{\mA}$, then $\mA:\mB$ is a multiple of $\overline{\mA}:\mB$. Also
\(
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB .
\)
If the extension ring $\mT$ coincides with $\mR$, the module quotient becomes the ideal quotient $\ma:\mb$; hence the preceding rules also hold here. Since $\ma\mb\equiv0(\ma)$, one also has $\ma\equiv0(\ma:\mb)$.

5. \emph{If $\ma:\mb=\ma$, then $\mb$ is called prime to $\ma$.} Thus an ideal $\mb$ is prime to $\ma$ if and only if $\md\mb\equiv0(\ma)$ always implies $\md\equiv0(\ma)$. From the calculation rules under 4 it follows: if $\mb$ and $\mc$ are prime to $\ma$, then so are their product and their least common multiple. If $\mb$ is prime to $\ma$ and $\ma$ is prime to $\mb$, then $\ma$ and $\mb$ are called mutually prime. From §4, 4$\beta$, it follows that coprime ideals are also mutually prime.

\setcounter{footnote}{25}
\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 6.\par}
\vspace{0.35em}
{\bfseries\large Ideal theory under the assumption of the divisor-chain condition.\par}
\end{center}\nopagebreak[4]

Let a (commutative) ring $\mR$ be given in which axiom I, the divisor-chain condition, is satisfied. In what follows assume also a fixed well-ordering of all elements of $\mR$. This also determines a well-ordering of all ideals of $\mR$. Indeed, the two assumptions imply at once that every ideal of $\mR$ possesses an ideal basis consisting of finitely many elements. Passing from the well-ordering of the elements of $\mR$ to a quasi-lexicographic well-ordering of \NFolio{30}{46}all finite subsets of $\mR$,%
\footnote{This is to be understood as follows. Let the elements $a_1,\ldots,a_n$ of a finite subset $\mathfrak A_n$ be denoted so that the ordering of their indices agrees with the prescribed well-ordering in $\mR$. Every subset $\mathfrak A_n$ precedes one $\mathfrak A_m$ having $m>n$ elements. If $\mathfrak A_n$ and $\mathfrak B_n$ are subsets having the same number of elements, then $\mathfrak A_n$ is earlier than $\mathfrak B_n$ when the first element $a_i$ differing from the corresponding $b_i$ precedes $b_i$ in the well-ordering of $\mR$. Thus every system of finite subsets has a first element $\mathfrak A_n$. Given a well-ordering of $\mR$, no further choice postulate is needed; in particular, if $\mR$ is countable, as in the case of an algebraic number field, no choice postulate is involved at all. The role of the choice postulate in ideal theory was mentioned, without further detail, in \emph{Idealtheorie}, note 9.}
and assigning to each ideal, as distinguished basis, the first among its possible bases in this well-ordering of finite subsets, one obtains a well-ordering of the ideals together with that of the finite subsets.

\textbf{Theorem I.} \emph{Under the assumption of the divisor-chain condition, every ideal of $\mR$ admits a representation as the least common multiple of finitely many irreducible ideals, i.e. of ideals which cannot be represented as the least common multiple of two proper divisors.}

For the proof it is enough to show: if Theorem I is false for an ideal $\mm$, then $\mm$ possesses a proper divisor for which Theorem I is likewise false; from this one can construct, contrary to the divisor-chain condition, a divisor chain not terminating after finitely many steps. Indeed $\mm$ must be reducible, since otherwise $\mm=[\mm]$ would already give the desired representation. If $\mm=[\ma,\mb]$, Theorem I cannot hold for both $\ma$ and $\mb$ at the same time; otherwise the corresponding representation would follow for $\mm$. Hence there are proper divisors of $\mm$ for which Theorem I is false; let $\ma_1$ be the first of these in the well-ordering of ideals. Constructing in the same way, from $\ma_1$, a proper divisor $\ma_2$, and in general from $\ma_i$ a proper divisor $\ma_{i+1}$, one obtains a well-defined divisor chain which does not terminate, contradicting the assumption.%
\footnote{Theorem I plainly holds in the same way for module domains, if the divisor-chain condition is assumed for the system of all modules. Theorem I has a purely set-theoretic character---it is also the only theorem whose proof uses the well-ordering of the ideals. Independently of all operations, the following set-theoretic concepts are involved. In a set $\mathfrak M$, let a subset $\Sigma$ of the power set---that is, a system of subsets---be distinguished. Assume $\Sigma$ to be well-ordered; call its elements $\Sigma$-sets. Assume in $\Sigma$ the chain condition: every chain of $\Sigma$-sets $\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots$ such that $\mathfrak A_\nu$ is a proper superset of $\mathfrak A_{\nu-1}$ terminates after finitely many steps. A $\Sigma$-set $\mathfrak A$ is called reducible if it is the intersection of two $\Sigma$-sets which are both proper supersets of $\mathfrak A$, and irreducible otherwise. The preceding arguments then show that every $\Sigma$-set can be represented as the intersection of finitely many irreducible $\Sigma$-sets.}

Because the divisor-chain \NFolio{30}{47}condition is assumed, §5, 2 permits us simply to speak of primary ideals. The connection between primary and irreducible ideals is the following.

\textbf{Theorem II.} \emph{Under the assumption of the divisor-chain condition, every irreducible ideal is primary; equivalently, every non-primary ideal is reducible.}

Passing to a residue-class ring $\mR\mid\mm$ preserves the divisor-chain condition by homomorphism. The representation of $\mm$ as a least common multiple corresponds to the representation of the zero ideal; and by the first isomorphism theorem (§4, 3), primary divisors of $\mm$ correspond again to primary ideals in $\mR\mid\mm$ and conversely. Thus it is enough to consider the decomposition of the zero ideal in the residue-class ring. Since that ring is again a ring of the same generality, one may from the outset suppose the ideal to be decomposed to be the zero ideal of $\mR$.

Suppose then that the zero ideal of $\mR$ is not primary. There is at least one pair of ideals $\ma,\mb$ -- and $\mb$ may be assumed principal -- such that
\[
\ma\ne(0),\qquad \mb^\varkappa\ne(0)\quad\text{for every }\varkappa,
\qquad\text{but}\qquad \ma\mb=(0).
\]
Form the chain of ideal quotients
\(
\ma,\quad \ma:\mb,\quad \ldots,\quad \ma:\mb^\nu,\quad\ldots .
\)
This chain terminates. Suppose, for instance, that
\(
\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots
\) is equal to every subsequent ideal of the chain.
Thus $\mt=\mt:\mb$, or $\mb$ is prime to $\mt$. Further, $\mt$ is a divisor of $\ma$ different from the zero ideal, and $\mb^\varkappa$ is different from the zero ideal for every exponent $\varkappa$. It therefore suffices, for the proof of Theorem II, to establish
\(
        (0)=[\mt,\mb^{m+1}].
\)
By definition,
\[
        \mb^{m-1}\mt\equiv0\pmod{\ma},\qquad\text{hence}\qquad \mb^m\mt=(0),
\]
so it remains only to show
\[
        \mc=[\mt,\mb^{m+1}]\equiv0\pmod{\mb^m\mt}.
\]
This follows from the assumptions that $\mb$ is principal and prime to $\mt$. Every element $c$ of $\mc$, because of its divisibility by $\mb^{m+1}$, has a representation -- where $n$ denotes an integer symbol --
\[
        c=k b^{m+1}+n b^{m+1}=r b^m,
\]
where $r$ is again an element of $\mR$. From $c\equiv0(\mt)$ follows $r b^m\equiv0(\mt)$, and hence $r\equiv0(\mt)$, since $\mt:\mb=\mt$. Therefore $c\equiv0(\mt\mb^m)$, and Theorem II is proved.

\textbf{Theorem III.} \emph{Under the assumption of the divisor-chain condition, every ideal admits a shortest representation as the least common multiple of finitely many primary components belonging to distinct prime ideals, and hence greatest primary components\footnote{The corresponding prime ideals and the isolated components are uniquely determined. Compare \emph{Idealtheorie}, or W. Krull, ``Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie,'' Math. Ann. 90 (1923), pp. 55--64. In §7 a direct proof of uniqueness is given for the simple special case occurring there. The primary ideals there recognized as unique are isolated components.}.}

To obtain such a representation, it suffices (and this is always possible) to replace \NFolio{30}{48}the representation by irreducible ideals furnished by Theorem I -- hence, by Theorem II, by primary ideals -- by a shortest representation. If the primary ideals belonging to the same prime ideal are collected together, §5, 3 gives the asserted representation. The primary components may be called greatest because the least common multiple of any two or more of them is no longer primary.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 7.\par}
\vspace{0.35em}
{\bfseries\large Ideal Theory under the Assumption of the Double-Chain Condition.\par}
\end{center}\nopagebreak[4]

The simplifications, compared with the theory developed so far, rest on the auxiliary results given under 1 and 2.

1. \emph{If, in a commutative ring without zero divisors, the multiple-chain condition is satisfied, then the ring is already a field.} It is to be shown that, for $a\ne0$, the equation $ax=b$ always has a solution in the ring. That it can have at most one solution follows from the absence of zero divisors.

Let $\ma$ be the principal ideal generated by $a$. By assumption the sequence of powers terminates; let $\ma^m$ be equal to all following powers. If $\mb$ denotes the principal ideal generated by $b$, then
\[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{with}\quad \ma^{m+1}\mb=(a^{m+1}b).
\]
In particular the element $a^m b$ has a representation -- again with $n$ an integer symbol --
\[
        a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\]
where $c$ is an element of $\mR$. Since no zero divisors exist, this gives $b=ac$, proving that the ring is a field.

2. From 1 follows at once the auxiliary result: \emph{If the multiple-chain condition is satisfied in a commutative ring, then a prime ideal has no proper divisor different from $\mo$.}

Likewise one obtains the supplement: \emph{If only axiom II is satisfied, that is, the multiple-chain condition modulo every ideal different from the zero ideal, then every prime ideal different from the zero ideal has no proper divisor different from $\mo$.}

For the residue-class \NFolio{30}{49}ring modulo a prime ideal $\mpideal$ is, by definition, a ring without zero divisors; since the multiple-chain condition is also preserved there by homomorphism, it is a field by 1. From the one-to-one correspondence between the divisors of $\mpideal$ and the ideals in the residue-class ring, $\mpideal$ has no proper divisor other than $\mo$.%
\footnote{No identity element need exist in $\mR$, nor therefore in $\mo$, the ideal consisting of all elements of $\mR$, although an identity class exists in the residue-class ring by 1. The simplest example of this kind, in the weaker case of the supplement, is furnished by the system of all even integers.}

\textbf{Theorem IV.} \emph{If the double-chain condition is satisfied in a commutative ring, then in every shortest representation of an ideal the primary components not belonging to the unit ideal $\mo$ are uniquely determined.}

\emph{Supplement.} Under the assumptions of axioms I and II, Theorem IV holds for every ideal different from the zero ideal.

Let
\(
\mm=[\mq,\mq_1,\ldots,\mq_r]
   =[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
\)
be shortest representations of $\mm$ by greatest primary components, with associated
prime ideals $\mo,\mpideal_1,\ldots,\mpideal_r$ and, respectively,
$\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}$. The component $\mq$,
respectively $\mbar\mq$, is to be omitted when no primary ideal belonging to $\mo$
occurs. Since
\(
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
\equiv0(\mm),
\)
each $\mbar\mpideal_i$ must divide some $\mpideal_i$ and hence, by the
auxiliary result, must be identical with it. Conversely, each $\mpideal_k$ must
coincide with some $\mbar\mpideal_k$; thus the prime ideals different from $\mo$
agree, $\mpideal_\lambda=\mbar\mpideal_\lambda$. Further,
$\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$, and hence
$\mq_\lambda\equiv0(\mbar\mq_\lambda)$, because the remaining components are not
divisible by $\mpideal_\lambda$ and therefore are prime to $\mbar\mq_\lambda$.
The converse congruence $\mbar\mq_\lambda\equiv0(\mq_\lambda)$ follows in the same
way, proving the uniqueness of the primary components not belonging to $\mo$.
Finally, if $\mq$ actually occurs, then $\mbar\mq$ must also actually occur because
the representations are shortest; this also proves the uniqueness of the associated
prime ideals. The proof further shows that every representation containing no
primary component belonging to $\mo$ is already shortest.

3. If to the double-chain condition one adds the existence of an identity element, Theorem IV sharpens to the following.

\textbf{Theorem V.} \emph{In a commutative ring with identity in which the double-chain condition is satisfied, every ideal can be represented uniquely as a product of finitely many pairwise coprime primary ideals.}

\emph{Supplement.} Under axioms I, II, III, Theorem V holds for every ideal different from the zero ideal.

Because an identity element exists, $\mo^2=\mo$; hence every primary ideal belonging to $\mo$ is equal to $\mo$ and cannot occur in a shortest representation of an ideal \NFolio{30}{50}different from $\mo$. Thus, by Theorem IV, the primary components are uniquely determined, and at the same time every representation becomes shortest after omitting $\mo$. By the auxiliary result under 2, two distinct prime ideals are always coprime; by the calculation rules of §4, 4, the same holds for their primary components. The least common multiple therefore becomes their product.

From the same assumptions there further follows the

\textbf{Auxiliary result.} \emph{In a commutative ring with identity and the double-chain condition, the prime ideals prime to an ideal $\mm$ are exactly those, apart from the unit ideal, which do not divide $\mm$. The notions prime and coprime coincide.}

\emph{Supplement.} Under axioms I, II, III, the ideal $\mm$ must be assumed different from the zero ideal.

If $\mpideal$ does not divide $\mm$, then it is different from all prime ideals belonging to $\mm$, and by the auxiliary result under 2 it is not divisible by any of those prime ideals distinct from $\mo$. Hence it is prime to each primary component and therefore to $\mm$; at the same time it is coprime to each component and hence to $\mm$.

If, however, $\mpideal\ne\mo$ divides $\mm$, then it must coincide with one of the associated prime ideals. Let it belong to the component $\mq=\mq_1$. Then $\mq:\mpideal$ is a proper divisor of $\mq$, since
\[
        \mpideal^{\varrho-1}\equiv0(\mq:\mpideal),\qquad
        \mpideal^{\varrho-1}\not\equiv0(\mq).
\]
At the same time $\mq:\mpideal$, as a divisor of $\mpideal^{\varrho-1}$, is divisible by only one prime ideal different from $\mo$ and is therefore primary. By the uniqueness of the decomposition, the product
\[
        (\mq:\mpideal)\mq_2\ldots\mq_r,
\]
which is divisible by $\mm:\mpideal$, is a proper divisor of $\mm$; hence $\mpideal$ is not prime to $\mm$.

Thus an ideal $\mt\ne\mo$ is prime to $\mm$ if and only if none of the prime ideals belonging to $\mt$ divides $\mm$; but in that case $\mt$ is also coprime to $\mm$. Conversely, coprime ideals are always mutually prime (§5, 5), so the two concepts coincide under these assumptions.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 8.\par}
\vspace{0.35em}
{\bfseries\large Ideal theory under integral closedness in the quotient field.\par}
\end{center}\nopagebreak[4]

The ideal theory developed so far is now to be sharpened to the usual one by adjoining the last two axioms.

1. \emph{Auxiliary result.} Let $\mR$ be a commutative ring without zero divisors and with an identity element. If the divisor-chain condition is assumed in $\mR$ (axioms \NFolio{30}{51}I, III, IV), then from $\ma=\ma\mb$ and $\ma\ne(0)$ it follows that $\mb=\mo$. Hence
\(
        \mc^\varrho\ne\mc^{\varrho+1}
\)
for all ideals different from the zero and unit ideals.%
\footnote{On the other hand, under the same assumptions one cannot infer $\mb=\mc$ from $\ma\mb=\ma\mc$. For example, let $\mR$ be the polynomial domain in $x,y$ over a field, with $\ma=(x,y)$, $\mb=(x^2,xy,y^2)$, $\mc=(x^2,y^2)$. Then $\ma\mb=\ma\mc=\ma^3$, but $\mb\ne\mc$.}
The proof is the same as for the auxiliary result §1, 3, since $\ma\mb$ may be regarded as a finite module over $\mb$. Let $\alpha_1,\ldots,\alpha_n$ be an ideal basis of $\ma$ existing by I. From $\ma=\ma\mb$ one obtains the system
\[
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n,
        \qquad b_{ik}\equiv0\pmod{\mb},\quad i=1,\ldots,n .
\]
Since $\mR$ has no zero divisors, it follows that $|b_{ik}-e_{ik}|=0$; here $e_{ik}=0$ for $i\ne k$ and $e_{ii}=e$. From the equation
\(
        e^n+b_1e^{n-1}+\ldots+b_n=0
\)
with $b_i\equiv0\pmod{\mb}$ it follows that $e\equiv0\pmod{\mb}$ and therefore $\mb=\mo$.

2. It remains to show only that, after adjoining integral closedness in the quotient field (axiom V) to axioms I through IV, every primary ideal different from the zero ideal is a power of its associated prime ideal. The uniqueness of the resulting representation
\(
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
\)
for every ideal different from the zero ideal has already been proved by Theorem V and the auxiliary result under 1. At the same time it has been shown that these prime ideals have no proper divisor distinct from the unit ideal. The proof is first given for exponent two, using Dedekind's corollary II (§1, 4), and then in general by complete induction.

\emph{Auxiliary result.} \emph{Under axioms I through V there are no primary ideals of exponent two other than $\mq=\mpideal^2$.}

It is to be shown that from
\[
        \mpideal^2\equiv0\pmod{\mq},
        \qquad \mq\equiv0\pmod{\mpideal},
        \qquad \mq\not\equiv0\pmod{\mpideal^2}
\]
there necessarily follows $\mq=\mpideal$. Thus choose
\[
        c\equiv0\pmod{\mq},
        \qquad\text{hence } c\equiv0\pmod{\mpideal},
        \qquad\text{but } c\not\equiv0\pmod{\mpideal^2}.
\]
From the auxiliary result §7, 3, it follows that $\mo c:\mpideal$ is a proper divisor of $\mo c$; hence there is an element $b$ such that
\[
        b\mpideal\equiv0\pmod{\mo c}\equiv0\pmod{\mq},
        \qquad\text{but }b\not\equiv0\pmod{\mo c}.
\]
Thus $\gamma=b/c$ is not integral, that is, it belongs to the quotient field but not to $\mR$. We must prove $b\not\equiv0(\mpideal)$; then, since $\mq$ is primary and belongs to $\mpideal$, it follows that $\mpideal\equiv0(\mq)$.

By Dedekind's corollary II there exist elements $m,n$ of $\mR$ such that
\(
        \gamma=b/c=m/n
\)
and $m^2/n$ is also not integral; that is,
\[
        bn=mc,
        \qquad m\not\equiv0(\mo n),
        \qquad m^2\not\equiv0(\mo n).
\]
Multiplying $b\mpideal$ by $m$ gives
\[
        mb\mpideal\equiv0\pmod{\mo mc},
        \qquad\text{hence}\qquad \equiv0\pmod{\mo nb},
        \qquad\text{and therefore}\qquad m\mpideal\equiv0\pmod{\mo n}.
\]
\NFolio{30}{52}The last implication uses the fact that the ring has no zero divisors. Therefore $m\not\equiv0\pmod{\mpideal}$, (because $m^2\not\equiv0\pmod{\mo n}$), and $n\equiv0\pmod{\mpideal}$; the latter again follows from the auxiliary result §7, 3, since $\mo n:\mpideal$ is a proper divisor of $\mo n$ because $m\not\equiv0(\mo n)$. The four relations
\[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\]
now imply $b\not\equiv0(\mpideal)$. For, since $\mpideal^2$ is primary, one first gets $mc\not\equiv0(\mpideal^2)$, and then $b\not\equiv0(\mpideal)$ from $bn=mc$. This proves the auxiliary result.

3. \emph{Auxiliary result.} \emph{Under axioms I through V there are no primary ideals of exponent $\varrho$ other than $\mq=\mpideal^\varrho$.}

This follows from the auxiliary result under 2 without further use of the axioms.\footnote{The proof of auxiliary result 3 under the assumption of auxiliary result 2 is found in Masazo Sono, \emph{On Congruences II}, §§9 and 10. Compare note 19.} First one proves:
\[
        \text{if }c\equiv0\pmod{\mpideal},\quad c\not\equiv0\pmod{\mpideal^2},
        \quad\text{then}\quad
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})
\]
for every $\sigma$. By the result under 2, $\mpideal=(\mo c,\mpideal^2)$. Assuming
\(
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma),
\)
multiplication by $\mpideal$ and the distributive law give
\[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\]
The desired result may be put in the following second form: if
\[
        \mq\equiv0\pmod{\mpideal^\sigma},
        \qquad \mq\not\equiv0\pmod{\mpideal^{\sigma+1}},
        \qquad \mpideal^{\sigma+\lambda}\equiv0\pmod{\mq},
        \quad \lambda\geqq1,
\]
then already $\mpideal^{\sigma+\lambda-1}\equiv0\pmod{\mq}$. Indeed, since $\mq\equiv0\pmod{\mpideal}$ but $\mq\not\equiv0\pmod{\mpideal^{\varrho+1}}$, such an exponent $\sigma\geqq1$ exists for every primary ideal; the latter condition follows from $\mpideal^\varrho\equiv0\pmod{\mq}$ and $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ by the result under 1. Repeated application of the second form gives $\mpideal^\sigma\equiv0(\mq)$ and hence $\mq=\mpideal^\sigma$.

From the assumption of the second form and from the representation of $\mpideal^\sigma$, each element $q$ of $\mq$ satisfies
\[
        q\equiv bc^\sigma\pmod{\mpideal^{\sigma+1}},
        \qquad b\not\equiv0\pmod{\mpideal},
        \quad\text{or}\quad bc^\sigma\equiv0\pmod{(\mq,\mpideal^{\sigma+1})}.
\]
Since $(\mq,\mpideal^{\sigma+1})$ is primary, it follows that
\[
        c^\sigma\equiv0\pmod{(\mq,\mpideal^{\sigma+1})},
        \quad\text{or}\quad
        c^{\sigma+\lambda-1}\equiv0\pmod{(\mq,\mpideal^{\sigma+\lambda})},
\]
and hence $\mpideal^{\sigma+\lambda-1}\equiv0\pmod{\mq}$.

4. Summarizing, one obtains:

\textbf{Theorem VI.} \emph{If axioms I through V hold in a commutative ring, then every ideal different from the zero and unit ideals can be represented uniquely as a product of powers of finitely many prime ideals different from the zero and unit ideals. These prime ideals have no proper divisor different from the unit ideal.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 9.\par}
\vspace{0.35em}
{\bfseries\large The Axioms as Consequences of the Assumed Decomposition.\par}
\end{center}\nopagebreak[4]

Conversely, in \NFolio{30}{53}order to infer the axioms from the existence of the usual ideal decomposition --- which by Theorem VI follows from axioms I through V --- the decomposition must be assumed in the following form.

\textbf{Assumption.} \emph{In the commutative ring $\mR$, every ideal not generated by the zero or the unit element is representable uniquely as a product of powers of prime ideals. These prime ideals are simple ideals not generated by the unit element --- i.e. they have no proper divisor different from $\mo$; conversely all simple ideals are prime ideals. The uniqueness is to hold in the sharp form that}
\(
        \ma^\varrho\ne\ma^{\varrho+1}
\)
\emph{for every ideal not generated by the zero or by the unit element.}

The existence of an identity element is not assumed here. If no identity element exists, the condition ``not generated by the unit element'' is no restriction.

\textbf{1. Proof of axiom III (existence of the identity element).} Suppose axiom III is not satisfied. It is to be shown that $\mo^2$ becomes a simple ideal without being prime, contrary to the assumption. By the sharp uniqueness assumption, $\mo\ne\mo^2$; hence $\mo\not\equiv0(\mo^2)$, but $\mo^2\equiv0(\mo^2)$, and so $\mo^2$ is not prime. It is, however, simple: it cannot be divisible by any prime ideal different from $\mo$, and by the assumed product representation it has no divisors except $\mo$ and $\mo^2$.

\textbf{2. Proof of axiom IV (ring without zero divisors).} If $a$ is a zero divisor, say $ab=0$ with $a\ne0$ and $b\ne0$, then multiplication of the product representations of the principal ideals generated by $a$ and $b$ gives
\(
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k},
\)
where the $\mpideal$ are different from the zero and unit ideals, the latter because the identity element has already been proved to exist. Take the representation to be shortest, in the sense that deleting any factor yields a proper divisor of the zero ideal; this need not be automatic, since no uniqueness assumption has \NFolio{30}{54}been made about the zero ideal. If only one prime ideal occurs, then
\(
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1},
\)
contrary to the sharp uniqueness demand. If more than one prime ideal occurs, then
\[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\]
because, by the existence of the identity element, $\mpideal_1$ is coprime to all the other prime ideals. This again contradicts the sharp uniqueness condition.

\textbf{3. Proof of axioms I and II (the chain conditions).} The assumptions give, for every ideal different from the zero ideal: \emph{divisibility implies a product representation}. Thus from $\mm\equiv0(\ma)$ and $\ma\ne\mo$ follows $\mm=\ma\mb$ with $\mb\not\equiv0(\mm)$. Let
\[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r},
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\]
then every $\mbar\mpideal$ is identical with some $\mpideal$, and $\sigma_i\leqq\varrho_i$. The assertion therefore follows with
$\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$, where of course some of the $\sigma_i$ may be zero. Thus $\mm$ has only the finitely many divisors corresponding to the combinations $0\leqq\sigma_i\leqq\varrho_i$; consequently the double-chain condition holds in the residue-class ring modulo $\mm$. Axioms I and II are thereby proved: the divisor-chain condition also holds in $\mR$ itself, since every proper divisor of the zero ideal is different from the zero ideal.

\emph{The proof of axiom V, integral closedness in the quotient field, uses the standard consequences of ideal decomposition, which must therefore first be derived.}

4. \emph{The residue-class ring modulo every ideal different from the zero ideal is a principal-ideal ring.} The ideal may be assumed different from the unit ideal, since for the residue-class ring consisting only of the zero element the assertion is immediate.

If the ideal is first primary, $\mq=\mpideal^\varrho$, and if $c\equiv0(\mpideal)$ but $\not\equiv0(\mpideal^2)$, then by 3 one has $\mo c=\mpideal\ma$ with $(\ma,\mpideal)=\mo$. Consequently
\[
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)
        \qquad\text{for every }\sigma\leqq\varrho;
\]
so every ideal in the residue-class ring modulo a primary ideal is principal. In general, if
\[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r,
        \qquad\text{with }\mq_i=\mpideal_i^{\varrho_i},
\]
and the corresponding representation of the residue-class ring as a direct sum is
\[
        \mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r,
\]
then $\mbar\ma_i$ is isomorphic to $\mR\mid\mq_i$ (§ 4, 5), and consequently every ideal of $\mbar\ma_i$ is principal. If $\mbar\mc$ is any ideal of the residue-class ring, then $\mbar\ma_i\mbar\mc$ is a principal ideal $\mbar\ma_i\mbar c_i$; hence
\[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\]
\NFolio{30}{55}where $\mbar c=\mbar c_1+\ldots+\mbar c_r$. Indeed, since $\mbar\ma_i\mbar\ma_k=(0)$ and $\mbar c_i\equiv0(\mbar\ma_i)$, the principal ideals $\mbar\ma_i\mbar c_i$ and $\mbar\ma_i\mbar c$ of $\mbar\ma_i$ agree.

The theorem on principal-ideal residue rings also has the following familiar form:

\emph{If $\mc$ is any ideal, it can be transformed into a principal ideal by multiplication with an ideal coprime to a prescribed ideal $\mb$.}

For, putting $\mm=\mb\mc$, the ideal $\mc$ becomes principal modulo $\mm$; that is,
\(
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb);
\)
so that $\mo c=\mc\ma$ and $(\ma,\mb)=\mo$.

\textbf{5. Theory of fractional ideals.} A fractional ideal means a finite $\mR$-module in the quotient field $\mK$.

\textbf{Theorem.} \emph{The nonzero finite $\mR$-modules in $\mK$ form an Abelian group under multiplication.}

The product of two finite $\mR$-modules is again a finite $\mR$-module; multiplication is associative and commutative; since $\mA=\mo\mA$, the unit ideal is the identity element of the system. It remains only to show that the equation
\(
        \mathfrak A\mX=\mo
\)
always has a solution in the system of finite $\mR$-modules.

\textbf{Preliminary remark.} If the equation $\mathfrak A\mT=\mathfrak B$ has one and only one solution, then $\mT$ is the module quotient $\mathfrak B:\mathfrak A$ (§ 5, 4). For
\[
        \mT\equiv0(\mathfrak B:\mathfrak A),
        \qquad
        \mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{or}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\]
If first $\mathfrak A$ is a \emph{principal module}, $\mathfrak A=(\alpha)$, then $\mX=(e/\alpha)$ is a solution of $\mathfrak A\mX=\mo$, and $\mX$ is again a finite $\mR$-module. It follows that \emph{every finite $\mR$-module is the module quotient of two ideals of $\mR$}, which justifies the term fractional ideal. Indeed, let $\tau_1,\ldots,\tau_r$ be a module basis of $\mT$, let $\tau_i=t_i/a$, and let $\mt$ be the ideal generated by the $t_i$ in $\mR$. Then $\mo a\cdot\mT=\mt$, whence by the preliminary remark $\mT=(\mt:\mo a)$, the quotient being taken in $\mK$.

The solution of $\mathfrak A\mX=\mo$ can now be given generally. Put $\mathfrak A=\ma:\mo c$, and choose $\mb$ so that $\ma\mb$ is the principal ideal $\mo a$. Then
\[
        \mathfrak A c=\ma,
        \qquad\text{and hence}\qquad
        \mathfrak A\mb c=\mo a
        \quad\text{or}\quad
        \mathfrak A\cdot(\mb c:\mo a)=\mo.
\]
Here $\mX$, as the quotient of an ideal by a principal ideal, is again a finite $\mR$-module. From the group property thus \emph{proved} it also follows that the \emph{module quotient of any two ideals $\ma:\mb$}, as the solution of the equation $\mb\mX=\ma$, is a \emph{finite $\mR$-module}.

6. From the group property follow further consequences.

\NFolio{30}{56}6\,$\alpha$. \emph{Cancellation is possible}; that is, from $\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ follows $\mathfrak T=\mathfrak A:\mathfrak B$, and conversely. For from $\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M$ comes $\mathfrak T\mathfrak B=\mathfrak A$, and conversely.

6\,$\beta$. \emph{Every fractional ideal (finite $\mR$-module) admits a representation $\mathfrak C=\ma:\mb$, where $\ma$ and $\mb$ are coprime; this condition determines $\ma$ and $\mb$ uniquely.} Existence follows from 5 and 6\,$\alpha$. From $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ follows $\ma\mbar\mb=\mb\mbar\ma$, and hence uniqueness when both $\ma,\mb$ and $\mbar\ma,\mbar\mb$ are assumed pairwise coprime.

6\,$\gamma$. \emph{Every principal module $\mo\eta$ generated by a nonintegral element (i.e. by an element belonging to $\mK$ and not to $\mR$) admits a representation as a quotient of principal ideals such that no power of the numerator is divisible by the denominator.} Let the reduced representation be $\mo\eta=\mb:\mc$, so $(\mb,\mc)=\mo$; choose $\ma$ according to 4 so that $\mo b=\mb\ma$ and $(\ma,\mc)=\mo$. Then
\(
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc,
\)
and since $\ma\mc=\mo b:\mo\eta$, the ideal $\ma\mc$ is principal as well; thus
\(
        \mo\eta=\mo b:\mo c.
\)
No power of $\ma\mb$ is divisible by $\mc$, because $(\ma,\mc)=\mo$ and $(\mb,\mc)=\mo$.

7. \emph{Proof of axiom V, integral closedness in the quotient field.} By 6\,$\gamma$, \emph{every nonintegral element of $\mK$ has a quotient representation}
\(
        \eta=a/c
\)
\emph{such that, in $\mR$, no power of the numerator is divisible by the denominator.} For from $\mo\eta=\mo b:\mo c$ it follows that $\eta$ differs from the quotient $b/c$ only by a unit of $\mR$. Such an element $\eta$ cannot satisfy an equation characterizing it as integral over $\mR$; for from
\(
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
\)
one would obtain $a^n\equiv0(\mo c)$ in $\mR$.

8. \emph{Consequence: If axioms I through IV hold in a commutative ring $\mR$, and every primary ideal is irreducible, then axiom V, integral closedness in the quotient field, also holds.} Because of axioms I through III, every prime-ideal power $\mpideal^\varrho$ is primary; in particular $\mpideal^2$ is primary and therefore irreducible by assumption. From this one must prove
\(
        \mpideal=(\mo c,\mpideal^2).
\)
Then, by the auxiliary result § 8, 3, every primary ideal is a prime-ideal power; together with the other assumptions, 7 gives integral closedness.

By the divisor-chain condition,
\(
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2),
\)
where only residue classes modulo $\mpideal$ are relevant as multipliers of the $c$, and the $c$ may be assumed linearly independent over the residue-class field modulo $\mpideal$. If $k>1$, this linear independence gives a representation
\[
        \mpideal^2=[\mq_1,\mq_2],
        \qquad \mq_1=(\mo c_1,\mpideal^2),
        \qquad \mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2),
\]
with both $\mq_1$ and $\mq_2$ proper divisors of $\mpideal^2$; hence $\mpideal^2$ would be reducible, contrary to the assumption. Thus $\mpideal=(\mo c,\mpideal^2)$, and the asserted consequence is proved.

Conversely, as a consequence of axioms I through V, every \NFolio{30}{57}primary ideal is immediately irreducible: a prime-ideal power $\mpideal^\varrho$ cannot be the least common multiple of proper divisors of the form $\mpideal^\sigma$ and $\mpideal^\tau$.

9. \emph{If zero divisors are allowed in the ring, then axioms I through III and integral closedness in the quotient ring do not imply that every primary ideal is irreducible}\footnote{Compare note 12.}. Let $\mT$ be a ring in which all axioms I through IV except integral closedness hold; such rings exist, for instance the finite orders distinct from the full system of quantities integral with respect to $\mR$ in a finite extension field of the quotient field of $\mR$, when axioms I through V hold in $\mR$ (§ 3, 2). By the consequence under 8 there is in $\mT$ a reducible primary ideal $\mq$. Let $\mpideal^\sigma$ be a proper multiple of $\mq$, and let $\mbar\mR$ be the residue-class ring $\mT\mid\mpideal^\sigma$, in which the ideal $\mbar\mq$ corresponding to $\mq$ is a nonzero reducible primary ideal. In $\mbar\mR$ axioms I through III hold, and integral closedness in the quotient ring also holds. For every element of $\mT$ not divisible by $\mpideal$ is coprime to $\mpideal^\sigma$; hence all regular elements of $\mbar\mR$ are units, and $\mbar\mR$ coincides with its quotient ring.
\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 10.\par}
\vspace{0.35em}
{\bfseries\large The double-chain condition and composition series.\par}
\end{center}\nopagebreak[4]

We now show that, for arbitrary module domains (§ 2) assumed to be well-ordered, the \emph{assumption that the double-chain condition holds} --- every divisor chain and every multiple chain of modules terminates after finitely many steps --- is identical with the \emph{assumption that a composition series exists}\footnote{The modules of the domain are abelian groups with respect to addition, in fact \emph{generalized} abelian groups, since the multiplier domain consists of the elements of $\mR$. Since they are abelian groups, the concept of composition series coincides here with that of chief series. The theorems of this paragraph remain valid if, under ``modules,'' one understands the totality of normal divisors of an arbitrary noncommutative, even generalized, group. The notation, slightly different from the earlier one, is meant to recall group theory.}. Specializing the module domain to a commutative ring gives the corresponding facts for the system of all ideals of the ring; under 2, module isomorphism is then throughout to be replaced by ring isomorphism.

A module domain $\mG$ is called \emph{simple} if in $\mG$ there are no $\mR$-modules \NFolio{30}{58}besides $\mG$ itself and the zero module $\mE$. A module $\mA$ is called \emph{simple in $\mG$} if $\mG\mid\mA$ is simple (greatest normal divisor).

\emph{A multiple chain}
\(
        \mG,\mA_1,\ldots,\mA_r,\mE
\)
\emph{is called a composition series of $\mG$ of length $r$} if all modules in the chain are distinct and if each module is \emph{simple in the preceding one}; that is, if the residue-class modules (the quotient groups) $\mA_{i-1}|\mA_i$ are simple module domains, as are $\mG|\mA_1$ and $\mA_r$. By forming the residue-class module $\mG|\mA$, the case in which a composition series exists from $\mG$ down to $\mA\ne\mE$ is reduced to the absolute case.

1. \emph{If the double-chain condition is assumed in $\mG$, then a composition series exists in $\mG$} --- provided $\mG\ne\mE$. From the assumed well-ordering of $\mG$ and the divisor-chain condition, one obtains as in § 6, by quasi-lexicographic ordering, a well-ordering of the system of all modules. This well-ordering, together with the divisor-chain condition, gives the existence of at least one module simple in $\mG$. Namely, let $\mE_1$ be the first proper divisor of $\mE$ in the well-ordering; generally let $\mE_i$ be the first proper divisor of $\mE_{i-1}$. The well-determined chain
\(
        \mE,\mE_1,\ldots,\mE_i,\ldots
\)
terminates after finitely many steps and therefore necessarily leads to a module $\mA_1$ simple in $\mG$. If $\mA_1\ne\mE$, the same procedure gives a module $\mA_2$ simple in $\mA_1$; in general, if $\mA_{i-1}\ne\mE$, there is a module $\mA_i$ simple in $\mA_{i-1}$. This gives a well-determined multiple chain
\(
        \mG,\mA_1,\ldots,\mA_i,\ldots,
\)
which terminates by the multiple-chain condition and is therefore a composition series of $\mG$.

2. \emph{If a composition series exists in $\mG$, then the double-chain condition holds in $\mG$.} The proof is by complete induction and does not require a well-ordering of $\mG$. In the course of the induction one obtains at the same time a proof of the Jordan--Hölder theorem under the sole assumption that a composition series exists\footnote{Compare Masazo Sono (note 19), \emph{On Congruences I}, §§ 11--13, for the case of rings. There the analogue of a composition series in noncommutative groups is also treated: series $\mR,\mA_1,\ldots,\mA_r,\mE$, where each $\mA_i$ is an ideal and is simple in $\mA_{i-1}$, without necessarily being an ideal in $\mR$. The foregoing arguments remain valid for noncommutative groups if, by a multiple chain, one means a chain $\mG,\mA_1,\ldots,\mA_i,\ldots$ in which each $\mA_i$ is normal in $\mA_{i-1}$, and divisor chains are defined correspondingly. Compare also Dedekind, ``Über die von drei Moduln erzeugte Dualgruppe,'' Math. Ann. 53 (1900), pp. 371--403. There, for much more general domains (module groups), the Jordan--Hölder theorem is likewise proved (§ 6, XVI) under the existence assumption alone. In place of the second isomorphism theorem there occurs a somewhat weaker correspondence relation, and consequently the statement of the theorem is also somewhat weaker; the principle of the proof is identical with the one given here.}.

If $\mG$ is simple, so that $r=0$ and the only composition series is $\mG,\mE$, then the following assertions hold:
$\alpha$) Through every module simple in $\mG$ one can draw a composition series.\par
$\beta$) Jordan--Hölder \NFolio{30}{59}theorem: every composition series is of the same length and the system of quotient groups (residue-class modules) agrees up to order, that is, corresponding quotient groups are isomorphic.\par
$\gamma$) Through any module different from $\mG$ one can draw a composition series.\par
$\delta$) The multiple-chain condition holds.\par
$\varepsilon$) The divisor-chain condition holds.

The assertions $\alpha)$ through $\varepsilon)$ may therefore be assumed to hold for every module domain possessing a composition series of length $\bar r<r+1$. We prove them under the \emph{assumption that in $\mG$ there is a composition series}
\(
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
\)
\emph{of length $r+1$.}

\textbf{2$\alpha$.} If there is no module simple in $\mG$ other than $\mA$, there is nothing to prove. Let $\mB$ be simple in $\mG$ and $\mB\ne\mA$. It is to be shown that a composition series of $\mG$ passing through $\mB$ exists. Since $\mA$ and $\mB$ are both simple in $\mG$ and are distinct, necessarily $(\mA,\mB)=\mG$. Put $\mM=[\mA,\mB]$. By the second isomorphism theorem (§ 4, 2),
\[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{and}\qquad
        \mG|\mA\simeq\mB|\mM.
\]
Thus $\mM$ is simple in $\mA$ and in $\mB$. Since $\mA$ has a composition series of length $r<r+1$, the induction hypotheses $\alpha$ and $\beta$ give in $\mA$ a composition series of length $r$ through $\mM$, say
\(
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE;
\)
consequently
\(
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\)
is a composition series of $\mG$ passing through $\mB$.

\textbf{2$\beta$.} To prove the Jordan--Hölder theorem, let
\[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{and}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE,
 \quad s\geqq r,
\]
be two composition series of $\mG$. If $\mA=\mB$, the result follows from the induction assumption for length $r<r+1$. Otherwise compare them with the series constructed under 2$\alpha$,
\[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{and}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE.
\]
By the induction hypothesis, the \NFolio{30}{60}system of quotient groups of (1) and (3) agrees; likewise that of (2) and (4), since the tail of (4) beginning with $\mB$ is a composition series of length $r$. Thus $s=r$. The isomorphisms under 2$\alpha$ give agreement between (3) and (4), and hence between (1) and (2). This proves the Jordan--Hölder theorem.

\textbf{2$\gamma$.} Preliminary remark. \emph{Let $\mA,\mB,\mH$ be modules of $\mG$, and suppose $\mB$ is simple in $\mA$. Then the modules $(\mB,\mH)$ and $(\mA,\mH)$ either coincide, or $(\mB,\mH)$ is simple in $(\mA,\mH)$.} By the second isomorphism theorem (§ 4, 2),
\[
        (\mA,\mB,\mH)|(\mB,\mH)
        \simeq
        \mA|[\mA,(\mB,\mH)],
\]
or, since $\mB\equiv0(\mA)$,
\[
        (\mA,\mH)|(\mB,\mH)\simeq \mA|\mC,
        \qquad
        \mC=[\mA,(\mB,\mH)].
\]
Here $\mC\equiv0(\mA)$; on the other hand $\mB\equiv0(\mC)$, because $\mB\equiv0(\mA)$ and $\mB\equiv0((\mB,\mH))$. Hence $\mC$ lies between $\mA$ and $\mB$ and is therefore, by assumption, identical with $\mA$ or $\mB$. This proves the preliminary remark.

Now let
\(
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
\)
be a composition series of $\mG$, and let $\mH$ be an arbitrary module of $\mG$ different from $\mG$. To show that a composition series passes through $\mH$, form
\[
        \mG,(\mA,\mH),(\mA_1,\mH),\ldots,(\mA_r,\mH),\mH.
\]
By the preliminary remark, the distinct modules among these, say $\mG,\mC,\mC_1,\ldots,\mC_s,\mH$, form a composition series from $\mG$ to $\mH$; thus $\mC$ --- which in the special case 2$\alpha$ coincides with $\mH$ --- is simple in $\mG$. By 2$\alpha$, $\mC$ possesses a composition series of length $r<r+1$, and consequently, by the induction hypothesis, one can draw in $\mC$ a composition series through $\mH$; adjoining $\mG$ gives in $\mG$ a composition series through $\mH$. Repeating the argument shows that such a series may in particular be chosen as an extension of the series just constructed from $\mG$ to $\mH$.

\textbf{2$\delta$.} Proof of the multiple-chain condition. Suppose again that a composition series of length $r+1$ exists in $\mG$, and let
\(
        \mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots
\)
be a multiple chain, each module being a proper multiple of the preceding one. That the chain begins with $\mG$ is no restriction of generality, since $\mG$ may always be adjoined as first term. By 2$\gamma$ there is a composition series through $\mB$, and hence $\mB$ has a composition series of shorter length. By the induction hypothesis, the chain
\(
        \mB,\mB_1,\ldots,\mB_\nu,\ldots
\)
terminates after finitely many steps. Hence the same is true after adjoining $\mG$.

\textbf{2$\varepsilon$.} Proof of the divisor-chain condition. Again assume a composition \NFolio{30}{61}series of length $r+1$ in $\mG$, and let
\(
        \mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots
\)
be a divisor chain, each module being a proper divisor of the preceding one. Again there is no restriction in assuming that the chain begins with $\mE$. By 2$\gamma$ there is a composition series through $\mC$, and hence in $\mG\mid\mC$ there is a composition series of shorter length. By the induction hypothesis, the divisor chain
\[
        \mC\mid\mC,\mC_1\mid\mC,\ldots,\mC_\nu\mid\mC,\ldots
\]
terminates after finitely many steps. By the one-to-one correspondence furnished by the first isomorphism theorem (§ 4, 2), the same holds for the original chain beginning with $\mC$, and hence also for the chain with $\mE$ adjoined.

\emph{The equivalence of the two assumptions --- existence of a composition series and the double-chain condition --- is thereby proved.}

\begin{center}
(Received August 13, 1925.)
\end{center}

\setcounter{footnote}{0}
\PaperStart{31}{1927}{The Discriminant Theorem for Orders of an Algebraic Number Field or Function Field}\NFolio{31}{82}
\section*{31. The Discriminant Theorem for Orders of an Algebraic Number Field or Function Field.}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927), pp. 82--104

By \emph{Emmy Noether} in Göttingen.\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

\emph{Dedekind's} discriminant theorem says, as is well known: a prime number divides the field discriminant if and only if it is divisible at least by the square of a prime ideal.

I show in what follows that this theorem remains valid for all finite \protect\Example{72}orders of a finite algebraic number field, that is, for all such rings of algebraic integers which contain the ring of all rational integers, in the following form: \emph{a prime number $p$ divides the \protect\Example{12}discriminant of an order if and only if, in the ideal decomposition valid in the order}\srcfn{1)}{Cf. \emph{E. Noether}, \emph{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}, Math. Ann. 96 (1926), pp. 26--61. For all definitions reference is made to this paper, cited below as ``\emph{Ideal Theory}''. In what follows, ``order'' always means ``finite order'', and ``ring'' a commutative ring.} \emph{of the principal ideal $(p)$ into greatest primary components, at least one proper primary ideal occurs, that is, one which is not a prime ideal.}

Since for the \protect\Example{42}principal order, the system of all integers of the field, there are no further primary ideals except powers of prime ideals, \emph{Dedekind's} theorem follows by specialization.

The proof of the theorem is reduced, by passing to the \protect\Example{90}residue-class ring of the order modulo $(p)$, to the decomposition theory of those rings which are of finite rank with respect to a field contained in the ring, that is, which form a commutative system of hypercomplex quantities with principal identity and coefficients from that same field. Here, in particular, the coefficient field is the \protect\Example{89}residue-class field of the rational integers modulo $p$, and the decomposition of $(p)$ corresponds in the residue-class ring to the decomposition of the zero ideal.

Thus if such a ring of finite rank is called \emph{completely reducible} when its \protect\Example{69}zero ideal can be represented as the least common multiple of finitely many prime ideals, the question is to find criteria for complete reducibility. As such a criterion one first obtains that, for a \emph{\protect\Example{110}perfect} field as coefficient domain, the ring is completely reducible if and only if the extension ring with algebraically closed coefficient domain is completely reducible. For this extension ring, however, the \NFolio{31}{83}nonvanishing of the discriminant is very easily recognized as a necessary and sufficient criterion for complete reducibility\srcfn{1)}{In a special case \emph{Hilbert} argues similarly: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1896.}; and since the discriminant of the order modulo each prime number passes into the discriminant of the residue-class ring, the discriminant theorem is thereby proved\srcfn{2)}{Related investigations, also in the noncommutative case, but restricted to the \emph{principal order} (maximal domain) and assuming rational integral number coefficients, are found in the recently published paper of \emph{A. Speiser}, \emph{Allgemeine Zahlentheorie}, Naturf. Gesellschaft Zürich 71 (1926), pp. 8--48. Cf. also the American literature cited there.}.

If one considers function fields instead of number fields, the order must now contain the ground domain of all rational integral functions, respectively, for algebraic functions of several indeterminates or for integral algebraic functions, the ground domain of all integral functionals with rational integral coefficients. In that case, the case of an \emph{imperfect coefficient domain} can also occur in the residue-class ring, for example when, in the case of an integral functional domain, one takes the residue-class ring modulo a prime number. For an imperfect field as coefficient domain one must distinguish between prime ideals of the first and of the second kind according as the residue field modulo the prime ideal is an extension field of the first or of the second kind\srcfn{3)}{In \emph{Steinitz's} familiar formulation, J. f. M. 137. Cf. the note to \S 2, no. 4, of this paper.}, and correspondingly between complete reducibility of the first and of the second kind. The criteria stated above refer throughout to complete reducibility of the first kind, which alone occurs in the perfect case. Hence, in the most general case, the \emph{discriminant theorem} says that \emph{a prime element of the ground domain divides the discriminant of an order if and only if, in the ideal decomposition of $(p)$, at least one properly primary component or one prime ideal of the second kind occurs}.

For the principal order this fact was first noticed in examples by \emph{Kronecker}, after the Festschrift had still given, erroneously, the formulation valid for the principal order of a number field, though without a complete proof. For the principal order \emph{Ostrowski}\srcfn{4)}{\emph{A. Ostrowski}, Zur arithmetischen Theorie der algebraischen Größen, Nachr. Gött. Ges. d. Wissensch. 1919.} gave a proof of the above discriminant theorem and further ramification theorems attached to it; at the same time a detailed survey of the literature is found there. Finally, \emph{the discriminant theorem for all orders of relative fields} follows as a direct consequence, by passing to the quotient ring with respect to each prime ideal of the ground domain. The idea of this passage, which is known in the special case, was emphasized in principle by \emph{W. Krull}\srcfn{5)}{Cf. his Danzig lecture, Jhrbr. d. D. Math. Ver. 34, \emph{p. 121}.}; a systematic theory of the quotient ring in the framework of more general investigations is given by \emph{H. Grell}\srcfn{6)}{\hypertarget{en-p31-p83-n6}{}\emph{Beziehungen zwischen den Idealen verschiedener Ringe} (to appear in Math. Annalen).}.

The uniform treatment of all \NFolio{31}{84}orders given here, and of perfect and imperfect coefficient domains, rests, besides the use of ideal theory, on taking from the outset the theory of rings of finite rank, and hence the general concept of a finite extension, as the basis, and not the concept of an extension generated by a primitive element. The module basis of an order, together with the relations among its elements, therefore takes the place of the powers of a primitive element of the field and of the defining equation\srcfn{1)}{This point of view is closely connected with \emph{Dedekind's} view of higher complex numbers: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1885.}, respectively of the powers of the fundamental form and of the fundamental equation.

Such a module basis passes, modulo every prime element of the ground domain, into a basis of the residue-class ring, whereas this need not hold even for the principal order when the basis consists of powers of a primitive element; nor for the basis consisting of powers of the fundamental form as soon as integral algebraic functions of several indeterminates are involved\srcfn{2)}{Cf. \emph{Ostrowski}, loc. cit., ``irregularity of the first kind''.}. Expressed differently: the residue-class ring of the polynomial domain in one indeterminate with coefficients in the ground domain, modulo an arbitrary defining equation, or even modulo the fundamental equation, need not be isomorphic modulo $p$ to the residue-class ring of the principal order modulo $(p)$. The main difficulties in the customary presentations lie in this disappearance of the isomorphism. Since this auxiliary polynomial domain does not occur here, these difficulties are thereby avoided automatically. At the same time the additive decomposition theory of the residue-class ring can be understood as the equivalent of the multiplicative decomposition of the equation; here too, decomposition into relatively prime factors corresponds to an additive decomposition in the polynomial residue-class ring.

It should be noted that the discriminant theorem can represent only the first theorem of a general ramification theory of orders, just as in the principal order the discriminant theorem is accompanied by the more refined theory of the ramification ideal, which there permits a more precise determination of exponents. This determination of exponents, which rests on the power representation of the primary factors of the equations, can be interpreted as the determination of the length of a composition series from $\mathfrak p$ to $\mathfrak q=\mathfrak p^\varrho$, and will presumably occur in this form in the general ramification theory.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S 1. Extension Rings of Fields.}\end{center}\nopagebreak[4]

\textbf{1.} We first place in front a few \textbf{remarks on arbitrary rings}. If $\mT$ is a ring and $S$ a system of elements of $\mT$, then by the ``ring derived from $S$ in $\mT$'' is meant the intersection of all rings in $\mT$ which contain $S$. Correspondingly one defines the ``ideal derived from $S$ in $\mT$'', or the ``$\mathsf{P}$-module derived from $S$ in $\mT$'', when $\mathsf{P}$ is a subring of $\mT$\srcfn{3)}{Cf. \emph{Ideal Theory}, \S 1.}.

If $\mR$ is a \NFolio{31}{85}subring of $\mT$ and $S$ a system of elements of $\mT$, the ring \emph{derived from $\mR$ and $S$ in $\mT$} is denoted as the ring $\mR[S]$ \emph{arising by ring-adjunction of $S$ to $\mR$}. This ring consists of all polynomials in the elements of $S$ with coefficients from $\mR$, where the equality and operation relations are fixed by the equality and operation relations in $\mT$. Because of these already fixed equality and operation relations it may suffice, in a special case, to form only a subsystem of all polynomials, for instance only all linear forms in $S$ with coefficients from $\mR$. Such a special case occurs, for example (cf. no. 2), when $\mR$ is a ring with identity element and $S$ is a field with the same identity element: all linear combinations $\sum c_i\gamma_i$, where $c_i$ belongs to $S$ and $\gamma_i$ to $\mR$, form the ring $\mR[S]$.

But when only the ring $\mR$ is given, and in addition a system $S$ of elements not contained in $\mR$ with equality relations, or also mutual operation relations, one can also construct the \emph{extension ring $\mR[S]$ arising by adjunction of $S$ to $\mR$}. One shows that there is always a ring containing $\mR$ and $S$, namely the ring formally consisting of all polynomials in $S$ with coefficients from $\mR$, with the usual operation rules fixed. For the definition of equality, aside from the operation rules, full freedom is still possible, except for the restriction that the equality definitions valid in $\mR$ and $S$ must be included. Thus it is necessary only that those polynomials be set equal which, by virtue of equality in $\mR$ and $S$ and by virtue of the operations, can be formed from equal elements of $\mR$ and $S$ in the same way. The ring $\mT$ so constructed, containing $\mR$ and $S$, is then identical with the ring derived in $\mT$ from $\mR$ and $S$\srcfn{1)}{Cf. \emph{Steinitz's} construction of the quotient field.}.

\textbf{2. Extension rings of fields.} From now on \emph{assume rings $\mathfrak R$ with identity element}, containing a \emph{field $\mathsf{P}$ as a subring}, and therefore over-rings of fields. The identity element $e$ of $\mathfrak R$ is then also the identity element of $\mathsf{P}$, and the ring is a $\mathsf{P}$-module.

If $\overline{\mathsf{P}}$ is an overfield of $\mathsf{P}$, the \emph{extension ring $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ arising by ring-adjunction of $\overline{\mathsf{P}}$ to $\mathfrak R$} is to be explained as follows.

\emph{It is assumed} that the set-theoretic \emph{intersection $[\mathfrak R,\overline{\mathsf{P}}]$ of $\mathfrak R$ and $\overline{\mathsf{P}}$ is $\mathsf{P}$}, and further that \emph{between the elements of $\mathfrak R$ and $\overline{\mathsf{P}}$ not belonging to $\mathsf{P}$ no operation relations} exist. This assumption can always be achieved by replacing $\overline{\mathsf{P}}$ by an equivalent extension field of $\mathsf{P}$, or also by replacing $\mathfrak R$ by an equivalent extension ring\srcfn{2)}{Two extension fields of $\mathsf{P}$ are called ``equivalent'', following \emph{Steinitz}, if they can be placed in isomorphism with one another in such a way that $\mathsf{P}$ corresponds elementwise to itself. Equivalent extension rings of $\mathsf{P}$ are to be defined correspondingly. By introducing new symbols one can always produce equivalent extensions; this freedom in the use of equivalent extensions is essential for what follows.}.

As \emph{elements of $\overline{\mathfrak R}$} one declares all formally formed linear combinations
\(
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma},
\)
where the $\bar c_{i_\lambda}$ \NFolio{31}{86}run through all elements of $\overline{\mathsf{P}}$ and the $\gamma_{i_\lambda}$ through all elements of $\mathfrak R$\srcfn{1)}{In general, elements from $\mathfrak R$ or $\overline{\mathfrak R}$ are denoted by Greek letters, and elements from $\mathsf{P}$ or $\overline{\mathsf{P}}$ by Latin letters.}. The definition is to be unique; that is, if the $\gamma$ are replaced by elements equal to them in $\mathfrak R$, and the $\bar c$ by elements equal to them in $\overline{\mathsf{P}}$, then the element in $\overline{\mathfrak R}$ is also to be declared equal.

As \emph{sum} one defines, uniquely in the sense that replacing a summand by an equal one in the equality definition to be fixed gives the same result,
\[
  \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
  =\sum(\bar c_i+\bar d_i)\gamma_i .
\]
Here zeros may occur among the $\bar c$ and $\bar d$, whereby formally the same $\gamma_i$ occur.

As \emph{product} one defines, in the same sense uniquely,
\[
  \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
  =\sum \bar c_i\bar d_k\gamma_i\gamma_k .
\]
For the \emph{equality definition} it is declared that, if $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ are \emph{linearly independent} with respect to $\mathsf{P}$, then two elements
\[
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   \quad\text{and}\quad
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
\]
are equal if and only if $\bar c_{i_\lambda}$ is equal to $\bar d_{i_\lambda}$ in $\overline{\mathsf{P}}$ for every $\lambda$. Expressed differently: elements of $\mathfrak R$ linearly independent with respect to $\mathsf{P}$ are declared to be linearly independent with respect to $\overline{\mathsf{P}}$.

By the definitions of sum and product the equality definition for all elements of $\overline{\mathfrak R}$ is thereby given. Indeed their expressibility by linearly independent elements from $\mathfrak R$ follows. For from a relation
\[
  \mu=c_1\gamma_1+\cdots+c_s\gamma_s\quad\text{in }\mathfrak R
\]
one obtains, by multiplication with $\bar b=\bar b e$ according to the product definition,
\[
  \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
  =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s,
\]
and hence, by the sum definition, the expressibility of all elements by linearly independent elements from $\mathfrak R$.

Consequently, if all elements have been expressed by linearly independent elements from $\mathfrak R$, the equality definition is equality of coefficients in $\overline{\mathsf{P}}$. It therefore agrees, for elements belonging simultaneously to $\mathfrak R$ and $\overline{\mathfrak R}$ or to $\overline{\mathsf{P}}$ and $\overline{\mathfrak R}$, with the equality valid there; whereas for the remaining elements of $\overline{\mathfrak R}$ the equality valid in $\mathfrak R$ and $\overline{\mathsf{P}}$ says nothing beyond the uniqueness required in the definition, because of the intersection assumption and the further condition\srcfn{2)}{Without this assumption there would be at least one element $\bar c$ belonging to $\overline{\mathsf{P}}$ but not to $\mathsf{P}$, for which $\bar c=\bar c e=\gamma$ would hold. Then, by the equality definition in $\mathfrak R$, $e$ and $\gamma$ would indeed be linearly independent with respect to $\mathsf{P}$, but dependent with respect to $\overline{\mathsf{P}}$. Because of the relations between elements of $\overline{\mathsf{P}}$ and $\mathfrak R$, the above equality definition would then not be possible; think, for instance, of the lowering of degree of a finite extension field when the ground field is replaced by an intermediate field.\par The above extension is, by contrast, characterized by the possibility of the appearance of new \protect\Example{70}zero divisors. Thus, for example, the residue-class ring of the polynomial domain with rational coefficients $\mathsf{P}$ modulo $x^2+1$ is a ring without zero divisors, isomorphic to the field $\mathsf{P}(\sqrt{-1})$, whereas on passing to the polynomial domain with coefficients from $\mathsf{P}(\sqrt{-1})$ zero divisors occur, corresponding to $(x+i)(x-i)=(x^2+1)$, although no factor is divisible by $x^2+1$.\par The corresponding statement holds, for example, for every finite number field; this is the conception first expressed by \emph{Dedekind} for the higher complex numbers. Cf. on this point \S 6, no. 4, at the end.}. \NFolio{31}{87}Similarly, the requirement that sum and product be unique entails no further relations, since equal elements may be assumed coefficientwise equal, and hence formally give the same sum and product expressions.

One now verifies at once that all axioms of the ring operation are fulfilled; thus \emph{the extension ring $\mathfrak R[\overline{\mathsf{P}}]$ generated by ring-adjunction always exists}.

\textbf{3. Ideals in $\mathfrak R$ and $\overline{\mathfrak R}$.} If $\mathfrak a$ is an ideal in $\mathfrak R$, then the module product $\overline{\mathfrak R}\mathfrak a$ is an ideal $\overline{\mathfrak a}$ in $\overline{\mathfrak R}$, the \emph{extension ideal} of $\mathfrak a$. At the same time $\overline{\mathfrak a}$ is the ideal derived from $\mathfrak a$ in $\overline{\mathfrak R}$; it consists of all linear combinations $\sum \bar c_i \alpha_i$, the sum in each case being over finitely many elements, where the $\alpha_i$ run through all elements of $\mathfrak a$ and the $\bar c_i$ through all elements of $\overline{\mathsf{P}}$.

If $\overline{\mathfrak b}$ is an ideal in $\overline{\mathfrak R}$, then the intersection $[\overline{\mathfrak b},\mathfrak R]$ is an ideal $\mathfrak b$ in $\mathfrak R$, \emph{the contraction ideal} of $\overline{\mathfrak b}$\srcfn{1)}{In \emph{H. Grell}'s terminology, in the work cited in \hyperlink{en-p31-p83-n6}{note 6 on p. 83} of the original.}. \emph{Every ideal $\mathfrak a$ of $\mathfrak R$ is a contraction ideal}, namely of its extension ideal $\overline{\mathfrak a}$. Indeed, every element $\alpha$ of $[\mathfrak R,\overline{\mathfrak a}]$ is of the form $\sum\bar c_i \alpha_i$, where the $\alpha_i$ may be assumed linearly independent with respect to $\mathsf{P}$ or $\overline{\mathsf{P}}$. Thus the elements $\alpha,\alpha_i$ become linearly dependent in $\overline{\mathfrak R}$, and hence, by the equality definition, also in $\mathfrak R$; therefore $\alpha$ \emph{belongs to $\mathfrak a$}. Since the converse also holds, $\mathfrak a=[\mathfrak R,\overline{\mathfrak a}]$.

\emph{If $\overline{\mathfrak p}$ is a prime ideal in $\overline{\mathfrak R}$, then $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ is a prime ideal in $\mathfrak R$}. For, by the second isomorphism theorem\srcfn{2)}{\emph{Ideal Theory}, \S 4, no. 3. The theorem is there stated only for ideals of the same ring; the same consideration shows its validity in the above form for arbitrary ideals $\overline{\mathfrak a}$ of $\overline{\mathfrak R}$. The ring homomorphism $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ induces, for the subring $\mathfrak R$ of $\overline{\mathfrak R}$, the ring homomorphism $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$. Under this homomorphism all and only the elements of $[\mathfrak R,\overline{\mathfrak a}]$ correspond to the zero element, and hence the ring isomorphism $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$ follows. The classes can be represented on the right and on the left by the same elements of $\mathfrak R$, for at each step of the proof each element is assigned the class it represents.}, the residue-class ring $\mathfrak R\,|\,\mathfrak p$ is isomorphic to a subring of $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$, and hence is a ring without zero divisors. Namely, there is the ring isomorphism
\[
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
   \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}],
\]
where $(\mathfrak R,\overline{\mathfrak p})$ denotes the sum, the greatest common divisor, of the modules $\mathfrak R$ and $\overline{\mathfrak p}$.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S 2. Rings of Finite Rank. Representation as a Direct Sum.}\end{center}\nopagebreak[4]

\textbf{1. Rings of finite rank.} If $\mathfrak A$ is a finite $\mathsf{P}$-module, then $\mathfrak A$ is of finite rank, say $k$, with respect to $\mathsf{P}$: that is, there are $k$, and no more, elements in $\mathfrak A$ linearly independent with respect to $\mathsf{P}$, and every system of $k$ elements of $\mathfrak A$ linearly independent with respect to $\mathsf{P}$ consequently forms a module basis of $\mathfrak A$. If a $\mathsf{P}$-module $\mathfrak B$ of finite rank is divisible by another $\mathfrak A$ of \emph{the same finite rank}, $\mathfrak B\equiv0\,(\mathfrak A)$, then they are therefore identical.

\emph{From now on assume that $\mathfrak R$ has finite rank $n$ with respect to $\mathsf{P}$}. Then every $\mathsf{P}$-module in $\mathfrak R$ has finite rank. Thus in every proper chain of divisors or multiples of $\mathsf{P}$-modules in $\mathfrak R$, the rank of each module must be \NFolio{31}{88}larger, respectively smaller, than the rank of the immediately preceding one; the chains break off after finitely many steps. In particular, \emph{the ``double-chain theorem'' holds for the system of all ideals in $\mathfrak R$}.

It follows from this\srcfn{1)}{\emph{Ideal Theory}, \S 7, no. 2.} that a prime ideal $\mathfrak p$ of $\mathfrak R$ has no proper divisor different from the unit ideal; hence the \emph{residue-class ring $\mathfrak R\,|\,\mathfrak p$ modulo a prime ideal different from the unit ideal is a field}. If $\mathfrak q$ is a primary ideal belonging to $\mathfrak p$, that is, $\mathfrak q\equiv0\,(\mathfrak p)$ and $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$, then the \emph{residue-class ring $\mathfrak R\,|\,\mathfrak q$ is a primary ring}, that is, a ring in which a power, here in any case already the $\varrho$-th, of every zero divisor vanishes; and \emph{$\mathfrak R\,|\,\mathfrak q$ contains only zero divisors and units}. The latter follows immediately from the fact that every ideal not divisible by $\mathfrak p$ is relatively prime to $\mathfrak p$, and hence also to $\mathfrak q$.

From the double-chain theorem and from the existence of the identity element it follows further\srcfn{2)}{\emph{Ideal Theory}, \S 7, no. 3, Theorem V.} that \emph{every ideal $\mathfrak a$ of $\mathfrak R$ can be represented uniquely as a product of finitely many pairwise relatively prime primary ideals}. Because of relative primeness this product is equal to the least common multiple and corresponds to a representation of the residue-class ring $\mathfrak R\,|\,\mathfrak a$ as a direct sum of primary rings\srcfn{3)}{\emph{Ideal Theory}, \S 4, no. 5. What is added in the present compilation is found scattered in many places in the literature.}. That is, $\mathfrak R\,|\,\mathfrak a$ is the greatest common divisor of these rings, and the sum representation of every element of $\mathfrak R\,|\,\mathfrak a$ is unique.

\textbf{2. Representation of rings of finite rank as direct sums of primary rings.} Suppose that the representation of the zero ideal of $\mathfrak R$ is given by
\[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
       =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r],
\]
and let the corresponding representation as a direct sum be
\[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\ (i\ne k),
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i .
\]
Then $\mathfrak R_i$ is an ideal of $\mathfrak R$, namely
\[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\]
\[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r,
\]
and $\mathfrak R_i$ \emph{is isomorphic to the residue-class ring $\mathfrak R\,|\,\mathfrak q_i$}: to each element $\gamma_i$ of $\mathfrak R_i$ corresponds the class represented by $\gamma_i$ in $\mathfrak R\,|\,\mathfrak q_i$\srcfn{4)}{\emph{Ideal Theory}, \S 4, no. 5.}. If $\mathfrak a$ is any ideal of $\mathfrak R$, then the distributive law gives
\[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\]
here, since $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$, the \emph{components} $\mathfrak a_i$ are ideals both in $\mathfrak R_i$ and in $\mathfrak R$. As ideals, the $\mathfrak a_i$, like the $\mathfrak R_i$ themselves, are finite $\mathsf{P}$-modules; because the sum is \emph{direct}, their ranks add to the rank of $\mathfrak a$, respectively of $\mathfrak R$.

If \NFolio{31}{89}the sum representation of the identity element is given by
\[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\ (i\ne k),
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\]
then the representation of every element $\gamma$ of $\mathfrak R$ is obtained uniquely as
\[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
   =\gamma_1+\cdots+\gamma_r,
\]
where the \emph{component} $\gamma_i=\gamma_i\varepsilon_i$ is an element of $\mathfrak R_i$; at the same time $\mathfrak R_i=\mathfrak R\varepsilon_i$. From the ``orthogonality relations'' one obtains
\[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r.
\]
Thus $\gamma_i\delta_i$ is the $i$-th component of the product, and similarly $\gamma_i+\delta_i$ is the $i$-th component of the sum, facts which also follow from the homomorphism from $\mathfrak R$ to $\mathfrak R_i$.

The ring $\mathfrak R_i$ \emph{contains a subfield $\mathsf{P}_i=\mathsf{P}\varepsilon_i$ isomorphic to $\mathsf{P}$} and is of \emph{finite rank with respect to $\mathsf{P}_i$}; this rank is \emph{equal to the rank} possessed by $\mathfrak R_i$ \emph{as a $\mathsf{P}$-module}. For every element $c$ of $\mathsf{P}$, one has $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$, and hence $c\varepsilon_i\ne0$ as soon as $c\ne0$; the homomorphism between $\mathsf{P}$ and $\mathsf{P}_i$ becomes an isomorphism. Further, every linear dependence with respect to $\mathsf{P}$ of elements of $\mathfrak R_i$ passes, by multiplication with $\varepsilon_i$, into such a dependence with respect to $\mathsf{P}_i$; conversely, because $\mathsf{P}_i=\mathsf{P}\varepsilon_i$, every relation with respect to $\mathsf{P}_i$ is at the same time a relation with respect to $\mathsf{P}$. Thus the ranks with respect to $\mathsf{P}$ and $\mathsf{P}_i$ agree.

\textbf{3. Direct sum representation of extension rings.} If
\(
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r,
\)
then \emph{for $\overline{\mathfrak R}$ a representation}
\(
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
\)
holds, where $\overline{\mathfrak R}_i$ denotes \emph{the extension ideal of $\mathfrak R_i$ in $\overline{\mathfrak R}$}, at the same time \emph{the ring derived from $\mathfrak R_i$ in $\overline{\mathfrak R}$}. Indeed, from $(0)=\mathfrak q_1\cdots\mathfrak q_r$, multiplication by $\overline{\mathfrak R}$ gives the product representation $(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$, where the $\overline{\mathfrak q}_i$ are again pairwise relatively prime. Hence one obtains a direct-sum representation for $\overline{\mathfrak R}$, and since the $i$-th component of this representation is given by
\[
   \overline{\mathfrak q}_1\cdots \overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots \overline{\mathfrak q}_r,
\]
it is equal to the extension ideal of $\mathfrak R_i$. But by \S 1, no. 3, this extension ideal is identical with the extension ring $\mathfrak R_i[\overline{\mathsf{P}}_i]$ formed from $\mathfrak R_i$ with respect to $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$; therefore in extensions \emph{it suffices to extend the individual components}. In general $\overline{\mathfrak R}_i$ will then no longer be a primary ring.

\textbf{4. Prime ideals of the first and second kind.} By no. 1, the residue-class ring $\mathfrak R\,|\,\mathfrak p$ modulo every prime ideal different from the unit ideal is a field. This field possesses a subfield $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq\mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq\mathsf{P}$ isomorphic to $\mathsf{P}$, since $\mathfrak p$ can contain no nonzero element from $\mathsf{P}$; hence $(\mathsf{P})$ consists of all and only the classes which can be represented by elements of $\mathsf{P}$\srcfn{1)}{Cf. the note to \S 1, no. 3, on the second isomorphism theorem.}. Thus $\mathfrak R\,|\,\mathfrak p$ is of finite rank with respect to $(\mathsf{P})$, hence is a finite algebraic extension field. According as this extension is of the first or second kind\srcfn{2)}{In the familiar terminology of \emph{Steinitz}: an algebraic extension is called of the first kind if every element is a zero of a prime function which, in a suitable extension field, decomposes into distinct linear factors; otherwise it is of the second kind.}, $\mathfrak p$ is to be called a prime ideal of the first or of the second kind.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries \S 3. Completely Reducible Rings.\par}
\end{center}\nopagebreak[4]

1. The ring $\mR$ is called \emph{completely reducible} if, in the product representation of its zero ideal (\S 2, no. 2), all primary components become \emph{prime ideals}; or --- \NFolio{31}{90}what is identical with this by \S 2, nos. 1 and 2 --- if $\mR$ can be represented as a \emph{direct sum of finitely many fields}. The completely reducible ring is called \emph{completely reducible of the first kind} if all prime ideals are of the first kind (\S 2, no. 4); in the opposite case it is called \emph{completely reducible of the second kind}.

If $\mathsf{P}$ is a perfect field, then only complete reducibility of the first kind occurs; in particular, this is always the case for an algebraically closed field. In what follows $\overline{\mathsf{P}}$ denotes specifically the algebraically closed field derived from $\mathsf{P}$, and $\bR$ is equal to $\mR[\overline{\mathsf{P}}]$.

2. \textbf{Theorem.} \emph{The ring $\mR$ is completely reducible of the first kind if and only if the extension ring $\bR=\mR[\overline{\mathsf{P}}]$, with $\overline{\mathsf{P}}$ algebraically closed, is completely reducible (of the first kind).}

The proof proceeds in three steps.

2 a. From complete reducibility of $\bR$ --- more generally, of any extension ring --- there follows complete reducibility (of the first or second kind) of $\mR$. For by hypothesis the zero ideal of $\bR$ has a representation as the least common multiple of prime ideals:
\(
        (\overline{0})=[\bp_1,\ldots,\bp_s].
\)
By taking intersections one obtains in $\mR$ the representation of the zero ideal
\(
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]],
\)
and the ideals $[\mR,\bp_i]$ are prime ideals by \S 1, no. 3.

2 b. From complete reducibility of the first kind of $\mR$ there follows complete reducibility of the first kind of $\bR$, and more generally complete reducibility of the first kind of every intermediate ring between $\mR$ and $\bR$.

Since, by \S 2, no. 3, a representation of $\mR$ as a direct sum gives a corresponding representation of $\bR$ such that each component $\bR_i$ becomes the extension ring $\mR_i[\overline{\mathsf{P}}_i]$ --- where $\overline{\mathsf{P}}_i$ is an extension field isomorphic to $\overline{\mathsf{P}}$ of the subfield $\mathsf{P}_i$ of the component $\mR_i$ isomorphic to $\mathsf{P}$ --- it suffices to consider the individual component $\mR_i$. Thus, without loss of generality, $\mR$ may be assumed to be a field, indeed a finite extension field of the first kind over its subfield $\mathsf{P}$. Then $\mR$ is generated by adjoining a primitive element of the first kind to $\mathsf{P}$; equivalently, $\mR$ is isomorphic to the residue-class ring $\mathsf{P}[x]\,|\,f(x)$, where $f(x)$ is a prime function of the first kind in the polynomial domain $\mathsf{P}[x]$ in one indeterminate $x$. If $\Omega$ is an extension field of $\mathsf{P}$, then $\Omega[x]\,|\,f(x)$ is isomorphic to $\mR[\Omega]$; for, in passing from $\mathsf{P}[x]$ to $\Omega[x]$, the rank of the residue-class ring is preserved --- equal to the degree of $f(x)$ --- so that precisely the construction of the extension ring given in \S 1, no. 2 is involved. In $\Omega[x]$ the polynomial $f(x)$ decomposes into pairwise coprime prime functions of the first kind, each of which generates a prime ideal in $\Omega[x]$; hence $\Omega[x]\,|\,f(x)$, and therefore by the isomorphism also $\mR[\Omega]$, is completely reducible of the first kind. Since this holds for every extension field $\Omega$, in particular also for the algebraically closed field $\overline{\mathsf{P}}$, 2 b is proved.

2 c. If $\mR$ is completely reducible of the second kind, then $\bR$ is not completely reducible.

As in 2 b, it suffices to suppose that $\mR$ is a field, and indeed a finite extension field of the second kind over $\mathsf{P}$. It must be shown that in the \NFolio{31}{91}representation of $\bR$ as a direct sum of primary rings at least one proper primary component occurs. For this it is enough to exhibit a nonzero element of $\bR$ some power of which vanishes. For if $\bar\beta\ne0$, at least one component $\bar\beta_\lambda\ne0$ must be nonzero; and if $\bar\beta^\sigma=0$, then $\bar\beta_\lambda^\sigma=0$ (\S 2, no. 2, the homomorphism from $\bR$ to $\bR_\lambda$), and hence $\bR_\lambda$ is not a field.

Let $\gamma$ be an element of the second kind in $\mR$, of exponent $f\geqq1$, and let
\(
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
\)
be the equation of lowest degree satisfied by $\gamma$ over $\mathsf{P}$, where $p$ denotes the \protect\Example{6}characteristic of $\mathsf{P}$. The elements
\(
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
\)
of $\mR$ are therefore linearly independent over $\mathsf{P}$ and consequently remain, by the definition of equality, linearly independent over $\overline{\mathsf{P}}$ in $\bR$. If one now sets
\[
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k},
\]
then $G(\gamma)$ is a nonzero element of $\bR$; for, since $p>1$ and $f\geqq1$, the exponent $kp^{f-1}$ is always smaller than $kp^f$, and no dependence among the powers of $\gamma$ occurring in $G(\gamma)$ can exist. But $(G(\gamma))^p=F(\gamma)$ and hence vanishes. Thus 2 c is proved.

From 2 a and 2 c it follows that complete reducibility (of the first kind) of $\bR$ implies complete reducibility of the first kind of $\mR$; 2 b gives the converse. This proves the theorem in 2.

3. \textbf{Corollary.} \emph{If $\mR$ is completely reducible of the first kind, then $\bR$ is a direct sum of rings of rank one, hence of fields isomorphic to $\overline{\mathsf{P}}$. Such a decomposition into rings of rank one already exists in a ring $\mR[\Omega]$, where $\Omega$ is a finite extension field of $\mathsf{P}$.}

For by 2 b the ring $\bR$ becomes a direct sum of fields which, as finite extensions of subfields isomorphic to $\overline{\mathsf{P}}$ (\S 2, no. 2), coincide with those subfields because $\overline{\mathsf{P}}$ is algebraically closed. Thus one obtains
\[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n,
        \qquad e=\bar \varepsilon_1+\cdots+\bar \varepsilon_n;
\]
the components $\bar\varepsilon_\lambda$ of $e$ at the same time form a linearly independent module basis of $\bR$.

If the $\bar\varepsilon_\lambda$ are represented, according to \S 1, no. 2, as linear combinations of elements $\gamma$ of $\mR$ with coefficients in $\overline{\mathsf{P}}$, then the system of all these coefficients determines a finite extension field $\Omega$ of $\mathsf{P}$. Hence the $\bar\varepsilon_\lambda$ already belong to $\mR[\Omega]$, and from \NFolio{31}{92}the module-basis property one obtains
\(
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n.
\)
Thus already in $\mR[\Omega]$ there is a decomposition into rings of rank one, and in every intermediate ring between $\mR[\Omega]$ and $\bR$ the indecomposable components arise as extension rings of the $\Omega\bar\varepsilon_\lambda$\srcfn{1)}{The smallest such extension field $\Omega$ may be characterized as the compositum of the Galois fields determined by the components $\mR_i=\mR\varepsilon_i$ of $\mR$. Namely, choose $f_i(x)$ as in 2 b so that $\mathsf{P}[x]\,|\,f_i(x)$ is isomorphic to the component $\mR_i$, and let $\Omega^{(i)}$ be the Galois extension field lying in $\overline{\mathsf{P}}$ which just suffices to split $f_i(x)$ into linear factors. Then $\Omega$ is the compositum of all $\Omega^{(i)}$. The splitting of $f_i(x)$ into linear factors corresponds to a representation of $\Omega^{(i)}[x]\,|\,f_i(x)$ as a direct sum of fields of rank one; $\Omega^{(i)}$ is the smallest extension field in which this happens. By isomorphism the same holds for $\mR_i[\Omega^{(i)}\varepsilon_i]$ and hence for $\mR[\Omega]$.}.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries \S 4. Matrix Representation,\par}
{\bfseries Traces and Discriminants for Rings of Finite Rank.\par}
\end{center}\nopagebreak[4]

In this and the next section the assumptions on the underlying ring are slightly more general than before, so as also to include orders in number fields and function fields. What is involved is a general and uniform formulation of essentially known facts.

\emph{Assumption:} $\mR$ is an extension ring of a ring $\Sigma$ without zero divisors; the identity element of $\mR$ already lies in $\Sigma$. For every $\Sigma$-module in $\mR$ --- in particular for $\mR$ itself --- there exists at least one finite module basis consisting of elements linearly independent over $\Sigma$. Besides $\alpha_1,\ldots,\alpha_s$, the elements $\beta_1,\ldots,\beta_s$ form a linearly independent module basis of the same $\Sigma$-module if and only if the transformation determinant is a unit of $\Sigma$.

The assumption is plainly fulfilled for the rings of finite rank considered up to now, where $\Sigma$ is the field $\mathsf{P}$. It is also fulfilled for orders in number fields and function fields, where $\Sigma$ is respectively the ring of rational integers or the functional domain\srcfn{2)}{Cf. \emph{Ideal Theory}, \S 3.}.

\textbf{1. Matrix rings homomorphic to $\mR$.} Let $\alpha_1,\ldots,\alpha_s$ be a linearly independent $\Sigma$-module basis of the ideal $\ma$, and let $\gamma$ be any element of $\mR$. Then $\gamma\alpha_i$ also belongs to $\ma$, and there are equations with coefficients in $\Sigma$\srcfn{3)}{Elements of $\Sigma$ are denoted by Latin letters.}:
\[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\]
or in matrix form, if $(\tau_1,\ldots,\tau_s)$ denotes the one-row matrix formed from these elements,
\[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\]

\emph{As $\gamma$ runs through all elements of $\mR$, the totality of matrices $C$ assigned by means of the basis $\alpha_i$ forms a ring $R_\alpha$ homomorphic to $\mR$; $R_\alpha$ is isomorphic to the residue-class ring $\mR\,|\,((0):\ma)$, where $(0):\ma$ denotes the ideal quotient of the zero ideal by $\ma$.} For to \NFolio{31}{93}the difference $\beta-\gamma$ there is plainly assigned $B-C$, and the same holds for the product, since
\begingroup\postdisplaypenalty=10000\relax\[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\srcfnmark{1)}.
\]
\srcfntext{1)}{\hypertarget{en-p31-p93-n1}{}The notation is arranged so that it remains valid for noncommutative rings $\mR$, provided that $\Sigma$ is assumed to commute with all elements.}\endgroup
To the elements $c$ of $\Sigma$ there correspond in particular the diagonal matrices $cE$, where $E$ denotes the matrix corresponding to the identity element $e$, namely $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$. Since moreover exactly those elements $\gamma$ for which $\gamma\ma$ is the zero ideal are assigned the zero matrix, the stated isomorphism follows.

\emph{A basis $\bar\alpha$ of $\ma$ generates a matrix ring isomorphic to $R_\alpha$, indeed equivalent to it: $R_{\bar\alpha}=P^{-1}R_\alpha P$.} Let $\bar\alpha_1,\ldots,\bar\alpha_s$ be another linearly independent $\Sigma$-module basis, so that
\(
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P,
\)
where the determinant of $P$ is a unit of $\Sigma$. It follows that
\[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar \alpha_1,\ldots,\bar \alpha_s)P^{-1}CP\text{\textsuperscript{\hyperlink{en-p31-p93-n1}{1)}}},
\]
or $R_{\bar \alpha}=P^{-1}R_\alpha P$.

\textbf{2. Ideal classes and representation classes.} Two ideals $\ma$ and $\mb$ of $\mR$ belong to the same ideal class if, viewed as $\mR$-modules, they are isomorphic; that is, if their elements can be put into one-to-one correspondence in such a way that difference and multiplication by the same element of $\mR$ correspond, so that $\alpha\simeq\beta$ always implies $\gamma\alpha\simeq\gamma\beta$ for arbitrary $\gamma\in\mR$.

Two rings $R_\alpha$ and $R_{\bar\alpha}$ produced by matrix representation as in 1 belong to the same representation class if they are equivalent, that is, if there is a unimodular matrix $P$ such that $R_{\bar\alpha}=P^{-1}R_\alpha P$\srcfn{2)}{The question, settled in special cases, whether every homomorphic matrix ring can be generated by an ideal of $\mR$ as in 1 --- possibly allowing linearly dependent bases --- is not considered here. By definition, the representation classes consist only of matrix rings generated by ideals of $\mR$ as in 1.}.

\emph{Ideal classes and representation classes correspond one-to-one.} It was shown in 1 that different module bases of the same ideal generate rings $R_\alpha$, $R_{\bar\alpha}$ belonging to the same representation class; moreover, different ideals $\ma$, $\mb$ in the same ideal class likewise generate rings in the same representation class. For let $\beta_1,\ldots,\beta_s$ be the basis of $\mb$ corresponding under the isomorphism to the basis $\alpha_1,\ldots,\alpha_s$ of $\ma$. Then $\gamma\alpha_i$ and $\gamma\beta_i$ correspond, as do $c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ and $c_{1i}\beta_1+\cdots+c_{si}\beta_s$; hence the rings $R_\alpha$ and $R_\beta$ are identical.

Conversely, suppose $R_\alpha$ and $R_{\bar\beta}$ belong to the same representation class, so that $R_{\bar\beta}=P^{-1}R_\alpha P$, where the $\alpha_i$ form a basis of $\ma$ and the $\bar\beta_i$ a basis of $\mb$. Then
\(
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
\)
is also a basis of $\mb$, and $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$. Associate to each element $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ of $\ma$ the element $\beta=c_1\beta_1+\cdots+c_s\beta_s$ of $\mb$. This correspondence is one-to-one, and sums and differences correspond. From $R_\alpha=R_\beta$ it follows further that $\gamma\alpha_i$ \NFolio{31}{94}and $\gamma\beta_i$ correspond, since they can be expressed by the same linear forms in the $\alpha_i$ and $\beta_i$, respectively. Thus $\gamma\alpha$ and $\gamma\beta$ correspond in general, and the ideals $\ma$ and $\mb$ belong to the same ideal class. The class of the unit ideal is called the \emph{principal class}; every basis of $\mR$ therefore gives the principal class as its representation class.

\textbf{3. Trace of an element with respect to a class.} Let $C$ be the matrix assigned to the element $\gamma$ of $\mR$ in $R_\alpha$. Passing from $R_\alpha$ to $R_{\bar\alpha}$ shows that the determinant $|C|$, and more generally $|tE-C|$, where $t$ is an indeterminate, is an invariant of the representation class. By 2 it is therefore also an invariant of the ideal class, briefly a \emph{class invariant}. Thus the individual coefficients of $t$ in $|tE-C|$ are class invariants. In particular, the coefficient of $(-t^{s-1})$ is called the \emph{trace of $\gamma$ with respect to the class}; in symbols,
\(
S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}.
\)
The constant coefficient $\pm|C|$ is called the \emph{norm of $\gamma$ with respect to the class}.

\emph{For a fixed class $(\ma)$ the traces $S_{(\ma)}(\gamma)$ form a $\Sigma$-module to which $\mR$, viewed as a $\Sigma$-module, is homomorphic.} For the ring homomorphism from $\mR$ to $R_\alpha$ proved in 1 gives $(\beta-\gamma)\sim(B-C)$ and $c\beta\sim cEB=cB$. Hence
\[
S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma),
\qquad
S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta),
\]
which proves the module property and the homomorphism.

\emph{Remark: If $\mR$ is a ring without zero divisors, then the trace of an element is defined independently of the class; one may therefore speak simply of the trace. The same holds for the norm.} For in a ring without zero divisors every ideal different from the zero ideal has the rank of the ring; hence every basis of an ideal is at the same time a basis of the unit ideal in the quotient field. All traces and norms are therefore generated in the quotient field by the unit ideal and are consequently independent of the class in $\mR$.

\textbf{4. Discriminant of an ideal with respect to a class.} It is not the discriminant itself, but only the principal ideal derived from it in $\Sigma$, that becomes an invariant of the ideal and the class.

Let $\varrho_1,\ldots,\varrho_r$ and $\bar\varrho_1,\ldots,\bar\varrho_r$ be two linearly independent $\Sigma$-module bases of an ideal $\mathfrak r$ of $\mR$. \emph{The determinants $|S_{(\ma)}(\varrho_i\varrho_k)|$ and $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ differ only by the square of a unit of $\Sigma$ as a factor.} This holds for the two determinants $|(\varrho_i\varrho_k)|$ and $|(\bar\varrho_i\bar\varrho_k)|$, which differ by the square of the transformation determinant between $\varrho$ and $\bar\varrho$. By the module homomorphism proved in 3, the same linear relations hold between $S_{(\ma)}(\varrho_i\varrho_k)$ and $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ as between $\varrho_i\varrho_k$ and $\bar\varrho_i\bar\varrho_k$; under the cogredient transformation the determinant therefore acquires the same factor.

Every determinant $|S_{(\ma)}(\varrho_i\varrho_k)|$ is called a \emph{discriminant of $\mathfrak r$ with respect to the class $(\ma)$}, determined up to the square of a unit; the principal ideal derived from it in $\Sigma$ is called the \emph{discriminant ideal}.

\emph{Remark: If $\mR$ is a ring without zero divisors, then the discriminant of an ideal is independent of the class used.}

For this independence holds by 3 for each individual entry of the determinant.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries \S 5. Direct Sums of Classes.\par}
\end{center}\nopagebreak[4]

\textbf{1. Direct sum of the ideal class or representation class.} If the ideal $\ma$ is a direct sum, $\ma=\mb+\mc$, then from the isomorphism it follows that \NFolio{31}{95}every ideal $\bar\ma$ in the class is also a direct sum, $\bar\ma=\bar\mb+\bar\mc$. Here $\bar\mb$ is respectively isomorphic to $\mb$ and $\bar\mc$ to $\mc$, the ideals being regarded as $\mR$-modules; one may therefore speak of the \emph{direct sum of the ideal class} and of the \emph{component classes}.

If a ring $R_\alpha$ in a representation class is a direct sum of subrings which are at the same time ideals in $R_\alpha$, then by isomorphism the same is true for every ring $R_{\bar\alpha}$ in the representation class, and the components are equivalent rings. Thus one may speak of the \emph{direct sum of the representation class} and of the \emph{component classes}.

\emph{To the direct sum of the ideal class corresponds the direct sum of the representation class; in this sense one speaks of the direct sum of the class.}\srcfn{1)}{The question to what extent all direct sums of representation classes can be produced by direct sums of ideal classes is again not taken up here.} Let $\beta_1,\ldots,\beta_l$ be a basis of $\mb$ and $\gamma_1,\ldots,\gamma_m$ a basis of $\mc$. Since the sum is direct, the $\beta$'s and $\gamma$'s together form a linearly independent basis $\alpha$ of $\ma$. If $R_\alpha$ is the matrix ring generated by this basis, then the matrix in $R_\alpha$ assigned to an arbitrary element $\delta$ of $\mR$ has the form $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$. Define $R^{(\beta)}$ to be the system of all matrices $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$, and define $R^{(\gamma)}$ correspondingly. It remains to show that $R^{(\beta)}$ and $R^{(\gamma)}$ are subrings of $R_\alpha$ and that $R_\alpha$ is their direct sum; at the same time $R^{(\beta)}$ and $R^{(\gamma)}$ are respectively isomorphic to the rings $R_\beta$ and $R_\gamma$ generated from $\mb$ and $\mc$.

Indeed, by homomorphism $R^{(\beta)}$ corresponds to all elements $\delta$ of $\mR$ for which $\delta\mc$ vanishes, that is, to the elements of the quotient ideal $(0):\mc$. Hence $R^{(\beta)}$ is an ideal in $R_\alpha$, and the same holds for $R^{(\gamma)}$. The ring $R_\alpha$ is the sum of these ideals, and the sum is direct because the product $R^{(\beta)}R^{(\gamma)}$ vanishes. Finally, assigning the matrix $D^{(\beta)}$ to the matrix in $R^{(\beta)}$ containing $D^{(\beta)}$ and zeros gives an isomorphism between $R^{(\beta)}$ and $R_\beta$; in this sense the component classes $(\mb)$ and $(\mc)$ of the ideal class of $\ma$ correspond to the component classes of $R_\alpha$.

\textbf{2. Behavior of trace and discriminant under direct sums of classes.} If $\ma=\mb+\mc$ and the matrix $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ is used to determine the trace $S_{(\ma)}(\delta)$, then, taking 1 into account, one reads off:

\emph{The trace of an element, taken with respect to a class, is the sum of the traces taken with respect to the component classes.}

Because the product $\mb\mc$ vanishes, one reads off further:

\emph{\NFolio{31}{96}If $\beta$ is an element of $\mb$, then $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$; the trace of $\beta$ taken with respect to the class $(\ma)$ equals its trace taken with respect to the class $(\mb)$.}

Taking \S 4, no. 4 into account, it follows further:

\emph{The discriminant ideal of the component ideal $\mb$, taken with respect to the class $(\ma)$, equals the discriminant ideal of $\mb$ taken with respect to the component class $(\mb)$.}

Finally:

\emph{The discriminant ideal of $\ma$, taken with respect to the class $(\ma)$, equals the product of the discriminant ideals of the components, taken with respect to the component classes.} For if the basis of the $\beta$'s and $\gamma$'s corresponding to the direct sum is used both in forming the discriminant and in forming the trace, a basis of the discriminant ideal of $\ma$ with respect to $(\ma)$ is given by
\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

\textbf{3. Passage to extension rings.} Let $\overline{\Sigma}$ be an extension ring without zero divisors of $\Sigma$ such that the intersection of $\mR$ and $\overline{\Sigma}$ is $\Sigma$; let the extension ring $\bR=\mR[\overline{\Sigma}]$ obtained by adjoining $\overline{\Sigma}$ be defined, as in \S 1, no. 2, as a ring of the same rank.

\emph{If $\ma$ and $\mathfrak r$ are ideals in $\mR$ and $\bar\ma$ and $\bar{\mathfrak r}$ their extension ideals in $\bR$, then the discriminant ideal of $\bar{\mathfrak r}$, taken with respect to $(\bar\ma)$, is likewise the extension ideal in $\overline{\Sigma}$ of the discriminant ideal of $\mathfrak r$ taken with respect to $(\ma)$}. For every basis of $\ma$ or $\mathfrak r$ is also a $\overline{\Sigma}$-module basis of $\bar\ma$ or $\bar{\mathfrak r}$, so bases of $\ma$ and $\mathfrak r$ may be used in constructing the discriminant of $\bar{\mathfrak r}$ with respect to $(\bar\ma)$. In particular, the discriminant ideal of $\bR$ with respect to the principal class $(\bR)$ is the extension ideal of that of $\mR$ with respect to the principal class $(\mR)$. The ideal so defined in $\Sigma$, respectively $\overline{\Sigma}$, is briefly called the \emph{discriminant ideal of the ring}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 6. Discriminant Criterion for Complete Reducibility of the First Kind.}
\end{center}\nopagebreak[4]

From now on $\mR$ is again assumed to be an extension ring of a field $\mathsf{P}$, and $\overline{\mathsf{P}}$ is an extension field of $\mathsf{P}$. The nonvanishing of the discriminant will turn out to be the necessary and sufficient condition for complete reducibility of the first kind. By \S 5, no. 3, the discriminant ideal of $\mR$ can be determined by means of the extension ring $\bR=\mR[\overline{\mathsf{P}}]$; and by \S 5, no. 2, it suffices to restrict attention to the primary rings of which $\bR$ is additively composed. We shall therefore first consider discriminant ideals of primary rings.

\textbf{1. Special $\mathsf{P}$-module bases.} If $\ma$ and $\mt$ are ideals of $\mR$ and $\ma$ \emph{is divisible by} $\mt$, then \emph{every basis $\alpha_1,\ldots,\alpha_s$ of $\ma$} \emph{can be completed, by adjoining elements $\tau_{s+1},\ldots,\tau_t$, to a linearly independent module basis of $\mt$}\srcfn{1)}{The matrix representation of an arbitrary element $\gamma$ furnished by this basis then has the form $\left(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix}\right)$; conversely, such a matrix representation furnished by $\mt$ implies the existence of a multiple $\ma$ of $\mt$. Since under complete reducibility the indecomposable components possess no ideal different from the zero or unit ideal, such a representation cannot occur in the representation class of these component ideals. If one also uses the connection, given in \S 5, no. 1, between direct sums of classes, \emph{one arrives at the definition of complete reducibility customary in the literature}.}. This is an immediate consequence of the assumed finite rank over the field $\mathsf{P}$.

Now suppose that $\mR$ is a \emph{primary ring}; let $\mpideal$ be the prime ideal belonging to the zero ideal and $\varrho$ its exponent, so that $\mpideal^{\varrho}=(0)$ and $\mpideal^{\varrho-1}\ne(0)$. A special $\mathsf{P}$-module \NFolio{31}{97}basis of $\mR$ is obtained by successively completing a basis of $\mpideal^{\varrho-1}$ to one of $\mpideal^{\varrho-2}$ and, in general, a basis of $\mpideal^{\lambda}$ to one of $\mpideal^{\lambda-1}$, with $\mR$ counted as $\mpideal^0$. With such a basis one can show:

\emph{If $\mR$ is a primary ring, then the trace, taken with respect to the principal class (\S 4, no. 2), of every element divisible by the corresponding prime ideal $\mpideal$ vanishes.} Indeed, let
\[
\pi_{0,1},\ldots,\pi_{0,i_0};\quad
\pi_{1,1},\ldots,\pi_{1,i_1};\quad\ldots;\quad
\pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}
\]
be such a special $\mathsf{P}$-module basis, with
\[
\pi_{\lambda,j}\equiv0\pmod{\mpideal^{\lambda}},
\qquad
\pi_{\lambda,j}\not\equiv0\pmod{\mpideal^{\lambda+1}}.
\]
From $\pi\equiv0\pmod{\mpideal}$ it follows that $\pi\pi_{\lambda,j}\equiv0\pmod{\mpideal^{\lambda+1}}$; hence the matrix assigned to $\pi$ by means of this basis has only zeros on the diagonal, and the trace of $\pi$ vanishes.

\textbf{2. Discriminant ideals of primary rings with algebraically closed subring $\mathsf{P}$.} If the zero ideal of $\mR$ is a prime ideal and $\mathsf{P}$ is algebraically closed, then $\mR$ is of rank one and hence identical with $\mathsf{P}$ (\S 3, no. 3); the identity element $e$ may be taken as module basis. Thus
\(
S_{(\mR)}(e^2)=S_{(\mR)}(e)=e,
\)
and the discriminant ideal is the unit ideal.

The discriminant ideal of a proper primary ring with algebraically closed subring $\mathsf{P}$ is the zero ideal. If one uses for $\mR$ the special module basis given in no. 1---or merely completes any basis of $\mpideal$ to a basis of $\mR$---then $i_0$ is one, since the residue-class ring $\mR\,|\,\mpideal$ is of rank one; the identity element $e$ may be taken as $\pi_{0,1}$. All basis products different from $e^2$ are then divisible by $\mpideal$, and their trace with respect to the principal class vanishes. Consequently the discriminant vanishes as a determinant of at least two rows---$\mR$ was assumed properly primary and therefore must possess at least one basis element different from $e$---in which every entry other than $S_{(\mR)}(e^2)$ vanishes.

\textbf{3. Theorem.} \emph{The ring $\mR$ of finite rank over a subfield $\mathsf{P}$ is completely reducible of the first kind if and only if its discriminant ideal is the unit ideal in $\mathsf{P}$; in other words, if and only if the discriminant, determined up to the square of a unit, is nonzero.}

Complete reducibility of the first kind is, by \S 3, no. 2, identical with the assertion that the extension ring $\bR=\mR[\overline{\mathsf{P}}]$ is completely reducible, that is, that its indecomposable components are fields isomorphic to $\overline{\mathsf{P}}$. By \S 5, no. 3, the discriminant ideals of $\mR$ and $\bR$ are simultaneously the zero \NFolio{31}{98}ideal or the unit ideal; and by \S 5, no. 2, the discriminant ideal of $\bR$ is the product of the discriminant ideals of its components, taken with respect to those components. The individual discriminant ideals arise from those considered in no. 2---where the components occur as rings considered in themselves and not as ideals of $\bR$---by replacing, in each case, the field $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$ isomorphic to $\overline{\mathsf{P}}$ by $\overline{\mathsf{P}}$ itself. Hence, if $\bR$ is completely reducible, its discriminant ideal, being a product of unit ideals, is itself the unit ideal; whereas if $\bR$ is not completely reducible, at least one component has discriminant ideal equal to the zero ideal, and consequently the discriminant ideal of $\bR$ is zero. This proves the theorem.

\textbf{4. Representation of trace, norm, and discriminant by conjugate elements in the case of complete reducibility of the first kind.} Let, by \S 3, no. 3, in the case of complete reducibility of the first kind,
\(
\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
\)
be a representation as a direct sum of rings of rank one---hence of fields isomorphic to $\Omega$---and let $\Omega$ be the smallest extension field in which such a representation is possible. The $n$ components of $\mR$ are then given by $K_i\bar\varepsilon_i$, where each $K_i$ is a subfield of $\Omega$ and $\mR$ is homomorphic to $K_i$. We shall express trace, norm, and discriminant (with respect to the principal class) by elements of the $K_i$.

Taking $\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ as module basis, every element
\(
\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n
\)
is assigned the matrix $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$, where $c_\lambda$ belongs to $K_\lambda$ whenever $\gamma$ belongs to $\mR$. Consequently
\(
S(\gamma)=c_1+\cdots+c_n,
\qquad
N(\gamma)=c_1\cdots c_n,
\)
where $S(\gamma)$ denotes the trace and $N(\gamma)$ the norm with respect to the principal class.

If further $\alpha_1,\ldots,\alpha_n$ is a module basis of $\mR$ consisting of elements of $\mR$, its discriminant $|S(\alpha_i\alpha_k)|$ can be expressed by elements of all the $K_\lambda$. Write
\(
\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n.
\)
Then
\[
\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n,
\qquad
S(\alpha_i \alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)},
\]
and therefore
\[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2.
\]

If in particular $\mR$ itself is a field, hence an extension field of the first kind of the subfield $\mathsf{P}$, then the homomorphism from $\mR$ to $K_i$ becomes an isomorphism under which the elements of $\mathsf{P}$ correspond to themselves---for the component of $\mathsf{P}$ is $\mathsf{P}\bar\varepsilon_i$. Since they all lie in the common containing field $\Omega$, the $K_i$ are therefore conjugate fields with respect to $\mathsf{P}$; and the $n$ isomorphisms are all distinct, as the determinant representation above of the nonzero discriminant $|S(\alpha_i\alpha_k)|$ shows.

\emph{\NFolio{31}{99}Thus, if $\mR$ is a field, the representation as a direct sum in $K_1,\ldots,K_n$ yields the $n$ conjugate extension fields of degree $n$ over $\mathsf{P}$, lying in the Galois extension field and isomorphic to $\mR$. The representation of \protect\Example{95}trace, \protect\Example{68}norm, and discriminant becomes the familiar representation by conjugate elements.} It should again be emphasized that $\mR$ is assumed only as a field equivalent to the $K_i$, and not as a field already lying in the Galois extension field $\Omega$\srcfn{1)}{Cf. the final note to \S 1, no. 2.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 7. The Discriminant Theorem for the Orders of an Algebraic Number}\\
\textbf{or Function Field.}
\end{center}\nopagebreak[4]

\textbf{1.} The number fields and function fields under consideration---where, for algebraic functions of more than one indeterminate and for integral algebraic functions, an extension of the functional domain is involved---all fit the following field type, with a fixed notion of integral elements\srcfn{2)}{\emph{Ideal Theory}, \S 3, nos. 3 and 4.}:

Let $\mH$ be a \emph{principal ideal domain without zero divisors and with identity} (the ring of rational integers, the polynomial domain in one indeterminate with coefficients in a field, or the functional domain), and let $\mathfrak{K}$ be its \emph{quotient field}; let $\mL$ be a \emph{finite extension of the first kind} of $\mathfrak{K}$, and let $\mS$ be the \emph{ring of all quantities in $\mL$ integral with respect to $\mH$}\srcfn{3)}{For the definition of quantities integral with respect to a ring, cf. \emph{Ideal Theory}, \S 1, no. 3.}. \emph{Every subring of $\mS$ that contains $\mH$ is called an order; $\mS$ itself is called the principal order.}

Every $\mH$-module in $\mS$, in particular every ideal of an order and the order itself, possesses a \emph{linearly independent module basis} over $\mH$\srcfn{4)}{\emph{Ideal Theory}, \S 3, no. 1.}. If $\mL$ has degree $n$ over $\mathfrak{K}$, it is enough to restrict attention to orders of rank $n$ over $\mH$, since every order of lower rank generates by passage to quotients an intermediate field of $\mathfrak{K}$ and $\mL$ of that same degree, for which all the assumptions remain valid.

\emph{Every order $\mT$ is therefore a ring satisfying the more general assumptions of \S 4 and \S 5, and indeed a ring without zero divisors; hence the discriminant $D_\mT$ of the order is uniquely determined up to the square of a unit of $\mH$ as a factor.} This discriminant is at the same time, up to a unit of $\mathfrak{K}$ as a factor, identical with the discriminant of the field $\mL$, viewed as a $\mathfrak{K}$-module, and is therefore \emph{nonzero}, since $\mL$ was assumed to be an extension of the first kind (\S 6, no. 3). The discriminant also admits the representation, given in \S 6, no. 4, by the square of the determinant of conjugate basis elements.

The ideal theory in $\mT$ is given by the theorem\srcfn{5)}{\emph{Ideal Theory}, \S 7, no. 3.}: \emph{In $\mT$, every nonzero ideal can be represented uniquely as a product of finitely many pairwise coprime primary ideals whose corresponding prime ideals have no proper divisor different from the unit ideal.}

\textbf{2. Passage from the order to rings of finite rank over a field.} Let $p$ be a prime element of $\mH$, so that the principal ideal $\mH p$ \NFolio{31}{100}derived from $p$ in $\mH$ is a prime ideal different from the zero and unit ideals; let $\mT p$ denote correspondingly the principal ideal derived from $p$ in $\mT$\srcfn{1)}{This notation for principal ideals will be used from now on in order to indicate at the same time the ring in which they are being considered.}. \emph{The residue-class ring $\mR=\mT\,|\,\mT p$ becomes a ring of rank $n$ over a subfield $\mathsf{P}$ isomorphic to the field $\mH\,|\,\mH p$; $\mT$ is homomorphic to $\mT\,|\,\mT p$.}
\relax
The homomorphism $\mT\sim\mT\,|\,\mT p$ holds generally for every residue-class ring. That $\mR$ contains a subfield $\mathsf{P}$ isomorphic to $\mH\,|\,\mH p$ follows from the second isomorphism theorem\srcfn{2)}{Cf. the final note to \S 1.}; for the subring $(\mH,\mT p)\,|\,\mT p$ is isomorphic to $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$.
\relax
Finally, $\mR$ also has rank $n$ over $\mathsf{P}$. Let $\alpha_1,\ldots,\alpha_n$ be a linearly independent module basis of $\mT$ over $\mH$, and let $(\alpha_1),\ldots,(\alpha_n)$ be the residue classes determined by the $\alpha_i$ modulo $\mT p$. Every linear dependence of the $(\alpha_i)$ over $\mathsf{P}$ would arise under the homomorphism from a congruence
\[
c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\pmod{\mT p},
\]
hence from a relation
\(
c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma,
\)
where $\gamma$ belongs to $\mT$. From the representability of $\gamma$ by the basis $\alpha_i$ and the uniqueness of this representation, it follows that every $c_i$ is divisible by $p$; consequently the element $(c_i)$ of $\mathsf{P}$ vanishes. This proves the linear independence of the $(\alpha_i)$ over $\mathsf{P}$.

\emph{Under the homomorphism, the discriminant $D_\mT$ of $\mT$ passes into the discriminant of $\mR$, and the ideal decomposition of $\mT p$ in $\mT$ passes into the decomposition of the zero ideal of $\mR$.} Because of the linear independence of the $(\alpha_i)$ just proved, the discriminant of $\mR$ can be formed from this basis as $|S((\alpha_i)(\alpha_k))|$ and therefore arises under the homomorphism from the discriminant $|S(\alpha_i\alpha_k)|$ of $\mT$ formed by means of the basis $\alpha_i$. Here the matrix representation, and not the representation by conjugate elements---which is valid for $\mT$ but not necessarily for $\mR$---is used in defining the trace; the trace, and hence the discriminant, therefore arises by ring operations from ring elements.

If
\(
\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]
\)
is the representation of $\mT p$ in $\mT$, it passes under the homomorphism into
\(
(0)=[(\mq_1),\ldots,(\mq_r)]
\)
in $\mR$. By the first isomorphism theorem\srcfn{3)}{Cf. \emph{Ideal Theory}, \S 4, no. 3, and \S 6 (after Theorem II).}, $\mR\,|\,(\mq_i)$ is isomorphic to $\mT\,|\,\mq_i$; hence $\mq_i$ and $(\mq_i)$ are simultaneously proper primary ideals or prime ideals, and the $(\mq_i)$ are pairwise coprime by homomorphism.

\textbf{3. Discriminant theorem.} \emph{A prime element $p$ of $\mH$ divides the discriminant $D_\mT$ of an order $\mT$ if and only if, in the decomposition of the principal ideal $\mT p$ into pairwise coprime primary components in $\mT$, at least one proper primary component or at least one prime ideal of the second kind occurs}\srcfn{4)}{An example of the occurrence of prime ideals of the second kind is the following. Let $\mH$ be the functional domain derived from all polynomials in $x$ with rational-integer coefficients, let $\mathfrak{K}$ be its quotient field, and let $\mL$ be the extension field obtained by adjoining $\sqrt{x}$. Consider the order $\mT$ with module basis $1,\sqrt{x}$ over $\mH$ (as the substitution $x=y^2$ shows, this is the principal order). The discriminant is $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$; the principal ideal $\mT2$ remains a prime ideal in $\mT$, but one of the second kind. Indeed, because of the module basis $1,\sqrt{x}$, the order $\mT$ is isomorphic to the residue-class ring $\mH[t]\,|\,t^2-x$, where $t$ is a new indeterminate; consequently $\mT\,|\,\mT2=\mR$ is isomorphic to $\mathsf{P}[t]\,|\,t^2-x$, where $\mathsf{P}$ is the field of all rational functions in $x$ and the indeterminate $u$ occurring in the functional domain, with coefficients modulo $2$. Since $t^2-x$ is a prime function in $\mathsf{P}[t]$, and indeed a prime function of the second kind, $\mR$ is a field and an extension field of the second kind of $\mathsf{P}$; hence $\mT2$ is a prime ideal of the second kind. By contrast, $\mT x=(\mT\sqrt{x})^2$ is properly primary.\par It is not generally true that $\mR$ is generated over $\mathsf{P}$ by adjoining \emph{one} element: one need only replace the single indeterminate $x$ by $x$ and $y$ to see, in the order derived from $1,\sqrt{x},\sqrt{y},\sqrt{xy}$---which again is the principal order---that the principal ideal $\mT2$ is a prime ideal of the second kind for which $\mR$ is generated over $\mathsf{P}$ only after adjoining two elements. For these examples cf. Ostrowski, loc. cit.}.

\emph{\NFolio{31}{101}If the residue field $\mH\,|\,\mH p$ is perfect, then every prime element $p$ that divides $D_\mT$---and only such a $p$---has at least one proper primary component. If $\mH\,|\,\mH p$ is perfect and $\mT$ is chosen to be the principal order $\mS$, then $p$ divides the discriminant if and only if it is divisible by at least the square of a prime ideal of $\mS$.}

For, by the correspondence between the ideal decomposition of the principal ideal $\mT p$ in $\mT$ and that of the zero ideal in $\mR=\mT\,|\,\mT p$ (cf. no. 2), the occurrence of a proper primary component or of a prime ideal of the second kind in $\mT p$ means that $\mR$ is \emph{not} completely reducible of the first kind. By \S 6, no. 3, this is the case if and only if the discriminant of $\mR$ vanishes, which by the homomorphism in no. 2 says precisely that $D_\mT$ is divisible by $p$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S 8. The Discriminant Theorem for the Orders of Relative Fields.}
\end{center}\nopagebreak[4]

If instead of the principal ideal domain $\mH$ one already takes as the starting ring the principal order of a number field or function field---more generally, a \emph{multiplication ring}\srcfn{1)}{I take the short designation ``multiplication ring'' from W. Krull's note, \emph{Über Multiplikationsringe}, Heidelberger Berichte, 1925, 5th paper, no. 3. Krull, however, calls the rings without zero divisors occurring here ``regular multiplication rings''.}, that is, a ring in which the ideal theory of the principal order holds---then in place of the discriminant $D_\mT$ there appears the discriminant ideal of $\mT$ with respect to $\mH$\srcfn{2)}{In the literature, in the case of ``relative number fields'', only the discriminant ideal of the principal order occurs, the ``relative discriminant''. Cf. Hilbert, \emph{Zahlbericht}, \S 14, and Hecke, \emph{Theorie der algebraischen Zahlen}, \S 38.}; the discriminant theorem transfers completely by means of the following considerations.

\textbf{1.} Let $\mH$ be a \emph{multiplication ring}, that is, a ring without zero divisors and with identity, in which every ideal different from the zero and unit ideals can be represented uniquely as a power product of prime ideals, and where these prime ideals have no proper divisor different from the unit ideal\srcfn{3)}{For the axiomatic theory of multiplication rings, cf. \emph{Ideal Theory}, for example the introduction.}. Let $\mathfrak{K},\mL,\mS,\mT$ be defined as in \S 7, no. 1; then the ideal theory stated in \S 7, no. 1 holds in $\mT$\srcfn{4)}{\emph{Ideal Theory}, \S 3, no. 2, and \S 7, no. 3.}.

In particular, if a multiplication ring $\mH$ has only one prime ideal different from the zero and unit ideals, then $\mH$ is a principal ideal domain. \NFolio{31}{102}For let $\mpideal$ be this prime ideal and choose $p\equiv0\;(\mpideal)$, $\not\equiv0\;(\mpideal^2)$. Since by hypothesis every ideal different from the zero and unit ideals is a power of $\mpideal$, this holds in particular for the principal ideal $\mH p$. Because $p\not\equiv0\pmod{\mpideal^2}$, it follows necessarily that $\mH p=\mpideal$; hence every power of $\mpideal$ is a principal ideal. The zero and unit ideals are principal as well.

\textbf{2. Trace and discriminant ideal.} The trace of every element $\gamma$ of $\mT$ is \emph{defined as the trace of $\gamma$ in $\mL$, where $\mL$ is regarded as a $\mathfrak{K}$-module}; every system of $n$ elements of $\mL$ linearly independent over $\mathfrak{K}$ may therefore be chosen as a basis for producing a matrix representation that defines the trace. If $\alpha_1,\ldots,\alpha_n$ is such a system, then, since $\mL$ is assumed to be an extension of the first kind, $|S(\alpha_i\alpha_k)|$ is a nonzero element of $\mathfrak{K}$, indeed the square of the determinant of the conjugate basis elements (\S 6, no. 4). From the integral closedness of $\mH$ in $\mathfrak{K}$\srcfn{1)}{\emph{Ideal Theory}, \S 9, no. 7.} it follows that $|S(\alpha_i\alpha_k)|$ belongs to $\mH$ as soon as all $\alpha$ belong to $\mS$.

\emph{Discriminant ideal:} Let $\tau_1,\ldots,\tau_n$ run through all systems of $n$ elements of $\mT$, and form for each system the determinant $|S(\tau_i\tau_k)|$, which is an element of $\mH$ and is nonzero whenever the $\tau$ are linearly independent. \emph{The ideal in $\mH$ derived from the totality of these determinants is called the discriminant ideal of the order $\mT$ with respect to $\mH$;} it is therefore different from the zero ideal.

If further $\beta_1,\ldots,\beta_m$, with $m\geqq n$, is an $\mH$-module basis of $\mT$ (which always exists)\srcfn{2)}{\emph{Ideal Theory}, \S 9, and \S 3, no. 1.}, then the finitely many determinants corresponding to systems of $n$ of the $\beta$'s form an ideal basis of the discriminant ideal. This follows from the module homomorphism from $\mT$ to the system of traces from $\mT$ (\S 4, no. 3). Indeed, the determinants $|(\tau_i\tau_k)|$ formed from the products $\tau_i\tau_k$ are expressible linearly, with coefficients in $\mH$, in terms of the finitely many determinants $|(\beta_i\beta_k)|$ corresponding to systems of $n$ of the $\beta$'s; therefore the same holds for the $|S(\tau_i\tau_k)|$ in terms of the $|S(\beta_i\beta_k)|$. If in particular the order possesses a linearly independent module basis $\alpha_1,\ldots,\alpha_n$, then $|S(\alpha_i\alpha_k)|$ may be taken as a basis of the discriminant ideal; the definition agrees with that of \S 7, no. 1.

\textbf{3. Passage to the quotient ring\srcfn{3)}{For proofs of all the theorems cited in this number, cf. H. Grell's paper cited in \hyperlink{en-p31-p83-n6}{note 6 on p. 83 of the original}.}.} If $\ma$ is any ideal of $\mT$, the quotient ring $\mT_\ma$ is defined as the totality of elements of the quotient field $\mL$ of $\mT$ whose denominator is an element of $\mT$ prime to $\ma$\srcfn{4)}{Since the prime ideals of $\mT$ have no proper divisor different from the unit ideal, ``prime to'' here is identical with ``coprime'' in the ideal-theoretic sense.}. Apart from the zero and unit ideals, the ring $\mT_\ma$ has no prime ideals other than the extension ideals of the prime ideals belonging to $\ma$. There is a one-to-one correspondence, with isomorphism of residue-class \NFolio{31}{103}rings, between all ideals of $\mT_\ma$ different from the zero and unit ideals and those ideals of $\mT$ whose corresponding prime ideals are among those belonging to $\ma$; moreover the zero and unit ideals correspond one-to-one.

The same considerations apply to the multiplication ring $\mH$. If in particular $\mpideal$ is a prime ideal, then $\mH_\mpideal$ has only one prime ideal different from the zero and unit ideals; by the isomorphism of residue-class rings, $\mH_\mpideal$ is, with $\mH$, a multiplication ring, and by no. 1 it is therefore a principal ideal domain. A basis of the prime ideal derived from $\mpideal$ becomes a prime element $p$ of $\mH_\mpideal$. The extension ideal of any ideal $\mc$ of $\mH$ is generated by the primary component of $\mc$ belonging to $\mpideal$, and is therefore equal to $(p)^\varrho$ or to the unit ideal according as $\mpideal$ divides $\mc$---to the $\varrho$-th power---or does not divide $\mc$. It follows further that, if the extensions of two ideals $\mb$ and $\mc$ of $\mH$ agree in \emph{all} quotient rings $\mH_\mpideal$, then $\mb$ and $\mc$ are identical; for they are divisible by the same prime ideals $\mpideal$ and to the same powers.

\textbf{4. The discriminant ideal under passage to the quotient ring.} Let $\mpideal$ be a prime ideal of $\mH$ and let $\mP=\mT\mpideal$ denote its extension ideal in $\mT$. \emph{The quotient ring $\mT_\mP$ possesses a module basis consisting of linearly independent elements over the principal ideal domain $\mH_\mpideal$; at the same time $\mT_\mP$ is a finite $\mH_\mpideal$-order in the extension field $\mL$ of the quotient field $\mathfrak{K}$ of $\mH_\mpideal$\srcfn{1)}{For the proof, cf. H. Grell.}. Thus in $\mT_\mP$, with respect to $\mH_\mpideal$, the discriminant theorem (\S 7, no. 3) holds.}

The discriminant $D_{\mT_\mP}$ is then a basis of the extension ideal, taken in $\mH_\mpideal$, of the discriminant ideal of $\mT$ with respect to $\mH$. Choose, as is always possible, elements $\alpha_1,\ldots,\alpha_n$ of $\mT$ as an $\mH_\mpideal$-module basis of $\mT_\mP$. Then $|S(\alpha_i \alpha_k)|$ belongs to the discriminant ideal, and by no. 2 every determinant $|S(\tau_i\tau_k)|$ in $\mH_\mpideal$ is divisible by $|S(\alpha_i\alpha_k)|$\srcfn{2)}{This also gives---when $\mH$ is the principal order of an algebraic number field---agreement with the relative discriminant defined by Hilbert (which is known to agree with Hecke's definition). Let $\omega_1,\ldots,\omega_m$ be an $\mH$-module basis of the principal order of the relative field---Hilbert chooses in particular a module basis over the ring of rational integers---and, following Hilbert, form all determinants from systems of $n$ basis elements and their conjugates. The ``relative discriminant'' is the ideal in $\mH$ derived from the products of every two (equal or different) such determinants.\par Hence in $\mH_\mpideal$ the relative discriminant passes into the square of the determinant of the basis $\alpha_1,\ldots,\alpha_n$ and its conjugate elements, that is, into $|S(\alpha_i\alpha_k)|$. The extensions of the relative discriminant and of the discriminant ideal (of the relative principal order) therefore agree in every quotient ring $\mH_\mpideal$; by the conclusion of no. 3, the two ideals are identical.}.

\textbf{5. General discriminant theorem.} \emph{A prime ideal $\mpideal$ of a multiplication ring $\mH$ divides the discriminant ideal of an order with respect to $\mH$ if and only if, in the ideal decomposition of $\mT\mpideal$ into pairwise coprime primary components in $\mT$, at least one proper primary component or at least one prime ideal of the second kind occurs.}

From nos. 3 and 4 it follows that a prime ideal $\mpideal$ of $\mH$ divides the discriminant ideal of $\mT$ if and only if the prime element $p$ of $\mH_\mpideal$ divides the discriminant $D_{\mT_\mP}$. But this is identical with saying that the \NFolio{31}{104}residue-class ring $\mT_\mP\,|\,\mT_\mP p$ is not completely reducible of the first kind; and since by no. 3 this residue-class ring is isomorphic to $\mT\,|\,\mT\mpideal$, the general discriminant theorem is proved.

As a specialization to relative discriminants of number fields one obtains:

\emph{A prime ideal $\mpideal$ of the principal order of a number field divides the relative discriminant of an extension field if and only if $\mpideal$ is divisible in the principal order of the extension field by the square of a prime ideal.}

Göttingen, March 30, 1926.

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{0}
\setcounter{footnote}{0}
\PaperStart{33}{1930}{Hypercomplex Quantities and Representation Theory from an Arithmetic Point of View}\NFolio{33}{71}
\relax
\emph{Atti, Bologna 1928, II (1930), pp. 71--73.}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
\textsc{Emmy Noether} (Göttingen -- Germany)\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
\textsc{Hypercomplex Quantities and Representation Theory}\\
\textsc{from an Arithmetic Point of View}\footnote{A detailed account will appear in the \emph{Mathematische Zeitschrift}; a continuation there will also discuss non-commutative Galois theory. For ``splitting fields,'' see also R. Brauer and E. Noether, \emph{Ber. Berl. Ak.} 1927, and, for general structure theorems, G. Köthe's lecture in these \emph{Atti}.}
\end{center}

I would like to show you how \protect\Example{8}representation theory---in particular, therefore, the representation of groups---can be regarded as a theory of module and ideal classes, and how these latter can in turn be subordinated to a generalized concept of group, that of groups with operators.\footnote{Groups with operators go back to W. Krull (\emph{Math. Z.} 23) and O. Schmidt (\emph{Math. Z.} 29). The treatment given here of the problem of reducing a given representation also derives---when restricted to commutative representation fields---from W. Krull (\emph{Theorie und Anwendung der verallgemeinerten Abelschen Gruppen}, Heidelberger Ber. 1926).}

By a \emph{representation of a group}---in a prescribed field $P$---one understands, as is well known, the following. To the elements $a,b,....$ of the group $\mathfrak{G}$ there are assigned matrices $A,B,....$ with coefficients in $P$, in such a way that the product $AB$ corresponds to the product $ab$; the system of matrices becomes a homomorphic image of the group. Together with this representation, one also has a representation of the ``\protect\Example{39}group ring,'' which consists of all ``group numbers,'' that is, all linear combinations
$a\alpha+b\beta+....+c\gamma$, where $a,b,....,c$ and $\alpha,\beta,....,\gamma$ range respectively over arbitrary finite collections of group elements and elements of $P$ (the $a,b,....,c$ being regarded as linearly independent, and multiplication being defined by group multiplication and the laws of arithmetic). The representation of the group ring is at the same time homomorphic with respect to addition; the representation of groups is thus subsumed under the general problem of the \emph{representation of rings}, in which homomorphism with respect to addition and multiplication is required.

Two problems are essential here. The first is the \emph{reduction of a given} representation and the question of the uniqueness of the irreducible constituents that occur in it; the second is the question of the totality of the possible representations---say, only the irreducible ones---of a given ring in a given, not necessarily commutative, \protect\Example{63}division ring.

The \emph{first problem} is by far the simpler one; this is already shown by the fact that no special hypotheses of any kind are needed either on the ring to be represented or on the---in general non-commutative---representation division ring. The fact that the representation is by matrices of fixed degree supplies all the necessary finiteness hypotheses. The problem can be treated completely by means of the theory of groups with operators, and I shall therefore briefly discuss it.

A \NFolio{33}{72}group $\mathfrak{H}$ is called a \emph{group with a domain of operators} if, at the same time, there is given a system of symbols $\varTheta,H,....$---the operators---such that the combination $\varTheta(a),H(a),....$ is uniquely defined for every $a$ in $\mathfrak{H}$ and yields an element of $\mathfrak{H}$, and such that the distributive law is satisfied: $\varTheta(ab)=\varTheta(a)\varTheta(b)$. Two groups with the same domain of operators are called operator-isomorphic if they are isomorphic in the usual sense and if, moreover, from the correspondence of $a$ and $\bar a$ there follows also that of $\varTheta(a)$ and $\varTheta(\bar a)$, of $H(a)$ and $H(\bar a)$, and so on. If as subgroups one then admits only those which themselves admit the domain of operators (so that a group is called simple if it has no admissible proper normal subgroup except the identity), then the Jordan--Hölder theorem on \protect\Example{57}composition series remains valid in the form: if a group with a domain of operators has a composition series at all, then the system of factor groups is uniquely determined up to ordering in the sense of operator-isomorphism. Under the same hypothesis, there also holds the theorem on the decomposition, unique in the sense of operator-isomorphism, into directly \protect\Example{106}indecomposable factors.

The \emph{connection with the representation problem} is given by the fact that, among the \protect\Example{37}groups with operators, one finds in particular ideals and modules, these being regarded as abelian groups with respect to addition, while the operators are given by multiplication with the ring elements. Every representation, however, is generated by a representation module, i.e. by a module with respect to the ring and the representation division ring. More precisely, every module class, i.e. every class of representation modules operator-isomorphic to one another, generates the same representation. Thus the question of uniqueness of the reduction of a representation is answered by the composition-series theorem and by the theorem on the direct product. Applied to the representation module, the composition series gives, for each matrix, a reduction of the form
\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\]
where the diagonal matrices corresponding to the factor groups generate an ``\protect\Example{53}irreducible'' representation, i.e. one that itself no longer admits such a reduction.

Since \NFolio{33}{73}the classes of these factor groups are uniquely determined, the same holds for the diagonal representations (uniquely in the sense of equivalence of representations). Analogously, the theorem on the direct product gives the uniqueness of the ``decomposition'' into ``indecomposable'' constituents:
\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\]
where each $C_i$ can then still be reduced uniquely according to the composition-series theorem.

I would like to sketch the \emph{second problem} for the case of representations of \protect\Example{44}hypercomplex systems, more generally of rings, which satisfy the ``double-chain theorem.'' The result is that every irreducible (simple) module class is an ideal class; hence the composition series from one-sided ideals already supply all irreducible representations through their factor groups. More precisely, the composition series in the residue-class ring modulo the radical suffice, this residue-class ring becoming a ``completely reducible'' ring. The problem is thereby reduced to the structural investigation of completely reducible rings; and thus it proves appropriate to take as starting point the representations in the automorphism division rings. This is to be understood as follows. All simple (right) ideals of a two-sided simple component of such a ring belong to the same class, and therefore have the same automorphism ring, which, because of the simplicity of the ideals, becomes a division ring; at the same time it is the automorphism ring of the simple left ideals. The simple ring itself becomes isomorphic to the system of all matrices over the automorphism division ring; and from this representation spring all representations with respect to a subfield, in particular with respect to the coefficient domain of the hypercomplex system, by replacing the elements of the automorphism division ring themselves by assigned matrices. Thus the Wedderburn structure theorem known in the case of hypercomplex systems is reinterpreted here through the concept of the automorphism division ring, a concept originating in general group theory, and is at the same time recognized as the source of the representation theory of hypercomplex systems. The new questions of the Galois theory of non-commutative division rings arise; they are closely connected with the question of ``splitting fields.'' At the same time, an outlook is obtained toward structure theorems for general rings that are not completely reducible, by means of the automorphism rings of the indecomposable ideals. Group theory, in its extension to the most general groups with operators, here again proves itself to be the ordering principle.

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{0}

\setcounter{footnote}{13}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}
\providecommand{\mh}{\mathfrak{h}}
\providecommand{\ml}{\mathfrak{l}}
\providecommand{\mr}{\mathfrak{r}}
\providecommand{\ann}{\operatorname{Ann}}
\providecommand{\tuple}[1]{(#1)}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mh}{\mathfrak{h}}
\providecommand{\ml}{\mathfrak{l}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mr}{\mathfrak{r}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\iso}{\simeq}
\providecommand{\ann}{\operatorname{Ann}}
\providecommand{\tuple}[1]{(#1)}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\PaperStart{35}{1929}{On Maximal Domains of Integral Functions}\NFolio{35}{65}
\setcounter{footnote}{0}
\section*{35. On Maximal Domains of Integral Functions}

\begin{center}
By Emmy Noether (Göttingen).\par
\emph{Rec. Soc. Math. Moscou 36 (1929), pp. 65--72}
\end{center}

The following investigations are closely connected with Hilbert's problem of relatively integral functions\textsuperscript{\hyperlink{en-p35-note-1}{1)}}; they go back to an occasional question of E. Hecke, who was able to dispose of one special case -- needed by him as an auxiliary lemma -- by direct calculation.\textsuperscript{\hyperlink{en-p35-note-2}{2)}}

The question is the following. By a \emph{maximal domain} of integral functions in $x_1,\ldots,x_n$ -- polynomials, power series, or quotients of such -- inside a given domain $\mathfrak Z$, I mean one which can no longer be enlarged by adjoining integral denominators; thus, from the membership of $a\cdot g(x)$ -- where $g(x)$ is in $\mathfrak Z$ -- the membership of $g(x)$ always follows, where $a$ denotes a nonzero rational integer. Each integral domain $\mathfrak I$ in $\mathfrak Z$ generates uniquely a maximal domain $\mathfrak M(\mathfrak I)$, consisting of all functions $g(x)$ from $\mathfrak Z$ for which there is at least one $a \neq 0$ such that $a\cdot g(x)$ belongs to $\mathfrak I$.

The question is what can be said about the denominators $a$ of this maximal $\mathfrak M(\mathfrak I)$ when the original integral domain $\mathfrak I$ was finitely generated, i.e. consisted of all integral polynomials in finitely many functions $f_1(x),\ldots,f_r(x)$ from $\mathfrak I$. Here $\mathfrak Z$ is to be taken to consist of all integral polynomials or power series in $x_1,\ldots,x_n$, respectively of such quotients as contain no denominators other than those occurring in the $f(x)$ and their powers.

I show -- under the additional assumption, in the case of power series or their quotients, that only algebraic dependencies occur between the $f(x)$ -- that the $a$ can then always be chosen so that only a finite number of distinct prime numbers divide them, although in general these primes may occur to arbitrary powers.

The latter point is immediately clear: if $a\cdot g(x)$ belongs to $\mathfrak I$, but $a^{\varrho-1}g(x)^{\varrho}$ does not for any exponent $\varrho$, then all powers $a^\varrho$ occur; for example $\mathfrak I=[2x]$, where $x^\varrho=(2x)^\varrho/2^\varrho$.

The question of boundedness can only be formulated as follows. Can one give a, in general infinite, \protect\Example{22}system of generators of $\mathfrak M(\mathfrak I)$ such that in the corresponding denominators the exponents of the prime numbers remain bounded? Since only finitely many primes are involved, this question is, by familiar arguments,\textsuperscript{\hyperlink{en-p35-note-3}{3)}} identical with the question of the finite generation of $\mathfrak M(\mathfrak I)$, hence with Hilbert's problem of relatively integral functions in its integral formulation -- a question that I cannot decide by the methods used here.\textsuperscript{\hyperlink{en-p35-note-4}{4)}}

The proof that only finitely many distinct prime numbers $p$ divide the denominators $a$ rests on the fact that to every such $p$ there corresponds at least one relation modulo $p$ between the $f(x)$ generating $\mathfrak I$, a relation with integral coefficients which is not identically satisfied in $x$. Equivalently, if $\mathfrak o$ denotes the integral polynomial domain in indeterminates $u_1,\ldots,u_r$, then by the assignment $u_i\mapsto f_i(x)$ the domain $\mathfrak I$ becomes a homomorphic image of $\mathfrak o$; this homomorphism is mediated by a \NFolio{35}{66}prime ideal $\mathfrak a$ of $\mathfrak o$, that is, $\mathfrak I$ becomes isomorphic to the residue-class ring $\mathfrak o/\mathfrak a$. Correspondingly, $\mathfrak I_p$ becomes a homomorphic image of $\mathfrak o_p$ -- the subscript denotes passage to residue classes modulo $p$, which is possible with the exception of the finitely many primes occurring in the denominators of $\mathfrak I$. This homomorphism is again mediated by a prime ideal $\mathfrak c_p$ of $\mathfrak o_p$ which contains $\mathfrak a_p$. The prime $p$ occurs in a denominator of $\mathfrak M(\mathfrak I)$ if and only if $\mathfrak c_p$ becomes a proper over-ideal (a proper divisor in the ideal-theoretic sense) of $\mathfrak a_p$. This can happen only if either the transcendence degree of $\mathfrak I_p$ decreases relative to that of $\mathfrak I$, or $\mathfrak a_p$ loses its property of being prime.\textsuperscript{\hyperlink{en-p35-note-5}{5)}} That this happens only for finitely many $p$ follows from the fact that, modulo $p$ as well, an algebraic dependence entails the vanishing of the functional determinant (\S\,1), and further from the fact that $\mathfrak a$ proves to be an absolute prime ideal and therefore loses its prime-ideal property only modulo finitely many $p$.\textsuperscript{\hyperlink{en-p35-note-6}{6)}}

It remains to note that all arguments are preserved with slight modifications when, in place of rational integers, one takes the integers of a finite algebraic number field and its prime ideals (\S\,4).

\bigskip
\S~\textbf{1.}\quad
\textbf{Functional determinants over coefficient domains of characteristic $p$.}

\smallskip
\noindent\textbf{1.}
Let $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ be rational functions, or more generally formally defined power series or quotients of such, with coefficients in a field $\mathrm{P}$ of characteristic $p$. The derivatives $\partial f_i/\partial x_k$ are likewise to be formally defined, with all the usual rules of calculation remaining valid. Let $\varOmega$ denote an algebraically closed extension field of $\mathrm{P}$.

Then, just as in characteristic zero, the following holds:

\emph{If there is an algebraic dependence between the $f(x)$ with coefficients in $\varOmega$, then the rank of the functional matrix $(\partial f_i/\partial x_k)$ ($i=1,\ldots,t$; $k=1,\ldots,n$) is smaller than $t$.}\textsuperscript{\hyperlink{en-p35-note-7}{7)}}

In the polynomial domain $\varOmega[u_1,\ldots,u_t]$ let $\mathfrak m$ denote the prime ideal of all polynomials $G(u)$ for which $G(f)=0$ identically in $x$. By assumption $\mathfrak m$ is different from the zero ideal. Let $G(u) \neq 0$ (and hence $\neq \mathrm{const.}$) be a polynomial of least degree in $\mathfrak m$; in particular this implies that $G(u)$ is indecomposable. Then, as usual,
\[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\]
and it follows that either the rank of the functional matrix is less than $t$, or all the $\left(\partial G/\partial u_i\right)_{f}$ vanish. Since $G(u)$ was chosen of least degree, the latter alternative entails the vanishing of all $\partial G/\partial u_i$.

Consequently $G(u)=H(u_1^p,\ldots,u_t^p)$; and since the coefficient domain $\varOmega$ was assumed algebraically closed, hence perfect, one further has $G(u)=H(u_i^p)=(T(u))^p$, contrary to the choice of $G(u)$. The proof of course also applies in characteristic zero, where the last step drops out.

\medskip\noindent\textbf{2. Corollary.}

Let $F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ be integral functions (polynomials, power series, or quotients of such) whose functional matrix has exactly rank $t$. Let the prime number $p$ be so chosen that it divides neither the denominators of the $F_i(x)$ nor all $t$-rowed determinants of the functional matrix.

Then $F_1(x),\ldots,F_t(x)$ remain algebraically independent modulo $p$.

Let $\mathrm{P}$ denote the residue field \NFolio{35}{67}modulo $p$, and let $f_1(x),\ldots,f_t(x)$ be the functions over $\mathrm{P}$ obtained from $F_1(x),\ldots,F_t(x)$ by replacing the integral coefficients by their residue classes modulo $p$. The $f_i(x)$ are defined because $p$ did not divide the denominators of the $F_i(x)$. Their functional matrix $(\partial f_i/\partial x_k)$ is likewise obtained from $(\partial F_i/\partial x_k)$ by replacing the integral coefficients by their residue classes modulo $p$ -- no denominators other than those in the $F_i(x)$ occur in $(\partial F_i/\partial x_k)$. By the choice of $p$, $(\partial f_i/\partial x_k)$ retains rank $t$; the $f_i(x)$ are algebraically independent in $\varOmega$, and therefore all the more in $\mathrm{P}$.

\bigskip
\S~\textbf{2.}\quad
\textbf{Formulation of the theorem.}

\smallskip
\noindent\textbf{1.}
As in the introduction, let $\mathfrak I$ denote an integral domain (a ring without zero divisors) of integral functions in $x_1,\ldots,x_n$ -- polynomials or power series with rational integral coefficients, or quotients of such. In the case of power series these may be formally defined or may converge in a certain domain; what is used is only that the functions in question form an integral domain.

Let $\mathfrak Q$ denote the quotient field of $\mathfrak I$, and let $\mathfrak Z$ be an integral domain between $\mathfrak I$ and $\mathfrak Q$. As in the introduction, $\mathfrak M$ is called \emph{maximal} in $\mathfrak Z$ if from the membership of $a\cdot g(x)$ -- $a$ an integer $\neq 0$, $g(x)$ in $\mathfrak Z$ -- the membership of $g(x)$ always follows. For $\mathfrak I$ there exists uniquely the maximal domain $\mathfrak M(\mathfrak I)$ generated by $\mathfrak I$ in $\mathfrak Z$, namely the intersection of all maximal domains in $\mathfrak Z$ which contain $\mathfrak I$; for $\mathfrak Z$ itself is such a domain, and with arbitrarily many such domains their intersection is again maximal and contains $\mathfrak I$. The domain $\mathfrak M(\mathfrak I)$ consists of all functions $g(x)$ from $\mathfrak Z$ for which there is at least one $a \neq 0$ such that $a\cdot g(x)$ lies in $\mathfrak I$.

Indeed, these $g(x)$ form a maximal domain $\mathfrak N$ in $\mathfrak Z$ containing $\mathfrak I$, since from $b\cdot h(x)$ in $\mathfrak{N}$, with $b \neq 0$ and $h(x)$ in $\mathfrak Z$, it follows that $ab\cdot h(x)$ lies in $\mathfrak I$ and $ab \neq 0$, hence $h(x)$ lies in $\mathfrak N$. Conversely, every maximal domain $\mathfrak M$ in $\mathfrak Z$ containing $\mathfrak I$ contains $\mathfrak N$: if $a\cdot g(x)$ lies in $\mathfrak I$, then $a\cdot g(x)$ lies in $\mathfrak M$, since $\mathfrak I$ is contained in $\mathfrak M$; hence $g(x)$ lies in $\mathfrak M$.

\medskip\noindent\textbf{2.}
Now suppose $\mathfrak I$ is a finitely generated integral domain with identity element, with $f_1(x),\ldots,f_r(x)$ as integrity basis; that is, $\mathfrak I$ consists of all integral polynomials in the $f_i(x)$. Let $\mathfrak Z$ furthermore consist of all integral polynomials or power series from $\mathfrak Q$, respectively of such quotients as contain no denominators other than those occurring in the finitely many $f_i(x)$, naturally to arbitrary powers.

Assume also that the $x$ occur effectively in at least one of the $f_i(x)$ -- in general in all of them -- since otherwise $\mathfrak I$ and $\mathfrak Z$ simply consist of all integral polynomials in a rational number $1/c$, and there is nothing to prove.

If polynomials or rational functions are concerned, then the quotient field $\mathfrak Q$ has transcendence degree $t$, with $1 \leqq t \leqq r$, over the field $\mathbf{K}$ of rational numbers; and if, for instance, $f_1(x),\ldots,f_t(x)$ form an irreducible system (note \textsuperscript{\hyperlink{en-p35-note-5}{5)}}), then $\mathfrak Q$ is a finite algebraic extension of the purely transcendental field $\mathbf{K}(f_1(x),\ldots,f_t(x))$. At the same time the functional matrix of $f_1(x),\ldots,f_r(x)$, and likewise that of $f_1(x),\ldots,f_t(x)$, has exactly rank $t$.\textsuperscript{\hyperlink{en-p35-note-8}{8)}}

In order that this structure of $\mathfrak Q$ also be preserved in the case of power series or their quotients, an additional assumption \NFolio{35}{68}must be made. If $t$ is the rank of the functional matrix of the $f_i(x)$ and, for instance, at the same time the rank of the functional matrix of $f_1(x),\ldots,f_t(x)$ -- so that these form an irreducible system by \S\,1, 1 -- then $\mathfrak Q$ is again to be a finite algebraic extension of the purely transcendental field $\mathbf{K}(f_1(x),\ldots,f_t(x))$; i.e. $f_{t+1}(x),\ldots,f_r(x)$ are to be algebraic over $\mathbf{K}(f_1(x),\ldots,f_t(x))$.\textsuperscript{\hyperlink{en-p35-note-9}{9)}} Here again $t \geqq 1$, since -- characteristic zero! -- not all $\partial f_i/\partial x_k$ vanish.

At the same time the condition follows for every system of $t$ functions of the integrity basis whose functional matrix has exactly rank $t$; for these form an irreducible system, on which therefore the remaining functions algebraically depend.

\medskip\noindent\textbf{3.}
Let $\mathfrak o$ now denote the integral polynomial domain in indeterminates $u_1,\ldots,u_r$. Then $\mathfrak I$ is a ring-homomorphic image of $\mathfrak o$, as is shown immediately by the assignment $u_i \to f_i(x)$. Thus $\mathfrak I$ is ring-isomorphic to $\mathfrak o/\mathfrak a$, where $\mathfrak a$ is a prime ideal, since $\mathfrak I$ is a ring without zero divisors; $\mathfrak a$ consists of all polynomials $G(u)$ for which $G(f)$ vanishes identically in $x$.

As already mentioned in the introduction, the matter is the following theorem.

\medskip\noindent\textbf{Theorem.}
\emph{Under the additional assumption of 2, let $\mathfrak o_p$, $\mathfrak a_p$, $\mathfrak I_p$ denote the domains obtained from $\mathfrak o$, $\mathfrak a$, $\mathfrak I$ by replacing the integral coefficients by their residue classes modulo $p$. Then, again with the exception of at most finitely many prime numbers -- among which are those occurring in the denominators of the $f_i(x)$, so that $\mathfrak I_p$ is defined -- the homomorphism from $\mathfrak o_p$ to $\mathfrak I_p$ is mediated by $\mathfrak a_p$; thus $\mathfrak I_p$ is ring-isomorphic to $\mathfrak o_p/\mathfrak a_p$, and hence to $\mathfrak o/(\mathfrak a,p\mathfrak o)$.}

The theorem yields the fact that only finitely many prime numbers occur in the denominators $a$ of $\mathfrak M(\mathfrak I)$ by means of the following

\medskip\noindent\textbf{Corollary.}
\emph{If $p$ is so chosen that $\mathfrak I_p$ is isomorphic to $\mathfrak o_p/\mathfrak a_p$, then, whenever $p\cdot g(x)$ lies in $\mathfrak I$ and $g(x)$ lies in $\mathfrak Z$, one always has $g(x)$ in $\mathfrak I$.}

In other words, $\mathfrak I$ is maximal in $\mathfrak Z$ with respect to all prime numbers other than the finitely many exceptional primes.

One has $\mathfrak o_p/\mathfrak a_p$ isomorphic to $\mathfrak o/(\mathfrak a,p\mathfrak o)$. For, by definition, $\mathfrak o_p$ is the residue-class ring $\mathfrak o/p\mathfrak o$, and correspondingly $\mathfrak a_p$ is $(\mathfrak a,p\mathfrak o)/p\mathfrak o$. Thus -- by the first isomorphism theorem -- $\mathfrak o_p/\mathfrak a_p$, and therefore by assumption also $\mathfrak I_p$, is isomorphic to $\mathfrak o/(\mathfrak a,p\mathfrak o)$.

This means: from $H(f_i(x))\equiv0\pmod p$ in $\mathfrak Z$ it follows that $H(u)\equiv0\pmod{(\mathfrak a,p\mathfrak o)}$ in $\mathfrak o$.

This can be reformulated as follows. From $H(f_i(x)) = pg(x)$ [$H(f_i(x))$ in $\mathfrak I$, $g(x)$ in $\mathfrak Z$] it follows that $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$, hence also $H(f_i(x))=pF(f_i(x))$ and consequently $g(x)=F(f_i(x))$; thus $g(x)$ lies in $\mathfrak I$.

Repeating finitely many times gives: if $a$ is divisible by none of the exceptional primes, then from $a\cdot g(x)$ in $\mathfrak I$ and $g(x)$ in $\mathfrak Z$ it always follows that $g(x)$ lies in $\mathfrak I$. This proves the corollary.

\bigskip
\S~\textbf{3.}\quad
\textbf{Proof of the theorem.}

\smallskip
\noindent\textbf{1. Lemma.}
\emph{The prime ideal $\mathfrak a$ which mediates the homomorphism between $\mathfrak I$ and $\mathfrak o$ (\S\,2, 3) is an absolute prime ideal.}

Let $\mathfrak o^*$ denote the polynomial domain in $u_1,\ldots,u_r$ with arbitrary algebraic numbers, including fractional ones, as coefficients, and let $\mathfrak a^*$ be the ideal generated by $\mathfrak a$ in $\mathfrak o^*$. Thus $\mathfrak a^*$ consists of all linear combinations $a_1G_1(u)+\cdots+a_sG_s(u)$, where the $a_i$ are arbitrary algebraic numbers and the $G_i(u)$ are polynomials in $\mathfrak a$. It is to be proved that $\mathfrak a^*$ is a prime ideal.

This will be proved once it is shown that $\mathfrak a^*$ mediates the homomorphism from $\mathfrak o^*$ to $\mathfrak I^*$ -- where $\mathfrak I^*$ means the integral domain \NFolio{35}{69}consisting of all polynomials in the $f_i(x)$ with arbitrary algebraic numbers as coefficients. In other words, one must show that $H(u)$ belongs to $\mathfrak a^*$, with $H(u)$ from $\mathfrak o^*$, whenever $H(f_i(x))$ vanishes.

Let $\omega_1,\ldots,\omega_s$ be a linearly independent basis of the finite number field generated by the finitely many coefficients of $H(u)$. Then one has
\[
a\cdot H(u)=\omega_1H_1(u)+\cdots+\omega_sH_s(u),
\]
where the $H_1(u),\ldots,H_s(u)$ lie in $\mathfrak o$ and $a \neq 0$ is a rational integer. From $H(f)=0$ it follows that $\omega_1H_1(f)+\cdots+\omega_sH_s(f)=0$, hence $H_1(f)=0,\ldots,H_s(f)=0$. Therefore $H_1(u),\ldots,H_s(u)$ belong to $\mathfrak a$, and consequently $H(u)$ belongs to $\mathfrak a^*$.

\medskip\noindent\textbf{2.}
The proof of the theorem can now be given in the following form.

If $p$ is chosen so that
\begin{itemize}
\item[I.] $\mathfrak I_p$ is defined,
\item[II.] $\mathfrak a_p$ remains a prime ideal, indeed an absolute one,
\item[III.] the transcendence degree of $\mathfrak I_p$ has not decreased relative to that of $\mathfrak I$,
\end{itemize}
then the homomorphism from $\mathfrak o_p$ to $\mathfrak I_p$ is mediated by $\mathfrak a_p$. Apart from at most finitely many exceptional primes, these conditions are fulfilled for all prime numbers.

That only finitely many exceptional primes occur with respect to conditions I, II, III follows immediately from the preceding discussion.

Condition I is clear: the exceptional primes are only the finitely many occurring in the denominators of the $f_i(x)$. Condition II follows from the fact that, by the lemma, $\mathfrak a$ is an absolute prime ideal, so that it retains this property modulo all prime numbers with at most finitely many exceptions (cf. note~\textsuperscript{\hyperlink{en-p35-note-6}{6)}}). Finally, condition III was shown in the corollary of \S\,1, 2, since the functional matrix of $f_1(x),\ldots,f_t(x)$ has exactly rank $t$ by \S\,2, 2.

Now choose $p$ different from these exceptional primes. The homomorphism from $\mathfrak o_p$ to $\mathfrak I_p$ is mediated by an ideal $\mathfrak c_p$, which is a prime ideal -- since $\mathfrak I_p$ is also a ring without zero divisors -- and whose transcendence degree is given by that of $\mathfrak I_p$, hence is at least $t$. For, since $\mathfrak I_p$ is isomorphic to $\mathfrak o_p/\mathfrak c_p$, the residue-class field of $\mathfrak c_p$ becomes isomorphic to the quotient field of $\mathfrak I_p$.

Since $\mathfrak a_p$ is also a prime ideal and a multiple, that is a subideal, of $\mathfrak c_p$, $\mathfrak a_p$ and $\mathfrak c_p$ coincide if and only if their transcendence degrees coincide.\textsuperscript{\hyperlink{en-p35-note-10}{10)}} The transcendence degree of $\mathfrak a_p$, as a multiple of $\mathfrak c_p$, is likewise at least $t$; indeed the classes modulo $\mathfrak a_p$ of $u_1,\ldots,u_t$ form an irreducible system. It remains to show that this transcendence degree is exactly $t$, and then everything will be proved.

Here, in the case of power series or their quotients, the additional assumption on the structure of the quotient field $\mathfrak Q$ of $\mathfrak I$ is used (\S\,2, 2). According to that assumption, the prime ideal $\mathfrak a$ had in every case transcendence degree $t$; moreover, the numbering had been chosen so that the classes modulo $\mathfrak a$ of $u_1,\ldots,u_t$ formed an irreducible system, on which the classes of $u_{t+1},\ldots,u_r$ depended algebraically. Thus $\mathfrak a$ contained integral and primitive polynomials
\[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\]
which pass to, by primitivity nonvanishing, polynomials
\[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\]
in $\mathfrak a_p$. In $G^*_\lambda$, \NFolio{35}{70}however, the variable $u_{t+\lambda}$ must actually occur; otherwise, contrary to the choice of $p$, there would be an algebraic dependence between the classes modulo $\mathfrak a_p$ of $u_1,\ldots,u_t$. Thus $\mathfrak a_p$ is shown to have transcendence degree $t$; it is therefore identical with $\mathfrak c_p$ and mediates the homomorphism. This proves everything.

\bigskip
\S~\textbf{4.}\quad
\textbf{Extension to algebraic integer coefficients.}

\smallskip
As was already noted at the end of the introduction, all arguments are preserved with slight modifications if, instead of rational integers, one takes the integers of a finite algebraic number field $\mathbf{K}$, and, instead of prime numbers $p$, the prime ideals $\mathfrak p$ of this number field. Section 1 remains completely unchanged, as do the considerations leading to the formulation of the theorem in \S\,2; in the proof (\S\,3, 2) and in the corollary of \S\,2, 3, some additions are needed.

\medskip\noindent\textbf{1.}
In \S\,3, 2, among the exceptional prime ideals one must further include the finitely many which divide the polynomials $G_1(u),\ldots,G_{r-t}(u)$ (\S\,3, 2, (1)), since these can no longer be assumed primitive. This then guarantees the nonvanishing of the polynomials $G^*_1(u),\ldots,G^*_{r-t}(u)$ (\S\,3, 2, (2)); it is a strengthening of condition III. Condition II is retained, since the theorem on absolute irreducibility does not change; naturally I is retained as well.

\medskip\noindent\textbf{2.}
The corollary of \S\,2, 3, which gives the final result, is to be formulated, in accordance with its final form there, as follows.

\emph{If the integer $\alpha$ of $\mathbf{K}$ is divisible by none of the finitely many exceptional prime ideals, then from $\alpha\cdot g(x)$ in $\mathfrak I$ and $g(x)$ in $\mathfrak Z$ it always follows that $g(x)$ lies in $\mathfrak I$.}

\emph{If integers $\lambda_1,\ldots,\lambda_s$ of $\mathbf{K}$ are chosen so that each is divisible by one exceptional prime ideal, but not by its square and not by the others, then products of powers of these $\lambda$ suffice as denominators $\alpha$.}

Let $(\alpha)=\mathfrak p_1^{\varrho_1}\ldots\mathfrak p_g^{\varrho_g}$ be the prime-ideal decomposition of $\alpha$, and let $\mathfrak p_1,\ldots,\mathfrak p_g$ be different from the exceptional prime ideals, so that $\mathfrak{I}_p$ is isomorphic to $\mathfrak{o}_p/\mathfrak{a}_p$ for each of the $\mathfrak p_i$. From the ring of all integers of $\mathbf{K}$ one passes to the quotient ring $\mathfrak R$ defined by $(\alpha)$ by adjoining as denominators all, and only, those integers which are prime to $(\alpha)$, i.e. divisible by none of the prime ideals $\mathfrak p_1,\ldots,\mathfrak p_g$. In $\mathfrak R$ the prime ideals $\mathfrak p_1,\ldots,\mathfrak p_g$ remain prime ideals but become principal; all the others become the unit ideal; the decomposition of $(\alpha)$ remains the same.\textsuperscript{\hyperlink{en-p35-note-11}{11)}} Therefore, on passing to $\mathfrak R$ as coefficient domain, the corollary and its proof are preserved exactly in the form of \S\,2, 3.

That is: if $\alpha \cdot g(x)$ lies in $\mathfrak I$, then it follows that $g(x)=F(f_i(x))$, where the polynomial $F(u)$ has coefficients in $\mathfrak R$. If $\delta$ is a common denominator of these coefficients -- hence $\delta$ is prime to $\alpha$ -- this can also be formulated as follows: from $\alpha\cdot g(x)$ in $\mathfrak I$ it follows that $\delta\cdot g(x)$ lies in $\mathfrak I$ with $\delta$ prime to $\alpha$. Thus $(\delta,\alpha)$ is the unit ideal, and consequently from $\alpha\cdot g(x)$ in $\mathfrak I$ it follows that $g(x)$ lies in $\mathfrak I$. This proves the first assertion of the corollary above.

To prove \NFolio{35}{71}the second assertion, let $\mathfrak R^*$ be the quotient ring in $\mathbf{K}$ defined by the finitely many exceptional prime ideals, and let $\lambda_1,\ldots,\lambda_s$ be basis elements of these prime ideals in $\mathfrak R^*$, which may be taken to be integers. In $\mathfrak R^*$, $\alpha$ becomes, up to a unit of $\mathfrak R^*$, a product of powers of the $\lambda$. Passing back to integers, one therefore obtains $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}$, where $\gamma$ and $\beta$ are divisible by none of the exceptional prime ideals. From $\alpha \cdot g(x)$ in $\mathfrak I$ it follows that $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$, and hence by the first assertion of the corollary also $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$, lies in $\mathfrak I$.

\begin{center}
\rule{4cm}{0.4pt}\\[0.6em]
\textsf{\textbf{Notes.}}
\end{center}

{\small

\hypertarget{en-p35-note-1}{\textsuperscript{1)}} D. Hilbert, \emph{Mathematische Probleme}, Gött. Nachr. 1900, pp. 253--297, Problem 14.

\hypertarget{en-p35-note-2}{\textsuperscript{2)}} E. Hecke, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln, Math. Ann. 74 (1913), pp. 465--510, \S\,2. In Hecke's case the finitely generated integral domain $\mathfrak I$ is generated by three quotients of power series in two variables, between which there is one algebraic relation.

\hypertarget{en-p35-note-3}{\textsuperscript{3)}} Cf. Hilbert, loc. cit., or the more detailed account in E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen, Gött. Nachr. 1919, pp. 138--156, \S\,1, IV.

\hypertarget{en-p35-note-4}{\textsuperscript{4)}} Thus, for example, in the case of the integral projective invariants of a fundamental system of forms it is shown that they can be represented by a full system of invariants in the usual sense, with only finitely many distinct prime numbers in the denominator -- a result which does not follow from the usual method of the $\varOmega$-process. But nothing is asserted about finite generation over the integers itself, which until now is known only in the case of binary fundamental forms. Cf. the note cited under \hyperlink{en-p35-note-3}{3)}.

\hypertarget{en-p35-note-5}{\textsuperscript{5)}} By the ``transcendence degree'' of a system one understands, as is well known, the invariant number of algebraically independent functions on which the system depends algebraically; a system consisting of algebraically independent functions is called irreducible. By the transcendence degree, or dimension, of a prime ideal one understands that of its residue-class field. A prime ideal has no proper prime divisor of the same transcendence degree; cf. for example B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), pp. 183--208.

\hypertarget{en-p35-note-6}{\textsuperscript{6)}} E. Noether, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), pp. 229--261, \S\,7. By elimination theory\textsuperscript{\hyperlink{en-p35-note-star}{*)}} the theorem follows from the simpler theorem that an absolutely irreducible polynomial loses this property only modulo finitely many prime numbers (A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, pp. 279--298, there p. 296. A simpler proof is in E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), pp. 26--33, no. 7.) If $\mathfrak I$ has an integrity basis containing exactly one more function than its transcendence degree -- as in the case considered by Hecke (note \hyperlink{en-p35-note-2}{2}) -- so that $\mathfrak a$ becomes principal, then it is already enough to invoke this simpler theorem, avoiding elimination theory. Everywhere prime ideals of a finite algebraic number field may replace prime numbers. The theorem is evidently also valid when $\mathfrak a$ is the zero ideal.

\hypertarget{en-p35-note-7}{\textsuperscript{7)}} In the original version I had assumed the coefficient domain $\mathrm{P}$ to be a perfect field; I owe to B. L. v. d. Waerden the extension to arbitrary fields, including imperfect ones, by passing from $\mathrm{P}$ to $\varOmega$. That the converse in characteristic $p$ does not hold even for perfect $\mathrm{P}$ is shown by the example $f=x^p$, $df/dx=0$.

\medskip
\hrule width 2.7cm
\smallskip
\noindent\hypertarget{en-p35-note-star}{\textsuperscript{*)}} Since $\mathfrak a$ has coefficients of characteristic zero, the application of elimination theory in \hyperlink{en-p35-note-6}{note 6} is independent of Lemma V of that paper. The proof of that lemma is not correct (everything could vanish identically under the indicated substitution); a correct proof first appears in B. L. v. d. Waerden, \emph{Eine Verallgemeinerung des Bézoutschen Theorems}, Math. Ann. 99 (1928), pp. 497--541, note 37.

A further, readily apparent correction is needed on p. 257 of that paper (Theorem XIV is likewise not used in \S\,7). It is stated there that all elements of $(\mathfrak R)$ arise by specializing the $t_{\mu,\nu}$ in $(x_i)$ to elements of $(\mathfrak R')$; in fact they arise by specialization from a more general linear form
\[
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\cdots(y_n)^{\lambda_n},
\]
whose exponent, however, is the same as that of $(x_i)$.

\leavevmode\NFolio{35}{72}\hypertarget{en-p35-note-8}{\textsuperscript{8)}} For a purely algebraic proof of this functional-determinant theorem in characteristic zero, see B. L. v. d. Waerden, Algebraische Theorie der Differentiation, Nieuw Archief v. Wiskunde (2) 15 (1926), pp. 111--120.\par
\hypertarget{en-p35-note-9}{\textsuperscript{9)}} This additional assumption is satisfied when, as in the case considered by Hecke (note \hyperlink{en-p35-note-2}{2}), analytic functions are involved and $f_1(x),\ldots,f_t(x)$ are analytically independent while $f_{t+1}(x),\ldots,f_r(x)$ depend algebraically on them. The assumption is deliberately stated formally -- as the rank of a functional matrix -- so that it also has a clear sense for formally defined power series. Thus all arguments remain purely formal-algebraic, and theorems about analytic functions are needed only to verify in the special case that the assumption is satisfied.

\hypertarget{en-p35-note-10}{\textsuperscript{10)}} Cf. for example B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), pp. 183--208, \S\,3.

\hypertarget{en-p35-note-11}{\textsuperscript{11)}} Cf. for example H. Grell, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), pp. 524--558, \S\,2, 1.

}

\SummaryStart
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup
\begin{center}
{\Large\bfseries On Maximal Domains of Integral Functions.}\par
\vspace{0.7em}
{\bfseries Emmy Noether (Göttingen).}\par
\vspace{0.5em}
\emph{(Abstract.)}
\end{center}

Every integral domain (ring without zero divisors) $\mathfrak I$ determines a certain maximal domain $\mathfrak M(\mathfrak I)$ of the same type, consisting of all functions $g(x)$ for which there exists at least one $a\ne0$ such that $a\cdot g(x)$ is contained in $\mathfrak I$.

This paper investigates the ``denominators'' $a$ of this maximal domain $\mathfrak M(\mathfrak I)$ under the assumption that $\mathfrak I$ is finitely generated. It proves that the $a$ can always be chosen so that, taken altogether, only finitely many prime numbers occur as factors. When the $g(x)$ are power series or quotients of such series, it is additionally assumed that the functions $f_1(x),\ldots,f_r(x)$ defining $\mathfrak I$ can be connected with one another only by algebraic relations.

The proof is based on reducing the problem to certain questions in the general theory of ideals. This reduction is effected by regarding the occurrence of the factor $p$ in the denominator $a$ as a relation modulo $p$ between the functions $f_i$.

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{Ideal Differentiation and the Different}\NFolio{36}{17}
\section*{36. Ideal Differentiation and the Different}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930), p. 17}
\end{center}

2. E. Noether, Göttingen: Ideal differentiation and the different.

It is shown how the \protect\Example{9}different of an algebraic number field can be regarded as the \emph{differential quotient} of a defining \emph{ideal}. That this definition agrees with the usual one follows from structural theorems which are interesting in themselves and which, in an analogous sense, constitute a generalization of the Lagrange interpolation formula.

A detailed account is to appear in the \emph{Mathematische Annalen}.

\clearpage\endgroup
\begingroup\EnterLanguage{zh}
\pagestyle{empty}\bookmark[dest=\Pre zh-list,level=0]{简体中文}
\Drop{zh-list}{1}{目录}
\Banner{由人工智能翻译}{目录 1--11}
\LHead
\LRow{1}{1907}{关于三元四次型的型系统的构造}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{2}{1908}{关于三元四次型的型系统的构造}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{3}{1910}{关于 \(n\) 个变量的型的不变量理论}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{4}{1911}{关于 \(n\) 个变量的型的不变量理论}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{5}{1913}{有理函数域}{Rationale Funktionenkörper}
\LRow{6}{1915}{有理函数的域与系统}{Körper und Systeme rationaler Funktionen}
\LRow{7}{1916}{有限群的不变量的有限性定理}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}
\LRow{8}{1916}{关于任意多个基本型的系统的不变量的整有理表示}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}
\LRow{9}{1916}{由整超越数构成的最一般的领域}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}
\LRow{10}{1916}{同构映射的函数方程}{Die Funktionalgleichungen der isomorphen Abbildung}
\LRow{11}{1918}{具有给定群的方程}{Gleichungen mit vorgeschriebener Gruppe}
\clearpage
\Banner{由人工智能翻译}{目录 12--23}
\LHead
\LRow{12}{1918}{任意微分表达式的不变量}{Invarianten beliebiger Differentialausdrücke}
\LRow{13}{1918}{不变变分问题}{Invariante Variationsprobleme}
\LRow{14}{1919}{单变量代数函数的算术理论及其与其他理论和数域理论的关系}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}
\LRow{15}{1919}{二元型的整系数不变量系统的有限性}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}
\LRow{16}{1920}{关于型的理论中的级数展开}{Zur Reihenentwicklung in der Formentheorie}
\LRow{18}{1921}{关于在战争中阵亡的 K. Hentzelt 的一篇消去理论论文}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}
\LRow{19}{1921}{环领域中的理想论}{Idealtheorie in Ringbereichen}
\LRow{20}{1922}{绝对不可约性的一个代数判据}{Ein algebraisches Kriterium für absolute Irreduzibilität}
\LRow{21}{1922}{形式变分法与微分不变量}{Formale Variationsrechnung und Differentialinvarianten}
\LRow{22}{1923}{关于多项式理想与结式的理论}{Bearbeitung von K. Hentzelt \(\dagger\): Zur Theorie der Polynomideale und Resultanten}
\LRow{23}{1923}{代数不变量与微分不变量}{Algebraische und Differentialinvarianten}
\clearpage
\Banner{由人工智能翻译}{目录 24--36}
\LHead
\LRow{24}{1923}{消去理论与一般理想论}{Eliminationstheorie und allgemeine Idealtheorie}
\LRow{25}{1924}{消去理论与理想论}{Eliminationstheorie und Idealtheorie}
\LRow{26}{1924}{代数数域中理想论的抽象构造}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}
\LRow{27}{1925}{理想论中的 Hilbert 数}{Hilbertsche Anzahlen in der Idealtheorie}
\LRow{28}{1925}{群特征标与理想论}{Gruppencharaktere und Idealtheorie}
\LRow{29}{1926}{特征为 \(p\) 的有限线性群的不变量的有限性定理}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik \(p\)}
\LRow{30}{1927}{代数数域与代数函数域中理想论的抽象构造}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}
\LRow{31}{1927}{代数数域或代数函数域的阶的判别式定理}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}
\LRow{33}{1930}{算术观点下的超复量与表示论}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}
\LRow{35}{1929}{关于由整系数函数构成的极大领域}{Über Maximalbereiche aus ganzzahligen Funktionen}
\LRow{36}{1930}{理想的微分与共轭差积}{Idealdifferentiation und Differente}
\clearpage

\pagestyle{reading}
\setcounter{footnote}{0}\ReaderLanguage{zh}
\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\providecommand{\srcdisplay}[2]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2$}\par\smallskip}
\providecommand{\srcdisplaytwo}[3]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2\qquad #3$}\par\smallskip}
\providecommand{\srcdisplayblock}[2]{\par\smallskip\noindent
  \begin{minipage}[c]{3.2em}\raggedright #1\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.2em\relax}\centering
    \(\displaystyle\begin{aligned}#2\end{aligned}\)\end{minipage}\par\smallskip}
\makeatother
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\makeatletter
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\rcdots}{\,\cdots\,}
\providecommand{\srcfn}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnote{#2}\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfnmark}[1]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotemark\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfntext}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotetext{#2}\endgroup}
\makeatother
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\srcnumdisplay}[3][3.4em]{\par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}\begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\srcspaced}[1]{\leavevmode{\lsstyle\hyphenchar\font=-1 #1}}\providecommand{\srcspacedit}[1]{\leavevmode{\itshape\lsstyle\hyphenchar\font=-1 #1}}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mRprime}{\mathfrak{R}'}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\texorpdfstring}[2]{#1}

\PaperStart{1}{1907}{关于三元四次型的型系统的构造}\NFolio{1}{176}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\begin{center}
{\Large\bfseries 1. 关于三元四次型的型系统的构造}\par
\vspace{1.2em}
埃米·诺特\par
\vspace{0.8em}
（作者博士论文的摘录。）\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907)，第 176--179 页
\end{center}

关于三元四次型的型系统，Gordan、Maisano 和 Pascal 的若干工作\srcfn{1)}{P. Gordan, “Über das volle Formensystem der ternären biquadratischen Form” $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen, 第 XVII 卷, 第 217--233 页, 1880); G. Maisano, 1. “Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado” (Giorn. di Battaglini XIX). 2. “Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria” (Rend. Circ. Mat. di Palermo I, 1887); E. Pascal, “Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori” (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli, 1905).} 已有所论述。Gordan 在与他为二元领域中的型系统所给出的原则相类似的原则基础上，对特殊自同构型 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ 建立了由 54 个构成式组成的完全型系统。

在 Maisano \protect\Example{24}的工作中，对于一般四次型，直到第五阶\srcfn{2)}{这里“阶”应理解为相对于系数的维数，而“次数”应理解为相对于变量的维数。}（含第五阶）的型都已列出，并且还列出了若干较高阶的不变量、协变式和逆变式；所用方法是 Gordan 在 Math. Annalen 第 I 卷中处理三元三次型时采用的方法。Pascal \NFolio{1}{177}利用 Maisano 的结果，主要研究四次型分解为因子的问题\srcfn{1)}{在第二篇短札中，Maisano 试图证明三个 6 阶且 6 次的协变式之间存在线性依赖。与这个尚不完全的证明相反，Pascal 认为他已经证明了这三个 6 阶协变式的线性无关性，也证明了三个 9 阶不变量的线性无关性。然而，三个协变式之间以及三个不变量之间事实上各存在一条线性关系，这一点是在我的计算过程中显现出来的；用 Pascal 的记号，显式公式为 \[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta.
\] \[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}。

\emph{我的研究目标，是为一般三元四次型建立型系统；首先只给出主要基础，并建立所谓的“相对完备系统”}\srcfn{2)}{关于这一名称，参见 Gordan--Kerschensteiner, Vorlesungen über Invariantentheorie, 第 II 卷, 第 227 页.}\emph{。}

三元型的系统构造的基本思想与二元领域中的思想相同。从第一个相对完备系统------即从二元情形继承而来的型所构成的系统------出发，按照某一确定规律，过渡到模越来越高的系统，直到某一个模的系统------以该模作为基型------成为有限并且已知，或者直到某个模可以化归为以不变量为因子的型。通过把相对完备系统同该模的系统作转积，在第一种情形中得到绝对完备系统，而在第二种情形中，相对完备系统与绝对完备系统相同。由于 Hilbert 一般性地证明了型系统的有限性，这一过程必然会终止。

在我们的情形中，第一个相对完备系统的模 $(abc)$ 可以归结为下列两个模 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{与}\quad \nu=(abu)^4;
\] 由此很容易得到模 $\nu$ 的相对完备系统。现在我们选取以下型作为模的序列：\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\] \[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots
\] 并且把在模 $s$ 的相对完备系统的构造中出现的两个二次型 $u_\varrho^2$ 和 $t_x^2$ 作为进一步的模加入。随后可以证明，跟在 $s$ 后面的模 $(ss'u)^4$ 可化归为模 $(\varrho,t)$。但两个二次型的联合系统是有限且已知的，所以这样就达到了上面所说的终点。模 $(\varrho,t)$ 的相对完备系统给出 331 个构成式。---

我还要补充说明所用方法的若干细节。

生成型的基本过程，即\emph{缩并过程}，在三元领域中可以如下定义：

若在一个符号乘积 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\] 中对因子对作如下替换：\[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{或}\ s_xu_\tau & t_xu_\tau\ \text{或}\ t_xu_\sigma\\[0.45em]
\text{分别代之以} & (stu) & (\sigma\tau x) & s_\sigma\ \text{或}\ s_\tau & t_\tau\ \text{或}\ t_\sigma\\[0.45em]
\text{缩并} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\] 则由此产生的型就是从原来的型经缩并而得到的\srcfn{1)}{Gordan, Math. Annalen, 第 XVII 卷, 第 219 页.}。

这里还总可以令 $s_\sigma=0;\ t_\tau=0$。关于各个缩并之间的关系，有如下定理：

\emph{缩并 I 和 II 是基本缩并；缩并 III 和 IV 可以由它们组合而成，且与组合的次序无关。换言之：要形成由一个给定表达式经缩并所产生的全部型，只需施行缩并 I 和 II}\srcfn{2)}{当 $n$ 与 $\mu$，或相应地 $m$ 与 $\nu$ 同时为零时，该定理有一个例外；此时“型列”化为对角项。}。

所谓“型列”，是指一个初始型以及所有由它通过对自身缩并而产生的型。由上面的定理，一个型列 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ 可以排列成一个矩形图式。在前进时，可以得到：
\begin{enumerate}
\item \NFolio{1}{179}向右移一列，得到所有由相邻的型经缩并 I 产生的型；
\item 向下移一行，得到所有由上方的型经缩并 II 产生的型；因而得到所有由缩并产生的型。
\end{enumerate}

在这些前提下，关于化简子的定理可以用最一般的形式，并在定义
\begin{center}
“化简子是一个可化简型列”
\end{center}
之下，表述如下：

\begin{center}
\emph{若一个型列的初始型之所以可化简，是因为它的某一项由与一个化简子的缩并而来，并且该型列的终型也是由这一同一项经缩并而产生的，则整个型列可化简。}
\end{center}

还应提到以下进一步的化简方法：
\begin{enumerate}
\item 所谓“双重化简”，即以两种方式化简同一个型，以获得较高型之间的关系；
\item “同可分解型作缩并”，它部分地具有借助化简子进行化简的特征，部分地具有“双重化简”的特征。
\end{enumerate}

\PaperStart{2}{1908}{关于三元四次型的型系统的构造}\NFolio{2}{23}
\setcounter{footnote}{0}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}
\providecommand{\qtext}[1]{\glqq #1\grqq{}}
\begin{center}
{\Large\bfseries 2. 关于三元四次型的型系统的构造\srcfn{*)}{引言和第一章的一小段摘录曾刊于“Sitzungsber. der phys.-med. Sozietät Erlangen 1907”，第 176 至 179 页。}}\par
\vspace{0.8em}
\emph{埃米·诺特}小姐（埃尔朗根）\par
\vspace{1.2em}
Journal f. d. reine u. angew. Math. 134 (1908)，第 23--90 页及两张表
\end{center}

\vspace{3em}

\begin{center}
\textbf{引言。}
\end{center}

\emph{Gordan}、\emph{Maisano} \protect\Example{102}和 \emph{Pascal} 的著作均研究了三元四次型的型系统\srcfn{**)}{\emph{P. Gordan}, Über das volle Formensystem der ternären biquadratischen Form \[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\] （Math. Annalen，第 XVII 卷（1880），第 217--233 页）。\emph{G. Maisano}，1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}。（Giorn. di Battaglini XIX。） 2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}。（Rend. Circ. Mat. di Palermo I, 1887。） \emph{E. Pascal}，\emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}。（Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905。）}。\emph{Gordan}先生以他为二元领域的型系统所提出的类似原则为基础，为特殊的自同构型 \protect\Example{27}\(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\) 建立了由 54 个构成式组成的完全型系统。

\emph{Maisano}先生依照\emph{Gordan}先生在 Math. Annalen 第 I 卷中用于三元三次型的方法，列出了一般四次型直至并包括第 \protect\Example{71}5 \protect\Example{60}\protect\Example{61}\protect\Example{51}阶\srcfn{***)}{\protect\Example{36}下文所谓“阶”是指关于系数的次数，所谓“次数”则指关于变量的次数。} 的各型，以及若干较高阶的不变量、协变式和逆变式。\emph{Pascal}先生利用\emph{Maisano}的结果，主要研究四次型分解为因子的问题\srcfn{*)}{在第二篇短札中，\emph{Maisano}先生试图证明三个 6 阶、6 次协变式之间存在线性相关。与这一尚不完备的证明相反，\emph{Pascal}先生认为自己已经证明这三个 6 阶协变式线性无关，也证明三个 9 阶不变量线性无关。然而，这三个协变式之间以及三个不变量之间事实上分别存在一条线性关系；本文公式 (13)、§\,11 以及公式 (22)、§\,17 注中明确给出了这些关系。据\emph{Pascal}先生来函说明，这一矛盾源于他论文第 46 页逆变式 $p$（本文记作 $\varrho$）的表达式中有一个数值错误。}。

\protect\Example{88}\emph{以下研究的目标是建立一般三元四次型的型系统；本文只给出主要基础，并建立一个所谓的“相对完备系统”}\srcfn{**)}{术语参见 §\,3a。}\emph{。}

\NFolio{2}{24}本文与\emph{Gordan}的工作紧密相承；不过，他在那里仅以十分概括的方式给出的原则，尚须逐项具体展开。借助一个关于各缩并之间联系的定理，并引入“型列”（§\,1），我们对化简定理作出严格表述并加以补全（§\,3）；而特殊级数展开的递归构造（§\,2）则提供了实际实施化简的计算手段。

\protect\Example{2}\protect\Example{104}\protect\Example{65}三元型系统构造的基本思想与二元领域中的相同。从第一个相对完备系统------即从二元情形承袭而来的各型所成的系统------出发，按照确定的规律得到模越来越高的系统，直至某个模的系统------把该模当作基型------成为有限且已知的系统，或者直至某个模可以化简为以不变量为因子的型。在第一种情形中，将这个相对完备系统与该模的系统作转积，便得到绝对完备系统；在第二种情形中，相对完备系统与绝对完备系统相同。由于\emph{Hilbert}先生已经一般地证明了型系统的有限性，这一过程必然终止。

在我们的情形中，第一个相对完备系统（§\,4）的模 $(abc)$ 被化归为模 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{与}\quad \nu=(abu)^4
\] （§\,5），继而求得模 $\nu$ \NFolio{2}{25}下的相对完备系统（§\,6）。对于一般四次型，这些结果已经见于\emph{Gordan}的工作；不过，我们的推导方式更容易推广到次数更高的型。

现在我们选取下列各型作为模的序列（§\,7）：\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

在构造模 $s$ 下的相对完备系统时，把系统中出现的两个二次型 $u_\varrho^2$ 和 $t_x^2$ 添作模（§\,9 和 10），因而构造模 $(s,\varrho,t)$ 下的相对完备系统；随后证明（§\,17），模 $(ss'u)^4$ 可以化简为模 $\varrho$ 和 $t$。由此，再高一级的系统转化为模 $(\varrho,t)$ \protect\Example{94}下的相对完备系统。可是，两个二次型的联合系统是有限且已知的，在一般情形下由 20 个构成式组成\srcfn{*)}{参见 \emph{Clebsch--Lindemann}，Vorlesungen über Geometrie（第 I 卷，第 288 页及以下）：两个同步型的系统。\emph{Gordan}，Über Büschel von Kegelschnitten（Math. Ann. 第 XIX 卷，第 530 页）：两个逆步型的系统。}，所以随着模 $(\varrho,t)$ 下相对完备系统的建立，便达到了上述终点。为构造绝对完备系统而将此系统与 $(\varrho,t)$ 的系统作转积，则留待以后完成。

模 $(\varrho,t)$ 下的相对完备系统共得到 331 个构成式；附表按它们关于变量 $x$ 和 $u$ 的次数排列。

最后再列出所引入的符号：\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第一章。 \quad 关于三元型的一般定理。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 1.}\quad \emph{缩并过程。型列。}
\end{center}\nopagebreak[4]

\protect\Example{23}生成型的基本过程是\emph{缩并过程}，在三元领域中可定义如下。给定一个符号乘积：\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\] \NFolio{2}{26}若将各因子对 \[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{或}\ s_xu_\tau
\qquad t_xu_\tau\ \text{或}\ t_xu_\sigma
\] 分别替换为 \[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{或}\ s_\tau
\qquad t_\tau\ \text{或}\ t_\sigma,
\] 即缩并 \[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\] 则所得各型便由原式经缩并产生\srcfn{*)}{\emph{Gordan}，Math. Annalen 第 XVII 卷，第 219 页。}。

这里，表达式 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ 既可以理解为两个型 $S\cdot T$ 的实际乘积，也可以理解为一个具有若干符号列的单一型：\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\] 在第一种情形中，我们称之为型 $S$ 与 $T$ 的缩并；在第二种情形中，则称为“型 $\Lambda$ 的自缩并”。为简便起见，下文总假设（后文考察的所有型事实上均如此） \srcnumdisplay{(a)}{\begin{gathered}
s_\sigma^\lambda=0,\\
t_\tau^\varkappa=0
\end{gathered}} 对于任意非零的 $\lambda$ 和 $\varkappa$ 都成立，并且与任意其他缩并相结合时也成立。这表示型 $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ 是所谓的“正规型”，即无论按变量 $x$ 和 $u$，还是按变量 $y$ 和 $v$ 施行 $\Omega$ 过程，它都消失。

因此，条件 (a) 并不构成限制，而总能达到\srcfn{*)}{参见 \emph{Gordan}，Math. Annalen 第 V 卷，第 104 页。}。

\NFolio{2}{27}关于各个缩并之间的联系，有如下定理：

\emph{定理 I。缩并 I 和 II 是基本缩并；缩并 III 和 IV 可以由它们复合而成，且与复合的先后次序无关。换言之：要构造由一个给定表达式经缩并所产生的全部型，只须施行缩并 I 和 II。}

\textbf{证明：}由恒等式定理以及矩阵的乘积定理，并考虑 (a)，可得：\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\] \[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\] \[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\] 因此，复合缩并 I 和 II 即产生缩并 III 和 IV；无论将缩并 II 施于缩并 I 所得的因子 $(stu)u_\sigma u_\tau$，还是将缩并 I 施于缩并 II 所得的因子 $(\sigma\tau x)s_xt_x$，结论都相同。

\protect\Example{26}我们把一个初始型连同由它作自缩并所得的全部型定义为一个\emph{型列}\srcfn{**)}{参见 \emph{Clebsch}，Über eine Fundamentalaufgabe der Invariantentheorie（Abh. der Gött. Ges. d. Wiss.，第 XVII 卷）：§\,17 以及 §\,18 末尾。这里的“型列”与该文所引入的“真正化简的等价系统”不同，其区别在于按较高型排序的原则。}，并用初始型来表示该型列。这里，任何含有更多自缩并的型都称为“较高型”；而在地位相同的缩并 $s_\tau$ 与 $t_\sigma$ 之间，必须规定其中一个为较高者。由型列的构造律可得：

1) 型列中的每一个型都关于初始型的符号呈线性。

2) 对于各有两列逆步符号的初始型，型列唯一确定；对于符号列更多的初始型，则须在由恒等式定理联系起来的各缩并中指定某些特殊缩并，才能使其唯一规范化。

由定理 I，型列 \NFolio{2}{28}$s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$（$m>n;\ \mu>\nu$）可按如下矩形图式排列：
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{此处以及下文类似之处，标有\noethpIIrosette{} 的下部应接到图式右上方同样标记的位置。}

在这里，若

1) 向右前进一列，便得到由相邻各型经缩并 I 所产生的全部型；

2) 向下前进一行，便得到由上方各型经缩并 II 所产生的全部型；

从而得到经缩并产生的全部型。

总型列中的任意一个型 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ 或 $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$，都构成一个新型列的开端；这个新型列由矩形图式中以 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ 或 $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ 为左上角、并含有因子 $t_\sigma^\varkappa s_\tau^\lambda$ 的所有型组成。

补充说明。定理 I 在数 $n$ 和 $\mu$（相应地，$m$ 和 $\nu$）等于零时有一个例外：这时缩并 I、II 和 IV 不再存在，而缩并 III（相应地，IV）仍然存在。在这种情形中，我们把图式的对角项称为型列：\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{或相应地}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\] \NFolio{2}{29}与缩并 I 和 II 的缺失相一致，在这种情形中，按型列极式所作的级数展开总是退化为初始项；但关于化简子的各定理仍然成立。

\begin{center}
\textbf{§ 2.}\quad \emph{按型列极式所作的级数展开}\srcfn{*)}{参见 Study，Methoden zur Theorie der ternären Formen（Teubner 1889）II，§\,7。与该书的推导不同，我们的推导给出了快速计算数值系数 $C_{pr\varrho}$ 的方法。Clebsch--Study 展开经特殊化 a)、a') 后将写成：\[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\] 因此，当已知所有含因子 $u_x$ 的项都应略去时，它不容许我们的展开在计算过程中就已出现的那种简化。}。
\end{center}

对于含 $n$ 个变量的型，已有两类级数展开被明确写出\srcfn{**)}{参见 Gordan，Über Kombinanten，§\,2 和 5（Math. Ann. 第 V 卷）。}：

1) 对于各有一列逆步变量的型 $s_x^m u_\tau^\nu$，有一个按 $u_x$ 的幂递进的级数，其系数为“正规型”；

2) 对于有两列同步变量的型 $s_x^m t_x^{n-\lambda}t_y^\lambda$，有一个按基本协变式的极式（即型列 \protect\Example{74}$s_x^m t_x^n$ 的极式）所作的展开；在三元情形下，它写作：\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
 {\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

我们把这两类展开结合起来：对于各有两列逆步变量的型 \[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
\] 建立按 $u_x$ \NFolio{2}{30}的幂所作的展开，其系数是型列 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ 关于变量 $x$ 和 $u$ 的复合极式。

只须对各有两列逆步符号（相应地，变量）的情形建立级数，因为每次把两列符号（变量）合并成一个新的单列，就可将符号列（变量列）更多的型化归到这种情形。

为了使型列的所有型都只含各两列符号或变量，我们作如下特殊化：\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\] 并对特殊化 a)、a') 进行展开。

直接转用展开 I，可得到型 $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$ 的复合极式；而对于型 $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$，所得各项不再是复合极式，对它们求值需要不断引入新的辅助变量，并在最后才令这些变量相等，这会使计算变得不必要地复杂。

因此，我们采用一条间接途径：把型列所有型的复合极式，即表达式 \[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa}
\] 用这些极式的初始项表示，再将所得递归方程组反演，从而得到所求的按极式展开。

根据转移原理，对于一个型的 $\lambda$ 阶极式 $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$（$\lambda\le n$），有如下展开\srcfn{*)}{Gordan，Die Resultante binärer Formen（第 I 章，§\,5）。Rend. Circ. Mat. di Palermo XXII. 1906。}（当 $\lambda>n$ 时，可通过展开 $[s_y^m t_y^n]_{x^{m+n-\lambda}}$ 化归到前一种情形）：\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\] 相应地，对于 $\varkappa$ 阶极式 $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$，有 \[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

相乘并引入特殊化 a) 和 a')，得到 \[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\] 由此按 $u_x$ 的幂展开，单列出首项（$\sum'_{r,\varrho}$ 表示略去 $r=0$、$\varrho=0$ 的项），并考虑第 26 页的 (a)，得到 \[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\] 其中 \[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\text{当 }\lambda\le n,\\
\varkappa\le\nu\text{ 时}.
\end{array}
\] 对于数 \[\lambda,n;\varkappa,\nu.\] 的其余组合，情形相应。因此，表达式 \[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\] 被化归为一个复合极式；再应用恒等式 \[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\] 还可化为一组构造方式相同、但对应型列中较高型的表达式。

反复迭代便得到展开：\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\] \NFolio{2}{32}数值系数 $C_{pr\varrho}$ 可由迭代 (II.) 所得方程组的系数 $c_{r\varrho}$、$c'_{r\varrho}$ 唯一地递归算出（参见第 42 页的例子）。其余特殊化给出类似的展开。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 3.}\quad \emph{化简定理。}
\end{center}\nopagebreak[4]

现在把关于型和型系统化简的已知定理同第 1、2 节联系起来；为此需要若干取自二元型理论的定义。

a) 对于预先给定的一列型，如果一个型系统具有如下性质，我们就称它为\emph{模该列型的相对完备系统}：由这些型的任意乘积经缩并所得的一切构成式，都能表示为系统中各型的整有理函数，至多相差一个加性项，而该加性项由系统型与模的系统作缩并而产生\srcfn{*)}{Gordan--Kerschensteiner，Vorlesungen über Invariantentheorie，第 II 卷，第 227 页。}。

b) 如果一个型能够用以不变量为因子的型或“较高型”表示，我们就称它\emph{可化简}；这里所谓较高型，是指它所属总型列中的较高型，或是在模的符号中含有较高阶的型。

现在，关于化简子\srcfn{**)}{Gordan，Math. Annalen 第 XVII 卷，第 222 页。} 的定理可以用最一般的形式表述如下：

\protect\Example{87}\protect\Example{86}\textbf{定义：}\emph{化简子是一个可化简型列。}

\textbf{定理 II。}\emph{设一个型列的初始型之所以可化简，是由于它的某一项由与一个化简子作缩并而产生（即含有一个化简子作为因子），并且该型列的终型也正由这一项经缩并产生，则整个型列可化简}\srcfn{*)}{定理 II 所带来的简化可由下例说明：对于特殊型 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$，$a_\nu^2a_x^2u_\nu^2$ 是化简子。因此，由定理 II 可得型列 \[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\] 的化简，因为 $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ 是由项 $a_\nu^2(abu)$ 经缩并产生的。反之，在 Gordan 前引文第 231 页中，各型 \[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\] 则是逐一化简的。}。

\textbf{证明：}该型列由初始项作自缩并而生，也就是说，一方面由与化简子作较高缩并而生，另一方面由化简子的自缩并而生。在两种情形中，由 §\,2，型列的所有型都可表示为化简子型列上的极式（转积）。

\NFolio{2}{33}由初始型推及整个型列的结论，对其余化简方法不再成立。这些方法是：

1) 所谓\emph{“双重化简”}。

所谓双重化简，是把一个含有两个彼此独立的化简子作为因子的表达式用两种方式化简，由此得到被化简至的那些较高型之间的关系。

系统地应用“双重化简”，一方面必定得到全部关系\srcfn{**)}{例如，通过“双重化简”得到型 $a_\eta^3$（§\,10）的化简；它是 Maisano 系统中唯一多余列入的型。此外，还得到引言注中所述三个协变式之间以及三个不变量之间的关系。}；另一方面，如果将“双重化简”用于不同表达式时不再产生新关系，就既得到判别较高型独立性的准则，也得到对计算的检验。

2) \emph{与可分解型作缩并。}

这里所谓“可分解型”------较通常概念略作推广------是指能够用次数较低的型的乘积以及“较高”型表示的型。型的乘积经一次缩并仍化为乘积；同样，在特殊化 a') 和 \NFolio{2}{34}b')（§\,2）中，\emph{非线性}型的乘积经二次缩并后，依据乘积定理也化为乘积：\[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\] 因此，可分解型的一阶极式（转积）以及某些二阶极式仍是可分解型。于是有：

在一个可分解型上的一次（二次）转积中，由与该可分解型作一次（二次）缩并所产生的一个\emph{项}，本身也是可分解型：

a) 如果可分解型的型列中紧接着的较高型分解或变为可化简，或者在一次缩并时出现特殊化 $y=\widehat{uv}$ 或 $v=\widehat{xy}$；

b) 如果其余的一次缩并导向较高型（参见 §\,12，B. $H_k$ 和 $H_k(k\eta x)$）。

这样的转积项也可能分解：

c) 如果其余的一次缩并导向较低型，而这些较低型又独立于同可分解型的缩并而分解，即可以用乘积和待化简的型表示；不过，每次都必须先通过计算确认有关项的数值系数并不恒等于零。这不过是较低型的“双重化简”（参见 §\,23，C. $H_\vartheta(\theta H u)(\theta s u)$）。

与函数行列式所作的一切一次缩并都会产生可分解型\srcfn{*)}{参见 Gordan 前引文 §\,3。}，某些较高缩并也会产生可分解型。有 \[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\] \[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\] 对于下列对偶型，也有类似公式：\[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{与}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\]

\NFolio{2}{35}根据本节各定理，为列出由 $S$ 与 $T$ 缩并产生的全部不可化简型，可得如下规则：

从最低的缩并开始，沿任意一条事先确定的路径（例如逐行或关于对角项对称）构造型列 $ST$，直至遇到一个以化简子为因子的型。只要终型满足定理 II 所列的条件，就应略去由这个型确定的型列。剔除所有可化简型列以后，再应用双重化简，除去其余所有可化简型以及所有可分解型。总型列中被彼此独立的可化简型列双重覆盖的位置，会引起较高型的化简（参见 §\,11，D）。

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第二章。 \quad 相对完备的基本系统。}

\textbf{§ 4.}\quad\emph{第一个相对完备系统。}
\end{center}\nopagebreak[4]

下文除第一个定理以外，只讨论四次型。不过，只要适当选择各模，§§\,5 和 6 的结果就很容易推广到次数更高的型，正如它们也适用于三次型一样\srcfn{*)}{对于三次型，相应的、以类似方式导出的公式为：\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\] \[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3.
\end{gathered}
\] \[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\] \[ a_s^2a_xu_s=\frac13a_s^3\cdot u_x=\frac13S\cdot u_x. \tag{2.} \] \[ \left. \begin{aligned} (a\Delta u)^2&=a_s-\frac{S}{6}u_x^2,\\ (a\Delta u)^3&=0. \end{aligned} \right\} \tag{3.} \] \[ \left. \begin{aligned} \theta(s)=(ss_1x)^2&=2a_t+\frac13S\cdot\theta-\frac13Tu_x^2,\\ \theta(t)=(tt_1x)^2&=-\frac13S\cdot a_t+\frac23T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T. \end{aligned} \right\} \tag{4.} \] 模的序列：$(abc)$；$\Delta$；$s$；$t$（模 $t$ 的系统只由一个型 $t$ 组成）。}。

根据下列已知定理，可以得到任意次数型的第一个相对完备系统：

\noindent\NFolio{2}{36}\textbf{定理 III。} \emph{从二元领域承袭而来的型，即根据 Clebsch 转移原理、由相应二元型的系统型经添边所得的那些型，构成模 $(abc)$ 下的一个相对完备系统。}

\noindent\textbf{证明：} 设一个二元关系表明各型 $Q'_1,\ldots Q'_n$ 构成某个二元基型的完全系统：\[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\] \srcfntext{*)}{Gordan--Kerschensteiner，前引文，第 134 页。} 经添边后，它对应于三元关系：\[
Q-F(Q_i)=\sum_\lambda u_x\cdot(abc)\varphi_\lambda .
\] 而这正是模 $(abc)$ 下相对完备系统的定义方程。对于四次型，承袭而来的型的系统由下列各型组成：\[
\begin{gathered}
f=a_x^4;\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,
\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\] 其中前四个型构成模 $((abc),\nu)$ 下的相对完备系统。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 5.}\quad\emph{把模 $(abc)$ 化归为模 $\Delta$ 和 $\nu$。}
\end{center}\nopagebreak[4]

仅由一个括号因子给出的模 $(abc)$，按照定义（§\,3，a）应化归为系统中的型。换言之：型列 $(abc)$ 必须唯一规范化（参见 §\,1）。

我们将证明，下列各型：\[
\Delta=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\] 作为模已经足够，也就是说，各型 \[
\begin{gathered}
\Delta=(abc)^2a_x^2b_x^2c_x^2,
\qquad a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,
\qquad i=a_\nu^4=(abc)^4
\end{gathered}
\] 确定了型列 $(abc)$。在型列 \NFolio{2}{37}$a_\nu$ 中，根据恒等式 \[
a_\nu^3=(abc)^3a_x(bcu)=\frac13u_x\cdot(abc)^4=\frac13i\cdot u_x.
\] 不存在型 $a_\nu^3$。

为了把一个模化归为较高的模，按定义，我们必须把与前一模所作的最一般缩并，或者把一切需要考虑的特殊缩并，化归为与较高模所作的缩并。

在我们的情形中，最一般的缩并产生于表达式：\[
(abc)a_x^3b_y^3c_z^3,
\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\] （从三次型承袭而来），\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\] （从二次型承袭而来），以及这些表达式的极化。

为了用 $\Delta$ 的极式和型列 $a_\nu$ 的极式（或者说它们的初始项）计算这些表达式，我们同 §\,2 一样采用间接途径。将各极式项 \[
(abc)^2a_x^2b_y^2c_z^2,
\qquad
 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{等等}
\] 展开为含符号因子 $(abc)$ \NFolio{2}{38}的表达式的线性组合；将所得方程组反演，便得到所求关系，以及按变量的不同组合所取各极式之间的一个关系。求值时使用行列式的恒等式定理和乘积定理。

对于 $(abc)a_x^3b_y^3c_z^3$，方程组如下：
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)-\frac12\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3a_\nu(\nu yz)^3a_x^3-\frac32\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)+\frac16i\cdot(xyz)^3
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$ 表示把变量作循环置换后由初始项产生的三项之和。各方程对和式的每一项也分别成立。}

由此，对于 $(abc)a_x^3b_y^3c_z^3$，并经类似计算对于 $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$、$(abc)a_xb_yc_za_x^2b_x^2c_x^2$，可得：\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)
+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3\\
&\quad-\frac16a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

这样，我们得到一个模 $(\Delta,\nu)$ 下的相对完备系统，它由四个型 $f,\theta,K,j$ 组成。

由此可知，$f$ 与 $\theta$ 的所有并非承袭自二元领域的转积，以及在二元情形中可化简为 $(ab)^4$ 的转积 $(a\theta u)^2$，都可以用符号 $\Delta$ 和 $\nu$ 表示。

\NFolio{2}{39}对于 $a_\vartheta(a\theta u)^2$、$a_\vartheta^2(a\theta u)^2$、$(a\theta u)^2$，通过将展开 IV 特殊化，或者更简便地直接计算（交换符号），我们由如下设式得到下文所用的基本化简公式：\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\] 对于 $(a\theta u)^2$\srcfn{*)}{Gordan--Kerschensteiner，前引文，第 92 页。}：\[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

再添上同样由模 $(abc)$ 的化简得到的公式：\[
\begin{array}{r@{\qquad}l}
(2.) & a_\nu^3a_xu_\nu=\frac13i\cdot u_x.
\end{array}
\]

\emph{除关于可分解型的关系外，后来所有化简公式均由公式 (1.)、(2.) 以及对基型 $\nu$ 类似构造的公式经极化导出。}由公式 (1.) 可见：

下列型列分别导向：\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\text{导向}& \text{仅含符号 }\nu,\\[0.2em]
a_\vartheta &\text{导向}& \text{符号 }\Delta\text{ 与 }\nu,\\[0.2em]
(a\theta u)^2 &\text{导向}& \text{符号 }j,\Delta\text{ 与 }\nu,\\[0.2em]
(a\theta u)^2\text{（缩并 I 时）} &\text{导向}& \text{符号 }j\text{ 与 }\nu,\\[0.2em]
(a\theta u)^2\text{（缩并 II 时）} &\text{导向}& \text{符号 }\Delta\text{ 与 }\nu.
\end{array}
\]

因此可以作如下替换：
\begingroup
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\begin{enumerate}
\item 模 $(\Delta,\nu)$：将与 $j$ 所作的缩并替换为与 $(a\theta u)^2$ 或 $(a\theta u)^3$ 所作的相应缩并；
\item \NFolio{2}{40}模 $(\nu)$：将与 $\Delta$ 所作的缩并替换为与 $a_\vartheta$ 或 $a_\vartheta(a\theta u)$ 所作的相应缩并，或者替换为与 $(a\theta u)^2$ 所作的特殊缩并（它只产生一次缩并 I）。
\end{enumerate}
\endgroup
特别有：\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 6.}\quad\emph{把模 $(\Delta,\nu)$ 化归为模 $(\nu)$。}
\end{center}\nopagebreak[4]

上一节的化简公式使我们能够直接建立模 $\nu$ 下的相对完备系统；我们将看到，只须在承袭而来的型的系统中加入型 $\Delta$ 和 $(a\Delta u)=N$（与三次型的情形类似，而且一般而言也成立）。

为了化简模 $\Delta$，我们考察一切需要考虑的特殊缩并，即模 $(\Delta,\nu)$ 下相对完备系统与 $\Delta$ 的系统之间的缩并，并从关于系数阶数最低的型------即 $f$ 与 $\Delta$ 的缩并------开始。

\NFolio{2}{41}为了化简型 $(a\Delta u)^2$、$(a\Delta u)^3$、$(a\Delta u)^4$，我们依 §\,5 用型列中较低的型替换符号 $\Delta$，也就是展开表达式 \[
a_\vartheta b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\] 1) 按型列 $a_\vartheta$ 的极式展开（符号 $\Delta$ 和 $\nu$），

2) 按型列 $b_\vartheta(b\theta u)^2$ 的极式展开（符号 $\nu$），

从而得到化简公式（计算见下）：\[
\begin{aligned}
\text{a)}\quad \underline{(a\Delta u)^2}
&=\frac12(\vartheta \nu x)^2-\frac25f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta \nu x)^2
+u_x^2\left\{\frac16i f-\frac1{40}s\right\},\\
(3.)\quad\text{b)}\quad \underline{(a\Delta u)^3}
&=-\frac3{10}\theta_\nu(\vartheta \nu x),\\
\text{c)}\quad \underline{(a\Delta u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho.
\end{aligned}
\]

（将表达式 $a_\vartheta^2(b\theta u)^2$、$a_\vartheta^2(b\theta u)^3$、$a_\vartheta^2(a\theta u)^2(b\theta u)^2$ 和 $a_\vartheta^2(a\theta u)(b\theta u)^3$ 作双重化简，再消去 $a_j^2$，也会得到相同结果。） 由公式 (3.) 可知，$(a\Delta u)^2$ 是关于模 $\nu$ 的化简子。由此得到：

1) $\Delta$ 的系统的化简：型列 $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$ 含有化简子 $(a\Delta u)^2$ 作为因子。

2) 由与模 $\Delta$ 作缩并所产生的系统的化简：

型列 $(\theta\Delta u)^2$ 含有化简子 $(a\Delta u)^2$ 作为因子。

对于型 $(\theta\Delta u)$ 和 $\Delta_\vartheta$，有：\[
(a\Delta u)^2(abu)=(\theta\Delta u)-u_x\cdot\Delta_\vartheta(\theta\Delta u),
\] \[
(a\Delta u)(a\Delta b)=-\frac12\Delta_\vartheta+\frac12u_x\cdot\Delta_\vartheta^2.
\]

而化简子 $(\theta\Delta u)$ 又给出由与模 $\Delta$ 作缩并所产生的系统的化简。

\bigskip

因此，模 $\nu$ 下的相对完备系统由下列六个型组成：\[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

\NFolio{2}{42}作为 §\,2 中级数展开的例子，我们详细给出公式 (3.)a 的推导；在后续计算中将直接写出最终公式 III。（消失型的极式在计算过程中已经略去；每组的第一行给出按展开 II 代入的值，第二行给出从方程组最后一个方程开始递归求得的最终值。）

由展开 II 可得：\[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\] \[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{按展开 I}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{展开 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{展开 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

由 1) 和 4) 得：\[
\begin{aligned}
(a\A u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\[0.4em]
(a\A u)^2&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

（关于改写为符号 $\theta$，参见 §\,8 和 §\,9。） 公式 (3.)a 还可通过直接转用展开 I，并引入辅助变量 $w=x\widehat{ub}$，作更简短的计算；然而，从公式 \NFolio{2}{44}(3.)b 和 (3.)c 开始，我们所采用的途径就更为简便。对于 (3.)b，由 §\,9 可预先知道，一切含因子 $u_x$ 的项都应略去。为计算 (3.)b 和 (3.)c，可得：\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\A u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[0.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\A u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

补充说明：按 §\,5 可化简的 $f$ 与 $j$ 的转积也可类似计算。可得 \[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

由 (3.) 和 (4.)，通过从二元领域转移，可得 \[
(\theta\theta'u)^2=\frac13 j\cdot f\modu{\nu}\srcfn{*)}{Gordan--Kerschensteiner，前引文，第 181 页。}.
\] 型列 $(\theta\theta'u)^2$ 的其余各型以及型 $\theta'_\vartheta$ 均可化简为符号 $\nu$。因此可以作如下替换：\[
\modu{\nu}:\quad \text{以与 }(\theta\theta'u)^2\text{ 的相应缩并代替与 }f\cdot j\text{ 的缩并}.
\] 此外有：\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A.\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第三章。\quad 模 $(s,\varrho,t)$ 的相对完备系统。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 7.}\quad\emph{系统构造概览。}
\end{center}\nopagebreak[4]

为了从模 $\nu$ 的相对完备系统过渡到模更高一级的相对完备系统，按照 §\,3 的定义，须相对于这一较高模构造 $\nu$ 的型系统，并把它同模 $\nu$ 的相对完备系统中的各型作缩并。不过，$\nu=u_\nu^4$ 作为四次逆变式，在对偶意义下与型 $f$ 相对应。因此，若把 $\nu$ 视为基型，便得到一个由六个型组成的模 $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$ 的相对完备系统。

因此，为构造模 $s$ 的相对完备系统（系统 III），须作如下转积：\[
\begin{array}{ll}
\text{系统 I：} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{与}\vphantom{\dfrac11}\\[0.3em]
\text{系统 II：} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\] 下文将表明（公式 (13.)），型 $g$ 可化简，因而系统 II 实际只含五个型。

\NFolio{2}{46}在计算过程中，将二次型 \[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\qquad t=t_x^2=a_\eta^4H_x^2
\] 作为模加入，从而得到模 $(s,\varrho,t)$ 的相对完备系统；并规定模 $(\varrho,t)$ 高于模 $s$。

各型按其关于系数的阶排列。

我们约定缩并 \[
\theta_\eta(K_\eta,\theta_l,\ldots)
\] 高于缩并 \[
H_\vartheta(H_k,L_\vartheta,\ldots).
\] 于是依照 §\,1 与 §\,3b，同阶各型的次序便唯一确定。

同阶各型的构造按表格进行：

I. 指明系统 I 与系统 II 中哪些型须彼此缩并，才能得到指定的关于系数的阶。

II. 按型列方案列出不可化简型。

III. 化简可化简或可分解的型列或型，也就是处理总型列中断之处，从而证明所列构造已穷尽全部不可化简构造。

IV. 推论，即：1) 指明新产生的化简子；2) 指明哪些型在同一系统各型的乘积中不参与同另一系统各型的缩并。

下文将表明，只会出现：

1) 系统 I 的一个型同系统 II 的一个型的缩并。

2) $\theta$（相应地 $H$）的幂，或一个系统中的两个型，同另一系统中一个型的缩并。

\NFolio{2}{47}我们将得到如下缩并方案：\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{系统 I}} & \text{缩并于} & \multicolumn{3}{c}{\text{系统 II}}\\[0.25em]
1. & \text{阶} & f & & 2. & \text{阶} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

除“双重化简”外，还用下列两个特殊型核对计算：\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\dfrac{i}{6}u_x^2,& s&=\dfrac{i}{3}f,\\
a_\eta^2&=-\dfrac19i\theta,& \A_\nu^2&=\dfrac{i}{6}\theta,& \sigma&=-\dfrac{i}{6}j,\\
g&=-\dfrac23i\A,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\dfrac43if,& a_\eta^2&=\dfrac29i\theta,\\
\A_\nu^2&=\dfrac1{15}i\theta,& \sigma&=\dfrac43ij,& g&=\dfrac43i\A,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

补充说明：对于基型 $\nu$，与公式 (1.)、(2.)、(3.)、(4.) 相对应的是下列公式：\[
\tag{5.}
\begin{array}{@{}c|c|c@{}}
\cdot & \underline{H_\nu}=\dfrac13u_x\cdot\sigma & \cdot\\[0.45em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.45em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.45em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\] \[
\begin{aligned}
A&=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,\\
B&=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,\\
C&=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\end{aligned}
\] \[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-\frac45u_x\cdot s_\eta(Hsu)^2+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 8.}\quad\emph{三阶型（系统 III）。}
\end{center}\nopagebreak[4]

\noindent\textbf{$f$ 与 $\nu$ 的缩并。}

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{化简：} \[
a_\nu^3=\frac13iu_x\qquad\text{（公式 (2.)）。}
\]
\noindent\emph{推论：}1) $a_\nu^3$ \NFolio{2}{48}是化简子。2) $f$ 只有在与逆步型 $(j)$ 成积时才参与同 $\nu$ 的缩并。$\nu$ 相对于 $f$ 亦然。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 9.}\quad\emph{四阶型（系统 III）。}
\end{center}\nopagebreak[4]

\noindent\textbf{$\theta$ 与 $\nu$ 的缩并。}

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{化简：}由化简子 $a_\nu^3$，按照下列设式对表达式 $a_\nu^3(abu)$、$a_\nu^3b_\nu$、$a_\nu^3b_\nu(abu)$ 作双重化简：\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3
=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4
=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s
=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s
=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

由此得到：\[
\tag{9}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
&\underline{\theta_\nu^3(\vartheta\nu x)}=0
&\underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{添加的模，\S\ 7}).\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
&&
\end{array}
\]

\noindent\emph{推论：}1) $\theta_\nu^2(\vartheta\nu x)^2$ \NFolio{2}{49}是化简子。2) $\nu$ 只有在与逆步型 $(g)$ 成积时才参与同 $\theta$ 的缩并。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 10.}\quad\emph{五阶型（系统 III）。}
\end{center}\nopagebreak[4]

\[
\text{缩并：}\left\{\begin{array}{l}
K,j,\A \text{ 与 }\nu,\\
f\text{ 与 }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\] \[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

\noindent A) 型列 $K_\nu^3$：化简子 $a_\nu^3$。

型 $K_\nu^2(k\nu x)^2$：化简子 $\theta_\nu^2(\vartheta\nu x)^2$。\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\] \NFolio{2}{50}依 §\,3 均为可分解型。

\noindent B) 型 \[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\] 因而 \[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{参见 \S\ 5 末尾}).
\]

\noindent C) 型 $\A_\nu^4$：化简子 $\theta_\nu^4$。

型 $\A_\nu^2$ 与 $\A_\nu^3$：将型 $\A$ 替换为型列中的较低型（§\,5 末尾），亦即对下列表达式作双重化简，便可由化简子 $a_\nu^3$ 或 $\theta_\nu^4$ 得到：\[
a_\vartheta a_\nu^3,\qquad
a_\vartheta a_\nu^3\theta_\nu\ \text{与}\
a_\vartheta\theta_\nu^4.
\] 对 $\A_\nu^3$ 的双重计算引出较高型 $a_\eta^3$ 的化简。

\noindent\NFolio{2}{51}\emph{化简公式：} \[
\tag{10}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{公式的推导：} \[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\] \[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) 对 $\A_\nu^3$（C）作双重化简，便得到 $a_\eta^3$ 的化简。

\NFolio{2}{52}其余化简由与 §\,9 中的计算对偶相反的计算得到。

\noindent\emph{化简公式：} \[
\tag{11}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3&
\underline{a_\eta^2(aHu)^2}&=\dfrac49 i \nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
&\underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{作为模添加}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

1) $(j\nu x)^4$、$\A_\nu^2$、$a_\eta^2(aHu)$ 是化简子。

2) $\nu$ 只有在与逆步型成积时才参与同 $K,j,\A$ 的缩并；$f$ 相对于 $H$ 亦然，$j$ 相对于 $\nu$ 亦然，因为依 §\,11 B，$\theta_\nu(\vartheta\cdot j,\nu,x)^3$ 可化简。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§11.}\quad \textbf{六阶型（系统 III）。}
\end{center}\nopagebreak[4]
\[
\text{缩并：}\left\{\begin{array}{l}
\theta^2,\ f\cdot j,\ N \text{ 与 }\nu,\\
\theta\text{ 与 }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

\noindent A) $(\vartheta^2\nu x)^4$ 依公式 (3.)a 分解：\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}依公式 (9.)a 分解：按照 §\,6 末尾，以 $(\theta\theta'u)^2$ 替换 $f\cdot j$，并注意 $\theta_\vartheta'$ 的可化简性：\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\] 型 $a_\nu(j\nu x)^3$ 与 $a_\nu^2(j\nu x)^2$：化简子为 $a_j$ 与 $(j\nu x)^4$：\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\] \[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) 型列 $N_\nu^2$；化简子为 $\A_\nu^2$。依 §\,3，$(n\nu x)$ 与 $N_\nu(n\nu x)$ 作为经由函数行列式的转积而分解。

\noindent D) \emph{化简概览：}

a) 型列 $\theta_\eta^2H_\vartheta$：化简子 $a_\eta^2(aHu)$。（导向含较高符号的型。）

b) 型列 $\theta_\eta H_\vartheta$：通过双重化简，以 $a_\eta^2(aHu)$ 为化简子。（导向含较高符号的型以及总型列中的较高型，即型列 $\theta_\eta^2$。）我们用下列型列代替 $\theta_\eta H_\vartheta$ 加以考察：\[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\] 将其中的符号 $\theta$ 替换为较低型 $(abu)$，便得到型列 \[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\] 的双重化简，一直进行到末型 \[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\]

c) 型列 $\theta_\eta^3$：同时属于型列 $\theta_\eta H_\vartheta$ 与 $\theta_\eta^2H_\vartheta$ 的那些型------也就是型列 $\theta_\eta^2H_\vartheta$ 中的型------一方面化为含较高符号的型，另一方面化为含较高符号的型以及较高型列 $\theta_\eta^3$；对这些型作双重化简。

d) 型 $\theta_\eta^2(\vartheta\eta x)$、$\theta_\eta^2(\vartheta\eta x)^2$、$\theta_\eta^3(\vartheta\eta x)$：以 $a$ 为化简子，仿照 §\,9 的计算作双重化简。

e) 型 $\theta_\eta^2(\theta Hu)^2$ 与 $\theta_\eta^2(\vartheta\eta x)^2$：分别以 $\A_\nu^2$ 与 $(a\A u)^4$ 为化简子，对表达式 $\A_\nu^2(a\A u)^4$ 与 $(a\A\widehat{\nu x})^4$ 作双重化简。

f) 型 $H_\vartheta$ 与 $H_\vartheta^2$：可分解型。对 $H_\vartheta^2$，这一点可由表达式 $\A_\nu^2(a\A u)^2$ 的双重化简得到，也可用系统中的各型直接计算乘积 $(a_\nu^2)^2$、$a_\nu^2\cdot b_{\nu_1}$ 得到。（类似地计算 \NFolio{2}{54}$(a_\nu)^2$，会给出可分解型之间的一个关系。）

g) 较高型之所以能够化简，是因为型列 $\theta\cdot H$ 中的型容许两种化简（即属于两个可化简型列），具体为：\[
\begin{array}{rl}
g&\text{由 }\theta_\eta^2(\vartheta\eta x)^2\text{ 的双重化简：容许化简 d) 与 e);}\\[0.3em]
s_\vartheta^2(\theta s u)&\text{由 }\theta_\eta^3(\vartheta\eta x)\text{ 的双重化简：容许化简 c) 与 d)}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\text{由 }\theta_\eta^2H_\vartheta^2\text{ 的双重化简：容许化简 a)，并且}\\
&\text{以化简子 }\theta_\nu^2(\vartheta\nu x)^2\text{ 为因子；}\\[0.3em]
s_\nu^2&\text{由 }\theta_\eta^3H_\vartheta\text{ 的双重化简：容许化简 a) 与 c).}
\end{array}
\] 其余各型的独立性可由型列 $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$ 的双重化简证明。

\noindent\emph{化简的实施：}

化简 a)、b)、c)、d) 的存在性先验即明，因为按照上述构造法则，双重化简所产生的关系彼此独立。对于化简 e)、f)、g)，则须通过计算证明不会产生恒等式。

我们以型列 $\theta\cdot H$ 的对角项为对称轴，推进到型 $\theta_\eta$ 为止；同时也列出由化简 a)、b)、c)、d) 得到的公式，并对部分计算略作提示，因为这些公式一部分用于化简 e)、f)、g)，一部分将在后文使用。

\noindent 1) 按 f) 处理 $H_\vartheta$ 与 $H_\vartheta^2$。按照设式\srcfn{*)}{以符号 $\sim$ 代替等号，表示省略 $u_x$ 与比缩并 III、IV 所产生的型更高的型的乘积。} \[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\] 代入 \NFolio{2}{55}$\theta_\eta H_\vartheta$ 的值，便得到：\[
\tag{12}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2+\frac1{12}s\cdot\nu-\frac19 i f\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) 按 b) 处理 $\theta_\eta H_\vartheta$：\[
\begin{aligned}
a_\eta^2(aHu)(abu)
&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)\sim\theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\] 由公式 (5.) 与 (11.) 得：\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) 按 b)，$\theta_\eta H_\vartheta(\theta Hu)$ 的计算与 $\theta_\eta H_\vartheta$ 类似：\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) 按 b) 处理 $\theta_\eta H_\vartheta(\vartheta\eta x)$；按 d) 处理 $\theta_\eta^2(\vartheta\eta x)$（参见 §\,9）：\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\] \[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{ccc}
\theta_\eta H_\vartheta^2\text{ 按 b)},&
\theta_\eta^2H_\vartheta\text{ 按 a)},&
\theta_\eta^2H_\vartheta\text{ 按 b)，并由此 }\theta_\eta^3\text{ 按 c)},\\
\text{由 }a_\eta^2(aHb)(bHu);&
\text{由 }a_\eta^2(Hab)(abu);&
\text{由 }a_\eta^3(bHu)(abu):
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\varrho-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{并由此得}
\]
\[
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) 按 e) 处理 $\theta_\eta^2(\theta Hu)^2$：\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4+\nu\cdot\varrho
\quad(\text{按公式 (3.) c}),
\] \[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{按公式 (10.) a}),
\] \[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) 按 d) 与 e) 处理 $\theta_\eta^2(\vartheta\eta x)^2$。由此化简较高型 $g$。

\NFolio{2}{56}仿照 §\,9 的计算可得：\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta-\frac1{12}g=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\varrho x)^2+\frac4{15}f\cdot a_\varrho^2+\frac8{15}f\cdot t\quad(\text{按公式 (11.)}).
\end{aligned}
\] \NFolio{2}{57}作与上述相应的计算可得：\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{按公式 (3.) c}),
\] \[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&=-\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{按公式 (10.)}):
\end{aligned}
\] 因此 \[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\] 再依 g) 比较 $\theta_\eta^2(\vartheta\eta x)^2$ 的两个值，得到：\srcnumdisplay{(13.)\srcfnmark{*)}}{0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{这就是引言注释中提到的三个六阶六次协变式之间的关系。}

\noindent 8) 按 a) 与 b) 处理 $\theta_\eta^2H_\vartheta(\theta Hu)$，由此再按 c) 得到 $\theta_\eta^3(\theta Hu)$（含因子 $u_x$ 的型消失）：\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\varrho x),
\] \[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\varrho x),
\] \[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) 按 a) 与 b) 处理 $\theta_\eta^2H_\vartheta(\vartheta\eta x)$，由此按 c) 得到 $\theta_\eta^3(\vartheta\eta x)$。再按 d) 处理 $\theta_\eta^3(\vartheta\eta x)$，由此按 g) 化简较高型 $s_\vartheta^2(\theta su)$（含因子 $u_x$ 的型消失）：\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\] \[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\varrho(\vartheta\varrho x)+\frac15(atu):
\] \srcnumdisplay{(14.)}{s_\vartheta^2(\theta su)=\frac45\theta_\varrho(\vartheta\varrho x)+\frac25(atu).
}

\noindent \NFolio{2}{58}10) 按 a)，并借助化简子 $\theta_\nu^2(\vartheta\nu x)^2$，处理 $\theta_\eta^2H_\vartheta^2$；按 a) 与 c) 处理 $\theta_\eta^3H_\vartheta$；按 c) 处理 $\theta_\eta^4$。由此按 g) 化简较高型 $s_\vartheta^2(\theta su)^2$ 与 $s_\nu^2$：\[
\begin{aligned}
\text{按 a)}\quad
\theta_\eta^2H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\text{借助 }\theta_\nu^2(\vartheta\nu x)^2.\quad
\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\varrho x)^2.
\end{aligned}
\] \[
\begin{aligned}
\text{按 a)}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\text{按 c)}\quad
\theta_\eta^3H_\vartheta:\quad a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\varrho x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\] 按 c) \[
\theta_\eta^4=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\varrho^2-\frac{14}{45}(\nu\varrho x)^2+\frac2{15}(atu)^2.
\] 按 g)，由 $\theta_\eta^2H_\vartheta^2$ 的两个值得到：
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (15.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\varrho x)^2-\frac19J\cdot u_x^2\\
&=\frac89i\cdot a_\nu^2+\frac8{15}\theta_\varrho^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\varrho x)^2-\frac4{27}i^2\cdot u_x^2.
\end{aligned}
\)
\end{minipage}
\par\smallskip
按 g)，由 $\theta_\eta^3H_\vartheta$ 的两个值得到：
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (16.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
s_\nu^2=\frac43i\cdot a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-\frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2.
\)
\end{minipage}
\par\smallskip
公式 (16.) 是化简模 $(ss'u)^4$ \NFolio{2}{59}的基础，公式 (13.) 是化简 $s$ 的型系统的基础。（§\,17。）

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

1) $a_\nu(j\nu x)^3$、$\theta_\eta H_\vartheta$、$\theta_\eta^2(\vartheta\eta x)$、$\theta_\eta^2(\theta Hu)^2$ 是化简子；$a_\nu(j\nu x)^2$、$H_\vartheta$ 与 $H_\vartheta^2$ 是可分解型。

2) 系统 II 中的型 $j(\nu)=g=(\nu\eta x)^4H_x^2$ 可化简。

3) 由于唯一的逆步型 $g$ 已成为可化简型，$\nu$ 在同系统 I 缩并时，完全不以幂或与本系统各型的乘积形式出现。

$\theta$ 只有在作为逆变式看待时才以乘积或幂的形式参与缩并；相应地，$H$ 则作为协变式看待（参见 §\,13 B）。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 12.}\quad\emph{七阶型。}
\end{center}\nopagebreak[4]
\[
\text{缩并：}\left\{\begin{array}{l}
\theta\cdot K\text{ 与 }\nu,\\
K,j,\A\text{ 与 }H,\\
f\text{ 与 }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ 作为对可分解型 $(\vartheta^2\nu x)^4$ 的一次转积而分解。

\noindent B) 型列 $H_kK_\eta$：化简子 $H_\vartheta\theta_\eta$。

型列 $K_\eta^2(KHu)$：化简子 $a_\eta^2(aHu)$。

型列 $K_\eta^2(k\eta x)$：化简子 $\theta_\eta^2(\vartheta\eta x)$。

\NFolio{2}{60}由此对型列 $K_\eta^3$ 作双重化简，又引出较高型列 $(j\eta x)^3$ 的化简。

依 §\,3，$(KHu)$、$(k\eta x)$、$K_\eta(k\eta x)$ 是可分解型。

$H_k(KHu)$、$K_\eta(KHu)$ 是通过同可分解型 $K_\nu(k\nu x)$ 及函数行列式作一次缩并而产生的，因而可分解：\[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\] $K_\nu^2$ 的双重表示对应于可分解型之间的一个关系。可得：\[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{乘积定理})\modu{(\nu^3)},\end{aligned}
\] \[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu:
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{在可分解型之间的所有关系中，只要型的乘积中含有一个逆变式------例如这里的 $f\cdot\theta_\nu^3\cdot \nu$------就将其省略，因为在把这些公式应用于型系统 $s_{IV}$ 时，它们不起作用。} 型 $H_k$、$H_k(k\eta x)$、$H_k^2$、$H_k^2(k\eta x)$ 是通过同可分解型 $H_\vartheta$ 与 $H_\vartheta^2$ 作一次缩并而产生的，因而可分解（参见 §\,3. 2) a) 与 b)）。

有 \[
H_k=H_\vartheta(a\theta u)\sim[H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu).\qquad(\text{在 2) a 中取特化 }y=\widehat{uv}).
\] \[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S\ 3. 2)b).
\] \[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent \NFolio{2}{61}C) 型列 $(j\eta x)^3$：由 B) 中型列 $K_\eta^3$ 的双重化简可知其可化简；所用设式为：\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{参见 \S\ 5 末尾。})
\end{aligned}
\] 同样的设式适用到该型列的末型：\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\] 型 $(j\eta x)^2$ 的分解有两种途径：1) \protect\Example{75}对可分解型 $H_\vartheta^2$ 的关系作两次极化（(12.) b）；

2) 直接计算乘积 $a_\nu\cdot\theta_\nu^3$；由此较高型 $(\A Hu)^2$ 也分解。可得：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (18.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2\cdot a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3\cdot a_{\nu_1}
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}
\)
\end{minipage}
\par\smallskip
所用设式为：\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{乘积定理})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\] \[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) 型列 $\A_\eta(\A Hu)$：化简子 $\A_\nu^2$。

依 C)，$(\A Hu)^2$ \NFolio{2}{62}是可分解型。

\noindent E) 型列 $a_l^2(aLu)$：化简子 $a_\eta^2(aHu)$。型 $(aLu)$ 与 $a_l(aLu)$：依 §\,3，作为经由函数行列式的转积而分解。

\noindent F) 型列 $a_\sigma^3$：化简子 $a_\eta^3$。

型 $a_\sigma^2$ 与 $a_\sigma^3$：通过对相应表达式作双重化简，以 $a_\nu^3$ 与 $a_\eta^3$ 为化简子：\[
H_\nu a_\nu^3\quad\text{与}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{与}\quad H_\nu a_\eta^4
\] （参见 §\,10. C) 中 $\A_\nu^2$ 与 $\A_\nu^3$ 的化简）。

由此，在顾及 (16.) 后，可化简较高型 $a_\nu s_\nu(asu)^2$、$a_\nu^2s_\nu(asu)^2$ 以及含符号 $\R,t$（$a_\nu a_\varrho^2$）的型：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (19.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0.
\end{array}\right\}\modu{(\R,t)}
\)
\end{minipage}
\par\smallskip
型 $a_\sigma$：可由 (12.)b 的极化而分解；更简洁地，也可依下列设式直接展开乘积 $a_\nu^2\cdot\theta_\nu^3$：\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\] \NFolio{2}{63}并顾及 $H_j(j\eta x)^2$ 的化简（C），得到：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (20.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.\)
\end{minipage}
\par\smallskip

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

1) $(j\eta x)^3$、$\A_\eta(\A Hu)$、$a_\sigma^2$ 是化简子；$(j\eta x)^2$、$(\A Hu)^2$、$a_\sigma$ 是可分解型。

2) $f$ 只有在与逆步型成积时才参与同 $L$ 的缩并；$f$，因而 $K$ 与 $N$，完全不参与同 $\sigma$、从而也不参与同 $(\nu\sigma x)$ 的缩并。在同 $H$ 与 $L$ 缩并时，$j$ 只以与逆步型的乘积形式出现，$\A$ 则完全不以乘积形式出现（由 $\A_\eta(\A Hu)$ 与 $(\A Hu)^2$ 可知）。同样，$\sigma$，从而 $(\nu\sigma x)$，在同系统 I 的任何型缩并时都不以乘积形式出现。顾及 §\,11 的推论，系统 II 的乘积中只剩 $H$ 的幂以及 $H$ 与 $L$ 的乘积。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 13.}\quad\emph{八阶型（系统 III）。}
\end{center}\nopagebreak[4]
\[
\text{缩并：}\left\{\begin{array}{l}
\A\cdot j\text{ 与 }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ 与 }H,\\
\theta\text{ 与 }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

\noindent A) $\A_\nu(j\nu x)^3$：化简子 $a_\nu(j\nu x)^3$。

顾及化简子 $\theta_{\vartheta'}$，依 §\,3. 2)b，可借可分解型 $a_\nu(j\nu x)^2$ 化简 $\A_\nu(j\nu x)^2$。事实上，由 §\,11 B) 得：\[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\] （化简子为 $a_j$ \NFolio{2}{64}与 $\theta_{\vartheta'}$）。

\noindent B) 依 §\,3. 2)b) 及下列关系，型 $H_\vartheta(\vartheta'\eta x)^2$、$H_\vartheta^2(\vartheta'\eta x)$、$H_\vartheta^2(\vartheta'\eta x)^2$ 分别是通过依次同可分解型 $H_\vartheta$ 与 $H_\vartheta^2$，相应地同 $H_\vartheta a_\eta$ 与 $H_\vartheta^2a_\eta$ 作一次缩并而产生的，因而可分解：\[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) 型列 $a_\eta(j\eta x)^2$：化简子为 $a_j$ 与 $(j\eta x)^3$。

型 $a_\eta(j\eta x)$ 可分解：以 $a_j$ 为化简子，并依 §\,3. 2)a 同可分解型 $(j\eta x)^2$ 作一次缩并（特殊化 $y=uv$）。

型 $a_\eta H_j$ 可分解：1) 同可分解型 $a_\nu(j\nu x)^2$ 作一次缩并；

2) 同可分解型 $(j\eta x)^2$ 作特殊的二次缩并；由此得到可分解型之间的一个关系。

由 $a_\nu(j\nu x)^2$ 得：\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\] 由 $(j\eta x)^2$ 得：\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\] （省略含逆变式的乘积），所用设式为：\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\] 并在 $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$ 中交换符号。

\noindent D) 型列 $N_\eta(NHu)$：化简子 $\A_\nu^2$。

$(NHu)$、$(n\eta x)$、$N_\eta(n\eta x)$、$H_n(NHu)$ 是可分解型（参见 §\,12 B）；$(NHu)^2$ 则通过同型 $(\A Hu)^2$ 作一次缩并而分解。

\noindent E) 型列 $\theta_lL_\vartheta$、$\theta_l^2(\theta Lu)^2$、$\theta_l^2(\vartheta lx)$：

化简子为 $\theta_\eta H_\vartheta$、$\theta_\eta^2(\theta Hu)^2$、$\theta_\eta^2(\vartheta\eta x)$。

型 $(\theta Lu)$、$(\vartheta lx)$、$L_\vartheta$、$L_\vartheta(\theta Lu)$、$\theta_l(\theta Lu)$、$L_\vartheta(\vartheta lx)$、$\theta_l(\vartheta lx)$、$L_\vartheta^2$、$L_\vartheta^2(\theta Lu)$、$\theta_l^2(\theta Lu)$ 均可分解。（它们与 §\,12 B) 的可分解型在对偶意义下相反。）

\noindent F) 型列 $\theta_\sigma(\vartheta\sigma x)$：化简子 $a_\sigma^2$。

型 $(\vartheta\sigma x)$ 与 $(\vartheta\sigma x)^2$ 是通过同可分解型 $a_\sigma$ 作一次缩并而产生的，因而可分解；$\theta_\sigma$ 由二次缩并产生，也可分解，因为型列 \[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{模 }(s,\R,t,i,J):
\] \[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

$\theta^3$ 或 $\theta^2K$ \NFolio{2}{65}不参与同 $H$ 的缩并；$\theta$ 只有在作为逆变式看待时才以幂或乘积形式参与同 $L$ 的缩并，并且完全不参与同 $\sigma$ 与 $(\nu\sigma x)$ 的缩并。

$N$ 在同系统 II 的任何型缩并时都不以乘积形式出现，也不与系统 II 各型的幂或乘积一同出现。顾及前几节的推论，系统 I 的乘积中只剩乘积 $f\cdot j$、$\A\cdot j$，$\theta$ 的幂，以及 $\theta\cdot K$ 的乘积。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 14.}\quad\emph{九阶型（系统 III）。}
\end{center}\nopagebreak[4]
\[
\text{缩并：}\left\{\begin{array}{l}
\theta\cdot K\text{ 与 }H,\\
K,j,\A\text{ 与 }L,\\
j,\A\text{ 与 }\sigma,\\
f\text{ 与 }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{不可化简型：} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

A) 型 $H_\vartheta(k\eta x)^3$、$H_\vartheta^2(k\eta x)^2$、$H_\vartheta^2(k\eta x)^3$ 是通过依次同可分解型作一次缩并而产生的，因而可分解。

B) 型列 $K_lL_k$、$K_l^2(KLu)$、$K_l^2(klx)$：

化简子为 $\theta_\eta H_\vartheta$、$a_\eta^2(aHu)$、$\theta_\eta^2(\vartheta\eta x)$。

型 $K_l$、$K_l(KLu)$、$K_l(klx)$、$(KLu)^2$、$(klx)^2$ 作为经由函数行列式的转积而分解（§\,3）。

型 $L_k$、$L_k(KLu)$、$L_k(KLu)^2$、$L_k(klx)$、$L_k(klx)^2$、$L_k^2$、$L_k^2(KLu)$、$L_k^2(klx)$、$L_k^3$、$K_l(KLu)^2$、$K_l(klx)^2$ 是通过同下列可分解型作一次缩并而产生的，因而可分解：\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\] 依 §\,3. 2) a) 与 b)。

C) 型列 $(jlx)^3$：化简子 $(j\eta x)^3$。

型 $(jlx)^2$ 与 $L_j(jlx)$：由同可分解型 $(j\eta x)^2$ 作一次缩并而产生。

D) 型列 $\A_l(\A Lu)$：化简子 $\A_\nu^2$。

型 $(\A Lu)^2$、$(\A Lu)^3$：同可分解型 $(\A Hu)^2$ 作一次缩并。

E) 型列 $(j\sigma x)^2$：将 $j$ 替换为型列中的较低型（§\,5），便以 $a_\sigma^2$ 为化简子：\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots
\qquad
 a_\sigma^2(a\theta\sigma x)^2=\frac13(j\sigma x)^4.
\] F) 型列 $\A_\sigma^2$：化简子 $a_\sigma^2$。

型 $\A_\sigma$：将 $\A$ 替换为型列中的较低型，便以 $a_\sigma^2$ 为化简子：\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{推论：}只有型 $j$ 参与同 $\sigma$ 与 $(\nu\sigma x)$ \NFolio{2}{67}的缩并。

$N$ 不参与同 $L$ 的缩并，因为与 $\A_l$ 对应的型 $N_l$ 可分解。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 15.}\quad\emph{十阶型（系统 III）。}
\end{center}\nopagebreak[4]
\[
\text{缩并：}\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ 与 }L,\\
\theta\text{ 与 }H^2.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

A) 与 B)：其余各型均通过同可分解型作一次缩并而分解。

C) 依 §\,13 B)，由对偶相反的考察可知其余各型均可分解。

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

$\theta^2\cdot K$ 不参与同 $L$ 的缩并；相应地，$H^2L$ 不参与同 $K$ 的缩并。$H^3$ 与 $H^2L$ 不参与同 $\theta$ 的缩并。由此，§\,7 的缩并方案得证。

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S\ 16.}\quad\emph{十一、十二、十三、十五阶型（系统 III）。}
\end{center}\nopagebreak[4]

\noindent\emph{十一阶。} \[
\text{缩并：}\left\{\begin{array}{l}
\theta\cdot K\text{ 与 }L,\\
K,j\text{ 与 }H^2,\\
j\text{ 与 }(\nu\sigma x),\\
f\text{ 与 }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{十二阶。} \[
\text{缩并：}\left\{\begin{array}{l}
\theta^3\text{ 与 }L,\\
\theta\text{ 与 }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4.\end{array}
\]

\noindent\emph{十三阶。} \[
K\text{ 与 }H\cdot L\text{ 的缩并}.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{十五阶。} \[
K\text{ 与 }H^3\text{ 的缩并}.
\]
\noindent\emph{不可化简型：} \[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

型 $H_{j^3}^2$、$H_{j^4}^2$。由下列关系，以 $L_j^3$ 为化简子：\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\] 由前几节的考察可知其余各型均可分解或可化简。

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

依照 §\,7 \NFolio{2}{69}的缩并方案以及 §§\,8 至 15 的推论，系统 III 的不可化简型（共 117 个）至此已经穷尽。

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第四章。\quad 模 $(\varrho,t)$ 的相对完备系统。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 17.}\quad\emph{模 $(ss'u)^4$ 与 $s$ 的型系统的化简。}
\end{center}\nopagebreak[4]

为构造再高一级的相对完备系统，仿照 §\,7，须关于下一个模 \[
\nu(s)=(ss'u)^4
\] 构造 $s$ 的型系统，并将它同模 $s$ 的相对完备系统中的诸型作缩并。现将证明，若引入模 $(\varrho,t)$ 作为较高的模，则 \[
\begin{array}{ll}
\text{A)}&\text{模 }(ss'u)^4\text{ 成为可化简的，}\vphantom{\dfrac11}\\
\text{B)}&s\text{ 的系统仅由一个型 }s\text{ 组成。}
\end{array}
\]

A) 模 $(ss'u)^4$ 的化简直接由公式 (16.)、§\,11 中所得的化简子 $s_\nu^2$ 得出。由 \[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\] 将 $x$ 向 $\nu_1$ 极化，得到：\srcnumdisplay{(21.)\srcfnmark{*)}}{\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
} 从而得到模 $(ss'u)^4$ 的化简。

\srcfntext{*)}{由公式 (21.)，应用公式 (10.)c，即得引言注释中提到的三个九阶不变量之间的关系：\srcnumdisplay{(22.)}{\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) 对 \[
Z=(ss'u)^2=\theta(s)
\] 的化简，以及由此对 $s$ 的型系统的化简，是依公式 (8.)b、§\,7，以较低型 $g_\nu^2$ 代替型 $Z$ 而得到的；此处还要利用关系 \[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\] \NFolio{2}{70}由公式 (13.)、§\,11，型 $g_\nu^2$ 以化简子 $s_\nu^2$ 为因子。依公式 (8.) 与 (16.)，有：\[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\] 依公式 (13.)、(14.)、(15.)、(16.)，有：\[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\] 于是 \srcnumdisplay{(23.)}{Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
}

模 $((ss'u)^4,\varrho,t)$ 的相对完备系统因而转化为模 $(\varrho,t)$ 的相对完备系统；再将它同两个二次型的已知系统作转积，便得到绝对完备系统。为构造模 $(\varrho,t)$ 的相对完备系统，由于依公式 (23.)，$s$ 的型系统化简为型 $s$，我们必须把模 $(s,\varrho,t)$ 的相对完备系统同 $s$ 及 $s$ 的幂作转积。下文将表明，$s$ 的幂只同系统 I 发生缩并。

\NFolio{2}{71}在同阶、同次数的诸型中，我们将这样一些型定义为“较高型”：它们由模 $(s,\varrho,t)$ 的相对完备系统中的较高型同 $s$ 缩并而来，而同 $s$ 的缩并仅视为原型的极化。这样，各型的排列次序便唯一确定（参看 §\,1，型列 2）。例如：
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{ 高于 }s_\eta((\theta Hu)^2,s,u)\srcfnmark{*)},
\]\srcfntext{*)}{为使写法简短，我们把转积的项作为系统的型，以代替完整转积 $[(\theta Hu)^2]_{\widehat{su}}s$。列写公式时，所有转积都以其初始项代替；例如，以 $\theta_\eta(\theta Hu)(\theta su)^2$ 代替 $(\theta_\eta(\theta Hu),s,u)^2$。}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ 高于 }(\theta_\eta(\theta Hu),s,u)^2.
\]

我们把所得系统分成四个子系统：\[ \begin{array}{ll} \text{系统 }s_I:&\text{由 }s\text{ 以及 }s\text{ 的幂与系统 I 缩并而成。}\\ \text{系统 }s_{II}:&\text{由 }s\text{ 与系统 II 缩并而成。}\\ \text{系统 }s_{III}:&\text{由 }s\text{ 与系统 III 的各个型（不含积）缩并而成，}\\ &\text{以及由 }s\text{ 与系统 I 和 II 中各取一型的积缩并而成。}\\ \text{系统 }s_{IV}:&\text{由 }s\text{ 与系统 I 和 III、II 和 III、III 和 III 中}\\ &\text{各取一型的积缩并而成。} \end{array} \] 还须指出，从现在起，所有公式均应理解为模 $(\varrho,t)$；从公式 (27.) 起，则均应理解为模 $(\varrho,t,i,J,\text{ 较高的型})$，不再逐次明言。

为进行化简，我们汇集先前所得的公式：\srcnumdisplay{(24.)}{\begin{aligned}
s_\nu^2&=\frac43i\,a_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,\\
s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\
g&=2s_\vartheta^2-\frac43i\Delta,\\
s_\vartheta^2(\theta su)&=0,\\
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,\quad g_\nu^4=0.
\end{aligned}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：} \[
 s_\nu^2,\quad s_\vartheta^2(\theta su),\quad s_\vartheta^2s_\nu,\quad s_\vartheta^2\theta_\nu
\] 都是化简子。

\begingroup
\abovedisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S\ 18.}\quad\emph{系统 $s_I$。}
\end{center}\nopagebreak[4]

\[
\text{缩并：}\left\{\begin{array}{l}
s\text{ 与 } f;\ \theta;\ K,j,\Delta;\ f\cdot j,N;\ \Delta\cdot j,\\
s^2\text{ 与 }\theta,K.
\end{array}\right.
\]

\noindent\emph{不可化简型。}

\noindent 五阶：\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent 六阶：\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent 七阶：\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\qquad}l}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4&\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3&
\text{B)}\ s_j,\\
\cdot&s_k^2&\cdot&\cdot,&
\text{C)}\ (\Delta su),\ (\Delta su)^2.
\end{array}
\]

\noindent 八阶：\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent 十阶：\[
\text{A)}\ s_j(\Delta su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent 十一阶：\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

型列 \[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\Delta su)^3,\quad (Nsu)^3
\] 均以化简子 $s_\vartheta^2(\theta su)$ \NFolio{2}{73}为因子；对于 $s_j^2$ 与 $(\Delta su)^3$，这是通过把 $j$ 和 $\Delta$ 还原到型列中的较低型而得到的：\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\Delta su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\Delta su)^4+\frac13s_j^2.
\end{aligned}
\] 型 $s_\vartheta^2s_{\vartheta'}$ 与 $s_\vartheta^2s_{\vartheta'}^2$：化简子为 $s_\vartheta^2(\theta su)$ 与 $\theta_{\vartheta'}$：\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\] 型列 $s_j(\Delta su)^2$：化简子为 $\Delta_j$ 与 $(\Delta su)^3$。

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

$s$ 在同 $f,j,\Delta,N$ 的缩并中不以幂出现。$f,j,\Delta,N$ 只以同逆步型的积进入缩并；不过，同 $f$ 所成的积仍可关于 $x$ 为二次，同 $\Delta$ 所成的积仍可关于 $x$ 为一次。也就是说，应考察如下型的积：\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{与}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\] 其中 $(\mu,\lambda)$ 表示关于 $x$ 为 $\mu$ 次、关于 $u$ \NFolio{2}{74}为 $\lambda$ 次的型。

$\theta$ 或 $K$ 在同 $s$ 或 $s^2$ 的缩并中，既不以幂出现，也不以同任意型的积出现。事实上，对于含函数行列式 $K$ 的积 $K\cdot\varphi_x$（$\varphi\ne f$ 或 $\theta$），可分解型之间有关系：\[
K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi a u).
\] 至此，上述系统 $s_I$ 的缩并方案即得证明。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 19.}\quad\emph{系统 $s_{II}$。}
\end{center}\nopagebreak[4]

$s$ 同 $\nu;\ H;\ L;\ H^2$ 的缩并。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{6 阶} & \text{8 阶} & \text{10 阶} & \text{12 阶}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

型列 $s_\eta(Hsu)$ 与 $s_l(Lsu)$：化简子为 $s_\nu^2$。

型列 $s_\sigma$：由 $H_\nu s_\nu^2=\dfrac23s_\sigma$ 得到化简子 $s_\nu^2$。

$(H^2su)^4$ 由公式 (7.)a 分解（参看 §\,11 A）。由此，$(H\cdot L,s,u)^4$ 分解。

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

$s^2$ 不进入同系统 II 的缩并。

$\nu$ 只以同逆步型的积进入缩并；把 $H$ 看作协变式时，它以同型 $(1,\lambda)$、$(2,\lambda)$、$(3,\lambda)$（$\lambda$ 任意）的积进入缩并。

$\sigma$ 与 $(\nu\sigma x)$ \NFolio{2}{75}完全不进入缩并；$L$ 作为函数行列式，也不以积进入缩并（对系统 III 的协变式所作的完全转积均可化简）。

系统 I 与 II 的积中只余下：\[
f\cdot \nu,\qquad \Delta\cdot \nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 20.}\quad\emph{七阶型（系统 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ 同 $f\cdot \nu$、$a_\nu$、$a_\nu^2$ 的缩并。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,\quad
s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,\qquad a_\nu s_\nu(asu),\qquad a_\nu^2(asu),\qquad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

由直接同化简子 $s_\nu^2$ 与 $s_\eta(Hsu)$ 缩并而产生的显然化简不再提及；同样也不再提及同函数行列式所作转积的分解。

型 $a_\nu s_\nu(asu)^2$ 与 $a_\nu^2s_\nu(asu)^2$：参看公式 (19.)、§\,12；\[
a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\] 型列 $a_\nu^2s_\nu$：化简子 $s_\vartheta^2(\theta su)$ 由把 $a_\nu^2$ 还原到较低型而得，也就是说，按如下设式对表达式 \[
s_\vartheta^2(a\theta s)(a\theta u),\qquad
s_\vartheta^2(a\theta s)(a\theta u)^2
\] 作双重化简：\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\] 此处 $(a_\nu^2b_\nu(abu)=0)$。

由此得到公式：\srcnumdisplay{(25.)}{\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

1) $a_\nu s_\nu(asu)^2$、$a_\nu^2s_\nu$ 是化简子。

2) 由此得到在 §\,19 中已判定为可化简的型 $(\Delta su)^3$、$(\Delta su)^4$ 的值；相应的型列 $(agu)^2$ \NFolio{2}{76}亦然，它在同 $\nu$ 缩并时，由于化简子 $g_\nu$ 而引起双重化简。\srcnumdisplay{(26.)}{\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\Delta su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
}

由公式 (24.) 与 (26.)，模 $(i,J)$（参看第 71 页）：\srcnumdisplay{(27.)}{\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\Delta su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 21.}\quad\emph{八阶型（系统 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ 同四阶型（系统 III）的缩并。（§\,9。）

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2,s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

$((\vartheta \nu x),s,u)s_\nu$ \NFolio{2}{77}依 §\,3 作为函数行列式上的转积而分解。

型列 $((\vartheta \nu x),s,u)^2s_\nu$：化简子为 $s_\nu^2$ 与 $s_\vartheta^2\theta_\nu$：\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\] \[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{（乘积定理。）}
\] 型列 $\theta_\nu s_\nu(\theta su)$：化简子 $a_\nu s_\nu(asu)^2$ 由下列表达式的双重化简得到：\[
a_\nu s_\nu(asu)^2(abu)\quad\text{与}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\] $\theta_\nu s_\nu(\theta su)^3$ 则由 $(agu)^3(abu)(bgu)^3$ 的双重化简得到。

型列 $\theta_\nu(\vartheta \nu x)s_\nu$：化简子 $a_\nu^2s_\nu$ 来自 $\theta_\nu(\vartheta \nu x)s_\nu=a_\nu^2(abu)s_\nu$。

型列 $(\theta_\nu(\vartheta \nu x)^2,s,u)$：对型列 $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$ 中同时属于型列 $((\vartheta \nu x)su)^2s_\nu$ 与 $\theta_\nu(\vartheta \nu x)s_\nu$ 的诸型作双重化简。

型 $(\theta_\nu(\vartheta \nu x),s,u)$ 作为函数行列式 $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$ 上的一次转积而分解。

型 $((\vartheta \nu x)^2,s,u)^4$：对表达式 $(a\A u)^2(\A su)^4$ 作双重化简；也可依据公式 (27.) 对 $(\theta gu)^4$ 作双重化简，仿照 $(j\eta x)^4$ 的化简（§\,12 C）。

双重化简给出公式：\srcnumdisplay{(28.)}{\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2,\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
} （对应于 $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$）。

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

1) $\theta_\nu(\vartheta \nu x)s_\nu$、$(\widehat{\vartheta \nu}su)(\theta su)s_\nu$、$\theta_\nu(\widehat{\vartheta \nu}su)^2$、$(\widehat{\vartheta \nu}su)^2(\theta su)^2$ 是化简子。

2) 四阶型中的 $(5,\lambda)$、$(6,\lambda)$ \NFolio{2}{78}等不进入同 $s^2$ 的缩并。

3) 对型列 $(\theta gu)^2$，由 (27.) 并计及本节的化简，得到如下公式：\srcnumdisplay{(29.)}{\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4=0.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 22.}\quad\emph{九阶型（系统 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ 同五阶型（系统 III）及积 $\A\cdot \nu$ 的缩并（§\,10）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\] \[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3,s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\] \[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\] \[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2,s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

\NFolio{2}{79}A) 这些化简由 §\,21 的化简经一次缩并直接得到。型列 $K_\nu s_\nu(Ksu)^2$ 以化简子 $a_\nu s_\nu(asu)^2$ 与 $\theta_\nu s_\nu(\theta su)^2$ 为因子。由此，较高型 $K_\nu^2(Ksu)^2$、$K_\nu^2(Ksu)^3$ 按如下设式分解：\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) 型列 $(j\nu x)^2s_\nu$：化简子 $a_\nu^2s_\nu$ 来自 \[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\] $((j\nu x)^3,s,u)^2$：化简子 $a_\nu^2s_\nu$ 来自 \[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) 型 $\A_\nu(\A su)^2$ 与 $s_\nu(\A su)^2$：由公式 (27.)a 得化简子 $g_\nu$。

型 $\A_\nu s_\nu$：1) 由 $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$ 得化简子 $a_\nu^2s_\nu$；

2) 依公式 (27.)a，通过表达式 $(\A s\widehat{\nu x})^2$ 的双重化简而分解。

由此，较高型 $a_\eta s_\eta$ 分解。

D) 型列 $(aHu)^2s_\eta(asu)$：化简子 $a_\nu s_\nu(asu)^2$ 由对型列 $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$ 作双重化简得到；$(aHu)^2s_\eta(asu)^2$ 的化简由 $a_\nu s_\nu(asu)^2$ 与 $a_\nu s_\nu(asu)^3$ 得到。由此得到 $(a_\eta,s,u)^4$ 的化简。

型列 $a_\eta(aHu)s_\eta$：化简子为 $a_\nu^2s_\nu$；$a_\eta^2s_\eta$ 通过表达式 $(\A s\widehat{\nu x})^3$ 的双重化简得到，因为 $a_\eta^2s_\eta$ 并非由型 $a_\eta(aHu)s_\eta$ 的可化简项 $a_\nu^2s_\nu(\nu\nu_1x)$ 经缩并产生。

型列 $(a_\eta^2su)^2$：化简子 $a_\nu^2s_\nu$ 来自 \[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\] 型 $(a_\eta(aHu),s,u)$ 作为函数行列式上的转积而分解。

由此得到化简公式：\srcnumdisplay{(30.)}{\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots
\quad 0=a_\eta^2s_\eta.
\end{aligned}
}

\noindent\NFolio{2}{80}\emph{推论：}

1) $(j\nu x)^2s_\nu$、$\A_\nu s_\nu$、$\A_\nu(\A su)^2$，以及因而 $N_\nu(Nsu)^2$、$(aHu)^2(asu)s_\eta$、$a_\eta(aHu)s_\eta$、$a_\eta^2(Hsu)^2$，都是化简子；$a_\eta s_\eta$ 是可分解型，并在所有一次和二次缩并下化为可分解型。

2) 五阶型中的 $(5,\lambda)$、$(6,\lambda)$ 等不进入同 $s^2$ 的缩并。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 23.}\quad\emph{十阶型（系统 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ 同六阶型（系统 III）的缩并（§\,11）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

A) 型 $((\vartheta^2\nu x)^3,s,u)^2$、$((\vartheta^2\nu x)^3,s,u)^3$ 分解：\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\] 其余诸型或者以化简子为因子，或者是同可分解型的一次缩并。

B) 化简子为 $a_\nu^2s_\nu$ 与 $(\widehat{j\nu}su)s_\nu$。

C) 1. 型列 $(\theta Hu)^2s_\eta$：a) 化简子为 $(aHu)^2(asu)s_\eta$；b) 对型列 $(\theta gu)^3g_\nu$ 与 $g_\nu(agu)^3(bgu)^2(abu)$ 作双重化简。

由此得到较高型 $(\theta_\eta su)^3$、$(H_\vartheta(\theta Hu),s,u)^3$ 与 $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$ 的化简［后一型用来代替 $(H_\vartheta su)^4$］。

2. $((\vartheta\eta x),s,u)^4$：化简子为 $(a_\eta su)^4$。

3. $((\vartheta\eta x)^2,s,u)^3$：化简子 $s_\vartheta^2s_\nu$ 来自 $(\widehat{\vartheta\eta}su)^2(Hsu)$。型 $(\vartheta\eta x)s_\eta$、$(\vartheta\eta x)^2s_\eta$、$((\vartheta\eta x)^2,s,u)^2$、$\theta_\eta s_\eta$ \NFolio{2}{81}通过同可分解型 $a_\eta s_\eta$ 缩并而分解。

4. 型列 $H_\vartheta(\theta Hu)s_\eta$、$\theta_\eta(\theta Hu)s_\eta$、$H_\vartheta(\vartheta\eta x)s_\eta$、$\theta_\eta(\vartheta\eta x)s_\eta$：化简子为 $a_\eta(aHu)s_\eta$ 与 $a_\eta^2s_\eta$。

型列 $(\theta_\eta(\vartheta\eta x),s,u)^2$：化简子为 $a_\eta^2(Hsu)^2$［但 $(\theta_\eta^2(\theta Hu),s,u)^2$ 除外，因为它由项 $a_\eta^2(bsu)(Hsu)$ 经缩并产生］。

5. $(H_\vartheta(\vartheta\eta x),s,u)$、$(H_\vartheta(\vartheta\eta x),s,u)^2$：对 $a_\eta(aHu)s_\eta(abu)$ 与 $g_\vartheta(\theta gu)g_\nu$ 作双重化简。

型列 $(H_\vartheta(\vartheta\eta x),s,u)^3$：化简子为 $((\vartheta \nu x)^2,s,u)^2s_\nu$。

6. $(H_\vartheta(\theta Hu),s,u)$ 依 §\,3. 2), c)，通过同可分解型 $(\theta_\nu(\vartheta \nu x),s,u)$ 作一次缩并而分解；也就是说，通过对较低的可分解型 $(H_\vartheta su)^2$ 作双重化简：\srcfn{*)}{符号 $\equiv$ 表示略去了较低次数型的积。} \[
\begin{aligned}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{aligned}
\] 依 \NFolio{2}{82}1. 与 5. 作双重化简，得到公式：\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle
\begin{aligned}
0={}&\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)\\
&-\frac54\theta_\eta(\theta Hu)^2(\theta su)-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2,
\end{aligned}\\[0.55em]
(31.)&\displaystyle 0=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad
0\equiv H_\vartheta(\widehat{\vartheta\eta}su)(Hsu)-4\theta_\eta^2(Hsu).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{推论：}

1) $(\theta Hu)^2s_\eta$、$H_\vartheta(\theta Hu)s_\eta$、$\theta_\eta(\theta Hu)s_\eta$、$H_\vartheta(\vartheta\eta x)s_\eta$、$\theta_\eta(\vartheta\eta x)s_\eta$、$(H_\vartheta(\vartheta\eta x),s,u)$、$(\theta_\eta(\vartheta\eta x),s,u)^2$ 是化简子。

2) $s^2$ 不进入同六阶型中的 $(5,\lambda)$ 等的缩并。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 24.}\quad\emph{十一阶型（系统 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ 同七阶型（系统 III）的缩并（§\,12）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\] \[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\] \[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

\NFolio{2}{83}A) 通过同以符号 $\theta\cdot H$ 表示的相应诸型作一次缩并而化简或分解。

$(K_\eta(KHu)^2,s,u)$ 与 $(K_\eta(KHu)^2,s,u)^2$：依 §\,3. 2), a)，通过同 $K_\nu^2(Ksu)$、$K_\nu^2(Ksu)^2$ 缩并而分解。

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$：依 §\,3. 2), b)，由可分解型 $K_\nu^2(Ksu)^3$ 分解。

B) 型列 $(j\eta x)s_\eta$：化简子为 $(j\nu x)^2s_\nu$。

型 $H_j(\widehat{j\eta}su)(Hsu)$：化简子为 $(j\nu x)(\widehat{j\nu}su)^2$。

型 $H_j(j\eta x)(Hsu)$：通过用化简子 $(j\nu x)^2s_\nu$ 化简可分解型 $((j\eta x)^2,s,u)^2$（公式 (18.)a）而分解：\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\] C) 化简子为 $\D_\nu s_\nu$ 与 $\D_\nu(\D su)^2$。

D) 通过同以符号 $f\cdot H$ 表示的相应诸型作一次缩并而化简和分解。

E) 由 (30.)c 得到可分解型列 $(a_\sigma su)^2$ 的化简：\[
\begin{aligned}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{aligned}
\]
\noindent\emph{推论：} $s^2$ 不进入同七阶型的缩并。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 25.}\quad\emph{十二、十三、十四、十五阶型（系统 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ 同八、九、十、十一阶型（系统 III）的缩并（§§\,13--16）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：}

\noindent 十二阶。\[
\begin{adjustbox}{max width=0.98\linewidth}
$\displaystyle
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{A)}&
\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
&
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\\[1.0em]
\text{C)}&
\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
&
\end{array}$
\end{adjustbox}
\]
\noindent\emph{化简：} \NFolio{2}{84}由直接同化简子或可分解型缩并而产生的化简不再提及。

B) $((aHu)H_j,s,u)$ 与 $(a_\eta(aHu)H_j,s,u)$ 作为函数行列式上的转积而分解。

$(a_\eta(aHu)H_j,s,u)^2$ 的分解：对可分解型 $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$（§\,13 C）作双重化简：\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) 由公式 (31.) 得到可分解型 \[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{与}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\] 即积 $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ 与 $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$ 的化简：\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle 0\equiv\theta_\nu^2(\theta su)^2(Hsu),\qquad
0\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\[0.55em]
&\displaystyle 0\equiv a_\nu^2(asu)^2(bHu)^2(bsu)+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\[0.55em]
(32.)&\displaystyle 0\equiv\theta_\nu^3(\theta su)(Hsu)^2
\quad\hbox{由 }0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\\[-0.05em]
&\displaystyle\hfill(\hbox{化简子 }a_\eta^2(Hsu)^2).
\end{array}
\]

\noindent\emph{不可化简型。}

\noindent 十三阶。\[
\begin{array}{rl}
\text{A)}&((KLu)^3,s,u)^2;\ ((KLu)^3,s,u)^3,\\[0.25em]
\text{B)}&(L_jsu)^2,\\[0.25em]
\text{C)}&((aH^2u)^3,s,u)^2.
\end{array}
\]
\noindent 十四阶。\[
\begin{array}{rl}
\text{A)}&((aLu)^2L_j,s,u)^2,\\[0.25em]
\text{B)}&((\theta H^2u)^3,s,u)^2.
\end{array}
\]
\noindent 十五阶。\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{化简：} $(K_l(KLu)^3,s,u)^2$、$(H_\vartheta(\theta H^2u)^3,s,u)$、$((K,H\cdot L,u)^5,s,u)$ 依 §\,3. 2), c) 分解；也就是说，同时考察可分解型 $(K_l(KLu)^2,s,u)^3$、$(H_\vartheta(\theta H'u)^2,s,u)^2$、$((K,H\cdot L,u)^4,s,u)^2$。

\noindent\emph{推论：} $s^2$ 不进入同系统 III 的各个型的缩并。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 26.}\quad\emph{系统 $s_{IV}$。}\end{center}\nopagebreak[4]
\noindent 1) \emph{$s$ 同系统 I$\cdot$III 的缩并。}

\noindent\emph{化简：} 依前几节的化简（$(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}等），型 $(0,\lambda)$、$(1,\lambda)$、$(2,\lambda)$ 不容许同时作 I 与 III 的缩并；因此依 §\,18，为构造系统 $s_{IV}$，$f,\D,N$ 不以积进入缩并。

$j$ 不进入缩并，因为依同样的化简，与关于 $j$ 逆步的缩并 \[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{等等}
\] 相对应的是关于 $j$ 同步的缩并：\[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{等等}
\]

\noindent 2) \emph{$s$ 同系统 II$\cdot$III 的缩并} 也就是说，$s$ 同 $H\cdot(1,\lambda)$、$H\cdot(2,\lambda)$、$H\cdot(3,\lambda)$ 的缩并。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\[0.25em]
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4.\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4.\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\[0.25em]
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\[0.25em]
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{化简：} $\nu$ \NFolio{2}{86}与 $j$ 类似，不进入缩并。

B) 与 D)。$(a_\nu^2\cdot H,s,u)^4$ 和 $(\theta_\nu^2\cdot H,s,u)^4$ 由公式 (27.)c) 与 (29.)c) 分解，并须计及 $(gHu)^2=-\frac13s\cdot\sigma$：\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\] 由此，$(a_\eta(aHu)\cdot H,s,u)^4$、$(\theta_\eta(\theta Hu)\cdot H,s,u)^4$ 分解。

$(\theta_\nu^2\cdot H,s,u)^3$、$(\theta_\nu^3\cdot H,s,u)^3$，以及由此 $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$，依 §\,25 十二阶型 C) 分解。

\noindent 3) \emph{$s$ 同系统 III$\cdot$III 的缩并}，也就是说，$s$ 同系统 III 中如下型的缩并：\NFolio{2}{87}\[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad
(1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化简型：} \[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.45em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,\\[0.25em]
&((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化简：}

在符号 $\nu$ 与 $f$ 中阶数相同时，积 II$\cdot$III 应视为高于积 III$\cdot$III。

这些化简一部分由积之间的关系（合冲）产生，一部分则通过以相应的可分解型代替这些积，并化简这些型同 $s$ 的缩并而产生。（含逆变式的积一律略去，因为它们会转化为积。）

A) $f$ 为二次，符号 $\nu$ 为任意阶。依 §\,11 公式 (12.)，并经类似计算，有：\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*} 由此得：\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(\text{由 }3)),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(\text{由 }2)),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(\text{由 }1)),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(\text{由 }1)),\\
\end{align*} \[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{（由 7)），}
\] \begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(\text{由 }5)\text{ 与 }6)),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{由公式 (30.) b)}).
\end{align*} 对 \[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\] 的化简（公式 \NFolio{2}{88}(31.) 与 (32.)），连同公式 1) 至 11)，给出 $s$ 同如下各积缩并时的全部化简：这些积关于符号 $f$ 为二次，而关于 $\nu$ 为任意阶。

B) 符号 $f,\theta,j$ 中每次取两个所成的积；$\nu$ 为任意阶。依公式 (17.)、(18.)、(20.) 并经直接计算，有如下关系：\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{（直接计算，与 A 1) 类似）。}
\] 由此得：\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{（由 1) 与 A 6)），}
\] \begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{（由 3)、4) 与 A 8)），}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{公式 (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\text{由 }\theta_\nu^2(\theta\theta'\widehat{\nu_1x})\text{ 出发，推导与 }6)\text{ 类似}].
\end{align*} 由此得：\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(\text{由 }6)),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(\text{由 }8)),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(\text{由 }7)\text{ 与 }8)),
\end{align*} \[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{（公式 (18.)），}
\] \begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{公式 (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S\ 13. C)).
\end{align*} \NFolio{2}{89}这些公式一直推导到诸积可以极化为止；也就是说，缩并只会产生\emph{一个}新积，这是因为
\begin{center}
\begin{tabular}{rl}
a)&积同自身的缩并可化简，\\
b)&缩并所产生的其余积可化简
\end{tabular}
\end{center}
或导向逆变式（参看 §\,3. 2), a) 与 b)）。

公式 1) 至 5) 给出 $s$ 同由 $a_\nu\cdot\theta_\nu$ 经缩并产生的积作缩并时的全部化简，

公式 6) 至 10) 给出由 $a_\nu\cdot\theta_\nu^2$ 经缩并产生的诸积的化简。

依 §\,24 A)，并计及公式 6) 至 10)，$s$ 同由 $a_\nu^2\cdot\theta_\nu$ 产生的诸积的缩并均分解。

有：\begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*} 化简子 \[
 ((j\eta x)^2,s,u)^3
 \ [\hbox{由 }(\vartheta\eta\widehat{su})^2(Hsu).\ \S\ 23.\ C\ 3)],
\] \[
(H_j(j\eta x),s,u)^2\ [\S\ 24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S\ 24,\ C],
\] \[
(a_\sigma su)^2\ [\S\ 24,\ E]
\] 连同公式 11) 至 14)，给出由 $a_\nu\cdot\theta_{\nu_1}^3$、$a_\nu^2\cdot\theta_{\nu_1}^2$、$a_\nu^2\cdot\theta_{\nu_1}^3$ 产生的全部积的化简。

以上计算可以概括为如下\emph{结论}：

相对完备系统 $\modu{(\R,t)}$ 由以下 331 个型与子系统组成；我们随后还将它们按表格排列列出：\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{个型}\\
\text{系统 I}&6\ \text{个型}\\
\text{系统 II}&5\ \text{个型}\\
\text{系统 III}&117\ \text{个型}
\end{array}
\right\}
\quad
\begin{gathered}
\text{模 }(s,\varrho,t)\text{ 的相对完备系统}\\
[\text{\Go{\Here-table-1}{见表 I}}].
\end{gathered}
\] \[
\left.
\begin{array}{lr}
s&1\ \text{个型}\\
\text{系统 }s_I&35\ \text{个型}\\
\text{系统 }s_{II}&9\ \text{个型}\\
\text{系统 }s_{III}&125\ \text{个型}\\
\text{系统 }s_{IV}&32\ \text{个型}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{见表 II}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries 表 I（见第 90 页）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方横行中的数字表示关于 $x$ 的次数，最左侧竖行中的数字表示关于 $u$ 的次数。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries 表 I（见第 90 页）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方横行中的数字表示关于 $x$ 的次数，最左侧竖行中的数字表示关于 $u$ 的次数。）\end{center}
\endgroup
\end{landscape}

\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 表 II（见第 90 页）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方横行中的数字表示关于 $x$ 的次数，最左侧竖行中的数字表示关于 $u$ 的次数。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 表 II（见第 90 页）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方横行中的数字表示关于 $x$ 的次数，最左侧竖行中的数字表示关于 $u$ 的次数。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries 表 II（见第 90 页）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方横行中的数字表示关于 $x$ 的次数，最左侧竖行中的数字表示关于 $u$ 的次数。）\end{center}
\endgroup
\end{landscape}

\PaperStart{3}{1910}{关于 n 个变量的型的不变量理论}\NFolio{3}{101}

\setcounter{footnote}{0}

\begin{center}
{\Large\bfseries 3. 关于 $n$ 个变量的型的不变量理论\srcfn{1)}{1909 年在萨尔茨堡自然科学家集会上所作的报告。}}\par
\vspace{1.2em}
埃米·诺特（埃尔朗根）\par
\medskip
Jahresbericht d. DMV 19 (1910)，第 101--104 页
\end{center}

\vspace{1em}
在 $n$ 个变量的型的射影不变量理论中，主问题已经解决：型系统的有限性已经得到证明。然而，还有一系列进一步的问题并未被处理，即那些涉及研究型之间联系的方法的问题。我愿意简短地报告我在这些问题上得到的结果；但为清楚起见，我先在已知的三元领域中概述这些问题。

\protect\Example{97}\leavevmode\NFolio{3}{102}我首先想到的是符号方法的两个基本定理：其一，所有不变构成式都可以用符号表示；其二，所有存在于不变量之间的关系，都由少数符号恒等式的逐次应用得到。因此，符号方法给出全部关系，而不必离开不变量的领域。\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. §\,6. (Leipzig, Teubner, 1889.)} 建立在这些定理之上的，是生成型的各种过程、符号性的缩并过程以及非符号性的微分过程、级数展开理论，等等。在这里我还应提到我在博士论文中证明的一个定理，\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. §\,1. (Crelle's Journal 第 134 卷, 1908.)} 即所有缩并都可以由两种可能的“同步”缩并逐次应用而生成；对于符号乘积 $s_x t_x u_\sigma u_\tau$，这里所谓的两种缩并，是指 $(stu)$ 与 $(\sigma\tau x)$。在这个定理之上，可以像在二元领域中那样建立化简子的理论以及型系统化简的理论；我在博士论文中已经说明了这一点。

现在转到 $n$ 元领域时，甚至符号方法的第一个定理也只在有条件的意义下成立。众所周知，已经在四元型中，除点坐标与平面坐标 $x$ 和 $u$ 之外，还出现线坐标 $p_{ik}$，即由两行点坐标形成的子行列式。类似地，在 $n$ 元领域中有变量行 $p_\varrho$，其各个元素是由 $\varrho$ 行 $x$ 形成的子行列式；也有符号行 $S^\varrho$，其元素像由 $\varrho$ 行与 $u$ 同步的行 $s$ 形成的子行列式那样运作。由行列式给出的符号表示，只在把符号行 $S^\varrho$ 分解为行 $s$ 并把这些行分配到不同的行列式中时才已知成立；只有那些依赖于 $S^\varrho$ 的行列式组合才有真正意义。但哪些行列式组合具有这种性质并不能一览而知；由此，三元领域中提到的所有其他定理也就失效了。

我现在要陈述一个简单原则；借助它可以得到\emph{显含行 $S^\varrho$ 的符号表示}，并由此也重新获得其余定理。这是熟知的对应矩阵定理的一个应用：“每一个变量行 $p_\varrho$ 都与另一个行 $q_{n-\varrho}$ 一一对应；后者的各个元素是由 $n-\varrho$ 行 $u$ 形成的子行列式，而这些行通过方程 $(u\mid x)=0$ 与 $\varrho$ \NFolio{3}{103}行 $x$ 相联系。”相应地，每一个符号行 $S^\varrho$ 都配以另一个 $S_{n-\varrho}$，它的行为仿佛由 $n-\varrho$ 行与 $x$ 同步的行组成。这个定理还容许一个适合应用的第二表述：“对于每一个矩阵积 $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$\srcfn{1)}{也就是说，对于由 $\varrho$ 行 $v$ 组成的矩阵和由 $\varrho$ 行 $y$ 组成的矩阵，取相应行列式乘积之和。}，若第二个矩阵的行与第一个矩阵的行逆步，则有一个行列式与之对应；反过来，每一个行列式也可以变换为具有预先指定行数 \protect\Example{59}$\varrho$ 的矩阵积。”于是，行列式与矩阵积表现为完全等价，符号方法的第一个定理获得如下形式：“所有不变构成式都可以由矩阵积作符号表示。”由两个符号行 $S^\sigma$, $T^\tau$，借助变量行，现在很容易形成\emph{显含}这些符号行的矩阵积，从而表示形如 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ 的不变构成式，即：\srcnumdisplay[3.2em]{(1)}{\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
  \qquad (\lambda=1,2\ldots\tau\ \text{或}\ n-\sigma).
}

\noindent 更重要的是逆命题：\emph{所有不变构成式都能显式地由矩阵积表示}，因此上述过程就是二元和三元缩并过程的推广。为了证明这个逆命题，必须把符号方法的第二个定理转移到 $n$ 元领域；也就是说，必须建立所有独立不可分解的恒等式的全体，在这些恒等式中所有行 $S^\varrho$, $p_\varrho$ 都被看作不可分解的。这些恒等式来源于只含行 $x$ 与 $u$ 的已知恒等式，\srcfn{2)}{E. Pascal, Memorie d. R. Acc. d. Lincei. (4) 5 (1888), 第 375 页.} 其方式是用矩阵的若干乘积定理取代行列式的乘积定理，并且恰恰借助这些乘积定理把不同的矩阵积合并为一个矩阵积。这样得到两个对偶公式；这里只给出其中一个：\srcnumdisplay[3.2em]{(2)}{\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
}

这些公式中唯一包含的特殊化，即出现一个行 $x$，是不可避免的；因为对于完全一般的符号行与变量行，我们会得到一个“分解恒等式”，即一个把行 $p_\varrho$ 分解为各个行 $x$ 的恒等式。分解恒等式最简单的特殊情形，Clebsch 已在他的“Fundamentalaufgabe \NFolio{3}{104}der Invariantentheorie”中用于导出级数展开中的基本协变式。借助这些恒等式------它们调解从非显式行列式表达式到矩阵积的过渡------事实上可以证明，所要求的显式符号表示正是由矩阵表示得到的。

对于缩并过程，却有一个与三元领域完全类似的定理；化简定理也同样可以以类似方式建立起来。如果在 (1) 中把数 $\lambda$ 称为缩并的缺陷，并称 $\sigma=\tau$ 的缩并为同步缩并，\emph{那么所有缩并都可以由缺陷为 1 的同步缩并逐次应用而生成}。这个定理的证明本质上基于这样一个事实：最一般的型可以由“正规型”代替；所谓正规型，就是在应用所有不变微分运算时恒等为零的型。在四元领域中，这后一事实已由 Mertens\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. 第 98 卷, 1889.} 证明；我们对于最一般微分运算的知识------众所周知，它们是把缩并过程中的符号行替换为微分符号而产生的------使我们能够借助分解恒等式，几乎逐字地把 Mertens 的证明转移到 $n$ 元领域。

\PaperStart{4}{1911}{关于 n 个变量的型的不变量理论}\NFolio{4}{118}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 关于 $n$ 个变量的型的\\
不变量理论\footnote{参见向萨尔茨堡自然科学家大会提交的一则简短通讯。Jahresbericht d. deutsch. Math.-Vereinigung. 第 19 卷, 第 101 页。}}\par
\vspace{0.5em}
\emph{埃米·诺特}小姐（埃尔朗根）\par
\medskip
\rule{0.22\linewidth}{0.4pt}\par
\vspace{0.7em}
Journal f. d. reine u. angew. Math. 139 (1911)，第 118--154 页
\end{center}

\begin{center}
\textbf{引言。}
\end{center}
在 $n$ 个变量的型的射影不变量理论中，一旦越出二元和三元领域，与主问题------型系统有限性的证明------相邻接的问题几乎还没有被处理。这些问题涉及型之间的相互依赖关系，以及控制这种型间联系的方法。正如在二元和三元领域中已经完全证明的那样，这些方法本质上依赖于 Study 称为“符号方法的基本定理”的两个定理，即型的符号可表示性定理与符号恒等式定理。\footnote{E. Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. §\,6. 关于这些基本定理也出现在特殊变换群的不变量理论中，参见 Study, \emph{Das Apollonische Problem} (Math. Ann. 第 49 卷 [1897]) 以及 \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, 第 10 卷 [原文：1] [1909]).} 后一个定理说，在整不变构成式之间存在的一切关系，都是由少数符号恒等式的逐次应用得到的；因此，符号方法并且只有符号方法，能在不离开不变量领域的情况下认识型之间的联系。

Gordan 在他的埃尔朗根纲领中\footnote{P. Gordan, Über das Formensystem binärer Formen, 第 46 页 (Leipzig, Teubner, 1875).} 已经指出，向 $n$ \NFolio{4}{119}个变量过渡的困难在于：符号方法的第一个定理不再以其一般形式成立。在 $n$ 元领域中，众所周知，会出现较高阶变量行 $p_\rho$\footnote{记号见 §\,1。}，并且相应地出现较高阶符号行 $S^\rho$；无论是像 Clebsch 最初那样\footnote{A. Clebsch, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, 第 XVII 卷, 1872).} 从含有任意多个行 $p_\rho$ 的型出发，还是按照 F. Deruyts 与 A. Capelli\footnote{参见 A. Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), §\,22--24 以及那里所引文献。} 从只含任意多个同步行 $x$ 的型出发，都会到达这些行。显含行 $p_\rho$, $S^\rho$ 的符号表示\footnote{“显式表示”的较精确定义见 §\,2。} 并不存在；必须把 $p_\rho$, $S^\rho$ 分解为各个行 $x$ 以及与之逆步的行 $s$，再把这些行分配到不同的行列式中。确实，可以借助微分条件（参见公式 (19.)）来检验一个给定的行列式组合是否只依赖于行 $p_\rho$, $S^\rho$；但这样做并不能概览不变构成式的全体以及生成它们的过程。\footnote{Study 所作的一个在计算上很有价值的符号学发展（由 F. Engel 通报，Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, 第 126 页；四元领域见 E. Study, \emph{Geometrie der Dynamen}, 第 135 页）在我们的意义下也不是显式表示。例如，它很难导向生成这些型的非符号微分过程。}

下面我们将在 §§\,2 和 6 中说明，借助“对应矩阵定理”\footnote{除 Graßmann 1862 年的 Ausdehnungslehre 第 112 号外，最早见 A. Brill, über zwei Berührungsprobleme, §\,2 (Math. Ann. 第 4 卷, 1871).}，通过用“矩阵积”表示来取代行列式表示，第一个基本定理如何恢复其一般性。在 §\,2 中证明，每一个显含行 $S^\rho,p_\rho$ \NFolio{4}{120}的矩阵积都是基型的一个不变构成式；而 §\,6 中给出的逆命题------每一个不变构成式都可以显式地由矩阵积表示------只有通过第二个基本定理的转移（§§\,3--5）才得以实现。

对于只含变量行 $x$ 的型，这个定理是已知的。\footnote{E. Pascal, Giorn. di mat. 26 (1888), 第 33, 102 页; Rendic. d. Accad. d. Linc. (4) 4 (1888), 第 119 页; 同刊 Mem. (4) 5 (1888), 第 375 页.} 一般问题，即建立把所有行 $S^\rho,p_\rho$ 视为不可分解时的不可分解恒等式全体，是由 Study 提出的；\footnote{“Methoden \ldots{}”, 第 204 页, 注 17).} 同时，他把出现的恒等式数目看作 $n$ 元领域中方法困难程度的一种度量。既然现在可以把所有恒等式合并在一个公式 (36.) 中，这一困难至少被压缩到最小。在应用中，经常出现的却是 (36.) 的若干突出的特殊情形，例如 (20.)、(21.)，其特征在于它们不必代入新行便容许显式表示；或者公式 (31.)，称为“分解恒等式”，因为在其中一行 $p_\rho$ 似乎被分解为若干行 $y$。

\protect\Example{96}在这两个基本定理之上，进一步的理论便可以容易地建立起来。第一个定理直接给出生成型的过程，即符号缩并过程和非符号微分过程，\footnote{在论文 “Invariante Gebilde von Nullsystemen” (Sitzungsber. d. Ak. d. Wiss. Wien, 第 97 卷, 第 IIa 部, 1888) 中，Mertens 通过另一条不能直接推广的路径得到了四元缩并过程。那里出现的 6 个行 $S^2$ 的交错不变量，与我们这里应用一次代换 (11.) 所产生的不变量，相差一个由偶不变量构成的聚合。四元缩并过程的一个特殊情形也见于 P. Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. 第 56 卷, 1903).} 而分解恒等式则在这些过程中消去所有等价的过程（§\,6）。对微分过程的认识进一步给出“正规型”概念向 $n$ \NFolio{4}{121}元领域的转移；并且借助 Mertens\footnote{F. Mertens, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. 第 98 卷. 第 IIa 部. 1889.)} 在四元领域给出的证明方法，得到一个定理：一个不变构成式系统可以由一个等价的正规型系统代替（§\,7）。在后一假设下，我在博士论文中\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (本刊第 134 卷, 1908)} 证明了三元缩并过程可以由两个基本缩并逐次应用而生成。在这个定理以及级数展开理论的基础上，我又引入“型列”概念，发展了型系统的主要化简定理。完全类似地，在 $n$ 元领域中，缩并过程可以由 $n-1$ 个基本缩并生成（§\,8），并且可以建立化简定理（§\,9）。

\paragraph{附记。} 在萨尔茨堡通报之际，维也纳的 E. Müller 教授提醒我注意，本论文所依据的矩阵积计算，在原则上与 Graßmann 扩张论的演算相同。\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Ersten Bandes zweiter Teil: Die Ausdehnungslehre von 1862. In Gemeinschaft mit H. Graßmann d. Jüngeren herausgegeben v. Fr. Engel (Leipzig, Teubner 1896).} 的确，Graßmann 的“组合积” $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ 可以看作由这些行给出的矩阵（参见 §\,2）；更具体地说，“递进积”就是由这些行本身组成的矩阵，“逆进积”是由所配行 $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$ 组成的矩阵；而对应于“混合积”的矩阵，则在若干行 $S$ 通过代换 (9.) 合并为新的行 $P,Q$ 时产生。我们的“所配行”对应于 Graßmann 的“补”，我们的“矩阵积”对应于“阶数为 0 的混合积”。

在这种对应下，1862 年 Ausdehnungslehre 第 113 号给出的展开，便与我们公式 (32.) 的对偶公式相同。在特殊情形 $\rho=1$ 下，(32.) 化为 (17.)，对偶公式化为 (\NFolio{4}{122}16.)。Müller\footnote{E. Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; 第 118 卷. 第 IIa 部. 1909 年 7 月), 定理 16 和 18.} 最近正是从 Graßmann 展开的这些特殊情形导出了上面提到的恒等式 (20.)、(21.)。

与 Graßmann--Müller 的推导相比，我们的推导同时还给出了恒等式完备性的证明；对于这里所考察的问题，这一点似乎是本质所在。而且，我们的推导从 (20.)、(21.) 进一步到达最一般的不可分解恒等式 (36.)；这些恒等式此前似乎尚未被注意到。

\section*{§\,1. 记号和定义。已知结果概述。}
照通常做法，我们用变量行 $x$ 表示元素行 $x_1,x_2,\ldots,x_n$；类似地，用变量行 $p_\rho$（$\rho=1,2,\ldots,n-1$）表示 $\binom n\rho$ 个元素 $p_{i_1i_2\ldots i_\rho}$ 组成的行，其中 $p_{i_1i_2\ldots i_\rho}$ 表示由 $\rho$ 行 $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$ 组成的矩阵所形成的 $\binom n\rho$ 个行列式，\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n)
\] 按照对应矩阵定理，\footnote{例如参见 Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, 第 I 卷, 第 99 页.} 每一个行 $p_\rho$ 都通过下列对该行每个元素有效的关系，一一对应地配以第二个行 $q_{n-\rho}$：\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1}
\end{equation} 其中 $i$ 和 $j$ 各自按顺序排列，并且合在一起构成数 1 到 $n$ 的一个完全排列。行 $q_{n-\rho}$ 由 $\binom n\rho$ 个 $(n-\rho)$ 阶行列式 $q_{j_1j_2\ldots j_{n-\rho}}$ 组成，这些行列式由 $n-\rho$ 行 $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$ 组成的矩阵形成，而这些行与 $x$ 逆步。这些行满足 $\rho\cdot(n-\rho)$ 个条件方程：\begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2}
\end{equation} 我们将假定它们按 Clebsch\footnote{前引文 §\,5。} 的方式归一化，使得在 \NFolio{4}{123}(1.) 中本来会出现的比例因子等于一。

按照 Clebsch\footnote{前引文 §\,12。}（也同样按照 F. Deruyts 和 A. Capelli 后来的研究，参见引言），最一般的型可以化归为这样的型：对于 $n-1$ 种行 $p_\rho$ 中的每一种，至多只含一个；因而它们可以用符号表示为 \begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3}
\end{equation} 其中，类似于 (2.)，我们置 \[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\] 由于行 $p_\rho$ 的元素之间存在非线性的恒等关系，符号行 $S^\rho$ 可以被归一化，使其满足完全相同的恒等式；因此它们的行为就像由一个 $\rho$ 行矩阵的行列式组成，而该矩阵的行 $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ 与 $x$ 逆步。\footnote{Clebsch, 前引文 §\,4。} 因而，每一个行 $S^\rho$ 都可以通过关系 \begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4}
\end{equation} 一一对应地配以另一个 $S_{n-\rho}$，其中 $i$ 与 $j$ 仍各自按顺序排列，并且恰好穷尽数 1 至 $n$。行 $S_{n-\rho}$ 的元素 $S_{i_1i_2\ldots i_{n-\rho}}$ 的行为，像是由 $(n-\rho)$ 行 $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ 形成的行列式；这些行与 $x$ 同步，而行 $s$ 与 $\sigma$ 之间由 $\rho\cdot(n-\rho)$ 个条件相连：\begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho)
\tag{5}
\end{equation} 由关系 (1.) 与 (4.)，(3.) 的每个因子都有以下等价的四重符号表示：\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6}
\end{equation} \footnotetext{参见 Clebsch, 前引文 §\,5。} 其中，在以下一切地方，$(S^\rho q_{n-\rho})$ 与 $(S_{n-\rho}p_\rho)$ 总是行列式 $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ 与 $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$ 的缩写；由 Laplace 展开可知，它们只依赖于行 $S^\rho,q_{n-\rho}$，或分别依赖于 \NFolio{4}{124}$S_{n-\rho},p_\rho$，正如上述记号所意图表示的那样。根据前面的讨论，表达式 $(S^\rho\mid p_\rho)$ 与 $(q_{n-\rho}\mid S_{n-\rho})$ 是行 $s$ 与 $x$ 的矩阵的乘积，或行 $u$ 与 $\sigma$ 的矩阵的乘积；这里所谓矩阵积，是指相应行列式乘积之和，也就是乘积矩阵的行列式值。

一个符号行（或变量行）所属的特征数 $\rho\cdot(n-\rho)$，按照 Clebsch 的说法，称为该行的权；\footnote{前引文 §\,11。} 数 $\rho$ 给出行 $s$ 的数目，称为上权指标；数 $n-\rho$ 给出行 $\sigma$ 的数目，称为下权指标。由关系 (4.) 可知，一个符号行可以在同一个关系中一次带上权指标出现，另一次带下权指标出现；相应行 $p_\rho$ 与 $q_{n-\rho}$ 的出现也是如此。最后还要说明：一般地，我们把其配属矩阵由行 $x$ 组成的较高阶变量行记为 $p$，把其矩阵由行 $u$ 组成的记为 $q$；与 $x$ 同步的符号行用小希腊字母 $\sigma,\tau,\alpha,\beta$ 表示；与 $u$ 同步的符号行用小拉丁字母 $s,t,a,b$ 表示；其余所有符号行则用带权指标的大拉丁字母表示，如 $S^\sigma$, $T^\tau$, $A^\rho$ 或 $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$。与上权指标或下权指标相对应，我们也把一个行的各个元素写成带上标或下标的形式，如 (4.) 中所示。

\section*{§\,2. 用矩阵积表示。}
以下所谓“矩阵积”，始终是指两个行数相同的矩阵的相应行列式乘积之和；第二个矩阵的行与第一个矩阵的行互为逆步。每个矩阵的行可以：1. 单独给出；2. 如 (6.) 中那样合并成一个行 $S^\rho$；3. 合并成若干不同的行 $S^{\rho_1},S^{\rho_2}\ldots$。矩阵积仍用 (6.) 中的符号 $(\ \mid\ )$ 表示。表示式 \NFolio{4}{125}(6.) 是对应矩阵定理的第二种表述的特殊应用：“每一个 $\rho$ 行矩阵积 $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ 都配以一个行列式；反过来，每个行列式也可配以一个具有预先给定行数 $\rho$（$\rho=1,2,\ldots,n-1$）的矩阵积。”\footnote{当 $\rho>n$ 时矩阵积已知为零；当 $\rho=n$ 时它化为两个行列式的乘积。} 实际上，只须把各行 $y$ 合并为一行 $p_\rho$（或把各行 $v$ 合并为一行 $q_\rho$），再执行 (1.) 给出的代换，便可在给定的矩阵积和行列式之间来回过渡。行列式的值并非由单个元素立即给出，而是经 Laplace 展开才得到。因此行列式表示与矩阵积表示等价，于是关于型的符号可表示性的定理（第一基本定理）也可写成如下形式：

\emph{定理 I：} “所有不变构成式都可以符号地表示为矩阵积；反过来，所有矩阵积都是不变构成式。”\footnote{当然，对给定基型的不变构成式，只是那些依赖于符号行 $S^\rho\ldots$ 的矩阵积聚合。}

矩阵积表示克服了行列式表示所造成的非显式表示的根本困难。\footnote{参见引言。} “显式表示”是指最终表达式只含行 $S^\sigma,T^\tau,\ldots$ 本身，或只含由这些行唯一导出的行 $R^\rho$，而不再含有各个组成行 $s,t,\ldots$。在 §\,6 中，对于只依赖于符号行 $S^\sigma,T^\tau,\ldots$ 的所有不变构成式，我们将得到关于这些符号行的显式表示，并从而把生成过程，即缩并过程和微分过程，转移到 $n$ 元领域。显式表示之所以可能，是因为只有最简单的矩阵积才逐一对应于行列式表示中的行列式；其余矩阵积则把若干行列式组合成一个单一表达式。若把符号行和变量行分解为单个行 \NFolio{4}{126}$s,u,x$，则按通常形式的第一基本定理，必然出现行列式聚合。反过来，表示给定基型的不变构成式的一切行列式聚合都可组合为显式矩阵积；这一点要用第二基本定理来证明（§\,6）。

为了由两个符号行 $S^\sigma,T^\tau$，借助变量行，得到基型 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ 的一个显含所有行的不变构成式（缩并过程），只须按照本节开头的定义构造第三种矩阵积：\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7}
\end{equation} \footnotetext{数 $\lambda$ 总是取到最后所示两个数中较小者。} 展开 (7.) 得到
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8}
\end{equation}
\endgroup
也就是说，它只依赖于行 $S,T,q,p$。这里 $\eps=\pm1$\footnote{此记号以下始终保留。}，而求和应这样理解：每一行 $S\ldots$ 的指标各自按正序排列；对于每个组合 $i_1i_2\ldots i_{n-\lambda}$，$k$ 与 $l$ 分别遍历数 $i$ 的此时尚可能的全部排列。进入 (7.) 的数 $\lambda$，在 $\sigma\geqq\tau$ 的情形下称为缩并的缺陷；这一限制的理由将在 §\,6 中出现。

出现在 (7.) 中的两个矩阵的行列式，可以看作新行 $Q^{n-\lambda},P_{n-\lambda}$ 的元素；其配属行分别为 $Q_\lambda,P^\lambda$。由 (8.)，这些行 $Q,P$ 可分别由原来的 $S$ \NFolio{4}{127}与 $q$、$T$ 与 $p$ 表出。我们用下列等式表示：\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{或者}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{或者}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9}
\end{equation} 考虑到 (4.)，与 (6.) 类似，矩阵积 (7.) 有等价的四重符号表示：\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10}
\end{equation} 还可对 (7.) 进行进一步的新行代换，令 \begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11}
\end{equation} 这里同样由 (8.) 知道，行 $R$ 的元素的乘积可唯一地通过行 $S$ 与 $T$ 表出。代换 (9.) 和 (11.) 将特别在对 (7.) 再同其他行缩并时使用。

矩阵表示使我们能够以不变形式写出行 $p_\rho$ 的元素之间的二次关系（众所周知，其余关系都由此推出），从而也能按 §\,1 写出符号行 $S^\rho$ 满足的、关于基型系数线性的关系。这些恒等式是 \begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12}
\end{equation} \footnotetext{参见 Study 在 Graßmann 著作第一卷第二部第 510 页所作附录（量 $S^\rho$ 为简单量的条件）。} 其中 $p$ 与 $q$ 看作任意量。我们将在 §\,5 中看到，缺陷数 $\lambda$ 为奇数的恒等式是较高缺陷恒等式的后果。关系 (12.) 直接由关系 (5.) 推出，因为有 \[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\] 应用乘积定理后，由 (5.) 得到一个消失的 $(n-\lambda)$ 行行列式。恒等式 (12.) 说明：为求出缩并的一切类型，只要缩并在每个变量行中为线性的型的乘积即可；或者，按 §\,6，归一化型 $(S^\rho\mid p_\rho)^m$ 不具有关于系数为线性的不变构成式。

\NFolio{4}{128}条件 (12.) 也足以刻画行 $p_\rho$。因为 $p_\rho$ 的各元素是某矩阵行列式这一性质是不变性质，所以必须能不变地表达；而由定理 VI，条件 (12.) 给出对 $p_\rho$ 可能有的最大不变限制，即以行 $p_\rho$ 为系数构成的线性型完全没有不变构成式。

\section*{§\,3. 符号恒等式\footnote{问题的表述及文献参见引言。}。}
现在必须转移符号方法的第二基本定理，也就是列出所有不可约、不可分解的恒等式；在这些恒等式中，所有行 $S^\rho,p_\rho$ 都被看作不可分解的量。还要约定：按照符号行和变量行的含义，凡由把变量行 $p_\rho$ 特殊化为 $p_{\rho-1}y$ 并把某个系统恒等式应用到所得表达式而得到的恒等式，均视为复合的；另一方面，含有 $k$ 个符号行的恒等式，即使由上述过程从含较少符号行的恒等式导出，也仍算作不可分解。行 $S^\rho,p_\rho$ 不必已经在恒等式中显式出现；只要证明出现的矩阵积仅依赖于这些行，就足以把它们解释为不可分解量。不过我们将证明，在这里也总能通过（部分地）使用代换 (11.) 得到显式表示。一般恒等式由矩阵表示原则，从 Pascal 给出的特殊恒等式得到；这些恒等式只含行 $x$ 与 $u$，并且直接转移了 Study 在三元领域所给的恒等式：\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15}
\end{align} \NFolio{4}{129}由 (13.) 与 (15.) 还可通过代换 $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$ 以及 $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$ 得到两个恒等式；按我们的解释，它们不应看成实质上不同。(14.) 表示行列式的乘积定理；现在说明如何用适当构成的矩阵乘积定理系统代替 (13.) 与 (14.)，以及对偶地代替 (15.) 与 (14.)。一次对 $\rho$ 行矩阵、一次对 $(\rho-1)$ 行矩阵写出乘积定理，有 \[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\] \[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1});\end{aligned}
\] 于是得到下列乘积定理系统，其中 $\rho=2,3,\ldots n$：\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16}
\end{equation} \footnotetext{恒等式 (16.) 也可看作从 $\rho$ 个变量的领域移用过来的恒等式 (13.)。} 当 $\rho=n$ 时，(16.) 化为 (13.)；若继续特殊化 $p_{n-1}=y^{(2)}p_{n-2}$、$p_{n-2}=y^{(3)}p_{n-3}$ 等，并把恒等式 (16.) 应用于表达式 $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$、$(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$ 等，就从 (13.) 得到 (14.)。因此，按照我们的定义，恒等式 (14.) 由恒等式 (16.) 复合而成；也就是说，系统 (16.) 与恒等式 (13.) 和 (14.) 等价。系统 (16.) 满足一般恒等式所要求的条件之一：它把行 $p_{\rho-1}$ 作为不可分解的量包含在内，同时又将其显式表示出来。它是满足这一要求且仅满足这一要求的唯一系统。因为我们不能由行 $a,x,p$ 构成其他行列式或矩阵乘积；而这些式子之间也不可能存在独立于 (16.) 的关系，否则消去 $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$ 后，就会得到 $\rho$ 个（$\rho\leqq n$）表达式 $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1})$ 之间的一个关系，但根据 (13.)，至少要有 $n+1$ 个这样的表达式才能构成一个关系。由类似的考察，可得到与 (15.) 和 (14.) 等价的系统：\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17}
\end{equation} \NFolio{4}{130}为了从 (16.) 过渡到任意行 $A^{\rho_1},B^{\rho_2},\ldots,x,p$ 之间的恒等式，注意：一旦把 $A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$、$B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$ 等分解，这些恒等式必须与 (16.) 相同；并且只要各个表达式属于 (16.) 中的类型，最终表达式也只能借助 (16.) 所规定的运算组合而成。因此，若设 \begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\leqq n
\tag{18}
\end{equation} 则有 \begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*} 每一个单独的和（但仅其一部分则不然）确实把行 $A^{\rho_1},B^{\rho_2}\ldots$ 作为不可分解量包含在内，因为它满足为此必要且充分的条件：\footnote{Capelli, 前引文 §\,23 给出充分条件：$\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$。由此，按 Wellstein（Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) §\,3）应用 Poisson 括号过程，最简单地得到必要且充分的条件。} \begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19}
\end{equation} 还须说明它也显式包含所有行。若置 $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$，则由 (16.) 与 (10.) 得 \begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*} \NFolio{4}{131}对其余各和作同样计算，继而因各行已由权指标区别，再置 $B^{\rho_2}=A^{\rho_2}$、$C^{\rho_3}=A^{\rho_3},\ldots$，即得所需恒等式：\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20}
\end{equation} 并由 (17.) 得到对偶恒等式：\begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21}
\end{equation} \emph{定理 II.} 由 (20.) 与 (21.) 已穷尽行 $A^{\rho_i},x,p$ 之间，分别行 $A_{\sigma_i},u,q$ 之间的所有不可分解恒等式；同时也穷尽那些不用执行代换 (11.) 便容许显式表示的不可分解恒等式。

第一部分由导出 (20.) 与 (21.) 的讨论而来；第二部分则来自两个符号行之间不存在如下恒等式：\[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\] 其中 $\rho\leqq\tau\leqq\sigma$ 且没有一个行的权为 $1\cdot(n-1)$。其余关于 $\rho,\tau,\sigma$ 的假设可通过交换行名归约到这一情形。该不可能性可通过把 (8.) 在特殊化 $q_\rho=lM^{\rho-1}$、$q_{n-\tau}=lN^{n-\tau-1}$ 下展开来验证，例如取 $l_1=1$、$M^{2,3,\ldots\rho}=1$、$A^{\rho+1,\ldots\rho+\sigma}=1$，而行 $l,M,A$ 的其余元素为零，$N$ 与 $B$ 任意。把任意行间恒等式中的 $p_\tau$ 分解为 $y^{(1)}y^{(2)}\cdots y^{(\tau)}$ 后，它们化为由 (20.) 复合而成的恒等式；因此只要说明 (20.) 可由仅含两个符号行的恒等式生成，第二部分即证。事实上，由 \begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{其中 }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a}
\end{equation} 再特殊化 $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$，即用 \[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{其中 } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\] 便得到含三个符号行的 (20.) 型恒等式；继续特殊化 $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ 等，即得一般的 (\NFolio{4}{132}20.)。因此，由两个符号行与两个任意变量行之间的恒等式没有显式表示，可以推知在任意多个符号行的情形也没有显式表示，只要变量行中不含行 $x$ 或 $u$。

\section*{§\,4. 分解恒等式。}
现在考虑任意符号行和变量行之间最一般的恒等式：在其最终表达式中，不执行代换 (11.)，某个行 $p_\tau$ 分解为个别行 $y^{(1)}\cdots y^{(\tau)}$ 出现；我们称这些恒等式为“分解恒等式”。依照上一节末尾的说明，先在只有两个符号行的情形中确定它们，也就是展开表达式 $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$。令 \begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22}
\end{equation} 关于数 $\rho,\sigma,\tau$ 必须区分四种情形：\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma,
\end{array}
\] 先取第一种情形；其余情形随后由此简述。由 (20.)、(10.) 与 (9.)，当把行 $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ 分解为 $y^{(1)}$ 和 $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ 时，得到 \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23}
\end{equation} (23.) 的最后一项仍恰有原表达式的形式，只是 $\sigma$ 被 $\sigma-1$、$\tau$ 被 $\tau-1$ 代替。因此在 $\tau\leqq\sigma$ 时可连续应用运算 (23.) 共 $\tau$ 次，并结合 (10.)，得到 \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24}
\end{equation} 求和号下每项又是原来类型的表达式；其中 $\rho$ 换为 $\rho-1$，$\sigma$ 换为 $\sigma-i_1+1$，$\tau$ 换为 $\tau-i_1$，因而条件 \NFolio{4}{133}1) 更强地满足。既然 $\tau\leqq\rho$，可把运算 (24.) 再应用 $\tau$ 次，得到所需的分解恒等式：\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25}
\end{equation} 对于符号因子 $\eps$，由 (24.) 得 \begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26}
\end{equation} 其中须置 $i_0=0$。(25.) 中求和号的含义是：对每个组合 $i_1i_2\ldots i_{\alpha-1}$，其中 $i_1<i_2\cdots<i_{\alpha-1}$，附加满足 $i_{\alpha-1}<i_\alpha\leqq\tau$ 的所有值 $i_\alpha$。由 (26.) 容易验证，(25.) 中每个单独的和满足与 (19.) 类似的微分方程 \begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1)
\tag{27}
\end{equation} 因而只依赖于行 $p_\tau$。于是分解恒等式是行 $A,B,q,p$ 之间的不可分解恒等式；其显式表示将在下一节再讨论。

在情形 2) 中，运算 (23.) 同样可应用 $\tau$ 次，但运算 (24.) 在第 $\rho$ 次应用后停止。因此 (25.) 的最终表达式中的第一个求和号必须换为 $\sum_{\alpha=0}^{\rho}$。在情形 3) 与 4) 中，运算 (23.) 只能进行 $\sigma$ 次；此时代替 (24.) 的关系是 \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28}
\end{equation} 重复 (28.) 共 $(\tau-\sigma)$ 次，且求和号相应变为 $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$（这由对 (28.) 中求和项作 $(\sigma-i_1+1)$ \NFolio{4}{134}次 (23.) 可见），便给出 (25.) 中属于指标 $\alpha=\tau-\sigma$ 的单独和的全部项以及相应符号。于是情形 3) 与 4) 过渡为情形 1) 与 2)，因为对应于 $\sigma,\tau$ 的数变为 $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$、$\tau'=\tau-i_{\tau-\sigma}=\sigma'$；程序继续后有 $\tau'<\sigma'$。因此在 (25.) 的最终表达式中，第一个求和号须换成 $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$。

类似地，由 (21.) 得到对偶的分解恒等式，其中行 $q_\rho$ 分解为各行 $v^{(1)},\ldots,v^{(\rho)}$。若置 \begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29}
\end{equation} 则 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30}
\end{equation} 其中求和指标 $\beta$ 从两个下限中较大者取到两个上限中较小者。(25.) 与 (30.) 中每个单独和的各项，都是同一个型经由极化过程 \[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\] 生成的极式。为表达这一点，用 $\Pi$ 表示乘以常数的这类极化运算的聚合，于是代替 (25.) 与 (30.) 可得关系 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31}
\end{equation}

\section*{§\,5. 显式形式的分解恒等式。}
在 (25) 的情形 4) 中把 $\tau$ 特殊化为 $\sigma+\rho$，便得 \begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32}
\end{equation} 其中 $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$，$\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$。这是比 (16.)、(17.) 更一般的矩阵乘积定理形式，并可由乘积矩阵的行列式的 Laplace 展开得到：\[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\] 因此更一般的乘积定理由恒等式 (20.)（或 (21.)）复合而成，特殊形式 (16.)、(17.) 的选择也由此得到解释。

\NFolio{4}{135}关系 (32.) 给出了显式表示分解恒等式的手段。为此，把 (31.) 中出现的型看作基型；也就是说，执行代换 (11.)。这并不改变关于行 $A,B$ 的显式表示，因为由 (8.)，新引入的行 $R$ 可由行 $A,B$ 本身表示，而不依赖于其组成行 $a^{(1)}a^{(2)}\ldots$、$b^{(1)}b^{(2)}\ldots$。于是令 \begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33}
\end{equation} 那么，对应于指标 $\alpha$ 的 (25.) 中的单独和给出 \begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34}
\end{equation} 这样确实得到显式的最终表达式；$q_\rho$ 与 $p_\tau$ 在其中对称出现，说明 (30.) 导向同一最终表达式，因而与原来的分解无关。只有当行 $y$ 与 $v$ 仍有独立意义时，(25.) 与 (30.) 才有差异；此时分解恒等式按定义过渡为可分解恒等式。要到达含更多符号行的恒等式，只需按 §\,3 末尾，将一行 $q_\rho$ 分解为 $q_{\rho_1}C^{\sigma_1}$，或将 $p_\tau$ 分解为 $p_{\tau_1}C_{\tau-\tau_1}$。所得到的表达式 \begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35}
\end{equation} 恰属于两个符号行时已出现的类型，因此在作相应于 (33.) 的代换后，又有显式表示。重复此过程便得到任意多个行的显式表示。还应指出，(25.) 与 (30.) 中的第一个和、最后一个和分别不用 (33.)，仅靠公式 (32.)，便给出显式表示，或者完全化为一个已显含所有行的单项。把 (32.) 中的 $q_\rho$ 分解为 $q_{\rho_1}C^{\sigma_1}$ 等所得到的关系，可以看作乘积定理的最一般形式。

综上，我们将证明：

\emph{定理 III：} 恒等式 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36}
\end{equation} 其中行 $R$ 由 (33) 决定；再加上由把 $q_\rho,p_\tau$ 分解为 $q_{\rho_1}C^{\sigma_1}$ 等所得的恒等式，已经穷尽所有不可分解恒等式。

确实，由此得到的恒等式是同类中最一般的，因为各个行不再受 (20.) \NFolio{4}{136}与 (21.) 中仍有的权或数目的限制。也不存在更多行间恒等式；因为把 $p_\tau$ 分解为 $y^{(1)}\cdots y^{(\tau)}$ 时，最一般的恒等式由 (20.) 复合而成，因而按 §\,3 末尾由 (20a.) 复合而成；而 (16.) 之后所讨论的复合正是 §\,4 所进行的复合。向任意多个行过渡，由 (20a.) 的讨论可知，是对由分解 $q_\rho$ 为 $q_{\rho_1}C^{\sigma_1}$ 等产生的表达式不断应用同一运算。因此，直接由 (20.) 而非 (20a.) 过渡并不给出新东西；通过计算也容易验证：一次在 (25.) 中特殊化一个行 $q_\rho$，另一次按 §\,4 的方法从 (20.) 过渡，二者得到同样的和；这些和经一般乘积定理化为从 (36.) 得到的恒等式。(20.)、(21.) 对应于特殊情形 $\tau=1$、$\rho=1$；此时只出现两个单独和，因而按照前面的说明，不用代换 (33.) 就有显式表示，这与先前所得相一致。

最后略述两个分解恒等式的特殊情形。在 (31) 中置 $\tau=\sigma$、$\rho=n-\sigma$，并把行 $p_\tau$ 记为 $p'_\sigma\sim q'_{n-\sigma}$。则 \begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37}
\end{equation} 这是 Clebsch 用以把含两个同步行 $p_\sigma,p'_\sigma$ 的型按基本协变式展开的公式\footnote{Clebsch, 前引文, 第 25--32 页. Clebsch 证明右边各项只依赖于行 $A,B$；显式表示可通过把 (32.) 作用于其表达式 $\Phi_h$ 得到。}。属于型 $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ 的基本协变式为 \begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho}.
 \qquad (\rho=0,1,\ldots m,n)
\tag{38}
\end{equation} \NFolio{4}{137}我们将简短地说，它们由基型经“缺陷 $\alpha$ 的同步缩并”产生（参见 §\,2）。

其次，置 $\tau=\sigma-\lambda$、$\rho=n-\sigma-\lambda$、$B^\sigma=A^\sigma$。则 \begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}.
\end{aligned}
\tag{39}
\end{equation} 因而，如 §\,2 所述，当缺陷 $\lambda$ 为奇数时，刻画符号行的条件 (12.) 是更高缺陷条件的后果。对于线性型 $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$，(39.) 蕴含其在系数中二次的不可约不变构成式化归为偶缺陷构成式；这与二元、三元领域中的已知事实相符：线性型没有不变构成式。

还须注意，一般恒等式原是在各个行满足条件 (12.) 的假设下导出的。但这些行在恒等式中只线性出现，所以这些恒等式同样适用于不满足条件 (12.) 的更一般行。

\section*{§\,6. 不变构成式的显式表示。\\缩并过程和微分过程。}
前几节的结果使我们能够完成 §\,2 所述的符号可表示性定理（第一基本定理），即补上显式可表示性：

\emph{定理 IV：} “任意基型的所有不变构成式都可显式地表示为矩阵积；也就是说，在最终表达式中，除变量行 $p_\rho$ 外，只出现原来各型的行 $S^\sigma,\ldots T^\tau$，或由代换 (9.)、(11.) 从它们导出的行 $P,Q,R$。”

证明如下。设一个不变构成式除变量行外还依赖于行 $S^\sigma,\ldots T^\tau$；并把这些行充分分解为个别行 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$，使行列式表示成为可能。将这些行按某个任意但固定的次序 $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}排列。先取出一个依赖于第一个总行 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$、而不仅依赖于其个别组成行的行列式聚合。按 §\,3--§\,5，这种依赖是一般恒等式的后果。若分解变量行 $p_\rho$ 为行 $y,v$，或分解后面的某个行 $T$ 为个别行 $t$ 或 $\tau$，则最一般恒等式由 (20.) 与 (21.) 复合而成；而这些恒等式总导向一个显含行 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ 的表达式，即 (20.)、(21.) 的左边。因为由 (19.) 可检验，只有右边完整的和，而非对应于 (20a.) 某项的一部分，才具有仅依赖于 $S^\sigma$ 的性质。程序继续时，凡已显式进入的行都保持显式；恒等式的应用至多要求把若干行合并为一个行，即使用代换 (9.)。若最后只剩单个行 $T^\tau$ 需要显式化，则有两种情况：若仍有自由变量行，即未通过代换 (9.) 与其他行相连的行，则把它分解为组成行 $y$ 或 $v$，便可结束这一程序，并如 (31.) 那样得到一个或多个显含所有行的型的极式；若没有自由变量行，则由其生成方式可知，在含个别行 $t$ 或 $\tau$、却依赖于行 $T^\tau$ 的表达式全体中，正出现一个分解恒等式的各项；按 §\,5，这些在应用代换 (11.) 后总有关于所有行的显式表示。\emph{上述定理至此得到一般的证明。}还应注意：只有两个符号行时，代换 (11.) 从不出现。因为 $\sigma,n-\sigma,\tau,n-\tau<n$，无变量行出现只可能在两个符号行合并成单个行列式并因而显式出现时发生；而一旦变量行出现，(34.) 与 (33.) 就说明不需要代换 (11.)。

由此可知，为生成所有不变构成式，只需在附加变量行后，把符号行合并成所有可能的矩阵积。最一般矩阵积有形式 \begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40}
\end{equation} \NFolio{4}{139}其中 $P$ 与 $Q$ 可以是原来各型的行，也可以是由原来的行通过一串代换 (9.) 或 (11.) 产生的行，最后也可以是变量行。但 (40.) 可由每次只把两个符号行借助变量行合并为一个矩阵积而逐次生成；因为由 \[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\] 再同 $Q_{\nu_2}$ 合并，得到 \[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\] 继续下去便得 (40.)。若 $P$ 与 $Q$ 不是原来各型的行，则由 (9.)、(11.) 与刚才所证，它们本身也是由每次合并两个符号行的一串过程产生。因此：

\emph{定理 V：} 生成所有不变构成式的过程，即缩并过程，就是每次借助变量行把两个符号行合并为一个矩阵积并逐次进行。

由两个符号行 $S^\sigma,T^\tau$（其中 $\sigma\geqq\tau$）可形成下列矩阵积：\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43}
\end{align} 然而由 (31.) 可得 (42.) 与 (43.) 的值：\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a}
\end{align} 因此，型 (42.) 可线性地由 (41.) 及其极式表示，型 (43.) 可由基型的极式和型 (41.) 的极式表示。同样，(31.) 给出 (41.) 对 (42.) 及其极式的线性依赖。所以按 Clebsch 的定义，\footnote{Clebsch, 前引文, §\,7.} (42.) 与 (41.) 等价，而 (43.) 回到基型。于是生成过程同样可以用 (41.) 或 (42.) 给出；我们把关于数 $\lambda$ 较简单的过程 (41.) 定义为缩并过程。数 $\lambda$，即缩并缺陷（参见 \NFolio{4}{140}§\,2），给出要成为行列式之积尚缺的行数，指的是对给定缩并含最多行的那个矩阵积。由于 $\lambda$ 只取到 $\tau,n-\sigma$ 中较小者，且 $\sigma\geqq\tau$，有 \begin{equation}
 \lambda\leqq\frac n2,\ n\text{ 为偶数};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ 为奇数}.
\tag{44}
\end{equation} 即使通过进一步缩并，行 $p,q$ 已经变为符号行，(42.) 与 (43.) 到 (41.) 的化归仍然有效；因为由 (36.) 有 \[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\] 其中行 $R$ 由 $S$ 与 $T$ 按 (33.) 得来。因而这些只含符号行的型，可通过把 $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ 或 $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$（按 $\sigma-\tau\gtreqless 2\varkappa$ 分别取之）同基型及型 (41.) 缩并而得。

由符号缩并过程按通常方式得到不变微分过程：只须把符号行 $S^\sigma,T_{n-\tau}$ 换成微分符号行 $\frac{\partial}{\partial p_\sigma}$、$\frac{\partial}{\partial q_{n-\tau}}$；众所周知，乘积 $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ 的实际意义是 $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$。行 $\frac{\partial}{\partial p_\sigma}$ 与 $\frac{\partial}{\partial q_{n-\tau}}$ 同行 $S^\sigma,T_{n-\tau}$ 互为同步，所以满足相同恒等式，特别满足 (42.) 与 (42a.) 之间、(43.) 与 (43a.) 之间的恒等式。综上得到：

\emph{定理 VI：} 任意基型的所有不变构成式都由反复应用符号缩并过程 (41.) 而来，或者也可由反复应用不变微分过程 \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma).
\tag{45}
\end{equation} 得到。还须指出，在每一次缩并 (41.) \NFolio{4}{141}中，型的总权，即各变量行权的和（参见 §\,1），减少正数 $2(\lambda^2+\lambda(\sigma-\tau))$。这不依赖于一般有限性证明，已经推出型列的有限性，也就是给定基型的系数线性不变构成式全体的有限性。\footnote{参见 Clebsch, 前引文, §\,11 和 12。基本协变式系统的有限性。}

还应指出，定理 VI 对不满足条件 (12.) 的型仍成立。因为 (3) 中每个因子 $\pair{S^\rho}{p_\rho}^{m_\rho}$ 都可替换为 $m_\rho$ 个线性因子的乘积 $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$；于是其不变构成式变为一个线性型系统的不变构成式，事后再令这些线性型彼此相等即可。对于每一个单独线性型，条件 (12.)------引入微分符号时只含二阶微分商------总是满足的。

\section*{§\,7. 一般型按正规型的展开。}
以下（§\,8）将导出缩并过程 (41.) 的一个主要性质，即它可由基本缩并复合而成。为此需要把 Mertens\footnote{F. Mertens, \emph{Über invariante Gebilde quaternärer Formen}（见引言），下称 “Mertens”。} 在四元领域给出的一个重要定理转移到 $n$ 元领域。该定理说：任意有限型系统都可由一个等价的正规型系统代替。所谓“正规型”，是对二元、三元定义\footnote{Study, 前引文, 第 54 页.} 的推广，指除基型本身外，其所有系数线性的不变构成式都恒等为零的型。因此，由定理 VI（§\,6），正规型 $\varphi$ 满足微分方程组 \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma)
\tag{46}
\end{equation} 其中行 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ 看作任意量。在四元领域中，考虑到 $\sigma=\tau=2$ 时的 (39.)，这些微分方程与 Mertens 在不引入任意行 $p,q$ 的情况下给出的十个微分方程完全一致（前引文, 公式 \NFolio{4}{142}28）。这些方程同定理 VI 一起，使其证明几乎逐字转移到 $n$ 个变量。唯一要补充的是：用分解恒等式 (30.) 验证所构造的型确为正规型；在四元领域，这一点尚无需进一步变形。因此只须给出证明的简短说明，并且为简单起见，只在下面需要的情形中讨论，即单个基型 $f$ 及其型列（参见 §\,6 末尾）；对于任意多个基型的系数任意次数不变构成式，证明相同。

证明的基本思想是：引入变换后的系数，把含 $n-1$ 个行 $p_\rho$ 的型替换为含 $n$ 个与 $x$ 同步的行 $\xi$ 的型；这些行就是变换量的行。所求正规型由这些型通过不变微分过程直接得到。一般型按正规型展开，则由含 $\rho$ 个（$\rho\leqq n$）同步行 $\xi$ 的型的级数展开来中介；不变微分过程再把它们带回原来的行 $p_\rho$ 中。

令 $\xi^{(1)},\ldots\xi^{(n)}$ 为变换量的行，于是 \begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47}
\end{equation} 型 $f,\varphi,\ldots$ 的变换后系数记为 $(f),(\varphi),\ldots$，并令 \[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\] 于是 \begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48}
\end{equation} 其中 $m_{11}+\cdots+m_{1n}=m_1$，等等。对于每一个满足 \begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49}
\end{equation} 的系数 $(f)$，正好耗尽行 $\xi$ 的微分过程 \begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50}
\end{equation} 给出型 \begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51}
\end{equation} 这些型 $\varphi$ \NFolio{4}{143}就是所求正规型。因为它们具有下列定义正规型的性质：

1. 它们是基型 $f$ 的、关于系数为线性的不变构成式。这是因为它们由 $f$ 通过不变微分过程 $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ 和 (50.) 得到。因此按 §\,6 末尾，它们可由 $f$ 的有限型列的极式线性表示。这些极式的取得方式是：把进入 $\varphi$ 的变量 $p_\rho$ 看作一个带变量行 $\mathfrak{p}_\sigma$、分解为线性型的型的系数：\begin{equation}
 H=(q_{n-1}\mid\mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid\mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid\mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52}
\end{equation} 型列 $f$ 与 $H$ 的联合不变量给出所有相关极式，因为后者关于各行 $p_\rho$ 的次数必须与 $\varphi$ 本身相同。

2. 它们满足微分方程 (46.)。若把微分过程 (45.) 作用于 $\varphi$，则 \[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau)
\] 由分解恒等式 (30.)，若把由行 $s$ 构成的 $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$、$p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ 同那里出现的 $q_\rho,p_\tau$ 识别，则 \[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\] 这里 \[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\] 而 $i_1,\ldots i_\beta$ 表示从数 1 到 $\sigma$ 中任取的 $\beta$ 个不同数。由于 $\beta>\sigma-\tau$，这些数 $i_1,\ldots i_\beta$ 中必有介于 1 与 $\tau$ 之间的数；故 $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ 恒等为零，每个矩阵积以及 $\varphi'$ 均为零。

为证明正规型系统与型列 $f$ 等价，还需说明型列中的所有型都可按 \NFolio{4}{144}1. 中所规定的意义按正规型的极式展开。令 $\Pi$ 表示极化运算 \srcnumdisplay[4.2em]{(53.)}{\left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho)} 的一个聚合，令 $\Pi^\sigma$ 表示满足 $i=\sigma$ 且 $k<\sigma$ 的特殊运算 (53.) 的一个聚合。若 $F$ 是 $\rho$ 个行 $\xi^{(1)},\ldots,\xi^{(\rho)}$ 的型，在行 $\xi^{(\rho)}$ 中次数为 $k_\rho$，则有展开\srcfn{*)}{F. Mertens, \emph{Über eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., 第 91 卷, 第 2 部 (1885), 公式 20).} \srcnumdisplay[4.2em]{(54.)}{F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n)} 其中 $F_\alpha$ 在最后一行 $\xi^{(\rho)}$ 中次数为 $\alpha$，并由 $F$ 经不变微分运算 \srcnumdisplay[4.2em]{(55.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha} 以及 $\Pi^\rho$ 得到。若在构造 $F_\alpha$ 时，把过程 (55.) 换成 \srcnumdisplay[4.2em]{(56.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,} 则得到只含 $\rho-1$ 个行 $\xi^{(1)},\ldots,\xi^{(\rho-1)}$ 的型 $F_\alpha(p_\rho)$，可以再次应用 (54.)。继续此程序得到型 $G(p_\rho,p_{\rho-1},\ldots,p_1)$。为了由这些型得到 $F$ 的按 (54.) 的展开，再把各行 $p_\sigma$ 替换为 $\xi^{(1)},\ldots,\xi^{(\sigma)}$，并对所得型施行极化过程 $\Pi$ (53.)；这样得到一组变换后系数 $(G)$ 之和（参见 (48.)）。在 $\rho=n$ 时，过程 (55.) 在第一步保留下来。若 $c$ 表示数值常数，并简记 \srcnumdisplay[4.2em]{(57.)}{(\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,} 则在 $\rho=n$ 时有 \srcnumdisplay[4.2em]{(58.)}{F=\sum c\Delta^\alpha(G),} 而在 $\rho<n$ 时右边只出现 $\alpha=0$，即 $\sum c(G)$。

把 (58.) 作用于变换后系数 $(f)$ (48.)，并利用极化过程 $\Pi^\sigma$ 与所有 $\rho\geqq\sigma$ 的运算 (56.) 可交换，以及变换后系数的极式仍给出变换后系数，得到 \[
\begin{aligned}
 G={}&\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)\\
 ={}&\sum c\varphi
\end{aligned}
\] 因而由 (58.) 得 \srcnumdisplay[4.2em]{(59.)}{(f)=\sum c\Delta^\alpha(\varphi)\qquad\text{（Mertens，公式 23)）。}} 为了从 (59.) 过渡到 $f$ 本身的展开，再把变量 $p_\rho$ 看作型 $H$ (52.) 的系数，其次数 $m_1,\ldots m_{n-1}$ \NFolio{4}{145}对应于 $f$，并置 $m=m_1+\cdots+m_{n-1}$。由不变量的定义，\[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\] 施行正好耗尽行 $\xi$ 的过程 $\nabla^m$，便得 \srcnumdisplay[4.2em]{(60.)}{f=\sum c\Phi,} 其中型 $\Phi$ 由 $\varphi$ 与 $H$ 经关于变量的不变微分过程导出，因而是型列 $\varphi$ 与 $H$ 的联合不变量。\srcfn{*)}{Mertens 在 §\,7 中不用这个直接结论，而引入一串进一步的微分过程，其本质作用是构造型列 $H$；这在这里由定理 VI 完成。} 但 $\varphi$ 是正规型，故型列 $\varphi$ 化为 $\varphi$ 本身；型列 $H$ 含所有可能的不变变量组合。因此 $\varphi$ 与 $H$ 的联合不变量就是 1. 中所说意义下的 $\varphi$ 的极式。换言之，(60.) 给出 $f$ 按正规型极式的展开。对型列 $f$ 的任意型 $\theta$，还需验证同样展开。令 $\Gamma$ 为由 $(\theta)$ 按 (50.) 导出的正规型，则 \srcnumdisplay[4.2em]{(61.)}{(\theta)=\sum c\Delta^\beta(\Gamma).} 型 $\theta$ 由对每个变换后系数成立的关系刻画：\[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{（Mertens，公式 9)）。}
\] 但每个含因子 $\Delta^\sigma$ 的 $n$ 个行 $\xi$ 的型 $F$ 也含第二个 $\nabla^\sigma\Pi F$（Mertens, 公式 20）；故 \[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{因而}\qquad \Gamma=\sum c\varphi,
\] 由 (61.) 得到与 (59.) 相应的关系 \[
 (\theta)=\sum c\Delta^\beta(\varphi),
\] 于是对 $\theta$ \NFolio{4}{146}也推出按正规型 $\varphi$ 的极式的展开 (60.)。综上有：

\emph{定理 VII。每个型列 $f$ 都可由一个等价的正规型系统代替。}

\par\Needspace{5.8\baselineskip}\begin{center}
\emph{§\,8. 缩并过程化归为基本缩并。}
\end{center}\nopagebreak[4]
紧接定理 VII，现在来实施 §\,7 开头所说的、把缩并过程化归为基本缩并。我们（参见 §\,5）把两个同步行 $S^\rho,T^\rho$ 的任意缩并称为“\emph{同步缩并}”，并特别把两个行 $S^\rho,T^\rho$ 的缺陷为 1 的同步缩并称为“\emph{类型 $\rho$ 的基本缩并}”。于是证明如下命题，它补足定理 VI：

\emph{定理 VIII：一般缩并过程 (41.) 可由类型 $\rho$ 的 $(n-1)$ 个基本缩并复合而成，其中 $\rho=1,2,\ldots n-1$。换言之，为生成所有不变构成式，只需逐次应用这 $n-1$ 个基本缩并。}

在二元领域中，缩并过程 (41.) 直接就是唯一可能的基本缩并；在三元领域中，我已在博士论文 §\,1 证明定理 VIII（参见引言）。在那里，由于 (44.)，一般同步缩并仍等同于基本缩并。值得注意的是，$n$ 个变量的定理 VIII 给出的不是较弱的“化归为同步缩并”，而是真正化归为基本缩并。证明在原则上仿照三元情形：借助符号恒等式，由基本缩并构造最一般的缩并。我们将生成：
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 缺陷 1 的任意缩并，由缺陷 1 的同步缩并，即由基本缩并生成（三元情形的类似物）；
\item 缺陷 $\lambda$ 的任意缩并，由缺陷 $\lambda$ 的同步缩并和缺陷 1 的任意缩并生成；
\item 缺陷 $\lambda$ 的同步缩并，由缺陷 $\lambda-1$ 的同步缩并和缺陷 1 的任意缩并生成。
\end{enumerate}
\NFolio{4}{147}关键的是，根据定理 VII，假定要缩并的两个型 $S$ 与 $T$ 都是正规型。因此由 (46.) 有关系 \srcnumdisplay[4.2em]{\raisebox{-1.7ex}{(62.)}}{\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\geqq\sigma_2,\ \lambda=1,2,\ldots\sigma_2,n-\sigma_1)\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0.
&& (\tau_1\geqq\tau_2,\ \lambda=1,2,\ldots\tau_2,n-\tau_1)
\end{aligned}} 此外，按 §\,2 末尾，只需假定型 $S$ 与 $T$ 在所有变量行中都是线性的；也就是说，所构造的型属于型列 \[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\] \emph{1) 由类型 $\tau+\alpha$ 的基本缩并（$\alpha=0,1,\ldots\sigma-\tau$）生成 $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$，其中 $\sigma>\tau$。}从类型 $\tau$ 的基本缩并 \[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\] 经代换 \[
 w\sim T_{n-\tau}p_{\tau-1}
\]，得到型列 $f$ 中一个具有三个上权指标（参见 §\,1）为 $\tau+1$ 的行的型：\srcnumdisplay[4.2em]{(63.)}{\pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.} 对 (63.) 施以类型 $\tau+1$ 的基本缩并，得到 \[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\] 由 (31.)，作代换 $q_{n-\tau-2}w=q'_{n-\tau-1}$，其值为 \[
 \eps(q_{n-\tau-2}wS^{\tau+1})\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\] 求和号下的表达式由 (62.) 恒等为零；于是到达 \[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\] 即由 (63.) 把 $\tau$ 改为 $\tau+1$ 所得的型。重复此过程 $(\sigma-\tau)$ 次，遂到达所需缩并：\[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\] 刚才的过程记为 \srcnumdisplay[4.2em]{(64.)}{T^\tau S^\tau,\quad S^{\tau+1},\quad S^{\tau+2},\ldots S^\sigma;} 可见只用了 $S$ 的正规型性质，而没有用到 $T$ 的。对偶于 (64.) 的过程只用 $T$ 的正规型性质，以相反次序进行：\srcnumdisplay[4.2em]{(65.)}{S^\sigma T^\sigma,\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots T^\tau} \NFolio{4}{148}相应关系为 \begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{其中 }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*} 还应指出这同 §\,6 末尾的总权下降相联系：缺陷 1 的缩并的下降量为 $2(1+(\sigma-\tau))$，基本缩并的下降量为 $2\cdot1$。因此，若确实能由基本缩并复合而成，则必需且正好需要 $\sigma-\tau+1$ 个这样的缩并，这正是上面完成的过程。

\emph{2) 由同步缩并和基本缩并生成一般缩并。}一般缩并 (41) 的权下降为 $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$。这提示可把它分解为一个缺陷 $\lambda$ 的同步缩并（权下降 $2\lambda^2$）以及 $\sigma-\tau$ 个缺陷 1、权指标差为 $\lambda-1$ 的缩并（权下降 $2\{1+(\lambda-1)\}$）。当 $\lambda=1$ 时此分解与 1) 中的分解相同；现在说明它确实可实现。

从缺陷 $\lambda$ 的同步缩并 \[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\] 经代换 $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$，得到具有上权指标 $\tau+\lambda$ 和 $\tau+1$ 的两个行的型 \srcnumdisplay[4.2em]{(66.)}{\pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.} 下权指标为 $\tau+1$ 的行属于正规型；因此 (66.) 容许一个缺陷 1 的缩并，它由 $\lambda$ 个基本缩并按 (65) 的次序组成：\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\] 考虑 (31.) 与 (62.)，得到 \[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\] 即由 (66.) 把 $\tau$ 替换为 $\tau+1$ \NFolio{4}{149}得到的型，正如 1) 中的 (63.)。重复 $(\sigma-\tau)$ 次得到所需缩并：\[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\] 整个过程中只使用 $S$ 的正规型性质。把 $T$ 看作正规型，则得到对偶过程，次序完全相反：\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{其中 }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*} \emph{3) 由缺陷 $\lambda-1$ 的同步缩并和基本缩并生成缺陷 $\lambda$ 的同步缩并。}同步缩并缺陷 $\lambda$ 的权下降为 $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$，因而可分解为一个缺陷 $\lambda-1$ 的同步缩并和 $2\lambda-1$ 个基本缩并。最容易先取 $n=2\lambda$。缺陷 $\lambda$ 的唯一可能同步缩并是 $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$；它比同一两行的缺陷 $\lambda-1$ 缩并 $\pair{uS^\lambda}{T_\lambda x}$ 少含一个行 $u$ 与一个行 $x$。反过来，用导致一个行 $u$ 与一个行 $x$ 消失的基本缩并（权下降 $2(n-1)=2(2\lambda-1)$）来复合缺陷 $\lambda$ 的缩并，同时生成新的符号行 $R^\lambda$，再加上一个缺陷 $\lambda-1$ 的同步缩并。最简单的这种缺陷 1 缩并为 \[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\] 其中 \[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\] 由 (65.) 与 (64.)，它由 $2\lambda-1$ 个基本缩并组成：\srcnumdisplay[4.2em]{(67.)}{T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.} 考虑 (21.) 与 (62.)，缺陷 $\lambda-1$ 的缩并给出 \[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}=\eps\pair{S^\lambda}{T_\lambda}.
\] 任意 $n$ 与两个行 $S^\rho,T^\rho$ 的一般情形可直接由该特殊情形得到。代替 (67.) 有下列 $2\lambda-1$ 个基本缩并：\srcnumdisplay[4.2em]{(68.)}{T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.} \NFolio{4}{150}前半缩并给出型 \[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\] 由代换 \[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\] 并应用后半缩并，得到 \[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\] 再代入 \[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\] 用一个缺陷 $\lambda-1$ 的同步缩并得到 \srcnumdisplay[4.2em]{(69.)}{\pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.} 现在说明这就是所需的缺陷 $\lambda$ 缩并。代入 \[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\] 并注意分解 $y$ 后有 \[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0
\] 于是由 (20.)，(69.) 的值为 \[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\] 这一缩并属于 (43.) 型，因而等价于 \[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{其中 }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\] 这里 $R_\lambda$ 已是所需的最终形式；该表达式对应于特殊情形中的 $\pair{sT^\lambda}{S_\lambda x}$。再注意分解 $w$ 与 $R_\lambda$ 后 \[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\] 于是由 (21.) 得其值 \[
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \;\text{等价于}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\] 整个过程中只使用 $S$ 而非 $T$ 的正规型性质。因此，生成 (69.) 时使用的缺陷 $\lambda-1$ 的同步缩并，可由 $2\lambda-3$ 个基本缩并和一个缺陷 $\lambda-2$ 的同步缩并代替，后者又可继续分解为基本缩并，如此下去。类似地，若使用 $T$ 的正规型性质并应用对偶过程，则得到基本缩并 \[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\] \NFolio{4}{151}以及同 (69.) 对偶的缩并。于是得到同前一缩并等价的缩并 \[
 \pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\]

把 2) 中所得分解加上去，确实得到\emph{最一般缩并由基本缩并的生成}。还需说明这种生成除了排列次序外是\emph{唯一}的，即每个缩并都对应于唯一的一组类型 $\rho$ 的基本缩并个数 $\alpha_\rho$，其中 $\rho=1,2,\ldots n-1$。

设初始型 $f$ 在变量行 $p_\rho$ 中的次数为 $m_\rho$，缩并所得型的次数为 $l_\rho$。类型 $\rho$ 的一个基本缩并分别把次数 $m_{\rho-1},m_\rho,m_{\rho+1}$ 变为 $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$。因此 $\alpha$ 满足方程组 \srcnumdisplay[4.2em]{(70.)}{m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1)} 其中置 $\alpha_0$ 与 $\alpha_n=0$，其行列式的值为 $n$。\srcfn{*)}{若 $\Delta_n$ 表示 $n$ 行行列式，则有递推公式 $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$；也就是说，$\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$，因为 $\Delta_2=3$、$\Delta_1=2$。} 因而 $\alpha$ 被唯一确定，而且由定理 VIII，它们是正整数；这给出差 $m_\rho-l_\rho$ 的条件。

本节的结果\emph{依赖于关系 (62.)}成立；然而若关系 (62.) 不成立，最终表达式并不等价于初始表达式。§\,6 中的等价性定义也可表述为：\srcfn{**)}{参见下一节末尾的考察。} “两个型等价，当且仅当它们相差一个较高缩并的型，即显示出更大权下降的型。” 这种较大的权下降总在进入缩并的两个行 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ 真正为变量行时发生，如 (41.)、(42.)、本节出现为等价的缩并以及定理 VII 的等价型中那样。但当这些行由符号行经代换导出时，不一定发生；本节中能凭 (62.) \NFolio{4}{152}相互表示的型就是这种情况。容易看到，消失的型甚至部分具有更高的总权。

\begin{center}
\emph{§\,9. 型列。化简定理}\srcfn{*)}{参见三元领域中的相应考察。博士论文 §§\,1--3。}。
\end{center}
现在把 §\,6 末尾引入的\emph{型列}稍为更严格地定义为：“给定初始型的、关于系数线性的不变构成式全体，也就是由初始型通过自身缩并而得到的所有型的全体，\emph{并按较高型排列}。”

为说明较高型，按定理 VII 假设初始型是两个正规型 $S\cdot T$ 的乘积。所谓\emph{较高型}，是指具有更高自身缩并的型；在自身缩并相同的型之间，则指经过特别归一化的型。更具体地说，设型 $A$ 由 $\alpha_\rho$ 个类型 $\rho$ 的基本缩并产生，型 $B$ 由 $\beta_\rho$ 个这样的缩并产生。则 $B$ 高于 $A$：
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 若在不等式组 $\beta_\rho\geqq\alpha_\rho$、$\rho=1,2,\ldots n-1$ 中，至少对一个 $\rho$ 有严格不等号\srcfn{**)}{若在不等式组中一部分为 $>$、一部分为 $<$，则这些型不可比较，因为一个由另一个通过缩并得到的型，总具有一个正的基本缩并值系统，因而在这里有正或为零的值 $\beta_\rho-\alpha_\rho$。}；
\item 若所有 $\rho$ 都为等号，但合并在单个矩阵积中的符号行更少。这种归一化因 §\,8 的化归而必要。例如，$\pair{S^{n-1}}{T_{n-1}}$ 高于 $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$；
\item 若所有 $\rho$ 都为等号，且合并到一个矩阵积中的符号行数也相同，则通过一个本身任意但一次确定的归一化把 $B$ 定为高于 $A$。这种归一化总可行，因为属于一个值系统 $\alpha$ 的型只有有限多个；例如可优先考虑一个型 $S$（符号行 $S$ 的数目较大、行 $S$ 的上权指标之和较大，等等）。
\end{enumerate}
把型列想成一个 $(n-1)$ 维格点流形很有用，其中 $n-1$ 个方向对应于 \NFolio{4}{153}$n-1$ 个基本缩并。于是每个型对应唯一的值系统 $\alpha$，即一个正整数格点；属于同一值系统 $\alpha$ 的不同型，则由上述归一化唯一确定其次序。型列的任意一个型又给出一个新型列的初始型，该新型列作为总型列的一部分包含在其中；事实上它正是由新的初始型沿 $n-1$ 个正方向继续取得的那一部分。

由定理 VIII 和级数展开的一般理论，对型列成立的正是二元、三元领域中的化简定理（参见博士论文 §\,3）。我们简要推出主要定理。先给出定义：

“在一个给定型系统中，设有有限多个型被合并为一个模。若一个型能由含有不变量为因子的型表示，或由‘较高型’表示，即由该型所属总型列的较高型表示，或由以更高阶含有该模符号的型表示，则称该型\emph{可化简}。一个可化简型列称为\emph{化简子}。” 于是有：

\emph{定理 IX：若一个型列的初始型由于它是由与一个化简子的缩并产生的而可化简，则由该初始型产生的整个型列都可化简。}

证明时注意，由型 $f$ 与第二个型 $g$ 缩并而产生的型 $h$，可因 (45.) 看作含有若干同步变量行 $p_\rho,p'_\rho$ 的型 $f$。这类型可由级数展开的一般理论表示为 $f$ 的基本协变式的极式，方法是对每两个同步变量行 $p_\rho,p'_\rho$ 依次应用级数展开。由 (38.)，出现的基本协变式正是由同步缩并生成的型。不过，级数展开的应用次序仍是任意的；因而可特别选取一个与一般缩并由基本缩并生成相对应的次序。所得基本协变式系统就与型列 $f$ \NFolio{4}{154}相同；由较高缺陷的同步缩并产生的型，被排在由基本缩并产生的型之中。但是对级数展开的任意次序也得到型列 $f$ 的极式，而这一次序可对应第二个基本协变式系统。由于型列穷尽所有不变构成式，第二系统的每一个型都可由型列的极式线性表示，并且是由显示出同一或更大权下降的型的极式表示。后一点是因为（参见 §\,7）这些极式可看作一个型列 $H$ (52.)（其次数对应于型 $h$）和型列 $f$ 的联合不变量；$H$ 的每个自身缩并都对应一个权下降，在执行代换 (11.) 后，该下降转移到符号行并因此转移到 $f$ 的各型上。\srcfn{*)}{这一考察也支撑等价概念的第二种表述（§\,8 末尾）。关于三元领域中不同基本协变式系统的进一步说明，可见 Study, 前引文, II, §\,7, 定理 7) 和 8)。由我们的定理 VII，同样结果也适用于 $n$ 个变量。}

型列 $h$ 的任意一个型由 $h$ 的自身缩并而来；也就是说，一方面由 $g$ 与 $f$ 的更高缩并而来，另一方面由 $f$ 或 $g$ 自身的缩并而来。在两种情形中，级数展开都导向型列 $f$ 的极式，正如上面对初始型 $h$ 所证明的。若特别地 $f$ 是一个化简子，则得到按该化简子的极式的展开；因此型列 $h$ 可化简。

把这个定理应用于完全型系统的化简，可与二元和三元领域中类似地得到。

\PaperStart{5}{1913}{有理函数域}\NFolio{5}{316}
\setcounter{footnote}{0}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}
{\Large\bfseries 5. 有理函数域\srcfn{1)}{1913 年在维也纳自然科学家大会上所作的报告。}}\par
\vspace{1.2em}
埃米·诺特（埃尔朗根）\par
\medskip
J. Ber. d. DMV 22 (1913)，第 316--319 页
\end{center}

\vspace{2em}

以下这些问题最初来自与 E. Fischer 的谈话。此外，其中若干问题，对于\emph{一个}不定元的特殊情形，并且在对系数领域作更一般假设的条件下，已经由 E. Steinitz 提出并解决。\srcfn{2)}{E. Steinitz: Algebraische Theorie der Körper（尤其是 §\,24）。Crelles Journal 137, 1910.}

我所谓“\emph{有理函数域}”，是指其元素为 $n$ 个不定元的有理函数、且系数取自一个给定数域的域；这个数域特别也可以包含所有复数。这类域的例子包括 $n$ 个量的对称函数域，或更一般地说，允许某个群的置换的 $n$ 个不定元的有理函数全体（Lagrange 属领域）；此外还有不变量域。

前面最先提到的两个域与最后一个域之间存在一个特征性的差别：前者含有 $n$ 个\emph{代数无关函数}，即初等对称函数；而代数无关不变量的个数总是小于不定元的个数。因此，重要的是，一般地可以通过把若干不定元代以数，把这种第二种的域与第一种的域一一对应起来。所以下文我将限于\emph{第一种的域}，也就是\emph{具有} $n$ \emph{个代数无关函数的域}；借助这种对应，所得结果随后便在一般情形下成立。

这些问题围绕三个基概念而聚集：\emph{有理基、最小基和整性基}。

\textbf{1.} \protect\Example{84}我所谓“\emph{有理基}”，是指该域中的有限个函数，使得域中的每一个函数都能用给定系数领域中的系数表示为这有限个函数的\emph{有理组合}。通过简单的考察可以证明，每一个有理函数域都有有理基；在\emph{一个}不定元的情形下，这些考察也可见于 E. Steinitz 前引文。例如，按 Lagrange \NFolio{5}{317}定理，初等对称函数以及一个属于该群的函数，构成前面提到的 Lagrange 属领域的一个有理基。

\textbf{2.} 每一个有理基（对于第一种的域而言）必须\emph{至少}含有 $n$ 个函数；如果它\emph{恰好}含有 $n$ 个函数，那么这些函数必然代数无关，我把这样的基称作“\emph{最小基}”。最小基存在性的问题，可以由 Lüroth、Castelnuovo 和 Enriques 的定理部分地回答。\srcfn{1)}{J. Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9, 1875. --- G. Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44, 1893. --- F. Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. 第 21 卷, 1912 年 1 月 21 日。} 由这些定理可知，对于\emph{一个}不定元的域，总存在一个最小基：即该域的 Lüroth 函数，它在分式线性变换之下唯一确定（参见 Steinitz §\,24）。对于两个不定元的域，当且一般仅当允许系数领域作代数扩张时，最小基总是存在；而对于三个及更多不定元，最小基一般根本不存在。对那些具有最小基的特殊域作特征刻画，目前尚未有人尝试。

我进一步考察了 Lagrange 属领域中最小基的问题。在这里它具有如下意义：“\emph{如果属于群} $G$ \emph{的 Lagrange 属领域具有一个最小基，那么具有给定群} $G$ \emph{的方程的}\textbf{全体}\emph{就可以通过参数表示有理地构造出来；并且这是对每一个包含该最小基的系数领域的数域而言的} --- \emph{因此，特别地，如果这个系数领域就是有理数域，那么对于任意数域都可以这样做。}”

最简单的例子由对称群给出；这里初等对称函数构成一个具有有理数系数的最小基。由此得到的参数表示无非就是带不定系数的方程。如何从这种方程过渡到每一个数域上的任意多的无 Affekt 的方程，则由 Hilbert 的不可约性定理说明。

现在，从 Lüroth 和 Castelnuovo \NFolio{5}{318}的定理直接得到：对于三次和四次方程中出现的所有群，最小基都存在；同时还进一步表明，这个最小基具有有理数系数。因此，\emph{对于任意数域，都可以有理地构造出具有给定群的三次和四次方程全体}。对于循环群和二面体群，存在一个以 $n$ 次单位根域为系数领域的最小基；对于若干其他亚循环群也是如此。最小基究竟是否为某些群所特有，这个问题必须暂且悬而未决。

\textbf{3.} \protect\Example{47}为了达到最后一个基概念，我考察域中所含多项式的全体。我所谓“\emph{整性基}”，是指这些多项式中的有限个，使得域中的每一个多项式都能用给定系数领域中的系数表示为这有限个多项式的\emph{整有理组合}。整性基存在性的问题，例如把不变量系的有限性作为特殊情形包含在内；Hilbert 在他的“数学问题”\srcfn{1)}{D. Hilbert: Mathematische Probleme. 1900 年巴黎报告，第 14 问题。Göttinger Nachr. 1900.} 中以稍有不同的形式，即作为相对整函数的问题提出了它。

目前我只能指出一类整性基存在的域。确切地说，如果该域含有\emph{一个由} $n$ \emph{个多项式组成的系统，使得这些多项式最高维项的齐次结式不为零，那么整性基存在；它由下述线性型在该域中的不可约方程的所有} $u$ \emph{的系数给出}：\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\] \srcfntext{2)}{在\emph{一个}不定元的情形下，这个不可约方程见于 E. Steinitz 对 Lüroth 定理的证明。} 特别地，如果结式的值等于系数领域的一个\emph{单位}，那么表示的\emph{整系数性}也得到保证。Lagrange 属领域给出了这一类域的一个例子，因为初等对称函数的结式具有值 $\pm 1$。另一个例子（但没有整系数性）由所有只含有\emph{一个}代数无关多项式的域给出；这里整性基与包含所有多项式的最小子域的 Lüroth 函数相同。因此，众所周知，$n$ 个变量的二次型的所有整有理射影不变量，都是判别式的整函数。

\NFolio{5}{319}上述条件只是整性基存在的充分条件，绝不是必要条件。人们可以容易地构造这样的域：其中任取 $n$ 个多项式的结式均为零，而这些域仍然具有由上述不可约方程的系数给出的整性基。于是问题产生了：是否即使在最一般的情形下，那个方程的系数也给出整性基？

\PaperStart{6}{1915}{有理函数的域与系统}\NFolio{6}{161}

\begin{center}
{\Large\bfseries 6. 有理函数的域与系统}\par
\vspace{0.6em}
埃米·诺特（埃尔朗根）\par
\vspace{1.2em}
Math. Ann. 76 (1915)，第 161--196 页
\end{center}

\vspace{2em}

\protect\Example{85}本文研究任意的有理函数系统和整有理函数系统中的基问题；并且，由于所采用的域论方法，使得对于由有理函数构成的域------有理函数域\srcfn{*)}{参看在维也纳自然科学家会议时所作的预先通报：Rationale Funktionenkörper --- Jahresber. d. D. Math.-Ver. 22 (1913) ---，其中给出了问题以及有关函数域的结果的概览。}------解决这些问题显得是本质性的，而把结果推广到任意系统则作为其后果而得到。

关于一般系统的基问题，到目前为止只知道由 Hilbert 定理（Math. Ann. 36）所保证的模基存在性。下文中，有理可表示性问题由每一个任意系统的有理基的存在性完全解决（§\,7）；域的有理基已在 §\,4 中得到。有理基的这种存在性使我们处处可以从抽象定义的域或系统出发，从而避免那些只由有理基的特殊选择、而不是由系统本身造成的困难，例如特殊分母或基函数的基本点的出现。

对于域，还处理最小基的问题，即由代数无关函数构成的有理基的问题（§\,6）。域论方法还导向一个特殊的有理基，即对合基\srcfn{**)}{这个名称的选择，是因为在几何解释中，有理函数域代表线性空间中最一般的对合。}（§\,5）；它对于由多项式构成的整环（§\,8）变得特别重要。在那里它给出一个具有固定分母的表示（这个分母是由整环所确定的某个函数的幂），例如在不变量的典型表示这个特殊情形中已知的那样。

现在，从有理可表示性出发，要尽可能广泛地推出关于整有理可表示性的后果，也就是关于狭义有限性问题的后果。

迄今为止已知的有限性定理都依赖于这样一个事实：Hilbert 的模基定理对所有这样的系统保证有限性，即在其中一个表示 \[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\] \NFolio{6}{162}会导致第二个表示 \[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k
\] 其中 $B_i$ 属于该系统，并且次数低于 $F$。

与此相反，有理基定理和域论方法允许在性质完全不同的假设下推出有限性。

因此，作为对 Hilbert 一个问题（Math. Probleme, 第 14 \protect\Example{50}问题）的部分回答，可以得到一类相对整函数（第一类相对整领域），它们是有限整环，并且其整性基由上述对合基给出（§\,10）。与 Hilbert 对 Kronecker 关于代数整数基本系统的定理的证明（Volle Invariantensysteme, §\,2; Math. Ann. 42）相类似，还可以证明所有正则多项式系统------即所有能够映到没有基本点的系统上的系统------都具有整性基（§\,12）；而没有整性基的非正则系统则很容易给出。作为这个事实的一个简单例子，可以提到如下定理：“在一个不定元的任意无穷多项式系统中，存在其中有限多个多项式，使得该系统中的每个多项式都能表示为这有限多个多项式的整有理组合。”进一步的例子见于 §\,13。

最后，末尾几节（§§\,14 和 15）给出基定理关于整系数性的加强。

研究中的一个本质工具是 §\,3 \protect\Example{3}\protect\Example{105}的传递原理。按照该原理，对于这里提出的所有基问题，只需考虑那些系统，其中不定元个数与该系统中代数无关函数的个数相一致。

本文工作的推动来自与 E. Fischer 先生的谈话，特别是来自他关于 Lagrange 属领域的最小基的问题。与此相关的研究------它们导向具有预定群的方程的构造（参见所引关于“Rationale Funktionenkörper”的通报第 2 部分）------将留待另一篇发表。

\NFolio{6}{163}本文相对于原先通报的本质扩展在于：那里只对域或特殊整环陈述的基定理，在这里被转移到任意系统上。这个转移借助于任意系统的最小包含域这一概念以简单方式实现；这个概念是整环的分式域的推广（§\,7）。促使我形成这一概念的是这样一个事实：K. Hentzelt 先生在得知域的有理基以后，能够绕道 Hilbert 的模基来证明任意系统有理基的存在性。我关于正则系统整性基的定理，也来自 K. Hentzelt 的观察：我用于整环的论证，在同样假设下对任意系统也有效；此外，我还应感谢 Hentzelt 先生的一些零星的小评论。

最后还应提到，在一个不定元的情形下，域的有理基和最小基见于 E. Steinitz 的“Algebraische Theorie der Körper”, §\,24（Crelles Journ. 137）；在那里系数领域取为最一般意义下的域。这里给出的定理在这些更一般的假设下能在多大程度上保持成立，这个问题下文不予讨论；无论如何，证明需要修改，因为例如函数行列式理论的工具对于特征 $p$ 的域失效。

\section*{§\,1. 域 $\Kfield_{n\rho}$ 与系统 $\Ssys_{n\rho}$。}

下文中我们研究 $n$ 个不定元的有理函数系统，特别是有理函数域。

因此，$f(x_1\cdots x_n)$、$g(x_1\cdots x_n)$、\ldots{}\ldots{}，或简写为 $f(x)$、$g(x)$、\ldots{}\ldots{}，总是指 $x_1\cdots x_n$ \protect\Example{33}的有理函数；并且假定它们处于既约表示中，即分子与分母互素。整有理函数（多项式）用大写字母表示，$F(x)$、$G(x)$、\ldots{}\ldots{}。系数领域 $\Omega$ 假定为某个数域；它尤其也可以包含所有复数。$\Omega$ 还可以包含有限多个参数。

来自 $\Omega$ \NFolio{6}{164}的量，即所有零次函数，总是算作属于该系统。

在这些约定下，由有理函数组成的域------有理函数域------可以抽象地定义。

\emph{定义 \protect\Example{62}I：一个有理函数系统若满足下列条件，则称为一个域：}
\begin{enumerate}
\item \emph{连同 $f(x)$，并且对 $\Omega$ 中任意量 $c$，它也含有 $c\cdot f(x)$。}
\item \emph{连同 $f(x)$ 和 $g(x)$，它总也含有 $f(x)+g(x)$、$f(x)\cdot g(x)$，并且在 $g(x)\ne0$ 时含有商 $f(x):g(x)$。}\srcfn{*)}{这里 $f(x)$ 与 $g(x)$ 也可以是零次的，即 $\Omega$ 中的量。}
\end{enumerate}
特殊的域是那些通过向 $\Omega$ 添加有限多个有理函数 \[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\] 而产生的域；它们记作 \[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{或}\quad
  \Omega(f_1\cdots f_k)
\] \srcfn{**)}{这些“特殊域”已经穷尽所有域的总体，这一点在 §\,4 中得出。} 在这些特殊域中，我们还提到由向 $\Omega$ 添加 $x_1\cdots x_n$ 所产生的域 \[
  \Omega(x_1\cdots x_n)
\] 它等同于所有以 $\Omega$ 中元素为系数的 $x_1\cdots x_n$ 的有理函数全体。

我们还（沿用 E. Steinitz）引入中间域的概念：
\begin{quote}
“如果一个域 $\Mfield$ 含有 $\mathfrak{L}_1$ 且包含于 $\mathfrak{L}_2$，则称它位于 $\mathfrak{L}_1$ 与 $\mathfrak{L}_2$ 之间；”
\end{quote}
于是定义 I 也容许如下表述：

$n$ 个不定元的有理函数域，是 $\Omega$ 与 $\Omega(x_1\cdots x_n)$ 之间的一个中间域，并且它在至少一个函数中实际含有这 $n$ 个不定元。

除了不定元的个数外，对于有理函数系统还出现另一个特征数，即代数无关函数的个数，或代数秩，由如下定义给出。

\emph{定义 II：如果一个有理函数系统中可以指定 $\rho$ 个代数无关函数，而该系统中任意 $(\rho+1)$ 个函数都是代数相关的，则称该系统具有代数秩 $\rho$。}\srcfn{***)}{称 $\rho$ 个函数 $f_1(x)\cdots f_\rho(x)$ 代数无关，是指从任何关系 \[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad\text{关于 }x_1\cdots x_n\text{ 恒等}
\] 都推出 \[
F(\lambda_1\cdots \lambda_\rho)=0\quad\text{关于 }\lambda_1\cdots \lambda_\rho\text{ 恒等}.
\] 反之，则称它们代数相关。}

$n$ \NFolio{6}{165}个不定元、代数秩为 $\rho$ 的有理函数系统（有限个或无穷多个）用双重下标表示为 \[
  \Ssys_{n\rho}
\] 特别地，记号 \[
  \Kfield_{n\rho}
\] 表示 $n$ 个不定元、代数秩为 $\rho$ 的域。有不等式 \[
  1\leq \rho\leq n.
\]

我们再给出一些域 $\Kfield_{nn}$ 和 $\Kfield_{n\rho}$ 的例子：

1. 域 $\Kfield_{nn}$ 包括 Lagrange 属领域，它们可以定义为
\begin{quote}
“$x_1\cdots x_n$ 的所有有理（以及整有理）函数的总体，这些函数允许 $x_1\cdots x_n$ 的某个置换群 $G$ 的置换。”
\end{quote}
它们总是包含对称函数域，因而也包含 $n$ 个代数无关的初等对称函数。

2. 域 $\Kfield_{n\rho}$ 包括射影不变量域，它们由一个或多个基本型的所有有理（以及整有理）不变量构成。\srcfn{*)}{只考虑行列式为 $1$ 的变换是适宜的；这样，任意多个不变量的任意有理组合仍然允许该变换，并且确实得到一个域。单独取出的齐次、等重不变量不构成域，但它们构成一个系统 $\Ssys_{n\rho}$。} 这里 $\rho<n$，因为代数无关不变量的个数总是小于系数的个数。

对于射影群的子群所对应的不变量域，也有相应的说法。

\section*{§\,2. 关于代数相关函数的引理。}

本节的引理将在 §\,3 中说明：系统的代数秩就是它真正的特征数。确切地说，该引理说明，通过依次把若干不定元专门化为数，使得 $\rho$ 个代数无关函数仍保持代数无关，则任意一个代数依赖于这 $\rho$ 个函数的函数，既不能恒等为零，也不能变为不定。

因此，设系统 \[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\] 具有代数秩 $\rho$，其中 $\rho<n$，并设 $h(x)$ 是一个代数依赖于函数 \NFolio{6}{166}(1) 的有理函数。由已知定理，(1) 的函数矩阵的秩等于 $\rho$。因此，例如可以给不定元重新命名，使得 \[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\] 其中 $G(x)$ 照例表示函数 (1) 的公分母。

\emph{现在选择数 $a$，使得乘积 $G(x)\cdot\Gamma(x)$ 不被 $(x_i-a)$ 整除}，这里 $i$ 被理解为 $\rho+1,\rho+2,\ldots,n$ 中的一个数。这样，当 $x_i=a$ 时，函数 (1) 的公分母不可能消失，并且 $\rho$ 个函数 \[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\] 同样代数无关。按我们的说法，系统 (1) 的代数秩在代入 $x_i=a$ 后保持不变。

设 $h(x)$ 关于函数 (1) 所满足的不可约方程为 \[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\] 其中 $A_0(g_1\cdots g_\rho)$ 与 $A_\tau(g_1\cdots g_\rho)$ 不恒等为零。为了由此过渡到多项式之间的恒等式，我们置 \[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\] 并注意到------由于假定 $h(x)$ 为既约表示------$H_1(x)$ 与 $H_2(x)$ 互素。由 (5)，(4) 变为 \[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\] 其中 $B_k$ 是 $G,G_i$ 中的齐次型，并且非负指数 $\sigma_k$ 中至少有一个必须为零。

现在假设 $H_1(x)$ 可被 $(x_i-a)$ 整除。那么由 (6)，\[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\] 也会被 $(x_i-a)$ 整除。按假设，这对于 $G(x)$ 是排除的；于是由 $B_\tau$ 的可整除性还会推出 \[
  A_\tau=B_\tau:G^\lambda
\] 的可整除性，并且函数 (3) 之间就会存在关系 $A_\tau=0$，这与所假定的代数无关性矛盾。最后，由于 $H_2(x)$ 与 $H_1(x)$ \NFolio{6}{167}互素，它也不能被 $(x_i-a)$ 整除；\srcfn{*)}{这个最后结论依赖于既约表示；若作代入 $x_i=a$, $x_k=b$ 而其余假设保持，则不再可能。那时 $H_1(x)$ 与 $H_2(x)$ 可能同时消失，商在代入下会变成不定的 $=\frac00$；例如 \[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\] 在代入 $x_3=0$, $x_4=0$ 时。} 因而 $H_1(x)$ 可被 $(x_i-a)$ 整除的假设导致矛盾。以同样方式可证明 $H_2(x)$ 也不能被 $(x_i-a)$ 整除。因此函数 $[h(x)]_{x_i=a}=k(x)$ 既不能恒等为零，也不能变为不定。

上述结论现在可以再次应用于系统 (3) 和函数 $k(x)$，后者也再次假定为既约表示；继续这个过程，最终得到如下引理。

\emph{引理：两个系统} \[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\] \emph{各自具有代数秩 $\rho$，其中 $\rho<n$，并且例如设} \[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\] \emph{数} \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] \emph{应当选得使得在代入} \[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\] \emph{时，乘积 $G(x)\cdot\Gamma(x)$ 不消失，也就是系统 (1) 的代数秩被保持。在连续代入} \[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\] \emph{中，函数 $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ 每次都化为既约表示。在这些假设下，在函数 $h^*(x_1\cdots x_\rho)$ 中，分子和分母都不能恒等为零，并且该函数也不能变为 $\frac00$。}\srcfn{**)}{例如，在前注中的函数 $h(x)$ 中，连续代入给出 \[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{§\,3. 系统 $\Ssys_{n\rho}$ 到系统 $\Ssys^*_{\rho\rho}$ 的一一映射。}

\NFolio{6}{168}由引理，我们将立即得到把系统 $\Ssys_{n\rho}$ 映到系统 $\Ssys^*_{\rho\rho}$ 的映射，即通过把若干不定元替换为数；由此，代数秩 $\rho$ 显示为真正的特征数。

由于 $\Ssys_{n\rho}$ 具有代数秩 $\rho$，所以存在 $\Ssys_{n\rho}$ 中的 $\rho$ 个函数 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& g_1(x)\cdots g_\rho(x),
\end{array}
\] 它们代数无关。此外，如果 $f(x)$ 表示 $\Ssys_{n\rho}$ 中任意函数，则系统 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1(x)\cdots g_\rho(x),\ f(x)
\end{array}
\] 也具有代数秩 $\rho$，并且系统 (1) 与 (2) 满足引理的条件。\srcfn{*)}{如有必要，不定元应重新编号。}

因此，若按照引理确定数 \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] 使得系统 (1) 的代数秩 $\rho$ 在代入下保持不变------这可以用任意多种方式做到------则由 \[
\begin{array}{c}
[f(x)]_{(x_n=a_n)}=f^{(n-1)}(x);\quad
[f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x);\\[0.25em]
[f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}=f^*(x_1\cdots x_\rho)
\end{array}
\] 所定义的函数，即 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& f^*(x_1\cdots x_\rho)
\end{array}
\] 其分子与分母都不能恒等为零。

现在让 $f(x)$ 遍历 $\Ssys_{n\rho}$ 中所有（有限或无穷多个）函数。我们考虑由所有函数 (3) 的总体组成的系统；它具有以下性质：

1. 它具有代数秩 $\rho$；因为它包含由 (1) 得到的函数 \[
g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\] 这些函数由于 $a_n,a_{n-1},\ldots,a_{\rho+1}$ 的选择而代数无关。因此该系统记为 \[
\Ssys^*_{\rho\rho}
\] \srcfn{**)}{相应地，$f^*(x)$、$g^*(x)$、\ldots{}\ldots{}应始终理解为映射函数，即 $x_1\cdots x_\rho$ 的函数。}

2. 函数 $f(x)$ 与 $f^*(x)$ 的对应毫无例外地是一一对应。

事实上，如果 $f_1(x)$ 和 $f_2(x)$ 属于 $\Ssys_{n\rho}$，则它们的差 \[
d(x)=f_1(x)-f_2(x)
\] 也代数依赖于系统 (1)；并且 \[
d^*(x)=f_1^*(x)-f_2^*(x).
\] 由于 $d(x)$ 连同系统 (1) 满足引理的条件，由 \[
d(x)\ne0
\] 必然推出 \[
d^*(x)\ne0;
\] 换言之，$\Ssys_{n\rho}$ 中不同的函数对应于 $\Ssys^*_{\rho\rho}$ 中不同的函数。

3. 从 $\Ssys^*_{\rho\rho}$ 中函数之间的每一个关系 \[
F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
\quad\text{关于 }x_1\cdots x_\rho\text{ 恒等}
\] 对于 $\Ssys_{n\rho}$ 中唯一对应的函数，推出 \[
F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
\quad\text{关于 }x_1\cdots x_n\text{ 恒等}.
\] \NFolio{6}{169}因为连同 $f_1(x),f_2(x),\ldots,f_k(x)$，这些函数的每一个有理组合也代数依赖于系统 (1)。

此外还得出 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& h(x)=F\bigl(f_1(x)\cdots f_k(x)\bigr):\\
& h^*(x)=F\bigl(f_1^*(x)\cdots f_k^*(x)\bigr).
\end{array}
\] 因此，由引理得：\[
h(x)\ne0\quad\text{则也有}\quad h^*(x)\ne0;
\] 证毕。

综上，我们得到：

\emph{定理 I：对每一个由（有限或无穷多个）有理函数组成的系统 $\Ssys_{n\rho}$，可以用任意多种方式配以一个一一对应的系统 $\Ssys^*_{\rho\rho}$，使得 $\Ssys^*_{\rho\rho}$ 的函数之间存在的所有关系也在 $\Ssys_{n\rho}$ 中保持，反过来也如此。特别地，由 (4)，一个域 $\Kfield_{n\rho}$ 又对应于一个域 $\Kfield^*_{\rho\rho}$。}

由定理 I 我们得出一个简化所有后续证明的结论：\emph{如果系统 $\Ssys_{n\rho}$ 的某些性质由系统函数之间的有限或无穷多个关系来刻画，那么只要这些性质对一个映射系统 $\Ssys^*_{\rho\rho}$ 成立，它们也对系统 $\Ssys_{n\rho}$ 成立。}

我们简称这个结论为“传递原理”。

\NFolio{6}{170}这个映射最简单的例子由代数不变量理论提供。事实上，通过线性变换，总可以把基本型的某些系数数值地固定，使得对特殊型成立的所有关系在一般情形下也仍然成立。

\section*{§\,4. 域 $\Kfield_{n\rho}$ 的有理基。}

在下面围绕基概念展开的研究中，我们将始终使用 §\,3 的“传递原理”。我们首先证明域的基的存在性，但把定义作一般表述：

\emph{定义 III：$\Ssys_{n\rho}$ 中有限多个函数称为有理基，如果 $\Ssys_{n\rho}$ 中每个函数都能用 $\Omega$ 中系数表示为这有限多个函数的有理组合。}

有理基必须含有 $\rho$ 个代数无关函数，因为从有理基导出的系统的代数秩等于有理基的代数秩。

我们首先说明，有理基的存在性证明容许传递原理。确切地说，定义 III 可以表述如下：

$\Ssys_{n\rho}$ 中的函数 \[
g_1(x),\ g_2(x),\ldots,g_k(x)
\] 构成一个有理基，当且仅当满足无穷多个关系 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& f(x)=\gamma\bigl(g_1(x)\cdots g_k(x)\bigr),
\end{array}
\] 其中 $f(x)$ 遍历 $\Ssys_{n\rho}$ 中所有函数，$\gamma$ 表示 $k$ 个变元的有理函数，并随 $f$ 而改变。

于是，如果在映射系统 $\Ssys^*_{\rho\rho}$ 中，一个有理基由 \[
g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\] 给出，并因而有关系 \[
f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\] 那么由定理 I，关系 (1) 对 $\Ssys_{n\rho}$ 成立。因此，\emph{关于有理基的传递原理}说：

\emph{由映射系统 $\Ssys^*_{\rho\rho}$ 的有理基的存在性，推出原系统 $\Ssys_{n\rho}$ 的有理基。}\srcfn{*)}{这里处理的每一个基问题，都相应地表述传递原理。}

为了证明所有域 $\Kfield_{n\rho}$ 的有理基存在，我们因此可以限于域 $\Kfield^*_{\rho\rho}$；这里，对 E. Steinitz 所用论证的一个直接推广即可达到目的。\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, §\,24, Crelles Journ. 137 (1909).}

设 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1^*(x_1\cdots x_\rho),\ldots,g_\rho^*(x_1\cdots x_\rho)
\end{array}
\] 是 $\Kfield^*_{\rho\rho}$ 中 $\rho$ \NFolio{6}{171}个代数无关函数组成的系统。通过消去 $x_1\cdots x_\rho$，得到 $\rho$ 个关系：\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& F_1\bigl(g_1^*(x)\cdots g_\rho^*(x),x_1\bigr)=0,\ldots,
F_\rho\bigl(g_1^*(x)\cdots g_\rho^*(x),x_\rho\bigr)=0,
\end{array}
\] 其中在每个关系 $F_i=0$ 中，不定元 $x_i$ 都实际出现；否则，与假设相反，函数 (2) 之间会存在代数依赖。关系 (3) 说明 \[
x_1,x_2,\ldots,x_\rho
\] 相对于 \[
\Omega\bigl(g_1^*(x)\cdots g_\rho^*(x)\bigr)
\] 是代数元素。因此，通过添加 $x_1\cdots x_\rho$ 而产生的域 \[
\Omega\bigl(g_1^*\cdots g_\rho^*;\ x_1\cdots x_\rho\bigr)=\Omega(x_1\cdots x_\rho)
\] 是 $\Omega(g_1^*\cdots g_\rho^*)$ 的有限代数扩张。由一个已知定理，\srcfn{**)}{例如参见 Weber, Lehrbuch d. Algebra I, §\,144（第一版）或 §\,55（小版）。} $\Kfield^*_{\rho\rho}$ 作为 $\Omega(g_1^*\cdots g_\rho^*)$ 与 $\Omega(x_1\cdots x_\rho)$ 之间的中间域，本身是 $\Omega(g_1^*\cdots g_\rho^*)$ 的代数扩张，而 $\Omega(x_1\cdots x_\rho)$ 是 $\Kfield^*_{\rho\rho}$ 的代数扩张。因此，$\Kfield^*_{\rho\rho}$ 由 $\Omega(g_1^*\cdots g_\rho^*)$ 通过添加 $\Kfield^*_{\rho\rho}$ 中有限多个元素得到，或者也可以通过添加\emph{一个}适当选择的函数得到；也就是说，有 \[
\Kfield^*_{\rho\rho}
=\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
=\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

由传递原理，我们因此有：

\emph{定理 II：每一个域 $\Kfield_{n\rho}$ 都具有一个代数秩为 $\rho$ 的有理基；特别地，有理基可以选得使它至多含有 $\rho+1$ 个函数。}

设 $\Kfield_{n\rho}$ 中 $\rho$ 个代数无关函数的一个任意系统由 $h_1(x)\cdots h_\rho(x)$ 给出，它可由上述方法扩充为一个有理基：\[
h_1(x)\cdots h_\rho(x);\ h_{\rho+1}(x)\cdots h_\sigma(x)
\] 由定义性质，存在关系：\[
\begin{array}{ll}
h_i(x)=\chi_i\bigl(g_1(x)\cdots g_k(x)\bigr)&(i=1,2,\ldots,\sigma),\\
g_j(x)=\psi_j\bigl(h_1(x)\cdots h_\sigma(x)\bigr)&(j=1,2,\ldots,k),
\end{array}
\] 其中 $\chi_i$、$\psi_j$ 表示其变元的有理函数；也就是说：

从任意一个有理基，通过双有理变换可得到任何另一个有理基；并且：

如果 \[
h_1(x)\cdots h_\rho(x)
\] 是 $\Kfield_{n\rho}$ 中 $\rho$ 个代数无关函数的一个任意系统，那么 $\Kfield_{n\rho}$ 是 \[
\Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\] 上的（有限）代数域。

\section*{§\,5. 域 $\Kfield_{n\rho}$ 的对合型与对合基。}

在 §\,4 \NFolio{6}{172}中构造的每个有理基都有一个缺点，即依赖任意选择的起始函数；现在我们证明存在一个\emph{由域唯一确定的有理基}。

由 §\,4，$\Omega(x_1\cdots x_\rho)$ 是 $\Kfield^*_{\rho\rho}$ 的代数扩张，设其次数为 $i$；并且由于 \[
\Kfield^*_{\rho\rho}(x_1\cdots x_\rho)=\Omega(x_1\cdots x_\rho)
\] 它由添加元素 $x_1\cdots x_\rho$ 而产生，这些元素相对于 $\Kfield^*_{\rho\rho}$ 是代数的。因此我们考虑相对于 $\Kfield^*_{\rho\rho}$ 不可约的整函数 $\Phi^*(z,u)$，其零点为 \[
z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\] 并且它关于 $z$ 是 $i$ 次的。此外，作为与 $[z-u(x)]$ 共轭的量的乘积，$\Phi^*(z,u)$ 是 $z,u_1\cdots u_\rho$ 的 $i$ 维齐次型；因此，它含有一个来自 $\Kfield^*_{\rho\rho}$、不含 $u$ 的函数作为 $z^i$ 的系数。如果我们通过除法使这个最高系数等于 $1$，则不可约函数 $\Phi^*(z,u)$ 被唯一确定。这样定义的齐次型 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle \Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] 称为 $\Kfield^*_{\rho\rho}$ 的\emph{对合型}；\srcfn{*)}{这个名称的理由将在本节末尾变得清楚；$\sum'$ 表示求和遍及除 $z^i$ 以外的所有项。} 由 (1) 得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \Phi(z,u)=z^i+\sum{}'g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] 作为 $\Kfield_{n\rho}$ 的\emph{对合型}。

对合型 $\Phi^*(z,u)$ 的系数将会表明是 $\Kfield^*_{\rho\rho}$ 的一个有理基；也就是说，有关系 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\bigr)=\Kfield^*_{\rho\rho}\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{array}
\] 证明如下。注意到 $\Phi^*(z,u)$ \NFolio{6}{173}的系数属于 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$，并且由于它相对于 $\Kfield^*_{\rho\rho}$ 不可约，它对于这个子域更加不可约。因此 $\Phi^*(z,u)$ 给出 $u(x)$ 相对于 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 的不可约方程。于是 $\Omega(x_1\cdots x_\rho)$ 是 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 的一个代数扩张，次数为 $i$。由于 $\Kfield^*_{\rho\rho}$ 位于 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 与 $\Omega(x_1\cdots x_\rho)$ 之间，次数相等按已知事实蕴涵域相等，从而得到关系 (3)。由传递原理，$\Phi(z,u)$ 的系数相应地给出 $\Kfield_{n\rho}$ 的一个有理基；即我们有：

\emph{定理 III：对合型的系数构成一个由域确定的有理基，即对合基；对于域 $\Kfield_{\rho\rho}$，这个基是唯一确定的。}\srcfn{*)}{对于域 $\Kfield_{n\rho}$，对合型可能依赖于映射；唯一性可以通过带不定系数的映射获得。}

我们补充这个事实的一个非有理解释，它建立了与对合的几何理论的联系。

在一个扩张域中，$\Phi^*(z,u)$ 分解为线性因子如下：\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \Phi^*(z,u)=(z-u_1x_1-\cdots-u_\rho x_\rho)(z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\[0.25em]
& \qquad\qquad\quad (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{array}
\] 与 (1) 比较可知，函数 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\] 等同于下列各行量的初等对称函数：\[
\begin{array}{@{}l@{\quad}cccc@{}}
(5)&x_1&x_2&\cdots&x_\rho\\
&x_1^{(1)}&x_2^{(1)}&\cdots&x_\rho^{(1)}\\
&\vdots&&&\\
&x_1^{(i-1)}&x_2^{(i-1)}&\cdots&x_\rho^{(i-1)}.
\end{array}
\] 因此，$\Kfield^*_{\rho\rho}$ 中每一个函数，作为这些初等函数的有理组合，都关于量行 (5) 对称；反过来，量行 (5) 的每个对称函数都属于 $\Kfield^*_{\rho\rho}$。

于是，当 \[
f^*(x)=\frac{F^*(x)}{H^*(x)}
\] \NFolio{6}{174}遍历 $\Kfield^*_{\rho\rho}$ 中所有函数时，存在一个无穷多关系组成的系统：\[
\begin{array}{@{}l@{\quad}c@{}}
(6)&\displaystyle \frac{F^*(x)}{H^*(x)}=\frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=\frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})};
\end{array}
\] 或概括为：\[
F^*(x^{(k)})H^*(x^{(l)})-F^*(x^{(l)})H^*(x^{(k)})=0\qquad\Bigl(\genfrac{}{}{0pt}{}{k}{l}=0,1,\cdots,(i-1)\Bigr);
\] 其中 $F^*(x^{(k)})$ 和 $H^*(x^{(k)})$ 都不恒等为零，因为它们与 $F^*(x)$、$H^*(x)$ 共轭，并且形式上对称。

反过来，对于满足无穷多关系 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)&F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,\qquad H^*(\xi)\ne0
\end{array}
\] 的每一行量 $\xi$，都可得到其属于量行 (5)。

事实上，如果 $G^*(x)$ 表示 $\Phi^*(z,u)$ 的系数的公分母，那么由假设 (7)，函数 \[
G^*(\xi)\cdot\Phi^*(z,u;\xi)
\] 它关于 $\xi$ 也为整函数，并不恒等为零------也就是说，$\Phi^*(z,u;\xi)$ 的系数不变成不定------且具有零点 \[
z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho
\] 由于 (7)，$\Phi^*(z,u;x)$ 因而也具有零点 $z=u(\xi)$；也就是说，$\xi$ 属于量行 (5)。若 $\xi$ 满足关于某个共轭量行的方程系统，则由 (6) 有相应断言：\[
F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] 因此，量行 (5) 被定义为方程系统 \[
F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] 的解 $\xi$，其中 $\frac{F^*(x)}{H^*(x)}$ 遍历 $\Kfield^*_{\rho\rho}$ 中所有函数；这里的行 $x$ 也可以由任何共轭行来替换。

从几何上说，若把每一行 $x$ 解释为一个点，则 (7) 的解在一个 $\rho$ 维线性空间中表示 $\infty^\rho$ 个点群，每个点群有 $i$ 个点，并且这个群中的任意一个点唯一决定该个别群。这样的点群系统称为“\emph{线性空间中的对合}”。\srcfn{*)}{(7) 中被排除的那些解，即 $F^*(\xi)=0$, $H^*(\xi)=0$ 的解，以及与对合基相应的方程系统中被排除的解，称为对合的基本点；其中还包括由齐次化产生的点，即“位于无穷远处”的点。}

相应地，一个域 $\Kfield_{n\rho}$ \NFolio{6}{175}刻画了一个由曲线、曲面等等组成的线性空间中的对合。

根据上面的讨论，$\Omega(x_1\cdots x_\rho)$ 关于 $\Kfield^*_{\rho\rho}$ 的次数 $i$ 等于满足附加条件 $H^*(\xi)\ne0$ 的 (7) 的解系统个数------我们可以把它们称为 $\Kfield^*_{\rho\rho}$ 的解系统。因此，用于证明对合基存在性的论证也允许如下非有理的表述：

“如果 $\Lsys^*$ 是 $\Kfield^*_{\rho\rho}$ 的一个因子，并且域 $\Lsys^*$ 的每一个解系统也是 $\Kfield^*_{\rho\rho}$ 的一个解系统，那么 $\Lsys^*$ 与 $\Kfield^*_{\rho\rho}$ 相同。”

由传递原理，对于 $\Kfield_{n\rho}$ 的因子 $\Lsys$ 也有相应说法。

\section*{§\,6. 域 $\Kfield_{n\rho}$ 的最小基。}

本节给出已知定理的概览，但采用一种由传递原理和有理基存在性所可能的扩展表述。

\emph{定义 IV：$\Kfield_{n\rho}$ 的有理基若只含有最小数目 $\rho$ 个函数，则称为最小基；这些函数于是必须是代数无关的。}

由 Lüroth、Castelnuovo 和 Enriques 的定理\srcfn{*)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc., 第 21 卷, 1912 年 1 月 21 日。} 得到如下事实：

I. 每一个域 $\Kfield_{n1}$ 都具有一个最小基，即该域的 Lüroth 函数，它在分式线性变换之下唯一确定。

II. 对于域 $\Kfield_{n2}$，如果允许系数领域 $\Omega$ 作代数扩张，则最小基总是存在，并且一般也只有在这种情况下存在。

III. 对于域 $\Kfield_{n\rho}$（$\rho\ge3$），一般不存在最小基。对于具有最小基的特殊域 $\Kfield_{n\rho}$，尚未尝试作出特征刻画。

我们简要说明 E. Steinitz 给出的域 $\Kfield^*_{11}$ 情形下 Lüroth 定理的证明：\srcfn{**)}{前引文，§\,24。}

设 $\Phi^*(z,u)$ 为 $\Kfield^*_{11}$ 的对合型，$\psi^*(x)$ 为 $\Phi^*(z,u)$ 的任意一个实际含有不定元 $x$ 的系数。可以看出，$\Omega(x)$ 关于 $\Omega(\psi^*(x))$ 的次数等于 $\Omega(x)$ 关于 $\Kfield^*_{11}$ \NFolio{6}{176}的次数，由此推出域相等。此外，如果 $\Omega(\chi^*(x))$ 等于 $\Omega(\psi^*(x))$，则 $\chi^*(x)$ 与 $\psi^*(x)$ 的相互有理依赖蕴涵这两个函数之间的分式线性依赖。

因此，由传递原理，Lüroth 定理也容许如下表述：

\emph{域 $\Kfield_{n1}$ 的最小基由对合基中的任意一个函数构成；并且 $\Kfield_{n1}$ 的对合基中任意两个函数彼此分式线性地依赖。}

G. Castelnuovo 借助对合的几何理论，对由三个函数的有理基导出的域 $\Kfield^*_{22}$ 证明事实 II。由于传递原理在系数领域 $\Omega$ 的有限代数扩张下也保持有效，有理基的存在性便使这个证明对所有域 $\Kfield_{n2}$ 完成。

关于 III，应当指出，Enriques 构造了三维空间中的一个非有理对合；也就是说，一个没有最小基的域 $\Kfield_{33}$。

\section*{§\,7. 任意系统 $\Ssys_{n\rho}$、线性族 $\Lsys_{n\rho}$ 以及有理函数的整环 $\Jdom_{n\rho}$。有理基的存在。}

由域 $\Kfield_{n\rho}$ 的有理基的存在性，现在可以推出任意有理函数系统和整有理函数系统的有理基。我们按照这些系统由加法、乘法和除法这些基本运算相互逐次产生的顺序来排列它们。

I. 如往常一样，$\Ssys_{n\rho}$ 表示 $n$ 个不定元的有理函数（或整有理函数）的任意系统，其代数秩为 $\rho$。来自 $\Omega$ 的量也算作属于这个系统。

II. 如果系统 $\Lsys_{n\rho}$ 满足下列条件，则称它为\emph{线性族}：

1. 与 $f(x)$ 同时，$\Lsys_{n\rho}$ 总还包含 $c\cdot f(x)$，其中 $c$ 是 $\Omega$ 中的任意量；

2. 与 $f(x)$ 和 $g(x)$ 同时，$\Lsys_{n\rho}$ 总还包含 $f(x)+g(x)$。

III. 线性族 $\Jdom_{n\rho}$ 在进一步满足下列条件时称为\emph{整环}：

3. 与 $f(x)$ 和 $g(x)$ 同时，$\Jdom_{n\rho}$ 总还包含 $f(x)\cdot g(x)$。

IV. 整环 $\Kfield_{n\rho}$ 在进一步满足下列条件时称为\emph{域}：

4. 与 $f(x)$ 和 $g(x)$ 同时------其中 $g(x)\ne0$------$\Kfield_{n\rho}$ 总还包含商 $f(x):g(x)$。

条件 1 到 4 就是 §\,1 中对域给出的条件。\srcfn{*)}{$f(x)$ 和 $g(x)$ 也可以是零次的，即为 $\Omega$ 中的量。}

\NFolio{6}{177}现在要把这些领域依次由彼此推出。

a) 任意系统 $\Ssys_{n\rho}$ 由下列要求扩充为一个线性族 $\Lsys_{n\rho}$：

除 $\Ssys_{n\rho}$ 之外，$\Lsys_{n\rho}$ 包含所有且仅包含那些函数 $h(x)$，这些函数可用 $\Ssys_{n\rho}$ 中有限个函数并以 $\Omega$ 中的系数线性表示：\[
h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\] 其中 $f_1(x)\cdots f_k(x)$ 遍历 $\Ssys_{n\rho}$ 中的全部函数，而 $c_1\cdots c_k$ 遍历 $\Omega$ 中的全部量。

因为把系统中函数的有理组合添加进去，会保持一个系统的代数秩不变。$\Lsys_{n\rho}$ 满足条件 1 和 2，因而是线性族。并且，任何包含 $\Ssys_{n\rho}$ 的线性族，按 1 和 2 也包含 $\Lsys_{n\rho}$；所以 $\Lsys_{n\rho}$ 是包含 $\Ssys_{n\rho}$ 的最小线性族。

b) 相应地，从线性族 $\Lsys_{n\rho}$ 由下列要求产生包含它的最小整环 $\Jdom_{n\rho}$：

除 $\Lsys_{n\rho}$ 之外，$\Jdom_{n\rho}$ 包含所有且仅包含那些函数 $h(x)$，这些函数能够表示为 $\Lsys_{n\rho}$ 中有限个函数 $f_1(x)\cdots f_k(x)$ 的、以 $\Omega$ 中的系数作成的\emph{整有理组合}；这里 $f_1(x)\cdots f_k(x)$ 遍历 $\Lsys_{n\rho}$ 中的全部函数。

c) 最后，从整环 $\Jdom_{n\rho}$ 由下列要求产生包含它的最小域 $\Kfield_{n\rho}$：除 $\Jdom_{n\rho}$ 之外，$\Kfield_{n\rho}$ 包含所有且仅包含那些函数 $h(x)$，这些函数可表示为 $\Jdom_{n\rho}$ 中两个函数的商。

把这三个扩充合并为一步，就得到：

\emph{每一个系统 $\Ssys_{n\rho}$ 都可以由下列要求扩充为包含它的最小域 $\Kfield_{n\rho}$：}

\emph{除 $\Ssys_{n\rho}$ 之外，$\Kfield_{n\rho}$ 包含所有且仅包含那些函数 $h(x)$，这些函数能够表示为 $\Ssys_{n\rho}$ 中有限个函数 $f_1(x)\cdots f_k(x)$ 的、以 $\Omega$ 中的系数作成的有理组合；这里 $f_1(x)\cdots f_k(x)$ 遍历 $\Ssys_{n\rho}$ 中的全部函数。}

\NFolio{6}{178}由后一事实，直接得出任意领域的有理基的存在：

令 $\Kfield_{n\rho}$ 为包含 $\Ssys_{n\rho}$ 的最小域，并设 $\Kfield_{n\rho}$ 的一个有理基由 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\end{array}
\] 给出。按照 $\Kfield_{n\rho}$ 的定义，存在关系 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&h_1(x)=\gamma_1(g_1(x)\cdots g_\lambda(x));\quad\ldots;\quad h_\sigma(x)=\gamma_\sigma(g_\mu(x)\cdots g_\nu(x)),
\end{array}
\] 其中 $\gamma_1\cdots\gamma_\sigma$ 是其自变量的有理函数，而 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&g_1(x)\cdots g_\lambda(x),\ldots,g_\mu(x)\cdots g_\nu(x)
\end{array}
\] 全都属于 $\Ssys_{n\rho}$。由于关系 (2)，(3) 除了 (1) 之外也表示 $\Kfield_{n\rho}$ 的一个有理基；又因为函数 (3) 属于 $\Ssys_{n\rho}$，它同时也是 $\Ssys_{n\rho}$ 的一个有理基。因此有

\emph{定理 IV：有理函数（或整有理函数）的任意系统 $\Ssys_{n\rho}$ 都有一个有理基，它由该系统中有限个函数组成，代数秩为 $\rho$。}

现在特别令 $\Lsys_{n\rho}$ 为一个线性族，并令 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)&g_1(x)\cdots g_\rho(x),\ g_{\rho+1}(x)\cdots g_\nu(x)
\end{array}
\] 为 $\Lsys_{n\rho}$ 的一个有理基。假设例如 \[
g_1(x)\cdots g_\rho(x)
\] 是代数无关的。如果于是置 \[
g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\] 那么可以把 $c_i$ 选为 $\Omega$ 中的数，使得 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&g_1(x)\cdots g_\rho(x),\ g(x)
\end{array}
\] 成为最小包含域 $\Kfield_{n\rho}$ 的一个有理基。但由于 $\Lsys_{n\rho}$ 是线性族，$g(x)$ 属于 $\Lsys_{n\rho}$，而 (5) 表示 $\Lsys_{n\rho}$ 的一个有理基；也就是说：

\emph{定理 V：有理函数（或整有理函数）的每一个线性族 $\Lsys_{n\rho}$ 的有理基------因而特别地，每一个整环 $\Jdom_{n\rho}$ 和每一个域 $\Kfield_{n\rho}$ 的有理基------都可以特别选成至多含有 $\rho+1$ 个函数（且至少含有 $\rho$ 个函数）。}

因此，§\,4 中对域的有理基函数个数所得的界，依赖于域作为线性族这一性质；而在最小基存在时把函数个数限制为 $\rho$，则使用了域的全部假设。

还需注意，按照 §\,3 (4)，系统以及包含它们的最小系统的全部特征性质，在映射之下都保持不变。

\section*{§\,8. 由多项式组成的整环 $\Jdom_{n\rho}$ 的对合基。}

\NFolio{6}{179}在以下各节中，我们处理元素为整有理函数（多项式）的系统 $\Ssys_{n\rho}$；首先处理由多项式组成的整环 $\Jdom_{n\rho}$。对于这些领域 $\Jdom_{n\rho}$，须先确定整除性的概念。

设 $F(x),G(x)$ 为 $\Jdom_{n\rho}$ 中的两个多项式，并设 $L(x)$ 为这些多项式的一个公因子，使得 \[
F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\] 当且仅当三个多项式 $L(x),F_1(x),G_1(x)$ 都属于 $\Jdom_{n\rho}$ 时，称 $L(x)$ 为\emph{$\Jdom_{n\rho}$ 中的公因子}。

如果 $\Jdom_{n\rho}$ 中的两个多项式在 $\Jdom_{n\rho}$ 中没有公因子，则称它们在 $\Jdom_{n\rho}$ 中\emph{互素}。

设 $\Kfield_{n\rho}$ 为包含 $\Jdom_{n\rho}$ 的最小域。由定义可知，$\Kfield_{n\rho}$ 中的每个函数都有表示 \[
f(x)=F_1(x):F_2(x),
\] 其中 $F_1(x),F_2(x)$ 属于 $\Jdom_{n\rho}$，并且在 $\Jdom_{n\rho}$ 中互素。相应地，$\Kfield_{n\rho}$ 中的若干函数可以化为 $\Jdom_{n\rho}$ 中的公分母：\[
f_1(x)=\frac{F_1(x)}{F(x)}\cdots f_k(x)=\frac{F_k(x)}{F(x)}.
\] 当且仅当 $\Jdom_{n\rho}$ 中的多项式 $F(x),F_1(x),\ldots,F_k(x)$ 在 $\Jdom_{n\rho}$ 中互素时，称 $F(x)$ 为\emph{$\Jdom_{n\rho}$ 中的最小公分母}。

这样的表示可能以不同方式实现，因为在 $\Jdom_{n\rho}$ 中一般不成立分解为不可约函数的唯一分解律。

现在，我们把对合型和对合基的概念转移到整环，来研究 $\Kfield_{n\rho}$ 的对合基对于 $\Jdom_{n\rho}$ 的意义。设 \[
\begin{gathered}
\Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 为 $\Kfield_{n\rho}$ 的一个对合型，并设 $G(x)$ 为 $\Phi(z,u)$ 各系数在 $\Jdom_{n\rho}$ 中的一个最小公分母。乘以 $G(x)$ 后，$\Phi(z,u)$ 变为一个型 $\Psi(z,u)$，其系数为 $\Jdom_{n\rho}$ 中的多项式，并且在 $\Jdom_{n\rho}$ 中互素：\[
\begin{gathered}
G(x)\cdot\Phi(z,u)=\Psi(z,u)=G(x)z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{gathered}
\]

\emph{凡是由 $\Kfield_{n\rho}$ 的一个对合型 $\Phi(z,u)$ 乘以 $\Jdom_{n\rho}$ 中的一个多项式而得到的型 $\Psi(z,u)$，若 $\Psi(z,u)$ 的系数为 $\Jdom_{n\rho}$ 中的多项式并且在 $\Jdom_{n\rho}$ 中互素，就称为 $\Jdom_{n\rho}$ 的一个对合型，而 $\Psi(z,u)$ 的系数称为一个相应的对合基。}

\NFolio{6}{180}由 $\Kfield_{n\rho}$ 的对合基的意义首先清楚可见，$\Jdom_{n\rho}$ 的每一个对合基同时也是有理基。为进一步研究，我们考察一个映射领域 $\Jdom^*_{\rho\rho}$，对于它的最小包含域 $\Kfield^*_{\rho\rho}$，以 \[
z=u_1x_1+\cdots+u_\rho x_\rho
\] 为零点的不可约方程由 $\Phi^*(z,u)=0$ 给出。

按照 §\,5，\[
\begin{gathered}
\Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 的系数表示相对于 $\Kfield^*_{\rho\rho}$ 共轭的若干量行 \[
x,\ x^{(1)}\cdots x^{(i-1)}
\] 的初等对称函数。令 $F^*(x)$ 为 $\Kfield^*_{\rho\rho}$ 中任意一个多项式。由于 \[
F^*(x)=\frac1i\left(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\right),
\] 可知 $F^*(x)$ 是这些量行的整对称函数；因此它能够表示为初等对称函数的整有理组合，也就是表示为函数 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
\] 的整有理组合。如果现在 \[
\begin{gathered}
G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)=G^*(x)z^i+
\sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 是 $\Jdom^*_{\rho\rho}$ 的一个对合型，那么 $\Kfield^*_{\rho\rho}$ 中的每个多项式，特别是 $\Jdom^*_{\rho\rho}$ 中的每个多项式，都是商 \[
G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\] 的整有理组合。

考虑到传递原理，就得到

\emph{定理 VI：对于每一个多项式的整环 $\Jdom_{n\rho}$，至少存在一个特殊的有理基，即对合基；在用对合基的函数对 $\Jdom_{n\rho}$ 中所有多项式作有理表示时，分母中只出现某个固定函数（相应对合型的最高系数）的幂。}

\section*{\protect\NFolio{6}{181}§\,9. 由多项式组成的相对整领域 $\Gdom_{n\rho}$。}

下面考察由多项式组成的特殊整环，它们构成整环与域之间的一个中间阶段。

由多项式组成的整环 $\Gdom_{n\rho}$ 在下列条件下称为“相对整领域”：

\emph{4a) 与 $F(x)$ 和 $G(x)$ 同时------其中 $G(x)\ne0$------$\Gdom_{n\rho}$ 总是且仅在商 $F(x):G(x)$ 关于不定元为整、也就是为多项式时，包含这个商。}

首先要证明，相对整领域与一个有理函数域 $\Kfield_{n\sigma}$（$\sigma\ge \rho$）中全部多项式的集合相同。

设 $\Kfield_{n\rho}$ 是包含 $\Gdom_{n\rho}$ 的最小域。对于 $\Kfield_{n\rho}$ 中的每个函数 $f(x)$，存在一个作为 $\Gdom_{n\rho}$ 中两个多项式的商的表示：\[
f(x)=F_1(x):F_2(x),
\] 这里也允许零次多项式。只要 $f(x)$ 成为多项式，它就按条件 4a) 属于 $\Gdom_{n\rho}$；而由于 $\Gdom_{n\rho}$ 不能包含其他多项式，\emph{每一个相对整领域 $\Gdom_{n\rho}$ 都与其最小包含域中的全部多项式相同。}

反过来，令 $\Kfield_{n\sigma}$ 为任意一个有理函数域（因此不一定是某个给定系统的最小包含域），并令 $\mathfrak J$ 为 $\Kfield_{n\sigma}$ 中所含多项式的全体。$\mathfrak J$ 满足整环的条件 1、2、3 以及条件 4a)，所以是一个相对整领域；也就是说，\emph{一个域 $\Kfield_{n\sigma}$ 中所含全部多项式构成一个相对整领域 $\Gdom_{n\rho}$（$\rho\le\sigma$）。}\srcfn{*)}{也可以有 $\rho=0$；也就是说，$\Kfield_{n\sigma}$ 中的全部多项式由系数领域 $\Omega$ 的元素组成。}

我们还要说明，相对整领域与 Hilbert 的“相对整函数的整环”相同。\srcfn{**)}{D. Hilbert: Mathematische Probleme. 1900 年巴黎报告，第 14 问题（Göttinger Nachrichten 1900）。}

设 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1(x)\cdots G_k(x)
\end{array}
\] 为 $\Gdom_{n\rho}$ 的一个有理基。按条件 1、2、3、4a，多项式 (1) 的任何有理组合，只要关于不定元为整、即成为多项式，就属于 $\Gdom_{n\rho}$。反过来，$\Gdom_{n\rho}$ \NFolio{6}{182}中的每一个多项式，按有理基的概念，都可以由多项式 (1) 有理表示；因此 $\Gdom_{n\rho}$ \emph{正是那些多项式 (1) 的有理组合的全体，其中这些组合关于不定元为整，也就是说为多项式。} 于是我们得到从特殊有理基出发的 Hilbert 定义；而我们的定义只使用领域的抽象性质。

对于相对整领域，§\,8 中为一般整环给出的公因子定义可以简化：

设 $F(x),G(x)$ 为 $\Gdom_{n\rho}$ 中的两个多项式，并设 $L(x)$ 为这些多项式的一个公因子。那么，当且仅当 $L(x)$ 属于 $\Gdom_{n\rho}$ 时，称 $L(x)$ 为\emph{$\Gdom_{n\rho}$ 中的公因子}。

因为商 $F(x):L(x)$ 与 $G(x):L(x)$ 的归属随后由条件 4a) 得出。

相对整领域的另一个本质性质是，“关于 $\Gdom_{n\rho}$ 代数整”的概念可以借助任意方程来定义，正如代数数域或域 $\Omega(x_1\cdots x_n)$ 中所熟知的那样。

\emph{定义 V：一个量 $\xi$ 称为关于 $\Gdom_{n\rho}$ 代数整------或也称相对代数整--，如果它满足某个方程，其最高系数为单位，其余系数为 $\Gdom_{n\rho}$ 中的多项式。}

事实上，假设相对代数整的量 $\xi$ 例如满足方程 \[
L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0
\] $L(z)$ 可被关于最小包含域 $\Kfield_{n\rho}$ 不可约的整函数 \[
M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x)
\] 整除。但由这种整除性，根据 Gauss 定理的已知推广\srcfn{*)}{例如参见 J. König: Einleitung in die allgemeine Theorie der algebraischen Größen（Leipzig, B. G. Teubner, 1903），第 IX 章，§\,2，或 Weber（小版），§\,20。}，可知有理函数 $H_1(x)\cdots H_\mu(x)$ 是 $\Gdom_{n\rho}$ 中的多项式，因此属于 $\Kfield_{n\rho}$。于是相对代数整量 $\xi$ 的定义可以从不可约方程得到。特别地，$\Gdom_{n\rho}$ 中的每个多项式 $F(x)$ 也关于 $\Gdom_{n\rho}$ 代数整，因为它满足方程 $z-F(x)=0$。

还应指出，对于多项式的整环 $\Jdom_{n\rho}$，类似于最小包含域，包含它的最小相对整领域 $\Gdom_{n\rho}$ 也由下列要求定义：

与 $\Jdom_{n\rho}$ 同时，$\Gdom_{n\rho}$ 包含所有且仅包含那些多项式 $H(x)$，它们可表示为 $\Jdom_{n\rho}$ 中两个多项式的商。

由这个定义还得到：从 \NFolio{6}{183}$\Jdom_{n\rho}$ 的每个对合型和对合基，通过至多分离掉基中所有多项式在 $\Gdom_{n\rho}$ 中的一个公因子，就产生 $\Gdom_{n\rho}$ 的相应对合型和对合基。

因为 $\Jdom_{n\rho}$ 和 $\Gdom_{n\rho}$ 具有同一个最小包含域 $\Kfield_{n\rho}$；而 $\Jdom_{n\rho}$ 的每个对合型，都由 $\Kfield_{n\rho}$ 的一个对合型乘以 $\Jdom_{n\rho}$ 中的多项式得到，因此具有 $\Gdom_{n\rho}$ 中的系数；不过这些系数可能在 $\Gdom_{n\rho}$ 中具有公因子。\srcfn{*)}{例如，对于由 $x_1^2$ 和 $x_1x_2$ 的所有整有理组合所组成的整环 $\Jdom_{22}$，得到如下对合型：\[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\] 由于 $x_1^2$ 属于 $\Jdom_{22}$，因而更属于最小包含相对整领域 $\Gdom_{22}$，于是它是 $\Gdom_{22}$ 中的公因子，所以得到 $\Gdom_{22}$ 的如下对合型：\[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

最后还要指出，相对整领域 $\Gdom_{n\rho}$ 的\emph{映射领域}，按 §\,7 又是一个多项式的整环 $\Jdom^*_{\rho\rho}$，但它本身不一定是相对整领域。因为如果 $F(x)$ 和 $G(x)$ 是 $\Gdom_{n\rho}$ 中的两个多项式，而它们的商不是多项式、因而不属于 $\Gdom_{n\rho}$，那么商 $F^*(x):G^*(x)$ 也不属于 $\Jdom^*_{\rho\rho}$。可是，这个由若干不定元的特殊化而来的商，很可能是一个多项式，于是对于 $\Jdom^*_{\rho\rho}$，条件 4a) 就不满足。\srcfn{**)}{例如令 $\Gdom_{32}$ 由所有可表示为 $F=x_1^2x_2$ 和 $G=x_1^2(1+x_3)$ 的有理组合的多项式组成。可允许的特殊化 $x_3=0$ 给出 $F^*:G^*=x_2$，而 $F:G$ 不是多项式。因此 $\Jdom^*_{22}$ 不是相对整领域。}

\section*{§\,10. 第一种相对整领域及其整性基。}

§\,9 中引入的概念（定义 V）“相对代数整”，使我们能够给出一类相对整领域，它们是有限整环；从而，至少对于这一类，可以肯定地回答 D. Hilbert 提出的一个问题（Math. Probleme, 第 14 问题）。我们给出如下定义：

\emph{定义 VI：$\Ssys_{n\rho}$ 中有限个多项式称为一个整性基，如果 $\Ssys_{n\rho}$ 中的每个多项式都能用来自 $\Omega$ 的系数表示为这有限个多项式的整有理组合。一个具有整性基的多项式整环称为有限整环。}

对于将要考察的相对整领域类，其对合基将证明是整性基；按以下定义，我们把它们称为第一种相对整领域。

\emph{定义 VII：一个相对整领域 $\Gdom_{n\rho}$ 称为第一种，如果它作为映射领域具有一个相对整领域 $\Gdom^*_{\rho\rho}$，使得 $x_1\cdots x_\rho$ 的每个任意多项式（系数在 $\Omega$ 中）都代数整地依赖于 $\Gdom^*_{\rho\rho}$。}

\NFolio{6}{184}按照这个定义，不定元 $x_1\cdots x_\rho$，因而线性型 $u(x)=u_1x_1+\cdots+u_\rho x_\rho$，都关于 $\Gdom^*_{\rho\rho}$ 代数整。以 $z=u(x)$ 为零点的不可约整函数，即最小包含域 $\Kfield^*_{\rho\rho}$ 的对合型，因此具有单位作为最高系数，并以 $\Gdom^*_{\rho\rho}$ 中的多项式作为其余系数；所以它同时也是 $\Gdom^*_{\rho\rho}$ 的对合型，而且在 $\Gdom^*_{\rho\rho}$ 中不可能存在其他对合型。由传递原理，$\Gdom_{n\rho}$ 也具有一个最高系数为单位的对合型；又因按定理 VI，用相应对合基对 $\Gdom_{n\rho}$ 中所有多项式作有理表示时，只有这个最高系数进入分母，所以对合基成为整性基。于是：

\emph{定理 VII。每个第一种相对整领域都是有限整环；整性基由从其特征映射领域得到的对合基给出。特别地，第一种相对整领域 $\Gdom_{\rho\rho}$ 的整性基由 $\Gdom_{\rho\rho}$ 的唯一确定的对合基给出。}

我们还给出第一种相对整领域的一个判别准则。设 $\Gdom_{n\rho}$ 为第一种，且 $\Gdom_{n\rho}$ 的一个整性基为 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& F_1(x),F_2(x),\ldots,F_k(x).
\end{array}
\] 那么，由 Hilbert 的一个引理，\srcfn{*)}{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), §\,1。（那里只对齐次多项式陈述的引理，同样适用于非齐次多项式。）} 存在 $\Gdom_{n\rho}$ 中 $\rho$ 个代数无关多项式 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x),G_2(x),\ldots,G_\rho(x)
\end{array}
\] 使得多项式 (1)，因而 $\Gdom_{n\rho}$ 中的每个多项式，都关于多项式 (2) 代数整。对于映射领域 $\Gdom^*_{\rho\rho}$ 中的每个多项式，相对于相应的多项式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\end{array}
\] 也有同样的结论。

因此，按定义 VII，$x_1\rcdots x_\rho$ 中的每个任意多项式也关于多项式 (3) 代数整。

反过来，假设某个任意相对整领域 $\Gdom_{n\rho}$ 的一个映射领域 $\Jdom^*_{\rho\rho}$ 含有 \NFolio{6}{185}$\rho$ 个多项式 (3)，而 $x_1\rcdots x_\rho$ 的每个多项式都关于它们代数整。于是我们说明，由此 $\Jdom^*_{\rho\rho}$ 本身成为一个相对整领域 $\Gdom^*_{\rho\rho}$，并进一步说明 $\Gdom^*_{\rho\rho}$，因而 $\Gdom_{n\rho}$，都是第一种。

事实上，设 $F^*(x)$ 是最小包含 $\Jdom^*_{\rho\rho}$ 的域 $\Kfield^*_{\rho\rho}$ 中的一个多项式。按假设，它关于多项式 (3) 代数整。由于 $\Kfield_{n\rho}$ 中相应的函数于是关于 $\Gdom_{n\rho}$ 中 $\rho$ 个多项式代数整，它就是一个多项式 $F(x)$，因而属于 $\Gdom_{n\rho}$；所以 $F^*(x)$ 属于 $\Jdom^*_{\rho\rho}$。于是映射领域 $\Jdom^*_{\rho\rho}$ 含有 $\Kfield^*_{\rho\rho}$ 中全部多项式，是相对整领域 $\Gdom^*_{\rho\rho}$。对于 $\Gdom^*_{\rho\rho}$，因而对于 $\Gdom_{n\rho}$，由定义 V、定义 VII 和假设立即推出它们为第一种；也就是说：

\emph{第一种相对整领域 $\Gdom_{n\rho}$ 的特征是：在一个映射领域 $\Jdom^*_{\rho\rho}$ 中，存在 $\rho$ 个多项式，$x_1\rcdots x_\rho$ 的每个任意多项式都关于它们代数整。从这个假设推出映射领域本身就是相对整领域。}\srcfn{*)}{例如，在 §\,9 末尾注释中提到的领域 $\Gdom_{32}$ 中，可允许的特殊化 $x_1=1$ 给出两个多项式 $F^*=x_2$, $G^*=1+x_3$，而 $x_2,x_3$ 中的每个任意多项式都关于它们代数整。因此 $\Gdom_{32}$ 为第一种，并且以 $F(x)$ 和 $G(x)$ 为整性基。}

\section*{§\,11. 关于代数整依赖的引理。}

现在我们给出一个判别准则，它保证 $x_1\rcdots x_\rho$ 中的每个任意多项式都关于 $x_1\rcdots x_\rho$ 中的 $\rho$ 个多项式 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x)
\end{array}
\] 代数整。

如果多项式 (1) 特别是齐次型，那么对于使 (1) 消失的每一个特殊值系，所有代数整依赖的型也同时消失；因而特别是 $x_1\rcdots x_\rho$ 也消失。

所以型 (1) 除了 \[
x_1=0,\ldots,x_\rho=0
\] 这个值系以外，不可能对任何值系同时消失；它们的结式必须不为零。

\NFolio{6}{186}反过来，这个条件也是充分的，并且按照下列引理可推广到非齐次多项式。

\emph{引理：使 $x_1\rcdots x_\rho$ 中每个任意多项式关于 $x_1\rcdots x_\rho$ 中 $\rho$ 个多项式} \[
\tag{1} G_1^*(x)\rcdots G_\rho^*(x)
\] \emph{代数整的一个充分条件，是这些多项式 (1) 的最高维项} \[
H_1^*(x)\rcdots H_\rho^*(x)
\] \emph{关于 $x_1\rcdots x_\rho$ 的结式不消失：} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& \displaystyle R_0=\left[\begin{array}{c} H_1^*\rcdots H_\rho^*\\ x_1\rcdots x_\rho\end{array}\right]\ne0.
\end{array}
\] \emph{对于齐次型 (1)，条件 (2) 是必要的。}\srcfn{*)}{关于结式理论，参见 F. Mertens, Zur Theorie der Elimination（第 I、II 部分），Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. 第 IIa 部, 第 108 卷 (1899)。（J. König, Theorie d. algebr. Größen, 第 VI 章中作了部分转载。）}

为证明起见，我们构造多项式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \begin{gathered}
\bar G_1^*(x)=G_1^*(x)-\lambda_1,\ldots,\bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
\bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\end{array}
\] 其中 $\lambda_1\rcdots\lambda_\rho,\mu$ 表示不定元，$\Phi^*(x)$ 表示 $x_1\rcdots x_\rho$ 中的任意多项式。令多项式 (3) 关于 $x_1\rcdots x_\rho,1$\srcfn{**)}{也就是说，如果借助另一个不定元 $x_0$ 把多项式 (3) 齐次化，使得关于 $x$ 的次数得以保持，则这是关于 $x_1\rcdots x_\rho x_0$ 的齐次结式。} 的结式为 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& \displaystyle R(\lambda,\mu)=\left[\begin{array}{cc} \bar G_1^*\rcdots \bar G_\rho^*\bar\Phi^*\\ x_1\rcdots x_\rho\quad 1\end{array}\right];
\end{array}
\] 它是 $\lambda_1\rcdots\lambda_\rho,\mu$ 的整有理函数。根据 F. Mertens，在按 $\mu$ 的幂展开 (4) 时，可以明确给出最高系数；\srcfn{***)}{前引文，§\,3（定理 I 的证明），并且明确地在 §\,6（确定结式 $R$ 的所有项中含有给定幂乘积 $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ 作为因子的项的全体）。在我们的情形中，取 $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, $a_{\sigma\sigma}=(-\mu)$。König, 第 VI 章, §\,9 中有转载。} 得到 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& (-1)^\tau\cdot R(\lambda,\mu)=R_0^\sigma\cdot\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\end{array}
\] 其中 $A_1(\lambda)\rcdots A_\tau(\lambda)$ 表示 $\lambda_1\rcdots\lambda_\rho$ 以及多项式 (3) 的系数的整系数整函数。这个展开首先表明，在假设 (2) $R_0\ne0$ 下，$R(\lambda,\mu)$ 也不可能恒等地消失。关于 $x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$ 的恒等式 \[
R(\lambda,\mu)\equiv0\pmod{\bar G_1^*(x),\ldots,\bar G_\rho^*(x),\bar\Phi^*(x)}
\] 再通过代换 \[
\lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x)
\] 化为 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle R(G_i^*(x),\Phi^*(x))=R_0^\sigma\cdot\Phi^{*\tau}(x)+A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots\\
& \displaystyle\qquad +A_\tau(G_i(x))=0,
\end{array}
\] 这就证明了引理，因为 $R_0$ 按假设是 $\Omega$ 中的一个数。

\section*{§\,12. 由多项式组成的正则系统 $\Ssys_{n\rho}$ 的整性基。}

§\,11 \NFolio{6}{187}的引理结合 §\,10 末尾的结论，立即给出下列事实：

\emph{如果在 $\Gdom_{n\rho}$ 的某个映射领域 $\Jdom^*_{\rho\rho}$ 中存在 $\rho$ 个多项式，使其最高维项的齐次结式不恒等消失，即 $R_0\ne0$，那么 $\Gdom_{n\rho}$ 是第一种，因而是有限整环，并且其整性基为对合基。}

条件 $R_0\ne0$ 现在借助引理给出整性基存在性的第二个证明，这个证明本质上由 D. Hilbert 给出；\srcfn{*)}{Über die vollen Invariantensysteme, §\,2。在 Hilbert 的情形中，在不变量域的整性基已由其他方式获得存在性的假设下，要点只是通过一个域的代数整量的 Kronecker 基本系统来解释这个基。} 这个证明诚然不显示对合基本身，但它统一地适用于所有具有所述性质的系统 $\Ssys_{n\rho}$。

事实上，设 $\Ssys^*_{\rho\rho}$ 中满足 $R_0\ne0$、因而代数无关的 $\rho$ 个多项式为 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x).
\end{array}
\] 按引理，$x_1\rcdots x_\rho$ 中的每个任意多项式，因而特别是最小包含 $\Ssys^*_{\rho\rho}$ 的域 $\Kfield^*_{\rho\rho}$ 中的每个多项式，都关于多项式 (1) 代数整。如果在 $\Ssys_{n\rho}$ 中相应的多项式为 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x)\rcdots G_\rho(x),
\end{array}
\] 那么由传递原理，最小包含 $\Ssys_{n\rho}$ 的域 $\Kfield_{n\rho}$ 中的每个多项式，因而特别是 $\Ssys_{n\rho}$ 中的每个多项式，都关于多项式 (2) 代数整。反过来，$\Kfield_{n\rho}$ 中关于多项式 (2) 代数整的每个函数也是多项式。因此，如果把 $\Kfield_{n\rho}$（按 §\,4）看作 $\Omega(G_1\rcdots G_\rho)$ 上的代数域，那么 $\Kfield_{n\rho}$ 中多项式的全体，即相对整领域 $\Gdom_{n\rho}$，与这个域中的代数整量相同。设 \NFolio{6}{188}$G(x)$ 是 $\Kfield_{n\rho}$ 中把 (2) 补成有理基的一个多项式，$D(x)$ 是 $G(x)$ 关于 $\Omega(G_1\rcdots G_\rho)$ 满足的 $k$ 次不可约方程的判别式。那么 $\Kfield_{n\rho}$ 中的每个多项式，特别是 $\Ssys_{n\rho}$ 中的每个多项式 $F(x)$，作为代数整量，都有表示 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \displaystyle F(x)=\frac{\Gamma_1(G_i)\cdot G(x)^{k-1}+\Gamma_2(G_i)\cdot G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\end{array}
\]

令 $F(x)$ 遍历 $\Ssys_{n\rho}$ 中所有多项式。把 Hilbert 关于模基的定理 I（Math. Ann. 36）应用于由相应函数 $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$ 组成的系统，可知存在 $\Ssys_{n\rho}$ 中有限多个多项式 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& F_1(x),F_2(x),\ldots,F_\lambda(x)
\end{array}
\] 使得 $\Ssys_{n\rho}$ 中每个多项式都允许表示为 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& F(x)=A_1(G_i)F_1(x)+A_2(G_i)\cdot F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\end{array}
\] 其中 $A_1\rcdots A_\lambda$ 表示 $G_i(x)$ 的多项式。因此多项式 (2) 与 (4) 构成 $\Ssys_{n\rho}$ 的一个整性基；也就是说：

\emph{定理 VIII：如果在多项式系统 $\Ssys_{n\rho}$ 的一个映射系统 $\Ssys^*_{\rho\rho}$ 中存在 $\rho$ 个多项式，使其最高维项的结式不恒等消失，即 $R_0\ne0$，那么 $\Ssys_{n\rho}$ 具有一个整性基。}

这个定理还有一个轻微推广。只要满足 $R_0\ne0$ 的 $\rho$ 个多项式 (1) 属于最小包含 $\Ssys^*_{\rho\rho}$ 的整环 $\Jdom^*_{\rho\rho}$ 即可。事实上，导出定理 VIII 的推理表明，此时表示 (5) 仍然成立。而按定义，最小包含整环 $\Jdom_{n\rho}$ 的每个多项式 $L(x)$ 都能由 $\Ssys_{n\rho}$ 中有限个（依赖于 $L(x)$）多项式作整有理表示；因此存在 $\Ssys_{n\rho}$ 中的 $\sigma$ 个多项式 \[
\begin{array}{@{}l@{\quad}c@{}}
(6)& K_1(x),K_2(x),\ldots,K_\sigma(x)
\end{array}
\] 使得多项式 $G_i(x)$ 成为 (6) 的整有理组合。于是 (6) 与 (4) 给出整性基。引入下列术语：

\emph{定义 VIII：如果在最小包含整环的一个映射领域 $\Jdom^*_{\rho\rho}$ 中，存在 $\rho$ 个多项式，使其最高维项的结式不恒等消失，即 $R_0\ne0$，则称多项式系统 $\Ssys_{n\rho}$ 为正则。}

于是有：

\emph{定理 IX：每个由多项式组成的正则系统 $\Ssys_{n\rho}$ 都具有一个整性基。}\srcfn{*)}{Hilbert 用一个例子说明了存在没有整性基的非正则系统（Gött. Nachr. 1891, 第 233 页）。下面这个例子还要简单：\[
\Ssys_{22}=x_1,
x_1x_2,
x_1x_2^2,
\ldots,
x_1x_2^\nu
\ldots\quad\text{以至无穷}
\] 这里整性基的存在等价于存在一个正整数 $\nu$，使恒等式 \[
x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\cdots(x_1x_2^\nu)^{i_\nu}.
\qquad(\sigma=1,2,\ldots).
\] 成立。只需对 $\sigma=1$ 比较 $x_1,x_2$ 中的维数，就得到指数的两个条件方程 \[
1=i_0+i_1+i_2+\cdots+i_\nu,
\qquad
\nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\] 它们显然在非负整数中没有解。因此 $\Ssys_{22}$ 没有整性基。}

我们还像 §\,5 \NFolio{6}{189}对对合所作的那样，给出正则系统的一个几何解释。为此，如那里 (7) 中一样，考察方程组 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)& L^*(x)-L^*(\xi)=0,
\end{array}
\] 其中 $L^*(x)$ 遍历 $\Jdom^*_{\rho\rho}$ 中所有多项式。用 $x_0,\xi_0$ 齐次化后，令 (7) 变为齐次型之间的方程组 \[
\begin{array}{@{}l@{\quad}c@{}}
(8)& \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\end{array}
\] 并且若 $H^*(x)$ 表示 $L^*(x)$ 的最高维项，则有关系 \[
\begin{array}{@{}l@{\quad}c@{}}
(9)& H^*(x)\equiv M^*(x)\ \text{mod.}\ x_0.
\end{array}
\]

我们称 $\Jdom^*_{\rho\rho}$ 的\emph{基本点}（比较 §\,5 的注释）为 (8) 中与 $x$ 无关的解，也就是不同于与 $x$ 共轭的那些行的解。因此基本点就是不同于 $\xi_1=0,\ldots,\xi_\rho=0$ 的值系，并且对这些值系同时有 \[
\xi_0^m=0,
\qquad M^*(\xi)=0
\] 或者由 (9) 得 \[
\xi_0=0,
\qquad H^*(\xi)=0.
\]

如果现在存在 $\rho$ 个型 $H^*(\xi)$，其 $R_0\ne0$，也就是没有共同解系，那么 $\Jdom^*_{\rho\rho}$ 不可能有基本点。特别地，如果 $\Ssys^*_{\rho\rho}$ 由齐次型组成，那么当 $R_0\ne0$ 时，$\Ssys^*_{\rho\rho}$ 本身也不可能有基本点，因为这样的点同时也是 $\Jdom^*_{\rho\rho}$ 的基本点。但反过来也成立。为此考察由所有型 \NFolio{6}{190}$H^*(x)$ 组成的系统 $\Jdom(H^*)$；它又是一个整环。

由 Hilbert 的模基定理 I 和 Hilbert 的引理（比较 §\,10 的引用）可知，存在 $\Jdom(H^*)$ 中的 $\rho$ 个型，其消失导致 $\Jdom(H^*)$ 中所有型的消失。如果 $\Jdom^*_{\rho\rho}$ 没有基本点，那么这 $\rho$ 个型不可能同时消失；其结式 $R_0\ne0$。

于是：

\emph{多项式的正则系统 $\Ssys_{n\rho}$ 的特征在于：其最小包含整环的一个映射领域 $\Jdom^*_{\rho\rho}$ 没有基本点。对于由齐次型组成的正则系统 $\Ssys^*_{\rho\rho}$，系统本身已经没有基本点。}\srcfn{*)}{前一注中给出的非正则系统 $\Ssys_{22}$ 具有基本点 \[
\xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{§\,13. 第一种相对整领域和正则系统的例子。}

1. 作为第一种相对整领域 $\Gdom_{nn}$ 的第一个例子，我们考察\emph{所有允许给定置换群 $G$ 的 $x_1\rcdots x_n$ 中多项式的全体}，也就是一个 Lagrange 属领域的多项式全体。由于 $x_1\rcdots x_n$ 借助恒等式 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0\quad(k=1,2,\ldots,n)
\end{array}
\] 关于属于 $\Gdom_{nn}$ 的初等对称函数代数整，因而按定义 V 关于 $\Gdom_{nn}$ 代数整，所以 $\Gdom_{nn}$ 是第一种。此外，$\Gdom_{nn}$ 作为第一种领域，由于其元素为齐次型且 $n=\rho$，（按 §\,10 末尾）构成一个正则系统。事实上，由 (1) 可知，初等对称函数的结式 $R_0$ 不可能恒等消失；按结式理论的计算规则，$R_0$ 算得为 $\pm1$。$\Gdom_{nn}$ 的\emph{对合型}唯一确定------因为 $\Gdom_{nn}$ 为第一种且 $n=\rho$------它就是相应 Lagrange 属领域的对合型。由于关于该属领域与 $x_1\rcdots x_n$ 共轭的量由群 $G$ 的置换产生，这个对合型因此由 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\end{array}
\] 给出，其中乘积扩及 $G$ \NFolio{6}{191}的所有置换。公式 (2) 表示“群 $G$ 的 Galois 型”，因而有以下事实：

\emph{所有允许置换群 $G$ 的 $x_1\rcdots x_n$ 中多项式，都是该群的 Galois 型的系数 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ 的整有理组合。}

2. 作为\emph{正则系统}的例子，考察多项式系统 $\Ssys_{n1}$，即只含有一个代数无关多项式的系统。

事实上，设 $\Ssys^*_{11}$ 是 $\Ssys_{n1}$ 的映射系统，并设 \[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0),
\] 是 $\Ssys^*_{11}$ 中的一个多项式。那么 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& R_0=a_0\ne0\text{\srcfnmark{*)}}
\end{array}
\] \srcfntext{*)}{Mertens, 前引文，§\,5。} 因此 $\Ssys_{n1}$ 按定义 VIII 是正则的，故：

\emph{每个多项式系统 $\Ssys_{n1}$，特别是一个不定元的无穷多个多项式的每个系统，都有一个整性基。}\srcfn{**)}{最简单的无整性基的非正则系统因此是系统 $\Ssys_{22}$。Hilbert 的例子以及 §\,12 注释中的例子表明这样的系统确实存在。}

3. 现在把系统 $\Ssys_{n1}$ 特殊化为相对整领域 $\Gdom_{n1}$；按 §\,12，作为正则系统，它们是第一种相对整领域。因此其整性基由一个对合基给出，而这个对合基同时也是最小包含域 $\Kfield_{n1}$ 的对合基。但按 §\,6，$\Kfield_{n1}$ 的对合基中的任意函数同时也是一个最小基------我们称其为该域的 Lüroth 函数------并且对合基中的每个函数都通过分式线性变换依赖于这个 Lüroth 函数。在当前情形中，Lüroth 函数因为属于 $\Gdom_{n1}$，所以是一个多项式；对合基中的每个其他多项式因此分式线性地，并且由于 (3) 还代数整地，亦即整且线性地，依赖于这个 Lüroth 函数 $L(x)$，后者从而成为整性基。$\Gdom^*_{11}$ 的对合型，在同时取 $(u_1=1)$ 时，为 \[
  \Psi^*(z)=L^*(z)-L^*(x),
\] 由此 $L(x)$ 又显示为整性基。因此：

\emph{相对整领域 $\Gdom_{n1}$ 是第一种；其整性基由一个多项式组成，即最小包含域的 Lüroth 函数。}

4. 作为相对整领域 $\Gdom_{n1}$ 的例子，还特别提到 $s$ 个变量的二次型的整有理射影不变量。与前述相一致，众所周知，它们可以表示为该型的行列式 \NFolio{6}{192}$|a_{ik}|$ 的整有理组合；而这个行列式同时也是相应不变量域的 Lüroth 函数。

\section*{§\,14. 由整系数多项式组成的系统。}

现在要在整系数性方面加强已经得到的基定理。

因此以下把系数领域 $\Omega$ 假定为一个（有限）代数数域；并以 $[\Omega]$ 表示 $\Omega$ 中代数整数的全体，我们将简称其为整数。所谓整系数多项式，是指系数属于 $[\Omega]$ 的多项式；从现在起，$F(x),G(x),\ldots$ 只表示整系数多项式。

我们按照 §\,7 的类比，考察由整系数多项式组成的各种系统。

一个由整系数多项式组成的任意系统称为整数系统 $\Ssys_{n\rho}$。

整数线性族 $\Lsys_{n\rho}$ 是一个整数系统，它在含有 $F_2(x)$ 和 $F_1(x)$ 的同时，总也含有 $c_1F_1(x)+c_2F_2(x)$，其中 $c_1,c_2$ 是 $[\Omega]$ 中任意整数。

整数整环 $\Jdom_{n\rho}$ 是一个整数线性族，它在含有 $F(x)$ 和 $G(x)$ 的同时，总也含有 $F(x)\cdot G(x)$。

整数相对整领域 $\Gdom_{n\rho}$ 是一个整环，它在含有 $F(x)$ 和 $G(x)$（其中 $G(x)\ne0$）的同时，当且仅当商 $F(x):G(x)$ 是整系数多项式时，含有这个商。

与 §\,7 中相应，包含一个整数系统 $\Ssys_{n\rho}$ 的最小整数整环 $\Jdom_{n\rho}$ 由所有这样的多项式 $H(x)$ 组成：它们是 $\Ssys_{n\rho}$ 中有限个多项式的整有理、整系数的组合；

包含它的最小整数相对整领域 $\Gdom_{n\rho}$ 由所有这样的整系数多项式 $H(x)$ 组成：它们是 $\Ssys_{n\rho}$ 中有限个多项式的有理组合。

现在转向基定理的转移。关于有理基，需要注意的是，仅依赖“有理性”的域、最小包含域以及有理基这些概念没有发生变化。此外，整数系统 $\Ssys_{n\rho}$ 的映射系统 $\Ssys^*_{\rho\rho}$ \NFolio{6}{193}可以以任意多种方式再选成整数系统。由于对于整数线性族，导致个数限制的推理也仍然有效，得到：

\emph{定理 V$'$：每个整数系统 $\Ssys_{n\rho}$ 都有有理基；特别地，整数线性族 $\Lsys_{n\rho}$ 的有理基可以选成至多含有 $\rho+1$ 个多项式。}

现在考察多项式整环的对合基（§\,8）的类似物。为此，需要把关于\emph{量行的对称函数}的定理在\emph{整系数性}方面加以扩展，即下面的

\emph{引理。$n$ 个量行 $(yz\cdots t)$ 的整系数整对称函数} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1,\\
  y_2&z_2&\cdots&t_2,\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\end{array}
\] \emph{是其中有限个函数的整系数整函数；确切地说，是初等对称函数} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\end{array}
\] \emph{以及函数} \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\end{array}
\] \emph{的整系数整函数，后者关于函数 (2) 代数整且整系数。}

事实上，$n$ 个量 $y_1\cdots
y_n$ 关于 $\sigma_1(y)\cdots
\sigma_n(y)$ 代数整且整系数；对于 $z_1\cdots
z_n$ 相对于 $\sigma_1(z)\cdots
\sigma_n(z)$ 等等，也有相应断言。因此，量行 (1) 的对称函数域是由函数 (2) 所确定的域上的一个代数域，并且这个域中代数整且整系数的量，正好就是量行 (1) 的整系数整对称函数。因此，如果取 (3) 为 Kronecker 的基本系统，引理即得证。

现在令 $\Jdom_{n\rho}$ 为整数整环，$\Jdom^*_{\rho\rho}$ 为整数映射领域，并令 \[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\] 为 $\Jdom^*_{\rho\rho}$ 的一个对合型；这里 $G^*(x)$ 也可以为零维，也就是 $[\Omega]$ 中的一个数。与函数 (2) 相应的初等对称函数于是由若干商 \NFolio{6}{194}\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\end{array}
\] 给出。由于按引理，函数 (3) 关于 (2) 代数整且整系数，所以与 (3) 对应的 $\Kfield^*_{\rho\rho}$ 中的函数，由 Gauss 定理对带代数整数系数多项式的推广给出为 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&
  K_\lambda^*(x):(G^*(x))^\sigma,
\end{array}
\] 其中 $K_\lambda^*(x)$ 是 $\Kfield^*_{\rho\rho}$ 中的整系数多项式。因此，在相对整领域情形中，$K_\lambda^*(x)$ 属于该领域；一般地，它们是 $\Jdom^*_{\rho\rho}$ 中多项式的商。

如果 $F^*(x)$ 是 $\Jdom^*_{\rho\rho}$ 中的任意整系数多项式，则有 \[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr)
\] 所以 $i\cdot F^*(x)$ 成为量行 $x,x^{(1)},\ldots,x^{(i-1)}$ 的整系数整对称函数。

于是，由引理和传递原理得到：

\emph{定理 VI$'$：对于整数整环 $\Jdom_{n\rho}$，每一个对合型确定一个特殊有理基，使得 $\Jdom_{n\rho}$ 中每个多项式 $F(x)$ 都允许表示为} \[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\] \emph{其中 $\Gamma$ 表示一个整系数整函数。对于整数相对整领域 $\Gdom_{n\rho}$，若其映射领域为整数相对整领域 $\Gdom^*_{\rho\rho}$，则分母 $H(x)$ 由相应对合型的最高系数给出。}

\section*{§\,15. 第一种整数相对整领域和正则系统。}

对于整数系统，整数整性基取代整性基；也就是说，它是系统中有限个整系数多项式，使得系统中的每个整系数多项式都能表示为这有限个多项式的整系数整组合。

关于整数整性基的定理本质上与前述定理平行，只有证明需要轻微修改。

首先，定义 V（§\,9）直接转移。

\NFolio{6}{195}\emph{定义 V$'$：一个量 $\xi$ 称为关于整数相对整领域 $\Gdom_{n\rho}$ 代数整且整系数，如果它满足某个方程，其最高系数是 $[\Omega]$ 中的一个单位，其余系数是 $\Gdom_{n\rho}$ 中的多项式。}

Gauss 定理对带代数整数系数的多项式的推广表明，如 §\,9 中一样，这一定义可以从不可约方程得到。

由定义 V$'$ 进一步得到定义 VII 的转移。

\emph{定义 VII$'$：一个整数相对整领域 $\Gdom_{n\rho}$ 称为第一种，如果它作为映射领域具有一个相对整领域 $\Gdom^*_{\rho\rho}$，使得 $x_1\rcdots x_\rho$ 中每个任意整系数多项式都关于 $\Gdom^*_{\rho\rho}$ 代数整且整系数。}

为证明这些第一种领域的有限性，我们首先注意到，如 §\,10 中一样，由定义推出，对合型的最高系数是 $[\Omega]$ 中的一个单位。

于是按定理 VI$'$（§\,14），$\Gdom_{n\rho}$ 中每个多项式 $F(x)$ 都允许表示为 \[
  F(x)=\frac{\Gamma(H_1(x)\rcdots H_\sigma(x))}{i}.
\] 在这里，把 Hilbert 关于整数模基的定理 II（Math. Ann. 36）------原为有理整数系数而陈述------在其推广到代数整系数多项式的形式下，应用于由整系数多项式 $\Gamma(H_1\rcdots H_\sigma)$ 形成的系统，\srcfn{*)}{若 $w_1\rcdots w_k$ 表示 $\Omega$ 中代数整数的一个基本系统，并设 \[
  \Gamma(H_1\rcdots H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\] 则 $\Gamma_1(H)\rcdots \Gamma_k(H)$ 具有有理整数系数。把定理 II 应用于由型 $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ 构成的系统，就直接说明了这个推广的有效性。} 即得整数整性基的存在；也就是说：

\emph{定理 VII$'$：每个第一种整数相对整领域都具有一个整数整性基。}

再转移正则系统的定义：

\emph{定义 VIII$'$：若在最小包含整数整环的一个映射领域 $\Jdom^*_{\rho\rho}$ 中存在 $\rho$ 个多项式，使得最高维项的结式是 $[\Omega]$ 中的单位，即 $R_0=\eps$，则称整数系统 $\Ssys_{n\rho}$ 为整数正则。}

为转移整性基的存在性证明，我们注意到 \NFolio{6}{196}§\,11 的引理具有如下更强形式；这由 §\,11 中的方程 (5)、(6) 以及 $A_1(\lambda)\rcdots A_\tau(\lambda)$ 是 $\lambda_1\rcdots\lambda_\rho$ 的整系数整函数这一事实得出：

\emph{使 $x_1\rcdots x_\rho$ 中每个任意整系数多项式关于 $\rho$ 个整系数多项式代数整且整系数的一个充分条件，是这些多项式最高维项的结式为 $[\Omega]$ 中的单位，即 $R_0=\eps$。}

由这个引理，完全像 §\,12 中一样，对于整数正则系统中的每个多项式 $F(x)$，得到 §\,12 的表示 (3)，其中现在 $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$ 是 $G_i$ 中的整系数多项式。进一步，如 §\,12 中一样，把 Hilbert 的定理 II（Math. Ann. 36）以其推广到代数整系数多项式的形式应用，并结合最小包含整数整环的定义，得到整数整性基的存在；也就是说：

\emph{定理 IX$'$：每个整数正则系统都具有一个整数整性基。}

作为第一种整数相对整领域的例子，按 §\,13 中例 1 的类比，提及一个 Lagrange 属领域的整系数多项式全体 $\Gdom_{nn}$。$\Gdom_{nn}$ 为整数第一种，来自恒等式 \[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\] 由于初等对称函数的结式具有值 $\pm1$，$\Gdom_{nn}$ 也是一个整数正则系统。

按 §\,14 的引理，另一个例子由 $n$ 个量行的整系数整对称函数的全体给出。

Erlangen，1914 年 5 月。

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}
\providecommand{\NoetherSrcNote}[2]{\textsuperscript{#1}\RecordCall\begingroup\NoetherNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{#1}~#2}\endgroup}

\PaperStart{7}{1916}{有限群的不变量的有限性定理}\NFolio{7}{89}
\setcounter{footnote}{0}
\section*{7. \protect\Example{19}有限群的不变量的有限性定理}
\begin{center}
Math. Ann. 77 (1916)，第 89--92 页
\end{center}

\begin{center}
{\Large 有限群的不变量的有限性定理}\par
\vspace{1.2em}
作者\par
\vspace{0.8em}
{\scshape 埃米·诺特} 埃尔朗根
\end{center}

以下将给出一个关于\emph{有限}群不变量有限性的完全初等的------仅仅依赖于对称函数理论的------证明，它同时还给出\emph{完整系统的实际指定}；而通常的、依靠 Hilbert 的模基定理（Ann. \protect\Example{67}36）的证明则只是存在性证明。\NoetherSrcNote{*)}{参见例如 Weber, Lehrbuch der Algebra (第 2 版), 第 2 卷, §\,57.}

设有限群 $\Hgrp$ 由 $h$ 个线性变换（行列式不为零）$A_1\cdots A_h$ 构成，其中 $A_k$ 表示线性变换 \[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] 或简写为 $(x^{(k)})=A_k(x)$。因此，群 $\Hgrp$ 把具有元素 $x_1\cdots x_n$ 的行 $(x)$ 变为具有元素 $x_1^{(k)}\cdots x_n^{(k)}$ 的各行 $(x^{(k)})$。由于恒等变换必须包含在 $A_1\cdots A_h$ 之中，行 $(x)$ 本身也包含在这些行 \protect\Example{35}$(x^{(k)})$ 之中。所谓该群的整有理（绝对）不变量，是指 $x_1\cdots x_n$ 的这样的整有理函数：在施用 $A_1\cdots A_h$ 时恒等地保持不变。因此，对于这样的不变量 $f(x)$，有 \srcdisplay{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(k)})=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}

1. 公式 (1) 表明，$f(x)$ 是诸数量行 $(x^{(1)})\cdots(x^{(h)})$ 的整有理\emph{对称}函数；而且，由于每一项 $f(x^{(k)})$ 只含有\emph{一个}行 $(x^{(k)})$，这里涉及的是最简单的、通常称为\emph{单式}的情形。由关于数量\emph{行}的对称函数的已知定理\NoetherSrcNote{*)}{参见 2. 的注。}，$f(x)$ \NFolio{7}{90}因而能由这些行的初等对称函数整有理地表示，也就是说，由“Galois 预解式”的系数 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 表示：\[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n}
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+\cdots+\alpha_n=h)\\
\alpha\ne h
\end{array}\right)
\] 其中 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 是关于 $x$ 的次数为 $\alpha_1+\cdots+\alpha_n$ 的不变量。于是得到证明：

\emph{Galois 预解式的系数 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 构成该群的不变量完整系统，使每一个不变量都能由这有限多个不变量整有理地表示。}

2. 从 (1) 出发，还可以作如下更为初等的考察，\NoetherSrcNote{**)}{这等同于在上述\emph{单式}情形中证明关于数量行对称函数的定理。} 它同时导向第二个完整系统。设 \[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\] 其中 $a,b,\cdots,c$ 表示常数。由 (1) 得 \[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\] 因此，每个不变量都可以由特殊不变量 \[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
\] 整线性地合成，所以只需对这些特殊不变量证明断言。但除去一个数值因子外，$J_{\mu_1\cdots\mu_n}$ 是表达式 \[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\] 中 $u_1^{\mu_1}\cdots u_n^{\mu_n}$ 的系数，其中 $\mu=\mu_1+\cdots+\mu_n$；而该表达式是 $h$ 个线性型 \[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}
\] 的第 $\mu$ 个幂和。众所周知，无穷多个幂和 $S_\mu$ \NFolio{7}{91}都是 \[
  S_1,S_2,\cdots,S_h,
\] 的整有理组合，其系数由不变量 \[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h)
\] 给出。于是得到第二个完整系统：

\emph{该群的不变量完整系统由所有满足 $\mu_1+\cdots+\mu_n\leqq h$ 的不变量 $J_{\mu_1\cdots\mu_n}$ 给出，其中 $h$ \protect\Example{73}表示群的阶。}

与 1. 的联系由如下观察建立：幂和 $S_1\cdots S_h$ \protect\Example{98}可以用 $\xi_1\cdots\xi_h$ 的初等对称函数替代，这就导向那里给出的 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 的完整系统。两个结果都表明，\emph{所有不变量都可以由那些关于 $x$ 的次数不超过群阶 $h$ 的不变量整有理地表示}。

3. 由刚刚证明的结果可以推出关于有理表示的结论。每一个\emph{有理}绝对不变量都可以表示为两个整有理绝对不变量的商，这两个不变量不必互素；这是通过把分子和分母乘以分母关于该群的共轭即可直接看出的。因此，\emph{每一个有理绝对不变量都可以由 Galois 预解式 $\Phi(z,u)$ 的系数 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ \protect\Example{29}有理地表示}。这个定理也可以不经由有限性定理而以多种方式容易地证明；它在 Weber II, §\,58 中已经表述。\NoetherSrcNote{*)}{然而，那里给出的证明并不可靠。它只表明公式 (7) 中的函数 $\Psi(t)$ 以不变量为系数，却没有表明这些不变量能由 $\Phi(t)$ 的系数有理表示。若在用 $\xi_k$ 表示 $x_i^{(k)}$ 时，不使用 Lagrange 插值公式，而使用一个已知的微分方法，则可避免这个缺口。这就是对恒等式 $\Phi(-\xi_k,u)=0$ 关于所有 $u$ 微分得到的关系：\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\] 相应地，对于每一个有理函数 $\omega(x)$，Weber 中的公式 (7) 和 (8) 应由下式代替：\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
\omega\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)_{z=-\xi_k},
\] 它只含有 $\Phi(z,u)$ 的系数；当 $\omega(x)$ 为不变量时，对所有 $k$ 求和即给出所要求的表示。}

4. \NFolio{7}{92}最后要指出，这里推出的结果已隐含于我的论文“Körper und Systeme rationaler Funktionen”\NoetherSrcNote{*)}{Math. Ann. 76, 第 161 页 (1915).} 之中；更准确地说，1. 中给出的完整系统包含在定理 VI 和 VII 中，而独立于这个有限性定理的有理表示证明包含在定理 III 中。\NoetherSrcNote{**)}{对于\emph{相对}不变量，定理 VIII 和 IX 包含了一个有限性证明，它同样建立在不同于通常证明的基础上，但也只是存在性证明；原因在于相对不变量并不构成一个域。} 不过，在目前这个特殊情形中，证明过程和结果相对于一般理论都大为简化。我之所以想到把一般研究应用于有限群不变量，是由于与 E. Fischer 的谈话；2. 中给出的证明在内容上也来自他，3. 的注释亦然；在一般情形中，那里出现的完整系统并不能有理定义。

Erlangen, 1915 年 5 月。

\PaperStart{8}{1916}{关于任意多个基本型的系统的不变量的整有理表示}\NFolio{8}{93}
\section*{8. \protect\Example{32}关于任意多个基本型的系统的不变量的整有理表示}
\begin{center}
Math. Ann. 77 (1916)，第 93--102 页
\end{center}

\begin{center}
{\Large 关于任意多个基本型的系统的\\
不变量的整有理表示}\par
\vspace{1.2em}
作者\par
\vspace{0.8em}
{\scshape 埃米·诺特} 埃尔朗根
\end{center}

在他为 Schwarz 纪念文集所写的“Über die Invarianten eines Systems von beliebig vielen Grundformen”一文的结尾，D. Hilbert 提出猜想：\emph{这些不变量可以由系统 $(J,PJ)$ 的有限多个不变量整有理地表示}，其中 $J$ 表示那些线性无关的基本型的完整不变量系统，而不变量 $PJ$ 则由 $J$ 通过极化过程产生。

下面我在 I 中说明，这个猜想确实成立，而且它只是如下约化定理的简单推论：\emph{每一个含任意多个行、每行 $n$ 个变量的型，都可表示为这样一些型的极式之和，这些型只含有 $n$ 个固定的行，并且它们本身由初始型通过极化过程导出}。这个约化定理是 F. Mertens 首先表述的一个特殊情形，属于 A. Capelli、F. Mertens 和 J. Deruyts 给出的 Clebsch--Gordan 级数展开推广；该推广适用于任意多个、每个含 $n$ 个变量的行的型，并通过对微分过程的形式变换而证明。\NoetherSrcNote{*)}{F. Mertens: “Über eine Formel der Determinantentheorie.” (公式 5), Sitzb. d. Ak. d. Wiss. Wien, 第 91 卷, 第 II 部 (1885), 以及更详尽的（含应用）“Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten”. Monatsh. f. Math. u. Phys. 第 4 年 (1893)。关于 Capelli 自 1882 年以来的若干证明，参见例如 Math. Ann. 37，或其影印讲义 “Lezioni sulla teoria delle forme algebriche” (1902)。J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

在 II 中，我还给出约化定理的一个更概念化的证明，把这个问题看作线性型族的等价问题。这种观点，以及所用论证中的一个实质部分，取自一篇论文“Über algebraische Modulsysteme”\NoetherSrcNote{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, §\,1--4, J. f. M. 140 (1911).} 以及 E. Fischer 与之相连的未发表的定理；他友好地允许我使用这些结果。

最后，在 III 中我还说明，对应的论证如何导向最一般的级数展开。

\subsection*{I.}
设 $\theta$ \NFolio{8}{94}是在 $N>n$ 个行 \[
  A_1,A_2,\ldots,A_N
\] 的每一个中都齐次的型，其中一般地，行 $A_k$ 由 $n$ 个元素 \[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}
\] 组成。$\theta$ 的系数可以是不定元，也可以是某个给定有理性领域中的量。又令 $P$ 表示极化过程 \[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\] 的一个系数为\emph{有理}数的整有理函数；其中乘积 $P_{hk}P_{ij}\theta$ 应理解为把 $P_{hk}$ 施加于 $P_{ij}\theta$。

刚才提到的\emph{约化定理}由恒等式 \begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation} 给出，其中型 $Z$ 只含有行 \[
  A_1,A_2,\ldots,A_n
\] 并且由 $\theta$ 通过极化过程 $P$ 导出。

现在考虑基本型系统 $(F)$，它由 $N$ 个同阶且变量数相同的型 \[
  F_1,F_2,\ldots,F_N,
\] 组成，其系数分别取作 $N$ 个行 \[
  A_1,A_2,\ldots,A_N
\] 令 $(J)$ 表示 $F_1,\ldots,F_n$ 的完整系统，它由有限多个不变量组成，并且使每个 $F_1,\ldots,F_n$ 的不变量都可由 $(J)$ 中的不变量整有理地表示。\emph{要证明的 Hilbert 猜想便是：对于 $F_1,\ldots,F_N$ 的联合不变量 $S$，一个完整系统由有限多个不变量 $(J,PJ)$ 给出，其中 $PJ$ 表示所有由 $J$ 通过极化过程 $P$ 导出的不变量。}

\NFolio{8}{95}事实上，$(F)$ 的每一个有理数系数的联合不变量 $S$，都是在 $N$ 个行 $A_1,\ldots,A_N$ 的每一个中齐次的型，且系数为有理数，因此可对它应用恒等式 (1)。由于对 $S$ 施加极化过程 $P$ 已知仍产生不变量，所以型 $Z$ 也都是不变量；并且由于它们只含有行 $A_1,
\ldots,A_n$，它们是 $F_1,
\ldots,F_n$ 的联合不变量；于是按假设，它们是 $(J)$ 中不变量的整有理函数。因此恒等式 (1) 变成 \[
  S=\sum PY
\] 其中 $Y$ 表示 $(J)$ 中不变量的幂乘积。可是由 $P$ 的定义可知，实际在 $Y$ 上施行过程 $P$，就是有限次相继施行简单的极化操作 $P_{hk}$；按乘积的微分规则，这导致 $(J)$ 与 $(PJ)$ 中不变量的乘积之和。对来自 $(J)$ 与 $(PJ)$ 的乘积施加 $P_{hk}$ 亦然；因此 $PY$ 也只给出 $(J,PJ)$ 的整有理组合。\emph{由此证明了所有不变量 $S$ 都可由 $(J,PJ)$ 整有理地表示。}

\subsection*{II.}
在证明约化定理以前，先回忆关于线性型族的一些事实。所谓 \emph{$K$ 上的线性型族}，是指同一维数的型系统，它是完备的，意即只要含有 $\theta_1$ 和 $\theta_2$，就总含有 $c_1\theta_1+c_2\theta_2$，其中 $c_1,c_2$ 是给定有理性领域 $K$ 中的量，并且 $K$ 包含各 $\theta$ 的系数领域。在这些型中，总有有限个（设为 $\rho$ 个）在 $K$ 上线性无关，而任意 $\rho+1$ 个型都满足一个系数取自 $K$ 的线性关系；这个型族关于 $K$ 具有\emph{秩 $\rho$}。\NoetherSrcNote{*)}{若去掉同维数的限制，或者去掉 $K$ 包含 $\theta$ 的系数领域这一限制，就得到更一般的线性型族；它们的秩不必是有限的。} 下列容易看出的\emph{事实}成立：若 $\mathfrak L$ 与 $\mathfrak T$ 是 $K$ 上两个同秩 $\rho$ 的线性型族，并且 $\mathfrak T$ 是 $\mathfrak L$ 的子族，则 $\mathfrak L$ 与 $\mathfrak T$ 相同（等价）。

有了这些，我们转向约化定理。I 中的恒等式 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} 在对两边施加同一个极化过程 $P$ \NFolio{8}{96}时，变为 $P\theta$ 的类似恒等式；因此约化定理同时给出了 $\theta$ 的\emph{所有}极式用特殊极式 $PZ$ 的和来表示。另一方面，由于这些特殊极式当然包含在所有极式的总体中，\emph{所以约化定理断言这两个线性型族等价}；特别也断言其中每个型在\emph{各个}行中的维数均与 $\theta$ 相同的子族等价。为证明这种等价，我们插入一个由型 $Z$ 决定的中间型族。为简单起见，我们\emph{先给出三个二元行 $(N=3,n=2)$ 的情形的证明}，然后简要指出平行进行的一般证明。

于是令 $\theta(x,y,z)$ 在行 \[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\] 中分别具有维数 $\alpha,\beta,p$；并且先把 $\theta$ 的系数看作不定元 $a$（或有理数）。我们考虑以下三个线性型族。

1. 型族 $\mathfrak L$，由所有从 $\theta$ 通过极化过程 $P$ 得到、且在各个行 $x,y,z$ 中具有与 $\theta$ 相同维数的型 $f(x,y,z)$ 构成；特别地，$\mathfrak L$ 包含 $\theta$。若把 $f(x,y,z)$ 看作 $x,y,z$ 以及不定元 $a$ 中的型，则系数领域是有理数域 $R$；$K$ 也必须取为 $R$，因为只有当 $c_1,c_2$ 为有理数时，$c_1P_1+c_2P_2$ 才仍是一个过程 $P$；设 $\mathfrak L$ 关于 $R$ 的秩为 $\rho$。

2. 型族 $\mathfrak S$，由所有按 \[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\] 定义的型 $g(\lambda;x,y)$ 构成，或用极化过程表示为 \[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p
\end{aligned}
\] 其中 \[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\] \srcfntext{*)}{如 I 中一样，\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\] 因而特别有 \[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2};
\] \[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]} 这样，$g_i(xy)$ 给出恒等式 (1) 中的型 $Z$。各 $g$ \NFolio{8}{97}是 $x,y,\lambda$ 以及不定元 $a$ 的有理数系数的型；设 $\mathfrak S$ 关于 $R$ 的秩为 $\sigma$。

3. 型族 $\mathfrak T$，它由 $\mathfrak S$ 经逆极化过程得到，正如 $\mathfrak S$ 由 $\mathfrak L$ 得到一样；$\mathfrak T$ 中的型 $h$ 定义为 \[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\] 其中由 2. 得 \[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\] 各个 $h_i$，从而 $h$ 本身，都是型 $PZ$ 以及它们的和；设 $\mathfrak T$ 关于 $R$ 的秩为 $\tau$。

由 $\mathfrak T$ 的型 $h(x,y,z)$ 的构造可见，这些型由 $\theta$ 通过极化过程 $P$ 得到，并且在各个行 $x,y,z$ 中分别具有与 $\theta$ 相同的维数；因此\emph{型族 $\mathfrak T$ 构成 $\mathfrak L$ 的一个子族}。由上面提到的\emph{事实}，为证明等价只剩下证明秩相等。在此证明中，不再使用 $f(xyz)$ 的特殊结构，即它们是同一型 $\theta$ 的极式。

\emph{a) 为比较 $\mathfrak L$ 与 $\mathfrak S$ 的秩，使用引理 a)：由 $f(x,y,\lambda_1x+\lambda_2y)=0$ 必然推出 $f(x,y,z)=0$。} 这直接来自三个二元行之间的恒等关系 \[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{其中 }(xy)=(x_1y_2-x_2y_1)\cdots,
\] 它推出 \[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\] 因此，由 $f(x,y,\lambda_1x+\lambda_2y)=0$（关于 $\lambda$ 恒等），通过代入 $\lambda_1=(zy)$、$\lambda_2=(xz)$，并且由于 $(xy)\ne0$，必然得 $f(x,y,z)=0$。

由这个引理，\emph{$\mathfrak S$ 中的型与 $\mathfrak L$ 中的型之间存在一一对应}。事实上，由 \[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy);\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\] 必然推出 \[
  f_1(xyz)=f_2(xyz).
\] 此外，\emph{$\mathfrak S$ 中的每一个关系在 $\mathfrak L$ 中唯一对应的型之间也保持成立（反之亦然）}。因为由 \[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\] 通过引理必然得到 \[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\] \emph{由此证明了 $\mathfrak L$ 与 $\mathfrak S$ 的秩相等；$\rho=\sigma$。}

\emph{b) 为比较 $\mathfrak S$ 与 $\mathfrak T$ 的秩，使用对应的引理 b)：由 $h(x,y,z)=0$ 必然推出 $g(\lambda;xy)=0$。} \NFolio{8}{98}证明时注意，由 3.，$h(x,y,z)=0$ 等价于各个幂乘积 \[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p)
\] 的消失。进一步微分还得到幂乘积 \[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\] 的消失。因此，这些幂乘积的任意线性组合都消失，从而每一个型 \[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\] 也消失。特别选择 $f$ 使得 \[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\] 便还得到 \[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\] 或者，如果 \[
  g(\lambda,xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\] 其中 $G_i$ 是不定元 $a$ 的有理数系数的线性型，则 \[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0
\] 于是 $g(\lambda;xy)=0$。

由引理 b)，完全如 a) 中那样推出：\emph{$\mathfrak S$ 与 $\mathfrak T$ 的秩相等；$\sigma=\tau$。}

因此由 a) 和 b) 得 $\rho=\tau$；于是，由于 $\mathfrak T$ 是 $\mathfrak L$ 的子族，这两个线性型族的等价性得到证明。于是 $\mathfrak L$ 的每一个型，特别是 $\theta$，都可表示为 $\rho$ 个线性无关型 $h(x,y,z)$ 的有理数系数的线性组合：\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\] 这个对 $\theta$ 的不定系数 $a$ 推出的恒等式，在把不定元 $a$ 替换为任意有理性领域中的量时仍然成立；因此，\emph{三行二元情形下的约化定理已一般地得到证明。}

对于 $N$ 个、每个含 $n$ \NFolio{8}{99}个变量的行，一般证明完全平行。设 $\theta(A)$ 在行 $A_i$ 中具有维数 $\alpha_i$。我们再次考虑三个线性型族：

1. 型族 $\mathfrak L$，由所有从 $\theta(A)$ 通过极化过程 $P$ 得到、并在每个单独行 $A_i$ 中具有与 $\theta(A)$ 相同维数的型 $f(A)$ 构成；

2. 型族 $\mathfrak S$，由所有通过代入 \[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\] 从 $f(A)$ 得到的型 $g(\lambda;A_1\cdots A_n)$ 构成；在此过程中，$g(\lambda;A_1\cdots A_n)$ 中各个 $\lambda$ 幂乘积的系数给出恒等式 (1) 的型 $Z$；

3. 型族 $\mathfrak T$，由所有按 \[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n);
\end{aligned}
\] 定义的型 $h(A)$ 构成。这里 $h(A)$ 是型 $PZ$ 的和。

由于任意 $n+1$ 个行之间存在恒等关系，引理 a) 仍然成立；引理 b) 同样仍然成立，因为变量数并未进入它的证明。因此 $\mathfrak L$ 与 $\mathfrak T$ 具有相同的秩，并且由于 $\mathfrak T$ 是 $\mathfrak L$ 的子族，它们相同。所以恒等式 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} 对不定系数成立，从而也对任意有理性领域中的量作为系数成立；\emph{约化定理由此在一般情形下得到证明。}

\subsection*{III.}
我们还简要指出，类似的考察如何也给出\emph{一般级数展开}（对于 $N\le n$）。设 $Z$ 是 $n$ 个行 $A_1\cdots
A_n$ 中分别齐次的型，每个行含 $n$ 个量；设 $\Delta$ 为这些行的行列式。先证明与 (1) 对应的恒等式：\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation} 其中型 $H$ 只含有行 $A_1\cdots A_{n-1}$，并且由 $Z$ 通过过程 $P$ 导出。

证明在于把 II 中推出的关系转化为模 $\Delta$ 的同余。为简单起见，取\emph{三个三元行} $x,y,z$ \NFolio{8}{100}为基础；系数假定为不定元。

三个线性型族 $\mathfrak L,\mathfrak S,\mathfrak T$ 如 II 中二元行情形那样定义；设其秩分别为 $\rho,\sigma,\tau$，而 $\rho^*$ 和 $\tau^*$ 表示 $\mathfrak L$ 和 $\mathfrak T$ 模 $\Delta$ 的秩（也就是说，有 $\rho^*$ 个，但没有 $\rho^*+1$ 个，$\mathfrak L$ 中的型模 $\Delta$ 线性无关）。那么如 II 中一样，有：

\emph{引理 a)：由 $f(x,y,\lambda_1x+\lambda_2y)=0$ 必然推出 $f(xyz)\equiv0\pmod{\Delta}$（反之亦然）。} 因为由四个三元行之间的关系 \[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{其中 }\Delta_1=(yzt)\cdots,
\] 总可得到三个三元行之间的一个模 $\Delta$ 的线性关系：\[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta};
\] 因此如 II 中一样，\[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\] 由 $f(x,y,\lambda_1x+\lambda_2y)=0$（关于 $\lambda$ 恒等），由于 $\Delta$ 不可约且 $\Delta_3$ 不为 $\Delta$ 所整除，必然推出 $f(x,y,z)\equiv0\pmod{\Delta}$。反向由 $\Delta(x,y,\lambda_1x+\lambda_2y)=0$ 显然。于是如 II 中那样得 $\rho^*=\sigma$。

引理 b) 及其证明仍然有效，故有 $\sigma=\tau$。

为证明 $\tau=\tau^*$，使用

\emph{引理 c)：由 $h(x,y,z)\equiv0\pmod{\Delta}$ 必然推出 $h(x,y,z)=0$。} 事实上，作为极式，$h(x,y,z)$ 在施用已知的 $\Omega$ 过程时为零；这由微分方程 \[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(xyz)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\] \srcfntext{*)}{按 3.，有：\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta)
\] 故 $\Omega(h)$ 因行列式因子的消失而消失。} 表示。若现在 $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$，则进一步微分也给出 \[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z),
\] 的消失，因而 $h(x,y,z)$ 也消失。因此 $\rho^*=\sigma=\tau=\tau^*$；由于 $\mathfrak T$ 是 $\mathfrak L$ 的子族，\emph{恒等式 (2) 得证}。同样的论证给出 $n$ 个变量情形的证明。

把恒等式 (\NFolio{8}{101}2) 应用于 $\Delta$ 的乘子，得到展开 \[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\] 其中每个 $\varphi_i$ 在施用 $\Omega$ 过程时都消失。该过程重复 $i$ 次给出，因为一般有 $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$，\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\] 另一方面，由 (2) 有 \[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\] 其中 $H_i$ 由型 $\Omega^i(Z)$ 以 $H$ 由 $Z$ 产生的同样方式导出。由引理 c)（推广到 $n$ 个变量），便得 $\varphi_i=\sum PH_i$，从而 \begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation} \emph{这是一个关于 $n$ 个行、每行 $n$ 个变量的型的最一般级数展开，即按只含 $n-1$ 个行的型的极式来展开。}

对于 $N$ 个行、每行 $n$ 个变量的型 $(N<n)$，其级数展开可由一个简单代入得到，这是已知的。我们设（$N=3$, $n>3$） \[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z
\] 并按 (3) 展开 $H(u,v,w)=Z(\xi,\eta,\zeta)$。于是，由于 $\xi,\eta,\zeta$ 只以组合 $u,v,w$ 出现，有 \[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots;
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\] 在特殊化 $\xi_1=\eta_2=\zeta_3=1$；$\xi_2=\xi_3=\cdots=\zeta_2=0$ 下，$H(u,v,w)$ 变为 $H(x,y,z)$，而 $\nabla_{uvw}(xyz)$ 在相差一个数值因子下变为 $\nabla_{xyz}(xyz)=\nabla_{xyz}$，因为把 $(y\partial/\partial x)$ 等作用于行列式 $(xyz)_{ikl}$ 会使它们消失。由于相应说法对 $N$ 个行也成立，于是由 (3) 得到展开 \begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation} 其中 $\Phi_i$ 由 $\nabla^i_{A_1\ldots A_N}H$ 通过过程 $P$ 产生，并且除 $\nabla^i$ 中出现的行列式组合外，只含有行 $A_1\cdots
A_{N-1}$；如前所述，这些行列式组合在极化时不需考虑。

\NFolio{8}{102}如果接着把 $\nabla^i$ 中这些行列式替换为不定元 $p$，得到的型又可以按 (4) 展开；这样最后得到一个展开 \begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=A_1\cdots A_N\text{ 的行列式}},
\tag{5}
\end{equation} 其中 $\psi$ 由初始型通过过程 $P$ 以及 $\nabla_{A_1\ldots A_N}(p)$、$\nabla_{A_1\ldots A_{N-1}}(p)$ 等产生。借助这些展开及其组合，例如把 (3) 然后 (4) 与 (5) 应用于 (1) 中出现的型 $Z$，\emph{对于含任意多个行、每行 $n$ 个同步变量的型，所有已知的展开都已穷尽}。

Erlangen, 1915 年 1 月 5 日。

\PaperStart{9}{1916}{由整超越数构成的最一般的领域}\NFolio{9}{103}
\setcounter{footnote}{0}

\section*{9. 由整超越数构成的最一般的领域}
\begin{center}
埃米·诺特（埃尔朗根）\par
\vspace{1.2em}
Math. Ann. 77 (1916)，第 103--128 页
\end{center}

借助良序定理，E. Zermelo 构造了一个“整超越数”的领域，也就是说，一个数的领域 $\mathfrak G$，它具有下列\emph{抽象}性质：
\begin{enumerate}
\item[I.] 来自 $\mathfrak G$ 的两个数的和、差与积仍然是 $\mathfrak G$ 中的数。
\item[II.] 每一个实数或复数都是 $\mathfrak G$ 中两个数的商。
\item[III.] 每一个有理整数（相应地，代数整数）都是 $\mathfrak G$ 的元素。
\item[IV.] 没有一个非整有理数（相应地，非整代数数）属于 $\mathfrak G$。\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen, Math. Ann. 75, 第 434 页 (1914).}
\end{enumerate}

这个构造基于如下事实：良序定理显示出所有数的一个\emph{代数基}的存在；也就是说，存在一个\emph{由数} $\eta$ \emph{组成的系统} $\mathsf{H}$，\emph{这些数之间没有代数关系，而所有其余的数都能借助它们代数地表示出来}。由于这些基元素 $\eta$ 代数无关，它们可以看作\emph{不定元}；于是所要求的领域成为\emph{不定元} $\eta$ \emph{的有理函数与代数函数所成的整环}\srcfn{**)}{因此，本文的考虑部分地与作者以前的论文 Körper und Systeme rationaler Funktionen, Math. Ann. 76, 第 161 页 (1915) 平行。}，其系数属于所有代数数的域 $\mathsf{K}$。于是 Zermelo 所构造的特殊领域 $\mathfrak G_\eta$ 由下列\emph{基性质}刻画：

$\mathfrak G_\eta$ 包含：
\begin{enumerate}
\item[1)] 所有基元素 $\eta$；
\item[2)] 所有以 $\eta$ 为变量且具有整系数的多项式；\srcfn{***)}{全文中，“整系数”总是指系数属于\emph{所有代数整数}的整环 $[\mathsf{K}]$。对于 \protect\Example{34}$\mathfrak G_\eta$ 的定义，在 1)--5) 中仅考虑有理整数系数也已足够；不过对于更一般的领域，基性质就会变得不那么简单。}
\item[3)] 所有以 $\eta$ 为自变量且具有整系数的整代数函数。
\end{enumerate}
$\mathfrak G_\eta$ 排除：
\begin{enumerate}
\item[4)] 所有以 $\eta$ 为自变量、具有整系数的有理分式函数；
\item[5)] 所有以 $\eta$ 为自变量、具有整系数的代数分式函数。\srcfn{*)}{Zermelo, 前引文, §\,3.}
\end{enumerate}

现在很容易看出（参见 \NFolio{9}{104}§§\,2 和 3 中的例子），存在一些与 Zermelo 领域 $\mathfrak G_\eta$ \emph{本质上不同}的领域 $\mathfrak G$--也就是说，存在这样的领域 $\mathfrak G$，它们在\emph{任何良序}下都不具有全部基性质 1)--5)，因而在任何良序下都不能由 Zermelo 的构造生成；换言之，存在一些领域 $\mathfrak G$，它们\emph{不能}一一且同构地映到 $\mathfrak G_\eta$ 上。因此就产生了关于\emph{由整超越数构成的最一般领域}的问题；下文将对此作完全回答。

为此，必须先确定哪些基性质是抽象定义性质的结果，哪些则由特殊构造造成。将证明（§\,1）：对每一个给定的领域 $\mathfrak G$，都存在一个良序，使得基性质 1) 和 2) 成立；因此\emph{每一个领域 $\mathfrak G$ 都可以借助所有数的一个代数基构造出来}。进一步的基性质没有一个必须成立（§§\,2 和 3）。特别地，由此得出，Zermelo 领域的另一个抽象性质并不属于所有领域 $\mathfrak G$，即\emph{代数整闭性}。它可以表述如下：
\begin{enumerate}
\item[V.] 每一个以整系数代数整地依赖于 $\mathfrak G$ 中有限多个数的数，都属于 $\mathfrak G$。
\end{enumerate}

除 I--IV 之外还满足 V 的特殊领域，将称为由\emph{代数整超越}数构成的领域 $\mathfrak H$。对于最一般的领域 $\mathfrak H$，得到如下简单结果（§\,4）：
\begin{enumerate}
\item[a)] \emph{借助同一个基 $\mathsf{H}$ 可构造的所有领域 $\mathfrak H$ 的交，由该基的所有整代数函数给出，也就是由 Zermelo 领域 $\mathfrak G_\eta$ 给出，它本身也是一个领域 $\mathfrak H$。}（这同时也给出了 Zermelo 领域的一个抽象刻画。）
\item[b)] \emph{每一个领域 $\mathfrak H$ 都由把一个任意系统 $\mathfrak S(\eta)$ 代数整地添加\srcfn{**)}{此表达式的解释见 §\,4。} 到 $\mathfrak G_\eta$ 而得到；这里 $\mathfrak S(\eta)$ 只须满足唯一的条件：没有代数分式数通过这个添加进入该领域。}
\end{enumerate}

当以代数基为基础时，关于最一般领域 $\mathfrak G$ \NFolio{9}{105}的结果不那么简单。这里所有领域 $\mathfrak G$ 的交本身并不是一个领域 $\mathfrak G$，因此最一般领域的构造也较难一目了然（§\,5）。

为了得到与领域 $\mathfrak H$ 类似的结果，代数基被一个\emph{有理基} $\Theta$ 取代------也就是说，由\emph{数} $\vartheta$ \emph{构成的一个系统} $\Theta$ 取代，\emph{它允许所有数作有理表示，而在至少一个良序下，没有一个基元素能够由有限多个在它之前的基元素有理地表示}。这个有理基 $\Theta$ 还必须服从一个附加条件：由所有 $\vartheta$ 的整系数多项式构成的整环 $[\Theta]$ 不含任何代数分式数。（具有这个附加条件的这种基的构造见 §\,7。）于是，对于最一般的领域 $\mathfrak G$--也可以把它们称为由\emph{有理整超越}数构成的领域------又得到如下简单结果（§\,6）：
\begin{enumerate}
\item[a)] \emph{借助同一个有理基 $\Theta$ 可构造的所有领域 $\mathfrak G$ 的交，由该基的所有整有理函数给出，也就是由领域 $[\Theta]$ 给出，它本身就是一个领域 $\mathfrak G$。}
\item[b)] \emph{每一个领域 $\mathfrak G$ 都由把一个任意系统 $\mathfrak S(\vartheta)$ 有理整地添加到 $[\Theta]$ 而得到；这里 $\mathfrak S(\vartheta)$ 只须满足唯一的条件：没有代数分式数通过这个添加进入该领域。}
\end{enumerate}

为了与领域 $\mathfrak H$ 完全类比，必须在领域 $\mathfrak G$ 的定义性质 III 和 IV 中不列入\emph{代数}数。作了这种 III 和 IV 的修改以后，用有理基构造整元素的方法可以推广到\emph{任意}域（§\,10）；而 Zermelo 的构造则预设该域代数闭。

\emph{当 $\mathsf{H}$ 遍历每一个代数基，或者相应地当 $\Theta$ 遍历每一个满足附加条件的有理基时，结果} a) \emph{和} b) \emph{给出全部领域 $\mathfrak H$ 和 $\mathfrak G$。} 如果把所有同构领域归入一个类，那么可以从这个全体中选出一个子集，它代表所有类------按 §\,9，至少有可数无穷多个类------的全体（§\,8）。

\par\Needspace{5.8\baselineskip}\begin{center}§ 1.\\[0.3em]\textbf{对所有领域 $\mathfrak G$ 证明基性质 1) 和 2)。}\end{center}\nopagebreak[4]

\NFolio{9}{106}设 $\mathfrak G$ 是任意给定的由整超越数构成的领域，因而它具有抽象性质 I--IV。按照 E. Zermelo 对所有复数的域所采用的程序，我们从 $\mathfrak G$ 中选取一个 \emph{$\mathfrak G$ 中所有数的代数基} $\mathsf{H}$。由于按 II，\emph{每一个}实数或复数都能表示为 $\mathfrak G$ 中两个数的商，$\mathsf{H}$ 同时也是\emph{所有}数的一个代数基。因此，对于每一个给定的领域 $\mathfrak G$，都能把所有数的代数基选成属于 $\mathfrak G$；所以\emph{基性质} 1) \emph{成立}。此外，由 III，$\mathfrak G$ 包含所有代数整数的整环 $[\mathsf{K}]$，因而由 I，也包含以 $[\mathsf{K}]$ 中的数为系数的、基量 $\eta$ 的所有多项式，也就是所有 $\eta$ 的整系数多项式；这些多项式构成整环 $[\mathsf{H}]$。所以\emph{基性质} 2) 也\emph{总是成立}；换言之，\emph{每一个领域 $\mathfrak G$ 都可以借助所有数的一个代数基 $\mathsf{H}$ 来构造，使得 $\mathfrak G$ 包含整环 $[\mathsf{H}]$ 作为因子。}

\emph{注记。} 然而，从一个基 $\mathsf{H}$ 出发，当然可以构造一个领域 $\mathfrak G$，使得基性质 1) 和 2) 对 $\mathsf{H}$ 本身不成立，却对另一个基 $\mathsf{H}'$ 成立。例如，令 $\mathfrak G'$ 由 Zermelo 领域 $\mathfrak G_\eta$ 得到，方式是在整个构造中把某个基量 $\eta$ 替换为一个多项式 $f(\eta)$。那么 $\mathfrak G'$ 既不包含 $\eta$，也不包含 $[\mathsf{H}]$；但是如果在基 $\mathsf{H}$ 中把基量 $\eta$ 替换为 $\zeta=f(\eta)$------由此 $\mathsf{H}$ 又变为一个代数基 $\mathsf{H}'$------则 $\mathfrak G'$ 对 $\mathsf{H}'$ 满足基性质 1) 和 2)。

\par\Needspace{5.8\baselineskip}\begin{center}§ 2.\\[0.3em]\textbf{排除基性质 4) 和 5)。}\end{center}\nopagebreak[4]

现在我们表明，领域 $\mathfrak G$ 并不必满足任何进一步的基性质。\emph{首先}，通过在 Zermelo 的构造中把整环 $[\mathsf{H}]$ 替换为整有理“泛函”的领域，可以排除 4) 和 5)。

按照 Weber，\srcfn{*)}{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe, §§\,96 和 97.} 所谓\emph{有理泛函}，是指以有理数为系数的每一个有理函数，其表示唯一确定为 \[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\] 其中 $E_1$、$E_2$ 是具有有理整数系数的彼此互素的本原多项式，而 $a$ 是一个正有理数，即 $A$ 的绝对值。特别地，如果 $a$ 是一个\emph{有理整数}，那么 $A$ \NFolio{9}{107}称为一个\emph{整有理泛函}。作为特殊情形，整有理泛函包括有理整数以及具有有理整数系数的多项式；而有理分式数以及具有有理分式系数的多项式则应归入分式有理泛函之中。

\emph{现在设领域 $\mathfrak G$ 由每次有限多个基量 $\eta$ 的所有整有理泛函的全体 $\mathfrak J$，以及所有代数整地依赖于 $\mathfrak J$ 的函数组成}--也就是说，后者满足\emph{某一个}方程，其首项系数为一，其余系数为整有理泛函。

对 $\mathfrak G$ 证明性质 I--IV 的过程与 Zermelo 的相应证明完全平行，这里只简要指出。首先 II 和 III 是清楚的，因为 $\mathfrak G$ 包含 Zermelo 领域 $\mathfrak G_\eta$ 作为因子。由关于有理整数系数多项式的 Gauss 定理，整有理泛函的和、差与积仍是\emph{整}有理泛函；因此 $\mathfrak J$ 形成一个整环，并由熟知的论证\srcfn{*)}{例如比较 Weber, §\,97, 8.} 可知 $\mathfrak G$ 也成为一个整环；所以 I 成立。进一步，由扩展的 Gauss 定理\srcfn{**)}{Weber, §\,20, 5.} 得出两个引理：“如果 $z$ 通过\emph{某个}方程代数整地依赖于 $\mathfrak J$，那么也通过 $z$ 相对于所有有理泛函的域所满足的\emph{不可约}方程这样依赖”，\srcfn{***)}{比较 Weber, §\,97, 4.} 以及“一个代数数在所有有理数的域上不可约并满足的方程，在所有有理泛函的域上也不可约”。因此 $\mathfrak G$ 不能包含任何分式代数数；于是 IV，因而所有抽象性质 I--IV，都已得到验证。

\emph{另一方面，在任何良序下，都不能从 $\mathfrak G$ 中选出一个基，使得 $\mathfrak G$ 排除基量的所有有理分式函数和代数分式函数。} 因为设 $z(\eta)$ 是领域中任一将被选作基量的函数，因此它由一个方程 \[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\] 定义，其中 $A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$ 是整有理泛函，那么函数 $\frac{a_k}{z}$ 属于 $\mathfrak G$，同样 $\frac{a_k}{\sqrt z}$、$\frac{a_k}{\sqrt[3]z}$ 等也属于它。\srcfn{*)}{完全类似地，\emph{每一个} $\eta$ 的代数函数都可通过乘以一个有理整数而变成泛函领域 $\mathfrak G$ 中的量。因此，这个领域具有如下性质：\emph{每一个复数都能表示为 $\mathfrak G$ 中一个量与一个有理整数的商}，这与代数数的情形相类似。} 因而，\emph{基性质} 4) \emph{和} 5) \emph{对于领域 $\mathfrak G$ 的全体被排除了。}

\textbf{注记。} \NFolio{9}{108}§\,3 中的一个例子将表明，$\mathfrak G$ 在每一个良序下都可以包含\emph{有理分式泛函}，而不包含有理分式数或代数分式数。

\par\Needspace{5.8\baselineskip}\begin{center}§ 3.\\[0.3em]\textbf{排除基性质 3)。}\end{center}\nopagebreak[4]

为了排除基性质 3)，我们使用一个广义的\emph{模领域}。在这个领域中，领域内多项式的自变量不再是不定元，而是不定元的所有整代数函数；\srcfn{**)}{所谓“整代数函数”总是指具有\emph{整}系数的函数；也就是说，满足某个方程的函数，该方程的首项系数为一，其余系数是以 $\eta$ 为变量、具有代数整数系数的多项式，即来自 $[\mathsf{H}]$ 的多项式。特别地，$[\mathsf{H}]$ 中所有多项式都属于整代数函数。} 而不定元本身承担模基的角色。

\emph{令 $\mathfrak G$ 由所有这样的量} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\end{array}
\] \emph{组成，其中 $\alpha$ 遍历所有代数整数，$\eta_1\cdots \eta_t$ 遍历所有基量，而对于每一个固定组合 $\eta_1\cdots\eta_t$，$g_1(\eta)\cdots g_t(\eta)$ 分别遍历所有 $\eta$ 的整代数函数。}\srcfn{***)}{模性质属于这些量 $z-\alpha$。}

容易验证，性质 I--IV 对这个模领域成立。首先 I 成立，因为两个量 $z$ 的和、差与积仍具有形式 (1)。$\mathfrak G$ 也包含所有基量 $\eta$，并且还包含所有的量 $\eta\cdot g(\eta)$，其中 $g(\eta)$ 遍历所有 $\eta$ 的整代数函数。因此所有 $\eta$ 的\emph{整}代数函数，进而所有 $\eta$ 的代数函数，都能表示为 $\mathfrak G$ 中两个量的商，这证明了 II。在表示式 (1) 中，特别地------当 $g_1=0\cdots g_t=0$ 时------也包含所有代数整数；但 $z$ 不可能等于一个分式代数数。因为如果 $z$ 表示一个代数数 $\beta$，那么由关于 $\eta$ 恒等成立的 \[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\] \NFolio{9}{109}必然得出 $\beta=\alpha$。这可由特殊化 \[
 \eta_1=0\cdots \eta_t=0,
\] 看出；在这个特殊化下，乘子 $g_1(\eta)\cdots g_t(\eta)$ 作为\emph{整}代数函数仍保持有限，因为它们变为\emph{整}代数函数或代数整数。\srcfn{*)}{这里给出 IV 的较详细证明，是为了本节末尾的扩展例子。在此只需指出，由构造可知 $z$ 是\emph{整}代数函数即可。} 因而条件 I--IV 对 $\mathfrak G$ 成立。

\emph{另一方面，在任何良序下，都不能从 $\mathfrak G$ 中选出一个基，使得基量的所有整代数函数都属于 $\mathfrak G$。} 因为设 $z(\eta)$ 是领域中任一将被选作基量的函数------因此它实际上必须含有不定元 $\eta$。我们将证明，从某个依赖于 $z$ 的有限值 $\nu$ 起，函数 \(\zeta=\sqrt[\nu]{z-\alpha}
\) 不再能属于 $\mathfrak G$。

事实上，假设 $\zeta$ 属于 $\mathfrak G$。那么由 (1)，它具有形式 \[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\] 其中 $h_1(\eta)\cdots h_\tau(\eta)$ 仍是 $\eta$ 的\emph{整}代数函数，而 $\eta_{i_1}\cdots\eta_{i_\tau}$ 是任意基量；它们特别也可以与 $\eta_1\cdots\eta_t$ 重合。这里首先必须证明代数整数 $\gamma$ 等于零。因为由于 $h_1(\eta)\cdots h_\tau(\eta)$ 是\emph{整}代数函数，当 $\eta_{i_1}=0\cdots\eta_{i_\tau}=0$ 且其余 $\eta$ 取任意值时，$\zeta$ 等于 $\gamma$；特别地，$\zeta$ 等于 $\gamma$，如果 \[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\] 但在这个特殊化下，函数 $(z-\alpha)$ 由 (1) 等于零，因此 $\zeta$ 也等于零；故 $\gamma=0$，于是有 \[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\] 将其升到第 $\nu$ 次幂，得到 \[
 \zeta^\nu=z-\alpha=F_\nu(\eta)
\] 其中 $F_\nu(\eta)$ 表示 $\eta_{i_1}\cdots\eta_{i_\tau}$ 的一个 $\nu$ 维的、不恒为零的齐次型，其系数是 $\eta$ 的整代数函数。现在，$z-\alpha$ 由 (1) 是 $\eta$ 的一个\emph{整}代数函数，它满足一个关于 $[\mathsf{H}]$ 不可约的方程 \[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\] 其中最后一个系数 $C(\eta)$--即 $(z-\alpha)$ 与其共轭的乘积------是一个多项式，设它的\emph{次数}为 $\lambda$。另一方面，由 \NFolio{9}{110}$z-\alpha=F_\nu(\eta)$，把 $F_\nu(\eta)$ 与相应的共轭相乘，得到 \[
 C(\eta)=G_{\nu\varkappa}(\eta),
\] 其中 $G_{\nu\varkappa}(\eta)$ 表示 $\eta_{i_1}\cdots\eta_{i_\tau}$ 的一个 $\nu\varkappa$ 维齐次型，其系数是 $\eta$ 的多项式。因此 $G_{\nu\varkappa}$ 关于 $\eta$ \emph{至少有次数} $\nu\varkappa$，即 $\lambda\geqq\nu\varkappa$；也就是说，\emph{使 $\nu>\frac{\lambda}{\varkappa}$ 成立的函数 $\sqrt[\nu]{z-\alpha}$ 不属于 $\mathfrak G$。因此，对于领域 $\mathfrak G$ 的全体，基性质} 3) \emph{被排除了。}

\textbf{注记。} 对刚构造的领域作一个轻微推广，可以得到一个领域 $\mathfrak G$，它在每一个良序下也包含\emph{分式}泛函。令 $\mathfrak G$ 由所有的量 \[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\] 组成，其中现在 $\gamma(\eta)$ 遍历 $\eta$ 的所有代数整但\emph{不必是整系数}的函数。性质 I--IV 的证明与上面相同。但是由于 $\mathfrak G$ 除每个函数 $z$ 以外，还包含 $a\cdot(z-\alpha)$，其中 $a$ 表示任意有理分式数或代数分式数，于是在每一个良序下也会出现分式泛函。

\par\Needspace{5.8\baselineskip}\begin{center}§ 4.\\[0.3em]\textbf{由代数整超越数构成的最一般领域。}\end{center}\nopagebreak[4]

为了更方便地表述下文，引入说法：“\emph{一个量 $z$ 代数整地依赖于 $\mathfrak T$}”；这表示 $z$ 满足\emph{某一个}方程，其首项系数为一，其余系数是 $\mathfrak T$ 中的量的整系数多项式；这里 $\mathfrak T$ 表示任意给定领域。\srcfn{*)}{对于整环 $\mathfrak T$，首项系数为一，其余系数是 $\mathfrak T$ 中的量。}

一个领域 $\mathfrak T$ 称为\emph{代数整闭}的，如果它满足下列条件（参见引言）：
\begin{enumerate}
\item[V.] 每一个代数整地依赖于 $\mathfrak T$ 的量都属于 $\mathfrak T$。
\end{enumerate}

我们先证明，\emph{抽象性质} V 属于 Zermelo 领域 $\mathfrak G_\eta$。设一个量 $z$ 通过方程 $f(z)=0$ 代数整地依赖于 $\mathfrak G_\eta$。那么，把 $f(z)$ 与它关于 $[\mathsf{H}]$ 的共轭相乘，便表明 $z$ 也代数整地依赖于 $[\mathsf{H}]$，从而属于 $\mathfrak G_\eta$。§\,2 中考虑的泛函领域的代数整闭性也以同样方式证明。

性质 V 并不属于每一个领域 $\mathfrak G$，这由 §\,3 中考察的模领域显示出来；它确实不具有基性质 \NFolio{9}{111}3)。更准确地说，§\,3 表明，模领域对于该领域中的\emph{任何超越}元素都不是代数整闭的；而由 III 和 IV 可知，对于该领域的\emph{每一个代数}元素，情况当然如此。

这使我们首先从领域 $\mathfrak G$ 的全体中选出那些也具有抽象性质 V 的领域；这些领域将称为“\emph{由代数整超越数构成的领域 $\mathfrak H$}”。

设 $\mathfrak H$ 是这样的领域，且 $\mathsf{H}$ 是 $\mathfrak H$ 中所有数的一个代数基；由 II，$\mathsf{H}$ 同时也是\emph{所有}数的一个代数基。由 III、I 和 V，$\mathfrak H$ 除了 $\mathsf{H}$ 以外，还包含所有 $\eta$ 的整代数函数，也就是 Zermelo 领域 $\mathfrak G_\eta$。所以，与 §\,1 类似：\emph{每一个由代数整超越数构成的领域 $\mathfrak H$ 都可以借助所有数的一个代数基来构造，使得 $\mathfrak H$ 包含 Zermelo 领域 $\mathfrak G_\eta$ 作为因子。}

现在令 $\mathsf{H}$ 是所有数的任意代数基，并令 $\mathfrak M(\mathfrak H)$ 表示所有包含 $\mathsf{H}$ 的领域 $\mathfrak H$ 的全体。刚刚证明过，$\mathfrak M(\mathfrak H)$ 中的每一个领域 $\mathfrak H$ 都包含 Zermelo 领域 $\mathfrak G_\eta$ 作为因子；而由于 $\mathfrak G_\eta$ 本身就是一个领域 $\mathfrak H$，$\mathfrak G_\eta$ 是 \emph{$\mathfrak M(\mathfrak H)$ 中所有领域 $\mathfrak H$ 的最大公因子，或交}。因此 $\mathfrak G_\eta$ 已被抽象地定义；同时还直接推出 $\mathfrak M(\mathfrak H)$ 对取交封闭，也就是说，$\mathfrak M(\mathfrak H)$ 的任一子系统中所有领域 $\mathfrak H$ 的交仍属于 $\mathfrak M(\mathfrak H)$。因为作为交，I 和 V 成立；II 和 III 由 $\mathfrak G_\eta$ 是因子而得；IV 由该交是 $\mathfrak H$ 的因子而得。

如 §\,2 中泛函领域的例子所示，领域 $\mathfrak H$ 一般除了 $\mathfrak G_\eta$ 之外还含有其他函数。设 $\psi(\eta)$ 是 $\eta$ 的这样一个有理函数或代数函数。于是由 I，$\mathfrak H$ 还包含 $\psi$ 与每次有限多个来自 $\mathfrak G_\eta$ 的函数的一切整有理组合。由此产生的整环------由所有以 $\psi$ 为变量、系数来自 $\mathfrak G_\eta$ 的多项式构成------记为 $[\mathfrak G_\eta,\psi]$，导致它的过程称为“\emph{把 $\psi$ 有理整地添加到 $\mathfrak G_\eta$}”。由 V，$\mathfrak H$ 进一步包含所有代数整地依赖于 $[\mathfrak G_\eta,\psi]$ 的函数；由此产生的领域记为 $\{\mathfrak G_\eta,\psi\}$，导致它的过程称为“\emph{把 $\psi$ 代数整地添加到 $\mathfrak G_\eta$}”。领域 $\{\mathfrak G_\eta,\psi\}$ 由所有以 $\psi$ 为自变量、系数来自 $\mathfrak G_\eta$ 的整代数函数组成，因此由熟知的论证可知它是一个整环。\srcfn{*)}{例如比较 Weber, §\,97, 6 和 7.}

我们证明 $\{\mathfrak G_\eta,\psi\}$ 也是代数整闭的，也就是说满足条件 V。事实上，设 $z$ 通过方程 \[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\] 代数整地依赖于 $\{\mathfrak G_\eta,\psi\}$，其中 $a\cdots c$ 作为 $\{\mathfrak G_\eta,\psi\}$ 中的量，满足系数来自 $[\mathfrak G_\eta,\psi]$ 的方程：\[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\] \NFolio{9}{112}把它们的根记为 $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$。如果现在对根的所有组合取乘积 \[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\] 那么 $g(z)$ 的首项系数为一，其余系数是 $[\mathfrak G_\eta,\psi]$ 中的量。因此 $z$ 属于 $\{\mathfrak G_\eta,\psi\}$。\srcfn{*)}{因此，只要用\emph{某个}方程定义代数整性，在证明 I 和 V 时就不再需要相对于基域的不可约性概念。另参 §\,2，在那里只有为了证明 IV，才需要引理，把由任意方程给出的代数整性定义过渡到不可约方程。由于这个引理在当前情形下一般不再成立，IV 必须作为特殊条件加在函数 $\psi$ 上。}

因此领域 $\{\mathfrak G_\eta,\psi\}$ 具有性质 I 和 V；并且由于 $\mathfrak G_\eta$ 是该领域的因子，它也具有 II 和 III。IV 是否成立取决于 $\psi$ 的选择；例如，对于 $\psi=\frac{1}{n\cdot\eta}$，IV 不成立，因为这时 $\frac1n$ 属于该领域。然而由 §\,2 可知，对于 $\psi=\frac1\eta$，或者对于 $\psi=\frac{\eta}{n}$，IV 成立。因为在后一种情形，如果 $\{\mathfrak G_\eta,\psi\}$ 中的一个函数表示一个代数数，那么在 $\eta=0$ 时它的值保持不变；由此它变为 $\mathfrak G_\eta$ 中的一个函数，因而变为一个代数整数。

\emph{所以，只要对 $\psi$ 加上条件：没有代数分式数通过代数整添加进入该领域，$\{\mathfrak G_\eta,\psi\}$ 就成为一个领域 $\mathfrak H$。}

完全类似地，可以定义把 $\eta$ 的有理函数或代数函数的\emph{任意系统} $\mathfrak S$ \emph{有理整地}、相应地\emph{代数整地添加到} $\mathfrak G_\eta$。有理整添加导向整环 $[\mathfrak G_\eta,\mathfrak S]$，它由 $\mathfrak G_\eta$ 和 $\mathfrak S$ 中每次有限多个量的所有整系数多项式组成。代数整添加给出领域 $\{\mathfrak G_\eta,\mathfrak S\}$，它由所有代数整地依赖于 $[\mathfrak G_\eta,\mathfrak S]$ \NFolio{9}{113}的量组成。正如上面一样，可以证明整环 $\{\mathfrak G_\eta,\mathfrak S\}$ 是代数整闭的，并且也满足 II 和 III。因此，如上所述：

\emph{只要对 $\mathfrak S$ 加上条件：没有代数分式数通过代数整添加进入该领域，$\{\mathfrak G_\eta,\mathfrak S\}$ 就成为一个领域 $\mathfrak H$}--（即 $\mathfrak S$ 成为一个可容许系统）。\srcfn{*)}{更一般地，同样可证明：如果 $\mathfrak T$ 是任意领域，且 $\{\mathfrak T\}$ 表示所有代数整地依赖于 $\mathfrak T$ 的量的全体，那么 $\{\mathfrak T\}$ 是代数整闭的。}

现在重要的是，反过来也成立；因此当 $\mathfrak S$ 遍历所有可容许系统时，领域 $\{\mathfrak G_\eta,\mathfrak S\}$ 确实穷尽 $\mathfrak M(\mathfrak H)$ 中所有领域 $\mathfrak H$。事实上，设 $\mathfrak H$ 是 $\mathfrak M(\mathfrak H)$ 中任一领域，并记 $\mathfrak L=\mathfrak H-\mathfrak G_\eta$ 为由所有属于 $\mathfrak H$ 但不属于 $\mathfrak G_\eta$ 的函数组成的系统。由 V，$\mathfrak H$ 包含领域 $\{\mathfrak G_\eta,\mathfrak L\}$ 作为因子；但 $\{\mathfrak G_\eta,\mathfrak L\}$ 也可被 $\mathfrak H$ 整除，因为它包含 $\mathfrak G_\eta$ 与 $\mathfrak L$，并且由于二者没有公共元素，也包含 $\mathfrak H$。于是 $\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$；并且由于 IV 对 $\mathfrak H$ 成立，$\mathfrak L$ 当然是可容许系统。\srcfn{**)}{$\mathfrak L$ 的一个子系统的添加可能已经足够；例如 §\,2 的泛函领域，就是把所有整有理泛函------除多项式以外------代数整地添加到 $\mathfrak G_\eta$ 而产生的。}

当 $\mathsf{H}$ 遍历每一个可能的代数基时，$\mathfrak M(\mathfrak H)$ 如开头所证明，遍历全部领域 $\mathfrak H$。因此，由代数整超越数构成的最一般领域 $\mathfrak H$ 的问题，由本节结果完全回答：
\begin{enumerate}
\item[a)] \emph{$\mathfrak M(\mathfrak H)$ 中所有领域 $\mathfrak H$ 的交由 Zermelo 领域 $\mathfrak G_\eta$ 给出，后者本身就是一个领域 $\mathfrak H$；$\mathfrak M(\mathfrak H)$ 对取交封闭。}
\item[b)] \emph{$\mathfrak M(\mathfrak H)$ 中每一个领域 $\mathfrak H$ 都由把一个可容许系统 $\mathfrak S$ 代数整地添加到 $\mathfrak G_\eta$ 而得到。当 $\mathsf{H}$ 遍历所有可能的代数基时，$\mathfrak M(\mathfrak H)$ 遍历全部领域 $\mathfrak H$。}\srcfn{***)}{可容许系统 $\mathfrak S$ 可如下找到。把所有 $\eta$ 的代数分式函数置于某个良序 $\Omega$ 之下，并把所有函数纳入 $\mathfrak S$，但排除那些在代数整地添加到 $\mathfrak G_\eta$ 以及此前已纳入的函数之后会生成一个代数分式数的函数。这个过程可以在任意地方中断。当 $\Omega$ 遍历所有良序，并且对每个固定的 $\Omega$，过程在每个任意地方中断时，所有可容许系统 $\mathfrak S$ 由此穷尽。}
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}§ 5.\\[0.3em]\textbf{以代数基为基础、由整超越数形成的最一般领域。}\end{center}\nopagebreak[4]

令 $\mathsf{H}$ \NFolio{9}{114}是所有数的任意一个代数基，并令 $\mathfrak M(\mathfrak G)$ 表示所有包含 $\mathsf{H}$、因而也包含 $[\mathsf{H}]$ 的领域 $\mathfrak G$ 的全体。当 $\mathsf{H}$ 遍历每一个可能的基时，$\mathfrak M(\mathfrak G)$ 遍历全部领域 $\mathfrak G$；所以，和 §\,4 一样，我们可以限于考察属于 $\mathfrak M(\mathfrak G)$ 的领域 $\mathfrak G$。

属于 $\mathfrak M(\mathfrak G)$ 的领域 $\mathfrak G$ 全都含有 $[\mathsf{H}]$ 作为因子；但是，由于 $[\mathsf{H}]$ 本身并不是一个领域 $\mathfrak G$，不能像 §\,4 那样得出 $[\mathsf{H}]$ 是最大公因子的结论。尽管如此，下面由一列可数的、属于 $\mathfrak M(\mathfrak G)$ 的领域 $\mathfrak G$ 表明这确是事实；这些领域由 §\,3 的模领域作轻微推广得到，并且除了 $[\mathsf{H}]$ 之外没有共同元素。

\emph{对每个固定的 $\nu$，令领域 $\mathfrak G_\nu$} $(\nu=1,2\cdots$ 以至无穷 $)$ \emph{由所有量} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\end{array}
\] \emph{组成；其中 $f(\eta)$ 遍历所有 $\eta$ 的整系数多项式，$\eta_1\cdots\eta_t$ 遍历基量，而对每个固定组合 $\eta_1^\nu\cdots\eta_t^\nu$，函数 $g_1(\eta)\cdots g_t(\eta)$ 分别独立地遍历所有 $\eta$ 的整代数函数。}

与 §\,3 一样可见，领域 $\mathfrak G_\nu$ 具有抽象性质 I--IV；$\mathfrak G_\nu$ 只含有整代数函数，并且当 $\nu=1$ 时它与 §\,3 的领域相同。现在我们证明，这些领域 $\mathfrak G_\nu$ 除了来自 $[\mathsf{H}]$ 的多项式 $f(\eta)$ 以外没有其他共同元素。事实上，设 $z$ 是 $\eta$ 的一个整代数但非有理的函数，满足相对于 $[\mathsf{H}]$ 不可约的方程 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0
\end{array}
\] 其中 $\varkappa>1$；并令 $\lambda$ 为多项式 $a_1(\eta)\cdots a_\varkappa(\eta)$ 的次数中的最大值。如果 $z$ 属于 $\mathfrak G_\nu$，那么量 $\zeta=z-f(\eta)$ 满足同样相对于 $[\mathsf{H}]$ 不可约的方程 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0,
\end{array}
\] 其中，由 (1) 可知，$b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$ 作为 $\zeta$ 的对称函数，最低次项的次数至少分别为 $\nu,2\nu,\cdots,\varkappa\nu$。比较 (2) 与 (3) 得 \[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\] 因此，如果量 $\xi=z+\frac{a_1(\eta)}{\varkappa}$ 满足 \srcnumdisplay[3.2em]{(4)}{\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
} 则 \srcnumdisplay[3.2em]{(5)}{\xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};\qquad
c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}
} 其中 $b_1(\eta)$ \NFolio{9}{115}以次数至少为 $\nu$ 的项开始。另一方面，如由 (2) 与 (4) 的比较所示，$c_i(\eta)$ 关于 (2) 的系数 $a_i(\eta)$ 是 $\varkappa$ 次的，因而关于 $\eta$ \emph{至多}是 $\varkappa\cdot\lambda$ 次的；而所有 $b_i(\eta)$ 都以次数至少为 $\nu$ 的项开始。于是若取 $\nu>\varkappa\cdot\lambda$，(5) 给出 \[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{或}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\] 所以 $z$ 与假设相反，成为 $\eta$ 的有理函数。因此：

如果 $z$ 是 $\eta$ 的整代数而非有理函数，那么当 $\nu>\varkappa\lambda$ 时，$z$ 不能属于任何领域 $\mathfrak G_\nu$；或者说：

\emph{属于 $\mathfrak M(\mathfrak G)$ 的所有领域 $\mathfrak G$ 的交，由整环 $[\mathsf{H}]$ 给出，而它本身并不是一个领域 $\mathfrak G$；因此 $\mathfrak M(\mathfrak G)$ 对取交并不封闭。}

于是，用代数基构造最一般领域 $\mathfrak G$ 也比构造领域 $\mathfrak H$ 更难把握。领域 $[\mathsf{H}]$ 具有性质 I、III 和 IV；若把任意系统 $\mathfrak S$ 有理整地添加上去，则对所得整环 $[\mathsf{H},\mathfrak S]$，性质 I 和 III 仍然成立，而 IV 成为对 $\mathfrak S$ 的一个特殊条件。为了得到一个领域 $\mathfrak G$，还必须把 II 作为条件加在 $\mathfrak S$ 上；换言之：对 $(\mathsf{H})$ 之上的每个关于 $(\mathsf{H})$ 有限\srcfn{*)}{$(\mathsf{H})$ 指由所有以 $\eta$ 为变量、以代数数为系数的有理函数组成的域。} 的域 $\mathfrak K$，必须存在 $\mathfrak K$ 之上的一个关于 $\mathfrak K$ 有限的域 $\mathfrak L$，使得 $[\mathsf{H},\mathfrak S]$ 含有 $\mathfrak L$ 的一个本原元。\srcfn{**)}{参见 §\,7。} 反过来，属于 $\mathfrak M(\mathfrak G)$ 的每个领域 $\mathfrak G$ 也能表示为 $[\mathsf{H},\mathfrak S]$ 的形式；所以当 $\mathfrak S$ 遍历所有以这种方式受限的系统时，就得到 $\mathfrak M(\mathfrak G)$ 中的所有领域 $\mathfrak G$。系统 $\mathfrak S$ 的结构将在下一节借助“有理基”更简单地显现；同时也由此得到与 §\,4 的定理的完全类比。

\par\Needspace{5.8\baselineskip}\begin{center}§ 6.\\[0.3em]\textbf{以有理基为基础、由整超越数形成的最一般领域。}\end{center}\nopagebreak[4]

与代数基类比，有理基定义如下：“由数 $\vartheta$ 组成的系统 $\Theta$ \NFolio{9}{116}称为所有数的有理基，如果 $\Theta$ 能使每一个数都以 $\mathsf{K}$ 中系数有理地表示出来\srcfn{*)}{所谓有理函数，总应理解为具有代数数系数的这类函数；由于 III 和 IV，这些\emph{代数}数系数被纳入定义。更适当的做法是在 III 和 IV 中以及有理基的定义中都要求\emph{有理}数系数。若仅把所有代数数的域 $\mathsf{K}$ 替换为所有有理数的域，§§\,6 和 7 的论证逐字保持不变。}；同时，在至少一个良序下，没有一个基元素能由有限多个在它之前的基元素以 $\mathsf{K}$ 中系数有理地表示。”\srcfn{**)}{与线性基和代数基相反，这里元素的次序起作用。例如，在次序 $\eta,\sqrt{\eta}$ 中，两个元素都必须收入；而在相反次序中，只须收入 $\sqrt{\eta}$。}

把由整超越数形成的一个领域 $\mathfrak G$ 置于良序 $\Omega$ 之下。于是可能发生这样的情形：$\mathfrak G$ 中的某个量 $z$ 能由 $\mathfrak G$ 中有限多个在它之前的量有理表示；也就是说，它满足方程 $z=\varphi(\zeta)$，其中 $\varphi(\zeta)$ 是 $\mathsf{K}$ 的、以 $\zeta_1\cdots\zeta_t$ 为系数的有理函数。特别地，该领域中的每个代数数 $\alpha$ 都满足方程 $z=\alpha$。$\mathfrak G$ 中剩余的量 $\vartheta$ 组成一个系统 $\Theta$，需要证明它是 $\mathfrak G$ 中所有量的有理基。因为按假设，每个量 $\vartheta$ 都与 $\Theta$ 中在它之前的量有理无关。归纳论证\srcfn{***)}{参见 Zermelo, 前引文, §\,1。} 还表明，每个关系 $z=\varphi(\zeta)$ 都导致一个关系 $z=\psi(\vartheta)$；否则就必须存在\emph{第一个}元素 $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$，它不能由 $\vartheta$ 有理表示，而在它之前的 $\zeta_1\cdots\zeta_t$ 又都是 $\vartheta$ 的有理函数；这就矛盾。由 II，$\Theta$ 同时是所有数的有理基；由 III 和 I，除 $\Theta$ 外，$\mathfrak G$ 还含有由所有 $\vartheta$ 的整系数多项式构成的整环 $[\Theta]$ 作为因子；而由 IV，$[\Theta]$ 不含任何代数分式数。因此，所有数的有理基 $\Theta$ 满足一个附加条件：由 $\Theta$ 导出的整环 $[\Theta]$ 不含任何代数分式数；\srcfn{*)}{这确实是一个条件，例如由下述事实可见：两个量 $\eta,\frac1{2\sqrt{\eta}}$ 不能作为基元素，而 $\eta,\frac1{\sqrt{\eta}}$ 可以。}$\Theta$ 是所有数的一个\emph{带附加条件的有理基}。于是，与 \NFolio{9}{117}§\,2 类比：\emph{每个领域 $\mathfrak G$ 都可借助一个带附加条件的有理基来构造，使得 $\mathfrak G$ 含有整环 $[\Theta]$ 作为因子。}

令 $\Theta$ 为所有数的任意一个带附加条件的有理基------其存在性因而由领域 $\mathfrak G$ 的存在得到保证。令 $\mathfrak N(\mathfrak G)$ 表示所有包含 $\Theta$、因而也包含 $[\Theta]$ 的领域 $\mathfrak G$ 的全体。当 $\Theta$ 遍历每个可能的带附加条件的基时，由上文可知，$\mathfrak N(\mathfrak G)$ 遍历全部领域 $\mathfrak G$；所以我们又可限于考察 $\mathfrak N(\mathfrak G)$ 中的领域 $\mathfrak G$。

现在 $[\Theta]$ 本身就是一个领域 $\mathfrak G$；因为每个数都可由 $\Theta$ 有理表示，因而可表示为 $[\Theta]$ 中两个多项式的商；并且按其构造，$[\Theta]$ 也满足其余条件 I、III、IV。\emph{因此 $[\Theta]$ 是 $\mathfrak N(\mathfrak G)$ 中所有领域 $\mathfrak G$ 的最大公因子，或者说交；而且 $\mathfrak N(\mathfrak G)$ 对取交封闭，即 $\mathfrak N(\mathfrak G)$ 的任一子系统中所有领域 $\mathfrak G$ 的交仍属于 $\mathfrak N(\mathfrak G)$。}因为 I 对交成立；II 和 III 由 $[\Theta]$ 是因子得出；IV 则由交领域作为因子包含在一个领域 $\mathfrak G$ 中得出。

把 $\vartheta$ 的有理函数的任意系统 $\mathfrak S$ 有理整地添加到 $[\Theta]$------由于有理基的性质，每个 $\vartheta$ 的代数函数都能通过某些其他 $\vartheta$ 有理表示------得到一个具有性质 I、II、III 的整环 $[\Theta,\mathfrak S]$；只要 $\mathfrak S$ 是“可容许系统”，也就是说，只要它满足没有代数分式数通过这种有理整添加进入该领域这个条件，它就成为一个领域 $\mathfrak G$。反过来，$\mathfrak N(\mathfrak G)$ 中的每个领域 $\mathfrak G$ 都允许表示为 $[\Theta,\mathfrak S]$，只须令 $\mathfrak S$ 表示剩余系统 $\mathfrak G-[\Theta]$。于是，对最一般领域 $\mathfrak G$，完全类似于 §\,4，有：
\begin{enumerate}
\item[a)] \emph{$\mathfrak N(\mathfrak G)$ 中所有领域 $\mathfrak G$ 的交由整环 $[\Theta]$ 给出，它本身就是一个领域 $\mathfrak G$；$\mathfrak N(\mathfrak G)$ 对取交封闭。}
\item[b)] \emph{$\mathfrak N(\mathfrak G)$ 中的每个领域 $\mathfrak G$ 都由把可容许系统 $\mathfrak S$ 有理整地添加到 $[\Theta]$ 而产生。当 $\Theta$ 遍历每个可能的带附加条件的有理基时，$\mathfrak N(\mathfrak G)$ 遍历全部领域 $\mathfrak G$。}\srcfn{*)}{对于最一般的可容许系统 $\mathfrak S$，§\,4 所说的话仍适用，只须把“代数”换成“有理”。}
\end{enumerate}

\emph{注记。} 若从 $\Theta$ \NFolio{9}{118}中抽取出 $\Theta$ 中所有量的一个代数基 $\mathsf{H}$，那么 $\mathsf{H}$ 同时也是所有数的一个代数基；反过来，每个代数基都可通过把 $\mathsf{H}$ 置于良序之首而扩张为一个有理基。相应地，§\,5 中借助代数基构造领域 $\mathfrak G$ 可以解释如下。把要添加到 $[\mathsf{H}]$ 的系统 $\mathfrak S$ 分解为两个子系统 $\mathfrak S_1$ 和 $\mathfrak S_2$；添加 $\mathfrak S_1$ 相当于把 $\mathsf{H}$ 扩张为一个带附加条件的有理基，随后再把一个可容许系统 $\mathfrak S_2$ 有理整地添加上去。

\par\Needspace{5.8\baselineskip}\begin{center}§ 7.\\[0.3em]\textbf{带附加条件的最一般有理基的构造。}\end{center}\nopagebreak[4]

前一节的结果还需要补充，因为那里证明了所有数的带附加条件有理基的\emph{存在}，但没有给出由一个给定良序构造它的方法。由于有附加条件，当给出的不是领域 $\mathfrak G$ 而是全体复数的域时，这个构造具有更复杂的形式。\srcfn{**)}{在 §\,6 b) 中，只让 $\Theta$ 遍历那些由代数基和基量的代数\emph{整}函数组成的特殊有理基就足够了；这时附加条件自动满足。为看出这一点，只需按 §\,6 把从 $\mathfrak G$ 中抽出的代数基扩张为有理基，然后在所得基中，把每个 $\eta$ 的代数分式函数乘以一个适当选择的 $\eta$ 的多项式，由此保持基性质。这个构造可不加改变地转移到全体复数的域。从 §\,6 产生的关于带附加条件的\emph{最一般}有理基的问题，不过也有独立的兴趣。}

把全体复数的域置于一个良序 $\Omega$ 之下。那么可能出现三类量：
\begin{enumerate}
\item[1.] 量 $y$，其对在它之前的------在 3. 中递归定义的------基量\srcfn{***)}{如归纳论证所示，这样的递归定义是可能的。} 的有理整添加，迫使一个代数分式数进入由此得到的整环；如果在它之前没有基量，则这个整环由 $y$ 的所有整系数多项式组成。特别地，所有代数分式数都是量 \NFolio{9}{119}$y$，因为所得整环含有量 $y=\beta$。
\item[2.] 量 $z$，它们不具有性质 1，但可由有限多个在它们之前且不同于 $y$ 的数有理表示；因此它们满足关系 $z=\varphi(\zeta_1\cdots\zeta_t)$，其中 $\varphi$ 是以 $\mathsf{K}$ 为系数的有理函数，并且没有一个 $\zeta$ 是 $y$。特别地，所有代数整数 $\alpha$ 都属于此类，因为性质 1 对它们不成立，而它们满足关系 $z=\alpha$。
\item[3.] 量 $\vartheta$，1 和 2 对它们都不成立，并且它们应称作基量。特别地，良序中的第一个超越数 $\vartheta_0$ 就是这样的基量；因为 $\vartheta_0$ 的整系数多项式不能表示代数分式数，而 $\vartheta_0$ 也不能有理依赖于在它之前的代数数。
\end{enumerate}

\emph{现在要证明，所有基量 $\vartheta$ 的系统 $\Theta$ 是所有数的一个带附加条件的有理基。}

由于没有量 $y$ 出现在 $\vartheta$ 之中，整环 $[\Theta]$ 不可能含有任何代数分式数；所以附加条件成立。又由于没有量 $z$ 出现在 $\vartheta$ 之中，每个 $\vartheta$ 都与在它之前的基量有理无关。归纳论证完全如 §\,6 所示：每个关系 $z=\varphi(\zeta)$------其中没有量 $y$ 出现在 $\zeta$ 之中------都导致一个关系 $z=\psi(\vartheta)$，所以所有量 $z$ 都能由 $\vartheta$ 有理表示。

剩下只需证明较困难的断言：$y$ 也能由 $\vartheta$ 有理表示。首先证明 $y$ \emph{代数地}依赖于 $\vartheta$。按假设，对每个 $y$ 至少存在一个代数分式数 $\beta$，它具有表示 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& \beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\end{array}
\] 其中 $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ 是来自 $[\Theta]$ 的多项式，因而不能表示代数分式数。如果 $y$ 与 $\vartheta$ 代数无关，那么 (1) 将作为 $y$ 的恒等式成立，并且会有 $\beta=f_0(\vartheta)$，这与 $[\Theta]$ 的性质矛盾。

为了由代数依赖推出\emph{有理}依赖，我们从 $\Theta$ 中抽取出 $\Theta$ 中所有量的一个代数基 $\mathsf{H}$。于是每个 $y$ 作为 $\vartheta$ 的代数函数，也代数依赖于 $\eta$；由 $y=y(\eta)$ 因而确定了一个在 $(\mathsf{H})$ 上的代数域 $(\mathsf{H},y(\eta))$。由于所有 $\eta$ 同时也是量 $\vartheta$，证明有理依赖就等于证明对每个这样的域，都存在一些本原元，它们是 \NFolio{9}{120}$\vartheta$ 的有理函数；更准确地说，将证明 $y(\eta)$ 在乘以一个 $\eta$ 的多项式以后失去性质 1，因而变成这样的一个元素。

已知在 $(\mathsf{H})$ 与 $(\mathsf{H},y)$ 之间只有\emph{有限多个}中间域。令 $\mathfrak L_0=(\mathsf{H})$、$\mathfrak L_1\cdots\mathfrak L_\sigma$ 为其中那些具有可由 $\vartheta$ 有理表示的本原元的中间域，从而该域的\emph{每个}元素都成为 $\vartheta$ 的有理函数；这个条件至少总是对 $\mathfrak L_0=(\mathsf{H})$ 满足。设属于 $\mathfrak L_i$ 的本原函数由 $\frac{g_i(\vartheta)}{h_i(\vartheta)}$ 给出，其中 $g_i,h_i$ 是 $[\Theta]$ 中的多项式。那么------$\alpha_i$ 表示一个适当选择的整数------$[\Theta]$ 中的多项式 \[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta),
\] 是 $\mathfrak L_i$ 的本原函数，或是 $\mathfrak L_i$ 上某个代数域的本原函数，\srcfn{*)}{参见 §\,5 末尾。} 并且 $\mathfrak L_i$ 中的每个函数 $\psi(\eta)$ 都有表示 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)}
\end{array}
\] 其中 $a(\eta)$、$a_1(\eta)\cdots a_\varkappa(\eta)$ 是 $\eta$ 的整系数多项式，因此 $A(\eta,\zeta_i)$ 和 $a(\eta)$ 是 $[\Theta]$ 中的量。

$y$ 相对于 $\mathfrak L_i$ 所满足的不可约方程，按 (2) 具有形式 \[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\] 并且该方程的所有系数都属于 $[\Theta]$。于是函数 $y_i=f^{(i)}(\eta)\cdot y$ 满足相对于 $\mathfrak L_i$ 同样不可约的方程 \[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)=0
\] 由此它代数整地依赖于 $[\mathsf{H},\zeta_i]$；$y_i$ 与任意 $\eta$ 的多项式的乘积也是如此。特别地，函数 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\end{array}
\] 通过在每种情形下相对于 $\mathfrak L_i$ 不可约的方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\end{array}
\] 代数整地依赖于所有领域 $[\mathsf{H},\zeta_i]$。现在我们证明，$Y$ 就是所要求的、可由 $\vartheta$ 有理表示的本原元。比如，假设代数数 $\gamma$ 由 $Y$ 和 $[\Theta]$ 表示为 \srcnumdisplay[3.2em]{(5)}{\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu
} 其中 $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}是 $[\Theta]$ 中的多项式。现在确定 $Y$ 相对于由 (5) 的系数领域产生的域 $\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$ 所满足的不可约方程。已知它由 $Y$ 相对于 $\mathfrak K$ 与 $(\mathsf{H},Y)$ 的交域的不可约方程给出，该交域位于 $(\mathsf{H})$ 和 $(\mathsf{H},Y)$ 之间。由 (3)，$(\mathsf{H},Y)$ 与 $(\mathsf{H},y)$ 相同；又因为 $\mathfrak K$ 的所有元素，因而交域的所有元素，都能由有限多个 $\vartheta$ 有理表示，所以这个交域必然是 $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ 中的一个，设为 $\mathfrak L_\tau$。因此所求不可约方程按 (4) 具有次数 $\lambda_\tau$，并为 \srcnumdisplay[3.2em]{(6)}{Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
} 其系数是 $[\Theta]$ 中的多项式。利用 (6)，(5) 可改写为 \srcnumdisplay[3.2em]{(7)}{\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
} 其中 $K_0(\vartheta),K_1(\vartheta),\cdots$ 属于 $\mathfrak K$，另一方面又是 $[\Theta]$ 中的多项式。但由于 $\gamma$ 是代数数，关系 (7) 在 $Y$ 中达不到次数 $\lambda_\tau$，因而作为 $Y$ 的\emph{恒等式}成立。所以 \[
 \gamma=K_0(\vartheta),
\] 即 $\gamma$ 属于 $[\Theta]$，因而是代数整数。

当 $\gamma$ 遍历所有可由 $Y$ 和 $[\Theta]$ 表示的代数数时，$(\mathsf{H},Y)$ 与相应域 $\mathfrak K$ 的交域始终只遍历 $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$，前面的所有论证仍然有效。也就是说，\emph{通过把 $Y$ 有理整地添加到 $[\Theta]$，不能表示出任何代数分式数}。因此 $Y$ 不再具有性质 1；按照 2) 或 3)，它是一个量 $z$ 或 $\vartheta$，所以能由有限多个 $\vartheta$ 有理表示；由 (3)，$y$ 也如此：\emph{$\Theta$ 已被证明是所有数的有理基。}反过来，由于每个带附加条件的有理基都可以通过把 $\Theta$ 置于良序之首而按 1), 2), 3) 构造出来，我们证明了：\emph{由 1), 2), 3) 给出的构造导向所有数的最一般带附加条件的有理基。}

\par\Needspace{9\baselineskip}\begin{center}§ 8.\\[0.3em]\textbf{领域 $\mathfrak G$ 和 $\mathfrak H$ 的类划分。\srcfn{*)}{参见 E. Steinitz, Algebraische Theorie der Körper. Crelles Journal 137 (1910)，尤其是 §§\,23、24。（§\,23 已证明代数基的存在性。）}}\end{center}\nopagebreak[4]

在最一般领域 $\mathfrak G$ \NFolio{9}{122}和 $\mathfrak H$ 的问题之外，还出现了\emph{本质上不同}的领域的问题；这些领域在下文将更精确说明的意义下，不能由同一个构造原则生成。这导致把这些领域划分为类。

\emph{如果两个领域的元素能够一一对应，使得一个领域中任意两个元素的和与积总是对应于另一个领域中相应元素的和与积，那么这两个领域称为属于同一类，或称为同构。}由此定义可知，在每个同构关系下，零和单位元都对应自身，有限多个元素之间的一切代数关系都对相应元素保持，反之亦然。特别地，除单位元外，所有有理数都对应自身；而代数数全体------同样代数整数全体------变到自身，虽然某个个别代数数完全可能对应于它的一个共轭。

首先注意，包含固定代数基 $\mathsf{H}$ 的全部领域 $\mathfrak G$ 的全体 $\mathfrak M(\mathfrak G)$ 中的每个领域，都同构于属于另一个代数基 $\mathsf{H}^*$ 的全体 $\mathfrak M^*(\mathfrak G)$ 中的一个领域。因为全体复数的域由每个代数基经\emph{代数}扩张得到，因而具有与基相同的势；\srcfn{**)}{Steinitz, §§\,23 和 24。} 所以 $\mathsf{H}$ 和 $\mathsf{H}^*$ 具有同样的势，而所需同构映射通过把基量 $\eta_i$ 对应到 $\eta_i^*$ 得到。\srcfn{***)}{这个结论当然不适用于属于两个\emph{有理}基 $\Theta$ 和 $\Theta^*$ 的集合 $\mathfrak N(\mathfrak G)$ 和 $\mathfrak N^*(\mathfrak G)$；也不能由 $\Theta$ 和 $\Theta^*$ 的相互有理可表示性推出 $\mathfrak N(\mathfrak G)$ 与 $\mathfrak N^*(\mathfrak G)$ 的同构。不过得到的是域 $(\Theta)$ 与 $(\Theta^*)$ 之间的同构关系。} 另一方面，$\mathfrak M(\mathfrak G)$ 含有\emph{非同构}的、或者说\emph{本质上不同}的领域 $\mathfrak G$，这由 §§\,2、3 和 5 的例子得出。因为在同构映射下所有代数关系都保持，代数基必须再对应于代数基；但是 §§\,2 \NFolio{9}{123}和 3 表明，泛函领域和模领域没有一个代数基能使 Zermelo 领域的所有基性质都得到满足。由于 §\,2 的泛函领域是代数整闭的，子集 $\mathfrak M(\mathfrak H)$ 也含有本质上不同的领域 $\mathfrak H$。

现在我们仿照基的构造说明，怎样从 $\mathfrak M(\mathfrak G)$ 中抽取一个子集 $\mathfrak L(\mathfrak G)$，使得 $\mathfrak L(\mathfrak G)$ 中所有领域 $\mathfrak G$ 都本质上不同，而 $\mathfrak M(\mathfrak G)$ 中的每个领域------从而任意一个领域 $\mathfrak G$------都同构于 $\mathfrak L(\mathfrak G)$ 中的一个领域。把 $\mathfrak M(\mathfrak G)$ 置于良序 $\Omega$ 下；那么 $\mathfrak M(\mathfrak G)$ 中的领域 $\mathfrak G$ 可能同构于某个在它之前的领域，也可能不然。那些不同构于任何在先领域的领域 $\mathfrak G$ 组成集合 $\mathfrak L(\mathfrak G)$，按构造它只含有本质上不同的领域 $\mathfrak G$。归纳论证还表明，$\mathfrak M(\mathfrak G)$ 中的每个领域都同构于 $\mathfrak L(\mathfrak G)$ 中的一个领域。因为如果 $\mathfrak G_1$ 是第一个不满足这一点的领域，那么 $\mathfrak G_1$ 要么属于 $\mathfrak L(\mathfrak G)$，要么同构于一个在先领域 $\mathfrak G_0$，而后者按假设又同构于 $\mathfrak L(\mathfrak G)$ 中的某个领域；所以 $\mathfrak G_1$ 也同样如此。由于每个领域 $\mathfrak G$ 属于某个集合 $\mathfrak M^*(\mathfrak G)$，因而同构于 $\mathfrak M(\mathfrak G)$ 中的一个领域，\emph{领域 $\mathfrak G$ 的全部类由 $\mathfrak L(\mathfrak G)$ 表示。}

若在 $\mathfrak L(\mathfrak G)$ 中的一个领域 $\mathfrak G$ 内，把基量 $\eta$ 换成另一个基的那些 $\eta^*$，则如上所示，得到一个与 $\mathfrak G$ 同构的领域。反过来，令 $\mathfrak G^*$ 为任意领域，并假设它同构于 $\mathfrak L(\mathfrak G)$ 中的一个领域 $\mathfrak G$。如果基量 $\eta$ 对应于 $\mathfrak G^*$ 中的量 $\eta^*$，那么这些量又组成一个代数基，而 $\mathfrak G^*$ 含有与 $\mathfrak G$ 所含的 $\eta$ 的代数函数相同的 $\eta^*$ 的代数函数------或其共轭。因此，\emph{与 $\mathfrak G$ 同构的每个领域}，都是通过在 $\mathfrak G$ 中以及在它关于 $(\mathsf{H})$ 的共轭\srcfn{*)}{这些与 $\mathfrak G$ 共轭的领域的元素，固然可由 $\mathfrak G$ 的元素按 II \emph{有理地}表示，但不一定能\emph{整有理地}表示；因此这些共轭可以不同于 $\mathfrak G$。} 中------如果这些共轭与 $\mathfrak G$ 不同------让代数基 $\mathsf{H}$ 遍历每个可能的代数基而得到的。由 $\mathfrak L(\mathfrak G)$ 中每个固定领域 $\mathfrak G_i$，以这种方式得到类 $\mathfrak K_i$，它包含全部且仅包含同构于 $\mathfrak G_i$ 的领域 $\mathfrak G$，虽然每个领域可能出现多次，甚至无穷多次。由 $\mathfrak K_i$ 又可按上述程序抽取一个子集 $\mathfrak K_i^*$，其中每个同构于 $\mathfrak G_i$ 的领域恰出现一次。当 $\mathfrak K_i^*$ 遍历所有类时，得到全部领域 $\mathfrak G$，每个恰出现一次。为了刻画类 \NFolio{9}{124}$\mathfrak K_i$，当然也可以不用 $\mathfrak G_i$，而用该类中任一其他领域，只要 $\mathfrak K_i$ 的所有领域都可由它按上法导出。综上：

\emph{可以从 $\mathfrak M(\mathfrak G)$ 中抽取一个子集 $\mathfrak L(\mathfrak G)$，使得 $\mathfrak L(\mathfrak G)$ 中的领域 $\mathfrak G$ 与全部类一一对应（无重复）。由 $\mathfrak G_i$ 出发，相应的类 $\mathfrak K_i$ 是通过在 $\mathfrak G_i$ 中以及在它关于 $(\mathsf{H})$ 的共轭中让 $\mathsf{H}$ 遍历每个可能的代数基而产生的。如果 $\mathfrak K_i^*$ 表示 $\mathfrak K_i$ 中两两不同的全部领域，并且 $\mathfrak K_i^*$ 遍历所有类，那么全部领域 $\mathfrak G$ 出现，每个恰出现一次。}\srcfn{*)}{这里 $\mathfrak
M(\mathfrak G)$ 应按 §§\,6 和 7 构造：按 §\,7，把代数基 $\mathsf{H}$ 扩张为每个由它产生的、带附加条件的有理基 $\Theta$；并对每个 $\Theta$，按 §\,6$^{\mathrm b}$ 形成包含 $\Theta$ 的全部领域 $\mathfrak G$ 的全体 $\mathfrak N(\mathfrak G)$。}

对于由代数整超越数形成的领域 $\mathfrak H$，有相应的陈述。

\par\Needspace{5.8\baselineskip}\begin{center}§ 9.\\[0.3em]\textbf{领域 $\mathfrak G$ 的可数无穷多个类的一个例子。}\end{center}\nopagebreak[4]

§\,4$^{\mathrm b}$ 和 §\,6$^{\mathrm b}$ 给出的构造的势，由相应注记可看出等于所有良序的势；若 $c$ 表示连续统的势，则它为 $2^c$。但由此不能对只计一次的全部领域 $\mathfrak G$ 的势作出结论，更不能对全部类的势作出结论。现在将通过一个可数无穷多个领域 $\mathfrak G$ 的例子------类似于 §\,5 的那些领域------说明类的数目当然不是有限的；这些领域将全部证明为本质上不同，从而给出可数无穷多个类。\srcfn{**)}{§\,5 的领域 $\mathfrak G$ 同样给出可数无穷多个类；但证明稍复杂一些。}

与 §\,5, (1) 类比，令\emph{领域 $\mathfrak G_\sigma$ 由所有这样的量} \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\end{array}
\] \emph{组成，其中 $a_i(\eta)$ 表示 $\eta$ 的 $i$ 维齐次型；而模 $\mathfrak M_\sigma$ 以 $\eta$ 的所有 $\sigma$ 维幂乘积\srcfn{***)}{自然，在每个单独的 $z$ 中，模里只出现\emph{有限}多个 $\eta$ 的幂乘积。} 为基，并以 $\eta$ 的所有整代数函数为乘子。} 我们证明，在两个领域 $\mathfrak G_\sigma$ 与 $\mathfrak G_\tau$ $(\sigma\ne\tau)$ 之间的同构关系下，模 $\mathfrak M_\sigma$ 与 $\mathfrak M_\tau$ 也必然同构地对应；由此容易推出这是不可能的。把 $\mathfrak G_\tau$ \NFolio{9}{125}中的不定元记为 $\zeta$；设在同构关系下，$\mathfrak G_\sigma$ 中的量 $f(\eta)$ 对应于这些 $\zeta$。由于同构关系在取商时也保持，由 $\zeta$ 的所有整代数函数组成的领域 $\mathfrak G_\zeta$ 由此对应于一个\emph{代数整闭的领域} $\mathfrak T$，它由所有代数整地依赖于 $f(\eta)$、因而也关于 $\eta$ 代数整的函数组成。

假设 (1) 对应于 $\mathfrak M_\tau$ 中的一个量。那么，由 $\mathfrak M_\tau$ 的模性质，(1) 与 $\mathfrak T$ 中任意量 $\psi(\eta)$ 的乘积也必须属于 $\mathfrak G_\sigma$；用公式表示为：\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] 令所有 $\eta$ 等于零，得 $a_0\cdot\psi(0)=b_0$，于是 (2) 变为 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] 现在，除 $\psi(\eta)$ 外，对每个 $\nu$，函数 \[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\] 也属于 $\mathfrak T$；且由于 $\chi_\nu(0)=0$，与 (3) 类似的公式为 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\end{array}
\] 令 $A(\eta)$，次数为 $\lambda$，表示 $\chi_1=\psi(\eta)-\psi(0)$ 与其 $\varkappa-1$ 个共轭的乘积。由于 $\chi_1(0)=0$，$A(\eta)$ 必须以次数至少为一的项开始。由 (4) 得 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\end{array}
\] 因而当 $a_0\ne0$ 时，如 §\,3 那样有 $\lambda>\nu\varkappa$。但 $\nu<\frac{\lambda}{\varkappa}$ 与 $\mathfrak T$ 的代数整闭性矛盾，所以必有 $a_0=0$。由 (4) 现在得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1};
\end{array}
\] 由此，由于 $A(\eta)$ 以次数至少为一的项开始，得 $c_1^{(\nu)}(\eta)=0$。于是，完全类似于 (5)，对每个 $\nu$ 有 \[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa}
\] 从而 $a_1(\eta)=0$。继续这样做，交替使用 (5) 与 (6)，得到 \[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\] 由于关于 $\mathfrak G_\tau$ 的类似考察也成立：\emph{在 $\mathfrak G_\sigma$ 与 $\mathfrak G_\tau$ $(\sigma\ne\tau)$ 之间的每个同构关系下，模 $\mathfrak M_\sigma$ 与 $\mathfrak M_\tau$ 都同构地对应。}

例如设 $\sigma>\tau$。与不定元 $\zeta$ 对应的是 $\mathfrak G_\sigma$ 中的量 $f(\eta)$；又因 $\mathfrak G_\tau$ 中所有量都能表示为 $\zeta$ 的多项式模 \NFolio{9}{126}$\mathfrak M_\tau$，$\mathfrak M_\tau$ 与 $\mathfrak M_\sigma$ 的对应意味着 $\mathfrak G_\sigma$ 中所有量都可由 $f(\eta)$ 的多项式模 $\mathfrak M_\sigma$ 得到。因为 $\sigma>\tau\geqq1$，不定元 $\eta$ 当然不属于 $\mathfrak M_\sigma$，所以既然它们能由 $f(\eta)$ 模 $\mathfrak M_\sigma$ 整有理地表示出来，就必有某个 $f(\eta)$ 具有非零线性项。因此令 \[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\] \[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad\text{当 }a_0\ne0\text{ 时};
\] \[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad\text{当 }a_0=0\text{ 时}.
\] 现在 $\zeta^\tau$ 属于 $\mathfrak M_\tau$，而 $[f(\eta)]^\tau$ 以非零的 $0$ 维或 $\tau$ 维项开始，并且由于 $\tau<\sigma$，它不可能属于 $\mathfrak M_\sigma$，这与上面得到的 $\mathfrak M_\sigma$ 与 $\mathfrak M_\tau$ 的对应矛盾。情形 $\tau>\sigma$ 同时通过交换 $\eta$ 与 $\zeta$ 处理。因此证明了\emph{领域 $\mathfrak G_\sigma$ 与 $\mathfrak G_\tau$} \emph{不同构，或者说本质上不同。} \emph{于是，由领域 $\mathfrak G_i$} $(i=1,2,\cdots$ 以至无穷 $)$ \emph{就给出了领域 $\mathfrak G$ 的可数无穷多个类的一个例子。}

\emph{注记。}虽然任意两个领域 $\mathfrak G_i$ 都不同构，但\emph{对两个领域来说}，完全可能每一个都同构于另一个的一部分。\srcfn{*)}{这种现象也可以发生在域中；参见 Steinitz, 前引文, 结尾。} 例如令 $\tau=1$，$\sigma$ 任意：\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\] 通过对应 $\zeta=\eta$，$\mathfrak G_\sigma$ 成为 $\mathfrak G_1$ 的真因子；反过来，在 $\mathfrak G_1$ 与 $\mathfrak G_\sigma$ 中由 $\zeta=\eta^\sigma$、$\eta=\sqrt[\sigma]{\zeta}$ 给出的一一对应，使 $\mathfrak G_1$ 成为 $\mathfrak G_\sigma$ 的真因子。因此每个 $\mathfrak G_\sigma$ 也同构于自身的一个真因子。与交的概念相反，交类的概念------即这样一种类：其中每个领域都同构于每个其他类的每个领域的\emph{真}因子------并不存在，至少不是一个唯一确定的概念。

\par\Needspace{5.8\baselineskip}\begin{center}§ 10.\\[0.3em]\textbf{任意域的整量。}\end{center}\nopagebreak[4]

前面各节的展开------只要不把\emph{代数}数包括在领域 $\mathfrak G$ 的定义性质 III 和 IV 中------对领域 $\mathfrak G$ 来说只依赖于全体复数形成一个域这一事实；\srcfn{**)}{只有在 §\,7 中还使用了有理数“素域”包含无穷多个元素这一附加假设；然而在只含有限多个元素的素域情形下，如我们将看到的，这一节简单地消失。} 对领域 $\mathfrak H$ \NFolio{9}{127}来说，还依赖于这个域是代数闭的。所得结果因而直接允许\emph{推广到最一般的域}；这种域依 Weber 和 E. Steinitz\srcfn{*)}{前引文, 引言。} 抽象地定义为“具有加法和乘法两种运算的元素系统，这两种运算服从结合律和交换律，由分配律相联系，并且允许不受限制且唯一的逆运算。”\srcfn{**)}{只须排除除以零。}

每个这样的域都含有一个单位元，并且因而含有由加法、乘法及其逆运算从单位元导出的“素域”。这个素域或者是有理数型（特征 0），或者是某个素数 $p$ 的剩余类系统型（特征 $p$）。\srcfn{***)}{Steinitz, §\,4。}\emph{素域的整量}于是明确定义为由单位元通过加法和减法得到的量；对于特征 $p$ 的素域，整量已经穷尽素域，并且不存在素域的分式量。每个代数闭域都含有一个“绝对代数域”，它由素域添加所有在素域上代数的元素而得到；对于特征 0 的域，它因而是所有代数数的域这一类型。\emph{绝对代数域的代数整量}于是明确定义为所有代数整地依赖于素域的整量（或者------这是一样的------依赖于单位元）的量；对于特征 $p$ 的域，因此也不存在绝对代数域的代数分式量。在这些预备说明之后，“整”量和“代数整”量的定义可分别转移到任意域和代数闭域：\emph{域 $\mathfrak K$ 的整量}定义为 \emph{$\mathfrak K$ 中的量的一个整环 $\mathfrak G$，其分式域\srcfn{$\dagger$)}{也就是由 $\mathfrak G$ 中成对量的所有商组成的域。} 穷尽 $\mathfrak K$，并且它含有单位元但不含素域的任何分式量。}

\emph{代数闭域 $\mathfrak L$ 的代数整量}定义为 \emph{$\mathfrak L$ 中的量的一个代数整闭的整环 $\mathfrak H$，其分式域穷尽 $\mathfrak L$，并且它含有单位元但不含绝对代数域的任何代数分式量。}

\NFolio{9}{128}对于特征零的域，只要把“代数数”分别替换为素域的量和绝对代数域的量，前几节所得结果逐字适用。对于特征 $p$ 的域，结果还要进一步简化，因为素域不含任何分式量，所以有理基以及待添加系统的附加条件简单地消失。\srcfn{*)}{参见本节第一条注。} 于是结果为：\emph{抽象定义允许作为特征 $p$ 的域的整量的是：由任意有理基导出的每个整环、域本身，以及处于这些领域和该域之间的每个整环。} 相应地，可作为\emph{素特征代数闭域的代数整量的是：处于由代数基导出的领域和该域本身之间的每个代数整闭整环------包括两个边界领域。}因此，对于最一般的素特征域，和相应素域一样，整与分式的区别消失。

\medskip
Erlangen，1915 年 3 月 30 日。

\PaperStart{10}{1916}{同构映射的函数方程}\NFolio{10}{536}
\setcounter{footnote}{0}

\relax
\begin{center}
{\Large\bfseries 10. 同构映射的\\ 函数方程}\par
\vspace{0.75em}
作者\par
\vspace{0.75em}
埃米·诺特（哥廷根）\par
\vspace{1em}
Math. Ann. 77 (1916)，第 536--545 页
\end{center}

\vspace{3em}

按照 Dedekind\srcfn{*)}{参见例如 Dirichlet-Dedekind，Vorlesungen über Zahlentheorie（第 4 版），补编 \protect\Example{55}XI，§\,161。仿照群论而来的“同构映射”或“同构”这一名称，只见于较晚的文献；Dedekind 说的是“一个域的置换”。}，所谓\emph{域} \(\Afield\) \emph{到一个系统} \(\Bfield\)--该系统事后也证明为一个域--\emph{上的同构映射}，是指\emph{这样一个单值对应：} \(\Afield\) \emph{的每一个元素都对应} \(\Bfield\) \emph{的一个且仅一个元素；并且} \(\Afield\) \emph{中任意两个元素的和、差、积、商，总是又对应于} \(\Bfield\) \emph{中那两个唯一对应元素的和、差、积、商。}

设这样的映射由一个------依上文为单值的------函数 \(f(z)\) 来实现。若 \(z\) 遍历域 \(\Afield\) 的所有元素 \(x,y,\cdots\)，那么 \(f(z)\) 由下列函数方程来刻画：\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\] \emph{下文将给出这些函数方程的最一般单值解} \(f(z)\)，\emph{其中} \(x,y,\cdots\) \emph{遍历所有实数和复数；也就是给出最一般的函数} \(f(z)\)，\emph{它实现全体复数之域的同构映射。}\srcfn{**)}{这个问题是 Landau 先生偶然向我提出的。正如我后来注意到的，解的一\emph{部分}已经见于 H. Lebesgue: Sur les transformations ponctuelles, transformant les plans en plans. Atti Acad. Torino, 1906/07；并且也隐含地见于 A. Ostrowski: Über einige Fragen der allgemeinen Körpertheorie. Crelles Journal 143 (1913), §\,2。} 对于任意域，解法完全类似。

G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, 第 459 页 (1905).} 借助所有数的一个\emph{线性}基，构造了函数方程 \NFolio{10}{537}(1) 的最一般解。这里给出的 (1) 至 (4) 的解的构造------因而也是使有理运算和代数运算保持不变的映射函数的构造------使用所有数的\emph{有理}基和\emph{超越}基。在第 1 节中较详细地讨论同构映射之后，第 2 节给出 \(f(z)\) 的必要条件；第 3 节中这些条件被看出也是充分的，并导向实际构造。\srcfn{**)}{参见我论文中的平行考虑：Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen. Math. Ann. 77, 第 103 页 (1915)，特别是 §§\,8 和 10。} 除已知的例外 \(f(z)=z\) 或 \(\overline z\) 外，(1) 至 (4) 的解是不连续的；第 4 节还将进一步说明它们是极端不连续的------这一事实由 G. Hamel 对 (1) 的实解证明过，但在复数范围内并不一定成立。\srcfn{***)}{Hamel 的术语“完全不连续”在其余文献中以另一种意义使用。}

\medskip
1. 我们先从函数方程 (1) 至 (4) 推出若干后果，并且直接针对一般域 \(\Afield\)。由 (1)，单值性给出 \(f(0)=0\)。若 \(f(y)\) 不为零，则原来的 \(y\) 也不可能为零，于是函数方程 (1) 至 (4) 表明，所有值 \(f(z)\) 构成的\emph{映射系统} \(\Bfield\) \emph{又形成一个域}。反过来，如果预先规定初始条件 \(f(0)=0\)，那么 (2) 推出函数 \(f(z)\) 的单值性：\emph{单值性要求与初始条件} \(f(0)=0\) \emph{因而是等价的}。由 (4) 可知 \(f(z)\) 不可能恒等为零；由 (3) 还可知 \(f(z)\) 只在 \(z=0\) 时为零。因为若 \(f(y)=0\) 且 \(y\ne0\)，由于 \(\frac{z}{y}\) 也属于 \(\Afield\)，就会推出 \[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\] 这与 (4) 相矛盾，因为它使 \(f(z)\) 恒等为零。因此由 \(f(x)=f(y)\) 得出 \(x=y\)；也就是说，对 \(f(z)\) 的每一个值也对应着一个且仅一个 \(z\) 的值：\emph{\(f(z)\) 是} \(z\) \emph{的可逆单值函数}。由函数方程可见，由反函数实现的映射又是同构的。由于每一个有理运算都由有限次加法、乘法及其逆运算组成，也可以这样说：\emph{同构映射在} \(\Afield\) \emph{与} \(\Bfield\) \emph{的元素之间建立了一个一一关系，使得} \(\Afield\) \emph{中任意有限多个元素之间成立的所有有理关系} \[
F(x,y,\cdots,t)=0
\] \emph{在} \(\Bfield\) \emph{中保持，反之亦然}。

还应指出，对于一个域，\(f(z)\) 已经由函数方程 \NFolio{10}{538}(1) 和 (3)、\(f(z)\) 不恒等为零这一要求以及初始条件 \(f(0)=0\) 所刻画。事实上，(2) 由 (1) 得出，只需把 \(x\) 替换为属于 \(\Afield\) 的元素 \((x-y)\)；然后 (2) 和 \(f(0)=0\) 给出 \(f(z)\) 的单值性。如上所示，再由 (3)，把 \(x\) 替换为属于 \(\Afield\) 的元素 \(\frac{x}{y}\)，可知当 \(y\ne0\) 时 \(f(y)\) 不可能为零，从而得到 (4) 的有效性，同时也得到一一性。如果以整环 \(\Jdom\) 而不是域为基础，则 \(\frac{x}{y}\) 未必属于 \(\Jdom\)，而且不能由 (3) 推出一一性。然而在这里，下述最熟悉的表述已经足够：同构映射是 \(\Jdom\) 与 \(\Jdom'\) 的元素之间的\emph{一一}对应，使得和与积总是分别对应和与积。\srcfn{*)}{关于第 1 段，参见 Dedekind, 前引文, §\,161。}

\medskip
2. 从现在起，为简单起见，取所有实数和复数的域 \(\Cfield\) 代替 \(\Afield\) 为基础。首先要讨论的是 \(f(z)\) 所取的值系统。由 (3) 或 (4) 得出 \(f(1)=1\)，于是由函数方程，对于每个\emph{有理数} \(\alpha\)，\(f(\alpha)=\alpha\)；\emph{因此每个有理数在映射下对应它自身}。由于\emph{代数数} \(\beta\) 满足一个有有理数系数的不可约方程 \(F(\beta,\alpha)=0\)，第 1 节和刚才的观察给出关于 \(f(\beta)\) 的方程 \(F(f(\beta),\alpha)=0\)；\emph{因此每个代数数变为它自身或它的一个共轭}，并且由于一一性，代数数全体又对应于所有代数数的域。为了认识\emph{超越}数的行为，同时分离共轭值，我们取\emph{所有数的一个有理基}\srcfn{**)}{参见我所引的关于整超越数的论文，§\,6。} 为基础，也就是一个由数 \(\vartheta\) 组成的系统 \(\Theta\)，它允许所有数以有理方式------带有理数系数\srcfn{***)}{所谓有理函数，总应理解为其系数也是\emph{有理}数的函数。} --- 表示出来；同时在至少一种良序下，没有任何基元素能由有限多个在它之前的基元素有理地表示出来。这个基的存在性完全像线性基和代数基一样由良序定理得出。令 \(\Cfield\) \NFolio{10}{539}服从一个良序 \(\Omega\)。于是每一个数或者能由有限多个前面的数有理表示，或者与前面的数有理无关。后者形成基 \(\Theta\)，而归纳推理表明确实每个数都能由有限多个 \(\vartheta\) 有理表示。

对每一个基元素 \(\vartheta\)，定义截段域 \(\Kfield(\vartheta)\)：它由在良序中先于 \(\vartheta\) 的那些基元素的所有有理组合组成。第一个基元素的截段域应视为全体有理数的域 \(\Rfield\)。\(\vartheta\) 相对于 \(\Kfield(\vartheta)\) 可表现出两种行为：它可以与 \(\Kfield(\vartheta)\) 代数相关，也可以与它代数无关。由于按第 1 节，\(\Cfield\) 中所有成立的关系在映射域中也成立，反之亦然，所以对应于各个 \(\vartheta\) 的值 \(f(\vartheta)\) 的全体形成映射领域的一个基，并借助 \(\Theta\) 的良序而自身也良序化。特别地，截段域 \(\Kfield(\vartheta)\) 对应于截段域 \(\Kfield(f(\vartheta))\)；而且视 \(\vartheta\) 与 \(\Kfield(\vartheta)\) 代数相关还是代数无关而定，\(f(\vartheta)\) 与 \(\Kfield(f(\vartheta))\) 也同样如此；在相关的情形中，\(\vartheta\) 与 \(f(\vartheta)\) 的不可约方程也相互对应。每次与 \(\Kfield(\vartheta)\) 代数无关的那些值 \(\vartheta\) 的全体------如归纳推理再次表明------形成\emph{所有数的一个代数基}\srcfn{*)}{参见 E. Zermelo, Über ganze transzendente Zahlen, §\,1, Math. Ann. 75 (1914)。}，即一个由数 \(\eta\) 组成的系统 \(\mathsf{H}\)，它允许所有数代数地表示出来，而这些数本身之间不存在代数关系。在映射领域中，与这个代数基 \(\mathsf{H}\) 对应的又是一个代数基 \(\mathsf{Z}\)；由于一一性，它与 \(\mathsf{H}\) 有相同的势，即连续统的势，因为众所周知代数扩张不会增大势。\srcfn{**)}{参见 E. Steinitz: Algebraische Theorie der Körper. Crelles Journal 137 (1910), §\,24。} 然而，一旦知道各个值 \(f(\vartheta)\)，便立即可得所有值系统上的 \(f(z)\)，因为由 \(z=\psi(\vartheta)\) 总是推出 \(f(z)=\psi(f(\vartheta))\)。

\medskip
3. 现在我们证明，上面得到的必要条件实际上也给出了 \(f(z)\) 的构造。与代数基 \(\mathsf{H}\) 一一对应的基 \(\mathsf{Z}\) 按如下方式构造并指定给 \(\mathsf{H}\)。设置第二个良序 \(\Omega'\)，它给出所有数的一个代数基 \(\mathsf{Z}'\)。令 \(\mathsf{Z}\)--其元素为 \(\zeta\)--是 \(\mathsf{Z}'\) 的一个子集，其势与 \(\mathsf{Z}'\) 相同，因而也与 \(\mathsf{H}\) 相同。对 \(\mathsf{H}\) 的每一个元素 \(\eta_i\)，按如下规则指定一个且仅一个具有相同编号的元素 \NFolio{10}{540}\(\zeta_i\)：\(\zeta_i\) 是良序 \(\Omega'\) 下 \(\mathsf{Z}\) 中所有尚未指定给 \(\mathsf{H}\) 中先于 \(\eta_i\) 的任何元素的那些元素中的\emph{第一个}。

现在 \(f(z)\) \emph{定义如下：}
\begin{enumerate}
\item[a)] \emph{对所有有理数} \(\alpha\) \emph{由} \(f(0)=0\), \(f(\alpha)=\alpha\)；
\item[b)] \emph{对代数基} \(\mathsf{H}\) \emph{的所有的量，由} \(f(\eta_i)=\zeta_i\)；
\item[c)] \emph{对有理基} \(\Theta\) \emph{的所有其余的量} \(\vartheta\) --- \emph{它们与截段域} \(\Kfield(\vartheta)\) \emph{代数相关，因而满足一个在} \(\Kfield(\vartheta)\) \emph{中不可约的方程} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\) --- \emph{作为方程} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\) \emph{的零点}；
\item[d)] \emph{对所有其余的值} \(z\)，\emph{这些值按} \(\Theta\) \emph{的定义可表示为} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\)，\emph{由} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\)。\srcfn{*)}{在 (d) 中，(a) 作为特殊情形包含在内。}
\end{enumerate}
为了证明这样定义的 \(f(z)\) 确实满足函数方程 (1) 至 (4)，根据第 1 段，只需证明 (1) 和 (3)，因为 \(\Cfield\) 是一个域，并且 \(f(z)\) 由于 (a) 和 (b) 不能恒等为零，同时还满足初始条件 \(f(0)=0\)。借助有理基 \(\Theta\)，把 \(x,y,x+y\) 表示为 \[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\] 于是证明 \(f(z)\) 满足函数方程 (1)，即 \[
f(x)+f(y)-f(x+y)=0
\] 按 (d) 等同于证明：由 \[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\] 总是推出 \[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\] 其中 \(H_1,H_2\) 表示其变元的\emph{整}有理函数。函数方程 (3) 也导向完全相同形式的条件；因此所有函数方程被满足，等同于下述条件的成立------该条件按第 1 和第 2 段也是必要的：对于\emph{每一个}整有理函数 \(H(\vartheta)\)，\emph{由} \(H(\vartheta)=0\) 总是\emph{也}推出 \(H(f(\vartheta))=0\)；\emph{由} \(H(\vartheta)\ne0\) \emph{也}推出 \(H(f(\vartheta))\ne0\)，后者是由于分母的出现。

这确实成立，可由归纳证明。设例如在 \(H(\vartheta_1\cdots\vartheta_t)\) 中，基量 \(\vartheta_t\) 是 \(\vartheta_1\cdots\vartheta_t\) 之中在良序里最后的一个；\srcfn{**)}{那些关于各 \(\vartheta\) 为\emph{零}次的表达式 \(H(\vartheta)\)，在映射下变为其自身，因此无需进一步研究。} 于是 \(H(\vartheta_1\cdots\vartheta_t)=0\) 可以看作 \(\vartheta_t\) \NFolio{10}{541}相对于截段域 \(\Kfield(\vartheta_t)\) 所满足的一个关系；同样，\(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) 可以看作 \(f(\vartheta_t)\) 相对于 \(\Kfield(f(\vartheta_t))\) 所满足的一个关系。如果并非所有关系 \(H(\vartheta)=0\) 对 \(f(\vartheta)\) 也成立，且反之也成立，那么必定存在第一个基量，比如 \(\vartheta_0\)，对于它，至少有一个相对于 \(\Kfield(\vartheta_0)\) 成立的关系没有在映射域中保持，或者反过来没有保持，而在它之前的截段域 \(\Kfield(\vartheta_0)\) 和 \(\Kfield(f(\vartheta_0))\) 已经是同构的。特别地，由 (a)，\(\Theta\) 的第一个基量的截段域，即全体有理数的域 \(\Rfield\)，与它的映射域同构。现在设 \(H(\vartheta_0)\) 具有形式 \[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\] 其中 \(a_i(\vartheta)\) 是 \(\Kfield(\vartheta_0)\) 中的量。这时有两种可能：

1) \(\vartheta_0\) 与 \(\Kfield(\vartheta_0)\) 代数无关。这时 \(H(\vartheta_0)=0\) 关于 \(\vartheta_0\) 恒等地成立，\srcfn{*)}{因为 \(x,y,\cdots\) 可以用各 \(\vartheta\) 表示，所以这种形式的关系完全可能出现。} 于是对所有系数都有 \(a_i(\vartheta)=0\)，因而由于 \(\Kfield(\vartheta_0)\) 与 \(\Kfield(f(\vartheta_0))\) 的同构，也有 \(a_i(f(\vartheta))=0\)；因此由 \(H(\vartheta_0)=0\) 总是推出 \(H(f(\vartheta_0))=0\)。反过来，设 \(H(f(\vartheta_0))=0\)。由于 \(\vartheta_0\) 与 \(\Kfield(\vartheta_0)\) 代数无关，它属于代数基 \(\mathsf{H}\)，所以由 (b)，\(f(\vartheta_0)\) 属于代数基 \(\mathsf{Z}\)，并且与 \(\Kfield(f(\vartheta_0))\) 代数无关。因此所有 \(a_i(f(\vartheta))\) 都为零，并且由于同构，所有 \(a_i(\vartheta)\) 都为零；由 \(H(f(\vartheta_0))=0\) 推出 \(H(\vartheta_0)=0\)，或者由 \(H(\vartheta_0)\ne0\) 也推出 \(H(f(\vartheta_0))\ne0\)。

2) \(\vartheta_0\) 与 \(\Kfield(\vartheta_0)\) 代数相关。这时 \(H(\vartheta_0)\) 可被相对于 \(\Kfield(\vartheta_0)\) 不可约的方程 \(F(\vartheta_0)\) 整除；也就是说，关于 \(t\) 恒等地有 \[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\] 由于出现的所有系数都属于 \(\Kfield(\vartheta_0)\)，在同构域 \(\Kfield(f(\vartheta_0))\) 中相应的关系也成立：\[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\] 但按 (c)，\(f(\vartheta_0)\) 被选为 \(F(t;f(\vartheta))\) 的零点。因此由 \(H(\vartheta_0)=0\) 推出 \(H(f(\vartheta_0))=0\)。

反过来，若 \(H(f(\vartheta_0))=0\)，那么 \(H(t;a_i(f(\vartheta)))\) 被函数 \(F(t;f(\vartheta))\) 整除；该函数相对于 \(\Kfield(f(\vartheta_0))\) 不可约。这又对同构域 \(\Kfield(\vartheta_0)\) 推出 \(H(t;a_i(\vartheta))\) 被 \(F(t;\vartheta)\) 整除。并且由于 \(F(t;f(\vartheta))\) 是由 \(\vartheta_0\) 的不可约方程通过同构关系得到的，而此关系是一一的，\(F(t;\vartheta)\) 必然表示以 \(\vartheta_0\) 为零点的不可约函数。因此由 \(H(f(\vartheta_0))=0\) 推出 \(H(\vartheta_0)=0\)，或者由 \(H(\vartheta_0)\ne0\) 也推出 \(H(f(\vartheta_0))\ne0\)。

\NFolio{10}{542}因此，从同构的截段域 \(\Kfield(\vartheta_0)\) 和 \(\Kfield(f(\vartheta_0))\) 出发，分别添加 \(\vartheta_0\) 和 \(f(\vartheta_0)\) 后，也得到同构的域；假定这对某个 \(\vartheta_0\) 失败，就会导致矛盾。于是证明了：\emph{由} (a) \emph{至} (d) \emph{定义的函数} \(f(z)\) \emph{确实表示函数方程} (1) \emph{至} (4) \emph{的一个解，并且按第} 2 \emph{节，是最一般的解。}

用于构造 \(f(z)\) 的所有考虑，只用到了所有数的全体 \(\Cfield\) 形成一个\emph{域}这一事实；因此它们适用于每一个抽象定义的域 \(\Afield\)。这里应注意，与有理数域 \(\Rfield\) 相对应的是 \(\Afield\) 的素域，即由 \(\Afield\) 的单位元通过加法、乘法及其逆运算所导出的域。因此，如果在 (a) 至 (d) 中把有理数替换为素域的元素，那么\emph{由此得到的函数} \(f(z)\) \emph{就实现任意抽象定义的域的最一般同构映射}。

\medskip
4. 还需证明，为全体实数和复数的域 \(\Cfield\) 所定义的函数 \(f(z)\) --- 除 \(f(z)=z\) 或 \(\overline z\) 外，已知它们是不连续的------是\emph{极端不连续的}；也就是说，在任意实数或复数 \(z_0\) 的每一个邻域中，都有一些值 \(z\) 使 \(f(z)\) 任意接近任意预先给定的值 \(Z_0\)。如 G. Hamel 在前引文中所证明的，这种极端不连续性属于定义在所有\emph{实}数上的函数方程 (1) 的\emph{实}解 \(\varphi(x)\)。但是，如下列例子所示，它不一定属于定义在复数上的解。Hamel 的论证如下。如果 \(\varphi(x)\) 不同于 \(C\cdot x\)，那么线性基\srcfn{*)}{所有（实）数的线性基由一个（实）数系统给出，它允许所有（实）数以有理系数线性表示，而在任意有限多个基元素之间不存在有理系数的线性关系。} 中至少有两个值，比如 \(x_1\) 和 \(x_2\)，使得 \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\)。于是两个方程 \[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\] 在实数 \(\alpha,\beta\) 中有解；因而 \(a\) 和 \(b\) 可以由\emph{有理}数 \(\alpha,\beta\) 任意逼近；而由于 \(\alpha,\beta\) 是\emph{有理}数，\(\alpha\varphi(x_1)+\beta\varphi(x_2)\) 确实表示 \(\varphi(\alpha x_1+\beta x_2)\)。这个推理对复值系统失效。事实上，在复数域中也可以给出 \NFolio{10}{543}(1) 的一些解，它们不连续但并非极端不连续；例如 \[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x));
\] 其中 \(\varphi(x)\) 表示一个在实数域中极端不连续的实解；或者更简单地，\(\varphi(z)=\varphi(x)\)。在两种情形中，\(\varphi(z)\) 的实部都是极端不连续的，而虚部由实部共同决定。

如果引入秩的概念，这种行为，同时也是函数 \(f(z)\) 的行为，就会完全清楚。令 \(z=x+iy\)，\(\varphi(z)=X+iY\)，并按照不存在、存在一个、两个或三个线性无关关系 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] 分别称 \(\varphi(z)\) 的秩为四、三、二或一；这里 \(c\) 当然是实数。

1) 设 \(\varphi(z)\) 的\emph{秩为四}。那么线性基中至少存在四个值，例如 \(z_1,z_2,z_3,z_4\)，使得行列式 \[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\] 不为零。因此方程 \[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\] 在实数 \(\alpha,\cdots,\delta\) 中有解，并且 \(a,b,A,B\) 可以由\emph{有理}数 \(\alpha,\beta,\gamma,\delta\) 任意逼近。此外有 \[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\] 因此，一般地说，解 \(\varphi(z)\) 在复数域中也是极端不连续的；\(z_0=a+ib\) 邻域中 \(\varphi(z)\) 的\emph{不连续值} \emph{形成一个二维线性流形}。

2) 设 \(\varphi(z)\) 的\emph{秩为三}。那么线性基中至少存在三个值系统，例如 \(z_1,z_2,z_3\)，使得上述行列式的秩为三。满足关系 \[
c_1a+c_2b+c_3A+c_4B=0
\] 的那些值 \(a,b,A,B\)，且只有这些值，能够被任意逼近；\emph{不连续值}形成一个由 \(z_0=a+ib\) \NFolio{10}{544}确定的\emph{一维线性流形}。如所给例子所示，这种情形确实可能发生。

3) 设 \(\varphi(z)\) 的\emph{秩为二}。由于总可以选择两个复数 \(z_1,z_2\)，使得 \(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\)，各关系具有形式 \[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\] 由此得到的 \[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\] 却正是复数范围内函数方程 (1) 的最一般\emph{连续}解。

4) 设 \(\varphi(z)\) 的\emph{秩为一}。这种情形在复数范围内不可能发生；在\emph{实}数范围内，它意味着\emph{连续}解 \(\varphi(x)=C\cdot x\)。

现在我们证明，对所有实数和复数定义的\emph{函数方程} (1) \emph{至} (4) \emph{的解} \(f(z)\) \emph{的秩只能为二或四}。这里秩二只给出两个\emph{连续}函数 \(f(z)=z\) 或 \(\overline z\)，这是由特殊化 \(f(1)=1\) 和 \(f(i)=\pm i\) 结合 3) 看出的。由于秩一已经在上面被排除，还需排除秩三。因此我们假设至少存在一个关系 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] 使得 \(f(z)\) 的秩为三，或者可能更低，并证明在这个假设下总是后一种情形发生。如特殊化 \(f(1)=1\)；\(f(i)=\pm i\) 再次表明，关系变为 \[
c_3(X-x)+c_4(Y\mp y)=0,
\] 其中 \(c_3\) 和 \(c_4\) 不同时为零。先设例如 \(c_4=0\)。关系 \((X-x)=0\) 却意味着纯虚的 \(z\) 也对应纯虚的 \(f(z)\)。因此对每个实的 \(\mathfrak{y}\)，有 \(f(i\mathfrak{y})=i\cdot\Yreal\)，其中 \(\Yreal\) 仍为实数。但由此，因为 \[
f(i\mathfrak{y})=\pm i f(\mathfrak{y})\quad\text{从而也有}\quad f(\mathfrak{y})=\pm\Yreal;
\] 所以每个实的 \(z\) 也对应一个实的 \(f(z)\)；并且由于 \((X-x)\)，所有实值都变为自身。因此只有 \(f(z)=z\) 或 \(\overline z\)，也就是实际上秩为二。当 \(c_3=0\), \(c_4\ne0\) 时，可完全类似地推出。

现在设 \(c_3\) 和 \(c_4\) 都不为零，于是关系可以写成形式 \[
(Y\mp y)=c\cdot(X-x)
\] \NFolio{10}{545}其中 \(c\) 是\emph{实的}、非零且有限的。这意味着当 \(y=\pm cx\) 时，也有 \(Y=c\cdot X\)。因此，考虑到函数方程，对每个实数 \(\mathfrak{x}\) 有 \[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\] 其中 \(\Xreal\) 仍为实数。但这里按照第 1 段，与 \(f(\mathfrak{x})\) 相乘的那个因子不可能恒等为零，作除法得到 \[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\] 其中 \(\sigma\) 和 \(\tau\) 为实数，并且与 \(\mathfrak{x}\) 和 \(\Xreal\) 无关。特别地，对 \(\mathfrak{x}=1\) 也有一个实的 \(\mathfrak{X}_0\) 与之相属，而条件 \(1=\mathfrak{X}_0(\sigma+i\tau)\) 表明必然 \(\tau=0\)，于是 \(f(\mathfrak{x})=\sigma\cdot\Xreal\)。因此每个实的 \(z\) 也对应一个实的 \(f(z)\)；等价地，由 \(y=0\) 必然推出 \(Y=0\)。于是对于\emph{实的} \(z\)，线性关系变为 \(X-x=0\)；\srcfn{*)}{这里使用了 \(c\ne0\) 这一事实，因而 \(c_3\) 和 \(c_4\) 都不为零，而前面只用了 \(c_4\ne0\)；所以必须预先处理这两个数中有一个为零的情形。} 每个实值对应它自身；只有 \(f(z)=z\) 或 \(\overline z\)，所以实际上秩为二。由此在所有情形中排除了秩三。但是，正如前几节的研究所表明的，不连续解确实存在，而这些解因而秩必然为四；故由 1) 得到定理：\emph{“函数方程 (1) 至 (4) 的所有解} \(f(z)\)，\emph{除连续解} \(f(z)=z\) \emph{或} \(\overline z\) \emph{之外，在实数和复数范围内都是极端不连续的。”}\srcfn{**)}{Lebesgue 在前引文中证明，\(f(z)\) 的实部和虚部都是 \(x\) 与 \(y\) 的不可测函数；如第 4 段开头的例子 \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\) 所示，由此还不能推出在复数范围内的极端不连续性。}

\medskip
Erlangen，1915 年 10 月 30 日。

\PaperStart{11}{1918}{具有给定群的方程}\NFolio{11}{221}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 11. 具有给定群的方程}\par
\vspace{0.75em}
作者\par
\vspace{0.75em}
埃米·诺特（哥廷根）\par
\vspace{1.5em}
Math. Ann. 78 (1918)，第 221--229 页
\end{center}

\vspace{4em}

构造具有给定群的方程这一问题，可以从两个方向来处理；可简要称为“无理的”、即刻画根的方向，和“有理的”、即刻画系数的方向。

在“无理的”方向中，即以函数论和算术方式工作的方向中，有 Kronecker 定理：有理数域上的所有 Abel 域都是分圆域；以及关于二次数域的相对 Abel 域的相应定理。这些定理一方面给出所有 Abel 群相对于这些特殊有理性领域的可实现性；另一方面，它们给出方程的\emph{全体}，并同时对由这些方程定义的数域的结构给出更深的洞察。但是每一个单独的定理都限于一个特殊的有理性领域；每一个新的有理性领域都要求完全重新处理。

“有理的”、代数地工作的方向，则以 \protect\Example{43}Hilbert 的不可约性定理为基础；按该定理，在系数表示中可以限于参数表示。例如，关于任意有理性领域，存在任意多的具有交错群的方程，就属于这里。当然，在这里缺少上面所说的关于由方程定义的域的结构的洞察；不过这个“有理”方向的优点在于：群的可实现性是\emph{同时对所有有理性领域}证明的，虽然迄今已知的参数表示一般并不给出方程的全体。\srcfn{*)}{对于\emph{可解}方程，系数的参数表示可以由根的参数表示取代。最近 F. Mertens 对某些 8 次群给出了最一般的根表示：“Gleichungen 8ten Grades mit Quaternionengruppen”, Sitzb. d. Ak. d. Wiss., Wien, 第 IIa 部, 第 125 卷, 第 735 页。据我从这篇札记中得知，G. Bucht 已经更早给出了三次、四次方程以及具有上述群的八次方程的总能构造的正规形的最一般根表达式：“Über einige algebraische Körper achten Grades”, Arkiv for Math., Astron. och Physik, 第 6 卷, 第 30 号. [校样时补记。]}

以下是对“有理”方向的一个贡献：我们给出\emph{充分条件}，使得\emph{存在参数表示，它们在任意有理性领域下给出具有给定群的方程的\emph{全体}}。这些条件是：属于该群的不变量域，即 \protect\Example{52}\NFolio{11}{222}Lagrange 属领域，可以由该领域的\emph{独立}函数有理地表示，也就是说它具有一个“最小基”；换言之，它同构于 $n$ 个不定元的所有有理函数的域。如在 §\,2 中还要说明的，这一点例如对三次和四次方程中出现的所有群都成立。关于这些三次和四次方程的实际构造和更详细讨论，可见 F. Seidelmann 的学位论文\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.}；它的摘录紧接在本通报之后。

Lagrange 属领域的最小基问题，正如在论文“Körper und Systeme rationaler Funktionen”（Math. Ann. 76）中已经提到的，是 E. Fischer 在同我的谈话中独立于这里阐述的联系而提出的，并给了本研究以推动。\srcfn{**)}{参见预先通报“Rationale Funktionenkörper”的第 2 部分，Jahresb. d. d. Math. Vereinig., 第 22 卷, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 1.\\[0.75em]
\textbf{参数表示的充分条件。}
\end{center}\nopagebreak[4]

1. 把具有给定群的方程的构造化归为参数表示的可能性，来自 Hilbert 的不可约性定理；它说如下。设方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\]--其中 $F_i(\lambda_1\cdots\lambda_r)$ 是独立参数 $\lambda_1\cdots\lambda_r$ 的有理函数，系数在一个数域\srcfn{***)}{也可以用一般的有理性领域代替这个数域。} $\Omega$ 中------关于由 $\lambda_1\cdots\lambda_r$ 的所有以 $\Omega$ 中的数为系数的有理函数组成的域 $\Omega(\lambda_1\cdots\lambda_r)$ 具有群 $\Gamma$；那么，可以把参数 $\lambda$ \NFolio{11}{223}以任意多种方式代为有理数，使得所得数值方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\] 关于 $\Omega$ 正好具有群 $\Gamma$。这样的 $g(x)$ 将更精确地记作 $g_\Gamma$。

现在的问题是：是否能\emph{给出}一个\emph{这样的参数表示} (1)，\emph{使得当 $\lambda_1\cdots\lambda_r$ 遍历 $\Omega$ 中所有的量时，所得数值方程} (2) \emph{遍历所有 $g_\Gamma$ 的\emph{全体}}--但排除 $\Omega$ 中那些导致群约减的量。\srcfn{*)}{这里还应把 $g(x)=0$ 出现重根的情形也计算在内。} 换句话说，非线性方程组：\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\] 应当对于每一个对应于一个 $g_\Gamma$ 的值系 $a_1\cdots a_n$ 都有解，而且解是 $\Omega$ 中的量 $\lambda_1\cdots\lambda_r$。由于方程组 (3) 是非线性的，在要求通过\emph{一个}参数表示得到 $g_\Gamma$ 的\emph{全体}时，从一开始就必须加以限制。因为对于这样的非线性方程组，总可能出现奇异的、满足某个代数关系 $H(a_1\cdots a_n)=0$ 的值系 $a_1\cdots a_n$，对于它们\emph{没有}解存在；\srcfn{**)}{这一点不久将在一篇关于“非线性方程组的择一性”的论文中一般地加以阐明。} 于是参数表示 (1) 失效，而需要一个补充表示。不过在当前情形下，如将要说明的，$a_1\cdots a_n$ 的这些奇异值可以简单地刻画。

2. 为了得到这样的参数表示，我们进一步要求：当把根看作不定元时，各 $\lambda_i$ \emph{恒等地是属于该群的自然无理量}。这意思如下。若在 (1) 中，把参数 $\lambda_1\cdots\lambda_r$ 替换为适当选择的、不定元 $x_1\cdots x_n$ 的以 $\Omega$ 中的数为系数的\emph{有理}函数 $\varphi_1(x)\cdots\varphi_r(x)$，那么 (1) 应由此变为 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\]--其中 $\sigma_1(x)\ldots\sigma_n(x)$ 是 $x_1\ldots x_n$ 的初等对称函数--；并且 $h(x)$ 关于由 $\Omega(\lambda_1\ldots\lambda_r)$ 这样产生的有理性领域 $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ 应具有群 $\Gamma$。由于参数独立，$\varphi_1(x)\ldots\varphi_r(x)$ 也应是代数无关的函数。

为了使这一要求精确化，必须阐明 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 与群 $\Gamma$ 的联系。为此我们先确定最一般的有理性领域 $K$，使得关于它 $h(x)$ 成为 $h_\Gamma$。令 $\mathfrak L_\Gamma$ 表示由 $x_1\ldots x_n$ 的所有允许 $\Gamma$ 的有理数系数的有理函数组成的域------也称为属于 $\Gamma$ 的“Lagrange \NFolio{11}{224}属领域”，或 $\Gamma$ 的不变量域--；令 $\Omega(\mathfrak L_\Gamma)$ 表示通过把 $\mathfrak L_\Gamma$ 添加到 $\Omega$ 而产生的相应的域。于是 $\mathfrak L_\Gamma$ 是由 $x_1\ldots x_n$ 的所有有理数系数的有理函数组成的域 $\mathfrak R(x_1\ldots x_n)$ 的一个因子。这样，按群的定义，最一般的领域 $K$ 由\emph{任一包含 $\mathfrak L_\Gamma$ 作为因子、并且与 $\mathfrak R(x_1\ldots x_n)$ 的交正好是 $\mathfrak L_\Gamma$ 的域}给出。相应地，对于每个包含 $\Omega$ 的领域 $K$，它与 $\Omega(x_1\ldots x_n)$ 的交由 $\Omega(\mathfrak L_\Gamma)$ 给出。特别地，由于按我们的要求 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 成为一个领域 $K$，$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 与 $\Omega(x_1\ldots x_n)$ 的交由 $\Omega(\mathfrak L_\Gamma)$ 给出；另一方面，由于 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 是 $\Omega(x_1\ldots x_n)$ 的一个因子，$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 就正好等于 $\Omega(\mathfrak L_\Gamma)$。因此这个要求说的是，\emph{Lagrange 属领域 $\Omega(\mathfrak L_\Gamma)$ 应通过把代数无关的函数 $\varphi_1(x)\ldots\varphi_r(x)$ 添加到 $\Omega$ 而产生}；这时必须有 $r=n$，因为 $\mathfrak L_\Gamma$ 含有 $n$ 个代数无关的初等函数，另一方面，不可能有多于 $n$ 个函数代数无关。我们还将说，$\varphi_1(x)\ldots\varphi_n(x)$ 应构成 $\Omega(\mathfrak L_\Gamma)$ 的一个\emph{最小基}；或者也说，$\mathfrak L_\Gamma$ 具有一个系数在 $\Omega$ 中的最小基。

3. 现在关键的是，整个考察可以反过来，并且确实由此导向所求参数表示的充分条件\srcfn{*)}{第 2 中的要求相对于第 1 已经扩大，因此这些条件不必是必要条件。}。于是我们假定，$\varphi_1(x)\ldots\varphi_n(x)$ 是 $\Omega(\mathfrak L_\Gamma)$ 的一个最小基；并且设 $\Omega$ 是包含 $\varphi_1(x)\ldots\varphi_n(x)$ 的系数的最小的域；这时 $\Omega$ 必然是一个代数数域，特别地可以是所有有理数的域 $\mathfrak R$。因为 $\sigma_1(x),\ldots,\sigma_n(x)$ 属于 $\Omega(\mathfrak L_\Gamma)$，所以存在关于 $x_1\ldots x_n$ 的恒等式------其中 $F_i$ 表示其变元的有理函数--：\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\] 而反过来，$\varphi_1(x)\ldots\varphi_n(x)$，因而还有 $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$，通过关于 $\Omega(\sigma_1(x)\ldots\sigma_n(x))$ 不可约的方程：\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\] 代数地依赖于 $\sigma_1(x)\ldots\sigma_n(x)$，这个方程仍是关于 $x$ 的恒等式。

由 (5)，这个恒等式 (6) 变为 \[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\] 由于 $\varphi_1(x)\ldots\varphi_n(x)$ 的代数无关性，(7) 不仅关于 $x$ 恒等成立，而且关于 $\varphi_i$ 也恒等成立；也就是说，关于独立的\emph{参数} $\lambda$ 恒等成立：\[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\] \NFolio{11}{225}由恒等式 (8) 可推出，方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\] \emph{关于} $\Omega(\lambda_1\ldots\lambda_n)$ \emph{具有群} $\Gamma$。因为这个恒等式表明，有理已知的 $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ 是一个属于 $\Gamma$ 的根的函数；但是不可能还有属于 $\Gamma$ 的某个子群的函数是有理已知的，这可由代入 $\lambda_i=\varphi_i(x)$ 看出；而在同一代入之下，$\lambda$ 也不同于其所有共轭。此外，如果 $\Omega^*$ 是任一包含 $\Omega$ 的数域，则 $f(x)$ \emph{具有群} $\Gamma$ \emph{，关于} $\Omega^*(\lambda_1\ldots\lambda_n)$；因为按 2.，在代入 $\lambda_i=\varphi_i(x)$ 时，即使添加 $\Omega^*$，群也不会约减。

现在还要证明，在 1. 中修正过的意义下，$f(x)$ 确实遍历所有 $g_\Gamma$ 的\emph{全体}。为此注意到，由 (5) 可知，$F_i(\lambda)$ 是其变元 $\lambda$ 的代数无关的函数。因此方程组 \[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\] 对于任意值系 $a_1\ldots a_n$ 都有解，除了还要指出的那些奇异值系之外。而对于每个关于 $\Omega^*$ 对应于一个 $g_\Gamma$ 的值系 $a_1\ldots a_n$，相应的 $\lambda_i$，作为属于群的自然无理量\srcfn{*)}{亦参见下文。}，成为 \emph{$\Omega^*$ 中的量}。因此如果 $\lambda_1\ldots\lambda_n$ 遍历所有值系，那么 $g(x)$（在修正的意义下）遍历所有方程的全体；其中却包含了那些有 \emph{$\Omega^*$ 中的值}与之对应的 $g_\Gamma$ 的\emph{全体}。反过来，由于按 Hilbert 的不可约性定理，$\Omega^*$ 中的值 $\lambda$ “一般地”也对应于方程 $g_\Gamma$，所以在 1. 中修正过的意义下，确实\emph{由参数表示} (9) \emph{得到关于 $\Omega^*$ 的所有 $g_\Gamma$ 的全体}。

现在还要确定使参数表示失效的奇异值系。设最小基中的函数分为分子和分母，写成 \[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\] 把它代入恒等式 (5)，设这些恒等式在不约去因子的情况下变为 \[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{或}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\] 于是所有 $H_k(x)$ 的乘积可被所有分母 \NFolio{11}{226}$\chi_i(x)$ 的乘积整除。对于所有根系 $\alpha_1\ldots\alpha_n$，若 \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\] 并因而没有分母 $\chi_i(\alpha)$ 消失，则可以在 (11) 中除以 $H_k(\alpha)$，得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\] 这里因为分母不为零，$\varphi_i(\alpha)$ 取\emph{有限}值；对于方程 $g_\Gamma$，它们成为 $\Omega^*$ 中的量。一旦 $\alpha_1\ldots\alpha_n$ 被确定为使 $a_k=(-1)^k\sigma_k(\alpha)$，(12) 就表示 (10) 的解系。\srcfn{*)}{由此，方程的求解被化归为由独立函数组成的系统的求解：\[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\].}

因此，只有那些满足 \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\] 的系数系 $a_k=(-1)^k\sigma_k(\alpha)$ 才可能成为\emph{奇异的}；对于它们，(11) 不是变为所说的表示，而是变为 $0=0$。于是需要特别研究，在这样定义的奇异的 $a_1\ldots a_n$ 中，是否也有对应于方程 $g_\Gamma$ 的，以及对于哪些数域有这种情形。\srcfn{**)}{例如，如 F. Seidelmann 在前引文中所证明的，这样的方程------对应于奇异值系------只在三次和四次方程的\emph{交错}群中出现，并且只对包含三次单位根域的数域 $\Omega^*$ 出现。每一种情况下都可以给出一个简单的补充表示。} 总结起来得到

\textbf{定理。} \emph{如果属于群 $\Gamma$ 的 Lagrange 属领域具有一个系数在 $\Omega$ 中的最小基，\srcfn{***)}{由\emph{一个}最小基的存在立刻推出任意多最小基的存在；它们可由原来的最小基通过可逆的有理变换得到。} 那么对于每个包含 $\Omega$ 的数域 $\Omega^*$，相对于 $\Omega^*$ 的具有给定群 $\Gamma$ 的方程的\emph{全体}，可以通过参数表示 (9) 有理地构造出来；至多例外的是那些相对于该参数表示为奇异的方程，它们可以另行给出。参数必须遍历 $\Omega^*$ 中所有不导致群约减的值。如果最小基的系数领域 $\Omega$ 等于所有有理数的域 $\mathfrak R$，则这种构造对每个数域都是可能的。}

此外，由 Hilbert 的不可约性定理，参数流形在排除 $\Omega^*$ 中那些导致群约减的值之后并不降低。因此还得到：\emph{由最小基的存在可知，相对于 $\Omega^*$ \NFolio{11}{227}的具有群 $\Gamma$ 的方程的流形，等于无 Affekt 方程的流形；流形并不因 Affekt 而降低。}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 2.\\[0.75em]
\textbf{对特殊方程的应用。}
\end{center}\nopagebreak[4]

现在我们证明，对三次和四次方程中出现的所有群，最小基都存在；为此我们首先完全一般地说明，对 $n$ 次方程，问题可以化归为含 $n-2$ 个不定元的问题。第一个化归对应于去掉次高项的线性 Tschirnhaus 变换。我们取第一个基函数 $\varphi_1(x)=\sigma_1(x)$，并进一步注意到，$\mathfrak L_\Gamma$ 可以由 $x_1\ldots x_n$ 的所有允许 $\Gamma$ 的\emph{齐次}型有理地导出。设 $p(x_1\ldots x_n)$ 是这样的一个型；那么 \[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\] 因为允许 $\Gamma$，也属于 $\mathfrak L_\Gamma$，并且还有：\[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x)
\] 或者 \[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x)
\] 其中 $p_1(x)$ 属于 $\mathfrak L_\Gamma$；而且它的维数低于 $p(x)$。继续这一过程可知，$\mathfrak L_\Gamma$ 中的所有齐次型------从而 $\mathfrak L_\Gamma$ 中的所有有理函数------都能由 $\varphi_1(x)=\sigma_1(x)$ 以及齐次型 \[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\] 有理地表示。但在这些组合 $y_i$ 之间存在线性关系 $\sum y_i=0$；\emph{所以 $q(x)$ 只依赖于 $(n-1)$ 个变元。}

第二个化归基于这样一个事实：$q(x)$ 是其变元的\emph{齐次}型。我们取第二个基函数 \[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)};\quad \text{其中 }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i);\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\] 于是 $\varphi_2(x)$ 是 $(n-1)$ 个变元的一次齐次分式函数，这些变元就是满足 \NFolio{11}{228}$\sum y_i=0$ 的 $y_i$。借助 $\varphi_2(x)$，所有 $q(x)$ 都能由同样属于 $\mathfrak L_\Gamma$ 的函数 \[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\] 有理地表示，其中 $\lambda$ 表示 $q(x)$ 的次数。于是 $r(x)$ 成为零次齐次的，因而只依赖于 $(n-2)$ 个\emph{变元}，即满足 $\sum y_i=0$ 的比值 $y_1:y_2:\cdots:y_n$。因此 $\mathfrak L_\Gamma$ 可以由 $
\varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
$ 以及 \emph{$\mathfrak L_\Gamma$ 中所有依赖于这 $(n-2)$ 个变元的函数 $r(x)$ 的域}有理地表示，\srcfn{*)}{对于没有第二项的 $n$ 次方程 \[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0
\] 这个第二化归对应于在 $a_2\neq0$, $a_3\neq0$ 时总能进行的代换 $y=\frac{x\cdot a_2}{a_3}$ 通过这个代换，$f(x)$ 在差一个因子的意义下变为 \[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\] 也就是说，变为只含有 $n-2$ 个参数的方程：\[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\]} 这就完成了所要求的化归。

对于三次和四次方程，这特别给出了分别化归为一个或两个自变量的函数域。对于这些域，由 Lüroth 和 Castelnuovo 的定理，总存在最小基。\srcfn{**)}{J. Lüroth: “Beweis eines Satzes über rationale Kurven”, Math. Ann. 9 (1875); G. Castelnuovo: “Sulla razionalità delle involuzioni piane”, Math. Ann. 44 (1893). 对于超过两个不定元的域，最小基不一定存在，这由 F. Enriques 通过一个反例说明，Rend. Acc. Linc., 第 21 卷, 1912 年 1 月 21 日.} 在\emph{一个}不定元的情形中，最小基可以由\emph{有理}运算导出，因此特别对于 $\mathfrak L_\Gamma$ 只含有\emph{有理数系数}。对于两个不定元，按 Castelnuovo，基仍可能具有代数数域 $\Omega$ 中的系数；实际研究（参见 F. Seidelmann, 前引文）表明，在这里每个 $\mathfrak L_\Gamma$ 也都得到一个有理系数基。几乎无需计算就能从下列事实看出这一点：对于四元群，可以选择这样一个有理系数基，即 \[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\] 其中 \[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\] 并且交错群转化为三个基函数 $\varphi_2,\varphi_3,\varphi_4$ \NFolio{11}{229}的循环群，而每个八阶群转化为这几个函数中某两个的对称群，由此产生向三次和二次方程的群的化归。至于循环群，一个有理系数基已由 Abel 所知，虽然没有以这种形式表述。\srcfn{*)}{参见 Weber, Algebra（小版），§\,93，公式 (12)。} 因而已经证明：\emph{具有给定群的三次和四次方程的全体------至多例外的是那些相对于参数表示为奇异的方程------可以对任意有理性领域通过参数表示有理地构造；它们的流形等于无 Affekt 方程的流形。}

实际研究表明（参见 F. Seidelmann, 前引文），只有在有理性领域包含三次单位根域时，对于交错群才需要补充表示；而在所有其他情形下，参数表示直接给出全部方程。

还应指出，所有 \emph{Abel 群}的最小基都是已知的。\srcfn{**)}{E. Fischer: “Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen”, Gött. Nachr. 1915, 以及 “Zur Theorie der endlichen Abelschen Gruppen”, Math. Ann. 77 (1915).} 不过在这里，它是系数取自由群的特征标导出的分圆域的基。因此，在这种情形下，对于构造具有给定群的方程不能得到新的结果。

Göttingen，1916 年 7 月。

\PaperStart{12}{1918}{任意微分表达式的不变量}\Example{10}\NFolio{12}{37}
\setcounter{footnote}{0}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries 12. 任意微分表达式的不变量}\par
\vspace{0.8em}
作者\par
\vspace{0.8em}
\textbf{埃米·诺特}（哥廷根）\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918，第 37--44 页
\end{center}

\vspace{3em}
\begin{center}
由 F. Klein 在 1918 年 1 月 25 日的会议上提交。
\end{center}

我把一个微分表达式理解为函数 \(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\)，它依赖于 \(n\) 个变量 \(x_1\ldots x_n\) 以及它们的微分 \(dx_1\ldots dx_n\)，并假定它在这两个各含 \(n\) 个自变量的系统中解析，但不必是实的。现在我取变量的所有解析变换所成的群为基础；与它相应的是微分的所有线性变换所成的群：\srcnumdisplay{(1)}{x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
} 借此 \(f(x,dx)\) 应过渡为 \(g(y,dy)\)。所谓 \(f(x,dx)\) 的一个\emph{不变量}，我理解为相对于这个群、并且相对于由此在高阶微分 \(d^2x,d\delta x\ldots\) 以及 \(f(x,dx)\) 的导数上诱导出的群而言的不变量；也就是这样一个（解析）函数 \(J\)：对于\emph{任意的} \(f\)，并借助 (1)，在变量和所有出现的微分中恒等地有 \[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\] \srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\) 在全文中作为下式的缩写使用：\[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\] 其中指标表示从 \(1\) 到 \(n\) 的任意数。} 完全同样地，可以定义一个微分表达式联合系统的不变量。特别地，如果这样一个不变量只含一阶微分 \(dx,\delta x\)，且只含关于这些微分的导数，而不含关于变量的导数，那么变量在函数中以及在微分的线性变换中的出现就不予考虑；这些特殊不变量就成为相对于微分 \NFolio{12}{38}\(dx,\delta x\) 的所有具有未定系数的线性变换所成的群的不变量，并称为该联合系统的\emph{射影}不变量。

对于二次齐次微分形式，Christoffel（Crelle 70）和 Ricci（Math. Annalen 54）已经建立了这样一个不变构成的系统，使所有不变量都成为这个联合系统的射影不变量；从而关于不变量全体以及关于等价性的问题，都化归为线性不变量理论的问题。这就是我想称作“约化定理”的东西。完备系统由可数无穷多个型组成；但是对于任意有限阶 \(\varrho\) 的不变量，即那些不含关于变量的高于 \(\varrho\) 阶导数的不变量，它只由有限多个型组成。

以下我证明\emph{“约化定理”对于任意微分表达式成立}；这里同样涉及一个由可数无穷多个不变构成组成的完备系统，但对于每一个有限阶只涉及有限多个构成。不过，Christoffel 和 Ricci 是把不变量的生成以及约化定理的证明建立在难以总览的消去之上，而我则直接通过不变微分和变分过程来生成不变量；后一种过程可以简单地看成关于其他参数的微分过程。这些不变微分过程的算法，继 Lagrange（Mécanique analytique，第二部，第四节）之后，由 Riemann（《全集》XXII）和 Lipschitz（Crelle 70, 72）为二次微分形式发展出来，不过他们并未推进到约化定理。证明约化定理的辅助工具由 Riemann 为二次型引入的“正规坐标”（《全集》XIII）提供；这些坐标把从一点发出的、属于相应变分问题的极值线变为直线，但它们只对齐次微分表达式--\(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{容易看出 \(\varPhi(\varkappa)=\varkappa^c\)，其中 \(c\) 表示任意实量或复量。}--存在。\NFolio{12}{39}然而，非齐次情形可以化归到这一情形。

\begin{center}
\textbf{I. 不变量的生成。}
\end{center}

\(f(x,dx)\) 的一个通常不终止的射影不变量序列由极式给出。由于微分变换的线性性，由 \(f(x,dx)=g(y,dy)\) 还可推出 \(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\)；于是按 \(\lambda\) 展开，便得到表征不变性的关系：\srcnumdisplay{(2)}{\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma.\\
\vdots
\end{gathered}
}

每一个极式，通过应用一个变分过程 \(\bdelta\)，产生一个非终止的一般不变量序列：\srcnumdisplay{(3)}{\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma.\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
} 借助 (1)，关系 (2) 和 (3) 可以读出 \(f(x,dx)\) 的导数的变换律；不过下文并不需要这一点。由不变量 (3)，现在可以通过线性组合得到“第 \(\varrho\) 次变分的正规形式”；在 \(\varrho=1\) 时它见于 Lagrange，在 \(\varrho=2\) 时见于 Riemann。它的特征在于阶数为 \((\varrho+1)\) 的混合微分 \(d^\varrho\delta\), \(d^{\varrho-1}\delta^2\ldots\) 被消去。得到：\srcnumdisplay{(4)}{\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho}.\\
\vdots
\end{gathered}
}

由不变量 (4)，通过推广 Riemann 的一个设法，现在可以得到只含一阶微分的不变量；这样的不变量称为“基本函数”。确切地说，如果在 \(\varOmega_1\) \NFolio{12}{40}中把微分替换为微商，那么 \(\varOmega_1=0\)（关于 \(\delta x\) 恒等）就正好给出属于 $
f\!\left(\frac{dx}{dt}\right)
$ 的变分问题的 Lagrange 方程。现在我加上这样一个不变条件：方向 \((d+\lambda\delta)\) 满足这些 Lagrange 方程：\srcnumdisplay{(5)}{\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\text{关于 }\bdelta x\text{ 恒等}),
\end{gathered}
} 由此，通过代入 \(\bdelta=d+\lambda\delta\)，对于\emph{齐次的} \(f(dx)\) 还得到 \srcnumdisplay{(6)}{(d+\lambda\delta)f(dx+\lambda\delta x)=0,
} 但一阶齐次的情形除外。在后一种情形中，(6) 必须作为新的条件添加，因为此时方程组 (5) 只表示 \((n-1)\) 个独立条件。如果在 (5)，相应地在 (5) 和 (6) 中，把 \(\lambda\) 的零次、一次和二次幂的系数置零，就得到三个不变方程组 \(\varphi=0\)、\(\psi=0\)、\(\chi=0\)（关于 \(\bdelta x\) 恒等），借此 \(d^2x,d\delta x,\delta^2x\) 可用一阶微分表示。进一步的不变方程组 \srcnumdisplay{(7)}{\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
} 于是恰好足以把所有高阶微分表示为一阶微分。\srcfn{1)}{只有线性型 \(\sum A_i\,dx_i\) 需要特殊处理，因为这里方程组 (5) 不含二阶微分。} 因此，函数 (4) 与不变方程组 (7) 结合，导出只含一阶微分的基本函数 \([\varOmega_\varrho]\)；而且 \([\varOmega_1]\) 恒等为零。

同样，从一个基本函数 \(h\) 的微分 \(\delta h(dx,\delta x)\) 出发，可借助 (7) 再得到一个基本函数，称为 \(h\) 的“协变导数” \([h^{(1)}]\)；一般地，令 \([h^{(\sigma)}]\) 表示 \([h^{(\sigma-1)}]\) 的协变导数。这两个过程于是导出一个双重无穷的基本函数序列：\srcnumdisplay{(8)}{\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

\NFolio{12}{41}还可看出，把高阶微分用一阶微分表示的那些方程的左端，与一阶微分同步，即经历同样的线性变换。因此，如果不把高阶微分本身，而把这些左端 \(p,q,r\ldots\) 作为不变量的自变量引入，那么撇开导数不论，它只依赖于彼此同步的量。上面所指出的函数 (8) 的形成，不过是归结为引入这些新量；每一个不变量由此过渡为若干不变量之和，而从这个和中取出恰好含有 \(dx,\delta x\)、但不含 \(p,q,r\ldots\) 的那一个。

下面将证明，在齐次性假设 $f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$ 下，\emph{基本函数} (8) \emph{穷尽所寻求的完备系统}。

\begin{center}
\textbf{II. 正规坐标、等价性与约化定理。}
\end{center}

我通过积分属于 \(f\!\left(\frac{dx}{dt}\right)\) 的变分问题而达到正规坐标：\srcnumdisplay{(9)}{\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\text{关于 }\delta x\text{ 恒等}),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{作为推论或附加条件}).
\end{gathered}
} 由于假设 \(f(dx)\) 齐次，这个方程组在参数代换 \(t=\varkappa\cdot\tau\) 下变为自身。因此，如果借助 (9) 把 \(\frac{d^\varrho x_i}{dt^\varrho}\) 表示为一阶导数的函数 \(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\)，那么 \(\varphi_\varrho^{(i)}\) 是 \(\varrho\) 阶齐次的：\srcnumdisplay{(10)}{\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
} 如果在积分 (9) 时，规定 \(t=t_0\) 时的初值 $
x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
$ 并置 \srcnumdisplay{(11)}{u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
} 这里由于 \(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\)，参数 \NFolio{12}{42}\((t-t_0)\) 与“极值线的长度”成比例，那么按 \((t-t_0)\) 的幂展开，依 (10) 得 \srcnumdisplay{(12)}{x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
} 这个展开可看成变量变换 \(x_i=x_i(u)\)，其中 \(u\) 正是 Riemann 正规坐标。于是由 (11) 和 (12)，这些坐标把经过 \((x_0)\) 的极值线变成直线。此外，对任意变量变换 \(x=x(y)\)，由 (11) 对应有相应正规坐标的一个\emph{线性}变换 \(u=u(v)\)，其系数只依赖于任意给定的值系 \((x)_0\)；因此微分 \(du,\delta u\) 服从与 \(u\) 本身相同的变换。

借助 (12)，设 \(f(x,dx)\) 过渡为 \(F(u,du)\)，或者按 \(u\) 的幂展开为 \srcnumdisplay{(13)}{F(u,du)=F_0(u,du)+F_1(u,du)+\cdots F_\varrho(u,du)+\cdots
} 其中 \(F_\varrho(u,du)\) 表示关于 \(u\) 的维数为 \(\varrho\) 的齐次型。由于变换 \(u=u(v)\) 的线性性，借助 \(F(u,du)=G(v,dv)\)，各个齐次组成部分也过渡为相应的部分：\srcnumdisplay{(14)}{F_\varrho(u,du)=G_\varrho(v,dv).
} 因此，如果对 \((x)_0\) 取任意固定的常数值系，则 (13) 和 (14) 表明，\(f(dx)\) 与 \(g(dy)\) 的等价性同相应函数系统 \(F_\varrho(u,du)\) 关于\emph{线性}变换的等价性意义相同。此外，\(F_\varrho(u,du)\)，或相应的 \(F_\varrho(\delta u,du)\)，表示在点 \(x=(x)_0\) 处取的 \(f(dx)\) 的不变量；而且它们构成该点 \(x=(x)_0\) 的基本函数的一个完备系统。因为有 \[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\] 而这个后一导数可以借助 (12)，以完全同样的方式，通过在 \(x=(x)_0\) 处取的 \(f(dx)\) 的导数表示出来；正如 \(G(dv)\) 的相应导数可通过 \(g(dy)\) 的导数表示出来一样。由于 \[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\] \NFolio{12}{43}此外 \(f(dx)=F(du)\) 的每一个在点 \(x=(x)_0\) 处取的不变量，一旦只把高阶微分替换为与 \(dx,\delta x\) 同步的 \(p,q,r\ldots\)，也就成为 \(F(\delta u,du)\) 的一个射影不变量。但现在 \((x)_0\) 可以看成一个参数；每一个在点 \(x=(x)_0\) 处的不变量，只要把 \((x)_0\) 重新替换为 \(x\)，便对应于 \(f(dx)\) 的一个不变量。于是，如果 \(F_\varrho(\delta u,du)\) 变成在 \(x=(x)_0\) 处取的不变量 \(\varPsi_\varrho(\delta x,dx)\)------因为当 \(x=(x)_0\) 时，\(du,\delta u\) 过渡为 \(dx,\delta x\)------那么 \(\varPsi_\varrho\) 本身构成一个完备系统的基本函数。剩下的只是把这个基本函数系统用 \(f(dx)\) 的显式不变量表达出来，即用函数 (8) 表达出来。其可能性由它们通过微分过程的生成来说明。对于最高阶项，这些过程变成简单的极化过程；再用一个类似于 Clebsch--Gordan 级数展开的变换，并由于被忽略的项而配合归纳，便证明了这个断言。如果处理的是一个联合系统的不变量，那么还必须把其余微分表达式的协变导数加入基本函数 (8) 中；这一点由把属于 \(f(dx)\) 的正规坐标引入这些表达式可见。

因此，已经被化归为 (14) 的 \(f(dx)\) 与 \(g(dy)\) 的等价性，也等价于 \(\varPsi_\varrho\) 的等价性，或同样地等价于函数 (8) 在微分线性变换下的等价性，而不需要任何特殊的可积性条件；这由可化归为 (14) 得出。由此，\emph{约化定理在所有各部分都得到证明}。特别地，函数序列 \([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) 恒等消失，是 \(f(dx)\) 可化为一个常系数表达式的充要条件。

最后，如果不以所有解析变换的群为基础，而取其一个子群为基础，那么相应的 \(u\) 的线性变换群也过渡为射影群的一个子群；\(f(dx)\) 的不变量再次成为函数 (8) 关于线性变换的不变量，不过现在是关于这个子群的不变量。因此，通过齐次化，\emph{非齐次函数} \(f(dx)\) \NFolio{12}{44}的情形可以化归为仿射群；这里的完备系统可由对多一个变量形成的函数 (8) 导出。

由约化定理可以得到二次型的特殊情形，更一般地得到 \(p\) 维型的特殊情形，其原因是这里函数系统在 \([\varOmega_2]\) 处终止，更一般地在 \([\varOmega_p]\) 及其协变导数处终止，因为所有后续基本函数都成为这些函数的射影不变量。这解释了 Riemann 曲率形式 \([\varOmega_2]\) 对二次型所具有的突出地位。二次型（相应地，\(p\) 维型）的等价性问题，正好归结为 \([\varOmega_2]\)（相应地，\([\varOmega_2]\ldots[\varOmega_p]\)）及其协变导数关于线性变换的等价性；而 \([\varOmega_2]\)（相应地，\([\varOmega_2]\ldots[\varOmega_p]\)）的恒等消失，是变换为常系数型的充要条件；对于二次型，这就说出了最著名的结果之一。

更详细的叙述将很快发表于 Math. Annalen。

\PaperStart{13}{1918}{不变变分问题}\NFolio{13}{235}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 13. 不变变分问题}\par
\vspace{0.6em}
（献给 F. Klein，庆贺其获博士学位五十周年。）\par
\vspace{0.6em}
作者\par
\vspace{0.8em}
\textbf{埃米·诺特}（哥廷根）\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918，第 235--257 页
\end{center}

\vspace{3em}
\begin{center}
由 F. Klein 在 1918 年 7 月 26 日的会议上提交。\srcfn{1)}{手稿的最终稿直到九月底才提交。}
\end{center}

\protect\Example{107}这里讨论的是容许一个连续群（按 Lie 的意义）的变分问题；由此对相应微分方程所产生的结果，在 §\,1 所表述并在以下各节证明的定理中获得其最一般的形式。对于这些由变分问题产生的微分方程，可以作出比对容许一个群的任意微分方程更精确得多的断言；后者是 Lie 研究的对象。因此，以下内容建立在形式变分法的方法同 Lie 群论的方法相结合之上。对于特殊的群和变分问题，这种方法组合并不是新的；对于特殊有限群，我提到 \protect\Example{108}Hamel 和 Herglotz；对于特殊无限群，我提到 Lorentz 及其学生（例如 Fokker）、Weyl 和 Klein。\srcfn{2)}{Hamel: Math. Ann. 第 59 卷和 Zeitschrift f. Math. u. Phys. 第 50 卷。Herglotz: Ann. d. Phys. (4) 第 36 卷，特别是 §\,9, 第 511 页。Fokker, Verslag d. Amsterdamer Akad., 1917 年 1 月 27 日。关于进一步文献，参见 Klein 的第二篇札记：Göttinger Nachrichten, 1918 年 7 月 19 日。\par 在 Kneser 刚发表的一篇论文（Math. Zeitschrift 第 2 卷）中，问题是用类似方法构造不变量。} 特别地，Klein 的第二篇札记和本文的展开彼此影响；对此我可以参照 \NFolio{13}{236}Klein 札记的结尾说明。

\section*{§\,1. 预备知识和定理的表述}

以下出现的所有函数都假定为解析的，或者至少在所考察的领域中是连续的、可连续微分有限次的，并且是单值的。

众所周知，所谓“变换群”，是指这样一个变换系统：对每一个变换，都有一个包含在该系统中的逆变换；并且该系统中任意两个变换的复合仍属于该系统。若一个群的各变换包含在一个最一般的变换中，而该变换解析地依赖于 \(\varrho\) 个\emph{本质}参数 \(\eps\)（也就是说，这 \(\varrho\) 个参数不能表示为较少参数的 \(\varrho\) 个函数），则称该群为\emph{有限连续群} \(\G_\varrho\)。相应地，\emph{无限连续群} \(\G_{\infty\varrho}\) 是指这样一个群：其最一般的变换依赖于 \(\varrho\) 个本质的任意函数 \(p(x)\) 及其导数，这种依赖是解析的，或者至少是连续的并且可连续微分有限次的。介于两者之间的，是依赖于无穷多个参数但不依赖任意函数的群。最后，\emph{混合群}是指既依赖任意函数又依赖参数的群。\srcfn{1)}{Lie 在“Grundlagen für die Theorie der unendlichen kontinuierlichen \protect\Example{58}Transformationsgruppen”（Ber. d. K. Sächs. Ges. der Wissensch. 1891）[引作“Grundlagen”]中，把无限连续群定义为这样一个变换群：其变换由某个偏微分方程组的最一般解给出，只要这些解并不只依赖有限个参数。这给出了上面指出的、不同于有限群的类型之一；反过来说，具有无穷多个参数的极限情形却不一定必须满足一个微分方程组。}

设 \(x_1,\ldots,x_n\) 为独立变量，设 \(u_1(x),\ldots,u_\mu(x)\) 为依赖于它们的函数。如果把 \(x\) 和 \(u\) 置于一个群的变换之下，那么由于变换假定为可逆，在变换后的量中必须重新正好有 \(n\) 个独立量，记为 \(y_1,\ldots,y_n\)；依赖于这些量的其余量记为 \(v_1(y),\ldots,v_\mu(y)\)。在这些变换中也可以出现 \(u\) \NFolio{13}{237}关于 \(x\) 的导数，即 \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\)。\srcfn{1)}{我尽可能省去指标，在求和中也如此；例如 \(\frac{\p^2u}{\p x^2}\) 表示 \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\)，等等。} 如果存在关系 \[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\] 则称一个函数为该群的\emph{不变量}。特别地，如果存在关系 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\[0.5em]
&\displaystyle\quad
=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{array}
\] \srcfntext{2)}{我简写 \(d x,d y\) 以表示 \(d x_1\ldots d x_n,d y_1\ldots d y_n\)。} 则积分 \(I\) 因而是该群的不变量，其中积分是在\emph{任意的}实 \(x\)-区域及相应的 \(y\)-区域\srcfn{3)}{变换中出现的一切自变量 \(x,u,\eps,p(x)\) 都取为实的，而系数可以是复的。但是，由于最终结果是关于 \(x,u\)、参数和任意函数的\emph{恒等式}，只要所有出现的函数都假定为解析，它们也对复值成立。此外，相当一部分结果可以不借助积分而建立，所以即便在证明上，对实数的限制也不是必要的。相反，§\,2 末尾和 §\,5 开头的考察似乎不能不用积分来进行。} 上进行的。

另一方面，对于一个任意积分 \(I\)，不必假定它是不变的，我形成第一变分 \(\delta I\)，并按变分法规则用分部积分对它进行变换。众所周知，只要 \(\delta u\) 连同它在边界上出现的所有导数都在边界上取零、而在其他地方任意，就得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)&\displaystyle
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\end{array}
\] 其中 \(\psi\) \protect\Example{64}表示 \emph{Lagrange 表达式}，即相应变分问题 \(\delta I=0\) 的 Lagrange 方程左端。这个积分关系对应于一个不含积分的、关于 \(\delta u\) 及其导数的\emph{恒等式}；当把边界项也写出来时就得到它。分部积分表明，这些边界项是\emph{散度}的积分，也就是表达式 \[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\] \NFolio{13}{238}的积分，其中 \(A\) 关于 \(\delta u\) 及其导数是线性的。于是得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)&\displaystyle \sum\psi_i\,\delta u_i=\delta f+\Div A.
\end{array}
\] 特别地，如果 \(f\) 只含有 \(u\) 的\emph{一阶}导数，那么在单积分的情形下，恒等式 (3) 与 Heun 所谓的“Lagrange 中心方程”相同：\[
\begin{array}{@{}l@{\quad}l@{}}
(4)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\end{array}
\] 而对于 \(n\) 重积分，(3) 变为 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)&\displaystyle
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_1}}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_n}}\,\delta u_i\right).
\end{array}
\] 对于单积分以及 \(u\) 的 \(\varkappa\) 阶导数，(3) 给出为 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f -\\[0.25em]
&\displaystyle
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}+\\[0.25em]
&\displaystyle
+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}+\cdots\\[0.25em]
&\displaystyle
\phantom{{}+{}}\vdots\qquad\vdots\qquad\vdots\\[0.15em]
&\displaystyle
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}
\end{array}
\] 对于 \(n\) 重积分也有相应的恒等式；特别地，\(A\) 含有 \(\delta u\) 直到 \((\varkappa-1)\) 阶导数。(4)、(5)、(6) 确实定义 Lagrange 表达式 \(\psi_i\)，这是因为在右端的组合中，\(\delta u\) 的所有较高导数都被消去；同时关系 (2) 被满足，而分部积分\emph{唯一地}导向这个关系。

以下涉及两个定理：

I. \emph{如果积分 \(I\) 关于一个 \(\G_\varrho\) 不变，那么 Lagrange 表达式的 \(\varrho\) 个线性无关组合成为散度；反过来，由此推出 \(I\) 关于一个 \(\G_\varrho\) 的不变性。这个定理在无穷多个参数的极限情形下也成立。}

II. \emph{如果积分 \(I\) 关于一个 \(\G_{\infty\varrho}\) 不变，而其中任意函数出现到 \(\sigma\) 阶导数，那么在 Lagrange 表达式及其直到 \(\sigma\) 阶的导数之间存在 \(\varrho\) 个恒等关系；这里逆命题也成立。}\srcfn{1)}{关于某些平凡例外情形，比较 §\,2 的第二个注。}

\NFolio{13}{239}对于混合群，这两个定理的断言都适用；因此既出现依赖关系，也出现与这些依赖关系无关的散度关系。

如果从这些恒等式过渡到相应的变分\emph{问题}，即令 \(\psi=0\)\srcfn{2)}{稍微更一般地，也可以令 \(\psi_i=T_i\)；比较 §\,3 的第一个注。}，那么定理 I 在一维情形中------此时散度成为全微分------说的是存在 \(\varrho\) 个第一积分，尽管它们之间可以存在非线性依赖\srcfn{3)}{比较 §\,3 的结尾。}；在多维情形中得到最近常被称为“守恒律”的散度方程；定理 II 说的是，\(\varrho\) 个 Lagrange 方程是其余方程的结果。

定理 II 的最简单例子------不带逆命题------是 Weierstrass 参数表示；这里在一阶齐次性的条件下，众所周知，如果把独立变量 \(x\) 代以 \(x\) 的任意函数，而保持 \(u\) 不变 \((y=p(x);\ v_i(y)=u_i(x))\)，则积分是不变的。因此出现\emph{一个}任意函数，但没有导数；与之相应的是 Lagrange 表达式本身之间的著名线性关系 $
\sum \psi_i\,\frac{d u_i}{d x}=0.
$ 物理学家的“广义相对论”提供了另一个例子。这里涉及 \(x\) 的\emph{所有}变换所成的群：\(y_i=p_i(x)\)，而 \(u\)（记作 \(g_{\mu\nu}\) 和 \(q\)）则服从由此对二次微分形式和一次微分形式的系数所诱导的变换；这些变换含有任意函数 \(p(x)\) 的一阶导数。与此相应的是 Lagrange 表达式及其一阶导数之间已知的 \(n\) 个依赖关系。\srcfn{4)}{例如比较 Klein 的表述。}

\NFolio{13}{240}如果特别地把群专门化：不允许 \(u(x)\) 的导数出现在变换中，并且还使变换后的独立量只依赖于 \(x\) 而不依赖于 \(u\)，那么，如 §\,5 将要证明的，\(I\) 的不变性蕴含 \(\sum\psi_i\delta u_i\) 的相对不变性，\srcfn{1)}{即 \(\sum \psi_i\delta u_i\) 在变换下获得一个因子。} 也蕴含定理 I 中出现的那些散度的相对不变性，只要对参数施以适当的变换。由此还得到，上述第一积分也容许该群。对于定理 II，同样得到通过任意函数组合起来的依赖关系左端的相对不变性；并由此还得到一个散度恒等为零且容许该群的函数------在物理学家的相对论中，正是这个函数在依赖关系和能量定理之间起中介作用。\srcfn{2)}{比较 Klein 的第二篇札记。} 最后，以群论形式来看，定理 II 给出了 Hilbert 关于“广义相对性”中真正能量定理失效的一个相关断言的证明。连同这些补充说明，定理 I 包含了力学等等中已知的所有关于第一积分的定理，而定理 II 可以说是“广义相对论”在群论上的最大可能推广。

\section*{§\,2. 散度关系和依赖关系}

设 \(\G\) 为一个连续群，可以是有限的也可以是无限的。总可以安排使恒等变换对应于参数 \(\eps\)（或任意函数 \(p(x)\)）的零值。\srcfn{3)}{例如参见 Lie: “Grundlagen”, 第 331 页。若有任意函数参与，则参数的特殊值 \(a^\sigma\) 应由固定函数 \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\) 取代；相应地，值 \(a^\sigma+\eps\) 应由 \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\) 等取代。} 因而最一般的变换具有形式 \[\begin{aligned}
y_i&=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots\\
v_i(y)&=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots
\end{aligned}\] 其中 \(\varDelta x_i,\varDelta u_i\) 表示 \(\eps\) 中（或 \(p(x)\) \NFolio{13}{241}及其导数中）的最低维项；并且将假定它们关于这些量是\emph{线性的}。后面将说明，这并不限制一般性。

现在设积分 \(I\) 关于 \(\G\) 不变，于是关系 (1) 成立。特别地，\(I\) 也关于包含在 \(\G\) 中的无穷小变换不变：\[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i;
\] 对于它，关系 (1) 变为 \srcnumdisplay[3.8em]{(7)}{\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
} 第一个积分应扩展到同 \(x\)-区域对应的 \(x+\varDelta x\)-区域上。但是这种积分也可以借助于对无穷小 \(\varDelta x\) 有效的变换，化为 \(x\)-区域上的积分：\srcnumdisplay[3.8em]{(8)}{\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
} 因此，如果以变分 \srcnumdisplay[3.8em]{(9)}{\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
} 代替无穷小变换 \(\varDelta u\)，那么 (7) 与 (8) 变为 \srcnumdisplay[3.8em]{(10)}{0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
}
\par 右端是因变量和自变量同时变分的著名公式。由于关系 (10) 在\emph{任意}区域上积分时都成立，被积函数必须恒等为零。于是 \(I\) 的不变性的 Lie 微分方程转化为关系 \srcnumdisplay[3.8em]{(11)}{\bd f+\Div(f\cdot\varDelta x)=0.
} 如果在这里按照 (3) 用 Lagrange 表达式表示 \(\bd f\)，就得到 \srcnumdisplay[3.8em]{(12)}{\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
} 因此，对于每一个\emph{不变}积分 \(I\)，这个关系都表示关于所有出现的变元的一个恒等式；这就是所求的 \NFolio{13}{242}\(I\) 的 Lie 微分方程的形式。\srcfn{1)}{在 \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\) 的平凡情形中，(12) 变成 \(0=0\)；这种情形只有在 \(\varDelta x,\varDelta u\) 也依赖于 \(u\) 的导数时才可能出现。因此，这些无穷小变换必须总是从群中分离出来，而在定理的表述中只计算剩下的参数或任意函数的个数。剩下的无穷小变换是否仍然总是构成一个群，这一点必须暂且不论。}

先\emph{假定} \(\G\) 是一个\emph{有限连续群} \(\G_\varrho\)。由于按假设 \(\varDelta u\) 和 \(\varDelta x\) 关于参数 \(\eps_1,\ldots,\eps_\varrho\) 是线性的，根据 (9)，\(\bd u\) 及其导数也是如此；因此 \(A\) 和 \(B\) 关于 \(\eps\) 是线性的。所以我令 \[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\] 其中 \(\bd u^{(1)},\ldots\) 是 \(x,u,\frac{\p u}{\p x},\cdots\) 的函数。由 (12) \protect\Example{13}得到所求的散度关系：\srcnumdisplay[3.8em]{(13)}{\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
} \emph{于是 Lagrange 表达式的} \(\varrho\) \emph{个线性无关组合成为散度}。线性无关性由如下事实推出：按照 (9)，由 \(\bd u=0,\ \varDelta x=0\) 也将推出 \(\varDelta u=0,\ \varDelta x=0\)，因而推出无穷小变换之间的依赖关系。但按假设，对任何参数值都没有这样的依赖；否则，由无穷小变换重新积分得到的 \(\G_\varrho\) 将依赖于少于 \(\varrho\) 个本质参数。另一种可能性 \(\bd u=0,\ \Div(f\varDelta x)=0\) 已被排除。这些结论在无穷多个参数的极限情形中仍然有效。

现在设 \(\G\) 为\emph{一个无限连续群} \(\G_{\infty\varrho}\)。于是 \(\bd u\) 及其导数，因而 \(B\)，又关于任意函数 \(p(x)\) 及其导数是线性的；\srcfn{2)}{假定 \(p\) 独立于 \(u,\frac{\p u}{\p x},\cdots\) 并不是限制，这一点由逆命题说明。} 即使暂时不利用 (12)，设把 \(\bd u\) 的值代入后得到：\[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\] \NFolio{13}{243}现在，类似于分部积分公式，借助恒等式 \[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ 散度}
\] 可以把 \(p\) 的导数换成 \(p\) 本身以及关于 \(p\) 及其导数是线性的散度；因此得到：\srcnumdisplay[3.8em]{(14)}{\begin{aligned}
\sum\psi_i\bd u_i
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}+\Div\varGamma
\end{aligned}
} 与 (12) 结合，得到：\srcnumdisplay[3.8em]{(15)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
} 我现在对 (15) 作 \(n\) 重积分，积分遍及某一任意区域；并选择 \(p(x)\)，使它们连同 \((B-\varGamma)\) 中出现的所有导数都在边界上消失。由于散度的积分化为边界积分，(15) 左端的积分对于只需在边界上连同足够多导数一起消失、此外任意的 \(p(x)\) 也为零；由此按已知的推理得出，被积函数对于每个 \(p(x)\) 都为零，于是得到 \(\varrho\) 个关系：\srcnumdisplay[3.8em]{(16)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho)
} \emph{这些就是当} \(I\) \emph{关于} \(\G_{\infty\varrho}\) \emph{不变时所求的 Lagrange 表达式及其导数之间的依赖关系}；线性无关性如上证明，因为逆推又引回 (12)；并且可以再次由无穷小变换反推到有限变换，如 §\,4 将更详细地说明的。因此，对于一个 \(\G_{\infty\varrho}\)，在无穷小变换中总是已经出现 \(\varrho\) 个任意变换。由 (15) 和 (16) 还推出 \(\Div(B-\varGamma)=0\)。

如果按照一个“混合群”的情形取 \(\varDelta x\) 和 \(\varDelta u\) 关于 \(\eps\) 和 \(p(x)\) 线性，那么通过一次令 \(p(x)\) 为零、一次令 \(\eps\) 为零，就看出散度关系 (13) 和依赖关系 (16) 都存在。

\section*{§\,3. 有限群情形下的逆命题}

\NFolio{13}{244}为了证明逆命题，首先必须把前面的考察本质上反向进行。由 (13) 的有效性，乘以各个 \(\eps\) 并相加，得到 (12) 的有效性；并且借助恒等式 (3) 得到一个关系 $
\bd f+\Div(A-B)=0.
$ 因此，如果令 \(\varDelta x=\frac{1}{f}\cdot(A-B)\)，就由此到达 (11)；经积分最终得到 (7)，即 \(\varDelta I=0\)，所以 \(I\) 关于由 \(\varDelta x,\varDelta u\) 确定的无穷小变换不变，其中 \(\varDelta u\) 由 (9) 从 \(\varDelta x\) 与 \(\bd u\) 确定，而且 \(\varDelta x\) 和 \(\varDelta u\) 关于参数成为\emph{线性的}。但 \(\varDelta I=0\) 以已知方式蕴含 \(I\) 关于由联立系统的积分产生的有限变换不变：\srcnumdisplay[3.8em]{(17)}{\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{当 }t=0\text{ 时}\right).
} 这些有限变换含有 \(\varrho\) 个参数 \(a_1\ldots a_\varrho\)，即组合 \(t\eps_1,\ldots,t\eps_\varrho\)。由应有 \(\varrho\) 个且仅有 \(\varrho\) 个线性无关的散度关系 (13) 这一假设进一步推出，只要这些有限变换不含导数 \(\frac{\p u}{\p x}\)，它们总是构成一个群。在相反情形中，至少一个通过 Lie \protect\Example{46}括号过程产生的无穷小变换不是其余 \(\varrho\) 个的线性组合；而由于 \(I\) 也容许这个变换，就会有多于 \(\varrho\) 个线性无关的散度关系。或者这个无穷小变换具有使 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) 成立的特殊形式。但这时 \(\varDelta x\) 或 \(\varDelta u\) 就会依赖于导数，违反假设。当导数出现在 \(\varDelta x\) 或 \(\varDelta u\) 中时，这种情形是否可能发生，必须暂且不论；那么还必须把所有使 \(\Div(f\cdot\varDelta x)=0\) 的函数 \(\varDelta x\) 加到上面已确定的 \(\varDelta x\) 上，以便重新得到群性质，但按照约定，由此增加的参数不予计算。\emph{逆命题由此得到证明}。

从这个逆命题还推出，\(\varDelta x\) 和 \(\varDelta u\) 确实可以假定为关于参数是\emph{线性的}。因为如果 \(\varDelta u\) 和 \(\varDelta x\) 是关于 \(\eps\) 的较高次的型，那么由于 \(\eps\) \NFolio{13}{245}的幂乘积线性无关，会得到完全相应的关系 (13)，只是数量更多；由逆命题，从这些关系推出 \(I\) 关于一个群的不变性，而这个群的无穷小变换\emph{线性地}含有参数。如果这个群应正好含有 \(\varrho\) 个参数，那么原来由 \(\eps\) 的高次项得到的散度关系之间必须存在线性依赖。

还应注意，在 \(\varDelta x\) 和 \(\varDelta u\) 也含有 \(u\) 的导数的情形中，有限变换可以依赖于 \(u\) 的无穷多个导数；因为在这种情形中，对 (17) 积分时，在确定 $
\frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2}
$ 时会导致 $
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
$ 因此一般说来，\(u\) 的导数个数在每一步都增加。一个例子是：\[
f=\frac12 u'^2;\qquad
\psi=-u'';\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps;
\] \[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\] 由于一个散度的 Lagrange 表达式恒等为零，逆命题最后还表明如下：如果 \(I\) 容许一个 \(\G_\varrho\)，那么任何只与 \(I\) 相差一个边界积分，也就是相差一个散度积分的积分，也容许一个具有相同 \(\bd u\) 的 \(\G_\varrho\)，而它的无穷小变换一般会含有 \(u\) 的导数。因此，对应于前面的例子，$
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
$ 容许无穷小变换 \(\varDelta u=x\eps,\ \varDelta x=0\)；而与 \(f\) 对应的无穷小变换中则出现 \(u\) 的导数。

如果过渡到变分\emph{问题}，也就是说令 \(\psi_i=0\)\srcfn{1)}{\(\psi_i=0\)，或者稍更一般地，\(\psi_i=T_i\)，其中 \(T_i\) 是新添入的函数，在物理学中称为“场方程”。在 \(\psi_i=T_i\) 的情形中，恒等式 (13) 变为方程 \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\)，它们在物理学中仍称为守恒律。}，那么 (13) 变为方程：$
\Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0,
$ 它们常被称为“守恒律”。在一维情形中，由此得到：$
B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const};
$ 这里，只要 \(\varDelta u\) 和 \(\varDelta x\) 不含高于 \(f\) 中出现的 \(\varkappa\) 阶导数的导数，\(B\) 至多含有 \(u\) 的 \((2\varkappa-1)\) 阶导数（由 (6)）。由于 \(\psi\) 中一般出现 \(2\varkappa\) \NFolio{13}{246}阶导数\srcfn{1)}{只要 \(f\) 关于 \(\varkappa\) 阶导数不是线性的。}，因而就有 \(\varrho\) \emph{个第一积分存在}。它们之间可以有非线性依赖，这也由上面的 \(f\) 说明。与线性无关的 \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) 相应的是线性无关的关系：$
u''=\frac{d}{d x}u';\
u''\cdot u'=\frac12\frac{d}{d x}(u')^2;
$ 而在第一积分 \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\) 之间存在一个非线性依赖。这里涉及的是 \(\varDelta u,\varDelta x\) 不含 \(u\) 的导数的初等情形。\srcfn{2)}{否则，对于每个 \(\lambda\)，还另外有 \(u'^\lambda=\mathrm{const.}\)，对应于 \[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\]}

\section*{§\,4. 无限群情形下的逆命题}

首先要说明，假定 \(\varDelta x\) 与 \(\varDelta u\) 是线性的，这并不构成限制；在这里，即使不借助逆命题，也可由下述事实推出这一点：\(\G_{\infty\varrho}\) 在形式上依赖于 \(\varrho\) 个、\emph{且仅依赖于} \(\varrho\) 个任意函数。确切地说，在非线性情形下，变换相复合时，最低阶项相加，而任意函数的个数就会增加。比如设 \[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)
=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}\\
&\qquad+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots\qquad\left(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\right);
\end{aligned}
\] 并且相应地有 \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\)，于是同 \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\) 复合后，最低阶项给出：\[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\] 如果这里有某个不同于 \(a\) 和 \(b\) 的系数不为零，从而对于 \(\sigma>1\) 实际出现一项：$
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
$ \NFolio{13}{247}那么它不能写成一个\emph{单一}函数的微分商，也不能写成这种微分商的幂乘积；因此任意函数的个数违反假设而增加了。如果所有不同于 \(a\) 与 \(b\) 的系数均为零，那么依指数 \(\nu_1\ldots\nu_\varrho\) 的取值，第二项或者就是第一项的微分商（例如对 \(\G_{\infty1}\) 总是如此），于是线性事实上出现；或者任意函数的个数在这里也会增加。--因此，由于 \(p(x)\) 的\emph{线性}，这些无穷小变换满足一个线性偏微分方程组；又因为群性质成立，它们就按 Lie 的定义（Grundlagen, §\,10）形成一个“无穷小变换的无限群”。

\emph{逆命题}现在按与有限群情形相似的方式得到。依赖关系 (16) 成立时，把它们乘以 \(p^{(\lambda)}(x)\) 并相加，借助恒等变形 (14) 得到 $
\sum\psi_i\bd u_i=\Div\varGamma;
$ 由此如 §\,3 中一样得到 \(\varDelta x\) 和 \(\varDelta u\) 的确定，以及 \(I\) 对这些无穷小变换的不变性；这些变换事实上线性地依赖于 \(\varrho\) 个任意函数及其直到 \(\sigma\) 阶的导数。当这些无穷小变换不含导数 \(\frac{\p u}{\p x},\cdots\) 时，它们确实形成一个群，这也如 §\,3 中一样推出：否则通过复合会出现\emph{更多}任意函数，而按假设只应有 \(\varrho\) 个依赖关系 (16)；所以它们形成一个“无穷小变换的无限群”。但这样的群（Grundlagen, 定理 VII, 第 391 页）由某个由此定义的、在 Lie 意义下的“有限变换的无限群 \(\G\)”的最一般无穷小变换组成。每个有限变换于是由无穷小变换生成（Grundlagen, §\,7）\srcfn{1)}{由此特别可知，由 \(\G_{\infty\varrho}\) 的无穷小变换 \(\varDelta x,\varDelta u\) 生成的群 \(\G\) 又回到 \(\G_{\infty\varrho}\)。因为 \(\G_{\infty\varrho}\) 不含依赖于任意函数且不同于 \(\varDelta x,\varDelta u\) 的无穷小变换，也不能含有与之无关而依赖于参数的变换；否则它就是混合群。而按上文，有限变换由无穷小变换确定。}，因而通过积分联立系统：\[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{当 }t=0\text{ 时}\right),
\] 而产生，不过可能有必要把任意的 \(p(x)\) \NFolio{13}{248}还看作依赖于 \(t\)。因此 \(\G\) \emph{实际上依赖于} \(\varrho\) \emph{个任意函数}；特别地，如果取 \(p(x)\) 与 \(t\) 无关已经足够，那么这种依赖性对于任意函数 \(q(x)=t\cdot p(x)\) 是解析的。\srcfn{1)}{后一种情形是否也许总会发生，这个问题 Lie 曾以另一种表述提出（Grundlagen, §\,7 和 §\,13 末尾）。} 如果出现导数 \(\frac{\p u}{\p x},\cdots\)，那么在作同样的推论之前，可能还需要附加无穷小变换 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\)。

接着 Lie 的一个例子（Grundlagen, §\,7），现在指出一个相当一般的情形，在其中可以达到显式公式；这些公式同时显示，任意函数的导数出现到 \(\sigma\) 阶为止，因此在这种情形下逆命题是完全的。这里指的是这样一些无穷小变换群：与它们相对应的是由 \(x\) 的\emph{所有}变换以及由此“诱导”的 \(u\) 的变换所成的群；也就是说，在这些 \(u\) 的变换中，\(\varDelta u\)，因而 \(u\)，只依赖于 \(\varDelta x\) 中出现的任意函数。还假设 \(\varDelta u\) 中不出现导数 \(\frac{\p u}{\p x},\cdots\)。于是有: \[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\] 因为无穷小变换 \(\varDelta x=p(x)\) 生成每个带任意 \(g(y)\) 的变换 \(x=y+g(y)\)，所以特别可以把 \(p(x)\) 作为 \(t\) 的函数来确定，使它生成一参数群: \srcnumdisplay[3.8em]{(18)}{x_i=y_i+t\cdot g_i(y),
} 该群在 \(t=0\) 时化为恒等，在 \(t=1\) 时化为所求的 \(x=y+g(y)\)。对 (18) 微分，便得到: \srcnumdisplay[3.8em]{(19)}{\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
} 其中 \(p(x,t)\) 由 \(g(y)\) 通过反解 (18) 来确定；反过来，(18) 由 (19) 以及附加条件 \(x_i=y_i\) 当 \(t=0\) 得到，该条件唯一确定积分。借助 (18)，\(\varDelta u\) 中的 \(x\) 可以由“积分常数” \(y\) 和 \(t\) 代替；于是 \(g(y)\) 恰好出现到其 \(\sigma\) 阶导数为止，因为在 $
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
$ 中，\(\frac{\p y}{\p x}\) 由 \(\frac{\p x}{\p y}\) \NFolio{13}{249}表示，而一般地，\(\frac{\p^\sigma p}{\p x^\sigma}\) 被它在 $
\frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma}
$ 中的值所代替。为了确定 \(u\)，于是得到方程组 \[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right)
\qquad (u_i=v_i\ \text{当 }t=0\text{ 时})
\] 其中只有 \(t\) 和 \(u\) 是变量，而 \(g(y),\ldots\) 属于系数领域；所以积分给出 \[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\] 即得到\emph{恰好依赖于任意函数的} \(\sigma\) \emph{个导数}的变换。按 (18)，当 \(g(y)=0\) 时恒等变换包含在其中；群性质则来自下述事实：所述方法给出\emph{每个}变换 \(x=y+g(y)\)，而由此 \(u\) 的诱导变换被唯一确定，所以群 \(\G\) 被穷尽。

从逆命题还顺带得出：假定任意函数只依赖于 \(x\)，而不依赖于 \(u,\frac{\p u}{\p x},\cdots\)，并不构成限制。在后一种情形下，在恒等变形 (14) 中，因而也在 (15) 中，除了 \(p^{(\lambda)}\) 以外，还会出现 \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\)。如果现在依次把 \(p^{(\lambda)}\) 取为关于 \(u,\frac{\p u}{\p x},\cdots\) 的零次、一次、\(\ldots\) 次的，而以 \(x\) 的任意函数为系数，那么又会产生依赖关系 (16)，只是数目更多；但按上述逆命题，通过同只依赖于 \(x\) 的任意函数合并，它们又可归结到先前情形。同样可以证明，同时出现依赖关系和与之无关的散度关系时，对应于混合群。\srcfn{1)}{如 §\,3 中一样，这里也由逆命题得出：除 \(I\) 以外，凡同它相差一个关于散度的积分的积分 \(I^*\)，也都容许一个具有相同 \(\bd u\) 的无限群；不过这里 \(\varDelta x\) 和 \(\varDelta u\) 一般将含有 \(u\) 的导数。Einstein 在广义相对论中引入了这样一个积分 \(I^*\)，以便得到能量定理的较简单表述；我按照 Klein 第二篇札记的记号，给出这个 \(I^*\) 所容许的无穷小变换。积分 \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) 容许 \(w\) 的\emph{所有}变换所成的群以及由此为 \(g_{\mu\nu}\) 诱导出的群；与之相应的是依赖关系（Klein 的 (30)）: \[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}=0.
\] 现在 \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\)，其中 \(\mathfrak{K}^*=\mathfrak{K}+\Div\)，因而 \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\)，这里 \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) 分别表示 Lagrange 表达式。所给依赖关系因此也是关于 \(\mathfrak{K}_{\mu\nu}^*\) 的依赖关系；乘以 \(p^\tau\) 并相加之后，反向使用乘积微分的变形，得到 \[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0;
\] \[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\] 同 Lie 微分方程 \(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) 比较，给出 \[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right);
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma
\] 作为 \(I^*\) 所容许的无穷小变换。因此这些无穷小变换依赖于 \(g^{\mu\nu}\) 的一阶和二阶导数，并且含有直到一阶导数为止的任意 \(p\)。}

\section*{§\,5. 关系各个组成部分的不变性}

如果把群 \(\G\) \NFolio{13}{250}特殊化为最简单、通常考虑的情形，即在变换中不允许 \(u\) 的导数，并且使变换后的自变量只依赖于 \(x\) 而不依赖于 \(u\)，那么就可以推出公式中各个组成部分的不变性。首先，按已知的推理，可得 $
\int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x;
$ 的不变性；因而得到 \(\sum\psi_i\delta u_i\) 的相对不变性\srcfn{1)}{即 \(\sum\psi_i\delta u_i\) 在变换下获得一个因子；在代数不变量理论中，这一情形一向称为相对不变性。}，其中 \(\delta\) 表示任意变分。确实，一方面 \[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y,
\] 另一方面，对于在边界上消失的 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)，由于 \(\delta u,\delta\frac{\p u}{\p x},\cdots\) 的线性齐次变换，与之相应的 \(\delta v,\delta\frac{\p v}{\p y},\cdots\) 也在边界上消失，于是有 \[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x;
\] \[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y,
\] 于是，对于在边界上消失的 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)，\[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\] \[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\] 把第三个积分中的 \(y,v,\delta v\) 用 \(x,u,\delta u\) \NFolio{13}{251}表示，并使它等于第一个积分，就得到一个关系 \[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\] 其中 \(\delta u\) 在边界上消失而除此以外任意。由此照常推出，对任意 \(\delta u\)，被积函数为零；\emph{所以关于} \(\delta u\) \emph{恒有关系}：\[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\] \emph{它表明} \(\sum\psi_i\delta u_i\) \emph{的相对不变性，因而表明} $
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x
$ \emph{的不变性}。\srcfn{1)}{如果 \(y\) 也依赖于 \(u\)，这些推理便失效，因为此时 \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\) 还含有项 \(\sum\frac{\p f}{\p y}\delta y\)，所以散度变形不再导向 Lagrange 表达式。如果允许 \(u\) 的导数，它们同样失效；这时 \(\delta v\) 成为 \(\delta u,\delta\frac{\p u}{\p x},\cdots\) 的线性组合，因而只有经过进一步的散度变形，才导向一个恒等式 \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\)，于是右边又不出现 Lagrange 表达式。\par 根据逆命题，是否可以从 \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) 的不变性就推出散度关系的存在，等价于是否可以由此推出 \(I\) 对某个群的不变性；这个群不必导向相同的 \(\varDelta u,\varDelta x\)，但必须导向相同的 \(\bd u\)。在单积分且 \(f\) 中只有一阶导数的特殊情形下，对有限群，可以从 Lagrange 表达式的不变性推出第一积分的存在（例如参见 Engel, Gött. Nachr. 1916, 第 270 页）。}

为了把这一点应用到导出的散度关系和依赖关系上，首先要证明，由 \(\varDelta u,\varDelta x\) 导出的 \(\bd u\) 确实满足变分 \(\delta u\) 的变换律，只要按照 \(y,v\) 中的相似的无穷小变换群所对应的方式来确定 \(\bd v\) 中的参数（或任意函数）即可。记 \(\frakT_q\) 为把 \(x,u\) 变为 \(y,v\) 的变换；记 \(\frakT_p\) 为 \(x,u\) 中的一个无穷小变换，则 \(y,v\) 中与之相似的变换由 \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\) 给出，其中参数（或任意函数）\(r\) \NFolio{13}{252}由 \(p\) 与 \(q\) 确定。用公式表示就是：\[
\frakT_p:\ \xi=x+\varDelta x(x,p);\qquad u^*=u+\varDelta u(x,u,p);
\] \[
\frakT_q:\ y=A(x,q);\qquad v=B(x,u,q);
\] \[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q);\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\] 由此产生 \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\)，于是 \[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\] 其中借助 \(\frakT_q\) 的逆，把 \(x\) 看作 \(y\) 的函数，并只保留无穷小项；因此有恒等式：\srcnumdisplay[3.8em]{(20)}{\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
} 如果在其中把 \(\xi=x+\varDelta x\) 代以 \(\xi-\varDelta \xi\)，使 \(\xi\) 又回到 \(x\)，因而 \(\varDelta x\) 消失；那么按照第一式 (20)，\(\eta\) 也又回到 \(y=\eta-\varDelta\eta\)；如果在这种代换下 \(\varDelta u(p)\) 变为 \(\bd u(p)\)，那么 \(\varDelta v(r)\) 也变为 \(\bd v(r)\)，而第二式 (20) 给出：\[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\] \[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\] \emph{因此，只要把} \(\bd v\) \emph{看作依赖于参数（或任意函数）} \(r\)\emph{，变分的变换公式就确实得到满足}。\srcfn{1)}{再次可见，为了使这些结论成立，必须假定 \(y\) 与 \(u\) 无关，等等。作为例子，可以提到 Klein 给出的 \(\delta g^{\mu\nu}\) 和 \(\delta q_\varrho\)：只要 \(p\) 经受一个向量变换，它们就满足关于变分的变换。}

因此特别得到 \(\sum\psi_i\bd u_i\) 的相对不变性；又因 (12)，由于散度关系在 \(y,v\) 中也成立，也得到 \(\Div B\) 的相对不变性；再由 (14) 和 (13)，得到 \(\Div\varGamma\) 以及同 \(p^{(\lambda)}\) 合并起来的依赖关系左边的相对不变性，其中在变换后的公式中，任意 \(p(x)\)（或参数）处处要由 \(r\) 代替。由此还得到 \(\Div(B-\varGamma)\) \NFolio{13}{253}的相对不变性，也就是说，得到一个并非恒等消失、但其散度恒等消失的函数系 \(B-\varGamma\) 的散度的相对不变性。

由 \(\Div B\) 的相对不变性，在一维情形和有限群情形下，还可以推出第一积分的不变性。对应于无穷小变换的参数变换，由 (20) 变为线性齐次；并且由于所有变换可逆，\(\eps\) 也线性齐次地依赖于变换后的参数 \(\eps^*\)。当置 \(\psi=0\) 时，这种可逆性当然仍保留，因为 (20) 中不出现 \(u\) 的导数。通过比较 \[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\] 中 \(\eps^*\) 的系数，于是 \(\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)\) 也成为 \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\) 的线性齐次函数。因此由 $
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\ \text{或}\ B^{(\lambda)}(x,u)=\mathrm{const.}
$ 也推出：$
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\ \text{或}\ B^{(\lambda)}(y,v)=\mathrm{const.}
$ \emph{于是对应于一个} \(\G_\varrho\) \emph{的} \(\varrho\) \emph{个第一积分各自容许这个群}，所以进一步积分也得到简化。最简单的例子是 \(f\) 与 \(x\) 无关，或与某个 \(u\) 无关；这分别对应于无穷小变换 \(\varDelta x=\eps,\varDelta u=0\)，以及 \(\varDelta x=0,\varDelta u=\eps\)。这时 \(\bd u=-\eps\frac{d u}{d x}\)，相应地为 \(\eps\)；而 \(B\) 由 \(f\) 和 \(\bd u\) 通过微分与有理组合导出，所以它也与 \(x\) 或相应的 \(u\) 无关，并容许相应的群。\srcfn{1)}{在那些已能由 \(\int(\sum\psi_i\delta u_i)d x\) 的不变性推出第一积分存在的情形中，这些第一积分并不容许完整的群 \(\G_\varrho\)。例如，\(\int(u''\delta u)d x\) 容许无穷小变换 \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\)；而第一积分 \(u-u'x=\mathrm{const}\)，对应于 \(\varDelta x=0,\varDelta u=x\eps_3\)，并不容许另外两个无穷小变换，因为它显式含有 \(u\) 和 \(x\)。与这个第一积分相对应的是 \(f\) 的含有导数的无穷小变换。因此可见，\(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) 的不变性无论如何比 \(I\) 的不变性所能完成的要少；这一点是对前一条注中提出的问题所应指出的。}

\section*{§\,6. Hilbert 的一个断言}

由前述内容最后还得到 Hilbert 关于真正能量定理失效同“广义相对性”之间联系的一个断言的证明（Klein 第一篇札记, Göttinger Nachr. 1917, 答复, 第一段），并且这是在推广的群论表述下的证明。

设积分 \(I\) \NFolio{13}{254}容许一个 \(\G_{\infty\varrho}\)，并令 \(\G_\sigma\) 为通过任意函数的特殊化而产生的任意有限群，也就是 \(\G_{\infty\varrho}\) 的子群。则无限群 \(\G_{\infty\varrho}\) 对应于依赖关系 (16)，有限群 \(\G_\sigma\) 对应于散度关系 (13)；反过来，由任意散度关系的成立推出 \(I\) 对某个有限群的不变性，而这个有限群当且仅当 \(\bd u\) 是由 \(\G_\sigma\) 得到的那些的线性组合时才同 \(\G_\sigma\) 相同。因此，对 \(\G_\sigma\) 的不变性不能导出不同于 (13) 的散度关系。但是由于从 (16) 的成立可以推出 \(I\) 对 \(\G_{\infty\varrho}\) 的无穷小变换 \(\varDelta u,\varDelta x\) 在\emph{任意} \(p(x)\) 下的不变性，所以特别已经推出了对由这些变换经特殊化产生的 \(\G_\sigma\) 的无穷小变换的不变性，因而推出了对 \(\G_\sigma\) 的不变性。散度关系 $
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
$ 因此必须是依赖关系 (16) 的后果；后者也可写作 $
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
$ 其中 \(\chi^{(\lambda)}\) 是 Lagrange 表达式及其导数的线性组合。由于 \(\psi\) 在 (13) 和 (16) 中都是线性进入的，散度关系尤其必须是依赖关系 (16) 的\emph{线性}组合。于是 $
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right);
$ 而 \(B^{(\lambda)}\) 本身就由 \(\chi\)，也就是由 Lagrange 表达式及其导数，再加上其散度恒等消失的函数线性组成；例如 §\,2 末尾出现的 \(B-\varGamma\)，其中 \(\Div(B-\varGamma)=0\)，并且该散度同时具有不变量性质。凡是 \(B^{(\lambda)}\) 可以按上述方式由 Lagrange 表达式及其导数组成的散度关系，我称为“非真正的”；所有其余的称为“真正的”。

反过来，如果散度关系是依赖关系 (16) 的线性组合，因而是“非真正的”，那么对 \(\G_\sigma\) 的不变性由对 \(\G_{\infty\varrho}\) 的不变性推出；\(\G_\sigma\) 成为 \(\G_{\infty\varrho}\) 的子群。\emph{因此，对应于有限群} \(\G_\sigma\) \emph{的散度关系，当且仅当} \(\G_\sigma\) \emph{是某个无限群的子群、且} \(I\) \emph{对该无限群不变时，才成为非真正的}。

通过群的特殊化，Hilbert 的原始断言由此得出。所谓“平移群”，是指有限群 \[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\] 因此 \[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\] 如所周知，对平移群的不变性就是说，在 $
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
$ 中，\(x\) \NFolio{13}{255}不在 \(f\) 中显式出现。相应的 \(n\) 个散度关系 \[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\] 称为“能量关系”，因为同变分问题相应的“守恒律” \protect\Example{21}\(\Div B^{(\lambda)}=0\) 对应于“能量定理”，而 \(B^{(\lambda)}\) 对应于“能量分量”。于是得到：\emph{如果} \(I\) \emph{容许平移群，那么能量关系当且仅当} \(I\) \emph{对一个包含平移群为子群的无限群不变时才成为非真正的}。\srcfn{1)}{经典力学中的能量定理，以及旧“相对论”（其中 \(\sum d x^2\) 变到自身）中的能量定理，都是“真正的”，因为这里不出现无限群。}

这种无限群的一个例子由 \(x\) 的\emph{所有}变换以及 \(u(x)\) 的这样的诱导变换所成的群给出，在这些诱导变换中只出现任意函数 \(p(x)\) 的\emph{导数}。平移群通过特殊化 \(p^{(i)}(x)=\eps_i\) 产生；不过必须悬而未决的是，是否由此以及由把 \(I\) 改变一个边界积分所产生的群，就已经给出了这类群中最一般者。所述类型的诱导变换例如可由下述方式产生：使 \(u\) 服从一个“全微分形式”的系数变换，也就是说，服从形如 $
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
$ 的形式的系数变换；该形式除了 \(d x\) 之外还含有更高微分。更特殊的诱导变换，其中 \(p(x)\) 只以一阶导数出现，由通常微分形式 \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\) 的系数变换给出；通常所考虑的正是这些。

所述类型的另一个群------由于出现对数项，它不能是一个系数变换------例如如下: \[
y=x+p(x);\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\] \[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\] \srcfntext{1)}{由这些无穷小变换，按照 §\,4 末尾所述的方法反向求出有限变换。} 这里依赖关系 (16) 变为 \[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\] 非真正的能量关系变为 \[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\] \NFolio{13}{256}该群的一个最简单的不变积分是 \[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\] 最一般的 \(I\) 由 Lie 微分方程 (11) \[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\] 的积分确定；当把 \(\varDelta x\) 与 \(\bd u\) 的值代入，并且假定 \(f\) 只依赖于 \(u\) 的一阶导数时，它变为 \[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}p''(x)=0
\] （在 \(p(x),p'(x),p''(x)\) 中恒等）。这个方程组已经在两个函数 \(u(x)\) 的情形下有实际含有导数的解，即 \[
f=(u_1'-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\] 其中 \(\varPhi\) 表示所示自变量的任意函数。

Hilbert 表述他的断言时说，真正能量定理的失效是“广义相对论”的一个特征性标志。为了使这个断言按字面成立，就必须把“广义相对性”这个称谓理解得比通常更广，并且也扩展到上述这些依赖于 \(n\) \NFolio{13}{257}个任意函数的群。\srcfn{1)}{这再次确认了 Klein 一个评语的正确性：物理学中通常使用的“相对性”这一称谓，应当由“相对于一个群的不变性”来取代。（Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. 第 19 卷, 第 287 页, 1910；重印于 phys. Zeitschrift。）}

\PaperStart{14}{1919}{单变量代数函数的算术理论及其与其他理论和数域理论的关系}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 14. 单变量代数函数的算术理论及其与其他理论和数域理论的关系}\par
\vspace{1em}
埃米·诺特（哥廷根）的报告\par
\vspace{0.5em}
Jahresber. d. D. Math.-Verein. 28 (1919)，第 182--203 页
\end{center}

下面这篇报告，是出于在代数函数的各个理论之间建立一个联系环节的愿望而产生的；同时它也可以看作对 Brill--Noether 报告的一个补充，\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D. Math. Verein. 第 \textbf{3} 卷 (1894) [引用为 Brill--Noether]。} 因为在那篇报告中，算术理论基本上没有被讨论。\srcfn{2)}{除了对 Kronecker 关于判别式的研究的一段讨论之外。（J. f. M. 第 91 卷。）}

关于各个理论的论述，除 Brill--Noether 外，还应考虑下列百科全书条目及其中所列的文献：

关于 Riemann 理论：Wirtinger (II B 2), 第 1--19 段；

关于 Weierstrass 理论：Wirtinger (II B 2), 第 23, 32, 33, 34 段；

关于 Brill--Noether 的代数几何理论：Wirtinger (II B 2), 第 21--31 段；Berzolari (III C 4), 第 23--38 段；

关于 Dedekind--Weber 和 Hensel--Landsberg 的算术理论：Hensel (II C 5), [引用为 Hensel]；\srcfn{3)}{涉及 Dedekind--Weber 的部分出自 A. Ostrowski 之手。}

更一般地，关于代数量的算术理论：Landsberg (I C 5)，以及关于若干变量代数函数的算术理论：Jung (II C 6)。

关于数域理论，参见 Hilbert 的“Zahlbericht”\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D. Math. Verein. 第 \textbf{4} 卷 (1894/95)。} 以及 Dirichlet--Dedekind 的数论讲义 [引用为 Dedekind--数论]。\srcfn{5)}{Braunschweig, Vieweg，第 4 版，1894。}

\par\medskip\begin{center}\emph{目录}\end{center}\par\smallskip
\begin{enumerate}
\item \Historic{14-1}{各种理论的基础。}
\item \Historic{14-2}{代数数和代数函数之间的平行性（共轭元素、基定理、模概念）。}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{代数数和代数函数的理想理论中的平行性和差异。}
\item \Historic{14-4}{级数展开的算术基础与理想理论的关系。}
\item \Historic{14-5}{代数函数的算术理论与几何理论的比较。不同的不变性概念。}
\item \Historic{14-6}{比较的继续。奇异点。}
\item \Historic{14-7}{剩余定理与理想理论诸定理之间的比较。}
\item \Historic{14-8}{代数函数和代数数中的超越问题。}
\end{enumerate}

\par\medskip\textbf{\protect\HistoryTarget{14-1}1. 各种理论的基础}
Riemann 的理论是唯一一个\emph{纯粹超越的}理论；它建立在\emph{存在定理}之上（Dirichlet \protect\Example{4}原理，Schwarz--Neumann \protect\Example{92}方法）。在这里，代数函数的\emph{积分}是第一位的，而代数函数本身是第二位的。Riemann 曲面上的函数由其零点和极点来刻画，对应于算术理论中的多边形（相应地，除子）；而 Weierstrass 也谈论函数本身以及它们的零点和极点。除存在定理外，主要问题是建立所有具有给定极点的函数，这由第一类和第二类积分来完成；进一步还有一个问题：在极点给定时，还有多少个任意常数进入。后一问题由 Riemann--Roch 定理回答；在算术理论中与之相应的是多边形类（相应地，除子类）的维数问题，在代数几何理论中则是完全线性系的维数问题，而此处答案同样由 Riemann--Roch 定理给出。函数的实际构造，在算术理论中通过基定理完成；在代数几何理论中通过剩余定理完成。特别地，第一类被积函数的零点，在算术理论中对应于微分类，在代数几何理论中对应于特殊群理论（也就是由 \((n-3)\) 次伴随曲线，即 \(\varphi\)-曲线，截出的点群系）。

正如 Riemann 理论在历史上先于其他理论，尽管存在定理的严格证明只是后来才得到；同样，后来借助它的超越工具，人们解决了一些代数问题，而这些问题直到今天还不能由纯代数或算术处理来达到。这里首先要提到 Hurwitz 的奇异对应理论。\srcfn{1)}{A. Hurwitz, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. 第 28 卷。（参见 Brill--Noether, 第 10 节。）}

\NFolio{14}{184}与代数数域理论中超越问题的类比，将在最后一节讨论。

对于其余理论，\emph{代数函数}是第一位的，积分是第二位的。其中，\emph{Weierstrass 理论}建立在幂级数展开和留数定理的代数基础之上；但随后它以代数方式进行，即明确给出所有要考察的函数。

Hensel--Landsberg 形式的\emph{算术理论}也使用\emph{级数展开的超越基础}。但在这个基础上给各个点赋予除子之后，它便纯算术地进行，因此可以看作 Weierstrass 与 Dedekind--Weber 的融合。与后者不同，它同时给出实际构造所有有关基函数的方法。细节上，它比 Dedekind--Weber 有若干简化，主要是通过引入“分数”除子。最近 Hensel\srcfn{1)}{Mathematische Zeitschrift 第 4 卷；这种奠基也被用作他的报告的基础。} 给出了级数展开理论的算术基础（除去收敛性证明中的一个优函数方法），由此该理论几乎成为纯算术的。

Brill--Noether 的\emph{代数几何理论}只预设一个分支的“相继点”概念；这个概念被归结为\emph{普通}点处的级数展开\srcfn{2)}{关于相继的“奇异”点，参见 Brill--Noether, 第 6 节，特别是第 10 和 11 段。普通的相继点例如是切线与曲线的交点，或更高阶接触点（分歧点）。}，并对应于 Weierstrass 的元素概念；此后它以代数有理方法继续，实质上是三元消去理论的方法；它也达到显式表示。

Dedekind--Weber 的原始的\emph{纯算术理论}\srcfn{3)}{J. f. M. 92（引用为 D.--W.）。} 与 Riemann 理论相近，因为它的定理又具有存在证明的性质；它保持了方法上的完全纯粹性。\srcfn{4)}{因此，它也比例如 Hensel--Landsberg 的理论更适于同其他理论作比较；后者在下面的比较中只会偶尔出现。--- 不过，Abel 积分及其反演理论，在它预设连续性的范围内，并没有在 D.--W. 中处理，也没有在代数理论的进一步发展中处理（M. Noether, Ann. 37）。} 该理论的算术基础，其中变量只起不定元的作用，与\emph{代数数}理论平行，如将在第 2 段中更详细说明。\srcfn{1)}{Hensel 中有 Hensel--Landsberg 理论与数论，尤其与 \(p\)-进数理论的比较。} 这个基础给出以算术方式引入点概念的方法（比较 \NFolio{14}{185}Hensel 第 10a 段），并因而在不考虑连续性的情况下建立绝对 Riemann 曲面的概念。该理论由此获得形式性质；例如，微分的概念也以纯形式方式引入。在由点概念获得的基础上，可以证明它与代数几何理论的方法和概念有密切亲缘关系，因为后者除了元素概念外，也不含超越辅助工具；这将在以下各段中进行。

\par\medskip\textbf{\protect\HistoryTarget{14-2}2. 代数数和代数函数之间的平行性（共轭元素、基定理、模概念）}
一个代数数域被定义为有理数域 \(R\) 上的 \(n\) 次域；一个变量的代数函数域则被定义为一个不定元 \(z\) 的所有系数为任意复数的有理函数所成的域 \(K(z)\) 上的 \(n\) 次域。因此，对于这两种域，一切完全抽去基域特殊性质的定理共同成立；这些是关于基、范数、迹和判别式的定理。\srcfn{2)}{D.--W., §\,1 和 2；Hensel 第 4 段（带注 5）。} 所有这些概念由 Dedekind--Weber 在不使用共轭元素的情况下引入。然而应当注意，\emph{共轭域的概念可以完全形式地定义}，正如 Steinitz 继 Kronecker 之后所说明的那样。\srcfn{3)}{Steinitz, Algebraische Theorie der Körper. (J. f. M. 137, §\,6 和 8。)} 也就是说，若 \(K\) 是任意域，\(\varphi(x)\) 是 \(x\) 的一个在 \(K\) 上不可约的多项式，则模 \(\varphi(x)\) 的剩余类系统形成一个域。如果给 \(x\) 的剩余类配以一个元素 \(j\)，那么在同构对应下，由多项式 \(f(x)\) 所代表的剩余类对应于元素 \(f(j)\)。由于所有能被 \(\varphi(x)\) 整除的多项式都代表零剩余类，\(\varphi(j)\) 就对应于零类；元素 \(j\) 因而可以符号地看作 \(\varphi(x)=0\) 的一个零点，并生成代数域 \(K(j)\)。重复这个过程得到 \(n\) 个共轭域 \(K(j), K(j'),\ldots,K(j^{(n-1)})\)。因此，特别地在代数函数中也可以谈论\emph{共轭元素}，\emph{而不离开纯算术理论}。

两个基域 \(R\) 和 \(K(z)\) \NFolio{14}{186}共有这样一个性质：在其中，所有\emph{整}量的系统是有定义的，分别为有理整数和一个不定元的整有理函数。这些整量具有如下特征性质：任意两个 \(a\) 和 \(b\) 都有一个\emph{最大公因子} \(d\)，它可表示为 \(ma+nb\) 的形式，其中 \(d,m,n\) 也都是 \(R\)（相应地 \(K(z)\)）中的整量；并且 \(d\) 正是可由这种形式表示的绝对值最小的数，相应地是次数最低的多项式。这一性质使有理整数（相应地，一个不定元的\emph{整}有理函数）\emph{可唯一分解为素因子}；关于代数域即扩域中整量的诸定理，就只以这一性质为基础。证明最大公因子存在的论证，也给出代数域的一个\emph{基本系统}，即一个\emph{整量的基}的存在性。因为如果只考虑由\emph{整}量组成的域的基，则其判别式成为一个有理整数，相应地成为一个不定元的整有理函数。每一个对应于绝对值最小的数（相应地，次数最低的函数）的基，都形成一个基本系统。

对基问题的更精确认识，在更一般的域中也是如此，是由\emph{模概念}的引入给出的。这个概念应当这样表述，使它包括文献中依元素性质不同而出现的各种定义。\emph{相对于一个基础整环 \(\mathfrak J\) 而言的模}，是指一个\emph{元素系统}，其中\emph{任意两个元素的差仍属于该系统，并且一个元素与 \(\mathfrak J\) 的任意量的乘积也仍属于该系统}。（若 \(\mathfrak J\) 由有理整数构成，则第二个要求是第一个要求的结果。）\srcfn{1)}{模概念归功于 Dedekind，他首先在数论第二版中引入数模（\(\mathfrak J=\) 为有理整数）；整系数线性型的模也隐含地包含在那里。在 Dedekind--Weber 中出现“函数模”，其元素由代数函数构成，而 \(\mathfrak J\) 由一个不定元的所有整有理函数构成。--- \(n\) 个不定元中的齐次型的模，更一般地说多项式的模，首先出现在 Hilbert（Annalen 36）中；\(\mathfrak J\) 由所有多项式构成，并且由于元素本身也是多项式，这个模落入我们的理想定义之下。Kronecker 的多项式“模系统”从基出发，而不是从抽象定义出发。}

凡是具有有限个元素的基、并且每个元素都能用 \(\mathfrak J\) 中的系数通过该基线性表示的模，称为\emph{有限的}（有限项的）；特别地，每一个一项模于是具有形式 \(c\cdot\alpha\)，其中 \(\alpha\) 表示基元素，而 \(c\) 遍历 \(\mathfrak J\) 中的所有量。\emph{若一个模的元素本身属于 \(\mathfrak J\)，则称它为 \(\mathfrak J\) 中的一个理想；}由此得到有限理想的概念，特别是一项理想（主理想）的概念。

\NFolio{14}{187}现在，关于整量和理想的所有基定理都建立在下列定理之上：

\emph{若 \(M\) 是相对于 \(\mathfrak J\) 的一个模，其元素由 \(n\) 个不定元中、系数在 \(\mathfrak J\) 中的线性型组成，并且 \(\mathfrak J\) 中的每个理想都是有限的，则 \(M\) 也是有限模。若特别地，\(\mathfrak J\) 中每个理想都是主理想，则 \(M\) 具有由线性无关的型组成的一个基。}\srcfn{1)}{该定理在文献中针对不同的系数领域 \(\mathfrak J\) 分别出现。关于有理整数，可比较例如 Hilbert, Zahlbericht §\,3 和 4；关于若干不定元中的多项式：Hilbert, Über die vollen Invariantensysteme: §\,2 末尾（Math. Ann. 42）。}

实际上，如果 \(M\) 的元素由 \(l(x)=a_1x_1+\cdots+a_nx_n\) 给出，那么系数 \(a_n\) 的全体遍历 \(\mathfrak J\) 中的一个理想；按假设，它具有形式 \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\)。属于 \(M\) 的线性型 $
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x)
$ 因此只依赖于 \((n-1)\) 个不定元；经过有限次重复，断言随之得出。若每一次都有 \(\varrho=1\)，那么该基由分别含 \(n,\ n-1\ldots1\) 个不定元的 \(n\) 个型组成，这给出非零型的线性无关性。

关于基本系统的定理，在各种情况下由此如下得出：

如果代数域由把整代数元素 \(\delta\) 添加到基域而得到，并且 \(\mathfrak J\) 表示基域中所有整量的全体，那么扩域中的每个整量都容许表示（例如参见 Zahlbericht §\,3）：\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\] 其中 \(a_i\) 是 \(\mathfrak J\) 中的量，而 \(\Delta(\delta)\) 表示 \(\delta\) 的判别式。因此，通过代换 $
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
$，所有整量的模变换为一个由线性型组成的模；于是在 \(\mathfrak J\) 中每个理想都是有限理想的所有情形中，得到基本系统的存在性。同一论证更一般地说明，扩域的整量领域中的每个理想都是有限理想。现在特别地，对于有理整数以及对于一个不定元的整有理函数，每个理想都是主理想；由此得到：在代数数域和一个不定元的代数函数域中，当 \(n\) 表示次数时，基本系统\emph{恰由 \(n\) \NFolio{14}{188}个量}组成。并且由于在这些域中，每个理想按上面所述都是有限理想，于是同时得到相对域的基本系统；一般来说，它将由比相对次数所指示的更多的量组成。\srcfn{1)}{按照 Steinitz 对线性型模的研究，其中 \(\mathfrak J\) 由一个（有限）代数数域的整数构成，当 \(\nu\) 表示相对次数时，\(\nu+1\) 个基元素已经足够（Math. Ann. 71, §\,4）。} 此外，如果 \(\mathfrak J\) 表示若干不定元的所有多项式的领域，那么 \(\mathfrak J\) 中每个理想也是有限理想；\srcfn{2)}{由 Hilbert 的模基定理（Math. Ann. 36）。这里为了一致性而称为理想的多项式模，通常被称作“型模”或简单称作“模”。Hilbert 关于这种模 \(N\) 是有限模的定理，也可归结为关于线性型的定理。事实上，设 \(f\) 是包含在 \(N\) 中的、\(\varrho+1\) 个不定元 \(\xi_1\ldots\xi_\varrho,\eta\) 的一个 \(n\) 次多项式，并且含有项 \(\eta^n\)（这总可通过线性变换达到）；那么 \(N\) 中的所有多项式都模 \(f\) 同余于可表示为如下形式的多项式：\(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\)；于是通过令 \(\eta^{n-i}=x_i\)，它们形成一个由线性型组成的模，而对于这个模，\(\varrho\) 个不定元的领域中的每个理想可以假定为有限的，因为对于\emph{一个}不定元情形如此。} 因而，对于若干不定元的代数函数域也得到基本系统的存在性，它又将由比次数所指示的更多的量组成。

\par\medskip\textbf{\protect\HistoryTarget{14-3}3. 代数数和代数函数的理想理论中的平行性和差异}
理想理论基本定理的证明，即每个理想都可以唯一地表示为素理想幂的乘积，可以对代数数和代数函数共同进行；它只基于这样一个性质：对于有理整数和一个不定元的函数，每个理想都是主理想。\srcfn{3)}{比较 Hurwitz: Über die Theorie der Ideale (Gött. Nachr. 1894) 引言中的一个说明。在 Weber 的代数学教科书中，证明按照 Kronecker 的方法，通过引入泛函，对两个域平行地进行。[Kronecker 理论和理想理论之间的联系由“扩展的 Gauss 定理”来中介；Hurwitz, 前引文]} 证明的要点在于表明：由一个理想 \(\frc\) 被一个理想 \(\fra\) 整除（也就是说，\(\frc\) 的每个元素都包含在 \(\fra\) 中），可推出乘积表示 \(\frc=\fra\cdot\frb\)。\srcfn{4)}{Dedekind（数论）特别强调了这一点；补篇 XI，定理 VII，§\,177；比较第 554 页的注。该定理利用的是所涉对象为\emph{代数}域这一事实；对于多项式的理想（模）它不再成立，那里最小公倍式取代乘积。} 在 Hurwitz 那里，这个证明依赖于“扩展的 Gauss 定理”，该定理说：如果一个整量 \(\omega\) \NFolio{14}{189}整除两个多项式 \(\varphi\) 与 \(\psi\) 的乘积的每个系数，那么它也整除 \(\varphi\) 和 \(\psi\) 的所有系数的乘积；在 Dedekind 那里，它依赖于一个与该定理等价的模定理。\srcfn{1)}{数论，补篇 XI；定理 VI，§\,173。Dedekind 指出了这两个定理的等价性（Über die Begründung der Idealtheorie, Göttinger Nachr. 1895）。}

进一步，可以共同定义补模的概念（Hensel 第 12 段），以及由此得到的分歧理想（基本理想，共轭差积）\(\mathfrak z\)（它的范数成为域判别式 \(D\)）；并且如下基本定理成立：\emph{分歧理想是所有主理想 \(F'(\delta)\) 的最大公因子}；这里 \(\delta\) 遍历该域的所有整量，而 \(F(\delta)=0\) 每次表示相应的不可约方程。由此得到：\emph{域判别式包含所有且仅包含那些能被一个素理想的平方整除的有理素数（相应地，\(z\) 的线性因子）}。对于 \(F'(\delta)\) 本身得到表示：\(F'(\delta)=\frf\cdot\mathfrak z\) 并取范数得 \(\Delta(\delta)=R^2\cdot D\) 这里 \(\frf\) 表示由 \(\delta\) 导出的环（阶，整环）的导子，也就是说，\(\frf\) 由所有这样的（整）量组成：它们与任意整量相乘之后，都能被模 \([1,\delta,\ldots\delta^{n-1}]\) 整除。\(R^2=\operatorname{Norm}\frf\) 表示把基 \(1,\delta\ldots\delta^{n-1}\) 变到一个整量基的代换行列式的平方。\srcfn{2)}{Dedekind, Über die Diskriminante endlicher Körper (Abhandl. der Gött. Ges. d. Wissensch. 第 29 卷, 1882)。那里为代数数给出的定义可以直接转移到代数函数；证明也几乎可以完全转移。D.--W. 中的证明顺序不同：见下文。关于所引定理，也比较 Zahlbericht, §\,31 和 32。（\(F'(\delta)\) 在那里被称为整数 \(\delta\) 的“共轭差积”。）}

进一步发展中的\emph{差异}由基域的特殊性质所决定。因此，在代数数的情形下，\emph{基域的元素同时也是指数}这一事实导致：分歧理想可以被恰以 \(e\) 次幂整除 \(p\) 的素理想 \(\frp\) 的高于 \((e-1)\) 次的幂整除（也就是当 \(e\) 被 \(p\) \NFolio{14}{190}整除时）；这又导致惯性域和分歧域的进一步概念，\srcfn{3)}{比较 Zahlbericht, §\,39--45。} 而这些在代数函数理论中没有类似物。最重要的是，由于基域中\emph{存在无穷多个常数}，对于代数函数而言，理想类数的有限性消失了，与确定类数相关的一切问题也随之消失。不过，在某种意义上，所有（超越的）素形式的领域\srcfn{1)}{Klein, Zur Theorie der Abelschen Funktionen (Ann. 36, 1890)。} 可以看作类域的一个超越类似物；因为在这里每个点由一个单独的型，即一个主理想，生成。

另一方面，基域 \(K(z)\) 中\emph{存在无穷多个常数}这一事实，对于代数函数导致了代数数中没有类似物的定理和问题。首先，由此在证明安排上得到某种简化；例如在 D.--W. 所给出的理想唯一分解为素理想的证明中，可以避免“扩展的 Gauss 定理”或与之等价的定理，而使用这样一个事实：每个线性型 \((z-c)\) 有无穷多个剩余类，即所有常数（而模一个素数的剩余类数是有限的）。\srcfn{2)}{D.--W. §\,9。比较第 212 和 213 页的注。}

进一步的事实是，任何以 \(z\) 的整有理函数为系数的多项式，模 \((z-c)\) 都分解成线性因子（对于整系数多项式模 \(p\)，这并不成立）；这一事实导致真正新的结果；即使不取所有常数而只取所有代数数，它也仍然成立。\srcfn{3)}{D.--W. 在引言中指出，在这种情况下整个理论仍保持完整。} 由此可得，\emph{每个素理想都是一次理想}；\srcfn{4)}{D.--W., §\,9, 第 7 段。} 进一步，\emph{域判别式 \(D\) 成为所有判别式 \(\Delta(\delta)\) 的交}，其中 \(\delta\) 遍历所有整量；\srcfn{5)}{D.--W., 第 224 页。} 这两点都与代数数相反。随后又由此得出，分歧理想是所有主理想 \(F'(\delta)\) 的交。

进一步的差异还由如下事实决定：对于代数数，\emph{有理数}域 \(R\) 这个基域是\emph{绝对特别的}东西，即包含在该域中的\emph{素域}（也就是说，由单位导出的域）；而\emph{基域 \(K(z)\)} 则是\emph{相对的}东西。任意非常数函数 \(\xi\) 都可以选作独立\emph{变量}；于是该域成为 \(K(\xi)\) 上的代数域。每个素理想 \(\frp\) 都是一次理想、因而每个函数模 \(\frp\) 都同余于一个常数这一定理，与可把任意函数取作独立变量的可能性结合起来，导致超出代数数的最重要概念，即纯算术形式的\emph{点概念}。（参见 Hensel 10a。）\emph{每个点在这里由一个与函数域同构的常数域来代表。}\srcfn{1)}{众所周知，若两个域可以一一对应，并且和、差、积、商也相互对应，则称它们“同构”。} 这样定义的点的全体形成“绝对 Riemann 曲面”。这个点定义只依赖于域，而不依赖于一个特殊变量。然而存在性证明是通过把某个函数选定为独立变量 \(z\) 来进行的；一个点 \(P\) 由一个素理想 \(\frp\) \NFolio{14}{191}生成，方法是给每个函数配以它模 \(\frp\) 的常数剩余；因此特别地，能被 \(\frp\) 整除的函数在 \(P\) 处为零，反之亦然。当 \(\frp\) 遍历 \(z\) 中的所有素理想时，由此得到使 \(z\) 为有限的所有点；其余点通过引入独立变量 \(\zeta=\frac{1}{z}\) 而出现，并对应于整除主理想 \(\zeta\) 的素理想。自然地，附属于点概念的概念也不能在代数数中有类似物；例如多边形、多边形类、多边形类的维数等概念。

还应注意，独立变量的自由选择导致对分解 \(F'(\vartheta)=\frf\cdot\mathfrak z\) 的另一种解释。也就是说，如果把 \(\vartheta\) 看作独立变量，那么相应地得到 \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\) 因为由 \(\vartheta\) 导出的环是相对于 \(z\) 和 \(\vartheta\) 对称定义的；于是 \(\frf\) 成为两个主理想 \(\frac{\p F}{\p z}\) 和 \(\frac{\p F}{\p\vartheta}\) 的最大公因子；\emph{导子 \(\frf\) 同时成为相对于 \(\vartheta,z\) 的“双重点理想”。}\srcfn{2)}{D.--W. 第 263 页。}

\par\medskip\textbf{\protect\HistoryTarget{14-4}4. 级数展开的算术基础与理想理论的关系} 在 Hensel--Landsberg 中，级数展开的超越辅助工具以及从函数论借来的点概念取代理想理论的位置。Hensel 最近为代数数和代数函数的级数展开给出的算术基础\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (Math. Zeitschr. 第 2 卷, 1918) 和 Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (Math. Zeitschr. 第 4 卷, 1919)。更详细的说明参见 Hensel 第 44 段及以下。} 因此可以看作理想理论的等价物。事实上，这个算术基础等于对每个素理想转到这样一个（超越）扩域中，在其中这个素理想成为主理想，从而通常的分解定理成立；并且只需对整除一个素数 \(p\)（相应地，一个线性函数 \NFolio{14}{192}\(z-a\)）的所有素理想实施这个考察。

首先引入一个超越扩域，它由按 \(z-a\) 的整数幂、相应地按 \(p\)（\(p\)-进数）的整数幂的所有级数展开组成，并且每次至多有有限多个负幂。在这个域中，定义代数数域或函数域的不可约方程分解为 \(\varrho\) 个不可约因子的乘积，对应于 \(p\)，相应地 \(z-a\)，分解为 \(\varrho\) 个“准素”理想 \(\mathfrak q_1,\ldots\mathfrak q_\varrho\) 的乘积。每个准素理想进一步表示为一个素理想的幂，\(\mathfrak q_i=\frp_i^{\,l_i}\) 这在 Hensel 那里对应于引入另一个相对于超越扩域为代数的域。并且在代数函数的情形中，这个域可以由一个纯方程定义；在代数数的情形中，更一般地，由一个代数可解方程定义。代数函数中的简化来自这样一个事实：这里没有惯性域和分歧域（比较第 3 段）。

在这些研究中出现的、关于一个素元素 \(\pi\) 的“终止级数”\srcfn{1)}{Neue Begründung \(\ldots\), 公式 (11)。}（而且它还不需要超越的收敛证明） \[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\] 其中 \(c_0\ldots c_{\sigma-1}\) 是常数，\(v_\sigma\) 表示该域的一个整元素，在 D.--W. 中以完全对应的形式出现。\srcfn{2)}{D.--W., 第 231 页和 §\,15。} 在那里，它从理想理论导出，并构成定义一个函数在一点处零化阶数（相应地变为无穷的阶数）的基础。

\par\medskip\textbf{\protect\HistoryTarget{14-5}5. 代数函数的算术理论与几何理论的比较。不同的不变性概念} 凡是\emph{仅由该域所刻画}的概念，都是“不变的”。在算术理论中，这种不变性一般已经由定义本身给出；定义是相对于域的\emph{所有}元素而说的，并不是相对于某个基或某个被突出出来的变量而说的。上面给出的点概念就是一个例子。相反，其余理论则从某个特殊变量或基出发，然后再证明该概念不依赖于这种特殊选择；这里的不变性变成了\emph{对于双有理变换的不变性}。

也就是说，设该域一方面由把代数元素 \(s\) 添加到 \(K(z)\) 而得到，另一方面由把 \(\sigma\) 添加到 \(K(\zeta)\) 而得到，其中 \(f(z,s)=0\)，相应地 \(F(\zeta,\sigma)=0\)，分别表示 \NFolio{14}{193}\(s\) 和 \(\sigma\) 的不可约方程；或者更一般地，由把有限多个元素添加到 \(K(\eta)\) 而得到，并具有相应的不可约方程 \(g(\eta,\tau_1)=0; g_2(\eta\tau_1\tau_2)=0\ldots\) 那么，按定义，所有元素都既可以由 \(z\) 和 \(s\) 有理地表示，也可以由 \(\zeta\) 和 \(\sigma\) 有理地表示，还可以由 \(\eta,\tau_1,\tau_2\ldots\) 有理地表示。特别地，\(z\) 和 \(s\) 因而可由 \(\zeta\) 和 \(\sigma\) 有理地表示，反过来也一样；同样，\(z\) 和 \(s\) 可由 \(\eta,\tau_1,\tau_2\ldots\) 有理地表示，反过来也一样。平面曲线 \(f(z,s)=0\) 因此通过“双有理变换”变为平面曲线 \(F(\zeta,\sigma)=0\)，或者也变为变量 \(\eta,\tau_1,\tau_2\ldots\) 的空间中由 \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\) 所定义的曲线。不变性于是表现为：为一条特殊曲线所作出的定义，对于由它经双有理变换得到的所有曲线（在任意多维空间中）都保持有效；也就是对于 Riemann 意义下同一个“类”的所有曲线都保持有效。这里，“点”被定义为一个相互关联的值系 \(z=a,s=b\)，因而 \(f(a,b)=0\)；在双有理变换下，这个点一般又变为 \(F(\zeta,\sigma)=0\) 的\emph{一个}相互关联的值系 \(\alpha,\beta\)，但在特殊情形中，当 \(a,b\) 是一个“奇异”点时，它可以对应于 \(F(\zeta,\sigma)=0\) 上的若干“点”；并且总可以指出一些曲线，使得 \(f(z,s)=0\) 的一个“奇异”点对应于有限多个简单点，这些简单点可以彼此分离，也可以相邻（奇点消解）。\srcfn{1)}{\hypertarget{de-noeth-p14-repeat-note}{}比较例如 Brill--Noether，第 6 节。关于“奇异”点的更精确信息见下一节。} 同样，一个点群又变为一个点群；而且，一旦把一个奇异点按适当变换下与之对应的简单点个数来计数，它的点数就是不变的。由于每条曲线都可以双有理地变换成只具有“普通重”点的曲线，\hyperlink{de-noeth-p14-repeat-note}{\textsuperscript{1)}}几何理论便只对这种特殊曲线发展其概念，然后再证明这些概念对于任何双有理变换都是不变的，即使这种变换会导致最一般的奇异点。

特别地，作为该“类”的一条特出曲线，除超椭圆情形外，可以引入 \((p-1)\) 维空间中的所谓“\(\varphi\) 的正规曲线”，它没有奇异点；这里各 \(\varphi\) 是齐次化后的 \(f(z,s)=0\) 的 \(p\) 条“\((n-3)\) 次伴随曲线”。把 \(f(z,s)=0\) 双有理变换为 \(F(\zeta,\sigma)=0\)，对应于 \NFolio{14}{194}\(\varphi\) 的一个线性变换，所以这里涉及的是射影意义下的不变性。把域的一切函数表示为 \(\varphi\) 的有理函数，在几何理论中称为“不变表示”。\srcfn{1)}{比较例如 Brill--Noether，第 8 节。对于若干变量的代数函数，尚未处理不变性是否可归结为对于线性变换的不变性这一问题。}

因此，\(\varphi\) 的\emph{线性系}，或者由它们所截出的“特殊群”的线性系，在每一个双有理变换下都变为自身，因而仅由该域所刻画。它对应于算术理论中的微分类；在那里，不变性又直接显现在定义中，而定义是由相对于域的\emph{每一个}函数作为独立变量的性质给出的。

\par\medskip\textbf{\protect\HistoryTarget{14-6}6. 比较的继续。奇异点} 由于点概念的理解不同，曲线的“奇异点”在代数几何理论中造成特殊困难，却在算术理论的奠基中根本不出现；因而“伴随函数”也不像在几何理论中那样是构造算术理论所必需的，而是属于理论中特殊的较高部分。另一方面，在几何理论的奠基中，分歧点并不出现；事实上，在 Aronhold 正规形中表示积分时（Hensel 第 27 段，公式 80），它们也消失了。

第 5 节给出的奇异点定义可以表述如下：\(f(z,s)=0\)（相应地，高维空间中的一条曲线）在 \(z=a,s=b\)（相应地 \(z=a; s_i=b_i\)）处\emph{有一个奇异点，如果这个值系由绝对 Riemann 曲面的多于一个点}（算术意义下的点）\emph{取到；或者如果它在一个或若干点处以较高阶取到}。在后一种情形中，这是 \(z\) 的分歧多边形以及 \(s\) 的分歧多边形上的一个点；这对应于几何理论中的“相继点”；这个点成为 \(f(z,s)=0\) 的一个（高阶）尖点（相应地，高维空间中曲线的尖点）。

由于按假设，域的任意函数 \(\eta\) 都可以由 \(z\) 和 \(s\) 有理地表示，因此，由同构性可知，绝对 Riemann 曲面上使 \(z=a,s=b\) 成立的每个点，都是这样得到的：给每个由 \(z\) 和 \(s\) 表示的函数 \(\eta\) 配以它在 \(z=a,s=b\) 时的值。因此，为了使这个点是\emph{奇异的}，必须至少存在\emph{一个}函数 \NFolio{14}{195}\(\eta\)，它在 \(z=a,s=b\) 时取多个值，或者多次取同一个值系。而由于可由 \(z\) 和 \(s\) 有理表示，这只能在下列情形发生：在该表示中，\emph{分子和分母}在 \(z=a,s=b\) 时\emph{同时为零}。由此可知，\emph{上述定义与通常的定义相同，即} \(f\)、\(\frac{\p f}{\p z}\) \emph{和} \(\frac{\p f}{\p s}\) \emph{在} \(z=a,s=b\) \emph{时为零}。因为在这种情形中 \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) 就是所说类型的函数，它在 \(z=a,s=b\) 时为多值；而在相反情形中，每个函数，即使成为 \(0/0\)，也只取一个值。

在算术点概念下，奇异点不能出现，因为只要有\emph{一个}函数被指定了不同的值系，两个点就被看作不同。但是，即使在作为算术点概念基础的理想理论中，奇异点概念也不会出现，这是因为人们总是同时考察该域所有整量的\emph{全体}。设 \(\delta\) 关于 \(z\) 是代数整的，则 \(F(z,\delta)=0\) 在有限部分中的所有奇异点，都（按第二个定义以及第 3 段末尾）由“双重点理想” \(\frf\) 生成。现在，由基本定理可知，分歧理想 \(\mathfrak z\) 是所有主理想 \(F'(\delta)\) 的最大公因子；于是对于每个素理想 \(\frp\)，都可以给出一个 \(\delta\)，使得相应的 \(\frf\) 不被 \(\frp\) 整除；从而，由于 \(\frf\) 是 \(F'(\delta)\) 和 \(F'(z)\) 的最大公因子，两个主理想 \(F'(\delta)\) 与 \(F'(z)\) 中至少有一个不被 \(\frp\) 整除。因此，\emph{不存在一个值系，使所有 \(F'(\delta)\) 和 \(F'(z)\) 同时消失}；因而值系 \(z=a,\delta_i=b_i\) 只在绝对 Riemann 曲面的\emph{一个}点处被取到；\emph{该域的整代数函数的全体}（可把它解释为无穷多维空间中的一条曲线）\emph{在有限部分没有奇异点}；而在理想理论中，考虑的又只有有限值。

但是，所有整量的基函数 \(\omega_1\ldots\omega_n\) 也同样在有限部分没有奇异点。因为按照上文，一个与所有\emph{整}函数同构地对应的常数系，已经\emph{唯一地}确定了算术意义下的每个点。因此，如果由任意\emph{整}函数 \(s_i\) 定义的一条“空间曲线”在 \(s_i=\alpha_i\) 时在有限部分有一个奇异点，那么必定至少有\emph{一个整}函数 \(\eta\)，在 \(s_i=\alpha_i\) 时取多个值系。现在若 \(\omega_1\ldots\omega_n\) 表示所有整量的一个基，则由于 \(\delta=a_1\omega_1\ldots+a_n\omega_n\)，其中 \(a_i\) 是\emph{整}有理的，\(\omega\) \NFolio{14}{196}的每个值系只对应于 \(\delta\) 的\emph{一个}值系；因此，由 \(\omega_1\ldots\omega_n\) 定义的空间曲线在有限部分不能有奇异点；并且\emph{绝对 Riemann 曲面上使 \(z\) 为有限的每个点，已经由一个同构地对应于各 \(\omega\) 的常数系唯一地定义。基函数正是那些在 \(s_i=\alpha_i\) 时成为多值的函数 \(\eta\)。}因此，通过引入整量的基，例如代替一个基 \(1,\delta\ldots\delta^{n-1}\)，奇异点的困难就被绕开了。

在几何理论中，唯一地生成绝对 Riemann 曲面的所有点这一任务，更一般地说，构造在给定点处变为无穷大的所有函数这一任务，是借助伴随型及其商来完成的。若 \(\psi=0\) 在基曲线 \(f(z,s)=0\) 的每个 \(i\) 重点处至少有一个 \((i-1)\) 重点，则型 \(\psi\) 称为伴随的；较高的奇异点首先要被消解为普通多重点。上面已经说明，对于\emph{最一般的函数 \(\eta=\frac{\psi}{\chi}\)，在 \(f(z,s)=0\) 的一个奇异点处，分子和分母总要为零}；至于它们必须是伴随的，则由处处有限的微分来考察可知。反过来，伴随条件对于构造最一般函数也是充分的，这由以后还要更详细讨论的“剩余定理”说明。因此，伴随函数代替了算术理论中的基函数。

在算术上，一个\emph{伴随型}对应于该域中一个\emph{可被“双重点理想” \(\frf\) 整除的函数}的分子；这里假定奇异点全都位于有限部分，这总可以通过变换达到。由此可以形式地看出，\emph{基量 \(\omega_1\ldots\omega_n\) 可以表示为伴随型的商}，并且由此得到\emph{不同表示方式之间的关系}，如下：

令 \(R(z)\) 表示把一个基 \(1,\delta\ldots\delta^{n-1}\) 代换到一个基 \(\omega_1\ldots\omega_n\) 中的代换行列式。反过来，每个 \(\omega\) 都可表示为 \(z\) 与 \(\delta\) 的一个整函数除以 \(R(z)\) 所得的商：\(\omega_i=\frac{G_i(z,\delta)}{R(z)}\) 因此，由于 \(R(z)\omega_i\) 属于由 \(\delta\) 导出的环，按导子的定义，\(R(z)\) 可被 \(\frf\) 整除 [从 \((R(z))^2=\operatorname{Norm}\frf\) 只能推出 \((R(z))^2\) 的这种可整除性]。现在，由于 \(\omega_i\) 作为一个整函数，对于所有有限的 \(z\) 都保持有限，所以分子函数 \(G_i(z,\delta)\) 也必须可被 \(\frf\) 整除；\emph{因此所有 \(\omega_i\) \NFolio{14}{197}的分子和分母都是伴随的。}而由 \(\omega\) 的这个表示，又得到该域一切函数都可由伴随型的商来表示。

按照前文，\emph{几何理论}可以刻画为\emph{由一个量 \(\delta\) 导出的环的理论}（阶），这与同时考察\emph{所有}整量的算术理论相对。因此很清楚，环的导子------也就是奇异点------起着决定性的作用。还可以指出环（阶）的算术理论与几何理论之间的更多类比。例如，在与伴随曲线相交时，几何理论从来不把落入奇异点的交点计入，而只考察与这些点不同的点群。与此对应的是，Dedekind\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers. (Festschrift Braunschweig 1877); §\,3--5。（这些段落中为代数数陈述的定理，逐字适用于一变量代数函数。）} 只考察那些与导子理想 \(\frf\) 互素的环理想，并且对于理想的这个领域建立所有整除律，包括唯一分解为素理想。

作为几何理论基础的“代数函数基本定理”\srcfn{2)}{M. Noether, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. 第 6 卷 (1873).}，或者至少它的一个直接推论，在某种意义上也在环的算术理论中有一个类似物。这个定理给出可表示性 \[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\] 的条件，其中所有出现的量都是 \(s,z\) 中的整有理函数（更一般地，是 \(x_1x_2x_3\) 中整且齐次的）。由这些条件可知，\srcfn{3)}{Brill--Noether, 第 55 段.} 由于 \(f(z,s)=0\)，当商 \(\frac{\psi}{\varphi}\) 相对于 \(f\) 是伴随的时，它总等于一个整有理函数 \(B(z,s)\)。与此对应的是第 3 段的定理，它是所有这些比较的基础：由 \(\delta\) 导出的环的导子 \(\frf\) 等于 \(f(z,\delta)=0\) 的双重点理想。因为按导子的定义，任何可被 \(\frf\) 整除的代数整量都属于该环，因而可以整地并且有理地由 \(z\) 与 \(\delta\) 表示；而所引定理则说，这样的量是一个伴随函数。\srcfn{4)}{这里依照 Dedekind 始终假定 \(\delta\) 是\emph{整}代数量（这总可以通过变换达到）。与几何更精确对应的情形 \(f(z,s)=0\)，其中 \(s\) 也可以代数分式地依赖于 \(z\)，由 Hensel--Landsberg 处理；比较 Hensel 第 26 和 29 段。}

\par\medskip\textbf{\protect\HistoryTarget{14-7}7. 剩余定理与理想理论诸定理之间的比较} \NFolio{14}{198}刚才提到的“代数函数基本定理”的推论，在几何理论中直接导向“剩余定理”，从而导向整个几何理论赖以建立的基础。然而，在某种意义上，剩余定理又比其余基础更初等，因为它可以在算术上表述为理想唯一分解为素理想的直接推论，或者更确切地说，表述为这个分解定理所依据的事实的直接推论；因而它并不依赖于较高的环理论。人们如下达到这种算术表述。

假设基曲线 \(f(z,\delta)=0\)------这总能通过变量的分式线性变换达到------具有如下性质：奇异点和所考察的有限多个点群都位于有限部分；并且还假设 \(\delta\) 关于 \(z\) 代数整，这也总能通过随后在变量中作整的线性变换来达到。于是，对应于生成绝对 Riemann 曲面上一点 \(P\) 的素理想 \(\frp\)，在此点处 \(z=a,\delta=b\)，有 \(f(z,\delta)=0\) 上的点 \(z=a,\delta=b\)；更一般地，一个理想 \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) 生成由点 \(z=a_i,\delta=b_i\) 以及相应重数组成的点群；\(f(z,\delta)=0\) 上位于有限部分的所有点都以这种方式生成。由于在一点 \(P\) 处，所有可被 \(\frp\) 整除的函数 \(g_1,g_2\ldots\) 都消失，而反过来，这些函数 \(g\) 的全体生成理想 \(\frp\)，所以 \(f\) 上相应的点就是 \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\) 与 \(f=0\) 的交；对应于一个理想 \(\fra\) 的点群也是如此。事实上，按每个理想都是两个主理想的最大公因子这一定理，总有两条这样的曲线足以截出一个点群。特别地，对应于一个主理想的点群由\emph{一条}曲线 \(g(z,\delta)=0\) 截出，反过来也一样；主理想对应于完全交。

在几何理论中，两个点群 \(A\) 和 \(B\) 称为\emph{余残的}，如果它们可由同一个点群 \(R\) 补成一个完全交。如果这些点群分别由理想 \(\fra,\frb,\frr\) 生成，那么这些理想之间有关系 \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\) 这表明理想 \(\fra\) 和 \(\frb\) \emph{等价}。反过来，从两个理想的等价 \NFolio{14}{199}\(\fra=\eta\frb\)，根据每个理想都可以通过乘以另一个理想而变为主理想这一定理，总能得到这个关系；\srcfn{1)}{比较 Dedekind，数论 §\,181；也就是说，若选择 \(\frr\) 使 \(\fra\frr\) 成为主理想 \((\alpha)\)，则 \(\frb\frr=\eta^{-1}\cdot(\alpha)\)；并且由于 \(\frb\frr\) 只含整量，\(\eta^{-1}\cdot(\alpha)\) 也如此，所以它也成为一个主理想 \((\beta)\)。}\emph{等价理想和余残点群因此是同一概念。}

\emph{剩余定理}现在说：\emph{如果 \(A\) 和 \(B\) 是余残的，那么它们可以由具有相同剩余（在奇异点之外）的伴随曲线截出。}由于一个函数的零点和极点总是余残的，这同时证明了该域最一般的函数可表示为伴随型的商。用理想理论的语言来说，剩余定理简单地归结为：除了 \(\fra\) 和 \(\frb\) 之外，\(\fra\frf\) 和 \(\frb\frf\) 也等价，其中 \(\frf\) 表示双重点理想。因为如此一来，按上文，总存在一个理想 \(\frm\)，使得 \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) 成为主理想；\(\alpha=0\) 和 \(\beta=0\) 就是分别截出点群 \(A\) 和 \(B\)，或者说截出它们不同于奇异点的部分点群 \(A'\) 和 \(B'\) 的伴随曲线。\srcfn{2)}{若 \(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\)，其中 \(\fra_1,\frb_1,\frf_1\) 两两互素，则已经有 \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) 成为主理想，其中 \(\mathfrak n\) 与 \(\frf\) 互素。因为每个理想都可通过乘以一个与给定理想互素的理想而变为主理想（D.--W. 第 214 页；或数论，§\,178，定理 XI）。} 因此，剩余定理的证明在算术上包含在把点指派给素理想的可能性中，也包含在如下证明中：等价理想可通过乘以同一个理想而变为主理想。

余残点群不必由同样数目的点组成，正如等价理想不必具有同样的次数。例如，所有主理想都是等价的，而由完全交生成的所有点群都是余残的。与等价多边形（除子）\srcfn{3)}{一个多边形 \(A\) 由绝对 Riemann 曲面的有限多个点组成；两个多边形 \(A\) 和 \(B\) 称为等价的，如果它们是某个函数 \(\eta\) 的零点和极点；此时 \(\eta\) 允许用多边形商表示为 \(\eta=\frac{A}{B}\)。（D.--W. §\,17 和 18。）} 相比的这种差异，可由如下事实解释：那些使 \(z\) 变为无穷的点，并不由 \(z\) 中的素理想生成。在把函数表示为理想商 \(\eta=\frac{\fra}{\frb}\) 时，这种表示陈述了 \(\fra\) 与 \(\frb\) 的等价，因此 \(\eta\) 的那些 \(z\) 变为无穷处的零点或极点并不出现。比如主理想 \((\alpha)\) \NFolio{14}{200}成为对应于整函数 \(\alpha\) 的\emph{零点}的那些素理想的乘积；\(\alpha\) 的极点不出现，因为 \(\alpha\) 只在 \(z\) 变为无穷的点处变为无穷。在这个意义上，理想理论正是几何理论中\emph{型的理论}的精确类似物，在后者中也只有零点而没有极点。

从型到函数的过渡，在几何上通过取同阶型的商来实现；在算术上，这对应于从理想类过渡到不变地定义的多边形（除子）类。因为这里不再有任何变量被区别出来，函数由多边形商表示时便给出\emph{所有}零点和极点。理想类（余残点群的类）与多边形类的关系如下：若 \(\mA\) 和 \(\mB\) 是由理想 \(\fra\) 和 \(\frb\) 生成的多边形，\(\mN\) 是 \(z\) 变为无穷的点的多边形，即 \(z\) 和 \(z\) 的整函数的分母多边形，那么由 \(\fra\) 与 \(\frb\) 的等价推出 \(\mA\) 与 \(\mB\) 的等价，当且仅当 \(\fra\) 与 \(\frb\) 具有同样的次数；一般地，只推出 \(\mA\mN^\varrho\) 与 \(\mB\mN^\sigma\) 的等价，\((\varrho\ne\sigma)\)。因此，把理想（相应地余残点群）划分为类，就是把无穷多个多边形类合并为一个类；也可以把它理解为按 \(\mN\) 的一个幂取模来划分多边形。\srcfn{1)}{Hensel--Landsberg，第 25 讲，第 438 页。--- 若把两个变量 \(z\) 和 \(s\) 表示为多边形商，就可以把这理解为分别对这些变量作二元齐次化；如果特别选择 \(z\) 和 \(s\)，使它们具有同一个分母多边形，那么就得到几何中通常的三元齐次化。}

对于由不同数目的点组成的余残点群，剩余定理只出现在纯几何问题中。在应用于代数函数时，事实上只出现对应于多边形类的情形，也就是同数目点的余残点群情形。由一个点群生成的“完全线性系”，即与这个点群余残且具有同样点数的点群全体，正好对应于由相应多边形生成的多边形类；“两个完全系之和”和“两个多边形类之积”这些概念也相互一致。这样的完全系只含有限多个线性无关的点群，是剩余定理的直接后果；该定理把这个系的维数，即线性无关点群的个数，化归为所有通过剩余群、任意但固定阶数的伴随曲线的维数。为了达到对这个维数的实际确定，即 \NFolio{14}{201}Riemann--Roch 定理，几何理论首先从剩余定理推出“约化定理”（关于固定点的定理）；\srcfn{1)}{Brill--Noether, 第 58 段.} 再由此推出 Riemann--Roch 定理。

完全相应地，算术理论表明每一个多边形类都是有限维的，并通过整量的一种特殊基，即由补模定义的正规基，来确定其维数；因此它把 Riemann--Roch 定理作为补模与分歧多边形之间联系的结果而得到。在 D.--W. 的表述中，也出现了约化定理，\srcfn{2)}{D.--W., §\,30, 第 2 段.} 不过并不像在几何理论中那样作为基础。由于第 6 段所提到的基与伴随函数之间的对应，在这里也可以确立两种理论中辅助工具的某种对应。概括地说，两种理论中的概念形成在本质上是相合的，尽管除表述外，它们在安排上有所不同。这两种理论彼此独立地产生，几何理论早了十年。还应指出，Riemann--Roch 定理最初在 Riemann 和 Roch 那里，也在 Weierstrass 那里，是作为秩定理出现的；所涉及的是矩阵 \((\varphi_i(x_\varkappa))\) 的秩，其中 \(\varphi\) 遍历 \(p\) 条 \(n-3\) 次伴随曲线，而 \(x\) 遍历剩余群的点。

\par\medskip\textbf{\protect\HistoryTarget{14-8}8. 代数函数和代数数中的超越问题} Hilbert 特别指出了代数函数和代数数中的超越问题之间的类似；\srcfn{3)}{Mathematische Probleme, 问题 12.（Göttinger Nachrichten 1900）。} 这些本质上是存在性问题。因此，Riemann 关于给定 Riemann 曲面（因而也给定分歧点）时代数函数存在性的问题，对应于具有给定群和判别式的代数数域存在性问题。\srcfn{4)}{由此提示的、从群出发处理代数函数的方法，由 R. König 作为更一般问题的特殊情形完成；特别参见：Riemannsche Funktionen- und Differentialsysteme in der Ebene（J. f. M. 第 148 卷）以及 Math. Ann. 78, 79。在 König 那里，取代代数域的是一个相对于 \(K(z)\) 的特殊有限模：这里只有“类性质”。} 在代数函数的情况下，存在性证明可以一般地进行；而在代数数域范围内，它只对特殊基域（有理数、二次数域）并且只对 \NFolio{14}{202}Abel 群成功。\srcfn{1)}{只有三次和四次方程中出现的群的简单情形，以及八次方程中的若干极特殊群，能对任意基域处理：G. \emph{Bucht}, Über einige algebraische Körper 8. Grades（Arkiv f. Math., Astron. och Physik, 第 6 卷, 第 30 号）。也参见 E. Noether, Gleichungen mit vorgeschriebener Gruppe 以及其中引用的 Seidelmann 的学位论文（Math. Ann. 78）。} 这里涉及 Kronecker 定理，即每个有理数域上的 Abel 数域都可由单位根域组合而成，以及 Fueter\srcfn{2)}{Math. Ann. 75。} 和 Hecke\srcfn{3)}{Math. Ann. 76。} 关于相对 Abel 数域的相应定理。因此，所寻求的数域实际上由一种超越手段，即指数函数、模函数，提供出来；这与代数函数情形下的纯存在性证明相反。

在代数函数的存在性证明之前，先有处处有限积分的存在性。与此类似的是，代数数域中相对于一个素数 \(l\) 定义的“奇异准素数”的存在性；它们的 \(l\) 次根相对不分歧，并且提供类域的第一批构件。\srcfn{4)}{Furtwängler, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67 和 72。} 这个存在性证明借助一个定理来进行，而且这种帮助是本质的：在数域中总存在具有给定剩余特征的素理想；因此，这个定理可以看作边值问题的类似物，而处处有限积分的存在性正是以边值问题为基础。

处处有限积分给出一种超越判准，用以判定两个多边形是否属于同一类，也就是说，两个同数目的点群是否余残；这是通过 Abel 定理给出的，该定理说，沿“余残路径”所取的第一类积分为零；或者也可以通过相应的微分定理及其逆命题给出。\srcfn{5)}{例如参见 M. Noether（Ann. 37）中的表述。由于剩余定理在历史上是由 Abel 定理发展出来的，几何理论沿用积分和的说法，谈论点群和线性系的“和”；这与算术理论中类的“积”相对。}

作为代数数域中 Abel 定理的类似物，必须取“\(l\) \NFolio{14}{203}次幂剩余的互反律”；它对于该域本身，或至少对于一个适当的扩域，给出两个理想属于同一类的判准。其内容也可以表述为：在这个扩域中，奇异准素数相对于同一类的所有理想具有相同的剩余特征。后一事实在该域本身中也成立，但在那里它并不与互反律重合。\srcfn{1)}{Furtwängler, 前引文, Annalen 67（参见引言）。}

最后，Hensel 的 \(p\)-进数理论提供了代数函数幂级数展开的类似物；关于这一点，请参看 Hensel 的报告。

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\PaperStart{15}{1919}{二元型的整系数不变量系统的有限性}\NFolio{15}{138}
\setcounter{footnote}{0}
\Example{5}
\begin{center}
{\Large\bfseries 15. 二元型的整系数不变量系统的有限性}\par
\vspace{1em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1919，第 138--156 页
\end{center}

\vspace{6em}
\begin{center}
作者\par
\vspace{0.5em}
埃米·诺特（哥廷根）\par
\vspace{1em}
由 F. Klein 在 1919 年 3 月 27 日的会议上提交。
\end{center}

\makeatletter\tagsleft@true\makeatother

以下作为已知有限性定理的推广，证明如下定理：\emph{一个二元基本型系统的所有整系数整不变量，都是其中有限多个不变量的整系数整有理函数。} 这里照通常用法，“不变量”始终指一个基本型或一个基本型系统的整有理不变量，也就是相对于由所有线性变换构成的群所诱导的系数变换而言的不变量。

证明依赖于对 Mertens--Hilbert 有限性证明在整系数方面的加强\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889；D. Hilbert, \emph{Math. Ann.} 第 33 卷 (1889) [署期 1888 年 3 月]。这两个证明是在 Mertens, Crelle 第 100 卷之后彼此独立产生的，在内容上相一致。}。这个有限性证明可作如下刻画。把基本型分解成它们的线性因子------更准确地说，给每一个基本型配上一个线性型的乘积------，这样，每个不变量 \(I\) 就变成这些线性型的不变量，从而变成齐次化根的函数。这个函数必须满足三个条件：1) 不变性条件，2) 权条件，3) 对称性条件。条件 2) 和 3) 对于 \(I\) 在基本型的系数中成为整有理的是必要的。条件 \NFolio{15}{139}1) 通过把 \(I\) 表示为线性型的行列式的整有理函数来满足；条件 2) 通过不取单个行列式，而取它们的某些幂乘积作为新的自变量来满足。条件 3) 这时只是说 \(I\) 成为若干行量的整有理对称函数，并且反过来，每一个这样的若干行量的对称函数都成为基本型的不变量。\emph{因此，这些行量的初等对称函数给出完备系统。}

如果只考虑整系数不变量，那么条件 1) 可以像上面一样满足，只要对于线性型的不变量证明了更精确的定理：\emph{二元线性型的所有整系数不变量，都是这些线性型的行列式的整系数整函数}。我在 §\,3 中证明事实确实如此，其形式是：这些行列式之间模任意一个素数的所有关系的全体，与所有恒等关系的全体相一致；也就是说，与这些关系相应的模，在模每一个素数之后仍为素模。这个证明是通过关于二次型之模规范化剩余类来完成的，这些二次型对应于行列式之间的二次关系；它们由此表明是该模的整系数基，而且对模每一个素数都是如此，而此前只在忽略整系数性时才知道它们是模基。

为满足条件 2)，不需要任何改变，因为引入幂乘积并不影响数值系数。条件 3) 现在说 \(n_1!\ldots n_\mu! I\)（其中 \(n_1,\ldots n_\mu\) 是各个基本型的次数）成为若干行量的整系数对称函数；反过来，这些行量的每一个整系数对称函数都成为整系数不变量。但是，容易证明，这些行量的整系数对称函数具有一个整系数基，不过仅用初等函数已不再足够。于是应用 Hilbert 关于整系数模基的定理，也给出这些 \(I\) 本身的一个整系数基。

§\,1 汇集与条件 1)、2)、3) 相对应的特殊有限性定理，有限性证明随后在 §\,2 中由这些定理推出。与条件 3) 相对应的特殊有限性定理同时还给出\emph{由整系数或代数整系数代换构成的有限群的整系数不变量的有限性}，这在 §\,4 中再作简要说明。

\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,1. 特殊有限性定理.}\end{center}\nopagebreak[4]\par\smallskip

\NFolio{15}{140}我首先陈述以下特殊有限性定理；它们将用于满足引言中提到的不变性、权和对称性条件。

\textbf{I.} \emph{二元线性型系统的每一个整系数不变量，都是这些线性型的行列式的整系数整有理函数}（证明将在 §\,3 中给出）。

\textbf{II.} \emph{设 \(\frS\) 是 \(n\) 个变量的非负指数幂乘积的一个系统，它与任意两个幂乘积 \(f\) 和 \(g\) 一起也含有它们的商，只要这个商关于变量是整的；则它有一个由 \(\frS\) 中的函数组成的有限乘法基 \(f_1,\ldots,f_k\)，使得对于 \(\frS\) 中每个 \(f\) 都有表示 \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\)，其中指数 \(\lambda_1,\ldots,\lambda_k\) 非负。}

事实上，由 Hilbert 的模基定理，存在 \(\frS\) 中有限多个函数，记为 \(f_1,\ldots,f_k\)，其中每一个都确实含有 \(x\)，使得 \(\frS\) 中每个非常数 \(f\) 都属于由它们导出的模：\(f\equiv0\modu{(f_1,\ldots,f_k)}\) 由此，对于每个 \(f=x_1^{i_1}\cdots x_n^{i_n}\)，至少有一个 \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) 使得 \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\)。在表示 \[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\] \srcfntext{1)}{这个表示也可以直接证明，由此反过来又得到 Hilbert 定理：参见 P. Gordan: Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899。这个表示的另一个直接证明，并由它也导出定理 II，见 A. Ostrowski: Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen (\emph{Math. Ann.} 78, 1916) §\,2,1 和 §\,3,2。§\,2 所用定理 II 的特殊情形，即指数遍历一个丢番图方程组的所有非负解的情形，已经见于 Gordan-Kerschensteiner: \emph{Vorlesungen über Invariantentheorie}, 第 I 卷, 第 199 页。} 中，因假设，\(A\) 属于 \(\frS\)，但它在变量中的次数低于 \NFolio{15}{141}\(f\)。所以有限次重复这个论证即得断言（为了使表示也适用于 \(f=1\)，只须把所有指数 \(\lambda\) 都置为零）。

\textbf{III.} \emph{\(n\) 行量的所有整系数整对称函数，都是其中有限多个函数的整系数整函数。}

因为，令 \(\tau_1(x),\ldots,\tau_n(x)\) 表示不定元 \(x_1,\ldots,x_n\) 的初等对称函数，则对每一个指数 \(k\) 都有恒等式 \[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\] 其中 \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) 是 \(\tau(x)\) 的整系数整函数。若 \(x_i,y_i,\ldots,z_i\) 是第 \(i\) 行的元素，则借助这些恒等式以及对 \(y,\ldots,z\) 的相应恒等式，所有特殊的（单部的）对称函数 \[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\] 都成为以下有限多个函数 \[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n;\;0\le b<n;\;\ldots\;0\le c<n)
\] 以及初等对称函数 \(\tau(x),\tau(y),\ldots,\tau(z)\) 的整系数整函数。\srcfn{1)}{Hilbert 在前引文中把幂和而不是 \(\tau(x),\ldots,\tau(z)\) 纳入基中，这样基也只由单部的函数组成，但表示的整系数性便丧失了。} 若考虑 \(n\) 行量的最一般的对称函数这一下面不会出现的情形，则同样可证明，函数 \[
\begin{gathered}
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
        \\
        (0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots\;0\le c_\lambda<n),
\end{gathered}
\]（其中 \(i_1,i_2,\ldots,i_n\) 遍历所有置换）与 \(\tau(x),\tau(y),\ldots,\tau(z)\) 一起构成一个整系数基。

\textbf{IV.} \emph{设 \(F_1(x),\ldots,F_k(x)\) 是 \(x_1,\ldots,x_n\) 的整系数整函数；\(a\) 是固定整数。那么，所有在 \(x\) 中成为整系数的函数 \(\frac{G(F)}{a}\)（其中 \(G\) 表示整系数整函数），都是其中有限多个函数的整系数整函数。}

事实上，由 Hilbert 的整系数模基定理，对每个这样的 \NFolio{15}{142}\(\frac{G(F)}{a}\) 都有表示 \[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\] 其中 \(A_1,\ldots,A_\varrho\) 是 \(F\) 的整系数整函数，并且 \(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) 属于该系统。因此函数 \[
        F_1=\frac{aF_1}{a};\ldots;F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\] 构成所要求的基。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,2. 二元整系数不变量的有限性.}\end{center}\nopagebreak[4]\par\smallskip

令 \(x,y\) 为服从带不定系数的变换 \srcnumdisplay[3.6em]{(1)}{x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y'
} 的二元变量，并令 \(f\) 为一个二元基本型，其系数是不定元。于是由 (1)，\srcnumdisplay[3.6em]{(2)}{f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
} 如所周知，\(f\) 的一个整系数不变量是指一个整系数整函数 \(I(a)\)，满足 \srcnumdisplay[3.6em]{(3)}{I(a')=|s_{ik}|^\varrho I(a),\qquad \text{（关于 \(a,s_{ik}\) 恒等）}\srcfnmark{1)};
} \srcfntext{1)}{如果像不变量理论中常做的那样用二项式系数书写 \(f\)，即 \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\)，那么所有整系数不变量 \(I(b)\) 的领域相对于 \(I(a)\) 的领域扩大，而这里使用的有限性推理失效；\(I(b)\) 不再是根的整系数函数。}；基本型系统的整系数不变量相应地定义，此时还可以把关于每一个基本型的系数的齐次性纳入定义，因为其余的不变量都可由这些分别齐次的不变量以整系数线性地组合而成。

除 (2) 外，我现在再考虑一个\emph{特殊的}二元型 \(g\)，即 \(n\) 个线性型的乘积，其系数也仍是\emph{不定元}：\srcnumdisplay[3.6em]{(4)}{\begin{aligned}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n(\alpha,\beta)y^n\notag\\
         &=(\alpha'_1x'+\beta'_1y')(\alpha'_2x'+\beta'_2y')\cdots(\alpha'_nx'+\beta'_ny')\notag\\
         &=\sigma'_0x'^n+\sigma'_1x'^{\,n-1}y'+\cdots+\sigma'_ny'^n,
\end{aligned}
} 因此 \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) \NFolio{15}{143}表示齐次化的初等对称函数，而变换后的系数 \(\sigma'_i\) 等于 \(\sigma_i(\alpha',\beta')\)。

由于这些初等函数代数无关，每一个关系 \srcnumdisplay[3.6em]{(5)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{关于 \(\alpha,\beta\) 恒等}]
} 都对应于另一个关系 \srcnumdisplay[3.6em]{(6)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{关于 \(\sigma_0,\ldots,\sigma_n\) 恒等}],
} 从而对于不定元 \(a_0,\ldots,a_n\)，有 \srcnumdisplay[3.6em]{(7)}{G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{关于 \(a_0,\ldots,a_n\) 恒等}].
}

现在，\(f\) 的每个整系数不变量 \(I(a)\)，通过代换 \(a_i=\sigma_i(\alpha,\beta)\)，对应于 \(g\) 的一个整系数不变量 \(I(\sigma)=H(\alpha,\beta)\)，其中 \(H\) 成为 \(\alpha,\beta\) 的整系数函数。对这个不变量，关系 (3) 成为 \srcnumdisplay[3.6em]{(8)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{关于 \(\sigma,s_{ik}\) 恒等}],
} 而由于 \(\sigma'=\sigma(\alpha',\beta')\)，由 (8) 得出 \srcnumdisplay[3.6em]{(9)}{H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{关于 \(\alpha,\beta;s_{ik}\) 恒等}];
} 因此 \(I(\sigma)=H(\alpha,\beta)\) 成为 \(n\) 个线性型 \((\alpha_i x+\beta_i y)\) 的整系数不变量。反过来，设 \(H(\alpha,\beta)\) 是这 \(n\) 个线性型的整系数不变量，因而满足 (9)，同时设 \(H(\alpha,\beta)\) 等于 \(\sigma\) 的一个整系数函数 \(I(\sigma)\)。由于这时也有 \[
        H(\alpha',\beta')=I(\sigma(\alpha',\beta'))=I(\sigma')
\] 所以 (9) 也可写成 \srcnumdisplay[3.6em]{(9a)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{关于 \(\alpha,\beta;s_{ik}\) 恒等}];
} 由此按照 (5) 和 (6) 也得出 (8)，按照 (7) 也得出 (3)。\emph{因此，每个整系数不变量 \(I(a)\) 都对应于 \(n\) 个线性型的一个整系数不变量 \(H(\alpha,\beta)=I(\sigma)\)，反之亦然。} 此外，若 \(I_1(a),\ldots,I_k(a)\) 是所有 \(I(\alpha)\) 的整系数基，则 \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) 是所有同时为整系数函数 \(I(\sigma)\) \NFolio{15}{144}的 \(H(\alpha,\beta)\) 的整系数基；这里按照 (5)、(6)、(7) 反过来也成立。\emph{因此，要证明所有 \(I(a)\) 的整系数基存在，只须对所有同时为整系数函数 \(I(\sigma)\) 的整系数不变量 \(H(\alpha,\beta)\) 作出证明；而基 \(
        H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma)
\) 就为 \(I(a)\) 给出基 \(I_1(a),\ldots I_k(a)\)。}

现在令 \(H(\alpha,\beta)=I(\sigma)\) 遍历 (4) 的所有整系数不变量。由于按 (3) 每个不变量在 \(\sigma\) 中是齐次的，而按 (4) 每个 \(\sigma\) 在每个线性型的系数中是齐次且线性的，所以 \(H(\alpha,\beta)\) 在每一行 \(\alpha_i\beta_i\) 中齐次，并且在每行中维数相同；此外它当然是 \(n\) 行量的对称函数。反过来，由对称函数基本定理，\(n\) 行量的每个整系数对称函数 \(H(\alpha,\beta)\)，若分别齐次且在每行中维数相同，都是 \(\sigma\) 的整系数整函数；因此，依据上面所述，只要 \(H(\alpha,\beta)\) 是不变的，它就是一个不变量 \(I(\sigma)\)。于是 (4) 的整系数不变量全体被刻画为具有以下性质的整系数函数 \(H(\alpha,\beta)\) 全体：\[
\begin{array}{ll}
1) & \text{是 \(n\) 个线性型 \(\alpha_i x+\beta_i y\) 的整系数不变量；}\\
2) & \text{在 \(n\) 个行 \(\alpha_i,\beta_i\) 的每一行中分别齐次，且维数相同；}\\
3) & \text{关于 \(n\) 个行 \(\alpha_i,\beta_i\) 对称。}
\end{array}
\] 由特殊有限性定理 I，\(H(\alpha,\beta)\) 因 1) 成为行列式 \[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\] 的整系数整函数；于是 \[
        H(\alpha,\beta)=G((ik)).
\] 在这个表示中，也可通过把 \(n\) 行的所有置换作用于 \(G((ik))\) 来形式地表示对称性：\srcnumdisplay[3.6em]{(10)}{n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
} 因此，\(G^*\) 除含有 \((ik)\) 的每一个幂乘积 \(P\) 外，也包含 \(P\) 的所有置换之和 \(Q=P^{(1)}+\cdots+P^{(n!)}\)；而且 \(G^*\) 成为有限多个 \(Q\) 的整系数线性组合，\(G^*=\sum cQ\)。由于这些 \(Q\) 满足条件 1)、2)、3)，因而本身成为不变量，故只须考虑 \(Q\) 而非 \(G^*((ik))\)。

现在令 \(P\) 遍历所有出现在 \(Q\) 中的、即满足条件 2) 的 \((ik)\) 的幂乘积所成的系统 \(\frS\)。如果两个 \(P\) 的商关于 \((ik)\) 是\emph{整的}，那么它同样满足条件 2)，因而属于 \(\frS\)。所以由定理 \NFolio{15}{145}II，存在有限多个这样的 \(P\)，记为 \(P_1,\ldots,P_\varrho\)，使得每个 \(P\) 都可表示为 \[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\] 其中指数 \(\lambda\) 非负。作用所有置换由此得到 \[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho};
\] 于是 \(Q\) 成为 \(n!\) 行量的整系数对称函数，每行含有 \(\varrho\) 个元素：\[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\] 因此，由定理 III，它是这些行的有限多个对称函数的整系数整函数。这些基函数本身成为 \(Q\)，或者成为 \(n!\) 个元素 \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\) 的初等对称函数，因而满足条件 1)、2)、3)，并成为整系数不变量 \srcnumdisplay[3.6em]{(11)}{H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
} 由 (10)，由于 \(G^*=\sum cQ\)，每个 \(H(\alpha,\beta)=I(\sigma)\) 因此具有形式 \[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\] 其中 \(\Phi\) 表示整系数整函数；反过来，只要 \(\frac1{n!}\Phi\) 关于 \(\alpha,\beta\) 是整的，它就是整系数不变量。因此由定理 IV，可以给不变量 (11) 再添上有限多个 \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\)，使得 \[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\] \emph{构成所有不变量 \(H(\alpha,\beta)=I(\sigma)\) 的一个整系数基，由此对一个基本型的情形证明了定理。}

如果处理的是一个基本型系统，那么如上所述，可以假设不变量在每一个基本型的系数中齐次。现在仍然把一般基本型分别替换为线性型的乘积。它们的不变量于是成为：1) 这些线性型的不变量；2) \NFolio{15}{146}在由线性型系数组成的行中分别齐次，并且在属于每一个单独基本型的行中维数相等；3) 关于属于每一个单独基本型的行对称。反过来，所有线性型的每一个满足这些条件的整系数不变量，又对应于该基本型系统的一个整系数不变量。证明与刚才给出的证明完全平行；对于每个满足权条件的、由各个行列式组成的幂乘积 \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\)（定理 I 和 II），必须作用所有 \(N=n_1!n_2!\cdots n_\mu!\) 个置换，其中 \(n_1,\ldots n_\mu\) 表示基本型的次数。这样，\(N\cdot I\) 变为 \(N\) 行量的整系数对称函数，每行有 \(\varrho\) 个元素，由此得到所有 \(N\cdot I\) 的整系数基，因而由定理 IV 得到所有 \(I\) 的整系数基。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,3. 二元线性型的整系数不变量的基.}\end{center}\nopagebreak[4]\par\smallskip

现在还需要补上特殊有限性定理 I 的证明。根据一个已知的、最早由 Clebsch 证明的定理，\(n\) 个线性型 \(\alpha_i x+\beta_i y\) 的所有整有理不变量，都是行列式 \((ik)\) 的整有理函数。因此，特别地，这些线性型的所有\emph{整系数}不变量都成为这些行列式的整有理函数，但不一定是整系数函数。

\emph{下面将证明，借助 \((ik)\) 之间存在的恒等关系，这种表示总是也可以整系数地实现。}

用公式并用模论的语言来说，这表述如下。令 \(\xi_{ik}\), \(i<k\), 为不定元。所有具有性质 \(F((ik))\) 在 \(\alpha,\beta\) 中恒等消失的整系数多项式 \(F(\xi_{ik})\) 的全体形成一个模 \(\frM\)；两个这样的 \(F\) 的和，以及一个这样的 \(F\) 与任意一个关于 \(\xi_{ik}\) 的整系数多项式的乘积，仍属于这个全体。公式地说：\[
        F((ik))=0\quad [\text{关于 \(\alpha,\beta\) 恒等}]
\] 推出 \[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{关于 \(\xi_{ik}\) 恒等}],
\] 反之亦然。

\NFolio{15}{147}我现在证明，完全类似地有：由 \[
        F((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}]
\] \srcnumdisplay[3.6em]{(1)}{\text{推出}\qquad F(\xi_{ik})\equiv0\pmod{(\frM,p)}\quad [\text{关于 \(\xi_{ik}\) 恒等}],
} 反之亦然，并且对于\emph{每一个}素数 \(p\) 都如此。\emph{因此 \(\frM\) 也与对应于 \((ik)\) 之间所有模 \(p\) 关系的全体的模 \(\frM_p\) 相同}；这个模由所有这样的整系数多项式 \(F(\xi_{ik})\) 组成：\(F((ik))\) 在 \(\alpha,\beta\) 中模 \(p\) 恒等消失。

(1) \emph{表明整系数的可表示性}，可以这样看出：(1) 也可写成如下形式：由 \(F((ik))=p\cdot H(\alpha,\beta)\)［在 \(\alpha,\beta\) 中恒等］推出 \[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{关于 \(\xi_{ik}\) 恒等}],
\] 因而，由 \(\frM\) 的定义，\[
        F((ik))=p\cdot G((ik))\quad [\text{关于 \(\alpha,\beta\) 恒等}]\srcfnmark{1)}.
\] \srcfntext{1)}{这最后一个推理同时证明了 (1) 的逆。} 于是 \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\)，或者 \[
        H(\alpha,\beta)=G((ik)).
\] 因此，如果给出表示 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\] 其中 \(p_1,\ldots p_\varrho\) 是素数，那么由此也得到 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\] 有限次重复这个过程，就得到表示的整系数性。

为证明 (1)，记 \[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\] 为不定元 \(\xi_{ik}\) 的、对应于 \((ik)\) 之间二次关系 \[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0
\] 的型，并记 \(\frN=(f_{ik,rs})\) 为由它们导出的整系数多项式模。由 \[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{推出：}\quad
        F((ik))=0\quad [\text{关于 \(\alpha,\beta\) 恒等}],
\] \srcnumdisplay[3.6em]{(2)}{\begin{array}{rcl}
        \text{由 }F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{推出 }F((ik))&\equiv&0\pmod p\quad[\text{关于 \(\alpha,\beta\) 恒等}].
\end{array}
} 现在我将通过关于 \(\frN\) 规范化剩余类来证明 (2) 的逆也成立，于是 \(\frN=\frM=\frM_p\)，从而 \NFolio{15}{148}(1) 得证。同时 \(\frN=\frM\) 作为 \(\frN=\frM_p\) 当 \(p=0\) 时的特殊情形得到；\emph{在以下考察中总是包含 \(p=0\) 的情形。} 换言之：\emph{这些 \(f_{ik,rs}\) 构成 \(\frM_p\) 的一个整系数模基，特别也构成 \(\frM_0=\frM\) 的整系数模基。}

\noindent \emph{a) 两行或三行 \(\alpha_i\beta_i\) 的情形。} 由于尚未出现四个不同的指标，\(\frN\) 是零模。因此要证明的是，由 \srcnumdisplay[3.6em]{(3)}{\begin{array}{c}
        F((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}]\quad\text{推出：}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}],
\end{array}
} 这样，以 \(\frM=\frM_p=0\) 就证明了 (1)。

由于条件 \(F(ik)=p\cdot H(\alpha,\beta)\) 必须由在各个行中\emph{齐次的}组成部分分别满足，所以始终只需假定 \emph{\(F((ik))\) 在每一行中齐次，因而 \(F(\xi_{ik})\) 在每个指标中齐次}。在两行的情形下，只有\emph{一个}行列式 \((12)\) 和相应的不定元 \(\xi_{12}\)。由所假定的齐次性，\(F=c\cdot\xi_{12}^{\varkappa}\) 而由 \[
        c\cdot(12)^{\varkappa}\equiv0\pmod p\quad[\text{关于 \(\alpha,\beta\) 恒等}]
\] 因为 \((12)\not\equiv0\pmod p\)［在 \(\alpha,\beta\) 中恒等］，总推出 \(c\equiv0\pmod p\)；故 \[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}],
\] 这证明了 (3)，从而证明了 (1)。

在三行的情形下，有行列式 \((12),(13),(23)\)，对应的不定元为 \(\xi_{12},\xi_{13},\xi_{23}\)。因此 \[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\] 设 \(F\) 在指标 \(1,2,3\) 中的次数分别为 \(\sigma_1,\sigma_2,\sigma_3\)。于是有方程组 \[
        \sigma_1=\tau_{12}+\tau_{13};\qquad
        \sigma_2=\tau_{12}+\tau_{23};\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\] 其唯一的反解为 \[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3);\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3);\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3);
\] 因此每个\emph{分别齐次的} \(F\) 至多含有\emph{一个}项，\(
        F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}},
\) 由此如上得到 (3) 成立，从而得到 (1)。

\noindent \emph{b) 四行 \(\alpha_i,\beta_i\) 的情形。} 出现六个不定元 \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\) 及其相应行列式；并且 \(\frN=(f_{12,34})\)。由于 \srcnumdisplay[3.6em]{(4)}{\xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN}
} \(\xi_{ik}\) 的每一个幂乘积模 \(\frN\) 都同余于这样一些幂乘积的整系数线性组合，在这些幂乘积中不出现乘积 \(\xi_{14}\xi_{23}\)。于是对每个多项式 \(F(\xi_{ik})\)，有 \srcnumdisplay[3.6em]{(5)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
} 其中 \(F_0\) 不含乘积 \(\xi_{14}\xi_{23}\)；\emph{\(F_0\) 称为 \(F\) 的剩余类的规范化多项式。} \NFolio{15}{149}这时，由于 (4) 是分别齐次的，分别齐次的 \(F\) 又对应于一个分别齐次的 \(F_0\)。

现在置 \srcnumdisplay[3.6em]{(6)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
} 其中 \(G\) 不含可被 \(\xi_{34}\) 整除的幂乘积；并且再置 \srcnumdisplay[3.6em]{(7)}{[G]_{(\xi_{i4}=\xi_{i3})}
        =K(\xi_{12},\xi_{13},\xi_{23}).
} 由 \[
        F((ik))\equiv0\pmod p\quad[\text{关于 \(\alpha,\beta\) 恒等}]
\] 按照 (5)，并顾及 (2)，现在推出 \srcnumdisplay[3.6em]{(8)}{F_0((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}];
} 由此通过特殊化 \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\)，按 (6) 和 (7) 得到 \[
        K((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}].
\] 因此由 a) 中已证明的结果，\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}],
\] 由此推出下面还需证明的结论：\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}].
\] 于是按 (6) 有 \[
        F_0(\xi_{ik})\equiv\xi_{34}\cdot F_1(\xi_{ik})\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}];
\] 而由于 \((34)\not\equiv0\pmod p\)［在 \(\alpha,\beta\) 中恒等］，由 (8) 又推出 \[
        F_1((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}];
\] 其中 \(F_1(\xi_{ik})\) 又是规范化的，并且在 \(\xi_{34}\) 中次数较低。有限次重复这个过程，因此得到 \[
        F_0(\xi_{ik})\equiv\xi_{34}^\lambda F_\lambda(\xi_{ik})\pmod p,
\] 其中 \(F_\lambda\) 在 \(\xi_{34}\) 中次数为零，因而由刚才证明的结果知其模 \(p\) 消失。于是得到 \srcnumdisplay[3.6em]{(9)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}],\quad\text{或}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{关于 \(\xi_{ik}\) 恒等}],
\end{array}
} \emph{这就证明了 (2) 的逆，从而证明了 \NFolio{15}{150}(1)}；同时是以关于 \(F_0(\xi_{ik})\) 的更强表述证明的\srcfn{1)}{这个更强表述意谓每个剩余类只含有一个规范化多项式。}。

还需补充说明，由 \(K(\xi_{ik})\equiv0\pmod p\) 也推出 \(G(\xi_{ik})\equiv0\pmod p\)；也就是说，由 \(G(\xi_{ik})\not\equiv0\pmod p\) 也推出 \(K(\xi_{ik})\not\equiv0\pmod p\)；\emph{规范化只在归纳推理的这一部分中需要。} 因为在代换 \(\xi_{i4}=\xi_{i3}\) 下，\(G\) 的各个幂乘积并不消失，所以 \(K\) 的消失只能由于 \(G\) 中不同的幂乘积对应于 \(K\) 中相同的幂乘积；而这又只有在这些幂乘积仅仅相差指标 3 和 4 的互换时才可能发生。设例如这样一个按假设已规范化的幂乘积为 \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\] 由于假定在每个指标中分别齐次，在某个 \(\xi_{ik}\) 中把 3 替换为 4 必须对应于在另一个中把 4 替换为 3；因此可能相抵的项就会含有乘积 \(\xi_{14}\xi_{23}\) 而不是 \(\xi_{13}\xi_{24}\)，这被规范化排除了。完全同样地，能够与 \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\] 相抵的又只能是含有因子 \(\xi_{14}\xi_{23}\) 的项，而这同样被规范化排除了。\emph{因此由 \(K(\xi_{ik})\equiv0\pmod p\) 也推出 \(G(\xi_{ik})\equiv0\pmod p\)。}

\noindent \emph{c) \(n\) 行 \(\alpha_i,\beta_i\) 的情形}现在可以通过完全归纳来处理，它是刚才处理的四行情形的严格推广\srcfn{2)}{证明也仍适用于 \(n=3\)。}。首先我仍证明：对于每个多项式 \(F\)，有一个同余式 \srcnumdisplay[3.6em]{(10)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}\quad [\text{关于 \(\xi_{ik}\) 恒等}],
} 其中 \(\frN=(f_{ik,rs})\)，而 \(F_0(\xi_{ik})\) 是规范化的。规范化规定如下：\emph{若 \(i,k,r,s\) 是四个不同指标且 \(i<k<r<s\)，则 \(F_0\) 不应含有乘积 \(\xi_{is}\xi_{kr}\)；也就是说，一个 \(\xi\) 的两个指标不应都位于另一个的两个指标之间。} \NFolio{15}{151}对于两行和三行的情形，这种规范化还不构成任何限制，因而每个多项式都是规范化的；在四行的情形下，如已证明，每个剩余类也存在一个规范化多项式。\emph{因此可以假定，对于 \((n-1)\) 行，每个剩余类中规范化多项式的存在已经证明。}

把 \(F\) 中任意一个幂乘积写成 \[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\] 其中 \(P\) 不再含指标 \(n\)。由假设，\(P\) 模 \(\frN\) 同余于一个整系数的规范化多项式 \(P_0\)：\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\] 如果 \(P_0\) 不含任何这样的 \(\xi_{rs}\)，使得对至少一个指标 \(i\)，这些 \(r,s\) 位于 \(i_\lambda\) 与 \(n\) 之间（\(i_\lambda<r<s<n\)），那么规范化已经达到，因为对于来自 \(P_0\) 的任意两个 \(\xi\) 的乘积，条件都已满足。否则，设 \(i_\lambda\) 是这样的一个指标，使 \(i_\lambda<r<s<n\)；并令 \(P_0^*\) 为 \(P_0\) 中含有 \(\xi_{rs}\) 的幂乘积。由于 \[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN}
\] 于是得到 \begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN},\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*} 其中 \(Q_0\) 和 \(R_0\) 又表示 \(Q\) 和 \(R\) 的剩余类的规范化多项式；\(Q_0\) 和 \(R_0\) 由假设存在，因为 \(Q\) 和 \(R\) 不含指标 \(n\)；并且它们一定是整系数多项式，因为 \(Q\) 和 \(R\) 只是幂乘积。由于 \(i_\lambda<r<s<n\)，还得到 \[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\] \[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\] 所以从 \(P_0^*\) 过渡到 \(Q_0,R_0\) 时，这个差的和减小了；由于该和必然 \(\ge \sigma\)，对于每个幂乘积 \(P_0^*\)，这个过程经过有限步必须终止。于是得到 \[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\] 其中\emph{整系数}多项式 \(F_0(\xi_{ik})\) 必然是规范化的，否则差的和还可以继续降低；这证明了 (10)。又因为按假设，对 \((n-1)\) 个指标，每个\emph{分别齐次的} \(F\) 都对应于一个\emph{分别齐次的}规范化 \(F_0\)，所给出的过程表明，对 \NFolio{15}{152}\(n\) 个指标也是如此；因此以下只涉及分别齐次的多项式。

如 b) 中一样，我现在置 \srcnumdisplay[3.6em]{(11)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
} \srcfntext{1)}{对应于 (10) 和 (11) 的恒等式：\[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)\cdot F_1((ik))
        \] 一旦把两行 \((n-1)\) 和 \((n)\) 替换为变量行 \(x,y\)，从而把 \((n-1,n)\) 替换为 \((xy)\)，就成为 Clebsch--Gordan 级数展开的一个类似物。但是，在 Clebsch--Gordan 那里是按极式展开，而 \(F_0\) 的规范化对应于极式的“首项”，由此就能强制得到 Clebsch--Gordan 中并不成立的整系数性。不考虑整系数性时 \(f_{ik,rs}\) 构成 \(\frM\) 的一个基，这一已知证明正是借助 Clebsch--Gordan 级数展开进行的（Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie, 第 132 页）。} 其中 \(G\) 不含任何可被 \(\xi_{n-1,n}\) 整除的幂乘积；并且再置 \srcnumdisplay[3.6em]{(12)}{[G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik});
} 由规范化的定义可见，\(K\) 和 \(G\) 一样，也是规范化的。

这时在 \(G\) 和 \(K\) 之间又有\emph{一一对应}；因为 \(G\) 中不同的幂乘积只有在仅仅相差指标 \(n\) 与 \((n-1)\) 的互换时，才可能对应于 \(K\) 中相同的幂乘积。设例如 \(G\) 在指标 \((n-1)\) 中次数为 \(\varrho\)，在指标 \(n\) 中次数为 \(\sigma\)，并设 \[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\] 是在 \(G\) 的一个幂乘积中与 \((n-1)\) 和 \(n\) 相连的指标，它们的个数必须为 \(\varrho+\sigma\)，因为由 (11) 不定元 \(\xi_{n-1,n}\) 不出现在 \(G\) 中。由于规范化，幂乘积因此具有形式 \[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\] 其中 \(P(\xi_{ik})\) 不再含指标 \(n\) 和 \((n-1)\)。每次把 \(n\) 与 \((n-1)\) 互换，当 \(i\ne j\) 时，就会给出因子 \(\xi_{in}\xi_{j,n-1}\) 且 \(i<j\)；于是 \(j,n-1\) 位于 \(i\) 与 \(n\) 之间，该项就不是规范化的。因此，\(G\) \emph{对固定的 \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\) 和固定的 \(P\) 只含一个}幂乘积，这证明了 \(G\) 中不同的幂乘积对应于 \(K\) 中不同的幂乘积。\srcnumdisplay[3.6em]{(13)}{\text{由 }K(\xi_{ik})\equiv0\pmod p\text{ 推出 }G(\xi_{ik})\equiv0\pmod p.
}

由 \[
        F((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}]
\] 按照 (10)，并顾及 (2)，现在得到 \srcnumdisplay[3.6em]{(14)}{F_0((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}]
} 由此通过特殊化 \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\) 按照 (11) 和 (12) 得到 \srcnumdisplay[3.6em]{(15)}{K((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}].
} 由于 \(K(\xi_{ik})\) \NFolio{15}{153}是规范化的并且只含有 \((n-1)\) 个指标，根据在 a) 和 b) (9) 中已证明的结果，由于 (15) 可以假设 \[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}]
\] 由此按 (13) 得到 \[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}].
\] 于是按 (11) 有 \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}F_1(\xi_{ik})\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}],
\] 而由于 \((n,n-1)\not\equiv0\pmod p\)［在 \(\alpha,\beta\) 中恒等］，由 (14) 也推出 \[
        F_1((ik))\equiv0\pmod p\quad [\text{关于 \(\alpha,\beta\) 恒等}];
\] 其中 \(F_1(\xi_{ik})\) 又是规范化的，并且在 \(\xi_{n-1,n}\) 中次数低于 \(F_0\)。有限次重复这个过程，因此得到 \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\] 其中 \(F_\lambda\) 在 \(\xi_{n-1,n}\) 中次数为零，因而由刚才证明的结果知其模 \(p\) 消失。由此得到 \srcnumdisplay[3.6em]{(16)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{关于 \(\xi_{ik}\) 恒等}]\quad \text{或}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{关于 \(\xi_{ik}\) 恒等}].
\end{array}
} 这就证明了 (2) 的逆，从而证明了 (1)；同时也证明了归纳推理中所使用的关于 \(F_0(\xi_{ik})\) 的更强断言在 \(n\) 个指标的情形下也成立，因而普遍有效。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,4. 有限群的整系数不变量的有限性.}\end{center}\nopagebreak[4]\par\smallskip

我在短文“Der \NFolio{15}{154}Endlichkeitssatz der Invarianten endlicher Gruppen”\srcfn{1)}{\emph{Math. Ann.} 77, 第 89 页 (1915).} 中给出的初等的有限性证明，借助 §\,1 的特殊有限性定理 III 和 IV，可以加强到整系数的情形；而通常依靠 Hilbert 模基定理的证明并不给出这种整系数性。因为即便使用整系数模基，也只给出一种表示，其中在分母中出现整数 \(h\)（群的阶）的任意高次幂。

我全篇沿用上述短文的记号。设有限群 \(\frH\) 由 \(h\) 个行列式不为零的线性变换 \(A_1,\ldots,A_h\) 组成，\srcfn{2)}{只需假设 \(\frH\) 与一个抽象有限群单同构；也就是说，如果 \(A\) 中某个变换的行列式为零，则 \(\frH\) 应与一个群 \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\) 相似，其中 \(\mathfrak{G}\) 的代换的行列式都不为零。但在此情况下，\(\frH\) 的不变量与 \(\mathfrak{G}\) 的不变量相一致，因此行列式不为零的条件实际上并不限制一般性。} 其中 \(A_k\) 表示线性变换 \[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] 或简写为 \((x^{(k)})=A_k(x)\)。于是群 \(\frH\) 把元素为 \(x_1,\ldots,x_n\) 的行 \((x)\) 变为元素为 \(x_1^{(k)},\ldots,x_n^{(k)}\) 的各行 \((x^{(k)})\)。系数 \(a_{i\nu}^{(k)}\) 假定为\emph{代数整数}；这并不限制一般性，因为根据 J. Schur 的一个定理\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. 定理 VII. \emph{Math. Ann.} 71, 第 355 页 (1912).}，每一个线性变换有限群都相似于一个群，使其中的 \(a_{i\nu}^{(k)}\) 成为代数整数。

所谓群的\emph{整系数（绝对）不变量}，是指 \(x_1,\ldots,x_n\) 的一个这样的整有理函数，其系数为\emph{由 \(a_{i\nu}^{(k)}\) 导出的代数数域} \(\frK\) \emph{中的整数}，并且在施加 \(A_1,\ldots,A_h\) 时恒等不变。因此对于这样的不变量 \(f(x)\) 有 \srcnumdisplay[3.6em]{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
} 反过来，\(h\) 行量 \((x^{(k)})\) 的每一个整系数对称函数也成为该群的一个整系数不变量。

现在令 \(\omega_1,\omega_2,\ldots,\omega_\varrho\) \NFolio{15}{155}表示 \(\frK\) 的所有整数的一个基，于是每个不变量都可表示为 \[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\] 其中 \(f_1(x),\ldots,f_\varrho(x)\) 有有理整数系数。于是由 (1) 得到 \[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\] 这里各个和是 \(h\) 行量 \((x^{(k)})\) 的对称函数，并且具有有理整数系数；于是根据定理 III，它们可以通过这些行量的有限多个有理整数系数的对称函数，以有理整数系数整有理地表示。根据上面所述，这些基函数 \(I_1(x),\ldots,I_\sigma(x)\) 成为该群的整系数不变量，一般具有\emph{代数整数}系数，因为 \(\frH\) 并不一定与 \(A\) 一起包含所有代数共轭的变换。

因此有一个表示 \srcnumdisplay[3.6em]{(2)}{h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
} 其中 \(G_1,\ldots,G_\varrho\) 有有理整数系数。

现在令 \(w_1,\ldots,w_\varrho\) 为不定元，并使 \[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\] 遍历所有这样的关于 \(w\) 的线性型，它们通过代换 \(w_i=\omega_i/h\) 对应于表示 (2) 中的不变量 \(f(x)\)；于是由 Hilbert 关于整系数模基的定理得到 \srcnumdisplay[3.6em]{(3)}{L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
} 其中 \(A_i\) 有有理整数系数；并且由于所有 \(L\) 对 \(w\) 都是线性的，\(A_i\) 不再含 \(w\)。如果通过代换 \(w_i=\frac{\omega_i}{h}\)，这些 \(L_1,\ldots,L_\tau\) 对应于不变量 \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\)，则 (3) 经此代换变为 \srcnumdisplay[3.6em]{(4)}{f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
} 这个表示 (4) 说明，\(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \emph{构成群 \(\frH\) 的所有整系数不变量的一个基，使得每个不变量都可通过这有限多个不变量，以有理整数系数整有理地表示。}

如果特别地，群 \(\frH\) \NFolio{15}{156}具有如下性质：它与每个变换 \(A\) 一起还包含所有具有代数共轭数系数的 \(A',A'',\ldots\)，那么 \(h\) 行 \((x^{(k)})\) 的有理整数系数的对称函数成为 \(x\) 的具有\emph{有理整数}系数的函数；特别地，对称函数的基函数也如此。因此，如果限于具有\emph{有理整数}系数的不变量 \(f(x)\)，则基函数 \[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\] 也有有理整数系数。所以，在这个特殊的、对群 \(\frH\) 一般并不满足的假设下，整系数有限性对于有理整数系数不变量的子领域也成立。

\makeatletter\tagsleft@false\makeatother

\PaperStart{16}{1920}{关于型的理论中的级数展开}\NFolio{16}{25}
\setcounter{footnote}{0}
\relax
\begin{center}
{\large 关于型的理论中的级数展开}\\[0.5em]
\textbf{（对论文“Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen”（Math. Ann. 77，第 93 页）第 III 节的补充与更正。）}\\[0.65em]
作者\\[0.25em]
埃米·诺特（哥廷根）\\[0.65em]
Math. Ann. 81 (1920)，第 25--30 页
\end{center}

所谓“型的理论中的级数展开”，众所周知，一方面是指 Clebsch--Gordan 级数展开的推广------也就是说，把一个含有两个二元系列的型，按这两个系列的行列式的幂展开，其中系数是只含\emph{一个}变量系列的型的极式，或者等价地说，在应用 $\Omega$ 过程时消失------推广到任意多个系列、每个系列含 $n$ 个变量的型；另一方面，作为在“线丛坐标” $t_{ik}$ 情形出现的正规型的推广，是指对同时含有不同级的量 $t_i, t_{ik}, t_{ikl}\ldots$ 的型按正规型所作的展开。不过，这第二种展开可以由第一种通过不变微分过程得到，这首先是 Mertens 和 Deruyts 完成的。\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, 第 IIa 部 (1889))，处理四元情形。一般正规型见 J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892)。在不知道这篇工作的情况下，我紧密依循 Mertens，在论文: Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910) 的 §\,7 中给出了一般的按正规型的展开。}

第一种的各种展开，正如例如在 Math. Ann. 77 前引文 III 中简略勾画的那样，都作为如下展开的推论而出现：把一个由 $n$ 个系列、每个系列含 $n$ 个变量组成的型，按这些系列的行列式的幂展开，其系数是\emph{只含 $(n-1)$ 个系列的型的极式，而这些型本身又由初始型通过取极式和 $\Omega$ 过程导出}。\srcfn{2)}{参见前引文的文献说明。此后又有一篇同样基于形式方法的论文发表: Schouten, Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), 第 1481 页.} 原始的 Clebsch--Gordan \NFolio{16}{26}展开 $(n=2)$ 还更进一步：其中出现的特殊的极化过程被\emph{明显地}给出，甚至包括数值系数。

我现在想给所指出的那篇短文------在那里，级数展开较为概念性地被理解为线性型族的问题------补充的，是一种精确到数值系数的\emph{显式表示}；它由 E. Fischer\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).} 关于一般模系的研究作特殊化而得到。

通向这种归入的，是对 $t_{ik}$ 中正规型的解释。事实上，如果把“线丛坐标” $t_{ik}$ 替换为“线坐标” $
        p_{ik}=(x_i y_k-x_k y_i),
$ 那么由于 $p_{ik}$ 之间存在恒等关系，一个型 $F(p_{ik})$ 的表示就不再唯一。如果要求 $F$ 的系数之间满足与 $F$ 中出现的 $p_{ik}$ 的幂乘积之间相同的线性关系，就可以取得唯一性。\srcfn{4)}{参见 Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, §\,4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872).} 因而对于这个正规型 $\Phi$ 有: \srcnumdisplay[4.0em]{[1]}{\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[\text{关于 }x,y\text{ 恒等}],\quad\text{或}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}} 其中 $M$ 表示 $p_{ik}$ 之间所有恒等关系所成的模，也就是说，它由所有这样的型 $G(t_{ik})$ 组成：$G(p_{ik})$ 在 $x,y$ 中恒等地消失。$\Phi(t_{ik})$ 是线丛坐标中的“正规型”，而 $M$ 的基函数则成为 $t_{ik}$ 中的二次型。对这些基函数的因子反复施行这一过程，就得到完整的级数展开。当 $t_i,t_{ik},t_{ikl},\ldots$ 同时出现时，也有相应的考察。

\protect\Example{20}按照类似的思路，也可以把按极式的展开加以归约。例如，在一个型 $F(x,y,z)$ 中，把三个三元系列 $x=(x_1,x_2,x_3),y,z$ 替换为只由其中两个线性组成的系列 $\xi,\eta,\zeta$，例如 $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$，那么 $F(\xi,\eta,\zeta)$ 的表示又不再唯一。仍然可以规定，系数之间满足与 $F$ 中出现的 $\xi,\eta,\zeta$ 的幂乘积之间相同的线性关系。由于在这里所有恒等关系所成的模 $M$ 以三个系列的行列式 $\Delta=(xyz)$ \NFolio{16}{27}为基函数（前引文 III，引理 a)），所以这里代替 [1] 出现的是：\srcnumdisplay[4.0em]{[2]}{\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[\text{关于 }x,y\text{ 恒等}],\quad\text{或}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}} 可以看出，$\Phi$ 由取极式而产生（参见前引文公式 (2)）；完整的级数展开又由迭代得到。

因此，在这两种情形中，正规型 $\Phi$ 的形成都从属于如下问题：若在 $F(z)$ 中把不定元 $z_i$ 替换为参数 $\xi$ 的多项式 $f_i(\xi)$，使得表示 $F(f_i(\xi))$ 因而不再唯一，则应通过要求系数之间满足与 $F$ 中出现的 $f_i(\xi)$ 的幂乘积之间相同的线性关系来确定唯一性。于是有 \srcnumdisplay[4.0em]{[3]}{\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\text{关于 }\xi\text{ 恒等}],\quad\text{或}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}} 其中 $M$ 表示 $f_i(\xi)$ 之间所有恒等关系所成的模。

对于这个正规型 $\Phi(z)$，E. Fischer 在所引论文的 §\,11, I 中给出了精确到数值系数的\emph{显式}展开，而且是借助线性运算给出的。同时，他在导言 III 和 §\,6 II 中，也对属于 $M$ 的差 $F-\Phi$ 给出了同一意义下的显式表达；这里假定已经知道一个模基。又通过在 §\,11 II 中合并这些展开，他于是用一个显式表示替换了公式 [3]。这里仍未解决的数值系数问题，按照同一论文的 §\,12，等同于确定线性运算的特征值和特征函数（公式 82）。

现在我在 1. 中把 Fischer 的公式特殊化到按极式的级数展开的情形，并由此通过迭代得到级数展开。确定 $\Phi$ 的运算由此变成\emph{确定的}极化过程，这比上面给出的、迄今已知的表述要精确得多。在确定 $F-\Phi$ 的运算中，乘以行列式 $\Delta$ 与 $\Omega$ 过程混合地出现。为了得到通常的非显式形式，还必须注意到 $\Omega\Delta$ 可以用极化过程来表示。

这里还应补上一条修正。在前引文中（第 101 页，自上第 6 行），我曾无意中把恒等变换 $\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ \NFolio{16}{28}当作普遍有效；但它只在二元领域中成立。我因而从给出 [2] 中正规型 $\Phi$ 表达式的基本公式 (2) 过渡到了级数展开 (3)。因此，那里的考察只给出公式 (2)，并作为其特殊情形给出约化定理 (1)；但由于缺少差 $F-\Phi$ 的显式表达，它们不足以论证级数展开。

在 2. 中，我同样通过专门化得到 [1] 的正规型 $\Phi(t_{ik})$；更一般地，得到正规型 $\Phi(t_i,t_{ik},t_{ikl},\ldots)$，这导向已知的显式公式。不过，由于建立完整的级数展开需要知道 $M$ 的一个模基，这里不变量理论的道路（参见所引文献）更为可取；它不需要这种知识，而反过来通过级数展开给出一个模基。

1. 按 Fischer, §\,11（公式 (19) 及以下各行），[3] 的正规型 $\Phi(z)$ --- 在那里记为 $N(\zeta)$ --- 由下式给出: \srcnumdisplay[4.0em]{[4]}{\Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),} 其中常数 $a_1\ldots a_r$ 属于 $f(\xi)$ 的系数领域，并且只依赖于 $F(z)$ 的次数；算子 $S$ 由下式定义：\srcnumdisplay[4.0em]{[5]}{\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}} \srcfntext{5)}{参见公式 (75)。在 [3] 的情形中，求和 $\alpha$ 遍历所有 $p$ 维的幂乘积，因而 (75) 专门化为 [5]。} 如果在 [2] 中把 $F$ 看作仅关于 $z$ 的 $p$ 维型，那么 $f_i(\xi)$ 特殊化为 $\lambda_1x_i+\lambda_2y_i$；因此得到: \[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y);\quad
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\] 或写成极化过程的形式（参见前引文 II, 2 和 3；缩写记号亦同）: \srcnumdisplay[4.0em]{[6]}{SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p F(x,y,z),} \emph{通过} [4] \emph{和} [6]，\emph{所要求的} $\Phi(x,y,z)$ \emph{的显式表达就给出了}；同时 $\Phi(x,y,z)$ 归入开头提到的一般型（前引文 (2) 中的 $\sum PH$）--- 即只依赖于两个系列、并由 $F$ 通过极化过程得到的表达式的极式。尚未确定的系数 $a_i$ 是有理数，因为这里 $f_i(\xi)$ 具有有理整数的数值系数。若把 [2] 写成 \srcnumdisplay[4.0em]{[2a]}{F=\Phi+\Delta F_1,} 则由 Fischer 在导言 III 和 §\,6 II（第 41 页）给出的公式特殊化得到 \srcnumdisplay[4.0em]{[7]}{F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],} \srcfntext{6)}{Kerim 在其即将出版的 Erlangen 博士论文中，将这个专门化公式用于“惯性型”。} 其中 $\alpha_i$ \NFolio{16}{29}又是只依赖于 $F$ 的次数的有理数。

迭代导致: \[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\] 其中每一个 $\Phi_i$ 都是对应于 $F_i$ 的正规型。由于 $F_i$ 在 $z$ 中的次数为 $(p-i)$，由 [4] 和 [6] 得: \srcnumdisplay[4.0em]{\vspace*{1.45em}[8]}{\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i;\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}F_i.
\end{gathered}} 对应于公式 [7] 有 \[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{并由迭代得}
\] \srcnumdisplay[4.0em]{[9]}{\begin{gathered}
{}=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F\\
(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\end{gathered}} \emph{借助} [8] \emph{和} [9]，\emph{展开} \[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p
\] \emph{已经达到上述意义下的显式表示。}

若对 [7] 应用恒等变换 $\Omega\Delta F=PF$，其中 $P$ 表示极化过程，\srcfn{7)}{例如参见 F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, 公式 (5)。} 那么，因为这些过程与 $\Omega$ 过程可交换，就得到已知公式 \[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF,
\] 由此结合 [8] 或前引文的考察，便得到级数展开的已知表述，例如前引文 (3) 中的形式。如果处理的是 $n$ 个系列、每个系列含 $n$ 个变量，$x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$，那么相应地有 $
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
$ 并且 $\Delta$ 与 $\Omega$ 也应按 $n$ 个系列来定义。

2. 对于 $F(t_i,t_{ik},t_{ikl},\ldots)$ 的正规型，函数 $f_i(\xi),f_{ik}(\xi),\ldots$ 由一系列、二系列、一直到 $(n-1)$ 系列的行列式给出: \[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\] 于是，作为 [5] 的专门化，得到: \[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr);\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\] 其中 $\lambda_1,\lambda_2\ldots$ 表示在 $t_i,t_{ik},\ldots$ 中的次数。

\NFolio{16}{30}由不变量理论的考察（因为 $F$ 的所有关于系数为线性的不变量，都可以由 $F$ 和来自 $M$ 的型线性组合而成，所以特别地，不属于 $M$ 的 $SF$ 也是如此）\srcfn{8)}{这可例如由我所引论文 “Zur Invariantentheorie der Formen von $n$ Variabeln” 的 §\,6 和 §\,7, 2. 得出。} 在这里得到同余 $\Phi\equiv a_1SF\modu{M}$；并且由于正规型的性质，由此代替 [4] 得到简单关系 \srcnumdisplay[4.0em]{[10]}{\Phi=a_1SF=a_1S\Phi.} 第二个等式成立，是因为应用 $S$ 会使来自 $M$ 的每一个型消失。公式 [10] 表明正规型 $\Phi$ 本身同时也是特征函数；而且按照上面的不变量理论的考察，并不存在其他同时又是 $F$ 的不变量的特征函数（关于 [10]，参见 Deruyts，公式 (10) 和 (10')）。

\begin{center}
\textbf{更正。}
\end{center}

1. 在论文 “Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen” (Math. Ann. 77) 中，第 121 页自上第 8 行、自上第 9 行和自下第 11 行，域 $(H,Y)$ 应替换为“域 $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$，其中 $Y',\ldots,Y^{(\lambda_0-1)}$ 表示 $Y$ 关于 $H$ 的共轭。”相应地，第 120 页自上第 5 行以及第 121 页自上第 9 行，$(H,y)$ 应替换为 $(H,y,y',\ldots,y^{(\lambda_0-1)})$。

2. 在论文 “Gleichungen mit vorgeschriebener Gruppe” (Math. Ann. 78) 中，在 Hilbert 不可约性定理的表述里------第 222 页自下第 3 行------代替“数域 $\Omega$”，更准确地必须说：“\emph{有限代数}数域 $\Omega$”；Ostrowski 先生向我指出了这一点。事实上，例如相对于\emph{所有}代数数的域，任何一个具有代数数系数的方程的群都是恒等群。--- 相应地，在导言中，“任意有理性领域”应理解为一个有限代数数域，还可以向其添加有限多个参数，或者理解为这样产生的中间域之一。

\begin{center}
（1919 年 9 月接受。）
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{关于在战争中阵亡的 K. Hentzelt 的一篇消去理论论文}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{第 11 次会议，1921 年 9 月 23 日，星期五，上午 11 时。}\\
（主席：Loewy。）
\end{center}

\begin{center}
\textbf{1. E. Noether：关于在战争中阵亡的 K. Hentzelt 的一篇消去理论论文}
\end{center}

Kurt Hentzelt 自 1914 年 10 月在 Dixmuiden 前线失踪，必须被列入死者之中。他留下的 Erlangen 博士论文------结构上毫无缺口，但表述得几乎无法理解------的最重要部分，我不久将以自由改写的形式在 Mathematische Annalen 上发表。

这里讨论的是\emph{消去理论的一般问题}：确定由多项式组成的一个理想 $\mathfrak M$ 中所有多项式的公共零点。如果预先对变量施以一个带不定系数的线性变换，那么主要结果可以表述如下：

\emph{可以唯一地给理想 $\mathfrak M$ 指派一个结式型：$
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots R^{(i)}(x_i\ldots x_n)\ldots R^{(n)}(x_n)\equiv 0(\mathfrak M)$ 使得 $R_{\mathfrak M}$ 对 $\mathfrak M$ 的所有零点并且仅对这些零点消失。如果 $\mathfrak N$ 是 $\mathfrak M$ 的一个因子，并且 $R_{\mathfrak N}$ 与 $R_{\mathfrak M}$ 相同，那么 $\mathfrak N$ 与 $\mathfrak M$ 本身也相同。}

该定理的第二部分表明，结式型给出的零点带有\emph{特征性的重数}。它基于以下事实：可以把 $\mathfrak M$ 看作 $x_1,\ldots x_{i-1}$ 的幂乘积的线性型模；于是，在把 $x_{i+1},\ldots x_n$ 添加到系数领域之后，$R_{\mathfrak M}$ 的各个因子 $R^{(i)}(x_i\ldots x_n)$ 就成为相应的“基本模”关于此模的范数。如果引入抽象理想论，则可得到如下解释：若 $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$ 是 $\mathfrak M$ 分解为准素理想 $\mathfrak Q_\lambda$ 的一个分解，而 $\mathfrak L$ 是 $\mathfrak Q$ 的补，那么理想 $\mathfrak Q$ 对应于 $R^{(i)}(x_i\ldots x_n)$ 的一个准素因子 $Q^{(i)}(x_i\ldots x_n)$；它在上面所指出的意义下表示 $\mathfrak L$ 关于 $\mathfrak Q$ 的范数。

\PaperStart{19}{1921}{环领域中的理想论}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 环领域中的理想论}\par
\vspace{0.7em}
作者\par
\vspace{0.25em}
埃米·诺特（哥廷根）\par\smallskip\emph{Math. Ann. 83 (1921)，第 24--66 页}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries 目录。}
\end{center}
\noindent \Historic{19-0}{引言。}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{§\,1. \textbf{环领域，理想，有限性条件。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{§\,2. \textbf{把一个理想表示为有限多个不可约理想的最小公倍数。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{§\,3. \textbf{两个不同的不可约理想分解中分量个数的相等性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{\protect\Example{78}§\,4. \protect\Example{77}\textbf{准素理想。两个不同的不可约理想分解中相伴素理想的唯一性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{§\,5. \textbf{把一个理想表示为最大准素理想的最小公倍数。相伴素理想的唯一性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{§\,6. \textbf{把一个理想唯一地表示为相对素-不可约理想的最小公倍数。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{§\,7. \textbf{孤立理想的唯一性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{§\,8. \textbf{把一个理想唯一地表示为互素-不可约理想的乘积。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{§\,9. \textbf{将研究扩展到模。不可约模分解中分量个数的相等性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{§\,10. \textbf{多项式领域的特殊情形。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{§\,11. \textbf{数论和微分表达式理论中的例子。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{§\,12. \textbf{初等因子理论中的例子。}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}引言。}\end{center}\nopagebreak[4]
\NFolio{19}{25}本文的内容是把有理整数的分解定理、以及代数数域中理想的分解定理，\emph{转移到任意整环中的理想，并更一般地转移到环领域中的理想}。为了理解这种转移，先把有理整数的分解定理用一种稍微不同于通常表述的形式写出。

若在 \[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\] 中，把素数幂 $q_i$ 看作分解的分量，那么这些分量具有以下特征性质。

1. 它们\emph{两两互素}；但没有一个 $q$ 可以表示为两两互素的数的乘积，因此在这个意义下有不可约性。由两两互素还推出，乘积 $q_1\cdots q_\sigma$ 等于最小公倍数 $[q_1\cdots q_\sigma]$。

2. 任意两个分量 $q_i$ 和 $q_k$ 是\emph{相对素的}；也就是说，若 $b\cdot q_i$ 可被 $q_k$ 整除，则 $b$ 可被 $q_k$ 整除。在这个意义下也有不可约性。

3. 每个 $q$ 都是\emph{准素的}；也就是说，若乘积 $b\cdot c$ 可被 $q$ 整除，而 $b$ 不可被整除，则 $c$ 的某个幂\footnote{如果这个幂总是一次幂，那么众所周知，所涉及的就是素数。} 可被整除。此外，该表示是由\emph{最大准素分量}给出的表示，因为两个不同的 $q$ 的乘积不再是准素的。就分解为最大准素分量而言，$q$ 也是不可约的。

4. 每个 $q$ 都是\emph{不可约的}，其意义是它不能表示为两个真因子的最小公倍数。

这些准素数 $q$ 与素数 $p$ 的联系在于：对每个 $q$，有一个且（除符号外）仅有一个 $p$，它是 \protect\Example{99}$q$ 的因子，并且它的某个幂可被 $q$ 整除：即相伴素数。若 $p^\varrho$ 是这种幂中最低的一个--$\varrho$ 是 $q$ 的指数--，则在这里特别有 $p^\varrho$ 等于 $q$。\emph{唯一性定理}于是可表述如下：

\emph{把一个有理整数分解为不可约的最大准素分量 \protect\Example{79}$q$ 时，在两个不同分解中，分量的个数、相伴素数（差一个符号不计）以及指数都相同。由于 $p^\varrho=q$，由此还推出 $q$ 本身也相同（差一个符号不计）。}

由符号带来的不定性，众所周知，在不考虑数本身而考虑由它们导出的理想（所有可被 \NFolio{19}{26}$a$ 整除的数）时便被消除；于是这个表述同样适用于（有限）代数数域的理想分解为素理想幂的唯一分解。

下面将以一个一般环领域为基础（§\,1），它只须满足如下的\emph{有限性条件}：该领域的每个理想都有一个有限理想基。因为若无这样的有限性条件，就未必存在不可约理想和素理想；\emph{全体代数整数}所成的领域就说明了这一点，在其中\emph{不存在分解为素理想的分解}。

结果表明，与分量 $q$ 的四个特征性质相对应，一般\emph{存在四种分开的分解，它们每次都通过进一步分裂而一个由另一个产生}。其中，分解为互素-不可约理想时涉及的是乘积表示；其余三种分解则是作为最小公倍数的约化（§\,2）表示。准素理想------不可约理想也都是准素的------与相伴素理想之间的\emph{联系}也保持不变：对每个准素理想 $\ideal Q$，唯一确定一个相伴素理想 $\ideal P$，它是 $\ideal Q$ 的因子，并且它的某个幂可被 $\ideal Q$ 整除。若 $\ideal P^\varrho$ 是这种幂中最低的一个--$\varrho$ 是 $\ideal Q$ 的指数--，那么在这里 $\ideal P^\varrho$ 却不必与 $\ideal Q$ 相同。\emph{唯一性定理}于是表述如下：

\emph{分解 1 和 2 是唯一的；在两个不同的分解 3 或 4 中，分量个数和相伴素理想相同}\footnote{大概除此以外，指数也相同，更一般地，对应分量还同构。}\emph{；在分量中出现的孤立理想（§\,7）唯一确定。}

为了证明分解定理，首先从有限性条件推出“有限链定理”，这个定理最早由 Dedekind 对有限数模提出；由此导出每个理想作为有限多个不可约理想的最小公倍数的表示 4。通过改造分量可约性的概念，可以由此得到基本的\emph{关于分解为不可约理想的分解 4 的唯一性定理}。再通过每次合并有限多个分量，便上升到其余分解；这些分解的唯一性定理于是作为唯一性定理 4 的推论得到。

\protect\Example{66}\NFolio{19}{27}最后还将证明（§\,9），在更弱假设下，表示为有限多个不可约分量仍然成立；环领域的交换性并非必要，而且只需考虑关于该领域的一个模来代替理想。在这个更一般的情形下，两个不同分解中分量个数相等仍然成立；而素与准素的概念则依赖于交换性和理想概念。相反，互素概念对非交换领域中的理想仍然有效。

四种分开的分解确实出现的最简单环领域，是所有以任意复数为系数的 $n$ 个变量的多项式的领域。在这里，各个分解可以通过代数簇的性态作非有理的解释；而相伴素理想的唯一性定理，对应于消去理论的基本定理，即代数簇可唯一分解为不可约代数簇。其他例子由所有由多项式构成的有限整环给出（§\,10）。不过即使是全体偶数的简单领域，更一般地说全体可被一个固定数整除的数的领域，也已经给出了部分分开的分解的例子（§\,11）。非交换领域中的理想论的一个例子由初等因子理论提供（§\,12），在那里存在分解为不可约理想、相应地分解为不可约类的唯一分解。这些不可约类完全刻画初等因子的不可约组成部分；对于通常的初等因子理论失效的领域，它们也许可以看作初等因子的等价物。

关于已有文献，需要说明如下。对于具有任意复系数或整数系数的多项式领域，分解为最大准素理想是由 Lasker 给出的，并由 Macaulay 在若干方面进一步推进。\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), 第 20 页, 定理 VII 和 XIII。--- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), 第 66 页.} 二者都依赖消去理论，因此使用了一个多项式能唯一表示为不可约多项式乘积这一事实。实际上，理想的分解定理独立于这个假设；代数数域中的理想论已经使人预料到这一点，而本文则证明了它。在 Lasker 和 Macaulay 那里，准素理想也是以消去理论中的概念为基础来定义的。

\NFolio{19}{28}分解为不可约理想以及分解为相对素-不可约理想，在文献中似乎即使对于多项式领域也未被注意到；只有 Macaulay 处有一条关于孤立准素理想唯一性的说明。

分解为互素-不可约理想，是 Schmeidler\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), 第 29 页.} 对多项式领域给出的，其中使用了消去理论来证明有限性。不过这里的唯一性定理只对理想类表述，而不是对理想本身表述。后一种唯一性定理出现在一篇合著论文中，\footnote{E. Noether--W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), 第 1 页.} 其中讨论的是非交换多项式领域中的理想。那里只使用有限理想基，因此定理和方法对一般环领域仍然成立；借助本文，可以在个数相等方面把它们加强（§\,11）。这些研究是对上述两篇论文所依据的概念形成的强烈推广和进一步发展。两篇论文的本质是从表示为最小公倍数过渡到剩余类系统的加法分解。这里为了表述简单起见，仍然停留在最小公倍数上；于是与加法分解相对应的，是把可约性的概念改造成补的一个性质（§\,3）。不过，根据本质上对应于那篇合著论文的考虑，所有列出的定理也都可以看成剩余类系统及某些子系统的加法分解定理。这个剩余类系统形成一个与最初作为基础的环同样一般的环；事实上，任意环都可以看成某个理想的剩余类系统，这个理想对应于环元素之间全部恒等关系；或者，也可以看成这些关系的一个子系统的剩余类系统，只要把其余关系也看作在该领域中已经满足。

这个说明也给出了 Fraenkel 论文的位置。\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), 第 139 页。Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), 第 121 页。} Fraenkel 考察满足若干限制条件的环的加法分解（正则元素的存在、除以这些元素、可分解性条件）；这些条件使得对于相应的理想，四种分解重合。由于这种重合，他的有限性条件------理想只应有有限多个真因子，而他有时又部分地放弃这一条件------也不比我们的条件更强。Fraenkel \NFolio{19}{29}的出发点，是由他的论文那些不同的、本质上代数的目标所决定；然后他通过代数扩张达到限制条件较少的更一般的环。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{环领域，理想，有限性条件。}
\end{center}\nopagebreak[4]

\textbf{1.} 作为基础的领域 $\Sigma$ 应当是在抽象定义下的（交换）\emph{环}\footnote{这个定义取自 Fraenkel 的任教资格论文，省去了他的限制条件 6、I 和 II；为此必须把加法交换律包括进来。因此，这些就是定义一个域的各条定律，只是省去了乘法的可逆性。}；也就是说，$\Sigma$ 由一个元素系统 $a,b,c,\ldots,f,g,h,\ldots$ 组成，其中把一个满足通常条件的关系定义为\emph{相等}；并且在其中，由两个运算（结合方式）--\emph{加法}和\emph{乘法}--总能从任意两个环元素 $a$ 和 $b$ 唯一地得到第三个元素，分别作为和 $a+b$ 以及积 $a\cdot b$。这个环以及除此以外完全任意的运算，必须满足以下定律：
\begin{enumerate}
\item \emph{加法结合律：$(a+b)+c=a+(b+c)$。}
\item \emph{加法交换律：$a+b=b+a$。}
\item \emph{乘法结合律：$(a\cdot b)\cdot c=a\cdot(b\cdot c)$。}
\item \emph{乘法交换律：$a\cdot b=b\cdot a$。}
\item \emph{分配律：$a\cdot(b+c)=a\cdot b+a\cdot c$。}
\item \emph{无限制且唯一的减法定律。} 在 $\Sigma$ 中存在唯一的元素 $x$ 满足方程 $a+x=b$。（记作 $x=b-a$。）
\end{enumerate}
由这些性质推出零元的存在；但环不必有单位元；并且两个元素的乘积可以为零，而任一因子都不为零。若一个环中乘积为零总推出某个因子为零，并且此外还具有单位元，则称这样的环为\emph{真正的整环}。对于有限和 $a+a\ldots+a$，我们引入通常的缩写记号 $na$；这里整数 $n$ 只应看作缩写符号，而不是环元素，并且由 $a=1\cdot a$、$na+a=(n+1)a$ 递归地定义。

\textbf{2.} 在 $\Sigma$ 中，所谓一个\emph{理想} $\ideal M$\footnote{理想用大德文字母表示。$\ideal M$ 是为了让人想起多项式中的理想这一例子；这个理想通常称为“模”或型模。顺便说，§§\,1--3 只使用模的性质，而不使用理想性质；参见 §\,9。}，是指 $\Sigma$ \NFolio{19}{30}中满足以下两个条件的元素系统：
\begin{enumerate}
\item \emph{$\ideal M$ 与 $f$ 一起还包含 $a\cdot f$，其中 $a$ 是 $\Sigma$ 的任意元素。}
\item \emph{$\ideal M$ 与 $f$ 和 $g$ 一起还包含差 $f-g$}；因此与 $f$ 一起，对每个整数 $n$ 还包含 $nf$。
\end{enumerate}
若 $f$ 是 $\ideal M$ 的元素，我们照常用 $f\equiv0(\ideal M)$ 表示，并说 \emph{$f$ 可被 $\ideal M$ 整除}。若 $\ideal N$ 的每个元素同时也是 $\ideal M$ 的元素，因而可被 $\ideal M$ 整除，我们说：\emph{$\ideal N$ 可被 $\ideal M$ 整除}；用符号写作：$\ideal N\equiv0(\ideal M)$。若 $\ideal M$ 含有不同于 $\ideal N$ 的元素，因而反过来不被 $\ideal N$ 整除，则称它为 $\ideal N$ 的\emph{真因子}。由 $\ideal N\equiv0(\ideal M)$；$\ideal M\equiv0(\ideal N)$ 推出 $\ideal N=\ideal M$。

其他熟知的概念也逐字保留。两个理想 \protect\Example{40}$\ideal A$ 和 $\ideal B$ 的\emph{最大公因子}--$\ideal D=(\ideal A,\ideal B)$--指的是所有可表示为 $a+b$ 形式的元素的全体，其中 $a$ 遍历 $\ideal A$ 的所有元素，$b$ 遍历 $\ideal B$ 的所有元素；$\ideal D$ 又是一个理想。同样，无穷多个理想的最大公因子------$\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$------定义为所有这样的元素 $d$ 的全体，它们可表示为每次有限多个理想的元素之和：$d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$；这里 $\ideal D$ 也仍然是一个理想。

特别地，若理想 $\ideal M$ 含有有限多个元素 $f_1,f_2,\ldots,f_\varrho$，使得 \[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{即}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\] 对于每个 $f\equiv0(\ideal M)$ 都成立，其中 $a_i$ 是\emph{环领域}中的量，$n_i$ 是整数，那么 $\ideal M$ 称为\emph{有限理想}；$f_1,\ldots,f_\varrho$ \protect\Example{45}称为一个\emph{理想基}。

下面我们只以\emph{满足有限性条件的环 $\Sigma$ 为基础：$\Sigma$ 中的每个理想都是有限的，因此具有一个理想基。}

\textbf{3.} 从有限性条件直接推出支撑以下所有考察的结果。

\textbf{定理 \protect\Example{93}I}（\emph{有限链定理}）\footnote{Dedekind 首先对数模提出：Zahlentheorie, Suppl. XI, §\,172, 定理 VIII（第 4 版）；我们的证明和“链”这一名称取自那里。关于多项式中的理想，见 Lasker, 前引文，第 56 页（引理）。不过在两种情形中，这个定理都只是零散地得到应用。我们的应用则始终依赖于\emph{选择公设}。}：\emph{设 $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ 是 $\Sigma$ 中一个可数无穷的理想系统，其中每个理想都可被下一个理想整除。那么从某个有限指标 $n$ 起，所有理想都相同，$\ideal M_n=\ideal M_{n+1}=\cdots$。换言之：若 $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ 构成一个单纯有序的理想链，并且每个理想都是紧前一个理想的真因子，则这个链在有限步后中止。}

事实上，令 $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ \NFolio{19}{31}为该系统的最大公因子，并令 $f_1\ldots f_k$ 为 $\ideal D$ 的一个基；由有限性条件这样的基总是存在。由整除假设可知，$\ideal D$ 的每个元素同时也是链中某一个理想的元素；因为从 \[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\] 得到 $g\equiv0(\ideal M_s)$，因而 $f\equiv0(\ideal M_s)$。当 $f$ 是若干组成部分之和时，同样成立。因此存在有限指标 $n$，使得 \[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\] 反过来由于 $\ideal M_n\equiv0(\ideal D)$，得到 $\ideal M_n=\ideal D$；又由于 \[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\]，对每个 $i$ 也有 $\ideal M_{n+i}=\ideal D=\ideal M_n$，定理得证。

还应指出，反过来，理想基的存在又可由这个定理推出，因此\emph{有限性条件也本可以用这种不依赖基的形式}来表述。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{把一个理想表示为有限多个不可约理想的最小公倍数。}
\end{center}\nopagebreak[4]

理想 \protect\Example{56}$\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ 的\emph{最小公倍数} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$，照通常的方式，定义为既能被 $\ideal B_1$，又能被 $\ideal B_2$，$\ldots$，又能被 $\ideal B_k$ 整除的元素全体；用符号写为：\[
 \text{由 }f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{推出：}\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k])
\] 并且反过来也成立。最小公倍数又是一个理想；理想 $\ideal B_i$ 我们也称为\emph{该分解的分量}。

\textbf{定义 I.} \emph{表示 $\ideal M=[\ideal B_1\cdots\ideal B_k]$ 称为约化表示，如果没有一个 $\ideal B_i$ 整除其余理想的最小公倍数 $\ideal A_i$，并且没有一个 $\ideal B_i$ 能由一个真因子替换\footnote{一个非约化表示的例子是 $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ 对于每个指数 $\lambda\ge2$ 都成立；对应于 $\lambda=1$ 的表示 $[(x),(x^2,y)]$ 是相应的一个约化表示。（这个表示是在战争中阵亡的 K. Hentzelt 告诉我的，作为准素理想分解不唯一的最简单例子。）}。如果这些条件只对理想 $\ideal B_i$ \NFolio{19}{32}满足，则称该表示关于 $\ideal B_i$ 是约化的。最小公倍数 $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ 称为 $\ideal B_i$ 的补。只满足第一条件的表示称为最短表示。}

因此，在把一个理想表示为最小公倍数时，依照下面的结果，只限于约化表示就足够了。

\textbf{引理 I.} \emph{一个理想作为有限多个理想的最小公倍数的任一表示，至少能以一种方式由一个约化表示代替；这样的表示尤其可以通过逐次分解达到。}

事实上，设 $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ 是 $\ideal M$ 的任一表示。我们依次删去那些整除保留下来的理想的最小公倍数的 $\ideal B_i^*$。由于其余理想仍然给出 $\ideal M$，所以在这样得到的表示 \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\] 中第一条件得到满足，因此它是一个最短表示；并且如果把任意 $\ideal B_i$ 换成一个真因子，这个条件仍然得到满足。第二条件则总是可以由有限链定理（定理 I）达到。若设 \[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\] 其中每个 $\ideal B_i^{(\nu)}$ 都是其紧前一个理想的真因子，那么由该定理，链 $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ 必须在有限步后中止；因此在表示 $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ 中，理想 $\ideal B_i^{(n)}$ 不再能由真因子替换；如果 $\ideal A_i$ 被一个真因子替换，这一点当然仍然成立。把这个过程依次应用于每个 $\ideal B_i$，每次都用已经约化的 $\ideal B$ 来形成补，就得到一个约化表示。\footnote{这种表示并不由给定的表示唯一决定，这一点由前面的例子说明。对于 $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$，其中 $\lambda\ge2$，除了 $[(x),(x^2,y)]$ 之外，对任意 $\mu$，还有 $[(x),(x^2,\mu x+y)]$ 也是一个约化表示。}

为了逐次得到这样的表示，还需要说明：由各个约化表示 \[
 \ideal M=[\ideal B_1,\ideal C_1],\quad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\] 可以推出所得表示 $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$ 也是约化的。为此，只需证明：由约化表示 \[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C];\qquad
 \ideal C=[\ideal C_1,\ideal C_2]
\] 可得约化表示 $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$。实际上，按假设，没有 $\ideal B$ \NFolio{19}{33}整除它的补；若这种情形对某个 $\ideal C_i$ 发生，则与第一个表示中的假设相反，$\ideal C$ 可以由一个真因子替换，因为由第二个约化表示，$\ideal C_1$ 和 $\ideal C_2$ 都是 $\ideal C$ 的真因子；所以这个表示是最短表示。又按假设，没有 $\ideal B$ 能由一个真因子替换；若这对某个 $\ideal C_i$ 是可能的，由于 $\ideal C$ 的表示是约化的，这就会与假设相反地对应于把 $\ideal C$ 换成一个真因子。于是\emph{引理得证}。

\textbf{定义 II.} \emph{一个理想 $\ideal M$，如果能表示为两个真因子的最小公倍数，则称为可约的；在相反情形下称 $\ideal M$ 为不可约的。}

现在我们借助有限链定理 I，并使用约化表示，证明：

\textbf{定理 II.} \emph{每个理想都可以表示为有限多个不可约理想的最小公倍数。}\footnote{这种表示一般并不唯一，这一点由前面的例子说明：$(x^2,xy)=[(x),(x^2,\mu x+y)]$。两个分量对任意 $\mu$ 都是不可约的。事实上，$(x)$ 的所有因子都形如 $(x,g(y))$，其中 $g(y)$ 表示 $y$ 的一个多项式；所以其中任意两个的最小公倍数也具有这种形式，因而是 $(x)$ 的一个真因子。$(x^2,\mu x+y)$ 只具有\emph{唯一的}因子 $(x,y)$，所以也必然是不可约的。}

因为任意理想 $\ideal M$ 或者是不可约的；这时 $\ideal M=[\ideal M]$ 就是定理 II 所要求的表示；或者有 $\ideal M=[\ideal B_1,\ideal C_1]$，其中 $\ideal B_1,\ideal C_1$ 是 $\ideal M$ 的真因子，并且由引理 I 可以假定该表示为约化表示。对于 $\ideal C_1$，同样的二择一情形成立：它或者是不可约的，或者存在一个约化表示 $\ideal C_1=[\ideal B_2,\ideal C_2]$。

这样继续下去，就得到一列约化表示 \srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}} 在链 $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$ 中，每个 $\ideal C_i$ 都是其紧前一个理想的真因子，因此该链在有限步后终止；存在一个指标 $n$，使得 $\ideal C_n$ 不可约。再由引理 I，表示 $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ 是约化的；因此 $\ideal C_n$ 不能整除它的补 $\ideal A_n$，并且在表示 $\ideal M=[\ideal A_n,\ideal C_n]$ 中，理想 $\ideal C_n$ 不能由一个真因子替换。必要时把 \NFolio{19}{34}$\ideal A_n$ 换成一个真因子，\footnote{事实上，这个表示关于 $\ideal A_n$ 也约化；这一点将在 §\,3（引理 IV）中作为引理 I 的逆命题得到证明。} 从而使表示成为约化表示，由此可见，每个\emph{可约理想都有一个约化表示，表示为一个不可约理想和一个与之互补的理想的最小公倍数}。因此，在列 (1) 中，可以不失一般性地假定所有 $\ideal B_i$ 都不可约；重复上述论证，就得到一个不可约的 $\ideal C_n$ 的存在，从而\emph{定理} II \emph{得证}。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{两个不同的不可约理想分解中分量个数的相等性。}
\end{center}\nopagebreak[4]

为了证明个数相等，首先必须用一个理想的补的性质来表达该理想的可约性或不可约性，如下述定理所示。

\textbf{定理 III。}\footnote{定理 III 对应于 Schmeidler 以及 Noether--Schmeidler 的工作中从模到剩余群的过渡（参见引言）。$\ideal A$ 对应于剩余群；$\ideal N_1$ 与 $\ideal N_2$ 对应于剩余群所分解成的子群。}\emph{设最短表示 $\ideal M=[\ideal A,\ideal C]$ 关于 $\ideal C$ 是约化的。那么 $\ideal C$ 可约的充要条件是，存在两个理想 $\ideal N_1$ 与 $\ideal N_2$，它们是 $\ideal M$ 的真因子，使得} \srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.} 由此还可推出：\emph{如果条件 (2) 满足，而 $\ideal C$ 是不可约的，那么至少有一个 $\ideal N_i$ 不是 $\ideal M$ 的真因子；即 $\ideal N_i=\ideal M$。}

设 $\ideal C=[\ideal C_1,\ideal C_2]$，其中 $\ideal C_1,\ideal C_2$ 是 $\ideal C$ 的真因子。于是 \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\] 这里理想 $[\ideal A,\ideal C_i]$ 是 $\ideal M$ 的真因子；否则 $[\ideal A,\ideal C]$ 关于 $\ideal C$ 就不是约化的。由于被 $\ideal A$ 整除的条件也满足，\emph{条件} (2) \emph{的必要性得证}。（表示 (2) 不是约化的，因为某个 $[\ideal A,\ideal C_i]$ 可以由 $\ideal C_i$ 代替。）

反过来，设 (2) 满足。构造理想 \[
 \ideal C_1=(\ideal C,\ideal N_1);\qquad
 \ideal C_2=(\ideal C,\ideal N_2);\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\] 于是 $\ideal C$ 同时被 $\ideal C_1$ 和 $\ideal C_2$ 整除，因而也被它们的最小公倍数 $\ideal C^*$ 整除。为了证明 $\ideal C^*$ 被 $\ideal C$ 整除，设 \[
 f\equiv0(\ideal C^*);\ \text{因而}\ f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2)
 \quad\text{或者}\quad f=c+n_1;\quad f=\bar c+n_2,
\] 其中 $c,\bar c,n_1,n_2$ 分别是 $\ideal C,\ideal N_1,\ideal N_2$ 中的量；特别地，$n_i$ 被 $\ideal A$ 整除。于是差 \[
 g=c-\bar c=n_2-n_1
\] \NFolio{19}{35}既被 $\ideal C$ 整除，又被 $\ideal A$ 整除，因而被 $\ideal M$ 整除。又因为 $n_1=n_2+m$，所以 $n_1$（同样 $n_2$）既被 $\ideal N_1$ 整除，又被 $\ideal N_2$ 整除，因而被 $\ideal M$ 整除。因此 \[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\] 此时 $\ideal C_1$ 和 $\ideal C_2$ 是 $\ideal C$ 的真因子；因为若 $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$，则 $\ideal N_i$ 被 $\ideal C$ 整除，于是 $\ideal N_i$ 由于被 $\ideal A$ 整除便等于 $\ideal M$，这与假设矛盾。因此 $\ideal C=[\ideal C_1,\ideal C_2]$ 已被认作可约；\emph{定理} III \emph{得证}。

注意，几乎同样的思考还给出下述结果。

\textbf{引理 II。}\emph{在一个最短表示 $\ideal M=[\ideal A,\ideal C]$ 中，如果理想 $\ideal C$ 能用一个真因子替换，那么 $\ideal C$ 是可约的。}

也就是说，设 \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\] 并置 \[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\] 那么 $\ideal C$ 又被 $\ideal C^*$ 整除。由 $f\equiv0(\ideal C^*)$ 还得到 \[
 f=c_1=a+c.
\] 差 $a=c_1-c$ 因而既被 $\ideal A$ 整除，又被 $\ideal C_1$ 整除，所以被 $\ideal M$ 整除；于是 $c_1=c+m$；$f\equiv0(\ideal C)$；$\ideal C^*=\ideal C$。\par 由于按照假设，$\ideal C_1$ 和 $(\ideal A,\ideal C)$ 都是 $\ideal C$ 的真因子，故 $\ideal C=\ideal C^*$ 已被认作可约。

因此，一个\emph{不可约}的 $\ideal C$ 不能被一个真因子替换。

现在给定 \emph{$\ideal M$ 作为}（\emph{有限}）\emph{多个不可约理想的最小公倍数的两个不同最短表示}：\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\] 根据引理 II 后面的注记，这两个表示同时也是\emph{约化的}。我们先证明：

\textbf{引理 III。}\emph{对于每一个补 $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$，存在一个理想 $\ideal D_j$，使得 $\ideal M=[\ideal A_i,\ideal D_j]$。}

事实上，若置 $\ideal M=[\ideal D_1,\ideal C_1]$，$\ideal C_1=[\ideal D_2,\ideal C_{12}]$ 等等，则得到 \[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\] \NFolio{19}{36}这里对 $\ideal N_1=[\ideal A_i,\ideal D_1]$、$\ideal N_2=[\ideal A_i,\ideal C_1]$，定理 III 的条件 (2) 被满足，因为 $\ideal M=[\ideal A_i,\ideal B_i]$ 关于 $\ideal B_i$ 是约化的，并且该表示是最短的。既然 $\ideal B_i$ 按假设是\emph{不可约}的，必有一个 $\ideal N_i$ 等于 $\ideal M$。

如果 $\ideal N_1=\ideal M$，引理即得证；如果 $\ideal N_2=\ideal M$，则相应地有 $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$，按同样的推理又必须有一个分量等于 $\ideal M$。如此继续下去，或者得到 $\ideal M=[\ideal A_i,\ideal D_j]$，其中 $j<l$；或者得到 $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$。由于 $\ideal C_{1\ldots l-1}=\ideal D_l$，\emph{引理}便\emph{得证}。

由此得到下述定理。

\textbf{定理 IV。}\emph{一个理想作为不可约理想的最小公倍数的两个不同最短表示中，分量的个数相同。}

事实上，由引理对 $i=1$ 得 \[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 =[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\] 现在考虑两个分解 \[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\] 并对 $\ideal B_2$ 的补 $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ 重复上述推理，得到 \[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
           =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k];
\] 并且继续这个过程得到 \[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\] 由于假设中表示 $\ideal M=[\ideal D_1\cdots\ideal D_l]$ 是最短的，因此没有任何一个 $\ideal D$ 可以省去；所以 $\ideal D_{j_i}$ 中\emph{彼此不同}的理想必须穷尽所有 $\ideal D$，从而 $k\ge l$。在引理和随后的推理中把 $\ideal B$ 与 $\ideal D$ 全部互换，就相应得到 $l\ge k$，因此 $k=l$，\emph{个数相等}得证。由此还推出，理想 $\ideal D_{j_i}$ 两两不同；否则用这些 $\ideal D_{j_i}$ 所作的最短表示会出现少于 $k$ 个分量。因此可以选择记号，使 $\ideal D_{j_i}=\ideal D_i$。同理，所有中间表示 $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ 也都是最短的，并且按引理 II 后的注记是约化的。

个数相等导出引理 I 的一个逆命题，即

\textbf{引理 IV。}\emph{在一个约化表示中，如果把分量合并成若干组，并形成每组的最小公倍数，那么所得表示仍然是约化的。换言之，由一个约化表示} \[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\] \emph{可推出，如果置 $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$，则 $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ 也是约化的。}

首先要注意，$\ideal N_i$ 不能整除它的补 $\ideal L_i$，因为这对它的任何因子 \NFolio{19}{37}$\ideal C_{ij}$ 都不成立；所以该表示是最短的。为了证明 $\ideal N_i$ 不能被任何真因子替换，我们把各个 $\ideal C$ 分解为它们的不可约理想 $\ideal B$\footnote{这里始终指用 $\ideal B$ 作的最短、因而约化的表示。}，于是得到（按引理 I 约化的）表示：\[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\] 现在设 $\ideal M=[\ideal N_i^*,\ideal L_i]$ 关于 $\ideal N_i^*$ 是约化的，且 $\ideal N_i^*$ 是 $\ideal N_i$ 的一个\emph{真}因子。由引理 II 得：\[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)];
\] 而这个表示必然关于 $\ideal N_i^*$ 是约化的，否则 $\ideal N_i^*$ 在 $\ideal M$ 中也可由一个真因子替换。必要时再把 $(\ideal N_i,\ideal L_i)$ 也替换为一个真因子，从而得到 $\ideal N_i$ 的一个约化表示。现在把 $\ideal N_i$ 的两个分量分解为不可约理想，则 $\ideal N_i$ 的不可约理想的个数 $\lambda_i$ 由各分量的个数相加而成；因此对应于真因子 $\ideal N_i^*$ 的不可约理想的个数必然小于 $\lambda_i$。可是这样一来，把 $\ideal M=[\ideal N_i^*,\ideal L_i]$ 分解为不可约理想，也会得到少于 $\sum_i\lambda_i$ 个理想，这\emph{与个数相等矛盾}。作为特殊情形 $\sigma=2$，还可推出表示 $\ideal M=[\ideal N_i,\ideal L_i]$ 关于补 $\ideal L_i$ 也是约化的。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{准素理想。两个不同的不可约理想分解中相伴素理想的唯一性。}
\end{center}\nopagebreak[4]

以下讨论的是准素理想和不可约理想之间的联系。

\textbf{定义 III。} \emph{一个理想 $\ideal Q$ 称为准素的，如果由 $a\cdot b\equiv0(\ideal Q)$；$a\not\equiv0(\ideal Q)$ 必然推出 $b^\varkappa\equiv0(\ideal Q)$，其中指数 $\varkappa$ 是一个有限数。}

这个定义也可以这样表述：若乘积 $a\cdot b$ 可被 $\ideal Q$ 整除，则或者某一个因子可被它整除，或者每一个因子的某个幂可被它整除。\emph{特别地，如果 $\varkappa$ 总等于 1，则该理想称为素理想。}

\NFolio{19}{38}由准素理想（相应地，素理想）的定义，借助基的存在，得到只涉及理想乘积的定义\footnote{两个理想的乘积 $\ideal A\cdot\ideal B$ 照通常意义理解为由所有量 $a\cdot b$ 及其有限和构成的理想。}：

\textbf{定义 IIIa。} \emph{一个理想 $\ideal Q$ 称为准素的，如果由 $\ideal A\cdot\ideal B\equiv0(\ideal Q)$；$\ideal A\not\equiv0(\ideal Q)$ 必然推出 $\ideal B^\lambda\equiv0(\ideal Q)$。如果 $\lambda$ 总等于 1，则该理想称为素理想。因此，对素理想 $\ideal P$，由 $\ideal A\cdot\ideal B\equiv0(\ideal P)$，$\ideal A\not\equiv0(\ideal P)$ 总推出 $\ideal B\equiv0(\ideal P)$。}

因为在 IIIa 中取 $\ideal A=(a)$、$\ideal B=(b)$ 时，定义 III 作为特殊情形被包含在内，所以按 IIIa 为准素的每一个理想也按 III 为准素。反过来，设 $\ideal Q$ 按 III 为准素，并设 IIIa 的假设 $\ideal A\cdot\ideal B\equiv0(\ideal Q)$ 成立。于是或者推出 $\ideal A\equiv0(\ideal Q)$，或者至少存在一个量 $a\equiv0(\ideal A)$，使得 $a\cdot\ideal B\equiv0(\ideal Q)$ 且 $a\not\equiv0(\ideal Q)$。若 $b_1\ldots b_r$ 是 $\ideal B$ 的一个理想基，则因 $a\cdot b_i\equiv0(\ideal Q)$，由定义 III 得到 \[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\] 由于 $
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r
$ 于是对于 $\lambda=\varkappa_1+\cdots+\varkappa_r$，任意 $\lambda$ 个量 $b$ 的乘积都可被 $\ideal Q$ 整除；由此证明了按 III 为准素的理想满足定义 IIIa。特别对素理想 $\ideal P$，由 $a\cdot\ideal B\equiv0(\ideal P)$，从而对每个 $b\equiv0(\ideal B)$ 有 $a\cdot b\equiv0(\ideal P)$，并且 $a\not\equiv0(\ideal P)$，可推出 $b\equiv0(\ideal P)$，因而 $\ideal B\equiv0(\ideal P)$。这样就证明了两个定义的等价性。

准素理想和素理想之间的联系由如下注记给出：所有具有这一性质--$p$ 的某个幂可被 $\ideal Q$ 整除------的元素 $p$ 的全体 $\ideal P$ 构成一个\emph{素理想}。首先显然 $\ideal P$ 是理想；因为与 $p_1$ 和 $p_2$ 一起，$a p_1$ 以及 $(p_1-p_2)$ 也具有上述性质。再按定义 IIIa 中所用的基论证，还得到存在一个数 $\lambda$，使得 $\ideal P^\lambda\equiv0(\ideal Q)$。

现在设 \[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P),
\] 于是由 $\ideal P$ 的定义得到：\[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q);
\] 因此由 $\ideal Q$ 的定义得到：\[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{从而}\qquad b\equiv0(\ideal P),
\] 由此 $\ideal P$ \emph{被证明是素理想}。$\ideal P$ 也可定义为所有具有下述性质的理想 $\ideal B$ 的最大公因子：$\ideal B$ 的某个幂可被 $\ideal Q$ 整除。因为每个这样的 $\ideal B$ 按定义都可被 $\ideal P$ 整除；所以这些 $\ideal B$ 的最大公因子 $\ideal D$ 也是如此。反过来，$\ideal P$ 本身就是这样的一个理想 $\ideal B$，因而可被 $\ideal D$ 整除，由此得出 $\ideal P=\ideal D$。所以 $\ideal P$ \NFolio{19}{39}是一个素理想，它是 $\ideal Q$ 的因子，并且它的某个幂可被 $\ideal Q$ 整除；这一性质唯一地定义了它。因为由：\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q);
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\] 推出：\[
 \ideal P^\lambda\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P);
\] 于是由素理想的性质推出：\[
 \ideal P\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}\equiv0(\ideal P);\qquad
 \ideal P=\bar{\ideal P}.
\] 综上所述，我们有

\textbf{定理 V。} \emph{对于每一个准素理想 $\ideal Q$，存在且只存在一个素理想 $\ideal P$，它是 $\ideal Q$ 的因子，并且它的某个幂可被 $\ideal Q$ 整除；$\ideal P$ 称为“相伴素理想”}\footnote{反命题不成立可由例子 $\ideal M=(x^2,xy)$ 看出。素理想 $(x)$ 满足全部条件，但 $\ideal M$ 不是准素的。}。\emph{$\ideal P$ 定义为所有具有下述性质的理想 $\ideal B$ 的最大公因子：$\ideal B$ 的某个幂可被 $\ideal Q$ 整除。若 $\varrho$ 是使 $\ideal P^\varrho\equiv0(\ideal Q)$ 成立的最小的数，则称 $\varrho$ 为 $\ideal Q$ 的指数}\footnote{一般并不像在有理整数或代数整数的领域中那样有 $\ideal P^\varrho=\ideal Q$；下面的例子说明了这一点：$\ideal Q=(x^2,y)$；$\ideal P=(x,y)$；$\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$；但 $\ideal Q\not\equiv0(\ideal P^2)$；所以 $\ideal Q$ 与 $\ideal P^2$ 不同。}。

现在我们证明准素性与不可约性之间的联系：

\textbf{定理 VI。} \emph{每一个非准素理想都是可约的；换言之，每一个不可约理想都是准素的}\footnote{这里反命题不成立，例如由 $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$ 其中 $\lambda\ge2$，可以看出。这里 $\ideal Q$ 是准素的，但可约。$\ideal Q$ 是准素的，是因为它包含 $x,y$ 的所有 $\lambda$ 维幂乘积；因此每个无常数项的多项式都有某个幂可被 $\ideal Q$ 整除。但若在 $a\cdot b\equiv0(\ideal Q)$ 中，多项式 $b$ 含有常数项------于是对每个 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\ideal Q)$------那么由于 $\ideal Q$ 的基多项式的齐次性，$a\cdot b$ 的每一个齐次组成部分都可被 $\ideal Q$ 整除，因而 $a$ 必须可被 $\ideal Q$ 整除。}。

设 $\ideal K$ 是一个\emph{非准素}理想。于是按定义 III 至少存在一对量 $a,b$，使得 \srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{（对每个 }\varkappa\text{）}.} 现在构造两个理想 \[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\] 它们按 (3) 是 $\ideal K$ 的真因子，并且由 (3) 有 \srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).} 对于最小公倍数 $\ideal K_0=[\ideal L_0,\ideal N_0]$ 的元素 $f$，现在有如下二择一情形。

\emph{或者}从 \[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{即}\qquad f\equiv a_1\cdot b\;(\ideal K)
\] \NFolio{19}{40}总可推出一个表示：\[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\] 于是按 (4) 有 $f\equiv0(\ideal K)$，从而 $\ideal K_0\equiv0(\ideal K)$；又因 $\ideal K\equiv0(\ideal K_0)$，也有 $\ideal K=\ideal K_0$，这就证明了 $\ideal K$ \emph{可约}。

\emph{或者}至少存在一个 $f\equiv0(\ideal K_0)$，对它不存在这样的 $l_0$。于是以属于这个 $f$ 的 $a_1$ 构造：\[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\] 那么由于 $a_1\cdot b\equiv0(\ideal L_0)$，由 (4) 也有：\srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);} 并且 $\ideal L_1$ 是 $\ideal L_0$ 的一个\emph{真}因子。

对于 $\ideal K_1=[\ideal L_1,\ideal N_1]$ 的元素 $f$，同样的二择一情形成立。

\emph{或者}由 \[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\] \[
 \text{即：}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{总推出：}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\] 从而按 (4') 有：$\ideal K=\ideal K_1$。

\emph{或者}至少对一个 $f$ 不存在这样的 $l_1$；这就导致构造 $\ideal L_2=(\ideal L_1,a_2)$、$\ideal N_2=(\ideal K,b^{2^2})$，并且有 $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$，其中 $\ideal L_2$ 是 $\ideal L_1$ 的一个\emph{真}因子。如此继续，我们一般地定义：\[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots;
\] \[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\] 其中 $a_i$ 由存在一个 $f$ 来定义，使得 \[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\] \[
 \text{即}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{但}\qquad a_i\not\equiv0(\ideal L_{i-1})
\] 这样一般有 $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$；$\ideal N_i$ 按 (3) 是 $\ideal K$ 的一个\emph{真}因子，而 $\ideal L_i$ 是 $\ideal L_{i-1}$ 的一个\emph{真}因子。所以由有限链定理 I，\emph{$\ideal L$ 的链必须在有限步后终止，例如终止于 $\ideal L_n$}。于是对每个 $f\equiv0(\ideal L_n)$；$f\equiv0(\ideal N_n)$，都有 $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}且 $l_n\equiv0(\ideal L_n)$；因而由上面的推理得到 $\ideal K=[\ideal L_n,\ideal N_n]$，\emph{这就证明了 $\ideal K$ 可约}。

由刚才证明的结果，\emph{相伴素理想的唯一性}如下推出：

设 \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\] 是 $\ideal M$ 作为不可约理想的最小公倍数的两个最短、因而约化的表示；不可约理想的个数按定理 IV 一致。于是按该定理，其中出现的中间表示（如那里所指出，可取指标 $j_i=i$）也是最短表示：\[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\] 于是得到 \[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i);
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\] 现在，由定理 VI，不可约理想 $\ideal B_i$ 和 $\ideal D_i$ 是准素的；于是存在两个数 $\lambda_i$ 和 $\mu_i$，使得 \srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).} 分别以 $\ideal P_i$ 和 $\bar{\ideal P}_i$ 表示 $\ideal B_i$ 和 $\ideal D_i$ 的相伴素理想；也就是说，$\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$，$\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$。由 (5) 得到 \[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\] 于是由素理想的性质得到 \[
 \ideal P_i\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i);
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\] 这就证明了：

\textbf{定理 VII。} \emph{在一个理想作为不可约理想的最小公倍数的两个不同最短表示中，相伴素理想一致；其中也可以有相同的素理想出现\footnote{例如注 ${}^{19})$ 的例子说明了这一点：$(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$ 其中 $\lambda\ge2$。这里两个相伴素理想都是 $(x,y)$。}，并且在每一个分解中出现的次数相同。因此，理想本身至少可以以一种方式两两对应，使得每次一个理想 $\ideal B_i$ 的某个幂可被与它对应的 $\ideal D_i$ \NFolio{19}{42}整除，反过来也成立。它们的个数按定理 IV 一致}\footnote{关于不可约理想中所含“孤立”理想的唯一性，参见 §\,7。}。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{把一个理想表示为最大准素理想的最小公倍数。相伴素理想的唯一性。}
\end{center}\nopagebreak[4]

\textbf{定义 IV。} \emph{如果一个最短表示 $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ 中所有 $\ideal Q$ 都是准素的，但任意两个 $\ideal Q$ 的最小公倍数不再是准素的，那么这个表示称为最大准素理想的最小公倍数表示。}

至少存在一个这样的表示，这是由把 $\ideal M$ 表为不可约理想的最小公倍数所得出的。因为这些理想都是准素的；或者此时已经有了由最大准素理想给出的表示，或者任意两个理想的最小公倍数又成为准素的。由于这里理想的个数减少了一个，重复这个过程便在有限步之后得到所求的表示。

按引理 IV，这个表示是约化的。反过来，每一个由最大准素理想给出的约化表示都以这种方式产生，正如把 $\ideal Q$ 分解为不可约理想所显示的那样。

为了在这里由定理 VII 推出相应的唯一性定理，必须按照下面的定理研究它同相伴素理想的联系。

\textbf{定理 VIII。} \emph{若准素理想 $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ 都有同一个相伴素理想 $\ideal P$，则它们的最小公倍数 $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ 也是准素的，并且以 $\ideal P$ 为相伴素理想。反过来，若 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ 是准素理想 $\ideal Q$ 的一个约化表示，则所有 $\ideal N_i$ 都是准素的，并且以 $\ideal Q$ 的相伴素理想 $\ideal P$ 作为它们的相伴素理想。}

为证明断言的第一部分，首先注意：若对每个 $i$ 有 $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$，则也有 $\ideal P^\tau\equiv0(\ideal Q)$，其中 $\tau$ 表示这些指数 $\varrho_i$ 中最大的一个。又因为 $\ideal P$ 也是 $\ideal Q$ 的因子，所以若 $\ideal Q$ 是准素的，则 $\ideal P$ 必然就是相伴素理想。由 \[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);\qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{（对每个 }k\text{）}
\] 因此推出 \[
 \ideal B\not\equiv0(\ideal P);
 \quad\text{因而}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\quad\text{（对每个 }k\text{）};
\] 从而 $\ideal A\equiv0(\ideal N_i)$；于是 $\ideal A\equiv0(\ideal Q)$，这就证明了 $\ideal Q$ 是准素的，并且 $\ideal P$ 是相伴素理想。

反过来，先设 \[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\] 是 $\ideal Q$ 由\emph{准素}理想 $\ideal N_i$ 给出的一个最短表示，并且分别以 $\ideal P_i$ 为相伴素理想。由 \[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q);\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\] （由于表示是最短的）于是得到 \[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q);\qquad
 \text{或}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\] 由于 $\ideal P_i$ \NFolio{19}{43}同时也是 $\ideal Q$ 的因子，所以对每个 $i$，$\ideal P_i$ 都与 $\ideal Q$ 的相伴素理想 $\ideal P$ 相同。

还要证明，在\emph{每一个约化}表示 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ 中，各 $\ideal N_i$ 都是准素的\footnote{这里约化表示是本质的，这由下面这个非约化表示的例子说明：$\ideal Q=[x^2,xy,y^\lambda]=[(x^2,xy,y^2,yz),(x,y^\lambda)]$ 其中 $\lambda\ge2$。这里 $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ 按上面所证并不是准素的；因为后一个表示是由准素理想给出的最短表示，但相伴素理想 $(x,y)$ 和 $(x,y,z)$ 不同。（按注 ${}^{19})$，$\ideal Q$ 是准素的。）}。为此，把各 $\ideal N_i$ 分解为它们的不可约理想 $\ideal B$；在这样得到的\emph{最短}表示 $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$ 中，每个理想都是准素的，并且按刚刚证明的结果以 $\ideal P$ 为相伴素理想。于是按上面已经证明的定理第一部分，对每个 $\ideal N_i$ 也有同样的结论，从而\emph{定理} VIII \emph{完全得证}。

\textbf{补充。} 由此还推出，一个\emph{素理想必然是不可约的}。因为由约化表示 $\ideal P=[\ideal N,\ideal L]$，按定理 VIII 得到 $\ideal N\equiv0(\ideal P)$；所以由于 $\ideal P\equiv0(\ideal N)$，也有 $\ideal P=\ideal N$，同样有 $\ideal P=\ideal L$。$\ideal P$ 的不可约性也可直接得到：因为由 $\ideal P=[\ideal N,\ideal L]$ 可推出 $\ideal N\cdot\ideal L\equiv0(\ideal P)$，$\ideal N\not\equiv0(\ideal P)$，$\ideal L\not\equiv0(\ideal P)$，这同素理想的定义性质相矛盾。

现在设 \[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\] 是 $\ideal M$ 作为最大准素理想的最小公倍数的两个约化表示。把各 $\ideal Q$ 分解为它们的不可约理想 $\ideal B$，把各 $\bar{\ideal Q}$ 相应地分解为不可约理想 $\ideal D$，便得到 $\ideal M$ 作为不可约理想的最小公倍数的两个约化表示；在这些表示中，按定理 VII，分量的个数以及相伴素理想都一致。按定理 VIII，出现在一个固定 $\ideal Q_i$ 中的所有不可约理想 $\ideal B$ 都有\emph{同一个相伴素理想} $\ideal P_i$；而属于 $\ideal Q_k$ 的 $\ideal P_k$ 必然与它不同，因为否则按定理 VIII 就不会有一个由最大准素理想给出的表示。于是 $\ideal Q$ 的个数 $\alpha$ 等于 $\ideal B$ 的不同相伴素理想 $\ideal P$ 的个数；这些不同的 $\ideal P$ \NFolio{19}{44}构成 $\ideal Q$ 的相伴素理想。对于 $\bar{\ideal Q}$ 相对于它们分解成 $\ideal D$ 的情形，同样成立。于是由定理 VII 推出 \emph{$\ideal Q$ 和 $\bar{\ideal Q}$ 的个数相等}，并且\emph{它们的相伴素理想一致}。同时还看出，在本节开头指出的把不可约理想合并为最大准素理想的过程，正是把所有具有同一个相伴素理想的理想，并且只把这些理想，合并在一起。定理 VIII 进一步显示了最大准素理想的不可约性性质：它们不允许作为最大准素理想的最小公倍数的约化表示。

综上，已经证明：

\textbf{定理 IX。} \emph{在一个理想作为最大准素理想的最小公倍数的两个约化表示中，分量的个数以及相伴素理想一致，而这些相伴素理想彼此都不同。换句话说：可以把每个 $\ideal Q$ 与唯一的一个 $\bar{\ideal Q}$ 对应起来，使得 $\ideal Q$ 的某个幂可被 $\bar{\ideal Q}$ 整除，反过来也成立。}\footnote{不同表示的一个例子是定理 II 的注 ${}^{12})$ 中给出的：$(x^2,xy)=[(x),(x^2,\mu x+y)]$ 其中 $\mu$ 任意。由于相伴素理想 $\ideal P_1=(x)$、$\ideal P_2=(x,y)$ 彼此不同，所以这里涉及的是最大准素理想。--- 关于“孤立的”最大准素理想的唯一性，参见 §\,7。} \emph{--- $\ideal Q$ 和 $\bar{\ideal Q}$ 关于分解为最大准素理想具有不可约性性质。}

\textbf{补充。} 还要指出，如果不假设约化表示而只假设\emph{最短}表示，定理 IX 在本质上仍保持成立。若例如 $
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
$ 关于 $\ideal Q_i^*$ 是约化的，且 $\ideal Q_i^*$ 是 $\ideal Q_i$ 的真因子，$\ideal L_i$ 是 $\ideal Q_i$ 的补，则按引理 IV 得到：$
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)];
$ 而这个表示关于 $\ideal Q_i^*$ 是约化的。按定理 VIII--在应用它时必要时要把 $(\ideal L_i,\ideal Q_i)$ 替换为一个真因子--，$\ideal Q_i^*$ 于是是准素的，并且具有同 $\ideal Q_i$ 相同的相伴素理想 $\ideal P_i$。继续这个过程表明，对每一个这样的表示，都可以指定一个由最大准素理想给出的约化表示，使得分量的个数和相伴素理想一致。\emph{因此，即使在最短表示的情形下，两个不同表示中的分量个数和相伴素理想也一致。}

这样\emph{唯一}确定的、彼此不同的相伴素理想，将简称为“\emph{$\ideal M$ 的相伴素理想}”。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{把一个理想唯一地表示为相对素-不可约理想的最小公倍数。}
\end{center}\nopagebreak[4]

\textbf{定义 V。} \emph{若由 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 必然推出 $\ideal T\equiv0(\ideal S)$，则称理想 $\ideal R$ 对 $\ideal S$ 是相对素的。若 $\ideal R$ 对 $\ideal S$ 相对素，同时 $\ideal S$ 对 $\ideal R$ 相对素，则称 $\ideal R$ 和 $\ideal S$ 互相相对素。}\footnote{相对素条件并不对称。例如 $\ideal R=(x^2,y)$ 对 $\ideal S=(x)$ 是相对素的；但是 $\ideal S$ 对 $\ideal R$ 不是相对素的，因为 $\ideal S^2\equiv0(\ideal R)$，而 $\ideal T=\ideal S\not\equiv0(\ideal R)$。} \emph{如果一个理想不能表示为互相相对素的真因子的最小公倍数，则称它为相对素-不可约的。}

特别地，若不用 $\ideal T$，而取所有满足 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 的 $\ideal T$ \NFolio{19}{45}的最大公因子 $\ideal T_0$，则也有 $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ 且 $\ideal S\equiv0(\ideal T_0)$。因此，当 $\ideal R$ 对 $\ideal S$ 相对素时，$\ideal T_0=\ideal S$；当 $\ideal R$ 对 $\ideal S$ 不是相对素时，$\ideal T_0$ 是 $\ideal S$ 的真因子。\footnote{这样定义的 $\ideal T_0$ 与 Lasker 的“剩余模”相同；而在把它推广到数模而非理想时，它与 Dedekind 的两个模的“商”相同。Lasker, 前引文，第 49 页；Dedekind（Zahlentheorie），第 504 页。}

唯一性证明基于下列定理。

\textbf{定理 X。} \emph{1. 若 $\ideal R$ 对理想 $\ideal S_1\ldots\ideal S_\lambda$ 都是相对素的，则 $\ideal R$ 对它们的最小公倍数 $\ideal S$ 也是相对素的。}

\emph{2. 若理想 $\ideal S_1,
\ldots\ideal S_\lambda$ 对 $\ideal R$ 都是相对素的，则它们的最小公倍数 $\ideal S$ 对 $\ideal R$ 也是相对素的。}

\emph{3. 若 $\ideal R$ 对 $\ideal S$ 是相对素的，而 $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ 是 $\ideal S$ 的一个约化表示，则 $\ideal R$ 对每个 $\ideal S_i$ 也是相对素的。}

\emph{4. 若 $\ideal S$ 对 $\ideal R$ 是相对素的，则 $\ideal S$ 的每个因子 $\ideal S_i$ 对 $\ideal R$ 也是相对素的。}

1. 因为由 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 必然推出 $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$，所以按假设得到 $\ideal T\equiv0(\ideal S_i)$，从而 $\ideal T\equiv0(\ideal S)$。

2. 置 \[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda];
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots;
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda
\] 由 $\ideal T\cdot\ideal S\equiv0(\ideal R)$ 得到 $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$；所以按假设有 $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$。再由此得到 $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$，所以 $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$，最后得到 $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$；因此 $\ideal T\equiv0(\ideal R)$。

3. 令 $\ideal C_i$ 表示 $\ideal S_i$ 的补；由 $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$，再由于 $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$，也得到 $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$。\par 现在若 $\ideal T_0$ 是 $\ideal S_i$ 的真因子，则由于约化表示 $\ideal S=[\ideal S_i,\ideal C_i]$，$[\ideal T_0,
\ideal C_i]$ 也是 $\ideal S$ 的真因子，这同假设矛盾。

4. 由 $\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$，其中 $\ideal T_0$ \NFolio{19}{46}是 $\ideal R$ 的真因子，也推出 $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$；因此 $\ideal T_0$ 将是 $\ideal R$ 的真因子，同假设矛盾。

定义 V 特别表明，每个理想都对由 $\Sigma$ 的所有元素组成的单位理想 $\ideal O$ 是相对素的；\footnote{$\ideal O$ 只在关于整除性和最小公倍数的意义上起单位的作用，而不在乘积形成的意义上起单位的作用。例如，对于所有没有常数项的 $x$ 的整系数多项式所成的领域，有 $\ideal O=(x)$；对于所有偶数所成的领域，有 $\ideal O=(2)$。} 但是下面的定理只适用于不同于 $\ideal O$ 的理想。

由刚刚证明的定理 X 首先得到：

\textbf{引理 V。} \emph{一个理想作为互相相对素且不同于 $\ideal O$ 的理想的最小公倍数的每个表示，都是约化的。}

设 \[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,\ideal L_i]
\] 是这样的一个表示。按定理 X，2，$\ideal L_i$ 也对 $\ideal R_i$ 是相对素的；因此 $\ideal R_i$ 不能整除 $\ideal L_i$，表示就是最短的。因为如果 $\ideal L_i\equiv0(\ideal R_i)$，且 $\ideal L_i$ 对 $\ideal R_i$ 相对素，则由于 $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$，也会推出 $\ideal O\equiv0(\ideal R_i)$；于是 $\ideal R_i=\ideal O$，这按假设被排除。

现在设 $\ideal R_i$ 可由真因子 $\ideal R_i^*$ 替换；则按引理 II，$\ideal R_i$ 可约，并且得到 \[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,\ideal L_i)].
\] 必要时把 $(\ideal R_i,\ideal L_i)$ 替换为一个真因子 $(\ideal R_i,\ideal L_i)^*$，同样把 $\ideal R_i^*$ 替换为一个真因子，使得产生一个 $\ideal R_i$ 的约化表示，则定理 X，3 表明 $\ideal L_i$ 对 $(\ideal R_i,\ideal L_i)^*$ 也是相对素的；而由于表示最短，后者不同于 $\ideal O$。但是 $(\ideal R_i,\ideal L_i)^*$ 整除 $(\ideal R_i,\ideal L_i)$，且 $(\ideal R_i,\ideal L_i)$ 整除 $\ideal L_i$，由此得出矛盾。

由定理 X 还得到把这一点同相伴素理想联系起来的定理。

\textbf{定理 XI。} \emph{若 $\ideal R$ 对 $\ideal S$ 是相对素的，并且 $\ideal S$ 不同于 $\ideal O$，则 $\ideal R$ 的任何相伴素理想\footnote{$\ideal R$ 的相伴素理想的定义见 §\,5 末尾。} 都不能被 $\ideal S$ 的一个相伴素理想整除。反过来，若不存在这样的整除关系，则 $\ideal R$ 对 $\ideal S$ 是相对素的，当然 $\ideal S$ 也不同于 $\ideal O$。}

设 \[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],\qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\] 是 $\ideal R$ 和 $\ideal S$ 由最大准素理想给出的约化表示；$\ideal P_1
\ldots\ideal P_\alpha$ 以及 $\ideal P_1^*
\ldots\ideal P_\beta^*$ 为相伴素理想。我们用下列形式证明断言：若某个 $\ideal P$ 可被某个 $\ideal P^*$ 整除，则 $\ideal R$ 不可能对 $\ideal S$ 相对素，反过来也如此。

于是设 $\ideal P_\mu\equiv0(\ideal P_\nu^*)$，因而也有 $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$；由 $\ideal P_\nu^*$ 的定义推出 $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$，所以也有 $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$。现在令 $\ideal R^\tau$ 为可被 $\ideal Q_\nu^*$ 整除的 $\ideal R$ 的最低次幂。若 $\tau=1$，则 $\ideal R$ 可被 $\ideal Q_\nu^*$ 整除；但由于按假设 $\ideal S$ 不同于 $\ideal O$，所以 $\ideal R$ 对 $\ideal Q_\nu^*$ 不是相对素的。若 $\tau\ge2$，则 $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$，而 $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$，所以 $\ideal R$ 对 $\ideal Q_\nu^*$ 不是相对素的；\footnote{$\ideal R^0$ 未定义，因为 $\Sigma$ 不必含有单位元；所以必须预先处理 $\tau=1$ 的情形。即使在 $\Sigma$ 含有单位元的情形中，$\tau=0$ 也被关于 $\ideal S$ 的假设排除。} 因此在两种情形中，按定理 X，3，$\ideal R$ 对 $\ideal S$ 也不是相对素的。

反过来，若 $\ideal R$ \NFolio{19}{47}对 $\ideal S$ 不是相对素的，则按定理 X，1，$\ideal R$ 至少对一个 $\ideal Q_\nu^*$ 不是相对素的。因此有 \[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*);
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\] 并且由于 $\ideal Q_\nu^*$ 是准素的，得到 \[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{因而也有}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\] 于是对相伴素理想推出 \[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*);
\] 并且按素理想的性质，$\ideal P_\nu^*$ 因而至少整除一个 $\ideal P$，定理 XI 得证。

由定理 X 和 XI，现在如下得到分解为相对素-不可约理想的存在性\footnote{这种分解的存在性也可以直接证明，完全类似于 §\,2 中所证明的分解为有限多个不可约理想的存在性。} 和唯一性：

设 $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ 是 $\ideal M$ 由最大准素理想给出的一个约化（或至少最短）表示；$\ideal P_1,
\ldots,\ideal P_\alpha$ 为相伴素理想。我们把这些 $\ideal P$ 分成若干组，使得某一组中的任何理想都不能被另一不同组中的理想整除，而每一个单独的组又不能分裂成两个都具有这个性质的子组。

为了构造这样的分组，要注意按定义，每个组 $G$ 连同任一理想 $\ideal P$ 也必须包含它在 $\ideal P_1,
\ldots,\ideal P_\alpha$ 中出现的所有因子和倍数（即可被 $\ideal P$ 整除的那些）。例如，令 $\ideal P^{(i_1)}$ 为 $\ideal P$ 的所有倍数，$\ideal P_{j_1}^{(i_1)}$ 为 $\ideal P^{(i_1)}$ 的所有因子，$\ideal P_{j_1}^{(i_1 i_2)}$ 为 $\ideal P_{j_1}^{(i_1)}$ 的所有倍数，依此类推；一般地，$\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 表示 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ 的所有倍数，而 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ 表示 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 的所有因子。由于总共只涉及有限多个理想 $\ideal P$，这个过程必然在有限步之后中止，也就是说，不再产生与所有先前理想都不同的理想。这样得到的理想 $\ideal P$ 的全体，事实上构成了一个具有所需性质的组 $G$。

因为按定义，$G$ 连同每个 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ 也包含所有倍数 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$；连同每个 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 也包含所有因子 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$。但是其中也包含 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ 的所有因子，而 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 的倍数本身又仍然是 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$。因此，不在 $G$ \NFolio{19}{48}中的理想既不能是 $G$ 中理想的因子，也不能是它们的倍数。

但 $G$ 也满足不可约性条件。若存在分成两个子组 $G^{(1)}$ 和 $G^{(2)}$ 的分法，并且例如 $G^{(1)}$ 含有 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$（相应地，含有 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$），则它也含有所有先前的理想，因为这些理想交替地是倍数和因子（相应地，是因子和倍数）；所以它也含有 $\ideal P$，从而含有整个组 $G$。对不在 $G$ 中的理想作相同处理，就得到所有 $\ideal P$ 的一个分组 $G_1
\ldots G_\sigma$，并且该分组具有所需性质。这样的分组是唯一的；因为若 $G'_1
\ldots G'_\tau$ 是第二个分组，而 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$（相应地，$\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$）是 $G'_i$ 的一个元素，则按上面的论证，$G'_i$ 含有整个组 $G$，并且由于不可约性性质，它同 $G$ 相同。

现在令 $\ideal P_{i\mu}$（其中 $\mu$ 从 $1$ 到 $\lambda_i$）表示合并在一个组 $G_i$ 中的那些理想 $\ideal P$；由于所有 $\ideal P$ 都彼此不同，对应于一个最短表示的准素理想 $\ideal Q_{i\mu}$ 就唯一确定。置 \[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{则得}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma];
\] 我们证明，由此已经得到 $\ideal M$ 到相对素-不可约理想的分解。首先要注意，即使 $\ideal R_i=[\ideal Q_{i_1}\cdots\ideal Q_{i\lambda_i}]$ 只是最短表示，定理 XI 仍可应用，因为按定理 IX 的补充，相伴素理想已由此唯一确定。现在，$\ideal R_i$ 的任何相伴素理想 $\ideal P_{i\mu}$ 都不能被 $\ideal R_j$ 的相伴素理想 $\ideal P_{j\nu}$ 整除，反过来也不能；因此按定理 XI，$\ideal R_i$ 和 $\ideal R_j$ 互相相对素。并且按定理 XI，由于组 $G_i$ 的不可约性性质，每个单独的 $\ideal R_i$ 都是相对素-不可约的，因为在可约情形中所涉及的总是不同于 $\ideal O$ 的理想。再按引理 V，这还是一个约化表示，即使最初只是从由 $\ideal Q$ 给出的最短表示出发。反过来，按定理 XI，每个分解为相对素-不可约理想的分解都导向上面给出的 $\ideal P_{i\mu}$ 的分组。

现在设 \[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\] 是 $\ideal M$ 由相对素-不可约理想给出的第二个表示；它按引理 V 是约化的。于是，正如把这些 $\bar{\ideal R}$ 分解为最大准素理想所表明的那样，相伴素理想一致；因此，这些素理想的分组也一致，而其唯一性已经在上面证明。于是 $\tau=\sigma$；并且可以选择记号，使得 $\ideal R_i,
\bar{\ideal R}_i$ \NFolio{19}{49}属于同一个组。若 \[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\] 是由理想和补给出的表示，则由于 $\bar{\ideal R}_i$ 被归入同 $\ideal R_i$ 相同的组，按定理 XI，$\ideal L_i$ 对 $\bar{\ideal R}_i$ 也是相对素的，而 $\bar{\ideal L}_i$ 对 $\ideal R_i$ 是相对素的。由于 \[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\] 因此得到 \[
 \ideal R_i\equiv0(\bar{\ideal R}_i);
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i);
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\] 这样证明了：

\textbf{定理 XII。} \emph{每个理想都能唯一地表示为有限多个互相相对素且相对素-不可约的理想的最小公倍数。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{孤立理想的唯一性。}
\end{center}\nopagebreak[4]

\textbf{定义 VI。} \emph{若最短表示 $\ideal M=[\ideal R,\ideal L]$ 关于 $\ideal L$ 是约化的，并且 $\ideal R$ 的任何相伴素理想都不整除 $\ideal L$ 的任何相伴素理想，换言之，若 $\ideal L$ 对 $\ideal R$ 是相对素的，则称 $\ideal R$ 为孤立理想。}

于是表示 $\ideal M=[\ideal R,\ideal L]$ 满足引理 V 中表示 $\ideal M=[\ideal R_i,\ideal L_i]$ 的条件，而引理 V 证明：

\textbf{引理 VI。} \emph{若 $\ideal R$ 是最短表示 $\ideal M=[\ideal R,\ideal L]$ 的一个孤立理想，且该表示关于 $\ideal L$ 是约化的，则该表示关于 $\ideal R$ 也是约化的。}

因此，对孤立理想而言，总是处在约化表示中。在把 $\ideal R$ 和 $\ideal L$ 分解为不可约理想时出现的相伴素理想，互相补足为在 $\ideal M$ 的相应分解中出现的、唯一确定的相伴素理想。于是，属于 $\ideal R$ 的不可约理想分解的素理想，没有一个整除属于 $\ideal M$ 的相应分解的其余素理想。反过来，若这一条件成立，并且 $\ideal R$ 至少出现在一个关于 $\ideal R$ 约化的表示 $\ideal M=[\ideal R,\ideal L]$ 中，因而也出现在一个约化表示 $\ideal M=[\ideal R,\ideal L^*]$ 中，则按定义 VI，$\ideal R$ 是孤立的。由此得到下列不依赖于特殊补 $\ideal L$ 的定义。

\textbf{定义 VIa。} \emph{$\ideal R$ 称为孤立理想，如果属于 $\ideal R$ 的不可约理想分解的素理想不整除属于 $\ideal M$ 的相应分解的其余素理想，并且 $\ideal R$ 至少出现在一个关于 $\ideal R$ 约化的表示 $\ideal M=[\ideal R,\ideal L]$ 中。}\footnote{如果引入通常的相伴素理想（§\,5 末尾），则还必须加入一个特殊条件，即 $\ideal L$ 的相伴素理想全都不同于 $\ideal R$ 的相伴素理想。按照定义 VIa，就不再需要预先假定表示关于补是约化的。}

设 \[
 \ideal M=[\ideal R,\ideal L]=[\bar{\ideal R},\bar{\ideal L}]
\] 是 $\ideal M$ 由孤立理想 $\ideal R$ 和 $\bar{\ideal R}$ 以及补 $\ideal L$ \NFolio{19}{50}和 $\bar{\ideal L}$ 给出的两个表示，并且 $\ideal R$ 和 $\bar{\ideal R}$ 的相伴素理想一致。把 $\ideal L$ 和 $\bar{\ideal L}$ 分别替换为因子 $\ideal L^*$ 和 $\bar{\ideal L}^{*}$，使得表示成为约化的；则 $\ideal L^*$ 和 $\bar{\ideal L}^{*}$ 的相伴素理想也一致。由定理 XI，$\ideal L^*$ 对 $\bar{\ideal R}$ 是相对素的，而 $\bar{\ideal L}^{*}$ 对 $\ideal R$ 是相对素的。由于 \[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\] 于是得到 \[
 \ideal R\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\equiv0(\ideal R);
 \qquad
 \ideal R=\bar{\ideal R};
\] 因此，孤立理想由其相伴素理想唯一确定。这特别加强了关于分解为不可约理想、相应地分解为最大准素理想的定理 VII 和 IX；按照定理 IX 的补充，这里只需假定最短表示。综上，得到：

\textbf{定理 XIII。} \emph{在一个理想作为不可约理想、相应地作为最大准素理想的最小公倍数的每个最短表示中，孤立的不可约理想、相应地孤立的最大准素理想，是唯一确定的；不唯一性只涉及非孤立的不可约理想、相应地非孤立的最大准素理想。}\footnote{对于由多项式构成的理想，这一定理在分解为最大准素理想的情形下已由 Macaulay 不加证明地给出；他关于孤立和非孤立（imbedded）准素理想的定义，可以看作下面定义的一种非有理化表述。} \emph{一般地说，孤立理想由其相伴素理想唯一确定。}

在这样一个由不可约理想、相应地由最大准素理想给出的最短表示中，若理想 $\ideal B_i$、相应地 $\ideal Q_j$ 是非孤立的，则按定义，它们的补 $\ideal A_i$、相应地 $\ideal L_j$ 可被 $\ideal P_i$、相应地 $\ideal P_j$ 整除。因此 \[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{或相应地} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\] 反过来，若这些关系成立，则 $\ideal P_i$、相应地 $\ideal P_j$ 至少整除补的一个相伴素理想，因而按照定理 IX 的补充，也整除 $\ideal L_j$ 的那个因子 $\ideal L_j^*$ 的一个相伴素理想，后者给出关于 $\ideal L_j^*$ 约化的表示。因此 $\ideal B_i$、相应地 $\ideal Q_j$ \NFolio{19}{51}是非孤立的。特别地，若某个不可约理想 $\ideal B_i$ 的相伴素理想在 $\ideal M$ 的分解中出现不止一次，则它总是非孤立的。\emph{所以，非孤立准素理想还可由如下性质刻画：每个补的某个幂会被它整除；孤立准素理想则由这种情形不可能发生来刻画。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{把一个理想唯一地表示为互素-不可约理想的乘积。}
\end{center}\nopagebreak[4]

如果作为基础的环领域 $\Sigma$ 有单位元，也就是说有一个元素 $\varepsilon$，使得对 $\Sigma$ 的每个元素都有 $\varepsilon\cdot a=a$\footnote{由于乘法是交换的，$\Sigma$ 当然至多只有一个单位元：若 $\varepsilon_1$ 和 $\varepsilon_2$ 是两个单位元，则 $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$。}，那么互素理想可以定义如下。

\textbf{定义 VIII。} \emph{若两个理想 $\ideal R$ 和 $\ideal S$ 的最大公因子是由 $\Sigma$ \protect\Example{16}的所有元素组成的单位理想 $\ideal O=(\varepsilon)$，则称它们为互素的。若一个理想不能表示为两两互素理想的最小公倍数，则称它为互素-不可约的。}

注意，两个互素理想总是互相相对素的。按定义，存在元素 $r\equiv0(\ideal R)$ 和 $s\equiv0(\ideal S)$ 使得 $\varepsilon=r+s$。由 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 得到 $\ideal T\cdot r\equiv0(\ideal S)$，因而 $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$；相应地，由 $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ 得到 $\bar{\ideal T}\equiv0(\ideal R)$。\footnote{反命题不成立：例如 $\ideal R=(x)$ 和 $\ideal S=(y)$ 互相相对素，但并不互素。} 因此引理 V 表明，每个由两两互素理想给出的表示也都是约化的。

唯一性证明依赖于定理 X 的类似物：

\textbf{定理 XIV。} \emph{若 $\ideal R$ 与理想 $\ideal S_1
\ldots\ideal S_\lambda$ 中每一个都互素，则 $\ideal R$ 也与 $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$ 互素。反过来，若 $\ideal R$ 和 $\ideal S$ 互素，则 $\ideal R$ 与每个 $\ideal S_j$ 都互素。若 $\ideal R=[\ideal R_1\ldots\ideal R_\mu]$，并且每个 $\ideal R_i$ 都同每个 $\ideal S_j$ 互素，则 $\ideal R$ 和 $\ideal S$ 互素；这里反命题也成立。}

事实上，若 $\ideal R$ 与每个 $\ideal S_j$ 互素，则存在元素 $s_j$，使得 \[
 s_j\equiv0(\ideal S_j);
 \qquad
 s_j\equiv\varepsilon(\ideal R)
\] 因此 \[
 s_1\cdot s_2\cdots s_\lambda\equiv0(\ideal S);
 \qquad
 s_1\cdot s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,\ideal S)=(\varepsilon).
\] 由于 $(\ideal R,\ideal S)$ \NFolio{19}{52}可被每个 $(\ideal R,\ideal S_j)$ 整除，反命题随之成立。同一论证反复应用，即得第二部分。因为若在固定的 $i$ 下 $\ideal R_i$ 与 $\ideal S_1,
\ldots,\ideal S_\lambda$ 互素，则 $\ideal R_i$ 与 $\ideal S$ 互素；若这对每个 $i$ 都成立，则由于互素性是相互的，$\ideal S$ 与 $\ideal R$ 互素。反过来，$\ideal R$ 与 $\ideal S$ 的互素性给出 $\ideal S$ 与 $\ideal R_i$ 的互素性，因而也给出 $\ideal R_i$ 与 $\ideal S_j$ 的互素性。

分解为互素-不可约理想的存在性和唯一性的证明，\footnote{分解的存在性仍可直接仿照 §\,2 来证明；唯一性证明也可以直接进行（参见引言中关于 Schmeidler 以及 Noether--Schmeidler 的说明）。这里给出的证明同时说明了互素-不可约理想的结构。} 与相对素理想的相应证明一样，归结为一个唯一的分组。不过，由定理 XII，$\ideal M$ 的相对素-不可约理想 $\ideal R_1,
\ldots,\ideal R_\sigma$ 已经唯一确定，所以这里不需要再回到相伴素理想。

我们把 $\ideal M$ 的唯一确定的相对素-不可约理想 $\ideal R_1,
\ldots,\ideal R_\sigma$ 分成若干组，使得\emph{一组中的每个理想都同任何另一组中的每个理想互素，而单独一组不能再分成两个子组，使得一个子组的每个理想都同另一个子组的每个理想互素}。这样的分组如下得到：按定义，单个的组 $G$ 连同每个理想 $\ideal R$ 一起，也必须包含所有不与 $\ideal R$ 互素的理想。设这些理想为 $\ideal R_{i_1}$；再设 $\ideal R_{i_1i_2}$ 不与这些理想互素；一般地，设 $\ideal R_{i_1\ldots i_\lambda}$ 不与 $\ideal R_{i_1\ldots i_{\lambda-1}}$ 互素。由于总共只涉及有限多个理想，这个过程必须在有限步后中止，也就是说，不再给出与所有先前理想都不同的理想；这样得到的理想全体构成一个具有所需性质的组 $G$。因为按照 $G$ 的构造，所有不含于 $G$ 的理想都同 $G$ 中所含的一切理想互素。再设有一个分成两个子组 $G^{(1)}$ 和 $G^{(2)}$ 的分法，并设例如 $\ideal R_{i_1\ldots i_\lambda}$ 是 $G^{(1)}$ 的元素。由于互素性是相互的，$G^{(1)}$ 这时也必须包含 $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$，因而也包含 $\ideal R$，从而包含整个组 $G$，这就证明了不可约性。对不含于 $G$ 的组作相应处理，就得到所有 $\ideal R$ 的一个分组 $G_1,
\ldots G_\tau$。

\NFolio{19}{53}该分组是唯一的：若 $G'_1,
\ldots G'_{\tau'}$ 是第二个分组，并且 $\ideal R_{i_1\ldots i_\lambda}$ 是 $G'_i$ 的一个元素，则 $G'_i$ 含有 $\ideal R$，从而含有 $G_1$；又由不可约性条件，它不能含有不同于 $G_1$ 的元素；于是 $G'_i$ 等于 $G_1$。

令 $\ideal T_i$ 为合并在组 $G_i$ 中的那些理想 $\ideal R$ 的最小公倍数。我们证明 \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\] 是 $\ideal M$ 由互素-不可约理想给出的一个表示。先把各 $\ideal T$ 分解为 $\ideal R$，即可看出 $[\ideal T_1\cdots\ideal T_\tau]$ 的确表示 $\ideal M$。由定理 XIV，各 $\ideal T$ 两两互素，并且每个 $\ideal T$ 都是互素-不可约的。这证明了这种表示的存在性。

为证唯一性，设 $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ 是同类的第二个表示。把各 $\bar{\ideal T}$ 分解为相对素-不可约理想 $\ideal R$，定理 XIV 表明，出现在不同 $\bar{\ideal T}$ 中的理想 $\ideal R$ 互相互素，因而也互相相对素；所以它们同 $\ideal M$ 的唯一确定的相对素-不可约理想 $\ideal R$ 一致。各 $\bar{\ideal T}_i$ 还按照定理 XIV 诱导出这些 $\ideal R$ 的一个具有上述性质的分组 $G'_i$。由于该分组唯一，并且每个 $\bar{\ideal T}_i$ 又由组 $G'_i=G_i$ 唯一确定，故有 $\bar{\ideal T}_i=\ideal T_i$；唯一性得证。

对于两两互素的理想，最小公倍数还等于乘积。因为由定理 XIV，若 $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$，则补 $\ideal L_i$ 也同 $\ideal T_i$ 互素；于是存在元素 \[
 t_i\equiv0(\ideal T_i);
 \qquad
 l_i\equiv0(\ideal L_i);
 \qquad
 \varepsilon=t_i+l_i.
\] 由 $f\equiv0(\ideal T_i)$ 和 $f\equiv0(\ideal L_i)$ 得到 \[
 f=f\varepsilon=ft_i+fl_i
 \quad\text{从而也有}\quad
 f\equiv0(\ideal L_i\cdot\ideal T_i).
\] 反过来，$\ideal L_i\cdot\ideal T_i$ 可被 $[\ideal L_i,\ideal T_i]$ 整除，于是 $[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$；继续对 $\ideal L_i$ 作同样处理，得到 \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\] 因此：

\textbf{定理 XV。} \emph{每个理想都能唯一地表示为有限多个两两互素且互素-不可约的理想的乘积。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{将研究扩展到模。不可约模分解中分量个数的相等性。}
\end{center}\nopagebreak[4]

\NFolio{19}{54}现在我们说明，前三节中关于\emph{不可约}理想而非准素理想和素理想的内容，在较弱的假设下仍然有效。那些部分没有使用乘法交换律，而只涉及理想作为模的性质。因此它们对于关于非交换领域的模仍然有效；这类模现在需要定义。模的定义以一个具有下列性质的\emph{双重领域 $(\Sigma,T)$} 为基础：

\emph{$\Sigma$ 是一个抽象定义的非交换环}，也就是说，$\Sigma$ 是由元素 $a,b,c,\ldots$ 组成的系统，对它定义了两种合成：环加法 $(\#)$ 和环乘法 $(\times)$；它们满足 §\,1 中列出的法则，除了环乘法的交换律 4。

$T$ 是由元素 $\alpha,\beta,\gamma,\ldots$ 组成的系统；它同 $\Sigma$ 相关联，也定义了两种合成：\emph{加法}，它由任意两个元素 $\alpha,\beta$ 唯一地产生第三个元素 $\alpha+\beta$；以及 \emph{$T$ 的元素 $\alpha$ 同 $\Sigma$ 的元素 $c$ 的乘法}，它唯一地产生 $T$ 的一个元素 $c\cdot\alpha$。\footnote{这里处理的是一种“右侧”乘法、一个“右侧”领域 $T$，因而也处理“右侧”模和理想。若对 $T$ 改以左侧乘法 $\alpha\cdot c$ 为基础，则得到相应的左侧模和理想理论；$M$ 将连同 $\alpha$ 一起包含 $\alpha\cdot c$。结合律则取形式 $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$。}

这些合成满足下列法则：
\begin{enumerate}
\item 加法结合律：$(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$。
\item 加法交换律：$\alpha+\beta=\beta+\alpha$。
\item 无限制且唯一的减法法则：在 $T$ 中有且只有一个元素 $\xi$ 满足方程 $\alpha+\xi=\beta$（记作 $\xi=\beta-\alpha$）。
\item 乘法结合律：$a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$。
\item 分配律：\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
由这些条件，如所周知，可推出零元的存在，以及减法同乘法结合时分配律也成立：\[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta;
\] 其中 $(\dot{-})$ 表示 $\Sigma$ 中的减法。\emph{若 $\Sigma$ 含有单位元 $\varepsilon$，则还要求对 $T$ 的每个元素 $\alpha$ 都有 $\varepsilon\cdot\alpha=\alpha$。}

所谓 $(\Sigma,T)$ \NFolio{19}{55}中的模 $M$，指 $T$ 的元素系统，满足两个条件：
\begin{enumerate}
\item \emph{连同 $\alpha$，$M$ 也含有 $c\cdot\alpha$，其中 $c$ 是 $\Sigma$ 的任意元素。}
\item \emph{连同 $\alpha$ 和 $\beta$，$M$ 也含有差 $\alpha-\beta$}；因而连同 $\alpha$，对每个整数 $n$ 也含有 $n\alpha$。\footnote{整数在这里仍理解为缩写符号，而不是环元素。}
\end{enumerate}
按此定义，\emph{$T$ 本身构成 $(\Sigma,T)$ 中的一个模}。若特殊地，领域 $T$ 及其上所规定的合成同领域 $\Sigma$ 及其上有效的合成一致，则模 $M$ 成为 $\Sigma$ 中的右理想 $\ideal M$。若再假设 $\Sigma$ 交换，则得到通常的理想概念；因此它是模概念的一个特殊情形。\footnote{最简单的模例子是整系数线性型的模：这里 $\Sigma$ 由所有有理整数构成，而 $T$ 由所有整系数线性型构成。若在 $\Sigma$ 和 $T$ 中取代数整数而非有理整数，或例如取所有偶数，则得到稍一般的模。若不考虑线性型，而每次把全部系数的总体看作一个元素，则 $\Sigma$ 和 $T$ 中的合成实际上不同。非交换多项式环领域中的理想，是 Noether--Schmeidler 合作论文的主题。其他特殊非交换领域中的理想，在 Hurwitz 关于四元数数论的讲义（Berlin, Springer 1919）以及那里引用的 Du Pasquier 的著作中处理。}

对于模，§\,1 的所有定义仍然有效。因此 $\alpha\eqzero{M}$，相应地 $N\eqzero{M}$，表示 $\alpha$，相应地 $N$ 的每个元素，都是 $M$ 的元素；换言之，$\alpha$，相应地 $N$，可被 $M$ 整除。若 $M$ 含有不同于 $N$ 的元素，则 $M$ 是 $N$ 的真因子；由 $N\eqzero{M}$ 和 $M\eqzero{N}$ 推出 $M=N$。最大公因子和最小公倍数的定义同样逐字保持。若模 $M$ 特别含有有限多个元素 $\alpha_1\ldots\alpha_\varrho$，使得 $M=(\alpha_1\ldots\alpha_\varrho)$ 也就是说，对每个 $\alpha\eqzero{M}$ 有 \[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\] 其中 $c_i$ 是 $\Sigma$ 中的量，而 $n_i$ 是整数，则称 $M$ 为\emph{有限模}，并称 $\alpha_1\ldots\alpha_\varrho$ 为\emph{模基}。

\emph{以下我们同 §\,1 一样，只以满足有限性条件的领域 $(\Sigma,T)$ 为基础：$(\Sigma,T)$ 中的每个模都是有限的，因而有一个模基。}

对于这样的领域 $(\Sigma,T)$，定理 I 关于有限链的结论也对模成立，正如那里给出的证明所表明的；于是 §§\,2 和 3 的所有前提都满足。定义 I 以及关于最短表示和约化表示的引理 I 可直接转移；关于每个模可表示为有限多个不可约模的最小公倍数的定理 \NFolio{19}{56}II 也同样转移，其中引理 II 表明，每个这样的最短表示同时也是约化的。定理 III 也仍然有效，它通过补的性质表达一个模的可约性；由此推出引理 III，最后推出定理 IV，它断言\emph{一个模作为不可约模的最小公倍数的两个不同最短表示中，分量个数相等}。定理 IV 还给出引理 IV，作为引理 I 中关于约化表示命题的逆命题。

\emph{补充。} 同一论证表明，如果对于双边领域 $T$，也就是同时为右侧和左侧的领域，在各处都把模理解为\emph{双边模}，即连同 $\alpha$ 也含有 $c\cdot\alpha$ 和 $\alpha\cdot c$，并且连同 $\alpha$ 和 $\beta$ 也含有 $\alpha-\beta$ 的模，那么所有这些定理和定义仍然有效。

这些定理全都只依赖于\emph{整除性}和\emph{最小公倍数}的概念，而进一步的唯一性定理则本质上依赖于\emph{乘积概念}，因此不能直接转移。于是，准素理想和素理想的定义不能转移到模，因为 $T$ 的两个量的乘积没有定义。即使形式上可转移到非交换环，这一转移也会失去意义，因为在这里相伴素理想的存在不能证明；\footnote{因为由 $p_1^{\lambda_1}\eqzero{\ideal Q}$；$p_2^{\lambda_2}\eqzero{\ideal Q}$，这里不能推出 $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$；同样，由 $(a\cdot b)^\lambda\eqzero{\ideal Q}$ 也不能推出 $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$。因此，$\ideal P$ 既不能被证明为一个理想，也不具有素理想的性质。--- 对于双边理想，确实可以证明 $\ideal P$ 是理想，但不能证明它是素理想。} \protect\Example{54}证明一个不可约理想是准素理想也同样失败。下面的唯一性定理正以这两个事实为基础。相反，若非交换环有单位元，则可以定义互素和互素-不可约理想；而在定理 II 的证明中所用的论证表明，每个理想都可以表示为\emph{有限多个}两两互素且互素-不可约理想的最小公倍数。\footnote{对于特殊的“完全可约”理想，这里也可以建立唯一性定理；参见 Noether--Schmeidler 合作论文。}

最后，我们给出一个足以保证 $(\Sigma,T)$ 中有限性条件成立的判据：\emph{若 $\Sigma$ 含有单位元并满足有限性条件，并且 $T$ 本身是 $(\Sigma,T)$ 中的一个有限模，则 $(\Sigma,T)$ 中的每个模都是有限的。}

\NFolio{19}{57}事实上，由 $\Sigma$ 中单位元的存在，对于 \[
 \ideal M=(f_1
 \ldots f_\varrho);\qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\] 其中 $\bar b_i$ 是 $\Sigma$ 的元素而 $n_i$ 是整数，还得到一个表示 \[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\] 其中 $b_i$ 属于 $\Sigma$。因为 $f_i=\varepsilon f_i$，所以 $n_if_i=n_i\varepsilon f_i$；而 $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ 属于 $\Sigma$，故 $b_i=\bar b_i+n_i\varepsilon$ 是 $\Sigma$ 的元素。关于 $T$ 的假设说明，$T$ 的每个元素 $\alpha$ 都有表示 \[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\] 因而也有 \[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\] 第二个表示如上同样由第一个表示推出，因为 $\varepsilon\tau_i=\tau_i$。

当 $\alpha$ 遍历 $(\Sigma,T)$ 中模 $M$ 的元素时，$\tau_k$ 的系数 $a_k$ 遍历 $\Sigma$ 的一个理想 $\ideal M_k$；由前述，对每个 $a_k\eqzero{\ideal M_k}$ 有 \[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\] 令 $\alpha^{(i)}$ 为 $M$ 的一个元素，其 $\tau_k$ 的系数为 $a_k^{(i)}$。则 $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ 是属于 $M$ 的元素，并且只依赖于 $\tau_1,
\ldots,\tau_{k-1}$。对这些不再含 $\tau_k$ 且构成一个模 $M'$ 的元素全体重复这一过程；经过有限次重复即证明断言。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{多项式领域的特殊情形。}
\end{center}\nopagebreak[4]

1. 设作为基础的环领域 $\Sigma$ 由 $x_1
\ldots x_n$ 中具有任意复系数的所有多项式组成。由 Hilbert 的模基定理（Ann. 36），有限性条件对它成立。现在的问题是\emph{我们的定理同消去理论和模理论中的已知定理的关系}。

这种关系由 Hilbert 一个已知定理的下列特殊情形建立：\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), §\,3, 第 313 页.}

若对于 $x_1
\ldots x_n$ 的每个（有限的）值系统，只要它是一个素理想 $\ideal P$ 的所有多项式的零点（$\ideal P$ 的零点），$f$ 都等于零，则 $f$ 可被 $\ideal P$ 整除。换言之，一个素理想 $\ideal P$ 由在其零点上为零的多项式的\emph{全体}组成。\footnote{正如 Lasker 所示 [Math. Ann. 60 (1905), 第 607 页]，这个特殊情形对于齐次型也可以直接证明；反过来，Hilbert 定理在齐次和非齐次情形中也可由它重新推出。我们可把该定理表述如下：若理想 $\ideal R$ 在 $\ideal M$ 的所有零点上消失，则 $\ideal R$ 的某个幂可被 $\ideal M$ 整除。这个定理以及上述特殊情形，只有当 $x$ 的取值范围\emph{代数闭}时才成立；所以它不能仅从我们的定理推出，而必须使用根的存在，例如在利用如下事实之处：若一个理想的零点只由 $x_1=0,
\ldots,x_n=0$ 组成，则它包含 $x$ 的从某一维数起的所有幂乘积。剩余证明可借助我们的定理，相比 Lasker 的证明有所简化。因为 Lasker 还必须诉诸 Hilbert 定理来证明一个理想分解为最大准素理想。}

因此，若乘积 $f\cdot g$ 在 $\ideal P$ \NFolio{19}{58}的所有零点上消失，则至少有一个因子消失；这些零点形成一个\emph{不可约代数簇}。反过来，如果采用这个不可约代数簇的定义，则在一个不可约代数簇上消失的所有多项式的全体形成一个素理想。因此，素理想和不可约代数簇一一对应。由于 $\ideal P^\varrho\eqzero{\ideal Q}$ 且 $\ideal Q\eqzero{\ideal P}$，准素理想的零点同其相伴素理想的零点一致。\footnote{Macaulay（参见引言）把准素理想的这一性质，即拥有一个不可约代数簇，取作定义；Lasker 则只把一个代数簇的\emph{维数}概念纳入定义，其余则\emph{抽象地}定义。只在 $x_1=0,
\ldots,x_n=0$ 处消失的准素理想，在 Lasker 那里具有特殊地位。} 因此，一个理想作为最大准素理想的最小公倍数的表示，给出了该理想所有零点到不可约代数簇的分解；并且，正如 Lasker 所示，反命题也成立。\emph{因此，相伴素理想唯一性的证明，在这里对应于消去理论中关于一个代数簇可唯一分解为不可约代数簇的基本定理}；对于某些特殊多项式领域，在那里多项式不能按该领域的不可约多项式唯一表示为乘积，因而也不存在消去理论，这一证明可作为该消去理论定理的等价物。

同孤立准素理想对应的不可约代数簇，正是那些出现在“最小预解式”中的代数簇；\footnote{例如参见 J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), 第 235 页.} 因为每个非孤立最大准素理想的零点，同时也是至少一个孤立最大准素理想的零点，即其相伴素理想可被非孤立理想的相伴素理想整除的那一个。孤立准素理想的唯一性由此在指数中给出新的不变量重数。关于把准素理想分解为不可约理想的唯一性定理，也可视为在重数意义上对消去理论的补充。

\NFolio{19}{59}经过这些说明，各种不同分解可按它们关于代数簇的行为来解释。两两互素理想对应于没有共同零点的代数簇；对于互相相对素的理想，一个理想的任何不可约代数簇都不同时是公共零点；最大准素理想只在彼此全都不同的不可约代数簇上消失；而在分解为不可约理想时，相同的不可约代数簇也可以多次出现。

还应注意，也可用所有齐次型的领域代替一般的多项式领域作为基础；因为容易验证，在那里有效的合成下，一般定理仍然成立，其中加法只对同一维数的型定义。\footnote{在不唯一情形中，非齐次分解可以同齐次分解并存，这由例子 $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$ 表明。}

按上面所述，四种不同分解的一个最简单的例子------其公式见下------例如由一条直线和两条与它异面而彼此相交的直线给出，后两条直线之一含有一个不同于交点的、具有较高重数的点。分解为互素-不可约理想，对应于分解为这条直线和与它异面的簇；在分解为相对素-不可约理想时，这个簇分裂为那两条直线；分解为最大准素理想，对应于把具有较高重数的点分离出来；而分解为不可约理想，则要求把这个点再加以分解。

取这个点为原点，取通过它的直线为 $y$ 轴，取与该直线相交的直线平行于 $x$ 轴，取与它们异面的直线平行于 $z$ 轴，则这样的构形例如由下列\emph{不可约理想}\footnote{其中前三个作为素理想是不可约的；$\ideal B_4$ 不可约，因为它只有因子 $(x^2,y,z)$ 和 $(x,y,z)$；$\ideal B_5$ 不可约，因为\emph{每个}因子都含有多项式 $xy$。} 表示：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
\emph{相伴素理想}为：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
\emph{最大准素理想}为：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
\emph{相对素-不可约理想}为：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
\emph{互素-不可约理想}为：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
由此得\emph{总理想}：
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
其中 & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
这里理想 $\ideal B_1$、$\ideal B_2$、$\ideal B_3$ \NFolio{19}{60}是孤立的，因而在分解为不可约理想和分解为最大准素理想时也唯一确定。理想 $\ideal B_4$ 和 $\ideal B_5$ 以及相应的 $\ideal Q_4$ 是非孤立的；它们并不唯一确定，例如可以换成
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z),\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z);
\)}\par
 同样，$\ideal Q_4$ 可以换成
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. 正如一般的（以及整系数的）多项式领域一样，每个\emph{由多项式组成的有限整环}------如 Hilbert 的模基定理所示------也满足有限性条件\footnote{反过来，如果一个多项式领域满足有限性条件，并且每个多项式至少有一个表示，其中乘子关于 $x$ 的次数较低，则该领域是一个有限整环。}，其中系数可以取自任意的域。我们再举一个关于\emph{所有偶多项式的领域}的例子；这是最简单的领域，其中由于 $x^2\cdot y^2=(xy)^2$，多项式没有用该领域的不可约多项式表示的唯一乘积表示。所考虑的构形与上例相同，现在它由下列\emph{不可约理想}给出：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x^2-1,xy,y^2,yz);\qquad
 \ideal B_2=(y^2-1,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\)}\par\medskip
\emph{相伴素理想}为：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\)}\par\medskip
$\ideal P_1$ 是素理想，这由该领域的每个多项式都具有下列形式推出：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)}\par\smallskip
于是设
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\)}\par\smallskip
\NFolio{19}{61}则由 $f_1\cdot f_2\eqzero{\ideal P_1}$ 推出下列方程成立：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0
\)}\par
从而 $f_1\eqzero{\ideal P_1}$ 或 $f_2\eqzero{\ideal P_1}$。完全同样可见 $\ideal P_2$ 是素理想；$\ideal P_3$ 是素理想，因为该领域的每个多项式模 $\ideal P_3$ 都同余于 $y^2$ 的一个多项式；$\ideal P_4$ 由该领域的所有多项式组成。因此 $\ideal B_1$、$\ideal B_2$ 和 $\ideal B_3$ 作为素理想也是不可约的；而 $\ideal B_4$ 和 $\ideal B_5$ 各自只有唯一的真因子 $\ideal P_4$，所以必然不可约。

由这些不可约理想得到\emph{最大准素理想}：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2);
\)}\par\medskip
 \emph{相对素-不可约理想}：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\)}\par\medskip
 \emph{互素-不可约理想}：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2).
\)}\par\medskip
与第一个例子一样，有：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5];
\)}\par
\noindent 其中 \(\displaystyle
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad
 \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1;
\)\par
\noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad
其中 \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par
其余的不可约理想以及相应的最大准素理想 $\ideal B_1$、$\ideal B_2$、$\ideal B_3$ 作为孤立理想是唯一确定的。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{数论和微分表达式理论中的例子。}
\end{center}\nopagebreak[4]

1. 设作为基础的领域 $\Sigma$ 由所有\emph{偶有理整数}组成。于是 $\Sigma$ 可以同所有有理整数的领域建立一一对应，即令 $\Sigma$ 中的每个数 $2a$ 对应于数 $a$。由此立即推出，$\Sigma$ 中的每个理想都是主理想 $(2a)$，其中在理想的每个元素 $2c$ 的基表示 $2c=n\cdot2a$ 中，奇数 $n$ 只是有限和的缩写。

该领域的\emph{素理想}是 $\ideal P_0=\ideal O=(2)$ 以及 $\ideal P=(2p)$，其中 $p$ 表示奇素数；因此每个素理想都可被 $\ideal P_0$ 整除，但不可被其他素理想整除。\emph{准素理想}为 \[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{与}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\] 它们同时也是\emph{不可约理想}；并且根据关于素理想所说的，属于不同奇素数的两个理想互相相对素，但没有任何 $\ideal Q$ 对任何 $\ideal Q_{\varrho_0}$ 相对素\footnote{事实上，对奇素数 $p_1\ne p_2$，由 $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ 总得到 $2b\eqzero{2p_2^{\varrho_2}}$；但由 $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ 只能得到 $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$。}；因而 $\ideal Q_{\varrho_0}$ 是唯一的非孤立准素理想。$a$ 到素数幂的唯一分解，对应于理想 \NFolio{19}{62}$(2a)$ 由最大准素、同时不可约的理想给出的\emph{唯一}表示：\[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1},\ldots,(2p_\alpha)^{\varrho_\alpha}];
\] 因此在这里，同多项式领域中的例子不同，即使\emph{非孤立}最大准素理想也是\emph{唯一}确定的。若 $\varrho_0=0$，这同时也是由互相相对素的理想给出的表示；而若 $\varrho_0>0$，则该理想是相对素-不可约的。

所以，在所有整数构成的领域中四种不同分解彼此重合，而在这里，一方面只有分解为最大准素理想和分解为不可约理想这两种分解重合；另一方面，当 $\varrho_0>0$ 时，互素-不可约分解（每个理想都是互素-不可约的，因为该领域没有单位元）和相对素-不可约分解重合；而当 $\varrho_0=0$ 时，互素-不可约分解和相对素-不可约分解变得不同。同时，在这里已经得到一个例子，其中一个素理想可被另一个素理想整除而不与它相同；更一般地可以看出，\emph{由整除性并不推出乘积表示}。后一事实------这是该领域没有单位元的结果------也说明，尽管每个理想都是主理想，该领域中的数并不存在用该领域的不可约数表示的唯一乘积表示；因此，引入最小公倍数就成为必要。还应注意，如果不用所有偶整数，而以所有\emph{可被一个固定素数或素数幂整除的数}为基础，情况也保持完全\emph{相同}。

不过，如果 $\Sigma$ 由\emph{所有可被一个合数} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$ \emph{整除的数}构成，则\emph{不可约理想和准素理想也会变得不同}。每个理想仍然是主理想 $(g\cdot a)$，\emph{素理想}仍然是 $\ideal P_0=\ideal O=(g)$；$\ideal P=(g\cdot p)$，其中 $p$ 是不同于整除 $g$ 的素数 $\mathfrak p$ 的一个素数。但是\emph{不可约理想}为 $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$；$\ideal B_\varrho=(g\cdot p^\varrho)$；\emph{准素理想}为 $\ideal Q_\varrho=\ideal B_\varrho$ 以及不同于不可约理想的 $
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu})
$，其中 $\ideal B_{\lambda_i}$ 和 $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ 全都有同一个相伴素理想 $\ideal P_0=(g)$。这里分解为不可约理想仍然唯一，因而分解为最大准素理想也唯一；所以在这里非孤立理想也同样唯一确定。

2. \emph{非交换环领域}的一个例子由 Noether-Schmeidler \NFolio{19}{63}论文中处理的非交换多项式领域中的理想论给出。特别地，那里涉及的是“完全可约”的理想，也就是说，其分解的分量两两互素并且没有真因子的理想；这些分量因而更是不可约的。因此，作为那里所证明的同构性的补充，按 §\,9 还得到两个不同分解中\emph{分量个数的相等}。对于作为该论文的特殊情形而出现的偏或常线性微分表达式系统的分解，由此得到一个结果，这个结果即使在单个常线性微分表达式的已知情形中也似乎未曾被注意到。

同时，固定理想 $\ideal M$ 的所有剩余类所成的系统 $T$，连同非交换多项式领域 $\Sigma$，给出一个双重领域 $(\Sigma,T)$，其中 $T$ 对 $\Sigma$ 具有模性质。因为两个剩余类之差仍是一个剩余类，而一个剩余类同任意多项式的乘积也仍如此；然而两个剩余类的乘积并不存在（前引文，§\,3）。因此，那里称为“子群”的剩余类系统，给出了双重领域 $(\Sigma,T)$ 中的模的例子，其中基础环领域 $\Sigma$ 是非交换的。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{初等因子理论中的例子。}
\end{center}\nopagebreak[4]

这里所说的是由一般发展所决定的初等因子理论的理解方式，不过该理论本身被假定为\emph{已知}。

令 $\Sigma$ 为所有含 $n^2$ 个元素的整矩阵构成的领域，加法和乘法按矩阵的通常意义定义。于是 $\Sigma$ 是一个\emph{非交换环领域}；因此理想一般是单侧的，双边理想只是特殊情形。\footnote{这些领域的理想论是 Du Pasquier 的论文的主题：Zahlentheorie der Tettarionen, Zürich 学位论文, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906); Zur Theorie der Tettarionenideale, 同刊, 52 (1907)。第二篇的内容是证明每个理想都是主理想。}

我们首先证明\emph{每个理想都是主理想}。为此，我们（在右理想的情形中）对每个矩阵 $A=(a_{ik})$ \NFolio{19}{64}配以整系数线性型的模 \[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,\ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\]。反过来，每个给出 $\mathsf{A}$ 的一个基的矩阵都对应于这个模，因而除了 $A$ 之外，还有 $UA$，其中 $U$ 是幺模的。更一般地，对乘积 $PA$，对应一个模 $\mathsf{B}$，它是 $\mathsf{A}$ 的倍数。$\mathsf{A}$ 中的单个线性型由这样的矩阵 $P$ 给出，即这些矩阵只有一行非零。

现在令 $A_1,A_2,\ldots,A_\nu,\ldots$ 为理想 $\ideal M$ 的所有元素；令 $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ 为配给它们的模；令 $\mathsf{A}$ 为这些模的最大公因子，而 $UA$ 为配给这个模 $\mathsf{A}$ 的最一般矩阵。按最大公因子的定义，对 $\mathsf{A}$ 中的每个单个线性型，都对应一个矩阵 $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$，其中如上所述，各 $P$ 只有一行非零。由此可知，对应于 $\mathsf{A}$ 的一个基的矩阵 $A$，也有这样的表示，而且现在用一般的 $P$，因而成为 $\ideal M$ 的元素。又由于每个模 $\mathsf{A}_i$ 都可被 $\mathsf{A}$ 整除，每个矩阵 $A_i$ 也可被 $A$ 整除；\emph{$A$，以及一般地 $UA$，构成 $\ideal M$ 的一个基。}若处理左理想，则相应地要把每个矩阵的列看作一个模的基；每个理想都是主理想，对它而言，除 $A$ 以外，$AV$ 也是一个基，其中 $V$ 是任意幺模矩阵。

为了同初等因子理论相联系，下面我们以\emph{双边理想}为基础；因此特别地，只要 $A$ 属于理想，则 $PAQ$ 也属于理想。由前述，这种理想的最一般基为 $UAV$，其中 $U$ 和 $V$ 都是幺模的。于是基元素穷尽一个\emph{等价矩阵类}\footnote{单侧理想的基元素对应于右类或左类。}，并且理想和类之间存在一一对应，因而理想同该类的初等因子系统 $(a_1\mid a_2\mid\cdots\mid a_n)$ 之间也存在一一对应；这里 $a_i$ 如所周知是非负整数，每一个都整除下一个。因此，由初等因子确定的标准形中出现的该类矩阵，可看作理想的一个特殊基；理想、相应地类的整除性，推出初等因子的整除性，反过来也成立。

但 Du Pasquier 已在前引文 §\,11 中证明，对于每个双边理想，秩为 $n$，并且所有初等因子一致。为了能够考察一般初等因子的情形，我们必须不是从理想出发，而是直接从双边类出发（这些类同样用大德文字母表示）。一个类 $\mathfrak A=UAV$ \NFolio{19}{65}可被另一个类 $\mathfrak B$ 整除，是指 $A=PBQ$。

一般地说：\emph{两个类的最小公倍数（最大公因子）通过形成相应初等因子系统的最小公倍数（最大公因子）而得到}。\footnote{在论文 Zur Theorie der Moduln, Math. Ann. 52 (1899), 第 1 页中，E. Steinitz 通过初等系统的最小公倍数和最大公因子定义类的最小公倍数（最大公因子）。独立地，类的最小公倍数作为“Kongruenzkomposition”出现在 H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), 第 1 页中。} 因为设 $(a_1\mid a_2\mid\cdots\mid a_n)$；$(b_1\mid b_2\mid\cdots\mid b_n)$；$(c_1\mid c_2\mid\cdots\mid c_n)$--其中 $c_i=[a_i,b_i]$--分别是 $\mathfrak A$、$\mathfrak B$ 和 $\mathfrak C^*$ 的初等因子系统，并令 $\mathfrak C=[\mathfrak A,\mathfrak B]$。于是 $\mathfrak C^*$ 可被 $\mathfrak A$ 和 $\mathfrak B$ 整除，因而可被 $\mathfrak C$ 整除；反过来，$\mathfrak C$ 的初等因子可被 $\mathfrak C^*$ 的初等因子整除，所以 $\mathfrak C$ 可被 $\mathfrak C^*$ 整除，从而 $\mathfrak C=\mathfrak C^*$。最大公因子的证明相应得到。

因此，初等因子 \protect\Example{17}$a_i$ 唯一表示为素数幂的最小公倍数，对应于把 $\mathfrak A$ 表示为类 $\mathfrak Q$ 的最小公倍数，这些类的初等因子由一个素数的幂给出，记号为 \[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0);
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\] 特别地，若秩 $\varrho$ 等于 $n$，则这里得到一个由互素且互素-不可约类给出的分解；尽管领域非交换，该分解仍然唯一。

类 $\mathfrak Q$ 可以进一步分解为对应于下列初等因子系统的类：\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1});\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots;\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\] 其中在 $\mathfrak B_\nu$ 中数 $1$ 出现 $(\nu-1)$ 次。例如，如果 $r_1=r_2=\cdots=r_\mu=0$，则 $\mathfrak B_1\ldots \mathfrak B_\mu$ 等于单位类，应从分解中省去；若 $\varrho=n$，对 $\mathfrak B_{\varrho+1}$ 也同样如此。再若例如 $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$，则 $\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$ 是 $\mathfrak B_\nu$ 的真因子，也应删去。把剩下的那些记作 $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$，它们现在给出一个最短表示。于是 $\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ 是 \emph{$\mathfrak Q$ 分解为不可约类的唯一分解}。事实上，设 $\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ 可表示为 $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ 和 $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$ 的最小公倍数：那么，在 $\mathfrak C$ 和 $\mathfrak D$ 的初等因子系统中，数 $1$ 必须位于前 $(\nu-1)$ 个位置；在第 $\nu$ \NFolio{19}{66}个位置，指数 $s_1$ 或 $t_1$ 中的一个，例如 $s_1$，必须等于 $r_\nu$。但是由于 $r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu$ 得到 $\mathfrak C=\mathfrak B_\nu$，所以 $\mathfrak B_\nu$ 是\emph{不可约的}\footnote{不过，$\mathfrak B$ 仍然可分解为单侧类；这里初等因子和类之间不再有唯一关系，因而也不再有到不可约单侧类的唯一分解。下面这个由 H. Brandt 告知我的例子，展示了分解为右侧类的情形（其中类由基矩阵、或由相应模表示）：\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\] 事实上，模 $(\xi,p\eta)$、$(p\xi,\eta)$ 和 $(p\xi,(p-1)\xi+\eta)$ 各自唯一的真因子都是模 $(\xi,\eta)$，因而它们不可约并且彼此不同。}。对 $\mathfrak B_{\varrho+1}$ 也同样成立，只需把 $p$ 替换为 $0$。但是，正如形成最小公倍数所表明的，每个这样的不可约类给出一个确定指数，以及该指数在 $\mathfrak Q$、相应地在 $\mathfrak A$ 的初等因子系统中第一次出现的位置；而 $\mathfrak B_{\varrho+1}$ 给出秩。由于这些数由 $\mathfrak Q$、相应地 $\mathfrak A$ 的初等因子系统唯一确定，并且由于初等因子和类之间的关系是一一对应的，所以 $\mathfrak Q$ 以及任意类到不可约类的分解都是\emph{唯一的}。

综上：\emph{元素个数有界的整数矩阵的每个双边类 $\mathfrak A$，都可以唯一地表示为有限多个不可约双边类的最小公倍数。每个不可约类表示 $\mathfrak A$ 的初等因子系统中的一个固定素因子、一个相应指数，以及该指数第一次出现的位置。与因子 $0$ 对应的不可约类给出 $\mathfrak A$ 的秩。}

\begin{flushleft}
Erlangen, 1920 年 10 月。
\end{flushleft}
\begin{center}
（1920 年 10 月 16 日收稿。）
\end{center}

\PaperStart{20}{1922}{绝对不可约性的一个代数判据}\NFolio{20}{26}
\setcounter{footnote}{0}
\section*{20. 绝对不可约性的一个代数判据}
\begin{center}
作者\\[0.25em]
埃米·诺特（哥廷根）\\[0.6em]
Math. Ann. 85 (1922)，第 26--33 页
\end{center}

\protect\Example{1}一个多项式------其系数取自任意的、抽象定义的域------称为\emph{绝对不可约}，如果它在可把系数领域扩张到的代数闭域中仍然不可约\srcfnmark{1)}。\srcfntext{1)}{每个域都可以，而且本质上唯一地，扩张为一个代数闭域，也就是说扩张为一个使\emph{一个}变量的每个多项式都分解为线性因子的域；这是 E. Steinitz 在其 “Algebraische Theorie der Körper” (J. f. M. \textbf{137} (1910), 第 167 页) 中证明的。由此他给出了代数学基本定理的有理等价物。}\addtocounter{footnote}{1} 下面我将证明，绝对不可约性，与相对于一个预先给定的域的不可约性不同，可以用\emph{代数方式}把握。更确切地说，有如下定理：

\emph{对每个含 $n\geqq2$ 个变量、具有不定系数的多项式，可以指定一个关于这些系数以及另外一些不定元的、具有整系数的整有理函数，即可约性型，使得对于每个同次数的特殊化多项式，绝对不可约的充要条件由该可约性型不为零给出。} 换言之：\emph{对于每一组使可约性型在不定元中恒等消失、且不导致次数降低的系数特殊化值，相应的特殊化多项式是可约的；反过来也成立。}

如果不考虑多项式，而考虑多一个变量的齐次型，则次数条件被更简单的条件所代替，即系数系统不恒等为零。

作为该定理的直接推论，还得到最早由 A. Ostrowski 提出的命题\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, 第 279 页（引理第 296 页）。对于由通常数构成的域的情形，据我所知，Ostrowski 也得到了上述主定理；他将很快发表有关研究。在我的证明安排中，主定理对任意的、抽象定义的域成立，这依赖于这样一个事实：为不定元构造的可约性型具有\emph{与特别取作基础的域无关的数值系数}。}：

\leavevmode\NFolio{20}{27}\emph{每个以代数数为系数的绝对不可约多项式，在包含其系数领域的有限代数数域 $\frK$ 的每个素理想模下仍然不可约，至多有限多个 $\frK$ 中的素理想例外。特别地，$\frK$ 也可以是有理数域。}

关于对相对整函数理论的进一步应用\srcfn{3)}{D. Hilbert, Mathematische Probleme. Gött. Nachr. 1900, 第 253 页, 问题 14.}，我打算在别处讨论。

1. 我们先证明，\emph{每个含 $n\geqq2$ 个变量并具有不定系数的多项式都是绝对不可约的}。设 \srcnumdisplay{(1)}{\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
} 其中 $A$ 和 $B$ 表示不定元，而 $C(A,B)$ 是 $A$ 和 $B$ 的整双线性组合。因此商 $D=C(A,B)/C_{0\ldots0}(A,B)$ 是商 $A/A_{0\ldots0}$ 和 $B/B_{0\ldots0}$ 的有理函数；但是这些函数的个数大于其自变量的个数，因为相应的个数分别为 $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ 并且 \[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad\text{当 }n\geqq2,\ l>0,\ m>0\text{ 时}.
\] 于是 $D(A,B)$ 之间至少存在\emph{一个}代数关系，从而 $C(A,B)$ 之间也至少存在一个代数关系：\srcnumdisplay{(2)}{\varPhi(Z)\ne0\quad[\text{关于 }Z_{k_1\ldots k_n}\text{ 恒等}],\
\varPhi(C(A,B))=0\quad[\text{关于 }A,B\text{ 恒等}],
} 其中 $\varPhi$ 表示一个整系数多项式。

因此，以\emph{不定元 $Z$} 为系数的多项式：\srcnumdisplay{(3)}{E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m)
} 在 $n\geqq2$ 时必定是\emph{绝对不可约的}\srcfnmark{4)}。\srcfntext{4)}{因为按照第 2 段的说法，不定元 $Z$ 不是 $\mathfrak P$ 的零点。}\addtocounter{footnote}{1}

2. 在代换 $Z=C(A,B)$ 下恒等地在 $A,B$ 中消失的所有多项式 $\varPhi(Z)$ 构成一个\emph{多项式理想}\srcfnmark{5)}，\srcfntext{5)}{这样的整体通常称为模；但事实上，刻画它的性质------它与 $\varPhi_1$ 和 $\varPhi_2$ 一起也含有 $\varPhi_1-\varPhi_2$，与 $\varPhi$ 一起也含有 $\varPsi\cdot\varPhi$，其中 $\varPsi$ 表示 $Z$ 中任意的整系数多项式------正是理想性质。}\addtocounter{footnote}{1} 更确切地说，是一个\emph{素理想 $\mathfrak P$}；因为如果在此代换下一个乘积 $\varPhi_1\varPhi_2$ 消失，那么至少有一个因子消失。由于 (2) 在 $A,B$ \NFolio{20}{28}中恒等成立，它对每个特殊化值系 $\mathsf{A},\mathsf{B}$ 仍然成立，其中 $\mathsf{A},\mathsf{B}$ 以及相应的 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 表示某个域中的量。\emph{因此，每个在扩张域中可约的多项式，其系数 $\mathsf{\Gamma}$ 满足条件 $\varPhi(\mathsf{\Gamma})=0$}，也就是 $\mathfrak P$ 的零点，或者说是 $\mathfrak P$ 的有限多个基多项式的零点。现在要做的是\emph{证明其逆}。

为此要注意，当通过引入一个新变量 $y$ 把多项式 (1) 变成维数为 $l,m,l+m$ 的\emph{齐次型} $F(x,y)$、$G(x,y)$、$H(x,y)$ 时，$A,B,C$ 之间的所有关系都保持不变。于是，例如当 $F(x,y)$\srcfn{6)}{由把 $F,G,\ldots,f,g,\ldots$ 中的不定元替换成特殊化值系而得到的多项式和型，我一律用\emph{上划线}表示：$\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$。} 变成 $y$ 的幂时，相应的系数 $\mathsf{\Gamma}$ 也成为 $\mathfrak P$ 的零点；对它们而言，转到非齐次多项式对应于 $\bar H(x)$ 的次数降低，而不是分解。下面将证明，除了这种次数降低之外，逆命题总是成立；特别地，\emph{对齐次型而言，只要并非所有 $\mathsf{\Gamma}$ 都消失，逆命题就无例外地成立}；换言之，\emph{$\mathfrak P$ 的每个零点都由参数表示 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 给出，其中 $\mathsf{A},\mathsf{B}$ 是某个扩张域中的量}\srcfnmark{7)}。\srcfntext{7)}{“一般地说”$\mathfrak P$ 的零点由参数表示给出，是由素理想 $\mathfrak P$ 定义不可约代数簇这一性质推出的。但众所周知，这并不意味着------这是我最初忽略、且 A. Ostrowski 很早以前提醒我的一点------参数表示在任何特殊化值系下都不会失效。这里给出的证明依赖较为初等的概念。}\addtocounter{footnote}{1}

我通过直接构造有限多个函数 $\varPhi(Z)$ 来证明这一点：借助 Kronecker 代换
\begingroup\postdisplaypenalty=10000\relax\[
 x_\lambda=\xi^{d^{\,n-\lambda}}\text{\srcfnmark{8)}}
\]\srcfntext{8)}{Festschrift, 第 11 页.}\endgroup
给多项式 (1) 配上\emph{一}个变量的多项式；我证明这里在指数中出现空缺，并通过形成相应系数的范数而得到函数 $\varPhi(Z)$ 和所需的判据。

\addtocounter{footnote}{1}

3. 置 \srcnumdisplay{(4)}{\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
} 于是，在 \NFolio{20}{29}Kronecker 代换下，(1) 中的多项式 $F,G,H$ 分别对应于多项式 \srcnumdisplay{(5)}{\begin{aligned}
 f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
 g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
 h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
} 众所周知，这个对应是\emph{一一的}，因为对 (5) 中出现的一切\emph{（诱导）}指数，由 $k=0$ 可推出 $k_1=0,\ldots,k_n=0$；因而由 $i+j=i'+j'$ 也推出 $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$。所以，不同的乘积 $\xi^i\xi^j$ 只有在相应乘积 $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ 也给出同一指数时，才可能给出同一个指数 $\xi^k$。于是得到 \srcnumdisplay{(6)}{h(\xi)=f(\xi)g(\xi),
} 并且，如果关系 (6) 成立，且 $f(\xi)$ 和 $g(\xi)$ 中没有出现诱导指数以外的指数，则反过来得到 \srcnumdisplay{(7)}{H(x)=F(x)G(x).
} 这里，\emph{在 $f(\xi)$ 和 $g(\xi)$ 的诱导指数中确实出现空缺}。因为 $f(\xi)$ 的最高指数等于 $l\cdot d^{n-1}$，次高指数等于 $(l-1)d^{n-1}+d^{n-2}$；它们的差为 $d^{n-2}\cdot(d-1)>1$，这是因为 $d=l+m+1\geqq3$ 且 $n\geqq2$；对 $g(\xi)$ 也同样如此。

对不定元 $A,B$ 成立的关系 (6) 和 (7)，对每个特殊化值系 $\mathsf{A},\mathsf{B}$ 仍然成立。为了保持次数，我借助变量 $\eta$ 和 $y$ 将 (6) 和 (7) 齐次化。\emph{因此，一个齐次型 $\bar{H}(x,y)$ 在某个代数扩张域中分裂，当且仅当在该域中相应的二元型 $\bar{h}(\xi,\eta)$ 可以分裂为两个因子，且在这两个因子中不出现诱导指数以外的指数。}

4. 为了实行第 2 段末尾提到的范数构造，令 \[
 a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\] 为新的不定元。置 \srcnumdisplay{(8)}{\begin{aligned}
 \varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
     =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
 \psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
     =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
 \chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
     =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
} 其中 $r,s,t$ 分别表示齐次化的初等对称函数；也就是各列 $a,b$ \NFolio{20}{30}的、在每一列中均为线性的那些对称函数，所有在每一列中齐次且同维数的整系数对称函数，都能且只能以一种方式由它们整地、并以整数系数组合而成。

现在用另外的不定元 $u_{\mu\nu}$ 形成线性型 \srcnumdisplay{(9)}{\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
} 其中求和遍及预先给定的指标 $\mu$ 和 $\nu$。把 $\zeta(u)$ 与所有由置换 $a,b$ 这列而得、且与 $\zeta(u)$ 以及彼此不同的共轭相乘------也就是当 $\zeta(u)$ 被看作 $r_\mu(a,b)$ 和 $s_\nu(a,b)$ 所成域的函数时，$\zeta(u)$ 关于 $t(a,b)$ 所成域的范数 $N(\zeta(u))$--就得到所有列 $a,b$ 的一个整系数对称函数，它在每一列中齐次且同维数。因此按上面所述，它是 $t(a,b)$ 和 $u_{\mu\nu}$ 的唯一确定的整系数整函数：\srcnumdisplay{(10)}{N(\zeta(u,a,b))=T(t(a,b),u)\qquad[\text{关于 }a,b,u\text{ 恒等}].
} 同样的考虑表明，也有 \[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[\text{关于 }a,b,u,z\text{ 恒等}]
\] 其中所有 $T$ 都表示 $t$ 和 $u$ 的整系数整函数。这个恒等式的两边在 $z=\zeta(u)$ 时消失；并且由于初等对称函数 $r(a,b)$、$s(a,b)$ 代数无关，当按 (8) 把 $t(a,b)$ 置为 $r$ 和 $s$ 的整系数双线性组合 $w(r,s)$，并把 $\zeta(u)$ 看作 $r$ 和 $s$ 的函数时，它们在 $r,s$ 中恒等消失。因此得到 \srcnumdisplay{(11)}{\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[\text{关于 }r,s,u\text{ 恒等}].\ \text{\srcfnmark{9)}}\end{gathered}
}\srcfntext{9)}{如果 (9) 中的求和遍及所有指标，那么 (11) 就给出 Kronecker 对 Gauss 定理的推广，并且本质上采用 Kronecker 的证明安排（Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke, 2, 第 417 页）。}
\addtocounter{footnote}{1}

恒等式 (10) 和 (11) 对 $a,b$ 的所有特殊化值系 $\alpha,\beta$，以及 $r,s$ 的所有特殊化值系 $\varrho,\sigma$，仍然成立。特别地，如果选择 $\varrho,\sigma$ 使得所有乘积 $\varrho_\mu\sigma_\nu$ 都消失------这里 $\mu,\nu$ 表示 (9) 中出现的指标------从而 $\zeta(u)$ 在该代换下消失，那么令 $w(\varrho,\sigma)=\tau$，由 (11) 得到 \srcnumdisplay{(12)}{T(\tau,u)=0\qquad[\text{关于 }u\text{ 恒等}].
}

反过来，设 $\tau_0,\ldots,\tau_{p+q}$ 是这样的不全为零的\emph{值系，使得} (12) \emph{成立}。由于在一个代数扩张域中存在分解 \srcnumdisplay{(12)}{\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
} 其中任何一个因子中 $\alpha$ \NFolio{20}{31}和 $\beta$ 都不同时为零\srcfnmark{10)}，\srcfntext{10)}{这个（有理的）“代数学基本定理”是存在性定理，第 2 段末尾所说的逆命题无例外成立正是建立在它之上。}\addtocounter{footnote}{1} 虽然某些 $\alpha$ 或 $\beta$ 可以为零，于是有 $\tau=t(\alpha,\beta)$。把这些值代入 (10)，并利用 (12)，可知 $\zeta(u,\alpha,\beta)$ 或其某个共轭因子在 $u$ 中恒等消失。因此，在适当重新编号 $\alpha,\beta$ 后，若现在置 $r(\alpha,\beta)=\varrho$、$s(\alpha,\beta)=\sigma$，这就是说，$\bar\chi(\xi,\eta)$ \emph{至少允许一个分解：} \srcnumdisplay{(13)}{\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
} \emph{使得 $\zeta(u)$ 中出现的所有乘积 $\varrho_\mu\sigma_\nu$ 都消失，但并非所有} $\varrho$ 或所有 $\sigma$ 都消失。

5. 现在令 (8) 中的次数 $p,q$ 分别等于 $ld^{n-1}$ 和 $md^{n-1}$，也就是 (5) 中 $f(\xi)$ 和 $g(\xi)$ 的次数。把指标 $\mu,\nu$ 分成 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$；其中 $\mu^{(1)}$ 遍历 $f(\xi)$ 中缺失的所有指数，$\nu^{(1)}$ 遍历 $\psi(\xi,\eta)$ 中 $\xi$ 的所有指数；相应地，$\nu^{(2)}$ 遍历 $g(\xi)$ 中缺失的所有指数，$\mu^{(2)}$ 遍历 $\varphi(\xi,\eta)$ 中 $\xi$ 的所有指数。又令 \[
 e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\] 表示与多项式 (3) 对应的一元多项式；令 \[
 S(Z,u)
\] 表示 $Z$ 和 $u$ 的整系数多项式，它由 $T(t,u)$--也就是 (10) 中唯一确定的右端，此处 (9) 中的求和遍及上述指标 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$--通过把 $t$ 替换成系数 $Z$ 以及 $e(\xi)$ 的相应的零而得到。

现在把 $r,s$ 替换成 $f(\xi)$ 和 $g(\xi)$ 的系数 $A,B$ 以及相应的零，则在指定的求和下，$\zeta(u)$ 通过该代换而\emph{消失}。此外，$t=w(r,s)$ 变为 $h(\xi)$ 的系数 $C(A,B)$ 以及相应的零；所以 $T(t,u)$ 变为 $S(C(A,B),u)$。由恒等式 (11) 于是得到 \srcnumdisplay{(14)}{S(C(A,B),u)=0\qquad[\text{关于 }A,B,u\text{ 恒等}].
} 由于 (\NFolio{20}{32}14) 对每个特殊化值系仍然成立，所以那些\emph{在扩张域中分裂为两个因子}的特殊化 $\bar H(x)$ 或更一般的 $\bar H(x,y)$，其系数 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 满足条件 \srcnumdisplay{(15)}{S(\mathsf{\Gamma},u)=0\qquad[\text{关于 }u\text{ 恒等}].
}

反过来，假设对于多项式 $\bar H(x)$、相应地对于型 $\bar H(x,y)$ 的不全为零的系数 $\mathsf{\Gamma}$，条件 (15) 成立。按上面所述，这等价于 $T(\tau,u)=0$，其中 $\tau$ 表示 $\bar h(\xi,\eta)$ 的全部系数。因此由 (13)，在 $\mathsf{\Gamma}$ 的一个扩张域中存在分解 \[
 \bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\] 并且由于指定的求和，$\bar f$ 和 $\bar g$ 中不出现非诱导指数；于是存在关系 \[
 \bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\] 由此，只要当 $y=1$ 时没有因子变为零次------特别是当 $\mathsf{\Gamma}$ 不导致 $\bar H(x)$ 的次数降低时------还得到关系 \[
 \bar H(x)=\bar F(x)\cdot\bar G(x).
\]

\emph{因此，条件 (15) 是 $\bar H(x,y)$ 在扩张域中分裂为两个因子的充要条件；在排除次数降低时，它也是 $\bar H(x)$ 分裂为两个因子的充要条件。}

此外还推出，$S(Z,u)$ 不可能在 $Z$ 和 $u$ 中恒等消失，因为第 1 段已证明，当 $n\geqq2$ 时，以不定元为系数的多项式，因而相应的多一个变量的齐次型，都是绝对不可约的。于是，若用 $U$ 表示 $u$ 的幂乘积，则有 \[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\] 其中 $\varPhi_\lambda(Z)$ 依 (14) 是取自 $\mathfrak P$ 的多项式。由此\emph{证明了，$\mathfrak P$ 没有除参数表示 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 所给出的零点之外的其他零点，其中 $\mathsf{A}$ 和 $\mathsf{B}$ 属于 $\mathsf{\Gamma}$ 的某个代数扩张域。} 第 2 段末尾所说的逆命题由此得到证明。

6. 现在可以直接表述\emph{绝对不可约性的条件}。只需把 (3) 中 $E(x)$ 的次数按一切可能方式分解为两个正整数之和 $l+m$，并对每个这样的分解作型 $S(Z,u)$。这些型的乘积 \srcnumdisplay{(16)}{R(Z,u)=\prod S(Z,u)
} 就构成 \emph{$E(x)$ \NFolio{20}{33}的可约性型}；因为按上面所述，$\bar E(x)$、相应地 $\bar E(x,y)$ 的每个分解都对应于 (16) 中一个因子的消失，反过来也成立。这样便\emph{证明了引言中提出的主定理}，同时也说明了如何用有限多个步骤实际构造可约性型。

7. 由\emph{可约性型} (16) \emph{的存在性}立即推出引言中提到的 \emph{Ostrowski 定理}。设 \[
 \bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
 \qquad(k_1+\ldots+k_n\leqq v)
\] 是一个以代数整数 $\mathsf{\Gamma}$ 为系数的绝对不可约多项式；设 $\frK$ 表示包含所有 $\mathsf{\Gamma}$ 的有限代数数域，$\mathfrak p$ 是 $\frK$ 的一个素理想。

于是，$E(x)$ 的、为 $\bar E(x)$ 的确切次数构造的可约性型 $R(Z,u)$ 在代换 $Z=\mathsf{\Gamma}$ 下仍然\emph{不为零}；也就是说 \[
 R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[\text{关于 }u\text{ 恒等}].
\] 因此理想 $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ 只被 $\frK$ 中\emph{有限}多个素理想整除。所以，如果 $\mathfrak p$ 不同于这些有限多个素理想，那么 $R(\mathsf{\Gamma},u)$ 模 $\mathfrak p$ 不恒等消失；又因为模 $\mathfrak p$ 的剩余类仍构成一个域，便推出 $\bar E(x)$ \emph{模 $\mathfrak p$ 不可约}，更确切地说是绝对不可约。对 $\bar E(x,y)$ 也是如此，因此模 $\mathfrak p$ 时也不会发生次数降低。

如果 $\bar E(x)$ 的系数是代数分数，那么还必须假定 $\mathfrak p$ 也不同于整除公分母 $\varDelta$ 的有限多个素理想；在其余所有素理想模下，可以用 $\varDelta\cdot\bar E(x)$ 代替 $\bar E(x)$，从而满足上述前提。定理得证。

\medskip
Erlangen, 1921 年 8 月。

\begin{center}
（1921 年 8 月 28 日收到。）
\end{center}

\PaperStart{21}{1922}{形式变分法与微分不变量}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922)，第 68--71 页（载于 R. Weitzenböck, Differentialinvarianten）
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. 形式变分法与微分不变量。\footnote{这一段出自 E. Noether。}}

所有微分不变量的生成以及主要定理的推出，最统一地可以用变分法的形式方法来完成。这个原则可追溯到 Riemann\textsuperscript{78)}，并且主要由 Lipschitz\textsuperscript{73)} 得到了形式论意义上的展开。

从属于一个齐次型 $f(dx)$ 的变分问题出发------其中假定 \[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\] --即 \srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right)} 经过分部积分，人们被引向如下不变方程组：\[
 2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\] 其中 Lagrange 表达式 $\psi_i$ 对于 $dx$ 是逆步的。从形式上看，若把 $\psi_i$ 通过与分部积分相应的、无积分的形式恒等式来定义（Lagrange 中心方程\footnote{对于特殊的 $f$，这一名称出自 Heun；参见他的条目 IV, 1 II, 第 447 页。}），这一点最容易看出：\[
 \delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
 \qquad
 \left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right)
\] 这里 $f$ 和 $df_\delta$ 都是不变量，因此右端也是不变量。特别地，对于一个二次型得到 \[
 \delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
 =-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\] 在这里用与之同步的 $(d+\lambda\delta)$ 替代 $d$，并比较 $\lambda$ 的各次幂，就得到相应的恒等式组：\srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.} 由此可知 $\psi_\mu(d,\delta)$，特别也包括 $\psi_\mu(d,d)$ 与 $\psi_\mu(\delta,\delta)$，都是逆步向量。由 (141) 可算出 $\psi_\mu(d,\delta)$ 为 \[
 \psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
 \sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\] 并由此得到同步向量：\srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.} 令 \NFolio{21}{69}$p^\sigma(d,d)=0$，显然就给出测地线方程。

知道同步向量 $p^\sigma(d,\delta)$，就直接导向协变导数（参见第 19 号）。例如，若 $h(d,\delta)$ 是两列 $dx$ 与 $\delta x$ 的型，则表达式 \srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)} 作为不变量之差本身仍是不变量，并且其构造方式使二阶微分相互抵消。因此 $h^{(1)}(dx,\delta x)$ 表示一个只含一阶微分的型，即 $h$ 的协变导数。若 $h$ 含有更多列 $d^{(1)}x,\ldots,d^{(\lambda)}x$，相应的说法同样成立。\footnote{Lipschitz, J. f. Math. 72 (1870), 第 17 页。}

Riemann 与 Lipschitz 对曲率形式的构造也基于同一原则。人们从 $\delta^2 f$ 过渡到“第二变分的正规形式” \srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,} 它作为若干不变量的总和，本身又是不变量；并且在这里，作为对 Lagrange 中心方程的推广，三阶微分已经被消去。二阶微分的消去，类比于协变求导，通过形成差 \srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},} 来完成。它也可写成\footnote{Lipschitz, J. f. Math. 82 (1876), §\,1。} \srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}} $K$ 的形成法则也可以这样表述：在 $\Omega$ 中，通过令 $p(d,\delta)$ 与 $p(\delta,\delta)$--相应地，即 (141) 的右端------为零来消去二阶微分。这就是 Riemann 对曲率形式的定义（参见第 21 号）；但必须明确指出，正如 (146) \NFolio{21}{70}特别清楚地显示的那样，只有在完成微分之后才可实行这种置零。Lipschitz 的形式构造方式避开了这一困难。相应地，协变导数 $h^{(1)}$ (143) 也可以这样定义：在 $\delta h$ 中，通过令 $p(d,\delta)\ldots$ 为零来消去二阶微分。

由曲率形式通过逐次形成协变导数，可得到一个型列 $[\Phi_4,\Phi_5,\ldots\text{ （按 Christoffel）}]$，按 Christoffel 与 Ricci 的说法，在添入 $f$ 之后，这些型的射影不变量穷尽了二次型的全部微分不变量；而且它们在不再需要其他可积性条件的情况下，对于线性变换的等价性，表达了两个二次微分形式的等价性（参见第 22 号）。这一约化定理的内在理由在于由变分问题 (140) 产生的 Riemann 正规坐标的存在（参见第 20 号）：这些坐标把通过一点的测地线变为直线，因此在 $x$ 的任意变换下作线性变换。于是所有不变量的形成以及等价性问题，都被归结为 $f$ 按正规坐标展开时各个齐次成分的相应问题；并且可以证明，这些成分可由 $f,\Phi_4,\Phi_5,\ldots$ 线性组合而成。对于二次型，Vermeil\textsuperscript{92)} 已在 E. Noether\textsuperscript{93)} 的一则札记之后详细完成了这一点。按照这则札记，当以任意微分表达式为基础时，定理和方法仍然保持有效（参见第 22、23 号）；于是，与纯粹消去理论的方法相比，形式变分法的方法的适用范围便显现出来。\footnote{关于这些说明以及进一步的几何解释，可参见“文献”中列出的 F. Klein 的讨论班讲演。}

Levi-Cività\textsuperscript{134)} 曾把置 $p(d,\delta)$ 从几何上解释为“向量的平行移动”（也参见 Hessenberg\textsuperscript{133)}）。这个由 Weyl 以公理方式把握的概念，本质上局限于二次型，但它容许另一种推广。当群被扩大时（即把 $g_{ik}$ 乘以任意函数），只要除二次型以外还以一个线性型为基础，这一概念仍然保持有效。此时 $p(d,\delta)$ 被唯一确定，可以进行与上述相应的不变量构造，并且可以定义测地坐标；但 $p(d,d)=0$ 此时不再来自一个变分问题\footnote{H. Weyl, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), 第 384--411 页，以及 Raum, Zeit, Materie（第 3、4 版）。}。\NFolio{21}{71}关于约化定理与等价性的问题，在这里一般地还没有被处理；只有对于最低阶不变量，R. Weitzenböck 给出了一个约化定理。\footnote{Wien. Ber. 129 (1920), 第 683 与 697 页。}

最后还要指出一般的“不变变分问题”，也就是那些使（单重或多重）积分 $J$ 对 Lie 意义下某个群保持不变的问题。Hamel\footnote{Math. Ann. 59 (1904), 第 416--434 页; Ztschr. Math. Phys. 50 (1904), 第 1--54 页。}、Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), 第 511 页，尤其 §\,9。}、Lorentz\footnote{Verslag der Amsterd. Akad., 1916 年 4 月、9 月、10 月，1917 年 5 月。}、Fokker\footnote{同刊，1917 年 1 月。}、Weyl\footnote{Ann. d. Phys. (4) 54 (1917), 第 117 页, §\,2。} 以及 Klein\footnote{Gött. Nachr. 1917, 第 469--482 页；同刊 1918, 第 171--189 页。} 的工作研究了一些特殊的、物理上有趣的情形。E. Noether\footnote{Gött. Nachr. 1918, 第 235--257 页。} 的原则性表述表明：若 $J$ 对一个 $G_\varrho$（具有 $\varrho$ 个本质参数的有限群）不变，则对应有 $\varrho$ 个线性无关的散度；若它对一个包含 $\varrho$ 个任意函数直到 $\sigma$ 阶导数的无限群不变，则对应有 Lagrange 表达式及其直到 $\sigma$ 阶导数之间的 $\varrho$ 个依赖关系。在两种情形下，逆命题也成立。由于 Lagrange 表达式成为群的（相对）不变量，人们同时就得到一个生成不变量的过程。

\begin{center}
（1921 年 3 月完成。）
\end{center}
\endgroup

\PaperStart{22}{1923}{K. Hentzelt：关于多项式理想与结式的理论（埃米·诺特改写）}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923)，第 53--79 页\\[0.9em]
{\Large\bfseries 关于多项式理想与结式的理论}\\[1.0em]
作者\\[0.45em]
Kurt Hentzelt \(\dagger\)\\[0.8em]
由埃米·诺特（哥廷根）改写\srcfnmark{1)}\\[0.6em]
\rule{4em}{0.4pt}
\end{center}\srcfntext{1)}{Kurt Hentzelt 自 1914 年 10 月起在 Dixmuiden 前线失踪，必须列入阵亡者之中。这里给出的论文，是对他的博士论文“Zur Theorie der Formenmoduln und Resultanten”中最本质部分的完全自由改写；他于 1914 年夏在 Erlangen 的 E. Fischer 指导下以该论文取得博士学位。这篇完全基于他自己的思想写成的论文结构无缺；但是引理接着引理，所有概念都用带有四个、五个指标的公式描述，正文几乎完全缺失，因此理解起来极其困难。他本人已经来不及进行原计划的改写。\par 我以纯粹概念性的形式重述这项工作，由此大大简化了那些基本思想处处可追溯到 Hentzelt 的证明，并且希望这项工作的美能够显现出来。--论文中那些在给定基的情况下涉及用有限多个步骤构造所出现函数的问题的部分，将留待另行发表。（E. N.）}

以下讨论的是\emph{消去理论的一般问题，即确定一个多项式理想中所有多项式的公共零点}；或者说（这与此相同），确定构成该理想的一个基的任意有限个多项式的零点。同时，文中还会给出所出现重数的概念性解释。多项式的系数可以取自任意一个域；于是零点属于由该域导出的代数闭域。此外，不失一般性，可以假定理想是变换理想（§\,3）。这时，主要结果如下：

\emph{对每个多项式理想 $\mideal$，都可以配属一个结式型：} \[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal}
\]

\emph{使得 $R_{\mideal}$ 在 $\mideal$ 的所有零点且仅在这些零点处消失。若 $\nideal$ 是 $\mideal$ 的一个因子，并且结式型 $R_{\nideal}$ 与 $R_{\mideal}$ 相同，则理想 $\nideal$ 与 $\mideal$ 也相同。}

\NFolio{22}{54}主定理的第二部分说明，结式型以特征性的重数给出零点。这个第二部分类似于代数数域中两个理想的事实：若其中一个是另一个的因子，那么它们当且仅当其\emph{范数}相同时相同；这两个定理的内在理由也是相同的。

事实上，可以把 $\mideal$ 看作线性型模 $\mathfrak M_{i-1}$：即把每个多项式看成关于 $x_1\ldots x_{i-1}$ 的幂乘积的线性型，并把 $x_{i+1}\ldots x_n$ 添加到系数领域。于是结式因子 $R^{(i)}$ 等于相应基本模（§\,1）$\Gmod_{i-1}$ 相对于 $\mathfrak M_{i-1}$ 的\emph{范数}；由此也立即得到\emph{重数------即 $R^{(i)}$ 的一个因子的次数与指数之积------通过线性无关剩余类个数来解释}\srcfn{2)}{一旦考虑理想分解为准素理想，这些后一结果便显示出其真正意义；与一个准素理想相应的重数那时就定义为其补模该理想的线性无关剩余类个数。关于这一点将在别处讨论。（E. N.）}。这个事实迄今只在一个特殊情形下为人所知，即结式可对不定系数加以定义的情形\srcfn{3)}{参见 Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916), 第 67 段；又参见 Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), 第 20--116 页, 第 98 页。上述情形中结式与结式型一致，是 Hentzelt 在 1) 中提到的尚未发表的定理中证明的。（E. N.）}。

为推出这些结果，§\,1 和 §\,2 给出关于线性型模的若干定理，其系数是有理整数或一个不定元的多项式。§\,4 的同构定理建立了这些模与 §\,3 中引入的多项式理想之间的联系。§\,5 给出上文提到的主定理第二部分；§\,7 给出关于零点的定理，而 §\,6 先行给出一般消去理论。那里还在引入新不定元时证明了预解式分解为这些不定元的线性型；由此，对这里给出的消去法，Kronecker 的一个断言获得了无可指摘的证明\srcfn{4)}{König, Algebraische Größen (Leipzig 1903, Teubner), V, §\,4 中为 Kronecker 消去理论所作的证明尝试，众所周知并未成功。Macaulay, 前引文, 第 23 页还指出，对于 König 引入 Kronecker 消去理论的重数，Hentzelt 主定理的第二部分同样不成立；那里还进一步说明，Kronecker 消去理论并不对应于准素理想分解。（E. N.）}。

\section*{§\,1. 线性型模}

在最初两节中，所谓整量 $a,b,c,\ldots$ \NFolio{22}{55}指有理整数，或指一个不定元的多项式，其系数取自一个任意的、抽象定义的域 $\mathsf{P}$；所谓线性型 $a(\xi),b(\xi),\ldots$，指有限多个不定元 $\xi_1\ldots\xi_k$ 中的线性型，其系数为整量。

\emph{由线性型构成的模 $\Amod$} 由下列条件定义：$\Amod$ 除 $a(\xi)$ 与 $b(\xi)$ 外也含有差 $a(\xi)-b(\xi)$；除 $a(\xi)$ 外也含有 $c\cdot a(\xi)$，其中 $c$ 表示任意一个整量。

所谓 \emph{$\Amod$ 的秩}，照通常意义，是指 $\Amod$ 中线性无关线性型的最大个数；所谓 \emph{$\Amod$ 的第 $\lambda$ 个行列式因子 $d_\lambda$}，是指 $\Amod$ 中所有 $\lambda$ 次行列式的最大公因子（也就是从 $\Amod$ 中每 $\lambda$ 个线性型的系数矩阵可形成的所有 $\lambda$ 次行列式）。若 $\varrho$ 是 $\Amod$ 的秩，从而 $d_1,\ldots,d_\varrho$ 是非零的行列式因子，则 \emph{$\Amod$ 的初等因子}由 $e_1=d_1$；$e_2=d_2/d_1$；\ldots{}；$e_\varrho=d_\varrho/d_{\varrho-1}$；$e_{\varrho+i}=0$ 定义。众所周知，$\Amod$ 是一个有限模，它有一个恰由 $\varrho$ 个线性型 $a_1(\xi),\ldots,a_\varrho(\xi)$ 组成的模基；$\Amod$ 中的每个线性型都可以用这些线性型以整量为系数线性表示：$\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$。若 $A$ 表示这些线性型的系数矩阵，则 $\Amod$ 的行列式因子和初等因子与 $A$ 的行列式因子和初等因子一致。由此首先推出：\emph{每个初等因子 $e_\lambda$ 都整除后一个初等因子 $e_{\lambda+1}$}。初等因子理论给出的矩阵等式 \[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
\end{pmatrix}
\] 进一步说明：若通过幺模变换 $\xi=Q(\eta)$ 引入新的不定元 $\eta_1\ldots\eta_k$，则有如下模等式：\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

对下文最重要的概念，是如下的基本模概念\srcfn{5)}{参见 Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II, Math. Ann. 72 (1912), 第 297--345 页, 第 36 段。不过，Hentzelt 至少看起来是在独立于 Steinitz 的情况下------尽管他在其他方面也与 Steinitz 有接触点------在他的较简单情形中以公式 (4) 的形式得到了这个概念。（E. N.）}：

\medskip
\noindent\textbf{定义 I。} \emph{一个模 $\Gmod$ 称为基本模，如果它没有相同秩的真因子}\srcfn{6)}{因子按模的意义理解：$\Amod$ 可被 $\Bmod$ 整除，$\Amod\zero{\Bmod}$，是指 $\Amod$ 的每个元素都包含在 $\Bmod$ 中；$\Bmod$ 称为真因子，是指它含有不同于 $\Amod$ 的元素。}。

因此，$\Gmod$ \NFolio{22}{56}是基本模，当且仅当由 \begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{恒推出：}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation}

任意模与基本模之间的联系由如下命题给出：

\medskip
\noindent\textbf{定理 I。} \emph{每个模 $\Amod$ 都可被一个且仅一个与它同秩的基本模 $\Gmod$ 整除；$\Gmod$ 被定义为 $\Amod$ 的同秩最小因子，并表示为} \begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation} \emph{$\Gmod$ 将称为 $\Amod$ 的基本模。}

$\Gmod$ 应当是同秩最小因子这一条件，可表述为：$\Gmod$ 含有且仅含有所有满足一个关系 \begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation} 的线性型 $g(\xi)$。由此首先可知 $\Gmod$ 是一个模；因为若 \[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\] 则也有 \[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\] 当然也有 $b_1\cdot c g_1(\xi)\zero{\Amod}$。而 $\Gmod$ 也是基本模；因为由 \[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\] 按 (4) 推出 \[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\] 于是再由 (4) 得 $g(\xi)\zero{\Gmod}$。

此外，不存在一个不同于该同秩最小因子 $\Gmod$ 的基本模 $\Gmod_1$ 满足这些条件。因为 $\Gmod_1$ 必须可被 $\Gmod$ 整除，但它作为基本模没有同秩真因子，因而与 $\Gmod$ 相同。最后，(3) 右端所表示的模是基本模，因为任何真因子都必须还含有一个新的不定元 $\eta$，从而具有更高秩。于是 (3) 给出了 $\Amod$ 的唯一确定的基本模，\emph{定理 I 的所有部分均得证}。

\NFolio{22}{57}另一个对下文重要的概念，是 Dedekind 的两个模之商的概念\srcfn{7)}{Dedekind 讨论的是数模，对它们还定义有\emph{乘法}；因此 Dedekind 的商与这里定义的商并不相同。（E. N.）}：

\medskip
\noindent\textbf{定义 II。} \emph{两个线性型模的商 $\cc=\Amod/\Bmod$，定义为满足条件} \[
 c\cdot\Bmod\zero{\Amod}
\] \emph{的全体整量 $c$。$\cc$ 构成一个整量理想，因而构成一个主理想。相应地，一个线性型模 $\Amod$ 对一个整量理想 $\bb$ 的商 $\mathfrak C=\Amod/\bb$，定义为满足条件} \[
 c(\xi)\cdot\bb\zero{\Amod}
\] \emph{的全体线性型 $c(\xi)$。$\mathfrak C$ 又构成一个线性型模；并且只要 $\bb$ 不同于零理想，它就是与 $\Amod$ 同秩的模。}

这里只需指出，按定义显然每个商都具有模性质；而具有模性质的整量系统就是理想。

商的概念导向基本模与最高初等因子之间的一个联系：

\medskip
\noindent\textbf{定理 II。} \emph{在 $\Amod$ 的基本模与最高初等因子之间有如下互反关系} \begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation} \emph{其中 $(e_\varrho)$ 表示由 $e_\varrho$ 生成的主理想。}

因为每个初等因子都整除 $e_\varrho$，所以由 (1) 和 (3) 得 \begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{从而}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation} 于是 $(e_\varrho)$ 可被商 $\Amod/\Gmod$ 整除。反过来也成立；因为由 \[
 b\Gmod\zero{\Amod}
 \quad\text{推出}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{从而}\quad b\equiv 0(e_\varrho),
\] 这就证明了 (5) 的第一个公式\srcfn{8)}{若置 $\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$，其中每个 $\Amod_\lambda$ 的最高初等因子为 $e_{\varrho-\lambda}$，则由同样推理得到：\[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\] 更一般地，设 $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$，设 $(b_{\lambda\lambda},e_\lambda)=1$，并令 \[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}),
\] 则 $\Bmod_\lambda$ 也具有最高初等因子 $e_{\varrho-\lambda}$，因而有 \[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
 \]}。(6) 还说明 $\Gmod$ \NFolio{22}{58}可被商 $\Amod/(e_\varrho)$ 整除；这个商是 $\Amod$ 的一个同秩因子，所以按 $\Amod$ 的基本模定义，它反过来也可被 $\Gmod$ 整除。由此 (5) 的第二个公式也得证。

设 $d$ 是 $\Amod$ 中任意一个不恒等为零的 $\varrho$ 次行列式。则 $d$ 可被第 $\varrho$ 个行列式因子 $d_\varrho$ 整除，因而也可被 $e_\varrho$ 整除；于是 $d\Gmod\zero{\Amod}$，由上面的推理可得 $\Gmod=\Amod/(d)$。但对后文来说重要的是，这后一种关于 $\Gmod$ 的商表示也可以不回到初等因子而得到证明，因此具有更一般的有效性：

\medskip
\noindent\textbf{定理 III。} \emph{若把整量理解为多个不定元的多项式}\srcfn{9)}{实际上只用到如下事实：整量在加法、减法和乘法下封闭，并服从通常的运算法则，因而构成一个环；还用到在这个环中，一个乘积只有在某个因子为零时才会为零，因此该环可通过商构造（添加元素对）扩张为一个域。相反，并未使用模的基表示；所以 (7) 例如也适用于所有代数整数作为系数的领域。（E. N.）}, \emph{则仍有商表示} \begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation} \emph{其中 $d$ 是 $\Amod$ 中任意一个不恒等为零的 $\varrho$ 次行列式。}

首先显然，在这一扩张下，秩、基本模和模商这些概念------只是现在模商不再一定是主理想------仍然保持；定理 I 除了基表示以外也保持。

现在设 \[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\] 是 $\Amod$ 中的 $\varrho$ 个线性无关线性型；它们一般并不构成模基。把不定元 $\xi$ 这样编号，使得 \[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\] 由此可知，$\varrho$ 个特殊形状的线性型属于 $\Amod$：\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation} 但是 $\Amod$ 不可能含有一个只依赖于 $\xi_{\varrho+1}\ldots\xi_k$ 的线性型 $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$；否则至少会有一个 $(\varrho+1)$ 阶行列式 $d\cdot c_\sigma$ 非零。

现在，商 $\Amod/(d)$ 作为 $\Amod$ 的同秩因子，可被 $\Gmod$ 整除；反过来也成立。因为对每个 $g(\xi)\zero{\Gmod}$，按定义有 \[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{从而}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\] 但由 (8) 有 \[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\] 于是得到 \[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod},
\] \NFolio{22}{59}由刚才的说明推出 $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$；又因 $c\ne0$，也有 $g_{\varrho+1}=0,\ldots,g_k=0$，从而 $d\cdot g(\xi)\zero{\Amod}$。这证明了 (7)。

还要指出，$d\cdot g(\xi)\zero{\Amod}$ 也可直接由两个模 $(a_1(\xi),\ldots,a_\varrho(\xi))$ 与 $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ 具有同一秩 $\varrho$ 推出；也就是说，若置 $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$，则 $(\varrho+1)$ 阶行列式 \[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\] 为零。上面给出的证明将在 §\,4 中接在公式 (30) 之后再次出现。

\section*{§\,2. 范数与模的分解定理}

现在我们重新回到线性型模；其系数仍取为有理整数，或取为一个不定元的多项式，而这些多项式的系数来自 $\mathsf{P}$。

\medskip
\noindent\textbf{定义 III。} \emph{像通常一样，把所有模 $\Amod$ 同余的 $\xi$ 中线性型合并为一个剩余类；于是记号 $\Gmod\mid\Amod$ 表示 $\Gmod$ 关于 $\Amod$ 的剩余类系统，也就是关于 $\Amod$ 的、由 $\Gmod$ 的元素组成的全部剩余类系统。$\Gmod$ 关于 $\Amod$ 的范数------记作 $\Norm(\Gmod\mid\Amod)$--定义为从 $\Gmod$ 到 $\Amod$ 的过渡代换的行列式；也就是说，它是把 $\Amod$ 的任一线性无关模基用 $\Amod$ 的基本模 $\Gmod$ 的相应模基表示出来的那个代换的行列式。}

由 (1)、(3)，以及定理 II 后的附注，得到 \begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

由 (1)、(3) 和 (9) 可按熟知方式推出：在有理整数的情形中，$\Norm(\Gmod\mid\Amod)$ \NFolio{22}{60}表示 $\Gmod$ 关于 $\Amod$ 的剩余类个数；而在一个不定元多项式的情形中------此时剩余类的个数一般为无限--$\Norm(\Gmod\mid\Amod)$ 的次数等于\emph{关于 $\mathsf{P}$ 线性无关的剩余类个数}。若 $\Bmod$ 是 $\Amod$ 的一个同秩因子，则 $\Bmod$ 除了含有任一这种剩余类的一个代表以外，也同时含有该剩余类的全部元素；因而它是由 $\Amod$ 添入有限多个剩余类，或它们的线性组合而得到的。于是立即得到：

\medskip
\noindent\textbf{定理 IV。} \emph{若 $\Bmod$ 是 $\Amod$ 的同秩因子，因而二者的基本模相同，并且还有 $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$，则 $\Bmod=\Amod$。}

关于范数分解与模分解之间的联系，有如下结果。

\medskip
\noindent\textbf{定理 V。} \emph{设} \begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation} \emph{则存在唯一的模 $\Rmod$，也存在唯一的模 $\Smod$，二者都是 $\Amod$ 的同秩因子，并且满足} \[
 r=\Norm(\Gmod\mid\Rmod),\qquad s=\Norm(\Gmod\mid\Smod)
\] \emph{$\Rmod$ 与 $\Smod$ 定义为} \[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\] \emph{并且 $\Amod$ 等于 $\Rmod$ 与 $\Smod$ 的最小公倍数。}\srcfn{10)}{最小公倍数 $[\Rmod,\Smod]$ 按模的意义理解：即同时可被 $\Rmod$ 和 $\Smod$ 整除的线性型全体。相应地，最大公因子 $(\Rmod,\Smod)$ 也按模的意义理解：即可以表示为一个 $\Rmod$ 中元素与一个 $\Smod$ 中元素之和的线性型全体。} \emph{若置 $r_\varrho=(r,e_\varrho)$，$s_\varrho=(s,e_\varrho)$，则有互反关系} \begin{equation}
 (s_\varrho)=\Amod/(\Rmod);\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

事实上，若一般地置 $r_i=(r,e_i)$、$s_i=(s,e_i)$，则由 (9) 与 (10) 得到 \[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\] 并且每个 $r_i$ 分别整除后一个 $r_{i+1}$，每个 $s_i$ 分别整除后一个 $s_{i+1}$。于是若置 \[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\] 则 $\Rmod$ 与 $\Smod$ 都是 $\Amod$ 的同秩因子；由于 $r_i$ 与 $s_i$ 互素，$\Amod$ 成为 $\Rmod$ 与 $\Smod$ 的最小公倍数，并且还得到 \[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\] \NFolio{22}{61}又有 \[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\] 而由 $c\Rmod\zero{\Amod}$ 可推出 $cr_\varrho\eta_\varrho\zero{\Amod}$，从而 $c\zero{(s_\varrho)}$。这就证明了 $(s_\varrho)=\Amod/\Rmod$，同理证明 $(r_\varrho)=\Amod/\Smod$。再由 \[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\] 并利用所有 $r_i$ 都与 $s_\varrho$ 互素，可推出 $b_i\zero{(r_i)}$；于是 $\Rmod=\Amod/(s_\varrho)$，同样 $\Smod=\Amod/(r_\varrho)$。这就证明了互反关系 (11)；在特殊情形 $r=1$ 时，它们化为 (5)。

还须证明 $\Rmod$ 与 $\Smod$ 的\emph{唯一确定性}。设 $\overline{\Rmod}$ 与 $\overline{\Smod}$ 是满足定理 V 条件的模，并设 $\bar r_i$、$\bar s_i$ 为它们的初等因子。由于 $\bar r_i$ 与 $\bar s_i$ 都是 $e_i$ 的因子，而 \[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\] 于是也有 \[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i,
\] 因此 $\overline{\Rmod}$ 与 $\overline{\Smod}$ 在初等因子和基本模上分别同 $\Rmod$ 与 $\Smod$ 一致。于是若通过一个幺模代换 $\eta=Q(\zeta)$ 引入新的不定元 $\zeta$，便有 \[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\] \[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\] 由 $\Amod\zero{\overline{\Rmod}}$ 因而得到 \[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\] 故 $r_is_iq_{ij}\zero{(r_j)}$。由 $(r,s)=1$ 又得到 $r_iq_{ij}\zero{(r_j)}$，也就是 $\Rmod\zero{\overline{\Rmod}}$。但因 $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$，由定理 IV 得 $\Rmod=\overline{\Rmod}$；同样得到 $\Smod=\overline{\Smod}$。定理 V 的\emph{全部部分由此得证}。

\section*{§\,3. 多项式理想}

设 $\overline{\mideal}$ 是 $n$ 个不定元 $y_1\ldots y_n$ 中的一个\emph{多项式理想}，其系数来自一个任意的、抽象定义的域 $\mathsf{P}$；也就是说，$\overline{\mideal}$ 在含有 $\Phi_1(y)$ 与 $\Phi_2(y)$ 的同时，也含有差 $\Phi_1(y)-\Phi_2(y)$，并且在含有 $\Phi(y)$ 的同时，也含有 $A(y)\cdot\Phi(y)$，其中 $A(y)$ 表示任意一个系数在 $\mathsf{P}$ 中的多项式\srcfn{11)}{这里用概念上自然得到的名称“理想”，而不用早先通常使用的“模”或“型模”，已经是必要的；这样才能把这些对象同线性型模区别开来。（E. N.）}。

令 $y$ 经受一个以不定元为系数的变换：\begin{equation}
 y=U(x);\quad \text{例如}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation} \NFolio{22}{62}并把不定元 $u_{\mu\nu}$ 添加到这些多项式的系数领域，使该系数领域变为一个域 $\mathsf{P}(u)$。通过这种添加，$\overline{\mideal}$ 变为 $\overline{\mideal}_{(u)}$；因此，除 $\overline{\mideal}$ 中的多项式 $\Phi_\lambda(y)$ 外，$\overline{\mideal}_{(u)}$ 还含有有限多个 $\Phi_\lambda$ 的所有线性组合 $\sum \alpha_\lambda(u)\Phi_\lambda(y)$，其中 $\alpha_\lambda(u)$ 表示 $u_{\mu\nu}$ 的有理函数，系数来自 $\mathsf{P}$。通过乘以一个适当的 $u$ 中多项式，可以不失一般性地假定 $\alpha_\lambda(u)$ 是 $u$ 中幂乘积。于是有 \begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{反之亦然}.
\tag{13}
\end{equation} 借助 (12)，$\overline{\mideal}_{(u)}$ 变为 $x_1\ldots x_n$ 中、系数在 $\mathsf{P}(u)$ 中的一个多项式理想 $\mideal$：\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{（借助 }y=U(x)\text{）}.
\tag{14}
\end{equation} 关系 (14) 与 (13) 合起来说明如下：\begin{equation}
 \text{由 }F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ 推出 } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation} 而反过来，由 (14) 与 (15) 又可重新得到 (13)。

\medskip
\noindent\textbf{定义 IV。} \emph{若 $x_1\ldots x_n$ 中、系数在 $\mathsf{P}(u)$ 中的多项式理想 $\mideal$ 满足关系 (15)，因而通过 $y=U(x)$ 来自 $\overline{\mideal}_{(u)}$，则称这样的理想为变换理想。}

变换理想的特征在于存在正则多项式；\emph{若一个 $r$ 次多项式含有系数非零的项 $x_i^r$，则称它关于 $x_i$ 正则}。可以看出，多项式 $F_\lambda(x)$ 关于 $x_1$ 是正则的。下面的关键，是把这些变换理想看作某些 $x$ 的幂乘积中的线性型模。为此必须确定基本理想的概念；稍后它会过渡为基本模。我们先给出一个从现在起始终保持的记号：

\medskip
\noindent\textbf{记号。} \emph{凡写作 $F^{(i)},f^{(i)},a^{(i)},\ldots$ 的，都始终理解为 $x$ 中不含 $x_1
\ldots x_{i-1}$ 的多项式。}

\medskip
\noindent\textbf{定义 V。} \emph{对每个理想 $\mideal$，定义 $n$ 个基本理想 $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ 如下：第 $(i-1)$ 级的基本理想 $\gideal_{i-1}$ 含有且只含有所有满足下述条件的多项式 $G(x)$：存在一个多项式 $b^{(i)}$--一般随 $G(x)$ 而变------使得} \begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation}

$\gideal$ 确实是理想，这一点与公式 (4) 后证明 $\Gmod$ 的模性质完全对应，其中 (\NFolio{22}{63}16) 起着相应的作用。$\gideal_i$ \emph{可被} $\gideal_{i-1}$ \emph{整除}，因为每个多项式 $b^{(i+1)}$ 同时也是一个 $b^{(i)}$。

对于基本理想，有：

\medskip
\noindent\textbf{定理 VI。} \emph{变换理想的基本理想仍是变换理想}\srcfn{12)}{定理 VI 只在 §\,7 中使用。}。

证明依赖于一个熟知的 \emph{Dedekind--Mertens 定理}\srcfn{13)}{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), 第 1560--1566 页. -- Kronecker 对 Gauss 定理到带不定系数多项式的推广，是这个定理的直接推论。}：\emph{设 $a$ 与 $b$ 为不定元，并置} \[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\] \[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu;
\] \emph{又设 $\Amod,\Bmod,\mathfrak C$ 分别表示由 $a,b,c$ 通过有理整数导出的模，则存在一个指数 $q$，使恒等式成立}：\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation} 这里 $\Amod^q$ 由 $a$ 的 $q$ 维幂乘积及其整系数线性组合组成。

现在为证明定理 VI，置 \begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation} 其中 $\alpha_\lambda(u)$ 与 $\beta_\mu(u)$ 表示 $u$ 的幂乘积。于是由 (16)、(14) 和 (18) 得 \begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation} 左端是两个 $u$ 中多项式的乘积，其系数分别为多项式 $\varphi_\mu(y)$ 与 $\Gamma_\lambda(y)$；按 (19) 右端，所得 $u$ 中乘积多项式的系数是 $\overline{\mideal}$ 中的多项式。因此，若在 (17) 中把 $a,b,c$ 替换为这些 $y$ 中多项式，就得到 \[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\cdot \Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}},
\] 这由 (18) 等价于 \begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation} 关系 (16)、(18) 和 (20) 表明，\emph{基本理想 $\gideal_{i-1}$ 的确是变换理想}。

\section*{§\,4. 多项式理想与线性型模之间的联系}

为了把一个始终假定为变换理想的多项式理想 $\mideal$ \NFolio{22}{64}看作线性型模 $\Mmod_{i-1}$ $(i=1\ldots n)$，要把各个多项式 $F(x)$ 看作 $x_1\ldots x_{i-1}$ 的幂乘积 $\xi_\lambda$ 中的线性型：\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\] 其中，按 §\,3 的记号，$a^{(i)}_\lambda$ 是 $x_i\ldots x_n$ 中的多项式。由理想的定义立刻可知，$\Mmod_{i-1}$ 对这些整量 $a^{(i)}, b^{(i)},\ldots$ 具有模性质；并且，由于 $x_1\ldots x_{i-1}$ 的无穷多个幂乘积 $\xi$ 只\emph{线性地}出现，凭借它们的线性无关性，它们在 $\Mmod_{i-1}$ 中起不定元的作用。每个模 $\Mmod_{i-1}$ 含有无穷多个不定元 $\xi$，但在每个单独的线性型中只出现有限多个不定元。同样，每个基本理想 $\gideal_{i-1}$ 也要看作线性型模 $\Gmod_{i-1}$，这里的不定元仍是 $x_1\ldots x_{i-1}$ 的幂乘积。对于 $i=1$，只有\emph{一个}对应于单位的不定元 $\xi_0$。

现在可以------这是以下一切的基础------尽管有无穷多个不定元 $\xi$，仍按下列定理把问题限制到有限多个不定元中的线性型模。

\medskip
\noindent\textbf{定理 VII。} \emph{剩余类系统 $\Gmod_{i-1}\mid \Mmod_{i-1}$ 同某个剩余类系统 $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$ 同构，其中 $\Mmod^*_{i-1}$ 是有限多个不定元中的模，$\Gmod^*_{i-1}$ 是它的基本模。把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$ 之后，模 $\Mmod_{i-1}$ 只有有限多个不等于 $1$ 的初等因子；这些初等因子正是不等于 $1$ 的 $\Mmod^*_{i-1}$ 的初等因子。}

$\Mmod_{i-1}$ 的初等因子按注\textsuperscript{8)} 中的方式定义。\par 定理 VII 中出现的同构依赖于如下定义。

\medskip
\noindent\textbf{定义 V。} \emph{若两个剩余类系统之间可以建立一一对应，使得两个类之差对应于相应两个类之差，并且一个类乘以一个整量对应于相应类乘以同一个整量，则称这两个剩余类系统同构。}

定理 VII 的证明通过\emph{完全归纳}得到。对于 $i=1$，定理 VII 是显然的；因为 $\Mmod_0$ 是\emph{一个}不定元 $\xi_0$ \NFolio{22}{65}中的线性型模，这个不定元对应于 $x$ 的零维幂乘积，也就是单位；整量是 $x_1\ldots x_n$ 的所有多项式。基本理想 $\gideal_0$ 是由 $x_1\ldots x_n$ 的所有多项式组成的单位理想，因而 $\Gmod_0$ 是模 $(\xi_0)$，即 $\Mmod_0$ 的基本模；所以这里 $\Gmod^*_0\mid\Mmod^*_0$ 与 $\Gmod_0\mid\Mmod_0$ 相同。最后，因为 $\Mmod_0$ 的秩为 $1$，它至多只有一个不等于 $1$ 的初等因子。

我们先从 $i=1$ 过渡到 $i=2$，以便把由此得到的关于 $\Gmod_1\mid\Mmod_1$ 结构的认识用于一般归纳步骤。为此先说明：对于 $\Gmod_0\mid\Mmod_0$ 可以取一个\emph{关于 $x_1$ 有界的代表系统}；由于 $\gideal_1$ 可被 $\gideal_0$ 整除，这随后将导向 $\Gmod^*_1$ 的有限多个不定元。

作为变换理想，$\mideal$ 按 §\,3 至少有一个关于 $x_1$ 正则的多项式 $C^{(1)}(x)$，设其次数为 $k$；因此 $\Mmod_0$ 含有线性型 $C^{(1)}\xi_0$。由于 $C^{(1)}(x)$ 的正则性，每个多项式 $H(x)$ 都有表示 \begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation} 所以，因为 $C^{(1)}\xi_0$ 属于 $\Mmod_0$，确实可以为 $\Gmod_0\mid\Mmod_0$ 选择一个在 $x_1$ 中达不到第 $k$ 维的代表系统。

现在特别对 $\gideal_1$ 中的多项式 $G(x)$ 和 $\mideal$ 中的多项式 $F(x)$ 写成 \begin{equation}
 \left\{\begin{aligned}
  G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
  F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation} 并令 $\Gmod^*_1$ 表示所有线性型 $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$ 的系统，相应地令 $\Mmod^*_1$ 表示所有线性型 $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$ 的系统；那么 $\gideal_1$ 和 $\mideal$ 的理想性质表明，$\Gmod^*_1$ \emph{与} $\Mmod^*_1$ \emph{是} $\xi_0\ldots\xi_{k-1}$ \emph{中的线性型模}，整量为 $b^{(2)}, c^{(2)}\ldots$。同样，由 $C^{(1)}(x)$ 导出的主理想给出关于这些整量的一个模：\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\] 其中 $\zeta_\nu=x_1^\nu C^{(1)}(x)$。这些 $\zeta_\nu$ \emph{关于整量 $b^{(2)}, c^{(2)},\ldots$ 线性无关，而且既彼此线性无关，也同有限多个} $\xi$ \emph{线性无关}。由 $\mathfrak C_1$ 可被 $\Mmod_1$ 整除，并且因而可被 $\Gmod_1$ 整除，推出 $\Gmod^*_1$ 可被 $\Gmod_1$ 整除，$\Mmod^*_1$ 可被 $\Mmod_1$ 整除。考虑 (22)，得到 \begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation}

由 \NFolio{22}{66}(23) 以及 $\xi$ 与 $\zeta$ 的线性无关性，定理 VII 在 $i=2$ 的情形如下推出。因为 $\mathfrak C_1$ 可被 $\Mmod_1$ 整除，首先有 $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$。为证明它同 $\Gmod^*_1\mid\Mmod^*_1$ 同构，让 $\Gmod^*_1$ 中若干线性型 $g^*(\xi)$ 给出 $\Gmod^*_1\mid\Mmod^*_1$ 的一个代表系统。由于 $\xi$ 与 $\zeta$ 的线性无关性，由 $g^*(\xi)\equiv 0(\Mmod_1)$ 也推出 $g^*(\xi)\equiv 0(\Mmod^*_1)$；因此这些 $g^*(\xi)$ 模 $\Mmod_1$ 仍然不同余，构成 $\Gmod^*_1\mid\Mmod_1$ 的一个代表系统，并且由这个代表系统给出的\emph{从} $\Gmod^*_1\mid\Mmod_1$ \emph{到} $\Gmod^*_1\mid\Mmod^*_1$ \emph{的对应}，在定义 V 的意义下\emph{是同构的}。

完全同样地得到：\par 由 $b^{(2)}g(\xi)\equiv0(\Mmod_1)$、$b^{(2)}\ne0$，可推出 $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$、$b^{(2)}\ne0$。\par\noindent 既然这对 $\Gmod^*_1$ 中所有 $g(\xi)$ 成立，而且只对它们成立------因为按 (23)，$\Gmod^*_1$ 由基本理想 $\gideal_1$ 中同时又是 $\xi$ 中线性型的全部多项式组成------由此 $\Gmod^*_1$ 被刻画为 $\Mmod^*_1$ 的基本模。

最后把 $x_3\ldots x_n$ 添加到 $\mathsf{P}(u)$，得到 \begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho);\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots);
\end{aligned}\right.
\tag{24}
\end{equation} 因而 \[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho);\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{等等}
\] 于是，考虑到注\textsuperscript{8)}，$e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ 被认出为 $\Mmod_1$ 的初等因子。\par 这样，对 $i=2$ \emph{定理 VII 的全部部分都已证明}。

应注意，(22) 与 (23) 只用到了 $C^{(1)}(x)$ 关于 $x_1$ 正则这一点。因此，如果不用 (12)，而采用特殊变换 \begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation} 作为基础，则这些公式以及附属于它们并导向定理 VII 的论证仍然有效；再同 \begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{或}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n
\end{array}\right.
\tag{26}
\end{equation} 复合，又得到 (12)。若 $\overline{\mideal}_{(u)}$ 通过 (25) 变为 $\widetilde{\mideal}$，而 $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ 对 $\widetilde{\mideal}$ 的意义同 $\gideal_1,\Gmod_1\ldots$ 对 $\mideal$ 的意义相同，则 \begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation}

这里 (27) \emph{只是由} (23) \emph{通过} (26) \emph{的反演而产生}。对 $\mideal$ 与 $C^{(1)}(x)$ 而言这是显然的，因而对 $\widetilde{\mathfrak C}_1$ 与 $\widetilde\Mmod_1$ 也显然。对 $\gideal_1$ 也成立，因为 \[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{且}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\] 二者通过 $z=U_1(x)$ \NFolio{22}{67}互相决定。于是通过 (26) 有 $\widetilde\gideal_1=\gideal_1$；所以也有 $\widetilde\Gmod_1=\Gmod_1$。因此，按 (22) 给出的 $\Gmod_1^*$ 与 $\Mmod_1^*$ 的定义，对 $\widetilde\Gmod_1^*$ 与 $\widetilde\Mmod_1^*$ 也同样成立，从而对整个表示 (27) 成立。

对\emph{一般归纳推理}，设下列\emph{假设}成立：\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{“(28)}
\end{equation} 其中 $\Gmod^*_{i-1}$ 与 $\Mmod^*_{i-1}$ 是关于整量 $b^{(i)},c^{(i)},\ldots$ 的线性型模，它们含有有限多个不定元 $\xi$，即 $x_1,\ldots,x_{i-1}$ 的某些幂乘积；而这些 $\zeta$ 关于这些整量彼此线性无关，并且也同 $\xi$ 线性无关。对应于 (28) 的表示以及 $\xi$ 与 $\zeta$ 的线性无关性，还应在不用 (12) 而采用特殊变换 \begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n
\end{aligned}
\tag{29}
\end{equation} 作为基础时同样成立；该特殊变换可通过 \[
 z=U_{i-1}(x)\quad\hbox{或}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n,
\] 复合成为 (12)。并且，这种特殊表示应当只是由 (28) 通过 $z=U_{i-1}(x)$ 的反演而来。”

由假设 (28) 以及 $\xi$ 与 $\zeta$ 的线性无关性，按照与上文接在 (23) 后完全相同的论证，通过指定同一个代表系统，可推出 $\Gmod_{i-1}\mid\Mmod_{i-1}$ 与 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 的同构；同样还推出，$\Gmod^*_{i-1}$ 成为 $\Mmod^*_{i-1}$ 的基本模，并且 $\Mmod_{i-1}$ 只有有限多个不等于 1 的初等因子，即 $\Mmod^*_{i-1}$ 的不等于 1 的初等因子。

为\emph{完成归纳推理}，首先仍须证明：对于 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$，因而也对于 $\Gmod_{i-1}\mid\Mmod_{i-1}$，可以取一个\emph{关于 $x_i$ 有界的代表系统}。这由定理 III 中在 (7) 证明的商表示得到：\begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation} 其中 $C^{(i)}$ 表示 $\Mmod^*_{i-1}$ 中任意一个不恒等于零的 $\rho$ 次行列式，$\rho$ 是 $\Mmod^*_{i-1}$ 的秩。由假设中关于特殊变换 (29) 的部分可知，$C^{(i)}$ \emph{总可以假定为关于 $x_i$ 正则}。事实上，与 \NFolio{22}{68}$\Mmod^*_{i-1}$ 相应的模 $\widetilde\Mmod^*_{i-1}$ 有同样的秩；若 $\widetilde C^{(i)}$ 表示 $\widetilde\Mmod^*_{i-1}$ 中任意一个不恒等于零的 $\rho$ 次行列式，并且它通过 $z=U_{i-1}(x)$ 变为正则的 $C^{(i)}$，那么按假设，$C^{(i)}$ 就是 $\Mmod^*_{i-1}$ 中的一个 $\rho$ 次行列式。

由 $C^{(i)}$ 的存在可知，适当编号 $\xi$ 以后，与 (8) 相应，有 $\rho$ 个如下特殊形状的线性型属于 $\Mmod^*_{i-1}$：\[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\] 现在，每个 $\xi$ 中的线性型都可以化为 \begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation} 其中 $a^{(i)}_1\ldots a^{(i)}_\rho$ 关于 $x_i$ 有界，并且达不到 $C^{(i)}$ 的次数 $k$。这个表示是\emph{唯一的}；因为由 \[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\] 通过比较 $\xi_1\ldots\xi_\rho$ 的系数并考虑 $x_i$ 中的次数，可推出所有 $a^{(i)}$ 与 $b^{(i)}$ 都恒等消失。

现在特别设 \[
 H(\xi)\equiv0(\Gmod^*_{i-1});\qquad\hbox{因而}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{（由 (30)）。}
\] 同定理 III 的证明一样，得到 \[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1})
\] 因而，由于如定理 III 中那样 $\xi_{\rho+1}\ldots\xi_s$ 的系数必须消失，便有 \[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\] 因此 $b^{(i)}_\tau$ 也有界，并且达不到 $c^{(i)}_{\lambda,\tau}$ 的最大次数。于是，对于 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$，也就是对于 $\Gmod_{i-1}\mid\Mmod_{i-1}$，\emph{存在一个关于 $x_i$ 有界的}、达不到某个固定次数 $r$ 的\emph{代表系统}，这一点\emph{已经证明}。

现在用 $\vartheta_1\ldots\vartheta_t$ 表示有限多个幂乘积 \[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho);\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\] 并把可数无穷多个表达式 \[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ 以至无穷}\ldots;\ \lambda=1,2,\ldots,\rho);
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,\nu=0,1\ldots\text{ 以至无穷}\ldots)
\] 排成一个单无限序列 $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$。那么 $\vartheta$ \emph{与} $\omega$ \emph{线性无关，既各自彼此之间，也相互之间}，\emph{关于整量} $b^{(i+1)},c^{(i+1)},\ldots$。因为从 \[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\] \NFolio{22}{69}每个求和都只含有限多项，而由所假定的 $\xi$ 与 $\zeta$ 的线性无关性，以及 $\zeta$ 关于整量 $b^{(i)},\ldots$ 的彼此线性无关性，可推出所有 $e^{(i+1)}_{\gamma\nu}$ 都消失。表示 (31) 的唯一性又给出 $c^{(i+1)}_{\alpha\lambda}$ 和 $c^{(i+1)}_{\beta\tau}$ 的消失；最后，由 $L_\lambda(\xi)$ 的线性无关性得到 $d^{(i+1)}_{\gamma\lambda}$ 的消失。

现在把模 $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ 看作关于整量 $b^{(i+1)}$ 的模 $\mathfrak C_i$，则 $\mathfrak C_i$ 可被 $\Mmod_i$ 整除，因为 $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ 可被 $\Mmod_{i-1}$ 整除，并且 \[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\] 对每个 $H(x)\equiv0(\gideal_{i-1})$，由 (28)、(31) 和上面所证得到 \[
 H(x)\equiv b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\] 这是关于整量 $b^{(i+1)},c^{(i+1)}$ 的一个模方程。又因为 $\gideal_i$ 可被 $\gideal_{i-1}$ 整除，$\mideal$ 可被 $\gideal_i$ 整除，所以现在特别对 $\Gmod_i$ 中的每个 $G(x)$ 和 $\Mmod_i$ 中的每个 $F(x)$ 置 \[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),\qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
\] 并用 $\Gmod_i^*$ 表示由所有 $g(\vartheta)$ 组成的模，用 $\Mmod_i^*$ 表示由所有 $a(\vartheta)$ 组成的模，则完全由导向 (23) 的同一论证得到 \begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation} 在推出 (32) 时，也只用到了 $C^{(i)}$ 关于 $x_i$ 的正则性，因此若把特殊变换 (29) 的指标提高一位，整个论证仍然有效。于是，与 (27) 相连的同样考虑表明，这个特殊表示只是由 (32) 通过 $z=U_i(x)$ 的反演得到。

这样，一般归纳步骤中 (28) 等全部假设都已对下一个指标得到证明；而如那里所示，定理 VII 可直接由这些假设推出，所以\emph{定理 VII 已一般地证明}。同时也已说明，由任意选择 $C^{(i)}$ 所造成的 \NFolio{22}{70}$\Gmod^*_{i-1},\Mmod^*_{i-1}$ 的任意性，又由剩余类系统 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 的同构消除。

特别地，若 §\,3 中作为系数领域的域 $\mathsf{P}$ 具有特征零------也就是说，若 $\mathsf{P}$ 中由单位元导出的素域是有理数型------则可以把不定元 $u_{\mu\nu}$ 特殊化为 $\mathsf{P}$ 中的量 $\bar u_{\mu\nu}$，使得对 $i=1\ldots n$，各个 $C^{(i)}$ 都仍关于 $x_i$ 正则。上述论证表明，\emph{定理 VII 在这种特殊化下仍然成立}。\srcfn{14)}{Hentzelt 不取任意的 $\mathsf{P}$，而只取全体复数的域，并且主要考察这一后一情形；不定元只在真正的消去理论中作为基础。他随后还基本按照这里给出的推理说明，为了形成结式型，只须在每个 $\Mmod_{i-1}$ 中把 $x$ 的次数推进到某个超过固定界限的有限次数即可。缺少的是定理 VII 给出的 $\Gmod_{i-1}\mid\Mmod_{i-1}$ 与 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 的同构；正是这个同构说明了为何它不依赖于次数。（E. N.）} 然而，基本模与初等因子不必一定由一般情形通过特殊化 $u_{\mu\nu}=\bar u_{\mu\nu}$ 得到。\srcfn{15)}{对 $\mideal=(x^2,ux+y)$，有 $\gideal_0=(1)$、$\gideal_1=(1)$。若取 $C^{(1)}=x^2$，则 $\Gmod_1^*=(1,x)$、$\Mmod_1^*=(ux+y,xy)$；这个 $\Mmod_1^*$ 的初等因子为 $y^2$ 和 $1$，并且可取 $C^{(2)}=y^2$。当 $u=0$ 时，$C^{(1)}$ 与 $C^{(2)}$ 分别仍关于 $x$ 和 $y$ 正则；但 $\widetilde{\Mmod}_1^*=(y,xy)$ 的初等因子为 $y,y$。所以 $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ 仍同一个有限模的剩余类系统同构，但不同构于 $\Gmod_1\mid\Mmod_1$。若反而选择 $C^{(1)}=ux+y$，并且以保持 $C^{(1)}$ 正则的方式特殊化，则同构也会保持。（E. N.）}

\section*{§\,5. 多项式理想的结式型与初等因子型}

把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$，于是 $\Gmod_{i-1}$ 与 $\Mmod_{i-1}$，以及因而 $\Gmod^*_{i-1}$ 与 $\Mmod^*_{i-1}$，都变成线性型模，其中整量可以看作\emph{一个}不定元 $x_i$ 的多项式。由定理 VII，在这种情形下，$\Mmod_{i-1}$ 的不等于 $1$ 的初等因子，以及 $\Mmod_{i-1}$ 的至多有限多个初等因子 $1$，同 $\Mmod^*_{i-1}$ 的初等因子一致。这些初等因子的乘积，即 $\Mmod^*_{i-1}$ 的第 $\rho$ 个行列式因子，等于从 $\Gmod^*_{i-1}$ 到 $\Mmod^*_{i-1}$ 的过渡代换的行列式，因而按定义 III 等于 $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$。公式 (24)，或一般 $i$ 时由 (28) 得到的类似公式，表明这些初等因子的乘积也等于从 $\Gmod_{i-1}$ 到 $\Mmod_{i-1}$ \NFolio{22}{71}的过渡代换的行列式，因而应记为 $N(\Gmod_{i-1}\mid\Mmod_{i-1})$。于是 \[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\] 其中多项式 $R^{(i)}(x)$，也就是 $\Mmod^*_{i-1}$ 中所有 $\rho$ 行行列式在多项式意义下的最大公因子，可以假定在 $x_{i+1}\ldots x_n$ 中为整的并且本原；于是，作为 $C^{(i)}$ 的一个因子，它关于 $x_i$ \emph{正则}。同样，$\Mmod_{i-1}$ 或 $\Mmod^*_{i-1}$ 的最高初等因子 $E^{(i)}(x)$ 也可以假定在 $x_{i+1}\ldots x_n$ 中为整的并且本原，因而关于 $x_i$ 正则。这导向

\medskip
\noindent\textbf{定义 VI。} \emph{多项式 $R^{(i)}(x)$ 称为 $\mideal$ 的第 $i$ 级结式，$E^{(i)}(x)$ 称为第 $i$ 级初等因子。于是，第 $i$ 级结式就是基本理想 $\gideal_{i-1}$ 关于 $\mideal$ 的范数；它被解释为模 $\Gmod_{i-1}$ 关于 $\Mmod_{i-1}$ 的范数，其中 $x_{i+1}\ldots x_n$ 已添加到 $\mathsf{P}(u)$。同样，在同一添加下，$(E^{(i)}(x))$ 等于商 $\Mmod_{i-1}/\Gmod_{i-1}$。$\mideal$ 的结式型和初等因子型分别称为乘积} \[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\]

对于结式型和初等因子型，有：

\medskip
\noindent\textbf{定理 VIII。} \emph{结式型可被初等因子型整除；反过来，$E_\mideal$ 的某个幂可被 $R_\mideal$ 整除。型 $E_\mideal$ 与 $R_\mideal$ 都可被 $\mideal$ 整除；更一般地，$E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$，因而 $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$。}

事实上，因为范数可被最高初等因子整除，反过来这个最高初等因子的某个幂又可被范数整除，所以在添加 $x_{i+1}\ldots x_n$ 之后，这种可整除性对 $R^{(i)}(x)$ 与 $E^{(i)}(x)$ 成立。但 $R^{(i)}(x)$ 与 $E^{(i)}(x)$ 被假定为关于 $x_{i+1}\ldots x_n$ 的本原多项式；因此，这种可整除性对所有不定元 $x_i,x_{i+1},\ldots,x_n$ 成立。于是，按这些表达式在全部不定元 $x$ 中的定义，$R_\mideal$ 可被 $E_\mideal$ 整除，并且 $E_\mideal$ 的某个幂可被 $R_\mideal$ 整除。

进一步，由定理 VII 和定理 II，在添加 $x_{i+1}\ldots x_n$ 之后，最高初等因子 $E^{(i)}(x)$ 被定义为商 $\Mmod_{i-1}/\Gmod_{i-1}$。因此，回到全部不定元 $x$ 中的多项式，对每个 \begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{都存在}\quad b^{(i+1)}\ne0, \quad\hbox{使得}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal)
\tag{33}
\end{equation} 特别地，$\gideal_0$ 是单位理想，所以 \[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0
 \qquad\hbox{从而}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\] 一般地，把 (33) 应用于 \[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\] 便存在 $b^{(i+1)}\ne0$，使得 $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$；于是 $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$。由于 $\gideal_n=\mideal$，得到 \begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{从而}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

如果在 (\NFolio{22}{72}33) 中让 $G(x)$ 遍历 $\gideal_{i-1}$ 的一个理想基中的有限多个多项式，并令 $c^{(i+1)}(x)$ 表示对应的 $b^{(i+1)}(x)$ 的乘积，则 \[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0
 \quad\hbox{因而}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i)
\] 由此如上经有限次重复，得到 \[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\] 并且因而也有 \[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\] 这样，\emph{定理 VIII 的全部部分都已证明}。

定理 VIII 本质上依赖于初等因子型的性质；但\emph{结式型}对于 $\mideal$ \emph{具有特征性的意义}，这由下述定理说明：

\medskip
\noindent\textbf{定理 IX。} \emph{若 $\nideal$ 是 $\mideal$ 的一个因子------这里因子按理想意义理解------并且结式型 $R_\nideal$ 与 $R_\mideal$ 相同，则理想 $\nideal$ 与 $\mideal$ 也相同。}

令 $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ 与 $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ 分别表示 $\mideal$ 与 $\nideal$ 的基本理想。首先 $\gideal_0$ 与 $\hideal_0$ 都是单位理想，所以 $\gideal_0=\hideal_0$。现在假设 $\gideal_{i-1}=\hideal_{i-1}$，于是 $\Mmod_{i-1}$ 与 $\Nmod_{i-1}$ 有同一个基本模 $\Gmod_{i-1}$。假设 $R_\nideal=R_\mideal$，在添加 $x_{i+1}\ldots x_n$ 后可以写为 \[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{或者}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}),
\] 这里，按照 (32)，$\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$，所以 $\Nmod^*_{i-1}$ 也是 $\xi$ 中的线性型模，并以 $\Gmod^*_{i-1}$ 为其基本模。由于 $\Mmod_{i-1}$ 可被 $\Nmod_{i-1}$ 整除，这导致 $\Mmod^*_{i-1}$ 可被 $\Nmod^*_{i-1}$ 整除；定理 IV 表明，在这种添加下，两个模 $\Nmod^*_{i-1}$ 与 $\Mmod^*_{i-1}$ 相同，因而 $\Nmod_{i-1}$ 与 $\Mmod_{i-1}$ 也相同。但添加 $x_{i+1}\ldots x_n$ 意味着向 $\Mmod_{i-1}$，相应地向 $\mideal$，加入所有满足 \[
 b^{(i+1)}(x)G(x)\equiv0(\mideal);
 \qquad b^{(i+1)}\ne0
\] 的多项式 $G(x)$。因此，通过这种添加，$\Mmod_{i-1}$，相应地 $\mideal$，变为 $\gideal_i$；同样，$\nideal$ 变为 $\hideal_i$。所以 $\gideal_i=\hideal_i$。最终得到 $\gideal_n=\hideal_n$，即 $\mideal=\nideal$。

\NFolio{22}{73}最后，把同一转移原则应用于定理 V，还得到

\medskip
\noindent\textbf{定理 X。} \emph{设 $R^{(i)}=S^{(i)}T^{(i)}$ 是 $R^{(i)}$ 在多项式意义下分解为互素多项式 $S^{(i)}$ 与 $T^{(i)}$ 的一个分解。则存在唯一的理想 $\fraks$，也存在唯一的理想 $\tideal$，二者都是 $\mideal$ 的因子，并且有同一个第 $(i-1)$ 级基本理想 $\gideal_{i-1}$，使得 $S^{(i)}$ 等于 $N(\Gmod_{i-1}\mid\Smod_{i-1})$，$T^{(i)}$ 等于 $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$。$\fraks$ 与 $\tideal$ 分别定义为所有满足下列条件的多项式 $S(x)$ 与 $T(x)$ 的全体：} \[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0
\] \[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\] \emph{并且 $\gideal_i$ 等于 $\fraks$ 与 $\tideal$ 的最小公倍数，} \[
 \gideal_i=[\fraks,\tideal].
\]

这里只需指出：$s^{(i+1)},t^{(i+1)}$ 可以分别对 $\fraks$ 与 $\tideal$ 固定选取，即取为对应于 $\fraks$ 与 $\tideal$ 的基元素的那些 $s^{(i+1)},t^{(i+1)}$ 的乘积；并且，如上所述，在添加 $x_{i+1}\ldots x_n$ 时，$\mideal$ 变为 $\gideal_i$。特别地，$R^{(i)}$ 的分解可以继续直到不可约多项式的幂------即准素因子------这带来 $\gideal_i$ 作为最小公倍数的相应表示。

\section*{§\,6. 真正的消去理论}

由定理 VIII，或由公式 (34)，\emph{结式型和初等因子型都可被} $\mideal$ \emph{整除，因而在} $\mideal$ \emph{的所有零点处消失}。这里所谓“$\mideal$ 的零点”，是指 $x_1\ldots x_i$ 的这样一些值系，它们属于由 $\mathsf{P}(u;x_{i+1}\ldots x_n)$ 导出的代数闭域\srcfn{16)}{Steinitz 在他的 Algebraische Theorie der Körper (J. f. M. 137 (1910), 第 167--309 页) 中指出，每个域都可以本质唯一地扩张为代数闭域，从而给出代数基本定理的有理等价形式。事实上，对每个 $i=1,\ldots,n$，所涉及的是 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的一个有限扩域。（E. N.）}，使得 $\mideal$ 中的每个多项式都在这些值系上消失，而 $x_{i+1}\ldots x_n$ 被看作已添加到系数领域 $(i=1,\ldots,n)$。这些添加的 $x_{i+1}\ldots x_n$，如将要说明的，也可以由 $\mathsf{P}(u)$ 中的量代替。\emph{反过来，消去理论的内容，是从结式型的零点推出} $\mideal$ \emph{的零点}。这个反向的推导依赖于本节要发展的\emph{逐次消去}；由于下一节将证明其中出现的型 \NFolio{22}{74}$D^{(i)}(x)$ 可被 $E^{(i)}(x)$ 整除，所需的反向推导便由 $E^{(i)}(x)$ 的某个幂可被 $R^{(i)}(x)$ 整除而得出。

这里要给出的逐次消去理论依赖于

\medskip
\noindent\textbf{定理 XI。} \emph{设 $\bideal$ 是一个由一个不定元 $t$ 的、系数在 $\mathsf{P}$ 中的多项式组成的理想，因而是一个主理想；设 $h(t)$ 是 $\bideal$ 中一个次数为 $k$ 的多项式，并设 $\Bmod$ 是 $\bideal$ 模 $h(t)$ 后所得的 $1,t,\ldots,t^{k-1}$ 中线性型模。则 $\Bmod$ 的秩为 $k-p$，其中 $p$ 是 $\bideal$ 的基多项式 $f(t)$ 的次数。}

按假设 $h(t)=h_1(t)\cdot f(t)$，其中 $h_1(t)$ 的次数为 $k-p$。因此，由 $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ 表示的 $\bideal$ 模 $h(t)$ 的剩余类线性无关；并且 $\bideal$ 模 $h(t)$ 的每个剩余类都可以用这 $k-p$ 个特殊类以 $\mathsf{P}$ 中系数线性表示。但模 $h(t)$ 后，理想 $\bideal$ 变为 $1,t,\ldots,t^{k-1}$ 中的线性型模，其秩因而正好是 $k-p$。

现在设 $\aideal=\aideal_1$ 是一个变换多项式理想，设 $A^{(1)}(x)$ 是 $\aideal_1$ 中关于 $x_1$ 正则、次数为 $k_1$ 的一个多项式。令 $\mathfrak A_1$ 为 $1,x_1,\ldots,x_1^{k_1-1}$ 中的线性型模，系数为多项式 $a^{(2)}(x)$，它是 $\aideal_1$ 模 $A^{(1)}(x)$ 后所得的模。令 $\aideal_2$ 表示\emph{由 $\mathfrak A_1$ 中所有 $k_1$ 行行列式导出的 $x_2\ldots x_n$ 中理想}。由定理 XI，$\aideal_2$ \emph{是零理想，当且仅当} $\aideal_1$ \emph{中的多项式有一个公因子}--按多项式意义理解--，\emph{它关于 $x_1$ 的次数为 $p_1>0$}。若 $\aideal_2$ 不同于零理想，那么由于 $\aideal$ 假定为变换理想，它含有一个关于 $x_2$ 正则、次数为 $k_2$ 的多项式 $A^{(2)}(x)$；这一点可由把变换 (12) 从特殊变换 (25) 与 (26) 复合出来而直接看出。再令 $\mathfrak A_2$ 表示 $1,x_2,\ldots,x_2^{k_2-1}$ 中的线性型模，即 $\aideal_2$ 模 $A^{(2)}(x)$ 后所得的模；令 $\aideal_3$ 表示由 $\mathfrak A_2$ 中所有 $k_2$ 行行列式导出的 $x_3\ldots x_n$ 中理想。这个理想必须含有一个关于 $x_3$ 正则的多项式 $A^{(3)}(x)$。

如此继续这个过程，直到达到一个零理想，或者直到 $\aideal_{n+1}$ 成为单位理想；因为 $\aideal_{n+1}$ 不含 $x$，它只能是零理想或单位理想。可以看出，\emph{理想 $\aideal_1,\aideal_2,\ldots$ 由 $\aideal$ 唯一确定}，与取作基础的多项式 $A^{(\lambda)}(x)$ 无关。对 $\aideal_1=\aideal$ 这是显然的，因此可假定它对 $\aideal_1,\ldots,\aideal_\lambda$ 已成立。若 $\aideal_\lambda$ 模 $A^{(\lambda)}(x)$ 后变为线性型模 $\mathfrak A_\lambda$，则 $\mathfrak A_\lambda$ 也可以刻画为 $\aideal_\lambda$ 中所有在 $x_\lambda$ 中未达到次数 $k_\lambda$ 的多项式全体；因此 $\mathfrak A_\lambda$ 只依赖于 $A^{(\lambda)}(x)$ 的\emph{次数} $k_\lambda$。设 $\bar A^{(\lambda)}(x)$ 是 $\aideal_\lambda$ 中关于 $x_\lambda$ 正则、次数 \NFolio{22}{75}$\bar k_\lambda>k_\lambda$ 的一个多项式，设 $\overline{\mathfrak A}_\lambda$ 为相应的线性型模，并设 $\bar\aideal_{\lambda+1}$ 为由 $\overline{\mathfrak A}_\lambda$ 中 $\bar k_\lambda$ 行行列式导出的理想。于是有模方程 \[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}).
\] 由于 $A^{(\lambda)}(x)$ 关于 $x_\lambda$ 正则，多项式 $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$ 可以作为线性型的新不定元引入；由此可知，$\mathfrak A_\lambda$ 的 $k_\lambda$ 行行列式同 $\overline{\mathfrak A}_\lambda$ 的 $\bar k_\lambda$ 行行列式相同，所以 $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$。\srcfn{17)}{这在原则上同 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 与 $\Gmod_{i-1}\mid\Mmod_{i-1}$ 的同构所依据的推理相同。}

此外，$\aideal_{\lambda+1}$ \emph{总可被} $\aideal_\lambda$ \emph{整除}。若 $\aideal_{\lambda+1}$ 是零理想，这是显然的；在相反情形中，$\mathfrak A_\lambda$ 的秩为 $k_\lambda$，所以 $\aideal_{\lambda+1}$ 按定义由 $\mathfrak A_\lambda$ 中的 $k_\lambda$ 行行列式组成，因而可被 $\mathfrak A_\lambda$ 整除，从而可被 $\aideal_\lambda$ 整除。于是每个 $\aideal_{\lambda+1}$ 都可被 $\aideal$ 整除；\emph{所以若 $\aideal_{n+1}$ 成为单位理想，则 $\aideal$ 也是单位理想}。

现在设 $\aideal$ \emph{不同于单位理想}；$\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$。令 $D^{(i)}(x)$ 为 $\aideal_i$ 中所有多项式的最大公因子；这个公因子由定理 XI 存在，且“因子”按多项式意义理解。作为 $A^{(i)}(x)$ 的一个因子，$D^{(i)}(x)$ 本身关于 $x_i$ 正则，次数为 $p_i>0$。把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$；于是 $D^{(i)}(x)$ 在 $\mathsf{P}(u;x_{i+1}\ldots x_n)$ 的一个代数扩域中分解为 $p_i$ 个线性因子。令 $x_i-\bar x_i$ 为其中一个线性因子，于是 $\aideal_i$ 中所有多项式在 $x_i=\bar x_i$ 时都消失；再由定理 XI，$\aideal_{i-1}$ 中的多项式在此特殊化下获得一个最大公因子 $D^{(i-1)}(x)$。作为 $A^{(i-1)}(x)$ 的一个因子，$D^{(i-1)}(x)$ 又关于 $x_{i-1}$ 正则，次数为 $p_{i-1}>0$；特别地，它不可能恒等消失，并且在 $\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$ 的一个扩域中分解为 $p_{i-1}$ 个线性因子。若 $x_{i-1}-\bar x_{i-1}$ 是这样的一个线性因子，则有一个来自 $\aideal_{i-2}$ 的最大公因子与之对应。如此继续，就得到 $\aideal$ 的\emph{有限多个}公共零点，它们位于 $\mathsf{P}(u;x_{i+1}\ldots x_n)$ 的一个代数扩域中。反过来，因为 $\aideal_\lambda$ 可被 $\aideal$ 整除，$\aideal$ 的每个零点也是 $\aideal_\lambda$ 的零点。特别地，若 $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ 是 $\aideal$ 的一个零点，则推出 $\aideal_{i+1}=0$，并且 $\aideal_i$ 中的多项式获得一个带有线性因子 $x_i-\bar x_i$ 的公因子。综上：

\medskip
\noindent\textbf{定理 XII。} \emph{设 $\aideal$ 不同于单位理想，$\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$。则在把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$ \NFolio{22}{76}之后，存在有限多个关联值系 $\bar x_1\ldots\bar x_i$，它们位于 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的一个代数扩域中，使得 $\aideal$ 中的所有多项式都在 $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ 时消失。反过来，若 $\aideal$ 有这样的一个零点，则推出 $\aideal_{i+1}=0$，并且 $\aideal_i$ 中所有多项式有一个公因子 $D^{(i)}(x)$，它含有线性因子 $x_i-\bar x_i$。}

定理 XII 特别表明，每个\emph{没有零点}的理想 $\aideal$ 都是\emph{单位理想}。

为进行一个也明确显示这些值系关联关系的分解，引入新的不定元 $v$，把它们添加到 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$。置 \begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation} 则 (12) 与 (35) 的复合仍是类型 (12) 的代换；现在只不过把 $u_{i\kappa}$ 替换为 $w_{i\kappa}=u_{i\kappa}-v_\kappa$，更一般地把 $u_{i+\lambda,\kappa}$ 替换为 $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$。若代换 (35) 把按假设已变换的理想 $\aideal$ 变为 $\bideal$，则 $\bideal$ 只是由 $\aideal$ 通过把 $u_{\mu\nu}$ 替换为 $w_{\mu\nu}$ 并添加 $v$ 而得到；由同一过程，由 $\bideal$ 定义的理想 $\bideal_1,\bideal_2,\ldots$ 由 $\aideal_1,\aideal_2,\ldots$ 得到。反过来，$\aideal_\lambda$ 由 $\bideal_\lambda$ 通过 $v=0$ 得到；因此理想 $\aideal_\lambda$ 与 $\bideal_\lambda$ 同时是零理想，或同时不同于零理想。

现在仍设 $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$，因此也有 $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$；设 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ 是 $\aideal$ 的一个关联零点系。定义 $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$，于是由 (35)，$\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ 是 $\bideal$ 的一个零点。因此若 $H^{(i)}(z,x)$ 表示 $\bideal_i$ 中所有多项式的最大公因子，并且可假定它在 $v$ 中为整的且本原，则由定理 XII 的最后部分，$H^{(i)}(z,x)$ 有因子 $
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})
$，并且在添加 $x_{i+1},\ldots,x_n$ 时出现的 $\aideal$ 的每个零点都对应于这样的一个因子。还必须说明，这已经\emph{穷尽了 $H^{(i)}(z,x)$ 的分解}，也就是说，不能从 $H^{(i)}$ 分出一个不能分解为 $z$ \emph{和} $v$ 中线性因子的因子 $H^{(i)}_1$。若可以分出，则由于假定它在 $v$ 中本原，$H^{(i)}_1$ 至少会含有一个线性因子 $z_i-\bar{\bar z}_i$，其中 $\bar{\bar z}_i$ 属于 $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$ 的一个代数扩域。若 $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ 是 $\aideal$ 的相应零点，则它必须同添加 $x_{i+1}\ldots x_n$ 时出现的 $\aideal$ 的\emph{有限}多个零点之一相同，因而必须与 $v$ 无关。因此 $\bar{\bar z}_i$ 必然线性地含有 $v$，而不是代数地或有理非线性地含有；与假设相反，还可以从 $H^{(i)}_1$ 分出另一个 $z$ \emph{和} $v$ 中的线性因子 $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})$。于是显式分解为：\[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\] \NFolio{22}{77}由于 $H^{(i)}$ 的次数和各个指数 $\alpha_\lambda$ 必须同 $D^{(i)}(x)$ 的相应次数和指数一致------因为 $H^{(i)}$ 由 $D^{(i)}$ 通过特殊化 $u_{\mu\nu}=w_{\mu\nu}$ 得到，而 $D^{(i)}$ 由 $H^{(i)}$ 通过特殊化 $v=0$ 得到------这个分解还说明，由于不定元 $u_{\mu\nu}$ 已添加到 $\mathsf{P}$，在从 $\aideal$ 出发的消去中，$D^{(i)}$ 的每个零点 $\bar x_i$ 也分别对应于 $\aideal_{i-1}\ldots\aideal_1$ 中的一个\emph{线性}最大公因子，或这种公因子的一个幂；因而每次只得到 $\aideal$ 的\emph{一个}关联零点系 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$\srcfn{18)}{应指出，这里给出的逐次消去不同于 Kronecker 的方法，它只依赖于给定的理想 $\aideal$，而与任何理想基无关；特别地，这一点也适用于出现的指数 $\alpha_\lambda$。按 Hentzelt 的说法，若要用这种方法完整执行消去，就需要在商 $\aideal_i/D^{(i)}$ 上继续这个过程；考虑到下一节，这一步可以省略。（E. N.）}。

\section*{§\,7. 结式型与消去理论}

为了建立结式型与消去理论之间的联系，把 §\,6 给出的逐次消去专门应用于\emph{理想除以第 $i-1$ 级基本理想所得的商} $\aideal=\mideal/\gideal_{i-1}$。首先必须证明这个商是变换理想。现在 $\mideal$ 是变换理想，因此由 §\,3 的定理 VI，$\gideal_{i-1}$ 也是变换理想。由 \[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\] 得到 \[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)});
 \quad\hbox{因而也有}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\] 或者 \[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{因而}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal),
\] 这证明了 $H_\lambda(x)$ 可被 $\mideal/\gideal_{i-1}$ 整除，因而这个理想是变换理想，所以 §\,6 的消去方法可以应用。

另一方面，(30) 在考虑 (28) 后------见 §\,4--表明 $C^{(i)}(x)$ 可被 $\mideal/\gideal_{i-1}$ 整除；这里 $C^{(i)}(x)$ 表示 $\Mmod^*_{i-1}$ 中任意一个不恒等于零的 $\rho$ 次行列式。由于当 $i>1$ \NFolio{22}{78}时这个 $C^{(i)}$ 关于 $x_1$ 的次数为零，对应于理想 $\aideal=\aideal_1$ 的模 $\mathfrak A_1$ 含有多项式 $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$，因而 $(C^{(i)})^{k_1}$ 可被 $\aideal_2$ 整除；同样，$(C^{(i)})^{k_1k_2}$ 可被 $\aideal_3$ 整除，最后 $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ 可被 $\aideal_i$ 整除。因此 $\aideal_1,\ldots,\aideal_i$ 都\emph{不同于零理想}，$i=1$ 时也如此。现在令 $D^{(i)}(x)$ 为 $\aideal_i$ 中所有多项式的最大公因子；只有当 $\aideal_{i+1}$ 是零理想时，它才具有次数 $p_i>0$。由 $D^{(i)}(x)$ 的定义，并考虑 $\aideal_i$ 可被 $\aideal$ 整除，得到 \[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0;
\] 于是 $d^{(i+1)}D^{(i)}$ 是一个不含 $x_1\ldots x_{i-1}$ 的多项式，并属于 $\mideal/\gideal_{i-1}$。但 $E^{(i)}(x)$ 按定义（定理 II 与 §\,4）是 $\Mmod_{i-1}$ 或 $\Mmod^*_{i-1}$ 的最高初等因子，也就是所有属于 $\mideal/\gideal_{i-1}$ 且不含 $x_1\ldots x_{i-1}$ 的多项式在多项式意义下的最大公因子。因此有 $d^{(i+1)}D^{(i)}$，又因 $E^{(i)}(x)$ 关于 $x_i$ 正则，$D^{(i)}(x)$ 也\emph{可被} $E^{(i)}(x)$ \emph{整除}。

如果变换 (12) 从一开始就同 (35) 复合，也就是说，如果不定元 $u_{\mu\nu}$ 被 $w_{\mu\nu}$ 替代，同一论证仍可进行；这给出 $H^{(i)}(z,x)$ 可被相应的 $\bar E^{(i)}(z,x)$ 整除。正如 $D^{(i)}(x)$ 与 $H^{(i)}(z,x)$ 通过特殊化彼此转化一样，$E^{(i)}(x)$ 与 $\bar E^{(i)}(z,x)$、以及 $R^{(i)}(x)$ 与 $\bar R^{(i)}(z,x)$ 也通过特殊化彼此转化，所以分解为线性因子时的重数也必须彼此一致。再考虑到 $E^{(i)}(x)$ 的某个幂可被 $R^{(i)}(x)$ 整除，得到如下总结。

\medskip
\noindent\textbf{定理 XIII。} \emph{若 $R^{(i)}(x)$ 在 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 的一个代数扩域中分解为线性因子 $x_i-\bar x_i$，则 $\bar x_i$ 可以且只能以一种方式补全为一个关联值系 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$，它是 $\mideal/\gideal_{i-1}$ 的零点，因而也是 $\mideal$ 的零点。由 $R^{(i)}$ 的线性因子以这种方式得到的 $\mideal$ 的有限多个零点------在添加 $x_{i+1}\ldots x_n$ 后为有限多个------由显式分解} \begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation} \emph{汇集起来。由于 $\bar R^{(i)}(z,x)$ 关于 $z_i$ 正则，若把添加到 $\mathsf{P}(u)$ 的 $x_{i+1}\ldots x_n$ 替换为来自 $\mathsf{P}(u)$ 或来自其导出的代数闭域的任意特殊值系 $\bar x_{i+1}\ldots\bar x_n$，这个分解仍保持不变。}

这样同时也完成了\emph{按照结式型的各个因子对} $\mideal$ \emph{的零点所作的分离}；添加到 $\mathsf{P}(u)$ 的不定元 $x$ 的个数也称为相应代数簇的\emph{维数}。

若在 $\bar R^{(i)}(z,x)$ 或相应的 $R^{(i)}(x)$ \NFolio{22}{79}的分解中，把在 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 上共轭的因子合并------这些因子在一般的 $\mathsf{P}$ 下可能全同或部分相同------就得到 $R^{(i)}(x)$ 分解为在 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 上不可约的多项式幂：\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\] 由定理 X，这个分解对应于一个表示 $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$，使得 $S^{(i)}_\mu(x)^{\beta_\mu}$ 等于 $\gideal_{i-1}$ 关于理想 $\fraks_\mu$ 的范数，或者说等于模 $\Gmod_{i-1}$ 关于与 $\fraks_\mu$ 相应的模的范数。这也阐明了\emph{指数} $\beta_\mu$ \emph{的意义}：特别地，若 $\gamma_\mu$ 是 $S^{(i)}_\mu$ 的次数，则重数 $\beta_\mu\gamma_\mu$ 等于 \emph{$\gideal_{i-1}$ 模 $\fraks_\mu$ 的、关于 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 线性无关的剩余类个数}。

最后简要考虑 $\mathsf{P}$ 具有特征零的特殊情形。若把 $u_{\mu\nu}$ 特殊化为 $\mathsf{P}$ 中的量 $\bar u_{\mu\nu}$，并且使 $n$ 个行列式 $C^{(i)}(x)$ $(i=1,2,\ldots,n)$ 仍关于 $x_i$ 正则\srcfn{19)}{Hentzelt 从一开始就假定了对 $u_{\mu\nu}$ 的这种特殊化，因此必须调用复杂得多的考虑来证明 $H^{(i)}(z,x)$ 与 $\bar R^{(i)}(z,x)$ 可以分解为 $z$ \emph{与} $v$ 中的线性因子。那里出现的指数不一定必须同上面的指数一致。（E. N.）}，则 $R^{(i)}$ 的正则性也保持。在这种特殊化下，$R^{(i)}$ 以及 $\bar R^{(i)}(z,x)$ 都成为 $\Mmod^*_{i-1}$ 中所有 $\rho$ 行行列式的一个公因子，虽然未必是最大公因子。但总可以选择特殊化，使后一个性质也保持。因为如模基的存在所表明的，$\bar R^{(i)}(z,x)$ 也可以刻画为 $\Mmod^*_{i-1}$ 中有限多个 $\rho$ 行行列式的最大公因子。这样特殊化后的 $\bar R^{(i)}(z,x)$ 的分解，只需在 (36) 中把 $u_{\mu\nu}$ 替换为 $\bar u_{\mu\nu}$ 即可得到，所以整个消去理论都保持不变。

\begin{center}
（1922 年 3 月 17 日收到。）
\end{center}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}
\providecommand{\dd}{\mathrm d}
\providecommand{\D}{\Delta}
\providecommand{\Om}{\Omega}
\providecommand{\dx}{\dd x}
\providecommand{\dy}{\dd y}

\PaperStart{23}{1923}{代数不变量与微分不变量}\Example{11}\NFolio{23}{177}
\setcounter{footnote}{0}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923)，第 177--184 页
\end{center}

\begin{center}
{\Large\bfseries 代数不变量与微分不变量}\par
\vspace{0.45em}
据 1922 年 9 月 18 日在莱比锡所作演讲写成的报告。\par
\vspace{1.0em}
埃米·诺特（哥廷根）
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

如果要我报告代数不变量与微分不变量的发展，那么在两个领域中，我都愿意把讨论限制在 Hilbert 所说的、接在朴素时期和形式时期之后的批判时期。对于代数不变量，这一批判时期以 Hilbert 本人的名字为标志；对于微分不变量，则以 Riemann 的名字为标志；或者从内容上说：对于代数不变量，它以代数的算术方法为标志，这些方法本质上正是围绕这些问题发展起来，并且在这里显示了它们的全部锋芒；对于微分不变量，它以形式变分法的方法为标志。因此，我愿意报告这些算术方法及其超出本特殊主题的意义；而在第二部分，我可以只限于说明微分不变量如何归属于代数不变量，这种归属正是在变分法方法的基础上完成的。

\textbf{1.} 众所周知，\emph{代数不变量}以 $x_1,\ldots,x_n$ 中的\emph{一般线性群}为基础：\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{或简写为：}\qquad x=S(x'),} 其中 $s_{ik}$ 表示不定元，所以 $\D=|s_{ik}|$ 非零。现在若 $f(a,x)$、$g(b,x),\ldots$ 是 $x$ 中的型，次数分别为 $\alpha,\beta,\ldots$，并以不定元 $a,b,\ldots$ 为系数，则通过 (1) 得到对 $a,b,\ldots$ 的\emph{诱导变换}；因为由 \[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\] 可推出 $a',b',\ldots$ 成为 $a,b,\ldots$ 的线性齐次函数，其系数关于 $s_{ik}$ 的次数分别为 $\alpha,\beta,\ldots$：\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .} 现在所谓\emph{不变量}，是指相对于变换 (1) 与 (2) 的不变量；也就是说，它是不定元 $a,b,\ldots,x,y,\ldots$ 的整有理函数------其中也有 \NFolio{23}{178}$y=S(y')$------在施行变换时只差一个因子，即代换行列式的某个幂，而再现自身：\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).} $I$ 的系数可以假定为有理数，甚至可以假定为有理整数；因为系数在任意数域 $P$ 中的每个不变量，都可以用 $P$ 中系数线性表示为有限多个这样的特殊不变量。同样，假定 $I$ 在每一组变量中分别齐次也不是限制；因为每个不变量也可以表示为有限多个这种特殊不变量的和。

还应指出，反过来，(1) 与 (2) 又由要求 (3) 所决定。正如 Ostrowski 和 Schur 最近指出的那样，\footnote{A. Ostrowski 和 I. Schur, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922)，以及 Ostrowski 尚未发表的相关工作。} 诱导变换也可以刻画为所有在每一组变量中分别作线性变换的全体；除去某些可明确列出的例外，这些变换允许任意一个不含 $x,y,\ldots$ 的不变量 $I$。

两个不变量的乘积仍是不变量；但它们的和是不变量，当且仅当权------即 (3) 中的指数 $\varrho$------相同。不过，如果只限于行列式为一的变换，则任意和仍是不变量，并且穷尽了关于这个受限群的所有不变量。因此得到一个整环，而且是一个\emph{齐次整环}；也就是说，在这个整环中，一个多项式属于该环，就蕴含它的各个齐次分量也分别属于该环------在这里这又正好回到按 (3) 在每一组变量中分别齐次的不变量。

这里出现了不变量理论以及一般算术代数发展所围绕的基本问题：\emph{这个整环是否是有限的，也就是说，它是否有一个有限整性基 $I_1,\ldots,I_k$，使每个不变量都能通过 $I_1,\ldots,I_k$ 整有理地表示，$I=G(I_1,\ldots,I_k)$？} Hilbert 对这个问题的解答------Gordan 对二元情形的证明由于其难以综览的符号计算不能推广，而 Mertens--Hilbert \NFolio{23}{179}的证明由于使用二元型分解为线性型也不能推广------建立在把整性基问题化归为理想基问题之上。这里我愿意简要勾勒其思路，强调其中的算术基本思想，然后再讨论三个相连的问题圈：用有限步骤实际构造这个基；子群情形的有限性问题；以及考虑整系数性时的有限性问题。

\textbf{2.} 我先回忆（有限）代数数域中\emph{理想的定义}。域中的一个数系 $\ma$ 称为理想，如果
\PXXIIIitem{1}{$\ma$ 属于该域全体整数的领域 $\mo$，}
\PXXIIIitem{2}{随 $\alpha$ 与 $\beta$ 一起，差 $\alpha-\beta$ 也属于 $\ma$，}
\PXXIIIitem{3}{随 $\alpha$ 一起，$\lambda\alpha$ 也属于 $\ma$，其中 $\lambda$ 是 $\mo$ 的任意元素。}
而且，众所周知，每个理想都有一个\emph{理想基}：$\ma=(\alpha_1,\ldots,\alpha_k)$；也就是说，存在 $\ma$ 中有限多个元素 $\alpha_1,\ldots,\alpha_k$，使得借助 2. 和 3.，$\ma$ 可由 $\alpha_1,\ldots,\alpha_k$ 导出；于是 $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ 穷尽 $\ma$ 的全部元素。\footnote{$k$ 可以减为二这一点，对下文无关紧要。}

这个理想定义只依赖于 $\mo$ 构成一个整环这一事实；因此，当把 $\mo$ 换为任意整环时，理想的概念以及理想基的概念都逐字保持不变。

Hilbert 的有限性证明现在分解为三个定理：
\PXXIIIitem{1}{在 $n$ 个不定元的、系数取自一个有理性领域的全体多项式的领域中，每个理想都满足理想基定理------因而任意系统 $\mS$ 也满足。}
\PXXIIIitem{2}{一个由多项式组成的齐次整环 $\mJ$ 是有限的，当且仅当理想基定理在 $\mJ$ 中成立。}
\PXXIIIitem{3}{对于不变量领域 $\mJ$，理想基定理以下述加强形式成立：每个相对于全体多项式的领域形成的理想基，同时也是 $\mJ$ 中的理想基；因此除}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{总有}\qquad
 I=i_1I_1+\cdots+i_kI_k
\] 其中 $A$ 表示 $a,b,\ldots,x,y,\ldots$ 中的多项式，而 $i$ 表示不变量。

1. \NFolio{23}{180}的证明在原则上依靠同代数数域中相同的论证；在两种情形中，理想基的存在都直接来自一个关于线性型模的一般定理。\footnote{参见我关于代数函数算术理论的比较报告。Jahresber. 28 (1920), 第 187 页及注 2), 第 188 页.} 由 1. 直接推出每个由多项式组成的有限整环的理想基的存在；对于齐次领域，反过来也成立，这一点容易看出。只有在 3. 中才使用了不变量的特殊性质；也就是说，在 Hilbert 那里，3. 来自一个关于 $\Omega$ 过程的熟知定理；而最近 E. Fischer 已经说明，3. 可以------以其他一般定理为基础------仅由一般线性群的性质推出，即它随每个变换也含有与之逆步的变换，或含有后者的共轭复变换。\footnote{E. Fischer, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915，以及 Leipzig 讲演。}

\textbf{3.} \emph{基的实际构造}依靠引用\emph{函数域}理论，对有限性概念作进一步的算术改写。以下命题成立：
\PXXIIIitem{4}{一个由多项式组成的整环 $\mJ$ 是有限的，当且仅当 $\mJ$ 中含有一个有限的子领域 $\mJ'$，使 $\mJ$ 代数整地依赖于 $\mJ'$；此时 $\mJ'$ 的每个整性基，都可由这些代数整的量的一个基本系补充为 $\mJ$ 的一个基。\footnote{Hilbert 证明（Über die vollen Invariantensysteme, Math. Annalen 42 (1893), §\,1 和 2），这些事实可由所假定的有限性推出；反过来，由代数整的依赖性推出有限性，则来自有理基的存在（E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), §\,12）。}}
特别地，像不变量的情形那样，若处理的是齐次领域 $\mJ$，并且理想基定理在加强形式 3. 下成立，那么这样的领域 $\mJ'$ 可以由任何这样的、总是存在的有限多个多项式 $I_1,\ldots,I_s$ 作为整性基导出，只要由它们的消失推出 $\mJ$ 中所有多项式的消失。这个事实又建立在一个一般理想论定理上：
\PXXIIIitem{5}{对每个多项式理想 $\ma$，都存在一个有理整数 $r$，使得对每个在 $\ma$ 的所有零点上消失的理想 $\mb$，$\mb^r$ 可被 $\ma$ 整除。}

在不变量情形中，可以确定 $I_1,\ldots,I_s$ 的\emph{次数上界}，因而也可以确定它们的个数 $s$ \NFolio{23}{181}的上界；这个上界只依赖于所考察的基本型的次数。在这一点上，又使用了不变量的特殊性质；相关定理说，一个作了数值特殊化的基本型系统有一个非零不变量，当且仅当 $\D=|s_{ik}|$ 在变换后的系数上整。

从这个上界出发，K. Hentzelt\footnote{我将很快从其遗稿中发表这项工作。} 又确定了\emph{整性基中不变量次数的上界}，这个上界同样只依赖于基本型的次数。他做到这一点，是通过给出 5. 中\emph{指数} $r$ 的一个\emph{上界}；这个上界只依赖于 $\ma$ 的一个理想基中多项式的个数和最高次数，与这些多项式的系数无关，并且可由给定的数在有限步内计算出来。原则上，所提出的问题由此完全解决；诚然，给出的界相当高。例如，对于一个三元二次型，判别式------也就是一个三次不变量------已经构成所有不含 $x$ 的不变量的基，但按 Hilbert 和 Hentzelt 的估计，人们会得到高达数百万的界。

\textbf{4.} 在一般线性群的\emph{子群}的不变量有限性问题上，到目前为止只得到了一些部分结果。方法几乎完全建立在按照 Study 为正交群采用的办法，把子群的不变量化归为一般线性群的联合不变量。Weitzenböck 对运动不变量和仿射不变量、Deruyts 对半不变量和切变不变量都实行了这种化归；\footnote{文献参见 Weitzenböck 关于不变量理论的百科全书条目，III E 1。} 这个方法的适用范围仍未决定。2. 末尾提到的 Fischer 的意见同样解决了一系列子群的有限性问题；特别地，它由此给出了正交群情形的最简单证明。但半不变量的例子表明------正如 Fischer 最近指出的那样\footnote{Leipzig 讲演以及 Math. Zeitschrift。}------对于子群，尽管有限性成立，理想基定理的加强形式 3. 不一定成立。

按域论解释，这里出现的有限性问题导向 Hilbert \NFolio{23}{182}关于\emph{相对整函数}的问题；也就是说，问题是：由一个有理函数域中的全体多项式组成的这类整环是否总是有限的。沿这个方向，有一个初等可证的事实：对有限群的不变量可以直接给出一个特出的整性基------即 Galois 预解式的系数系统。\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} 不变量有限性定理是否能在\emph{整系数性}方面加强，在一般情形下也尚未解决。诚然，如 Hilbert 所示，理想基定理也适用于全体整系数多项式的领域；同样，2. 中理想基与整性基之间的联系仍然有效；\footnote{特别地，由这个联系可推出一般理想论的分解定理适用于所有有限整环，正如我在 Math. Ann. 83 (1921) 中所发展的一样。} 但对于------并非必要的------加强形式 3.，证明失效了。对于\emph{二元不变量}的情形，可以证明\emph{整系数有限性}；\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.} 这个证明是二元 Mertens--Hilbert 有限性证明在整系数性方面的加强；不过它除使用整系数理想基定理外，还使用二元型分解为线性型，因而不能推广到更多不定元。另一方面，在类似基础上，对\emph{有限群的不变量}也可得到\emph{整系数有限性}，作为上述证明的加强；不过这里得到的又只是存在性证明，而不是基的实际给出。\footnote{11) 中所引论文的 §\,4。} 在这里，恐怕也只有函数域理论与一般理想论的进一步发展才能达到目标。

\textbf{6.} 现在我转向\emph{微分不变量}，以及引言中提出的、把它们归约到代数不变量理论的问题。\par 众所周知，这里作为基础的群通过 $x_i=x_i(y)$ 定义如下：\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .} 为了转到 (4) 所诱导的变换，可以从任意函数 $f(x,d x)=g(y,d y)$ 出发；通过要求 $\delta f,\delta^2f,\ldots$ 相对于 (4) 不变，就得到 $f$ 关于 $x$ 与 $d x$ 的导数的变换。例如，若限于关于 $d x$ 齐次的型 \[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\] 则 $a'$ 关于 $a$ 线性，$\frac{\partial a'}{\partial y}$ 关于 $a$ \NFolio{23}{183}与 $\frac{\partial a}{\partial x}$ 线性，依此类推：\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right),\ldots} 问题就是相对于变换 (4) 与 (5) 的不变性。这里出现的所有量 $
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$ 都要看作不定元，所以每个单独变换的行列式当然非零。只有当形式上完成的理论应用于特殊函数时，才会出现限制到这些函数的问题：即要求变换在某个区域中保持唯一可逆，并且存在足够多的微分商；这正如代数情形中，在数值特殊化下必须假定行列式 $|s_{ik}|$ 非零一样。

在把所有出现的自变量都看作不定元的这种处理中，人们面对的是一个不能直接用通常代数方法处理的特殊线性群；在这个群中，$d x$ 的变换以及 $a'=A_0(a)$ 与 (1) 和诱导变换 (2) 一致。于是问题产生：是否可以相当一般地通过\emph{引入新的自变量}，把变换 (4) 和 (5) \emph{归约}为一般线性群 (1) 以及由它\emph{诱导的变换} (2)？

事实确是如此。高阶微分 $d^2x,\ d\delta x\ldots$ 要由属于 $f(x,d x)$ 的变分问题所产生的 Lagrange 导数取代，并由通过极化形成的进一步组合取代（Weyl 和 Schouten 意义下的联络）；所有这些量都同 $d x$ 同步，所以它们的变换由一般线性群 (1) 给出。另一方面，$\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$（或者更一般地，假定齐次的 $f$ 关于 $x$ 与 $d x$ 的导数）要由某些型的系数取代；这些型来自“高阶变分的正规形”，其中已经按上述方式消去了 $d^2x,\ d\delta x\ldots$，以及它们的“协变导数” \[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\] 而由于 $[\Omega_i^{(k)}]$ 是关于 (4) 与 (5) 的不变量，并且只依赖于 $d x$ 与 $\delta x$，这些系数满足代数诱导的变换 (\NFolio{23}{184}2)。\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten 1918.} 通过这个\emph{约化定理}，微分不变量理论被置于代数不变量理论之下。

当 $f(x,d x)$ 是关于 $d x$ 的 $\alpha$ 次齐次型时，$[\Omega_i]$ 的序列在 $[\Omega_\alpha]$ 处终止。对于二次型，$[\Omega_2]$ 与 Riemann 的曲率形式相同；这里指出的构造过程，正是 Riemann 在拉丁文获奖论文中给出的过程，而 Lipschitz 独立地、从 Riemann 的任教资格讲演出发，也发展了这个过程。\footnote{也可参见我在 7) 中提到的 Weitzenböck 百科全书条目第二部分第 28 号中关于 Riemann 与 Lipschitz 的叙述。}Christoffel 与 Ricci 已经对二次微分形式通过计算完成了约化定理的证明；这个证明依赖于引入“Riemann 正规坐标”，它把从一点发出的极值曲线变成直线。由于这样一来，$x$ 的任意变换对应于正规坐标的一个线性变换，这些坐标就实现了向一般线性群的过渡。

现在的问题是：如果按照 Weyl 和 Schouten，定义这个群时不以变分问题为基础，而只以一个\emph{联络}为基础，这样的约化定理是否仍然存在？也就是说，对应于 Lagrange 导数，设立表达式 $\psi_i(d\delta x,d x,\delta x)$，通过它们消去高阶微分，并且类比二次微分形式再加上一个本身并不必要的限制，即 $\psi_i$ 关于 $d x$ 应当是线性的（对任意齐次的 $f(x,d x)$，极化后的 Lagrange 导数关于 $d x$ 只是一阶齐次的）。通过要求 $\psi$ 同 $d x$ 同步，其系数的变换被诱导出来，因而群也像 (5) 中那样被确定。对于最低阶的不变量，Weitzenböck 已经在 Weyl 情形下通过计算确认了约化定理；一般构造仍然缺失。\footnote{参见：Weyl, Raum, Zeit, Materie; Schouten, Math. Zeitschr. 13 (1922); Weitzenböck, Sitzungsber. d. Wiener Akademie, 1920 和 1921。}

\begin{center}
（1922 年 10 月 26 日收到。）
\end{center}
\endgroup

\PaperStart{24}{1923}{消去理论与一般理想论}\NFolio{24}{229}
\setcounter{footnote}{0}

\relax
\begin{center}
Math. Ann. 90 (1923)，第 229--261 页\\[0.9em]
{\Large\bfseries 消去理论与一般理想论}\\[1.0em]
作者\\[0.45em]
埃米·诺特（哥廷根）\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

以下所讨论的是把消去理论------即我赋予 Hentzelt 的表述\footnote{Kurt Hentzelt, Zur Theorie der Polynomideale und Resultanten. 由 E. Noether 改写。Math. Ann. 88 (1922), 第 53--79 页；引用作 H.-N.。} 的那种算术形式，并且可以称为多项式领域中的理想论的形式------纳入一般理想论\footnote{E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 第 24--66 页；引用作“理想论”。} 之中；同时，也要为涉及零点的部分重新奠基。两个理论的基本概念，以及域论的基本概念\footnote{E. Steinitz, Algebraische Theorie der Körper, J. f. M. 137 (1910), 第 167--309 页；引用作 Steinitz。}，都在 §\,1 中简要汇集，因此这里可以引用它们。

\protect\Example{81}这种纳入和重新奠基围绕四个问题展开：维数概念的算术表述；零点理论；范数与初等因子的分解定理同一般理想论中的分解定理之间的联系；用范数和初等因子型刻画素理想与准素理想。

\emph{维数概念}的算术表述（§\,4）由素理想链给出；这就是“曲面上有曲线，曲线上有点”这一事实的算术等价物。这个算术表述将被证明同消去理论中的参数定义一致；它只需作轻微修改便可转移到任意环领域上，并且同若干其他问题的转移一起，在那里给出对理想结构的精确理解；这一点我将在别处说明。

在 H.-N. \NFolio{24}{230}中，\emph{零点}问题照常是直接针对给定理想处理的，也就是回到逐次消去；这样仍不能完全避免检验性的特征。与此相对的是对于一个变量的多项式一贯采用的道路：把给定多项式表示为素函数幂（准素函数）的乘积，并且对每一个素函数分别构造零点域，使它同剩余类域同构。素函数的次数给出该域的次数；而与素函数有相同零点的准素函数的次数，则给出模该准素函数的剩余类环的次数。若对每一个素函数再转到 Galois 域，便得到线性因子的分解；这样，对原给定多项式来说，零点、分解为线性因子以及重数的问题都得到解决。这里完全相应地（§\,3），把模素理想的剩余类系通过形成商扩张为剩余类域，并构造同它同构的零点域。这个零点域含有一个由添加不定元------例如 $x_{i+1},\ldots,x_n$--生成的子域；范数的次数给出相对于这个子域的次数；同时，通过转到 Galois 域，得到初等因子型、因而也得到范数分解为线性因子。对于相应的准素理想，零点则相同；分解也一并给出，因为范数成为素理想的初等因子型的一个幂（§\,2）；范数的次数给出模该准素理想的剩余类环相对于由不定元给出的子域的次数。

这样，任意理想的零点问题就化归为\emph{范数与初等因子的分解定理同一般理想论的分解定理之间的联系}（§\,5）。一个理想的零点由它各个相伴素理想的零点组成；与此相应，范数分解为最大的准素因子，而这些因子等于各个相伴素理想的初等因子型的幂；\footnote{这种消去理论同一般理想论之间的平行，在 Kronecker 的消去理论中并不成立；比较 H.-N., 注 4)。} 由此一般地完成了范数分解为线性因子。在 H.-N. 中，重数则通过基本理想及其分量来解释：范数的一个最大准素因子的次数，被等同于------在添加 $x_{i+1},\ldots,x_n$ 之后--$(i-1)$ 级基本理想模 $i$ 级基本理想某一分量的线性无关剩余类的个数。随后证明，$(i-1)$ \NFolio{24}{231}级基本理想同由所有维数高于 $(n-i)$ 的素理想唯一确定的分解的孤立分量相同；而 $i$ 级基本理想的一个分量，同由对应于范数因子的那个素理想以及所有较高维数的素理想所确定的孤立分量相同。相应范数因子的次数------在添加 $x_{i+1},\ldots,x_n$ 之后------等于该分量的剩余类中只由 $(i-1)$ 级基本理想的类构成的那个子环的次数。

\emph{素理想和真准素理想的刻画}（§\,6）作为考察剩余类域的直接结果而得到。若原来的系数领域是完美域，则素理想对应于作为范数和初等因子型的素函数，真准素理想对应于真准素函数，反之亦然。若系数领域是非完美域，则只能给出必要条件或充分条件；例子表明，一个素理想的范数可以成为真准素函数，而一个真准素理想的初等因子型可以成为素函数。更确切地说，这里在特征为 $p$ 时，素理想的范数是其初等因子型的 $p^g$ 次幂（$g\geqq0$）；而对于初等因子型为素函数的真准素理想，范数可以是任意次幂，这一点也有例子说明。最后还考察\emph{绝对素理想}（§\,7），即当系数领域扩张到代数闭域时仍保持为素理想的那些理想。对于系数属于（有限）代数数域的绝对素理想，这一刻画导致 A. Ostrowski 首先为绝对素函数陈述的定理的转移：模数域的每个素理想时，素理想性质仍保持，至多有有限多个例外。

还要指出，最后一个问题同代数数域中理想论的类比。这样的理想的初等因子型应看作可被该理想整除的最小有理整数（注 $^{10)}$），所以对于素理想总是成为素数；反过来，只要其范数为素数，理想便成为素理想；证明也完全平行。因此，上述例子说明，在非完美域上会出现高于一次的素理想和分歧理想的类似物；而在完美域上，只有一次素理想而没有分歧理想。

\subsection*{§\,1. 消去理论、一般理想论与域论的基本概念}

1. \emph{领域。} 令 $\bar{\mathfrak{J}}$ \NFolio{24}{232}表示所有以抽象定义的域 $\mathsf{P}$ 中元素为系数、关于 $y_1,\ldots,y_n$ 的多项式的整环。令 $y$ 经受一个以不定元 $u_{\mu\nu}$ 为系数的变换：\footnote{考虑到 §\,3 及其后各处，这个变换比 H.-N. 中的稍一般；因此那里的所有结果就更加保持成立。} \srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n} 其逆为 \srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,} 把 $u_{\mu\nu}$ 或 $t_{\mu\nu}$（二者可以彼此用有理式表示，故这两种添加等价）添加到 $\mathsf{P}$ 上，从而得到系数领域 $\mathsf{P}(u)=\mathsf{P}(t)$；令 $\mathfrak{J}$ 表示关于 $x_1,\ldots,x_n$、以 $\mathsf{P}(u)$ 中元素为系数的全体多项式所成的整环。消去理论以 $\mathfrak{J}$ 和 $\bar{\mathfrak{J}}$ 这两个领域为基础；所考察的是 $\mathfrak{J}$ 中的理想 $\fraka,\frakb,\ldots$ 以及 $\bar{\mathfrak{J}}$ 中的理想 $\bar{\fraka},\bar{\frakb},\ldots$。任意环中的理想在这里按通常方式定义：它除 $\alpha$ 和 $\beta$ 外也含有 $\alpha-\beta$，除 $\alpha$ 外也含有 $\lambda\alpha$，其中 $\lambda$ 是任意环元素；$\frako$ 总表示由所有元素组成的单位理想。

2. \emph{变换理想。} 若 $\mathfrak{J}$ 中的理想 $\frakm$ 是由 $\bar{\mathfrak{J}}$ 中的一个理想 $\barfrakm$ 在添加 $u_{\mu\nu}$ 或 $t_{\mu\nu}$ 时通过 (1) 得到的，则称它为变换的。因此，当 $\bar f(y)$ 或 $\bar g(y)$ 遍历 $\barfrakm$ 中的所有多项式时，$\frakm$ 由下列所有线性组合组成：\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\] 或者说，由下列所有线性组合组成：\[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\] 特别地，所有 $f_\lambda(x)=\bar f_\lambda(y)$ 都在其中；或者等价地，所有 $g_\lambda(x)=\bar g_\lambda(y)$ 都在其中。由于 $f(x)$ 或 $g(x)$ 只确定到 $\mathsf{P}(u)=\mathsf{P}(t)$ 中的量，不失一般性，可将 $U_\lambda,T_\lambda$ 分别取为 $u$ 和 $t$ 的幂乘积。把 $U,T$ 换成任意其他幂乘积时，$f(x),g(x)$ 仍变为 $\frakm$ 中的多项式，特别是在置换 (1) 的列或相应地置换 (1') 的行时也是如此；因此，$\frakm$ 每含有一个多项式，也就含有由该多项式经置换 $x$ 得到的所有多项式，只要在依赖于 $u$ 或 $t$ \NFolio{24}{233}的系数中作相应的置换。以下出现的所有理想，除非明确说明相反，都应视为变换理想。非变换理想通过把 (1) 同 $x_i=v_{i1}z_1+\cdots+v_{in}z_n$ 复合，变成以 $\mathsf{P}(u,v)$ 为系数的 $z$ 的多项式领域中的变换理想；而对于变换理想，这个复合只相当于把 $u_{\mu\nu}$ 替换为 $u,v$ 的双线性组合。

3. \emph{记号。} 以下始终把 $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ 理解为 $\mathfrak{J}$ 中不含 $x_1,\ldots,x_{i-1}$ 的多项式。

4. \emph{基本理想。} 对每个理想 $\frakm$ 指派 $n$ 个基本理想 $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$，规定如下：$(i-1)$ 级基本理想 $\frakg_{i-1}$ 含有且只含有那些多项式 $G(x)$，对它们存在一个多项式 $b^{(i)}\ne 0$--一般随 $G(x)$ 而变------使得 $b^{(i)}G(x)\equiv0(\frakm)$。由理想基的存在还推出，至少存在一个对所有 $G(x)$ 固定的 $B^{(i)}$，使 {\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 \tag{2}
\end{equation}} 变换理想的基本理想本身也成为变换理想（H.-N., 定理 VI）。$i$ 级基本理想 $\frakg_i$ 也可定义为这样的理想：在把 $x_{i+1},\ldots,x_n$ 添加到 $\mathsf{P}(u)$ 上时，$\frakm$ 变入其中；这里可限制于在 $x_{i+1},\ldots,x_n$ 中为整的多项式，这时并不失一般性。$\frakg_0$ 总等于单位理想 $\frako$。

5. \emph{理想的模表示、初等因子和个别范数。} 如果把每个多项式 $f(x)$ 看作以 $x_1,\ldots,x_{i-1}$ 的幂乘积 $\xi$ 为变元、以多项式 $a^{(i)}$ 为系数的线性型，那么理想 $\frakm$ 就转化为关于 $a^{(i)}$ 的领域的、由线性型构成的模 $\frakM_{i-1}$；也就是说，$\frakM_{i-1}$ 若含有两个线性型，便也含有它们的差；若含有线性型 $l(\xi)$，便也含有 $a^{(i)}l(\xi)$，其中 $a^{(i)}$ 任意。这样的模 $\frakM$ 的基本模，是使 $b^{(i)}g(\xi)\equiv0(\frakM)$、$b^{(i)}\ne0$ 成立的线性型 $g(\xi)$ 的全体；因此，基本理想 $\frakg_{i-1}$ 在模表示下转化为 $\frakM_{i-1}$ 的基本模 $\frakG_{i-1}$。$\frakM_{i-1}$ 与 $\frakG_{i-1}$ 依赖于无穷多个不定元 $\xi$，但每一个单独线性型中只出现有限多个这样的不定元。$\frakM_{i-1}$ 具有如下特征性质：把 $x_{i+1},\ldots,x_n$ 添加到 $\mathsf{P}(u)$ 后，它只有\emph{有限多个不同于单位的初等因子}；也就是说，在这种添加下，$\frakG_{i-1}$ 与 $\frakM_{i-1}$ 有如下基表示------其中 $\zeta$ 表示新的不定元，它们同 $\xi$ 通过在 $x_i$ 中为整的可逆线性变换相联系，并且在 $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}的每个式子中都只出现有限多个这样的不定元-- {\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}} 其中每个 $E_\mu^{(i)}$ 整除前一个（H.-N. (24) 与 (28)）。

\emph{最高初等因子} $E^{(i)}$ 也定义为 (2) 中出现的所有 $B^{(i)}$ 的最大公因子------在多项式意义下；它可假定在 $x_{i+1},\ldots,x_n$ 中为整且本原，于是它关于 $x_i$ 正则，即若它关于 $x$ 的次数为 $\lambda$，则 $E^{(i)}$ 含有非零系数的项 $x_i^\lambda$。

(3) 中出现的所有初等因子的乘积 $R^{(i)}$ 称为 $\frakG_{i-1}$ 相对于 $\frakM_{i-1}$ 的范数，也称为理想 $\frakm$ 的\emph{个别范数}；用符号表示，并考虑到当把 $x_{i+1},\ldots,x_n$ 添加时 $\frakm$ 变入 $\frakg_i$，有 \begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*} 如 (3) 所示，在添加 $x_{i+1},\ldots,x_n$ 后，$R^{(i)}$ 等于从 $\frakG_{i-1}$ 到 $\frakM_{i-1}$ 的过渡代换的行列式，而 $R^{(i)}$ 的次数给出 $\frakG_{i-1}$ 模 $\frakM_{i-1}$、因而 $\frakg_{i-1}$ 模 $\frakg_i$ 中相对于 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 线性无关的剩余类个数；$R^{(i)}$ 可假定在 $x_{i+1},\ldots,x_n$ 中为整且本原，于是关于 $x_i$ 正则。$R^{(i)}$ 可算作某个总是存在的秩为 $\varrho$ 的模 $\frakM^*_{i-1}$ 的所有 $\varrho$ 阶行列式的最大公因子------在多项式意义下；该模具有性质：剩余类系 $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ 同 $\frakG_{i-1}\mid\frakM_{i-1}$ 同构，其中 $\frakG^*_{i-1}$ 理解为 $\frakM^*_{i-1}$ 的基本模（H.-N., 定理 VII 和 §\,5）。

6. \emph{理想的初等因子型与范数（结式型）。} 所有最高初等因子的乘积 $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ 称为 $\frakm$ 的\emph{初等因子型}，所有个别范数的乘积 $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ 称为它的\emph{范数}（结式型）\footnote{在 H.-N. 中只使用结式型这一名称；范数这一名称对应于算术性质。}。初等因子型和范数都可被理想整除；范数可被初等因子型整除，而后者的某个幂可被范数整除。更一般地还有：{\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm)\quad\text{从而}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{（H.-N. 定理 VIII），} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}} 并且还成立：若 $\frakm$ 被 $\frakn$ 整除，且范数 $R_\frakm$ 与 $R_\frakn$ 相同，则\emph{理想 $\frakm$ 与 $\frakn$ 也相同}（H.-N., 定理 IX）。考虑到，对于 $\frakm$ 的一个因子，由 $R^{(1)},R^{(2)},\ldots$ 的相同推出基本理想 $\frakg_1,\frakg_2,\ldots$ 相同，并且总有 \NFolio{24}{235}$\frakg_0=\frako$，完全相应地得到：若 $\frakn$ 是 $\frakm$ 的\emph{真因子}，则 $\frakn$ 的第一个与 $\frakm$ 的相应个别范数不同的个别范数成为\emph{真因子}\footnote{另一方面，$R_\frakn$ 后面的因子可以成为 $R_\frakm$ 相应因子的倍数；例如当 $\frakm$ 是素理想而 $\frakn$ 不是单位理想时总是如此。}。\emph{若 $\frakm$ 含有一个多项式 $G^{(i)}\ne0$}，则按定义 $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ 都等于\emph{单位理想}；于是由第 5 点所述个别范数的性质，即决定线性无关剩余类的个数，可知 $R^{(1)},\ldots,R^{(i-1)}$ 都等于\emph{单位}；因而 $E^{(1)},\ldots,E^{(i-1)}$ 也都等于\emph{单位}。

7. \emph{个别范数和初等因子的分解；基本理想的分量。} 素函数是指相对于 $\mathsf{P}(u)$ 不可约的多项式；准素函数是素函数的幂。真准素函数是同时不是素函数的准素函数，也就是涉及高于一次的幂。把一个多项式分解为最大准素因子，是指每个因子都是准素函数，而任意两个因子的乘积不再是准素的分解。\footnote{素函数和准素函数的定义也可完全类比 11 来表述，只需把“理想”替换为“多项式”。最大准素因子是 12 中分解的最大准素分量的类似物。} 与个别范数 $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ 分解为最大准素因子 $Q_\lambda^{(i)}$ 相对应，可以将 $\frakg_i$ 表示为最小公倍数 $
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha]
$ 使得 $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$；此时 $\frakr_\lambda$ 以 $\frakg_{i-1}$ 为其 $(i-1)$ 级基本理想，并与其 $i$ 级基本理想相同；这些 $\frakr_\lambda$ 称为\emph{基本理想的分量}。$\frakr_\lambda$ 的最高初等因子等于 $Q_\lambda^{(i)}$ 与 $E^{(i)}$ 在多项式意义下的最大公因子，因而等于 $E^{(i)}$ 的一个最大准素因子。这些 $\frakr_\lambda$ 由其关于基本理想的上述行为以及“个别范数或最高初等因子应分别为 $R^{(i)}$ 或 $E^{(i)}$ 的一个最大准素因子”这一要求唯一确定（H.-N., 定理 X）。

8. \emph{维数概念。} 若 $R^{(i)}$ 是第一个不同于单位的个别范数------或按 6 等价地，若 $\frakg_i$ 是第一个不同于单位理想的基本理想------则给理想 $\frakm$ 指派最高维数 $n-i$；给单位理想 $\frako$ 指派维数 $-1$。若只有\emph{一个}不同于单位的个别范数 $R^{(i)}$，也就是说 \NFolio{24}{236}$\frakg_i=\frakg_{i+1}=\cdots=\frakm$，则最高维数也称为 $\frakm$ 的维数。若 $\frakm$ 含有一个多项式 $G^{(i)}\ne0$，则由 6 末尾的说明可知，它的最高维数至多为 $n-i$。若 $\frakm$ 的最高维数为 $n-i$，且 $\frakn$ 是一个因子，$\frakm$，则 $\frakn$ 的最高维数因而也至多为 $n-i$。

9. \emph{范数（结式型）与零点。} 理想 $\frakm$ 的零点，是指所有属于 $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ 的适当代数扩张域的 $x_1,\ldots,x_i$ 的值系（$i=1,2,\ldots,n$），使得------在把 $x_{i+1},\ldots,x_n$ 添加到系数领域后--$\frakm$ 中所有多项式都消失。在这种添加下，范数（结式型）的每个因子 $R^{(i)}$ 所对应的 $\frakm$ 的零点个数等于 $R^{(i)}$ 的次数；而 $R^{(i)}$ 用 $u_{\mu\nu}$ 与另外的不定元 $v$ 的双线性组合 $w_{\mu\nu}$ 表示时，可作如下显式分解：\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\}^{\lambda_\nu}, \notag
\end{equation} 其中 $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ 表示一组彼此配属的零点（H.-N. 定理 XIII；§\,3 将给出一个新的论证）。因此，在最高维数为 $n-i$ 的理想的零点中，存在依赖于 $(n-i)$ 个参数的零点，但不存在依赖更多参数的零点；这证明了第 8 点给出的维数概念同通常表述一致。

10. \emph{一般理想论的环领域。} 作为基础的领域是一个交换环，其中\emph{有限链定理}成立：每一条理想链 $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$，其中每个 $\fraka_\lambda$ 是前一个理想的真因子------因子按理想意义理解------都在有限步后终止。这个要求等价于另一要求，即每个理想都有理想基（理想论, 定理 I），因此特别在多项式领域中成立。在以下 11、12、13 中，都假定这个一般环领域。

11. \emph{素理想与准素理想。} 若由一个乘积可被 $\frakp$ 整除推出至少一个因子可被它整除，则理想 $\frakp$ 称为素理想；若由一个乘积可被 $\frakq$ 整除推出一个因子或每个因子的某个幂可被它整除，则 $\frakq$ 称为准素理想------或准素。用符号表示：\[
 \hbox{由}\quad \fraka\not\equiv0(\frakp),\quad \frakb\not\equiv0(\frakp)\quad\hbox{推出}\quad \fraka\frakb\not\equiv0(\frakp);
\] \[
 \hbox{由}\quad \fraka\not\equiv0(\frakq),\quad \frakb^\varkappa\not\equiv0(\frakq)\ \hbox{（对每个幂 }\varkappa\hbox{）}\quad\hbox{推出}\quad \fraka\frakb\not\equiv0(\frakq).
\] 对每个准素理想 $\frakq$，都有且仅有一个相伴素理想 $\frakp$，它是 $\frakq$ 的一个因子，且它的某个幂能被 $\frakq$ 整除，$\frakq\equiv0(\frakp)$；$\frakp^\rho\equiv0(\frakq)$；这里 $\frakp$ 由其某个幂能被 $\frakq$ 整除的全体环元素组成。由定义可见，每个素理想同时也是准素理想；真准素理想指那些同时不是素理想的准素理想，因此 $\rho>1$。

12. \emph{分解定理。} \NFolio{24}{237}把理想表示为最小公倍数 $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$；若没有任何 $\frakq$ 整除其余理想的最小公倍数------它的补--，则称该表示最短；若每个 $\frakq$ 都准素，但任意两个 $\frakq$ 的最小公倍数不准素，则称它是由最大准素分量给出的表示。每个理想都允许一个由\emph{有限多个最大准素分量}给出的最短表示；在两个不同的这种表示中，\emph{分量的个数}和\emph{相伴素理想}\emph{都相同}，且这些素理想两两\emph{不同}。这样唯一确定的素理想称为该理想的素理想，或相伴素理想（理想论, 定理 IX）。

13. \emph{分解的孤立分量。} 称理想 $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ 为 $\fraka$ 的分解的孤立分量，条件是 $\frakq_{i_\lambda}$ 在 $\fraka$ 的至少一个由最大准素分量给出的最短表示中出现，并且它们的相伴素理想无一整除 $\fraka$ 的其余素理想中的任何一个。分解的\emph{孤立分量}\emph{由其素理想唯一确定}；特别地，孤立的最大准素分量唯一确定（理想论, 定理 XIII）。

14. \emph{特征、完美域与非完美域、第一类扩张。} 若域 $\Omega$ 中由单位导出的素域是有理数域类型，则称 $\Omega$ 具有特征零；若这个素域是模素数 $p$ 的剩余类系类型，则称其具有特征 $p$。若系数取自 $\Omega$ 的每个素函数都在适当扩张域中分解为互异线性因子，则称域 $\Omega$ 为完美域；否则称为非完美域。每个特征零域都是完美的；特征 $p$ 的域完美当且仅当它与每个元素同含其 $p$ 次根。非完美域中的素函数是关于 $x^{p^f}$ 的 $r$ 次整函数，并在适当扩张域中分解为 $r$ 个互异线性因子的 $p^f$ 次幂；$f$ 称为指数。若素函数在适当扩张域中分解为互异线性因子，即指数 \NFolio{24}{238}$f$ 为零，则称其为第一类；若扩张中的每个元素都是第一类元素，即某个第一类素函数的零点，则称该扩张为第一类扩张。由添加一个第一类元素得到的每个扩张都是第一类；在完美域上只有第一类扩张（Steinitz, §§\,11, 13）。

15. \emph{有限扩张的约化次数与指数。} 若 $\mathfrak{L}$ 是非完美域 $\Omega$ 的有限扩张，则 $\mathfrak{L}$ 含有一个次数为 $r$ 的子域 $\mathfrak{L}_0$，它相对于 $\Omega$ 为第一类，并且由 $\mathfrak{L}$ 中所有且仅有的第一类元素组成。$\mathfrak{L}$ 中每个元素的 $p^f$ 次幂都属于 $\mathfrak{L}_0$，并且 $\mathfrak{L}$ 中存在恰好次数为 $rp^f$ 的元素。$r$ 称为约化次数，$f$ 称为该有限扩张的指数（Steinitz, §\,14, 1 和 §\,14, 5）。

\subsection*{§\,2. 素理想与准素理想的初等因子型和范数；素理想的因子}

从现在起，我们始终考察 §\,1, 1 中定义的多项式领域。首先要证明，对于素理想和准素理想，也可以限制于变换理想，即

\emph{引理 I.} \emph{$\bar{\mathfrak{J}}$ 中素理想 $\bar{\frakp}$ 的变换理想 $\frakp$ 成为素理想；$\bar{\mathfrak{J}}$ 中准素理想 $\bar{\frakq}$ 的变换理想 $\frakq$ 成为准素理想。换言之，在把 $u_{\mu\nu}$ 添加到 $\mathsf{P}$ 时，素理想或准素理想这一性质得以保持。}

事实上，设 $\fraka\not\equiv0(\frakp)$，$\frakb\not\equiv0(\frakp)$，其中 $\fraka$ 和 $\frakb$ 不必是变换理想；例如，设 $a(x)\not\equiv0(\frakp)$，$b(x)\not\equiv0(\frakp)$，其中 $a(x)$ 和 $b(x)$ 分别是 $\fraka$ 和 $\frakb$ 中的多项式。按 (1') 逆转 (1)（不失一般性，将 $T$ 理解为 $t_{\mu\nu}$ 的幂乘积），可得 \[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\] 且必定至少有一个 $\bar a_j(y)$ 和一个 $\bar b_j(y)$ 不被 $\bar{\frakp}$ 整除。例如，设 $\bar a_r(y)\not\equiv0(\bar{\frakp})$、$\bar b_s(y)\not\equiv0(\bar{\frakp})$ 分别为 $T$ 的某一词典序下的最高项；那么也有 $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$，从而 $a(x)b(x)\not\equiv0(\frakp)$，因而 $\fraka\frakb\not\equiv0(\frakp)$，这就证明了 $\frakp$ 是素理想。这个证明显然依赖于这样一个事实：模素理想的剩余类系形成无零因子的环，而添加不定元保持这一性质。

相应地，设 $\fraka\not\equiv0(\frakq)$ 且对每个幂 $\varkappa$ 都有 $\frakb^\varkappa\not\equiv0(\frakq)$；则由理想基的存在可知，必存在 \NFolio{24}{239}$\fraka$ 中的 $a(x)$ 和 $\frakb$ 中的 $b(x)$，使 $a(x)\not\equiv0(\frakq)$ 且对每个幂 $\varkappa$ 都有 $b(x)^\varkappa\not\equiv0(\frakq)$；否则，$\frakb$ 的某个幂将被 $\frakq$ 整除。

令 $a(x)b(x)=c(x)$，并以 $\fraka^*,\frakb^*,\frakc^*$ 分别表示由 $a(x),b(x),c(x)$ 的系数 $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ 导出的理想。则对每个幂 $\varkappa$ 都有 $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$，否则 $b(x)^\varkappa$ 将被 $\frakq$ 整除；由于 $\fraka^*\not\equiv0(\bar{\frakq})$，还必有对每个幂 $\lambda$ 都有 $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$。但根据 Dedekind--Mertens 定理\footnote{比较 H.-N.，第 63 页及注 13）。}，存在一个指数 $h$，使得 $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$；因而必有 $\frakc^*\not\equiv0(\bar{\frakq})$。这给出 $c(x)\not\equiv0(\frakq)$，从而 $\fraka\frakb\not\equiv0(\frakq)$，证明 $\frakq$ 是准素的。

在把理想表示为最小公倍数时，也可以限制于变换理想，即

\emph{引理 II.} \emph{从 $\bar{\mathfrak{J}}$ 中的表示 $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ 可得 $\mathfrak{J}$ 中的表示 $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$，其中 $\frakc_\lambda$ 表示 $\bar{\frakc}_\lambda$ 的变换理想。因此，特别地，在每个由最大准素分量（§\,1，12.）给出的最短表示中，都可假定这些分量是变换理想。}

事实上，$\frakm$ 可被 $[\frakc_1,\ldots,\frakc_\alpha]$ 整除，因为 $\frakm$ 中的每个多项式 $f(x)$（必要时先乘以 $u_{\mu\nu}$ 的适当幂）都具有 $\sum U_i\bar f_i(y)$ 的形式，其中每个 $\bar f_i(y)$ 都是 $\barfrakm$ 中的多项式，按假设可被所有 $\bar{\frakc}_\lambda$ 整除。反过来，若 $f(x)$ 可被每个 $\frakc_\lambda$ 整除，则它具有上述形式，因而可被 $\frakm$ 整除。因此，若从 $\bar{\mathfrak{J}}$ 中由最大准素分量给出的一个分解出发，就得到 $\mathfrak{J}$ 中的分解 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$；这里的 $\frakq$ 作为准素理想的变换理想，按引理 I 都是准素的；这些分量又是最大准素分量，因为 $\bar{\mathfrak{J}}$ 中不同的相伴素理想 $\bar{\frakp}$ 对应于 $\mathfrak{J}$ 中不同的 $\frakp$。

现在需要用初等因子型和范数对素理想与准素理想作第一个刻画，尚不完全分离素情形和准素情形。完全类比于代数数域中的理想论，\footnote{代数数域中理想的最高初等因子应理解为可被该理想整除的最小有理整数；因而特别地，对于素理想，它是被该素理想整除的素数，对于准素理想（素理想的幂），它是被该准素理想整除的素数幂。事实上，每个理想 $\fraka^*$ 同时也是关于域基元素 $\omega_1,\ldots,\omega_n$ 的线性型模 $\mathfrak{A}^*$，其中 $(\omega_1,\ldots,\omega_n)$ 是 $\mathfrak{A}^*$ 的基本模；因此，可被 $\fraka^*$ 整除的最小有理整数成为该模 $\mathfrak{A}^*$ 的最高初等因子，而 $\fraka^*$ 的范数成为 $\mathfrak{A}^*$ 的所有初等因子的乘积。} 有

\NFolio{24}{240}\emph{定理 I.} \emph{素理想的初等因子型等于一个素函数，其范数等于该素函数的一个幂。对于准素理想，初等因子型与范数成为准素函数，即同一个素函数的幂；这个素函数本身是相伴素理想的初等因子型。对于素理想和准素理想，最高维数同单纯的维数一致；这个维数对准素理想和相伴素理想是相同的。}

定理 I 对单位理想显然成立，其初等因子型和范数都等于单位。现在令素理想 $\frakp$ 的最高维数为 $(n-i)$；由 §\,1, 6 的 (4) 得到 \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp);\quad\hbox{但}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\] 否则由 §\,1, 8 可知 $\frakp$ 的最高维数至多为 $n-i-1$。因此 $\frakg_i\equiv0(\frakp)$，所以 $\frakp$ 同它的 $i$ 级基本理想相同，因而也同 $\frakg_{i+1},\frakg_{i+2},\ldots$ 相同。于是 $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$、$R^{(i+2)},\ldots$ 都等于单位，而 $E^{(i+1)},E^{(i+2)},\ldots$ 作为 $R^{(i+1)},R^{(i+2)},\ldots$ 的因子，也都等于单位；所以初等因子型等于 $E^{(i)}$，而它必须等于一个素函数 $P^{(i)}$。这是因为，按照 §\,1, 5，并考虑到 $\frakg_{i-1}$ 等于单位理想，$E^{(i)}$ 被定义为所有被 $\frakp$ 整除的 $B^{(i)}$ 的最大公因子（在多项式意义下）；因此，若 $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$，则 $E^{(i)}$ 必须整除它的因子 $C_1^{(i)}$ 或 $C_2^{(i)}$ 之一。又因为 $E^{(i)}$ 的某个幂被 $R^{(i)}$ 整除，$R^{(i)}$ 成为这个素函数 $P^{(i)}$ 的一个幂------可能就是一次幂；同时 $R^{(i)}$ 成为 $\frakp$ 的范数。由于只出现一个不同于单位的个别范数 $R^{(i)}$，$\frakp$ 的最高维数最终同单纯的维数一致。

相应地，令准素理想 $\frakq$ 的最高维数为 $n-i$；则如上有 \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq);\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\] 对每个幂 $\varkappa$ 成立；于是同样得到 $\frakq=\frakg_i$，其初等因子型为 $E^{(i)}$，其范数为 $R^{(i)}$，且最高维数为单纯的维数。这个维数同相伴素理想的维数一致；因为由 $\frakp^\rho\equiv0(\frakq)$、$\frakq\equiv0(\frakp)$ 可知，$\frakp$ \NFolio{24}{241}的维数 $(n-i)$ 至多等于 $\frakq$ 的维数，而 $\frakq$ 的维数至多等于 $\frakp^\rho$ 的维数；由 $(P^{(i)})^\rho\equiv0(\frakp^\rho)$，其中 $P^{(i)}$ 表示 $\frakp$ 的初等因子型，可知后者最高维数至多为 $n-i$，于是 $n-i$ 就是 $\frakp$ 与 $\frakq$ 的维数。又由 $(P^{(i)})^\rho\equiv0(\frakq)$ 推出 $E^{(i)}$--作为 $\frakq$ 中所有 $B^{(i)}$ 的最大公因子------成为 $P^{(i)}$ 的一个幂，这个幂也可能是一次幂，从而 $R^{(i)}$ 也是如此。由此证明定理 I 的全部部分。

用维数概念刻画素理想由下述定理给出：

\emph{定理 II.} \emph{素理想没有同一最高维数的真因子；反过来，每个这样的理想都是素理想。}

证明依赖于

\emph{引理 III.} \emph{如果由系数取自域 $\Omega$ 的多项式组成的素理想 $\frakp$ 只有有限多个相对于 $\Omega$ 线性无关的剩余类，则 $\frakp$ 没有不同于单位理想的真因子；换言之，模 $\frakp$ 的剩余类系形成一个域。}

假设说明存在有限数 $k$，使任意 $(k+1)$ 个剩余类之间都有以 $\Omega$ 中元素------更确切地说，以由 $\Omega$ 中元素表示的剩余类域 $(\Omega)$ 中元素------为系数的线性关系；但至少存在一个由 $k$ 个相对于 $(\Omega)$ 线性无关的剩余类组成的系。立即推出，所有剩余类都能由任一选定的 $k$ 个线性无关剩余类线性表示。现在令 $\fraka$ 为 $\frakp$ 的真因子，并令 $a(z)\not\equiv0(\frakp)$ 是 $\fraka$ 中的多项式；由 $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ 得 $
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp)
$ 这意味着，与 $f_1,\ldots,f_k$ 的剩余类一样，$af_1,\ldots,af_k$ 的剩余类也构成一个 $k$ 个线性无关元素的系，通过它们特别可以线性表示单位类。因此 $\fraka$ 是单位理想；换言之，剩余类系形成域，因为对 $a(z)\not\equiv0(\frakp)$ 总存在 $f(z)$ 使 $1\equiv a(z)f(z)(\frakp)$。

为证明定理 II 的第一部分，只需再注意：每个维数为 $(n-i)$ 的素理想------更一般地，每个最高维数为 $(n-i)$ 的理想------相对于 $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ 只有有限多个线性无关剩余类，即由 §\,1, 5 可知，其数目为 $R^{(i)}$ 的次数，因为这里 $\frakg_{i-1}$ 成为单位理想。因此，$\frakp$ 的每个真因子 $\fraka$，在把 $x_{i+1},\ldots,x_n$ 添加到 $\mathsf{P}(u)$ 时成为单位理想；换言之，$\fraka$ 的 $i$ 级基本理想成为单位理想，这意味着 $\fraka$ 的最高维数至多为 $n-i-1$。为了使断言也适用于作为因子的非变换理想 \NFolio{24}{242}$\fraka$，只需按 §\,1, 2 转到一个新的变换了的领域。

反过来，设 $\frakp$ 没有同一最高维数 $n-i$ 的真因子，并令 $\fraka\not\equiv0(\frakp)$ 且 $\frakb\not\equiv0(\frakp)$，其中 $\fraka$ 与 $\frakb$ 仍假定为变换理想。由假设，$(\fraka,\frakp)$ 与 $(\frakb,\frakp)$ 作为最大公因子------按理想意义------成为 $\frakp$ 的真因子，因此有 \[
 G^{(i+1)}\equiv0(\fraka,\frakp);\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp);\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\] 这给出 \[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp);\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\] 因而必有 $\fraka\frakb\not\equiv0(\frakp)$，否则 $\frakp$ 的最高维数会小于 $n-i$。由于 $\fraka,\frakb$ 是变换理想，$\bar{\frakp}$，以及由引理 I 得到的 $\frakp$，都是素理想。定理 II 得证。

\subsection*{§\,3. 素理想与准素理想的零点}

首先对于素理想，通往零点理论的直接奠基（§\,1, 9）的过渡由下述引理构成；它推广引理 III，并适用于任意环中的素理想。

\emph{引理 IV.} \emph{模每个不同于单位理想的素理想的剩余类系，都可以通过形成商扩张为一个域，即该素理想的剩余类域。}

模任意理想的剩余类系形成一个环，因为和、差和积仍属于该系，并且结合律、交换律和分配律在转到剩余类时保持。若该理想特别是素理想，则这个环没有零因子；因为素理想的定义（§\,1, 11）说明，非零剩余类的乘积也不为零。若该素理想不同于单位理想，则这个环至少含有一个非零元素，因此可以通过形成商------添加元素对------扩张为一个域；\footnote{Steinitz, §\,3。假设原整环中有\emph{一个}非零元素就已足够，因为这时单位的存在由形成商保证，从而原领域成为该域的子领域；Steinitz 假设整环中单位存在。} 这样剩余类域被定义。

首先固定以下一直保留的记号。

\emph{记号。} 一般用把任一代表元置于括号中的方式表示剩余类，$(x)\ldots$，$(a(x))\ldots$；同样，剩余类的域也用括号表示。特别地，$(\mathsf{P})$、$(\mathsf{P}(u))$、$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ \NFolio{24}{243}表示所有且仅有由 $\mathsf{P}$、$\mathsf{P}(u)$、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 中元素表示的剩余类所组成的剩余类域。

还要预先说明如下内容：称域 $\mathfrak{K}$ 相对于基域 $\Omega$ 具有\emph{代数秩（超越次数）} $k$，如果 $\mathfrak{K}$ 至少含有一个由 $k$ 个相对于 $\Omega$ 代数无关的量------超越量------组成的系，而 $\mathfrak{K}$ 中任意 $k+1$ 个量都相对于 $\Omega$ 代数相关。若 $\mathfrak{K}$ 可表示为某个子域 $\Omega(z_1,\ldots,z_s)$ 的代数扩张域，其中 $z$ 相对于 $\Omega$ 代数无关------超越--，则必有 $s$ 等于 $k$；\footnote{关于这一熟知事实在任意特征下成立的证明，比较 Steinitz, §\,22, 9。--添加 $u$ 时，代数秩不能增加，因为这里只涉及用取自 $\Omega(u)$ 的系数对原元素所作的有理组合；也不能降低，因为 $\mathfrak{K}$ 中元素之间的任何关系，只要系数取自 $\Omega(u)$，就分解为有限多个系数取自 $\Omega$ 的关系。} 同样，当 $u$ 表示不含于 $\mathfrak{K}$ 的不定元时，$\mathfrak{K}(u)$ 相对于 $\Omega(u)$ 的代数秩也等于 $k$。

零点域的构造现在完全类比于一元素函数的通常道路，\footnote{Steinitz, §\,6。} 即

\emph{定理 III.} \emph{对维数为 $n-i$ 的素理想 $\frakp$ 的剩余类域 $(\mathfrak{K})$，可以同构地指派一个 $\frakp$ 的零点域 $\mathfrak{K}$；它的代数秩为 $n-i$--依赖于 $n-i$ 个参数------并且特别可看作 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的有限扩张域。$(\mathfrak{K})$ 与 $\mathfrak{K}$ 之间的同构包含 $(\mathsf{P})$ 与 $\mathsf{P}$、$(\mathsf{P}(u))$ 与 $\mathsf{P}(u)$ 之间的同构，并且当 $x_{i+1},\ldots,x_n$ 被取作参数时，也包含 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 与 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 之间的同构。反过来，每个代数秩为 $n-i$ 的零点域------依赖于 $n-i$ 个参数------都同剩余类域 $(\mathfrak{K})$ 同构。}

定理 III 作为\emph{推论}给出熟知定理：\emph{若理想 $\fraka$ 在素理想 $\frakp$ 的所有零点中消失，则 $\fraka$ 被 $\frakp$ 整除。}

为证明这一点，首先注意剩余类域 $(\mathfrak{K})$ 相对于 $(\mathsf{P}(u))$ 的代数秩为 \NFolio{24}{244}$n-i$。事实上，类 $(x_{i+1}),\ldots,(x_n)$ 相对于 $(\mathsf{P}(u))$ 代数无关，因为维数为 $n-i$ 的 $\frakp$ 中没有不含 $x_1,\ldots,x_i$ 的多项式；而任一其他类都依赖于这些类。因为由初等因子型 $P^{(i)}$ 属于 $\frakp$ 可知，按 §\,1, 2，对 $\lambda=1,2,\ldots,i$ 也有分别依赖于 $x_\lambda,x_{i+1},\ldots,x_n$ 的多项式属于它。因此 $(\mathfrak{K})$ 成为 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的有限扩张域；由 §\,1, 5--并注意到 $\frakg_{i-1}$ 等于单位理想而 $\frakg_i$ 由定理 I 等于 $\frakp$--知它在该子域上的次数等于范数的次数。

为了转到同构的零点域，还要注意：$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 与 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 通过把 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的每个元素指派给由该元素表示的剩余类而同构地相关。首先，在这个指派下，由 $x_{i+1},\ldots,x_n$ 的多项式组成的整环同由 $(x_{i+1}),\ldots,(x_n)$ 的多项式组成的整环分别同构；因为 $\frakp$ 中没有不含 $x_1,\ldots,x_i$ 的多项式，所以来自 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的不同多项式对应于不同类；而从同构整环通过形成商得到同构域。$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 与 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 之间的同构关系包含 $\mathsf{P}$ 与 $(\mathsf{P})$、$\mathsf{P}(u)$ 与 $(\mathsf{P}(u))$ 之间的同构。为把此同构扩展为 $(\mathfrak{K})$ 与零点域 $\mathfrak{K}$ 之间的同构，把某些新元素 $\bar{x}_1,\ldots,\bar{x}_i$ 同构地指派给类 $(x_1),\ldots,(x_i)$；也就是说，每个多项式 $(a(x))$ 对应于多项式 $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$，并且和与积对应于和与积。通过形成商------其中可限制于来自子域 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 或 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的分母------剩余类域 $(\mathfrak{K})$ 于是对应于一个域 $\mathfrak{K}$，它是 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的有限扩张，次数为范数的次数；它可称为零点域。这个指派说明，只要 $f(x)\equiv0(\frakp)$，就有 $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ 消失。在整个论证中，$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 也可以替换为 $(\mathfrak{K})$ 中由添加 $n-i$ 个代数无关量所得的任意其他子域。

反过来，很容易证明每个代数秩为 $n-i$ 的零点域 $\mathfrak{K}$ 都同剩余类域同构。由于 $\mathfrak{K}$ 可由量 $\bar{x}_1,\ldots,\bar{x}_n$ 以 $\mathsf{P}(u)$ 中系数有理导出，因此这些量中必须有 $n-i$ 个相对于 $\mathsf{P}(u)$ 代数无关、因而超越的元素。特别地，这必须对 $\bar{x}_{i+1},\ldots,\bar{x}_n$ 成立；因为由 $P^{(i)}\equiv0(\frakp)$，如上可知 $\mathfrak{K}$ 是 $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ 的代数扩张域。由于按假设，对 $\frakp$ 中每个多项式 $f(x)$ 都有 $f(\bar{x})$ 消失，$(\mathfrak{K})$ 中所含的 $(x)$ 多项式领域的每个类，对应于且只对应于 $\mathfrak{K}$ \NFolio{24}{245}中一个关于 $\bar{x}$ 的多项式元素；和与积对应于和与积。但不同的类对应于 $\mathfrak{K}$ 中不同的元素；否则一个非零类，并且经适当乘法后一个由 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 中多项式表示的类，会对应于 $\mathfrak{K}$ 中的零元素，因而同假设相反，量 $\bar{x}_{i+1},\ldots,\bar{x}_n$ 将满足一个代数相关关系。这个指派穷尽 $\mathfrak{K}$ 中所有关于 $\bar{x}$ 的多项式；通过形成商------仍可限制于来自 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 或 $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ 的分母------从这些同构整环得到同构域。

现在令理想 $\fraka$ 在 $\frakp$ 的所有零点中消失，特别也在所有依赖于 $n-i$ 个参数的零点中消失。若 $a(x)$ 是 $\fraka$ 中任一多项式，则 $a(\bar{x})$ 消失；由于 $\mathfrak{K}$ 与 $(\mathfrak{K})$ 同构，类 $(a(x))$ 就是零类，因而 $a(x)$，于是 $\fraka$，被 $\frakp$ 整除。这证明了定理 III 及其推论。

为了从定理 III 过渡到 §\,1, 9 中给出的分解，首先针对素理想，并为了能对指数作更精确的陈述，需要进一步研究初等因子型，即

\emph{引理 V.} \emph{若在特征 $p$ 中，某个素理想或准素理想------更一般地，某个最高维数与单纯的维数一致的理想 $\fraka$--的初等因子型 $E^{(i)}$ 关于 $x_i$ 具有指数 $f$，因而是 $x_i^{p^f}$ 的整函数，则它关于 $x_{i+1},\ldots,x_n$ 以及 $E^{(i)}$ 中出现的不定元 $u_{\mu\nu}$ 或 $t_{\mu\nu}$ 也具有指数 $f$。特别地，若系数领域是完美域，则素理想的初等因子型 $P^{(i)}$ 关于 $x_i$ 总具有指数零，因此是第一类素函数。}

为此要注意：当 $\mathsf{P}$ 是特征 $p$ 的完美域时，$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 成为非完美域，所以不能从 §\,1, 14 直接推出 $P^{(i)}$ 为第一类。设 $E^{(i)}$ 关于 $x_i$ 的指数为 $f$，但关于另一个不定元 $x_{i+\lambda}$ 的指数为 $f'<f$。那么------通过置换 $u_{\mu\nu}$ 或 $t_{\mu\nu}$--由 §\,1, 2 也存在一个非零且被该理想整除的多项式 $G^{(i)}$，它是 $x_i^{p^{f'}}$ 的整函数，并且按初等因子型的定义被 $E^{(i)}$ 整除。但由于 $G^{(i)}$ 与 $E^{(i)}$ 次数相同，它只能同 $E^{(i)}$ 相差一个取自 $\mathsf{P}(u)$ 的量作为因子；因此必有 $f'$ 等于 $f$。于是 $E^{(i)}$--可以假定它关于 $t_{\mu\nu}$ 为整且本原------具有形式 \[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\] \NFolio{24}{246}其中 $T_\mu$ 表示 $t$ 的幂乘积，而 $\bar h$ 被 $\bar{\fraka}$ 整除。因此，若在 $T_\mu$ 中把每个单独的 $t$ 的指数替换为其中所含的 $p^f$ 的最大倍数，就得到一个同样属于 $\fraka$ 的多项式；由上述表示可见，这等价于在 $c_\lambda(t)$ 中把每个 $t$ 的指数替换为其中所含的 $p^f$ 的最大倍数。经此替换，$E^{(i)}$ 变为一个关于 $t,x_i,\ldots,x_n$ 的多项式；按定义，它被 $E^{(i)}$ 整除；由于所假定的本原性，这种整除性关于 $t$ 也成立。因为它关于任何自变量的次数都没有增加，所以它必与 $E^{(i)}$ 恒等。特别地，若 $\mathsf{P}$ 是完美域，则 $E^{(i)}$ 作为 $x^{p^f},t^{p^f}$ 的整函数，是一个 $p^f$ 次幂；因此若所论为素理想，必有 $f$ 等于零；初等因子型 $P^{(i)}$ 成为第一类素函数。

分解现在由下述定理给出：

\textbf{定理 IV.} \emph{素理想的初等因子型 $P^{(i)}$ 在由零点域导出的 Galois 域中允许显式分解：} \[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\] \emph{其中 $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ 各表示原不定元 $y$ 的一个与 $t_{1i},\ldots,t_{ni}$ 无关的关联零点系，不同的 $\nu$ 对应于不同的线性因子，而指数 $\delta$ 在完美域 $\mathsf{P}$ 的情形取值一，在非完美域的情形取值 $p^f$（$f\geqq0$）。由此，在添加新的不定元 $v$ 时，也就确定了把 $u_{\mu\nu}$ 换成 $u$ 与 $v$ 的双线性组合而写出的初等因子型的分解：} \[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\] \emph{其中 $\delta$ 的意义同上。同样，素理想的范数，或以 $\frakp$ 为相伴素理想的准素理想的范数------作为 $P^{(i)}$ 的幂------的分解也随之给出。}

作为定理 IV 的\emph{推论}，还得到：\emph{若两个素理想的初等因子型 $P^{(i)}$ 相同，则它们相同。}

\NFolio{24}{247}定理 IV 的证明将归结为证明：初等因子型 $P^{(i)}$ 与扩张域 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 在 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 上的基本方程相同。首先------为了解对不定元 $u_{\mu\nu}$ 或 $t_{\mu\nu}$ 的依赖------转到 $\bar{\frakp}$ 的剩余类域 $(\bar{\mathfrak{K}})$；按定义代数秩时所说，它相对于 $(\bar{\mathsf{P}})$ 必有代数秩 $n-i$，这里 $(\bar{\mathsf{P}})$ 表示由 $\mathsf{P}$ 中元素所代表的子域。因为 $(\mathfrak{K})$ 是把不定元 $u$ 或 $t$ 添加到一个与 $(\bar{\mathfrak{K}})$ 同构的子域上而得到的，这个子域由所有且仅由能用 $\bar{\mathfrak{J}}$ 中多项式代表的类通过作商而产生，其中 $(\bar{\mathsf{P}})$ 与 $(\mathsf{P})$ 彼此对应。因此 $(\mathfrak{K})$ 相对于 $(\mathsf{P}(u))$ 的代数秩等于这个子域相对于 $(\mathsf{P})$ 的代数秩，从而由于同构，等于 $(\bar{\mathfrak{K}})$ 相对于 $(\bar{\mathsf{P}})$ 的代数秩。既然 $(\bar{\mathfrak{K}})$ 可以有理地、以 $(\bar{\mathsf{P}})$ 中的元素为系数，由类 $(y_1),\ldots,(y_n)$ 导出，这些类中必有 $(n-i)$ 个代数无关，而 $(\bar{\mathfrak{K}})$ 是把这 $(n-i)$ 个类添加到 $(\bar{\mathsf{P}})$ 上所生成的子域的有限代数扩张域\footnote{这一注记表明，定理 III 连同其推论本来可以直接对 $\bar{\frakp}$ 的零点域 $\bar{\mathfrak{K}}$ 表述并证明。但只有通过过渡到变换后的理想，才能使任意理想的同维数最大准素分量在零点中出现相同的参数；也只有这样才得到与任意理想的范数和初等因子型的联系。}。

若只添加在 $x_{i+1},\ldots,x_n$ 中出现的不定元 $t_{\sigma\tau}$，则又得到一个剩余类域，它含有类 $(y_1),\ldots,(y_n)$ 与 $(x_{i+1}),\ldots,(x_n)$，并且是 $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ 的有限代数扩张域------这里所涉及的域与 $(\mathfrak{K})$ 的子域同构，而不是与之相同；因为在不同的不定元下，剩余类虽然由同样的元素代表，却并不相同，因为它们不含同样的元素。因此，在类 $(y)$ 对 $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ 的依赖中，只有不定元 $t_{\sigma\tau}$ 进入；现在通过添加 $t_{1i},\ldots,t_{ni}$ 构成类 $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$，并设 $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ 是位于相对于 $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$ 为 Galois 的域中的 $r$ 个互异共轭值。于是------视所涉及的是否为第一类扩张而定------因子 $t-(x_{i\nu})$ 的乘积或其 $p^f$ 次幂的乘积是关于 $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$ 的一个素函数 $(G)$；因为既然存在次数为 $r\cdot p^f$ 的元素（§\,1, 15.），$(x_i)$ \NFolio{24}{248}必定就是这样的元素，因为每个元素都由对 $t_{1i},\ldots,t_{ni}$ 作特殊化而得出；而 $(x_i)$ 是 $(G)$ 的零点。因此，转到 $\frakp$ 的同构零点域以及由它导出的 Galois 域，这里 $G$ 便允许分解为线性因子 $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$ 或其 $p^f$ 次幂。但是，由于 $(G)$ 在 $t=(x_i)$ 时为零，$G(x_i)$ 能被 $\frakp$ 整除，从而能被 $P^{(i)}$ 整除，并且作为关于 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的素函数、且关于 $x_{i+1},\ldots,x_n$ 为本原的，它与 $P^{(i)}$ 相同；于是定理 IV 的第一个分解得证。

为了转到第二个分解，注意扩张是否为第一类这一性质在添加不定元时保持。因此，在添加 $v_1,\ldots,v_i$ 和所有 $t_{\mu\nu}$ 后，形成类 $(z)=(v_1x_1+\cdots+v_ix_i)$ 以及共轭类 $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$。于是所有 $t-(z_\nu)$ 的乘积，或其 $p^f$ 次幂的乘积，又是一个素函数 $(H)$，它在 $t=(z)$ 时消失。因此 $H$ 如上可表示为线性因子的乘积，并且同由把变换 (1) 与 $z=v_1x_1+\cdots+v_ix_i$ 复合而从 $\frakp$ 得到的素理想的初等因子型相同；这个初等因子型又------由于相互特殊化------由把 $P^{(i)}$ 中的 $u_{\mu\nu}$ 替换为 $u$ 与 $v$ 的某些双线性组合得到。\footnote{参见 H.-N., §\,7。} 由这些分解，也给出了范数作为 $P^{(i)}$ 的幂的分解，\footnote{对第一类扩张，特别是在完美域上，涉及一次幂；在非完美域上涉及 $p^g$ 次幂，这将在 §\,6 的定理 XIII 与 XIV 中证明。} 并同样给出了以 $\frakp$ 为相伴素理想的准素理想的范数与初等因子型的分解。

最后，若两个素理想在初等因子型 $P^{(i)}$ 上相同，则由上述分解可知它们的零点相同；因此它们彼此整除，从而相同。

\subsection*{§\,4. 维数概念的算术表述}

一个不依赖引入变换理想的维数概念的第一表述由下述定理给出：

\textbf{定理 V.} \emph{素理想的维数由其剩余类域的代数秩给出。一个理想的最高维数等于其相伴素理想的维数数目中的最高者。}

\NFolio{24}{249}定理 V 的第一部分已经在定理 IV 的第一条说明中证明了，那里指出 $\bar{\frakp}$ 的剩余类域 $(\bar{\mathfrak{K}})$ 的代数秩等于 $\frakp$ 的剩余类域 $(\mathfrak{K})$ 的代数秩，因而等于 $\frakp$ 的维数，同 §\,1, 8 一致。为证明第二部分，令 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ 是由最大准素分量给出的最短表示。首先，作为 $\frakm$ 的因子，没有一个 $\frakq$ 能具有比 $\frakm$ 更高的维数。但所有 $\frakq$ 的乘积可被 $\frakm$ 整除，因而各个 $\frakq$ 的所有初等因子型的乘积也是如此；因此，若 $(n-i)$ 是这些 $\frakq$ 的维数数目中的最高者，则 $\frakm$ 含有一个多项式 $G^{(i)}\ne0$，因而也不可能有高于 $n-i$ 的维数。由定理 I，$\frakq$ 的维数数目同其相伴素理想的维数数目一致。因此，如果不引入变换理想，而把素理想的维数定义为其剩余类域的代数秩，则定理 V 的第二部分给出任意理想的最高维数的定义。

另一方面，为了通过素理想链把握维数概念------同样不依赖引入变换理想------需要在定理 II 的补充下证明：

\textbf{定理 VI.} \emph{每个不同于单位理想的素理想------在必要时添加不定元之后------至少有一个素理想作为因子，其维数恰好降低一个单位。}

事实上，若 $\frakp$ 的维数为 $(n-i)>0$，且 $v$ 表示新的不定元，则 $
 \frakc=(\frakp,x_i-v)
$ 是具有所需性质的理想。这由一个同构对应推出。可写 $\frakc=(\frakp^*,x_i-v)$，其中 $\frakp^*$ 由把 $\frakp$ 中的 $x_i$ 替换为不定元 $v$ 并把 $v$ 添加到系数领域而得；剩余类也同样由把类 $(x_i)$ 替换为 $(v)$ 得到。但当把 $x_i$ 添加到 $\mathsf{P}(u)$ 时，$\frakp$ 变入自身；因为由 $
 h(x_i)f(x)\equiv0(\frakp)$、$h(x_i)\ne0
$ 必然得到 $f(x)\equiv0(\frakp)$。否则 $\frakp$ 将含有一个只依赖于 $x_i$ 的多项式，从而也含有一个只依赖于 $x_n$ 的多项式；这同假设矛盾，因为这会使它的维数至多为零。因此，在指派 $v\sim x_i$ 下，模 $\frakc$ 的零类必然对应于模 $\frakp$ 的零类，反之当然也如此。于是模 $\frakp$ 的剩余类系与模 $\frakc$ 的剩余类系之间存在同构；后者没有零因子，所以 $\frakc$ 是素理想。在此同构下，$(x_i)$ 与 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 之间的代数相关对应于 $(x_{i+1}),\ldots,(x_n)$ 相对于 $(\mathsf{P}(u,v))$ 的一个关系；而对 \NFolio{24}{250}$\lambda=1,\ldots,i-1$，$(x_\lambda)$ 与 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 之间的相关仍保持为这样的相关，因此不再进一步降低代数秩。代数秩恰好降低一个单位。若 $\frakp$ 的维数为零，则 $\frakc$ 成为单位理想；上述结果仍然有效。因此在原领域 $\bar{\mathfrak{J}}$ 中，$
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n)
$ 其中以 $v_\lambda$ 代替 $-t_{\lambda i}$，就是所需种类的理想。特别地，若 $\mathsf{P}$ 含有无穷多个元素，则总可以把 $v,v_1,\ldots,v_n$ 特殊化为 $\mathsf{P}$ 中元素，使范数和初等因子型、因而 $\bar{\fraka}$ 的维数，等于特殊化理想 $\frakb$ 的相应量；\footnote{比较 H.-N., §\,7 的最后一段。} 不过初等因子型不必仍为素函数。由定理 V，$\frakb$ 仍至少有一个所需维数的相伴素理想；再回到 $\bar{\mathfrak{J}}$，定理 VI 因而在那里无需添加任何不定元也成立。

定理 II 和定理 VI 立即给出所需的链式表述：

\textbf{定理 VII.} \emph{素理想 $\frakp$ 的维数为 $n-i$，当且仅当------在必要时添加不定元后------至少存在一条由 $1+(n-i)+1$ 个素理想组成的链} \[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\] \emph{其中每个都是前一个的真因子，而不存在成员数更多的这种链。当 $\mathsf{P}$ 含有无穷多个元素时，这个定义在原领域中、且不引入任何不定元时也成立。}\footnote{这个维数的链式定义，在代数数域的情形中，给通常的素理想维数零，给单位理想维数 $-1$，给零理想维数 $1$。事实上，后者也满足素理想的定义：在域中，非零量的乘积总不等于零。按这个维数定义，定理 II 在代数数域中仍成立。}

首先显然，链的最后一个成员必须等于单位理想------它满足素理想的定义------否则可通过添加 $\frako$ 使链加长；对于 $\frako$ 本身，定理 VII 给出维数 $-1$，同 §\,1, 8 一致。现在令 $\frakp$ 不同于 $\frako$ 且维数为 $n-i$。链中成员数至多为 $1+(n-i)+1$，因为由定理 II，两个同维数的素理想不能出现。反过来，由定理 \NFolio{24}{251}VI，在必要时添加新不定元后，至少存在一条这样的长度的链，因为在链的每个成员处维数恰好降低一个单位。若把定理 VII 作为维数的定义------这个定义显然可以在原领域中完全同样地陈述，并且当 $\mathsf{P}$ 含有无穷多个元素时由定理 VI 可知不再需要引入不定元------则任意理想的最高维数定义又由定理 V 的第二部分给出。

\subsection*{§\,5. 基本理想及其分量在一般理想论中的归类；理想的零点}

问题在于用一般理想论意义下分解的孤立分量（§\,1, 13）来刻画基本理想及其分量（§\,1, 7）。这种刻画将显示范数分解定理同一般理想论分解定理之间的平行，并使得可以为任意理想陈述 §\,3 中为素理想和准素理想给出的零点理论。对于基本理想有：

\textbf{定理 VIII.} \emph{$i$ 级基本理想 $\frakg_i$ 是分解的孤立分量，它由维数为 $n-1,n-2,\ldots,n-i$ 的所有相伴素理想唯一确定。若所有相伴素理想具有相同维数，则理想本身也具有这个维数；也就是说，范数中只出现一个因子 $R^{(i)}$。一般地，范数中不同于单位的因子 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$ 的个数，等于相伴素理想中出现的不同维数数目的个数。}

证明之前先给出：

\textbf{引理 VI.} \emph{若理想表示为最小公倍数 $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$，则它的基本理想 $\frakg_i$ 是 $\fraka$ 的 $i$ 级基本理想 $\frakh_i$ 的最小公倍数。}

因为由 \[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\qquad\hbox{推出}\qquad
b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\] 因此 $\frakg_i$ 被 $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$ 整除。反过来，由 \[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\ne0
\] 也得到 \[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\] 因而得到反向整除，引理得证。

现在把 $\frakm$ 的相伴素理想按维数排列（某些维数当然可以缺席，$j_\lambda=0$）：\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\] \NFolio{24}{252}其中一般 $\frakp_{\lambda,\kappa}$ 表示维数为 $n-\lambda$ 的素理想；令 $\frakq_{\lambda,\kappa}$ 为 $\frakm$ 的某个固定给定分解中出现的相应准素理想。于是按定义，对于满足 $\lambda>i$ 的所有 $\frakq_{\lambda,\kappa}$，$i$ 级基本理想等于单位理想；而对于 $\lambda\leqq i$，由定理 I，这个基本理想等于 $\frakq_{\lambda,\kappa}$。因此由引理 VI，{\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}} 这个表示把 $\frakg_i$ 识别为分解的孤立分量，因为属于 $\frakg_i$ 的素理想没有一个能整除其余素理想中的任何一个，而后者全都具有较低维数。

特别地，若只出现维数为 $n-i$ 的相伴素理想，则由 (5) 有 $\frakg_0,\ldots,\frakg_{i-1}$ 等于单位理想，而 $\frakg_i=\frakg_{i+1}=\cdots=\frakm$；于是 $R_\frakm=R^{(i)}$。若出现不同维数的素理想，比如 $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ 非零，则由 (5) \[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\] 而 \[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\] 因此，因子 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$ 并且只有这些因子不同于单位。\footnote{考虑引理 II 后，定理 VIII 又推出基本理想------作为变换理想的最小公倍数------成为变换理想。由于定理 VIII 只依赖于 H.-N. 中不使用这一事实的定理，这同时给出了一个揭示内在原因的新证明。在 H.-N. 中，该定理只用于这里重新发展的零点理论。}

借助定理 VIII，定理 I 加强为：

\textbf{定理 IX.} \emph{一个理想为准素，当且仅当其初等因子型------因而其范数------是准素函数。}

条件对准素理想成立已经在定理 I 中说明。反过来，设 $\frakm$ 的初等因子型为 $Q^{(i)}=(P^{(i)})^\rho$，其中 $P^{(i)}$ 表示素函数。由定理 VIII，$\frakm$ 的所有素理想都有同一维数 $n-i$。由 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ 得到 \[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{因而}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{从而}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\] 由于所有 $\frakp_\lambda$ 都有维数 $n-i$，且 $P^{(i)}$ 是素函数，$P^{(i)}$ 成为每个 $\frakp_\lambda$ 的初等因子型。因此由定理 IV 的推论，所有 $\frakp_\lambda$ 都相同。于是，由于涉及的是最大准素分量，只能出现一个 $\frakp$；$\frakm$ 是准素的，其中 $\rho=1$ \NFolio{24}{253}的特殊素情形不被排除。定理 VIII 和 IX 导出基本理想分量的如下归类。

\textbf{定理 X.} \emph{$\frakg_i$ 的分量 $\frakr_\lambda$，它对应于 $R^{(i)}$ 的最大准素因子 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$，由这样的分解孤立分量给出：该孤立分量由维数为 $n-1,\ldots,n-i+1$ 的相伴素理想以及那个维数为 $n-i$ 且初等因子型等于 $P_\lambda^{(i)}$ 的素理想唯一确定。相伴素理想与范数的最大准素因子一一对应。}

由 §\,1, 7，$\frakr_\lambda$ 同它们的 $i$ 级基本理想一致，并以 $\frakg_{i-1}$ 为 $(i-1)$ 级基本理想；因此由定理 VIII 或 (5)，它们允许一个最短表示：$
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}]
$，其中所有 $\frakq$ 具有维数 $n-i$，并属于不同的素理想。由 $Q_\lambda^{(i)}$ 的定义，并注意到 $\frakr_\lambda$ 同其 $i$ 级基本理想一致，可得：\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa});
 \quad(\kappa=1,\ldots,t_\lambda)
\quad\hbox{从而}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{因而}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})
 \quad\hbox{从而}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\] 由此可像在定理 IX 的证明中那样推出：在 $\frakr_\lambda$ 的表示中只能出现\emph{一个}维数为 $n-i$ 的 $\frakq_\lambda$ 和相伴的 $\frakp_\lambda$；并且 $\frakp_\lambda$ 的初等因子型由 $P_\lambda^{(i)}$ 给出。还要证明 $\frakp_\lambda$ 是 $\frakm$ 的相伴素理想，并且 $\frakq_\lambda$ 确实出现在 $\frakm$ 的至少一个由最大准素分量给出的表示中；于是 $\frakr_\lambda$ 也就被识别为分解的孤立分量，因为没有素理想能整除一个维数相同或较低的素理想，而且它正是由 $\frakp_\lambda$ 以及所有较高维数的相伴素理想确定的分量。为此只需证明 $\frakq_\lambda$ 出现在 $\frakg_i$ 的一个最短表示中，因为由定理 VIII，这样的表示总可补全为 $\frakm$ 的最短表示；因此只需证明表示 $
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
$ 是最短的。若例如 $\frakq_\lambda$ 整除它的补，即 $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ 被 $\frakq_\lambda$ 整除，那么由于 $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$，便推出对于 $\mu\ne\lambda$，$\frakq_\mu$ 的某个幂被 $\frakq_\lambda$ 整除；于是，由于相伴素理想 $\frakp_\mu$ 与 $\frakp_\lambda$ 维数相同，由定理 II 它们必须相同；但这是不可能的，因为它们的初等因子型 $P_\mu^{(i)}$ \NFolio{24}{254}与 $P_\lambda^{(i)}$ 按定义不同。$\frakg_i$ 的表示------由定理 VIII，\emph{所有}维数为 $n-i$ 的相伴素理想都对应于它------还表明，每一个这样的素理想确实对应于范数的一个最大准素因子；一一对应因此得证。

定理 X 立即给出定理 IV 的转移：

\textbf{定理 XI.} \emph{范数的各个最大准素因子 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ 允许乘积表示} \[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\] \emph{其中 $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ 表示相伴素理想 $\frakp_\lambda$ 在原不定元 $y$ 中的一个关联零点系，与 $t_{1i},\ldots,t_{ni}$ 无关，并且 $\delta_\lambda$ 的值为一或 $p^{f_\lambda}$。于是范数分解为线性因子就完全给出。$Q_\lambda^{(i)}$ 的次数给出模孤立分量 $\frakr_\lambda$ 的剩余类中由取自 $\frakg_{i-1}$ 的剩余类所代表的那个子环的次数，而且是关于由形成商导出的剩余类子域 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次数；对于准素理想，这因而就是所有剩余类的环。当添加新的不定元 $v$ 时，还得到分解} \[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

由于 $P_\lambda^{(i)}$ 已由定理 X 识别为 $\frakp_\lambda$ 的初等因子型，这实际上只是代入定理 IV 的分解。关于次数的说明，不过是 §\,1, 5 和 7 中所说内容的另一种表述。\footnote{同样，H.-N. 注 2) 中提到的重数表述也是定理 X 的直接结果。因为，在添加 $x_{i+1},\ldots,x_n$ 后，剩余类系 $\frakg_{i-1}\mid\frakr_\lambda$ 同 $\frakt_\lambda\mid\frakr_\lambda$ 同构，这里置 $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$；鉴于各 $Q_\mu^{(i)}$ 互素，回到线性型模（H.-N., 定理 V）便直接表明这一点；$\frakt_\lambda\mid\frakr_\lambda$ 同 $\frakt_\lambda\mid\frakq_\lambda$ 同构。这里 $\frakt_\lambda$ 由 $\frakq_\lambda$ 的补在添加 $x_{i+1},\ldots,x_n$ 后得到。}

\subsection*{§\,6. 用初等因子型和范数刻画素理想与真准素理想}

在定理 IX \NFolio{24}{255}中，准素理想由初等因子型和范数刻画，但方式是把素情形看作准素的特殊情形。现在需要把素理想与真准素理想分开；这些考察将同 §\,3 的考察平行。必要条件或充分条件很容易陈述：

\textbf{定理 XII.} \emph{素理想的一个必要条件是其初等因子型为素函数；一个充分条件是其范数为素函数。换言之，素理想的初等因子型总是素函数，而真准素理想的范数总是真准素函数。}

素理想的初等因子型为素函数已经在定理 I 中证明。现在设范数 $R_\frakq$ 等于一个素函数。要证明在此假设下，$\frakq$ 的每个真因子 $\fraka$ 都有较低最高维数；于是由定理 II，$\frakq$ 被识别为素理想。事实上，由 §\,1, 6，范数 $R_\fraka$ 的第一个与 $R_\frakq$ 的相应因子不同的因子是真因子。由于 $R_\frakq=P^{(i)}$，$R_\fraka$ 的因子 $R^{(i)}$ 必须等于 $P^{(i)}$ 的一个真因子，因而等于单位；所以 $\fraka$ 有较低最高维数。

第二个简单证明依赖于下述引理，下一定理也依赖于它。

\textbf{引理 VII.} \emph{由多项式 $H^{(i)}$ 所表示的、模某个准素理想的初等因子型 $E^{(i)}$ 的剩余类系------更一般地，模某个只有维数为 $n-i$ 的相伴素理想的理想的初等因子型的剩余类系------同模该理想的剩余类的一个子系同构。初等因子型的次数给出这个剩余类系相对于分式域 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次数。}

事实上，把由同一多项式 $H^{(i)}$ 表示的类互相对应，便定义了一个对应；和与积对应于和与积。这个指派也是一一的。因为所有属于模该理想零类的多项式 $H^{(i)}$，按定义都被 $E^{(i)}$ 整除；所以零类对应于模 $E^{(i)}$ 的零类，反之亦然。

现在令一个理想的范数为素函数 $P^{(i)}$，因而同初等因子型相同。于是模初等因子型 $P^{(i)}$ 与模 $\frakq$ 的剩余类系的次数相对于 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 相同；因此同构于模 $P^{(i)}$ 的剩余类系的那个子系穷尽模 $\frakq$ 的剩余类。由于这个系没有零因子，$\frakq$ 是素理想。

一般地，定理 \NFolio{24}{256}XII 不能加强为必要且充分条件，这将由下面的例子说明。不过，当系数领域 $\mathsf{P}$ 是完美域（§\,1, 14）时，这是可能的：

\textbf{定理 XIII.} \emph{若系数领域 $\mathsf{P}$ 是完美域，则素理想的范数和初等因子型都成为素函数，因而相同；真准素理想的范数和初等因子型都成为真准素函数。因此，在完美域上，初等因子型为素函数这一条件是素理想的必要且充分条件；在该条件中也可以用范数代替初等因子型。}

考虑定理 XII 后，为证明定理 XIII，只需证明在完美域上，只要理想的初等因子型为素函数，该理想就是素理想，并且这时范数等于该素函数。在 §\,3 的引理 V 中已经证明，在完美域上，只要初等因子型是素函数，它就是\emph{第一类}素函数。因此令 $(\mR)$ 表示通过把 $(x_i)$ 添加到 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 而得到的模 $P^{(i)}$ 的剩余类域 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$。则 $(x_i)$ 是第一类素函数 $(P^{(i)})$ 的零点，于是例如由 Lagrange 公式可知，$(y_1),\ldots,(y_n)$ 都包含在 $(\mR)$ 中。按引理 VII，与 $(\mR)$ 同构的、所考察理想 $\frakq$ 的模剩余类子系------其中分母只来自 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$--因此含有剩余类 $(y_1),\ldots,(y_n)$，从而穷尽模 $\frakq$ 的剩余类系。由于它同构于 $(\mR)$，没有零因子，$\frakq$ 是素理想。$\frakq$ 的这个剩余类域 $(\mathfrak{K})$ 相对于 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次数等于 $\frakq$ 的范数次数；另一方面，由于同构于 $(\mR)$，它等于初等因子型 $P^{(i)}$ 的次数。因此范数和初等因子型必须相同。

对非完美系数域，定理 XII 仍允许如下加强：

\textbf{定理 XIV.} \emph{若系数领域 $\mathsf{P}$ 是特征 $p$ 的非完美域，则素理想的范数是初等因子型的 $p^g$ 次幂；且 $0\leqq g\leqq(i-1)f$，其中 $f$ 表示初等因子型的指数，$n-i$ 表示素理想的维数。}

定理 XIV 等价于断言，$\frakp$ 的剩余类域 $(\mathfrak{K})$ 相对于同构于 $(\mR)$ 的子域 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 具有次数 $p^g$（$g\geqq0$）。这直接由 §\,1, 15 中陈述的 Steinitz 定理推出，更确切地由

\textbf{引理 VIII.} \emph{若 $\mathfrak L$ 是非完美域 $\Omega$ 的有限扩张，其约化次数为 $r$、指数为 $f$，$\mathfrak L_0$ 是 $\mathfrak L$ 中所含的第一类域，$\mathfrak M$ 是介于 $\mathfrak L_0$ 与 $\mathfrak L$ 之间的中间域，则 $\mathfrak L$ 中每个元素相对于 $\mathfrak M$ 的次数都是 $p$ 的幂，其中 $p$ 表示 $\Omega$ 的特征。}

因为 $\mathfrak L$ 中每个元素 $z$ 的 $p^{f'}$ 次幂（$f'\leqq f$）都属于 $\mathfrak L_0$；所以 $z$ 是以 $\mathfrak L_0$ 中元素为系数的素函数 $G(t)=(t-z)^{p^{f'}}$ 的零点。令 $H(t)=(t-z)^\delta$ 为 $\mathfrak M$ \NFolio{24}{257}中以 $z$ 为零点的素函数；则 $H(t)$ 也以 $\mathfrak L_0(z)$ 中元素为系数，因此 $H(t)$ 的系数属于 $\mathfrak M$ 与 $\mathfrak L_0(z)$ 的交域，也就是介于 $\mathfrak L_0$ 与 $\mathfrak L_0(z)$ 之间的中间域。因此 $z$ 相对于 $\mathfrak M$ 的次数等于相对于这个中间域的次数，并且作为 $p^{f'}$ 的因子，是 $p$ 的幂。

为证明定理 XIV，只需再注意：若 $r$ 表示约化次数，$f$ 表示 $(\mathfrak{K})$ 的指数，则域 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 相对于 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次数必为 $r\cdot p^f$；因而 $(\mathfrak{K})$ 中所含的第一类域 $(\mathfrak{K}_0)$ 必是 $(\mR')$ 的子域。由于 $(\mathfrak{K})$ 中存在次数为 $r\cdot p^f$ 的元素（§\,1, 15），$(x_i)$ 必然具有这个次数，因为 $(\mathfrak{K})$ 的所有元素都通过对 $(x_i)$ 中的 $t_{\mu\nu}$ 作特殊化而得。$(\mathfrak{K})$ 的指数同初等因子型的指数一致，而 $(x_i)^{p^f}$ 具有次数 $r$，并且是 $(\mathfrak{K}_0)$ 的元素，因而是 $(\mathfrak{K}_0)$ 的本原元。由于 $(\mathfrak{K})$ 由把有限多个元素------例如 $(x_1),\ldots,(x_{i-1})$--添加到 $(\mR')$ 而得到，对引理 VIII 重复有限次应用便给出所需证明，同时给出对 $g$ 的估计。\footnote{比较 A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, 第 279--298 页, 特别是第 288 页中与此平行的考察，那里未加证明地陈述了相应的定理。}

现在补充例子，说明定理 XII 一般不能在定理 XIV 之外再加强。它们涉及一个范数等于初等因子型平方（$g>0$）的素理想，以及初等因子型为素函数的真准素理想。后一个例子还说明，此处没有定理 XIV 的类似物，而范数可以成为初等因子型的任意幂。

令系数领域 $\mathsf{P}$ 由把两个不定元 $\lambda,\mu$ 添加到模 $2$ 的剩余类域而得到，因而它是特征二的非完美域。考虑理想 $
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu)
$ 它必为素理想，因为剩余类系 $(\bar{\mathfrak{K}})$ 同域 $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$ \NFolio{24}{258}同构。域 $(\bar{\mathfrak{K}})$ 相对于 $(\bar{\mathsf{P}})$ 的次数为四，约化次数 $r=1$，指数 $f=2$。因此初等因子型 $P^{(2)}$ 是二次的，而范数是四次的，从而是 $P^{(2)}$ 的平方；这也可直接由模表示 (3), §\,1, 5 检验。得到 $
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
$ 或经适当乘法后，$
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu)
$

现在令 $\mathsf{P}$ 由把一个不定元 $\lambda$ 添加到模 $2$ 的剩余类域而得到，并以理想 $
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
$ 为基础。作为初等因子型，由在刚才给出的式子中令 $\mu=\lambda$，得到 $
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2)
$ 所以这是素函数，因为 $t_{12}=(0)$、$t_{22}=(1)$ 导致素函数 $x_2^2+\lambda$。但 $\bar{\frakq}$ 是真准素的，因为它含有 $(y_1+y_2)^2$ 而不含 $(y_1+y_2)$。范数必等于 $P^{(2)}$ 的平方，也就是它的 $p$ 次幂，因为模 $\bar{\frakq}$ 的剩余类中，在 $\mathsf{P}$ 上线性无关的个数为四。

下列例子说明，定理 XIV 的这个最后类似物并不总成立。令 $\mathsf{P}$ 由把不定元 $\lambda$ 添加到模 $3$ 的剩余类域而得到，并以 $
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
$ 为基础，因而与上面一样，这里所考虑的是一个真准素理想。考虑到 $y_2^3+\lambda$ 也被 $\bar{\frakq}$ 整除，初等因子型等于 $
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3
$ 因而是一个素函数；但范数等于 $P^{(2)}$ 的平方，因为模 $\bar{\frakq}$ 有六个线性无关剩余类。因此这里不出现初等因子型的 $p^g$ 次幂。

第一个例子表明，在以非完美域为系数领域时，如同在代数数域中一样，可能出现高于一次的素理想，其中 $p^g$ 应称为该素理想的次数。后面的例子应理解为分歧理想的类似物：一个素数可以被某个素理想的较高幂，即被某个准素理想整除。因为如注 $^{10)}$ 所示，初等因子型对应于代数数域中可被一个理想整除的最小有理整数。

\subsection*{§\,7. 绝对素理想}

以 $\mathsf{P}$ 中元素为系数的素理想，若在 $\mathsf{P}$ 所能扩张到的代数闭域 $\mathsf{A}$ 中仍为素理想，则称为\emph{绝对素理想}。\footnote{众所周知，代数闭域是这样的域，其中\emph{一个}不定元的每个多项式都分解为线性因子。关于属于任意域的代数闭域的存在性和本质唯一性，见 Steinitz。} 相应地，设 ${P}$ 是以 $\mathsf{P}$ 中元素为系数的素函数，若 ${P}$ \NFolio{24}{259}在 $\mathsf{A}$ 中仍为素函数，则称为\emph{绝对素函数------绝对不可约多项式}。绝对素理想的刻画由下述定理给出：

\textbf{定理 XV.} \emph{一个绝对素理想的必要且充分条件是，它的初等因子型------可假定在 $u$ 中为整且本原------作为 $x$ 与 $u$ 的多项式成为绝对素函数。初等因子型同范数相同，因此该条件也可用范数来表述。}

证明时首先注意，一般地，范数和初等因子型在系数领域的代数扩张下保持。事实上，个别因子 $R^{(i)}$ 与 $E^{(i)}$ 分别定义为多项式意义下的最大公因子，而这一性质在系数领域的代数扩张下保持。因此，从 $\mathsf{P}$ 转到 $\mathsf{A}$，即改以完美域为系数领域时，$P^{(i)}$ 仍为 $\frakp$ 的初等因子型；因为由定义立即可见，每个代数闭域都是完美的。由定理 XIII，$\frakp$ 成为绝对素理想的必要且充分条件是，$P^{(i)}$ 相对于 $\mathsf{A}(u)$ 成为素函数；也就是说，若 $P^{(i)}$ 假定在 $u$ 中为整且本原，则它作为 $x$ 与 $u$ 的多项式为绝对素函数。同时，由定理 XIII，一旦取 $\mathsf{A}$ 为系数领域，$P^{(i)}$ 就同 $\frakp$ 的范数相同。因此由刚才所指出的事实，在 $\mathsf{P}$ 上同样成立。定理 XV 得证。

对于以（有限）代数数域 $\mathfrak K$ 中元素为系数的绝对素函数 ${P}$，有如下定理\footnote{A. Ostrowski：前引文（注 $^{21)}$）；第 296 页的引理。一个更简单的证明见 E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 第 26--33 页, 第 7 段。}：\emph{模} $\mathfrak K$ \emph{的每个素理想时，} ${P}$ \emph{仍为素函数，更确切地说仍为绝对素函数，至多有有限多个} $\mathfrak K$ \emph{的素理想例外}。把这个定理转移到绝对素理想，依赖于

\textbf{定理 XVI.} \emph{若作为系数领域不用域，而用（有限）代数数域 $\mathfrak K$ 的所有代数整数构成的环 $\mathfrak o^*$，则多项式理想的范数和初等因子型，在模 $\mathfrak K$ 的每个素理想时仍分别保持为范数和初等因子型，至多有有限多个 $\mathfrak K$ 的素理想例外。}

为证明，需要相对于 §\,1, 1 修改作为基础的多项式领域。令 $\bar{\mathfrak{J}}$ \NFolio{24}{260}由所有以 $\mathfrak o^*$ 中元素、即 $\mathfrak K$ 的代数整数为系数的 $y_1,\ldots,y_n$ 中多项式组成；令 $\mathfrak{J}$ 的系数领域为 $\mathfrak o^*[u]$，也就是所有以 $\mathfrak o^*$ 中元素为系数的 $u$ 中多项式。若 $\bar{\frakm}$ 是 $\bar{\mathfrak{J}}$ 中的理想，它通过 (1) 变成 $\mathfrak{J}$ 中的一个变换理想 $\frakm$。要证明在形成范数时，分母中只出现 $\mathfrak o^*[u]$ 中有限多个多项式；于是定理 XVI 直接推出。

为此，首先应指出，§\,1, 5 中用以形成个别范数的模表示（3），归结为以一个关于 $x_{i-1}$ 正则的多项式为模来约化 $x_{i-1}$ 的幂：$C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{较低项}$ \footnote{比较 H.-N., §\,4。} 这里可以假定 $C^{(i-1)}$ 的所有系数，特别是 $U_{i-1}$，都是 $\mathfrak o^*[u]$ 中的元素。由于这是 $x_1,\ldots,x_{i-1}$ 的逐次约化，关于 $x$ 为整的模表示除分母中的幂乘积 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ 外，也关于 $\mathfrak o^*[u]$ 为整。乘积 $U_1U_2\cdots U_n$ 作为 $u$ 中多项式，由其系数确定 $\mathfrak K$ 的一个理想 $\mathfrak r^*$，因而只被 $\mathfrak K$ 的有限多个素理想整除。若选择 $\frakp^*$ 不同于这些有限多个素理想，并使用模 $\frakp^*$ 的剩余类域作为系数领域，则通过把 $\mathfrak o^*$ 的每个数替换为其模 $\frakp^*$ 的剩余类，原来的模表示得以保持。

此外，由于范数和初等因子型只在相差 $\mathfrak o^*[u]$ 中因子的意义下确定，它们也可假定为相对于 $\mathfrak o^*[u]$ 被 $\frakm$ 整除。例如，在这一假定下设 $R^{(i)}=V_i(u)x_i^{l}+\hbox{较低项}$ 则在由 $C^{(i-1)}$ 确定的秩为 $\rho$ 的模 $\mathfrak M_{i-1}^*$ 的所有 $\rho$ 阶行列式的整除关系中，分母中除 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ 外只出现 $V_i$ 的幂。因此，若进一步选择 $\frakp^*$，使之不同于 $\mathfrak K$ 中那有限多个素理想（即由 $V_1V_2\cdots V_n$ 确定的 $\mathfrak K$ 中的理想的素因子），则在取模 $\frakp^*$ 的剩余类域为系数领域时，$R^{(i)}$ 仍为这些行列式的公因子，并且 $\mathfrak M_{i-1}^*$ 的秩得以保持，因为 $C^{(i)}$ 原是 $\mathfrak M_{i-1}^*$ 的一个 $\rho$ 阶行列式。最后还要选择 $\frakp^*$ 使 $R^{(i)}$ 在每种情况下仍为最大公因子。令 $D^{(i)}$ 遍历 $\mathfrak M_{i-1}^*$ 的所有 $\rho$ 阶行列式；按假设有 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$ 且这些 \NFolio{24}{261}$T^{(i)}$ 在多项式意义下没有含有 $x$ 的公因子。因此，由所有 $T^{(i)}$ 导出的理想含有一个多项式 $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{较低项},\ W_i\ne0$ 这里可假定 $G^{(i+1)}$ 关于 $x_{i+1}$ 正则，这一点从变换（1）与一个作用于 $x_{i+1},\ldots,x_n$、以新不定元为系数的同类变换的复合即可看出。因此，若再选择 $\frakp^*$，使之不同于整除由 $W_1W_2\cdots W_n$ 确定的 $\mathfrak K$ 中的理想的那有限多个素理想，则当使用模 $\frakp^*$ 的剩余类域作为系数领域时，$R_\frakm$ 的确保持为范数。完全相应地，可再进一步选择 $\frakp^*$，使 $E_\frakm$ 也保持为初等因子型。定理 XVI 得证。

由定理 XV 和 XVI，作为\emph{绝对素函数定理的推广}，并利用该定理，得到

\textbf{定理 XVII.} \emph{若 $\frakp$ 是一个以（有限）代数数域 $\mathfrak K$ 中代数整数为系数的绝对素理想，则模 $\mathfrak K$ 的每个素理想时，$\frakp$ 仍保持为素理想，更确切地说保持为绝对素理想，至多有有限多个 $\mathfrak K$ 的素理想例外。}

为证明，按定理 XVI 选取 $\frakp$ 的范数 $R_\frakp$，使它相对于 $\mathfrak o^*[u]$ 也被 $\frakp$ 整除。于是 $R_\frakp=T(u)P^{(i)}(x)$ 其中 $P^{(i)}(x)$ 可假定在 $u$ 中为整且本原。由定理 XV，$P^{(i)}$ 作为以 $\mathfrak K$ 中元素为系数的 $u$ 与 $x$ 中多项式，是绝对素函数。由绝对素函数定理，$P^{(i)}$ 在模 $\mathfrak K$ 的每个素理想时都保持这一性质，至多有有限多个 $\mathfrak K$ 的素理想例外。于是选取 $\frakp^*$ 不同于这些有限多个素理想，并由定理 XVI 也不同于 $\mathfrak K$ 的有限多个进一步素理想。则 $P^{(i)}$--其来自 $\mathfrak o^*$ 的系数被替换为模 $\frakp^*$ 的相应剩余类------在取模 $\frakp^*$ 的剩余类域为系数领域 $\mathsf{P}$ 时，成为 $\frakp$ 的范数；而这个范数是绝对素函数。于是以 $\mathsf{P}$ 为系数领域，$\frakp$ 由定理 XV 仍为绝对素理想。定理 XVII 得证。

\begin{center}
Göttingen，1923 年 5 月 8 日。\\[1em]
（1923 年 3 月 9 日收到。）
\end{center}

\PaperStart{25}{1924}{消去理论与理想论}\NFolio{25}{116}
\section*{25. 消去理论与理想论}

\begin{center}
J. Ber. d. DMV 33 (1924)，第 116--120 页
\end{center}

\setcounter{footnote}{0}

\begin{center}
1923 年 9 月 25 日在马尔堡所作的演讲。\srcfn{1)}{详述及文献说明见 Math. Ann. 90，并见一篇即将发表的论文。}\\[0.5em]
埃米·诺特（哥廷根）
\end{center}

在下文中，我想说明消去理论怎样能够完全平行于一元多项式的零点理论来建立；这个建立依托于 \emph{Hentzelt} 所给出的消去理论同域论方法------如 \emph{Steinitz} 所发展者------以及同我自己所发展出的理想论方法之间的联系。

我先在一元多项式的情形中勾画这个问题。作为系数领域，始终取一个固定域 $P$ 为基础；素函数等概念都相对于它来理解。这里可以把 $P$ 假定为 Steinitz 意义下抽象定义的域；不过在特殊情形中，它当然也可以同有理数域，或同所有复数的域------按照消去理论中从前普遍采用的假设------相重合。一元多项式的零点理论于是分成四个步骤：

1. \emph{分解定理}，它允许把问题化归为关于素函数的问题------即化归为关于在 $P$ 中不可约的多项式的问题。因为由 \[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\] --其中 $p(x)$ 表示不同的素函数，$q(x)$ 因而表示“最大准素函数”--可知，$a(x)$ 消失于所有且仅有的素函数 $p(x)$ 的零点。

2. \emph{为一个素函数 $p(x)$ 构造零点域。} 这样的零点域 $\mathfrak K=P(\alpha)$--其中 $\alpha$ 表示 $p(x)$ 的一个零点------按 \emph{Steinitz} 总可以构造为 $P$ \NFolio{25}{117}的一个扩张域，它同 $p(x)$ 的剩余类域 $(\mathfrak K)$ 同构。反过来，位于 $P$ 的某个扩张域中的每个零点域都同剩余类域 $(\mathfrak K)$ 同构；因此，零点域和剩余类域在抽象意义下是同一的。

3. \emph{在由 $p(x)$ 确定的 Galois 扩张域中把 $p(x)$ 分解为线性因子。} 通过重复第 2 点所给出的构造，就到达一个本质上唯一确定的 Galois 扩张域 $P(\alpha_1,\ldots,\alpha_m)$；这个域正好足以使 $p(x)$ 分裂为线性因子。

4. \emph{重数对于原多项式 $a(x)$ 的意义。} 根据 1、2、3，对于任意多项式 $a(x)$，零点问题以及相应的线性因子分解问题都已经解决。这时可以把各个准素函数 $q(x)$ 的次数------也就是模 $q(x)$ 后相对于 $P$ 线性无关的剩余类的个数------看作重数；因为在代数闭系数领域 $P$ 的情形中，$p(x)$ 都成为线性的，而这个个数恰好给出零点的重数。

现在我转向一般消去理论，也就是说，以所有以 $P$ 中元素为系数、关于 $x_1,\ldots,x_n$ 的多项式组成的领域 $\mathfrak{J}$ 为基础；于是消去理论可以定义为这个多项式领域中\emph{一个理想的零点理论}。这里我按通常方式把理想 $\mathfrak a$ 理解为这样一个多项式系：除 $f$ 和 $g$ 外也有 $f-g$，除 $f$ 外也有 $Af$ 属于 $\mathfrak a$，其中 $A$ 表示 $\mathfrak{J}$ 中任意多项式。所谓 $\mathfrak a$ 的零点，我指属于 $P$ 的某个扩张域的值系 $\alpha_1,\ldots,\alpha_n$，使得对每个属于该理想的多项式 $f$，都有 $f(\alpha)$ 消失。若 $f_1,\ldots,f_t$ 是 $\mathfrak a$ 的一个（总是存在的）理想基------也就是说，对 $\mathfrak a$ 中每个 $f$ 都有 $f=A_1f_1+\cdots+A_tf_t$--那么 $\mathfrak a$ 的零点显然同 $f_1,\ldots,f_t$ 的零点相同；反过来，由于每个有限多项式系都可以看作由它导出的理想的基，上面为消去理论所给出的零点定义同通常的定义一致，但避免了任意指定一个基所带来的困难。在一个变量的多项式的情形中，只涉及主理想，这个困难并不出现，因为基多项式在相差一个单位------即取自 $P$ 的一个量作为因子------的意义下唯一确定；不过即便在那里，理想观点也会给出更精确的理解。

消去理论现在相应于一个变量的情形分为四个步骤：

I. \NFolio{25}{118}\emph{分解定理}--把一个理想表示为最大准素分量--，它允许把问题化归为关于素理想的问题。这里，一个理想称为素理想，如果它只有在整除至少一个因子时才整除一个乘积；称为准素理想，如果它整除一个乘积时，整除至少一个因子或每个因子的某个幂。对每个准素理想 \protect\Example{80}$\mathfrak q$，有且仅有一个相伴素理想 $\mathfrak p$，它是 $\mathfrak q$ 的因子，并且它的某个幂可被 $\mathfrak q$ 整除。存在作为最小公倍数的表示：\[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\] 这里 $\mathfrak q$ 是最大准素分量；也就是说，每个 $\mathfrak q$ 都是准素的，但任意两个 $\mathfrak q$ 的最小公倍数不是准素的。此外，可以不失一般性地假定没有任何 $\mathfrak q$ 整除其余者的最小公倍数，也就是没有任何 $\mathfrak q$ 可以简单地删去；$\mathfrak p$ 是各个 $\mathfrak q$ 的相伴素理想。现在，虽说 $\mathfrak q$ 本身并非由 $\mathfrak a$ 唯一确定，但------这正是一个变量情形的类似物所在------它们的相伴素理想 $\mathfrak p$ 却由它唯一确定；并且由于每个 $\mathfrak p$ 都是 $\mathfrak a$ 的一个因子，而反过来各 $\mathfrak p$ 的某个幂乘积可被 $\mathfrak a$ 整除，所以理想的零点同其相伴素理想的零点相一致。

II. \emph{为一个素理想 $\mathfrak p$ 构造零点域。} 按定义，模素理想的剩余类组成一个没有零因子的环；只要 $\mathfrak p$ 不同于单位理想，这个环就至少含有一个不同于零元素的元素。因此，通过形成商，可以把这个环扩张为 $\mathfrak p$ 的剩余类域 $(\mathfrak K)$。总可以构造 $P$ 的一个扩张域 $\mathfrak K$，它同 $(\mathfrak K)$ 同构，并且成为 $\mathfrak p$ 的零点域；也就是说，$\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$，其中 $\alpha_1,\ldots,\alpha_n$ 表示 $\mathfrak p$ 的一个零点。这里 $\mathfrak K$ 相对于 $P$ 的超越次数为 $k(0\leqq k<n)$，因而含有 $k$ 个相对于 $P$ 代数无关的元素；而任意 $(k+1)$ 个元素相对于 $P$ 都成为代数相关。反过来，每个位于 $P$ 的某个扩张域中、超越次数为 $k$ 的零点域，都同剩余类域 $(\mathfrak K)$ 同构；因此，超越次数为 $k$ 的零点域和剩余类域在抽象意义下是同一的。

III. \emph{在由 $\mathfrak p$ 确定的 Galois 扩张域中把 $\mathfrak p$ 的范数分解为线性因子。} 若把变量 $x_1,\ldots,x_n$ 看作由原变量 $y_1,\ldots,y_n$ 通过以不定元为系数的线性变换生成，则可把超越次数为 $k$ 的零点域 $\mathfrak K$ 看作 $P(x_{i+1},\ldots,x_n)$ 的有限代数扩张域（$(k=n-i)$）。于是可以转到 \NFolio{25}{119}$\overline{\mathfrak K}$ 关于 $P(x_{i+1},\ldots,x_n)$ 的 Galois 扩张域；在其中，带有零点 $\alpha_i$ 的素函数 $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ 分裂为线性因子。当回到原变量 $y$ 时，这个素函数 $P^{(i)}$ 起基本方程的作用；因为 $\alpha_i$ 等于基本型 $u_1\beta_1+\cdots+u_n\beta_n$，其中 $\beta$ 表示 $y$ 中的一个零点系，它代数地依赖于参数 $x_{i+1},\ldots,x_n$；于是线性因子的分解给出对所有零点的乘积。但素函数 $P^{(i)}$ 或其某个幂，也可以看作 $\mathfrak p$ 的范数 $N(\mathfrak p)$：这是通过把 $\mathfrak p$ 看成 $x_1,\ldots,x_{i-1}$ 的幂乘积中的线性型模，把 $P(x_{i+1},\ldots,x_n)$ 取作系数领域以代替 $P$，并把范数定义为所有初等因子的乘积来实现的------其中只有有限多个初等因子不同于单位。若系数领域 $P$ 是完美域，则总有 $N(\mathfrak p)$ 等于 $P^{(i)}$；若为非完美域，则范数可能成为 $P^{(i)}$ 的一个幂。

IV. \emph{原来理想的范数以及重数的意义。} 相应地，若把理想 $\mathfrak a$ 逐次看作 $x_1,\ldots,x_{i-1}$ 的幂乘积中的线性型模（$(i=1,2,\ldots n)$），则可以证明，在以 $P(x_{i+1},\ldots,x_n)$ 为基础时，这个模每次只有有限多个不同于单位的初等因子；这是一个有限性条件，它是理想基存在的推论。每次这些有限多个初等因子的乘积给出个别范数；而范数 $N(\mathfrak a)$ 定义为所有个别范数的乘积。$N(\mathfrak a)$ 的最大准素因子 $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ 同 $\mathfrak a$ 的相伴素理想 $\mathfrak p$ 一一对应，并且对应方式为：$Q^{(i)}$ 成为 $P^{(i)}$ 的一个幂，其中 $P^{(i)}$（或在必要时 $P^{(i)}$ 的一个幂）表示 $\mathfrak p$ 的范数 $N(\mathfrak p)$。于是得到一个分解 \[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\] --其中在必要时，要用最高初等因子 $E(\mathfrak p)=P^{(i)}$ 代替 $N(\mathfrak p)$--这样，按照 I、II、III，就为 $\mathfrak a$ 的所有零点完成了范数分解为线性因子。对应于 $\mathfrak a$ 的单个素理想 $\mathfrak p$ 的零点，其重数可以看作 $Q^{(i)}$ 的次数；这个次数可以解释为相对于 $P(x_{i+1},\ldots,x_n)$ 线性无关的剩余类个数。更确切地说，这里涉及的是某些由 $\mathfrak p$ 和更高维数的素理想唯一确定的分解孤立分量的剩余类：即 $(i-1)$ 级基本理想模由 $\mathfrak p$ 所确定的 $i$ \NFolio{25}{120}级基本理想分量所得的剩余类；后一分量以 $\mathfrak p$ 以及所有更高维数的素理想为相伴素理想，而前一分量只以更高维数的素理想为相伴素理想。

若在这里也转到主理想，就得到\emph{一元情形的完整归入}。这时，第 1 点所给出的分解------按照把 $a(x)$ 看作基多项式还是看作范数------分裂为两个分开的分解：其一，是按 I 把主理想表示为最大准素分量的最小公倍数，在这里这等于把它表示为素理想幂的乘积；其二，是按 IV 把范数分解为各个素理想范数的幂的乘积。按第 2 点构造零点域时，实际上涉及的是由 $p(x)$ 定义的素理想的零点域；而在第 3 点中被分解为线性因子的是范数。按第 4 点给出的重数定义被纳入 IV 中给出的定义之下，因为零级基本理想等于单位理想，而一元情形中的一级基本理想已经等于理想本身。

\emph{归入通常的消去理论}则由如下事实给出：理想的范数具有结式意义。在这种理解下，消去理论的旧问题因此成为多项式领域的理想论的一部分，而且正是这样一部分：除了理想的分解定理之外，它还处理这些理想的范数分解以及两种分解之间的联系。

\begin{center}
（1923 年 10 月 19 日收到。）
\end{center}

\PaperStart{26}{1924}{代数数域中理想论的抽象构造}\NFolio{26}{102}
\section*{26. 代数数域中理想论的抽象构造}

\begin{center}
J. Ber. d. DMV 33 (1924)，第 102 页
\end{center}

4. E. Noether（哥廷根）：\emph{代数数域中理想论的抽象构造}

\protect\Example{14}\protect\Example{15}这里给出了若干抽象性质；它们同代数数域中的理想论完全等价，因而刻画出所有拥有这种理想论的环。这些环是具有单位元且无零因子的环，在其中双链条件成立------每一条由理想组成的因子链都在有限步后中止，同样，模每个不同于零理想的理想的每一条倍数链也都在有限步后中止------并且这些环相对于它们的分式域是代数整闭的。若去掉后一假设，则得到关于有限阶中理想论的若干定理，其中一部分已见于 \protect\Example{109}\protect\Example{100}Dedekind（第 3 版），但未给出证明。

详述将发表于 Mathematische Annalen。

\PaperStart{27}{1925}{理想论中的 Hilbert 数}\NFolio{27}{101}
\section*{27. 理想论中的 Hilbert 数}

\begin{center}
J. Ber. d. DMV 34 (1925)，第 101 页
\end{center}

--- E. Noether：理想论中的 Hilbert 数。所谓 Hilbert 数，通常指同理想的剩余类计数有关的那些数。Hilbert \protect\Example{7}本人在他的“特征函数”中给出了一个函数；对于多项式领域的理想，这个函数从某个界限起给出线性无关剩余类的精确数目。对于较低的次数，Macaulay 用一个生成函数补充了这个函数，而 Ostrowski 能够将该生成函数显式求值。不过，Macaulay 还给出了另一类数；事实证明，由于这类数可以抽象地加以把握，它们对于一般理想论最为本质。按照一般分解定理，只需对准素理想 $\mq$ 给出定义。这里涉及的是相对于相伴素理想 $\mpideal$ 的剩余类域而言线性无关的剩余类数。这些数分解为若干子系统，每个子系统分别由 $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$ 的不可约分量数给出。第 $i$ 个子系统的数目，也可由一条从 $\mq/\mpideal^i$ 走向 $\mq/\mpideal^{i-1}$ 的合成列的项数来刻画。总合成列及其 Hilbert 数，构成了在一般情形中------例如在一个代数数域的有限阶中------不再有效的那种把准素理想表示为素理想幂的等价替代物。

\PaperStart{28}{1925}{群特征标与理想论}\Example{38}\NFolio{28}{144}
\section*{28. 群特征标与理想论}

\begin{center}
J. Ber. d. DMV 34 (1925)，第 144 页
\end{center}

3. E. Noether（哥廷根）：\emph{群特征标与理想论}

Frobenius 的群特征标理论------也就是有限群表示的理论------被理解为一个完全可约环，即群环，的理想论。因此，一般地发展了完全可约环在加法分解下的同构定理；把它表示为直接不可分的单纯理想的直和时，这种表示在同构意义下唯一，并且属于同一个双边理想的不可分单边理想彼此同构。因此，若把同构的理想合并为一类，则不同的不可分理想类的数目，正好等于双边不可分理想的数目。

专门化到超复量的完全可约系统------特别是群环------时，不可分理想类和不可约表示类彼此一一对应。进一步，双边不可分理想和特征标相互对应；而一个双边理想的加法不可分分量的数目，等于这些不可分理想的秩。这样，Frobenius 理论就被纳入了这一框架。

详述将发表于 Math. Ann.

\PaperStart{29}{1926}{特征为 p 的有限线性群的不变量的有限性定理}\NFolio{29}{28}
\section*{29. 特征为 $p$ 的有限线性群的不变量的有限性定理}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926，第 28--35 页
\end{center}

\setcounter{footnote}{0}

\begin{center}
作者\\[0.5em]
\textbf{埃米·诺特}（哥廷根）\\[1em]
由 R. Courant 在 1926 年 7 月 30 日的会议上提交。
\end{center}

下面证明：有限线性代换群不变量的著名有限性定理\PairedNote{\Here-p29-p28-n1}{1)}{关于一个初等的有限性证明，参见 E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916), 第 89--92 页.} 在把通常的数域改为任意域作为系数领域时仍然成立------因而尤其适用于特征为 $p$ 的域。\PairedNote{\Here-p29-p28-n2}{2)}{关于域论概念，参见 E. Steinitz, Algebraische Theorie der Körper. J. f. M., 137 (1910), 第 167--309 页。特征见 §\,4，根域见 §\,12，分式域见 §\,3。} 不过，一旦群的阶可被 $p$ 整除，已知的有限性证明便失效；必须引入更深的算术事实，也就是下面这个此前只在特征零情形已知的

\emph{有限性判别准则}\PairedNote{\Here-p29-p28-n3}{3)}{参见 E. Noether, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver. 32 (1923), 第 177--184 页, 第 3 段, 定理 4 以及那里列出的文献。在该判别准则的最后一句中，误写为“关于 $\mathfrak R$ 的模基”（整量的基本系），而不是“关于 $\mathfrak R$ 的某个子环”。}：一个由多项式------更一般地，由有理函数------构成、系数取自一个域的整环 $\mathfrak J$，当且仅当 $\mathfrak J$ 中含有一个有限子环 $\mathfrak R$，使得 $\mathfrak J$ 代数整地依赖于 $\mathfrak R$ 时，是有限的。于是 $\mathfrak R$ 的每一个整性基，都可由 $\mathfrak J$ 关于 $\mathfrak R$ 的某个子环的一个模基补充为 $\mathfrak J$ 的一个整性基。

这个判别准则------它本身也有独立的意义------依赖于有理基的存在，以及这样一个事实：在过渡到一个有限扩张的整量时，因子链条件仍然成立。第二个定理已由 \NFolio{29}{29}\protect\Example{101}Artin 和 v. d. Waerden 在前一篇札记中对任意特征证明，不过只是在原来的领域满足某种有限性前提时；在有限群情形中这个前提成立（根环给出一个有限扩张）。对于有理基的存在，我给出一个以任意域为系数领域都有效的证明；由此便能在上述限制下证明有限性判别准则。

对于有限群的不变量，有限性判别准则之所以满足，依据的是对称函数原理。然而，在特征零情形，Galois 预解式的系数已经给出整性基；而在一般情形，它们只生成有限性判别准则所要求的有限子环。由这个有限子环的存在，按同样的推理可推出“相对”不变量和“模”不变量的有限性。

这里考察的不变量，作为特殊情形，包括 Dickson 及其学派\PairedNote{\Here-p29-p29-n1}{1)}{参见 Dickson, On Invariants and the theory of Numbers. The Madison Colloquium 1913。较新的文献见此后出版的 Transactions of the American Mathematical Society 各卷。} 所处理的“模 $p$ 射影不变量”。在这里，有限性定理此前虽已对模不变量成立，却尚未对一般的“形式”不变量得到证明。

\subsection*{§\,1. 有限性判别准则}

1. \emph{有理基存在定理。第一种表述：}由 $n$ 个不定元的有理函数组成、系数来自一个域 \(\mathsf{P}\) 的每个系统 $S$，都有一个\emph{有限有理基}；也就是说，系统中存在有限多个函数，使得系统中的每个函数都能用这有限多个函数以 $\mathsf{P}$ 中的系数有理地表示。

\emph{第二种表述：}设 $\mathfrak K$ \protect\Example{112}是 $\mathsf{P}$ 与 $\mathsf{P}(x_1,\ldots,x_n)$ 之间的一个中间域------其中 $x_1,\ldots,x_n$ 表示不定元------且超越次数为 \protect\Example{103}$t\leqq n$；设 $y_1,\ldots,y_t$ 是 $\mathfrak K$ 中的一个不可约组\PairedNote{\Here-p29-p29-n2}{2)}{按 Steinitz 的说法，一个组称为不可约，是指它由代数无关函数组成。一个组称为超越次数为 $t$，是指它至少含有一个由 $t$ 个元素组成的不可约组，但不含有元素更多的不可约组。关于下面使用的不可约组的简单定理，参见 Steinitz, §\,22。}。那么 $\mathfrak K$ 是 $\mathsf{P}(y_1,\ldots,y_t)$ 的\emph{有限}代数扩张。

这两种表述事实上等价。只需对所有中间域证明有理基的存在即可；因为由一个系统 $S$ \NFolio{29}{30}导出的域是这样一个中间域 $\mathfrak K$，而它的有理基立即给出 $S$ 的有理基，这是因为 $\mathfrak K$ 的每个元素都是 $S$ 中有限多个函数的有理组合。另一方面，由第二种表述可知，$\mathfrak K$ 中任意一个不可约组 $y_1,\ldots,y_t$，再加上表征 $\mathfrak K$ 为 $\mathsf{P}(y_1,\ldots,y_t)$ 有限扩张的有限多个函数，就给出这样一个有理基。反过来，如果按第一种表述给出了 $\mathfrak K$ 的一个有理基，那么按超越次数的定义，每个基元素都必定代数依赖于 $\mathsf{P}(y_1,\ldots,y_t)$；于是 $\mathfrak K$ 就由此被表征为 $\mathsf{P}(y_1,\ldots,y_t)$ 的有限代数扩张。

下面在\emph{第二种表述}下证明该定理。先设 $\mathfrak K$ 与 $\mathsf{P}(x_1,\ldots,x_n)$ 具有相同的超越次数 $n$；设 $y_1,\ldots,y_n$ 是 $\mathfrak K$ 中的一个不可约组，因而也是 $\mathsf{P}(x_1,\ldots,x_n)$ 中的一个不可约组。由于 $y_1,\ldots,y_n$ 的超越次数为 $n$，每个 $x_i$ 都在 $\mathsf{P}(y_1,\ldots,y_n)$ 上代数；所以 $\mathsf{P}(x_1,\ldots,x_n)$，从而其中间域 $\mathfrak K$，成为 $\mathsf{P}(y_1,\ldots,y_n)$ 的有限代数扩张。

现在设 $t<n$；将 $x$ 的编号选定，使得 $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ 构成 $\mathsf{P}(x_1,\ldots,x_n)$ 中的一个不可约组。于是 $x_{t+1},\ldots,x_n$ 关于 $\mathsf{P}(y_1,\ldots,y_t)$ 不可约，并且由代数依赖的传递律，也关于 $\mathfrak K$ 以及 $\mathsf{P}(y_1,\ldots,y_t)$ 与 $\mathfrak K$ 之间的每个中间域 $\mathfrak M$ 不可约。这就是说，$\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$ 以及 $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$，分别成为 $\mathfrak K$ 以及 $\mathfrak M$ 的纯超越扩张；因而 $\overline{\mathfrak K}$ 中每个不属于 $\mathfrak K$ 的元素都关于 $\mathfrak K$ 超越，同样，$\overline{\mathfrak M}$ 中每个不属于 $\mathfrak M$ 的元素都关于 $\mathfrak M$ 超越。再令 $\overline{\mathsf{P}}$ 等于纯超越扩张 $\mathsf{P}(x_{t+1},\ldots,x_n)$；于是 $y_1,\ldots,y_t$ 关于 $\overline{\mathsf{P}}$ 不可约。

现在，把 $\overline{\mathsf{P}}$ 作为系数领域，就可以把证明归结到上面已经处理过的情形。由 $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$ \PairedNote{\Here-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ 表示：$\mathsf{P}$ 包含在 $\mathfrak K$ 中，因而是 $\mathfrak K$ 的子域。} 可推出 $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$ 其中 $\overline{\mathfrak K}$ 关于 $\overline{\mathsf{P}}$ 的超越次数为 $t$，与 $\overline{\mathsf{P}}(x_1,\ldots,x_t)$ 相同。因此，$\overline{\mathfrak K}$ 以 $\overline{\mathsf{P}}$ 为系数领域，有一个有限有理基，记为 $y_1,\ldots,y_t; z_1,\ldots,z_s$。这里 $z$ 可以选自 $\mathfrak K$，因为 $\overline{\mathfrak K}$ 是 $\mathfrak K$ 与 $\overline{\mathsf{P}}$ 的合成域。还需证明 $\mathfrak K$ 等于 $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$。$\mathfrak M$ 是 $\mathsf{P}(y_1,\ldots,y_t)$ 与 $\mathfrak K$ 之间的一个中间域；所以 $\mathfrak K$ 的每个元素都关于 \NFolio{29}{31}$\mathfrak M$ 代数。另一方面，$\overline{\mathfrak M}$ 等于 $\overline{\mathfrak K}$，因而 $\mathfrak K$ 包含在 $\overline{\mathfrak M}$ 中。于是 $\mathfrak K$ 成为 $\mathfrak M$ 与 $\overline{\mathfrak M}$ 之间的中间域；又由于 $\overline{\mathfrak M}$ 中每个不属于 $\mathfrak M$ 的元素都关于 $\mathfrak M$ 超越，所以 $\mathfrak K$ 必然与 $\mathfrak M$ 相同。

\emph{推论：}若 $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$，并且 $\mathfrak L$ 关于 $\mathfrak K$ 代数，则 $\mathfrak L$ 是\emph{\(\mathfrak K\) 的有限代数扩张}。因为 $\mathfrak L$ 的一个有理基中的每个元素于是都关于 $\mathfrak K$ 代数；从而 $\mathfrak L$ 被表征为 $\mathfrak K$ 的有限扩张。

2. \emph{有限性判别准则的证明。}这个条件显然是必要的；因为如果 $\mathfrak J$ \protect\Example{49}是有限整环，那么 $\mathfrak J$ 本身就可看作判别准则中出现的有限子环 $\mathfrak R$。

若系数域具有特征 $p$，这个条件在\emph{根域 \(\mathsf{P}^{1/p}\) 是系数域的有限扩张这一前提}\PairedNote{\Here-p29-p31-n1}{1)}{见第 28 页脚注 2。} 下是充分的；而在特征零情形，不需要任何限制性前提。为了证明这一点，需要证明 $\mathfrak J$ 关于 $\mathfrak R$ 的某个子环有一个有限模基。

令 $\mathfrak K$ 表示 $\mathfrak R$ 的分式域\hyperlink{\Here-p29-p31-n1}{\srcfnmark{1)}}，令 $\mathfrak L$ 表示 $\mathfrak J$ 的分式域。这些分式域存在，因为这里所涉及的是无零因子环；并且有 $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$ 因此，由 1. 下的推论，$\mathfrak L$ 是 $\mathfrak K$ 的\emph{有限}代数扩张域；又按假设，$\mathfrak J$ 中每个元素都在 $\mathfrak R$ 上整，于是 $\mathfrak J$ 是由 $\mathfrak L$ 中所有在 $\mathfrak R$ 上整的元素组成的环 $\mathfrak S$ 的子环。但是，由于并未假设 $\mathfrak R$ 在 $\mathfrak K$ 中整闭，有限扩张下因子链条件仍成立这一事实不能直接引用。必须先过渡到 $\mathfrak R$ 的一个同样有限的子环 $\mathfrak T$，使得这种整闭性成立。

先假设系数领域 $\mathsf{P}$ 含有无穷多个元素。那么可从 $\mathfrak R$ 中选出一个不可约组 $g_1(x),\ldots,g_t(x)$，使得 $\mathfrak R$，从而 $\mathfrak J$，在 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$ 上整。事实上，设 $f_1(x),\ldots,f_k(x)$ 是按假设存在的 $\mathfrak R$ \NFolio{29}{32}的整性基；若它们不构成不可约组，则在必要地重新编号之后，设 $F(f_k;f_1,\ldots,f_{k-1})=0$ 是 $f_k$ 所满足的一个关系。若把 $f_1,\ldots,f_{k-1}$ 替换为 \[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\] 则当 $t_i$ 取为不定元时，$f_k$，从而也包括 $f_1,\ldots,f_{k-1}$，都在这些新函数上整；由于 $\mathsf{P}$ 有无穷多个元素，可把 $t_i$ 特殊化为 $\mathsf{P}$ 中的元素，使这种整依赖保持。于是经过有限多步，并利用整依赖的传递律，就得到所求的环 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{\Here-p29-p32-n1}{1)}{参见 Hilbert, Über die vollen Invariantensysteme, §\,1. Math. Ann. 42 (1893), 第 313--373 页.}。此时 $\mathfrak L$ 是 $\mathfrak T$ 的分式域 $\mathsf{P}(g_1(x),\ldots,g_t(x))$ 的有限扩张域，而由 $\mathfrak L$ 中所有在 $\mathfrak R$ 上整的元素组成的环 $\mathfrak S$，与由 $\mathfrak L$ 中所有在 $\mathfrak T$ 上整的元素组成的环相同。

在 $\mathfrak T$ 中，因子链条件对所有理想的系统成立，并且 $\mathfrak T$ 在其分式域中整闭；二者都因为 $\mathfrak T$ 同构于 $t$ 个不定元的多项式领域。由 $\mathsf{P}^{1/p}$ 关于 $\mathsf{P}$ 有限这一假设，还可推出 $\mathfrak T^{1/p}$ 关于 $\mathfrak T$ 有限\PairedNote{\Here-p29-p32-n2}{2)}{参见引言中引用的 Artin--v. d. Waerden 札记。}。因此，在 $\mathfrak S$ 中，因子链条件对所有 $\mathfrak T$-模的系统成立；特别地，$\mathfrak J$ 作为 $\mathfrak S$ 中包含 $\mathfrak T$ 的一个子环，有一个有限 $\mathfrak T$-模基\hyperlink{\Here-p29-p32-n2}{\srcfnmark{2)}}。此外，如果 $\mathfrak L$ 是 $\mathsf{P}(g_1(x),\ldots,g_t(x))$ 的第一类扩张，则 $\mathfrak J$ 的有限 $\mathfrak T$-模基的存在不再需要对系数领域 $\mathsf{P}$ 作任何限制性前提；因此特别是在 $\mathsf{P}$ 具有特征零时总是成立。\PairedNote{\Here-p29-p32-n3}{3)}{例如参见 E. Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, §\,3. Math. Ann. 96 (1926), 第 26--61 页.}

设 $h_1(x),\ldots,h_s(x)$ 是 $\mathfrak J$ 的一个 $\mathfrak T$-模基；那么对 $\mathfrak J$ 中任意 $f(x)$ 的表示 $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$（其中 $A$ 作为 $\mathfrak T$ 的元素，表示 $g$ 中的多项式）表明，$g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ 构成所求的整性基。

若域 $\mathsf{P}$ 只含有有限多个元素，那么通过添加一个不定元 $u$------也就是一个关于 $\mathfrak J$ 超越的元素------所得的域 $\mathsf{P}(u)$ 仍含有无穷多个元素。因此，环 $\mathfrak J(u)$ \protect\Example{48}以 $\mathsf{P}(u)$ 为系数领域有一个有限整性基；并且由于 $\mathfrak J(u)$ 是 $\mathfrak J$ 与 $\mathsf{P}(u)$ \NFolio{29}{33}的合成环，这个基可以通过按 $u$ 的幂分解而从 $\mathfrak J$ 中选出，不过 $\mathfrak J$ 的基元素 $g_i$ 现在将不再构成不可约组。这样，$\mathfrak T$ 中每个多项式 $f(x)$ 都有一个表示 $C(u)f(x)=G(u,g_i,h_i)$ 其中 $C(u)$ 表示 $\mathsf{P}[u]$ 中一个非零多项式，而 $G$ 关于 $u,g_i,h_i$ 是整的。比较 $u$ 的某个适当幂的系数，就表明 $g_i(x)$ 与 $h_i(x)$ 给出 $\mathfrak J$ 的一个整性基。于是\emph{有限性判别准则已在一般情形中得到证明}。

\subsection*{§\,2. 不变量的有限性}

1. 所谓\emph{特征为 \(p\) 的有限线性群}，是指由 $h$ 个线性代换 $A_1,\ldots,A_h$ 组成的一个群 $\mathfrak H$，这些代换的行列式非零，且系数来自特征为 $p$ 的一个域 $\mathsf{P}$。这里 $A_k$ 表示线性代换 \[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n
\] 或者简记为 $(x^{(k)})=A_k(x)$。群 $\mathfrak H$ 因而把带有元素 $x_1,\ldots,x_n$ 的组 $(x)$ 变为带有元素 $x_1^{(k)},\ldots,x_n^{(k)}$ 的各组 $(x^{(k)})$。由于 $A_1,\ldots,A_h$ 中必须包含恒等变换，各组 $(x^{(k)})$ 中也包含组 $(x)$。

所谓该群的一个\emph{整有理（绝对）不变量}，是指 $x_1,\ldots,x_n$ 的一个这样的整有理函数------系数来自 $\mathsf{P}$\PairedNote{\Here-p29-p33-n1}{1)}{这并不限制一般性，因为任意一个系数来自某个特征为 $p$ 的域的不变量------为了定义这些不变量，该域必须与 $\mathsf{P}$ 有一个共同的包域------都可以线性地分解为有限多个系数来自 $\mathsf{P}$ 的不变量。一般情形中，只需把系数表示为关于 $\mathsf{P}$ 线性无关的那些系数；于是，不变性就在这些独立系数中恒等地成立。}------它在应用 $A_1,\ldots,A_h$ 时恒等地保持不变。因此，各组 $(x^{(k)})$ 的所有对称函数------系数来自 $\mathsf{P}$------都属于这些不变量。反过来，对每一个这样的不变量都有 \[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{或}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\] 由此可知，在群的阶 $h$ 不被特征整除的情形------因而特别是在特征零情形------各组 $(x^{(k)})$ \NFolio{29}{34}的、系数来自 $\mathsf{P}$ 的对称函数已经穷尽所有不变量。由于这些对称函数有一个有限整性基，在这种情形下有限性证明就完成了；同时，整性基给出为 Galois 预解式\PairedNote{\Here-p29-p34-n1}{1)}{见第 28 页脚注 1。} 的系数系统 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$：\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. 在 $h$ 能被 $p$ 整除的情形，并不必然每个群不变量都是各组 $(x^{(k)})$ 的对称函数，因为现在不能再由 $h\cdot f(x)$ 推出 $f(x)$。但是，由有限多个不变量 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$------即 Galois 预解式的系数------导出的环 $\mathfrak R$，构成所有不变量的系统 $\mathfrak J$ 的一个有限子环；还需证明，$\mathfrak J$ 关于 $\mathfrak R$ 满足有限性判别准则的前提。

首先，不失一般性\PairedNote{\Here-p29-p34-n2}{2)}{见第 33 页脚注。}，可把由全部代换系数 $a_{\mu\nu}^{(k)}$ 导出的 $\mathsf{P}$ 的子域 $\overline{\mathsf{P}}$ 作为系数领域。这个由有限多个元素导出的域，是由向素域添加有限多个代数元素或超越元素而得到的；并且由于素域是完美的，遂有 $\overline{\mathsf{P}}^{1/p}$ 关于 $\overline{\mathsf{P}}$ 有限。\PairedNote{\Here-p29-p34-n3}{3)}{见第 32 页脚注 2。}

还要证明 $\mathfrak J$ 在 $\mathfrak R$ 上整。按 1.，在 $h$ 个组 $x^{(k)}$ 中也出现原来的 $x_1,\ldots,x_n$；因此，当 $z=u_1x_1+\cdots+u_nx_n$ 时，Galois 预解式 $\Phi(z,u)$ 关于 $u$ 恒等为零。每次把除 $u_i$（令它等于单位）外的所有 $u$ 特殊化为零，就得到一个关系 \[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\] 它表明每个 $x_i$ 都在 $\mathfrak R$ 上整。于是对于 $x$ 中任意多项式也同样成立；特别地，$\mathfrak J$ 在 $\mathfrak R$ 上整。因此有限性判别准则的前提满足，\emph{不变量的有限性得证}。

3. 还应指出，同样的推理给出\emph{相对不变量与模不变量的有限性}。一个多项式 $f(x)$ 称为该群的\emph{相对不变量}，如果所有 \NFolio{29}{35}$f(x^{(k)})$ 与 $f(x)$ 都只相差一个取自 $\overline{\mathsf{P}}$ 的非零因子。绝对不变量的系统------特别是由 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ 导出的环 $\mathfrak R$------因而构成由所有相对不变量导出的环的一个有限子环；并且如上所述，关于 $\mathfrak R$ 的有限性判别准则前提满足。

一个多项式 $f(x)$ 称为该群的\emph{模不变量}，如果对于取自 $\overline{\mathsf{P}}$ 的每个特殊值系 $x_1=\alpha_1,\ldots,x_n=\alpha_n$，$f(x)$ 都等于 $f(x^{(k)})$。每个绝对不变量同时也是模不变量；但如果 $\overline{\mathsf{P}}$ 只含有有限多个元素，反过来则未必成立。在这里，关于由 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ 导出的子环 $\mathfrak R$，有限性判别准则的前提同样满足。

\PaperStart{30}{1927}{代数数域与代数函数域中理想论的抽象构造}\NFolio{30}{26}

\section*{30. 代数数域与代数函数域中理想论的抽象构造}
\noindent\emph{Math. Ann. 96 (1927)，第 26--61 页}

\setcounter{footnote}{0}

\begin{center}
作者\\[0.5em]
埃米·诺特（哥廷根）
\end{center}

\protect\Example{111}下面给出所有这些环的一个抽象刻画：它们的理想论同代数数域中全体整量的理想论一致；也就是说，它们的理想都能唯一地表示为素理想的幂的乘积。属于这些环的最著名例子，还包括一个不定元的代数函数域中全体整量的环；更一般地，当有多个不定元时，只要同 \protect\Example{28}Kronecker \protect\Example{83}一样限制在最高维数的理想上，也就是过渡到某个分式环，即泛函领域，也属于这种情形。

对于作为基础的交换环，与这个理想论完全等价的公理如下：\footnote{关于理想论基本概念的定义，可参见 E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 第 24--66 页（下文引用为 Idealtheorie）。顺便说，最本质的概念也会在本文中，特别是在 §§\,1, 4, 5 中，作简短表述。为求完整，其中也收入了一些对本文直接目的并非必要的内容。}

\begin{description}
\item{[}I. 因子链条件：] 每一条由理想组成的链，只要其中每个理想都是前一理想的真因子，就在有限步后中止；换言之，对每条由理想组成的因子链，都有一个指标，从该指标起所有理想都相等。
\item{[}II. 模每个不同于零理想的理想的倍数链条件：] 每一条由理想组成的链------其所有理想都是某个固定的、不同于零理想的理想的因子------只要其中每个理想都是前一理想的真倍数，就在有限步后中止。
\item{[}III.] 乘法单位元的存在。
\item{[}IV.] 无零因子的环。
\item{[}V. \protect\Example{82}分式域中的整闭性：] \protect\Example{31}分式域中每个关于该环为整的元素都属于该环。
\end{description}

\NFolio{30}{27}从这些公理出发，我一步一步发展出限制越来越强的理想论，直到得到所要求的那个理想论；反过来，我也证明，在那里所有这些公理事实上都满足。

由因子链条件 I 可推出，正如我（Idealtheorie §\,4）已经证明的，一个理想可以表示为有限多个属于不同素理想的准素理想的最小公倍数。我在这里简短重复这个证明（§\,6），因为使用理想商的概念可以使它简化，并且因为我要更正一个疏漏：原来的证明在某处使用了并未假设的乘法单位元的存在。\footnote{P. Urysohn 提醒我注意到这个疏漏；不过我对证明所作的修改比这里给出的版本稍繁。这里的版本出自 E. Artin。他早先已经自行补上了这个缺口，并且也独立于我想到了用理想商作简化。--另一个简化避免了引入“约化表示”；我取自 W. Krull 的一个相关问题：Algebraische Theorie der Ringe III, Math. Ann. 92 (1924), 第 181--213 页, 定理 I。}

倍数链条件的假设导致（§\,7）这样的结果：在模每个不同于零理想的理想所得的剩余类环中，除包含所有元素的单位理想外，一个素理想不能有真因子。由此，这些理想的准素分量就唯一确定，但属于单位理想的那些除外。这个结果以稍弱的形式已见于 Masazo Sono；\footnote{On the Reduction of Ideals. Memoirs of the College of Science, Kyoto University, Series A, 7 (1924), 第 191--204 页。} 他假设剩余类环中存在合成列，这同该环中的“双链条件”等价；我在最后（§\,10）会简短说明这一点。所谓双链条件，我指的是因子链条件和倍数链条件同时成立，并且不再限制于不同于零理想的理想。

若再满足公理 III--单位元的存在------则单位理想不会作为相伴素理想出现；因此准素分量唯一确定；它们两两互素，而且它们的最小公倍数等于它们的乘积。公理 I, II, III 对代数数域的所有有限阶都成立；在这里，Dedekind（Dirichlet--Dedekind, Zahlentheorie, 第 3 版，第 11 补篇，§\,172）虽未给出完全展开的证明，却已经陈述了把一个理想唯一表示为两两互素的同类理想（准素分量）的乘积。

由假设 IV--无零因子出现------可知，一个不同于零理想和单位理想的理想的各个不同幂全都彼此不同，并且分式域存在。\par 若最后还满足公理 V，即分式域中的整闭性，那么准素理想------由于 \NFolio{30}{28}IV 已唯一确定------成为素理想的幂，由此得到通常的分解定理（§\,8）。后一个证明依赖于一个由整闭性推出的结论；在数域情形，这个结论已由 Dedekind（第 3 版，§\,172）得出：可以把一个真分式元素表示为整的元素之商，使得分子的平方也不能被分母整除。在后来的叙述中，取代这个结论的------同样作为整闭性的后果------是远不如它透明的一般化 Gauss 定理，或相应的、断言更多一些的模定理；这些定理在应用时都预设基元素，而这里则直接用理想本身来工作。

在逆命题中（§\,9），不同于公理 V 的各公理几乎直接得出；而 V 则来自如下证明：真分式元素总能表示成一种形式，使得分子的任何幂都不能被分母整除，这因而是对原先由 V \protect\Example{41}得出的结论的加强。不过，这个证明只有在从理想表示推出通常结论之后才完成：也就是模某个固定理想的主理想表示，以及分式理想的理论，即域中的理想商理论。由素理想幂表示推出整闭性这一事实，也已经为 Dedekind 所知，正如第 3 版 §\,172 第 522 页下方的一条注记所显示的。

公理 I 至 V 表明，通常彼此不同的四种分解------分解为最小的两两互素理想、互相相对素的理想、最大准素分量以及不可约理想------在这里相互重合；反过来，由这种重合以及公理 I--IV 可推出整闭性。对于带有零因子的环，即使其余公理满足------其中 V 应定义为分式环中的整闭性------也未必推出这些分解相互重合；有限阶按某些理想所得剩余类环的例子说明了这一点（§\,9）。

在 §\,1 中，我概述关于一个环为整的量的理论，一直到 Dedekind 从整闭性得出的结论。在 §\,2 \NFolio{30}{29}中，我说明链条件如何从环转移到由线性型构成的模，其中这个环作为系数领域和乘子领域。\footnote{这种模定理的形式出自 Prüfer（Neue Begründung der algebraischen Zahlentheorie, §\,2, Math. Ann. 94 (1924), 第 198--243 页），并且比通常的基定理转移更透明。} 由此我得出（§\,3）这样的结论：当过渡到一个（第一类）代数扩张域的整量时，公理 I 至 IV 对每个阶都保持有效；而对于由全体整量组成的阶，V 也成立。这个事实------对于代数数域当然已知------使开头提到的函数域可以归入这里；特别是，由于可以简单地证明由多个不定元的整系数多项式导出的泛函领域满足这些公理，Kronecker 的理想论也就被完全纳入。\footnote{差别只在判别式定理处出现，因为泛函领域按一个素数所得的剩余类环会成为一个不完美域，从而可能出现第二类扩张。}

随后发展的理想论并不预设这些仅用于归类的 §§\,2 和 3。在 §\,4 和 §\,5 中，将给出独立于公理 I 至 V 的基础；这样就比原来的奠基更清楚地显示出，理论的哪些部分不依赖有限性假设。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 1.\par}
\vspace{0.35em}
{\bfseries\large 整量理论。\par}
\end{center}\nopagebreak[4]

设给定一个交换环\footnote{众所周知，一个环是在一个集合中给出一个等号关系，并再给出两个满足通常法则的运算------加法和乘法------时定义的：加法是结合的、交换的并且可唯一逆转；乘法是结合的------若所论为交换环则还交换------并且对加法满足分配律。\par 如果作为基础的等号定义不是集合论意义上的同一，那么，为了在每个子系统中保持同一个等号定义，这样的子系统（子环、模、理想）除了含有某个元素外，还必须含有所有同它相等的元素。同样，在每个扩张中，必须假设新的等号定义包含旧的等号定义。\par 诸如“有限多个元素”“唯一对应”等概念，都按这个等号定义来理解；例如，“有且只有一个元素”就是指在相等意义下只有一个元素。顺便说，始终可以从等号过渡到集合论意义上的同一：把相等的元素归入一个类，并把这些类作为新元素。\par 这里关于等号定义的说明出自 R. Hölzer。} $\mT$，它\emph{无零因子}，并具有\emph{乘法单位元 $e$}（公理 III 和 IV）；在 $\mT$ 中选定一个固定的、含有单位元的\emph{子环} $\mR$。模、阶、整这些概念以下始终相对于这个固定环 \NFolio{30}{30}$\mR$；为简短起见，后面在记号中将省略这一点。\footnote{如果允许零因子，并且代之以在 $\mR$ 中假设因子链条件，整量理论仍然成立；按 §\,2，这也使下面引理的证明成为可能。不过，整量理论的这种形式后面并不使用，所以只在脚注中指出。所讨论的一切定义在零因子存在时仍然保持；如所熟知且容易看出，多数定义还需要更弱的前提。不能保持的是 Dedekind 的表述：“一个数若有一个包络，就是整的。”因为在零因子出现时，两个有限模的商未必仍然有限；所以这里阶是直接定义的，而不是作为模商定义的。} 属于 $\mR$ 的元素用拉丁字母表示，$\mT$ 中一般元素用希腊字母表示。

1. $\mT$ 中元素的一个系统 $\mM$，照通常说法称为 \emph{$\mR$-模}--简称\emph{模}--如果它随两个元素 $\alpha$ 与 $\beta$ 一起也含有它们的差，并且随 $\alpha$ 一起也含有 $r\alpha$，这里 $r$ 表示 $\mR$ 中任意元素。若 $\mM$ 的每个元素也包含在 $\mN$ 中，则称 $\mM$ 可被 $\mN$ 整除，记作 $
        \mM\equiv 0(\mN)
$ 并称 $\mM$ 为倍数，$\mN$ 为因子。其元素全都属于 $\mR$ 的 $\mR$-模，称为 $\mR$ 中的\emph{理想}。

显然，$\mT$ 中任意多个模的交------最小公倍数 $[\ldots\mM_i\ldots]$--仍是一个模；同样，$\mT$ 本身也是模。因此，由 $\mT$ 中任意元素系统 $\Sigma$ \emph{导出的模}唯一存在，它就是所有包含 $\Sigma$ 的模的交。任意一个模系统的和------最大公因子 $(\ldots\mM_i\ldots)$--是由它们的并集导出的模。两个模的积 $\mM\mN$ 定义为由所有元素 $\mu\nu$ 导出的模，其中 $\mu$ 遍历 $\mM$ 的全部元素，$\nu$ 遍历 $\mN$ 的全部元素。因此积满足结合律和交换律，因为环元素满足这些律。由 $\mT$ 中的分配律，还可得到模的分配律 $
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots)
$ 因为正是按 $\mT$ 中的这个分配律，左右两边都是由所有元素 $\mu_i\alpha$ 导出的模。

由于 $\mR$ 本身是一个模，$\mR$ 是乘子领域这一条件可表示为 $\mR\mM\equiv0(\mM)$。又由于按假设 $\mR$ 含有单位元，也有 $\mM\equiv0(\mR\mM)$，从而 $\mM=\mR\mM$。

若至少存在一个由\emph{有限多个}元素组成的系统 $\Sigma$，使得 $\mM$ 由它导出，则称模 $\mM$ 为\emph{有限}的；$\Sigma$ 的元素 $\mu_1,\ldots,\mu_r$ 称为 $
        \mM=(\mu_1,\ldots,\mu_r)
$ \NFolio{30}{31}的一个模基。两个有限模------因而有限多个有限模------的和与积仍然有限，因为它们分别由基元素的并集和基元素的乘积导出。后一事实来自如下表示：$\mM$ 中所有元素 $\mu$ 都可用基表示为 $r_1\mu_1+\ldots+r_k\mu_k$\footnote{若 $\mR$ 不含单位元，则基表示具有 $r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$ 的形式；其中整数 $n$ 不是环元素，而是重复加法或减法的符号。}，并且来自 $\mT$ 中乘法的交换律。这两点在这里都是第一次使用。

2. $\mT$ 中一个含有 $\mR$ 的扩张环------也就是说，包含 $\mR$ 的所有元素------称为一个 \emph{$\mR$-阶}，简称\emph{阶}。$\mT$ 中任意多个阶的交仍是一个阶，$\mT$ 也同样是阶；因此，由 $\mT$ 中元素的任意系统 $\Sigma$ 导出的阶唯一存在。阶的和与积可相应地像模那样定义；特别地，对每个阶都有 $\mO^2=\mO$。

每个阶同时也是 $\mR$-模；若一个阶是有限模，则称它为有限阶。由于和与积通过形成模和、模积而产生，由 1. 知有限阶的和与积仍是有限阶；并且有\emph{传递律}：若 $\mA$ 是有限 $\mR$-阶，$\mB$ 是有限 $\mA$-阶，则 $\mB$ 也是有限 $\mR$-阶。因为 $\mB$ 同时成为 $\mR$-阶，从而成为 $\mR$-模。若 $\alpha_1,\ldots,\alpha_r$ 构成 $\mA$ 关于 $\mR$ 的一个模基，$\beta_1,\ldots,\beta_s$ 构成 $\mB$ 关于 $\mA$ 的一个模基，那么显然所有乘积 $\alpha_i\beta_k$ 构成 $\mB$ 关于 $\mR$ 的一个模基。

3. $\mT$ 中一个元素 $\alpha$ 称为\emph{关于} $\mR$ \emph{整的}，简称\emph{整的}，如果\emph{由 $\alpha$ 导出的阶 $\mR_\alpha$ 是有限的}；换言之，如果模 $
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
$ 的因子链在有限步后中止，$\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$。这个定义还允许在 4. 中使用的\emph{第二种表述}：$\mT$ 中元素 $\alpha$ 称为\emph{整的}，如果至少存在一个不同于零模的主模 $\mC$--即 $\mC$ 由\emph{一个}元素 $\gamma\ne0$ 导出------使得阶 $\mR_\alpha$ 与 $\mC$ 的积成为一个有限模；换言之，使得模链 $\mC\mA_\mu$ 在有限步后中止。\footnote{如果 $\mR$ 中允许零因子，则必须要求存在一个正则主模；也就是说，必须假设 $\gamma$ 为非零因子，即正则元素；对于无零因子的环，这就归结为 $\gamma\ne0$。}

最后，这个定义也同\emph{通常的表述}相同：$\mT$ 中元素 $\alpha$ 称为整，如果它至少满足一个方程 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ 其中 $r$ 为 $\mR$ 中元素。

这些不同定义事实上相同。因为 $\mR_\alpha$ 同由 $\alpha$ 的所有幂导出的模一致，所以在 \NFolio{30}{32}$\mR_\alpha$ 有限时，总可从这些幂中选取一个模基。如果这样一个基例如由 $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$ 给出，那么这意味着 $\mA_\mu$ 的链在 $\mA_n$ 处中止；反过来，由 $\mA_n=\mA_{n+\nu}\ldots$ 可得到这个基。而 $\mA_\mu$ 的链中止，也同方程 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ 的成立相同。若 $\mR_\alpha$ 有限，则 $\mC\mR_\alpha$ 也有限，因而 $\mC\mA_\mu$ 的链中止；另一方面，由 $\mC\mR_\alpha$ 的有限性，即由 $\mC\mA_\mu$ 的中止，也可推出 $\mA_\mu$ 的中止，从而推出 $\mR_\alpha$ 的有限性。因为 $\mC$ 被假设为不同于零模的主模，所以 $\mC\mA_n=\mC\mA_{n+\nu}$ 也给出 $\mA_n=\mA_{n+\nu}$。

整量的环性质和整依赖的传递律建立在下面的

\medskip
\emph{引理。} \emph{设 $\mS$ 是 $\mT$ 中的一个有限阶，$\alpha$ 是 $\mS$ 中任意元素。那么由 $\alpha$ 导出的阶 $\mR_\alpha$ 是有限的；换言之，有限阶中的所有元素都是整的。}

证明按通常推理得到。若 $\sigma_1,\ldots,\sigma_n$ 是 $\mS$ 的一个模基，则由于环性质，$\alpha\sigma_i$ 也属于 $\mS$。于是有 $
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n
$ 由此得到 $
        \left|r_{ik}-\alpha e_{ik}\right|=0
$ 其中 $e_{ik}=0$ 当 $i\ne k$，$e_{ii}=e$；这就证明了 $\alpha$ 为整。为了得到行列式消失，要用到 $\mT$，从而 $\mS$，被假设为无零因子。\footnote{如果在 $\mR$ 中假设因子链条件，但允许零因子，那么该引理是 §\,2 中模定理的直接后果；按该定理，链条件可转移到由 $\mS$ 构成的模上。对于数域而言，这个证明也出自 Dedekind（第 4 版，§\,173, III），并且是文献中对链条件的第一次应用。在 4. 下将给出的结论中，Dedekind 取而代之使用了一个更特殊的事实，即代数数域中模一个理想的剩余类个数是有限的。}

\emph{$\mT$ 中全体整量所成的系统 $\mS$ 构成一个阶。} $\mS$ 包含 $\mR$；因为 $\mR$ 中的元素都是整的，这是由于 $\mR$ 以单位元为基构成一个有限 $\mR$-模。$\mS$ 也具有环性质；因为由任意两个整量 $\alpha,\beta$ 导出的阶 $\mR_{\alpha,\beta}$ 等于积 $\mR_\alpha\cdot\mR_\beta$，因而是有限的。因此，按引理，$\alpha\pm\beta$ 和 $\alpha\beta$ 作为有限阶中的元素都是整的。

\medskip
\emph{整依赖的传递律：} 若 $\mS$ 是由整量组成的阶，那么 $\mT$ 中每个\emph{关于 $\mS$ 为整的元素}，也\emph{关于} $\mR$ \emph{为整}。按定义，$\alpha$ 满足一个方程 $
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0
$ 因而也关于由 $\sigma_1,\ldots,\sigma_m$ 导出的阶 $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$ 为整；而这个阶作为积 \NFolio{30}{33}$\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$ 是有限的。按 2. 中给出的传递律，由 $\alpha$ 导出的有限 $\overline{\mS}$-阶 $\overline{\mS}_\alpha$ 于是也是一个有限 $\mR$-阶，并且 $\alpha$ 作为有限阶中的元素按引理为整。

4. 若 $\mT$ 中每个关于 $\mR$ 为整的元素都属于 $\mR$，则称环 $\mR$ \emph{在 $\mT$ 中整闭}。按 3. 中关于整量定义的第二种表述，$\mT$ 中一个元素 $\alpha$ 当且仅当至少存在一个不同于零模的主模 $\mC$，使得 $\mC\cdot\mR_\alpha$ 构成一个有限模时，属于 $\mR$。\footnote{如果在 $\mR$ 中允许零因子，则 $\mC$ 又必须被假设为正则主模；同样，推论 I 中的元素 $c$ 也必须被假设为正则。}

Dedekind（第 3 版，§\,172）从整闭环的概念得出两个重要结论，使这个概念可以用于理想论：

\medskip
\textbf{Dedekind 推论 I。}\emph{设 $\mR$ 在 $\mT$ 中整闭，并且进一步假定 $\mR$ 中的理想满足因子链条件（公理 I）。若 $\beta$ 是 $\mT$ 中的一个非整元素，$c\ne0$ 是 $\mR$ 中的一个元素，则存在一个指数 $\sigma\geqq0$，使元素列 $
        c,\;c\beta,\ldots,c\beta^r,\ldots
$ 中的 $c,\ldots,c\beta^\sigma$ 都是整的，而其余所有元素都不是整的。}

若所有元素 $c\beta^r$ 都是整的，则由于 $\mR$ 的整闭性，它们都属于 $\mR$。于是模链 $\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$------其中 $\mC$ 表示由 $c$ 导出的模，$\mB_r$ 表示由 $\beta^0,\ldots,\beta^{r-1}$ 导出的模------便成为理想链 $\mc_1,\ldots,\mc_r,\ldots,$，其中 $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$，这条链依假设在有限步后终止。但这样一来，$\mR_\beta$ 就会是有限的，$\beta$ 就会是整的，与假设矛盾；所以各 $c\beta^r$ 中必有非整元素。此外，只要其中一个元素不是整的，后面所有元素就都不是整的；因为若 $c\beta^\tau$ 是整的，因而属于 $\mR$，则对 $c\beta^\varrho$，$\varrho<\tau$ 满足方程 $
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
$ 因而也是整的。因此，若 $c\beta^{\sigma+1}$ 是第一个非整元素，则因为 $c$ 是整的，必有 $\sigma\geqq0$，这就是所求指数。

把扩张环 $\mT$ 专门化为 $\mR$ 的分式域------也就是通过添加所有元素对而得到的域\footnote{
按 Steinitz 所熟知的表述，J. f. M. 137。如果在 $\mR$ 中允许零因子，则应以分式环代替分式域，即添加所有分母为 $\mR$ 中正则元素的商对。这里 \emph{Dedekind 推论 II 不再成立}；因为 $n$ 一般不会是正则元素。}--就得到

\medskip
\textbf{Dedekind 推论 II。}\emph{设 $\mR$ 在其分式域 $\mK$ 中整闭，并且 $\mR$ 中的理想满足因子链条件。若 $\beta$ 是 $\mK$ 中的一个非整元素，则 $\beta$ 可表示为 $\mR$ 中元素之商：$
        \beta=m/n
$ 并且还可使 $m^2/n$ 也不是整的。}

置 $\beta=b/c$，其中 \NFolio{30}{34}$c\ne0$，则在列 $c,c\beta=b,c\beta^2\ldots$ 中，前两个元素必定都是整的，所以 $\sigma\geqq1$，其中 $\sigma$ 表示推论 I 中的指数。置 $m=c\beta^\sigma$，$n=c\beta^{\sigma-1}$--由于 $\sigma\geqq1$，它们是该列中的整量------则 $m/n=\beta$ 和 $m^2/n=c\beta^{\sigma+1}$ 都不是整的。

\emph{整闭性的传递律}具有如下形式：若 $\mR$ 是 $\mT$ 中任意环，并令 $\mS$ 表示 $\mT$ 中所有关于 $\mR$ 为整的量组成的系统，那么 $\mS$ 也由 $\mT$ 中所有关于 $\mS$ 为整的量组成。因为每个关于 $\mS$ 为整的量，按 3. 中的传递律，也关于 $\mR$ 为整，因此属于 $\mS$。

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 2.\par}\vspace{0.35em}{\bfseries\large 有限模领域中的链条件。\par}\end{center}\nopagebreak[4]

使链条件得以转移的模定理，在这里要给出的应用中，只对一个扩张环的模出现。不过，在一般模领域的情形中证明仍然相同，所以以下就以这样一个模领域为基础。

元素 $\alpha,\beta\ldots$ 的一个系统 $\mathsf{M}$ 称为\emph{关于环 $\mR$ 的模领域}，如果在 $\mathsf{M}$ 中给定了两个运算，并且这两个运算都唯一地给出 $\mathsf{M}$ 中的元素：一个是元素之间的加法结合，另一个是用 $\mR$ 中元素乘这些元素；如果 $\mathsf{M}$ 对加法构成一个 Abel 群，而乘法满足结合律；并且如果分配律以两种形式成立。\footnote{参见 Idealtheorie, §\,9。}

对于一个模领域，§\,1, 1. 中给出的所有不涉及乘法的模定义显然都保持有效。特别地，$\mathsf{M}$ 称为一个\emph{有限模领域}，如果存在 $\mathsf{M}$ 中有限多个元素 $\xi_1,\ldots,\xi_k$，使得 $\mathsf{M}$ 等于由 $\xi_1,\ldots,\xi_k$ 导出的模，也就是当 $\mR$ 中存在单位元时，等于所有线性型 $r_1\xi_1+\ldots+r_k\xi_k$ 组成的系统；而在没有单位元时，还要加上附加项 $n_\lambda\xi_\lambda$（参见注 $^{8)}$）。

\medskip
\textbf{模定理。}\emph{设 $\mathsf{M}$ 是关于一个带单位元的交换环 $\mR$ 的有限模领域，并且 $\mR$ 中理想满足因子链条件，或者相应地满足倍数链条件。则在 $\mathsf{M}$ 中，模满足相应的因子链条件，或者相应地满足倍数链条件。}

证明基于这样一点：可以把 $\mathsf{M}$ \NFolio{30}{35}中的每一个模唯一地配给 $\mR$ 中有限多个理想所组成的一个系统，使得模的一个真因子，或者相应地一个真倍数，每次都对应于至少一个真因子理想，或者相应地一个真倍数理想。

$\mathsf{M}$ 中的一个元素称为\emph{具有长度 $i$}，如果它至少能以一种方式表示为 $\xi_1,\ldots,\xi_i$ 的线性型，而不能表示为 $\xi_1,\ldots,\xi_{i-1}$ 的线性型。现在给 $\mathsf{M}$ 中任意一个模 $\mA$ 配给 $\mR$ 中的 $k$ 个理想 $\mathfrak a_1,\ldots,\mathfrak a_k$：令 $\mA_i$ 表示 $\mA$ 中所有长度 $\leqq i$ 的元素所成的模，并令 $\mathfrak a_i$ 表示 $\mA_i$ 中 $\xi_i$ 的所有系数组成的系统。于是首先得到：若 $\mB$ 是 $\mA$ 的一个\emph{真因子}，而 $\mathfrak b_1,\ldots,\mathfrak b_k$ 是配给 $\mB$ 的理想，则这些 $\mathfrak b$ 中至少有一个是相应 $\mathfrak a$ 的\emph{真因子}。事实上，由 $\mA\equiv0(\mB)$ 得到 $\mA_\lambda\equiv0(\mB_\lambda)$，从而对 $\lambda=1,2,\ldots,k$ 有 $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$。依假设，$\mB$ 中必有不属于 $\mA$ 的元素，因而也有其中长度最小的元素，设其长度为 $i$。此时 $\mathfrak b_i$ 是 $\mathfrak a_i$ 的真因子：若 $
        \beta=b_1\xi_1+\ldots+b_i\xi_i
$ 是 $\mB$ 中这样的最小长度元素，则 $b_i\equiv0(\mathfrak b_i)$，但 $\not\equiv0(\mathfrak a_i)$。因为若 $b_i\equiv0(\mathfrak a_i)$，便存在元素 $
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA)
$ 于是存在元素 $\beta-\alpha\equiv0(\mB)$、$\not\equiv0(\mA)$，而其长度小于 $\beta$。

现在给定一条因子链，或者相应地一条倍数链 $
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
$ 并假设在 $\mR$ 中相应的链条件成立。若 $\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ 是配给 $\mA_r$ 的理想，则序列 $
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots
$ 对 $\lambda=1,\ldots,k$ 构成因子链，或者相应地构成倍数链。因此按假设，存在一个指标 $\mu$，使得对每个 $\lambda$，理想 $\mathfrak a_{\mu\lambda}$ 都等于所有后继理想。于是按上面已经证明的结果，模 $\mA_\mu$ 也等于所有后继模；由此\emph{链条件便转移过去}。

立即得到如下结论：

\medskip
\textbf{模定理的推论。}\emph{若在 $\mR$ 中，模每个不同于零理想的理想的倍数链条件成立，则在 $\mathsf{M}$ 中，模每个模 $\mC$ 的倍数链条件成立，只要配给它的理想 $\mathfrak c_1,\ldots,\mathfrak c_k$ 全都不同于零理想。}
\par 因为在这些假设下，倍数链 $\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ 都在有限步后中止。

\medskip
\emph{补充说明。} 若 $\mR$ 是没有单位元的环，则因子链条件以及模不同于零理想的理想的倍数链条件仍可转移。为此，不考察 $\mA$，而考察所有形如 $
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k}
$ 的元素所成的系统 $\overline{\mA}$；把 $\xi_{k+\lambda}$ 换成 $\xi_\lambda$ 后，它又过渡为 $\mA$。同上面一样，可以给这个 \NFolio{30}{36}$\overline{\mA}$ 配给 $2k$ 个理想 $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$；其中 $\mathfrak a_\lambda$ 是 $\mR$ 中的理想，$\mathfrak n_\lambda$ 是整数的理想。由于对 $\mathfrak n_\lambda$ 而言，因子链条件以及模每个不同于零理想的理想的倍数链条件都成立，所以对 $\overline{\mA}$，从而对 $\mA$，因子链条件的证明仍然有效；对于倍数链条件，则必须要求配给 $\mC$ 或相应地配给 $\overline{\mC}$ 的 $2k$ 个理想全都不同于零理想。

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 3.\par}\vspace{0.35em}{\bfseries\large 向有限扩张域的过渡。\par}\end{center}\nopagebreak[4]

为了把数域和函数域纳入这个框架，还需要说明导言中表述的公理 I 至 V 在过渡到有限扩张域时如何转移。

1. \emph{设在 $\mR$ 中，除公理 II--倍数链条件------外，公理 I 至 V 全部成立。令 $\mK$ 表示 $\mR$ 的分式域，令 $\mL$ 表示 $\mK$ 的一个第一类有限扩张域。\footnote{按照 Steinitz，一个代数扩张域称为“第一类”，如果其中每个元素都是某个素函数的零点，而该素函数在适当的扩张域中分解为两两不同的线性因子。} 那么，在 $\mL$ 中所有关于 $\mR$ 为整的量所组成的系统 $\mS$ 中，同样的公理成立；并且在 $\mS$ 中的每一个阶中，除整闭性外，所有这些公理也仍成立。}

按 §\,1, 3.，$\mS$ 构成一个环，且公理 III 和 IV--单位元的存在以及无零因子环------在其中成立。按 §\,1, 4. 的结尾，$\mS$ \protect\Example{30}在 $\mL$ 中整闭；同时 $\mL$ 成为 $\mS$ 的分式域，因为 $\mL$ 中每个元素乘以 $\mR$ 中某个适当元素后都会变成 $\mS$ 中的元素。因此公理 V 成立。

公理 I 的证明由熟知的推理给出：作为第一类扩张，$\mL$ 可由在 $\mK$ 上添加一个单一元素 $\alpha$ 得到；按上面的结果，可以假设它关于 $\mR$ 为整。除 $\alpha$ 外，$\mL$ 关于 $\mK$ 的 Galois 域中所含的共轭量 $\alpha',\alpha'',\ldots$ 也为整；因此它们的差积以及这个差积的平方 $D$ 也为整。由于 $\alpha,\alpha',\ldots$ 全都彼此不同，$D$ 就是 $\mK$ 中一个不同于零的量，于是由于 $\mR$ 在 $\mK$ 中整闭，它是 $\mR$ 中的一个量。按通常推理，由于 $\mR$ 整闭，$\mS$ 包含于由元素 $\xi_i=\alpha^i/D$ 生成的、关于 $\mR$ 有限的模领域 $\mathsf{M}$ 中；为此，只须在用 $\xi_i$ 表示 $\mS$ 中元素时过渡到共轭元素，并解出表示系数所满足的线性方程组。按 §\,2 中的模定理，因子链条件对 $\mathsf{M}$ 中所有 \NFolio{30}{37}$\mR$-模成立，因而特别对 $\mS$ 中所有理想成立。同样，因子链条件也对 $\mS$ 中任意阶的理想成立，因为这里同样是在处理 $\mathsf{M}$ 中的 $\mR$-模；而且对每个阶，公理 III 和 IV 也成立。

2. \emph{若在 $\mR$ 中公理 I 至 V 全部成立，则同样的结论也对 $\mS$ 成立。在 $\mS$ 中的每一个阶中，除整闭性外，所有公理仍成立。}

考虑到 1.，只剩下证明公理 II 成立。按 §\,2 中模定理的推论，只需证明如下事实：若把 $\mS$ 中一个不同于零理想的理想看作 $\mathsf{M}$ 中的 $\mR$-模 $\mC$，则配给 $\mC$ 的 $\mR$ 中理想 $\mc_i$ 全都不同于零理想。现在，$\mC$ 关于 $\mK$ 具有与 $\mathsf{M}$ 相同的有限线性秩；因为 $\mC$ 除含有任意一个元素 $\gamma$ 外，也含有 $\gamma\alpha^i$。因此，对每个 $\xi_i$，存在 $\mR$ 中一个元素 $c_i\ne0$，使得 $c_i\xi_i$ 属于 $\mC$；由于由 $\xi_i$ 给出的表示具有唯一性------这里指标只取小于域次数的那些值--$c_i$ 属于 $\mc_i$，它因而不同于零理想。这个考虑对所有同 $\mathsf{M}$ 具有相同秩的阶仍然有效；对于较低秩的阶，则过渡到它的分式域，这个分式域作为 $\mK$ 与 $\mL$ 之间的中间域也属于第一类，并且它关于 $\mK$ 的次数同该阶的线性秩一致；因此上述考虑仍然保持有效。最后还要指出，$\mS$ 中不同于 $\mS$ 的阶决不会是整闭的；因为每个阶也包含 $\mR$，若它整闭，就必须也包含 $\mS$。

因此，为了把数域和函数域归入这里，只需证明这些基本领域------有理整数、一个不定元的多项式以及多个不定元多项式的泛函领域------满足公理 I 至 V。

3. \emph{对于由有理整数，或者由系数取自一个域的、一个不定元的多项式组成的环 $\mR$，公理 I 至 V 成立。} 这里，I 和 II 或者来自这样一个事实：模每个不同于零的数，或者模这样一个不定元多项式，只有有限多个，或者相应地只有有限多个线性无关的剩余类；也可来自每个理想都是主理想这一事实。因为由此得到理想唯一分解为素理想幂的乘积，于是一个不同于零理想的理想只可被有限多个理想整除。公理 \NFolio{30}{38}III 和 IV 显然成立；后者是等号定义的一个后果。整闭性 V 来自如下事实：由于 $\mR$ 中元素到单位------一的因子------为止可唯一分解为不可分的元素，分式域中不属于 $\mR$ 的每个元素都可表示为 $\mR$ 中两个互素元素的商；因此分子的任何幂都不能被分母整除。这样的元素因而不能满足任何把它刻画为关于 $\mR$ 为整的方程。

4. \emph{现在令 $\mR$ 表示以一个域为系数，或者以有理整数为系数的多个不定元全体多项式所成的环。} 那么，公理 III、IV、V 如 3. 中一样成立；因为这里元素分解为不可分的元素，这种分解到单位为止也是唯一的。因子链条件 I 成立，是 Hilbert 理想基存在定理的一个直接后果；而倍数链条件 II 在这里并不成立。

不过，通过过渡到\emph{泛函领域}，也就是相当于限制在最高维数的理想上，也还能得到公理 II 的成立；这时 I 的成立可像 3. 中那样证明，而无需援引 Hilbert 定理。事实上，向 $\mR$ 添加一个不定元 $u$，也就是考察\emph{$u$ 的、以 $\mR$ 中元素为系数的全体多项式所成的环 $\mR^*$}，其中等号按系数相等来定义。若像通常那样，把 $\mR^*$ 中一个多项式称为关于 $\mR$ 本原的，是指它的系数的最大公因子------这里的因子是 $\mR$ 中多项式意义下的因子，而不是理想因子------成为 $\mR$ 的一个单位，那么 $\mR^*$ 中每个多项式都是 $\mR$ 中一个元素同 $\mR^*$ 中一个本原多项式的乘积，并且 $\mR^*$ 中本原多项式的乘积仍然本原。

\emph{$\mR^*$ 的分式域中所有分母为 $\mR^*$ 中本原多项式的元素的全体，因此构成一个环，即 $\mR$ 的泛函领域 $\mF$。} 在这个泛函领域 $\mF$ 中，单位恰好是那些分子和分母都是 $\mR^*$ 中本原多项式的元素；因此 $\mF$ 中每个元素都能唯一地表示为 $\mR$ 中一个元素同 $\mF$ 中一个单位的乘积。由此，$\mR$ 中元素的分解定理转移到 $\mF$ 中元素上；因此，对 $\mF$ 而言，除公理 III 和 IV 外，V 也如 3. 中一样成立。

此外，在 $\mF$ 中每个理想都是\emph{主理想}。事实上，一个理想除了包含 $\mF$ 中任意一个元素外，也包含由它乘以一个单位而得到的 $\mR$ 中元素；并且除了包含 $\mR$ 中任意两个元素外，也包含它们的最大公因子。因为除 $f(x)=t(x)\overline f(x)$ 和 $g(x)=t(x)\overline g(x)$ 外，理想中还含有 \NFolio{30}{39}$t(x)(\overline f(x)+u\overline g(x))$；若 $\overline f$ 与 $\overline g$ 互素，并且它们的这个线性组合因而成为一个单位，则理想中也含有 $t(x)$。因此，从理想中任意一个元素 $f(x)$ 出发，若理想中有一个不被它整除的 $g(x)$，则最大公因子 $t(x)$ 也属于该理想，并成为 $f(x)$ 的一个真因子；有限次重复这一过程便得到理想的一个基元素，从而该理想被识别为主理想。于是，在 $\mF$ 中理想作为素理想幂乘积的唯一分解成立，它对应于 $\mR$ 中元素的分解；并且由此像 3. 中一样得到公理 I 和 II 的成立。这里所考虑的 $\mF$ 的分式域的扩张域，只涉及那些可通过添加 $\mS$ 中一个元素而生成的扩张域。\footnote{这些扩张域中关于 $\mF$ 为整的量组成的系统，也可通过从 $\mS$ 过渡到一个相应的泛函领域来得到，正如从 $\mR$ 过渡到 $\mF$ 一样。例如参见 J. König, Algebraische Größen, Leipzig 1903, 第 468/69 页。} 因此，结合 1. 和 2.，就已经认明\emph{公理 I 至 V 对数域和函数域有效}。

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 4.\par}\vspace{0.35em}{\bfseries\large 同构定理。直和。\par}\end{center}\nopagebreak[4]

以下只假定环性质或模性质，而不预设其他公理。

1. 若 $\mathsf{M}$ 和 $\overline{\mathsf{M}}$ 是关于 $\mR$ 的模领域（§\,2），则称 $\mathsf{M}$ \emph{同态}于 $\overline{\mathsf{M}}$（更准确地说，\emph{模同态}），记作 $\mathsf{M}\sim\overline{\mathsf{M}}$，如果 $\mathsf{M}$ 中每个元素都对应于 $\overline{\mathsf{M}}$ 中一个且只有一个元素，并且这种对应使 $\overline{\mathsf{M}}$ 被穷尽；\footnote{均按照 $\overline{\mathsf{M}}$ 中采用的等号定义；参见注 $^{6)}$。} 同时，在这种对应下，差以及同 $\mR$ 中同一元素相乘都彼此对应；也就是说，若 $\beta\sim\overline\beta$ 且 $\gamma\sim\overline\gamma$，则总有 $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ 和 $r\beta\sim r\overline\beta$。

于是，$\mathsf{M}$ 中一个 $\mR$-模 $\mB$ 同态地对应于 $\overline{\mathsf{M}}$ 中一个 $\mR$-模 $\overline{\mB}$；而 $\mathsf{M}$ 中所有同 $\overline{\mathsf{M}}$ 中某个 $\mR$-模 $\overline{\mC}$ 的元素相对应的元素\emph{全体} $\mC^*$，在 $\mathsf{M}$ 中构成一个由 $\overline{\mC}$ 唯一确定的 $\mR$-模，即同 $\overline{\mC}$ 相配的模 $\mC^*$，并且 $\mC^*\sim\overline{\mC}$。特别地，若 $\mA$ 是同 $\overline{\mathsf{M}}$ 中零元相配的模，则 $\mC^*$ 成为 $\mA$ 的一个因子，并分解为 $\mathsf{M}$ 中模 $\mA$ 同余的元素类，使这些类同 $\overline{\mC}$ 中元素一一对应。若从 $\mathsf{M}$ 中的 $\mB$ 过渡到 $\overline{\mathsf{M}}$ 中的 $\overline{\mB}$，再从那里返回到 $\mB^*$，则得到 $\mB^*=(\mB,\mA)$，也就是 \NFolio{30}{40}$\mB$ 与 $\mA$ 的最大公因子；因此，当 $\mB$ 是 $\mA$ 的因子时，有 $\mB^*=\mB$。

若 $\mathsf{M}$ 与 $\overline{\mathsf{M}}$ 的元素之间的对应可逆且一一，则称这些领域\emph{同构}（更准确地说，\emph{模同构}），记作 $\mathsf{M}\simeq\overline{\mathsf{M}}$。

若 $\mA$ 是 $\mathsf{M}$ 中任意一个 $\mR$-模，则通过把模 $\mA$ 的同余作为新的等号关系，可得到一个同 $\mathsf{M}$ 同态的模领域 $\overline{\mathsf{M}}$，即\emph{剩余类模} $\mathsf{M}\mid\mA$。这时，$\mathsf{M}$ 中每个元素所对应的，恰好是 $\overline{\mathsf{M}}$ 中同它相等的全部元素。若在 $\overline{\mathsf{M}}$ 中从等号定义过渡到同一性，这就意味着把 $\overline{\mathsf{M}}$ 中相等的所有元素合并成一个类--\emph{剩余类}--并把这些剩余类看作 $\overline{\mathsf{M}}$ 的新元素\footnote{参见注 $^{6)}$。}。

\emph{每个同态都由过渡到剩余类模而产生；} 因为若 $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$，并且 $\mA$ 是同 $\overline{\overline{\mathsf{M}}}$ 中零元相配的模，则如上所示，$\overline{\overline{\mathsf{M}}}$ \emph{同构于剩余类模} $\mathsf{M}\mid\mA$。

2. \textbf{第一同构定理。} \emph{设 $\overline{\mathsf{M}}$ 表示剩余类模 $\mathsf{M}\mid\mA$，并且 $\mC$ 是 $\mA$ 的因子，则有同构 $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$。} 事实上，模 $\mA$ 的同余同时也是模 $\mC$ 的同余；因此，模 $\mA$ 相等的元素在模 $\mC$ 下仍相等。于是可以这样形成剩余类模 $\mathsf{M}\mid\mC$--也就是模 $\mC$ 的等号------先把元素按 $\mA$ 等同，即过渡到 $\overline{\mathsf{M}}$，再在其中把模 $\mC$ 相等的元素合并；这在 $\overline{\mathsf{M}}$ 中对应于按 $\overline{\mC}$ 等同，也就是形成 $\overline{\mathsf{M}}\mid\overline{\mC}$。

\textbf{第二同构定理。} \emph{若 $\mB$ 和 $\mA$ 是 $\mathsf{M}$ 中的模，则有同构 $(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$。} 因为按 1.，当把 $(\mB,\mA)\mid\mA$ 置为 $\overline{\mB}$ 时，$\mB$ 同态于 $\overline{\mB}$；而在这里，同 $\overline{\mB}$ 中零元相对应的恰好是 $[\mB,\mA]$ 中所有元素，所以仍按 1. 得到上述同构。

3. 若 $\mR$ 和 $\overline{\mR}$ 是（交换）环，则称 $\mR$ \emph{同态}于 $\overline{\mR}$（更准确地说，\emph{环同态}），记作 $\mR\sim\overline{\mR}$，如果 $\mR$ 中每个元素都对应于 $\overline{\mR}$ 中一个且只有一个元素，并且这种对应使 $\overline{\mR}$ 被穷尽；同时在这种对应下差与积彼此对应。若元素之间的对应可逆且一一，则称这些环\emph{同构}（更准确地说，\emph{环同构}），记作 $\mR\simeq\overline{\mR}$。

若把 1. 和 2. 中的模替换为 $\mR$ 中的理想，\footnote{对于非交换环，必须以双边理想为基础。} 并把模同态和模同构的概念替换为环同态和环同构，则所有考虑仍然保持有效。特别地，若 $\mc$ \NFolio{30}{41}是 $\ma$ 的因子，则通过把模 $\ma$ 的同余引入为新的等号关系，就得到\emph{剩余类环} $\mc\mid\ma$；这里必须注意，现在剩余类的乘积也已定义。

于是 $\mc$ 同态于 $\mc\mid\ma$；每个同态都以这种方式产生，并且如 2. 中一样，同构定理成立：

\emph{第一同构定理。} 若 $\overline{\mR}$ 表示剩余类环 $\mR\mid\ma$，并且 $\mc$ 是 $\ma$ 的因子，则在环同构意义下有 $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$。

\emph{第二同构定理。} 若 $\mb$ 和 $\ma$ 是 $\mR$ 中的理想，则有环同构 $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$。\footnote{这些从群论中熟知的同构定理，对于模而言，首先以稍为特殊的形式见于 Dedekind（参见第 3 版，第 484 页）。上面关于理想的形式见 Masazo Sono: On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919)，参见 2, 第 215 页。每次明白说出的都只是第二同构定理。}

4. 下面汇集关于\emph{互素理想}的计算规则，\footnote{确切地说，是采用可追溯到 Dedekind 的形式（第 4 版，§\,178, III 至 VIII）。近来叙述中普遍出现的借助单位元的计算要繁琐得多。} 后面 5. 中关于直和的定理将由这些规则推出。在交换环 $\mR$ 中，假定乘法的\emph{单位元 $e$ 存在}。因此，对 $\mR$ 中每个理想都有 $\ma=\mo\ma$，其中 $\mo$ 表示单位理想。两个理想 $\ma,\mb$ 称为互素，如果它们的最大公因子 $(\ma,\mb)$ 等于 $\mo$。

\emph{4$\alpha$. 若 $(\ma,\mb)=\mo$，则 $(\ma,\mb\mc)=(\ma,\mc)$。} 因为 $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ 可被 $(\ma,\mb\mc)$ 整除，反过来也一样。由此得出：

\emph{4$\beta$. 由 $\mc\mb\equiv0(\ma)$ 和 $(\ma,\mb)=\mo$ 可推出 $\mc\equiv0(\ma)$。} 事实上，$\mc\mb\equiv0(\ma)$ 等价于 $(\ma,\mb\mc)=\ma$；因此由于 $(\ma,\mb)=\mo$，也有 $(\ma,\mc)=\ma$，或者 $\mc\equiv0(\ma)$。又得到：

\emph{4$\gamma$. 若理想 $\ma_1,\ldots,\ma_r$ 中每一个都同理想 $\mb_1,\ldots,\mb_s$ 中每一个互素，则 $\ma_i$ 的乘积同 $\mb_i$ 的乘积互素。} 因为由 $(\ma,\mb)=\mo$ 和 $(\ma,\mc)=\mo$ 得到 $(\ma,\mb\mc)=\mo$，经过有限次重复便得出断言。

由 4$\alpha$ 和 4$\gamma$ 得到：

\emph{4$\delta$. 若理想 $\mb_1,\ldots,\mb_r$ 两两互素，也就是当 $i\ne k$ 时 $(\mb_i,\mb_k)=\mo$，则它们的最小公倍数等于它们的乘积。} 令 $(\ma,\mb)=\mo$，$\mv=[\ma,\mb]$；则 $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma,\mb)$；另一方面 \NFolio{30}{42}$\ma\mb\equiv0(\mv)$，所以 $\mv=\ma\mb$。结合 4$\gamma$ 将此论证有限次重复，便得到断言。

\emph{4$\varepsilon$. 若理想 $\mb_1,\ldots,\mb_r$ 两两互素，并置 $\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$，则 $(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$，并且 $(\ma_1,
\ldots,\ma_r)=\mo$。} 因为按分配律，$(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$；于是 $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$，再经适当编号下的有限次重复便得到断言。

$\ma_i$ 称为表示 $\mm=[\mb_1,\ldots,\mb_r]$ 中 $\mb_i$ 的补。

5. 在交换环 $\mR$ 中仍假定乘法单位元存在。若 $\mR$ 中每个元素 $c$ 都能以一种且只有一种方式表示为 $c=a_1+a_2+\ldots+a_r$，其中每个 $a_i$ 是 $\ma_i$ 中元素，则称环 $\mR$ 是理想 $\ma_1,\ldots,\ma_r$ 的\emph{直和}--记作 $\mR=\ma_1+\ma_2+\ldots+\ma_r$。

\emph{若零理想是两两互素的理想 $\mb_1,\ldots,\mb_r$ 的最小公倍数，并且 $\ma_i$ 是 $\mb_i$ 的补，则 $\mR$ 是理想 $\ma_1,\ldots,\ma_r$ 的直和。} 因为由 $\mo=(\ma_1,\ldots,\ma_r)$ 可知，$\mR$ 中每个元素至少有一个通过 $\ma_i$ 给出的加法表示；又由于 $[\ma_i,\mb_i]=(0)$，这个表示是唯一的。事实上，由 $0=a_1+a_2+\ldots+a_r=a_i+b_i$ 可得 $a_i=0$。按第二同构定理，$\ma_i$ \emph{同构于剩余类环 $\mR\mid\mb_i$}。并且有“正交关系” $\ma_i\ma_k=(0)$（当 $i\ne k$）以及 $\ma_i^2=\ma_i$；后者来自 $\ma_i=\mo\ma_i$。

\emph{反过来，若存在把 $\mR$ 表示为直和的表示 $\mR=\ma_1+\ma_2+\ldots+\ma_r$，并置 $\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$，则 $\mb_i$ 两两互素，并且它们的最小公倍数等于零理想。} 因为由 $\mo=(\ma_i,\mb_i)$ 得到，当 $k\ne i$ 时有 $\mo=(\mb_k,\mb_i)$，这是由于 $\mb_k$ 是 $\ma_i$ 的因子。进一步，若 $c$ 可被所有 $\mb_i$ 整除，则有 $
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)}
$ 其中每个 $a_i^{(\lambda)}\equiv0(\ma_i)$。由表示的唯一性可知，由于每次都有一个分量为零，对每个 $\lambda$ 都有 $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$，从而 $c=0$。\footnote{5. 中给出的定理是关于直和与直接交之间关系的一般定理的特殊情形。参见 H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. 20 (1924), 第 165--187 页, §\,6。那里给出的考虑，即使在群概念作如此一般的表述以至模和理想都作为特殊情形归入其中时，也仍保持有效。}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 5.\par}
\vspace{0.35em}
{\bfseries\large 素理想和准素理想。\par}
\end{center}\nopagebreak[4]

仍设 $\mR$ \NFolio{30}{43}是一个交换环，不预设任何进一步的公理------甚至不预设单位元存在。下面汇集关于素理想和准素理想的基本事实。\footnote{在 Idealtheorie, §\,4 中，预设了公理 I，即因子链条件；因此在那里并没有清楚凸显出素理想和准素理想的哪些性质独立于这个公理。}

1. $\mR$ 中的理想 $\mpideal$ 称为\emph{弱素理想}，如果剩余类环 $\mR\mid\mpideal$ 是无零因子环；也就是说，由 $a\not\equiv0(\mpideal)$ 和 $b\not\equiv0(\mpideal)$ 总能推出 $ab\not\equiv0(\mpideal)$。$\mR$ 中的理想 $\mpideal^*$ 称为\emph{强素理想}，如果剩余类环 $\mR\mid\mpideal^*$ 是没有零因子\emph{理想}的环；也就是说，由 $\ma\not\equiv0(\mpideal^*)$ 和 $\mb\not\equiv0(\mpideal^*)$ 总能推出 $\ma\mb\not\equiv0(\mpideal^*)$。\emph{每个强素理想同时也是弱素理想}，这是把 $\ma,\mb$ 特殊化为主理想即可看出的。反过来，\emph{每个弱素理想也同时是强素理想}；因此可以径称\emph{素理想}。事实上，设 $\mpideal$ 是弱素理想；设 $\ma\not\equiv0(\mpideal)$ 且 $\mb\not\equiv0(\mpideal)$；再取 $\ma$ 与 $\mb$ 中的元素 $a$ 与 $b$，使得 $a\not\equiv0(\mpideal)$ 且 $b\not\equiv0(\mpideal)$。于是 $ab\not\equiv0(\mpideal)$，从而 $\ma\mb\not\equiv0(\mpideal)$；所以 $\mpideal$ 也是强素理想。

2. $\mR$ 中一个理想 $\mq$ 称为\emph{弱准素理想}，如果在剩余类环 $\mR\mid\mq$ 中每个零因子的某个幂都消失；也就是说，若由 $a\not\equiv0(\mq)$ 以及对每个 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\mq)$，总能推出 $ab\not\equiv0(\mq)$。$\mR$ 中所有在 $\mR\mid\mq$ 中成为零因子的元素所组成的系统 $\mpideal$ 构成一个理想，而且是一个素理想；它成为 $\mq$ 的因子，称为\emph{相伴素理想}。因为随 $a$ 一起，$ra$ 也是零因子；随 $a$ 和 $b$ 一起，$a-b$ 也是零因子，后者是因为，随 $a^\varkappa$ 和 $b^\lambda$ 一起，$(a-b)^{\varkappa+\lambda}$ 也总可被 $\mq$ 整除。若再设 $a$ 不是零因子，则按定义 $a$ 的任何幂也不是零因子；因此，由 $a\not\equiv0(\mpideal)$ 和 $b\not\equiv0(\mpideal)$ 得到 $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$，从而 $ab\not\equiv0(\mpideal)$。

$\mR$ 中一个理想 $\mq^*$ 称为\emph{强准素理想}，如果在剩余类环 $\mR\mid\mq^*$ 中每个零因子\emph{理想}的某个幂都消失；也就是说，若由 $\ma\not\equiv0(\mq^*)$ 以及对每个 $\varkappa$ 都有 $\mb^\varkappa\not\equiv0(\mq^*)$，总能推出 $\ma\mb\not\equiv0(\mq^*)$。同弱准素理想一样可以证明：$\mR$ 中所有在 $\mR\mid\mq^*$ 中成为零因子理想的理想的最大公因子，构成一个素理想，它成为 $\mq^*$ 的因子，即\emph{相伴素理想}。反过来，所有具有同一个相伴素理想 $\mpideal$ 的准素理想，都说成“属于 $\mpideal$”。

\emph{每个强准素理想同时也是弱准素理想}，这是把 \NFolio{30}{44}$\ma,\mb$ 特殊化为主理想即可看出的。\emph{但一般说来，反命题并不成立}。\footnote{下面这个由 R. Hölzer 告知我的例子说明了这一点。令 $\mR$ 为以一个域为系数的可数多个不定元 $x_i$ 的多项式领域；令 $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$。剩余类环中的零因子恰好是所有可被 $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$ 整除的多项式，并且每一个这样的零因子的某个幂都可被 $\mq$ 整除；因此 $\mq$ 是以 $\mpideal$ 为相伴素理想的\emph{弱准素理想}。可是 $\mq$ \emph{不是强准素理想}；因为若置 $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ 且 $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$，则 $\ma\mb\equiv0(\mq)$，但 $\ma$ 或 $\mb$ 的任何幂都不能被 $\mq$ 整除。} \emph{然而，若在 $\mR$ 中预设公理 I，即因子链条件，则每个弱准素理想同时也是强准素理想；} 因此可以径称\emph{准素理想}。于是设 $\mq$ 是弱准素理想；设 $\ma\not\equiv0(\mq)$，并且对每个 $\varkappa$ 都有 $\mb^\varkappa\not\equiv0(\mq)$。那么\emph{存在元素}：$\ma$ 中的 $a$ 和 $\mb$ 中的 $b$，使得 $a\not\equiv0(\mq)$，且对每个 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\mq)$；于是 $ab\not\equiv0(\mq)$，从而 $\ma\mb\not\equiv0(\mq)$。因为如果对 $\mb$ 中每个 $b$ 都存在一个指数 $\lambda$，使得 $b^\lambda\equiv0(\mq)$，则有 $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$，其中 $\lambda_1,\ldots,\lambda_r$ 表示有限多个基元素的指数。\footnote{为了能从公理 I 推出有限理想基，必须在 $\mR$ 中预设一个固定的良序（参见 §\,6）。} 后一个考虑还表明：存在一个（最小）指数 $\varrho$，使得 $\mpideal^\varrho\equiv0(\mq)$，其中 $\mpideal$ 表示相伴素理想；$\varrho$ 称为 $\mq$ 的\emph{指数}。

3. 以下再次\emph{不预设}因子链条件。有限多个理想的最小公倍数 $[\ma_1,\ldots,\ma_r]$ 称为一个\emph{最短表示}，如果没有任何 $\ma_i$ 整除其余理想的最小公倍数，也就是没有任何 $\ma_i$ 可以删去。

\emph{有限多个属于同一素理想 $\mpideal$ 的弱准素理想，或者相应地强准素理想，其最小公倍数仍然是以 $\mpideal$ 为相伴素理想的弱准素理想。一个由有限多个属于不同素理想的弱准素理想，或者相应地强准素理想，所给出的最短表示，不是弱准素理想，或者相应地不是强准素理想。} 设 $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$，并设 $\mpideal$ 是弱准素理想 $\mq_i$ 的相伴素理想；那么 $\mpideal$ 也由所有某个幂可被 $\mathfrak{k}$ 整除的元素全体组成。由 $a\not\equiv0(\mathfrak{k})$ 以及对每个 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\mathfrak{k})$，便推出 $b\not\equiv0(\mpideal)$，并且对至少一个指标 $i$ 有 $a\not\equiv0(\mq_i)$；于是 $ab\not\equiv0(\mq_i)$，从而 $ab\not\equiv0(\mathfrak{k})$。若把所有元素都替换为理想，就不能再推出 $\mb\not\equiv0(\mpideal)$。

现在设 $\mm=[\mq_1,
\ldots,\mq_r]$ 是一个由弱准素理想给出的最短表示，并且当 $i\ne k$ 时 $\mpideal_i\ne\mpideal_k$，又设 $r\geqq2$。那么至少有一个相伴素理想，例如 $\mpideal_1$，不整除其余任何一个；因为 $\mpideal$ 的每一条真倍数链都必须至多经过 $r$ 步而中止。因此，存在 $\mpideal_i$ 中元素 $a_i$，使得 $a_i^{\varrho_i}\equiv0(\mq_i)$，并且 \NFolio{30}{45}$a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$。若进一步 $q_1\not\equiv0(\mm)$ 是 $\mq_1$ 中的一个元素，则 $q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$，但 $(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$ 的任何幂都不能被 $\mm$ 整除；否则会推出可被 $\mpideal_1$ 整除。因此 $\mm$ 不是弱准素理想。若把所有元素都替换为理想，也就是把 $q_1$ 替换为 $\mq_1$，并把 $a_i$ 替换为 $\ma_i[\not\equiv0(\mpideal_1)$，而 $\ma_i^{\varrho_i}\equiv0(\mq_i)]$，就得到强准素理想情形的证明。\footnote{这个使因子链条件不再需要的、对我原来证明的修改，要感谢 B. L. van der Waerden。}

4. \emph{模商和理想商。} 设 $\mT$ 是 $\mR$ 的一个扩张环，设 $\mA,\mB,\mC,\ldots,$ 是 $\mT$ 中的 $\mR$-模。\emph{商} $\mC=\mA:\mB$ 定义为满足下列条件的一个模：$\mC\mB\equiv0(\mA)$，并且由 $\mD\mB\equiv0(\mA)$ 可推出 $\mD\equiv0(\mC)$；也就是说，$\mC$ 是使 $\mC\mB\equiv0(\mA)$ 成立的“最小”模。由此，商被唯一地确定为所有满足 $\mD\mB\equiv0(\mA)$ 的模 $\mD$ 的最大公因子；这样的 $\mD$ 存在，因为零模当然就是这样一个模。

由定义可得：若 $\mB$ 是 $\overline{\mB}$ 的倍数，则 $\mA:\overline{\mB}$ 是 $\mA:\mB$ 的倍数。若 $\mA$ 是 $\overline{\mA}$ 的倍数，则 $\mA:\mB$ 是 $\overline{\mA}:\mB$ 的倍数。并且有 $
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB
$ 若扩张环 $\mT$ 同 $\mR$ 重合，则模商过渡为\emph{理想商} $\ma:\mb$，所以上面的计算规则也适用于它。由于 $\ma\mb\equiv0(\ma)$，这里还可推出 $\ma\equiv0(\ma:\mb)$。

5. \emph{若 $\ma:\mb=\ma$，则称 $\mb$ 对 $\ma$ 相对素。} 因此，一个理想 $\mb$ 当且仅当由 $\md\mb\equiv0(\ma)$ 总能推出 $\md\equiv0(\ma)$ 时，才对 $\ma$ 相对素。由 4. 中的计算规则可得：\emph{若 $\mb$ 和 $\mc$ 都对 $\ma$ 相对素，则它们的乘积和最小公倍数也对 $\ma$ 相对素。}若 $\mb$ 对 $\ma$ 相对素，同时 $\ma$ 也对 $\mb$ 相对素，则称 $\ma$ 和 $\mb$ 互相相对素。由 §\,4, 4$\beta$ 可得：若 $\ma$ 和 $\mb$ 互素，则它们也互相相对素。

\setcounter{footnote}{25}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 6.\par}
\vspace{0.35em}
{\bfseries\large 假定因子链条件下的理想论。\par}
\end{center}\nopagebreak[4]

作为基础，设有一个（交换）环 $\mR$，其中\emph{公理 I，即因子链条件成立}；并且在以下总是假定 $\mR$ 的\emph{所有元素带有一个固定的良序}。这样也同时给出了 $\mR$ 中\emph{所有理想的一个良序}。事实上，这两个假设立即推出 $\mR$ 中每个理想都有一个由有限多个元素组成的理想基。于是从 $\mR$ 中元素的良序出发，转到 \NFolio{30}{46}$\mR$ 的所有有限子集的一个准字典序排列，\footnote{这应理解如下：有限子集 $\mathfrak A_n$ 的元素 $a_1,\ldots,a_n$ 被如此标记，使指标的次序同 $\mR$ 中给定的良序一致。每个子集 $\mathfrak A_n$ 都先于含 $m>n$ 个元素的子集。若 $\mathfrak A_n$ 与 $\mathfrak B_n$ 是具有同样多元素的子集，则称 $\mathfrak A_n$ 早于 $\mathfrak B_n$，如果第一个与相应的 $b_i$ 不同的元素 $a_i$ 在 $\mR$ 的良序中先于 $b_i$。这样，每个有限子集系统都配有一个第一元素 $\mathfrak A_n$。\par 在给定 $\mR$ 的良序时，因此不需要进一步的选择公设；特别地，若 $\mR$ 可数，如代数数域的情形，就完全不涉及选择公设。\par 关于选择公设在理想论中的作用，Idealtheorie 注 $^{9)}$ 曾有所指出，但未作详论。} 并给每个理想指定一个卓异基，即在各种可能基中按有限子集良序排在第一位的基；于是，随着有限子集被良序化，理想也被良序化。

\textbf{定理 I。} \emph{在假定因子链条件时，$\mR$ 中每个理想都允许表示为有限多个不可约理想的最小公倍数；这里不可约理想是指不能表示为两个真因子的最小公倍数的理想。}

为证明这一点，只须说明：若定理 I 对某个理想 $\mm$ 不成立，则 $\mm$ 有一个真因子，定理 I 对这个真因子同样不成立；由此便可构造一条不在有限步后中止的因子链，同所假定的因子链条件相矛盾。事实上，$\mm$ 必须是可约的，因为否则 $\mm=[\mm]$ 就给出了所需的表示。若 $\mm=[\ma,\mb]$，则定理 I 不可能同时对 $\ma$ 和 $\mb$ 成立；否则 $\mm$ 的相应表示也会随之得到。因此，存在 $\mm$ 的真因子，使定理 I 对它们不成立；令 $\ma_1$ 为这些理想中按理想良序排在第一位者。再按同样方式从 $\ma_1$ 构造一个真因子 $\ma_2$，一般地从 $\ma_i$ 构造一个真因子 $\ma_{i+1}$，就得到一条定义良好且不在有限步后中止的因子链，违背假设。\footnote{显然，若对全体模的系统假定因子链条件，则定理 I 对模领域也同样成立。定理 I 具有纯粹集合论性质；同时，它也是证明中唯一使用理想良序的定理。它所涉及的是如下与一切运算无关的集合论概念：\par 在集合 \(\mathfrak M\) 中，指定其幂集的一个子集 \(\Sigma\)，也就是一个子集系统。假定 \(\Sigma\) 已被良序化；并把 \(\Sigma\) 的元素例如称为 \(\Sigma\)-集合。在 \(\Sigma\) 中假定\emph{链条件}：每条 \(\Sigma\)-集合链 \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\)，只要 \(\mathfrak A_\nu\) 是 \(\mathfrak A_{\nu-1}\) 的真上集，就在有限步后终止。若一个 \(\Sigma\)-集合 \(\mathfrak A\) 是两个 \(\Sigma\)-集合的交，而这两个集合都是 \(\mathfrak A\) 的真上集，则称它为\emph{可约}的，在相反情形下称为不可约的。上述论证于是表明：\emph{每个 \(\Sigma\)-集合都可表示为有限多个不可约 \(\Sigma\)-集合的交。}}

\NFolio{30}{47}由于预设了因子链条件，按 §\,5, 2 可以径称准素理想。准素性和不可约性之间的联系由下述定理给出：

\textbf{定理 II。} \emph{在假定因子链条件时，每个不可约理想都是准素理想；换言之，每个非准素理想都是可约的。}

过渡到剩余类环 $\mR\mid\mm$ 时，由于同态性，因子链条件保持成立；$\mm$ 作为最小公倍数的表示对应于零理想的表示；并且由于第一同构定理（§\,4, 3），$\mm$ 的准素因子又对应于 $\mR\mid\mm$ 中的准素理想，反过来也一样。因此可以只限于剩余类环中零理想的分解。由于这个环仍是同样一般性的环，可以从一开始就假定待分解的理想是 $\mR$ 的零理想。

于是，设 $\mR$ 的零理想不是准素理想；则至少存在一对理想 $\ma,\mb$，其中还可以假定 $\mb$ 为主理想，使得 $\ma\ne(0)$，并且对每个 $\varkappa$ 都有 $\mb^\varkappa\ne(0)$，而 $\ma\mb=(0)$。形成按假设在有限步后中止的理想商因子链 $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$；设例如 $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$ 等于这条链中所有后继理想；也就是说，$\mt=\mt:\mb$，或者 $\mb$ 对 $\mt$ 相对素。进一步，$\mt$ 作为 $\ma$ 的因子不同于零理想，并且对每个指数 $\varkappa$，$\mb^\varkappa$ 也不同于零。为了证明定理 II，因此只须证明一个表示 $
(0)=[\mt,\mb^{m+1}]
$。\par 按定义有 \[
\mb^{m-1}\mt\equiv0(\ma),\qquad\text{因而}\qquad \mb^m\mt=(0),
\] 所以只剩下证明：\[
\mc=[\mt,\mb^{m+1}]\equiv0(\mb^m\mt).
\] 这由 $\mb$ 是主理想并且对 $\mt$ 相对素这两个假设推出。$\mc$ 中每个元素 $c$，由于可被 $\mb^{m+1}$ 整除，都允许一个表示；这里 $n$ 表示一个整数符号：\[
 c=k b^{m+1}+n b^{m+1}=r b^m,
\] 其中 $r$ 又表示 $\mR$ 中一个元素。由 $c\equiv0(\mt)$ 得到 $r b^m\equiv0(\mt)$，并由 $\mt:\mb=\mt$ 得到 $r\equiv0(\mt)$。这样便有 $c\equiv0(\mt\mb^m)$，定理 II 得证。

\textbf{定理 III。}\emph{在假定因子链条件时，每个理想都可作一个最短表示，即表示为有限多个属于不同素理想的、因而为最大准素分量的最小公倍数}\footnote{其中相伴素理想和孤立分量唯一确定。参见 Idealtheorie，或 W. Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. 90 (1923), 第 55--64 页。在 §\,7 中将对那里出现的简单特殊情形直接证明唯一性；在那里被认明为唯一的准素理想正是孤立分量。}。

\NFolio{30}{48}为得到这种表示，只须把依定理 I 存在的不可约理想表示------从而依定理 II 是准素理想表示------换成一个最短表示，这是始终可以做到的。把属于同一素理想的准素理想合并，便依 §\,5, 3 得到所求表示。准素分量可称为最大的，因为其中任意几个的最小公倍数已不再是准素理想。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 7.\par}
\vspace{0.35em}
{\bfseries\large 假定双链条件下的理想论。\par}
\end{center}\nopagebreak[4]

同目前已经发展出的理论相比，这里得到的简化建立在 1. 和 2. 中将给出的引理上。

1. \emph{若在一个无零因子的交换环中倍数链条件成立，则该环同时就是一个域。} 需要证明的是，对 $a\ne0$，方程 $ax=b$ 在环中总有一个解。它不可能有多于一个解，则由环被假定无零因子推出。

令 $\ma$ 为由 $a$ 导出的主理想。按假设，幂的序列在有限步后中止；设 $\ma^m$ 等于所有后继幂。若 $\mb$ 表示由 $b$ 导出的主理想，则有 \[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{其中}\quad \ma^{m+1}\mb=(a^{m+1}b).
\] 这特别给出元素 $a^m b$ 的一个表示，其中 $n$ 表示一个整数符号：\[
 a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\] 其中 $c$ 又是 $\mR$ 中的元素。由于按假设没有零因子，由此得到 $b=ac$，从而证明了域性质。

2. 由 1. 立即得到下面的\par \emph{引理：} \emph{若在一个交换环中倍数链条件成立，则一个素理想没有任何不同于 $\mo$ 的真因子。}

同样得到\emph{补充}。\emph{若只满足公理 II--模每个不同于零理想的理想的倍数链条件------则每个不同于零理想的素理想没有任何不同于 $\mo$ 的真因子。}

\NFolio{30}{49}事实上，模素理想 $\mpideal$ 的剩余类环按定义是无零因子环；又因同态性，倍数链条件在其中也成立，所以依 1. 它是一个域。由于 $\mpideal$ 的因子同该剩余类环中的理想一一对应，$\mpideal$ 没有任何不同于 $\mo$ 的真因子\footnote{这里并不要求 $\mR$，从而也不要求 $\mo$------由 $\mR$ 全体元素组成的单位理想------具有单位元，尽管依 1. 剩余类环中存在单位类。最简单的例子是全体偶数组成的系统；它属于补充的较弱情形。}。

\textbf{定理 IV。} \emph{若在一个交换环中双链条件成立，则在一个理想的每个最短表示中，那些不属于单位理想 $\mo$ 的准素分量都是唯一确定的。}

\emph{补充。} \emph{在假定公理 I 和 II 时，定理 IV 对每个不同于零理想的理想成立。}

设 $
\mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
$ 是 $\mm$ 由最大准素分量给出的两个最短表示，并设 $\mo,\mpideal_1,\ldots,\mpideal_r$ 以及 $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}$ 分别是相伴素理想。若没有出现属于 $\mo$ 的准素理想，就省去 $\mq$ 或 $\mbar\mq$。由于 $
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm)
$，每个 $\mbar\mpideal_i$ 必整除某个 $\mpideal_i$，所以依引理与它相同。反过来，每个 $\mpideal_k$ 也必与某个 $\mbar\mpideal_k$ 相同；因此，不同于 $\mo$ 的素理想彼此一致，可编号为 $\mpideal_\lambda=\mbar\mpideal_\lambda$。又有 $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$，从而 $\mq_\lambda\equiv0(\mbar\mq_\lambda)$，因为其余分量不被 $\mpideal_\lambda$ 整除，因而对 $\mbar\mq_\lambda$ 相对素。反向同理有 $\mbar\mq_\lambda\equiv0(\mq_\lambda)$，所以不属于 $\mo$ 的准素分量唯一确定。最后，若 $\mq$ 确实出现，则由表示的最短性，$\mbar\mq$ 也必出现；这样也证明了相伴素理想的唯一性。这个唯一性证明还表明，任何不含属于 $\mo$ 的准素分量的表示本身就是最短的。

3. 若在双链条件的假设之外再加上单位元的存在，则定理 IV 加强为：

\textbf{定理 V。} \emph{若在一个带单位元的交换环中双链条件成立，则每个理想都可唯一地表示为有限多个两两互素的准素理想的乘积。}

\emph{补充。} \emph{在假定公理 I、II、III 时，定理 V 对每个不同于零理想的理想成立。}

由于单位元存在，有 $\mo^2=\mo$，于是每个属于 $\mo$ 的准素理想都等于 $\mo$，因而不能出现在一个不同于 \NFolio{30}{50}$\mo$ 的理想的最短表示中。因此，按定理 IV，准素分量唯一确定。同时，任何表示在删去 $\mo$ 后都会成为一个最短表示。按 2. 中的引理，两个不同的素理想总是互素的；于是其准素分量也同样互素，最小公倍数就成为乘积。

由这些假设还得到下面的

\emph{引理。} \emph{在一个带单位元并满足双链条件的交换环中，除单位理想外，对理想 $\mm$ 相对素的素理想，恰好就是那些不整除 $\mm$ 的素理想。相对素与互素这两个概念重合。}

\emph{补充。} \emph{在假定公理 I、II、III 时，须假定 $\mm$ 不同于零理想。}

若 $\mpideal$ 不整除 $\mm$，则它不同于所有属于 $\mm$ 的素理想；依 2. 中的引理，它不被其中任何一个------都不同于 $\mo$ 的------素理想整除。所以 $\mpideal$ 对每个准素分量相对素，从而对 $\mm$ 相对素。同时 $\mpideal$ 同每个准素分量互素，从而同 $\mm$ 互素。

若 $\mpideal\ne\mo$ 整除 $\mm$，则它必与一个相伴素理想相同。例如设它属于分量 $\mq=\mq_1$，则 $\mq:\mpideal$ 是 $\mq$ 的真因子，因为 $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$；$\not\equiv0(\mq)$。同时，$\mq:\mpideal$ 作为 $\mpideal^{\varrho-1}$ 的因子，只能被一个素理想 $\ne\mo$ 整除，因而是准素的。由于分解的唯一性，可被 $\mm:\mpideal$ 整除的乘积 $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$ 也成为 $\mm$ 的真因子；所以 $\mpideal$ 不对 $\mm$ 相对素。

因此，一个理想 $\mt\ne\mo$ 当且仅当属于 $\mt$ 的素理想没有一个整除 $\mm$ 时，才对 $\mm$ 相对素；在这种情形下，$\mt$ 也同 $\mm$ 互素。反过来，两个互素理想总是互相相对素（§\,5, 5）；所以在上述假设下，这两个概念重合。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 8.\par}
\vspace{0.35em}
{\bfseries\large 在分式域中整闭条件下的理想论。\par}
\end{center}\nopagebreak[4]

到目前为止所发展的理想论，现在要通过加入最后两个公理而加强为通常的形式。

1. \emph{引理。} \emph{设 $\mR$ 是带单位元且无零因子的交换环，并且在 $\mR$ 中假定因子链条件成立（公理 \NFolio{30}{51}I、III、IV），那么由 $\ma=\ma\mb$ 和 $\ma\ne(0)$ 总能推出 $\mb=\mo$。所以，对所有不同于零理想和单位理想的理想，都有 $
        \mc^\varrho\ne\mc^{\varrho+1}
$}\footnote{相反，在同样的假设下，\emph{不能}从 $\ma\mb=\ma\mc$ 推出 $\mb=\mc$，如下例所示，其中 $\mR$ 取为关于 $x,y$ 的、系数取自一个域的多项式领域：$\ma=(x,y)$；$\mb=(x^2,xy,y^2)$；$\mc=(x^2,y^2)$。事实上 $\ma\mb=\ma\mc=\ma^3$；但 $\mb\ne\mc$。}。
\par 证明与 §\,1, 3 的引理相同，因为可把 $\ma\mb$ 看成关于 $\mb$ 的有限模。令 $\alpha_1,\ldots,\alpha_n$ 是由公理 I 保证存在的 $\ma$ 的一个理想基；由 $\ma=\ma\mb$ 得到方程组 $
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$ 其中当 $i=1,\ldots,n$ 时 $b_{ik}\equiv0(\mb)$。

由于 $\mR$ 被假定为无零因子，由此得到 $|b_{ik}-e_{ik}|=0$，其中 $i\ne k$ 时 $e_{ik}=0$，而 $e_{ii}=e$。由方程 $
        e^n+b_1e^{n-1}+\ldots+b_n=0
$ 其中 $b_i\equiv0(\mb)$，便得到 $e\equiv0(\mb)$，从而 $\mb=\mo$。

2. 现在只需证明：在公理 I 至 IV 之外再加上\emph{分式域中整闭性}（公理 V）的假定，就可推出每一个不同于零理想的\emph{准素理想都是它的相伴素理想的一个幂}。由此得到的表示 $
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
$ 对所有不同于零理想的理想的\emph{唯一性}，已经由定理 V 和 1. 中的引理证明；同时也已经证明，这些素理想没有任何不同于单位理想的真因子。证明先借助 Dedekind 推论 II（§\,1, 4）对指数二给出；一般情形则用完全归纳法。

\emph{引理。}\emph{在假定公理 I 至 V 时，指数为二的准素理想除 $\mq=\mpideal^2$ 外别无其他。}

为证明这一点，须说明：由 $
        \mpideal^2\equiv0(\mq);
        \ \mq\equiv0(\mpideal);
        \ \text{但 }\mq\not\equiv0(\mpideal^2)
$ 必然推出 $\mq$ 等于 $\mpideal$。于是设 \[
        c\equiv0(\mq);
        \qquad\text{因此 } c\equiv0(\mpideal);
        \qquad\text{但 } c\not\equiv0(\mpideal^2).
\] 由 §\,7, 3 的引理，$\mo c:\mpideal$ 是 $\mo c$ 的真因子；所以存在一个元素 $b$，使得 \[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{但 }b\not\equiv0(\mo c);
\] 因此 $\gamma=b/c$ 不是整的，即它属于分式域而不属于 $\mR$。

现在须证明 $b\not\equiv0(\mpideal)$；由于 $\mq$ 是属于 $\mpideal$ 的准素理想，由此便得到 $\mpideal\equiv0(\mq)$。

依 Dedekind 推论 II，存在 $\mR$ 中的元素 $m,n$，使得 $
        \gamma=b/c=m/n
$ 并且 $m^2/n$ 也不是整的；也就是说，\[
        bn=mc;
        \qquad m\not\equiv0(\mo n);
        \qquad m^2\not\equiv0(\mo n)
\] 把 $b\mpideal$ 乘以 $m$，得到 \[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{因而}\qquad \equiv0(\mo nb)
        \qquad\text{并由此得}\qquad m\mpideal\equiv0(\mo n),
\] \NFolio{30}{52}最后一步成立是因为所论的环没有零因子。由此得到 \[
        m\not\equiv0(\mpideal)\quad\text{因为}\quad m^2\not\equiv0(\mo n)\quad\text{且}\quad n\equiv0(\mpideal);
\] 后者由 §\,7, 3 的引理得出，因为由于 $m\not\equiv0(\mo n)$，$\mo n:\mpideal$ 是 $\mo n$ 的真因子。四个关系 \[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\] 则给出 $b\not\equiv0(\mpideal)$。事实上，因为 $\mpideal^2$ 是准素的，先有 $mc\not\equiv0(\mpideal^2)$；再由 $bn=mc$ 得到 $b\not\equiv0(\mpideal)$。引理得证。

3. \emph{引理。}\emph{在假定公理 I 至 V 时，指数为 $\varrho$ 的准素理想除 $\mq=\mpideal^\varrho$ 外别无其他。}

该引理可由 2. 中的引理推出，无须再使用这些公理\footnote{从引理 2 推出引理 3 的证明，见 Masazo Sono, On Congruences II, §§\,9 和 10。参见注 $^{19)}$。}。为了证明，首先须说明：

        \emph{若} $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$，\emph{则对每个} $\sigma$ \emph{有} $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$。

由 2. 中的引理，有 $\mpideal=(\mo c,\mpideal^2)$。所以，若假定 $
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma)
$，则乘以 $\mpideal$ 并应用分配律，得到 \[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\] 待证的引理可化为如下第二种表述：

        \emph{若} $\mq\equiv0(\mpideal^\sigma);
        \ \not\equiv0(\mpideal^{\sigma+1})$，\emph{并且} $\mpideal^{\sigma+\lambda}\equiv0(\mq)$，\emph{其中} $\lambda\geqq1$，\emph{则} \emph{也有} $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$。

因为由于 $\mq\equiv0(\mpideal)$；$\not\equiv0(\mpideal^{\varrho+1})$，对每个准素理想都存在这样的指数 $\sigma\geqq1$；这里 $\mq\not\equiv0(\mpideal^{\varrho+1})$ 由 $\mpideal^\varrho\equiv0(\mq)$ 以及按 1. 中的引理成立的 $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ 推出。有限次应用第二种表述，便得到 $\mpideal^\sigma\equiv0(\mq)$，从而 $\mq=\mpideal^\sigma$。

在第二种表述的假设下，利用 $\mpideal^\sigma$ 的上述表示，对 $\mq$ 中每个元素 $q$ 都有 \[
        q\equiv bc^\sigma(\mpideal^{\sigma+1})
        \qquad\text{其中 } b\not\equiv0(\mpideal)
        \quad\text{或}\quad
        bc^\sigma\equiv0(\mq,\mpideal^{\sigma+1}).
\] 由于 $(\mq,\mpideal^{\sigma+1})$ 是准素理想，由此得到 $
        c^\sigma\equiv0(\mq,\mpideal^{\sigma+1})$ 或者 \[
        c^{\sigma+\lambda-1}\equiv0(\mq,\mpideal^{\sigma+\lambda})\quad\text{从而}\quad\mpideal^{\sigma+\lambda-1}\equiv0(\mq).
\]

4. 总结起来得到：

\textbf{定理 VI。} \emph{若在一个交换环中公理 I 至 V 成立，则每个不同于零理想和单位理想的理想，都可唯一地表示为有限多个不同于零理想和单位理想的素理想的幂的乘积；这些素理想没有任何不同于单位理想的真因子。}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 9.\par}
\vspace{0.35em}
{\bfseries\large 由所假定的分解推出公理。\par}
\end{center}\nopagebreak[4]

\NFolio{30}{53}为了也能反过来从通常理想分解的存在推出这些公理，而这种通常理想分解按定理 VI 又由公理 I 至 V 推出，必须以下列形式来假定分解。

\emph{假设。} \emph{在交换环 $\mR$ 中，每个不是由零元或单位元导出的理想，都可唯一地表示为素理想幂的乘积。这些素理想是并非由单位元导出的单纯理想；也就是说，它们没有不同于 $\mo$ 的真因子；反过来，所有单纯理想都是素理想。这里的唯一性以如下严格形式成立：对每个不是由零元或单位元导出的理想，都有 $
        \ma^\varrho\ne\ma^{\varrho+1}
$。}

这里并不预先假定单位元存在；若没有单位元，则“不是由单位元导出”这一条件不构成任何限制。

1. \emph{证明公理 III（单位元的存在）。} 假定公理 III 不成立；须证明 $\mo^2$ 是单纯理想却不是素理想，从而与假设矛盾。由唯一性假设，$\mo\ne\mo^2$；所以 $\mo\not\equiv0(\mo^2)$，而 $\mo^2\equiv0(\mo^2)$，因而 $\mo^2$ 不是素理想。但 $\mo^2$ 是单纯的；因为 $\mo^2$ 不可能被任何不同于 $\mo$ 的素理想整除，所以依所假定的乘积表示，它没有任何不同于 $\mo$ 或 $\mo^2$ 的因子。

2. \emph{证明公理 IV（环没有零因子）。} 若 $a$ 是零因子，即 $ab=0$，但 $a\ne0$ 且 $b\ne0$，则把由 $a$ 和 $b$ 导出的主理想的表示相乘，得到 $
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k}
$ 其中各 $\mpideal$ 都不同于零理想和单位理想；后一点是因为单位元已经存在。把这个表示取成最短的，意即删去任何一个因子都会给出零理想的一个真因子；由于关于零理想并未假定唯一表示，这个条件并非自动成立。若该表示中只出现一个素理想，则 \NFolio{30}{54}$
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1}
$ 与严格唯一性要求矛盾。若出现一个以上的素理想，则 \[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\] 因为单位元存在，$\mpideal_1$ 同其余各素理想互素。这里同样得到与严格唯一性要求的矛盾。

3. \emph{证明公理 I 和 II（链条件）。} 这些假设对每个非零理想给出：\emph{整除关系蕴含乘积表示}；也就是说，由 $\mm\equiv0(\ma)$ 和 $\ma\ne\mo$ 得到 $\mm=\ma\mb$，其中 $\mb\not\equiv0(\mm)$。设 \[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\quad\text{且}
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\] 于是每个 $\mbar\mpideal$ 都同某个 $\mpideal$ 相同，并且 $\sigma_i\leqq\varrho_i$；所以断言成立，可取 $\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$，其中某些 $\sigma_i$ 当然可以为零。因而，$\mm$ 只有有限多个因子，恰好对应于有限多个组合 $0\leqq\sigma_i\leqq\varrho_i$；所以模 $\mm$ 的剩余类环满足双链条件。这样便证明了公理 I 和 II：因子链条件在 $\mR$ 本身中也成立，因为零理想的每个真因子都不是零理想。

\emph{公理} V \emph{即分式域中的整闭性的证明}，要用到理想分解的通常推论；所以须先推导这些推论。

4. \emph{模每个非零理想的剩余类环都是主理想环。}可假定该理想不同于单位理想，因为对只含零元的剩余类环，断言显然成立。

先设该理想是准素的，$\mq=\mpideal^\varrho$，并且 $c\equiv0(\mpideal)$；$\not\equiv0(\mpideal^2)$，则由 3. 推出 $\mo c=\mpideal\ma$，其中 $(\ma,\mpideal)=\mo$。于是对每个 $\sigma\leqq\varrho$ 有 $
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$；因而，在模一个准素理想的剩余类环中，每个理想都是主理想。现在一般地设 \[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{其中 }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{设}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\] 为剩余类环作为直和的相应表示（§\,4, 5）。这时 $\mbar\ma_i$ 同构于 $\mR\mid\mq_i$，所以 $\mbar\ma_i$ 中每个理想都是主理想。若 $\mbar\mc$ 是剩余类环中的任意理想，则 $\mbar\ma_i\mbar\mc$ 是主理想 $\mbar\ma_i\mbar c_i$；于是得到 \[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\] \NFolio{30}{55}其中置 $\mbar c=\mbar c_1+\ldots+\mbar c_r$。因为由于 $\mbar\ma_i\mbar\ma_k=(0)$ 以及 $\mbar c_i\equiv0(\mbar\ma_i)$，$\mbar\ma_i$ 中的主理想 $\mbar\ma_i\mbar c_i$ 与 $\mbar\ma_i\mbar c$ 相同。

主理想环定理还可表述如下：

\emph{若 $\mc$ 是任意理想，则可把它乘以一个同给定理想 $\mb$ 互素的理想而化为主理想。}

事实上，置 $\mm=\mb\mc$；则 $\mc$ 模 $\mm$ 后成为主理想，即 $
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$ 所以 $\mo c=\mc\ma$ 且 $(\ma,\mb)=\mo$。

5. \emph{分式理想的理论。} 分式域 $\mK$ 中的每个有限 $\mR$-模称为\emph{分式理想}。

\textbf{定理。}\emph{$\mK$ 中不同于零模的有限 $\mR$-模关于乘法构成 Abel 群。}

两个有限 $\mR$-模的积仍是有限 $\mR$-模；乘法满足结合律和交换律；由于 $\mA=\mo\mA$，单位理想是这个系统的单位元。因此，只须证明方程 $\mathfrak A\mX=\mo$ 在有限 $\mR$-模的系统中总有解。

\textbf{预备说明。}若方程 $\mathfrak A\mT=\mathfrak B$ 有且只有一个解，则 $\mT$ 等于模商 $\mathfrak B:\mathfrak A$（§\,5, 4）。因为 \[
        \mT\equiv0(\mathfrak B:\mathfrak A);\quad
        \text{因而 }\mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A\cdot(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{或}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\] 现在先设 $\mathfrak A$ 是\emph{主模}，$\mathfrak A=(\alpha)$；则 $\mX=(e/\alpha)$ 是 $\mathfrak A\mX=\mo$ 的解，并且 $\mX$ 仍是有限 $\mR$-模。由此得到：\emph{每个有限 $\mR$-模都是 $\mR$ 中两个理想的模商}，这也说明了“分式理想”这一名称。事实上，设 $\tau_1,\ldots,\tau_r$ 是 $\mT$ 的一个模基，置 $\tau_i=t_i/a$，并令 $\mt$ 是 $\mR$ 中由 $t_i$ 导出的理想；则 $\mo a\cdot\mT=\mt$，所以依预备说明 $\mT=(\mt:\mo a)$，这里的商取在 $\mK$ 中。

现在可以一般地给出 $\mathfrak A\mX=\mo$ 的解。置 $\mathfrak A=\ma:\mo c$，并取 $\mb$ 使 $\ma\mb$ 等于主理想 $\mo a$。于是得到 $
        \mathfrak A c=\ma$ 由此 $
        \mathfrak A\mb c=\mo a$ 或者 $
        \mathfrak A\cdot(\mb c:\mo a)=\mo$；这里 $\mX$ 是一个理想除以一个主理想所得的商，所以仍是有限 $\mR$-模。由这样\emph{已经证明的群性质}还可得到：\emph{任意两个理想的模商 $\ma:\mb$}，作为方程 $\mb\mX=\ma$ 的解，\emph{是有限 $\mR$-模}。

6. 由群性质得到以下进一步推论。

\NFolio{30}{56}6$\alpha$. \emph{可以约去}；也就是说，$\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ 当且仅当 $\mathfrak T=\mathfrak A:\mathfrak B$。事实上，从 $\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M$ 得到 $\mathfrak T\mathfrak B=\mathfrak A$，反过来也一样。

6$\beta$. 每个\emph{分式理想}（有限 $\mR$-模）\emph{都有一个表示}：$\mathfrak C=\ma:\mb$，\emph{其中} $\ma$ \emph{和} $\mb$ \emph{互素}；这个条件\emph{唯一地确定} $\ma$ 和 $\mb$。表示的可能性由 5. 和 6$\alpha$ 得到；而从 $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ 得到 $\ma\mbar\mb=\mb\mbar\ma$，若 $\ma,\mb$ 以及 $\mbar\ma,\mbar\mb$ 各自互素，便得到唯一性。

6$\gamma$. 每个\emph{由非整}（即属于 $\mK$ 而不属于 $\mR$ 的）\emph{元素导出的主模} $\mo\eta$ \emph{都可表示为主理想之商，使得分子的任何幂都不被分母整除}。设 $\mo\eta=\mb:\mc$ 为约简后的表示，因而 $(\mb,\mc)=\mo$；再（依 4.）设 $\mo b=\mb\ma$ 且 $(\ma,\mc)=\mo$。于是 $
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc
$，又由于 $\ma\mc=\mo b:\mo\eta$，$\ma\mc$ 也成为主理想，所以 $
        \mo\eta=\mo b:\mo c
$。但由于 $(\ma,\mc)=\mo$ 和 $(\mb,\mc)=\mo$，$\ma\mb$ 的任何幂都不被 $\mc$ 整除。

7. \emph{证明公理} V，\emph{即分式域中的整闭性。}由 6$\gamma$，每个 \emph{$\mK$ 中的非整元素都有一个商表示} $
        \eta=a/c
$ 使得在 $\mR$ 中\emph{分子的任何幂都不被分母整除}。因为由 $\mo\eta=\mo b:\mo c$ 可知，$\eta$ 与商 $b/c$ 只相差 $\mR$ 中的一个单位。这样的元素 $\eta$ 不可能满足任何把它刻画为关于 $\mR$ 为整的方程；因为由 $
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
$ 会得到 $\mR$ 中的 $a^n\equiv0(\mo c)$。

8. 推论：\emph{若交换环 $\mR$ 满足公理 I 至 IV，并且每个准素理想都不可约，则公理 V，即分式域中的整闭性，也成立。} 由于公理 I 至 III，每个素理想幂 $\mpideal^\varrho$ 同时是准素理想；特别是对 $\mpideal^2$ 也是如此；因此依假设 $\mpideal^2$ 是不可约理想。由此须证明表示 $
        \mpideal=(\mo c,\mpideal^2)
$ 因为这样便由 §\,8, 3 的引理得到每个准素理想都是素理想幂，而这同其余假设一起依 7. 推出整闭性。

由因子链条件，有 $
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2)
$ 其中作为 $c$ 的乘子的，只须考虑模 $\mpideal$ 的剩余类，而且可假定 $c$ 关于模 $\mpideal$ 的剩余类域线性无关。若 $k>1$，由这种线性无关性便得到一个表示：$
        \mpideal^2=[\mq_1,\mq_2]$，其中置 $\mq_1=(\mo c_1,\mpideal^2)$ 和 $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$；于是 $\mq_1$ 和 $\mq_2$ 都成为 $\mpideal^2$ 的真因子，而 $\mpideal^2$ 就会可约，与假设矛盾。因此 $\mpideal=(\mo c,\mpideal^2)$ 以及由此推出的结论得证。

反过来，由公理 I 至 V \NFolio{30}{57}立即可知每个准素理想都不可约，因为素理想幂 $\mpideal^\varrho$ 不可能表示为形如 $\mpideal^\sigma$ 和 $\mpideal^\tau$ 的真因子的最小公倍数。

9. \emph{若允许环中有零因子，则由公理 I 至 III 以及分式环中的整闭性，并不能推出每个准素理想都不可约}\footnote{参见注 $^{12)}$。}。令 $\mT$ 是一个满足除整闭性外公理 I 至 IV 的环；这种环确实存在。例如，若 $\mR$ 满足公理 I 至 V，则在 $\mR$ 的分式域的有限扩张域中，除全体关于 $\mR$ 为整的元素所成系统外，各个有限阶都是这样的环（§\,3, 2）。由推论 8，$\mT$ 中存在\emph{可约}的准素理想 $\mq$。令 $\mpideal^\sigma$ 是 $\mq$ 的一个真倍数，并令 $\mbar\mR$ 为剩余类环 $\mT|\mpideal^\sigma$；于是与 $\mq$ 对应的理想 $\mbar\mq$ 是一个不同于零理想的\emph{可约}准素理想。在 $\mbar\mR$ 中，公理 I 至 III 成立，而且分式环中的整闭性也成立。事实上，因为 $\mT$ 中每个不被 $\mpideal$ 整除的元素都同 $\mpideal^\sigma$ 互素，所以 $\mbar\mR$ 中所有正则元素都是单位；因而 $\mbar\mR$ 与它的分式环相同。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 10.\par}
\vspace{0.35em}
{\bfseries\large 双链条件与合成列。\par}
\end{center}\nopagebreak[4]

下文将证明，对于任意假定为良序的模领域（§\,2），\emph{双链条件成立这一假设}------即每条模的因子链和每条模的倍数链都在有限步后终止------与\emph{存在合成列这一假设}等价\footnote{该领域中的模关于加法构成 Abel 群；确切地说，因为乘子领域由 $\mR$ 中的元素组成，所以它们是\emph{广义} Abel 群。由于所论的是 Abel 群，合成列的概念与主列的概念重合。若把“模”理解为任意一个非交换的、也可以是广义的群的全体正规子群，本节的定理仍然成立。这里采用的记号与前文略有不同，正是为了使人联想到群论。}。把模领域特殊化为交换环，便得到该环全体理想系统的相应结论；此时在第 2 点中须处处把模同构换成环同构。

若在模领域 $\mG$ 中，除 $\mG$ 本身和零模 $\mE$ 外再无其他 $\mR$-模，则称 \NFolio{30}{58}$\mG$ \emph{单纯}。若 $\mG|\mA$ 单纯，则称模 $\mA$ \emph{在 $\mG$ 中单纯}（极大正规子群）。

\emph{倍数链} $
        \mG,\mA_1,\ldots,\mA_r,\mE
$ \emph{称为 $\mG$ 的长度为 $r$ 的合成列}，如果链中所有模互不相同，而且每一个模都\emph{在前一个模中单纯}，也就是说，剩余类模（商群）$\mA_{i-1}|\mA_i$ 以及 $\mG|\mA_1$ 和 $\mA_r$ 都是单纯模领域。通过形成剩余类模 $\mG|\mA$，$\mG$ 中存在一条止于 $\mA\ne\mE$ 的合成列这一情形，可以归结为通常的合成列情形。

1. \emph{若假定 $\mG$ 中双链条件成立，则 $\mG$ 中存在合成列}------这里假定 $\mG\ne\mE$。由 $\mG$ 的良序性和因子链条件，可以像在 §\,6 中那样，借助准字典序得到全体模所成系统的一个良序。凭借这个良序，由因子链条件的假设推出至少存在一个\emph{在 $\mG$ 中单纯的模}。事实上，令 $\mE_1$ 为该良序中 $\mE$ 的第一个真因子，一般地令 $\mE_i$ 为 $\mE_{i-1}$ 的第一个真因子，则完全确定的链 $
        \mE,\mE_1,\ldots,\mE_i,\ldots
$ 在有限步后终止，因而必然导向一个在 $\mG$ 中单纯的模 $\mA_1$。若 $\mA_1\ne\mE$，则用同一方法可得一个在 $\mA_1$ 中单纯的模 $\mA_2$；一般地，若 $\mA_{i-1}\ne\mE$，则存在一个在 $\mA_{i-1}$ 中单纯的模 $\mA_i$。这样便得到一条完全确定的倍数链 $
        \mG,\mA_1,\ldots,\mA_i,\ldots
$ 它依倍数链条件在有限步后终止，因而给出 $\mG$ 的一条\emph{合成列}。

2. \emph{若假定 $\mG$ 中存在合成列，则 $\mG$ 中双链条件成立。} 证明采用完全归纳法，而且\emph{无须假定} $\mG$ 具有良序。在归纳步骤中，同时还得到 Jordan--Hölder 定理的一个证明，它只以存在合成列为假设\footnote{关于环的情形，参见 Masazo Sono（注 $^{19)}$）, On Congruences I, §\,11--13。该文还讨论了非交换群中合成列的对应物，即列 $\mR,\mA_1,\ldots,\mA_r,\mE$，其中每个 $\mA_i$ 都是 $\mA_{i-1}$ 中的理想且在其中单纯，但不必是 $\mR$ 中的理想。事实上，只要把倍数链理解为 $\mG,\mA_1,\ldots,\mA_i,\ldots$ 这种列，其中每个 $\mA_i$ 都在 $\mA_{i-1}$ 中正规，并相应地定义因子链，上述全部论证对于非交换群仍然成立。另参见 Dedekind, Über die von drei Moduln erzeugte Dualgruppe（Math. Ann. 53 (1900), 第 371--403 页）。该文对于更一般的领域（模群），也只在存在合成列这一假设下证明了 Jordan--Hölder 定理（§\,6, XVI）。在那里，第二同构定理由一个稍弱的对应关系取代，因而定理的表述也稍弱；但其证明在原理上与这里给出的证明相同。}。

先设 $\mG$ 单纯，即 $r=0$，于是只存在唯一的合成列 $\mG,\mE$。这时下列前提成立：

$\alpha$) 通过每个在 $\mG$ 中单纯的模都可以作出一条合成列。\par
$\beta$) \NFolio{30}{59}Jordan--Hölder 定理：每条合成列都有相同的长度，并且商群（剩余类模）的系统除排列次序外都一致，亦即相应的商群彼此同构。\par
$\gamma$) 通过每个不同于 $\mG$ 的任意的模都可以作出一条合成列。\par
$\delta$) 倍数链条件成立。\par
$\varepsilon$) 因子链条件成立。

因此，对于每个具有长度为 $\bar r<r+1$ 的合成列的模领域，都可以认为前提 $\alpha)$ 至 $\varepsilon)$ 已经成立。现在要证明它们成立，\emph{假定在 $\mG$ 中存在一条合成列} $
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
$，\emph{其长度为 $r+1$。}

2$\alpha$. 若不存在不同于 $\mA$ 而又在 $\mG$ 中单纯的模，则无须证明。于是设 $\mB$ 是一个在 $\mG$ 中单纯的模 $\ne\mA$；须证明 $\mG$ 中存在一条\emph{通过 $\mB$ 的合成列}。因为 $\mA$ 和 $\mB$ 都在 $\mG$ 中单纯而又彼此不同，所以必有 $(\mA,\mB)=\mG$；再置 $\mM=[\mA,\mB]$，由第二同构定理（§\,4, 2）得到 \[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{且}\qquad
        \mG|\mA\simeq\mB|\mM:
\] 因此 $\mM$ 在 $\mA$ 和 $\mB$ 中都单纯。由于 $\mA$ 有一条长度为 $r<r+1$ 的合成列，依前提 $\alpha)$ 和 $\beta)$，$\mA$ 中便有一条长度为 $r$ 且通过 $\mM$ 的合成列，例如 $
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$ 于是 $
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
$ 就是 $\mG$ 中一条通过 $\mB$ 的合成列。

2$\beta$. 为\emph{证明 Jordan--Hölder 定理}，设 \[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{且}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE
 \quad\text{其中 } s\geqq r
\] 是 $\mG$ 的两条合成列。若这里 $\mA$ 等于 $\mB$，则由对 $r<r+1$ 成立的前提，一切都已解决。在另一情形下，同 2$\alpha$ 中构造的列 \[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{与}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\] 比较，便得到如下结果：依对 $r<r+1$ \NFolio{30}{60}所作的假设，(1) 与 (3) 的商群系统相同；(2) 与 (4) 的商群系统也相同，因为 (4) 中通过 $\mB$ 的合成列长度为 $r$；所以 $s$ 等于 $r$。再由于 2$\alpha$ 中给出的同构，(3) 与 (4) 之间也一致，从而 (1) 与 (2) 之间一致，于是\emph{Jordan--Hölder 定理得证}。

2$\gamma$. \emph{预备说明。} \emph{设 $\mA,\mB,\mH$ 是 $\mG$ 中的模，并且 $\mB$ 在 $\mA$ 中单纯；那么模} $(\mB,\mH)$ 和 $(\mA,\mH)$ \emph{或者相同，或者} $(\mB,\mH)$ \emph{在} $(\mA,\mH)$ \emph{中单纯。} 由第二同构定理（§\,4, 2）得到：\[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{或者——由于 }\mB\equiv0(\mA)\text{ ——}\\
(\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{其中}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\] 这里 $\mC\equiv0(\mA)$；另一方面，由于 $\mB\equiv0(\mA)$ 和 $\mB\equiv0((\mB,\mH))$，又有 $\mB\equiv0(\mC)$；所以 $\mC$ 位于 $\mA$ 与 $\mB$ 之间，依假设便与 $\mA$ 或 $\mB$ 相同，预备说明由此得证。

现在再令 $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$ 是 $\mG$ 的一条合成列，并令 $\mH$ 是 $\mG$ 中任意一个不同于 $\mG$ 的模。为了证明\emph{有一条合成列通过 $\mH$}，形成模的列 $
        \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH
$ 依预备说明，其中彼此不同的模 $\mG,\mC,\mC_1,\ldots,\mC_s,\mH$ 构成一条从 $\mG$ 到 $\mH$ 的合成列；所以 $\mC$------在 2$\alpha$ 的特殊情形中它与 $\mH$ 重合------是一个在 $\mG$ 中单纯的模。因此，由 2$\alpha$，$\mC$ 中存在一条长度为 $r<r+1$ 的合成列；从而依归纳假设，可以在 $\mC$ 中作出一条通过 $\mH$ 的合成列。再添上 $\mG$，便得到 \emph{$\mG$ 中一条通过 $\mH$ 的合成列}。反复应用这一论证还表明，尤其可以把这样的合成列取为从 $\mG$ 到 $\mH$ 所构造之列的延长。

2$\delta$. \emph{证明倍数链条件。} 仍假定 $\mG$ 中存在一条长度为 $r+1$ 的合成列，并令 $\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ 是一条倍数链；这里假定每一个模都是前一个模的真倍数。假定该链从 $\mG$ 开始并不限制一般性，因为总可以把 $\mG$ 添加为首项。由 2$\gamma$，$\mG$ 中存在一条通过 $\mB$ 的合成列，因而 $\mB$ 有一条长度更短的合成列。于是依归纳假设，链 $\mB,\mB_1,\ldots,\mB_\nu,\ldots$ 在有限步后终止；添加 $\mG$ 延长而成的链也同样终止。

2$\varepsilon$. \emph{证明因子链条件。} \NFolio{30}{61}仍假定 $\mG$ 中存在一条长度为 $r+1$ 的合成列，并令 $\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ 是一条因子链；这里假定每一个模都是前一个模的真因子。假定该链从 $\mE$ 开始同样不限制一般性。由 2$\gamma$，$\mG$ 中存在一条通过 $\mC$ 的合成列，所以 $\mG|\mC$ 中存在一条长度更短的合成列。于是依归纳假设，$\mG|\mC$ 中的因子链 $\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ 在有限步后终止。由一一对应------依第一同构定理（§\,4, 2）------原来以 $\mC$ 开始的链也在有限步后终止，因此添加 $\mE$ 延长而成的链也同样终止。

\emph{至此已经证明：存在合成列与双链条件成立这两个假设彼此等价。}

\begin{center}
（1925 年 8 月 13 日收稿。）
\end{center}

\PaperStart{31}{1927}{代数数域或代数函数域的阶的判别式定理}\NFolio{31}{82}
\setcounter{footnote}{0}

\section*{31. 代数数域或代数函数域的阶的判别式定理}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927)，第 82--104 页

\emph{埃米·诺特}（哥廷根）\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

众所周知，\emph{Dedekind} 的判别式定理说：一个素数整除域判别式，当且仅当它至少能被某个素理想的平方整除。

\protect\Example{72}我将在下文证明，这一定理对于（有限）代数数域的所有有限阶------也就是说，对于所有含有全体有理整数之环的、由整数构成的环------仍然成立，其表述如下：\emph{一个素数 $p$ \protect\Example{12}整除某个阶的判别式，当且仅当在主理想 $(p)$ 的（在该阶中成立的）理想分解}\srcfn{1)}{参见 \emph{E. Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 96 (1926), 第 26--61 页。所有定义均参照该文；下文称之为“理想论”。以下“阶”始终意指“有限阶”，“环”意指交换环。}\emph{------分解为最大准素分量------中，至少出现一个真正的准素理想，即一个并非素理想的准素理想。}

\protect\Example{42}因为对于主阶，即域中全体整数的系统，除素理想的幂以外不再有别的准素理想，所以 \emph{Dedekind} 的定理由此作为特例得出。

证明通过过渡到该阶模 \protect\Example{90}$(p)$ 的剩余类环，化归为如下环的分解理论：这些环相对于其内含的一个域具有有限秩；换言之，它们构成一个带有主单位、以同一个域为系数域的交换超复量系统。在这里，系数域特别是有理整数模 \protect\Example{89}$p$ 的剩余类域，而 $(p)$ 的分解在剩余类环中对应于零理想的分解。

\NFolio{31}{83}\protect\Example{110}\protect\Example{69}因此，若把这种有限秩环称为\emph{完全可约}的，只要它的零理想可以表示为有限多个素理想的最小公倍数，那么问题就在于寻找完全可约性的判据。首先得到的判据是：当系数领域为\emph{完美}域时，环完全可约，当且仅当把系数领域扩张为代数闭域后所得的扩张环完全可约。而对于这个扩张环，判别式不为零极易看出正是完全可约性的充要判据；\srcfn{1)}{\emph{Hilbert} 在一个特殊情形中也作类似论证：Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1896。} 又因为阶模每个素数所得的判别式化为剩余类环的判别式，判别式定理于是得到证明。\srcfn{2)}{相关研究也包括非交换情形，但限于\emph{主阶}（极大领域）并假定有理整数系数，见于刚刚出版的 \emph{A. Speiser} 的论文: Allgemeine Zahlentheorie, Naturf. Gesellschaft Zürich, 71 (1926), 第 8--48 页。亦参看该文所引美国文献。}

若考虑函数域而非数域，则阶现在必须包含全体整有理函数的基本领域；对于多个不定元的代数函数或整系数代数函数，则必须包含具有有理整数系数的全体整泛函的基本领域。在这种情形下，剩余类环中也可能出现\emph{非完美}系数领域的情形；例如在整系数泛函领域的情形下考虑按一个素数所得的剩余类环时。对于非完美域作为系数领域的情形，须按模素理想后的剩余类域是第一类扩张域还是第二类扩张域\srcfn{3)}{采用 \emph{Steinitz} 的通用说法，见 J. f. M. 137。参看本文 §\,2 第 4 节的注。}，来区分第一类和第二类素理想，并相应地区分第一类和第二类完全可约性。上面所述判据全都涉及第一类完全可约性，在完美情形中也只会出现这一种。因此，在最一般情形下，\emph{判别式定理}说：\emph{基本领域中的一个素元整除某个阶的判别式，当且仅当在 $(p)$ 的理想分解中，至少出现一个真正准素分量，或出现一个第二类素理想。}

对于主阶，这一事实最早由 \emph{Kronecker} 在例子中注意到；此前在 Festschrift 中还错误地给出仅对数域主阶有效的表述，不过没有完成的证明。对于主阶，\emph{Ostrowski}\srcfn{4)}{\emph{A. Ostrowski}: Zur arithmetischen Theorie der algebraischen Größen, Nachr. Gött. Ges. d. Wissensch. 1919。} 给出了上述判别式定理以及与之相连的进一步分歧定理的证明；同时该文也给出详尽的文献综述。最后，\emph{对于相对域的所有阶的判别式定理}作为直接推论得出，即通过对基本领域的每个素理想过渡到分式环。这种过渡的思想在特殊情形中已知，\emph{W. Krull}\srcfn{5)}{参见其 Danzig 讲演，Jhrbr. d. D. Math. Ver. 34, 第 121 页。} 从原则上加以强调；在更一般研究的框架下，\emph{H. Grell}\PairedNote{\Here-p31-p83-n6}{6)}{Beziehungen zwischen den Idealen verschiedener Ringe（将发表于 Math. Annalen）。} 给出了分式环的系统理论。

\NFolio{31}{84}这里对所有阶以及对完美和非完美系数领域所作的统一处理，除使用理想论外，还基于一开始就以有限秩环的理论、因而以有限扩张的一般概念为基础，而不是以由一个本原元生成的扩张概念为基础。因此，一个阶的模基以及其元素之间的关系，取代了域的本原元幂及其定义方程\srcfn{1)}{这一观点同 \emph{Dedekind} 关于高等复数的看法密切相关：Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1885。}，或者取代了基本型的幂及基本方程。

这样的模基在对基本领域的每个素元取模后，仍化为剩余类环的一组基；而即便对主阶而言，若基由本原元的幂组成，这一点也未必成立；一旦涉及多个不定元的整系数代数函数，由基本型的幂组成的基也未必如此。\srcfn{2)}{参看 \emph{Ostrowski}，前引文，“第一类不规则性”。} 换句话说：系数取自基本领域的一元多项式领域，按任意定义方程，甚至按基本方程取模后所得的剩余类环，模 $p$ 未必同主阶模 $(p)$ 的剩余类环同构。通常表述中的主要困难就在于这种同构的消失。由于这里并不引入这个辅助多项式领域，这些困难也就自动避免。同时，剩余类环的加法分解理论可以理解为方程乘法分解的对应物；在这里同样，分解为互素因子对应于多项式剩余类环中的加法分解。

须指出，判别式定理只能代表阶的一般分歧理论中的第一个定理，正如在主阶情形中，判别式定理还伴随着更精细的分歧理想理论，后者在那里允许更精确地决定指数。这个指数的决定，依赖于方程准素因子的幂表示，可解释为从 $\mathfrak p$ 到 $\mathfrak q=\mathfrak p^\varrho$ 的一个合成列长度的决定，并且大概会以这种形式出现在一般分歧理论中。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,1. 域的扩张环。}
\end{center}\nopagebreak[4]

1. 先列出一些\emph{关于任意环的说明}。若 $\mT$ 是一个环，$S$ 是 $\mT$ 中的一个元素系统，则所谓“由 $S$ 在 $\mT$ 中导出的环”，是指 $\mT$ 中所有含有 $S$ 的环的交。相应地定义“由 $S$ 在 $\mT$ 中导出的理想”，或在 $\mathsf{P}$ 是 $\mT$ 的一个子环时定义“由 $S$ 在 $\mT$ 中导出的 $\mathsf{P}$-模”。\srcfn{3)}{参见“理想论”，§\,1。}

若 $\mR$ \NFolio{31}{85}是 $\mT$ 的一个子环，而 $S$ 是 $\mT$ 的一个元素系统，则\emph{由 $\mR$ 与 $S$ 在 $\mT$ 中导出的}环，记作\emph{由把 $S$ 环添加到 $\mR$ 而得到的环} $\mR[S]$。这个环由 $S$ 中元素的所有多项式构成，系数取自 $\mR$，其中相等关系和运算关系由 $\mT$ 中既定的相等关系和运算关系规定。由于这些相等关系和运算关系已经固定，在特殊情形中只需形成所有多项式的一个子系统就够了，例如只形成以 $\mR$ 为系数、关于 $S$ 的所有线性型。这样的特殊情形例如（参见第 2 段）出现于：当 $\mR$ 是带单位元的环，而 $S$ 是同一单位元下的一个域时，所有线性组合 $\sum c_i\gamma_i$，其中 $c_i$ 属于 $S$、$\gamma_i$ 属于 $\mR$，构成环 $\mR[S]$。

但是，当只给定环 $\mR$，另外给定一个不含于 $\mR$ 的元素系统 $S$，并给定其相等关系，或者还给定相互运算关系时，也可以构造\emph{由把 $S$ 添加到 $\mR$ 而得的扩张环} $\mR[S]$，方法是证明，总存在一个含有 $\mR$ 和 $S$ 的环，即形式上由 $S$ 中元素、以 $\mR$ 为系数的所有多项式构成，并按通常运算法则规定运算的环。对于相等的定义，除运算法则外仍有完全的自由，唯一限制是必须包含在 $\mR$ 与 $S$ 中已经有效的相等定义。因此只须把那些由于 $\mR$ 与 $S$ 中的相等，以及由于运算，可以从 $\mR$ 与 $S$ 中相等元素以相同方式形成的多项式判为相等。这样构造出的、含有 $\mR$ 与 $S$ 的环 $\mT$，便同 $\mT$ 中由 $\mR$ 与 $S$ 导出的环一致。\srcfn{1)}{参看 \emph{Steinitz} 对分式域的构造。}

2. \emph{域的扩张环。} 从现在起，\emph{设所论环 $\mathfrak R$ 具有单位元}，且含有一个\emph{域} $\mathsf{P}$ \emph{作为子环}，因而是域的上环。于是 $\mathfrak R$ 的单位元 $e$ 也是 $\mathsf{P}$ 的单位元，而该环是一个 $\mathsf{P}$-模。

若 $\overline{\mathsf{P}}$ 是 $\mathsf{P}$ 的一个扩域，则\emph{通过将} $\overline{\mathsf{P}}$ \emph{环添加到} $\mathfrak R$ \emph{而得到的扩张环} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ 说明如下：

\emph{假定} $\mathfrak R$ \emph{与} $\overline{\mathsf{P}}$ 的集合论的\emph{交} $[\mathfrak R,\overline{\mathsf{P}}]$ \emph{为} $\mathsf{P}$，并进一步假定，$\mathfrak R$ \emph{与} $\overline{\mathsf{P}}$ \emph{中不属于} $\mathsf{P}$ \emph{的元素之间没有运算关系}。这个假定总能通过将 $\overline{\mathsf{P}}$ 替换为 $\mathsf{P}$ 的一个等价扩张域，或将 $\mathfrak R$ 替换为一个等价扩张环来实现。\srcfn{2)}{依 \emph{Steinitz}，$\mathsf{P}$ 的两个扩张域若能互相同构对应且使 $\mathsf{P}$ 逐元素对应于自身，则称为“等价”。$\mathsf{P}$ 的等价扩张环也相应定义。通过引入新符号，总能造成等价扩张；在下文中，这种使用等价扩张的自由是本质性的。}

把所有在形式上构成的线性组合声明为 $\overline{\mathfrak R}$ \emph{的元素}：$
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
$ 其中 $\bar c_{i_\lambda}$ \NFolio{31}{86}遍历 $\overline{\mathsf{P}}$ 的全体元素，$\gamma_{i_\lambda}$ 遍历 $\mathfrak R$ 的全体元素。\srcfn{1)}{一般约定，$\mathfrak R$ 或 $\overline{\mathfrak R}$ 的元素用希腊字母表示，$\mathsf{P}$ 或 $\overline{\mathsf{P}}$ 的元素用拉丁字母表示。} 这个定义应当没有歧义；也就是说，若把 $\gamma$ 换成 $\mathfrak R$ 中与之相等的元素，把 $\bar c$ 换成 $\overline{\mathsf{P}}$ 中与之相等的元素，则 $\overline{\mathfrak R}$ 中的元素也应声明为相等。

\emph{和}唯一地规定为------即在待规定的相等定义下把一个加项替换为与其相等的加项时，所得结果仍相同------：$
   \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
   =\sum(\bar c_i+\bar d_i)\gamma_i
$（$\bar c$ 与 $\bar d$ 中可以出现零，从而形式上出现相同的 $\gamma_i$）。

\emph{积}同样按此意义唯一地规定为：$
   \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
   =\sum \bar c_i\bar d_k\gamma_i\gamma_k
$。\par
关于\emph{相等定义}，规定如下：若 $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ 关于 $\mathsf{P}$ \emph{线性无关}，则两个元素 $
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   $ 与 $
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
$ 当且仅当在 $\overline{\mathsf{P}}$ 中 $\bar c_{i_\lambda}$ 等于 $\bar d_{i_\lambda}$ 时才相等。换言之：$\mathfrak R$ 中关于 $\mathsf{P}$ 线性无关的元素，被规定为关于 $\overline{\mathsf{P}}$ 线性无关。

借助和与积的定义，$\overline{\mathfrak R}$ 中所有元素的相等定义由此给出；事实上，从这两个定义可推出，它们均可由 $\mathfrak R$ 中线性无关的元素表示。因为将 $\mathfrak R
$ 中的关系 $
   \mu=c_1\gamma_1+\cdots+c_s\gamma_s$ 按积的定义乘以 $\bar b=\bar b e$，便得到 $
   \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
      =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s
$ 从而由和的定义可知，所有元素均可由 $\mathfrak R$ 中线性无关的元素表示。

因此，若所有元素都已用 $\mathfrak R$ 中线性无关的元素表示，则相等定义归结为 $\overline{\mathsf{P}}$ 中的系数相等，因而对同时属于 $\mathfrak R$ 与 $\overline{\mathfrak R}$ 或同时属于 $\overline{\mathsf{P}}$ 与 $\overline{\mathfrak R}$ 的元素，这一定义同原处有效的相等定义一致；而 $\mathfrak R$ 与 $\overline{\mathsf{P}}$ 中有效的相等，对 $\overline{\mathfrak R}$ 中的其余元素而言，只表明定义这些元素时所要求的唯一性（由于交的假定和进一步条件）。\srcfn{2)}{若没有这个假定，则在 $\overline{\mathsf{P}}$ 中至少会有一个不属于 $\mathsf{P}$ 的元素 $\bar c$，满足 $\bar c=\bar c e=\gamma$。于是，按 $\mathfrak R$ 中的相等定义，$e$ 与 $\gamma$ 关于 $\mathsf{P}$ 虽线性无关，但关于 $\overline{\mathsf{P}}$ 却线性相关。由于 $\overline{\mathsf{P}}$ 中的元素与 $\mathfrak R$ 中的元素之间存在关系，上述相等定义便不可能成立；例如，可考虑把基域替换为中间域时有限扩张域次数降低的情形。\par \protect\Example{70}相反，上述扩张的特征正在于可能出现新的零因子。例如，有理系数域 $\mathsf{P}$ 上多项式领域按 $x^2+1$ 取模所得的剩余类环没有零因子，并同域 $\mathsf{P}(\sqrt{-1})$ 同构；而过渡到以 $\mathsf{P}(\sqrt{-1})$ 为系数的多项式领域时，因 $(x+i)(x-i)=(x^2+1)$ 而出现零因子，尽管没有一个因子被 $x^2+1$ 整除。\par 相应说法也适用于每一个有限数域；这正是 \emph{Dedekind} 关于高等复数首先表达的观念。参看 §\,6 第 4 节末尾。} \NFolio{31}{87}同样，和与积唯一性的要求也不引入进一步关系，因为相等元素可以假定为逐系数相等，因而形式上给出相同的和与积表达式。

现在可立即验证，环运算的所有公理均满足；因此\emph{由环添加生成的扩张环} $\mathfrak R[\overline{\mathsf{P}}]$ \emph{总是存在}。

3. \emph{$\mathfrak R$ 与 $\overline{\mathfrak R}$ 中的理想。} 若 $\mathfrak a$ 是 $\mathfrak R$ 中的一个理想，则模积 $\overline{\mathfrak R}\mathfrak a$ 是 $\overline{\mathfrak R}$ 中的一个理想 $\overline{\mathfrak a}$，即 $\mathfrak a$ 的\emph{扩张理想}。同时 $\overline{\mathfrak a}$ 是由 $\mathfrak a$ 在 $\overline{\mathfrak R}$ 中导出的理想；它由所有线性组合 $\sum \bar c_i \alpha_i$ 构成，每个和都只含有限多项，其中 $\alpha_i$ 遍历 $\mathfrak a$ 的元素，$\bar c_i$ 遍历 $\overline{\mathsf{P}}$ 的元素。

若 $\overline{\mathfrak b}$ 是 $\overline{\mathfrak R}$ 中的一个理想，则交 $[\overline{\mathfrak b},\mathfrak R]$ 是 $\mathfrak R$ 中的一个理想 $\mathfrak b$，即 $\overline{\mathfrak b}$ 的\emph{收缩理想}\srcfn{1)}{按 \emph{H. Grell} 的记号（在第 83 页注\textsuperscript{6)} 所引的论文中）。}。\emph{$\mathfrak R$ 的每个理想 $\mathfrak a$ 都是收缩理想}，即其扩张理想 $\overline{\mathfrak a}$ 的收缩理想。因为 $[\mathfrak R,\overline{\mathfrak a}]$ 的每个元素 $\alpha$ 都具有形式 $\sum \bar c_i \alpha_i$，其中 $\alpha_i$ 可假定关于 $\mathsf{P}$ 或 $\overline{\mathsf{P}}$ 线性无关。于是元素 $\alpha,\alpha_i$ 在 $\overline{\mathfrak R}$ 中线性相关，因此按相等定义在 $\mathfrak R$ 中也线性相关；故 $\alpha$ \emph{属于} $\mathfrak a$。由于反过来也成立，所以 $\mathfrak a$ 等于 $[\mathfrak R,\overline{\mathfrak a}]$。

\emph{若 $\overline{\mathfrak p}$ 是 $\overline{\mathfrak R}$ 中的素理想，则 $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ 是 $\mathfrak R$ 中的素理想。}因为根据第二同构定理\srcfn{2)}{“理想论”，§\,4，第 3 节。那里定理只对同一环的理想陈述；同样考察表明，它以上述形式对 $\overline{\mathfrak R}$ 的任意理想 $\overline{\mathfrak a}$ 也有效。这是因为环同态 $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ 在 $\overline{\mathfrak R}$ 的子环 $\mathfrak R$ 上诱导出环同态 $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$。在此同态下，恰好 $[\mathfrak R,\overline{\mathfrak a}]$ 中的元素对应于零元，因此得到环同构 $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$。左右两边的类可由 $\mathfrak R$ 中同一元素表示，因为证明每一步都把元素配给它所代表的类。}，剩余类环 $\mathfrak R\,|\,\mathfrak p$ 同构于 $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$ 的一个子环，因而是一个无零因子的环。具体说来，有如下环同构：$
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
     \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}]
$ 其中 $(\mathfrak R,\overline{\mathfrak p})$ 表示模 $\mathfrak R$ 与 $\overline{\mathfrak p}$ 的和，即最大公因子。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,2. 有限秩环。作为直和的表示.}
\end{center}\nopagebreak[4]

1. \emph{有限秩环。} 若 $\mathfrak A$ 是一个有限 $\mathsf{P}$-模，则 $\mathfrak A$ 关于 $\mathsf{P}$ 的秩有限，设为 $k$：也就是说，$\mathfrak A$ 中有 $k$ 个关于 $\mathsf{P}$ 线性无关的元素，但不可能有更多；因而 $\mathfrak A$ 中任意 $k$ 个关于 $\mathsf{P}$ 线性无关的元素都构成 $\mathfrak A$ 的一个模基。因此，若一个有限秩 $\mathsf{P}$-模 $\mathfrak B$ 可被另一个具有\emph{相同}有限秩的模 $\mathfrak A$ 整除，即 $\mathfrak B\equiv0\,(\mathfrak A)$，则二者相同。

\emph{从现在起，假定 $\mathfrak R$ 关于 $\mathsf{P}$ 具有有限秩 $n$。}于是，$\mathfrak R$ 中每个 $\mathsf{P}$-模都有有限秩；因此，在由 $\mathfrak R$ 中的 \NFolio{31}{88}$\mathsf{P}$-模组成的任一真因子链或真倍数链中，每个模的秩都必须分别大于或小于紧前一项的秩；这些链在有限步后中止。特别地，\emph{因此对 $\mathfrak R$ 中所有理想的系统，“双链条件”成立。}

由此可知\srcfn{1)}{“理想论”，§\,7，第 2 节。}，$\mathfrak R$ 中的素理想 $\mathfrak p$ 除单位理想外没有真因子；因此，\emph{模一个不同于单位理想的素理想所得的剩余类环} $\mathfrak R\,|\,\mathfrak p$ \emph{是一个域}。若 $\mathfrak q$ 是属于 $\mathfrak p$ 的一个准素理想，即 $\mathfrak q\equiv0\,(\mathfrak p)$ 且 $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$，则\emph{剩余类环} $\mathfrak R\,|\,\mathfrak q$ \emph{是准素环}------也就是其中每个零因子都有某个幂为零的环（在这里，第 $\varrho$ 次幂就一定为零）------并且 $\mathfrak R\,|\,\mathfrak q$ \emph{只含零因子和单位}。后一事实立即来自：每个不被 $\mathfrak p$ 整除的理想都与 $\mathfrak p$ 互素，因而也与 $\mathfrak q$ 互素。

由双链条件以及单位元的存在还可推出\srcfn{2)}{“理想论”，§\,7，第 3 节，定理 V。}，\emph{$\mathfrak R$ 的每个理想 $\mathfrak a$ 都可唯一表示为有限多个两两互素准素理想的乘积}。由于互素性，这个乘积等于最小公倍数，并对应于把剩余类环 $\mathfrak R\,|\,\mathfrak a$ 表示为准素环的直和。\srcfn{3)}{“理想论”，§\,4，第 5 节。现在汇编中补充的内容散见于许多文献。} 也就是说，$\mathfrak R\,|\,\mathfrak a$ 是这些环的最大公因子，而 $\mathfrak R\,|\,\mathfrak a$ 每个元素的和表示是唯一的。

2. \emph{有限秩环表示为准素环的直和。} 设 $\mathfrak R$ 的零理想表示为 \[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
      =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r];
\] 相应的直和表示为 \[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\quad\text{当 }i\ne k\text{ 时},
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i.
\] 则 $\mathfrak R_i$ 是 $\mathfrak R$ 的一个理想，且 \[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\] \[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r,
\] 并且 $\mathfrak R_i$ \emph{同剩余类环} $\mathfrak R\,|\,\mathfrak q_i$ \emph{同构}：$\mathfrak R_i$ 中每个元素 $\gamma_i$ 对应于 $\mathfrak R\,|\,\mathfrak q_i$ 中由 $\gamma_i$ 表示的类。\srcfn{4)}{“理想论”，§\,4，第 5 节。} 若 $\mathfrak a$ 是 $\mathfrak R$ 的任意理想，则分配律给出 \[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\] 这里，由于 $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$，各\emph{分量} $\mathfrak a_i$ 既是 $\mathfrak R_i$ 中的理想，也是 $\mathfrak R$ 中的理想。作为理想，$\mathfrak a_i$ 和 $\mathfrak R_i$ 本身一样都是有限 $\mathsf{P}$-模；由于和是\emph{直}和，它们的秩相加分别等于 $\mathfrak a$ 或 $\mathfrak R$ 的秩。

\NFolio{31}{89}若单位元的和表示为 \[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\quad\text{当 }i\ne k\text{ 时},
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\] 则 $\mathfrak R$ 中任一元素 $\gamma$ 的表示由下式唯一给出：\[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
      =\gamma_1+\cdots+\gamma_r,
\] 其中，\emph{分量} $\gamma_i=\gamma_i\varepsilon_i$ 属于 $\mathfrak R_i$；同时可得 $\mathfrak R_i=\mathfrak R\varepsilon_i$。由“正交关系”得到 \[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r;
\] 因此 $\gamma_i\delta_i$ 是积的第 $i$ 个分量，类似地 $\gamma_i+\delta_i$ 是和的第 $i$ 个分量；这些也可由从 $\mathfrak R$ 到 $\mathfrak R_i$ 的同态推出。

环 $\mathfrak R_i$ \emph{含有一个同构于 $\mathsf{P}$ 的子域} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$，并且\emph{关于 $\mathsf{P}_i$ 有有限秩}；这个秩\emph{等于 $\mathfrak R_i$ 作为 $\mathsf{P}$-模}所具有的\emph{秩}。因为对 $\mathsf{P}$ 的每个元素 $c$，有 $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$，所以只要 $c\ne0$ 就有 $c\varepsilon_i\ne 0$；$\mathsf{P}$ 与 $\mathsf{P}_i$ 之间的同态成为同构。其次，$\mathfrak R_i$ 元素关于 $\mathsf{P}$ 的每个线性相关关系，乘以 $\varepsilon_i$ 后都化为关于 $\mathsf{P}_i$ 的相关关系；反过来，因为 $\mathsf{P}_i=\mathsf{P}\varepsilon_i$，关于 $\mathsf{P}_i$ 的每个关系同时也是关于 $\mathsf{P}$ 的关系。因此关于 $\mathsf{P}$ 和 $\mathsf{P}_i$ 的秩相同。

3. \emph{扩张环的直和表示。} 若 $
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r
$，则\emph{$\overline{\mathfrak R}$ 有如下表示}：$
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
$ 其中 $\overline{\mathfrak R}_i$ 表示 \emph{$\mathfrak R_i$ 在 $\overline{\mathfrak R}$ 中的扩张理想}，同时也表示\emph{由 $\mathfrak R_i$ 在 $\overline{\mathfrak R}$ 中导出的环}。事实上，将 $(0)=\mathfrak q_1\cdots\mathfrak q_r$ 乘以 $\overline{\mathfrak R}$，即得乘积表示：$(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$，其中各 $\overline{\mathfrak q}_i$ 因而仍两两互素。因此可得 $\overline{\mathfrak R}$ 的直和表示；而该表示的第 $i$ 个分量由 $
   \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r
$ 给出，故等于 $\mathfrak R_i$ 的扩张理想。按 §\,1 第 3 段，这个扩张理想又同由 $\mathfrak R_i$ 关于 $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$ 形成的扩张环 $\mathfrak R_i[\overline{\mathsf{P}}_i]$ 相同；因此\emph{在扩张时只需扩张各个分量}。这时，$\overline{\mathfrak R}_i$ 一般不再是准素环。

\emph{4. 第一类和第二类素理想。} 由第 1 节可知，模每个不同于单位理想的素理想所得的剩余类环 $\mathfrak R\,|\,\mathfrak p$ 都是一个域；这个域含有一个同构于 $\mathsf{P}$ 的子域 $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$，因为 $\mathfrak p$ 不能含有 $\mathsf{P}$ 中任何非零元素；所以 $(\mathsf{P})$ 恰由那些可由 $\mathsf{P}$ 元素表示的类组成。\srcfn{1)}{参看 §\,1 第 3 节关于第二同构定理的注。} $\mathfrak R\,|\,\mathfrak p$ 关于 $(\mathsf{P})$ 有有限秩，所以是一个有限代数扩张域。按这个扩张为第一类还是第二类，\srcfn{2)}{采用 \emph{Steinitz} 的通用术语：一个代数扩张称为第一类，如果每个元素都是某个素函数的零点，而该素函数在适当的扩张域中可分解为互异线性因子；否则称为第二类。} $\mathfrak p$ 称为第一类或第二类素理想。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,3. 完全可约环.}
\end{center}\nopagebreak[4]

1. 环 $\mR$ 称为\emph{完全可约}，若在其零理想的乘积表示（§\,2 第 2 段）中，所有准素分量都成为\emph{素理想}；或者------按 \NFolio{31}{90}§\,2 第 1、2 段与此相同------若 $\mR$ 可表示为\emph{有限多个域的直和}。若\emph{所有}素理想都是\emph{第一类}的（§\,2 第 4 段），则该完全可约环称为\emph{第一类完全可约}；反之则称为\emph{第二类完全可约}。

若 $\mathsf{P}$ 是完美域，则只会出现第一类完全可约性；特别地，对代数闭域总是如此。下文中 $\overline{\mathsf{P}}$ 专指由 $\mathsf{P}$ 导出的代数闭域，而 $\bR$ 等于 $\mR[\overline{\mathsf{P}}]$。

2. \emph{定理。环 $\mR$ 为第一类完全可约，当且仅当带有代数闭域 $\overline{\mathsf{P}}$ 的扩张环 $\bR=\mR[\overline{\mathsf{P}}]$ 完全可约（第一类）。}

证明分三步进行。

2a. \emph{由 $\bR$ 完全可约------更一般地由任一扩张环完全可约------可推出 $\mR$ 完全可约（第一类或第二类）。}\par 因为按假设，$\bR$ 的零理想可表示为素理想的最小公倍数：$
        (\overline{0})=[\bp_1,\ldots,\bp_s]
$。取交便在 $\mR$ 中得到零理想的表示 $
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]]
$；而按 §\,1 第 3 段，理想 $[\mR,\bp_i]$ 都是素理想。

2b. \emph{由 $\mR$ 的第一类完全可约性，可推出 $\bR$ 的（第一类）完全可约性；更一般地，可推出介于 $\mR$ 与 $\bR$ 之间每个中间环的第一类完全可约性。}

按 §\,2 第 3 段，$\mR$ 的直和表示对应于 $\bR$ 的一个直和表示，其中每个分量 $\bR_i$ 都成为扩张环 $\mR_i[\overline{\mathsf{P}}_i]$（这里 $\overline{\mathsf{P}}_i$ 是与 $\overline{\mathsf{P}}$ 同构的扩张域，所扩张的是分量 $\mR_i$ 中与 $\mathsf{P}$ 同构的子域 $\mathsf{P}_i$），所以只须考察\emph{单个}分量 $\mR_i$。因此可不失一般性地假定 $\mR$ 是一个\emph{域}，且是\emph{其子域 $\mathsf{P}$ 上的第一类有限扩张域}。于是 $\mR$ 通过向 $\mathsf{P}$ 添加\emph{一个}（第一类）本原元而生成；换言之，$\mR$ \emph{与剩余类环 $\mathsf{P}[x]\,|\,f(x)$ 同构}，其中 $f(x)$ 是一个不定元 $x$ 的多项式领域 $\mathsf{P}[x]$ 中的\emph{一个第一类素函数}。若 $\Omega$ 是 $\mathsf{P}$ 的一个扩张域，则 $\Omega[x]\,|\,f(x)$ 同构于 $\mR[\Omega]$；因为从 $\mathsf{P}[x]$ 过渡到 $\Omega[x]$ 时，剩余类环的秩保持不变，等于 $f(x)$ 的次数，所以这里用的正是 §\,1 第 2 段给出的扩张环构造。在 $\Omega[x]$ 中，$f(x)$ 分解为两两互素的第一类素函数，其中每一个都在 $\Omega[x]$ 中生成一个素理想；这就是说，$\Omega[x]\,|\,f(x)$ 是第一类完全可约的，因而\emph{由同构可知} $\mR[\Omega]$ \emph{也是第一类完全可约的}。这对每个扩张域 $\Omega$ 都成立，特别是对代数闭域 $\overline{\mathsf{P}}$ 也成立，因此 2b 得证。

2c. \emph{若 $\mR$ 是第二类完全可约，则 $\bR$ 不完全可约。}

同 2b 一样，只需设 $\mR$ \emph{是一个域}，并且是 $\mathsf{P}$ 上的\emph{第二类有限扩张域}。须证明，在 \NFolio{31}{91}$\bR$ 作为准素环直和的表示中至少有\emph{一个真正的准素分量}。为此，只需给出 $\bR$ 的一个非零元素，其某个幂为零。因为若 $\bar\beta\ne0$，则至少有\emph{一个}分量 $\bar\beta_\lambda\ne0$；若 $\bar\beta^\sigma=0$，则 $\bar\beta_\lambda^\sigma=0$（§\,2 第 2 段，从 $\bR$ 到 $\bR_\lambda$ 的同态），于是 $\bR_\lambda$ 不是域。

令 $\gamma$ 为 $\mR$ 中一个第二类元素，其指数为 $f\geqq 1$，并令 $
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
$ 为 $\gamma$ 在 $\mathsf{P}$ 上满足的最低次数方程，其中 $p$ \protect\Example{6}表示 $\mathsf{P}$ 的特征。于是 $\mR$ 中的元素 $
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
$ 关于 $\mathsf{P}$ 线性无关，因而按相等定义在 $\bR$ 中关于 $\overline{\mathsf{P}}$ 仍线性无关。若现在置 $
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k}
$ 则 $G(\gamma)$ 是 $\bR$ 中的\emph{非零}元素；因为 $p>1$ 且 $f\geqq1$，指数 $kp^{f-1}$ 总小于 $kp^f$，所以 $G(\gamma)$ 中出现的 $\gamma$ 的幂之间不可能有相关关系。但 $(G(\gamma))^p$ 等于 $F(\gamma)$，故为零。2c 得证。

由 2a 与 2c 可知，$\bR$ 的第一类完全可约性推出 $\mR$ 的第一类完全可约性；2b 给出反向；这就\emph{证明}了第 2 段中的\emph{定理}。

3. \emph{推论。若 $\mR$ 是第一类完全可约，则 $\bR$ 是秩为一的环的直和，因而是同构于 $\overline{\mathsf{P}}$ 的域的直和。这样的分解为秩一环的分解已经存在于某个环 $\mR[\Omega]$ 中，其中 $\Omega$ 是 $\mathsf{P}$ 的一个有限扩张域。}

这是因为按 2b，$\bR$ 成为若干\emph{域}的直和；这些域是与 $\overline{\mathsf{P}}$ 同构的子域（§\,2 第 2 节）的有限扩张，因 $\overline{\mathsf{P}}$ 代数闭而与这些子域相同。因此得到 \[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n
        \quad\hbox{其中}\quad e=\bar\varepsilon_1+\cdots+\bar\varepsilon_n;
\] $e$ 的各分量 $\bar\varepsilon_\lambda$ 同时构成 $\bR$ 的一个（线性无关的）模基。

若按 §\,1 第 2 节，将 $\bar\varepsilon_\lambda$ 表示为 $\mR$ 中元素 $\gamma$ 的线性组合，系数取自 $\overline{\mathsf{P}}$，则这些系数的全体确定 $\mathsf{P}$ 的一个\emph{有限}扩张域 $\Omega$；于是各 $\bar\varepsilon_\lambda$ 都属于 $\mR[\Omega]$，由模基的性质得到：\NFolio{31}{92}$
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
$ 因此，在 $\mR[\Omega]$ 中已经有秩一环分解；而在 $\mR[\Omega]$ 与 $\bR$ 之间的每个中间环中，不可分分量作为 $\Omega\bar\varepsilon_\lambda$ 的扩张环出现。\srcfn{1)}{可将这样的最小扩张域 $\Omega$ 刻画为由 $\mR$ 的各分量 $\mR_i=\mR\varepsilon_i$ 所确定的 \emph{Galois} 域的合成域。具体说，按 2b 选取 $f_i(x)$，使 $\mathsf{P}[x]\,|\,f_i(x)$ 各与相应的分量 $\mR_i$ 同构；令 $\Omega^{(i)}$ 为 $\overline{\mathsf{P}}$ 中恰足以将 $f_i(x)$ 分解为线性因子的 \emph{Galois} 扩张域；并令 $\Omega$ 为所有 $\Omega^{(i)}$ 的合成域。$f_i(x)$ 分解为线性因子，对应于将 $\Omega^{(i)}[x]\,|\,f_i(x)$ 表示为秩一域的直和；而 $\Omega^{(i)}$ 正是使这种表示成立的最小扩张域。因此，由同构可知，同样的结论对 $\mR_i[\Omega^{(i)}\varepsilon_i]$ 成立，从而对 $\mR[\Omega]$ 也成立。}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,4. 矩阵表示，}\\
\textbf{有限秩环的迹和判别式。}
\end{center}\nopagebreak[4]

本节和下一节对基环的假设比此前稍为一般，以便把数域和函数域中的阶也包括在内。这里要对实质上已知的内容作一般而统一的表述。

\emph{假设：} 设 $\mR$ 是无零因子环 $\Sigma$ 的扩张环；$\mR$ 的单位元已在 $\Sigma$ 中。对 $\mR$ 中的每个 $\Sigma$-模------因而特别是 $\mR$ 本身------至少存在一组有限模基，由关于 $\Sigma$ 线性无关的元素组成。------除 $\alpha_1,\ldots,\alpha_s$ 外，$\beta_1,\ldots,\beta_s$ 也是同一 $\Sigma$-模的一组线性无关模基，当且仅当变换行列式是 $\Sigma$ 中的一个单位。

显然，迄今所考察的有限秩环满足这一假设，此时 $\Sigma$ 是域 $\mathsf{P}$。数域和函数域中的阶也满足这一假设，此时 $\Sigma$ 分别为有理整数环和泛函领域\srcfn{2)}{参见“理想论”，§\,3。}。

1. \emph{与 $\mR$ 同态的矩阵环。} 设 $\alpha_1,\ldots,\alpha_s$ 是理想 $\ma$ 的一组（线性无关的）$\Sigma$-模基，$\gamma$ 为 $\mR$ 中的任意元素。那么 $\gamma\alpha_i$ 也属于 $\ma$，于是有如下等式，系数取自 $\Sigma$\srcfn{3)}{$\Sigma$ 中的元素用拉丁字母表示。}：\[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\] 或者，若 $(\tau_1,\ldots,\tau_s)$ 总是表示由这些元素组成的单行矩阵，则可用矩阵形式写成：\[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\]

\emph{当 $\gamma$ 遍历 $\mR$ 的所有元素时，按基 $\alpha_i$ 得到的所有对应矩阵 $C$ 构成一个同态环 $R_\alpha$；$R_\alpha$ 与剩余类环 $\mR\,|\,((0):\ma)$ 同构，其中 $(0):\ma$ 表示零理想除以 $\ma$ 所得的理想商。} \NFolio{31}{93}事实上，差 $\beta-\gamma$ 显然对应于 $B-C$；对乘积也一样。这是因为：\[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}.
\] \srcfntext{1)}{\hypertarget{\Here-p31-p93-n1}{}这种记法的安排使之在非交换环 $\mR$ 的情形下仍可沿用，此时假定 $\Sigma$ 与所有元素可交换。} 特别地，元素 $c$ 若取自 $\Sigma$，则与之对应的是对角矩阵 $cE$，其中 $E$ 表示与单位元 $e$ 对应的矩阵 $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$。又因元素 $\gamma$ 对应于零矩阵当且仅当 $\gamma\ma$ 等于零理想，所以得到上述同构。

\emph{$\bar\alpha$ 作为 $\ma$ 的一组基，生成一个与 $R_\alpha$ 同构而且与之等价的矩阵环 $R_{\bar\alpha}=P^{-1}R_\alpha P$。} 设 $\bar\alpha_1,\ldots,\bar\alpha_s$ 为另一组（线性无关的）$\Sigma$-模基；于是 $
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P
$, 其中矩阵 $P$ 的行列式是 $\Sigma$ 中的一个单位。由此得到：\[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar\alpha_1,\ldots,\bar\alpha_s)P^{-1}CP\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}\quad\hbox{或}\quad R_{\bar\alpha}=P^{-1}R_\alpha P.
\]

2. \emph{理想类和表示类。} 称 $\mR$ 中的两个理想 $\ma$ 和 $\mb$ 属于\emph{同一理想类}，若它们------\emph{看作} $\mR$\emph{-模}------是\emph{同构}的，亦即若它们的元素能这样一一对应，使得作差和乘以 $\mR$ 中同一个元素都保持对应，从而由 $\alpha\simeq\beta$ 总能推出 $\gamma\alpha\simeq\gamma\beta$，其中 $\gamma$ 是 $\mR$ 中的任意元素。

按第 1 项的矩阵表示生成的两个环 $R_\alpha$ 和 $R_{\bar\alpha}$ 属于\emph{同一表示类}，若它们是\emph{等价}的，亦即若存在一个（幺模）矩阵 $P$，使得 $R_{\bar\alpha}=P^{-1}R_\alpha P$\srcfn{2)}{这里不涉及这个已在特殊情形下解决的问题，即\emph{每个}同态矩阵环是否都能------必要时容许线性相关的基------按第 1 项由 $\mR$ 中的一个理想生成。按定义，表示类只由借助 $\mR$ 中的理想按第 1 项生成的矩阵环组成。}。

\emph{理想类和表示类一一对应。} 第 1 项中已证明，同一个理想的不同模基生成的环 $R_\alpha$、$R_{\bar\alpha}$ 属于同一表示类；同一理想类中的不同理想 $\ma$、$\mb$ 所生成的环也属于同一表示类。事实上，设 $\beta_1,\ldots,\beta_s$ 是由该同构把基 $\alpha_1,\ldots,\alpha_s$ 从 $\ma$ 映到 $\mb$ 所得到的基；那么 $\gamma\alpha_i$ 和 $\gamma\beta_i$ 相对应，$c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ 和 $c_{1i}\beta_1+\cdots+c_{si}\beta_s$ 也相对应；因此环 $R_\alpha$ 和 $R_\beta$ 相同。

反过来，若 $R_\alpha$ 和 $R_{\bar\beta}$ 属于同一表示类，因而 $R_{\bar\beta}=P^{-1}R_\alpha P$------其中 $\alpha_i$ 构成 $\ma$ 的一组基，$\bar\beta_i$ 构成 $\mb$ 的一组基------则也可由 $
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
$ 得到 $\mb$ 的一组基，且有 $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$。因此，若把 $\ma$ 中的每个元素 $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ 同 $\mb$ 中的元素 $\beta=c_1\beta_1+\cdots+c_s\beta_s$ 对应起来，就得到一一对应，和与差也各自相对应。由 $R_\alpha=R_\beta$ 还可推出，$\gamma\alpha_i$ \NFolio{31}{94}和 $\gamma\beta_i$ 相对应，因为它们可以分别用 $\alpha_i$ 和 $\beta_i$ 的相同线性型表示；因此一般地，$\gamma\alpha$ 和 $\gamma\beta$ 相对应；理想 $\ma$ 和 $\mb$ 属于同一理想类。单位理想的类称为\emph{主类}；所以 $\mR$ 的任一组基所给出的表示类都是主类。

3. \emph{元素关于一个类的迹。} 设 $C$ 为 $\mR$ 中的元素 $\gamma$ 在 $R_\alpha$ 中所对应的矩阵；从 $R_\alpha$ 到 $R_{\bar\alpha}$ 的过渡表明，行列式 $|C|$，以及更一般的 $|tE-C|$（其中 $t$ 表示一个不定元），都是表示类的不变量。按第 2 项，这同时也是理想类的不变量，简称为\emph{类不变量}。因此，$t$ 在 $|tE-C|$ 中的各项系数都是类不变量；特别地，把 $(-t^{s-1})$ 的系数称为\emph{$\gamma$ 关于该类的迹}；用符号表示为：$S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$。不含 $t$ 的项的系数 $\pm|C|$ 称为 $\gamma$ 关于该类的\emph{范数}。

\emph{迹 $S_{(\ma)}(\gamma)$ 在类 $(\ma)$ 固定时构成一个 $\Sigma$-模，$\mR$------看作 $\Sigma$-模------同态到这个模。} 事实上，按第 1 项所证明的从 $\mR$ 到 $R_\alpha$ 的环同态，有：$(\beta-\gamma)\sim(B-C)$ 和 $c\beta\sim cEB=cB$。由此对于迹有：$S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$ 和 $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$，这就给出了模性质和同态。

\emph{注：若 $\mR$ 是无零因子环，则元素的迹的定义与类无关；因此可以不加限定地谈论迹；范数也是如此。} 这是因为，在无零因子环中，每个（非零）理想的秩都等于环的秩；因此，理想的任一组基同时也是分式域中单位理想的一组基。于是，所有的迹和范数也都由分式域中的单位理想产生，因而与 $\mR$ 中的类无关。

4. \emph{理想关于一个类的判别式。} 将会看到，作为理想和类的不变量的，不是判别式本身，而是由它在 $\Sigma$ 中导出的主理想。

事实上，设 $\varrho_1,\ldots,\varrho_r$ 和 $\bar\varrho_1,\ldots,\bar\varrho_r$ 为同一理想的两组（线性无关的）$\Sigma$-模基，该理想 $\mathfrak r$ 取自 $\mR$。\emph{行列式} $|S_{(\ma)}(\varrho_i\varrho_k)|$ 与 $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ \emph{只相差} $\Sigma$ \emph{中一个单位的平方因子}。事实上，两个行列式 $|(\varrho_i\varrho_k)|$ 与 $|(\bar\varrho_i\bar\varrho_k)|$ 正是如此：它们相差的因子是 $\varrho$ 与 $\bar\varrho$ 之间的变换行列式的平方。由第 3 节所证明的模同态可知，$S_{(\ma)}(\varrho_i\varrho_k)$ 与 $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ 之间的线性关系，同 $\varrho_i\varrho_k$ 与 $\bar\varrho_i\bar\varrho_k$ 之间的线性关系相同；所以，由于是同步变换，行列式也乘以同一因子。

所谓\emph{$\mathfrak r$ 关于类 $(\ma)$ 的判别式}，是指任一行列式 $|S_{(\ma)}(\varrho_i\varrho_k)|$，它只在一个单位平方因子的意义下确定；所谓\emph{判别式理想}，则是指由它在 $\Sigma$ 中导出的主理想。

\emph{注：若 $\mR$ 是无零因子环，则理想的判别式与所取的类无关。}

因为按第 3 节，这种无关性对行列式的每一个元素都成立。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,5. 类的直和.}
\end{center}\nopagebreak[4]

1. \emph{理想类或表示类的直和。} 若理想 $\ma$ 是直和，$\ma=\mb+\mc$，则由同构可知，该类的每个理想 \NFolio{31}{95}$\bar\ma$ 也都是直和，$\bar\ma=\bar\mb+\bar\mc$。其中，$\bar\mb$ 与 $\mb$ 同构，$\bar\mc$ 与 $\mc$ 同构，这里把理想看作 $\mR$-模；因此可以谈论\emph{理想类的直和}与\emph{分量类}。

若一个表示类中的环 $R_\alpha$ 是若干子环的直和，且这些子环同时是 $R_\alpha$ 中的理想，则由同构可知，这对该表示类中的每个环 $R_{\bar\alpha}$ 都成立，且相应的分量是等价的环。因此可以谈论\emph{表示类的直和}与\emph{分量类}。

\emph{与理想类的直和相对应的是表示类的直和；应在这个意义下谈论类的直和}\srcfn{1)}{至于表示类的所有直和在多大程度上能由理想类的直和产生，这里仍不讨论。}。设 $\beta_1,\ldots,\beta_l$ 是 $\mb$ 的一组基，$\gamma_1,\ldots,\gamma_m$ 是 $\mc$ 的一组基；由于是直和，$\beta$ 与 $\gamma$ 合在一起所得的（线性无关的）基 $\alpha$ 就是 $\ma$ 的一组基。若 $R_\alpha$ 是由这组基生成的矩阵环，则任取元素 $\delta$ 于 $\mR$，它在 $R_\alpha$ 中对应的矩阵形如 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$。于是，若定义 $R^{(\beta)}$ 为形如 $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$ 的矩阵的全体，并相应地定义 $R^{(\gamma)}$，则须证明 $R^{(\beta)}$ 与 $R^{(\gamma)}$ 都是 $R_\alpha$ 的子环，且 $R_\alpha$ 是\emph{这两个子环的直和}；同时，$R^{(\beta)}$ 和 $R^{(\gamma)}$ 分别与由 $\mb$ 和 $\mc$ 生成的环 $R_\beta$ 和 $R_\gamma$ \emph{同构}。

事实上，$R^{(\beta)}$ 经由同态对应于所有这样的元素 $\delta$：它们取自 $\mR$，使得 $\delta\mc$ 为零，因而属于理想商 $(0):\mc$；因此，由同态可知，$R^{(\beta)}$ 是 $R_\alpha$ 中的理想，对 $R^{(\gamma)}$ 也同样成立。$R_\alpha$ 是这些理想的和，而且是直和，因为这两个环的乘积 $R^{(\beta)}R^{(\gamma)}$ 为零。最后，把矩阵 $D^{(\beta)}$ 与含有 $D^{(\beta)}$ 和零的那个取自 $R^{(\beta)}$ 的矩阵对应起来，便得到 $R^{(\beta)}$ 与 $R_\beta$ 之间的一个同构；分量类 $(\mb)$ 和 $(\mc)$ 作为 $\ma$ 的理想类的分量，在此意义下与 $R_\alpha$ 的分量类相对应。

2. \emph{类为直和时迹与判别式的性质。} 若 $\ma=\mb+\mc$，并在确定迹 $S_{(\ma)}(\delta)$ 时以矩阵 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ 为依据，则结合第 1 节可由此看出：

\emph{一个元素关于某一类所取的迹，等于它关于各分量类所取的迹之和。}

由于乘积 $\mb\mc$ 为零，还可以看出：

\NFolio{31}{96}\emph{若 $\beta$ 是 $\mb$ 中的元素，则有 $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$；$\beta$ 关于类 $(\ma)$ 所取的迹，等于它关于类 $(\mb)$ 所取的迹。}

由此，结合 §\,4 第 4 节，可以进一步得出：

\emph{分量理想 $\mb$ 关于类 $(\ma)$ 所取的判别式理想，等于 $\mb$ 关于分量类 $(\mb)$ 所取的判别式理想。}

最后得到：

\emph{$\ma$ 关于类 $(\ma)$ 所取的判别式理想，等于各分量关于各自的分量类所取的判别式理想的乘积。} 这是因为，若构造判别式和迹都采用与直和相应的、由 $\beta,\gamma$ 组成的基，则 $\ma$ 关于 $(\ma)$ 所取的判别式理想的一组基由下式给出：\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

3. \emph{过渡到扩张环。} 设 $\overline{\Sigma}$ 是 $\Sigma$ 的一个无零因子的扩张环，使得 $\mR$ 与 $\overline{\Sigma}$ 的交为 $\Sigma$；由添加 $\overline{\Sigma}$ 得到的扩张环 $\bR=\mR[\overline{\Sigma}]$，按 §\,1 第 2 节定义为一个秩相同的环。

\emph{若 $\ma$ 和 $\mathfrak r$ 是 $\mR$ 中的理想，而 $\bar\ma$ 和 $\bar{\mathfrak r}$ 是它们在 $\bR$ 中的扩张理想，则 $\bar{\mathfrak r}$ 关于 $(\bar\ma)$ 所取的判别式理想也是 $\overline{\Sigma}$ 中的扩张理想，所扩张的是 $\mathfrak r$ 关于 $(\ma)$ 所取的判别式理想。} 这是因为，$\ma$ 或 $\mathfrak r$ 的任一组基也相应地是 $\overline{\Sigma}$-模 $\bar\ma$ 或 $\bar{\mathfrak r}$ 的一组基，所以在构造 $\bar{\mathfrak r}$ 关于 $(\bar\ma)$ 的判别式时，可以用 $\ma$ 和 $\mathfrak r$ 各自的一组基为依据。因此，特别地，$\bR$ 关于主类 $(\bR)$ 所取的判别式理想，是 $\mR$ 关于主类 $(\mR)$ 所取的判别式理想的扩张理想；这样在 $\Sigma$ 中或相应地在 $\overline{\Sigma}$ 中定义的理想，简称为\emph{环的判别式理想}。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,6. 第一类完全可约性的判别式判据。}
\end{center}\nopagebreak[4]

从现在起，$\mR$ \emph{重新假定为域} $\mathsf{P}$ \emph{的扩张环}，并设 $\overline{\mathsf{P}}$ 为 $\mathsf{P}$ 的\emph{扩张域}。将会看到，第一类完全可约性的充要条件是判别式非零。按 §\,5 第 3 节，$\mR$ 的判别式理想可借助扩张环 $\bR=\mR[\overline{\mathsf{P}}]$ 来确定；具体说，按 §\,5 第 2 节，只须考察以加法组成 $\bR$ 的那些准素环。因此先考察准素环的判别式理想。

1. \emph{特殊的 $\mathsf{P}$-模基。} 若 $\ma$ 和 $\mt$ 是 $\mR$ 中的理想，且 $\ma$ \emph{能被} $\mt$ \emph{整除}，则\emph{$\ma$ 的任一组基} $\alpha_1,\ldots,\alpha_s$ 都可以通过添入元素 $\tau_{s+1},\ldots,\tau_t$，\emph{补成} $\mt$ \emph{的一组}（线性无关的）\emph{模基}\srcfn{1)}{由这组基给出的任意元素 $\gamma$ 的矩阵表示于是具有形式 $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$；反过来，由通过 $\mt$ 给出的这种矩阵表示可以推出 $\mt$ 的一个倍数 $\ma$ 的存在。由于在完全可约时，不可分分量没有零理想和单位理想以外的理想，故在这些分量理想的表示类中不可能出现这种表示。若再考虑 §\,5 第 1 节给出的各类的直和之间的联系，便\emph{得到文献中通行的完全可约性定义}。}。这是在域 $\mathsf{P}$ 上秩有限这一假设的直接结果。

现在设 $\mR$ \emph{为准素环}；设 $\mpideal$ 为属于零理想的素理想，$\varrho$ 为指数；于是 $\mpideal^{\varrho}=(0)$；$\mpideal^{\varrho-1}\ne(0)$。这样就可得到 $\mR$ 的一组特殊的 $\mathsf{P}$-模基：逐次把 \NFolio{31}{97}$\mpideal^{\varrho-1}$ 的一组基补成 $\mpideal^{\varrho-2}$ 的一组基，一般地，把 $\mpideal^{\lambda}$ 的一组基补成 $\mpideal^{\lambda-1}$ 的一组基，其中把 $\mR$ 算作 $\mpideal^0$。借助这样一组基可以证明：

若 $\mR$ \emph{为准素环，则关于主类}（§\,4 第 2 节）\emph{所取的迹在每个能被相伴素理想} $\mpideal$ \emph{整除的元素上都为零}。事实上，设 $\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$ 是这样一组特殊的 $\mathsf{P}$-模基，满足 $\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$。由 $\pi\equiv0\;(\mpideal)$ 可得 $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$；所以在这组基下与 $\pi$ 对应的矩阵的对角线上只有零；$\pi$ 的迹为零。

2. \emph{具有代数闭子环 $\mathsf{P}$ 的准素环的判别式理想。} 若 $\mR$ 的零理想是\emph{素理想}，且 $\mathsf{P}$ 是代数闭的，则 $\mR$ 的秩为一，因而与 $\mathsf{P}$ 相同（§\,3 第 3 节）；可取单位元 $e$ 为模基。于是有：$S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$；\emph{判别式理想等于单位理想}。

还可证明，具有代数闭子环 $\mathsf{P}$ 的\emph{真正准素环的判别式理想}\emph{等于零理想}。若对 $\mR$ 采用第 1 节给出的特殊模基（或者仅把 $\mpideal$ 的任一组基补成 $\mR$ 的一组基），则 $i_0$ 等于一，因为剩余类环 $\mR\,|\,\mpideal$ 是秩一环；例如可取 $\pi_{0,1}$ 为单位元 $e$。这样，所有不同于 $e^2$ 的基元素乘积都能被 $\mpideal$ 整除，而它们关于主类所取的迹都为零。于是判别式也为零，因为它是一个至少二阶的行列式（$\mR$ 已假定为真正准素环，因而必有至少一个不同于 $e$ 的基元素），而其中除 $S_{(\mR)}(e^2)$ 外的所有元素均为零。

3. \emph{定理。设环 $\mR$ 在子域 $\mathsf{P}$ 上具有有限秩，则它为第一类完全可约，当且仅当其判别式理想是 $\mathsf{P}$ 中的单位理想------换言之，当且仅当只在一个单位平方因子的意义下确定的判别式非零。}

按 §\,3 第 2 节的定理，第一类完全可约性等价于扩张环 $\bR=\mR[\overline{\mathsf{P}}]$ 完全可约，也就是说，它的不可分分量都是与 $\overline{\mathsf{P}}$ 同构的域。按 §\,5 第 3 节，$\mR$ 与 $\bR$ \NFolio{31}{98}的判别式理想同时为零理想或同时为单位理想；而 $\bR$ 的判别式理想按 §\,5 第 2 节是各分量的判别式理想之积，其中每个判别式理想都是关于相应分量所取的。这些判别式理想各自由第 2 节所考察的判别式理想得到（在那里，各分量是作为单独考察的环而不是作为 $\bR$ 的理想出现的），即分别把与 $\overline{\mathsf{P}}$ 同构的域 $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$ 换成 $\overline{\mathsf{P}}$ 本身。由此可知，当 $\bR$ 完全可约时，$\bR$ 的判别式理想作为单位理想之积，本身也是单位理想；而当 $\bR$ 不完全可约时，至少有一个分量的判别式理想等于零理想，从而 $\bR$ 的判别式理想也等于零理想。定理得证。

4. \emph{在第一类完全可约的情形下用共轭元素表示迹、范数和判别式。} 按 §\,3 第 3 节，在第一类完全可约的情形下，设 $\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$ 为秩一环的直和表示（即与 $\Omega$ 同构的域的直和表示），并设 $\Omega$ 为使这种表示成为可能的最小扩张域。于是，$\mR$ 的 $n$ 个分量由 $K_i\bar\varepsilon_i$ 给出，其中各 $K_i$ 都是 $\Omega$ 的子域，并且 $\mR$ 同态到 $K_i$；要把迹、范数和判别式（关于主类）用 $K_i$ \emph{中的元素}\emph{表示出来}。

取 $\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ 为模基，则每个元素 $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$ 都对应于矩阵 $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$，其中若 $\gamma$ 是 $\mR$ 中的元素，则 $c_\lambda$ 是 $K_\lambda$ 中的元素。由此得到：$S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$，其中 $S(\gamma)$ 和 $N(\gamma)$ 分别表示关于主类的迹和范数。

再设 $\alpha_1,\ldots,\alpha_n$ 为 $\mR$ 的一组由 $\mR$ 中元素组成的模基，则判别式 $|S(\alpha_i\alpha_k)|$ 要用取自各个 $K_\lambda$ 的元素来表示。设 $\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$，于是 $\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$，且 $S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$，从而有 \[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2.
\]

特别地，若 $\mR$ \emph{本身是域}，因而是子域 $\mathsf{P}$ 的第一类扩张域，则从 $\mR$ 到 $K_i$ 的同态成为\emph{同构}，且 $\mathsf{P}$ 中的元素与自身对应------因为 $\mathsf{P}$ 的分量由 $\mathsf{P}\bar\varepsilon_i$ 给出。因此，各 $K_i$（由于它们都包含在同一域 $\Omega$ 中）是关于 $\mathsf{P}$ 的共轭域；而且这 $n$ 个同构彼此不同，正如上面对非零判别式 $|S(\alpha_i\alpha_k)|$ 的行列式表示所表明的。

\NFolio{31}{99}\emph{若 $\mR$ 是域，则直和表示给出的 $K_1,\ldots,K_n$ 就是这 $n$ 个共轭扩张域，它们位于 Galois 扩张域中，与 $\mR$ 同构，且在 $\mathsf{P}$ 上的次数为 \protect\Example{68}\protect\Example{95}$n$。迹、范数和判别式的表示化为熟知的用共轭元素给出的表示。} 这里再指出，$\mR$ 只被假定为与各 $K_i$ 等价的域，而没有假定它位于 Galois 扩张域 $\Omega$ 中\srcfn{1)}{对此参见 §\,1 第 2 节的最后一条注。}。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,7. 代数数域或函数域的}\\
\textbf{阶的判别式定理。}
\end{center}\nopagebreak[4]

1. 所考虑的数域和函数域------在多于一个不定元的代数函数和整系数代数函数的情形中，所涉及的是泛函领域的扩张------全都归入下面带有整元规定的域型\srcfn{2)}{参见“理想论”，§\,3 第 3、4 节。}：

令 $\mH$ 为一个\emph{无零因子}且\emph{有单位元}的\emph{主理想环}（有理整数环、以一个域中的元素为系数的一元多项式领域、泛函领域），令 $\mathfrak{K}$ 为其\emph{分式域}；令 $\mL$ 为 $\mathfrak{K}$ 的一个\emph{第一类有限扩张}，令 $\mS$ 为 $\mL$ 中\emph{全体关于 $\mH$ 整的量所成的环}\srcfn{3)}{关于相对于一个环为整的元素之定义，参见“理想论”，§\,1 第 3 节。}。\emph{$\mS$ 的每个含有 $\mH$ 的子环都称为一个阶；$\mS$ 本身称为主阶。}

$\mS$ 中的每个 $\mH$-模，特别是一个阶的每个理想以及该阶本身，都有\emph{一组在 $\mH$ 上线性无关的模基}\srcfn{4)}{“理想论”，§\,3 第 1 节。}。若 $\mL$ 在 $\mathfrak{K}$ 上的次数为 $n$，则只需考察在 $\mH$ 上秩为 $n$ 的阶，因为每个秩较低的阶所生成的商域都是 $\mathfrak{K}$ 与 $\mL$ 之间的一个次数恰为该秩的中间域，而全部假设对这个中间域仍然成立。

因此，每个\emph{阶} $\mT$ 都是一个\emph{满足} §\,4 与 §\,5 中\emph{较为一般的假设}的环，并且是无零因子环；于是，\emph{阶的判别式} $D_\mT$ 是\emph{唯一确定的}，仅可相差一个因子，即 $\mH$ 中某个单位的平方。这个判别式在相差 $\mathfrak{K}$ 中一个单位因子的意义下，也与把域 $\mL$ 看作 $\mathfrak{K}$-模时的判别式相同，因而\emph{非零}，因为 $\mL$ 被假定为第一类扩张（§\,6 第 3 段）。同时，该判别式具有 §\,6 第 4 段中由共轭基元素行列式平方给出的表示。

$\mT$ 中的理想论由如下定理给出：\srcfn{5)}{“理想论”，§\,7 第 3 节。}\emph{在 $\mT$ 中，每个非零理想都可唯一表示为有限多个两两互素的准素理想的乘积，而相伴素理想除单位理想外没有真因子。}

\textbf{2. 从阶过渡到域上的有限秩环。} 令 $p$ 为 $\mH$ 的一个素元，也就是说，由 $p$ 在 $\mH$ 中导出的主理想是 $\mH$ \NFolio{31}{100}中一个不同于零理想和单位理想的素理想 $\mH p$；相应地，令 $\mT p$ 表示由 $p$ 在 $\mT$ 中导出的主理想。\srcfn{1)}{从这里起采用这种主理想记法，以便同时标明所考察的环。}\emph{剩余类环} $\mR=\mT\,|\,\mT p$ \emph{成为一个在与域 $\mH\,|\,\mH p$ 同构的子域 $\mathsf{P}$ 上秩为 $n$ 的环；$\mT$ 同态到 $\mT\,|\,\mT p$。} 同态 $\mT\sim\mT\,|\,\mT p$ 对任意剩余类环都成立。$\mR$ 含有一个与 $\mH\,|\,\mH p$ 同构的子域 $\mathsf{P}$，这一点由第二同构定理得出：\srcfn{2)}{参见 §\,1 的最后一条注。} 子环 $(\mH,\mT p)\,|\,\mT p$ 同构于 $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$。最后，$\mR$ 在 $\mathsf{P}$ 上的秩也是 $n$。为此，不妨取 $\alpha_1,\ldots,\alpha_n$ 为 $\mT$ 关于 $\mH$ 的一组线性无关模基，并令 $(\alpha_1),\ldots,(\alpha_n)$ 为由元素 $\alpha_i$ 模 $\mT p$ 所确定的剩余类。于是，$(\alpha_i)$ 之间关于 $\mathsf{P}$ 的任一线性相关关系，都是通过同态由如下同余得到的：$c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$ 也就是由关系 $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$ 得到的，其中 $\gamma$ 是 $\mT$ 中的元素。而 $\gamma$ 可以用基 $\alpha_i$ 表示，且这种表示是唯一的，由此可知每个 $c_i$ 都能被 $p$ 整除，因而元素 $(c_i)$ 在 $\mathsf{P}$ 中消失；这就证明了 $(\alpha_i)$ 关于 $\mathsf{P}$ 线性无关。

\emph{在同态下，$\mT$ 的判别式 $D_\mT$ 化为 $\mR$ 的判别式，而 $\mT p$ 的理想分解化为 $\mR$ 中零理想的分解。}事实上，刚刚证明了 $(\alpha_i)$ 线性无关，故可用这组基把 $\mR$ 的判别式写成 $|S((\alpha_i)(\alpha_k))|$；因而它正是由 $\mT$ 关于基 $\alpha_i$ 的判别式 $|S(\alpha_i\alpha_k)|$ 经同态所得。这里迹的定义以矩阵表示为基础，而不采用对 $\mT$ 成立但对 $\mR$ 未必成立的共轭元素表示；因此，迹以及由迹得到的判别式都是由环元素通过环运算构成的。

若 $\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ 是 $\mT p$ 在 $\mT$ 中的表示，则在同态下它化为 $\mR$ 中的 $(0)=[(\mq_1),\ldots,(\mq_r)]$ 由第一同构定理，\srcfn{3)}{参见“理想论”，§\,4 第 3 节及 §\,6（定理 II 之后）。}$\mR\,|\,(\mq_i)$ 同构于 $\mT\,|\,\mq_i$；因此 $\mq_i$ 与 $(\mq_i)$ 同时是真正准素理想或素理想，而 $(\mq_i)$ 通过同态仍两两互素。

\textbf{3. 判别式定理。} \emph{$\mH$ 的一个素元 $p$ 整除阶 $\mT$ 的判别式 $D_\mT$，当且仅当在 $\mT$ 中主理想 $\mT p$ 分解为两两互素准素分量时，至少出现一个真正准素分量，或至少出现一个第二类素理想。}\srcfn{4)}{第二类素理想出现的一个例子如下。令 $\mH$ 为由 $x$ 的所有有理整数系数多项式导出的泛函领域，令 $\mathfrak{K}$ 为其分式域，令 $\mL$ 为添加 $\sqrt{x}$ 后得到的扩张域。考虑关于 $\mH$ 以 $1,\sqrt{x}$ 为模基的阶 $\mT$（如代换 $x=y^2$ 所示，它是主阶）。其判别式为 $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$。主理想 $\mT2$ 在 $\mT$ 中仍为素理想，但为第二类。这是因为，阶 $\mT$ 以 $1,\sqrt{x}$ 为模基，因而同构于剩余类环 $\mH[t]\,|\,t^2-x$，其中 $t$ 是一个新的不定元；所以 $\mT\,|\,\mT2=\mR$ 同构于 $\mathsf{P}[t]\,|\,t^2-x$，这里 $\mathsf{P}$ 是由 $x$ 以及泛函领域中出现的不定元 $u$ 所成、系数模 2 的全体有理函数的域。由于 $t^2-x$ 是 $\mathsf{P}[t]$ 中的素函数，而且是第二类素函数，$\mR$ 是一个域，并且是 $\mathsf{P}$ 的第二类扩张域；故 $\mT2$ 是第二类素理想。相反，$\mT x=(\mT\sqrt{x})^2$ 是真正准素理想。\par 一般说来，$\mR$ 由向 $\mathsf{P}$ 添加\emph{一个}元素生成这一点并不成立；只需把一个不定元 $x$ 换成 $x$ 和 $y$，便可在由 $1,\sqrt{x},\sqrt{y},\sqrt{xy}$ 导出的阶（它又是主阶）中看出，主理想 $\mT2$ 是第二类素理想，而对于它，$\mR$ 只有向 $\mathsf{P}$ 添加两个元素后才生成（关于这些例子，参见 \emph{Ostrowski}, 前引文）。}

\NFolio{31}{101}\emph{若剩余类域 $\mH\,|\,\mH p$ 是完美域，则每个整除 $D_\mT$ 的素元 $p$（并且只有这样的素元）具有至少一个真正准素分量。若 $\mH\,|\,\mH p$ 是完美域且 $\mT$ 取为主阶 $\mS$，则 $p$ 整除判别式，当且仅当它至少能被 $\mS$ 的某个素理想的平方整除。}

这是因为，由 $\mT p$ 在 $\mT$ 中的理想分解与零理想在 $\mR=\mT\,|\,\mT p$ 中的分解之间的对应关系可知，$\mT p$ 中出现真正准素分量或第二类素理想，正意味着 $\mR$ \emph{不}是第一类完全可约。按 §\,6 第 3 节，这当且仅当 $\mR$ 的判别式为零；而按第 2 节的同态，这恰恰说明 $D_\mT$ 被 $p$ 整除。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,8. 相对域的阶的判别式定理.}
\end{center}\nopagebreak[4]

若不取主理想环 $\mH$，而直接\emph{以一个数域或函数域的主阶作为起始环}------更一般地说，取一个\emph{乘法环}\srcfn{1)}{“乘法环”这一简短称呼取自 \emph{W. Krull} 的短文: Über Multiplikationsringe. Heidelberger Berichte, 1925, 第 5 篇论文, 第 3 段。不过 \emph{Krull} 把这里出现的无零因子环称为“正则乘法环”。}，即一个其中主阶的理想论成立的环------则取代判别式 $D_\mT$ 的是 $\mT$ 关于 $\mH$ 的\emph{判别式理想}\srcfn{2)}{在文献中，在“相对数域”的情形只出现主阶的判别式理想，即“相对判别式”。参见 \emph{Hilbert}, Zahlbericht, §\,14 和 \emph{Hecke}, Theorie der algebraischen Zahlen, §\,38。}；通过以下考察，判别式定理可以完全转移。

1. 设 $\mH$ 为一个\emph{乘法环}，即一个无零因子且有单位元的环，其中每个既非零理想也非单位理想的理想都能唯一地表示为素理想的幂乘积，而这些素理想除单位理想外没有真因子。\srcfn{3)}{关于乘法环的公理体系，参见“理想论”，例如导论。} 再设 $\mathfrak{K},\mL,\mS,\mT$ 如 §\,7 第 1 节所定义；那么在 $\mT$ 中，§\,7 第 1 节所述的理想论成立。\srcfn{4)}{“理想论”，§\,3 第 2 节及 §\,7 第 3 节。}

特别地，若一个\emph{乘法环} $\mH$ 只有\emph{一个}不同于零理想和单位理想的\emph{素理想}，则 $\mH$ 是\emph{主理想环}。事实上，设 \NFolio{31}{102}$\mpideal$ 为这个素理想；取 $p\equiv0\;(\mpideal)$，$\not\equiv0\;(\mpideal^2)$。按假设，每个不同于零理想和单位理想的理想都是 $\mpideal$ 的一个幂，特别是主理想 $\mH p$ 也是如此。因此，由于 $p\not\equiv0\;(\mpideal^2)$，$\mH p$ 必等于 $\mpideal$，从而 $\mpideal$ 的每个幂也都是主理想；零理想和单位理想同样是主理想。

\textbf{2. 迹和判别式理想。} $\mT$ 中每个元素 $\gamma$ 的迹，\emph{定义为 $\gamma$ 在 $\mL$ 中的迹，其中 $\mL$ 被看作 $\mathfrak{K}$-模}；因此，$\mL$ 中任意 $n$ 个关于 $\mathfrak{K}$ 线性无关的元素所组成的系统，都可选作一组基，以构造定义迹的矩阵表示。若 $\alpha_1,\ldots,\alpha_n$ 是这样一个系统，则由于假定 $\mL$ 为第一类扩张，$|S(\alpha_i\alpha_k)|$ 是 $\mathfrak{K}$ 中的一个非零元素，具体而言，是由共轭基元素组成的行列式的平方（§\,6，第 4 项）。由 $\mH$ 在 $\mathfrak{K}$ 中的整闭性\srcfn{1)}{“理想论”，§\,9 第 7 节。} 可知，只要所有 $\alpha$ 都属于 $\mS$，$|S(\alpha_i\alpha_k)|$ 就是 $\mH$ 的元素。

\emph{判别式理想：}令 $\tau_1,\ldots,\tau_n$ 遍历由 $\mT$ 中 $n$ 个元素组成的所有系统；对每个系统构造行列式 $|S(\tau_i\tau_k)|$，它因而是 $\mH$ 的元素，且只要这些 $\tau$ 线性无关，它就不为零。\emph{由这些行列式的全体在 $\mH$ 中导出的理想，称为阶 $\mT$ 关于 $\mH$ 的判别式理想；}所以它不是零理想。

再设 $\beta_1,\ldots,\beta_m$（$m\geqq n$）为 $\mT$ 的一组 $\mH$-模基（这样的模基总是存在）\srcfn{2)}{“理想论”，§\,9 及 §\,3 第 1 节。}，则与各组 $n$ 个 $\beta$ 元素相对应的有限多个行列式，构成判别式理想的一组理想基。这由 $\mT$ 到 $\mT$ 中各迹之系统的模同态性（§\,4 第 3 节）推出：由乘积 $\tau_i\tau_k$ 构成的行列式 $|(\tau_i\tau_k)|$，都可以用 $\mH$ 中的系数表示为有限多个行列式 $|(\beta_i\beta_k)|$ 的线性组合，而这些行列式各对应于一组 $n$ 个 $\beta$ 元素；所以 $|S(\tau_i\tau_k)|$ 对 $|S(\beta_i\beta_k)|$ 也有同样的关系。特别地，若该阶有一组线性无关模基 $\alpha_1,\ldots,\alpha_n$，则行列式 $|S(\alpha_i\alpha_k)|$ 可取为判别式理想的基；这个定义同 §\,7 第 1 节的定义一致。

\emph{3. 过渡到分式环。}\srcfn{3)}{本段所引各定理的证明，参见 \emph{H. Grell}（第 83 页注\textsuperscript{6)} 所引的论文）。} 若 $\ma$ 是 $\mT$ 的任意理想，则分式环 $\mT_\ma$ 定义为 $\mT$ 的分式域 $\mL$ 中能以 $\mT$ 中与 $\ma$ 互素的元素为分母的全体元素。\srcfn{4)}{由于 $\mT$ 中的素理想除单位理想外没有真因子，这里的“素于”与理想意义下的“互素”相同。} 除零理想和单位理想外，环 $\mT_\ma$ 没有别的素理想，只有属于 $\ma$ \NFolio{31}{103}的素理想的扩张理想。$\mT_\ma$ 的所有不同于零理想和单位理想的理想，与 $\mT$ 中那些相伴素理想包含在属于 $\ma$ 的素理想之中的理想之间存在一一对应，且对应的剩余类环同构；此外零理想和单位理想也一一对应。

同样的考察适用于乘法环 $\mH$。特别地，若 $\mpideal$ 是一个素理想，则 $\mH_\mpideal$ 除零理想和单位理想外只有\emph{一个}素理想；由于剩余类环同构，$\mH_\mpideal$ 同 $\mH$ 一样是乘法环，故由第 1 段可知 $\mH_\mpideal$ 是\emph{主理想环}；由 $\mpideal$ 导出的素理想的基是 $\mH_\mpideal$ 中的一个素元 $p$。$\mH$ 的任意理想 $\mc$ 的扩张理想由 $\mc$ 中属于 $\mpideal$ 的准素分量生成；因此它等于 $(p)^\varrho$ 或单位理想，视 $\mpideal$ 整除 $\mc$（而且恰好到第 $\varrho$ 次幂）还是不整除而定。由此还可推出：若 $\mH$ 中的两个理想 $\mb$ 和 $\mc$ 在\emph{所有分式环} $\mH_\mpideal$ 中的扩张\emph{一致}，则 $\mb$ 和 $\mc$ \emph{相同}，因为它们恰被同样的素理想 $\mpideal$ 以同样的幂次整除。

4. \emph{判别式理想在过渡到分式环下的行为。} 令 $\mpideal$ 为 $\mH$ 的一个素理想，并以 $\mP=\mT\mpideal$ 表示 $\mT$ 中的扩张理想。\emph{分式环 $\mT_\mP$ 关于主理想环 $\mH_\mpideal$ 有一组由线性无关元素组成的模基}；同时 $\mT_\mP$ 是 $\mH_\mpideal$ 的分式域 $\mathfrak{K}$ 的扩张域 $\mL$ 中的一个有限 $\mH_\mpideal$-阶\srcfn{1)}{证明参见 \emph{H. Grell}。}。因此在 $\mT_\mP$ 中，关于 $\mH_\mpideal$ 的\emph{判别式定理}（§\,7 第 3 段）\emph{成立}。

于是判别式 $D_{\mT_\mP}$ 构成 $\mT$ 关于 $\mH$ 的判别式理想在 $\mH_\mpideal$ 中的扩张理想的一个基。事实上，可取 $\mT$ 中的元素 $\alpha_1,\ldots,\alpha_n$ 作为 $\mT_\mP$ 关于 $\mH_\mpideal$ 的一组模基（这总是可能的）；于是 $|S(\alpha_i \alpha_k)|$ 属于判别式理想，而根据第 2 项，每个行列式 $|S(\tau_i\tau_k)|$ 在 $\mH_\mpideal$ 中都能被 $|S(\alpha_i\alpha_k)|$ 整除。\srcfn{2)}{由此可见，当 $\mH$ 是一个代数数域的主阶时，它与 \emph{Hilbert} 所定义的相对判别式一致（后者与 \emph{Hecke} 所定义的相对判别式一致，这是已知的）。事实上，若 $\omega_1,\ldots,\omega_m$ 是相对域的主阶的一组 $\mH$-模基（\emph{Hilbert} 特别选取关于有理整数环的一组模基），则按 \emph{Hilbert} 的做法，每次取 $n$ 个基元素及其共轭元素来构成行列式，并取所有这样的行列式；“相对判别式”就是由这些行列式中每两个（相同或不同）的乘积在 $\mH$ 中导出的理想。\par 因此在 $\mH_\mpideal$ 中，相对判别式化为基 $\alpha_1,\ldots,\alpha_n$ 及其共轭元素所成行列式的平方，也就是 $|S(\alpha_i\alpha_k)|$。所以，相对判别式与（相对主阶的）判别式理想在所有分式环 $\mH_\mpideal$ 中的扩张都相同；由第 3 段的结尾，这两个理想相同。}

5. \emph{一般判别式定理。} \emph{乘法环 $\mH$ 的一个素理想 $\mpideal$ 整除一个阶关于 $\mH$ 的判别式理想，当且仅当 $\mT\mpideal$ 在 $\mT$ 中分解为两两互素的准素分量时，至少出现一个真正准素分量，或至少出现一个第二类素理想。}

由第 3 段和第 4 段可知，$\mH$ 的一个素理想 $\mpideal$ 整除 $\mT$ 的判别式理想，当且仅当 $\mH_\mpideal$ 中的 $p$ 整除判别式 $D_{\mT_\mP}$。这又等价于说剩余类环 \NFolio{31}{104}$\mT_\mP\,|\,\mT_\mP p$ 不是第一类完全可约的；而根据第 3 节，这个剩余类环同构于 $\mT\,|\,\mT\mpideal$，因而一般判别式定理得证。

作为数域相对判别式的特例，得到：\emph{数域主阶的一个素理想 $\mpideal$ 整除一个扩张域的相对判别式，当且仅当在扩张域的主阶中，$\mpideal$ 被某个素理想的平方整除。}

Göttingen，1926 年 3 月 30 日。

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{13}

\PaperStart{33}{1930}{算术观点下的超复量与表示论}\NFolio{33}{71}
\setcounter{footnote}{0}

\relax
\emph{Atti, Bologna 1928, II (1930)，第 71--73 页}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
埃米·诺特（Göttingen - Germania）\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
超复量与表示论\\
（算术观点下）\footnote{详细论述将发表于 Math. Zeitschr.；在那里的一篇续文还将讨论非交换 Galois 理论。关于“分裂域”，亦参见 R. Brauer 与 E. Noether, Ber. Berl. Ak. 1927；关于一般结构定理，参见 G. Köthe 在本卷 Atti 中的报告。}
\end{center}

\protect\Example{8}我想向诸位说明，怎样把表示论------特别是群的表示------理解为模类和理想类的理论，以及怎样又把后两者归属于一个推广的群概念，即带算子的群\footnote{带算子的群可追溯到 W. Krull (Math. Zeitschr. 23) 和 O. Schmidt (Math. Zeitschr. 29)。本文对给定表示之约化问题的处理，在限于交换的表示域时，也来自 W. Krull, Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926。}。

所谓\emph{一个群的表示}------在预先给定的域 $P$ 中------众所周知，是指如下情形：对元素 $a,b,....$（它们属于群 $\mathfrak{G}$）分别配以矩阵 $A,B,....$，矩阵的系数取自 $P$，使乘积 $ab$ 对应于乘积 $AB$；于是这个矩阵系统成为该群的一个同态像。与此同时，也给出了“群环”的一个表示；群环由所有“群数”组成，也就是所有线性组合 \protect\Example{39}$a\alpha+b\beta+....+c\gamma$，其中 $a,b,....,c$ 每次取有限多个群元素，而 $\alpha,\beta,....,\gamma$ 相应地取 $P$ 中有限多个元素；这里把 $a,b,....,c$ 视为线性无关，乘法由群乘法和运算法则定义。群环的表示同时关于加法同态；因此，群的表示被纳入\emph{环的表示}这一一般问题之下，在其中要求同时关于加法和乘法同态。

\protect\Example{63}这里有两个本质问题。第一个是\emph{给定}表示的\emph{约化}问题，以及在约化中出现的不可约组成部分是否唯一的问题；第二个则是询问一个给定环在一个给定的、不必交换的域中的可能表示的\emph{全体}------例如只考虑其中的不可约表示。

\emph{第一个问题}远为简单；这一点已经表现在，对于待表示的环以及通常非交换的表示域，都不需要任何特殊假设。表示由固定次数的矩阵给出这一事实，已经提供了一切必要的有限性假设。借助带算子的群的理论，这个问题可以完全处理；因此我先简短说明这一理论。

\NFolio{33}{72}称群 $\mathfrak{H}$ 为一个\emph{带算子领域的群}，如果同时给定一个符号系统 $\varTheta,H,....$------即算子------并且表达式 $\varTheta(a),H(a),....$ 对每个 $a$（取自 $\mathfrak{H}$）都唯一确定，且给出 $\mathfrak{H}$ 中的一个元素，而且满足分配律 $\varTheta(ab)=\varTheta(a)\varTheta(b)$。两个带有同一算子领域的群称为算子同构，如果它们在通常意义下同构，并且由 $a$ 与 $\bar a$ 的对应还推出 $\varTheta(a)$ 与 $\varTheta(\bar a)$、$H(a)$ 与 $H(\bar a)....$ \protect\Example{106}\protect\Example{57}的对应。若只把自身也容许该算子领域的子群算作子群（因而所谓单群，是指除单位元外没有可容许的真正规子群），那么关于合成列的 Jordan--Hölder 定理仍以如下形式成立：如果一个带算子领域的群确有合成列，那么其因子群的系统在算子同构意义下唯一确定，至多差一个排列。在同一假设下，关于在算子同构意义下唯一地分解为直接不可分因子的定理也成立。

\protect\Example{37}\emph{同表示问题的联系}在于，理想和模尤其属于带算子的群：它们相对于加法被看作 Abel 群，而算子由同环元素相乘给出。每一个表示都由一个表示模产生，也就是由一个关于该环和表示域的模产生。更准确地说，每一个模类，即彼此算子同构的表示模所成的类，产生同一个表示。这样，表示约化的唯一性问题便由合成列定理和直积定理回答。把合成列应用于表示模，就对每个矩阵给出如下形式的约化：\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\] \protect\Example{53}其中对应于因子群的对角矩阵产生一个“不可约”表示，也就是说，它本身不再容许这样的约化。

\NFolio{33}{73}既然这些因子群的类唯一确定，对角表示也同样唯一，这里的唯一性是在表示等价的意义下。类似地，直积定理给出“分解”为“不可分解”组成部分的唯一性：\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\] 其中每个 $C_i$ 随后还可以按合成列定理唯一地继续约化。

\protect\Example{44}我想在表示超复系统的情形下，更一般地在满足“双链条件”的环的情形下，勾画\emph{第二个问题}。其结果是，每一个不可约（单纯）模类都是理想类，因而由（单侧）理想组成的合成列已经通过其因子群给出全部不可约表示。更准确地说，只须考察对根基的剩余类环中的合成列，而这个剩余类环成为一个“完全可约”环。问题由此化归为完全可约环的结构研究；这样，把自同构域中的表示作为出发点就显得与问题相适应。这里所说的是如下事实：这样一个环的一个双边单纯分量中的所有单纯（右）理想都属于同一个类，因此有同一个自同构环；由于这些理想是单纯的，这个自同构环成为域，同时也是单纯左理想的自同构环。这个单纯环本身同自同构域中的全体矩阵的系统同构；而从这一表示出发，便产生关于一个子域的一切表示，特别是关于该超复系统的系数领域的一切表示，只要把自同构域的元素本身替换为相应的矩阵。于是，在超复系统情形下已知的 Wedderburn 结构定理，在这里通过来自一般群论的自同构域概念得到新的解释，并且同时被识别为超复系统表示论的来源。由此产生非交换域的 Galois 理论的新问题，它们同“分裂域”问题紧密相连。同时，通过不可分理想的自同构环，也展望到一般的、并非完全可约的环的结构定理。群论，在它扩展到最一般的带算子的群之后，在这里也再次显现为一种整理原则。

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{13}

\PaperStart{35}{1929}{关于由整系数函数构成的极大领域}\NFolio{35}{65}
\section*{35. 关于由整系数函数构成的极大领域}

\begin{center}
埃米·诺特（哥廷根）\par
\emph{Rec. Soc. Math. Moscou 36 (1929)，第 65--72 页}
\end{center}

以下研究与 Hilbert 关于相对整函数的问题\srcfn{1)}{D. Hilbert, Mathematische Probleme (Gött. Nachr. 1900, 第 253--297 页), 问题 14.} 密切相接；它们源自 E. Hecke 偶然提出的一个问题。他需要其中一个特殊情形作为引理，并且能够直接用计算处理它\srcfn{2)}{E. Hecke, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln (Math. Ann. 74 (1913), 第 465--510 页), §\,2. 在 Hecke 那里，有限整环 $\mathfrak{I}$ 由两个变量中三个幂级数的商生成，并且这些商之间存在一个代数关系。}。

问题的表述如下。所谓给定领域 $\mathfrak{Z}$ 内、由关于 $x_1,\ldots,x_n$ 的整系数函数（即多项式、幂级数或它们的商）所成的一个\emph{极大领域}，我指的是这样一个领域：它不能再通过添入整数分母而扩大；也就是说，若 $a \cdot g(x)$ 属于该领域，其中 $g(x)$ 属于 $\mathfrak{Z}$，则总推出 $g(x)$ 也属于该领域；这里 $a$ 是一个非零有理整数。由 $\mathfrak{Z}$ 中每一个整环 $\mathfrak{I}$ 都唯一地\emph{生成}一个\emph{极大的} $\mathfrak{M}(\mathfrak{I})$；它由 $\mathfrak{Z}$ 中所有这样的函数 $g(x)$ 组成：至少存在一个 $a \neq 0$，使得 $a \cdot g(x)$ 属于 $\mathfrak{I}$。

现在的\emph{问题是：如果原来的整环 $\mathfrak{I}$ 是有限的}------也就是说，它由 $\mathfrak{I}$ 中有限多个函数 $f_1(x),\ldots,f_r(x)$ 的所有整系数多项式组成------\emph{那么关于这个极大的 $\mathfrak{M}(\mathfrak{I})$ 的分母 $a$ 能说些什么}。这里 $\mathfrak{Z}$ 应取为 $x_1,\ldots,x_n$ 中的\emph{所有}整系数多项式或幂级数，或者取为这样的商：它们除了 $f(x)$ 中出现的分母及其幂以外不含其他分母。

我证明：在幂级数或其商的情形中，附加假设 $f(x)$ 之间只有\emph{代数}依赖关系出现，则\emph{这些 $a$ 总可以这样选取，使得只有有限多个不同的素数整除它们}；不过，一般说来，这些素数可以以任意高的幂出现。后一点立即可见：如果 $a\cdot g(x)$ 属于 $\mathfrak{I}$，但 $a^{\varrho-1}g(x)^{\varrho}$ 对任何指数 $\varrho$ 都不在其中，那么所有幂 $a^{\varrho}$ 都会出现（例如 $\mathfrak{I}=[2x]$；$x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$）。关于有界性的问题只能这样表述：能否给出 \protect\Example{22}$\mathfrak{M}(\mathfrak{I})$ 的一个通常为无限的生成元系，使得相应分母中各素数的指数保持有界？由于这里只涉及有限多个素数，按照已知推理\srcfn{3)}{参见 Hilbert 前引文献，或 E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, 第 138--156 页), §\,1, IV 中更详细的叙述。}，这个问题等同于 $\mathfrak{M}(\mathfrak{I})$ 的有限性问题，也就是整系数形式下 Hilbert 关于相对整函数的问题；用本文采用的方法，我不能判定这个问题\srcfn{4)}{因此，例如在一个基本型系统的整系数（射影）不变量情形中，这里证明的是：它们能够由通常意义下的一个完整不变量系统表示，而分母中只出现\emph{有限}多个不同素数------这个结果并不由通常的 $\varOmega$-过程方法推出------；但是，关于整系数有限性本身并没有得到任何结论；迄今只在二元基本型的情形中知道这一点。（参见\srcfnmark{3)} 所引的短文。）}。

证明只有\emph{有限}多个不同素数 $p$ 会在分母 $a$ 中出现，其根据是：每一个这样的 $p$ 至少对应于生成 $\mathfrak{I}$ 的各 $f(x)$ 之间的一个模 $p$ 关系，而这个关系以整系数而言并不在 $x$ 中恒等成立。换言之，若 $\mathfrak{o}$ 表示不定元 $u_1,\ldots,u_r$ 中的整系数多项式领域，则借助对应 $u_i \to f_i(x)$，$\mathfrak{I}$ 成为 $\mathfrak{o}$ 的同态像；这个同态由 $\mathfrak{o}$ \NFolio{35}{66}中的一个素理想 $\mathfrak{a}$ 给出（也就是说，$\mathfrak{I}$ 同构于剩余类环 $\mathfrak{o}/\mathfrak{a}$）。相应地，$\mathfrak{I}_p$ 成为 $\mathfrak{o}_p$ 的同态像；这里下标表示转到模 $p$ 的剩余类，除 $\mathfrak{I}$ 的分母中出现的有限多个素数外，这是可以做到的。这个同态又由 $\mathfrak{o}_p$ 中的一个素理想 $\mathfrak{c}_p$ 给出，它包含 $\mathfrak{a}_p$。当且仅当 $\mathfrak{c}_p$ 成为 $\mathfrak{a}_p$ 的真上理想（理想意义下的真因子）时，$p$ 才会在 $\mathfrak{M}(\mathfrak{I})$ 的分母中出现。这只能在两种情况下发生：或者 $\mathfrak{I}_p$ 的超越次数相对于 $\mathfrak{I}$ 降低，或者 $\mathfrak{a}_p$ 失去其素理想性质\srcfn{5)}{众所周知，所谓一个系统的“超越次数”，指的是该系统所代数依赖的代数无关函数的个数（这个个数是不变的）；由代数无关函数组成的系统称为不可约系统。所谓一个素理想的超越次数（维数），指的是它的剩余类域的超越次数。一个素理想没有同一超越次数的真素因子；参见例如 B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), 第 183--208 页。}。这种情形只会对\emph{有限}多个 $p$ 发生，其理由是：即使模 $p$，一个代数依赖关系也导致函数行列式消失（§\,1）；并且进一步可知 $\mathfrak{a}$ 是绝对素理想，所以它只会模有限多个 $p$ 失去素理想性质\srcfn{6)}{E. Noether, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), 第 229--261 页, §\,7。该定理通过消去理论\srcfnmark{*)}由较简单的定理推出：一个绝对不可约多项式只会模有限多个素数失去这个性质；见 A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, 第 279--298 页, 特别是第 296 页。较简单的证明见 E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 第 26--33 页, 第 7 段。如果 $\mathfrak{I}$ 有一个整性基，其包含的函数个数恰好比其超越次数多\emph{一}个，正如 Hecke（注\srcfnmark{2)}）所考察的情形，那么 $\mathfrak{a}$ 成为主理想，此时只需引用这个较简单的定理，而不必使用消去理论。到处都可以用一个（有限）代数数域的素理想代替素数。显然，当 $\mathfrak{a}$ 是零理想时，该定理也成立。}\srcfntext{*)}{更确切地说，由于 $\mathfrak{a}$ 具有特征为零的系数，这一结论与该文的引理 V 无关。事实上，该引理的证明并不正确（在所给出的代换下，一切都可能恒等消失）；正确的证明直到 B. L. v. d. Waerden: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), 第 497--541 页，才得以给出。参见该文注\textsuperscript{37)}。

该文第 257 页还需要作一个容易看出的修正（定理 XIV 在 §\,7 中同样没有用到）。那里说，$(\mathfrak{R})$ 中的所有元素都是通过把 $(x_i)$ 中的 $t_{\mu,\nu}$ 特殊化------特殊化为 $(\mathfrak{R}')$ 中的元素------而产生的；实际上，它们是由一个更一般的线性型 $
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$ 经特殊化得到的，而该线性型的指数与 $(x_i)$ 的指数相同。}。

还要指出，如果用一个（有限）代数数域的整数及其素理想来代替有理整数，那么全部考虑只需作很小的修改仍然成立（§\,4）。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,1. 系数领域特征为 p 时的函数行列式.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} 设 $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ 是有理函数，或更一般地，是形式定义的幂级数或这类幂级数的商，其系数属于一个特征为 $p$ 的域 $\mathrm{P}$。导数 $\partial f_i/\partial x_k$ 也按形式定义，并且所有通常的运算法则保持有效。用 $\varOmega$ 表示 $\mathrm{P}$ 的一个代数闭扩域。于是与特征为零时一样，有：

\emph{如果 $f(x)$ 之间存在一个系数属于 $\varOmega$ 的代数依赖关系，那么函数矩阵 $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$ 的秩小于 $t$}\srcfn{7)}{在原来的表述中，我曾假定系数领域 $\mathrm{P}$ 是完美域；通过从 $\mathrm{P}$ 过渡到 $\varOmega$，把它推广到任意域、包括非完美域，应归功于 B. L. v. d. Waerden。在特征 $p$ 时，即使 $\mathrm{P}$ 是完美域，逆命题也不成立；例子是 $f=x^p$，此时 $df/dx=0$。}。

在多项式领域 $\varOmega[u_1,\ldots,u_t]$ 中，令 $\mathfrak{m}$ 表示所有满足 $G(f) = 0$（在 $x$ 中恒等）的多项式 $G(u)$ 所成的素理想。按假设，$\mathfrak{m}$ 不是零理想；取 $\mathfrak{m}$ 中一个次数\emph{最低}的多项式 $G(u) \neq 0$（因而 $\neq \mathrm{const.}$），由此特别推出 $G(u)$ 不可分。于是像通常一样得到：\[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\] 由此可知：或者函数矩阵的秩小于 $t$，或者所有 $\left(\partial G/\partial u_i\right)_{f}$ 都消失。但是，由于 $G(u)$ 已被假定为次数最低的多项式，由此推出所有 $\partial G/\partial u_i$ 都消失。因此有 $G(u)=H(u_1^p,\ldots,u_t^p)$；又因为系数领域 $\varOmega$ 被假定为代数闭，因而是完美域，进一步有 $G(u)=H(u_i^p)=(T(u))^p$，这与 $G(u)$ 的选择矛盾。------这个证明当然也适用于特征为零的情形，只是最后一步不再需要。

\textbf{2.} \emph{推论。} \emph{设 $F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ 是整系数函数}（多项式、幂级数或这些函数的商），\emph{其函数矩阵的秩恰好为 $t$。素数 $p$ 选得使它既不出现在 $F_i(x)$ 的分母中，也不整除函数矩阵的全部 $t$ 阶行列式。那么 $F_1(x),\ldots,F_t(x)$ 在模 $p$ 后仍然代数无关。}

因为，令 $\mathrm{P}$ 表示模 \NFolio{35}{67}$p$ 的剩余类域，并令 $f_1(x),\ldots,f_t(x)$ 表示系数取自 $\mathrm{P}$ 的函数，它们是将 $F_1(x),\ldots,F_t(x)$ 的整系数替换为各自模 $p$ 的剩余类而得到的。由于 $p$ 不在 $F_i(x)$ 的分母中出现，这些 $f_i(x)$ 有定义；它们的函数矩阵 $(\partial f_i/\partial x_k)$ 也是由 $(\partial F_i/\partial x_k)$ 把整系数替换为模 $p$ 剩余类而得到的，因为在 $(\partial F_i/\partial x_k)$ 中不出现 $F_i(x)$ 之外的其他分母。由于 $p$ 的选取，$(\partial f_i/\partial x_k)$ 的秩仍为 $t$；$f_i(x)$ 在 $\varOmega$ 中代数无关，因而在 $\mathrm{P}$ 中更是代数无关。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,2. 定理的表述.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} 如引言中那样，令 $\mathfrak{I}$ 表示一个关于 $x_1,\ldots,x_n$ 的整系数函数所成的整环（无零因子环），这些函数可以是有理整数系数的多项式或幂级数，也可以是这些函数的商。在幂级数的情形中，它们可以是形式定义的，也可以是在某个领域内收敛的；所用到的只是这些函数组成一个整环。

用 $\mathfrak{Q}$ 表示 $\mathfrak{I}$ 的分式域；$\mathfrak{Z}$ 表示介于 $\mathfrak{I}$ 与 $\mathfrak{Q}$ 之间的一个整环。如引言中所说，所谓 $\mathfrak{M}$ 在 $\mathfrak{Z}$ 中是\emph{极大的}，是指由 $a \cdot g(x)$ 属于前者（其中 $a$ 为整数且 $\neq 0$，$g(x)$ 属于 $\mathfrak{Z}$）总能推出 $g(x)$ 也属于前者。对于 $\mathfrak{I}$，存在唯一的由 $\mathfrak{I}$ 在 $\mathfrak{Z}$ 中生成的极大领域 $\mathfrak{M}(\mathfrak{I})$，它是所有包含 $\mathfrak{I}$ 的 $\mathfrak{Z}$ 中极大领域的交；因为 $\mathfrak{Z}$ 本身就是这样的一个领域，并且任意多个这种极大领域的交仍然极大且包含 $\mathfrak{I}$。$\mathfrak{M}(\mathfrak{I})$ 由 $\mathfrak{Z}$ 中所有函数 $g(x)$ 组成，条件是至少存在一个 $a \neq 0$，使得 $a \cdot g(x)$ 属于 $\mathfrak{I}$。事实上，这些 $g(x)$ 组成 $\mathfrak{Z}$ 中一个包含 $\mathfrak{I}$ 的极大领域 $\mathfrak{N}$，因为若 $b \cdot h(x)$ 属于 $\mathfrak{N}$，其中 $b \neq 0$ 且 $h(x)$ 属于 $\mathfrak{Z}$，则 $ab \cdot h(x)$ 属于 $\mathfrak{I}$ 且 $ab \neq 0$，所以 $h(x)$ 属于 $\mathfrak{N}$。另一方面，$\mathfrak{Z}$ 中任一包含 $\mathfrak{I}$ 的极大领域 $\mathfrak{M}$ 都包含 $\mathfrak{N}$；因为若 $a \cdot g(x)$ 属于 $\mathfrak{I}$，则由于 $\mathfrak{I}$ 属于 $\mathfrak{M}$，$a \cdot g(x)$ 属于 $\mathfrak{M}$，于是 $g(x)$ 属于 $\mathfrak{M}$。

\textbf{2.} 现在假定 $\mathfrak{I}$ 是带单位元的\emph{有限整环}，以 $f_1(x),\ldots,f_r(x)$ 为整性基；也就是说，$\mathfrak{I}$ 由 $f_i(x)$ 的所有整系数多项式组成。再令 $\mathfrak{Z}$ 由 $\mathfrak{Q}$ 中\emph{所有整系数多项式或幂级数}组成，或由这样的商组成：它们\emph{不含除有限多个 $f_i(x)$ 中出现的分母以外的其他分母}；这些分母当然可以任意次幂出现。还\emph{假定}至少在一个 $f_i(x)$ 中（一般在所有这些函数中），\emph{$x$ 真正出现}；否则 $\mathfrak{I}$ 与 $\mathfrak{Z}$ 只由一个分数 $1/c$ 的所有整系数多项式组成，没有什么需要证明。

如果所涉及的是多项式或有理函数，那么分式域 $\mathfrak{Q}$ 关于有理数域 $\mathbf{K}$ 的超越次数为 $t$，其中 $1 \leqq t \leqq r$；而如果例如 $f_1(x),\ldots,f_t(x)$ 组成一个不可约系统（注\srcfnmark{5)}），则 $\mathfrak{Q}$ 是纯超越扩张 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ 的有限代数扩张。同时，$f_1(x),\ldots,f_r(x)$ 的\emph{函数矩阵}以及 $f_1(x),\ldots,f_t(x)$ 的函数矩阵都恰好具有\emph{秩 $t$}\srcfn{8)}{关于这个函数行列式定理（这里是特征为零的情形）的一个纯代数证明，参见 B. L. v. d. Waerden，Algebraische Theorie der Differentiation，Nieuw Archief v. Wiskunde（2）15（1926），第 111--120 页。}。

为了在幂级数或其商的情形中也保持 $\mathfrak{Q}$ 的这种结构，还要作一个\emph{附加前提}：若 \NFolio{35}{68}$t$ 是 $f_i(x)$ 的函数矩阵的秩，并且例如同时也是 $f_1(x),\ldots,f_t(x)$ 的函数矩阵的秩，从而按 §\,1, 1. 它们组成一个不可约系统，则 $\mathfrak{Q}$ 仍应是纯超越扩张 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ 的有限代数扩张；也就是说，$f_{t+1}(x),\ldots,f_r(x)$ 都应关于 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ 是\emph{代数的}\srcfn{9)}{如果所涉及的是解析函数，并且如 Hecke 所考察的情形（注\srcfnmark{2)}）那样，$f_1(x),\ldots,f_t(x)$ \emph{解析无关}，而 $f_{t+1}(x),\ldots,f_r(x)$ 代数依赖于它们，则这个附加前提满足。不过，这个前提有意用函数矩阵的秩作形式化表述，以便它在形式定义的幂级数情形中也有清楚的意义。这样就使全部考虑保持在纯形式代数范围内；只有在特殊情形中要证明这个前提满足时，才需要用到关于解析函数的定理。}。这里仍有 $t \geqq 1$，因为在特征为零的情形中，不可能所有 $\partial f_i/\partial x_k$ 都消失。

同时，这个条件也对整性基中任意 $t$ 个函数所组成的系统成立，只要它们的函数矩阵恰好秩为 $t$；因为这些函数组成一个不可约系统，其余函数因而代数依赖于它们。

\textbf{3.} 现在令 $\mathfrak{o}$ 表示不定元 $u_1,\ldots,u_r$ 中的整系数多项式领域。由对应 $u_i \to f_i(x)$ 立即可见，$\mathfrak{I}$ 是 $\mathfrak{o}$ 的环同态像。因此 $\mathfrak{I}$ 环同构于 $\mathfrak{o}/\mathfrak{a}$，其中 $\mathfrak{a}$ 是素理想，因为 $\mathfrak{I}$ 是无零因子环；$\mathfrak{a}$ 由所有满足 $G(f)$ 在 $x$ 中恒等为零的多项式 $G(u)$ 组成。

如引言已经提到，所要证明的是如下定理：

\emph{定理}：\emph{在 2. 的附加前提下，令 $\mathfrak{o}_p$，$\mathfrak{a}_p$，$\mathfrak{I}_p$ 表示由 $\mathfrak{o}$，$\mathfrak{a}$，$\mathfrak{I}$ 把整系数替换为其模 $p$ 剩余类而得到的领域。那么，除至多有限多个素数外------其中包括在 $f_i(x)$ 的分母中出现的素数，这是为了使 $\mathfrak{I}_p$ 有定义------仍有：从 $\mathfrak{o}_p$ 到 $\mathfrak{I}_p$ 的同态由 $\mathfrak{a}_p$ 给出，也就是 $\mathfrak{I}_p$ 环同构于 $\mathfrak{o}_p/\mathfrak{a}_p$，因而环同构于 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$。}

由这个定理，通过下面的推论便得到 $\mathfrak{M}(\mathfrak{I})$ 的分母 $a$ 中只出现有限多个素数这一事实。

\emph{推论}：\emph{若 $p$ 选得使 $\mathfrak{I}_p$ 同构于 $\mathfrak{o}_p/\mathfrak{a}_p$，那么只要 $p \cdot g(x)$ 属于 $\mathfrak{I}$ 且 $g(x)$ 属于 $\mathfrak{Z}$，就必有 $g(x)$ 属于 $\mathfrak{I}$。换言之，对于所有不同于有限多个例外素数的素数，$\mathfrak{I}$ 在 $\mathfrak{Z}$ 中是极大的。}

有 $\mathfrak{o}_p/\mathfrak{a}_p$ 同构于 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$。因为按定义 $\mathfrak{o}_p$ 等于剩余类环 $\mathfrak{o}/p\mathfrak{o}$，相应地，$\mathfrak{a}_p$ 等于 $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$。所以由第一同构定理，$\mathfrak{o}_p/\mathfrak{a}_p$，并且按假设 $\mathfrak{I}_p$，都同构于 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$。而这就是说：\par
由在 $\mathfrak{Z}$ 中 $H(f_i(x))\equiv0\ (p)$ 推出在 $\mathfrak{o}$ 中 $H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$。

这可以改写为：\par 由 $H(f_i(x)) = pg(x)$［$H(f_i(x))$ 属于 $\mathfrak{I}$；$g(x)$ 属于 $\mathfrak{Z}$］推出 $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$，因而也有 $H(f_i(x)) = pF(f_i(x))$，从而有 $g(x) = F(f_i(x))$；所以 $g(x)$ 属于 $\mathfrak{I}$。

有限次重复给出：\emph{若 $a$ 不被任何例外素数整除，则从 $a \cdot g(x)$ 属于 $\mathfrak{I}$ 且 $g(x)$ 属于 $\mathfrak{Z}$ 总推出 $g(x)$ 属于 $\mathfrak{I}$，推论由此得证。}

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,3. 定理的证明.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} \emph{引理}：\emph{给出 $\mathfrak{I}$ 与 $\mathfrak{o}$ 之间同态的素理想 $\mathfrak{a}$}（§\,2, 3.）\emph{是绝对素理想。}

令 $\mathfrak{o}^*$ 表示 $u_1,\ldots,u_r$ 中、以任意代数数（也允许分数代数数）为系数的多项式领域，令 $\mathfrak{a}^*$ 表示在 $\mathfrak{o}^*$ 中由 $\mathfrak{a}$ 生成的理想；也就是说，$\mathfrak{a}^*$ 由所有线性组合 $a_1 G_1(u) + \cdots + a_s G_s(u)$ 组成，其中 $a_i$ 为任意代数数，而 $G_i(u)$ 是 $\mathfrak{a}$ 中的多项式。要\emph{证明}的是 $\mathfrak{a}^*$ 是\emph{素理想}。只要证明 $\mathfrak{a}^*$ 给出了从 $\mathfrak{o}^*$ 到 $\mathfrak{I}^*$ 的同态，就完成了证明；这里 $\mathfrak{I}^*$ \NFolio{35}{69}是由 $f_i(x)$ 的所有以任意代数数为系数的多项式组成的整环。换言之，要证明：若 $H(f_i(x))$ 消失，则 $H(u)$ 属于 $\mathfrak{a}^*$（$H(u)$ 取自 $\mathfrak{o}^*$）。

令 $\omega_1,\ldots,\omega_s$ 表示由 $H(u)$ 的有限多个系数生成的有限数域的一组线性无关基。于是有 \[
a \cdot H(u) = \omega_1 H_1(u) + \cdots + \omega_s H_s(u),
\] 其中 $H_1(u),\ldots,H_s(u)$ 属于 $\mathfrak{o}$，而 $a \neq 0$ 是一个有理整数。由 $H(f) = 0$ 可得 $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$ 从而得到 $H_1(f) = 0,\ldots, H_s(f) = 0$。所以 $H_1(u),\ldots,H_s(u)$ 都属于 $\mathfrak{a}$，因而 $H(u)$ 属于 $\mathfrak{a}^*$。

\textbf{2.} 现在可以把定理的\emph{证明}写成如下形式：

\emph{若 $p$ 选得满足}
\begin{itemize}
\item[I.] $\mathfrak{I}_p$ \emph{有定义}，
\item[II.] $\mathfrak{a}_p$ \emph{保持为素理想}（\emph{而且是绝对素理想}），
\item[III.] \emph{$\mathfrak{I}_p$ 的超越次数相对于 $\mathfrak{I}$ 的超越次数没有降低}，
\end{itemize}
\emph{则从 $\mathfrak{o}_p$ 到 $\mathfrak{I}_p$ 的同态由 $\mathfrak{a}_p$ 给出。除至多有限多个例外素数外，所有素数都满足这些条件。}

\smallskip 关于条件 I、II、III 的例外素数只有\emph{有限多个}，这一点由前文立即推出。I 是清楚的：例外素数只是整除 $f_i(x)$ 的分母的有限多个素数。II 由引理推出：$\mathfrak{a}$ 是绝对素理想，所以除至多有限多个素数外，它模所有素数都保持这个性质（参见注\srcfnmark{6)}）。III 最后已在 §\,1, 2. 的推论中证明，因为按照 §\,2, 2.，$f_1(x),\ldots,f_t(x)$ 的函数矩阵恰好具有秩 $t$。

现在选取一个不同于这些例外素数的 $p$。从 $\mathfrak{o}_p$ 到 $\mathfrak{I}_p$ 的同态由一个理想 $\mathfrak{c}_p$ 给出。它是素理想，因为 $\mathfrak{I}_p$ 也是无零因子环；它的超越次数由 $\mathfrak{I}_p$ 的超越次数给出，因而至少等于 $t$。这是因为 $\mathfrak{I}_p$ 同构于 $\mathfrak{o}_p/\mathfrak{c}_p$，所以 $\mathfrak{c}_p$ 的剩余类域同构于 $\mathfrak{I}_p$ 的分式域。

又因为 $\mathfrak{a}_p$ 也是素理想，并且是 $\mathfrak{c}_p$ 的倍数（下理想），所以 $\mathfrak{a}_p$ 与 $\mathfrak{c}_p$ 当且仅当它们的超越次数相同时相等\srcfn{10)}{参见例如 B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), 第 183--208 页, §\,3。}。作为 $\mathfrak{c}_p$ 的倍数，$\mathfrak{a}_p$ 的超越次数也至少等于 $t$；并且 $u_1,\ldots,u_t$ 的模 $\mathfrak{a}_p$ 类组成一个不可约系统。现在只需证明这个超越次数恰好等于 $t$，于是全部证明就完成了。

这里，在幂级数或其商的情形中，要用到关于 $\mathfrak{I}$ 的分式域 $\mathfrak{Q}$ 的结构的\emph{附加前提}（§\,2, 2.）。按该前提，素理想 $\mathfrak{a}$ 在每种情形中都有超越次数 $t$；并且编号已经选得使 $u_1,\ldots,u_t$ 的模 $\mathfrak{a}$ 类组成一个不可约系统，而 $u_{t+1},\ldots,u_r$ 的类代数依赖于它们。因此，有整系数且本原的多项式 \[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\] 包含在 $\mathfrak{a}$ 中；它们所变成的多项式（因本原性而非零） \[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\] 属于 $\mathfrak{a}_p$。不过，这里每个 $G^*_\lambda$ \NFolio{35}{70}中都必须确实出现相应的 $u_{t+\lambda}$；否则，$u_1,\ldots,u_t$ 的模 $\mathfrak{a}_p$ 类之间就会存在代数依赖关系，这与 $p$ 的选择相矛盾。于是\emph{已经证明} $\mathfrak{a}_p$ \emph{的超越次数为 $t$}；因此它与 $\mathfrak{c}_p$ 相同，并\emph{给出该同态}。一切由此得证。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,4. 推广到代数整数系数.}\end{center}\nopagebreak[4]

\smallskip

如引言末尾已经指出，如果不用有理整数，而以一个（有限）代数数域 $\mathbf{K}$ 的整数为基础，并且不用素数 $p$，而用这个数域的素理想 $\mathfrak{p}$ 为基础，那么全部考虑经过很小修改仍然成立。其中 §\,1 完全保持不变，导向 §\,2 中定理表述的那些考虑也保持不变；只是在证明（§\,3, 2.）以及 §\,2, 3. 的推论中需要作若干补充。

\textbf{1.} 在 §\,3, 2. 中，还要把有限多个素理想加入例外素理想之列：这些素理想整除多项式 $G_1(u),\ldots,G_{r-t}(u)$（见 §\,3, 2., (1)），因为现在不能再预先假定这些多项式是本原的。这样就保证了多项式 $G^*_1(u),\ldots,G^*_{r-t}(u)$（见 §\,3, 2., (2)）不消失；这相当于对条件 III 的一个加强。条件 II 保持不变，因为关于绝对不可约性的定理没有改变；当然条件 I 也保持不变。

\textbf{2.} 表示\emph{最终结果}的 §\,2, 3. 的\emph{推论}，应依照那里最后的表述写成如下形式：

\emph{若 $\mathbf{K}$ 中的整数 $\alpha$ 不被有限多个例外素理想中的任何一个整除，则只要 $\alpha \cdot g(x)$ 属于 $\mathfrak{I}$ 且 $g(x)$ 属于 $\mathfrak{Z}$，就必有 $g(x)$ 属于 $\mathfrak{I}$。若在 $\mathbf{K}$ 中选取整数 $\lambda_1,\ldots,\lambda_s$，使它们各被一个例外素理想整除，但不被该素理想的平方整除，也不被其余例外素理想整除，那么用这些 $\lambda$ 的幂乘积作为分母 $\alpha$ 就足够了。}

\smallskip
设 $(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$ 为 $\alpha$ 的素理想分解，并设 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 与例外素理想\emph{不同}；于是对于每一个 $\mathfrak{p}_i$，$\mathfrak{I}_p$ 同构于 $\mathfrak{o}_p/\mathfrak{a}_p$。从 $\mathbf{K}$ 的全体整数环过渡到由 $(\alpha)$ 定义的分式环 $\mathfrak{R}$，为此将所有与 $(\alpha)$ 互素的整数，也就是不被素理想 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 中任何一个整除的整数，都加入分母，并且只加入这些整数。在 $\mathfrak{R}$ 中，素理想 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 仍是素理想，但都成为主理想；其余素理想全都变为单位理想；$(\alpha)$ 的分解保持不变\srcfn{11)}{参见例如 H. Grell, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), 第 524--558 页, §\,2, 1。}。因此，过渡到以 $\mathfrak{R}$ 为系数领域时，推论及其证明仍完全保持 §\,2, 3. 中的形式。这就是说：若 $\alpha \cdot g(x)$ 属于 $\mathfrak{I}$，就有 $g(x) = F(f_i(x))$，其中多项式 $F(u)$ 的系数取自 $\mathfrak{R}$。若 $\delta$ 是这些系数的一个公分母（因而 $\delta$ 与 $\alpha$ 互素），那么也可以这样表述：若 $\alpha \cdot g(x)$ 属于 $\mathfrak{I}$，则 $\delta \cdot g(x)$ 属于 $\mathfrak{I}$，其中 $\delta$ 与 $\alpha$ 互素。于是 $(\delta, \alpha)$ 等于单位理想，从而得到：若 $\alpha \cdot g(x)$ 属于 $\mathfrak{I}$，则 $g(x)$ 属于 $\mathfrak{I}$。这就证明了上述最终推论的第一个断言。

\NFolio{35}{71}为证明第二个断言，令 $\mathfrak{R}^*$ 为 $\mathbf{K}$ 中由有限多个例外素理想定义的分式环，并令 $\lambda_1,\ldots,\lambda_s$ 为这些素理想在 $\mathfrak{R}^*$ 中的基元素，这些基元素可以取为整数。在 $\mathfrak{R}^*$ 中，$\alpha$ 除去 $\mathfrak{R}^*$ 中的一个单位因子后，就是这些 $\lambda$ 的一个幂乘积。回到整数，就得到 $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}$ 其中 $\gamma$ 与 $\beta$ 都不被任何例外素理想整除。因此，若 $\alpha \cdot g(x)$ 属于 $\mathfrak{I}$，则 $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ 以及（由此按推论的第一个断言） $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ 都属于 $\mathfrak{I}$。

\SummaryStart\leavevmode\NFolio{35}{72}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup

\begin{center}
{\Large\bfseries 论整系数函数的极大领域。}\par
\vspace{0.7em}
{\bfseries Emmy Noether} (Göttingen).\par
\vspace{0.5em}
\emph{（摘要。）}
\end{center}

每一个没有“零因子”的环（整环） $\mathfrak{I}$ 都确定同一类型的某个极大领域 $\mathfrak{M}(\mathfrak{I})$，它由所有这样的函数 $g(x)$ 组成：至少存在一个 $a\ne0$，使得 $a\cdot g(x)$ 包含在 $\mathfrak{I}$ 中。

本文研究这个极大领域 $\mathfrak{M}(\mathfrak{I})$ 的“分母” $a$ 的问题，并且假定领域 $\mathfrak{I}$ 是有限的。本文证明，这些 $a$ 总可以选得使它们的因子中（就全体而言）只出现有限多个素数。同时，在 $g(x)$ 为幂级数或这些级数的商的情形中，假定确定领域 $\mathfrak{I}$ 的函数 $f_1(x),\ldots,f_r(x)$ 彼此之间只能由代数关系联系起来。

证明的基础是把这个问题归结为一般理想论中的某些问题。这种归结是这样实现的：把因子 $p$ 在分母 $a$ 中的出现看作函数 $f_i$ 之间的一个模 $p$ 关系。

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{理想的微分与共轭差积}\NFolio{36}{17}

\section*{36. 理想的微分与共轭差积}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930)，第 17 页}
\end{center}

2. E. Noether（哥廷根）：\emph{理想的微分与共轭差积}

\protect\Example{9}本文说明，代数数域的共轭差积如何可被理解为一个定义\emph{理想}的\emph{微分商}。这种定义与通常定义相一致，是由一些本身也很有意义的结构定理推出的；这些定理在类似意义下表示 Lagrange 插值公式的推广。

详细论述将发表于 Math. Ann.

\clearpage\pagestyle{guide}
\clearpage\Drop{\Here-glossary}{1}{德中术语对照表}
\Banner{中文}{德中术语对照表}
\noindent{\small 每一条给出德文术语、本译文所用的词，以及两种文本中一个例子的页码。最后一栏指向一部使用该词的中文著作。横线表示我们没有找到印刷来源，这时译名是我们的建议。所列词形依照所引之处。\par}\medskip
\GloHead{德文}{中文}{DE}{ZH}{著作与页码}
\GloRow{1}{absolut irreduzibel}{绝对不可约}{---}
\GloRow{2}{absolut vollständiges System}{绝对完备系统}{---}
\GloRow{3}{algebraisch unabhängigen}{代数无关}{\GloRef{zh-lww1}{李文威 卷一}, 第~442~页 (PDF)}
\GloRow{4}{algebraischen Funktionen}{代数函数}{---}
\GloRow{5}{binärer Formen}{二元型}{---}
\GloRow{6}{Charakteristik}{特征}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~页 (PDF)}
\GloRow{7}{charakteristischen Funktion}{特征函数}{---}
\GloRow{8}{Darstellungstheorie}{表示论}{---}
\GloRow{9}{Differente}{共轭差积}{---}
\GloRow{10}{Differentialausdrücke}{微分表达式}{---}
\GloRow{11}{Differentialinvarianten}{微分不变量}{---}
\GloRow{12}{Diskriminante}{判别式}{\GloRef{zh-disc}{戚天成}, 第~1~页 (PDF)}
\GloRow{13}{Divergenzrelationen}{散度关系}{---}
\GloRow{14}{Doppelkettensatz}{双链条件}{---}
\GloRow{15}{Einheitselement}{单位元}{---}
\GloRow{16}{Einheitsideal}{单位理想}{---}
\GloRow{17}{Elementarteiler}{初等因子}{\GloRef{zh-lww1}{李文威 卷一}, 第~334~页 (PDF)}
\GloRow{18}{Eliminationstheorie}{消去理论}{---}
\GloRow{19}{Endlichkeitssatz}{有限性定理}{---}
\GloRow{20}{Entwicklung nach Polaren}{按极式展开}{---}
\GloRow{21}{Erhaltungssätze}{守恒律}{---}
\GloRow{22}{Erzeugendensystem}{生成元系}{---}
\GloRow{23}{Faltungsprozeß}{缩并过程}{---}
\GloRow{24}{Form}{型}{---}
\GloRow{25}{Formale Variationsrechnung}{形式变分法}{---}
\GloRow{26}{Formenreihe}{型列}{---}
\GloRow{27}{Formensystem}{型系统}{---}
\GloRow{28}{Funktionenkörpers}{函数域}{---}
\GloRow{29}{Galoisschen Resolvente}{Galois 预解式}{---}
\GloRow{30}{ganz abgeschlossen}{整闭}{\GloRef{zh-lww1}{李文威 卷一}, 第~274~页 (PDF)}
\GloRow{31}{ganz in bezug auf}{关于\ldots{}为整}{---}
\GloRow{32}{ganze rationale Darstellung}{整有理表示}{---}
\GloRow{33}{ganze rationale Funktionen}{整有理函数}{---}
\GloRow{34}{ganzen algebraischen Zahlen}{代数整数}{\GloRef{zh-lww1}{李文威 卷一}, 第~366~页 (PDF)}
\GloRow{35}{ganzen rationalen (absoluten) Invariante}{整有理(绝对)不变量}{---}
\GloRow{36}{Grad}{次数}{---}
\GloRow{37}{Gruppen mit Operatoren}{带算子的群}{---}
\GloRow{38}{Gruppencharaktere}{群特征标}{---}
\GloRow{39}{Gruppenrings}{群环}{\GloRef{zh-lww1}{李文威 卷一}, 第~301~页 (PDF)}
\GloRow{40}{größten gemeinsamen Teiler}{最大公因子}{\GloRef{zh-lww1}{李文威 卷一}, 第~220~页 (PDF)}
\GloRow{41}{Hauptideal}{主理想}{\GloRef{zh-lww1}{李文威 卷一}, 第~216~页 (PDF)}
\GloRow{42}{Hauptordnung}{主阶}{---}
\GloRow{43}{Hilbertschen Irreduzibilitätssatz}{Hilbert 不可约性定理}{---}
\GloRow{44}{hyperkomplexen Systemen}{超复系}{---}
\GloRow{45}{Idealbasis}{理想基}{---}
\GloRow{46}{infinitesimale Transformation}{无穷小变换}{---}
\GloRow{47}{Integritätsbasis}{整性基}{---}
\GloRow{48}{endliche Integritätsbasis}{有限整性基}{---}
\GloRow{49}{Integritätsbereich}{整环}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~页 (PDF)}
\GloRow{50}{endliche Integritätsbereiche}{有限整环}{---}
\GloRow{51}{Invarianten}{不变量}{---}
\GloRow{52}{Invariantenkörper}{不变量域}{---}
\GloRow{53}{irreduzible}{不可约}{\GloRef{zh-lww1}{李文威 卷一}, 第~266~页 (PDF)}
\GloRow{54}{irreduzibles Ideal}{不可约理想}{\GloRef{zh-ca3}{孙 第三部分}, 第~15~页 (PDF)}
\GloRow{55}{isomorphe Abbildung}{同构映射}{---}
\GloRow{56}{kleinste gemeinsame Vielfache}{最小公倍数}{\GloRef{zh-lww1}{李文威 卷一}, 第~497~页 (PDF)}
\GloRow{57}{Kompositionsreihe}{合成列}{\GloRef{zh-lww1}{李文威 卷一}, 第~164~页 (PDF)}
\GloRow{58}{kontinuierliche Gruppe}{连续群}{---}
\GloRow{59}{kontragredient}{逆步}{\GloRef{zh-lww2}{李文威 卷二}, 第~341~页 (PDF)}
\GloRow{60}{Kontravarianten}{逆变式}{---}
\GloRow{61}{Kovarianten}{协变式}{---}
\GloRow{62}{Körper}{域}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~页 (PDF)}
\GloRow{63}{Körper}{域 (体)}{---}
\GloRow{64}{Lagrangeschen Ausdrücke}{Lagrange 表达式}{---}
\GloRow{65}{Modul}{模}{---}
\GloRow{66}{Modul}{模}{\GloRef{zh-lww1}{李文威 卷一}, 第~11~页 (PDF)}
\GloRow{67}{Modulbasis}{模基}{---}
\GloRow{68}{Norm}{范数}{\GloRef{zh-lww1}{李文威 卷一}, 第~395~页 (PDF)}
\GloRow{69}{Nullideal}{零理想}{\GloRef{zh-lww1}{李文威 卷一}, 第~256~页 (PDF)}
\GloRow{70}{Nullteiler}{零因子}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~页 (PDF)}
\GloRow{71}{Ordnung}{阶}{---}
\GloRow{72}{Ordnung}{阶}{---}
\GloRow{73}{Ordnung der Gruppe}{群的阶}{\GloRef{zh-lww1}{李文威 卷一}, 第~210~页 (PDF)}
\GloRow{74}{Polaren}{极式}{---}
\GloRow{75}{Polarisation}{极化}{---}
\GloRow{76}{Polynomideale}{多项式理想}{---}
\GloRow{77}{Primideale}{素理想}{\GloRef{zh-lww1}{李文威 卷一}, 第~221~页 (PDF)}
\GloRow{78}{Primäre Ideale}{准素理想}{\GloRef{zh-ca2}{孙 第二部分}, 第~1~页 (PDF)}
\GloRow{79}{primären Komponenten}{准素分量}{---}
\GloRow{80}{Primärideal}{准素理想}{\GloRef{zh-ca2}{孙 第二部分}, 第~1~页 (PDF)}
\GloRow{81}{Primärideale}{准素理想}{\GloRef{zh-ca2}{孙 第二部分}, 第~1~页 (PDF)}
\GloRow{82}{Quotientenkörper}{分式域}{\GloRef{zh-lww1}{李文威 卷一}, 第~261~页 (PDF)}
\GloRow{83}{Quotientenring}{分式环}{\GloRef{zh-lww1}{李文威 卷一}, 第~224~页 (PDF)}
\GloRow{84}{Rationalbasis}{有理基}{---}
\GloRow{85}{rationalen Funktionenkörpern}{有理函数域}{\GloRef{zh-lww1}{李文威 卷一}, 第~261~页 (PDF)}
\GloRow{86}{Reduzent}{化简子}{---}
\GloRow{87}{reduzible Formenreihe}{可化简型列}{---}
\GloRow{88}{relativ vollständiges System}{相对完备系统}{---}
\GloRow{89}{Restklassenkörper}{剩余类域}{\GloRef{zh-lww1}{李文威 卷一}, 第~578~页 (PDF)}
\GloRow{90}{Restklassenring}{剩余类环}{\GloRef{zh-lww1}{李文威 卷一}, 第~608~页 (PDF)}
\GloRow{91}{Resultanten}{结式}{\GloRef{zh-lww1}{李文威 卷一}, 第~367~页 (PDF)}
\GloRow{92}{Riemannschen Fläche}{Riemann 曲面}{---}
\GloRow{93}{Satz von der endlichen Kette}{有限链定理}{---}
\GloRow{94}{simultane System zweier quadratischen Formen}{两个二次型的联合系统}{---}
\GloRow{95}{Spur}{迹}{\GloRef{zh-lww1}{李文威 卷一}, 第~395~页 (PDF)}
\GloRow{96}{symbolischen Faltungsprozeß}{符号缩并过程}{---}
\GloRow{97}{symbolischen Methode}{符号方法}{---}
\GloRow{98}{symmetrischen Funktionen}{对称函数}{---}
\GloRow{99}{Teiler}{因子}{---}
\GloRow{100}{Teilerkette}{因子链}{---}
\GloRow{101}{Teilerkettensatz}{因子链条件}{---}
\GloRow{102}{ternären biquadratischen Form}{三元四次型}{---}
\GloRow{103}{Transzendenzgrad}{超越次数}{\GloRef{zh-lww1}{李文威 卷一}, 第~454~页 (PDF)}
\GloRow{104}{Überschiebung}{转积}{---}
\GloRow{105}{Unbestimmten}{不定元}{---}
\GloRow{106}{unzerlegbare}{不可分}{\GloRef{zh-lww1}{李文威 卷一}, 第~356~页 (PDF)}
\GloRow{107}{Variationsprobleme}{变分问题}{---}
\GloRow{108}{Variationsrechnung}{变分法}{---}
\GloRow{109}{Vielfachenkette}{倍数链}{---}
\GloRow{110}{vollkommenem}{完美}{---}
\GloRow{111}{Zahlkörpers}{数域}{---}
\GloRow{112}{Zwischenkörper}{中间域}{\GloRef{zh-lww1}{李文威 卷一}, 第~404~页 (PDF)}
\Subhead{对照表所引著作}
\GloWork{zh-ca3}{Apollonius Sun，《Introduction to Commutative Algebra》笔记，第三部分}{https://apolloniussun.github.io/102/CA3.pdf}
\GloWork{zh-ca2}{Apollonius Sun，《Introduction to Commutative Algebra》笔记，第二部分}{https://apolloniussun.github.io/102/CA2.pdf}
\GloWork{zh-disc}{戚天成，《代数数域的判别式》，复旦大学数学科学学院，2024}{https://tcqi.github.io/files/notes/discrimofanf.pdf}
\GloWork{zh-lww1}{李文威，《代数学方法》卷一：基础架构}{https://www.wwli.asia/downloads/books/Al-jabr-1.pdf}
\GloWork{zh-lww2}{李文威，《代数学方法》卷二：线性代数}{https://www.wwli.asia/downloads/books/Al-jabr-2.pdf}
\clearpage\Drop{\Here-symbols}{1}{各篇论文中的记号}
\Banner{中文}{各篇论文中的记号}
\noindent{\small 记号的意义以各篇论文的规定为准。点击页码可打开相应的段落。\par}
\GloSym{2}{23}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Ordnung}, \textit{Grad}}}{在关于 Maisano 的脚注中，\emph{阶}指关于系数的次数，\emph{次数}指关于变量的次数。其他作者对这两个名称的用法正好相反。}{论文}
\GloSym{2}{25}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f=a_x^4\)}}{符号的四次幂表示三元四次型。在符号表中，\(a,b,c\) 是符号演算的字母。括号 \((abc)\) 表示一个行列式。两张表按各型关于 \(x\) 和 \(u\) 的次数排列。}{论文}
\GloSym{6}{183}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Integritätsbasis}}}{在定义 VI 中，整性基是有限多个多项式，使得该领域的每个多项式都是它们的、系数在 \(\Omega\) 中的多项式。论文 15 中模的整系数基则起另一种作用。}{论文}
\GloSym{9}{103}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G\)}}{这里花体德文字母表示一个数的领域。开头的条件 I–IV 说明封闭性、用商来表示，以及该领域包含哪些有理数或代数数。}{论文}
\GloSym{13}{237}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\psi_i,\ \delta u_i,\ \mathrm{Div}\,A\)}}{\(\psi_i\) 是 Lagrange 表达式，\(\delta u_i\) 是变分。散度是 \(\partial A_i/\partial x_i\) 对各自变量求和。在 (3) 中（\F{13}{238}），它带正号出现在含 \(\delta f\) 的一边。}{论文}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f\equiv0(\mathfrak M),\quad\mathfrak N\equiv0(\mathfrak M)\)}}{第一个同余式说明 \(f\) 属于理想 \(\mathfrak M\)。在第二个同余式中，\(\mathfrak M\) 整除 \(\mathfrak N\)；按今天的包含记号，即 \(\mathfrak N\subseteq\mathfrak M\)。两者的次序不能颠倒。}{论文}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak D=(\mathfrak A,\mathfrak B)\)}}{按同样的整除约定，最大公因子由所有的和 \(a+b\) 组成，其中 \(a\in\mathfrak A\)，\(b\in\mathfrak B\)。这就是今天通常记作 \(\mathfrak A+\mathfrak B\) 的理想。}{论文}
\GloSym{30}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak R,\ e\)}}{固定的子环 \(\mathfrak R\) 含有单位元 \(e\)。在 §\,1 中，模、阶和整依赖都是对这个环而言的。这里的\emph{阶}取数论中的意义。}{论文}
\GloSym{31}{92}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\gamma\alpha_i=\sum_j c_{ji}\alpha_j\)}}{\(C\) 的第 \(i\) 列给出与第 \(i\) 个基元素之积的系数。Noether 把基排成一行。用 \(P\) 作基变换得到 \(P^{-1}CP\)，见\F{31}{93}。}{论文}
\GloSym{33}{71}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G,\ P,\ a\mapsto A\)}}{这里 \(\mathfrak G\) 表示一个群，\(P\) 表示系数域。表示把 \(ab\) 映为 \(AB\)。在\F{33}{72}，这里读作 \(\mathfrak H\) 的字母表示一个带算子的群。}{论文}
\GloSym{35}{65}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak I,\ \mathfrak M(\mathfrak I)\)}}{如果对某个非零整数 \(a\)，\(a\cdot g(x)\) 属于 \(\mathfrak I\)，则函数 \(g(x)\) 属于极大领域。问题就在于这些分母。同论文 6（\F{6}{183}）一样，用于整环的\emph{有限}一词，意思是由有限多个函数生成；元素本身可以有无穷多个。}{论文}
\Subhead{“基”一词的三种用法}
\noindent{\small \Gl{84}{有理基}允许用有理表达式。\Gl{47}{整性基}允许用多项式表达式。对于\Gl{67}{模基}，表达式是线性的，系数取自所指明的环。每篇论文都说明系数领域以及对生成元的要求。\par}

\clearpage\endgroup
\begingroup\EnterLanguage{zt}
\pagestyle{empty}\bookmark[dest=\Pre zt-list,level=0]{繁體中文}
\Drop{zt-list}{1}{目錄}
\Banner{由人工智慧翻譯}{目錄 1--11}
\LHead
\LRow{1}{1907}{關於三元四次型的型系統的構造}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{2}{1908}{關於三元四次型的型系統的構造}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{3}{1910}{關於 \(n\) 個變量的型的不變量理論}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{4}{1911}{關於 \(n\) 個變量的型的不變量理論}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{5}{1913}{有理函數域}{Rationale Funktionenkörper}
\LRow{6}{1915}{有理函數的域與系統}{Körper und Systeme rationaler Funktionen}
\LRow{7}{1916}{有限群的不變量的有限性定理}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}
\LRow{8}{1916}{關於任意多個基本型的系統的不變量的整有理表示}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}
\LRow{9}{1916}{由整超越數構成的最一般的領域}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}
\LRow{10}{1916}{同構映射的函數方程}{Die Funktionalgleichungen der isomorphen Abbildung}
\LRow{11}{1918}{具有給定群的方程}{Gleichungen mit vorgeschriebener Gruppe}
\clearpage
\Banner{由人工智慧翻譯}{目錄 12--23}
\LHead
\LRow{12}{1918}{任意微分表達式的不變量}{Invarianten beliebiger Differentialausdrücke}
\LRow{13}{1918}{不變變分問題}{Invariante Variationsprobleme}
\LRow{14}{1919}{單變量代數函數的算術理論及其與其他理論和數域理論的關係}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}
\LRow{15}{1919}{二元型的整係數不變量系統的有限性}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}
\LRow{16}{1920}{關於型的理論中的級數展開}{Zur Reihenentwicklung in der Formentheorie}
\LRow{18}{1921}{關於在戰爭中陣亡的 K. Hentzelt 的一篇消去理論論文}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}
\LRow{19}{1921}{環領域中的理想論}{Idealtheorie in Ringbereichen}
\LRow{20}{1922}{絕對不可約性的一個代數判據}{Ein algebraisches Kriterium für absolute Irreduzibilität}
\LRow{21}{1922}{形式變分法與微分不變量}{Formale Variationsrechnung und Differentialinvarianten}
\LRow{22}{1923}{關於多項式理想與結式的理論}{Bearbeitung von K. Hentzelt \(\dagger\): Zur Theorie der Polynomideale und Resultanten}
\LRow{23}{1923}{代數不變量與微分不變量}{Algebraische und Differentialinvarianten}
\clearpage
\Banner{由人工智慧翻譯}{目錄 24--36}
\LHead
\LRow{24}{1923}{消去理論與一般理想論}{Eliminationstheorie und allgemeine Idealtheorie}
\LRow{25}{1924}{消去理論與理想論}{Eliminationstheorie und Idealtheorie}
\LRow{26}{1924}{代數數域中理想論的抽象構造}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}
\LRow{27}{1925}{理想論中的 Hilbert 數}{Hilbertsche Anzahlen in der Idealtheorie}
\LRow{28}{1925}{群特徵標與理想論}{Gruppencharaktere und Idealtheorie}
\LRow{29}{1926}{特徵為 \(p\) 的有限線性群的不變量的有限性定理}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik \(p\)}
\LRow{30}{1927}{代數數域與代數函數域中理想論的抽象構造}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}
\LRow{31}{1927}{代數數域或代數函數域的階的判別式定理}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}
\LRow{33}{1930}{算術觀點下的超復量與表示論}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}
\LRow{35}{1929}{關於由整係數函數構成的極大領域}{Über Maximalbereiche aus ganzzahligen Funktionen}
\LRow{36}{1930}{理想的微分與共軛差積}{Idealdifferentiation und Differente}
\clearpage

\pagestyle{reading}
\setcounter{footnote}{0}\ReaderLanguage{zt}
\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\providecommand{\srcdisplay}[2]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2$}\par\smallskip}
\providecommand{\srcdisplaytwo}[3]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2\qquad #3$}\par\smallskip}
\providecommand{\srcdisplayblock}[2]{\par\smallskip\noindent
  \begin{minipage}[c]{3.2em}\raggedright #1\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.2em\relax}\centering
    \(\displaystyle\begin{aligned}#2\end{aligned}\)\end{minipage}\par\smallskip}
\makeatother
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\makeatletter
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\rcdots}{\,\cdots\,}
\providecommand{\srcfn}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnote{#2}\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfnmark}[1]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotemark\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfntext}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotetext{#2}\endgroup}
\makeatother
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\srcnumdisplay}[3][3.4em]{\par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}\begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\srcspaced}[1]{\leavevmode{\lsstyle\hyphenchar\font=-1 #1}}\providecommand{\srcspacedit}[1]{\leavevmode{\itshape\lsstyle\hyphenchar\font=-1 #1}}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mRprime}{\mathfrak{R}'}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\texorpdfstring}[2]{#1}

\PaperStart{1}{1907}{關於三元四次型的型系統的構造}\NFolio{1}{176}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\begin{center}
{\Large\bfseries 1. 關於三元四次型的型系統的構造}\par
\vspace{1.2em}
埃米·諾特\par
\vspace{0.8em}
（作者博士論文的摘錄。）\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907)，第 176--179 頁
\end{center}

關於三元四次型的型系統，Gordan、Maisano 和 Pascal 的若干工作\srcfn{1)}{P. Gordan, 「Über das volle Formensystem der ternären biquadratischen Form」 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen, 第 XVII 卷, 第 217--233 頁, 1880); G. Maisano, 1. 「Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado」 (Giorn. di Battaglini XIX). 2. 「Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria」 (Rend. Circ. Mat. di Palermo I, 1887); E. Pascal, 「Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori」 (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli, 1905).} 已有所論述。Gordan 在與他為二元領域中的型系統所給出的原則相類似的原則基礎上，對特殊自同構型 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ 建立了由 54 個構成式組成的完全型系統。

在 Maisano \protect\Example{24}的工作中，對於一般四次型，直到第五階\srcfn{2)}{這裡「階」應理解為相對於係數的維數，而「次數」應理解為相對於變量的維數。}（含第五階）的型都已列出，並且還列出了若干較高階的不變量、協變式和逆變式；所用方法是 Gordan 在 Math. Annalen 第 I 卷中處理三元三次型時採用的方法。Pascal \NFolio{1}{177}利用 Maisano 的結果，主要研究四次型分解為因子的問題\srcfn{1)}{在第二篇短札中，Maisano 試圖證明三個 6 階且 6 次的協變式之間存在線性依賴。與這個尚不完全的證明相反，Pascal 認為他已經證明了這三個 6 階協變式的線性無關性，也證明了三個 9 階不變量的線性無關性。然而，三個協變式之間以及三個不變量之間事實上各存在一條線性關係，這一點是在我的計算過程中顯現出來的；用 Pascal 的記號，顯式公式為 \[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta.
\] \[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}。

\emph{我的研究目標，是為一般三元四次型建立型系統；首先只給出主要基礎，並建立所謂的「相對完備系統」}\srcfn{2)}{關於這一名稱，參見 Gordan--Kerschensteiner, Vorlesungen über Invariantentheorie, 第 II 卷, 第 227 頁.}\emph{。}

三元型的系統構造的基本思想與二元領域中的思想相同。從第一個相對完備系統------即從二元情形繼承而來的型所構成的系統------出發，按照某一確定規律，過渡到模越來越高的系統，直到某一個模的系統------以該模作為基型------成為有限並且已知，或者直到某個模可以化歸為以不變量為因子的型。通過把相對完備系統同該模的系統作轉積，在第一種情形中得到絕對完備系統，而在第二種情形中，相對完備系統與絕對完備系統相同。由於 Hilbert 一般性地證明了型系統的有限性，這一過程必然會終止。

在我們的情形中，第一個相對完備系統的模 $(abc)$ 可以歸結為下列兩個模 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{與}\quad \nu=(abu)^4;
\] 由此很容易得到模 $\nu$ 的相對完備系統。現在我們選取以下型作為模的序列：\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\] \[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots
\] 並且把在模 $s$ 的相對完備系統的構造中出現的兩個二次型 $u_\varrho^2$ 和 $t_x^2$ 作為進一步的模加入。隨後可以證明，跟在 $s$ 後面的模 $(ss'u)^4$ 可化歸為模 $(\varrho,t)$。但兩個二次型的聯合系統是有限且已知的，所以這樣就達到了上面所說的終點。模 $(\varrho,t)$ 的相對完備系統給出 331 個構成式。---

我還要補充說明所用方法的若干細節。

生成型的基本過程，即\emph{縮並過程}，在三元領域中可以如下定義：

若在一個符號乘積 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\] 中對因子對作如下替換：\[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{或}\ s_xu_\tau & t_xu_\tau\ \text{或}\ t_xu_\sigma\\[0.45em]
\text{分別代之以} & (stu) & (\sigma\tau x) & s_\sigma\ \text{或}\ s_\tau & t_\tau\ \text{或}\ t_\sigma\\[0.45em]
\text{縮並} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\] 則由此產生的型就是從原來的型經縮並而得到的\srcfn{1)}{Gordan, Math. Annalen, 第 XVII 卷, 第 219 頁.}。

這裡還總可以令 $s_\sigma=0;\ t_\tau=0$。關於各個縮並之間的關係，有如下定理：

\emph{縮並 I 和 II 是基本縮並；縮並 III 和 IV 可以由它們組合而成，且與組合的次序無關。換言之：要形成由一個給定表達式經縮並所產生的全部型，只需施行縮並 I 和 II}\srcfn{2)}{當 $n$ 與 $\mu$，或相應地 $m$ 與 $\nu$ 同時為零時，該定理有一個例外；此時「型列」化為對角項。}。

所謂「型列」，是指一個初始型以及所有由它通過對自身縮並而產生的型。由上面的定理，一個型列 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ 可以排列成一個矩形圖式。在前進時，可以得到：
\begin{enumerate}
\item \NFolio{1}{179}向右移一列，得到所有由相鄰的型經縮並 I 產生的型；
\item 向下移一行，得到所有由上方的型經縮並 II 產生的型；因而得到所有由縮併產生的型。
\end{enumerate}

在這些前提下，關於化簡子的定理可以用最一般的形式，並在定義
\begin{center}
「化簡子是一個可化簡型列」
\end{center}
之下，表述如下：

\begin{center}
\emph{若一個型列的初始型之所以可化簡，是因為它的某一項由與一個化簡子的縮並而來，並且該型列的終型也是由這一同一項經縮並而產生的，則整個型列可化簡。}
\end{center}

還應提到以下進一步的化簡方法：
\begin{enumerate}
\item 所謂「雙重化簡」，即以兩種方式化簡同一個型，以獲得較高型之間的關係；
\item 「同可分解型作縮並」，它部分地具有藉助化簡子進行化簡的特徵，部分地具有「雙重化簡」的特徵。
\end{enumerate}

\PaperStart{2}{1908}{關於三元四次型的型系統的構造}\NFolio{2}{23}
\setcounter{footnote}{0}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}
\providecommand{\qtext}[1]{\glqq #1\grqq{}}
\begin{center}
{\Large\bfseries 2. 關於三元四次型的型系統的構造\srcfn{*)}{引言和第一章的一小段摘錄曾刊於「Sitzungsber. der phys.-med. Sozietät Erlangen 1907」，第 176 至 179 頁。}}\par
\vspace{0.8em}
\emph{埃米·諾特}小姐（埃爾朗根）\par
\vspace{1.2em}
Journal f. d. reine u. angew. Math. 134 (1908)，第 23--90 頁及兩張表
\end{center}

\vspace{3em}

\begin{center}
\textbf{引言。}
\end{center}

\emph{Gordan}、\emph{Maisano} \protect\Example{102}和 \emph{Pascal} 的著作均研究了三元四次型的型系統\srcfn{**)}{\emph{P. Gordan}, Über das volle Formensystem der ternären biquadratischen Form \[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\] （Math. Annalen，第 XVII 卷（1880），第 217--233 頁）。\emph{G. Maisano}，1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}。（Giorn. di Battaglini XIX。） 2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}。（Rend. Circ. Mat. di Palermo I, 1887。） \emph{E. Pascal}，\emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}。（Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905。）}。\emph{Gordan}先生以他為二元領域的型系統所提出的類似原則為基礎，為特殊的自同構型 \protect\Example{27}\(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\) 建立了由 54 個構成式組成的完全型系統。

\emph{Maisano}先生依照\emph{Gordan}先生在 Math. Annalen 第 I 卷中用於三元三次型的方法，列出了一般四次型直至幷包括第 \protect\Example{71}5 \protect\Example{60}\protect\Example{61}\protect\Example{51}階\srcfn{***)}{\protect\Example{36}下文所謂「階」是指關於係數的次數，所謂「次數」則指關於變量的次數。} 的各型，以及若干較高階的不變量、協變式和逆變式。\emph{Pascal}先生利用\emph{Maisano}的結果，主要研究四次型分解為因子的問題\srcfn{*)}{在第二篇短札中，\emph{Maisano}先生試圖證明三個 6 階、6 次協變式之間存在線性相關。與這一尚不完備的證明相反，\emph{Pascal}先生認為自己已經證明這三個 6 階協變式線性無關，也證明三個 9 階不變量線性無關。然而，這三個協變式之間以及三個不變量之間事實上分別存在一條線性關係；本文公式 (13)、§\,11 以及公式 (22)、§\,17 注中明確給出了這些關係。據\emph{Pascal}先生來函說明，這一矛盾源於他論文第 46 頁逆變式 $p$（本文記作 $\varrho$）的表達式中有一個數值錯誤。}。

\protect\Example{88}\emph{以下研究的目標是建立一般三元四次型的型系統；本文只給出主要基礎，並建立一個所謂的「相對完備系統」}\srcfn{**)}{術語參見 §\,3a。}\emph{。}

\NFolio{2}{24}本文與\emph{Gordan}的工作緊密相承；不過，他在那裡僅以十分概括的方式給出的原則，尚須逐項具體展開。藉助一個關於各縮並之間聯繫的定理，並引入「型列」（§\,1），我們對化簡定理作出嚴格表述並加以補全（§\,3）；而特殊級數展開的遞歸構造（§\,2）則提供了實際實施化簡的計算手段。

\protect\Example{2}\protect\Example{104}\protect\Example{65}三元型系統構造的基本思想與二元領域中的相同。從第一個相對完備系統------即從二元情形承襲而來的各型所成的系統------出發，按照確定的規律得到模越來越高的系統，直至某個模的系統------把該模當作基型------成為有限且已知的系統，或者直至某個模可以化簡為以不變量為因子的型。在第一種情形中，將這個相對完備系統與該模的系統作轉積，便得到絕對完備系統；在第二種情形中，相對完備系統與絕對完備系統相同。由於\emph{Hilbert}先生已經一般地證明了型系統的有限性，這一過程必然終止。

在我們的情形中，第一個相對完備系統（§\,4）的模 $(abc)$ 被化歸為模 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{與}\quad \nu=(abu)^4
\] （§\,5），繼而求得模 $\nu$ \NFolio{2}{25}下的相對完備系統（§\,6）。對於一般四次型，這些結果已經見於\emph{Gordan}的工作；不過，我們的推導方式更容易推廣到次數更高的型。

現在我們選取下列各型作為模的序列（§\,7）：\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

在構造模 $s$ 下的相對完備系統時，把系統中出現的兩個二次型 $u_\varrho^2$ 和 $t_x^2$ 添作模（§\,9 和 10），因而構造模 $(s,\varrho,t)$ 下的相對完備系統；隨後證明（§\,17），模 $(ss'u)^4$ 可以化簡為模 $\varrho$ 和 $t$。由此，再高一級的系統轉化為模 $(\varrho,t)$ \protect\Example{94}下的相對完備系統。可是，兩個二次型的聯合系統是有限且已知的，在一般情形下由 20 個構成式組成\srcfn{*)}{參見 \emph{Clebsch--Lindemann}，Vorlesungen über Geometrie（第 I 卷，第 288 頁及以下）：兩個同步型的系統。\emph{Gordan}，Über Büschel von Kegelschnitten（Math. Ann. 第 XIX 卷，第 530 頁）：兩個逆步型的系統。}，所以隨著模 $(\varrho,t)$ 下相對完備系統的建立，便達到了上述終點。為構造絕對完備系統而將此係統與 $(\varrho,t)$ 的系統作轉積，則留待以後完成。

模 $(\varrho,t)$ 下的相對完備系統共得到 331 個構成式；附表按它們關於變量 $x$ 和 $u$ 的次數排列。

最後再列出所引入的符號：\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第一章。 \quad 關於三元型的一般定理。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 1.}\quad \emph{縮並過程。型列。}
\end{center}\nopagebreak[4]

\protect\Example{23}生成型的基本過程是\emph{縮並過程}，在三元領域中可定義如下。給定一個符號乘積：\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\] \NFolio{2}{26}若將各因子對 \[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{或}\ s_xu_\tau
\qquad t_xu_\tau\ \text{或}\ t_xu_\sigma
\] 分別替換為 \[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{或}\ s_\tau
\qquad t_\tau\ \text{或}\ t_\sigma,
\] 即縮並 \[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\] 則所得各型便由原式經縮併產生\srcfn{*)}{\emph{Gordan}，Math. Annalen 第 XVII 卷，第 219 頁。}。

這裡，表達式 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ 既可以理解為兩個型 $S\cdot T$ 的實際乘積，也可以理解為一個具有若干符號列的單一型：\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\] 在第一種情形中，我們稱之為型 $S$ 與 $T$ 的縮並；在第二種情形中，則稱為「型 $\Lambda$ 的自縮並」。為簡便起見，下文總假設（後文考察的所有型事實上均如此） \srcnumdisplay{(a)}{\begin{gathered}
s_\sigma^\lambda=0,\\
t_\tau^\varkappa=0
\end{gathered}} 對於任意非零的 $\lambda$ 和 $\varkappa$ 都成立，並且與任意其他縮並相結合時也成立。這表示型 $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ 是所謂的「正規型」，即無論按變量 $x$ 和 $u$，還是按變量 $y$ 和 $v$ 施行 $\Omega$ 過程，它都消失。

因此，條件 (a) 並不構成限制，而總能達到\srcfn{*)}{參見 \emph{Gordan}，Math. Annalen 第 V 卷，第 104 頁。}。

\NFolio{2}{27}關於各個縮並之間的聯繫，有如下定理：

\emph{定理 I。縮並 I 和 II 是基本縮並；縮並 III 和 IV 可以由它們複合而成，且與複合的先後次序無關。換言之：要構造由一個給定表達式經縮並所產生的全部型，只須施行縮並 I 和 II。}

\textbf{證明：}由恆等式定理以及矩陣的乘積定理，並考慮 (a)，可得：\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\] \[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\] \[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\] 因此，複合縮並 I 和 II 即產生縮並 III 和 IV；無論將縮並 II 施於縮並 I 所得的因子 $(stu)u_\sigma u_\tau$，還是將縮並 I 施於縮並 II 所得的因子 $(\sigma\tau x)s_xt_x$，結論都相同。

\protect\Example{26}我們把一個初始型連同由它作自縮並所得的全部型定義為一個\emph{型列}\srcfn{**)}{參見 \emph{Clebsch}，Über eine Fundamentalaufgabe der Invariantentheorie（Abh. der Gött. Ges. d. Wiss.，第 XVII 卷）：§\,17 以及 §\,18 末尾。這裡的「型列」與該文所引入的「真正化簡的等價系統」不同，其區別在於按較高型排序的原則。}，並用初始型來表示該型列。這裡，任何含有更多自縮並的型都稱為「較高型」；而在地位相同的縮並 $s_\tau$ 與 $t_\sigma$ 之間，必須規定其中一個為較高者。由型列的構造律可得：

1) 型列中的每一個型都關於初始型的符號呈線性。

2) 對於各有兩列逆步符號的初始型，型列唯一確定；對於符號列更多的初始型，則須在由恆等式定理聯繫起來的各縮並中指定某些特殊縮並，才能使其唯一規範化。

由定理 I，型列 \NFolio{2}{28}$s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$（$m>n;\ \mu>\nu$）可按如下矩形圖式排列：
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{此處以及下文類似之處，標有\noethpIIrosette{} 的下部應接到圖式右上方同樣標記的位置。}

在這裡，若

1) 向右前進一列，便得到由相鄰各型經縮並 I 所產生的全部型；

2) 向下前進一行，便得到由上方各型經縮並 II 所產生的全部型；

從而得到經縮併產生的全部型。

總型列中的任意一個型 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ 或 $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$，都構成一個新型列的開端；這個新型列由矩形圖式中以 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ 或 $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ 為左上角、並含有因子 $t_\sigma^\varkappa s_\tau^\lambda$ 的所有型組成。

補充說明。定理 I 在數 $n$ 和 $\mu$（相應地，$m$ 和 $\nu$）等於零時有一個例外：這時縮並 I、II 和 IV 不再存在，而縮並 III（相應地，IV）仍然存在。在這種情形中，我們把圖式的對角項稱為型列：\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{或相應地}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\] \NFolio{2}{29}與縮並 I 和 II 的缺失相一致，在這種情形中，按型列極式所作的級數展開總是退化為初始項；但關於化簡子的各定理仍然成立。

\begin{center}
\textbf{§ 2.}\quad \emph{按型列極式所作的級數展開}\srcfn{*)}{參見 Study，Methoden zur Theorie der ternären Formen（Teubner 1889）II，§\,7。與該書的推導不同，我們的推導給出了快速計算數值係數 $C_{pr\varrho}$ 的方法。Clebsch--Study 展開經特殊化 a)、a') 後將寫成：\[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\] 因此，當已知所有含因子 $u_x$ 的項都應略去時，它不容許我們的展開在計算過程中就已出現的那種簡化。}。
\end{center}

對於含 $n$ 個變量的型，已有兩類級數展開被明確寫出\srcfn{**)}{參見 Gordan，Über Kombinanten，§\,2 和 5（Math. Ann. 第 V 卷）。}：

1) 對於各有一列逆步變量的型 $s_x^m u_\tau^\nu$，有一個按 $u_x$ 的冪遞進的級數，其係數為「正規型」；

2) 對於有兩列同步變量的型 $s_x^m t_x^{n-\lambda}t_y^\lambda$，有一個按基本協變式的極式（即型列 \protect\Example{74}$s_x^m t_x^n$ 的極式）所作的展開；在三元情形下，它寫作：\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
 {\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

我們把這兩類展開結合起來：對於各有兩列逆步變量的型 \[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
\] 建立按 $u_x$ \NFolio{2}{30}的冪所作的展開，其係數是型列 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ 關於變量 $x$ 和 $u$ 的複合極式。

只須對各有兩列逆步符號（相應地，變量）的情形建立級數，因為每次把兩列符號（變量）合併成一個新的單列，就可將符號列（變量列）更多的型化歸到這種情形。

為了使型列的所有型都只含各兩列符號或變量，我們作如下特殊化：\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\] 並對特殊化 a)、a') 進行展開。

直接轉用展開 I，可得到型 $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$ 的複合極式；而對於型 $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$，所得各項不再是複合極式，對它們求值需要不斷引入新的輔助變量，並在最後才令這些變量相等，這會使計算變得不必要地複雜。

因此，我們採用一條間接途徑：把型列所有型的複合極式，即表達式 \[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa}
\] 用這些極式的初始項表示，再將所得遞歸方程組反演，從而得到所求的按極式展開。

根據轉移原理，對於一個型的 $\lambda$ 階極式 $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$（$\lambda\le n$），有如下展開\srcfn{*)}{Gordan，Die Resultante binärer Formen（第 I 章，§\,5）。Rend. Circ. Mat. di Palermo XXII. 1906。}（當 $\lambda>n$ 時，可通過展開 $[s_y^m t_y^n]_{x^{m+n-\lambda}}$ 化歸到前一種情形）：\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\] 相應地，對於 $\varkappa$ 階極式 $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$，有 \[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

相乘並引入特殊化 a) 和 a')，得到 \[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\] 由此按 $u_x$ 的冪展開，單列出首項（$\sum'_{r,\varrho}$ 表示略去 $r=0$、$\varrho=0$ 的項），並考慮第 26 頁的 (a)，得到 \[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\] 其中 \[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\text{當 }\lambda\le n,\\
\varkappa\le\nu\text{ 時}.
\end{array}
\] 對於數 \[\lambda,n;\varkappa,\nu.\] 的其餘組合，情形相應。因此，表達式 \[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\] 被化歸為一個複合極式；再應用恆等式 \[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\] 還可化為一組構造方式相同、但對應型列中較高型的表達式。

反覆迭代便得到展開：\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\] \NFolio{2}{32}數值係數 $C_{pr\varrho}$ 可由迭代 (II.) 所得方程組的係數 $c_{r\varrho}$、$c'_{r\varrho}$ 唯一地遞歸算出（參見第 42 頁的例子）。其餘特殊化給出類似的展開。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 3.}\quad \emph{化簡定理。}
\end{center}\nopagebreak[4]

現在把關於型和型系統化簡的已知定理同第 1、2 節聯繫起來；為此需要若干取自二元型理論的定義。

a) 對於預先給定的一列型，如果一個型系統具有如下性質，我們就稱它為\emph{模該列型的相對完備系統}：由這些型的任意乘積經縮並所得的一切構成式，都能表示為系統中各型的整有理函數，至多相差一個加性項，而該加性項由系統型與模的系統作縮並而產生\srcfn{*)}{Gordan--Kerschensteiner，Vorlesungen über Invariantentheorie，第 II 卷，第 227 頁。}。

b) 如果一個型能夠用以不變量為因子的型或「較高型」表示，我們就稱它\emph{可化簡}；這裡所謂較高型，是指它所屬總型列中的較高型，或是在模的符號中含有較高階的型。

現在，關於化簡子\srcfn{**)}{Gordan，Math. Annalen 第 XVII 卷，第 222 頁。} 的定理可以用最一般的形式表述如下：

\protect\Example{87}\protect\Example{86}\textbf{定義：}\emph{化簡子是一個可化簡型列。}

\textbf{定理 II。}\emph{設一個型列的初始型之所以可化簡，是由於它的某一項由與一個化簡子作縮並而產生（即含有一個化簡子作為因子），並且該型列的終型也正由這一項經縮併產生，則整個型列可化簡}\srcfn{*)}{定理 II 所帶來的簡化可由下例說明：對於特殊型 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$，$a_\nu^2a_x^2u_\nu^2$ 是化簡子。因此，由定理 II 可得型列 \[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\] 的化簡，因為 $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ 是由項 $a_\nu^2(abu)$ 經縮併產生的。反之，在 Gordan 前引文第 231 頁中，各型 \[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\] 則是逐一化簡的。}。

\textbf{證明：}該型列由初始項作自縮並而生，也就是說，一方面由與化簡子作較高縮並而生，另一方面由化簡子的自縮並而生。在兩種情形中，由 §\,2，型列的所有型都可表示為化簡子型列上的極式（轉積）。

\NFolio{2}{33}由初始型推及整個型列的結論，對其餘化簡方法不再成立。這些方法是：

1) 所謂\emph{「雙重化簡」}。

所謂雙重化簡，是把一個含有兩個彼此獨立的化簡子作為因子的表達式用兩種方式化簡，由此得到被化簡至的那些較高型之間的關係。

系統地應用「雙重化簡」，一方面必定得到全部關係\srcfn{**)}{例如，通過「雙重化簡」得到型 $a_\eta^3$（§\,10）的化簡；它是 Maisano 系統中唯一多餘列入的型。此外，還得到引言注中所述三個協變式之間以及三個不變量之間的關係。}；另一方面，如果將「雙重化簡」用於不同表達式時不再產生新關係，就既得到判別較高型獨立性的準則，也得到對計算的檢驗。

2) \emph{與可分解型作縮並。}

這裡所謂「可分解型」------較通常概念略作推廣------是指能夠用次數較低的型的乘積以及「較高」型表示的型。型的乘積經一次縮並仍化為乘積；同樣，在特殊化 a') 和 \NFolio{2}{34}b')（§\,2）中，\emph{非線性}型的乘積經二次縮並後，依據乘積定理也化為乘積：\[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\] 因此，可分解型的一階極式（轉積）以及某些二階極式仍是可分解型。於是有：

在一個可分解型上的一次（二次）轉積中，由與該可分解型作一次（二次）縮並所產生的一個\emph{項}，本身也是可分解型：

a) 如果可分解型的型列中緊接著的較高型分解或變為可化簡，或者在一次縮並時出現特殊化 $y=\widehat{uv}$ 或 $v=\widehat{xy}$；

b) 如果其餘的一次縮並導向較高型（參見 §\,12，B. $H_k$ 和 $H_k(k\eta x)$）。

這樣的轉積項也可能分解：

c) 如果其餘的一次縮並導向較低型，而這些較低型又獨立於同可分解型的縮並而分解，即可以用乘積和待化簡的型表示；不過，每次都必須先通過計算確認有關項的數值係數並不恆等於零。這不過是較低型的「雙重化簡」（參見 §\,23，C. $H_\vartheta(\theta H u)(\theta s u)$）。

與函數行列式所作的一切一次縮並都會產生可分解型\srcfn{*)}{參見 Gordan 前引文 §\,3。}，某些較高縮並也會產生可分解型。有 \[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\] \[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\] 對於下列對偶型，也有類似公式：\[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{與}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\]

\NFolio{2}{35}根據本節各定理，為列出由 $S$ 與 $T$ 縮併產生的全部不可化簡型，可得如下規則：

從最低的縮並開始，沿任意一條事先確定的路徑（例如逐行或關於對角項對稱）構造型列 $ST$，直至遇到一個以化簡子為因子的型。只要終型滿足定理 II 所列的條件，就應略去由這個型確定的型列。剔除所有可化簡型列以後，再應用雙重化簡，除去其餘所有可化簡型以及所有可分解型。總型列中被彼此獨立的可化簡型列雙重覆蓋的位置，會引起較高型的化簡（參見 §\,11，D）。

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第二章。 \quad 相對完備的基本系統。}

\textbf{§ 4.}\quad\emph{第一個相對完備系統。}
\end{center}\nopagebreak[4]

下文除第一個定理以外，只討論四次型。不過，只要適當選擇各模，§§\,5 和 6 的結果就很容易推廣到次數更高的型，正如它們也適用於三次型一樣\srcfn{*)}{對於三次型，相應的、以類似方式導出的公式為：\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\] \[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3.
\end{gathered}
\] \[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\] \[ a_s^2a_xu_s=\frac13a_s^3\cdot u_x=\frac13S\cdot u_x. \tag{2.} \] \[ \left. \begin{aligned} (a\Delta u)^2&=a_s-\frac{S}{6}u_x^2,\\ (a\Delta u)^3&=0. \end{aligned} \right\} \tag{3.} \] \[ \left. \begin{aligned} \theta(s)=(ss_1x)^2&=2a_t+\frac13S\cdot\theta-\frac13Tu_x^2,\\ \theta(t)=(tt_1x)^2&=-\frac13S\cdot a_t+\frac23T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T. \end{aligned} \right\} \tag{4.} \] 模的序列：$(abc)$；$\Delta$；$s$；$t$（模 $t$ 的系統只由一個型 $t$ 組成）。}。

根據下列已知定理，可以得到任意次數型的第一個相對完備系統：

\noindent\NFolio{2}{36}\textbf{定理 III。} \emph{從二元領域承襲而來的型，即根據 Clebsch 轉移原理、由相應二元型的系統型經添邊所得的那些型，構成模 $(abc)$ 下的一個相對完備系統。}

\noindent\textbf{證明：} 設一個二元關係表明各型 $Q'_1,\ldots Q'_n$ 構成某個二元基型的完全系統：\[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\] \srcfntext{*)}{Gordan--Kerschensteiner，前引文，第 134 頁。} 經添邊後，它對應於三元關係：\[
Q-F(Q_i)=\sum_\lambda u_x\cdot(abc)\varphi_\lambda .
\] 而這正是模 $(abc)$ 下相對完備系統的定義方程。對於四次型，承襲而來的型的系統由下列各型組成：\[
\begin{gathered}
f=a_x^4;\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,
\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\] 其中前四個型構成模 $((abc),\nu)$ 下的相對完備系統。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 5.}\quad\emph{把模 $(abc)$ 化歸為模 $\Delta$ 和 $\nu$。}
\end{center}\nopagebreak[4]

僅由一個括號因子給出的模 $(abc)$，按照定義（§\,3，a）應化歸為系統中的型。換言之：型列 $(abc)$ 必須唯一規範化（參見 §\,1）。

我們將證明，下列各型：\[
\Delta=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\] 作為模已經足夠，也就是說，各型 \[
\begin{gathered}
\Delta=(abc)^2a_x^2b_x^2c_x^2,
\qquad a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,
\qquad i=a_\nu^4=(abc)^4
\end{gathered}
\] 確定了型列 $(abc)$。在型列 \NFolio{2}{37}$a_\nu$ 中，根據恆等式 \[
a_\nu^3=(abc)^3a_x(bcu)=\frac13u_x\cdot(abc)^4=\frac13i\cdot u_x.
\] 不存在型 $a_\nu^3$。

為了把一個模化歸為較高的模，按定義，我們必須把與前一模所作的最一般縮並，或者把一切需要考慮的特殊縮並，化歸為與較高模所作的縮並。

在我們的情形中，最一般的縮併產生於表達式：\[
(abc)a_x^3b_y^3c_z^3,
\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\] （從三次型承襲而來），\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\] （從二次型承襲而來），以及這些表達式的極化。

為了用 $\Delta$ 的極式和型列 $a_\nu$ 的極式（或者說它們的初始項）計算這些表達式，我們同 §\,2 一樣採用間接途徑。將各極式項 \[
(abc)^2a_x^2b_y^2c_z^2,
\qquad
 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{等等}
\] 展開為含符號因子 $(abc)$ \NFolio{2}{38}的表達式的線性組合；將所得方程組反演，便得到所求關係，以及按變量的不同組合所取各極式之間的一個關係。求值時使用行列式的恆等式定理和乘積定理。

對於 $(abc)a_x^3b_y^3c_z^3$，方程組如下：
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)-\frac12\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3a_\nu(\nu yz)^3a_x^3-\frac32\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)+\frac16i\cdot(xyz)^3
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$ 表示把變量作循環置換後由初始項產生的三項之和。各方程對和式的每一項也分別成立。}

由此，對於 $(abc)a_x^3b_y^3c_z^3$，並經類似計算對於 $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$、$(abc)a_xb_yc_za_x^2b_x^2c_x^2$，可得：\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)
+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3\\
&\quad-\frac16a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

這樣，我們得到一個模 $(\Delta,\nu)$ 下的相對完備系統，它由四個型 $f,\theta,K,j$ 組成。

由此可知，$f$ 與 $\theta$ 的所有並非承襲自二元領域的轉積，以及在二元情形中可化簡為 $(ab)^4$ 的轉積 $(a\theta u)^2$，都可以用符號 $\Delta$ 和 $\nu$ 表示。

\NFolio{2}{39}對於 $a_\vartheta(a\theta u)^2$、$a_\vartheta^2(a\theta u)^2$、$(a\theta u)^2$，通過將展開 IV 特殊化，或者更簡便地直接計算（交換符號），我們由如下設式得到下文所用的基本化簡公式：\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\] 對於 $(a\theta u)^2$\srcfn{*)}{Gordan--Kerschensteiner，前引文，第 92 頁。}：\[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

再添上同樣由模 $(abc)$ 的化簡得到的公式：\[
\begin{array}{r@{\qquad}l}
(2.) & a_\nu^3a_xu_\nu=\frac13i\cdot u_x.
\end{array}
\]

\emph{除關於可分解型的關係外，後來所有化簡公式均由公式 (1.)、(2.) 以及對基型 $\nu$ 類似構造的公式經極化導出。}由公式 (1.) 可見：

下列型列分別導向：\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\text{導向}& \text{僅含符號 }\nu,\\[0.2em]
a_\vartheta &\text{導向}& \text{符號 }\Delta\text{ 與 }\nu,\\[0.2em]
(a\theta u)^2 &\text{導向}& \text{符號 }j,\Delta\text{ 與 }\nu,\\[0.2em]
(a\theta u)^2\text{（縮並 I 時）} &\text{導向}& \text{符號 }j\text{ 與 }\nu,\\[0.2em]
(a\theta u)^2\text{（縮並 II 時）} &\text{導向}& \text{符號 }\Delta\text{ 與 }\nu.
\end{array}
\]

因此可以作如下替換：
\begingroup
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\begin{enumerate}
\item 模 $(\Delta,\nu)$：將與 $j$ 所作的縮並替換為與 $(a\theta u)^2$ 或 $(a\theta u)^3$ 所作的相應縮並；
\item \NFolio{2}{40}模 $(\nu)$：將與 $\Delta$ 所作的縮並替換為與 $a_\vartheta$ 或 $a_\vartheta(a\theta u)$ 所作的相應縮並，或者替換為與 $(a\theta u)^2$ 所作的特殊縮並（它只產生一次縮並 I）。
\end{enumerate}
\endgroup
特別有：\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 6.}\quad\emph{把模 $(\Delta,\nu)$ 化歸為模 $(\nu)$。}
\end{center}\nopagebreak[4]

上一節的化簡公式使我們能夠直接建立模 $\nu$ 下的相對完備系統；我們將看到，只須在承襲而來的型的系統中加入型 $\Delta$ 和 $(a\Delta u)=N$（與三次型的情形類似，而且一般而言也成立）。

為了化簡模 $\Delta$，我們考察一切需要考慮的特殊縮並，即模 $(\Delta,\nu)$ 下相對完備系統與 $\Delta$ 的系統之間的縮並，並從關於係數階數最低的型------即 $f$ 與 $\Delta$ 的縮並------開始。

\NFolio{2}{41}為了化簡型 $(a\Delta u)^2$、$(a\Delta u)^3$、$(a\Delta u)^4$，我們依 §\,5 用型列中較低的型替換符號 $\Delta$，也就是展開表達式 \[
a_\vartheta b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\] 1) 按型列 $a_\vartheta$ 的極式展開（符號 $\Delta$ 和 $\nu$），

2) 按型列 $b_\vartheta(b\theta u)^2$ 的極式展開（符號 $\nu$），

從而得到化簡公式（計算見下）：\[
\begin{aligned}
\text{a)}\quad \underline{(a\Delta u)^2}
&=\frac12(\vartheta \nu x)^2-\frac25f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta \nu x)^2
+u_x^2\left\{\frac16i f-\frac1{40}s\right\},\\
(3.)\quad\text{b)}\quad \underline{(a\Delta u)^3}
&=-\frac3{10}\theta_\nu(\vartheta \nu x),\\
\text{c)}\quad \underline{(a\Delta u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho.
\end{aligned}
\]

（將表達式 $a_\vartheta^2(b\theta u)^2$、$a_\vartheta^2(b\theta u)^3$、$a_\vartheta^2(a\theta u)^2(b\theta u)^2$ 和 $a_\vartheta^2(a\theta u)(b\theta u)^3$ 作雙重化簡，再消去 $a_j^2$，也會得到相同結果。） 由公式 (3.) 可知，$(a\Delta u)^2$ 是關於模 $\nu$ 的化簡子。由此得到：

1) $\Delta$ 的系統的化簡：型列 $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$ 含有化簡子 $(a\Delta u)^2$ 作為因子。

2) 由與模 $\Delta$ 作縮並所產生的系統的化簡：

型列 $(\theta\Delta u)^2$ 含有化簡子 $(a\Delta u)^2$ 作為因子。

對於型 $(\theta\Delta u)$ 和 $\Delta_\vartheta$，有：\[
(a\Delta u)^2(abu)=(\theta\Delta u)-u_x\cdot\Delta_\vartheta(\theta\Delta u),
\] \[
(a\Delta u)(a\Delta b)=-\frac12\Delta_\vartheta+\frac12u_x\cdot\Delta_\vartheta^2.
\]

而化簡子 $(\theta\Delta u)$ 又給出由與模 $\Delta$ 作縮並所產生的系統的化簡。

\bigskip

因此，模 $\nu$ 下的相對完備系統由下列六個型組成：\[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

\NFolio{2}{42}作為 §\,2 中級數展開的例子，我們詳細給出公式 (3.)a 的推導；在後續計算中將直接寫出最終公式 III。（消失型的極式在計算過程中已經略去；每組的第一行給出按展開 II 代入的值，第二行給出從方程組最後一個方程開始遞歸求得的最終值。）

由展開 II 可得：\[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\] \[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{按展開 I}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{展開 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{展開 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

由 1) 和 4) 得：\[
\begin{aligned}
(a\A u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\[0.4em]
(a\A u)^2&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

（關於改寫為符號 $\theta$，參見 §\,8 和 §\,9。） 公式 (3.)a 還可通過直接轉用展開 I，並引入輔助變量 $w=x\widehat{ub}$，作更簡短的計算；然而，從公式 \NFolio{2}{44}(3.)b 和 (3.)c 開始，我們所採用的途徑就更為簡便。對於 (3.)b，由 §\,9 可預先知道，一切含因子 $u_x$ 的項都應略去。為計算 (3.)b 和 (3.)c，可得：\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\A u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[0.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\A u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

補充說明：按 §\,5 可化簡的 $f$ 與 $j$ 的轉積也可類似計算。可得 \[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

由 (3.) 和 (4.)，通過從二元領域轉移，可得 \[
(\theta\theta'u)^2=\frac13 j\cdot f\modu{\nu}\srcfn{*)}{Gordan--Kerschensteiner，前引文，第 181 頁。}.
\] 型列 $(\theta\theta'u)^2$ 的其餘各型以及型 $\theta'_\vartheta$ 均可化簡為符號 $\nu$。因此可以作如下替換：\[
\modu{\nu}:\quad \text{以與 }(\theta\theta'u)^2\text{ 的相應縮並代替與 }f\cdot j\text{ 的縮並}.
\] 此外有：\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A.\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第三章。\quad 模 $(s,\varrho,t)$ 的相對完備系統。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 7.}\quad\emph{系統構造概覽。}
\end{center}\nopagebreak[4]

為了從模 $\nu$ 的相對完備系統過渡到模更高一級的相對完備系統，按照 §\,3 的定義，須相對於這一較高模構造 $\nu$ 的型系統，並把它同模 $\nu$ 的相對完備系統中的各型作縮並。不過，$\nu=u_\nu^4$ 作為四次逆變式，在對偶意義下與型 $f$ 相對應。因此，若把 $\nu$ 視為基型，便得到一個由六個型組成的模 $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$ 的相對完備系統。

因此，為構造模 $s$ 的相對完備系統（系統 III），須作如下轉積：\[
\begin{array}{ll}
\text{系統 I：} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{與}\vphantom{\dfrac11}\\[0.3em]
\text{系統 II：} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\] 下文將表明（公式 (13.)），型 $g$ 可化簡，因而系統 II 實際只含五個型。

\NFolio{2}{46}在計算過程中，將二次型 \[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\qquad t=t_x^2=a_\eta^4H_x^2
\] 作為模加入，從而得到模 $(s,\varrho,t)$ 的相對完備系統；並規定模 $(\varrho,t)$ 高於模 $s$。

各型按其關於係數的階排列。

我們約定縮並 \[
\theta_\eta(K_\eta,\theta_l,\ldots)
\] 高於縮並 \[
H_\vartheta(H_k,L_\vartheta,\ldots).
\] 於是依照 §\,1 與 §\,3b，同階各型的次序便唯一確定。

同階各型的構造按表格進行：

I. 指明系統 I 與系統 II 中哪些型須彼此縮並，才能得到指定的關於係數的階。

II. 按型列方案列出不可化簡型。

III. 化簡可化簡或可分解的型列或型，也就是處理總型列中斷之處，從而證明所列構造已窮盡全部不可化簡構造。

IV. 推論，即：1) 指明新產生的化簡子；2) 指明哪些型在同一系統各型的乘積中不參與同另一系統各型的縮並。

下文將表明，只會出現：

1) 系統 I 的一個型同系統 II 的一個型的縮並。

2) $\theta$（相應地 $H$）的冪，或一個系統中的兩個型，同另一系統中一個型的縮並。

\NFolio{2}{47}我們將得到如下縮並方案：\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{系統 I}} & \text{縮並於} & \multicolumn{3}{c}{\text{系統 II}}\\[0.25em]
1. & \text{階} & f & & 2. & \text{階} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

除「雙重化簡」外，還用下列兩個特殊型核對計算：\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\dfrac{i}{6}u_x^2,& s&=\dfrac{i}{3}f,\\
a_\eta^2&=-\dfrac19i\theta,& \A_\nu^2&=\dfrac{i}{6}\theta,& \sigma&=-\dfrac{i}{6}j,\\
g&=-\dfrac23i\A,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\dfrac43if,& a_\eta^2&=\dfrac29i\theta,\\
\A_\nu^2&=\dfrac1{15}i\theta,& \sigma&=\dfrac43ij,& g&=\dfrac43i\A,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

補充說明：對於基型 $\nu$，與公式 (1.)、(2.)、(3.)、(4.) 相對應的是下列公式：\[
\tag{5.}
\begin{array}{@{}c|c|c@{}}
\cdot & \underline{H_\nu}=\dfrac13u_x\cdot\sigma & \cdot\\[0.45em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.45em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.45em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\] \[
\begin{aligned}
A&=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,\\
B&=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,\\
C&=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\end{aligned}
\] \[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-\frac45u_x\cdot s_\eta(Hsu)^2+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 8.}\quad\emph{三階型（系統 III）。}
\end{center}\nopagebreak[4]

\noindent\textbf{$f$ 與 $\nu$ 的縮並。}

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{化簡：} \[
a_\nu^3=\frac13iu_x\qquad\text{（公式 (2.)）。}
\]
\noindent\emph{推論：}1) $a_\nu^3$ \NFolio{2}{48}是化簡子。2) $f$ 只有在與逆步型 $(j)$ 成積時才參與同 $\nu$ 的縮並。$\nu$ 相對於 $f$ 亦然。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 9.}\quad\emph{四階型（系統 III）。}
\end{center}\nopagebreak[4]

\noindent\textbf{$\theta$ 與 $\nu$ 的縮並。}

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{化簡：}由化簡子 $a_\nu^3$，按照下列設式對表達式 $a_\nu^3(abu)$、$a_\nu^3b_\nu$、$a_\nu^3b_\nu(abu)$ 作雙重化簡：\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3
=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4
=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s
=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s
=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

由此得到：\[
\tag{9}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
&\underline{\theta_\nu^3(\vartheta\nu x)}=0
&\underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{添加的模，\S\ 7}).\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
&&
\end{array}
\]

\noindent\emph{推論：}1) $\theta_\nu^2(\vartheta\nu x)^2$ \NFolio{2}{49}是化簡子。2) $\nu$ 只有在與逆步型 $(g)$ 成積時才參與同 $\theta$ 的縮並。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 10.}\quad\emph{五階型（系統 III）。}
\end{center}\nopagebreak[4]

\[
\text{縮並：}\left\{\begin{array}{l}
K,j,\A \text{ 與 }\nu,\\
f\text{ 與 }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\] \[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

\noindent A) 型列 $K_\nu^3$：化簡子 $a_\nu^3$。

型 $K_\nu^2(k\nu x)^2$：化簡子 $\theta_\nu^2(\vartheta\nu x)^2$。\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\] \NFolio{2}{50}依 §\,3 均為可分解型。

\noindent B) 型 \[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\] 因而 \[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{參見 \S\ 5 末尾}).
\]

\noindent C) 型 $\A_\nu^4$：化簡子 $\theta_\nu^4$。

型 $\A_\nu^2$ 與 $\A_\nu^3$：將型 $\A$ 替換為型列中的較低型（§\,5 末尾），亦即對下列表達式作雙重化簡，便可由化簡子 $a_\nu^3$ 或 $\theta_\nu^4$ 得到：\[
a_\vartheta a_\nu^3,\qquad
a_\vartheta a_\nu^3\theta_\nu\ \text{與}\
a_\vartheta\theta_\nu^4.
\] 對 $\A_\nu^3$ 的雙重計算引出較高型 $a_\eta^3$ 的化簡。

\noindent\NFolio{2}{51}\emph{化簡公式：} \[
\tag{10}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{公式的推導：} \[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\] \[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) 對 $\A_\nu^3$（C）作雙重化簡，便得到 $a_\eta^3$ 的化簡。

\NFolio{2}{52}其餘化簡由與 §\,9 中的計算對偶相反的計算得到。

\noindent\emph{化簡公式：} \[
\tag{11}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3&
\underline{a_\eta^2(aHu)^2}&=\dfrac49 i \nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
&\underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{作為模添加}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

1) $(j\nu x)^4$、$\A_\nu^2$、$a_\eta^2(aHu)$ 是化簡子。

2) $\nu$ 只有在與逆步型成積時才參與同 $K,j,\A$ 的縮並；$f$ 相對於 $H$ 亦然，$j$ 相對於 $\nu$ 亦然，因為依 §\,11 B，$\theta_\nu(\vartheta\cdot j,\nu,x)^3$ 可化簡。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§11.}\quad \textbf{六階型（系統 III）。}
\end{center}\nopagebreak[4]
\[
\text{縮並：}\left\{\begin{array}{l}
\theta^2,\ f\cdot j,\ N \text{ 與 }\nu,\\
\theta\text{ 與 }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

\noindent A) $(\vartheta^2\nu x)^4$ 依公式 (3.)a 分解：\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}依公式 (9.)a 分解：按照 §\,6 末尾，以 $(\theta\theta'u)^2$ 替換 $f\cdot j$，並注意 $\theta_\vartheta'$ 的可化簡性：\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\] 型 $a_\nu(j\nu x)^3$ 與 $a_\nu^2(j\nu x)^2$：化簡子為 $a_j$ 與 $(j\nu x)^4$：\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\] \[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) 型列 $N_\nu^2$；化簡子為 $\A_\nu^2$。依 §\,3，$(n\nu x)$ 與 $N_\nu(n\nu x)$ 作為經由函數行列式的轉積而分解。

\noindent D) \emph{化簡概覽：}

a) 型列 $\theta_\eta^2H_\vartheta$：化簡子 $a_\eta^2(aHu)$。（導向含較高符號的型。）

b) 型列 $\theta_\eta H_\vartheta$：通過雙重化簡，以 $a_\eta^2(aHu)$ 為化簡子。（導向含較高符號的型以及總型列中的較高型，即型列 $\theta_\eta^2$。）我們用下列型列代替 $\theta_\eta H_\vartheta$ 加以考察：\[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\] 將其中的符號 $\theta$ 替換為較低型 $(abu)$，便得到型列 \[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\] 的雙重化簡，一直進行到末型 \[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\]

c) 型列 $\theta_\eta^3$：同時屬於型列 $\theta_\eta H_\vartheta$ 與 $\theta_\eta^2H_\vartheta$ 的那些型------也就是型列 $\theta_\eta^2H_\vartheta$ 中的型------一方面化為含較高符號的型，另一方面化為含較高符號的型以及較高型列 $\theta_\eta^3$；對這些型作雙重化簡。

d) 型 $\theta_\eta^2(\vartheta\eta x)$、$\theta_\eta^2(\vartheta\eta x)^2$、$\theta_\eta^3(\vartheta\eta x)$：以 $a$ 為化簡子，仿照 §\,9 的計算作雙重化簡。

e) 型 $\theta_\eta^2(\theta Hu)^2$ 與 $\theta_\eta^2(\vartheta\eta x)^2$：分別以 $\A_\nu^2$ 與 $(a\A u)^4$ 為化簡子，對表達式 $\A_\nu^2(a\A u)^4$ 與 $(a\A\widehat{\nu x})^4$ 作雙重化簡。

f) 型 $H_\vartheta$ 與 $H_\vartheta^2$：可分解型。對 $H_\vartheta^2$，這一點可由表達式 $\A_\nu^2(a\A u)^2$ 的雙重化簡得到，也可用系統中的各型直接計算乘積 $(a_\nu^2)^2$、$a_\nu^2\cdot b_{\nu_1}$ 得到。（類似地計算 \NFolio{2}{54}$(a_\nu)^2$，會給出可分解型之間的一個關係。）

g) 較高型之所以能夠化簡，是因為型列 $\theta\cdot H$ 中的型容許兩種化簡（即屬於兩個可化簡型列），具體為：\[
\begin{array}{rl}
g&\text{由 }\theta_\eta^2(\vartheta\eta x)^2\text{ 的雙重化簡：容許化簡 d) 與 e);}\\[0.3em]
s_\vartheta^2(\theta s u)&\text{由 }\theta_\eta^3(\vartheta\eta x)\text{ 的雙重化簡：容許化簡 c) 與 d)}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\text{由 }\theta_\eta^2H_\vartheta^2\text{ 的雙重化簡：容許化簡 a)，並且}\\
&\text{以化簡子 }\theta_\nu^2(\vartheta\nu x)^2\text{ 為因子；}\\[0.3em]
s_\nu^2&\text{由 }\theta_\eta^3H_\vartheta\text{ 的雙重化簡：容許化簡 a) 與 c).}
\end{array}
\] 其餘各型的獨立性可由型列 $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$ 的雙重化簡證明。

\noindent\emph{化簡的實施：}

化簡 a)、b)、c)、d) 的存在性先驗即明，因為按照上述構造法則，雙重化簡所產生的關係彼此獨立。對於化簡 e)、f)、g)，則須通過計算證明不會產生恆等式。

我們以型列 $\theta\cdot H$ 的對角項為對稱軸，推進到型 $\theta_\eta$ 為止；同時也列出由化簡 a)、b)、c)、d) 得到的公式，並對部分計算略作提示，因為這些公式一部分用於化簡 e)、f)、g)，一部分將在後文使用。

\noindent 1) 按 f) 處理 $H_\vartheta$ 與 $H_\vartheta^2$。按照設式\srcfn{*)}{以符號 $\sim$ 代替等號，表示省略 $u_x$ 與比縮並 III、IV 所產生的型更高的型的乘積。} \[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\] 代入 \NFolio{2}{55}$\theta_\eta H_\vartheta$ 的值，便得到：\[
\tag{12}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2+\frac1{12}s\cdot\nu-\frac19 i f\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) 按 b) 處理 $\theta_\eta H_\vartheta$：\[
\begin{aligned}
a_\eta^2(aHu)(abu)
&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)\sim\theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\] 由公式 (5.) 與 (11.) 得：\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) 按 b)，$\theta_\eta H_\vartheta(\theta Hu)$ 的計算與 $\theta_\eta H_\vartheta$ 類似：\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) 按 b) 處理 $\theta_\eta H_\vartheta(\vartheta\eta x)$；按 d) 處理 $\theta_\eta^2(\vartheta\eta x)$（參見 §\,9）：\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\] \[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{ccc}
\theta_\eta H_\vartheta^2\text{ 按 b)},&
\theta_\eta^2H_\vartheta\text{ 按 a)},&
\theta_\eta^2H_\vartheta\text{ 按 b)，並由此 }\theta_\eta^3\text{ 按 c)},\\
\text{由 }a_\eta^2(aHb)(bHu);&
\text{由 }a_\eta^2(Hab)(abu);&
\text{由 }a_\eta^3(bHu)(abu):
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\varrho-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{並由此得}
\]
\[
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) 按 e) 處理 $\theta_\eta^2(\theta Hu)^2$：\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4+\nu\cdot\varrho
\quad(\text{按公式 (3.) c}),
\] \[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{按公式 (10.) a}),
\] \[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) 按 d) 與 e) 處理 $\theta_\eta^2(\vartheta\eta x)^2$。由此化簡較高型 $g$。

\NFolio{2}{56}仿照 §\,9 的計算可得：\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta-\frac1{12}g=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\varrho x)^2+\frac4{15}f\cdot a_\varrho^2+\frac8{15}f\cdot t\quad(\text{按公式 (11.)}).
\end{aligned}
\] \NFolio{2}{57}作與上述相應的計算可得：\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{按公式 (3.) c}),
\] \[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&=-\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{按公式 (10.)}):
\end{aligned}
\] 因此 \[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\] 再依 g) 比較 $\theta_\eta^2(\vartheta\eta x)^2$ 的兩個值，得到：\srcnumdisplay{(13.)\srcfnmark{*)}}{0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{這就是引言註釋中提到的三個六階六次協變式之間的關係。}

\noindent 8) 按 a) 與 b) 處理 $\theta_\eta^2H_\vartheta(\theta Hu)$，由此再按 c) 得到 $\theta_\eta^3(\theta Hu)$（含因子 $u_x$ 的型消失）：\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\varrho x),
\] \[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\varrho x),
\] \[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) 按 a) 與 b) 處理 $\theta_\eta^2H_\vartheta(\vartheta\eta x)$，由此按 c) 得到 $\theta_\eta^3(\vartheta\eta x)$。再按 d) 處理 $\theta_\eta^3(\vartheta\eta x)$，由此按 g) 化簡較高型 $s_\vartheta^2(\theta su)$（含因子 $u_x$ 的型消失）：\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\] \[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\varrho(\vartheta\varrho x)+\frac15(atu):
\] \srcnumdisplay{(14.)}{s_\vartheta^2(\theta su)=\frac45\theta_\varrho(\vartheta\varrho x)+\frac25(atu).
}

\noindent \NFolio{2}{58}10) 按 a)，並藉助化簡子 $\theta_\nu^2(\vartheta\nu x)^2$，處理 $\theta_\eta^2H_\vartheta^2$；按 a) 與 c) 處理 $\theta_\eta^3H_\vartheta$；按 c) 處理 $\theta_\eta^4$。由此按 g) 化簡較高型 $s_\vartheta^2(\theta su)^2$ 與 $s_\nu^2$：\[
\begin{aligned}
\text{按 a)}\quad
\theta_\eta^2H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\text{藉助 }\theta_\nu^2(\vartheta\nu x)^2.\quad
\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\varrho x)^2.
\end{aligned}
\] \[
\begin{aligned}
\text{按 a)}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\text{按 c)}\quad
\theta_\eta^3H_\vartheta:\quad a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\varrho x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\] 按 c) \[
\theta_\eta^4=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\varrho^2-\frac{14}{45}(\nu\varrho x)^2+\frac2{15}(atu)^2.
\] 按 g)，由 $\theta_\eta^2H_\vartheta^2$ 的兩個值得到：
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (15.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\varrho x)^2-\frac19J\cdot u_x^2\\
&=\frac89i\cdot a_\nu^2+\frac8{15}\theta_\varrho^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\varrho x)^2-\frac4{27}i^2\cdot u_x^2.
\end{aligned}
\)
\end{minipage}
\par\smallskip
按 g)，由 $\theta_\eta^3H_\vartheta$ 的兩個值得到：
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (16.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
s_\nu^2=\frac43i\cdot a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-\frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2.
\)
\end{minipage}
\par\smallskip
公式 (16.) 是化簡模 $(ss'u)^4$ \NFolio{2}{59}的基礎，公式 (13.) 是化簡 $s$ 的型系統的基礎。（§\,17。）

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

1) $a_\nu(j\nu x)^3$、$\theta_\eta H_\vartheta$、$\theta_\eta^2(\vartheta\eta x)$、$\theta_\eta^2(\theta Hu)^2$ 是化簡子；$a_\nu(j\nu x)^2$、$H_\vartheta$ 與 $H_\vartheta^2$ 是可分解型。

2) 系統 II 中的型 $j(\nu)=g=(\nu\eta x)^4H_x^2$ 可化簡。

3) 由於唯一的逆步型 $g$ 已成為可化簡型，$\nu$ 在同系統 I 縮並時，完全不以冪或與本系統各型的乘積形式出現。

$\theta$ 只有在作為逆變式看待時才以乘積或冪的形式參與縮並；相應地，$H$ 則作為協變式看待（參見 §\,13 B）。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 12.}\quad\emph{七階型。}
\end{center}\nopagebreak[4]
\[
\text{縮並：}\left\{\begin{array}{l}
\theta\cdot K\text{ 與 }\nu,\\
K,j,\A\text{ 與 }H,\\
f\text{ 與 }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ 作為對可分解型 $(\vartheta^2\nu x)^4$ 的一次轉積而分解。

\noindent B) 型列 $H_kK_\eta$：化簡子 $H_\vartheta\theta_\eta$。

型列 $K_\eta^2(KHu)$：化簡子 $a_\eta^2(aHu)$。

型列 $K_\eta^2(k\eta x)$：化簡子 $\theta_\eta^2(\vartheta\eta x)$。

\NFolio{2}{60}由此對型列 $K_\eta^3$ 作雙重化簡，又引出較高型列 $(j\eta x)^3$ 的化簡。

依 §\,3，$(KHu)$、$(k\eta x)$、$K_\eta(k\eta x)$ 是可分解型。

$H_k(KHu)$、$K_\eta(KHu)$ 是通過同可分解型 $K_\nu(k\nu x)$ 及函數行列式作一次縮並而產生的，因而可分解：\[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\] $K_\nu^2$ 的雙重表示對應於可分解型之間的一個關係。可得：\[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{乘積定理})\modu{(\nu^3)},\end{aligned}
\] \[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu:
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{在可分解型之間的所有關係中，只要型的乘積中含有一個逆變式------例如這裡的 $f\cdot\theta_\nu^3\cdot \nu$------就將其省略，因為在把這些公式應用於型系統 $s_{IV}$ 時，它們不起作用。} 型 $H_k$、$H_k(k\eta x)$、$H_k^2$、$H_k^2(k\eta x)$ 是通過同可分解型 $H_\vartheta$ 與 $H_\vartheta^2$ 作一次縮並而產生的，因而可分解（參見 §\,3. 2) a) 與 b)）。

有 \[
H_k=H_\vartheta(a\theta u)\sim[H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu).\qquad(\text{在 2) a 中取特化 }y=\widehat{uv}).
\] \[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S\ 3. 2)b).
\] \[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent \NFolio{2}{61}C) 型列 $(j\eta x)^3$：由 B) 中型列 $K_\eta^3$ 的雙重化簡可知其可化簡；所用設式為：\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{參見 \S\ 5 末尾。})
\end{aligned}
\] 同樣的設式適用到該型列的末型：\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\] 型 $(j\eta x)^2$ 的分解有兩種途徑：1) \protect\Example{75}對可分解型 $H_\vartheta^2$ 的關係作兩次極化（(12.) b）；

2) 直接計算乘積 $a_\nu\cdot\theta_\nu^3$；由此較高型 $(\A Hu)^2$ 也分解。可得：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (18.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2\cdot a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3\cdot a_{\nu_1}
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}
\)
\end{minipage}
\par\smallskip
所用設式為：\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{乘積定理})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\] \[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) 型列 $\A_\eta(\A Hu)$：化簡子 $\A_\nu^2$。

依 C)，$(\A Hu)^2$ \NFolio{2}{62}是可分解型。

\noindent E) 型列 $a_l^2(aLu)$：化簡子 $a_\eta^2(aHu)$。型 $(aLu)$ 與 $a_l(aLu)$：依 §\,3，作為經由函數行列式的轉積而分解。

\noindent F) 型列 $a_\sigma^3$：化簡子 $a_\eta^3$。

型 $a_\sigma^2$ 與 $a_\sigma^3$：通過對相應表達式作雙重化簡，以 $a_\nu^3$ 與 $a_\eta^3$ 為化簡子：\[
H_\nu a_\nu^3\quad\text{與}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{與}\quad H_\nu a_\eta^4
\] （參見 §\,10. C) 中 $\A_\nu^2$ 與 $\A_\nu^3$ 的化簡）。

由此，在顧及 (16.) 後，可化簡較高型 $a_\nu s_\nu(asu)^2$、$a_\nu^2s_\nu(asu)^2$ 以及含符號 $\R,t$（$a_\nu a_\varrho^2$）的型：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (19.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0.
\end{array}\right\}\modu{(\R,t)}
\)
\end{minipage}
\par\smallskip
型 $a_\sigma$：可由 (12.)b 的極化而分解；更簡潔地，也可依下列設式直接展開乘積 $a_\nu^2\cdot\theta_\nu^3$：\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\] \NFolio{2}{63}並顧及 $H_j(j\eta x)^2$ 的化簡（C），得到：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (20.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.\)
\end{minipage}
\par\smallskip

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

1) $(j\eta x)^3$、$\A_\eta(\A Hu)$、$a_\sigma^2$ 是化簡子；$(j\eta x)^2$、$(\A Hu)^2$、$a_\sigma$ 是可分解型。

2) $f$ 只有在與逆步型成積時才參與同 $L$ 的縮並；$f$，因而 $K$ 與 $N$，完全不參與同 $\sigma$、從而也不參與同 $(\nu\sigma x)$ 的縮並。在同 $H$ 與 $L$ 縮並時，$j$ 只以與逆步型的乘積形式出現，$\A$ 則完全不以乘積形式出現（由 $\A_\eta(\A Hu)$ 與 $(\A Hu)^2$ 可知）。同樣，$\sigma$，從而 $(\nu\sigma x)$，在同系統 I 的任何型縮並時都不以乘積形式出現。顧及 §\,11 的推論，系統 II 的乘積中只剩 $H$ 的冪以及 $H$ 與 $L$ 的乘積。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 13.}\quad\emph{八階型（系統 III）。}
\end{center}\nopagebreak[4]
\[
\text{縮並：}\left\{\begin{array}{l}
\A\cdot j\text{ 與 }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ 與 }H,\\
\theta\text{ 與 }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

\noindent A) $\A_\nu(j\nu x)^3$：化簡子 $a_\nu(j\nu x)^3$。

顧及化簡子 $\theta_{\vartheta'}$，依 §\,3. 2)b，可借可分解型 $a_\nu(j\nu x)^2$ 化簡 $\A_\nu(j\nu x)^2$。事實上，由 §\,11 B) 得：\[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\] （化簡子為 $a_j$ \NFolio{2}{64}與 $\theta_{\vartheta'}$）。

\noindent B) 依 §\,3. 2)b) 及下列關係，型 $H_\vartheta(\vartheta'\eta x)^2$、$H_\vartheta^2(\vartheta'\eta x)$、$H_\vartheta^2(\vartheta'\eta x)^2$ 分別是通過依次同可分解型 $H_\vartheta$ 與 $H_\vartheta^2$，相應地同 $H_\vartheta a_\eta$ 與 $H_\vartheta^2a_\eta$ 作一次縮並而產生的，因而可分解：\[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) 型列 $a_\eta(j\eta x)^2$：化簡子為 $a_j$ 與 $(j\eta x)^3$。

型 $a_\eta(j\eta x)$ 可分解：以 $a_j$ 為化簡子，並依 §\,3. 2)a 同可分解型 $(j\eta x)^2$ 作一次縮並（特殊化 $y=uv$）。

型 $a_\eta H_j$ 可分解：1) 同可分解型 $a_\nu(j\nu x)^2$ 作一次縮並；

2) 同可分解型 $(j\eta x)^2$ 作特殊的二次縮並；由此得到可分解型之間的一個關係。

由 $a_\nu(j\nu x)^2$ 得：\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\] 由 $(j\eta x)^2$ 得：\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\] （省略含逆變式的乘積），所用設式為：\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\] 並在 $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$ 中交換符號。

\noindent D) 型列 $N_\eta(NHu)$：化簡子 $\A_\nu^2$。

$(NHu)$、$(n\eta x)$、$N_\eta(n\eta x)$、$H_n(NHu)$ 是可分解型（參見 §\,12 B）；$(NHu)^2$ 則通過同型 $(\A Hu)^2$ 作一次縮並而分解。

\noindent E) 型列 $\theta_lL_\vartheta$、$\theta_l^2(\theta Lu)^2$、$\theta_l^2(\vartheta lx)$：

化簡子為 $\theta_\eta H_\vartheta$、$\theta_\eta^2(\theta Hu)^2$、$\theta_\eta^2(\vartheta\eta x)$。

型 $(\theta Lu)$、$(\vartheta lx)$、$L_\vartheta$、$L_\vartheta(\theta Lu)$、$\theta_l(\theta Lu)$、$L_\vartheta(\vartheta lx)$、$\theta_l(\vartheta lx)$、$L_\vartheta^2$、$L_\vartheta^2(\theta Lu)$、$\theta_l^2(\theta Lu)$ 均可分解。（它們與 §\,12 B) 的可分解型在對偶意義下相反。）

\noindent F) 型列 $\theta_\sigma(\vartheta\sigma x)$：化簡子 $a_\sigma^2$。

型 $(\vartheta\sigma x)$ 與 $(\vartheta\sigma x)^2$ 是通過同可分解型 $a_\sigma$ 作一次縮並而產生的，因而可分解；$\theta_\sigma$ 由二次縮併產生，也可分解，因為型列 \[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{模 }(s,\R,t,i,J):
\] \[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

$\theta^3$ 或 $\theta^2K$ \NFolio{2}{65}不參與同 $H$ 的縮並；$\theta$ 只有在作為逆變式看待時才以冪或乘積形式參與同 $L$ 的縮並，並且完全不參與同 $\sigma$ 與 $(\nu\sigma x)$ 的縮並。

$N$ 在同系統 II 的任何型縮並時都不以乘積形式出現，也不與系統 II 各型的冪或乘積一同出現。顧及前幾節的推論，系統 I 的乘積中只剩乘積 $f\cdot j$、$\A\cdot j$，$\theta$ 的冪，以及 $\theta\cdot K$ 的乘積。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 14.}\quad\emph{九階型（系統 III）。}
\end{center}\nopagebreak[4]
\[
\text{縮並：}\left\{\begin{array}{l}
\theta\cdot K\text{ 與 }H,\\
K,j,\A\text{ 與 }L,\\
j,\A\text{ 與 }\sigma,\\
f\text{ 與 }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{不可化簡型：} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

A) 型 $H_\vartheta(k\eta x)^3$、$H_\vartheta^2(k\eta x)^2$、$H_\vartheta^2(k\eta x)^3$ 是通過依次同可分解型作一次縮並而產生的，因而可分解。

B) 型列 $K_lL_k$、$K_l^2(KLu)$、$K_l^2(klx)$：

化簡子為 $\theta_\eta H_\vartheta$、$a_\eta^2(aHu)$、$\theta_\eta^2(\vartheta\eta x)$。

型 $K_l$、$K_l(KLu)$、$K_l(klx)$、$(KLu)^2$、$(klx)^2$ 作為經由函數行列式的轉積而分解（§\,3）。

型 $L_k$、$L_k(KLu)$、$L_k(KLu)^2$、$L_k(klx)$、$L_k(klx)^2$、$L_k^2$、$L_k^2(KLu)$、$L_k^2(klx)$、$L_k^3$、$K_l(KLu)^2$、$K_l(klx)^2$ 是通過同下列可分解型作一次縮並而產生的，因而可分解：\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\] 依 §\,3. 2) a) 與 b)。

C) 型列 $(jlx)^3$：化簡子 $(j\eta x)^3$。

型 $(jlx)^2$ 與 $L_j(jlx)$：由同可分解型 $(j\eta x)^2$ 作一次縮並而產生。

D) 型列 $\A_l(\A Lu)$：化簡子 $\A_\nu^2$。

型 $(\A Lu)^2$、$(\A Lu)^3$：同可分解型 $(\A Hu)^2$ 作一次縮並。

E) 型列 $(j\sigma x)^2$：將 $j$ 替換為型列中的較低型（§\,5），便以 $a_\sigma^2$ 為化簡子：\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots
\qquad
 a_\sigma^2(a\theta\sigma x)^2=\frac13(j\sigma x)^4.
\] F) 型列 $\A_\sigma^2$：化簡子 $a_\sigma^2$。

型 $\A_\sigma$：將 $\A$ 替換為型列中的較低型，便以 $a_\sigma^2$ 為化簡子：\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{推論：}只有型 $j$ 參與同 $\sigma$ 與 $(\nu\sigma x)$ \NFolio{2}{67}的縮並。

$N$ 不參與同 $L$ 的縮並，因為與 $\A_l$ 對應的型 $N_l$ 可分解。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 15.}\quad\emph{十階型（系統 III）。}
\end{center}\nopagebreak[4]
\[
\text{縮並：}\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ 與 }L,\\
\theta\text{ 與 }H^2.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

A) 與 B)：其餘各型均通過同可分解型作一次縮並而分解。

C) 依 §\,13 B)，由對偶相反的考察可知其餘各型均可分解。

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

$\theta^2\cdot K$ 不參與同 $L$ 的縮並；相應地，$H^2L$ 不參與同 $K$ 的縮並。$H^3$ 與 $H^2L$ 不參與同 $\theta$ 的縮並。由此，§\,7 的縮並方案得證。

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S\ 16.}\quad\emph{十一、十二、十三、十五階型（系統 III）。}
\end{center}\nopagebreak[4]

\noindent\emph{十一階。} \[
\text{縮並：}\left\{\begin{array}{l}
\theta\cdot K\text{ 與 }L,\\
K,j\text{ 與 }H^2,\\
j\text{ 與 }(\nu\sigma x),\\
f\text{ 與 }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{十二階。} \[
\text{縮並：}\left\{\begin{array}{l}
\theta^3\text{ 與 }L,\\
\theta\text{ 與 }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4.\end{array}
\]

\noindent\emph{十三階。} \[
K\text{ 與 }H\cdot L\text{ 的縮並}.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{十五階。} \[
K\text{ 與 }H^3\text{ 的縮並}.
\]
\noindent\emph{不可化簡型：} \[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

型 $H_{j^3}^2$、$H_{j^4}^2$。由下列關係，以 $L_j^3$ 為化簡子：\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\] 由前幾節的考察可知其餘各型均可分解或可化簡。

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

依照 §\,7 \NFolio{2}{69}的縮並方案以及 §§\,8 至 15 的推論，系統 III 的不可化簡型（共 117 個）至此已經窮盡。

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第四章。\quad 模 $(\varrho,t)$ 的相對完備系統。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 17.}\quad\emph{模 $(ss'u)^4$ 與 $s$ 的型系統的化簡。}
\end{center}\nopagebreak[4]

為構造再高一級的相對完備系統，仿照 §\,7，須關於下一個模 \[
\nu(s)=(ss'u)^4
\] 構造 $s$ 的型系統，並將它同模 $s$ 的相對完備系統中的諸型作縮並。現將證明，若引入模 $(\varrho,t)$ 作為較高的模，則 \[
\begin{array}{ll}
\text{A)}&\text{模 }(ss'u)^4\text{ 成為可化簡的，}\vphantom{\dfrac11}\\
\text{B)}&s\text{ 的系統僅由一個型 }s\text{ 組成。}
\end{array}
\]

A) 模 $(ss'u)^4$ 的化簡直接由公式 (16.)、§\,11 中所得的化簡子 $s_\nu^2$ 得出。由 \[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\] 將 $x$ 向 $\nu_1$ 極化，得到：\srcnumdisplay{(21.)\srcfnmark{*)}}{\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
} 從而得到模 $(ss'u)^4$ 的化簡。

\srcfntext{*)}{由公式 (21.)，應用公式 (10.)c，即得引言註釋中提到的三個九階不變量之間的關係：\srcnumdisplay{(22.)}{\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) 對 \[
Z=(ss'u)^2=\theta(s)
\] 的化簡，以及由此對 $s$ 的型系統的化簡，是依公式 (8.)b、§\,7，以較低型 $g_\nu^2$ 代替型 $Z$ 而得到的；此處還要利用關係 \[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\] \NFolio{2}{70}由公式 (13.)、§\,11，型 $g_\nu^2$ 以化簡子 $s_\nu^2$ 為因子。依公式 (8.) 與 (16.)，有：\[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\] 依公式 (13.)、(14.)、(15.)、(16.)，有：\[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\] 於是 \srcnumdisplay{(23.)}{Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
}

模 $((ss'u)^4,\varrho,t)$ 的相對完備系統因而轉化為模 $(\varrho,t)$ 的相對完備系統；再將它同兩個二次型的已知系統作轉積，便得到絕對完備系統。為構造模 $(\varrho,t)$ 的相對完備系統，由於依公式 (23.)，$s$ 的型系統化簡為型 $s$，我們必須把模 $(s,\varrho,t)$ 的相對完備系統同 $s$ 及 $s$ 的冪作轉積。下文將表明，$s$ 的冪只同系統 I 發生縮並。

\NFolio{2}{71}在同階、同次數的諸型中，我們將這樣一些型定義為「較高型」：它們由模 $(s,\varrho,t)$ 的相對完備系統中的較高型同 $s$ 縮並而來，而同 $s$ 的縮並僅視為原型的極化。這樣，各型的排列次序便唯一確定（參看 §\,1，型列 2）。例如：
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{ 高於 }s_\eta((\theta Hu)^2,s,u)\srcfnmark{*)},
\]\srcfntext{*)}{為使寫法簡短，我們把轉積的項作為系統的型，以代替完整轉積 $[(\theta Hu)^2]_{\widehat{su}}s$。列寫公式時，所有轉積都以其初始項代替；例如，以 $\theta_\eta(\theta Hu)(\theta su)^2$ 代替 $(\theta_\eta(\theta Hu),s,u)^2$。}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ 高於 }(\theta_\eta(\theta Hu),s,u)^2.
\]

我們把所得系統分成四個子系統：\[ \begin{array}{ll} \text{系統 }s_I:&\text{由 }s\text{ 以及 }s\text{ 的冪與系統 I 縮並而成。}\\ \text{系統 }s_{II}:&\text{由 }s\text{ 與系統 II 縮並而成。}\\ \text{系統 }s_{III}:&\text{由 }s\text{ 與系統 III 的各個型（不含積）縮並而成，}\\ &\text{以及由 }s\text{ 與系統 I 和 II 中各取一型的積縮並而成。}\\ \text{系統 }s_{IV}:&\text{由 }s\text{ 與系統 I 和 III、II 和 III、III 和 III 中}\\ &\text{各取一型的積縮並而成。} \end{array} \] 還須指出，從現在起，所有公式均應理解為模 $(\varrho,t)$；從公式 (27.) 起，則均應理解為模 $(\varrho,t,i,J,\text{ 較高的型})$，不再逐次明言。

為進行化簡，我們彙集先前所得的公式：\srcnumdisplay{(24.)}{\begin{aligned}
s_\nu^2&=\frac43i\,a_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,\\
s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\
g&=2s_\vartheta^2-\frac43i\Delta,\\
s_\vartheta^2(\theta su)&=0,\\
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,\quad g_\nu^4=0.
\end{aligned}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：} \[
 s_\nu^2,\quad s_\vartheta^2(\theta su),\quad s_\vartheta^2s_\nu,\quad s_\vartheta^2\theta_\nu
\] 都是化簡子。

\begingroup
\abovedisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S\ 18.}\quad\emph{系統 $s_I$。}
\end{center}\nopagebreak[4]

\[
\text{縮並：}\left\{\begin{array}{l}
s\text{ 與 } f;\ \theta;\ K,j,\Delta;\ f\cdot j,N;\ \Delta\cdot j,\\
s^2\text{ 與 }\theta,K.
\end{array}\right.
\]

\noindent\emph{不可化簡型。}

\noindent 五階：\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent 六階：\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent 七階：\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\qquad}l}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4&\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3&
\text{B)}\ s_j,\\
\cdot&s_k^2&\cdot&\cdot,&
\text{C)}\ (\Delta su),\ (\Delta su)^2.
\end{array}
\]

\noindent 八階：\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent 十階：\[
\text{A)}\ s_j(\Delta su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent 十一階：\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

型列 \[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\Delta su)^3,\quad (Nsu)^3
\] 均以化簡子 $s_\vartheta^2(\theta su)$ \NFolio{2}{73}為因子；對於 $s_j^2$ 與 $(\Delta su)^3$，這是通過把 $j$ 和 $\Delta$ 還原到型列中的較低型而得到的：\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\Delta su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\Delta su)^4+\frac13s_j^2.
\end{aligned}
\] 型 $s_\vartheta^2s_{\vartheta'}$ 與 $s_\vartheta^2s_{\vartheta'}^2$：化簡子為 $s_\vartheta^2(\theta su)$ 與 $\theta_{\vartheta'}$：\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\] 型列 $s_j(\Delta su)^2$：化簡子為 $\Delta_j$ 與 $(\Delta su)^3$。

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

$s$ 在同 $f,j,\Delta,N$ 的縮並中不以冪出現。$f,j,\Delta,N$ 只以同逆步型的積進入縮並；不過，同 $f$ 所成的積仍可關於 $x$ 為二次，同 $\Delta$ 所成的積仍可關於 $x$ 為一次。也就是說，應考察如下型的積：\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{與}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\] 其中 $(\mu,\lambda)$ 表示關於 $x$ 為 $\mu$ 次、關於 $u$ \NFolio{2}{74}為 $\lambda$ 次的型。

$\theta$ 或 $K$ 在同 $s$ 或 $s^2$ 的縮並中，既不以冪出現，也不以同任意型的積出現。事實上，對於含函數行列式 $K$ 的積 $K\cdot\varphi_x$（$\varphi\ne f$ 或 $\theta$），可分解型之間有關係：\[
K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi a u).
\] 至此，上述系統 $s_I$ 的縮並方案即得證明。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 19.}\quad\emph{系統 $s_{II}$。}
\end{center}\nopagebreak[4]

$s$ 同 $\nu;\ H;\ L;\ H^2$ 的縮並。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{6 階} & \text{8 階} & \text{10 階} & \text{12 階}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

型列 $s_\eta(Hsu)$ 與 $s_l(Lsu)$：化簡子為 $s_\nu^2$。

型列 $s_\sigma$：由 $H_\nu s_\nu^2=\dfrac23s_\sigma$ 得到化簡子 $s_\nu^2$。

$(H^2su)^4$ 由公式 (7.)a 分解（參看 §\,11 A）。由此，$(H\cdot L,s,u)^4$ 分解。

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

$s^2$ 不進入同系統 II 的縮並。

$\nu$ 只以同逆步型的積進入縮並；把 $H$ 看作協變式時，它以同型 $(1,\lambda)$、$(2,\lambda)$、$(3,\lambda)$（$\lambda$ 任意）的積進入縮並。

$\sigma$ 與 $(\nu\sigma x)$ \NFolio{2}{75}完全不進入縮並；$L$ 作為函數行列式，也不以積進入縮並（對系統 III 的協變式所作的完全轉積均可化簡）。

系統 I 與 II 的積中只餘下：\[
f\cdot \nu,\qquad \Delta\cdot \nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 20.}\quad\emph{七階型（系統 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ 同 $f\cdot \nu$、$a_\nu$、$a_\nu^2$ 的縮並。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,\quad
s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,\qquad a_\nu s_\nu(asu),\qquad a_\nu^2(asu),\qquad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

由直接同化簡子 $s_\nu^2$ 與 $s_\eta(Hsu)$ 縮並而產生的顯然化簡不再提及；同樣也不再提及同函數行列式所作轉積的分解。

型 $a_\nu s_\nu(asu)^2$ 與 $a_\nu^2s_\nu(asu)^2$：參看公式 (19.)、§\,12；\[
a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\] 型列 $a_\nu^2s_\nu$：化簡子 $s_\vartheta^2(\theta su)$ 由把 $a_\nu^2$ 還原到較低型而得，也就是說，按如下設式對表達式 \[
s_\vartheta^2(a\theta s)(a\theta u),\qquad
s_\vartheta^2(a\theta s)(a\theta u)^2
\] 作雙重化簡：\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\] 此處 $(a_\nu^2b_\nu(abu)=0)$。

由此得到公式：\srcnumdisplay{(25.)}{\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

1) $a_\nu s_\nu(asu)^2$、$a_\nu^2s_\nu$ 是化簡子。

2) 由此得到在 §\,19 中已判定為可化簡的型 $(\Delta su)^3$、$(\Delta su)^4$ 的值；相應的型列 $(agu)^2$ \NFolio{2}{76}亦然，它在同 $\nu$ 縮並時，由於化簡子 $g_\nu$ 而引起雙重化簡。\srcnumdisplay{(26.)}{\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\Delta su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
}

由公式 (24.) 與 (26.)，模 $(i,J)$（參看第 71 頁）：\srcnumdisplay{(27.)}{\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\Delta su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 21.}\quad\emph{八階型（系統 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ 同四階型（系統 III）的縮並。（§\,9。）

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2,s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

$((\vartheta \nu x),s,u)s_\nu$ \NFolio{2}{77}依 §\,3 作為函數行列式上的轉積而分解。

型列 $((\vartheta \nu x),s,u)^2s_\nu$：化簡子為 $s_\nu^2$ 與 $s_\vartheta^2\theta_\nu$：\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\] \[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{（乘積定理。）}
\] 型列 $\theta_\nu s_\nu(\theta su)$：化簡子 $a_\nu s_\nu(asu)^2$ 由下列表達式的雙重化簡得到：\[
a_\nu s_\nu(asu)^2(abu)\quad\text{與}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\] $\theta_\nu s_\nu(\theta su)^3$ 則由 $(agu)^3(abu)(bgu)^3$ 的雙重化簡得到。

型列 $\theta_\nu(\vartheta \nu x)s_\nu$：化簡子 $a_\nu^2s_\nu$ 來自 $\theta_\nu(\vartheta \nu x)s_\nu=a_\nu^2(abu)s_\nu$。

型列 $(\theta_\nu(\vartheta \nu x)^2,s,u)$：對型列 $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$ 中同時屬於型列 $((\vartheta \nu x)su)^2s_\nu$ 與 $\theta_\nu(\vartheta \nu x)s_\nu$ 的諸型作雙重化簡。

型 $(\theta_\nu(\vartheta \nu x),s,u)$ 作為函數行列式 $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$ 上的一次轉積而分解。

型 $((\vartheta \nu x)^2,s,u)^4$：對表達式 $(a\A u)^2(\A su)^4$ 作雙重化簡；也可依據公式 (27.) 對 $(\theta gu)^4$ 作雙重化簡，仿照 $(j\eta x)^4$ 的化簡（§\,12 C）。

雙重化簡給出公式：\srcnumdisplay{(28.)}{\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2,\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
} （對應於 $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$）。

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

1) $\theta_\nu(\vartheta \nu x)s_\nu$、$(\widehat{\vartheta \nu}su)(\theta su)s_\nu$、$\theta_\nu(\widehat{\vartheta \nu}su)^2$、$(\widehat{\vartheta \nu}su)^2(\theta su)^2$ 是化簡子。

2) 四階型中的 $(5,\lambda)$、$(6,\lambda)$ \NFolio{2}{78}等不進入同 $s^2$ 的縮並。

3) 對型列 $(\theta gu)^2$，由 (27.) 並計及本節的化簡，得到如下公式：\srcnumdisplay{(29.)}{\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4=0.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 22.}\quad\emph{九階型（系統 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ 同五階型（系統 III）及積 $\A\cdot \nu$ 的縮並（§\,10）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\] \[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3,s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\] \[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\] \[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2,s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

\NFolio{2}{79}A) 這些化簡由 §\,21 的化簡經一次縮並直接得到。型列 $K_\nu s_\nu(Ksu)^2$ 以化簡子 $a_\nu s_\nu(asu)^2$ 與 $\theta_\nu s_\nu(\theta su)^2$ 為因子。由此，較高型 $K_\nu^2(Ksu)^2$、$K_\nu^2(Ksu)^3$ 按如下設式分解：\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) 型列 $(j\nu x)^2s_\nu$：化簡子 $a_\nu^2s_\nu$ 來自 \[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\] $((j\nu x)^3,s,u)^2$：化簡子 $a_\nu^2s_\nu$ 來自 \[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) 型 $\A_\nu(\A su)^2$ 與 $s_\nu(\A su)^2$：由公式 (27.)a 得化簡子 $g_\nu$。

型 $\A_\nu s_\nu$：1) 由 $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$ 得化簡子 $a_\nu^2s_\nu$；

2) 依公式 (27.)a，通過表達式 $(\A s\widehat{\nu x})^2$ 的雙重化簡而分解。

由此，較高型 $a_\eta s_\eta$ 分解。

D) 型列 $(aHu)^2s_\eta(asu)$：化簡子 $a_\nu s_\nu(asu)^2$ 由對型列 $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$ 作雙重化簡得到；$(aHu)^2s_\eta(asu)^2$ 的化簡由 $a_\nu s_\nu(asu)^2$ 與 $a_\nu s_\nu(asu)^3$ 得到。由此得到 $(a_\eta,s,u)^4$ 的化簡。

型列 $a_\eta(aHu)s_\eta$：化簡子為 $a_\nu^2s_\nu$；$a_\eta^2s_\eta$ 通過表達式 $(\A s\widehat{\nu x})^3$ 的雙重化簡得到，因為 $a_\eta^2s_\eta$ 並非由型 $a_\eta(aHu)s_\eta$ 的可化簡項 $a_\nu^2s_\nu(\nu\nu_1x)$ 經縮併產生。

型列 $(a_\eta^2su)^2$：化簡子 $a_\nu^2s_\nu$ 來自 \[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\] 型 $(a_\eta(aHu),s,u)$ 作為函數行列式上的轉積而分解。

由此得到化簡公式：\srcnumdisplay{(30.)}{\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots
\quad 0=a_\eta^2s_\eta.
\end{aligned}
}

\noindent\NFolio{2}{80}\emph{推論：}

1) $(j\nu x)^2s_\nu$、$\A_\nu s_\nu$、$\A_\nu(\A su)^2$，以及因而 $N_\nu(Nsu)^2$、$(aHu)^2(asu)s_\eta$、$a_\eta(aHu)s_\eta$、$a_\eta^2(Hsu)^2$，都是化簡子；$a_\eta s_\eta$ 是可分解型，並在所有一次和二次縮並下化為可分解型。

2) 五階型中的 $(5,\lambda)$、$(6,\lambda)$ 等不進入同 $s^2$ 的縮並。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 23.}\quad\emph{十階型（系統 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ 同六階型（系統 III）的縮並（§\,11）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

A) 型 $((\vartheta^2\nu x)^3,s,u)^2$、$((\vartheta^2\nu x)^3,s,u)^3$ 分解：\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\] 其餘諸型或者以化簡子為因子，或者是同可分解型的一次縮並。

B) 化簡子為 $a_\nu^2s_\nu$ 與 $(\widehat{j\nu}su)s_\nu$。

C) 1. 型列 $(\theta Hu)^2s_\eta$：a) 化簡子為 $(aHu)^2(asu)s_\eta$；b) 對型列 $(\theta gu)^3g_\nu$ 與 $g_\nu(agu)^3(bgu)^2(abu)$ 作雙重化簡。

由此得到較高型 $(\theta_\eta su)^3$、$(H_\vartheta(\theta Hu),s,u)^3$ 與 $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$ 的化簡［後一型用來代替 $(H_\vartheta su)^4$］。

2. $((\vartheta\eta x),s,u)^4$：化簡子為 $(a_\eta su)^4$。

3. $((\vartheta\eta x)^2,s,u)^3$：化簡子 $s_\vartheta^2s_\nu$ 來自 $(\widehat{\vartheta\eta}su)^2(Hsu)$。型 $(\vartheta\eta x)s_\eta$、$(\vartheta\eta x)^2s_\eta$、$((\vartheta\eta x)^2,s,u)^2$、$\theta_\eta s_\eta$ \NFolio{2}{81}通過同可分解型 $a_\eta s_\eta$ 縮並而分解。

4. 型列 $H_\vartheta(\theta Hu)s_\eta$、$\theta_\eta(\theta Hu)s_\eta$、$H_\vartheta(\vartheta\eta x)s_\eta$、$\theta_\eta(\vartheta\eta x)s_\eta$：化簡子為 $a_\eta(aHu)s_\eta$ 與 $a_\eta^2s_\eta$。

型列 $(\theta_\eta(\vartheta\eta x),s,u)^2$：化簡子為 $a_\eta^2(Hsu)^2$［但 $(\theta_\eta^2(\theta Hu),s,u)^2$ 除外，因為它由項 $a_\eta^2(bsu)(Hsu)$ 經縮併產生］。

5. $(H_\vartheta(\vartheta\eta x),s,u)$、$(H_\vartheta(\vartheta\eta x),s,u)^2$：對 $a_\eta(aHu)s_\eta(abu)$ 與 $g_\vartheta(\theta gu)g_\nu$ 作雙重化簡。

型列 $(H_\vartheta(\vartheta\eta x),s,u)^3$：化簡子為 $((\vartheta \nu x)^2,s,u)^2s_\nu$。

6. $(H_\vartheta(\theta Hu),s,u)$ 依 §\,3. 2), c)，通過同可分解型 $(\theta_\nu(\vartheta \nu x),s,u)$ 作一次縮並而分解；也就是說，通過對較低的可分解型 $(H_\vartheta su)^2$ 作雙重化簡：\srcfn{*)}{符號 $\equiv$ 表示略去了較低次數型的積。} \[
\begin{aligned}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{aligned}
\] 依 \NFolio{2}{82}1. 與 5. 作雙重化簡，得到公式：\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle
\begin{aligned}
0={}&\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)\\
&-\frac54\theta_\eta(\theta Hu)^2(\theta su)-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2,
\end{aligned}\\[0.55em]
(31.)&\displaystyle 0=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad
0\equiv H_\vartheta(\widehat{\vartheta\eta}su)(Hsu)-4\theta_\eta^2(Hsu).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{推論：}

1) $(\theta Hu)^2s_\eta$、$H_\vartheta(\theta Hu)s_\eta$、$\theta_\eta(\theta Hu)s_\eta$、$H_\vartheta(\vartheta\eta x)s_\eta$、$\theta_\eta(\vartheta\eta x)s_\eta$、$(H_\vartheta(\vartheta\eta x),s,u)$、$(\theta_\eta(\vartheta\eta x),s,u)^2$ 是化簡子。

2) $s^2$ 不進入同六階型中的 $(5,\lambda)$ 等的縮並。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 24.}\quad\emph{十一階型（系統 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ 同七階型（系統 III）的縮並（§\,12）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\] \[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\] \[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

\NFolio{2}{83}A) 通過同以符號 $\theta\cdot H$ 表示的相應諸型作一次縮並而化簡或分解。

$(K_\eta(KHu)^2,s,u)$ 與 $(K_\eta(KHu)^2,s,u)^2$：依 §\,3. 2), a)，通過同 $K_\nu^2(Ksu)$、$K_\nu^2(Ksu)^2$ 縮並而分解。

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$：依 §\,3. 2), b)，由可分解型 $K_\nu^2(Ksu)^3$ 分解。

B) 型列 $(j\eta x)s_\eta$：化簡子為 $(j\nu x)^2s_\nu$。

型 $H_j(\widehat{j\eta}su)(Hsu)$：化簡子為 $(j\nu x)(\widehat{j\nu}su)^2$。

型 $H_j(j\eta x)(Hsu)$：通過用化簡子 $(j\nu x)^2s_\nu$ 化簡可分解型 $((j\eta x)^2,s,u)^2$（公式 (18.)a）而分解：\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\] C) 化簡子為 $\D_\nu s_\nu$ 與 $\D_\nu(\D su)^2$。

D) 通過同以符號 $f\cdot H$ 表示的相應諸型作一次縮並而化簡和分解。

E) 由 (30.)c 得到可分解型列 $(a_\sigma su)^2$ 的化簡：\[
\begin{aligned}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{aligned}
\]
\noindent\emph{推論：} $s^2$ 不進入同七階型的縮並。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 25.}\quad\emph{十二、十三、十四、十五階型（系統 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ 同八、九、十、十一階型（系統 III）的縮並（§§\,13--16）。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：}

\noindent 十二階。\[
\begin{adjustbox}{max width=0.98\linewidth}
$\displaystyle
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{A)}&
\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
&
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\\[1.0em]
\text{C)}&
\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
&
\end{array}$
\end{adjustbox}
\]
\noindent\emph{化簡：} \NFolio{2}{84}由直接同化簡子或可分解型縮並而產生的化簡不再提及。

B) $((aHu)H_j,s,u)$ 與 $(a_\eta(aHu)H_j,s,u)$ 作為函數行列式上的轉積而分解。

$(a_\eta(aHu)H_j,s,u)^2$ 的分解：對可分解型 $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$（§\,13 C）作雙重化簡：\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) 由公式 (31.) 得到可分解型 \[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{與}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\] 即積 $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ 與 $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$ 的化簡：\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle 0\equiv\theta_\nu^2(\theta su)^2(Hsu),\qquad
0\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\[0.55em]
&\displaystyle 0\equiv a_\nu^2(asu)^2(bHu)^2(bsu)+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\[0.55em]
(32.)&\displaystyle 0\equiv\theta_\nu^3(\theta su)(Hsu)^2
\quad\hbox{由 }0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\\[-0.05em]
&\displaystyle\hfill(\hbox{化簡子 }a_\eta^2(Hsu)^2).
\end{array}
\]

\noindent\emph{不可化簡型。}

\noindent 十三階。\[
\begin{array}{rl}
\text{A)}&((KLu)^3,s,u)^2;\ ((KLu)^3,s,u)^3,\\[0.25em]
\text{B)}&(L_jsu)^2,\\[0.25em]
\text{C)}&((aH^2u)^3,s,u)^2.
\end{array}
\]
\noindent 十四階。\[
\begin{array}{rl}
\text{A)}&((aLu)^2L_j,s,u)^2,\\[0.25em]
\text{B)}&((\theta H^2u)^3,s,u)^2.
\end{array}
\]
\noindent 十五階。\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{化簡：} $(K_l(KLu)^3,s,u)^2$、$(H_\vartheta(\theta H^2u)^3,s,u)$、$((K,H\cdot L,u)^5,s,u)$ 依 §\,3. 2), c) 分解；也就是說，同時考察可分解型 $(K_l(KLu)^2,s,u)^3$、$(H_\vartheta(\theta H'u)^2,s,u)^2$、$((K,H\cdot L,u)^4,s,u)^2$。

\noindent\emph{推論：} $s^2$ 不進入同系統 III 的各個型的縮並。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 26.}\quad\emph{系統 $s_{IV}$。}\end{center}\nopagebreak[4]
\noindent 1) \emph{$s$ 同系統 I$\cdot$III 的縮並。}

\noindent\emph{化簡：} 依前幾節的化簡（$(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}等），型 $(0,\lambda)$、$(1,\lambda)$、$(2,\lambda)$ 不容許同時作 I 與 III 的縮並；因此依 §\,18，為構造系統 $s_{IV}$，$f,\D,N$ 不以積進入縮並。

$j$ 不進入縮並，因為依同樣的化簡，與關於 $j$ 逆步的縮並 \[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{等等}
\] 相對應的是關於 $j$ 同步的縮並：\[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{等等}
\]

\noindent 2) \emph{$s$ 同系統 II$\cdot$III 的縮並} 也就是說，$s$ 同 $H\cdot(1,\lambda)$、$H\cdot(2,\lambda)$、$H\cdot(3,\lambda)$ 的縮並。

\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\[0.25em]
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4.\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4.\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\[0.25em]
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\[0.25em]
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{化簡：} $\nu$ \NFolio{2}{86}與 $j$ 類似，不進入縮並。

B) 與 D)。$(a_\nu^2\cdot H,s,u)^4$ 和 $(\theta_\nu^2\cdot H,s,u)^4$ 由公式 (27.)c) 與 (29.)c) 分解，並須計及 $(gHu)^2=-\frac13s\cdot\sigma$：\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\] 由此，$(a_\eta(aHu)\cdot H,s,u)^4$、$(\theta_\eta(\theta Hu)\cdot H,s,u)^4$ 分解。

$(\theta_\nu^2\cdot H,s,u)^3$、$(\theta_\nu^3\cdot H,s,u)^3$，以及由此 $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$，依 §\,25 十二階型 C) 分解。

\noindent 3) \emph{$s$ 同系統 III$\cdot$III 的縮並}，也就是說，$s$ 同系統 III 中如下型的縮並：\NFolio{2}{87}\[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad
(1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{不可化簡型：} \[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.45em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,\\[0.25em]
&((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{化簡：}

在符號 $\nu$ 與 $f$ 中階數相同時，積 II$\cdot$III 應視為高於積 III$\cdot$III。

這些化簡一部分由積之間的關係（合衝）產生，一部分則通過以相應的可分解型代替這些積，並化簡這些型同 $s$ 的縮並而產生。（含逆變式的積一律略去，因為它們會轉化為積。）

A) $f$ 為二次，符號 $\nu$ 為任意階。依 §\,11 公式 (12.)，並經類似計算，有：\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*} 由此得：\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(\text{由 }3)),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(\text{由 }2)),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(\text{由 }1)),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(\text{由 }1)),\\
\end{align*} \[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{（由 7)），}
\] \begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(\text{由 }5)\text{ 與 }6)),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{由公式 (30.) b)}).
\end{align*} 對 \[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\] 的化簡（公式 \NFolio{2}{88}(31.) 與 (32.)），連同公式 1) 至 11)，給出 $s$ 同如下各積縮並時的全部化簡：這些積關於符號 $f$ 為二次，而關於 $\nu$ 為任意階。

B) 符號 $f,\theta,j$ 中每次取兩個所成的積；$\nu$ 為任意階。依公式 (17.)、(18.)、(20.) 並經直接計算，有如下關係：\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{（直接計算，與 A 1) 類似）。}
\] 由此得：\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{（由 1) 與 A 6)），}
\] \begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{（由 3)、4) 與 A 8)），}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{公式 (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\text{由 }\theta_\nu^2(\theta\theta'\widehat{\nu_1x})\text{ 出發，推導與 }6)\text{ 類似}].
\end{align*} 由此得：\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(\text{由 }6)),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(\text{由 }8)),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(\text{由 }7)\text{ 與 }8)),
\end{align*} \[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{（公式 (18.)），}
\] \begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{公式 (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S\ 13. C)).
\end{align*} \NFolio{2}{89}這些公式一直推導到諸積可以極化為止；也就是說，縮並只會產生\emph{一個}新積，這是因為
\begin{center}
\begin{tabular}{rl}
a)&積同自身的縮並可化簡，\\
b)&縮並所產生的其餘積可化簡
\end{tabular}
\end{center}
或導向逆變式（參看 §\,3. 2), a) 與 b)）。

公式 1) 至 5) 給出 $s$ 同由 $a_\nu\cdot\theta_\nu$ 經縮併產生的積作縮並時的全部化簡，

公式 6) 至 10) 給出由 $a_\nu\cdot\theta_\nu^2$ 經縮併產生的諸積的化簡。

依 §\,24 A)，並計及公式 6) 至 10)，$s$ 同由 $a_\nu^2\cdot\theta_\nu$ 產生的諸積的縮並均分解。

有：\begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*} 化簡子 \[
 ((j\eta x)^2,s,u)^3
 \ [\hbox{由 }(\vartheta\eta\widehat{su})^2(Hsu).\ \S\ 23.\ C\ 3)],
\] \[
(H_j(j\eta x),s,u)^2\ [\S\ 24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S\ 24,\ C],
\] \[
(a_\sigma su)^2\ [\S\ 24,\ E]
\] 連同公式 11) 至 14)，給出由 $a_\nu\cdot\theta_{\nu_1}^3$、$a_\nu^2\cdot\theta_{\nu_1}^2$、$a_\nu^2\cdot\theta_{\nu_1}^3$ 產生的全部積的化簡。

以上計算可以概括為如下\emph{結論}：

相對完備系統 $\modu{(\R,t)}$ 由以下 331 個型與子系統組成；我們隨後還將它們按表格排列列出：\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{個型}\\
\text{系統 I}&6\ \text{個型}\\
\text{系統 II}&5\ \text{個型}\\
\text{系統 III}&117\ \text{個型}
\end{array}
\right\}
\quad
\begin{gathered}
\text{模 }(s,\varrho,t)\text{ 的相對完備系統}\\
[\text{\Go{\Here-table-1}{見表 I}}].
\end{gathered}
\] \[
\left.
\begin{array}{lr}
s&1\ \text{個型}\\
\text{系統 }s_I&35\ \text{個型}\\
\text{系統 }s_{II}&9\ \text{個型}\\
\text{系統 }s_{III}&125\ \text{個型}\\
\text{系統 }s_{IV}&32\ \text{個型}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{見表 II}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries 表 I（見第 90 頁）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方橫行中的數字表示關於 $x$ 的次數，最左側豎行中的數字表示關於 $u$ 的次數。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries 表 I（見第 90 頁）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方橫行中的數字表示關於 $x$ 的次數，最左側豎行中的數字表示關於 $u$ 的次數。）\end{center}
\endgroup
\end{landscape}

\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 表 II（見第 90 頁）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方橫行中的數字表示關於 $x$ 的次數，最左側豎行中的數字表示關於 $u$ 的次數。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 表 II（見第 90 頁）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方橫行中的數字表示關於 $x$ 的次數，最左側豎行中的數字表示關於 $u$ 的次數。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries 表 II（見第 90 頁）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上方橫行中的數字表示關於 $x$ 的次數，最左側豎行中的數字表示關於 $u$ 的次數。）\end{center}
\endgroup
\end{landscape}

\PaperStart{3}{1910}{關於 n 個變量的型的不變量理論}\NFolio{3}{101}

\setcounter{footnote}{0}

\begin{center}
{\Large\bfseries 3. 關於 $n$ 個變量的型的不變量理論\srcfn{1)}{1909 年在薩爾茨堡自然科學家集會上所作的報告。}}\par
\vspace{1.2em}
埃米·諾特（埃爾朗根）\par
\medskip
Jahresbericht d. DMV 19 (1910)，第 101--104 頁
\end{center}

\vspace{1em}
在 $n$ 個變量的型的射影不變量理論中，主問題已經解決：型系統的有限性已經得到證明。然而，還有一系列進一步的問題並未被處理，即那些涉及研究型之間聯繫的方法的問題。我願意簡短地報告我在這些問題上得到的結果；但為清楚起見，我先在已知的三元領域中概述這些問題。

\protect\Example{97}\leavevmode\NFolio{3}{102}我首先想到的是符號方法的兩個基本定理：其一，所有不變構成式都可以用符號表示；其二，所有存在於不變量之間的關係，都由少數符號恆等式的逐次應用得到。因此，符號方法給出全部關係，而不必離開不變量的領域。\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. §\,6. (Leipzig, Teubner, 1889.)} 建立在這些定理之上的，是生成型的各種過程、符號性的縮並過程以及非符號性的微分過程、級數展開理論，等等。在這裡我還應提到我在博士論文中證明的一個定理，\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. §\,1. (Crelle's Journal 第 134 卷, 1908.)} 即所有縮並都可以由兩種可能的「同步」縮並逐次應用而生成；對於符號乘積 $s_x t_x u_\sigma u_\tau$，這裡所謂的兩種縮並，是指 $(stu)$ 與 $(\sigma\tau x)$。在這個定理之上，可以像在二元領域中那樣建立化簡子的理論以及型系統化簡的理論；我在博士論文中已經說明了這一點。

現在轉到 $n$ 元領域時，甚至符號方法的第一個定理也只在有條件的意義下成立。眾所周知，已經在四元型中，除點座標與平面座標 $x$ 和 $u$ 之外，還出現線座標 $p_{ik}$，即由兩行點座標形成的子行列式。類似地，在 $n$ 元領域中有變量行 $p_\varrho$，其各個元素是由 $\varrho$ 行 $x$ 形成的子行列式；也有符號行 $S^\varrho$，其元素像由 $\varrho$ 行與 $u$ 同步的行 $s$ 形成的子行列式那樣運作。由行列式給出的符號表示，只在把符號行 $S^\varrho$ 分解為行 $s$ 並把這些行分配到不同的行列式中時才已知成立；只有那些依賴於 $S^\varrho$ 的行列式組合才有真正意義。但哪些行列式組合具有這種性質並不能一覽而知；由此，三元領域中提到的所有其他定理也就失效了。

我現在要陳述一個簡單原則；藉助它可以得到\emph{顯含行 $S^\varrho$ 的符號表示}，並由此也重新獲得其餘定理。這是熟知的對應矩陣定理的一個應用：「每一個變量行 $p_\varrho$ 都與另一個行 $q_{n-\varrho}$ 一一對應；後者的各個元素是由 $n-\varrho$ 行 $u$ 形成的子行列式，而這些行通過方程 $(u\mid x)=0$ 與 $\varrho$ \NFolio{3}{103}行 $x$ 相聯繫。」相應地，每一個符號行 $S^\varrho$ 都配以另一個 $S_{n-\varrho}$，它的行為彷彿由 $n-\varrho$ 行與 $x$ 同步的行組成。這個定理還容許一個適合應用的第二表述：「對於每一個矩陣積 $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$\srcfn{1)}{也就是說，對於由 $\varrho$ 行 $v$ 組成的矩陣和由 $\varrho$ 行 $y$ 組成的矩陣，取相應行列式乘積之和。}，若第二個矩陣的行與第一個矩陣的行逆步，則有一個行列式與之對應；反過來，每一個行列式也可以變換為具有預先指定行數 \protect\Example{59}$\varrho$ 的矩陣積。」於是，行列式與矩陣積表現為完全等價，符號方法的第一個定理獲得如下形式：「所有不變構成式都可以由矩陣積作符號表示。」由兩個符號行 $S^\sigma$, $T^\tau$，藉助變量行，現在很容易形成\emph{顯含}這些符號行的矩陣積，從而表示形如 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ 的不變構成式，即：\srcnumdisplay[3.2em]{(1)}{\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
  \qquad (\lambda=1,2\ldots\tau\ \text{或}\ n-\sigma).
}

\noindent 更重要的是逆命題：\emph{所有不變構成式都能顯式地由矩陣積表示}，因此上述過程就是二元和三元縮並過程的推廣。為了證明這個逆命題，必須把符號方法的第二個定理轉移到 $n$ 元領域；也就是說，必須建立所有獨立不可分解的恆等式的全體，在這些恆等式中所有行 $S^\varrho$, $p_\varrho$ 都被看作不可分解的。這些恆等式來源於只含行 $x$ 與 $u$ 的已知恆等式，\srcfn{2)}{E. Pascal, Memorie d. R. Acc. d. Lincei. (4) 5 (1888), 第 375 頁.} 其方式是用矩陣的若干乘積定理取代行列式的乘積定理，並且恰恰藉助這些乘積定理把不同的矩陣積合併為一個矩陣積。這樣得到兩個對偶公式；這裡只給出其中一個：\srcnumdisplay[3.2em]{(2)}{\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
}

這些公式中唯一包含的特殊化，即出現一個行 $x$，是不可避免的；因為對於完全一般的符號行與變量行，我們會得到一個「分解恆等式」，即一個把行 $p_\varrho$ 分解為各個行 $x$ 的恆等式。分解恆等式最簡單的特殊情形，Clebsch 已在他的「Fundamentalaufgabe \NFolio{3}{104}der Invariantentheorie」中用於導出級數展開中的基本協變式。藉助這些恆等式------它們調解從非顯式行列式表達式到矩陣積的過渡------事實上可以證明，所要求的顯式符號表示正是由矩陣表示得到的。

對於縮並過程，卻有一個與三元領域完全類似的定理；化簡定理也同樣可以以類似方式建立起來。如果在 (1) 中把數 $\lambda$ 稱為縮並的缺陷，並稱 $\sigma=\tau$ 的縮併為同步縮並，\emph{那麼所有縮並都可以由缺陷為 1 的同步縮並逐次應用而生成}。這個定理的證明本質上基於這樣一個事實：最一般的型可以由「正規型」代替；所謂正規型，就是在應用所有不變微分運算時恆等為零的型。在四元領域中，這後一事實已由 Mertens\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. 第 98 卷, 1889.} 證明；我們對於最一般微分運算的知識------眾所周知，它們是把縮並過程中的符號行替換為微分符號而產生的------使我們能夠藉助分解恆等式，幾乎逐字地把 Mertens 的證明轉移到 $n$ 元領域。

\PaperStart{4}{1911}{關於 n 個變量的型的不變量理論}\NFolio{4}{118}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 關於 $n$ 個變量的型的\\
不變量理論\footnote{參見向薩爾茨堡自然科學家大會提交的一則簡短通訊。Jahresbericht d. deutsch. Math.-Vereinigung. 第 19 卷, 第 101 頁。}}\par
\vspace{0.5em}
\emph{埃米·諾特}小姐（埃爾朗根）\par
\medskip
\rule{0.22\linewidth}{0.4pt}\par
\vspace{0.7em}
Journal f. d. reine u. angew. Math. 139 (1911)，第 118--154 頁
\end{center}

\begin{center}
\textbf{引言。}
\end{center}
在 $n$ 個變量的型的射影不變量理論中，一旦越出二元和三元領域，與主問題------型系統有限性的證明------相鄰接的問題幾乎還沒有被處理。這些問題涉及型之間的相互依賴關係，以及控制這種型間聯繫的方法。正如在二元和三元領域中已經完全證明的那樣，這些方法本質上依賴於 Study 稱為「符號方法的基本定理」的兩個定理，即型的符號可表示性定理與符號恆等式定理。\footnote{E. Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. §\,6. 關於這些基本定理也出現在特殊變換群的不變量理論中，參見 Study, \emph{Das Apollonische Problem} (Math. Ann. 第 49 卷 [1897]) 以及 \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, 第 10 卷 [原文：1] [1909]).} 後一個定理說，在整不變構成式之間存在的一切關係，都是由少數符號恆等式的逐次應用得到的；因此，符號方法並且只有符號方法，能在不離開不變量領域的情況下認識型之間的聯繫。

Gordan 在他的埃爾朗根綱領中\footnote{P. Gordan, Über das Formensystem binärer Formen, 第 46 頁 (Leipzig, Teubner, 1875).} 已經指出，向 $n$ \NFolio{4}{119}個變量過渡的困難在於：符號方法的第一個定理不再以其一般形式成立。在 $n$ 元領域中，眾所周知，會出現較高階變量行 $p_\rho$\footnote{記號見 §\,1。}，並且相應地出現較高階符號行 $S^\rho$；無論是像 Clebsch 最初那樣\footnote{A. Clebsch, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, 第 XVII 卷, 1872).} 從含有任意多個行 $p_\rho$ 的型出發，還是按照 F. Deruyts 與 A. Capelli\footnote{參見 A. Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), §\,22--24 以及那裡所引文獻。} 從只含任意多個同步行 $x$ 的型出發，都會到達這些行。顯含行 $p_\rho$, $S^\rho$ 的符號表示\footnote{「顯式表示」的較精確定義見 §\,2。} 並不存在；必須把 $p_\rho$, $S^\rho$ 分解為各個行 $x$ 以及與之逆步的行 $s$，再把這些行分配到不同的行列式中。確實，可以藉助微分條件（參見公式 (19.)）來檢驗一個給定的行列式組合是否只依賴於行 $p_\rho$, $S^\rho$；但這樣做並不能概覽不變構成式的全體以及生成它們的過程。\footnote{Study 所作的一個在計算上很有價值的符號學發展（由 F. Engel 通報，Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, 第 126 頁；四元領域見 E. Study, \emph{Geometrie der Dynamen}, 第 135 頁）在我們的意義下也不是顯式表示。例如，它很難導向生成這些型的非符號微分過程。}

下面我們將在 §§\,2 和 6 中說明，藉助「對應矩陣定理」\footnote{除 Graßmann 1862 年的 Ausdehnungslehre 第 112 號外，最早見 A. Brill, über zwei Berührungsprobleme, §\,2 (Math. Ann. 第 4 卷, 1871).}，通過用「矩陣積」表示來取代行列式表示，第一個基本定理如何恢復其一般性。在 §\,2 中證明，每一個顯含行 $S^\rho,p_\rho$ \NFolio{4}{120}的矩陣積都是基型的一個不變構成式；而 §\,6 中給出的逆命題------每一個不變構成式都可以顯式地由矩陣積表示------只有通過第二個基本定理的轉移（§§\,3--5）才得以實現。

對於只含變量行 $x$ 的型，這個定理是已知的。\footnote{E. Pascal, Giorn. di mat. 26 (1888), 第 33, 102 頁; Rendic. d. Accad. d. Linc. (4) 4 (1888), 第 119 頁; 同刊 Mem. (4) 5 (1888), 第 375 頁.} 一般問題，即建立把所有行 $S^\rho,p_\rho$ 視為不可分解時的不可分解恆等式全體，是由 Study 提出的；\footnote{「Methoden \ldots{}」, 第 204 頁, 注 17).} 同時，他把出現的恆等式數目看作 $n$ 元領域中方法困難程度的一種度量。既然現在可以把所有恆等式合併在一個公式 (36.) 中，這一困難至少被壓縮到最小。在應用中，經常出現的卻是 (36.) 的若干突出的特殊情形，例如 (20.)、(21.)，其特徵在於它們不必代入新行便容許顯式表示；或者公式 (31.)，稱為「分解恆等式」，因為在其中一行 $p_\rho$ 似乎被分解為若干行 $y$。

\protect\Example{96}在這兩個基本定理之上，進一步的理論便可以容易地建立起來。第一個定理直接給出生成型的過程，即符號縮並過程和非符號微分過程，\footnote{在論文 「Invariante Gebilde von Nullsystemen」 (Sitzungsber. d. Ak. d. Wiss. Wien, 第 97 卷, 第 IIa 部, 1888) 中，Mertens 通過另一條不能直接推廣的路徑得到了四元縮並過程。那裡出現的 6 個行 $S^2$ 的交錯不變量，與我們這裡應用一次代換 (11.) 所產生的不變量，相差一個由偶不變量構成的聚合。四元縮並過程的一個特殊情形也見於 P. Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. 第 56 卷, 1903).} 而分解恆等式則在這些過程中消去所有等價的過程（§\,6）。對微分過程的認識進一步給出「正規型」概念向 $n$ \NFolio{4}{121}元領域的轉移；並且藉助 Mertens\footnote{F. Mertens, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. 第 98 卷. 第 IIa 部. 1889.)} 在四元領域給出的證明方法，得到一個定理：一個不變構成式系統可以由一個等價的正規型系統代替（§\,7）。在後一假設下，我在博士論文中\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (本刊第 134 卷, 1908)} 證明了三元縮並過程可以由兩個基本縮並逐次應用而生成。在這個定理以及級數展開理論的基礎上，我又引入「型列」概念，發展了型系統的主要化簡定理。完全類似地，在 $n$ 元領域中，縮並過程可以由 $n-1$ 個基本縮並生成（§\,8），並且可以建立化簡定理（§\,9）。

\paragraph{附記。} 在薩爾茨堡通報之際，維也納的 E. Müller 教授提醒我注意，本論文所依據的矩陣積計算，在原則上與 Graßmann 擴張論的演算相同。\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Ersten Bandes zweiter Teil: Die Ausdehnungslehre von 1862. In Gemeinschaft mit H. Graßmann d. Jüngeren herausgegeben v. Fr. Engel (Leipzig, Teubner 1896).} 的確，Graßmann 的「組合積」 $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ 可以看作由這些行給出的矩陣（參見 §\,2）；更具體地說，「遞進積」就是由這些行本身組成的矩陣，「逆進積」是由所配行 $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$ 組成的矩陣；而對應於「混合積」的矩陣，則在若干行 $S$ 通過代換 (9.) 合併為新的行 $P,Q$ 時產生。我們的「所配行」對應於 Graßmann 的「補」，我們的「矩陣積」對應於「階數為 0 的混合積」。

在這種對應下，1862 年 Ausdehnungslehre 第 113 號給出的展開，便與我們公式 (32.) 的對偶公式相同。在特殊情形 $\rho=1$ 下，(32.) 化為 (17.)，對偶公式化為 (\NFolio{4}{122}16.)。Müller\footnote{E. Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; 第 118 卷. 第 IIa 部. 1909 年 7 月), 定理 16 和 18.} 最近正是從 Graßmann 展開的這些特殊情形導出了上面提到的恆等式 (20.)、(21.)。

與 Graßmann--Müller 的推導相比，我們的推導同時還給出了恆等式完備性的證明；對於這裡所考察的問題，這一點似乎是本質所在。而且，我們的推導從 (20.)、(21.) 進一步到達最一般的不可分解恆等式 (36.)；這些恆等式此前似乎尚未被注意到。

\section*{§\,1. 記號和定義。已知結果概述。}
照通常做法，我們用變量行 $x$ 表示元素行 $x_1,x_2,\ldots,x_n$；類似地，用變量行 $p_\rho$（$\rho=1,2,\ldots,n-1$）表示 $\binom n\rho$ 個元素 $p_{i_1i_2\ldots i_\rho}$ 組成的行，其中 $p_{i_1i_2\ldots i_\rho}$ 表示由 $\rho$ 行 $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$ 組成的矩陣所形成的 $\binom n\rho$ 個行列式，\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n)
\] 按照對應矩陣定理，\footnote{例如參見 Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, 第 I 卷, 第 99 頁.} 每一個行 $p_\rho$ 都通過下列對該行每個元素有效的關係，一一對應地配以第二個行 $q_{n-\rho}$：\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1}
\end{equation} 其中 $i$ 和 $j$ 各自按順序排列，並且合在一起構成數 1 到 $n$ 的一個完全排列。行 $q_{n-\rho}$ 由 $\binom n\rho$ 個 $(n-\rho)$ 階行列式 $q_{j_1j_2\ldots j_{n-\rho}}$ 組成，這些行列式由 $n-\rho$ 行 $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$ 組成的矩陣形成，而這些行與 $x$ 逆步。這些行滿足 $\rho\cdot(n-\rho)$ 個條件方程：\begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2}
\end{equation} 我們將假定它們按 Clebsch\footnote{前引文 §\,5。} 的方式歸一化，使得在 \NFolio{4}{123}(1.) 中本來會出現的比例因子等於一。

按照 Clebsch\footnote{前引文 §\,12。}（也同樣按照 F. Deruyts 和 A. Capelli 後來的研究，參見引言），最一般的型可以化歸為這樣的型：對於 $n-1$ 種行 $p_\rho$ 中的每一種，至多隻含一個；因而它們可以用符號表示為 \begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3}
\end{equation} 其中，類似於 (2.)，我們置 \[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\] 由於行 $p_\rho$ 的元素之間存在非線性的恆等關係，符號行 $S^\rho$ 可以被歸一化，使其滿足完全相同的恆等式；因此它們的行為就像由一個 $\rho$ 行矩陣的行列式組成，而該矩陣的行 $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ 與 $x$ 逆步。\footnote{Clebsch, 前引文 §\,4。} 因而，每一個行 $S^\rho$ 都可以通過關係 \begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4}
\end{equation} 一一對應地配以另一個 $S_{n-\rho}$，其中 $i$ 與 $j$ 仍各自按順序排列，並且恰好窮盡數 1 至 $n$。行 $S_{n-\rho}$ 的元素 $S_{i_1i_2\ldots i_{n-\rho}}$ 的行為，像是由 $(n-\rho)$ 行 $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ 形成的行列式；這些行與 $x$ 同步，而行 $s$ 與 $\sigma$ 之間由 $\rho\cdot(n-\rho)$ 個條件相連：\begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho)
\tag{5}
\end{equation} 由關係 (1.) 與 (4.)，(3.) 的每個因子都有以下等價的四重符號表示：\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6}
\end{equation} \footnotetext{參見 Clebsch, 前引文 §\,5。} 其中，在以下一切地方，$(S^\rho q_{n-\rho})$ 與 $(S_{n-\rho}p_\rho)$ 總是行列式 $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ 與 $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$ 的縮寫；由 Laplace 展開可知，它們只依賴於行 $S^\rho,q_{n-\rho}$，或分別依賴於 \NFolio{4}{124}$S_{n-\rho},p_\rho$，正如上述記號所意圖表示的那樣。根據前面的討論，表達式 $(S^\rho\mid p_\rho)$ 與 $(q_{n-\rho}\mid S_{n-\rho})$ 是行 $s$ 與 $x$ 的矩陣的乘積，或行 $u$ 與 $\sigma$ 的矩陣的乘積；這裡所謂矩陣積，是指相應行列式乘積之和，也就是乘積矩陣的行列式值。

一個符號行（或變量行）所屬的特徵數 $\rho\cdot(n-\rho)$，按照 Clebsch 的說法，稱為該行的權；\footnote{前引文 §\,11。} 數 $\rho$ 給出行 $s$ 的數目，稱為上權指標；數 $n-\rho$ 給出行 $\sigma$ 的數目，稱為下權指標。由關係 (4.) 可知，一個符號行可以在同一個關係中一次帶上權指標出現，另一次帶下權指標出現；相應行 $p_\rho$ 與 $q_{n-\rho}$ 的出現也是如此。最後還要說明：一般地，我們把其配屬矩陣由行 $x$ 組成的較高階變量行記為 $p$，把其矩陣由行 $u$ 組成的記為 $q$；與 $x$ 同步的符號行用小希臘字母 $\sigma,\tau,\alpha,\beta$ 表示；與 $u$ 同步的符號行用小拉丁字母 $s,t,a,b$ 表示；其餘所有符號行則用帶權指標的大拉丁字母表示，如 $S^\sigma$, $T^\tau$, $A^\rho$ 或 $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$。與上權指標或下權指標相對應，我們也把一個行的各個元素寫成帶上標或下標的形式，如 (4.) 中所示。

\section*{§\,2. 用矩陣積表示。}
以下所謂「矩陣積」，始終是指兩個行數相同的矩陣的相應行列式乘積之和；第二個矩陣的行與第一個矩陣的行互為逆步。每個矩陣的行可以：1. 單獨給出；2. 如 (6.) 中那樣合併成一個行 $S^\rho$；3. 合併成若干不同的行 $S^{\rho_1},S^{\rho_2}\ldots$。矩陣積仍用 (6.) 中的符號 $(\ \mid\ )$ 表示。表示式 \NFolio{4}{125}(6.) 是對應矩陣定理的第二種表述的特殊應用：「每一個 $\rho$ 行矩陣積 $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ 都配以一個行列式；反過來，每個行列式也可配以一個具有預先給定行數 $\rho$（$\rho=1,2,\ldots,n-1$）的矩陣積。」\footnote{當 $\rho>n$ 時矩陣積已知為零；當 $\rho=n$ 時它化為兩個行列式的乘積。} 實際上，只須把各行 $y$ 合併為一行 $p_\rho$（或把各行 $v$ 合併為一行 $q_\rho$），再執行 (1.) 給出的代換，便可在給定的矩陣積和行列式之間來回過渡。行列式的值並非由單個元素立即給出，而是經 Laplace 展開才得到。因此行列式表示與矩陣積表示等價，於是關於型的符號可表示性的定理（第一基本定理）也可寫成如下形式：

\emph{定理 I：} 「所有不變構成式都可以符號地表示為矩陣積；反過來，所有矩陣積都是不變構成式。」\footnote{當然，對給定基型的不變構成式，只是那些依賴於符號行 $S^\rho\ldots$ 的矩陣積聚合。}

矩陣積表示克服了行列式表示所造成的非顯式表示的根本困難。\footnote{參見引言。} 「顯式表示」是指最終表達式只含行 $S^\sigma,T^\tau,\ldots$ 本身，或只含由這些行唯一導出的行 $R^\rho$，而不再含有各個組成行 $s,t,\ldots$。在 §\,6 中，對於只依賴於符號行 $S^\sigma,T^\tau,\ldots$ 的所有不變構成式，我們將得到關於這些符號行的顯式表示，並從而把生成過程，即縮並過程和微分過程，轉移到 $n$ 元領域。顯式表示之所以可能，是因為只有最簡單的矩陣積才逐一對應於行列式表示中的行列式；其餘矩陣積則把若干行列式組合成一個單一表達式。若把符號行和變量行分解為單個行 \NFolio{4}{126}$s,u,x$，則按通常形式的第一基本定理，必然出現行列式聚合。反過來，表示給定基型的不變構成式的一切行列式聚合都可組合為顯式矩陣積；這一點要用第二基本定理來證明（§\,6）。

為了由兩個符號行 $S^\sigma,T^\tau$，藉助變量行，得到基型 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ 的一個顯含所有行的不變構成式（縮並過程），只須按照本節開頭的定義構造第三種矩陣積：\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7}
\end{equation} \footnotetext{數 $\lambda$ 總是取到最後所示兩個數中較小者。} 展開 (7.) 得到
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8}
\end{equation}
\endgroup
也就是說，它只依賴於行 $S,T,q,p$。這裡 $\eps=\pm1$\footnote{此記號以下始終保留。}，而求和應這樣理解：每一行 $S\ldots$ 的指標各自按正序排列；對於每個組合 $i_1i_2\ldots i_{n-\lambda}$，$k$ 與 $l$ 分別遍歷數 $i$ 的此時尚可能的全部排列。進入 (7.) 的數 $\lambda$，在 $\sigma\geqq\tau$ 的情形下稱為縮並的缺陷；這一限制的理由將在 §\,6 中出現。

出現在 (7.) 中的兩個矩陣的行列式，可以看作新行 $Q^{n-\lambda},P_{n-\lambda}$ 的元素；其配屬行分別為 $Q_\lambda,P^\lambda$。由 (8.)，這些行 $Q,P$ 可分別由原來的 $S$ \NFolio{4}{127}與 $q$、$T$ 與 $p$ 表出。我們用下列等式表示：\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{或者}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{或者}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9}
\end{equation} 考慮到 (4.)，與 (6.) 類似，矩陣積 (7.) 有等價的四重符號表示：\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10}
\end{equation} 還可對 (7.) 進行進一步的新行代換，令 \begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11}
\end{equation} 這裡同樣由 (8.) 知道，行 $R$ 的元素的乘積可唯一地通過行 $S$ 與 $T$ 表出。代換 (9.) 和 (11.) 將特別在對 (7.) 再同其他行縮並時使用。

矩陣表示使我們能夠以不變形式寫出行 $p_\rho$ 的元素之間的二次關係（眾所周知，其餘關係都由此推出），從而也能按 §\,1 寫出符號行 $S^\rho$ 滿足的、關於基型係數線性的關係。這些恆等式是 \begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12}
\end{equation} \footnotetext{參見 Study 在 Graßmann 著作第一卷第二部第 510 頁所作附錄（量 $S^\rho$ 為簡單量的條件）。} 其中 $p$ 與 $q$ 看作任意量。我們將在 §\,5 中看到，缺陷數 $\lambda$ 為奇數的恆等式是較高缺陷恆等式的後果。關係 (12.) 直接由關係 (5.) 推出，因為有 \[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\] 應用乘積定理後，由 (5.) 得到一個消失的 $(n-\lambda)$ 行行列式。恆等式 (12.) 說明：為求出縮並的一切類型，只要縮並在每個變量行中為線性的型的乘積即可；或者，按 §\,6，歸一化型 $(S^\rho\mid p_\rho)^m$ 不具有關於係數為線性的不變構成式。

\NFolio{4}{128}條件 (12.) 也足以刻畫行 $p_\rho$。因為 $p_\rho$ 的各元素是某矩陣行列式這一性質是不變性質，所以必須能不變地表達；而由定理 VI，條件 (12.) 給出對 $p_\rho$ 可能有的最大不變限制，即以行 $p_\rho$ 為係數構成的線性型完全沒有不變構成式。

\section*{§\,3. 符號恆等式\footnote{問題的表述及文獻參見引言。}。}
現在必須轉移符號方法的第二基本定理，也就是列出所有不可約、不可分解的恆等式；在這些恆等式中，所有行 $S^\rho,p_\rho$ 都被看作不可分解的量。還要約定：按照符號行和變量行的含義，凡由把變量行 $p_\rho$ 特殊化為 $p_{\rho-1}y$ 並把某個系統恆等式應用到所得表達式而得到的恆等式，均視為複合的；另一方面，含有 $k$ 個符號行的恆等式，即使由上述過程從含較少符號行的恆等式導出，也仍算作不可分解。行 $S^\rho,p_\rho$ 不必已經在恆等式中顯式出現；只要證明出現的矩陣積僅依賴於這些行，就足以把它們解釋為不可分解量。不過我們將證明，在這裡也總能通過（部分地）使用代換 (11.) 得到顯式表示。一般恆等式由矩陣表示原則，從 Pascal 給出的特殊恆等式得到；這些恆等式只含行 $x$ 與 $u$，並且直接轉移了 Study 在三元領域所給的恆等式：\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15}
\end{align} \NFolio{4}{129}由 (13.) 與 (15.) 還可通過代換 $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$ 以及 $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$ 得到兩個恆等式；按我們的解釋，它們不應看成實質上不同。(14.) 表示行列式的乘積定理；現在說明如何用適當構成的矩陣乘積定理系統代替 (13.) 與 (14.)，以及對偶地代替 (15.) 與 (14.)。一次對 $\rho$ 行矩陣、一次對 $(\rho-1)$ 行矩陣寫出乘積定理，有 \[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\] \[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1});\end{aligned}
\] 於是得到下列乘積定理系統，其中 $\rho=2,3,\ldots n$：\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16}
\end{equation} \footnotetext{恆等式 (16.) 也可看作從 $\rho$ 個變量的領域移用過來的恆等式 (13.)。} 當 $\rho=n$ 時，(16.) 化為 (13.)；若繼續特殊化 $p_{n-1}=y^{(2)}p_{n-2}$、$p_{n-2}=y^{(3)}p_{n-3}$ 等，並把恆等式 (16.) 應用於表達式 $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$、$(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$ 等，就從 (13.) 得到 (14.)。因此，按照我們的定義，恆等式 (14.) 由恆等式 (16.) 複合而成；也就是說，系統 (16.) 與恆等式 (13.) 和 (14.) 等價。系統 (16.) 滿足一般恆等式所要求的條件之一：它把行 $p_{\rho-1}$ 作為不可分解的量包含在內，同時又將其顯式表示出來。它是滿足這一要求且僅滿足這一要求的唯一系統。因為我們不能由行 $a,x,p$ 構成其他行列式或矩陣乘積；而這些式子之間也不可能存在獨立於 (16.) 的關係，否則消去 $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$ 後，就會得到 $\rho$ 個（$\rho\leqq n$）表達式 $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1})$ 之間的一個關係，但根據 (13.)，至少要有 $n+1$ 個這樣的表達式才能構成一個關係。由類似的考察，可得到與 (15.) 和 (14.) 等價的系統：\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17}
\end{equation} \NFolio{4}{130}為了從 (16.) 過渡到任意行 $A^{\rho_1},B^{\rho_2},\ldots,x,p$ 之間的恆等式，注意：一旦把 $A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$、$B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$ 等分解，這些恆等式必須與 (16.) 相同；並且只要各個表達式屬於 (16.) 中的類型，最終表達式也只能藉助 (16.) 所規定的運算組合而成。因此，若設 \begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\leqq n
\tag{18}
\end{equation} 則有 \begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*} 每一個單獨的和（但僅其一部分則不然）確實把行 $A^{\rho_1},B^{\rho_2}\ldots$ 作為不可分解量包含在內，因為它滿足為此必要且充分的條件：\footnote{Capelli, 前引文 §\,23 給出充分條件：$\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$。由此，按 Wellstein（Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) §\,3）應用 Poisson 括號過程，最簡單地得到必要且充分的條件。} \begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19}
\end{equation} 還須說明它也顯式包含所有行。若置 $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$，則由 (16.) 與 (10.) 得 \begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*} \NFolio{4}{131}對其餘各和作同樣計算，繼而因各行已由權指標區別，再置 $B^{\rho_2}=A^{\rho_2}$、$C^{\rho_3}=A^{\rho_3},\ldots$，即得所需恆等式：\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20}
\end{equation} 並由 (17.) 得到對偶恆等式：\begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21}
\end{equation} \emph{定理 II.} 由 (20.) 與 (21.) 已窮盡行 $A^{\rho_i},x,p$ 之間，分別行 $A_{\sigma_i},u,q$ 之間的所有不可分解恆等式；同時也窮盡那些不用執行代換 (11.) 便容許顯式表示的不可分解恆等式。

第一部分由導出 (20.) 與 (21.) 的討論而來；第二部分則來自兩個符號行之間不存在如下恆等式：\[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\] 其中 $\rho\leqq\tau\leqq\sigma$ 且沒有一個行的權為 $1\cdot(n-1)$。其餘關於 $\rho,\tau,\sigma$ 的假設可通過交換行名歸約到這一情形。該不可能性可通過把 (8.) 在特殊化 $q_\rho=lM^{\rho-1}$、$q_{n-\tau}=lN^{n-\tau-1}$ 下展開來驗證，例如取 $l_1=1$、$M^{2,3,\ldots\rho}=1$、$A^{\rho+1,\ldots\rho+\sigma}=1$，而行 $l,M,A$ 的其餘元素為零，$N$ 與 $B$ 任意。把任意行間恆等式中的 $p_\tau$ 分解為 $y^{(1)}y^{(2)}\cdots y^{(\tau)}$ 後，它們化為由 (20.) 複合而成的恆等式；因此只要說明 (20.) 可由僅含兩個符號行的恆等式生成，第二部分即證。事實上，由 \begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{其中 }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a}
\end{equation} 再特殊化 $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$，即用 \[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{其中 } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\] 便得到含三個符號行的 (20.) 型恆等式；繼續特殊化 $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ 等，即得一般的 (\NFolio{4}{132}20.)。因此，由兩個符號行與兩個任意變量行之間的恆等式沒有顯式表示，可以推知在任意多個符號行的情形也沒有顯式表示，只要變量行中不含行 $x$ 或 $u$。

\section*{§\,4. 分解恆等式。}
現在考慮任意符號行和變量行之間最一般的恆等式：在其最終表達式中，不執行代換 (11.)，某個行 $p_\tau$ 分解為個別行 $y^{(1)}\cdots y^{(\tau)}$ 出現；我們稱這些恆等式為「分解恆等式」。依照上一節末尾的說明，先在只有兩個符號行的情形中確定它們，也就是展開表達式 $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$。令 \begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22}
\end{equation} 關於數 $\rho,\sigma,\tau$ 必須區分四種情形：\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma,
\end{array}
\] 先取第一種情形；其餘情形隨後由此簡述。由 (20.)、(10.) 與 (9.)，當把行 $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ 分解為 $y^{(1)}$ 和 $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ 時，得到 \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23}
\end{equation} (23.) 的最後一項仍恰有原表達式的形式，只是 $\sigma$ 被 $\sigma-1$、$\tau$ 被 $\tau-1$ 代替。因此在 $\tau\leqq\sigma$ 時可連續應用運算 (23.) 共 $\tau$ 次，並結合 (10.)，得到 \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24}
\end{equation} 求和號下每項又是原來類型的表達式；其中 $\rho$ 換為 $\rho-1$，$\sigma$ 換為 $\sigma-i_1+1$，$\tau$ 換為 $\tau-i_1$，因而條件 \NFolio{4}{133}1) 更強地滿足。既然 $\tau\leqq\rho$，可把運算 (24.) 再應用 $\tau$ 次，得到所需的分解恆等式：\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25}
\end{equation} 對於符號因子 $\eps$，由 (24.) 得 \begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26}
\end{equation} 其中須置 $i_0=0$。(25.) 中求和號的含義是：對每個組合 $i_1i_2\ldots i_{\alpha-1}$，其中 $i_1<i_2\cdots<i_{\alpha-1}$，附加滿足 $i_{\alpha-1}<i_\alpha\leqq\tau$ 的所有值 $i_\alpha$。由 (26.) 容易驗證，(25.) 中每個單獨的和滿足與 (19.) 類似的微分方程 \begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1)
\tag{27}
\end{equation} 因而只依賴於行 $p_\tau$。於是分解恆等式是行 $A,B,q,p$ 之間的不可分解恆等式；其顯式表示將在下一節再討論。

在情形 2) 中，運算 (23.) 同樣可應用 $\tau$ 次，但運算 (24.) 在第 $\rho$ 次應用後停止。因此 (25.) 的最終表達式中的第一個求和號必須換為 $\sum_{\alpha=0}^{\rho}$。在情形 3) 與 4) 中，運算 (23.) 只能進行 $\sigma$ 次；此時代替 (24.) 的關係是 \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28}
\end{equation} 重複 (28.) 共 $(\tau-\sigma)$ 次，且求和號相應變為 $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$（這由對 (28.) 中求和項作 $(\sigma-i_1+1)$ \NFolio{4}{134}次 (23.) 可見），便給出 (25.) 中屬於指標 $\alpha=\tau-\sigma$ 的單獨和的全部項以及相應符號。於是情形 3) 與 4) 過渡為情形 1) 與 2)，因為對應於 $\sigma,\tau$ 的數變為 $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$、$\tau'=\tau-i_{\tau-\sigma}=\sigma'$；程序繼續後有 $\tau'<\sigma'$。因此在 (25.) 的最終表達式中，第一個求和號須換成 $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$。

類似地，由 (21.) 得到對偶的分解恆等式，其中行 $q_\rho$ 分解為各行 $v^{(1)},\ldots,v^{(\rho)}$。若置 \begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29}
\end{equation} 則 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30}
\end{equation} 其中求和指標 $\beta$ 從兩個下限中較大者取到兩個上限中較小者。(25.) 與 (30.) 中每個單獨和的各項，都是同一個型經由極化過程 \[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\] 生成的極式。為表達這一點，用 $\Pi$ 表示乘以常數的這類極化運算的聚合，於是代替 (25.) 與 (30.) 可得關係 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31}
\end{equation}

\section*{§\,5. 顯式形式的分解恆等式。}
在 (25) 的情形 4) 中把 $\tau$ 特殊化為 $\sigma+\rho$，便得 \begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32}
\end{equation} 其中 $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$，$\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$。這是比 (16.)、(17.) 更一般的矩陣乘積定理形式，並可由乘積矩陣的行列式的 Laplace 展開得到：\[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\] 因此更一般的乘積定理由恆等式 (20.)（或 (21.)）複合而成，特殊形式 (16.)、(17.) 的選擇也由此得到解釋。

\NFolio{4}{135}關係 (32.) 給出了顯式表示分解恆等式的手段。為此，把 (31.) 中出現的型看作基型；也就是說，執行代換 (11.)。這並不改變關於行 $A,B$ 的顯式表示，因為由 (8.)，新引入的行 $R$ 可由行 $A,B$ 本身表示，而不依賴於其組成行 $a^{(1)}a^{(2)}\ldots$、$b^{(1)}b^{(2)}\ldots$。於是令 \begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33}
\end{equation} 那麼，對應於指標 $\alpha$ 的 (25.) 中的單獨和給出 \begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34}
\end{equation} 這樣確實得到顯式的最終表達式；$q_\rho$ 與 $p_\tau$ 在其中對稱出現，說明 (30.) 導向同一最終表達式，因而與原來的分解無關。只有當行 $y$ 與 $v$ 仍有獨立意義時，(25.) 與 (30.) 才有差異；此時分解恆等式按定義過渡為可分解恆等式。要到達含更多符號行的恆等式，只需按 §\,3 末尾，將一行 $q_\rho$ 分解為 $q_{\rho_1}C^{\sigma_1}$，或將 $p_\tau$ 分解為 $p_{\tau_1}C_{\tau-\tau_1}$。所得到的表達式 \begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35}
\end{equation} 恰屬於兩個符號行時已出現的類型，因此在作相應於 (33.) 的代換後，又有顯式表示。重複此過程便得到任意多個行的顯式表示。還應指出，(25.) 與 (30.) 中的第一個和、最後一個和分別不用 (33.)，僅靠公式 (32.)，便給出顯式表示，或者完全化為一個已顯含所有行的單項。把 (32.) 中的 $q_\rho$ 分解為 $q_{\rho_1}C^{\sigma_1}$ 等所得到的關係，可以看作乘積定理的最一般形式。

綜上，我們將證明：

\emph{定理 III：} 恆等式 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36}
\end{equation} 其中行 $R$ 由 (33) 決定；再加上由把 $q_\rho,p_\tau$ 分解為 $q_{\rho_1}C^{\sigma_1}$ 等所得的恆等式，已經窮盡所有不可分解恆等式。

確實，由此得到的恆等式是同類中最一般的，因為各個行不再受 (20.) \NFolio{4}{136}與 (21.) 中仍有的權或數目的限制。也不存在更多行間恆等式；因為把 $p_\tau$ 分解為 $y^{(1)}\cdots y^{(\tau)}$ 時，最一般的恆等式由 (20.) 複合而成，因而按 §\,3 末尾由 (20a.) 複合而成；而 (16.) 之後所討論的複合正是 §\,4 所進行的複合。向任意多個行過渡，由 (20a.) 的討論可知，是對由分解 $q_\rho$ 為 $q_{\rho_1}C^{\sigma_1}$ 等產生的表達式不斷應用同一運算。因此，直接由 (20.) 而非 (20a.) 過渡並不給出新東西；通過計算也容易驗證：一次在 (25.) 中特殊化一個行 $q_\rho$，另一次按 §\,4 的方法從 (20.) 過渡，二者得到同樣的和；這些和經一般乘積定理化為從 (36.) 得到的恆等式。(20.)、(21.) 對應於特殊情形 $\tau=1$、$\rho=1$；此時只出現兩個單獨和，因而按照前面的說明，不用代換 (33.) 就有顯式表示，這與先前所得相一致。

最後略述兩個分解恆等式的特殊情形。在 (31) 中置 $\tau=\sigma$、$\rho=n-\sigma$，並把行 $p_\tau$ 記為 $p'_\sigma\sim q'_{n-\sigma}$。則 \begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37}
\end{equation} 這是 Clebsch 用以把含兩個同步行 $p_\sigma,p'_\sigma$ 的型按基本協變式展開的公式\footnote{Clebsch, 前引文, 第 25--32 頁. Clebsch 證明右邊各項只依賴於行 $A,B$；顯式表示可通過把 (32.) 作用於其表達式 $\Phi_h$ 得到。}。屬於型 $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ 的基本協變式為 \begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho}.
 \qquad (\rho=0,1,\ldots m,n)
\tag{38}
\end{equation} \NFolio{4}{137}我們將簡短地說，它們由基型經「缺陷 $\alpha$ 的同步縮並」產生（參見 §\,2）。

其次，置 $\tau=\sigma-\lambda$、$\rho=n-\sigma-\lambda$、$B^\sigma=A^\sigma$。則 \begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}.
\end{aligned}
\tag{39}
\end{equation} 因而，如 §\,2 所述，當缺陷 $\lambda$ 為奇數時，刻畫符號行的條件 (12.) 是更高缺陷條件的後果。對於線性型 $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$，(39.) 蘊含其在係數中二次的不可約不變構成式化歸為偶缺陷構成式；這與二元、三元領域中的已知事實相符：線性型沒有不變構成式。

還須注意，一般恆等式原是在各個行滿足條件 (12.) 的假設下導出的。但這些行在恆等式中只線性出現，所以這些恆等式同樣適用於不滿足條件 (12.) 的更一般行。

\section*{§\,6. 不變構成式的顯式表示。\\縮並過程和微分過程。}
前幾節的結果使我們能夠完成 §\,2 所述的符號可表示性定理（第一基本定理），即補上顯式可表示性：

\emph{定理 IV：} 「任意基型的所有不變構成式都可顯式地表示為矩陣積；也就是說，在最終表達式中，除變量行 $p_\rho$ 外，只出現原來各型的行 $S^\sigma,\ldots T^\tau$，或由代換 (9.)、(11.) 從它們導出的行 $P,Q,R$。」

證明如下。設一個不變構成式除變量行外還依賴於行 $S^\sigma,\ldots T^\tau$；並把這些行充分分解為個別行 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$，使行列式表示成為可能。將這些行按某個任意但固定的次序 $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}排列。先取出一個依賴於第一個總行 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$、而不僅依賴於其個別組成行的行列式聚合。按 §\,3--§\,5，這種依賴是一般恆等式的後果。若分解變量行 $p_\rho$ 為行 $y,v$，或分解後面的某個行 $T$ 為個別行 $t$ 或 $\tau$，則最一般恆等式由 (20.) 與 (21.) 複合而成；而這些恆等式總導向一個顯含行 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ 的表達式，即 (20.)、(21.) 的左邊。因為由 (19.) 可檢驗，只有右邊完整的和，而非對應於 (20a.) 某項的一部分，才具有僅依賴於 $S^\sigma$ 的性質。程序繼續時，凡已顯式進入的行都保持顯式；恆等式的應用至多要求把若干行合併為一個行，即使用代換 (9.)。若最後只剩單個行 $T^\tau$ 需要顯式化，則有兩種情況：若仍有自由變量行，即未通過代換 (9.) 與其他行相連的行，則把它分解為組成行 $y$ 或 $v$，便可結束這一程序，並如 (31.) 那樣得到一個或多個顯含所有行的型的極式；若沒有自由變量行，則由其生成方式可知，在含個別行 $t$ 或 $\tau$、卻依賴於行 $T^\tau$ 的表達式全體中，正出現一個分解恆等式的各項；按 §\,5，這些在應用代換 (11.) 後總有關於所有行的顯式表示。\emph{上述定理至此得到一般的證明。}還應注意：只有兩個符號行時，代換 (11.) 從不出現。因為 $\sigma,n-\sigma,\tau,n-\tau<n$，無變量行出現只可能在兩個符號行合併成單個行列式並因而顯式出現時發生；而一旦變量行出現，(34.) 與 (33.) 就說明不需要代換 (11.)。

由此可知，為生成所有不變構成式，只需在附加變量行後，把符號行合併成所有可能的矩陣積。最一般矩陣積有形式 \begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40}
\end{equation} \NFolio{4}{139}其中 $P$ 與 $Q$ 可以是原來各型的行，也可以是由原來的行通過一串代換 (9.) 或 (11.) 產生的行，最後也可以是變量行。但 (40.) 可由每次只把兩個符號行藉助變量行合併為一個矩陣積而逐次生成；因為由 \[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\] 再同 $Q_{\nu_2}$ 合併，得到 \[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\] 繼續下去便得 (40.)。若 $P$ 與 $Q$ 不是原來各型的行，則由 (9.)、(11.) 與剛才所證，它們本身也是由每次合併兩個符號行的一串過程產生。因此：

\emph{定理 V：} 生成所有不變構成式的過程，即縮並過程，就是每次藉助變量行把兩個符號行合併為一個矩陣積並逐次進行。

由兩個符號行 $S^\sigma,T^\tau$（其中 $\sigma\geqq\tau$）可形成下列矩陣積：\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43}
\end{align} 然而由 (31.) 可得 (42.) 與 (43.) 的值：\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a}
\end{align} 因此，型 (42.) 可線性地由 (41.) 及其極式表示，型 (43.) 可由基型的極式和型 (41.) 的極式表示。同樣，(31.) 給出 (41.) 對 (42.) 及其極式的線性依賴。所以按 Clebsch 的定義，\footnote{Clebsch, 前引文, §\,7.} (42.) 與 (41.) 等價，而 (43.) 回到基型。於是生成過程同樣可以用 (41.) 或 (42.) 給出；我們把關於數 $\lambda$ 較簡單的過程 (41.) 定義為縮並過程。數 $\lambda$，即縮並缺陷（參見 \NFolio{4}{140}§\,2），給出要成為行列式之積尚缺的行數，指的是對給定縮並含最多行的那個矩陣積。由於 $\lambda$ 只取到 $\tau,n-\sigma$ 中較小者，且 $\sigma\geqq\tau$，有 \begin{equation}
 \lambda\leqq\frac n2,\ n\text{ 為偶數};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ 為奇數}.
\tag{44}
\end{equation} 即使通過進一步縮並，行 $p,q$ 已經變為符號行，(42.) 與 (43.) 到 (41.) 的化歸仍然有效；因為由 (36.) 有 \[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\] 其中行 $R$ 由 $S$ 與 $T$ 按 (33.) 得來。因而這些只含符號行的型，可通過把 $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ 或 $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$（按 $\sigma-\tau\gtreqless 2\varkappa$ 分別取之）同基型及型 (41.) 縮並而得。

由符號縮並過程按通常方式得到不變微分過程：只須把符號行 $S^\sigma,T_{n-\tau}$ 換成微分符號行 $\frac{\partial}{\partial p_\sigma}$、$\frac{\partial}{\partial q_{n-\tau}}$；眾所周知，乘積 $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ 的實際意義是 $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$。行 $\frac{\partial}{\partial p_\sigma}$ 與 $\frac{\partial}{\partial q_{n-\tau}}$ 同行 $S^\sigma,T_{n-\tau}$ 互為同步，所以滿足相同恆等式，特別滿足 (42.) 與 (42a.) 之間、(43.) 與 (43a.) 之間的恆等式。綜上得到：

\emph{定理 VI：} 任意基型的所有不變構成式都由反覆應用符號縮並過程 (41.) 而來，或者也可由反覆應用不變微分過程 \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma).
\tag{45}
\end{equation} 得到。還須指出，在每一次縮並 (41.) \NFolio{4}{141}中，型的總權，即各變量行權的和（參見 §\,1），減少正數 $2(\lambda^2+\lambda(\sigma-\tau))$。這不依賴於一般有限性證明，已經推出型列的有限性，也就是給定基型的係數線性不變構成式全體的有限性。\footnote{參見 Clebsch, 前引文, §\,11 和 12。基本協變式系統的有限性。}

還應指出，定理 VI 對不滿足條件 (12.) 的型仍成立。因為 (3) 中每個因子 $\pair{S^\rho}{p_\rho}^{m_\rho}$ 都可替換為 $m_\rho$ 個線性因子的乘積 $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$；於是其不變構成式變為一個線性型系統的不變構成式，事後再令這些線性型彼此相等即可。對於每一個單獨線性型，條件 (12.)------引入微分符號時只含二階微分商------總是滿足的。

\section*{§\,7. 一般型按正規型的展開。}
以下（§\,8）將導出縮並過程 (41.) 的一個主要性質，即它可由基本縮並複合而成。為此需要把 Mertens\footnote{F. Mertens, \emph{Über invariante Gebilde quaternärer Formen}（見引言），下稱 「Mertens」。} 在四元領域給出的一個重要定理轉移到 $n$ 元領域。該定理說：任意有限型系統都可由一個等價的正規型系統代替。所謂「正規型」，是對二元、三元定義\footnote{Study, 前引文, 第 54 頁.} 的推廣，指除基型本身外，其所有係數線性的不變構成式都恆等為零的型。因此，由定理 VI（§\,6），正規型 $\varphi$ 滿足微分方程組 \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma)
\tag{46}
\end{equation} 其中行 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ 看作任意量。在四元領域中，考慮到 $\sigma=\tau=2$ 時的 (39.)，這些微分方程與 Mertens 在不引入任意行 $p,q$ 的情況下給出的十個微分方程完全一致（前引文, 公式 \NFolio{4}{142}28）。這些方程同定理 VI 一起，使其證明幾乎逐字轉移到 $n$ 個變量。唯一要補充的是：用分解恆等式 (30.) 驗證所構造的型確為正規型；在四元領域，這一點尚無需進一步變形。因此只須給出證明的簡短說明，並且為簡單起見，只在下面需要的情形中討論，即單個基型 $f$ 及其型列（參見 §\,6 末尾）；對於任意多個基型的係數任意次數不變構成式，證明相同。

證明的基本思想是：引入變換後的係數，把含 $n-1$ 個行 $p_\rho$ 的型替換為含 $n$ 個與 $x$ 同步的行 $\xi$ 的型；這些行就是變換量的行。所求正規型由這些型通過不變微分過程直接得到。一般型按正規型展開，則由含 $\rho$ 個（$\rho\leqq n$）同步行 $\xi$ 的型的級數展開來中介；不變微分過程再把它們帶回原來的行 $p_\rho$ 中。

令 $\xi^{(1)},\ldots\xi^{(n)}$ 為變換量的行，於是 \begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47}
\end{equation} 型 $f,\varphi,\ldots$ 的變換後係數記為 $(f),(\varphi),\ldots$，並令 \[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\] 於是 \begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48}
\end{equation} 其中 $m_{11}+\cdots+m_{1n}=m_1$，等等。對於每一個滿足 \begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49}
\end{equation} 的係數 $(f)$，正好耗盡行 $\xi$ 的微分過程 \begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50}
\end{equation} 給出型 \begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51}
\end{equation} 這些型 $\varphi$ \NFolio{4}{143}就是所求正規型。因為它們具有下列定義正規型的性質：

1. 它們是基型 $f$ 的、關於係數為線性的不變構成式。這是因為它們由 $f$ 通過不變微分過程 $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ 和 (50.) 得到。因此按 §\,6 末尾，它們可由 $f$ 的有限型列的極式線性表示。這些極式的取得方式是：把進入 $\varphi$ 的變量 $p_\rho$ 看作一個帶變量行 $\mathfrak{p}_\sigma$、分解為線性型的型的係數：\begin{equation}
 H=(q_{n-1}\mid\mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid\mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid\mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52}
\end{equation} 型列 $f$ 與 $H$ 的聯合不變量給出所有相關極式，因為後者關於各行 $p_\rho$ 的次數必須與 $\varphi$ 本身相同。

2. 它們滿足微分方程 (46.)。若把微分過程 (45.) 作用於 $\varphi$，則 \[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau)
\] 由分解恆等式 (30.)，若把由行 $s$ 構成的 $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$、$p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ 同那裡出現的 $q_\rho,p_\tau$ 識別，則 \[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\] 這裡 \[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\] 而 $i_1,\ldots i_\beta$ 表示從數 1 到 $\sigma$ 中任取的 $\beta$ 個不同數。由於 $\beta>\sigma-\tau$，這些數 $i_1,\ldots i_\beta$ 中必有介於 1 與 $\tau$ 之間的數；故 $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ 恆等為零，每個矩陣積以及 $\varphi'$ 均為零。

為證明正規型系統與型列 $f$ 等價，還需說明型列中的所有型都可按 \NFolio{4}{144}1. 中所規定的意義按正規型的極式展開。令 $\Pi$ 表示極化運算 \srcnumdisplay[4.2em]{(53.)}{\left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho)} 的一個聚合，令 $\Pi^\sigma$ 表示滿足 $i=\sigma$ 且 $k<\sigma$ 的特殊運算 (53.) 的一個聚合。若 $F$ 是 $\rho$ 個行 $\xi^{(1)},\ldots,\xi^{(\rho)}$ 的型，在行 $\xi^{(\rho)}$ 中次數為 $k_\rho$，則有展開\srcfn{*)}{F. Mertens, \emph{Über eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., 第 91 卷, 第 2 部 (1885), 公式 20).} \srcnumdisplay[4.2em]{(54.)}{F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n)} 其中 $F_\alpha$ 在最後一行 $\xi^{(\rho)}$ 中次數為 $\alpha$，並由 $F$ 經不變微分運算 \srcnumdisplay[4.2em]{(55.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha} 以及 $\Pi^\rho$ 得到。若在構造 $F_\alpha$ 時，把過程 (55.) 換成 \srcnumdisplay[4.2em]{(56.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,} 則得到只含 $\rho-1$ 個行 $\xi^{(1)},\ldots,\xi^{(\rho-1)}$ 的型 $F_\alpha(p_\rho)$，可以再次應用 (54.)。繼續此程序得到型 $G(p_\rho,p_{\rho-1},\ldots,p_1)$。為了由這些型得到 $F$ 的按 (54.) 的展開，再把各行 $p_\sigma$ 替換為 $\xi^{(1)},\ldots,\xi^{(\sigma)}$，並對所得型施行極化過程 $\Pi$ (53.)；這樣得到一組變換後係數 $(G)$ 之和（參見 (48.)）。在 $\rho=n$ 時，過程 (55.) 在第一步保留下來。若 $c$ 表示數值常數，並簡記 \srcnumdisplay[4.2em]{(57.)}{(\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,} 則在 $\rho=n$ 時有 \srcnumdisplay[4.2em]{(58.)}{F=\sum c\Delta^\alpha(G),} 而在 $\rho<n$ 時右邊只出現 $\alpha=0$，即 $\sum c(G)$。

把 (58.) 作用於變換後係數 $(f)$ (48.)，並利用極化過程 $\Pi^\sigma$ 與所有 $\rho\geqq\sigma$ 的運算 (56.) 可交換，以及變換後係數的極式仍給出變換後係數，得到 \[
\begin{aligned}
 G={}&\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)\\
 ={}&\sum c\varphi
\end{aligned}
\] 因而由 (58.) 得 \srcnumdisplay[4.2em]{(59.)}{(f)=\sum c\Delta^\alpha(\varphi)\qquad\text{（Mertens，公式 23)）。}} 為了從 (59.) 過渡到 $f$ 本身的展開，再把變量 $p_\rho$ 看作型 $H$ (52.) 的係數，其次數 $m_1,\ldots m_{n-1}$ \NFolio{4}{145}對應於 $f$，並置 $m=m_1+\cdots+m_{n-1}$。由不變量的定義，\[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\] 施行正好耗盡行 $\xi$ 的過程 $\nabla^m$，便得 \srcnumdisplay[4.2em]{(60.)}{f=\sum c\Phi,} 其中型 $\Phi$ 由 $\varphi$ 與 $H$ 經關於變量的不變微分過程導出，因而是型列 $\varphi$ 與 $H$ 的聯合不變量。\srcfn{*)}{Mertens 在 §\,7 中不用這個直接結論，而引入一串進一步的微分過程，其本質作用是構造型列 $H$；這在這裡由定理 VI 完成。} 但 $\varphi$ 是正規型，故型列 $\varphi$ 化為 $\varphi$ 本身；型列 $H$ 含所有可能的不變變量組合。因此 $\varphi$ 與 $H$ 的聯合不變量就是 1. 中所說意義下的 $\varphi$ 的極式。換言之，(60.) 給出 $f$ 按正規型極式的展開。對型列 $f$ 的任意型 $\theta$，還需驗證同樣展開。令 $\Gamma$ 為由 $(\theta)$ 按 (50.) 導出的正規型，則 \srcnumdisplay[4.2em]{(61.)}{(\theta)=\sum c\Delta^\beta(\Gamma).} 型 $\theta$ 由對每個變換後係數成立的關係刻畫：\[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{（Mertens，公式 9)）。}
\] 但每個含因子 $\Delta^\sigma$ 的 $n$ 個行 $\xi$ 的型 $F$ 也含第二個 $\nabla^\sigma\Pi F$（Mertens, 公式 20）；故 \[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{因而}\qquad \Gamma=\sum c\varphi,
\] 由 (61.) 得到與 (59.) 相應的關係 \[
 (\theta)=\sum c\Delta^\beta(\varphi),
\] 於是對 $\theta$ \NFolio{4}{146}也推出按正規型 $\varphi$ 的極式的展開 (60.)。綜上有：

\emph{定理 VII。每個型列 $f$ 都可由一個等價的正規型系統代替。}

\par\Needspace{5.8\baselineskip}\begin{center}
\emph{§\,8. 縮並過程化歸為基本縮並。}
\end{center}\nopagebreak[4]
緊接定理 VII，現在來實施 §\,7 開頭所說的、把縮並過程化歸為基本縮並。我們（參見 §\,5）把兩個同步行 $S^\rho,T^\rho$ 的任意縮並稱為「\emph{同步縮並}」，並特別把兩個行 $S^\rho,T^\rho$ 的缺陷為 1 的同步縮並稱為「\emph{類型 $\rho$ 的基本縮並}」。於是證明如下命題，它補足定理 VI：

\emph{定理 VIII：一般縮並過程 (41.) 可由類型 $\rho$ 的 $(n-1)$ 個基本縮並複合而成，其中 $\rho=1,2,\ldots n-1$。換言之，為生成所有不變構成式，只需逐次應用這 $n-1$ 個基本縮並。}

在二元領域中，縮並過程 (41.) 直接就是唯一可能的基本縮並；在三元領域中，我已在博士論文 §\,1 證明定理 VIII（參見引言）。在那裡，由於 (44.)，一般同步縮並仍等同於基本縮並。值得注意的是，$n$ 個變量的定理 VIII 給出的不是較弱的「化歸為同步縮並」，而是真正化歸為基本縮並。證明在原則上仿照三元情形：藉助符號恆等式，由基本縮並構造最一般的縮並。我們將生成：
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 缺陷 1 的任意縮並，由缺陷 1 的同步縮並，即由基本縮並生成（三元情形的類似物）；
\item 缺陷 $\lambda$ 的任意縮並，由缺陷 $\lambda$ 的同步縮並和缺陷 1 的任意縮並生成；
\item 缺陷 $\lambda$ 的同步縮並，由缺陷 $\lambda-1$ 的同步縮並和缺陷 1 的任意縮並生成。
\end{enumerate}
\NFolio{4}{147}關鍵的是，根據定理 VII，假定要縮並的兩個型 $S$ 與 $T$ 都是正規型。因此由 (46.) 有關係 \srcnumdisplay[4.2em]{\raisebox{-1.7ex}{(62.)}}{\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\geqq\sigma_2,\ \lambda=1,2,\ldots\sigma_2,n-\sigma_1)\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0.
&& (\tau_1\geqq\tau_2,\ \lambda=1,2,\ldots\tau_2,n-\tau_1)
\end{aligned}} 此外，按 §\,2 末尾，只需假定型 $S$ 與 $T$ 在所有變量行中都是線性的；也就是說，所構造的型屬於型列 \[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\] \emph{1) 由類型 $\tau+\alpha$ 的基本縮並（$\alpha=0,1,\ldots\sigma-\tau$）生成 $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$，其中 $\sigma>\tau$。}從類型 $\tau$ 的基本縮並 \[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\] 經代換 \[
 w\sim T_{n-\tau}p_{\tau-1}
\]，得到型列 $f$ 中一個具有三個上權指標（參見 §\,1）為 $\tau+1$ 的行的型：\srcnumdisplay[4.2em]{(63.)}{\pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.} 對 (63.) 施以類型 $\tau+1$ 的基本縮並，得到 \[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\] 由 (31.)，作代換 $q_{n-\tau-2}w=q'_{n-\tau-1}$，其值為 \[
 \eps(q_{n-\tau-2}wS^{\tau+1})\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\] 求和號下的表達式由 (62.) 恆等為零；於是到達 \[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\] 即由 (63.) 把 $\tau$ 改為 $\tau+1$ 所得的型。重複此過程 $(\sigma-\tau)$ 次，遂到達所需縮並：\[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\] 剛才的過程記為 \srcnumdisplay[4.2em]{(64.)}{T^\tau S^\tau,\quad S^{\tau+1},\quad S^{\tau+2},\ldots S^\sigma;} 可見只用了 $S$ 的正規型性質，而沒有用到 $T$ 的。對偶於 (64.) 的過程只用 $T$ 的正規型性質，以相反次序進行：\srcnumdisplay[4.2em]{(65.)}{S^\sigma T^\sigma,\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots T^\tau} \NFolio{4}{148}相應關係為 \begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{其中 }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*} 還應指出這同 §\,6 末尾的總權下降相聯繫：缺陷 1 的縮並的下降量為 $2(1+(\sigma-\tau))$，基本縮並的下降量為 $2\cdot1$。因此，若確實能由基本縮並複合而成，則必需且正好需要 $\sigma-\tau+1$ 個這樣的縮並，這正是上面完成的過程。

\emph{2) 由同步縮並和基本縮並生成一般縮並。}一般縮並 (41) 的權下降為 $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$。這提示可把它分解為一個缺陷 $\lambda$ 的同步縮並（權下降 $2\lambda^2$）以及 $\sigma-\tau$ 個缺陷 1、權指標差為 $\lambda-1$ 的縮並（權下降 $2\{1+(\lambda-1)\}$）。當 $\lambda=1$ 時此分解與 1) 中的分解相同；現在說明它確實可實現。

從缺陷 $\lambda$ 的同步縮並 \[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\] 經代換 $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$，得到具有上權指標 $\tau+\lambda$ 和 $\tau+1$ 的兩個行的型 \srcnumdisplay[4.2em]{(66.)}{\pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.} 下權指標為 $\tau+1$ 的行屬於正規型；因此 (66.) 容許一個缺陷 1 的縮並，它由 $\lambda$ 個基本縮並按 (65) 的次序組成：\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\] 考慮 (31.) 與 (62.)，得到 \[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\] 即由 (66.) 把 $\tau$ 替換為 $\tau+1$ \NFolio{4}{149}得到的型，正如 1) 中的 (63.)。重複 $(\sigma-\tau)$ 次得到所需縮並：\[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\] 整個過程中只使用 $S$ 的正規型性質。把 $T$ 看作正規型，則得到對偶過程，次序完全相反：\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{其中 }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*} \emph{3) 由缺陷 $\lambda-1$ 的同步縮並和基本縮並生成缺陷 $\lambda$ 的同步縮並。}同步縮並缺陷 $\lambda$ 的權下降為 $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$，因而可分解為一個缺陷 $\lambda-1$ 的同步縮並和 $2\lambda-1$ 個基本縮並。最容易先取 $n=2\lambda$。缺陷 $\lambda$ 的唯一可能同步縮並是 $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$；它比同一兩行的缺陷 $\lambda-1$ 縮並 $\pair{uS^\lambda}{T_\lambda x}$ 少含一個行 $u$ 與一個行 $x$。反過來，用導致一個行 $u$ 與一個行 $x$ 消失的基本縮並（權下降 $2(n-1)=2(2\lambda-1)$）來複合缺陷 $\lambda$ 的縮並，同時生成新的符號行 $R^\lambda$，再加上一個缺陷 $\lambda-1$ 的同步縮並。最簡單的這種缺陷 1 縮併為 \[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\] 其中 \[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\] 由 (65.) 與 (64.)，它由 $2\lambda-1$ 個基本縮並組成：\srcnumdisplay[4.2em]{(67.)}{T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.} 考慮 (21.) 與 (62.)，缺陷 $\lambda-1$ 的縮並給出 \[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}=\eps\pair{S^\lambda}{T_\lambda}.
\] 任意 $n$ 與兩個行 $S^\rho,T^\rho$ 的一般情形可直接由該特殊情形得到。代替 (67.) 有下列 $2\lambda-1$ 個基本縮並：\srcnumdisplay[4.2em]{(68.)}{T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.} \NFolio{4}{150}前半縮並給出型 \[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\] 由代換 \[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\] 並應用後半縮並，得到 \[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\] 再代入 \[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\] 用一個缺陷 $\lambda-1$ 的同步縮並得到 \srcnumdisplay[4.2em]{(69.)}{\pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.} 現在說明這就是所需的缺陷 $\lambda$ 縮並。代入 \[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\] 並注意分解 $y$ 後有 \[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0
\] 於是由 (20.)，(69.) 的值為 \[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\] 這一縮並屬於 (43.) 型，因而等價於 \[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{其中 }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\] 這裡 $R_\lambda$ 已是所需的最終形式；該表達式對應於特殊情形中的 $\pair{sT^\lambda}{S_\lambda x}$。再注意分解 $w$ 與 $R_\lambda$ 後 \[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\] 於是由 (21.) 得其值 \[
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \;\text{等價於}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\] 整個過程中只使用 $S$ 而非 $T$ 的正規型性質。因此，生成 (69.) 時使用的缺陷 $\lambda-1$ 的同步縮並，可由 $2\lambda-3$ 個基本縮並和一個缺陷 $\lambda-2$ 的同步縮並代替，後者又可繼續分解為基本縮並，如此下去。類似地，若使用 $T$ 的正規型性質並應用對偶過程，則得到基本縮並 \[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\] \NFolio{4}{151}以及同 (69.) 對偶的縮並。於是得到同前一縮並等價的縮並 \[
 \pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\]

把 2) 中所得分解加上去，確實得到\emph{最一般縮並由基本縮並的生成}。還需說明這種生成除了排列次序外是\emph{唯一}的，即每個縮並都對應於唯一的一組類型 $\rho$ 的基本縮並個數 $\alpha_\rho$，其中 $\rho=1,2,\ldots n-1$。

設初始型 $f$ 在變量行 $p_\rho$ 中的次數為 $m_\rho$，縮並所得型的次數為 $l_\rho$。類型 $\rho$ 的一個基本縮並分別把次數 $m_{\rho-1},m_\rho,m_{\rho+1}$ 變為 $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$。因此 $\alpha$ 滿足方程組 \srcnumdisplay[4.2em]{(70.)}{m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1)} 其中置 $\alpha_0$ 與 $\alpha_n=0$，其行列式的值為 $n$。\srcfn{*)}{若 $\Delta_n$ 表示 $n$ 行行列式，則有遞推公式 $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$；也就是說，$\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$，因為 $\Delta_2=3$、$\Delta_1=2$。} 因而 $\alpha$ 被唯一確定，而且由定理 VIII，它們是正整數；這給出差 $m_\rho-l_\rho$ 的條件。

本節的結果\emph{依賴於關係 (62.)}成立；然而若關係 (62.) 不成立，最終表達式並不等價於初始表達式。§\,6 中的等價性定義也可表述為：\srcfn{**)}{參見下一節末尾的考察。} 「兩個型等價，當且僅當它們相差一個較高縮並的型，即顯示出更大權下降的型。」 這種較大的權下降總在進入縮並的兩個行 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ 真正為變量行時發生，如 (41.)、(42.)、本節出現為等價的縮並以及定理 VII 的等價型中那樣。但當這些行由符號行經代換導出時，不一定發生；本節中能憑 (62.) \NFolio{4}{152}相互表示的型就是這種情況。容易看到，消失的型甚至部分具有更高的總權。

\begin{center}
\emph{§\,9. 型列。化簡定理}\srcfn{*)}{參見三元領域中的相應考察。博士論文 §§\,1--3。}。
\end{center}
現在把 §\,6 末尾引入的\emph{型列}稍為更嚴格地定義為：「給定初始型的、關於係數線性的不變構成式全體，也就是由初始型通過自身縮並而得到的所有型的全體，\emph{並按較高型排列}。」

為說明較高型，按定理 VII 假設初始型是兩個正規型 $S\cdot T$ 的乘積。所謂\emph{較高型}，是指具有更高自身縮並的型；在自身縮並相同的型之間，則指經過特別歸一化的型。更具體地說，設型 $A$ 由 $\alpha_\rho$ 個類型 $\rho$ 的基本縮併產生，型 $B$ 由 $\beta_\rho$ 個這樣的縮併產生。則 $B$ 高於 $A$：
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 若在不等式組 $\beta_\rho\geqq\alpha_\rho$、$\rho=1,2,\ldots n-1$ 中，至少對一個 $\rho$ 有嚴格不等號\srcfn{**)}{若在不等式組中一部分為 $>$、一部分為 $<$，則這些型不可比較，因為一個由另一個通過縮並得到的型，總具有一個正的基本縮並值系統，因而在這裡有正或為零的值 $\beta_\rho-\alpha_\rho$。}；
\item 若所有 $\rho$ 都為等號，但合併在單個矩陣積中的符號行更少。這種歸一化因 §\,8 的化歸而必要。例如，$\pair{S^{n-1}}{T_{n-1}}$ 高於 $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$；
\item 若所有 $\rho$ 都為等號，且合併到一個矩陣積中的符號行數也相同，則通過一個本身任意但一次確定的歸一化把 $B$ 定為高於 $A$。這種歸一化總可行，因為屬於一個值系統 $\alpha$ 的型只有有限多個；例如可優先考慮一個型 $S$（符號行 $S$ 的數目較大、行 $S$ 的上權指標之和較大，等等）。
\end{enumerate}
把型列想成一個 $(n-1)$ 維格點流形很有用，其中 $n-1$ 個方向對應於 \NFolio{4}{153}$n-1$ 個基本縮並。於是每個型對應唯一的值系統 $\alpha$，即一個正整數格點；屬於同一值系統 $\alpha$ 的不同型，則由上述歸一化唯一確定其次序。型列的任意一個型又給出一個新型列的初始型，該新型列作為總型列的一部分包含在其中；事實上它正是由新的初始型沿 $n-1$ 個正方向繼續取得的那一部分。

由定理 VIII 和級數展開的一般理論，對型列成立的正是二元、三元領域中的化簡定理（參見博士論文 §\,3）。我們簡要推出主要定理。先給出定義：

「在一個給定型系統中，設有有限多個型被合併為一個模。若一個型能由含有不變量為因子的型表示，或由『較高型』表示，即由該型所屬總型列的較高型表示，或由以更高階含有該模符號的型表示，則稱該型\emph{可化簡}。一個可化簡型列稱為\emph{化簡子}。」 於是有：

\emph{定理 IX：若一個型列的初始型由於它是由與一個化簡子的縮併產生的而可化簡，則由該初始型產生的整個型列都可化簡。}

證明時注意，由型 $f$ 與第二個型 $g$ 縮並而產生的型 $h$，可因 (45.) 看作含有若干同步變量行 $p_\rho,p'_\rho$ 的型 $f$。這類型可由級數展開的一般理論表示為 $f$ 的基本協變式的極式，方法是對每兩個同步變量行 $p_\rho,p'_\rho$ 依次應用級數展開。由 (38.)，出現的基本協變式正是由同步縮並生成的型。不過，級數展開的應用次序仍是任意的；因而可特別選取一個與一般縮並由基本縮並生成相對應的次序。所得基本協變式系統就與型列 $f$ \NFolio{4}{154}相同；由較高缺陷的同步縮併產生的型，被排在由基本縮併產生的型之中。但是對級數展開的任意次序也得到型列 $f$ 的極式，而這一次序可對應第二個基本協變式系統。由於型列窮盡所有不變構成式，第二系統的每一個型都可由型列的極式線性表示，並且是由顯示出同一或更大權下降的型的極式表示。後一點是因為（參見 §\,7）這些極式可看作一個型列 $H$ (52.)（其次數對應於型 $h$）和型列 $f$ 的聯合不變量；$H$ 的每個自身縮並都對應一個權下降，在執行代換 (11.) 後，該下降轉移到符號行並因此轉移到 $f$ 的各型上。\srcfn{*)}{這一考察也支撐等價概念的第二種表述（§\,8 末尾）。關於三元領域中不同基本協變式系統的進一步說明，可見 Study, 前引文, II, §\,7, 定理 7) 和 8)。由我們的定理 VII，同樣結果也適用於 $n$ 個變量。}

型列 $h$ 的任意一個型由 $h$ 的自身縮並而來；也就是說，一方面由 $g$ 與 $f$ 的更高縮並而來，另一方面由 $f$ 或 $g$ 自身的縮並而來。在兩種情形中，級數展開都導向型列 $f$ 的極式，正如上面對初始型 $h$ 所證明的。若特別地 $f$ 是一個化簡子，則得到按該化簡子的極式的展開；因此型列 $h$ 可化簡。

把這個定理應用於完全型系統的化簡，可與二元和三元領域中類似地得到。

\PaperStart{5}{1913}{有理函數域}\NFolio{5}{316}
\setcounter{footnote}{0}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}
{\Large\bfseries 5. 有理函數域\srcfn{1)}{1913 年在維也納自然科學家大會上所作的報告。}}\par
\vspace{1.2em}
埃米·諾特（埃爾朗根）\par
\medskip
J. Ber. d. DMV 22 (1913)，第 316--319 頁
\end{center}

\vspace{2em}

以下這些問題最初來自與 E. Fischer 的談話。此外，其中若干問題，對於\emph{一個}不定元的特殊情形，並且在對係數領域作更一般假設的條件下，已經由 E. Steinitz 提出並解決。\srcfn{2)}{E. Steinitz: Algebraische Theorie der Körper（尤其是 §\,24）。Crelles Journal 137, 1910.}

我所謂「\emph{有理函數域}」，是指其元素為 $n$ 個不定元的有理函數、且係數取自一個給定數域的域；這個數域特別也可以包含所有複數。這類域的例子包括 $n$ 個量的對稱函數域，或更一般地說，允許某個群的置換的 $n$ 個不定元的有理函數全體（Lagrange 屬領域）；此外還有不變量域。

前面最先提到的兩個域與最後一個域之間存在一個特徵性的差別：前者含有 $n$ 個\emph{代數無關函數}，即初等對稱函數；而代數無關不變量的個數總是小於不定元的個數。因此，重要的是，一般地可以通過把若干不定元代以數，把這種第二種的域與第一種的域一一對應起來。所以下文我將限於\emph{第一種的域}，也就是\emph{具有} $n$ \emph{個代數無關函數的域}；藉助這種對應，所得結果隨後便在一般情形下成立。

這些問題圍繞三個基概念而聚集：\emph{有理基、最小基和整性基}。

\textbf{1.} \protect\Example{84}我所謂「\emph{有理基}」，是指該域中的有限個函數，使得域中的每一個函數都能用給定係數領域中的係數表示為這有限個函數的\emph{有理組合}。通過簡單的考察可以證明，每一個有理函數域都有有理基；在\emph{一個}不定元的情形下，這些考察也可見於 E. Steinitz 前引文。例如，按 Lagrange \NFolio{5}{317}定理，初等對稱函數以及一個屬於該群的函數，構成前面提到的 Lagrange 屬領域的一個有理基。

\textbf{2.} 每一個有理基（對於第一種的域而言）必須\emph{至少}含有 $n$ 個函數；如果它\emph{恰好}含有 $n$ 個函數，那麼這些函數必然代數無關，我把這樣的基稱作「\emph{最小基}」。最小基存在性的問題，可以由 Lüroth、Castelnuovo 和 Enriques 的定理部分地回答。\srcfn{1)}{J. Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9, 1875. --- G. Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44, 1893. --- F. Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. 第 21 卷, 1912 年 1 月 21 日。} 由這些定理可知，對於\emph{一個}不定元的域，總存在一個最小基：即該域的 Lüroth 函數，它在分式線性變換之下唯一確定（參見 Steinitz §\,24）。對於兩個不定元的域，當且一般僅當允許係數領域作代數擴張時，最小基總是存在；而對於三個及更多不定元，最小基一般根本不存在。對那些具有最小基的特殊域作特徵刻畫，目前尚未有人嘗試。

我進一步考察了 Lagrange 屬領域中最小基的問題。在這裡它具有如下意義：「\emph{如果屬於群} $G$ \emph{的 Lagrange 屬領域具有一個最小基，那麼具有給定群} $G$ \emph{的方程的}\textbf{全體}\emph{就可以通過參數表示有理地構造出來；並且這是對每一個包含該最小基的係數領域的數域而言的} --- \emph{因此，特別地，如果這個係數領域就是有理數域，那麼對於任意數域都可以這樣做。}」

最簡單的例子由對稱群給出；這裡初等對稱函數構成一個具有有理數係數的最小基。由此得到的參數表示無非就是帶不定係數的方程。如何從這種方程過渡到每一個數域上的任意多的無 Affekt 的方程，則由 Hilbert 的不可約性定理說明。

現在，從 Lüroth 和 Castelnuovo \NFolio{5}{318}的定理直接得到：對於三次和四次方程中出現的所有群，最小基都存在；同時還進一步表明，這個最小基具有有理數係數。因此，\emph{對於任意數域，都可以有理地構造出具有給定群的三次和四次方程全體}。對於循環群和二面體群，存在一個以 $n$ 次單位根域為係數領域的最小基；對於若干其他亞循環群也是如此。最小基究竟是否為某些群所特有，這個問題必須暫且懸而未決。

\textbf{3.} \protect\Example{47}為了達到最後一個基概念，我考察域中所含多項式的全體。我所謂「\emph{整性基}」，是指這些多項式中的有限個，使得域中的每一個多項式都能用給定係數領域中的係數表示為這有限個多項式的\emph{整有理組合}。整性基存在性的問題，例如把不變量系的有限性作為特殊情形包含在內；Hilbert 在他的「數學問題」\srcfn{1)}{D. Hilbert: Mathematische Probleme. 1900 年巴黎報告，第 14 問題。Göttinger Nachr. 1900.} 中以稍有不同的形式，即作為相對整函數的問題提出了它。

目前我只能指出一類整性基存在的域。確切地說，如果該域含有\emph{一個由} $n$ \emph{個多項式組成的系統，使得這些多項式最高維項的齊次結式不為零，那麼整性基存在；它由下述線性型在該域中的不可約方程的所有} $u$ \emph{的係數給出}：\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\] \srcfntext{2)}{在\emph{一個}不定元的情形下，這個不可約方程見於 E. Steinitz 對 Lüroth 定理的證明。} 特別地，如果結式的值等於係數領域的一個\emph{單位}，那麼表示的\emph{整係數性}也得到保證。Lagrange 屬領域給出了這一類域的一個例子，因為初等對稱函數的結式具有值 $\pm 1$。另一個例子（但沒有整係數性）由所有隻含有\emph{一個}代數無關多項式的域給出；這裡整性基與包含所有多項式的最小子域的 Lüroth 函數相同。因此，眾所周知，$n$ 個變量的二次型的所有整有理射影不變量，都是判別式的整函數。

\NFolio{5}{319}上述條件只是整性基存在的充分條件，絕不是必要條件。人們可以容易地構造這樣的域：其中任取 $n$ 個多項式的結式均為零，而這些域仍然具有由上述不可約方程的係數給出的整性基。於是問題產生了：是否即使在最一般的情形下，那個方程的係數也給出整性基？

\PaperStart{6}{1915}{有理函數的域與系統}\NFolio{6}{161}

\begin{center}
{\Large\bfseries 6. 有理函數的域與系統}\par
\vspace{0.6em}
埃米·諾特（埃爾朗根）\par
\vspace{1.2em}
Math. Ann. 76 (1915)，第 161--196 頁
\end{center}

\vspace{2em}

\protect\Example{85}本文研究任意的有理函數系統和整有理函數系統中的基問題；並且，由於所採用的域論方法，使得對於由有理函數構成的域------有理函數域\srcfn{*)}{參看在維也納自然科學家會議時所作的預先通報：Rationale Funktionenkörper --- Jahresber. d. D. Math.-Ver. 22 (1913) ---，其中給出了問題以及有關函數域的結果的概覽。}------解決這些問題顯得是本質性的，而把結果推廣到任意系統則作為其後果而得到。

關於一般系統的基問題，到目前為止只知道由 Hilbert 定理（Math. Ann. 36）所保證的模基存在性。下文中，有理可表示性問題由每一個任意系統的有理基的存在性完全解決（§\,7）；域的有理基已在 §\,4 中得到。有理基的這種存在性使我們處處可以從抽象定義的域或系統出發，從而避免那些只由有理基的特殊選擇、而不是由系統本身造成的困難，例如特殊分母或基函數的基本點的出現。

對於域，還處理最小基的問題，即由代數無關函數構成的有理基的問題（§\,6）。域論方法還導向一個特殊的有理基，即對合基\srcfn{**)}{這個名稱的選擇，是因為在幾何解釋中，有理函數域代表線性空間中最一般的對合。}（§\,5）；它對於由多項式構成的整環（§\,8）變得特別重要。在那裡它給出一個具有固定分母的表示（這個分母是由整環所確定的某個函數的冪），例如在不變量的典型表示這個特殊情形中已知的那樣。

現在，從有理可表示性出發，要儘可能廣泛地推出關於整有理可表示性的後果，也就是關於狹義有限性問題的後果。

迄今為止已知的有限性定理都依賴於這樣一個事實：Hilbert 的模基定理對所有這樣的系統保證有限性，即在其中一個表示 \[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\] \NFolio{6}{162}會導致第二個表示 \[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k
\] 其中 $B_i$ 屬於該系統，並且次數低於 $F$。

與此相反，有理基定理和域論方法允許在性質完全不同的假設下推出有限性。

因此，作為對 Hilbert 一個問題（Math. Probleme, 第 14 \protect\Example{50}問題）的部分回答，可以得到一類相對整函數（第一類相對整領域），它們是有限整環，並且其整性基由上述對合基給出（§\,10）。與 Hilbert 對 Kronecker 關於代數整數基本系統的定理的證明（Volle Invariantensysteme, §\,2; Math. Ann. 42）相類似，還可以證明所有正則多項式系統------即所有能夠映到沒有基本點的系統上的系統------都具有整性基（§\,12）；而沒有整性基的非正則系統則很容易給出。作為這個事實的一個簡單例子，可以提到如下定理：「在一個不定元的任意無窮多項式系統中，存在其中有限多個多項式，使得該系統中的每個多項式都能表示為這有限多個多項式的整有理組合。」進一步的例子見於 §\,13。

最後，末尾幾節（§§\,14 和 15）給出基定理關於整係數性的加強。

研究中的一個本質工具是 §\,3 \protect\Example{3}\protect\Example{105}的傳遞原理。按照該原理，對於這裡提出的所有基問題，只需考慮那些系統，其中不定元個數與該系統中代數無關函數的個數相一致。

本文工作的推動來自與 E. Fischer 先生的談話，特別是來自他關於 Lagrange 屬領域的最小基的問題。與此相關的研究------它們導向具有預定群的方程的構造（參見所引關於「Rationale Funktionenkörper」的通報第 2 部分）------將留待另一篇發表。

\NFolio{6}{163}本文相對於原先通報的本質擴展在於：那裡只對域或特殊整環陳述的基定理，在這裡被轉移到任意系統上。這個轉移藉助於任意系統的最小包含域這一概念以簡單方式實現；這個概念是整環的分式域的推廣（§\,7）。促使我形成這一概念的是這樣一個事實：K. Hentzelt 先生在得知域的有理基以後，能夠繞道 Hilbert 的模基來證明任意系統有理基的存在性。我關於正則系統整性基的定理，也來自 K. Hentzelt 的觀察：我用於整環的論證，在同樣假設下對任意系統也有效；此外，我還應感謝 Hentzelt 先生的一些零星的小評論。

最後還應提到，在一個不定元的情形下，域的有理基和最小基見於 E. Steinitz 的「Algebraische Theorie der Körper」, §\,24（Crelles Journ. 137）；在那裡係數領域取為最一般意義下的域。這裡給出的定理在這些更一般的假設下能在多大程度上保持成立，這個問題下文不予討論；無論如何，證明需要修改，因為例如函數行列式理論的工具對於特徵 $p$ 的域失效。

\section*{§\,1. 域 $\Kfield_{n\rho}$ 與系統 $\Ssys_{n\rho}$。}

下文中我們研究 $n$ 個不定元的有理函數系統，特別是有理函數域。

因此，$f(x_1\cdots x_n)$、$g(x_1\cdots x_n)$、\ldots{}\ldots{}，或簡寫為 $f(x)$、$g(x)$、\ldots{}\ldots{}，總是指 $x_1\cdots x_n$ \protect\Example{33}的有理函數；並且假定它們處於既約表示中，即分子與分母互素。整有理函數（多項式）用大寫字母表示，$F(x)$、$G(x)$、\ldots{}\ldots{}。係數領域 $\Omega$ 假定為某個數域；它尤其也可以包含所有複數。$\Omega$ 還可以包含有限多個參數。

來自 $\Omega$ \NFolio{6}{164}的量，即所有零次函數，總是算作屬於該系統。

在這些約定下，由有理函數組成的域------有理函數域------可以抽象地定義。

\emph{定義 \protect\Example{62}I：一個有理函數系統若滿足下列條件，則稱為一個域：}
\begin{enumerate}
\item \emph{連同 $f(x)$，並且對 $\Omega$ 中任意量 $c$，它也含有 $c\cdot f(x)$。}
\item \emph{連同 $f(x)$ 和 $g(x)$，它總也含有 $f(x)+g(x)$、$f(x)\cdot g(x)$，並且在 $g(x)\ne0$ 時含有商 $f(x):g(x)$。}\srcfn{*)}{這裡 $f(x)$ 與 $g(x)$ 也可以是零次的，即 $\Omega$ 中的量。}
\end{enumerate}
特殊的域是那些通過向 $\Omega$ 添加有限多個有理函數 \[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\] 而產生的域；它們記作 \[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{或}\quad
  \Omega(f_1\cdots f_k)
\] \srcfn{**)}{這些「特殊域」已經窮盡所有域的總體，這一點在 §\,4 中得出。} 在這些特殊域中，我們還提到由向 $\Omega$ 添加 $x_1\cdots x_n$ 所產生的域 \[
  \Omega(x_1\cdots x_n)
\] 它等同於所有以 $\Omega$ 中元素為係數的 $x_1\cdots x_n$ 的有理函數全體。

我們還（沿用 E. Steinitz）引入中間域的概念：
\begin{quote}
「如果一個域 $\Mfield$ 含有 $\mathfrak{L}_1$ 且包含於 $\mathfrak{L}_2$，則稱它位於 $\mathfrak{L}_1$ 與 $\mathfrak{L}_2$ 之間；」
\end{quote}
於是定義 I 也容許如下表述：

$n$ 個不定元的有理函數域，是 $\Omega$ 與 $\Omega(x_1\cdots x_n)$ 之間的一箇中間域，並且它在至少一個函數中實際含有這 $n$ 個不定元。

除了不定元的個數外，對於有理函數系統還出現另一個特徵數，即代數無關函數的個數，或代數秩，由如下定義給出。

\emph{定義 II：如果一個有理函數系統中可以指定 $\rho$ 個代數無關函數，而該系統中任意 $(\rho+1)$ 個函數都是代數相關的，則稱該系統具有代數秩 $\rho$。}\srcfn{***)}{稱 $\rho$ 個函數 $f_1(x)\cdots f_\rho(x)$ 代數無關，是指從任何關係 \[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad\text{關於 }x_1\cdots x_n\text{ 恆等}
\] 都推出 \[
F(\lambda_1\cdots \lambda_\rho)=0\quad\text{關於 }\lambda_1\cdots \lambda_\rho\text{ 恆等}.
\] 反之，則稱它們代數相關。}

$n$ \NFolio{6}{165}個不定元、代數秩為 $\rho$ 的有理函數系統（有限個或無窮多個）用雙重下標表示為 \[
  \Ssys_{n\rho}
\] 特別地，記號 \[
  \Kfield_{n\rho}
\] 表示 $n$ 個不定元、代數秩為 $\rho$ 的域。有不等式 \[
  1\leq \rho\leq n.
\]

我們再給出一些域 $\Kfield_{nn}$ 和 $\Kfield_{n\rho}$ 的例子：

1. 域 $\Kfield_{nn}$ 包括 Lagrange 屬領域，它們可以定義為
\begin{quote}
「$x_1\cdots x_n$ 的所有有理（以及整有理）函數的總體，這些函數允許 $x_1\cdots x_n$ 的某個置換群 $G$ 的置換。」
\end{quote}
它們總是包含對稱函數域，因而也包含 $n$ 個代數無關的初等對稱函數。

2. 域 $\Kfield_{n\rho}$ 包括射影不變量域，它們由一個或多個基本型的所有有理（以及整有理）不變量構成。\srcfn{*)}{只考慮行列式為 $1$ 的變換是適宜的；這樣，任意多個不變量的任意有理組合仍然允許該變換，並且確實得到一個域。單獨取出的齊次、等重不變量不構成域，但它們構成一個系統 $\Ssys_{n\rho}$。} 這裡 $\rho<n$，因為代數無關不變量的個數總是小於係數的個數。

對於射影群的子群所對應的不變量域，也有相應的說法。

\section*{§\,2. 關於代數相關函數的引理。}

本節的引理將在 §\,3 中說明：系統的代數秩就是它真正的特徵數。確切地說，該引理說明，通過依次把若干不定元專門化為數，使得 $\rho$ 個代數無關函數仍保持代數無關，則任意一個代數依賴於這 $\rho$ 個函數的函數，既不能恆等為零，也不能變為不定。

因此，設系統 \[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\] 具有代數秩 $\rho$，其中 $\rho<n$，並設 $h(x)$ 是一個代數依賴於函數 \NFolio{6}{166}(1) 的有理函數。由已知定理，(1) 的函數矩陣的秩等於 $\rho$。因此，例如可以給不定元重新命名，使得 \[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\] 其中 $G(x)$ 照例表示函數 (1) 的公分母。

\emph{現在選擇數 $a$，使得乘積 $G(x)\cdot\Gamma(x)$ 不被 $(x_i-a)$ 整除}，這裡 $i$ 被理解為 $\rho+1,\rho+2,\ldots,n$ 中的一個數。這樣，當 $x_i=a$ 時，函數 (1) 的公分母不可能消失，並且 $\rho$ 個函數 \[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\] 同樣代數無關。按我們的說法，系統 (1) 的代數秩在代入 $x_i=a$ 後保持不變。

設 $h(x)$ 關於函數 (1) 所滿足的不可約方程為 \[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\] 其中 $A_0(g_1\cdots g_\rho)$ 與 $A_\tau(g_1\cdots g_\rho)$ 不恆等為零。為了由此過渡到多項式之間的恆等式，我們置 \[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\] 並注意到------由於假定 $h(x)$ 為既約表示------$H_1(x)$ 與 $H_2(x)$ 互素。由 (5)，(4) 變為 \[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\] 其中 $B_k$ 是 $G,G_i$ 中的齊次型，並且非負指數 $\sigma_k$ 中至少有一個必須為零。

現在假設 $H_1(x)$ 可被 $(x_i-a)$ 整除。那麼由 (6)，\[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\] 也會被 $(x_i-a)$ 整除。按假設，這對於 $G(x)$ 是排除的；於是由 $B_\tau$ 的可整除性還會推出 \[
  A_\tau=B_\tau:G^\lambda
\] 的可整除性，並且函數 (3) 之間就會存在關係 $A_\tau=0$，這與所假定的代數無關性矛盾。最後，由於 $H_2(x)$ 與 $H_1(x)$ \NFolio{6}{167}互素，它也不能被 $(x_i-a)$ 整除；\srcfn{*)}{這個最後結論依賴於既約表示；若作代入 $x_i=a$, $x_k=b$ 而其餘假設保持，則不再可能。那時 $H_1(x)$ 與 $H_2(x)$ 可能同時消失，商在代入下會變成不定的 $=\frac00$；例如 \[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\] 在代入 $x_3=0$, $x_4=0$ 時。} 因而 $H_1(x)$ 可被 $(x_i-a)$ 整除的假設導致矛盾。以同樣方式可證明 $H_2(x)$ 也不能被 $(x_i-a)$ 整除。因此函數 $[h(x)]_{x_i=a}=k(x)$ 既不能恆等為零，也不能變為不定。

上述結論現在可以再次應用於系統 (3) 和函數 $k(x)$，後者也再次假定為既約表示；繼續這個過程，最終得到如下引理。

\emph{引理：兩個系統} \[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\] \emph{各自具有代數秩 $\rho$，其中 $\rho<n$，並且例如設} \[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\] \emph{數} \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] \emph{應當選得使得在代入} \[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\] \emph{時，乘積 $G(x)\cdot\Gamma(x)$ 不消失，也就是系統 (1) 的代數秩被保持。在連續代入} \[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\] \emph{中，函數 $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ 每次都化為既約表示。在這些假設下，在函數 $h^*(x_1\cdots x_\rho)$ 中，分子和分母都不能恆等為零，並且該函數也不能變為 $\frac00$。}\srcfn{**)}{例如，在前注中的函數 $h(x)$ 中，連續代入給出 \[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{§\,3. 系統 $\Ssys_{n\rho}$ 到系統 $\Ssys^*_{\rho\rho}$ 的一一映射。}

\NFolio{6}{168}由引理，我們將立即得到把系統 $\Ssys_{n\rho}$ 映到系統 $\Ssys^*_{\rho\rho}$ 的映射，即通過把若干不定元替換為數；由此，代數秩 $\rho$ 顯示為真正的特徵數。

由於 $\Ssys_{n\rho}$ 具有代數秩 $\rho$，所以存在 $\Ssys_{n\rho}$ 中的 $\rho$ 個函數 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& g_1(x)\cdots g_\rho(x),
\end{array}
\] 它們代數無關。此外，如果 $f(x)$ 表示 $\Ssys_{n\rho}$ 中任意函數，則系統 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1(x)\cdots g_\rho(x),\ f(x)
\end{array}
\] 也具有代數秩 $\rho$，並且系統 (1) 與 (2) 滿足引理的條件。\srcfn{*)}{如有必要，不定元應重新編號。}

因此，若按照引理確定數 \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] 使得系統 (1) 的代數秩 $\rho$ 在代入下保持不變------這可以用任意多種方式做到------則由 \[
\begin{array}{c}
[f(x)]_{(x_n=a_n)}=f^{(n-1)}(x);\quad
[f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x);\\[0.25em]
[f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}=f^*(x_1\cdots x_\rho)
\end{array}
\] 所定義的函數，即 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& f^*(x_1\cdots x_\rho)
\end{array}
\] 其分子與分母都不能恆等為零。

現在讓 $f(x)$ 遍歷 $\Ssys_{n\rho}$ 中所有（有限或無窮多個）函數。我們考慮由所有函數 (3) 的總體組成的系統；它具有以下性質：

1. 它具有代數秩 $\rho$；因為它包含由 (1) 得到的函數 \[
g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\] 這些函數由於 $a_n,a_{n-1},\ldots,a_{\rho+1}$ 的選擇而代數無關。因此該系統記為 \[
\Ssys^*_{\rho\rho}
\] \srcfn{**)}{相應地，$f^*(x)$、$g^*(x)$、\ldots{}\ldots{}應始終理解為映射函數，即 $x_1\cdots x_\rho$ 的函數。}

2. 函數 $f(x)$ 與 $f^*(x)$ 的對應毫無例外地是一一對應。

事實上，如果 $f_1(x)$ 和 $f_2(x)$ 屬於 $\Ssys_{n\rho}$，則它們的差 \[
d(x)=f_1(x)-f_2(x)
\] 也代數依賴於系統 (1)；並且 \[
d^*(x)=f_1^*(x)-f_2^*(x).
\] 由於 $d(x)$ 連同系統 (1) 滿足引理的條件，由 \[
d(x)\ne0
\] 必然推出 \[
d^*(x)\ne0;
\] 換言之，$\Ssys_{n\rho}$ 中不同的函數對應於 $\Ssys^*_{\rho\rho}$ 中不同的函數。

3. 從 $\Ssys^*_{\rho\rho}$ 中函數之間的每一個關係 \[
F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
\quad\text{關於 }x_1\cdots x_\rho\text{ 恆等}
\] 對於 $\Ssys_{n\rho}$ 中唯一對應的函數，推出 \[
F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
\quad\text{關於 }x_1\cdots x_n\text{ 恆等}.
\] \NFolio{6}{169}因為連同 $f_1(x),f_2(x),\ldots,f_k(x)$，這些函數的每一個有理組合也代數依賴於系統 (1)。

此外還得出 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& h(x)=F\bigl(f_1(x)\cdots f_k(x)\bigr):\\
& h^*(x)=F\bigl(f_1^*(x)\cdots f_k^*(x)\bigr).
\end{array}
\] 因此，由引理得：\[
h(x)\ne0\quad\text{則也有}\quad h^*(x)\ne0;
\] 證畢。

綜上，我們得到：

\emph{定理 I：對每一個由（有限或無窮多個）有理函數組成的系統 $\Ssys_{n\rho}$，可以用任意多種方式配以一個一一對應的系統 $\Ssys^*_{\rho\rho}$，使得 $\Ssys^*_{\rho\rho}$ 的函數之間存在的所有關係也在 $\Ssys_{n\rho}$ 中保持，反過來也如此。特別地，由 (4)，一個域 $\Kfield_{n\rho}$ 又對應於一個域 $\Kfield^*_{\rho\rho}$。}

由定理 I 我們得出一個簡化所有後續證明的結論：\emph{如果系統 $\Ssys_{n\rho}$ 的某些性質由系統函數之間的有限或無窮多個關係來刻畫，那麼只要這些性質對一個映射系統 $\Ssys^*_{\rho\rho}$ 成立，它們也對系統 $\Ssys_{n\rho}$ 成立。}

我們簡稱這個結論為「傳遞原理」。

\NFolio{6}{170}這個映射最簡單的例子由代數不變量理論提供。事實上，通過線性變換，總可以把基本型的某些係數數值地固定，使得對特殊型成立的所有關係在一般情形下也仍然成立。

\section*{§\,4. 域 $\Kfield_{n\rho}$ 的有理基。}

在下面圍繞基概念展開的研究中，我們將始終使用 §\,3 的「傳遞原理」。我們首先證明域的基的存在性，但把定義作一般表述：

\emph{定義 III：$\Ssys_{n\rho}$ 中有限多個函數稱為有理基，如果 $\Ssys_{n\rho}$ 中每個函數都能用 $\Omega$ 中係數表示為這有限多個函數的有理組合。}

有理基必須含有 $\rho$ 個代數無關函數，因為從有理基導出的系統的代數秩等於有理基的代數秩。

我們首先說明，有理基的存在性證明容許傳遞原理。確切地說，定義 III 可以表述如下：

$\Ssys_{n\rho}$ 中的函數 \[
g_1(x),\ g_2(x),\ldots,g_k(x)
\] 構成一個有理基，當且僅當滿足無窮多個關係 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& f(x)=\gamma\bigl(g_1(x)\cdots g_k(x)\bigr),
\end{array}
\] 其中 $f(x)$ 遍歷 $\Ssys_{n\rho}$ 中所有函數，$\gamma$ 表示 $k$ 個變元的有理函數，並隨 $f$ 而改變。

於是，如果在映射系統 $\Ssys^*_{\rho\rho}$ 中，一個有理基由 \[
g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\] 給出，並因而有關係 \[
f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\] 那麼由定理 I，關係 (1) 對 $\Ssys_{n\rho}$ 成立。因此，\emph{關於有理基的傳遞原理}說：

\emph{由映射系統 $\Ssys^*_{\rho\rho}$ 的有理基的存在性，推出原系統 $\Ssys_{n\rho}$ 的有理基。}\srcfn{*)}{這裡處理的每一個基問題，都相應地表述傳遞原理。}

為了證明所有域 $\Kfield_{n\rho}$ 的有理基存在，我們因此可以限於域 $\Kfield^*_{\rho\rho}$；這裡，對 E. Steinitz 所用論證的一個直接推廣即可達到目的。\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, §\,24, Crelles Journ. 137 (1909).}

設 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1^*(x_1\cdots x_\rho),\ldots,g_\rho^*(x_1\cdots x_\rho)
\end{array}
\] 是 $\Kfield^*_{\rho\rho}$ 中 $\rho$ \NFolio{6}{171}個代數無關函數組成的系統。通過消去 $x_1\cdots x_\rho$，得到 $\rho$ 個關係：\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& F_1\bigl(g_1^*(x)\cdots g_\rho^*(x),x_1\bigr)=0,\ldots,
F_\rho\bigl(g_1^*(x)\cdots g_\rho^*(x),x_\rho\bigr)=0,
\end{array}
\] 其中在每個關係 $F_i=0$ 中，不定元 $x_i$ 都實際出現；否則，與假設相反，函數 (2) 之間會存在代數依賴。關係 (3) 說明 \[
x_1,x_2,\ldots,x_\rho
\] 相對於 \[
\Omega\bigl(g_1^*(x)\cdots g_\rho^*(x)\bigr)
\] 是代數元素。因此，通過添加 $x_1\cdots x_\rho$ 而產生的域 \[
\Omega\bigl(g_1^*\cdots g_\rho^*;\ x_1\cdots x_\rho\bigr)=\Omega(x_1\cdots x_\rho)
\] 是 $\Omega(g_1^*\cdots g_\rho^*)$ 的有限代數擴張。由一個已知定理，\srcfn{**)}{例如參見 Weber, Lehrbuch d. Algebra I, §\,144（第一版）或 §\,55（小版）。} $\Kfield^*_{\rho\rho}$ 作為 $\Omega(g_1^*\cdots g_\rho^*)$ 與 $\Omega(x_1\cdots x_\rho)$ 之間的中間域，本身是 $\Omega(g_1^*\cdots g_\rho^*)$ 的代數擴張，而 $\Omega(x_1\cdots x_\rho)$ 是 $\Kfield^*_{\rho\rho}$ 的代數擴張。因此，$\Kfield^*_{\rho\rho}$ 由 $\Omega(g_1^*\cdots g_\rho^*)$ 通過添加 $\Kfield^*_{\rho\rho}$ 中有限多個元素得到，或者也可以通過添加\emph{一個}適當選擇的函數得到；也就是說，有 \[
\Kfield^*_{\rho\rho}
=\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
=\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

由傳遞原理，我們因此有：

\emph{定理 II：每一個域 $\Kfield_{n\rho}$ 都具有一個代數秩為 $\rho$ 的有理基；特別地，有理基可以選得使它至多含有 $\rho+1$ 個函數。}

設 $\Kfield_{n\rho}$ 中 $\rho$ 個代數無關函數的一個任意系統由 $h_1(x)\cdots h_\rho(x)$ 給出，它可由上述方法擴充為一個有理基：\[
h_1(x)\cdots h_\rho(x);\ h_{\rho+1}(x)\cdots h_\sigma(x)
\] 由定義性質，存在關係：\[
\begin{array}{ll}
h_i(x)=\chi_i\bigl(g_1(x)\cdots g_k(x)\bigr)&(i=1,2,\ldots,\sigma),\\
g_j(x)=\psi_j\bigl(h_1(x)\cdots h_\sigma(x)\bigr)&(j=1,2,\ldots,k),
\end{array}
\] 其中 $\chi_i$、$\psi_j$ 表示其變元的有理函數；也就是說：

從任意一個有理基，通過雙有理變換可得到任何另一個有理基；並且：

如果 \[
h_1(x)\cdots h_\rho(x)
\] 是 $\Kfield_{n\rho}$ 中 $\rho$ 個代數無關函數的一個任意系統，那麼 $\Kfield_{n\rho}$ 是 \[
\Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\] 上的（有限）代數域。

\section*{§\,5. 域 $\Kfield_{n\rho}$ 的對合型與對合基。}

在 §\,4 \NFolio{6}{172}中構造的每個有理基都有一個缺點，即依賴任意選擇的起始函數；現在我們證明存在一個\emph{由域唯一確定的有理基}。

由 §\,4，$\Omega(x_1\cdots x_\rho)$ 是 $\Kfield^*_{\rho\rho}$ 的代數擴張，設其次數為 $i$；並且由於 \[
\Kfield^*_{\rho\rho}(x_1\cdots x_\rho)=\Omega(x_1\cdots x_\rho)
\] 它由添加元素 $x_1\cdots x_\rho$ 而產生，這些元素相對於 $\Kfield^*_{\rho\rho}$ 是代數的。因此我們考慮相對於 $\Kfield^*_{\rho\rho}$ 不可約的整函數 $\Phi^*(z,u)$，其零點為 \[
z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\] 並且它關於 $z$ 是 $i$ 次的。此外，作為與 $[z-u(x)]$ 共軛的量的乘積，$\Phi^*(z,u)$ 是 $z,u_1\cdots u_\rho$ 的 $i$ 維齊次型；因此，它含有一個來自 $\Kfield^*_{\rho\rho}$、不含 $u$ 的函數作為 $z^i$ 的係數。如果我們通過除法使這個最高係數等於 $1$，則不可約函數 $\Phi^*(z,u)$ 被唯一確定。這樣定義的齊次型 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle \Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] 稱為 $\Kfield^*_{\rho\rho}$ 的\emph{對合型}；\srcfn{*)}{這個名稱的理由將在本節末尾變得清楚；$\sum'$ 表示求和遍及除 $z^i$ 以外的所有項。} 由 (1) 得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \Phi(z,u)=z^i+\sum{}'g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] 作為 $\Kfield_{n\rho}$ 的\emph{對合型}。

對合型 $\Phi^*(z,u)$ 的係數將會表明是 $\Kfield^*_{\rho\rho}$ 的一個有理基；也就是說，有關係 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\bigr)=\Kfield^*_{\rho\rho}\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{array}
\] 證明如下。注意到 $\Phi^*(z,u)$ \NFolio{6}{173}的係數屬於 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$，並且由於它相對於 $\Kfield^*_{\rho\rho}$ 不可約，它對於這個子域更加不可約。因此 $\Phi^*(z,u)$ 給出 $u(x)$ 相對於 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 的不可約方程。於是 $\Omega(x_1\cdots x_\rho)$ 是 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 的一個代數擴張，次數為 $i$。由於 $\Kfield^*_{\rho\rho}$ 位於 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 與 $\Omega(x_1\cdots x_\rho)$ 之間，次數相等按已知事實蘊涵域相等，從而得到關係 (3)。由傳遞原理，$\Phi(z,u)$ 的係數相應地給出 $\Kfield_{n\rho}$ 的一個有理基；即我們有：

\emph{定理 III：對合型的係數構成一個由域確定的有理基，即對合基；對於域 $\Kfield_{\rho\rho}$，這個基是唯一確定的。}\srcfn{*)}{對於域 $\Kfield_{n\rho}$，對合型可能依賴於映射；唯一性可以通過帶不定係數的映射獲得。}

我們補充這個事實的一個非有理解釋，它建立了與對合的幾何理論的聯繫。

在一個擴張域中，$\Phi^*(z,u)$ 分解為線性因子如下：\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \Phi^*(z,u)=(z-u_1x_1-\cdots-u_\rho x_\rho)(z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\[0.25em]
& \qquad\qquad\quad (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{array}
\] 與 (1) 比較可知，函數 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\] 等同於下列各行量的初等對稱函數：\[
\begin{array}{@{}l@{\quad}cccc@{}}
(5)&x_1&x_2&\cdots&x_\rho\\
&x_1^{(1)}&x_2^{(1)}&\cdots&x_\rho^{(1)}\\
&\vdots&&&\\
&x_1^{(i-1)}&x_2^{(i-1)}&\cdots&x_\rho^{(i-1)}.
\end{array}
\] 因此，$\Kfield^*_{\rho\rho}$ 中每一個函數，作為這些初等函數的有理組合，都關於量行 (5) 對稱；反過來，量行 (5) 的每個對稱函數都屬於 $\Kfield^*_{\rho\rho}$。

於是，當 \[
f^*(x)=\frac{F^*(x)}{H^*(x)}
\] \NFolio{6}{174}遍歷 $\Kfield^*_{\rho\rho}$ 中所有函數時，存在一個無窮多關係組成的系統：\[
\begin{array}{@{}l@{\quad}c@{}}
(6)&\displaystyle \frac{F^*(x)}{H^*(x)}=\frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=\frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})};
\end{array}
\] 或概括為：\[
F^*(x^{(k)})H^*(x^{(l)})-F^*(x^{(l)})H^*(x^{(k)})=0\qquad\Bigl(\genfrac{}{}{0pt}{}{k}{l}=0,1,\cdots,(i-1)\Bigr);
\] 其中 $F^*(x^{(k)})$ 和 $H^*(x^{(k)})$ 都不恆等為零，因為它們與 $F^*(x)$、$H^*(x)$ 共軛，並且形式上對稱。

反過來，對於滿足無窮多關係 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)&F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,\qquad H^*(\xi)\ne0
\end{array}
\] 的每一行量 $\xi$，都可得到其屬於量行 (5)。

事實上，如果 $G^*(x)$ 表示 $\Phi^*(z,u)$ 的係數的公分母，那麼由假設 (7)，函數 \[
G^*(\xi)\cdot\Phi^*(z,u;\xi)
\] 它關於 $\xi$ 也為整函數，並不恆等為零------也就是說，$\Phi^*(z,u;\xi)$ 的係數不變成不定------且具有零點 \[
z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho
\] 由於 (7)，$\Phi^*(z,u;x)$ 因而也具有零點 $z=u(\xi)$；也就是說，$\xi$ 屬於量行 (5)。若 $\xi$ 滿足關於某個共軛量行的方程系統，則由 (6) 有相應斷言：\[
F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] 因此，量行 (5) 被定義為方程系統 \[
F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] 的解 $\xi$，其中 $\frac{F^*(x)}{H^*(x)}$ 遍歷 $\Kfield^*_{\rho\rho}$ 中所有函數；這裡的行 $x$ 也可以由任何共軛行來替換。

從幾何上說，若把每一行 $x$ 解釋為一個點，則 (7) 的解在一個 $\rho$ 維線性空間中表示 $\infty^\rho$ 個點群，每個點群有 $i$ 個點，並且這個群中的任意一個點唯一決定該個別群。這樣的點群系統稱為「\emph{線性空間中的對合}」。\srcfn{*)}{(7) 中被排除的那些解，即 $F^*(\xi)=0$, $H^*(\xi)=0$ 的解，以及與對合基相應的方程系統中被排除的解，稱為對合的基本點；其中還包括由齊次化產生的點，即「位於無窮遠處」的點。}

相應地，一個域 $\Kfield_{n\rho}$ \NFolio{6}{175}刻畫了一個由曲線、曲面等等組成的線性空間中的對合。

根據上面的討論，$\Omega(x_1\cdots x_\rho)$ 關於 $\Kfield^*_{\rho\rho}$ 的次數 $i$ 等於滿足附加條件 $H^*(\xi)\ne0$ 的 (7) 的解系統個數------我們可以把它們稱為 $\Kfield^*_{\rho\rho}$ 的解系統。因此，用於證明對合基存在性的論證也允許如下非有理的表述：

「如果 $\Lsys^*$ 是 $\Kfield^*_{\rho\rho}$ 的一個因子，並且域 $\Lsys^*$ 的每一個解系統也是 $\Kfield^*_{\rho\rho}$ 的一個解系統，那麼 $\Lsys^*$ 與 $\Kfield^*_{\rho\rho}$ 相同。」

由傳遞原理，對於 $\Kfield_{n\rho}$ 的因子 $\Lsys$ 也有相應說法。

\section*{§\,6. 域 $\Kfield_{n\rho}$ 的最小基。}

本節給出已知定理的概覽，但採用一種由傳遞原理和有理基存在性所可能的擴展表述。

\emph{定義 IV：$\Kfield_{n\rho}$ 的有理基若只含有最小數目 $\rho$ 個函數，則稱為最小基；這些函數於是必須是代數無關的。}

由 Lüroth、Castelnuovo 和 Enriques 的定理\srcfn{*)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc., 第 21 卷, 1912 年 1 月 21 日。} 得到如下事實：

I. 每一個域 $\Kfield_{n1}$ 都具有一個最小基，即該域的 Lüroth 函數，它在分式線性變換之下唯一確定。

II. 對於域 $\Kfield_{n2}$，如果允許係數領域 $\Omega$ 作代數擴張，則最小基總是存在，並且一般也只有在這種情況下存在。

III. 對於域 $\Kfield_{n\rho}$（$\rho\ge3$），一般不存在最小基。對於具有最小基的特殊域 $\Kfield_{n\rho}$，尚未嘗試作出特徵刻畫。

我們簡要說明 E. Steinitz 給出的域 $\Kfield^*_{11}$ 情形下 Lüroth 定理的證明：\srcfn{**)}{前引文，§\,24。}

設 $\Phi^*(z,u)$ 為 $\Kfield^*_{11}$ 的對合型，$\psi^*(x)$ 為 $\Phi^*(z,u)$ 的任意一個實際含有不定元 $x$ 的係數。可以看出，$\Omega(x)$ 關於 $\Omega(\psi^*(x))$ 的次數等於 $\Omega(x)$ 關於 $\Kfield^*_{11}$ \NFolio{6}{176}的次數，由此推出域相等。此外，如果 $\Omega(\chi^*(x))$ 等於 $\Omega(\psi^*(x))$，則 $\chi^*(x)$ 與 $\psi^*(x)$ 的相互有理依賴蘊涵這兩個函數之間的分式線性依賴。

因此，由傳遞原理，Lüroth 定理也容許如下表述：

\emph{域 $\Kfield_{n1}$ 的最小基由對合基中的任意一個函數構成；並且 $\Kfield_{n1}$ 的對合基中任意兩個函數彼此分式線性地依賴。}

G. Castelnuovo 藉助對合的幾何理論，對由三個函數的有理基導出的域 $\Kfield^*_{22}$ 證明事實 II。由於傳遞原理在係數領域 $\Omega$ 的有限代數擴張下也保持有效，有理基的存在性便使這個證明對所有域 $\Kfield_{n2}$ 完成。

關於 III，應當指出，Enriques 構造了三維空間中的一個非有理對合；也就是說，一個沒有最小基的域 $\Kfield_{33}$。

\section*{§\,7. 任意系統 $\Ssys_{n\rho}$、線性族 $\Lsys_{n\rho}$ 以及有理函數的整環 $\Jdom_{n\rho}$。有理基的存在。}

由域 $\Kfield_{n\rho}$ 的有理基的存在性，現在可以推出任意有理函數系統和整有理函數系統的有理基。我們按照這些系統由加法、乘法和除法這些基本運算相互逐次產生的順序來排列它們。

I. 如往常一樣，$\Ssys_{n\rho}$ 表示 $n$ 個不定元的有理函數（或整有理函數）的任意系統，其代數秩為 $\rho$。來自 $\Omega$ 的量也算作屬於這個系統。

II. 如果系統 $\Lsys_{n\rho}$ 滿足下列條件，則稱它為\emph{線性族}：

1. 與 $f(x)$ 同時，$\Lsys_{n\rho}$ 總還包含 $c\cdot f(x)$，其中 $c$ 是 $\Omega$ 中的任意量；

2. 與 $f(x)$ 和 $g(x)$ 同時，$\Lsys_{n\rho}$ 總還包含 $f(x)+g(x)$。

III. 線性族 $\Jdom_{n\rho}$ 在進一步滿足下列條件時稱為\emph{整環}：

3. 與 $f(x)$ 和 $g(x)$ 同時，$\Jdom_{n\rho}$ 總還包含 $f(x)\cdot g(x)$。

IV. 整環 $\Kfield_{n\rho}$ 在進一步滿足下列條件時稱為\emph{域}：

4. 與 $f(x)$ 和 $g(x)$ 同時------其中 $g(x)\ne0$------$\Kfield_{n\rho}$ 總還包含商 $f(x):g(x)$。

條件 1 到 4 就是 §\,1 中對域給出的條件。\srcfn{*)}{$f(x)$ 和 $g(x)$ 也可以是零次的，即為 $\Omega$ 中的量。}

\NFolio{6}{177}現在要把這些領域依次由彼此推出。

a) 任意系統 $\Ssys_{n\rho}$ 由下列要求擴充為一個線性族 $\Lsys_{n\rho}$：

除 $\Ssys_{n\rho}$ 之外，$\Lsys_{n\rho}$ 包含所有且僅包含那些函數 $h(x)$，這些函數可用 $\Ssys_{n\rho}$ 中有限個函數並以 $\Omega$ 中的係數線性表示：\[
h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\] 其中 $f_1(x)\cdots f_k(x)$ 遍歷 $\Ssys_{n\rho}$ 中的全部函數，而 $c_1\cdots c_k$ 遍歷 $\Omega$ 中的全部量。

因為把系統中函數的有理組合添加進去，會保持一個系統的代數秩不變。$\Lsys_{n\rho}$ 滿足條件 1 和 2，因而是線性族。並且，任何包含 $\Ssys_{n\rho}$ 的線性族，按 1 和 2 也包含 $\Lsys_{n\rho}$；所以 $\Lsys_{n\rho}$ 是包含 $\Ssys_{n\rho}$ 的最小線性族。

b) 相應地，從線性族 $\Lsys_{n\rho}$ 由下列要求產生包含它的最小整環 $\Jdom_{n\rho}$：

除 $\Lsys_{n\rho}$ 之外，$\Jdom_{n\rho}$ 包含所有且僅包含那些函數 $h(x)$，這些函數能夠表示為 $\Lsys_{n\rho}$ 中有限個函數 $f_1(x)\cdots f_k(x)$ 的、以 $\Omega$ 中的係數作成的\emph{整有理組合}；這裡 $f_1(x)\cdots f_k(x)$ 遍歷 $\Lsys_{n\rho}$ 中的全部函數。

c) 最後，從整環 $\Jdom_{n\rho}$ 由下列要求產生包含它的最小域 $\Kfield_{n\rho}$：除 $\Jdom_{n\rho}$ 之外，$\Kfield_{n\rho}$ 包含所有且僅包含那些函數 $h(x)$，這些函數可表示為 $\Jdom_{n\rho}$ 中兩個函數的商。

把這三個擴充合併為一步，就得到：

\emph{每一個系統 $\Ssys_{n\rho}$ 都可以由下列要求擴充為包含它的最小域 $\Kfield_{n\rho}$：}

\emph{除 $\Ssys_{n\rho}$ 之外，$\Kfield_{n\rho}$ 包含所有且僅包含那些函數 $h(x)$，這些函數能夠表示為 $\Ssys_{n\rho}$ 中有限個函數 $f_1(x)\cdots f_k(x)$ 的、以 $\Omega$ 中的係數作成的有理組合；這裡 $f_1(x)\cdots f_k(x)$ 遍歷 $\Ssys_{n\rho}$ 中的全部函數。}

\NFolio{6}{178}由後一事實，直接得出任意領域的有理基的存在：

令 $\Kfield_{n\rho}$ 為包含 $\Ssys_{n\rho}$ 的最小域，並設 $\Kfield_{n\rho}$ 的一個有理基由 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\end{array}
\] 給出。按照 $\Kfield_{n\rho}$ 的定義，存在關係 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&h_1(x)=\gamma_1(g_1(x)\cdots g_\lambda(x));\quad\ldots;\quad h_\sigma(x)=\gamma_\sigma(g_\mu(x)\cdots g_\nu(x)),
\end{array}
\] 其中 $\gamma_1\cdots\gamma_\sigma$ 是其自變量的有理函數，而 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&g_1(x)\cdots g_\lambda(x),\ldots,g_\mu(x)\cdots g_\nu(x)
\end{array}
\] 全都屬於 $\Ssys_{n\rho}$。由於關係 (2)，(3) 除了 (1) 之外也表示 $\Kfield_{n\rho}$ 的一個有理基；又因為函數 (3) 屬於 $\Ssys_{n\rho}$，它同時也是 $\Ssys_{n\rho}$ 的一個有理基。因此有

\emph{定理 IV：有理函數（或整有理函數）的任意系統 $\Ssys_{n\rho}$ 都有一個有理基，它由該系統中有限個函數組成，代數秩為 $\rho$。}

現在特別令 $\Lsys_{n\rho}$ 為一個線性族，並令 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)&g_1(x)\cdots g_\rho(x),\ g_{\rho+1}(x)\cdots g_\nu(x)
\end{array}
\] 為 $\Lsys_{n\rho}$ 的一個有理基。假設例如 \[
g_1(x)\cdots g_\rho(x)
\] 是代數無關的。如果於是置 \[
g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\] 那麼可以把 $c_i$ 選為 $\Omega$ 中的數，使得 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&g_1(x)\cdots g_\rho(x),\ g(x)
\end{array}
\] 成為最小包含域 $\Kfield_{n\rho}$ 的一個有理基。但由於 $\Lsys_{n\rho}$ 是線性族，$g(x)$ 屬於 $\Lsys_{n\rho}$，而 (5) 表示 $\Lsys_{n\rho}$ 的一個有理基；也就是說：

\emph{定理 V：有理函數（或整有理函數）的每一個線性族 $\Lsys_{n\rho}$ 的有理基------因而特別地，每一個整環 $\Jdom_{n\rho}$ 和每一個域 $\Kfield_{n\rho}$ 的有理基------都可以特別選成至多含有 $\rho+1$ 個函數（且至少含有 $\rho$ 個函數）。}

因此，§\,4 中對域的有理基函數個數所得的界，依賴於域作為線性族這一性質；而在最小基存在時把函數個數限制為 $\rho$，則使用了域的全部假設。

還需注意，按照 §\,3 (4)，系統以及包含它們的最小系統的全部特徵性質，在映射之下都保持不變。

\section*{§\,8. 由多項式組成的整環 $\Jdom_{n\rho}$ 的對合基。}

\NFolio{6}{179}在以下各節中，我們處理元素為整有理函數（多項式）的系統 $\Ssys_{n\rho}$；首先處理由多項式組成的整環 $\Jdom_{n\rho}$。對於這些領域 $\Jdom_{n\rho}$，須先確定整除性的概念。

設 $F(x),G(x)$ 為 $\Jdom_{n\rho}$ 中的兩個多項式，並設 $L(x)$ 為這些多項式的一個公因子，使得 \[
F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\] 當且僅當三個多項式 $L(x),F_1(x),G_1(x)$ 都屬於 $\Jdom_{n\rho}$ 時，稱 $L(x)$ 為\emph{$\Jdom_{n\rho}$ 中的公因子}。

如果 $\Jdom_{n\rho}$ 中的兩個多項式在 $\Jdom_{n\rho}$ 中沒有公因子，則稱它們在 $\Jdom_{n\rho}$ 中\emph{互素}。

設 $\Kfield_{n\rho}$ 為包含 $\Jdom_{n\rho}$ 的最小域。由定義可知，$\Kfield_{n\rho}$ 中的每個函數都有表示 \[
f(x)=F_1(x):F_2(x),
\] 其中 $F_1(x),F_2(x)$ 屬於 $\Jdom_{n\rho}$，並且在 $\Jdom_{n\rho}$ 中互素。相應地，$\Kfield_{n\rho}$ 中的若干函數可以化為 $\Jdom_{n\rho}$ 中的公分母：\[
f_1(x)=\frac{F_1(x)}{F(x)}\cdots f_k(x)=\frac{F_k(x)}{F(x)}.
\] 當且僅當 $\Jdom_{n\rho}$ 中的多項式 $F(x),F_1(x),\ldots,F_k(x)$ 在 $\Jdom_{n\rho}$ 中互素時，稱 $F(x)$ 為\emph{$\Jdom_{n\rho}$ 中的最小公分母}。

這樣的表示可能以不同方式實現，因為在 $\Jdom_{n\rho}$ 中一般不成立分解為不可約函數的唯一分解律。

現在，我們把對合型和對合基的概念轉移到整環，來研究 $\Kfield_{n\rho}$ 的對合基對於 $\Jdom_{n\rho}$ 的意義。設 \[
\begin{gathered}
\Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 為 $\Kfield_{n\rho}$ 的一個對合型，並設 $G(x)$ 為 $\Phi(z,u)$ 各系數在 $\Jdom_{n\rho}$ 中的一個最小公分母。乘以 $G(x)$ 後，$\Phi(z,u)$ 變為一個型 $\Psi(z,u)$，其係數為 $\Jdom_{n\rho}$ 中的多項式，並且在 $\Jdom_{n\rho}$ 中互素：\[
\begin{gathered}
G(x)\cdot\Phi(z,u)=\Psi(z,u)=G(x)z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{gathered}
\]

\emph{凡是由 $\Kfield_{n\rho}$ 的一個對合型 $\Phi(z,u)$ 乘以 $\Jdom_{n\rho}$ 中的一個多項式而得到的型 $\Psi(z,u)$，若 $\Psi(z,u)$ 的係數為 $\Jdom_{n\rho}$ 中的多項式並且在 $\Jdom_{n\rho}$ 中互素，就稱為 $\Jdom_{n\rho}$ 的一個對合型，而 $\Psi(z,u)$ 的係數稱為一個相應的對合基。}

\NFolio{6}{180}由 $\Kfield_{n\rho}$ 的對合基的意義首先清楚可見，$\Jdom_{n\rho}$ 的每一個對合基同時也是有理基。為進一步研究，我們考察一個映射領域 $\Jdom^*_{\rho\rho}$，對於它的最小包含域 $\Kfield^*_{\rho\rho}$，以 \[
z=u_1x_1+\cdots+u_\rho x_\rho
\] 為零點的不可約方程由 $\Phi^*(z,u)=0$ 給出。

按照 §\,5，\[
\begin{gathered}
\Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 的係數表示相對於 $\Kfield^*_{\rho\rho}$ 共軛的若干量行 \[
x,\ x^{(1)}\cdots x^{(i-1)}
\] 的初等對稱函數。令 $F^*(x)$ 為 $\Kfield^*_{\rho\rho}$ 中任意一個多項式。由於 \[
F^*(x)=\frac1i\left(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\right),
\] 可知 $F^*(x)$ 是這些量行的整對稱函數；因此它能夠表示為初等對稱函數的整有理組合，也就是表示為函數 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
\] 的整有理組合。如果現在 \[
\begin{gathered}
G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)=G^*(x)z^i+
\sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 是 $\Jdom^*_{\rho\rho}$ 的一個對合型，那麼 $\Kfield^*_{\rho\rho}$ 中的每個多項式，特別是 $\Jdom^*_{\rho\rho}$ 中的每個多項式，都是商 \[
G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\] 的整有理組合。

考慮到傳遞原理，就得到

\emph{定理 VI：對於每一個多項式的整環 $\Jdom_{n\rho}$，至少存在一個特殊的有理基，即對合基；在用對合基的函數對 $\Jdom_{n\rho}$ 中所有多項式作有理表示時，分母中只出現某個固定函數（相應對合型的最高係數）的冪。}

\section*{\protect\NFolio{6}{181}§\,9. 由多項式組成的相對整領域 $\Gdom_{n\rho}$。}

下面考察由多項式組成的特殊整環，它們構成整環與域之間的一箇中間階段。

由多項式組成的整環 $\Gdom_{n\rho}$ 在下列條件下稱為「相對整領域」：

\emph{4a) 與 $F(x)$ 和 $G(x)$ 同時------其中 $G(x)\ne0$------$\Gdom_{n\rho}$ 總是且僅在商 $F(x):G(x)$ 關於不定元為整、也就是為多項式時，包含這個商。}

首先要證明，相對整領域與一個有理函數域 $\Kfield_{n\sigma}$（$\sigma\ge \rho$）中全部多項式的集合相同。

設 $\Kfield_{n\rho}$ 是包含 $\Gdom_{n\rho}$ 的最小域。對於 $\Kfield_{n\rho}$ 中的每個函數 $f(x)$，存在一個作為 $\Gdom_{n\rho}$ 中兩個多項式的商的表示：\[
f(x)=F_1(x):F_2(x),
\] 這裡也允許零次多項式。只要 $f(x)$ 成為多項式，它就按條件 4a) 屬於 $\Gdom_{n\rho}$；而由於 $\Gdom_{n\rho}$ 不能包含其他多項式，\emph{每一個相對整領域 $\Gdom_{n\rho}$ 都與其最小包含域中的全部多項式相同。}

反過來，令 $\Kfield_{n\sigma}$ 為任意一個有理函數域（因此不一定是某個給定系統的最小包含域），並令 $\mathfrak J$ 為 $\Kfield_{n\sigma}$ 中所含多項式的全體。$\mathfrak J$ 滿足整環的條件 1、2、3 以及條件 4a)，所以是一個相對整領域；也就是說，\emph{一個域 $\Kfield_{n\sigma}$ 中所含全部多項式構成一個相對整領域 $\Gdom_{n\rho}$（$\rho\le\sigma$）。}\srcfn{*)}{也可以有 $\rho=0$；也就是說，$\Kfield_{n\sigma}$ 中的全部多項式由係數領域 $\Omega$ 的元素組成。}

我們還要說明，相對整領域與 Hilbert 的「相對整函數的整環」相同。\srcfn{**)}{D. Hilbert: Mathematische Probleme. 1900 年巴黎報告，第 14 問題（Göttinger Nachrichten 1900）。}

設 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1(x)\cdots G_k(x)
\end{array}
\] 為 $\Gdom_{n\rho}$ 的一個有理基。按條件 1、2、3、4a，多項式 (1) 的任何有理組合，只要關於不定元為整、即成為多項式，就屬於 $\Gdom_{n\rho}$。反過來，$\Gdom_{n\rho}$ \NFolio{6}{182}中的每一個多項式，按有理基的概念，都可以由多項式 (1) 有理表示；因此 $\Gdom_{n\rho}$ \emph{正是那些多項式 (1) 的有理組合的全體，其中這些組合關於不定元為整，也就是說為多項式。} 於是我們得到從特殊有理基出發的 Hilbert 定義；而我們的定義只使用領域的抽象性質。

對於相對整領域，§\,8 中為一般整環給出的公因子定義可以簡化：

設 $F(x),G(x)$ 為 $\Gdom_{n\rho}$ 中的兩個多項式，並設 $L(x)$ 為這些多項式的一個公因子。那麼，當且僅當 $L(x)$ 屬於 $\Gdom_{n\rho}$ 時，稱 $L(x)$ 為\emph{$\Gdom_{n\rho}$ 中的公因子}。

因為商 $F(x):L(x)$ 與 $G(x):L(x)$ 的歸屬隨後由條件 4a) 得出。

相對整領域的另一個本質性質是，「關於 $\Gdom_{n\rho}$ 代數整」的概念可以藉助任意方程來定義，正如代數數域或域 $\Omega(x_1\cdots x_n)$ 中所熟知的那樣。

\emph{定義 V：一個量 $\xi$ 稱為關於 $\Gdom_{n\rho}$ 代數整------或也稱相對代數整--，如果它滿足某個方程，其最高係數為單位，其餘係數為 $\Gdom_{n\rho}$ 中的多項式。}

事實上，假設相對代數整的量 $\xi$ 例如滿足方程 \[
L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0
\] $L(z)$ 可被關於最小包含域 $\Kfield_{n\rho}$ 不可約的整函數 \[
M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x)
\] 整除。但由這種整除性，根據 Gauss 定理的已知推廣\srcfn{*)}{例如參見 J. König: Einleitung in die allgemeine Theorie der algebraischen Größen（Leipzig, B. G. Teubner, 1903），第 IX 章，§\,2，或 Weber（小版），§\,20。}，可知有理函數 $H_1(x)\cdots H_\mu(x)$ 是 $\Gdom_{n\rho}$ 中的多項式，因此屬於 $\Kfield_{n\rho}$。於是相對代數整量 $\xi$ 的定義可以從不可約方程得到。特別地，$\Gdom_{n\rho}$ 中的每個多項式 $F(x)$ 也關於 $\Gdom_{n\rho}$ 代數整，因為它滿足方程 $z-F(x)=0$。

還應指出，對於多項式的整環 $\Jdom_{n\rho}$，類似於最小包含域，包含它的最小相對整領域 $\Gdom_{n\rho}$ 也由下列要求定義：

與 $\Jdom_{n\rho}$ 同時，$\Gdom_{n\rho}$ 包含所有且僅包含那些多項式 $H(x)$，它們可表示為 $\Jdom_{n\rho}$ 中兩個多項式的商。

由這個定義還得到：從 \NFolio{6}{183}$\Jdom_{n\rho}$ 的每個對合型和對合基，通過至多分離掉基中所有多項式在 $\Gdom_{n\rho}$ 中的一個公因子，就產生 $\Gdom_{n\rho}$ 的相應對合型和對合基。

因為 $\Jdom_{n\rho}$ 和 $\Gdom_{n\rho}$ 具有同一個最小包含域 $\Kfield_{n\rho}$；而 $\Jdom_{n\rho}$ 的每個對合型，都由 $\Kfield_{n\rho}$ 的一個對合型乘以 $\Jdom_{n\rho}$ 中的多項式得到，因此具有 $\Gdom_{n\rho}$ 中的係數；不過這些係數可能在 $\Gdom_{n\rho}$ 中具有公因子。\srcfn{*)}{例如，對於由 $x_1^2$ 和 $x_1x_2$ 的所有整有理組合所組成的整環 $\Jdom_{22}$，得到如下對合型：\[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\] 由於 $x_1^2$ 屬於 $\Jdom_{22}$，因而更屬於最小包含相對整領域 $\Gdom_{22}$，於是它是 $\Gdom_{22}$ 中的公因子，所以得到 $\Gdom_{22}$ 的如下對合型：\[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

最後還要指出，相對整領域 $\Gdom_{n\rho}$ 的\emph{映射領域}，按 §\,7 又是一個多項式的整環 $\Jdom^*_{\rho\rho}$，但它本身不一定是相對整領域。因為如果 $F(x)$ 和 $G(x)$ 是 $\Gdom_{n\rho}$ 中的兩個多項式，而它們的商不是多項式、因而不屬於 $\Gdom_{n\rho}$，那麼商 $F^*(x):G^*(x)$ 也不屬於 $\Jdom^*_{\rho\rho}$。可是，這個由若干不定元的特殊化而來的商，很可能是一個多項式，於是對於 $\Jdom^*_{\rho\rho}$，條件 4a) 就不滿足。\srcfn{**)}{例如令 $\Gdom_{32}$ 由所有可表示為 $F=x_1^2x_2$ 和 $G=x_1^2(1+x_3)$ 的有理組合的多項式組成。可允許的特殊化 $x_3=0$ 給出 $F^*:G^*=x_2$，而 $F:G$ 不是多項式。因此 $\Jdom^*_{22}$ 不是相對整領域。}

\section*{§\,10. 第一種相對整領域及其整性基。}

§\,9 中引入的概念（定義 V）「相對代數整」，使我們能夠給出一類相對整領域，它們是有限整環；從而，至少對於這一類，可以肯定地回答 D. Hilbert 提出的一個問題（Math. Probleme, 第 14 問題）。我們給出如下定義：

\emph{定義 VI：$\Ssys_{n\rho}$ 中有限個多項式稱為一個整性基，如果 $\Ssys_{n\rho}$ 中的每個多項式都能用來自 $\Omega$ 的係數表示為這有限個多項式的整有理組合。一個具有整性基的多項式整環稱為有限整環。}

對於將要考察的相對整領域類，其對合基將證明是整性基；按以下定義，我們把它們稱為第一種相對整領域。

\emph{定義 VII：一個相對整領域 $\Gdom_{n\rho}$ 稱為第一種，如果它作為映射領域具有一個相對整領域 $\Gdom^*_{\rho\rho}$，使得 $x_1\cdots x_\rho$ 的每個任意多項式（係數在 $\Omega$ 中）都代數整地依賴於 $\Gdom^*_{\rho\rho}$。}

\NFolio{6}{184}按照這個定義，不定元 $x_1\cdots x_\rho$，因而線性型 $u(x)=u_1x_1+\cdots+u_\rho x_\rho$，都關於 $\Gdom^*_{\rho\rho}$ 代數整。以 $z=u(x)$ 為零點的不可約整函數，即最小包含域 $\Kfield^*_{\rho\rho}$ 的對合型，因此具有單位作為最高係數，並以 $\Gdom^*_{\rho\rho}$ 中的多項式作為其餘係數；所以它同時也是 $\Gdom^*_{\rho\rho}$ 的對合型，而且在 $\Gdom^*_{\rho\rho}$ 中不可能存在其他對合型。由傳遞原理，$\Gdom_{n\rho}$ 也具有一個最高係數為單位的對合型；又因按定理 VI，用相應對合基對 $\Gdom_{n\rho}$ 中所有多項式作有理表示時，只有這個最高係數進入分母，所以對合基成為整性基。於是：

\emph{定理 VII。每個第一種相對整領域都是有限整環；整性基由從其特徵映射領域得到的對合基給出。特別地，第一種相對整領域 $\Gdom_{\rho\rho}$ 的整性基由 $\Gdom_{\rho\rho}$ 的唯一確定的對合基給出。}

我們還給出第一種相對整領域的一個判別準則。設 $\Gdom_{n\rho}$ 為第一種，且 $\Gdom_{n\rho}$ 的一個整性基為 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& F_1(x),F_2(x),\ldots,F_k(x).
\end{array}
\] 那麼，由 Hilbert 的一個引理，\srcfn{*)}{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), §\,1。（那裡只對齊次多項式陳述的引理，同樣適用於非齊次多項式。）} 存在 $\Gdom_{n\rho}$ 中 $\rho$ 個代數無關多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x),G_2(x),\ldots,G_\rho(x)
\end{array}
\] 使得多項式 (1)，因而 $\Gdom_{n\rho}$ 中的每個多項式，都關於多項式 (2) 代數整。對於映射領域 $\Gdom^*_{\rho\rho}$ 中的每個多項式，相對於相應的多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\end{array}
\] 也有同樣的結論。

因此，按定義 VII，$x_1\rcdots x_\rho$ 中的每個任意多項式也關於多項式 (3) 代數整。

反過來，假設某個任意相對整領域 $\Gdom_{n\rho}$ 的一個映射領域 $\Jdom^*_{\rho\rho}$ 含有 \NFolio{6}{185}$\rho$ 個多項式 (3)，而 $x_1\rcdots x_\rho$ 的每個多項式都關於它們代數整。於是我們說明，由此 $\Jdom^*_{\rho\rho}$ 本身成為一個相對整領域 $\Gdom^*_{\rho\rho}$，並進一步說明 $\Gdom^*_{\rho\rho}$，因而 $\Gdom_{n\rho}$，都是第一種。

事實上，設 $F^*(x)$ 是最小包含 $\Jdom^*_{\rho\rho}$ 的域 $\Kfield^*_{\rho\rho}$ 中的一個多項式。按假設，它關於多項式 (3) 代數整。由於 $\Kfield_{n\rho}$ 中相應的函數於是關於 $\Gdom_{n\rho}$ 中 $\rho$ 個多項式代數整，它就是一個多項式 $F(x)$，因而屬於 $\Gdom_{n\rho}$；所以 $F^*(x)$ 屬於 $\Jdom^*_{\rho\rho}$。於是映射領域 $\Jdom^*_{\rho\rho}$ 含有 $\Kfield^*_{\rho\rho}$ 中全部多項式，是相對整領域 $\Gdom^*_{\rho\rho}$。對於 $\Gdom^*_{\rho\rho}$，因而對於 $\Gdom_{n\rho}$，由定義 V、定義 VII 和假設立即推出它們為第一種；也就是說：

\emph{第一種相對整領域 $\Gdom_{n\rho}$ 的特徵是：在一個映射領域 $\Jdom^*_{\rho\rho}$ 中，存在 $\rho$ 個多項式，$x_1\rcdots x_\rho$ 的每個任意多項式都關於它們代數整。從這個假設推出映射領域本身就是相對整領域。}\srcfn{*)}{例如，在 §\,9 末尾註釋中提到的領域 $\Gdom_{32}$ 中，可允許的特殊化 $x_1=1$ 給出兩個多項式 $F^*=x_2$, $G^*=1+x_3$，而 $x_2,x_3$ 中的每個任意多項式都關於它們代數整。因此 $\Gdom_{32}$ 為第一種，並且以 $F(x)$ 和 $G(x)$ 為整性基。}

\section*{§\,11. 關於代數整依賴的引理。}

現在我們給出一個判別準則，它保證 $x_1\rcdots x_\rho$ 中的每個任意多項式都關於 $x_1\rcdots x_\rho$ 中的 $\rho$ 個多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x)
\end{array}
\] 代數整。

如果多項式 (1) 特別是齊次型，那麼對於使 (1) 消失的每一個特殊值系，所有代數整依賴的型也同時消失；因而特別是 $x_1\rcdots x_\rho$ 也消失。

所以型 (1) 除了 \[
x_1=0,\ldots,x_\rho=0
\] 這個值系以外，不可能對任何值系同時消失；它們的結式必須不為零。

\NFolio{6}{186}反過來，這個條件也是充分的，並且按照下列引理可推廣到非齊次多項式。

\emph{引理：使 $x_1\rcdots x_\rho$ 中每個任意多項式關於 $x_1\rcdots x_\rho$ 中 $\rho$ 個多項式} \[
\tag{1} G_1^*(x)\rcdots G_\rho^*(x)
\] \emph{代數整的一個充分條件，是這些多項式 (1) 的最高維項} \[
H_1^*(x)\rcdots H_\rho^*(x)
\] \emph{關於 $x_1\rcdots x_\rho$ 的結式不消失：} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& \displaystyle R_0=\left[\begin{array}{c} H_1^*\rcdots H_\rho^*\\ x_1\rcdots x_\rho\end{array}\right]\ne0.
\end{array}
\] \emph{對於齊次型 (1)，條件 (2) 是必要的。}\srcfn{*)}{關於結式理論，參見 F. Mertens, Zur Theorie der Elimination（第 I、II 部分），Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. 第 IIa 部, 第 108 卷 (1899)。（J. König, Theorie d. algebr. Größen, 第 VI 章中作了部分轉載。）}

為證明起見，我們構造多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \begin{gathered}
\bar G_1^*(x)=G_1^*(x)-\lambda_1,\ldots,\bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
\bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\end{array}
\] 其中 $\lambda_1\rcdots\lambda_\rho,\mu$ 表示不定元，$\Phi^*(x)$ 表示 $x_1\rcdots x_\rho$ 中的任意多項式。令多項式 (3) 關於 $x_1\rcdots x_\rho,1$\srcfn{**)}{也就是說，如果藉助另一個不定元 $x_0$ 把多項式 (3) 齊次化，使得關於 $x$ 的次數得以保持，則這是關於 $x_1\rcdots x_\rho x_0$ 的齊次結式。} 的結式為 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& \displaystyle R(\lambda,\mu)=\left[\begin{array}{cc} \bar G_1^*\rcdots \bar G_\rho^*\bar\Phi^*\\ x_1\rcdots x_\rho\quad 1\end{array}\right];
\end{array}
\] 它是 $\lambda_1\rcdots\lambda_\rho,\mu$ 的整有理函數。根據 F. Mertens，在按 $\mu$ 的冪展開 (4) 時，可以明確給出最高係數；\srcfn{***)}{前引文，§\,3（定理 I 的證明），並且明確地在 §\,6（確定結式 $R$ 的所有項中含有給定冪乘積 $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ 作為因子的項的全體）。在我們的情形中，取 $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, $a_{\sigma\sigma}=(-\mu)$。König, 第 VI 章, §\,9 中有轉載。} 得到 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& (-1)^\tau\cdot R(\lambda,\mu)=R_0^\sigma\cdot\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\end{array}
\] 其中 $A_1(\lambda)\rcdots A_\tau(\lambda)$ 表示 $\lambda_1\rcdots\lambda_\rho$ 以及多項式 (3) 的係數的整係數整函數。這個展開首先表明，在假設 (2) $R_0\ne0$ 下，$R(\lambda,\mu)$ 也不可能恆等地消失。關於 $x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$ 的恆等式 \[
R(\lambda,\mu)\equiv0\pmod{\bar G_1^*(x),\ldots,\bar G_\rho^*(x),\bar\Phi^*(x)}
\] 再通過代換 \[
\lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x)
\] 化為 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle R(G_i^*(x),\Phi^*(x))=R_0^\sigma\cdot\Phi^{*\tau}(x)+A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots\\
& \displaystyle\qquad +A_\tau(G_i(x))=0,
\end{array}
\] 這就證明了引理，因為 $R_0$ 按假設是 $\Omega$ 中的一個數。

\section*{§\,12. 由多項式組成的正則系統 $\Ssys_{n\rho}$ 的整性基。}

§\,11 \NFolio{6}{187}的引理結合 §\,10 末尾的結論，立即給出下列事實：

\emph{如果在 $\Gdom_{n\rho}$ 的某個映射領域 $\Jdom^*_{\rho\rho}$ 中存在 $\rho$ 個多項式，使其最高維項的齊次結式不恆等消失，即 $R_0\ne0$，那麼 $\Gdom_{n\rho}$ 是第一種，因而是有限整環，並且其整性基為對合基。}

條件 $R_0\ne0$ 現在藉助引理給出整性基存在性的第二個證明，這個證明本質上由 D. Hilbert 給出；\srcfn{*)}{Über die vollen Invariantensysteme, §\,2。在 Hilbert 的情形中，在不變量域的整性基已由其他方式獲得存在性的假設下，要點只是通過一個域的代數整量的 Kronecker 基本系統來解釋這個基。} 這個證明誠然不顯示對合基本身，但它統一地適用於所有具有所述性質的系統 $\Ssys_{n\rho}$。

事實上，設 $\Ssys^*_{\rho\rho}$ 中滿足 $R_0\ne0$、因而代數無關的 $\rho$ 個多項式為 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x).
\end{array}
\] 按引理，$x_1\rcdots x_\rho$ 中的每個任意多項式，因而特別是最小包含 $\Ssys^*_{\rho\rho}$ 的域 $\Kfield^*_{\rho\rho}$ 中的每個多項式，都關於多項式 (1) 代數整。如果在 $\Ssys_{n\rho}$ 中相應的多項式為 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x)\rcdots G_\rho(x),
\end{array}
\] 那麼由傳遞原理，最小包含 $\Ssys_{n\rho}$ 的域 $\Kfield_{n\rho}$ 中的每個多項式，因而特別是 $\Ssys_{n\rho}$ 中的每個多項式，都關於多項式 (2) 代數整。反過來，$\Kfield_{n\rho}$ 中關於多項式 (2) 代數整的每個函數也是多項式。因此，如果把 $\Kfield_{n\rho}$（按 §\,4）看作 $\Omega(G_1\rcdots G_\rho)$ 上的代數域，那麼 $\Kfield_{n\rho}$ 中多項式的全體，即相對整領域 $\Gdom_{n\rho}$，與這個域中的代數整量相同。設 \NFolio{6}{188}$G(x)$ 是 $\Kfield_{n\rho}$ 中把 (2) 補成有理基的一個多項式，$D(x)$ 是 $G(x)$ 關於 $\Omega(G_1\rcdots G_\rho)$ 滿足的 $k$ 次不可約方程的判別式。那麼 $\Kfield_{n\rho}$ 中的每個多項式，特別是 $\Ssys_{n\rho}$ 中的每個多項式 $F(x)$，作為代數整量，都有表示 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \displaystyle F(x)=\frac{\Gamma_1(G_i)\cdot G(x)^{k-1}+\Gamma_2(G_i)\cdot G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\end{array}
\]

令 $F(x)$ 遍歷 $\Ssys_{n\rho}$ 中所有多項式。把 Hilbert 關於模基的定理 I（Math. Ann. 36）應用於由相應函數 $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$ 組成的系統，可知存在 $\Ssys_{n\rho}$ 中有限多個多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& F_1(x),F_2(x),\ldots,F_\lambda(x)
\end{array}
\] 使得 $\Ssys_{n\rho}$ 中每個多項式都允許表示為 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& F(x)=A_1(G_i)F_1(x)+A_2(G_i)\cdot F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\end{array}
\] 其中 $A_1\rcdots A_\lambda$ 表示 $G_i(x)$ 的多項式。因此多項式 (2) 與 (4) 構成 $\Ssys_{n\rho}$ 的一個整性基；也就是說：

\emph{定理 VIII：如果在多項式系統 $\Ssys_{n\rho}$ 的一個映射系統 $\Ssys^*_{\rho\rho}$ 中存在 $\rho$ 個多項式，使其最高維項的結式不恆等消失，即 $R_0\ne0$，那麼 $\Ssys_{n\rho}$ 具有一個整性基。}

這個定理還有一個輕微推廣。只要滿足 $R_0\ne0$ 的 $\rho$ 個多項式 (1) 屬於最小包含 $\Ssys^*_{\rho\rho}$ 的整環 $\Jdom^*_{\rho\rho}$ 即可。事實上，導出定理 VIII 的推理表明，此時表示 (5) 仍然成立。而按定義，最小包含整環 $\Jdom_{n\rho}$ 的每個多項式 $L(x)$ 都能由 $\Ssys_{n\rho}$ 中有限個（依賴於 $L(x)$）多項式作整有理表示；因此存在 $\Ssys_{n\rho}$ 中的 $\sigma$ 個多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(6)& K_1(x),K_2(x),\ldots,K_\sigma(x)
\end{array}
\] 使得多項式 $G_i(x)$ 成為 (6) 的整有理組合。於是 (6) 與 (4) 給出整性基。引入下列術語：

\emph{定義 VIII：如果在最小包含整環的一個映射領域 $\Jdom^*_{\rho\rho}$ 中，存在 $\rho$ 個多項式，使其最高維項的結式不恆等消失，即 $R_0\ne0$，則稱多項式系統 $\Ssys_{n\rho}$ 為正則。}

於是有：

\emph{定理 IX：每個由多項式組成的正則系統 $\Ssys_{n\rho}$ 都具有一個整性基。}\srcfn{*)}{Hilbert 用一個例子說明了存在沒有整性基的非正則系統（Gött. Nachr. 1891, 第 233 頁）。下面這個例子還要簡單：\[
\Ssys_{22}=x_1,
x_1x_2,
x_1x_2^2,
\ldots,
x_1x_2^\nu
\ldots\quad\text{以至無窮}
\] 這裡整性基的存在等價於存在一個正整數 $\nu$，使恆等式 \[
x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\cdots(x_1x_2^\nu)^{i_\nu}.
\qquad(\sigma=1,2,\ldots).
\] 成立。只需對 $\sigma=1$ 比較 $x_1,x_2$ 中的維數，就得到指數的兩個條件方程 \[
1=i_0+i_1+i_2+\cdots+i_\nu,
\qquad
\nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\] 它們顯然在非負整數中沒有解。因此 $\Ssys_{22}$ 沒有整性基。}

我們還像 §\,5 \NFolio{6}{189}對對合所作的那樣，給出正則系統的一個幾何解釋。為此，如那裡 (7) 中一樣，考察方程組 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)& L^*(x)-L^*(\xi)=0,
\end{array}
\] 其中 $L^*(x)$ 遍歷 $\Jdom^*_{\rho\rho}$ 中所有多項式。用 $x_0,\xi_0$ 齊次化後，令 (7) 變為齊次型之間的方程組 \[
\begin{array}{@{}l@{\quad}c@{}}
(8)& \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\end{array}
\] 並且若 $H^*(x)$ 表示 $L^*(x)$ 的最高維項，則有關係 \[
\begin{array}{@{}l@{\quad}c@{}}
(9)& H^*(x)\equiv M^*(x)\ \text{mod.}\ x_0.
\end{array}
\]

我們稱 $\Jdom^*_{\rho\rho}$ 的\emph{基本點}（比較 §\,5 的註釋）為 (8) 中與 $x$ 無關的解，也就是不同於與 $x$ 共軛的那些行的解。因此基本點就是不同於 $\xi_1=0,\ldots,\xi_\rho=0$ 的值系，並且對這些值系同時有 \[
\xi_0^m=0,
\qquad M^*(\xi)=0
\] 或者由 (9) 得 \[
\xi_0=0,
\qquad H^*(\xi)=0.
\]

如果現在存在 $\rho$ 個型 $H^*(\xi)$，其 $R_0\ne0$，也就是沒有共同解系，那麼 $\Jdom^*_{\rho\rho}$ 不可能有基本點。特別地，如果 $\Ssys^*_{\rho\rho}$ 由齊次型組成，那麼當 $R_0\ne0$ 時，$\Ssys^*_{\rho\rho}$ 本身也不可能有基本點，因為這樣的點同時也是 $\Jdom^*_{\rho\rho}$ 的基本點。但反過來也成立。為此考察由所有型 \NFolio{6}{190}$H^*(x)$ 組成的系統 $\Jdom(H^*)$；它又是一個整環。

由 Hilbert 的模基定理 I 和 Hilbert 的引理（比較 §\,10 的引用）可知，存在 $\Jdom(H^*)$ 中的 $\rho$ 個型，其消失導致 $\Jdom(H^*)$ 中所有型的消失。如果 $\Jdom^*_{\rho\rho}$ 沒有基本點，那麼這 $\rho$ 個型不可能同時消失；其結式 $R_0\ne0$。

於是：

\emph{多項式的正則系統 $\Ssys_{n\rho}$ 的特徵在於：其最小包含整環的一個映射領域 $\Jdom^*_{\rho\rho}$ 沒有基本點。對於由齊次型組成的正則系統 $\Ssys^*_{\rho\rho}$，系統本身已經沒有基本點。}\srcfn{*)}{前一注中給出的非正則系統 $\Ssys_{22}$ 具有基本點 \[
\xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{§\,13. 第一種相對整領域和正則系統的例子。}

1. 作為第一種相對整領域 $\Gdom_{nn}$ 的第一個例子，我們考察\emph{所有允許給定置換群 $G$ 的 $x_1\rcdots x_n$ 中多項式的全體}，也就是一個 Lagrange 屬領域的多項式全體。由於 $x_1\rcdots x_n$ 藉助恆等式 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0\quad(k=1,2,\ldots,n)
\end{array}
\] 關於屬於 $\Gdom_{nn}$ 的初等對稱函數代數整，因而按定義 V 關於 $\Gdom_{nn}$ 代數整，所以 $\Gdom_{nn}$ 是第一種。此外，$\Gdom_{nn}$ 作為第一種領域，由於其元素為齊次型且 $n=\rho$，（按 §\,10 末尾）構成一個正則系統。事實上，由 (1) 可知，初等對稱函數的結式 $R_0$ 不可能恆等消失；按結式理論的計算規則，$R_0$ 算得為 $\pm1$。$\Gdom_{nn}$ 的\emph{對合型}唯一確定------因為 $\Gdom_{nn}$ 為第一種且 $n=\rho$------它就是相應 Lagrange 屬領域的對合型。由於關於該屬領域與 $x_1\rcdots x_n$ 共軛的量由群 $G$ 的置換產生，這個對合型因此由 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\end{array}
\] 給出，其中乘積擴及 $G$ \NFolio{6}{191}的所有置換。公式 (2) 表示「群 $G$ 的 Galois 型」，因而有以下事實：

\emph{所有允許置換群 $G$ 的 $x_1\rcdots x_n$ 中多項式，都是該群的 Galois 型的係數 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ 的整有理組合。}

2. 作為\emph{正則系統}的例子，考察多項式系統 $\Ssys_{n1}$，即只含有一個代數無關多項式的系統。

事實上，設 $\Ssys^*_{11}$ 是 $\Ssys_{n1}$ 的映射系統，並設 \[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0),
\] 是 $\Ssys^*_{11}$ 中的一個多項式。那麼 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& R_0=a_0\ne0\text{\srcfnmark{*)}}
\end{array}
\] \srcfntext{*)}{Mertens, 前引文，§\,5。} 因此 $\Ssys_{n1}$ 按定義 VIII 是正則的，故：

\emph{每個多項式系統 $\Ssys_{n1}$，特別是一個不定元的無窮多個多項式的每個系統，都有一個整性基。}\srcfn{**)}{最簡單的無整性基的非正則系統因此是系統 $\Ssys_{22}$。Hilbert 的例子以及 §\,12 註釋中的例子表明這樣的系統確實存在。}

3. 現在把系統 $\Ssys_{n1}$ 特殊化為相對整領域 $\Gdom_{n1}$；按 §\,12，作為正則系統，它們是第一種相對整領域。因此其整性基由一個對合基給出，而這個對合基同時也是最小包含域 $\Kfield_{n1}$ 的對合基。但按 §\,6，$\Kfield_{n1}$ 的對合基中的任意函數同時也是一個最小基------我們稱其為該域的 Lüroth 函數------並且對合基中的每個函數都通過分式線性變換依賴於這個 Lüroth 函數。在當前情形中，Lüroth 函數因為屬於 $\Gdom_{n1}$，所以是一個多項式；對合基中的每個其他多項式因此分式線性地，並且由於 (3) 還代數整地，亦即整且線性地，依賴於這個 Lüroth 函數 $L(x)$，後者從而成為整性基。$\Gdom^*_{11}$ 的對合型，在同時取 $(u_1=1)$ 時，為 \[
  \Psi^*(z)=L^*(z)-L^*(x),
\] 由此 $L(x)$ 又顯示為整性基。因此：

\emph{相對整領域 $\Gdom_{n1}$ 是第一種；其整性基由一個多項式組成，即最小包含域的 Lüroth 函數。}

4. 作為相對整領域 $\Gdom_{n1}$ 的例子，還特別提到 $s$ 個變量的二次型的整有理射影不變量。與前述相一致，眾所周知，它們可以表示為該型的行列式 \NFolio{6}{192}$|a_{ik}|$ 的整有理組合；而這個行列式同時也是相應不變量域的 Lüroth 函數。

\section*{§\,14. 由整係數多項式組成的系統。}

現在要在整係數性方面加強已經得到的基定理。

因此以下把係數領域 $\Omega$ 假定為一個（有限）代數數域；並以 $[\Omega]$ 表示 $\Omega$ 中代數整數的全體，我們將簡稱其為整數。所謂整係數多項式，是指係數屬於 $[\Omega]$ 的多項式；從現在起，$F(x),G(x),\ldots$ 只表示整係數多項式。

我們按照 §\,7 的類比，考察由整係數多項式組成的各種系統。

一個由整係數多項式組成的任意系統稱為整數系統 $\Ssys_{n\rho}$。

整數線性族 $\Lsys_{n\rho}$ 是一個整數系統，它在含有 $F_2(x)$ 和 $F_1(x)$ 的同時，總也含有 $c_1F_1(x)+c_2F_2(x)$，其中 $c_1,c_2$ 是 $[\Omega]$ 中任意整數。

整數整環 $\Jdom_{n\rho}$ 是一個整數線性族，它在含有 $F(x)$ 和 $G(x)$ 的同時，總也含有 $F(x)\cdot G(x)$。

整數相對整領域 $\Gdom_{n\rho}$ 是一個整環，它在含有 $F(x)$ 和 $G(x)$（其中 $G(x)\ne0$）的同時，當且僅當商 $F(x):G(x)$ 是整係數多項式時，含有這個商。

與 §\,7 中相應，包含一個整數系統 $\Ssys_{n\rho}$ 的最小整數整環 $\Jdom_{n\rho}$ 由所有這樣的多項式 $H(x)$ 組成：它們是 $\Ssys_{n\rho}$ 中有限個多項式的整有理、整係數的組合；

包含它的最小整數相對整領域 $\Gdom_{n\rho}$ 由所有這樣的整係數多項式 $H(x)$ 組成：它們是 $\Ssys_{n\rho}$ 中有限個多項式的有理組合。

現在轉向基定理的轉移。關於有理基，需要注意的是，僅依賴「有理性」的域、最小包含域以及有理基這些概念沒有發生變化。此外，整數系統 $\Ssys_{n\rho}$ 的映射系統 $\Ssys^*_{\rho\rho}$ \NFolio{6}{193}可以以任意多種方式再選成整數系統。由於對於整數線性族，導致個數限制的推理也仍然有效，得到：

\emph{定理 V$'$：每個整數系統 $\Ssys_{n\rho}$ 都有有理基；特別地，整數線性族 $\Lsys_{n\rho}$ 的有理基可以選成至多含有 $\rho+1$ 個多項式。}

現在考察多項式整環的對合基（§\,8）的類似物。為此，需要把關於\emph{量行的對稱函數}的定理在\emph{整係數性}方面加以擴展，即下面的

\emph{引理。$n$ 個量行 $(yz\cdots t)$ 的整係數整對稱函數} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1,\\
  y_2&z_2&\cdots&t_2,\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\end{array}
\] \emph{是其中有限個函數的整係數整函數；確切地說，是初等對稱函數} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\end{array}
\] \emph{以及函數} \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\end{array}
\] \emph{的整係數整函數，後者關於函數 (2) 代數整且整係數。}

事實上，$n$ 個量 $y_1\cdots
y_n$ 關於 $\sigma_1(y)\cdots
\sigma_n(y)$ 代數整且整係數；對於 $z_1\cdots
z_n$ 相對於 $\sigma_1(z)\cdots
\sigma_n(z)$ 等等，也有相應斷言。因此，量行 (1) 的對稱函數域是由函數 (2) 所確定的域上的一個代數域，並且這個域中代數整且整係數的量，正好就是量行 (1) 的整係數整對稱函數。因此，如果取 (3) 為 Kronecker 的基本系統，引理即得證。

現在令 $\Jdom_{n\rho}$ 為整數整環，$\Jdom^*_{\rho\rho}$ 為整數映射領域，並令 \[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\] 為 $\Jdom^*_{\rho\rho}$ 的一個對合型；這裡 $G^*(x)$ 也可以為零維，也就是 $[\Omega]$ 中的一個數。與函數 (2) 相應的初等對稱函數於是由若干商 \NFolio{6}{194}\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\end{array}
\] 給出。由於按引理，函數 (3) 關於 (2) 代數整且整係數，所以與 (3) 對應的 $\Kfield^*_{\rho\rho}$ 中的函數，由 Gauss 定理對帶代數整數係數多項式的推廣給出為 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&
  K_\lambda^*(x):(G^*(x))^\sigma,
\end{array}
\] 其中 $K_\lambda^*(x)$ 是 $\Kfield^*_{\rho\rho}$ 中的整係數多項式。因此，在相對整領域情形中，$K_\lambda^*(x)$ 屬於該領域；一般地，它們是 $\Jdom^*_{\rho\rho}$ 中多項式的商。

如果 $F^*(x)$ 是 $\Jdom^*_{\rho\rho}$ 中的任意整係數多項式，則有 \[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr)
\] 所以 $i\cdot F^*(x)$ 成為量行 $x,x^{(1)},\ldots,x^{(i-1)}$ 的整係數整對稱函數。

於是，由引理和傳遞原理得到：

\emph{定理 VI$'$：對於整數整環 $\Jdom_{n\rho}$，每一個對合型確定一個特殊有理基，使得 $\Jdom_{n\rho}$ 中每個多項式 $F(x)$ 都允許表示為} \[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\] \emph{其中 $\Gamma$ 表示一個整係數整函數。對於整數相對整領域 $\Gdom_{n\rho}$，若其映射領域為整數相對整領域 $\Gdom^*_{\rho\rho}$，則分母 $H(x)$ 由相應對合型的最高係數給出。}

\section*{§\,15. 第一種整數相對整領域和正則系統。}

對於整數系統，整數整性基取代整性基；也就是說，它是系統中有限個整係數多項式，使得系統中的每個整係數多項式都能表示為這有限個多項式的整係數整組合。

關於整數整性基的定理本質上與前述定理平行，只有證明需要輕微修改。

首先，定義 V（§\,9）直接轉移。

\NFolio{6}{195}\emph{定義 V$'$：一個量 $\xi$ 稱為關於整數相對整領域 $\Gdom_{n\rho}$ 代數整且整係數，如果它滿足某個方程，其最高係數是 $[\Omega]$ 中的一個單位，其餘係數是 $\Gdom_{n\rho}$ 中的多項式。}

Gauss 定理對帶代數整數係數的多項式的推廣表明，如 §\,9 中一樣，這一定義可以從不可約方程得到。

由定義 V$'$ 進一步得到定義 VII 的轉移。

\emph{定義 VII$'$：一個整數相對整領域 $\Gdom_{n\rho}$ 稱為第一種，如果它作為映射領域具有一個相對整領域 $\Gdom^*_{\rho\rho}$，使得 $x_1\rcdots x_\rho$ 中每個任意整係數多項式都關於 $\Gdom^*_{\rho\rho}$ 代數整且整係數。}

為證明這些第一種領域的有限性，我們首先注意到，如 §\,10 中一樣，由定義推出，對合型的最高係數是 $[\Omega]$ 中的一個單位。

於是按定理 VI$'$（§\,14），$\Gdom_{n\rho}$ 中每個多項式 $F(x)$ 都允許表示為 \[
  F(x)=\frac{\Gamma(H_1(x)\rcdots H_\sigma(x))}{i}.
\] 在這裡，把 Hilbert 關於整數模基的定理 II（Math. Ann. 36）------原為有理整數係數而陳述------在其推廣到代數整係數多項式的形式下，應用於由整係數多項式 $\Gamma(H_1\rcdots H_\sigma)$ 形成的系統，\srcfn{*)}{若 $w_1\rcdots w_k$ 表示 $\Omega$ 中代數整數的一個基本系統，並設 \[
  \Gamma(H_1\rcdots H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\] 則 $\Gamma_1(H)\rcdots \Gamma_k(H)$ 具有有理整數係數。把定理 II 應用於由型 $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ 構成的系統，就直接說明了這個推廣的有效性。} 即得整數整性基的存在；也就是說：

\emph{定理 VII$'$：每個第一種整數相對整領域都具有一個整數整性基。}

再轉移正則系統的定義：

\emph{定義 VIII$'$：若在最小包含整數整環的一個映射領域 $\Jdom^*_{\rho\rho}$ 中存在 $\rho$ 個多項式，使得最高維項的結式是 $[\Omega]$ 中的單位，即 $R_0=\eps$，則稱整數系統 $\Ssys_{n\rho}$ 為整數正則。}

為轉移整性基的存在性證明，我們注意到 \NFolio{6}{196}§\,11 的引理具有如下更強形式；這由 §\,11 中的方程 (5)、(6) 以及 $A_1(\lambda)\rcdots A_\tau(\lambda)$ 是 $\lambda_1\rcdots\lambda_\rho$ 的整係數整函數這一事實得出：

\emph{使 $x_1\rcdots x_\rho$ 中每個任意整係數多項式關於 $\rho$ 個整係數多項式代數整且整係數的一個充分條件，是這些多項式最高維項的結式為 $[\Omega]$ 中的單位，即 $R_0=\eps$。}

由這個引理，完全像 §\,12 中一樣，對於整數正則系統中的每個多項式 $F(x)$，得到 §\,12 的表示 (3)，其中現在 $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$ 是 $G_i$ 中的整係數多項式。進一步，如 §\,12 中一樣，把 Hilbert 的定理 II（Math. Ann. 36）以其推廣到代數整係數多項式的形式應用，並結合最小包含整數整環的定義，得到整數整性基的存在；也就是說：

\emph{定理 IX$'$：每個整數正則系統都具有一個整數整性基。}

作為第一種整數相對整領域的例子，按 §\,13 中例 1 的類比，提及一個 Lagrange 屬領域的整係數多項式全體 $\Gdom_{nn}$。$\Gdom_{nn}$ 為整數第一種，來自恆等式 \[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\] 由於初等對稱函數的結式具有值 $\pm1$，$\Gdom_{nn}$ 也是一個整數正則系統。

按 §\,14 的引理，另一個例子由 $n$ 個量行的整係數整對稱函數的全體給出。

Erlangen，1914 年 5 月。

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}
\providecommand{\NoetherSrcNote}[2]{\textsuperscript{#1}\RecordCall\begingroup\NoetherNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{#1}~#2}\endgroup}

\PaperStart{7}{1916}{有限群的不變量的有限性定理}\NFolio{7}{89}
\setcounter{footnote}{0}
\section*{7. \protect\Example{19}有限群的不變量的有限性定理}
\begin{center}
Math. Ann. 77 (1916)，第 89--92 頁
\end{center}

\begin{center}
{\Large 有限群的不變量的有限性定理}\par
\vspace{1.2em}
作者\par
\vspace{0.8em}
{\scshape 埃米·諾特} 埃爾朗根
\end{center}

以下將給出一個關於\emph{有限}群不變量有限性的完全初等的------僅僅依賴於對稱函數理論的------證明，它同時還給出\emph{完整系統的實際指定}；而通常的、依靠 Hilbert 的模基定理（Ann. \protect\Example{67}36）的證明則只是存在性證明。\NoetherSrcNote{*)}{參見例如 Weber, Lehrbuch der Algebra (第 2 版), 第 2 卷, §\,57.}

設有限群 $\Hgrp$ 由 $h$ 個線性變換（行列式不為零）$A_1\cdots A_h$ 構成，其中 $A_k$ 表示線性變換 \[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] 或簡寫為 $(x^{(k)})=A_k(x)$。因此，群 $\Hgrp$ 把具有元素 $x_1\cdots x_n$ 的行 $(x)$ 變為具有元素 $x_1^{(k)}\cdots x_n^{(k)}$ 的各行 $(x^{(k)})$。由於恆等變換必須包含在 $A_1\cdots A_h$ 之中，行 $(x)$ 本身也包含在這些行 \protect\Example{35}$(x^{(k)})$ 之中。所謂該群的整有理（絕對）不變量，是指 $x_1\cdots x_n$ 的這樣的整有理函數：在施用 $A_1\cdots A_h$ 時恆等地保持不變。因此，對於這樣的不變量 $f(x)$，有 \srcdisplay{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(k)})=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}

1. 公式 (1) 表明，$f(x)$ 是諸數量行 $(x^{(1)})\cdots(x^{(h)})$ 的整有理\emph{對稱}函數；而且，由於每一項 $f(x^{(k)})$ 只含有\emph{一個}行 $(x^{(k)})$，這裡涉及的是最簡單的、通常稱為\emph{單式}的情形。由關於數量\emph{行}的對稱函數的已知定理\NoetherSrcNote{*)}{參見 2. 的注。}，$f(x)$ \NFolio{7}{90}因而能由這些行的初等對稱函數整有理地表示，也就是說，由「Galois 預解式」的係數 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 表示：\[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n}
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+\cdots+\alpha_n=h)\\
\alpha\ne h
\end{array}\right)
\] 其中 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 是關於 $x$ 的次數為 $\alpha_1+\cdots+\alpha_n$ 的不變量。於是得到證明：

\emph{Galois 預解式的係數 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 構成該群的不變量完整系統，使每一個不變量都能由這有限多個不變量整有理地表示。}

2. 從 (1) 出發，還可以作如下更為初等的考察，\NoetherSrcNote{**)}{這等同於在上述\emph{單式}情形中證明關於數量行對稱函數的定理。} 它同時導向第二個完整系統。設 \[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\] 其中 $a,b,\cdots,c$ 表示常數。由 (1) 得 \[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\] 因此，每個不變量都可以由特殊不變量 \[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
\] 整線性地合成，所以只需對這些特殊不變量證明斷言。但除去一個數值因子外，$J_{\mu_1\cdots\mu_n}$ 是表達式 \[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\] 中 $u_1^{\mu_1}\cdots u_n^{\mu_n}$ 的係數，其中 $\mu=\mu_1+\cdots+\mu_n$；而該表達式是 $h$ 個線性型 \[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}
\] 的第 $\mu$ 個冪和。眾所周知，無窮多個冪和 $S_\mu$ \NFolio{7}{91}都是 \[
  S_1,S_2,\cdots,S_h,
\] 的整有理組合，其係數由不變量 \[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h)
\] 給出。於是得到第二個完整系統：

\emph{該群的不變量完整系統由所有滿足 $\mu_1+\cdots+\mu_n\leqq h$ 的不變量 $J_{\mu_1\cdots\mu_n}$ 給出，其中 $h$ \protect\Example{73}表示群的階。}

與 1. 的聯繫由如下觀察建立：冪和 $S_1\cdots S_h$ \protect\Example{98}可以用 $\xi_1\cdots\xi_h$ 的初等對稱函數替代，這就導向那裡給出的 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ 的完整系統。兩個結果都表明，\emph{所有不變量都可以由那些關於 $x$ 的次數不超過群階 $h$ 的不變量整有理地表示}。

3. 由剛剛證明的結果可以推出關於有理表示的結論。每一個\emph{有理}絕對不變量都可以表示為兩個整有理絕對不變量的商，這兩個不變量不必互素；這是通過把分子和分母乘以分母關於該群的共軛即可直接看出的。因此，\emph{每一個有理絕對不變量都可以由 Galois 預解式 $\Phi(z,u)$ 的係數 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ \protect\Example{29}有理地表示}。這個定理也可以不經由有限性定理而以多種方式容易地證明；它在 Weber II, §\,58 中已經表述。\NoetherSrcNote{*)}{然而，那裡給出的證明並不可靠。它只表明公式 (7) 中的函數 $\Psi(t)$ 以不變量為係數，卻沒有表明這些不變量能由 $\Phi(t)$ 的係數有理表示。若在用 $\xi_k$ 表示 $x_i^{(k)}$ 時，不使用 Lagrange 插值公式，而使用一個已知的微分方法，則可避免這個缺口。這就是對恆等式 $\Phi(-\xi_k,u)=0$ 關於所有 $u$ 微分得到的關係：\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\] 相應地，對於每一個有理函數 $\omega(x)$，Weber 中的公式 (7) 和 (8) 應由下式代替：\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
\omega\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)_{z=-\xi_k},
\] 它只含有 $\Phi(z,u)$ 的係數；當 $\omega(x)$ 為不變量時，對所有 $k$ 求和即給出所要求的表示。}

4. \NFolio{7}{92}最後要指出，這裡推出的結果已隱含於我的論文「Körper und Systeme rationaler Funktionen」\NoetherSrcNote{*)}{Math. Ann. 76, 第 161 頁 (1915).} 之中；更準確地說，1. 中給出的完整系統包含在定理 VI 和 VII 中，而獨立於這個有限性定理的有理表示證明包含在定理 III 中。\NoetherSrcNote{**)}{對於\emph{相對}不變量，定理 VIII 和 IX 包含了一個有限性證明，它同樣建立在不同於通常證明的基礎上，但也只是存在性證明；原因在於相對不變量並不構成一個域。} 不過，在目前這個特殊情形中，證明過程和結果相對於一般理論都大為簡化。我之所以想到把一般研究應用於有限群不變量，是由於與 E. Fischer 的談話；2. 中給出的證明在內容上也來自他，3. 的註釋亦然；在一般情形中，那裡出現的完整系統並不能有理定義。

Erlangen, 1915 年 5 月。

\PaperStart{8}{1916}{關於任意多個基本型的系統的不變量的整有理表示}\NFolio{8}{93}
\section*{8. \protect\Example{32}關於任意多個基本型的系統的不變量的整有理表示}
\begin{center}
Math. Ann. 77 (1916)，第 93--102 頁
\end{center}

\begin{center}
{\Large 關於任意多個基本型的系統的\\
不變量的整有理表示}\par
\vspace{1.2em}
作者\par
\vspace{0.8em}
{\scshape 埃米·諾特} 埃爾朗根
\end{center}

在他為 Schwarz 紀念文集所寫的「Über die Invarianten eines Systems von beliebig vielen Grundformen」一文的結尾，D. Hilbert 提出猜想：\emph{這些不變量可以由系統 $(J,PJ)$ 的有限多個不變量整有理地表示}，其中 $J$ 表示那些線性無關的基本型的完整不變量系統，而不變量 $PJ$ 則由 $J$ 通過極化過程產生。

下面我在 I 中說明，這個猜想確實成立，而且它只是如下約化定理的簡單推論：\emph{每一個含任意多個行、每行 $n$ 個變量的型，都可表示為這樣一些型的極式之和，這些型只含有 $n$ 個固定的行，並且它們本身由初始型通過極化過程導出}。這個約化定理是 F. Mertens 首先表述的一個特殊情形，屬於 A. Capelli、F. Mertens 和 J. Deruyts 給出的 Clebsch--Gordan 級數展開推廣；該推廣適用於任意多個、每個含 $n$ 個變量的行的型，並通過對微分過程的形式變換而證明。\NoetherSrcNote{*)}{F. Mertens: 「Über eine Formel der Determinantentheorie.」 (公式 5), Sitzb. d. Ak. d. Wiss. Wien, 第 91 卷, 第 II 部 (1885), 以及更詳盡的（含應用）「Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten」. Monatsh. f. Math. u. Phys. 第 4 年 (1893)。關於 Capelli 自 1882 年以來的若干證明，參見例如 Math. Ann. 37，或其影印講義 「Lezioni sulla teoria delle forme algebriche」 (1902)。J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

在 II 中，我還給出約化定理的一個更概念化的證明，把這個問題看作線性型族的等價問題。這種觀點，以及所用論證中的一個實質部分，取自一篇論文「Über algebraische Modulsysteme」\NoetherSrcNote{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, §\,1--4, J. f. M. 140 (1911).} 以及 E. Fischer 與之相連的未發表的定理；他友好地允許我使用這些結果。

最後，在 III 中我還說明，對應的論證如何導向最一般的級數展開。

\subsection*{I.}
設 $\theta$ \NFolio{8}{94}是在 $N>n$ 個行 \[
  A_1,A_2,\ldots,A_N
\] 的每一箇中都齊次的型，其中一般地，行 $A_k$ 由 $n$ 個元素 \[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}
\] 組成。$\theta$ 的係數可以是不定元，也可以是某個給定有理性領域中的量。又令 $P$ 表示極化過程 \[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\] 的一個係數為\emph{有理}數的整有理函數；其中乘積 $P_{hk}P_{ij}\theta$ 應理解為把 $P_{hk}$ 施加於 $P_{ij}\theta$。

剛才提到的\emph{約化定理}由恆等式 \begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation} 給出，其中型 $Z$ 只含有行 \[
  A_1,A_2,\ldots,A_n
\] 並且由 $\theta$ 通過極化過程 $P$ 導出。

現在考慮基本型系統 $(F)$，它由 $N$ 個同階且變量數相同的型 \[
  F_1,F_2,\ldots,F_N,
\] 組成，其係數分別取作 $N$ 個行 \[
  A_1,A_2,\ldots,A_N
\] 令 $(J)$ 表示 $F_1,\ldots,F_n$ 的完整系統，它由有限多個不變量組成，並且使每個 $F_1,\ldots,F_n$ 的不變量都可由 $(J)$ 中的不變量整有理地表示。\emph{要證明的 Hilbert 猜想便是：對於 $F_1,\ldots,F_N$ 的聯合不變量 $S$，一個完整系統由有限多個不變量 $(J,PJ)$ 給出，其中 $PJ$ 表示所有由 $J$ 通過極化過程 $P$ 導出的不變量。}

\NFolio{8}{95}事實上，$(F)$ 的每一個有理數係數的聯合不變量 $S$，都是在 $N$ 個行 $A_1,\ldots,A_N$ 的每一箇中齊次的型，且係數為有理數，因此可對它應用恆等式 (1)。由於對 $S$ 施加極化過程 $P$ 已知仍產生不變量，所以型 $Z$ 也都是不變量；並且由於它們只含有行 $A_1,
\ldots,A_n$，它們是 $F_1,
\ldots,F_n$ 的聯合不變量；於是按假設，它們是 $(J)$ 中不變量的整有理函數。因此恆等式 (1) 變成 \[
  S=\sum PY
\] 其中 $Y$ 表示 $(J)$ 中不變量的冪乘積。可是由 $P$ 的定義可知，實際在 $Y$ 上施行過程 $P$，就是有限次相繼施行簡單的極化操作 $P_{hk}$；按乘積的微分規則，這導致 $(J)$ 與 $(PJ)$ 中不變量的乘積之和。對來自 $(J)$ 與 $(PJ)$ 的乘積施加 $P_{hk}$ 亦然；因此 $PY$ 也只給出 $(J,PJ)$ 的整有理組合。\emph{由此證明了所有不變量 $S$ 都可由 $(J,PJ)$ 整有理地表示。}

\subsection*{II.}
在證明約化定理以前，先回憶關於線性型族的一些事實。所謂 \emph{$K$ 上的線性型族}，是指同一維數的型系統，它是完備的，意即只要含有 $\theta_1$ 和 $\theta_2$，就總含有 $c_1\theta_1+c_2\theta_2$，其中 $c_1,c_2$ 是給定有理性領域 $K$ 中的量，並且 $K$ 包含各 $\theta$ 的係數領域。在這些型中，總有有限個（設為 $\rho$ 個）在 $K$ 上線性無關，而任意 $\rho+1$ 個型都滿足一個係數取自 $K$ 的線性關係；這個型族關於 $K$ 具有\emph{秩 $\rho$}。\NoetherSrcNote{*)}{若去掉同維數的限制，或者去掉 $K$ 包含 $\theta$ 的係數領域這一限制，就得到更一般的線性型族；它們的秩不必是有限的。} 下列容易看出的\emph{事實}成立：若 $\mathfrak L$ 與 $\mathfrak T$ 是 $K$ 上兩個同秩 $\rho$ 的線性型族，並且 $\mathfrak T$ 是 $\mathfrak L$ 的子族，則 $\mathfrak L$ 與 $\mathfrak T$ 相同（等價）。

有了這些，我們轉向約化定理。I 中的恆等式 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} 在對兩邊施加同一個極化過程 $P$ \NFolio{8}{96}時，變為 $P\theta$ 的類似恆等式；因此約化定理同時給出了 $\theta$ 的\emph{所有}極式用特殊極式 $PZ$ 的和來表示。另一方面，由於這些特殊極式當然包含在所有極式的總體中，\emph{所以約化定理斷言這兩個線性型族等價}；特別也斷言其中每個型在\emph{各個}行中的維數均與 $\theta$ 相同的子族等價。為證明這種等價，我們插入一個由型 $Z$ 決定的中間型族。為簡單起見，我們\emph{先給出三個二元行 $(N=3,n=2)$ 的情形的證明}，然後簡要指出平行進行的一般證明。

於是令 $\theta(x,y,z)$ 在行 \[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\] 中分別具有維數 $\alpha,\beta,p$；並且先把 $\theta$ 的係數看作不定元 $a$（或有理數）。我們考慮以下三個線性型族。

1. 型族 $\mathfrak L$，由所有從 $\theta$ 通過極化過程 $P$ 得到、且在各個行 $x,y,z$ 中具有與 $\theta$ 相同維數的型 $f(x,y,z)$ 構成；特別地，$\mathfrak L$ 包含 $\theta$。若把 $f(x,y,z)$ 看作 $x,y,z$ 以及不定元 $a$ 中的型，則係數領域是有理數域 $R$；$K$ 也必須取為 $R$，因為只有當 $c_1,c_2$ 為有理數時，$c_1P_1+c_2P_2$ 才仍是一個過程 $P$；設 $\mathfrak L$ 關於 $R$ 的秩為 $\rho$。

2. 型族 $\mathfrak S$，由所有按 \[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\] 定義的型 $g(\lambda;x,y)$ 構成，或用極化過程表示為 \[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p
\end{aligned}
\] 其中 \[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\] \srcfntext{*)}{如 I 中一樣，\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\] 因而特別有 \[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2};
\] \[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]} 這樣，$g_i(xy)$ 給出恆等式 (1) 中的型 $Z$。各 $g$ \NFolio{8}{97}是 $x,y,\lambda$ 以及不定元 $a$ 的有理數係數的型；設 $\mathfrak S$ 關於 $R$ 的秩為 $\sigma$。

3. 型族 $\mathfrak T$，它由 $\mathfrak S$ 經逆極化過程得到，正如 $\mathfrak S$ 由 $\mathfrak L$ 得到一樣；$\mathfrak T$ 中的型 $h$ 定義為 \[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\] 其中由 2. 得 \[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\] 各個 $h_i$，從而 $h$ 本身，都是型 $PZ$ 以及它們的和；設 $\mathfrak T$ 關於 $R$ 的秩為 $\tau$。

由 $\mathfrak T$ 的型 $h(x,y,z)$ 的構造可見，這些型由 $\theta$ 通過極化過程 $P$ 得到，並且在各個行 $x,y,z$ 中分別具有與 $\theta$ 相同的維數；因此\emph{型族 $\mathfrak T$ 構成 $\mathfrak L$ 的一個子族}。由上面提到的\emph{事實}，為證明等價只剩下證明秩相等。在此證明中，不再使用 $f(xyz)$ 的特殊結構，即它們是同一型 $\theta$ 的極式。

\emph{a) 為比較 $\mathfrak L$ 與 $\mathfrak S$ 的秩，使用引理 a)：由 $f(x,y,\lambda_1x+\lambda_2y)=0$ 必然推出 $f(x,y,z)=0$。} 這直接來自三個二元行之間的恆等關係 \[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{其中 }(xy)=(x_1y_2-x_2y_1)\cdots,
\] 它推出 \[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\] 因此，由 $f(x,y,\lambda_1x+\lambda_2y)=0$（關於 $\lambda$ 恆等），通過代入 $\lambda_1=(zy)$、$\lambda_2=(xz)$，並且由於 $(xy)\ne0$，必然得 $f(x,y,z)=0$。

由這個引理，\emph{$\mathfrak S$ 中的型與 $\mathfrak L$ 中的型之間存在一一對應}。事實上，由 \[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy);\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\] 必然推出 \[
  f_1(xyz)=f_2(xyz).
\] 此外，\emph{$\mathfrak S$ 中的每一個關係在 $\mathfrak L$ 中唯一對應的型之間也保持成立（反之亦然）}。因為由 \[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\] 通過引理必然得到 \[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\] \emph{由此證明了 $\mathfrak L$ 與 $\mathfrak S$ 的秩相等；$\rho=\sigma$。}

\emph{b) 為比較 $\mathfrak S$ 與 $\mathfrak T$ 的秩，使用對應的引理 b)：由 $h(x,y,z)=0$ 必然推出 $g(\lambda;xy)=0$。} \NFolio{8}{98}證明時注意，由 3.，$h(x,y,z)=0$ 等價於各個冪乘積 \[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p)
\] 的消失。進一步微分還得到冪乘積 \[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\] 的消失。因此，這些冪乘積的任意線性組合都消失，從而每一個型 \[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\] 也消失。特別選擇 $f$ 使得 \[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\] 便還得到 \[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\] 或者，如果 \[
  g(\lambda,xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\] 其中 $G_i$ 是不定元 $a$ 的有理數係數的線性型，則 \[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0
\] 於是 $g(\lambda;xy)=0$。

由引理 b)，完全如 a) 中那樣推出：\emph{$\mathfrak S$ 與 $\mathfrak T$ 的秩相等；$\sigma=\tau$。}

因此由 a) 和 b) 得 $\rho=\tau$；於是，由於 $\mathfrak T$ 是 $\mathfrak L$ 的子族，這兩個線性型族的等價性得到證明。於是 $\mathfrak L$ 的每一個型，特別是 $\theta$，都可表示為 $\rho$ 個線性無關型 $h(x,y,z)$ 的有理數係數的線性組合：\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\] 這個對 $\theta$ 的不定係數 $a$ 推出的恆等式，在把不定元 $a$ 替換為任意有理性領域中的量時仍然成立；因此，\emph{三行二元情形下的約化定理已一般地得到證明。}

對於 $N$ 個、每個含 $n$ \NFolio{8}{99}個變量的行，一般證明完全平行。設 $\theta(A)$ 在行 $A_i$ 中具有維數 $\alpha_i$。我們再次考慮三個線性型族：

1. 型族 $\mathfrak L$，由所有從 $\theta(A)$ 通過極化過程 $P$ 得到、並在每個單獨行 $A_i$ 中具有與 $\theta(A)$ 相同維數的型 $f(A)$ 構成；

2. 型族 $\mathfrak S$，由所有通過代入 \[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\] 從 $f(A)$ 得到的型 $g(\lambda;A_1\cdots A_n)$ 構成；在此過程中，$g(\lambda;A_1\cdots A_n)$ 中各個 $\lambda$ 冪乘積的係數給出恆等式 (1) 的型 $Z$；

3. 型族 $\mathfrak T$，由所有按 \[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n);
\end{aligned}
\] 定義的型 $h(A)$ 構成。這裡 $h(A)$ 是型 $PZ$ 的和。

由於任意 $n+1$ 個行之間存在恆等關係，引理 a) 仍然成立；引理 b) 同樣仍然成立，因為變量數並未進入它的證明。因此 $\mathfrak L$ 與 $\mathfrak T$ 具有相同的秩，並且由於 $\mathfrak T$ 是 $\mathfrak L$ 的子族，它們相同。所以恆等式 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} 對不定係數成立，從而也對任意有理性領域中的量作為係數成立；\emph{約化定理由此在一般情形下得到證明。}

\subsection*{III.}
我們還簡要指出，類似的考察如何也給出\emph{一般級數展開}（對於 $N\le n$）。設 $Z$ 是 $n$ 個行 $A_1\cdots
A_n$ 中分別齊次的型，每個行含 $n$ 個量；設 $\Delta$ 為這些行的行列式。先證明與 (1) 對應的恆等式：\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation} 其中型 $H$ 只含有行 $A_1\cdots A_{n-1}$，並且由 $Z$ 通過過程 $P$ 導出。

證明在於把 II 中推出的關係轉化為模 $\Delta$ 的同餘。為簡單起見，取\emph{三個三元行} $x,y,z$ \NFolio{8}{100}為基礎；係數假定為不定元。

三個線性型族 $\mathfrak L,\mathfrak S,\mathfrak T$ 如 II 中二元行情形那樣定義；設其秩分別為 $\rho,\sigma,\tau$，而 $\rho^*$ 和 $\tau^*$ 表示 $\mathfrak L$ 和 $\mathfrak T$ 模 $\Delta$ 的秩（也就是說，有 $\rho^*$ 個，但沒有 $\rho^*+1$ 個，$\mathfrak L$ 中的型模 $\Delta$ 線性無關）。那麼如 II 中一樣，有：

\emph{引理 a)：由 $f(x,y,\lambda_1x+\lambda_2y)=0$ 必然推出 $f(xyz)\equiv0\pmod{\Delta}$（反之亦然）。} 因為由四個三元行之間的關係 \[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{其中 }\Delta_1=(yzt)\cdots,
\] 總可得到三個三元行之間的一個模 $\Delta$ 的線性關係：\[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta};
\] 因此如 II 中一樣，\[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\] 由 $f(x,y,\lambda_1x+\lambda_2y)=0$（關於 $\lambda$ 恆等），由於 $\Delta$ 不可約且 $\Delta_3$ 不為 $\Delta$ 所整除，必然推出 $f(x,y,z)\equiv0\pmod{\Delta}$。反向由 $\Delta(x,y,\lambda_1x+\lambda_2y)=0$ 顯然。於是如 II 中那樣得 $\rho^*=\sigma$。

引理 b) 及其證明仍然有效，故有 $\sigma=\tau$。

為證明 $\tau=\tau^*$，使用

\emph{引理 c)：由 $h(x,y,z)\equiv0\pmod{\Delta}$ 必然推出 $h(x,y,z)=0$。} 事實上，作為極式，$h(x,y,z)$ 在施用已知的 $\Omega$ 過程時為零；這由微分方程 \[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(xyz)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\] \srcfntext{*)}{按 3.，有：\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta)
\] 故 $\Omega(h)$ 因行列式因子的消失而消失。} 表示。若現在 $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$，則進一步微分也給出 \[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z),
\] 的消失，因而 $h(x,y,z)$ 也消失。因此 $\rho^*=\sigma=\tau=\tau^*$；由於 $\mathfrak T$ 是 $\mathfrak L$ 的子族，\emph{恆等式 (2) 得證}。同樣的論證給出 $n$ 個變量情形的證明。

把恆等式 (\NFolio{8}{101}2) 應用於 $\Delta$ 的乘子，得到展開 \[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\] 其中每個 $\varphi_i$ 在施用 $\Omega$ 過程時都消失。該過程重複 $i$ 次給出，因為一般有 $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$，\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\] 另一方面，由 (2) 有 \[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\] 其中 $H_i$ 由型 $\Omega^i(Z)$ 以 $H$ 由 $Z$ 產生的同樣方式導出。由引理 c)（推廣到 $n$ 個變量），便得 $\varphi_i=\sum PH_i$，從而 \begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation} \emph{這是一個關於 $n$ 個行、每行 $n$ 個變量的型的最一般級數展開，即按只含 $n-1$ 個行的型的極式來展開。}

對於 $N$ 個行、每行 $n$ 個變量的型 $(N<n)$，其級數展開可由一個簡單代入得到，這是已知的。我們設（$N=3$, $n>3$） \[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z
\] 並按 (3) 展開 $H(u,v,w)=Z(\xi,\eta,\zeta)$。於是，由於 $\xi,\eta,\zeta$ 只以組合 $u,v,w$ 出現，有 \[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots;
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\] 在特殊化 $\xi_1=\eta_2=\zeta_3=1$；$\xi_2=\xi_3=\cdots=\zeta_2=0$ 下，$H(u,v,w)$ 變為 $H(x,y,z)$，而 $\nabla_{uvw}(xyz)$ 在相差一個數值因子下變為 $\nabla_{xyz}(xyz)=\nabla_{xyz}$，因為把 $(y\partial/\partial x)$ 等作用於行列式 $(xyz)_{ikl}$ 會使它們消失。由於相應說法對 $N$ 個行也成立，於是由 (3) 得到展開 \begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation} 其中 $\Phi_i$ 由 $\nabla^i_{A_1\ldots A_N}H$ 通過過程 $P$ 產生，並且除 $\nabla^i$ 中出現的行列式組合外，只含有行 $A_1\cdots
A_{N-1}$；如前所述，這些行列式組合在極化時不需考慮。

\NFolio{8}{102}如果接著把 $\nabla^i$ 中這些行列式替換為不定元 $p$，得到的型又可以按 (4) 展開；這樣最後得到一個展開 \begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=A_1\cdots A_N\text{ 的行列式}},
\tag{5}
\end{equation} 其中 $\psi$ 由初始型通過過程 $P$ 以及 $\nabla_{A_1\ldots A_N}(p)$、$\nabla_{A_1\ldots A_{N-1}}(p)$ 等產生。藉助這些展開及其組合，例如把 (3) 然後 (4) 與 (5) 應用於 (1) 中出現的型 $Z$，\emph{對於含任意多個行、每行 $n$ 個同步變量的型，所有已知的展開都已窮盡}。

Erlangen, 1915 年 1 月 5 日。

\PaperStart{9}{1916}{由整超越數構成的最一般的領域}\NFolio{9}{103}
\setcounter{footnote}{0}

\section*{9. 由整超越數構成的最一般的領域}
\begin{center}
埃米·諾特（埃爾朗根）\par
\vspace{1.2em}
Math. Ann. 77 (1916)，第 103--128 頁
\end{center}

藉助良序定理，E. Zermelo 構造了一個「整超越數」的領域，也就是說，一個數的領域 $\mathfrak G$，它具有下列\emph{抽象}性質：
\begin{enumerate}
\item[I.] 來自 $\mathfrak G$ 的兩個數的和、差與積仍然是 $\mathfrak G$ 中的數。
\item[II.] 每一個實數或複數都是 $\mathfrak G$ 中兩個數的商。
\item[III.] 每一個有理整數（相應地，代數整數）都是 $\mathfrak G$ 的元素。
\item[IV.] 沒有一個非整有理數（相應地，非整代數數）屬於 $\mathfrak G$。\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen, Math. Ann. 75, 第 434 頁 (1914).}
\end{enumerate}

這個構造基於如下事實：良序定理顯示出所有數的一個\emph{代數基}的存在；也就是說，存在一個\emph{由數} $\eta$ \emph{組成的系統} $\mathsf{H}$，\emph{這些數之間沒有代數關係，而所有其餘的數都能借助它們代數地表示出來}。由於這些基元素 $\eta$ 代數無關，它們可以看作\emph{不定元}；於是所要求的領域成為\emph{不定元} $\eta$ \emph{的有理函數與代數函數所成的整環}\srcfn{**)}{因此，本文的考慮部分地與作者以前的論文 Körper und Systeme rationaler Funktionen, Math. Ann. 76, 第 161 頁 (1915) 平行。}，其係數屬於所有代數數的域 $\mathsf{K}$。於是 Zermelo 所構造的特殊領域 $\mathfrak G_\eta$ 由下列\emph{基性質}刻畫：

$\mathfrak G_\eta$ 包含：
\begin{enumerate}
\item[1)] 所有基元素 $\eta$；
\item[2)] 所有以 $\eta$ 為變量且具有整係數的多項式；\srcfn{***)}{全文中，「整係數」總是指係數屬於\emph{所有代數整數}的整環 $[\mathsf{K}]$。對於 \protect\Example{34}$\mathfrak G_\eta$ 的定義，在 1)--5) 中僅考慮有理整數係數也已足夠；不過對於更一般的領域，基性質就會變得不那麼簡單。}
\item[3)] 所有以 $\eta$ 為自變量且具有整係數的整代數函數。
\end{enumerate}
$\mathfrak G_\eta$ 排除：
\begin{enumerate}
\item[4)] 所有以 $\eta$ 為自變量、具有整係數的有理分式函數；
\item[5)] 所有以 $\eta$ 為自變量、具有整係數的代數分式函數。\srcfn{*)}{Zermelo, 前引文, §\,3.}
\end{enumerate}

現在很容易看出（參見 \NFolio{9}{104}§§\,2 和 3 中的例子），存在一些與 Zermelo 領域 $\mathfrak G_\eta$ \emph{本質上不同}的領域 $\mathfrak G$--也就是說，存在這樣的領域 $\mathfrak G$，它們在\emph{任何良序}下都不具有全部基性質 1)--5)，因而在任何良序下都不能由 Zermelo 的構造生成；換言之，存在一些領域 $\mathfrak G$，它們\emph{不能}一一且同構地映到 $\mathfrak G_\eta$ 上。因此就產生了關於\emph{由整超越數構成的最一般領域}的問題；下文將對此作完全回答。

為此，必須先確定哪些基性質是抽象定義性質的結果，哪些則由特殊構造造成。將證明（§\,1）：對每一個給定的領域 $\mathfrak G$，都存在一個良序，使得基性質 1) 和 2) 成立；因此\emph{每一個領域 $\mathfrak G$ 都可以藉助所有數的一個代數基構造出來}。進一步的基性質沒有一個必須成立（§§\,2 和 3）。特別地，由此得出，Zermelo 領域的另一個抽象性質並不屬於所有領域 $\mathfrak G$，即\emph{代數整閉性}。它可以表述如下：
\begin{enumerate}
\item[V.] 每一個以整係數代數整地依賴於 $\mathfrak G$ 中有限多個數的數，都屬於 $\mathfrak G$。
\end{enumerate}

除 I--IV 之外還滿足 V 的特殊領域，將稱為由\emph{代數整超越}數構成的領域 $\mathfrak H$。對於最一般的領域 $\mathfrak H$，得到如下簡單結果（§\,4）：
\begin{enumerate}
\item[a)] \emph{藉助同一個基 $\mathsf{H}$ 可構造的所有領域 $\mathfrak H$ 的交，由該基的所有整代數函數給出，也就是由 Zermelo 領域 $\mathfrak G_\eta$ 給出，它本身也是一個領域 $\mathfrak H$。}（這同時也給出了 Zermelo 領域的一個抽象刻畫。）
\item[b)] \emph{每一個領域 $\mathfrak H$ 都由把一個任意系統 $\mathfrak S(\eta)$ 代數整地添加\srcfn{**)}{此表達式的解釋見 §\,4。} 到 $\mathfrak G_\eta$ 而得到；這裡 $\mathfrak S(\eta)$ 只須滿足唯一的條件：沒有代數分式數通過這個添加進入該領域。}
\end{enumerate}

當以代數基為基礎時，關於最一般領域 $\mathfrak G$ \NFolio{9}{105}的結果不那麼簡單。這裡所有領域 $\mathfrak G$ 的交本身並不是一個領域 $\mathfrak G$，因此最一般領域的構造也較難一目瞭然（§\,5）。

為了得到與領域 $\mathfrak H$ 類似的結果，代數基被一個\emph{有理基} $\Theta$ 取代------也就是說，由\emph{數} $\vartheta$ \emph{構成的一個系統} $\Theta$ 取代，\emph{它允許所有數作有理表示，而在至少一個良序下，沒有一個基元素能夠由有限多個在它之前的基元素有理地表示}。這個有理基 $\Theta$ 還必須服從一個附加條件：由所有 $\vartheta$ 的整係數多項式構成的整環 $[\Theta]$ 不含任何代數分式數。（具有這個附加條件的這種基的構造見 §\,7。）於是，對於最一般的領域 $\mathfrak G$--也可以把它們稱為由\emph{有理整超越}數構成的領域------又得到如下簡單結果（§\,6）：
\begin{enumerate}
\item[a)] \emph{藉助同一個有理基 $\Theta$ 可構造的所有領域 $\mathfrak G$ 的交，由該基的所有整有理函數給出，也就是由領域 $[\Theta]$ 給出，它本身就是一個領域 $\mathfrak G$。}
\item[b)] \emph{每一個領域 $\mathfrak G$ 都由把一個任意系統 $\mathfrak S(\vartheta)$ 有理整地添加到 $[\Theta]$ 而得到；這裡 $\mathfrak S(\vartheta)$ 只須滿足唯一的條件：沒有代數分式數通過這個添加進入該領域。}
\end{enumerate}

為了與領域 $\mathfrak H$ 完全類比，必須在領域 $\mathfrak G$ 的定義性質 III 和 IV 中不列入\emph{代數}數。作了這種 III 和 IV 的修改以後，用有理基構造整元素的方法可以推廣到\emph{任意}域（§\,10）；而 Zermelo 的構造則預設該域代數閉。

\emph{當 $\mathsf{H}$ 遍歷每一個代數基，或者相應地當 $\Theta$ 遍歷每一個滿足附加條件的有理基時，結果} a) \emph{和} b) \emph{給出全部領域 $\mathfrak H$ 和 $\mathfrak G$。} 如果把所有同構領域歸入一個類，那麼可以從這個全體中選出一個子集，它代表所有類------按 §\,9，至少有可數無窮多個類------的全體（§\,8）。

\par\Needspace{5.8\baselineskip}\begin{center}§ 1.\\[0.3em]\textbf{對所有領域 $\mathfrak G$ 證明基性質 1) 和 2)。}\end{center}\nopagebreak[4]

\NFolio{9}{106}設 $\mathfrak G$ 是任意給定的由整超越數構成的領域，因而它具有抽象性質 I--IV。按照 E. Zermelo 對所有複數的域所採用的程序，我們從 $\mathfrak G$ 中選取一個 \emph{$\mathfrak G$ 中所有數的代數基} $\mathsf{H}$。由於按 II，\emph{每一個}實數或複數都能表示為 $\mathfrak G$ 中兩個數的商，$\mathsf{H}$ 同時也是\emph{所有}數的一個代數基。因此，對於每一個給定的領域 $\mathfrak G$，都能把所有數的代數基選成屬於 $\mathfrak G$；所以\emph{基性質} 1) \emph{成立}。此外，由 III，$\mathfrak G$ 包含所有代數整數的整環 $[\mathsf{K}]$，因而由 I，也包含以 $[\mathsf{K}]$ 中的數為係數的、基量 $\eta$ 的所有多項式，也就是所有 $\eta$ 的整係數多項式；這些多項式構成整環 $[\mathsf{H}]$。所以\emph{基性質} 2) 也\emph{總是成立}；換言之，\emph{每一個領域 $\mathfrak G$ 都可以藉助所有數的一個代數基 $\mathsf{H}$ 來構造，使得 $\mathfrak G$ 包含整環 $[\mathsf{H}]$ 作為因子。}

\emph{註記。} 然而，從一個基 $\mathsf{H}$ 出發，當然可以構造一個領域 $\mathfrak G$，使得基性質 1) 和 2) 對 $\mathsf{H}$ 本身不成立，卻對另一個基 $\mathsf{H}'$ 成立。例如，令 $\mathfrak G'$ 由 Zermelo 領域 $\mathfrak G_\eta$ 得到，方式是在整個構造中把某個基量 $\eta$ 替換為一個多項式 $f(\eta)$。那麼 $\mathfrak G'$ 既不包含 $\eta$，也不包含 $[\mathsf{H}]$；但是如果在基 $\mathsf{H}$ 中把基量 $\eta$ 替換為 $\zeta=f(\eta)$------由此 $\mathsf{H}$ 又變為一個代數基 $\mathsf{H}'$------則 $\mathfrak G'$ 對 $\mathsf{H}'$ 滿足基性質 1) 和 2)。

\par\Needspace{5.8\baselineskip}\begin{center}§ 2.\\[0.3em]\textbf{排除基性質 4) 和 5)。}\end{center}\nopagebreak[4]

現在我們表明，領域 $\mathfrak G$ 並不必滿足任何進一步的基性質。\emph{首先}，通過在 Zermelo 的構造中把整環 $[\mathsf{H}]$ 替換為整有理「泛函」的領域，可以排除 4) 和 5)。

按照 Weber，\srcfn{*)}{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe, §§\,96 和 97.} 所謂\emph{有理泛函}，是指以有理數為係數的每一個有理函數，其表示唯一確定為 \[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\] 其中 $E_1$、$E_2$ 是具有有理整數係數的彼此互素的本原多項式，而 $a$ 是一個正有理數，即 $A$ 的絕對值。特別地，如果 $a$ 是一個\emph{有理整數}，那麼 $A$ \NFolio{9}{107}稱為一個\emph{整有理泛函}。作為特殊情形，整有理泛函包括有理整數以及具有有理整數係數的多項式；而有理分式數以及具有有理分式係數的多項式則應歸入分式有理泛函之中。

\emph{現在設領域 $\mathfrak G$ 由每次有限多個基量 $\eta$ 的所有整有理泛函的全體 $\mathfrak J$，以及所有代數整地依賴於 $\mathfrak J$ 的函數組成}--也就是說，後者滿足\emph{某一個}方程，其首項係數為一，其餘係數為整有理泛函。

對 $\mathfrak G$ 證明性質 I--IV 的過程與 Zermelo 的相應證明完全平行，這裡只簡要指出。首先 II 和 III 是清楚的，因為 $\mathfrak G$ 包含 Zermelo 領域 $\mathfrak G_\eta$ 作為因子。由關於有理整數係數多項式的 Gauss 定理，整有理泛函的和、差與積仍是\emph{整}有理泛函；因此 $\mathfrak J$ 形成一個整環，並由熟知的論證\srcfn{*)}{例如比較 Weber, §\,97, 8.} 可知 $\mathfrak G$ 也成為一個整環；所以 I 成立。進一步，由擴展的 Gauss 定理\srcfn{**)}{Weber, §\,20, 5.} 得出兩個引理：「如果 $z$ 通過\emph{某個}方程代數整地依賴於 $\mathfrak J$，那麼也通過 $z$ 相對於所有有理泛函的域所滿足的\emph{不可約}方程這樣依賴」，\srcfn{***)}{比較 Weber, §\,97, 4.} 以及「一個代數數在所有有理數的域上不可約並滿足的方程，在所有有理泛函的域上也不可約」。因此 $\mathfrak G$ 不能包含任何分式代數數；於是 IV，因而所有抽象性質 I--IV，都已得到驗證。

\emph{另一方面，在任何良序下，都不能從 $\mathfrak G$ 中選出一個基，使得 $\mathfrak G$ 排除基量的所有有理分式函數和代數分式函數。} 因為設 $z(\eta)$ 是領域中任一將被選作基量的函數，因此它由一個方程 \[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\] 定義，其中 $A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$ 是整有理泛函，那麼函數 $\frac{a_k}{z}$ 屬於 $\mathfrak G$，同樣 $\frac{a_k}{\sqrt z}$、$\frac{a_k}{\sqrt[3]z}$ 等也屬於它。\srcfn{*)}{完全類似地，\emph{每一個} $\eta$ 的代數函數都可通過乘以一個有理整數而變成泛函領域 $\mathfrak G$ 中的量。因此，這個領域具有如下性質：\emph{每一個複數都能表示為 $\mathfrak G$ 中一個量與一個有理整數的商}，這與代數數的情形相類似。} 因而，\emph{基性質} 4) \emph{和} 5) \emph{對於領域 $\mathfrak G$ 的全體被排除了。}

\textbf{註記。} \NFolio{9}{108}§\,3 中的一個例子將表明，$\mathfrak G$ 在每一個良序下都可以包含\emph{有理分式泛函}，而不包含有理分式數或代數分式數。

\par\Needspace{5.8\baselineskip}\begin{center}§ 3.\\[0.3em]\textbf{排除基性質 3)。}\end{center}\nopagebreak[4]

為了排除基性質 3)，我們使用一個廣義的\emph{模領域}。在這個領域中，領域內多項式的自變量不再是不定元，而是不定元的所有整代數函數；\srcfn{**)}{所謂「整代數函數」總是指具有\emph{整}係數的函數；也就是說，滿足某個方程的函數，該方程的首項係數為一，其餘係數是以 $\eta$ 為變量、具有代數整數係數的多項式，即來自 $[\mathsf{H}]$ 的多項式。特別地，$[\mathsf{H}]$ 中所有多項式都屬於整代數函數。} 而不定元本身承擔模基的角色。

\emph{令 $\mathfrak G$ 由所有這樣的量} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\end{array}
\] \emph{組成，其中 $\alpha$ 遍歷所有代數整數，$\eta_1\cdots \eta_t$ 遍歷所有基量，而對於每一個固定組合 $\eta_1\cdots\eta_t$，$g_1(\eta)\cdots g_t(\eta)$ 分別遍歷所有 $\eta$ 的整代數函數。}\srcfn{***)}{模性質屬於這些量 $z-\alpha$。}

容易驗證，性質 I--IV 對這個模領域成立。首先 I 成立，因為兩個量 $z$ 的和、差與積仍具有形式 (1)。$\mathfrak G$ 也包含所有基量 $\eta$，並且還包含所有的量 $\eta\cdot g(\eta)$，其中 $g(\eta)$ 遍歷所有 $\eta$ 的整代數函數。因此所有 $\eta$ 的\emph{整}代數函數，進而所有 $\eta$ 的代數函數，都能表示為 $\mathfrak G$ 中兩個量的商，這證明了 II。在表示式 (1) 中，特別地------當 $g_1=0\cdots g_t=0$ 時------也包含所有代數整數；但 $z$ 不可能等於一個分式代數數。因為如果 $z$ 表示一個代數數 $\beta$，那麼由關於 $\eta$ 恆等成立的 \[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\] \NFolio{9}{109}必然得出 $\beta=\alpha$。這可由特殊化 \[
 \eta_1=0\cdots \eta_t=0,
\] 看出；在這個特殊化下，乘子 $g_1(\eta)\cdots g_t(\eta)$ 作為\emph{整}代數函數仍保持有限，因為它們變為\emph{整}代數函數或代數整數。\srcfn{*)}{這裡給出 IV 的較詳細證明，是為了本節末尾的擴展例子。在此只需指出，由構造可知 $z$ 是\emph{整}代數函數即可。} 因而條件 I--IV 對 $\mathfrak G$ 成立。

\emph{另一方面，在任何良序下，都不能從 $\mathfrak G$ 中選出一個基，使得基量的所有整代數函數都屬於 $\mathfrak G$。} 因為設 $z(\eta)$ 是領域中任一將被選作基量的函數------因此它實際上必須含有不定元 $\eta$。我們將證明，從某個依賴於 $z$ 的有限值 $\nu$ 起，函數 \(\zeta=\sqrt[\nu]{z-\alpha}
\) 不再能屬於 $\mathfrak G$。

事實上，假設 $\zeta$ 屬於 $\mathfrak G$。那麼由 (1)，它具有形式 \[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\] 其中 $h_1(\eta)\cdots h_\tau(\eta)$ 仍是 $\eta$ 的\emph{整}代數函數，而 $\eta_{i_1}\cdots\eta_{i_\tau}$ 是任意基量；它們特別也可以與 $\eta_1\cdots\eta_t$ 重合。這裡首先必須證明代數整數 $\gamma$ 等於零。因為由於 $h_1(\eta)\cdots h_\tau(\eta)$ 是\emph{整}代數函數，當 $\eta_{i_1}=0\cdots\eta_{i_\tau}=0$ 且其餘 $\eta$ 取任意值時，$\zeta$ 等於 $\gamma$；特別地，$\zeta$ 等於 $\gamma$，如果 \[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\] 但在這個特殊化下，函數 $(z-\alpha)$ 由 (1) 等於零，因此 $\zeta$ 也等於零；故 $\gamma=0$，於是有 \[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\] 將其升到第 $\nu$ 次冪，得到 \[
 \zeta^\nu=z-\alpha=F_\nu(\eta)
\] 其中 $F_\nu(\eta)$ 表示 $\eta_{i_1}\cdots\eta_{i_\tau}$ 的一個 $\nu$ 維的、不恆為零的齊次型，其係數是 $\eta$ 的整代數函數。現在，$z-\alpha$ 由 (1) 是 $\eta$ 的一個\emph{整}代數函數，它滿足一個關於 $[\mathsf{H}]$ 不可約的方程 \[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\] 其中最後一個係數 $C(\eta)$--即 $(z-\alpha)$ 與其共軛的乘積------是一個多項式，設它的\emph{次數}為 $\lambda$。另一方面，由 \NFolio{9}{110}$z-\alpha=F_\nu(\eta)$，把 $F_\nu(\eta)$ 與相應的共軛相乘，得到 \[
 C(\eta)=G_{\nu\varkappa}(\eta),
\] 其中 $G_{\nu\varkappa}(\eta)$ 表示 $\eta_{i_1}\cdots\eta_{i_\tau}$ 的一個 $\nu\varkappa$ 維齊次型，其係數是 $\eta$ 的多項式。因此 $G_{\nu\varkappa}$ 關於 $\eta$ \emph{至少有次數} $\nu\varkappa$，即 $\lambda\geqq\nu\varkappa$；也就是說，\emph{使 $\nu>\frac{\lambda}{\varkappa}$ 成立的函數 $\sqrt[\nu]{z-\alpha}$ 不屬於 $\mathfrak G$。因此，對於領域 $\mathfrak G$ 的全體，基性質} 3) \emph{被排除了。}

\textbf{註記。} 對剛構造的領域作一個輕微推廣，可以得到一個領域 $\mathfrak G$，它在每一個良序下也包含\emph{分式}泛函。令 $\mathfrak G$ 由所有的量 \[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\] 組成，其中現在 $\gamma(\eta)$ 遍歷 $\eta$ 的所有代數整但\emph{不必是整係數}的函數。性質 I--IV 的證明與上面相同。但是由於 $\mathfrak G$ 除每個函數 $z$ 以外，還包含 $a\cdot(z-\alpha)$，其中 $a$ 表示任意有理分式數或代數分式數，於是在每一個良序下也會出現分式泛函。

\par\Needspace{5.8\baselineskip}\begin{center}§ 4.\\[0.3em]\textbf{由代數整超越數構成的最一般領域。}\end{center}\nopagebreak[4]

為了更方便地表述下文，引入說法：「\emph{一個量 $z$ 代數整地依賴於 $\mathfrak T$}」；這表示 $z$ 滿足\emph{某一個}方程，其首項係數為一，其餘係數是 $\mathfrak T$ 中的量的整係數多項式；這裡 $\mathfrak T$ 表示任意給定領域。\srcfn{*)}{對於整環 $\mathfrak T$，首項係數為一，其餘係數是 $\mathfrak T$ 中的量。}

一個領域 $\mathfrak T$ 稱為\emph{代數整閉}的，如果它滿足下列條件（參見引言）：
\begin{enumerate}
\item[V.] 每一個代數整地依賴於 $\mathfrak T$ 的量都屬於 $\mathfrak T$。
\end{enumerate}

我們先證明，\emph{抽象性質} V 屬於 Zermelo 領域 $\mathfrak G_\eta$。設一個量 $z$ 通過方程 $f(z)=0$ 代數整地依賴於 $\mathfrak G_\eta$。那麼，把 $f(z)$ 與它關於 $[\mathsf{H}]$ 的共軛相乘，便表明 $z$ 也代數整地依賴於 $[\mathsf{H}]$，從而屬於 $\mathfrak G_\eta$。§\,2 中考慮的泛函領域的代數整閉性也以同樣方式證明。

性質 V 並不屬於每一個領域 $\mathfrak G$，這由 §\,3 中考察的模領域顯示出來；它確實不具有基性質 \NFolio{9}{111}3)。更準確地說，§\,3 表明，模領域對於該領域中的\emph{任何超越}元素都不是代數整閉的；而由 III 和 IV 可知，對於該領域的\emph{每一個代數}元素，情況當然如此。

這使我們首先從領域 $\mathfrak G$ 的全體中選出那些也具有抽象性質 V 的領域；這些領域將稱為「\emph{由代數整超越數構成的領域 $\mathfrak H$}」。

設 $\mathfrak H$ 是這樣的領域，且 $\mathsf{H}$ 是 $\mathfrak H$ 中所有數的一個代數基；由 II，$\mathsf{H}$ 同時也是\emph{所有}數的一個代數基。由 III、I 和 V，$\mathfrak H$ 除了 $\mathsf{H}$ 以外，還包含所有 $\eta$ 的整代數函數，也就是 Zermelo 領域 $\mathfrak G_\eta$。所以，與 §\,1 類似：\emph{每一個由代數整超越數構成的領域 $\mathfrak H$ 都可以藉助所有數的一個代數基來構造，使得 $\mathfrak H$ 包含 Zermelo 領域 $\mathfrak G_\eta$ 作為因子。}

現在令 $\mathsf{H}$ 是所有數的任意代數基，並令 $\mathfrak M(\mathfrak H)$ 表示所有包含 $\mathsf{H}$ 的領域 $\mathfrak H$ 的全體。剛剛證明過，$\mathfrak M(\mathfrak H)$ 中的每一個領域 $\mathfrak H$ 都包含 Zermelo 領域 $\mathfrak G_\eta$ 作為因子；而由於 $\mathfrak G_\eta$ 本身就是一個領域 $\mathfrak H$，$\mathfrak G_\eta$ 是 \emph{$\mathfrak M(\mathfrak H)$ 中所有領域 $\mathfrak H$ 的最大公因子，或交}。因此 $\mathfrak G_\eta$ 已被抽象地定義；同時還直接推出 $\mathfrak M(\mathfrak H)$ 對取交封閉，也就是說，$\mathfrak M(\mathfrak H)$ 的任一子系統中所有領域 $\mathfrak H$ 的交仍屬於 $\mathfrak M(\mathfrak H)$。因為作為交，I 和 V 成立；II 和 III 由 $\mathfrak G_\eta$ 是因子而得；IV 由該交是 $\mathfrak H$ 的因子而得。

如 §\,2 中泛函領域的例子所示，領域 $\mathfrak H$ 一般除了 $\mathfrak G_\eta$ 之外還含有其他函數。設 $\psi(\eta)$ 是 $\eta$ 的這樣一個有理函數或代數函數。於是由 I，$\mathfrak H$ 還包含 $\psi$ 與每次有限多個來自 $\mathfrak G_\eta$ 的函數的一切整有理組合。由此產生的整環------由所有以 $\psi$ 為變量、係數來自 $\mathfrak G_\eta$ 的多項式構成------記為 $[\mathfrak G_\eta,\psi]$，導致它的過程稱為「\emph{把 $\psi$ 有理整地添加到 $\mathfrak G_\eta$}」。由 V，$\mathfrak H$ 進一步包含所有代數整地依賴於 $[\mathfrak G_\eta,\psi]$ 的函數；由此產生的領域記為 $\{\mathfrak G_\eta,\psi\}$，導致它的過程稱為「\emph{把 $\psi$ 代數整地添加到 $\mathfrak G_\eta$}」。領域 $\{\mathfrak G_\eta,\psi\}$ 由所有以 $\psi$ 為自變量、係數來自 $\mathfrak G_\eta$ 的整代數函數組成，因此由熟知的論證可知它是一個整環。\srcfn{*)}{例如比較 Weber, §\,97, 6 和 7.}

我們證明 $\{\mathfrak G_\eta,\psi\}$ 也是代數整閉的，也就是說滿足條件 V。事實上，設 $z$ 通過方程 \[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\] 代數整地依賴於 $\{\mathfrak G_\eta,\psi\}$，其中 $a\cdots c$ 作為 $\{\mathfrak G_\eta,\psi\}$ 中的量，滿足係數來自 $[\mathfrak G_\eta,\psi]$ 的方程：\[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\] \NFolio{9}{112}把它們的根記為 $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$。如果現在對根的所有組合取乘積 \[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\] 那麼 $g(z)$ 的首項係數為一，其餘係數是 $[\mathfrak G_\eta,\psi]$ 中的量。因此 $z$ 屬於 $\{\mathfrak G_\eta,\psi\}$。\srcfn{*)}{因此，只要用\emph{某個}方程定義代數整性，在證明 I 和 V 時就不再需要相對於基域的不可約性概念。另參 §\,2，在那裡只有為了證明 IV，才需要引理，把由任意方程給出的代數整性定義過渡到不可約方程。由於這個引理在當前情形下一般不再成立，IV 必須作為特殊條件加在函數 $\psi$ 上。}

因此領域 $\{\mathfrak G_\eta,\psi\}$ 具有性質 I 和 V；並且由於 $\mathfrak G_\eta$ 是該領域的因子，它也具有 II 和 III。IV 是否成立取決於 $\psi$ 的選擇；例如，對於 $\psi=\frac{1}{n\cdot\eta}$，IV 不成立，因為這時 $\frac1n$ 屬於該領域。然而由 §\,2 可知，對於 $\psi=\frac1\eta$，或者對於 $\psi=\frac{\eta}{n}$，IV 成立。因為在後一種情形，如果 $\{\mathfrak G_\eta,\psi\}$ 中的一個函數表示一個代數數，那麼在 $\eta=0$ 時它的值保持不變；由此它變為 $\mathfrak G_\eta$ 中的一個函數，因而變為一個代數整數。

\emph{所以，只要對 $\psi$ 加上條件：沒有代數分式數通過代數整添加進入該領域，$\{\mathfrak G_\eta,\psi\}$ 就成為一個領域 $\mathfrak H$。}

完全類似地，可以定義把 $\eta$ 的有理函數或代數函數的\emph{任意系統} $\mathfrak S$ \emph{有理整地}、相應地\emph{代數整地添加到} $\mathfrak G_\eta$。有理整添加導向整環 $[\mathfrak G_\eta,\mathfrak S]$，它由 $\mathfrak G_\eta$ 和 $\mathfrak S$ 中每次有限多個量的所有整係數多項式組成。代數整添加給出領域 $\{\mathfrak G_\eta,\mathfrak S\}$，它由所有代數整地依賴於 $[\mathfrak G_\eta,\mathfrak S]$ \NFolio{9}{113}的量組成。正如上面一樣，可以證明整環 $\{\mathfrak G_\eta,\mathfrak S\}$ 是代數整閉的，並且也滿足 II 和 III。因此，如上所述：

\emph{只要對 $\mathfrak S$ 加上條件：沒有代數分式數通過代數整添加進入該領域，$\{\mathfrak G_\eta,\mathfrak S\}$ 就成為一個領域 $\mathfrak H$}--（即 $\mathfrak S$ 成為一個可容許系統）。\srcfn{*)}{更一般地，同樣可證明：如果 $\mathfrak T$ 是任意領域，且 $\{\mathfrak T\}$ 表示所有代數整地依賴於 $\mathfrak T$ 的量的全體，那麼 $\{\mathfrak T\}$ 是代數整閉的。}

現在重要的是，反過來也成立；因此當 $\mathfrak S$ 遍歷所有可容許系統時，領域 $\{\mathfrak G_\eta,\mathfrak S\}$ 確實窮盡 $\mathfrak M(\mathfrak H)$ 中所有領域 $\mathfrak H$。事實上，設 $\mathfrak H$ 是 $\mathfrak M(\mathfrak H)$ 中任一領域，並記 $\mathfrak L=\mathfrak H-\mathfrak G_\eta$ 為由所有屬於 $\mathfrak H$ 但不屬於 $\mathfrak G_\eta$ 的函數組成的系統。由 V，$\mathfrak H$ 包含領域 $\{\mathfrak G_\eta,\mathfrak L\}$ 作為因子；但 $\{\mathfrak G_\eta,\mathfrak L\}$ 也可被 $\mathfrak H$ 整除，因為它包含 $\mathfrak G_\eta$ 與 $\mathfrak L$，並且由於二者沒有公共元素，也包含 $\mathfrak H$。於是 $\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$；並且由於 IV 對 $\mathfrak H$ 成立，$\mathfrak L$ 當然是可容許系統。\srcfn{**)}{$\mathfrak L$ 的一個子系統的添加可能已經足夠；例如 §\,2 的泛函領域，就是把所有整有理泛函------除多項式以外------代數整地添加到 $\mathfrak G_\eta$ 而產生的。}

當 $\mathsf{H}$ 遍歷每一個可能的代數基時，$\mathfrak M(\mathfrak H)$ 如開頭所證明，遍歷全部領域 $\mathfrak H$。因此，由代數整超越數構成的最一般領域 $\mathfrak H$ 的問題，由本節結果完全回答：
\begin{enumerate}
\item[a)] \emph{$\mathfrak M(\mathfrak H)$ 中所有領域 $\mathfrak H$ 的交由 Zermelo 領域 $\mathfrak G_\eta$ 給出，後者本身就是一個領域 $\mathfrak H$；$\mathfrak M(\mathfrak H)$ 對取交封閉。}
\item[b)] \emph{$\mathfrak M(\mathfrak H)$ 中每一個領域 $\mathfrak H$ 都由把一個可容許系統 $\mathfrak S$ 代數整地添加到 $\mathfrak G_\eta$ 而得到。當 $\mathsf{H}$ 遍歷所有可能的代數基時，$\mathfrak M(\mathfrak H)$ 遍歷全部領域 $\mathfrak H$。}\srcfn{***)}{可容許系統 $\mathfrak S$ 可如下找到。把所有 $\eta$ 的代數分式函數置於某個良序 $\Omega$ 之下，並把所有函數納入 $\mathfrak S$，但排除那些在代數整地添加到 $\mathfrak G_\eta$ 以及此前已納入的函數之後會生成一個代數分式數的函數。這個過程可以在任意地方中斷。當 $\Omega$ 遍歷所有良序，並且對每個固定的 $\Omega$，過程在每個任意地方中斷時，所有可容許系統 $\mathfrak S$ 由此窮盡。}
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}§ 5.\\[0.3em]\textbf{以代數基為基礎、由整超越數形成的最一般領域。}\end{center}\nopagebreak[4]

令 $\mathsf{H}$ \NFolio{9}{114}是所有數的任意一個代數基，並令 $\mathfrak M(\mathfrak G)$ 表示所有包含 $\mathsf{H}$、因而也包含 $[\mathsf{H}]$ 的領域 $\mathfrak G$ 的全體。當 $\mathsf{H}$ 遍歷每一個可能的基時，$\mathfrak M(\mathfrak G)$ 遍歷全部領域 $\mathfrak G$；所以，和 §\,4 一樣，我們可以限於考察屬於 $\mathfrak M(\mathfrak G)$ 的領域 $\mathfrak G$。

屬於 $\mathfrak M(\mathfrak G)$ 的領域 $\mathfrak G$ 全都含有 $[\mathsf{H}]$ 作為因子；但是，由於 $[\mathsf{H}]$ 本身並不是一個領域 $\mathfrak G$，不能像 §\,4 那樣得出 $[\mathsf{H}]$ 是最大公因子的結論。儘管如此，下面由一列可數的、屬於 $\mathfrak M(\mathfrak G)$ 的領域 $\mathfrak G$ 表明這確是事實；這些領域由 §\,3 的模領域作輕微推廣得到，並且除了 $[\mathsf{H}]$ 之外沒有共同元素。

\emph{對每個固定的 $\nu$，令領域 $\mathfrak G_\nu$} $(\nu=1,2\cdots$ 以至無窮 $)$ \emph{由所有量} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\end{array}
\] \emph{組成；其中 $f(\eta)$ 遍歷所有 $\eta$ 的整係數多項式，$\eta_1\cdots\eta_t$ 遍歷基量，而對每個固定組合 $\eta_1^\nu\cdots\eta_t^\nu$，函數 $g_1(\eta)\cdots g_t(\eta)$ 分別獨立地遍歷所有 $\eta$ 的整代數函數。}

與 §\,3 一樣可見，領域 $\mathfrak G_\nu$ 具有抽象性質 I--IV；$\mathfrak G_\nu$ 只含有整代數函數，並且當 $\nu=1$ 時它與 §\,3 的領域相同。現在我們證明，這些領域 $\mathfrak G_\nu$ 除了來自 $[\mathsf{H}]$ 的多項式 $f(\eta)$ 以外沒有其他共同元素。事實上，設 $z$ 是 $\eta$ 的一個整代數但非有理的函數，滿足相對於 $[\mathsf{H}]$ 不可約的方程 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0
\end{array}
\] 其中 $\varkappa>1$；並令 $\lambda$ 為多項式 $a_1(\eta)\cdots a_\varkappa(\eta)$ 的次數中的最大值。如果 $z$ 屬於 $\mathfrak G_\nu$，那麼量 $\zeta=z-f(\eta)$ 滿足同樣相對於 $[\mathsf{H}]$ 不可約的方程 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0,
\end{array}
\] 其中，由 (1) 可知，$b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$ 作為 $\zeta$ 的對稱函數，最低次項的次數至少分別為 $\nu,2\nu,\cdots,\varkappa\nu$。比較 (2) 與 (3) 得 \[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\] 因此，如果量 $\xi=z+\frac{a_1(\eta)}{\varkappa}$ 滿足 \srcnumdisplay[3.2em]{(4)}{\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
} 則 \srcnumdisplay[3.2em]{(5)}{\xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};\qquad
c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}
} 其中 $b_1(\eta)$ \NFolio{9}{115}以次數至少為 $\nu$ 的項開始。另一方面，如由 (2) 與 (4) 的比較所示，$c_i(\eta)$ 關於 (2) 的係數 $a_i(\eta)$ 是 $\varkappa$ 次的，因而關於 $\eta$ \emph{至多}是 $\varkappa\cdot\lambda$ 次的；而所有 $b_i(\eta)$ 都以次數至少為 $\nu$ 的項開始。於是若取 $\nu>\varkappa\cdot\lambda$，(5) 給出 \[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{或}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\] 所以 $z$ 與假設相反，成為 $\eta$ 的有理函數。因此：

如果 $z$ 是 $\eta$ 的整代數而非有理函數，那麼當 $\nu>\varkappa\lambda$ 時，$z$ 不能屬於任何領域 $\mathfrak G_\nu$；或者說：

\emph{屬於 $\mathfrak M(\mathfrak G)$ 的所有領域 $\mathfrak G$ 的交，由整環 $[\mathsf{H}]$ 給出，而它本身並不是一個領域 $\mathfrak G$；因此 $\mathfrak M(\mathfrak G)$ 對取交併不封閉。}

於是，用代數基構造最一般領域 $\mathfrak G$ 也比構造領域 $\mathfrak H$ 更難把握。領域 $[\mathsf{H}]$ 具有性質 I、III 和 IV；若把任意系統 $\mathfrak S$ 有理整地添加上去，則對所得整環 $[\mathsf{H},\mathfrak S]$，性質 I 和 III 仍然成立，而 IV 成為對 $\mathfrak S$ 的一個特殊條件。為了得到一個領域 $\mathfrak G$，還必須把 II 作為條件加在 $\mathfrak S$ 上；換言之：對 $(\mathsf{H})$ 之上的每個關於 $(\mathsf{H})$ 有限\srcfn{*)}{$(\mathsf{H})$ 指由所有以 $\eta$ 為變量、以代數數為係數的有理函數組成的域。} 的域 $\mathfrak K$，必須存在 $\mathfrak K$ 之上的一個關於 $\mathfrak K$ 有限的域 $\mathfrak L$，使得 $[\mathsf{H},\mathfrak S]$ 含有 $\mathfrak L$ 的一個本原元。\srcfn{**)}{參見 §\,7。} 反過來，屬於 $\mathfrak M(\mathfrak G)$ 的每個領域 $\mathfrak G$ 也能表示為 $[\mathsf{H},\mathfrak S]$ 的形式；所以當 $\mathfrak S$ 遍歷所有以這種方式受限的系統時，就得到 $\mathfrak M(\mathfrak G)$ 中的所有領域 $\mathfrak G$。系統 $\mathfrak S$ 的結構將在下一節藉助「有理基」更簡單地顯現；同時也由此得到與 §\,4 的定理的完全類比。

\par\Needspace{5.8\baselineskip}\begin{center}§ 6.\\[0.3em]\textbf{以有理基為基礎、由整超越數形成的最一般領域。}\end{center}\nopagebreak[4]

與代數基類比，有理基定義如下：「由數 $\vartheta$ 組成的系統 $\Theta$ \NFolio{9}{116}稱為所有數的有理基，如果 $\Theta$ 能使每一個數都以 $\mathsf{K}$ 中係數有理地表示出來\srcfn{*)}{所謂有理函數，總應理解為具有代數數係數的這類函數；由於 III 和 IV，這些\emph{代數}數係數被納入定義。更適當的做法是在 III 和 IV 中以及有理基的定義中都要求\emph{有理}數係數。若僅把所有代數數的域 $\mathsf{K}$ 替換為所有有理數的域，§§\,6 和 7 的論證逐字保持不變。}；同時，在至少一個良序下，沒有一個基元素能由有限多個在它之前的基元素以 $\mathsf{K}$ 中係數有理地表示。」\srcfn{**)}{與線性基和代數基相反，這裡元素的次序起作用。例如，在次序 $\eta,\sqrt{\eta}$ 中，兩個元素都必須收入；而在相反次序中，只須收入 $\sqrt{\eta}$。}

把由整超越數形成的一個領域 $\mathfrak G$ 置於良序 $\Omega$ 之下。於是可能發生這樣的情形：$\mathfrak G$ 中的某個量 $z$ 能由 $\mathfrak G$ 中有限多個在它之前的量有理表示；也就是說，它滿足方程 $z=\varphi(\zeta)$，其中 $\varphi(\zeta)$ 是 $\mathsf{K}$ 的、以 $\zeta_1\cdots\zeta_t$ 為係數的有理函數。特別地，該領域中的每個代數數 $\alpha$ 都滿足方程 $z=\alpha$。$\mathfrak G$ 中剩餘的量 $\vartheta$ 組成一個系統 $\Theta$，需要證明它是 $\mathfrak G$ 中所有量的有理基。因為按假設，每個量 $\vartheta$ 都與 $\Theta$ 中在它之前的量有理無關。歸納論證\srcfn{***)}{參見 Zermelo, 前引文, §\,1。} 還表明，每個關係 $z=\varphi(\zeta)$ 都導致一個關係 $z=\psi(\vartheta)$；否則就必須存在\emph{第一個}元素 $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$，它不能由 $\vartheta$ 有理表示，而在它之前的 $\zeta_1\cdots\zeta_t$ 又都是 $\vartheta$ 的有理函數；這就矛盾。由 II，$\Theta$ 同時是所有數的有理基；由 III 和 I，除 $\Theta$ 外，$\mathfrak G$ 還含有由所有 $\vartheta$ 的整係數多項式構成的整環 $[\Theta]$ 作為因子；而由 IV，$[\Theta]$ 不含任何代數分式數。因此，所有數的有理基 $\Theta$ 滿足一個附加條件：由 $\Theta$ 導出的整環 $[\Theta]$ 不含任何代數分式數；\srcfn{*)}{這確實是一個條件，例如由下述事實可見：兩個量 $\eta,\frac1{2\sqrt{\eta}}$ 不能作為基元素，而 $\eta,\frac1{\sqrt{\eta}}$ 可以。}$\Theta$ 是所有數的一個\emph{帶附加條件的有理基}。於是，與 \NFolio{9}{117}§\,2 類比：\emph{每個領域 $\mathfrak G$ 都可藉助一個帶附加條件的有理基來構造，使得 $\mathfrak G$ 含有整環 $[\Theta]$ 作為因子。}

令 $\Theta$ 為所有數的任意一個帶附加條件的有理基------其存在性因而由領域 $\mathfrak G$ 的存在得到保證。令 $\mathfrak N(\mathfrak G)$ 表示所有包含 $\Theta$、因而也包含 $[\Theta]$ 的領域 $\mathfrak G$ 的全體。當 $\Theta$ 遍歷每個可能的帶附加條件的基時，由上文可知，$\mathfrak N(\mathfrak G)$ 遍歷全部領域 $\mathfrak G$；所以我們又可限於考察 $\mathfrak N(\mathfrak G)$ 中的領域 $\mathfrak G$。

現在 $[\Theta]$ 本身就是一個領域 $\mathfrak G$；因為每個數都可由 $\Theta$ 有理表示，因而可表示為 $[\Theta]$ 中兩個多項式的商；並且按其構造，$[\Theta]$ 也滿足其餘條件 I、III、IV。\emph{因此 $[\Theta]$ 是 $\mathfrak N(\mathfrak G)$ 中所有領域 $\mathfrak G$ 的最大公因子，或者說交；而且 $\mathfrak N(\mathfrak G)$ 對取交封閉，即 $\mathfrak N(\mathfrak G)$ 的任一子系統中所有領域 $\mathfrak G$ 的交仍屬於 $\mathfrak N(\mathfrak G)$。}因為 I 對交成立；II 和 III 由 $[\Theta]$ 是因子得出；IV 則由交領域作為因子包含在一個領域 $\mathfrak G$ 中得出。

把 $\vartheta$ 的有理函數的任意系統 $\mathfrak S$ 有理整地添加到 $[\Theta]$------由於有理基的性質，每個 $\vartheta$ 的代數函數都能通過某些其他 $\vartheta$ 有理表示------得到一個具有性質 I、II、III 的整環 $[\Theta,\mathfrak S]$；只要 $\mathfrak S$ 是「可容許系統」，也就是說，只要它滿足沒有代數分式數通過這種有理整添加進入該領域這個條件，它就成為一個領域 $\mathfrak G$。反過來，$\mathfrak N(\mathfrak G)$ 中的每個領域 $\mathfrak G$ 都允許表示為 $[\Theta,\mathfrak S]$，只須令 $\mathfrak S$ 表示剩餘系統 $\mathfrak G-[\Theta]$。於是，對最一般領域 $\mathfrak G$，完全類似於 §\,4，有：
\begin{enumerate}
\item[a)] \emph{$\mathfrak N(\mathfrak G)$ 中所有領域 $\mathfrak G$ 的交由整環 $[\Theta]$ 給出，它本身就是一個領域 $\mathfrak G$；$\mathfrak N(\mathfrak G)$ 對取交封閉。}
\item[b)] \emph{$\mathfrak N(\mathfrak G)$ 中的每個領域 $\mathfrak G$ 都由把可容許系統 $\mathfrak S$ 有理整地添加到 $[\Theta]$ 而產生。當 $\Theta$ 遍歷每個可能的帶附加條件的有理基時，$\mathfrak N(\mathfrak G)$ 遍歷全部領域 $\mathfrak G$。}\srcfn{*)}{對於最一般的可容許系統 $\mathfrak S$，§\,4 所說的話仍適用，只須把「代數」換成「有理」。}
\end{enumerate}

\emph{註記。} 若從 $\Theta$ \NFolio{9}{118}中抽取出 $\Theta$ 中所有量的一個代數基 $\mathsf{H}$，那麼 $\mathsf{H}$ 同時也是所有數的一個代數基；反過來，每個代數基都可通過把 $\mathsf{H}$ 置於良序之首而擴張為一個有理基。相應地，§\,5 中藉助代數基構造領域 $\mathfrak G$ 可以解釋如下。把要添加到 $[\mathsf{H}]$ 的系統 $\mathfrak S$ 分解為兩個子系統 $\mathfrak S_1$ 和 $\mathfrak S_2$；添加 $\mathfrak S_1$ 相當於把 $\mathsf{H}$ 擴張為一個帶附加條件的有理基，隨後再把一個可容許系統 $\mathfrak S_2$ 有理整地添加上去。

\par\Needspace{5.8\baselineskip}\begin{center}§ 7.\\[0.3em]\textbf{帶附加條件的最一般有理基的構造。}\end{center}\nopagebreak[4]

前一節的結果還需要補充，因為那裡證明了所有數的帶附加條件有理基的\emph{存在}，但沒有給出由一個給定良序構造它的方法。由於有附加條件，當給出的不是領域 $\mathfrak G$ 而是全體複數的域時，這個構造具有更復雜的形式。\srcfn{**)}{在 §\,6 b) 中，只讓 $\Theta$ 遍歷那些由代數基和基量的代數\emph{整}函數組成的特殊有理基就足夠了；這時附加條件自動滿足。為看出這一點，只需按 §\,6 把從 $\mathfrak G$ 中抽出的代數基擴張為有理基，然後在所得基中，把每個 $\eta$ 的代數分式函數乘以一個適當選擇的 $\eta$ 的多項式，由此保持基性質。這個構造可不加改變地轉移到全體複數的域。從 §\,6 產生的關於帶附加條件的\emph{最一般}有理基的問題，不過也有獨立的興趣。}

把全體複數的域置於一個良序 $\Omega$ 之下。那麼可能出現三類量：
\begin{enumerate}
\item[1.] 量 $y$，其對在它之前的------在 3. 中遞歸定義的------基量\srcfn{***)}{如歸納論證所示，這樣的遞歸定義是可能的。} 的有理整添加，迫使一個代數分式數進入由此得到的整環；如果在它之前沒有基量，則這個整環由 $y$ 的所有整係數多項式組成。特別地，所有代數分式數都是量 \NFolio{9}{119}$y$，因為所得整環含有量 $y=\beta$。
\item[2.] 量 $z$，它們不具有性質 1，但可由有限多個在它們之前且不同於 $y$ 的數有理表示；因此它們滿足關係 $z=\varphi(\zeta_1\cdots\zeta_t)$，其中 $\varphi$ 是以 $\mathsf{K}$ 為係數的有理函數，並且沒有一個 $\zeta$ 是 $y$。特別地，所有代數整數 $\alpha$ 都屬於此類，因為性質 1 對它們不成立，而它們滿足關係 $z=\alpha$。
\item[3.] 量 $\vartheta$，1 和 2 對它們都不成立，並且它們應稱作基量。特別地，良序中的第一個超越數 $\vartheta_0$ 就是這樣的基量；因為 $\vartheta_0$ 的整係數多項式不能表示代數分式數，而 $\vartheta_0$ 也不能有理依賴於在它之前的代數數。
\end{enumerate}

\emph{現在要證明，所有基量 $\vartheta$ 的系統 $\Theta$ 是所有數的一個帶附加條件的有理基。}

由於沒有量 $y$ 出現在 $\vartheta$ 之中，整環 $[\Theta]$ 不可能含有任何代數分式數；所以附加條件成立。又由於沒有量 $z$ 出現在 $\vartheta$ 之中，每個 $\vartheta$ 都與在它之前的基量有理無關。歸納論證完全如 §\,6 所示：每個關係 $z=\varphi(\zeta)$------其中沒有量 $y$ 出現在 $\zeta$ 之中------都導致一個關係 $z=\psi(\vartheta)$，所以所有量 $z$ 都能由 $\vartheta$ 有理表示。

剩下只需證明較困難的斷言：$y$ 也能由 $\vartheta$ 有理表示。首先證明 $y$ \emph{代數地}依賴於 $\vartheta$。按假設，對每個 $y$ 至少存在一個代數分式數 $\beta$，它具有表示 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& \beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\end{array}
\] 其中 $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ 是來自 $[\Theta]$ 的多項式，因而不能表示代數分式數。如果 $y$ 與 $\vartheta$ 代數無關，那麼 (1) 將作為 $y$ 的恆等式成立，並且會有 $\beta=f_0(\vartheta)$，這與 $[\Theta]$ 的性質矛盾。

為了由代數依賴推出\emph{有理}依賴，我們從 $\Theta$ 中抽取出 $\Theta$ 中所有量的一個代數基 $\mathsf{H}$。於是每個 $y$ 作為 $\vartheta$ 的代數函數，也代數依賴於 $\eta$；由 $y=y(\eta)$ 因而確定了一個在 $(\mathsf{H})$ 上的代數域 $(\mathsf{H},y(\eta))$。由於所有 $\eta$ 同時也是量 $\vartheta$，證明有理依賴就等於證明對每個這樣的域，都存在一些本原元，它們是 \NFolio{9}{120}$\vartheta$ 的有理函數；更準確地說，將證明 $y(\eta)$ 在乘以一個 $\eta$ 的多項式以後失去性質 1，因而變成這樣的一個元素。

已知在 $(\mathsf{H})$ 與 $(\mathsf{H},y)$ 之間只有\emph{有限多個}中間域。令 $\mathfrak L_0=(\mathsf{H})$、$\mathfrak L_1\cdots\mathfrak L_\sigma$ 為其中那些具有可由 $\vartheta$ 有理表示的本原元的中間域，從而該域的\emph{每個}元素都成為 $\vartheta$ 的有理函數；這個條件至少總是對 $\mathfrak L_0=(\mathsf{H})$ 滿足。設屬於 $\mathfrak L_i$ 的本原函數由 $\frac{g_i(\vartheta)}{h_i(\vartheta)}$ 給出，其中 $g_i,h_i$ 是 $[\Theta]$ 中的多項式。那麼------$\alpha_i$ 表示一個適當選擇的整數------$[\Theta]$ 中的多項式 \[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta),
\] 是 $\mathfrak L_i$ 的本原函數，或是 $\mathfrak L_i$ 上某個代數域的本原函數，\srcfn{*)}{參見 §\,5 末尾。} 並且 $\mathfrak L_i$ 中的每個函數 $\psi(\eta)$ 都有表示 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)}
\end{array}
\] 其中 $a(\eta)$、$a_1(\eta)\cdots a_\varkappa(\eta)$ 是 $\eta$ 的整係數多項式，因此 $A(\eta,\zeta_i)$ 和 $a(\eta)$ 是 $[\Theta]$ 中的量。

$y$ 相對於 $\mathfrak L_i$ 所滿足的不可約方程，按 (2) 具有形式 \[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\] 並且該方程的所有係數都屬於 $[\Theta]$。於是函數 $y_i=f^{(i)}(\eta)\cdot y$ 滿足相對於 $\mathfrak L_i$ 同樣不可約的方程 \[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)=0
\] 由此它代數整地依賴於 $[\mathsf{H},\zeta_i]$；$y_i$ 與任意 $\eta$ 的多項式的乘積也是如此。特別地，函數 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\end{array}
\] 通過在每種情形下相對於 $\mathfrak L_i$ 不可約的方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\end{array}
\] 代數整地依賴於所有領域 $[\mathsf{H},\zeta_i]$。現在我們證明，$Y$ 就是所要求的、可由 $\vartheta$ 有理表示的本原元。比如，假設代數數 $\gamma$ 由 $Y$ 和 $[\Theta]$ 表示為 \srcnumdisplay[3.2em]{(5)}{\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu
} 其中 $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}是 $[\Theta]$ 中的多項式。現在確定 $Y$ 相對於由 (5) 的係數領域產生的域 $\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$ 所滿足的不可約方程。已知它由 $Y$ 相對於 $\mathfrak K$ 與 $(\mathsf{H},Y)$ 的交域的不可約方程給出，該交域位於 $(\mathsf{H})$ 和 $(\mathsf{H},Y)$ 之間。由 (3)，$(\mathsf{H},Y)$ 與 $(\mathsf{H},y)$ 相同；又因為 $\mathfrak K$ 的所有元素，因而交域的所有元素，都能由有限多個 $\vartheta$ 有理表示，所以這個交域必然是 $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ 中的一個，設為 $\mathfrak L_\tau$。因此所求不可約方程按 (4) 具有次數 $\lambda_\tau$，併為 \srcnumdisplay[3.2em]{(6)}{Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
} 其係數是 $[\Theta]$ 中的多項式。利用 (6)，(5) 可改寫為 \srcnumdisplay[3.2em]{(7)}{\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
} 其中 $K_0(\vartheta),K_1(\vartheta),\cdots$ 屬於 $\mathfrak K$，另一方面又是 $[\Theta]$ 中的多項式。但由於 $\gamma$ 是代數數，關係 (7) 在 $Y$ 中達不到次數 $\lambda_\tau$，因而作為 $Y$ 的\emph{恆等式}成立。所以 \[
 \gamma=K_0(\vartheta),
\] 即 $\gamma$ 屬於 $[\Theta]$，因而是代數整數。

當 $\gamma$ 遍歷所有可由 $Y$ 和 $[\Theta]$ 表示的代數數時，$(\mathsf{H},Y)$ 與相應域 $\mathfrak K$ 的交域始終只遍歷 $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$，前面的所有論證仍然有效。也就是說，\emph{通過把 $Y$ 有理整地添加到 $[\Theta]$，不能表示出任何代數分式數}。因此 $Y$ 不再具有性質 1；按照 2) 或 3)，它是一個量 $z$ 或 $\vartheta$，所以能由有限多個 $\vartheta$ 有理表示；由 (3)，$y$ 也如此：\emph{$\Theta$ 已被證明是所有數的有理基。}反過來，由於每個帶附加條件的有理基都可以通過把 $\Theta$ 置於良序之首而按 1), 2), 3) 構造出來，我們證明了：\emph{由 1), 2), 3) 給出的構造導向所有數的最一般帶附加條件的有理基。}

\par\Needspace{9\baselineskip}\begin{center}§ 8.\\[0.3em]\textbf{領域 $\mathfrak G$ 和 $\mathfrak H$ 的類劃分。\srcfn{*)}{參見 E. Steinitz, Algebraische Theorie der Körper. Crelles Journal 137 (1910)，尤其是 §§\,23、24。（§\,23 已證明代數基的存在性。）}}\end{center}\nopagebreak[4]

在最一般領域 $\mathfrak G$ \NFolio{9}{122}和 $\mathfrak H$ 的問題之外，還出現了\emph{本質上不同}的領域的問題；這些領域在下文將更精確說明的意義下，不能由同一個構造原則生成。這導致把這些領域劃分為類。

\emph{如果兩個領域的元素能夠一一對應，使得一個領域中任意兩個元素的和與積總是對應於另一個領域中相應元素的和與積，那麼這兩個領域稱為屬於同一類，或稱為同構。}由此定義可知，在每個同構關係下，零和單位元都對應自身，有限多個元素之間的一切代數關係都對相應元素保持，反之亦然。特別地，除單位元外，所有有理數都對應自身；而代數數全體------同樣代數整數全體------變到自身，雖然某個個別代數數完全可能對應於它的一個共軛。

首先注意，包含固定代數基 $\mathsf{H}$ 的全部領域 $\mathfrak G$ 的全體 $\mathfrak M(\mathfrak G)$ 中的每個領域，都同構於屬於另一個代數基 $\mathsf{H}^*$ 的全體 $\mathfrak M^*(\mathfrak G)$ 中的一個領域。因為全體複數的域由每個代數基經\emph{代數}擴張得到，因而具有與基相同的勢；\srcfn{**)}{Steinitz, §§\,23 和 24。} 所以 $\mathsf{H}$ 和 $\mathsf{H}^*$ 具有同樣的勢，而所需同構映射通過把基量 $\eta_i$ 對應到 $\eta_i^*$ 得到。\srcfn{***)}{這個結論當然不適用於屬於兩個\emph{有理}基 $\Theta$ 和 $\Theta^*$ 的集合 $\mathfrak N(\mathfrak G)$ 和 $\mathfrak N^*(\mathfrak G)$；也不能由 $\Theta$ 和 $\Theta^*$ 的相互有理可表示性推出 $\mathfrak N(\mathfrak G)$ 與 $\mathfrak N^*(\mathfrak G)$ 的同構。不過得到的是域 $(\Theta)$ 與 $(\Theta^*)$ 之間的同構關係。} 另一方面，$\mathfrak M(\mathfrak G)$ 含有\emph{非同構}的、或者說\emph{本質上不同}的領域 $\mathfrak G$，這由 §§\,2、3 和 5 的例子得出。因為在同構映射下所有代數關係都保持，代數基必須再對應於代數基；但是 §§\,2 \NFolio{9}{123}和 3 表明，泛函領域和模領域沒有一個代數基能使 Zermelo 領域的所有基性質都得到滿足。由於 §\,2 的泛函領域是代數整閉的，子集 $\mathfrak M(\mathfrak H)$ 也含有本質上不同的領域 $\mathfrak H$。

現在我們仿照基的構造說明，怎樣從 $\mathfrak M(\mathfrak G)$ 中抽取一個子集 $\mathfrak L(\mathfrak G)$，使得 $\mathfrak L(\mathfrak G)$ 中所有領域 $\mathfrak G$ 都本質上不同，而 $\mathfrak M(\mathfrak G)$ 中的每個領域------從而任意一個領域 $\mathfrak G$------都同構於 $\mathfrak L(\mathfrak G)$ 中的一個領域。把 $\mathfrak M(\mathfrak G)$ 置於良序 $\Omega$ 下；那麼 $\mathfrak M(\mathfrak G)$ 中的領域 $\mathfrak G$ 可能同構於某個在它之前的領域，也可能不然。那些不同構於任何在先領域的領域 $\mathfrak G$ 組成集合 $\mathfrak L(\mathfrak G)$，按構造它只含有本質上不同的領域 $\mathfrak G$。歸納論證還表明，$\mathfrak M(\mathfrak G)$ 中的每個領域都同構於 $\mathfrak L(\mathfrak G)$ 中的一個領域。因為如果 $\mathfrak G_1$ 是第一個不滿足這一點的領域，那麼 $\mathfrak G_1$ 要麼屬於 $\mathfrak L(\mathfrak G)$，要麼同構於一個在先領域 $\mathfrak G_0$，而後者按假設又同構於 $\mathfrak L(\mathfrak G)$ 中的某個領域；所以 $\mathfrak G_1$ 也同樣如此。由於每個領域 $\mathfrak G$ 屬於某個集合 $\mathfrak M^*(\mathfrak G)$，因而同構於 $\mathfrak M(\mathfrak G)$ 中的一個領域，\emph{領域 $\mathfrak G$ 的全部類由 $\mathfrak L(\mathfrak G)$ 表示。}

若在 $\mathfrak L(\mathfrak G)$ 中的一個領域 $\mathfrak G$ 內，把基量 $\eta$ 換成另一個基的那些 $\eta^*$，則如上所示，得到一個與 $\mathfrak G$ 同構的領域。反過來，令 $\mathfrak G^*$ 為任意領域，並假設它同構於 $\mathfrak L(\mathfrak G)$ 中的一個領域 $\mathfrak G$。如果基量 $\eta$ 對應於 $\mathfrak G^*$ 中的量 $\eta^*$，那麼這些量又組成一個代數基，而 $\mathfrak G^*$ 含有與 $\mathfrak G$ 所含的 $\eta$ 的代數函數相同的 $\eta^*$ 的代數函數------或其共軛。因此，\emph{與 $\mathfrak G$ 同構的每個領域}，都是通過在 $\mathfrak G$ 中以及在它關於 $(\mathsf{H})$ 的共軛\srcfn{*)}{這些與 $\mathfrak G$ 共軛的領域的元素，固然可由 $\mathfrak G$ 的元素按 II \emph{有理地}表示，但不一定能\emph{整有理地}表示；因此這些共軛可以不同於 $\mathfrak G$。} 中------如果這些共軛與 $\mathfrak G$ 不同------讓代數基 $\mathsf{H}$ 遍歷每個可能的代數基而得到的。由 $\mathfrak L(\mathfrak G)$ 中每個固定領域 $\mathfrak G_i$，以這種方式得到類 $\mathfrak K_i$，它包含全部且僅包含同構於 $\mathfrak G_i$ 的領域 $\mathfrak G$，雖然每個領域可能出現多次，甚至無窮多次。由 $\mathfrak K_i$ 又可按上述程序抽取一個子集 $\mathfrak K_i^*$，其中每個同構於 $\mathfrak G_i$ 的領域恰出現一次。當 $\mathfrak K_i^*$ 遍歷所有類時，得到全部領域 $\mathfrak G$，每個恰出現一次。為了刻畫類 \NFolio{9}{124}$\mathfrak K_i$，當然也可以不用 $\mathfrak G_i$，而用該類中任一其他領域，只要 $\mathfrak K_i$ 的所有領域都可由它按上法導出。綜上：

\emph{可以從 $\mathfrak M(\mathfrak G)$ 中抽取一個子集 $\mathfrak L(\mathfrak G)$，使得 $\mathfrak L(\mathfrak G)$ 中的領域 $\mathfrak G$ 與全部類一一對應（無重複）。由 $\mathfrak G_i$ 出發，相應的類 $\mathfrak K_i$ 是通過在 $\mathfrak G_i$ 中以及在它關於 $(\mathsf{H})$ 的共軛中讓 $\mathsf{H}$ 遍歷每個可能的代數基而產生的。如果 $\mathfrak K_i^*$ 表示 $\mathfrak K_i$ 中兩兩不同的全部領域，並且 $\mathfrak K_i^*$ 遍歷所有類，那麼全部領域 $\mathfrak G$ 出現，每個恰出現一次。}\srcfn{*)}{這裡 $\mathfrak
M(\mathfrak G)$ 應按 §§\,6 和 7 構造：按 §\,7，把代數基 $\mathsf{H}$ 擴張為每個由它產生的、帶附加條件的有理基 $\Theta$；並對每個 $\Theta$，按 §\,6$^{\mathrm b}$ 形成包含 $\Theta$ 的全部領域 $\mathfrak G$ 的全體 $\mathfrak N(\mathfrak G)$。}

對於由代數整超越數形成的領域 $\mathfrak H$，有相應的陳述。

\par\Needspace{5.8\baselineskip}\begin{center}§ 9.\\[0.3em]\textbf{領域 $\mathfrak G$ 的可數無窮多個類的一個例子。}\end{center}\nopagebreak[4]

§\,4$^{\mathrm b}$ 和 §\,6$^{\mathrm b}$ 給出的構造的勢，由相應註記可看出等於所有良序的勢；若 $c$ 表示連續統的勢，則它為 $2^c$。但由此不能對只計一次的全部領域 $\mathfrak G$ 的勢作出結論，更不能對全部類的勢作出結論。現在將通過一個可數無窮多個領域 $\mathfrak G$ 的例子------類似於 §\,5 的那些領域------說明類的數目當然不是有限的；這些領域將全部證明為本質上不同，從而給出可數無窮多個類。\srcfn{**)}{§\,5 的領域 $\mathfrak G$ 同樣給出可數無窮多個類；但證明稍複雜一些。}

與 §\,5, (1) 類比，令\emph{領域 $\mathfrak G_\sigma$ 由所有這樣的量} \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\end{array}
\] \emph{組成，其中 $a_i(\eta)$ 表示 $\eta$ 的 $i$ 維齊次型；而模 $\mathfrak M_\sigma$ 以 $\eta$ 的所有 $\sigma$ 維冪乘積\srcfn{***)}{自然，在每個單獨的 $z$ 中，模裡只出現\emph{有限}多個 $\eta$ 的冪乘積。} 為基，並以 $\eta$ 的所有整代數函數為乘子。} 我們證明，在兩個領域 $\mathfrak G_\sigma$ 與 $\mathfrak G_\tau$ $(\sigma\ne\tau)$ 之間的同構關係下，模 $\mathfrak M_\sigma$ 與 $\mathfrak M_\tau$ 也必然同構地對應；由此容易推出這是不可能的。把 $\mathfrak G_\tau$ \NFolio{9}{125}中的不定元記為 $\zeta$；設在同構關係下，$\mathfrak G_\sigma$ 中的量 $f(\eta)$ 對應於這些 $\zeta$。由於同構關係在取商時也保持，由 $\zeta$ 的所有整代數函數組成的領域 $\mathfrak G_\zeta$ 由此對應於一個\emph{代數整閉的領域} $\mathfrak T$，它由所有代數整地依賴於 $f(\eta)$、因而也關於 $\eta$ 代數整的函數組成。

假設 (1) 對應於 $\mathfrak M_\tau$ 中的一個量。那麼，由 $\mathfrak M_\tau$ 的模性質，(1) 與 $\mathfrak T$ 中任意量 $\psi(\eta)$ 的乘積也必須屬於 $\mathfrak G_\sigma$；用公式表示為：\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] 令所有 $\eta$ 等於零，得 $a_0\cdot\psi(0)=b_0$，於是 (2) 變為 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] 現在，除 $\psi(\eta)$ 外，對每個 $\nu$，函數 \[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\] 也屬於 $\mathfrak T$；且由於 $\chi_\nu(0)=0$，與 (3) 類似的公式為 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\end{array}
\] 令 $A(\eta)$，次數為 $\lambda$，表示 $\chi_1=\psi(\eta)-\psi(0)$ 與其 $\varkappa-1$ 個共軛的乘積。由於 $\chi_1(0)=0$，$A(\eta)$ 必須以次數至少為一的項開始。由 (4) 得 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\end{array}
\] 因而當 $a_0\ne0$ 時，如 §\,3 那樣有 $\lambda>\nu\varkappa$。但 $\nu<\frac{\lambda}{\varkappa}$ 與 $\mathfrak T$ 的代數整閉性矛盾，所以必有 $a_0=0$。由 (4) 現在得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1};
\end{array}
\] 由此，由於 $A(\eta)$ 以次數至少為一的項開始，得 $c_1^{(\nu)}(\eta)=0$。於是，完全類似於 (5)，對每個 $\nu$ 有 \[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa}
\] 從而 $a_1(\eta)=0$。繼續這樣做，交替使用 (5) 與 (6)，得到 \[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\] 由於關於 $\mathfrak G_\tau$ 的類似考察也成立：\emph{在 $\mathfrak G_\sigma$ 與 $\mathfrak G_\tau$ $(\sigma\ne\tau)$ 之間的每個同構關係下，模 $\mathfrak M_\sigma$ 與 $\mathfrak M_\tau$ 都同構地對應。}

例如設 $\sigma>\tau$。與不定元 $\zeta$ 對應的是 $\mathfrak G_\sigma$ 中的量 $f(\eta)$；又因 $\mathfrak G_\tau$ 中所有量都能表示為 $\zeta$ 的多項式模 \NFolio{9}{126}$\mathfrak M_\tau$，$\mathfrak M_\tau$ 與 $\mathfrak M_\sigma$ 的對應意味著 $\mathfrak G_\sigma$ 中所有量都可由 $f(\eta)$ 的多項式模 $\mathfrak M_\sigma$ 得到。因為 $\sigma>\tau\geqq1$，不定元 $\eta$ 當然不屬於 $\mathfrak M_\sigma$，所以既然它們能由 $f(\eta)$ 模 $\mathfrak M_\sigma$ 整有理地表示出來，就必有某個 $f(\eta)$ 具有非零線性項。因此令 \[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\] \[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad\text{當 }a_0\ne0\text{ 時};
\] \[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad\text{當 }a_0=0\text{ 時}.
\] 現在 $\zeta^\tau$ 屬於 $\mathfrak M_\tau$，而 $[f(\eta)]^\tau$ 以非零的 $0$ 維或 $\tau$ 維項開始，並且由於 $\tau<\sigma$，它不可能屬於 $\mathfrak M_\sigma$，這與上面得到的 $\mathfrak M_\sigma$ 與 $\mathfrak M_\tau$ 的對應矛盾。情形 $\tau>\sigma$ 同時通過交換 $\eta$ 與 $\zeta$ 處理。因此證明了\emph{領域 $\mathfrak G_\sigma$ 與 $\mathfrak G_\tau$} \emph{不同構，或者說本質上不同。} \emph{於是，由領域 $\mathfrak G_i$} $(i=1,2,\cdots$ 以至無窮 $)$ \emph{就給出了領域 $\mathfrak G$ 的可數無窮多個類的一個例子。}

\emph{註記。}雖然任意兩個領域 $\mathfrak G_i$ 都不同構，但\emph{對兩個領域來說}，完全可能每一個都同構於另一個的一部分。\srcfn{*)}{這種現象也可以發生在域中；參見 Steinitz, 前引文, 結尾。} 例如令 $\tau=1$，$\sigma$ 任意：\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\] 通過對應 $\zeta=\eta$，$\mathfrak G_\sigma$ 成為 $\mathfrak G_1$ 的真因子；反過來，在 $\mathfrak G_1$ 與 $\mathfrak G_\sigma$ 中由 $\zeta=\eta^\sigma$、$\eta=\sqrt[\sigma]{\zeta}$ 給出的一一對應，使 $\mathfrak G_1$ 成為 $\mathfrak G_\sigma$ 的真因子。因此每個 $\mathfrak G_\sigma$ 也同構於自身的一個真因子。與交的概念相反，交類的概念------即這樣一種類：其中每個領域都同構於每個其他類的每個領域的\emph{真}因子------並不存在，至少不是一個唯一確定的概念。

\par\Needspace{5.8\baselineskip}\begin{center}§ 10.\\[0.3em]\textbf{任意域的整量。}\end{center}\nopagebreak[4]

前面各節的展開------只要不把\emph{代數}數包括在領域 $\mathfrak G$ 的定義性質 III 和 IV 中------對領域 $\mathfrak G$ 來說只依賴於全體複數形成一個域這一事實；\srcfn{**)}{只有在 §\,7 中還使用了有理數「素域」包含無窮多個元素這一附加假設；然而在只含有限多個元素的素域情形下，如我們將看到的，這一節簡單地消失。} 對領域 $\mathfrak H$ \NFolio{9}{127}來說，還依賴於這個域是代數閉的。所得結果因而直接允許\emph{推廣到最一般的域}；這種域依 Weber 和 E. Steinitz\srcfn{*)}{前引文, 引言。} 抽象地定義為「具有加法和乘法兩種運算的元素系統，這兩種運算服從結合律和交換律，由分配律相聯繫，並且允許不受限制且唯一的逆運算。」\srcfn{**)}{只須排除除以零。}

每個這樣的域都含有一個單位元，並且因而含有由加法、乘法及其逆運算從單位元導出的「素域」。這個素域或者是有理數型（特徵 0），或者是某個素數 $p$ 的剩餘類系統型（特徵 $p$）。\srcfn{***)}{Steinitz, §\,4。}\emph{素域的整量}於是明確定義為由單位元通過加法和減法得到的量；對於特徵 $p$ 的素域，整量已經窮盡素域，並且不存在素域的分式量。每個代數閉域都含有一個「絕對代數域」，它由素域添加所有在素域上代數的元素而得到；對於特徵 0 的域，它因而是所有代數數的域這一類型。\emph{絕對代數域的代數整量}於是明確定義為所有代數整地依賴於素域的整量（或者------這是一樣的------依賴於單位元）的量；對於特徵 $p$ 的域，因此也不存在絕對代數域的代數分式量。在這些預備說明之後，「整」量和「代數整」量的定義可分別轉移到任意域和代數閉域：\emph{域 $\mathfrak K$ 的整量}定義為 \emph{$\mathfrak K$ 中的量的一個整環 $\mathfrak G$，其分式域\srcfn{$\dagger$)}{也就是由 $\mathfrak G$ 中成對量的所有商組成的域。} 窮盡 $\mathfrak K$，並且它含有單位元但不含素域的任何分式量。}

\emph{代數閉域 $\mathfrak L$ 的代數整量}定義為 \emph{$\mathfrak L$ 中的量的一個代數整閉的整環 $\mathfrak H$，其分式域窮盡 $\mathfrak L$，並且它含有單位元但不含絕對代數域的任何代數分式量。}

\NFolio{9}{128}對於特徵零的域，只要把「代數數」分別替換為素域的量和絕對代數域的量，前幾節所得結果逐字適用。對於特徵 $p$ 的域，結果還要進一步簡化，因為素域不含任何分式量，所以有理基以及待添加系統的附加條件簡單地消失。\srcfn{*)}{參見本節第一條注。} 於是結果為：\emph{抽象定義允許作為特徵 $p$ 的域的整量的是：由任意有理基導出的每個整環、域本身，以及處於這些領域和該域之間的每個整環。} 相應地，可作為\emph{素特徵代數閉域的代數整量的是：處於由代數基導出的領域和該域本身之間的每個代數整閉整環------包括兩個邊界領域。}因此，對於最一般的素特徵域，和相應素域一樣，整與分式的區別消失。

\medskip
Erlangen，1915 年 3 月 30 日。

\PaperStart{10}{1916}{同構映射的函數方程}\NFolio{10}{536}
\setcounter{footnote}{0}

\relax
\begin{center}
{\Large\bfseries 10. 同構映射的\\ 函數方程}\par
\vspace{0.75em}
作者\par
\vspace{0.75em}
埃米·諾特（哥廷根）\par
\vspace{1em}
Math. Ann. 77 (1916)，第 536--545 頁
\end{center}

\vspace{3em}

按照 Dedekind\srcfn{*)}{參見例如 Dirichlet-Dedekind，Vorlesungen über Zahlentheorie（第 4 版），補編 \protect\Example{55}XI，§\,161。仿照群論而來的「同構映射」或「同構」這一名稱，只見於較晚的文獻；Dedekind 說的是「一個域的置換」。}，所謂\emph{域} \(\Afield\) \emph{到一個系統} \(\Bfield\)--該系統事後也證明為一個域--\emph{上的同構映射}，是指\emph{這樣一個單值對應：} \(\Afield\) \emph{的每一個元素都對應} \(\Bfield\) \emph{的一個且僅一個元素；並且} \(\Afield\) \emph{中任意兩個元素的和、差、積、商，總是又對應於} \(\Bfield\) \emph{中那兩個唯一對應元素的和、差、積、商。}

設這樣的映射由一個------依上文為單值的------函數 \(f(z)\) 來實現。若 \(z\) 遍歷域 \(\Afield\) 的所有元素 \(x,y,\cdots\)，那麼 \(f(z)\) 由下列函數方程來刻畫：\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\] \emph{下文將給出這些函數方程的最一般單值解} \(f(z)\)，\emph{其中} \(x,y,\cdots\) \emph{遍歷所有實數和複數；也就是給出最一般的函數} \(f(z)\)，\emph{它實現全體複數之域的同構映射。}\srcfn{**)}{這個問題是 Landau 先生偶然向我提出的。正如我後來注意到的，解的一\emph{部分}已經見於 H. Lebesgue: Sur les transformations ponctuelles, transformant les plans en plans. Atti Acad. Torino, 1906/07；並且也隱含地見於 A. Ostrowski: Über einige Fragen der allgemeinen Körpertheorie. Crelles Journal 143 (1913), §\,2。} 對於任意域，解法完全類似。

G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, 第 459 頁 (1905).} 藉助所有數的一個\emph{線性}基，構造了函數方程 \NFolio{10}{537}(1) 的最一般解。這裡給出的 (1) 至 (4) 的解的構造------因而也是使有理運算和代數運算保持不變的映射函數的構造------使用所有數的\emph{有理}基和\emph{超越}基。在第 1 節中較詳細地討論同構映射之後，第 2 節給出 \(f(z)\) 的必要條件；第 3 節中這些條件被看出也是充分的，並導向實際構造。\srcfn{**)}{參見我論文中的平行考慮：Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen. Math. Ann. 77, 第 103 頁 (1915)，特別是 §§\,8 和 10。} 除已知的例外 \(f(z)=z\) 或 \(\overline z\) 外，(1) 至 (4) 的解是不連續的；第 4 節還將進一步說明它們是極端不連續的------這一事實由 G. Hamel 對 (1) 的實解證明過，但在複數範圍內並不一定成立。\srcfn{***)}{Hamel 的術語「完全不連續」在其餘文獻中以另一種意義使用。}

\medskip
1. 我們先從函數方程 (1) 至 (4) 推出若干後果，並且直接針對一般域 \(\Afield\)。由 (1)，單值性給出 \(f(0)=0\)。若 \(f(y)\) 不為零，則原來的 \(y\) 也不可能為零，於是函數方程 (1) 至 (4) 表明，所有值 \(f(z)\) 構成的\emph{映射系統} \(\Bfield\) \emph{又形成一個域}。反過來，如果預先規定初始條件 \(f(0)=0\)，那麼 (2) 推出函數 \(f(z)\) 的單值性：\emph{單值性要求與初始條件} \(f(0)=0\) \emph{因而是等價的}。由 (4) 可知 \(f(z)\) 不可能恆等為零；由 (3) 還可知 \(f(z)\) 只在 \(z=0\) 時為零。因為若 \(f(y)=0\) 且 \(y\ne0\)，由於 \(\frac{z}{y}\) 也屬於 \(\Afield\)，就會推出 \[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\] 這與 (4) 相矛盾，因為它使 \(f(z)\) 恆等為零。因此由 \(f(x)=f(y)\) 得出 \(x=y\)；也就是說，對 \(f(z)\) 的每一個值也對應著一個且僅一個 \(z\) 的值：\emph{\(f(z)\) 是} \(z\) \emph{的可逆單值函數}。由函數方程可見，由反函數實現的映射又是同構的。由於每一個有理運算都由有限次加法、乘法及其逆運算組成，也可以這樣說：\emph{同構映射在} \(\Afield\) \emph{與} \(\Bfield\) \emph{的元素之間建立了一個一一關係，使得} \(\Afield\) \emph{中任意有限多個元素之間成立的所有有理關係} \[
F(x,y,\cdots,t)=0
\] \emph{在} \(\Bfield\) \emph{中保持，反之亦然}。

還應指出，對於一個域，\(f(z)\) 已經由函數方程 \NFolio{10}{538}(1) 和 (3)、\(f(z)\) 不恆等為零這一要求以及初始條件 \(f(0)=0\) 所刻畫。事實上，(2) 由 (1) 得出，只需把 \(x\) 替換為屬於 \(\Afield\) 的元素 \((x-y)\)；然後 (2) 和 \(f(0)=0\) 給出 \(f(z)\) 的單值性。如上所示，再由 (3)，把 \(x\) 替換為屬於 \(\Afield\) 的元素 \(\frac{x}{y}\)，可知當 \(y\ne0\) 時 \(f(y)\) 不可能為零，從而得到 (4) 的有效性，同時也得到一一性。如果以整環 \(\Jdom\) 而不是域為基礎，則 \(\frac{x}{y}\) 未必屬於 \(\Jdom\)，而且不能由 (3) 推出一一性。然而在這裡，下述最熟悉的表述已經足夠：同構映射是 \(\Jdom\) 與 \(\Jdom'\) 的元素之間的\emph{一一}對應，使得和與積總是分別對應和與積。\srcfn{*)}{關於第 1 段，參見 Dedekind, 前引文, §\,161。}

\medskip
2. 從現在起，為簡單起見，取所有實數和複數的域 \(\Cfield\) 代替 \(\Afield\) 為基礎。首先要討論的是 \(f(z)\) 所取的值系統。由 (3) 或 (4) 得出 \(f(1)=1\)，於是由函數方程，對於每個\emph{有理數} \(\alpha\)，\(f(\alpha)=\alpha\)；\emph{因此每個有理數在映射下對應它自身}。由於\emph{代數數} \(\beta\) 滿足一個有有理數係數的不可約方程 \(F(\beta,\alpha)=0\)，第 1 節和剛才的觀察給出關於 \(f(\beta)\) 的方程 \(F(f(\beta),\alpha)=0\)；\emph{因此每個代數數變為它自身或它的一個共軛}，並且由於一一性，代數數全體又對應於所有代數數的域。為了認識\emph{超越}數的行為，同時分離共軛值，我們取\emph{所有數的一個有理基}\srcfn{**)}{參見我所引的關於整超越數的論文，§\,6。} 為基礎，也就是一個由數 \(\vartheta\) 組成的系統 \(\Theta\)，它允許所有數以有理方式------帶有理數係數\srcfn{***)}{所謂有理函數，總應理解為其係數也是\emph{有理}數的函數。} --- 表示出來；同時在至少一種良序下，沒有任何基元素能由有限多個在它之前的基元素有理地表示出來。這個基的存在性完全像線性基和代數基一樣由良序定理得出。令 \(\Cfield\) \NFolio{10}{539}服從一個良序 \(\Omega\)。於是每一個數或者能由有限多個前面的數有理表示，或者與前面的數有理無關。後者形成基 \(\Theta\)，而歸納推理表明確實每個數都能由有限多個 \(\vartheta\) 有理表示。

對每一個基元素 \(\vartheta\)，定義截段域 \(\Kfield(\vartheta)\)：它由在良序中先於 \(\vartheta\) 的那些基元素的所有有理組合組成。第一個基元素的截段域應視為全體有理數的域 \(\Rfield\)。\(\vartheta\) 相對於 \(\Kfield(\vartheta)\) 可表現出兩種行為：它可以與 \(\Kfield(\vartheta)\) 代數相關，也可以與它代數無關。由於按第 1 節，\(\Cfield\) 中所有成立的關係在映射域中也成立，反之亦然，所以對應於各個 \(\vartheta\) 的值 \(f(\vartheta)\) 的全體形成映射領域的一個基，並藉助 \(\Theta\) 的良序而自身也良序化。特別地，截段域 \(\Kfield(\vartheta)\) 對應於截段域 \(\Kfield(f(\vartheta))\)；而且視 \(\vartheta\) 與 \(\Kfield(\vartheta)\) 代數相關還是代數無關而定，\(f(\vartheta)\) 與 \(\Kfield(f(\vartheta))\) 也同樣如此；在相關的情形中，\(\vartheta\) 與 \(f(\vartheta)\) 的不可約方程也相互對應。每次與 \(\Kfield(\vartheta)\) 代數無關的那些值 \(\vartheta\) 的全體------如歸納推理再次表明------形成\emph{所有數的一個代數基}\srcfn{*)}{參見 E. Zermelo, Über ganze transzendente Zahlen, §\,1, Math. Ann. 75 (1914)。}，即一個由數 \(\eta\) 組成的系統 \(\mathsf{H}\)，它允許所有數代數地表示出來，而這些數本身之間不存在代數關係。在映射領域中，與這個代數基 \(\mathsf{H}\) 對應的又是一個代數基 \(\mathsf{Z}\)；由於一一性，它與 \(\mathsf{H}\) 有相同的勢，即連續統的勢，因為眾所周知代數擴張不會增大勢。\srcfn{**)}{參見 E. Steinitz: Algebraische Theorie der Körper. Crelles Journal 137 (1910), §\,24。} 然而，一旦知道各個值 \(f(\vartheta)\)，便立即可得所有值系統上的 \(f(z)\)，因為由 \(z=\psi(\vartheta)\) 總是推出 \(f(z)=\psi(f(\vartheta))\)。

\medskip
3. 現在我們證明，上面得到的必要條件實際上也給出了 \(f(z)\) 的構造。與代數基 \(\mathsf{H}\) 一一對應的基 \(\mathsf{Z}\) 按如下方式構造並指定給 \(\mathsf{H}\)。設置第二個良序 \(\Omega'\)，它給出所有數的一個代數基 \(\mathsf{Z}'\)。令 \(\mathsf{Z}\)--其元素為 \(\zeta\)--是 \(\mathsf{Z}'\) 的一個子集，其勢與 \(\mathsf{Z}'\) 相同，因而也與 \(\mathsf{H}\) 相同。對 \(\mathsf{H}\) 的每一個元素 \(\eta_i\)，按如下規則指定一個且僅一個具有相同編號的元素 \NFolio{10}{540}\(\zeta_i\)：\(\zeta_i\) 是良序 \(\Omega'\) 下 \(\mathsf{Z}\) 中所有尚未指定給 \(\mathsf{H}\) 中先於 \(\eta_i\) 的任何元素的那些元素中的\emph{第一個}。

現在 \(f(z)\) \emph{定義如下：}
\begin{enumerate}
\item[a)] \emph{對所有有理數} \(\alpha\) \emph{由} \(f(0)=0\), \(f(\alpha)=\alpha\)；
\item[b)] \emph{對代數基} \(\mathsf{H}\) \emph{的所有的量，由} \(f(\eta_i)=\zeta_i\)；
\item[c)] \emph{對有理基} \(\Theta\) \emph{的所有其餘的量} \(\vartheta\) --- \emph{它們與截段域} \(\Kfield(\vartheta)\) \emph{代數相關，因而滿足一個在} \(\Kfield(\vartheta)\) \emph{中不可約的方程} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\) --- \emph{作為方程} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\) \emph{的零點}；
\item[d)] \emph{對所有其餘的值} \(z\)，\emph{這些值按} \(\Theta\) \emph{的定義可表示為} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\)，\emph{由} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\)。\srcfn{*)}{在 (d) 中，(a) 作為特殊情形包含在內。}
\end{enumerate}
為了證明這樣定義的 \(f(z)\) 確實滿足函數方程 (1) 至 (4)，根據第 1 段，只需證明 (1) 和 (3)，因為 \(\Cfield\) 是一個域，並且 \(f(z)\) 由於 (a) 和 (b) 不能恆等為零，同時還滿足初始條件 \(f(0)=0\)。藉助有理基 \(\Theta\)，把 \(x,y,x+y\) 表示為 \[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\] 於是證明 \(f(z)\) 滿足函數方程 (1)，即 \[
f(x)+f(y)-f(x+y)=0
\] 按 (d) 等同於證明：由 \[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\] 總是推出 \[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\] 其中 \(H_1,H_2\) 表示其變元的\emph{整}有理函數。函數方程 (3) 也導向完全相同形式的條件；因此所有函數方程被滿足，等同於下述條件的成立------該條件按第 1 和第 2 段也是必要的：對於\emph{每一個}整有理函數 \(H(\vartheta)\)，\emph{由} \(H(\vartheta)=0\) 總是\emph{也}推出 \(H(f(\vartheta))=0\)；\emph{由} \(H(\vartheta)\ne0\) \emph{也}推出 \(H(f(\vartheta))\ne0\)，後者是由於分母的出現。

這確實成立，可由歸納證明。設例如在 \(H(\vartheta_1\cdots\vartheta_t)\) 中，基量 \(\vartheta_t\) 是 \(\vartheta_1\cdots\vartheta_t\) 之中在良序裡最後的一個；\srcfn{**)}{那些關於各 \(\vartheta\) 為\emph{零}次的表達式 \(H(\vartheta)\)，在映射下變為其自身，因此無需進一步研究。} 於是 \(H(\vartheta_1\cdots\vartheta_t)=0\) 可以看作 \(\vartheta_t\) \NFolio{10}{541}相對於截段域 \(\Kfield(\vartheta_t)\) 所滿足的一個關係；同樣，\(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) 可以看作 \(f(\vartheta_t)\) 相對於 \(\Kfield(f(\vartheta_t))\) 所滿足的一個關係。如果並非所有關係 \(H(\vartheta)=0\) 對 \(f(\vartheta)\) 也成立，且反之也成立，那麼必定存在第一個基量，比如 \(\vartheta_0\)，對於它，至少有一個相對於 \(\Kfield(\vartheta_0)\) 成立的關係沒有在映射域中保持，或者反過來沒有保持，而在它之前的截段域 \(\Kfield(\vartheta_0)\) 和 \(\Kfield(f(\vartheta_0))\) 已經是同構的。特別地，由 (a)，\(\Theta\) 的第一個基量的截段域，即全體有理數的域 \(\Rfield\)，與它的映射域同構。現在設 \(H(\vartheta_0)\) 具有形式 \[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\] 其中 \(a_i(\vartheta)\) 是 \(\Kfield(\vartheta_0)\) 中的量。這時有兩種可能：

1) \(\vartheta_0\) 與 \(\Kfield(\vartheta_0)\) 代數無關。這時 \(H(\vartheta_0)=0\) 關於 \(\vartheta_0\) 恆等地成立，\srcfn{*)}{因為 \(x,y,\cdots\) 可以用各 \(\vartheta\) 表示，所以這種形式的關係完全可能出現。} 於是對所有係數都有 \(a_i(\vartheta)=0\)，因而由於 \(\Kfield(\vartheta_0)\) 與 \(\Kfield(f(\vartheta_0))\) 的同構，也有 \(a_i(f(\vartheta))=0\)；因此由 \(H(\vartheta_0)=0\) 總是推出 \(H(f(\vartheta_0))=0\)。反過來，設 \(H(f(\vartheta_0))=0\)。由於 \(\vartheta_0\) 與 \(\Kfield(\vartheta_0)\) 代數無關，它屬於代數基 \(\mathsf{H}\)，所以由 (b)，\(f(\vartheta_0)\) 屬於代數基 \(\mathsf{Z}\)，並且與 \(\Kfield(f(\vartheta_0))\) 代數無關。因此所有 \(a_i(f(\vartheta))\) 都為零，並且由於同構，所有 \(a_i(\vartheta)\) 都為零；由 \(H(f(\vartheta_0))=0\) 推出 \(H(\vartheta_0)=0\)，或者由 \(H(\vartheta_0)\ne0\) 也推出 \(H(f(\vartheta_0))\ne0\)。

2) \(\vartheta_0\) 與 \(\Kfield(\vartheta_0)\) 代數相關。這時 \(H(\vartheta_0)\) 可被相對於 \(\Kfield(\vartheta_0)\) 不可約的方程 \(F(\vartheta_0)\) 整除；也就是說，關於 \(t\) 恆等地有 \[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\] 由於出現的所有係數都屬於 \(\Kfield(\vartheta_0)\)，在同構域 \(\Kfield(f(\vartheta_0))\) 中相應的關係也成立：\[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\] 但按 (c)，\(f(\vartheta_0)\) 被選為 \(F(t;f(\vartheta))\) 的零點。因此由 \(H(\vartheta_0)=0\) 推出 \(H(f(\vartheta_0))=0\)。

反過來，若 \(H(f(\vartheta_0))=0\)，那麼 \(H(t;a_i(f(\vartheta)))\) 被函數 \(F(t;f(\vartheta))\) 整除；該函數相對於 \(\Kfield(f(\vartheta_0))\) 不可約。這又對同構域 \(\Kfield(\vartheta_0)\) 推出 \(H(t;a_i(\vartheta))\) 被 \(F(t;\vartheta)\) 整除。並且由於 \(F(t;f(\vartheta))\) 是由 \(\vartheta_0\) 的不可約方程通過同構關係得到的，而此關係是一一的，\(F(t;\vartheta)\) 必然表示以 \(\vartheta_0\) 為零點的不可約函數。因此由 \(H(f(\vartheta_0))=0\) 推出 \(H(\vartheta_0)=0\)，或者由 \(H(\vartheta_0)\ne0\) 也推出 \(H(f(\vartheta_0))\ne0\)。

\NFolio{10}{542}因此，從同構的截段域 \(\Kfield(\vartheta_0)\) 和 \(\Kfield(f(\vartheta_0))\) 出發，分別添加 \(\vartheta_0\) 和 \(f(\vartheta_0)\) 後，也得到同構的域；假定這對某個 \(\vartheta_0\) 失敗，就會導致矛盾。於是證明了：\emph{由} (a) \emph{至} (d) \emph{定義的函數} \(f(z)\) \emph{確實表示函數方程} (1) \emph{至} (4) \emph{的一個解，並且按第} 2 \emph{節，是最一般的解。}

用於構造 \(f(z)\) 的所有考慮，只用到了所有數的全體 \(\Cfield\) 形成一個\emph{域}這一事實；因此它們適用於每一個抽象定義的域 \(\Afield\)。這裡應注意，與有理數域 \(\Rfield\) 相對應的是 \(\Afield\) 的素域，即由 \(\Afield\) 的單位元通過加法、乘法及其逆運算所導出的域。因此，如果在 (a) 至 (d) 中把有理數替換為素域的元素，那麼\emph{由此得到的函數} \(f(z)\) \emph{就實現任意抽象定義的域的最一般同構映射}。

\medskip
4. 還需證明，為全體實數和複數的域 \(\Cfield\) 所定義的函數 \(f(z)\) --- 除 \(f(z)=z\) 或 \(\overline z\) 外，已知它們是不連續的------是\emph{極端不連續的}；也就是說，在任意實數或複數 \(z_0\) 的每一個鄰域中，都有一些值 \(z\) 使 \(f(z)\) 任意接近任意預先給定的值 \(Z_0\)。如 G. Hamel 在前引文中所證明的，這種極端不連續性屬於定義在所有\emph{實}數上的函數方程 (1) 的\emph{實}解 \(\varphi(x)\)。但是，如下列例子所示，它不一定屬於定義在複數上的解。Hamel 的論證如下。如果 \(\varphi(x)\) 不同於 \(C\cdot x\)，那麼線性基\srcfn{*)}{所有（實）數的線性基由一個（實）數系統給出，它允許所有（實）數以有理係數線性表示，而在任意有限多個基元素之間不存在有理係數的線性關係。} 中至少有兩個值，比如 \(x_1\) 和 \(x_2\)，使得 \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\)。於是兩個方程 \[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\] 在實數 \(\alpha,\beta\) 中有解；因而 \(a\) 和 \(b\) 可以由\emph{有理}數 \(\alpha,\beta\) 任意逼近；而由於 \(\alpha,\beta\) 是\emph{有理}數，\(\alpha\varphi(x_1)+\beta\varphi(x_2)\) 確實表示 \(\varphi(\alpha x_1+\beta x_2)\)。這個推理對復值系統失效。事實上，在複數域中也可以給出 \NFolio{10}{543}(1) 的一些解，它們不連續但並非極端不連續；例如 \[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x));
\] 其中 \(\varphi(x)\) 表示一個在實數域中極端不連續的實解；或者更簡單地，\(\varphi(z)=\varphi(x)\)。在兩種情形中，\(\varphi(z)\) 的實部都是極端不連續的，而虛部由實部共同決定。

如果引入秩的概念，這種行為，同時也是函數 \(f(z)\) 的行為，就會完全清楚。令 \(z=x+iy\)，\(\varphi(z)=X+iY\)，並按照不存在、存在一個、兩個或三個線性無關關係 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] 分別稱 \(\varphi(z)\) 的秩為四、三、二或一；這裡 \(c\) 當然是實數。

1) 設 \(\varphi(z)\) 的\emph{秩為四}。那麼線性基中至少存在四個值，例如 \(z_1,z_2,z_3,z_4\)，使得行列式 \[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\] 不為零。因此方程 \[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\] 在實數 \(\alpha,\cdots,\delta\) 中有解，並且 \(a,b,A,B\) 可以由\emph{有理}數 \(\alpha,\beta,\gamma,\delta\) 任意逼近。此外有 \[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\] 因此，一般地說，解 \(\varphi(z)\) 在複數域中也是極端不連續的；\(z_0=a+ib\) 鄰域中 \(\varphi(z)\) 的\emph{不連續值} \emph{形成一個二維線性流形}。

2) 設 \(\varphi(z)\) 的\emph{秩為三}。那麼線性基中至少存在三個值系統，例如 \(z_1,z_2,z_3\)，使得上述行列式的秩為三。滿足關係 \[
c_1a+c_2b+c_3A+c_4B=0
\] 的那些值 \(a,b,A,B\)，且只有這些值，能夠被任意逼近；\emph{不連續值}形成一個由 \(z_0=a+ib\) \NFolio{10}{544}確定的\emph{一維線性流形}。如所給例子所示，這種情形確實可能發生。

3) 設 \(\varphi(z)\) 的\emph{秩為二}。由於總可以選擇兩個複數 \(z_1,z_2\)，使得 \(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\)，各關係具有形式 \[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\] 由此得到的 \[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\] 卻正是複數範圍內函數方程 (1) 的最一般\emph{連續}解。

4) 設 \(\varphi(z)\) 的\emph{秩為一}。這種情形在複數範圍內不可能發生；在\emph{實}數範圍內，它意味著\emph{連續}解 \(\varphi(x)=C\cdot x\)。

現在我們證明，對所有實數和複數定義的\emph{函數方程} (1) \emph{至} (4) \emph{的解} \(f(z)\) \emph{的秩只能為二或四}。這裡秩二隻給出兩個\emph{連續}函數 \(f(z)=z\) 或 \(\overline z\)，這是由特殊化 \(f(1)=1\) 和 \(f(i)=\pm i\) 結合 3) 看出的。由於秩一已經在上面被排除，還需排除秩三。因此我們假設至少存在一個關係 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] 使得 \(f(z)\) 的秩為三，或者可能更低，並證明在這個假設下總是後一種情形發生。如特殊化 \(f(1)=1\)；\(f(i)=\pm i\) 再次表明，關係變為 \[
c_3(X-x)+c_4(Y\mp y)=0,
\] 其中 \(c_3\) 和 \(c_4\) 不同時為零。先設例如 \(c_4=0\)。關係 \((X-x)=0\) 卻意味著純虛的 \(z\) 也對應純虛的 \(f(z)\)。因此對每個實的 \(\mathfrak{y}\)，有 \(f(i\mathfrak{y})=i\cdot\Yreal\)，其中 \(\Yreal\) 仍為實數。但由此，因為 \[
f(i\mathfrak{y})=\pm i f(\mathfrak{y})\quad\text{從而也有}\quad f(\mathfrak{y})=\pm\Yreal;
\] 所以每個實的 \(z\) 也對應一個實的 \(f(z)\)；並且由於 \((X-x)\)，所有實值都變為自身。因此只有 \(f(z)=z\) 或 \(\overline z\)，也就是實際上秩為二。當 \(c_3=0\), \(c_4\ne0\) 時，可完全類似地推出。

現在設 \(c_3\) 和 \(c_4\) 都不為零，於是關係可以寫成形式 \[
(Y\mp y)=c\cdot(X-x)
\] \NFolio{10}{545}其中 \(c\) 是\emph{實的}、非零且有限的。這意味著當 \(y=\pm cx\) 時，也有 \(Y=c\cdot X\)。因此，考慮到函數方程，對每個實數 \(\mathfrak{x}\) 有 \[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\] 其中 \(\Xreal\) 仍為實數。但這裡按照第 1 段，與 \(f(\mathfrak{x})\) 相乘的那個因子不可能恆等為零，作除法得到 \[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\] 其中 \(\sigma\) 和 \(\tau\) 為實數，並且與 \(\mathfrak{x}\) 和 \(\Xreal\) 無關。特別地，對 \(\mathfrak{x}=1\) 也有一個實的 \(\mathfrak{X}_0\) 與之相屬，而條件 \(1=\mathfrak{X}_0(\sigma+i\tau)\) 表明必然 \(\tau=0\)，於是 \(f(\mathfrak{x})=\sigma\cdot\Xreal\)。因此每個實的 \(z\) 也對應一個實的 \(f(z)\)；等價地，由 \(y=0\) 必然推出 \(Y=0\)。於是對於\emph{實的} \(z\)，線性關係變為 \(X-x=0\)；\srcfn{*)}{這裡使用了 \(c\ne0\) 這一事實，因而 \(c_3\) 和 \(c_4\) 都不為零，而前面只用了 \(c_4\ne0\)；所以必須預先處理這兩個數中有一個為零的情形。} 每個實值對應它自身；只有 \(f(z)=z\) 或 \(\overline z\)，所以實際上秩為二。由此在所有情形中排除了秩三。但是，正如前幾節的研究所表明的，不連續解確實存在，而這些解因而秩必然為四；故由 1) 得到定理：\emph{「函數方程 (1) 至 (4) 的所有解} \(f(z)\)，\emph{除連續解} \(f(z)=z\) \emph{或} \(\overline z\) \emph{之外，在實數和複數範圍內都是極端不連續的。」}\srcfn{**)}{Lebesgue 在前引文中證明，\(f(z)\) 的實部和虛部都是 \(x\) 與 \(y\) 的不可測函數；如第 4 段開頭的例子 \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\) 所示，由此還不能推出在複數範圍內的極端不連續性。}

\medskip
Erlangen，1915 年 10 月 30 日。

\PaperStart{11}{1918}{具有給定群的方程}\NFolio{11}{221}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 11. 具有給定群的方程}\par
\vspace{0.75em}
作者\par
\vspace{0.75em}
埃米·諾特（哥廷根）\par
\vspace{1.5em}
Math. Ann. 78 (1918)，第 221--229 頁
\end{center}

\vspace{4em}

構造具有給定群的方程這一問題，可以從兩個方向來處理；可簡要稱為「無理的」、即刻畫根的方向，和「有理的」、即刻畫係數的方向。

在「無理的」方向中，即以函數論和算術方式工作的方向中，有 Kronecker 定理：有理數域上的所有 Abel 域都是分圓域；以及關於二次數域的相對 Abel 域的相應定理。這些定理一方面給出所有 Abel 群相對於這些特殊有理性領域的可實現性；另一方面，它們給出方程的\emph{全體}，並同時對由這些方程定義的數域的結構給出更深的洞察。但是每一個單獨的定理都限於一個特殊的有理性領域；每一個新的有理性領域都要求完全重新處理。

「有理的」、代數地工作的方向，則以 \protect\Example{43}Hilbert 的不可約性定理為基礎；按該定理，在係數表示中可以限於參數表示。例如，關於任意有理性領域，存在任意多的具有交錯群的方程，就屬於這裡。當然，在這裡缺少上面所說的關於由方程定義的域的結構的洞察；不過這個「有理」方向的優點在於：群的可實現性是\emph{同時對所有有理性領域}證明的，雖然迄今已知的參數表示一般並不給出方程的全體。\srcfn{*)}{對於\emph{可解}方程，係數的參數表示可以由根的參數表示取代。最近 F. Mertens 對某些 8 次群給出了最一般的根表示：「Gleichungen 8ten Grades mit Quaternionengruppen」, Sitzb. d. Ak. d. Wiss., Wien, 第 IIa 部, 第 125 卷, 第 735 頁。據我從這篇札記中得知，G. Bucht 已經更早給出了三次、四次方程以及具有上述群的八次方程的總能構造的正規形的最一般根表達式：「Über einige algebraische Körper achten Grades」, Arkiv for Math., Astron. och Physik, 第 6 卷, 第 30 號. [校樣時補記。]}

以下是對「有理」方向的一個貢獻：我們給出\emph{充分條件}，使得\emph{存在參數表示，它們在任意有理性領域下給出具有給定群的方程的\emph{全體}}。這些條件是：屬於該群的不變量域，即 \protect\Example{52}\NFolio{11}{222}Lagrange 屬領域，可以由該領域的\emph{獨立}函數有理地表示，也就是說它具有一個「最小基」；換言之，它同構於 $n$ 個不定元的所有有理函數的域。如在 §\,2 中還要說明的，這一點例如對三次和四次方程中出現的所有群都成立。關於這些三次和四次方程的實際構造和更詳細討論，可見 F. Seidelmann 的學位論文\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.}；它的摘錄緊接在本通報之後。

Lagrange 屬領域的最小基問題，正如在論文「Körper und Systeme rationaler Funktionen」（Math. Ann. 76）中已經提到的，是 E. Fischer 在同我的談話中獨立於這裡闡述的聯繫而提出的，並給了本研究以推動。\srcfn{**)}{參見預先通報「Rationale Funktionenkörper」的第 2 部分，Jahresb. d. d. Math. Vereinig., 第 22 卷, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 1.\\[0.75em]
\textbf{參數表示的充分條件。}
\end{center}\nopagebreak[4]

1. 把具有給定群的方程的構造化歸為參數表示的可能性，來自 Hilbert 的不可約性定理；它說如下。設方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\]--其中 $F_i(\lambda_1\cdots\lambda_r)$ 是獨立參數 $\lambda_1\cdots\lambda_r$ 的有理函數，係數在一個數域\srcfn{***)}{也可以用一般的有理性領域代替這個數域。} $\Omega$ 中------關於由 $\lambda_1\cdots\lambda_r$ 的所有以 $\Omega$ 中的數為係數的有理函數組成的域 $\Omega(\lambda_1\cdots\lambda_r)$ 具有群 $\Gamma$；那麼，可以把參數 $\lambda$ \NFolio{11}{223}以任意多種方式代為有理數，使得所得數值方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\] 關於 $\Omega$ 正好具有群 $\Gamma$。這樣的 $g(x)$ 將更精確地記作 $g_\Gamma$。

現在的問題是：是否能\emph{給出}一個\emph{這樣的參數表示} (1)，\emph{使得當 $\lambda_1\cdots\lambda_r$ 遍歷 $\Omega$ 中所有的量時，所得數值方程} (2) \emph{遍歷所有 $g_\Gamma$ 的\emph{全體}}--但排除 $\Omega$ 中那些導致群約減的量。\srcfn{*)}{這裡還應把 $g(x)=0$ 出現重根的情形也計算在內。} 換句話說，非線性方程組：\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\] 應當對於每一個對應於一個 $g_\Gamma$ 的值系 $a_1\cdots a_n$ 都有解，而且解是 $\Omega$ 中的量 $\lambda_1\cdots\lambda_r$。由於方程組 (3) 是非線性的，在要求通過\emph{一個}參數表示得到 $g_\Gamma$ 的\emph{全體}時，從一開始就必須加以限制。因為對於這樣的非線性方程組，總可能出現奇異的、滿足某個代數關係 $H(a_1\cdots a_n)=0$ 的值系 $a_1\cdots a_n$，對於它們\emph{沒有}解存在；\srcfn{**)}{這一點不久將在一篇關於「非線性方程組的擇一性」的論文中一般地加以闡明。} 於是參數表示 (1) 失效，而需要一個補充表示。不過在當前情形下，如將要說明的，$a_1\cdots a_n$ 的這些奇異值可以簡單地刻畫。

2. 為了得到這樣的參數表示，我們進一步要求：當把根看作不定元時，各 $\lambda_i$ \emph{恆等地是屬於該群的自然無理量}。這意思如下。若在 (1) 中，把參數 $\lambda_1\cdots\lambda_r$ 替換為適當選擇的、不定元 $x_1\cdots x_n$ 的以 $\Omega$ 中的數為係數的\emph{有理}函數 $\varphi_1(x)\cdots\varphi_r(x)$，那麼 (1) 應由此變為 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\]--其中 $\sigma_1(x)\ldots\sigma_n(x)$ 是 $x_1\ldots x_n$ 的初等對稱函數--；並且 $h(x)$ 關於由 $\Omega(\lambda_1\ldots\lambda_r)$ 這樣產生的有理性領域 $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ 應具有群 $\Gamma$。由於參數獨立，$\varphi_1(x)\ldots\varphi_r(x)$ 也應是代數無關的函數。

為了使這一要求精確化，必須闡明 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 與群 $\Gamma$ 的聯繫。為此我們先確定最一般的有理性領域 $K$，使得關於它 $h(x)$ 成為 $h_\Gamma$。令 $\mathfrak L_\Gamma$ 表示由 $x_1\ldots x_n$ 的所有允許 $\Gamma$ 的有理數係數的有理函數組成的域------也稱為屬於 $\Gamma$ 的「Lagrange \NFolio{11}{224}屬領域」，或 $\Gamma$ 的不變量域--；令 $\Omega(\mathfrak L_\Gamma)$ 表示通過把 $\mathfrak L_\Gamma$ 添加到 $\Omega$ 而產生的相應的域。於是 $\mathfrak L_\Gamma$ 是由 $x_1\ldots x_n$ 的所有有理數係數的有理函數組成的域 $\mathfrak R(x_1\ldots x_n)$ 的一個因子。這樣，按群的定義，最一般的領域 $K$ 由\emph{任一包含 $\mathfrak L_\Gamma$ 作為因子、並且與 $\mathfrak R(x_1\ldots x_n)$ 的交正好是 $\mathfrak L_\Gamma$ 的域}給出。相應地，對於每個包含 $\Omega$ 的領域 $K$，它與 $\Omega(x_1\ldots x_n)$ 的交由 $\Omega(\mathfrak L_\Gamma)$ 給出。特別地，由於按我們的要求 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 成為一個領域 $K$，$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 與 $\Omega(x_1\ldots x_n)$ 的交由 $\Omega(\mathfrak L_\Gamma)$ 給出；另一方面，由於 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 是 $\Omega(x_1\ldots x_n)$ 的一個因子，$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 就正好等於 $\Omega(\mathfrak L_\Gamma)$。因此這個要求說的是，\emph{Lagrange 屬領域 $\Omega(\mathfrak L_\Gamma)$ 應通過把代數無關的函數 $\varphi_1(x)\ldots\varphi_r(x)$ 添加到 $\Omega$ 而產生}；這時必須有 $r=n$，因為 $\mathfrak L_\Gamma$ 含有 $n$ 個代數無關的初等函數，另一方面，不可能有多於 $n$ 個函數代數無關。我們還將說，$\varphi_1(x)\ldots\varphi_n(x)$ 應構成 $\Omega(\mathfrak L_\Gamma)$ 的一個\emph{最小基}；或者也說，$\mathfrak L_\Gamma$ 具有一個係數在 $\Omega$ 中的最小基。

3. 現在關鍵的是，整個考察可以反過來，並且確實由此導向所求參數表示的充分條件\srcfn{*)}{第 2 中的要求相對於第 1 已經擴大，因此這些條件不必是必要條件。}。於是我們假定，$\varphi_1(x)\ldots\varphi_n(x)$ 是 $\Omega(\mathfrak L_\Gamma)$ 的一個最小基；並且設 $\Omega$ 是包含 $\varphi_1(x)\ldots\varphi_n(x)$ 的係數的最小的域；這時 $\Omega$ 必然是一個代數數域，特別地可以是所有有理數的域 $\mathfrak R$。因為 $\sigma_1(x),\ldots,\sigma_n(x)$ 屬於 $\Omega(\mathfrak L_\Gamma)$，所以存在關於 $x_1\ldots x_n$ 的恆等式------其中 $F_i$ 表示其變元的有理函數--：\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\] 而反過來，$\varphi_1(x)\ldots\varphi_n(x)$，因而還有 $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$，通過關於 $\Omega(\sigma_1(x)\ldots\sigma_n(x))$ 不可約的方程：\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\] 代數地依賴於 $\sigma_1(x)\ldots\sigma_n(x)$，這個方程仍是關於 $x$ 的恆等式。

由 (5)，這個恆等式 (6) 變為 \[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\] 由於 $\varphi_1(x)\ldots\varphi_n(x)$ 的代數無關性，(7) 不僅關於 $x$ 恆等成立，而且關於 $\varphi_i$ 也恆等成立；也就是說，關於獨立的\emph{參數} $\lambda$ 恆等成立：\[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\] \NFolio{11}{225}由恆等式 (8) 可推出，方程 \[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\] \emph{關於} $\Omega(\lambda_1\ldots\lambda_n)$ \emph{具有群} $\Gamma$。因為這個恆等式表明，有理已知的 $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ 是一個屬於 $\Gamma$ 的根的函數；但是不可能還有屬於 $\Gamma$ 的某個子群的函數是有理已知的，這可由代入 $\lambda_i=\varphi_i(x)$ 看出；而在同一代入之下，$\lambda$ 也不同於其所有共軛。此外，如果 $\Omega^*$ 是任一包含 $\Omega$ 的數域，則 $f(x)$ \emph{具有群} $\Gamma$ \emph{，關於} $\Omega^*(\lambda_1\ldots\lambda_n)$；因為按 2.，在代入 $\lambda_i=\varphi_i(x)$ 時，即使添加 $\Omega^*$，群也不會約減。

現在還要證明，在 1. 中修正過的意義下，$f(x)$ 確實遍歷所有 $g_\Gamma$ 的\emph{全體}。為此注意到，由 (5) 可知，$F_i(\lambda)$ 是其變元 $\lambda$ 的代數無關的函數。因此方程組 \[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\] 對於任意值系 $a_1\ldots a_n$ 都有解，除了還要指出的那些奇異值系之外。而對於每個關於 $\Omega^*$ 對應於一個 $g_\Gamma$ 的值系 $a_1\ldots a_n$，相應的 $\lambda_i$，作為屬於群的自然無理量\srcfn{*)}{亦參見下文。}，成為 \emph{$\Omega^*$ 中的量}。因此如果 $\lambda_1\ldots\lambda_n$ 遍歷所有值系，那麼 $g(x)$（在修正的意義下）遍歷所有方程的全體；其中卻包含了那些有 \emph{$\Omega^*$ 中的值}與之對應的 $g_\Gamma$ 的\emph{全體}。反過來，由於按 Hilbert 的不可約性定理，$\Omega^*$ 中的值 $\lambda$ 「一般地」也對應於方程 $g_\Gamma$，所以在 1. 中修正過的意義下，確實\emph{由參數表示} (9) \emph{得到關於 $\Omega^*$ 的所有 $g_\Gamma$ 的全體}。

現在還要確定使參數表示失效的奇異值系。設最小基中的函數分為分子和分母，寫成 \[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\] 把它代入恆等式 (5)，設這些恆等式在不約去因子的情況下變為 \[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{或}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\] 於是所有 $H_k(x)$ 的乘積可被所有分母 \NFolio{11}{226}$\chi_i(x)$ 的乘積整除。對於所有根系 $\alpha_1\ldots\alpha_n$，若 \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\] 並因而沒有分母 $\chi_i(\alpha)$ 消失，則可以在 (11) 中除以 $H_k(\alpha)$，得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\] 這裡因為分母不為零，$\varphi_i(\alpha)$ 取\emph{有限}值；對於方程 $g_\Gamma$，它們成為 $\Omega^*$ 中的量。一旦 $\alpha_1\ldots\alpha_n$ 被確定為使 $a_k=(-1)^k\sigma_k(\alpha)$，(12) 就表示 (10) 的解系。\srcfn{*)}{由此，方程的求解被化歸為由獨立函數組成的系統的求解：\[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\].}

因此，只有那些滿足 \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\] 的係數系 $a_k=(-1)^k\sigma_k(\alpha)$ 才可能成為\emph{奇異的}；對於它們，(11) 不是變為所說的表示，而是變為 $0=0$。於是需要特別研究，在這樣定義的奇異的 $a_1\ldots a_n$ 中，是否也有對應於方程 $g_\Gamma$ 的，以及對於哪些數域有這種情形。\srcfn{**)}{例如，如 F. Seidelmann 在前引文中所證明的，這樣的方程------對應於奇異值系------只在三次和四次方程的\emph{交錯}群中出現，並且只對包含三次單位根域的數域 $\Omega^*$ 出現。每一種情況下都可以給出一個簡單的補充表示。} 總結起來得到

\textbf{定理。} \emph{如果屬於群 $\Gamma$ 的 Lagrange 屬領域具有一個係數在 $\Omega$ 中的最小基，\srcfn{***)}{由\emph{一個}最小基的存在立刻推出任意多最小基的存在；它們可由原來的最小基通過可逆的有理變換得到。} 那麼對於每個包含 $\Omega$ 的數域 $\Omega^*$，相對於 $\Omega^*$ 的具有給定群 $\Gamma$ 的方程的\emph{全體}，可以通過參數表示 (9) 有理地構造出來；至多例外的是那些相對於該參數表示為奇異的方程，它們可以另行給出。參數必須遍歷 $\Omega^*$ 中所有不導致群約減的值。如果最小基的係數領域 $\Omega$ 等於所有有理數的域 $\mathfrak R$，則這種構造對每個數域都是可能的。}

此外，由 Hilbert 的不可約性定理，參數流形在排除 $\Omega^*$ 中那些導致群約減的值之後並不降低。因此還得到：\emph{由最小基的存在可知，相對於 $\Omega^*$ \NFolio{11}{227}的具有群 $\Gamma$ 的方程的流形，等於無 Affekt 方程的流形；流形並不因 Affekt 而降低。}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 2.\\[0.75em]
\textbf{對特殊方程的應用。}
\end{center}\nopagebreak[4]

現在我們證明，對三次和四次方程中出現的所有群，最小基都存在；為此我們首先完全一般地說明，對 $n$ 次方程，問題可以化歸為含 $n-2$ 個不定元的問題。第一個化歸對應於去掉次高項的線性 Tschirnhaus 變換。我們取第一個基函數 $\varphi_1(x)=\sigma_1(x)$，並進一步注意到，$\mathfrak L_\Gamma$ 可以由 $x_1\ldots x_n$ 的所有允許 $\Gamma$ 的\emph{齊次}型有理地導出。設 $p(x_1\ldots x_n)$ 是這樣的一個型；那麼 \[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\] 因為允許 $\Gamma$，也屬於 $\mathfrak L_\Gamma$，並且還有：\[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x)
\] 或者 \[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x)
\] 其中 $p_1(x)$ 屬於 $\mathfrak L_\Gamma$；而且它的維數低於 $p(x)$。繼續這一過程可知，$\mathfrak L_\Gamma$ 中的所有齊次型------從而 $\mathfrak L_\Gamma$ 中的所有有理函數------都能由 $\varphi_1(x)=\sigma_1(x)$ 以及齊次型 \[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\] 有理地表示。但在這些組合 $y_i$ 之間存在線性關係 $\sum y_i=0$；\emph{所以 $q(x)$ 只依賴於 $(n-1)$ 個變元。}

第二個化歸基於這樣一個事實：$q(x)$ 是其變元的\emph{齊次}型。我們取第二個基函數 \[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)};\quad \text{其中 }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i);\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\] 於是 $\varphi_2(x)$ 是 $(n-1)$ 個變元的一次齊次分式函數，這些變元就是滿足 \NFolio{11}{228}$\sum y_i=0$ 的 $y_i$。藉助 $\varphi_2(x)$，所有 $q(x)$ 都能由同樣屬於 $\mathfrak L_\Gamma$ 的函數 \[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\] 有理地表示，其中 $\lambda$ 表示 $q(x)$ 的次數。於是 $r(x)$ 成為零次齊次的，因而只依賴於 $(n-2)$ 個\emph{變元}，即滿足 $\sum y_i=0$ 的比值 $y_1:y_2:\cdots:y_n$。因此 $\mathfrak L_\Gamma$ 可以由 $
\varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
$ 以及 \emph{$\mathfrak L_\Gamma$ 中所有依賴於這 $(n-2)$ 個變元的函數 $r(x)$ 的域}有理地表示，\srcfn{*)}{對於沒有第二項的 $n$ 次方程 \[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0
\] 這個第二化歸對應於在 $a_2\neq0$, $a_3\neq0$ 時總能進行的代換 $y=\frac{x\cdot a_2}{a_3}$ 通過這個代換，$f(x)$ 在差一個因子的意義下變為 \[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\] 也就是說，變為只含有 $n-2$ 個參數的方程：\[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\]} 這就完成了所要求的化歸。

對於三次和四次方程，這特別給出了分別化歸為一個或兩個自變量的函數域。對於這些域，由 Lüroth 和 Castelnuovo 的定理，總存在最小基。\srcfn{**)}{J. Lüroth: 「Beweis eines Satzes über rationale Kurven」, Math. Ann. 9 (1875); G. Castelnuovo: 「Sulla razionalità delle involuzioni piane」, Math. Ann. 44 (1893). 對於超過兩個不定元的域，最小基不一定存在，這由 F. Enriques 通過一個反例說明，Rend. Acc. Linc., 第 21 卷, 1912 年 1 月 21 日.} 在\emph{一個}不定元的情形中，最小基可以由\emph{有理}運算導出，因此特別對於 $\mathfrak L_\Gamma$ 只含有\emph{有理數係數}。對於兩個不定元，按 Castelnuovo，基仍可能具有代數數域 $\Omega$ 中的係數；實際研究（參見 F. Seidelmann, 前引文）表明，在這裡每個 $\mathfrak L_\Gamma$ 也都得到一個有理係數基。幾乎無需計算就能從下列事實看出這一點：對於四元群，可以選擇這樣一個有理係數基，即 \[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\] 其中 \[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\] 並且交錯群轉化為三個基函數 $\varphi_2,\varphi_3,\varphi_4$ \NFolio{11}{229}的循環群，而每個八階群轉化為這幾個函數中某兩個的對稱群，由此產生向三次和二次方程的群的化歸。至於循環群，一個有理係數基已由 Abel 所知，雖然沒有以這種形式表述。\srcfn{*)}{參見 Weber, Algebra（小版），§\,93，公式 (12)。} 因而已經證明：\emph{具有給定群的三次和四次方程的全體------至多例外的是那些相對於參數表示為奇異的方程------可以對任意有理性領域通過參數表示有理地構造；它們的流形等於無 Affekt 方程的流形。}

實際研究表明（參見 F. Seidelmann, 前引文），只有在有理性領域包含三次單位根域時，對於交錯群才需要補充表示；而在所有其他情形下，參數表示直接給出全部方程。

還應指出，所有 \emph{Abel 群}的最小基都是已知的。\srcfn{**)}{E. Fischer: 「Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen」, Gött. Nachr. 1915, 以及 「Zur Theorie der endlichen Abelschen Gruppen」, Math. Ann. 77 (1915).} 不過在這裡，它是係數取自由群的特徵標導出的分圓域的基。因此，在這種情形下，對於構造具有給定群的方程不能得到新的結果。

Göttingen，1916 年 7 月。

\PaperStart{12}{1918}{任意微分表達式的不變量}\Example{10}\NFolio{12}{37}
\setcounter{footnote}{0}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries 12. 任意微分表達式的不變量}\par
\vspace{0.8em}
作者\par
\vspace{0.8em}
\textbf{埃米·諾特}（哥廷根）\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918，第 37--44 頁
\end{center}

\vspace{3em}
\begin{center}
由 F. Klein 在 1918 年 1 月 25 日的會議上提交。
\end{center}

我把一個微分表達式理解為函數 \(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\)，它依賴於 \(n\) 個變量 \(x_1\ldots x_n\) 以及它們的微分 \(dx_1\ldots dx_n\)，並假定它在這兩個各含 \(n\) 個自變量的系統中解析，但不必是實的。現在我取變量的所有解析變換所成的群為基礎；與它相應的是微分的所有線性變換所成的群：\srcnumdisplay{(1)}{x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
} 藉此 \(f(x,dx)\) 應過渡為 \(g(y,dy)\)。所謂 \(f(x,dx)\) 的一個\emph{不變量}，我理解為相對於這個群、並且相對於由此在高階微分 \(d^2x,d\delta x\ldots\) 以及 \(f(x,dx)\) 的導數上誘導出的群而言的不變量；也就是這樣一個（解析）函數 \(J\)：對於\emph{任意的} \(f\)，並藉助 (1)，在變量和所有出現的微分中恆等地有 \[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\] \srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\) 在全文中作為下式的縮寫使用：\[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\] 其中指標表示從 \(1\) 到 \(n\) 的任意數。} 完全同樣地，可以定義一個微分表達式聯合系統的不變量。特別地，如果這樣一個不變量只含一階微分 \(dx,\delta x\)，且只含關於這些微分的導數，而不含關於變量的導數，那麼變量在函數中以及在微分的線性變換中的出現就不予考慮；這些特殊不變量就成為相對於微分 \NFolio{12}{38}\(dx,\delta x\) 的所有具有未定係數的線性變換所成的群的不變量，並稱為該聯合系統的\emph{射影}不變量。

對於二次齊次微分形式，Christoffel（Crelle 70）和 Ricci（Math. Annalen 54）已經建立了這樣一個不變構成的系統，使所有不變量都成為這個聯合系統的射影不變量；從而關於不變量全體以及關於等價性的問題，都化歸為線性不變量理論的問題。這就是我想稱作「約化定理」的東西。完備系統由可數無窮多個型組成；但是對於任意有限階 \(\varrho\) 的不變量，即那些不含關於變量的高於 \(\varrho\) 階導數的不變量，它只由有限多個型組成。

以下我證明\emph{「約化定理」對於任意微分表達式成立}；這裡同樣涉及一個由可數無窮多個不變構成組成的完備系統，但對於每一個有限階只涉及有限多個構成。不過，Christoffel 和 Ricci 是把不變量的生成以及約化定理的證明建立在難以總覽的消去之上，而我則直接通過不變微分和變分過程來生成不變量；後一種過程可以簡單地看成關於其他參數的微分過程。這些不變微分過程的算法，繼 Lagrange（Mécanique analytique，第二部，第四節）之後，由 Riemann（《全集》XXII）和 Lipschitz（Crelle 70, 72）為二次微分形式發展出來，不過他們並未推進到約化定理。證明約化定理的輔助工具由 Riemann 為二次型引入的「正規座標」（《全集》XIII）提供；這些座標把從一點發出的、屬於相應變分問題的極值線變為直線，但它們只對齊次微分表達式--\(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{容易看出 \(\varPhi(\varkappa)=\varkappa^c\)，其中 \(c\) 表示任意實量或復量。}--存在。\NFolio{12}{39}然而，非齊次情形可以化歸到這一情形。

\begin{center}
\textbf{I. 不變量的生成。}
\end{center}

\(f(x,dx)\) 的一個通常不終止的射影不變量序列由極式給出。由於微分變換的線性性，由 \(f(x,dx)=g(y,dy)\) 還可推出 \(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\)；於是按 \(\lambda\) 展開，便得到表徵不變性的關係：\srcnumdisplay{(2)}{\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma.\\
\vdots
\end{gathered}
}

每一個極式，通過應用一個變分過程 \(\bdelta\)，產生一個非終止的一般不變量序列：\srcnumdisplay{(3)}{\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma.\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
} 藉助 (1)，關係 (2) 和 (3) 可以讀出 \(f(x,dx)\) 的導數的變換律；不過下文並不需要這一點。由不變量 (3)，現在可以通過線性組合得到「第 \(\varrho\) 次變分的正規形式」；在 \(\varrho=1\) 時它見於 Lagrange，在 \(\varrho=2\) 時見於 Riemann。它的特徵在於階數為 \((\varrho+1)\) 的混合微分 \(d^\varrho\delta\), \(d^{\varrho-1}\delta^2\ldots\) 被消去。得到：\srcnumdisplay{(4)}{\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho}.\\
\vdots
\end{gathered}
}

由不變量 (4)，通過推廣 Riemann 的一個設法，現在可以得到只含一階微分的不變量；這樣的不變量稱為「基本函數」。確切地說，如果在 \(\varOmega_1\) \NFolio{12}{40}中把微分替換為微商，那麼 \(\varOmega_1=0\)（關於 \(\delta x\) 恆等）就正好給出屬於 $
f\!\left(\frac{dx}{dt}\right)
$ 的變分問題的 Lagrange 方程。現在我加上這樣一個不變條件：方向 \((d+\lambda\delta)\) 滿足這些 Lagrange 方程：\srcnumdisplay{(5)}{\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\text{關於 }\bdelta x\text{ 恆等}),
\end{gathered}
} 由此，通過代入 \(\bdelta=d+\lambda\delta\)，對於\emph{齊次的} \(f(dx)\) 還得到 \srcnumdisplay{(6)}{(d+\lambda\delta)f(dx+\lambda\delta x)=0,
} 但一階齊次的情形除外。在後一種情形中，(6) 必須作為新的條件添加，因為此時方程組 (5) 只表示 \((n-1)\) 個獨立條件。如果在 (5)，相應地在 (5) 和 (6) 中，把 \(\lambda\) 的零次、一次和二次冪的係數置零，就得到三個不變方程組 \(\varphi=0\)、\(\psi=0\)、\(\chi=0\)（關於 \(\bdelta x\) 恆等），藉此 \(d^2x,d\delta x,\delta^2x\) 可用一階微分表示。進一步的不變方程組 \srcnumdisplay{(7)}{\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
} 於是恰好足以把所有高階微分表示為一階微分。\srcfn{1)}{只有線性型 \(\sum A_i\,dx_i\) 需要特殊處理，因為這裡方程組 (5) 不含二階微分。} 因此，函數 (4) 與不變方程組 (7) 結合，導出只含一階微分的基本函數 \([\varOmega_\varrho]\)；而且 \([\varOmega_1]\) 恆等為零。

同樣，從一個基本函數 \(h\) 的微分 \(\delta h(dx,\delta x)\) 出發，可藉助 (7) 再得到一個基本函數，稱為 \(h\) 的「協變導數」 \([h^{(1)}]\)；一般地，令 \([h^{(\sigma)}]\) 表示 \([h^{(\sigma-1)}]\) 的協變導數。這兩個過程於是導出一個雙重無窮的基本函數序列：\srcnumdisplay{(8)}{\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

\NFolio{12}{41}還可看出，把高階微分用一階微分表示的那些方程的左端，與一階微分同步，即經歷同樣的線性變換。因此，如果不把高階微分本身，而把這些左端 \(p,q,r\ldots\) 作為不變量的自變量引入，那麼撇開導數不論，它只依賴於彼此同步的量。上面所指出的函數 (8) 的形成，不過是歸結為引入這些新量；每一個不變量由此過渡為若干不變量之和，而從這個和中取出恰好含有 \(dx,\delta x\)、但不含 \(p,q,r\ldots\) 的那一個。

下面將證明，在齊次性假設 $f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$ 下，\emph{基本函數} (8) \emph{窮盡所尋求的完備系統}。

\begin{center}
\textbf{II. 正規座標、等價性與約化定理。}
\end{center}

我通過積分屬於 \(f\!\left(\frac{dx}{dt}\right)\) 的變分問題而達到正規座標：\srcnumdisplay{(9)}{\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\text{關於 }\delta x\text{ 恆等}),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{作為推論或附加條件}).
\end{gathered}
} 由於假設 \(f(dx)\) 齊次，這個方程組在參數代換 \(t=\varkappa\cdot\tau\) 下變為自身。因此，如果藉助 (9) 把 \(\frac{d^\varrho x_i}{dt^\varrho}\) 表示為一階導數的函數 \(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\)，那麼 \(\varphi_\varrho^{(i)}\) 是 \(\varrho\) 階齊次的：\srcnumdisplay{(10)}{\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
} 如果在積分 (9) 時，規定 \(t=t_0\) 時的初值 $
x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
$ 並置 \srcnumdisplay{(11)}{u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
} 這裡由於 \(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\)，參數 \NFolio{12}{42}\((t-t_0)\) 與「極值線的長度」成比例，那麼按 \((t-t_0)\) 的冪展開，依 (10) 得 \srcnumdisplay{(12)}{x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
} 這個展開可看成變量變換 \(x_i=x_i(u)\)，其中 \(u\) 正是 Riemann 正規座標。於是由 (11) 和 (12)，這些座標把經過 \((x_0)\) 的極值線變成直線。此外，對任意變量變換 \(x=x(y)\)，由 (11) 對應有相應正規座標的一個\emph{線性}變換 \(u=u(v)\)，其係數只依賴於任意給定的值系 \((x)_0\)；因此微分 \(du,\delta u\) 服從與 \(u\) 本身相同的變換。

藉助 (12)，設 \(f(x,dx)\) 過渡為 \(F(u,du)\)，或者按 \(u\) 的冪展開為 \srcnumdisplay{(13)}{F(u,du)=F_0(u,du)+F_1(u,du)+\cdots F_\varrho(u,du)+\cdots
} 其中 \(F_\varrho(u,du)\) 表示關於 \(u\) 的維數為 \(\varrho\) 的齊次型。由於變換 \(u=u(v)\) 的線性性，藉助 \(F(u,du)=G(v,dv)\)，各個齊次組成部分也過渡為相應的部分：\srcnumdisplay{(14)}{F_\varrho(u,du)=G_\varrho(v,dv).
} 因此，如果對 \((x)_0\) 取任意固定的常數值系，則 (13) 和 (14) 表明，\(f(dx)\) 與 \(g(dy)\) 的等價性同相應函數系統 \(F_\varrho(u,du)\) 關於\emph{線性}變換的等價性意義相同。此外，\(F_\varrho(u,du)\)，或相應的 \(F_\varrho(\delta u,du)\)，表示在點 \(x=(x)_0\) 處取的 \(f(dx)\) 的不變量；而且它們構成該點 \(x=(x)_0\) 的基本函數的一個完備系統。因為有 \[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\] 而這個後一導數可以藉助 (12)，以完全同樣的方式，通過在 \(x=(x)_0\) 處取的 \(f(dx)\) 的導數表示出來；正如 \(G(dv)\) 的相應導數可通過 \(g(dy)\) 的導數表示出來一樣。由於 \[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\] \NFolio{12}{43}此外 \(f(dx)=F(du)\) 的每一個在點 \(x=(x)_0\) 處取的不變量，一旦只把高階微分替換為與 \(dx,\delta x\) 同步的 \(p,q,r\ldots\)，也就成為 \(F(\delta u,du)\) 的一個射影不變量。但現在 \((x)_0\) 可以看成一個參數；每一個在點 \(x=(x)_0\) 處的不變量，只要把 \((x)_0\) 重新替換為 \(x\)，便對應於 \(f(dx)\) 的一個不變量。於是，如果 \(F_\varrho(\delta u,du)\) 變成在 \(x=(x)_0\) 處取的不變量 \(\varPsi_\varrho(\delta x,dx)\)------因為當 \(x=(x)_0\) 時，\(du,\delta u\) 過渡為 \(dx,\delta x\)------那麼 \(\varPsi_\varrho\) 本身構成一個完備系統的基本函數。剩下的只是把這個基本函數系統用 \(f(dx)\) 的顯式不變量表達出來，即用函數 (8) 表達出來。其可能性由它們通過微分過程的生成來說明。對於最高階項，這些過程變成簡單的極化過程；再用一個類似於 Clebsch--Gordan 級數展開的變換，並由於被忽略的項而配合歸納，便證明了這個斷言。如果處理的是一個聯合系統的不變量，那麼還必須把其餘微分表達式的協變導數加入基本函數 (8) 中；這一點由把屬於 \(f(dx)\) 的正規座標引入這些表達式可見。

因此，已經被化歸為 (14) 的 \(f(dx)\) 與 \(g(dy)\) 的等價性，也等價於 \(\varPsi_\varrho\) 的等價性，或同樣地等價於函數 (8) 在微分線性變換下的等價性，而不需要任何特殊的可積性條件；這由可化歸為 (14) 得出。由此，\emph{約化定理在所有各部分都得到證明}。特別地，函數序列 \([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) 恆等消失，是 \(f(dx)\) 可化為一個常係數表達式的充要條件。

最後，如果不以所有解析變換的群為基礎，而取其一個子群為基礎，那麼相應的 \(u\) 的線性變換群也過渡為射影群的一個子群；\(f(dx)\) 的不變量再次成為函數 (8) 關於線性變換的不變量，不過現在是關於這個子群的不變量。因此，通過齊次化，\emph{非齊次函數} \(f(dx)\) \NFolio{12}{44}的情形可以化歸為仿射群；這裡的完備系統可由對多一個變量形成的函數 (8) 導出。

由約化定理可以得到二次型的特殊情形，更一般地得到 \(p\) 維型的特殊情形，其原因是這裡函數系統在 \([\varOmega_2]\) 處終止，更一般地在 \([\varOmega_p]\) 及其協變導數處終止，因為所有後續基本函數都成為這些函數的射影不變量。這解釋了 Riemann 曲率形式 \([\varOmega_2]\) 對二次型所具有的突出地位。二次型（相應地，\(p\) 維型）的等價性問題，正好歸結為 \([\varOmega_2]\)（相應地，\([\varOmega_2]\ldots[\varOmega_p]\)）及其協變導數關於線性變換的等價性；而 \([\varOmega_2]\)（相應地，\([\varOmega_2]\ldots[\varOmega_p]\)）的恆等消失，是變換為常係數型的充要條件；對於二次型，這就說出了最著名的結果之一。

更詳細的敘述將很快發表於 Math. Annalen。

\PaperStart{13}{1918}{不變變分問題}\NFolio{13}{235}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 13. 不變變分問題}\par
\vspace{0.6em}
（獻給 F. Klein，慶賀其獲博士學位五十週年。）\par
\vspace{0.6em}
作者\par
\vspace{0.8em}
\textbf{埃米·諾特}（哥廷根）\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918，第 235--257 頁
\end{center}

\vspace{3em}
\begin{center}
由 F. Klein 在 1918 年 7 月 26 日的會議上提交。\srcfn{1)}{手稿的最終稿直到九月底才提交。}
\end{center}

\protect\Example{107}這裡討論的是容許一個連續群（按 Lie 的意義）的變分問題；由此對相應微分方程所產生的結果，在 §\,1 所表述並在以下各節證明的定理中獲得其最一般的形式。對於這些由變分問題產生的微分方程，可以作出比對容許一個群的任意微分方程更精確得多的斷言；後者是 Lie 研究的對象。因此，以下內容建立在形式變分法的方法同 Lie 群論的方法相結合之上。對於特殊的群和變分問題，這種方法組合並不是新的；對於特殊有限群，我提到 \protect\Example{108}Hamel 和 Herglotz；對於特殊無限群，我提到 Lorentz 及其學生（例如 Fokker）、Weyl 和 Klein。\srcfn{2)}{Hamel: Math. Ann. 第 59 卷和 Zeitschrift f. Math. u. Phys. 第 50 卷。Herglotz: Ann. d. Phys. (4) 第 36 卷，特別是 §\,9, 第 511 頁。Fokker, Verslag d. Amsterdamer Akad., 1917 年 1 月 27 日。關於進一步文獻，參見 Klein 的第二篇札記：Göttinger Nachrichten, 1918 年 7 月 19 日。\par 在 Kneser 剛發表的一篇論文（Math. Zeitschrift 第 2 卷）中，問題是用類似方法構造不變量。} 特別地，Klein 的第二篇札記和本文的展開彼此影響；對此我可以參照 \NFolio{13}{236}Klein 札記的結尾說明。

\section*{§\,1. 預備知識和定理的表述}

以下出現的所有函數都假定為解析的，或者至少在所考察的領域中是連續的、可連續微分有限次的，並且是單值的。

眾所周知，所謂「變換群」，是指這樣一個變換系統：對每一個變換，都有一個包含在該系統中的逆變換；並且該系統中任意兩個變換的複合仍屬於該系統。若一個群的各變換包含在一個最一般的變換中，而該變換解析地依賴於 \(\varrho\) 個\emph{本質}參數 \(\eps\)（也就是說，這 \(\varrho\) 個參數不能表示為較少參數的 \(\varrho\) 個函數），則稱該群為\emph{有限連續群} \(\G_\varrho\)。相應地，\emph{無限連續群} \(\G_{\infty\varrho}\) 是指這樣一個群：其最一般的變換依賴於 \(\varrho\) 個本質的任意函數 \(p(x)\) 及其導數，這種依賴是解析的，或者至少是連續的並且可連續微分有限次的。介於兩者之間的，是依賴於無窮多個參數但不依賴任意函數的群。最後，\emph{混合群}是指既依賴任意函數又依賴參數的群。\srcfn{1)}{Lie 在「Grundlagen für die Theorie der unendlichen kontinuierlichen \protect\Example{58}Transformationsgruppen」（Ber. d. K. Sächs. Ges. der Wissensch. 1891）[引作「Grundlagen」]中，把無限連續群定義為這樣一個變換群：其變換由某個偏微分方程組的最一般解給出，只要這些解並不只依賴有限個參數。這給出了上面指出的、不同於有限群的類型之一；反過來說，具有無窮多個參數的極限情形卻不一定必須滿足一個微分方程組。}

設 \(x_1,\ldots,x_n\) 為獨立變量，設 \(u_1(x),\ldots,u_\mu(x)\) 為依賴於它們的函數。如果把 \(x\) 和 \(u\) 置於一個群的變換之下，那麼由於變換假定為可逆，在變換後的量中必須重新正好有 \(n\) 個獨立量，記為 \(y_1,\ldots,y_n\)；依賴於這些量的其餘量記為 \(v_1(y),\ldots,v_\mu(y)\)。在這些變換中也可以出現 \(u\) \NFolio{13}{237}關於 \(x\) 的導數，即 \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\)。\srcfn{1)}{我儘可能省去指標，在求和中也如此；例如 \(\frac{\p^2u}{\p x^2}\) 表示 \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\)，等等。} 如果存在關係 \[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\] 則稱一個函數為該群的\emph{不變量}。特別地，如果存在關係 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\[0.5em]
&\displaystyle\quad
=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{array}
\] \srcfntext{2)}{我簡寫 \(d x,d y\) 以表示 \(d x_1\ldots d x_n,d y_1\ldots d y_n\)。} 則積分 \(I\) 因而是該群的不變量，其中積分是在\emph{任意的}實 \(x\)-區域及相應的 \(y\)-區域\srcfn{3)}{變換中出現的一切自變量 \(x,u,\eps,p(x)\) 都取為實的，而係數可以是復的。但是，由於最終結果是關於 \(x,u\)、參數和任意函數的\emph{恆等式}，只要所有出現的函數都假定為解析，它們也對復值成立。此外，相當一部分結果可以不借助積分而建立，所以即便在證明上，對實數的限制也不是必要的。相反，§\,2 末尾和 §\,5 開頭的考察似乎不能不用積分來進行。} 上進行的。

另一方面，對於一個任意積分 \(I\)，不必假定它是不變的，我形成第一變分 \(\delta I\)，並按變分法規則用分部積分對它進行變換。眾所周知，只要 \(\delta u\) 連同它在邊界上出現的所有導數都在邊界上取零、而在其他地方任意，就得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)&\displaystyle
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\end{array}
\] 其中 \(\psi\) \protect\Example{64}表示 \emph{Lagrange 表達式}，即相應變分問題 \(\delta I=0\) 的 Lagrange 方程左端。這個積分關係對應於一個不含積分的、關於 \(\delta u\) 及其導數的\emph{恆等式}；當把邊界項也寫出來時就得到它。分部積分表明，這些邊界項是\emph{散度}的積分，也就是表達式 \[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\] \NFolio{13}{238}的積分，其中 \(A\) 關於 \(\delta u\) 及其導數是線性的。於是得到 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)&\displaystyle \sum\psi_i\,\delta u_i=\delta f+\Div A.
\end{array}
\] 特別地，如果 \(f\) 只含有 \(u\) 的\emph{一階}導數，那麼在單積分的情形下，恆等式 (3) 與 Heun 所謂的「Lagrange 中心方程」相同：\[
\begin{array}{@{}l@{\quad}l@{}}
(4)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\end{array}
\] 而對於 \(n\) 重積分，(3) 變為 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)&\displaystyle
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_1}}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_n}}\,\delta u_i\right).
\end{array}
\] 對於單積分以及 \(u\) 的 \(\varkappa\) 階導數，(3) 給出為 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f -\\[0.25em]
&\displaystyle
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}+\\[0.25em]
&\displaystyle
+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}+\cdots\\[0.25em]
&\displaystyle
\phantom{{}+{}}\vdots\qquad\vdots\qquad\vdots\\[0.15em]
&\displaystyle
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}
\end{array}
\] 對於 \(n\) 重積分也有相應的恆等式；特別地，\(A\) 含有 \(\delta u\) 直到 \((\varkappa-1)\) 階導數。(4)、(5)、(6) 確實定義 Lagrange 表達式 \(\psi_i\)，這是因為在右端的組合中，\(\delta u\) 的所有較高導數都被消去；同時關係 (2) 被滿足，而分部積分\emph{唯一地}導向這個關係。

以下涉及兩個定理：

I. \emph{如果積分 \(I\) 關於一個 \(\G_\varrho\) 不變，那麼 Lagrange 表達式的 \(\varrho\) 個線性無關組合成為散度；反過來，由此推出 \(I\) 關於一個 \(\G_\varrho\) 的不變性。這個定理在無窮多個參數的極限情形下也成立。}

II. \emph{如果積分 \(I\) 關於一個 \(\G_{\infty\varrho}\) 不變，而其中任意函數出現到 \(\sigma\) 階導數，那麼在 Lagrange 表達式及其直到 \(\sigma\) 階的導數之間存在 \(\varrho\) 個恆等關係；這裡逆命題也成立。}\srcfn{1)}{關於某些平凡例外情形，比較 §\,2 的第二個注。}

\NFolio{13}{239}對於混合群，這兩個定理的斷言都適用；因此既出現依賴關係，也出現與這些依賴關係無關的散度關係。

如果從這些恆等式過渡到相應的變分\emph{問題}，即令 \(\psi=0\)\srcfn{2)}{稍微更一般地，也可以令 \(\psi_i=T_i\)；比較 §\,3 的第一個注。}，那麼定理 I 在一維情形中------此時散度成為全微分------說的是存在 \(\varrho\) 個第一積分，儘管它們之間可以存在非線性依賴\srcfn{3)}{比較 §\,3 的結尾。}；在多維情形中得到最近常被稱為「守恆律」的散度方程；定理 II 說的是，\(\varrho\) 個 Lagrange 方程是其餘方程的結果。

定理 II 的最簡單例子------不帶逆命題------是 Weierstrass 參數表示；這裡在一階齊次性的條件下，眾所周知，如果把獨立變量 \(x\) 代以 \(x\) 的任意函數，而保持 \(u\) 不變 \((y=p(x);\ v_i(y)=u_i(x))\)，則積分是不變的。因此出現\emph{一個}任意函數，但沒有導數；與之相應的是 Lagrange 表達式本身之間的著名線性關係 $
\sum \psi_i\,\frac{d u_i}{d x}=0.
$ 物理學家的「廣義相對論」提供了另一個例子。這裡涉及 \(x\) 的\emph{所有}變換所成的群：\(y_i=p_i(x)\)，而 \(u\)（記作 \(g_{\mu\nu}\) 和 \(q\)）則服從由此對二次微分形式和一次微分形式的係數所誘導的變換；這些變換含有任意函數 \(p(x)\) 的一階導數。與此相應的是 Lagrange 表達式及其一階導數之間已知的 \(n\) 個依賴關係。\srcfn{4)}{例如比較 Klein 的表述。}

\NFolio{13}{240}如果特別地把群專門化：不允許 \(u(x)\) 的導數出現在變換中，並且還使變換後的獨立量只依賴於 \(x\) 而不依賴於 \(u\)，那麼，如 §\,5 將要證明的，\(I\) 的不變性蘊含 \(\sum\psi_i\delta u_i\) 的相對不變性，\srcfn{1)}{即 \(\sum \psi_i\delta u_i\) 在變換下獲得一個因子。} 也蘊含定理 I 中出現的那些散度的相對不變性，只要對參數施以適當的變換。由此還得到，上述第一積分也容許該群。對於定理 II，同樣得到通過任意函數組合起來的依賴關係左端的相對不變性；並由此還得到一個散度恆等為零且容許該群的函數------在物理學家的相對論中，正是這個函數在依賴關係和能量定理之間起中介作用。\srcfn{2)}{比較 Klein 的第二篇札記。} 最後，以群論形式來看，定理 II 給出了 Hilbert 關於「廣義相對性」中真正能量定理失效的一個相關斷言的證明。連同這些補充說明，定理 I 包含了力學等等中已知的所有關於第一積分的定理，而定理 II 可以說是「廣義相對論」在群論上的最大可能推廣。

\section*{§\,2. 散度關係和依賴關係}

設 \(\G\) 為一個連續群，可以是有限的也可以是無限的。總可以安排使恆等變換對應於參數 \(\eps\)（或任意函數 \(p(x)\)）的零值。\srcfn{3)}{例如參見 Lie: 「Grundlagen」, 第 331 頁。若有任意函數參與，則參數的特殊值 \(a^\sigma\) 應由固定函數 \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\) 取代；相應地，值 \(a^\sigma+\eps\) 應由 \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\) 等取代。} 因而最一般的變換具有形式 \[\begin{aligned}
y_i&=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots\\
v_i(y)&=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots
\end{aligned}\] 其中 \(\varDelta x_i,\varDelta u_i\) 表示 \(\eps\) 中（或 \(p(x)\) \NFolio{13}{241}及其導數中）的最低維項；並且將假定它們關於這些量是\emph{線性的}。後面將說明，這並不限制一般性。

現在設積分 \(I\) 關於 \(\G\) 不變，於是關係 (1) 成立。特別地，\(I\) 也關於包含在 \(\G\) 中的無窮小變換不變：\[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i;
\] 對於它，關係 (1) 變為 \srcnumdisplay[3.8em]{(7)}{\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
} 第一個積分應擴展到同 \(x\)-區域對應的 \(x+\varDelta x\)-區域上。但是這種積分也可以藉助於對無窮小 \(\varDelta x\) 有效的變換，化為 \(x\)-區域上的積分：\srcnumdisplay[3.8em]{(8)}{\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
} 因此，如果以變分 \srcnumdisplay[3.8em]{(9)}{\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
} 代替無窮小變換 \(\varDelta u\)，那麼 (7) 與 (8) 變為 \srcnumdisplay[3.8em]{(10)}{0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
}
\par 右端是因變量和自變量同時變分的著名公式。由於關係 (10) 在\emph{任意}區域上積分時都成立，被積函數必須恆等為零。於是 \(I\) 的不變性的 Lie 微分方程轉化為關係 \srcnumdisplay[3.8em]{(11)}{\bd f+\Div(f\cdot\varDelta x)=0.
} 如果在這裡按照 (3) 用 Lagrange 表達式表示 \(\bd f\)，就得到 \srcnumdisplay[3.8em]{(12)}{\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
} 因此，對於每一個\emph{不變}積分 \(I\)，這個關係都表示關於所有出現的變元的一個恆等式；這就是所求的 \NFolio{13}{242}\(I\) 的 Lie 微分方程的形式。\srcfn{1)}{在 \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\) 的平凡情形中，(12) 變成 \(0=0\)；這種情形只有在 \(\varDelta x,\varDelta u\) 也依賴於 \(u\) 的導數時才可能出現。因此，這些無窮小變換必須總是從群中分離出來，而在定理的表述中只計算剩下的參數或任意函數的個數。剩下的無窮小變換是否仍然總是構成一個群，這一點必須暫且不論。}

先\emph{假定} \(\G\) 是一個\emph{有限連續群} \(\G_\varrho\)。由於按假設 \(\varDelta u\) 和 \(\varDelta x\) 關於參數 \(\eps_1,\ldots,\eps_\varrho\) 是線性的，根據 (9)，\(\bd u\) 及其導數也是如此；因此 \(A\) 和 \(B\) 關於 \(\eps\) 是線性的。所以我令 \[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\] 其中 \(\bd u^{(1)},\ldots\) 是 \(x,u,\frac{\p u}{\p x},\cdots\) 的函數。由 (12) \protect\Example{13}得到所求的散度關係：\srcnumdisplay[3.8em]{(13)}{\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
} \emph{於是 Lagrange 表達式的} \(\varrho\) \emph{個線性無關組合成為散度}。線性無關性由如下事實推出：按照 (9)，由 \(\bd u=0,\ \varDelta x=0\) 也將推出 \(\varDelta u=0,\ \varDelta x=0\)，因而推出無窮小變換之間的依賴關係。但按假設，對任何參數值都沒有這樣的依賴；否則，由無窮小變換重新積分得到的 \(\G_\varrho\) 將依賴於少於 \(\varrho\) 個本質參數。另一種可能性 \(\bd u=0,\ \Div(f\varDelta x)=0\) 已被排除。這些結論在無窮多個參數的極限情形中仍然有效。

現在設 \(\G\) 為\emph{一個無限連續群} \(\G_{\infty\varrho}\)。於是 \(\bd u\) 及其導數，因而 \(B\)，又關於任意函數 \(p(x)\) 及其導數是線性的；\srcfn{2)}{假定 \(p\) 獨立於 \(u,\frac{\p u}{\p x},\cdots\) 並不是限制，這一點由逆命題說明。} 即使暫時不利用 (12)，設把 \(\bd u\) 的值代入後得到：\[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\] \NFolio{13}{243}現在，類似於分部積分公式，藉助恆等式 \[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ 散度}
\] 可以把 \(p\) 的導數換成 \(p\) 本身以及關於 \(p\) 及其導數是線性的散度；因此得到：\srcnumdisplay[3.8em]{(14)}{\begin{aligned}
\sum\psi_i\bd u_i
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}+\Div\varGamma
\end{aligned}
} 與 (12) 結合，得到：\srcnumdisplay[3.8em]{(15)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
} 我現在對 (15) 作 \(n\) 重積分，積分遍及某一任意區域；並選擇 \(p(x)\)，使它們連同 \((B-\varGamma)\) 中出現的所有導數都在邊界上消失。由於散度的積分化為邊界積分，(15) 左端的積分對於只需在邊界上連同足夠多導數一起消失、此外任意的 \(p(x)\) 也為零；由此按已知的推理得出，被積函數對於每個 \(p(x)\) 都為零，於是得到 \(\varrho\) 個關係：\srcnumdisplay[3.8em]{(16)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho)
} \emph{這些就是當} \(I\) \emph{關於} \(\G_{\infty\varrho}\) \emph{不變時所求的 Lagrange 表達式及其導數之間的依賴關係}；線性無關性如上證明，因為逆推又引回 (12)；並且可以再次由無窮小變換反推到有限變換，如 §\,4 將更詳細地說明的。因此，對於一個 \(\G_{\infty\varrho}\)，在無窮小變換中總是已經出現 \(\varrho\) 個任意變換。由 (15) 和 (16) 還推出 \(\Div(B-\varGamma)=0\)。

如果按照一個「混合群」的情形取 \(\varDelta x\) 和 \(\varDelta u\) 關於 \(\eps\) 和 \(p(x)\) 線性，那麼通過一次令 \(p(x)\) 為零、一次令 \(\eps\) 為零，就看出散度關係 (13) 和依賴關係 (16) 都存在。

\section*{§\,3. 有限群情形下的逆命題}

\NFolio{13}{244}為了證明逆命題，首先必須把前面的考察本質上反向進行。由 (13) 的有效性，乘以各個 \(\eps\) 並相加，得到 (12) 的有效性；並且藉助恆等式 (3) 得到一個關係 $
\bd f+\Div(A-B)=0.
$ 因此，如果令 \(\varDelta x=\frac{1}{f}\cdot(A-B)\)，就由此到達 (11)；經積分最終得到 (7)，即 \(\varDelta I=0\)，所以 \(I\) 關於由 \(\varDelta x,\varDelta u\) 確定的無窮小變換不變，其中 \(\varDelta u\) 由 (9) 從 \(\varDelta x\) 與 \(\bd u\) 確定，而且 \(\varDelta x\) 和 \(\varDelta u\) 關於參數成為\emph{線性的}。但 \(\varDelta I=0\) 以已知方式蘊含 \(I\) 關於由聯立系統的積分產生的有限變換不變：\srcnumdisplay[3.8em]{(17)}{\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{當 }t=0\text{ 時}\right).
} 這些有限變換含有 \(\varrho\) 個參數 \(a_1\ldots a_\varrho\)，即組合 \(t\eps_1,\ldots,t\eps_\varrho\)。由應有 \(\varrho\) 個且僅有 \(\varrho\) 個線性無關的散度關係 (13) 這一假設進一步推出，只要這些有限變換不含導數 \(\frac{\p u}{\p x}\)，它們總是構成一個群。在相反情形中，至少一個通過 Lie \protect\Example{46}括號過程產生的無窮小變換不是其餘 \(\varrho\) 個的線性組合；而由於 \(I\) 也容許這個變換，就會有多於 \(\varrho\) 個線性無關的散度關係。或者這個無窮小變換具有使 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) 成立的特殊形式。但這時 \(\varDelta x\) 或 \(\varDelta u\) 就會依賴於導數，違反假設。當導數出現在 \(\varDelta x\) 或 \(\varDelta u\) 中時，這種情形是否可能發生，必須暫且不論；那麼還必須把所有使 \(\Div(f\cdot\varDelta x)=0\) 的函數 \(\varDelta x\) 加到上面已確定的 \(\varDelta x\) 上，以便重新得到群性質，但按照約定，由此增加的參數不予計算。\emph{逆命題由此得到證明}。

從這個逆命題還推出，\(\varDelta x\) 和 \(\varDelta u\) 確實可以假定為關於參數是\emph{線性的}。因為如果 \(\varDelta u\) 和 \(\varDelta x\) 是關於 \(\eps\) 的較高次的型，那麼由於 \(\eps\) \NFolio{13}{245}的冪乘積線性無關，會得到完全相應的關係 (13)，只是數量更多；由逆命題，從這些關係推出 \(I\) 關於一個群的不變性，而這個群的無窮小變換\emph{線性地}含有參數。如果這個群應正好含有 \(\varrho\) 個參數，那麼原來由 \(\eps\) 的高次項得到的散度關係之間必須存在線性依賴。

還應注意，在 \(\varDelta x\) 和 \(\varDelta u\) 也含有 \(u\) 的導數的情形中，有限變換可以依賴於 \(u\) 的無窮多個導數；因為在這種情形中，對 (17) 積分時，在確定 $
\frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2}
$ 時會導致 $
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
$ 因此一般說來，\(u\) 的導數個數在每一步都增加。一個例子是：\[
f=\frac12 u'^2;\qquad
\psi=-u'';\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps;
\] \[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\] 由於一個散度的 Lagrange 表達式恆等為零，逆命題最後還表明如下：如果 \(I\) 容許一個 \(\G_\varrho\)，那麼任何只與 \(I\) 相差一個邊界積分，也就是相差一個散度積分的積分，也容許一個具有相同 \(\bd u\) 的 \(\G_\varrho\)，而它的無窮小變換一般會含有 \(u\) 的導數。因此，對應於前面的例子，$
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
$ 容許無窮小變換 \(\varDelta u=x\eps,\ \varDelta x=0\)；而與 \(f\) 對應的無窮小變換中則出現 \(u\) 的導數。

如果過渡到變分\emph{問題}，也就是說令 \(\psi_i=0\)\srcfn{1)}{\(\psi_i=0\)，或者稍更一般地，\(\psi_i=T_i\)，其中 \(T_i\) 是新添入的函數，在物理學中稱為「場方程」。在 \(\psi_i=T_i\) 的情形中，恆等式 (13) 變為方程 \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\)，它們在物理學中仍稱為守恆律。}，那麼 (13) 變為方程：$
\Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0,
$ 它們常被稱為「守恆律」。在一維情形中，由此得到：$
B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const};
$ 這裡，只要 \(\varDelta u\) 和 \(\varDelta x\) 不含高於 \(f\) 中出現的 \(\varkappa\) 階導數的導數，\(B\) 至多含有 \(u\) 的 \((2\varkappa-1)\) 階導數（由 (6)）。由於 \(\psi\) 中一般出現 \(2\varkappa\) \NFolio{13}{246}階導數\srcfn{1)}{只要 \(f\) 關於 \(\varkappa\) 階導數不是線性的。}，因而就有 \(\varrho\) \emph{個第一積分存在}。它們之間可以有非線性依賴，這也由上面的 \(f\) 說明。與線性無關的 \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) 相應的是線性無關的關係：$
u''=\frac{d}{d x}u';\
u''\cdot u'=\frac12\frac{d}{d x}(u')^2;
$ 而在第一積分 \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\) 之間存在一個非線性依賴。這裡涉及的是 \(\varDelta u,\varDelta x\) 不含 \(u\) 的導數的初等情形。\srcfn{2)}{否則，對於每個 \(\lambda\)，還另外有 \(u'^\lambda=\mathrm{const.}\)，對應於 \[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\]}

\section*{§\,4. 無限群情形下的逆命題}

首先要說明，假定 \(\varDelta x\) 與 \(\varDelta u\) 是線性的，這並不構成限制；在這裡，即使不借助逆命題，也可由下述事實推出這一點：\(\G_{\infty\varrho}\) 在形式上依賴於 \(\varrho\) 個、\emph{且僅依賴於} \(\varrho\) 個任意函數。確切地說，在非線性情形下，變換相複合時，最低階項相加，而任意函數的個數就會增加。比如設 \[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)
=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}\\
&\qquad+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots\qquad\left(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\right);
\end{aligned}
\] 並且相應地有 \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\)，於是同 \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\) 複合後，最低階項給出：\[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\] 如果這裡有某個不同於 \(a\) 和 \(b\) 的係數不為零，從而對於 \(\sigma>1\) 實際出現一項：$
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
$ \NFolio{13}{247}那麼它不能寫成一個\emph{單一}函數的微分商，也不能寫成這種微分商的冪乘積；因此任意函數的個數違反假設而增加了。如果所有不同於 \(a\) 與 \(b\) 的係數均為零，那麼依指數 \(\nu_1\ldots\nu_\varrho\) 的取值，第二項或者就是第一項的微分商（例如對 \(\G_{\infty1}\) 總是如此），於是線性事實上出現；或者任意函數的個數在這裡也會增加。--因此，由於 \(p(x)\) 的\emph{線性}，這些無窮小變換滿足一個線性偏微分方程組；又因為群性質成立，它們就按 Lie 的定義（Grundlagen, §\,10）形成一個「無窮小變換的無限群」。

\emph{逆命題}現在按與有限群情形相似的方式得到。依賴關係 (16) 成立時，把它們乘以 \(p^{(\lambda)}(x)\) 並相加，藉助恆等變形 (14) 得到 $
\sum\psi_i\bd u_i=\Div\varGamma;
$ 由此如 §\,3 中一樣得到 \(\varDelta x\) 和 \(\varDelta u\) 的確定，以及 \(I\) 對這些無窮小變換的不變性；這些變換事實上線性地依賴於 \(\varrho\) 個任意函數及其直到 \(\sigma\) 階的導數。當這些無窮小變換不含導數 \(\frac{\p u}{\p x},\cdots\) 時，它們確實形成一個群，這也如 §\,3 中一樣推出：否則通過複合會出現\emph{更多}任意函數，而按假設只應有 \(\varrho\) 個依賴關係 (16)；所以它們形成一個「無窮小變換的無限群」。但這樣的群（Grundlagen, 定理 VII, 第 391 頁）由某個由此定義的、在 Lie 意義下的「有限變換的無限群 \(\G\)」的最一般無窮小變換組成。每個有限變換於是由無窮小變換生成（Grundlagen, §\,7）\srcfn{1)}{由此特別可知，由 \(\G_{\infty\varrho}\) 的無窮小變換 \(\varDelta x,\varDelta u\) 生成的群 \(\G\) 又回到 \(\G_{\infty\varrho}\)。因為 \(\G_{\infty\varrho}\) 不含依賴於任意函數且不同於 \(\varDelta x,\varDelta u\) 的無窮小變換，也不能含有與之無關而依賴於參數的變換；否則它就是混合群。而按上文，有限變換由無窮小變換確定。}，因而通過積分聯立系統：\[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{當 }t=0\text{ 時}\right),
\] 而產生，不過可能有必要把任意的 \(p(x)\) \NFolio{13}{248}還看作依賴於 \(t\)。因此 \(\G\) \emph{實際上依賴於} \(\varrho\) \emph{個任意函數}；特別地，如果取 \(p(x)\) 與 \(t\) 無關已經足夠，那麼這種依賴性對於任意函數 \(q(x)=t\cdot p(x)\) 是解析的。\srcfn{1)}{後一種情形是否也許總會發生，這個問題 Lie 曾以另一種表述提出（Grundlagen, §\,7 和 §\,13 末尾）。} 如果出現導數 \(\frac{\p u}{\p x},\cdots\)，那麼在作同樣的推論之前，可能還需要附加無窮小變換 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\)。

接著 Lie 的一個例子（Grundlagen, §\,7），現在指出一個相當一般的情形，在其中可以達到顯式公式；這些公式同時顯示，任意函數的導數出現到 \(\sigma\) 階為止，因此在這種情形下逆命題是完全的。這裡指的是這樣一些無窮小變換群：與它們相對應的是由 \(x\) 的\emph{所有}變換以及由此「誘導」的 \(u\) 的變換所成的群；也就是說，在這些 \(u\) 的變換中，\(\varDelta u\)，因而 \(u\)，只依賴於 \(\varDelta x\) 中出現的任意函數。還假設 \(\varDelta u\) 中不出現導數 \(\frac{\p u}{\p x},\cdots\)。於是有: \[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\] 因為無窮小變換 \(\varDelta x=p(x)\) 生成每個帶任意 \(g(y)\) 的變換 \(x=y+g(y)\)，所以特別可以把 \(p(x)\) 作為 \(t\) 的函數來確定，使它生成一參數群: \srcnumdisplay[3.8em]{(18)}{x_i=y_i+t\cdot g_i(y),
} 該群在 \(t=0\) 時化為恆等，在 \(t=1\) 時化為所求的 \(x=y+g(y)\)。對 (18) 微分，便得到: \srcnumdisplay[3.8em]{(19)}{\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
} 其中 \(p(x,t)\) 由 \(g(y)\) 通過反解 (18) 來確定；反過來，(18) 由 (19) 以及附加條件 \(x_i=y_i\) 當 \(t=0\) 得到，該條件唯一確定積分。藉助 (18)，\(\varDelta u\) 中的 \(x\) 可以由「積分常數」 \(y\) 和 \(t\) 代替；於是 \(g(y)\) 恰好出現到其 \(\sigma\) 階導數為止，因為在 $
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
$ 中，\(\frac{\p y}{\p x}\) 由 \(\frac{\p x}{\p y}\) \NFolio{13}{249}表示，而一般地，\(\frac{\p^\sigma p}{\p x^\sigma}\) 被它在 $
\frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma}
$ 中的值所代替。為了確定 \(u\)，於是得到方程組 \[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right)
\qquad (u_i=v_i\ \text{當 }t=0\text{ 時})
\] 其中只有 \(t\) 和 \(u\) 是變量，而 \(g(y),\ldots\) 屬於係數領域；所以積分給出 \[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\] 即得到\emph{恰好依賴於任意函數的} \(\sigma\) \emph{個導數}的變換。按 (18)，當 \(g(y)=0\) 時恆等變換包含在其中；群性質則來自下述事實：所述方法給出\emph{每個}變換 \(x=y+g(y)\)，而由此 \(u\) 的誘導變換被唯一確定，所以群 \(\G\) 被窮盡。

從逆命題還順帶得出：假定任意函數只依賴於 \(x\)，而不依賴於 \(u,\frac{\p u}{\p x},\cdots\)，並不構成限制。在後一種情形下，在恆等變形 (14) 中，因而也在 (15) 中，除了 \(p^{(\lambda)}\) 以外，還會出現 \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\)。如果現在依次把 \(p^{(\lambda)}\) 取為關於 \(u,\frac{\p u}{\p x},\cdots\) 的零次、一次、\(\ldots\) 次的，而以 \(x\) 的任意函數為係數，那麼又會產生依賴關係 (16)，只是數目更多；但按上述逆命題，通過同只依賴於 \(x\) 的任意函數合併，它們又可歸結到先前情形。同樣可以證明，同時出現依賴關係和與之無關的散度關係時，對應於混合群。\srcfn{1)}{如 §\,3 中一樣，這裡也由逆命題得出：除 \(I\) 以外，凡同它相差一個關於散度的積分的積分 \(I^*\)，也都容許一個具有相同 \(\bd u\) 的無限群；不過這裡 \(\varDelta x\) 和 \(\varDelta u\) 一般將含有 \(u\) 的導數。Einstein 在廣義相對論中引入了這樣一個積分 \(I^*\)，以便得到能量定理的較簡單表述；我按照 Klein 第二篇札記的記號，給出這個 \(I^*\) 所容許的無窮小變換。積分 \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) 容許 \(w\) 的\emph{所有}變換所成的群以及由此為 \(g_{\mu\nu}\) 誘導出的群；與之相應的是依賴關係（Klein 的 (30)）: \[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}=0.
\] 現在 \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\)，其中 \(\mathfrak{K}^*=\mathfrak{K}+\Div\)，因而 \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\)，這裡 \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) 分別表示 Lagrange 表達式。所給依賴關係因此也是關於 \(\mathfrak{K}_{\mu\nu}^*\) 的依賴關係；乘以 \(p^\tau\) 並相加之後，反向使用乘積微分的變形，得到 \[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0;
\] \[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\] 同 Lie 微分方程 \(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) 比較，給出 \[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right);
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma
\] 作為 \(I^*\) 所容許的無窮小變換。因此這些無窮小變換依賴於 \(g^{\mu\nu}\) 的一階和二階導數，並且含有直到一階導數為止的任意 \(p\)。}

\section*{§\,5. 關係各個組成部分的不變性}

如果把群 \(\G\) \NFolio{13}{250}特殊化為最簡單、通常考慮的情形，即在變換中不允許 \(u\) 的導數，並且使變換後的自變量只依賴於 \(x\) 而不依賴於 \(u\)，那麼就可以推出公式中各個組成部分的不變性。首先，按已知的推理，可得 $
\int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x;
$ 的不變性；因而得到 \(\sum\psi_i\delta u_i\) 的相對不變性\srcfn{1)}{即 \(\sum\psi_i\delta u_i\) 在變換下獲得一個因子；在代數不變量理論中，這一情形一向稱為相對不變性。}，其中 \(\delta\) 表示任意變分。確實，一方面 \[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y,
\] 另一方面，對於在邊界上消失的 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)，由於 \(\delta u,\delta\frac{\p u}{\p x},\cdots\) 的線性齊次變換，與之相應的 \(\delta v,\delta\frac{\p v}{\p y},\cdots\) 也在邊界上消失，於是有 \[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x;
\] \[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y,
\] 於是，對於在邊界上消失的 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)，\[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\] \[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\] 把第三個積分中的 \(y,v,\delta v\) 用 \(x,u,\delta u\) \NFolio{13}{251}表示，並使它等於第一個積分，就得到一個關係 \[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\] 其中 \(\delta u\) 在邊界上消失而除此以外任意。由此照常推出，對任意 \(\delta u\)，被積函數為零；\emph{所以關於} \(\delta u\) \emph{恆有關係}：\[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\] \emph{它表明} \(\sum\psi_i\delta u_i\) \emph{的相對不變性，因而表明} $
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x
$ \emph{的不變性}。\srcfn{1)}{如果 \(y\) 也依賴於 \(u\)，這些推理便失效，因為此時 \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\) 還含有項 \(\sum\frac{\p f}{\p y}\delta y\)，所以散度變形不再導向 Lagrange 表達式。如果允許 \(u\) 的導數，它們同樣失效；這時 \(\delta v\) 成為 \(\delta u,\delta\frac{\p u}{\p x},\cdots\) 的線性組合，因而只有經過進一步的散度變形，才導向一個恆等式 \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\)，於是右邊又不出現 Lagrange 表達式。\par 根據逆命題，是否可以從 \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) 的不變性就推出散度關係的存在，等價於是否可以由此推出 \(I\) 對某個群的不變性；這個群不必導向相同的 \(\varDelta u,\varDelta x\)，但必須導向相同的 \(\bd u\)。在單積分且 \(f\) 中只有一階導數的特殊情形下，對有限群，可以從 Lagrange 表達式的不變性推出第一積分的存在（例如參見 Engel, Gött. Nachr. 1916, 第 270 頁）。}

為了把這一點應用到導出的散度關係和依賴關係上，首先要證明，由 \(\varDelta u,\varDelta x\) 導出的 \(\bd u\) 確實滿足變分 \(\delta u\) 的變換律，只要按照 \(y,v\) 中的相似的無窮小變換群所對應的方式來確定 \(\bd v\) 中的參數（或任意函數）即可。記 \(\frakT_q\) 為把 \(x,u\) 變為 \(y,v\) 的變換；記 \(\frakT_p\) 為 \(x,u\) 中的一個無窮小變換，則 \(y,v\) 中與之相似的變換由 \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\) 給出，其中參數（或任意函數）\(r\) \NFolio{13}{252}由 \(p\) 與 \(q\) 確定。用公式表示就是：\[
\frakT_p:\ \xi=x+\varDelta x(x,p);\qquad u^*=u+\varDelta u(x,u,p);
\] \[
\frakT_q:\ y=A(x,q);\qquad v=B(x,u,q);
\] \[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q);\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\] 由此產生 \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\)，於是 \[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\] 其中藉助 \(\frakT_q\) 的逆，把 \(x\) 看作 \(y\) 的函數，並只保留無窮小項；因此有恆等式：\srcnumdisplay[3.8em]{(20)}{\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
} 如果在其中把 \(\xi=x+\varDelta x\) 代以 \(\xi-\varDelta \xi\)，使 \(\xi\) 又回到 \(x\)，因而 \(\varDelta x\) 消失；那麼按照第一式 (20)，\(\eta\) 也又回到 \(y=\eta-\varDelta\eta\)；如果在這種代換下 \(\varDelta u(p)\) 變為 \(\bd u(p)\)，那麼 \(\varDelta v(r)\) 也變為 \(\bd v(r)\)，而第二式 (20) 給出：\[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\] \[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\] \emph{因此，只要把} \(\bd v\) \emph{看作依賴於參數（或任意函數）} \(r\)\emph{，變分的變換公式就確實得到滿足}。\srcfn{1)}{再次可見，為了使這些結論成立，必須假定 \(y\) 與 \(u\) 無關，等等。作為例子，可以提到 Klein 給出的 \(\delta g^{\mu\nu}\) 和 \(\delta q_\varrho\)：只要 \(p\) 經受一個向量變換，它們就滿足關於變分的變換。}

因此特別得到 \(\sum\psi_i\bd u_i\) 的相對不變性；又因 (12)，由於散度關係在 \(y,v\) 中也成立，也得到 \(\Div B\) 的相對不變性；再由 (14) 和 (13)，得到 \(\Div\varGamma\) 以及同 \(p^{(\lambda)}\) 合併起來的依賴關係左邊的相對不變性，其中在變換後的公式中，任意 \(p(x)\)（或參數）處處要由 \(r\) 代替。由此還得到 \(\Div(B-\varGamma)\) \NFolio{13}{253}的相對不變性，也就是說，得到一個並非恆等消失、但其散度恆等消失的函數系 \(B-\varGamma\) 的散度的相對不變性。

由 \(\Div B\) 的相對不變性，在一維情形和有限群情形下，還可以推出第一積分的不變性。對應於無窮小變換的參數變換，由 (20) 變為線性齊次；並且由於所有變換可逆，\(\eps\) 也線性齊次地依賴於變換後的參數 \(\eps^*\)。當置 \(\psi=0\) 時，這種可逆性當然仍保留，因為 (20) 中不出現 \(u\) 的導數。通過比較 \[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\] 中 \(\eps^*\) 的係數，於是 \(\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)\) 也成為 \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\) 的線性齊次函數。因此由 $
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\ \text{或}\ B^{(\lambda)}(x,u)=\mathrm{const.}
$ 也推出：$
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\ \text{或}\ B^{(\lambda)}(y,v)=\mathrm{const.}
$ \emph{於是對應於一個} \(\G_\varrho\) \emph{的} \(\varrho\) \emph{個第一積分各自容許這個群}，所以進一步積分也得到簡化。最簡單的例子是 \(f\) 與 \(x\) 無關，或與某個 \(u\) 無關；這分別對應於無窮小變換 \(\varDelta x=\eps,\varDelta u=0\)，以及 \(\varDelta x=0,\varDelta u=\eps\)。這時 \(\bd u=-\eps\frac{d u}{d x}\)，相應地為 \(\eps\)；而 \(B\) 由 \(f\) 和 \(\bd u\) 通過微分與有理組合導出，所以它也與 \(x\) 或相應的 \(u\) 無關，並容許相應的群。\srcfn{1)}{在那些已能由 \(\int(\sum\psi_i\delta u_i)d x\) 的不變性推出第一積分存在的情形中，這些第一積分並不容許完整的群 \(\G_\varrho\)。例如，\(\int(u''\delta u)d x\) 容許無窮小變換 \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\)；而第一積分 \(u-u'x=\mathrm{const}\)，對應於 \(\varDelta x=0,\varDelta u=x\eps_3\)，並不容許另外兩個無窮小變換，因為它顯式含有 \(u\) 和 \(x\)。與這個第一積分相對應的是 \(f\) 的含有導數的無窮小變換。因此可見，\(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) 的不變性無論如何比 \(I\) 的不變性所能完成的要少；這一點是對前一條注中提出的問題所應指出的。}

\section*{§\,6. Hilbert 的一個斷言}

由前述內容最後還得到 Hilbert 關於真正能量定理失效同「廣義相對性」之間聯繫的一個斷言的證明（Klein 第一篇札記, Göttinger Nachr. 1917, 答覆, 第一段），並且這是在推廣的群論表述下的證明。

設積分 \(I\) \NFolio{13}{254}容許一個 \(\G_{\infty\varrho}\)，並令 \(\G_\sigma\) 為通過任意函數的特殊化而產生的任意有限群，也就是 \(\G_{\infty\varrho}\) 的子群。則無限群 \(\G_{\infty\varrho}\) 對應於依賴關係 (16)，有限群 \(\G_\sigma\) 對應於散度關係 (13)；反過來，由任意散度關係的成立推出 \(I\) 對某個有限群的不變性，而這個有限群當且僅當 \(\bd u\) 是由 \(\G_\sigma\) 得到的那些的線性組合時才同 \(\G_\sigma\) 相同。因此，對 \(\G_\sigma\) 的不變性不能導出不同於 (13) 的散度關係。但是由於從 (16) 的成立可以推出 \(I\) 對 \(\G_{\infty\varrho}\) 的無窮小變換 \(\varDelta u,\varDelta x\) 在\emph{任意} \(p(x)\) 下的不變性，所以特別已經推出了對由這些變換經特殊化產生的 \(\G_\sigma\) 的無窮小變換的不變性，因而推出了對 \(\G_\sigma\) 的不變性。散度關係 $
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
$ 因此必須是依賴關係 (16) 的後果；後者也可寫作 $
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
$ 其中 \(\chi^{(\lambda)}\) 是 Lagrange 表達式及其導數的線性組合。由於 \(\psi\) 在 (13) 和 (16) 中都是線性進入的，散度關係尤其必須是依賴關係 (16) 的\emph{線性}組合。於是 $
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right);
$ 而 \(B^{(\lambda)}\) 本身就由 \(\chi\)，也就是由 Lagrange 表達式及其導數，再加上其散度恆等消失的函數線性組成；例如 §\,2 末尾出現的 \(B-\varGamma\)，其中 \(\Div(B-\varGamma)=0\)，並且該散度同時具有不變量性質。凡是 \(B^{(\lambda)}\) 可以按上述方式由 Lagrange 表達式及其導數組成的散度關係，我稱為「非真正的」；所有其餘的稱為「真正的」。

反過來，如果散度關係是依賴關係 (16) 的線性組合，因而是「非真正的」，那麼對 \(\G_\sigma\) 的不變性由對 \(\G_{\infty\varrho}\) 的不變性推出；\(\G_\sigma\) 成為 \(\G_{\infty\varrho}\) 的子群。\emph{因此，對應於有限群} \(\G_\sigma\) \emph{的散度關係，當且僅當} \(\G_\sigma\) \emph{是某個無限群的子群、且} \(I\) \emph{對該無限群不變時，才成為非真正的}。

通過群的特殊化，Hilbert 的原始斷言由此得出。所謂「平移群」，是指有限群 \[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\] 因此 \[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\] 如所周知，對平移群的不變性就是說，在 $
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
$ 中，\(x\) \NFolio{13}{255}不在 \(f\) 中顯式出現。相應的 \(n\) 個散度關係 \[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\] 稱為「能量關係」，因為同變分問題相應的「守恆律」 \protect\Example{21}\(\Div B^{(\lambda)}=0\) 對應於「能量定理」，而 \(B^{(\lambda)}\) 對應於「能量分量」。於是得到：\emph{如果} \(I\) \emph{容許平移群，那麼能量關係當且僅當} \(I\) \emph{對一個包含平移群為子群的無限群不變時才成為非真正的}。\srcfn{1)}{經典力學中的能量定理，以及舊「相對論」（其中 \(\sum d x^2\) 變到自身）中的能量定理，都是「真正的」，因為這裡不出現無限群。}

這種無限群的一個例子由 \(x\) 的\emph{所有}變換以及 \(u(x)\) 的這樣的誘導變換所成的群給出，在這些誘導變換中只出現任意函數 \(p(x)\) 的\emph{導數}。平移群通過特殊化 \(p^{(i)}(x)=\eps_i\) 產生；不過必須懸而未決的是，是否由此以及由把 \(I\) 改變一個邊界積分所產生的群，就已經給出了這類群中最一般者。所述類型的誘導變換例如可由下述方式產生：使 \(u\) 服從一個「全微分形式」的係數變換，也就是說，服從形如 $
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
$ 的形式的係數變換；該形式除了 \(d x\) 之外還含有更高微分。更特殊的誘導變換，其中 \(p(x)\) 只以一階導數出現，由通常微分形式 \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\) 的係數變換給出；通常所考慮的正是這些。

所述類型的另一個群------由於出現對數項，它不能是一個係數變換------例如如下: \[
y=x+p(x);\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\] \[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\] \srcfntext{1)}{由這些無窮小變換，按照 §\,4 末尾所述的方法反向求出有限變換。} 這裡依賴關係 (16) 變為 \[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\] 非真正的能量關係變為 \[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\] \NFolio{13}{256}該群的一個最簡單的不變積分是 \[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\] 最一般的 \(I\) 由 Lie 微分方程 (11) \[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\] 的積分確定；當把 \(\varDelta x\) 與 \(\bd u\) 的值代入，並且假定 \(f\) 只依賴於 \(u\) 的一階導數時，它變為 \[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}p''(x)=0
\] （在 \(p(x),p'(x),p''(x)\) 中恆等）。這個方程組已經在兩個函數 \(u(x)\) 的情形下有實際含有導數的解，即 \[
f=(u_1'-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\] 其中 \(\varPhi\) 表示所示自變量的任意函數。

Hilbert 表述他的斷言時說，真正能量定理的失效是「廣義相對論」的一個特徵性標誌。為了使這個斷言按字面成立，就必須把「廣義相對性」這個稱謂理解得比通常更廣，並且也擴展到上述這些依賴於 \(n\) \NFolio{13}{257}個任意函數的群。\srcfn{1)}{這再次確認了 Klein 一個評語的正確性：物理學中通常使用的「相對性」這一稱謂，應當由「相對於一個群的不變性」來取代。（Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. 第 19 卷, 第 287 頁, 1910；重印於 phys. Zeitschrift。）}

\PaperStart{14}{1919}{單變量代數函數的算術理論及其與其他理論和數域理論的關係}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 14. 單變量代數函數的算術理論及其與其他理論和數域理論的關係}\par
\vspace{1em}
埃米·諾特（哥廷根）的報告\par
\vspace{0.5em}
Jahresber. d. D. Math.-Verein. 28 (1919)，第 182--203 頁
\end{center}

下面這篇報告，是出於在代數函數的各個理論之間建立一個聯繫環節的願望而產生的；同時它也可以看作對 Brill--Noether 報告的一個補充，\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D. Math. Verein. 第 \textbf{3} 卷 (1894) [引用為 Brill--Noether]。} 因為在那篇報告中，算術理論基本上沒有被討論。\srcfn{2)}{除了對 Kronecker 關於判別式的研究的一段討論之外。（J. f. M. 第 91 卷。）}

關於各個理論的論述，除 Brill--Noether 外，還應考慮下列百科全書條目及其中所列的文獻：

關於 Riemann 理論：Wirtinger (II B 2), 第 1--19 段；

關於 Weierstrass 理論：Wirtinger (II B 2), 第 23, 32, 33, 34 段；

關於 Brill--Noether 的代數幾何理論：Wirtinger (II B 2), 第 21--31 段；Berzolari (III C 4), 第 23--38 段；

關於 Dedekind--Weber 和 Hensel--Landsberg 的算術理論：Hensel (II C 5), [引用為 Hensel]；\srcfn{3)}{涉及 Dedekind--Weber 的部分出自 A. Ostrowski 之手。}

更一般地，關於代數量的算術理論：Landsberg (I C 5)，以及關於若干變量代數函數的算術理論：Jung (II C 6)。

關於數域理論，參見 Hilbert 的「Zahlbericht」\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D. Math. Verein. 第 \textbf{4} 卷 (1894/95)。} 以及 Dirichlet--Dedekind 的數論講義 [引用為 Dedekind--數論]。\srcfn{5)}{Braunschweig, Vieweg，第 4 版，1894。}

\par\medskip\begin{center}\emph{目錄}\end{center}\par\smallskip
\begin{enumerate}
\item \Historic{14-1}{各種理論的基礎。}
\item \Historic{14-2}{代數數和代數函數之間的平行性（共軛元素、基定理、模概念）。}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{代數數和代數函數的理想理論中的平行性和差異。}
\item \Historic{14-4}{級數展開的算術基礎與理想理論的關係。}
\item \Historic{14-5}{代數函數的算術理論與幾何理論的比較。不同的不變性概念。}
\item \Historic{14-6}{比較的繼續。奇異點。}
\item \Historic{14-7}{剩餘定理與理想理論諸定理之間的比較。}
\item \Historic{14-8}{代數函數和代數數中的超越問題。}
\end{enumerate}

\par\medskip\textbf{\protect\HistoryTarget{14-1}1. 各種理論的基礎}
Riemann 的理論是唯一一個\emph{純粹超越的}理論；它建立在\emph{存在定理}之上（Dirichlet \protect\Example{4}原理，Schwarz--Neumann \protect\Example{92}方法）。在這裡，代數函數的\emph{積分}是第一位的，而代數函數本身是第二位的。Riemann 曲面上的函數由其零點和極點來刻畫，對應於算術理論中的多邊形（相應地，除子）；而 Weierstrass 也談論函數本身以及它們的零點和極點。除存在定理外，主要問題是建立所有具有給定極點的函數，這由第一類和第二類積分來完成；進一步還有一個問題：在極點給定時，還有多少個任意常數進入。後一問題由 Riemann--Roch 定理回答；在算術理論中與之相應的是多邊形類（相應地，除子類）的維數問題，在代數幾何理論中則是完全線性系的維數問題，而此處答案同樣由 Riemann--Roch 定理給出。函數的實際構造，在算術理論中通過基定理完成；在代數幾何理論中通過剩餘定理完成。特別地，第一類被積函數的零點，在算術理論中對應於微分類，在代數幾何理論中對應於特殊群理論（也就是由 \((n-3)\) 次伴隨曲線，即 \(\varphi\)-曲線，截出的點群系）。

正如 Riemann 理論在歷史上先於其他理論，儘管存在定理的嚴格證明只是後來才得到；同樣，後來藉助它的超越工具，人們解決了一些代數問題，而這些問題直到今天還不能由純代數或算術處理來達到。這裡首先要提到 Hurwitz 的奇異對應理論。\srcfn{1)}{A. Hurwitz, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. 第 28 卷。（參見 Brill--Noether, 第 10 節。）}

\NFolio{14}{184}與代數數域理論中超越問題的類比，將在最後一節討論。

對於其餘理論，\emph{代數函數}是第一位的，積分是第二位的。其中，\emph{Weierstrass 理論}建立在冪級數展開和留數定理的代數基礎之上；但隨後它以代數方式進行，即明確給出所有要考察的函數。

Hensel--Landsberg 形式的\emph{算術理論}也使用\emph{級數展開的超越基礎}。但在這個基礎上給各個點賦予除子之後，它便純算術地進行，因此可以看作 Weierstrass 與 Dedekind--Weber 的融合。與後者不同，它同時給出實際構造所有有關基函數的方法。細節上，它比 Dedekind--Weber 有若干簡化，主要是通過引入「分數」除子。最近 Hensel\srcfn{1)}{Mathematische Zeitschrift 第 4 卷；這種奠基也被用作他的報告的基礎。} 給出了級數展開理論的算術基礎（除去收斂性證明中的一個優函數方法），由此該理論幾乎成為純算術的。

Brill--Noether 的\emph{代數幾何理論}只預設一個分支的「相繼點」概念；這個概念被歸結為\emph{普通}點處的級數展開\srcfn{2)}{關於相繼的「奇異」點，參見 Brill--Noether, 第 6 節，特別是第 10 和 11 段。普通的相繼點例如是切線與曲線的交點，或更高階接觸點（分歧點）。}，並對應於 Weierstrass 的元素概念；此後它以代數有理方法繼續，實質上是三元消去理論的方法；它也達到顯式表示。

Dedekind--Weber 的原始的\emph{純算術理論}\srcfn{3)}{J. f. M. 92（引用為 D.--W.）。} 與 Riemann 理論相近，因為它的定理又具有存在證明的性質；它保持了方法上的完全純粹性。\srcfn{4)}{因此，它也比例如 Hensel--Landsberg 的理論更適於同其他理論作比較；後者在下面的比較中只會偶爾出現。--- 不過，Abel 積分及其反演理論，在它預設連續性的範圍內，並沒有在 D.--W. 中處理，也沒有在代數理論的進一步發展中處理（M. Noether, Ann. 37）。} 該理論的算術基礎，其中變量只起不定元的作用，與\emph{代數數}理論平行，如將在第 2 段中更詳細說明。\srcfn{1)}{Hensel 中有 Hensel--Landsberg 理論與數論，尤其與 \(p\)-進數理論的比較。} 這個基礎給出以算術方式引入點概念的方法（比較 \NFolio{14}{185}Hensel 第 10a 段），並因而在不考慮連續性的情況下建立絕對 Riemann 曲面的概念。該理論由此獲得形式性質；例如，微分的概念也以純形式方式引入。在由點概念獲得的基礎上，可以證明它與代數幾何理論的方法和概念有密切親緣關係，因為後者除了元素概念外，也不含超越輔助工具；這將在以下各段中進行。

\par\medskip\textbf{\protect\HistoryTarget{14-2}2. 代數數和代數函數之間的平行性（共軛元素、基定理、模概念）}
一個代數數域被定義為有理數域 \(R\) 上的 \(n\) 次域；一個變量的代數函數域則被定義為一個不定元 \(z\) 的所有係數為任意複數的有理函數所成的域 \(K(z)\) 上的 \(n\) 次域。因此，對於這兩種域，一切完全抽去基域特殊性質的定理共同成立；這些是關於基、範數、跡和判別式的定理。\srcfn{2)}{D.--W., §\,1 和 2；Hensel 第 4 段（帶注 5）。} 所有這些概念由 Dedekind--Weber 在不使用共軛元素的情況下引入。然而應當注意，\emph{共軛域的概念可以完全形式地定義}，正如 Steinitz 繼 Kronecker 之後所說明的那樣。\srcfn{3)}{Steinitz, Algebraische Theorie der Körper. (J. f. M. 137, §\,6 和 8。)} 也就是說，若 \(K\) 是任意域，\(\varphi(x)\) 是 \(x\) 的一個在 \(K\) 上不可約的多項式，則模 \(\varphi(x)\) 的剩餘類系統形成一個域。如果給 \(x\) 的剩餘類配以一個元素 \(j\)，那麼在同構對應下，由多項式 \(f(x)\) 所代表的剩餘類對應於元素 \(f(j)\)。由於所有能被 \(\varphi(x)\) 整除的多項式都代表零剩餘類，\(\varphi(j)\) 就對應於零類；元素 \(j\) 因而可以符號地看作 \(\varphi(x)=0\) 的一個零點，並生成代數域 \(K(j)\)。重複這個過程得到 \(n\) 個共軛域 \(K(j), K(j'),\ldots,K(j^{(n-1)})\)。因此，特別地在代數函數中也可以談論\emph{共軛元素}，\emph{而不離開純算術理論}。

兩個基域 \(R\) 和 \(K(z)\) \NFolio{14}{186}共有這樣一個性質：在其中，所有\emph{整}量的系統是有定義的，分別為有理整數和一個不定元的整有理函數。這些整量具有如下特徵性質：任意兩個 \(a\) 和 \(b\) 都有一個\emph{最大公因子} \(d\)，它可表示為 \(ma+nb\) 的形式，其中 \(d,m,n\) 也都是 \(R\)（相應地 \(K(z)\)）中的整量；並且 \(d\) 正是可由這種形式表示的絕對值最小的數，相應地是次數最低的多項式。這一性質使有理整數（相應地，一個不定元的\emph{整}有理函數）\emph{可唯一分解為素因子}；關於代數域即擴域中整量的諸定理，就只以這一性質為基礎。證明最大公因子存在的論證，也給出代數域的一個\emph{基本系統}，即一個\emph{整量的基}的存在性。因為如果只考慮由\emph{整}量組成的域的基，則其判別式成為一個有理整數，相應地成為一個不定元的整有理函數。每一個對應於絕對值最小的數（相應地，次數最低的函數）的基，都形成一個基本系統。

對基問題的更精確認識，在更一般的域中也是如此，是由\emph{模概念}的引入給出的。這個概念應當這樣表述，使它包括文獻中依元素性質不同而出現的各種定義。\emph{相對於一個基礎整環 \(\mathfrak J\) 而言的模}，是指一個\emph{元素系統}，其中\emph{任意兩個元素的差仍屬於該系統，並且一個元素與 \(\mathfrak J\) 的任意量的乘積也仍屬於該系統}。（若 \(\mathfrak J\) 由有理整數構成，則第二個要求是第一個要求的結果。）\srcfn{1)}{模概念歸功於 Dedekind，他首先在數論第二版中引入數模（\(\mathfrak J=\) 為有理整數）；整係數線性型的模也隱含地包含在那裡。在 Dedekind--Weber 中出現「函數模」，其元素由代數函數構成，而 \(\mathfrak J\) 由一個不定元的所有整有理函數構成。--- \(n\) 個不定元中的齊次型的模，更一般地說多項式的模，首先出現在 Hilbert（Annalen 36）中；\(\mathfrak J\) 由所有多項式構成，並且由於元素本身也是多項式，這個模落入我們的理想定義之下。Kronecker 的多項式「模系統」從基出發，而不是從抽象定義出發。}

凡是具有有限個元素的基、並且每個元素都能用 \(\mathfrak J\) 中的係數通過該基線性表示的模，稱為\emph{有限的}（有限項的）；特別地，每一個一項模於是具有形式 \(c\cdot\alpha\)，其中 \(\alpha\) 表示基元素，而 \(c\) 遍歷 \(\mathfrak J\) 中的所有量。\emph{若一個模的元素本身屬於 \(\mathfrak J\)，則稱它為 \(\mathfrak J\) 中的一個理想；}由此得到有限理想的概念，特別是一項理想（主理想）的概念。

\NFolio{14}{187}現在，關於整量和理想的所有基定理都建立在下列定理之上：

\emph{若 \(M\) 是相對於 \(\mathfrak J\) 的一個模，其元素由 \(n\) 個不定元中、係數在 \(\mathfrak J\) 中的線性型組成，並且 \(\mathfrak J\) 中的每個理想都是有限的，則 \(M\) 也是有限模。若特別地，\(\mathfrak J\) 中每個理想都是主理想，則 \(M\) 具有由線性無關的型組成的一個基。}\srcfn{1)}{該定理在文獻中針對不同的係數領域 \(\mathfrak J\) 分別出現。關於有理整數，可比較例如 Hilbert, Zahlbericht §\,3 和 4；關於若干不定元中的多項式：Hilbert, Über die vollen Invariantensysteme: §\,2 末尾（Math. Ann. 42）。}

實際上，如果 \(M\) 的元素由 \(l(x)=a_1x_1+\cdots+a_nx_n\) 給出，那麼係數 \(a_n\) 的全體遍歷 \(\mathfrak J\) 中的一個理想；按假設，它具有形式 \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\)。屬於 \(M\) 的線性型 $
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x)
$ 因此只依賴於 \((n-1)\) 個不定元；經過有限次重複，斷言隨之得出。若每一次都有 \(\varrho=1\)，那麼該基由分別含 \(n,\ n-1\ldots1\) 個不定元的 \(n\) 個型組成，這給出非零型的線性無關性。

關於基本系統的定理，在各種情況下由此如下得出：

如果代數域由把整代數元素 \(\delta\) 添加到基域而得到，並且 \(\mathfrak J\) 表示基域中所有整量的全體，那麼擴域中的每個整量都容許表示（例如參見 Zahlbericht §\,3）：\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\] 其中 \(a_i\) 是 \(\mathfrak J\) 中的量，而 \(\Delta(\delta)\) 表示 \(\delta\) 的判別式。因此，通過代換 $
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
$，所有整量的模變換為一個由線性型組成的模；於是在 \(\mathfrak J\) 中每個理想都是有限理想的所有情形中，得到基本系統的存在性。同一論證更一般地說明，擴域的整量領域中的每個理想都是有限理想。現在特別地，對於有理整數以及對於一個不定元的整有理函數，每個理想都是主理想；由此得到：在代數數域和一個不定元的代數函數域中，當 \(n\) 表示次數時，基本系統\emph{恰由 \(n\) \NFolio{14}{188}個量}組成。並且由於在這些域中，每個理想按上面所述都是有限理想，於是同時得到相對域的基本系統；一般來說，它將由比相對次數所指示的更多的量組成。\srcfn{1)}{按照 Steinitz 對線性型模的研究，其中 \(\mathfrak J\) 由一個（有限）代數數域的整數構成，當 \(\nu\) 表示相對次數時，\(\nu+1\) 個基元素已經足夠（Math. Ann. 71, §\,4）。} 此外，如果 \(\mathfrak J\) 表示若干不定元的所有多項式的領域，那麼 \(\mathfrak J\) 中每個理想也是有限理想；\srcfn{2)}{由 Hilbert 的模基定理（Math. Ann. 36）。這裡為了一致性而稱為理想的多項式模，通常被稱作「型模」或簡單稱作「模」。Hilbert 關於這種模 \(N\) 是有限模的定理，也可歸結為關於線性型的定理。事實上，設 \(f\) 是包含在 \(N\) 中的、\(\varrho+1\) 個不定元 \(\xi_1\ldots\xi_\varrho,\eta\) 的一個 \(n\) 次多項式，並且含有項 \(\eta^n\)（這總可通過線性變換達到）；那麼 \(N\) 中的所有多項式都模 \(f\) 同餘於可表示為如下形式的多項式：\(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\)；於是通過令 \(\eta^{n-i}=x_i\)，它們形成一個由線性型組成的模，而對於這個模，\(\varrho\) 個不定元的領域中的每個理想可以假定為有限的，因為對於\emph{一個}不定元情形如此。} 因而，對於若干不定元的代數函數域也得到基本系統的存在性，它又將由比次數所指示的更多的量組成。

\par\medskip\textbf{\protect\HistoryTarget{14-3}3. 代數數和代數函數的理想理論中的平行性和差異}
理想理論基本定理的證明，即每個理想都可以唯一地表示為素理想冪的乘積，可以對代數數和代數函數共同進行；它只基於這樣一個性質：對於有理整數和一個不定元的函數，每個理想都是主理想。\srcfn{3)}{比較 Hurwitz: Über die Theorie der Ideale (Gött. Nachr. 1894) 引言中的一個說明。在 Weber 的代數學教科書中，證明按照 Kronecker 的方法，通過引入泛函，對兩個域平行地進行。[Kronecker 理論和理想理論之間的聯繫由「擴展的 Gauss 定理」來中介；Hurwitz, 前引文]} 證明的要點在於表明：由一個理想 \(\frc\) 被一個理想 \(\fra\) 整除（也就是說，\(\frc\) 的每個元素都包含在 \(\fra\) 中），可推出乘積表示 \(\frc=\fra\cdot\frb\)。\srcfn{4)}{Dedekind（數論）特別強調了這一點；補篇 XI，定理 VII，§\,177；比較第 554 頁的注。該定理利用的是所涉對象為\emph{代數}域這一事實；對於多項式的理想（模）它不再成立，那裡最小公倍式取代乘積。} 在 Hurwitz 那裡，這個證明依賴於「擴展的 Gauss 定理」，該定理說：如果一個整量 \(\omega\) \NFolio{14}{189}整除兩個多項式 \(\varphi\) 與 \(\psi\) 的乘積的每個係數，那麼它也整除 \(\varphi\) 和 \(\psi\) 的所有係數的乘積；在 Dedekind 那裡，它依賴於一個與該定理等價的模定理。\srcfn{1)}{數論，補篇 XI；定理 VI，§\,173。Dedekind 指出了這兩個定理的等價性（Über die Begründung der Idealtheorie, Göttinger Nachr. 1895）。}

進一步，可以共同定義補模的概念（Hensel 第 12 段），以及由此得到的分歧理想（基本理想，共軛差積）\(\mathfrak z\)（它的範數成為域判別式 \(D\)）；並且如下基本定理成立：\emph{分歧理想是所有主理想 \(F'(\delta)\) 的最大公因子}；這裡 \(\delta\) 遍歷該域的所有整量，而 \(F(\delta)=0\) 每次表示相應的不可約方程。由此得到：\emph{域判別式包含所有且僅包含那些能被一個素理想的平方整除的有理素數（相應地，\(z\) 的線性因子）}。對於 \(F'(\delta)\) 本身得到表示：\(F'(\delta)=\frf\cdot\mathfrak z\) 並取範數得 \(\Delta(\delta)=R^2\cdot D\) 這裡 \(\frf\) 表示由 \(\delta\) 導出的環（階，整環）的導子，也就是說，\(\frf\) 由所有這樣的（整）量組成：它們與任意整量相乘之後，都能被模 \([1,\delta,\ldots\delta^{n-1}]\) 整除。\(R^2=\operatorname{Norm}\frf\) 表示把基 \(1,\delta\ldots\delta^{n-1}\) 變到一個整量基的代換行列式的平方。\srcfn{2)}{Dedekind, Über die Diskriminante endlicher Körper (Abhandl. der Gött. Ges. d. Wissensch. 第 29 卷, 1882)。那裡為代數數給出的定義可以直接轉移到代數函數；證明也幾乎可以完全轉移。D.--W. 中的證明順序不同：見下文。關於所引定理，也比較 Zahlbericht, §\,31 和 32。（\(F'(\delta)\) 在那裡被稱為整數 \(\delta\) 的「共軛差積」。）}

進一步發展中的\emph{差異}由基域的特殊性質所決定。因此，在代數數的情形下，\emph{基域的元素同時也是指數}這一事實導致：分歧理想可以被恰以 \(e\) 次冪整除 \(p\) 的素理想 \(\frp\) 的高於 \((e-1)\) 次的冪整除（也就是當 \(e\) 被 \(p\) \NFolio{14}{190}整除時）；這又導致慣性域和分歧域的進一步概念，\srcfn{3)}{比較 Zahlbericht, §\,39--45。} 而這些在代數函數理論中沒有類似物。最重要的是，由於基域中\emph{存在無窮多個常數}，對於代數函數而言，理想類數的有限性消失了，與確定類數相關的一切問題也隨之消失。不過，在某種意義上，所有（超越的）素形式的領域\srcfn{1)}{Klein, Zur Theorie der Abelschen Funktionen (Ann. 36, 1890)。} 可以看作類域的一個超越類似物；因為在這裡每個點由一個單獨的型，即一個主理想，生成。

另一方面，基域 \(K(z)\) 中\emph{存在無窮多個常數}這一事實，對於代數函數導致了代數數中沒有類似物的定理和問題。首先，由此在證明安排上得到某種簡化；例如在 D.--W. 所給出的理想唯一分解為素理想的證明中，可以避免「擴展的 Gauss 定理」或與之等價的定理，而使用這樣一個事實：每個線性型 \((z-c)\) 有無窮多個剩餘類，即所有常數（而模一個素數的剩餘類數是有限的）。\srcfn{2)}{D.--W. §\,9。比較第 212 和 213 頁的注。}

進一步的事實是，任何以 \(z\) 的整有理函數為係數的多項式，模 \((z-c)\) 都分解成線性因子（對於整係數多項式模 \(p\)，這並不成立）；這一事實導致真正新的結果；即使不取所有常數而只取所有代數數，它也仍然成立。\srcfn{3)}{D.--W. 在引言中指出，在這種情況下整個理論仍保持完整。} 由此可得，\emph{每個素理想都是一次理想}；\srcfn{4)}{D.--W., §\,9, 第 7 段。} 進一步，\emph{域判別式 \(D\) 成為所有判別式 \(\Delta(\delta)\) 的交}，其中 \(\delta\) 遍歷所有整量；\srcfn{5)}{D.--W., 第 224 頁。} 這兩點都與代數數相反。隨後又由此得出，分歧理想是所有主理想 \(F'(\delta)\) 的交。

進一步的差異還由如下事實決定：對於代數數，\emph{有理數}域 \(R\) 這個基域是\emph{絕對特別的}東西，即包含在該域中的\emph{素域}（也就是說，由單位導出的域）；而\emph{基域 \(K(z)\)} 則是\emph{相對的}東西。任意非常數函數 \(\xi\) 都可以選作獨立\emph{變量}；於是該域成為 \(K(\xi)\) 上的代數域。每個素理想 \(\frp\) 都是一次理想、因而每個函數模 \(\frp\) 都同餘於一個常數這一定理，與可把任意函數取作獨立變量的可能性結合起來，導致超出代數數的最重要概念，即純算術形式的\emph{點概念}。（參見 Hensel 10a。）\emph{每個點在這裡由一個與函數域同構的常數域來代表。}\srcfn{1)}{眾所周知，若兩個域可以一一對應，並且和、差、積、商也相互對應，則稱它們「同構」。} 這樣定義的點的全體形成「絕對 Riemann 曲面」。這個點定義只依賴於域，而不依賴於一個特殊變量。然而存在性證明是通過把某個函數選定為獨立變量 \(z\) 來進行的；一個點 \(P\) 由一個素理想 \(\frp\) \NFolio{14}{191}生成，方法是給每個函數配以它模 \(\frp\) 的常數剩餘；因此特別地，能被 \(\frp\) 整除的函數在 \(P\) 處為零，反之亦然。當 \(\frp\) 遍歷 \(z\) 中的所有素理想時，由此得到使 \(z\) 為有限的所有點；其餘點通過引入獨立變量 \(\zeta=\frac{1}{z}\) 而出現，並對應於整除主理想 \(\zeta\) 的素理想。自然地，附屬於點概念的概念也不能在代數數中有類似物；例如多邊形、多邊形類、多邊形類的維數等概念。

還應注意，獨立變量的自由選擇導致對分解 \(F'(\vartheta)=\frf\cdot\mathfrak z\) 的另一種解釋。也就是說，如果把 \(\vartheta\) 看作獨立變量，那麼相應地得到 \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\) 因為由 \(\vartheta\) 導出的環是相對於 \(z\) 和 \(\vartheta\) 對稱定義的；於是 \(\frf\) 成為兩個主理想 \(\frac{\p F}{\p z}\) 和 \(\frac{\p F}{\p\vartheta}\) 的最大公因子；\emph{導子 \(\frf\) 同時成為相對於 \(\vartheta,z\) 的「雙重點理想」。}\srcfn{2)}{D.--W. 第 263 頁。}

\par\medskip\textbf{\protect\HistoryTarget{14-4}4. 級數展開的算術基礎與理想理論的關係} 在 Hensel--Landsberg 中，級數展開的超越輔助工具以及從函數論借來的點概念取代理想理論的位置。Hensel 最近為代數數和代數函數的級數展開給出的算術基礎\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (Math. Zeitschr. 第 2 卷, 1918) 和 Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (Math. Zeitschr. 第 4 卷, 1919)。更詳細的說明參見 Hensel 第 44 段及以下。} 因此可以看作理想理論的等價物。事實上，這個算術基礎等於對每個素理想轉到這樣一個（超越）擴域中，在其中這個素理想成為主理想，從而通常的分解定理成立；並且只需對整除一個素數 \(p\)（相應地，一個線性函數 \NFolio{14}{192}\(z-a\)）的所有素理想實施這個考察。

首先引入一個超越擴域，它由按 \(z-a\) 的整數冪、相應地按 \(p\)（\(p\)-進數）的整數冪的所有級數展開組成，並且每次至多有有限多個負冪。在這個域中，定義代數數域或函數域的不可約方程分解為 \(\varrho\) 個不可約因子的乘積，對應於 \(p\)，相應地 \(z-a\)，分解為 \(\varrho\) 個「準素」理想 \(\mathfrak q_1,\ldots\mathfrak q_\varrho\) 的乘積。每個準素理想進一步表示為一個素理想的冪，\(\mathfrak q_i=\frp_i^{\,l_i}\) 這在 Hensel 那裡對應於引入另一個相對於超越擴域為代數的域。並且在代數函數的情形中，這個域可以由一個純方程定義；在代數數的情形中，更一般地，由一個代數可解方程定義。代數函數中的簡化來自這樣一個事實：這裡沒有慣性域和分歧域（比較第 3 段）。

在這些研究中出現的、關於一個素元素 \(\pi\) 的「終止級數」\srcfn{1)}{Neue Begründung \(\ldots\), 公式 (11)。}（而且它還不需要超越的收斂證明） \[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\] 其中 \(c_0\ldots c_{\sigma-1}\) 是常數，\(v_\sigma\) 表示該域的一個整元素，在 D.--W. 中以完全對應的形式出現。\srcfn{2)}{D.--W., 第 231 頁和 §\,15。} 在那裡，它從理想理論導出，並構成定義一個函數在一點處零化階數（相應地變為無窮的階數）的基礎。

\par\medskip\textbf{\protect\HistoryTarget{14-5}5. 代數函數的算術理論與幾何理論的比較。不同的不變性概念} 凡是\emph{僅由該域所刻畫}的概念，都是「不變的」。在算術理論中，這種不變性一般已經由定義本身給出；定義是相對於域的\emph{所有}元素而說的，並不是相對於某個基或某個被突出出來的變量而說的。上面給出的點概念就是一個例子。相反，其餘理論則從某個特殊變量或基出發，然後再證明該概念不依賴於這種特殊選擇；這裡的不變性變成了\emph{對於雙有理變換的不變性}。

也就是說，設該域一方面由把代數元素 \(s\) 添加到 \(K(z)\) 而得到，另一方面由把 \(\sigma\) 添加到 \(K(\zeta)\) 而得到，其中 \(f(z,s)=0\)，相應地 \(F(\zeta,\sigma)=0\)，分別表示 \NFolio{14}{193}\(s\) 和 \(\sigma\) 的不可約方程；或者更一般地，由把有限多個元素添加到 \(K(\eta)\) 而得到，並具有相應的不可約方程 \(g(\eta,\tau_1)=0; g_2(\eta\tau_1\tau_2)=0\ldots\) 那麼，按定義，所有元素都既可以由 \(z\) 和 \(s\) 有理地表示，也可以由 \(\zeta\) 和 \(\sigma\) 有理地表示，還可以由 \(\eta,\tau_1,\tau_2\ldots\) 有理地表示。特別地，\(z\) 和 \(s\) 因而可由 \(\zeta\) 和 \(\sigma\) 有理地表示，反過來也一樣；同樣，\(z\) 和 \(s\) 可由 \(\eta,\tau_1,\tau_2\ldots\) 有理地表示，反過來也一樣。平面曲線 \(f(z,s)=0\) 因此通過「雙有理變換」變為平面曲線 \(F(\zeta,\sigma)=0\)，或者也變為變量 \(\eta,\tau_1,\tau_2\ldots\) 的空間中由 \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\) 所定義的曲線。不變性於是表現為：為一條特殊曲線所作出的定義，對於由它經雙有理變換得到的所有曲線（在任意多維空間中）都保持有效；也就是對於 Riemann 意義下同一個「類」的所有曲線都保持有效。這裡，「點」被定義為一個相互關聯的值系 \(z=a,s=b\)，因而 \(f(a,b)=0\)；在雙有理變換下，這個點一般又變為 \(F(\zeta,\sigma)=0\) 的\emph{一個}相互關聯的值系 \(\alpha,\beta\)，但在特殊情形中，當 \(a,b\) 是一個「奇異」點時，它可以對應於 \(F(\zeta,\sigma)=0\) 上的若干「點」；並且總可以指出一些曲線，使得 \(f(z,s)=0\) 的一個「奇異」點對應於有限多個簡單點，這些簡單點可以彼此分離，也可以相鄰（奇點消解）。\srcfn{1)}{\hypertarget{de-noeth-p14-repeat-note}{}比較例如 Brill--Noether，第 6 節。關於「奇異」點的更精確信息見下一節。} 同樣，一個點群又變為一個點群；而且，一旦把一個奇異點按適當變換下與之對應的簡單點個數來計數，它的點數就是不變的。由於每條曲線都可以雙有理地變換成只具有「普通重」點的曲線，\hyperlink{de-noeth-p14-repeat-note}{\textsuperscript{1)}}幾何理論便只對這種特殊曲線發展其概念，然後再證明這些概念對於任何雙有理變換都是不變的，即使這種變換會導致最一般的奇異點。

特別地，作為該「類」的一條特出曲線，除超橢圓情形外，可以引入 \((p-1)\) 維空間中的所謂「\(\varphi\) 的正規曲線」，它沒有奇異點；這裡各 \(\varphi\) 是齊次化後的 \(f(z,s)=0\) 的 \(p\) 條「\((n-3)\) 次伴隨曲線」。把 \(f(z,s)=0\) 雙有理變換為 \(F(\zeta,\sigma)=0\)，對應於 \NFolio{14}{194}\(\varphi\) 的一個線性變換，所以這裡涉及的是射影意義下的不變性。把域的一切函數表示為 \(\varphi\) 的有理函數，在幾何理論中稱為「不變表示」。\srcfn{1)}{比較例如 Brill--Noether，第 8 節。對於若干變量的代數函數，尚未處理不變性是否可歸結為對於線性變換的不變性這一問題。}

因此，\(\varphi\) 的\emph{線性系}，或者由它們所截出的「特殊群」的線性系，在每一個雙有理變換下都變為自身，因而僅由該域所刻畫。它對應於算術理論中的微分類；在那裡，不變性又直接顯現在定義中，而定義是由相對於域的\emph{每一個}函數作為獨立變量的性質給出的。

\par\medskip\textbf{\protect\HistoryTarget{14-6}6. 比較的繼續。奇異點} 由於點概念的理解不同，曲線的「奇異點」在代數幾何理論中造成特殊困難，卻在算術理論的奠基中根本不出現；因而「伴隨函數」也不像在幾何理論中那樣是構造算術理論所必需的，而是屬於理論中特殊的較高部分。另一方面，在幾何理論的奠基中，分歧點並不出現；事實上，在 Aronhold 正規形中表示積分時（Hensel 第 27 段，公式 80），它們也消失了。

第 5 節給出的奇異點定義可以表述如下：\(f(z,s)=0\)（相應地，高維空間中的一條曲線）在 \(z=a,s=b\)（相應地 \(z=a; s_i=b_i\)）處\emph{有一個奇異點，如果這個值系由絕對 Riemann 曲面的多於一個點}（算術意義下的點）\emph{取到；或者如果它在一個或若干點處以較高階取到}。在後一種情形中，這是 \(z\) 的分歧多邊形以及 \(s\) 的分歧多邊形上的一個點；這對應於幾何理論中的「相繼點」；這個點成為 \(f(z,s)=0\) 的一個（高階）尖點（相應地，高維空間中曲線的尖點）。

由於按假設，域的任意函數 \(\eta\) 都可以由 \(z\) 和 \(s\) 有理地表示，因此，由同構性可知，絕對 Riemann 曲面上使 \(z=a,s=b\) 成立的每個點，都是這樣得到的：給每個由 \(z\) 和 \(s\) 表示的函數 \(\eta\) 配以它在 \(z=a,s=b\) 時的值。因此，為了使這個點是\emph{奇異的}，必須至少存在\emph{一個}函數 \NFolio{14}{195}\(\eta\)，它在 \(z=a,s=b\) 時取多個值，或者多次取同一個值系。而由於可由 \(z\) 和 \(s\) 有理表示，這只能在下列情形發生：在該表示中，\emph{分子和分母}在 \(z=a,s=b\) 時\emph{同時為零}。由此可知，\emph{上述定義與通常的定義相同，即} \(f\)、\(\frac{\p f}{\p z}\) \emph{和} \(\frac{\p f}{\p s}\) \emph{在} \(z=a,s=b\) \emph{時為零}。因為在這種情形中 \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) 就是所說類型的函數，它在 \(z=a,s=b\) 時為多值；而在相反情形中，每個函數，即使成為 \(0/0\)，也只取一個值。

在算術點概念下，奇異點不能出現，因為只要有\emph{一個}函數被指定了不同的值系，兩個點就被看作不同。但是，即使在作為算術點概念基礎的理想理論中，奇異點概念也不會出現，這是因為人們總是同時考察該域所有整量的\emph{全體}。設 \(\delta\) 關於 \(z\) 是代數整的，則 \(F(z,\delta)=0\) 在有限部分中的所有奇異點，都（按第二個定義以及第 3 段末尾）由「雙重點理想」 \(\frf\) 生成。現在，由基本定理可知，分歧理想 \(\mathfrak z\) 是所有主理想 \(F'(\delta)\) 的最大公因子；於是對於每個素理想 \(\frp\)，都可以給出一個 \(\delta\)，使得相應的 \(\frf\) 不被 \(\frp\) 整除；從而，由於 \(\frf\) 是 \(F'(\delta)\) 和 \(F'(z)\) 的最大公因子，兩個主理想 \(F'(\delta)\) 與 \(F'(z)\) 中至少有一個不被 \(\frp\) 整除。因此，\emph{不存在一個值系，使所有 \(F'(\delta)\) 和 \(F'(z)\) 同時消失}；因而值系 \(z=a,\delta_i=b_i\) 只在絕對 Riemann 曲面的\emph{一個}點處被取到；\emph{該域的整代數函數的全體}（可把它解釋為無窮多維空間中的一條曲線）\emph{在有限部分沒有奇異點}；而在理想理論中，考慮的又只有有限值。

但是，所有整量的基函數 \(\omega_1\ldots\omega_n\) 也同樣在有限部分沒有奇異點。因為按照上文，一個與所有\emph{整}函數同構地對應的常數系，已經\emph{唯一地}確定了算術意義下的每個點。因此，如果由任意\emph{整}函數 \(s_i\) 定義的一條「空間曲線」在 \(s_i=\alpha_i\) 時在有限部分有一個奇異點，那麼必定至少有\emph{一個整}函數 \(\eta\)，在 \(s_i=\alpha_i\) 時取多個值系。現在若 \(\omega_1\ldots\omega_n\) 表示所有整量的一個基，則由於 \(\delta=a_1\omega_1\ldots+a_n\omega_n\)，其中 \(a_i\) 是\emph{整}有理的，\(\omega\) \NFolio{14}{196}的每個值系只對應於 \(\delta\) 的\emph{一個}值系；因此，由 \(\omega_1\ldots\omega_n\) 定義的空間曲線在有限部分不能有奇異點；並且\emph{絕對 Riemann 曲面上使 \(z\) 為有限的每個點，已經由一個同構地對應於各 \(\omega\) 的常數系唯一地定義。基函數正是那些在 \(s_i=\alpha_i\) 時成為多值的函數 \(\eta\)。}因此，通過引入整量的基，例如代替一個基 \(1,\delta\ldots\delta^{n-1}\)，奇異點的困難就被繞開了。

在幾何理論中，唯一地生成絕對 Riemann 曲面的所有點這一任務，更一般地說，構造在給定點處變為無窮大的所有函數這一任務，是藉助伴隨型及其商來完成的。若 \(\psi=0\) 在基曲線 \(f(z,s)=0\) 的每個 \(i\) 重點處至少有一個 \((i-1)\) 重點，則型 \(\psi\) 稱為伴隨的；較高的奇異點首先要被消解為普通多重點。上面已經說明，對於\emph{最一般的函數 \(\eta=\frac{\psi}{\chi}\)，在 \(f(z,s)=0\) 的一個奇異點處，分子和分母總要為零}；至於它們必須是伴隨的，則由處處有限的微分來考察可知。反過來，伴隨條件對於構造最一般函數也是充分的，這由以後還要更詳細討論的「剩餘定理」說明。因此，伴隨函數代替了算術理論中的基函數。

在算術上，一個\emph{伴隨型}對應於該域中一個\emph{可被「雙重點理想」 \(\frf\) 整除的函數}的分子；這裡假定奇異點全都位於有限部分，這總可以通過變換達到。由此可以形式地看出，\emph{基量 \(\omega_1\ldots\omega_n\) 可以表示為伴隨型的商}，並且由此得到\emph{不同表示方式之間的關係}，如下：

令 \(R(z)\) 表示把一個基 \(1,\delta\ldots\delta^{n-1}\) 代換到一個基 \(\omega_1\ldots\omega_n\) 中的代換行列式。反過來，每個 \(\omega\) 都可表示為 \(z\) 與 \(\delta\) 的一個整函數除以 \(R(z)\) 所得的商：\(\omega_i=\frac{G_i(z,\delta)}{R(z)}\) 因此，由於 \(R(z)\omega_i\) 屬於由 \(\delta\) 導出的環，按導子的定義，\(R(z)\) 可被 \(\frf\) 整除 [從 \((R(z))^2=\operatorname{Norm}\frf\) 只能推出 \((R(z))^2\) 的這種可整除性]。現在，由於 \(\omega_i\) 作為一個整函數，對於所有有限的 \(z\) 都保持有限，所以分子函數 \(G_i(z,\delta)\) 也必須可被 \(\frf\) 整除；\emph{因此所有 \(\omega_i\) \NFolio{14}{197}的分子和分母都是伴隨的。}而由 \(\omega\) 的這個表示，又得到該域一切函數都可由伴隨型的商來表示。

按照前文，\emph{幾何理論}可以刻畫為\emph{由一個量 \(\delta\) 導出的環的理論}（階），這與同時考察\emph{所有}整量的算術理論相對。因此很清楚，環的導子------也就是奇異點------起著決定性的作用。還可以指出環（階）的算術理論與幾何理論之間的更多類比。例如，在與伴隨曲線相交時，幾何理論從來不把落入奇異點的交點計入，而只考察與這些點不同的點群。與此對應的是，Dedekind\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers. (Festschrift Braunschweig 1877); §\,3--5。（這些段落中為代數數陳述的定理，逐字適用於一變量代數函數。）} 只考察那些與導子理想 \(\frf\) 互素的環理想，並且對於理想的這個領域建立所有整除律，包括唯一分解為素理想。

作為幾何理論基礎的「代數函數基本定理」\srcfn{2)}{M. Noether, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. 第 6 卷 (1873).}，或者至少它的一個直接推論，在某種意義上也在環的算術理論中有一個類似物。這個定理給出可表示性 \[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\] 的條件，其中所有出現的量都是 \(s,z\) 中的整有理函數（更一般地，是 \(x_1x_2x_3\) 中整且齊次的）。由這些條件可知，\srcfn{3)}{Brill--Noether, 第 55 段.} 由於 \(f(z,s)=0\)，當商 \(\frac{\psi}{\varphi}\) 相對於 \(f\) 是伴隨的時，它總等於一個整有理函數 \(B(z,s)\)。與此對應的是第 3 段的定理，它是所有這些比較的基礎：由 \(\delta\) 導出的環的導子 \(\frf\) 等於 \(f(z,\delta)=0\) 的雙重點理想。因為按導子的定義，任何可被 \(\frf\) 整除的代數整量都屬於該環，因而可以整地並且有理地由 \(z\) 與 \(\delta\) 表示；而所引定理則說，這樣的量是一個伴隨函數。\srcfn{4)}{這裡依照 Dedekind 始終假定 \(\delta\) 是\emph{整}代數量（這總可以通過變換達到）。與幾何更精確對應的情形 \(f(z,s)=0\)，其中 \(s\) 也可以代數分式地依賴於 \(z\)，由 Hensel--Landsberg 處理；比較 Hensel 第 26 和 29 段。}

\par\medskip\textbf{\protect\HistoryTarget{14-7}7. 剩餘定理與理想理論諸定理之間的比較} \NFolio{14}{198}剛才提到的「代數函數基本定理」的推論，在幾何理論中直接導向「剩餘定理」，從而導向整個幾何理論賴以建立的基礎。然而，在某種意義上，剩餘定理又比其餘基礎更初等，因為它可以在算術上表述為理想唯一分解為素理想的直接推論，或者更確切地說，表述為這個分解定理所依據的事實的直接推論；因而它並不依賴於較高的環理論。人們如下達到這種算術表述。

假設基曲線 \(f(z,\delta)=0\)------這總能通過變量的分式線性變換達到------具有如下性質：奇異點和所考察的有限多個點群都位於有限部分；並且還假設 \(\delta\) 關於 \(z\) 代數整，這也總能通過隨後在變量中作整的線性變換來達到。於是，對應於生成絕對 Riemann 曲面上一點 \(P\) 的素理想 \(\frp\)，在此點處 \(z=a,\delta=b\)，有 \(f(z,\delta)=0\) 上的點 \(z=a,\delta=b\)；更一般地，一個理想 \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) 生成由點 \(z=a_i,\delta=b_i\) 以及相應重數組成的點群；\(f(z,\delta)=0\) 上位於有限部分的所有點都以這種方式生成。由於在一點 \(P\) 處，所有可被 \(\frp\) 整除的函數 \(g_1,g_2\ldots\) 都消失，而反過來，這些函數 \(g\) 的全體生成理想 \(\frp\)，所以 \(f\) 上相應的點就是 \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\) 與 \(f=0\) 的交；對應於一個理想 \(\fra\) 的點群也是如此。事實上，按每個理想都是兩個主理想的最大公因子這一定理，總有兩條這樣的曲線足以截出一個點群。特別地，對應於一個主理想的點群由\emph{一條}曲線 \(g(z,\delta)=0\) 截出，反過來也一樣；主理想對應於完全交。

在幾何理論中，兩個點群 \(A\) 和 \(B\) 稱為\emph{餘殘的}，如果它們可由同一個點群 \(R\) 補成一個完全交。如果這些點群分別由理想 \(\fra,\frb,\frr\) 生成，那麼這些理想之間有關係 \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\) 這表明理想 \(\fra\) 和 \(\frb\) \emph{等價}。反過來，從兩個理想的等價 \NFolio{14}{199}\(\fra=\eta\frb\)，根據每個理想都可以通過乘以另一個理想而變為主理想這一定理，總能得到這個關係；\srcfn{1)}{比較 Dedekind，數論 §\,181；也就是說，若選擇 \(\frr\) 使 \(\fra\frr\) 成為主理想 \((\alpha)\)，則 \(\frb\frr=\eta^{-1}\cdot(\alpha)\)；並且由於 \(\frb\frr\) 只含整量，\(\eta^{-1}\cdot(\alpha)\) 也如此，所以它也成為一個主理想 \((\beta)\)。}\emph{等價理想和餘殘點群因此是同一概念。}

\emph{剩餘定理}現在說：\emph{如果 \(A\) 和 \(B\) 是餘殘的，那麼它們可以由具有相同剩餘（在奇異點之外）的伴隨曲線截出。}由於一個函數的零點和極點總是餘殘的，這同時證明了該域最一般的函數可表示為伴隨型的商。用理想理論的語言來說，剩餘定理簡單地歸結為：除了 \(\fra\) 和 \(\frb\) 之外，\(\fra\frf\) 和 \(\frb\frf\) 也等價，其中 \(\frf\) 表示雙重點理想。因為如此一來，按上文，總存在一個理想 \(\frm\)，使得 \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) 成為主理想；\(\alpha=0\) 和 \(\beta=0\) 就是分別截出點群 \(A\) 和 \(B\)，或者說截出它們不同於奇異點的部分點群 \(A'\) 和 \(B'\) 的伴隨曲線。\srcfn{2)}{若 \(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\)，其中 \(\fra_1,\frb_1,\frf_1\) 兩兩互素，則已經有 \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) 成為主理想，其中 \(\mathfrak n\) 與 \(\frf\) 互素。因為每個理想都可通過乘以一個與給定理想互素的理想而變為主理想（D.--W. 第 214 頁；或數論，§\,178，定理 XI）。} 因此，剩餘定理的證明在算術上包含在把點指派給素理想的可能性中，也包含在如下證明中：等價理想可通過乘以同一個理想而變為主理想。

餘殘點群不必由同樣數目的點組成，正如等價理想不必具有同樣的次數。例如，所有主理想都是等價的，而由完全交生成的所有點群都是餘殘的。與等價多邊形（除子）\srcfn{3)}{一個多邊形 \(A\) 由絕對 Riemann 曲面的有限多個點組成；兩個多邊形 \(A\) 和 \(B\) 稱為等價的，如果它們是某個函數 \(\eta\) 的零點和極點；此時 \(\eta\) 允許用多邊形商表示為 \(\eta=\frac{A}{B}\)。（D.--W. §\,17 和 18。）} 相比的這種差異，可由如下事實解釋：那些使 \(z\) 變為無窮的點，並不由 \(z\) 中的素理想生成。在把函數表示為理想商 \(\eta=\frac{\fra}{\frb}\) 時，這種表示陳述了 \(\fra\) 與 \(\frb\) 的等價，因此 \(\eta\) 的那些 \(z\) 變為無窮處的零點或極點並不出現。比如主理想 \((\alpha)\) \NFolio{14}{200}成為對應於整函數 \(\alpha\) 的\emph{零點}的那些素理想的乘積；\(\alpha\) 的極點不出現，因為 \(\alpha\) 只在 \(z\) 變為無窮的點處變為無窮。在這個意義上，理想理論正是幾何理論中\emph{型的理論}的精確類似物，在後者中也只有零點而沒有極點。

從型到函數的過渡，在幾何上通過取同階型的商來實現；在算術上，這對應於從理想類過渡到不變地定義的多邊形（除子）類。因為這裡不再有任何變量被區別出來，函數由多邊形商表示時便給出\emph{所有}零點和極點。理想類（餘殘點群的類）與多邊形類的關係如下：若 \(\mA\) 和 \(\mB\) 是由理想 \(\fra\) 和 \(\frb\) 生成的多邊形，\(\mN\) 是 \(z\) 變為無窮的點的多邊形，即 \(z\) 和 \(z\) 的整函數的分母多邊形，那麼由 \(\fra\) 與 \(\frb\) 的等價推出 \(\mA\) 與 \(\mB\) 的等價，當且僅當 \(\fra\) 與 \(\frb\) 具有同樣的次數；一般地，只推出 \(\mA\mN^\varrho\) 與 \(\mB\mN^\sigma\) 的等價，\((\varrho\ne\sigma)\)。因此，把理想（相應地餘殘點群）劃分為類，就是把無窮多個多邊形類合併為一個類；也可以把它理解為按 \(\mN\) 的一個冪取模來劃分多邊形。\srcfn{1)}{Hensel--Landsberg，第 25 講，第 438 頁。--- 若把兩個變量 \(z\) 和 \(s\) 表示為多邊形商，就可以把這理解為分別對這些變量作二元齊次化；如果特別選擇 \(z\) 和 \(s\)，使它們具有同一個分母多邊形，那麼就得到幾何中通常的三元齊次化。}

對於由不同數目的點組成的餘殘點群，剩餘定理只出現在純幾何問題中。在應用於代數函數時，事實上只出現對應於多邊形類的情形，也就是同數目點的餘殘點群情形。由一個點群生成的「完全線性系」，即與這個點群餘殘且具有同樣點數的點群全體，正好對應於由相應多邊形生成的多邊形類；「兩個完全系之和」和「兩個多邊形類之積」這些概念也相互一致。這樣的完全系只含有限多個線性無關的點群，是剩餘定理的直接後果；該定理把這個系的維數，即線性無關點群的個數，化歸為所有通過剩餘群、任意但固定階數的伴隨曲線的維數。為了達到對這個維數的實際確定，即 \NFolio{14}{201}Riemann--Roch 定理，幾何理論首先從剩餘定理推出「約化定理」（關於固定點的定理）；\srcfn{1)}{Brill--Noether, 第 58 段.} 再由此推出 Riemann--Roch 定理。

完全相應地，算術理論表明每一個多邊形類都是有限維的，並通過整量的一種特殊基，即由補模定義的正規基，來確定其維數；因此它把 Riemann--Roch 定理作為補模與分歧多邊形之間聯繫的結果而得到。在 D.--W. 的表述中，也出現了約化定理，\srcfn{2)}{D.--W., §\,30, 第 2 段.} 不過並不像在幾何理論中那樣作為基礎。由於第 6 段所提到的基與伴隨函數之間的對應，在這裡也可以確立兩種理論中輔助工具的某種對應。概括地說，兩種理論中的概念形成在本質上是相合的，儘管除表述外，它們在安排上有所不同。這兩種理論彼此獨立地產生，幾何理論早了十年。還應指出，Riemann--Roch 定理最初在 Riemann 和 Roch 那裡，也在 Weierstrass 那裡，是作為秩定理出現的；所涉及的是矩陣 \((\varphi_i(x_\varkappa))\) 的秩，其中 \(\varphi\) 遍歷 \(p\) 條 \(n-3\) 次伴隨曲線，而 \(x\) 遍歷剩餘群的點。

\par\medskip\textbf{\protect\HistoryTarget{14-8}8. 代數函數和代數數中的超越問題} Hilbert 特別指出了代數函數和代數數中的超越問題之間的類似；\srcfn{3)}{Mathematische Probleme, 問題 12.（Göttinger Nachrichten 1900）。} 這些本質上是存在性問題。因此，Riemann 關於給定 Riemann 曲面（因而也給定分歧點）時代數函數存在性的問題，對應於具有給定群和判別式的代數數域存在性問題。\srcfn{4)}{由此提示的、從群出發處理代數函數的方法，由 R. König 作為更一般問題的特殊情形完成；特別參見：Riemannsche Funktionen- und Differentialsysteme in der Ebene（J. f. M. 第 148 卷）以及 Math. Ann. 78, 79。在 König 那裡，取代代數域的是一個相對於 \(K(z)\) 的特殊有限模：這裡只有「類性質」。} 在代數函數的情況下，存在性證明可以一般地進行；而在代數數域範圍內，它只對特殊基域（有理數、二次數域）並且只對 \NFolio{14}{202}Abel 群成功。\srcfn{1)}{只有三次和四次方程中出現的群的簡單情形，以及八次方程中的若干極特殊群，能對任意基域處理：G. \emph{Bucht}, Über einige algebraische Körper 8. Grades（Arkiv f. Math., Astron. och Physik, 第 6 卷, 第 30 號）。也參見 E. Noether, Gleichungen mit vorgeschriebener Gruppe 以及其中引用的 Seidelmann 的學位論文（Math. Ann. 78）。} 這裡涉及 Kronecker 定理，即每個有理數域上的 Abel 數域都可由單位根域組合而成，以及 Fueter\srcfn{2)}{Math. Ann. 75。} 和 Hecke\srcfn{3)}{Math. Ann. 76。} 關於相對 Abel 數域的相應定理。因此，所尋求的數域實際上由一種超越手段，即指數函數、模函數，提供出來；這與代數函數情形下的純存在性證明相反。

在代數函數的存在性證明之前，先有處處有限積分的存在性。與此類似的是，代數數域中相對於一個素數 \(l\) 定義的「奇異準素數」的存在性；它們的 \(l\) 次根相對不分歧，並且提供類域的第一批構件。\srcfn{4)}{Furtwängler, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67 和 72。} 這個存在性證明藉助一個定理來進行，而且這種幫助是本質的：在數域中總存在具有給定剩餘特徵的素理想；因此，這個定理可以看作邊值問題的類似物，而處處有限積分的存在性正是以邊值問題為基礎。

處處有限積分給出一種超越判準，用以判定兩個多邊形是否屬於同一類，也就是說，兩個同數目的點群是否餘殘；這是通過 Abel 定理給出的，該定理說，沿「餘殘路徑」所取的第一類積分為零；或者也可以通過相應的微分定理及其逆命題給出。\srcfn{5)}{例如參見 M. Noether（Ann. 37）中的表述。由於剩餘定理在歷史上是由 Abel 定理發展出來的，幾何理論沿用積分和的說法，談論點群和線性系的「和」；這與算術理論中類的「積」相對。}

作為代數數域中 Abel 定理的類似物，必須取「\(l\) \NFolio{14}{203}次冪剩餘的互反律」；它對於該域本身，或至少對於一個適當的擴域，給出兩個理想屬於同一類的判準。其內容也可以表述為：在這個擴域中，奇異準素數相對於同一類的所有理想具有相同的剩餘特徵。後一事實在該域本身中也成立，但在那裡它並不與互反律重合。\srcfn{1)}{Furtwängler, 前引文, Annalen 67（參見引言）。}

最後，Hensel 的 \(p\)-進數理論提供了代數函數冪級數展開的類似物；關於這一點，請參看 Hensel 的報告。

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\PaperStart{15}{1919}{二元型的整係數不變量系統的有限性}\NFolio{15}{138}
\setcounter{footnote}{0}
\Example{5}
\begin{center}
{\Large\bfseries 15. 二元型的整係數不變量系統的有限性}\par
\vspace{1em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1919，第 138--156 頁
\end{center}

\vspace{6em}
\begin{center}
作者\par
\vspace{0.5em}
埃米·諾特（哥廷根）\par
\vspace{1em}
由 F. Klein 在 1919 年 3 月 27 日的會議上提交。
\end{center}

\makeatletter\tagsleft@true\makeatother

以下作為已知有限性定理的推廣，證明如下定理：\emph{一個二元基本型系統的所有整係數整不變量，都是其中有限多個不變量的整係數整有理函數。} 這裡照通常用法，「不變量」始終指一個基本型或一個基本型系統的整有理不變量，也就是相對於由所有線性變換構成的群所誘導的係數變換而言的不變量。

證明依賴於對 Mertens--Hilbert 有限性證明在整係數方面的加強\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889；D. Hilbert, \emph{Math. Ann.} 第 33 卷 (1889) [署期 1888 年 3 月]。這兩個證明是在 Mertens, Crelle 第 100 卷之後彼此獨立產生的，在內容上相一致。}。這個有限性證明可作如下刻畫。把基本型分解成它們的線性因子------更準確地說，給每一個基本型配上一個線性型的乘積------，這樣，每個不變量 \(I\) 就變成這些線性型的不變量，從而變成齊次化根的函數。這個函數必須滿足三個條件：1) 不變性條件，2) 權條件，3) 對稱性條件。條件 2) 和 3) 對於 \(I\) 在基本型的係數中成為整有理的是必要的。條件 \NFolio{15}{139}1) 通過把 \(I\) 表示為線性型的行列式的整有理函數來滿足；條件 2) 通過不取單個行列式，而取它們的某些冪乘積作為新的自變量來滿足。條件 3) 這時只是說 \(I\) 成為若干行量的整有理對稱函數，並且反過來，每一個這樣的若干行量的對稱函數都成為基本型的不變量。\emph{因此，這些行量的初等對稱函數給出完備系統。}

如果只考慮整係數不變量，那麼條件 1) 可以像上面一樣滿足，只要對於線性型的不變量證明了更精確的定理：\emph{二元線性型的所有整係數不變量，都是這些線性型的行列式的整係數整函數}。我在 §\,3 中證明事實確實如此，其形式是：這些行列式之間模任意一個素數的所有關係的全體，與所有恆等關係的全體相一致；也就是說，與這些關係相應的模，在模每一個素數之後仍為素模。這個證明是通過關於二次型之模規範化剩餘類來完成的，這些二次型對應於行列式之間的二次關係；它們由此表明是該模的整係數基，而且對模每一個素數都是如此，而此前只在忽略整係數性時才知道它們是模基。

為滿足條件 2)，不需要任何改變，因為引入冪乘積並不影響數值係數。條件 3) 現在說 \(n_1!\ldots n_\mu! I\)（其中 \(n_1,\ldots n_\mu\) 是各個基本型的次數）成為若干行量的整係數對稱函數；反過來，這些行量的每一個整係數對稱函數都成為整係數不變量。但是，容易證明，這些行量的整係數對稱函數具有一個整係數基，不過僅用初等函數已不再足夠。於是應用 Hilbert 關於整係數模基的定理，也給出這些 \(I\) 本身的一個整係數基。

§\,1 彙集與條件 1)、2)、3) 相對應的特殊有限性定理，有限性證明隨後在 §\,2 中由這些定理推出。與條件 3) 相對應的特殊有限性定理同時還給出\emph{由整係數或代數整係數代換構成的有限群的整係數不變量的有限性}，這在 §\,4 中再作簡要說明。

\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,1. 特殊有限性定理.}\end{center}\nopagebreak[4]\par\smallskip

\NFolio{15}{140}我首先陳述以下特殊有限性定理；它們將用於滿足引言中提到的不變性、權和對稱性條件。

\textbf{I.} \emph{二元線性型系統的每一個整係數不變量，都是這些線性型的行列式的整係數整有理函數}（證明將在 §\,3 中給出）。

\textbf{II.} \emph{設 \(\frS\) 是 \(n\) 個變量的非負指數冪乘積的一個系統，它與任意兩個冪乘積 \(f\) 和 \(g\) 一起也含有它們的商，只要這個商關於變量是整的；則它有一個由 \(\frS\) 中的函數組成的有限乘法基 \(f_1,\ldots,f_k\)，使得對於 \(\frS\) 中每個 \(f\) 都有表示 \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\)，其中指數 \(\lambda_1,\ldots,\lambda_k\) 非負。}

事實上，由 Hilbert 的模基定理，存在 \(\frS\) 中有限多個函數，記為 \(f_1,\ldots,f_k\)，其中每一個都確實含有 \(x\)，使得 \(\frS\) 中每個非常數 \(f\) 都屬於由它們導出的模：\(f\equiv0\modu{(f_1,\ldots,f_k)}\) 由此，對於每個 \(f=x_1^{i_1}\cdots x_n^{i_n}\)，至少有一個 \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) 使得 \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\)。在表示 \[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\] \srcfntext{1)}{這個表示也可以直接證明，由此反過來又得到 Hilbert 定理：參見 P. Gordan: Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899。這個表示的另一個直接證明，並由它也導出定理 II，見 A. Ostrowski: Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen (\emph{Math. Ann.} 78, 1916) §\,2,1 和 §\,3,2。§\,2 所用定理 II 的特殊情形，即指數遍歷一個丟番圖方程組的所有非負解的情形，已經見於 Gordan-Kerschensteiner: \emph{Vorlesungen über Invariantentheorie}, 第 I 卷, 第 199 頁。} 中，因假設，\(A\) 屬於 \(\frS\)，但它在變量中的次數低於 \NFolio{15}{141}\(f\)。所以有限次重複這個論證即得斷言（為了使表示也適用於 \(f=1\)，只須把所有指數 \(\lambda\) 都置為零）。

\textbf{III.} \emph{\(n\) 行量的所有整係數整對稱函數，都是其中有限多個函數的整係數整函數。}

因為，令 \(\tau_1(x),\ldots,\tau_n(x)\) 表示不定元 \(x_1,\ldots,x_n\) 的初等對稱函數，則對每一個指數 \(k\) 都有恆等式 \[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\] 其中 \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) 是 \(\tau(x)\) 的整係數整函數。若 \(x_i,y_i,\ldots,z_i\) 是第 \(i\) 行的元素，則藉助這些恆等式以及對 \(y,\ldots,z\) 的相應恆等式，所有特殊的（單部的）對稱函數 \[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\] 都成為以下有限多個函數 \[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n;\;0\le b<n;\;\ldots\;0\le c<n)
\] 以及初等對稱函數 \(\tau(x),\tau(y),\ldots,\tau(z)\) 的整係數整函數。\srcfn{1)}{Hilbert 在前引文中把冪和而不是 \(\tau(x),\ldots,\tau(z)\) 納入基中，這樣基也只由單部的函數組成，但表示的整係數性便喪失了。} 若考慮 \(n\) 行量的最一般的對稱函數這一下面不會出現的情形，則同樣可證明，函數 \[
\begin{gathered}
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
        \\
        (0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots\;0\le c_\lambda<n),
\end{gathered}
\]（其中 \(i_1,i_2,\ldots,i_n\) 遍歷所有置換）與 \(\tau(x),\tau(y),\ldots,\tau(z)\) 一起構成一個整係數基。

\textbf{IV.} \emph{設 \(F_1(x),\ldots,F_k(x)\) 是 \(x_1,\ldots,x_n\) 的整係數整函數；\(a\) 是固定整數。那麼，所有在 \(x\) 中成為整係數的函數 \(\frac{G(F)}{a}\)（其中 \(G\) 表示整係數整函數），都是其中有限多個函數的整係數整函數。}

事實上，由 Hilbert 的整係數模基定理，對每個這樣的 \NFolio{15}{142}\(\frac{G(F)}{a}\) 都有表示 \[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\] 其中 \(A_1,\ldots,A_\varrho\) 是 \(F\) 的整係數整函數，並且 \(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) 屬於該系統。因此函數 \[
        F_1=\frac{aF_1}{a};\ldots;F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\] 構成所要求的基。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,2. 二元整係數不變量的有限性.}\end{center}\nopagebreak[4]\par\smallskip

令 \(x,y\) 為服從帶不定係數的變換 \srcnumdisplay[3.6em]{(1)}{x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y'
} 的二元變量，並令 \(f\) 為一個二元基本型，其係數是不定元。於是由 (1)，\srcnumdisplay[3.6em]{(2)}{f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
} 如所周知，\(f\) 的一個整係數不變量是指一個整係數整函數 \(I(a)\)，滿足 \srcnumdisplay[3.6em]{(3)}{I(a')=|s_{ik}|^\varrho I(a),\qquad \text{（關於 \(a,s_{ik}\) 恆等）}\srcfnmark{1)};
} \srcfntext{1)}{如果像不變量理論中常做的那樣用二項式係數書寫 \(f\)，即 \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\)，那麼所有整係數不變量 \(I(b)\) 的領域相對於 \(I(a)\) 的領域擴大，而這裡使用的有限性推理失效；\(I(b)\) 不再是根的整係數函數。}；基本型系統的整係數不變量相應地定義，此時還可以把關於每一個基本型的係數的齊次性納入定義，因為其餘的不變量都可由這些分別齊次的不變量以整係數線性地組合而成。

除 (2) 外，我現在再考慮一個\emph{特殊的}二元型 \(g\)，即 \(n\) 個線性型的乘積，其係數也仍是\emph{不定元}：\srcnumdisplay[3.6em]{(4)}{\begin{aligned}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n(\alpha,\beta)y^n\notag\\
         &=(\alpha'_1x'+\beta'_1y')(\alpha'_2x'+\beta'_2y')\cdots(\alpha'_nx'+\beta'_ny')\notag\\
         &=\sigma'_0x'^n+\sigma'_1x'^{\,n-1}y'+\cdots+\sigma'_ny'^n,
\end{aligned}
} 因此 \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) \NFolio{15}{143}表示齊次化的初等對稱函數，而變換後的係數 \(\sigma'_i\) 等於 \(\sigma_i(\alpha',\beta')\)。

由於這些初等函數代數無關，每一個關係 \srcnumdisplay[3.6em]{(5)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{關於 \(\alpha,\beta\) 恆等}]
} 都對應於另一個關係 \srcnumdisplay[3.6em]{(6)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{關於 \(\sigma_0,\ldots,\sigma_n\) 恆等}],
} 從而對於不定元 \(a_0,\ldots,a_n\)，有 \srcnumdisplay[3.6em]{(7)}{G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{關於 \(a_0,\ldots,a_n\) 恆等}].
}

現在，\(f\) 的每個整係數不變量 \(I(a)\)，通過代換 \(a_i=\sigma_i(\alpha,\beta)\)，對應於 \(g\) 的一個整係數不變量 \(I(\sigma)=H(\alpha,\beta)\)，其中 \(H\) 成為 \(\alpha,\beta\) 的整係數函數。對這個不變量，關係 (3) 成為 \srcnumdisplay[3.6em]{(8)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{關於 \(\sigma,s_{ik}\) 恆等}],
} 而由於 \(\sigma'=\sigma(\alpha',\beta')\)，由 (8) 得出 \srcnumdisplay[3.6em]{(9)}{H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{關於 \(\alpha,\beta;s_{ik}\) 恆等}];
} 因此 \(I(\sigma)=H(\alpha,\beta)\) 成為 \(n\) 個線性型 \((\alpha_i x+\beta_i y)\) 的整係數不變量。反過來，設 \(H(\alpha,\beta)\) 是這 \(n\) 個線性型的整係數不變量，因而滿足 (9)，同時設 \(H(\alpha,\beta)\) 等於 \(\sigma\) 的一個整係數函數 \(I(\sigma)\)。由於這時也有 \[
        H(\alpha',\beta')=I(\sigma(\alpha',\beta'))=I(\sigma')
\] 所以 (9) 也可寫成 \srcnumdisplay[3.6em]{(9a)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{關於 \(\alpha,\beta;s_{ik}\) 恆等}];
} 由此按照 (5) 和 (6) 也得出 (8)，按照 (7) 也得出 (3)。\emph{因此，每個整係數不變量 \(I(a)\) 都對應於 \(n\) 個線性型的一個整係數不變量 \(H(\alpha,\beta)=I(\sigma)\)，反之亦然。} 此外，若 \(I_1(a),\ldots,I_k(a)\) 是所有 \(I(\alpha)\) 的整係數基，則 \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) 是所有同時為整係數函數 \(I(\sigma)\) \NFolio{15}{144}的 \(H(\alpha,\beta)\) 的整係數基；這裡按照 (5)、(6)、(7) 反過來也成立。\emph{因此，要證明所有 \(I(a)\) 的整係數基存在，只須對所有同時為整係數函數 \(I(\sigma)\) 的整係數不變量 \(H(\alpha,\beta)\) 作出證明；而基 \(
        H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma)
\) 就為 \(I(a)\) 給出基 \(I_1(a),\ldots I_k(a)\)。}

現在令 \(H(\alpha,\beta)=I(\sigma)\) 遍歷 (4) 的所有整係數不變量。由於按 (3) 每個不變量在 \(\sigma\) 中是齊次的，而按 (4) 每個 \(\sigma\) 在每個線性型的係數中是齊次且線性的，所以 \(H(\alpha,\beta)\) 在每一行 \(\alpha_i\beta_i\) 中齊次，並且在每行中維數相同；此外它當然是 \(n\) 行量的對稱函數。反過來，由對稱函數基本定理，\(n\) 行量的每個整係數對稱函數 \(H(\alpha,\beta)\)，若分別齊次且在每行中維數相同，都是 \(\sigma\) 的整係數整函數；因此，依據上面所述，只要 \(H(\alpha,\beta)\) 是不變的，它就是一個不變量 \(I(\sigma)\)。於是 (4) 的整係數不變量全體被刻畫為具有以下性質的整係數函數 \(H(\alpha,\beta)\) 全體：\[
\begin{array}{ll}
1) & \text{是 \(n\) 個線性型 \(\alpha_i x+\beta_i y\) 的整係數不變量；}\\
2) & \text{在 \(n\) 個行 \(\alpha_i,\beta_i\) 的每一行中分別齊次，且維數相同；}\\
3) & \text{關於 \(n\) 個行 \(\alpha_i,\beta_i\) 對稱。}
\end{array}
\] 由特殊有限性定理 I，\(H(\alpha,\beta)\) 因 1) 成為行列式 \[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\] 的整係數整函數；於是 \[
        H(\alpha,\beta)=G((ik)).
\] 在這個表示中，也可通過把 \(n\) 行的所有置換作用於 \(G((ik))\) 來形式地表示對稱性：\srcnumdisplay[3.6em]{(10)}{n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
} 因此，\(G^*\) 除含有 \((ik)\) 的每一個冪乘積 \(P\) 外，也包含 \(P\) 的所有置換之和 \(Q=P^{(1)}+\cdots+P^{(n!)}\)；而且 \(G^*\) 成為有限多個 \(Q\) 的整係數線性組合，\(G^*=\sum cQ\)。由於這些 \(Q\) 滿足條件 1)、2)、3)，因而本身成為不變量，故只須考慮 \(Q\) 而非 \(G^*((ik))\)。

現在令 \(P\) 遍歷所有出現在 \(Q\) 中的、即滿足條件 2) 的 \((ik)\) 的冪乘積所成的系統 \(\frS\)。如果兩個 \(P\) 的商關於 \((ik)\) 是\emph{整的}，那麼它同樣滿足條件 2)，因而屬於 \(\frS\)。所以由定理 \NFolio{15}{145}II，存在有限多個這樣的 \(P\)，記為 \(P_1,\ldots,P_\varrho\)，使得每個 \(P\) 都可表示為 \[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\] 其中指數 \(\lambda\) 非負。作用所有置換由此得到 \[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho};
\] 於是 \(Q\) 成為 \(n!\) 行量的整係數對稱函數，每行含有 \(\varrho\) 個元素：\[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\] 因此，由定理 III，它是這些行的有限多個對稱函數的整係數整函數。這些基函數本身成為 \(Q\)，或者成為 \(n!\) 個元素 \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\) 的初等對稱函數，因而滿足條件 1)、2)、3)，併成為整係數不變量 \srcnumdisplay[3.6em]{(11)}{H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
} 由 (10)，由於 \(G^*=\sum cQ\)，每個 \(H(\alpha,\beta)=I(\sigma)\) 因此具有形式 \[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\] 其中 \(\Phi\) 表示整係數整函數；反過來，只要 \(\frac1{n!}\Phi\) 關於 \(\alpha,\beta\) 是整的，它就是整係數不變量。因此由定理 IV，可以給不變量 (11) 再添上有限多個 \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\)，使得 \[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\] \emph{構成所有不變量 \(H(\alpha,\beta)=I(\sigma)\) 的一個整係數基，由此對一個基本型的情形證明了定理。}

如果處理的是一個基本型系統，那麼如上所述，可以假設不變量在每一個基本型的係數中齊次。現在仍然把一般基本型分別替換為線性型的乘積。它們的不變量於是成為：1) 這些線性型的不變量；2) \NFolio{15}{146}在由線性型係數組成的行中分別齊次，並且在屬於每一個單獨基本型的行中維數相等；3) 關於屬於每一個單獨基本型的行對稱。反過來，所有線性型的每一個滿足這些條件的整係數不變量，又對應於該基本型系統的一個整係數不變量。證明與剛才給出的證明完全平行；對於每個滿足權條件的、由各個行列式組成的冪乘積 \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\)（定理 I 和 II），必須作用所有 \(N=n_1!n_2!\cdots n_\mu!\) 個置換，其中 \(n_1,\ldots n_\mu\) 表示基本型的次數。這樣，\(N\cdot I\) 變為 \(N\) 行量的整係數對稱函數，每行有 \(\varrho\) 個元素，由此得到所有 \(N\cdot I\) 的整係數基，因而由定理 IV 得到所有 \(I\) 的整係數基。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,3. 二元線性型的整係數不變量的基.}\end{center}\nopagebreak[4]\par\smallskip

現在還需要補上特殊有限性定理 I 的證明。根據一個已知的、最早由 Clebsch 證明的定理，\(n\) 個線性型 \(\alpha_i x+\beta_i y\) 的所有整有理不變量，都是行列式 \((ik)\) 的整有理函數。因此，特別地，這些線性型的所有\emph{整係數}不變量都成為這些行列式的整有理函數，但不一定是整係數函數。

\emph{下面將證明，藉助 \((ik)\) 之間存在的恆等關係，這種表示總是也可以整係數地實現。}

用公式並用模論的語言來說，這表述如下。令 \(\xi_{ik}\), \(i<k\), 為不定元。所有具有性質 \(F((ik))\) 在 \(\alpha,\beta\) 中恆等消失的整係數多項式 \(F(\xi_{ik})\) 的全體形成一個模 \(\frM\)；兩個這樣的 \(F\) 的和，以及一個這樣的 \(F\) 與任意一個關於 \(\xi_{ik}\) 的整係數多項式的乘積，仍屬於這個全體。公式地說：\[
        F((ik))=0\quad [\text{關於 \(\alpha,\beta\) 恆等}]
\] 推出 \[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{關於 \(\xi_{ik}\) 恆等}],
\] 反之亦然。

\NFolio{15}{147}我現在證明，完全類似地有：由 \[
        F((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}]
\] \srcnumdisplay[3.6em]{(1)}{\text{推出}\qquad F(\xi_{ik})\equiv0\pmod{(\frM,p)}\quad [\text{關於 \(\xi_{ik}\) 恆等}],
} 反之亦然，並且對於\emph{每一個}素數 \(p\) 都如此。\emph{因此 \(\frM\) 也與對應於 \((ik)\) 之間所有模 \(p\) 關係的全體的模 \(\frM_p\) 相同}；這個模由所有這樣的整係數多項式 \(F(\xi_{ik})\) 組成：\(F((ik))\) 在 \(\alpha,\beta\) 中模 \(p\) 恆等消失。

(1) \emph{表明整係數的可表示性}，可以這樣看出：(1) 也可寫成如下形式：由 \(F((ik))=p\cdot H(\alpha,\beta)\)［在 \(\alpha,\beta\) 中恆等］推出 \[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{關於 \(\xi_{ik}\) 恆等}],
\] 因而，由 \(\frM\) 的定義，\[
        F((ik))=p\cdot G((ik))\quad [\text{關於 \(\alpha,\beta\) 恆等}]\srcfnmark{1)}.
\] \srcfntext{1)}{這最後一個推理同時證明了 (1) 的逆。} 於是 \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\)，或者 \[
        H(\alpha,\beta)=G((ik)).
\] 因此，如果給出表示 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\] 其中 \(p_1,\ldots p_\varrho\) 是素數，那麼由此也得到 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\] 有限次重複這個過程，就得到表示的整係數性。

為證明 (1)，記 \[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\] 為不定元 \(\xi_{ik}\) 的、對應於 \((ik)\) 之間二次關係 \[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0
\] 的型，並記 \(\frN=(f_{ik,rs})\) 為由它們導出的整係數多項式模。由 \[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{推出：}\quad
        F((ik))=0\quad [\text{關於 \(\alpha,\beta\) 恆等}],
\] \srcnumdisplay[3.6em]{(2)}{\begin{array}{rcl}
        \text{由 }F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{推出 }F((ik))&\equiv&0\pmod p\quad[\text{關於 \(\alpha,\beta\) 恆等}].
\end{array}
} 現在我將通過關於 \(\frN\) 規範化剩餘類來證明 (2) 的逆也成立，於是 \(\frN=\frM=\frM_p\)，從而 \NFolio{15}{148}(1) 得證。同時 \(\frN=\frM\) 作為 \(\frN=\frM_p\) 當 \(p=0\) 時的特殊情形得到；\emph{在以下考察中總是包含 \(p=0\) 的情形。} 換言之：\emph{這些 \(f_{ik,rs}\) 構成 \(\frM_p\) 的一個整係數模基，特別也構成 \(\frM_0=\frM\) 的整係數模基。}

\noindent \emph{a) 兩行或三行 \(\alpha_i\beta_i\) 的情形。} 由於尚未出現四個不同的指標，\(\frN\) 是零模。因此要證明的是，由 \srcnumdisplay[3.6em]{(3)}{\begin{array}{c}
        F((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}]\quad\text{推出：}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}],
\end{array}
} 這樣，以 \(\frM=\frM_p=0\) 就證明了 (1)。

由於條件 \(F(ik)=p\cdot H(\alpha,\beta)\) 必須由在各個行中\emph{齊次的}組成部分分別滿足，所以始終只需假定 \emph{\(F((ik))\) 在每一行中齊次，因而 \(F(\xi_{ik})\) 在每個指標中齊次}。在兩行的情形下，只有\emph{一個}行列式 \((12)\) 和相應的不定元 \(\xi_{12}\)。由所假定的齊次性，\(F=c\cdot\xi_{12}^{\varkappa}\) 而由 \[
        c\cdot(12)^{\varkappa}\equiv0\pmod p\quad[\text{關於 \(\alpha,\beta\) 恆等}]
\] 因為 \((12)\not\equiv0\pmod p\)［在 \(\alpha,\beta\) 中恆等］，總推出 \(c\equiv0\pmod p\)；故 \[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}],
\] 這證明了 (3)，從而證明了 (1)。

在三行的情形下，有行列式 \((12),(13),(23)\)，對應的不定元為 \(\xi_{12},\xi_{13},\xi_{23}\)。因此 \[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\] 設 \(F\) 在指標 \(1,2,3\) 中的次數分別為 \(\sigma_1,\sigma_2,\sigma_3\)。於是有方程組 \[
        \sigma_1=\tau_{12}+\tau_{13};\qquad
        \sigma_2=\tau_{12}+\tau_{23};\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\] 其唯一的反解為 \[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3);\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3);\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3);
\] 因此每個\emph{分別齊次的} \(F\) 至多含有\emph{一個}項，\(
        F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}},
\) 由此如上得到 (3) 成立，從而得到 (1)。

\noindent \emph{b) 四行 \(\alpha_i,\beta_i\) 的情形。} 出現六個不定元 \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\) 及其相應行列式；並且 \(\frN=(f_{12,34})\)。由於 \srcnumdisplay[3.6em]{(4)}{\xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN}
} \(\xi_{ik}\) 的每一個冪乘積模 \(\frN\) 都同餘於這樣一些冪乘積的整係數線性組合，在這些冪乘積中不出現乘積 \(\xi_{14}\xi_{23}\)。於是對每個多項式 \(F(\xi_{ik})\)，有 \srcnumdisplay[3.6em]{(5)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
} 其中 \(F_0\) 不含乘積 \(\xi_{14}\xi_{23}\)；\emph{\(F_0\) 稱為 \(F\) 的剩餘類的規範化多項式。} \NFolio{15}{149}這時，由於 (4) 是分別齊次的，分別齊次的 \(F\) 又對應於一個分別齊次的 \(F_0\)。

現在置 \srcnumdisplay[3.6em]{(6)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
} 其中 \(G\) 不含可被 \(\xi_{34}\) 整除的冪乘積；並且再置 \srcnumdisplay[3.6em]{(7)}{[G]_{(\xi_{i4}=\xi_{i3})}
        =K(\xi_{12},\xi_{13},\xi_{23}).
} 由 \[
        F((ik))\equiv0\pmod p\quad[\text{關於 \(\alpha,\beta\) 恆等}]
\] 按照 (5)，並顧及 (2)，現在推出 \srcnumdisplay[3.6em]{(8)}{F_0((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}];
} 由此通過特殊化 \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\)，按 (6) 和 (7) 得到 \[
        K((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}].
\] 因此由 a) 中已證明的結果，\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}],
\] 由此推出下面還需證明的結論：\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}].
\] 於是按 (6) 有 \[
        F_0(\xi_{ik})\equiv\xi_{34}\cdot F_1(\xi_{ik})\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}];
\] 而由於 \((34)\not\equiv0\pmod p\)［在 \(\alpha,\beta\) 中恆等］，由 (8) 又推出 \[
        F_1((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}];
\] 其中 \(F_1(\xi_{ik})\) 又是規範化的，並且在 \(\xi_{34}\) 中次數較低。有限次重複這個過程，因此得到 \[
        F_0(\xi_{ik})\equiv\xi_{34}^\lambda F_\lambda(\xi_{ik})\pmod p,
\] 其中 \(F_\lambda\) 在 \(\xi_{34}\) 中次數為零，因而由剛才證明的結果知其模 \(p\) 消失。於是得到 \srcnumdisplay[3.6em]{(9)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}],\quad\text{或}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{關於 \(\xi_{ik}\) 恆等}],
\end{array}
} \emph{這就證明了 (2) 的逆，從而證明了 \NFolio{15}{150}(1)}；同時是以關於 \(F_0(\xi_{ik})\) 的更強表述證明的\srcfn{1)}{這個更強表述意謂每個剩餘類只含有一個規範化多項式。}。

還需補充說明，由 \(K(\xi_{ik})\equiv0\pmod p\) 也推出 \(G(\xi_{ik})\equiv0\pmod p\)；也就是說，由 \(G(\xi_{ik})\not\equiv0\pmod p\) 也推出 \(K(\xi_{ik})\not\equiv0\pmod p\)；\emph{規範化只在歸納推理的這一部分中需要。} 因為在代換 \(\xi_{i4}=\xi_{i3}\) 下，\(G\) 的各個冪乘積並不消失，所以 \(K\) 的消失只能由於 \(G\) 中不同的冪乘積對應於 \(K\) 中相同的冪乘積；而這又只有在這些冪乘積僅僅相差指標 3 和 4 的互換時才可能發生。設例如這樣一個按假設已規範化的冪乘積為 \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\] 由於假定在每個指標中分別齊次，在某個 \(\xi_{ik}\) 中把 3 替換為 4 必須對應於在另一箇中把 4 替換為 3；因此可能相抵的項就會含有乘積 \(\xi_{14}\xi_{23}\) 而不是 \(\xi_{13}\xi_{24}\)，這被規範化排除了。完全同樣地，能夠與 \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\] 相抵的又只能是含有因子 \(\xi_{14}\xi_{23}\) 的項，而這同樣被規範化排除了。\emph{因此由 \(K(\xi_{ik})\equiv0\pmod p\) 也推出 \(G(\xi_{ik})\equiv0\pmod p\)。}

\noindent \emph{c) \(n\) 行 \(\alpha_i,\beta_i\) 的情形}現在可以通過完全歸納來處理，它是剛才處理的四行情形的嚴格推廣\srcfn{2)}{證明也仍適用於 \(n=3\)。}。首先我仍證明：對於每個多項式 \(F\)，有一個同餘式 \srcnumdisplay[3.6em]{(10)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}\quad [\text{關於 \(\xi_{ik}\) 恆等}],
} 其中 \(\frN=(f_{ik,rs})\)，而 \(F_0(\xi_{ik})\) 是規範化的。規範化規定如下：\emph{若 \(i,k,r,s\) 是四個不同指標且 \(i<k<r<s\)，則 \(F_0\) 不應含有乘積 \(\xi_{is}\xi_{kr}\)；也就是說，一個 \(\xi\) 的兩個指標不應都位於另一個的兩個指標之間。} \NFolio{15}{151}對於兩行和三行的情形，這種規範化還不構成任何限制，因而每個多項式都是規範化的；在四行的情形下，如已證明，每個剩餘類也存在一個規範化多項式。\emph{因此可以假定，對於 \((n-1)\) 行，每個剩餘類中規範化多項式的存在已經證明。}

把 \(F\) 中任意一個冪乘積寫成 \[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\] 其中 \(P\) 不再含指標 \(n\)。由假設，\(P\) 模 \(\frN\) 同餘於一個整係數的規範化多項式 \(P_0\)：\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\] 如果 \(P_0\) 不含任何這樣的 \(\xi_{rs}\)，使得對至少一個指標 \(i\)，這些 \(r,s\) 位於 \(i_\lambda\) 與 \(n\) 之間（\(i_\lambda<r<s<n\)），那麼規範化已經達到，因為對於來自 \(P_0\) 的任意兩個 \(\xi\) 的乘積，條件都已滿足。否則，設 \(i_\lambda\) 是這樣的一個指標，使 \(i_\lambda<r<s<n\)；並令 \(P_0^*\) 為 \(P_0\) 中含有 \(\xi_{rs}\) 的冪乘積。由於 \[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN}
\] 於是得到 \begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN},\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*} 其中 \(Q_0\) 和 \(R_0\) 又表示 \(Q\) 和 \(R\) 的剩餘類的規範化多項式；\(Q_0\) 和 \(R_0\) 由假設存在，因為 \(Q\) 和 \(R\) 不含指標 \(n\)；並且它們一定是整係數多項式，因為 \(Q\) 和 \(R\) 只是冪乘積。由於 \(i_\lambda<r<s<n\)，還得到 \[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\] \[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\] 所以從 \(P_0^*\) 過渡到 \(Q_0,R_0\) 時，這個差的和減小了；由於該和必然 \(\ge \sigma\)，對於每個冪乘積 \(P_0^*\)，這個過程經過有限步必須終止。於是得到 \[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\] 其中\emph{整係數}多項式 \(F_0(\xi_{ik})\) 必然是規範化的，否則差的和還可以繼續降低；這證明了 (10)。又因為按假設，對 \((n-1)\) 個指標，每個\emph{分別齊次的} \(F\) 都對應於一個\emph{分別齊次的}規範化 \(F_0\)，所給出的過程表明，對 \NFolio{15}{152}\(n\) 個指標也是如此；因此以下只涉及分別齊次的多項式。

如 b) 中一樣，我現在置 \srcnumdisplay[3.6em]{(11)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
} \srcfntext{1)}{對應於 (10) 和 (11) 的恆等式：\[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)\cdot F_1((ik))
        \] 一旦把兩行 \((n-1)\) 和 \((n)\) 替換為變量行 \(x,y\)，從而把 \((n-1,n)\) 替換為 \((xy)\)，就成為 Clebsch--Gordan 級數展開的一個類似物。但是，在 Clebsch--Gordan 那裡是按極式展開，而 \(F_0\) 的規範化對應於極式的「首項」，由此就能強制得到 Clebsch--Gordan 中並不成立的整係數性。不考慮整係數性時 \(f_{ik,rs}\) 構成 \(\frM\) 的一個基，這一已知證明正是藉助 Clebsch--Gordan 級數展開進行的（Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie, 第 132 頁）。} 其中 \(G\) 不含任何可被 \(\xi_{n-1,n}\) 整除的冪乘積；並且再置 \srcnumdisplay[3.6em]{(12)}{[G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik});
} 由規範化的定義可見，\(K\) 和 \(G\) 一樣，也是規範化的。

這時在 \(G\) 和 \(K\) 之間又有\emph{一一對應}；因為 \(G\) 中不同的冪乘積只有在僅僅相差指標 \(n\) 與 \((n-1)\) 的互換時，才可能對應於 \(K\) 中相同的冪乘積。設例如 \(G\) 在指標 \((n-1)\) 中次數為 \(\varrho\)，在指標 \(n\) 中次數為 \(\sigma\)，並設 \[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\] 是在 \(G\) 的一個冪乘積中與 \((n-1)\) 和 \(n\) 相連的指標，它們的個數必須為 \(\varrho+\sigma\)，因為由 (11) 不定元 \(\xi_{n-1,n}\) 不出現在 \(G\) 中。由於規範化，冪乘積因此具有形式 \[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\] 其中 \(P(\xi_{ik})\) 不再含指標 \(n\) 和 \((n-1)\)。每次把 \(n\) 與 \((n-1)\) 互換，當 \(i\ne j\) 時，就會給出因子 \(\xi_{in}\xi_{j,n-1}\) 且 \(i<j\)；於是 \(j,n-1\) 位於 \(i\) 與 \(n\) 之間，該項就不是規範化的。因此，\(G\) \emph{對固定的 \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\) 和固定的 \(P\) 只含一個}冪乘積，這證明了 \(G\) 中不同的冪乘積對應於 \(K\) 中不同的冪乘積。\srcnumdisplay[3.6em]{(13)}{\text{由 }K(\xi_{ik})\equiv0\pmod p\text{ 推出 }G(\xi_{ik})\equiv0\pmod p.
}

由 \[
        F((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}]
\] 按照 (10)，並顧及 (2)，現在得到 \srcnumdisplay[3.6em]{(14)}{F_0((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}]
} 由此通過特殊化 \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\) 按照 (11) 和 (12) 得到 \srcnumdisplay[3.6em]{(15)}{K((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}].
} 由於 \(K(\xi_{ik})\) \NFolio{15}{153}是規範化的並且只含有 \((n-1)\) 個指標，根據在 a) 和 b) (9) 中已證明的結果，由於 (15) 可以假設 \[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}]
\] 由此按 (13) 得到 \[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}].
\] 於是按 (11) 有 \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}F_1(\xi_{ik})\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}],
\] 而由於 \((n,n-1)\not\equiv0\pmod p\)［在 \(\alpha,\beta\) 中恆等］，由 (14) 也推出 \[
        F_1((ik))\equiv0\pmod p\quad [\text{關於 \(\alpha,\beta\) 恆等}];
\] 其中 \(F_1(\xi_{ik})\) 又是規範化的，並且在 \(\xi_{n-1,n}\) 中次數低於 \(F_0\)。有限次重複這個過程，因此得到 \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\] 其中 \(F_\lambda\) 在 \(\xi_{n-1,n}\) 中次數為零，因而由剛才證明的結果知其模 \(p\) 消失。由此得到 \srcnumdisplay[3.6em]{(16)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{關於 \(\xi_{ik}\) 恆等}]\quad \text{或}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{關於 \(\xi_{ik}\) 恆等}].
\end{array}
} 這就證明了 (2) 的逆，從而證明了 (1)；同時也證明了歸納推理中所使用的關於 \(F_0(\xi_{ik})\) 的更強斷言在 \(n\) 個指標的情形下也成立，因而普遍有效。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,4. 有限群的整係數不變量的有限性.}\end{center}\nopagebreak[4]\par\smallskip

我在短文「Der \NFolio{15}{154}Endlichkeitssatz der Invarianten endlicher Gruppen」\srcfn{1)}{\emph{Math. Ann.} 77, 第 89 頁 (1915).} 中給出的初等的有限性證明，藉助 §\,1 的特殊有限性定理 III 和 IV，可以加強到整係數的情形；而通常依靠 Hilbert 模基定理的證明並不給出這種整係數性。因為即便使用整係數模基，也只給出一種表示，其中在分母中出現整數 \(h\)（群的階）的任意高次冪。

我全篇沿用上述短文的記號。設有限群 \(\frH\) 由 \(h\) 個行列式不為零的線性變換 \(A_1,\ldots,A_h\) 組成，\srcfn{2)}{只需假設 \(\frH\) 與一個抽象有限群單同構；也就是說，如果 \(A\) 中某個變換的行列式為零，則 \(\frH\) 應與一個群 \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\) 相似，其中 \(\mathfrak{G}\) 的代換的行列式都不為零。但在此情況下，\(\frH\) 的不變量與 \(\mathfrak{G}\) 的不變量相一致，因此行列式不為零的條件實際上並不限制一般性。} 其中 \(A_k\) 表示線性變換 \[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] 或簡寫為 \((x^{(k)})=A_k(x)\)。於是群 \(\frH\) 把元素為 \(x_1,\ldots,x_n\) 的行 \((x)\) 變為元素為 \(x_1^{(k)},\ldots,x_n^{(k)}\) 的各行 \((x^{(k)})\)。係數 \(a_{i\nu}^{(k)}\) 假定為\emph{代數整數}；這並不限制一般性，因為根據 J. Schur 的一個定理\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. 定理 VII. \emph{Math. Ann.} 71, 第 355 頁 (1912).}，每一個線性變換有限群都相似於一個群，使其中的 \(a_{i\nu}^{(k)}\) 成為代數整數。

所謂群的\emph{整係數（絕對）不變量}，是指 \(x_1,\ldots,x_n\) 的一個這樣的整有理函數，其係數為\emph{由 \(a_{i\nu}^{(k)}\) 導出的代數數域} \(\frK\) \emph{中的整數}，並且在施加 \(A_1,\ldots,A_h\) 時恆等不變。因此對於這樣的不變量 \(f(x)\) 有 \srcnumdisplay[3.6em]{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
} 反過來，\(h\) 行量 \((x^{(k)})\) 的每一個整係數對稱函數也成為該群的一個整係數不變量。

現在令 \(\omega_1,\omega_2,\ldots,\omega_\varrho\) \NFolio{15}{155}表示 \(\frK\) 的所有整數的一個基，於是每個不變量都可表示為 \[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\] 其中 \(f_1(x),\ldots,f_\varrho(x)\) 有有理整數係數。於是由 (1) 得到 \[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\] 這裡各個和是 \(h\) 行量 \((x^{(k)})\) 的對稱函數，並且具有有理整數係數；於是根據定理 III，它們可以通過這些行量的有限多個有理整數係數的對稱函數，以有理整數係數整有理地表示。根據上面所述，這些基函數 \(I_1(x),\ldots,I_\sigma(x)\) 成為該群的整係數不變量，一般具有\emph{代數整數}係數，因為 \(\frH\) 並不一定與 \(A\) 一起包含所有代數共軛的變換。

因此有一個表示 \srcnumdisplay[3.6em]{(2)}{h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
} 其中 \(G_1,\ldots,G_\varrho\) 有有理整數係數。

現在令 \(w_1,\ldots,w_\varrho\) 為不定元，並使 \[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\] 遍歷所有這樣的關於 \(w\) 的線性型，它們通過代換 \(w_i=\omega_i/h\) 對應於表示 (2) 中的不變量 \(f(x)\)；於是由 Hilbert 關於整係數模基的定理得到 \srcnumdisplay[3.6em]{(3)}{L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
} 其中 \(A_i\) 有有理整數係數；並且由於所有 \(L\) 對 \(w\) 都是線性的，\(A_i\) 不再含 \(w\)。如果通過代換 \(w_i=\frac{\omega_i}{h}\)，這些 \(L_1,\ldots,L_\tau\) 對應於不變量 \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\)，則 (3) 經此代換變為 \srcnumdisplay[3.6em]{(4)}{f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
} 這個表示 (4) 說明，\(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \emph{構成群 \(\frH\) 的所有整係數不變量的一個基，使得每個不變量都可通過這有限多個不變量，以有理整數係數整有理地表示。}

如果特別地，群 \(\frH\) \NFolio{15}{156}具有如下性質：它與每個變換 \(A\) 一起還包含所有具有代數共軛數係數的 \(A',A'',\ldots\)，那麼 \(h\) 行 \((x^{(k)})\) 的有理整數係數的對稱函數成為 \(x\) 的具有\emph{有理整數}係數的函數；特別地，對稱函數的基函數也如此。因此，如果限於具有\emph{有理整數}係數的不變量 \(f(x)\)，則基函數 \[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\] 也有有理整數係數。所以，在這個特殊的、對群 \(\frH\) 一般並不滿足的假設下，整係數有限性對於有理整數係數不變量的子領域也成立。

\makeatletter\tagsleft@false\makeatother

\PaperStart{16}{1920}{關於型的理論中的級數展開}\NFolio{16}{25}
\setcounter{footnote}{0}
\relax
\begin{center}
{\large 關於型的理論中的級數展開}\\[0.5em]
\textbf{（對論文「Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen」（Math. Ann. 77，第 93 頁）第 III 節的補充與更正。）}\\[0.65em]
作者\\[0.25em]
埃米·諾特（哥廷根）\\[0.65em]
Math. Ann. 81 (1920)，第 25--30 頁
\end{center}

所謂「型的理論中的級數展開」，眾所周知，一方面是指 Clebsch--Gordan 級數展開的推廣------也就是說，把一個含有兩個二元系列的型，按這兩個系列的行列式的冪展開，其中係數是隻含\emph{一個}變量系列的型的極式，或者等價地說，在應用 $\Omega$ 過程時消失------推廣到任意多個系列、每個系列含 $n$ 個變量的型；另一方面，作為在「線叢座標」 $t_{ik}$ 情形出現的正規型的推廣，是指對同時含有不同級的量 $t_i, t_{ik}, t_{ikl}\ldots$ 的型按正規型所作的展開。不過，這第二種展開可以由第一種通過不變微分過程得到，這首先是 Mertens 和 Deruyts 完成的。\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, 第 IIa 部 (1889))，處理四元情形。一般正規型見 J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892)。在不知道這篇工作的情況下，我緊密依循 Mertens，在論文: Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910) 的 §\,7 中給出了一般的按正規型的展開。}

第一種的各種展開，正如例如在 Math. Ann. 77 前引文 III 中簡略勾畫的那樣，都作為如下展開的推論而出現：把一個由 $n$ 個系列、每個系列含 $n$ 個變量組成的型，按這些系列的行列式的冪展開，其係數是\emph{只含 $(n-1)$ 個系列的型的極式，而這些型本身又由初始型通過取極式和 $\Omega$ 過程導出}。\srcfn{2)}{參見前引文的文獻說明。此後又有一篇同樣基於形式方法的論文發表: Schouten, Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), 第 1481 頁.} 原始的 Clebsch--Gordan \NFolio{16}{26}展開 $(n=2)$ 還更進一步：其中出現的特殊的極化過程被\emph{明顯地}給出，甚至包括數值係數。

我現在想給所指出的那篇短文------在那裡，級數展開較為概念性地被理解為線性型族的問題------補充的，是一種精確到數值係數的\emph{顯式表示}；它由 E. Fischer\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).} 關於一般模系的研究作特殊化而得到。

通向這種歸入的，是對 $t_{ik}$ 中正規型的解釋。事實上，如果把「線叢座標」 $t_{ik}$ 替換為「線座標」 $
        p_{ik}=(x_i y_k-x_k y_i),
$ 那麼由於 $p_{ik}$ 之間存在恆等關係，一個型 $F(p_{ik})$ 的表示就不再唯一。如果要求 $F$ 的係數之間滿足與 $F$ 中出現的 $p_{ik}$ 的冪乘積之間相同的線性關係，就可以取得唯一性。\srcfn{4)}{參見 Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, §\,4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872).} 因而對於這個正規型 $\Phi$ 有: \srcnumdisplay[4.0em]{[1]}{\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[\text{關於 }x,y\text{ 恆等}],\quad\text{或}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}} 其中 $M$ 表示 $p_{ik}$ 之間所有恆等關係所成的模，也就是說，它由所有這樣的型 $G(t_{ik})$ 組成：$G(p_{ik})$ 在 $x,y$ 中恆等地消失。$\Phi(t_{ik})$ 是線叢座標中的「正規型」，而 $M$ 的基函數則成為 $t_{ik}$ 中的二次型。對這些基函數的因子反覆施行這一過程，就得到完整的級數展開。當 $t_i,t_{ik},t_{ikl},\ldots$ 同時出現時，也有相應的考察。

\protect\Example{20}按照類似的思路，也可以把按極式的展開加以歸約。例如，在一個型 $F(x,y,z)$ 中，把三個三元系列 $x=(x_1,x_2,x_3),y,z$ 替換為只由其中兩個線性組成的系列 $\xi,\eta,\zeta$，例如 $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$，那麼 $F(\xi,\eta,\zeta)$ 的表示又不再唯一。仍然可以規定，係數之間滿足與 $F$ 中出現的 $\xi,\eta,\zeta$ 的冪乘積之間相同的線性關係。由於在這裡所有恆等關係所成的模 $M$ 以三個系列的行列式 $\Delta=(xyz)$ \NFolio{16}{27}為基函數（前引文 III，引理 a)），所以這裡代替 [1] 出現的是：\srcnumdisplay[4.0em]{[2]}{\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[\text{關於 }x,y\text{ 恆等}],\quad\text{或}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}} 可以看出，$\Phi$ 由取極式而產生（參見前引文公式 (2)）；完整的級數展開又由迭代得到。

因此，在這兩種情形中，正規型 $\Phi$ 的形成都從屬於如下問題：若在 $F(z)$ 中把不定元 $z_i$ 替換為參數 $\xi$ 的多項式 $f_i(\xi)$，使得表示 $F(f_i(\xi))$ 因而不再唯一，則應通過要求係數之間滿足與 $F$ 中出現的 $f_i(\xi)$ 的冪乘積之間相同的線性關係來確定唯一性。於是有 \srcnumdisplay[4.0em]{[3]}{\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\text{關於 }\xi\text{ 恆等}],\quad\text{或}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}} 其中 $M$ 表示 $f_i(\xi)$ 之間所有恆等關係所成的模。

對於這個正規型 $\Phi(z)$，E. Fischer 在所引論文的 §\,11, I 中給出了精確到數值係數的\emph{顯式}展開，而且是藉助線性運算給出的。同時，他在導言 III 和 §\,6 II 中，也對屬於 $M$ 的差 $F-\Phi$ 給出了同一意義下的顯式表達；這裡假定已經知道一個模基。又通過在 §\,11 II 中合併這些展開，他於是用一個顯式表示替換了公式 [3]。這裡仍未解決的數值係數問題，按照同一論文的 §\,12，等同於確定線性運算的特徵值和特徵函數（公式 82）。

現在我在 1. 中把 Fischer 的公式特殊化到按極式的級數展開的情形，並由此通過迭代得到級數展開。確定 $\Phi$ 的運算由此變成\emph{確定的}極化過程，這比上面給出的、迄今已知的表述要精確得多。在確定 $F-\Phi$ 的運算中，乘以行列式 $\Delta$ 與 $\Omega$ 過程混合地出現。為了得到通常的非顯式形式，還必須注意到 $\Omega\Delta$ 可以用極化過程來表示。

這裡還應補上一條修正。在前引文中（第 101 頁，自上第 6 行），我曾無意中把恆等變換 $\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ \NFolio{16}{28}當作普遍有效；但它只在二元領域中成立。我因而從給出 [2] 中正規型 $\Phi$ 表達式的基本公式 (2) 過渡到了級數展開 (3)。因此，那裡的考察只給出公式 (2)，並作為其特殊情形給出約化定理 (1)；但由於缺少差 $F-\Phi$ 的顯式表達，它們不足以論證級數展開。

在 2. 中，我同樣通過專門化得到 [1] 的正規型 $\Phi(t_{ik})$；更一般地，得到正規型 $\Phi(t_i,t_{ik},t_{ikl},\ldots)$，這導向已知的顯式公式。不過，由於建立完整的級數展開需要知道 $M$ 的一個模基，這裡不變量理論的道路（參見所引文獻）更為可取；它不需要這種知識，而反過來通過級數展開給出一個模基。

1. 按 Fischer, §\,11（公式 (19) 及以下各行），[3] 的正規型 $\Phi(z)$ --- 在那裡記為 $N(\zeta)$ --- 由下式給出: \srcnumdisplay[4.0em]{[4]}{\Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),} 其中常數 $a_1\ldots a_r$ 屬於 $f(\xi)$ 的係數領域，並且只依賴於 $F(z)$ 的次數；算子 $S$ 由下式定義：\srcnumdisplay[4.0em]{[5]}{\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}} \srcfntext{5)}{參見公式 (75)。在 [3] 的情形中，求和 $\alpha$ 遍歷所有 $p$ 維的冪乘積，因而 (75) 專門化為 [5]。} 如果在 [2] 中把 $F$ 看作僅關於 $z$ 的 $p$ 維型，那麼 $f_i(\xi)$ 特殊化為 $\lambda_1x_i+\lambda_2y_i$；因此得到: \[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y);\quad
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\] 或寫成極化過程的形式（參見前引文 II, 2 和 3；縮寫記號亦同）: \srcnumdisplay[4.0em]{[6]}{SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p F(x,y,z),} \emph{通過} [4] \emph{和} [6]，\emph{所要求的} $\Phi(x,y,z)$ \emph{的顯式表達就給出了}；同時 $\Phi(x,y,z)$ 歸入開頭提到的一般型（前引文 (2) 中的 $\sum PH$）--- 即只依賴於兩個系列、並由 $F$ 通過極化過程得到的表達式的極式。尚未確定的係數 $a_i$ 是有理數，因為這裡 $f_i(\xi)$ 具有有理整數的數值係數。若把 [2] 寫成 \srcnumdisplay[4.0em]{[2a]}{F=\Phi+\Delta F_1,} 則由 Fischer 在導言 III 和 §\,6 II（第 41 頁）給出的公式特殊化得到 \srcnumdisplay[4.0em]{[7]}{F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],} \srcfntext{6)}{Kerim 在其即將出版的 Erlangen 博士論文中，將這個專門化公式用於「慣性型」。} 其中 $\alpha_i$ \NFolio{16}{29}又是隻依賴於 $F$ 的次數的有理數。

迭代導致: \[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\] 其中每一個 $\Phi_i$ 都是對應於 $F_i$ 的正規型。由於 $F_i$ 在 $z$ 中的次數為 $(p-i)$，由 [4] 和 [6] 得: \srcnumdisplay[4.0em]{\vspace*{1.45em}[8]}{\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i;\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}F_i.
\end{gathered}} 對應於公式 [7] 有 \[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{並由迭代得}
\] \srcnumdisplay[4.0em]{[9]}{\begin{gathered}
{}=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F\\
(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\end{gathered}} \emph{藉助} [8] \emph{和} [9]，\emph{展開} \[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p
\] \emph{已經達到上述意義下的顯式表示。}

若對 [7] 應用恆等變換 $\Omega\Delta F=PF$，其中 $P$ 表示極化過程，\srcfn{7)}{例如參見 F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, 公式 (5)。} 那麼，因為這些過程與 $\Omega$ 過程可交換，就得到已知公式 \[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF,
\] 由此結合 [8] 或前引文的考察，便得到級數展開的已知表述，例如前引文 (3) 中的形式。如果處理的是 $n$ 個系列、每個系列含 $n$ 個變量，$x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$，那麼相應地有 $
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
$ 並且 $\Delta$ 與 $\Omega$ 也應按 $n$ 個系列來定義。

2. 對於 $F(t_i,t_{ik},t_{ikl},\ldots)$ 的正規型，函數 $f_i(\xi),f_{ik}(\xi),\ldots$ 由一系列、二系列、一直到 $(n-1)$ 系列的行列式給出: \[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\] 於是，作為 [5] 的專門化，得到: \[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr);\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\] 其中 $\lambda_1,\lambda_2\ldots$ 表示在 $t_i,t_{ik},\ldots$ 中的次數。

\NFolio{16}{30}由不變量理論的考察（因為 $F$ 的所有關於係數為線性的不變量，都可以由 $F$ 和來自 $M$ 的型線性組合而成，所以特別地，不屬於 $M$ 的 $SF$ 也是如此）\srcfn{8)}{這可例如由我所引論文 「Zur Invariantentheorie der Formen von $n$ Variabeln」 的 §\,6 和 §\,7, 2. 得出。} 在這裡得到同餘 $\Phi\equiv a_1SF\modu{M}$；並且由於正規型的性質，由此代替 [4] 得到簡單關係 \srcnumdisplay[4.0em]{[10]}{\Phi=a_1SF=a_1S\Phi.} 第二個等式成立，是因為應用 $S$ 會使來自 $M$ 的每一個型消失。公式 [10] 表明正規型 $\Phi$ 本身同時也是特徵函數；而且按照上面的不變量理論的考察，並不存在其他同時又是 $F$ 的不變量的特徵函數（關於 [10]，參見 Deruyts，公式 (10) 和 (10')）。

\begin{center}
\textbf{更正。}
\end{center}

1. 在論文 「Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen」 (Math. Ann. 77) 中，第 121 頁自上第 8 行、自上第 9 行和自下第 11 行，域 $(H,Y)$ 應替換為「域 $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$，其中 $Y',\ldots,Y^{(\lambda_0-1)}$ 表示 $Y$ 關於 $H$ 的共軛。」相應地，第 120 頁自上第 5 行以及第 121 頁自上第 9 行，$(H,y)$ 應替換為 $(H,y,y',\ldots,y^{(\lambda_0-1)})$。

2. 在論文 「Gleichungen mit vorgeschriebener Gruppe」 (Math. Ann. 78) 中，在 Hilbert 不可約性定理的表述裡------第 222 頁自下第 3 行------代替「數域 $\Omega$」，更準確地必須說：「\emph{有限代數}數域 $\Omega$」；Ostrowski 先生向我指出了這一點。事實上，例如相對於\emph{所有}代數數的域，任何一個具有代數數係數的方程的群都是恆等群。--- 相應地，在導言中，「任意有理性領域」應理解為一個有限代數數域，還可以向其添加有限多個參數，或者理解為這樣產生的中間域之一。

\begin{center}
（1919 年 9 月接受。）
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{關於在戰爭中陣亡的 K. Hentzelt 的一篇消去理論論文}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{第 11 次會議，1921 年 9 月 23 日，星期五，上午 11 時。}\\
（主席：Loewy。）
\end{center}

\begin{center}
\textbf{1. E. Noether：關於在戰爭中陣亡的 K. Hentzelt 的一篇消去理論論文}
\end{center}

Kurt Hentzelt 自 1914 年 10 月在 Dixmuiden 前線失蹤，必須被列入死者之中。他留下的 Erlangen 博士論文------結構上毫無缺口，但表述得幾乎無法理解------的最重要部分，我不久將以自由改寫的形式在 Mathematische Annalen 上發表。

這裡討論的是\emph{消去理論的一般問題}：確定由多項式組成的一個理想 $\mathfrak M$ 中所有多項式的公共零點。如果預先對變量施以一個帶不定係數的線性變換，那麼主要結果可以表述如下：

\emph{可以唯一地給理想 $\mathfrak M$ 指派一個結式型：$
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots R^{(i)}(x_i\ldots x_n)\ldots R^{(n)}(x_n)\equiv 0(\mathfrak M)$ 使得 $R_{\mathfrak M}$ 對 $\mathfrak M$ 的所有零點並且僅對這些零點消失。如果 $\mathfrak N$ 是 $\mathfrak M$ 的一個因子，並且 $R_{\mathfrak N}$ 與 $R_{\mathfrak M}$ 相同，那麼 $\mathfrak N$ 與 $\mathfrak M$ 本身也相同。}

該定理的第二部分表明，結式型給出的零點帶有\emph{特徵性的重數}。它基於以下事實：可以把 $\mathfrak M$ 看作 $x_1,\ldots x_{i-1}$ 的冪乘積的線性型模；於是，在把 $x_{i+1},\ldots x_n$ 添加到係數領域之後，$R_{\mathfrak M}$ 的各個因子 $R^{(i)}(x_i\ldots x_n)$ 就成為相應的「基本模」關於此模的範數。如果引入抽象理想論，則可得到如下解釋：若 $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$ 是 $\mathfrak M$ 分解為準素理想 $\mathfrak Q_\lambda$ 的一個分解，而 $\mathfrak L$ 是 $\mathfrak Q$ 的補，那麼理想 $\mathfrak Q$ 對應於 $R^{(i)}(x_i\ldots x_n)$ 的一個準素因子 $Q^{(i)}(x_i\ldots x_n)$；它在上面所指出的意義下表示 $\mathfrak L$ 關於 $\mathfrak Q$ 的範數。

\PaperStart{19}{1921}{環領域中的理想論}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 環領域中的理想論}\par
\vspace{0.7em}
作者\par
\vspace{0.25em}
埃米·諾特（哥廷根）\par\smallskip\emph{Math. Ann. 83 (1921)，第 24--66 頁}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries 目錄。}
\end{center}
\noindent \Historic{19-0}{引言。}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{§\,1. \textbf{環領域，理想，有限性條件。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{§\,2. \textbf{把一個理想表示為有限多個不可約理想的最小公倍數。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{§\,3. \textbf{兩個不同的不可約理想分解中分量個數的相等性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{\protect\Example{78}§\,4. \protect\Example{77}\textbf{準素理想。兩個不同的不可約理想分解中相伴素理想的唯一性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{§\,5. \textbf{把一個理想表示為最大準素理想的最小公倍數。相伴素理想的唯一性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{§\,6. \textbf{把一個理想唯一地表示為相對素-不可約理想的最小公倍數。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{§\,7. \textbf{孤立理想的唯一性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{§\,8. \textbf{把一個理想唯一地表示為互素-不可約理想的乘積。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{§\,9. \textbf{將研究擴展到模。不可約模分解中分量個數的相等性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{§\,10. \textbf{多項式領域的特殊情形。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{§\,11. \textbf{數論和微分表達式理論中的例子。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{§\,12. \textbf{初等因子理論中的例子。}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}引言。}\end{center}\nopagebreak[4]
\NFolio{19}{25}本文的內容是把有理整數的分解定理、以及代數數域中理想的分解定理，\emph{轉移到任意整環中的理想，並更一般地轉移到環領域中的理想}。為了理解這種轉移，先把有理整數的分解定理用一種稍微不同於通常表述的形式寫出。

若在 \[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\] 中，把素數冪 $q_i$ 看作分解的分量，那麼這些分量具有以下特徵性質。

1. 它們\emph{兩兩互素}；但沒有一個 $q$ 可以表示為兩兩互素的數的乘積，因此在這個意義下有不可約性。由兩兩互素還推出，乘積 $q_1\cdots q_\sigma$ 等於最小公倍數 $[q_1\cdots q_\sigma]$。

2. 任意兩個分量 $q_i$ 和 $q_k$ 是\emph{相對素的}；也就是說，若 $b\cdot q_i$ 可被 $q_k$ 整除，則 $b$ 可被 $q_k$ 整除。在這個意義下也有不可約性。

3. 每個 $q$ 都是\emph{準素的}；也就是說，若乘積 $b\cdot c$ 可被 $q$ 整除，而 $b$ 不可被整除，則 $c$ 的某個冪\footnote{如果這個冪總是一次冪，那麼眾所周知，所涉及的就是素數。} 可被整除。此外，該表示是由\emph{最大準素分量}給出的表示，因為兩個不同的 $q$ 的乘積不再是準素的。就分解為最大準素分量而言，$q$ 也是不可約的。

4. 每個 $q$ 都是\emph{不可約的}，其意義是它不能表示為兩個真因子的最小公倍數。

這些準素數 $q$ 與素數 $p$ 的聯繫在於：對每個 $q$，有一個且（除符號外）僅有一個 $p$，它是 \protect\Example{99}$q$ 的因子，並且它的某個冪可被 $q$ 整除：即相伴素數。若 $p^\varrho$ 是這種冪中最低的一個--$\varrho$ 是 $q$ 的指數--，則在這裡特別有 $p^\varrho$ 等於 $q$。\emph{唯一性定理}於是可表述如下：

\emph{把一個有理整數分解為不可約的最大準素分量 \protect\Example{79}$q$ 時，在兩個不同分解中，分量的個數、相伴素數（差一個符號不計）以及指數都相同。由於 $p^\varrho=q$，由此還推出 $q$ 本身也相同（差一個符號不計）。}

由符號帶來的不定性，眾所周知，在不考慮數本身而考慮由它們導出的理想（所有可被 \NFolio{19}{26}$a$ 整除的數）時便被消除；於是這個表述同樣適用於（有限）代數數域的理想分解為素理想冪的唯一分解。

下面將以一個一般環領域為基礎（§\,1），它只須滿足如下的\emph{有限性條件}：該領域的每個理想都有一個有限理想基。因為若無這樣的有限性條件，就未必存在不可約理想和素理想；\emph{全體代數整數}所成的領域就說明了這一點，在其中\emph{不存在分解為素理想的分解}。

結果表明，與分量 $q$ 的四個特徵性質相對應，一般\emph{存在四種分開的分解，它們每次都通過進一步分裂而一個由另一個產生}。其中，分解為互素-不可約理想時涉及的是乘積表示；其餘三種分解則是作為最小公倍數的約化（§\,2）表示。準素理想------不可約理想也都是準素的------與相伴素理想之間的\emph{聯繫}也保持不變：對每個準素理想 $\ideal Q$，唯一確定一個相伴素理想 $\ideal P$，它是 $\ideal Q$ 的因子，並且它的某個冪可被 $\ideal Q$ 整除。若 $\ideal P^\varrho$ 是這種冪中最低的一個--$\varrho$ 是 $\ideal Q$ 的指數--，那麼在這裡 $\ideal P^\varrho$ 卻不必與 $\ideal Q$ 相同。\emph{唯一性定理}於是表述如下：

\emph{分解 1 和 2 是唯一的；在兩個不同的分解 3 或 4 中，分量個數和相伴素理想相同}\footnote{大概除此以外，指數也相同，更一般地，對應分量還同構。}\emph{；在分量中出現的孤立理想（§\,7）唯一確定。}

為了證明分解定理，首先從有限性條件推出「有限鏈定理」，這個定理最早由 Dedekind 對有限數模提出；由此導出每個理想作為有限多個不可約理想的最小公倍數的表示 4。通過改造分量可約性的概念，可以由此得到基本的\emph{關於分解為不可約理想的分解 4 的唯一性定理}。再通過每次合併有限多個分量，便上升到其餘分解；這些分解的唯一性定理於是作為唯一性定理 4 的推論得到。

\protect\Example{66}\NFolio{19}{27}最後還將證明（§\,9），在更弱假設下，表示為有限多個不可約分量仍然成立；環領域的交換性並非必要，而且只需考慮關於該領域的一個模來代替理想。在這個更一般的情形下，兩個不同分解中分量個數相等仍然成立；而素與準素的概念則依賴於交換性和理想概念。相反，互素概念對非交換領域中的理想仍然有效。

四種分開的分解確實出現的最簡單環領域，是所有以任意複數為係數的 $n$ 個變量的多項式的領域。在這裡，各個分解可以通過代數簇的性態作非有理的解釋；而相伴素理想的唯一性定理，對應於消去理論的基本定理，即代數簇可唯一分解為不可約代數簇。其他例子由所有由多項式構成的有限整環給出（§\,10）。不過即使是全體偶數的簡單領域，更一般地說全體可被一個固定數整除的數的領域，也已經給出了部分分開的分解的例子（§\,11）。非交換領域中的理想論的一個例子由初等因子理論提供（§\,12），在那裡存在分解為不可約理想、相應地分解為不可約類的唯一分解。這些不可約類完全刻畫初等因子的不可約組成部分；對於通常的初等因子理論失效的領域，它們也許可以看作初等因子的等價物。

關於已有文獻，需要說明如下。對於具有任意復係數或整數係數的多項式領域，分解為最大準素理想是由 Lasker 給出的，並由 Macaulay 在若干方面進一步推進。\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), 第 20 頁, 定理 VII 和 XIII。--- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), 第 66 頁.} 二者都依賴消去理論，因此使用了一個多項式能唯一表示為不可約多項式乘積這一事實。實際上，理想的分解定理獨立於這個假設；代數數域中的理想論已經使人預料到這一點，而本文則證明了它。在 Lasker 和 Macaulay 那裡，準素理想也是以消去理論中的概念為基礎來定義的。

\NFolio{19}{28}分解為不可約理想以及分解為相對素-不可約理想，在文獻中似乎即使對於多項式領域也未被注意到；只有 Macaulay 處有一條關於孤立準素理想唯一性的說明。

分解為互素-不可約理想，是 Schmeidler\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), 第 29 頁.} 對多項式領域給出的，其中使用了消去理論來證明有限性。不過這裡的唯一性定理只對理想類表述，而不是對理想本身表述。後一種唯一性定理出現在一篇合著論文中，\footnote{E. Noether--W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), 第 1 頁.} 其中討論的是非交換多項式領域中的理想。那裡只使用有限理想基，因此定理和方法對一般環領域仍然成立；藉助本文，可以在個數相等方面把它們加強（§\,11）。這些研究是對上述兩篇論文所依據的概念形成的強烈推廣和進一步發展。兩篇論文的本質是從表示為最小公倍數過渡到剩餘類系統的加法分解。這裡為了表述簡單起見，仍然停留在最小公倍數上；於是與加法分解相對應的，是把可約性的概念改造成補的一個性質（§\,3）。不過，根據本質上對應於那篇合著論文的考慮，所有列出的定理也都可以看成剩餘類系統及某些子系統的加法分解定理。這個剩餘類系統形成一個與最初作為基礎的環同樣一般的環；事實上，任意環都可以看成某個理想的剩餘類系統，這個理想對應於環元素之間全部恆等關係；或者，也可以看成這些關係的一個子系統的剩餘類系統，只要把其餘關係也看作在該領域中已經滿足。

這個說明也給出了 Fraenkel 論文的位置。\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), 第 139 頁。Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), 第 121 頁。} Fraenkel 考察滿足若干限制條件的環的加法分解（正則元素的存在、除以這些元素、可分解性條件）；這些條件使得對於相應的理想，四種分解重合。由於這種重合，他的有限性條件------理想只應有有限多個真因子，而他有時又部分地放棄這一條件------也不比我們的條件更強。Fraenkel \NFolio{19}{29}的出發點，是由他的論文那些不同的、本質上代數的目標所決定；然後他通過代數擴張達到限制條件較少的更一般的環。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{環領域，理想，有限性條件。}
\end{center}\nopagebreak[4]

\textbf{1.} 作為基礎的領域 $\Sigma$ 應當是在抽象定義下的（交換）\emph{環}\footnote{這個定義取自 Fraenkel 的任教資格論文，省去了他的限制條件 6、I 和 II；為此必須把加法交換律包括進來。因此，這些就是定義一個域的各條定律，只是省去了乘法的可逆性。}；也就是說，$\Sigma$ 由一個元素系統 $a,b,c,\ldots,f,g,h,\ldots$ 組成，其中把一個滿足通常條件的關係定義為\emph{相等}；並且在其中，由兩個運算（結合方式）--\emph{加法}和\emph{乘法}--總能從任意兩個環元素 $a$ 和 $b$ 唯一地得到第三個元素，分別作為和 $a+b$ 以及積 $a\cdot b$。這個環以及除此以外完全任意的運算，必須滿足以下定律：
\begin{enumerate}
\item \emph{加法結合律：$(a+b)+c=a+(b+c)$。}
\item \emph{加法交換律：$a+b=b+a$。}
\item \emph{乘法結合律：$(a\cdot b)\cdot c=a\cdot(b\cdot c)$。}
\item \emph{乘法交換律：$a\cdot b=b\cdot a$。}
\item \emph{分配律：$a\cdot(b+c)=a\cdot b+a\cdot c$。}
\item \emph{無限制且唯一的減法定律。} 在 $\Sigma$ 中存在唯一的元素 $x$ 滿足方程 $a+x=b$。（記作 $x=b-a$。）
\end{enumerate}
由這些性質推出零元的存在；但環不必有單位元；並且兩個元素的乘積可以為零，而任一因子都不為零。若一個環中乘積為零總推出某個因子為零，並且此外還具有單位元，則稱這樣的環為\emph{真正的整環}。對於有限和 $a+a\ldots+a$，我們引入通常的縮寫記號 $na$；這裡整數 $n$ 只應看作縮寫符號，而不是環元素，並且由 $a=1\cdot a$、$na+a=(n+1)a$ 遞歸地定義。

\textbf{2.} 在 $\Sigma$ 中，所謂一個\emph{理想} $\ideal M$\footnote{理想用大德文字母表示。$\ideal M$ 是為了讓人想起多項式中的理想這一例子；這個理想通常稱為「模」或型模。順便說，§§\,1--3 只使用模的性質，而不使用理想性質；參見 §\,9。}，是指 $\Sigma$ \NFolio{19}{30}中滿足以下兩個條件的元素系統：
\begin{enumerate}
\item \emph{$\ideal M$ 與 $f$ 一起還包含 $a\cdot f$，其中 $a$ 是 $\Sigma$ 的任意元素。}
\item \emph{$\ideal M$ 與 $f$ 和 $g$ 一起還包含差 $f-g$}；因此與 $f$ 一起，對每個整數 $n$ 還包含 $nf$。
\end{enumerate}
若 $f$ 是 $\ideal M$ 的元素，我們照常用 $f\equiv0(\ideal M)$ 表示，並說 \emph{$f$ 可被 $\ideal M$ 整除}。若 $\ideal N$ 的每個元素同時也是 $\ideal M$ 的元素，因而可被 $\ideal M$ 整除，我們說：\emph{$\ideal N$ 可被 $\ideal M$ 整除}；用符號寫作：$\ideal N\equiv0(\ideal M)$。若 $\ideal M$ 含有不同於 $\ideal N$ 的元素，因而反過來不被 $\ideal N$ 整除，則稱它為 $\ideal N$ 的\emph{真因子}。由 $\ideal N\equiv0(\ideal M)$；$\ideal M\equiv0(\ideal N)$ 推出 $\ideal N=\ideal M$。

其他熟知的概念也逐字保留。兩個理想 \protect\Example{40}$\ideal A$ 和 $\ideal B$ 的\emph{最大公因子}--$\ideal D=(\ideal A,\ideal B)$--指的是所有可表示為 $a+b$ 形式的元素的全體，其中 $a$ 遍歷 $\ideal A$ 的所有元素，$b$ 遍歷 $\ideal B$ 的所有元素；$\ideal D$ 又是一個理想。同樣，無窮多個理想的最大公因子------$\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$------定義為所有這樣的元素 $d$ 的全體，它們可表示為每次有限多個理想的元素之和：$d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$；這裡 $\ideal D$ 也仍然是一個理想。

特別地，若理想 $\ideal M$ 含有有限多個元素 $f_1,f_2,\ldots,f_\varrho$，使得 \[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{即}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\] 對於每個 $f\equiv0(\ideal M)$ 都成立，其中 $a_i$ 是\emph{環領域}中的量，$n_i$ 是整數，那麼 $\ideal M$ 稱為\emph{有限理想}；$f_1,\ldots,f_\varrho$ \protect\Example{45}稱為一個\emph{理想基}。

下面我們只以\emph{滿足有限性條件的環 $\Sigma$ 為基礎：$\Sigma$ 中的每個理想都是有限的，因此具有一個理想基。}

\textbf{3.} 從有限性條件直接推出支撐以下所有考察的結果。

\textbf{定理 \protect\Example{93}I}（\emph{有限鏈定理}）\footnote{Dedekind 首先對數模提出：Zahlentheorie, Suppl. XI, §\,172, 定理 VIII（第 4 版）；我們的證明和「鏈」這一名稱取自那裡。關於多項式中的理想，見 Lasker, 前引文，第 56 頁（引理）。不過在兩種情形中，這個定理都只是零散地得到應用。我們的應用則始終依賴於\emph{選擇公設}。}：\emph{設 $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ 是 $\Sigma$ 中一個可數無窮的理想系統，其中每個理想都可被下一個理想整除。那麼從某個有限指標 $n$ 起，所有理想都相同，$\ideal M_n=\ideal M_{n+1}=\cdots$。換言之：若 $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ 構成一個單純有序的理想鏈，並且每個理想都是緊前一個理想的真因子，則這個鏈在有限步後中止。}

事實上，令 $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ \NFolio{19}{31}為該系統的最大公因子，並令 $f_1\ldots f_k$ 為 $\ideal D$ 的一個基；由有限性條件這樣的基總是存在。由整除假設可知，$\ideal D$ 的每個元素同時也是鏈中某一個理想的元素；因為從 \[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\] 得到 $g\equiv0(\ideal M_s)$，因而 $f\equiv0(\ideal M_s)$。當 $f$ 是若干組成部分之和時，同樣成立。因此存在有限指標 $n$，使得 \[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\] 反過來由於 $\ideal M_n\equiv0(\ideal D)$，得到 $\ideal M_n=\ideal D$；又由於 \[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\]，對每個 $i$ 也有 $\ideal M_{n+i}=\ideal D=\ideal M_n$，定理得證。

還應指出，反過來，理想基的存在又可由這個定理推出，因此\emph{有限性條件也本可以用這種不依賴基的形式}來表述。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{把一個理想表示為有限多個不可約理想的最小公倍數。}
\end{center}\nopagebreak[4]

理想 \protect\Example{56}$\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ 的\emph{最小公倍數} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$，照通常的方式，定義為既能被 $\ideal B_1$，又能被 $\ideal B_2$，$\ldots$，又能被 $\ideal B_k$ 整除的元素全體；用符號寫為：\[
 \text{由 }f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{推出：}\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k])
\] 並且反過來也成立。最小公倍數又是一個理想；理想 $\ideal B_i$ 我們也稱為\emph{該分解的分量}。

\textbf{定義 I.} \emph{表示 $\ideal M=[\ideal B_1\cdots\ideal B_k]$ 稱為約化表示，如果沒有一個 $\ideal B_i$ 整除其餘理想的最小公倍數 $\ideal A_i$，並且沒有一個 $\ideal B_i$ 能由一個真因子替換\footnote{一個非約化表示的例子是 $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ 對於每個指數 $\lambda\ge2$ 都成立；對應於 $\lambda=1$ 的表示 $[(x),(x^2,y)]$ 是相應的一個約化表示。（這個表示是在戰爭中陣亡的 K. Hentzelt 告訴我的，作為準素理想分解不唯一的最簡單例子。）}。如果這些條件只對理想 $\ideal B_i$ \NFolio{19}{32}滿足，則稱該表示關於 $\ideal B_i$ 是約化的。最小公倍數 $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ 稱為 $\ideal B_i$ 的補。只滿足第一條件的表示稱為最短表示。}

因此，在把一個理想表示為最小公倍數時，依照下面的結果，只限於約化表示就足夠了。

\textbf{引理 I.} \emph{一個理想作為有限多個理想的最小公倍數的任一表示，至少能以一種方式由一個約化表示代替；這樣的表示尤其可以通過逐次分解達到。}

事實上，設 $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ 是 $\ideal M$ 的任一表示。我們依次刪去那些整除保留下來的理想的最小公倍數的 $\ideal B_i^*$。由於其餘理想仍然給出 $\ideal M$，所以在這樣得到的表示 \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\] 中第一條件得到滿足，因此它是一個最短表示；並且如果把任意 $\ideal B_i$ 換成一個真因子，這個條件仍然得到滿足。第二條件則總是可以由有限鏈定理（定理 I）達到。若設 \[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\] 其中每個 $\ideal B_i^{(\nu)}$ 都是其緊前一個理想的真因子，那麼由該定理，鏈 $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ 必須在有限步後中止；因此在表示 $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ 中，理想 $\ideal B_i^{(n)}$ 不再能由真因子替換；如果 $\ideal A_i$ 被一個真因子替換，這一點當然仍然成立。把這個過程依次應用於每個 $\ideal B_i$，每次都用已經約化的 $\ideal B$ 來形成補，就得到一個約化表示。\footnote{這種表示並不由給定的表示唯一決定，這一點由前面的例子說明。對於 $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$，其中 $\lambda\ge2$，除了 $[(x),(x^2,y)]$ 之外，對任意 $\mu$，還有 $[(x),(x^2,\mu x+y)]$ 也是一個約化表示。}

為了逐次得到這樣的表示，還需要說明：由各個約化表示 \[
 \ideal M=[\ideal B_1,\ideal C_1],\quad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\] 可以推出所得表示 $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$ 也是約化的。為此，只需證明：由約化表示 \[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C];\qquad
 \ideal C=[\ideal C_1,\ideal C_2]
\] 可得約化表示 $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$。實際上，按假設，沒有 $\ideal B$ \NFolio{19}{33}整除它的補；若這種情形對某個 $\ideal C_i$ 發生，則與第一個表示中的假設相反，$\ideal C$ 可以由一個真因子替換，因為由第二個約化表示，$\ideal C_1$ 和 $\ideal C_2$ 都是 $\ideal C$ 的真因子；所以這個表示是最短表示。又按假設，沒有 $\ideal B$ 能由一個真因子替換；若這對某個 $\ideal C_i$ 是可能的，由於 $\ideal C$ 的表示是約化的，這就會與假設相反地對應於把 $\ideal C$ 換成一個真因子。於是\emph{引理得證}。

\textbf{定義 II.} \emph{一個理想 $\ideal M$，如果能表示為兩個真因子的最小公倍數，則稱為可約的；在相反情形下稱 $\ideal M$ 為不可約的。}

現在我們藉助有限鏈定理 I，並使用約化表示，證明：

\textbf{定理 II.} \emph{每個理想都可以表示為有限多個不可約理想的最小公倍數。}\footnote{這種表示一般並不唯一，這一點由前面的例子說明：$(x^2,xy)=[(x),(x^2,\mu x+y)]$。兩個分量對任意 $\mu$ 都是不可約的。事實上，$(x)$ 的所有因子都形如 $(x,g(y))$，其中 $g(y)$ 表示 $y$ 的一個多項式；所以其中任意兩個的最小公倍數也具有這種形式，因而是 $(x)$ 的一個真因子。$(x^2,\mu x+y)$ 只具有\emph{唯一的}因子 $(x,y)$，所以也必然是不可約的。}

因為任意理想 $\ideal M$ 或者是不可約的；這時 $\ideal M=[\ideal M]$ 就是定理 II 所要求的表示；或者有 $\ideal M=[\ideal B_1,\ideal C_1]$，其中 $\ideal B_1,\ideal C_1$ 是 $\ideal M$ 的真因子，並且由引理 I 可以假定該表示為約化表示。對於 $\ideal C_1$，同樣的二擇一情形成立：它或者是不可約的，或者存在一個約化表示 $\ideal C_1=[\ideal B_2,\ideal C_2]$。

這樣繼續下去，就得到一列約化表示 \srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}} 在鏈 $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$ 中，每個 $\ideal C_i$ 都是其緊前一個理想的真因子，因此該鏈在有限步後終止；存在一個指標 $n$，使得 $\ideal C_n$ 不可約。再由引理 I，表示 $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ 是約化的；因此 $\ideal C_n$ 不能整除它的補 $\ideal A_n$，並且在表示 $\ideal M=[\ideal A_n,\ideal C_n]$ 中，理想 $\ideal C_n$ 不能由一個真因子替換。必要時把 \NFolio{19}{34}$\ideal A_n$ 換成一個真因子，\footnote{事實上，這個表示關於 $\ideal A_n$ 也約化；這一點將在 §\,3（引理 IV）中作為引理 I 的逆命題得到證明。} 從而使表示成為約化表示，由此可見，每個\emph{可約理想都有一個約化表示，表示為一個不可約理想和一個與之互補的理想的最小公倍數}。因此，在列 (1) 中，可以不失一般性地假定所有 $\ideal B_i$ 都不可約；重複上述論證，就得到一個不可約的 $\ideal C_n$ 的存在，從而\emph{定理} II \emph{得證}。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{兩個不同的不可約理想分解中分量個數的相等性。}
\end{center}\nopagebreak[4]

為了證明個數相等，首先必須用一個理想的補的性質來表達該理想的可約性或不可約性，如下述定理所示。

\textbf{定理 III。}\footnote{定理 III 對應於 Schmeidler 以及 Noether--Schmeidler 的工作中從模到剩餘群的過渡（參見引言）。$\ideal A$ 對應於剩餘群；$\ideal N_1$ 與 $\ideal N_2$ 對應於剩餘群所分解成的子群。}\emph{設最短表示 $\ideal M=[\ideal A,\ideal C]$ 關於 $\ideal C$ 是約化的。那麼 $\ideal C$ 可約的充要條件是，存在兩個理想 $\ideal N_1$ 與 $\ideal N_2$，它們是 $\ideal M$ 的真因子，使得} \srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.} 由此還可推出：\emph{如果條件 (2) 滿足，而 $\ideal C$ 是不可約的，那麼至少有一個 $\ideal N_i$ 不是 $\ideal M$ 的真因子；即 $\ideal N_i=\ideal M$。}

設 $\ideal C=[\ideal C_1,\ideal C_2]$，其中 $\ideal C_1,\ideal C_2$ 是 $\ideal C$ 的真因子。於是 \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\] 這裡理想 $[\ideal A,\ideal C_i]$ 是 $\ideal M$ 的真因子；否則 $[\ideal A,\ideal C]$ 關於 $\ideal C$ 就不是約化的。由於被 $\ideal A$ 整除的條件也滿足，\emph{條件} (2) \emph{的必要性得證}。（表示 (2) 不是約化的，因為某個 $[\ideal A,\ideal C_i]$ 可以由 $\ideal C_i$ 代替。）

反過來，設 (2) 滿足。構造理想 \[
 \ideal C_1=(\ideal C,\ideal N_1);\qquad
 \ideal C_2=(\ideal C,\ideal N_2);\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\] 於是 $\ideal C$ 同時被 $\ideal C_1$ 和 $\ideal C_2$ 整除，因而也被它們的最小公倍數 $\ideal C^*$ 整除。為了證明 $\ideal C^*$ 被 $\ideal C$ 整除，設 \[
 f\equiv0(\ideal C^*);\ \text{因而}\ f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2)
 \quad\text{或者}\quad f=c+n_1;\quad f=\bar c+n_2,
\] 其中 $c,\bar c,n_1,n_2$ 分別是 $\ideal C,\ideal N_1,\ideal N_2$ 中的量；特別地，$n_i$ 被 $\ideal A$ 整除。於是差 \[
 g=c-\bar c=n_2-n_1
\] \NFolio{19}{35}既被 $\ideal C$ 整除，又被 $\ideal A$ 整除，因而被 $\ideal M$ 整除。又因為 $n_1=n_2+m$，所以 $n_1$（同樣 $n_2$）既被 $\ideal N_1$ 整除，又被 $\ideal N_2$ 整除，因而被 $\ideal M$ 整除。因此 \[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\] 此時 $\ideal C_1$ 和 $\ideal C_2$ 是 $\ideal C$ 的真因子；因為若 $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$，則 $\ideal N_i$ 被 $\ideal C$ 整除，於是 $\ideal N_i$ 由於被 $\ideal A$ 整除便等於 $\ideal M$，這與假設矛盾。因此 $\ideal C=[\ideal C_1,\ideal C_2]$ 已被認作可約；\emph{定理} III \emph{得證}。

注意，幾乎同樣的思考還給出下述結果。

\textbf{引理 II。}\emph{在一個最短表示 $\ideal M=[\ideal A,\ideal C]$ 中，如果理想 $\ideal C$ 能用一個真因子替換，那麼 $\ideal C$ 是可約的。}

也就是說，設 \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\] 並置 \[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\] 那麼 $\ideal C$ 又被 $\ideal C^*$ 整除。由 $f\equiv0(\ideal C^*)$ 還得到 \[
 f=c_1=a+c.
\] 差 $a=c_1-c$ 因而既被 $\ideal A$ 整除，又被 $\ideal C_1$ 整除，所以被 $\ideal M$ 整除；於是 $c_1=c+m$；$f\equiv0(\ideal C)$；$\ideal C^*=\ideal C$。\par 由於按照假設，$\ideal C_1$ 和 $(\ideal A,\ideal C)$ 都是 $\ideal C$ 的真因子，故 $\ideal C=\ideal C^*$ 已被認作可約。

因此，一個\emph{不可約}的 $\ideal C$ 不能被一個真因子替換。

現在給定 \emph{$\ideal M$ 作為}（\emph{有限}）\emph{多個不可約理想的最小公倍數的兩個不同最短表示}：\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\] 根據引理 II 後面的註記，這兩個表示同時也是\emph{約化的}。我們先證明：

\textbf{引理 III。}\emph{對於每一個補 $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$，存在一個理想 $\ideal D_j$，使得 $\ideal M=[\ideal A_i,\ideal D_j]$。}

事實上，若置 $\ideal M=[\ideal D_1,\ideal C_1]$，$\ideal C_1=[\ideal D_2,\ideal C_{12}]$ 等等，則得到 \[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\] \NFolio{19}{36}這裡對 $\ideal N_1=[\ideal A_i,\ideal D_1]$、$\ideal N_2=[\ideal A_i,\ideal C_1]$，定理 III 的條件 (2) 被滿足，因為 $\ideal M=[\ideal A_i,\ideal B_i]$ 關於 $\ideal B_i$ 是約化的，並且該表示是最短的。既然 $\ideal B_i$ 按假設是\emph{不可約}的，必有一個 $\ideal N_i$ 等於 $\ideal M$。

如果 $\ideal N_1=\ideal M$，引理即得證；如果 $\ideal N_2=\ideal M$，則相應地有 $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$，按同樣的推理又必須有一個分量等於 $\ideal M$。如此繼續下去，或者得到 $\ideal M=[\ideal A_i,\ideal D_j]$，其中 $j<l$；或者得到 $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$。由於 $\ideal C_{1\ldots l-1}=\ideal D_l$，\emph{引理}便\emph{得證}。

由此得到下述定理。

\textbf{定理 IV。}\emph{一個理想作為不可約理想的最小公倍數的兩個不同最短表示中，分量的個數相同。}

事實上，由引理對 $i=1$ 得 \[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 =[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\] 現在考慮兩個分解 \[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\] 並對 $\ideal B_2$ 的補 $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ 重複上述推理，得到 \[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
           =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k];
\] 並且繼續這個過程得到 \[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\] 由於假設中表示 $\ideal M=[\ideal D_1\cdots\ideal D_l]$ 是最短的，因此沒有任何一個 $\ideal D$ 可以省去；所以 $\ideal D_{j_i}$ 中\emph{彼此不同}的理想必須窮盡所有 $\ideal D$，從而 $k\ge l$。在引理和隨後的推理中把 $\ideal B$ 與 $\ideal D$ 全部互換，就相應得到 $l\ge k$，因此 $k=l$，\emph{個數相等}得證。由此還推出，理想 $\ideal D_{j_i}$ 兩兩不同；否則用這些 $\ideal D_{j_i}$ 所作的最短表示會出現少於 $k$ 個分量。因此可以選擇記號，使 $\ideal D_{j_i}=\ideal D_i$。同理，所有中間表示 $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ 也都是最短的，並且按引理 II 後的註記是約化的。

個數相等導出引理 I 的一個逆命題，即

\textbf{引理 IV。}\emph{在一個約化表示中，如果把分量合併成若干組，並形成每組的最小公倍數，那麼所得表示仍然是約化的。換言之，由一個約化表示} \[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\] \emph{可推出，如果置 $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$，則 $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ 也是約化的。}

首先要注意，$\ideal N_i$ 不能整除它的補 $\ideal L_i$，因為這對它的任何因子 \NFolio{19}{37}$\ideal C_{ij}$ 都不成立；所以該表示是最短的。為了證明 $\ideal N_i$ 不能被任何真因子替換，我們把各個 $\ideal C$ 分解為它們的不可約理想 $\ideal B$\footnote{這裡始終指用 $\ideal B$ 作的最短、因而約化的表示。}，於是得到（按引理 I 約化的）表示：\[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\] 現在設 $\ideal M=[\ideal N_i^*,\ideal L_i]$ 關於 $\ideal N_i^*$ 是約化的，且 $\ideal N_i^*$ 是 $\ideal N_i$ 的一個\emph{真}因子。由引理 II 得：\[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)];
\] 而這個表示必然關於 $\ideal N_i^*$ 是約化的，否則 $\ideal N_i^*$ 在 $\ideal M$ 中也可由一個真因子替換。必要時再把 $(\ideal N_i,\ideal L_i)$ 也替換為一個真因子，從而得到 $\ideal N_i$ 的一個約化表示。現在把 $\ideal N_i$ 的兩個分量分解為不可約理想，則 $\ideal N_i$ 的不可約理想的個數 $\lambda_i$ 由各分量的個數相加而成；因此對應於真因子 $\ideal N_i^*$ 的不可約理想的個數必然小於 $\lambda_i$。可是這樣一來，把 $\ideal M=[\ideal N_i^*,\ideal L_i]$ 分解為不可約理想，也會得到少於 $\sum_i\lambda_i$ 個理想，這\emph{與個數相等矛盾}。作為特殊情形 $\sigma=2$，還可推出表示 $\ideal M=[\ideal N_i,\ideal L_i]$ 關於補 $\ideal L_i$ 也是約化的。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{準素理想。兩個不同的不可約理想分解中相伴素理想的唯一性。}
\end{center}\nopagebreak[4]

以下討論的是準素理想和不可約理想之間的聯繫。

\textbf{定義 III。} \emph{一個理想 $\ideal Q$ 稱為準素的，如果由 $a\cdot b\equiv0(\ideal Q)$；$a\not\equiv0(\ideal Q)$ 必然推出 $b^\varkappa\equiv0(\ideal Q)$，其中指數 $\varkappa$ 是一個有限數。}

這個定義也可以這樣表述：若乘積 $a\cdot b$ 可被 $\ideal Q$ 整除，則或者某一個因子可被它整除，或者每一個因子的某個冪可被它整除。\emph{特別地，如果 $\varkappa$ 總等於 1，則該理想稱為素理想。}

\NFolio{19}{38}由準素理想（相應地，素理想）的定義，藉助基的存在，得到只涉及理想乘積的定義\footnote{兩個理想的乘積 $\ideal A\cdot\ideal B$ 照通常意義理解為由所有量 $a\cdot b$ 及其有限和構成的理想。}：

\textbf{定義 IIIa。} \emph{一個理想 $\ideal Q$ 稱為準素的，如果由 $\ideal A\cdot\ideal B\equiv0(\ideal Q)$；$\ideal A\not\equiv0(\ideal Q)$ 必然推出 $\ideal B^\lambda\equiv0(\ideal Q)$。如果 $\lambda$ 總等於 1，則該理想稱為素理想。因此，對素理想 $\ideal P$，由 $\ideal A\cdot\ideal B\equiv0(\ideal P)$，$\ideal A\not\equiv0(\ideal P)$ 總推出 $\ideal B\equiv0(\ideal P)$。}

因為在 IIIa 中取 $\ideal A=(a)$、$\ideal B=(b)$ 時，定義 III 作為特殊情形被包含在內，所以按 IIIa 為準素的每一個理想也按 III 為準素。反過來，設 $\ideal Q$ 按 III 為準素，並設 IIIa 的假設 $\ideal A\cdot\ideal B\equiv0(\ideal Q)$ 成立。於是或者推出 $\ideal A\equiv0(\ideal Q)$，或者至少存在一個量 $a\equiv0(\ideal A)$，使得 $a\cdot\ideal B\equiv0(\ideal Q)$ 且 $a\not\equiv0(\ideal Q)$。若 $b_1\ldots b_r$ 是 $\ideal B$ 的一個理想基，則因 $a\cdot b_i\equiv0(\ideal Q)$，由定義 III 得到 \[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\] 由於 $
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r
$ 於是對於 $\lambda=\varkappa_1+\cdots+\varkappa_r$，任意 $\lambda$ 個量 $b$ 的乘積都可被 $\ideal Q$ 整除；由此證明了按 III 為準素的理想滿足定義 IIIa。特別對素理想 $\ideal P$，由 $a\cdot\ideal B\equiv0(\ideal P)$，從而對每個 $b\equiv0(\ideal B)$ 有 $a\cdot b\equiv0(\ideal P)$，並且 $a\not\equiv0(\ideal P)$，可推出 $b\equiv0(\ideal P)$，因而 $\ideal B\equiv0(\ideal P)$。這樣就證明了兩個定義的等價性。

準素理想和素理想之間的聯繫由如下注記給出：所有具有這一性質--$p$ 的某個冪可被 $\ideal Q$ 整除------的元素 $p$ 的全體 $\ideal P$ 構成一個\emph{素理想}。首先顯然 $\ideal P$ 是理想；因為與 $p_1$ 和 $p_2$ 一起，$a p_1$ 以及 $(p_1-p_2)$ 也具有上述性質。再按定義 IIIa 中所用的基論證，還得到存在一個數 $\lambda$，使得 $\ideal P^\lambda\equiv0(\ideal Q)$。

現在設 \[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P),
\] 於是由 $\ideal P$ 的定義得到：\[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q);
\] 因此由 $\ideal Q$ 的定義得到：\[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{從而}\qquad b\equiv0(\ideal P),
\] 由此 $\ideal P$ \emph{被證明是素理想}。$\ideal P$ 也可定義為所有具有下述性質的理想 $\ideal B$ 的最大公因子：$\ideal B$ 的某個冪可被 $\ideal Q$ 整除。因為每個這樣的 $\ideal B$ 按定義都可被 $\ideal P$ 整除；所以這些 $\ideal B$ 的最大公因子 $\ideal D$ 也是如此。反過來，$\ideal P$ 本身就是這樣的一個理想 $\ideal B$，因而可被 $\ideal D$ 整除，由此得出 $\ideal P=\ideal D$。所以 $\ideal P$ \NFolio{19}{39}是一個素理想，它是 $\ideal Q$ 的因子，並且它的某個冪可被 $\ideal Q$ 整除；這一性質唯一地定義了它。因為由：\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q);
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\] 推出：\[
 \ideal P^\lambda\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P);
\] 於是由素理想的性質推出：\[
 \ideal P\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}\equiv0(\ideal P);\qquad
 \ideal P=\bar{\ideal P}.
\] 綜上所述，我們有

\textbf{定理 V。} \emph{對於每一個準素理想 $\ideal Q$，存在且只存在一個素理想 $\ideal P$，它是 $\ideal Q$ 的因子，並且它的某個冪可被 $\ideal Q$ 整除；$\ideal P$ 稱為「相伴素理想」}\footnote{反命題不成立可由例子 $\ideal M=(x^2,xy)$ 看出。素理想 $(x)$ 滿足全部條件，但 $\ideal M$ 不是準素的。}。\emph{$\ideal P$ 定義為所有具有下述性質的理想 $\ideal B$ 的最大公因子：$\ideal B$ 的某個冪可被 $\ideal Q$ 整除。若 $\varrho$ 是使 $\ideal P^\varrho\equiv0(\ideal Q)$ 成立的最小的數，則稱 $\varrho$ 為 $\ideal Q$ 的指數}\footnote{一般並不像在有理整數或代數整數的領域中那樣有 $\ideal P^\varrho=\ideal Q$；下面的例子說明了這一點：$\ideal Q=(x^2,y)$；$\ideal P=(x,y)$；$\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$；但 $\ideal Q\not\equiv0(\ideal P^2)$；所以 $\ideal Q$ 與 $\ideal P^2$ 不同。}。

現在我們證明準素性與不可約性之間的聯繫：

\textbf{定理 VI。} \emph{每一個非準素理想都是可約的；換言之，每一個不可約理想都是準素的}\footnote{這裡反命題不成立，例如由 $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$ 其中 $\lambda\ge2$，可以看出。這裡 $\ideal Q$ 是準素的，但可約。$\ideal Q$ 是準素的，是因為它包含 $x,y$ 的所有 $\lambda$ 維冪乘積；因此每個無常數項的多項式都有某個冪可被 $\ideal Q$ 整除。但若在 $a\cdot b\equiv0(\ideal Q)$ 中，多項式 $b$ 含有常數項------於是對每個 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\ideal Q)$------那麼由於 $\ideal Q$ 的基多項式的齊次性，$a\cdot b$ 的每一個齊次組成部分都可被 $\ideal Q$ 整除，因而 $a$ 必須可被 $\ideal Q$ 整除。}。

設 $\ideal K$ 是一個\emph{非準素}理想。於是按定義 III 至少存在一對量 $a,b$，使得 \srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{（對每個 }\varkappa\text{）}.} 現在構造兩個理想 \[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\] 它們按 (3) 是 $\ideal K$ 的真因子，並且由 (3) 有 \srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).} 對於最小公倍數 $\ideal K_0=[\ideal L_0,\ideal N_0]$ 的元素 $f$，現在有如下二擇一情形。

\emph{或者}從 \[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{即}\qquad f\equiv a_1\cdot b\;(\ideal K)
\] \NFolio{19}{40}總可推出一個表示：\[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\] 於是按 (4) 有 $f\equiv0(\ideal K)$，從而 $\ideal K_0\equiv0(\ideal K)$；又因 $\ideal K\equiv0(\ideal K_0)$，也有 $\ideal K=\ideal K_0$，這就證明了 $\ideal K$ \emph{可約}。

\emph{或者}至少存在一個 $f\equiv0(\ideal K_0)$，對它不存在這樣的 $l_0$。於是以屬於這個 $f$ 的 $a_1$ 構造：\[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\] 那麼由於 $a_1\cdot b\equiv0(\ideal L_0)$，由 (4) 也有：\srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);} 並且 $\ideal L_1$ 是 $\ideal L_0$ 的一個\emph{真}因子。

對於 $\ideal K_1=[\ideal L_1,\ideal N_1]$ 的元素 $f$，同樣的二擇一情形成立。

\emph{或者}由 \[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\] \[
 \text{即：}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{總推出：}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\] 從而按 (4') 有：$\ideal K=\ideal K_1$。

\emph{或者}至少對一個 $f$ 不存在這樣的 $l_1$；這就導致構造 $\ideal L_2=(\ideal L_1,a_2)$、$\ideal N_2=(\ideal K,b^{2^2})$，並且有 $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$，其中 $\ideal L_2$ 是 $\ideal L_1$ 的一個\emph{真}因子。如此繼續，我們一般地定義：\[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots;
\] \[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\] 其中 $a_i$ 由存在一個 $f$ 來定義，使得 \[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\] \[
 \text{即}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{但}\qquad a_i\not\equiv0(\ideal L_{i-1})
\] 這樣一般有 $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$；$\ideal N_i$ 按 (3) 是 $\ideal K$ 的一個\emph{真}因子，而 $\ideal L_i$ 是 $\ideal L_{i-1}$ 的一個\emph{真}因子。所以由有限鏈定理 I，\emph{$\ideal L$ 的鏈必須在有限步後終止，例如終止於 $\ideal L_n$}。於是對每個 $f\equiv0(\ideal L_n)$；$f\equiv0(\ideal N_n)$，都有 $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}且 $l_n\equiv0(\ideal L_n)$；因而由上面的推理得到 $\ideal K=[\ideal L_n,\ideal N_n]$，\emph{這就證明了 $\ideal K$ 可約}。

由剛才證明的結果，\emph{相伴素理想的唯一性}如下推出：

設 \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\] 是 $\ideal M$ 作為不可約理想的最小公倍數的兩個最短、因而約化的表示；不可約理想的個數按定理 IV 一致。於是按該定理，其中出現的中間表示（如那裡所指出，可取指標 $j_i=i$）也是最短表示：\[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\] 於是得到 \[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i);
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\] 現在，由定理 VI，不可約理想 $\ideal B_i$ 和 $\ideal D_i$ 是準素的；於是存在兩個數 $\lambda_i$ 和 $\mu_i$，使得 \srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).} 分別以 $\ideal P_i$ 和 $\bar{\ideal P}_i$ 表示 $\ideal B_i$ 和 $\ideal D_i$ 的相伴素理想；也就是說，$\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$，$\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$。由 (5) 得到 \[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\] 於是由素理想的性質得到 \[
 \ideal P_i\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i);
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\] 這就證明了：

\textbf{定理 VII。} \emph{在一個理想作為不可約理想的最小公倍數的兩個不同最短表示中，相伴素理想一致；其中也可以有相同的素理想出現\footnote{例如注 ${}^{19})$ 的例子說明了這一點：$(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$ 其中 $\lambda\ge2$。這裡兩個相伴素理想都是 $(x,y)$。}，並且在每一個分解中出現的次數相同。因此，理想本身至少可以以一種方式兩兩對應，使得每次一個理想 $\ideal B_i$ 的某個冪可被與它對應的 $\ideal D_i$ \NFolio{19}{42}整除，反過來也成立。它們的個數按定理 IV 一致}\footnote{關於不可約理想中所含「孤立」理想的唯一性，參見 §\,7。}。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{把一個理想表示為最大準素理想的最小公倍數。相伴素理想的唯一性。}
\end{center}\nopagebreak[4]

\textbf{定義 IV。} \emph{如果一個最短表示 $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ 中所有 $\ideal Q$ 都是準素的，但任意兩個 $\ideal Q$ 的最小公倍數不再是準素的，那麼這個表示稱為最大準素理想的最小公倍數表示。}

至少存在一個這樣的表示，這是由把 $\ideal M$ 表為不可約理想的最小公倍數所得出的。因為這些理想都是準素的；或者此時已經有了由最大準素理想給出的表示，或者任意兩個理想的最小公倍數又成為準素的。由於這裡理想的個數減少了一個，重複這個過程便在有限步之後得到所求的表示。

按引理 IV，這個表示是約化的。反過來，每一個由最大準素理想給出的約化表示都以這種方式產生，正如把 $\ideal Q$ 分解為不可約理想所顯示的那樣。

為了在這裡由定理 VII 推出相應的唯一性定理，必須按照下面的定理研究它同相伴素理想的聯繫。

\textbf{定理 VIII。} \emph{若準素理想 $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ 都有同一個相伴素理想 $\ideal P$，則它們的最小公倍數 $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ 也是準素的，並且以 $\ideal P$ 為相伴素理想。反過來，若 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ 是準素理想 $\ideal Q$ 的一個約化表示，則所有 $\ideal N_i$ 都是準素的，並且以 $\ideal Q$ 的相伴素理想 $\ideal P$ 作為它們的相伴素理想。}

為證明斷言的第一部分，首先注意：若對每個 $i$ 有 $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$，則也有 $\ideal P^\tau\equiv0(\ideal Q)$，其中 $\tau$ 表示這些指數 $\varrho_i$ 中最大的一個。又因為 $\ideal P$ 也是 $\ideal Q$ 的因子，所以若 $\ideal Q$ 是準素的，則 $\ideal P$ 必然就是相伴素理想。由 \[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);\qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{（對每個 }k\text{）}
\] 因此推出 \[
 \ideal B\not\equiv0(\ideal P);
 \quad\text{因而}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\quad\text{（對每個 }k\text{）};
\] 從而 $\ideal A\equiv0(\ideal N_i)$；於是 $\ideal A\equiv0(\ideal Q)$，這就證明了 $\ideal Q$ 是準素的，並且 $\ideal P$ 是相伴素理想。

反過來，先設 \[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\] 是 $\ideal Q$ 由\emph{準素}理想 $\ideal N_i$ 給出的一個最短表示，並且分別以 $\ideal P_i$ 為相伴素理想。由 \[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q);\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\] （由於表示是最短的）於是得到 \[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q);\qquad
 \text{或}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\] 由於 $\ideal P_i$ \NFolio{19}{43}同時也是 $\ideal Q$ 的因子，所以對每個 $i$，$\ideal P_i$ 都與 $\ideal Q$ 的相伴素理想 $\ideal P$ 相同。

還要證明，在\emph{每一個約化}表示 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ 中，各 $\ideal N_i$ 都是準素的\footnote{這裡約化表示是本質的，這由下面這個非約化表示的例子說明：$\ideal Q=[x^2,xy,y^\lambda]=[(x^2,xy,y^2,yz),(x,y^\lambda)]$ 其中 $\lambda\ge2$。這裡 $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ 按上面所證並不是準素的；因為後一個表示是由準素理想給出的最短表示，但相伴素理想 $(x,y)$ 和 $(x,y,z)$ 不同。（按注 ${}^{19})$，$\ideal Q$ 是準素的。）}。為此，把各 $\ideal N_i$ 分解為它們的不可約理想 $\ideal B$；在這樣得到的\emph{最短}表示 $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$ 中，每個理想都是準素的，並且按剛剛證明的結果以 $\ideal P$ 為相伴素理想。於是按上面已經證明的定理第一部分，對每個 $\ideal N_i$ 也有同樣的結論，從而\emph{定理} VIII \emph{完全得證}。

\textbf{補充。} 由此還推出，一個\emph{素理想必然是不可約的}。因為由約化表示 $\ideal P=[\ideal N,\ideal L]$，按定理 VIII 得到 $\ideal N\equiv0(\ideal P)$；所以由於 $\ideal P\equiv0(\ideal N)$，也有 $\ideal P=\ideal N$，同樣有 $\ideal P=\ideal L$。$\ideal P$ 的不可約性也可直接得到：因為由 $\ideal P=[\ideal N,\ideal L]$ 可推出 $\ideal N\cdot\ideal L\equiv0(\ideal P)$，$\ideal N\not\equiv0(\ideal P)$，$\ideal L\not\equiv0(\ideal P)$，這同素理想的定義性質相矛盾。

現在設 \[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\] 是 $\ideal M$ 作為最大準素理想的最小公倍數的兩個約化表示。把各 $\ideal Q$ 分解為它們的不可約理想 $\ideal B$，把各 $\bar{\ideal Q}$ 相應地分解為不可約理想 $\ideal D$，便得到 $\ideal M$ 作為不可約理想的最小公倍數的兩個約化表示；在這些表示中，按定理 VII，分量的個數以及相伴素理想都一致。按定理 VIII，出現在一個固定 $\ideal Q_i$ 中的所有不可約理想 $\ideal B$ 都有\emph{同一個相伴素理想} $\ideal P_i$；而屬於 $\ideal Q_k$ 的 $\ideal P_k$ 必然與它不同，因為否則按定理 VIII 就不會有一個由最大準素理想給出的表示。於是 $\ideal Q$ 的個數 $\alpha$ 等於 $\ideal B$ 的不同相伴素理想 $\ideal P$ 的個數；這些不同的 $\ideal P$ \NFolio{19}{44}構成 $\ideal Q$ 的相伴素理想。對於 $\bar{\ideal Q}$ 相對於它們分解成 $\ideal D$ 的情形，同樣成立。於是由定理 VII 推出 \emph{$\ideal Q$ 和 $\bar{\ideal Q}$ 的個數相等}，並且\emph{它們的相伴素理想一致}。同時還看出，在本節開頭指出的把不可約理想合併為最大準素理想的過程，正是把所有具有同一個相伴素理想的理想，並且只把這些理想，合併在一起。定理 VIII 進一步顯示了最大準素理想的不可約性性質：它們不允許作為最大準素理想的最小公倍數的約化表示。

綜上，已經證明：

\textbf{定理 IX。} \emph{在一個理想作為最大準素理想的最小公倍數的兩個約化表示中，分量的個數以及相伴素理想一致，而這些相伴素理想彼此都不同。換句話說：可以把每個 $\ideal Q$ 與唯一的一個 $\bar{\ideal Q}$ 對應起來，使得 $\ideal Q$ 的某個冪可被 $\bar{\ideal Q}$ 整除，反過來也成立。}\footnote{不同表示的一個例子是定理 II 的注 ${}^{12})$ 中給出的：$(x^2,xy)=[(x),(x^2,\mu x+y)]$ 其中 $\mu$ 任意。由於相伴素理想 $\ideal P_1=(x)$、$\ideal P_2=(x,y)$ 彼此不同，所以這裡涉及的是最大準素理想。--- 關於「孤立的」最大準素理想的唯一性，參見 §\,7。} \emph{--- $\ideal Q$ 和 $\bar{\ideal Q}$ 關於分解為最大準素理想具有不可約性性質。}

\textbf{補充。} 還要指出，如果不假設約化表示而只假設\emph{最短}表示，定理 IX 在本質上仍保持成立。若例如 $
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
$ 關於 $\ideal Q_i^*$ 是約化的，且 $\ideal Q_i^*$ 是 $\ideal Q_i$ 的真因子，$\ideal L_i$ 是 $\ideal Q_i$ 的補，則按引理 IV 得到：$
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)];
$ 而這個表示關於 $\ideal Q_i^*$ 是約化的。按定理 VIII--在應用它時必要時要把 $(\ideal L_i,\ideal Q_i)$ 替換為一個真因子--，$\ideal Q_i^*$ 於是是準素的，並且具有同 $\ideal Q_i$ 相同的相伴素理想 $\ideal P_i$。繼續這個過程表明，對每一個這樣的表示，都可以指定一個由最大準素理想給出的約化表示，使得分量的個數和相伴素理想一致。\emph{因此，即使在最短表示的情形下，兩個不同表示中的分量個數和相伴素理想也一致。}

這樣\emph{唯一}確定的、彼此不同的相伴素理想，將簡稱為「\emph{$\ideal M$ 的相伴素理想}」。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{把一個理想唯一地表示為相對素-不可約理想的最小公倍數。}
\end{center}\nopagebreak[4]

\textbf{定義 V。} \emph{若由 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 必然推出 $\ideal T\equiv0(\ideal S)$，則稱理想 $\ideal R$ 對 $\ideal S$ 是相對素的。若 $\ideal R$ 對 $\ideal S$ 相對素，同時 $\ideal S$ 對 $\ideal R$ 相對素，則稱 $\ideal R$ 和 $\ideal S$ 互相相對素。}\footnote{相對素條件並不對稱。例如 $\ideal R=(x^2,y)$ 對 $\ideal S=(x)$ 是相對素的；但是 $\ideal S$ 對 $\ideal R$ 不是相對素的，因為 $\ideal S^2\equiv0(\ideal R)$，而 $\ideal T=\ideal S\not\equiv0(\ideal R)$。} \emph{如果一個理想不能表示為互相相對素的真因子的最小公倍數，則稱它為相對素-不可約的。}

特別地，若不用 $\ideal T$，而取所有滿足 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 的 $\ideal T$ \NFolio{19}{45}的最大公因子 $\ideal T_0$，則也有 $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ 且 $\ideal S\equiv0(\ideal T_0)$。因此，當 $\ideal R$ 對 $\ideal S$ 相對素時，$\ideal T_0=\ideal S$；當 $\ideal R$ 對 $\ideal S$ 不是相對素時，$\ideal T_0$ 是 $\ideal S$ 的真因子。\footnote{這樣定義的 $\ideal T_0$ 與 Lasker 的「剩餘模」相同；而在把它推廣到數模而非理想時，它與 Dedekind 的兩個模的「商」相同。Lasker, 前引文，第 49 頁；Dedekind（Zahlentheorie），第 504 頁。}

唯一性證明基於下列定理。

\textbf{定理 X。} \emph{1. 若 $\ideal R$ 對理想 $\ideal S_1\ldots\ideal S_\lambda$ 都是相對素的，則 $\ideal R$ 對它們的最小公倍數 $\ideal S$ 也是相對素的。}

\emph{2. 若理想 $\ideal S_1,
\ldots\ideal S_\lambda$ 對 $\ideal R$ 都是相對素的，則它們的最小公倍數 $\ideal S$ 對 $\ideal R$ 也是相對素的。}

\emph{3. 若 $\ideal R$ 對 $\ideal S$ 是相對素的，而 $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ 是 $\ideal S$ 的一個約化表示，則 $\ideal R$ 對每個 $\ideal S_i$ 也是相對素的。}

\emph{4. 若 $\ideal S$ 對 $\ideal R$ 是相對素的，則 $\ideal S$ 的每個因子 $\ideal S_i$ 對 $\ideal R$ 也是相對素的。}

1. 因為由 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 必然推出 $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$，所以按假設得到 $\ideal T\equiv0(\ideal S_i)$，從而 $\ideal T\equiv0(\ideal S)$。

2. 置 \[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda];
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots;
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda
\] 由 $\ideal T\cdot\ideal S\equiv0(\ideal R)$ 得到 $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$；所以按假設有 $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$。再由此得到 $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$，所以 $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$，最後得到 $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$；因此 $\ideal T\equiv0(\ideal R)$。

3. 令 $\ideal C_i$ 表示 $\ideal S_i$ 的補；由 $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$，再由於 $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$，也得到 $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$。\par 現在若 $\ideal T_0$ 是 $\ideal S_i$ 的真因子，則由於約化表示 $\ideal S=[\ideal S_i,\ideal C_i]$，$[\ideal T_0,
\ideal C_i]$ 也是 $\ideal S$ 的真因子，這同假設矛盾。

4. 由 $\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$，其中 $\ideal T_0$ \NFolio{19}{46}是 $\ideal R$ 的真因子，也推出 $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$；因此 $\ideal T_0$ 將是 $\ideal R$ 的真因子，同假設矛盾。

定義 V 特別表明，每個理想都對由 $\Sigma$ 的所有元素組成的單位理想 $\ideal O$ 是相對素的；\footnote{$\ideal O$ 只在關於整除性和最小公倍數的意義上起單位的作用，而不在乘積形成的意義上起單位的作用。例如，對於所有沒有常數項的 $x$ 的整係數多項式所成的領域，有 $\ideal O=(x)$；對於所有偶數所成的領域，有 $\ideal O=(2)$。} 但是下面的定理只適用於不同於 $\ideal O$ 的理想。

由剛剛證明的定理 X 首先得到：

\textbf{引理 V。} \emph{一個理想作為互相相對素且不同於 $\ideal O$ 的理想的最小公倍數的每個表示，都是約化的。}

設 \[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,\ideal L_i]
\] 是這樣的一個表示。按定理 X，2，$\ideal L_i$ 也對 $\ideal R_i$ 是相對素的；因此 $\ideal R_i$ 不能整除 $\ideal L_i$，表示就是最短的。因為如果 $\ideal L_i\equiv0(\ideal R_i)$，且 $\ideal L_i$ 對 $\ideal R_i$ 相對素，則由於 $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$，也會推出 $\ideal O\equiv0(\ideal R_i)$；於是 $\ideal R_i=\ideal O$，這按假設被排除。

現在設 $\ideal R_i$ 可由真因子 $\ideal R_i^*$ 替換；則按引理 II，$\ideal R_i$ 可約，並且得到 \[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,\ideal L_i)].
\] 必要時把 $(\ideal R_i,\ideal L_i)$ 替換為一個真因子 $(\ideal R_i,\ideal L_i)^*$，同樣把 $\ideal R_i^*$ 替換為一個真因子，使得產生一個 $\ideal R_i$ 的約化表示，則定理 X，3 表明 $\ideal L_i$ 對 $(\ideal R_i,\ideal L_i)^*$ 也是相對素的；而由於表示最短，後者不同於 $\ideal O$。但是 $(\ideal R_i,\ideal L_i)^*$ 整除 $(\ideal R_i,\ideal L_i)$，且 $(\ideal R_i,\ideal L_i)$ 整除 $\ideal L_i$，由此得出矛盾。

由定理 X 還得到把這一點同相伴素理想聯繫起來的定理。

\textbf{定理 XI。} \emph{若 $\ideal R$ 對 $\ideal S$ 是相對素的，並且 $\ideal S$ 不同於 $\ideal O$，則 $\ideal R$ 的任何相伴素理想\footnote{$\ideal R$ 的相伴素理想的定義見 §\,5 末尾。} 都不能被 $\ideal S$ 的一個相伴素理想整除。反過來，若不存在這樣的整除關係，則 $\ideal R$ 對 $\ideal S$ 是相對素的，當然 $\ideal S$ 也不同於 $\ideal O$。}

設 \[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],\qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\] 是 $\ideal R$ 和 $\ideal S$ 由最大準素理想給出的約化表示；$\ideal P_1
\ldots\ideal P_\alpha$ 以及 $\ideal P_1^*
\ldots\ideal P_\beta^*$ 為相伴素理想。我們用下列形式證明斷言：若某個 $\ideal P$ 可被某個 $\ideal P^*$ 整除，則 $\ideal R$ 不可能對 $\ideal S$ 相對素，反過來也如此。

於是設 $\ideal P_\mu\equiv0(\ideal P_\nu^*)$，因而也有 $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$；由 $\ideal P_\nu^*$ 的定義推出 $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$，所以也有 $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$。現在令 $\ideal R^\tau$ 為可被 $\ideal Q_\nu^*$ 整除的 $\ideal R$ 的最低次冪。若 $\tau=1$，則 $\ideal R$ 可被 $\ideal Q_\nu^*$ 整除；但由於按假設 $\ideal S$ 不同於 $\ideal O$，所以 $\ideal R$ 對 $\ideal Q_\nu^*$ 不是相對素的。若 $\tau\ge2$，則 $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$，而 $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$，所以 $\ideal R$ 對 $\ideal Q_\nu^*$ 不是相對素的；\footnote{$\ideal R^0$ 未定義，因為 $\Sigma$ 不必含有單位元；所以必須預先處理 $\tau=1$ 的情形。即使在 $\Sigma$ 含有單位元的情形中，$\tau=0$ 也被關於 $\ideal S$ 的假設排除。} 因此在兩種情形中，按定理 X，3，$\ideal R$ 對 $\ideal S$ 也不是相對素的。

反過來，若 $\ideal R$ \NFolio{19}{47}對 $\ideal S$ 不是相對素的，則按定理 X，1，$\ideal R$ 至少對一個 $\ideal Q_\nu^*$ 不是相對素的。因此有 \[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*);
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\] 並且由於 $\ideal Q_\nu^*$ 是準素的，得到 \[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{因而也有}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\] 於是對相伴素理想推出 \[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*);
\] 並且按素理想的性質，$\ideal P_\nu^*$ 因而至少整除一個 $\ideal P$，定理 XI 得證。

由定理 X 和 XI，現在如下得到分解為相對素-不可約理想的存在性\footnote{這種分解的存在性也可以直接證明，完全類似於 §\,2 中所證明的分解為有限多個不可約理想的存在性。} 和唯一性：

設 $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ 是 $\ideal M$ 由最大準素理想給出的一個約化（或至少最短）表示；$\ideal P_1,
\ldots,\ideal P_\alpha$ 為相伴素理想。我們把這些 $\ideal P$ 分成若干組，使得某一組中的任何理想都不能被另一不同組中的理想整除，而每一個單獨的組又不能分裂成兩個都具有這個性質的子組。

為了構造這樣的分組，要注意按定義，每個組 $G$ 連同任一理想 $\ideal P$ 也必須包含它在 $\ideal P_1,
\ldots,\ideal P_\alpha$ 中出現的所有因子和倍數（即可被 $\ideal P$ 整除的那些）。例如，令 $\ideal P^{(i_1)}$ 為 $\ideal P$ 的所有倍數，$\ideal P_{j_1}^{(i_1)}$ 為 $\ideal P^{(i_1)}$ 的所有因子，$\ideal P_{j_1}^{(i_1 i_2)}$ 為 $\ideal P_{j_1}^{(i_1)}$ 的所有倍數，依此類推；一般地，$\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 表示 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ 的所有倍數，而 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ 表示 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 的所有因子。由於總共只涉及有限多個理想 $\ideal P$，這個過程必然在有限步之後中止，也就是說，不再產生與所有先前理想都不同的理想。這樣得到的理想 $\ideal P$ 的全體，事實上構成了一個具有所需性質的組 $G$。

因為按定義，$G$ 連同每個 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ 也包含所有倍數 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$；連同每個 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 也包含所有因子 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$。但是其中也包含 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ 的所有因子，而 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ 的倍數本身又仍然是 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$。因此，不在 $G$ \NFolio{19}{48}中的理想既不能是 $G$ 中理想的因子，也不能是它們的倍數。

但 $G$ 也滿足不可約性條件。若存在分成兩個子組 $G^{(1)}$ 和 $G^{(2)}$ 的分法，並且例如 $G^{(1)}$ 含有 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$（相應地，含有 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$），則它也含有所有先前的理想，因為這些理想交替地是倍數和因子（相應地，是因子和倍數）；所以它也含有 $\ideal P$，從而含有整個組 $G$。對不在 $G$ 中的理想作相同處理，就得到所有 $\ideal P$ 的一個分組 $G_1
\ldots G_\sigma$，並且該分組具有所需性質。這樣的分組是唯一的；因為若 $G'_1
\ldots G'_\tau$ 是第二個分組，而 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$（相應地，$\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$）是 $G'_i$ 的一個元素，則按上面的論證，$G'_i$ 含有整個組 $G$，並且由於不可約性性質，它同 $G$ 相同。

現在令 $\ideal P_{i\mu}$（其中 $\mu$ 從 $1$ 到 $\lambda_i$）表示合併在一個組 $G_i$ 中的那些理想 $\ideal P$；由於所有 $\ideal P$ 都彼此不同，對應於一個最短表示的準素理想 $\ideal Q_{i\mu}$ 就唯一確定。置 \[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{則得}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma];
\] 我們證明，由此已經得到 $\ideal M$ 到相對素-不可約理想的分解。首先要注意，即使 $\ideal R_i=[\ideal Q_{i_1}\cdots\ideal Q_{i\lambda_i}]$ 只是最短表示，定理 XI 仍可應用，因為按定理 IX 的補充，相伴素理想已由此唯一確定。現在，$\ideal R_i$ 的任何相伴素理想 $\ideal P_{i\mu}$ 都不能被 $\ideal R_j$ 的相伴素理想 $\ideal P_{j\nu}$ 整除，反過來也不能；因此按定理 XI，$\ideal R_i$ 和 $\ideal R_j$ 互相相對素。並且按定理 XI，由於組 $G_i$ 的不可約性性質，每個單獨的 $\ideal R_i$ 都是相對素-不可約的，因為在可約情形中所涉及的總是不同於 $\ideal O$ 的理想。再按引理 V，這還是一個約化表示，即使最初只是從由 $\ideal Q$ 給出的最短表示出發。反過來，按定理 XI，每個分解為相對素-不可約理想的分解都導向上面給出的 $\ideal P_{i\mu}$ 的分組。

現在設 \[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\] 是 $\ideal M$ 由相對素-不可約理想給出的第二個表示；它按引理 V 是約化的。於是，正如把這些 $\bar{\ideal R}$ 分解為最大準素理想所表明的那樣，相伴素理想一致；因此，這些素理想的分組也一致，而其唯一性已經在上面證明。於是 $\tau=\sigma$；並且可以選擇記號，使得 $\ideal R_i,
\bar{\ideal R}_i$ \NFolio{19}{49}屬於同一個組。若 \[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\] 是由理想和補給出的表示，則由於 $\bar{\ideal R}_i$ 被歸入同 $\ideal R_i$ 相同的組，按定理 XI，$\ideal L_i$ 對 $\bar{\ideal R}_i$ 也是相對素的，而 $\bar{\ideal L}_i$ 對 $\ideal R_i$ 是相對素的。由於 \[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\] 因此得到 \[
 \ideal R_i\equiv0(\bar{\ideal R}_i);
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i);
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\] 這樣證明了：

\textbf{定理 XII。} \emph{每個理想都能唯一地表示為有限多個互相相對素且相對素-不可約的理想的最小公倍數。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{孤立理想的唯一性。}
\end{center}\nopagebreak[4]

\textbf{定義 VI。} \emph{若最短表示 $\ideal M=[\ideal R,\ideal L]$ 關於 $\ideal L$ 是約化的，並且 $\ideal R$ 的任何相伴素理想都不整除 $\ideal L$ 的任何相伴素理想，換言之，若 $\ideal L$ 對 $\ideal R$ 是相對素的，則稱 $\ideal R$ 為孤立理想。}

於是表示 $\ideal M=[\ideal R,\ideal L]$ 滿足引理 V 中表示 $\ideal M=[\ideal R_i,\ideal L_i]$ 的條件，而引理 V 證明：

\textbf{引理 VI。} \emph{若 $\ideal R$ 是最短表示 $\ideal M=[\ideal R,\ideal L]$ 的一個孤立理想，且該表示關於 $\ideal L$ 是約化的，則該表示關於 $\ideal R$ 也是約化的。}

因此，對孤立理想而言，總是處在約化表示中。在把 $\ideal R$ 和 $\ideal L$ 分解為不可約理想時出現的相伴素理想，互相補足為在 $\ideal M$ 的相應分解中出現的、唯一確定的相伴素理想。於是，屬於 $\ideal R$ 的不可約理想分解的素理想，沒有一個整除屬於 $\ideal M$ 的相應分解的其餘素理想。反過來，若這一條件成立，並且 $\ideal R$ 至少出現在一個關於 $\ideal R$ 約化的表示 $\ideal M=[\ideal R,\ideal L]$ 中，因而也出現在一個約化表示 $\ideal M=[\ideal R,\ideal L^*]$ 中，則按定義 VI，$\ideal R$ 是孤立的。由此得到下列不依賴於特殊補 $\ideal L$ 的定義。

\textbf{定義 VIa。} \emph{$\ideal R$ 稱為孤立理想，如果屬於 $\ideal R$ 的不可約理想分解的素理想不整除屬於 $\ideal M$ 的相應分解的其餘素理想，並且 $\ideal R$ 至少出現在一個關於 $\ideal R$ 約化的表示 $\ideal M=[\ideal R,\ideal L]$ 中。}\footnote{如果引入通常的相伴素理想（§\,5 末尾），則還必須加入一個特殊條件，即 $\ideal L$ 的相伴素理想全都不同於 $\ideal R$ 的相伴素理想。按照定義 VIa，就不再需要預先假定表示關於補是約化的。}

設 \[
 \ideal M=[\ideal R,\ideal L]=[\bar{\ideal R},\bar{\ideal L}]
\] 是 $\ideal M$ 由孤立理想 $\ideal R$ 和 $\bar{\ideal R}$ 以及補 $\ideal L$ \NFolio{19}{50}和 $\bar{\ideal L}$ 給出的兩個表示，並且 $\ideal R$ 和 $\bar{\ideal R}$ 的相伴素理想一致。把 $\ideal L$ 和 $\bar{\ideal L}$ 分別替換為因子 $\ideal L^*$ 和 $\bar{\ideal L}^{*}$，使得表示成為約化的；則 $\ideal L^*$ 和 $\bar{\ideal L}^{*}$ 的相伴素理想也一致。由定理 XI，$\ideal L^*$ 對 $\bar{\ideal R}$ 是相對素的，而 $\bar{\ideal L}^{*}$ 對 $\ideal R$ 是相對素的。由於 \[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\] 於是得到 \[
 \ideal R\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\equiv0(\ideal R);
 \qquad
 \ideal R=\bar{\ideal R};
\] 因此，孤立理想由其相伴素理想唯一確定。這特別加強了關於分解為不可約理想、相應地分解為最大準素理想的定理 VII 和 IX；按照定理 IX 的補充，這裡只需假定最短表示。綜上，得到：

\textbf{定理 XIII。} \emph{在一個理想作為不可約理想、相應地作為最大準素理想的最小公倍數的每個最短表示中，孤立的不可約理想、相應地孤立的最大準素理想，是唯一確定的；不唯一性只涉及非孤立的不可約理想、相應地非孤立的最大準素理想。}\footnote{對於由多項式構成的理想，這一定理在分解為最大準素理想的情形下已由 Macaulay 不加證明地給出；他關於孤立和非孤立（imbedded）準素理想的定義，可以看作下面定義的一種非有理化表述。} \emph{一般地說，孤立理想由其相伴素理想唯一確定。}

在這樣一個由不可約理想、相應地由最大準素理想給出的最短表示中，若理想 $\ideal B_i$、相應地 $\ideal Q_j$ 是非孤立的，則按定義，它們的補 $\ideal A_i$、相應地 $\ideal L_j$ 可被 $\ideal P_i$、相應地 $\ideal P_j$ 整除。因此 \[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{或相應地} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\] 反過來，若這些關係成立，則 $\ideal P_i$、相應地 $\ideal P_j$ 至少整除補的一個相伴素理想，因而按照定理 IX 的補充，也整除 $\ideal L_j$ 的那個因子 $\ideal L_j^*$ 的一個相伴素理想，後者給出關於 $\ideal L_j^*$ 約化的表示。因此 $\ideal B_i$、相應地 $\ideal Q_j$ \NFolio{19}{51}是非孤立的。特別地，若某個不可約理想 $\ideal B_i$ 的相伴素理想在 $\ideal M$ 的分解中出現不止一次，則它總是非孤立的。\emph{所以，非孤立準素理想還可由如下性質刻畫：每個補的某個冪會被它整除；孤立準素理想則由這種情形不可能發生來刻畫。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{把一個理想唯一地表示為互素-不可約理想的乘積。}
\end{center}\nopagebreak[4]

如果作為基礎的環領域 $\Sigma$ 有單位元，也就是說有一個元素 $\varepsilon$，使得對 $\Sigma$ 的每個元素都有 $\varepsilon\cdot a=a$\footnote{由於乘法是交換的，$\Sigma$ 當然至多隻有一個單位元：若 $\varepsilon_1$ 和 $\varepsilon_2$ 是兩個單位元，則 $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$。}，那麼互素理想可以定義如下。

\textbf{定義 VIII。} \emph{若兩個理想 $\ideal R$ 和 $\ideal S$ 的最大公因子是由 $\Sigma$ \protect\Example{16}的所有元素組成的單位理想 $\ideal O=(\varepsilon)$，則稱它們為互素的。若一個理想不能表示為兩兩互素理想的最小公倍數，則稱它為互素-不可約的。}

注意，兩個互素理想總是互相相對素的。按定義，存在元素 $r\equiv0(\ideal R)$ 和 $s\equiv0(\ideal S)$ 使得 $\varepsilon=r+s$。由 $\ideal T\cdot\ideal R\equiv0(\ideal S)$ 得到 $\ideal T\cdot r\equiv0(\ideal S)$，因而 $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$；相應地，由 $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ 得到 $\bar{\ideal T}\equiv0(\ideal R)$。\footnote{反命題不成立：例如 $\ideal R=(x)$ 和 $\ideal S=(y)$ 互相相對素，但並不互素。} 因此引理 V 表明，每個由兩兩互素理想給出的表示也都是約化的。

唯一性證明依賴於定理 X 的類似物：

\textbf{定理 XIV。} \emph{若 $\ideal R$ 與理想 $\ideal S_1
\ldots\ideal S_\lambda$ 中每一個都互素，則 $\ideal R$ 也與 $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$ 互素。反過來，若 $\ideal R$ 和 $\ideal S$ 互素，則 $\ideal R$ 與每個 $\ideal S_j$ 都互素。若 $\ideal R=[\ideal R_1\ldots\ideal R_\mu]$，並且每個 $\ideal R_i$ 都同每個 $\ideal S_j$ 互素，則 $\ideal R$ 和 $\ideal S$ 互素；這裡反命題也成立。}

事實上，若 $\ideal R$ 與每個 $\ideal S_j$ 互素，則存在元素 $s_j$，使得 \[
 s_j\equiv0(\ideal S_j);
 \qquad
 s_j\equiv\varepsilon(\ideal R)
\] 因此 \[
 s_1\cdot s_2\cdots s_\lambda\equiv0(\ideal S);
 \qquad
 s_1\cdot s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,\ideal S)=(\varepsilon).
\] 由於 $(\ideal R,\ideal S)$ \NFolio{19}{52}可被每個 $(\ideal R,\ideal S_j)$ 整除，反命題隨之成立。同一論證反覆應用，即得第二部分。因為若在固定的 $i$ 下 $\ideal R_i$ 與 $\ideal S_1,
\ldots,\ideal S_\lambda$ 互素，則 $\ideal R_i$ 與 $\ideal S$ 互素；若這對每個 $i$ 都成立，則由於互素性是相互的，$\ideal S$ 與 $\ideal R$ 互素。反過來，$\ideal R$ 與 $\ideal S$ 的互素性給出 $\ideal S$ 與 $\ideal R_i$ 的互素性，因而也給出 $\ideal R_i$ 與 $\ideal S_j$ 的互素性。

分解為互素-不可約理想的存在性和唯一性的證明，\footnote{分解的存在性仍可直接仿照 §\,2 來證明；唯一性證明也可以直接進行（參見引言中關於 Schmeidler 以及 Noether--Schmeidler 的說明）。這裡給出的證明同時說明了互素-不可約理想的結構。} 與相對素理想的相應證明一樣，歸結為一個唯一的分組。不過，由定理 XII，$\ideal M$ 的相對素-不可約理想 $\ideal R_1,
\ldots,\ideal R_\sigma$ 已經唯一確定，所以這裡不需要再回到相伴素理想。

我們把 $\ideal M$ 的唯一確定的相對素-不可約理想 $\ideal R_1,
\ldots,\ideal R_\sigma$ 分成若干組，使得\emph{一組中的每個理想都同任何另一組中的每個理想互素，而單獨一組不能再分成兩個子組，使得一個子組的每個理想都同另一個子組的每個理想互素}。這樣的分組如下得到：按定義，單個的組 $G$ 連同每個理想 $\ideal R$ 一起，也必須包含所有不與 $\ideal R$ 互素的理想。設這些理想為 $\ideal R_{i_1}$；再設 $\ideal R_{i_1i_2}$ 不與這些理想互素；一般地，設 $\ideal R_{i_1\ldots i_\lambda}$ 不與 $\ideal R_{i_1\ldots i_{\lambda-1}}$ 互素。由於總共只涉及有限多個理想，這個過程必須在有限步後中止，也就是說，不再給出與所有先前理想都不同的理想；這樣得到的理想全體構成一個具有所需性質的組 $G$。因為按照 $G$ 的構造，所有不含於 $G$ 的理想都同 $G$ 中所含的一切理想互素。再設有一個分成兩個子組 $G^{(1)}$ 和 $G^{(2)}$ 的分法，並設例如 $\ideal R_{i_1\ldots i_\lambda}$ 是 $G^{(1)}$ 的元素。由於互素性是相互的，$G^{(1)}$ 這時也必須包含 $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$，因而也包含 $\ideal R$，從而包含整個組 $G$，這就證明了不可約性。對不含於 $G$ 的組作相應處理，就得到所有 $\ideal R$ 的一個分組 $G_1,
\ldots G_\tau$。

\NFolio{19}{53}該分組是唯一的：若 $G'_1,
\ldots G'_{\tau'}$ 是第二個分組，並且 $\ideal R_{i_1\ldots i_\lambda}$ 是 $G'_i$ 的一個元素，則 $G'_i$ 含有 $\ideal R$，從而含有 $G_1$；又由不可約性條件，它不能含有不同於 $G_1$ 的元素；於是 $G'_i$ 等於 $G_1$。

令 $\ideal T_i$ 為合併在組 $G_i$ 中的那些理想 $\ideal R$ 的最小公倍數。我們證明 \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\] 是 $\ideal M$ 由互素-不可約理想給出的一個表示。先把各 $\ideal T$ 分解為 $\ideal R$，即可看出 $[\ideal T_1\cdots\ideal T_\tau]$ 的確表示 $\ideal M$。由定理 XIV，各 $\ideal T$ 兩兩互素，並且每個 $\ideal T$ 都是互素-不可約的。這證明了這種表示的存在性。

為證唯一性，設 $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ 是同類的第二個表示。把各 $\bar{\ideal T}$ 分解為相對素-不可約理想 $\ideal R$，定理 XIV 表明，出現在不同 $\bar{\ideal T}$ 中的理想 $\ideal R$ 互相互素，因而也互相相對素；所以它們同 $\ideal M$ 的唯一確定的相對素-不可約理想 $\ideal R$ 一致。各 $\bar{\ideal T}_i$ 還按照定理 XIV 誘導出這些 $\ideal R$ 的一個具有上述性質的分組 $G'_i$。由於該分組唯一，並且每個 $\bar{\ideal T}_i$ 又由組 $G'_i=G_i$ 唯一確定，故有 $\bar{\ideal T}_i=\ideal T_i$；唯一性得證。

對於兩兩互素的理想，最小公倍數還等於乘積。因為由定理 XIV，若 $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$，則補 $\ideal L_i$ 也同 $\ideal T_i$ 互素；於是存在元素 \[
 t_i\equiv0(\ideal T_i);
 \qquad
 l_i\equiv0(\ideal L_i);
 \qquad
 \varepsilon=t_i+l_i.
\] 由 $f\equiv0(\ideal T_i)$ 和 $f\equiv0(\ideal L_i)$ 得到 \[
 f=f\varepsilon=ft_i+fl_i
 \quad\text{從而也有}\quad
 f\equiv0(\ideal L_i\cdot\ideal T_i).
\] 反過來，$\ideal L_i\cdot\ideal T_i$ 可被 $[\ideal L_i,\ideal T_i]$ 整除，於是 $[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$；繼續對 $\ideal L_i$ 作同樣處理，得到 \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\] 因此：

\textbf{定理 XV。} \emph{每個理想都能唯一地表示為有限多個兩兩互素且互素-不可約的理想的乘積。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{將研究擴展到模。不可約模分解中分量個數的相等性。}
\end{center}\nopagebreak[4]

\NFolio{19}{54}現在我們說明，前三節中關於\emph{不可約}理想而非準素理想和素理想的內容，在較弱的假設下仍然有效。那些部分沒有使用乘法交換律，而只涉及理想作為模的性質。因此它們對於關於非交換領域的模仍然有效；這類模現在需要定義。模的定義以一個具有下列性質的\emph{雙重領域 $(\Sigma,T)$} 為基礎：

\emph{$\Sigma$ 是一個抽象定義的非交換環}，也就是說，$\Sigma$ 是由元素 $a,b,c,\ldots$ 組成的系統，對它定義了兩種合成：環加法 $(\#)$ 和環乘法 $(\times)$；它們滿足 §\,1 中列出的法則，除了環乘法的交換律 4。

$T$ 是由元素 $\alpha,\beta,\gamma,\ldots$ 組成的系統；它同 $\Sigma$ 相關聯，也定義了兩種合成：\emph{加法}，它由任意兩個元素 $\alpha,\beta$ 唯一地產生第三個元素 $\alpha+\beta$；以及 \emph{$T$ 的元素 $\alpha$ 同 $\Sigma$ 的元素 $c$ 的乘法}，它唯一地產生 $T$ 的一個元素 $c\cdot\alpha$。\footnote{這裡處理的是一種「右側」乘法、一個「右側」領域 $T$，因而也處理「右側」模和理想。若對 $T$ 改以左側乘法 $\alpha\cdot c$ 為基礎，則得到相應的左側模和理想理論；$M$ 將連同 $\alpha$ 一起包含 $\alpha\cdot c$。結合律則取形式 $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$。}

這些合成滿足下列法則：
\begin{enumerate}
\item 加法結合律：$(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$。
\item 加法交換律：$\alpha+\beta=\beta+\alpha$。
\item 無限制且唯一的減法法則：在 $T$ 中有且只有一個元素 $\xi$ 滿足方程 $\alpha+\xi=\beta$（記作 $\xi=\beta-\alpha$）。
\item 乘法結合律：$a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$。
\item 分配律：\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
由這些條件，如所周知，可推出零元的存在，以及減法同乘法結合時分配律也成立：\[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta;
\] 其中 $(\dot{-})$ 表示 $\Sigma$ 中的減法。\emph{若 $\Sigma$ 含有單位元 $\varepsilon$，則還要求對 $T$ 的每個元素 $\alpha$ 都有 $\varepsilon\cdot\alpha=\alpha$。}

所謂 $(\Sigma,T)$ \NFolio{19}{55}中的模 $M$，指 $T$ 的元素系統，滿足兩個條件：
\begin{enumerate}
\item \emph{連同 $\alpha$，$M$ 也含有 $c\cdot\alpha$，其中 $c$ 是 $\Sigma$ 的任意元素。}
\item \emph{連同 $\alpha$ 和 $\beta$，$M$ 也含有差 $\alpha-\beta$}；因而連同 $\alpha$，對每個整數 $n$ 也含有 $n\alpha$。\footnote{整數在這裡仍理解為縮寫符號，而不是環元素。}
\end{enumerate}
按此定義，\emph{$T$ 本身構成 $(\Sigma,T)$ 中的一個模}。若特殊地，領域 $T$ 及其上所規定的合成同領域 $\Sigma$ 及其上有效的合成一致，則模 $M$ 成為 $\Sigma$ 中的右理想 $\ideal M$。若再假設 $\Sigma$ 交換，則得到通常的理想概念；因此它是模概念的一個特殊情形。\footnote{最簡單的模例子是整係數線性型的模：這裡 $\Sigma$ 由所有有理整數構成，而 $T$ 由所有整係數線性型構成。若在 $\Sigma$ 和 $T$ 中取代數整數而非有理整數，或例如取所有偶數，則得到稍一般的模。若不考慮線性型，而每次把全部係數的總體看作一個元素，則 $\Sigma$ 和 $T$ 中的合成實際上不同。非交換多項式環領域中的理想，是 Noether--Schmeidler 合作論文的主題。其他特殊非交換領域中的理想，在 Hurwitz 關於四元數數論的講義（Berlin, Springer 1919）以及那裡引用的 Du Pasquier 的著作中處理。}

對於模，§\,1 的所有定義仍然有效。因此 $\alpha\eqzero{M}$，相應地 $N\eqzero{M}$，表示 $\alpha$，相應地 $N$ 的每個元素，都是 $M$ 的元素；換言之，$\alpha$，相應地 $N$，可被 $M$ 整除。若 $M$ 含有不同於 $N$ 的元素，則 $M$ 是 $N$ 的真因子；由 $N\eqzero{M}$ 和 $M\eqzero{N}$ 推出 $M=N$。最大公因子和最小公倍數的定義同樣逐字保持。若模 $M$ 特別含有有限多個元素 $\alpha_1\ldots\alpha_\varrho$，使得 $M=(\alpha_1\ldots\alpha_\varrho)$ 也就是說，對每個 $\alpha\eqzero{M}$ 有 \[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\] 其中 $c_i$ 是 $\Sigma$ 中的量，而 $n_i$ 是整數，則稱 $M$ 為\emph{有限模}，並稱 $\alpha_1\ldots\alpha_\varrho$ 為\emph{模基}。

\emph{以下我們同 §\,1 一樣，只以滿足有限性條件的領域 $(\Sigma,T)$ 為基礎：$(\Sigma,T)$ 中的每個模都是有限的，因而有一個模基。}

對於這樣的領域 $(\Sigma,T)$，定理 I 關於有限鏈的結論也對模成立，正如那裡給出的證明所表明的；於是 §§\,2 和 3 的所有前提都滿足。定義 I 以及關於最短表示和約化表示的引理 I 可直接轉移；關於每個模可表示為有限多個不可約模的最小公倍數的定理 \NFolio{19}{56}II 也同樣轉移，其中引理 II 表明，每個這樣的最短表示同時也是約化的。定理 III 也仍然有效，它通過補的性質表達一個模的可約性；由此推出引理 III，最後推出定理 IV，它斷言\emph{一個模作為不可約模的最小公倍數的兩個不同最短表示中，分量個數相等}。定理 IV 還給出引理 IV，作為引理 I 中關於約化表示命題的逆命題。

\emph{補充。} 同一論證表明，如果對於雙邊領域 $T$，也就是同時為右側和左側的領域，在各處都把模理解為\emph{雙邊模}，即連同 $\alpha$ 也含有 $c\cdot\alpha$ 和 $\alpha\cdot c$，並且連同 $\alpha$ 和 $\beta$ 也含有 $\alpha-\beta$ 的模，那麼所有這些定理和定義仍然有效。

這些定理全都只依賴於\emph{整除性}和\emph{最小公倍數}的概念，而進一步的唯一性定理則本質上依賴於\emph{乘積概念}，因此不能直接轉移。於是，準素理想和素理想的定義不能轉移到模，因為 $T$ 的兩個量的乘積沒有定義。即使形式上可轉移到非交換環，這一轉移也會失去意義，因為在這裡相伴素理想的存在不能證明；\footnote{因為由 $p_1^{\lambda_1}\eqzero{\ideal Q}$；$p_2^{\lambda_2}\eqzero{\ideal Q}$，這裡不能推出 $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$；同樣，由 $(a\cdot b)^\lambda\eqzero{\ideal Q}$ 也不能推出 $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$。因此，$\ideal P$ 既不能被證明為一個理想，也不具有素理想的性質。--- 對於雙邊理想，確實可以證明 $\ideal P$ 是理想，但不能證明它是素理想。} \protect\Example{54}證明一個不可約理想是準素理想也同樣失敗。下面的唯一性定理正以這兩個事實為基礎。相反，若非交換環有單位元，則可以定義互素和互素-不可約理想；而在定理 II 的證明中所用的論證表明，每個理想都可以表示為\emph{有限多個}兩兩互素且互素-不可約理想的最小公倍數。\footnote{對於特殊的「完全可約」理想，這裡也可以建立唯一性定理；參見 Noether--Schmeidler 合作論文。}

最後，我們給出一個足以保證 $(\Sigma,T)$ 中有限性條件成立的判據：\emph{若 $\Sigma$ 含有單位元並滿足有限性條件，並且 $T$ 本身是 $(\Sigma,T)$ 中的一個有限模，則 $(\Sigma,T)$ 中的每個模都是有限的。}

\NFolio{19}{57}事實上，由 $\Sigma$ 中單位元的存在，對於 \[
 \ideal M=(f_1
 \ldots f_\varrho);\qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\] 其中 $\bar b_i$ 是 $\Sigma$ 的元素而 $n_i$ 是整數，還得到一個表示 \[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\] 其中 $b_i$ 屬於 $\Sigma$。因為 $f_i=\varepsilon f_i$，所以 $n_if_i=n_i\varepsilon f_i$；而 $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ 屬於 $\Sigma$，故 $b_i=\bar b_i+n_i\varepsilon$ 是 $\Sigma$ 的元素。關於 $T$ 的假設說明，$T$ 的每個元素 $\alpha$ 都有表示 \[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\] 因而也有 \[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\] 第二個表示如上同樣由第一個表示推出，因為 $\varepsilon\tau_i=\tau_i$。

當 $\alpha$ 遍歷 $(\Sigma,T)$ 中模 $M$ 的元素時，$\tau_k$ 的係數 $a_k$ 遍歷 $\Sigma$ 的一個理想 $\ideal M_k$；由前述，對每個 $a_k\eqzero{\ideal M_k}$ 有 \[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\] 令 $\alpha^{(i)}$ 為 $M$ 的一個元素，其 $\tau_k$ 的係數為 $a_k^{(i)}$。則 $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ 是屬於 $M$ 的元素，並且只依賴於 $\tau_1,
\ldots,\tau_{k-1}$。對這些不再含 $\tau_k$ 且構成一個模 $M'$ 的元素全體重複這一過程；經過有限次重複即證明斷言。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{多項式領域的特殊情形。}
\end{center}\nopagebreak[4]

1. 設作為基礎的環領域 $\Sigma$ 由 $x_1
\ldots x_n$ 中具有任意復係數的所有多項式組成。由 Hilbert 的模基定理（Ann. 36），有限性條件對它成立。現在的問題是\emph{我們的定理同消去理論和模理論中的已知定理的關係}。

這種關係由 Hilbert 一個已知定理的下列特殊情形建立：\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), §\,3, 第 313 頁.}

若對於 $x_1
\ldots x_n$ 的每個（有限的）值系統，只要它是一個素理想 $\ideal P$ 的所有多項式的零點（$\ideal P$ 的零點），$f$ 都等於零，則 $f$ 可被 $\ideal P$ 整除。換言之，一個素理想 $\ideal P$ 由在其零點上為零的多項式的\emph{全體}組成。\footnote{正如 Lasker 所示 [Math. Ann. 60 (1905), 第 607 頁]，這個特殊情形對於齊次型也可以直接證明；反過來，Hilbert 定理在齊次和非齊次情形中也可由它重新推出。我們可把該定理表述如下：若理想 $\ideal R$ 在 $\ideal M$ 的所有零點上消失，則 $\ideal R$ 的某個冪可被 $\ideal M$ 整除。這個定理以及上述特殊情形，只有當 $x$ 的取值範圍\emph{代數閉}時才成立；所以它不能僅從我們的定理推出，而必須使用根的存在，例如在利用如下事實之處：若一個理想的零點只由 $x_1=0,
\ldots,x_n=0$ 組成，則它包含 $x$ 的從某一維數起的所有冪乘積。剩餘證明可藉助我們的定理，相比 Lasker 的證明有所簡化。因為 Lasker 還必須訴諸 Hilbert 定理來證明一個理想分解為最大準素理想。}

因此，若乘積 $f\cdot g$ 在 $\ideal P$ \NFolio{19}{58}的所有零點上消失，則至少有一個因子消失；這些零點形成一個\emph{不可約代數簇}。反過來，如果採用這個不可約代數簇的定義，則在一個不可約代數簇上消失的所有多項式的全體形成一個素理想。因此，素理想和不可約代數簇一一對應。由於 $\ideal P^\varrho\eqzero{\ideal Q}$ 且 $\ideal Q\eqzero{\ideal P}$，準素理想的零點同其相伴素理想的零點一致。\footnote{Macaulay（參見引言）把準素理想的這一性質，即擁有一個不可約代數簇，取作定義；Lasker 則只把一個代數簇的\emph{維數}概念納入定義，其餘則\emph{抽象地}定義。只在 $x_1=0,
\ldots,x_n=0$ 處消失的準素理想，在 Lasker 那裡具有特殊地位。} 因此，一個理想作為最大準素理想的最小公倍數的表示，給出了該理想所有零點到不可約代數簇的分解；並且，正如 Lasker 所示，反命題也成立。\emph{因此，相伴素理想唯一性的證明，在這裡對應於消去理論中關於一個代數簇可唯一分解為不可約代數簇的基本定理}；對於某些特殊多項式領域，在那裡多項式不能按該領域的不可約多項式唯一表示為乘積，因而也不存在消去理論，這一證明可作為該消去理論定理的等價物。

同孤立準素理想對應的不可約代數簇，正是那些出現在「最小預解式」中的代數簇；\footnote{例如參見 J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), 第 235 頁.} 因為每個非孤立最大準素理想的零點，同時也是至少一個孤立最大準素理想的零點，即其相伴素理想可被非孤立理想的相伴素理想整除的那一個。孤立準素理想的唯一性由此在指數中給出新的不變量重數。關於把準素理想分解為不可約理想的唯一性定理，也可視為在重數意義上對消去理論的補充。

\NFolio{19}{59}經過這些說明，各種不同分解可按它們關於代數簇的行為來解釋。兩兩互素理想對應於沒有共同零點的代數簇；對於互相相對素的理想，一個理想的任何不可約代數簇都不同時是公共零點；最大準素理想只在彼此全都不同的不可約代數簇上消失；而在分解為不可約理想時，相同的不可約代數簇也可以多次出現。

還應注意，也可用所有齊次型的領域代替一般的多項式領域作為基礎；因為容易驗證，在那裡有效的合成下，一般定理仍然成立，其中加法只對同一維數的型定義。\footnote{在不唯一情形中，非齊次分解可以同齊次分解並存，這由例子 $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$ 表明。}

按上面所述，四種不同分解的一個最簡單的例子------其公式見下------例如由一條直線和兩條與它異面而彼此相交的直線給出，後兩條直線之一含有一個不同於交點的、具有較高重數的點。分解為互素-不可約理想，對應於分解為這條直線和與它異面的簇；在分解為相對素-不可約理想時，這個簇分裂為那兩條直線；分解為最大準素理想，對應於把具有較高重數的點分離出來；而分解為不可約理想，則要求把這個點再加以分解。

取這個點為原點，取通過它的直線為 $y$ 軸，取與該直線相交的直線平行於 $x$ 軸，取與它們異面的直線平行於 $z$ 軸，則這樣的構形例如由下列\emph{不可約理想}\footnote{其中前三個作為素理想是不可約的；$\ideal B_4$ 不可約，因為它只有因子 $(x^2,y,z)$ 和 $(x,y,z)$；$\ideal B_5$ 不可約，因為\emph{每個}因子都含有多項式 $xy$。} 表示：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
\emph{相伴素理想}為：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
\emph{最大準素理想}為：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
\emph{相對素-不可約理想}為：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
\emph{互素-不可約理想}為：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
由此得\emph{總理想}：
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
其中 & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
這裡理想 $\ideal B_1$、$\ideal B_2$、$\ideal B_3$ \NFolio{19}{60}是孤立的，因而在分解為不可約理想和分解為最大準素理想時也唯一確定。理想 $\ideal B_4$ 和 $\ideal B_5$ 以及相應的 $\ideal Q_4$ 是非孤立的；它們並不唯一確定，例如可以換成
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z),\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z);
\)}\par
 同樣，$\ideal Q_4$ 可以換成
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. 正如一般的（以及整係數的）多項式領域一樣，每個\emph{由多項式組成的有限整環}------如 Hilbert 的模基定理所示------也滿足有限性條件\footnote{反過來，如果一個多項式領域滿足有限性條件，並且每個多項式至少有一個表示，其中乘子關於 $x$ 的次數較低，則該領域是一個有限整環。}，其中係數可以取自任意的域。我們再舉一個關於\emph{所有偶多項式的領域}的例子；這是最簡單的領域，其中由於 $x^2\cdot y^2=(xy)^2$，多項式沒有用該領域的不可約多項式表示的唯一乘積表示。所考慮的構形與上例相同，現在它由下列\emph{不可約理想}給出：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x^2-1,xy,y^2,yz);\qquad
 \ideal B_2=(y^2-1,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\)}\par\medskip
\emph{相伴素理想}為：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\)}\par\medskip
$\ideal P_1$ 是素理想，這由該領域的每個多項式都具有下列形式推出：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)}\par\smallskip
於是設
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\)}\par\smallskip
\NFolio{19}{61}則由 $f_1\cdot f_2\eqzero{\ideal P_1}$ 推出下列方程成立：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0
\)}\par
從而 $f_1\eqzero{\ideal P_1}$ 或 $f_2\eqzero{\ideal P_1}$。完全同樣可見 $\ideal P_2$ 是素理想；$\ideal P_3$ 是素理想，因為該領域的每個多項式模 $\ideal P_3$ 都同餘於 $y^2$ 的一個多項式；$\ideal P_4$ 由該領域的所有多項式組成。因此 $\ideal B_1$、$\ideal B_2$ 和 $\ideal B_3$ 作為素理想也是不可約的；而 $\ideal B_4$ 和 $\ideal B_5$ 各自只有唯一的真因子 $\ideal P_4$，所以必然不可約。

由這些不可約理想得到\emph{最大準素理想}：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2);
\)}\par\medskip
 \emph{相對素-不可約理想}：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\)}\par\medskip
 \emph{互素-不可約理想}：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2).
\)}\par\medskip
與第一個例子一樣，有：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5];
\)}\par
\noindent 其中 \(\displaystyle
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad
 \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1;
\)\par
\noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad
其中 \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par
其餘的不可約理想以及相應的最大準素理想 $\ideal B_1$、$\ideal B_2$、$\ideal B_3$ 作為孤立理想是唯一確定的。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{數論和微分表達式理論中的例子。}
\end{center}\nopagebreak[4]

1. 設作為基礎的領域 $\Sigma$ 由所有\emph{偶有理整數}組成。於是 $\Sigma$ 可以同所有有理整數的領域建立一一對應，即令 $\Sigma$ 中的每個數 $2a$ 對應於數 $a$。由此立即推出，$\Sigma$ 中的每個理想都是主理想 $(2a)$，其中在理想的每個元素 $2c$ 的基表示 $2c=n\cdot2a$ 中，奇數 $n$ 只是有限和的縮寫。

該領域的\emph{素理想}是 $\ideal P_0=\ideal O=(2)$ 以及 $\ideal P=(2p)$，其中 $p$ 表示奇素數；因此每個素理想都可被 $\ideal P_0$ 整除，但不可被其他素理想整除。\emph{準素理想}為 \[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{與}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\] 它們同時也是\emph{不可約理想}；並且根據關於素理想所說的，屬於不同奇素數的兩個理想互相相對素，但沒有任何 $\ideal Q$ 對任何 $\ideal Q_{\varrho_0}$ 相對素\footnote{事實上，對奇素數 $p_1\ne p_2$，由 $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ 總得到 $2b\eqzero{2p_2^{\varrho_2}}$；但由 $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ 只能得到 $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$。}；因而 $\ideal Q_{\varrho_0}$ 是唯一的非孤立準素理想。$a$ 到素數冪的唯一分解，對應於理想 \NFolio{19}{62}$(2a)$ 由最大準素、同時不可約的理想給出的\emph{唯一}表示：\[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1},\ldots,(2p_\alpha)^{\varrho_\alpha}];
\] 因此在這裡，同多項式領域中的例子不同，即使\emph{非孤立}最大準素理想也是\emph{唯一}確定的。若 $\varrho_0=0$，這同時也是由互相相對素的理想給出的表示；而若 $\varrho_0>0$，則該理想是相對素-不可約的。

所以，在所有整數構成的領域中四種不同分解彼此重合，而在這裡，一方面只有分解為最大準素理想和分解為不可約理想這兩種分解重合；另一方面，當 $\varrho_0>0$ 時，互素-不可約分解（每個理想都是互素-不可約的，因為該領域沒有單位元）和相對素-不可約分解重合；而當 $\varrho_0=0$ 時，互素-不可約分解和相對素-不可約分解變得不同。同時，在這裡已經得到一個例子，其中一個素理想可被另一個素理想整除而不與它相同；更一般地可以看出，\emph{由整除性並不推出乘積表示}。後一事實------這是該領域沒有單位元的結果------也說明，儘管每個理想都是主理想，該領域中的數並不存在用該領域的不可約數表示的唯一乘積表示；因此，引入最小公倍數就成為必要。還應注意，如果不用所有偶整數，而以所有\emph{可被一個固定素數或素數冪整除的數}為基礎，情況也保持完全\emph{相同}。

不過，如果 $\Sigma$ 由\emph{所有可被一個合數} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$ \emph{整除的數}構成，則\emph{不可約理想和準素理想也會變得不同}。每個理想仍然是主理想 $(g\cdot a)$，\emph{素理想}仍然是 $\ideal P_0=\ideal O=(g)$；$\ideal P=(g\cdot p)$，其中 $p$ 是不同於整除 $g$ 的素數 $\mathfrak p$ 的一個素數。但是\emph{不可約理想}為 $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$；$\ideal B_\varrho=(g\cdot p^\varrho)$；\emph{準素理想}為 $\ideal Q_\varrho=\ideal B_\varrho$ 以及不同於不可約理想的 $
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu})
$，其中 $\ideal B_{\lambda_i}$ 和 $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ 全都有同一個相伴素理想 $\ideal P_0=(g)$。這裡分解為不可約理想仍然唯一，因而分解為最大準素理想也唯一；所以在這裡非孤立理想也同樣唯一確定。

2. \emph{非交換環領域}的一個例子由 Noether-Schmeidler \NFolio{19}{63}論文中處理的非交換多項式領域中的理想論給出。特別地，那裡涉及的是「完全可約」的理想，也就是說，其分解的分量兩兩互素並且沒有真因子的理想；這些分量因而更是不可約的。因此，作為那裡所證明的同構性的補充，按 §\,9 還得到兩個不同分解中\emph{分量個數的相等}。對於作為該論文的特殊情形而出現的偏或常線性微分表達式系統的分解，由此得到一個結果，這個結果即使在單個常線性微分表達式的已知情形中也似乎未曾被注意到。

同時，固定理想 $\ideal M$ 的所有剩餘類所成的系統 $T$，連同非交換多項式領域 $\Sigma$，給出一個雙重領域 $(\Sigma,T)$，其中 $T$ 對 $\Sigma$ 具有模性質。因為兩個剩餘類之差仍是一個剩餘類，而一個剩餘類同任意多項式的乘積也仍如此；然而兩個剩餘類的乘積並不存在（前引文，§\,3）。因此，那裡稱為「子群」的剩餘類系統，給出了雙重領域 $(\Sigma,T)$ 中的模的例子，其中基礎環領域 $\Sigma$ 是非交換的。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{初等因子理論中的例子。}
\end{center}\nopagebreak[4]

這裡所說的是由一般發展所決定的初等因子理論的理解方式，不過該理論本身被假定為\emph{已知}。

令 $\Sigma$ 為所有含 $n^2$ 個元素的整矩陣構成的領域，加法和乘法按矩陣的通常意義定義。於是 $\Sigma$ 是一個\emph{非交換環領域}；因此理想一般是單側的，雙邊理想只是特殊情形。\footnote{這些領域的理想論是 Du Pasquier 的論文的主題：Zahlentheorie der Tettarionen, Zürich 學位論文, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906); Zur Theorie der Tettarionenideale, 同刊, 52 (1907)。第二篇的內容是證明每個理想都是主理想。}

我們首先證明\emph{每個理想都是主理想}。為此，我們（在右理想的情形中）對每個矩陣 $A=(a_{ik})$ \NFolio{19}{64}配以整係數線性型的模 \[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,\ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\]。反過來，每個給出 $\mathsf{A}$ 的一個基的矩陣都對應於這個模，因而除了 $A$ 之外，還有 $UA$，其中 $U$ 是么模的。更一般地，對乘積 $PA$，對應一個模 $\mathsf{B}$，它是 $\mathsf{A}$ 的倍數。$\mathsf{A}$ 中的單個線性型由這樣的矩陣 $P$ 給出，即這些矩陣只有一行非零。

現在令 $A_1,A_2,\ldots,A_\nu,\ldots$ 為理想 $\ideal M$ 的所有元素；令 $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ 為配給它們的模；令 $\mathsf{A}$ 為這些模的最大公因子，而 $UA$ 為配給這個模 $\mathsf{A}$ 的最一般矩陣。按最大公因子的定義，對 $\mathsf{A}$ 中的每個單個線性型，都對應一個矩陣 $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$，其中如上所述，各 $P$ 只有一行非零。由此可知，對應於 $\mathsf{A}$ 的一個基的矩陣 $A$，也有這樣的表示，而且現在用一般的 $P$，因而成為 $\ideal M$ 的元素。又由於每個模 $\mathsf{A}_i$ 都可被 $\mathsf{A}$ 整除，每個矩陣 $A_i$ 也可被 $A$ 整除；\emph{$A$，以及一般地 $UA$，構成 $\ideal M$ 的一個基。}若處理左理想，則相應地要把每個矩陣的列看作一個模的基；每個理想都是主理想，對它而言，除 $A$ 以外，$AV$ 也是一個基，其中 $V$ 是任意么模矩陣。

為了同初等因子理論相聯繫，下面我們以\emph{雙邊理想}為基礎；因此特別地，只要 $A$ 屬於理想，則 $PAQ$ 也屬於理想。由前述，這種理想的最一般基為 $UAV$，其中 $U$ 和 $V$ 都是么模的。於是基元素窮盡一個\emph{等價矩陣類}\footnote{單側理想的基元素對應於右類或左類。}，並且理想和類之間存在一一對應，因而理想同該類的初等因子系統 $(a_1\mid a_2\mid\cdots\mid a_n)$ 之間也存在一一對應；這裡 $a_i$ 如所周知是非負整數，每一個都整除下一個。因此，由初等因子確定的標準形中出現的該類矩陣，可看作理想的一個特殊基；理想、相應地類的整除性，推出初等因子的整除性，反過來也成立。

但 Du Pasquier 已在前引文 §\,11 中證明，對於每個雙邊理想，秩為 $n$，並且所有初等因子一致。為了能夠考察一般初等因子的情形，我們必須不是從理想出發，而是直接從雙邊類出發（這些類同樣用大德文字母表示）。一個類 $\mathfrak A=UAV$ \NFolio{19}{65}可被另一個類 $\mathfrak B$ 整除，是指 $A=PBQ$。

一般地說：\emph{兩個類的最小公倍數（最大公因子）通過形成相應初等因子系統的最小公倍數（最大公因子）而得到}。\footnote{在論文 Zur Theorie der Moduln, Math. Ann. 52 (1899), 第 1 頁中，E. Steinitz 通過初等系統的最小公倍數和最大公因子定義類的最小公倍數（最大公因子）。獨立地，類的最小公倍數作為「Kongruenzkomposition」出現在 H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), 第 1 頁中。} 因為設 $(a_1\mid a_2\mid\cdots\mid a_n)$；$(b_1\mid b_2\mid\cdots\mid b_n)$；$(c_1\mid c_2\mid\cdots\mid c_n)$--其中 $c_i=[a_i,b_i]$--分別是 $\mathfrak A$、$\mathfrak B$ 和 $\mathfrak C^*$ 的初等因子系統，並令 $\mathfrak C=[\mathfrak A,\mathfrak B]$。於是 $\mathfrak C^*$ 可被 $\mathfrak A$ 和 $\mathfrak B$ 整除，因而可被 $\mathfrak C$ 整除；反過來，$\mathfrak C$ 的初等因子可被 $\mathfrak C^*$ 的初等因子整除，所以 $\mathfrak C$ 可被 $\mathfrak C^*$ 整除，從而 $\mathfrak C=\mathfrak C^*$。最大公因子的證明相應得到。

因此，初等因子 \protect\Example{17}$a_i$ 唯一表示為素數冪的最小公倍數，對應於把 $\mathfrak A$ 表示為類 $\mathfrak Q$ 的最小公倍數，這些類的初等因子由一個素數的冪給出，記號為 \[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0);
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\] 特別地，若秩 $\varrho$ 等於 $n$，則這裡得到一個由互素且互素-不可約類給出的分解；儘管領域非交換，該分解仍然唯一。

類 $\mathfrak Q$ 可以進一步分解為對應於下列初等因子系統的類：\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1});\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots;\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\] 其中在 $\mathfrak B_\nu$ 中數 $1$ 出現 $(\nu-1)$ 次。例如，如果 $r_1=r_2=\cdots=r_\mu=0$，則 $\mathfrak B_1\ldots \mathfrak B_\mu$ 等於單位類，應從分解中省去；若 $\varrho=n$，對 $\mathfrak B_{\varrho+1}$ 也同樣如此。再若例如 $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$，則 $\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$ 是 $\mathfrak B_\nu$ 的真因子，也應刪去。把剩下的那些記作 $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$，它們現在給出一個最短表示。於是 $\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ 是 \emph{$\mathfrak Q$ 分解為不可約類的唯一分解}。事實上，設 $\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ 可表示為 $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ 和 $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$ 的最小公倍數：那麼，在 $\mathfrak C$ 和 $\mathfrak D$ 的初等因子系統中，數 $1$ 必須位於前 $(\nu-1)$ 個位置；在第 $\nu$ \NFolio{19}{66}個位置，指數 $s_1$ 或 $t_1$ 中的一個，例如 $s_1$，必須等於 $r_\nu$。但是由於 $r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu$ 得到 $\mathfrak C=\mathfrak B_\nu$，所以 $\mathfrak B_\nu$ 是\emph{不可約的}\footnote{不過，$\mathfrak B$ 仍然可分解為單側類；這裡初等因子和類之間不再有唯一關係，因而也不再有到不可約單側類的唯一分解。下面這個由 H. Brandt 告知我的例子，展示了分解為右側類的情形（其中類由基矩陣、或由相應模表示）：\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\] 事實上，模 $(\xi,p\eta)$、$(p\xi,\eta)$ 和 $(p\xi,(p-1)\xi+\eta)$ 各自唯一的真因子都是模 $(\xi,\eta)$，因而它們不可約並且彼此不同。}。對 $\mathfrak B_{\varrho+1}$ 也同樣成立，只需把 $p$ 替換為 $0$。但是，正如形成最小公倍數所表明的，每個這樣的不可約類給出一個確定指數，以及該指數在 $\mathfrak Q$、相應地在 $\mathfrak A$ 的初等因子系統中第一次出現的位置；而 $\mathfrak B_{\varrho+1}$ 給出秩。由於這些數由 $\mathfrak Q$、相應地 $\mathfrak A$ 的初等因子系統唯一確定，並且由於初等因子和類之間的關係是一一對應的，所以 $\mathfrak Q$ 以及任意類到不可約類的分解都是\emph{唯一的}。

綜上：\emph{元素個數有界的整數矩陣的每個雙邊類 $\mathfrak A$，都可以唯一地表示為有限多個不可約雙邊類的最小公倍數。每個不可約類表示 $\mathfrak A$ 的初等因子系統中的一個固定素因子、一個相應指數，以及該指數第一次出現的位置。與因子 $0$ 對應的不可約類給出 $\mathfrak A$ 的秩。}

\begin{flushleft}
Erlangen, 1920 年 10 月。
\end{flushleft}
\begin{center}
（1920 年 10 月 16 日收稿。）
\end{center}

\PaperStart{20}{1922}{絕對不可約性的一個代數判據}\NFolio{20}{26}
\setcounter{footnote}{0}
\section*{20. 絕對不可約性的一個代數判據}
\begin{center}
作者\\[0.25em]
埃米·諾特（哥廷根）\\[0.6em]
Math. Ann. 85 (1922)，第 26--33 頁
\end{center}

\protect\Example{1}一個多項式------其係數取自任意的、抽象定義的域------稱為\emph{絕對不可約}，如果它在可把係數領域擴張到的代數閉域中仍然不可約\srcfnmark{1)}。\srcfntext{1)}{每個域都可以，而且本質上唯一地，擴張為一個代數閉域，也就是說擴張為一個使\emph{一個}變量的每個多項式都分解為線性因子的域；這是 E. Steinitz 在其 「Algebraische Theorie der Körper」 (J. f. M. \textbf{137} (1910), 第 167 頁) 中證明的。由此他給出了代數學基本定理的有理等價物。}\addtocounter{footnote}{1} 下面我將證明，絕對不可約性，與相對於一個預先給定的域的不可約性不同，可以用\emph{代數方式}把握。更確切地說，有如下定理：

\emph{對每個含 $n\geqq2$ 個變量、具有不定係數的多項式，可以指定一個關於這些係數以及另外一些不定元的、具有整係數的整有理函數，即可約性型，使得對於每個同次數的特殊化多項式，絕對不可約的充要條件由該可約性型不為零給出。} 換言之：\emph{對於每一組使可約性型在不定元中恆等消失、且不導致次數降低的係數特殊化值，相應的特殊化多項式是可約的；反過來也成立。}

如果不考慮多項式，而考慮多一個變量的齊次型，則次數條件被更簡單的條件所代替，即係數系統不恆等為零。

作為該定理的直接推論，還得到最早由 A. Ostrowski 提出的命題\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, 第 279 頁（引理第 296 頁）。對於由通常數構成的域的情形，據我所知，Ostrowski 也得到了上述主定理；他將很快發表有關研究。在我的證明安排中，主定理對任意的、抽象定義的域成立，這依賴於這樣一個事實：為不定元構造的可約性型具有\emph{與特別取作基礎的域無關的數值係數}。}：

\leavevmode\NFolio{20}{27}\emph{每個以代數數為係數的絕對不可約多項式，在包含其係數領域的有限代數數域 $\frK$ 的每個素理想模下仍然不可約，至多有限多個 $\frK$ 中的素理想例外。特別地，$\frK$ 也可以是有理數域。}

關於對相對整函數理論的進一步應用\srcfn{3)}{D. Hilbert, Mathematische Probleme. Gött. Nachr. 1900, 第 253 頁, 問題 14.}，我打算在別處討論。

1. 我們先證明，\emph{每個含 $n\geqq2$ 個變量並具有不定係數的多項式都是絕對不可約的}。設 \srcnumdisplay{(1)}{\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
} 其中 $A$ 和 $B$ 表示不定元，而 $C(A,B)$ 是 $A$ 和 $B$ 的整雙線性組合。因此商 $D=C(A,B)/C_{0\ldots0}(A,B)$ 是商 $A/A_{0\ldots0}$ 和 $B/B_{0\ldots0}$ 的有理函數；但是這些函數的個數大於其自變量的個數，因為相應的個數分別為 $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ 並且 \[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad\text{當 }n\geqq2,\ l>0,\ m>0\text{ 時}.
\] 於是 $D(A,B)$ 之間至少存在\emph{一個}代數關係，從而 $C(A,B)$ 之間也至少存在一個代數關係：\srcnumdisplay{(2)}{\varPhi(Z)\ne0\quad[\text{關於 }Z_{k_1\ldots k_n}\text{ 恆等}],\
\varPhi(C(A,B))=0\quad[\text{關於 }A,B\text{ 恆等}],
} 其中 $\varPhi$ 表示一個整係數多項式。

因此，以\emph{不定元 $Z$} 為係數的多項式：\srcnumdisplay{(3)}{E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m)
} 在 $n\geqq2$ 時必定是\emph{絕對不可約的}\srcfnmark{4)}。\srcfntext{4)}{因為按照第 2 段的說法，不定元 $Z$ 不是 $\mathfrak P$ 的零點。}\addtocounter{footnote}{1}

2. 在代換 $Z=C(A,B)$ 下恆等地在 $A,B$ 中消失的所有多項式 $\varPhi(Z)$ 構成一個\emph{多項式理想}\srcfnmark{5)}，\srcfntext{5)}{這樣的整體通常稱為模；但事實上，刻畫它的性質------它與 $\varPhi_1$ 和 $\varPhi_2$ 一起也含有 $\varPhi_1-\varPhi_2$，與 $\varPhi$ 一起也含有 $\varPsi\cdot\varPhi$，其中 $\varPsi$ 表示 $Z$ 中任意的整係數多項式------正是理想性質。}\addtocounter{footnote}{1} 更確切地說，是一個\emph{素理想 $\mathfrak P$}；因為如果在此代換下一個乘積 $\varPhi_1\varPhi_2$ 消失，那麼至少有一個因子消失。由於 (2) 在 $A,B$ \NFolio{20}{28}中恆等成立，它對每個特殊化值系 $\mathsf{A},\mathsf{B}$ 仍然成立，其中 $\mathsf{A},\mathsf{B}$ 以及相應的 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 表示某個域中的量。\emph{因此，每個在擴張域中可約的多項式，其係數 $\mathsf{\Gamma}$ 滿足條件 $\varPhi(\mathsf{\Gamma})=0$}，也就是 $\mathfrak P$ 的零點，或者說是 $\mathfrak P$ 的有限多個基多項式的零點。現在要做的是\emph{證明其逆}。

為此要注意，當通過引入一個新變量 $y$ 把多項式 (1) 變成維數為 $l,m,l+m$ 的\emph{齊次型} $F(x,y)$、$G(x,y)$、$H(x,y)$ 時，$A,B,C$ 之間的所有關係都保持不變。於是，例如當 $F(x,y)$\srcfn{6)}{由把 $F,G,\ldots,f,g,\ldots$ 中的不定元替換成特殊化值系而得到的多項式和型，我一律用\emph{上劃線}表示：$\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$。} 變成 $y$ 的冪時，相應的係數 $\mathsf{\Gamma}$ 也成為 $\mathfrak P$ 的零點；對它們而言，轉到非齊次多項式對應於 $\bar H(x)$ 的次數降低，而不是分解。下面將證明，除了這種次數降低之外，逆命題總是成立；特別地，\emph{對齊次型而言，只要並非所有 $\mathsf{\Gamma}$ 都消失，逆命題就無例外地成立}；換言之，\emph{$\mathfrak P$ 的每個零點都由參數表示 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 給出，其中 $\mathsf{A},\mathsf{B}$ 是某個擴張域中的量}\srcfnmark{7)}。\srcfntext{7)}{「一般地說」$\mathfrak P$ 的零點由參數表示給出，是由素理想 $\mathfrak P$ 定義不可約代數簇這一性質推出的。但眾所周知，這並不意味著------這是我最初忽略、且 A. Ostrowski 很早以前提醒我的一點------參數表示在任何特殊化值系下都不會失效。這裡給出的證明依賴較為初等的概念。}\addtocounter{footnote}{1}

我通過直接構造有限多個函數 $\varPhi(Z)$ 來證明這一點：藉助 Kronecker 代換
\begingroup\postdisplaypenalty=10000\relax\[
 x_\lambda=\xi^{d^{\,n-\lambda}}\text{\srcfnmark{8)}}
\]\srcfntext{8)}{Festschrift, 第 11 頁.}\endgroup
給多項式 (1) 配上\emph{一}個變量的多項式；我證明這裡在指數中出現空缺，並通過形成相應係數的範數而得到函數 $\varPhi(Z)$ 和所需的判據。

\addtocounter{footnote}{1}

3. 置 \srcnumdisplay{(4)}{\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
} 於是，在 \NFolio{20}{29}Kronecker 代換下，(1) 中的多項式 $F,G,H$ 分別對應於多項式 \srcnumdisplay{(5)}{\begin{aligned}
 f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
 g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
 h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
} 眾所周知，這個對應是\emph{一一的}，因為對 (5) 中出現的一切\emph{（誘導）}指數，由 $k=0$ 可推出 $k_1=0,\ldots,k_n=0$；因而由 $i+j=i'+j'$ 也推出 $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$。所以，不同的乘積 $\xi^i\xi^j$ 只有在相應乘積 $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ 也給出同一指數時，才可能給出同一個指數 $\xi^k$。於是得到 \srcnumdisplay{(6)}{h(\xi)=f(\xi)g(\xi),
} 並且，如果關係 (6) 成立，且 $f(\xi)$ 和 $g(\xi)$ 中沒有出現誘導指數以外的指數，則反過來得到 \srcnumdisplay{(7)}{H(x)=F(x)G(x).
} 這裡，\emph{在 $f(\xi)$ 和 $g(\xi)$ 的誘導指數中確實出現空缺}。因為 $f(\xi)$ 的最高指數等於 $l\cdot d^{n-1}$，次高指數等於 $(l-1)d^{n-1}+d^{n-2}$；它們的差為 $d^{n-2}\cdot(d-1)>1$，這是因為 $d=l+m+1\geqq3$ 且 $n\geqq2$；對 $g(\xi)$ 也同樣如此。

對不定元 $A,B$ 成立的關係 (6) 和 (7)，對每個特殊化值系 $\mathsf{A},\mathsf{B}$ 仍然成立。為了保持次數，我藉助變量 $\eta$ 和 $y$ 將 (6) 和 (7) 齊次化。\emph{因此，一個齊次型 $\bar{H}(x,y)$ 在某個代數擴張域中分裂，當且僅當在該域中相應的二元型 $\bar{h}(\xi,\eta)$ 可以分裂為兩個因子，且在這兩個因子中不出現誘導指數以外的指數。}

4. 為了實行第 2 段末尾提到的範數構造，令 \[
 a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\] 為新的不定元。置 \srcnumdisplay{(8)}{\begin{aligned}
 \varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
     =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
 \psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
     =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
 \chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
     =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
} 其中 $r,s,t$ 分別表示齊次化的初等對稱函數；也就是各列 $a,b$ \NFolio{20}{30}的、在每一列中均為線性的那些對稱函數，所有在每一列中齊次且同維數的整係數對稱函數，都能且只能以一種方式由它們整地、並以整數係數組合而成。

現在用另外的不定元 $u_{\mu\nu}$ 形成線性型 \srcnumdisplay{(9)}{\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
} 其中求和遍及預先給定的指標 $\mu$ 和 $\nu$。把 $\zeta(u)$ 與所有由置換 $a,b$ 這列而得、且與 $\zeta(u)$ 以及彼此不同的共軛相乘------也就是當 $\zeta(u)$ 被看作 $r_\mu(a,b)$ 和 $s_\nu(a,b)$ 所成域的函數時，$\zeta(u)$ 關於 $t(a,b)$ 所成域的範數 $N(\zeta(u))$--就得到所有列 $a,b$ 的一個整係數對稱函數，它在每一列中齊次且同維數。因此按上面所述，它是 $t(a,b)$ 和 $u_{\mu\nu}$ 的唯一確定的整係數整函數：\srcnumdisplay{(10)}{N(\zeta(u,a,b))=T(t(a,b),u)\qquad[\text{關於 }a,b,u\text{ 恆等}].
} 同樣的考慮表明，也有 \[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[\text{關於 }a,b,u,z\text{ 恆等}]
\] 其中所有 $T$ 都表示 $t$ 和 $u$ 的整係數整函數。這個恆等式的兩邊在 $z=\zeta(u)$ 時消失；並且由於初等對稱函數 $r(a,b)$、$s(a,b)$ 代數無關，當按 (8) 把 $t(a,b)$ 置為 $r$ 和 $s$ 的整係數雙線性組合 $w(r,s)$，並把 $\zeta(u)$ 看作 $r$ 和 $s$ 的函數時，它們在 $r,s$ 中恆等消失。因此得到 \srcnumdisplay{(11)}{\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[\text{關於 }r,s,u\text{ 恆等}].\ \text{\srcfnmark{9)}}\end{gathered}
}\srcfntext{9)}{如果 (9) 中的求和遍及所有指標，那麼 (11) 就給出 Kronecker 對 Gauss 定理的推廣，並且本質上採用 Kronecker 的證明安排（Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke, 2, 第 417 頁）。}
\addtocounter{footnote}{1}

恆等式 (10) 和 (11) 對 $a,b$ 的所有特殊化值系 $\alpha,\beta$，以及 $r,s$ 的所有特殊化值系 $\varrho,\sigma$，仍然成立。特別地，如果選擇 $\varrho,\sigma$ 使得所有乘積 $\varrho_\mu\sigma_\nu$ 都消失------這裡 $\mu,\nu$ 表示 (9) 中出現的指標------從而 $\zeta(u)$ 在該代換下消失，那麼令 $w(\varrho,\sigma)=\tau$，由 (11) 得到 \srcnumdisplay{(12)}{T(\tau,u)=0\qquad[\text{關於 }u\text{ 恆等}].
}

反過來，設 $\tau_0,\ldots,\tau_{p+q}$ 是這樣的不全為零的\emph{值系，使得} (12) \emph{成立}。由於在一個代數擴張域中存在分解 \srcnumdisplay{(12)}{\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
} 其中任何一個因子中 $\alpha$ \NFolio{20}{31}和 $\beta$ 都不同時為零\srcfnmark{10)}，\srcfntext{10)}{這個（有理的）「代數學基本定理」是存在性定理，第 2 段末尾所說的逆命題無例外成立正是建立在它之上。}\addtocounter{footnote}{1} 雖然某些 $\alpha$ 或 $\beta$ 可以為零，於是有 $\tau=t(\alpha,\beta)$。把這些值代入 (10)，並利用 (12)，可知 $\zeta(u,\alpha,\beta)$ 或其某個共軛因子在 $u$ 中恆等消失。因此，在適當重新編號 $\alpha,\beta$ 後，若現在置 $r(\alpha,\beta)=\varrho$、$s(\alpha,\beta)=\sigma$，這就是說，$\bar\chi(\xi,\eta)$ \emph{至少允許一個分解：} \srcnumdisplay{(13)}{\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
} \emph{使得 $\zeta(u)$ 中出現的所有乘積 $\varrho_\mu\sigma_\nu$ 都消失，但並非所有} $\varrho$ 或所有 $\sigma$ 都消失。

5. 現在令 (8) 中的次數 $p,q$ 分別等於 $ld^{n-1}$ 和 $md^{n-1}$，也就是 (5) 中 $f(\xi)$ 和 $g(\xi)$ 的次數。把指標 $\mu,\nu$ 分成 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$；其中 $\mu^{(1)}$ 遍歷 $f(\xi)$ 中缺失的所有指數，$\nu^{(1)}$ 遍歷 $\psi(\xi,\eta)$ 中 $\xi$ 的所有指數；相應地，$\nu^{(2)}$ 遍歷 $g(\xi)$ 中缺失的所有指數，$\mu^{(2)}$ 遍歷 $\varphi(\xi,\eta)$ 中 $\xi$ 的所有指數。又令 \[
 e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\] 表示與多項式 (3) 對應的一元多項式；令 \[
 S(Z,u)
\] 表示 $Z$ 和 $u$ 的整係數多項式，它由 $T(t,u)$--也就是 (10) 中唯一確定的右端，此處 (9) 中的求和遍及上述指標 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$--通過把 $t$ 替換成係數 $Z$ 以及 $e(\xi)$ 的相應的零而得到。

現在把 $r,s$ 替換成 $f(\xi)$ 和 $g(\xi)$ 的係數 $A,B$ 以及相應的零，則在指定的求和下，$\zeta(u)$ 通過該代換而\emph{消失}。此外，$t=w(r,s)$ 變為 $h(\xi)$ 的係數 $C(A,B)$ 以及相應的零；所以 $T(t,u)$ 變為 $S(C(A,B),u)$。由恆等式 (11) 於是得到 \srcnumdisplay{(14)}{S(C(A,B),u)=0\qquad[\text{關於 }A,B,u\text{ 恆等}].
} 由於 (\NFolio{20}{32}14) 對每個特殊化值系仍然成立，所以那些\emph{在擴張域中分裂為兩個因子}的特殊化 $\bar H(x)$ 或更一般的 $\bar H(x,y)$，其係數 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 滿足條件 \srcnumdisplay{(15)}{S(\mathsf{\Gamma},u)=0\qquad[\text{關於 }u\text{ 恆等}].
}

反過來，假設對於多項式 $\bar H(x)$、相應地對於型 $\bar H(x,y)$ 的不全為零的係數 $\mathsf{\Gamma}$，條件 (15) 成立。按上面所述，這等價於 $T(\tau,u)=0$，其中 $\tau$ 表示 $\bar h(\xi,\eta)$ 的全部係數。因此由 (13)，在 $\mathsf{\Gamma}$ 的一個擴張域中存在分解 \[
 \bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\] 並且由於指定的求和，$\bar f$ 和 $\bar g$ 中不出現非誘導指數；於是存在關係 \[
 \bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\] 由此，只要當 $y=1$ 時沒有因子變為零次------特別是當 $\mathsf{\Gamma}$ 不導致 $\bar H(x)$ 的次數降低時------還得到關係 \[
 \bar H(x)=\bar F(x)\cdot\bar G(x).
\]

\emph{因此，條件 (15) 是 $\bar H(x,y)$ 在擴張域中分裂為兩個因子的充要條件；在排除次數降低時，它也是 $\bar H(x)$ 分裂為兩個因子的充要條件。}

此外還推出，$S(Z,u)$ 不可能在 $Z$ 和 $u$ 中恆等消失，因為第 1 段已證明，當 $n\geqq2$ 時，以不定元為係數的多項式，因而相應的多一個變量的齊次型，都是絕對不可約的。於是，若用 $U$ 表示 $u$ 的冪乘積，則有 \[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\] 其中 $\varPhi_\lambda(Z)$ 依 (14) 是取自 $\mathfrak P$ 的多項式。由此\emph{證明了，$\mathfrak P$ 沒有除參數表示 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ 所給出的零點之外的其他零點，其中 $\mathsf{A}$ 和 $\mathsf{B}$ 屬於 $\mathsf{\Gamma}$ 的某個代數擴張域。} 第 2 段末尾所說的逆命題由此得到證明。

6. 現在可以直接表述\emph{絕對不可約性的條件}。只需把 (3) 中 $E(x)$ 的次數按一切可能方式分解為兩個正整數之和 $l+m$，並對每個這樣的分解作型 $S(Z,u)$。這些型的乘積 \srcnumdisplay{(16)}{R(Z,u)=\prod S(Z,u)
} 就構成 \emph{$E(x)$ \NFolio{20}{33}的可約性型}；因為按上面所述，$\bar E(x)$、相應地 $\bar E(x,y)$ 的每個分解都對應於 (16) 中一個因子的消失，反過來也成立。這樣便\emph{證明了引言中提出的主定理}，同時也說明了如何用有限多個步驟實際構造可約性型。

7. 由\emph{可約性型} (16) \emph{的存在性}立即推出引言中提到的 \emph{Ostrowski 定理}。設 \[
 \bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
 \qquad(k_1+\ldots+k_n\leqq v)
\] 是一個以代數整數 $\mathsf{\Gamma}$ 為係數的絕對不可約多項式；設 $\frK$ 表示包含所有 $\mathsf{\Gamma}$ 的有限代數數域，$\mathfrak p$ 是 $\frK$ 的一個素理想。

於是，$E(x)$ 的、為 $\bar E(x)$ 的確切次數構造的可約性型 $R(Z,u)$ 在代換 $Z=\mathsf{\Gamma}$ 下仍然\emph{不為零}；也就是說 \[
 R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[\text{關於 }u\text{ 恆等}].
\] 因此理想 $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ 只被 $\frK$ 中\emph{有限}多個素理想整除。所以，如果 $\mathfrak p$ 不同於這些有限多個素理想，那麼 $R(\mathsf{\Gamma},u)$ 模 $\mathfrak p$ 不恆等消失；又因為模 $\mathfrak p$ 的剩餘類仍構成一個域，便推出 $\bar E(x)$ \emph{模 $\mathfrak p$ 不可約}，更確切地說是絕對不可約。對 $\bar E(x,y)$ 也是如此，因此模 $\mathfrak p$ 時也不會發生次數降低。

如果 $\bar E(x)$ 的係數是代數分數，那麼還必須假定 $\mathfrak p$ 也不同於整除公分母 $\varDelta$ 的有限多個素理想；在其餘所有素理想模下，可以用 $\varDelta\cdot\bar E(x)$ 代替 $\bar E(x)$，從而滿足上述前提。定理得證。

\medskip
Erlangen, 1921 年 8 月。

\begin{center}
（1921 年 8 月 28 日收到。）
\end{center}

\PaperStart{21}{1922}{形式變分法與微分不變量}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922)，第 68--71 頁（載於 R. Weitzenböck, Differentialinvarianten）
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. 形式變分法與微分不變量。\footnote{這一段出自 E. Noether。}}

所有微分不變量的生成以及主要定理的推出，最統一地可以用變分法的形式方法來完成。這個原則可追溯到 Riemann\textsuperscript{78)}，並且主要由 Lipschitz\textsuperscript{73)} 得到了形式論意義上的展開。

從屬於一個齊次型 $f(dx)$ 的變分問題出發------其中假定 \[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\] --即 \srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right)} 經過分部積分，人們被引向如下不變方程組：\[
 2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\] 其中 Lagrange 表達式 $\psi_i$ 對於 $dx$ 是逆步的。從形式上看，若把 $\psi_i$ 通過與分部積分相應的、無積分的形式恆等式來定義（Lagrange 中心方程\footnote{對於特殊的 $f$，這一名稱出自 Heun；參見他的條目 IV, 1 II, 第 447 頁。}），這一點最容易看出：\[
 \delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
 \qquad
 \left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right)
\] 這裡 $f$ 和 $df_\delta$ 都是不變量，因此右端也是不變量。特別地，對於一個二次型得到 \[
 \delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
 =-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\] 在這裡用與之同步的 $(d+\lambda\delta)$ 替代 $d$，並比較 $\lambda$ 的各次冪，就得到相應的恆等式組：\srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.} 由此可知 $\psi_\mu(d,\delta)$，特別也包括 $\psi_\mu(d,d)$ 與 $\psi_\mu(\delta,\delta)$，都是逆步向量。由 (141) 可算出 $\psi_\mu(d,\delta)$ 為 \[
 \psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
 \sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\] 並由此得到同步向量：\srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.} 令 \NFolio{21}{69}$p^\sigma(d,d)=0$，顯然就給出測地線方程。

知道同步向量 $p^\sigma(d,\delta)$，就直接導向協變導數（參見第 19 號）。例如，若 $h(d,\delta)$ 是兩列 $dx$ 與 $\delta x$ 的型，則表達式 \srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)} 作為不變量之差本身仍是不變量，並且其構造方式使二階微分相互抵消。因此 $h^{(1)}(dx,\delta x)$ 表示一個只含一階微分的型，即 $h$ 的協變導數。若 $h$ 含有更多列 $d^{(1)}x,\ldots,d^{(\lambda)}x$，相應的說法同樣成立。\footnote{Lipschitz, J. f. Math. 72 (1870), 第 17 頁。}

Riemann 與 Lipschitz 對曲率形式的構造也基於同一原則。人們從 $\delta^2 f$ 過渡到「第二變分的正規形式」 \srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,} 它作為若干不變量的總和，本身又是不變量；並且在這裡，作為對 Lagrange 中心方程的推廣，三階微分已經被消去。二階微分的消去，類比於協變求導，通過形成差 \srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},} 來完成。它也可寫成\footnote{Lipschitz, J. f. Math. 82 (1876), §\,1。} \srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}} $K$ 的形成法則也可以這樣表述：在 $\Omega$ 中，通過令 $p(d,\delta)$ 與 $p(\delta,\delta)$--相應地，即 (141) 的右端------為零來消去二階微分。這就是 Riemann 對曲率形式的定義（參見第 21 號）；但必須明確指出，正如 (146) \NFolio{21}{70}特別清楚地顯示的那樣，只有在完成微分之後才可實行這種置零。Lipschitz 的形式構造方式避開了這一困難。相應地，協變導數 $h^{(1)}$ (143) 也可以這樣定義：在 $\delta h$ 中，通過令 $p(d,\delta)\ldots$ 為零來消去二階微分。

由曲率形式通過逐次形成協變導數，可得到一個型列 $[\Phi_4,\Phi_5,\ldots\text{ （按 Christoffel）}]$，按 Christoffel 與 Ricci 的說法，在添入 $f$ 之後，這些型的射影不變量窮盡了二次型的全部微分不變量；而且它們在不再需要其他可積性條件的情況下，對於線性變換的等價性，表達了兩個二次微分形式的等價性（參見第 22 號）。這一約化定理的內在理由在於由變分問題 (140) 產生的 Riemann 正規座標的存在（參見第 20 號）：這些座標把通過一點的測地線變為直線，因此在 $x$ 的任意變換下作線性變換。於是所有不變量的形成以及等價性問題，都被歸結為 $f$ 按正規座標展開時各個齊次成分的相應問題；並且可以證明，這些成分可由 $f,\Phi_4,\Phi_5,\ldots$ 線性組合而成。對於二次型，Vermeil\textsuperscript{92)} 已在 E. Noether\textsuperscript{93)} 的一則札記之後詳細完成了這一點。按照這則札記，當以任意微分表達式為基礎時，定理和方法仍然保持有效（參見第 22、23 號）；於是，與純粹消去理論的方法相比，形式變分法的方法的適用範圍便顯現出來。\footnote{關於這些說明以及進一步的幾何解釋，可參見「文獻」中列出的 F. Klein 的討論班講演。}

Levi-Cività\textsuperscript{134)} 曾把置 $p(d,\delta)$ 從幾何上解釋為「向量的平行移動」（也參見 Hessenberg\textsuperscript{133)}）。這個由 Weyl 以公理方式把握的概念，本質上侷限於二次型，但它容許另一種推廣。當群被擴大時（即把 $g_{ik}$ 乘以任意函數），只要除二次型以外還以一個線性型為基礎，這一概念仍然保持有效。此時 $p(d,\delta)$ 被唯一確定，可以進行與上述相應的不變量構造，並且可以定義測地座標；但 $p(d,d)=0$ 此時不再來自一個變分問題\footnote{H. Weyl, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), 第 384--411 頁，以及 Raum, Zeit, Materie（第 3、4 版）。}。\NFolio{21}{71}關於約化定理與等價性的問題，在這裡一般地還沒有被處理；只有對於最低階不變量，R. Weitzenböck 給出了一個約化定理。\footnote{Wien. Ber. 129 (1920), 第 683 與 697 頁。}

最後還要指出一般的「不變變分問題」，也就是那些使（單重或多重）積分 $J$ 對 Lie 意義下某個群保持不變的問題。Hamel\footnote{Math. Ann. 59 (1904), 第 416--434 頁; Ztschr. Math. Phys. 50 (1904), 第 1--54 頁。}、Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), 第 511 頁，尤其 §\,9。}、Lorentz\footnote{Verslag der Amsterd. Akad., 1916 年 4 月、9 月、10 月，1917 年 5 月。}、Fokker\footnote{同刊，1917 年 1 月。}、Weyl\footnote{Ann. d. Phys. (4) 54 (1917), 第 117 頁, §\,2。} 以及 Klein\footnote{Gött. Nachr. 1917, 第 469--482 頁；同刊 1918, 第 171--189 頁。} 的工作研究了一些特殊的、物理上有趣的情形。E. Noether\footnote{Gött. Nachr. 1918, 第 235--257 頁。} 的原則性表述表明：若 $J$ 對一個 $G_\varrho$（具有 $\varrho$ 個本質參數的有限群）不變，則對應有 $\varrho$ 個線性無關的散度；若它對一個包含 $\varrho$ 個任意函數直到 $\sigma$ 階導數的無限群不變，則對應有 Lagrange 表達式及其直到 $\sigma$ 階導數之間的 $\varrho$ 個依賴關係。在兩種情形下，逆命題也成立。由於 Lagrange 表達式成為群的（相對）不變量，人們同時就得到一個生成不變量的過程。

\begin{center}
（1921 年 3 月完成。）
\end{center}
\endgroup

\PaperStart{22}{1923}{K. Hentzelt：關於多項式理想與結式的理論（埃米·諾特改寫）}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923)，第 53--79 頁\\[0.9em]
{\Large\bfseries 關於多項式理想與結式的理論}\\[1.0em]
作者\\[0.45em]
Kurt Hentzelt \(\dagger\)\\[0.8em]
由埃米·諾特（哥廷根）改寫\srcfnmark{1)}\\[0.6em]
\rule{4em}{0.4pt}
\end{center}\srcfntext{1)}{Kurt Hentzelt 自 1914 年 10 月起在 Dixmuiden 前線失蹤，必須列入陣亡者之中。這裡給出的論文，是對他的博士論文「Zur Theorie der Formenmoduln und Resultanten」中最本質部分的完全自由改寫；他於 1914 年夏在 Erlangen 的 E. Fischer 指導下以該論文取得博士學位。這篇完全基於他自己的思想寫成的論文結構無缺；但是引理接著引理，所有概念都用帶有四個、五個指標的公式描述，正文幾乎完全缺失，因此理解起來極其困難。他本人已經來不及進行原計劃的改寫。\par 我以純粹概念性的形式重述這項工作，由此大大簡化了那些基本思想處處可追溯到 Hentzelt 的證明，並且希望這項工作的美能夠顯現出來。--論文中那些在給定基的情況下涉及用有限多個步驟構造所出現函數的問題的部分，將留待另行發表。（E. N.）}

以下討論的是\emph{消去理論的一般問題，即確定一個多項式理想中所有多項式的公共零點}；或者說（這與此相同），確定構成該理想的一個基的任意有限個多項式的零點。同時，文中還會給出所出現重數的概念性解釋。多項式的係數可以取自任意一個域；於是零點屬於由該域導出的代數閉域。此外，不失一般性，可以假定理想是變換理想（§\,3）。這時，主要結果如下：

\emph{對每個多項式理想 $\mideal$，都可以配屬一個結式型：} \[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal}
\]

\emph{使得 $R_{\mideal}$ 在 $\mideal$ 的所有零點且僅在這些零點處消失。若 $\nideal$ 是 $\mideal$ 的一個因子，並且結式型 $R_{\nideal}$ 與 $R_{\mideal}$ 相同，則理想 $\nideal$ 與 $\mideal$ 也相同。}

\NFolio{22}{54}主定理的第二部分說明，結式型以特徵性的重數給出零點。這個第二部分類似於代數數域中兩個理想的事實：若其中一個是另一個的因子，那麼它們當且僅當其\emph{範數}相同時相同；這兩個定理的內在理由也是相同的。

事實上，可以把 $\mideal$ 看作線性型模 $\mathfrak M_{i-1}$：即把每個多項式看成關於 $x_1\ldots x_{i-1}$ 的冪乘積的線性型，並把 $x_{i+1}\ldots x_n$ 添加到係數領域。於是結式因子 $R^{(i)}$ 等於相應基本模（§\,1）$\Gmod_{i-1}$ 相對於 $\mathfrak M_{i-1}$ 的\emph{範數}；由此也立即得到\emph{重數------即 $R^{(i)}$ 的一個因子的次數與指數之積------通過線性無關剩餘類個數來解釋}\srcfn{2)}{一旦考慮理想分解為準素理想，這些後一結果便顯示出其真正意義；與一個準素理想相應的重數那時就定義為其補模該理想的線性無關剩餘類個數。關於這一點將在別處討論。（E. N.）}。這個事實迄今只在一個特殊情形下為人所知，即結式可對不定係數加以定義的情形\srcfn{3)}{參見 Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916), 第 67 段；又參見 Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), 第 20--116 頁, 第 98 頁。上述情形中結式與結式型一致，是 Hentzelt 在 1) 中提到的尚未發表的定理中證明的。（E. N.）}。

為推出這些結果，§\,1 和 §\,2 給出關於線性型模的若干定理，其係數是有理整數或一個不定元的多項式。§\,4 的同構定理建立了這些模與 §\,3 中引入的多項式理想之間的聯繫。§\,5 給出上文提到的主定理第二部分；§\,7 給出關於零點的定理，而 §\,6 先行給出一般消去理論。那裡還在引入新不定元時證明了預解式分解為這些不定元的線性型；由此，對這裡給出的消去法，Kronecker 的一個斷言獲得了無可指摘的證明\srcfn{4)}{König, Algebraische Größen (Leipzig 1903, Teubner), V, §\,4 中為 Kronecker 消去理論所作的證明嘗試，眾所周知並未成功。Macaulay, 前引文, 第 23 頁還指出，對於 König 引入 Kronecker 消去理論的重數，Hentzelt 主定理的第二部分同樣不成立；那裡還進一步說明，Kronecker 消去理論並不對應於準素理想分解。（E. N.）}。

\section*{§\,1. 線性型模}

在最初兩節中，所謂整量 $a,b,c,\ldots$ \NFolio{22}{55}指有理整數，或指一個不定元的多項式，其係數取自一個任意的、抽象定義的域 $\mathsf{P}$；所謂線性型 $a(\xi),b(\xi),\ldots$，指有限多個不定元 $\xi_1\ldots\xi_k$ 中的線性型，其係數為整量。

\emph{由線性型構成的模 $\Amod$} 由下列條件定義：$\Amod$ 除 $a(\xi)$ 與 $b(\xi)$ 外也含有差 $a(\xi)-b(\xi)$；除 $a(\xi)$ 外也含有 $c\cdot a(\xi)$，其中 $c$ 表示任意一個整量。

所謂 \emph{$\Amod$ 的秩}，照通常意義，是指 $\Amod$ 中線性無關線性型的最大個數；所謂 \emph{$\Amod$ 的第 $\lambda$ 個行列式因子 $d_\lambda$}，是指 $\Amod$ 中所有 $\lambda$ 次行列式的最大公因子（也就是從 $\Amod$ 中每 $\lambda$ 個線性型的係數矩陣可形成的所有 $\lambda$ 次行列式）。若 $\varrho$ 是 $\Amod$ 的秩，從而 $d_1,\ldots,d_\varrho$ 是非零的行列式因子，則 \emph{$\Amod$ 的初等因子}由 $e_1=d_1$；$e_2=d_2/d_1$；\ldots{}；$e_\varrho=d_\varrho/d_{\varrho-1}$；$e_{\varrho+i}=0$ 定義。眾所周知，$\Amod$ 是一個有限模，它有一個恰由 $\varrho$ 個線性型 $a_1(\xi),\ldots,a_\varrho(\xi)$ 組成的模基；$\Amod$ 中的每個線性型都可以用這些線性型以整量為係數線性表示：$\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$。若 $A$ 表示這些線性型的係數矩陣，則 $\Amod$ 的行列式因子和初等因子與 $A$ 的行列式因子和初等因子一致。由此首先推出：\emph{每個初等因子 $e_\lambda$ 都整除後一個初等因子 $e_{\lambda+1}$}。初等因子理論給出的矩陣等式 \[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
\end{pmatrix}
\] 進一步說明：若通過么模變換 $\xi=Q(\eta)$ 引入新的不定元 $\eta_1\ldots\eta_k$，則有如下模等式：\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

對下文最重要的概念，是如下的基本模概念\srcfn{5)}{參見 Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II, Math. Ann. 72 (1912), 第 297--345 頁, 第 36 段。不過，Hentzelt 至少看起來是在獨立於 Steinitz 的情況下------儘管他在其他方面也與 Steinitz 有接觸點------在他的較簡單情形中以公式 (4) 的形式得到了這個概念。（E. N.）}：

\medskip
\noindent\textbf{定義 I。} \emph{一個模 $\Gmod$ 稱為基本模，如果它沒有相同秩的真因子}\srcfn{6)}{因子按模的意義理解：$\Amod$ 可被 $\Bmod$ 整除，$\Amod\zero{\Bmod}$，是指 $\Amod$ 的每個元素都包含在 $\Bmod$ 中；$\Bmod$ 稱為真因子，是指它含有不同於 $\Amod$ 的元素。}。

因此，$\Gmod$ \NFolio{22}{56}是基本模，當且僅當由 \begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{恆推出：}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation}

任意模與基本模之間的聯繫由如下命題給出：

\medskip
\noindent\textbf{定理 I。} \emph{每個模 $\Amod$ 都可被一個且僅一個與它同秩的基本模 $\Gmod$ 整除；$\Gmod$ 被定義為 $\Amod$ 的同秩最小因子，並表示為} \begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation} \emph{$\Gmod$ 將稱為 $\Amod$ 的基本模。}

$\Gmod$ 應當是同秩最小因子這一條件，可表述為：$\Gmod$ 含有且僅含有所有滿足一個關係 \begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation} 的線性型 $g(\xi)$。由此首先可知 $\Gmod$ 是一個模；因為若 \[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\] 則也有 \[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\] 當然也有 $b_1\cdot c g_1(\xi)\zero{\Amod}$。而 $\Gmod$ 也是基本模；因為由 \[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\] 按 (4) 推出 \[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\] 於是再由 (4) 得 $g(\xi)\zero{\Gmod}$。

此外，不存在一個不同於該同秩最小因子 $\Gmod$ 的基本模 $\Gmod_1$ 滿足這些條件。因為 $\Gmod_1$ 必須可被 $\Gmod$ 整除，但它作為基本模沒有同秩真因子，因而與 $\Gmod$ 相同。最後，(3) 右端所表示的模是基本模，因為任何真因子都必須還含有一個新的不定元 $\eta$，從而具有更高秩。於是 (3) 給出了 $\Amod$ 的唯一確定的基本模，\emph{定理 I 的所有部分均得證}。

\NFolio{22}{57}另一個對下文重要的概念，是 Dedekind 的兩個模之商的概念\srcfn{7)}{Dedekind 討論的是數模，對它們還定義有\emph{乘法}；因此 Dedekind 的商與這裡定義的商並不相同。（E. N.）}：

\medskip
\noindent\textbf{定義 II。} \emph{兩個線性型模的商 $\cc=\Amod/\Bmod$，定義為滿足條件} \[
 c\cdot\Bmod\zero{\Amod}
\] \emph{的全體整量 $c$。$\cc$ 構成一個整量理想，因而構成一個主理想。相應地，一個線性型模 $\Amod$ 對一個整量理想 $\bb$ 的商 $\mathfrak C=\Amod/\bb$，定義為滿足條件} \[
 c(\xi)\cdot\bb\zero{\Amod}
\] \emph{的全體線性型 $c(\xi)$。$\mathfrak C$ 又構成一個線性型模；並且只要 $\bb$ 不同於零理想，它就是與 $\Amod$ 同秩的模。}

這裡只需指出，按定義顯然每個商都具有模性質；而具有模性質的整量系統就是理想。

商的概念導向基本模與最高初等因子之間的一個聯繫：

\medskip
\noindent\textbf{定理 II。} \emph{在 $\Amod$ 的基本模與最高初等因子之間有如下互反關係} \begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation} \emph{其中 $(e_\varrho)$ 表示由 $e_\varrho$ 生成的主理想。}

因為每個初等因子都整除 $e_\varrho$，所以由 (1) 和 (3) 得 \begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{從而}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation} 於是 $(e_\varrho)$ 可被商 $\Amod/\Gmod$ 整除。反過來也成立；因為由 \[
 b\Gmod\zero{\Amod}
 \quad\text{推出}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{從而}\quad b\equiv 0(e_\varrho),
\] 這就證明了 (5) 的第一個公式\srcfn{8)}{若置 $\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$，其中每個 $\Amod_\lambda$ 的最高初等因子為 $e_{\varrho-\lambda}$，則由同樣推理得到：\[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\] 更一般地，設 $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$，設 $(b_{\lambda\lambda},e_\lambda)=1$，並令 \[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}),
\] 則 $\Bmod_\lambda$ 也具有最高初等因子 $e_{\varrho-\lambda}$，因而有 \[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
 \]}。(6) 還說明 $\Gmod$ \NFolio{22}{58}可被商 $\Amod/(e_\varrho)$ 整除；這個商是 $\Amod$ 的一個同秩因子，所以按 $\Amod$ 的基本模定義，它反過來也可被 $\Gmod$ 整除。由此 (5) 的第二個公式也得證。

設 $d$ 是 $\Amod$ 中任意一個不恆等為零的 $\varrho$ 次行列式。則 $d$ 可被第 $\varrho$ 個行列式因子 $d_\varrho$ 整除，因而也可被 $e_\varrho$ 整除；於是 $d\Gmod\zero{\Amod}$，由上面的推理可得 $\Gmod=\Amod/(d)$。但對後文來說重要的是，這後一種關於 $\Gmod$ 的商表示也可以不回到初等因子而得到證明，因此具有更一般的有效性：

\medskip
\noindent\textbf{定理 III。} \emph{若把整量理解為多個不定元的多項式}\srcfn{9)}{實際上只用到如下事實：整量在加法、減法和乘法下封閉，並服從通常的運算法則，因而構成一個環；還用到在這個環中，一個乘積只有在某個因子為零時才會為零，因此該環可通過商構造（添加元素對）擴張為一個域。相反，並未使用模的基表示；所以 (7) 例如也適用於所有代數整數作為係數的領域。（E. N.）}, \emph{則仍有商表示} \begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation} \emph{其中 $d$ 是 $\Amod$ 中任意一個不恆等為零的 $\varrho$ 次行列式。}

首先顯然，在這一擴張下，秩、基本模和模商這些概念------只是現在模商不再一定是主理想------仍然保持；定理 I 除了基表示以外也保持。

現在設 \[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\] 是 $\Amod$ 中的 $\varrho$ 個線性無關線性型；它們一般並不構成模基。把不定元 $\xi$ 這樣編號，使得 \[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\] 由此可知，$\varrho$ 個特殊形狀的線性型屬於 $\Amod$：\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation} 但是 $\Amod$ 不可能含有一個只依賴於 $\xi_{\varrho+1}\ldots\xi_k$ 的線性型 $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$；否則至少會有一個 $(\varrho+1)$ 階行列式 $d\cdot c_\sigma$ 非零。

現在，商 $\Amod/(d)$ 作為 $\Amod$ 的同秩因子，可被 $\Gmod$ 整除；反過來也成立。因為對每個 $g(\xi)\zero{\Gmod}$，按定義有 \[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{從而}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\] 但由 (8) 有 \[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\] 於是得到 \[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod},
\] \NFolio{22}{59}由剛才的說明推出 $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$；又因 $c\ne0$，也有 $g_{\varrho+1}=0,\ldots,g_k=0$，從而 $d\cdot g(\xi)\zero{\Amod}$。這證明了 (7)。

還要指出，$d\cdot g(\xi)\zero{\Amod}$ 也可直接由兩個模 $(a_1(\xi),\ldots,a_\varrho(\xi))$ 與 $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ 具有同一秩 $\varrho$ 推出；也就是說，若置 $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$，則 $(\varrho+1)$ 階行列式 \[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\] 為零。上面給出的證明將在 §\,4 中接在公式 (30) 之後再次出現。

\section*{§\,2. 範數與模的分解定理}

現在我們重新回到線性型模；其係數仍取為有理整數，或取為一個不定元的多項式，而這些多項式的係數來自 $\mathsf{P}$。

\medskip
\noindent\textbf{定義 III。} \emph{像通常一樣，把所有模 $\Amod$ 同餘的 $\xi$ 中線性型合併為一個剩餘類；於是記號 $\Gmod\mid\Amod$ 表示 $\Gmod$ 關於 $\Amod$ 的剩餘類系統，也就是關於 $\Amod$ 的、由 $\Gmod$ 的元素組成的全部剩餘類系統。$\Gmod$ 關於 $\Amod$ 的範數------記作 $\Norm(\Gmod\mid\Amod)$--定義為從 $\Gmod$ 到 $\Amod$ 的過渡代換的行列式；也就是說，它是把 $\Amod$ 的任一線性無關模基用 $\Amod$ 的基本模 $\Gmod$ 的相應模基表示出來的那個代換的行列式。}

由 (1)、(3)，以及定理 II 後的附註，得到 \begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

由 (1)、(3) 和 (9) 可按熟知方式推出：在有理整數的情形中，$\Norm(\Gmod\mid\Amod)$ \NFolio{22}{60}表示 $\Gmod$ 關於 $\Amod$ 的剩餘類個數；而在一個不定元多項式的情形中------此時剩餘類的個數一般為無限--$\Norm(\Gmod\mid\Amod)$ 的次數等於\emph{關於 $\mathsf{P}$ 線性無關的剩餘類個數}。若 $\Bmod$ 是 $\Amod$ 的一個同秩因子，則 $\Bmod$ 除了含有任一這種剩餘類的一個代表以外，也同時含有該剩餘類的全部元素；因而它是由 $\Amod$ 添入有限多個剩餘類，或它們的線性組合而得到的。於是立即得到：

\medskip
\noindent\textbf{定理 IV。} \emph{若 $\Bmod$ 是 $\Amod$ 的同秩因子，因而二者的基本模相同，並且還有 $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$，則 $\Bmod=\Amod$。}

關於範數分解與模分解之間的聯繫，有如下結果。

\medskip
\noindent\textbf{定理 V。} \emph{設} \begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation} \emph{則存在唯一的模 $\Rmod$，也存在唯一的模 $\Smod$，二者都是 $\Amod$ 的同秩因子，並且滿足} \[
 r=\Norm(\Gmod\mid\Rmod),\qquad s=\Norm(\Gmod\mid\Smod)
\] \emph{$\Rmod$ 與 $\Smod$ 定義為} \[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\] \emph{並且 $\Amod$ 等於 $\Rmod$ 與 $\Smod$ 的最小公倍數。}\srcfn{10)}{最小公倍數 $[\Rmod,\Smod]$ 按模的意義理解：即同時可被 $\Rmod$ 和 $\Smod$ 整除的線性型全體。相應地，最大公因子 $(\Rmod,\Smod)$ 也按模的意義理解：即可以表示為一個 $\Rmod$ 中元素與一個 $\Smod$ 中元素之和的線性型全體。} \emph{若置 $r_\varrho=(r,e_\varrho)$，$s_\varrho=(s,e_\varrho)$，則有互反關係} \begin{equation}
 (s_\varrho)=\Amod/(\Rmod);\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

事實上，若一般地置 $r_i=(r,e_i)$、$s_i=(s,e_i)$，則由 (9) 與 (10) 得到 \[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\] 並且每個 $r_i$ 分別整除後一個 $r_{i+1}$，每個 $s_i$ 分別整除後一個 $s_{i+1}$。於是若置 \[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\] 則 $\Rmod$ 與 $\Smod$ 都是 $\Amod$ 的同秩因子；由於 $r_i$ 與 $s_i$ 互素，$\Amod$ 成為 $\Rmod$ 與 $\Smod$ 的最小公倍數，並且還得到 \[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\] \NFolio{22}{61}又有 \[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\] 而由 $c\Rmod\zero{\Amod}$ 可推出 $cr_\varrho\eta_\varrho\zero{\Amod}$，從而 $c\zero{(s_\varrho)}$。這就證明了 $(s_\varrho)=\Amod/\Rmod$，同理證明 $(r_\varrho)=\Amod/\Smod$。再由 \[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\] 並利用所有 $r_i$ 都與 $s_\varrho$ 互素，可推出 $b_i\zero{(r_i)}$；於是 $\Rmod=\Amod/(s_\varrho)$，同樣 $\Smod=\Amod/(r_\varrho)$。這就證明了互反關係 (11)；在特殊情形 $r=1$ 時，它們化為 (5)。

還須證明 $\Rmod$ 與 $\Smod$ 的\emph{唯一確定性}。設 $\overline{\Rmod}$ 與 $\overline{\Smod}$ 是滿足定理 V 條件的模，並設 $\bar r_i$、$\bar s_i$ 為它們的初等因子。由於 $\bar r_i$ 與 $\bar s_i$ 都是 $e_i$ 的因子，而 \[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\] 於是也有 \[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i,
\] 因此 $\overline{\Rmod}$ 與 $\overline{\Smod}$ 在初等因子和基本模上分別同 $\Rmod$ 與 $\Smod$ 一致。於是若通過一個么模代換 $\eta=Q(\zeta)$ 引入新的不定元 $\zeta$，便有 \[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\] \[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\] 由 $\Amod\zero{\overline{\Rmod}}$ 因而得到 \[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\] 故 $r_is_iq_{ij}\zero{(r_j)}$。由 $(r,s)=1$ 又得到 $r_iq_{ij}\zero{(r_j)}$，也就是 $\Rmod\zero{\overline{\Rmod}}$。但因 $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$，由定理 IV 得 $\Rmod=\overline{\Rmod}$；同樣得到 $\Smod=\overline{\Smod}$。定理 V 的\emph{全部部分由此得證}。

\section*{§\,3. 多項式理想}

設 $\overline{\mideal}$ 是 $n$ 個不定元 $y_1\ldots y_n$ 中的一個\emph{多項式理想}，其係數來自一個任意的、抽象定義的域 $\mathsf{P}$；也就是說，$\overline{\mideal}$ 在含有 $\Phi_1(y)$ 與 $\Phi_2(y)$ 的同時，也含有差 $\Phi_1(y)-\Phi_2(y)$，並且在含有 $\Phi(y)$ 的同時，也含有 $A(y)\cdot\Phi(y)$，其中 $A(y)$ 表示任意一個係數在 $\mathsf{P}$ 中的多項式\srcfn{11)}{這裡用概念上自然得到的名稱「理想」，而不用早先通常使用的「模」或「型模」，已經是必要的；這樣才能把這些對象同線性型模區別開來。（E. N.）}。

令 $y$ 經受一個以不定元為係數的變換：\begin{equation}
 y=U(x);\quad \text{例如}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation} \NFolio{22}{62}並把不定元 $u_{\mu\nu}$ 添加到這些多項式的係數領域，使該係數領域變為一個域 $\mathsf{P}(u)$。通過這種添加，$\overline{\mideal}$ 變為 $\overline{\mideal}_{(u)}$；因此，除 $\overline{\mideal}$ 中的多項式 $\Phi_\lambda(y)$ 外，$\overline{\mideal}_{(u)}$ 還含有有限多個 $\Phi_\lambda$ 的所有線性組合 $\sum \alpha_\lambda(u)\Phi_\lambda(y)$，其中 $\alpha_\lambda(u)$ 表示 $u_{\mu\nu}$ 的有理函數，係數來自 $\mathsf{P}$。通過乘以一個適當的 $u$ 中多項式，可以不失一般性地假定 $\alpha_\lambda(u)$ 是 $u$ 中冪乘積。於是有 \begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{反之亦然}.
\tag{13}
\end{equation} 藉助 (12)，$\overline{\mideal}_{(u)}$ 變為 $x_1\ldots x_n$ 中、係數在 $\mathsf{P}(u)$ 中的一個多項式理想 $\mideal$：\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{（藉助 }y=U(x)\text{）}.
\tag{14}
\end{equation} 關係 (14) 與 (13) 合起來說明如下：\begin{equation}
 \text{由 }F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ 推出 } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation} 而反過來，由 (14) 與 (15) 又可重新得到 (13)。

\medskip
\noindent\textbf{定義 IV。} \emph{若 $x_1\ldots x_n$ 中、係數在 $\mathsf{P}(u)$ 中的多項式理想 $\mideal$ 滿足關係 (15)，因而通過 $y=U(x)$ 來自 $\overline{\mideal}_{(u)}$，則稱這樣的理想為變換理想。}

變換理想的特徵在於存在正則多項式；\emph{若一個 $r$ 次多項式含有係數非零的項 $x_i^r$，則稱它關於 $x_i$ 正則}。可以看出，多項式 $F_\lambda(x)$ 關於 $x_1$ 是正則的。下面的關鍵，是把這些變換理想看作某些 $x$ 的冪乘積中的線性型模。為此必須確定基本理想的概念；稍後它會過渡為基本模。我們先給出一個從現在起始終保持的記號：

\medskip
\noindent\textbf{記號。} \emph{凡寫作 $F^{(i)},f^{(i)},a^{(i)},\ldots$ 的，都始終理解為 $x$ 中不含 $x_1
\ldots x_{i-1}$ 的多項式。}

\medskip
\noindent\textbf{定義 V。} \emph{對每個理想 $\mideal$，定義 $n$ 個基本理想 $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ 如下：第 $(i-1)$ 級的基本理想 $\gideal_{i-1}$ 含有且只含有所有滿足下述條件的多項式 $G(x)$：存在一個多項式 $b^{(i)}$--一般隨 $G(x)$ 而變------使得} \begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation}

$\gideal$ 確實是理想，這一點與公式 (4) 後證明 $\Gmod$ 的模性質完全對應，其中 (\NFolio{22}{63}16) 起著相應的作用。$\gideal_i$ \emph{可被} $\gideal_{i-1}$ \emph{整除}，因為每個多項式 $b^{(i+1)}$ 同時也是一個 $b^{(i)}$。

對於基本理想，有：

\medskip
\noindent\textbf{定理 VI。} \emph{變換理想的基本理想仍是變換理想}\srcfn{12)}{定理 VI 只在 §\,7 中使用。}。

證明依賴於一個熟知的 \emph{Dedekind--Mertens 定理}\srcfn{13)}{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), 第 1560--1566 頁. -- Kronecker 對 Gauss 定理到帶不定係數多項式的推廣，是這個定理的直接推論。}：\emph{設 $a$ 與 $b$ 為不定元，並置} \[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\] \[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu;
\] \emph{又設 $\Amod,\Bmod,\mathfrak C$ 分別表示由 $a,b,c$ 通過有理整數導出的模，則存在一個指數 $q$，使恆等式成立}：\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation} 這裡 $\Amod^q$ 由 $a$ 的 $q$ 維冪乘積及其整係數線性組合組成。

現在為證明定理 VI，置 \begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation} 其中 $\alpha_\lambda(u)$ 與 $\beta_\mu(u)$ 表示 $u$ 的冪乘積。於是由 (16)、(14) 和 (18) 得 \begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation} 左端是兩個 $u$ 中多項式的乘積，其係數分別為多項式 $\varphi_\mu(y)$ 與 $\Gamma_\lambda(y)$；按 (19) 右端，所得 $u$ 中乘積多項式的係數是 $\overline{\mideal}$ 中的多項式。因此，若在 (17) 中把 $a,b,c$ 替換為這些 $y$ 中多項式，就得到 \[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\cdot \Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}},
\] 這由 (18) 等價於 \begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation} 關係 (16)、(18) 和 (20) 表明，\emph{基本理想 $\gideal_{i-1}$ 的確是變換理想}。

\section*{§\,4. 多項式理想與線性型模之間的聯繫}

為了把一個始終假定為變換理想的多項式理想 $\mideal$ \NFolio{22}{64}看作線性型模 $\Mmod_{i-1}$ $(i=1\ldots n)$，要把各個多項式 $F(x)$ 看作 $x_1\ldots x_{i-1}$ 的冪乘積 $\xi_\lambda$ 中的線性型：\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\] 其中，按 §\,3 的記號，$a^{(i)}_\lambda$ 是 $x_i\ldots x_n$ 中的多項式。由理想的定義立刻可知，$\Mmod_{i-1}$ 對這些整量 $a^{(i)}, b^{(i)},\ldots$ 具有模性質；並且，由於 $x_1\ldots x_{i-1}$ 的無窮多個冪乘積 $\xi$ 只\emph{線性地}出現，憑藉它們的線性無關性，它們在 $\Mmod_{i-1}$ 中起不定元的作用。每個模 $\Mmod_{i-1}$ 含有無窮多個不定元 $\xi$，但在每個單獨的線性型中只出現有限多個不定元。同樣，每個基本理想 $\gideal_{i-1}$ 也要看作線性型模 $\Gmod_{i-1}$，這裡的不定元仍是 $x_1\ldots x_{i-1}$ 的冪乘積。對於 $i=1$，只有\emph{一個}對應於單位的不定元 $\xi_0$。

現在可以------這是以下一切的基礎------儘管有無窮多個不定元 $\xi$，仍按下列定理把問題限制到有限多個不定元中的線性型模。

\medskip
\noindent\textbf{定理 VII。} \emph{剩餘類系統 $\Gmod_{i-1}\mid \Mmod_{i-1}$ 同某個剩餘類系統 $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$ 同構，其中 $\Mmod^*_{i-1}$ 是有限多個不定元中的模，$\Gmod^*_{i-1}$ 是它的基本模。把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$ 之後，模 $\Mmod_{i-1}$ 只有有限多個不等於 $1$ 的初等因子；這些初等因子正是不等於 $1$ 的 $\Mmod^*_{i-1}$ 的初等因子。}

$\Mmod_{i-1}$ 的初等因子按注\textsuperscript{8)} 中的方式定義。\par 定理 VII 中出現的同構依賴於如下定義。

\medskip
\noindent\textbf{定義 V。} \emph{若兩個剩餘類系統之間可以建立一一對應，使得兩個類之差對應於相應兩個類之差，並且一個類乘以一個整量對應於相應類乘以同一個整量，則稱這兩個剩餘類系統同構。}

定理 VII 的證明通過\emph{完全歸納}得到。對於 $i=1$，定理 VII 是顯然的；因為 $\Mmod_0$ 是\emph{一個}不定元 $\xi_0$ \NFolio{22}{65}中的線性型模，這個不定元對應於 $x$ 的零維冪乘積，也就是單位；整量是 $x_1\ldots x_n$ 的所有多項式。基本理想 $\gideal_0$ 是由 $x_1\ldots x_n$ 的所有多項式組成的單位理想，因而 $\Gmod_0$ 是模 $(\xi_0)$，即 $\Mmod_0$ 的基本模；所以這裡 $\Gmod^*_0\mid\Mmod^*_0$ 與 $\Gmod_0\mid\Mmod_0$ 相同。最後，因為 $\Mmod_0$ 的秩為 $1$，它至多隻有一個不等於 $1$ 的初等因子。

我們先從 $i=1$ 過渡到 $i=2$，以便把由此得到的關於 $\Gmod_1\mid\Mmod_1$ 結構的認識用於一般歸納步驟。為此先說明：對於 $\Gmod_0\mid\Mmod_0$ 可以取一個\emph{關於 $x_1$ 有界的代表系統}；由於 $\gideal_1$ 可被 $\gideal_0$ 整除，這隨後將導向 $\Gmod^*_1$ 的有限多個不定元。

作為變換理想，$\mideal$ 按 §\,3 至少有一個關於 $x_1$ 正則的多項式 $C^{(1)}(x)$，設其次數為 $k$；因此 $\Mmod_0$ 含有線性型 $C^{(1)}\xi_0$。由於 $C^{(1)}(x)$ 的正則性，每個多項式 $H(x)$ 都有表示 \begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation} 所以，因為 $C^{(1)}\xi_0$ 屬於 $\Mmod_0$，確實可以為 $\Gmod_0\mid\Mmod_0$ 選擇一個在 $x_1$ 中達不到第 $k$ 維的代表系統。

現在特別對 $\gideal_1$ 中的多項式 $G(x)$ 和 $\mideal$ 中的多項式 $F(x)$ 寫成 \begin{equation}
 \left\{\begin{aligned}
  G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
  F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation} 並令 $\Gmod^*_1$ 表示所有線性型 $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$ 的系統，相應地令 $\Mmod^*_1$ 表示所有線性型 $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$ 的系統；那麼 $\gideal_1$ 和 $\mideal$ 的理想性質表明，$\Gmod^*_1$ \emph{與} $\Mmod^*_1$ \emph{是} $\xi_0\ldots\xi_{k-1}$ \emph{中的線性型模}，整量為 $b^{(2)}, c^{(2)}\ldots$。同樣，由 $C^{(1)}(x)$ 導出的主理想給出關於這些整量的一個模：\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\] 其中 $\zeta_\nu=x_1^\nu C^{(1)}(x)$。這些 $\zeta_\nu$ \emph{關於整量 $b^{(2)}, c^{(2)},\ldots$ 線性無關，而且既彼此線性無關，也同有限多個} $\xi$ \emph{線性無關}。由 $\mathfrak C_1$ 可被 $\Mmod_1$ 整除，並且因而可被 $\Gmod_1$ 整除，推出 $\Gmod^*_1$ 可被 $\Gmod_1$ 整除，$\Mmod^*_1$ 可被 $\Mmod_1$ 整除。考慮 (22)，得到 \begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation}

由 \NFolio{22}{66}(23) 以及 $\xi$ 與 $\zeta$ 的線性無關性，定理 VII 在 $i=2$ 的情形如下推出。因為 $\mathfrak C_1$ 可被 $\Mmod_1$ 整除，首先有 $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$。為證明它同 $\Gmod^*_1\mid\Mmod^*_1$ 同構，讓 $\Gmod^*_1$ 中若干線性型 $g^*(\xi)$ 給出 $\Gmod^*_1\mid\Mmod^*_1$ 的一個代表系統。由於 $\xi$ 與 $\zeta$ 的線性無關性，由 $g^*(\xi)\equiv 0(\Mmod_1)$ 也推出 $g^*(\xi)\equiv 0(\Mmod^*_1)$；因此這些 $g^*(\xi)$ 模 $\Mmod_1$ 仍然不同餘，構成 $\Gmod^*_1\mid\Mmod_1$ 的一個代表系統，並且由這個代表系統給出的\emph{從} $\Gmod^*_1\mid\Mmod_1$ \emph{到} $\Gmod^*_1\mid\Mmod^*_1$ \emph{的對應}，在定義 V 的意義下\emph{是同構的}。

完全同樣地得到：\par 由 $b^{(2)}g(\xi)\equiv0(\Mmod_1)$、$b^{(2)}\ne0$，可推出 $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$、$b^{(2)}\ne0$。\par\noindent 既然這對 $\Gmod^*_1$ 中所有 $g(\xi)$ 成立，而且只對它們成立------因為按 (23)，$\Gmod^*_1$ 由基本理想 $\gideal_1$ 中同時又是 $\xi$ 中線性型的全部多項式組成------由此 $\Gmod^*_1$ 被刻畫為 $\Mmod^*_1$ 的基本模。

最後把 $x_3\ldots x_n$ 添加到 $\mathsf{P}(u)$，得到 \begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho);\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots);
\end{aligned}\right.
\tag{24}
\end{equation} 因而 \[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho);\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{等等}
\] 於是，考慮到注\textsuperscript{8)}，$e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ 被認出為 $\Mmod_1$ 的初等因子。\par 這樣，對 $i=2$ \emph{定理 VII 的全部部分都已證明}。

應注意，(22) 與 (23) 只用到了 $C^{(1)}(x)$ 關於 $x_1$ 正則這一點。因此，如果不用 (12)，而採用特殊變換 \begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation} 作為基礎，則這些公式以及附屬於它們並導向定理 VII 的論證仍然有效；再同 \begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{或}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n
\end{array}\right.
\tag{26}
\end{equation} 複合，又得到 (12)。若 $\overline{\mideal}_{(u)}$ 通過 (25) 變為 $\widetilde{\mideal}$，而 $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ 對 $\widetilde{\mideal}$ 的意義同 $\gideal_1,\Gmod_1\ldots$ 對 $\mideal$ 的意義相同，則 \begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation}

這裡 (27) \emph{只是由} (23) \emph{通過} (26) \emph{的反演而產生}。對 $\mideal$ 與 $C^{(1)}(x)$ 而言這是顯然的，因而對 $\widetilde{\mathfrak C}_1$ 與 $\widetilde\Mmod_1$ 也顯然。對 $\gideal_1$ 也成立，因為 \[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{且}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\] 二者通過 $z=U_1(x)$ \NFolio{22}{67}互相決定。於是通過 (26) 有 $\widetilde\gideal_1=\gideal_1$；所以也有 $\widetilde\Gmod_1=\Gmod_1$。因此，按 (22) 給出的 $\Gmod_1^*$ 與 $\Mmod_1^*$ 的定義，對 $\widetilde\Gmod_1^*$ 與 $\widetilde\Mmod_1^*$ 也同樣成立，從而對整個表示 (27) 成立。

對\emph{一般歸納推理}，設下列\emph{假設}成立：\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{「(28)}
\end{equation} 其中 $\Gmod^*_{i-1}$ 與 $\Mmod^*_{i-1}$ 是關於整量 $b^{(i)},c^{(i)},\ldots$ 的線性型模，它們含有有限多個不定元 $\xi$，即 $x_1,\ldots,x_{i-1}$ 的某些冪乘積；而這些 $\zeta$ 關於這些整量彼此線性無關，並且也同 $\xi$ 線性無關。對應於 (28) 的表示以及 $\xi$ 與 $\zeta$ 的線性無關性，還應在不用 (12) 而採用特殊變換 \begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n
\end{aligned}
\tag{29}
\end{equation} 作為基礎時同樣成立；該特殊變換可通過 \[
 z=U_{i-1}(x)\quad\hbox{或}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n,
\] 複合成為 (12)。並且，這種特殊表示應當只是由 (28) 通過 $z=U_{i-1}(x)$ 的反演而來。」

由假設 (28) 以及 $\xi$ 與 $\zeta$ 的線性無關性，按照與上文接在 (23) 後完全相同的論證，通過指定同一個代表系統，可推出 $\Gmod_{i-1}\mid\Mmod_{i-1}$ 與 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 的同構；同樣還推出，$\Gmod^*_{i-1}$ 成為 $\Mmod^*_{i-1}$ 的基本模，並且 $\Mmod_{i-1}$ 只有有限多個不等於 1 的初等因子，即 $\Mmod^*_{i-1}$ 的不等於 1 的初等因子。

為\emph{完成歸納推理}，首先仍須證明：對於 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$，因而也對於 $\Gmod_{i-1}\mid\Mmod_{i-1}$，可以取一個\emph{關於 $x_i$ 有界的代表系統}。這由定理 III 中在 (7) 證明的商表示得到：\begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation} 其中 $C^{(i)}$ 表示 $\Mmod^*_{i-1}$ 中任意一個不恆等於零的 $\rho$ 次行列式，$\rho$ 是 $\Mmod^*_{i-1}$ 的秩。由假設中關於特殊變換 (29) 的部分可知，$C^{(i)}$ \emph{總可以假定為關於 $x_i$ 正則}。事實上，與 \NFolio{22}{68}$\Mmod^*_{i-1}$ 相應的模 $\widetilde\Mmod^*_{i-1}$ 有同樣的秩；若 $\widetilde C^{(i)}$ 表示 $\widetilde\Mmod^*_{i-1}$ 中任意一個不恆等於零的 $\rho$ 次行列式，並且它通過 $z=U_{i-1}(x)$ 變為正則的 $C^{(i)}$，那麼按假設，$C^{(i)}$ 就是 $\Mmod^*_{i-1}$ 中的一個 $\rho$ 次行列式。

由 $C^{(i)}$ 的存在可知，適當編號 $\xi$ 以後，與 (8) 相應，有 $\rho$ 個如下特殊形狀的線性型屬於 $\Mmod^*_{i-1}$：\[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\] 現在，每個 $\xi$ 中的線性型都可以化為 \begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation} 其中 $a^{(i)}_1\ldots a^{(i)}_\rho$ 關於 $x_i$ 有界，並且達不到 $C^{(i)}$ 的次數 $k$。這個表示是\emph{唯一的}；因為由 \[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\] 通過比較 $\xi_1\ldots\xi_\rho$ 的係數並考慮 $x_i$ 中的次數，可推出所有 $a^{(i)}$ 與 $b^{(i)}$ 都恆等消失。

現在特別設 \[
 H(\xi)\equiv0(\Gmod^*_{i-1});\qquad\hbox{因而}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{（由 (30)）。}
\] 同定理 III 的證明一樣，得到 \[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1})
\] 因而，由於如定理 III 中那樣 $\xi_{\rho+1}\ldots\xi_s$ 的係數必須消失，便有 \[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\] 因此 $b^{(i)}_\tau$ 也有界，並且達不到 $c^{(i)}_{\lambda,\tau}$ 的最大次數。於是，對於 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$，也就是對於 $\Gmod_{i-1}\mid\Mmod_{i-1}$，\emph{存在一個關於 $x_i$ 有界的}、達不到某個固定次數 $r$ 的\emph{代表系統}，這一點\emph{已經證明}。

現在用 $\vartheta_1\ldots\vartheta_t$ 表示有限多個冪乘積 \[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho);\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\] 並把可數無窮多個表達式 \[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ 以至無窮}\ldots;\ \lambda=1,2,\ldots,\rho);
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,\nu=0,1\ldots\text{ 以至無窮}\ldots)
\] 排成一個單無限序列 $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$。那麼 $\vartheta$ \emph{與} $\omega$ \emph{線性無關，既各自彼此之間，也相互之間}，\emph{關於整量} $b^{(i+1)},c^{(i+1)},\ldots$。因為從 \[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\] \NFolio{22}{69}每個求和都只含有限多項，而由所假定的 $\xi$ 與 $\zeta$ 的線性無關性，以及 $\zeta$ 關於整量 $b^{(i)},\ldots$ 的彼此線性無關性，可推出所有 $e^{(i+1)}_{\gamma\nu}$ 都消失。表示 (31) 的唯一性又給出 $c^{(i+1)}_{\alpha\lambda}$ 和 $c^{(i+1)}_{\beta\tau}$ 的消失；最後，由 $L_\lambda(\xi)$ 的線性無關性得到 $d^{(i+1)}_{\gamma\lambda}$ 的消失。

現在把模 $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ 看作關於整量 $b^{(i+1)}$ 的模 $\mathfrak C_i$，則 $\mathfrak C_i$ 可被 $\Mmod_i$ 整除，因為 $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ 可被 $\Mmod_{i-1}$ 整除，並且 \[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\] 對每個 $H(x)\equiv0(\gideal_{i-1})$，由 (28)、(31) 和上面所證得到 \[
 H(x)\equiv b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\] 這是關於整量 $b^{(i+1)},c^{(i+1)}$ 的一個模方程。又因為 $\gideal_i$ 可被 $\gideal_{i-1}$ 整除，$\mideal$ 可被 $\gideal_i$ 整除，所以現在特別對 $\Gmod_i$ 中的每個 $G(x)$ 和 $\Mmod_i$ 中的每個 $F(x)$ 置 \[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),\qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
\] 並用 $\Gmod_i^*$ 表示由所有 $g(\vartheta)$ 組成的模，用 $\Mmod_i^*$ 表示由所有 $a(\vartheta)$ 組成的模，則完全由導向 (23) 的同一論證得到 \begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation} 在推出 (32) 時，也只用到了 $C^{(i)}$ 關於 $x_i$ 的正則性，因此若把特殊變換 (29) 的指標提高一位，整個論證仍然有效。於是，與 (27) 相連的同樣考慮表明，這個特殊表示只是由 (32) 通過 $z=U_i(x)$ 的反演得到。

這樣，一般歸納步驟中 (28) 等全部假設都已對下一個指標得到證明；而如那裡所示，定理 VII 可直接由這些假設推出，所以\emph{定理 VII 已一般地證明}。同時也已說明，由任意選擇 $C^{(i)}$ 所造成的 \NFolio{22}{70}$\Gmod^*_{i-1},\Mmod^*_{i-1}$ 的任意性，又由剩餘類系統 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 的同構消除。

特別地，若 §\,3 中作為係數領域的域 $\mathsf{P}$ 具有特徵零------也就是說，若 $\mathsf{P}$ 中由單位元導出的素域是有理數型------則可以把不定元 $u_{\mu\nu}$ 特殊化為 $\mathsf{P}$ 中的量 $\bar u_{\mu\nu}$，使得對 $i=1\ldots n$，各個 $C^{(i)}$ 都仍關於 $x_i$ 正則。上述論證表明，\emph{定理 VII 在這種特殊化下仍然成立}。\srcfn{14)}{Hentzelt 不取任意的 $\mathsf{P}$，而只取全體複數的域，並且主要考察這一後一情形；不定元只在真正的消去理論中作為基礎。他隨後還基本按照這裡給出的推理說明，為了形成結式型，只須在每個 $\Mmod_{i-1}$ 中把 $x$ 的次數推進到某個超過固定界限的有限次數即可。缺少的是定理 VII 給出的 $\Gmod_{i-1}\mid\Mmod_{i-1}$ 與 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 的同構；正是這個同構說明了為何它不依賴於次數。（E. N.）} 然而，基本模與初等因子不必一定由一般情形通過特殊化 $u_{\mu\nu}=\bar u_{\mu\nu}$ 得到。\srcfn{15)}{對 $\mideal=(x^2,ux+y)$，有 $\gideal_0=(1)$、$\gideal_1=(1)$。若取 $C^{(1)}=x^2$，則 $\Gmod_1^*=(1,x)$、$\Mmod_1^*=(ux+y,xy)$；這個 $\Mmod_1^*$ 的初等因子為 $y^2$ 和 $1$，並且可取 $C^{(2)}=y^2$。當 $u=0$ 時，$C^{(1)}$ 與 $C^{(2)}$ 分別仍關於 $x$ 和 $y$ 正則；但 $\widetilde{\Mmod}_1^*=(y,xy)$ 的初等因子為 $y,y$。所以 $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ 仍同一個有限模的剩餘類系統同構，但不同構於 $\Gmod_1\mid\Mmod_1$。若反而選擇 $C^{(1)}=ux+y$，並且以保持 $C^{(1)}$ 正則的方式特殊化，則同構也會保持。（E. N.）}

\section*{§\,5. 多項式理想的結式型與初等因子型}

把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$，於是 $\Gmod_{i-1}$ 與 $\Mmod_{i-1}$，以及因而 $\Gmod^*_{i-1}$ 與 $\Mmod^*_{i-1}$，都變成線性型模，其中整量可以看作\emph{一個}不定元 $x_i$ 的多項式。由定理 VII，在這種情形下，$\Mmod_{i-1}$ 的不等於 $1$ 的初等因子，以及 $\Mmod_{i-1}$ 的至多有限多個初等因子 $1$，同 $\Mmod^*_{i-1}$ 的初等因子一致。這些初等因子的乘積，即 $\Mmod^*_{i-1}$ 的第 $\rho$ 個行列式因子，等於從 $\Gmod^*_{i-1}$ 到 $\Mmod^*_{i-1}$ 的過渡代換的行列式，因而按定義 III 等於 $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$。公式 (24)，或一般 $i$ 時由 (28) 得到的類似公式，表明這些初等因子的乘積也等於從 $\Gmod_{i-1}$ 到 $\Mmod_{i-1}$ \NFolio{22}{71}的過渡代換的行列式，因而應記為 $N(\Gmod_{i-1}\mid\Mmod_{i-1})$。於是 \[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\] 其中多項式 $R^{(i)}(x)$，也就是 $\Mmod^*_{i-1}$ 中所有 $\rho$ 行行列式在多項式意義下的最大公因子，可以假定在 $x_{i+1}\ldots x_n$ 中為整的並且本原；於是，作為 $C^{(i)}$ 的一個因子，它關於 $x_i$ \emph{正則}。同樣，$\Mmod_{i-1}$ 或 $\Mmod^*_{i-1}$ 的最高初等因子 $E^{(i)}(x)$ 也可以假定在 $x_{i+1}\ldots x_n$ 中為整的並且本原，因而關於 $x_i$ 正則。這導向

\medskip
\noindent\textbf{定義 VI。} \emph{多項式 $R^{(i)}(x)$ 稱為 $\mideal$ 的第 $i$ 級結式，$E^{(i)}(x)$ 稱為第 $i$ 級初等因子。於是，第 $i$ 級結式就是基本理想 $\gideal_{i-1}$ 關於 $\mideal$ 的範數；它被解釋為模 $\Gmod_{i-1}$ 關於 $\Mmod_{i-1}$ 的範數，其中 $x_{i+1}\ldots x_n$ 已添加到 $\mathsf{P}(u)$。同樣，在同一添加下，$(E^{(i)}(x))$ 等於商 $\Mmod_{i-1}/\Gmod_{i-1}$。$\mideal$ 的結式型和初等因子型分別稱為乘積} \[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\]

對於結式型和初等因子型，有：

\medskip
\noindent\textbf{定理 VIII。} \emph{結式型可被初等因子型整除；反過來，$E_\mideal$ 的某個冪可被 $R_\mideal$ 整除。型 $E_\mideal$ 與 $R_\mideal$ 都可被 $\mideal$ 整除；更一般地，$E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$，因而 $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$。}

事實上，因為範數可被最高初等因子整除，反過來這個最高初等因子的某個冪又可被範數整除，所以在添加 $x_{i+1}\ldots x_n$ 之後，這種可整除性對 $R^{(i)}(x)$ 與 $E^{(i)}(x)$ 成立。但 $R^{(i)}(x)$ 與 $E^{(i)}(x)$ 被假定為關於 $x_{i+1}\ldots x_n$ 的本原多項式；因此，這種可整除性對所有不定元 $x_i,x_{i+1},\ldots,x_n$ 成立。於是，按這些表達式在全部不定元 $x$ 中的定義，$R_\mideal$ 可被 $E_\mideal$ 整除，並且 $E_\mideal$ 的某個冪可被 $R_\mideal$ 整除。

進一步，由定理 VII 和定理 II，在添加 $x_{i+1}\ldots x_n$ 之後，最高初等因子 $E^{(i)}(x)$ 被定義為商 $\Mmod_{i-1}/\Gmod_{i-1}$。因此，回到全部不定元 $x$ 中的多項式，對每個 \begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{都存在}\quad b^{(i+1)}\ne0, \quad\hbox{使得}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal)
\tag{33}
\end{equation} 特別地，$\gideal_0$ 是單位理想，所以 \[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0
 \qquad\hbox{從而}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\] 一般地，把 (33) 應用於 \[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\] 便存在 $b^{(i+1)}\ne0$，使得 $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$；於是 $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$。由於 $\gideal_n=\mideal$，得到 \begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{從而}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

如果在 (\NFolio{22}{72}33) 中讓 $G(x)$ 遍歷 $\gideal_{i-1}$ 的一個理想基中的有限多個多項式，並令 $c^{(i+1)}(x)$ 表示對應的 $b^{(i+1)}(x)$ 的乘積，則 \[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0
 \quad\hbox{因而}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i)
\] 由此如上經有限次重複，得到 \[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\] 並且因而也有 \[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\] 這樣，\emph{定理 VIII 的全部部分都已證明}。

定理 VIII 本質上依賴於初等因子型的性質；但\emph{結式型}對於 $\mideal$ \emph{具有特徵性的意義}，這由下述定理說明：

\medskip
\noindent\textbf{定理 IX。} \emph{若 $\nideal$ 是 $\mideal$ 的一個因子------這裡因子按理想意義理解------並且結式型 $R_\nideal$ 與 $R_\mideal$ 相同，則理想 $\nideal$ 與 $\mideal$ 也相同。}

令 $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ 與 $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ 分別表示 $\mideal$ 與 $\nideal$ 的基本理想。首先 $\gideal_0$ 與 $\hideal_0$ 都是單位理想，所以 $\gideal_0=\hideal_0$。現在假設 $\gideal_{i-1}=\hideal_{i-1}$，於是 $\Mmod_{i-1}$ 與 $\Nmod_{i-1}$ 有同一個基本模 $\Gmod_{i-1}$。假設 $R_\nideal=R_\mideal$，在添加 $x_{i+1}\ldots x_n$ 後可以寫為 \[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{或者}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}),
\] 這裡，按照 (32)，$\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$，所以 $\Nmod^*_{i-1}$ 也是 $\xi$ 中的線性型模，並以 $\Gmod^*_{i-1}$ 為其基本模。由於 $\Mmod_{i-1}$ 可被 $\Nmod_{i-1}$ 整除，這導致 $\Mmod^*_{i-1}$ 可被 $\Nmod^*_{i-1}$ 整除；定理 IV 表明，在這種添加下，兩個模 $\Nmod^*_{i-1}$ 與 $\Mmod^*_{i-1}$ 相同，因而 $\Nmod_{i-1}$ 與 $\Mmod_{i-1}$ 也相同。但添加 $x_{i+1}\ldots x_n$ 意味著向 $\Mmod_{i-1}$，相應地向 $\mideal$，加入所有滿足 \[
 b^{(i+1)}(x)G(x)\equiv0(\mideal);
 \qquad b^{(i+1)}\ne0
\] 的多項式 $G(x)$。因此，通過這種添加，$\Mmod_{i-1}$，相應地 $\mideal$，變為 $\gideal_i$；同樣，$\nideal$ 變為 $\hideal_i$。所以 $\gideal_i=\hideal_i$。最終得到 $\gideal_n=\hideal_n$，即 $\mideal=\nideal$。

\NFolio{22}{73}最後，把同一轉移原則應用於定理 V，還得到

\medskip
\noindent\textbf{定理 X。} \emph{設 $R^{(i)}=S^{(i)}T^{(i)}$ 是 $R^{(i)}$ 在多項式意義下分解為互素多項式 $S^{(i)}$ 與 $T^{(i)}$ 的一個分解。則存在唯一的理想 $\fraks$，也存在唯一的理想 $\tideal$，二者都是 $\mideal$ 的因子，並且有同一個第 $(i-1)$ 級基本理想 $\gideal_{i-1}$，使得 $S^{(i)}$ 等於 $N(\Gmod_{i-1}\mid\Smod_{i-1})$，$T^{(i)}$ 等於 $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$。$\fraks$ 與 $\tideal$ 分別定義為所有滿足下列條件的多項式 $S(x)$ 與 $T(x)$ 的全體：} \[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0
\] \[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\] \emph{並且 $\gideal_i$ 等於 $\fraks$ 與 $\tideal$ 的最小公倍數，} \[
 \gideal_i=[\fraks,\tideal].
\]

這裡只需指出：$s^{(i+1)},t^{(i+1)}$ 可以分別對 $\fraks$ 與 $\tideal$ 固定選取，即取為對應於 $\fraks$ 與 $\tideal$ 的基元素的那些 $s^{(i+1)},t^{(i+1)}$ 的乘積；並且，如上所述，在添加 $x_{i+1}\ldots x_n$ 時，$\mideal$ 變為 $\gideal_i$。特別地，$R^{(i)}$ 的分解可以繼續直到不可約多項式的冪------即準素因子------這帶來 $\gideal_i$ 作為最小公倍數的相應表示。

\section*{§\,6. 真正的消去理論}

由定理 VIII，或由公式 (34)，\emph{結式型和初等因子型都可被} $\mideal$ \emph{整除，因而在} $\mideal$ \emph{的所有零點處消失}。這裡所謂「$\mideal$ 的零點」，是指 $x_1\ldots x_i$ 的這樣一些值系，它們屬於由 $\mathsf{P}(u;x_{i+1}\ldots x_n)$ 導出的代數閉域\srcfn{16)}{Steinitz 在他的 Algebraische Theorie der Körper (J. f. M. 137 (1910), 第 167--309 頁) 中指出，每個域都可以本質唯一地擴張為代數閉域，從而給出代數基本定理的有理等價形式。事實上，對每個 $i=1,\ldots,n$，所涉及的是 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的一個有限擴域。（E. N.）}，使得 $\mideal$ 中的每個多項式都在這些值繫上消失，而 $x_{i+1}\ldots x_n$ 被看作已添加到係數領域 $(i=1,\ldots,n)$。這些添加的 $x_{i+1}\ldots x_n$，如將要說明的，也可以由 $\mathsf{P}(u)$ 中的量代替。\emph{反過來，消去理論的內容，是從結式型的零點推出} $\mideal$ \emph{的零點}。這個反向的推導依賴於本節要發展的\emph{逐次消去}；由於下一節將證明其中出現的型 \NFolio{22}{74}$D^{(i)}(x)$ 可被 $E^{(i)}(x)$ 整除，所需的反向推導便由 $E^{(i)}(x)$ 的某個冪可被 $R^{(i)}(x)$ 整除而得出。

這裡要給出的逐次消去理論依賴於

\medskip
\noindent\textbf{定理 XI。} \emph{設 $\bideal$ 是一個由一個不定元 $t$ 的、係數在 $\mathsf{P}$ 中的多項式組成的理想，因而是一個主理想；設 $h(t)$ 是 $\bideal$ 中一個次數為 $k$ 的多項式，並設 $\Bmod$ 是 $\bideal$ 模 $h(t)$ 後所得的 $1,t,\ldots,t^{k-1}$ 中線性型模。則 $\Bmod$ 的秩為 $k-p$，其中 $p$ 是 $\bideal$ 的基多項式 $f(t)$ 的次數。}

按假設 $h(t)=h_1(t)\cdot f(t)$，其中 $h_1(t)$ 的次數為 $k-p$。因此，由 $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ 表示的 $\bideal$ 模 $h(t)$ 的剩餘類線性無關；並且 $\bideal$ 模 $h(t)$ 的每個剩餘類都可以用這 $k-p$ 個特殊類以 $\mathsf{P}$ 中係數線性表示。但模 $h(t)$ 後，理想 $\bideal$ 變為 $1,t,\ldots,t^{k-1}$ 中的線性型模，其秩因而正好是 $k-p$。

現在設 $\aideal=\aideal_1$ 是一個變換多項式理想，設 $A^{(1)}(x)$ 是 $\aideal_1$ 中關於 $x_1$ 正則、次數為 $k_1$ 的一個多項式。令 $\mathfrak A_1$ 為 $1,x_1,\ldots,x_1^{k_1-1}$ 中的線性型模，係數為多項式 $a^{(2)}(x)$，它是 $\aideal_1$ 模 $A^{(1)}(x)$ 後所得的模。令 $\aideal_2$ 表示\emph{由 $\mathfrak A_1$ 中所有 $k_1$ 行行列式導出的 $x_2\ldots x_n$ 中理想}。由定理 XI，$\aideal_2$ \emph{是零理想，當且僅當} $\aideal_1$ \emph{中的多項式有一個公因子}--按多項式意義理解--，\emph{它關於 $x_1$ 的次數為 $p_1>0$}。若 $\aideal_2$ 不同於零理想，那麼由於 $\aideal$ 假定為變換理想，它含有一個關於 $x_2$ 正則、次數為 $k_2$ 的多項式 $A^{(2)}(x)$；這一點可由把變換 (12) 從特殊變換 (25) 與 (26) 複合出來而直接看出。再令 $\mathfrak A_2$ 表示 $1,x_2,\ldots,x_2^{k_2-1}$ 中的線性型模，即 $\aideal_2$ 模 $A^{(2)}(x)$ 後所得的模；令 $\aideal_3$ 表示由 $\mathfrak A_2$ 中所有 $k_2$ 行行列式導出的 $x_3\ldots x_n$ 中理想。這個理想必須含有一個關於 $x_3$ 正則的多項式 $A^{(3)}(x)$。

如此繼續這個過程，直到達到一個零理想，或者直到 $\aideal_{n+1}$ 成為單位理想；因為 $\aideal_{n+1}$ 不含 $x$，它只能是零理想或單位理想。可以看出，\emph{理想 $\aideal_1,\aideal_2,\ldots$ 由 $\aideal$ 唯一確定}，與取作基礎的多項式 $A^{(\lambda)}(x)$ 無關。對 $\aideal_1=\aideal$ 這是顯然的，因此可假定它對 $\aideal_1,\ldots,\aideal_\lambda$ 已成立。若 $\aideal_\lambda$ 模 $A^{(\lambda)}(x)$ 後變為線性型模 $\mathfrak A_\lambda$，則 $\mathfrak A_\lambda$ 也可以刻畫為 $\aideal_\lambda$ 中所有在 $x_\lambda$ 中未達到次數 $k_\lambda$ 的多項式全體；因此 $\mathfrak A_\lambda$ 只依賴於 $A^{(\lambda)}(x)$ 的\emph{次數} $k_\lambda$。設 $\bar A^{(\lambda)}(x)$ 是 $\aideal_\lambda$ 中關於 $x_\lambda$ 正則、次數 \NFolio{22}{75}$\bar k_\lambda>k_\lambda$ 的一個多項式，設 $\overline{\mathfrak A}_\lambda$ 為相應的線性型模，並設 $\bar\aideal_{\lambda+1}$ 為由 $\overline{\mathfrak A}_\lambda$ 中 $\bar k_\lambda$ 行行列式導出的理想。於是有模方程 \[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}).
\] 由於 $A^{(\lambda)}(x)$ 關於 $x_\lambda$ 正則，多項式 $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$ 可以作為線性型的新不定元引入；由此可知，$\mathfrak A_\lambda$ 的 $k_\lambda$ 行行列式同 $\overline{\mathfrak A}_\lambda$ 的 $\bar k_\lambda$ 行行列式相同，所以 $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$。\srcfn{17)}{這在原則上同 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ 與 $\Gmod_{i-1}\mid\Mmod_{i-1}$ 的同構所依據的推理相同。}

此外，$\aideal_{\lambda+1}$ \emph{總可被} $\aideal_\lambda$ \emph{整除}。若 $\aideal_{\lambda+1}$ 是零理想，這是顯然的；在相反情形中，$\mathfrak A_\lambda$ 的秩為 $k_\lambda$，所以 $\aideal_{\lambda+1}$ 按定義由 $\mathfrak A_\lambda$ 中的 $k_\lambda$ 行行列式組成，因而可被 $\mathfrak A_\lambda$ 整除，從而可被 $\aideal_\lambda$ 整除。於是每個 $\aideal_{\lambda+1}$ 都可被 $\aideal$ 整除；\emph{所以若 $\aideal_{n+1}$ 成為單位理想，則 $\aideal$ 也是單位理想}。

現在設 $\aideal$ \emph{不同於單位理想}；$\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$。令 $D^{(i)}(x)$ 為 $\aideal_i$ 中所有多項式的最大公因子；這個公因子由定理 XI 存在，且「因子」按多項式意義理解。作為 $A^{(i)}(x)$ 的一個因子，$D^{(i)}(x)$ 本身關於 $x_i$ 正則，次數為 $p_i>0$。把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$；於是 $D^{(i)}(x)$ 在 $\mathsf{P}(u;x_{i+1}\ldots x_n)$ 的一個代數擴域中分解為 $p_i$ 個線性因子。令 $x_i-\bar x_i$ 為其中一個線性因子，於是 $\aideal_i$ 中所有多項式在 $x_i=\bar x_i$ 時都消失；再由定理 XI，$\aideal_{i-1}$ 中的多項式在此特殊化下獲得一個最大公因子 $D^{(i-1)}(x)$。作為 $A^{(i-1)}(x)$ 的一個因子，$D^{(i-1)}(x)$ 又關於 $x_{i-1}$ 正則，次數為 $p_{i-1}>0$；特別地，它不可能恆等消失，並且在 $\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$ 的一個擴域中分解為 $p_{i-1}$ 個線性因子。若 $x_{i-1}-\bar x_{i-1}$ 是這樣的一個線性因子，則有一個來自 $\aideal_{i-2}$ 的最大公因子與之對應。如此繼續，就得到 $\aideal$ 的\emph{有限多個}公共零點，它們位於 $\mathsf{P}(u;x_{i+1}\ldots x_n)$ 的一個代數擴域中。反過來，因為 $\aideal_\lambda$ 可被 $\aideal$ 整除，$\aideal$ 的每個零點也是 $\aideal_\lambda$ 的零點。特別地，若 $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ 是 $\aideal$ 的一個零點，則推出 $\aideal_{i+1}=0$，並且 $\aideal_i$ 中的多項式獲得一個帶有線性因子 $x_i-\bar x_i$ 的公因子。綜上：

\medskip
\noindent\textbf{定理 XII。} \emph{設 $\aideal$ 不同於單位理想，$\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$。則在把 $x_{i+1}\ldots x_n$ 添加到 $\mathsf{P}(u)$ \NFolio{22}{76}之後，存在有限多個關聯值系 $\bar x_1\ldots\bar x_i$，它們位於 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的一個代數擴域中，使得 $\aideal$ 中的所有多項式都在 $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ 時消失。反過來，若 $\aideal$ 有這樣的一個零點，則推出 $\aideal_{i+1}=0$，並且 $\aideal_i$ 中所有多項式有一個公因子 $D^{(i)}(x)$，它含有線性因子 $x_i-\bar x_i$。}

定理 XII 特別表明，每個\emph{沒有零點}的理想 $\aideal$ 都是\emph{單位理想}。

為進行一個也明確顯示這些值系關聯關係的分解，引入新的不定元 $v$，把它們添加到 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$。置 \begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation} 則 (12) 與 (35) 的複合仍是類型 (12) 的代換；現在只不過把 $u_{i\kappa}$ 替換為 $w_{i\kappa}=u_{i\kappa}-v_\kappa$，更一般地把 $u_{i+\lambda,\kappa}$ 替換為 $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$。若代換 (35) 把按假設已變換的理想 $\aideal$ 變為 $\bideal$，則 $\bideal$ 只是由 $\aideal$ 通過把 $u_{\mu\nu}$ 替換為 $w_{\mu\nu}$ 並添加 $v$ 而得到；由同一過程，由 $\bideal$ 定義的理想 $\bideal_1,\bideal_2,\ldots$ 由 $\aideal_1,\aideal_2,\ldots$ 得到。反過來，$\aideal_\lambda$ 由 $\bideal_\lambda$ 通過 $v=0$ 得到；因此理想 $\aideal_\lambda$ 與 $\bideal_\lambda$ 同時是零理想，或同時不同於零理想。

現在仍設 $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$，因此也有 $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$；設 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ 是 $\aideal$ 的一個關聯零點系。定義 $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$，於是由 (35)，$\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ 是 $\bideal$ 的一個零點。因此若 $H^{(i)}(z,x)$ 表示 $\bideal_i$ 中所有多項式的最大公因子，並且可假定它在 $v$ 中為整的且本原，則由定理 XII 的最後部分，$H^{(i)}(z,x)$ 有因子 $
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})
$，並且在添加 $x_{i+1},\ldots,x_n$ 時出現的 $\aideal$ 的每個零點都對應於這樣的一個因子。還必須說明，這已經\emph{窮盡了 $H^{(i)}(z,x)$ 的分解}，也就是說，不能從 $H^{(i)}$ 分出一個不能分解為 $z$ \emph{和} $v$ 中線性因子的因子 $H^{(i)}_1$。若可以分出，則由於假定它在 $v$ 中本原，$H^{(i)}_1$ 至少會含有一個線性因子 $z_i-\bar{\bar z}_i$，其中 $\bar{\bar z}_i$ 屬於 $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$ 的一個代數擴域。若 $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ 是 $\aideal$ 的相應零點，則它必須同添加 $x_{i+1}\ldots x_n$ 時出現的 $\aideal$ 的\emph{有限}多個零點之一相同，因而必須與 $v$ 無關。因此 $\bar{\bar z}_i$ 必然線性地含有 $v$，而不是代數地或有理非線性地含有；與假設相反，還可以從 $H^{(i)}_1$ 分出另一個 $z$ \emph{和} $v$ 中的線性因子 $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})$。於是顯式分解為：\[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\] \NFolio{22}{77}由於 $H^{(i)}$ 的次數和各個指數 $\alpha_\lambda$ 必須同 $D^{(i)}(x)$ 的相應次數和指數一致------因為 $H^{(i)}$ 由 $D^{(i)}$ 通過特殊化 $u_{\mu\nu}=w_{\mu\nu}$ 得到，而 $D^{(i)}$ 由 $H^{(i)}$ 通過特殊化 $v=0$ 得到------這個分解還說明，由於不定元 $u_{\mu\nu}$ 已添加到 $\mathsf{P}$，在從 $\aideal$ 出發的消去中，$D^{(i)}$ 的每個零點 $\bar x_i$ 也分別對應於 $\aideal_{i-1}\ldots\aideal_1$ 中的一個\emph{線性}最大公因子，或這種公因子的一個冪；因而每次只得到 $\aideal$ 的\emph{一個}關聯零點系 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$\srcfn{18)}{應指出，這裡給出的逐次消去不同於 Kronecker 的方法，它只依賴於給定的理想 $\aideal$，而與任何理想基無關；特別地，這一點也適用於出現的指數 $\alpha_\lambda$。按 Hentzelt 的說法，若要用這種方法完整執行消去，就需要在商 $\aideal_i/D^{(i)}$ 上繼續這個過程；考慮到下一節，這一步可以省略。（E. N.）}。

\section*{§\,7. 結式型與消去理論}

為了建立結式型與消去理論之間的聯繫，把 §\,6 給出的逐次消去專門應用於\emph{理想除以第 $i-1$ 級基本理想所得的商} $\aideal=\mideal/\gideal_{i-1}$。首先必須證明這個商是變換理想。現在 $\mideal$ 是變換理想，因此由 §\,3 的定理 VI，$\gideal_{i-1}$ 也是變換理想。由 \[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\] 得到 \[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)});
 \quad\hbox{因而也有}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\] 或者 \[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{因而}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal),
\] 這證明了 $H_\lambda(x)$ 可被 $\mideal/\gideal_{i-1}$ 整除，因而這個理想是變換理想，所以 §\,6 的消去方法可以應用。

另一方面，(30) 在考慮 (28) 後------見 §\,4--表明 $C^{(i)}(x)$ 可被 $\mideal/\gideal_{i-1}$ 整除；這裡 $C^{(i)}(x)$ 表示 $\Mmod^*_{i-1}$ 中任意一個不恆等於零的 $\rho$ 次行列式。由於當 $i>1$ \NFolio{22}{78}時這個 $C^{(i)}$ 關於 $x_1$ 的次數為零，對應於理想 $\aideal=\aideal_1$ 的模 $\mathfrak A_1$ 含有多項式 $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$，因而 $(C^{(i)})^{k_1}$ 可被 $\aideal_2$ 整除；同樣，$(C^{(i)})^{k_1k_2}$ 可被 $\aideal_3$ 整除，最後 $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ 可被 $\aideal_i$ 整除。因此 $\aideal_1,\ldots,\aideal_i$ 都\emph{不同於零理想}，$i=1$ 時也如此。現在令 $D^{(i)}(x)$ 為 $\aideal_i$ 中所有多項式的最大公因子；只有當 $\aideal_{i+1}$ 是零理想時，它才具有次數 $p_i>0$。由 $D^{(i)}(x)$ 的定義，並考慮 $\aideal_i$ 可被 $\aideal$ 整除，得到 \[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0;
\] 於是 $d^{(i+1)}D^{(i)}$ 是一個不含 $x_1\ldots x_{i-1}$ 的多項式，並屬於 $\mideal/\gideal_{i-1}$。但 $E^{(i)}(x)$ 按定義（定理 II 與 §\,4）是 $\Mmod_{i-1}$ 或 $\Mmod^*_{i-1}$ 的最高初等因子，也就是所有屬於 $\mideal/\gideal_{i-1}$ 且不含 $x_1\ldots x_{i-1}$ 的多項式在多項式意義下的最大公因子。因此有 $d^{(i+1)}D^{(i)}$，又因 $E^{(i)}(x)$ 關於 $x_i$ 正則，$D^{(i)}(x)$ 也\emph{可被} $E^{(i)}(x)$ \emph{整除}。

如果變換 (12) 從一開始就同 (35) 複合，也就是說，如果不定元 $u_{\mu\nu}$ 被 $w_{\mu\nu}$ 替代，同一論證仍可進行；這給出 $H^{(i)}(z,x)$ 可被相應的 $\bar E^{(i)}(z,x)$ 整除。正如 $D^{(i)}(x)$ 與 $H^{(i)}(z,x)$ 通過特殊化彼此轉化一樣，$E^{(i)}(x)$ 與 $\bar E^{(i)}(z,x)$、以及 $R^{(i)}(x)$ 與 $\bar R^{(i)}(z,x)$ 也通過特殊化彼此轉化，所以分解為線性因子時的重數也必須彼此一致。再考慮到 $E^{(i)}(x)$ 的某個冪可被 $R^{(i)}(x)$ 整除，得到如下總結。

\medskip
\noindent\textbf{定理 XIII。} \emph{若 $R^{(i)}(x)$ 在 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 的一個代數擴域中分解為線性因子 $x_i-\bar x_i$，則 $\bar x_i$ 可以且只能以一種方式補全為一個關聯值系 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$，它是 $\mideal/\gideal_{i-1}$ 的零點，因而也是 $\mideal$ 的零點。由 $R^{(i)}$ 的線性因子以這種方式得到的 $\mideal$ 的有限多個零點------在添加 $x_{i+1}\ldots x_n$ 後為有限多個------由顯式分解} \begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation} \emph{彙集起來。由於 $\bar R^{(i)}(z,x)$ 關於 $z_i$ 正則，若把添加到 $\mathsf{P}(u)$ 的 $x_{i+1}\ldots x_n$ 替換為來自 $\mathsf{P}(u)$ 或來自其導出的代數閉域的任意特殊值系 $\bar x_{i+1}\ldots\bar x_n$，這個分解仍保持不變。}

這樣同時也完成了\emph{按照結式型的各個因子對} $\mideal$ \emph{的零點所作的分離}；添加到 $\mathsf{P}(u)$ 的不定元 $x$ 的個數也稱為相應代數簇的\emph{維數}。

若在 $\bar R^{(i)}(z,x)$ 或相應的 $R^{(i)}(x)$ \NFolio{22}{79}的分解中，把在 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 上共軛的因子合併------這些因子在一般的 $\mathsf{P}$ 下可能全同或部分相同------就得到 $R^{(i)}(x)$ 分解為在 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 上不可約的多項式冪：\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\] 由定理 X，這個分解對應於一個表示 $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$，使得 $S^{(i)}_\mu(x)^{\beta_\mu}$ 等於 $\gideal_{i-1}$ 關於理想 $\fraks_\mu$ 的範數，或者說等於模 $\Gmod_{i-1}$ 關於與 $\fraks_\mu$ 相應的模的範數。這也闡明瞭\emph{指數} $\beta_\mu$ \emph{的意義}：特別地，若 $\gamma_\mu$ 是 $S^{(i)}_\mu$ 的次數，則重數 $\beta_\mu\gamma_\mu$ 等於 \emph{$\gideal_{i-1}$ 模 $\fraks_\mu$ 的、關於 $\mathsf{P}(u,x_{i+1}\ldots x_n)$ 線性無關的剩餘類個數}。

最後簡要考慮 $\mathsf{P}$ 具有特徵零的特殊情形。若把 $u_{\mu\nu}$ 特殊化為 $\mathsf{P}$ 中的量 $\bar u_{\mu\nu}$，並且使 $n$ 個行列式 $C^{(i)}(x)$ $(i=1,2,\ldots,n)$ 仍關於 $x_i$ 正則\srcfn{19)}{Hentzelt 從一開始就假定了對 $u_{\mu\nu}$ 的這種特殊化，因此必須調用複雜得多的考慮來證明 $H^{(i)}(z,x)$ 與 $\bar R^{(i)}(z,x)$ 可以分解為 $z$ \emph{與} $v$ 中的線性因子。那裡出現的指數不一定必須同上面的指數一致。（E. N.）}，則 $R^{(i)}$ 的正則性也保持。在這種特殊化下，$R^{(i)}$ 以及 $\bar R^{(i)}(z,x)$ 都成為 $\Mmod^*_{i-1}$ 中所有 $\rho$ 行行列式的一個公因子，雖然未必是最大公因子。但總可以選擇特殊化，使後一個性質也保持。因為如模基的存在所表明的，$\bar R^{(i)}(z,x)$ 也可以刻畫為 $\Mmod^*_{i-1}$ 中有限多個 $\rho$ 行行列式的最大公因子。這樣特殊化後的 $\bar R^{(i)}(z,x)$ 的分解，只需在 (36) 中把 $u_{\mu\nu}$ 替換為 $\bar u_{\mu\nu}$ 即可得到，所以整個消去理論都保持不變。

\begin{center}
（1922 年 3 月 17 日收到。）
\end{center}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}
\providecommand{\dd}{\mathrm d}
\providecommand{\D}{\Delta}
\providecommand{\Om}{\Omega}
\providecommand{\dx}{\dd x}
\providecommand{\dy}{\dd y}

\PaperStart{23}{1923}{代數不變量與微分不變量}\Example{11}\NFolio{23}{177}
\setcounter{footnote}{0}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923)，第 177--184 頁
\end{center}

\begin{center}
{\Large\bfseries 代數不變量與微分不變量}\par
\vspace{0.45em}
據 1922 年 9 月 18 日在萊比錫所作演講寫成的報告。\par
\vspace{1.0em}
埃米·諾特（哥廷根）
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

如果要我報告代數不變量與微分不變量的發展，那麼在兩個領域中，我都願意把討論限制在 Hilbert 所說的、接在樸素時期和形式時期之後的批判時期。對於代數不變量，這一批判時期以 Hilbert 本人的名字為標誌；對於微分不變量，則以 Riemann 的名字為標誌；或者從內容上說：對於代數不變量，它以代數的算術方法為標誌，這些方法本質上正是圍繞這些問題發展起來，並且在這裡顯示了它們的全部鋒芒；對於微分不變量，它以形式變分法的方法為標誌。因此，我願意報告這些算術方法及其超出本特殊主題的意義；而在第二部分，我可以只限於說明微分不變量如何歸屬於代數不變量，這種歸屬正是在變分法方法的基礎上完成的。

\textbf{1.} 眾所周知，\emph{代數不變量}以 $x_1,\ldots,x_n$ 中的\emph{一般線性群}為基礎：\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{或簡寫為：}\qquad x=S(x'),} 其中 $s_{ik}$ 表示不定元，所以 $\D=|s_{ik}|$ 非零。現在若 $f(a,x)$、$g(b,x),\ldots$ 是 $x$ 中的型，次數分別為 $\alpha,\beta,\ldots$，並以不定元 $a,b,\ldots$ 為係數，則通過 (1) 得到對 $a,b,\ldots$ 的\emph{誘導變換}；因為由 \[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\] 可推出 $a',b',\ldots$ 成為 $a,b,\ldots$ 的線性齊次函數，其係數關於 $s_{ik}$ 的次數分別為 $\alpha,\beta,\ldots$：\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .} 現在所謂\emph{不變量}，是指相對於變換 (1) 與 (2) 的不變量；也就是說，它是不定元 $a,b,\ldots,x,y,\ldots$ 的整有理函數------其中也有 \NFolio{23}{178}$y=S(y')$------在施行變換時只差一個因子，即代換行列式的某個冪，而再現自身：\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).} $I$ 的係數可以假定為有理數，甚至可以假定為有理整數；因為係數在任意數域 $P$ 中的每個不變量，都可以用 $P$ 中係數線性表示為有限多個這樣的特殊不變量。同樣，假定 $I$ 在每一組變量中分別齊次也不是限制；因為每個不變量也可以表示為有限多個這種特殊不變量的和。

還應指出，反過來，(1) 與 (2) 又由要求 (3) 所決定。正如 Ostrowski 和 Schur 最近指出的那樣，\footnote{A. Ostrowski 和 I. Schur, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922)，以及 Ostrowski 尚未發表的相關工作。} 誘導變換也可以刻畫為所有在每一組變量中分別作線性變換的全體；除去某些可明確列出的例外，這些變換允許任意一個不含 $x,y,\ldots$ 的不變量 $I$。

兩個不變量的乘積仍是不變量；但它們的和是不變量，當且僅當權------即 (3) 中的指數 $\varrho$------相同。不過，如果只限於行列式為一的變換，則任意和仍是不變量，並且窮盡了關於這個受限群的所有不變量。因此得到一個整環，而且是一個\emph{齊次整環}；也就是說，在這個整環中，一個多項式屬於該環，就蘊含它的各個齊次分量也分別屬於該環------在這裡這又正好回到按 (3) 在每一組變量中分別齊次的不變量。

這裡出現了不變量理論以及一般算術代數發展所圍繞的基本問題：\emph{這個整環是否是有限的，也就是說，它是否有一個有限整性基 $I_1,\ldots,I_k$，使每個不變量都能通過 $I_1,\ldots,I_k$ 整有理地表示，$I=G(I_1,\ldots,I_k)$？} Hilbert 對這個問題的解答------Gordan 對二元情形的證明由於其難以綜覽的符號計算不能推廣，而 Mertens--Hilbert \NFolio{23}{179}的證明由於使用二元型分解為線性型也不能推廣------建立在把整性基問題化歸為理想基問題之上。這裡我願意簡要勾勒其思路，強調其中的算術基本思想，然後再討論三個相連的問題圈：用有限步驟實際構造這個基；子群情形的有限性問題；以及考慮整係數性時的有限性問題。

\textbf{2.} 我先回憶（有限）代數數域中\emph{理想的定義}。域中的一個數系 $\ma$ 稱為理想，如果
\PXXIIIitem{1}{$\ma$ 屬於該域全體整數的領域 $\mo$，}
\PXXIIIitem{2}{隨 $\alpha$ 與 $\beta$ 一起，差 $\alpha-\beta$ 也屬於 $\ma$，}
\PXXIIIitem{3}{隨 $\alpha$ 一起，$\lambda\alpha$ 也屬於 $\ma$，其中 $\lambda$ 是 $\mo$ 的任意元素。}
而且，眾所周知，每個理想都有一個\emph{理想基}：$\ma=(\alpha_1,\ldots,\alpha_k)$；也就是說，存在 $\ma$ 中有限多個元素 $\alpha_1,\ldots,\alpha_k$，使得藉助 2. 和 3.，$\ma$ 可由 $\alpha_1,\ldots,\alpha_k$ 導出；於是 $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ 窮盡 $\ma$ 的全部元素。\footnote{$k$ 可以減為二這一點，對下文無關緊要。}

這個理想定義只依賴於 $\mo$ 構成一個整環這一事實；因此，當把 $\mo$ 換為任意整環時，理想的概念以及理想基的概念都逐字保持不變。

Hilbert 的有限性證明現在分解為三個定理：
\PXXIIIitem{1}{在 $n$ 個不定元的、係數取自一個有理性領域的全體多項式的領域中，每個理想都滿足理想基定理------因而任意系統 $\mS$ 也滿足。}
\PXXIIIitem{2}{一個由多項式組成的齊次整環 $\mJ$ 是有限的，當且僅當理想基定理在 $\mJ$ 中成立。}
\PXXIIIitem{3}{對於不變量領域 $\mJ$，理想基定理以下述加強形式成立：每個相對於全體多項式的領域形成的理想基，同時也是 $\mJ$ 中的理想基；因此除}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{總有}\qquad
 I=i_1I_1+\cdots+i_kI_k
\] 其中 $A$ 表示 $a,b,\ldots,x,y,\ldots$ 中的多項式，而 $i$ 表示不變量。

1. \NFolio{23}{180}的證明在原則上依靠同代數數域中相同的論證；在兩種情形中，理想基的存在都直接來自一個關於線性型模的一般定理。\footnote{參見我關於代數函數算術理論的比較報告。Jahresber. 28 (1920), 第 187 頁及注 2), 第 188 頁.} 由 1. 直接推出每個由多項式組成的有限整環的理想基的存在；對於齊次領域，反過來也成立，這一點容易看出。只有在 3. 中才使用了不變量的特殊性質；也就是說，在 Hilbert 那裡，3. 來自一個關於 $\Omega$ 過程的熟知定理；而最近 E. Fischer 已經說明，3. 可以------以其他一般定理為基礎------僅由一般線性群的性質推出，即它隨每個變換也含有與之逆步的變換，或含有後者的共軛復變換。\footnote{E. Fischer, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915，以及 Leipzig 講演。}

\textbf{3.} \emph{基的實際構造}依靠引用\emph{函數域}理論，對有限性概念作進一步的算術改寫。以下命題成立：
\PXXIIIitem{4}{一個由多項式組成的整環 $\mJ$ 是有限的，當且僅當 $\mJ$ 中含有一個有限的子領域 $\mJ'$，使 $\mJ$ 代數整地依賴於 $\mJ'$；此時 $\mJ'$ 的每個整性基，都可由這些代數整的量的一個基本系補充為 $\mJ$ 的一個基。\footnote{Hilbert 證明（Über die vollen Invariantensysteme, Math. Annalen 42 (1893), §\,1 和 2），這些事實可由所假定的有限性推出；反過來，由代數整的依賴性推出有限性，則來自有理基的存在（E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), §\,12）。}}
特別地，像不變量的情形那樣，若處理的是齊次領域 $\mJ$，並且理想基定理在加強形式 3. 下成立，那麼這樣的領域 $\mJ'$ 可以由任何這樣的、總是存在的有限多個多項式 $I_1,\ldots,I_s$ 作為整性基導出，只要由它們的消失推出 $\mJ$ 中所有多項式的消失。這個事實又建立在一個一般理想論定理上：
\PXXIIIitem{5}{對每個多項式理想 $\ma$，都存在一個有理整數 $r$，使得對每個在 $\ma$ 的所有零點上消失的理想 $\mb$，$\mb^r$ 可被 $\ma$ 整除。}

在不變量情形中，可以確定 $I_1,\ldots,I_s$ 的\emph{次數上界}，因而也可以確定它們的個數 $s$ \NFolio{23}{181}的上界；這個上界只依賴於所考察的基本型的次數。在這一點上，又使用了不變量的特殊性質；相關定理說，一個作了數值特殊化的基本型系統有一個非零不變量，當且僅當 $\D=|s_{ik}|$ 在變換後的係數上整。

從這個上界出發，K. Hentzelt\footnote{我將很快從其遺稿中發表這項工作。} 又確定了\emph{整性基中不變量次數的上界}，這個上界同樣只依賴於基本型的次數。他做到這一點，是通過給出 5. 中\emph{指數} $r$ 的一個\emph{上界}；這個上界只依賴於 $\ma$ 的一個理想基中多項式的個數和最高次數，與這些多項式的係數無關，並且可由給定的數在有限步內計算出來。原則上，所提出的問題由此完全解決；誠然，給出的界相當高。例如，對於一個三元二次型，判別式------也就是一個三次不變量------已經構成所有不含 $x$ 的不變量的基，但按 Hilbert 和 Hentzelt 的估計，人們會得到高達數百萬的界。

\textbf{4.} 在一般線性群的\emph{子群}的不變量有限性問題上，到目前為止只得到了一些部分結果。方法幾乎完全建立在按照 Study 為正交群採用的辦法，把子群的不變量化歸為一般線性群的聯合不變量。Weitzenböck 對運動不變量和仿射不變量、Deruyts 對半不變量和切變不變量都實行了這種化歸；\footnote{文獻參見 Weitzenböck 關於不變量理論的百科全書條目，III E 1。} 這個方法的適用範圍仍未決定。2. 末尾提到的 Fischer 的意見同樣解決了一系列子群的有限性問題；特別地，它由此給出了正交群情形的最簡單證明。但半不變量的例子表明------正如 Fischer 最近指出的那樣\footnote{Leipzig 講演以及 Math. Zeitschrift。}------對於子群，儘管有限性成立，理想基定理的加強形式 3. 不一定成立。

按域論解釋，這裡出現的有限性問題導向 Hilbert \NFolio{23}{182}關於\emph{相對整函數}的問題；也就是說，問題是：由一個有理函數域中的全體多項式組成的這類整環是否總是有限的。沿這個方向，有一個初等可證的事實：對有限群的不變量可以直接給出一個特出的整性基------即 Galois 預解式的係數系統。\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} 不變量有限性定理是否能在\emph{整係數性}方面加強，在一般情形下也尚未解決。誠然，如 Hilbert 所示，理想基定理也適用於全體整係數多項式的領域；同樣，2. 中理想基與整性基之間的聯繫仍然有效；\footnote{特別地，由這個聯繫可推出一般理想論的分解定理適用於所有有限整環，正如我在 Math. Ann. 83 (1921) 中所發展的一樣。} 但對於------並非必要的------加強形式 3.，證明失效了。對於\emph{二元不變量}的情形，可以證明\emph{整係數有限性}；\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.} 這個證明是二元 Mertens--Hilbert 有限性證明在整係數性方面的加強；不過它除使用整係數理想基定理外，還使用二元型分解為線性型，因而不能推廣到更多不定元。另一方面，在類似基礎上，對\emph{有限群的不變量}也可得到\emph{整係數有限性}，作為上述證明的加強；不過這裡得到的又只是存在性證明，而不是基的實際給出。\footnote{11) 中所引論文的 §\,4。} 在這裡，恐怕也只有函數域理論與一般理想論的進一步發展才能達到目標。

\textbf{6.} 現在我轉向\emph{微分不變量}，以及引言中提出的、把它們歸約到代數不變量理論的問題。\par 眾所周知，這裡作為基礎的群通過 $x_i=x_i(y)$ 定義如下：\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .} 為了轉到 (4) 所誘導的變換，可以從任意函數 $f(x,d x)=g(y,d y)$ 出發；通過要求 $\delta f,\delta^2f,\ldots$ 相對於 (4) 不變，就得到 $f$ 關於 $x$ 與 $d x$ 的導數的變換。例如，若限於關於 $d x$ 齊次的型 \[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\] 則 $a'$ 關於 $a$ 線性，$\frac{\partial a'}{\partial y}$ 關於 $a$ \NFolio{23}{183}與 $\frac{\partial a}{\partial x}$ 線性，依此類推：\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right),\ldots} 問題就是相對於變換 (4) 與 (5) 的不變性。這裡出現的所有量 $
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$ 都要看作不定元，所以每個單獨變換的行列式當然非零。只有當形式上完成的理論應用於特殊函數時，才會出現限制到這些函數的問題：即要求變換在某個區域中保持唯一可逆，並且存在足夠多的微分商；這正如代數情形中，在數值特殊化下必須假定行列式 $|s_{ik}|$ 非零一樣。

在把所有出現的自變量都看作不定元的這種處理中，人們面對的是一個不能直接用通常代數方法處理的特殊線性群；在這個群中，$d x$ 的變換以及 $a'=A_0(a)$ 與 (1) 和誘導變換 (2) 一致。於是問題產生：是否可以相當一般地通過\emph{引入新的自變量}，把變換 (4) 和 (5) \emph{歸約}為一般線性群 (1) 以及由它\emph{誘導的變換} (2)？

事實確是如此。高階微分 $d^2x,\ d\delta x\ldots$ 要由屬於 $f(x,d x)$ 的變分問題所產生的 Lagrange 導數取代，並由通過極化形成的進一步組合取代（Weyl 和 Schouten 意義下的聯絡）；所有這些量都同 $d x$ 同步，所以它們的變換由一般線性群 (1) 給出。另一方面，$\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$（或者更一般地，假定齊次的 $f$ 關於 $x$ 與 $d x$ 的導數）要由某些型的係數取代；這些型來自「高階變分的正規形」，其中已經按上述方式消去了 $d^2x,\ d\delta x\ldots$，以及它們的「協變導數」 \[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\] 而由於 $[\Omega_i^{(k)}]$ 是關於 (4) 與 (5) 的不變量，並且只依賴於 $d x$ 與 $\delta x$，這些係數滿足代數誘導的變換 (\NFolio{23}{184}2)。\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten 1918.} 通過這個\emph{約化定理}，微分不變量理論被置於代數不變量理論之下。

當 $f(x,d x)$ 是關於 $d x$ 的 $\alpha$ 次齊次型時，$[\Omega_i]$ 的序列在 $[\Omega_\alpha]$ 處終止。對於二次型，$[\Omega_2]$ 與 Riemann 的曲率形式相同；這裡指出的構造過程，正是 Riemann 在拉丁文獲獎論文中給出的過程，而 Lipschitz 獨立地、從 Riemann 的任教資格講演出發，也發展了這個過程。\footnote{也可參見我在 7) 中提到的 Weitzenböck 百科全書條目第二部分第 28 號中關於 Riemann 與 Lipschitz 的敘述。}Christoffel 與 Ricci 已經對二次微分形式通過計算完成了約化定理的證明；這個證明依賴於引入「Riemann 正規座標」，它把從一點發出的極值曲線變成直線。由於這樣一來，$x$ 的任意變換對應於正規座標的一個線性變換，這些座標就實現了向一般線性群的過渡。

現在的問題是：如果按照 Weyl 和 Schouten，定義這個群時不以變分問題為基礎，而只以一個\emph{聯絡}為基礎，這樣的約化定理是否仍然存在？也就是說，對應於 Lagrange 導數，設立表達式 $\psi_i(d\delta x,d x,\delta x)$，通過它們消去高階微分，並且類比二次微分形式再加上一個本身並不必要的限制，即 $\psi_i$ 關於 $d x$ 應當是線性的（對任意齊次的 $f(x,d x)$，極化後的 Lagrange 導數關於 $d x$ 只是一階齊次的）。通過要求 $\psi$ 同 $d x$ 同步，其係數的變換被誘導出來，因而群也像 (5) 中那樣被確定。對於最低階的不變量，Weitzenböck 已經在 Weyl 情形下通過計算確認了約化定理；一般構造仍然缺失。\footnote{參見：Weyl, Raum, Zeit, Materie; Schouten, Math. Zeitschr. 13 (1922); Weitzenböck, Sitzungsber. d. Wiener Akademie, 1920 和 1921。}

\begin{center}
（1922 年 10 月 26 日收到。）
\end{center}
\endgroup

\PaperStart{24}{1923}{消去理論與一般理想論}\NFolio{24}{229}
\setcounter{footnote}{0}

\relax
\begin{center}
Math. Ann. 90 (1923)，第 229--261 頁\\[0.9em]
{\Large\bfseries 消去理論與一般理想論}\\[1.0em]
作者\\[0.45em]
埃米·諾特（哥廷根）\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

以下所討論的是把消去理論------即我賦予 Hentzelt 的表述\footnote{Kurt Hentzelt, Zur Theorie der Polynomideale und Resultanten. 由 E. Noether 改寫。Math. Ann. 88 (1922), 第 53--79 頁；引用作 H.-N.。} 的那種算術形式，並且可以稱為多項式領域中的理想論的形式------納入一般理想論\footnote{E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 第 24--66 頁；引用作「理想論」。} 之中；同時，也要為涉及零點的部分重新奠基。兩個理論的基本概念，以及域論的基本概念\footnote{E. Steinitz, Algebraische Theorie der Körper, J. f. M. 137 (1910), 第 167--309 頁；引用作 Steinitz。}，都在 §\,1 中簡要彙集，因此這裡可以引用它們。

\protect\Example{81}這種納入和重新奠基圍繞四個問題展開：維數概念的算術表述；零點理論；範數與初等因子的分解定理同一般理想論中的分解定理之間的聯繫；用範數和初等因子型刻畫素理想與準素理想。

\emph{維數概念}的算術表述（§\,4）由素理想鏈給出；這就是「曲面上有曲線，曲線上有點」這一事實的算術等價物。這個算術表述將被證明同消去理論中的參數定義一致；它只需作輕微修改便可轉移到任意環領域上，並且同若干其他問題的轉移一起，在那裡給出對理想結構的精確理解；這一點我將在別處說明。

在 H.-N. \NFolio{24}{230}中，\emph{零點}問題照常是直接針對給定理想處理的，也就是回到逐次消去；這樣仍不能完全避免檢驗性的特徵。與此相對的是對於一個變量的多項式一貫採用的道路：把給定多項式表示為素函數冪（準素函數）的乘積，並且對每一個素函數分別構造零點域，使它同剩餘類域同構。素函數的次數給出該域的次數；而與素函數有相同零點的準素函數的次數，則給出模該準素函數的剩餘類環的次數。若對每一個素函數再轉到 Galois 域，便得到線性因子的分解；這樣，對原給定多項式來說，零點、分解為線性因子以及重數的問題都得到解決。這裡完全相應地（§\,3），把模素理想的剩餘類系通過形成商擴張為剩餘類域，並構造同它同構的零點域。這個零點域含有一個由添加不定元------例如 $x_{i+1},\ldots,x_n$--生成的子域；範數的次數給出相對於這個子域的次數；同時，通過轉到 Galois 域，得到初等因子型、因而也得到範數分解為線性因子。對於相應的準素理想，零點則相同；分解也一併給出，因為範數成為素理想的初等因子型的一個冪（§\,2）；範數的次數給出模該準素理想的剩餘類環相對於由不定元給出的子域的次數。

這樣，任意理想的零點問題就化歸為\emph{範數與初等因子的分解定理同一般理想論的分解定理之間的聯繫}（§\,5）。一個理想的零點由它各個相伴素理想的零點組成；與此相應，範數分解為最大的準素因子，而這些因子等於各個相伴素理想的初等因子型的冪；\footnote{這種消去理論同一般理想論之間的平行，在 Kronecker 的消去理論中並不成立；比較 H.-N., 注 4)。} 由此一般地完成了範數分解為線性因子。在 H.-N. 中，重數則通過基本理想及其分量來解釋：範數的一個最大準素因子的次數，被等同於------在添加 $x_{i+1},\ldots,x_n$ 之後--$(i-1)$ 級基本理想模 $i$ 級基本理想某一分量的線性無關剩餘類的個數。隨後證明，$(i-1)$ \NFolio{24}{231}級基本理想同由所有維數高於 $(n-i)$ 的素理想唯一確定的分解的孤立分量相同；而 $i$ 級基本理想的一個分量，同由對應於範數因子的那個素理想以及所有較高維數的素理想所確定的孤立分量相同。相應範數因子的次數------在添加 $x_{i+1},\ldots,x_n$ 之後------等於該分量的剩餘類中只由 $(i-1)$ 級基本理想的類構成的那個子環的次數。

\emph{素理想和真準素理想的刻畫}（§\,6）作為考察剩餘類域的直接結果而得到。若原來的係數領域是完美域，則素理想對應於作為範數和初等因子型的素函數，真準素理想對應於真準素函數，反之亦然。若係數領域是非完美域，則只能給出必要條件或充分條件；例子表明，一個素理想的範數可以成為真準素函數，而一個真準素理想的初等因子型可以成為素函數。更確切地說，這裡在特徵為 $p$ 時，素理想的範數是其初等因子型的 $p^g$ 次冪（$g\geqq0$）；而對於初等因子型為素函數的真準素理想，範數可以是任意次冪，這一點也有例子說明。最後還考察\emph{絕對素理想}（§\,7），即當係數領域擴張到代數閉域時仍保持為素理想的那些理想。對於係數屬於（有限）代數數域的絕對素理想，這一刻畫導致 A. Ostrowski 首先為絕對素函數陳述的定理的轉移：模數域的每個素理想時，素理想性質仍保持，至多有有限多個例外。

還要指出，最後一個問題同代數數域中理想論的類比。這樣的理想的初等因子型應看作可被該理想整除的最小有理整數（注 $^{10)}$），所以對於素理想總是成為素數；反過來，只要其範數為素數，理想便成為素理想；證明也完全平行。因此，上述例子說明，在非完美域上會出現高於一次的素理想和分歧理想的類似物；而在完美域上，只有一次素理想而沒有分歧理想。

\subsection*{§\,1. 消去理論、一般理想論與域論的基本概念}

1. \emph{領域。} 令 $\bar{\mathfrak{J}}$ \NFolio{24}{232}表示所有以抽象定義的域 $\mathsf{P}$ 中元素為係數、關於 $y_1,\ldots,y_n$ 的多項式的整環。令 $y$ 經受一個以不定元 $u_{\mu\nu}$ 為係數的變換：\footnote{考慮到 §\,3 及其後各處，這個變換比 H.-N. 中的稍一般；因此那裡的所有結果就更加保持成立。} \srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n} 其逆為 \srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,} 把 $u_{\mu\nu}$ 或 $t_{\mu\nu}$（二者可以彼此用有理式表示，故這兩種添加等價）添加到 $\mathsf{P}$ 上，從而得到係數領域 $\mathsf{P}(u)=\mathsf{P}(t)$；令 $\mathfrak{J}$ 表示關於 $x_1,\ldots,x_n$、以 $\mathsf{P}(u)$ 中元素為係數的全體多項式所成的整環。消去理論以 $\mathfrak{J}$ 和 $\bar{\mathfrak{J}}$ 這兩個領域為基礎；所考察的是 $\mathfrak{J}$ 中的理想 $\fraka,\frakb,\ldots$ 以及 $\bar{\mathfrak{J}}$ 中的理想 $\bar{\fraka},\bar{\frakb},\ldots$。任意環中的理想在這裡按通常方式定義：它除 $\alpha$ 和 $\beta$ 外也含有 $\alpha-\beta$，除 $\alpha$ 外也含有 $\lambda\alpha$，其中 $\lambda$ 是任意環元素；$\frako$ 總表示由所有元素組成的單位理想。

2. \emph{變換理想。} 若 $\mathfrak{J}$ 中的理想 $\frakm$ 是由 $\bar{\mathfrak{J}}$ 中的一個理想 $\barfrakm$ 在添加 $u_{\mu\nu}$ 或 $t_{\mu\nu}$ 時通過 (1) 得到的，則稱它為變換的。因此，當 $\bar f(y)$ 或 $\bar g(y)$ 遍歷 $\barfrakm$ 中的所有多項式時，$\frakm$ 由下列所有線性組合組成：\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\] 或者說，由下列所有線性組合組成：\[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\] 特別地，所有 $f_\lambda(x)=\bar f_\lambda(y)$ 都在其中；或者等價地，所有 $g_\lambda(x)=\bar g_\lambda(y)$ 都在其中。由於 $f(x)$ 或 $g(x)$ 只確定到 $\mathsf{P}(u)=\mathsf{P}(t)$ 中的量，不失一般性，可將 $U_\lambda,T_\lambda$ 分別取為 $u$ 和 $t$ 的冪乘積。把 $U,T$ 換成任意其他冪乘積時，$f(x),g(x)$ 仍變為 $\frakm$ 中的多項式，特別是在置換 (1) 的列或相應地置換 (1') 的行時也是如此；因此，$\frakm$ 每含有一個多項式，也就含有由該多項式經置換 $x$ 得到的所有多項式，只要在依賴於 $u$ 或 $t$ \NFolio{24}{233}的係數中作相應的置換。以下出現的所有理想，除非明確說明相反，都應視為變換理想。非變換理想通過把 (1) 同 $x_i=v_{i1}z_1+\cdots+v_{in}z_n$ 複合，變成以 $\mathsf{P}(u,v)$ 為係數的 $z$ 的多項式領域中的變換理想；而對於變換理想，這個複合只相當於把 $u_{\mu\nu}$ 替換為 $u,v$ 的雙線性組合。

3. \emph{記號。} 以下始終把 $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ 理解為 $\mathfrak{J}$ 中不含 $x_1,\ldots,x_{i-1}$ 的多項式。

4. \emph{基本理想。} 對每個理想 $\frakm$ 指派 $n$ 個基本理想 $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$，規定如下：$(i-1)$ 級基本理想 $\frakg_{i-1}$ 含有且只含有那些多項式 $G(x)$，對它們存在一個多項式 $b^{(i)}\ne 0$--一般隨 $G(x)$ 而變------使得 $b^{(i)}G(x)\equiv0(\frakm)$。由理想基的存在還推出，至少存在一個對所有 $G(x)$ 固定的 $B^{(i)}$，使 {\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 \tag{2}
\end{equation}} 變換理想的基本理想本身也成為變換理想（H.-N., 定理 VI）。$i$ 級基本理想 $\frakg_i$ 也可定義為這樣的理想：在把 $x_{i+1},\ldots,x_n$ 添加到 $\mathsf{P}(u)$ 上時，$\frakm$ 變入其中；這裡可限制於在 $x_{i+1},\ldots,x_n$ 中為整的多項式，這時並不失一般性。$\frakg_0$ 總等於單位理想 $\frako$。

5. \emph{理想的模表示、初等因子和個別範數。} 如果把每個多項式 $f(x)$ 看作以 $x_1,\ldots,x_{i-1}$ 的冪乘積 $\xi$ 為變元、以多項式 $a^{(i)}$ 為係數的線性型，那麼理想 $\frakm$ 就轉化為關於 $a^{(i)}$ 的領域的、由線性型構成的模 $\frakM_{i-1}$；也就是說，$\frakM_{i-1}$ 若含有兩個線性型，便也含有它們的差；若含有線性型 $l(\xi)$，便也含有 $a^{(i)}l(\xi)$，其中 $a^{(i)}$ 任意。這樣的模 $\frakM$ 的基本模，是使 $b^{(i)}g(\xi)\equiv0(\frakM)$、$b^{(i)}\ne0$ 成立的線性型 $g(\xi)$ 的全體；因此，基本理想 $\frakg_{i-1}$ 在模表示下轉化為 $\frakM_{i-1}$ 的基本模 $\frakG_{i-1}$。$\frakM_{i-1}$ 與 $\frakG_{i-1}$ 依賴於無窮多個不定元 $\xi$，但每一個單獨線性型中只出現有限多個這樣的不定元。$\frakM_{i-1}$ 具有如下特徵性質：把 $x_{i+1},\ldots,x_n$ 添加到 $\mathsf{P}(u)$ 後，它只有\emph{有限多個不同於單位的初等因子}；也就是說，在這種添加下，$\frakG_{i-1}$ 與 $\frakM_{i-1}$ 有如下基表示------其中 $\zeta$ 表示新的不定元，它們同 $\xi$ 通過在 $x_i$ 中為整的可逆線性變換相聯繫，並且在 $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}的每個式子中都只出現有限多個這樣的不定元-- {\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}} 其中每個 $E_\mu^{(i)}$ 整除前一個（H.-N. (24) 與 (28)）。

\emph{最高初等因子} $E^{(i)}$ 也定義為 (2) 中出現的所有 $B^{(i)}$ 的最大公因子------在多項式意義下；它可假定在 $x_{i+1},\ldots,x_n$ 中為整且本原，於是它關於 $x_i$ 正則，即若它關於 $x$ 的次數為 $\lambda$，則 $E^{(i)}$ 含有非零係數的項 $x_i^\lambda$。

(3) 中出現的所有初等因子的乘積 $R^{(i)}$ 稱為 $\frakG_{i-1}$ 相對於 $\frakM_{i-1}$ 的範數，也稱為理想 $\frakm$ 的\emph{個別範數}；用符號表示，並考慮到當把 $x_{i+1},\ldots,x_n$ 添加時 $\frakm$ 變入 $\frakg_i$，有 \begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*} 如 (3) 所示，在添加 $x_{i+1},\ldots,x_n$ 後，$R^{(i)}$ 等於從 $\frakG_{i-1}$ 到 $\frakM_{i-1}$ 的過渡代換的行列式，而 $R^{(i)}$ 的次數給出 $\frakG_{i-1}$ 模 $\frakM_{i-1}$、因而 $\frakg_{i-1}$ 模 $\frakg_i$ 中相對於 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 線性無關的剩餘類個數；$R^{(i)}$ 可假定在 $x_{i+1},\ldots,x_n$ 中為整且本原，於是關於 $x_i$ 正則。$R^{(i)}$ 可算作某個總是存在的秩為 $\varrho$ 的模 $\frakM^*_{i-1}$ 的所有 $\varrho$ 階行列式的最大公因子------在多項式意義下；該模具有性質：剩餘類系 $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ 同 $\frakG_{i-1}\mid\frakM_{i-1}$ 同構，其中 $\frakG^*_{i-1}$ 理解為 $\frakM^*_{i-1}$ 的基本模（H.-N., 定理 VII 和 §\,5）。

6. \emph{理想的初等因子型與範數（結式型）。} 所有最高初等因子的乘積 $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ 稱為 $\frakm$ 的\emph{初等因子型}，所有個別範數的乘積 $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ 稱為它的\emph{範數}（結式型）\footnote{在 H.-N. 中只使用結式型這一名稱；範數這一名稱對應於算術性質。}。初等因子型和範數都可被理想整除；範數可被初等因子型整除，而後者的某個冪可被範數整除。更一般地還有：{\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm)\quad\text{從而}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{（H.-N. 定理 VIII），} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}} 並且還成立：若 $\frakm$ 被 $\frakn$ 整除，且範數 $R_\frakm$ 與 $R_\frakn$ 相同，則\emph{理想 $\frakm$ 與 $\frakn$ 也相同}（H.-N., 定理 IX）。考慮到，對於 $\frakm$ 的一個因子，由 $R^{(1)},R^{(2)},\ldots$ 的相同推出基本理想 $\frakg_1,\frakg_2,\ldots$ 相同，並且總有 \NFolio{24}{235}$\frakg_0=\frako$，完全相應地得到：若 $\frakn$ 是 $\frakm$ 的\emph{真因子}，則 $\frakn$ 的第一個與 $\frakm$ 的相應個別範數不同的個別範數成為\emph{真因子}\footnote{另一方面，$R_\frakn$ 後面的因子可以成為 $R_\frakm$ 相應因子的倍數；例如當 $\frakm$ 是素理想而 $\frakn$ 不是單位理想時總是如此。}。\emph{若 $\frakm$ 含有一個多項式 $G^{(i)}\ne0$}，則按定義 $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ 都等於\emph{單位理想}；於是由第 5 點所述個別範數的性質，即決定線性無關剩餘類的個數，可知 $R^{(1)},\ldots,R^{(i-1)}$ 都等於\emph{單位}；因而 $E^{(1)},\ldots,E^{(i-1)}$ 也都等於\emph{單位}。

7. \emph{個別範數和初等因子的分解；基本理想的分量。} 素函數是指相對於 $\mathsf{P}(u)$ 不可約的多項式；準素函數是素函數的冪。真準素函數是同時不是素函數的準素函數，也就是涉及高於一次的冪。把一個多項式分解為最大準素因子，是指每個因子都是準素函數，而任意兩個因子的乘積不再是準素的分解。\footnote{素函數和準素函數的定義也可完全類比 11 來表述，只需把「理想」替換為「多項式」。最大準素因子是 12 中分解的最大準素分量的類似物。} 與個別範數 $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ 分解為最大準素因子 $Q_\lambda^{(i)}$ 相對應，可以將 $\frakg_i$ 表示為最小公倍數 $
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha]
$ 使得 $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$；此時 $\frakr_\lambda$ 以 $\frakg_{i-1}$ 為其 $(i-1)$ 級基本理想，並與其 $i$ 級基本理想相同；這些 $\frakr_\lambda$ 稱為\emph{基本理想的分量}。$\frakr_\lambda$ 的最高初等因子等於 $Q_\lambda^{(i)}$ 與 $E^{(i)}$ 在多項式意義下的最大公因子，因而等於 $E^{(i)}$ 的一個最大準素因子。這些 $\frakr_\lambda$ 由其關於基本理想的上述行為以及「個別範數或最高初等因子應分別為 $R^{(i)}$ 或 $E^{(i)}$ 的一個最大準素因子」這一要求唯一確定（H.-N., 定理 X）。

8. \emph{維數概念。} 若 $R^{(i)}$ 是第一個不同於單位的個別範數------或按 6 等價地，若 $\frakg_i$ 是第一個不同於單位理想的基本理想------則給理想 $\frakm$ 指派最高維數 $n-i$；給單位理想 $\frako$ 指派維數 $-1$。若只有\emph{一個}不同於單位的個別範數 $R^{(i)}$，也就是說 \NFolio{24}{236}$\frakg_i=\frakg_{i+1}=\cdots=\frakm$，則最高維數也稱為 $\frakm$ 的維數。若 $\frakm$ 含有一個多項式 $G^{(i)}\ne0$，則由 6 末尾的說明可知，它的最高維數至多為 $n-i$。若 $\frakm$ 的最高維數為 $n-i$，且 $\frakn$ 是一個因子，$\frakm$，則 $\frakn$ 的最高維數因而也至多為 $n-i$。

9. \emph{範數（結式型）與零點。} 理想 $\frakm$ 的零點，是指所有屬於 $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ 的適當代數擴張域的 $x_1,\ldots,x_i$ 的值系（$i=1,2,\ldots,n$），使得------在把 $x_{i+1},\ldots,x_n$ 添加到係數領域後--$\frakm$ 中所有多項式都消失。在這種添加下，範數（結式型）的每個因子 $R^{(i)}$ 所對應的 $\frakm$ 的零點個數等於 $R^{(i)}$ 的次數；而 $R^{(i)}$ 用 $u_{\mu\nu}$ 與另外的不定元 $v$ 的雙線性組合 $w_{\mu\nu}$ 表示時，可作如下顯式分解：\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\}^{\lambda_\nu}, \notag
\end{equation} 其中 $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ 表示一組彼此配屬的零點（H.-N. 定理 XIII；§\,3 將給出一個新的論證）。因此，在最高維數為 $n-i$ 的理想的零點中，存在依賴於 $(n-i)$ 個參數的零點，但不存在依賴更多參數的零點；這證明了第 8 點給出的維數概念同通常表述一致。

10. \emph{一般理想論的環領域。} 作為基礎的領域是一個交換環，其中\emph{有限鏈定理}成立：每一條理想鏈 $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$，其中每個 $\fraka_\lambda$ 是前一個理想的真因子------因子按理想意義理解------都在有限步後終止。這個要求等價於另一要求，即每個理想都有理想基（理想論, 定理 I），因此特別在多項式領域中成立。在以下 11、12、13 中，都假定這個一般環領域。

11. \emph{素理想與準素理想。} 若由一個乘積可被 $\frakp$ 整除推出至少一個因子可被它整除，則理想 $\frakp$ 稱為素理想；若由一個乘積可被 $\frakq$ 整除推出一個因子或每個因子的某個冪可被它整除，則 $\frakq$ 稱為準素理想------或準素。用符號表示：\[
 \hbox{由}\quad \fraka\not\equiv0(\frakp),\quad \frakb\not\equiv0(\frakp)\quad\hbox{推出}\quad \fraka\frakb\not\equiv0(\frakp);
\] \[
 \hbox{由}\quad \fraka\not\equiv0(\frakq),\quad \frakb^\varkappa\not\equiv0(\frakq)\ \hbox{（對每個冪 }\varkappa\hbox{）}\quad\hbox{推出}\quad \fraka\frakb\not\equiv0(\frakq).
\] 對每個準素理想 $\frakq$，都有且僅有一個相伴素理想 $\frakp$，它是 $\frakq$ 的一個因子，且它的某個冪能被 $\frakq$ 整除，$\frakq\equiv0(\frakp)$；$\frakp^\rho\equiv0(\frakq)$；這裡 $\frakp$ 由其某個冪能被 $\frakq$ 整除的全體環元素組成。由定義可見，每個素理想同時也是準素理想；真準素理想指那些同時不是素理想的準素理想，因此 $\rho>1$。

12. \emph{分解定理。} \NFolio{24}{237}把理想表示為最小公倍數 $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$；若沒有任何 $\frakq$ 整除其餘理想的最小公倍數------它的補--，則稱該表示最短；若每個 $\frakq$ 都準素，但任意兩個 $\frakq$ 的最小公倍數不準素，則稱它是由最大準素分量給出的表示。每個理想都允許一個由\emph{有限多個最大準素分量}給出的最短表示；在兩個不同的這種表示中，\emph{分量的個數}和\emph{相伴素理想}\emph{都相同}，且這些素理想兩兩\emph{不同}。這樣唯一確定的素理想稱為該理想的素理想，或相伴素理想（理想論, 定理 IX）。

13. \emph{分解的孤立分量。} 稱理想 $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ 為 $\fraka$ 的分解的孤立分量，條件是 $\frakq_{i_\lambda}$ 在 $\fraka$ 的至少一個由最大準素分量給出的最短表示中出現，並且它們的相伴素理想無一整除 $\fraka$ 的其餘素理想中的任何一個。分解的\emph{孤立分量}\emph{由其素理想唯一確定}；特別地，孤立的最大準素分量唯一確定（理想論, 定理 XIII）。

14. \emph{特徵、完美域與非完美域、第一類擴張。} 若域 $\Omega$ 中由單位導出的素域是有理數域類型，則稱 $\Omega$ 具有特徵零；若這個素域是模素數 $p$ 的剩餘類系類型，則稱其具有特徵 $p$。若係數取自 $\Omega$ 的每個素函數都在適當擴張域中分解為互異線性因子，則稱域 $\Omega$ 為完美域；否則稱為非完美域。每個特徵零域都是完美的；特徵 $p$ 的域完美當且僅當它與每個元素同含其 $p$ 次根。非完美域中的素函數是關於 $x^{p^f}$ 的 $r$ 次整函數，並在適當擴張域中分解為 $r$ 個互異線性因子的 $p^f$ 次冪；$f$ 稱為指數。若素函數在適當擴張域中分解為互異線性因子，即指數 \NFolio{24}{238}$f$ 為零，則稱其為第一類；若擴張中的每個元素都是第一類元素，即某個第一類素函數的零點，則稱該擴張為第一類擴張。由添加一個第一類元素得到的每個擴張都是第一類；在完美域上只有第一類擴張（Steinitz, §§\,11, 13）。

15. \emph{有限擴張的約化次數與指數。} 若 $\mathfrak{L}$ 是非完美域 $\Omega$ 的有限擴張，則 $\mathfrak{L}$ 含有一個次數為 $r$ 的子域 $\mathfrak{L}_0$，它相對於 $\Omega$ 為第一類，並且由 $\mathfrak{L}$ 中所有且僅有的第一類元素組成。$\mathfrak{L}$ 中每個元素的 $p^f$ 次冪都屬於 $\mathfrak{L}_0$，並且 $\mathfrak{L}$ 中存在恰好次數為 $rp^f$ 的元素。$r$ 稱為約化次數，$f$ 稱為該有限擴張的指數（Steinitz, §\,14, 1 和 §\,14, 5）。

\subsection*{§\,2. 素理想與準素理想的初等因子型和範數；素理想的因子}

從現在起，我們始終考察 §\,1, 1 中定義的多項式領域。首先要證明，對於素理想和準素理想，也可以限制於變換理想，即

\emph{引理 I.} \emph{$\bar{\mathfrak{J}}$ 中素理想 $\bar{\frakp}$ 的變換理想 $\frakp$ 成為素理想；$\bar{\mathfrak{J}}$ 中準素理想 $\bar{\frakq}$ 的變換理想 $\frakq$ 成為準素理想。換言之，在把 $u_{\mu\nu}$ 添加到 $\mathsf{P}$ 時，素理想或準素理想這一性質得以保持。}

事實上，設 $\fraka\not\equiv0(\frakp)$，$\frakb\not\equiv0(\frakp)$，其中 $\fraka$ 和 $\frakb$ 不必是變換理想；例如，設 $a(x)\not\equiv0(\frakp)$，$b(x)\not\equiv0(\frakp)$，其中 $a(x)$ 和 $b(x)$ 分別是 $\fraka$ 和 $\frakb$ 中的多項式。按 (1') 逆轉 (1)（不失一般性，將 $T$ 理解為 $t_{\mu\nu}$ 的冪乘積），可得 \[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\] 且必定至少有一個 $\bar a_j(y)$ 和一個 $\bar b_j(y)$ 不被 $\bar{\frakp}$ 整除。例如，設 $\bar a_r(y)\not\equiv0(\bar{\frakp})$、$\bar b_s(y)\not\equiv0(\bar{\frakp})$ 分別為 $T$ 的某一詞典序下的最高項；那麼也有 $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$，從而 $a(x)b(x)\not\equiv0(\frakp)$，因而 $\fraka\frakb\not\equiv0(\frakp)$，這就證明了 $\frakp$ 是素理想。這個證明顯然依賴於這樣一個事實：模素理想的剩餘類系形成無零因子的環，而添加不定元保持這一性質。

相應地，設 $\fraka\not\equiv0(\frakq)$ 且對每個冪 $\varkappa$ 都有 $\frakb^\varkappa\not\equiv0(\frakq)$；則由理想基的存在可知，必存在 \NFolio{24}{239}$\fraka$ 中的 $a(x)$ 和 $\frakb$ 中的 $b(x)$，使 $a(x)\not\equiv0(\frakq)$ 且對每個冪 $\varkappa$ 都有 $b(x)^\varkappa\not\equiv0(\frakq)$；否則，$\frakb$ 的某個冪將被 $\frakq$ 整除。

令 $a(x)b(x)=c(x)$，並以 $\fraka^*,\frakb^*,\frakc^*$ 分別表示由 $a(x),b(x),c(x)$ 的係數 $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ 導出的理想。則對每個冪 $\varkappa$ 都有 $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$，否則 $b(x)^\varkappa$ 將被 $\frakq$ 整除；由於 $\fraka^*\not\equiv0(\bar{\frakq})$，還必有對每個冪 $\lambda$ 都有 $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$。但根據 Dedekind--Mertens 定理\footnote{比較 H.-N.，第 63 頁及注 13）。}，存在一個指數 $h$，使得 $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$；因而必有 $\frakc^*\not\equiv0(\bar{\frakq})$。這給出 $c(x)\not\equiv0(\frakq)$，從而 $\fraka\frakb\not\equiv0(\frakq)$，證明 $\frakq$ 是準素的。

在把理想表示為最小公倍數時，也可以限制於變換理想，即

\emph{引理 II.} \emph{從 $\bar{\mathfrak{J}}$ 中的表示 $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ 可得 $\mathfrak{J}$ 中的表示 $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$，其中 $\frakc_\lambda$ 表示 $\bar{\frakc}_\lambda$ 的變換理想。因此，特別地，在每個由最大準素分量（§\,1，12.）給出的最短表示中，都可假定這些分量是變換理想。}

事實上，$\frakm$ 可被 $[\frakc_1,\ldots,\frakc_\alpha]$ 整除，因為 $\frakm$ 中的每個多項式 $f(x)$（必要時先乘以 $u_{\mu\nu}$ 的適當冪）都具有 $\sum U_i\bar f_i(y)$ 的形式，其中每個 $\bar f_i(y)$ 都是 $\barfrakm$ 中的多項式，按假設可被所有 $\bar{\frakc}_\lambda$ 整除。反過來，若 $f(x)$ 可被每個 $\frakc_\lambda$ 整除，則它具有上述形式，因而可被 $\frakm$ 整除。因此，若從 $\bar{\mathfrak{J}}$ 中由最大準素分量給出的一個分解出發，就得到 $\mathfrak{J}$ 中的分解 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$；這裡的 $\frakq$ 作為準素理想的變換理想，按引理 I 都是準素的；這些分量又是最大準素分量，因為 $\bar{\mathfrak{J}}$ 中不同的相伴素理想 $\bar{\frakp}$ 對應於 $\mathfrak{J}$ 中不同的 $\frakp$。

現在需要用初等因子型和範數對素理想與準素理想作第一個刻畫，尚不完全分離素情形和準素情形。完全類比於代數數域中的理想論，\footnote{代數數域中理想的最高初等因子應理解為可被該理想整除的最小有理整數；因而特別地，對於素理想，它是被該素理想整除的素數，對於準素理想（素理想的冪），它是被該準素理想整除的素數冪。事實上，每個理想 $\fraka^*$ 同時也是關於域基元素 $\omega_1,\ldots,\omega_n$ 的線性型模 $\mathfrak{A}^*$，其中 $(\omega_1,\ldots,\omega_n)$ 是 $\mathfrak{A}^*$ 的基本模；因此，可被 $\fraka^*$ 整除的最小有理整數成為該模 $\mathfrak{A}^*$ 的最高初等因子，而 $\fraka^*$ 的範數成為 $\mathfrak{A}^*$ 的所有初等因子的乘積。} 有

\NFolio{24}{240}\emph{定理 I.} \emph{素理想的初等因子型等於一個素函數，其範數等於該素函數的一個冪。對於準素理想，初等因子型與範數成為準素函數，即同一個素函數的冪；這個素函數本身是相伴素理想的初等因子型。對於素理想和準素理想，最高維數同單純的維數一致；這個維數對準素理想和相伴素理想是相同的。}

定理 I 對單位理想顯然成立，其初等因子型和範數都等於單位。現在令素理想 $\frakp$ 的最高維數為 $(n-i)$；由 §\,1, 6 的 (4) 得到 \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp);\quad\hbox{但}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\] 否則由 §\,1, 8 可知 $\frakp$ 的最高維數至多為 $n-i-1$。因此 $\frakg_i\equiv0(\frakp)$，所以 $\frakp$ 同它的 $i$ 級基本理想相同，因而也同 $\frakg_{i+1},\frakg_{i+2},\ldots$ 相同。於是 $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$、$R^{(i+2)},\ldots$ 都等於單位，而 $E^{(i+1)},E^{(i+2)},\ldots$ 作為 $R^{(i+1)},R^{(i+2)},\ldots$ 的因子，也都等於單位；所以初等因子型等於 $E^{(i)}$，而它必須等於一個素函數 $P^{(i)}$。這是因為，按照 §\,1, 5，並考慮到 $\frakg_{i-1}$ 等於單位理想，$E^{(i)}$ 被定義為所有被 $\frakp$ 整除的 $B^{(i)}$ 的最大公因子（在多項式意義下）；因此，若 $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$，則 $E^{(i)}$ 必須整除它的因子 $C_1^{(i)}$ 或 $C_2^{(i)}$ 之一。又因為 $E^{(i)}$ 的某個冪被 $R^{(i)}$ 整除，$R^{(i)}$ 成為這個素函數 $P^{(i)}$ 的一個冪------可能就是一次冪；同時 $R^{(i)}$ 成為 $\frakp$ 的範數。由於只出現一個不同於單位的個別範數 $R^{(i)}$，$\frakp$ 的最高維數最終同單純的維數一致。

相應地，令準素理想 $\frakq$ 的最高維數為 $n-i$；則如上有 \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq);\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\] 對每個冪 $\varkappa$ 成立；於是同樣得到 $\frakq=\frakg_i$，其初等因子型為 $E^{(i)}$，其範數為 $R^{(i)}$，且最高維數為單純的維數。這個維數同相伴素理想的維數一致；因為由 $\frakp^\rho\equiv0(\frakq)$、$\frakq\equiv0(\frakp)$ 可知，$\frakp$ \NFolio{24}{241}的維數 $(n-i)$ 至多等於 $\frakq$ 的維數，而 $\frakq$ 的維數至多等於 $\frakp^\rho$ 的維數；由 $(P^{(i)})^\rho\equiv0(\frakp^\rho)$，其中 $P^{(i)}$ 表示 $\frakp$ 的初等因子型，可知後者最高維數至多為 $n-i$，於是 $n-i$ 就是 $\frakp$ 與 $\frakq$ 的維數。又由 $(P^{(i)})^\rho\equiv0(\frakq)$ 推出 $E^{(i)}$--作為 $\frakq$ 中所有 $B^{(i)}$ 的最大公因子------成為 $P^{(i)}$ 的一個冪，這個冪也可能是一次冪，從而 $R^{(i)}$ 也是如此。由此證明定理 I 的全部部分。

用維數概念刻畫素理想由下述定理給出：

\emph{定理 II.} \emph{素理想沒有同一最高維數的真因子；反過來，每個這樣的理想都是素理想。}

證明依賴於

\emph{引理 III.} \emph{如果由係數取自域 $\Omega$ 的多項式組成的素理想 $\frakp$ 只有有限多個相對於 $\Omega$ 線性無關的剩餘類，則 $\frakp$ 沒有不同於單位理想的真因子；換言之，模 $\frakp$ 的剩餘類系形成一個域。}

假設說明存在有限數 $k$，使任意 $(k+1)$ 個剩餘類之間都有以 $\Omega$ 中元素------更確切地說，以由 $\Omega$ 中元素表示的剩餘類域 $(\Omega)$ 中元素------為係數的線性關係；但至少存在一個由 $k$ 個相對於 $(\Omega)$ 線性無關的剩餘類組成的系。立即推出，所有剩餘類都能由任一選定的 $k$ 個線性無關剩餘類線性表示。現在令 $\fraka$ 為 $\frakp$ 的真因子，並令 $a(z)\not\equiv0(\frakp)$ 是 $\fraka$ 中的多項式；由 $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ 得 $
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp)
$ 這意味著，與 $f_1,\ldots,f_k$ 的剩餘類一樣，$af_1,\ldots,af_k$ 的剩餘類也構成一個 $k$ 個線性無關元素的系，通過它們特別可以線性表示單位類。因此 $\fraka$ 是單位理想；換言之，剩餘類系形成域，因為對 $a(z)\not\equiv0(\frakp)$ 總存在 $f(z)$ 使 $1\equiv a(z)f(z)(\frakp)$。

為證明定理 II 的第一部分，只需再注意：每個維數為 $(n-i)$ 的素理想------更一般地，每個最高維數為 $(n-i)$ 的理想------相對於 $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ 只有有限多個線性無關剩餘類，即由 §\,1, 5 可知，其數目為 $R^{(i)}$ 的次數，因為這裡 $\frakg_{i-1}$ 成為單位理想。因此，$\frakp$ 的每個真因子 $\fraka$，在把 $x_{i+1},\ldots,x_n$ 添加到 $\mathsf{P}(u)$ 時成為單位理想；換言之，$\fraka$ 的 $i$ 級基本理想成為單位理想，這意味著 $\fraka$ 的最高維數至多為 $n-i-1$。為了使斷言也適用於作為因子的非變換理想 \NFolio{24}{242}$\fraka$，只需按 §\,1, 2 轉到一個新的變換了的領域。

反過來，設 $\frakp$ 沒有同一最高維數 $n-i$ 的真因子，並令 $\fraka\not\equiv0(\frakp)$ 且 $\frakb\not\equiv0(\frakp)$，其中 $\fraka$ 與 $\frakb$ 仍假定為變換理想。由假設，$(\fraka,\frakp)$ 與 $(\frakb,\frakp)$ 作為最大公因子------按理想意義------成為 $\frakp$ 的真因子，因此有 \[
 G^{(i+1)}\equiv0(\fraka,\frakp);\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp);\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\] 這給出 \[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp);\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\] 因而必有 $\fraka\frakb\not\equiv0(\frakp)$，否則 $\frakp$ 的最高維數會小於 $n-i$。由於 $\fraka,\frakb$ 是變換理想，$\bar{\frakp}$，以及由引理 I 得到的 $\frakp$，都是素理想。定理 II 得證。

\subsection*{§\,3. 素理想與準素理想的零點}

首先對於素理想，通往零點理論的直接奠基（§\,1, 9）的過渡由下述引理構成；它推廣引理 III，並適用於任意環中的素理想。

\emph{引理 IV.} \emph{模每個不同於單位理想的素理想的剩餘類系，都可以通過形成商擴張為一個域，即該素理想的剩餘類域。}

模任意理想的剩餘類系形成一個環，因為和、差和積仍屬於該系，並且結合律、交換律和分配律在轉到剩餘類時保持。若該理想特別是素理想，則這個環沒有零因子；因為素理想的定義（§\,1, 11）說明，非零剩餘類的乘積也不為零。若該素理想不同於單位理想，則這個環至少含有一個非零元素，因此可以通過形成商------添加元素對------擴張為一個域；\footnote{Steinitz, §\,3。假設原整環中有\emph{一個}非零元素就已足夠，因為這時單位的存在由形成商保證，從而原領域成為該域的子領域；Steinitz 假設整環中單位存在。} 這樣剩餘類域被定義。

首先固定以下一直保留的記號。

\emph{記號。} 一般用把任一代表元置於括號中的方式表示剩餘類，$(x)\ldots$，$(a(x))\ldots$；同樣，剩餘類的域也用括號表示。特別地，$(\mathsf{P})$、$(\mathsf{P}(u))$、$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ \NFolio{24}{243}表示所有且僅有由 $\mathsf{P}$、$\mathsf{P}(u)$、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 中元素表示的剩餘類所組成的剩餘類域。

還要預先說明如下內容：稱域 $\mathfrak{K}$ 相對於基域 $\Omega$ 具有\emph{代數秩（超越次數）} $k$，如果 $\mathfrak{K}$ 至少含有一個由 $k$ 個相對於 $\Omega$ 代數無關的量------超越量------組成的系，而 $\mathfrak{K}$ 中任意 $k+1$ 個量都相對於 $\Omega$ 代數相關。若 $\mathfrak{K}$ 可表示為某個子域 $\Omega(z_1,\ldots,z_s)$ 的代數擴張域，其中 $z$ 相對於 $\Omega$ 代數無關------超越--，則必有 $s$ 等於 $k$；\footnote{關於這一熟知事實在任意特徵下成立的證明，比較 Steinitz, §\,22, 9。--添加 $u$ 時，代數秩不能增加，因為這裡只涉及用取自 $\Omega(u)$ 的係數對原元素所作的有理組合；也不能降低，因為 $\mathfrak{K}$ 中元素之間的任何關係，只要係數取自 $\Omega(u)$，就分解為有限多個係數取自 $\Omega$ 的關係。} 同樣，當 $u$ 表示不含於 $\mathfrak{K}$ 的不定元時，$\mathfrak{K}(u)$ 相對於 $\Omega(u)$ 的代數秩也等於 $k$。

零點域的構造現在完全類比於一元素函數的通常道路，\footnote{Steinitz, §\,6。} 即

\emph{定理 III.} \emph{對維數為 $n-i$ 的素理想 $\frakp$ 的剩餘類域 $(\mathfrak{K})$，可以同構地指派一個 $\frakp$ 的零點域 $\mathfrak{K}$；它的代數秩為 $n-i$--依賴於 $n-i$ 個參數------並且特別可看作 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的有限擴張域。$(\mathfrak{K})$ 與 $\mathfrak{K}$ 之間的同構包含 $(\mathsf{P})$ 與 $\mathsf{P}$、$(\mathsf{P}(u))$ 與 $\mathsf{P}(u)$ 之間的同構，並且當 $x_{i+1},\ldots,x_n$ 被取作參數時，也包含 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 與 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 之間的同構。反過來，每個代數秩為 $n-i$ 的零點域------依賴於 $n-i$ 個參數------都同剩餘類域 $(\mathfrak{K})$ 同構。}

定理 III 作為\emph{推論}給出熟知定理：\emph{若理想 $\fraka$ 在素理想 $\frakp$ 的所有零點中消失，則 $\fraka$ 被 $\frakp$ 整除。}

為證明這一點，首先注意剩餘類域 $(\mathfrak{K})$ 相對於 $(\mathsf{P}(u))$ 的代數秩為 \NFolio{24}{244}$n-i$。事實上，類 $(x_{i+1}),\ldots,(x_n)$ 相對於 $(\mathsf{P}(u))$ 代數無關，因為維數為 $n-i$ 的 $\frakp$ 中沒有不含 $x_1,\ldots,x_i$ 的多項式；而任一其他類都依賴於這些類。因為由初等因子型 $P^{(i)}$ 屬於 $\frakp$ 可知，按 §\,1, 2，對 $\lambda=1,2,\ldots,i$ 也有分別依賴於 $x_\lambda,x_{i+1},\ldots,x_n$ 的多項式屬於它。因此 $(\mathfrak{K})$ 成為 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的有限擴張域；由 §\,1, 5--並注意到 $\frakg_{i-1}$ 等於單位理想而 $\frakg_i$ 由定理 I 等於 $\frakp$--知它在該子域上的次數等於範數的次數。

為了轉到同構的零點域，還要注意：$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 與 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 通過把 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的每個元素指派給由該元素表示的剩餘類而同構地相關。首先，在這個指派下，由 $x_{i+1},\ldots,x_n$ 的多項式組成的整環同由 $(x_{i+1}),\ldots,(x_n)$ 的多項式組成的整環分別同構；因為 $\frakp$ 中沒有不含 $x_1,\ldots,x_i$ 的多項式，所以來自 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的不同多項式對應於不同類；而從同構整環通過形成商得到同構域。$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 與 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 之間的同構關係包含 $\mathsf{P}$ 與 $(\mathsf{P})$、$\mathsf{P}(u)$ 與 $(\mathsf{P}(u))$ 之間的同構。為把此同構擴展為 $(\mathfrak{K})$ 與零點域 $\mathfrak{K}$ 之間的同構，把某些新元素 $\bar{x}_1,\ldots,\bar{x}_i$ 同構地指派給類 $(x_1),\ldots,(x_i)$；也就是說，每個多項式 $(a(x))$ 對應於多項式 $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$，並且和與積對應於和與積。通過形成商------其中可限制於來自子域 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 或 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的分母------剩餘類域 $(\mathfrak{K})$ 於是對應於一個域 $\mathfrak{K}$，它是 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的有限擴張，次數為範數的次數；它可稱為零點域。這個指派說明，只要 $f(x)\equiv0(\frakp)$，就有 $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ 消失。在整個論證中，$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 也可以替換為 $(\mathfrak{K})$ 中由添加 $n-i$ 個代數無關量所得的任意其他子域。

反過來，很容易證明每個代數秩為 $n-i$ 的零點域 $\mathfrak{K}$ 都同剩餘類域同構。由於 $\mathfrak{K}$ 可由量 $\bar{x}_1,\ldots,\bar{x}_n$ 以 $\mathsf{P}(u)$ 中係數有理導出，因此這些量中必須有 $n-i$ 個相對於 $\mathsf{P}(u)$ 代數無關、因而超越的元素。特別地，這必須對 $\bar{x}_{i+1},\ldots,\bar{x}_n$ 成立；因為由 $P^{(i)}\equiv0(\frakp)$，如上可知 $\mathfrak{K}$ 是 $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ 的代數擴張域。由於按假設，對 $\frakp$ 中每個多項式 $f(x)$ 都有 $f(\bar{x})$ 消失，$(\mathfrak{K})$ 中所含的 $(x)$ 多項式領域的每個類，對應於且只對應於 $\mathfrak{K}$ \NFolio{24}{245}中一個關於 $\bar{x}$ 的多項式元素；和與積對應於和與積。但不同的類對應於 $\mathfrak{K}$ 中不同的元素；否則一個非零類，並且經適當乘法後一個由 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 中多項式表示的類，會對應於 $\mathfrak{K}$ 中的零元素，因而同假設相反，量 $\bar{x}_{i+1},\ldots,\bar{x}_n$ 將滿足一個代數相關關係。這個指派窮盡 $\mathfrak{K}$ 中所有關於 $\bar{x}$ 的多項式；通過形成商------仍可限制於來自 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 或 $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ 的分母------從這些同構整環得到同構域。

現在令理想 $\fraka$ 在 $\frakp$ 的所有零點中消失，特別也在所有依賴於 $n-i$ 個參數的零點中消失。若 $a(x)$ 是 $\fraka$ 中任一多項式，則 $a(\bar{x})$ 消失；由於 $\mathfrak{K}$ 與 $(\mathfrak{K})$ 同構，類 $(a(x))$ 就是零類，因而 $a(x)$，於是 $\fraka$，被 $\frakp$ 整除。這證明了定理 III 及其推論。

為了從定理 III 過渡到 §\,1, 9 中給出的分解，首先針對素理想，併為了能對指數作更精確的陳述，需要進一步研究初等因子型，即

\emph{引理 V.} \emph{若在特徵 $p$ 中，某個素理想或準素理想------更一般地，某個最高維數與單純的維數一致的理想 $\fraka$--的初等因子型 $E^{(i)}$ 關於 $x_i$ 具有指數 $f$，因而是 $x_i^{p^f}$ 的整函數，則它關於 $x_{i+1},\ldots,x_n$ 以及 $E^{(i)}$ 中出現的不定元 $u_{\mu\nu}$ 或 $t_{\mu\nu}$ 也具有指數 $f$。特別地，若係數領域是完美域，則素理想的初等因子型 $P^{(i)}$ 關於 $x_i$ 總具有指數零，因此是第一類素函數。}

為此要注意：當 $\mathsf{P}$ 是特徵 $p$ 的完美域時，$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 成為非完美域，所以不能從 §\,1, 14 直接推出 $P^{(i)}$ 為第一類。設 $E^{(i)}$ 關於 $x_i$ 的指數為 $f$，但關於另一個不定元 $x_{i+\lambda}$ 的指數為 $f'<f$。那麼------通過置換 $u_{\mu\nu}$ 或 $t_{\mu\nu}$--由 §\,1, 2 也存在一個非零且被該理想整除的多項式 $G^{(i)}$，它是 $x_i^{p^{f'}}$ 的整函數，並且按初等因子型的定義被 $E^{(i)}$ 整除。但由於 $G^{(i)}$ 與 $E^{(i)}$ 次數相同，它只能同 $E^{(i)}$ 相差一個取自 $\mathsf{P}(u)$ 的量作為因子；因此必有 $f'$ 等於 $f$。於是 $E^{(i)}$--可以假定它關於 $t_{\mu\nu}$ 為整且本原------具有形式 \[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\] \NFolio{24}{246}其中 $T_\mu$ 表示 $t$ 的冪乘積，而 $\bar h$ 被 $\bar{\fraka}$ 整除。因此，若在 $T_\mu$ 中把每個單獨的 $t$ 的指數替換為其中所含的 $p^f$ 的最大倍數，就得到一個同樣屬於 $\fraka$ 的多項式；由上述表示可見，這等價於在 $c_\lambda(t)$ 中把每個 $t$ 的指數替換為其中所含的 $p^f$ 的最大倍數。經此替換，$E^{(i)}$ 變為一個關於 $t,x_i,\ldots,x_n$ 的多項式；按定義，它被 $E^{(i)}$ 整除；由於所假定的本原性，這種整除性關於 $t$ 也成立。因為它關於任何自變量的次數都沒有增加，所以它必與 $E^{(i)}$ 恆等。特別地，若 $\mathsf{P}$ 是完美域，則 $E^{(i)}$ 作為 $x^{p^f},t^{p^f}$ 的整函數，是一個 $p^f$ 次冪；因此若所論為素理想，必有 $f$ 等於零；初等因子型 $P^{(i)}$ 成為第一類素函數。

分解現在由下述定理給出：

\textbf{定理 IV.} \emph{素理想的初等因子型 $P^{(i)}$ 在由零點域導出的 Galois 域中允許顯式分解：} \[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\] \emph{其中 $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ 各表示原不定元 $y$ 的一個與 $t_{1i},\ldots,t_{ni}$ 無關的關聯零點系，不同的 $\nu$ 對應於不同的線性因子，而指數 $\delta$ 在完美域 $\mathsf{P}$ 的情形取值一，在非完美域的情形取值 $p^f$（$f\geqq0$）。由此，在添加新的不定元 $v$ 時，也就確定了把 $u_{\mu\nu}$ 換成 $u$ 與 $v$ 的雙線性組合而寫出的初等因子型的分解：} \[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\] \emph{其中 $\delta$ 的意義同上。同樣，素理想的範數，或以 $\frakp$ 為相伴素理想的準素理想的範數------作為 $P^{(i)}$ 的冪------的分解也隨之給出。}

作為定理 IV 的\emph{推論}，還得到：\emph{若兩個素理想的初等因子型 $P^{(i)}$ 相同，則它們相同。}

\NFolio{24}{247}定理 IV 的證明將歸結為證明：初等因子型 $P^{(i)}$ 與擴張域 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 在 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 上的基本方程相同。首先------為了解對不定元 $u_{\mu\nu}$ 或 $t_{\mu\nu}$ 的依賴------轉到 $\bar{\frakp}$ 的剩餘類域 $(\bar{\mathfrak{K}})$；按定義代數秩時所說，它相對於 $(\bar{\mathsf{P}})$ 必有代數秩 $n-i$，這裡 $(\bar{\mathsf{P}})$ 表示由 $\mathsf{P}$ 中元素所代表的子域。因為 $(\mathfrak{K})$ 是把不定元 $u$ 或 $t$ 添加到一個與 $(\bar{\mathfrak{K}})$ 同構的子域上而得到的，這個子域由所有且僅由能用 $\bar{\mathfrak{J}}$ 中多項式代表的類通過作商而產生，其中 $(\bar{\mathsf{P}})$ 與 $(\mathsf{P})$ 彼此對應。因此 $(\mathfrak{K})$ 相對於 $(\mathsf{P}(u))$ 的代數秩等於這個子域相對於 $(\mathsf{P})$ 的代數秩，從而由於同構，等於 $(\bar{\mathfrak{K}})$ 相對於 $(\bar{\mathsf{P}})$ 的代數秩。既然 $(\bar{\mathfrak{K}})$ 可以有理地、以 $(\bar{\mathsf{P}})$ 中的元素為係數，由類 $(y_1),\ldots,(y_n)$ 導出，這些類中必有 $(n-i)$ 個代數無關，而 $(\bar{\mathfrak{K}})$ 是把這 $(n-i)$ 個類添加到 $(\bar{\mathsf{P}})$ 上所生成的子域的有限代數擴張域\footnote{這一註記表明，定理 III 連同其推論本來可以直接對 $\bar{\frakp}$ 的零點域 $\bar{\mathfrak{K}}$ 表述並證明。但只有通過過渡到變換後的理想，才能使任意理想的同維數最大準素分量在零點中出現相同的參數；也只有這樣才得到與任意理想的範數和初等因子型的聯繫。}。

若只添加在 $x_{i+1},\ldots,x_n$ 中出現的不定元 $t_{\sigma\tau}$，則又得到一個剩餘類域，它含有類 $(y_1),\ldots,(y_n)$ 與 $(x_{i+1}),\ldots,(x_n)$，並且是 $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ 的有限代數擴張域------這裡所涉及的域與 $(\mathfrak{K})$ 的子域同構，而不是與之相同；因為在不同的不定元下，剩餘類雖然由同樣的元素代表，卻並不相同，因為它們不含同樣的元素。因此，在類 $(y)$ 對 $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ 的依賴中，只有不定元 $t_{\sigma\tau}$ 進入；現在通過添加 $t_{1i},\ldots,t_{ni}$ 構成類 $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$，並設 $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ 是位於相對於 $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$ 為 Galois 的域中的 $r$ 個互異共軛值。於是------視所涉及的是否為第一類擴張而定------因子 $t-(x_{i\nu})$ 的乘積或其 $p^f$ 次冪的乘積是關於 $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$ 的一個素函數 $(G)$；因為既然存在次數為 $r\cdot p^f$ 的元素（§\,1, 15.），$(x_i)$ \NFolio{24}{248}必定就是這樣的元素，因為每個元素都由對 $t_{1i},\ldots,t_{ni}$ 作特殊化而得出；而 $(x_i)$ 是 $(G)$ 的零點。因此，轉到 $\frakp$ 的同構零點域以及由它導出的 Galois 域，這裡 $G$ 便允許分解為線性因子 $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$ 或其 $p^f$ 次冪。但是，由於 $(G)$ 在 $t=(x_i)$ 時為零，$G(x_i)$ 能被 $\frakp$ 整除，從而能被 $P^{(i)}$ 整除，並且作為關於 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 的素函數、且關於 $x_{i+1},\ldots,x_n$ 為本原的，它與 $P^{(i)}$ 相同；於是定理 IV 的第一個分解得證。

為了轉到第二個分解，注意擴張是否為第一類這一性質在添加不定元時保持。因此，在添加 $v_1,\ldots,v_i$ 和所有 $t_{\mu\nu}$ 後，形成類 $(z)=(v_1x_1+\cdots+v_ix_i)$ 以及共軛類 $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$。於是所有 $t-(z_\nu)$ 的乘積，或其 $p^f$ 次冪的乘積，又是一個素函數 $(H)$，它在 $t=(z)$ 時消失。因此 $H$ 如上可表示為線性因子的乘積，並且同由把變換 (1) 與 $z=v_1x_1+\cdots+v_ix_i$ 複合而從 $\frakp$ 得到的素理想的初等因子型相同；這個初等因子型又------由於相互特殊化------由把 $P^{(i)}$ 中的 $u_{\mu\nu}$ 替換為 $u$ 與 $v$ 的某些雙線性組合得到。\footnote{參見 H.-N., §\,7。} 由這些分解，也給出了範數作為 $P^{(i)}$ 的冪的分解，\footnote{對第一類擴張，特別是在完美域上，涉及一次冪；在非完美域上涉及 $p^g$ 次冪，這將在 §\,6 的定理 XIII 與 XIV 中證明。} 並同樣給出了以 $\frakp$ 為相伴素理想的準素理想的範數與初等因子型的分解。

最後，若兩個素理想在初等因子型 $P^{(i)}$ 上相同，則由上述分解可知它們的零點相同；因此它們彼此整除，從而相同。

\subsection*{§\,4. 維數概念的算術表述}

一個不依賴引入變換理想的維數概念的第一表述由下述定理給出：

\textbf{定理 V.} \emph{素理想的維數由其剩餘類域的代數秩給出。一個理想的最高維數等於其相伴素理想的維數數目中的最高者。}

\NFolio{24}{249}定理 V 的第一部分已經在定理 IV 的第一條說明中證明了，那裡指出 $\bar{\frakp}$ 的剩餘類域 $(\bar{\mathfrak{K}})$ 的代數秩等於 $\frakp$ 的剩餘類域 $(\mathfrak{K})$ 的代數秩，因而等於 $\frakp$ 的維數，同 §\,1, 8 一致。為證明第二部分，令 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ 是由最大準素分量給出的最短表示。首先，作為 $\frakm$ 的因子，沒有一個 $\frakq$ 能具有比 $\frakm$ 更高的維數。但所有 $\frakq$ 的乘積可被 $\frakm$ 整除，因而各個 $\frakq$ 的所有初等因子型的乘積也是如此；因此，若 $(n-i)$ 是這些 $\frakq$ 的維數數目中的最高者，則 $\frakm$ 含有一個多項式 $G^{(i)}\ne0$，因而也不可能有高於 $n-i$ 的維數。由定理 I，$\frakq$ 的維數數目同其相伴素理想的維數數目一致。因此，如果不引入變換理想，而把素理想的維數定義為其剩餘類域的代數秩，則定理 V 的第二部分給出任意理想的最高維數的定義。

另一方面，為了通過素理想鏈把握維數概念------同樣不依賴引入變換理想------需要在定理 II 的補充下證明：

\textbf{定理 VI.} \emph{每個不同於單位理想的素理想------在必要時添加不定元之後------至少有一個素理想作為因子，其維數恰好降低一個單位。}

事實上，若 $\frakp$ 的維數為 $(n-i)>0$，且 $v$ 表示新的不定元，則 $
 \frakc=(\frakp,x_i-v)
$ 是具有所需性質的理想。這由一個同構對應推出。可寫 $\frakc=(\frakp^*,x_i-v)$，其中 $\frakp^*$ 由把 $\frakp$ 中的 $x_i$ 替換為不定元 $v$ 並把 $v$ 添加到係數領域而得；剩餘類也同樣由把類 $(x_i)$ 替換為 $(v)$ 得到。但當把 $x_i$ 添加到 $\mathsf{P}(u)$ 時，$\frakp$ 變入自身；因為由 $
 h(x_i)f(x)\equiv0(\frakp)$、$h(x_i)\ne0
$ 必然得到 $f(x)\equiv0(\frakp)$。否則 $\frakp$ 將含有一個只依賴於 $x_i$ 的多項式，從而也含有一個只依賴於 $x_n$ 的多項式；這同假設矛盾，因為這會使它的維數至多為零。因此，在指派 $v\sim x_i$ 下，模 $\frakc$ 的零類必然對應於模 $\frakp$ 的零類，反之當然也如此。於是模 $\frakp$ 的剩餘類系與模 $\frakc$ 的剩餘類系之間存在同構；後者沒有零因子，所以 $\frakc$ 是素理想。在此同構下，$(x_i)$ 與 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 之間的代數相關對應於 $(x_{i+1}),\ldots,(x_n)$ 相對於 $(\mathsf{P}(u,v))$ 的一個關係；而對 \NFolio{24}{250}$\lambda=1,\ldots,i-1$，$(x_\lambda)$ 與 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 之間的相關仍保持為這樣的相關，因此不再進一步降低代數秩。代數秩恰好降低一個單位。若 $\frakp$ 的維數為零，則 $\frakc$ 成為單位理想；上述結果仍然有效。因此在原領域 $\bar{\mathfrak{J}}$ 中，$
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n)
$ 其中以 $v_\lambda$ 代替 $-t_{\lambda i}$，就是所需種類的理想。特別地，若 $\mathsf{P}$ 含有無窮多個元素，則總可以把 $v,v_1,\ldots,v_n$ 特殊化為 $\mathsf{P}$ 中元素，使範數和初等因子型、因而 $\bar{\fraka}$ 的維數，等於特殊化理想 $\frakb$ 的相應量；\footnote{比較 H.-N., §\,7 的最後一段。} 不過初等因子型不必仍為素函數。由定理 V，$\frakb$ 仍至少有一個所需維數的相伴素理想；再回到 $\bar{\mathfrak{J}}$，定理 VI 因而在那裡無需添加任何不定元也成立。

定理 II 和定理 VI 立即給出所需的鏈式表述：

\textbf{定理 VII.} \emph{素理想 $\frakp$ 的維數為 $n-i$，當且僅當------在必要時添加不定元后------至少存在一條由 $1+(n-i)+1$ 個素理想組成的鏈} \[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\] \emph{其中每個都是前一個的真因子，而不存在成員數更多的這種鏈。當 $\mathsf{P}$ 含有無窮多個元素時，這個定義在原領域中、且不引入任何不定元時也成立。}\footnote{這個維數的鏈式定義，在代數數域的情形中，給通常的素理想維數零，給單位理想維數 $-1$，給零理想維數 $1$。事實上，後者也滿足素理想的定義：在域中，非零量的乘積總不等於零。按這個維數定義，定理 II 在代數數域中仍成立。}

首先顯然，鏈的最後一個成員必須等於單位理想------它滿足素理想的定義------否則可通過添加 $\frako$ 使鏈加長；對於 $\frako$ 本身，定理 VII 給出維數 $-1$，同 §\,1, 8 一致。現在令 $\frakp$ 不同於 $\frako$ 且維數為 $n-i$。鏈中成員數至多為 $1+(n-i)+1$，因為由定理 II，兩個同維數的素理想不能出現。反過來，由定理 \NFolio{24}{251}VI，在必要時添加新不定元后，至少存在一條這樣的長度的鏈，因為在鏈的每個成員處維數恰好降低一個單位。若把定理 VII 作為維數的定義------這個定義顯然可以在原領域中完全同樣地陳述，並且當 $\mathsf{P}$ 含有無窮多個元素時由定理 VI 可知不再需要引入不定元------則任意理想的最高維數定義又由定理 V 的第二部分給出。

\subsection*{§\,5. 基本理想及其分量在一般理想論中的歸類；理想的零點}

問題在於用一般理想論意義下分解的孤立分量（§\,1, 13）來刻畫基本理想及其分量（§\,1, 7）。這種刻畫將顯示範數分解定理同一般理想論分解定理之間的平行，並使得可以為任意理想陳述 §\,3 中為素理想和準素理想給出的零點理論。對於基本理想有：

\textbf{定理 VIII.} \emph{$i$ 級基本理想 $\frakg_i$ 是分解的孤立分量，它由維數為 $n-1,n-2,\ldots,n-i$ 的所有相伴素理想唯一確定。若所有相伴素理想具有相同維數，則理想本身也具有這個維數；也就是說，範數中只出現一個因子 $R^{(i)}$。一般地，範數中不同於單位的因子 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$ 的個數，等於相伴素理想中出現的不同維數數目的個數。}

證明之前先給出：

\textbf{引理 VI.} \emph{若理想表示為最小公倍數 $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$，則它的基本理想 $\frakg_i$ 是 $\fraka$ 的 $i$ 級基本理想 $\frakh_i$ 的最小公倍數。}

因為由 \[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\qquad\hbox{推出}\qquad
b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\] 因此 $\frakg_i$ 被 $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$ 整除。反過來，由 \[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\ne0
\] 也得到 \[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\] 因而得到反向整除，引理得證。

現在把 $\frakm$ 的相伴素理想按維數排列（某些維數當然可以缺席，$j_\lambda=0$）：\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\] \NFolio{24}{252}其中一般 $\frakp_{\lambda,\kappa}$ 表示維數為 $n-\lambda$ 的素理想；令 $\frakq_{\lambda,\kappa}$ 為 $\frakm$ 的某個固定給定分解中出現的相應準素理想。於是按定義，對於滿足 $\lambda>i$ 的所有 $\frakq_{\lambda,\kappa}$，$i$ 級基本理想等於單位理想；而對於 $\lambda\leqq i$，由定理 I，這個基本理想等於 $\frakq_{\lambda,\kappa}$。因此由引理 VI，{\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}} 這個表示把 $\frakg_i$ 識別為分解的孤立分量，因為屬於 $\frakg_i$ 的素理想沒有一個能整除其餘素理想中的任何一個，而後者全都具有較低維數。

特別地，若只出現維數為 $n-i$ 的相伴素理想，則由 (5) 有 $\frakg_0,\ldots,\frakg_{i-1}$ 等於單位理想，而 $\frakg_i=\frakg_{i+1}=\cdots=\frakm$；於是 $R_\frakm=R^{(i)}$。若出現不同維數的素理想，比如 $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ 非零，則由 (5) \[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\] 而 \[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\] 因此，因子 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$ 並且只有這些因子不同於單位。\footnote{考慮引理 II 後，定理 VIII 又推出基本理想------作為變換理想的最小公倍數------成為變換理想。由於定理 VIII 只依賴於 H.-N. 中不使用這一事實的定理，這同時給出了一個揭示內在原因的新證明。在 H.-N. 中，該定理只用於這裡重新發展的零點理論。}

藉助定理 VIII，定理 I 加強為：

\textbf{定理 IX.} \emph{一個理想為準素，當且僅當其初等因子型------因而其範數------是準素函數。}

條件對準素理想成立已經在定理 I 中說明。反過來，設 $\frakm$ 的初等因子型為 $Q^{(i)}=(P^{(i)})^\rho$，其中 $P^{(i)}$ 表示素函數。由定理 VIII，$\frakm$ 的所有素理想都有同一維數 $n-i$。由 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ 得到 \[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{因而}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{從而}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\] 由於所有 $\frakp_\lambda$ 都有維數 $n-i$，且 $P^{(i)}$ 是素函數，$P^{(i)}$ 成為每個 $\frakp_\lambda$ 的初等因子型。因此由定理 IV 的推論，所有 $\frakp_\lambda$ 都相同。於是，由於涉及的是最大準素分量，只能出現一個 $\frakp$；$\frakm$ 是準素的，其中 $\rho=1$ \NFolio{24}{253}的特殊素情形不被排除。定理 VIII 和 IX 導出基本理想分量的如下歸類。

\textbf{定理 X.} \emph{$\frakg_i$ 的分量 $\frakr_\lambda$，它對應於 $R^{(i)}$ 的最大準素因子 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$，由這樣的分解孤立分量給出：該孤立分量由維數為 $n-1,\ldots,n-i+1$ 的相伴素理想以及那個維數為 $n-i$ 且初等因子型等於 $P_\lambda^{(i)}$ 的素理想唯一確定。相伴素理想與範數的最大準素因子一一對應。}

由 §\,1, 7，$\frakr_\lambda$ 同它們的 $i$ 級基本理想一致，並以 $\frakg_{i-1}$ 為 $(i-1)$ 級基本理想；因此由定理 VIII 或 (5)，它們允許一個最短表示：$
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}]
$，其中所有 $\frakq$ 具有維數 $n-i$，並屬於不同的素理想。由 $Q_\lambda^{(i)}$ 的定義，並注意到 $\frakr_\lambda$ 同其 $i$ 級基本理想一致，可得：\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa});
 \quad(\kappa=1,\ldots,t_\lambda)
\quad\hbox{從而}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{因而}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})
 \quad\hbox{從而}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\] 由此可像在定理 IX 的證明中那樣推出：在 $\frakr_\lambda$ 的表示中只能出現\emph{一個}維數為 $n-i$ 的 $\frakq_\lambda$ 和相伴的 $\frakp_\lambda$；並且 $\frakp_\lambda$ 的初等因子型由 $P_\lambda^{(i)}$ 給出。還要證明 $\frakp_\lambda$ 是 $\frakm$ 的相伴素理想，並且 $\frakq_\lambda$ 確實出現在 $\frakm$ 的至少一個由最大準素分量給出的表示中；於是 $\frakr_\lambda$ 也就被識別為分解的孤立分量，因為沒有素理想能整除一個維數相同或較低的素理想，而且它正是由 $\frakp_\lambda$ 以及所有較高維數的相伴素理想確定的分量。為此只需證明 $\frakq_\lambda$ 出現在 $\frakg_i$ 的一個最短表示中，因為由定理 VIII，這樣的表示總可補全為 $\frakm$ 的最短表示；因此只需證明表示 $
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
$ 是最短的。若例如 $\frakq_\lambda$ 整除它的補，即 $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ 被 $\frakq_\lambda$ 整除，那麼由於 $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$，便推出對於 $\mu\ne\lambda$，$\frakq_\mu$ 的某個冪被 $\frakq_\lambda$ 整除；於是，由於相伴素理想 $\frakp_\mu$ 與 $\frakp_\lambda$ 維數相同，由定理 II 它們必須相同；但這是不可能的，因為它們的初等因子型 $P_\mu^{(i)}$ \NFolio{24}{254}與 $P_\lambda^{(i)}$ 按定義不同。$\frakg_i$ 的表示------由定理 VIII，\emph{所有}維數為 $n-i$ 的相伴素理想都對應於它------還表明，每一個這樣的素理想確實對應於範數的一個最大準素因子；一一對應因此得證。

定理 X 立即給出定理 IV 的轉移：

\textbf{定理 XI.} \emph{範數的各個最大準素因子 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ 允許乘積表示} \[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\] \emph{其中 $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ 表示相伴素理想 $\frakp_\lambda$ 在原不定元 $y$ 中的一個關聯零點系，與 $t_{1i},\ldots,t_{ni}$ 無關，並且 $\delta_\lambda$ 的值為一或 $p^{f_\lambda}$。於是範數分解為線性因子就完全給出。$Q_\lambda^{(i)}$ 的次數給出模孤立分量 $\frakr_\lambda$ 的剩餘類中由取自 $\frakg_{i-1}$ 的剩餘類所代表的那個子環的次數，而且是關於由形成商導出的剩餘類子域 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次數；對於準素理想，這因而就是所有剩餘類的環。當添加新的不定元 $v$ 時，還得到分解} \[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

由於 $P_\lambda^{(i)}$ 已由定理 X 識別為 $\frakp_\lambda$ 的初等因子型，這實際上只是代入定理 IV 的分解。關於次數的說明，不過是 §\,1, 5 和 7 中所說內容的另一種表述。\footnote{同樣，H.-N. 注 2) 中提到的重數表述也是定理 X 的直接結果。因為，在添加 $x_{i+1},\ldots,x_n$ 後，剩餘類系 $\frakg_{i-1}\mid\frakr_\lambda$ 同 $\frakt_\lambda\mid\frakr_\lambda$ 同構，這裡置 $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$；鑑於各 $Q_\mu^{(i)}$ 互素，回到線性型模（H.-N., 定理 V）便直接表明這一點；$\frakt_\lambda\mid\frakr_\lambda$ 同 $\frakt_\lambda\mid\frakq_\lambda$ 同構。這裡 $\frakt_\lambda$ 由 $\frakq_\lambda$ 的補在添加 $x_{i+1},\ldots,x_n$ 後得到。}

\subsection*{§\,6. 用初等因子型和範數刻畫素理想與真準素理想}

在定理 IX \NFolio{24}{255}中，準素理想由初等因子型和範數刻畫，但方式是把素情形看作準素的特殊情形。現在需要把素理想與真準素理想分開；這些考察將同 §\,3 的考察平行。必要條件或充分條件很容易陳述：

\textbf{定理 XII.} \emph{素理想的一個必要條件是其初等因子型為素函數；一個充分條件是其範數為素函數。換言之，素理想的初等因子型總是素函數，而真準素理想的範數總是真準素函數。}

素理想的初等因子型為素函數已經在定理 I 中證明。現在設範數 $R_\frakq$ 等於一個素函數。要證明在此假設下，$\frakq$ 的每個真因子 $\fraka$ 都有較低最高維數；於是由定理 II，$\frakq$ 被識別為素理想。事實上，由 §\,1, 6，範數 $R_\fraka$ 的第一個與 $R_\frakq$ 的相應因子不同的因子是真因子。由於 $R_\frakq=P^{(i)}$，$R_\fraka$ 的因子 $R^{(i)}$ 必須等於 $P^{(i)}$ 的一個真因子，因而等於單位；所以 $\fraka$ 有較低最高維數。

第二個簡單證明依賴於下述引理，下一定理也依賴於它。

\textbf{引理 VII.} \emph{由多項式 $H^{(i)}$ 所表示的、模某個準素理想的初等因子型 $E^{(i)}$ 的剩餘類系------更一般地，模某個只有維數為 $n-i$ 的相伴素理想的理想的初等因子型的剩餘類系------同模該理想的剩餘類的一個子系同構。初等因子型的次數給出這個剩餘類系相對於分式域 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次數。}

事實上，把由同一多項式 $H^{(i)}$ 表示的類互相對應，便定義了一個對應；和與積對應於和與積。這個指派也是一一的。因為所有屬於模該理想零類的多項式 $H^{(i)}$，按定義都被 $E^{(i)}$ 整除；所以零類對應於模 $E^{(i)}$ 的零類，反之亦然。

現在令一個理想的範數為素函數 $P^{(i)}$，因而同初等因子型相同。於是模初等因子型 $P^{(i)}$ 與模 $\frakq$ 的剩餘類系的次數相對於 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 相同；因此同構於模 $P^{(i)}$ 的剩餘類系的那個子系窮盡模 $\frakq$ 的剩餘類。由於這個系沒有零因子，$\frakq$ 是素理想。

一般地，定理 \NFolio{24}{256}XII 不能加強為必要且充分條件，這將由下面的例子說明。不過，當係數領域 $\mathsf{P}$ 是完美域（§\,1, 14）時，這是可能的：

\textbf{定理 XIII.} \emph{若係數領域 $\mathsf{P}$ 是完美域，則素理想的範數和初等因子型都成為素函數，因而相同；真準素理想的範數和初等因子型都成為真準素函數。因此，在完美域上，初等因子型為素函數這一條件是素理想的必要且充分條件；在該條件中也可以用範數代替初等因子型。}

考慮定理 XII 後，為證明定理 XIII，只需證明在完美域上，只要理想的初等因子型為素函數，該理想就是素理想，並且這時範數等於該素函數。在 §\,3 的引理 V 中已經證明，在完美域上，只要初等因子型是素函數，它就是\emph{第一類}素函數。因此令 $(\mR)$ 表示通過把 $(x_i)$ 添加到 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 而得到的模 $P^{(i)}$ 的剩餘類域 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$。則 $(x_i)$ 是第一類素函數 $(P^{(i)})$ 的零點，於是例如由 Lagrange 公式可知，$(y_1),\ldots,(y_n)$ 都包含在 $(\mR)$ 中。按引理 VII，與 $(\mR)$ 同構的、所考察理想 $\frakq$ 的模剩餘類子系------其中分母只來自 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$--因此含有剩餘類 $(y_1),\ldots,(y_n)$，從而窮盡模 $\frakq$ 的剩餘類系。由於它同構於 $(\mR)$，沒有零因子，$\frakq$ 是素理想。$\frakq$ 的這個剩餘類域 $(\mathfrak{K})$ 相對於 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次數等於 $\frakq$ 的範數次數；另一方面，由於同構於 $(\mR)$，它等於初等因子型 $P^{(i)}$ 的次數。因此範數和初等因子型必須相同。

對非完美系數域，定理 XII 仍允許如下加強：

\textbf{定理 XIV.} \emph{若係數領域 $\mathsf{P}$ 是特徵 $p$ 的非完美域，則素理想的範數是初等因子型的 $p^g$ 次冪；且 $0\leqq g\leqq(i-1)f$，其中 $f$ 表示初等因子型的指數，$n-i$ 表示素理想的維數。}

定理 XIV 等價於斷言，$\frakp$ 的剩餘類域 $(\mathfrak{K})$ 相對於同構於 $(\mR)$ 的子域 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 具有次數 $p^g$（$g\geqq0$）。這直接由 §\,1, 15 中陳述的 Steinitz 定理推出，更確切地由

\textbf{引理 VIII.} \emph{若 $\mathfrak L$ 是非完美域 $\Omega$ 的有限擴張，其約化次數為 $r$、指數為 $f$，$\mathfrak L_0$ 是 $\mathfrak L$ 中所含的第一類域，$\mathfrak M$ 是介於 $\mathfrak L_0$ 與 $\mathfrak L$ 之間的中間域，則 $\mathfrak L$ 中每個元素相對於 $\mathfrak M$ 的次數都是 $p$ 的冪，其中 $p$ 表示 $\Omega$ 的特徵。}

因為 $\mathfrak L$ 中每個元素 $z$ 的 $p^{f'}$ 次冪（$f'\leqq f$）都屬於 $\mathfrak L_0$；所以 $z$ 是以 $\mathfrak L_0$ 中元素為係數的素函數 $G(t)=(t-z)^{p^{f'}}$ 的零點。令 $H(t)=(t-z)^\delta$ 為 $\mathfrak M$ \NFolio{24}{257}中以 $z$ 為零點的素函數；則 $H(t)$ 也以 $\mathfrak L_0(z)$ 中元素為係數，因此 $H(t)$ 的係數屬於 $\mathfrak M$ 與 $\mathfrak L_0(z)$ 的交域，也就是介於 $\mathfrak L_0$ 與 $\mathfrak L_0(z)$ 之間的中間域。因此 $z$ 相對於 $\mathfrak M$ 的次數等於相對於這個中間域的次數，並且作為 $p^{f'}$ 的因子，是 $p$ 的冪。

為證明定理 XIV，只需再注意：若 $r$ 表示約化次數，$f$ 表示 $(\mathfrak{K})$ 的指數，則域 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 相對於 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 的次數必為 $r\cdot p^f$；因而 $(\mathfrak{K})$ 中所含的第一類域 $(\mathfrak{K}_0)$ 必是 $(\mR')$ 的子域。由於 $(\mathfrak{K})$ 中存在次數為 $r\cdot p^f$ 的元素（§\,1, 15），$(x_i)$ 必然具有這個次數，因為 $(\mathfrak{K})$ 的所有元素都通過對 $(x_i)$ 中的 $t_{\mu\nu}$ 作特殊化而得。$(\mathfrak{K})$ 的指數同初等因子型的指數一致，而 $(x_i)^{p^f}$ 具有次數 $r$，並且是 $(\mathfrak{K}_0)$ 的元素，因而是 $(\mathfrak{K}_0)$ 的本原元。由於 $(\mathfrak{K})$ 由把有限多個元素------例如 $(x_1),\ldots,(x_{i-1})$--添加到 $(\mR')$ 而得到，對引理 VIII 重複有限次應用便給出所需證明，同時給出對 $g$ 的估計。\footnote{比較 A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, 第 279--298 頁, 特別是第 288 頁中與此平行的考察，那裡未加證明地陳述了相應的定理。}

現在補充例子，說明定理 XII 一般不能在定理 XIV 之外再加強。它們涉及一個範數等於初等因子型平方（$g>0$）的素理想，以及初等因子型為素函數的真準素理想。後一個例子還說明，此處沒有定理 XIV 的類似物，而範數可以成為初等因子型的任意冪。

令係數領域 $\mathsf{P}$ 由把兩個不定元 $\lambda,\mu$ 添加到模 $2$ 的剩餘類域而得到，因而它是特徵二的非完美域。考慮理想 $
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu)
$ 它必為素理想，因為剩餘類系 $(\bar{\mathfrak{K}})$ 同域 $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$ \NFolio{24}{258}同構。域 $(\bar{\mathfrak{K}})$ 相對於 $(\bar{\mathsf{P}})$ 的次數為四，約化次數 $r=1$，指數 $f=2$。因此初等因子型 $P^{(2)}$ 是二次的，而範數是四次的，從而是 $P^{(2)}$ 的平方；這也可直接由模表示 (3), §\,1, 5 檢驗。得到 $
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
$ 或經適當乘法後，$
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu)
$

現在令 $\mathsf{P}$ 由把一個不定元 $\lambda$ 添加到模 $2$ 的剩餘類域而得到，並以理想 $
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
$ 為基礎。作為初等因子型，由在剛才給出的式子中令 $\mu=\lambda$，得到 $
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2)
$ 所以這是素函數，因為 $t_{12}=(0)$、$t_{22}=(1)$ 導致素函數 $x_2^2+\lambda$。但 $\bar{\frakq}$ 是真準素的，因為它含有 $(y_1+y_2)^2$ 而不含 $(y_1+y_2)$。範數必等於 $P^{(2)}$ 的平方，也就是它的 $p$ 次冪，因為模 $\bar{\frakq}$ 的剩餘類中，在 $\mathsf{P}$ 上線性無關的個數為四。

下列例子說明，定理 XIV 的這個最後類似物並不總成立。令 $\mathsf{P}$ 由把不定元 $\lambda$ 添加到模 $3$ 的剩餘類域而得到，並以 $
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
$ 為基礎，因而與上面一樣，這裡所考慮的是一個真準素理想。考慮到 $y_2^3+\lambda$ 也被 $\bar{\frakq}$ 整除，初等因子型等於 $
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3
$ 因而是一個素函數；但範數等於 $P^{(2)}$ 的平方，因為模 $\bar{\frakq}$ 有六個線性無關剩餘類。因此這裡不出現初等因子型的 $p^g$ 次冪。

第一個例子表明，在以非完美域為係數領域時，如同在代數數域中一樣，可能出現高於一次的素理想，其中 $p^g$ 應稱為該素理想的次數。後面的例子應理解為分歧理想的類似物：一個素數可以被某個素理想的較高冪，即被某個準素理想整除。因為如注 $^{10)}$ 所示，初等因子型對應於代數數域中可被一個理想整除的最小有理整數。

\subsection*{§\,7. 絕對素理想}

以 $\mathsf{P}$ 中元素為係數的素理想，若在 $\mathsf{P}$ 所能擴張到的代數閉域 $\mathsf{A}$ 中仍為素理想，則稱為\emph{絕對素理想}。\footnote{眾所周知，代數閉域是這樣的域，其中\emph{一個}不定元的每個多項式都分解為線性因子。關於屬於任意域的代數閉域的存在性和本質唯一性，見 Steinitz。} 相應地，設 ${P}$ 是以 $\mathsf{P}$ 中元素為係數的素函數，若 ${P}$ \NFolio{24}{259}在 $\mathsf{A}$ 中仍為素函數，則稱為\emph{絕對素函數------絕對不可約多項式}。絕對素理想的刻畫由下述定理給出：

\textbf{定理 XV.} \emph{一個絕對素理想的必要且充分條件是，它的初等因子型------可假定在 $u$ 中為整且本原------作為 $x$ 與 $u$ 的多項式成為絕對素函數。初等因子型同範數相同，因此該條件也可用範數來表述。}

證明時首先注意，一般地，範數和初等因子型在係數領域的代數擴張下保持。事實上，個別因子 $R^{(i)}$ 與 $E^{(i)}$ 分別定義為多項式意義下的最大公因子，而這一性質在係數領域的代數擴張下保持。因此，從 $\mathsf{P}$ 轉到 $\mathsf{A}$，即改以完美域為係數領域時，$P^{(i)}$ 仍為 $\frakp$ 的初等因子型；因為由定義立即可見，每個代數閉域都是完美的。由定理 XIII，$\frakp$ 成為絕對素理想的必要且充分條件是，$P^{(i)}$ 相對於 $\mathsf{A}(u)$ 成為素函數；也就是說，若 $P^{(i)}$ 假定在 $u$ 中為整且本原，則它作為 $x$ 與 $u$ 的多項式為絕對素函數。同時，由定理 XIII，一旦取 $\mathsf{A}$ 為係數領域，$P^{(i)}$ 就同 $\frakp$ 的範數相同。因此由剛才所指出的事實，在 $\mathsf{P}$ 上同樣成立。定理 XV 得證。

對於以（有限）代數數域 $\mathfrak K$ 中元素為係數的絕對素函數 ${P}$，有如下定理\footnote{A. Ostrowski：前引文（注 $^{21)}$）；第 296 頁的引理。一個更簡單的證明見 E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 第 26--33 頁, 第 7 段。}：\emph{模} $\mathfrak K$ \emph{的每個素理想時，} ${P}$ \emph{仍為素函數，更確切地說仍為絕對素函數，至多有有限多個} $\mathfrak K$ \emph{的素理想例外}。把這個定理轉移到絕對素理想，依賴於

\textbf{定理 XVI.} \emph{若作為係數領域不用域，而用（有限）代數數域 $\mathfrak K$ 的所有代數整數構成的環 $\mathfrak o^*$，則多項式理想的範數和初等因子型，在模 $\mathfrak K$ 的每個素理想時仍分別保持為範數和初等因子型，至多有有限多個 $\mathfrak K$ 的素理想例外。}

為證明，需要相對於 §\,1, 1 修改作為基礎的多項式領域。令 $\bar{\mathfrak{J}}$ \NFolio{24}{260}由所有以 $\mathfrak o^*$ 中元素、即 $\mathfrak K$ 的代數整數為係數的 $y_1,\ldots,y_n$ 中多項式組成；令 $\mathfrak{J}$ 的係數領域為 $\mathfrak o^*[u]$，也就是所有以 $\mathfrak o^*$ 中元素為係數的 $u$ 中多項式。若 $\bar{\frakm}$ 是 $\bar{\mathfrak{J}}$ 中的理想，它通過 (1) 變成 $\mathfrak{J}$ 中的一個變換理想 $\frakm$。要證明在形成範數時，分母中只出現 $\mathfrak o^*[u]$ 中有限多個多項式；於是定理 XVI 直接推出。

為此，首先應指出，§\,1, 5 中用以形成個別範數的模表示（3），歸結為以一個關於 $x_{i-1}$ 正則的多項式為模來約化 $x_{i-1}$ 的冪：$C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{較低項}$ \footnote{比較 H.-N., §\,4。} 這裡可以假定 $C^{(i-1)}$ 的所有係數，特別是 $U_{i-1}$，都是 $\mathfrak o^*[u]$ 中的元素。由於這是 $x_1,\ldots,x_{i-1}$ 的逐次約化，關於 $x$ 為整的模表示除分母中的冪乘積 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ 外，也關於 $\mathfrak o^*[u]$ 為整。乘積 $U_1U_2\cdots U_n$ 作為 $u$ 中多項式，由其係數確定 $\mathfrak K$ 的一個理想 $\mathfrak r^*$，因而只被 $\mathfrak K$ 的有限多個素理想整除。若選擇 $\frakp^*$ 不同於這些有限多個素理想，並使用模 $\frakp^*$ 的剩餘類域作為係數領域，則通過把 $\mathfrak o^*$ 的每個數替換為其模 $\frakp^*$ 的剩餘類，原來的模表示得以保持。

此外，由於範數和初等因子型只在相差 $\mathfrak o^*[u]$ 中因子的意義下確定，它們也可假定為相對於 $\mathfrak o^*[u]$ 被 $\frakm$ 整除。例如，在這一假定下設 $R^{(i)}=V_i(u)x_i^{l}+\hbox{較低項}$ 則在由 $C^{(i-1)}$ 確定的秩為 $\rho$ 的模 $\mathfrak M_{i-1}^*$ 的所有 $\rho$ 階行列式的整除關係中，分母中除 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ 外只出現 $V_i$ 的冪。因此，若進一步選擇 $\frakp^*$，使之不同於 $\mathfrak K$ 中那有限多個素理想（即由 $V_1V_2\cdots V_n$ 確定的 $\mathfrak K$ 中的理想的素因子），則在取模 $\frakp^*$ 的剩餘類域為係數領域時，$R^{(i)}$ 仍為這些行列式的公因子，並且 $\mathfrak M_{i-1}^*$ 的秩得以保持，因為 $C^{(i)}$ 原是 $\mathfrak M_{i-1}^*$ 的一個 $\rho$ 階行列式。最後還要選擇 $\frakp^*$ 使 $R^{(i)}$ 在每種情況下仍為最大公因子。令 $D^{(i)}$ 遍歷 $\mathfrak M_{i-1}^*$ 的所有 $\rho$ 階行列式；按假設有 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$ 且這些 \NFolio{24}{261}$T^{(i)}$ 在多項式意義下沒有含有 $x$ 的公因子。因此，由所有 $T^{(i)}$ 導出的理想含有一個多項式 $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{較低項},\ W_i\ne0$ 這裡可假定 $G^{(i+1)}$ 關於 $x_{i+1}$ 正則，這一點從變換（1）與一個作用於 $x_{i+1},\ldots,x_n$、以新不定元為係數的同類變換的複合即可看出。因此，若再選擇 $\frakp^*$，使之不同於整除由 $W_1W_2\cdots W_n$ 確定的 $\mathfrak K$ 中的理想的那有限多個素理想，則當使用模 $\frakp^*$ 的剩餘類域作為係數領域時，$R_\frakm$ 的確保持為範數。完全相應地，可再進一步選擇 $\frakp^*$，使 $E_\frakm$ 也保持為初等因子型。定理 XVI 得證。

由定理 XV 和 XVI，作為\emph{絕對素函數定理的推廣}，並利用該定理，得到

\textbf{定理 XVII.} \emph{若 $\frakp$ 是一個以（有限）代數數域 $\mathfrak K$ 中代數整數為係數的絕對素理想，則模 $\mathfrak K$ 的每個素理想時，$\frakp$ 仍保持為素理想，更確切地說保持為絕對素理想，至多有有限多個 $\mathfrak K$ 的素理想例外。}

為證明，按定理 XVI 選取 $\frakp$ 的範數 $R_\frakp$，使它相對於 $\mathfrak o^*[u]$ 也被 $\frakp$ 整除。於是 $R_\frakp=T(u)P^{(i)}(x)$ 其中 $P^{(i)}(x)$ 可假定在 $u$ 中為整且本原。由定理 XV，$P^{(i)}$ 作為以 $\mathfrak K$ 中元素為係數的 $u$ 與 $x$ 中多項式，是絕對素函數。由絕對素函數定理，$P^{(i)}$ 在模 $\mathfrak K$ 的每個素理想時都保持這一性質，至多有有限多個 $\mathfrak K$ 的素理想例外。於是選取 $\frakp^*$ 不同於這些有限多個素理想，並由定理 XVI 也不同於 $\mathfrak K$ 的有限多個進一步素理想。則 $P^{(i)}$--其來自 $\mathfrak o^*$ 的係數被替換為模 $\frakp^*$ 的相應剩餘類------在取模 $\frakp^*$ 的剩餘類域為係數領域 $\mathsf{P}$ 時，成為 $\frakp$ 的範數；而這個範數是絕對素函數。於是以 $\mathsf{P}$ 為係數領域，$\frakp$ 由定理 XV 仍為絕對素理想。定理 XVII 得證。

\begin{center}
Göttingen，1923 年 5 月 8 日。\\[1em]
（1923 年 3 月 9 日收到。）
\end{center}

\PaperStart{25}{1924}{消去理論與理想論}\NFolio{25}{116}
\section*{25. 消去理論與理想論}

\begin{center}
J. Ber. d. DMV 33 (1924)，第 116--120 頁
\end{center}

\setcounter{footnote}{0}

\begin{center}
1923 年 9 月 25 日在馬爾堡所作的演講。\srcfn{1)}{詳述及文獻說明見 Math. Ann. 90，並見一篇即將發表的論文。}\\[0.5em]
埃米·諾特（哥廷根）
\end{center}

在下文中，我想說明消去理論怎樣能夠完全平行於一元多項式的零點理論來建立；這個建立依託於 \emph{Hentzelt} 所給出的消去理論同域論方法------如 \emph{Steinitz} 所發展者------以及同我自己所發展出的理想論方法之間的聯繫。

我先在一元多項式的情形中勾畫這個問題。作為係數領域，始終取一個固定域 $P$ 為基礎；素函數等概念都相對於它來理解。這裡可以把 $P$ 假定為 Steinitz 意義下抽象定義的域；不過在特殊情形中，它當然也可以同有理數域，或同所有複數的域------按照消去理論中從前普遍採用的假設------相重合。一元多項式的零點理論於是分成四個步驟：

1. \emph{分解定理}，它允許把問題化歸為關於素函數的問題------即化歸為關於在 $P$ 中不可約的多項式的問題。因為由 \[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\] --其中 $p(x)$ 表示不同的素函數，$q(x)$ 因而表示「最大準素函數」--可知，$a(x)$ 消失於所有且僅有的素函數 $p(x)$ 的零點。

2. \emph{為一個素函數 $p(x)$ 構造零點域。} 這樣的零點域 $\mathfrak K=P(\alpha)$--其中 $\alpha$ 表示 $p(x)$ 的一個零點------按 \emph{Steinitz} 總可以構造為 $P$ \NFolio{25}{117}的一個擴張域，它同 $p(x)$ 的剩餘類域 $(\mathfrak K)$ 同構。反過來，位於 $P$ 的某個擴張域中的每個零點域都同剩餘類域 $(\mathfrak K)$ 同構；因此，零點域和剩餘類域在抽象意義下是同一的。

3. \emph{在由 $p(x)$ 確定的 Galois 擴張域中把 $p(x)$ 分解為線性因子。} 通過重複第 2 點所給出的構造，就到達一個本質上唯一確定的 Galois 擴張域 $P(\alpha_1,\ldots,\alpha_m)$；這個域正好足以使 $p(x)$ 分裂為線性因子。

4. \emph{重數對於原多項式 $a(x)$ 的意義。} 根據 1、2、3，對於任意多項式 $a(x)$，零點問題以及相應的線性因子分解問題都已經解決。這時可以把各個準素函數 $q(x)$ 的次數------也就是模 $q(x)$ 後相對於 $P$ 線性無關的剩餘類的個數------看作重數；因為在代數閉係數領域 $P$ 的情形中，$p(x)$ 都成為線性的，而這個個數恰好給出零點的重數。

現在我轉向一般消去理論，也就是說，以所有以 $P$ 中元素為係數、關於 $x_1,\ldots,x_n$ 的多項式組成的領域 $\mathfrak{J}$ 為基礎；於是消去理論可以定義為這個多項式領域中\emph{一個理想的零點理論}。這裡我按通常方式把理想 $\mathfrak a$ 理解為這樣一個多項式系：除 $f$ 和 $g$ 外也有 $f-g$，除 $f$ 外也有 $Af$ 屬於 $\mathfrak a$，其中 $A$ 表示 $\mathfrak{J}$ 中任意多項式。所謂 $\mathfrak a$ 的零點，我指屬於 $P$ 的某個擴張域的值系 $\alpha_1,\ldots,\alpha_n$，使得對每個屬於該理想的多項式 $f$，都有 $f(\alpha)$ 消失。若 $f_1,\ldots,f_t$ 是 $\mathfrak a$ 的一個（總是存在的）理想基------也就是說，對 $\mathfrak a$ 中每個 $f$ 都有 $f=A_1f_1+\cdots+A_tf_t$--那麼 $\mathfrak a$ 的零點顯然同 $f_1,\ldots,f_t$ 的零點相同；反過來，由於每個有限多項式系都可以看作由它導出的理想的基，上面為消去理論所給出的零點定義同通常的定義一致，但避免了任意指定一個基所帶來的困難。在一個變量的多項式的情形中，只涉及主理想，這個困難並不出現，因為基多項式在相差一個單位------即取自 $P$ 的一個量作為因子------的意義下唯一確定；不過即便在那裡，理想觀點也會給出更精確的理解。

消去理論現在相應於一個變量的情形分為四個步驟：

I. \NFolio{25}{118}\emph{分解定理}--把一個理想表示為最大準素分量--，它允許把問題化歸為關於素理想的問題。這裡，一個理想稱為素理想，如果它只有在整除至少一個因子時才整除一個乘積；稱為準素理想，如果它整除一個乘積時，整除至少一個因子或每個因子的某個冪。對每個準素理想 \protect\Example{80}$\mathfrak q$，有且僅有一個相伴素理想 $\mathfrak p$，它是 $\mathfrak q$ 的因子，並且它的某個冪可被 $\mathfrak q$ 整除。存在作為最小公倍數的表示：\[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\] 這裡 $\mathfrak q$ 是最大準素分量；也就是說，每個 $\mathfrak q$ 都是準素的，但任意兩個 $\mathfrak q$ 的最小公倍數不是準素的。此外，可以不失一般性地假定沒有任何 $\mathfrak q$ 整除其餘者的最小公倍數，也就是沒有任何 $\mathfrak q$ 可以簡單地刪去；$\mathfrak p$ 是各個 $\mathfrak q$ 的相伴素理想。現在，雖說 $\mathfrak q$ 本身並非由 $\mathfrak a$ 唯一確定，但------這正是一個變量情形的類似物所在------它們的相伴素理想 $\mathfrak p$ 卻由它唯一確定；並且由於每個 $\mathfrak p$ 都是 $\mathfrak a$ 的一個因子，而反過來各 $\mathfrak p$ 的某個冪乘積可被 $\mathfrak a$ 整除，所以理想的零點同其相伴素理想的零點相一致。

II. \emph{為一個素理想 $\mathfrak p$ 構造零點域。} 按定義，模素理想的剩餘類組成一個沒有零因子的環；只要 $\mathfrak p$ 不同於單位理想，這個環就至少含有一個不同於零元素的元素。因此，通過形成商，可以把這個環擴張為 $\mathfrak p$ 的剩餘類域 $(\mathfrak K)$。總可以構造 $P$ 的一個擴張域 $\mathfrak K$，它同 $(\mathfrak K)$ 同構，並且成為 $\mathfrak p$ 的零點域；也就是說，$\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$，其中 $\alpha_1,\ldots,\alpha_n$ 表示 $\mathfrak p$ 的一個零點。這裡 $\mathfrak K$ 相對於 $P$ 的超越次數為 $k(0\leqq k<n)$，因而含有 $k$ 個相對於 $P$ 代數無關的元素；而任意 $(k+1)$ 個元素相對於 $P$ 都成為代數相關。反過來，每個位於 $P$ 的某個擴張域中、超越次數為 $k$ 的零點域，都同剩餘類域 $(\mathfrak K)$ 同構；因此，超越次數為 $k$ 的零點域和剩餘類域在抽象意義下是同一的。

III. \emph{在由 $\mathfrak p$ 確定的 Galois 擴張域中把 $\mathfrak p$ 的範數分解為線性因子。} 若把變量 $x_1,\ldots,x_n$ 看作由原變量 $y_1,\ldots,y_n$ 通過以不定元為係數的線性變換生成，則可把超越次數為 $k$ 的零點域 $\mathfrak K$ 看作 $P(x_{i+1},\ldots,x_n)$ 的有限代數擴張域（$(k=n-i)$）。於是可以轉到 \NFolio{25}{119}$\overline{\mathfrak K}$ 關於 $P(x_{i+1},\ldots,x_n)$ 的 Galois 擴張域；在其中，帶有零點 $\alpha_i$ 的素函數 $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ 分裂為線性因子。當回到原變量 $y$ 時，這個素函數 $P^{(i)}$ 起基本方程的作用；因為 $\alpha_i$ 等於基本型 $u_1\beta_1+\cdots+u_n\beta_n$，其中 $\beta$ 表示 $y$ 中的一個零點系，它代數地依賴於參數 $x_{i+1},\ldots,x_n$；於是線性因子的分解給出對所有零點的乘積。但素函數 $P^{(i)}$ 或其某個冪，也可以看作 $\mathfrak p$ 的範數 $N(\mathfrak p)$：這是通過把 $\mathfrak p$ 看成 $x_1,\ldots,x_{i-1}$ 的冪乘積中的線性型模，把 $P(x_{i+1},\ldots,x_n)$ 取作係數領域以代替 $P$，並把範數定義為所有初等因子的乘積來實現的------其中只有有限多個初等因子不同於單位。若係數領域 $P$ 是完美域，則總有 $N(\mathfrak p)$ 等於 $P^{(i)}$；若為非完美域，則範數可能成為 $P^{(i)}$ 的一個冪。

IV. \emph{原來理想的範數以及重數的意義。} 相應地，若把理想 $\mathfrak a$ 逐次看作 $x_1,\ldots,x_{i-1}$ 的冪乘積中的線性型模（$(i=1,2,\ldots n)$），則可以證明，在以 $P(x_{i+1},\ldots,x_n)$ 為基礎時，這個模每次只有有限多個不同於單位的初等因子；這是一個有限性條件，它是理想基存在的推論。每次這些有限多個初等因子的乘積給出個別範數；而範數 $N(\mathfrak a)$ 定義為所有個別範數的乘積。$N(\mathfrak a)$ 的最大準素因子 $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ 同 $\mathfrak a$ 的相伴素理想 $\mathfrak p$ 一一對應，並且對應方式為：$Q^{(i)}$ 成為 $P^{(i)}$ 的一個冪，其中 $P^{(i)}$（或在必要時 $P^{(i)}$ 的一個冪）表示 $\mathfrak p$ 的範數 $N(\mathfrak p)$。於是得到一個分解 \[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\] --其中在必要時，要用最高初等因子 $E(\mathfrak p)=P^{(i)}$ 代替 $N(\mathfrak p)$--這樣，按照 I、II、III，就為 $\mathfrak a$ 的所有零點完成了範數分解為線性因子。對應於 $\mathfrak a$ 的單個素理想 $\mathfrak p$ 的零點，其重數可以看作 $Q^{(i)}$ 的次數；這個次數可以解釋為相對於 $P(x_{i+1},\ldots,x_n)$ 線性無關的剩餘類個數。更確切地說，這裡涉及的是某些由 $\mathfrak p$ 和更高維數的素理想唯一確定的分解孤立分量的剩餘類：即 $(i-1)$ 級基本理想模由 $\mathfrak p$ 所確定的 $i$ \NFolio{25}{120}級基本理想分量所得的剩餘類；後一分量以 $\mathfrak p$ 以及所有更高維數的素理想為相伴素理想，而前一分量只以更高維數的素理想為相伴素理想。

若在這裡也轉到主理想，就得到\emph{一元情形的完整歸入}。這時，第 1 點所給出的分解------按照把 $a(x)$ 看作基多項式還是看作範數------分裂為兩個分開的分解：其一，是按 I 把主理想表示為最大準素分量的最小公倍數，在這裡這等於把它表示為素理想冪的乘積；其二，是按 IV 把範數分解為各個素理想範數的冪的乘積。按第 2 點構造零點域時，實際上涉及的是由 $p(x)$ 定義的素理想的零點域；而在第 3 點中被分解為線性因子的是範數。按第 4 點給出的重數定義被納入 IV 中給出的定義之下，因為零級基本理想等於單位理想，而一元情形中的一級基本理想已經等於理想本身。

\emph{歸入通常的消去理論}則由如下事實給出：理想的範數具有結式意義。在這種理解下，消去理論的舊問題因此成為多項式領域的理想論的一部分，而且正是這樣一部分：除了理想的分解定理之外，它還處理這些理想的範數分解以及兩種分解之間的聯繫。

\begin{center}
（1923 年 10 月 19 日收到。）
\end{center}

\PaperStart{26}{1924}{代數數域中理想論的抽象構造}\NFolio{26}{102}
\section*{26. 代數數域中理想論的抽象構造}

\begin{center}
J. Ber. d. DMV 33 (1924)，第 102 頁
\end{center}

4. E. Noether（哥廷根）：\emph{代數數域中理想論的抽象構造}

\protect\Example{14}\protect\Example{15}這裡給出了若干抽象性質；它們同代數數域中的理想論完全等價，因而刻畫出所有擁有這種理想論的環。這些環是具有單位元且無零因子的環，在其中雙鏈條件成立------每一條由理想組成的因子鏈都在有限步後中止，同樣，模每個不同於零理想的理想的每一條倍數鏈也都在有限步後中止------並且這些環相對於它們的分式域是代數整閉的。若去掉後一假設，則得到關於有限階中理想論的若干定理，其中一部分已見於 \protect\Example{109}\protect\Example{100}Dedekind（第 3 版），但未給出證明。

詳述將發表於 Mathematische Annalen。

\PaperStart{27}{1925}{理想論中的 Hilbert 數}\NFolio{27}{101}
\section*{27. 理想論中的 Hilbert 數}

\begin{center}
J. Ber. d. DMV 34 (1925)，第 101 頁
\end{center}

--- E. Noether：理想論中的 Hilbert 數。所謂 Hilbert 數，通常指同理想的剩餘類計數有關的那些數。Hilbert \protect\Example{7}本人在他的「特徵函數」中給出了一個函數；對於多項式領域的理想，這個函數從某個界限起給出線性無關剩餘類的精確數目。對於較低的次數，Macaulay 用一個生成函數補充了這個函數，而 Ostrowski 能夠將該生成函數顯式求值。不過，Macaulay 還給出了另一類數；事實證明，由於這類數可以抽象地加以把握，它們對於一般理想論最為本質。按照一般分解定理，只需對準素理想 $\mq$ 給出定義。這裡涉及的是相對於相伴素理想 $\mpideal$ 的剩餘類域而言線性無關的剩餘類數。這些數分解為若干子系統，每個子系統分別由 $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$ 的不可約分量數給出。第 $i$ 個子系統的數目，也可由一條從 $\mq/\mpideal^i$ 走向 $\mq/\mpideal^{i-1}$ 的合成列的項數來刻畫。總合成列及其 Hilbert 數，構成了在一般情形中------例如在一個代數數域的有限階中------不再有效的那種把準素理想表示為素理想冪的等價替代物。

\PaperStart{28}{1925}{群特徵標與理想論}\Example{38}\NFolio{28}{144}
\section*{28. 群特徵標與理想論}

\begin{center}
J. Ber. d. DMV 34 (1925)，第 144 頁
\end{center}

3. E. Noether（哥廷根）：\emph{群特徵標與理想論}

Frobenius 的群特徵標理論------也就是有限群表示的理論------被理解為一個完全可約環，即群環，的理想論。因此，一般地發展了完全可約環在加法分解下的同構定理；把它表示為直接不可分的單純理想的直和時，這種表示在同構意義下唯一，並且屬於同一個雙邊理想的不可分單邊理想彼此同構。因此，若把同構的理想合併為一類，則不同的不可分理想類的數目，正好等於雙邊不可分理想的數目。

專門化到超復量的完全可約系統------特別是群環------時，不可分理想類和不可約表示類彼此一一對應。進一步，雙邊不可分理想和特徵標相互對應；而一個雙邊理想的加法不可分分量的數目，等於這些不可分理想的秩。這樣，Frobenius 理論就被納入了這一框架。

詳述將發表於 Math. Ann.

\PaperStart{29}{1926}{特徵為 p 的有限線性群的不變量的有限性定理}\NFolio{29}{28}
\section*{29. 特徵為 $p$ 的有限線性群的不變量的有限性定理}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926，第 28--35 頁
\end{center}

\setcounter{footnote}{0}

\begin{center}
作者\\[0.5em]
\textbf{埃米·諾特}（哥廷根）\\[1em]
由 R. Courant 在 1926 年 7 月 30 日的會議上提交。
\end{center}

下面證明：有限線性代換群不變量的著名有限性定理\PairedNote{\Here-p29-p28-n1}{1)}{關於一個初等的有限性證明，參見 E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916), 第 89--92 頁.} 在把通常的數域改為任意域作為係數領域時仍然成立------因而尤其適用於特徵為 $p$ 的域。\PairedNote{\Here-p29-p28-n2}{2)}{關於域論概念，參見 E. Steinitz, Algebraische Theorie der Körper. J. f. M., 137 (1910), 第 167--309 頁。特徵見 §\,4，根域見 §\,12，分式域見 §\,3。} 不過，一旦群的階可被 $p$ 整除，已知的有限性證明便失效；必須引入更深的算術事實，也就是下面這個此前只在特徵零情形已知的

\emph{有限性判別準則}\PairedNote{\Here-p29-p28-n3}{3)}{參見 E. Noether, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver. 32 (1923), 第 177--184 頁, 第 3 段, 定理 4 以及那裡列出的文獻。在該判別準則的最後一句中，誤寫為「關於 $\mathfrak R$ 的模基」（整量的基本系），而不是「關於 $\mathfrak R$ 的某個子環」。}：一個由多項式------更一般地，由有理函數------構成、係數取自一個域的整環 $\mathfrak J$，當且僅當 $\mathfrak J$ 中含有一個有限子環 $\mathfrak R$，使得 $\mathfrak J$ 代數整地依賴於 $\mathfrak R$ 時，是有限的。於是 $\mathfrak R$ 的每一個整性基，都可由 $\mathfrak J$ 關於 $\mathfrak R$ 的某個子環的一個模基補充為 $\mathfrak J$ 的一個整性基。

這個判別準則------它本身也有獨立的意義------依賴於有理基的存在，以及這樣一個事實：在過渡到一個有限擴張的整量時，因子鏈條件仍然成立。第二個定理已由 \NFolio{29}{29}\protect\Example{101}Artin 和 v. d. Waerden 在前一篇札記中對任意特徵證明，不過只是在原來的領域滿足某種有限性前提時；在有限群情形中這個前提成立（根環給出一個有限擴張）。對於有理基的存在，我給出一個以任意域為係數領域都有效的證明；由此便能在上述限制下證明有限性判別準則。

對於有限群的不變量，有限性判別準則之所以滿足，依據的是對稱函數原理。然而，在特徵零情形，Galois 預解式的係數已經給出整性基；而在一般情形，它們只生成有限性判別準則所要求的有限子環。由這個有限子環的存在，按同樣的推理可推出「相對」不變量和「模」不變量的有限性。

這裡考察的不變量，作為特殊情形，包括 Dickson 及其學派\PairedNote{\Here-p29-p29-n1}{1)}{參見 Dickson, On Invariants and the theory of Numbers. The Madison Colloquium 1913。較新的文獻見此後出版的 Transactions of the American Mathematical Society 各卷。} 所處理的「模 $p$ 射影不變量」。在這裡，有限性定理此前雖已對模不變量成立，卻尚未對一般的「形式」不變量得到證明。

\subsection*{§\,1. 有限性判別準則}

1. \emph{有理基存在定理。第一種表述：}由 $n$ 個不定元的有理函數組成、係數來自一個域 \(\mathsf{P}\) 的每個系統 $S$，都有一個\emph{有限有理基}；也就是說，系統中存在有限多個函數，使得系統中的每個函數都能用這有限多個函數以 $\mathsf{P}$ 中的係數有理地表示。

\emph{第二種表述：}設 $\mathfrak K$ \protect\Example{112}是 $\mathsf{P}$ 與 $\mathsf{P}(x_1,\ldots,x_n)$ 之間的一箇中間域------其中 $x_1,\ldots,x_n$ 表示不定元------且超越次數為 \protect\Example{103}$t\leqq n$；設 $y_1,\ldots,y_t$ 是 $\mathfrak K$ 中的一個不可約組\PairedNote{\Here-p29-p29-n2}{2)}{按 Steinitz 的說法，一個組稱為不可約，是指它由代數無關函數組成。一個組稱為超越次數為 $t$，是指它至少含有一個由 $t$ 個元素組成的不可約組，但不含有元素更多的不可約組。關於下面使用的不可約組的簡單定理，參見 Steinitz, §\,22。}。那麼 $\mathfrak K$ 是 $\mathsf{P}(y_1,\ldots,y_t)$ 的\emph{有限}代數擴張。

這兩種表述事實上等價。只需對所有中間域證明有理基的存在即可；因為由一個系統 $S$ \NFolio{29}{30}導出的域是這樣一箇中間域 $\mathfrak K$，而它的有理基立即給出 $S$ 的有理基，這是因為 $\mathfrak K$ 的每個元素都是 $S$ 中有限多個函數的有理組合。另一方面，由第二種表述可知，$\mathfrak K$ 中任意一個不可約組 $y_1,\ldots,y_t$，再加上表徵 $\mathfrak K$ 為 $\mathsf{P}(y_1,\ldots,y_t)$ 有限擴張的有限多個函數，就給出這樣一個有理基。反過來，如果按第一種表述給出了 $\mathfrak K$ 的一個有理基，那麼按超越次數的定義，每個基元素都必定代數依賴於 $\mathsf{P}(y_1,\ldots,y_t)$；於是 $\mathfrak K$ 就由此被表徵為 $\mathsf{P}(y_1,\ldots,y_t)$ 的有限代數擴張。

下面在\emph{第二種表述}下證明該定理。先設 $\mathfrak K$ 與 $\mathsf{P}(x_1,\ldots,x_n)$ 具有相同的超越次數 $n$；設 $y_1,\ldots,y_n$ 是 $\mathfrak K$ 中的一個不可約組，因而也是 $\mathsf{P}(x_1,\ldots,x_n)$ 中的一個不可約組。由於 $y_1,\ldots,y_n$ 的超越次數為 $n$，每個 $x_i$ 都在 $\mathsf{P}(y_1,\ldots,y_n)$ 上代數；所以 $\mathsf{P}(x_1,\ldots,x_n)$，從而其中間域 $\mathfrak K$，成為 $\mathsf{P}(y_1,\ldots,y_n)$ 的有限代數擴張。

現在設 $t<n$；將 $x$ 的編號選定，使得 $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ 構成 $\mathsf{P}(x_1,\ldots,x_n)$ 中的一個不可約組。於是 $x_{t+1},\ldots,x_n$ 關於 $\mathsf{P}(y_1,\ldots,y_t)$ 不可約，並且由代數依賴的傳遞律，也關於 $\mathfrak K$ 以及 $\mathsf{P}(y_1,\ldots,y_t)$ 與 $\mathfrak K$ 之間的每個中間域 $\mathfrak M$ 不可約。這就是說，$\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$ 以及 $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$，分別成為 $\mathfrak K$ 以及 $\mathfrak M$ 的純超越擴張；因而 $\overline{\mathfrak K}$ 中每個不屬於 $\mathfrak K$ 的元素都關於 $\mathfrak K$ 超越，同樣，$\overline{\mathfrak M}$ 中每個不屬於 $\mathfrak M$ 的元素都關於 $\mathfrak M$ 超越。再令 $\overline{\mathsf{P}}$ 等於純超越擴張 $\mathsf{P}(x_{t+1},\ldots,x_n)$；於是 $y_1,\ldots,y_t$ 關於 $\overline{\mathsf{P}}$ 不可約。

現在，把 $\overline{\mathsf{P}}$ 作為係數領域，就可以把證明歸結到上面已經處理過的情形。由 $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$ \PairedNote{\Here-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ 表示：$\mathsf{P}$ 包含在 $\mathfrak K$ 中，因而是 $\mathfrak K$ 的子域。} 可推出 $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$ 其中 $\overline{\mathfrak K}$ 關於 $\overline{\mathsf{P}}$ 的超越次數為 $t$，與 $\overline{\mathsf{P}}(x_1,\ldots,x_t)$ 相同。因此，$\overline{\mathfrak K}$ 以 $\overline{\mathsf{P}}$ 為係數領域，有一個有限有理基，記為 $y_1,\ldots,y_t; z_1,\ldots,z_s$。這裡 $z$ 可以選自 $\mathfrak K$，因為 $\overline{\mathfrak K}$ 是 $\mathfrak K$ 與 $\overline{\mathsf{P}}$ 的合成域。還需證明 $\mathfrak K$ 等於 $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$。$\mathfrak M$ 是 $\mathsf{P}(y_1,\ldots,y_t)$ 與 $\mathfrak K$ 之間的一箇中間域；所以 $\mathfrak K$ 的每個元素都關於 \NFolio{29}{31}$\mathfrak M$ 代數。另一方面，$\overline{\mathfrak M}$ 等於 $\overline{\mathfrak K}$，因而 $\mathfrak K$ 包含在 $\overline{\mathfrak M}$ 中。於是 $\mathfrak K$ 成為 $\mathfrak M$ 與 $\overline{\mathfrak M}$ 之間的中間域；又由於 $\overline{\mathfrak M}$ 中每個不屬於 $\mathfrak M$ 的元素都關於 $\mathfrak M$ 超越，所以 $\mathfrak K$ 必然與 $\mathfrak M$ 相同。

\emph{推論：}若 $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$，並且 $\mathfrak L$ 關於 $\mathfrak K$ 代數，則 $\mathfrak L$ 是\emph{\(\mathfrak K\) 的有限代數擴張}。因為 $\mathfrak L$ 的一個有理基中的每個元素於是都關於 $\mathfrak K$ 代數；從而 $\mathfrak L$ 被表徵為 $\mathfrak K$ 的有限擴張。

2. \emph{有限性判別準則的證明。}這個條件顯然是必要的；因為如果 $\mathfrak J$ \protect\Example{49}是有限整環，那麼 $\mathfrak J$ 本身就可看作判別準則中出現的有限子環 $\mathfrak R$。

若係數域具有特徵 $p$，這個條件在\emph{根域 \(\mathsf{P}^{1/p}\) 是係數域的有限擴張這一前提}\PairedNote{\Here-p29-p31-n1}{1)}{見第 28 頁腳註 2。} 下是充分的；而在特徵零情形，不需要任何限制性前提。為了證明這一點，需要證明 $\mathfrak J$ 關於 $\mathfrak R$ 的某個子環有一個有限模基。

令 $\mathfrak K$ 表示 $\mathfrak R$ 的分式域\hyperlink{\Here-p29-p31-n1}{\srcfnmark{1)}}，令 $\mathfrak L$ 表示 $\mathfrak J$ 的分式域。這些分式域存在，因為這裡所涉及的是無零因子環；並且有 $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$ 因此，由 1. 下的推論，$\mathfrak L$ 是 $\mathfrak K$ 的\emph{有限}代數擴張域；又按假設，$\mathfrak J$ 中每個元素都在 $\mathfrak R$ 上整，於是 $\mathfrak J$ 是由 $\mathfrak L$ 中所有在 $\mathfrak R$ 上整的元素組成的環 $\mathfrak S$ 的子環。但是，由於並未假設 $\mathfrak R$ 在 $\mathfrak K$ 中整閉，有限擴張下因子鏈條件仍成立這一事實不能直接引用。必須先過渡到 $\mathfrak R$ 的一個同樣有限的子環 $\mathfrak T$，使得這種整閉性成立。

先假設係數領域 $\mathsf{P}$ 含有無窮多個元素。那麼可從 $\mathfrak R$ 中選出一個不可約組 $g_1(x),\ldots,g_t(x)$，使得 $\mathfrak R$，從而 $\mathfrak J$，在 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$ 上整。事實上，設 $f_1(x),\ldots,f_k(x)$ 是按假設存在的 $\mathfrak R$ \NFolio{29}{32}的整性基；若它們不構成不可約組，則在必要地重新編號之後，設 $F(f_k;f_1,\ldots,f_{k-1})=0$ 是 $f_k$ 所滿足的一個關係。若把 $f_1,\ldots,f_{k-1}$ 替換為 \[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\] 則當 $t_i$ 取為不定元時，$f_k$，從而也包括 $f_1,\ldots,f_{k-1}$，都在這些新函數上整；由於 $\mathsf{P}$ 有無窮多個元素，可把 $t_i$ 特殊化為 $\mathsf{P}$ 中的元素，使這種整依賴保持。於是經過有限多步，並利用整依賴的傳遞律，就得到所求的環 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{\Here-p29-p32-n1}{1)}{參見 Hilbert, Über die vollen Invariantensysteme, §\,1. Math. Ann. 42 (1893), 第 313--373 頁.}。此時 $\mathfrak L$ 是 $\mathfrak T$ 的分式域 $\mathsf{P}(g_1(x),\ldots,g_t(x))$ 的有限擴張域，而由 $\mathfrak L$ 中所有在 $\mathfrak R$ 上整的元素組成的環 $\mathfrak S$，與由 $\mathfrak L$ 中所有在 $\mathfrak T$ 上整的元素組成的環相同。

在 $\mathfrak T$ 中，因子鏈條件對所有理想的系統成立，並且 $\mathfrak T$ 在其分式域中整閉；二者都因為 $\mathfrak T$ 同構於 $t$ 個不定元的多項式領域。由 $\mathsf{P}^{1/p}$ 關於 $\mathsf{P}$ 有限這一假設，還可推出 $\mathfrak T^{1/p}$ 關於 $\mathfrak T$ 有限\PairedNote{\Here-p29-p32-n2}{2)}{參見引言中引用的 Artin--v. d. Waerden 札記。}。因此，在 $\mathfrak S$ 中，因子鏈條件對所有 $\mathfrak T$-模的系統成立；特別地，$\mathfrak J$ 作為 $\mathfrak S$ 中包含 $\mathfrak T$ 的一個子環，有一個有限 $\mathfrak T$-模基\hyperlink{\Here-p29-p32-n2}{\srcfnmark{2)}}。此外，如果 $\mathfrak L$ 是 $\mathsf{P}(g_1(x),\ldots,g_t(x))$ 的第一類擴張，則 $\mathfrak J$ 的有限 $\mathfrak T$-模基的存在不再需要對係數領域 $\mathsf{P}$ 作任何限制性前提；因此特別是在 $\mathsf{P}$ 具有特徵零時總是成立。\PairedNote{\Here-p29-p32-n3}{3)}{例如參見 E. Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, §\,3. Math. Ann. 96 (1926), 第 26--61 頁.}

設 $h_1(x),\ldots,h_s(x)$ 是 $\mathfrak J$ 的一個 $\mathfrak T$-模基；那麼對 $\mathfrak J$ 中任意 $f(x)$ 的表示 $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$（其中 $A$ 作為 $\mathfrak T$ 的元素，表示 $g$ 中的多項式）表明，$g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ 構成所求的整性基。

若域 $\mathsf{P}$ 只含有有限多個元素，那麼通過添加一個不定元 $u$------也就是一個關於 $\mathfrak J$ 超越的元素------所得的域 $\mathsf{P}(u)$ 仍含有無窮多個元素。因此，環 $\mathfrak J(u)$ \protect\Example{48}以 $\mathsf{P}(u)$ 為係數領域有一個有限整性基；並且由於 $\mathfrak J(u)$ 是 $\mathfrak J$ 與 $\mathsf{P}(u)$ \NFolio{29}{33}的合成環，這個基可以通過按 $u$ 的冪分解而從 $\mathfrak J$ 中選出，不過 $\mathfrak J$ 的基元素 $g_i$ 現在將不再構成不可約組。這樣，$\mathfrak T$ 中每個多項式 $f(x)$ 都有一個表示 $C(u)f(x)=G(u,g_i,h_i)$ 其中 $C(u)$ 表示 $\mathsf{P}[u]$ 中一個非零多項式，而 $G$ 關於 $u,g_i,h_i$ 是整的。比較 $u$ 的某個適當冪的係數，就表明 $g_i(x)$ 與 $h_i(x)$ 給出 $\mathfrak J$ 的一個整性基。於是\emph{有限性判別準則已在一般情形中得到證明}。

\subsection*{§\,2. 不變量的有限性}

1. 所謂\emph{特徵為 \(p\) 的有限線性群}，是指由 $h$ 個線性代換 $A_1,\ldots,A_h$ 組成的一個群 $\mathfrak H$，這些代換的行列式非零，且係數來自特徵為 $p$ 的一個域 $\mathsf{P}$。這裡 $A_k$ 表示線性代換 \[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n
\] 或者簡記為 $(x^{(k)})=A_k(x)$。群 $\mathfrak H$ 因而把帶有元素 $x_1,\ldots,x_n$ 的組 $(x)$ 變為帶有元素 $x_1^{(k)},\ldots,x_n^{(k)}$ 的各組 $(x^{(k)})$。由於 $A_1,\ldots,A_h$ 中必須包含恆等變換，各組 $(x^{(k)})$ 中也包含組 $(x)$。

所謂該群的一個\emph{整有理（絕對）不變量}，是指 $x_1,\ldots,x_n$ 的一個這樣的整有理函數------係數來自 $\mathsf{P}$\PairedNote{\Here-p29-p33-n1}{1)}{這並不限制一般性，因為任意一個係數來自某個特徵為 $p$ 的域的不變量------為了定義這些不變量，該域必須與 $\mathsf{P}$ 有一個共同的包域------都可以線性地分解為有限多個係數來自 $\mathsf{P}$ 的不變量。一般情形中，只需把係數表示為關於 $\mathsf{P}$ 線性無關的那些係數；於是，不變性就在這些獨立係數中恆等地成立。}------它在應用 $A_1,\ldots,A_h$ 時恆等地保持不變。因此，各組 $(x^{(k)})$ 的所有對稱函數------係數來自 $\mathsf{P}$------都屬於這些不變量。反過來，對每一個這樣的不變量都有 \[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{或}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\] 由此可知，在群的階 $h$ 不被特徵整除的情形------因而特別是在特徵零情形------各組 $(x^{(k)})$ \NFolio{29}{34}的、係數來自 $\mathsf{P}$ 的對稱函數已經窮盡所有不變量。由於這些對稱函數有一個有限整性基，在這種情形下有限性證明就完成了；同時，整性基給出為 Galois 預解式\PairedNote{\Here-p29-p34-n1}{1)}{見第 28 頁腳註 1。} 的係數系統 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$：\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. 在 $h$ 能被 $p$ 整除的情形，並不必然每個群不變量都是各組 $(x^{(k)})$ 的對稱函數，因為現在不能再由 $h\cdot f(x)$ 推出 $f(x)$。但是，由有限多個不變量 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$------即 Galois 預解式的係數------導出的環 $\mathfrak R$，構成所有不變量的系統 $\mathfrak J$ 的一個有限子環；還需證明，$\mathfrak J$ 關於 $\mathfrak R$ 滿足有限性判別準則的前提。

首先，不失一般性\PairedNote{\Here-p29-p34-n2}{2)}{見第 33 頁腳註。}，可把由全部代換系數 $a_{\mu\nu}^{(k)}$ 導出的 $\mathsf{P}$ 的子域 $\overline{\mathsf{P}}$ 作為係數領域。這個由有限多個元素導出的域，是由向素域添加有限多個代數元素或超越元素而得到的；並且由於素域是完美的，遂有 $\overline{\mathsf{P}}^{1/p}$ 關於 $\overline{\mathsf{P}}$ 有限。\PairedNote{\Here-p29-p34-n3}{3)}{見第 32 頁腳註 2。}

還要證明 $\mathfrak J$ 在 $\mathfrak R$ 上整。按 1.，在 $h$ 個組 $x^{(k)}$ 中也出現原來的 $x_1,\ldots,x_n$；因此，當 $z=u_1x_1+\cdots+u_nx_n$ 時，Galois 預解式 $\Phi(z,u)$ 關於 $u$ 恆等為零。每次把除 $u_i$（令它等於單位）外的所有 $u$ 特殊化為零，就得到一個關係 \[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\] 它表明每個 $x_i$ 都在 $\mathfrak R$ 上整。於是對於 $x$ 中任意多項式也同樣成立；特別地，$\mathfrak J$ 在 $\mathfrak R$ 上整。因此有限性判別準則的前提滿足，\emph{不變量的有限性得證}。

3. 還應指出，同樣的推理給出\emph{相對不變量與模不變量的有限性}。一個多項式 $f(x)$ 稱為該群的\emph{相對不變量}，如果所有 \NFolio{29}{35}$f(x^{(k)})$ 與 $f(x)$ 都只相差一個取自 $\overline{\mathsf{P}}$ 的非零因子。絕對不變量的系統------特別是由 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ 導出的環 $\mathfrak R$------因而構成由所有相對不變量導出的環的一個有限子環；並且如上所述，關於 $\mathfrak R$ 的有限性判別準則前提滿足。

一個多項式 $f(x)$ 稱為該群的\emph{模不變量}，如果對於取自 $\overline{\mathsf{P}}$ 的每個特殊值系 $x_1=\alpha_1,\ldots,x_n=\alpha_n$，$f(x)$ 都等於 $f(x^{(k)})$。每個絕對不變量同時也是模不變量；但如果 $\overline{\mathsf{P}}$ 只含有有限多個元素，反過來則未必成立。在這裡，關於由 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ 導出的子環 $\mathfrak R$，有限性判別準則的前提同樣滿足。

\PaperStart{30}{1927}{代數數域與代數函數域中理想論的抽象構造}\NFolio{30}{26}

\section*{30. 代數數域與代數函數域中理想論的抽象構造}
\noindent\emph{Math. Ann. 96 (1927)，第 26--61 頁}

\setcounter{footnote}{0}

\begin{center}
作者\\[0.5em]
埃米·諾特（哥廷根）
\end{center}

\protect\Example{111}下面給出所有這些環的一個抽象刻畫：它們的理想論同代數數域中全體整量的理想論一致；也就是說，它們的理想都能唯一地表示為素理想的冪的乘積。屬於這些環的最著名例子，還包括一個不定元的代數函數域中全體整量的環；更一般地，當有多個不定元時，只要同 \protect\Example{28}Kronecker \protect\Example{83}一樣限制在最高維數的理想上，也就是過渡到某個分式環，即泛函領域，也屬於這種情形。

對於作為基礎的交換環，與這個理想論完全等價的公理如下：\footnote{關於理想論基本概念的定義，可參見 E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 第 24--66 頁（下文引用為 Idealtheorie）。順便說，最本質的概念也會在本文中，特別是在 §§\,1, 4, 5 中，作簡短表述。為求完整，其中也收入了一些對本文直接目的並非必要的內容。}

\begin{description}
\item{[}I. 因子鏈條件：] 每一條由理想組成的鏈，只要其中每個理想都是前一理想的真因子，就在有限步後中止；換言之，對每條由理想組成的因子鏈，都有一個指標，從該指標起所有理想都相等。
\item{[}II. 模每個不同於零理想的理想的倍數鏈條件：] 每一條由理想組成的鏈------其所有理想都是某個固定的、不同於零理想的理想的因子------只要其中每個理想都是前一理想的真倍數，就在有限步後中止。
\item{[}III.] 乘法單位元的存在。
\item{[}IV.] 無零因子的環。
\item{[}V. \protect\Example{82}分式域中的整閉性：] \protect\Example{31}分式域中每個關於該環為整的元素都屬於該環。
\end{description}

\NFolio{30}{27}從這些公理出發，我一步一步發展出限制越來越強的理想論，直到得到所要求的那個理想論；反過來，我也證明，在那裡所有這些公理事實上都滿足。

由因子鏈條件 I 可推出，正如我（Idealtheorie §\,4）已經證明的，一個理想可以表示為有限多個屬於不同素理想的準素理想的最小公倍數。我在這裡簡短重複這個證明（§\,6），因為使用理想商的概念可以使它簡化，並且因為我要更正一個疏漏：原來的證明在某處使用了並未假設的乘法單位元的存在。\footnote{P. Urysohn 提醒我注意到這個疏漏；不過我對證明所作的修改比這裡給出的版本稍繁。這裡的版本出自 E. Artin。他早先已經自行補上了這個缺口，並且也獨立於我想到了用理想商作簡化。--另一個簡化避免了引入「約化表示」；我取自 W. Krull 的一個相關問題：Algebraische Theorie der Ringe III, Math. Ann. 92 (1924), 第 181--213 頁, 定理 I。}

倍數鏈條件的假設導致（§\,7）這樣的結果：在模每個不同於零理想的理想所得的剩餘類環中，除包含所有元素的單位理想外，一個素理想不能有真因子。由此，這些理想的準素分量就唯一確定，但屬於單位理想的那些除外。這個結果以稍弱的形式已見於 Masazo Sono；\footnote{On the Reduction of Ideals. Memoirs of the College of Science, Kyoto University, Series A, 7 (1924), 第 191--204 頁。} 他假設剩餘類環中存在合成列，這同該環中的「雙鏈條件」等價；我在最後（§\,10）會簡短說明這一點。所謂雙鏈條件，我指的是因子鏈條件和倍數鏈條件同時成立，並且不再限制於不同於零理想的理想。

若再滿足公理 III--單位元的存在------則單位理想不會作為相伴素理想出現；因此準素分量唯一確定；它們兩兩互素，而且它們的最小公倍數等於它們的乘積。公理 I, II, III 對代數數域的所有有限階都成立；在這裡，Dedekind（Dirichlet--Dedekind, Zahlentheorie, 第 3 版，第 11 補篇，§\,172）雖未給出完全展開的證明，卻已經陳述了把一個理想唯一表示為兩兩互素的同類理想（準素分量）的乘積。

由假設 IV--無零因子出現------可知，一個不同於零理想和單位理想的理想的各個不同冪全都彼此不同，並且分式域存在。\par 若最後還滿足公理 V，即分式域中的整閉性，那麼準素理想------由於 \NFolio{30}{28}IV 已唯一確定------成為素理想的冪，由此得到通常的分解定理（§\,8）。後一個證明依賴於一個由整閉性推出的結論；在數域情形，這個結論已由 Dedekind（第 3 版，§\,172）得出：可以把一個真分式元素表示為整的元素之商，使得分子的平方也不能被分母整除。在後來的敘述中，取代這個結論的------同樣作為整閉性的後果------是遠不如它透明的一般化 Gauss 定理，或相應的、斷言更多一些的模定理；這些定理在應用時都預設基元素，而這裡則直接用理想本身來工作。

在逆命題中（§\,9），不同於公理 V 的各公理幾乎直接得出；而 V 則來自如下證明：真分式元素總能表示成一種形式，使得分子的任何冪都不能被分母整除，這因而是對原先由 V \protect\Example{41}得出的結論的加強。不過，這個證明只有在從理想表示推出通常結論之後才完成：也就是模某個固定理想的主理想表示，以及分式理想的理論，即域中的理想商理論。由素理想冪表示推出整閉性這一事實，也已經為 Dedekind 所知，正如第 3 版 §\,172 第 522 頁下方的一條註記所顯示的。

公理 I 至 V 表明，通常彼此不同的四種分解------分解為最小的兩兩互素理想、互相相對素的理想、最大準素分量以及不可約理想------在這裡相互重合；反過來，由這種重合以及公理 I--IV 可推出整閉性。對於帶有零因子的環，即使其餘公理滿足------其中 V 應定義為分式環中的整閉性------也未必推出這些分解相互重合；有限階按某些理想所得剩餘類環的例子說明了這一點（§\,9）。

在 §\,1 中，我概述關於一個環為整的量的理論，一直到 Dedekind 從整閉性得出的結論。在 §\,2 \NFolio{30}{29}中，我說明鏈條件如何從環轉移到由線性型構成的模，其中這個環作為係數領域和乘子領域。\footnote{這種模定理的形式出自 Prüfer（Neue Begründung der algebraischen Zahlentheorie, §\,2, Math. Ann. 94 (1924), 第 198--243 頁），並且比通常的基定理轉移更透明。} 由此我得出（§\,3）這樣的結論：當過渡到一個（第一類）代數擴張域的整量時，公理 I 至 IV 對每個階都保持有效；而對於由全體整量組成的階，V 也成立。這個事實------對於代數數域當然已知------使開頭提到的函數域可以歸入這裡；特別是，由於可以簡單地證明由多個不定元的整係數多項式導出的泛函領域滿足這些公理，Kronecker 的理想論也就被完全納入。\footnote{差別只在判別式定理處出現，因為泛函領域按一個素數所得的剩餘類環會成為一個不完美域，從而可能出現第二類擴張。}

隨後發展的理想論並不預設這些僅用於歸類的 §§\,2 和 3。在 §\,4 和 §\,5 中，將給出獨立於公理 I 至 V 的基礎；這樣就比原來的奠基更清楚地顯示出，理論的哪些部分不依賴有限性假設。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 1.\par}
\vspace{0.35em}
{\bfseries\large 整量理論。\par}
\end{center}\nopagebreak[4]

設給定一個交換環\footnote{眾所周知，一個環是在一個集合中給出一個等號關係，並再給出兩個滿足通常法則的運算------加法和乘法------時定義的：加法是結合的、交換的並且可唯一逆轉；乘法是結合的------若所論為交換環則還交換------並且對加法滿足分配律。\par 如果作為基礎的等號定義不是集合論意義上的同一，那麼，為了在每個子系統中保持同一個等號定義，這樣的子系統（子環、模、理想）除了含有某個元素外，還必須含有所有同它相等的元素。同樣，在每個擴張中，必須假設新的等號定義包含舊的等號定義。\par 諸如「有限多個元素」「唯一對應」等概念，都按這個等號定義來理解；例如，「有且只有一個元素」就是指在相等意義下只有一個元素。順便說，始終可以從等號過渡到集合論意義上的同一：把相等的元素歸入一個類，並把這些類作為新元素。\par 這裡關於等號定義的說明出自 R. Hölzer。} $\mT$，它\emph{無零因子}，並具有\emph{乘法單位元 $e$}（公理 III 和 IV）；在 $\mT$ 中選定一個固定的、含有單位元的\emph{子環} $\mR$。模、階、整這些概念以下始終相對於這個固定環 \NFolio{30}{30}$\mR$；為簡短起見，後面在記號中將省略這一點。\footnote{如果允許零因子，並且代之以在 $\mR$ 中假設因子鏈條件，整量理論仍然成立；按 §\,2，這也使下面引理的證明成為可能。不過，整量理論的這種形式後面並不使用，所以只在腳註中指出。所討論的一切定義在零因子存在時仍然保持；如所熟知且容易看出，多數定義還需要更弱的前提。不能保持的是 Dedekind 的表述：「一個數若有一個包絡，就是整的。」因為在零因子出現時，兩個有限模的商未必仍然有限；所以這裡階是直接定義的，而不是作為模商定義的。} 屬於 $\mR$ 的元素用拉丁字母表示，$\mT$ 中一般元素用希臘字母表示。

1. $\mT$ 中元素的一個系統 $\mM$，照通常說法稱為 \emph{$\mR$-模}--簡稱\emph{模}--如果它隨兩個元素 $\alpha$ 與 $\beta$ 一起也含有它們的差，並且隨 $\alpha$ 一起也含有 $r\alpha$，這裡 $r$ 表示 $\mR$ 中任意元素。若 $\mM$ 的每個元素也包含在 $\mN$ 中，則稱 $\mM$ 可被 $\mN$ 整除，記作 $
        \mM\equiv 0(\mN)
$ 並稱 $\mM$ 為倍數，$\mN$ 為因子。其元素全都屬於 $\mR$ 的 $\mR$-模，稱為 $\mR$ 中的\emph{理想}。

顯然，$\mT$ 中任意多個模的交------最小公倍數 $[\ldots\mM_i\ldots]$--仍是一個模；同樣，$\mT$ 本身也是模。因此，由 $\mT$ 中任意元素系統 $\Sigma$ \emph{導出的模}唯一存在，它就是所有包含 $\Sigma$ 的模的交。任意一個模系統的和------最大公因子 $(\ldots\mM_i\ldots)$--是由它們的並集導出的模。兩個模的積 $\mM\mN$ 定義為由所有元素 $\mu\nu$ 導出的模，其中 $\mu$ 遍歷 $\mM$ 的全部元素，$\nu$ 遍歷 $\mN$ 的全部元素。因此積滿足結合律和交換律，因為環元素滿足這些律。由 $\mT$ 中的分配律，還可得到模的分配律 $
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots)
$ 因為正是按 $\mT$ 中的這個分配律，左右兩邊都是由所有元素 $\mu_i\alpha$ 導出的模。

由於 $\mR$ 本身是一個模，$\mR$ 是乘子領域這一條件可表示為 $\mR\mM\equiv0(\mM)$。又由於按假設 $\mR$ 含有單位元，也有 $\mM\equiv0(\mR\mM)$，從而 $\mM=\mR\mM$。

若至少存在一個由\emph{有限多個}元素組成的系統 $\Sigma$，使得 $\mM$ 由它導出，則稱模 $\mM$ 為\emph{有限}的；$\Sigma$ 的元素 $\mu_1,\ldots,\mu_r$ 稱為 $
        \mM=(\mu_1,\ldots,\mu_r)
$ \NFolio{30}{31}的一個模基。兩個有限模------因而有限多個有限模------的和與積仍然有限，因為它們分別由基元素的並集和基元素的乘積導出。後一事實來自如下表示：$\mM$ 中所有元素 $\mu$ 都可用基表示為 $r_1\mu_1+\ldots+r_k\mu_k$\footnote{若 $\mR$ 不含單位元，則基表示具有 $r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$ 的形式；其中整數 $n$ 不是環元素，而是重複加法或減法的符號。}，並且來自 $\mT$ 中乘法的交換律。這兩點在這裡都是第一次使用。

2. $\mT$ 中一個含有 $\mR$ 的擴張環------也就是說，包含 $\mR$ 的所有元素------稱為一個 \emph{$\mR$-階}，簡稱\emph{階}。$\mT$ 中任意多個階的交仍是一個階，$\mT$ 也同樣是階；因此，由 $\mT$ 中元素的任意系統 $\Sigma$ 導出的階唯一存在。階的和與積可相應地像模那樣定義；特別地，對每個階都有 $\mO^2=\mO$。

每個階同時也是 $\mR$-模；若一個階是有限模，則稱它為有限階。由於和與積通過形成模和、模積而產生，由 1. 知有限階的和與積仍是有限階；並且有\emph{傳遞律}：若 $\mA$ 是有限 $\mR$-階，$\mB$ 是有限 $\mA$-階，則 $\mB$ 也是有限 $\mR$-階。因為 $\mB$ 同時成為 $\mR$-階，從而成為 $\mR$-模。若 $\alpha_1,\ldots,\alpha_r$ 構成 $\mA$ 關於 $\mR$ 的一個模基，$\beta_1,\ldots,\beta_s$ 構成 $\mB$ 關於 $\mA$ 的一個模基，那麼顯然所有乘積 $\alpha_i\beta_k$ 構成 $\mB$ 關於 $\mR$ 的一個模基。

3. $\mT$ 中一個元素 $\alpha$ 稱為\emph{關於} $\mR$ \emph{整的}，簡稱\emph{整的}，如果\emph{由 $\alpha$ 導出的階 $\mR_\alpha$ 是有限的}；換言之，如果模 $
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
$ 的因子鏈在有限步後中止，$\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$。這個定義還允許在 4. 中使用的\emph{第二種表述}：$\mT$ 中元素 $\alpha$ 稱為\emph{整的}，如果至少存在一個不同於零模的主模 $\mC$--即 $\mC$ 由\emph{一個}元素 $\gamma\ne0$ 導出------使得階 $\mR_\alpha$ 與 $\mC$ 的積成為一個有限模；換言之，使得模鏈 $\mC\mA_\mu$ 在有限步後中止。\footnote{如果 $\mR$ 中允許零因子，則必須要求存在一個正則主模；也就是說，必須假設 $\gamma$ 為非零因子，即正則元素；對於無零因子的環，這就歸結為 $\gamma\ne0$。}

最後，這個定義也同\emph{通常的表述}相同：$\mT$ 中元素 $\alpha$ 稱為整，如果它至少滿足一個方程 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ 其中 $r$ 為 $\mR$ 中元素。

這些不同定義事實上相同。因為 $\mR_\alpha$ 同由 $\alpha$ 的所有冪導出的模一致，所以在 \NFolio{30}{32}$\mR_\alpha$ 有限時，總可從這些冪中選取一個模基。如果這樣一個基例如由 $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$ 給出，那麼這意味著 $\mA_\mu$ 的鏈在 $\mA_n$ 處中止；反過來，由 $\mA_n=\mA_{n+\nu}\ldots$ 可得到這個基。而 $\mA_\mu$ 的鏈中止，也同方程 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ 的成立相同。若 $\mR_\alpha$ 有限，則 $\mC\mR_\alpha$ 也有限，因而 $\mC\mA_\mu$ 的鏈中止；另一方面，由 $\mC\mR_\alpha$ 的有限性，即由 $\mC\mA_\mu$ 的中止，也可推出 $\mA_\mu$ 的中止，從而推出 $\mR_\alpha$ 的有限性。因為 $\mC$ 被假設為不同於零模的主模，所以 $\mC\mA_n=\mC\mA_{n+\nu}$ 也給出 $\mA_n=\mA_{n+\nu}$。

整量的環性質和整依賴的傳遞律建立在下面的

\medskip
\emph{引理。} \emph{設 $\mS$ 是 $\mT$ 中的一個有限階，$\alpha$ 是 $\mS$ 中任意元素。那麼由 $\alpha$ 導出的階 $\mR_\alpha$ 是有限的；換言之，有限階中的所有元素都是整的。}

證明按通常推理得到。若 $\sigma_1,\ldots,\sigma_n$ 是 $\mS$ 的一個模基，則由於環性質，$\alpha\sigma_i$ 也屬於 $\mS$。於是有 $
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n
$ 由此得到 $
        \left|r_{ik}-\alpha e_{ik}\right|=0
$ 其中 $e_{ik}=0$ 當 $i\ne k$，$e_{ii}=e$；這就證明了 $\alpha$ 為整。為了得到行列式消失，要用到 $\mT$，從而 $\mS$，被假設為無零因子。\footnote{如果在 $\mR$ 中假設因子鏈條件，但允許零因子，那麼該引理是 §\,2 中模定理的直接後果；按該定理，鏈條件可轉移到由 $\mS$ 構成的模上。對於數域而言，這個證明也出自 Dedekind（第 4 版，§\,173, III），並且是文獻中對鏈條件的第一次應用。在 4. 下將給出的結論中，Dedekind 取而代之使用了一個更特殊的事實，即代數數域中模一個理想的剩餘類個數是有限的。}

\emph{$\mT$ 中全體整量所成的系統 $\mS$ 構成一個階。} $\mS$ 包含 $\mR$；因為 $\mR$ 中的元素都是整的，這是由於 $\mR$ 以單位元為基構成一個有限 $\mR$-模。$\mS$ 也具有環性質；因為由任意兩個整量 $\alpha,\beta$ 導出的階 $\mR_{\alpha,\beta}$ 等於積 $\mR_\alpha\cdot\mR_\beta$，因而是有限的。因此，按引理，$\alpha\pm\beta$ 和 $\alpha\beta$ 作為有限階中的元素都是整的。

\medskip
\emph{整依賴的傳遞律：} 若 $\mS$ 是由整量組成的階，那麼 $\mT$ 中每個\emph{關於 $\mS$ 為整的元素}，也\emph{關於} $\mR$ \emph{為整}。按定義，$\alpha$ 滿足一個方程 $
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0
$ 因而也關於由 $\sigma_1,\ldots,\sigma_m$ 導出的階 $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$ 為整；而這個階作為積 \NFolio{30}{33}$\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$ 是有限的。按 2. 中給出的傳遞律，由 $\alpha$ 導出的有限 $\overline{\mS}$-階 $\overline{\mS}_\alpha$ 於是也是一個有限 $\mR$-階，並且 $\alpha$ 作為有限階中的元素按引理為整。

4. 若 $\mT$ 中每個關於 $\mR$ 為整的元素都屬於 $\mR$，則稱環 $\mR$ \emph{在 $\mT$ 中整閉}。按 3. 中關於整量定義的第二種表述，$\mT$ 中一個元素 $\alpha$ 當且僅當至少存在一個不同於零模的主模 $\mC$，使得 $\mC\cdot\mR_\alpha$ 構成一個有限模時，屬於 $\mR$。\footnote{如果在 $\mR$ 中允許零因子，則 $\mC$ 又必須被假設為正則主模；同樣，推論 I 中的元素 $c$ 也必須被假設為正則。}

Dedekind（第 3 版，§\,172）從整閉環的概念得出兩個重要結論，使這個概念可以用於理想論：

\medskip
\textbf{Dedekind 推論 I。}\emph{設 $\mR$ 在 $\mT$ 中整閉，並且進一步假定 $\mR$ 中的理想滿足因子鏈條件（公理 I）。若 $\beta$ 是 $\mT$ 中的一個非整元素，$c\ne0$ 是 $\mR$ 中的一個元素，則存在一個指數 $\sigma\geqq0$，使元素列 $
        c,\;c\beta,\ldots,c\beta^r,\ldots
$ 中的 $c,\ldots,c\beta^\sigma$ 都是整的，而其餘所有元素都不是整的。}

若所有元素 $c\beta^r$ 都是整的，則由於 $\mR$ 的整閉性，它們都屬於 $\mR$。於是模鏈 $\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$------其中 $\mC$ 表示由 $c$ 導出的模，$\mB_r$ 表示由 $\beta^0,\ldots,\beta^{r-1}$ 導出的模------便成為理想鏈 $\mc_1,\ldots,\mc_r,\ldots,$，其中 $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$，這條鏈依假設在有限步後終止。但這樣一來，$\mR_\beta$ 就會是有限的，$\beta$ 就會是整的，與假設矛盾；所以各 $c\beta^r$ 中必有非整元素。此外，只要其中一個元素不是整的，後面所有元素就都不是整的；因為若 $c\beta^\tau$ 是整的，因而屬於 $\mR$，則對 $c\beta^\varrho$，$\varrho<\tau$ 滿足方程 $
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
$ 因而也是整的。因此，若 $c\beta^{\sigma+1}$ 是第一個非整元素，則因為 $c$ 是整的，必有 $\sigma\geqq0$，這就是所求指數。

把擴張環 $\mT$ 專門化為 $\mR$ 的分式域------也就是通過添加所有元素對而得到的域\footnote{
按 Steinitz 所熟知的表述，J. f. M. 137。如果在 $\mR$ 中允許零因子，則應以分式環代替分式域，即添加所有分母為 $\mR$ 中正則元素的商對。這裡 \emph{Dedekind 推論 II 不再成立}；因為 $n$ 一般不會是正則元素。}--就得到

\medskip
\textbf{Dedekind 推論 II。}\emph{設 $\mR$ 在其分式域 $\mK$ 中整閉，並且 $\mR$ 中的理想滿足因子鏈條件。若 $\beta$ 是 $\mK$ 中的一個非整元素，則 $\beta$ 可表示為 $\mR$ 中元素之商：$
        \beta=m/n
$ 並且還可使 $m^2/n$ 也不是整的。}

置 $\beta=b/c$，其中 \NFolio{30}{34}$c\ne0$，則在列 $c,c\beta=b,c\beta^2\ldots$ 中，前兩個元素必定都是整的，所以 $\sigma\geqq1$，其中 $\sigma$ 表示推論 I 中的指數。置 $m=c\beta^\sigma$，$n=c\beta^{\sigma-1}$--由於 $\sigma\geqq1$，它們是該列中的整量------則 $m/n=\beta$ 和 $m^2/n=c\beta^{\sigma+1}$ 都不是整的。

\emph{整閉性的傳遞律}具有如下形式：若 $\mR$ 是 $\mT$ 中任意環，並令 $\mS$ 表示 $\mT$ 中所有關於 $\mR$ 為整的量組成的系統，那麼 $\mS$ 也由 $\mT$ 中所有關於 $\mS$ 為整的量組成。因為每個關於 $\mS$ 為整的量，按 3. 中的傳遞律，也關於 $\mR$ 為整，因此屬於 $\mS$。

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 2.\par}\vspace{0.35em}{\bfseries\large 有限模領域中的鏈條件。\par}\end{center}\nopagebreak[4]

使鏈條件得以轉移的模定理，在這裡要給出的應用中，只對一個擴張環的模出現。不過，在一般模領域的情形中證明仍然相同，所以以下就以這樣一個模領域為基礎。

元素 $\alpha,\beta\ldots$ 的一個系統 $\mathsf{M}$ 稱為\emph{關於環 $\mR$ 的模領域}，如果在 $\mathsf{M}$ 中給定了兩個運算，並且這兩個運算都唯一地給出 $\mathsf{M}$ 中的元素：一個是元素之間的加法結合，另一個是用 $\mR$ 中元素乘這些元素；如果 $\mathsf{M}$ 對加法構成一個 Abel 群，而乘法滿足結合律；並且如果分配律以兩種形式成立。\footnote{參見 Idealtheorie, §\,9。}

對於一個模領域，§\,1, 1. 中給出的所有不涉及乘法的模定義顯然都保持有效。特別地，$\mathsf{M}$ 稱為一個\emph{有限模領域}，如果存在 $\mathsf{M}$ 中有限多個元素 $\xi_1,\ldots,\xi_k$，使得 $\mathsf{M}$ 等於由 $\xi_1,\ldots,\xi_k$ 導出的模，也就是當 $\mR$ 中存在單位元時，等於所有線性型 $r_1\xi_1+\ldots+r_k\xi_k$ 組成的系統；而在沒有單位元時，還要加上附加項 $n_\lambda\xi_\lambda$（參見注 $^{8)}$）。

\medskip
\textbf{模定理。}\emph{設 $\mathsf{M}$ 是關於一個帶單位元的交換環 $\mR$ 的有限模領域，並且 $\mR$ 中理想滿足因子鏈條件，或者相應地滿足倍數鏈條件。則在 $\mathsf{M}$ 中，模滿足相應的因子鏈條件，或者相應地滿足倍數鏈條件。}

證明基於這樣一點：可以把 $\mathsf{M}$ \NFolio{30}{35}中的每一個模唯一地配給 $\mR$ 中有限多個理想所組成的一個系統，使得模的一個真因子，或者相應地一個真倍數，每次都對應於至少一個真因子理想，或者相應地一個真倍數理想。

$\mathsf{M}$ 中的一個元素稱為\emph{具有長度 $i$}，如果它至少能以一種方式表示為 $\xi_1,\ldots,\xi_i$ 的線性型，而不能表示為 $\xi_1,\ldots,\xi_{i-1}$ 的線性型。現在給 $\mathsf{M}$ 中任意一個模 $\mA$ 配給 $\mR$ 中的 $k$ 個理想 $\mathfrak a_1,\ldots,\mathfrak a_k$：令 $\mA_i$ 表示 $\mA$ 中所有長度 $\leqq i$ 的元素所成的模，並令 $\mathfrak a_i$ 表示 $\mA_i$ 中 $\xi_i$ 的所有係數組成的系統。於是首先得到：若 $\mB$ 是 $\mA$ 的一個\emph{真因子}，而 $\mathfrak b_1,\ldots,\mathfrak b_k$ 是配給 $\mB$ 的理想，則這些 $\mathfrak b$ 中至少有一個是相應 $\mathfrak a$ 的\emph{真因子}。事實上，由 $\mA\equiv0(\mB)$ 得到 $\mA_\lambda\equiv0(\mB_\lambda)$，從而對 $\lambda=1,2,\ldots,k$ 有 $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$。依假設，$\mB$ 中必有不屬於 $\mA$ 的元素，因而也有其中長度最小的元素，設其長度為 $i$。此時 $\mathfrak b_i$ 是 $\mathfrak a_i$ 的真因子：若 $
        \beta=b_1\xi_1+\ldots+b_i\xi_i
$ 是 $\mB$ 中這樣的最小長度元素，則 $b_i\equiv0(\mathfrak b_i)$，但 $\not\equiv0(\mathfrak a_i)$。因為若 $b_i\equiv0(\mathfrak a_i)$，便存在元素 $
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA)
$ 於是存在元素 $\beta-\alpha\equiv0(\mB)$、$\not\equiv0(\mA)$，而其長度小於 $\beta$。

現在給定一條因子鏈，或者相應地一條倍數鏈 $
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
$ 並假設在 $\mR$ 中相應的鏈條件成立。若 $\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ 是配給 $\mA_r$ 的理想，則序列 $
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots
$ 對 $\lambda=1,\ldots,k$ 構成因子鏈，或者相應地構成倍數鏈。因此按假設，存在一個指標 $\mu$，使得對每個 $\lambda$，理想 $\mathfrak a_{\mu\lambda}$ 都等於所有後繼理想。於是按上面已經證明的結果，模 $\mA_\mu$ 也等於所有後繼模；由此\emph{鏈條件便轉移過去}。

立即得到如下結論：

\medskip
\textbf{模定理的推論。}\emph{若在 $\mR$ 中，模每個不同於零理想的理想的倍數鏈條件成立，則在 $\mathsf{M}$ 中，模每個模 $\mC$ 的倍數鏈條件成立，只要配給它的理想 $\mathfrak c_1,\ldots,\mathfrak c_k$ 全都不同於零理想。}
\par 因為在這些假設下，倍數鏈 $\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ 都在有限步後中止。

\medskip
\emph{補充說明。} 若 $\mR$ 是沒有單位元的環，則因子鏈條件以及模不同於零理想的理想的倍數鏈條件仍可轉移。為此，不考察 $\mA$，而考察所有形如 $
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k}
$ 的元素所成的系統 $\overline{\mA}$；把 $\xi_{k+\lambda}$ 換成 $\xi_\lambda$ 後，它又過渡為 $\mA$。同上面一樣，可以給這個 \NFolio{30}{36}$\overline{\mA}$ 配給 $2k$ 個理想 $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$；其中 $\mathfrak a_\lambda$ 是 $\mR$ 中的理想，$\mathfrak n_\lambda$ 是整數的理想。由於對 $\mathfrak n_\lambda$ 而言，因子鏈條件以及模每個不同於零理想的理想的倍數鏈條件都成立，所以對 $\overline{\mA}$，從而對 $\mA$，因子鏈條件的證明仍然有效；對於倍數鏈條件，則必須要求配給 $\mC$ 或相應地配給 $\overline{\mC}$ 的 $2k$ 個理想全都不同於零理想。

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 3.\par}\vspace{0.35em}{\bfseries\large 向有限擴張域的過渡。\par}\end{center}\nopagebreak[4]

為了把數域和函數域納入這個框架，還需要說明導言中表述的公理 I 至 V 在過渡到有限擴張域時如何轉移。

1. \emph{設在 $\mR$ 中，除公理 II--倍數鏈條件------外，公理 I 至 V 全部成立。令 $\mK$ 表示 $\mR$ 的分式域，令 $\mL$ 表示 $\mK$ 的一個第一類有限擴張域。\footnote{按照 Steinitz，一個代數擴張域稱為「第一類」，如果其中每個元素都是某個素函數的零點，而該素函數在適當的擴張域中分解為兩兩不同的線性因子。} 那麼，在 $\mL$ 中所有關於 $\mR$ 為整的量所組成的系統 $\mS$ 中，同樣的公理成立；並且在 $\mS$ 中的每一個階中，除整閉性外，所有這些公理也仍成立。}

按 §\,1, 3.，$\mS$ 構成一個環，且公理 III 和 IV--單位元的存在以及無零因子環------在其中成立。按 §\,1, 4. 的結尾，$\mS$ \protect\Example{30}在 $\mL$ 中整閉；同時 $\mL$ 成為 $\mS$ 的分式域，因為 $\mL$ 中每個元素乘以 $\mR$ 中某個適當元素後都會變成 $\mS$ 中的元素。因此公理 V 成立。

公理 I 的證明由熟知的推理給出：作為第一類擴張，$\mL$ 可由在 $\mK$ 上添加一個單一元素 $\alpha$ 得到；按上面的結果，可以假設它關於 $\mR$ 為整。除 $\alpha$ 外，$\mL$ 關於 $\mK$ 的 Galois 域中所含的共軛量 $\alpha',\alpha'',\ldots$ 也為整；因此它們的差積以及這個差積的平方 $D$ 也為整。由於 $\alpha,\alpha',\ldots$ 全都彼此不同，$D$ 就是 $\mK$ 中一個不同於零的量，於是由於 $\mR$ 在 $\mK$ 中整閉，它是 $\mR$ 中的一個量。按通常推理，由於 $\mR$ 整閉，$\mS$ 包含於由元素 $\xi_i=\alpha^i/D$ 生成的、關於 $\mR$ 有限的模領域 $\mathsf{M}$ 中；為此，只須在用 $\xi_i$ 表示 $\mS$ 中元素時過渡到共軛元素，並解出表示係數所滿足的線性方程組。按 §\,2 中的模定理，因子鏈條件對 $\mathsf{M}$ 中所有 \NFolio{30}{37}$\mR$-模成立，因而特別對 $\mS$ 中所有理想成立。同樣，因子鏈條件也對 $\mS$ 中任意階的理想成立，因為這裡同樣是在處理 $\mathsf{M}$ 中的 $\mR$-模；而且對每個階，公理 III 和 IV 也成立。

2. \emph{若在 $\mR$ 中公理 I 至 V 全部成立，則同樣的結論也對 $\mS$ 成立。在 $\mS$ 中的每一個階中，除整閉性外，所有公理仍成立。}

考慮到 1.，只剩下證明公理 II 成立。按 §\,2 中模定理的推論，只需證明如下事實：若把 $\mS$ 中一個不同於零理想的理想看作 $\mathsf{M}$ 中的 $\mR$-模 $\mC$，則配給 $\mC$ 的 $\mR$ 中理想 $\mc_i$ 全都不同於零理想。現在，$\mC$ 關於 $\mK$ 具有與 $\mathsf{M}$ 相同的有限線性秩；因為 $\mC$ 除含有任意一個元素 $\gamma$ 外，也含有 $\gamma\alpha^i$。因此，對每個 $\xi_i$，存在 $\mR$ 中一個元素 $c_i\ne0$，使得 $c_i\xi_i$ 屬於 $\mC$；由於由 $\xi_i$ 給出的表示具有唯一性------這裡指標只取小於域次數的那些值--$c_i$ 屬於 $\mc_i$，它因而不同於零理想。這個考慮對所有同 $\mathsf{M}$ 具有相同秩的階仍然有效；對於較低秩的階，則過渡到它的分式域，這個分式域作為 $\mK$ 與 $\mL$ 之間的中間域也屬於第一類，並且它關於 $\mK$ 的次數同該階的線性秩一致；因此上述考慮仍然保持有效。最後還要指出，$\mS$ 中不同於 $\mS$ 的階決不會是整閉的；因為每個階也包含 $\mR$，若它整閉，就必須也包含 $\mS$。

因此，為了把數域和函數域歸入這裡，只需證明這些基本領域------有理整數、一個不定元的多項式以及多個不定元多項式的泛函領域------滿足公理 I 至 V。

3. \emph{對於由有理整數，或者由係數取自一個域的、一個不定元的多項式組成的環 $\mR$，公理 I 至 V 成立。} 這裡，I 和 II 或者來自這樣一個事實：模每個不同於零的數，或者模這樣一個不定元多項式，只有有限多個，或者相應地只有有限多個線性無關的剩餘類；也可來自每個理想都是主理想這一事實。因為由此得到理想唯一分解為素理想冪的乘積，於是一個不同於零理想的理想只可被有限多個理想整除。公理 \NFolio{30}{38}III 和 IV 顯然成立；後者是等號定義的一個後果。整閉性 V 來自如下事實：由於 $\mR$ 中元素到單位------一的因子------為止可唯一分解為不可分的元素，分式域中不屬於 $\mR$ 的每個元素都可表示為 $\mR$ 中兩個互素元素的商；因此分子的任何冪都不能被分母整除。這樣的元素因而不能滿足任何把它刻畫為關於 $\mR$ 為整的方程。

4. \emph{現在令 $\mR$ 表示以一個域為係數，或者以有理整數為係數的多個不定元全體多項式所成的環。} 那麼，公理 III、IV、V 如 3. 中一樣成立；因為這裡元素分解為不可分的元素，這種分解到單位為止也是唯一的。因子鏈條件 I 成立，是 Hilbert 理想基存在定理的一個直接後果；而倍數鏈條件 II 在這裡並不成立。

不過，通過過渡到\emph{泛函領域}，也就是相當於限制在最高維數的理想上，也還能得到公理 II 的成立；這時 I 的成立可像 3. 中那樣證明，而無需援引 Hilbert 定理。事實上，向 $\mR$ 添加一個不定元 $u$，也就是考察\emph{$u$ 的、以 $\mR$ 中元素為係數的全體多項式所成的環 $\mR^*$}，其中等號按係數相等來定義。若像通常那樣，把 $\mR^*$ 中一個多項式稱為關於 $\mR$ 本原的，是指它的係數的最大公因子------這裡的因子是 $\mR$ 中多項式意義下的因子，而不是理想因子------成為 $\mR$ 的一個單位，那麼 $\mR^*$ 中每個多項式都是 $\mR$ 中一個元素同 $\mR^*$ 中一個本原多項式的乘積，並且 $\mR^*$ 中本原多項式的乘積仍然本原。

\emph{$\mR^*$ 的分式域中所有分母為 $\mR^*$ 中本原多項式的元素的全體，因此構成一個環，即 $\mR$ 的泛函領域 $\mF$。} 在這個泛函領域 $\mF$ 中，單位恰好是那些分子和分母都是 $\mR^*$ 中本原多項式的元素；因此 $\mF$ 中每個元素都能唯一地表示為 $\mR$ 中一個元素同 $\mF$ 中一個單位的乘積。由此，$\mR$ 中元素的分解定理轉移到 $\mF$ 中元素上；因此，對 $\mF$ 而言，除公理 III 和 IV 外，V 也如 3. 中一樣成立。

此外，在 $\mF$ 中每個理想都是\emph{主理想}。事實上，一個理想除了包含 $\mF$ 中任意一個元素外，也包含由它乘以一個單位而得到的 $\mR$ 中元素；並且除了包含 $\mR$ 中任意兩個元素外，也包含它們的最大公因子。因為除 $f(x)=t(x)\overline f(x)$ 和 $g(x)=t(x)\overline g(x)$ 外，理想中還含有 \NFolio{30}{39}$t(x)(\overline f(x)+u\overline g(x))$；若 $\overline f$ 與 $\overline g$ 互素，並且它們的這個線性組合因而成為一個單位，則理想中也含有 $t(x)$。因此，從理想中任意一個元素 $f(x)$ 出發，若理想中有一個不被它整除的 $g(x)$，則最大公因子 $t(x)$ 也屬於該理想，併成為 $f(x)$ 的一個真因子；有限次重複這一過程便得到理想的一個基元素，從而該理想被識別為主理想。於是，在 $\mF$ 中理想作為素理想冪乘積的唯一分解成立，它對應於 $\mR$ 中元素的分解；並且由此像 3. 中一樣得到公理 I 和 II 的成立。這裡所考慮的 $\mF$ 的分式域的擴張域，只涉及那些可通過添加 $\mS$ 中一個元素而生成的擴張域。\footnote{這些擴張域中關於 $\mF$ 為整的量組成的系統，也可通過從 $\mS$ 過渡到一個相應的泛函領域來得到，正如從 $\mR$ 過渡到 $\mF$ 一樣。例如參見 J. König, Algebraische Größen, Leipzig 1903, 第 468/69 頁。} 因此，結合 1. 和 2.，就已經認明\emph{公理 I 至 V 對數域和函數域有效}。

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 4.\par}\vspace{0.35em}{\bfseries\large 同構定理。直和。\par}\end{center}\nopagebreak[4]

以下只假定環性質或模性質，而不預設其他公理。

1. 若 $\mathsf{M}$ 和 $\overline{\mathsf{M}}$ 是關於 $\mR$ 的模領域（§\,2），則稱 $\mathsf{M}$ \emph{同態}於 $\overline{\mathsf{M}}$（更準確地說，\emph{模同態}），記作 $\mathsf{M}\sim\overline{\mathsf{M}}$，如果 $\mathsf{M}$ 中每個元素都對應於 $\overline{\mathsf{M}}$ 中一個且只有一個元素，並且這種對應使 $\overline{\mathsf{M}}$ 被窮盡；\footnote{均按照 $\overline{\mathsf{M}}$ 中採用的等號定義；參見注 $^{6)}$。} 同時，在這種對應下，差以及同 $\mR$ 中同一元素相乘都彼此對應；也就是說，若 $\beta\sim\overline\beta$ 且 $\gamma\sim\overline\gamma$，則總有 $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ 和 $r\beta\sim r\overline\beta$。

於是，$\mathsf{M}$ 中一個 $\mR$-模 $\mB$ 同態地對應於 $\overline{\mathsf{M}}$ 中一個 $\mR$-模 $\overline{\mB}$；而 $\mathsf{M}$ 中所有同 $\overline{\mathsf{M}}$ 中某個 $\mR$-模 $\overline{\mC}$ 的元素相對應的元素\emph{全體} $\mC^*$，在 $\mathsf{M}$ 中構成一個由 $\overline{\mC}$ 唯一確定的 $\mR$-模，即同 $\overline{\mC}$ 相配的模 $\mC^*$，並且 $\mC^*\sim\overline{\mC}$。特別地，若 $\mA$ 是同 $\overline{\mathsf{M}}$ 中零元相配的模，則 $\mC^*$ 成為 $\mA$ 的一個因子，並分解為 $\mathsf{M}$ 中模 $\mA$ 同餘的元素類，使這些類同 $\overline{\mC}$ 中元素一一對應。若從 $\mathsf{M}$ 中的 $\mB$ 過渡到 $\overline{\mathsf{M}}$ 中的 $\overline{\mB}$，再從那裡返回到 $\mB^*$，則得到 $\mB^*=(\mB,\mA)$，也就是 \NFolio{30}{40}$\mB$ 與 $\mA$ 的最大公因子；因此，當 $\mB$ 是 $\mA$ 的因子時，有 $\mB^*=\mB$。

若 $\mathsf{M}$ 與 $\overline{\mathsf{M}}$ 的元素之間的對應可逆且一一，則稱這些領域\emph{同構}（更準確地說，\emph{模同構}），記作 $\mathsf{M}\simeq\overline{\mathsf{M}}$。

若 $\mA$ 是 $\mathsf{M}$ 中任意一個 $\mR$-模，則通過把模 $\mA$ 的同餘作為新的等號關係，可得到一個同 $\mathsf{M}$ 同態的模領域 $\overline{\mathsf{M}}$，即\emph{剩餘類模} $\mathsf{M}\mid\mA$。這時，$\mathsf{M}$ 中每個元素所對應的，恰好是 $\overline{\mathsf{M}}$ 中同它相等的全部元素。若在 $\overline{\mathsf{M}}$ 中從等號定義過渡到同一性，這就意味著把 $\overline{\mathsf{M}}$ 中相等的所有元素合併成一個類--\emph{剩餘類}--並把這些剩餘類看作 $\overline{\mathsf{M}}$ 的新元素\footnote{參見注 $^{6)}$。}。

\emph{每個同態都由過渡到剩餘類模而產生；} 因為若 $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$，並且 $\mA$ 是同 $\overline{\overline{\mathsf{M}}}$ 中零元相配的模，則如上所示，$\overline{\overline{\mathsf{M}}}$ \emph{同構於剩餘類模} $\mathsf{M}\mid\mA$。

2. \textbf{第一同構定理。} \emph{設 $\overline{\mathsf{M}}$ 表示剩餘類模 $\mathsf{M}\mid\mA$，並且 $\mC$ 是 $\mA$ 的因子，則有同構 $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$。} 事實上，模 $\mA$ 的同餘同時也是模 $\mC$ 的同餘；因此，模 $\mA$ 相等的元素在模 $\mC$ 下仍相等。於是可以這樣形成剩餘類模 $\mathsf{M}\mid\mC$--也就是模 $\mC$ 的等號------先把元素按 $\mA$ 等同，即過渡到 $\overline{\mathsf{M}}$，再在其中把模 $\mC$ 相等的元素合併；這在 $\overline{\mathsf{M}}$ 中對應於按 $\overline{\mC}$ 等同，也就是形成 $\overline{\mathsf{M}}\mid\overline{\mC}$。

\textbf{第二同構定理。} \emph{若 $\mB$ 和 $\mA$ 是 $\mathsf{M}$ 中的模，則有同構 $(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$。} 因為按 1.，當把 $(\mB,\mA)\mid\mA$ 置為 $\overline{\mB}$ 時，$\mB$ 同態於 $\overline{\mB}$；而在這裡，同 $\overline{\mB}$ 中零元相對應的恰好是 $[\mB,\mA]$ 中所有元素，所以仍按 1. 得到上述同構。

3. 若 $\mR$ 和 $\overline{\mR}$ 是（交換）環，則稱 $\mR$ \emph{同態}於 $\overline{\mR}$（更準確地說，\emph{環同態}），記作 $\mR\sim\overline{\mR}$，如果 $\mR$ 中每個元素都對應於 $\overline{\mR}$ 中一個且只有一個元素，並且這種對應使 $\overline{\mR}$ 被窮盡；同時在這種對應下差與積彼此對應。若元素之間的對應可逆且一一，則稱這些環\emph{同構}（更準確地說，\emph{環同構}），記作 $\mR\simeq\overline{\mR}$。

若把 1. 和 2. 中的模替換為 $\mR$ 中的理想，\footnote{對於非交換環，必須以雙邊理想為基礎。} 並把模同態和模同構的概念替換為環同態和環同構，則所有考慮仍然保持有效。特別地，若 $\mc$ \NFolio{30}{41}是 $\ma$ 的因子，則通過把模 $\ma$ 的同餘引入為新的等號關係，就得到\emph{剩餘類環} $\mc\mid\ma$；這裡必須注意，現在剩餘類的乘積也已定義。

於是 $\mc$ 同態於 $\mc\mid\ma$；每個同態都以這種方式產生，並且如 2. 中一樣，同構定理成立：

\emph{第一同構定理。} 若 $\overline{\mR}$ 表示剩餘類環 $\mR\mid\ma$，並且 $\mc$ 是 $\ma$ 的因子，則在環同構意義下有 $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$。

\emph{第二同構定理。} 若 $\mb$ 和 $\ma$ 是 $\mR$ 中的理想，則有環同構 $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$。\footnote{這些從群論中熟知的同構定理，對於模而言，首先以稍為特殊的形式見於 Dedekind（參見第 3 版，第 484 頁）。上面關於理想的形式見 Masazo Sono: On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919)，參見 2, 第 215 頁。每次明白說出的都只是第二同構定理。}

4. 下面彙集關於\emph{互素理想}的計算規則，\footnote{確切地說，是採用可追溯到 Dedekind 的形式（第 4 版，§\,178, III 至 VIII）。近來敘述中普遍出現的藉助單位元的計算要繁瑣得多。} 後面 5. 中關於直和的定理將由這些規則推出。在交換環 $\mR$ 中，假定乘法的\emph{單位元 $e$ 存在}。因此，對 $\mR$ 中每個理想都有 $\ma=\mo\ma$，其中 $\mo$ 表示單位理想。兩個理想 $\ma,\mb$ 稱為互素，如果它們的最大公因子 $(\ma,\mb)$ 等於 $\mo$。

\emph{4$\alpha$. 若 $(\ma,\mb)=\mo$，則 $(\ma,\mb\mc)=(\ma,\mc)$。} 因為 $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ 可被 $(\ma,\mb\mc)$ 整除，反過來也一樣。由此得出：

\emph{4$\beta$. 由 $\mc\mb\equiv0(\ma)$ 和 $(\ma,\mb)=\mo$ 可推出 $\mc\equiv0(\ma)$。} 事實上，$\mc\mb\equiv0(\ma)$ 等價於 $(\ma,\mb\mc)=\ma$；因此由於 $(\ma,\mb)=\mo$，也有 $(\ma,\mc)=\ma$，或者 $\mc\equiv0(\ma)$。又得到：

\emph{4$\gamma$. 若理想 $\ma_1,\ldots,\ma_r$ 中每一個都同理想 $\mb_1,\ldots,\mb_s$ 中每一個互素，則 $\ma_i$ 的乘積同 $\mb_i$ 的乘積互素。} 因為由 $(\ma,\mb)=\mo$ 和 $(\ma,\mc)=\mo$ 得到 $(\ma,\mb\mc)=\mo$，經過有限次重複便得出斷言。

由 4$\alpha$ 和 4$\gamma$ 得到：

\emph{4$\delta$. 若理想 $\mb_1,\ldots,\mb_r$ 兩兩互素，也就是當 $i\ne k$ 時 $(\mb_i,\mb_k)=\mo$，則它們的最小公倍數等於它們的乘積。} 令 $(\ma,\mb)=\mo$，$\mv=[\ma,\mb]$；則 $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma,\mb)$；另一方面 \NFolio{30}{42}$\ma\mb\equiv0(\mv)$，所以 $\mv=\ma\mb$。結合 4$\gamma$ 將此論證有限次重複，便得到斷言。

\emph{4$\varepsilon$. 若理想 $\mb_1,\ldots,\mb_r$ 兩兩互素，並置 $\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$，則 $(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$，並且 $(\ma_1,
\ldots,\ma_r)=\mo$。} 因為按分配律，$(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$；於是 $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$，再經適當編號下的有限次重複便得到斷言。

$\ma_i$ 稱為表示 $\mm=[\mb_1,\ldots,\mb_r]$ 中 $\mb_i$ 的補。

5. 在交換環 $\mR$ 中仍假定乘法單位元存在。若 $\mR$ 中每個元素 $c$ 都能以一種且只有一種方式表示為 $c=a_1+a_2+\ldots+a_r$，其中每個 $a_i$ 是 $\ma_i$ 中元素，則稱環 $\mR$ 是理想 $\ma_1,\ldots,\ma_r$ 的\emph{直和}--記作 $\mR=\ma_1+\ma_2+\ldots+\ma_r$。

\emph{若零理想是兩兩互素的理想 $\mb_1,\ldots,\mb_r$ 的最小公倍數，並且 $\ma_i$ 是 $\mb_i$ 的補，則 $\mR$ 是理想 $\ma_1,\ldots,\ma_r$ 的直和。} 因為由 $\mo=(\ma_1,\ldots,\ma_r)$ 可知，$\mR$ 中每個元素至少有一個通過 $\ma_i$ 給出的加法表示；又由於 $[\ma_i,\mb_i]=(0)$，這個表示是唯一的。事實上，由 $0=a_1+a_2+\ldots+a_r=a_i+b_i$ 可得 $a_i=0$。按第二同構定理，$\ma_i$ \emph{同構於剩餘類環 $\mR\mid\mb_i$}。並且有「正交關係」 $\ma_i\ma_k=(0)$（當 $i\ne k$）以及 $\ma_i^2=\ma_i$；後者來自 $\ma_i=\mo\ma_i$。

\emph{反過來，若存在把 $\mR$ 表示為直和的表示 $\mR=\ma_1+\ma_2+\ldots+\ma_r$，並置 $\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$，則 $\mb_i$ 兩兩互素，並且它們的最小公倍數等於零理想。} 因為由 $\mo=(\ma_i,\mb_i)$ 得到，當 $k\ne i$ 時有 $\mo=(\mb_k,\mb_i)$，這是由於 $\mb_k$ 是 $\ma_i$ 的因子。進一步，若 $c$ 可被所有 $\mb_i$ 整除，則有 $
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)}
$ 其中每個 $a_i^{(\lambda)}\equiv0(\ma_i)$。由表示的唯一性可知，由於每次都有一個分量為零，對每個 $\lambda$ 都有 $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$，從而 $c=0$。\footnote{5. 中給出的定理是關於直和與直接交之間關係的一般定理的特殊情形。參見 H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. 20 (1924), 第 165--187 頁, §\,6。那裡給出的考慮，即使在群概念作如此一般的表述以至模和理想都作為特殊情形歸入其中時，也仍保持有效。}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 5.\par}
\vspace{0.35em}
{\bfseries\large 素理想和準素理想。\par}
\end{center}\nopagebreak[4]

仍設 $\mR$ \NFolio{30}{43}是一個交換環，不預設任何進一步的公理------甚至不預設單位元存在。下面彙集關於素理想和準素理想的基本事實。\footnote{在 Idealtheorie, §\,4 中，預設了公理 I，即因子鏈條件；因此在那裡並沒有清楚凸顯出素理想和準素理想的哪些性質獨立於這個公理。}

1. $\mR$ 中的理想 $\mpideal$ 稱為\emph{弱素理想}，如果剩餘類環 $\mR\mid\mpideal$ 是無零因子環；也就是說，由 $a\not\equiv0(\mpideal)$ 和 $b\not\equiv0(\mpideal)$ 總能推出 $ab\not\equiv0(\mpideal)$。$\mR$ 中的理想 $\mpideal^*$ 稱為\emph{強素理想}，如果剩餘類環 $\mR\mid\mpideal^*$ 是沒有零因子\emph{理想}的環；也就是說，由 $\ma\not\equiv0(\mpideal^*)$ 和 $\mb\not\equiv0(\mpideal^*)$ 總能推出 $\ma\mb\not\equiv0(\mpideal^*)$。\emph{每個強素理想同時也是弱素理想}，這是把 $\ma,\mb$ 特殊化為主理想即可看出的。反過來，\emph{每個弱素理想也同時是強素理想}；因此可以徑稱\emph{素理想}。事實上，設 $\mpideal$ 是弱素理想；設 $\ma\not\equiv0(\mpideal)$ 且 $\mb\not\equiv0(\mpideal)$；再取 $\ma$ 與 $\mb$ 中的元素 $a$ 與 $b$，使得 $a\not\equiv0(\mpideal)$ 且 $b\not\equiv0(\mpideal)$。於是 $ab\not\equiv0(\mpideal)$，從而 $\ma\mb\not\equiv0(\mpideal)$；所以 $\mpideal$ 也是強素理想。

2. $\mR$ 中一個理想 $\mq$ 稱為\emph{弱準素理想}，如果在剩餘類環 $\mR\mid\mq$ 中每個零因子的某個冪都消失；也就是說，若由 $a\not\equiv0(\mq)$ 以及對每個 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\mq)$，總能推出 $ab\not\equiv0(\mq)$。$\mR$ 中所有在 $\mR\mid\mq$ 中成為零因子的元素所組成的系統 $\mpideal$ 構成一個理想，而且是一個素理想；它成為 $\mq$ 的因子，稱為\emph{相伴素理想}。因為隨 $a$ 一起，$ra$ 也是零因子；隨 $a$ 和 $b$ 一起，$a-b$ 也是零因子，後者是因為，隨 $a^\varkappa$ 和 $b^\lambda$ 一起，$(a-b)^{\varkappa+\lambda}$ 也總可被 $\mq$ 整除。若再設 $a$ 不是零因子，則按定義 $a$ 的任何冪也不是零因子；因此，由 $a\not\equiv0(\mpideal)$ 和 $b\not\equiv0(\mpideal)$ 得到 $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$，從而 $ab\not\equiv0(\mpideal)$。

$\mR$ 中一個理想 $\mq^*$ 稱為\emph{強準素理想}，如果在剩餘類環 $\mR\mid\mq^*$ 中每個零因子\emph{理想}的某個冪都消失；也就是說，若由 $\ma\not\equiv0(\mq^*)$ 以及對每個 $\varkappa$ 都有 $\mb^\varkappa\not\equiv0(\mq^*)$，總能推出 $\ma\mb\not\equiv0(\mq^*)$。同弱準素理想一樣可以證明：$\mR$ 中所有在 $\mR\mid\mq^*$ 中成為零因子理想的理想的最大公因子，構成一個素理想，它成為 $\mq^*$ 的因子，即\emph{相伴素理想}。反過來，所有具有同一個相伴素理想 $\mpideal$ 的準素理想，都說成「屬於 $\mpideal$」。

\emph{每個強準素理想同時也是弱準素理想}，這是把 \NFolio{30}{44}$\ma,\mb$ 特殊化為主理想即可看出的。\emph{但一般說來，反命題並不成立}。\footnote{下面這個由 R. Hölzer 告知我的例子說明了這一點。令 $\mR$ 為以一個域為係數的可數多個不定元 $x_i$ 的多項式領域；令 $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$。剩餘類環中的零因子恰好是所有可被 $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$ 整除的多項式，並且每一個這樣的零因子的某個冪都可被 $\mq$ 整除；因此 $\mq$ 是以 $\mpideal$ 為相伴素理想的\emph{弱準素理想}。可是 $\mq$ \emph{不是強準素理想}；因為若置 $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ 且 $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$，則 $\ma\mb\equiv0(\mq)$，但 $\ma$ 或 $\mb$ 的任何冪都不能被 $\mq$ 整除。} \emph{然而，若在 $\mR$ 中預設公理 I，即因子鏈條件，則每個弱準素理想同時也是強準素理想；} 因此可以徑稱\emph{準素理想}。於是設 $\mq$ 是弱準素理想；設 $\ma\not\equiv0(\mq)$，並且對每個 $\varkappa$ 都有 $\mb^\varkappa\not\equiv0(\mq)$。那麼\emph{存在元素}：$\ma$ 中的 $a$ 和 $\mb$ 中的 $b$，使得 $a\not\equiv0(\mq)$，且對每個 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\mq)$；於是 $ab\not\equiv0(\mq)$，從而 $\ma\mb\not\equiv0(\mq)$。因為如果對 $\mb$ 中每個 $b$ 都存在一個指數 $\lambda$，使得 $b^\lambda\equiv0(\mq)$，則有 $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$，其中 $\lambda_1,\ldots,\lambda_r$ 表示有限多個基元素的指數。\footnote{為了能從公理 I 推出有限理想基，必須在 $\mR$ 中預設一個固定的良序（參見 §\,6）。} 後一個考慮還表明：存在一個（最小）指數 $\varrho$，使得 $\mpideal^\varrho\equiv0(\mq)$，其中 $\mpideal$ 表示相伴素理想；$\varrho$ 稱為 $\mq$ 的\emph{指數}。

3. 以下再次\emph{不預設}因子鏈條件。有限多個理想的最小公倍數 $[\ma_1,\ldots,\ma_r]$ 稱為一個\emph{最短表示}，如果沒有任何 $\ma_i$ 整除其餘理想的最小公倍數，也就是沒有任何 $\ma_i$ 可以刪去。

\emph{有限多個屬於同一素理想 $\mpideal$ 的弱準素理想，或者相應地強準素理想，其最小公倍數仍然是以 $\mpideal$ 為相伴素理想的弱準素理想。一個由有限多個屬於不同素理想的弱準素理想，或者相應地強準素理想，所給出的最短表示，不是弱準素理想，或者相應地不是強準素理想。} 設 $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$，並設 $\mpideal$ 是弱準素理想 $\mq_i$ 的相伴素理想；那麼 $\mpideal$ 也由所有某個冪可被 $\mathfrak{k}$ 整除的元素全體組成。由 $a\not\equiv0(\mathfrak{k})$ 以及對每個 $\varkappa$ 都有 $b^\varkappa\not\equiv0(\mathfrak{k})$，便推出 $b\not\equiv0(\mpideal)$，並且對至少一個指標 $i$ 有 $a\not\equiv0(\mq_i)$；於是 $ab\not\equiv0(\mq_i)$，從而 $ab\not\equiv0(\mathfrak{k})$。若把所有元素都替換為理想，就不能再推出 $\mb\not\equiv0(\mpideal)$。

現在設 $\mm=[\mq_1,
\ldots,\mq_r]$ 是一個由弱準素理想給出的最短表示，並且當 $i\ne k$ 時 $\mpideal_i\ne\mpideal_k$，又設 $r\geqq2$。那麼至少有一個相伴素理想，例如 $\mpideal_1$，不整除其餘任何一個；因為 $\mpideal$ 的每一條真倍數鏈都必須至多經過 $r$ 步而中止。因此，存在 $\mpideal_i$ 中元素 $a_i$，使得 $a_i^{\varrho_i}\equiv0(\mq_i)$，並且 \NFolio{30}{45}$a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$。若進一步 $q_1\not\equiv0(\mm)$ 是 $\mq_1$ 中的一個元素，則 $q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$，但 $(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$ 的任何冪都不能被 $\mm$ 整除；否則會推出可被 $\mpideal_1$ 整除。因此 $\mm$ 不是弱準素理想。若把所有元素都替換為理想，也就是把 $q_1$ 替換為 $\mq_1$，並把 $a_i$ 替換為 $\ma_i[\not\equiv0(\mpideal_1)$，而 $\ma_i^{\varrho_i}\equiv0(\mq_i)]$，就得到強準素理想情形的證明。\footnote{這個使因子鏈條件不再需要的、對我原來證明的修改，要感謝 B. L. van der Waerden。}

4. \emph{模商和理想商。} 設 $\mT$ 是 $\mR$ 的一個擴張環，設 $\mA,\mB,\mC,\ldots,$ 是 $\mT$ 中的 $\mR$-模。\emph{商} $\mC=\mA:\mB$ 定義為滿足下列條件的一個模：$\mC\mB\equiv0(\mA)$，並且由 $\mD\mB\equiv0(\mA)$ 可推出 $\mD\equiv0(\mC)$；也就是說，$\mC$ 是使 $\mC\mB\equiv0(\mA)$ 成立的「最小」模。由此，商被唯一地確定為所有滿足 $\mD\mB\equiv0(\mA)$ 的模 $\mD$ 的最大公因子；這樣的 $\mD$ 存在，因為零模當然就是這樣一個模。

由定義可得：若 $\mB$ 是 $\overline{\mB}$ 的倍數，則 $\mA:\overline{\mB}$ 是 $\mA:\mB$ 的倍數。若 $\mA$ 是 $\overline{\mA}$ 的倍數，則 $\mA:\mB$ 是 $\overline{\mA}:\mB$ 的倍數。並且有 $
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB
$ 若擴張環 $\mT$ 同 $\mR$ 重合，則模商過渡為\emph{理想商} $\ma:\mb$，所以上面的計算規則也適用於它。由於 $\ma\mb\equiv0(\ma)$，這裡還可推出 $\ma\equiv0(\ma:\mb)$。

5. \emph{若 $\ma:\mb=\ma$，則稱 $\mb$ 對 $\ma$ 相對素。} 因此，一個理想 $\mb$ 當且僅當由 $\md\mb\equiv0(\ma)$ 總能推出 $\md\equiv0(\ma)$ 時，才對 $\ma$ 相對素。由 4. 中的計算規則可得：\emph{若 $\mb$ 和 $\mc$ 都對 $\ma$ 相對素，則它們的乘積和最小公倍數也對 $\ma$ 相對素。}若 $\mb$ 對 $\ma$ 相對素，同時 $\ma$ 也對 $\mb$ 相對素，則稱 $\ma$ 和 $\mb$ 互相相對素。由 §\,4, 4$\beta$ 可得：若 $\ma$ 和 $\mb$ 互素，則它們也互相相對素。

\setcounter{footnote}{25}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 6.\par}
\vspace{0.35em}
{\bfseries\large 假定因子鏈條件下的理想論。\par}
\end{center}\nopagebreak[4]

作為基礎，設有一個（交換）環 $\mR$，其中\emph{公理 I，即因子鏈條件成立}；並且在以下總是假定 $\mR$ 的\emph{所有元素帶有一個固定的良序}。這樣也同時給出了 $\mR$ 中\emph{所有理想的一個良序}。事實上，這兩個假設立即推出 $\mR$ 中每個理想都有一個由有限多個元素組成的理想基。於是從 $\mR$ 中元素的良序出發，轉到 \NFolio{30}{46}$\mR$ 的所有有限子集的一個準字典序排列，\footnote{這應理解如下：有限子集 $\mathfrak A_n$ 的元素 $a_1,\ldots,a_n$ 被如此標記，使指標的次序同 $\mR$ 中給定的良序一致。每個子集 $\mathfrak A_n$ 都先於含 $m>n$ 個元素的子集。若 $\mathfrak A_n$ 與 $\mathfrak B_n$ 是具有同樣多元素的子集，則稱 $\mathfrak A_n$ 早於 $\mathfrak B_n$，如果第一個與相應的 $b_i$ 不同的元素 $a_i$ 在 $\mR$ 的良序中先於 $b_i$。這樣，每個有限子集系統都配有一個第一元素 $\mathfrak A_n$。\par 在給定 $\mR$ 的良序時，因此不需要進一步的選擇公設；特別地，若 $\mR$ 可數，如代數數域的情形，就完全不涉及選擇公設。\par 關於選擇公設在理想論中的作用，Idealtheorie 注 $^{9)}$ 曾有所指出，但未作詳論。} 並給每個理想指定一個卓異基，即在各種可能基中按有限子集良序排在第一位的基；於是，隨著有限子集被良序化，理想也被良序化。

\textbf{定理 I。} \emph{在假定因子鏈條件時，$\mR$ 中每個理想都允許表示為有限多個不可約理想的最小公倍數；這裡不可約理想是指不能表示為兩個真因子的最小公倍數的理想。}

為證明這一點，只須說明：若定理 I 對某個理想 $\mm$ 不成立，則 $\mm$ 有一個真因子，定理 I 對這個真因子同樣不成立；由此便可構造一條不在有限步後中止的因子鏈，同所假定的因子鏈條件相矛盾。事實上，$\mm$ 必須是可約的，因為否則 $\mm=[\mm]$ 就給出了所需的表示。若 $\mm=[\ma,\mb]$，則定理 I 不可能同時對 $\ma$ 和 $\mb$ 成立；否則 $\mm$ 的相應表示也會隨之得到。因此，存在 $\mm$ 的真因子，使定理 I 對它們不成立；令 $\ma_1$ 為這些理想中按理想良序排在第一位者。再按同樣方式從 $\ma_1$ 構造一個真因子 $\ma_2$，一般地從 $\ma_i$ 構造一個真因子 $\ma_{i+1}$，就得到一條定義良好且不在有限步後中止的因子鏈，違背假設。\footnote{顯然，若對全體模的系統假定因子鏈條件，則定理 I 對模領域也同樣成立。定理 I 具有純粹集合論性質；同時，它也是證明中唯一使用理想良序的定理。它所涉及的是如下與一切運算無關的集合論概念：\par 在集合 \(\mathfrak M\) 中，指定其冪集的一個子集 \(\Sigma\)，也就是一個子集系統。假定 \(\Sigma\) 已被良序化；並把 \(\Sigma\) 的元素例如稱為 \(\Sigma\)-集合。在 \(\Sigma\) 中假定\emph{鏈條件}：每條 \(\Sigma\)-集合鏈 \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\)，只要 \(\mathfrak A_\nu\) 是 \(\mathfrak A_{\nu-1}\) 的真上集，就在有限步後終止。若一個 \(\Sigma\)-集合 \(\mathfrak A\) 是兩個 \(\Sigma\)-集合的交，而這兩個集合都是 \(\mathfrak A\) 的真上集，則稱它為\emph{可約}的，在相反情形下稱為不可約的。上述論證於是表明：\emph{每個 \(\Sigma\)-集合都可表示為有限多個不可約 \(\Sigma\)-集合的交。}}

\NFolio{30}{47}由於預設了因子鏈條件，按 §\,5, 2 可以徑稱準素理想。準素性和不可約性之間的聯繫由下述定理給出：

\textbf{定理 II。} \emph{在假定因子鏈條件時，每個不可約理想都是準素理想；換言之，每個非準素理想都是可約的。}

過渡到剩餘類環 $\mR\mid\mm$ 時，由於同態性，因子鏈條件保持成立；$\mm$ 作為最小公倍數的表示對應於零理想的表示；並且由於第一同構定理（§\,4, 3），$\mm$ 的準素因子又對應於 $\mR\mid\mm$ 中的準素理想，反過來也一樣。因此可以只限於剩餘類環中零理想的分解。由於這個環仍是同樣一般性的環，可以從一開始就假定待分解的理想是 $\mR$ 的零理想。

於是，設 $\mR$ 的零理想不是準素理想；則至少存在一對理想 $\ma,\mb$，其中還可以假定 $\mb$ 為主理想，使得 $\ma\ne(0)$，並且對每個 $\varkappa$ 都有 $\mb^\varkappa\ne(0)$，而 $\ma\mb=(0)$。形成按假設在有限步後中止的理想商因子鏈 $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$；設例如 $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$ 等於這條鏈中所有後繼理想；也就是說，$\mt=\mt:\mb$，或者 $\mb$ 對 $\mt$ 相對素。進一步，$\mt$ 作為 $\ma$ 的因子不同於零理想，並且對每個指數 $\varkappa$，$\mb^\varkappa$ 也不同於零。為了證明定理 II，因此只須證明一個表示 $
(0)=[\mt,\mb^{m+1}]
$。\par 按定義有 \[
\mb^{m-1}\mt\equiv0(\ma),\qquad\text{因而}\qquad \mb^m\mt=(0),
\] 所以只剩下證明：\[
\mc=[\mt,\mb^{m+1}]\equiv0(\mb^m\mt).
\] 這由 $\mb$ 是主理想並且對 $\mt$ 相對素這兩個假設推出。$\mc$ 中每個元素 $c$，由於可被 $\mb^{m+1}$ 整除，都允許一個表示；這裡 $n$ 表示一個整數符號：\[
 c=k b^{m+1}+n b^{m+1}=r b^m,
\] 其中 $r$ 又表示 $\mR$ 中一個元素。由 $c\equiv0(\mt)$ 得到 $r b^m\equiv0(\mt)$，並由 $\mt:\mb=\mt$ 得到 $r\equiv0(\mt)$。這樣便有 $c\equiv0(\mt\mb^m)$，定理 II 得證。

\textbf{定理 III。}\emph{在假定因子鏈條件時，每個理想都可作一個最短表示，即表示為有限多個屬於不同素理想的、因而為最大準素分量的最小公倍數}\footnote{其中相伴素理想和孤立分量唯一確定。參見 Idealtheorie，或 W. Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. 90 (1923), 第 55--64 頁。在 §\,7 中將對那裡出現的簡單特殊情形直接證明唯一性；在那裡被認明為唯一的準素理想正是孤立分量。}。

\NFolio{30}{48}為得到這種表示，只須把依定理 I 存在的不可約理想表示------從而依定理 II 是準素理想表示------換成一個最短表示，這是始終可以做到的。把屬於同一素理想的準素理想合併，便依 §\,5, 3 得到所求表示。準素分量可稱為最大的，因為其中任意幾個的最小公倍數已不再是準素理想。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 7.\par}
\vspace{0.35em}
{\bfseries\large 假定雙鏈條件下的理想論。\par}
\end{center}\nopagebreak[4]

同目前已經發展出的理論相比，這裡得到的簡化建立在 1. 和 2. 中將給出的引理上。

1. \emph{若在一個無零因子的交換環中倍數鏈條件成立，則該環同時就是一個域。} 需要證明的是，對 $a\ne0$，方程 $ax=b$ 在環中總有一個解。它不可能有多於一個解，則由環被假定無零因子推出。

令 $\ma$ 為由 $a$ 導出的主理想。按假設，冪的序列在有限步後中止；設 $\ma^m$ 等於所有後繼冪。若 $\mb$ 表示由 $b$ 導出的主理想，則有 \[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{其中}\quad \ma^{m+1}\mb=(a^{m+1}b).
\] 這特別給出元素 $a^m b$ 的一個表示，其中 $n$ 表示一個整數符號：\[
 a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\] 其中 $c$ 又是 $\mR$ 中的元素。由於按假設沒有零因子，由此得到 $b=ac$，從而證明了域性質。

2. 由 1. 立即得到下面的\par \emph{引理：} \emph{若在一個交換環中倍數鏈條件成立，則一個素理想沒有任何不同於 $\mo$ 的真因子。}

同樣得到\emph{補充}。\emph{若只滿足公理 II--模每個不同於零理想的理想的倍數鏈條件------則每個不同於零理想的素理想沒有任何不同於 $\mo$ 的真因子。}

\NFolio{30}{49}事實上，模素理想 $\mpideal$ 的剩餘類環按定義是無零因子環；又因同態性，倍數鏈條件在其中也成立，所以依 1. 它是一個域。由於 $\mpideal$ 的因子同該剩餘類環中的理想一一對應，$\mpideal$ 沒有任何不同於 $\mo$ 的真因子\footnote{這裡並不要求 $\mR$，從而也不要求 $\mo$------由 $\mR$ 全體元素組成的單位理想------具有單位元，儘管依 1. 剩餘類環中存在單位類。最簡單的例子是全體偶數組成的系統；它屬於補充的較弱情形。}。

\textbf{定理 IV。} \emph{若在一個交換環中雙鏈條件成立，則在一個理想的每個最短表示中，那些不屬於單位理想 $\mo$ 的準素分量都是唯一確定的。}

\emph{補充。} \emph{在假定公理 I 和 II 時，定理 IV 對每個不同於零理想的理想成立。}

設 $
\mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
$ 是 $\mm$ 由最大準素分量給出的兩個最短表示，並設 $\mo,\mpideal_1,\ldots,\mpideal_r$ 以及 $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}$ 分別是相伴素理想。若沒有出現屬於 $\mo$ 的準素理想，就省去 $\mq$ 或 $\mbar\mq$。由於 $
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm)
$，每個 $\mbar\mpideal_i$ 必整除某個 $\mpideal_i$，所以依引理與它相同。反過來，每個 $\mpideal_k$ 也必與某個 $\mbar\mpideal_k$ 相同；因此，不同於 $\mo$ 的素理想彼此一致，可編號為 $\mpideal_\lambda=\mbar\mpideal_\lambda$。又有 $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$，從而 $\mq_\lambda\equiv0(\mbar\mq_\lambda)$，因為其餘分量不被 $\mpideal_\lambda$ 整除，因而對 $\mbar\mq_\lambda$ 相對素。反向同理有 $\mbar\mq_\lambda\equiv0(\mq_\lambda)$，所以不屬於 $\mo$ 的準素分量唯一確定。最後，若 $\mq$ 確實出現，則由表示的最短性，$\mbar\mq$ 也必出現；這樣也證明了相伴素理想的唯一性。這個唯一性證明還表明，任何不含屬於 $\mo$ 的準素分量的表示本身就是最短的。

3. 若在雙鏈條件的假設之外再加上單位元的存在，則定理 IV 加強為：

\textbf{定理 V。} \emph{若在一個帶單位元的交換環中雙鏈條件成立，則每個理想都可唯一地表示為有限多個兩兩互素的準素理想的乘積。}

\emph{補充。} \emph{在假定公理 I、II、III 時，定理 V 對每個不同於零理想的理想成立。}

由於單位元存在，有 $\mo^2=\mo$，於是每個屬於 $\mo$ 的準素理想都等於 $\mo$，因而不能出現在一個不同於 \NFolio{30}{50}$\mo$ 的理想的最短表示中。因此，按定理 IV，準素分量唯一確定。同時，任何表示在刪去 $\mo$ 後都會成為一個最短表示。按 2. 中的引理，兩個不同的素理想總是互素的；於是其準素分量也同樣互素，最小公倍數就成為乘積。

由這些假設還得到下面的

\emph{引理。} \emph{在一個帶單位元並滿足雙鏈條件的交換環中，除單位理想外，對理想 $\mm$ 相對素的素理想，恰好就是那些不整除 $\mm$ 的素理想。相對素與互素這兩個概念重合。}

\emph{補充。} \emph{在假定公理 I、II、III 時，須假定 $\mm$ 不同於零理想。}

若 $\mpideal$ 不整除 $\mm$，則它不同於所有屬於 $\mm$ 的素理想；依 2. 中的引理，它不被其中任何一個------都不同於 $\mo$ 的------素理想整除。所以 $\mpideal$ 對每個準素分量相對素，從而對 $\mm$ 相對素。同時 $\mpideal$ 同每個準素分量互素，從而同 $\mm$ 互素。

若 $\mpideal\ne\mo$ 整除 $\mm$，則它必與一個相伴素理想相同。例如設它屬於分量 $\mq=\mq_1$，則 $\mq:\mpideal$ 是 $\mq$ 的真因子，因為 $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$；$\not\equiv0(\mq)$。同時，$\mq:\mpideal$ 作為 $\mpideal^{\varrho-1}$ 的因子，只能被一個素理想 $\ne\mo$ 整除，因而是準素的。由於分解的唯一性，可被 $\mm:\mpideal$ 整除的乘積 $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$ 也成為 $\mm$ 的真因子；所以 $\mpideal$ 不對 $\mm$ 相對素。

因此，一個理想 $\mt\ne\mo$ 當且僅當屬於 $\mt$ 的素理想沒有一個整除 $\mm$ 時，才對 $\mm$ 相對素；在這種情形下，$\mt$ 也同 $\mm$ 互素。反過來，兩個互素理想總是互相相對素（§\,5, 5）；所以在上述假設下，這兩個概念重合。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 8.\par}
\vspace{0.35em}
{\bfseries\large 在分式域中整閉條件下的理想論。\par}
\end{center}\nopagebreak[4]

到目前為止所發展的理想論，現在要通過加入最後兩個公理而加強為通常的形式。

1. \emph{引理。} \emph{設 $\mR$ 是帶單位元且無零因子的交換環，並且在 $\mR$ 中假定因子鏈條件成立（公理 \NFolio{30}{51}I、III、IV），那麼由 $\ma=\ma\mb$ 和 $\ma\ne(0)$ 總能推出 $\mb=\mo$。所以，對所有不同於零理想和單位理想的理想，都有 $
        \mc^\varrho\ne\mc^{\varrho+1}
$}\footnote{相反，在同樣的假設下，\emph{不能}從 $\ma\mb=\ma\mc$ 推出 $\mb=\mc$，如下例所示，其中 $\mR$ 取為關於 $x,y$ 的、係數取自一個域的多項式領域：$\ma=(x,y)$；$\mb=(x^2,xy,y^2)$；$\mc=(x^2,y^2)$。事實上 $\ma\mb=\ma\mc=\ma^3$；但 $\mb\ne\mc$。}。
\par 證明與 §\,1, 3 的引理相同，因為可把 $\ma\mb$ 看成關於 $\mb$ 的有限模。令 $\alpha_1,\ldots,\alpha_n$ 是由公理 I 保證存在的 $\ma$ 的一個理想基；由 $\ma=\ma\mb$ 得到方程組 $
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$ 其中當 $i=1,\ldots,n$ 時 $b_{ik}\equiv0(\mb)$。

由於 $\mR$ 被假定為無零因子，由此得到 $|b_{ik}-e_{ik}|=0$，其中 $i\ne k$ 時 $e_{ik}=0$，而 $e_{ii}=e$。由方程 $
        e^n+b_1e^{n-1}+\ldots+b_n=0
$ 其中 $b_i\equiv0(\mb)$，便得到 $e\equiv0(\mb)$，從而 $\mb=\mo$。

2. 現在只需證明：在公理 I 至 IV 之外再加上\emph{分式域中整閉性}（公理 V）的假定，就可推出每一個不同於零理想的\emph{準素理想都是它的相伴素理想的一個冪}。由此得到的表示 $
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
$ 對所有不同於零理想的理想的\emph{唯一性}，已經由定理 V 和 1. 中的引理證明；同時也已經證明，這些素理想沒有任何不同於單位理想的真因子。證明先借助 Dedekind 推論 II（§\,1, 4）對指數二給出；一般情形則用完全歸納法。

\emph{引理。}\emph{在假定公理 I 至 V 時，指數為二的準素理想除 $\mq=\mpideal^2$ 外別無其他。}

為證明這一點，須說明：由 $
        \mpideal^2\equiv0(\mq);
        \ \mq\equiv0(\mpideal);
        \ \text{但 }\mq\not\equiv0(\mpideal^2)
$ 必然推出 $\mq$ 等於 $\mpideal$。於是設 \[
        c\equiv0(\mq);
        \qquad\text{因此 } c\equiv0(\mpideal);
        \qquad\text{但 } c\not\equiv0(\mpideal^2).
\] 由 §\,7, 3 的引理，$\mo c:\mpideal$ 是 $\mo c$ 的真因子；所以存在一個元素 $b$，使得 \[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{但 }b\not\equiv0(\mo c);
\] 因此 $\gamma=b/c$ 不是整的，即它屬於分式域而不屬於 $\mR$。

現在須證明 $b\not\equiv0(\mpideal)$；由於 $\mq$ 是屬於 $\mpideal$ 的準素理想，由此便得到 $\mpideal\equiv0(\mq)$。

依 Dedekind 推論 II，存在 $\mR$ 中的元素 $m,n$，使得 $
        \gamma=b/c=m/n
$ 並且 $m^2/n$ 也不是整的；也就是說，\[
        bn=mc;
        \qquad m\not\equiv0(\mo n);
        \qquad m^2\not\equiv0(\mo n)
\] 把 $b\mpideal$ 乘以 $m$，得到 \[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{因而}\qquad \equiv0(\mo nb)
        \qquad\text{並由此得}\qquad m\mpideal\equiv0(\mo n),
\] \NFolio{30}{52}最後一步成立是因為所論的環沒有零因子。由此得到 \[
        m\not\equiv0(\mpideal)\quad\text{因為}\quad m^2\not\equiv0(\mo n)\quad\text{且}\quad n\equiv0(\mpideal);
\] 後者由 §\,7, 3 的引理得出，因為由於 $m\not\equiv0(\mo n)$，$\mo n:\mpideal$ 是 $\mo n$ 的真因子。四個關係 \[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\] 則給出 $b\not\equiv0(\mpideal)$。事實上，因為 $\mpideal^2$ 是準素的，先有 $mc\not\equiv0(\mpideal^2)$；再由 $bn=mc$ 得到 $b\not\equiv0(\mpideal)$。引理得證。

3. \emph{引理。}\emph{在假定公理 I 至 V 時，指數為 $\varrho$ 的準素理想除 $\mq=\mpideal^\varrho$ 外別無其他。}

該引理可由 2. 中的引理推出，無須再使用這些公理\footnote{從引理 2 推出引理 3 的證明，見 Masazo Sono, On Congruences II, §§\,9 和 10。參見注 $^{19)}$。}。為了證明，首先須說明：

        \emph{若} $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$，\emph{則對每個} $\sigma$ \emph{有} $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$。

由 2. 中的引理，有 $\mpideal=(\mo c,\mpideal^2)$。所以，若假定 $
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma)
$，則乘以 $\mpideal$ 並應用分配律，得到 \[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\] 待證的引理可化為如下第二種表述：

        \emph{若} $\mq\equiv0(\mpideal^\sigma);
        \ \not\equiv0(\mpideal^{\sigma+1})$，\emph{並且} $\mpideal^{\sigma+\lambda}\equiv0(\mq)$，\emph{其中} $\lambda\geqq1$，\emph{則} \emph{也有} $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$。

因為由於 $\mq\equiv0(\mpideal)$；$\not\equiv0(\mpideal^{\varrho+1})$，對每個準素理想都存在這樣的指數 $\sigma\geqq1$；這裡 $\mq\not\equiv0(\mpideal^{\varrho+1})$ 由 $\mpideal^\varrho\equiv0(\mq)$ 以及按 1. 中的引理成立的 $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ 推出。有限次應用第二種表述，便得到 $\mpideal^\sigma\equiv0(\mq)$，從而 $\mq=\mpideal^\sigma$。

在第二種表述的假設下，利用 $\mpideal^\sigma$ 的上述表示，對 $\mq$ 中每個元素 $q$ 都有 \[
        q\equiv bc^\sigma(\mpideal^{\sigma+1})
        \qquad\text{其中 } b\not\equiv0(\mpideal)
        \quad\text{或}\quad
        bc^\sigma\equiv0(\mq,\mpideal^{\sigma+1}).
\] 由於 $(\mq,\mpideal^{\sigma+1})$ 是準素理想，由此得到 $
        c^\sigma\equiv0(\mq,\mpideal^{\sigma+1})$ 或者 \[
        c^{\sigma+\lambda-1}\equiv0(\mq,\mpideal^{\sigma+\lambda})\quad\text{從而}\quad\mpideal^{\sigma+\lambda-1}\equiv0(\mq).
\]

4. 總結起來得到：

\textbf{定理 VI。} \emph{若在一個交換環中公理 I 至 V 成立，則每個不同於零理想和單位理想的理想，都可唯一地表示為有限多個不同於零理想和單位理想的素理想的冪的乘積；這些素理想沒有任何不同於單位理想的真因子。}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 9.\par}
\vspace{0.35em}
{\bfseries\large 由所假定的分解推出公理。\par}
\end{center}\nopagebreak[4]

\NFolio{30}{53}為了也能反過來從通常理想分解的存在推出這些公理，而這種通常理想分解按定理 VI 又由公理 I 至 V 推出，必須以下列形式來假定分解。

\emph{假設。} \emph{在交換環 $\mR$ 中，每個不是由零元或單位元導出的理想，都可唯一地表示為素理想冪的乘積。這些素理想是並非由單位元導出的單純理想；也就是說，它們沒有不同於 $\mo$ 的真因子；反過來，所有單純理想都是素理想。這裡的唯一性以如下嚴格形式成立：對每個不是由零元或單位元導出的理想，都有 $
        \ma^\varrho\ne\ma^{\varrho+1}
$。}

這裡並不預先假定單位元存在；若沒有單位元，則「不是由單位元導出」這一條件不構成任何限制。

1. \emph{證明公理 III（單位元的存在）。} 假定公理 III 不成立；須證明 $\mo^2$ 是單純理想卻不是素理想，從而與假設矛盾。由唯一性假設，$\mo\ne\mo^2$；所以 $\mo\not\equiv0(\mo^2)$，而 $\mo^2\equiv0(\mo^2)$，因而 $\mo^2$ 不是素理想。但 $\mo^2$ 是單純的；因為 $\mo^2$ 不可能被任何不同於 $\mo$ 的素理想整除，所以依所假定的乘積表示，它沒有任何不同於 $\mo$ 或 $\mo^2$ 的因子。

2. \emph{證明公理 IV（環沒有零因子）。} 若 $a$ 是零因子，即 $ab=0$，但 $a\ne0$ 且 $b\ne0$，則把由 $a$ 和 $b$ 導出的主理想的表示相乘，得到 $
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k}
$ 其中各 $\mpideal$ 都不同於零理想和單位理想；後一點是因為單位元已經存在。把這個表示取成最短的，意即刪去任何一個因子都會給出零理想的一個真因子；由於關於零理想並未假定唯一表示，這個條件並非自動成立。若該表示中只出現一個素理想，則 \NFolio{30}{54}$
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1}
$ 與嚴格唯一性要求矛盾。若出現一個以上的素理想，則 \[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\] 因為單位元存在，$\mpideal_1$ 同其餘各素理想互素。這裡同樣得到與嚴格唯一性要求的矛盾。

3. \emph{證明公理 I 和 II（鏈條件）。} 這些假設對每個非零理想給出：\emph{整除關係蘊含乘積表示}；也就是說，由 $\mm\equiv0(\ma)$ 和 $\ma\ne\mo$ 得到 $\mm=\ma\mb$，其中 $\mb\not\equiv0(\mm)$。設 \[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\quad\text{且}
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\] 於是每個 $\mbar\mpideal$ 都同某個 $\mpideal$ 相同，並且 $\sigma_i\leqq\varrho_i$；所以斷言成立，可取 $\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$，其中某些 $\sigma_i$ 當然可以為零。因而，$\mm$ 只有有限多個因子，恰好對應於有限多個組合 $0\leqq\sigma_i\leqq\varrho_i$；所以模 $\mm$ 的剩餘類環滿足雙鏈條件。這樣便證明了公理 I 和 II：因子鏈條件在 $\mR$ 本身中也成立，因為零理想的每個真因子都不是零理想。

\emph{公理} V \emph{即分式域中的整閉性的證明}，要用到理想分解的通常推論；所以須先推導這些推論。

4. \emph{模每個非零理想的剩餘類環都是主理想環。}可假定該理想不同於單位理想，因為對只含零元的剩餘類環，斷言顯然成立。

先設該理想是準素的，$\mq=\mpideal^\varrho$，並且 $c\equiv0(\mpideal)$；$\not\equiv0(\mpideal^2)$，則由 3. 推出 $\mo c=\mpideal\ma$，其中 $(\ma,\mpideal)=\mo$。於是對每個 $\sigma\leqq\varrho$ 有 $
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$；因而，在模一個準素理想的剩餘類環中，每個理想都是主理想。現在一般地設 \[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{其中 }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{設}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\] 為剩餘類環作為直和的相應表示（§\,4, 5）。這時 $\mbar\ma_i$ 同構於 $\mR\mid\mq_i$，所以 $\mbar\ma_i$ 中每個理想都是主理想。若 $\mbar\mc$ 是剩餘類環中的任意理想，則 $\mbar\ma_i\mbar\mc$ 是主理想 $\mbar\ma_i\mbar c_i$；於是得到 \[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\] \NFolio{30}{55}其中置 $\mbar c=\mbar c_1+\ldots+\mbar c_r$。因為由於 $\mbar\ma_i\mbar\ma_k=(0)$ 以及 $\mbar c_i\equiv0(\mbar\ma_i)$，$\mbar\ma_i$ 中的主理想 $\mbar\ma_i\mbar c_i$ 與 $\mbar\ma_i\mbar c$ 相同。

主理想環定理還可表述如下：

\emph{若 $\mc$ 是任意理想，則可把它乘以一個同給定理想 $\mb$ 互素的理想而化為主理想。}

事實上，置 $\mm=\mb\mc$；則 $\mc$ 模 $\mm$ 後成為主理想，即 $
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$ 所以 $\mo c=\mc\ma$ 且 $(\ma,\mb)=\mo$。

5. \emph{分式理想的理論。} 分式域 $\mK$ 中的每個有限 $\mR$-模稱為\emph{分式理想}。

\textbf{定理。}\emph{$\mK$ 中不同於零模的有限 $\mR$-模關於乘法構成 Abel 群。}

兩個有限 $\mR$-模的積仍是有限 $\mR$-模；乘法滿足結合律和交換律；由於 $\mA=\mo\mA$，單位理想是這個系統的單位元。因此，只須證明方程 $\mathfrak A\mX=\mo$ 在有限 $\mR$-模的系統中總有解。

\textbf{預備說明。}若方程 $\mathfrak A\mT=\mathfrak B$ 有且只有一個解，則 $\mT$ 等於模商 $\mathfrak B:\mathfrak A$（§\,5, 4）。因為 \[
        \mT\equiv0(\mathfrak B:\mathfrak A);\quad
        \text{因而 }\mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A\cdot(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{或}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\] 現在先設 $\mathfrak A$ 是\emph{主模}，$\mathfrak A=(\alpha)$；則 $\mX=(e/\alpha)$ 是 $\mathfrak A\mX=\mo$ 的解，並且 $\mX$ 仍是有限 $\mR$-模。由此得到：\emph{每個有限 $\mR$-模都是 $\mR$ 中兩個理想的模商}，這也說明了「分式理想」這一名稱。事實上，設 $\tau_1,\ldots,\tau_r$ 是 $\mT$ 的一個模基，置 $\tau_i=t_i/a$，並令 $\mt$ 是 $\mR$ 中由 $t_i$ 導出的理想；則 $\mo a\cdot\mT=\mt$，所以依預備說明 $\mT=(\mt:\mo a)$，這裡的商取在 $\mK$ 中。

現在可以一般地給出 $\mathfrak A\mX=\mo$ 的解。置 $\mathfrak A=\ma:\mo c$，並取 $\mb$ 使 $\ma\mb$ 等於主理想 $\mo a$。於是得到 $
        \mathfrak A c=\ma$ 由此 $
        \mathfrak A\mb c=\mo a$ 或者 $
        \mathfrak A\cdot(\mb c:\mo a)=\mo$；這裡 $\mX$ 是一個理想除以一個主理想所得的商，所以仍是有限 $\mR$-模。由這樣\emph{已經證明的群性質}還可得到：\emph{任意兩個理想的模商 $\ma:\mb$}，作為方程 $\mb\mX=\ma$ 的解，\emph{是有限 $\mR$-模}。

6. 由群性質得到以下進一步推論。

\NFolio{30}{56}6$\alpha$. \emph{可以約去}；也就是說，$\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ 當且僅當 $\mathfrak T=\mathfrak A:\mathfrak B$。事實上，從 $\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M$ 得到 $\mathfrak T\mathfrak B=\mathfrak A$，反過來也一樣。

6$\beta$. 每個\emph{分式理想}（有限 $\mR$-模）\emph{都有一個表示}：$\mathfrak C=\ma:\mb$，\emph{其中} $\ma$ \emph{和} $\mb$ \emph{互素}；這個條件\emph{唯一地確定} $\ma$ 和 $\mb$。表示的可能性由 5. 和 6$\alpha$ 得到；而從 $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ 得到 $\ma\mbar\mb=\mb\mbar\ma$，若 $\ma,\mb$ 以及 $\mbar\ma,\mbar\mb$ 各自互素，便得到唯一性。

6$\gamma$. 每個\emph{由非整}（即屬於 $\mK$ 而不屬於 $\mR$ 的）\emph{元素導出的主模} $\mo\eta$ \emph{都可表示為主理想之商，使得分子的任何冪都不被分母整除}。設 $\mo\eta=\mb:\mc$ 為約簡後的表示，因而 $(\mb,\mc)=\mo$；再（依 4.）設 $\mo b=\mb\ma$ 且 $(\ma,\mc)=\mo$。於是 $
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc
$，又由於 $\ma\mc=\mo b:\mo\eta$，$\ma\mc$ 也成為主理想，所以 $
        \mo\eta=\mo b:\mo c
$。但由於 $(\ma,\mc)=\mo$ 和 $(\mb,\mc)=\mo$，$\ma\mb$ 的任何冪都不被 $\mc$ 整除。

7. \emph{證明公理} V，\emph{即分式域中的整閉性。}由 6$\gamma$，每個 \emph{$\mK$ 中的非整元素都有一個商表示} $
        \eta=a/c
$ 使得在 $\mR$ 中\emph{分子的任何冪都不被分母整除}。因為由 $\mo\eta=\mo b:\mo c$ 可知，$\eta$ 與商 $b/c$ 只相差 $\mR$ 中的一個單位。這樣的元素 $\eta$ 不可能滿足任何把它刻畫為關於 $\mR$ 為整的方程；因為由 $
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
$ 會得到 $\mR$ 中的 $a^n\equiv0(\mo c)$。

8. 推論：\emph{若交換環 $\mR$ 滿足公理 I 至 IV，並且每個準素理想都不可約，則公理 V，即分式域中的整閉性，也成立。} 由於公理 I 至 III，每個素理想冪 $\mpideal^\varrho$ 同時是準素理想；特別是對 $\mpideal^2$ 也是如此；因此依假設 $\mpideal^2$ 是不可約理想。由此須證明表示 $
        \mpideal=(\mo c,\mpideal^2)
$ 因為這樣便由 §\,8, 3 的引理得到每個準素理想都是素理想冪，而這同其餘假設一起依 7. 推出整閉性。

由因子鏈條件，有 $
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2)
$ 其中作為 $c$ 的乘子的，只須考慮模 $\mpideal$ 的剩餘類，而且可假定 $c$ 關於模 $\mpideal$ 的剩餘類域線性無關。若 $k>1$，由這種線性無關性便得到一個表示：$
        \mpideal^2=[\mq_1,\mq_2]$，其中置 $\mq_1=(\mo c_1,\mpideal^2)$ 和 $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$；於是 $\mq_1$ 和 $\mq_2$ 都成為 $\mpideal^2$ 的真因子，而 $\mpideal^2$ 就會可約，與假設矛盾。因此 $\mpideal=(\mo c,\mpideal^2)$ 以及由此推出的結論得證。

反過來，由公理 I 至 V \NFolio{30}{57}立即可知每個準素理想都不可約，因為素理想冪 $\mpideal^\varrho$ 不可能表示為形如 $\mpideal^\sigma$ 和 $\mpideal^\tau$ 的真因子的最小公倍數。

9. \emph{若允許環中有零因子，則由公理 I 至 III 以及分式環中的整閉性，並不能推出每個準素理想都不可約}\footnote{參見注 $^{12)}$。}。令 $\mT$ 是一個滿足除整閉性外公理 I 至 IV 的環；這種環確實存在。例如，若 $\mR$ 滿足公理 I 至 V，則在 $\mR$ 的分式域的有限擴張域中，除全體關於 $\mR$ 為整的元素所成系統外，各個有限階都是這樣的環（§\,3, 2）。由推論 8，$\mT$ 中存在\emph{可約}的準素理想 $\mq$。令 $\mpideal^\sigma$ 是 $\mq$ 的一個真倍數，並令 $\mbar\mR$ 為剩餘類環 $\mT|\mpideal^\sigma$；於是與 $\mq$ 對應的理想 $\mbar\mq$ 是一個不同於零理想的\emph{可約}準素理想。在 $\mbar\mR$ 中，公理 I 至 III 成立，而且分式環中的整閉性也成立。事實上，因為 $\mT$ 中每個不被 $\mpideal$ 整除的元素都同 $\mpideal^\sigma$ 互素，所以 $\mbar\mR$ 中所有正則元素都是單位；因而 $\mbar\mR$ 與它的分式環相同。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 10.\par}
\vspace{0.35em}
{\bfseries\large 雙鏈條件與合成列。\par}
\end{center}\nopagebreak[4]

下文將證明，對於任意假定為良序的模領域（§\,2），\emph{雙鏈條件成立這一假設}------即每條模的因子鏈和每條模的倍數鏈都在有限步後終止------與\emph{存在合成列這一假設}等價\footnote{該領域中的模關於加法構成 Abel 群；確切地說，因為乘子領域由 $\mR$ 中的元素組成，所以它們是\emph{廣義} Abel 群。由於所論的是 Abel 群，合成列的概念與主列的概念重合。若把「模」理解為任意一個非交換的、也可以是廣義的群的全體正規子群，本節的定理仍然成立。這裡採用的記號與前文略有不同，正是為了使人聯想到群論。}。把模領域特殊化為交換環，便得到該環全體理想系統的相應結論；此時在第 2 點中須處處把模同構換成環同構。

若在模領域 $\mG$ 中，除 $\mG$ 本身和零模 $\mE$ 外再無其他 $\mR$-模，則稱 \NFolio{30}{58}$\mG$ \emph{單純}。若 $\mG|\mA$ 單純，則稱模 $\mA$ \emph{在 $\mG$ 中單純}（極大正規子群）。

\emph{倍數鏈} $
        \mG,\mA_1,\ldots,\mA_r,\mE
$ \emph{稱為 $\mG$ 的長度為 $r$ 的合成列}，如果鏈中所有模互不相同，而且每一個模都\emph{在前一個模中單純}，也就是說，剩餘類模（商群）$\mA_{i-1}|\mA_i$ 以及 $\mG|\mA_1$ 和 $\mA_r$ 都是單純模領域。通過形成剩餘類模 $\mG|\mA$，$\mG$ 中存在一條止於 $\mA\ne\mE$ 的合成列這一情形，可以歸結為通常的合成列情形。

1. \emph{若假定 $\mG$ 中雙鏈條件成立，則 $\mG$ 中存在合成列}------這裡假定 $\mG\ne\mE$。由 $\mG$ 的良序性和因子鏈條件，可以像在 §\,6 中那樣，藉助準字典序得到全體模所成系統的一個良序。憑藉這個良序，由因子鏈條件的假設推出至少存在一個\emph{在 $\mG$ 中單純的模}。事實上，令 $\mE_1$ 為該良序中 $\mE$ 的第一個真因子，一般地令 $\mE_i$ 為 $\mE_{i-1}$ 的第一個真因子，則完全確定的鏈 $
        \mE,\mE_1,\ldots,\mE_i,\ldots
$ 在有限步後終止，因而必然導向一個在 $\mG$ 中單純的模 $\mA_1$。若 $\mA_1\ne\mE$，則用同一方法可得一個在 $\mA_1$ 中單純的模 $\mA_2$；一般地，若 $\mA_{i-1}\ne\mE$，則存在一個在 $\mA_{i-1}$ 中單純的模 $\mA_i$。這樣便得到一條完全確定的倍數鏈 $
        \mG,\mA_1,\ldots,\mA_i,\ldots
$ 它依倍數鏈條件在有限步後終止，因而給出 $\mG$ 的一條\emph{合成列}。

2. \emph{若假定 $\mG$ 中存在合成列，則 $\mG$ 中雙鏈條件成立。} 證明採用完全歸納法，而且\emph{無須假定} $\mG$ 具有良序。在歸納步驟中，同時還得到 Jordan--Hölder 定理的一個證明，它只以存在合成列為假設\footnote{關於環的情形，參見 Masazo Sono（注 $^{19)}$）, On Congruences I, §\,11--13。該文還討論了非交換群中合成列的對應物，即列 $\mR,\mA_1,\ldots,\mA_r,\mE$，其中每個 $\mA_i$ 都是 $\mA_{i-1}$ 中的理想且在其中單純，但不必是 $\mR$ 中的理想。事實上，只要把倍數鏈理解為 $\mG,\mA_1,\ldots,\mA_i,\ldots$ 這種列，其中每個 $\mA_i$ 都在 $\mA_{i-1}$ 中正規，並相應地定義因子鏈，上述全部論證對於非交換群仍然成立。另參見 Dedekind, Über die von drei Moduln erzeugte Dualgruppe（Math. Ann. 53 (1900), 第 371--403 頁）。該文對於更一般的領域（模群），也只在存在合成列這一假設下證明了 Jordan--Hölder 定理（§\,6, XVI）。在那裡，第二同構定理由一個稍弱的對應關係取代，因而定理的表述也稍弱；但其證明在原理上與這裡給出的證明相同。}。

先設 $\mG$ 單純，即 $r=0$，於是只存在唯一的合成列 $\mG,\mE$。這時下列前提成立：

$\alpha$) 通過每個在 $\mG$ 中單純的模都可以作出一條合成列。\par
$\beta$) \NFolio{30}{59}Jordan--Hölder 定理：每條合成列都有相同的長度，並且商群（剩餘類模）的系統除排列次序外都一致，亦即相應的商群彼此同構。\par
$\gamma$) 通過每個不同於 $\mG$ 的任意的模都可以作出一條合成列。\par
$\delta$) 倍數鏈條件成立。\par
$\varepsilon$) 因子鏈條件成立。

因此，對於每個具有長度為 $\bar r<r+1$ 的合成列的模領域，都可以認為前提 $\alpha)$ 至 $\varepsilon)$ 已經成立。現在要證明它們成立，\emph{假定在 $\mG$ 中存在一條合成列} $
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
$，\emph{其長度為 $r+1$。}

2$\alpha$. 若不存在不同於 $\mA$ 而又在 $\mG$ 中單純的模，則無須證明。於是設 $\mB$ 是一個在 $\mG$ 中單純的模 $\ne\mA$；須證明 $\mG$ 中存在一條\emph{通過 $\mB$ 的合成列}。因為 $\mA$ 和 $\mB$ 都在 $\mG$ 中單純而又彼此不同，所以必有 $(\mA,\mB)=\mG$；再置 $\mM=[\mA,\mB]$，由第二同構定理（§\,4, 2）得到 \[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{且}\qquad
        \mG|\mA\simeq\mB|\mM:
\] 因此 $\mM$ 在 $\mA$ 和 $\mB$ 中都單純。由於 $\mA$ 有一條長度為 $r<r+1$ 的合成列，依前提 $\alpha)$ 和 $\beta)$，$\mA$ 中便有一條長度為 $r$ 且通過 $\mM$ 的合成列，例如 $
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$ 於是 $
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
$ 就是 $\mG$ 中一條通過 $\mB$ 的合成列。

2$\beta$. 為\emph{證明 Jordan--Hölder 定理}，設 \[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{且}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE
 \quad\text{其中 } s\geqq r
\] 是 $\mG$ 的兩條合成列。若這裡 $\mA$ 等於 $\mB$，則由對 $r<r+1$ 成立的前提，一切都已解決。在另一情形下，同 2$\alpha$ 中構造的列 \[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{與}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\] 比較，便得到如下結果：依對 $r<r+1$ \NFolio{30}{60}所作的假設，(1) 與 (3) 的商群系統相同；(2) 與 (4) 的商群系統也相同，因為 (4) 中通過 $\mB$ 的合成列長度為 $r$；所以 $s$ 等於 $r$。再由於 2$\alpha$ 中給出的同構，(3) 與 (4) 之間也一致，從而 (1) 與 (2) 之間一致，於是\emph{Jordan--Hölder 定理得證}。

2$\gamma$. \emph{預備說明。} \emph{設 $\mA,\mB,\mH$ 是 $\mG$ 中的模，並且 $\mB$ 在 $\mA$ 中單純；那麼模} $(\mB,\mH)$ 和 $(\mA,\mH)$ \emph{或者相同，或者} $(\mB,\mH)$ \emph{在} $(\mA,\mH)$ \emph{中單純。} 由第二同構定理（§\,4, 2）得到：\[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{或者——由於 }\mB\equiv0(\mA)\text{ ——}\\
(\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{其中}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\] 這裡 $\mC\equiv0(\mA)$；另一方面，由於 $\mB\equiv0(\mA)$ 和 $\mB\equiv0((\mB,\mH))$，又有 $\mB\equiv0(\mC)$；所以 $\mC$ 位於 $\mA$ 與 $\mB$ 之間，依假設便與 $\mA$ 或 $\mB$ 相同，預備說明由此得證。

現在再令 $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$ 是 $\mG$ 的一條合成列，並令 $\mH$ 是 $\mG$ 中任意一個不同於 $\mG$ 的模。為了證明\emph{有一條合成列通過 $\mH$}，形成模的列 $
        \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH
$ 依預備說明，其中彼此不同的模 $\mG,\mC,\mC_1,\ldots,\mC_s,\mH$ 構成一條從 $\mG$ 到 $\mH$ 的合成列；所以 $\mC$------在 2$\alpha$ 的特殊情形中它與 $\mH$ 重合------是一個在 $\mG$ 中單純的模。因此，由 2$\alpha$，$\mC$ 中存在一條長度為 $r<r+1$ 的合成列；從而依歸納假設，可以在 $\mC$ 中作出一條通過 $\mH$ 的合成列。再添上 $\mG$，便得到 \emph{$\mG$ 中一條通過 $\mH$ 的合成列}。反覆應用這一論證還表明，尤其可以把這樣的合成列取為從 $\mG$ 到 $\mH$ 所構造之列的延長。

2$\delta$. \emph{證明倍數鏈條件。} 仍假定 $\mG$ 中存在一條長度為 $r+1$ 的合成列，並令 $\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ 是一條倍數鏈；這裡假定每一個模都是前一個模的真倍數。假定該鏈從 $\mG$ 開始並不限制一般性，因為總可以把 $\mG$ 添加為首項。由 2$\gamma$，$\mG$ 中存在一條通過 $\mB$ 的合成列，因而 $\mB$ 有一條長度更短的合成列。於是依歸納假設，鏈 $\mB,\mB_1,\ldots,\mB_\nu,\ldots$ 在有限步後終止；添加 $\mG$ 延長而成的鏈也同樣終止。

2$\varepsilon$. \emph{證明因子鏈條件。} \NFolio{30}{61}仍假定 $\mG$ 中存在一條長度為 $r+1$ 的合成列，並令 $\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ 是一條因子鏈；這裡假定每一個模都是前一個模的真因子。假定該鏈從 $\mE$ 開始同樣不限制一般性。由 2$\gamma$，$\mG$ 中存在一條通過 $\mC$ 的合成列，所以 $\mG|\mC$ 中存在一條長度更短的合成列。於是依歸納假設，$\mG|\mC$ 中的因子鏈 $\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ 在有限步後終止。由一一對應------依第一同構定理（§\,4, 2）------原來以 $\mC$ 開始的鏈也在有限步後終止，因此添加 $\mE$ 延長而成的鏈也同樣終止。

\emph{至此已經證明：存在合成列與雙鏈條件成立這兩個假設彼此等價。}

\begin{center}
（1925 年 8 月 13 日收稿。）
\end{center}

\PaperStart{31}{1927}{代數數域或代數函數域的階的判別式定理}\NFolio{31}{82}
\setcounter{footnote}{0}

\section*{31. 代數數域或代數函數域的階的判別式定理}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927)，第 82--104 頁

\emph{埃米·諾特}（哥廷根）\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

眾所周知，\emph{Dedekind} 的判別式定理說：一個素數整除域判別式，當且僅當它至少能被某個素理想的平方整除。

\protect\Example{72}我將在下文證明，這一定理對於（有限）代數數域的所有有限階------也就是說，對於所有含有全體有理整數之環的、由整數構成的環------仍然成立，其表述如下：\emph{一個素數 $p$ \protect\Example{12}整除某個階的判別式，當且僅當在主理想 $(p)$ 的（在該階中成立的）理想分解}\srcfn{1)}{參見 \emph{E. Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 96 (1926), 第 26--61 頁。所有定義均參照該文；下文稱之為「理想論」。以下「階」始終意指「有限階」，「環」意指交換環。}\emph{------分解為最大準素分量------中，至少出現一個真正的準素理想，即一個並非素理想的準素理想。}

\protect\Example{42}因為對於主階，即域中全體整數的系統，除素理想的冪以外不再有別的準素理想，所以 \emph{Dedekind} 的定理由此作為特例得出。

證明通過過渡到該階模 \protect\Example{90}$(p)$ 的剩餘類環，化歸為如下環的分解理論：這些環相對於其內含的一個域具有有限秩；換言之，它們構成一個帶有主單位、以同一個域為係數域的交換超復量系統。在這裡，係數域特別是有理整數模 \protect\Example{89}$p$ 的剩餘類域，而 $(p)$ 的分解在剩餘類環中對應於零理想的分解。

\NFolio{31}{83}\protect\Example{110}\protect\Example{69}因此，若把這種有限秩環稱為\emph{完全可約}的，只要它的零理想可以表示為有限多個素理想的最小公倍數，那麼問題就在於尋找完全可約性的判據。首先得到的判據是：當係數領域為\emph{完美}域時，環完全可約，當且僅當把係數領域擴張為代數閉域後所得的擴張環完全可約。而對於這個擴張環，判別式不為零極易看出正是完全可約性的充要判據；\srcfn{1)}{\emph{Hilbert} 在一個特殊情形中也作類似論證：Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1896。} 又因為階模每個素數所得的判別式化為剩餘類環的判別式，判別式定理於是得到證明。\srcfn{2)}{相關研究也包括非交換情形，但限於\emph{主階}（極大領域）並假定有理整數係數，見於剛剛出版的 \emph{A. Speiser} 的論文: Allgemeine Zahlentheorie, Naturf. Gesellschaft Zürich, 71 (1926), 第 8--48 頁。亦參看該文所引美國文獻。}

若考慮函數域而非數域，則階現在必須包含全體整有理函數的基本領域；對於多個不定元的代數函數或整係數代數函數，則必須包含具有有理整數係數的全體整泛函的基本領域。在這種情形下，剩餘類環中也可能出現\emph{非完美}係數領域的情形；例如在整係數泛函領域的情形下考慮按一個素數所得的剩餘類環時。對於非完美域作為係數領域的情形，須按模素理想後的剩餘類域是第一類擴張域還是第二類擴張域\srcfn{3)}{採用 \emph{Steinitz} 的通用說法，見 J. f. M. 137。參看本文 §\,2 第 4 節的注。}，來區分第一類和第二類素理想，並相應地區分第一類和第二類完全可約性。上面所述判據全都涉及第一類完全可約性，在完美情形中也只會出現這一種。因此，在最一般情形下，\emph{判別式定理}說：\emph{基本領域中的一個素元整除某個階的判別式，當且僅當在 $(p)$ 的理想分解中，至少出現一個真正準素分量，或出現一個第二類素理想。}

對於主階，這一事實最早由 \emph{Kronecker} 在例子中注意到；此前在 Festschrift 中還錯誤地給出僅對數域主階有效的表述，不過沒有完成的證明。對於主階，\emph{Ostrowski}\srcfn{4)}{\emph{A. Ostrowski}: Zur arithmetischen Theorie der algebraischen Größen, Nachr. Gött. Ges. d. Wissensch. 1919。} 給出了上述判別式定理以及與之相連的進一步分歧定理的證明；同時該文也給出詳盡的文獻綜述。最後，\emph{對於相對域的所有階的判別式定理}作為直接推論得出，即通過對基本領域的每個素理想過渡到分式環。這種過渡的思想在特殊情形中已知，\emph{W. Krull}\srcfn{5)}{參見其 Danzig 講演，Jhrbr. d. D. Math. Ver. 34, 第 121 頁。} 從原則上加以強調；在更一般研究的框架下，\emph{H. Grell}\PairedNote{\Here-p31-p83-n6}{6)}{Beziehungen zwischen den Idealen verschiedener Ringe（將發表於 Math. Annalen）。} 給出了分式環的系統理論。

\NFolio{31}{84}這裡對所有階以及對完美和非完美系數領域所作的統一處理，除使用理想論外，還基於一開始就以有限秩環的理論、因而以有限擴張的一般概念為基礎，而不是以由一個本原元生成的擴張概念為基礎。因此，一個階的模基以及其元素之間的關係，取代了域的本原元冪及其定義方程\srcfn{1)}{這一觀點同 \emph{Dedekind} 關於高等複數的看法密切相關：Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1885。}，或者取代了基本型的冪及基本方程。

這樣的模基在對基本領域的每個素元取模後，仍化為剩餘類環的一組基；而即便對主階而言，若基由本原元的冪組成，這一點也未必成立；一旦涉及多個不定元的整係數代數函數，由基本型的冪組成的基也未必如此。\srcfn{2)}{參看 \emph{Ostrowski}，前引文，「第一類不規則性」。} 換句話說：係數取自基本領域的一元多項式領域，按任意定義方程，甚至按基本方程取模後所得的剩餘類環，模 $p$ 未必同主階模 $(p)$ 的剩餘類環同構。通常表述中的主要困難就在於這種同構的消失。由於這裡並不引入這個輔助多項式領域，這些困難也就自動避免。同時，剩餘類環的加法分解理論可以理解為方程乘法分解的對應物；在這裡同樣，分解為互素因子對應於多項式剩餘類環中的加法分解。

須指出，判別式定理只能代表階的一般分歧理論中的第一個定理，正如在主階情形中，判別式定理還伴隨著更精細的分歧理想理論，後者在那裡允許更精確地決定指數。這個指數的決定，依賴於方程準素因子的冪表示，可解釋為從 $\mathfrak p$ 到 $\mathfrak q=\mathfrak p^\varrho$ 的一個合成列長度的決定，並且大概會以這種形式出現在一般分歧理論中。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,1. 域的擴張環。}
\end{center}\nopagebreak[4]

1. 先列出一些\emph{關於任意環的說明}。若 $\mT$ 是一個環，$S$ 是 $\mT$ 中的一個元素系統，則所謂「由 $S$ 在 $\mT$ 中導出的環」，是指 $\mT$ 中所有含有 $S$ 的環的交。相應地定義「由 $S$ 在 $\mT$ 中導出的理想」，或在 $\mathsf{P}$ 是 $\mT$ 的一個子環時定義「由 $S$ 在 $\mT$ 中導出的 $\mathsf{P}$-模」。\srcfn{3)}{參見「理想論」，§\,1。}

若 $\mR$ \NFolio{31}{85}是 $\mT$ 的一個子環，而 $S$ 是 $\mT$ 的一個元素系統，則\emph{由 $\mR$ 與 $S$ 在 $\mT$ 中導出的}環，記作\emph{由把 $S$ 環添加到 $\mR$ 而得到的環} $\mR[S]$。這個環由 $S$ 中元素的所有多項式構成，係數取自 $\mR$，其中相等關係和運算關係由 $\mT$ 中既定的相等關係和運算關係規定。由於這些相等關係和運算關係已經固定，在特殊情形中只需形成所有多項式的一個子系統就夠了，例如只形成以 $\mR$ 為係數、關於 $S$ 的所有線性型。這樣的特殊情形例如（參見第 2 段）出現於：當 $\mR$ 是帶單位元的環，而 $S$ 是同一單位元下的一個域時，所有線性組合 $\sum c_i\gamma_i$，其中 $c_i$ 屬於 $S$、$\gamma_i$ 屬於 $\mR$，構成環 $\mR[S]$。

但是，當只給定環 $\mR$，另外給定一個不含於 $\mR$ 的元素系統 $S$，並給定其相等關係，或者還給定相互運算關係時，也可以構造\emph{由把 $S$ 添加到 $\mR$ 而得的擴張環} $\mR[S]$，方法是證明，總存在一個含有 $\mR$ 和 $S$ 的環，即形式上由 $S$ 中元素、以 $\mR$ 為係數的所有多項式構成，並按通常運算法則規定運算的環。對於相等的定義，除運算法則外仍有完全的自由，唯一限制是必須包含在 $\mR$ 與 $S$ 中已經有效的相等定義。因此只須把那些由於 $\mR$ 與 $S$ 中的相等，以及由於運算，可以從 $\mR$ 與 $S$ 中相等元素以相同方式形成的多項式判為相等。這樣構造出的、含有 $\mR$ 與 $S$ 的環 $\mT$，便同 $\mT$ 中由 $\mR$ 與 $S$ 導出的環一致。\srcfn{1)}{參看 \emph{Steinitz} 對分式域的構造。}

2. \emph{域的擴張環。} 從現在起，\emph{設所論環 $\mathfrak R$ 具有單位元}，且含有一個\emph{域} $\mathsf{P}$ \emph{作為子環}，因而是域的上環。於是 $\mathfrak R$ 的單位元 $e$ 也是 $\mathsf{P}$ 的單位元，而該環是一個 $\mathsf{P}$-模。

若 $\overline{\mathsf{P}}$ 是 $\mathsf{P}$ 的一個擴域，則\emph{通過將} $\overline{\mathsf{P}}$ \emph{環添加到} $\mathfrak R$ \emph{而得到的擴張環} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ 說明如下：

\emph{假定} $\mathfrak R$ \emph{與} $\overline{\mathsf{P}}$ 的集合論的\emph{交} $[\mathfrak R,\overline{\mathsf{P}}]$ \emph{為} $\mathsf{P}$，並進一步假定，$\mathfrak R$ \emph{與} $\overline{\mathsf{P}}$ \emph{中不屬於} $\mathsf{P}$ \emph{的元素之間沒有運算關係}。這個假定總能通過將 $\overline{\mathsf{P}}$ 替換為 $\mathsf{P}$ 的一個等價擴張域，或將 $\mathfrak R$ 替換為一個等價擴張環來實現。\srcfn{2)}{依 \emph{Steinitz}，$\mathsf{P}$ 的兩個擴張域若能互相同構對應且使 $\mathsf{P}$ 逐元素對應於自身，則稱為「等價」。$\mathsf{P}$ 的等價擴張環也相應定義。通過引入新符號，總能造成等價擴張；在下文中，這種使用等價擴張的自由是本質性的。}

把所有在形式上構成的線性組合聲明為 $\overline{\mathfrak R}$ \emph{的元素}：$
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
$ 其中 $\bar c_{i_\lambda}$ \NFolio{31}{86}遍歷 $\overline{\mathsf{P}}$ 的全體元素，$\gamma_{i_\lambda}$ 遍歷 $\mathfrak R$ 的全體元素。\srcfn{1)}{一般約定，$\mathfrak R$ 或 $\overline{\mathfrak R}$ 的元素用希臘字母表示，$\mathsf{P}$ 或 $\overline{\mathsf{P}}$ 的元素用拉丁字母表示。} 這個定義應當沒有歧義；也就是說，若把 $\gamma$ 換成 $\mathfrak R$ 中與之相等的元素，把 $\bar c$ 換成 $\overline{\mathsf{P}}$ 中與之相等的元素，則 $\overline{\mathfrak R}$ 中的元素也應聲明為相等。

\emph{和}唯一地規定為------即在待規定的相等定義下把一個加項替換為與其相等的加項時，所得結果仍相同------：$
   \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
   =\sum(\bar c_i+\bar d_i)\gamma_i
$（$\bar c$ 與 $\bar d$ 中可以出現零，從而形式上出現相同的 $\gamma_i$）。

\emph{積}同樣按此意義唯一地規定為：$
   \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
   =\sum \bar c_i\bar d_k\gamma_i\gamma_k
$。\par
關於\emph{相等定義}，規定如下：若 $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ 關於 $\mathsf{P}$ \emph{線性無關}，則兩個元素 $
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   $ 與 $
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
$ 當且僅當在 $\overline{\mathsf{P}}$ 中 $\bar c_{i_\lambda}$ 等於 $\bar d_{i_\lambda}$ 時才相等。換言之：$\mathfrak R$ 中關於 $\mathsf{P}$ 線性無關的元素，被規定為關於 $\overline{\mathsf{P}}$ 線性無關。

藉助和與積的定義，$\overline{\mathfrak R}$ 中所有元素的相等定義由此給出；事實上，從這兩個定義可推出，它們均可由 $\mathfrak R$ 中線性無關的元素表示。因為將 $\mathfrak R
$ 中的關係 $
   \mu=c_1\gamma_1+\cdots+c_s\gamma_s$ 按積的定義乘以 $\bar b=\bar b e$，便得到 $
   \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
      =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s
$ 從而由和的定義可知，所有元素均可由 $\mathfrak R$ 中線性無關的元素表示。

因此，若所有元素都已用 $\mathfrak R$ 中線性無關的元素表示，則相等定義歸結為 $\overline{\mathsf{P}}$ 中的係數相等，因而對同時屬於 $\mathfrak R$ 與 $\overline{\mathfrak R}$ 或同時屬於 $\overline{\mathsf{P}}$ 與 $\overline{\mathfrak R}$ 的元素，這一定義同原處有效的相等定義一致；而 $\mathfrak R$ 與 $\overline{\mathsf{P}}$ 中有效的相等，對 $\overline{\mathfrak R}$ 中的其餘元素而言，只表明定義這些元素時所要求的唯一性（由於交的假定和進一步條件）。\srcfn{2)}{若沒有這個假定，則在 $\overline{\mathsf{P}}$ 中至少會有一個不屬於 $\mathsf{P}$ 的元素 $\bar c$，滿足 $\bar c=\bar c e=\gamma$。於是，按 $\mathfrak R$ 中的相等定義，$e$ 與 $\gamma$ 關於 $\mathsf{P}$ 雖線性無關，但關於 $\overline{\mathsf{P}}$ 卻線性相關。由於 $\overline{\mathsf{P}}$ 中的元素與 $\mathfrak R$ 中的元素之間存在關係，上述相等定義便不可能成立；例如，可考慮把基域替換為中間域時有限擴張域次數降低的情形。\par \protect\Example{70}相反，上述擴張的特徵正在於可能出現新的零因子。例如，有理係數域 $\mathsf{P}$ 上多項式領域按 $x^2+1$ 取模所得的剩餘類環沒有零因子，並同域 $\mathsf{P}(\sqrt{-1})$ 同構；而過渡到以 $\mathsf{P}(\sqrt{-1})$ 為係數的多項式領域時，因 $(x+i)(x-i)=(x^2+1)$ 而出現零因子，儘管沒有一個因子被 $x^2+1$ 整除。\par 相應說法也適用於每一個有限數域；這正是 \emph{Dedekind} 關於高等複數首先表達的觀念。參看 §\,6 第 4 節末尾。} \NFolio{31}{87}同樣，和與積唯一性的要求也不引入進一步關係，因為相等元素可以假定為逐係數相等，因而形式上給出相同的和與積表達式。

現在可立即驗證，環運算的所有公理均滿足；因此\emph{由環添加生成的擴張環} $\mathfrak R[\overline{\mathsf{P}}]$ \emph{總是存在}。

3. \emph{$\mathfrak R$ 與 $\overline{\mathfrak R}$ 中的理想。} 若 $\mathfrak a$ 是 $\mathfrak R$ 中的一個理想，則模積 $\overline{\mathfrak R}\mathfrak a$ 是 $\overline{\mathfrak R}$ 中的一個理想 $\overline{\mathfrak a}$，即 $\mathfrak a$ 的\emph{擴張理想}。同時 $\overline{\mathfrak a}$ 是由 $\mathfrak a$ 在 $\overline{\mathfrak R}$ 中導出的理想；它由所有線性組合 $\sum \bar c_i \alpha_i$ 構成，每個和都只含有限多項，其中 $\alpha_i$ 遍歷 $\mathfrak a$ 的元素，$\bar c_i$ 遍歷 $\overline{\mathsf{P}}$ 的元素。

若 $\overline{\mathfrak b}$ 是 $\overline{\mathfrak R}$ 中的一個理想，則交 $[\overline{\mathfrak b},\mathfrak R]$ 是 $\mathfrak R$ 中的一個理想 $\mathfrak b$，即 $\overline{\mathfrak b}$ 的\emph{收縮理想}\srcfn{1)}{按 \emph{H. Grell} 的記號（在第 83 頁注\textsuperscript{6)} 所引的論文中）。}。\emph{$\mathfrak R$ 的每個理想 $\mathfrak a$ 都是收縮理想}，即其擴張理想 $\overline{\mathfrak a}$ 的收縮理想。因為 $[\mathfrak R,\overline{\mathfrak a}]$ 的每個元素 $\alpha$ 都具有形式 $\sum \bar c_i \alpha_i$，其中 $\alpha_i$ 可假定關於 $\mathsf{P}$ 或 $\overline{\mathsf{P}}$ 線性無關。於是元素 $\alpha,\alpha_i$ 在 $\overline{\mathfrak R}$ 中線性相關，因此按相等定義在 $\mathfrak R$ 中也線性相關；故 $\alpha$ \emph{屬於} $\mathfrak a$。由於反過來也成立，所以 $\mathfrak a$ 等於 $[\mathfrak R,\overline{\mathfrak a}]$。

\emph{若 $\overline{\mathfrak p}$ 是 $\overline{\mathfrak R}$ 中的素理想，則 $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ 是 $\mathfrak R$ 中的素理想。}因為根據第二同構定理\srcfn{2)}{「理想論」，§\,4，第 3 節。那裡定理只對同一環的理想陳述；同樣考察表明，它以上述形式對 $\overline{\mathfrak R}$ 的任意理想 $\overline{\mathfrak a}$ 也有效。這是因為環同態 $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ 在 $\overline{\mathfrak R}$ 的子環 $\mathfrak R$ 上誘導出環同態 $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$。在此同態下，恰好 $[\mathfrak R,\overline{\mathfrak a}]$ 中的元素對應於零元，因此得到環同構 $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$。左右兩邊的類可由 $\mathfrak R$ 中同一元素表示，因為證明每一步都把元素配給它所代表的類。}，剩餘類環 $\mathfrak R\,|\,\mathfrak p$ 同構於 $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$ 的一個子環，因而是一個無零因子的環。具體說來，有如下環同構：$
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
     \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}]
$ 其中 $(\mathfrak R,\overline{\mathfrak p})$ 表示模 $\mathfrak R$ 與 $\overline{\mathfrak p}$ 的和，即最大公因子。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,2. 有限秩環。作為直和的表示.}
\end{center}\nopagebreak[4]

1. \emph{有限秩環。} 若 $\mathfrak A$ 是一個有限 $\mathsf{P}$-模，則 $\mathfrak A$ 關於 $\mathsf{P}$ 的秩有限，設為 $k$：也就是說，$\mathfrak A$ 中有 $k$ 個關於 $\mathsf{P}$ 線性無關的元素，但不可能有更多；因而 $\mathfrak A$ 中任意 $k$ 個關於 $\mathsf{P}$ 線性無關的元素都構成 $\mathfrak A$ 的一個模基。因此，若一個有限秩 $\mathsf{P}$-模 $\mathfrak B$ 可被另一個具有\emph{相同}有限秩的模 $\mathfrak A$ 整除，即 $\mathfrak B\equiv0\,(\mathfrak A)$，則二者相同。

\emph{從現在起，假定 $\mathfrak R$ 關於 $\mathsf{P}$ 具有有限秩 $n$。}於是，$\mathfrak R$ 中每個 $\mathsf{P}$-模都有有限秩；因此，在由 $\mathfrak R$ 中的 \NFolio{31}{88}$\mathsf{P}$-模組成的任一真因子鏈或真倍數鏈中，每個模的秩都必須分別大於或小於緊前一項的秩；這些鏈在有限步後中止。特別地，\emph{因此對 $\mathfrak R$ 中所有理想的系統，「雙鏈條件」成立。}

由此可知\srcfn{1)}{「理想論」，§\,7，第 2 節。}，$\mathfrak R$ 中的素理想 $\mathfrak p$ 除單位理想外沒有真因子；因此，\emph{模一個不同於單位理想的素理想所得的剩餘類環} $\mathfrak R\,|\,\mathfrak p$ \emph{是一個域}。若 $\mathfrak q$ 是屬於 $\mathfrak p$ 的一個準素理想，即 $\mathfrak q\equiv0\,(\mathfrak p)$ 且 $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$，則\emph{剩餘類環} $\mathfrak R\,|\,\mathfrak q$ \emph{是準素環}------也就是其中每個零因子都有某個冪為零的環（在這裡，第 $\varrho$ 次冪就一定為零）------並且 $\mathfrak R\,|\,\mathfrak q$ \emph{只含零因子和單位}。後一事實立即來自：每個不被 $\mathfrak p$ 整除的理想都與 $\mathfrak p$ 互素，因而也與 $\mathfrak q$ 互素。

由雙鏈條件以及單位元的存在還可推出\srcfn{2)}{「理想論」，§\,7，第 3 節，定理 V。}，\emph{$\mathfrak R$ 的每個理想 $\mathfrak a$ 都可唯一表示為有限多個兩兩互素準素理想的乘積}。由於互素性，這個乘積等於最小公倍數，並對應於把剩餘類環 $\mathfrak R\,|\,\mathfrak a$ 表示為準素環的直和。\srcfn{3)}{「理想論」，§\,4，第 5 節。現在彙編中補充的內容散見於許多文獻。} 也就是說，$\mathfrak R\,|\,\mathfrak a$ 是這些環的最大公因子，而 $\mathfrak R\,|\,\mathfrak a$ 每個元素的和表示是唯一的。

2. \emph{有限秩環表示為準素環的直和。} 設 $\mathfrak R$ 的零理想表示為 \[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
      =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r];
\] 相應的直和表示為 \[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\quad\text{當 }i\ne k\text{ 時},
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i.
\] 則 $\mathfrak R_i$ 是 $\mathfrak R$ 的一個理想，且 \[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\] \[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r,
\] 並且 $\mathfrak R_i$ \emph{同剩餘類環} $\mathfrak R\,|\,\mathfrak q_i$ \emph{同構}：$\mathfrak R_i$ 中每個元素 $\gamma_i$ 對應於 $\mathfrak R\,|\,\mathfrak q_i$ 中由 $\gamma_i$ 表示的類。\srcfn{4)}{「理想論」，§\,4，第 5 節。} 若 $\mathfrak a$ 是 $\mathfrak R$ 的任意理想，則分配律給出 \[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\] 這裡，由於 $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$，各\emph{分量} $\mathfrak a_i$ 既是 $\mathfrak R_i$ 中的理想，也是 $\mathfrak R$ 中的理想。作為理想，$\mathfrak a_i$ 和 $\mathfrak R_i$ 本身一樣都是有限 $\mathsf{P}$-模；由於和是\emph{直}和，它們的秩相加分別等於 $\mathfrak a$ 或 $\mathfrak R$ 的秩。

\NFolio{31}{89}若單位元的和表示為 \[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\quad\text{當 }i\ne k\text{ 時},
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\] 則 $\mathfrak R$ 中任一元素 $\gamma$ 的表示由下式唯一給出：\[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
      =\gamma_1+\cdots+\gamma_r,
\] 其中，\emph{分量} $\gamma_i=\gamma_i\varepsilon_i$ 屬於 $\mathfrak R_i$；同時可得 $\mathfrak R_i=\mathfrak R\varepsilon_i$。由「正交關係」得到 \[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r;
\] 因此 $\gamma_i\delta_i$ 是積的第 $i$ 個分量，類似地 $\gamma_i+\delta_i$ 是和的第 $i$ 個分量；這些也可由從 $\mathfrak R$ 到 $\mathfrak R_i$ 的同態推出。

環 $\mathfrak R_i$ \emph{含有一個同構於 $\mathsf{P}$ 的子域} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$，並且\emph{關於 $\mathsf{P}_i$ 有有限秩}；這個秩\emph{等於 $\mathfrak R_i$ 作為 $\mathsf{P}$-模}所具有的\emph{秩}。因為對 $\mathsf{P}$ 的每個元素 $c$，有 $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$，所以只要 $c\ne0$ 就有 $c\varepsilon_i\ne 0$；$\mathsf{P}$ 與 $\mathsf{P}_i$ 之間的同態成為同構。其次，$\mathfrak R_i$ 元素關於 $\mathsf{P}$ 的每個線性相關關係，乘以 $\varepsilon_i$ 後都化為關於 $\mathsf{P}_i$ 的相關關係；反過來，因為 $\mathsf{P}_i=\mathsf{P}\varepsilon_i$，關於 $\mathsf{P}_i$ 的每個關係同時也是關於 $\mathsf{P}$ 的關係。因此關於 $\mathsf{P}$ 和 $\mathsf{P}_i$ 的秩相同。

3. \emph{擴張環的直和表示。} 若 $
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r
$，則\emph{$\overline{\mathfrak R}$ 有如下表示}：$
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
$ 其中 $\overline{\mathfrak R}_i$ 表示 \emph{$\mathfrak R_i$ 在 $\overline{\mathfrak R}$ 中的擴張理想}，同時也表示\emph{由 $\mathfrak R_i$ 在 $\overline{\mathfrak R}$ 中導出的環}。事實上，將 $(0)=\mathfrak q_1\cdots\mathfrak q_r$ 乘以 $\overline{\mathfrak R}$，即得乘積表示：$(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$，其中各 $\overline{\mathfrak q}_i$ 因而仍兩兩互素。因此可得 $\overline{\mathfrak R}$ 的直和表示；而該表示的第 $i$ 個分量由 $
   \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r
$ 給出，故等於 $\mathfrak R_i$ 的擴張理想。按 §\,1 第 3 段，這個擴張理想又同由 $\mathfrak R_i$ 關於 $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$ 形成的擴張環 $\mathfrak R_i[\overline{\mathsf{P}}_i]$ 相同；因此\emph{在擴張時只需擴張各個分量}。這時，$\overline{\mathfrak R}_i$ 一般不再是準素環。

\emph{4. 第一類和第二類素理想。} 由第 1 節可知，模每個不同於單位理想的素理想所得的剩餘類環 $\mathfrak R\,|\,\mathfrak p$ 都是一個域；這個域含有一個同構於 $\mathsf{P}$ 的子域 $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$，因為 $\mathfrak p$ 不能含有 $\mathsf{P}$ 中任何非零元素；所以 $(\mathsf{P})$ 恰由那些可由 $\mathsf{P}$ 元素表示的類組成。\srcfn{1)}{參看 §\,1 第 3 節關於第二同構定理的注。} $\mathfrak R\,|\,\mathfrak p$ 關於 $(\mathsf{P})$ 有有限秩，所以是一個有限代數擴張域。按這個擴張為第一類還是第二類，\srcfn{2)}{採用 \emph{Steinitz} 的通用術語：一個代數擴張稱為第一類，如果每個元素都是某個素函數的零點，而該素函數在適當的擴張域中可分解為互異線性因子；否則稱為第二類。} $\mathfrak p$ 稱為第一類或第二類素理想。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,3. 完全可約環.}
\end{center}\nopagebreak[4]

1. 環 $\mR$ 稱為\emph{完全可約}，若在其零理想的乘積表示（§\,2 第 2 段）中，所有準素分量都成為\emph{素理想}；或者------按 \NFolio{31}{90}§\,2 第 1、2 段與此相同------若 $\mR$ 可表示為\emph{有限多個域的直和}。若\emph{所有}素理想都是\emph{第一類}的（§\,2 第 4 段），則該完全可約環稱為\emph{第一類完全可約}；反之則稱為\emph{第二類完全可約}。

若 $\mathsf{P}$ 是完美域，則只會出現第一類完全可約性；特別地，對代數閉域總是如此。下文中 $\overline{\mathsf{P}}$ 專指由 $\mathsf{P}$ 導出的代數閉域，而 $\bR$ 等於 $\mR[\overline{\mathsf{P}}]$。

2. \emph{定理。環 $\mR$ 為第一類完全可約，當且僅當帶有代數閉域 $\overline{\mathsf{P}}$ 的擴張環 $\bR=\mR[\overline{\mathsf{P}}]$ 完全可約（第一類）。}

證明分三步進行。

2a. \emph{由 $\bR$ 完全可約------更一般地由任一擴張環完全可約------可推出 $\mR$ 完全可約（第一類或第二類）。}\par 因為按假設，$\bR$ 的零理想可表示為素理想的最小公倍數：$
        (\overline{0})=[\bp_1,\ldots,\bp_s]
$。取交便在 $\mR$ 中得到零理想的表示 $
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]]
$；而按 §\,1 第 3 段，理想 $[\mR,\bp_i]$ 都是素理想。

2b. \emph{由 $\mR$ 的第一類完全可約性，可推出 $\bR$ 的（第一類）完全可約性；更一般地，可推出介於 $\mR$ 與 $\bR$ 之間每個中間環的第一類完全可約性。}

按 §\,2 第 3 段，$\mR$ 的直和表示對應於 $\bR$ 的一個直和表示，其中每個分量 $\bR_i$ 都成為擴張環 $\mR_i[\overline{\mathsf{P}}_i]$（這裡 $\overline{\mathsf{P}}_i$ 是與 $\overline{\mathsf{P}}$ 同構的擴張域，所擴張的是分量 $\mR_i$ 中與 $\mathsf{P}$ 同構的子域 $\mathsf{P}_i$），所以只須考察\emph{單個}分量 $\mR_i$。因此可不失一般性地假定 $\mR$ 是一個\emph{域}，且是\emph{其子域 $\mathsf{P}$ 上的第一類有限擴張域}。於是 $\mR$ 通過向 $\mathsf{P}$ 添加\emph{一個}（第一類）本原元而生成；換言之，$\mR$ \emph{與剩餘類環 $\mathsf{P}[x]\,|\,f(x)$ 同構}，其中 $f(x)$ 是一個不定元 $x$ 的多項式領域 $\mathsf{P}[x]$ 中的\emph{一個第一類素函數}。若 $\Omega$ 是 $\mathsf{P}$ 的一個擴張域，則 $\Omega[x]\,|\,f(x)$ 同構於 $\mR[\Omega]$；因為從 $\mathsf{P}[x]$ 過渡到 $\Omega[x]$ 時，剩餘類環的秩保持不變，等於 $f(x)$ 的次數，所以這裡用的正是 §\,1 第 2 段給出的擴張環構造。在 $\Omega[x]$ 中，$f(x)$ 分解為兩兩互素的第一類素函數，其中每一個都在 $\Omega[x]$ 中生成一個素理想；這就是說，$\Omega[x]\,|\,f(x)$ 是第一類完全可約的，因而\emph{由同構可知} $\mR[\Omega]$ \emph{也是第一類完全可約的}。這對每個擴張域 $\Omega$ 都成立，特別是對代數閉域 $\overline{\mathsf{P}}$ 也成立，因此 2b 得證。

2c. \emph{若 $\mR$ 是第二類完全可約，則 $\bR$ 不完全可約。}

同 2b 一樣，只需設 $\mR$ \emph{是一個域}，並且是 $\mathsf{P}$ 上的\emph{第二類有限擴張域}。須證明，在 \NFolio{31}{91}$\bR$ 作為準素環直和的表示中至少有\emph{一個真正的準素分量}。為此，只需給出 $\bR$ 的一個非零元素，其某個冪為零。因為若 $\bar\beta\ne0$，則至少有\emph{一個}分量 $\bar\beta_\lambda\ne0$；若 $\bar\beta^\sigma=0$，則 $\bar\beta_\lambda^\sigma=0$（§\,2 第 2 段，從 $\bR$ 到 $\bR_\lambda$ 的同態），於是 $\bR_\lambda$ 不是域。

令 $\gamma$ 為 $\mR$ 中一個第二類元素，其指數為 $f\geqq 1$，並令 $
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
$ 為 $\gamma$ 在 $\mathsf{P}$ 上滿足的最低次數方程，其中 $p$ \protect\Example{6}表示 $\mathsf{P}$ 的特徵。於是 $\mR$ 中的元素 $
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
$ 關於 $\mathsf{P}$ 線性無關，因而按相等定義在 $\bR$ 中關於 $\overline{\mathsf{P}}$ 仍線性無關。若現在置 $
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k}
$ 則 $G(\gamma)$ 是 $\bR$ 中的\emph{非零}元素；因為 $p>1$ 且 $f\geqq1$，指數 $kp^{f-1}$ 總小於 $kp^f$，所以 $G(\gamma)$ 中出現的 $\gamma$ 的冪之間不可能有相關關係。但 $(G(\gamma))^p$ 等於 $F(\gamma)$，故為零。2c 得證。

由 2a 與 2c 可知，$\bR$ 的第一類完全可約性推出 $\mR$ 的第一類完全可約性；2b 給出反向；這就\emph{證明}了第 2 段中的\emph{定理}。

3. \emph{推論。若 $\mR$ 是第一類完全可約，則 $\bR$ 是秩為一的環的直和，因而是同構於 $\overline{\mathsf{P}}$ 的域的直和。這樣的分解為秩一環的分解已經存在於某個環 $\mR[\Omega]$ 中，其中 $\Omega$ 是 $\mathsf{P}$ 的一個有限擴張域。}

這是因為按 2b，$\bR$ 成為若干\emph{域}的直和；這些域是與 $\overline{\mathsf{P}}$ 同構的子域（§\,2 第 2 節）的有限擴張，因 $\overline{\mathsf{P}}$ 代數閉而與這些子域相同。因此得到 \[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n
        \quad\hbox{其中}\quad e=\bar\varepsilon_1+\cdots+\bar\varepsilon_n;
\] $e$ 的各分量 $\bar\varepsilon_\lambda$ 同時構成 $\bR$ 的一個（線性無關的）模基。

若按 §\,1 第 2 節，將 $\bar\varepsilon_\lambda$ 表示為 $\mR$ 中元素 $\gamma$ 的線性組合，係數取自 $\overline{\mathsf{P}}$，則這些係數的全體確定 $\mathsf{P}$ 的一個\emph{有限}擴張域 $\Omega$；於是各 $\bar\varepsilon_\lambda$ 都屬於 $\mR[\Omega]$，由模基的性質得到：\NFolio{31}{92}$
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
$ 因此，在 $\mR[\Omega]$ 中已經有秩一環分解；而在 $\mR[\Omega]$ 與 $\bR$ 之間的每個中間環中，不可分分量作為 $\Omega\bar\varepsilon_\lambda$ 的擴張環出現。\srcfn{1)}{可將這樣的最小擴張域 $\Omega$ 刻畫為由 $\mR$ 的各分量 $\mR_i=\mR\varepsilon_i$ 所確定的 \emph{Galois} 域的合成域。具體說，按 2b 選取 $f_i(x)$，使 $\mathsf{P}[x]\,|\,f_i(x)$ 各與相應的分量 $\mR_i$ 同構；令 $\Omega^{(i)}$ 為 $\overline{\mathsf{P}}$ 中恰足以將 $f_i(x)$ 分解為線性因子的 \emph{Galois} 擴張域；並令 $\Omega$ 為所有 $\Omega^{(i)}$ 的合成域。$f_i(x)$ 分解為線性因子，對應於將 $\Omega^{(i)}[x]\,|\,f_i(x)$ 表示為秩一域的直和；而 $\Omega^{(i)}$ 正是使這種表示成立的最小擴張域。因此，由同構可知，同樣的結論對 $\mR_i[\Omega^{(i)}\varepsilon_i]$ 成立，從而對 $\mR[\Omega]$ 也成立。}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,4. 矩陣表示，}\\
\textbf{有限秩環的跡和判別式。}
\end{center}\nopagebreak[4]

本節和下一節對基環的假設比此前稍為一般，以便把數域和函數域中的階也包括在內。這裡要對實質上已知的內容作一般而統一的表述。

\emph{假設：} 設 $\mR$ 是無零因子環 $\Sigma$ 的擴張環；$\mR$ 的單位元已在 $\Sigma$ 中。對 $\mR$ 中的每個 $\Sigma$-模------因而特別是 $\mR$ 本身------至少存在一組有限模基，由關於 $\Sigma$ 線性無關的元素組成。------除 $\alpha_1,\ldots,\alpha_s$ 外，$\beta_1,\ldots,\beta_s$ 也是同一 $\Sigma$-模的一組線性無關模基，當且僅當變換行列式是 $\Sigma$ 中的一個單位。

顯然，迄今所考察的有限秩環滿足這一假設，此時 $\Sigma$ 是域 $\mathsf{P}$。數域和函數域中的階也滿足這一假設，此時 $\Sigma$ 分別為有理整數環和泛函領域\srcfn{2)}{參見「理想論」，§\,3。}。

1. \emph{與 $\mR$ 同態的矩陣環。} 設 $\alpha_1,\ldots,\alpha_s$ 是理想 $\ma$ 的一組（線性無關的）$\Sigma$-模基，$\gamma$ 為 $\mR$ 中的任意元素。那麼 $\gamma\alpha_i$ 也屬於 $\ma$，於是有如下等式，係數取自 $\Sigma$\srcfn{3)}{$\Sigma$ 中的元素用拉丁字母表示。}：\[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\] 或者，若 $(\tau_1,\ldots,\tau_s)$ 總是表示由這些元素組成的單行矩陣，則可用矩陣形式寫成：\[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\]

\emph{當 $\gamma$ 遍歷 $\mR$ 的所有元素時，按基 $\alpha_i$ 得到的所有對應矩陣 $C$ 構成一個同態環 $R_\alpha$；$R_\alpha$ 與剩餘類環 $\mR\,|\,((0):\ma)$ 同構，其中 $(0):\ma$ 表示零理想除以 $\ma$ 所得的理想商。} \NFolio{31}{93}事實上，差 $\beta-\gamma$ 顯然對應於 $B-C$；對乘積也一樣。這是因為：\[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}.
\] \srcfntext{1)}{\hypertarget{\Here-p31-p93-n1}{}這種記法的安排使之在非交換環 $\mR$ 的情形下仍可沿用，此時假定 $\Sigma$ 與所有元素可交換。} 特別地，元素 $c$ 若取自 $\Sigma$，則與之對應的是對角矩陣 $cE$，其中 $E$ 表示與單位元 $e$ 對應的矩陣 $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$。又因元素 $\gamma$ 對應於零矩陣當且僅當 $\gamma\ma$ 等於零理想，所以得到上述同構。

\emph{$\bar\alpha$ 作為 $\ma$ 的一組基，生成一個與 $R_\alpha$ 同構而且與之等價的矩陣環 $R_{\bar\alpha}=P^{-1}R_\alpha P$。} 設 $\bar\alpha_1,\ldots,\bar\alpha_s$ 為另一組（線性無關的）$\Sigma$-模基；於是 $
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P
$, 其中矩陣 $P$ 的行列式是 $\Sigma$ 中的一個單位。由此得到：\[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar\alpha_1,\ldots,\bar\alpha_s)P^{-1}CP\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}\quad\hbox{或}\quad R_{\bar\alpha}=P^{-1}R_\alpha P.
\]

2. \emph{理想類和表示類。} 稱 $\mR$ 中的兩個理想 $\ma$ 和 $\mb$ 屬於\emph{同一理想類}，若它們------\emph{看作} $\mR$\emph{-模}------是\emph{同構}的，亦即若它們的元素能這樣一一對應，使得作差和乘以 $\mR$ 中同一個元素都保持對應，從而由 $\alpha\simeq\beta$ 總能推出 $\gamma\alpha\simeq\gamma\beta$，其中 $\gamma$ 是 $\mR$ 中的任意元素。

按第 1 項的矩陣表示生成的兩個環 $R_\alpha$ 和 $R_{\bar\alpha}$ 屬於\emph{同一表示類}，若它們是\emph{等價}的，亦即若存在一個（么模）矩陣 $P$，使得 $R_{\bar\alpha}=P^{-1}R_\alpha P$\srcfn{2)}{這裡不涉及這個已在特殊情形下解決的問題，即\emph{每個}同態矩陣環是否都能------必要時容許線性相關的基------按第 1 項由 $\mR$ 中的一個理想生成。按定義，表示類只由藉助 $\mR$ 中的理想按第 1 項生成的矩陣環組成。}。

\emph{理想類和表示類一一對應。} 第 1 項中已證明，同一個理想的不同模基生成的環 $R_\alpha$、$R_{\bar\alpha}$ 屬於同一表示類；同一理想類中的不同理想 $\ma$、$\mb$ 所生成的環也屬於同一表示類。事實上，設 $\beta_1,\ldots,\beta_s$ 是由該同構把基 $\alpha_1,\ldots,\alpha_s$ 從 $\ma$ 映到 $\mb$ 所得到的基；那麼 $\gamma\alpha_i$ 和 $\gamma\beta_i$ 相對應，$c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ 和 $c_{1i}\beta_1+\cdots+c_{si}\beta_s$ 也相對應；因此環 $R_\alpha$ 和 $R_\beta$ 相同。

反過來，若 $R_\alpha$ 和 $R_{\bar\beta}$ 屬於同一表示類，因而 $R_{\bar\beta}=P^{-1}R_\alpha P$------其中 $\alpha_i$ 構成 $\ma$ 的一組基，$\bar\beta_i$ 構成 $\mb$ 的一組基------則也可由 $
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
$ 得到 $\mb$ 的一組基，且有 $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$。因此，若把 $\ma$ 中的每個元素 $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ 同 $\mb$ 中的元素 $\beta=c_1\beta_1+\cdots+c_s\beta_s$ 對應起來，就得到一一對應，和與差也各自相對應。由 $R_\alpha=R_\beta$ 還可推出，$\gamma\alpha_i$ \NFolio{31}{94}和 $\gamma\beta_i$ 相對應，因為它們可以分別用 $\alpha_i$ 和 $\beta_i$ 的相同線性型表示；因此一般地，$\gamma\alpha$ 和 $\gamma\beta$ 相對應；理想 $\ma$ 和 $\mb$ 屬於同一理想類。單位理想的類稱為\emph{主類}；所以 $\mR$ 的任一組基所給出的表示類都是主類。

3. \emph{元素關於一個類的跡。} 設 $C$ 為 $\mR$ 中的元素 $\gamma$ 在 $R_\alpha$ 中所對應的矩陣；從 $R_\alpha$ 到 $R_{\bar\alpha}$ 的過渡表明，行列式 $|C|$，以及更一般的 $|tE-C|$（其中 $t$ 表示一個不定元），都是表示類的不變量。按第 2 項，這同時也是理想類的不變量，簡稱為\emph{類不變量}。因此，$t$ 在 $|tE-C|$ 中的各項係數都是類不變量；特別地，把 $(-t^{s-1})$ 的係數稱為\emph{$\gamma$ 關於該類的跡}；用符號表示為：$S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$。不含 $t$ 的項的係數 $\pm|C|$ 稱為 $\gamma$ 關於該類的\emph{範數}。

\emph{跡 $S_{(\ma)}(\gamma)$ 在類 $(\ma)$ 固定時構成一個 $\Sigma$-模，$\mR$------看作 $\Sigma$-模------同態到這個模。} 事實上，按第 1 項所證明的從 $\mR$ 到 $R_\alpha$ 的環同態，有：$(\beta-\gamma)\sim(B-C)$ 和 $c\beta\sim cEB=cB$。由此對於跡有：$S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$ 和 $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$，這就給出了模性質和同態。

\emph{注：若 $\mR$ 是無零因子環，則元素的跡的定義與類無關；因此可以不加限定地談論跡；範數也是如此。} 這是因為，在無零因子環中，每個（非零）理想的秩都等於環的秩；因此，理想的任一組基同時也是分式域中單位理想的一組基。於是，所有的跡和範數也都由分式域中的單位理想產生，因而與 $\mR$ 中的類無關。

4. \emph{理想關於一個類的判別式。} 將會看到，作為理想和類的不變量的，不是判別式本身，而是由它在 $\Sigma$ 中導出的主理想。

事實上，設 $\varrho_1,\ldots,\varrho_r$ 和 $\bar\varrho_1,\ldots,\bar\varrho_r$ 為同一理想的兩組（線性無關的）$\Sigma$-模基，該理想 $\mathfrak r$ 取自 $\mR$。\emph{行列式} $|S_{(\ma)}(\varrho_i\varrho_k)|$ 與 $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ \emph{只相差} $\Sigma$ \emph{中一個單位的平方因子}。事實上，兩個行列式 $|(\varrho_i\varrho_k)|$ 與 $|(\bar\varrho_i\bar\varrho_k)|$ 正是如此：它們相差的因子是 $\varrho$ 與 $\bar\varrho$ 之間的變換行列式的平方。由第 3 節所證明的模同態可知，$S_{(\ma)}(\varrho_i\varrho_k)$ 與 $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ 之間的線性關係，同 $\varrho_i\varrho_k$ 與 $\bar\varrho_i\bar\varrho_k$ 之間的線性關係相同；所以，由於是同步變換，行列式也乘以同一因子。

所謂\emph{$\mathfrak r$ 關於類 $(\ma)$ 的判別式}，是指任一行列式 $|S_{(\ma)}(\varrho_i\varrho_k)|$，它只在一個單位平方因子的意義下確定；所謂\emph{判別式理想}，則是指由它在 $\Sigma$ 中導出的主理想。

\emph{注：若 $\mR$ 是無零因子環，則理想的判別式與所取的類無關。}

因為按第 3 節，這種無關性對行列式的每一個元素都成立。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,5. 類的直和.}
\end{center}\nopagebreak[4]

1. \emph{理想類或表示類的直和。} 若理想 $\ma$ 是直和，$\ma=\mb+\mc$，則由同構可知，該類的每個理想 \NFolio{31}{95}$\bar\ma$ 也都是直和，$\bar\ma=\bar\mb+\bar\mc$。其中，$\bar\mb$ 與 $\mb$ 同構，$\bar\mc$ 與 $\mc$ 同構，這裡把理想看作 $\mR$-模；因此可以談論\emph{理想類的直和}與\emph{分量類}。

若一個表示類中的環 $R_\alpha$ 是若干子環的直和，且這些子環同時是 $R_\alpha$ 中的理想，則由同構可知，這對該表示類中的每個環 $R_{\bar\alpha}$ 都成立，且相應的分量是等價的環。因此可以談論\emph{表示類的直和}與\emph{分量類}。

\emph{與理想類的直和相對應的是表示類的直和；應在這個意義下談論類的直和}\srcfn{1)}{至於表示類的所有直和在多大程度上能由理想類的直和產生，這裡仍不討論。}。設 $\beta_1,\ldots,\beta_l$ 是 $\mb$ 的一組基，$\gamma_1,\ldots,\gamma_m$ 是 $\mc$ 的一組基；由於是直和，$\beta$ 與 $\gamma$ 合在一起所得的（線性無關的）基 $\alpha$ 就是 $\ma$ 的一組基。若 $R_\alpha$ 是由這組基生成的矩陣環，則任取元素 $\delta$ 於 $\mR$，它在 $R_\alpha$ 中對應的矩陣形如 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$。於是，若定義 $R^{(\beta)}$ 為形如 $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$ 的矩陣的全體，並相應地定義 $R^{(\gamma)}$，則須證明 $R^{(\beta)}$ 與 $R^{(\gamma)}$ 都是 $R_\alpha$ 的子環，且 $R_\alpha$ 是\emph{這兩個子環的直和}；同時，$R^{(\beta)}$ 和 $R^{(\gamma)}$ 分別與由 $\mb$ 和 $\mc$ 生成的環 $R_\beta$ 和 $R_\gamma$ \emph{同構}。

事實上，$R^{(\beta)}$ 經由同態對應於所有這樣的元素 $\delta$：它們取自 $\mR$，使得 $\delta\mc$ 為零，因而屬於理想商 $(0):\mc$；因此，由同態可知，$R^{(\beta)}$ 是 $R_\alpha$ 中的理想，對 $R^{(\gamma)}$ 也同樣成立。$R_\alpha$ 是這些理想的和，而且是直和，因為這兩個環的乘積 $R^{(\beta)}R^{(\gamma)}$ 為零。最後，把矩陣 $D^{(\beta)}$ 與含有 $D^{(\beta)}$ 和零的那個取自 $R^{(\beta)}$ 的矩陣對應起來，便得到 $R^{(\beta)}$ 與 $R_\beta$ 之間的一個同構；分量類 $(\mb)$ 和 $(\mc)$ 作為 $\ma$ 的理想類的分量，在此意義下與 $R_\alpha$ 的分量類相對應。

2. \emph{類為直和時跡與判別式的性質。} 若 $\ma=\mb+\mc$，並在確定跡 $S_{(\ma)}(\delta)$ 時以矩陣 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ 為依據，則結合第 1 節可由此看出：

\emph{一個元素關於某一類所取的跡，等於它關於各分量類所取的跡之和。}

由於乘積 $\mb\mc$ 為零，還可以看出：

\NFolio{31}{96}\emph{若 $\beta$ 是 $\mb$ 中的元素，則有 $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$；$\beta$ 關於類 $(\ma)$ 所取的跡，等於它關於類 $(\mb)$ 所取的跡。}

由此，結合 §\,4 第 4 節，可以進一步得出：

\emph{分量理想 $\mb$ 關於類 $(\ma)$ 所取的判別式理想，等於 $\mb$ 關於分量類 $(\mb)$ 所取的判別式理想。}

最後得到：

\emph{$\ma$ 關於類 $(\ma)$ 所取的判別式理想，等於各分量關於各自的分量類所取的判別式理想的乘積。} 這是因為，若構造判別式和跡都採用與直和相應的、由 $\beta,\gamma$ 組成的基，則 $\ma$ 關於 $(\ma)$ 所取的判別式理想的一組基由下式給出：\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

3. \emph{過渡到擴張環。} 設 $\overline{\Sigma}$ 是 $\Sigma$ 的一個無零因子的擴張環，使得 $\mR$ 與 $\overline{\Sigma}$ 的交為 $\Sigma$；由添加 $\overline{\Sigma}$ 得到的擴張環 $\bR=\mR[\overline{\Sigma}]$，按 §\,1 第 2 節定義為一個秩相同的環。

\emph{若 $\ma$ 和 $\mathfrak r$ 是 $\mR$ 中的理想，而 $\bar\ma$ 和 $\bar{\mathfrak r}$ 是它們在 $\bR$ 中的擴張理想，則 $\bar{\mathfrak r}$ 關於 $(\bar\ma)$ 所取的判別式理想也是 $\overline{\Sigma}$ 中的擴張理想，所擴張的是 $\mathfrak r$ 關於 $(\ma)$ 所取的判別式理想。} 這是因為，$\ma$ 或 $\mathfrak r$ 的任一組基也相應地是 $\overline{\Sigma}$-模 $\bar\ma$ 或 $\bar{\mathfrak r}$ 的一組基，所以在構造 $\bar{\mathfrak r}$ 關於 $(\bar\ma)$ 的判別式時，可以用 $\ma$ 和 $\mathfrak r$ 各自的一組基為依據。因此，特別地，$\bR$ 關於主類 $(\bR)$ 所取的判別式理想，是 $\mR$ 關於主類 $(\mR)$ 所取的判別式理想的擴張理想；這樣在 $\Sigma$ 中或相應地在 $\overline{\Sigma}$ 中定義的理想，簡稱為\emph{環的判別式理想}。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,6. 第一類完全可約性的判別式判據。}
\end{center}\nopagebreak[4]

從現在起，$\mR$ \emph{重新假定為域} $\mathsf{P}$ \emph{的擴張環}，並設 $\overline{\mathsf{P}}$ 為 $\mathsf{P}$ 的\emph{擴張域}。將會看到，第一類完全可約性的充要條件是判別式非零。按 §\,5 第 3 節，$\mR$ 的判別式理想可藉助擴張環 $\bR=\mR[\overline{\mathsf{P}}]$ 來確定；具體說，按 §\,5 第 2 節，只須考察以加法組成 $\bR$ 的那些準素環。因此先考察準素環的判別式理想。

1. \emph{特殊的 $\mathsf{P}$-模基。} 若 $\ma$ 和 $\mt$ 是 $\mR$ 中的理想，且 $\ma$ \emph{能被} $\mt$ \emph{整除}，則\emph{$\ma$ 的任一組基} $\alpha_1,\ldots,\alpha_s$ 都可以通過添入元素 $\tau_{s+1},\ldots,\tau_t$，\emph{補成} $\mt$ \emph{的一組}（線性無關的）\emph{模基}\srcfn{1)}{由這組基給出的任意元素 $\gamma$ 的矩陣表示於是具有形式 $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$；反過來，由通過 $\mt$ 給出的這種矩陣表示可以推出 $\mt$ 的一個倍數 $\ma$ 的存在。由於在完全可約時，不可分分量沒有零理想和單位理想以外的理想，故在這些分量理想的表示類中不可能出現這種表示。若再考慮 §\,5 第 1 節給出的各類的直和之間的聯繫，便\emph{得到文獻中通行的完全可約性定義}。}。這是在域 $\mathsf{P}$ 上秩有限這一假設的直接結果。

現在設 $\mR$ \emph{為準素環}；設 $\mpideal$ 為屬於零理想的素理想，$\varrho$ 為指數；於是 $\mpideal^{\varrho}=(0)$；$\mpideal^{\varrho-1}\ne(0)$。這樣就可得到 $\mR$ 的一組特殊的 $\mathsf{P}$-模基：逐次把 \NFolio{31}{97}$\mpideal^{\varrho-1}$ 的一組基補成 $\mpideal^{\varrho-2}$ 的一組基，一般地，把 $\mpideal^{\lambda}$ 的一組基補成 $\mpideal^{\lambda-1}$ 的一組基，其中把 $\mR$ 算作 $\mpideal^0$。藉助這樣一組基可以證明：

若 $\mR$ \emph{為準素環，則關於主類}（§\,4 第 2 節）\emph{所取的跡在每個能被相伴素理想} $\mpideal$ \emph{整除的元素上都為零}。事實上，設 $\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$ 是這樣一組特殊的 $\mathsf{P}$-模基，滿足 $\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$。由 $\pi\equiv0\;(\mpideal)$ 可得 $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$；所以在這組基下與 $\pi$ 對應的矩陣的對角線上只有零；$\pi$ 的跡為零。

2. \emph{具有代數閉子環 $\mathsf{P}$ 的準素環的判別式理想。} 若 $\mR$ 的零理想是\emph{素理想}，且 $\mathsf{P}$ 是代數閉的，則 $\mR$ 的秩為一，因而與 $\mathsf{P}$ 相同（§\,3 第 3 節）；可取單位元 $e$ 為模基。於是有：$S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$；\emph{判別式理想等於單位理想}。

還可證明，具有代數閉子環 $\mathsf{P}$ 的\emph{真正準素環的判別式理想}\emph{等於零理想}。若對 $\mR$ 採用第 1 節給出的特殊模基（或者僅把 $\mpideal$ 的任一組基補成 $\mR$ 的一組基），則 $i_0$ 等於一，因為剩餘類環 $\mR\,|\,\mpideal$ 是秩一環；例如可取 $\pi_{0,1}$ 為單位元 $e$。這樣，所有不同於 $e^2$ 的基元素乘積都能被 $\mpideal$ 整除，而它們關於主類所取的跡都為零。於是判別式也為零，因為它是一個至少二階的行列式（$\mR$ 已假定為真正準素環，因而必有至少一個不同於 $e$ 的基元素），而其中除 $S_{(\mR)}(e^2)$ 外的所有元素均為零。

3. \emph{定理。設環 $\mR$ 在子域 $\mathsf{P}$ 上具有有限秩，則它為第一類完全可約，當且僅當其判別式理想是 $\mathsf{P}$ 中的單位理想------換言之，當且僅當只在一個單位平方因子的意義下確定的判別式非零。}

按 §\,3 第 2 節的定理，第一類完全可約性等價於擴張環 $\bR=\mR[\overline{\mathsf{P}}]$ 完全可約，也就是說，它的不可分分量都是與 $\overline{\mathsf{P}}$ 同構的域。按 §\,5 第 3 節，$\mR$ 與 $\bR$ \NFolio{31}{98}的判別式理想同時為零理想或同時為單位理想；而 $\bR$ 的判別式理想按 §\,5 第 2 節是各分量的判別式理想之積，其中每個判別式理想都是關於相應分量所取的。這些判別式理想各自由第 2 節所考察的判別式理想得到（在那裡，各分量是作為單獨考察的環而不是作為 $\bR$ 的理想出現的），即分別把與 $\overline{\mathsf{P}}$ 同構的域 $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$ 換成 $\overline{\mathsf{P}}$ 本身。由此可知，當 $\bR$ 完全可約時，$\bR$ 的判別式理想作為單位理想之積，本身也是單位理想；而當 $\bR$ 不完全可約時，至少有一個分量的判別式理想等於零理想，從而 $\bR$ 的判別式理想也等於零理想。定理得證。

4. \emph{在第一類完全可約的情形下用共軛元素表示跡、範數和判別式。} 按 §\,3 第 3 節，在第一類完全可約的情形下，設 $\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$ 為秩一環的直和表示（即與 $\Omega$ 同構的域的直和表示），並設 $\Omega$ 為使這種表示成為可能的最小擴張域。於是，$\mR$ 的 $n$ 個分量由 $K_i\bar\varepsilon_i$ 給出，其中各 $K_i$ 都是 $\Omega$ 的子域，並且 $\mR$ 同態到 $K_i$；要把跡、範數和判別式（關於主類）用 $K_i$ \emph{中的元素}\emph{表示出來}。

取 $\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ 為模基，則每個元素 $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$ 都對應於矩陣 $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$，其中若 $\gamma$ 是 $\mR$ 中的元素，則 $c_\lambda$ 是 $K_\lambda$ 中的元素。由此得到：$S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$，其中 $S(\gamma)$ 和 $N(\gamma)$ 分別表示關於主類的跡和範數。

再設 $\alpha_1,\ldots,\alpha_n$ 為 $\mR$ 的一組由 $\mR$ 中元素組成的模基，則判別式 $|S(\alpha_i\alpha_k)|$ 要用取自各個 $K_\lambda$ 的元素來表示。設 $\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$，於是 $\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$，且 $S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$，從而有 \[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2.
\]

特別地，若 $\mR$ \emph{本身是域}，因而是子域 $\mathsf{P}$ 的第一類擴張域，則從 $\mR$ 到 $K_i$ 的同態成為\emph{同構}，且 $\mathsf{P}$ 中的元素與自身對應------因為 $\mathsf{P}$ 的分量由 $\mathsf{P}\bar\varepsilon_i$ 給出。因此，各 $K_i$（由於它們都包含在同一域 $\Omega$ 中）是關於 $\mathsf{P}$ 的共軛域；而且這 $n$ 個同構彼此不同，正如上面對非零判別式 $|S(\alpha_i\alpha_k)|$ 的行列式表示所表明的。

\NFolio{31}{99}\emph{若 $\mR$ 是域，則直和表示給出的 $K_1,\ldots,K_n$ 就是這 $n$ 個共軛擴張域，它們位於 Galois 擴張域中，與 $\mR$ 同構，且在 $\mathsf{P}$ 上的次數為 \protect\Example{68}\protect\Example{95}$n$。跡、範數和判別式的表示化為熟知的用共軛元素給出的表示。} 這裡再指出，$\mR$ 只被假定為與各 $K_i$ 等價的域，而沒有假定它位於 Galois 擴張域 $\Omega$ 中\srcfn{1)}{對此參見 §\,1 第 2 節的最後一條注。}。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,7. 代數數域或函數域的}\\
\textbf{階的判別式定理。}
\end{center}\nopagebreak[4]

1. 所考慮的數域和函數域------在多於一個不定元的代數函數和整係數代數函數的情形中，所涉及的是泛函領域的擴張------全都歸入下面帶有整元規定的域型\srcfn{2)}{參見「理想論」，§\,3 第 3、4 節。}：

令 $\mH$ 為一個\emph{無零因子}且\emph{有單位元}的\emph{主理想環}（有理整數環、以一個域中的元素為係數的一元多項式領域、泛函領域），令 $\mathfrak{K}$ 為其\emph{分式域}；令 $\mL$ 為 $\mathfrak{K}$ 的一個\emph{第一類有限擴張}，令 $\mS$ 為 $\mL$ 中\emph{全體關於 $\mH$ 整的量所成的環}\srcfn{3)}{關於相對於一個環為整的元素之定義，參見「理想論」，§\,1 第 3 節。}。\emph{$\mS$ 的每個含有 $\mH$ 的子環都稱為一個階；$\mS$ 本身稱為主階。}

$\mS$ 中的每個 $\mH$-模，特別是一個階的每個理想以及該階本身，都有\emph{一組在 $\mH$ 上線性無關的模基}\srcfn{4)}{「理想論」，§\,3 第 1 節。}。若 $\mL$ 在 $\mathfrak{K}$ 上的次數為 $n$，則只需考察在 $\mH$ 上秩為 $n$ 的階，因為每個秩較低的階所生成的商域都是 $\mathfrak{K}$ 與 $\mL$ 之間的一個次數恰為該秩的中間域，而全部假設對這個中間域仍然成立。

因此，每個\emph{階} $\mT$ 都是一個\emph{滿足} §\,4 與 §\,5 中\emph{較為一般的假設}的環，並且是無零因子環；於是，\emph{階的判別式} $D_\mT$ 是\emph{唯一確定的}，僅可相差一個因子，即 $\mH$ 中某個單位的平方。這個判別式在相差 $\mathfrak{K}$ 中一個單位因子的意義下，也與把域 $\mL$ 看作 $\mathfrak{K}$-模時的判別式相同，因而\emph{非零}，因為 $\mL$ 被假定為第一類擴張（§\,6 第 3 段）。同時，該判別式具有 §\,6 第 4 段中由共軛基元素行列式平方給出的表示。

$\mT$ 中的理想論由如下定理給出：\srcfn{5)}{「理想論」，§\,7 第 3 節。}\emph{在 $\mT$ 中，每個非零理想都可唯一表示為有限多個兩兩互素的準素理想的乘積，而相伴素理想除單位理想外沒有真因子。}

\textbf{2. 從階過渡到域上的有限秩環。} 令 $p$ 為 $\mH$ 的一個素元，也就是說，由 $p$ 在 $\mH$ 中導出的主理想是 $\mH$ \NFolio{31}{100}中一個不同於零理想和單位理想的素理想 $\mH p$；相應地，令 $\mT p$ 表示由 $p$ 在 $\mT$ 中導出的主理想。\srcfn{1)}{從這裡起採用這種主理想記法，以便同時標明所考察的環。}\emph{剩餘類環} $\mR=\mT\,|\,\mT p$ \emph{成為一個在與域 $\mH\,|\,\mH p$ 同構的子域 $\mathsf{P}$ 上秩為 $n$ 的環；$\mT$ 同態到 $\mT\,|\,\mT p$。} 同態 $\mT\sim\mT\,|\,\mT p$ 對任意剩餘類環都成立。$\mR$ 含有一個與 $\mH\,|\,\mH p$ 同構的子域 $\mathsf{P}$，這一點由第二同構定理得出：\srcfn{2)}{參見 §\,1 的最後一條注。} 子環 $(\mH,\mT p)\,|\,\mT p$ 同構於 $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$。最後，$\mR$ 在 $\mathsf{P}$ 上的秩也是 $n$。為此，不妨取 $\alpha_1,\ldots,\alpha_n$ 為 $\mT$ 關於 $\mH$ 的一組線性無關模基，並令 $(\alpha_1),\ldots,(\alpha_n)$ 為由元素 $\alpha_i$ 模 $\mT p$ 所確定的剩餘類。於是，$(\alpha_i)$ 之間關於 $\mathsf{P}$ 的任一線性相關關係，都是通過同態由如下同餘得到的：$c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$ 也就是由關係 $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$ 得到的，其中 $\gamma$ 是 $\mT$ 中的元素。而 $\gamma$ 可以用基 $\alpha_i$ 表示，且這種表示是唯一的，由此可知每個 $c_i$ 都能被 $p$ 整除，因而元素 $(c_i)$ 在 $\mathsf{P}$ 中消失；這就證明了 $(\alpha_i)$ 關於 $\mathsf{P}$ 線性無關。

\emph{在同態下，$\mT$ 的判別式 $D_\mT$ 化為 $\mR$ 的判別式，而 $\mT p$ 的理想分解化為 $\mR$ 中零理想的分解。}事實上，剛剛證明了 $(\alpha_i)$ 線性無關，故可用這組基把 $\mR$ 的判別式寫成 $|S((\alpha_i)(\alpha_k))|$；因而它正是由 $\mT$ 關於基 $\alpha_i$ 的判別式 $|S(\alpha_i\alpha_k)|$ 經同態所得。這裡跡的定義以矩陣表示為基礎，而不採用對 $\mT$ 成立但對 $\mR$ 未必成立的共軛元素表示；因此，跡以及由跡得到的判別式都是由環元素通過環運算構成的。

若 $\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ 是 $\mT p$ 在 $\mT$ 中的表示，則在同態下它化為 $\mR$ 中的 $(0)=[(\mq_1),\ldots,(\mq_r)]$ 由第一同構定理，\srcfn{3)}{參見「理想論」，§\,4 第 3 節及 §\,6（定理 II 之後）。}$\mR\,|\,(\mq_i)$ 同構於 $\mT\,|\,\mq_i$；因此 $\mq_i$ 與 $(\mq_i)$ 同時是真正準素理想或素理想，而 $(\mq_i)$ 通過同態仍兩兩互素。

\textbf{3. 判別式定理。} \emph{$\mH$ 的一個素元 $p$ 整除階 $\mT$ 的判別式 $D_\mT$，當且僅當在 $\mT$ 中主理想 $\mT p$ 分解為兩兩互素準素分量時，至少出現一個真正準素分量，或至少出現一個第二類素理想。}\srcfn{4)}{第二類素理想出現的一個例子如下。令 $\mH$ 為由 $x$ 的所有有理整數係數多項式導出的泛函領域，令 $\mathfrak{K}$ 為其分式域，令 $\mL$ 為添加 $\sqrt{x}$ 後得到的擴張域。考慮關於 $\mH$ 以 $1,\sqrt{x}$ 為模基的階 $\mT$（如代換 $x=y^2$ 所示，它是主階）。其判別式為 $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$。主理想 $\mT2$ 在 $\mT$ 中仍為素理想，但為第二類。這是因為，階 $\mT$ 以 $1,\sqrt{x}$ 為模基，因而同構於剩餘類環 $\mH[t]\,|\,t^2-x$，其中 $t$ 是一個新的不定元；所以 $\mT\,|\,\mT2=\mR$ 同構於 $\mathsf{P}[t]\,|\,t^2-x$，這裡 $\mathsf{P}$ 是由 $x$ 以及泛函領域中出現的不定元 $u$ 所成、係數模 2 的全體有理函數的域。由於 $t^2-x$ 是 $\mathsf{P}[t]$ 中的素函數，而且是第二類素函數，$\mR$ 是一個域，並且是 $\mathsf{P}$ 的第二類擴張域；故 $\mT2$ 是第二類素理想。相反，$\mT x=(\mT\sqrt{x})^2$ 是真正準素理想。\par 一般說來，$\mR$ 由向 $\mathsf{P}$ 添加\emph{一個}元素生成這一點並不成立；只需把一個不定元 $x$ 換成 $x$ 和 $y$，便可在由 $1,\sqrt{x},\sqrt{y},\sqrt{xy}$ 導出的階（它又是主階）中看出，主理想 $\mT2$ 是第二類素理想，而對於它，$\mR$ 只有向 $\mathsf{P}$ 添加兩個元素後才生成（關於這些例子，參見 \emph{Ostrowski}, 前引文）。}

\NFolio{31}{101}\emph{若剩餘類域 $\mH\,|\,\mH p$ 是完美域，則每個整除 $D_\mT$ 的素元 $p$（並且只有這樣的素元）具有至少一個真正準素分量。若 $\mH\,|\,\mH p$ 是完美域且 $\mT$ 取為主階 $\mS$，則 $p$ 整除判別式，當且僅當它至少能被 $\mS$ 的某個素理想的平方整除。}

這是因為，由 $\mT p$ 在 $\mT$ 中的理想分解與零理想在 $\mR=\mT\,|\,\mT p$ 中的分解之間的對應關係可知，$\mT p$ 中出現真正準素分量或第二類素理想，正意味著 $\mR$ \emph{不}是第一類完全可約。按 §\,6 第 3 節，這當且僅當 $\mR$ 的判別式為零；而按第 2 節的同態，這恰恰說明 $D_\mT$ 被 $p$ 整除。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,8. 相對域的階的判別式定理.}
\end{center}\nopagebreak[4]

若不取主理想環 $\mH$，而直接\emph{以一個數域或函數域的主階作為起始環}------更一般地說，取一個\emph{乘法環}\srcfn{1)}{「乘法環」這一簡短稱呼取自 \emph{W. Krull} 的短文: Über Multiplikationsringe. Heidelberger Berichte, 1925, 第 5 篇論文, 第 3 段。不過 \emph{Krull} 把這裡出現的無零因子環稱為「正則乘法環」。}，即一個其中主階的理想論成立的環------則取代判別式 $D_\mT$ 的是 $\mT$ 關於 $\mH$ 的\emph{判別式理想}\srcfn{2)}{在文獻中，在「相對數域」的情形只出現主階的判別式理想，即「相對判別式」。參見 \emph{Hilbert}, Zahlbericht, §\,14 和 \emph{Hecke}, Theorie der algebraischen Zahlen, §\,38。}；通過以下考察，判別式定理可以完全轉移。

1. 設 $\mH$ 為一個\emph{乘法環}，即一個無零因子且有單位元的環，其中每個既非零理想也非單位理想的理想都能唯一地表示為素理想的冪乘積，而這些素理想除單位理想外沒有真因子。\srcfn{3)}{關於乘法環的公理體系，參見「理想論」，例如導論。} 再設 $\mathfrak{K},\mL,\mS,\mT$ 如 §\,7 第 1 節所定義；那麼在 $\mT$ 中，§\,7 第 1 節所述的理想論成立。\srcfn{4)}{「理想論」，§\,3 第 2 節及 §\,7 第 3 節。}

特別地，若一個\emph{乘法環} $\mH$ 只有\emph{一個}不同於零理想和單位理想的\emph{素理想}，則 $\mH$ 是\emph{主理想環}。事實上，設 \NFolio{31}{102}$\mpideal$ 為這個素理想；取 $p\equiv0\;(\mpideal)$，$\not\equiv0\;(\mpideal^2)$。按假設，每個不同於零理想和單位理想的理想都是 $\mpideal$ 的一個冪，特別是主理想 $\mH p$ 也是如此。因此，由於 $p\not\equiv0\;(\mpideal^2)$，$\mH p$ 必等於 $\mpideal$，從而 $\mpideal$ 的每個冪也都是主理想；零理想和單位理想同樣是主理想。

\textbf{2. 跡和判別式理想。} $\mT$ 中每個元素 $\gamma$ 的跡，\emph{定義為 $\gamma$ 在 $\mL$ 中的跡，其中 $\mL$ 被看作 $\mathfrak{K}$-模}；因此，$\mL$ 中任意 $n$ 個關於 $\mathfrak{K}$ 線性無關的元素所組成的系統，都可選作一組基，以構造定義跡的矩陣表示。若 $\alpha_1,\ldots,\alpha_n$ 是這樣一個系統，則由於假定 $\mL$ 為第一類擴張，$|S(\alpha_i\alpha_k)|$ 是 $\mathfrak{K}$ 中的一個非零元素，具體而言，是由共軛基元素組成的行列式的平方（§\,6，第 4 項）。由 $\mH$ 在 $\mathfrak{K}$ 中的整閉性\srcfn{1)}{「理想論」，§\,9 第 7 節。} 可知，只要所有 $\alpha$ 都屬於 $\mS$，$|S(\alpha_i\alpha_k)|$ 就是 $\mH$ 的元素。

\emph{判別式理想：}令 $\tau_1,\ldots,\tau_n$ 遍歷由 $\mT$ 中 $n$ 個元素組成的所有系統；對每個系統構造行列式 $|S(\tau_i\tau_k)|$，它因而是 $\mH$ 的元素，且只要這些 $\tau$ 線性無關，它就不為零。\emph{由這些行列式的全體在 $\mH$ 中導出的理想，稱為階 $\mT$ 關於 $\mH$ 的判別式理想；}所以它不是零理想。

再設 $\beta_1,\ldots,\beta_m$（$m\geqq n$）為 $\mT$ 的一組 $\mH$-模基（這樣的模基總是存在）\srcfn{2)}{「理想論」，§\,9 及 §\,3 第 1 節。}，則與各組 $n$ 個 $\beta$ 元素相對應的有限多個行列式，構成判別式理想的一組理想基。這由 $\mT$ 到 $\mT$ 中各跡之系統的模同態性（§\,4 第 3 節）推出：由乘積 $\tau_i\tau_k$ 構成的行列式 $|(\tau_i\tau_k)|$，都可以用 $\mH$ 中的係數表示為有限多個行列式 $|(\beta_i\beta_k)|$ 的線性組合，而這些行列式各對應於一組 $n$ 個 $\beta$ 元素；所以 $|S(\tau_i\tau_k)|$ 對 $|S(\beta_i\beta_k)|$ 也有同樣的關係。特別地，若該階有一組線性無關模基 $\alpha_1,\ldots,\alpha_n$，則行列式 $|S(\alpha_i\alpha_k)|$ 可取為判別式理想的基；這個定義同 §\,7 第 1 節的定義一致。

\emph{3. 過渡到分式環。}\srcfn{3)}{本段所引各定理的證明，參見 \emph{H. Grell}（第 83 頁注\textsuperscript{6)} 所引的論文）。} 若 $\ma$ 是 $\mT$ 的任意理想，則分式環 $\mT_\ma$ 定義為 $\mT$ 的分式域 $\mL$ 中能以 $\mT$ 中與 $\ma$ 互素的元素為分母的全體元素。\srcfn{4)}{由於 $\mT$ 中的素理想除單位理想外沒有真因子，這裡的「素於」與理想意義下的「互素」相同。} 除零理想和單位理想外，環 $\mT_\ma$ 沒有別的素理想，只有屬於 $\ma$ \NFolio{31}{103}的素理想的擴張理想。$\mT_\ma$ 的所有不同於零理想和單位理想的理想，與 $\mT$ 中那些相伴素理想包含在屬於 $\ma$ 的素理想之中的理想之間存在一一對應，且對應的剩餘類環同構；此外零理想和單位理想也一一對應。

同樣的考察適用於乘法環 $\mH$。特別地，若 $\mpideal$ 是一個素理想，則 $\mH_\mpideal$ 除零理想和單位理想外只有\emph{一個}素理想；由於剩餘類環同構，$\mH_\mpideal$ 同 $\mH$ 一樣是乘法環，故由第 1 段可知 $\mH_\mpideal$ 是\emph{主理想環}；由 $\mpideal$ 導出的素理想的基是 $\mH_\mpideal$ 中的一個素元 $p$。$\mH$ 的任意理想 $\mc$ 的擴張理想由 $\mc$ 中屬於 $\mpideal$ 的準素分量生成；因此它等於 $(p)^\varrho$ 或單位理想，視 $\mpideal$ 整除 $\mc$（而且恰好到第 $\varrho$ 次冪）還是不整除而定。由此還可推出：若 $\mH$ 中的兩個理想 $\mb$ 和 $\mc$ 在\emph{所有分式環} $\mH_\mpideal$ 中的擴張\emph{一致}，則 $\mb$ 和 $\mc$ \emph{相同}，因為它們恰被同樣的素理想 $\mpideal$ 以同樣的冪次整除。

4. \emph{判別式理想在過渡到分式環下的行為。} 令 $\mpideal$ 為 $\mH$ 的一個素理想，並以 $\mP=\mT\mpideal$ 表示 $\mT$ 中的擴張理想。\emph{分式環 $\mT_\mP$ 關於主理想環 $\mH_\mpideal$ 有一組由線性無關元素組成的模基}；同時 $\mT_\mP$ 是 $\mH_\mpideal$ 的分式域 $\mathfrak{K}$ 的擴張域 $\mL$ 中的一個有限 $\mH_\mpideal$-階\srcfn{1)}{證明參見 \emph{H. Grell}。}。因此在 $\mT_\mP$ 中，關於 $\mH_\mpideal$ 的\emph{判別式定理}（§\,7 第 3 段）\emph{成立}。

於是判別式 $D_{\mT_\mP}$ 構成 $\mT$ 關於 $\mH$ 的判別式理想在 $\mH_\mpideal$ 中的擴張理想的一個基。事實上，可取 $\mT$ 中的元素 $\alpha_1,\ldots,\alpha_n$ 作為 $\mT_\mP$ 關於 $\mH_\mpideal$ 的一組模基（這總是可能的）；於是 $|S(\alpha_i \alpha_k)|$ 屬於判別式理想，而根據第 2 項，每個行列式 $|S(\tau_i\tau_k)|$ 在 $\mH_\mpideal$ 中都能被 $|S(\alpha_i\alpha_k)|$ 整除。\srcfn{2)}{由此可見，當 $\mH$ 是一個代數數域的主階時，它與 \emph{Hilbert} 所定義的相對判別式一致（後者與 \emph{Hecke} 所定義的相對判別式一致，這是已知的）。事實上，若 $\omega_1,\ldots,\omega_m$ 是相對域的主階的一組 $\mH$-模基（\emph{Hilbert} 特別選取關於有理整數環的一組模基），則按 \emph{Hilbert} 的做法，每次取 $n$ 個基元素及其共軛元素來構成行列式，並取所有這樣的行列式；「相對判別式」就是由這些行列式中每兩個（相同或不同）的乘積在 $\mH$ 中導出的理想。\par 因此在 $\mH_\mpideal$ 中，相對判別式化為基 $\alpha_1,\ldots,\alpha_n$ 及其共軛元素所成行列式的平方，也就是 $|S(\alpha_i\alpha_k)|$。所以，相對判別式與（相對主階的）判別式理想在所有分式環 $\mH_\mpideal$ 中的擴張都相同；由第 3 段的結尾，這兩個理想相同。}

5. \emph{一般判別式定理。} \emph{乘法環 $\mH$ 的一個素理想 $\mpideal$ 整除一個階關於 $\mH$ 的判別式理想，當且僅當 $\mT\mpideal$ 在 $\mT$ 中分解為兩兩互素的準素分量時，至少出現一個真正準素分量，或至少出現一個第二類素理想。}

由第 3 段和第 4 段可知，$\mH$ 的一個素理想 $\mpideal$ 整除 $\mT$ 的判別式理想，當且僅當 $\mH_\mpideal$ 中的 $p$ 整除判別式 $D_{\mT_\mP}$。這又等價於說剩餘類環 \NFolio{31}{104}$\mT_\mP\,|\,\mT_\mP p$ 不是第一類完全可約的；而根據第 3 節，這個剩餘類環同構於 $\mT\,|\,\mT\mpideal$，因而一般判別式定理得證。

作為數域相對判別式的特例，得到：\emph{數域主階的一個素理想 $\mpideal$ 整除一個擴張域的相對判別式，當且僅當在擴張域的主階中，$\mpideal$ 被某個素理想的平方整除。}

Göttingen，1926 年 3 月 30 日。

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{13}

\PaperStart{33}{1930}{算術觀點下的超復量與表示論}\NFolio{33}{71}
\setcounter{footnote}{0}

\relax
\emph{Atti, Bologna 1928, II (1930)，第 71--73 頁}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
埃米·諾特（Göttingen - Germania）\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
超復量與表示論\\
（算術觀點下）\footnote{詳細論述將發表於 Math. Zeitschr.；在那裡的一篇續文還將討論非交換 Galois 理論。關於「分裂域」，亦參見 R. Brauer 與 E. Noether, Ber. Berl. Ak. 1927；關於一般結構定理，參見 G. Köthe 在本卷 Atti 中的報告。}
\end{center}

\protect\Example{8}我想向諸位說明，怎樣把表示論------特別是群的表示------理解為模類和理想類的理論，以及怎樣又把後兩者歸屬於一個推廣的群概念，即帶算子的群\footnote{帶算子的群可追溯到 W. Krull (Math. Zeitschr. 23) 和 O. Schmidt (Math. Zeitschr. 29)。本文對給定表示之約化問題的處理，在限於交換的表示域時，也來自 W. Krull, Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926。}。

所謂\emph{一個群的表示}------在預先給定的域 $P$ 中------眾所周知，是指如下情形：對元素 $a,b,....$（它們屬於群 $\mathfrak{G}$）分別配以矩陣 $A,B,....$，矩陣的係數取自 $P$，使乘積 $ab$ 對應於乘積 $AB$；於是這個矩陣系統成為該群的一個同態像。與此同時，也給出了「群環」的一個表示；群環由所有「群數」組成，也就是所有線性組合 \protect\Example{39}$a\alpha+b\beta+....+c\gamma$，其中 $a,b,....,c$ 每次取有限多個群元素，而 $\alpha,\beta,....,\gamma$ 相應地取 $P$ 中有限多個元素；這裡把 $a,b,....,c$ 視為線性無關，乘法由群乘法和運算法則定義。群環的表示同時關於加法同態；因此，群的表示被納入\emph{環的表示}這一一般問題之下，在其中要求同時關於加法和乘法同態。

\protect\Example{63}這裡有兩個本質問題。第一個是\emph{給定}表示的\emph{約化}問題，以及在約化中出現的不可約組成部分是否唯一的問題；第二個則是詢問一個給定環在一個給定的、不必交換的域中的可能表示的\emph{全體}------例如只考慮其中的不可約表示。

\emph{第一個問題}遠為簡單；這一點已經表現在，對於待表示的環以及通常非交換的表示域，都不需要任何特殊假設。表示由固定次數的矩陣給出這一事實，已經提供了一切必要的有限性假設。藉助帶算子的群的理論，這個問題可以完全處理；因此我先簡短說明這一理論。

\NFolio{33}{72}稱群 $\mathfrak{H}$ 為一個\emph{帶算子領域的群}，如果同時給定一個符號系統 $\varTheta,H,....$------即算子------並且表達式 $\varTheta(a),H(a),....$ 對每個 $a$（取自 $\mathfrak{H}$）都唯一確定，且給出 $\mathfrak{H}$ 中的一個元素，而且滿足分配律 $\varTheta(ab)=\varTheta(a)\varTheta(b)$。兩個帶有同一算子領域的群稱為算子同構，如果它們在通常意義下同構，並且由 $a$ 與 $\bar a$ 的對應還推出 $\varTheta(a)$ 與 $\varTheta(\bar a)$、$H(a)$ 與 $H(\bar a)....$ \protect\Example{106}\protect\Example{57}的對應。若只把自身也容許該算子領域的子群算作子群（因而所謂單群，是指除單位元外沒有可容許的真正規子群），那麼關於合成列的 Jordan--Hölder 定理仍以如下形式成立：如果一個帶算子領域的群確有合成列，那麼其因子群的系統在算子同構意義下唯一確定，至多差一個排列。在同一假設下，關於在算子同構意義下唯一地分解為直接不可分因子的定理也成立。

\protect\Example{37}\emph{同表示問題的聯繫}在於，理想和模尤其屬於帶算子的群：它們相對於加法被看作 Abel 群，而算子由同環元素相乘給出。每一個表示都由一個表示模產生，也就是由一個關於該環和表示域的模產生。更準確地說，每一個模類，即彼此算子同構的表示模所成的類，產生同一個表示。這樣，表示約化的唯一性問題便由合成列定理和直積定理回答。把合成列應用於表示模，就對每個矩陣給出如下形式的約化：\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\] \protect\Example{53}其中對應於因子群的對角矩陣產生一個「不可約」表示，也就是說，它本身不再容許這樣的約化。

\NFolio{33}{73}既然這些因子群的類唯一確定，對角表示也同樣唯一，這裡的唯一性是在表示等價的意義下。類似地，直積定理給出「分解」為「不可分解」組成部分的唯一性：\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\] 其中每個 $C_i$ 隨後還可以按合成列定理唯一地繼續約化。

\protect\Example{44}我想在表示超復系統的情形下，更一般地在滿足「雙鏈條件」的環的情形下，勾畫\emph{第二個問題}。其結果是，每一個不可約（單純）模類都是理想類，因而由（單側）理想組成的合成列已經通過其因子群給出全部不可約表示。更準確地說，只須考察對根基的剩餘類環中的合成列，而這個剩餘類環成為一個「完全可約」環。問題由此化歸為完全可約環的結構研究；這樣，把自同構域中的表示作為出發點就顯得與問題相適應。這裡所說的是如下事實：這樣一個環的一個雙邊單純分量中的所有單純（右）理想都屬於同一個類，因此有同一個自同構環；由於這些理想是單純的，這個自同構環成為域，同時也是單純左理想的自同構環。這個單純環本身同自同構域中的全體矩陣的系統同構；而從這一表示出發，便產生關於一個子域的一切表示，特別是關於該超復系統的係數領域的一切表示，只要把自同構域的元素本身替換為相應的矩陣。於是，在超復系統情形下已知的 Wedderburn 結構定理，在這裡通過來自一般群論的自同構域概念得到新的解釋，並且同時被識別為超復系統表示論的來源。由此產生非交換域的 Galois 理論的新問題，它們同「分裂域」問題緊密相連。同時，通過不可分理想的自同構環，也展望到一般的、並非完全可約的環的結構定理。群論，在它擴展到最一般的帶算子的群之後，在這裡也再次顯現為一種整理原則。

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{13}

\PaperStart{35}{1929}{關於由整係數函數構成的極大領域}\NFolio{35}{65}
\section*{35. 關於由整係數函數構成的極大領域}

\begin{center}
埃米·諾特（哥廷根）\par
\emph{Rec. Soc. Math. Moscou 36 (1929)，第 65--72 頁}
\end{center}

以下研究與 Hilbert 關於相對整函數的問題\srcfn{1)}{D. Hilbert, Mathematische Probleme (Gött. Nachr. 1900, 第 253--297 頁), 問題 14.} 密切相接；它們源自 E. Hecke 偶然提出的一個問題。他需要其中一個特殊情形作為引理，並且能夠直接用計算處理它\srcfn{2)}{E. Hecke, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln (Math. Ann. 74 (1913), 第 465--510 頁), §\,2. 在 Hecke 那裡，有限整環 $\mathfrak{I}$ 由兩個變量中三個冪級數的商生成，並且這些商之間存在一個代數關係。}。

問題的表述如下。所謂給定領域 $\mathfrak{Z}$ 內、由關於 $x_1,\ldots,x_n$ 的整係數函數（即多項式、冪級數或它們的商）所成的一個\emph{極大領域}，我指的是這樣一個領域：它不能再通過添入整數分母而擴大；也就是說，若 $a \cdot g(x)$ 屬於該領域，其中 $g(x)$ 屬於 $\mathfrak{Z}$，則總推出 $g(x)$ 也屬於該領域；這裡 $a$ 是一個非零有理整數。由 $\mathfrak{Z}$ 中每一個整環 $\mathfrak{I}$ 都唯一地\emph{生成}一個\emph{極大的} $\mathfrak{M}(\mathfrak{I})$；它由 $\mathfrak{Z}$ 中所有這樣的函數 $g(x)$ 組成：至少存在一個 $a \neq 0$，使得 $a \cdot g(x)$ 屬於 $\mathfrak{I}$。

現在的\emph{問題是：如果原來的整環 $\mathfrak{I}$ 是有限的}------也就是說，它由 $\mathfrak{I}$ 中有限多個函數 $f_1(x),\ldots,f_r(x)$ 的所有整係數多項式組成------\emph{那麼關於這個極大的 $\mathfrak{M}(\mathfrak{I})$ 的分母 $a$ 能說些什麼}。這裡 $\mathfrak{Z}$ 應取為 $x_1,\ldots,x_n$ 中的\emph{所有}整係數多項式或冪級數，或者取為這樣的商：它們除了 $f(x)$ 中出現的分母及其冪以外不含其他分母。

我證明：在冪級數或其商的情形中，附加假設 $f(x)$ 之間只有\emph{代數}依賴關係出現，則\emph{這些 $a$ 總可以這樣選取，使得只有有限多個不同的素數整除它們}；不過，一般說來，這些素數可以以任意高的冪出現。後一點立即可見：如果 $a\cdot g(x)$ 屬於 $\mathfrak{I}$，但 $a^{\varrho-1}g(x)^{\varrho}$ 對任何指數 $\varrho$ 都不在其中，那麼所有冪 $a^{\varrho}$ 都會出現（例如 $\mathfrak{I}=[2x]$；$x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$）。關於有界性的問題只能這樣表述：能否給出 \protect\Example{22}$\mathfrak{M}(\mathfrak{I})$ 的一個通常為無限的生成元系，使得相應分母中各素數的指數保持有界？由於這裡只涉及有限多個素數，按照已知推理\srcfn{3)}{參見 Hilbert 前引文獻，或 E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, 第 138--156 頁), §\,1, IV 中更詳細的敘述。}，這個問題等同於 $\mathfrak{M}(\mathfrak{I})$ 的有限性問題，也就是整係數形式下 Hilbert 關於相對整函數的問題；用本文采用的方法，我不能判定這個問題\srcfn{4)}{因此，例如在一個基本型系統的整係數（射影）不變量情形中，這裡證明的是：它們能夠由通常意義下的一個完整不變量系統表示，而分母中只出現\emph{有限}多個不同素數------這個結果並不由通常的 $\varOmega$-過程方法推出------；但是，關於整係數有限性本身並沒有得到任何結論；迄今只在二元基本型的情形中知道這一點。（參見\srcfnmark{3)} 所引的短文。）}。

證明只有\emph{有限}多個不同素數 $p$ 會在分母 $a$ 中出現，其根據是：每一個這樣的 $p$ 至少對應於生成 $\mathfrak{I}$ 的各 $f(x)$ 之間的一個模 $p$ 關係，而這個關係以整係數而言並不在 $x$ 中恆等成立。換言之，若 $\mathfrak{o}$ 表示不定元 $u_1,\ldots,u_r$ 中的整係數多項式領域，則藉助對應 $u_i \to f_i(x)$，$\mathfrak{I}$ 成為 $\mathfrak{o}$ 的同態像；這個同態由 $\mathfrak{o}$ \NFolio{35}{66}中的一個素理想 $\mathfrak{a}$ 給出（也就是說，$\mathfrak{I}$ 同構於剩餘類環 $\mathfrak{o}/\mathfrak{a}$）。相應地，$\mathfrak{I}_p$ 成為 $\mathfrak{o}_p$ 的同態像；這裡下標表示轉到模 $p$ 的剩餘類，除 $\mathfrak{I}$ 的分母中出現的有限多個素數外，這是可以做到的。這個同態又由 $\mathfrak{o}_p$ 中的一個素理想 $\mathfrak{c}_p$ 給出，它包含 $\mathfrak{a}_p$。當且僅當 $\mathfrak{c}_p$ 成為 $\mathfrak{a}_p$ 的真上理想（理想意義下的真因子）時，$p$ 才會在 $\mathfrak{M}(\mathfrak{I})$ 的分母中出現。這只能在兩種情況下發生：或者 $\mathfrak{I}_p$ 的超越次數相對於 $\mathfrak{I}$ 降低，或者 $\mathfrak{a}_p$ 失去其素理想性質\srcfn{5)}{眾所周知，所謂一個系統的「超越次數」，指的是該系統所代數依賴的代數無關函數的個數（這個個數是不變的）；由代數無關函數組成的系統稱為不可約系統。所謂一個素理想的超越次數（維數），指的是它的剩餘類域的超越次數。一個素理想沒有同一超越次數的真素因子；參見例如 B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), 第 183--208 頁。}。這種情形只會對\emph{有限}多個 $p$ 發生，其理由是：即使模 $p$，一個代數依賴關係也導致函數行列式消失（§\,1）；並且進一步可知 $\mathfrak{a}$ 是絕對素理想，所以它只會模有限多個 $p$ 失去素理想性質\srcfn{6)}{E. Noether, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), 第 229--261 頁, §\,7。該定理通過消去理論\srcfnmark{*)}由較簡單的定理推出：一個絕對不可約多項式只會模有限多個素數失去這個性質；見 A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, 第 279--298 頁, 特別是第 296 頁。較簡單的證明見 E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 第 26--33 頁, 第 7 段。如果 $\mathfrak{I}$ 有一個整性基，其包含的函數個數恰好比其超越次數多\emph{一}個，正如 Hecke（注\srcfnmark{2)}）所考察的情形，那麼 $\mathfrak{a}$ 成為主理想，此時只需引用這個較簡單的定理，而不必使用消去理論。到處都可以用一個（有限）代數數域的素理想代替素數。顯然，當 $\mathfrak{a}$ 是零理想時，該定理也成立。}\srcfntext{*)}{更確切地說，由於 $\mathfrak{a}$ 具有特徵為零的係數，這一結論與該文的引理 V 無關。事實上，該引理的證明並不正確（在所給出的代換下，一切都可能恆等消失）；正確的證明直到 B. L. v. d. Waerden: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), 第 497--541 頁，才得以給出。參見該文注\textsuperscript{37)}。

該文第 257 頁還需要作一個容易看出的修正（定理 XIV 在 §\,7 中同樣沒有用到）。那裡說，$(\mathfrak{R})$ 中的所有元素都是通過把 $(x_i)$ 中的 $t_{\mu,\nu}$ 特殊化------特殊化為 $(\mathfrak{R}')$ 中的元素------而產生的；實際上，它們是由一個更一般的線性型 $
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$ 經特殊化得到的，而該線性型的指數與 $(x_i)$ 的指數相同。}。

還要指出，如果用一個（有限）代數數域的整數及其素理想來代替有理整數，那麼全部考慮只需作很小的修改仍然成立（§\,4）。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,1. 係數領域特徵為 p 時的函數行列式.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} 設 $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ 是有理函數，或更一般地，是形式定義的冪級數或這類冪級數的商，其係數屬於一個特徵為 $p$ 的域 $\mathrm{P}$。導數 $\partial f_i/\partial x_k$ 也按形式定義，並且所有通常的運算法則保持有效。用 $\varOmega$ 表示 $\mathrm{P}$ 的一個代數閉擴域。於是與特徵為零時一樣，有：

\emph{如果 $f(x)$ 之間存在一個係數屬於 $\varOmega$ 的代數依賴關係，那麼函數矩陣 $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$ 的秩小於 $t$}\srcfn{7)}{在原來的表述中，我曾假定係數領域 $\mathrm{P}$ 是完美域；通過從 $\mathrm{P}$ 過渡到 $\varOmega$，把它推廣到任意域、包括非完美域，應歸功於 B. L. v. d. Waerden。在特徵 $p$ 時，即使 $\mathrm{P}$ 是完美域，逆命題也不成立；例子是 $f=x^p$，此時 $df/dx=0$。}。

在多項式領域 $\varOmega[u_1,\ldots,u_t]$ 中，令 $\mathfrak{m}$ 表示所有滿足 $G(f) = 0$（在 $x$ 中恆等）的多項式 $G(u)$ 所成的素理想。按假設，$\mathfrak{m}$ 不是零理想；取 $\mathfrak{m}$ 中一個次數\emph{最低}的多項式 $G(u) \neq 0$（因而 $\neq \mathrm{const.}$），由此特別推出 $G(u)$ 不可分。於是像通常一樣得到：\[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\] 由此可知：或者函數矩陣的秩小於 $t$，或者所有 $\left(\partial G/\partial u_i\right)_{f}$ 都消失。但是，由於 $G(u)$ 已被假定為次數最低的多項式，由此推出所有 $\partial G/\partial u_i$ 都消失。因此有 $G(u)=H(u_1^p,\ldots,u_t^p)$；又因為係數領域 $\varOmega$ 被假定為代數閉，因而是完美域，進一步有 $G(u)=H(u_i^p)=(T(u))^p$，這與 $G(u)$ 的選擇矛盾。------這個證明當然也適用於特徵為零的情形，只是最後一步不再需要。

\textbf{2.} \emph{推論。} \emph{設 $F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ 是整係數函數}（多項式、冪級數或這些函數的商），\emph{其函數矩陣的秩恰好為 $t$。素數 $p$ 選得使它既不出現在 $F_i(x)$ 的分母中，也不整除函數矩陣的全部 $t$ 階行列式。那麼 $F_1(x),\ldots,F_t(x)$ 在模 $p$ 後仍然代數無關。}

因為，令 $\mathrm{P}$ 表示模 \NFolio{35}{67}$p$ 的剩餘類域，並令 $f_1(x),\ldots,f_t(x)$ 表示係數取自 $\mathrm{P}$ 的函數，它們是將 $F_1(x),\ldots,F_t(x)$ 的整係數替換為各自模 $p$ 的剩餘類而得到的。由於 $p$ 不在 $F_i(x)$ 的分母中出現，這些 $f_i(x)$ 有定義；它們的函數矩陣 $(\partial f_i/\partial x_k)$ 也是由 $(\partial F_i/\partial x_k)$ 把整係數替換為模 $p$ 剩餘類而得到的，因為在 $(\partial F_i/\partial x_k)$ 中不出現 $F_i(x)$ 之外的其他分母。由於 $p$ 的選取，$(\partial f_i/\partial x_k)$ 的秩仍為 $t$；$f_i(x)$ 在 $\varOmega$ 中代數無關，因而在 $\mathrm{P}$ 中更是代數無關。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,2. 定理的表述.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} 如引言中那樣，令 $\mathfrak{I}$ 表示一個關於 $x_1,\ldots,x_n$ 的整係數函數所成的整環（無零因子環），這些函數可以是有理整數係數的多項式或冪級數，也可以是這些函數的商。在冪級數的情形中，它們可以是形式定義的，也可以是在某個領域內收斂的；所用到的只是這些函數組成一個整環。

用 $\mathfrak{Q}$ 表示 $\mathfrak{I}$ 的分式域；$\mathfrak{Z}$ 表示介於 $\mathfrak{I}$ 與 $\mathfrak{Q}$ 之間的一個整環。如引言中所說，所謂 $\mathfrak{M}$ 在 $\mathfrak{Z}$ 中是\emph{極大的}，是指由 $a \cdot g(x)$ 屬於前者（其中 $a$ 為整數且 $\neq 0$，$g(x)$ 屬於 $\mathfrak{Z}$）總能推出 $g(x)$ 也屬於前者。對於 $\mathfrak{I}$，存在唯一的由 $\mathfrak{I}$ 在 $\mathfrak{Z}$ 中生成的極大領域 $\mathfrak{M}(\mathfrak{I})$，它是所有包含 $\mathfrak{I}$ 的 $\mathfrak{Z}$ 中極大領域的交；因為 $\mathfrak{Z}$ 本身就是這樣的一個領域，並且任意多個這種極大領域的交仍然極大且包含 $\mathfrak{I}$。$\mathfrak{M}(\mathfrak{I})$ 由 $\mathfrak{Z}$ 中所有函數 $g(x)$ 組成，條件是至少存在一個 $a \neq 0$，使得 $a \cdot g(x)$ 屬於 $\mathfrak{I}$。事實上，這些 $g(x)$ 組成 $\mathfrak{Z}$ 中一個包含 $\mathfrak{I}$ 的極大領域 $\mathfrak{N}$，因為若 $b \cdot h(x)$ 屬於 $\mathfrak{N}$，其中 $b \neq 0$ 且 $h(x)$ 屬於 $\mathfrak{Z}$，則 $ab \cdot h(x)$ 屬於 $\mathfrak{I}$ 且 $ab \neq 0$，所以 $h(x)$ 屬於 $\mathfrak{N}$。另一方面，$\mathfrak{Z}$ 中任一包含 $\mathfrak{I}$ 的極大領域 $\mathfrak{M}$ 都包含 $\mathfrak{N}$；因為若 $a \cdot g(x)$ 屬於 $\mathfrak{I}$，則由於 $\mathfrak{I}$ 屬於 $\mathfrak{M}$，$a \cdot g(x)$ 屬於 $\mathfrak{M}$，於是 $g(x)$ 屬於 $\mathfrak{M}$。

\textbf{2.} 現在假定 $\mathfrak{I}$ 是帶單位元的\emph{有限整環}，以 $f_1(x),\ldots,f_r(x)$ 為整性基；也就是說，$\mathfrak{I}$ 由 $f_i(x)$ 的所有整係數多項式組成。再令 $\mathfrak{Z}$ 由 $\mathfrak{Q}$ 中\emph{所有整係數多項式或冪級數}組成，或由這樣的商組成：它們\emph{不含除有限多個 $f_i(x)$ 中出現的分母以外的其他分母}；這些分母當然可以任意次冪出現。還\emph{假定}至少在一個 $f_i(x)$ 中（一般在所有這些函數中），\emph{$x$ 真正出現}；否則 $\mathfrak{I}$ 與 $\mathfrak{Z}$ 只由一個分數 $1/c$ 的所有整係數多項式組成，沒有什麼需要證明。

如果所涉及的是多項式或有理函數，那麼分式域 $\mathfrak{Q}$ 關於有理數域 $\mathbf{K}$ 的超越次數為 $t$，其中 $1 \leqq t \leqq r$；而如果例如 $f_1(x),\ldots,f_t(x)$ 組成一個不可約系統（注\srcfnmark{5)}），則 $\mathfrak{Q}$ 是純超越擴張 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ 的有限代數擴張。同時，$f_1(x),\ldots,f_r(x)$ 的\emph{函數矩陣}以及 $f_1(x),\ldots,f_t(x)$ 的函數矩陣都恰好具有\emph{秩 $t$}\srcfn{8)}{關於這個函數行列式定理（這裡是特徵為零的情形）的一個純代數證明，參見 B. L. v. d. Waerden，Algebraische Theorie der Differentiation，Nieuw Archief v. Wiskunde（2）15（1926），第 111--120 頁。}。

為了在冪級數或其商的情形中也保持 $\mathfrak{Q}$ 的這種結構，還要作一個\emph{附加前提}：若 \NFolio{35}{68}$t$ 是 $f_i(x)$ 的函數矩陣的秩，並且例如同時也是 $f_1(x),\ldots,f_t(x)$ 的函數矩陣的秩，從而按 §\,1, 1. 它們組成一個不可約系統，則 $\mathfrak{Q}$ 仍應是純超越擴張 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ 的有限代數擴張；也就是說，$f_{t+1}(x),\ldots,f_r(x)$ 都應關於 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ 是\emph{代數的}\srcfn{9)}{如果所涉及的是解析函數，並且如 Hecke 所考察的情形（注\srcfnmark{2)}）那樣，$f_1(x),\ldots,f_t(x)$ \emph{解析無關}，而 $f_{t+1}(x),\ldots,f_r(x)$ 代數依賴於它們，則這個附加前提滿足。不過，這個前提有意用函數矩陣的秩作形式化表述，以便它在形式定義的冪級數情形中也有清楚的意義。這樣就使全部考慮保持在純形式代數範圍內；只有在特殊情形中要證明這個前提滿足時，才需要用到關於解析函數的定理。}。這裡仍有 $t \geqq 1$，因為在特徵為零的情形中，不可能所有 $\partial f_i/\partial x_k$ 都消失。

同時，這個條件也對整性基中任意 $t$ 個函數所組成的系統成立，只要它們的函數矩陣恰好秩為 $t$；因為這些函數組成一個不可約系統，其餘函數因而代數依賴於它們。

\textbf{3.} 現在令 $\mathfrak{o}$ 表示不定元 $u_1,\ldots,u_r$ 中的整係數多項式領域。由對應 $u_i \to f_i(x)$ 立即可見，$\mathfrak{I}$ 是 $\mathfrak{o}$ 的環同態像。因此 $\mathfrak{I}$ 環同構於 $\mathfrak{o}/\mathfrak{a}$，其中 $\mathfrak{a}$ 是素理想，因為 $\mathfrak{I}$ 是無零因子環；$\mathfrak{a}$ 由所有滿足 $G(f)$ 在 $x$ 中恆等為零的多項式 $G(u)$ 組成。

如引言已經提到，所要證明的是如下定理：

\emph{定理}：\emph{在 2. 的附加前提下，令 $\mathfrak{o}_p$，$\mathfrak{a}_p$，$\mathfrak{I}_p$ 表示由 $\mathfrak{o}$，$\mathfrak{a}$，$\mathfrak{I}$ 把整係數替換為其模 $p$ 剩餘類而得到的領域。那麼，除至多有限多個素數外------其中包括在 $f_i(x)$ 的分母中出現的素數，這是為了使 $\mathfrak{I}_p$ 有定義------仍有：從 $\mathfrak{o}_p$ 到 $\mathfrak{I}_p$ 的同態由 $\mathfrak{a}_p$ 給出，也就是 $\mathfrak{I}_p$ 環同構於 $\mathfrak{o}_p/\mathfrak{a}_p$，因而環同構於 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$。}

由這個定理，通過下面的推論便得到 $\mathfrak{M}(\mathfrak{I})$ 的分母 $a$ 中只出現有限多個素數這一事實。

\emph{推論}：\emph{若 $p$ 選得使 $\mathfrak{I}_p$ 同構於 $\mathfrak{o}_p/\mathfrak{a}_p$，那麼只要 $p \cdot g(x)$ 屬於 $\mathfrak{I}$ 且 $g(x)$ 屬於 $\mathfrak{Z}$，就必有 $g(x)$ 屬於 $\mathfrak{I}$。換言之，對於所有不同於有限多個例外素數的素數，$\mathfrak{I}$ 在 $\mathfrak{Z}$ 中是極大的。}

有 $\mathfrak{o}_p/\mathfrak{a}_p$ 同構於 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$。因為按定義 $\mathfrak{o}_p$ 等於剩餘類環 $\mathfrak{o}/p\mathfrak{o}$，相應地，$\mathfrak{a}_p$ 等於 $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$。所以由第一同構定理，$\mathfrak{o}_p/\mathfrak{a}_p$，並且按假設 $\mathfrak{I}_p$，都同構於 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$。而這就是說：\par
由在 $\mathfrak{Z}$ 中 $H(f_i(x))\equiv0\ (p)$ 推出在 $\mathfrak{o}$ 中 $H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$。

這可以改寫為：\par 由 $H(f_i(x)) = pg(x)$［$H(f_i(x))$ 屬於 $\mathfrak{I}$；$g(x)$ 屬於 $\mathfrak{Z}$］推出 $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$，因而也有 $H(f_i(x)) = pF(f_i(x))$，從而有 $g(x) = F(f_i(x))$；所以 $g(x)$ 屬於 $\mathfrak{I}$。

有限次重複給出：\emph{若 $a$ 不被任何例外素數整除，則從 $a \cdot g(x)$ 屬於 $\mathfrak{I}$ 且 $g(x)$ 屬於 $\mathfrak{Z}$ 總推出 $g(x)$ 屬於 $\mathfrak{I}$，推論由此得證。}

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,3. 定理的證明.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} \emph{引理}：\emph{給出 $\mathfrak{I}$ 與 $\mathfrak{o}$ 之間同態的素理想 $\mathfrak{a}$}（§\,2, 3.）\emph{是絕對素理想。}

令 $\mathfrak{o}^*$ 表示 $u_1,\ldots,u_r$ 中、以任意代數數（也允許分數代數數）為係數的多項式領域，令 $\mathfrak{a}^*$ 表示在 $\mathfrak{o}^*$ 中由 $\mathfrak{a}$ 生成的理想；也就是說，$\mathfrak{a}^*$ 由所有線性組合 $a_1 G_1(u) + \cdots + a_s G_s(u)$ 組成，其中 $a_i$ 為任意代數數，而 $G_i(u)$ 是 $\mathfrak{a}$ 中的多項式。要\emph{證明}的是 $\mathfrak{a}^*$ 是\emph{素理想}。只要證明 $\mathfrak{a}^*$ 給出了從 $\mathfrak{o}^*$ 到 $\mathfrak{I}^*$ 的同態，就完成了證明；這裡 $\mathfrak{I}^*$ \NFolio{35}{69}是由 $f_i(x)$ 的所有以任意代數數為係數的多項式組成的整環。換言之，要證明：若 $H(f_i(x))$ 消失，則 $H(u)$ 屬於 $\mathfrak{a}^*$（$H(u)$ 取自 $\mathfrak{o}^*$）。

令 $\omega_1,\ldots,\omega_s$ 表示由 $H(u)$ 的有限多個係數生成的有限數域的一組線性無關基。於是有 \[
a \cdot H(u) = \omega_1 H_1(u) + \cdots + \omega_s H_s(u),
\] 其中 $H_1(u),\ldots,H_s(u)$ 屬於 $\mathfrak{o}$，而 $a \neq 0$ 是一個有理整數。由 $H(f) = 0$ 可得 $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$ 從而得到 $H_1(f) = 0,\ldots, H_s(f) = 0$。所以 $H_1(u),\ldots,H_s(u)$ 都屬於 $\mathfrak{a}$，因而 $H(u)$ 屬於 $\mathfrak{a}^*$。

\textbf{2.} 現在可以把定理的\emph{證明}寫成如下形式：

\emph{若 $p$ 選得滿足}
\begin{itemize}
\item[I.] $\mathfrak{I}_p$ \emph{有定義}，
\item[II.] $\mathfrak{a}_p$ \emph{保持為素理想}（\emph{而且是絕對素理想}），
\item[III.] \emph{$\mathfrak{I}_p$ 的超越次數相對於 $\mathfrak{I}$ 的超越次數沒有降低}，
\end{itemize}
\emph{則從 $\mathfrak{o}_p$ 到 $\mathfrak{I}_p$ 的同態由 $\mathfrak{a}_p$ 給出。除至多有限多個例外素數外，所有素數都滿足這些條件。}

\smallskip 關於條件 I、II、III 的例外素數只有\emph{有限多個}，這一點由前文立即推出。I 是清楚的：例外素數只是整除 $f_i(x)$ 的分母的有限多個素數。II 由引理推出：$\mathfrak{a}$ 是絕對素理想，所以除至多有限多個素數外，它模所有素數都保持這個性質（參見注\srcfnmark{6)}）。III 最後已在 §\,1, 2. 的推論中證明，因為按照 §\,2, 2.，$f_1(x),\ldots,f_t(x)$ 的函數矩陣恰好具有秩 $t$。

現在選取一個不同於這些例外素數的 $p$。從 $\mathfrak{o}_p$ 到 $\mathfrak{I}_p$ 的同態由一個理想 $\mathfrak{c}_p$ 給出。它是素理想，因為 $\mathfrak{I}_p$ 也是無零因子環；它的超越次數由 $\mathfrak{I}_p$ 的超越次數給出，因而至少等於 $t$。這是因為 $\mathfrak{I}_p$ 同構於 $\mathfrak{o}_p/\mathfrak{c}_p$，所以 $\mathfrak{c}_p$ 的剩餘類域同構於 $\mathfrak{I}_p$ 的分式域。

又因為 $\mathfrak{a}_p$ 也是素理想，並且是 $\mathfrak{c}_p$ 的倍數（下理想），所以 $\mathfrak{a}_p$ 與 $\mathfrak{c}_p$ 當且僅當它們的超越次數相同時相等\srcfn{10)}{參見例如 B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), 第 183--208 頁, §\,3。}。作為 $\mathfrak{c}_p$ 的倍數，$\mathfrak{a}_p$ 的超越次數也至少等於 $t$；並且 $u_1,\ldots,u_t$ 的模 $\mathfrak{a}_p$ 類組成一個不可約系統。現在只需證明這個超越次數恰好等於 $t$，於是全部證明就完成了。

這裡，在冪級數或其商的情形中，要用到關於 $\mathfrak{I}$ 的分式域 $\mathfrak{Q}$ 的結構的\emph{附加前提}（§\,2, 2.）。按該前提，素理想 $\mathfrak{a}$ 在每種情形中都有超越次數 $t$；並且編號已經選得使 $u_1,\ldots,u_t$ 的模 $\mathfrak{a}$ 類組成一個不可約系統，而 $u_{t+1},\ldots,u_r$ 的類代數依賴於它們。因此，有整係數且本原的多項式 \[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\] 包含在 $\mathfrak{a}$ 中；它們所變成的多項式（因本原性而非零） \[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\] 屬於 $\mathfrak{a}_p$。不過，這裡每個 $G^*_\lambda$ \NFolio{35}{70}中都必須確實出現相應的 $u_{t+\lambda}$；否則，$u_1,\ldots,u_t$ 的模 $\mathfrak{a}_p$ 類之間就會存在代數依賴關係，這與 $p$ 的選擇相矛盾。於是\emph{已經證明} $\mathfrak{a}_p$ \emph{的超越次數為 $t$}；因此它與 $\mathfrak{c}_p$ 相同，並\emph{給出該同態}。一切由此得證。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,4. 推廣到代數整數係數.}\end{center}\nopagebreak[4]

\smallskip

如引言末尾已經指出，如果不用有理整數，而以一個（有限）代數數域 $\mathbf{K}$ 的整數為基礎，並且不用素數 $p$，而用這個數域的素理想 $\mathfrak{p}$ 為基礎，那麼全部考慮經過很小修改仍然成立。其中 §\,1 完全保持不變，導向 §\,2 中定理表述的那些考慮也保持不變；只是在證明（§\,3, 2.）以及 §\,2, 3. 的推論中需要作若干補充。

\textbf{1.} 在 §\,3, 2. 中，還要把有限多個素理想加入例外素理想之列：這些素理想整除多項式 $G_1(u),\ldots,G_{r-t}(u)$（見 §\,3, 2., (1)），因為現在不能再預先假定這些多項式是本原的。這樣就保證了多項式 $G^*_1(u),\ldots,G^*_{r-t}(u)$（見 §\,3, 2., (2)）不消失；這相當於對條件 III 的一個加強。條件 II 保持不變，因為關於絕對不可約性的定理沒有改變；當然條件 I 也保持不變。

\textbf{2.} 表示\emph{最終結果}的 §\,2, 3. 的\emph{推論}，應依照那裡最後的表述寫成如下形式：

\emph{若 $\mathbf{K}$ 中的整數 $\alpha$ 不被有限多個例外素理想中的任何一個整除，則只要 $\alpha \cdot g(x)$ 屬於 $\mathfrak{I}$ 且 $g(x)$ 屬於 $\mathfrak{Z}$，就必有 $g(x)$ 屬於 $\mathfrak{I}$。若在 $\mathbf{K}$ 中選取整數 $\lambda_1,\ldots,\lambda_s$，使它們各被一個例外素理想整除，但不被該素理想的平方整除，也不被其餘例外素理想整除，那麼用這些 $\lambda$ 的冪乘積作為分母 $\alpha$ 就足夠了。}

\smallskip
設 $(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$ 為 $\alpha$ 的素理想分解，並設 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 與例外素理想\emph{不同}；於是對於每一個 $\mathfrak{p}_i$，$\mathfrak{I}_p$ 同構於 $\mathfrak{o}_p/\mathfrak{a}_p$。從 $\mathbf{K}$ 的全體整數環過渡到由 $(\alpha)$ 定義的分式環 $\mathfrak{R}$，為此將所有與 $(\alpha)$ 互素的整數，也就是不被素理想 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 中任何一個整除的整數，都加入分母，並且只加入這些整數。在 $\mathfrak{R}$ 中，素理想 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 仍是素理想，但都成為主理想；其餘素理想全都變為單位理想；$(\alpha)$ 的分解保持不變\srcfn{11)}{參見例如 H. Grell, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), 第 524--558 頁, §\,2, 1。}。因此，過渡到以 $\mathfrak{R}$ 為係數領域時，推論及其證明仍完全保持 §\,2, 3. 中的形式。這就是說：若 $\alpha \cdot g(x)$ 屬於 $\mathfrak{I}$，就有 $g(x) = F(f_i(x))$，其中多項式 $F(u)$ 的係數取自 $\mathfrak{R}$。若 $\delta$ 是這些係數的一個公分母（因而 $\delta$ 與 $\alpha$ 互素），那麼也可以這樣表述：若 $\alpha \cdot g(x)$ 屬於 $\mathfrak{I}$，則 $\delta \cdot g(x)$ 屬於 $\mathfrak{I}$，其中 $\delta$ 與 $\alpha$ 互素。於是 $(\delta, \alpha)$ 等於單位理想，從而得到：若 $\alpha \cdot g(x)$ 屬於 $\mathfrak{I}$，則 $g(x)$ 屬於 $\mathfrak{I}$。這就證明了上述最終推論的第一個斷言。

\NFolio{35}{71}為證明第二個斷言，令 $\mathfrak{R}^*$ 為 $\mathbf{K}$ 中由有限多個例外素理想定義的分式環，並令 $\lambda_1,\ldots,\lambda_s$ 為這些素理想在 $\mathfrak{R}^*$ 中的基元素，這些基元素可以取為整數。在 $\mathfrak{R}^*$ 中，$\alpha$ 除去 $\mathfrak{R}^*$ 中的一個單位因子後，就是這些 $\lambda$ 的一個冪乘積。回到整數，就得到 $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}$ 其中 $\gamma$ 與 $\beta$ 都不被任何例外素理想整除。因此，若 $\alpha \cdot g(x)$ 屬於 $\mathfrak{I}$，則 $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ 以及（由此按推論的第一個斷言） $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ 都屬於 $\mathfrak{I}$。

\SummaryStart\leavevmode\NFolio{35}{72}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup

\begin{center}
{\Large\bfseries 論整係數函數的極大領域。}\par
\vspace{0.7em}
{\bfseries Emmy Noether} (Göttingen).\par
\vspace{0.5em}
\emph{（摘要。）}
\end{center}

每一個沒有「零因子」的環（整環） $\mathfrak{I}$ 都確定同一類型的某個極大領域 $\mathfrak{M}(\mathfrak{I})$，它由所有這樣的函數 $g(x)$ 組成：至少存在一個 $a\ne0$，使得 $a\cdot g(x)$ 包含在 $\mathfrak{I}$ 中。

本文研究這個極大領域 $\mathfrak{M}(\mathfrak{I})$ 的「分母」 $a$ 的問題，並且假定領域 $\mathfrak{I}$ 是有限的。本文證明，這些 $a$ 總可以選得使它們的因子中（就全體而言）只出現有限多個素數。同時，在 $g(x)$ 為冪級數或這些級數的商的情形中，假定確定領域 $\mathfrak{I}$ 的函數 $f_1(x),\ldots,f_r(x)$ 彼此之間只能由代數關係聯繫起來。

證明的基礎是把這個問題歸結為一般理想論中的某些問題。這種歸結是這樣實現的：把因子 $p$ 在分母 $a$ 中的出現看作函數 $f_i$ 之間的一個模 $p$ 關係。

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{理想的微分與共軛差積}\NFolio{36}{17}

\section*{36. 理想的微分與共軛差積}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930)，第 17 頁}
\end{center}

2. E. Noether（哥廷根）：\emph{理想的微分與共軛差積}

\protect\Example{9}本文說明，代數數域的共軛差積如何可被理解為一個定義\emph{理想}的\emph{微分商}。這種定義與通常定義相一致，是由一些本身也很有意義的結構定理推出的；這些定理在類似意義下表示 Lagrange 插值公式的推廣。

詳細論述將發表於 Math. Ann.

\clearpage\pagestyle{guide}
\clearpage\Drop{\Here-glossary}{1}{德中術語對照表}
\Banner{中文}{德中術語對照表}
\noindent{\small 每一條給出德文術語、本譯文所用的詞，以及兩種文本中一個例子的頁碼。最後一欄指向一部使用該詞的中文著作。橫線表示我們沒有找到印刷來源，這時譯名是我們的建議。所列詞形依照所引之處。\par}\medskip
\GloHead{德文}{中文}{DE}{ZH}{著作與頁碼}
\GloRow{1}{absolut irreduzibel}{絕對不可約}{---}
\GloRow{2}{absolut vollständiges System}{絕對完備系統}{---}
\GloRow{3}{algebraisch unabhängigen}{代數無關}{\GloRef{zh-lww1}{李文威 卷一}, 第~442~頁 (PDF)}
\GloRow{4}{algebraischen Funktionen}{代數函數}{---}
\GloRow{5}{binärer Formen}{二元型}{---}
\GloRow{6}{Charakteristik}{特徵}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~頁 (PDF)}
\GloRow{7}{charakteristischen Funktion}{特徵函數}{---}
\GloRow{8}{Darstellungstheorie}{表示論}{---}
\GloRow{9}{Differente}{共軛差積}{---}
\GloRow{10}{Differentialausdrücke}{微分表達式}{---}
\GloRow{11}{Differentialinvarianten}{微分不變量}{---}
\GloRow{12}{Diskriminante}{判別式}{\GloRef{zh-disc}{戚天成}, 第~1~頁 (PDF)}
\GloRow{13}{Divergenzrelationen}{散度關係}{---}
\GloRow{14}{Doppelkettensatz}{雙鏈條件}{---}
\GloRow{15}{Einheitselement}{單位元}{---}
\GloRow{16}{Einheitsideal}{單位理想}{---}
\GloRow{17}{Elementarteiler}{初等因子}{\GloRef{zh-lww1}{李文威 卷一}, 第~334~頁 (PDF)}
\GloRow{18}{Eliminationstheorie}{消去理論}{---}
\GloRow{19}{Endlichkeitssatz}{有限性定理}{---}
\GloRow{20}{Entwicklung nach Polaren}{按極式展開}{---}
\GloRow{21}{Erhaltungssätze}{守恆律}{---}
\GloRow{22}{Erzeugendensystem}{生成元系}{---}
\GloRow{23}{Faltungsprozeß}{縮並過程}{---}
\GloRow{24}{Form}{型}{---}
\GloRow{25}{Formale Variationsrechnung}{形式變分法}{---}
\GloRow{26}{Formenreihe}{型列}{---}
\GloRow{27}{Formensystem}{型系統}{---}
\GloRow{28}{Funktionenkörpers}{函數域}{---}
\GloRow{29}{Galoisschen Resolvente}{Galois 預解式}{---}
\GloRow{30}{ganz abgeschlossen}{整閉}{\GloRef{zh-lww1}{李文威 卷一}, 第~274~頁 (PDF)}
\GloRow{31}{ganz in bezug auf}{關於\ldots{}為整}{---}
\GloRow{32}{ganze rationale Darstellung}{整有理表示}{---}
\GloRow{33}{ganze rationale Funktionen}{整有理函數}{---}
\GloRow{34}{ganzen algebraischen Zahlen}{代數整數}{\GloRef{zh-lww1}{李文威 卷一}, 第~366~頁 (PDF)}
\GloRow{35}{ganzen rationalen (absoluten) Invariante}{整有理(絕對)不變量}{---}
\GloRow{36}{Grad}{次數}{---}
\GloRow{37}{Gruppen mit Operatoren}{帶算子的群}{---}
\GloRow{38}{Gruppencharaktere}{群特徵標}{---}
\GloRow{39}{Gruppenrings}{群環}{\GloRef{zh-lww1}{李文威 卷一}, 第~301~頁 (PDF)}
\GloRow{40}{größten gemeinsamen Teiler}{最大公因子}{\GloRef{zh-lww1}{李文威 卷一}, 第~220~頁 (PDF)}
\GloRow{41}{Hauptideal}{主理想}{\GloRef{zh-lww1}{李文威 卷一}, 第~216~頁 (PDF)}
\GloRow{42}{Hauptordnung}{主階}{---}
\GloRow{43}{Hilbertschen Irreduzibilitätssatz}{Hilbert 不可約性定理}{---}
\GloRow{44}{hyperkomplexen Systemen}{超復系}{---}
\GloRow{45}{Idealbasis}{理想基}{---}
\GloRow{46}{infinitesimale Transformation}{無窮小變換}{---}
\GloRow{47}{Integritätsbasis}{整性基}{---}
\GloRow{48}{endliche Integritätsbasis}{有限整性基}{---}
\GloRow{49}{Integritätsbereich}{整環}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~頁 (PDF)}
\GloRow{50}{endliche Integritätsbereiche}{有限整環}{---}
\GloRow{51}{Invarianten}{不變量}{---}
\GloRow{52}{Invariantenkörper}{不變量域}{---}
\GloRow{53}{irreduzible}{不可約}{\GloRef{zh-lww1}{李文威 卷一}, 第~266~頁 (PDF)}
\GloRow{54}{irreduzibles Ideal}{不可約理想}{\GloRef{zh-ca3}{孫 第三部分}, 第~15~頁 (PDF)}
\GloRow{55}{isomorphe Abbildung}{同構映射}{---}
\GloRow{56}{kleinste gemeinsame Vielfache}{最小公倍數}{\GloRef{zh-lww1}{李文威 卷一}, 第~497~頁 (PDF)}
\GloRow{57}{Kompositionsreihe}{合成列}{\GloRef{zh-lww1}{李文威 卷一}, 第~164~頁 (PDF)}
\GloRow{58}{kontinuierliche Gruppe}{連續群}{---}
\GloRow{59}{kontragredient}{逆步}{\GloRef{zh-lww2}{李文威 卷二}, 第~341~頁 (PDF)}
\GloRow{60}{Kontravarianten}{逆變式}{---}
\GloRow{61}{Kovarianten}{協變式}{---}
\GloRow{62}{Körper}{域}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~頁 (PDF)}
\GloRow{63}{Körper}{域 (體)}{---}
\GloRow{64}{Lagrangeschen Ausdrücke}{Lagrange 表達式}{---}
\GloRow{65}{Modul}{模}{---}
\GloRow{66}{Modul}{模}{\GloRef{zh-lww1}{李文威 卷一}, 第~11~頁 (PDF)}
\GloRow{67}{Modulbasis}{模基}{---}
\GloRow{68}{Norm}{範數}{\GloRef{zh-lww1}{李文威 卷一}, 第~395~頁 (PDF)}
\GloRow{69}{Nullideal}{零理想}{\GloRef{zh-lww1}{李文威 卷一}, 第~256~頁 (PDF)}
\GloRow{70}{Nullteiler}{零因子}{\GloRef{zh-lww1}{李文威 卷一}, 第~218~頁 (PDF)}
\GloRow{71}{Ordnung}{階}{---}
\GloRow{72}{Ordnung}{階}{---}
\GloRow{73}{Ordnung der Gruppe}{群的階}{\GloRef{zh-lww1}{李文威 卷一}, 第~210~頁 (PDF)}
\GloRow{74}{Polaren}{極式}{---}
\GloRow{75}{Polarisation}{極化}{---}
\GloRow{76}{Polynomideale}{多項式理想}{---}
\GloRow{77}{Primideale}{素理想}{\GloRef{zh-lww1}{李文威 卷一}, 第~221~頁 (PDF)}
\GloRow{78}{Primäre Ideale}{準素理想}{\GloRef{zh-ca2}{孫 第二部分}, 第~1~頁 (PDF)}
\GloRow{79}{primären Komponenten}{準素分量}{---}
\GloRow{80}{Primärideal}{準素理想}{\GloRef{zh-ca2}{孫 第二部分}, 第~1~頁 (PDF)}
\GloRow{81}{Primärideale}{準素理想}{\GloRef{zh-ca2}{孫 第二部分}, 第~1~頁 (PDF)}
\GloRow{82}{Quotientenkörper}{分式域}{\GloRef{zh-lww1}{李文威 卷一}, 第~261~頁 (PDF)}
\GloRow{83}{Quotientenring}{分式環}{\GloRef{zh-lww1}{李文威 卷一}, 第~224~頁 (PDF)}
\GloRow{84}{Rationalbasis}{有理基}{---}
\GloRow{85}{rationalen Funktionenkörpern}{有理函數域}{\GloRef{zh-lww1}{李文威 卷一}, 第~261~頁 (PDF)}
\GloRow{86}{Reduzent}{化簡子}{---}
\GloRow{87}{reduzible Formenreihe}{可化簡型列}{---}
\GloRow{88}{relativ vollständiges System}{相對完備系統}{---}
\GloRow{89}{Restklassenkörper}{剩餘類域}{\GloRef{zh-lww1}{李文威 卷一}, 第~578~頁 (PDF)}
\GloRow{90}{Restklassenring}{剩餘類環}{\GloRef{zh-lww1}{李文威 卷一}, 第~608~頁 (PDF)}
\GloRow{91}{Resultanten}{結式}{\GloRef{zh-lww1}{李文威 卷一}, 第~367~頁 (PDF)}
\GloRow{92}{Riemannschen Fläche}{Riemann 曲面}{---}
\GloRow{93}{Satz von der endlichen Kette}{有限鏈定理}{---}
\GloRow{94}{simultane System zweier quadratischen Formen}{兩個二次型的聯合系統}{---}
\GloRow{95}{Spur}{跡}{\GloRef{zh-lww1}{李文威 卷一}, 第~395~頁 (PDF)}
\GloRow{96}{symbolischen Faltungsprozeß}{符號縮並過程}{---}
\GloRow{97}{symbolischen Methode}{符號方法}{---}
\GloRow{98}{symmetrischen Funktionen}{對稱函數}{---}
\GloRow{99}{Teiler}{因子}{---}
\GloRow{100}{Teilerkette}{因子鏈}{---}
\GloRow{101}{Teilerkettensatz}{因子鏈條件}{---}
\GloRow{102}{ternären biquadratischen Form}{三元四次型}{---}
\GloRow{103}{Transzendenzgrad}{超越次數}{\GloRef{zh-lww1}{李文威 卷一}, 第~454~頁 (PDF)}
\GloRow{104}{Überschiebung}{轉積}{---}
\GloRow{105}{Unbestimmten}{不定元}{---}
\GloRow{106}{unzerlegbare}{不可分}{\GloRef{zh-lww1}{李文威 卷一}, 第~356~頁 (PDF)}
\GloRow{107}{Variationsprobleme}{變分問題}{---}
\GloRow{108}{Variationsrechnung}{變分法}{---}
\GloRow{109}{Vielfachenkette}{倍數鏈}{---}
\GloRow{110}{vollkommenem}{完美}{---}
\GloRow{111}{Zahlkörpers}{數域}{---}
\GloRow{112}{Zwischenkörper}{中間域}{\GloRef{zh-lww1}{李文威 卷一}, 第~404~頁 (PDF)}
\Subhead{對照表所引著作}
\GloWork{zh-ca3}{Apollonius Sun，《Introduction to Commutative Algebra》笔记，第三部分}{https://apolloniussun.github.io/102/CA3.pdf}
\GloWork{zh-ca2}{Apollonius Sun，《Introduction to Commutative Algebra》笔记，第二部分}{https://apolloniussun.github.io/102/CA2.pdf}
\GloWork{zh-disc}{戚天成，《代数数域的判别式》，复旦大学数学科学学院，2024}{https://tcqi.github.io/files/notes/discrimofanf.pdf}
\GloWork{zh-lww1}{李文威，《代数学方法》卷一：基础架构}{https://www.wwli.asia/downloads/books/Al-jabr-1.pdf}
\GloWork{zh-lww2}{李文威，《代数学方法》卷二：线性代数}{https://www.wwli.asia/downloads/books/Al-jabr-2.pdf}
\clearpage\Drop{\Here-symbols}{1}{各篇論文中的記號}
\Banner{中文}{各篇論文中的記號}
\noindent{\small 記號的意義以各篇論文的規定為準。點擊頁碼可打開相應的段落。\par}
\GloSym{2}{23}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Ordnung}, \textit{Grad}}}{在關於 Maisano 的腳註中，\emph{階}指關於係數的次數，\emph{次數}指關於變量的次數。其他作者對這兩個名稱的用法正好相反。}{論文}
\GloSym{2}{25}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f=a_x^4\)}}{符號的四次冪表示三元四次型。在符號表中，\(a,b,c\) 是符號演算的字母。括號 \((abc)\) 表示一個行列式。兩張表按各型關於 \(x\) 和 \(u\) 的次數排列。}{論文}
\GloSym{6}{183}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Integritätsbasis}}}{在定義 VI 中，整性基是有限多個多項式，使得該領域的每個多項式都是它們的、係數在 \(\Omega\) 中的多項式。論文 15 中模的整係數基則起另一種作用。}{論文}
\GloSym{9}{103}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G\)}}{這裡花體德文字母表示一個數的領域。開頭的條件 I–IV 說明封閉性、用商來表示，以及該領域包含哪些有理數或代數數。}{論文}
\GloSym{13}{237}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\psi_i,\ \delta u_i,\ \mathrm{Div}\,A\)}}{\(\psi_i\) 是 Lagrange 表達式，\(\delta u_i\) 是變分。散度是 \(\partial A_i/\partial x_i\) 對各自變量求和。在 (3) 中（\F{13}{238}），它帶正號出現在含 \(\delta f\) 的一邊。}{論文}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f\equiv0(\mathfrak M),\quad\mathfrak N\equiv0(\mathfrak M)\)}}{第一個同餘式說明 \(f\) 屬於理想 \(\mathfrak M\)。在第二個同餘式中，\(\mathfrak M\) 整除 \(\mathfrak N\)；按今天的包含記號，即 \(\mathfrak N\subseteq\mathfrak M\)。兩者的次序不能顛倒。}{論文}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak D=(\mathfrak A,\mathfrak B)\)}}{按同樣的整除約定，最大公因子由所有的和 \(a+b\) 組成，其中 \(a\in\mathfrak A\)，\(b\in\mathfrak B\)。這就是今天通常記作 \(\mathfrak A+\mathfrak B\) 的理想。}{論文}
\GloSym{30}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak R,\ e\)}}{固定的子環 \(\mathfrak R\) 含有單位元 \(e\)。在 §\,1 中，模、階和整依賴都是對這個環而言的。這裡的\emph{階}取數論中的意義。}{論文}
\GloSym{31}{92}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\gamma\alpha_i=\sum_j c_{ji}\alpha_j\)}}{\(C\) 的第 \(i\) 列給出與第 \(i\) 個基元素之積的係數。Noether 把基排成一行。用 \(P\) 作基變換得到 \(P^{-1}CP\)，見\F{31}{93}。}{論文}
\GloSym{33}{71}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G,\ P,\ a\mapsto A\)}}{這裡 \(\mathfrak G\) 表示一個群，\(P\) 表示係數域。表示把 \(ab\) 映為 \(AB\)。在\F{33}{72}，這裡讀作 \(\mathfrak H\) 的字母表示一個帶算子的群。}{論文}
\GloSym{35}{65}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak I,\ \mathfrak M(\mathfrak I)\)}}{如果對某個非零整數 \(a\)，\(a\cdot g(x)\) 屬於 \(\mathfrak I\)，則函數 \(g(x)\) 屬於極大領域。問題就在於這些分母。同論文 6（\F{6}{183}）一樣，用於整環的\emph{有限}一詞，意思是由有限多個函數生成；元素本身可以有無窮多個。}{論文}
\Subhead{「基」一詞的三種用法}
\noindent{\small \Gl{84}{有理基}允許用有理表達式。\Gl{47}{整性基}允許用多項式表達式。對於\Gl{67}{模基}，表達式是線性的，係數取自所指明的環。每篇論文都說明係數領域以及對生成元的要求。\par}

\clearpage\endgroup
\begingroup\EnterLanguage{ja}
\pagestyle{empty}\bookmark[dest=\Pre ja-list,level=0]{日本語}
\Drop{ja-list}{1}{目次}
\Banner{AIによる翻訳}{目次 1--11}
\LHead
\LRow{1}{1907}{三元四次形式の形式系の形成について}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{2}{1908}{三元四次形式の形式系の形成について}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{3}{1910}{\(n\) 変数の形式の不変式論について}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{4}{1911}{\(n\) 変数の形式の不変式論について}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{5}{1913}{有理関数体}{Rationale Funktionenkörper}
\LRow{6}{1915}{有理関数の体と系}{Körper und Systeme rationaler Funktionen}
\LRow{7}{1916}{有限群の不変式の有限性定理}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}
\LRow{8}{1916}{任意個数の基本形式からなる系の不変式の整有理表示について}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}
\LRow{9}{1916}{整超越数からなる最も一般な領域}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}
\LRow{10}{1916}{同型写像の関数方程式}{Die Funktionalgleichungen der isomorphen Abbildung}
\LRow{11}{1918}{指定された群をもつ方程式}{Gleichungen mit vorgeschriebener Gruppe}
\clearpage
\Banner{AIによる翻訳}{目次 12--23}
\LHead
\LRow{12}{1918}{任意の微分式の不変式}{Invarianten beliebiger Differentialausdrücke}
\LRow{13}{1918}{不変変分問題}{Invariante Variationsprobleme}
\LRow{14}{1919}{一変数代数関数の算術的理論と、他の諸理論および数体論との関係}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}
\LRow{15}{1919}{二元形式の整係数不変式系の有限性}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}
\LRow{16}{1920}{形式論における級数展開について}{Zur Reihenentwicklung in der Formentheorie}
\LRow{18}{1921}{戦没した K. Hentzelt の消去理論に関する論文について}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}
\LRow{19}{1921}{環領域におけるイデアル論}{Idealtheorie in Ringbereichen}
\LRow{20}{1922}{絶対既約性のための代数的判定法}{Ein algebraisches Kriterium für absolute Irreduzibilität}
\LRow{21}{1922}{形式的変分法と微分不変式}{Formale Variationsrechnung und Differentialinvarianten}
\LRow{22}{1923}{多項式イデアルと終結式の理論について}{Bearbeitung von K. Hentzelt \(\dagger\): Zur Theorie der Polynomideale und Resultanten}
\LRow{23}{1923}{代数的不変式と微分不変式}{Algebraische und Differentialinvarianten}
\clearpage
\Banner{AIによる翻訳}{目次 24--36}
\LHead
\LRow{24}{1923}{消去理論と一般イデアル論}{Eliminationstheorie und allgemeine Idealtheorie}
\LRow{25}{1924}{消去理論とイデアル論}{Eliminationstheorie und Idealtheorie}
\LRow{26}{1924}{代数的数体におけるイデアル論の抽象的構成}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}
\LRow{27}{1925}{イデアル論における Hilbert 数}{Hilbertsche Anzahlen in der Idealtheorie}
\LRow{28}{1925}{群指標とイデアル論}{Gruppencharaktere und Idealtheorie}
\LRow{29}{1926}{標数 \(p\) の有限線型群の不変式の有限性定理}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik \(p\)}
\LRow{30}{1927}{代数的数体および代数関数体におけるイデアル論の抽象的構成}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}
\LRow{31}{1927}{代数的数体または代数関数体のオーダーに対する判別式定理}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}
\LRow{33}{1930}{算術的観点から見た超複素量と表現論}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}
\LRow{35}{1929}{整係数関数からなる極大領域について}{Über Maximalbereiche aus ganzzahligen Funktionen}
\LRow{36}{1930}{イデアルの微分と共役差積}{Idealdifferentiation und Differente}
\clearpage

\pagestyle{reading}
\setcounter{footnote}{0}\ReaderLanguage{ja}
\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\providecommand{\srcdisplay}[2]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2$}\par\smallskip}
\providecommand{\srcdisplaytwo}[3]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2\qquad #3$}\par\smallskip}
\providecommand{\srcdisplayblock}[2]{\par\smallskip\noindent
  \begin{minipage}[c]{3.2em}\raggedright #1\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.2em\relax}\centering
    \(\displaystyle\begin{aligned}#2\end{aligned}\)\end{minipage}\par\smallskip}
\makeatother
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\makeatletter
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\rcdots}{\,\cdots\,}
\providecommand{\srcfn}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnote{#2}\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfnmark}[1]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotemark\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfntext}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotetext{#2}\endgroup}
\makeatother
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\srcnumdisplay}[3][3.4em]{\par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}\begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\srcspaced}[1]{\leavevmode{\lsstyle\hyphenchar\font=-1 #1}}\providecommand{\srcspacedit}[1]{\leavevmode{\itshape\lsstyle\hyphenchar\font=-1 #1}}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mRprime}{\mathfrak{R}'}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\texorpdfstring}[2]{#1}

\PaperStart{1}{1907}{三元四次形式の形式系の形成について}\NFolio{1}{176}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\begin{center}
{\Large\bfseries 1. 三元四次形式の形式系の形成について}\par
\vspace{1.2em}
エミー・ネーター\par
\vspace{0.8em}
（著者の学位論文からの抜粋。）\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907), 176--179 頁
\end{center}

三元四次形式の形式系については、Gordan、Maisano、Pascal の研究\srcfn{1)}{P. Gordan, 「Über das volle Formensystem der ternären biquadratischen Form」 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen, 第 XVII 巻, 217--233 頁, 1880); G. Maisano, 1. 「Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado」 (Giorn. di Battaglini XIX). 2. 「Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria」 (Rend. Circ. Mat. di Palermo I, 1887); E. Pascal, 「Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori」 (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli, 1905).} がある。Gordan は、特殊な自己同型形式 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ に対して、54 個の形成から成る完全な形式系を、二元の場合の形式系について彼が与えたものと同種の原理に基づいて構成した。

Maisano の研究では、一般の四次形式について、位数 \protect\Example{24}5 まで（それを含む）\srcfn{2)}{ここで「位数」とは係数における次元を意味し、「次数」とは変数における次元を意味する。} の形式が、さらに高位数のいくつかの不変式・共変式・反変式とともに、Gordan が Math. Annalen 第 I 巻で三元三次形式に用いた方法に従って構成されている。Pascal は \NFolio{1}{177}Maisano の結果を用い、主として四次形式の因子への分解の問題を扱っている\srcfn{1)}{Maisano は第二の短いノートで、位数 6 かつ次数 6 の三つの共変式の間の線型従属を証明しようとしている。この完全とはいえない証明に対して、Pascal は、位数 6 の三つの共変式の線型独立性、および位数 9 の三つの不変式の線型独立性を証明したと考えている。しかし、三つの共変式の間にも、また三つの不変式の間にも、実際には線型関係が存在することが私の計算の過程で明らかになった。Pascal の記法では、その明示公式は \[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta.
\] \[
0=4A^3-15A\cdot B+30C-90D+9E.
\] である。}。

\emph{私の研究の目的は、一般三元四次形式の形式系を構成することである。さしあたり、主要な基礎だけを与え、いわゆる「相対的完全系」}\srcfn{2)}{用語については Gordan--Kerschensteiner, Vorlesungen über Invariantentheorie, 第 II 巻, 227 頁を参照。}\emph{を確立する。}

三元形式の系を作る基本的な考え方は、二元の場合と同じである。最初の相対的完全系、すなわち二元の場合から移された形式の系から出発し、一定の法則に従って、法が次第に高くなる系へと進む。その過程は、ある法を基本形式と見なしたときにその法の系が有限かつ既知になるか、またはある法が不変式を因子にもつ形式に還元できるようになるまで続けられる。第一の場合には、相対的完全系とその法の系とのトランスヴェクションによって絶対的完全系が得られ、第二の場合には相対的完全系と絶対的完全系とが一致する。Hilbert による形式系の有限性の一般的証明により、この手続きは必ず終わらなければならない。

本場合では、第一の相対的完全系の法 $(abc)$ は、法 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{および}\quad \nu=(abu)^4;
\] に帰着できる。ここから、法 $\nu$ に関する相対的完全系は容易に得られる。そこで法の列として次の形式を選ぶ：\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\] \[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots
\] さらに、法 $s$ に関する相対的完全系の形成に現れる二つの二次形式、すなわち $u_\varrho^2$ と $t_x^2$ を、追加の法として付け加える。すると、$s$ に続く法、すなわち $(ss'u)^4$ は、法 $(\varrho,t)$ に還元可能であることを示すことができる。しかし二つの二次形式の同時系は有限かつ既知であるから、上に述べた終結点に到達したことになる。法 $(\varrho,t)$ に関する相対的完全系として、331 個の形成が得られる。

用いた方法について若干の詳細を加える。

形式を作る基本過程である\emph{折り畳み過程}は、三元の場合には次のように定義できる。

記号的積 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\] において、因子の対を次のように置き換えるなら、\[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{または}\ s_xu_\tau & t_xu_\tau\ \text{または}\ t_xu_\sigma\\[0.45em]
\text{をそれぞれ次で} & (stu) & (\sigma\tau x) & s_\sigma\ \text{または}\ s_\tau & t_\tau\ \text{または}\ t_\sigma\\[0.45em]
\text{折り畳み} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\] そのようにして生じる形式は、もとの形式から折り畳みによって得られたものである\srcfn{1)}{Gordan, Math. Annalen, 第 XVII 巻, 219 頁.}。

ここではなお常に $s_\sigma=0;\ t_\tau=0$ とおくことができる。個々の折り畳み相互の関係については、次の定理が成り立つ。

\emph{折り畳み I と II は基本折り畳みであり、合成の順序に依存せず、折り畳み III と IV はこれらから合成できる。換言すれば、与えられた式から折り畳みによって生じるすべての形式を作るには、折り畳み I と II だけを適用すればよい}\srcfn{2)}{この定理には、$n$ と $\mu$、または $m$ と $\nu$ がそれぞれ同時に零になる場合に例外がある。このとき「形式列」は対角項に縮退する。}。

「形式列」とは、初期形式と、それを自己の中へ折り畳むことによって生じるすべての形式とを合わせたものをいう。上の定理により、形式列 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ は長方形の図式に配列することができる。この図式で進んでいくと、次が得られる：
\begin{enumerate}
\item \NFolio{1}{179}一列右へ進むことにより、隣接する形式から折り畳み I によって生じるすべての形式。
\item 一行下へ進むことにより、その上に立つ形式から折り畳み II によって生じるすべての形式、したがって折り畳みによって生じるすべての形式。
\end{enumerate}

これらの仮定のもとで、還元子に関する定理は、次の定義
\begin{center}
「還元子とは還元可能な形式列である」
\end{center}
のもとで、最も一般的な形で次のように述べられる：

\begin{center}
\emph{形式列の初期形式が還元可能であるのは、その一つの項が還元子との折り畳みによって生じているためであり、かつその形式列の終形式がこの同じ項から折り畳みによって生じているならば、形式列全体は還元可能である。}
\end{center}

さらなる還元方法として次のものを挙げなければならない：
\begin{enumerate}
\item いわゆる「二重還元」、すなわちより高い形式の間の関係を得るために、一つの形式を二通りの方法で還元すること。
\item 「分解可能形式との折り畳み」。これは一部では還元子による還元の性格をもち、一部では「二重還元」の性格をもつ。
\end{enumerate}

\PaperStart{2}{1908}{三元四次形式の形式系の形成について}\NFolio{2}{23}
\setcounter{footnote}{0}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}
\providecommand{\qtext}[1]{\glqq #1\grqq{}}
\begin{center}
{\Large\bfseries 2. 三元四次形式の形式系の形成について\srcfn{*)}{序論および第 I 章からの短い抜粋は、「Sitzungsber. der phys.-med. Sozietät Erlangen 1907」, 176--179 頁に発表された。}}\par
\vspace{0.8em}
\emph{エミー・ネーター}嬢（エルランゲン）\par
\vspace{1.2em}
Journal f. d. reine u. angew. Math. 134 (1908), 23--90 頁および二つの表
\end{center}

\vspace{3em}

\begin{center}
\textbf{序論。}
\end{center}

\protect\Example{102}三元四次形式の形式系については、\emph{Gordan}、\emph{Maisano}、\emph{Pascal} の研究\srcfn{**)}{\emph{P. Gordan}, Über das volle Formensystem der ternären biquadratischen Form \[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\] (Math. Annalen, 第 XVII 巻 (1880), 217--233 頁.) \emph{G. Maisano}, 1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}. (Giorn. di Battaglini XIX.) 2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}. (Rend. Circ. Mat. di Palermo I, 1887.) \emph{E. Pascal}, \emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}. (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905.)} がある。\emph{Gordan} \protect\Example{27}氏は、特殊な自己同型形式 \(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\) について、54 個の形成から成る完全な形式系を、二元領域の形式系について彼が与えたものと同種の原理に基づいて構成している。

\emph{Maisano} 氏においては、一般の四次形式について、位数 5 \protect\Example{71}まで（それを含む）\srcfn{***)}{\protect\Example{36}ここで「位数」とは係数における次元を、「次数」とは変数における次元を意味する。} の形式が、さらに高位数のいくつかの不変式、共変式、反変式とともに、\emph{Gordan} \protect\Example{60}\protect\Example{61}\protect\Example{51}氏が Math. Annalen 第 I 巻で三元三次形式に用いた方法に従って構成されている。\emph{Pascal} 氏は \emph{Maisano} の結果を用い、主として四次形式の因子への分解の問題を扱っている\srcfn{*)}{第二の短いノートで、\emph{Maisano} 氏は位数 6 かつ次数 6 の三つの共変式の線型従属を証明しようとしている。この完全とはいえない証明に対して、\emph{Pascal} 氏は、位数 6 の三つの共変式の線型独立性、さらに位数 9 の三つの不変式の線型独立性を証明したと考えている。しかし、三つの共変式の間にも、また三つの不変式の間にも、実際には線型関係が存在することは、本論文の式 (13), §\,11 および §\,17 の注の式 (22) が示しており、そこではこれらの関係が明示的に与えられている。\emph{Pascal} 氏からの連絡によれば、この矛盾は、彼の反変式 $p$（ここでは $\varrho$ と呼ぶ）の表式、同論文 46 頁における数値的誤りによって説明される。}。

\protect\Example{88}\emph{以下の研究の目的は、一般三元四次形式の形式系を構成することである。すなわち本論文では主要な基礎だけを与え、いわゆる「相対的完全系」}\srcfn{**)}{この名称については §\,3a を参照。}\emph{を構成する。}

本論文は \emph{Gordan} \NFolio{2}{24}の研究と密接に結びついている。ただし、そこではごく一般的にしか与えられていなかった原理を、まず個々に展開する必要があった。折り畳み相互の関係に関する一つの定理を用い、さらに「形式列」（§\,1）を導入することによって、還元定理を明確に定式化し補完する（§\,3）。一方、特別な級数展開を再帰的に構成すること（§\,2）が、還元を実際に遂行するための計算手段を与える。

\protect\Example{65}三元形式の系を形成する基本思想は、二元領域の場合と同じである。最初の相対的完全系、すなわち二元の場合から移された形式の系から出発して、一定の法則に従い、法がしだいに高くなる系へ進む。この過程は、ある法の系が、その法を基本形式としてとったときに、有限かつ既知になるまで、またはある法が不変式を因子にもつ形式へ還元できるようになるまで続く。第一の場合には、相対的完全系とその法の系とのトランスヴェクションによって絶対的完全系が生じ、第二の場合には相対的完全系と絶対的完全系とが一致する。\emph{Hilbert} \protect\Example{2}\protect\Example{104}氏によって一般に証明された形式系の有限性により、この手続きは必ず終結しなければならない。

本場合では、第一の相対的完全系の法 $(abc)$（§\,4）は法 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{および}\quad \nu=(abu)^4
\] （§\,5）に帰着され、ついで法 $\nu$ に関する相対的完全系が求められる（§\,6）。これらの結果は、一般四次形式については \NFolio{2}{25}\emph{Gordan} の研究にすでに与えられている。しかし、ここでの導出方法は、より高い次数の形式へいっそう容易に移すことができる。

法の列として、いま次の形式を選ぶ（§\,7）：\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

法 $s$ に関する相対的完全系を形成する際には、系の中に現れる二つの二次形式 $u_\varrho^2$ と $t_x^2$ を法として付け加え（§§\,9, 10）、それに応じて法 $(s,\varrho,t)$ に関する相対的完全系を作る。ついで、法 $(ss'u)^4$ が法 $\varrho$ と $t$ に還元可能であることを示す（§\,17）。これによって、次の高い系は法 $(\varrho,t)$ \protect\Example{94}に関する相対的完全系へ移る。ところが二つの二次形式の同時系は有限かつ既知であり、一般の場合には 20 個の形成から成る\srcfn{*)}{\emph{Clebsch--Lindemann}, Vorlesungen über Geometrie (第 I 巻, 288 頁以下) を参照。二つの共変的形式の系。\emph{Gordan}, Über Büschel von Kegelschnitten (Math. Ann. 第 XIX 巻, 530 頁)。二つの反傾的形式の系。} ので、法 $(\varrho,t)$ に関する相対的完全系の構成によって上に述べた終結点に到達する。この系を $(\varrho,t)$ の系とトランスヴェクションして絶対的完全系を作ることは、後に残しておく。

法 $(\varrho,t)$ に関する相対的完全系として、331 個の形成が得られ、それらは付された表において、変数 $x$ と $u$ における次数に従って配列されている。

最後に、導入した記号の概観を与える：\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第 I 章。 \quad 三元形式に関する一般定理。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 1.}\quad \emph{折り畳み過程。形式列。}
\end{center}\nopagebreak[4]

\protect\Example{23}形式を作る基本過程は\emph{折り畳み過程}であり、三元領域では次のように定義できる。記号的積 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\] \NFolio{2}{26}が与えられているとする。因子の対 \[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{または}\ s_xu_\tau
\qquad t_xu_\tau\ \text{または}\ t_xu_\sigma
\] をそれぞれ \[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{または}\ s_\tau
\qquad t_\tau\ \text{または}\ t_\sigma,
\] すなわち折り畳み \[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\] によって置き換えると、得られる形式は元の形式から折り畳みによって生じたものである\srcfn{*)}{\emph{Gordan}, Math. Annalen 第 XVII 巻, 219 頁.}。

このとき式 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ は、二つの形式 $S\cdot T$ の実際の積として見ることもできるし、複数の記号列をもつ一つの形式 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\] として見ることもできる。第一の場合には形式 $S$ と $T$ との折り畳みといい、第二の場合には「形式 $\Lambda$ の自己への折り畳み」という。簡潔のため、以下では常に（実際、後で考察されるすべての形式についてそうである） \srcnumdisplay{(a)}{\begin{gathered}
s_\sigma^\lambda=0,\\
t_\tau^\varkappa=0
\end{gathered}} が、零でない任意の $\lambda$ と $\varkappa$ について、また任意の他の折り畳みと合わせて成り立つものと仮定する。これは、形式 $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ がいわゆる「正規形」である、すなわち $\Omega$ 過程を、変数 $x$ と $u$ について適用しても、また変数 $y$ と $v$ について適用しても消える、ということを意味する。

したがって条件 (a) は何らの制限でもなく、常に達成できる\srcfn{*)}{\emph{Gordan}, Math. Annalen 第 V 巻, 104 頁を参照。}。

\NFolio{2}{27}個々の折り畳みの関係については次の定理が成り立つ：

\emph{定理 I. 折り畳み I と II は基本折り畳みであり、合成の順序によらず、折り畳み III と IV はこれらから合成される。換言すれば、与えられた式から折り畳みによって生じるすべての形式を作るには、折り畳み I と II だけを適用すればよい。}

\textbf{証明：}恒等式定理、または行列に対する積定理により、(a) を考慮すれば、\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\] \[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\] \[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\] を得る。したがって折り畳み I と II を合成することで折り畳み III と IV が生じる。これは、折り畳み II を折り畳み I、すなわち因子 $(stu)u_\sigma u_\tau$ に適用する場合にも、折り畳み I を折り畳み II、すなわち因子 $(\sigma\tau x)s_xt_x$ に適用する場合にも成り立つ。

\protect\Example{26}\emph{形式列}\srcfn{**)}{\emph{Clebsch}, Über eine Fundamentalaufgabe der Invariantentheorie (Abh. der Gött. Ges. d. Wiss. 第 XVII 巻): §\,17 および §\,18 の末尾を参照。「形式列」は、そこに導入された「本来的に還元された同値系」とは、より高い形式による順序づけの原理によって異なる。} とは、初期形式と、それを自己の中へ折り畳むことによって生じるすべての形式とを合わせたものをいう。また形式列をその初期形式によって表す。ここで「より高い形式」とは、自己への折り畳みをより多く含む任意の形式を意味する。ただし、同等の折り畳み $s_\tau$ と $t_\sigma$ の間では、一方をより高いものとして正規化しなければならない。形式列の形成法則から次が従う：

1) 形式列の各形式は初期形式の記号に関して線型である。

2) 形式列は、それぞれ二つの反傾的記号列をもつ初期形式については一意に定まる。より多くの記号列をもつ初期形式については、恒等式定理によって結びつけられる折り畳みのうちから特別なものを区別することによって、一意に正規化されなければならない。

定理 I により、形式列 \NFolio{2}{28}$s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$（$m>n;\ \mu>\nu$）は次の長方形の図式に従って配置できる：
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{ここで、および以下でも同様に、\noethpIIrosette{} で示された下部は、図式の右上に同じ印で示された場所に接続する。}

ここで、

1) 一列右へ進むと、隣接する形式から折り畳み I によって生じるすべての形式が得られ、

2) 一行下へ進むと、その上にある形式から折り畳み II によって生じるすべての形式が得られ、

したがって折り畳みによって生じるすべての形式が得られる。

全形式列の任意の形式 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ または $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ は新しい形式列の始まりとなる。その形式列は、長方形の図式のうち $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ または $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ を左上隅とし、因子 $t_\sigma^\varkappa s_\tau^\lambda$ をもつすべての形式から成る。

補足。定理 I には例外がある。数 $n$ と $\mu$（それぞれ $m$ と $\nu$）が零となり、折り畳み I, II, IV がもはや存在しない一方で、折り畳み III（それぞれ IV）はなお存在する場合である。この場合には、図式の対角項を形式列と呼ぶ：\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{またはそれぞれ}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\] \NFolio{2}{29}折り畳み I と II が存在しないことに応じて、この場合には形式列の極形式による級数展開は常に初期項に縮退する。しかし、還元子に関する定理は有効に残る。

\begin{center}
\textbf{§ 2.}\quad \emph{形式列の極形式による級数展開}\srcfn{*)}{Study, Methoden zur Theorie der ternären Formen (Teubner 1889) II. §\,7 を参照。そこに与えられた導出と異なり、われわれの導出は数値係数 $C_{pr\varrho}$ を迅速に計算する方法を与える。特殊化 a), a') のもとでの Clebsch--Study 展開は \[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\] となり、したがって、$u_x$ を因子にもつすべての項を省くべきことが分かっている場合に、われわれの展開で計算の途中ですでに生じる簡略化を許さない。}。
\end{center}

$n$ 個の変数をもつ形式については、二種類の級数展開が明示的に立てられている\srcfn{**)}{Gordan, Über Kombinanten, §§\,2, 5 (Math. Ann. 第 V 巻) を参照。}：

1) 反傾的変数の列を一つずつもつ形式 $s_x^m u_\tau^\nu$ について、$u_x$ の冪によって進む級数で、その係数は「正規形」である。

2) 共変的変数の二列をもつ形式 $s_x^m t_x^{n-\lambda}t_y^\lambda$ \protect\Example{74}について、基本共変式の極形式（形式列 $s_x^m t_x^n$ の極形式）による展開であり、三元の場合には次のように書かれる：\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
 {\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

この二つの展開を組み合わせ、反傾的変数列を二つずつもつ形式 \[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
\] について、$u_x$ \NFolio{2}{30}の冪に従う展開を作る。その係数は、形式列 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ の、変数 $x$ と $u$ に関して取られた合成極形式である。

記号（または変数）の二つの反傾的列の場合に級数を立てれば十分である。というのも、記号（変数）の列を二つずつ一つの新しい列にまとめることによって、より多くの記号列（変数列）をもつ形式はこの場合に帰着されるからである。

形式列のすべての形式が記号列、または変数列を二つだけ含むようにするため、次の特殊化を行う：\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\] そして特殊化 a), a') について展開を行う。

展開 I を直接転送すると、形式 $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$ については合成極形式が得られる。一方、形式 $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$ については、合成極形式の代わりに、評価のために次々と新しい補助変数を導入し、最後にだけ同一視しなければならない項が現れる。このため計算が不必要に複雑になる。

そこで間接的な道をとる。形式列のすべての形式の合成極形式、すなわち式 \[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa}
\] を、これらの極形式の初期項によって表し、その結果得られる再帰的な方程式系を反転することによって、求める極形式による展開を得る。

転送原理によれば、形式 $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$ の $\lambda$ 番目の極形式（$\lambda\le n$）について次の展開\srcfn{*)}{Gordan, Die Resultante binärer Formen (第 I 章, §\,5). Rend. Circ. Mat. di Palermo XXII. 1906.} が成り立つ（$\lambda>n$ の場合は $[s_y^m t_y^n]_{x^{m+n-\lambda}}$ の展開によって第一の場合に帰着される）：\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\] 同様に、$u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$ の $\varkappa$ 番目の極形式について、\[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

これらを掛け合わせ、特殊化 a) と a') を導入すると、\[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\] したがって、$u_x$ の冪に従って展開し、第一項を区別し（$\sum'_{r,\varrho}$ は $r=0$, $\varrho=0$ の項を省くことを意味する）、26 頁の (a) を考慮すると、\[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\] ただし \[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\lambda\le n,\\
\varkappa\le\nu\text{ のとき}.
\end{array}
\] 数 \[\lambda,n;\varkappa,\nu.\] のその他の組合せについても同様である。式 \[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\] は、したがって合成極形式へ帰着され、さらに恒等式 \[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\] を用いると、同様に作られた式の和へ帰着される。それらは形式列のより高い形式に対応する。

反復によって次の展開に至る：\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\] \NFolio{2}{32}数値係数 $C_{pr\varrho}$ は、(II.) を反復して得られる方程式系の係数 $c_{r\varrho}$, $c'_{r\varrho}$ から一意かつ再帰的に計算される（42 頁の例を参照）。他の特殊化についても同様の展開が得られる。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 3.}\quad \emph{還元定理。}
\end{center}\nopagebreak[4]

形式および形式系の還元に関する既知の定理を、いま §§\,1, 2 と関連づける。そのために、二元形式の理論から取ったいくつかの定義が必要である。

a) あらかじめ与えられた一連の形式を法として、次の性質をもつ形式系を\emph{相対的完全系}と呼ぶ。すなわち、これらの形式の任意の積を折り畳むことによって生じるすべての形成が、系の形式の整有理関数として、系の形式を法の系と折り畳んで生じる式から成る加法項を除いて表される\srcfn{*)}{Gordan--Kerschensteiner, Vorlesungen über Invariantentheorie. 第 II 巻, 227 頁.}。

b) 形式が、不変式を因子にもつ形式、または「より高い形式」によって表されるとき、その形式を\emph{還元可能}と呼ぶ。すなわち、その形式が属する全形式列のより高い形式、または法の記号をより高い位数で含む形式によって表される場合である。

還元子に関する定理\srcfn{**)}{Gordan, Math. Annalen 第 XVII 巻, 222 頁.} は、最も一般的な形で次のように述べられる：

\protect\Example{87}\protect\Example{86}\textbf{定義：}\emph{還元子とは、還元可能な形式列である。}

\textbf{定理 II.} \emph{形式列の初期形式が還元可能であるのは、その一つの項が還元子との折り畳みによって生じている（還元子を因子にもつ）ためであり、さらに形式列の終形式がこの同じ項から折り畳みによって生じているならば、形式列全体は還元可能である}\srcfn{*)}{定理 II による簡略化は次の例で見られる。特殊形式 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ に対して、$a_\nu^2a_x^2u_\nu^2$ は還元子である。したがって定理 II により、形式列 \[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\] の還元が従う。なぜなら $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ は項 $a_\nu^2(abu)$ から折り畳みによって生じているからである。Gordan, 前掲論文 231 頁では、これに対して形式 \[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\] の還元が個別に行われている。}。

\textbf{証明：}形式列は初期項から自己への折り畳みによって生じる。したがって一方では還元子とのより高い折り畳みによって、他方では還元子の自己への折り畳みによって生じる。いずれの場合にも、§\,2 により、形式列のすべての形式は還元子の形式列上の極形式（トランスヴェクション）として表せる。

\NFolio{2}{33}初期形式から全形式列へ結論することは、他の還元方法ではもはや成り立たない。それらは次のものである。

1) いわゆる\emph{「二重還元」}。

これは、互いに独立な二つの還元子を因子にもつ式を二通りに還元することを意味し、それによって、還元先となったより高い形式の間に関係が生じる。

「二重還元」を体系的に適用することによって、一方ではすべての関係\srcfn{**)}{例えば「二重還元」によって、形式 $a_\eta^3$ (§\,10) の還元が得られた。これは Maisano が不要に系に入れていた唯一の形式である。さらに、序論の注で述べた三つの共変式および三つの不変式の間の関係も得られた。} が得られなければならない。他方、さまざまな式に「二重還元」を適用しても新しい関係が得られない場合には、より高い形式の独立性の判定基準と計算の検算とを同時に得る。

2) \emph{分解可能形式との折り畳み。}

「分解可能形式」とは、通常の概念をわずかに一般化して、低い次数の形式の積および「より高い」形式によって表される形式を意味する。形式の積は、一回の折り畳みによって積に移る。同様に、\emph{非線型}形式の積も、特殊化 a'), \NFolio{2}{34}b') (§\,2) における二回の折り畳みによって、積定理 \[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\] に従って積に移る。したがって、分解可能形式の第一極形式（トランスヴェクション）およびある第二極形式は、ふたたび分解可能形式である。よって次が従う。

分解可能形式との一回（または二回）の折り畳みによって生じた、分解可能形式上の一回（または二回）のトランスヴェクションの一つの\emph{項}は、それ自身分解可能形式となる。

a) 分解可能形式の形式列における次に高い形式が分解するか還元可能になる場合、または一回の折り畳みで特殊化 $y=\widehat{uv}$ または $v=\widehat{xy}$ が現れる場合。

b) 他の一回の折り畳みがより高い形式へ導く場合（§\,12, B. $H_k$ および $H_k(k\eta x)$ 参照）。

そのようなトランスヴェクションの一項は、さらに次の場合にも分解し得る。

c) 他の一回の折り畳みが、分解可能形式との折り畳みとは独立に分解する低い形式へ導く場合、すなわち積および還元すべき形式によって表せる場合である。ただしその都度、該当する項の数値係数が恒等的に零でないことを計算によって確認しなければならない。これは低い形式の「二重還元」にほかならない（§\,23, C. $H_\vartheta(\theta H u)(\theta s u)$ 参照）。

分解可能形式は、関数行列式とのすべての一回の折り畳みによって生じる\srcfn{*)}{Gordan, 前掲論文 §\,3 を参照。} ほか、ある高次の折り畳みによっても生じる。すなわち \[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\] \[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\] 双対的な形式 \[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{および}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\] についても同様の公式が成り立つ。

\NFolio{2}{35}この節の定理から、$S$ と $T$ の折り畳みから生じるすべての既約形式を構成するため、次の規則が得られる。

最も低い折り畳みから始め、あらかじめ定めた任意の道筋（例えば行ごと、または対角項に対して対称的）に従って、形式列 $ST$ の形成を進め、還元子を因子にもつ形式に到達するまで行う。その形式によって定められる形式列は、終形式が定理 II の条件を満たすならば、ただちに省く。すべての還元可能な形式列を除いた後、二重還元を用いて、残りのすべての還元可能な形式およびすべての分解可能形式を取り除く。互いに独立に還元可能な形式列によって二重に覆われる全形式列の場所は、より高い形式の還元を生じさせる（§\,11, D 参照）。

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第 II 章。 \quad 相対的完全基本系。}

\textbf{§ 4.}\quad\emph{最初の相対的完全系。}
\end{center}\nopagebreak[4]

以下では、最初の定理を除いて四次形式に限定する。しかし法を適切に選べば、§§\,5 と 6 の結果は高次形式へ容易に移せ、三次形式についても同様に成り立つ。\srcfn{*)}{三次形式について、対応する同様に導かれる公式は次のとおりである：\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\] \[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3.
\end{gathered}
\] \[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\] \[ a_s^2a_xu_s=\frac13a_s^3\cdot u_x=\frac13S\cdot u_x. \tag{2.} \] \[ \left. \begin{aligned} (a\Delta u)^2&=a_s-\frac{S}{6}u_x^2,\\ (a\Delta u)^3&=0. \end{aligned} \right\} \tag{3.} \] \[ \left. \begin{aligned} \theta(s)=(ss_1x)^2&=2a_t+\frac13S\cdot\theta-\frac13Tu_x^2,\\ \theta(t)=(tt_1x)^2&=-\frac13S\cdot a_t+\frac23T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T. \end{aligned} \right\} \tag{4.} \] 法の列：$(abc)$；$\Delta$；$s$；$t$（法 $t$ の系はただ一つの形式 $t$ から成る）。}

任意次数の形式に対する最初の相対的完全系は、次の周知の定理によって得られる。

\noindent\NFolio{2}{36}\textbf{定理 III.} \emph{二元領域から移された形式、すなわち、対応する二元形式の系の形式から Clebsch の転送原理による縁取りによって生じる形式は、法 $(abc)$ に関する相対的完全系を成す。}

\noindent\textbf{証明：} 二元の基本形式について、形式 $Q'_1,\ldots Q'_n$ が完全系を成すことを表す二元関係 \[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\] \srcfntext{*)}{Gordan--Kerschensteiner, 前掲論文 134 頁.} には、縁取りによって三元関係 \[
Q-F(Q_i)=\sum_\lambda u_x\cdot(abc)\varphi_\lambda .
\] が対応する。これはまさに、法 $(abc)$ に関する相対的完全系の定義式である。四次形式の場合、移された形式の系は次の形式から成る：\[
\begin{gathered}
f=a_x^4;\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,
\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\] これらのうち最初の四つは、法 $((abc),\nu)$ に関する相対的完全系を成す。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 5.}\quad\emph{法 $(abc)$ の法 $\Delta$ および $\nu$ への還元。}
\end{center}\nopagebreak[4]

単に括弧因子によって与えられる法 $(abc)$ は、定義 (§\,3, a) に従い、系の形式へ還元されなければならない。換言すれば、形式列 $(abc)$ は一意に正規化されなければならない（§\,1 参照）。

次の形式 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\] が法として十分であること、すなわち形式 \[
\begin{gathered}
\Delta=(abc)^2a_x^2b_x^2c_x^2,
\qquad a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,
\qquad i=a_\nu^4=(abc)^4
\end{gathered}
\] が形式列 $(abc)$ \NFolio{2}{37}を定めることを示す。形式列 $a_\nu$ では、恒等式 \[
a_\nu^3=(abc)^3a_x(bcu)=\frac13u_x\cdot(abc)^4=\frac13i\cdot u_x.
\] により、形式 $a_\nu^3$ が欠ける。

法をより高い法へ還元するためには、定義に従い、最も一般的な折り畳み、またはその法とともに考慮されるすべての特殊な折り畳みを、より高い法との折り畳みへ還元しなければならない。

本場合に最も一般的な折り畳みは、式 \[
(abc)a_x^3b_y^3c_z^3,
\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\] （三次形式から移されたもの）、\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\] （二次形式から移されたもの）、およびこれらの式の極化から生じる。

これらの式を $\Delta$ の極形式および形式列 $a_\nu$ の極形式、あるいはそれらの初期項によって計算するため、§\,2 と同じく間接的な道をとる。極項 \[
(abc)^2a_x^2b_y^2c_z^2,
\qquad
 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{など}
\] を、記号因子 $(abc)$ \NFolio{2}{38}をもつ式の線型結合として展開し、方程式系を反転することによって、求める関係、および変数の異なる組合せに従って取った極形式の間の関係を得る。評価には、行列式についての恒等式定理および積定理を用いる。

$(abc)a_x^3b_y^3c_z^3$ に対する方程式系は次の通りである：
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)-\frac12\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3a_\nu(\nu yz)^3a_x^3-\frac32\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)+\frac16i\cdot(xyz)^3
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$ は、初期項から変数の循環置換によって得られる三項の和を指す。各方程式はその和の各項について別々にも成り立つ。}

これから、$(abc)a_x^3b_y^3c_z^3$ について、また同様の計算により $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$, $(abc)a_xb_yc_za_x^2b_x^2c_x^2$ について、次を得る：\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)
+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3\\
&\quad-\frac16a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

こうして、四つの形式 $f,\theta,K,j$ から成る、法 $(\Delta,\nu)$ に関する相対的完全系が得られた。

これから次が従う：二元領域から移されたものではない $f$ の $\theta$ 上のすべてのトランスヴェクション、および二元の場合に $(ab)^4$ へ還元可能なトランスヴェクション $(a\theta u)^2$ は、記号 $\Delta$ と $\nu$ によって表すことができる。

\NFolio{2}{39}以下で基本となる還元公式は、展開 IV の特殊化、またはより短く直接計算（記号の置換）によって得られる。すなわち、$a_\vartheta(a\theta u)^2$, $a_\vartheta^2(a\theta u)^2$, $(a\theta u)^2$ について、次の設定から出発する：\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\] $(a\theta u)^2$ については\srcfn{*)}{Gordan--Kerschensteiner, 前掲論文 92 頁.} \[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

これに、同じく法 $(abc)$ の還元から生じた公式 \[
\begin{array}{r@{\qquad}l}
(2.) & a_\nu^3a_xu_\nu=\frac13i\cdot u_x.
\end{array}
\] を加える。

\emph{式 (1.) および (2.) と、基本形式 $\nu$ について同様に作られる公式から、以後のすべての還元公式は極化によって導かれる}。ただし、分解可能形式に関する関係を除く。式 (1.) から次が分かる。

形式列：\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\longrightarrow& \text{記号 }\nu\text{ のみ},\\[0.2em]
a_\vartheta &\longrightarrow& \text{記号 }\Delta\text{ と }\nu,\\[0.2em]
(a\theta u)^2 &\longrightarrow& \text{記号 }j,\Delta\text{ と }\nu,\\[0.2em]
(a\theta u)^2\text{（折り畳み I のとき）} &\longrightarrow& \text{記号 }j\text{ と }\nu,\\[0.2em]
(a\theta u)^2\text{（折り畳み II のとき）} &\longrightarrow& \text{記号 }\Delta\text{ と }\nu.
\end{array}
\]

したがって、次の置換が可能である：
\begingroup
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\begin{enumerate}
\item 法 $(\Delta,\nu)$ に関して：$j$ との折り畳みを、$(a\theta u)^2$ または $(a\theta u)^3$ との対応する折り畳みに置き換える。
\item \NFolio{2}{40}法 $(\nu)$ に関して：$\Delta$ との折り畳みを、$a_\vartheta$ または $a_\vartheta(a\theta u)$ との対応する折り畳みに、または $(a\theta u)^2$ との特殊な折り畳みに置き換える（これは単なる一回の折り畳み I にしか導かない）。
\end{enumerate}
\endgroup
特に次が成り立つ：\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 6.}\quad\emph{法 $(\Delta,\nu)$ の法 $(\nu)$ への還元。}
\end{center}\nopagebreak[4]

前節の還元公式は、法 $\nu$ に関する相対的完全系を直接構成する手段を与える。移された形式の系には、形式 $\Delta$ および $(a\Delta u)=N$ だけを付け加えればよいことが分かる（これは三次形式の場合と同様であり、より一般にも成り立つ）。

法 $\Delta$ を還元するために、考慮すべきすべての特殊な折り畳み、すなわち法 $(\Delta,\nu)$ に関する相対的完全系と $\Delta$ の系との折り畳みを考え、係数における最も低い位数の形式、すなわち $f$ と $\Delta$ との折り畳みから出発する。

\NFolio{2}{41}形式 $(a\Delta u)^2$, $(a\Delta u)^3$, $(a\Delta u)^4$ を還元するため、§\,5 に従い、記号 $\Delta$ を形式列のより低い形式で置き換える。すなわち式 \[
a_\vartheta b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\] を、1) 形式列 $a_\vartheta$（記号 $\Delta$ と $\nu$）の極形式に従って、

2) 形式列 $b_\vartheta(b\theta u)^2$（記号 $\nu$）の極形式に従って、

展開し、次の還元公式を得る（計算は下を参照）：\[
\begin{aligned}
\text{a)}\quad \underline{(a\Delta u)^2}
&=\frac12(\vartheta \nu x)^2-\frac25f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta \nu x)^2
+u_x^2\left\{\frac16i f-\frac1{40}s\right\},\\
(3.)\quad\text{b)}\quad \underline{(a\Delta u)^3}
&=-\frac3{10}\theta_\nu(\vartheta \nu x),\\
\text{c)}\quad \underline{(a\Delta u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho.
\end{aligned}
\]

（同じ結果は、$a_\vartheta^2(b\theta u)^2$, $a_\vartheta^2(b\theta u)^3$, $a_\vartheta^2(a\theta u)^2(b\theta u)^2$ および $a_\vartheta^2(a\theta u)(b\theta u)^3$ を二重還元し、$a_j^2$ を消去することによっても得られる。） 式 (3.) から、$(a\Delta u)^2$ は法 $\nu$ に関する還元子である。これより次が従う。

1) $\Delta$ の系の還元：形式列 $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$ は還元子 $(a\Delta u)^2$ を因子にもつ。

2) 法 $\Delta$ との折り畳みによって生じる系の還元：

形式列 $(\theta\Delta u)^2$ は還元子 $(a\Delta u)^2$ を因子にもつ。

形式 $(\theta\Delta u)$ と $\Delta_\vartheta$ については、\[
(a\Delta u)^2(abu)=(\theta\Delta u)-u_x\cdot\Delta_\vartheta(\theta\Delta u),
\] \[
(a\Delta u)(a\Delta b)=-\frac12\Delta_\vartheta+\frac12u_x\cdot\Delta_\vartheta^2.
\] を得る。

しかし還元子 $(\theta\Delta u)$ から、法 $\Delta$ との折り畳みによって生じる系の還元が従う。

\bigskip

したがって、法 $\nu$ に関する相対的完全系は六つの形式 \[
f,\ \theta,\ K,\ j,\ \A,\ N.
\] から成る。

\NFolio{2}{42}§\,2 の級数展開の例として、式 (3.)a の導出を詳しく与える。以後の計算では、最終公式 III を直接記すことにする。（消える形式の極形式は計算中すでに省かれている。第一行は展開 II に従って記入した値を与え、第二行は方程式系の最後の式から始めて再帰的に求めた最終値を与える。）

展開 II から次が従う：\[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\] \[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{展開 I による}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{展開 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{展開 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

1) と 4) から次が従う：\[
\begin{aligned}
(a\A u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\[0.4em]
(a\A u)^2&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

（記号 $\theta$ への変換については §\,8 および §\,9 を参照。）式 (3.)a は、補助変数 $w=x\widehat{ub}$ を導入すれば、展開 \NFolio{2}{44}I の直接転送によってさらに短く計算できる。しかし式 (3.)b および (3.)c 以降では、ここで採った道のほうが簡単になる。(3.)b については、§\,9 により、因子 $u_x$ を含むすべての項を省くべきことがあらかじめ分かっている。(3.)b と (3.)c を計算するために次を得る：\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\A u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[0.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\A u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

補足：§\,5 によって還元可能な $f$ の $j$ 上へのトランスヴェクションも同様に計算される。すなわち \[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

(3.) と (4.) から、二元領域からの転送により、\[
(\theta\theta'u)^2=\frac13 j\cdot f\modu{\nu}\srcfn{*)}{Gordan--Kerschensteiner, 前掲論文 181 頁.}.
\] 形式列 $(\theta\theta'u)^2$ の他の形式および形式 $\theta'_\vartheta$ は、記号 $\nu$ に還元可能である。したがって、次の置換が可能である：\[
\modu{\nu}:\quad f\cdot j\text{ との折り畳みを }(\theta\theta'u)^2\text{ との対応する折り畳みで置き換える}.
\] さらに次が成り立つ：\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A.\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第 III 章。\quad 法 $(s,\varrho,t)$ に関する相対的完全系。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 7.}\quad\emph{系の形成の概観。}
\end{center}\nopagebreak[4]

法 $\nu$ に関する相対的完全系から、次に高い法をもつ相対的完全系へ移るには、§\,3 の定義に従って、この高い法に関する $\nu$ の系を作り、それを法 $\nu$ に関する相対的完全系の形式と折り畳まなければならない。ところが $\nu=u_\nu^4$ は、四次の反変式として形式 $f$ と双対的に対応している。したがって $\nu$ を基本形式と見れば、法 $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$ に関する六つの形式から成る相対的完全系が得られる。

したがって、法 $s$ に関する相対的完全系（系 III）を形成するためには、次をトランスヴェクションすればよい：\[
\begin{array}{ll}
\text{系 I：} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{と}\vphantom{\dfrac11}\\[0.3em]
\text{系 II：} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\] 後で示されるように（式 (13.)）、形式 $g$ は還元可能であり、従って系 II は五つの形式だけから成る。

\NFolio{2}{46}計算の途中で、二次形式 \[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\qquad t=t_x^2=a_\eta^4H_x^2
\] を法として付け加える。そのため法 $(s,\varrho,t)$ に関する相対的完全系が得られる。ただし法 $(\varrho,t)$ は、法 $s$ より高い法とみなす。

個々の形式の配列は、係数における位数に従って行う。

折り畳み \[
\theta_\eta(K_\eta,\theta_l,\ldots)
\] を折り畳み \[
H_\vartheta(H_k,L_\vartheta,\ldots).
\] より高いものとして正規化する。これにより、§\,1 および §\,3b に従って、同じ位数をもつ個々の形式の順序は一意に定まる。

同じ位数の形式の形成は表によって実行する：

I. 係数における所定の位数を得るため、系 I と系 II のどの形式を互いに折り畳むべきかの指定。

II. 形式列の図式に従った既約形式の列挙。

III. 還元可能または分解可能な形式列あるいは形式の還元、すなわち全形式列が中断する箇所の還元。これにより、すべての既約な形成が、挙げられたものによって尽くされていることが示される。

IV. 帰結。すなわち 1) 新しく生じた還元子の指定、2) 同じ系の形式との積において、他方の系の形式との折り畳みに入らない形式の指定。

現れるものは次の場合だけであることが分かる：

1) 系 I の一つの形式と系 II の一つの形式との折り畳み。

2) $\theta$、または $H$ の冪の折り畳み、あるいは一方の系の二つの形式と第二の系の一つの形式との折り畳み。

\NFolio{2}{47}折り畳みに関して次の図式を得る：\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{系 I}} & \text{と折り畳む} & \multicolumn{3}{c}{\text{系 II}}\\[0.25em]
1. & \text{位数} & f & & 2. & \text{位数} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

計算の検査には、「二重還元」のほか、次の二つの特殊形式を用いる：\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\dfrac{i}{6}u_x^2,& s&=\dfrac{i}{3}f,\\
a_\eta^2&=-\dfrac19i\theta,& \A_\nu^2&=\dfrac{i}{6}\theta,& \sigma&=-\dfrac{i}{6}j,\\
g&=-\dfrac23i\A,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\dfrac43if,& a_\eta^2&=\dfrac29i\theta,\\
\A_\nu^2&=\dfrac1{15}i\theta,& \sigma&=\dfrac43ij,& g&=\dfrac43i\A,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

補足：基本形式 $\nu$ について、式 (1.), (2.), (3.), (4.) に対応するものは次である：\[
\tag{5.}
\begin{array}{@{}c|c|c@{}}
\cdot & \underline{H_\nu}=\dfrac13u_x\cdot\sigma & \cdot\\[0.45em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.45em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.45em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\] \[
\begin{aligned}
A&=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,\\
B&=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,\\
C&=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\end{aligned}
\] \[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-\frac45u_x\cdot s_\eta(Hsu)^2+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 8.}\quad\emph{位数 3 の形式（系 III）。}
\end{center}\nopagebreak[4]

\noindent\textbf{$f$ と $\nu$ の折り畳み。}

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{還元：} \[
a_\nu^3=\frac13iu_x\qquad\text{（公式 (2.)）。}
\]
\noindent\emph{帰結：} 1) $a_\nu^3$ \NFolio{2}{48}は還元子である。2) $f$ は、反傾形式 $(j)$ との積においてのみ、$\nu$ との折り畳みに入る。$f$ に関する $\nu$ についても同じことが成り立つ。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 9.}\quad\emph{位数 4 の形式（系 III）。}
\end{center}\nopagebreak[4]

\noindent\textbf{$\theta$ と $\nu$ の折り畳み。}

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{還元：} 還元子 $a_\nu^3$ から、式 $a_\nu^3(abu)$, $a_\nu^3b_\nu$, $a_\nu^3b_\nu(abu)$ の二重還元を、次の設定に従って行う：\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3
=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4
=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s
=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s
=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

得られる式は次である：\[
\tag{9}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
&\underline{\theta_\nu^3(\vartheta\nu x)}=0
&\underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{添加した法，\S\ 7}).\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
&&
\end{array}
\]

\noindent\emph{帰結：} 1) $\theta_\nu^2(\vartheta\nu x)^2$ \NFolio{2}{49}は還元子である。2) $\nu$ は、反傾形式 $(g)$ との積においてのみ、$\theta$ との折り畳みに入る。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 10.}\quad\emph{位数 5 の形式（系 III）。}
\end{center}\nopagebreak[4]

\[
\text{折り畳み：}\left\{\begin{array}{l}
K,j,\A \text{ と }\nu,\\
f\text{ と }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\] \[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

\noindent A) 形式列 $K_\nu^3$: 還元子 $a_\nu^3$。

形式 $K_\nu^2(k\nu x)^2$: 還元子 $\theta_\nu^2(\vartheta\nu x)^2$。\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\] \NFolio{2}{50}は §\,3 による分解可能形式である。

\noindent B) 形式 \[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\] 従って \[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{\S\ 5 の末尾を参照}).
\]

\noindent C) 形式 $\A_\nu^4$: 還元子 $\theta_\nu^4$。

形式 $\A_\nu^2$ および $\A_\nu^3$: 形式 $\A$ を形式列のより低い形式（§\,5 の末尾）で置き換えることにより、すなわち式 \[
a_\vartheta a_\nu^3,\qquad
a_\vartheta a_\nu^3\theta_\nu\ \text{および}\
a_\vartheta\theta_\nu^4.
\] の二重還元により、還元子 $a_\nu^3$ または $\theta_\nu^4$ をもつ。$\A_\nu^3$ の二通りの計算は、より高い形式 $a_\eta^3$ の還元を引き起こす。

\noindent\NFolio{2}{51}\emph{還元公式：} \[
\tag{10}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{公式の導出：} \[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\] \[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) $\A_\nu^3$ の二重還元 (C) による $a_\eta^3$ の還元。

\NFolio{2}{52}残りの還元は、§\,9 の計算と双対的に反対の計算によって得られる。

\noindent\emph{還元公式：} \[
\tag{11}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3&
\underline{a_\eta^2(aHu)^2}&=\dfrac49 i \nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
&\underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{法として添加}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

1) $(j\nu x)^4$, $\A_\nu^2$, $a_\eta^2(aHu)$ は還元子である。

2) $\nu$ は、$K,j,\A$ との折り畳みにおいて、反傾形式との積にだけ入る。$H$ に関する $f$、および $\nu$ に関する $j$ についても同じことが成り立つ。なぜなら $\theta_\nu(\vartheta\cdot j,\nu,x)^3$ は §\,11 B により還元可能になるからである。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§11.}\quad \textbf{位数 6 の形式（系 III）。}
\end{center}\nopagebreak[4]
\[
\text{折り畳み：}\left\{\begin{array}{l}
\theta^2,\ f\cdot j,\ N \text{ と }\nu,\\
\theta\text{ と }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

\noindent A) $(\vartheta^2\nu x)^4$ は式 (3)a に従って分解する：\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}は式 (9)a に従って分解する。ここでは §\,6 の末尾に従い $f\cdot j$ を $(\theta\theta'u)^2$ で置き換え、$\theta_\vartheta'$ の還元可能性に注意する：\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\] 形式 $a_\nu(j\nu x)^3$ および $a_\nu^2(j\nu x)^2$：還元子 $a_j$ および $(j\nu x)^4$：\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\] \[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) 形式列 $N_\nu^2$；還元子 $\A_\nu^2$。$(n\nu x)$ および $N_\nu(n\nu x)$ は、§\,3 に従って関数行列式に関するトランスヴェクションとして分解する。

\noindent D) \emph{還元の概観：}

a) 形式列 $\theta_\eta^2H_\vartheta$: 還元子 $a_\eta^2(aHu)$。（より高い記号をもつ形式へ導く。）

b) 形式列 $\theta_\eta H_\vartheta$: 二重還元による還元子 $a_\eta^2(aHu)$。（より高い記号をもつ形式、および全形式列のより高い形式、すなわち形式列 $\theta_\eta^2$ へ導く。）$\theta_\eta H_\vartheta$ の代わりに形式列 \[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\] を考え、その中で記号 $\theta$ をより低い形式 $(abu)$ で置き換え、こうして形式列 \[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\] を、終端形式 \[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\] まで二重還元する。

c) 形式列 $\theta_\eta^3$: 形式列 $\theta_\eta H_\vartheta$ と $\theta_\eta^2H_\vartheta$ の両方に属する形式、すなわち形式列 $\theta_\eta^2H_\vartheta$ の形式を二重還元する。一方ではより高い記号をもつ形式へ、他方ではより高い記号をもつ形式とより高い形式列 $\theta_\eta^3$ へ還元する。

d) 形式 $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\vartheta\eta x)^2$, $\theta_\eta^3(\vartheta\eta x)$: §\,9 の計算に類似して、還元子 $a$ による二重還元。

e) 形式 $\theta_\eta^2(\theta Hu)^2$ および $\theta_\eta^2(\vartheta\eta x)^2$: 還元子 $\A_\nu^2$ および $(a\A u)^4$ を用いる式 $\A_\nu^2(a\A u)^4$ および $(a\A\widehat{\nu x})^4$ の二重還元。

f) 形式 $H_\vartheta$ および $H_\vartheta^2$: 分解可能形式。$H_\vartheta^2$ については、式 $\A_\nu^2(a\A u)^2$ の二重還元、または系の形式による積 $(a_\nu^2)^2$, $a_\nu^2\cdot b_{\nu_1}$ \NFolio{2}{54}の直接計算から得られる。（$(a_\nu)^2$ の類似計算は分解可能形式間の関係を与える。）

g) 形式列 $\theta\cdot H$ の形式が二つの還元可能性を許す（すなわち二つの還元可能な形式列に属する）ことによる、より高い形式の還元。すなわち：\[
\begin{array}{rl}
g&\theta_\eta^2(\vartheta\eta x)^2\text{ の二重還元による：還元 d) と e) を許す;}\\[0.3em]
s_\vartheta^2(\theta s u)&\theta_\eta^3(\vartheta\eta x)\text{ の二重還元による：還元 c) と d) を許す}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\theta_\eta^2H_\vartheta^2\text{ の二重還元による：還元 a) を許し，}\\
&\text{還元子 }\theta_\nu^2(\vartheta\nu x)^2\text{ を因子にもつ；}\\[0.3em]
s_\nu^2&\theta_\eta^3H_\vartheta\text{ の二重還元による：還元 a) と c) を許す.}
\end{array}
\] 残りの形式の独立性の証明は、形式列 $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$ の二重還元によって得られる。

\noindent\emph{還元の実行：}

還元 a), b), c), d) の存在はアプリオリに明らかである。なぜなら、示された形成法則に従えば、二重還元の際に生じる関係は互いに独立だからである。還元 e), f), g) については、恒等式が生じないことを計算により示さなければならない。

形式列 $\theta\cdot H$ の対角項に対して対称的に、形式 $\theta_\eta$ まで進め、計算の一部を示しながら、還元 a), b), c), d) から得られる公式も与える。これらは、一部は還元 e), f), g) に、一部は後に用いられるからである。

\noindent 1) $H_\vartheta$ および $H_\vartheta^2$、f) による。設定\srcfn{*)}{等号の代わりに記号 $\sim$ を用いることは、$u_x$ と、折り畳み III および IV によって生じる形式より高い形式との積を省略していることを意味する。} \[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\] \NFolio{2}{55}において、$\theta_\eta H_\vartheta$ の値を代入すると、次の公式が生じる：\[
\tag{12}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2+\frac1{12}s\cdot\nu-\frac19 i f\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) $\theta_\eta H_\vartheta$、b) による：\[
\begin{aligned}
a_\eta^2(aHu)(abu)
&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)\sim\theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\] 式 (5) および (11) から次が従う：\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) $\theta_\eta H_\vartheta(\theta Hu)$ は、$\theta_\eta H_\vartheta$ と同様に b) に従って計算される：\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) $\theta_\eta H_\vartheta(\vartheta\eta x)$ は b) による。$\theta_\eta^2(\vartheta\eta x)$ は d) による（§\,9 参照）：\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\] \[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{ccc}
\theta_\eta H_\vartheta^2\text{ は b) による},&
\theta_\eta^2H_\vartheta\text{ は a) による},&
\theta_\eta^2H_\vartheta\text{ は b) により，これによって }\theta_\eta^3\text{ は c) による},\\
a_\eta^2(aHb)(bHu)\text{ から};&
a_\eta^2(Hab)(abu)\text{ から};&
a_\eta^3(bHu)(abu)\text{ から}:
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\varrho-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{これより}
\]
\[
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) $\theta_\eta^2(\theta Hu)^2$、e) による：\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4+\nu\cdot\varrho
\quad(\text{公式 (3.) c による}),
\] \[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{公式 (10.) a による}),
\] \[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) $\theta_\eta^2(\vartheta\eta x)^2$、d) および e) による。これから、より高い形式 $g$ の還元が得られる。

§\,9 \NFolio{2}{56}と同様の計算により、次が従う：\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta-\frac1{12}g=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\varrho x)^2+\frac4{15}f\cdot a_\varrho^2+\frac8{15}f\cdot t\quad(\text{公式 (11.) による}).
\end{aligned}
\] \NFolio{2}{57}上と対応する計算により、次が従う：\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{公式 (3.) c による}),
\] \[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&=-\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{公式 (10.) による}):
\end{aligned}
\] したがって \[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\] となり、g) に従って $\theta_\eta^2(\vartheta\eta x)^2$ の二つの値を比較すると：\srcnumdisplay{(13.)\srcfnmark{*)}}{0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{これは、序論の注で言及した、位数 6 かつ次数 6 の三つの共変式の間の関係である。}

\noindent 8) $\theta_\eta^2H_\vartheta(\theta Hu)$ は a) および b) による。これから $\theta_\eta^3(\theta Hu)$ は c) による（因子 $u_x$ をもつ形式は消える）：\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\varrho x),
\] \[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\varrho x),
\] \[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) $\theta_\eta^2H_\vartheta(\vartheta\eta x)$ は a) および b) による。これから $\theta_\eta^3(\vartheta\eta x)$ は c) による。また $\theta_\eta^3(\vartheta\eta x)$ は d) による。これから、より高い形式 $s_\vartheta^2(\theta su)$ の還元が g) に従って得られる（因子 $u_x$ をもつ形式は消える）：\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\] \[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\varrho(\vartheta\varrho x)+\frac15(atu):
\] \srcnumdisplay{(14.)}{s_\vartheta^2(\theta su)=\frac45\theta_\varrho(\vartheta\varrho x)+\frac25(atu).
}

\noindent \NFolio{2}{58}10) $\theta_\eta^2H_\vartheta^2$ は a) によるものと、還元子 $\theta_\nu^2(\vartheta\nu x)^2$ によるもの；$\theta_\eta^3H_\vartheta$ は a) と c) による；$\theta_\eta^4$ は c) による。ここから、より高い形式 $s_\vartheta^2(\theta su)^2$ および $s_\nu^2$ の還元が g) に従って得られる：\[
\begin{aligned}
\text{a) により}\quad
\theta_\eta^2H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)^2\text{ により}.\quad
\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\varrho x)^2.
\end{aligned}
\] \[
\begin{aligned}
\text{a) により}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\text{c) により}\quad
\theta_\eta^3H_\vartheta:\quad a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\varrho x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\] c) により \[
\theta_\eta^4=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\varrho^2-\frac{14}{45}(\nu\varrho x)^2+\frac2{15}(atu)^2.
\] g) により、$\theta_\eta^2H_\vartheta^2$ の二つの値から次を得る：
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (15.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\varrho x)^2-\frac19J\cdot u_x^2\\
&=\frac89i\cdot a_\nu^2+\frac8{15}\theta_\varrho^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\varrho x)^2-\frac4{27}i^2\cdot u_x^2.
\end{aligned}
\)
\end{minipage}
\par\smallskip
g) により、$\theta_\eta^3H_\vartheta$ の二つの値から次を得る：
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (16.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
s_\nu^2=\frac43i\cdot a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-\frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2.
\)
\end{minipage}
\par\smallskip
式 (16.) は法 $(ss'u)^4$ \NFolio{2}{59}の還元の基礎を与え、式 (13.) は $s$ の系の還元の基礎を与える（§\,17）。

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

1) $a_\nu(j\nu x)^3$, $\theta_\eta H_\vartheta$, $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\theta Hu)^2$ は還元子であり、$a_\nu(j\nu x)^2$, $H_\vartheta$, $H_\vartheta^2$ は分解可能形式である。

2) 系 II の形式 $j(\nu)=g=(\nu\eta x)^4H_x^2$ は還元可能である。

3) 唯一の反傾形式 $g$ が還元可能になるので、$\nu$ は、系 I との折り畳みにおいて、冪にも、同じ系の形式との積にも、まったく入らない。

$\theta$ は、反変式と見たときにのみ、積または冪として折り畳みに入る。対応して $H$ は、共変式と見たときにのみ入る（§\,13 B 参照）。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 12.}\quad\emph{位数 7 の形式。}
\end{center}\nopagebreak[4]
\[
\text{折り畳み：}\left\{\begin{array}{l}
\theta\cdot K\text{ と }\nu,\\
K,j,\A\text{ と }H,\\
f\text{ と }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ は、分解可能形式 $(\vartheta^2\nu x)^4$ に関する一回のトランスヴェクションとして分解する。

\noindent B) 形式列 $H_kK_\eta$：還元子 $H_\vartheta\theta_\eta$。

形式列 $K_\eta^2(KHu)$：還元子 $a_\eta^2(aHu)$。

形式列 $K_\eta^2(k\eta x)$：還元子 $\theta_\eta^2(\vartheta\eta x)$。

\NFolio{2}{60}ここから生じる形式列 $K_\eta^3$ の二重還元は、より高い形式列 $(j\eta x)^3$ の還元をもたらす。

$(KHu)$、$(k\eta x)$、$K_\eta(k\eta x)$ は §\,3 による分解可能形式である。

$H_k(KHu)$、$K_\eta(KHu)$ は、分解可能形式 $K_\nu(k\nu x)$ および関数行列式 \[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\] との一回の折り畳みによって生じるものとして分解する。$K_\nu^2$ の二重表示には、分解可能形式の間の一つの関係が対応する。すなわち \[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{積定理})\modu{(\nu^3)},\end{aligned}
\] \[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu:
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{反変式を含む形式の積、たとえばこの場合の $f\cdot\theta_\nu^3\cdot \nu$ は、分解可能形式の間のすべての関係から省かれている。それらは系 $s_{IV}$ に公式を適用する際に意味をもたないからである。} 形式 $H_k$、$H_k(k\eta x)$、$H_k^2$、$H_k^2(k\eta x)$ は、分解可能形式 $H_\vartheta$ および $H_\vartheta^2$ との一回の折り畳みによって生じるものとして分解する（§\,3. 2), a), b) 参照）。

次が成り立つ：\[
H_k=H_\vartheta(a\theta u)\sim[H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu).\qquad(\text{2) a の特殊化 }y=\widehat{uv}).
\] \[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S\ 3. 2)b).
\] \[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent \NFolio{2}{61}C) 形式列 $(j\eta x)^3$：B) による形式列 $K_\eta^3$ の二重還元によって還元可能である。次の設定による：\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{\S\ 5 の末尾を参照。})
\end{aligned}
\] 同様の設定は、形式列の終形式まで成り立つ：\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\] 形式 $(j\eta x)^2$：1) \protect\Example{75}分解可能形式 $H_\vartheta^2$ に対する関係式の二重極化によって分解する（(12.) b)）；

2) 積 $a_\nu\cdot\theta_\nu^3$ の直接計算によっても分解する。これによって、より高い形式 $(\A Hu)^2$ も分解する。すなわち
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (18.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2\cdot a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3\cdot a_{\nu_1}
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}
\)
\end{minipage}
\par\smallskip
これは次の設定による：\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{積定理})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\] \[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) 形式列 $\A_\eta(\A Hu)$：還元子 $\A_\nu^2$。

$(\A Hu)^2$ は C) \NFolio{2}{62}による分解可能形式である。

\noindent E) 形式列 $a_l^2(aLu)$：還元子 $a_\eta^2(aHu)$。形式 $(aLu)$ および $a_l(aLu)$ は、§\,3 により関数行列式に関するトランスヴェクションとして分解する。

\noindent F) 形式列 $a_\sigma^3$：還元子 $a_\eta^3$。

形式 $a_\sigma^2$ および $a_\sigma^3$：対応する式 \[
H_\nu a_\nu^3\quad\text{および}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{および}\quad H_\nu a_\eta^4
\] の二重還元により、還元子は $a_\nu^3$ および $a_\eta^3$ である（§\,10. C), $\A_\nu^2$ および $\A_\nu^3$ の還元を参照）。

これから、(16.) を考慮して、より高い形式 $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu(asu)^2$ および記号 $\R,t$ ($a_\nu a_\varrho^2$) で表される形式の還元が得られる：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (19.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0.
\end{array}\right\}\modu{(\R,t)}
\)
\end{minipage}
\par\smallskip
形式 $a_\sigma$ は、(12.)b の極化によって、またはより短く積 $a_\nu^2\cdot\theta_\nu^3$ を次の設定に従って直接展開することによって分解する：\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\] \NFolio{2}{63}さらに $H_j(j\eta x)^2$ の還元 (C) を考慮すれば、次を得る：
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (20.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.\)
\end{minipage}
\par\smallskip

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

1) $(j\eta x)^3$, $\A_\eta(\A Hu)$, $a_\sigma^2$ は還元子であり、$(j\eta x)^2$, $(\A Hu)^2$, $a_\sigma$ は分解可能形式である。

2) $f$ は、反傾形式との積としてのみ、$L$ との折り畳みに入る。$f$、従ってまた $K$ と $N$ は、$\sigma$ との、従ってまた $(\nu\sigma x)$ との折り畳みにまったく入らない。$j$ は反傾形式との積としてのみ入る。$\A$ は $H$ および $L$ との折り畳みに積としてまったく入らない（これは $\A_\eta(\A Hu)$ と $(\A Hu)^2$ から従う）。同様に $\sigma$、従って $(\nu\sigma x)$ は、系 I のいかなる形式との積にも折り畳みとして入らない。§\,11 の帰結を考慮すると、系 II の積として残るのは $H$ の冪、および $H$ と $L$ の積だけである。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 13.}\quad\emph{位数 8 の形式（系 III）。}
\end{center}\nopagebreak[4]
\[
\text{折り畳み：}\left\{\begin{array}{l}
\A\cdot j\text{ と }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ と }H,\\
\theta\text{ と }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

\noindent A) $\A_\nu(j\nu x)^3$：還元子 $a_\nu(j\nu x)^3$。

$\A_\nu(j\nu x)^2$ は、§\,3. 2)b により分解可能形式 $a_\nu(j\nu x)^2$ によって還元可能であり、還元子 $\theta_{\vartheta'}$ を考慮する。実際、§\,11 B) により \[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\] （還元子 $a_j$ \NFolio{2}{64}および $\theta_{\vartheta'}$）。

\noindent B) 形式 $H_\vartheta(\vartheta'\eta x)^2$, $H_\vartheta^2(\vartheta'\eta x)$, $H_\vartheta^2(\vartheta'\eta x)^2$ は、§\,3. 2)b) および関係式 \[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\] により、分解可能形式 $H_\vartheta$ と $H_\vartheta^2$、それぞれ $H_\vartheta a_\eta$ と $H_\vartheta^2a_\eta$ との逐次的な一回の折り畳みによって生じるものとして分解する。

\noindent C) 形式列 $a_\eta(j\eta x)^2$：還元子 $a_j$ および $(j\eta x)^3$。

形式 $a_\eta(j\eta x)$ は分解する。還元子 $a_j$ と、§\,3, 2)a（特殊化 $y=uv$）による分解可能形式 $(j\eta x)^2$ との一回の折り畳みである。

形式 $a_\eta H_j$ は分解する。1) 分解可能形式 $a_\nu(j\nu x)^2$ との一回の折り畳みによる。

2) 分解可能形式 $(j\eta x)^2$ との特殊な二回の折り畳みによる。これから分解可能形式間の関係が出る。

$a_\nu(j\nu x)^2$ から：\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\] $(j\eta x)^2$ から：\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\] （反変式との積は省略する）。これは次の設定による：\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\] および $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$ における記号の交換による。

\noindent D) 形式列 $N_\eta(NHu)$：還元子 $\A_\nu^2$。

$(NHu)$, $(n\eta x)$, $N_\eta(n\eta x)$, $H_n(NHu)$ は分解可能形式である（§\,12 B 参照）。$(NHu)^2$ は形式 $(\A Hu)^2$ との一回の折り畳みによって分解する。

\noindent E) 形式列 $\theta_lL_\vartheta$, $\theta_l^2(\theta Lu)^2$, $\theta_l^2(\vartheta lx)$：

還元子：$\theta_\eta H_\vartheta$, $\theta_\eta^2(\theta Hu)^2$, $\theta_\eta^2(\vartheta\eta x)$。

形式 $(\theta Lu)$, $(\vartheta lx)$, $L_\vartheta$, $L_\vartheta(\theta Lu)$, $\theta_l(\theta Lu)$, $L_\vartheta(\vartheta lx)$, $\theta_l(\vartheta lx)$, $L_\vartheta^2$, $L_\vartheta^2(\theta Lu)$, $\theta_l^2(\theta Lu)$ は分解する。（§\,12 B の分解可能形式に双対的に反対である。）

\noindent F) 形式列 $\theta_\sigma(\vartheta\sigma x)$：還元子 $a_\sigma^2$。

形式 $(\vartheta\sigma x)$ および $(\vartheta\sigma x)^2$ は、分解可能形式 $a_\sigma$ との一回の折り畳みによって生じるものとして分解する。二回の折り畳みによって生じる $\theta_\sigma$ も、次の形式列 \[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{modulo }(s,\R,t,i,J):
\] により分解する：\[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

$\theta^3$ または $\theta^2K$ \NFolio{2}{65}は $H$ との折り畳みに入らない。$\theta$ は、反変式と見たときにのみ、冪または積として $L$ との折り畳みに入るが、$\sigma$ および $(\nu\sigma x)$ との折り畳みにはまったく入らない。

$N$ は系 II のいかなる形式との積にも折り畳みに入らず、また系 II の形式の冪または積とも同様に入らない。直前の諸節の帰結を考慮すると、系 I の積として残るのは、積 $f\cdot j$, $\A\cdot j$、$\theta$ の冪、および $\theta\cdot K$ の積だけである。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 14.}\quad\emph{位数 9 の形式（系 III）。}
\end{center}\nopagebreak[4]
\[
\text{折り畳み：}\left\{\begin{array}{l}
\theta\cdot K\text{ と }H,\\
K,j,\A\text{ と }L,\\
j,\A\text{ と }\sigma,\\
f\text{ と }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{既約形式：} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

A) 形式 $H_\vartheta(k\eta x)^3$, $H_\vartheta^2(k\eta x)^2$, $H_\vartheta^2(k\eta x)^3$ は、分解可能形式との逐次的な一回の折り畳みによって生じるものとして分解する。

B) 形式列 $K_lL_k$, $K_l^2(KLu)$, $K_l^2(klx)$：

還元子：$\theta_\eta H_\vartheta$, $a_\eta^2(aHu)$, $\theta_\eta^2(\vartheta\eta x)$。

形式 $K_l$, $K_l(KLu)$, $K_l(klx)$, $(KLu)^2$, $(klx)^2$ は、関数行列式に関するトランスヴェクションとして分解する（§\,3）。

形式 $L_k$, $L_k(KLu)$, $L_k(KLu)^2$, $L_k(klx)$, $L_k(klx)^2$, $L_k^2$, $L_k^2(KLu)$, $L_k^2(klx)$, $L_k^3$, $K_l(KLu)^2$, $K_l(klx)^2$ は、次の分解可能形式との一回の折り畳みによって生じるものとして分解する：\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\] これは §\,3. 2), a), b) による。

C) 形式列 $(jlx)^3$：還元子 $(j\eta x)^3$。

形式 $(jlx)^2$ および $L_j(jlx)$：分解可能形式 $(j\eta x)^2$ との一回の折り畳みによって生じる。

D) 形式列 $\A_l(\A Lu)$：還元子 $\A_\nu^2$。

形式 $(\A Lu)^2$, $(\A Lu)^3$：分解可能形式 $(\A Hu)^2$ との一回の折り畳み。

E) 形式列 $(j\sigma x)^2$：$j$ を形式列のより低い形式で置き換えることにより、還元子は $a_\sigma^2$ である（§\,5）：\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots
\qquad
 a_\sigma^2(a\theta\sigma x)^2=\frac13(j\sigma x)^4.
\] F) 形式列 $\A_\sigma^2$：還元子 $a_\sigma^2$。

形式 $\A_\sigma$：$\A$ を形式列のより低い形式で置き換えることにより、還元子は $a_\sigma^2$ である：\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{帰結：} $\sigma$ および $(\nu\sigma x)$ \NFolio{2}{67}との折り畳みに入るのは形式 $j$ だけである。

$N$ は $L$ との折り畳みに入らない。なぜなら、$\A_l$ に対応する形式 $N_l$ は分解するからである。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 15.}\quad\emph{位数 10 の形式（系 III）。}
\end{center}\nopagebreak[4]
\[
\text{折り畳み：}\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ と }L,\\
\theta\text{ と }H^2.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

A) および B)：残りの形式は、分解可能形式との一回の折り畳みによって分解する。

C) 残りの形式は、§\,13 B) に従い、双対的に反対の考察によって分解する。

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

$\theta^2\cdot K$ は $L$ との折り畳みに入らない。対応して、$H^2L$ は $K$ との折り畳みに入らない。$H^3$ および $H^2L$ は $\theta$ との折り畳みに入らない。これにより §\,7 の折り畳み図式が証明された。

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S\ 16.}\quad\emph{位数 11、12、13、15 の形式（系 III）。}
\end{center}\nopagebreak[4]

\noindent\emph{位数 11。} \[
\text{折り畳み：}\left\{\begin{array}{l}
\theta\cdot K\text{ と }L,\\
K,j\text{ と }H^2,\\
j\text{ と }(\nu\sigma x),\\
f\text{ と }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{位数 12。} \[
\text{折り畳み：}\left\{\begin{array}{l}
\theta^3\text{ と }L,\\
\theta\text{ と }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4.\end{array}
\]

\noindent\emph{位数 13。} \[
K\text{ と }H\cdot L\text{ の折り畳み}.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{位数 15。} \[
K\text{ と }H^3\text{ の折り畳み}.
\]
\noindent\emph{既約形式：} \[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

形式 $H_{j^3}^2$, $H_{j^4}^2$ は、次の関係式から還元子 $L_j^3$ をもつ：\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\] 残りの形式の分解または還元可能性は、以前の各節の考察から従う。

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

§\,7 \NFolio{2}{69}の折り畳み図式および §§\,8--15 の帰結により、系 III の既約形式（117 個）はこれで尽くされた。

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 第 IV 章。\quad 法 $(\varrho,t)$ に関する相対的完全系。}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 17.}\quad\emph{法 $(ss'u)^4$ および $s$ の系の還元。}
\end{center}\nopagebreak[4]

次に高い相対的完全系を形成するには、§\,7 と同様に、次の法 \[
\nu(s)=(ss'u)^4
\] に関する $s$ の系を作り、これを法 $s$ に関する相対的完全系の形式と折り畳む必要がある。高い法として法 $(\varrho,t)$ を導入すると、次が示される：\[
\begin{array}{ll}
\text{A)}&\text{法 }(ss'u)^4\text{ は還元可能となり，}\vphantom{\dfrac11}\\
\text{B)}&s\text{ の系はただ一つの形式 }s\text{ から成る。}
\end{array}
\]

A) 法 $(ss'u)^4$ の還元は、§\,11 の式 (16.) で得られた還元子 $s_\nu^2$ から直ちに従う。すなわち \[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\] から、$x$ を $\nu_1$ に極化して次を得る：\srcnumdisplay{(21.)\srcfnmark{*)}}{\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
} これにより法 $(ss'u)^4$ の還元が得られる。

\srcfntext{*)}{式 (21.) から、式 (10.)c を用いて、序論の注で述べた位数 9 の三つの不変式の間の関係が従う：\srcnumdisplay{(22.)}{\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) \[
Z=(ss'u)^2=\theta(s)
\] の還元、従って $s$ の系の還元は、§\,7 の式 (8.)b により、関係式 \[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\] \NFolio{2}{70}を考慮して、形式 $Z$ をより低い形式 $g_\nu^2$ で置き換えることによって得られる。形式 $g_\nu^2$ は、§\,11 の式 (13.) によって、還元子 $s_\nu^2$ を因子にもつ。式 (8.) および (16.) から \[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\] また式 (13.), (14.), (15.), (16.) から \[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\] 従って \srcnumdisplay{(23.)}{Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
}

したがって、法 $((ss'u)^4,\varrho,t)$ に関する相対的完全系は、法 $(\varrho,t)$ に関する相対的完全系に移る。そしてここから、二つの二次形式の既知の系に関するトランスヴェクションによって、絶対的完全系が生じる。法 $(\varrho,t)$ に関する相対的完全系を形成するには、式 (23.) によって $s$ の系が形式 $s$ に還元されるので、法 $(s,\varrho,t)$ に関する相対的完全系を $s$ および $s$ の冪に関してトランスヴェクトしなければならない。$s$ の冪は系 I との折り畳みにのみ入ることが分かる。

\NFolio{2}{71}同じ位数かつ同じ次数の形式のうち、「より高い形式」とは、法 $(s,\varrho,t)$ に関する相対的完全系のより高い形式から $s$ との折り畳みによって生じたものをいう。ただし、$s$ との折り畳みは元の形式の極化にすぎないものと見る。これにより、個々の形式の配列は一意に定まる（§\,1、形式列 2 参照）。例えば
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{ は }s_\eta((\theta Hu)^2,s,u)\text{ より高い}\srcfnmark{*)},
\]\srcfntext{*)}{記法を短くするため、完全なトランスヴェクション $[(\theta Hu)^2]_{\widehat{su}}s$ の代わりに、そのトランスヴェクションの項を系の形式として採用する。公式を立てる際には、すべてのトランスヴェクションをその初期項で置き換える。たとえば $(\theta_\eta(\theta Hu),s,u)^2$ を $\theta_\eta(\theta Hu)(\theta su)^2$ で置き換える。}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ は }(\theta_\eta(\theta Hu),s,u)^2\text{ より高い}.
\]

得られる系を四つの部分系に分ける：\[ \begin{array}{ll} \text{系 }s_I:&s\text{ および }s\text{ の冪と系 I との折り畳みによって生じる。}\\ \text{系 }s_{II}:&s\text{ と系 II との折り畳みによって生じる。}\\ \text{系 }s_{III}:&s\text{ と系 III の個々の形式（積を除く）との折り畳み，}\\ &\text{および系 I と系 II から一つずつ取った形式の積との折り畳みによって生じる。}\\ \text{系 }s_{IV}:&s\text{ と，系 I と III，II と III，III と III から}\\ &\text{一つずつ取った形式の積との折り畳みによって生じる。} \end{array} \] 注意：以後、すべての公式は法 $(\varrho,t)$ で理解する。式 (27.) 以降は、これを毎回明記せずに、法 $(\varrho,t,i,J,\text{ より高い形式})$ で理解する。

還元のため、以前に得た公式をまとめる：\srcnumdisplay{(24.)}{\begin{aligned}
s_\nu^2&=\frac43i\,a_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,\\
s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\
g&=2s_\vartheta^2-\frac43i\Delta,\\
s_\vartheta^2(\theta su)&=0,\\
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,\quad g_\nu^4=0.
\end{aligned}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：} \[
 s_\nu^2,\quad s_\vartheta^2(\theta su),\quad s_\vartheta^2s_\nu,\quad s_\vartheta^2\theta_\nu
\] は還元子である。

\begingroup
\abovedisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S\ 18.}\quad\emph{系 $s_I$.}
\end{center}\nopagebreak[4]

\[
\text{折り畳み：}\left\{\begin{array}{l}
s\text{ と } f;\ \theta;\ K,j,\Delta;\ f\cdot j,N;\ \Delta\cdot j,\\
s^2\text{ と }\theta,K.
\end{array}\right.
\]

\noindent\emph{既約形式。}

\noindent 位数 5：\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent 位数 6：\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent 位数 7：\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\qquad}l}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4&\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3&
\text{B)}\ s_j,\\
\cdot&s_k^2&\cdot&\cdot,&
\text{C)}\ (\Delta su),\ (\Delta su)^2.
\end{array}
\]

\noindent 位数 8：\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent 位数 10：\[
\text{A)}\ s_j(\Delta su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent 位数 11：\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

形式列 \[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\Delta su)^3,\quad (Nsu)^3
\] は、還元子 $s_\vartheta^2(\theta su)$ \NFolio{2}{73}を因子にもつ。$s_j^2$ と $(\Delta su)^3$ は、$j$ と $\Delta$ を形式列のより低い形式へ戻すことによって得られる：\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\Delta su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\Delta su)^4+\frac13s_j^2.
\end{aligned}
\] 形式 $s_\vartheta^2s_{\vartheta'}$ と $s_\vartheta^2s_{\vartheta'}^2$：還元子 $s_\vartheta^2(\theta su)$ と $\theta_{\vartheta'}$：\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\] 形式列 $s_j(\Delta su)^2$：還元子 $\Delta_j$ と $(\Delta su)^3$。

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

$s$ は $f,j,\Delta,N$ との折り畳みにおいて冪としては入らない。$f,j,\Delta,N$ は、反傾形式との積においてだけ折り畳みに入る。ただし、$f$ との積ではそれらの形式はなお $x$ に関して二次でありうるし、$\Delta$ との積ではなお $x$ に関して一次でありうる。従って、次の形式の積を考えればよい：\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{および}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\] ここで $(\mu,\lambda)$ は、$x$ に関して次数 $\mu$、$u$ \NFolio{2}{74}に関して次数 $\lambda$ の形式を表す。

$\theta$ も $K$ も、$s$ または $s^2$ との折り畳みにおいて、任意の形式との冪または積には入らない。実際、関数行列式 $K$ を含む積 $K\cdot\varphi_x$（$\varphi\ne f$ または $\theta$）については、分解可能形式間の関係式 \[
K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi a u).
\] が成り立つ。従って、上に掲げた系 $s_I$ の折り畳みの図式が証明された。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 19.}\quad\emph{系 $s_{II}$.}
\end{center}\nopagebreak[4]

$s$ と $\nu;\ H;\ L;\ H^2$ との折り畳み。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{位数 6} & \text{位数 8} & \text{位数 10} & \text{位数 12}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

形式列 $s_\eta(Hsu)$ と $s_l(Lsu)$：還元子 $s_\nu^2$。

形式列 $s_\sigma$：$H_\nu s_\nu^2=\dfrac23s_\sigma$ から得られる還元子 $s_\nu^2$。

$(H^2su)^4$ は式 (7.)a により分解する（§\,11 A 参照）。従って $(H\cdot L,s,u)^4$ も分解する。

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

$s^2$ は系 II との折り畳みに入らない。

$\nu$ は反傾形式との積においてだけ、$H$ は、共変式として見たとき、形式 $(1,\lambda)$、$(2,\lambda)$、$(3,\lambda)$（$\lambda$ は任意）との積において、折り畳みに入る。

$\sigma$ と $(\nu\sigma x)$ \NFolio{2}{75}は折り畳みにまったく入らず、$L$ は関数行列式としては積において折り畳みに入らない（系 III の共変式に関する完全なトランスヴェクションは還元可能になる）。

系 I と II の積として残るのは次である：\[
f\cdot \nu,\qquad \Delta\cdot \nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 20.}\quad\emph{位数 7 の形式（系 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ と $f\cdot \nu$、$a_\nu$、$a_\nu^2$ との折り畳み。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,\quad
s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,\qquad a_\nu s_\nu(asu),\qquad a_\nu^2(asu),\qquad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

還元子 $s_\nu^2$ と $s_\eta(Hsu)$ との直接の折り畳みから生じる自明な還元は述べない。また、関数行列式を含むトランスヴェクションの分解も述べない。

形式 $a_\nu s_\nu(asu)^2$ と $a_\nu^2s_\nu(asu)^2$ については式 (19.)、§\,12 を見よ。さらに \[
a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\] 形式列 $a_\nu^2s_\nu$：$a_\nu^2$ をより低い形式へ戻すこと、すなわち式 \[
s_\vartheta^2(a\theta s)(a\theta u),\qquad
s_\vartheta^2(a\theta s)(a\theta u)^2
\] の二重還元によって得られる還元子 $s_\vartheta^2(\theta su)$。設定は次の通りである：\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\] ここで $(a_\nu^2b_\nu(abu)=0)$ である。

得られる公式は \srcnumdisplay{(25.)}{\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

1) $a_\nu s_\nu(asu)^2$ と $a_\nu^2s_\nu$ は還元子である。

2) §\,19 で既に還元可能と認められた形式 $(\Delta su)^3$、$(\Delta su)^4$ の値が得られる。同様に、対応する形式列 $(agu)^2$ \NFolio{2}{76}についても、$\nu$ との折り畳みに際して還元子 $g_\nu$ により二重還元が生じる：\srcnumdisplay{(26.)}{\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\Delta su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
}

式 (24.) と (26.) から、法 $(i,J)$ で（71 頁参照）、\srcnumdisplay{(27.)}{\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\Delta su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 21.}\quad\emph{位数 8 の形式（系 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ と位数 4 の形式（系 III）との折り畳み（§\,9）。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2,s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

$((\vartheta \nu x),s,u)s_\nu$ \NFolio{2}{77}は、§\,3 により関数行列式に関するトランスヴェクションとして分解する。

形式列 $((\vartheta \nu x),s,u)^2s_\nu$：還元子 $s_\nu^2$ と $s_\vartheta^2\theta_\nu$：\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\] \[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{（積定理。）}
\] 形式列 $\theta_\nu s_\nu(\theta su)$：次の式の二重還元による還元子 $a_\nu s_\nu(asu)^2$：\[
a_\nu s_\nu(asu)^2(abu)\quad\text{および}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\] $\theta_\nu s_\nu(\theta su)^3$ は $(agu)^3(abu)(bgu)^3$ の二重還元による。

形式列 $\theta_\nu(\vartheta \nu x)s_\nu$：$\theta_\nu(\vartheta \nu x)s_\nu=a_\nu^2(abu)s_\nu$ からの還元子 $a_\nu^2s_\nu$。

形式列 $(\theta_\nu(\vartheta \nu x)^2,s,u)$：形式列 $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$ の形式のうち、同時に形式列 $((\vartheta \nu x)su)^2s_\nu$ と $\theta_\nu(\vartheta \nu x)s_\nu$ に属するものの二重還元。

形式 $(\theta_\nu(\vartheta \nu x),s,u)$ は、関数行列式 $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$ に関する一回のトランスヴェクションとして分解する。

形式 $((\vartheta \nu x)^2,s,u)^4$：式 $(a\A u)^2(\A su)^4$ の二重還元、あるいはまた、$(j\eta x)^4$ の還元（§\,12 C)）と同様に、式 (27.) からの $(\theta gu)^4$ の二重還元。

二重還元により次の公式が得られる：\srcnumdisplay{(28.)}{\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2,\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
} （$(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$ に対応する）。

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

1) $\theta_\nu(\vartheta \nu x)s_\nu$、$(\widehat{\vartheta \nu}su)(\theta su)s_\nu$、$\theta_\nu(\widehat{\vartheta \nu}su)^2$、$(\widehat{\vartheta \nu}su)^2(\theta su)^2$ は還元子である。

2) 位数 4 の形式 $(5,\lambda)$、$(6,\lambda)$ \NFolio{2}{78}などは $s^2$ との折り畳みに入らない。

3) 形式列 $(\theta gu)^2$ について、式 (27.) と本節の還元を合わせると次の公式が得られる：\srcnumdisplay{(29.)}{\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4=0.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 22.}\quad\emph{位数 9 の形式（系 $s_{III}$）。}
\end{center}\nopagebreak[4]

$s$ と位数 5 の形式（系 III）および積 $\A\cdot \nu$ との折り畳み（§\,10）。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\] \[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3,s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\] \[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\] \[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2,s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

\NFolio{2}{79}A) 還元は、§\,21 の還元から一回の折り畳みによって直接従う。形式列 $K_\nu s_\nu(Ksu)^2$ は還元子 $a_\nu s_\nu(asu)^2$ と $\theta_\nu s_\nu(\theta su)^2$ を因子にもつ。これから、より高い形式 $K_\nu^2(Ksu)^2$、$K_\nu^2(Ksu)^3$ は次の設定に従って分解する：\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) 形式列 $(j\nu x)^2s_\nu$：\[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\] から得られる還元子 $a_\nu^2s_\nu$。$((j\nu x)^3,s,u)^2$：\[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\] から得られる還元子 $a_\nu^2s_\nu$。

C) 形式 $\A_\nu(\A su)^2$ と $s_\nu(\A su)^2$：式 (27.)a から得られる還元子 $g_\nu$。

形式 $\A_\nu s_\nu$：1) $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$ から得られる還元子 $a_\nu^2s_\nu$；

2) 式 (27.)a により、式 $(\A s\widehat{\nu x})^2$ の二重還元を通じて分解する。

これから、より高い形式 $a_\eta s_\eta$ が分解する。

D) 形式列 $(aHu)^2s_\eta(asu)$：形式列 $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$ の二重還元による還元子 $a_\nu s_\nu(asu)^2$；$(aHu)^2s_\eta(asu)^2$ は $a_\nu s_\nu(asu)^2$ と $a_\nu s_\nu(asu)^3$ から還元される。従って $(a_\eta,s,u)^4$ が還元される。

形式列 $a_\eta(aHu)s_\eta$：還元子 $a_\nu^2s_\nu$。$a_\eta^2s_\eta$ は式 $(\A s\widehat{\nu x})^3$ の二重還元による。なぜなら、$a_\eta^2s_\eta$ は、形式 $a_\eta(aHu)s_\eta$ の還元可能な項 $a_\nu^2s_\nu(\nu\nu_1x)$ からの折り畳みによっては生じないからである。

形式列 $(a_\eta^2su)^2$：\[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\] からの還元子 $a_\nu^2s_\nu$。形式 $(a_\eta(aHu),s,u)$ は関数行列式に関するトランスヴェクションとして分解する。

得られる還元公式は \srcnumdisplay{(30.)}{\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots
\quad 0=a_\eta^2s_\eta.
\end{aligned}
}

\noindent\NFolio{2}{80}\emph{帰結：}

1) $(j\nu x)^2s_\nu$、$\A_\nu s_\nu$、$\A_\nu(\A su)^2$、従って $N_\nu(Nsu)^2$、$(aHu)^2(asu)s_\eta$、$a_\eta(aHu)s_\eta$、$a_\eta^2(Hsu)^2$ は還元子である。$a_\eta s_\eta$ は分解可能形式であり、すべての一回および二重の折り畳みで分解可能形式へ移る。

2) 位数 5 の形式 $(5,\lambda)$、$(6,\lambda)$ などは $s^2$ との折り畳みに入らない。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 23.}\quad\emph{位数 10 の形式（系 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ と位数 6 の形式（系 III）との折り畳み（§\,11）。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

A) 形式 $((\vartheta^2\nu x)^3,s,u)^2$、$((\vartheta^2\nu x)^3,s,u)^3$ は分解する：\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\] 残りの形式は、還元子を因子にもつか、あるいは分解可能形式との一回の折り畳みである。

B) 還元子 $a_\nu^2s_\nu$ と $(\widehat{j\nu}su)s_\nu$。

C) 1. 形式列 $(\theta Hu)^2s_\eta$：a) 還元子 $(aHu)^2(asu)s_\eta$；b) 形式列 $(\theta gu)^3g_\nu$ と $g_\nu(agu)^3(bgu)^2(abu)$ の二重還元。

これから、より高い形式 $(\theta_\eta su)^3$、$(H_\vartheta(\theta Hu),s,u)^3$、$(a_\nu\cdot b_{\nu_1}^2,s,u)^4$［最後の形式は $(H_\vartheta su)^4$ の代わりである］の還元が得られる。

2. $((\vartheta\eta x),s,u)^4$：還元子 $(a_\eta su)^4$。

3. $((\vartheta\eta x)^2,s,u)^3$：$(\widehat{\vartheta\eta}su)^2(Hsu)$ からの還元子 $s_\vartheta^2s_\nu$。形式 $(\vartheta\eta x)s_\eta$、$(\vartheta\eta x)^2s_\eta$、$((\vartheta\eta x)^2,s,u)^2$、$\theta_\eta s_\eta$ \NFolio{2}{81}は、分解可能形式 $a_\eta s_\eta$ との折り畳みによって分解する。

4. 形式列 $H_\vartheta(\theta Hu)s_\eta$、$\theta_\eta(\theta Hu)s_\eta$、$H_\vartheta(\vartheta\eta x)s_\eta$、$\theta_\eta(\vartheta\eta x)s_\eta$：還元子 $a_\eta(aHu)s_\eta$ と $a_\eta^2s_\eta$。

形式列 $(\theta_\eta(\vartheta\eta x),s,u)^2$：還元子 $a_\eta^2(Hsu)^2$［ただし、折り畳みによって項 $a_\eta^2(bsu)(Hsu)$ から生じる $(\theta_\eta^2(\theta Hu),s,u)^2$ は除く］。

5. $(H_\vartheta(\vartheta\eta x),s,u)$、$(H_\vartheta(\vartheta\eta x),s,u)^2$：$a_\eta(aHu)s_\eta(abu)$ と $g_\vartheta(\theta gu)g_\nu$ の二重還元。

形式列 $(H_\vartheta(\vartheta\eta x),s,u)^3$：還元子 $((\vartheta \nu x)^2,s,u)^2s_\nu$。

6. $(H_\vartheta(\theta Hu),s,u)$ は、§\,3. 2), c) に従って、分解可能形式 $(\theta_\nu(\vartheta \nu x),s,u)$ との一回の折り畳みによって分解する。すなわち、より低い分解可能形式 $(H_\vartheta su)^2$ の二重還元による：\srcfn{*)}{記号 $\equiv$ は、より低次数の形式の積を省略したことを意味する。} \[
\begin{aligned}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{aligned}
\] 1. \NFolio{2}{82}と 5. に従う二重還元により、次の公式が得られる：\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle
\begin{aligned}
0={}&\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)\\
&-\frac54\theta_\eta(\theta Hu)^2(\theta su)-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2,
\end{aligned}\\[0.55em]
(31.)&\displaystyle 0=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad
0\equiv H_\vartheta(\widehat{\vartheta\eta}su)(Hsu)-4\theta_\eta^2(Hsu).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{帰結：}

1) $(\theta Hu)^2s_\eta$、$H_\vartheta(\theta Hu)s_\eta$、$\theta_\eta(\theta Hu)s_\eta$、$H_\vartheta(\vartheta\eta x)s_\eta$、$\theta_\eta(\vartheta\eta x)s_\eta$、$(H_\vartheta(\vartheta\eta x),s,u)$、$(\theta_\eta(\vartheta\eta x),s,u)^2$ は還元子である。

2) $s^2$ は、位数 6 の形式 $(5,\lambda)$ などとの折り畳みに入らない。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 24.}\quad\emph{位数 11 の形式（系 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ と位数 7 の形式（系 III）との折り畳み（§\,12）。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\] \[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\] \[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

\NFolio{2}{83}A) 記号 $\theta\cdot H$ における対応する形式との一回の折り畳みによる還元または分解。

$(K_\eta(KHu)^2,s,u)$ と $(K_\eta(KHu)^2,s,u)^2$：$K_\nu^2(Ksu)$、$K_\nu^2(Ksu)^2$ との折り畳みによって、§\,3. 2), a) に従って分解する。

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$：分解可能形式 $K_\nu^2(Ksu)^3$ から、§\,3. 2), b) に従って分解する。

B) 形式列 $(j\eta x)s_\eta$：還元子 $(j\nu x)^2s_\nu$。

形式 $H_j(\widehat{j\eta}su)(Hsu)$：還元子 $(j\nu x)(\widehat{j\nu}su)^2$。

形式 $H_j(j\eta x)(Hsu)$：分解可能形式 $((j\eta x)^2,s,u)^2$ を還元子 $(j\nu x)^2s_\nu$（式 (18.)a）で還元することにより分解する：\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\] C) 還元子 $\D_\nu s_\nu$ と $\D_\nu(\D su)^2$。

D) 記号 $f\cdot H$ における対応する形式との一回の折り畳みによる還元および分解。

E) (30.)c から、分解可能な形式列 $(a_\sigma su)^2$ の還元が得られる：\[
\begin{aligned}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{aligned}
\]
\noindent\emph{帰結：} $s^2$ は位数 7 の形式との折り畳みに入らない。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 25.}\quad\emph{位数 12、13、14、15 の形式（系 $s_{III}$）。}\end{center}\nopagebreak[4]
$s$ と位数 8、9、10、11 の形式（系 III）との折り畳み（§§\,13--16）。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：}

\noindent 位数 12。\[
\begin{adjustbox}{max width=0.98\linewidth}
$\displaystyle
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{A)}&
\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
&
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\\[1.0em]
\text{C)}&
\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
&
\end{array}$
\end{adjustbox}
\]
\noindent\emph{還元：} \NFolio{2}{84}還元子または分解可能形式との直接の折り畳みから生じる還元は、もはや述べない。

B) $((aHu)H_j,s,u)$ と $(a_\eta(aHu)H_j,s,u)$ は、関数行列式に関するトランスヴェクションとして分解する。

$(a_\eta(aHu)H_j,s,u)^2$ の分解：分解可能形式 $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$（§\,13. C）の二重還元：\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) 公式 (31.) から、分解可能形式 \[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{および}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\] の還元、すなわち積 $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ と $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$ の還元が従う：\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle 0\equiv\theta_\nu^2(\theta su)^2(Hsu),\qquad
0\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\[0.55em]
&\displaystyle 0\equiv a_\nu^2(asu)^2(bHu)^2(bsu)+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\[0.55em]
(32.)&\displaystyle 0\equiv\theta_\nu^3(\theta su)(Hsu)^2
\quad0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\hbox{ から}\\[-0.05em]
&\displaystyle\hfill(\hbox{還元子 }a_\eta^2(Hsu)^2).
\end{array}
\]

\noindent\emph{既約形式。}

\noindent 位数 13。\[
\begin{array}{rl}
\text{A)}&((KLu)^3,s,u)^2;\ ((KLu)^3,s,u)^3,\\[0.25em]
\text{B)}&(L_jsu)^2,\\[0.25em]
\text{C)}&((aH^2u)^3,s,u)^2.
\end{array}
\]
\noindent 位数 14。\[
\begin{array}{rl}
\text{A)}&((aLu)^2L_j,s,u)^2,\\[0.25em]
\text{B)}&((\theta H^2u)^3,s,u)^2.
\end{array}
\]
\noindent 位数 15。\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{還元：} $(K_l(KLu)^3,s,u)^2$、$(H_\vartheta(\theta H^2u)^3,s,u)$、$((K,H\cdot L,u)^5,s,u)$ は、§\,3. 2), c) に従って分解する。すなわち、分解可能形式 $(K_l(KLu)^2,s,u)^3$、$(H_\vartheta(\theta H'u)^2,s,u)^2$、$((K,H\cdot L,u)^4,s,u)^2$ を同時に考慮する。

\noindent\emph{帰結：} $s^2$ は系 III の個々の形式との折り畳みに入らない。

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 26.}\quad\emph{系 $s_{IV}$。}\end{center}\nopagebreak[4]
\noindent 1) \emph{$s$ と系 I$\cdot$III との折り畳み。}

\noindent\emph{還元：} 最後の諸節の還元（$(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}など）により、形式 $(0,\lambda)$、$(1,\lambda)$、$(2,\lambda)$ は I と III の折り畳みを同時には許さない。従って §\,18 により、形式 $f,\D,N$ は系 $s_{IV}$ を形成するための折り畳みの積には入らない。

形式 $j$ は折り畳みに入らない。なぜなら、同じ還元によって、$j$ に反傾な折り畳み \[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{など}
\] は、$j$ に共変な折り畳み \[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{など}
\] に対応するからである。

\noindent 2) \emph{$s$ と系 II$\cdot$III との折り畳み}、すなわち $s$ と $H\cdot(1,\lambda)$、$H\cdot(2,\lambda)$、$H\cdot(3,\lambda)$ との折り畳み。

\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\[0.25em]
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4.\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4.\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\[0.25em]
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\[0.25em]
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{還元：} $\nu$ \NFolio{2}{86}は $j$ と同様に折り畳みに入らない。

B) および D)。$(a_\nu^2\cdot H,s,u)^4$ と $(\theta_\nu^2\cdot H,s,u)^4$ は、$(gHu)^2=-\frac13s\cdot\sigma$ を考慮して、式 (27.)c) と (29.)c) により分解する：\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\] 従って $(a_\eta(aHu)\cdot H,s,u)^4$、$(\theta_\eta(\theta Hu)\cdot H,s,u)^4$ が分解する。

$(\theta_\nu^2\cdot H,s,u)^3$、$(\theta_\nu^3\cdot H,s,u)^3$、従って $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$ は、§\,25、位数 12 の形式 C) に従って分解する。

\noindent 3) \emph{$s$ と系 III$\cdot$III との折り畳み}、すなわち $s$ と系 III \NFolio{2}{87}の形式 \[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad
(1,\lambda)\cdot(1,\lambda).
\] との折り畳み。
\par\Needspace{3.4\baselineskip}\noindent\emph{既約形式：} \[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.45em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,\\[0.25em]
&((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{還元：}

積 II$\cdot$III は、記号 $\nu$ と $f$ における位数が同じならば、積 III$\cdot$III より高いものと見なす。

還元は、一部は積の間の関係（シジジー）から生じ、一部は、積を対応する分解可能形式で置き換え、これらの形式と $s$ との折り畳みを還元することから生じる。（反変式を含む積は、積へ移るので常に省略される。）

A) $f$ が二次、記号 $\nu$ は任意の位数。§\,11、式 (12.) および同様の計算により、\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*} これから次が従う：\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(3)\text{ から}),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(2)\text{ から}),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(1)\text{ から}),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(1)\text{ から}),\\
\end{align*} \[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{（7) から），}
\] \begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(5)\text{ と }6)\text{ から}),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{公式 (30.) b) から}).
\end{align*} \[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\] の還元（公式 (\NFolio{2}{88}31.) と (32.)）は、公式 1) から 11) と合わせて、記号 $f$ に関して二次、$\nu$ に関して任意の積との $s$ のすべての折り畳みを還元する。

B) 記号 $f,\theta,j$ のうち二つずつの積、$\nu$ は任意の位数。式 (17.)、(18.)、(20.) および直接計算により、次の関係式が成り立つ：\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{（A 1) と同様の直接計算）。}
\] これから次が従う：\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{（1) と A 6) から），}
\] \begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{（3), 4) と A 8) から），}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{公式 (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\theta_\nu^2(\theta\theta'\widehat{\nu_1x})\text{ から，}6)\text{ と同様に導かれる}].
\end{align*} これから次が従う：\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(6)\text{ から}),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(8)\text{ から}),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(7)\text{ と }8)\text{ から}),
\end{align*} \[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{（公式 (18.)），}
\] \begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{公式 (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S\ 13. C)).
\end{align*} \NFolio{2}{89}公式は、積が極化可能になるところまで進められている。すなわち、折り畳みによって\emph{ただ一つ}の新しい積だけが生じるところまでである。それは、
\begin{center}
\begin{tabular}{rl}
a)&積の自己への折り畳みが還元可能になり、\\
b)&折り畳みによって生じるその他の積が還元可能になるか、
\end{tabular}
\end{center}
または反変式に至るからである（§\,3. 2), a), b) 参照）。

公式 1) から 5) は、$a_\nu\cdot\theta_\nu$ から折り畳みによって生じる積と $s$ とのすべての折り畳みの還元を与え、

公式 6) から 10) は、$a_\nu\cdot\theta_\nu^2$ から折り畳みによって生じる積の還元を与える。

§\,24 A) により、公式 6) から 10) を考慮すると、$a_\nu^2\cdot\theta_\nu$ から生じる積との $s$ の折り畳みは分解する。

すなわち \begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*} 還元子 \[
 ((j\eta x)^2,s,u)^3
 \ [(\vartheta\eta\widehat{su})^2(Hsu)\hbox{ から}.\ \S\ 23.\ C\ 3)],
\] \[
(H_j(j\eta x),s,u)^2\ [\S\ 24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S\ 24,\ C],
\] \[
(a_\sigma su)^2\ [\S\ 24,\ E]
\] は、公式 11) から 14) と合わせて、$a_\nu\cdot\theta_{\nu_1}^3$、$a_\nu^2\cdot\theta_{\nu_1}^2$、$a_\nu^2\cdot\theta_{\nu_1}^3$ から生じるすべての積の還元を与える。

以上の計算は次の\emph{結論}にまとめられる：

相対的完全系 $\modu{(\R,t)}$ は、以下の 331 個の形式および部分系から成り、それらを続いて表としても整理して掲げる：\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{個の形式}\\
\text{系 I}&6\ \text{個の形式}\\
\text{系 II}&5\ \text{個の形式}\\
\text{系 III}&117\ \text{個の形式}
\end{array}
\right\}
\quad
\begin{gathered}
\text{法 }(s,\varrho,t)\text{ に関する相対的完全系}\\
[\text{\Go{\Here-table-1}{表 I を参照}}].
\end{gathered}
\] \[
\left.
\begin{array}{lr}
s&1\ \text{個の形式}\\
\text{系 }s_I&35\ \text{個の形式}\\
\text{系 }s_{II}&9\ \text{個の形式}\\
\text{系 }s_{III}&125\ \text{個の形式}\\
\text{系 }s_{IV}&32\ \text{個の形式}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{表 II を参照}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries 表 I（90 頁参照）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上段の横列の数字は $x$ に関する次数を、最初の縦列の数字は $u$ に関する次数を表す。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries 表 I（90 頁参照）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上段の横列の数字は $x$ に関する次数を、最初の縦列の数字は $u$ に関する次数を表す。）\end{center}
\endgroup
\end{landscape}

\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 表 II（90 頁参照）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上段の横列の数字は $x$ に関する次数を、最初の縦列の数字は $u$ に関する次数を表す。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 表 II（90 頁参照）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上段の横列の数字は $x$ に関する次数を、最初の縦列の数字は $u$ に関する次数を表す。）\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries 表 II（90 頁参照）。\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize （最上段の横列の数字は $x$ に関する次数を、最初の縦列の数字は $u$ に関する次数を表す。）\end{center}
\endgroup
\end{landscape}

\PaperStart{3}{1910}{n 変数の形式の不変式論について}\NFolio{3}{101}

\setcounter{footnote}{0}

\begin{center}
{\Large\bfseries 3. $n$ 変数の形式の不変式論について\srcfn{1)}{1909 年、ザルツブルク自然科学者集会で行われた講演。}}\par
\vspace{1.2em}
エミー・ネーター（エルランゲン）\par
\medskip
Jahresbericht d. DMV 19 (1910), 101--104 頁
\end{center}

\vspace{1em}
$n$ 変数形式の射影的不変式論では、主問題、すなわち形式系の有限性は解決されている。しかし、さらに別の一連の問題、すなわち形式間の関連を調べる方法に関わる問題は扱われていない。私はそのような問題について得た結果を手短に述べたいが、明瞭さのため、まずそれらの問題設定を、それが知られている三元の領域で概説しておく。

\protect\Example{97}\leavevmode\NFolio{3}{102}まず念頭にあるのは、記号的方法の二つの基本定理である。第一は、すべての不変な形成が記号的に表示できるという定理であり、第二は、不変式の間に存在するすべての関係が、少数の記号的恒等式を逐次適用することによって得られるという定理である。したがって、記号的方法は、不変式の領域を離れることなくすべての関係を与える。\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. §\,6. (Leipzig, Teubner, 1889.)} その上に、形式を生成する過程、すなわち記号的な折り畳み過程と非記号的な微分過程、級数展開の理論などが置かれる。これに関連して、私の学位論文で証明した定理\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. §\,1. (Crelle's Journal 第 134 巻, 1908.)} も挙げておきたい。すなわち、すべての折り畳みは、二つの可能な「共変的」折り畳みを逐次適用することによって生成できる、という定理である。ここで、記号的積 $s_x t_x u_\sigma u_\tau$ に対して私がいう二つの折り畳みとは、$(stu)$ と $(\sigma\tau x)$ のことである。この定理の上に、二元領域の場合と同様に、還元子の理論および形式系の還元の理論を築くことができることは、私が学位論文で示したとおりである。

さて $n$ 元領域に移ると、すでに記号的方法の第一定理は、制限された範囲でしか成り立たない。よく知られているように、四元形式では、点座標および平面座標 $x$ と $u$ のほかに、二つの点座標列から作られる小行列式である直線座標 $p_{ik}$ が現れる。これと同様に、$n$ 元領域では変数列 $p_\varrho$ があり、その個々の要素は $\varrho$ 個の列 $x$ から作られる小行列式である。また記号列 $S^\varrho$ があり、その要素は、$u$ と共変的な $\varrho$ 個の列 $s$ から作られる小行列式のように振る舞う。行列式による記号的表示は、知られているように、記号列 $S^\varrho$ を列 $s$ に分解し、それらを別々の行列式に分配した場合にしか成り立たない。このとき実際の意味をもつのは、$S^\varrho$ に依存する行列式の集合体だけである。しかし、どのような行列式の集合体がこれを実現するのかは見通せず、そのため三元領域で述べた他のすべての定理が失われてしまう。

そこで私は、\emph{列 $S^\varrho$ において明示的な記号的表示}を得るための簡単な原理を示し、それによって残りの定理も回復したい。これは、対応行列に関するよく知られた定理の応用である。「各変数列 $p_\varrho$ には、一対一に別の列 $q_{n-\varrho}$ が対応する。その個々の要素は $n-\varrho$ 個の列 $u$ から作られる小行列式であり、これらの列は方程式 $(u\mid x)=0$ によって $\varrho$ \NFolio{3}{103}個の列 $x$ と結ばれている。」これに対応して、各記号列 $S^\varrho$ には別の $S_{n-\varrho}$ が対応し、それは $x$ と共変的な $n-\varrho$ 個の列から構成されているかのように振る舞う。この定理には、応用に適した第二の定式化もある。「各行列積 $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$\srcfn{1)}{すなわち、$\varrho$ 個の列 $v$ の行列と $\varrho$ 個の列 $y$ の行列から作られる、対応する行列式の積の和である。} \protect\Example{59}には、第二の行列の列が第一の行列の列に反傾的であるとき、一つの行列式が対応する。また逆に、各行列式は、あらかじめ与えられた列数 $\varrho$ をもつ行列積に変換できる。」したがって、行列式と行列積とは完全に同等のものとして現れ、記号的方法の第一定理は次の形をとる。「すべての不変な形成は、行列積によって記号的に表示できる。」二つの記号列 $S^\sigma$, $T^\tau$ からは、変数列を用いて、これらの記号列を\emph{明示的に}含む行列積、したがって形式 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ の不変な形成を表す行列積を、非常に容易に作ることができる。すなわち次のものである。\srcnumdisplay[3.2em]{(1)}{\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
  \qquad (\lambda=1,2\ldots\tau\ \text{または}\ n-\sigma).
}

\noindent より重要なのはその逆である。すなわち、\emph{すべての不変な形成が行列積によって明示的に表示できる}ということであり、したがって上の過程は二元および三元の折り畳み過程の拡張を意味する。この逆を証明するには、記号的方法の第二定理を $n$ 元領域へ移す必要がある。すなわち、すべての列 $S^\varrho$, $p_\varrho$ を分解不能なものと見なす場合の、独立で分解不能な恒等式の全体を立てなければならない。これらの恒等式は、列 $x$ と $u$ だけを含む既知の恒等式\srcfn{2)}{E. Pascal, Memorie d. R. Acc. d. Lincei. (4) 5 (1888), 375 頁.} から、行列式の積定理を行列に対する積定理の系で置き換え、さらにこれらの積定理そのものによって、いくつかの行列積を一つにまとめることによって得られる。このようにして二つの双対的な公式に到達するが、そのうち一つだけを記す。\srcnumdisplay[3.2em]{(2)}{\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
}

これらの公式に含まれる唯一の特殊化、すなわち列 $x$ が入るということは避けられない。完全に一般の記号列および変数列の場合には、「分解恒等式」に到達する。これは、列 $p_\varrho$ が個々の列 $x$ に分解される恒等式である。分解恒等式の最も簡単な特殊例は、Clebsch がその「Fundamentalaufgabe \NFolio{3}{104}der Invariantentheorie」において、級数展開における基本共変式を導くためにすでに用いていた。非明示的な行列式表示から行列積への移行を媒介するこれらの恒等式によって、行列表現により望ましい明示的な記号的表示が実際に得られることを示すことができる。

しかし折り畳み過程については、三元領域の場合とまったく同様の定理が成り立ち、それに基づいて還元定理も同様に築くことができる。(1) において数 $\lambda$ を折り畳みの欠損数と呼び、$\sigma=\tau$ である折り畳みを共変的と呼ぶならば、\emph{すべての折り畳みは欠損数 1 の共変的折り畳みを逐次適用することによって生成できる}。この定理の証明は、本質的に、最も一般の形式を「正規形」、すなわちすべての不変な微分演算の適用のもとで恒等的に消える形式で置き換えることができる、という事実に依拠する。四元領域ではこの後者の事実を Mertens\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. 第 98 巻, 1889.} が証明した。最も一般の微分演算、すなわちよく知られているように記号列を微分記号で置き換えることによって折り畳み過程から生じる微分演算を我々が知っていることにより、分解恒等式を用いて Mertens の証明をほとんど字句どおりに $n$ 元領域へ移すことができる。

\PaperStart{4}{1911}{n 変数の形式の不変式論について}\NFolio{4}{118}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries $n$ 変数の形式の\\
不変式論について\footnote{ザルツブルク自然科学者集会への短報を参照。Jahresbericht d. deutsch. Math.-Vereinigung, 第 19 巻, 101 頁.}}\par
\vspace{0.5em}
\emph{エミー・ネーター}嬢（エルランゲン）\par
\medskip
\rule{0.22\linewidth}{0.4pt}\par
\vspace{0.7em}
Journal f. d. reine u. angew. Math. 139 (1911), 118--154 頁
\end{center}

\begin{center}
\textbf{序論。}
\end{center}
$n$ 変数形式の射影的不変式論では、主問題、すなわち形式系の有限性の証明に付随する問題は、二元および三元の領域を越えると、ほとんど扱われていない。それは、形式の相互依存性およびこの形式間の関連を把握するための方法に関する問題である。これらの方法は本質的に、二元および三元の領域で完全に証明されているように、Study が「記号的方法の基本定理」と呼んだ二つの定理、すなわち形式の記号的表示可能性に関する定理と記号的恒等式に関する定理に基づいている。\footnote{E. Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. §\,6. これらの基本定理が特殊な変換群の不変式論にも現れることについては、Study, \emph{Das Apollonische Problem} (Math. Ann. 第 49 巻 [1897]) および \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, 第 10 巻 [原文: 1] [1909]) を参照。} 後者の定理は、整な不変形成の間に存在するすべての関係が、少数の記号的恒等式を逐次適用することによって得られることを述べる。したがって、記号的方法、しかもそれだけが、不変式の領域を離れることなく形式間の関連についての知識を与えるのである。

Gordan はそのエルランゲン・プログラム\footnote{P. Gordan, Über das Formensystem binärer Formen, 46 頁 (Leipzig, Teubner, 1875).} において、すでに $n$ \NFolio{4}{119}変数への移行が困難になる理由を指摘していた。それは、記号的方法の第一定理が、もはやその一般的な形では有効でないという点にある。$n$ 元領域では、よく知られているように、高い段階の変数列 $p_\rho$\footnote{記法については §\,1 を参照。} が現れ、同様に高い段階の記号列 $S^\rho$ も現れる。もともと Clebsch\footnote{A. Clebsch, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, 第 XVII 巻, 1872).} のように任意個の列 $p_\rho$ をもつ形式から出発する場合にも、F. Deruyts と A. Capelli\footnote{A. Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), §\,22--24, およびそこに引用された文献を参照。} に従って任意個の共変的な列 $x$ だけを含む形式から出発する場合にも、これらの列に到達する。列 $p_\rho$, $S^\rho$ を明示的に含む記号的表示\footnote{「明示的表示」のより詳しい定義は §\,2。} は存在しない。$p_\rho$, $S^\rho$ を個々の列 $x$ と、それに反傾的な $s$ とに分解し、それらを別々の行列式に分配しなければならない。確かに、微分条件（公式 (19.) 参照）によって、与えられた行列式の集合体が列 $p_\rho$, $S^\rho$ だけに依存する性質をもつことを確かめることはできる。しかしこの方法では、不変な形成の全体およびそれらを生成する過程についての見通しは得られない。\footnote{Study による、計算上きわめて有用な記号法の展開（F. Engel, Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, 126 頁によって伝えられ、四元領域については E. Study, \emph{Geometrie der Dynamen}, 135 頁による）もまた、ここでいう意味での明示的表示ではない。たとえば、それは形式を生成する非記号的な微分過程にはほとんど導かないであろう。}

そこで §§\,2 および 6 で、「対応行列に関する定理」\footnote{Graßmann の 1862 年の Ausdehnungslehre, 第 112 項を別にすれば、最初は A. Brill, über zwei Berührungsprobleme, §\,2 (Math. Ann. 第 4 巻, 1871)。} を用い、行列式による表示を「行列積」による表示で置き換えることによって、第一基本定理がその一般性において回復されることを示す。§\,2 では、列 $S^\rho,p_\rho$ \NFolio{4}{120}を明示的に含む各行列積が基本形式の不変な形成であることを示す。§\,6 で与えられる逆、すなわち各不変な形成が行列積によって明示的に表示できるということは、第二基本定理の移行（§§\,3--5）を通して初めて成り立つ。

この定理は、変数列 $x$ だけを含む形式については知られている。\footnote{E. Pascal, Giorn. di mat. 26 (1888), 33, 102 頁; Rendic. d. Accad. d. Linc. (4) 4 (1888), 119 頁; 同誌 Mem. (4) 5 (1888), 375 頁.} すべての列 $S^\rho,p_\rho$ を分解不能と見なす場合の、分解不能な恒等式の全体を立てるという一般問題は、Study\footnote{「Methoden \ldots{}」, 204 頁, 注 17).} によって定式化された。同時に彼は、現れる恒等式の数に、$n$ 元領域における方法の困難さの尺度を見ている。いまや恒等式の全体を一つの公式 (36.) にまとめることができるので、この困難は少なくとも最小限に抑えられる。しかし応用では、(36.) のある際立った特殊例、たとえば (20.), (21.) がしばしば現れる。それらは、新しい列を代入することなしに明示的表示を許すという点で特徴づけられる。また公式 (31.) は「分解恒等式」と呼ばれる。そこでは列 $p_\rho$ が列 $y$ に分解されているように現れるからである。

\protect\Example{96}二つの基本定理の上に、さらなる理論を容易に築くことができる。第一定理は、形式を生成する過程、すなわち記号的折り畳み過程と非記号的微分過程\footnote{論文 「Invariante Gebilde von Nullsystemen」 (Sitzungsber. d. Ak. d. Wiss. Wien, 第 97 巻, 第 IIa 部, 1888) において、Mertens は、直接には一般化できない別の道筋により、四元の折り畳み過程に到達した。そこに現れる 6 個の列 $S^2$ の交代不変式は、ここで代入 (11.) を一度適用して生じるものとは、偶不変式の集合体だけ異なる。特殊な場合については、四元の折り畳み過程は P. Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. 第 56 巻, 1903) にも見られる。} を直接に与える。一方、分解恒等式は、これらの過程のうち同値なものをすべて消去する（§\,6）。微分過程を知ることにより、さらに「正規形」の概念を $n$ \NFolio{4}{121}元領域へ移すことができ、また Mertens\footnote{F. Mertens, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. 第 98 巻. 第 IIa 部. 1889.)} が四元領域で与えた証明手続きによって、不変な形成の系を同値な正規形の系で置き換えることができるという定理が得られる（§\,7）。この後者の仮定のもとで、私は学位論文\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (本誌第 134 巻, 1908)} において、三元の折り畳み過程が二つの基本的な折り畳みを逐次適用することによって生成できることを示した。この定理と級数展開の理論に基づき、さらに「形式列」という概念を導入して、形式系の主要な還元定理を展開した。完全に同様に、$n$ 元領域では、折り畳み過程は $n-1$ 個の基本的な折り畳みから生成でき（§\,8）、還元定理を立てることができる（§\,9）。

\paragraph{後記。} ザルツブルクでの報告の際に、ウィーンの E. Müller 教授は、この論文の基礎にある行列積の計算が、原理的には Graßmann の拡張論の計算法と同一であることを私に指摘した。\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Ersten Bandes zweiter Teil: Die Ausdehnungslehre von 1862. In Gemeinschaft mit H. Graßmann d. Jüngeren herausgegeben v. Fr. Engel (Leipzig, Teubner 1896).} 実際、Graßmann の「組合せ積」$[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ は、これらの列によって与えられた行列と見なすことができる（§\,2 参照）。具体的には、「進行積」はその列自身の行列、「退行積」は対応する列 $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$ の行列であり、「混合積」に対応する行列は、いくつかの列 $S$ が代入 (9.) によって新しい列 $P,Q$ にまとめられるときに生じる。我々の「対応する列」は Graßmann の「補元」に対応し、我々の「行列積」は「段階数 0 の混合積」に対応する。

この対応のもとで、1862 年の Ausdehnungslehre 第 113 項に与えられた展開は、我々の公式 (32.) に双対的な一公式と同一になる。特殊な場合 $\rho=1$ では、(32.) は (17.) へ移り、双対的公式は (16.) へ移る。Graßmann \NFolio{4}{122}の展開のこれら特殊な場合から、Müller\footnote{E. Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; 第 118 巻. 第 IIa 部. 1909 年 7 月), 定理 16、18.} は最近、上に挙げた恒等式 (20.), (21.) を導いた。

Graßmann--Müller の導出と異なり、我々の導出は同時に恒等式の完全性の証明を与える。ここで考察している問題にとって本質的なのはまさにこの点であると思われる。さらに我々の導出は、(20.), (21.) から出発して、これまで注意されていなかったと思われる最も一般の分解不能な恒等式 (36.) へ進む。

\section*{§\,1. 記法と定義。既知の結果のまとめ。}
通常どおり、変数列 $x$ によって要素 $x_1,x_2,\ldots,x_n$ の列を表し、同様に変数列 $p_\rho$（$\rho=1,2,\ldots,n-1$）によって $\binom n\rho$ 個の要素 $p_{i_1i_2\ldots i_\rho}$ の列を表す。ここで $p_{i_1i_2\ldots i_\rho}$ は、$\rho$ 個の列 $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$ の行列から作られる $\binom n\rho$ 個の行列式を表す。\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n)
\] 対応行列に関する定理\footnote{たとえば Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, 第 I 巻, 99 頁を参照。} によれば、各列 $p_\rho$ には、列の各要素について成り立つ次の関係によって、第二の列 $q_{n-\rho}$ が一対一に対応する。\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1}
\end{equation} ここで $i$ と $j$ はそれぞれ整列しており、合わせて 1 から $n$ までの数の完全な置換をなす。列 $q_{n-\rho}$ は、$x$ に反傾的な $n-\rho$ 個の列 $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$ の行列から作られる、次数 $(n-\rho)$ の $\binom n\rho$ 個の行列式 $q_{j_1j_2\ldots j_{n-\rho}}$ から成る。これらの列は、$\rho\cdot(n-\rho)$ 個の条件方程式 \begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2}
\end{equation} を満たす。以下では、Clebsch\footnote{前掲論文 §\,5.} に従って、(1.) \NFolio{4}{123}に本来現れる比例係数が 1 になるように、これらを正規化しておく。

Clebsch\footnote{前掲論文 §\,12.} によれば（また F. Deruyts と A. Capelli の後の研究、序論参照、によっても）、最も一般の形式は、$n-1$ 個の列 $p_\rho$ の各々を高々一つずつ含むものに還元でき、したがって次のように記号的に表すことができる。\begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3}
\end{equation} ここで (2.) と同様に \[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\] と置いた。列 $p_\rho$ の要素の間に存在する非線型の恒等的関係のために、記号列 $S^\rho$ は、それらがまったく同じ恒等式を満たすように正規化できる。したがって、それらは、行 $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ が $x$ に反傾的である $\rho$ 行の行列の行列式のように振る舞う。\footnote{Clebsch, 前掲論文 §\,4.} こうして、各列 $S^\rho$ には、次の関係を通じて別の $S_{n-\rho}$ が一対一に対応する。\begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4}
\end{equation} ここでも $i$ と $j$ はそれぞれ整列しており、合わせて 1 から $n$ までの数をちょうど尽くす。列 $S_{n-\rho}$ の要素 $S_{i_1i_2\ldots i_{n-\rho}}$ は、$x$ と共変的な $(n-\rho)$ 個の列 $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ から作られる行列式のように振る舞い、列 $s$ と $\sigma$ は $\rho\cdot(n-\rho)$ 個の条件 \begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho)
\tag{5}
\end{equation} によって結ばれる。関係 (1.) および (4.) の結果として、(3.) の各因子は、同値な四重の記号的表示をもつ。\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6}
\end{equation} \footnotetext{Clebsch, 前掲論文 §\,5 を参照。} ここで、以下つねにそうであるように、$(S^\rho q_{n-\rho})$ および $(S_{n-\rho}p_\rho)$ は、それぞれ行列式 $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ および $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$ の略記である。Laplace 展開によって、これらはそれぞれ列 $S^\rho,q_{n-\rho}$ \NFolio{4}{124}および $S_{n-\rho},p_\rho$ のみに依存することが分かり、上の記法はそのことを示すためのものである。式 $(S^\rho\mid p_\rho)$ および $(q_{n-\rho}\mid S_{n-\rho})$ は、前述の議論によれば、列 $s$ と $x$ の行列、ならびに列 $u$ と $\sigma$ の行列の積を意味する。ここで行列積とは、対応する行列式の積の和、すなわち積行列の行列式の値を意味する。

記号列（それぞれ変数列）に属する特性数 $\rho\cdot(n-\rho)$ を、Clebsch に従ってその列の重みと呼ぶ。\footnote{前掲論文 §\,11.} 列 $s$ の数を与える数 $\rho$ を上重み添字と呼び、列 $\sigma$ の数を与える数 $n-\rho$ を下重み添字と呼ぶ。関係 (4.) から、一つの記号列は、同じ関係の中で一度は上重み添字をもって、また一度は下重み添字をもって現れ得ることが従う。対応する列 $p_\rho$ と $q_{n-\rho}$ の出現についても同じことが成り立つ。最後に、一般に、対応する行列が列 $x$ から成る高い段階の変数列を $p$ で表し、その行列が列 $u$ から成るものを $q$ で表すことを記しておく。$x$ と共変的な記号列は小ギリシア文字 $\sigma,\tau,\alpha,\beta$ で表し、$u$ と共変的な記号列は小ラテン文字 $s,t,a,b$ で表す。その他の記号列はすべて、重み添字を付した大ラテン文字 $S^\sigma$, $T^\tau$, $A^\rho$ または $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$ で表す。上または下の重み添字に対応して、たとえば (4.) のように、列の個々の要素も上付きまたは下付きの添字で書く。

\section*{§\,2. 行列積による表示.}
以下では常に、「行列積」とは、同じ数の行をもつ二つの行列について、対応する小行列式の積を総和したものを意味する。ただし第二の行列の列は第一の行列の列に反傾的であるものとする。各行列の列は、1. 個別に与えられていてもよく、2. (6.) のように一つの列 $S^\rho$ にまとめられていてもよく、3. 異なる列 $S^{\rho_1},S^{\rho_2}\ldots$ に結合されていてもよい。行列積は (6.) で用いた記号 $(\ \mid\ )$ で表す。(6.) \NFolio{4}{125}の表示は、対応行列に関する定理の第二の定式化の特別な応用である。「各 $\rho$ 行の行列積 $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ には一つの行列式が対応し、逆に各行列式には、あらかじめ定めた行数 $\rho$ をもつ行列積を対応させることができる（$\rho=1,2,\ldots,n-1$）。」\footnote{$\rho>n$ では、行列積はよく知られているように消える。$\rho=n$ では二つの行列式の積になる。} 実際、与えられた行列積から行列式へ、またその逆へ移るには、列 $y$ を一つの列 $p_\rho$ にまとめ（または列 $v$ を一つの列 $q_\rho$ にまとめ）、(1.) で与えられた代入を実行すればよい。ただし、行列式の値はその個々の要素から直接与えられるのではなく、Laplace 展開によって初めて得られる。このように行列式と行列積が同値であることがわかるので、形式の記号的表示可能性に関する定理（第一基本定理）は、次のようにも表される。

\emph{定理 I：} 「すべての不変な形成は行列積によって記号的に表示でき、また逆にすべての行列積は不変な形成である。」\footnote{もちろん、指定された基本形式の不変な形成とは、記号列 $S^\rho\ldots$ に依存する行列積の集合体だけである。}

行列積による表示は、行列式表示によって生じる非明示的表示の本質的困難を克服させる。\footnote{序論を参照。} ここで「明示的表示」とは、列 $S^\sigma,T^\tau,\ldots$ そのもの、またはそれらから一意に導かれる列 $R^\rho$ だけが入り、個々の成分列 $s,t,\ldots$ はもはや現れない表示をいう。§\,6 では、記号列 $S^\sigma,T^\tau,\ldots$ のみに依存するすべての不変な形成について、これらの記号列において明示的な表示を得る。そしてこれにより、生成過程、すなわち折り畳み過程と微分過程を $n$ 元領域へ移すことができる。明示的表示が可能であることは、行列式表示に現れる行列式に正確に対応しうるのが最も単純な行列積だけであり、したがって他のすべての行列積は、異なる行列式を一つの式にまとめたものになる、という事実から明らかである。実際、記号列および変数列を個々の列 $s,u,x$ \NFolio{4}{126}に分解すれば、通常の形の第一基本定理によって、行列式の集合体が必然的に現れなければならない。逆に、指定された基本形式の不変な形成を表す行列式の集合体がすべて明示的な行列積にまとめられることは、第二基本定理を用いて証明される（§\,6）。

二つの記号列 $S^\sigma,T^\tau$ から、変数列を用いて、基本形式 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ の不変な形成であってすべての列を明示的に含むもの（折り畳み過程）を得るには、この節の初めに与えた定義に従って第三の種類の行列積を作ればよい。\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7}
\end{equation} \footnotetext{数 $\lambda$ は、常に最後に示された二つの数の小さい方まで走る。} 展開すると (7.) は次を与える。
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8}
\end{equation}
\endgroup
すなわち、列 $S,T,q,p$ のみに依存する式である。ここで $\eps=\pm1$\footnote{この記法は以下全体で保持する。} であり、和は、各列 $S\ldots$ の添字が正しい順序にあり、各組合せ $i_1i_2\ldots i_{n-\lambda}$ に対して、$k$ も $l$ もそれぞれ数 $i$ の、そのときなお可能なすべての順列を走るように理解する。(7.) に入る数 $\lambda$ は、$\sigma\geqq\tau$ の場合に折り畳みの欠損数と呼ぶ。この最後の制限の理由は §\,6 で現れる。

(7.) に入る二つの行列の行列式は、新しい列 $Q^{n-\lambda},P_{n-\lambda}$ の要素と見なすことができ、それらに対応する列は $Q_\lambda,P^\lambda$ である。(8.) によれば、これらの列 $Q,P$ は、もとの $S$ \NFolio{4}{127}と $q$、それぞれ $T$ と $p$ によって表せる。これを次の等式で示す。\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{あるいは}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{あるいは}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9}
\end{equation} (4.) を考慮すると、(6.) と同様に、行列積 (7.) について次の同値な四重の記号的表示を得る。\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10}
\end{equation} さらに、(7.) に対して新しい列を用いる別の代入を、次のように置くことによって行うことができる。\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11}
\end{equation} ここでも (8.) は、列 $R$ の要素の積が、列 $S$ と $T$ によって一意に表されることを示す。代入 (9.) と (11.) は、特に (7.) と他の列とのさらなる折り畳みを行うときに用いられる。

行列表現により、列 $p_\rho$ の要素間の二次関係（そこから、知られているように、他のすべての関係が従う）を不変的に述べることができる。したがって、§\,1 によれば、基本形式の係数について線型な、列 $S^\rho$ が満たす関係も述べられる。それらは次の恒等式である。\begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12}
\end{equation} \footnotetext{Graßmann の著作、第一巻第二部 510 頁にある Study の補注（量 $S^\rho$ が単純であるための条件）を参照。} ここで $p$ と $q$ は任意量と見なす。§\,5 で、欠損数 $\lambda$ が奇数である恒等式は、より高い欠損の恒等式から従うことを見る。関係 (12.) は関係 (5.) の直接の帰結である。実際、\[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\] であり、積定理を適用すると、(5.) によって消える $(n-\lambda)$ 行の行列式が得られる。恒等式 (12.) は、すべての折り畳みの型を見つけるためには、各変数列について線型な形式の積を折り畳めば足りることを述べる。あるいはまた、§\,6 により、正規化された形式 $(S^\rho\mid p_\rho)^m$ は係数について線型な不変形成をもたない、ということでもある。

\NFolio{4}{128}条件 (12.) は、列 $p_\rho$ を特徴づけるのに十分でもある。というのも、$p_\rho$ の個々の要素がある行列の行列式であるという性質は不変な性質であり、したがって不変的に表現されなければならないからである。しかし、定理 VI によれば、条件 (12.) は $p_\rho$ に対する可能な最大の不変的制限、すなわち列 $p_\rho$ を係数として作られる線型形式が不変形成をまったくもたないという制限を与える。

\section*{§\,3. 記号的恒等式\footnote{問題の定式化と文献については序論を参照。}。}
ここで、記号的方法の第二基本定理を移さなければならない。すなわち、すべての列 $S^\rho,p_\rho$ を分解不能と見なす場合の、既約で分解不能な恒等式の全体を設定するのである。さらに次の取り決めを置く。記号列と変数列の意味に対応して、変数列 $p_\rho$ を $p_{\rho-1}y$ に特殊化し、その結果の式に系の恒等式の一つを適用して生じる恒等式は合成的なものと見なす。一方、$k$ 個の記号列を含む恒等式は、上の過程によってより少ない記号列の恒等式から生じる場合でも、分解不能と数える。列 $S^\rho,p_\rho$ は必ずしも恒等式に明示的に入る必要はない。これらを分解不能な量として解釈するには、現れる行列積がこれらの列だけに依存することを示せば足りる。しかしこの場合にも、部分的には代入 (11.) を適用することで、常に明示的表示が得られることを示す。一般の恒等式は、行列表現の原理によって、Pascal が与えた特殊な恒等式から得られる。これらは列 $x$ と $u$ だけを含み、Study が三元領域で与えた恒等式の直接の移行である。\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15}
\end{align} (\NFolio{4}{129}13.) と (15.) からは、代入 $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$ および $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$ によってさらに二つの恒等式が生じるが、我々の解釈ではそれらは本質的に異なるものとは見なさない。(14.) は行列式の積定理を表す。我々は、(13.) と (14.)（また双対的に (15.) と (14.)）を、適切に形成された行列の積定理の系で置き換える方法を示す。$\rho$ 行の行列と $(\rho-1)$ 行の行列についてそれぞれ作られる積定理は、\[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\] \[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1});\end{aligned}
\] となる。ここから、$\rho=2,3,\ldots n$ について次の積定理の系が従う。\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16}
\end{equation} \footnotetext{恒等式 (16.) は、$\rho$ 個の変数の領域から移された恒等式 (13.) とみなすこともできる。} $\rho=n$ では (16.) は (13.) に移る。さらに $p_{n-1}=y^{(2)}p_{n-2}$, $p_{n-2}=y^{(3)}p_{n-3}$ などと特殊化し、恒等式 (16.) を式 $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$, $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$ などに適用すると、(13.) から (14.) へ移る。したがって恒等式 (14.) は、我々の定義では、恒等式 (16.) から合成されたものである。同値に、系 (16.) は恒等式 (13.) と (14.) に同値である。系 (16.) は一般の恒等式に要求される条件の一つを満たす。すなわち列 $p_{\rho-1}$ を分解不能な量として含み、同時に明示的な形で含む。それは、この要求を、そしてこの要求だけを満たす唯一の系である。というのも、列 $a,x,p$ からはこれ以上の行列式または行列積を作れず、またそれらの間に (16.) から独立な関係は存在しえないからである。もし存在すれば、$(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$ を消去することで、$\rho$ 個（$\rho\leqq n$）の式 $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1})$ の間に関係が生じるが、(13.) によれば少なくとも $n+1$ 個のそのような式が関係に入らなければならないからである。同様の考察から、(15.) と (14.) に同値な系を得る。\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17}
\end{equation} \NFolio{4}{130}(16.) から任意の列 $A^{\rho_1},B^{\rho_2},\ldots,x,p$ の間の恒等式へ移るため、次を観察する。これらの恒等式は、$A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$, $B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$ などと分解すれば直ちに (16.) と同一になるべきであり、また個々の式が (16.) に入る型である限り、最終的な式へまとめることも (16.) で定められた操作によってしか行えない。したがって、さらに \begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\leqq n
\tag{18}
\end{equation} と置けば、\begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*} 各個別の和は（しかし和の一部分だけではそうならない）、実際に列 $A^{\rho_1},B^{\rho_2}\ldots$ を分解不能な量として含む。なぜなら、それはそのために必要かつ十分な条件\footnote{Capelli, 前掲論文 §\,23 は十分条件 $\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$ を与える。これから必要十分条件が最も簡単に得られるのは、Wellstein, Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) §\,3 に従って Poisson の括弧過程を適用することによる。} \begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19}
\end{equation} を満たすからである。さらに、それがすべての列を明示的に含むことを示す。実際、$B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$ と置くと、(16.) と (10.) により、\begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*} \NFolio{4}{131}を得る。残りの和を同様に計算し、ついで、列はすでに重み添字によって互いに区別されているので、$B^{\rho_2}=A^{\rho_2}$, $C^{\rho_3}=A^{\rho_3},\ldots$ と置くと、求める恒等式を得る。\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20}
\end{equation} また (17.) から双対的な恒等式 \begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21}
\end{equation} を得る。\emph{定理 II.} (20.) と (21.) により、列 $A^{\rho_i},x,p$、それぞれ $A_{\sigma_i},u,q$ の間の分解不能な恒等式の全体が尽くされる。同時に、代入 (11.) を行わずに明示的表示を許す分解不能な恒等式の全体も尽くされる。

定理の第一部は (20.) と (21.) へ至る考察から従う。第二部は、二つの記号列の間の恒等式 \[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\] が不可能であることから従う。ただし $\rho\leqq\tau\leqq\sigma$ で、どの列も重み $1\cdot(n-1)$ をもたないとする。（$\rho,\tau,\sigma$ に関する他の仮定は、列の名称を入れ替えることでこれに帰着できる。）この不可能性は、たとえば特殊化 $q_\rho=lM^{\rho-1}$, $q_{n-\tau}=lN^{n-\tau-1}$ のもとで (8.) を展開することにより従う。ここで $l_1=1$, $M^{2,3,\ldots\rho}=1$, $A^{\rho+1,\ldots\rho+\sigma}=1$ とし、列 $l,M,A$ の他のすべての要素を零にし、$N$ と $B$ は任意とする。任意の列の間の恒等式は、列 $p_\tau$ を $y^{(1)}y^{(2)}\cdots y^{(\tau)}$ に分解すると、(20.) から合成された恒等式へ移る。したがって、(20.) が二つの記号列だけをもつ恒等式から生成できるならば、第二部は証明される。実際、\begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{ここで }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a}
\end{equation} から、$A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$ と特殊化すること、すなわち \[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{ここで } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\] によって、三つの記号列をもつ恒等式 (20.) が得られる。さらに $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ などと特殊化していけば、一般の恒等式 (20.) \NFolio{4}{132}が得られる。したがって、二つの記号列と二つの任意の変数列の間の恒等式について明示的表示が存在しないことは、任意個の記号列の場合にもそのような表示が存在しないことを含意する。ただし、変数列の中に列 $x$ または $u$ が含まれない場合である。

\section*{§\,4. 分解恒等式。}
さて、任意の記号列と変数列の間の恒等式の最も一般の場合を考える。その最終式では、代入 (11.) を行わずに、列 $p_\tau$ が個々の列 $y^{(1)}\cdots y^{(\tau)}$ に分解された形で現れる。このような恒等式を「分解恒等式」と呼ぶ。前節末の注意に従い、まず記号列が二つだけの場合についてそれらを決定する。すなわち式 $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$ を展開する。次を置く。\begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22}
\end{equation} 数 $\rho,\sigma,\tau$ に関しては四つの場合を区別しなければならない。\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma,
\end{array}
\] 第一の場合を取り上げ、他の場合はこれから簡単に特徴づける。(20.), (10.), (9.) により、列 $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ を $y^{(1)}$ と $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ に分解すると、\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23}
\end{equation} を得る。(23.) の最後の項は、もとの式とまったく同じ形をしている。ただし $\sigma$ は $\sigma-1$ に、$\tau$ は $\tau-1$ に置き換わっている。したがってそれは再び方程式 (23.) を許す。よって、$\tau\leqq\sigma$ であるから、操作 (23.) を $\tau$ 回適用でき、(10.) を考慮して次の関係を得る。\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24}
\end{equation} 和記号の下の各項もまたもとの式の型をしている。$\rho$ は $\rho-1$ に、$\sigma$ は $\sigma-i_1+1$ に、$\tau$ は $\tau-i_1$ \NFolio{4}{133}に置き換わるので、条件 1) はさらに強く満たされる。$\tau\leqq\rho$ であるから、操作 (24.) を $\tau$ 回適用でき、求める分解恒等式を得る。\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25}
\end{equation} 符号因子 $\eps$ については (24.) から \begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26}
\end{equation} を得る。ここで $i_0=0$ と置く。(25.) の和記号は次のように理解する。$i_1<i_2\cdots<i_{\alpha-1}$ である各組合せ $i_1i_2\ldots i_{\alpha-1}$ に対し、$i_{\alpha-1}<i_\alpha\leqq\tau$ を満たすすべての値 $i_\alpha$ を付け加える。(26.) を考慮すると、(25.) の個々の和が (19.) に類似する微分方程式 \begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1)
\tag{27}
\end{equation} を満たすことは容易に確かめられる。したがってそれらは列 $p_\tau$ のみに依存する。よって分解恒等式は列 $A,B,q,p$ の間の分解不能な恒等式である。その明示的表示には次節で戻る。

場合 2) では、操作 (23.) は同じく $\tau$ 回適用できるが、操作 (24.) は $\rho$ 回目の適用後に止まる。したがって (25.) の最終式では、第一の和記号を $\sum_{\alpha=0}^{\rho}$ に置き換えなければならない。場合 3) と 4) では、操作 (23.) は $\sigma$ 回だけ行える。そのとき (24.) の代わりに次の関係をもつ。\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28}
\end{equation} (28.) を $(\tau-\sigma)$ 回繰り返す。このとき和記号は、和記号下の項に (23.) を $(\sigma-i_1+1)$ \NFolio{4}{134}回適用することからわかるように、$\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$ になる。これにより、(25.) の個別和のうち添字 $\alpha=\tau-\sigma$ に対応するすべての項が、対応する符号とともに得られる。すると場合 3) と 4) は場合 1) と 2) に移る。なぜなら $\sigma,\tau$ に対応する数は $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$, $\tau'=\tau-i_{\tau-\sigma}=\sigma'$ となり、手続きが続くにつれて $\tau'<\sigma'$ となるからである。したがって (25.) の最終式では、第一の和記号を $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$ に置き換えなければならない。

同様に (21.) からは、列 $q_\rho$ が個々の列 $v^{(1)},\ldots,v^{(\rho)}$ に分解される双対的な分解恒等式が得られる。もし \begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29}
\end{equation} と置けば、\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30}
\end{equation} となる。ここで和の添字 $\beta$ は、下限の大きい方から上限の小さい方まで走る。(25.) と (30.) における個別和のすべての項は、一つの形式の極形式であり、それらは極化過程 \[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\] によって作られる。これを表すため、こうした極化操作を定数倍して集めたものを $\Pi$ と書く。すると (25.) と (30.) の代わりに、\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31}
\end{equation} を得る。

\section*{§\,5. 明示的な形での分解恒等式.}
(25) の場合 4) で $\tau$ を $\sigma+\rho$ に特殊化すると、\begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32}
\end{equation} を得る。ここで $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$ かつ $\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$ である。これは (16.) と (17.) より一般的な行列の積定理の形であり、積行列の行列式 \[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\] を Laplace 展開することで従う。したがって、より一般の積定理は恒等式 (20.) と (21.) からそれぞれ合成され、特殊な形 (16.), (17.) の選択もこれによって説明される。

\NFolio{4}{135}関係 (32.) は、分解恒等式を明示的に表示する手段を与える。このため、(31.) に現れる形式を基本形式と見なす。すなわち代入 (11.) を行う。この代入は、列 $A,B$ における明示的表示を何も変えない。なぜなら、(8.) により、新しく導入される列 $R$ は、成分列 $a^{(1)}a^{(2)}\ldots$, $b^{(1)}b^{(2)}\ldots$ ではなく、列 $A,B$ そのものによって表せるからである。そこで \begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33}
\end{equation} と置く。すると (25.) の添字 $\alpha$ に対応する個別和について、\begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34}
\end{equation} を得る。このように実際に明示的な最終式が得られ、また $q_\rho$ と $p_\tau$ が現れる対称的な形は、(30.) も同じ最終式へ導くことを示す。したがってこの最終式はもとの分解に依存しない。(25.) と (30.) の間に差があるのは、列 $y$ と $v$ が独立の意味をもっている間だけであり、そのとき分解恒等式は我々の定義により分解可能な恒等式へ移る。より多くの記号列をもつ恒等式へ進むには、§\,3（末尾）に従って、列 $q_\rho$ を $q_{\rho_1}C^{\sigma_1}$ に、または $p_\tau$ を $p_{\tau_1}C_{\tau-\tau_1}$ に分解すればよい。得られる式 \begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35}
\end{equation} は、二つの記号列の場合に現れる型とまったく同じであり、したがって (33.) に対応する代入の後に再び明示的表示を許す。これを繰り返すことにより、任意個の列について明示的表示を得る。また、(25.) および (30.) の最初と最後の和は、それぞれ (33.) を適用することなく、公式 (32.) だけで明示的表示を与えるか、あるいはすべての列を明示的に含む単一項に完全に還元されることも注意しておく。(32.) から、$q_\rho$ を $q_{\rho_1}C^{\sigma_1}$ などに分解して得られる関係は、最も一般的な形の積定理と見なすことができる。

要約すれば、次を示す。

\emph{定理 III:} 恒等式 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36}
\end{equation} と、ここで列 $R$ は (33) によって決定されるものとし、さらに $q_\rho,p_\tau$ を $q_{\rho_1}C^{\sigma_1}$ などへ分解してそこから得られる恒等式を合わせると、分解不能な恒等式の全体が尽くされる。

実際、得られる恒等式は、その種類のうち最も一般的である。なぜなら、個々の列は、(20.) と (21.) \NFolio{4}{136}の場合のように重みや数に関する制限を受けないからである。また、これらの列の間にはそれ以上の恒等式は存在しない。列 $p_\tau$ を $y^{(1)}\cdots y^{(\tau)}$ に分解すると、最も一般の恒等式は (20.) から、したがって §\,3（末尾）により (20a.) から合成される。そして (16.) の後に論じた合成は、まさに §\,4 で行われた合成である。任意個の列への移行は、(20a.) の議論が示すように、$q_\rho$ を $q_{\rho_1}C^{\sigma_1}$ などに分解して生じる式へ、常に同じ操作を適用することで与えられる。また、(20a.) ではなく (20.) から直接移行しても新しいものは得られない。これは計算によって容易に確かめられる。一方では (25.) において列 $q_\rho$ を一度特殊化し、他方では §\,4 の方法で (20.) から移行を行う。どちらの場合にも同じ和が生じ、それらは一般の積定理（上を見よ）の適用により、(36.) から得られる恒等式へ移る。恒等式 (20.), (21.) は特殊な場合 $\tau=1$, $\rho=1$ に対応する。そのとき個別和は二つだけ現れ、したがって前の注意に従って、代入 (33.) なしに、以前に得たものと一致する明示的表示が得られる。

最後に、分解恒等式の二つの特殊例を簡単に述べる。(31) で $\tau=\sigma$, $\rho=n-\sigma$ と置き、列 $p_\tau$ を $p'_\sigma\sim q'_{n-\sigma}$ と書く。すると \begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37}
\end{equation} これは二つの共変的列 $p_\sigma,p'_\sigma$ をもつ形式を基本共変式へ展開する Clebsch の公式である。\footnote{Clebsch, 前掲論文, 25--32 頁. Clebsch は、右辺の個々の項が列 $A,B$ のみに依存することを証明している。明示的表示は、彼の式 $\Phi_h$ に (32.) を適用することで得られる。} 形式 $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ に属する基本共変式は次のものである。\begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho}.
 \qquad (\rho=0,1,\ldots m,n)
\tag{38}
\end{equation} \NFolio{4}{137}これらは、簡単に言えば、基本形式から「欠損数 $\alpha$ の共変的折り畳み」によって生じる（§\,2 参照）。

第二に、$\tau=\sigma-\lambda$, $\rho=n-\sigma-\lambda$, $B^\sigma=A^\sigma$ と置く。すると \begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}.
\end{aligned}
\tag{39}
\end{equation} したがって、§\,2 で述べたように、奇数の欠損 $\lambda$ に対して記号列を特徴づける条件 (12.) は、より高い欠損の条件から従う。線型形式 $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$ については、(39.) は、係数について二次の既約な不変形成が偶数欠損のものに還元されることを含意する。これは、二元および三元領域で線型形式が不変形成をもたないという既知の事実と一致する。

一般の恒等式は、個々の列が条件 (12.) を満たすという仮定のもとで初めに導かれたことに注意すべきである。しかし、これらの個々の列は恒等式に線型にしか入らないので、恒等式は条件 (12.) を満たさないより一般の列についても成り立つ。

\section*{§\,6. 不変形成の明示的表示.\\折り畳み過程と微分過程.}
前節までの結果により、§\,2 で述べた記号的表示可能性の定理（第一基本定理）を、明示的表示可能性を加えて完成できる。すなわち次を示す。

\emph{定理 IV:} 「任意の基本形式のすべての不変形成は行列積によって明示的に表示できる。すなわち、変数列 $p_\rho$ のほかには、もとの形式の列 $S^\sigma,\ldots T^\tau$、または代入 (9.) あるいは (11.) によってそれらから導かれる列 $P,Q,R$ だけが最終式に入る。」

証明のため、ある不変形成が、変数列のほかに列 $S^\sigma,\ldots T^\tau$ に依存するとする。また、これらの列が、行列式による表示を可能にする程度まで個々の列 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$ に分解されているとする。列を、任意ではあるが一度限り固定された順序 $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}に並べる。最初の全体列 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ に依存し、個々の成分列だけには依存しない行列式の集合体を取り出す。この依存性は、§\,3--§\,5 により一般恒等式の帰結である。ここで変数列 $p_\rho$ を列 $y,v$ に、または後に現れる列 $T$ の一つを個々の列 $t$、あるいは $\tau$ に分解すると、最も一般の恒等式は (20.) と (21.) から合成される。しかしこれらの恒等式は常に、列 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ を明示的に含む式へ導く。すなわち (20.) と (21.) の左辺である。というのも、(19.) により、右辺の全和だけが、(20a.) の一項に対応する一部分ではなく、$S^\sigma$ のみに依存する性質をもつことが確認されるからである。手続きが続くにつれて、一度明示的に入ったすべての列は明示的なまま残る。恒等式の適用が要求しうるのは、せいぜい複数の列を一つにまとめること、すなわち代入 (9.) だけである。最後に、一つの列 $T^\tau$ だけを明示的な形にしなければならない場合には、二つの場合がある。まだ自由な変数列、すなわち代入 (9.) によって他の列と結びついていない列が残っているかもしれない。その列を成分列 $y$ または $v$ に分解すれば手続きは完了し、(31.) のように、すべての列を明示的に含む一つまたは複数の形式の極形式が得られる。自由な変数列が残っていなければ、個々の列 $t$ または $\tau$ を含むが列 $T^\tau$ に依存する式全体の中に、それらが生じた仕方から、分解恒等式の項を認めることができる。しかし §\,5 により、これらは代入 (11.) を適用した後、常にすべての列において明示的な表示をもつ。\emph{これにより上の定理は一般に証明された。}二つの記号列だけが現れる場合には、代入 (11.) は決して現れないことも注意しておく。なぜなら、$\sigma,n-\sigma,\tau,n-\tau<n$ なので、変数列がまったく入らないのは二つの記号列が一つの行列式に結合され、したがって明示的に現れる場合だけであり、しかし変数列が入るやいなや、(34.) と (33.) は代入 (11.) が不要になることを示すからである。

今述べたことから、すべての不変形成を生成するには、変数列を付け加えたのち、記号列を可能なすべての行列積に結合すれば足りることが従う。最も一般の行列積は今や \begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40}
\end{equation} \NFolio{4}{139}の形をしている。ここで $P$ と $Q$ は、もとの形式の列でもよく、もとの列から代入 (9.) または (11.) の列を経て生じたものでもよく、最後には変数列でもよい。しかし式 (40.) は、変数列の助けを借りて、二つの記号列を一度に一つの行列積に結合していくことで生成できる。実際、\[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\] から、列 $Q_{\nu_2}$ と結合することにより、\[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\] という式が得られる。したがってこの手続きを続ければ式 (40.) が得られる。$P$ と $Q$ がもとの形式の列でない場合にも、(9.) と (11.) は、今示したことと合わせて、それらも二つの記号列を一度に結合する列によって生じたことを意味する。したがって、

\emph{定理 V:} すべての不変形成を生成する過程、すなわち折り畳み過程は、変数列の助けを借りて、二つの記号列を一度に一つの行列積に結合していくことから成る。

二つの記号列 $S^\sigma,T^\tau$ について、$\sigma\geqq\tau$ とすると、次の行列積が作れる。\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43}
\end{align} しかし (31.) から、(42.) と (43.) について次の値が得られる。\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a}
\end{align} したがって、形式 (42.) は (41.) とその極形式によって線型に表され、形式 (43.) は、基本形式の極形式と形式 (41.) の極形式によって表される。同様に (31.) は、形式 (41.) が (42.) とその極形式に線型に依存することを与える。したがって Clebsch の定義\footnote{Clebsch, 前掲論文, §\,7.} によれば、形式 (42.) は形式 (41.) と同値であり、(43.) は基本形式へ戻る。したがって生成過程は (41.) または (42.) によって同じ権利で与えられる。我々は、数 $\lambda$ に関してより簡単な過程 (41.) を折り畳み過程と定義する。数 $\lambda$、すなわち折り畳みの欠損数（§\,2 \NFolio{4}{140}参照）は、行列式の積となるために不足している列の数を与える。より正確には、与えられた折り畳みにおいて最大の列数を含む行列積において欠けている列数である。$\sigma\geqq\tau$ のもとで、$\lambda$ は二つの値 $\tau,n-\sigma$ の小さい方までしか走らないので、\begin{equation}
 \lambda\leqq\frac n2,\ n\text{ は偶数};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ は奇数}.
\tag{44}
\end{equation} となる。(42.) と (43.) の (41.) への還元は、さらなる折り畳みによって列 $p,q$ が記号列に移った場合にも有効である。実際、(36.) により \[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\] をもつ。ここで列 $R$ は (33.) に従って $S$ と $T$ から生じたものである。したがって、記号列だけを含むこれらの形式は、$\sigma-\tau\gtreqless 2\varkappa$ に応じて、$\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ または $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$ を、基本形式および形式 (41.) と折り畳むことによって得られる。

記号的折り畳み過程からは、通常どおり、記号列 $S^\sigma,T_{n-\tau}$ を微分記号の列 $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$ で置き換えるだけで、不変な微分過程が得られる。よく知られているように、積 $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ は、そのとき実際には $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$ を意味する。列 $\frac{\partial}{\partial p_\sigma}$ と $\frac{\partial}{\partial q_{n-\tau}}$ は列 $S^\sigma,T_{n-\tau}$ と共変的であるから、それらと同じ恒等式を満たし、とくに (42.) と (42a.) の間、および (43.) と (43a.) の間に存在する恒等式も満たす。要約すれば、次を得る。

\emph{定理 VI:} 任意の基本形式のすべての不変形成は、それらから、記号的折り畳み過程 (41.) を反復適用することによって、または不変な微分過程 \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma).
\tag{45}
\end{equation} によって得られる。なお、各折り畳み (41.) \NFolio{4}{141}において形式の総重量、すなわち個々の変数列の重みの和（§\,1 参照）は、正の数 $2(\lambda^2+\lambda(\sigma-\tau))$ だけ減少する。これは、一般の有限性証明とは独立に、形式列の有限性、すなわち、与えられた基本形式の係数に線型な不変形成全体の有限性を含意する。\footnote{Clebsch, 前掲論文, §\,11 と 12、基本共変式の系の有限性を参照。}

さらに、定理 VI は条件 (12.) を満たさない形式についてもなお成り立つことを注意しておく。(3) の各因子 $\pair{S^\rho}{p_\rho}^{m_\rho}$ は、$m_\rho$ 個の線型因子の積 $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$ で置き換えることができる。その場合、不変形成は線型形式の系の不変形成へ移り、後でそれらを互いに等しいものとすればよい。しかし各単独の線型形式については、条件 (12.) は、微分記号を導入すると二階の微分商だけを含むものであり、常に満たされる。

\section*{§\,7. 一般形式の正規形による展開.}
以下（§\,8）では、折り畳み過程 (41.) の主要な性質、すなわちそれが基本的折り畳みから合成できることを導く。そのために、四元領域で Mertens\footnote{F. Mertens, \emph{Über invariante Gebilde quaternärer Formen}（序論参照）。以下「Mertens」と引用する。} が与えた重要な定理を $n$ 元領域へ移す必要がある。この定理は、任意の有限個の形式の系を、同値な正規形の系で置き換えることができるというものである。「正規形」とは、二元および三元の定義\footnote{Study, 前掲論文, 54 頁.} を一般化して、係数に線型な不変形成が、基本形式自身を除いて恒等的に消える形式をいう。したがって定理 VI（§\,6）により、正規形 $\varphi$ は微分方程式系 \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma)
\tag{46}
\end{equation} を満たす。ここで列 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ は任意量と見なす。四元領域では、$\sigma=\tau=2$ について (39.) を考慮すれば、これらの微分方程式は、Mertens が任意の列 $p,q$ を導入せずに与えた十個の微分方程式（前掲論文, 公式 \NFolio{4}{142}28）と完全に一致する。それらを知ることと定理 VI とにより、彼の証明をほとんど字句どおり $n$ 変数へ移すことができる。付け加えるべきことはただ一つ、構成された形式が正規形であることの検証であり、これは分解恒等式 (30.) によって得られる。四元領域ではこの検証はさらなる変形なしに従っていた。したがって、ここでは証明の短い概説を与えれば十分である。簡単のため、以下で必要となる場合、すなわち一つの基本形式 $f$ とその形式列（§\,6 末尾参照）の場合を扱う。任意個の基本形式の係数に任意次数で現れる不変形成についても、証明は同じである。

証明の基本的な考えは、変換された係数を導入することにより、$n-1$ 個の列 $p_\rho$ をもつ形式を、$x$ と共変的な $n$ 個の列 $\xi$ をもつ形式に置き換えることである。これらの列は変換量の列である。求める正規形は、これらの形式から不変な微分過程によって直接得られる。一般形式の正規形による展開は、$\rho$ 個（$\rho\leqq n$）の共変的列 $\xi$ をもつ形式の級数展開によって媒介される。不変な微分過程は、元の列 $p_\rho$ における形式へ戻す。

変換量の列を $\xi^{(1)},\ldots\xi^{(n)}$ とし、\begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47}
\end{equation} であるとする。形式 $f,\varphi,\ldots$ の変換された係数を $(f),(\varphi),\ldots$ と書き、\[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\] とする。すると \begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48}
\end{equation} である。ここで $m_{11}+\cdots+m_{1n}=m_1$ などである。各係数 $(f)$ について、もし \begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49}
\end{equation} ならば、列 $\xi$ をちょうど尽くす微分過程 \begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50}
\end{equation} によって、形式 \begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51}
\end{equation} が得られる。これらの形式 $\varphi$ \NFolio{4}{143}が求める正規形である。実際、それらは正規形を定義する次の性質をもつ。

1. これらは基本形式 $f$ の係数に線型な不変形成である。これは、それらが $f$ から不変な微分過程 $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ と (50.) によって生じることから従う。したがって（§\,6 末尾により）それらは $f$ の有限な形式列の極形式によって線型に表される。これらの極形式は、$\varphi$ に入る変数 $p_\rho$ を、変数列 $\mathfrak{p}_\sigma$ をもつ線型形式に分解された形式の係数と見なすことで得られる。\begin{equation}
 H=(q_{n-1}\mid\mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid\mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid\mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52}
\end{equation} 形式列 $f$ と $H$ の同時不変式は、必要な極形式をすべて与える。なぜなら、それらの各列 $p_\rho$ の変数に関する次数は、$\varphi$ 自身の同じ変数に関する次数と等しくなければならないからである。

2. それらは微分方程式 (46.) を満たす。微分過程 (45.) を $\varphi$ に適用すると、\[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau)
\] となる。列 $s$ から作られる列 $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$, $p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ を、そこに現れる $q_\rho,p_\tau$ と同一視すると、分解恒等式 (30.) から \[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\] が従う。ここで \[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\] であり、$i_1,\ldots i_\beta$ は 1 から $\sigma$ までの数から選んだ任意の相異なる $\beta$ 個の数を表す。$\beta>\sigma-\tau$ であるから、これらの数 $i_1,\ldots i_\beta$ の中には 1 から $\tau$ の間のものが必ずある。したがって $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ は恒等的に消え、ゆえに各行列積も、したがって $\varphi'$ も消える。

正規形の系が形式列 $f$ と同値であることを示すには、形式列のすべての形式が、1. \NFolio{4}{144}で定めた意味で、正規形の極形式に従って展開できることを示せばよい。$\Pi$ を極化操作 \srcnumdisplay[4.2em]{(53.)}{\left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho)} の集合体とし、$\Pi^\sigma$ を、$i=\sigma$ かつ $k<\sigma$ である特殊な操作 (53.) の集合体とする。$\rho$ 個の列 $\xi^{(1)},\ldots,\xi^{(\rho)}$ の形式 $F$ が列 $\xi^{(\rho)}$ に関して次数 $k_\rho$ をもつとき、展開\srcfn{*)}{F. Mertens, \emph{Über eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., 第 91 巻, 第 2 部 (1885), 式 20).} \srcnumdisplay[4.2em]{(54.)}{F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n)} が成り立つ。ここで $F_\alpha$ は最後の列 $\xi^{(\rho)}$ において次数 $\alpha$ をもち、$F$ から不変な微分操作 \srcnumdisplay[4.2em]{(55.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha} および $\Pi^\rho$ によって生じる。$F_\alpha$ を構成する際に、過程 (55.) を \srcnumdisplay[4.2em]{(56.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,} で置き換えると、$\rho-1$ 個の列 $\xi^{(1)},\ldots,\xi^{(\rho-1)}$ だけをもつ形式 $F_\alpha(p_\rho)$ が得られ、これに再び (54.) を適用できる。この手続きを続けると、形式 $G(p_\rho,p_{\rho-1},\ldots,p_1)$ に至る。これらから (54.) に従う $F$ の展開を得るには、個々の列 $p_\sigma$ を $\xi^{(1)},\ldots,\xi^{(\sigma)}$ で置き換え、得られた形式に極化過程 $\Pi$ (53.) を適用する。これにより（(48.) 参照）変換された係数 $(G)$ の和が得られる。$\rho=n$ の場合には、過程 (55.) は第一段階で残る。$c$ を数値定数とし、簡単のため \srcnumdisplay[4.2em]{(57.)}{(\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,} と置くと、$\rho=n$ の場合には \srcnumdisplay[4.2em]{(58.)}{F=\sum c\Delta^\alpha(G),} となる。一方、$\rho<n$ では右辺には $\alpha=0$、したがって $\sum c(G)$ だけが現れる。

(58.) を変換された係数 $(f)$ (48.) に適用し、極化過程 $\Pi^\sigma$ が $\rho\geqq\sigma$ であるすべての操作 (56.) と可換であること、また変換された係数の極形式は再び変換された係数を与えることを用いると、\[
\begin{aligned}
 G={}&\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)\\
 ={}&\sum c\varphi
\end{aligned}
\] を得る。さらに (58.) から \srcnumdisplay[4.2em]{(59.)}{(f)=\sum c\Delta^\alpha(\varphi)\qquad\text{（Mertens，公式 23)）。}} が従う。(59.) から $f$ 自身の展開へ移るため、再び変数 $p_\rho$ を、$f$ に対応する次数 $m_1,\ldots m_{n-1}$ \NFolio{4}{145}をもつ形式 $H$ (52.) の係数と見なし、$m=m_1+\cdots+m_{n-1}$ と置く。すると不変式の定義により \[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\] であり、列 $\xi$ をちょうど尽くす過程 $\nabla^m$ を適用すると \srcnumdisplay[4.2em]{(60.)}{f=\sum c\Phi,} を得る。ここで形式 $\Phi$ は、変数に関する不変な微分過程によって $\varphi$ と $H$ から導かれ、したがって形式列 $\varphi$ と $H$ の同時不変式である。\srcfn{*)}{直接の結論の代わりに、Mertens, §\,7 は、形式列 $H$ を形成するために本質的に用いられる一連のさらなる微分過程を導入する。これは我々の定理 VI によって行われる。} しかし $\varphi$ は正規形であるから、形式列 $\varphi$ は $\varphi$ 自身に還元される。形式列 $H$ は可能なすべての不変な変数結合を含む。したがって $\varphi$ と $H$ の同時不変式は、1. で示した意味での $\varphi$ の極形式である。言い換えれば、(60.) は $f$ の正規形の極形式による展開を与える。形式列 $f$ の任意の形式 $\theta$ についても同じ展開を確認する必要がある。$(\theta)$ から (50.) によって導かれる正規形を $\Gamma$ とし、\srcnumdisplay[4.2em]{(61.)}{(\theta)=\sum c\Delta^\beta(\Gamma).} とする。形式 $\theta$ は、各変換係数について有効な関係 \[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{（Mertens，公式 9)）。}
\] によって特徴づけられる。しかし、因子 $\Delta^\sigma$ を含む $n$ 個の列 $\xi$ の任意の形式 $F$ は、第二の因子 $\nabla^\sigma\Pi F$ も含む（Mertens, 公式 20）。したがって \[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{したがって}\qquad \Gamma=\sum c\varphi,
\] となる。(61.) から (59.) に対応する関係 \[
 (\theta)=\sum c\Delta^\beta(\varphi),
\] を得る。これは $\theta$ \NFolio{4}{146}について、正規形 $\varphi$ の極形式による展開 (60.) を含意する。要約すれば、次を得る。

\emph{定理 VII. 各形式列 $f$ は、同値な正規形の系で置き換えることができる。}

\par\Needspace{5.8\baselineskip}\begin{center}
\emph{§\,8. 折り畳み過程の基本的折り畳みへの還元。}
\end{center}\nopagebreak[4]
定理 VII に続いて、§\,7 の冒頭で述べた、折り畳み過程の基本的折り畳みへの還元を実行する。我々は（§\,5 参照）、二つの共変的列 $S^\rho,T^\rho$ の折り畳みをすべて「\emph{共変的折り畳み}」と呼び、特に二つの列 $S^\rho,T^\rho$ の欠損数 1 の共変的折り畳みを「\emph{型 $\rho$ の基本的折り畳み}」と呼ぶ。すると、定理 VI を補完して次を証明する。

\emph{定理 VIII: 一般の折り畳み過程 (41.) は、型 $\rho$ の $(n-1)$ 個の基本的折り畳みから合成できる。ただし $\rho=1,2,\ldots n-1$ である。言い換えれば、すべての不変形成を生成するには、$n-1$ 個の基本的折り畳みを逐次適用すれば足りる。}

二元領域では、折り畳み過程 (41.) は唯一可能な基本的折り畳みと直接一致する。三元領域では、私は学位論文の §\,1 で定理 VIII を証明した（序論参照）。そこでは (44.) のため、一般の共変的折り畳みはまだ基本的折り畳みと同一である。$n$ 変数についての定理 VIII が、単に共変的折り畳みへのはるかに弱い還元ではなく、基本的折り畳みへの還元を与えることは注目に値する。証明は原理的には三元の場合の証明に倣う。すなわち、最も一般の折り畳みを、記号的恒等式を用いて基本的折り畳みから構成する。次のものを生成する。
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 欠損数 1 の任意の折り畳みを、欠損数 1 の共変的折り畳み、すなわち基本的折り畳みから生成する（三元の場合の類似）。
\item 欠損数 $\lambda$ の任意の折り畳みを、欠損数 $\lambda$ の共変的折り畳みと欠損数 1 の任意の折り畳みから生成する。
\item 欠損数 $\lambda$ の共変的折り畳みを、欠損数 $\lambda-1$ の共変的折り畳みと欠損数 1 の任意の折り畳みから生成する。
\end{enumerate}
\NFolio{4}{147}本質的なこととして、定理 VII により、折り畳まれる二つの形式 $S$ と $T$ は正規形であると仮定する。したがって (46.) により、\srcnumdisplay[4.2em]{\raisebox{-1.7ex}{(62.)}}{\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\geqq\sigma_2,\ \lambda=1,2,\ldots\sigma_2,n-\sigma_1)\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0.
&& (\tau_1\geqq\tau_2,\ \lambda=1,2,\ldots\tau_2,n-\tau_1)
\end{aligned}} が成り立つ。さらに §\,2（末尾）により、形式 $S$ と $T$ がすべての変数列に関して線型であると仮定すれば十分である。すなわち、構成される形式は形式列 \[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\] に属する。\emph{1) $\sigma>\tau$ である $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$ を、型 $\tau+\alpha$（$\alpha=0,1,\ldots\sigma-\tau$）の基本的折り畳みから生成する。}型 $\tau$ の基本的折り畳み \[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\] から、代入 \[
 w\sim T_{n-\tau}p_{\tau-1}
\] により、上の重み添字（§\,1 参照）$\tau+1$ をもつ三つの列をもつ形式列 $f$ の形式 \srcnumdisplay[4.2em]{(63.)}{\pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.} を得る。(63.) に型 $\tau+1$ の基本的折り畳みを適用すると \[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\] が得られる。(31.) から、代入 $q_{n-\tau-2}w=q'_{n-\tau-1}$ により、これは値 \[
 \eps(q_{n-\tau-2}wS^{\tau+1})\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\] をもつ。和記号下の式は (62.) によって恒等的に消える。したがって我々は \[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\] という形式に到達した。これは (63.) で $\tau$ を $\tau+1$ に変えたものである。この過程を $(\sigma-\tau)$ 回繰り返すと、求める折り畳み \[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\] に到達する。今行った過程を公式 \srcnumdisplay[4.2em]{(64.)}{T^\tau S^\tau,\quad S^{\tau+1},\quad S^{\tau+2},\ldots S^\sigma;} で示す。この過程では $S$ の正規形性だけが用いられ、$T$ のそれは用いられないことがわかる。(64.) に双対な過程も、$T$ の正規形性だけを用いて、逆順に行える。すなわち \srcnumdisplay[4.2em]{(65.)}{S^\sigma T^\sigma,\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots T^\tau} \NFolio{4}{148}であり、関係式 \begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{ここで }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*} に従う。§\,6（末尾）で与えた総重量の減少との関係も指摘しておく。欠損数 1 の折り畳みでは、この減少は $2(1+(\sigma-\tau))$ であり、基本的折り畳みでは $2\cdot1$ である。したがって、基本的折り畳みからの合成がそもそも可能であるならば、ちょうど $\sigma-\tau+1$ 個のそのような折り畳みが必要であり、上で実際にそれを行った。

\emph{2) 一般の折り畳みを共変的折り畳みと基本的折り畳みから生成する。}一般の折り畳み (41) の重量減少は $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$ である。これは、それを欠損数 $\lambda$ の共変的折り畳み（重量減少 $2\lambda^2$）と、重み添字の差が $\lambda-1$ である $\sigma-\tau$ 個の欠損数 1 の折り畳み（重量減少 $2\{1+(\lambda-1)\}$）に分解できる可能性を示す。$\lambda=1$ の場合、この分解は 1) で与えたものと一致する。これが実際に実現できることを示す。

欠損数 $\lambda$ の共変的折り畳み \[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\] から、代入 $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$ により、上の重み添字 $\tau+\lambda$ と $\tau+1$ の二つの列をもつ形式 \srcnumdisplay[4.2em]{(66.)}{\pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.} を得る。より低い重み添字 $\tau+1$ をもつ列は正規形に属する。したがって (66.) は、(65.) の順序で $\lambda$ 個の基本的折り畳みから合成された欠損数 1 の折り畳みを許す。\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\] (31.) と (62.) を考慮すると、これは \[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\] を与える。すなわち、1) の (63.) と同様に、(66.) で $\tau$ を $\tau+1$ \NFolio{4}{149}に置き換えた形式である。この過程を $(\sigma-\tau)$ 回繰り返すと、求める折り畳み \[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\] に至る。全過程で用いたのは $S$ の正規形性だけである。$T$ を正規形と見ると、順序を完全に逆にした双対過程が、次の公式に従って得られる。\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{ここで }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*} \emph{3) 欠損数 $\lambda$ の共変的折り畳みを、欠損数 $\lambda-1$ の共変的折り畳みと基本的折り畳みから生成する。}欠損数 $\lambda$ の共変的折り畳みの重量減少は $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$ である。したがってそれは、欠損数 $\lambda-1$ の共変的折り畳みと $2\lambda-1$ 個の基本的折り畳みに分解できる可能性を示す。これはまず $n=2\lambda$ と置くと最も容易に見いだされる。欠損数 $\lambda$ の可能な共変的折り畳みは $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$ だけである。これは同じ列の欠損数 $\lambda-1$ の折り畳み $\pair{uS^\lambda}{T_\lambda x}$ よりも、列 $u$ と列 $x$ を一つずつ少なく含む。逆に、欠損数 $\lambda$ の折り畳みを、列 $u$ と列 $x$ の消滅を実現し（重量減少 $2(n-1)=2(2\lambda-1)$）、同時に新しい記号列 $R^\lambda$ を生成する基本的折り畳みと、欠損数 $\lambda-1$ の共変的折り畳みとから合成する。これを行う最も単純な折り畳みは、次の欠損数 1 の折り畳みである。\[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\] ここで \[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\] である。(65.) と (64.) により、これは $2\lambda-1$ 個の基本的折り畳み \srcnumdisplay[4.2em]{(67.)}{T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.} から合成される。(21.) と (62.) を考慮した欠損数 $\lambda-1$ の折り畳みは \[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}=\eps\pair{S^\lambda}{T_\lambda}.
\] を与える。二つの列 $S^\rho,T^\rho$ と任意の $n$ についての一般の場合は、この特殊な場合から直接得られる。(67.) の代わりに、次の $2\lambda-1$ 個の基本的折り畳みをもつ。\srcnumdisplay[4.2em]{(68.)}{T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.} \NFolio{4}{150}折り畳みの前半は形式 \[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\] を与える。ここから代入 \[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\] と後半の折り畳みの適用により、\[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\] を得る。さらに \[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\] と代入すると、欠損数 $\lambda-1$ の共変的折り畳みにより \srcnumdisplay[4.2em]{(69.)}{\pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.} を得る。これが求める欠損数 $\lambda$ の折り畳みであることを示す。\[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\] と置き、$y$ を分解すると \[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0
\] となることを観察する。したがって (20.) により、(69.) の値は \[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\] である。この折り畳みは型 (43.) であり、したがって \[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{ここで }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\] に同値である。ここで $R_\lambda$ はすでに望む最終形になっている。この式は特殊な場合の形式 $\pair{sT^\lambda}{S_\lambda x}$ に対応する。今、$w$ と $R_\lambda$ を分解すると \[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\] となることから、(21.) により値 \[\begin{gathered}
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \\ \text{は次と同値：}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\end{gathered}\] を得る。全過程で用いたのは $S$ の正規形性だけであり、$T$ のそれではない。したがって、(69.) を生成するために用いた欠損数 $\lambda-1$ の共変的折り畳みは、$2\lambda-3$ 個の基本的折り畳みと欠損数 $\lambda-2$ の共変的折り畳みに置き換えることができる。後者もさらに基本的折り畳みに分解でき、以下同様である。同様に、$T$ の正規形性を用い、双対的過程を適用することによっても生成が得られる。すなわち基本的折り畳み \[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\] \NFolio{4}{151}と、(69.) に双対な折り畳みである。そのとき前のものに同値な折り畳み \[
 \pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\] が得られる。

2) で得た分解を加えると、確かに\emph{最も一般の折り畳みの、基本的折り畳みからの生成}が得られた。残るのは、この生成が順序の置換を除いて\emph{一意}であること、すなわち各折り畳みに対して、型 $\rho$ の基本的折り畳みの数 $\alpha_\rho$ が一つだけ対応することを示すことである。ここで $\rho=1,2,\ldots n-1$ である。

初期形式 $f$ の変数列 $p_\rho$ における次数を $m_\rho$ とし、折り畳みによって作られた形式の次数を $l_\rho$ とする。型 $\rho$ の各基本的折り畳みは、次数 $m_{\rho-1},m_\rho,m_{\rho+1}$ をそれぞれ $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$ に変える。したがって $\alpha$ は方程式系 \srcnumdisplay[4.2em]{(70.)}{m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1)} を満たす。ここで $\alpha_0$、$\alpha_n=0$ と置く。この方程式系の行列式の値は $n$ である。\srcfn{*)}{$\Delta_n$ が $n$ 行の行列式を表すなら、漸化式 $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$ が成り立つ。すなわち $\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$ である。なぜなら $\Delta_2=3$, $\Delta_1=2$ だからである。} したがって $\alpha$ は一意に定まり、しかも定理 VIII により正の整数として定まる。これにより差 $m_\rho-l_\rho$ についての条件が得られる。

この節の結果は\emph{関係 (62.) によって}成り立つ。しかし、もし関係 (62.) が成り立たないなら、最終式は初期式と決して同値ではない。§\,6 で与えた同値性の定義は、次の定式化も許す。\srcfn{**)}{次節末の考察を参照。}「二つの形式が同値であるとは、それらの差がより高い折り畳みの形式、すなわちより大きい重量減少を示す形式である場合、かつその場合に限る。」このより大きい重量減少は、折り畳みに入る二つの列 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ が実際に変数列であるときには常に起こる。これは (41.), (42.)、この節で同値として現れた折り畳み、また定理 VII の同値な形式において起こる。しかし、これらの列が代入によって記号列から導かれているときには、必ずしも起こるとは限らない。この節で、(62.) \NFolio{4}{152}によって互いに表すことができた形式がその場合である。消える形式でさえ、部分的にはより高い総重量をもつことが容易にわかる。

\begin{center}
\emph{§\,9. 形式列。還元定理}\srcfn{*)}{三元領域における対応する考察を参照。学位論文 §§\,1--3。}。
\end{center}
ここで、§\,6（末尾）で導入した\emph{形式列}を、やや厳密に定義する。「与えられた初期形式の係数に線型な不変形成の全体、すなわち、その初期形式をそれ自身で折り畳むことによって生じる形式の全体を、\emph{より高い形式に従って配列したもの}」である。

より高い形式を説明するため、定理 VII により初期形式が二つの正規形 $S\cdot T$ の積として与えられているとする。\emph{より高い形式}とは、それ自身においてより高い折り畳みをもつ形式、そして同じ折り畳みをもつ形式の中では特別に正規化された形式をいう。より正確には、形式 $A$ が型 $\rho$ の基本的折り畳みを $\alpha_\rho$ 回行って生じ、形式 $B$ がそのような折り畳みを $\beta_\rho$ 回行って生じたとする。このとき $B$ が $A$ より高いとは、次の場合である。
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 不等式系 $\beta_\rho\geqq\alpha_\rho$, $\rho=1,2,\ldots n-1$ において、少なくとも一つの値 $\rho$ について不等号が成り立つ場合\srcfn{**)}{不等式系の中で $>$ の符号と $<$ の符号が部分的に混在するなら、形式は比較できない。なぜなら、ある形式から折り畳みによって生じる形式は常に基本的折り畳みの正の値系をもち、したがってこの場合には正または零の値 $\beta_\rho-\alpha_\rho$ をもつからである。}。
\item すべての $\rho$ について等号が成り立つが、より少ない記号列が一つの行列積に結合されている場合。この正規化は §\,8 の還元のために必要である。したがって、たとえば $\pair{S^{n-1}}{T_{n-1}}$ は $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$ より高い。
\item すべての $\rho$ について等号が成り立ち、一つの行列積に結合される記号列の数も同じである場合には、任意ではあるが一度限り固定された正規化によって $B$ を $A$ より高くする。この正規化は、値系 $\alpha$ に属する形式が有限個であるため常に可能である。たとえば一つの形式 $S$ を優先する（記号列 $S$ の数が多い、列 $S$ の上の重み添字の和が大きい、など）ことによって実現できる。
\end{enumerate}
形式列は、$(n-1)$ 次元の格子点の多様体として配列されていると考えると便利である。その $n-1$ 個の方向は \NFolio{4}{153}$n-1$ 個の基本的折り畳みに対応する。各形式には一つ、かつただ一つの値系 $\alpha$、すなわち正の整数の格子点が対応し、同じ値系 $\alpha$ に属する異なる形式は、上の正規化によってその順序が一意に定まる。形式列の任意の形式は、新しい形式列の初期形式を与え、その形式列は全形式列の一部として含まれる。実際、それは新しい初期形式から $n-1$ 個の正方向へ進むことによって得られる形式からなる部分として含まれる。

定理 VIII と級数展開の一般理論により、形式列については、二元および三元領域の還元定理（学位論文、§\,3 参照）がそのまま成り立つ。主定理を簡単に導く。まず定義を述べる。

「与えられた形式系において、ある有限個の形式が一つの法にまとめられているとする。ある形式が、因子として不変式をもつ形式によって、または『より高い形式』によって表せるなら、その形式を\emph{還元可能}と呼ぶ。すなわち、その形式が属する全形式列のより高い形式によって、またはその法の記号をより高い位数で含む形式によって表せる場合である。還元可能な形式列を\emph{還元子}と呼ぶ。」このとき次が成り立つ。

\emph{定理 IX: ある形式列の初期形式が、還元子との折り畳みによって生じたために還元可能であるなら、この初期形式から生じる形式列全体は還元可能である。}

証明のため、形式 $f$ と第二の形式 $g$ を折り畳んで生じる形式 $h$ は、(45.) により、いくつかの共変的な変数列 $p_\rho,p'_\rho$ を含む形式 $f$ と見なせることを観察する。このような形式は、級数展開の一般理論により、各対の共変的変数列 $p_\rho,p'_\rho$ に順に級数展開を適用することで、$f$ \NFolio{4}{154}の基本共変式の極形式として表される。(38.) によれば、現れる基本共変式は共変的折り畳みによって生成される形式である。しかし、級数展開を適用する順序はなお任意であるから、とくに一般の折り畳みを基本的折り畳みから生成する順序に対応するものを選べる。得られる基本共変式の系は、形式列 $f$ と同一になる。欠損数の高い共変的折り畳みによって生じる形式は、基本的折り畳みによって生じる形式の中に配列される。しかし、級数展開の任意の順序に対しても形式列 $f$ の極形式が得られ、その順序には第二の基本共変式の系が対応するとしてよい。形式列は不変形成の全体を尽くすので、第二の系の各形式は形式列の極形式によって線型に表され、しかも同じか、またはより大きい重量減少を示す形式の極形式によって表される。後者は、極形式が（§\,7 参照）形式 $h$ に対応する次数をもつ形式列 $H$ (52.) と形式列 $f$ との同時不変式と見なされることから従う。$H$ のそれ自身における各折り畳みは重量減少に対応し、代入 (11.) が行われた後、この減少は記号列へ、したがって $f$ の形式へ移される。\srcfn{*)}{この考察は、同値性概念の第二の定式化（§\,8 末尾）の基礎にもなっている。三元領域における基本共変式の異なる系についてのさらなる説明は、Study, 前掲論文, II, §\,7, 定理 7) および 8) にある。我々の定理 VII により、同じ結果は $n$ 変数についても成り立つ。}

形式列 $h$ の任意の形式は、$h$ をそれ自身で折り畳むことによって生じた。すなわち一方では $g$ と $f$ のより高い折り畳みによって、他方では $f$ または $g$ をそれ自身で折り畳むことによって生じた。どちらの場合にも、級数展開は、初期形式 $h$ について上で示したのと同じように、形式列 $f$ の極形式へ導く。特に $f$ が還元子であるなら、還元子の極形式による展開が得られる。したがって形式列 $h$ は還元可能となる。

完全な形式系の還元へのこの定理の応用は、二元および三元領域の場合と同様に従う。

\PaperStart{5}{1913}{有理関数体}\NFolio{5}{316}
\setcounter{footnote}{0}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}
{\Large\bfseries 5. 有理関数体\srcfn{1)}{1913 年ウィーン自然科学者集会で行われた講演。}}\par
\vspace{1.2em}
エミー・ネーター（エルランゲン）\par
\medskip
J. Ber. d. DMV 22 (1913), 316--319 頁
\end{center}

\vspace{2em}

以下の諸問題は、もともと E. Fischer との会話に由来する。なお、それらの問題のいくつかは、\emph{一つの}不定元という特殊な場合について、しかも係数領域に関するより一般的な仮定のもとで、すでに E. Steinitz によって提起され解決されている。\srcfn{2)}{E. Steinitz: Algebraische Theorie der Körper（とくに §\,24）. Crelles Journal 137, 1910.}

「\emph{有理関数体}」とは、与えられた数体からの係数をもつ $n$ 個の不定元の有理関数を元とする体をいう。この係数体は、とくにすべての複素数を含んでもよい。このような体の例としては、$n$ 個の量の対称関数の体、またより一般に、ある群の置換を許す $n$ 個の不定元の有理関数全体（Lagrange の種領域）、さらに不変式体がある。

最初に挙げた二つの体と最後の体との間には、特徴的な相違がある。前者は $n$ 個の\emph{代数的に独立な関数}、すなわち基本対称関数を含むのに対し、代数的に独立な不変式の個数は常に不定元の個数より小さい。したがって、一般に、第二種のこのような体を、いくつかの不定元を数で置き換えることによって第一種の体と一対一に対応させられることが重要である。そこで以下では、\emph{第一種の体}、すなわち $n$ \emph{個の代数的に独立な関数をもつ体}に限って考える。この対応により、結果は一般にも成り立つ。

問題は三つの基底概念、すなわち\emph{有理基底、最小基底、整基底}のまわりに集まる。

\textbf{1.} \protect\Example{84}「\emph{有理基底}」とは、その体の有限個の関数であって、体のすべての関数が、与えられた係数領域からの係数を用いて、それら有限個の関数の\emph{有理的結合}として表されるものをいう。簡単な考察によって、任意の有理関数体について有理基底の存在が示される。\emph{一つの}不定元の場合には、この考察は E. Steinitz の前掲論文にも見られる。例えば Lagrange \NFolio{5}{317}の定理によれば、基本対称関数と群に属する一つの関数は、先に述べた Lagrange の種領域の有理基底をなす。

\textbf{2.} 任意の有理基底は、（第一種の体に対して）\emph{少なくとも} $n$ 個の関数を含まなければならない。\emph{ちょうど} $n$ 個の関数を含むならば、それらは代数的に独立でなければならず、そのような基底を「\emph{最小基底}」と呼ぶ。最小基底の存在問題は、Lüroth, Castelnuovo, Enriques の定理によって部分的に答えられる。\srcfn{1)}{J. Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9, 1875. --- G. Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44, 1893. --- F. Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. 第 21 巻, 1912 年 1 月 21 日.} それらによれば、\emph{一つの}不定元の体には常に最小基底が存在する。すなわち、その体の Lüroth 関数であり、これは一次分数変換を除いて一意に定まる（Steinitz §\,24 参照）。二つの不定元の体については、係数領域の代数拡大を許すならば、そして一般にはその場合に限って、常に最小基底が存在する。これに対して三つ以上の不定元については、一般には最小基底はまったく存在しない。最小基底をもつ特殊な体を特徴づける試みは、まだ行われていない。

私は Lagrange の種領域における最小基底の問題をさらに追究した。この場合、それは次の意味をもつ。「\emph{群} $G$ \emph{に属する Lagrange の種領域が最小基底をもつならば、指定された群} $G$ \emph{をもつ方程式の}\textbf{全体}\emph{を、パラメータ表示によって有理的に構成できる。しかも、最小基底の係数領域を含む任意の数体についてそうである} --- \emph{したがって特に、この係数領域が有理数体であるならば、任意の数体についてそうである。}」

最も簡単な例は対称群である。この場合、基本対称関数は有理数係数をもつ最小基底をなす。そこからパラメータ表示として、単に不定係数をもつ方程式が得られる。これから任意の数体上の任意に多くの Affekt をもたない方程式へ移る方法は、Hilbert の既約性定理が示している。

さて、Lüroth と Castelnuovo の定理から、3 次および 4 \NFolio{5}{318}次方程式に現れるすべての群について最小基底の存在が直接に従う。同時に、この最小基底は有理数係数をもつことも分かる。したがって、\emph{任意の数体について、指定された群をもつ 3 次および 4 次方程式全体を有理的に構成できる}。巡回群および二面体群については、1 の $n$ 乗根の体を係数領域とする最小基底が存在する。さらにいくつかのメタ巡回群についても同様である。最小基底がそもそもある種の群に特有のものであるかどうかは、未決のままにしておかなければならない。

\textbf{3.} \protect\Example{47}最後の基底概念に到達するため、体の中に含まれる多項式全体を考える。「\emph{整基底}」とは、これらの多項式の有限個であって、体の任意の多項式が、与えられた係数領域からの係数を用いて、それら有限個の多項式の\emph{整有理結合}として表されるものをいう。整基底の存在問題は、例えば不変式系の有限性を特殊な場合として含むが、Hilbert の「数学の問題」\srcfn{1)}{D. Hilbert: Mathematische Probleme. パリ講演, 1900. 問題 14. Göttinger Nachr. 1900.} では、やや異なる形、すなわち相対的に整な関数の問題として提出されている。

当面、私は整基底が存在する体の一つの類だけを示すことができる。すなわち、その体が $n$ \emph{個の多項式の系を含み、それらの最高次元項の斉次終結式が零でないならば、整基底が存在する。それは、次の線型形式に対する、その体で既約な方程式のすべての} $u$ \emph{の係数によって与えられる}：\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\] \srcfntext{2)}{この既約方程式は、\emph{一つの}不定元の場合には、E. Steinitz による Lüroth の定理の証明に見られる。} とくに終結式の値が係数領域の\emph{単元}に等しいならば、表示の\emph{整係数性}も保証される。この類の体の例は Lagrange の種領域である。なぜなら基本対称関数の終結式は値 $\pm 1$ をもつからである。さらに別の例（整係数性なし）は、\emph{ただ一つ}の代数的に独立な多項式だけを含むすべての体によって与えられる。この場合、整基底は、すべての多項式を含む最小の部分体の Lüroth 関数と同一である。したがって、よく知られているように、$n$ 変数の二次形式のすべての整有理な射影不変式は、判別式の整関数である。

\NFolio{5}{319}いま述べた条件は整基底の存在に十分であるにすぎず、決して必要ではない。任意の $n$ 個の多項式の終結式が消えるにもかかわらず、あの既約方程式の係数によって与えられる整基底をもつ体は、容易に構成できる。最も一般の場合にも、あの方程式の係数が整基底を与えるのではないか、という問題が生じる。

\PaperStart{6}{1915}{有理関数の体と系}\NFolio{6}{161}

\begin{center}
{\Large\bfseries 6. 有理関数の体と系}\par
\vspace{0.6em}
エミー・ネーター（エルランゲン）\par
\vspace{1.2em}
Math. Ann. 76 (1915), 161--196 頁
\end{center}

\vspace{2em}

\protect\Example{85}本論文は、有理関数および整有理関数の任意の系に関する基底問題を扱う。ここで用いられる体論の方法により、有理関数からなる体、すなわち有理関数体\srcfn{*)}{ウィーン自然科学者会議の機会における予備的報告「Rationale Funktionenkörper」, Jahresber. d. D. Math.-Ver. 22 (1913) を参照。そこでは、問題設定と関数体に関する結果の概観が与えられている。} についてこれらの問題を解くことが本質的な部分として現れ、任意の系への結果の一般化はその帰結として得られる。

一般の系に対する基底問題のうち、これまで知られていたのは Hilbert の定理（Math. Ann. 36）によって保証される加群基底の存在だけであった。以下では、任意の系に対する有理基底の存在（§\,7）によって、有理的表示可能性の問題が完全に解決される。体の有理基底はすでに §\,4 で得られる。この有理基底の存在により、常に抽象的に定義された体または系から出発することができ、したがって、特殊な有理基底の選択だけに由来し、系そのものには由来しない困難、例えば特殊な分母や基底関数の基本点の出現を避けることができる。

体については、最小基底、すなわち代数的に独立な関数からなる有理基底の問題も扱われる（§\,6）。さらに体論の方法は、特別な有理基底、すなわちインボリューション基底\srcfn{**)}{この名称は、幾何学的解釈において、有理関数体が線型空間内の最も一般的なインボリューションを表すことによる。}（§\,5）へ導く。これは多項式からなる整域にとって特に重要となる（§\,8）。その場合、固定された分母（整域によって定まる関数の冪）をもつ表示を与える。これは、例えば不変式の典型表示という特殊な場合に知られているものである。

有理的表示可能性から、可能な限り、整有理的表示可能性、すなわち狭い意味での有限性の問題への帰結を引き出す。

これまで知られていた有限性定理はすべて、Hilbert の加群基底定理が、表示 \[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\] \NFolio{6}{162}から第二の表示 \[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k
\] が従い、ここで $B_i$ がその系に属し、かつ $F$ より低い次数をもつようなすべての系に対して有限性を保証する、という事実に基づいている。

これに対して、有理基底に関する定理と体論の方法は、まったく異なる種類の仮定のもとで有限性を推論することを可能にする。

こうして Hilbert の問題（Math. Probleme \protect\Example{50}14）への部分的な答えとして、相対的に整な関数の一類（第一種の相対的に整な領域）が得られる。これらは有限整域であり、その整基底は上に述べたインボリューション基底によって与えられる（§\,10）。さらに、Hilbert による Kronecker の代数的整数の基本系に関する定理の証明（Volle Invariantensysteme, §\,2; Math. Ann. 42）と類似に、すべての正則多項式系、すなわち基本点をもたないものへ写すことのできるすべての系は整基底をもつことが示される（§\,12）。一方、整基底をもたない非正則系は容易に指定できる。この事実の簡単な例として、次の定理を挙げられる。「一つの不定元に関する任意の無限個の多項式の系において、その系の任意の多項式が有限個の多項式の整有理結合として表されるような有限個の多項式が存在する。」さらなる例は §\,13 にある。

最後に、末尾の二つの節（§§\,14, 15）は、整係数性に関して基底定理を精密化する。

この研究の本質的な道具は §\,3 \protect\Example{3}\protect\Example{105}の転移原理である。それによれば、ここで提起されるすべての基底問題について、不定元の個数が系の代数的に独立な関数の個数と一致するような系だけを考えれば十分である。

本研究の発端は、E. Fischer 氏との会話、とくに Lagrange の種領域の最小基底に関する同氏の問いであった。これに関わる研究は、指定された群をもつ方程式の構成へ導いたが（前掲の報告「Rationale Funktionenkörper」第 2 部を参照）、それは後の公表に委ねる。

\NFolio{6}{163}本論文が最初の報告から本質的に拡張されている点は、そこでは体または特殊な整域についてだけ述べられた基底定理が、ここでは任意の系へ移されていることである。この転移は、任意の系を含む最小の体という概念によって簡単に行われる。これは整域の商体の一般化である（§\,7）。私がこの概念を形成するに至ったのは、K. Hentzelt 氏が、体の有理基底を知った後、Hilbert の加群基底を経由する迂回によって任意の系の有理基底の存在を証明できた、という事実による。また、正則系の整基底に関する定理へ私を導いたのは、整域に対して私が用いた推論が、同じ仮定を満たす任意の系にも有効であるという K. Hentzelt の指摘であった。さらに、いくつかの個別の小さな指摘も Hentzelt 氏に負っている。

最後に、一つの不定元の場合、体の有理基底と最小基底は E. Steinitz の「Algebraische Theorie der Körper」, §\,24（Crelles Journ. 137）に見られることを述べておく。そこでは係数領域は最も一般的な意味での体として仮定されている。これらのより一般的な仮定のもとで、ここに与える定理がどこまで保たれるかという問題は、以下では扱わない。いずれにせよ証明は修正を必要とする。例えば、関数行列式の理論からの手段は標数 $p$ の体では機能しないからである。

\section*{§\,1. 体 $\Kfield_{n\rho}$ と系 $\Ssys_{n\rho}$。}

以下では、$n$ 個の不定元の有理関数の系、とくに有理関数体を調べる。

$f(x_1\cdots x_n)$, $g(x_1\cdots x_n)$, \ldots{}、または略して $f(x)$, $g(x)$, \ldots{} は、常に $x_1\cdots x_n$ の有理関数を意味するものとする。これらは既約表示、すなわち分子と分母が互いに素である表示にあると仮定する。整有理関数（多項式）は大文字 \protect\Example{33}$F(x)$, $G(x)$, \ldots{} で表す。係数領域 $\Omega$ は何らかの数体と仮定され、したがってとくにすべての複素数を含んでもよい。$\Omega$ はさらに有限個のパラメータを含んでもよい。

$\Omega$ \NFolio{6}{164}からの量、したがって零次のすべての関数は、常に系に属するものと数える。

これらの取り決めのもとで、有理関数からなる体、すなわち有理関数体は抽象的に定義できる。

\emph{定義 I: \protect\Example{62}有理関数の系は、次の条件を満たすとき体と呼ばれる。}
\begin{enumerate}
\item \emph{$f(x)$ とともに、$\Omega$ からの任意の量 $c$ に対して $c\cdot f(x)$ も含む。}
\item \emph{$f(x)$ と $g(x)$ とともに、常に $f(x)+g(x)$, $f(x)\cdot g(x)$ および、$g(x)\ne0$ のとき商 $f(x):g(x)$ も含む。}\srcfn{*)}{ここで $f(x)$ と $g(x)$ は零次、すなわち $\Omega$ の量であってもよい。}
\end{enumerate}
特殊な体とは、有限個の有理関数 \[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\] を $\Omega$ に添加して得られるものであり、\[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{または}\quad
  \Omega(f_1\cdots f_k)
\] と表す。\srcfn{**)}{これらの「特殊な体」がすでにすべての体を尽くすことは §\,4 で分かる。} これら特殊な体の中には、$x_1\cdots x_n$ を $\Omega$ に添加して得られる体 \[
  \Omega(x_1\cdots x_n)
\] も含めておく。これは $\Omega$ 係数の $x_1\cdots x_n$ の有理関数全体と同一である。

さらに（E. Steinitz に従って）中間体の概念を導入する。
\begin{quote}
「体 $\Mfield$ が $\mathfrak{L}_1$ と $\mathfrak{L}_2$ の間にあるとは、それが $\mathfrak{L}_1$ を含み、かつ $\mathfrak{L}_2$ に含まれることをいう。」
\end{quote}
すると定義 I は次のようにも述べられる。

$n$ 個の不定元の有理関数体とは、$\Omega$ と $\Omega(x_1\cdots x_n)$ の間の中間体であり、少なくとも一つの関数において $n$ 個の不定元を実際に含むものである。

不定元の個数のほかに、有理関数の系にはさらに一つの特徴数、すなわち代数的に独立な関数の個数、あるいは代数的階数が、次の定義によって現れる。

\emph{定義 II: 有理関数の系が代数的階数 $\rho$ をもつとは、その系の中に代数的に独立な $\rho$ 個の関数を指定できるが、その系の任意の $(\rho+1)$ 個の関数は代数的に従属であることをいう。}\srcfn{***)}{$\rho$ 個の関数 $f_1(x)\cdots f_\rho(x)$ が代数的に独立であるとは、任意の関係 \[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad x_1\cdots x_n\text{ について恒等的に}
\] から \[
F(\lambda_1\cdots \lambda_\rho)=0\quad\lambda_1\cdots \lambda_\rho\text{ について恒等的に}.
\] が従うことをいう。反対の場合、それらは代数的に従属であると呼ばれる。}

$n$ \NFolio{6}{165}個の不定元の有理関数の（有限または無限の）系で、代数的階数 $\rho$ をもつものを、二重添字によって \[
  \Ssys_{n\rho}
\] と表す。特に \[
  \Kfield_{n\rho}
\] は、$n$ 個の不定元と代数的階数 $\rho$ をもつ体を意味する。次の不等式が成り立つ。\[
  1\leq \rho\leq n.
\]

体 $\Kfield_{nn}$ および $\Kfield_{n\rho}$ の例をさらにいくつか挙げる。

1. 体 $\Kfield_{nn}$ として、Lagrange の種領域がある。これは次のように定義できる。
\begin{quote}
「$x_1\cdots x_n$ の置換群 $G$ の置換を許す、$x_1\cdots x_n$ の有理関数（および整有理関数）全体」
\end{quote}
これらは常に対称関数の体を含み、したがって $n$ 個の代数的に独立な基本対称関数も含む。

2. 体 $\Kfield_{n\rho}$ として、射影不変式体がある。これは一つまたは複数の基本形式の有理不変式（および整有理不変式）全体から作られる。\srcfn{*)}{行列式 $1$ の変換だけを考えるのが便利である。そのとき任意個の不変式の任意の有理結合も再び変換を許し、実際に体が得られる。斉次・等重の不変式だけを取り出したものは体をなさないが、系 $\Ssys_{n\rho}$ をなす。} ここでは $\rho<n$ である。不変式の代数的に独立な個数は、常に係数の個数より小さいからである。

射影群の部分群に関する不変式体についても、対応する主張が成り立つ。

\section*{§\,2. 代数的に従属な関数に関する補題。}

この節の補題により、§\,3 で、系の代数的階数がその本来的な特徴数であることが示される。すなわち補題は、$\rho$ 個の代数的に独立な関数が代数的に独立なままでいるように、いくつかの不定元を数値によって逐次特殊化しても、それら $\rho$ 個の関数に代数的に従属な任意の関数は、恒等的に消えることも不定になることもない、ということを示す。

したがって、系 \[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\] が代数的階数 $\rho$ をもち、ここで $\rho<n$ とし、$h(x)$ を関数 (1) \NFolio{6}{166}に代数的に従属な有理関数とする。既知の定理により、(1) の関数行列の階数は $\rho$ に等しい。したがって不定元は、例えば次のように名づけられる。\[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\] ここで $G(x)$ は通常どおり、関数 (1) の共通分母を意味する。

\emph{いま数 $a$ を、積 $G(x)\cdot\Gamma(x)$ が $(x_i-a)$ で割り切れないように選ぶ}。ただし $i$ は $\rho+1,\rho+2,\ldots,n$ のいずれかとする。したがって $x_i=a$ としても、関数 (1) の共通分母は消えず、$\rho$ 個の関数 \[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\] もまた代数的に独立である。言い換えれば、系 (1) の代数的階数は、代入 $x_i=a$ のもとで保存される。

関数 (1) に関して $h(x)$ が満たす既約方程式を \[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\] とする。ただし $A_0(g_1\cdots g_\rho)$ および $A_\tau(g_1\cdots g_\rho)$ は恒等的には消えない。これを多項式の間の恒等式に移すために、\[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\] と置く。そして、$h(x)$ が既約表示にあるという仮定により、$H_1(x)$ と $H_2(x)$ は互いに素であることに注意する。(5) によって (4) は \[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\] となる。ここで $B_k$ は $G,G_i$ の斉次形式であり、非負指数 $\sigma_k$ の少なくとも一つは零でなければならない。

いま $H_1(x)$ が $(x_i-a)$ で割り切れると仮定する。すると (6) により \[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\] も $(x_i-a)$ で割り切れる。これは $G(x)$ についての仮定により排除されている。したがって $B_\tau$ の割り切れ性から \[
  A_\tau=B_\tau:G^\lambda
\] の割り切れ性も従い、関数 (3) の間に関係 $A_\tau=0$ が存在することになり、仮定された代数的独立性に反する。最後に、$H_2(x)$ は $H_1(x)$ \NFolio{6}{167}と互いに素であるから、これも $(x_i-a)$ で割り切れることはできない。\srcfn{*)}{既約表示に基づくこの最後の結論は、残りの仮定が保たれるとしても、代入 $x_i=a$, $x_k=b$ に対してはもはや可能ではない。その場合 $H_1(x)$ と $H_2(x)$ は同時に消えることがあり、商はその代入のもとで $=\frac00$ に等しい不定形となりうる。例えば \[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\] を $x_3=0$, $x_4=0$ と代入する場合である。} よって $H_1(x)$ が $(x_i-a)$ で割り切れるという仮定は矛盾に至る。同様に、$H_2(x)$ も $(x_i-a)$ で割り切れないことが示される。したがって関数 $[h(x)]_{x_i=a}=k(x)$ は、恒等的に消えることも不定になることもない。

以上の結論を、再び既約表示に置いた系 (3) と関数 $k(x)$ に適用できる。この手続きを続けることで、最終的に次の補題に到達する。

\emph{補題: 二つの系} \[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\] \emph{はいずれも代数的階数 $\rho$ をもつものとし、ここで $\rho<n$ である。例えば} \[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\] \emph{と仮定する。数} \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] \emph{は、代入} \[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\] \emph{のもとで積 $G(x)\cdot\Gamma(x)$ が消えないように、すなわち系 (1) の代数的階数が保存されるように選ばれるものとする。逐次代入} \[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\] \emph{において、関数 $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ をそれぞれ既約表示に直すものとする。これらの仮定のもとで、関数 $h^*(x_1\cdots x_\rho)$ では分子も分母も恒等的には消えず、また関数は $\frac00$ になることもない。}\srcfn{**)}{例えば前注の関数 $h(x)$ では、逐次代入により \[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\] が得られる。}

\section*{§\,3. 系 $\Ssys_{n\rho}$ の系 $\Ssys^*_{\rho\rho}$ への一対一の写像。}

\NFolio{6}{168}補題から、いくつかの不定元を数で置き換えることにより、系 $\Ssys_{n\rho}$ の系 $\Ssys^*_{\rho\rho}$ への写像が直ちに得られる。このとき代数的階数 $\rho$ は本来的な特徴数として現れる。

$\Ssys_{n\rho}$ は代数的階数 $\rho$ をもつので、$\Ssys_{n\rho}$ から $\rho$ 個の関数 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& g_1(x)\cdots g_\rho(x),
\end{array}
\] が存在し、それらは代数的に独立である。さらに、$f(x)$ が $\Ssys_{n\rho}$ からの任意の関数を表すならば、系 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1(x)\cdots g_\rho(x),\ f(x)
\end{array}
\] もまた代数的階数 $\rho$ をもち、系 (1) と (2) は補題の条件を満たす。\srcfn{*)}{必要ならば、不定元を番号づけ直す。}

したがって、数 \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] を補題に従って、系 (1) の代数的階数 $\rho$ が代入によって保存されるように定める。このことは任意に多くの仕方で可能である。そのとき \[
\begin{array}{c}
[f(x)]_{(x_n=a_n)}=f^{(n-1)}(x);\quad
[f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x);\\[0.25em]
[f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}=f^*(x_1\cdots x_\rho)
\end{array}
\] で定義される関数、すなわち \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& f^*(x_1\cdots x_\rho)
\end{array}
\] では、分子も分母も恒等的に消えることができない。

いま $f(x)$ に $\Ssys_{n\rho}$ のすべての（有限または無限個の）関数を走らせる。すべての関数 (3) 全体からなる系を考えると、それは次の性質をもつ。

1. 代数的階数 $\rho$ をもつ。実際、それは (1) から生じる関数 \[
g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\] を含み、これらは $a_n,a_{n-1},\ldots,a_{\rho+1}$ の選び方により代数的に独立である。したがってこの系を \[
\Ssys^*_{\rho\rho}
\] と表す。\srcfn{**)}{対応して、$f^*(x)$, $g^*(x)$, \ldots{} は、以下いつでも写像関数、すなわち $x_1\cdots x_\rho$ の関数を意味するものとする。}

2. 関数 $f(x)$ と $f^*(x)$ の対応は例外なく一対一である。

実際、$f_1(x)$ と $f_2(x)$ が $\Ssys_{n\rho}$ に属すならば、その差 \[
d(x)=f_1(x)-f_2(x)
\] も系 (1) に代数的に従属であり、さらに \[
d^*(x)=f_1^*(x)-f_2^*(x).
\] である。$d(x)$ は系 (1) とともに補題の条件を満たすので、\[
d(x)\ne0
\] から必ず \[
d^*(x)\ne0;
\] が従う。すなわち、$\Ssys_{n\rho}$ の異なる関数には、$\Ssys^*_{\rho\rho}$ の異なる関数が対応する。

3. $\Ssys^*_{\rho\rho}$ の関数の間の任意の関係 \[
F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
\quad x_1\cdots x_\rho\text{ について恒等的に}
\] から、一意に対応する $\Ssys_{n\rho}$ の関数について \[
F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
\quad x_1\cdots x_n\text{ について恒等的に}.
\] \NFolio{6}{169}が従う。なぜなら、$f_1(x),f_2(x),\ldots,f_k(x)$ とともに、これらの任意の有理結合も系 (1) に代数的に従属だからである。

さらに \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& h(x)=F\bigl(f_1(x)\cdots f_k(x)\bigr):\\
& h^*(x)=F\bigl(f_1^*(x)\cdots f_k^*(x)\bigr).
\end{array}
\] が従う。補題により、したがって \[
h(x)\ne0\quad\text{ならばまた}\quad h^*(x)\ne0;
\] である。証明終わり。

要約すれば次を得る。

\emph{定理 I: 有理関数の（有限または無限の）任意の系 $\Ssys_{n\rho}$ に対して、任意に多くの仕方で、系 $\Ssys^*_{\rho\rho}$ を一対一に対応させることができる。その際、$\Ssys^*_{\rho\rho}$ の関数間に存在するすべての関係は $\Ssys_{n\rho}$ においても保存され、また逆も成り立つ。特に (4) により、体 $\Kfield_{n\rho}$ には再び体 $\Kfield^*_{\rho\rho}$ が対応する。}

定理 I から、以後のすべての証明を簡単にする帰結を引き出す。\emph{系の関数間の有限または無限個の関係によって特徴づけられる系 $\Ssys_{n\rho}$ の性質は、写像系 $\Ssys^*_{\rho\rho}$ について成り立てば、系 $\Ssys_{n\rho}$ についても成り立つ。}

この帰結を略して「転移原理」と呼ぶ。

\NFolio{6}{170}この写像の最も簡単な例は、代数的不変式の理論によって与えられる。実際、線型変換によって、基本形式のいくつかの係数を数値的に固定し、特殊な形式に対して成り立つすべての関係が一般の場合にも成り立つようにすることが常にできる。

\section*{§\,4. 体 $\Kfield_{n\rho}$ の有理基底。}

以下の研究では、基底概念のまわりにまとめられた問題に対して、§\,3 の「転移原理」を一貫して用いる。まず体について基底の存在を証明するが、定義は一般に述べる。

\emph{定義 III: $\Ssys_{n\rho}$ の有限個の関数が有理基底と呼ばれるのは、$\Ssys_{n\rho}$ の任意の関数が、$\Omega$ からの係数を用いて、それら有限個の関数の有理結合として表されるときである。}

有理基底は $\rho$ 個の代数的に独立な関数を含まなければならない。なぜなら、有理基底から導かれる系の代数的階数は、有理基底の代数的階数に等しいからである。

まず、有理基底の存在証明が転移原理を許すことを示す。すなわち、定義 III は次のように定式化できる。

$\Ssys_{n\rho}$ の関数 \[
g_1(x),\ g_2(x),\ldots,g_k(x)
\] が有理基底をなすことと、無限個の関係 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& f(x)=\gamma\bigl(g_1(x)\cdots g_k(x)\bigr),
\end{array}
\] が満たされることは同値である。ここで $f(x)$ は $\Ssys_{n\rho}$ のすべての関数を走り、$\gamma$ は $f$ に応じて変わる $k$ 個の引数の有理関数を表す。

したがって、写像系 $\Ssys^*_{\rho\rho}$ において \[
g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\] が有理基底を与え、それにより関係 \[
f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\] が生じるならば、定理 I によって、関係 (1) は $\Ssys_{n\rho}$ に対して成り立つ。したがって、\emph{有理基底に対する転移原理}は次のようにいう。

\emph{写像系 $\Ssys^*_{\rho\rho}$ に有理基底が存在することから、もとの系 $\Ssys_{n\rho}$ の有理基底が従う。}\srcfn{*)}{転移原理は、ここで扱うすべての基底問題について同様に定式化される。}

すべての体 $\Kfield_{n\rho}$ の有理基底の存在を証明するためには、したがって体 $\Kfield^*_{\rho\rho}$ に限ればよい。ここでは E. Steinitz が用いた議論の直接の一般化が目的に至る。\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, §\,24, Crelles Journ. 137 (1909).}

\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1^*(x_1\cdots x_\rho),\ldots,g_\rho^*(x_1\cdots x_\rho)
\end{array}
\] を、$\Kfield^*_{\rho\rho}$ からの $\rho$ \NFolio{6}{171}個の代数的に独立な関数の系とする。$x_1\cdots x_\rho$ を消去すると、$\rho$ 個の関係 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& F_1\bigl(g_1^*(x)\cdots g_\rho^*(x),x_1\bigr)=0,\ldots,
F_\rho\bigl(g_1^*(x)\cdots g_\rho^*(x),x_\rho\bigr)=0,
\end{array}
\] が得られる。各関係 $F_i=0$ には不定元 $x_i$ が実際に現れる。そうでなければ、仮定に反して関数 (2) の間に代数的従属性が存在することになる。関係 (3) は \[
x_1,x_2,\ldots,x_\rho
\] が \[
\Omega\bigl(g_1^*(x)\cdots g_\rho^*(x)\bigr)
\] に関して代数的元であることをいう。したがって、$x_1\cdots x_\rho$ を添加して得られる体 \[
\Omega\bigl(g_1^*\cdots g_\rho^*;\ x_1\cdots x_\rho\bigr)=\Omega(x_1\cdots x_\rho)
\] は、$\Omega(g_1^*\cdots g_\rho^*)$ の有限代数拡大である。既知の定理\srcfn{**)}{例えば Weber, Lehrbuch d. Algebra I, §\,144（第 1 版）または §\,55（小版）を参照。} により、$\Kfield^*_{\rho\rho}$ は、$\Omega(g_1^*\cdots g_\rho^*)$ と $\Omega(x_1\cdots x_\rho)$ の間の中間体として、それ自身 $\Omega(g_1^*\cdots g_\rho^*)$ の代数拡大であり、また $\Omega(x_1\cdots x_\rho)$ は $\Kfield^*_{\rho\rho}$ の代数拡大である。したがって $\Kfield^*_{\rho\rho}$ は、$\Omega(g_1^*\cdots g_\rho^*)$ に $\Kfield^*_{\rho\rho}$ からの有限個の元を添加することによって、または適当に選ばれた\emph{一つの}関数を添加することによって得られる。すなわち \[
\Kfield^*_{\rho\rho}
=\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
=\Omega(g_1^*\cdots g_\rho^*g_0^*).
\] が成り立つ。

転移原理によって次を得る。

\emph{定理 II: 任意の体 $\Kfield_{n\rho}$ は代数的階数 $\rho$ の有理基底をもつ。有理基底は特に、高々 $\rho+1$ 個の関数を含むように選べる。}

$\Kfield_{n\rho}$ の $\rho$ 個の代数的に独立な関数からなる任意の系が $h_1(x)\cdots h_\rho(x)$ で与えられているとする。これは上の方法によって有理基底 \[
h_1(x)\cdots h_\rho(x);\ h_{\rho+1}(x)\cdots h_\sigma(x)
\] へ拡張できる。定義の性質により関係式 \[
\begin{array}{ll}
h_i(x)=\chi_i\bigl(g_1(x)\cdots g_k(x)\bigr)&(i=1,2,\ldots,\sigma),\\
g_j(x)=\psi_j\bigl(h_1(x)\cdots h_\sigma(x)\bigr)&(j=1,2,\ldots,k),
\end{array}
\] が存在する。ここで $\chi_i$、$\psi_j$ はそれぞれの引数の有理関数を表す。すなわち：

任意の一つの有理基底から、他のすべての有理基底が双有理変換によって得られる。また、

\[
h_1(x)\cdots h_\rho(x)
\] が $\Kfield_{n\rho}$ の $\rho$ 個の代数的に独立な関数からなる任意の系であるなら、$\Kfield_{n\rho}$ は \[
\Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\] 上の（有限）代数体である。

\section*{§\,5. 体 $\Kfield_{n\rho}$ のインボリューション形式とインボリューション基底。}

§\,4 \NFolio{6}{172}で構成した各有理基底には、任意に選んだ出発関数に依存するという欠点があったが、ここでは\emph{体によって一意に定まる有理基底}の存在を示す。

§\,4 により、$\Omega(x_1\cdots x_\rho)$ は $\Kfield^*_{\rho\rho}$ 上の代数体、例えば次数 $i$ の代数体であり、\[
\Kfield^*_{\rho\rho}(x_1\cdots x_\rho)=\Omega(x_1\cdots x_\rho)
\] であるから、$\Kfield^*_{\rho\rho}$ に関して代数的な元 $x_1\cdots x_\rho$ を添加することによって生じる。そこで、零点 \[
z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\] をもつ、$\Kfield^*_{\rho\rho}$ に関して既約な整関数 $\Phi^*(z,u)$ を考える。これは $z$ について $i$ 次である。さらに $\Phi^*(z,u)$ は、$[z-u(x)]$ と共役な量の積として、$z,u_1\cdots u_\rho$ に関する次数 $i$ の斉次形式であり、したがって $z^i$ の係数として $u$ に依存しない $\Kfield^*_{\rho\rho}$ の関数を含む。この最高係数を除して $1$ にすれば、既約関数 $\Phi^*(z,u)$ は一意に定まる。このように定義された斉次形式 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle \Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] を $\Kfield^*_{\rho\rho}$ の\emph{インボリューション形式}\srcfn{*)}{この名称の理由はこの節の末尾で明らかになる。$\sum'$ は、和を $z^i$ を除くすべての項にわたってとることを意味する。} という。(1) から \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \Phi(z,u)=z^i+\sum{}'g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] が $\Kfield_{n\rho}$ の\emph{インボリューション形式}として得られる。

インボリューション形式 $\Phi^*(z,u)$ の係数は、$\Kfield^*_{\rho\rho}$ の有理基底であることが分かる。すなわち関係 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\bigr)=\Kfield^*_{\rho\rho}\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{array}
\] が成り立つ。これを示すために、$\Phi^*(z,u)$ \NFolio{6}{173}は $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ に属する係数をもち、しかも $\Kfield^*_{\rho\rho}$ に関して既約であるから、なおさらこの部分体に関して既約であることに注意する。したがって $\Phi^*(z,u)$ は、$\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ に関する $u(x)$ の既約方程式を表す。これより、$\Omega(x_1\cdots x_\rho)$ は $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 上の、次数 $i$ の代数体である。$\Kfield^*_{\rho\rho}$ は $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ と $\Omega(x_1\cdots x_\rho)$ の間にあるから、次数の一致から体の一致、すなわち関係 (3) が従うことが知られている。転移原理により、$\Phi(z,u)$ の係数は対応して $\Kfield_{n\rho}$ の有理基底を与える。すなわち次を得る。

\emph{定理 III: インボリューション形式の係数は、体によって定まる有理基底、すなわちインボリューション基底をなす。体 $\Kfield_{\rho\rho}$ については、この基底は一意に定まる。}\srcfn{*)}{体 $\Kfield_{n\rho}$ については、インボリューション形式は写像に依存しうる。不定係数をもつ写像を用いれば一意性を得ることができる。}

この事実に非有理的な解釈を付け加える。これはインボリューションの幾何学的理論とのつながりを与える。

$\Phi^*(z,u)$ の一次因子への分解は、拡大体において \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \Phi^*(z,u)=(z-u_1x_1-\cdots-u_\rho x_\rho)(z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\[0.25em]
& \qquad\qquad\quad (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{array}
\] によって与えられる。(1) と比較すれば、関数 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\] は、量の行 \[
\begin{array}{@{}l@{\quad}cccc@{}}
(5)&x_1&x_2&\cdots&x_\rho\\
&x_1^{(1)}&x_2^{(1)}&\cdots&x_\rho^{(1)}\\
&\vdots&&&\\
&x_1^{(i-1)}&x_2^{(i-1)}&\cdots&x_\rho^{(i-1)}.
\end{array}
\] の基本対称関数と同一であることが分かる。したがって $\Kfield^*_{\rho\rho}$ の任意の関数は、これらの基本関数の有理結合として、量の行 (5) に関して対称であり、逆に量の行 (5) の任意の対称関数は $\Kfield^*_{\rho\rho}$ に属する。

したがって \[
f^*(x)=\frac{F^*(x)}{H^*(x)}
\] \NFolio{6}{174}が $\Kfield^*_{\rho\rho}$ のすべての関数を走るとき、無限個の関係の系 \[
\begin{array}{@{}l@{\quad}c@{}}
(6)&\displaystyle \frac{F^*(x)}{H^*(x)}=\frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=\frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})};
\end{array}
\] が存在する。要約すれば、\[
F^*(x^{(k)})H^*(x^{(l)})-F^*(x^{(l)})H^*(x^{(k)})=0\qquad\Bigl(\genfrac{}{}{0pt}{}{k}{l}=0,1,\cdots,(i-1)\Bigr);
\] である。ここで $F^*(x^{(k)})$ も $H^*(x^{(k)})$ も恒等的には消えない。これらは $F^*(x)$、$H^*(x)$ に共役であり、形式的に対称だからである。

逆に、無限個の関係 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)&F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,\qquad H^*(\xi)\ne0
\end{array}
\] を満たす任意の量の行 $\xi$ について、量の行 (5) への所属が得られる。

実際、$G^*(x)$ を $\Phi^*(z,u)$ の係数の共通分母とすると、仮定 (7) により関数 \[
G^*(\xi)\cdot\Phi^*(z,u;\xi)
\] は、$\xi$ に関しても整であり、恒等的には消えない。すなわち $\Phi^*(z,u;\xi)$ の係数は不定にならず、かつ零点 \[
z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho
\] をもつ。(7) により、したがって $\Phi^*(z,u;x)$ も零点 $z=u(\xi)$ をもつ。すなわち $\xi$ は量の行 (5) に属する。$\xi$ が共役な量の行に関する方程式系 \[
F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] を満たす場合にも、(6) により対応する主張が成り立つ。したがって、量の行 (5) は、方程式系 \[
F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] の解 $\xi$ として定義される。ここで $\frac{F^*(x)}{H^*(x)}$ は $\Kfield^*_{\rho\rho}$ のすべての関数を走る。また行 $x$ は任意の共役な行で置き換えてもよい。

幾何学的には、各行 $x$ を点と解釈すると、これは次のことを意味する。(7) の解は、$\rho$ 次元線型空間において、各々 $i$ 個の点からなる $\infty^\rho$ 個の群を表し、群の任意の点がその個々の群を一意に定める。このような点群の系を「\emph{線型空間におけるインボリューション}」と呼ぶ。\srcfn{*)}{(7) の除外された解、すなわち $F^*(\xi)=0$, $H^*(\xi)=0$ となるもの、およびインボリューション基底に対応する方程式系の除外された解は、インボリューションの基本点と呼ばれる。これには斉次化によって生じるもの、すなわち「無限遠にある」点も含まれる。}

対応して、体 $\Kfield_{n\rho}$ \NFolio{6}{175}は、曲線、曲面などからなる線型空間内のインボリューションを特徴づける。

以上により、$\Omega(x_1\cdots x_\rho)$ の $\Kfield^*_{\rho\rho}$ に関する次数 $i$ は、側条件 $H^*(\xi)\ne0$ を満たす (7) の解系の個数に等しい。これを $\Kfield^*_{\rho\rho}$ の解系と呼ぶことができる。したがって、インボリューション基底の存在を証明するために用いた議論は、次の非有理的な定式化も許す。

「$\Lsys^*$ が $\Kfield^*_{\rho\rho}$ の約体であり、体 $\Lsys^*$ のすべての解系が $\Kfield^*_{\rho\rho}$ の解系でもあるならば、$\Lsys^*$ と $\Kfield^*_{\rho\rho}$ は同一である。」

対応する命題は、転移原理により、$\Kfield_{n\rho}$ の約体 $\Lsys$ についても成り立つ。

\section*{§\,6. 体 $\Kfield_{n\rho}$ の最小基底。}

この節では既知の定理を概観する。ただし、転移原理と有理基底の存在によって可能となった拡張された定式化で述べる。

\emph{定義 IV: $\Kfield_{n\rho}$ の有理基底が最小基底と呼ばれるのは、それが最小個数 $\rho$ の関数だけを含むときであり、その場合それらは代数的に独立でなければならない。}

Lüroth, Castelnuovo, Enriques の定理\srcfn{*)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc., 第 21 巻, 1912 年 1 月 21 日.} から次の事実が得られる。

I. 任意の体 $\Kfield_{n1}$ は最小基底をもつ。それはその体の Lüroth 関数であり、一次分数変換を除いて一意に定まる。

II. 体 $\Kfield_{n2}$ については、係数領域 $\Omega$ の代数拡大を許すならば、そして一般にはその場合に限って、常に最小基底が存在する。

III. 体 $\Kfield_{n\rho}$（$\rho\ge3$）については、一般には最小基底は存在しない。最小基底をもつ特殊な体 $\Kfield_{n\rho}$ の特徴づけはまだ試みられていない。

E. Steinitz が与えた体 $\Kfield^*_{11}$ に対する Lüroth の定理の証明を簡単に示す。\srcfn{**)}{前掲論文, §\,24.}

$\Phi^*(z,u)$ を $\Kfield^*_{11}$ のインボリューション形式とし、$\psi^*(x)$ を、実際に不定元 $x$ を含む $\Phi^*(z,u)$ の任意の係数とする。すると、$\Omega(x)$ の $\Omega(\psi^*(x))$ に関する次数は、$\Omega(x)$ の $\Kfield^*_{11}$ \NFolio{6}{176}に関する次数に等しいことが分かる。そこから体の同一性が従う。さらに、$\Omega(\chi^*(x))$ が $\Omega(\psi^*(x))$ に等しいならば、$\chi^*(x)$ と $\psi^*(x)$ の相互の有理従属性は、二つの関数の一次分数従属性を意味する。

したがって、転移原理により、Lüroth の定理は次の形でも述べられる。

\emph{体 $\Kfield_{n1}$ の最小基底は、インボリューション基底の任意の一つの関数からなる。また $\Kfield_{n1}$ のインボリューション基底の任意の二つの関数は、一次分数変換によって互いに依存する。}

G. Castelnuovo は、幾何学的なインボリューション理論を用いて、有理基底が三つの関数から成る体 $\Kfield^*_{22}$ について事実 II を証明している。転移原理は係数領域 $\Omega$ の有限代数拡大のもとでも有効であるから、有理基底の存在によって、すべての体 $\Kfield_{n2}$ について証明が完結する。

III については、Enriques が三次元空間内の非有理的インボリューション、すなわち最小基底をもたない体 $\Kfield_{33}$ を構成していることを注意しておく。

\section*{§\,7. 有理関数の任意の系 $\Ssys_{n\rho}$、線型族 $\Lsys_{n\rho}$、および整域 $\Jdom_{n\rho}$。有理基底の存在。}

体 $\Kfield_{n\rho}$ の有理基底の存在から、いま、有理関数および整有理関数の任意の系に対する有理基底を導く。これらの系を、加法、乗法、除法という基本演算によって順次互いに生じる順に並べる。

I. いつものように、$\Ssys_{n\rho}$ は、$n$ 個の不定元の有理関数（または整有理関数）からなり、代数的階数 $\rho$ をもつ任意の系を表す。$\Omega$ の量も系に属するものとして数える。

II. 系 $\Lsys_{n\rho}$ が次の条件を満たすとき、これを\emph{線型族}と呼ぶ。

1. $f(x)$ とともに、$\Omega$ の任意の量 $c$ に対して $c\cdot f(x)$ も常に $\Lsys_{n\rho}$ に含まれる。

2. $f(x)$ と $g(x)$ とともに、$f(x)+g(x)$ も常に $\Lsys_{n\rho}$ に含まれる。

III. 線型族 $\Jdom_{n\rho}$ がさらに次の条件を満たすとき、これを\emph{整域}と呼ぶ。

3. $f(x)$ と $g(x)$ とともに、$f(x)\cdot g(x)$ も常に $\Jdom_{n\rho}$ に含まれる。

IV. 整域 $\Kfield_{n\rho}$ がさらに次の条件を満たすとき、これを\emph{体}と呼ぶ。

4. $f(x)$ と $g(x)$ とともに、ただし $g(x)\ne0$ のとき、商 $f(x):g(x)$ も常に $\Kfield_{n\rho}$ に含まれる。

条件 1 から 4 は、§\,1 で体について述べた条件である。\srcfn{*)}{$f(x)$ と $g(x)$ は零次、すなわち $\Omega$ の量であってもよい。}

\NFolio{6}{177}これらの領域を、以下で順次互いから導く。

a) 任意の系 $\Ssys_{n\rho}$ は、次の要請によって線型族 $\Lsys_{n\rho}$ に拡張される。

$\Lsys_{n\rho}$ は、$\Ssys_{n\rho}$ に加えて、$\Ssys_{n\rho}$ の有限個の関数によって $\Omega$ の係数で線型に表される関数 $h(x)$ のすべて、かつそのようなものだけを含む。\[
h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\] ここで $f_1(x)\cdots f_k(x)$ は $\Ssys_{n\rho}$ のすべての関数を走り、$c_1\cdots c_k$ は $\Omega$ のすべての量を走る。

実際、系の関数の有理的結合を付け加えても、系の代数的階数は保たれる。$\Lsys_{n\rho}$ は条件 1 および 2 を満たすので線型族である。さらに、$\Ssys_{n\rho}$ を含む任意の線型族は、1 と 2 によって $\Lsys_{n\rho}$ も含む。したがって $\Lsys_{n\rho}$ は $\Ssys_{n\rho}$ を含む最小の線型族である。

b) 同様に、線型族 $\Lsys_{n\rho}$ から、それを含む最小の整域 $\Jdom_{n\rho}$ が次の要請によって生じる。

$\Jdom_{n\rho}$ は、$\Lsys_{n\rho}$ に加えて、$\Lsys_{n\rho}$ の有限個の関数 $f_1(x)\cdots f_k(x)$ の、$\Omega$ 係数の\emph{整有理結合}として表される関数 $h(x)$ のすべて、かつそのようなものだけを含む。ここで $f_1(x)\cdots f_k(x)$ は $\Lsys_{n\rho}$ のすべての関数を走る。

c) 最後に、整域 $\Jdom_{n\rho}$ から、それを含む最小の体 $\Kfield_{n\rho}$ が次の要請によって生じる。すなわち、$\Kfield_{n\rho}$ は $\Jdom_{n\rho}$ に加えて、$\Jdom_{n\rho}$ の二つの関数の商として表される関数 $h(x)$ のすべて、かつそのようなものだけを含む。

三つの拡張を一つの段階にまとめると、次を得る。

\emph{任意の系 $\Ssys_{n\rho}$ は、次の要請によって、それを含む最小の体 $\Kfield_{n\rho}$ へ拡張できる。}

\emph{$\Kfield_{n\rho}$ は、$\Ssys_{n\rho}$ に加えて、$\Ssys_{n\rho}$ の有限個の関数 $f_1(x)\cdots f_k(x)$ の、$\Omega$ 係数の有理的結合として表される関数 $h(x)$ のすべて、かつそのようなものだけを含む。ここで $f_1(x)\cdots f_k(x)$ は $\Ssys_{n\rho}$ のすべての関数を走る。}

\NFolio{6}{178}この最後の事実から、任意の領域に対する有理基底の存在が直ちに従う。

$\Kfield_{n\rho}$ を $\Ssys_{n\rho}$ を含む最小の体とし、$\Kfield_{n\rho}$ の有理基底が \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\end{array}
\] で与えられているとする。$\Kfield_{n\rho}$ の定義により、関係式 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&h_1(x)=\gamma_1(g_1(x)\cdots g_\lambda(x));\quad\ldots;\quad h_\sigma(x)=\gamma_\sigma(g_\mu(x)\cdots g_\nu(x)),
\end{array}
\] が存在する。ただし $\gamma_1\cdots\gamma_\sigma$ はその引数の有理関数であり、\[
\begin{array}{@{}l@{\quad}c@{}}
(3)&g_1(x)\cdots g_\lambda(x),\ldots,g_\mu(x)\cdots g_\nu(x)
\end{array}
\] はすべて $\Ssys_{n\rho}$ に属する。関係式 (2) により、(3) も (1) と同じく $\Kfield_{n\rho}$ の有理基底を表す。また (3) の関数は $\Ssys_{n\rho}$ に属するから、これは同時に $\Ssys_{n\rho}$ の有理基底である。したがって次を得る。

\emph{定理 IV: 有理関数（または整有理関数）の任意の系 $\Ssys_{n\rho}$ は、その系の有限個の関数から成る、代数的階数 $\rho$ の有理基底をもつ。}

つぎに、特に $\Lsys_{n\rho}$ を線型族とし、\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&g_1(x)\cdots g_\rho(x),\ g_{\rho+1}(x)\cdots g_\nu(x)
\end{array}
\] を $\Lsys_{n\rho}$ の有理基底とする。例えば \[
g_1(x)\cdots g_\rho(x)
\] が代数的に独立であるとする。このとき \[
g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\] と置けば、$c_i$ を $\Omega$ の数として適当に選ぶことにより \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&g_1(x)\cdots g_\rho(x),\ g(x)
\end{array}
\] が、それを含む最小の体 $\Kfield_{n\rho}$ の有理基底となるようにできる。ところが $\Lsys_{n\rho}$ は線型族であるから、$g(x)$ は $\Lsys_{n\rho}$ に属し、(5) は $\Lsys_{n\rho}$ の有理基底を表す。すなわち、

\emph{定理 V: 有理関数（または整有理関数）の任意の線型族 $\Lsys_{n\rho}$ の有理基底、従って特に任意の整域 $\Jdom_{n\rho}$ および任意の体 $\Kfield_{n\rho}$ の有理基底は、高々 $\rho+1$ 個の関数（かつ少なくとも $\rho$ 個）を含むように選ぶことができる。}

したがって、§\,4 で体について得られた有理基底の関数個数の制限は、体が線型族であるという性質に基づく。一方、最小基底が存在する場合に $\rho$ 個の関数まで減らせることは、体のすべての仮定を用いる。

なお、§\,3 (4) によって、系およびそれを含む最小系のすべての特徴的性質は写像によって保存される。

\section*{§\,8. 多項式からなる整域 $\Jdom_{n\rho}$ のインボリューション基底。}

\NFolio{6}{179}以下の節では、元が整有理関数（多項式）である系 $\Ssys_{n\rho}$ を扱う。まず、多項式からなる整域 $\Jdom_{n\rho}$ を考える。これらの領域 $\Jdom_{n\rho}$ については、最初に割り切りの概念を定めなければならない。

$F(x),G(x)$ を $\Jdom_{n\rho}$ の二つの多項式とし、$L(x)$ をそれらの公約数、すなわち \[
F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\] が成り立つものとする。このとき $L(x)$ が\emph{$\Jdom_{n\rho}$ における公約数}であるとは、三つの多項式 $L(x),F_1(x),G_1(x)$ がすべて $\Jdom_{n\rho}$ に属すること、かつそのときに限る。

$\Jdom_{n\rho}$ の二つの多項式は、$\Jdom_{n\rho}$ における公約数をもたないとき、\emph{$\Jdom_{n\rho}$ において互いに素}であるという。

$\Kfield_{n\rho}$ を $\Jdom_{n\rho}$ を含む最小の体とする。すると定義により、$\Kfield_{n\rho}$ の任意の関数は \[
f(x)=F_1(x):F_2(x),
\] の形に表される。ここで $F_1(x),F_2(x)$ は $\Jdom_{n\rho}$ に属し、$\Jdom_{n\rho}$ において互いに素である。同様に、$\Kfield_{n\rho}$ の複数の関数は $\Jdom_{n\rho}$ 内の共通分母にそろえることができる。\[
f_1(x)=\frac{F_1(x)}{F(x)}\cdots f_k(x)=\frac{F_k(x)}{F(x)}.
\] $F(x)$ が\emph{$\Jdom_{n\rho}$ における最小共通分母}であるとは、$\Jdom_{n\rho}$ の多項式 $F(x),F_1(x),\ldots,F_k(x)$ が $\Jdom_{n\rho}$ において互いに素であること、かつそのときに限る。

このような表示は複数の仕方で可能でありうる。なぜなら $\Jdom_{n\rho}$ では、一般に既約関数への一意分解の法則が成り立たないからである。

つぎに、$\Kfield_{n\rho}$ のインボリューション基底が $\Jdom_{n\rho}$ に対してもつ意味を調べる。そのため、インボリューション形式とインボリューション基底の概念を整域へ移す。$\Kfield_{n\rho}$ のインボリューション形式を \[
\begin{gathered}
\Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] とし、$G(x)$ を $\Phi(z,u)$ の係数の $\Jdom_{n\rho}$ における最小共通分母とする。$G(x)$ を掛けると、$\Phi(z,u)$ は、係数が $\Jdom_{n\rho}$ の多項式であり、かつ $\Jdom_{n\rho}$ において互いに素である形式 $\Psi(z,u)$ へ移る。\[
\begin{gathered}
G(x)\cdot\Phi(z,u)=\Psi(z,u)=G(x)z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{gathered}
\]

\emph{$\Kfield_{n\rho}$ のインボリューション形式 $\Phi(z,u)$ に $\Jdom_{n\rho}$ の多項式を掛けることによって生じ、しかも $\Psi(z,u)$ の係数が $\Jdom_{n\rho}$ の多項式で、かつ $\Jdom_{n\rho}$ において互いに素であるような任意の形式 $\Psi(z,u)$ を、$\Jdom_{n\rho}$ のインボリューション形式と呼び、$\Psi(z,u)$ の係数を対応するインボリューション基底と呼ぶ。}

\NFolio{6}{180}$\Kfield_{n\rho}$ のインボリューション基底の意味から、$\Jdom_{n\rho}$ の任意のインボリューション基底が同時に有理基底であることはまず明らかである。さらに調べるため、写像領域 $\Jdom^*_{\rho\rho}$ を考え、それを含む最小の体 $\Kfield^*_{\rho\rho}$ に対して、\[
z=u_1x_1+\cdots+u_\rho x_\rho
\] を零点にもつ既約方程式が $\Phi^*(z,u)=0$ で与えられているとする。

§\,5 によれば、\[
\begin{gathered}
\Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] の係数は、$\Kfield^*_{\rho\rho}$ に関して共役な量の行 \[
x,\ x^{(1)}\cdots x^{(i-1)}
\] の基本対称関数を表す。$F^*(x)$ を $\Kfield^*_{\rho\rho}$ の任意の多項式とする。すると \[
F^*(x)=\frac1i\left(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\right),
\] であるから、$F^*(x)$ はこれらの量の行の整対称関数である。従って、それは基本対称関数、すなわち関数 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
\] の整有理結合として表される。いま \[
\begin{gathered}
G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)=G^*(x)z^i+
\sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] が $\Jdom^*_{\rho\rho}$ のインボリューション形式であるならば、$\Kfield^*_{\rho\rho}$ の任意の多項式、とくに $\Jdom^*_{\rho\rho}$ の任意の多項式は、商 \[
G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\] の整有理結合である。

転移原理を考慮すると、次を得る。

\emph{定理 VI: 多項式からなる任意の整域 $\Jdom_{n\rho}$ に対して、少なくとも一つの特別な有理基底、すなわちインボリューション基底が存在し、$\Jdom_{n\rho}$ のすべての多項式をこの基底の関数で有理表示するとき、分母にはただ一つの固定された関数（対応するインボリューション形式の最高係数）の冪だけが現れる。}

\section*{\protect\NFolio{6}{181}§\,9. 多項式からなる相対的に整な領域 $\Gdom_{n\rho}$。}

以下では、多項式からなる特殊な整域を考える。これは整域と体との中間段階をなす。

多項式の整域 $\Gdom_{n\rho}$ が次の条件を満たすとき、これを「相対的に整な領域」と呼ぶ。

\emph{4a) $\Gdom_{n\rho}$ は、$F(x)$ と $G(x)$ とともに、ただし $G(x)\ne0$ のとき、商 $F(x):G(x)$ を、その商が不定元について整、すなわち多項式である場合に、かつその場合に限り含む。}

まず、相対的に整な領域が、有理関数体 $\Kfield_{n\sigma}$（$\sigma\ge \rho$）の多項式全体と一致することを証明する。

$\Kfield_{n\rho}$ を $\Gdom_{n\rho}$ を含む最小の体とする。$\Kfield_{n\rho}$ の任意の関数 $f(x)$ には、$\Gdom_{n\rho}$ の二つの多項式の商としての表示 \[
f(x)=F_1(x):F_2(x),
\] がある。ここでは零次の多項式も許す。$f(x)$ が多項式になるならば、条件 4a) によって $\Gdom_{n\rho}$ に属する。また $\Gdom_{n\rho}$ はそれ以上の多項式を含むことはできないので、\emph{任意の相対的に整な領域 $\Gdom_{n\rho}$ は、それを含む最小の体の多項式全体と同一である。}

逆に、$\Kfield_{n\sigma}$ を任意の有理関数体（したがって、ある与えられた系を含む最小の体とは限らない）とし、$\mathfrak J$ を $\Kfield_{n\sigma}$ に含まれる多項式全体とする。$\mathfrak J$ は整域の条件 1, 2, 3 および条件 4a) を満たすので、相対的に整な領域である。すなわち、\emph{体 $\Kfield_{n\sigma}$ に含まれる多項式全体は相対的に整な領域 $\Gdom_{n\rho}$（$\rho\le\sigma$）をなす。}\srcfn{*)}{$\rho=0$ であってもよい。すなわち、$\Kfield_{n\sigma}$ の多項式全体が係数領域 $\Omega$ の元だけからなる場合である。}

さらに、相対的に整な領域が Hilbert の「相対的に整な関数の整域」と一致することを示す。\srcfn{**)}{D. Hilbert: Mathematische Probleme. パリ講演 1900. 問題 14 (Göttinger Nachrichten 1900).}

$\Gdom_{n\rho}$ の有理基底を \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1(x)\cdots G_k(x)
\end{array}
\] とする。条件 1, 2, 3, 4a により、(1) の多項式の任意の有理結合で、不定元について整、すなわち多項式となるものは $\Gdom_{n\rho}$ に属する。逆に、$\Gdom_{n\rho}$ の任意の多項式は、有理基底の概念により、(1) の多項式で有理的に表される。従って $\Gdom_{n\rho}$ \NFolio{6}{182}は、\emph{(1) の多項式の有理結合のうち、不定元について整、すなわち多項式であるもの全体と同一である。} こうして、特殊な有理基底から出発する Hilbert の定義が得られる。一方、われわれの定義は領域の抽象的性質だけを用いる。

相対的に整な領域については、§\,8 で一般の整域に対して与えた公約数の定義が単純になる。

$F(x),G(x)$ を $\Gdom_{n\rho}$ の二つの多項式、$L(x)$ をそれらの公約数とする。このとき $L(x)$ が\emph{$\Gdom_{n\rho}$ における公約数}であるとは、$L(x)$ が $\Gdom_{n\rho}$ に属すること、かつそのときに限る。

というのは、商 $F(x):L(x)$ および $G(x):L(x)$ の属することは条件 4a) から従うからである。

相対的に整な領域のもう一つの本質的性質は、「$\Gdom_{n\rho}$ に関して代数的に整である」という概念を、代数的数体または体 $\Omega(x_1\cdots x_n)$ の場合とまったく同様に、任意の方程式によって定義できることである。

\emph{定義 V: 量 $\xi$ が $\Gdom_{n\rho}$ に関して代数的に整である、または相対的に代数的に整であるとは、最高係数が単位で、残りの係数が $\Gdom_{n\rho}$ の多項式であるような方程式を少なくとも一つ満たすことをいう。}

実際、相対的に代数的に整な量 $\xi$ が、例えば方程式 \[
L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0
\] を満たすとする。$L(z)$ は、それを含む最小の体 $\Kfield_{n\rho}$ に関して既約な整関数 \[
M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x)
\] で割り切れる。この割り切りから、Gauss の定理の既知の拡張\srcfn{*)}{例えば J. König: Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, B. G. Teubner, 1903), 第 IX 章, §\,2, または Weber（小版）§\,20 を参照。} により、有理関数 $H_1(x)\cdots H_\mu(x)$ は $\Kfield_{n\rho}$ の多項式であり、従って $\Gdom_{n\rho}$ に属する。したがって、相対的に代数的に整な量 $\xi$ の定義は既約方程式から得られる。とくに、$\Gdom_{n\rho}$ の任意の多項式 $F(x)$ は、方程式 $z-F(x)=0$ を満たすから、$\Gdom_{n\rho}$ に関して代数的に整である。

さらに、多項式の整域 $\Jdom_{n\rho}$ に対して、それを含む最小の体の場合と同様に、それを含む最小の相対的に整な領域 $\Gdom_{n\rho}$ も次の要請で定義されることを述べておく。

$\Gdom_{n\rho}$ は、$\Jdom_{n\rho}$ に加えて、$\Jdom_{n\rho}$ の二つの多項式の商として表される多項式 $H(x)$ のすべて、かつそのようなものだけを含む。

\NFolio{6}{183}この定義からさらに次が従う。$\Jdom_{n\rho}$ の任意のインボリューション形式およびインボリューション基底から、基底のすべての多項式の $\Gdom_{n\rho}$ における公約数を、あっても一つ取り除くことにより、$\Gdom_{n\rho}$ の対応するものが得られる。

なぜなら $\Jdom_{n\rho}$ と $\Gdom_{n\rho}$ は同じ最小包含体 $\Kfield_{n\rho}$ をもつからである。また $\Jdom_{n\rho}$ の任意のインボリューション形式は、$\Kfield_{n\rho}$ のインボリューション形式に $\Jdom_{n\rho}$ の多項式を掛けることによって生じるので、$\Gdom_{n\rho}$ の係数をもつ。ただし、それらは $\Gdom_{n\rho}$ における公約数をもつことがある。\srcfn{*)}{例えば、$x_1^2$ と $x_1x_2$ のすべての整有理結合からなる整域 $\Jdom_{22}$ に対して、インボリューション形式として \[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\] が得られる。$x_1^2$ は $\Jdom_{22}$ に属し、従ってなおさらそれを含む最小の相対的に整な領域 $\Gdom_{22}$ に属し、従って $\Gdom_{22}$ における公約数であるから、$\Gdom_{22}$ のインボリューション形式として \[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\] が得られる。}

最後に、相対的に整な領域 $\Gdom_{n\rho}$ の\emph{写像領域}は、§\,7 により再び多項式の整域 $\Jdom^*_{\rho\rho}$ であるが、それ自体は必ずしも相対的に整な領域ではないことを注意する。実際、$F(x)$ と $G(x)$ が $\Gdom_{n\rho}$ の二つの多項式で、その商が多項式でなく従って $\Gdom_{n\rho}$ に属さないならば、商 $F^*(x):G^*(x)$ も $\Jdom^*_{\rho\rho}$ に属さない。しかし、この商は、いくつかの不定元を特殊化して生じるため、多項式でありうる。その場合、$\Jdom^*_{\rho\rho}$ では条件 4a) が満たされない。\srcfn{**)}{例えば $\Gdom_{32}$ を、$F=x_1^2x_2$ と $G=x_1^2(1+x_3)$ の有理結合であるすべての多項式からなるものとする。許容される特殊化 $x_3=0$ は $F^*:G^*=x_2$ を与えるが、$F:G$ は多項式でない。従って $\Jdom^*_{22}$ は相対的に整な領域ではない。}

\section*{§\,10. 第一種の相対的に整な領域とその整基底。}

§\,9（定義 V）で導入した「相対的に代数的に整」という概念により、有限整域である相対的に整な領域の一類を与えることができ、これによって D. Hilbert が提起した問題（Math. Probleme, 問題 14）に、少なくともこの類について肯定的に答えることができる。次の定義を置く。

\emph{定義 VI: $\Ssys_{n\rho}$ の有限個の多項式であって、$\Ssys_{n\rho}$ の任意の多項式が、$\Omega$ の係数を用いてそれら有限個の整有理結合として表されるものを整基底という。整基底をもつ多項式の整域を有限整域という。}

ここで考える相対的に整な領域の類、すなわちインボリューション基底が整基底であることが示される類を、次の定義に従って第一種の相対的に整な領域と呼ぶ。

\emph{定義 VII: 相対的に整な領域 $\Gdom_{n\rho}$ が第一種であるとは、その写像領域として相対的に整な領域 $\Gdom^*_{\rho\rho}$ をもち、$x_1\cdots x_\rho$ の任意の多項式（係数は $\Omega$）が $\Gdom^*_{\rho\rho}$ 上代数的に整であることをいう。}

\NFolio{6}{184}この定義により、不定元 $x_1\cdots x_\rho$、従って線型形式 $u(x)=u_1x_1+\cdots+u_\rho x_\rho$ も $\Gdom^*_{\rho\rho}$ 上代数的に整である。零点 $z=u(x)$ をもつ既約整関数、すなわちそれを含む最小の体 $\Kfield^*_{\rho\rho}$ のインボリューション形式は、従って最高係数として単位をもち、残りの係数として $\Gdom^*_{\rho\rho}$ の多項式をもつ。これは同時に $\Gdom^*_{\rho\rho}$ のインボリューション形式であり、$\Gdom^*_{\rho\rho}$ にはそれ以外のインボリューション形式は存在しない。従って転移原理により、$\Gdom_{n\rho}$ も最高係数が単位であるインボリューション形式をもつ。さらに定理 VI によれば、$\Gdom_{n\rho}$ のすべての多項式を対応するインボリューション基底で有理表示するとき、分母に現れるのはこの最高係数だけであるから、インボリューション基底は整基底になる。従って、

\emph{定理 VII. 第一種の任意の相対的に整な領域は有限整域である。その整基底は、それを特徴づける写像領域から得られるインボリューション基底で与えられる。特に、第一種の相対的に整な領域 $\Gdom_{\rho\rho}$ の整基底は、一意に定まる $\Gdom_{\rho\rho}$ のインボリューション基底によって与えられる。}

第一種の相対的に整な領域について判定条件を付け加える。$\Gdom_{n\rho}$ を第一種とし、$\Gdom_{n\rho}$ の整基底が \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& F_1(x),F_2(x),\ldots,F_k(x).
\end{array}
\] で与えられているとする。すると Hilbert の補題\srcfn{*)}{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), §\,1. そこで斉次多項式についてだけ述べられた補題は、非斉次多項式についても同様に成り立つ。} により、$\Gdom_{n\rho}$ の $\rho$ 個の代数的に独立な多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x),G_2(x),\ldots,G_\rho(x)
\end{array}
\] が存在し、(1) の多項式、従って $\Gdom_{n\rho}$ の任意の多項式は、(2) の多項式上代数的に整である。同じことは、写像領域 $\Gdom^*_{\rho\rho}$ の任意の多項式について、対応する多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\end{array}
\] に関して成り立つ。

従って定義 VII により、$x_1\rcdots x_\rho$ の任意の多項式も (3) の多項式上代数的に整である。

逆に、任意の相対的に整な領域 $\Gdom_{n\rho}$ の写像領域 $\Jdom^*_{\rho\rho}$ が、$x_1\rcdots x_\rho$ の任意の多項式を代数的に整にするような \NFolio{6}{185}$\rho$ 個の多項式 (3) を含むと仮定する。このとき $\Jdom^*_{\rho\rho}$ は相対的に整な領域 $\Gdom^*_{\rho\rho}$ になり、さらに $\Gdom^*_{\rho\rho}$、従って $\Gdom_{n\rho}$ が第一種であることを示す。

実際、$F^*(x)$ を $\Jdom^*_{\rho\rho}$ を含む最小の体 $\Kfield^*_{\rho\rho}$ の多項式とする。仮定により、それは (3) の多項式上代数的に整である。対応する $\Kfield_{n\rho}$ の関数は $\Gdom_{n\rho}$ の $\rho$ 個の多項式上代数的に整であるから、多項式 $F(x)$ であり、従って $\Gdom_{n\rho}$ に属する。したがって $F^*(x)$ は $\Jdom^*_{\rho\rho}$ に属する。よって写像領域 $\Jdom^*_{\rho\rho}$ は $\Kfield^*_{\rho\rho}$ のすべての多項式を含み、相対的に整な領域 $\Gdom^*_{\rho\rho}$ である。$\Gdom^*_{\rho\rho}$、従って $\Gdom_{n\rho}$ が第一種であることは、定義 V と VII および仮定から直ちに従う。すなわち、

\emph{第一種の相対的に整な領域 $\Gdom_{n\rho}$ は、写像領域 $\Jdom^*_{\rho\rho}$ の中に $\rho$ 個の多項式が存在し、それらの上で $x_1\rcdots x_\rho$ の任意の多項式が代数的に整である、という事実によって特徴づけられる。この仮定から、写像領域そのものが相対的に整な領域であることが従う。}\srcfn{*)}{例えば、§\,9 の末尾の注意で述べた領域 $\Gdom_{32}$ では、許容される特殊化 $x_1=1$ によって二つの多項式 $F^*=x_2$, $G^*=1+x_3$ が得られ、これらの上で $x_2,x_3$ の任意の多項式が代数的に整である。従って $\Gdom_{32}$ は第一種であり、実際 $F(x)$ と $G(x)$ を整基底にもつ。}

\section*{§\,11. 代数的に整な従属性に関する補題。}

いま、$x_1\rcdots x_\rho$ の任意の多項式が、$x_1\rcdots x_\rho$ の $\rho$ 個の多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x)
\end{array}
\] 上代数的に整であるための判定条件を与える。

特に (1) の多項式が斉次形式であるならば、(1) を消す任意の特殊な値系において、代数的に整従属なすべての形式も同時に消える。従って特に $x_1\rcdots x_\rho$ も消える。

従って、形式 (1) は \[
x_1=0,\ldots,x_\rho=0
\] 以外の値系で同時に消えることはできない。それらの終結式は零であってはならない。

\NFolio{6}{186}逆に、この条件も十分であり、次の形で非斉次多項式へ拡張できる。

\emph{補題: $x_1\rcdots x_\rho$ の任意の多項式が、$x_1\rcdots x_\rho$ の $\rho$ 個の多項式} \[
\tag{1} G_1^*(x)\rcdots G_\rho^*(x)
\] \emph{上代数的に整であるための十分条件は、これらの多項式 (1) の最高次元項} \[
H_1^*(x)\rcdots H_\rho^*(x)
\] \emph{の、$x_1\rcdots x_\rho$ に関する終結式が消えないことである。} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& \displaystyle R_0=\left[\begin{array}{c} H_1^*\rcdots H_\rho^*\\ x_1\rcdots x_\rho\end{array}\right]\ne0.
\end{array}
\] \emph{斉次形式 (1) に対しては、条件 (2) は必要である。}\srcfn{*)}{終結式論については、F. Mertens, Zur Theorie der Elimination （第 I 部、第 II 部）, Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. 第 IIa 部, 第 108 巻 (1899) を参照。J. König, Theorie d. algebr. Größen, 第 VI 章に部分的に再掲されている。}

証明のために、多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \begin{gathered}
\bar G_1^*(x)=G_1^*(x)-\lambda_1,\ldots,\bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
\bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\end{array}
\] を作る。ここで $\lambda_1\rcdots\lambda_\rho,\mu$ は不定元、$\Phi^*(x)$ は $x_1\rcdots x_\rho$ の任意の多項式である。多項式 (3) の $x_1\rcdots x_\rho,1$ に関する終結式\srcfn{**)}{すなわち、多項式 (3) を追加の不定元 $x_0$ によって、$x$ に関する次数が保たれるように斉次化したときの、$x_1\rcdots x_\rho x_0$ に関する斉次終結式である。} を \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& \displaystyle R(\lambda,\mu)=\left[\begin{array}{cc} \bar G_1^*\rcdots \bar G_\rho^*\bar\Phi^*\\ x_1\rcdots x_\rho\quad 1\end{array}\right];
\end{array}
\] と書く。これは $\lambda_1\rcdots\lambda_\rho,\mu$ の整有理関数である。F. Mertens によれば、(4) を $\mu$ の冪で展開したとき、最高係数を明示的に指定できる。\srcfn{***)}{前掲論文, §\,3（定理 I の証明）および特に §\,6（終結式 $R$ の項のうち、与えられた冪積 $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ を因子として含むもの全体の決定）。本場合には $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$ とし、$a_{\sigma\sigma}=(-\mu)$ と置く。König, 第 VI 章, §\,9 に再掲。} すなわち \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& (-1)^\tau\cdot R(\lambda,\mu)=R_0^\sigma\cdot\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\end{array}
\] を得る。ここで $A_1(\lambda)\rcdots A_\tau(\lambda)$ は、$\lambda_1\rcdots\lambda_\rho$ および多項式 (3) の係数の、整数係数の整関数を表す。この展開はまず、仮定 (2)、すなわち $R_0\ne0$ のもとでは、$R(\lambda,\mu)$ も恒等的に消えないことを示す。$x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$ に関する恒等式 \[
R(\lambda,\mu)\equiv0\pmod{\bar G_1^*(x),\ldots,\bar G_\rho^*(x),\bar\Phi^*(x)}
\] は、代入 \[
\lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x)
\] によって \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle R(G_i^*(x),\Phi^*(x))=R_0^\sigma\cdot\Phi^{*\tau}(x)+A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots\\
& \displaystyle\qquad +A_\tau(G_i(x))=0,
\end{array}
\] となる。仮定により $R_0$ は $\Omega$ の数であるから、これで補題が証明される。

\section*{§\,12. 多項式からなる正則系 $\Ssys_{n\rho}$ の整基底。}

§\,11 \NFolio{6}{187}の補題は、§\,10 の末尾の議論と合わせると、直ちに次の事実を与える。

\emph{$\Gdom_{n\rho}$ の写像領域 $\Jdom^*_{\rho\rho}$ に、最高次元項の斉次終結式が恒等的に消えない、すなわち $R_0\ne0$ となる $\rho$ 個の多項式が存在するならば、$\Gdom_{n\rho}$ は第一種であり、従ってインボリューション基底を整基底とする有限整域である。}

条件 $R_0\ne0$ は、補題によって、整基底の存在の第二の証明を可能にする。この証明は本質的には D. Hilbert によるものである。\srcfn{*)}{Über die vollen Invariantensysteme, §\,2. Hilbert の場合には、不変式体の整基底の存在が別の方法で得られていることを仮定して、その基底を Kronecker の体の代数的に整な量の基本系として解釈することだけが問題となる。} ただしこの証明では、インボリューション基底をそれとして認識することはできない。しかし、示した性質をもつすべての系 $\Ssys_{n\rho}$ に一様に適用される。

実際、$R_0\ne0$ となり、従って代数的に独立である $\Ssys^*_{\rho\rho}$ の $\rho$ 個の多項式を \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x).
\end{array}
\] とする。補題により、$x_1\rcdots x_\rho$ の任意の多項式、従って特に $\Ssys^*_{\rho\rho}$ を含む最小の体 $\Kfield^*_{\rho\rho}$ の任意の多項式は、(1) の多項式上代数的に整である。$\Ssys_{n\rho}$ における対応する多項式を \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x)\rcdots G_\rho(x),
\end{array}
\] とすれば、転移原理により、$\Ssys_{n\rho}$ を含む最小の体 $\Kfield_{n\rho}$ の任意の多項式、従って特に $\Ssys_{n\rho}$ の任意の多項式は、(2) の多項式上代数的に整である。逆に、(2) の多項式上代数的に整である $\Kfield_{n\rho}$ の任意の関数は多項式である。したがって、$\Kfield_{n\rho}$ を（§\,4 に従って）$\Omega(G_1\rcdots G_\rho)$ 上の代数体と見ると、$\Kfield_{n\rho}$ の多項式全体、すなわち相対的に整な領域 $\Gdom_{n\rho}$ \NFolio{6}{188}は、この体の代数的に整な量全体と同一である。$G(x)$ を (2) を有理基底へ補う $\Kfield_{n\rho}$ の多項式とし、$D(x)$ を $G(x)$ が $\Omega(G_1\rcdots G_\rho)$ に関して満たす次数 $k$ の既約方程式の判別式とする。すると $\Kfield_{n\rho}$ の任意の多項式、特に $\Ssys_{n\rho}$ の任意の多項式 $F(x)$ は、代数的に整な量として表示 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \displaystyle F(x)=\frac{\Gamma_1(G_i)\cdot G(x)^{k-1}+\Gamma_2(G_i)\cdot G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\end{array}
\] をもつ。

いま $F(x)$ に $\Ssys_{n\rho}$ のすべての多項式を走らせる。すると、対応する関数 $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$ からなる系に Hilbert の加群基底に関する定理 I（Math. Ann. 36）を適用することで、$\Ssys_{n\rho}$ の有限個の多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& F_1(x),F_2(x),\ldots,F_\lambda(x)
\end{array}
\] が存在し、$\Ssys_{n\rho}$ の任意の多項式が \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& F(x)=A_1(G_i)F_1(x)+A_2(G_i)\cdot F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\end{array}
\] の形に表されることが分かる。ここで $A_1\rcdots A_\lambda$ は $G_i(x)$ の多項式である。従って、多項式 (2) と (4) は $\Ssys_{n\rho}$ の整基底をなす。すなわち、

\emph{定理 VIII: 多項式系 $\Ssys_{n\rho}$ の写像系 $\Ssys^*_{\rho\rho}$ に、最高次元項の終結式が恒等的に消えない、すなわち $R_0\ne0$ となる $\rho$ 個の多項式が存在するならば、$\Ssys_{n\rho}$ は整基底をもつ。}

この定理は少し一般化できる。$R_0\ne0$ となる $\rho$ 個の多項式 (1) が、$\Ssys^*_{\rho\rho}$ を含む最小の整域 $\Jdom^*_{\rho\rho}$ に属していれば十分である。実際、定理 VIII に至る議論は、その場合にも表示 (5) が成り立つことを示す。ところで定義により、最小の包含整域 $\Jdom_{n\rho}$ の任意の多項式 $L(x)$ は、$L(x)$ に依存する有限個の $\Ssys_{n\rho}$ の多項式によって整有理的に表される。従って、$\Ssys_{n\rho}$ の $\sigma$ 個の多項式 \[
\begin{array}{@{}l@{\quad}c@{}}
(6)& K_1(x),K_2(x),\ldots,K_\sigma(x)
\end{array}
\] が存在し、多項式 $G_i(x)$ は (6) の整有理結合となる。よって (6) と (4) が整基底を与える。次の用語を導入する。

\emph{定義 VIII: 多項式の系 $\Ssys_{n\rho}$ が正則であるとは、最小包含整域の写像領域 $\Jdom^*_{\rho\rho}$ に、その最高次元項の終結式が恒等的に消えない、すなわち $R_0\ne0$ となる $\rho$ 個の多項式が存在することをいう。}

従って次を得る。

\emph{定理 IX: 多項式からなる任意の正則系 $\Ssys_{n\rho}$ は整基底をもつ。}\srcfn{*)}{整基底をもたない非正則系が存在することは、Hilbert が例によって示した（Gött. Nachr. 1891, 233 頁）。次の例はさらに簡単である。\[
\Ssys_{22}=x_1,
x_1x_2,
x_1x_2^2,
\ldots,
x_1x_2^\nu
\ldots\quad\text{以下無限に}
\] ここで整基底が存在することは、正整数 $\nu$ が存在して恒等式 \[
x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\cdots(x_1x_2^\nu)^{i_\nu}.
\qquad(\sigma=1,2,\ldots).
\] が成り立つことと同値である。すでに $\sigma=1$ について $x_1,x_2$ の次元を比較すると、指数に関する二つの条件式 \[
1=i_0+i_1+i_2+\cdots+i_\nu,
\qquad
\nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\] が得られるが、これは明らかに非負整数解をもたない。従って $\Ssys_{22}$ は整基底をもたない。}

さらに、§\,5 \NFolio{6}{189}のインボリューションの場合と同様に、正則系の幾何学的解釈を与える。そのため、そこでの (7) と同じく、方程式系 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)& L^*(x)-L^*(\xi)=0,
\end{array}
\] を考える。ここで $L^*(x)$ は $\Jdom^*_{\rho\rho}$ のすべての多項式を走る。$x_0,\xi_0$ を用いて斉次化すると、(7) は斉次形式の間の方程式系 \[
\begin{array}{@{}l@{\quad}c@{}}
(8)& \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\end{array}
\] へ移る。ここで $H^*(x)$ が $L^*(x)$ の最高次元項を表すならば、関係 \[
\begin{array}{@{}l@{\quad}c@{}}
(9)& H^*(x)\equiv M^*(x)\ \text{mod.}\ x_0.
\end{array}
\] が成り立つ。

$\Jdom^*_{\rho\rho}$ の\emph{基本点}（§\,5 の注を参照）とは、(8) の解で $x$ に依存しないもの、すなわち $x$ に共役な行とは異なるものをいう。したがって基本点とは、$\xi_1=0,\ldots,\xi_\rho=0$ とは異なる値系で、同時に \[
\xi_0^m=0,
\qquad M^*(\xi)=0
\] を満たすもの、また (9) によれば \[
\xi_0=0,
\qquad H^*(\xi)=0.
\] を満たすものである。

いま $R_0\ne0$ となる、従って共通解系をもたない $\rho$ 個の形式 $H^*(\xi)$ が存在するならば、$\Jdom^*_{\rho\rho}$ は基本点をもてない。特に、$\Ssys^*_{\rho\rho}$ が斉次形式から成る場合には、$R_0\ne0$ ならば $\Ssys^*_{\rho\rho}$ も基本点をもてない。そのような点は同時に $\Jdom^*_{\rho\rho}$ の基本点だからである。しかし逆も成り立つ。そのため、形式 \NFolio{6}{190}$H^*(x)$ 全体からなる系 $\Jdom(H^*)$ を考える。これは再び整域である。

Hilbert の加群基底に関する定理 I と Hilbert の補題（§\,10 の引用を参照）から、$\Jdom(H^*)$ の $\rho$ 個の形式が存在し、それらの消滅が $\Jdom(H^*)$ のすべての形式の消滅を帰結することが従う。もし $\Jdom^*_{\rho\rho}$ が基本点をもたなければ、これら $\rho$ 個の形式は同時に消えることができず、その終結式は $R_0\ne0$ となる。

従って、

\emph{多項式の正則系 $\Ssys_{n\rho}$ は、最小包含整域の写像領域 $\Jdom^*_{\rho\rho}$ が基本点をもたないことによって特徴づけられる。斉次形式の正則系 $\Ssys^*_{\rho\rho}$ については、系そのものがすでに基本点をもたない。}\srcfn{*)}{前の注で与えた非正則系 $\Ssys_{22}$ は基本点 \[
\xi_1:\xi_2:\xi_0=0:1:0.
\] をもつ。}

\section*{§\,13. 第一種の相対的に整な領域および正則系の例。}

1. 第一種の相対的に整な領域 $\Gdom_{nn}$ の第一の例として、\emph{$x_1\rcdots x_n$ の多項式のうち、与えられた置換群 $G$ を許すもの全体}、すなわち Lagrange の種領域の多項式全体を考える。恒等式 $x_1\rcdots x_n$ により、\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0\quad(k=1,2,\ldots,n)
\end{array}
\] は $\Gdom_{nn}$ に属する基本対称関数上代数的に整であり、従って定義 V により $\Gdom_{nn}$ 上代数的に整である。したがって $\Gdom_{nn}$ は第一種である。さらに、$\Gdom_{nn}$ は第一種の領域であり、その元が斉次形式で、かつ $n=\rho$ であるから、（§\,10 の末尾により）正則系をなす。実際、(1) によって、基本対称関数の終結式 $R_0$ は恒等的に消えない。終結式論の計算法則により、$R_0$ は $\pm1$ と計算される。$\Gdom_{nn}$ の\emph{インボリューション形式}は、$\Gdom_{nn}$ が第一種で $n=\rho$ であるため、対応する Lagrange の種領域のインボリューション形式として一意に定まる。この領域に関して $x_1\rcdots x_n$ に共役な量は群 $G$ の置換によって生じるから、このインボリューション形式は \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\end{array}
\] で与えられる。積は $G$ \NFolio{6}{191}のすべての置換にわたって取る。式 (2) は「群 $G$ の Galois 形式」を表す。従って次の事実が成り立つ。

\emph{置換群 $G$ を許す $x_1\rcdots x_n$ のすべての多項式は、群の Galois 形式の係数 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ の整有理結合である。}

2. \emph{正則系}の例として、多項式の系 $\Ssys_{n1}$、すなわち代数的に独立な多項式を一つだけ含む系を考える。

実際、$\Ssys^*_{11}$ を $\Ssys_{n1}$ の写像系とし、\[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0),
\] を $\Ssys^*_{11}$ の多項式とする。このとき \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& R_0=a_0\ne0\text{\srcfnmark{*)}}
\end{array}
\] \srcfntext{*)}{Mertens, 前掲論文, §\,5。} 従って $\Ssys_{n1}$ は定義 VIII により正則であり、したがって、

\emph{多項式の任意の系 $\Ssys_{n1}$、特に一つの不定元の無限個の多項式の任意の系は、整基底をもつ。}\srcfn{**)}{従って、整基底をもたない最も簡単な非正則系は $\Ssys_{22}$ である。そのような系が実際に存在することは、Hilbert の例および §\,12 の注で与えた例が示している。}

3. いま系 $\Ssys_{n1}$ を相対的に整な領域 $\Gdom_{n1}$ に特殊化する。これは §\,12 により正則系であるから、第一種の相対的に整な領域である。従ってその整基底はインボリューション基底で与えられ、この基底は同時に最小包含体 $\Kfield_{n1}$ のインボリューション基底でもある。しかし §\,6 により、$\Kfield_{n1}$ のインボリューション基底の任意の関数は同時に最小基底である。これを体の Lüroth 関数と呼んだ。そしてインボリューション基底の任意の関数は、この Lüroth 関数に一次分数変換によって依存する。現在の場合、Lüroth 関数は $\Gdom_{n1}$ に属するので多項式である。従って、インボリューション基底の他のすべての多項式は、この Lüroth 関数 $L(x)$ に一次分数的に依存し、かつ (3) によって代数的に整であるので、結局整かつ線型に依存する。したがってこれが整基底となる。$\Gdom^*_{11}$ のインボリューション形式は、$(u_1=1)$ と置けば \[
  \Psi^*(z)=L^*(z)-L^*(x),
\] であり、ここからも $L(x)$ が整基底として現れる。よって、

\emph{相対的に整な領域 $\Gdom_{n1}$ は第一種である。その整基底は一つの多項式、すなわち最小包含体の Lüroth 関数からなる。}

4. 相対的に整な領域 $\Gdom_{n1}$ の例として、$s$ 変数の二次形式の整有理な射影不変式を特に挙げておく。前述と一致して、それらがその形式の行列式 \NFolio{6}{192}$|a_{ik}|$ の整有理結合として表されることはよく知られている。そしてこの行列式は、対応する不変式体の Lüroth 関数でもある。

\section*{§\,14. 整係数多項式からなる系。}

得られた基底定理を、整係数性に関して精密化する。

そのため以下では、係数領域 $\Omega$ を（有限）代数的数体と仮定し、$[\Omega]$ は $\Omega$ の代数的整数全体を表すものとする。これを簡単に整数と呼ぶ。整係数多項式とは、$[\Omega]$ からの係数をもつ多項式をいう。以下では $F(x),G(x),\ldots$ は整係数多項式だけを表す。

§\,7 と同様に、整係数多項式から成るさまざまな系を考える。

整係数多項式の任意の系を整数系 $\Ssys_{n\rho}$ と呼ぶ。

整数線型族 $\Lsys_{n\rho}$ とは、$F_1(x)$ と $F_2(x)$ とともに、$[\Omega]$ の任意の整数 $c_1,c_2$ に対して $c_1F_1(x)+c_2F_2(x)$ も常に含む整数系である。

整数整域 $\Jdom_{n\rho}$ とは、$F(x)$ と $G(x)$ とともに $F(x)\cdot G(x)$ も常に含む整数線型族である。

整数相対整領域 $\Gdom_{n\rho}$ とは、$F(x)$ と $G(x)$ とともに、ただし $G(x)\ne0$ のとき、商 $F(x):G(x)$ を、それが整係数多項式である場合に、かつその場合に限って常に含む整域である。

§\,7 と同様に、整数系 $\Ssys_{n\rho}$ を含む最小の整数整域 $\Jdom_{n\rho}$ は、$\Ssys_{n\rho}$ の有限個の多項式の整数係数の整有理結合であるすべての多項式 $H(x)$ からなる。

最小の整数相対整領域 $\Gdom_{n\rho}$ は、$\Ssys_{n\rho}$ の有限個の多項式の有理結合である整係数多項式 $H(x)$ 全体からなる。

いま基底定理の転移へ進む。有理基底については、体、最小包含体、有理基底という「有理性」だけに基づく概念は何ら変化しないことに注意する。さらに、整数系 $\Ssys_{n\rho}$ の写像系 $\Ssys^*_{\rho\rho}$ \NFolio{6}{193}は、任意に多くの仕方で再び整数系として選ぶことができる。整数線型族についても、個数の制限に導く議論は有効であるから、次を得る。

\emph{定理 V$'$: 任意の整数系 $\Ssys_{n\rho}$ は有理基底をもつ。整数線型族 $\Lsys_{n\rho}$ の有理基底は、特に高々 $\rho+1$ 個の多項式を含むように選ぶことができる。}

つぎに、多項式の整域のインボリューション基底（§\,8）の類似を調べる。そのため、\emph{量の行の対称関数}に関する定理を、\emph{整係数性}に関して次の補題によって拡張しなければならない。

\emph{補題. $n$ 行の量 $(yz\cdots t)$} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1,\\
  y_2&z_2&\cdots&t_2,\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\end{array}
\] \emph{の整数係数の整対称関数は、それらのうち有限個、すなわち基本対称関数} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\end{array}
\] \emph{および関数} \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\end{array}
\] \emph{の整数係数の整関数である。ただし (3) の関数は (2) の関数上で代数的に整かつ整数的である。}

実際、$n$ 個の量 $y_1\cdots
y_n$ は $\sigma_1(y)\cdots
\sigma_n(y)$ 上で代数的に整かつ整数的であり、同じ主張が $z_1\cdots
z_n$ と $\sigma_1(z)\cdots
\sigma_n(z)$ について、また以後同様に成り立つ。従って、(1) の量の行の対称関数の体は、(2) の関数によって定まる体上の代数体をなし、この体の代数的に整かつ整数的な量は、(1) の量の行の整数係数の整対称関数と一致する。従って (3) を Kronecker の基本系として取れば、補題が証明される。

いま $\Jdom_{n\rho}$ を整数整域、$\Jdom^*_{\rho\rho}$ を整数写像領域とし、\[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\] を $\Jdom^*_{\rho\rho}$ のインボリューション形式とする。ここで $G^*(x)$ は零次元、すなわち $[\Omega]$ の数であってもよい。関数 (2) に対応する基本対称関数は、このとき商 \NFolio{6}{194}\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\end{array}
\] のうちのあるものによって与えられる。補題により、関数 (3) は (2) 上で代数的に整かつ整数的に依存するから、(3) に対応する $\Kfield^*_{\rho\rho}$ の関数は、代数的整数係数をもつ多項式に対する Gauss の定理の拡張により、\[
\begin{array}{@{}l@{\quad}c@{}}
(5)&
  K_\lambda^*(x):(G^*(x))^\sigma,
\end{array}
\] で与えられる。ここで $K_\lambda^*(x)$ は $\Kfield^*_{\rho\rho}$ の整係数多項式である。したがって、相対整領域の場合には $K_\lambda^*(x)$ は領域に属し、一般には $\Jdom^*_{\rho\rho}$ の多項式の商である。

いま $F^*(x)$ を $\Jdom^*_{\rho\rho}$ の任意の整係数多項式とすると、\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr)
\] であるから、$i\cdot F^*(x)$ は量の行 $x,x^{(1)},\ldots,x^{(i-1)}$ の整数係数の整対称関数となる。

従って、補題と転移原理により、次を得る。

\emph{定理 VI$'$: 整数整域 $\Jdom_{n\rho}$ については、各インボリューション形式が特別な有理基底を定め、$\Jdom_{n\rho}$ の任意の多項式 $F(x)$ は表示} \[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\] \emph{をもつ。ここで $\Gamma$ は整数係数の整関数を表す。整数相対整領域 $\Gdom_{n\rho}$ で、写像領域が整数相対整領域 $\Gdom^*_{\rho\rho}$ である場合には、分母 $H(x)$ は対応するインボリューション形式の最高係数によって与えられる。}

\section*{§\,15. 第一種の整数相対整領域と正則系。}

整数系については、整基底の代わりに整数整基底が用いられる。すなわち、系の有限個の整係数多項式であって、系の任意の整係数多項式がそれら有限個の整数係数の整結合として表されるものをいう。

整数整基底に関する定理は、本質的に先の定理と平行であり、証明だけがわずかに変更を要する。

まず、定義 V（§\,9）は直接に移される。

\NFolio{6}{195}\emph{定義 V$'$: 量 $\xi$ が整数相対整領域 $\Gdom_{n\rho}$ に関して代数的に整かつ整数的であるとは、最高係数が $[\Omega]$ の単元で、残りの多項式が $\Gdom_{n\rho}$ に属するような方程式を少なくとも一つ満たすことをいう。}

代数的整数係数をもつ多項式に対する Gauss の定理の拡張により、§\,9 と同様、この定義は既約方程式から得られる。

定義 V$'$ から、さらに定義 VII の転移が得られる。

\emph{定義 VII$'$: 整数相対整領域 $\Gdom_{n\rho}$ が第一種であるとは、その写像領域として相対整領域 $\Gdom^*_{\rho\rho}$ をもち、$x_1\rcdots x_\rho$ の任意の整係数多項式が $\Gdom^*_{\rho\rho}$ 上で代数的に整かつ整数的であることをいう。}

これら第一種の領域の有限性を示すため、まず §\,10 と同じく、定義からインボリューション形式の最高係数が $[\Omega]$ の単元であることに注意する。

定理 VI$'$（§\,14）により、$\Gdom_{n\rho}$ の任意の多項式 $F(x)$ はしたがって表示 \[
  F(x)=\frac{\Gamma(H_1(x)\rcdots H_\sigma(x))}{i}.
\] をもつ。ここで、整係数多項式 $\Gamma(H_1\rcdots H_\sigma)$ からなる系に、Hilbert の整数加群基底に関する定理 II（Math. Ann. 36）を、もともとは有理整数係数について述べられていたものを、代数的整係数多項式への拡張として適用する。\srcfn{*)}{$w_1\rcdots w_k$ が $\Omega$ の代数的整数の基本系を表すとし、\[
  \Gamma(H_1\rcdots H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\] と置くならば、$\Gamma_1(H)\rcdots \Gamma_k(H)$ は有理整数係数をもつ。形式 $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ からなる系に定理 II を適用すれば、この拡張の妥当性が直ちに示される。} これにより整数整基底の存在が従う。すなわち、

\emph{定理 VII$'$: 第一種の任意の整数相対整領域は整数整基底をもつ。}

さらに正則系の定義を移す。

\emph{定義 VIII$'$: 整数系 $\Ssys_{n\rho}$ が整数正則であるとは、最小包含整数整域の写像領域 $\Jdom^*_{\rho\rho}$ に、最高次元項の終結式が $[\Omega]$ の単元である、すなわち $R_0=\eps$ となる $\rho$ 個の多項式が存在することをいう。}

整基底の存在証明を移すため、§\,11 \NFolio{6}{196}の補題が次のより鋭い形を許すことに注意する。この形は、§\,11 の式 (5), (6) と、$A_1(\lambda)\rcdots A_\tau(\lambda)$ が $\lambda_1\rcdots\lambda_\rho$ の整数係数の整関数であることから従う。

\emph{$x_1\rcdots x_\rho$ の任意の整係数多項式が、$\rho$ 個の整係数多項式上で代数的に整かつ整数的に依存するための十分条件は、それらの多項式の最高次元項の終結式が $[\Omega]$ の単元、すなわち $R_0=\eps$ であることである。}

この補題から、§\,12 とまったく同じように、整数正則系の任意の多項式 $F(x)$ について §\,12 の表示 (3) が従う。ただし今は $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$ は $G_i$ の整係数多項式である。さらに §\,12 と同様に、Hilbert の定理 II（Math. Ann. 36）を代数的整係数多項式への拡張として適用し、最小包含整数整域の定義を用いれば、整数整基底の存在が得られる。すなわち、

\emph{定理 IX$'$: 任意の整数正則系は整数整基底をもつ。}

第一種の整数相対整領域の例として、§\,13 の例 1 と同様に、Lagrange の種領域の整係数多項式全体 $\Gdom_{nn}$ を挙げる。$\Gdom_{nn}$ が整数の第一種であることは恒等式 \[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\] から従う。また基本対称関数の終結式は値 $\pm1$ をもつので、$\Gdom_{nn}$ は整数正則系でもある。

さらにもう一つの例は、§\,14 の補題によって、$n$ 行の量の整数係数の整対称関数全体によって与えられる。

Erlangen, 1914 年 5 月.

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}
\providecommand{\NoetherSrcNote}[2]{\textsuperscript{#1}\RecordCall\begingroup\NoetherNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{#1}~#2}\endgroup}

\PaperStart{7}{1916}{有限群の不変式の有限性定理}\NFolio{7}{89}
\setcounter{footnote}{0}
\section*{7. \protect\Example{19}有限群の不変式の有限性定理}
\begin{center}
Math. Ann. 77 (1916), 89--92 頁
\end{center}

\begin{center}
{\Large 有限群の不変式の有限性定理}\par
\vspace{1.2em}
著者\par
\vspace{0.8em}
{\scshape エミー・ネーター} エルランゲン
\end{center}

以下では、\emph{有限}群の不変式について、完全に初等的な有限性の証明を与える。この証明は対称関数の理論だけに基づくものであり、同時に\emph{完全系を実際に指定する}。他方、Hilbert の加群基底定理（Ann. \protect\Example{67}36）に基づく通常の証明は、存在証明にすぎない。\NoetherSrcNote{*)}{例えば Weber, Lehrbuch der Algebra (第 2 版), 第 2 巻, §\,57 を参照。}

有限群 $\Hgrp$ は、行列式が 0 でない $h$ 個の線型変換 $A_1\cdots A_h$ から成るものとする。ここで $A_k$ は線型変換 \[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] すなわち略記して $(x^{(k)})=A_k(x)$ を表す。したがって群 $\Hgrp$ は、成分 $x_1\cdots x_n$ をもつ行 $(x)$ を、成分 $x_1^{(k)}\cdots x_n^{(k)}$ をもつ行 $(x^{(k)})$ へ移す。恒等変換は $A_1\cdots A_h$ の中に含まれていなければならないから、行 $(x)$ 自身も行 \protect\Example{35}$(x^{(k)})$ の中に含まれる。群の整有理（絶対）不変式とは、$x_1\cdots x_n$ の整有理関数であって、$A_1\cdots A_h$ の適用のもとで恒等的に変化しないものをいう。このような不変式 $f(x)$ に対しては、したがって \srcdisplay{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(k)})=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
} が成り立つ。

1. 式 (1) は、$f(x)$ が数量行 $(x^{(1)})\cdots(x^{(h)})$ の整有理\emph{対称}関数であることをいう。しかも各項 $f(x^{(k)})$ は\emph{ただ一つの}行 $(x^{(k)})$ だけを含むから、これは通常\emph{一形式}の場合と呼ばれる最も単純な場合である。数量\emph{行}の対称関数に関する既知の定理\NoetherSrcNote{*)}{2. への注を参照。} によって、$f(x)$ \NFolio{7}{90}は、これらの行の基本対称関数、すなわち「Galois リゾルベント」 \[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n}
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+\cdots+\alpha_n=h)\\
\alpha\ne h
\end{array}\right)
\] の係数 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ によって整有理的に表される。ここで $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ は、$x$ について次数 $\alpha_1+\cdots+\alpha_n$ の不変式である。したがって次が証明された。

\emph{Galois リゾルベントの係数 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ は群の不変式の完全系をなし、すべての不変式はこの有限個の不変式によって整有理的に表される。}

2. (1) から出発して、次の、なおいっそう初等的な考察を行うこともできる。\NoetherSrcNote{**)}{これは、上で述べた\emph{一形式}の場合における数量行の対称関数の定理の証明に相当する。} 同時にこれは第二の完全系へ導く。次のように置く。\[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\] ここで $a,b,\cdots,c$ は定数を表す。すると (1) から \[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\] を得る。したがって、すべての不変式は特殊な不変式 \[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
\] から整かつ線型に構成できるので、これら特殊な不変式について主張を証明すれば足りる。ところが、数値因子を別にすれば、$J_{\mu_1\cdots\mu_n}$ は式 \[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\] における $u_1^{\mu_1}\cdots u_n^{\mu_n}$ の係数である。ただし $\mu=\mu_1+\cdots+\mu_n$ であり、この式は $h$ 個の線型形式 \[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}
\] の $\mu$ 番目の冪和である。無限に多くの冪和 $S_\mu$ \NFolio{7}{91}は \[
  S_1,S_2,\cdots,S_h,
\] の整有理結合であり、その係数は不変式 \[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h)
\] によって与えられることが知られている。こうして第二の完全系が得られる。

\emph{群の不変式の完全系は、$\mu_1+\cdots+\mu_n\leqq h$ を満たすすべての不変式 $J_{\mu_1\cdots\mu_n}$ によって与えられる。ただし $h$ \protect\Example{73}は群の位数を表す。}

1. との関係は、冪和 $S_1\cdots S_h$ \protect\Example{98}を $\xi_1\cdots\xi_h$ の基本対称関数で置き換えられることに注意すれば得られる。これにより、そこで与えた $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ の完全系に至る。両方の結果から、\emph{すべての不変式は、$x$ に関する次数が群の位数 $h$ を超えないものによって整有理的に表される}ことが分かる。

3. いま証明したことから、有理表示に関する帰結が引き出される。任意の\emph{有理}絶対不変式は、分子および分母に、群に関する分母の共役を掛ければただちに分かるように、必ずしも互いに素とは限らない二つの整有理絶対不変式の商として表せる。したがって、\emph{任意の有理絶対不変式は Galois リゾルベント $\Phi(z,u)$ の係数 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ \protect\Example{29}によって有理的に表される}。この定理は、有限性定理を経由しなくてもいくつかの方法で容易に証明できる。これはすでに Weber II, §\,58 に述べられている。\NoetherSrcNote{*)}{ただし、そこで与えられた証明は正しくない。式 (7) の関数 $\Psi(t)$ が不変式を係数にもつことは示されているが、それらの不変式が $\Phi(t)$ の係数によって有理的に表されることは示されていない。この欠陥は、$x_i^{(k)}$ を $\xi_k$ によって表す際に、Lagrange の補間公式ではなく既知の微分手続きを用いれば避けられる。これは、恒等式 $\Phi(-\xi_k,u)=0$ をすべての $u$ について微分して得られる関係である：\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\] したがって、各有理関数 $\omega(x)$ に対しては、Weber の式 (7), (8) の代わりに次の式を置かなければならない：\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
\omega\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)_{z=-\xi_k},
\] これは $\Phi(z,u)$ の係数だけを含み、不変式 $\omega(x)$ について全ての $k$ にわたり和を取れば、求める表示を与える。}

4. \NFolio{7}{92}最後に、ここで得られた結果は、私の論文「Körper und Systeme rationaler Funktionen」\NoetherSrcNote{*)}{Math. Ann. 76, 161 頁 (1915).} に暗に含まれていることを述べておく。より正確には、1. で与えた完全系は定理 VI および VII に含まれており、この有限性定理に依存しない有理表示の証明は定理 III に含まれている。\NoetherSrcNote{**)}{\emph{相対}不変式については、定理 VIII および IX に、通常のものとは異なる基礎にもとづく有限性の証明が含まれているが、これもまた存在証明にすぎない。その理由は、相対不変式が体をなさないからである。} しかし現在の特殊な場合には、一般理論に比べて証明の道筋も結果もかなり簡単になる。有限群の不変式へ一般的研究を適用することへ私を導いたのは E. Fischer との会話であり、実質的には、2. で与えた証明（一般の場合にはそこに現れる完全系は有理的に定義できない）および 3. への注も彼に由来する。

Erlangen, 1915 年 5 月。

\PaperStart{8}{1916}{任意個数の基本形式からなる系の不変式の整有理表示について}\NFolio{8}{93}
\section*{8. \protect\Example{32}任意個数の基本形式からなる系の不変式の整有理表示について}
\begin{center}
Math. Ann. 77 (1916), 93--102 頁
\end{center}

\begin{center}
{\Large 任意個数の基本形式からなる系の\\
不変式の整有理表示について}\par
\vspace{1.2em}
著者\par
\vspace{0.8em}
{\scshape エミー・ネーター} エルランゲン
\end{center}

Schwarz 記念論文集への寄稿「Über die Invarianten eines Systems von beliebig vielen Grundformen」の末尾で、D. Hilbert は次の予想を述べている。\emph{これらの不変式は、有限個の不変式からなる系 $(J,PJ)$ によって整有理的に表される}、というものである。ここで $J$ は線型独立な基本形式の不変式の完全系を表し、不変式 $PJ$ は $J$ から極化過程によって生じる。

以下 I で、この予想が実際に正しいことを示す。それは、\emph{各々 $n$ 個の変数からなる任意に多くの行の形式は、固定された $n$ 行だけを含み、しかも自らはもとの形式から極化過程によって導かれる形式の極形式の和として表される}、という還元定理の単純な帰結である。この還元定理は、F. Mertens が初めて定式化した特殊な場合であり、A. Capelli、F. Mertens、J. Deruyts が与えた、Clebsch--Gordan の級数展開を各々 $n$ 変数からなる任意に多くの行の形式へ一般化したものの特殊な場合である。この一般化は、微分過程の形式的変換によって証明される。\NoetherSrcNote{*)}{F. Mertens: 「Über eine Formel der Determinantentheorie.」 (式 5), Sitzb. d. Ak. d. Wiss. Wien, 第 91 巻, 第 II 部 (1885), さらに詳しく（応用を含めて）: 「Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten」. Monatsh. f. Math. u. Phys. 第 4 年 (1893). Capelli のいくつかの証明（1882 年以降）については、例えば Math. Ann. 37、または自筆版 「Lezioni sulla teoria delle forme algebriche」 (1902) を参照。J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

II では、還元定理を、形式の線型族の同値性に関する問題として扱うことにより、より概念的な証明も与える。この見方、また用いられる考察の本質的な一部は、「Über algebraische Modulsysteme」\NoetherSrcNote{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, §\,1--4, J. f. M. 140 (1911).} という論文、およびそれに続く E. Fischer の未公刊の定理から取ったものであり、彼はその使用を好意的に許してくれた。

最後に III では、対応する考察が最も一般的な級数展開にも導くことを示す。

\subsection*{I.}
$\theta$ \NFolio{8}{94}を、$N>n$ 個の各行 \[
  A_1,A_2,\ldots,A_N
\] に関して斉次な形式とする。一般に行 $A_k$ は $n$ 個の成分 \[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}
\] から成る。$\theta$ の係数は不定元でもよいし、与えられた有理性領域の量でもよい。さらに $P$ は、極化過程 \[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\] の、\emph{有理}数係数をもつ整有理関数を表すものとする。積 $P_{hk}P_{ij}\theta$ は、$P_{ij}\theta$ に $P_{hk}$ を適用することとして理解される。

いま述べた\emph{還元定理}は、恒等式 \begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation} によって与えられる。ここで形式 $Z$ は行 \[
  A_1,A_2,\ldots,A_n
\] だけを含み、$\theta$ から極化過程 $P$ によって導かれる。

次に、同じ次数かつ同じ変数の数をもつ $N$ 個の形式 \[
  F_1,F_2,\ldots,F_N,
\] から成る基本形式の系 $(F)$ を考える。その係数をそれぞれ $N$ 個の行 \[
  A_1,A_2,\ldots,A_N
\] として取る。$F_1,\ldots,F_n$ の、有限個の不変式から成る完全系を $(J)$ と書き、$F_1,\ldots,F_n$ の任意の不変式が $(J)$ の不変式によって整有理的に表されるものとする。\emph{証明すべき Hilbert の予想は、$F_1,\ldots,F_N$ の同時不変式 $S$ に対し、完全系が有限個の不変式 $(J,PJ)$ によって与えられるというものである。ここで $PJ$ は、極化過程 $P$ によって $J$ から導かれるすべての不変式を表す。}

\NFolio{8}{95}実際、$(F)$ の有理数係数をもつ任意の同時不変式 $S$ は、$N$ 個の各行 $A_1,\ldots,A_N$ に関して斉次な形式であり、係数は有理数であるから、恒等式 (1) をこれに適用できる。極化過程 $P$ を $S$ に適用しても再び不変式が得られることは知られているので、形式 $Z$ も不変式である。すなわち、それらは行 $A_1,
\ldots,A_n$ だけを含むから、$F_1,
\ldots,F_n$ の同時不変式である。したがって仮定により、それらは不変式 $(J)$ の整有理関数である。よって恒等式 (1) は \[
  S=\sum PY
\] となる。ここで $Y$ は不変式 $(J)$ の冪積を表す。ところが $P$ の定義により、$Y$ に対する過程 $P$ の実際の実行は、単純な極化操作 $P_{hk}$ を有限回反復して逐次実行することにほかならず、積の微分法則によって、不変式 $(J)$ と $(PJ)$ の積の和へ導く。同じことは、$(J)$ と $(PJ)$ からなる積に $P_{hk}$ を適用する場合にも成り立つ。したがって $PY$ も $(J,PJ)$ の整有理結合だけを与える。\emph{これによって、すべての不変式 $S$ が $(J,PJ)$ によって整有理的に表されることが証明された。}

\subsection*{II.}
還元定理を証明する前に、形式の線型族についていくつかの事実を思い出す。$K$ 上の\emph{形式の線型族}とは、同じ次元をもつ形式の系であり、$\theta_1$ と $\theta_2$ を含めば常に $c_1\theta_1+c_2\theta_2$ も含むという意味で完全なものをいう。ここで $c_1,c_2$ は所定の有理性領域 $K$ の量であり、$K$ は $\theta$ たちの係数領域を含むものとする。これらの形式の中には、常に有限個、たとえば $\rho$ 個、$K$ 上線型独立なものがあり、任意の $\rho+1$ 個の形式は $K$ からの係数をもつ線型関係を満たす。この族は $K$ に関して\emph{階数 $\rho$} をもつ。\NoetherSrcNote{*)}{より一般の形式の線型族、すなわち階数が有限である必要のないものは、同じ次元という制限を外すか、または $K$ が $\theta$ たちの係数領域を含むという制限を外すことによって得られる。} 以下では、$\mathfrak L$ と $\mathfrak T$ が $K$ 上の同じ階数 $\rho$ の二つの線型族で、$\mathfrak T$ が $\mathfrak L$ の部分族であるなら、$\mathfrak L$ と $\mathfrak T$ は同一（同値）である、という容易に分かる\emph{事実}を用いる。

これを準備として、還元定理へ進む。I の恒等式 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} は、同じ極化過程 $P$ \NFolio{8}{96}を両辺に適用すると、$P\theta$ についての類似の恒等式へ移る。したがって還元定理は、同時に、$\theta$ の\emph{すべての}極形式を特殊な極形式 $PZ$ の和で表示することを与える。逆に、これら特殊な極形式はもちろんすべての極形式の中に含まれるから、\emph{還元定理はこれら二つの線型族の同値性を主張している}。とくに、\emph{各々の}行において $\theta$ と同じ次元をもつ形式からなる部分族の同値性も主張している。この同値性を証明するために、形式 $Z$ によって定まる中間の族を挿入する。簡単のため、\emph{まず三つの二元行 $(N=3,n=2)$ の場合について証明}を与え、その後、平行に進む一般証明を短く示す。

そこで、$\theta(x,y,z)$ がそれぞれ行 \[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\] について次元 $\alpha,\beta,p$ をもつとする。まず $\theta$ の係数は不定元 $a$（または有理数）とする。次の三つの形式の線型族を考える。

1. 族 $\mathfrak L$ は、$\theta$ から極化過程 $P$ によって生じ、個々の行 $x,y,z$ において $\theta$ と同じ次元をもつすべての形式 $f(x,y,z)$ から成る。とくに $\mathfrak L$ は $\theta$ を含む。$f(x,y,z)$ を $x,y,z$ および不定元 $a$ の形式と見るなら、係数領域は有理数体 $R$ である。$K$ としても $R$ を取らねばならない。なぜなら、$c_1,c_2$ が有理数である場合にのみ、$c_1P_1+c_2P_2$ も再び過程 $P$ になるからである。$\mathfrak L$ の $R$ に関する階数を $\rho$ とする。

2. 族 $\mathfrak S$ は、\[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\] によって定義されるすべての形式 $g(\lambda;x,y)$ から成る。あるいは極化過程で表せば、\[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p
\end{aligned}
\] ただし \[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\] \srcfntext{*)}{I と同じく、\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\] したがってとくに \[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2};
\] \[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]} したがって $g_i(xy)$ は恒等式 (1) の形式 $Z$ を与える。$g$ \NFolio{8}{97}は $x,y,\lambda$ および不定元 $a$ に関する有理数係数の形式である。$\mathfrak S$ の $R$ に関する階数を $\sigma$ とする。

3. 族 $\mathfrak T$ は、$\mathfrak S$ が $\mathfrak L$ から得られるのと同じ仕方で、逆の極化過程によって $\mathfrak S$ から得られる。$\mathfrak T$ の形式 $h$ は \[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\] により定義される。ここで 2. により \[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\] 個々の $h_i$、したがって $h$ も、形式 $PZ$ およびその和である。$\mathfrak T$ の $R$ に関する階数を $\tau$ とする。

$\mathfrak T$ の形式 $h(x,y,z)$ の構成が示すように、これらの形式は $\theta$ から極化過程 $P$ によって生じ、行 $x,y,z$ において個々に $\theta$ と同じ次元をもつ。したがって\emph{族 $\mathfrak T$ は $\mathfrak L$ の部分族をなす}。上で述べた\emph{事実}により、同値性の証明のために残るのは階数の等しさを証明することだけである。この証明では、$f(xyz)$ の特殊な構造、すなわちそれらが同一の形式 $\theta$ の極形式であることは、もはや用いない。

\emph{a) $\mathfrak L$ と $\mathfrak S$ の階数を比較するために、補題 a) を用いる：$f(x,y,\lambda_1x+\lambda_2y)=0$ からは、必然的に $f(x,y,z)=0$ が従う。}これは、三つの二元行のあいだの恒等関係 \[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{ここで }(xy)=(x_1y_2-x_2y_1)\cdots,
\] からただちに従う。この関係は \[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\] を含意する。したがって $f(x,y,\lambda_1x+\lambda_2y)=0$（$\lambda$ について恒等的）から、代入 $\lambda_1=(zy)$, $\lambda_2=(xz)$ により、かつ $(xy)\ne0$ であることから、必然的に $f(x,y,z)=0$ が従う。

この補題により、\emph{$\mathfrak S$ の形式と $\mathfrak L$ の形式との間には一対一対応がある}。実際、\[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy);\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\] からは、必然的に \[
  f_1(xyz)=f_2(xyz).
\] が従う。さらに、\emph{$\mathfrak S$ における任意の関係は、$\mathfrak L$ における一意に対応する形式のあいだにも保たれる（また逆も成り立つ）}。なぜなら、\[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\] から、補題により必然的に \[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\] が従うからである。\emph{これにより $\mathfrak L$ と $\mathfrak S$ の階数の等しさ、すなわち $\rho=\sigma$ が証明された。}

\emph{b) $\mathfrak S$ と $\mathfrak T$ の階数を比較するために、対応する補題 b) を用いる：$h(x,y,z)=0$ からは、必然的に $g(\lambda;xy)=0$ \NFolio{8}{98}が従う。}証明のため、3. により $h(x,y,z)=0$ は、個々の冪積 \[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p)
\] の消滅と同値であることに注意する。さらに微分すれば、冪積 \[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\] もまた消滅する。したがって、これらの冪積の任意の線型結合が消滅し、それゆえ任意の形式 \[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\] も消滅する。とくに \[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\] となるように $f$ を選べば、さらに \[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\] を得る。あるいは、もし \[
  g(\lambda,xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\] で、$G_i$ が不定元 $a$ に関する有理数係数の線型形式であるなら、\[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0
\] したがって $g(\lambda;xy)=0$ となる。

補題 b) から、a) とまったく同様に、\emph{$\mathfrak S$ と $\mathfrak T$ の階数は等しい；$\sigma=\tau$}ことが従う。

したがって a) と b) により $\rho=\tau$ であり、従って、$\mathfrak T$ は $\mathfrak L$ の部分族であるから、これら二つの線型族の同値性が証明された。よって $\mathfrak L$ の任意の形式、とくに $\theta$ は、$\rho$ 個の線型独立な形式 $h(x,y,z)$ の有理数係数の線型結合として表せる：\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\] $\theta$ の不定係数 $a$ に対して導かれたこの恒等式は、その不定元 $a$ を任意の有理性領域の量で置き換えても有効である。したがって、\emph{三つの二元行の場合に対して、還元定理は一般に証明された。}

各々 $n$ 変数からなる \NFolio{8}{99}$N$ 行の場合の一般証明は、完全に平行である。$\theta(A)$ が行 $A_i$ に関して次元 $\alpha_i$ をもつとする。再び次の三つの形式の線型族を考える。

1. 族 $\mathfrak L$ は、$\theta(A)$ から極化過程 $P$ によって生じ、各行 $A_i$ において $\theta(A)$ と同じ次元をもつすべての形式 $f(A)$ から成る。

2. 族 $\mathfrak S$ は、代入 \[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\] によって $f(A)$ から生じるすべての形式 $g(\lambda;A_1\cdots A_n)$ から成る。この過程で、$g(\lambda;A_1\cdots A_n)$ における $\lambda$ の個々の冪積の係数は、恒等式 (1) の形式 $Z$ を与える。

3. 族 $\mathfrak T$ は、次で定義されるすべての形式 $h(A)$ から成る：\[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n);
\end{aligned}
\] ここで $h(A)$ は形式 $PZ$ の和である。

任意の $n+1$ 行のあいだの恒等関係により、補題 a) は有効なままである。補題 b) も同様に有効である。なぜなら、その証明には変数の数が入らなかったからである。したがって $\mathfrak L$ と $\mathfrak T$ は同じ階数をもち、かつ $\mathfrak T$ は $\mathfrak L$ の部分族であるから、両者は同一である。従って恒等式 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} は不定係数について成り立ち、ゆえに任意の有理性領域の量である係数についても成り立つ。\emph{これにより還元定理は一般に証明された。}

\subsection*{III.}
同様の考察が、\emph{一般級数展開}（$N\le n$ の場合）も与えることを簡単に示す。$Z$ を、各々 $n$ 個の量からなる $n$ 行 $A_1\cdots
A_n$ において別々に斉次な形式とし、$\Delta$ をこれらの行の行列式とする。まず (1) に対応する恒等式を証明する：\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation} ここで形式 $H$ は行 $A_1\cdots A_{n-1}$ だけを含み、$Z$ から過程 $P$ によって導かれる。

証明は、II で得られた関係を $\Delta$ を法とする合同式へ移すことから成る。簡単のため、\emph{三つの三元行} $x,y,z$ \NFolio{8}{100}を基礎に取る。係数は不定元であるとする。

三つの線型族 $\mathfrak L,\mathfrak S,\mathfrak T$ は、二元行の場合の II と同じように定義する。その階数を $\rho,\sigma,\tau$ とし、$\rho^*$ および $\tau^*$ は $\Delta$ を法とする $\mathfrak L$ および $\mathfrak T$ の階数を表すものとする（すなわち、$\Delta$ を法として線型独立な $\mathfrak L$ の形式は $\rho^*$ 個存在するが、$\rho^*+1$ 個は存在しない）。すると II と同様に、次が成り立つ。

\emph{補題 a)：$f(x,y,\lambda_1x+\lambda_2y)=0$ からは、必然的に $f(xyz)\equiv0\pmod{\Delta}$ が従う（また逆も成り立つ）。}実際、四つの三元行のあいだの関係 \[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{ここで }\Delta_1=(yzt)\cdots,
\] により、三つの三元行のあいだには常に $\Delta$ を法とする線型関係 \[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta};
\] がある。したがって II と同様に \[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\] を得る。$f(x,y,\lambda_1x+\lambda_2y)=0$（$\lambda$ について恒等的）から、$\Delta$ は既約であり $\Delta_3$ は $\Delta$ で割り切れないので、必然的に $f(x,y,z)\equiv0\pmod{\Delta}$ が従う。逆は $\Delta(x,y,\lambda_1x+\lambda_2y)=0$ から明らかである。したがって II と同様に $\rho^*=\sigma$ である。

補題 b) はその証明とともに有効であり、したがって $\sigma=\tau$ である。

$\tau=\tau^*$ を証明するために次を用いる。

\emph{補題 c)：$h(x,y,z)\equiv0\pmod{\Delta}$ からは、必然的に $h(x,y,z)=0$ が従う。}$h(x,y,z)$ は極形式なので、既知の $\Omega$ 過程を適用すると消滅する。これは微分方程式 \[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(xyz)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\] \srcfntext{*)}{3. により、\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta)
\] である。従って $\Omega(h)$ は行列式因子が消滅するために消滅する。} によって表される。いま $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$ とすれば、さらに微分することにより \[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z),
\] も消滅し、したがって $h(x,y,z)$ も消滅する。ゆえに $\rho^*=\sigma=\tau=\tau^*$ であり、$\mathfrak T$ は $\mathfrak L$ の部分族なので、\emph{恒等式 (2) が証明された}。$n$ 変数の場合も同様の考察で証明される。

恒等式 (\NFolio{8}{101}2) を $\Delta$ の乗数に適用すると、展開 \[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\] が得られる。ここで各 $\varphi_i$ は $\Omega$ 過程の適用で消滅する。この過程を $i$ 回繰り返すと、一般に $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ であるから、\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\] 他方、(2) により \[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\] である。ここで $H_i$ は、$H$ が $Z$ から導かれるのと同じ仕方で、形式 $\Omega^i(Z)$ から導かれる。したがって補題 c)（$n$ 変数へ拡張したもの）により $\varphi_i=\sum PH_i$ を得る。従って \begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation} \emph{これは、各々 $n$ 変数からなる $n$ 行の形式の、ただ $n-1$ 行の形式の極形式による最も一般的な級数展開である。}

$N$ 行の $n$ 変数の形式 $(N<n)$ に対する級数展開は、よく知られているように、単純な代入によって得られる。$N=3$, $n>3$ に対し \[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z
\] と置き、$H(u,v,w)=Z(\xi,\eta,\zeta)$ を (3) に従って展開する。すると $\xi,\eta,\zeta$ は組合せ $u,v,w$ においてだけ現れるので、\[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots;
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\] 特殊化 $\xi_1=\eta_2=\zeta_3=1$; $\xi_2=\xi_3=\cdots=\zeta_2=0$ のもとで、$H(u,v,w)$ は $H(x,y,z)$ へ移り、$\nabla_{uvw}(xyz)$ は、数値因子を除いて $\nabla_{xyz}(xyz)=\nabla_{xyz}$ へ移る。なぜなら、$(y\partial/\partial x)$ などを行列式 $(xyz)_{ikl}$ に適用するとそれらは消滅するからである。対応する主張は $N$ 行についても成り立つので、(3) は展開 \begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation} を与える。ここで $\Phi_i$ は、$\nabla^i_{A_1\ldots A_N}H$ から過程 $P$ によって生じ、行 $A_1\cdots
A_{N-1}$ だけを含む。ただし $\nabla^i$ に現れる行列式の組合せは別であり、それらはすでに述べたように、極化の際には考慮に入らない。

\NFolio{8}{102}次に、$\nabla^i$ の中のこれらの行列式を不定元 $p$ で置き換えれば、得られる形式は再び (4) に従って展開できる。このようにして最終的に展開 \begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=A_1\cdots A_N\text{ の行列式}},
\tag{5}
\end{equation} が得られる。ここで $\psi$ は、もとの形式から過程 $P$ および $\nabla_{A_1\ldots A_N}(p)$, $\nabla_{A_1\ldots A_{N-1}}(p)$ などによって生じる。これらの展開およびその組合せ、例えば (1) に現れる形式 $Z$ に対して (3)、ついで (4) と (5) を適用することにより、\emph{各々 $n$ 個の共変な変数からなる任意に多くの行の形式について既知のすべての展開が尽くされる}。

Erlangen, 1915 年 1 月 5 日。

\PaperStart{9}{1916}{整超越数からなる最も一般な領域}\NFolio{9}{103}
\setcounter{footnote}{0}

\section*{9. 整超越数からなる最も一般な領域}
\begin{center}
エミー・ネーター（エルランゲン）\par
\vspace{1.2em}
Math. Ann. 77 (1916), 103--128 頁
\end{center}

E. Zermelo は整列定理を用いて「整超越数」の領域、すなわち次の\emph{抽象的}性質をもつ数の領域 $\mathfrak G$ を構成した。
\begin{enumerate}
\item[I.] $\mathfrak G$ の二つの数の和、差、積は再び $\mathfrak G$ の数である。
\item[II.] すべての実数または複素数は、$\mathfrak G$ の二つの数の商である。
\item[III.] すべての有理整数（それぞれ代数的整数）は $\mathfrak G$ の元である。
\item[IV.] 整でない有理数（それぞれ整でない代数的数）は $\mathfrak G$ に属さない。\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen, Math. Ann. 75, 434 頁 (1914).}
\end{enumerate}

この構成は、整列定理が全ての数の\emph{代数的基底}の存在を含意するという事実に基づいている。すなわち、\emph{相互の間に代数関係が存在せず、しかもそれらによって他の全ての数を代数的に表せるような数} $\eta$ \emph{の系} $\mathsf{H}$ が存在する。この基底数 $\eta$ は代数的に独立であるため、\emph{不定元}とみなすことができる。したがって、求める領域は、\emph{不定元} $\eta$ \emph{の有理関数および代数関数から成る整域}\srcfn{**)}{この理由から、本論文の考察は一部、著者の以前の論文 Körper und Systeme rationaler Funktionen, Math. Ann. 76, 161 頁 (1915) の考察と平行している。} となり、その係数は全ての代数的数から成る体 $\mathsf{K}$ に属する。Zermelo によって構成された特殊な領域 $\mathfrak G_\eta$ は、次の\emph{基底性質}によって特徴づけられる。

$\mathfrak G_\eta$ は次を含む。
\begin{enumerate}
\item[1)] すべての基底数 $\eta$。
\item[2)] $\eta$ のすべての多項式で、係数が整であるもの。\srcfn{***)}{本論文を通じて「整係数」とは、係数が\emph{全ての代数的整数}から成る整域 $[\mathsf{K}]$ \protect\Example{34}に属することを意味する。$\mathfrak G_\eta$ の定義については、1)--5) で有理整数係数だけを考えても十分である。しかし、より一般の領域については、その場合、基底性質がより単純でなくなる。}
\item[3)] $\eta$ のすべての代数的整関数で、係数が整であるもの。
\end{enumerate}
$\mathfrak G_\eta$ は次を排除する。
\begin{enumerate}
\item[4)] $\eta$ のすべての有理的に分数的な関数で、係数が整であるもの。
\item[5)] $\eta$ のすべての代数的に分数的な関数で、係数が整であるもの。\srcfn{*)}{Zermelo, 前掲論文, §\,3.}
\end{enumerate}

いま、（§§\,2, \NFolio{9}{104}3 の例を参照すれば）Zermelo 領域 $\mathfrak G_\eta$ と\emph{本質的に異なる}領域 $\mathfrak G$ が存在することは容易に分かる。すなわち、\emph{どのような整列}のもとでも基底性質 1)--5) がすべて成り立つことはなく、したがってどのような整列のもとでも Zermelo の構成によって生成することのできない領域 $\mathfrak G$ が存在する。言い換えると、$\mathfrak G_\eta$ の上へ一対一かつ同型的に写すことの\emph{できない}領域 $\mathfrak G$ が存在する。そこで、\emph{整超越数から成る最も一般の領域}という問題が生じる。この問題は以下で完全に答えられる。

そのためにはまず、基底性質のうちどれが抽象的な定義性質の帰結であり、どれが特殊な構成に由来するのかを決定しなければならない。任意に与えられた領域 $\mathfrak G$ に対して、基底性質 1), 2) が満たされるような整列が存在することを示す（§\,1）。したがって、\emph{すべての領域 $\mathfrak G$ は全ての数の代数的基底によって構成できる}。これ以外の基底性質はどれも満たされる必要はない（§§\,2, 3）。特に、Zermelo 領域のさらに一つの抽象的性質、すなわち\emph{代数的整閉性}はすべての領域 $\mathfrak G$ に属するわけではないことが従う。これは次のように定式化できる。
\begin{enumerate}
\item[V.] $\mathfrak G$ の有限個の数に代数的に整かつ整に依存するすべての数は $\mathfrak G$ に属する。
\end{enumerate}

I--IV に加えて V が成り立つ特殊な領域を、\emph{代数的に整な超越}数から成る領域 $\mathfrak H$ と呼ぶ。最も一般の領域 $\mathfrak H$ については、次の単純な結果を得る（§\,4）。
\begin{enumerate}
\item[a)] \emph{同じ基底 $\mathsf{H}$ によって構成できるすべての領域 $\mathfrak H$ の共通部分は、基底のすべての代数的整関数、すなわち Zermelo 領域 $\mathfrak G_\eta$ によって与えられる。これはそれ自身も領域 $\mathfrak H$ である。}（これは同時に Zermelo 領域の抽象的特徴づけも与える。）
\item[b)] \emph{すべての領域 $\mathfrak H$ は、任意の系 $\mathfrak S(\eta)$ を $\mathfrak G_\eta$ に代数的に整に添加\srcfn{**)}{この表現の説明は §\,4 にある。} することによって生じる。ただし $\mathfrak S(\eta)$ は、添加によって代数的に分数的な数が領域に入らないというただ一つの条件を満たせばよい。}
\end{enumerate}

代数的基底を基礎にとるとき、最も一般の領域 $\mathfrak G$ \NFolio{9}{105}に対する結果はこれほど単純ではない。この場合、すべての領域 $\mathfrak G$ の共通部分はそれ自身が領域 $\mathfrak G$ ではなく、したがって最も一般の領域の構成は見通しにくい（§\,5）。

領域 $\mathfrak H$ の場合と類似の結果を得るために、代数的基底を\emph{有理基底} $\Theta$ で置き換える。これは、\emph{すべての数を有理的に表すことを可能にし、かつ少なくとも一つの整列のもとでどの基底数も有限個の先行するものによって有理的に表せないような数} $\vartheta$ \emph{の系} $\Theta$ である。この有理基底 $\Theta$ には、さらに、$\vartheta$ のすべての整係数多項式から成る整域 $[\Theta]$ が代数的に分数的な数を含まないという付帯条件を課す必要がある。（この付帯条件をもつ基底の構成は §\,7 で示す。）すると、最も一般の領域 $\mathfrak G$（これは\emph{有理的に整な超越}数から成る領域とも呼べる）について、再び次の単純な結果を得る（§\,6）。
\begin{enumerate}
\item[a)] \emph{同じ有理基底 $\Theta$ によって構成できるすべての領域 $\mathfrak G$ の共通部分は、基底のすべての整有理関数、すなわち領域 $[\Theta]$ によって与えられ、これはそれ自身が領域 $\mathfrak G$ である。}
\item[b)] \emph{すべての領域 $\mathfrak G$ は、任意の系 $\mathfrak S(\vartheta)$ を $[\Theta]$ に有理的に整に添加することによって生じる。ここで $\mathfrak S(\vartheta)$ は、添加によって代数的に分数的な数が領域に入らないというただ一つの条件を満たせばよい。}
\end{enumerate}

領域 $\mathfrak H$ と完全な類似を得るには、領域 $\mathfrak G$ の定義性質 III と IV に\emph{代数的}数を入れないでおかなければならない。III と IV をこのように修正すると、有理基底による整元の構成は\emph{任意の}体へ移すことができる（§\,10）。これに対し Zermelo の構成は体の代数的閉性を前提としている。

\emph{$\mathsf{H}$ がすべての代数的基底を走り、また $\Theta$ が付帯条件を満たすすべての有理基底を走るとき、結果} a) \emph{と} b) \emph{はすべての領域 $\mathfrak H$ および $\mathfrak G$ の全体を与える。} すべての同型な領域を一つの類にまとめるならば、この全体から、（§\,9 により少なくとも可算無限個の）すべての類の全体を代表する部分集合を選ぶことができる（§\,8）。

\par\Needspace{5.8\baselineskip}\begin{center}§ 1.\\[0.3em]\textbf{すべての領域 $\mathfrak G$ に対する基底性質 1), 2) の証明。}\end{center}\nopagebreak[4]

\NFolio{9}{106}$\mathfrak G$ を、抽象的性質 I--IV をもつ任意に与えられた整超越数の領域とする。E. Zermelo が全複素数体に対して用いた手続きに従い、$\mathfrak G$ の中から、\emph{$\mathfrak G$ のすべての数の代数的基底} $\mathsf{H}$ を選ぶ。II により、\emph{すべての}実数または複素数は $\mathfrak G$ の二つの数の商として表されるから、$\mathsf{H}$ は同時に\emph{すべての}数の代数的基底である。したがって、任意に与えられた領域 $\mathfrak G$ に対し、全ての数の代数的基底を $\mathfrak G$ に属するように選ぶことができる。ゆえに\emph{基底性質} 1) \emph{は満たされる}。さらに III により、$\mathfrak G$ は全ての代数的整数から成る整域 $[\mathsf{K}]$ を含み、したがって I により、基底元 $\eta$ の $[\mathsf{K}]$ 係数多項式、すなわち $\eta$ のすべての整係数多項式を含む。これらは整域 $[\mathsf{H}]$ をなす。ゆえに\emph{基底性質} 2) も\emph{常に満たされる}。言い換えると、\emph{すべての領域 $\mathfrak G$ は、全ての数の代数的基底 $\mathsf{H}$ によって、$\mathfrak G$ が整域 $[\mathsf{H}]$ を約数として含むように構成できる。}

\emph{注。} それでも、基底 $\mathsf{H}$ から出発して、$\mathsf{H}$ 自身に関しては基底性質 1), 2) が成り立たないが、別の基底 $\mathsf{H}'$ に関しては成り立つ領域 $\mathfrak G$ を構成することはもちろん可能である。例えば、Zermelo 領域 $\mathfrak G_\eta$ の全構成において、ある基底元 $\eta$ を多項式 $f(\eta)$ で置き換えて領域 $\mathfrak G'$ を得るとする。このとき $\mathfrak G'$ は $\eta$ も $[\mathsf{H}]$ も含まない。しかし基底 $\mathsf{H}$ において基底元 $\eta$ を $\zeta=f(\eta)$ で置き換えれば、$\mathsf{H}$ は再び代数的基底 $\mathsf{H}'$ となり、$\mathfrak G'$ は $\mathsf{H}'$ に関して基底性質 1), 2) を満たす。

\par\Needspace{5.8\baselineskip}\begin{center}§ 2.\\[0.3em]\textbf{基底性質 4), 5) の排除。}\end{center}\nopagebreak[4]

ここで、領域 $\mathfrak G$ は残りの基底性質を何も満たす必要がないことを示す。\emph{まず} 4), 5) は、Zermelo の構成において整域 $[\mathsf{H}]$ を整有理「汎関数」の領域で置き換えることにより排除される。

Weber によれば、\srcfn{*)}{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe §§\,96, 97.} \emph{有理汎関数}とは、次の一意に定まる表示における、有理数係数の任意の有理関数をいう。\[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\] ここで $E_1$、$E_2$ は、有理整数係数をもつ互いに素な原始多項式であり、$a$ は正の有理数（$A$ の絶対値）である。特に $a$ が\emph{有理整数}であるとき、$A$ \NFolio{9}{107}は\emph{整有理汎関数}と呼ばれる。整有理汎関数の特殊な場合として有理整数および有理整数係数多項式が含まれ、一方、有理的に分数的な数および有理的に分数的な係数をもつ多項式は、分数的有理汎関数に数えられる。

\emph{いま領域 $\mathfrak G$ を、それぞれ有限個の基底元 $\eta$ のすべての整有理汎関数の全体 $\mathfrak J$ と、$\mathfrak J$ に代数的に整に依存するすべての関数とから成るものとする}。すなわち後者は、最高係数が 1 で残りの係数が整有理汎関数であるような、\emph{ある}方程式を満たす関数である。

$\mathfrak G$ に対する性質 I--IV の証明は Zermelo の対応する証明とまったく平行であり、ここでは簡単に示すにとどめる。まず II と III は明らかである。なぜなら $\mathfrak G$ は Zermelo 領域 $\mathfrak G_\eta$ を約数として含むからである。有理整数係数多項式についての Gauss の定理により、整有理汎関数の和、差、積は再び\emph{整}有理汎関数である。したがって $\mathfrak J$ は整域をなし、よく知られた議論\srcfn{*)}{例えば Weber, §\,97, 8 を参照。} により $\mathfrak G$ も整域となる。ゆえに I が成り立つ。さらに、拡張された Gauss の定理\srcfn{**)}{Weber, §\,20, 5.} から二つの補題が従う。すなわち「$z$ が\emph{ある}方程式によって $\mathfrak J$ に代数的に整に依存するならば、$z$ がすべての有理汎関数の体に関して満たす\emph{既約}方程式によってもそうである」\srcfn{***)}{Weber, §\,97, 4 を参照。}、および「すべての有理数の体上既約で、ある代数的数が満たす方程式は、すべての有理汎関数の体上でも既約である」である。したがって $\mathfrak G$ は分数的代数的数を含むことができない。よって IV、したがって抽象的性質 I--IV のすべてが検証された。

\emph{一方、どの整列のもとでも、$\mathfrak G$ が基底元のすべての有理的および代数的に分数的な関数を排除するように、$\mathfrak G$ から基底を選ぶことはできない。} 実際、基底元として選ばれるべき領域の任意の関数を $z(\eta)$ とすれば、それは方程式 \[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\] によって定義される。ここで $A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$ は整有理汎関数である。すると関数 $\frac{a_k}{z}$ は $\mathfrak G$ に属し、同様に $\frac{a_k}{\sqrt z}$, $\frac{a_k}{\sqrt[3]z}$ なども属する。\srcfn{*)}{まったく同様に、$\eta$ の\emph{任意の}代数関数は、有理整数を掛けることによって汎関数領域 $\mathfrak G$ の量へ変換できる。したがってこの領域は、代数的数の場合と同様に、\emph{任意の複素数を $\mathfrak G$ の量と有理整数との商として表せる}という性質をもつ。} したがって\emph{基底性質} 4) \emph{と} 5) \emph{は領域 $\mathfrak G$ の全体に対して排除される。}

\textbf{注。} \NFolio{9}{108}§\,3 の例は、$\mathfrak G$ が、どの整列のもとでも\emph{有理的に分数的な汎関数}を含み得る一方、有理的または代数的に分数的な数を含まないこともあり得ることを示す。

\par\Needspace{5.8\baselineskip}\begin{center}§ 3.\\[0.3em]\textbf{基底性質 3) の排除。}\end{center}\nopagebreak[4]

基底性質 3) を排除するため、一般化された\emph{加群領域}を用いる。この領域では、多項式の引数はもはや不定元ではなく、不定元のすべての代数的整関数\srcfn{**)}{「代数的整関数」とは常に\emph{整}係数をもつ関数を意味する。すなわち、最高係数が 1 で、残りの係数が代数的整数係数の $\eta$ の多項式、つまり $[\mathsf{H}]$ の多項式であるような方程式を満たす関数である。特に $[\mathsf{H}]$ のすべての多項式は代数的整関数に属する。} であり、不定元自身が加群基底の役割を担う。

\emph{$\mathfrak G$ を、次のすべての量} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\end{array}
\] \emph{から成るものとする。ここで $\alpha$ はすべての代数的整数を走り、$\eta_1\cdots \eta_t$ はすべての基底元を走り、固定された各組合せ $\eta_1\cdots\eta_t$ に対して $g_1(\eta)\cdots g_t(\eta)$ はそれぞれ独立に $\eta$ のすべての代数的整関数を走る。}\srcfn{***)}{加群性は量 $z-\alpha$ に属する。}

この加群領域に対して性質 I--IV が成り立つことは容易に確かめられる。まず I が成り立つ。なぜなら二つの量 $z$ の和、差、積は再び (1) の形をとるからである。$\mathfrak G$ はすべての基底元 $\eta$ も含み、さらにすべての量 $\eta\cdot g(\eta)$ も含む。ここで $g(\eta)$ は $\eta$ のすべての代数的整関数を走る。したがって $\eta$ のすべての代数的\emph{整}関数、従って $\eta$ のすべての代数関数は、$\mathfrak G$ の二つの量の商として表せる。これにより II が証明される。表示 (1) には、$g_1=0\cdots g_t=0$ とすれば、すべての代数的整数も特に含まれている。しかし $z$ は分数的代数的数に等しくなり得ない。実際、$z$ が代数的数 $\beta$ を表すならば、\[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\] \NFolio{9}{109}が $\eta$ に関して恒等的に成り立つので、必ず $\beta=\alpha$ である。これは特殊化 \[
 \eta_1=0\cdots \eta_t=0,
\] によって示される。この特殊化のもとで、乗数 $g_1(\eta)\cdots g_t(\eta)$ は代数的\emph{整}関数として有限に保たれる。なぜなら、それらは代数的\emph{整}関数または代数的整数へ移るからである。\srcfn{*)}{IV のこのより詳細な証明は、節末の拡張例のために与える。ここでは、構成により $z$ が代数的\emph{整}関数であるという注だけでも十分である。} したがって $\mathfrak G$ に対して条件 I--IV が満たされる。

\emph{一方、どの整列のもとでも、基底元のすべての代数的整関数が $\mathfrak G$ に属するように $\mathfrak G$ から基底を選ぶことはできない。} 実際、領域の任意の関数 $z(\eta)$ を、基底元として選ぶべきものとする。したがってこれは実際に不定元 $\eta$ を含むものでなければならない。このとき、$z$ に依存するある有限の $\nu$ 以後は、関数 \(\zeta=\sqrt[\nu]{z-\alpha}
\) はもはや $\mathfrak G$ に属し得ないことを示す。

実際、$\zeta$ が $\mathfrak G$ に属すると仮定する。すると (1) により、それは \[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\] の形である。ここで再び $h_1(\eta)\cdots h_\tau(\eta)$ は $\eta$ の代数的\emph{整}関数であり、$\eta_{i_1}\cdots\eta_{i_\tau}$ は任意の基底元で、特に $\eta_1\cdots\eta_t$ と一致してもよい。ここでまず代数的整数 $\gamma$ が 0 に等しいことを示さなければならない。$h_1(\eta)\cdots h_\tau(\eta)$ は代数的\emph{整}関数であるから、残りの $\eta$ の任意の値のもとで $\eta_{i_1}=0\cdots\eta_{i_\tau}=0$ とすれば、$\zeta$ は $\gamma$ に等しくなる。特に、\[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\] とすれば、$\zeta$ は $\gamma$ に等しい。しかしこの特殊化のもとで、(1) により関数 $(z-\alpha)$ は消え、したがって $\zeta$ も消える。ゆえに $\gamma=0$ であり、\[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\] が成り立つ。これを $\nu$ 乗すると \[
 \zeta^\nu=z-\alpha=F_\nu(\eta)
\] を得る。ここで $F_\nu(\eta)$ は、$\eta_{i_1}\cdots\eta_{i_\tau}$ に関する $\nu$ 次元の、恒等的には消えない斉次形式で、その係数は $\eta$ の代数的整関数である。いま $z-\alpha$ は (1) により $\eta$ の代数的\emph{整}関数であり、$[\mathsf{H}]$ に関して既約な方程式 \[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\] を満たす。ここで最後の係数 $C(\eta)$、すなわち $(z-\alpha)$ とその共役の積、は多項式である。その\emph{次数}を $\lambda$ \NFolio{9}{110}とする。一方、$z-\alpha=F_\nu(\eta)$ から、$F_\nu(\eta)$ に対応する共役を掛けることにより \[
 C(\eta)=G_{\nu\varkappa}(\eta),
\] を得る。ここで $G_{\nu\varkappa}(\eta)$ は $\eta_{i_1}\cdots\eta_{i_\tau}$ に関する $\nu\varkappa$ 次元の斉次形式で、係数は $\eta$ の多項式である。したがって $G_{\nu\varkappa}$ は $\eta$ に関して\emph{少なくとも次数} $\nu\varkappa$ \emph{をもつ}ので、$\lambda\geqq\nu\varkappa$ である。すなわち \emph{$\nu>\frac{\lambda}{\varkappa}$ となる関数 $\sqrt[\nu]{z-\alpha}$ は $\mathfrak G$ に属さない。したがって基底性質} 3) \emph{は領域 $\mathfrak G$ の全体に対して排除される。}

\textbf{注。} いま構成した領域をわずかに一般化すると、どの整列のもとでも\emph{分数的}汎関数をも含む領域 $\mathfrak G$ が得られる。$\mathfrak G$ をすべての量 \[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\] から成るものとし、ここで $\gamma(\eta)$ は $\eta$ の代数的に整な、ただし\emph{必ずしも整係数ではない}、すべての関数を走るものとする。性質 I--IV の証明は上と同じである。しかし $\mathfrak G$ は任意の関数 $z$ とともに $a\cdot(z-\alpha)$ も含む。ここで $a$ は任意の有理的または代数的に分数的な数である。したがってどの整列のもとでも分数的汎関数が現れる。

\par\Needspace{5.8\baselineskip}\begin{center}§ 4.\\[0.3em]\textbf{代数的に整な超越数から成る最も一般の領域。}\end{center}\nopagebreak[4]

以下を便利に述べるために、「\emph{量 $z$ が $\mathfrak T$ に代数的に整に依存する}」という表現を導入する。これは、$\mathfrak T$ が任意に与えられた領域を表すとき、$z$ が、最高係数が 1 で、残りの係数が $\mathfrak T$ の量の整係数多項式であるような\emph{ある}方程式を満たすことを意味する。\srcfn{*)}{$\mathfrak T$ が整域の場合には、最高係数は 1 であり、残りの係数は $\mathfrak T$ の量である。}

領域 $\mathfrak T$ は、次の条件（序論を参照）を満たすとき、\emph{代数的整閉}であるという。
\begin{enumerate}
\item[V.] $\mathfrak T$ に代数的に整に依存するすべての量は $\mathfrak T$ に属する。
\end{enumerate}

まず、\emph{抽象的性質} V が Zermelo 領域 $\mathfrak G_\eta$ に属することを示す。量 $z$ が方程式 $f(z)=0$ によって $\mathfrak G_\eta$ に代数的に整に依存するとする。すると、$[\mathsf{H}]$ に関する $f(z)$ の共役を掛け合わせることにより、$z$ は $[\mathsf{H}]$ にも代数的に整に依存することがわかる。したがってそれは $\mathfrak G_\eta$ に属する。§\,2 で考えた汎関数領域の代数的整閉性も同じように示される。

性質 V がすべての領域 $\mathfrak G$ に属するわけではないことは、§\,3 で考えた加群領域が示している。実際、それは基底性質 \NFolio{9}{111}3) をもたない。より正確には、§\,3 は、加群領域が領域の\emph{どの超越}元に関しても代数的整閉でないことを示した。一方、III と IV により、領域の\emph{任意の代数的}元に関してはもちろん整閉である。

これにより、まず領域 $\mathfrak G$ の全体から、抽象的性質 V ももつものを選び出す。これらを「\emph{代数的に整な超越数から成る領域 $\mathfrak H$}」と呼ぶ。

$\mathfrak H$ をそのような領域とし、$\mathsf{H}$ を $\mathfrak H$ のすべての数の代数的基底とする。II により、$\mathsf{H}$ は同時に\emph{すべての}数の代数的基底である。III, I, V により、$\mathfrak H$ は $\mathsf{H}$ のほかに、$\eta$ のすべての代数的整関数、すなわち Zermelo 領域 $\mathfrak G_\eta$ を含む。したがって §\,1 と同様に、\emph{代数的に整な超越数から成るすべての領域 $\mathfrak H$ は、すべての数の代数的基底によって、$\mathfrak H$ が Zermelo 領域 $\mathfrak G_\eta$ を約数として含むように構成できる。}

いま $\mathsf{H}$ をすべての数の任意の代数的基底とし、$\mathfrak M(\mathfrak H)$ を $\mathsf{H}$ を含むすべての領域 $\mathfrak H$ の全体とする。$\mathfrak M(\mathfrak H)$ の任意の領域 $\mathfrak H$ は、いま証明したように、Zermelo 領域 $\mathfrak G_\eta$ を約数として含む。そして $\mathfrak G_\eta$ 自身が領域 $\mathfrak H$ であるから、$\mathfrak G_\eta$ は \emph{$\mathfrak M(\mathfrak H)$ のすべての領域 $\mathfrak H$ の最大公約数、すなわち共通部分}である。こうして $\mathfrak G_\eta$ は抽象的に定義された。また、$\mathfrak M(\mathfrak H)$ が共通部分に関して閉じていることも直接に従う。すなわち、$\mathfrak M(\mathfrak H)$ の任意の部分系のすべての領域 $\mathfrak H$ の共通部分も $\mathfrak M(\mathfrak H)$ に属する。実際、共通部分として I と V が成り立つ。II と III は $\mathfrak G_\eta$ が約数であることから従い、IV はその共通部分が $\mathfrak H$ の約数であることから従う。

§\,2 の汎関数領域の例が示すように、一般に領域 $\mathfrak H$ は $\mathfrak G_\eta$ 以外の関数を含む。そのような $\eta$ の有理関数または代数関数を $\psi(\eta)$ とする。すると I により、$\mathfrak H$ は $\psi$ と $\mathfrak G_\eta$ の有限個の関数とのすべての整有理結合も含む。このようにして生じる整域、すなわち $\mathfrak G_\eta$ 係数の $\psi$ のすべての多項式から成る整域を $[\mathfrak G_\eta,\psi]$ と書き、それへ至る過程を「\emph{$\psi$ の $\mathfrak G_\eta$ への有理的整添加}」と呼ぶ。さらに V により、$\mathfrak H$ は $[\mathfrak G_\eta,\psi]$ に代数的に整に依存するすべての関数を含む。このようにして生じる領域を $\{\mathfrak G_\eta,\psi\}$ と書き、それへ至る過程を「\emph{$\psi$ の $\mathfrak G_\eta$ への代数的整添加}」と呼ぶ。領域 $\{\mathfrak G_\eta,\psi\}$ は $\mathfrak G_\eta$ 係数の $\psi$ のすべての代数的整関数から成るので、よく知られた議論により整域である。\srcfn{*)}{例えば Weber, §\,97, 6, 7 を参照。}

$\{\mathfrak G_\eta,\psi\}$ も代数的整閉、すなわち条件 V を満たすことを示す。実際、$z$ が方程式 \[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\] によって $\{\mathfrak G_\eta,\psi\}$ に代数的に整に依存するとする。ここで $a\cdots c$ は $\{\mathfrak G_\eta,\psi\}$ の量として、$[\mathfrak G_\eta,\psi]$ の係数をもつ方程式 \[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\] \NFolio{9}{112}を満たす。それらの根を $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$ と書く。いま根のすべての組合せにわたって積 \[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\] を作れば、$g(z)$ は最高係数が 1 で、残りの係数が $[\mathfrak G_\eta,\psi]$ の量である。したがって $z$ は $\{\mathfrak G_\eta,\psi\}$ に属する。\srcfn{*)}{このように、代数的整性を\emph{ある}方程式によって定義すれば、I と V の証明において基礎体に関する既約性の概念は不要になる。§\,2 も参照。そこでは IV の証明のためだけに、任意の方程式による代数的整性の定義から既約方程式へ移る補題が必要であった。この補題は現在の場合には一般に成り立たないので、IV は関数 $\psi$ に特別条件として課さなければならない。}

したがって領域 $\{\mathfrak G_\eta,\psi\}$ は性質 I と V をもつ。また $\mathfrak G_\eta$ がその領域の約数であるから、II と III ももつ。IV が成り立つかどうかは $\psi$ の選び方に依存する。例えば $\psi=\frac{1}{n\cdot\eta}$ のときは $\frac1n$ が領域に属するため、IV は成り立たない。しかし §\,2 により、$\psi=\frac1\eta$ のとき、また $\psi=\frac{\eta}{n}$ のときは成り立つ。後者の場合、$\{\mathfrak G_\eta,\psi\}$ の関数が代数的数を表すなら、その値は $\eta=0$ としても変わらない。したがってそれは $\mathfrak G_\eta$ の関数へ移り、従って代数的整数へ移る。

\emph{ゆえに、$\psi$ に対し、代数的整添加によって代数的に分数的な数が領域に入らないという条件を課すと、$\{\mathfrak G_\eta,\psi\}$ は領域 $\mathfrak H$ となる。}

まったく同様に、$\eta$ の有理関数または代数関数から成る\emph{任意の系} $\mathfrak S$ \emph{の} $\mathfrak G_\eta$ \emph{への有理的整添加}、また\emph{代数的整添加}を定義する。有理的整添加は、$\mathfrak G_\eta$ と $\mathfrak S$ のそれぞれ有限個の量の整係数多項式全体から成る整域 $[\mathfrak G_\eta,\mathfrak S]$ に導く。代数的整添加は、$[\mathfrak G_\eta,\mathfrak S]$ \NFolio{9}{113}に代数的に整に依存するすべての量から成る領域 $\{\mathfrak G_\eta,\mathfrak S\}$ を与える。上とまったく同様に、整域 $\{\mathfrak G_\eta,\mathfrak S\}$ は代数的整閉であり、また II と III も満たされることが示される。したがって、上と同様に次を得る。

\emph{$\mathfrak S$ に、代数的整添加によって代数的に分数的な数が領域に入らないという条件を課すと、$\{\mathfrak G_\eta,\mathfrak S\}$ は領域 $\mathfrak H$ となる}（すなわち $\mathfrak S$ が可容系となる）。\srcfn{*)}{より一般に、同様に次が示される。$\mathfrak T$ を任意の領域とし、$\{\mathfrak T\}$ を $\mathfrak T$ に代数的に整に依存する量全体とすれば、$\{\mathfrak T\}$ は代数的整閉である。}

いま重要なのは逆も成り立つことである。すなわち、$\mathfrak S$ がすべての可容系を走るとき、領域 $\{\mathfrak G_\eta,\mathfrak S\}$ は実際に $\mathfrak M(\mathfrak H)$ のすべての領域 $\mathfrak H$ を尽くす。実際、$\mathfrak H$ を $\mathfrak M(\mathfrak H)$ の任意の領域とし、$\mathfrak L=\mathfrak H-\mathfrak G_\eta$ を $\mathfrak H$ のうち $\mathfrak G_\eta$ に属さないすべての関数から成る系とする。V により、$\mathfrak H$ は領域 $\{\mathfrak G_\eta,\mathfrak L\}$ を約数として含む。しかし $\{\mathfrak G_\eta,\mathfrak L\}$ も $\mathfrak H$ によって割り切られる。なぜなら、それは $\mathfrak G_\eta$ と $\mathfrak L$ を含み、これらは共通元をもたないので、$\mathfrak H$ も含むからである。したがって $\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$ である。また IV が $\mathfrak H$ に対して成り立つので、$\mathfrak L$ はもちろん可容系である。\srcfn{**)}{$\mathfrak L$ の部分系の添加ですでに十分なこともある。例えば §\,2 の汎関数領域は、多項式を除くすべての整有理汎関数を $\mathfrak G_\eta$ に代数的整に添加することによって生じる。}

$\mathsf{H}$ が可能なすべての代数的基底を走るとき、$\mathfrak M(\mathfrak H)$ は冒頭で証明したようにすべての領域 $\mathfrak H$ の全体を走る。したがって、代数的に整な超越数から成る最も一般の領域 $\mathfrak H$ の問題は、この節の結果によって完全に答えられる。
\begin{enumerate}
\item[a)] \emph{$\mathfrak M(\mathfrak H)$ のすべての領域 $\mathfrak H$ の共通部分は Zermelo 領域 $\mathfrak G_\eta$ によって与えられ、これはそれ自身が領域 $\mathfrak H$ である。$\mathfrak M(\mathfrak H)$ は共通部分の形成に関して閉じている。}
\item[b)] \emph{$\mathfrak M(\mathfrak H)$ のすべての領域 $\mathfrak H$ は、可容系 $\mathfrak S$ を $\mathfrak G_\eta$ に代数的整添加することによって生じる。$\mathsf{H}$ が可能なすべての代数的基底を走るとき、$\mathfrak M(\mathfrak H)$ はすべての領域 $\mathfrak H$ の全体を走る。}\srcfn{***)}{可容系 $\mathfrak S$ は次のようにして見出せる。$\eta$ のすべての代数的に分数的な関数をある整列 $\Omega$ のもとに置き、$\mathfrak S$ には、$\mathfrak G_\eta$ およびすでに認められた関数に代数的整添加すると代数的に分数的な数を生成してしまうものを除き、すべての関数を入れる。この手続きは任意の場所で打ち切ることができる。$\Omega$ がすべての整列を走り、固定された各 $\Omega$ について任意の場所で手続きを打ち切るとき、すべての可容系 $\mathfrak S$ が尽くされる。}
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}§ 5.\\[0.3em]\textbf{代数的基底に基づく、整超越数から作られる最も一般の領域。}\end{center}\nopagebreak[4]

$\mathsf{H}$ \NFolio{9}{114}をすべての数の任意の代数的基底とし、$\mathfrak M(\mathfrak G)$ を $\mathsf{H}$ を含み、したがって $[\mathsf{H}]$ を含むすべての領域 $\mathfrak G$ の全体とする。$\mathsf{H}$ が可能なすべての基底を走るとき、$\mathfrak M(\mathfrak G)$ はすべての領域 $\mathfrak G$ の全体を走る。したがって §\,4 と同様に、$\mathfrak M(\mathfrak G)$ の領域 $\mathfrak G$ だけを考えればよい。

$\mathfrak M(\mathfrak G)$ の領域 $\mathfrak G$ はすべて $[\mathsf{H}]$ を約数として含む。しかし $[\mathsf{H}]$ 自身は領域 $\mathfrak G$ ではないので、§\,4 のように $[\mathsf{H}]$ が最大公約数であるとは結論できない。それにもかかわらずそうであることは、§\,3 の加群領域をわずかに一般化して得られる $\mathfrak M(\mathfrak G)$ の可算個の領域 $\mathfrak G$ によって示される。それらは実際、$[\mathsf{H}]$ 以外に共通元をもたない。

\emph{各固定された $\nu$ について、領域 $\mathfrak G_\nu$} $(\nu=1,2\cdots$ 以下無限に $)$ \emph{を、すべての量} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\end{array}
\] \emph{から成るものとする。ここで $f(\eta)$ は $\eta$ のすべての整係数多項式を走り、$\eta_1\cdots\eta_t$ は基底量を走り、固定された各組合せ $\eta_1^\nu\cdots\eta_t^\nu$ に対して、関数 $g_1(\eta)\cdots g_t(\eta)$ は互いに独立に $\eta$ のすべての代数的整関数を走る。}

§\,3 と同様に、領域 $\mathfrak G_\nu$ は抽象的性質 I--IV をもつ。$\mathfrak G_\nu$ は代数的整関数だけを含み、$\nu=1$ のとき §\,3 の領域と一致する。いま、領域 $\mathfrak G_\nu$ が $[\mathsf{H}]$ の多項式 $f(\eta)$ 以外の共通元をもたないことを示す。実際、$z$ を $\eta$ の、代数的に整であるが有理的ではない任意の関数とし、$[\mathsf{H}]$ に関して既約な方程式 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0
\end{array}
\] を満たすものとする。ここで $\varkappa>1$ であり、$\lambda$ を多項式 $a_1(\eta)\cdots a_\varkappa(\eta)$ の次数の最大値とする。もし $z$ が $\mathfrak G_\nu$ に属するなら、量 $\zeta=z-f(\eta)$ は、同じく $[\mathsf{H}]$ に関して既約な方程式 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0,
\end{array}
\] を満たす。ここで (1) により、$b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$ は $\zeta$ の対称関数として、最低次元の項として少なくとも $\nu,2\nu,\cdots,\varkappa\nu$ 次元の項を含む。(2) と (3) を比較すると \[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\] を得る。したがって、量 $\xi=z+\frac{a_1(\eta)}{\varkappa}$ が \srcnumdisplay[3.2em]{(4)}{\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
} を満たすならば、\srcnumdisplay[3.2em]{(5)}{\xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};\qquad
c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}
} である。ここで $b_1(\eta)$ \NFolio{9}{115}は少なくとも $\nu$ 次元の項から始まる。いま $c_i(\eta)$ は、(2) と (4) の比較が示すように、(2) の係数 $a_i(\eta)$ について次数 $\varkappa$ であり、したがって $\eta$ について\emph{高々}次数 $\varkappa\cdot\lambda$ である。一方、すべての $b_i(\eta)$ は少なくとも $\nu$ 次元の項から始まる。ゆえに $\nu>\varkappa\cdot\lambda$ と選ぶと、(5) は \[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{または}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\] を与える。したがって $z$ は仮定に反して $\eta$ の有理関数となる。ゆえに次が成り立つ。

$z$ が $\eta$ の、代数的に整であるが有理的でない関数であれば、$z$ は $\nu>\varkappa\lambda$ であるいかなる領域 $\mathfrak G_\nu$ にも属することができない。すなわち、

\emph{$\mathfrak M(\mathfrak G)$ のすべての領域 $\mathfrak G$ の共通部分は整域 $[\mathsf{H}]$ によって与えられ、これ自身は領域 $\mathfrak G$ ではない。したがって $\mathfrak M(\mathfrak G)$ は共通部分の形成に関して閉じていない。}

したがって、代数的基底による最も一般の領域 $\mathfrak G$ の構成も、領域 $\mathfrak H$ の構成より見通しにくい。領域 $[\mathsf{H}]$ は性質 I, III, IV をもつ。そこで任意の系 $\mathfrak S$ を有理的に整に添加すると、得られる整域 $[\mathsf{H},\mathfrak S]$ については I と III が保たれ、IV は $\mathfrak S$ に課される特別な条件となる。領域 $\mathfrak G$ が生じるためには、さらに II も $\mathfrak S$ に条件として課されなければならない。言い換えれば、$(\mathsf{H})$ 上の、$(\mathsf{H})$ に関して有限\srcfn{*)}{$(\mathsf{H})$ は、代数的数係数の $\eta$ のすべての有理関数から成る体を意味する。} な任意の体 $\mathfrak K$ に対し、$\mathfrak K$ 上の、$\mathfrak K$ に関して有限な体 $\mathfrak L$ が存在して、$[\mathsf{H},\mathfrak S]$ が $\mathfrak L$ の原始元を含まなければならない。\srcfn{**)}{§\,7 を参照。} 逆に、$\mathfrak M(\mathfrak G)$ の任意の領域 $\mathfrak G$ も $[\mathsf{H},\mathfrak S]$ の形に表すことができる。したがって、$\mathfrak S$ がこのように制限されたすべての系を走るとき、$\mathfrak M(\mathfrak G)$ のすべての領域 $\mathfrak G$ が得られる。系 $\mathfrak S$ の構造は、次節で「有理基底」によってより簡単に明らかになる。それによって同時に、§\,4 の定理との完全な類似が得られる。

\par\Needspace{5.8\baselineskip}\begin{center}§ 6.\\[0.3em]\textbf{有理基底に基づく、整超越数から作られる最も一般の領域。}\end{center}\nopagebreak[4]

代数的基底と類似に、有理基底は次のように定義される。「数 $\vartheta$ の系 $\Theta$ \NFolio{9}{116}がすべての数の有理基底であるとは、$\Theta$ が任意の数を $\mathsf{K}$ の係数で\srcfn{*)}{有理関数とは、常に代数的数の係数をもつものを意味する。これらの\emph{代数的}数係数は、III と IV のために定義に取り入れられている。III と IV においても、有理基底の定義においても、\emph{有理}数係数を要求する方が、より適切であろう。その場合、すべての代数的数の体 $\mathsf{K}$ をすべての有理数の体で置き換えさえすれば、§§\,6, 7 の議論は文字どおりそのまま保たれる。} 有理的に表すことを可能にし、かつ少なくとも一つの整列のもとで、どの基底数も、有限個の先行する基底数によって $\mathsf{K}$ の係数で有理的に表すことができないことをいう。」\srcfn{**)}{線型基底および代数的基底とは異なり、ここでは元の順序が役割を果たす。例えば順序 $\eta,\sqrt{\eta}$ では両方の元を取り入れなければならないが、逆の順序では $\sqrt{\eta}$ だけでよい。}

整超越数から成る領域 $\mathfrak G$ を整列 $\Omega$ のもとに置く。すると、$\mathfrak G$ のある量 $z$ が、$\mathfrak G$ の有限個の先行する量によって有理的に表せる、すなわち方程式 $z=\varphi(\zeta)$ を満たすことが起こり得る。ここで $\varphi(\zeta)$ は、$\mathsf{K}$ の係数をもつ $\zeta_1\cdots\zeta_t$ の有理関数である。特に、領域の任意の代数的数 $\alpha$ は方程式 $z=\alpha$ を満たす。$\mathfrak G$ の残りの量 $\vartheta$ は一つの系 $\Theta$ をなすが、これが $\mathfrak G$ のすべての量の有理基底であることを示さなければならない。実際、仮定により、各量 $\vartheta$ は $\Theta$ の先行する量から有理的に独立である。帰納法の議論\srcfn{***)}{Zermelo, 前掲論文, §\,1 を参照。} はさらに、任意の関係 $z=\varphi(\zeta)$ が関係 $z=\psi(\vartheta)$ を伴うことを示す。そうでなければ、$\vartheta$ によって有理的に表されない\emph{最初の}元 $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$ が存在し、しかも先行する $\zeta_1\cdots\zeta_t$ は $\vartheta$ の有理関数であるはずであり、こうして矛盾が導かれるからである。$\Theta$ は II により同時にすべての数の有理基底である。III と I により、$\mathfrak G$ は $\Theta$ のほかに、$\vartheta$ のすべての整係数多項式から成る整域 $[\Theta]$ を約数として含む。一方、IV により $[\Theta]$ は代数的に分数的な数を含まない。したがって、すべての数の有理基底 $\Theta$ は、$\Theta$ から得られる整域 $[\Theta]$ が代数的に分数的な数を含まないという付帯条件を満たす。\srcfn{*)}{これが実際に条件であることは、例えば、二つの量 $\eta,\frac1{2\sqrt{\eta}}$ は基底元として許されないが、$\eta,\frac1{\sqrt{\eta}}$ は許されることから分かる。}$\Theta$ はすべての数の\emph{付帯条件付き有理基底}である。したがって \NFolio{9}{117}§\,2 と同様に、\emph{すべての領域 $\mathfrak G$ は、付帯条件付き有理基底によって、$\mathfrak G$ が整域 $[\Theta]$ を約数として含むように構成できる。}

$\Theta$ をすべての数の任意の付帯条件付き有理基底とする。その存在は領域 $\mathfrak G$ の存在により保証されている。$\mathfrak N(\mathfrak G)$ を、$\Theta$ を含み、したがって $[\Theta]$ を含むすべての領域 $\mathfrak G$ の全体とする。$\Theta$ が付帯条件付きの可能なすべての基底を走るとき、上により $\mathfrak N(\mathfrak G)$ はすべての領域 $\mathfrak G$ の全体を走る。したがって再び $\mathfrak N(\mathfrak G)$ の領域 $\mathfrak G$ だけを考えればよい。

いま $[\Theta]$ 自身は領域 $\mathfrak G$ である。実際、すべての数は $\Theta$ によって有理的に表されるので、$[\Theta]$ の二つの多項式の商として表される。またその構成により、$[\Theta]$ は残りの条件 I, III, IV も満たす。\emph{したがって $[\Theta]$ は $\mathfrak N(\mathfrak G)$ のすべての領域 $\mathfrak G$ の最大公約数、すなわち共通部分である。さらに $\mathfrak N(\mathfrak G)$ は共通部分に関して閉じている。すなわち、$\mathfrak N(\mathfrak G)$ の任意の部分系のすべての領域 $\mathfrak G$ の共通部分も $\mathfrak N(\mathfrak G)$ に属する。} I は共通部分に対して成り立つ。II と III は $[\Theta]$ が約数であることから従い、IV は共通部分の領域がある領域 $\mathfrak G$ に約数として含まれることから従う。

$\vartheta$ の有理関数から成る任意の系 $\mathfrak S$ を $[\Theta]$ に有理的に整に添加すると、整域 $[\Theta,\mathfrak S]$ が得られる。ここで $\vartheta$ の代数関数は、有理基底の性質により、ある他の $\vartheta$ によって有理的に表すことができる。この整域は I, II, III をもち、したがって $\mathfrak S$ が「可容系」、すなわち有理的整添加によって代数的に分数的な数が領域に入らないという条件を満たすなら、領域 $\mathfrak G$ となる。逆に、$\mathfrak N(\mathfrak G)$ の任意の領域 $\mathfrak G$ は、$\mathfrak S$ を残余系 $\mathfrak G-[\Theta]$ とすれば、表示 $[\Theta,\mathfrak S]$ を許す。したがって、最も一般の領域 $\mathfrak G$ について、§\,4 と完全に類似して次が成り立つ。
\begin{enumerate}
\item[a)] \emph{$\mathfrak N(\mathfrak G)$ のすべての領域 $\mathfrak G$ の共通部分は整域 $[\Theta]$ によって与えられ、これはそれ自身が領域 $\mathfrak G$ である。$\mathfrak N(\mathfrak G)$ は共通部分の形成に関して閉じている。}
\item[b)] \emph{$\mathfrak N(\mathfrak G)$ のすべての領域 $\mathfrak G$ は、可容系 $\mathfrak S$ を $[\Theta]$ に有理的整添加することによって生じる。$\Theta$ が付帯条件付きの可能なすべての有理基底を走るとき、$\mathfrak N(\mathfrak G)$ はすべての領域 $\mathfrak G$ の全体を走る。}\srcfn{*)}{最も一般の可容系 $\mathfrak S$ については、§\,4 で述べたことが「代数的」を「有理的」に置き換えて成り立つ。}
\end{enumerate}

\emph{注。} $\Theta$ \NFolio{9}{118}から $\Theta$ のすべての量の代数的基底 $\mathsf{H}$ を抜き出すと、$\mathsf{H}$ は同時にすべての数の代数的基底である。逆に、任意の代数的基底は、整列において $\mathsf{H}$ を最初に置くことにより有理基底へ拡張できる。したがって、§\,5 の代数的基底による領域 $\mathfrak G$ の構成は次のように解釈できる。$[\mathsf{H}]$ に添加すべき系 $\mathfrak S$ を二つの部分系 $\mathfrak S_1$ と $\mathfrak S_2$ に分解する。$\mathfrak S_1$ の添加は、$\mathsf{H}$ を付帯条件付き有理基底へ拡張することに相当し、その基底に可容系 $\mathfrak S_2$ をさらに有理的に整に添加する。

\par\Needspace{5.8\baselineskip}\begin{center}§ 7.\\[0.3em]\textbf{付帯条件付きの最も一般の有理基底の構成。}\end{center}\nopagebreak[4]

前節の結果にはなお補足が必要である。そこでは、すべての数に対する付帯条件付き有理基底の\emph{存在}は示されたが、与えられた整列からそれを構成する方法は示されていなかった。付帯条件のため、この構成は、領域 $\mathfrak G$ ではなく全複素数体が与えられると、より複雑な形をとる。\srcfn{**)}{§\,6 b) では、$\Theta$ を、代数的基底とその基底量の代数的に\emph{整な}関数から成る特殊な有理基底だけに走らせても十分である。その場合、付帯条件は自動的に満たされる。これを見るには、§\,6 により $\mathfrak G$ からの代数的基底を有理基底へ拡張し、得られた基底において、$\eta$ の各代数的に分数的な関数に、適当に選んだ $\eta$ の多項式を掛ければよい。すると基底性質は保たれる。この構成は全複素数体へそのまま移る。しかし、§\,6 から生じる付帯条件付きの\emph{最も一般の}有理基底に関する問題は、それ自体としても興味をもつ。}

全複素数体を整列 $\Omega$ にかける。すると三種類の量が現れうる。
\begin{enumerate}
\item[1.] 量 $y$。これは、先行する（3. で再帰的に定義される）基底量\srcfn{***)}{帰納法の議論が示すように、このような再帰的定義は可能である。} への有理的整添加により、得られる整域に代数的に分数的な数が入ることを強制するものである。基底量が一つも先行しない場合、この領域は $y$ のすべての整係数多項式から成る。特に、すべての代数的に分数的な数は量 \NFolio{9}{119}$y$ である。なぜなら得られる整域は量 $y=\beta$ を含むからである。
\item[2.] 量 $z$。これは性質 1 をもたないが、$y$ とは異なる有限個の先行する数によって有理的に表せるものである。したがって $z=\varphi(\zeta_1\cdots\zeta_t)$ という関係を満たす。ここで $\varphi$ は $\mathsf{K}$ 係数の有理関数であり、$\zeta$ の中に $y$ はない。特に、すべての代数的整数 $\alpha$ はここに属する。なぜなら性質 1 はそれらに対して成り立たず、関係 $z=\alpha$ を満たすからである。
\item[3.] 量 $\vartheta$。これらは 1 も 2 も成り立たない量で、基底量と呼ばれる。特に、整列における最初の超越数 $\vartheta_0$ はそのような基底量である。なぜなら $\vartheta_0$ の整係数多項式は代数的に分数的な数を表せず、また $\vartheta_0$ は先行する代数的数に有理的に依存することもできないからである。
\end{enumerate}

\emph{いま、すべての基底量 $\vartheta$ の系 $\Theta$ が、すべての数に対する付帯条件付き有理基底であることを示す。}

量 $y$ は $\vartheta$ の中に現れないので、整域 $[\Theta]$ は代数的に分数的な数を含むことができない。したがって付帯条件は満たされる。さらに、量 $z$ も $\vartheta$ の中に現れないので、各 $\vartheta$ は先行する基底量に有理的に独立である。帰納法の議論は §\,6 とまったく同様に、関係 $z=\varphi(\zeta)$（ただし $\zeta$ の中に $y$ はない）が常に関係 $z=\psi(\vartheta)$ を伴うことを示す。したがってすべての量 $z$ は $\vartheta$ によって有理的に表せる。

残るのは、より困難な主張、すなわち $y$ も $\vartheta$ によって有理的に表せることを証明することだけである。まず $y$ が $\vartheta$ に\emph{代数的に}依存することを示す。仮定により、各 $y$ について、少なくとも一つの代数的に分数的な数 $\beta$ が存在し、表示 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& \beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\end{array}
\] をもつ。ここで $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ は $[\Theta]$ の多項式であり、したがって代数的に分数的な数を表せない。もし $y$ が $\vartheta$ に代数的に独立であったなら、(1) は $y$ に関して恒等的に成り立ち、$\beta=f_0(\vartheta)$ となり、$[\Theta]$ の性質に反する。

代数的依存から\emph{有理的}依存を導くため、$\Theta$ から $\Theta$ のすべての量の代数的基底 $\mathsf{H}$ を抜き出す。すると各 $y$ は $\vartheta$ の代数関数として $\eta$ にも代数的に依存する。したがって $y=y(\eta)$ によって、$(\mathsf{H})$ 上の代数体 $(\mathsf{H},y(\eta))$ が定まる。すべての $\eta$ は同時に量 $\vartheta$ \NFolio{9}{120}でもあるから、有理的依存の証明は、このような各体に対し、$\vartheta$ の有理関数である原始元が存在することを示すことに帰着する。より正確には、$y(\eta)$ に $\eta$ の多項式を掛けると性質 1 を失い、したがってそのような元になることを示す。

$(\mathsf{H})$ と $(\mathsf{H},y)$ の間には\emph{有限個の}中間体しかないことが知られている。そのうち、$\vartheta$ によって有理的に表せる原始元をもつもの、従って体の\emph{各}元が $\vartheta$ の有理関数となるものを $\mathfrak L_0=(\mathsf{H})$、$\mathfrak L_1\cdots\mathfrak L_\sigma$ とする。この条件は少なくとも常に $\mathfrak L_0=(\mathsf{H})$ について満たされる。$\mathfrak L_i$ に属する原始関数を $\frac{g_i(\vartheta)}{h_i(\vartheta)}$ とし、$g_i,h_i$ は $[\Theta]$ の多項式とする。すると、$\alpha_i$ を適当に選ばれた整数として、$[\Theta]$ の多項式 \[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta),
\] は $\mathfrak L_i$ の原始関数、または $\mathfrak L_i$ 上の代数体の原始関数であり、\srcfn{*)}{§\,5 の終わりを参照。}$\mathfrak L_i$ の任意の関数 $\psi(\eta)$ は表示 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)}
\end{array}
\] をもつ。ここで $a(\eta)$、$a_1(\eta)\cdots a_\varkappa(\eta)$ は $\eta$ の整係数多項式であり、したがって $A(\eta,\zeta_i)$ と $a(\eta)$ は $[\Theta]$ の量である。

$y$ が $\mathfrak L_i$ に関して満たす既約方程式は、(2) により \[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\] の形であり、この方程式のすべての係数は $[\Theta]$ に属する。すると関数 $y_i=f^{(i)}(\eta)\cdot y$ は、$\mathfrak L_i$ に関して同じく既約な方程式 \[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)=0
\] を満たし、それによって $[\mathsf{H},\zeta_i]$ に代数的に整に依存する。同じことは $y_i$ に $\eta$ の任意の多項式を掛けたものについても成り立つ。特に、関数 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\end{array}
\] は、すべての領域 $[\mathsf{H},\zeta_i]$ に代数的に整に依存し、それぞれ $\mathfrak L_i$ に関して既約な方程式 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\end{array}
\] によってそうである。いま $Y$ が、求める、$\vartheta$ によって有理的に表せる原始元であることを示す。例えば、代数的数 $\gamma$ が $Y$ と $[\Theta]$ によって \srcnumdisplay[3.2em]{(5)}{\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu
} と表されると仮定する。ここで $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}は $[\Theta]$ の多項式である。いま、(5) の係数領域から生じる体 $\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$ に関して $Y$ が満たす既約方程式を決定する。それは、$(\mathsf{H})$ と $(\mathsf{H},Y)$ の間にある $\mathfrak K$ と $(\mathsf{H},Y)$ の交体に関する $Y$ の既約方程式によって与えられることが知られている。ところが (3) により $(\mathsf{H},Y)$ は $(\mathsf{H},y)$ と同一である。また $\mathfrak K$ のすべての元、したがって交体のすべての元は有限個の $\vartheta$ によって有理的に表せるので、この交体は必ず $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ の一つ、例えば $\mathfrak L_\tau$ である。したがって求める既約方程式は (4) により次数 $\lambda_\tau$ であり、\srcnumdisplay[3.2em]{(6)}{Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
} である。その係数は $[\Theta]$ の多項式である。(6) により、(5) は \srcnumdisplay[3.2em]{(7)}{\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
} の形に書き直せる。ここで $K_0(\vartheta),K_1(\vartheta),\cdots$ は $\mathfrak K$ に属し、他方で $[\Theta]$ の多項式である。しかし $\gamma$ は代数的数であるから、関係 (7) は $Y$ において次数 $\lambda_\tau$ に達しておらず、したがって $Y$ に関して\emph{恒等的に}満たされる。ゆえに \[
 \gamma=K_0(\vartheta),
\] であり、すなわち $\gamma$ は $[\Theta]$ に属し、したがって代数的整数である。

$\gamma$ が $Y$ と $[\Theta]$ によって表されるすべての代数的数を走るとき、$(\mathsf{H},Y)$ と対応する体 $\mathfrak K$ との交体は常に $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ だけを走り、上の議論はすべて有効である。すなわち、\emph{$Y$ を $[\Theta]$ に有理的整添加しても、代数的に分数的な数は表されない。} したがって $Y$ はもはや性質 1 をもたない。2) または 3) により、それは量 $z$ または $\vartheta$ であり、したがって有限個の $\vartheta$ によって有理的に表される。(3) により同じことは $y$ にも成り立つ。\emph{$\Theta$ がすべての数の有理基底であることが証明された。} 逆に、付帯条件付きの任意の有理基底は、整列において $\Theta$ を先に置くことにより 1), 2), 3) に従って構成できる。したがって次が証明された。\emph{1), 2), 3) によって与えられた構成は、すべての数に対する付帯条件付きの最も一般の有理基底に導く。}

\par\Needspace{9\baselineskip}\begin{center}§ 8.\\[0.3em]\textbf{領域 $\mathfrak G$ および $\mathfrak H$ の類への分割。\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, Crelles Journal 137 (1910) を参照。とくに §§\,23, 24。（§\,23 では代数的基底の存在がすでに証明されている。）}}\end{center}\nopagebreak[4]

最も一般の領域 $\mathfrak G$ \NFolio{9}{122}および $\mathfrak H$ の問題と並んで、さらに\emph{本質的に異なる}領域の問題が生じる。これは、以下でより正確にする意味で、同じ構成原理によって生成できない領域のことである。このことは、これらの領域を類へ分割することへ導く。

\emph{二つの領域の元を一対一に対応させることができ、しかも一方の領域の任意の二元の和および積が、対応する他方の元の和および積に常に対応するならば、その二つの領域は同じ類に属する、または同型であるという。} この定義から、任意の同型関係のもとで零元と単位元はそれ自身に対応し、有限個の元の間のすべての代数関係は対応する元について保たれ、逆も成り立つことが従う。特に単位元のほか、すべての有理数はそれ自身に対応する。一方、代数的数全体、同様に代数的整数全体はそれ自身へ移るが、個々の代数的数は共役に対応してもよい。

まず、固定された代数的基底 $\mathsf{H}$ を含むすべての領域 $\mathfrak G$ の全体 $\mathfrak M(\mathfrak G)$ からの任意の領域は、別の代数的基底 $\mathsf{H}^*$ に属する全体 $\mathfrak M^*(\mathfrak G)$ からのある領域に同型であることに注意する。実際、全複素数体は任意の代数的基底から\emph{代数}拡大によって生じ、したがって基底と同じ濃度をもつ。\srcfn{**)}{Steinitz, §§\,23, 24.} したがって $\mathsf{H}$ と $\mathsf{H}^*$ は同じ濃度をもち、求める同型写像は基底量 $\eta_i$ を $\eta_i^*$ に対応させることで得られる。\srcfn{***)}{もちろんこの結論は、二つの\emph{有理}基底 $\Theta$ と $\Theta^*$ に属する集合 $\mathfrak N(\mathfrak G)$ と $\mathfrak N^*(\mathfrak G)$ には成り立たない。また、$\Theta$ と $\Theta^*$ の相互の有理的表現可能性から $\mathfrak N(\mathfrak G)$ と $\mathfrak N^*(\mathfrak G)$ の同型を推論することもできない。しかし、体 $(\Theta)$ と $(\Theta^*)$ の間の同型関係は得られる。} 他方、$\mathfrak M(\mathfrak G)$ は、§§\,2, 3, 5 の例から従うように、\emph{同型でない}、すなわち\emph{本質的に異なる}領域 $\mathfrak G$ を含む。実際、すべての代数関係は同型写像のもとで保たれるから、代数的基底は再び代数的基底に対応しなければならない。しかし §§\,2, 3 \NFolio{9}{123}は、汎関数領域および加群領域が、Zermelo 領域のすべての基底性質を満たすような代数的基底をもたないことを示した。§\,2 の汎関数領域は代数的整閉であるから、部分集合 $\mathfrak M(\mathfrak H)$ も本質的に異なる領域 $\mathfrak H$ を含む。

いま、基底構成と同様に、$\mathfrak M(\mathfrak G)$ から部分集合 $\mathfrak L(\mathfrak G)$ を取り出す方法を示す。$\mathfrak L(\mathfrak G)$ のすべての領域 $\mathfrak G$ は本質的に異なり、一方で $\mathfrak M(\mathfrak G)$ の任意の領域、したがって任意の領域 $\mathfrak G$ は $\mathfrak L(\mathfrak G)$ のある領域に同型である。$\mathfrak M(\mathfrak G)$ を整列 $\Omega$ にかける。すると $\mathfrak M(\mathfrak G)$ の領域 $\mathfrak G$ は、先行するもののいずれかに同型である場合も、そうでない場合もある。先行するどの領域にも同型でない領域 $\mathfrak G$ は集合 $\mathfrak L(\mathfrak G)$ をなし、構成により、これは本質的に異なる領域 $\mathfrak G$ だけを含む。帰納法の議論はまた、$\mathfrak M(\mathfrak G)$ の任意の領域が $\mathfrak L(\mathfrak G)$ のある領域に同型であることを示す。もしこれが失敗する最初の領域が $\mathfrak G_1$ であったなら、$\mathfrak G_1$ は $\mathfrak L(\mathfrak G)$ に属するか、または先行する領域 $\mathfrak G_0$ に同型である。後者は仮定により $\mathfrak L(\mathfrak G)$ のある領域に同型である。したがって $\mathfrak G_1$ についても同じことが成り立つはずである。任意の領域 $\mathfrak G$ は何らかの集合 $\mathfrak M^*(\mathfrak G)$ に属し、したがって $\mathfrak M(\mathfrak G)$ のある領域に同型であるから、\emph{領域 $\mathfrak G$ の類全体は $\mathfrak L(\mathfrak G)$ によって代表される。}

$\mathfrak L(\mathfrak G)$ の領域 $\mathfrak G$ において、基底量 $\eta$ を別の基底の $\eta^*$ で置き換えると、上で示したように $\mathfrak G$ に同型な領域が生じる。逆に、$\mathfrak G^*$ を任意の領域とし、それが $\mathfrak L(\mathfrak G)$ の領域 $\mathfrak G$ に同型であると仮定する。基底量 $\eta$ が $\mathfrak G^*$ の量 $\eta^*$ に対応するなら、これらは再び代数的基底をなし、$\mathfrak G^*$ は、$\mathfrak G$ が $\eta$ の関数として含むのと同じ代数関数、またはその共役を、$\eta^*$ の関数として含む。したがって \emph{$\mathfrak G$ に同型な任意の領域}は、$\mathfrak G$ において、また $(\mathsf{H})$ に関するその共役\srcfn{*)}{$\mathfrak G$ に共役なこれらの領域の元は、II により確かに $\mathfrak G$ の元によって\emph{有理的に}表せるが、必ずしも\emph{整かつ有理的に}表せるわけではない。したがって共役は $\mathfrak G$ と異なり得る。} において（それらが $\mathfrak G$ と異なる場合には）、代数的基底 $\mathsf{H}$ に可能なすべての代数的基底を走らせることによって生じる。$\mathfrak L(\mathfrak G)$ の固定された各領域 $\mathfrak G_i$ から、このようにして類 $\mathfrak K_i$ が得られる。これは $\mathfrak G_i$ に同型なすべて、かつそれだけの領域 $\mathfrak G$ を含む。ただし、各領域が何度も、あるいは無限にしばしば現れる可能性がある。$\mathfrak K_i$ からは、上の手続きにより、$\mathfrak G_i$ に同型な各領域を一度だけ含む部分集合 $\mathfrak K_i^*$ を再び取り出すことができる。$\mathfrak K_i^*$ がすべての類を走ると、すべての領域 $\mathfrak G$ \NFolio{9}{124}の全体が、各領域一度かぎりで得られる。類 $\mathfrak K_i$ を特徴づけるには、もちろん $\mathfrak G_i$ の代わりに、その類の任意の他の領域を用いることができ、その領域から上のように $\mathfrak K_i$ のすべての領域を導ける。要約すると次の通りである。

\emph{$\mathfrak M(\mathfrak G)$ から部分集合 $\mathfrak L(\mathfrak G)$ を取り出し、$\mathfrak L(\mathfrak G)$ の領域 $\mathfrak G$ が類の全体と一対一に（重複なく）対応するようにすることができる。その際、$\mathfrak G_i$ から対応する類 $\mathfrak K_i$ が生じるのは、$\mathfrak G_i$ において、また $(\mathsf{H})$ に関するその共役において、$\mathsf{H}$ に可能なすべての代数的基底を走らせることによってである。$\mathfrak K_i^*$ が $\mathfrak K_i$ の互いに異なるすべての領域を表し、$\mathfrak K_i^*$ がすべての類を走ると、すべての領域 $\mathfrak G$ の全体が、各領域一度かぎりで生じる。}\srcfn{*)}{ここで $\mathfrak
M(\mathfrak G)$ は §§\,6, 7 に従って構成されるべきである。§\,7 により代数的基底 $\mathsf{H}$ を、それから生じるすべての付帯条件付き有理基底 $\Theta$ へ拡張し、各 $\Theta$ に対して §\,6$^{\mathrm b}$ により、$\Theta$ を含むすべての領域 $\mathfrak G$ の全体 $\mathfrak N(\mathfrak G)$ を形成する。}

代数的に整な超越数から成る領域 $\mathfrak H$ についても類似の主張が成り立つ。

\par\Needspace{5.8\baselineskip}\begin{center}§ 9.\\[0.3em]\textbf{領域 $\mathfrak G$ の可算無限個の類の例。}\end{center}\nopagebreak[4]

§\,4$^{\mathrm b}$ と §\,6$^{\mathrm b}$ で与えた構成の濃度は、それぞれの注から、すべての整列の濃度、したがって連続体の濃度を $c$ とすれば $2^c$ に等しいと読み取れる。しかしそこから、一度だけ数えたすべての領域 $\mathfrak G$ の全体の濃度について、ましてすべての類の濃度について、何らかの結論を引き出すことはできない。類の数が有限でないことは、§\,5 のものに類似する可算無限個の領域 $\mathfrak G$ の例によって示す。これらはすべて本質的に異なることが分かり、したがって可算無限個の類を与える。\srcfn{**)}{§\,5 の領域 $\mathfrak G$ も同様に可算無限個の類を与えるが、証明はやや複雑である。}

§\,5, (1) と類似に、\emph{領域 $\mathfrak G_\sigma$ を、量の全体} \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\end{array}
\] \emph{から成るものとする。ここで $a_i(\eta)$ は $\eta$ に関する $i$ 次元の斉次形式を表す。また加群 $\mathfrak M_\sigma$ は、$\eta$ に関する $\sigma$ 次元のすべての冪積を基底として含み\srcfn{***)}{もちろん、個々の $z$ の中では、加群において\emph{有限}個の $\eta$ の冪積だけが現れる。}、$\eta$ のすべての代数的整関数を乗数として含む。} 二つの領域 $\mathfrak G_\sigma$ と $\mathfrak G_\tau$ $(\sigma\ne\tau)$ の間の同型関係のもとで、加群 $\mathfrak M_\sigma$ と $\mathfrak M_\tau$ は必ず同型に対応しなければならないことを示す。すると不可能性は容易に従う。$\mathfrak G_\tau$ \NFolio{9}{125}の不定元を $\zeta$ と書く。同型関係のもとで、これら $\zeta$ に $\mathfrak G_\sigma$ の量 $f(\eta)$ が対応するとする。同型関係は商を取ることのもとで保たれるので、$\zeta$ のすべての代数的整関数から成る領域 $\mathfrak G_\zeta$ は、$f(\eta)$ に代数的に整に依存するすべての関数から成る\emph{代数的整閉領域} $\mathfrak T$ に対応し、したがって $\eta$ においても代数的に整である。

(1) が $\mathfrak M_\tau$ の量に対応すると仮定する。すると $\mathfrak M_\tau$ の加群性により、(1) に $\mathfrak T$ の任意の量 $\psi(\eta)$ を掛けたものも $\mathfrak G_\sigma$ に属さなければならない。すなわち式で書けば \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] である。すべての $\eta$ を 0 に等しく置くと $a_0\cdot\psi(0)=b_0$ となり、(2) は \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] となる。$\psi(\eta)$ のほかに、関数 \[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\] もすべての $\nu$ について $\mathfrak T$ に属する。また $\chi_\nu(0)=0$ であるから、(3) と類似の式は \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\end{array}
\] である。$\chi_1=\psi(\eta)-\psi(0)$ とその $\varkappa-1$ 個の共役との積を $A(\eta)$ とし、その次数を $\lambda$ とする。$\chi_1(0)=0$ なので、$A(\eta)$ は少なくとも一次元の項から始まらなければならない。(4) から \[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\end{array}
\] を得る。したがって $a_0\ne0$ なら、§\,3 と同様に $\lambda>\nu\varkappa$ である。しかし $\nu<\frac{\lambda}{\varkappa}$ は $\mathfrak T$ の代数的整閉性に矛盾するので、必ず $a_0=0$ である。いま (4) から \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1};
\end{array}
\] を得る。ここから、$A(\eta)$ が少なくとも一次元の項から始まるので、$c_1^{(\nu)}(\eta)=0$ である。したがって (5) と完全に同様に、すべての $\nu$ について \[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa}
\] となり、従って $a_1(\eta)=0$ である。このように続けると、(5) と (6) を交互に適用して \[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\] を得る。$\mathfrak G_\tau$ に関しても同様の考察が成り立つから、\emph{$\mathfrak G_\sigma$ と $\mathfrak G_\tau$ $(\sigma\ne\tau)$ の任意の同型関係のもとで、加群 $\mathfrak M_\sigma$ と $\mathfrak M_\tau$ は同型に対応する。}

例えば $\sigma>\tau$ と仮定する。不定元 $\zeta$ には $\mathfrak G_\sigma$ の量 $f(\eta)$ が対応していた。そして $\mathfrak G_\tau$ のすべての量は $\zeta$ の多項式 mod. $\mathfrak M_\tau$ \NFolio{9}{126}によって表されるから、$\mathfrak M_\tau$ と $\mathfrak M_\sigma$ の対応は、$\mathfrak G_\sigma$ のすべての量が $f(\eta)$ の多項式 mod. $\mathfrak M_\sigma$ として得られることを意味する。$\sigma>\tau\geqq1$ であるから、不定元 $\eta$ は確かに $\mathfrak M_\sigma$ に属さない。したがって、それらが $f(\eta)$ によって mod. $\mathfrak M_\sigma$ で整かつ有理的に表せる以上、線型項が消えない $f(\eta)$ が存在しなければならない。そこで \[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\] \[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad a_0\ne0\text{ のとき};
\] \[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad a_0=0\text{ のとき}.
\] とする。いま $\zeta^\tau$ は $\mathfrak M_\tau$ に属するが、$[f(\eta)]^\tau$ は $0$ 次元または $\tau$ 次元の消えない項から始まり、$\tau<\sigma$ であるため $\mathfrak M_\sigma$ に属し得ない。これは上で導いた $\mathfrak M_\sigma$ と $\mathfrak M_\tau$ の対応に反する。$\tau>\sigma$ の場合は $\eta$ と $\zeta$ を入れ替えれば同時に扱われる。したがって、\emph{領域 $\mathfrak G_\sigma$ と $\mathfrak G_\tau$ は} \emph{同型でない、すなわち本質的に異なる}ことが示された。\emph{ゆえに、領域 $\mathfrak G_i$} $(i=1,2,\cdots$ 以下無限に $)$ \emph{によって、領域 $\mathfrak G$ の可算無限個の類の例が与えられる。}

\emph{注。} 任意の二つの領域 $\mathfrak G_i$ は非同型であるが、\emph{二つの領域について}、それぞれが他方の一部に同型であるということは十分起こり得る。\srcfn{*)}{この振る舞いは体にも起こり得る。Steinitz, 前掲論文, 末尾を参照。} 例えば $\tau=1$ とし、$\sigma$ を任意とする。\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\] 対応 $\zeta=\eta$ は $\mathfrak G_\sigma$ を $\mathfrak G_1$ の真の約数にする。逆に、$\mathfrak G_1$ と $\mathfrak G_\sigma$ の間の一対一対応 $\zeta=\eta^\sigma$, $\eta=\sqrt[\sigma]{\zeta}$ は、$\mathfrak G_1$ を $\mathfrak G_\sigma$ の真の約数にする。したがって各 $\mathfrak G_\sigma$ はそれ自身の真の約数にも同型である。共通部分の概念とは対照的に、共通部分類、すなわち、その各領域が他のすべての類のすべての領域の\emph{真の}約数に同型であるような類という概念は存在しない。少なくとも、一意に定まる概念としては存在しない。

\par\Needspace{5.8\baselineskip}\begin{center}§ 10.\\[0.3em]\textbf{任意の体の整な量。}\end{center}\nopagebreak[4]

前節までの展開は、領域 $\mathfrak G$ の定義性質 III と IV に\emph{代数的}数を含めないかぎり、領域 $\mathfrak G$ については、全複素数の全体が体をなすという事実だけに依拠していた。\srcfn{**)}{§\,7 でのみ、有理数の「素体」が無限個の元を含むという仮定をさらに用いた。しかし有限個の元だけをもつ素体の場合、この節は、これから見るように、単に消える。} 領域 $\mathfrak H$ \NFolio{9}{127}については、さらにこの体が代数的閉であるという事実に依拠していた。したがって得られた結果は、Weber および E. Steinitz\srcfn{*)}{前掲論文, 序論。} に従って「二つの演算、加法と乗法をもつ元の系であり、それらが結合律と交換律に従い、分配律で結びつき、逆演算を無制限かつ一意に許すもの」\srcfn{**)}{零による除法だけは除かなければならない。} として抽象的に定義される\emph{最も一般の体}へ直接一般化できる。

そのような体はすべて単位元を含み、したがって単位元から加法、乗法およびその逆演算によって導かれる「素体」を含む。この素体は、有理数の型（標数 0）であるか、または素数 $p$ の剰余類系の型（標数 $p$）である。\srcfn{***)}{Steinitz, §\,4.} そのとき\emph{素体の整な量}は、単位元から加法および減法によって生じる量としてよく定義される。標数 $p$ の素体では、整な量はすでに素体を尽くし、素体の分数的量は存在しない。任意の代数的閉体は「絶対代数体」を含む。これは素体に、素体上代数的なすべての元を添加して得られる。したがって標数 0 の体では、これは全代数的数の体の型である。すると\emph{絶対代数体の代数的に整な量}は、素体の整な量（または同じことだが単位元）上代数的に整なすべての量としてよく定義される。標数 $p$ の体では、したがって絶対代数体の代数的に分数的な量も存在しない。これらの準備的注意の後、「整」量および「代数的に整」量の定義を任意の体、あるいは代数的閉体に移すことができる。\emph{体 $\mathfrak K$ の整な量}とは、\emph{$\mathfrak K$ の量から成る整域 $\mathfrak G$ で、その商体\srcfn{$\dagger$)}{すなわち、$\mathfrak G$ の量の対の商すべてから成る体。} が $\mathfrak K$ を尽くし、単位元を含むが素体の分数的量を含まないもの}として定義される。

\emph{代数的閉体 $\mathfrak L$ の代数的に整な量}とは、\emph{$\mathfrak L$ の量から成る代数的整閉な整域 $\mathfrak H$ で、その商体が $\mathfrak L$ を尽くし、単位元を含むが絶対代数体の代数的に分数的な量を含まないもの}として定義される。

\NFolio{9}{128}標数零の体については、前節までで得られた結果がそのまま適用される。ただし「代数的数」を、素体、あるいは絶対代数体の量で置き換えるだけでよい。標数 $p$ の体については、素体が分数的量を含まないため、結果はさらに単純化する。すなわち有理基底および添加される系に対する付帯条件が単に消える。\srcfn{*)}{この節の第一の注を参照。} したがって結果は次の通りである。\emph{抽象的定義は、標数 $p$ の体の整な量として、任意の有理基底から導かれるすべての整域、体自身、およびこれらの領域と体との間にある任意の整域を許す。} 対応して、\emph{素標数の代数的閉体の代数的に整な量としては、代数的基底から導かれる領域と体自身との間にある任意の代数的整閉な整域、二つの境界領域を含むものが得られる。} したがって素標数の最も一般の体では、対応する素体の場合と同様に、整と分数との区別は消える。

\medskip
Erlangen, 1915 年 3 月 30 日。

\PaperStart{10}{1916}{同型写像の関数方程式}\NFolio{10}{536}
\setcounter{footnote}{0}

\relax
\begin{center}
{\Large\bfseries 10. 同型写像の\\ 関数方程式}\par
\vspace{0.75em}
著者\par
\vspace{0.75em}
エミー・ネーター（ゲッティンゲン）\par
\vspace{1em}
Math. Ann. 77 (1916), 536--545 頁
\end{center}

\vspace{3em}

Dedekind\srcfn{*)}{例えば Dirichlet-Dedekind, Vorlesungen über Zahlentheorie（第 4 版）, Supplement XI, \protect\Example{55}§\,161 を参照。群論にならった 「同型写像」または「同型」 という名称は後の文献にはじめて現れる。Dedekind は「体の置換」と呼んでいる。} によれば、\emph{体} \(\Afield\) \emph{からある系} \(\Bfield\)（これも後から同じく体であることが分かる）\emph{への同型写像}とは、\emph{次のような一価の対応をいう。すなわち、} \(\Afield\) \emph{の各元に対して} \(\Bfield\) \emph{の元がただ一つ対応し、しかも} \(\Afield\) \emph{の任意の二元の和、差、積、商には、一意に対応する} \(\Bfield\) \emph{の元の和、差、積、商が常に対応する。}

そのような写像が、上の意味で一価な関数 \(f(z)\) によって媒介されるものとする。\(z\) が体 \(\Afield\) のすべての元 \(x,y,\cdots\) を走るとき、\(f(z)\) は次の関数方程式によって特徴づけられる。\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\] \emph{以下では、} \(x,y,\cdots\) \emph{がすべての実数および複素数を走るときの、これらの関数方程式の最も一般の一価解} \(f(z)\) \emph{を与える。すなわち、全複素数体の同型写像を与える最も一般の関数} \(f(z)\) \emph{を与える。}\srcfn{**)}{この問題は Landau 氏から折にふれて私に提示された。後に気づいたことだが、解の\emph{一部}はすでに H. Lebesgue: Sur les transformations ponctuelles, transformant les plans en plans. Atti Acad. Torino, 1906/07 に現れており、また A. Ostrowski: Über einige Fragen der allgemeinen Körpertheorie. Crelles Journal 143 (1913), §\,2 にも暗黙に含まれている。} 任意の体に対する解もまったく同様に得られる。

G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, 459 頁 (1905).} \NFolio{10}{537}は、すべての数の\emph{線型}基底によって関数方程式 (1) の最も一般の解を構成した。ここで (1) から (4) の解、したがって有理演算および代数演算が不変となる写像関数に対して与える構成は、すべての数の\emph{有理}基底および\emph{代数的}基底を用いる。1 で同型写像をより詳しく論じた後、2 で \(f(z)\) に対する必要条件を与え、3 でそれらが十分条件でもあることを認め、それによって実際の構成に至る。\srcfn{**)}{私の論文 Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen, Math. Ann. 77, 103 頁 (1915), とくに §§\,8, 10 の平行した考察を参照。} 既知の例外 \(f(z)=z\) または \(\overline z\) を除いて、(1) から (4) の解は不連続である。4 ではさらに、それらが極端に不連続であることを示す。これは G. Hamel が (1) の実解について証明した事実であるが、複素領域では必ずしも満たされない。\srcfn{***)}{Hamel の用語「全く不連続」は、他の文献では別の意味で用いられている。}

\medskip
1. まず、関数方程式 (1) から (4) からいくつかの帰結を引き出す。これは一般の体 \(\Afield\) に対して直接行う。(1) から、一価性により \(f(0)=0\) が従う。\(f(y)\) が消えなければ、元の \(y\) も消えることはできない。したがって関数方程式 (1) から (4) は、\emph{すべての値} \(f(z)\) \emph{から成る像の系} \(\Bfield\) \emph{が再び体をなす}ことを示す。逆に、初期条件 \(f(0)=0\) を課せば、(2) から関数 \(f(z)\) の一価性が従う。したがって、\emph{一価性の要求と初期条件} \(f(0)=0\) \emph{とは同値である}。(4) から \(f(z)\) は恒等的には消えないことが従い、さらに (3) から \(f(z)\) は \(z=0\) に対してだけ消える。実際、\(f(y)=0\) かつ \(y\ne0\) ならば、\(\frac{z}{y}\) も \(\Afield\) に属するので \[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\] となり、\(f(z)\) が恒等的に消えることになるが、これは (4) に反する。したがって \(f(x)=f(y)\) から \(x=y\) が従う。すなわち \(f(z)\) の各値にも \(z\) のただ一つの値が対応する。\emph{\(f(z)\) は} \(z\) \emph{の一対一対応関数である}。関数方程式が示すように、逆関数によって媒介される写像もまた同型である。すべての有理演算は有限個の加法、乗法およびそれらの逆演算から構成されるから、次のようにも言える。\emph{同型写像によって、} \(\Afield\) \emph{の元と} \(\Bfield\) \emph{の元との間に一対一の関係が確立され、その関係において、} \(\Afield\) \emph{のそれぞれ有限個の元の間に成り立つすべての有理関係} \[
F(x,y,\cdots,t)=0
\] \emph{は} \(\Bfield\) \emph{において保存され、逆もまた成り立つ。}

さらに注意しておくべきことは、体に対しては、\(f(z)\) はすでに関数方程式 \NFolio{10}{538}(1) と (3)、\(f(z)\) が恒等的には消えないという要求、および初期条件 \(f(0)=0\) によって特徴づけられる、ということである。実際、(1) において \(x\) を \(\Afield\) に属する元 \((x-y)\) で置き換えれば (2) が従う。そして (2) と \(f(0)=0\) から \(f(z)\) の一価性が得られる。上で示したように、さらに (3) において \(x\) を \(\Afield\) に属する元 \(\frac{x}{y}\) で置き換えれば、\(y\ne0\) のとき \(f(y)\) は消えないことが従う。したがって (4) の妥当性と同時に一対一性が得られる。体の代わりに整域 \(\Jdom\) を基礎に置くならば、\(\frac{x}{y}\) は \(\Jdom\) に属するとは限らず、(3) から一対一性を結論することはできない。しかしここでは、次の最もよく知られた定式化で十分である。同型写像とは、\(\Jdom\) と \(\Jdom'\) の元の間の\emph{一対一}対応であり、和と積には常に和と積が対応するような対応である。\srcfn{*)}{第 1 項については Dedekind, 前掲論文, §\,161 を参照。}

\medskip
2. 以下では簡単のため、\(\Afield\) の代わりに、すべての実数および複素数から成る体 \(\Cfield\) を基礎に置く。まず問題となるのは、\(f(z)\) がとる値の系の考察である。(3) または (4) から \(f(1)=1\) が従い、さらに関数方程式によって、すべての\emph{有理数} \(\alpha\) について \(f(\alpha)=\alpha\) が従う。したがって、\emph{写像のもとで各有理数は自分自身に対応する}。\emph{代数的数} \(\beta\) は有理数係数の既約方程式 \(F(\beta,\alpha)=0\) を満たすから、1 と先の注意により、\(f(\beta)\) についても \(F(f(\beta),\alpha)=0\) が成り立つ。したがって、\emph{各代数的数は自分自身またはその共役の一つへ移る}。また一対一性により、代数的数全体には再びすべての代数的数から成る体が対応する。\emph{超越数}の挙動を認識し、同時に共役値を分離するために、\emph{すべての数の有理基底}\srcfn{**)}{整超越数に関する私の引用論文 §\,6 を参照。} を基礎に置く。すなわち、すべての数を有理的に、つまり有理数係数で\srcfn{***)}{有理関数とは、常に、その係数も\emph{有理}数であるものを意味する。} 表すことを可能にする数 \(\vartheta\) の系 \(\Theta\) であって、少なくとも一つの整列のもとで、どの基底数も有限個の先行する基底数によって有理的に表せないような系である。この基底の存在は、線型基底および代数的基底の場合とまったく同様に整列定理から従う。\(\Cfield\) \NFolio{10}{539}を整列 \(\Omega\) のもとに置く。すると各数は、有限個の先行する数によって有理的に表せるか、または先行するものから有理的に独立である。後者の数が基底 \(\Theta\) をなし、帰納法により、実際にすべての数が有限個の \(\vartheta\) によって有理的に表せることが分かる。

各基底数 \(\vartheta\) に対して切片体 \(\Kfield(\vartheta)\) を定義する。これは整列において \(\vartheta\) に先行する基底数のすべての有理結合から成る。最初の基底数の切片体としては、すべての有理数から成る体 \(\Rfield\) を考える。\(\vartheta\) は \(\Kfield(\vartheta)\) に関して二種類の挙動を示し得る。すなわち、\(\Kfield(\vartheta)\) に代数的に従属であるか、代数的に独立であるかである。1 により、\(\Cfield\) で成り立つすべての関係は像の体でも成り立ち、逆もまた成り立つから、\(\vartheta\) に対応する値 \(f(\vartheta)\) の全体は像領域の基底をなし、\(\Theta\) 自身の整列によって整列される。したがって、特に切片体 \(\Kfield(\vartheta)\) には切片体 \(\Kfield(f(\vartheta))\) が対応する。そして \(\vartheta\) が \(\Kfield(\vartheta)\) に代数的に従属または独立であるに従い、\(f(\vartheta)\) も \(\Kfield(f(\vartheta))\) に関して同じ性質をもつ。従属の場合には、\(\vartheta\) と \(f(\vartheta)\) の既約方程式も対応する。それぞれ \(\Kfield(\vartheta)\) から代数的に独立である値 \(\vartheta\) の全体は、再び帰納法が示すように、\emph{すべての数の代数的基底}\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen, §\,1, Math. Ann. 75 (1914) を参照。} をなす。すなわち、すべての数を代数的に表すことを可能にし、しかもそれら自身の間には代数関係が存在しないような数 \(\eta\) の系 \(\mathsf{H}\) である。この代数的基底 \(\mathsf{H}\) には、像領域において再び代数的基底 \(\mathsf{Z}\) が対応する。一対一性により、これは \(\mathsf{H}\) と同じ濃度をもつ。すなわち連続体の濃度である。代数拡大によって濃度は増加しないことが知られているからである。\srcfn{**)}{E. Steinitz: Algebraische Theorie der Körper. Crelles Journal 137 (1910), §\,24 を参照。} しかし値 \(f(\vartheta)\) が分かれば、すべての値の系に対して \(f(z)\) はただちに得られる。なぜなら、\(z=\psi(\vartheta)\) から常に \(f(z)=\psi(f(\vartheta))\) が従うからである。

\medskip
3. いま、上で得られた必要条件が実際に \(f(z)\) の構成も与えることを示す。代数的基底 \(\mathsf{H}\) に一対一に対応する基底 \(\mathsf{Z}\) を、次のように構成して \(\mathsf{H}\) に対応させる。すべての数の代数的基底 \(\mathsf{Z}'\) を与える第二の整列 \(\Omega'\) を基礎に置く。\(\mathsf{Z}\)（その元を \(\zeta\) とする）を、\(\mathsf{Z}'\) と同じ濃度、したがって \(\mathsf{H}\) と同じ濃度をもつ \(\mathsf{Z}'\) の部分集合とする。\(\mathsf{H}\) の各元 \(\eta_i\) \NFolio{10}{540}に、（同じ番号をもつ）一つの \(\zeta_i\) を一対一に割り当てる。その規則は、\(\zeta_i\) が、\(\eta_i\) に先行する \(\mathsf{H}\) のどの元にも割り当てられていない \(\mathsf{Z}\) の元のうち、整列 \(\Omega'\) において\emph{最初の}ものである、というものである。

ここで \(f(z)\) を\emph{次のように定義する。}
\begin{enumerate}
\item[a)] \emph{すべての有理数} \(\alpha\) \emph{に対しては} \(f(0)=0\), \(f(\alpha)=\alpha\) により；
\item[b)] \emph{代数的基底} \(\mathsf{H}\) \emph{のすべての量に対しては} \(f(\eta_i)=\zeta_i\) により；
\item[c)] \emph{有理基底} \(\Theta\) \emph{の残りのすべての量} \(\vartheta\)、\emph{すなわち切片体} \(\Kfield(\vartheta)\) \emph{に代数的に従属し、したがって} \(\Kfield(\vartheta)\) \emph{で既約な方程式} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\) \emph{を満たすものに対しては、方程式} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\) \emph{の零点として}；
\item[d)] \emph{残りのすべての値} \(z\)、\emph{すなわち} \(\Theta\) \emph{の定義により} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\) \emph{と表せるものに対しては} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\) により。\srcfn{*)}{(d) には (a) が特殊な場合として含まれる。}
\end{enumerate}
このように定義された \(f(z)\) が実際に関数方程式 (1) から (4) を満たすことを示すには、第 1 項により、(1) と (3) について示せば十分である。なぜなら \(\Cfield\) は体であり、\(f(z)\) は (a) と (b) により恒等的には消えず、さらに初期条件 \(f(0)=0\) を満たすからである。有理基底 \(\Theta\) によって \(x,y,x+y\) が次のように表されるとする：\[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\] このとき、\(f(z)\) が関数方程式 (1)：\[
f(x)+f(y)-f(x+y)=0
\] を満たすことの証明は、(d) により、\[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\] から常に \[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\] が従うことの証明と同一である。ここで \(H_1,H_2\) はその引数の\emph{整}有理関数を意味する。関数方程式 (3) もまったく同じ形の条件に導く。したがって、すべての関数方程式が満たされることは、第 1 項および第 2 項により必要でもある次の条件が成り立つことと同一である。すなわち、\emph{すべての}整有理関数 \(H(\vartheta)\) について、常に \(H(\vartheta)=0\) \emph{から} \(H(f(\vartheta))=0\) \emph{も}従い、\(H(\vartheta)\ne0\) \emph{から} \(H(f(\vartheta))\ne0\) \emph{も}従う、という条件である。後者は分母が現れるために必要である。

これが実際に成り立つことは帰納法で示される。例えば \(H(\vartheta_1\cdots\vartheta_t)\) において、基底量 \(\vartheta_t\) が \(\vartheta_1\cdots\vartheta_t\) のうち整列で最後のものであるとする。\srcfn{**)}{\(\vartheta\) について\emph{零}次である式 \(H(\vartheta)\) は写像によって自分自身に移るので、さらに調べる必要はない。} すると \(H(\vartheta_1\cdots\vartheta_t)=0\) は、\(\vartheta_t\) \NFolio{10}{541}が切片体 \(\Kfield(\vartheta_t)\) に関して満たす関係とみなせる。同様に \(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) は、\(f(\vartheta_t)\) が \(\Kfield(f(\vartheta_t))\) に関して満たす関係とみなせる。もしすべての関係 \(H(\vartheta)=0\) が \(f(\vartheta)\) についても成り立ち、かつ逆も成り立つのでなければ、ある最初の基底量、例えば \(\vartheta_0\) が存在して、\(\Kfield(\vartheta_0)\) に関して成り立つ少なくとも一つの関係が像の体では保存されないか、またはその逆が起こるはずである。ただし、それ以前の切片体 \(\Kfield(\vartheta_0)\) と \(\Kfield(f(\vartheta_0))\) は同型である。特に (a) により、\(\Theta\) の最初の基底量の切片体、すなわちすべての有理数から成る体 \(\Rfield\) は、その像の体と同型である。いま \(H(\vartheta_0)\) が次の形であるとする。\[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\] ここで \(a_i(\vartheta)\) は \(\Kfield(\vartheta_0)\) の量である。このとき二つの可能性がある。

1) \(\vartheta_0\) が \(\Kfield(\vartheta_0)\) から代数的に独立である場合。このとき \(H(\vartheta_0)=0\) は \(\vartheta_0\) について恒等的に満たされる。\srcfn{*)}{\(x,y,\cdots\) が \(\vartheta\) によって表せるため、このような形の関係は十分起こり得る。} したがってすべての係数について \(a_i(\vartheta)=0\) であり、\(\Kfield(\vartheta_0)\) と \(\Kfield(f(\vartheta_0))\) の同型性により、\(a_i(f(\vartheta))=0\) も成り立つ。ゆえに \(H(\vartheta_0)=0\) から常に \(H(f(\vartheta_0))=0\) が従う。逆に \(H(f(\vartheta_0))=0\) とする。\(\vartheta_0\) は \(\Kfield(\vartheta_0)\) から代数的に独立であるので代数的基底 \(\mathsf{H}\) に属し、したがって \(f(\vartheta_0)\) は (b) により代数的基底 \(\mathsf{Z}\) に属し、\(\Kfield(f(\vartheta_0))\) から代数的に独立である。したがってすべての \(a_i(f(\vartheta))\) が消え、同型性によりすべての \(a_i(\vartheta)\) が消える。ゆえに \(H(f(\vartheta_0))=0\) から \(H(\vartheta_0)=0\) が従い、また \(H(\vartheta_0)\ne0\) から \(H(f(\vartheta_0))\ne0\) が従う。

2) \(\vartheta_0\) が \(\Kfield(\vartheta_0)\) に代数的に従属する場合。このとき \(H(\vartheta_0)\) は、\(\Kfield(\vartheta_0)\) に関して既約な方程式 \(F(\vartheta_0)\) によって割り切れる。すなわち、\(t\) について恒等的に \[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\] が成り立つ。ところが現れるすべての係数は \(\Kfield(\vartheta_0)\) に属するので、同型な体 \(\Kfield(f(\vartheta_0))\) において対応する関係 \[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\] が成り立つ。しかも (c) により、\(f(\vartheta_0)\) は \(F(t;f(\vartheta))\) の零点となるように選ばれていた。したがって \(H(\vartheta_0)=0\) から \(H(f(\vartheta_0))=0\) が従う。

逆に \(H(f(\vartheta_0))=0\) であるとする。このとき、\(H(t;a_i(f(\vartheta)))\) が \(\Kfield(f(\vartheta_0))\) に関して既約な関数 \(F(t;f(\vartheta))\) によって割り切れることから、同型な体 \(\Kfield(\vartheta_0)\) に対して、\(H(t;a_i(\vartheta))\) が \(F(t;\vartheta)\) によって割り切れることが同様に従う。そして \(F(t;f(\vartheta))\) は \(\vartheta_0\) の既約方程式から同型関係によって生じたものであり、この関係は一対一であるから、\(F(t;\vartheta)\) は必然的に \(\vartheta_0\) を零点にもつ既約関数を表す。したがって \(H(f(\vartheta_0))=0\) から \(H(\vartheta_0)=0\) が従い、また \(H(\vartheta_0)\ne0\) から \(H(f(\vartheta_0))\ne0\) が従う。

\NFolio{10}{542}したがって、同型な切片体 \(\Kfield(\vartheta_0)\) と \(\Kfield(f(\vartheta_0))\) から、\(\vartheta_0\) および \(f(\vartheta_0)\) をそれぞれ添加することによって、やはり同型な体が生じる。これがある \(\vartheta_0\) について成り立たないという仮定は矛盾に導く。したがって、(a) \emph{から} (d) \emph{によって定義された関数} \(f(z)\) \emph{は、実際に関数方程式} (1) \emph{から} (4) \emph{の解を与え、しかも} 2 \emph{により最も一般の解を与える}ことが証明された。

\(f(z)\) の構成に用いられたすべての考察は、すべての数の全体 \(\Cfield\) が\emph{体}をなすという事実だけを用いている。したがって、それらは任意の抽象的に定義された体 \(\Afield\) に対して成り立つ。ただし、有理数体 \(\Rfield\) に対応するものは \(\Afield\) の素体である。これは、\(\Afield\) の単位元から加法と乗法およびそれらの逆演算によって導かれる体である。したがって (a) から (d) において有理数を素体の元で置き換えれば、\emph{そのようにして得られる関数} \(f(z)\) \emph{は、任意の抽象的に定義された体の最も一般の同型写像を与える。}

\medskip
4. 最後に、すべての実数および複素数から成る体 \(\Cfield\) に対して定義された関数 \(f(z)\)、すなわち \(f(z)=z\) または \(\overline z\) を除いて不連続であることが知られている関数が、\emph{極端に不連続}であることを示す。これは、任意の実数または複素数 \(z_0\) の任意の近傍に、\(f(z)\) が任意に指定された値 \(Z_0\) にいくらでも近づくような値 \(z\) が存在する、という意味である。この極端な不連続性は、G. Hamel が前掲論文で証明したように、すべての\emph{実}数について定義された関数方程式 (1) の\emph{実}解 \(\varphi(x)\) に属する。しかし、下に挙げる例が示すように、複素数上で定義された解には必ずしも属さない。Hamel は次のように論じる。\(\varphi(x)\) が \(C\cdot x\) と異なるならば、線型基底\srcfn{*)}{すべての（実）数の線型基底は、すべての（実）数を有理係数で線型に表せるような（実）数の系であって、有限個の基底数の間には有理係数の線型関係が存在しないような系として与えられる。} の値のうち少なくとも二つ、例えば \(x_1\) と \(x_2\) が存在し、\(\varphi(x_1):x_1\ne\varphi(x_2):x_2\) となる。このとき二つの方程式 \[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\] は実数 \(\alpha,\beta\) に解をもつ。したがって \(a\) と \(b\) は\emph{有理}数 \(\alpha,\beta\) によって任意に近似できる。一方、\(\alpha,\beta\) が\emph{有理}数であるため、\(\alpha\varphi(x_1)+\beta\varphi(x_2)\) は実際に \(\varphi(\alpha x_1+\beta x_2)\) を表す。この議論は複素値系では失敗する。実際、複素数上でも、(1) \NFolio{10}{543}の解であって不連続ではあるが極端には不連続でないものを与えることができる。例えば \[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x));
\] ここで \(\varphi(x)\) は実数上で極端に不連続な実解を意味する。あるいは、さらに簡単に \(\varphi(z)=\varphi(x)\) としてもよい。どちらの場合も \(\varphi(z)\) の実部は極端に不連続であるが、虚部は実部によってともに決定される。

この挙動、そして同時に関数 \(f(z)\) の挙動は、階数の概念を導入すると完全に明らかになる。\(z=x+iy\), \(\varphi(z)=X+iY\) とおき、\(\varphi(z)\) の階数を四、三、二、一と呼ぶのは、それぞれ、線型独立な関係 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] が存在しない、または一つ、二つ、三つ存在する場合である。もちろん \(c\) は実数である。

1) \(\varphi(z)\) が\emph{階数四}であるとする。このとき線型基底の値が少なくとも四つ、例えば \(z_1,z_2,z_3,z_4\) 存在して、行列式 \[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\] が消えない。したがって方程式 \[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\] は実数 \(\alpha,\cdots,\delta\) に解をもち、\(a,b,A,B\) は\emph{有理}数 \(\alpha,\beta,\gamma,\delta\) によって任意に近似できる。さらに \[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\] である。したがって一般には、解 \(\varphi(z)\) は複素数上でも極端に不連続である。\(z_0=a+ib\) の近傍における \(\varphi(z)\) の\emph{不連続値}は\emph{二次元線型多様体をなす}。

2) \(\varphi(z)\) が\emph{階数三}であるとする。このとき線型基底の値系が少なくとも三つ、例えば \(z_1,z_2,z_3\) 存在して、上の行列式の階数は三である。関係 \[
c_1a+c_2b+c_3A+c_4B=0
\] を満たす値 \(a,b,A,B\)、そしてそれらだけが、任意に近似され得る。\emph{不連続値}は \(z_0=a+ib\) \NFolio{10}{544}によって定まる\emph{一次元線型多様体}をなす。挙げた例が示すように、この場合は実際に起こり得る。

3) \(\varphi(z)\) が\emph{階数二}であるとする。常に二つの複素数 \(z_1,z_2\) を \(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\) となるように選べるから、関係は \[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\] の形をもつ。ここから生じる式 \[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\] は、複素数の領域における関数方程式 (1) の最も一般の\emph{連続}解を表す。

4) \(\varphi(z)\) が\emph{階数一}であるとする。この場合は複素数の領域では起こり得ない。\emph{実}数の領域では\emph{連続}解 \(\varphi(x)=C\cdot x\) を意味する。

いま、すべての実数および複素数に対して定義された\emph{関数方程式} (1) \emph{から} (4) \emph{の解} \(f(z)\) \emph{は、階数二または階数四しかもち得ない}ことを示す。階数二は、\(f(1)=1\) および \(f(i)=\pm i\) の特殊化を 3) と合わせると分かるように、二つの\emph{連続}関数 \(f(z)=z\) または \(\overline z\) だけを与える。階数一はすでに上で排除されたので、階数三を排除すればよい。そこで、少なくとも一つの関係 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] が存在し、したがって \(f(z)\) が階数三、または場合によってはより低い階数であると仮定し、この仮定のもとでは常に後者の場合が起こることを示す。再び \(f(1)=1\), \(f(i)=\pm i\) の特殊化から、関係は \[
c_3(X-x)+c_4(Y\mp y)=0,
\] へ移る。ここで \(c_3\) と \(c_4\) は同時には消えない。まず例えば \(c_4=0\) とする。このとき関係 \((X-x)=0\) は、純虚数 \(z\) にも純虚数 \(f(z)\) が対応することを意味する。したがって任意の実数 \(\mathfrak{y}\) に対して \(f(i\mathfrak{y})=i\cdot\Yreal\) と書ける。ここで \(\Yreal\) は再び実数である。ところがこれから、\[
f(i\mathfrak{y})=\pm i f(\mathfrak{y})\quad\text{したがってまた}\quad f(\mathfrak{y})=\pm\Yreal;
\] であるから、各実数 \(z\) にも実数 \(f(z)\) が対応することが従い、\((X-x)\) によりすべての実値は自分自身へ移る。したがって \(f(z)=z\) または \(\overline z\) のみであり、実際には階数二である。\(c_3=0\), \(c_4\ne0\) の場合もまったく同様に結論される。

次に \(c_3\) と \(c_4\) がともに零でないとする。このとき関係は \[
(Y\mp y)=c\cdot(X-x)
\] \NFolio{10}{545}の形に書ける。ここで \(c\) は\emph{実数}で、零でなく有限である。これは、\(y=\pm cx\) に対して \(Y=c\cdot X\) も成り立つことを意味する。したがって関数方程式を考慮すると、任意の実数 \(\mathfrak{x}\) について \[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\] が成り立つ。ここで \(\Xreal\) は再び実数である。しかし第 1 項により、\(f(\mathfrak{x})\) に掛かる因子は恒等的に消えることができないので、割り算によって \[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\] を得る。ここで \(\sigma\) と \(\tau\) は実数で、\(\mathfrak{x}\) と \(\Xreal\) には依存しない。特に \(\mathfrak{x}=1\) に対しても実数 \(\mathfrak{X}_0\) が属するので、条件 \(1=\mathfrak{X}_0(\sigma+i\tau)\) は必然的に \(\tau=0\) を示す。したがって \(f(\mathfrak{x})=\sigma\cdot\Xreal\) である。ゆえに各実数 \(z\) にも実数 \(f(z)\) が対応する。すなわち \(y=0\) から必然的に \(Y=0\) が従う。これにより、\emph{実数の} \(z\) に対する線型関係は \(X-x=0\) に移る。\srcfn{*)}{ここでは \(c\ne0\)、したがって \(c_3\) も \(c_4\) も消えないという事実を用いている。これに対し上では \(c_4\ne0\) だけを用いた。そのため、二つのうち一つが消える場合を先に扱っておく必要があった。} 各実値は自分自身に対応する。したがって再び \(f(z)=z\) または \(\overline z\) のみであり、実際には階数二である。こうして階数三はすべての場合に排除された。一方、最初の各項の研究が示すように、不連続解は実際に存在し、それらはしたがって必然的に階数四でなければならない。ゆえに 1) により次の定理が成り立つ。\emph{「関数方程式 (1) から (4) のすべての解} \(f(z)\) \emph{は、連続解} \(f(z)=z\) \emph{または} \(\overline z\) \emph{を除いて、実数上および複素数上で極端に不連続である。」}\srcfn{**)}{Lebesgue は前掲論文で、\(f(z)\) の実部および虚部がともに \(x\) と \(y\) の非可測関数であることを示している。しかし第 4 項の初めの例 \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\) が示すように、そこから複素領域での極端な不連続性はまだ従わない。}

\medskip
Erlangen, 1915 年 10 月 30 日。

\PaperStart{11}{1918}{指定された群をもつ方程式}\NFolio{11}{221}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 11. 指定された群をもつ方程式}\par
\vspace{0.75em}
著者\par
\vspace{0.75em}
エミー・ネーター（ゲッティンゲン）\par
\vspace{1.5em}
Math. Ann. 78 (1918), 221--229 頁
\end{center}

\vspace{4em}

指定された群をもつ方程式を構成する問題は、二つの方向から攻めることができる。すなわち、根を特徴づける方向、簡単にいえば「非有理的」方向と、係数を特徴づける「有理的」方向である。

関数論的・算術的に働く「非有理的」方向には、有理数の領域におけるすべての Abel 体は円分体であるという Kronecker の定理、および二次数体に関する相対 Abel 体についての対応する定理が属する。これらの定理は、一方では、これらの特殊な有理性領域に関してすべての Abel 群が実現可能であることを与える。他方では、方程式の\emph{全体}を与え、同時にそれらによって定義される数体の構造についてより深い洞察を与える。しかし各々の定理は特殊な有理性領域に限られており、新しい有理性領域ごとに全く新しい扱いを必要とする。

代数的に働く「有理的」方向は Hilbert \protect\Example{43}の既約性定理に基づく。この定理によれば、係数の表示においてパラメータ表示に制限してよい。ここには、例えば任意の有理性領域に関して、交代群をもつ方程式が任意に多く存在することが含まれる。ここでは当然、上に述べたような、方程式で定義される体の構造についての洞察は欠ける。しかしこの「有理的」方向の利点は、群の実現可能性が\emph{すべての有理性領域に対して同時に}証明される点にある。ただし、これまで知られているパラメータ表示は一般には方程式全体を与えない。\srcfn{*)}{\emph{可解}方程式については、係数のパラメータ表示を根のパラメータ表示で置き換えることができる。最近 F. Mertens は、次数 8 のある群について、最も一般的な根の表示を与えた: 「Gleichungen 8ten Grades mit Quaternionengruppen」, Sitzb. d. Ak. d. Wiss., Wien, 第 IIa 部, 第 125 巻, 735 頁。このノートによれば、それ以前に G. Bucht も、3 次および 4 次方程式、ならびに上記の群をもつ 8 次方程式について、常に作れる正規形に対する最も一般的な根の式を与えていた: 「Über einige algebraische Körper achten Grades」, Arkiv for Math., Astron. och Physik, 第 6 巻, 第 30 号。[校正時の追記]}

以下はこの「有理的」方向への一つの寄与である。\emph{任意の有理性領域において、指定された群をもつ方程式の\emph{全体}を与えるパラメータ表示が存在する}ための\emph{十分条件}を与える。その条件とは、群に属する不変式体、すなわち \protect\Example{52}\NFolio{11}{222}Lagrange の種領域が、その領域の\emph{独立な}関数によって有理的に表示されること、つまり「最小基底」をもつことである。別の言い方をすれば、それが $n$ 個の不定元のすべての有理関数の体と同型であることである。これは、§\,2 でなお示すように、例えば 3 次および 4 次方程式に現れるすべての群について成り立つ。これらの 3 次および 4 次方程式の実際の構成と詳しい議論は F. Seidelmann の学位論文\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.} にあり、その抜粋がこの報告の直後に続く。

Lagrange の種領域の最小基底の問題は、すでに論文 「Körper und Systeme rationaler Funktionen」 (Math. Ann. 76) で述べたように、ここで説明した関連とは独立に、E. Fischer が私に対して提起したものであり、これが本研究の契機となった。\srcfn{**)}{「Rationale Funktionenkörper」 に関する予備報告の第 2 部を参照。Jahresb. d. d. Math. Vereinig., 第 22 巻, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 1.\\[0.75em]
\textbf{パラメータ表示のための十分条件。}
\end{center}\nopagebreak[4]

1. 指定された群をもつ方程式の構成をパラメータ表示に帰着できることは、Hilbert の既約性定理から従う。その内容は次の通りである。方程式 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\] があり、ここで $F_i(\lambda_1\cdots\lambda_r)$ は、独立パラメータ $\lambda_1\cdots\lambda_r$ の有理関数であり、係数は数体\srcfn{***)}{数体の代わりに一般の有理性領域を置くこともできる。} $\Omega$ に属するとする。この方程式が、$\Omega$ 係数の $\lambda_1\cdots\lambda_r$ のすべての有理関数から成る体 $\Omega(\lambda_1\cdots\lambda_r)$ に関して群 $\Gamma$ をもつならば、パラメータ $\lambda$ \NFolio{11}{223}を任意に多くの有理数で置き換えて、得られる数値方程式 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\] が $\Omega$ に関してちょうど群 $\Gamma$ をもつようにできる。そのような $g(x)$ を、より正確には $g_\Gamma$ と記す。

そこで、\emph{次のようなパラメータ表示} (1) \emph{を与えられるか}が問われる。すなわち、\emph{$\lambda_1\cdots\lambda_r$ が $\Omega$ のすべての量を走るとき、得られる数値方程式} (2) \emph{がすべての $g_\Gamma$ の\emph{全体}を走る}ような表示である。ただし、群の縮小を引き起こす $\Omega$ の量は除く。\srcfn{*)}{ここには $g(x)=0$ の重根の出現も数え入れなければならない。} 言い換えると、非線型方程式系 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\] が、$g_\Gamma$ に対応する各値系 $a_1\cdots a_n$ に対して、しかも $\Omega$ に属する量 $\lambda_1\cdots\lambda_r$ において解をもつべきである。方程式系 (3) は非線型であるから、$g_\Gamma$ の\emph{全体}を\emph{一つの}パラメータ表示で得るという要求には、初めから制限を加えなければならない。実際、この種の非線型系では、代数関係 $H(a_1\cdots a_n)=0$ を満たす特異な値系 $a_1\cdots a_n$ が常に現れ得て、そのような値系に対しては解が存在\emph{しない}。\srcfn{**)}{これは「非線型方程式系における二者択一」についての論文で、近く一般的に述べる予定である。} その場合、パラメータ表示 (1) は失敗し、補足表示が必要になる。しかし本場合では、後で示すように、$a_1\cdots a_n$ のこれらの特異値は簡単に特徴づけられる。

2. このようなパラメータ表示を得るために、さらに、根を不定元と見なしたとき、$\lambda_i$ が\emph{恒等的に、群に属する自然な無理量である}ことを要求する。これは次の意味である。(1) においてパラメータ $\lambda_1\cdots\lambda_r$ を、$\Omega$ 係数の、不定元 $x_1\cdots x_n$ の適切に選んだ\emph{有理}関数 $\varphi_1(x)\cdots\varphi_r(x)$ で置き換えると、(1) は \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\] に移るものとする。ここで $\sigma_1(x)\ldots\sigma_n(x)$ は $x_1\ldots x_n$ の基本対称関数を意味する。そして $h(x)$ は、$\Omega(\lambda_1\ldots\lambda_r)$ からこのようにして生じる有理性領域 $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ に関して、群 $\Gamma$ をもつものとする。その際、パラメータの独立性により、$\varphi_1(x)\ldots\varphi_r(x)$ も代数的に独立な関数である。

この要求を精密にするためには、$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ と群 $\Gamma$ との関係を明らかにする必要がある。そのため、まず、それに関して $h(x)$ が $h_\Gamma$ となるような最も一般の有理性領域 $K$ を定める。$\mathfrak L_\Gamma$ で、$\Gamma$ を許す $x_1\ldots x_n$ のすべての有理数係数の有理関数から成る体を表す。これは $\Gamma$ に属する「Lagrange \NFolio{11}{224}の種領域」、または $\Gamma$ の不変式体とも呼ばれる。また、$\Omega(\mathfrak L_\Gamma)$ で、$\mathfrak L_\Gamma$ を $\Omega$ に添加して生じる対応する体を表す。したがって $\mathfrak L_\Gamma$ は、$x_1\ldots x_n$ のすべての有理数係数の有理関数から成る体 $\mathfrak R(x_1\ldots x_n)$ の約体である。すると群の定義により、最も一般の領域 $K$ は、\emph{$\mathfrak L_\Gamma$ を約体として含み、かつ $\mathfrak R(x_1\ldots x_n)$ との共通部分がちょうど $\mathfrak L_\Gamma$ になるような任意の体}によって与えられる。これに対応して、$\Omega$ を含む任意の領域 $K$ について、$\Omega(x_1\ldots x_n)$ との共通部分は $\Omega(\mathfrak L_\Gamma)$ によって与えられる。とくに、われわれの要求により $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ は一つの領域 $K$ になるから、$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ と $\Omega(x_1\ldots x_n)$ との共通部分は $\Omega(\mathfrak L_\Gamma)$ によって与えられる。他方、$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ は $\Omega(x_1\ldots x_n)$ の約体であるから、$\Omega(\varphi_1(x)\ldots\varphi_r(x))$ はちょうど $\Omega(\mathfrak L_\Gamma)$ に等しくなる。したがって要求は、\emph{Lagrange の種領域 $\Omega(\mathfrak L_\Gamma)$ が、代数的に独立な関数 $\varphi_1(x)\ldots\varphi_r(x)$ を $\Omega$ に添加することで生じるべきである}、ということを意味する。このとき $r=n$ でなければならない。なぜなら $\mathfrak L_\Gamma$ は $n$ 個の代数的に独立な基本関数を含む一方、$n$ 個より多くの関数は代数的に独立ではあり得ないからである。$\varphi_1(x)\ldots\varphi_n(x)$ は $\Omega(\mathfrak L_\Gamma)$ の\emph{最小基底}を成す、と言うことにする。また、$\mathfrak L_\Gamma$ は $\Omega$ 係数の最小基底をもつ、とも言う。

3. いま重要なのは、この考察全体を反転でき、実際に求めるパラメータ表示の十分条件\srcfn{*)}{要求は 2 で 1 より拡張されたので、条件は必要条件である必要はない。} へと導けることである。そこで、$\varphi_1(x)\ldots\varphi_n(x)$ が $\Omega(\mathfrak L_\Gamma)$ の最小基底であると仮定する。さらに $\Omega$ を、$\varphi_1(x)\ldots\varphi_n(x)$ の係数を含む最小の体とする。このとき $\Omega$ は必然的に代数的数体であり、とくにすべての有理数の体 $\mathfrak R$ であり得る。$\sigma_1(x),\ldots,\sigma_n(x)$ は $\Omega(\mathfrak L_\Gamma)$ に属するから、$x_1\ldots x_n$ に関する恒等式が存在する。ここで $F_i$ はその引数の有理関数を意味する。\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\] 逆に、$\varphi_1(x)\ldots\varphi_n(x)$、したがってまた $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$ は、$\Omega(\sigma_1(x)\ldots\sigma_n(x))$ に関して既約な方程式 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\] によって、$\sigma_1(x)\ldots\sigma_n(x)$ に代数的に依存する。この式もまた $x$ における恒等式である。

(5) により、この恒等式 (6) は \[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\] に移る。そして $\varphi_1(x)\ldots\varphi_n(x)$ の代数的独立性により、(7) は $x$ においてだけでなく $\varphi_i$ においても恒等的に満たされる。すなわち、独立な\emph{パラメータ} $\lambda$ において恒等的に \[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\] \NFolio{11}{225}が成り立つ。恒等式 (8) から、方程式 \[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\] は $\Omega(\lambda_1\ldots\lambda_n)$ \emph{に関して} \emph{群} $\Gamma$ \emph{をもつ}ことが従う。実際、この恒等式は、有理的に既知である $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ が、$\Gamma$ に属する根の関数であることを示している。しかし、$\lambda_i=\varphi_i(x)$ という代入が示すように、$\Gamma$ の部分群に属する関数がさらに有理的に知られることはあり得ない。また同じ代入により、$\lambda$ はそのすべての共役とは異なる。さらに $\Omega^*$ が $\Omega$ を含む任意の数体であれば、$f(x)$ は $\Omega^*(\lambda_1\ldots\lambda_n)$ \emph{に関して} \emph{群} $\Gamma$ \emph{をもつ}。なぜなら 2 により、$\lambda_i=\varphi_i(x)$ と代入しても、$\Omega^*$ を添加した場合に群は縮小されないからである。

つぎに、1 で修正された意味において、$f(x)$ が実際にすべての $g_\Gamma$ の\emph{全体}を走ることを示さなければならない。そのため、(5) により $F_i(\lambda)$ は引数 $\lambda$ の代数的に独立な関数であることに注意する。したがって方程式系 \[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\] は、任意の値系 $a_1\ldots a_n$ に対して、後で述べる特異なものを除き、解をもつ。$\Omega^*$ に関してある $g_\Gamma$ に対応する任意の値系 $a_1\ldots a_n$ に対して、対応する $\lambda_i$ は、群に属する自然な無理量\srcfn{*)}{さらに下をも参照。} として、\emph{$\Omega^*$ の量}になる。したがって $\lambda_1\ldots\lambda_n$ がすべての値系を走れば、$g(x)$ はすべての方程式の全体を（修正された意味で）走る。その中には、\emph{$\Omega^*$ の値}が対応する $g_\Gamma$ の\emph{全体}が含まれている。逆に、Hilbert の既約性定理により、$\Omega^*$ の値 $\lambda$ には「一般に」方程式 $g_\Gamma$ も対応するから、1 で修正された意味において、\emph{パラメータ表示} (9) \emph{により、$\Omega^*$ に関するすべての $g_\Gamma$ の全体}が実際に得られる。

最後に、パラメータ表示が失敗する特異値系を求める必要がある。最小基底の関数を、分子と分母に分けて \[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\] と書く。これを恒等式 (5) に代入すると、これらが（約分なしに） \[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{または}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\] に移るものとする。したがってすべての $H_k(x)$ の積は、すべての分母 \NFolio{11}{226}$\chi_i(x)$ の積で割り切れる。根系 $\alpha_1\ldots\alpha_n$ について \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\] が成り立ち、したがっていかなる分母 $\chi_i(\alpha)$ も消えないなら、(11) を $H_k(\alpha)$ で割ることができ、\[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\] を得る。ここで $\varphi_i(\alpha)$ は分母が消えないので\emph{有限な}値を取り、方程式 $g_\Gamma$ については $\Omega^*$ の量となる。$\alpha_1\ldots\alpha_n$ を $a_k=(-1)^k\sigma_k(\alpha)$ となるように定めるなら、(12) は (10) の解系を表す。\srcfn{*)}{方程式の解法はこうして、独立関数から成る系 \[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\] の解法に帰着される。}

したがって\emph{特異}になり得るのは、\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\] となるような係数系 $a_k=(-1)^k\sigma_k(\alpha)$ だけである。すなわち、それらに対しては (11) が、上の表示にではなく $0=0$ に移る。その場合、このように定義される特異な $a_1\ldots a_n$ の中に、方程式 $g_\Gamma$ に対応するものも含まれるか、またどの数体についてそうであるかを、別に調べる必要がある。\srcfn{**)}{例えば F. Seidelmann が前掲論文で示したように、3 次および 4 次方程式の\emph{交代}群についてのみ、このような、特異値系に対応する方程式が現れる。しかもそれは、1 の三乗根の体を含む数体 $\Omega^*$ についてのみである。この場合にはそれぞれ簡単な補足表示を与えることができる。} まとめると次の定理を得る。

\textbf{定理.} \emph{群 $\Gamma$ に属する Lagrange の種領域が、$\Omega$ 係数の最小基底\srcfn{***)}{\emph{一つの}最小基底の存在から、元のものから可逆有理変換で導かれる任意に多くの最小基底の存在がただちに従う。} をもつならば、$\Omega$ を含む任意の数体 $\Omega^*$ について、$\Omega^*$ に関して指定された群 $\Gamma$ をもつ方程式の\emph{全体}は、パラメータ表示 (9) によって有理的に構成できる。ただし、パラメータ表示に関して特異なものは例外となることがあり、その場合は別に与えることができる。パラメータは、群の縮小を引き起こさない $\Omega^*$ のすべての値を走らなければならない。最小基底の係数領域 $\Omega$ がすべての有理数の体 $\mathfrak R$ に等しいならば、この構成は任意の数体に対して可能である。}

さらに Hilbert の既約性定理により、群の縮小を引き起こす $\Omega^*$ の値を除いても、パラメータ多様体は低下しない。したがってなお次が成り立つ。\emph{最小基底の存在から、$\Omega^*$ \NFolio{11}{227}に関して群 $\Gamma$ をもつ方程式の多様体は、Affekt をもたない方程式の多様体と等しいことが従う。多様体は Affekt によって低下しない。}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 2.\\[0.75em]
\textbf{特殊な方程式への応用。}
\end{center}\nopagebreak[4]

いま、3 次および 4 次方程式に現れるすべての群について、最小基底の存在を示す。そのためにまず一般に、$n$ 次方程式についてこの問題が $n-2$ 個の不定元の問題に還元されることを示す。第一の還元は、二番目に高い項を消去するための線型 Tschirnhaus 変換に対応する。第一の基底関数として $\varphi_1(x)=\sigma_1(x)$ を取る。さらに $\mathfrak L_\Gamma$ は、$x_1\ldots x_n$ の、$\Gamma$ を許すすべての\emph{斉次}形式から有理的に導かれることに注意する。$p(x_1\ldots x_n)$ をそのような形式とする。このとき \[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\] も、$\Gamma$ を許すから $\mathfrak L_\Gamma$ に属し、さらに \[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x)
\] あるいは \[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x)
\] が成り立つ。ここで $p_1(x)$ は $\mathfrak L_\Gamma$ に属し、しかも $p(x)$ より低い次元をもつ。この手続きを続けると、$\mathfrak L_\Gamma$ のすべての斉次形式、したがって一般に $\mathfrak L_\Gamma$ のすべての有理関数は、$\varphi_1(x)=\sigma_1(x)$ と斉次形式 \[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\] によって有理的に表されることが分かる。これらの結合 $y_i$ の間には線型関係 $\sum y_i=0$ がある。\emph{したがって $q(x)$ は $(n-1)$ 個の引数にのみ依存する。}

第二の還元は、$q(x)$ がその引数の\emph{斉次}形式であることに基づく。第二の基底関数として \[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)};\quad \text{ここで }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i);\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\] を取る。したがって $\varphi_2(x)$ は、$(n-1)$ 個の引数、すなわち \NFolio{11}{228}$\sum y_i=0$ を満たす $y_i$ の、一次の斉次分数関数である。$\varphi_2(x)$ によって、すべての $q(x)$ は、同じく $\mathfrak L_\Gamma$ に属する関数 \[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\] で有理的に表される。ここで $\lambda$ は $q(x)$ の次数を表す。したがって $r(x)$ は零次斉次となり、$(n-2)$ 個の\emph{引数}、すなわち $\sum y_i=0$ を満たす比 $y_1:y_2:\cdots:y_n$ だけに依存する。こうして $\mathfrak L_\Gamma$ は $
\varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
$ と、\emph{これら $(n-2)$ 個の引数に依存する $\mathfrak L_\Gamma$ のすべての関数 $r(x)$ から成る体}によって有理的に表される。\srcfn{*)}{第二項をもたない $n$ 次方程式 \[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0
\] について、この第二の還元に対応するのは、$a_2\neq0$, $a_3\neq0$ なら常に可能な代入 $y=\frac{x\cdot a_2}{a_3}$ である。これにより $f(x)$ は、因子を除いて、\[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\] に移る。すなわち、ただ $n-2$ 個のパラメータだけを含む方程式 \[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\] になる。} これで望む還元が達成される。

3 次および 4 次方程式については、したがって、一つまたは二つの引数の関数体への還元が得られる。これらには Lüroth と Castelnuovo の定理により常に最小基底が存在する。\srcfn{**)}{J. Lüroth: 「Beweis eines Satzes über rationale Kurven」, Math. Ann. 9 (1875); G. Castelnuovo: 「Sulla razionalità delle involuzioni piane」, Math. Ann. 44 (1893)。二つを超える不定元の体では最小基底が存在する必要がないことを、F. Enriques が反例によって示した。Rend. Acc. Linc., Vol. 21, 1912 年 1 月 21 日。} \emph{一つの}不定元の場合には、最小基底は\emph{有理}演算によって導かれ、したがってとくに $\mathfrak L_\Gamma$ に対して\emph{有理数係数}だけを含む。二つの不定元の場合、Castelnuovo によれば、なお代数的数体 $\Omega$ の係数をもつ基底である可能性がある。しかし実際の研究（F. Seidelmann, 前掲論文を参照）は、この場合にも各 $\mathfrak L_\Gamma$ について有理数係数の基底が得られることを示す。これはほとんど計算なしに、すでに次のことから分かる。すなわち、四元群については有理数係数の基底 \[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\] を選べる。ただし \[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\] である。さらに、交代群は三つの基底関数 $\varphi_2,\varphi_3,\varphi_4$ の巡回群へ移り、各八元群はこれらの関数のうち二つの対称群へ移る。これにより、3 \NFolio{11}{229}次および 2 次方程式の群への還元がなされる。巡回群については、有理数係数の基底は Abel によってすでに知られていた。ただしそのようには定式化されていなかった。\srcfn{*)}{Weber, Algebra（小版）, §\,93, 式 (12) を参照。} したがって次が証明された。\emph{指定された群をもつ 3 次および 4 次方程式の全体は、パラメータ表示に関して特異なものを例外とする可能性を除き、任意の有理性領域についてパラメータ表示により有理的に構成できる。その多様体は Affekt をもたない方程式の多様体と等しい。}

実際の研究（F. Seidelmann, 前掲論文を参照）は、1 の三乗根の体を含む有理性領域に関する交代群の場合にだけ補足表示が必要となり、それ以外のすべての場合にはパラメータ表示が端的に全体を与えることを示す。

なお、すべての \emph{Abel 群}についても最小基底は知られている。\srcfn{**)}{E. Fischer: 「Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen」, Gött. Nachr. 1915, および 「Zur Theorie der endlichen Abelschen Gruppen」, Math. Ann. 77 (1915)。} しかしこの場合は、群の指標から導かれる円分体を係数にもつ基底である。したがって、指定された群をもつ方程式の構成について、この場合に新しい結果は得られない。

Göttingen, 1916 年 7 月。

\PaperStart{12}{1918}{任意の微分式の不変式}\Example{10}\NFolio{12}{37}
\setcounter{footnote}{0}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries 12. 任意の微分式の不変式}\par
\vspace{0.8em}
著者\par
\vspace{0.8em}
\textbf{エミー・ネーター}（ゲッティンゲン）\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, 37--44 頁
\end{center}

\vspace{3em}
\begin{center}
1918 年 1 月 25 日の会合において F. Klein により提出。
\end{center}

微分式とは、\(n\) 個の変数 \(x_1\ldots x_n\) とその微分 \(dx_1\ldots dx_n\) との関数 \(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\) であり、二つの \(n\) 個ずつの引数の系に関して解析的であるが、必ずしも実であるとは仮定しないものをいう。いま基礎に置くのは、変数のすべての解析的変換から成る群であり、これに微分のすべての線型変換から成る群が対応する：\srcnumdisplay{(1)}{x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
} この変換によって \(f(x,dx)\) は \(g(y,dy)\) に移るものとする。\(f(x,dx)\) の\emph{不変量}とは、この群に関する不変量であり、さらにこの群が高次微分 \(d^2x,d\delta x\ldots\) および \(f(x,dx)\) の導関数に誘導する群に関する不変量である。すなわち、\emph{任意の} \(f\) について、(1) により、変数および現れるすべての微分において恒等的に \[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\] を満たす（解析的）関数 \(J\) をいう。\srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\) は、以下一貫して \[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\] の略記として用いる。ここで添字は \(1\) から \(n\) までの任意の数を表す。} 同時微分式系の不変量もまったく同様に定義される。とくに、そのような不変量が第一微分 \(dx,\delta x\) \NFolio{12}{38}だけを含み、かつそれらの微分に関する導関数だけを含んで、変数に関する導関数を含まないならば、変数が関数および微分の線型変換の中に現れることは考慮に入らない。この特殊な不変量は、不定係数をもつ微分 \(dx,\delta x\) のすべての線型変換の群に関する不変量であり、同時系の\emph{射影}不変量と呼ぶことにする。

二次の斉次微分形式については、Christoffel（Crelle 70）および Ricci（Math. Annalen 54）が、不変な構成から成る一つの系を与えている。その系により、すべての不変量はこの同時系の射影不変量になる。したがって、不変量全体の問題および同値性の問題は、線型不変式論の問題へ還元される。これを私は「還元定理」と呼びたい。完全系は可算無限個の形式から成るが、任意の有限階数 \(\varrho\) の不変量、すなわち変数に関して \(\varrho\) 階を超える導関数を含まない不変量については、有限個の形式だけから成る。

以下では、\emph{「還元定理」が任意の微分式に対して成り立つこと}を示す。ここでも、問題となるのは可算無限個の不変な構成から成る完全系であるが、各有限階数については有限個しか現れない。ただし Christoffel と Ricci は、不変量の生成および還元定理の証明を、見通しにくい消去に依拠させているのに対し、私は不変な微分過程と変分過程によって不変量を直接生成する。後者は、単に別のパラメータに関する微分過程とみなすことができる。この不変な微分過程のアルゴリズムは、Lagrange（Mécanique analytique, 第 2 部, IV 節）に続いて、Riemann（全集 XXII）および Lipschitz（Crelle 70, 72）が二次微分形式について発展させたが、還元定理までは到達しなかった。還元定理の証明に用いる補助手段は、Riemann が二次形式について導入した「正規座標」（全集 \NFolio{12}{39}XIII）である。これは、対応する変分問題において一点から出る極値曲線を直線へ変換するが、斉次微分式--\(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{容易に、\(\varPhi(\varkappa)=\varkappa^c\) となることがわかる。ここで \(c\) は任意の実または複素量を表す。}--に対してのみ存在する。しかし非斉次の場合はこの場合へ還元できる。

\begin{center}
\textbf{I. 不変量の生成。}
\end{center}

\(f(x,dx)\) の射影不変量の、一般には終わらない列は、極形式によって与えられる。微分の変換が線型であるため、\(f(x,dx)=g(y,dy)\) から \(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\) も従う。これを \(\lambda\) で展開すると、不変性を特徴づける関係が得られる：\srcnumdisplay{(2)}{\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma.\\
\vdots
\end{gathered}
}

各極形式は、変分過程 \(\bdelta\) を適用することにより、一般不変量の終わらない列を与える：\srcnumdisplay{(3)}{\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma.\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
} 関係 (2) と (3) から、(1) によって \(f(x,dx)\) の導関数の変換法則を読み取ることができるが、以下ではこれは用いない。不変量 (3) から、線型結合によって「\(\varrho\) 次変分の正規形」を得ることができる。これは \(\varrho=1\) では Lagrange に、\(\varrho=2\) では Riemann に見られるもので、\((\varrho+1)\) 階の混合微分 \(d^\varrho\delta\), \(d^{\varrho-1}\delta^2\ldots\) が消去されていることによって特徴づけられる。その形は次である：\srcnumdisplay{(4)}{\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho}.\\
\vdots
\end{gathered}
}

不変量 (4) から、Riemann の一つの着想を一般化することにより、第一微分だけを含む不変量に到達できる。このような不変量を「基本関数」と呼ぶことにする。実際、\(\varOmega_1\) \NFolio{12}{40}において微分を微分商で置き換えると、\(\varOmega_1=0\)（\(\delta x\) に関して恒等的）は、ちょうど $
f\!\left(\frac{dx}{dt}\right)
$ に属する変分問題の Lagrange 方程式を与える。そこで私は、方向 \((d+\lambda\delta)\) がこれらの Lagrange 方程式を満たす、という不変条件を課す：\srcnumdisplay{(5)}{\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\bdelta x\text{ について恒等的に}),
\end{gathered}
} ここから、代入 \(\bdelta=d+\lambda\delta\) によって、\emph{斉次な} \(f(dx)\) についてさらに \srcnumdisplay{(6)}{(d+\lambda\delta)f(dx+\lambda\delta x)=0,
} が従う。ただし一次斉次の場合は例外である。この場合には、方程式系 (5) が \((n-1)\) 個の独立条件しか表さないため、(6) を新たな条件として加えることにする。(5)、または (5) と (6) において、\(\lambda\) の零次・一次・二次の冪の係数を零とおくと、三つの不変な方程式系 \(\varphi=0\), \(\psi=0\), \(\chi=0\)（\(\bdelta x\) に関して恒等的）が得られ、これにより \(d^2x,d\delta x,\delta^2x\) を第一微分によって表すことができる。さらに次の不変な方程式系 \srcnumdisplay{(7)}{\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
} は、すべての高次微分を第一微分によって表すのにちょうど十分である。\srcfn{1)}{線型形式 \(\sum A_i\,dx_i\) だけは特別な処理を要する。ここでは方程式系 (5) が第二微分を含まないからである。} したがって、関数 (4) と不変な方程式系 (7) とを組み合わせることにより、第一微分だけを含む基本関数 \([\varOmega_\varrho]\) が得られる。ただし \([\varOmega_1]\) は恒等的に消える。

同様に、基本関数 \(h\) の微分 \(\delta h(dx,\delta x)\) から、(7) によって再び基本関数を得ることができ、これを \(h\) の「共変導関数」\([h^{(1)}]\) と呼ぶことにする。一般に \([h^{(\sigma)}]\) は \([h^{(\sigma-1)}]\) の共変導関数を表す。この二つの過程により、基本関数の二重無限列が得られる：\srcnumdisplay{(8)}{\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

\NFolio{12}{41}さらに、高次微分を第一微分によって表す方程式の左辺は、第一微分と共変的である、すなわち同じ線型変換を受けることがわかる。したがって、高次微分の代わりに、これらの左辺 \(p,q,r\ldots\) を不変量の引数として導入すると、その不変量は、導関数を別にすれば、互いに共変的な量だけに依存する。上で述べた関数 (8) の形成は、単にこれらの新しい量を導入することに帰着する。任意の不変量はそれによって不変量の和へ移り、その和から、ちょうど \(dx,\delta x\) を含み、\(p,q,r\ldots\) を含まない項を取り出すのである。

以下では、斉次性の仮定 $f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$ の下で、\emph{基本関数} (8) \emph{が求める完全系を尽くす}ことを示す。

\begin{center}
\textbf{II. 正規座標、同値性および還元定理。}
\end{center}

私は、\(f\!\left(\frac{dx}{dt}\right)\) に属する変分問題を積分することによって正規座標に到達する：\srcnumdisplay{(9)}{\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\delta x\text{ について恒等的に}),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{帰結または付加条件として}).
\end{gathered}
} \(f(dx)\) の斉次性の仮定により、この方程式系はパラメータ代入 \(t=\varkappa\cdot\tau\) のもとで自分自身へ移る。したがって、(9) によって \(\frac{d^\varrho x_i}{dt^\varrho}\) を一階導関数の関数 \(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\) として表すなら、\(\varphi_\varrho^{(i)}\) は \(\varrho\) 次斉次である：\srcnumdisplay{(10)}{\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
} いま (9) を積分するにあたり、\(t=t_0\) で初期値 $
x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
$ を与え、\srcnumdisplay{(11)}{u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
} とおく。ここで \(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\) \NFolio{12}{42}により、パラメータ \((t-t_0)\) は「極値曲線の長さ」に比例する。すると、\((t-t_0)\) の冪による展開は、(10) により \srcnumdisplay{(12)}{x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
} を与える。この展開は変数変換 \(x_i=x_i(u)\) と見ることができ、このとき量 \(u\) がまさに Riemann の正規座標である。したがって、(11) と (12) により、これらの座標は \((x_0)\) を通る極値曲線を直線に変換する。さらに任意の変数変換 \(x=x(y)\) に対して、(11) により、対応する正規座標の\emph{線型}変換 \(u=u(v)\) が対応し、その係数は任意の値系 \((x)_0\) だけに依存する。したがって微分 \(du,\delta u\) は \(u\) 自身と同じ変換を受ける。

(12) によって \(f(x,dx)\) は \(F(u,du)\) に移るものとする。すなわち、\(u\) の冪で展開して \srcnumdisplay{(13)}{F(u,du)=F_0(u,du)+F_1(u,du)+\cdots F_\varrho(u,du)+\cdots
} ここで \(F_\varrho(u,du)\) は \(u\) における \(\varrho\) 次元の斉次形式を表す。変換 \(u=u(v)\) の線型性のため、\(F(u,du)=G(v,dv)\) によって、個々の斉次成分も対応する成分へ移る：\srcnumdisplay{(14)}{F_\varrho(u,du)=G_\varrho(v,dv).
} したがって、\((x)_0\) に任意の固定された定数値系を取ると、(13) と (14) は、\(f(dx)\) と \(g(dy)\) の同値性が、\emph{線型}変換に関する対応する関数系 \(F_\varrho(u,du)\) の同値性と同じ意味であることを示す。さらに \(F_\varrho(u,du)\)、または対応する \(F_\varrho(\delta u,du)\) は、点 \(x=(x)_0\) で取った \(f(dx)\) の不変量を表し、実際、この点 \(x=(x)_0\) に対する基本関数の完全系を成す。すなわち \[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\] であり、この最後の導関数は、(12) によって、\(x=(x)_0\) で取った \(f(dx)\) の導関数を用いて、\(G(dv)\) から対応して形成される導関数が \(g(dy)\) の導関数を用いて表されるのと全く同じ仕方で表すことができる。さらに \[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\] \NFolio{12}{43}であるから、点 \(x=(x)_0\) で取った \(f(dx)=F(du)\) の任意の不変量は、高次微分を \(dx,\delta x\) と共変的な \(p,q,r\ldots\) で置き換えるだけで、\(F(\delta u,du)\) の射影不変量となる。ところが \((x)_0\) はパラメータと見ることができる。点 \(x=(x)_0\) における各不変量には、\((x)_0\) をふたたび \(x\) で置き換えれば、\(f(dx)\) の不変量が対応する。したがって、\(F_\varrho(\delta u,du)\) が \(x=(x)_0\) で取った不変量 \(\varPsi_\varrho(\delta x,dx)\) になるならば、ここで \(x=(x)_0\) では \(du,\delta u\) が \(dx,\delta x\) へ移るので、\(\varPsi_\varrho\) 自身が完全系の基本関数を成す。残るのは、この基本関数系を \(f(dx)\) の明示的な不変量、すなわち関数 (8) によって表すことである。それが可能であることは、それらが微分過程によって生成されることから示される。最高階の項については、これらの過程は単純な極化過程へ移り、Clebsch--Gordan の級数展開に類似した変形を、無視した項に関する帰納法と組み合わせることで、主張が証明される。同時系の不変量を扱う場合には、\(f(dx)\) に属する正規座標をこれらの式に導入することから分かるように、基本関数 (8) にさらに残りの微分式の共変導関数を付け加えなければならない。

(14) に還元されていた \(f(dx)\) と \(g(dy)\) の同値性は、したがって、\(\varPsi_\varrho\) の同値性、または同じことだが関数 (8) の同値性、すなわち微分の線型変換に関する同値性とも同じ意味になる。このとき特別な可積分条件は不要であり、それは (14) への還元可能性から従う。これにより\emph{還元定理はすべての部分において証明された}。とくに、関数列 \([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) が恒等的に消えることは、\(f(dx)\) が定数係数をもつ式へ変換できるための必要十分条件である。

最後に、すべての解析的変換から成る群の代わりに部分群を基礎に置くなら、対応する \(u\) の線型変換の群も射影群の部分群へ移る。\(f(dx)\) の不変量は、また関数 (8) の不変量となり、線型変換に関するものではあるが、今度はこの部分群に関するものとなる。したがって、斉次化によって、\emph{非斉次関数} \(f(dx)\) \NFolio{12}{44}の場合はアフィン群へ還元できる。この場合、完全系は一つ多い変数について形成された関数 (8) から導き出される。

還元定理から、二次形式の場合、より一般に \(p\) 次元の形式の場合が、次のことにより得られる。ここでは関数系が \([\varOmega_2]\)、より一般には \([\varOmega_p]\) とその共変導関数で終わり、後続のすべての基本関数がこれらの射影不変量となるのである。これにより、二次形式における Riemann の曲率形式 \([\varOmega_2]\) の特別な位置が説明される。二次形式、または \(p\) 次元の形式の同値性の問題は、まさに \([\varOmega_2]\)、または \([\varOmega_2]\ldots[\varOmega_p]\)、およびそれらの共変導関数の、線型変換に関する同値性へ帰着する。そして \([\varOmega_2]\)、または \([\varOmega_2]\ldots[\varOmega_p]\) が恒等的に消えることは、定数係数をもつ形式へ変換できるために必要十分である。これにより、二次形式について最もよく知られた結果の一つが述べられたことになる。

より詳しい叙述は、近く Math. Annalen に掲載される予定である。

\PaperStart{13}{1918}{不変変分問題}\NFolio{13}{235}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 13. 不変変分問題}\par
\vspace{0.6em}
（F. Klein の学位取得五十周年に寄せて。）\par
\vspace{0.6em}
著者\par
\vspace{0.8em}
\textbf{エミー・ネーター}（ゲッティンゲン）\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, 235--257 頁
\end{center}

\vspace{3em}
\begin{center}
1918 年 7 月 26 日の会合において F. Klein により提出。\srcfn{1)}{原稿の最終版が提出されたのは 9 月末になってからである。}
\end{center}

ここで扱うのは、（Lie \protect\Example{107}の意味での）連続群を許す変分問題である。このことから対応する微分方程式について生じる帰結は、§\,1 で定式化され、後続の節で証明される定理において最も一般的な表現を得る。変分問題から生じるこれらの微分方程式については、Lie の研究対象であった、群を許す任意の微分方程式についてよりも、はるかに精密な主張を行うことができる。したがって以下は、形式的変分計算の方法と Lie \protect\Example{108}の群論の方法とを結合するものである。特殊な群と特殊な変分問題については、この方法の結合は新しいものではない。特殊な有限群については Hamel と Herglotz を、特殊な無限群については Lorentz とその弟子（例えば Fokker）、Weyl、Klein を挙げておく。\srcfn{2)}{Hamel: Math. Ann. 第 59 巻および Zeitschrift f. Math. u. Phys. 第 50 巻. Herglotz: Ann. d. Phys. (4) 第 36 巻, とくに §\,9, 511 頁. Fokker, Verslag d. Amsterdamer Akad., 1917 年 1 月 27 日。さらに文献については Klein の第二ノート、Göttinger Nachrichten, 1918 年 7 月 19 日を参照。\par つい最近現れた Kneser の論文（Math. Zeitschrift 第 2 巻）では、類似の方法による不変量の構成が問題になっている。} とくに、Klein の第二ノートと本稿の展開とは相互に影響し合っている。この点については \NFolio{13}{236}Klein のノートの結語を参照されたい。

\section*{§\,1. 予備的事項と定理の定式化}

以下に現れるすべての関数は、考察する領域で、解析的であるか、少なくとも連続で、有限回連続微分可能で、一価であると仮定する。

「変換群」とは、よく知られているように、各変換に対してその逆変換が同じ系に含まれ、かつその系の任意の二つの変換の合成がふたたびその系に属するような変換の系をいう。群は、その変換が、\(\varrho\) 個の\emph{本質的な}パラメータ \(\eps\) に解析的に依存する最も一般の変換に含まれているとき、\emph{有限連続群} \(\G_\varrho\) と呼ばれる（すなわち、これら \(\varrho\) 個のパラメータは、より少数のパラメータの \(\varrho\) 個の関数として表されてはならない）。これに対応して、\emph{無限連続群} \(\G_{\infty\varrho}\) とは、その最も一般の変換が \(\varrho\) 個の本質的な任意関数 \(p(x)\) とそれらの導関数に、解析的に、または少なくとも連続かつ有限回連続微分可能な仕方で依存する群をいう。両者の中間に、任意関数には依存しないが無限個のパラメータに依存する群がある。最後に、任意関数にもパラメータにも依存する群を\emph{混合群}と呼ぶ。\srcfn{1)}{Lie は 「Grundlagen für die Theorie der unendlichen kontinuierlichen Transformationsgruppen」（Ber. \protect\Example{58}d. K. Sächs. Ges. der Wissensch. 1891）[「Grundlagen」 として引用する] で、無限連続群を、変換が偏微分方程式系の最も一般の解で与えられ、かつそれらの解が有限個のパラメータだけに依存しないような変換群として定義している。これにより、上に挙げた型のうち、有限群とは異なる一つの型が得られる。しかし逆に、無限個のパラメータという極限の場合が、必ずしも微分方程式系を満たす必要はない。}

\(x_1,\ldots,x_n\) を独立変数、\(u_1(x),\ldots,u_\mu(x)\) をそれらに依存する関数とする。\(x\) と \(u\) をある群の変換に従わせるとき、変換が可逆であるという仮定により、変換された量の中には再びちょうど \(n\) 個の独立なもの \(y_1,\ldots,y_n\) が含まれていなければならない。これらに依存する残りの量を \(v_1(y),\ldots,v_\mu(y)\) と書く。変換には、\(x\) に関する \(u\) \NFolio{13}{237}の導関数、すなわち \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\) も現れてよい。\srcfn{1)}{添字は、和においても可能なかぎり省略する。したがって、例えば \(\frac{\p^2u}{\p x^2}\) は \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\) などを表す。} ある関数が群の\emph{不変量}であるとは、関係式 \[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\] が成り立つことをいう。とくに、積分 \(I\) が群の不変量であるとは、関係式 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\[0.5em]
&\displaystyle\quad
=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{array}
\] が成り立つことである。\srcfntext{2)}{簡単のため \(d x,d y\) と書いて、それぞれ \(d x_1\ldots d x_n,d y_1\ldots d y_n\) を表す。} ここで積分は\emph{任意の}実 \(x\)-領域と、対応する \(y\)-領域\srcfn{3)}{変換に現れるすべての引数 \(x,u,\eps,p(x)\) は実とするが、係数は複素数であってよい。しかし最終結果は \(x,u\)、パラメータ、任意関数に関する\emph{恒等式}であるから、現れる関数を解析的と仮定すれば複素値についても成立する。さらに、結果の大部分は積分を用いずに基礎づけることができるので、その証明においても実数への制限は必要ではない。これに対し、§\,2 の末尾と §\,5 の初めの考察は、積分なしには実行できないようである。} にわたる。

他方、必ずしも不変とは限らない任意の積分 \(I\) に対して、私は第一変分 \(\delta I\) を作り、変分計算の規則に従って部分積分で変形する。よく知られているように、\(\delta u\) および境界に現れるそのすべての導関数を境界で零とし、その他では任意とすると、次を得る：\[
\begin{array}{@{}l@{\quad}l@{}}
(2)&\displaystyle
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\end{array}
\] ここで \(\psi\) \protect\Example{64}は \emph{Lagrange 式}を表す。すなわち、対応する変分問題 \(\delta I=0\) の Lagrange 方程式の左辺である。この積分関係には、境界項も書き出すことによって生じる、\(\delta u\) とその導関数に関する積分を含まない\emph{恒等式}が対応する。部分積分が示すように、これらの境界項は\emph{発散}の積分、すなわち \[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\] \NFolio{13}{238}という形の式の積分である。ただし \(A\) は \(\delta u\) とその導関数に関して線型である。したがって \[
\begin{array}{@{}l@{\quad}l@{}}
(3)&\displaystyle \sum\psi_i\,\delta u_i=\delta f+\Div A.
\end{array}
\] を得る。とくに \(f\) が \(u\) の\emph{一階}導関数だけを含むなら、単積分の場合には恒等式 (3) は、Heun のいわゆる「Lagrange の中心方程式」と同一である：\[
\begin{array}{@{}l@{\quad}l@{}}
(4)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\end{array}
\] 一方、\(n\)-重積分に対して (3) は \[
\begin{array}{@{}l@{\quad}l@{}}
(5)&\displaystyle
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_1}}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_n}}\,\delta u_i\right).
\end{array}
\] となる。単積分で、\(u\) の \(\varkappa\) 階導関数まで含む場合、(3) は次で与えられる：\[
\begin{array}{@{}l@{\quad}l@{}}
(6)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f -\\[0.25em]
&\displaystyle
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}+\\[0.25em]
&\displaystyle
+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}+\cdots\\[0.25em]
&\displaystyle
\phantom{{}+{}}\vdots\qquad\vdots\qquad\vdots\\[0.15em]
&\displaystyle
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}
\end{array}
\] 対応する恒等式は \(n\)-重積分に対しても成り立つ。とくに \(A\) は \((\varkappa-1)\) 階導関数までの \(\delta u\) を含む。(4), (5), (6) が実際に Lagrange 式 \(\psi_i\) を定義することは、右辺の組合せにおいて \(\delta u\) の高階導関数がすべて消去される一方で、部分積分により\emph{一意的に}導かれる関係 (2) が満たされることから従う。

以下で問題となるのは、次の二つの定理である。

I. \emph{積分 \(I\) が \(\G_\varrho\) に関して不変であるなら、Lagrange 式の \(\varrho\) 個の線型独立な組合せは発散になる。逆に、このことから \(I\) の \(\G_\varrho\) に関する不変性が従う。この定理は、無限個のパラメータという極限の場合にも成り立つ。}

II. \emph{積分 \(I\) が、任意関数が \(\sigma\) 階導関数まで現れる \(\G_{\infty\varrho}\) に関して不変であるなら、Lagrange 式とその \(\sigma\) 階までの導関数との間に \(\varrho\) 個の恒等的な関係が存在する。ここでも逆が成り立つ。}\srcfn{1)}{ある自明な例外については §\,2 の第二注を参照。}

\NFolio{13}{239}混合群については、両定理の主張が適用される。したがって、従属関係と、それらとは独立な発散関係とがともに現れる。

これらの恒等式から対応する変分\emph{問題}へ移り、したがって \(\psi=0\) とおくと、\srcfn{2)}{少し一般化して \(\psi_i=T_i\) とおくこともできる。§\,3 の第一注を参照。} 定理 I は一次元の場合、すなわち発散が全微分となる場合に、\(\varrho\) 個の第一積分が存在することを述べる。ただしそれらの間に非線型の従属が生じることはありうる。\srcfn{3)}{§\,3 の末尾を参照。} 多次元の場合には、近年しばしば「保存則」と呼ばれている発散方程式が得られる。定理 II は、Lagrange 方程式のうち \(\varrho\) 個が残りの方程式の帰結であることを述べる。

定理 II の最も簡単な例（逆は除く）は Weierstrass のパラメータ表示である。ここでは一次の斉次性の下で、独立変数 \(x\) を \(x\) の任意関数で置き換え、\(u\) を変えない \((y=p(x);\ v_i(y)=u_i(x))\) とき、積分が不変であることが知られている。したがって任意関数が\emph{一つ}現れるが、導関数は現れない。これに対応して、Lagrange 式そのものの間に有名な線型関係 $
\sum \psi_i\,\frac{d u_i}{d x}=0.
$ がある。さらに別の例は、物理学者の「一般相対性理論」によって与えられる。ここでは \(x\) の\emph{すべての}変換 \(y_i=p_i(x)\) の群が問題となり、\(u\)（\(g_{\mu\nu}\) および \(q\) と記される）は、それによって二次および一次の微分形式の係数に誘導される変換を受ける。その変換には任意関数 \(p(x)\) の一階導関数が含まれる。これに対応して、Lagrange 式とその一階導関数との間の既知の \(n\) 個の従属関係がある。\srcfn{4)}{例えば Klein の叙述を参照。}

\NFolio{13}{240}とくに、群を特殊化して、変換に \(u(x)\) の導関数が現れないようにし、さらに変換された独立量が \(u\) ではなく \(x\) だけに依存するようにすると、§\,5 で示されるように、\(I\) の不変性から \(\sum\psi_i\delta u_i\) の相対不変性\srcfn{1)}{すなわち、\(\sum \psi_i\delta u_i\) は変換の下である因子を獲得する。} が従う。また、パラメータを適切な変換に従わせるなら、定理 I に現れる発散についても同様である。さらに上に述べた第一積分も群を許すことが従う。定理 II についても同様に、任意関数によって結合された従属関係の左辺の相対不変性が得られ、その帰結として、発散が恒等的に消え、かつ群を許す関数も得られる。これは物理学者の相対性理論において、従属関係とエネルギー定理との連関を媒介する関数である。\srcfn{2)}{Klein の第二ノートを参照。} 最後に、群論的な形で、定理 II は「一般相対性」において真性エネルギー定理が失敗することに関する Hilbert の関連する主張の証明を与える。これらの補足的な注を加えれば、定理 I は力学などで知られている第一積分に関するすべての定理を含み、定理 II は「一般相対性理論」の可能な限り最大の群論的一般化と述べることができる。

\section*{§\,2. 発散関係と従属関係}

\(\G\) を、有限または無限の連続群とする。恒等変換が、パラメータ \(\eps\)（または任意関数 \(p(x)\)）の値ゼロに対応するよう、常に整えることができる。\srcfn{3)}{例えば Lie: 「Grundlagen」, 331 頁を参照。任意関数が関与する場合、パラメータの特殊値 \(a^\sigma\) は固定された関数 \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\) に置き換えられるべきであり、それに対応して値 \(a^\sigma+\eps\) は \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\) などに置き換えられる。} したがって最も一般の変換は次の形をもつ：\[\begin{aligned}
y_i&=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots\\
v_i(y)&=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots
\end{aligned}\] ここで \(\varDelta x_i,\varDelta u_i\) は、\(\eps\)（または \(p(x)\) \NFolio{13}{241}とその導関数）における最低次の項を表し、これらの量に関して\emph{線型}であると仮定する。後で示すように、これは一般性を制限しない。

いま積分 \(I\) が \(\G\) に関して不変であり、したがって関係 (1) が満たされているとする。とくに \(I\) は、\(\G\) に含まれる無限小変換 \[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i;
\] に関しても不変である。このとき関係 (1) は \srcnumdisplay[3.8em]{(7)}{\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
} となる。第一の積分は、\(x\)-領域に対応する \(x+\varDelta x\)-領域にわたってとる。しかしこの積分は、無限小の \(\varDelta x\) に対して成り立つ変形 \srcnumdisplay[3.8em]{(8)}{\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
} により、\(x\)-領域上の積分へ変えることもできる。したがって、無限小変換 \(\varDelta u\) の代わりに変分 \srcnumdisplay[3.8em]{(9)}{\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
} を導入すると、(7), (8) は次になる：\srcnumdisplay[3.8em]{(10)}{0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
}
\par 右辺は、従属変数と独立変数を同時に変分する場合のよく知られた公式である。関係 (10) は\emph{任意の}領域上で積分したとき成立するので、被積分関数は恒等的に消えなければならない。したがって \(I\) の不変性に対する Lie の微分方程式は、関係 \srcnumdisplay[3.8em]{(11)}{\bd f+\Div(f\cdot\varDelta x)=0.
} へ移る。ここで (3) によって \(\bd f\) を Lagrange 式で表すと \srcnumdisplay[3.8em]{(12)}{\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
} を得る。したがってこの関係は、任意の\emph{不変な}積分 \(I\) \NFolio{13}{242}に対して、現れるすべての引数に関する恒等式を表す。これが、\(I\) に対する Lie の微分方程式の求める形である。\srcfn{1)}{\(\Div(f\cdot\varDelta x)=0,\ \bd u=0\) となる自明な場合には、(12) は \(0=0\) になる。この場合は、\(\varDelta x,\varDelta u\) が \(u\) の導関数にも依存するときにだけ起こりうる。したがってこれらの無限小変換は常に群から切り離すべきであり、定理の定式化においては残りのパラメータまたは任意関数の数だけを数えるべきである。残りの無限小変換がなお常に群をなすかどうかは未決としておく必要がある。}

まず \(\G\) が\emph{有限連続群} \(\G_\varrho\) \emph{であると仮定}する。仮定により \(\varDelta u\) と \(\varDelta x\) はパラメータ \(\eps_1,\ldots,\eps_\varrho\) に関して線型であるから、(9) により \(\bd u\) とその導関数にも同じことが成り立つ。したがって \(A\) と \(B\) は \(\eps\) に関して線型である。そこで \[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\] とおく。ここで \(\bd u^{(1)},\ldots\) は \(x,u,\frac{\p u}{\p x},\cdots\) の関数である。(12) \protect\Example{13}から求める発散関係 \srcnumdisplay[3.8em]{(13)}{\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
} が従う。\emph{したがって、Lagrange 式の} \(\varrho\) \emph{個の線型独立な組合せが発散になる}。線型独立性は、(9) により \(\bd u=0,\ \varDelta x=0\) から \(\varDelta u=0,\ \varDelta x=0\) も従い、したがって無限小変換の間の従属関係が従うことになる、ということから分かる。しかし仮定により、そのような従属関係はいかなるパラメータ値に対しても存在しない。そうでなければ、無限小変換から積分により再び生じる \(\G_\varrho\) は、\(\varrho\) より少ない本質的パラメータに依存することになるからである。さらに \(\bd u=0,\ \Div(f\varDelta x)=0\) という可能性は除外してある。これらの結論は、無限個のパラメータという極限の場合にも有効である。

次に \(\G\) が\emph{無限連続群} \(\G_{\infty\varrho}\) であるとする。このときも \(\bd u\) とその導関数、したがって \(B\) も、任意関数 \(p(x)\) とその導関数に関して線型である。\srcfn{2)}{\(p\) が \(u,\frac{\p u}{\p x},\cdots\) に依存しないと仮定することが制限でないことは、逆によって示される。} (12) とはまだ独立に、\(\bd u\) の値を代入すると \[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\] \NFolio{13}{243}となるとする。いま、部分積分の公式と同様に、恒等式 \[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ 発散}
\] によって、\(p\) の導関数は \(p\) 自身と、\(p\) およびその導関数に関して線型な発散とに置き換えられる。したがって \srcnumdisplay[3.8em]{(14)}{\begin{aligned}
\sum\psi_i\bd u_i
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}+\Div\varGamma
\end{aligned}
} を得る。これを (12) と組み合わせると \srcnumdisplay[3.8em]{(15)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
} となる。いま (15) の \(n\)-重積分を任意の領域上で作り、\(p(x)\) を、\((B-\varGamma)\) に現れるすべての導関数とともに境界で消えるように選ぶ。発散の積分は境界積分に帰着されるので、(15) の左辺の積分も、境界で十分多くの導関数とともに消えるだけで他は任意の \(p(x)\) について消える。よく知られた議論から、被積分関数はすべての \(p(x)\) について消えることが従い、\(\varrho\) 個の関係 \srcnumdisplay[3.8em]{(16)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho)
} が得られる。\emph{これらが、} \(I\) \emph{が} \(\G_{\infty\varrho}\) \emph{に関して不変であるときの、Lagrange 式とその導関数との間の求める従属関係である}。線型独立性は前と同様に分かる。というのも、逆にたどると (12) へ戻るからであり、また無限小変換から有限変換へふたたび逆に推論できるからである。このことは §\,4 でより詳しく述べる。したがって、\(\G_{\infty\varrho}\) については、\(\varrho\) 個の任意変換が常にすでに無限小変換に現れる。(15) と (16) からさらに \(\Div(B-\varGamma)=0\) が従う。

「混合群」に対応して \(\varDelta x\) と \(\varDelta u\) を \(\eps\) と \(p(x)\) に関して線型にとるなら、一度 \(p(x)\) を零に、もう一度 \(\eps\) を零におくことにより、発散関係 (13) と従属関係 (16) の双方が存在することがわかる。

\section*{§\,3. 有限群の場合の逆}

\NFolio{13}{244}逆を証明するには、まず本質的に前の考察を逆順にたどらなければならない。(13) が成り立つことから、\(\eps\) を掛けて加えると (12) が成り立つ。さらに恒等式 (3) により関係 $
\bd f+\Div(A-B)=0.
$ を得る。したがって \(\varDelta x=\frac{1}{f}\cdot(A-B)\) とおけば (11) に到達し、積分により最終的に (7), \(\varDelta I=0\) を得る。すなわち \(I\) は \(\varDelta x,\varDelta u\) で決まる無限小変換に関して不変である。ここで \(\varDelta u\) は (9) により \(\varDelta x\) と \(\bd u\) から決まり、\(\varDelta x\) と \(\varDelta u\) はパラメータに関して\emph{線型}になる。しかし \(\varDelta I=0\) は、よく知られているように、連立系 \srcnumdisplay[3.8em]{(17)}{\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad t=0\text{ のとき}\right).
} の積分により生じる有限変換に関する \(I\) の不変性を含意する。これらの有限変換は、\(\varrho\) 個のパラメータ \(a_1\ldots a_\varrho\)、すなわち \(t\eps_1,\ldots,t\eps_\varrho\) という組合せを含む。\(\varrho\) 個、しかも \(\varrho\) 個だけの線型独立な発散関係 (13) があるという仮定から、さらに、有限変換は、それが導関数 \(\frac{\p u}{\p x}\) を含まないかぎり、常に群をなすことが従う。反対の場合、Lie \protect\Example{46}の括弧過程によって生じる少なくとも一つの無限小変換が、残りの \(\varrho\) 個の線型結合ではなくなる。そして \(I\) もこの変換を許すので、\(\varrho\) 個を超える線型独立な発散関係が存在することになる。あるいは、この無限小変換は \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) となる特殊な形であろう。しかしその場合、\(\varDelta x\) または \(\varDelta u\) は導関数に依存し、仮定に反する。\(\varDelta x\) または \(\varDelta u\) に導関数が現れる場合にこの事態が起こりうるかどうかは未決としておかなければならない。その場合、群性をふたたび得るためには、上で決められた \(\varDelta x\) に、\(\Div(f\cdot\varDelta x)=0\) を満たすすべての関数 \(\varDelta x\) をさらに加えなければならないが、こうして加えられるパラメータは約束により数えない。\emph{これで逆が証明された}。

この逆からまた、\(\varDelta x\) と \(\varDelta u\) を実際にパラメータに関して\emph{線型}と仮定してよいことも従う。もし \(\varDelta u\) と \(\varDelta x\) が \(\eps\) の高次形式であったなら、\(\eps\) の冪積の線型独立性により、まったく対応する関係 \NFolio{13}{245}(13) が、ただしより多数に、従うであろう。逆により、それらから、無限小変換がパラメータを\emph{線型に}含むような群に関する \(I\) の不変性が従う。この群がちょうど \(\varrho\) 個のパラメータを含むべきなら、\(\eps\) の高次項から本来得られた発散関係の間に線型従属がなければならない。

さらに、\(\varDelta x\) と \(\varDelta u\) が \(u\) の導関数も含む場合、有限変換は \(u\) の無限に多くの導関数に依存しうることに注意すべきである。実際この場合、(17) を積分して $
\frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2}
$ を決めるとき、$
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
$ へ導かれるので、一般には各段階で \(u\) の導関数の数が増える。例えば次がその例である：\[
f=\frac12 u'^2;\qquad
\psi=-u'';\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps;
\] \[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\] 発散の Lagrange 式は恒等的に消えるから、逆は最後に次を示す。\(I\) が \(\G_\varrho\) を許すなら、\(I\) と境界積分だけ、すなわち発散の積分だけ異なる任意の積分も、同じ \(\bd u\) をもつ \(\G_\varrho\) を許す。ただしその無限小変換は一般に \(u\) の導関数を含む。したがって前の例に対応して $
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
$ は無限小変換 \(\varDelta u=x\eps,\ \varDelta x=0\) を許す。一方、\(f\) に対応する無限小変換には \(u\) の導関数が現れる。

変分\emph{問題}へ移る、すなわち \(\psi_i=0\) とおくと、\srcfn{1)}{\(\psi_i=0\)、またはやや一般に \(\psi_i=T_i\)（ここで \(T_i\) は新たに付加された関数）は、物理学では「場の方程式」と呼ばれる。\(\psi_i=T_i\) の場合、恒等式 (13) は \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\) という方程式に移り、物理学ではこれもなお保存則と呼ばれる。} (13) は方程式 $
\Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0,
$ になる。これはしばしば「保存則」と呼ばれる。一次元の場合にはこれは $
B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const};
$ を与える。ここで \(B\) は、\(\varDelta u\) と \(\varDelta x\) が \(f\) に現れる \(\varkappa\) 階導関数より高い導関数を含まないかぎり、(6) により高々 \((2\varkappa-1)\) 階導関数までの \(u\) を含む。\(\psi\) は一般に \(2\varkappa\) \NFolio{13}{246}階導関数を含むので、\srcfn{1)}{\(f\) が \(\varkappa\) 階導関数に関して非線型である場合。} こうして \emph{\(\varrho\) 個の第一積分の存在}が得られる。それらの間に非線型従属がありうることは、再び上の \(f\) が示す。線型独立な \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) には、線型独立な関係 $
u''=\frac{d}{d x}u';\
u''\cdot u'=\frac12\frac{d}{d x}(u')^2;
$ が対応する。一方、第一積分 \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\) の間には非線型従属がある。これは \(\varDelta u,\varDelta x\) が \(u\) の導関数を含まない初等的な場合である。\srcfn{2)}{そうでない場合、さらに各 \(\lambda\) について \(u'^\lambda=\mathrm{const.}\) があり、これは \[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\] に対応する。}

\section*{§\,4. 無限群の場合の逆}

まず、\(\varDelta x\) と \(\varDelta u\) の線型性の仮定が制限でないことを示しておく。ここではこれは、逆を使わなくても、\(\G_{\infty\varrho}\) が形式的に \(\varrho\) 個、\emph{しかも} \(\varrho\) \emph{個だけの}任意関数に依存するという事実から従う。すなわち非線型の場合には、変換を合成すると、最低次の項は加え合わされるので、任意関数の数が増えることになる。実際、例えば \[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)
=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}\\
&\qquad+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots\qquad\left(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\right);
\end{aligned}
\] であり、対応して \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\) であるとする。このとき \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\) との合成により、最低次の項として \[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\] を得る。ここで \(a\) と \(b\) 以外のある係数が零でなく、したがって $
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
$ という項が \(\sigma>1\) \NFolio{13}{247}について実際に現れるなら、それは\emph{単一の}関数の微分商としても、そのような商の冪積としても書けない。したがって仮定に反して任意関数の数が増えている。\(a\) と \(b\) 以外の係数がすべて零なら、指数 \(\nu_1\ldots\nu_\varrho\) の値に応じて、第二項は第一項の微分商である（例えば \(\G_{\infty1}\) では常にそうである）ので線型性が実際に現れるか、あるいはここでも任意関数の数が増える。--したがって \(p(x)\) の\emph{線型性}により、無限小変換は線型偏微分方程式系を満たす。そして群性が成り立つので、それらは Lie の定義（Grundlagen, §\,10）による「無限小変換の無限群」をなす。

\emph{逆}は有限群の場合と同様に得られる。従属関係 (16) の存在から、\(p^{(\lambda)}(x)\) を掛けて加えると、恒等的変形 (14) により $
\sum\psi_i\bd u_i=\Div\varGamma;
$ が導かれる。ここから §\,3 と同様に \(\varDelta x\) と \(\varDelta u\) の決定、およびこれらの無限小変換に関する \(I\) の不変性が得られる。これらは実際に \(\varrho\) 個の任意関数とその \(\sigma\) 階までの導関数に線型に依存する。これらの無限小変換が、導関数 \(\frac{\p u}{\p x},\cdots\) を含まないとき、確かに群をなすことは §\,3 と同じく従う。そうでなければ合成により\emph{さらに多くの}任意関数が現れるが、仮定では従属関係 (16) は \(\varrho\) 個だけでなければならないからである。したがってそれらは「無限小変換の無限群」をなす。しかしそのような群は（Grundlagen, 定理 VII, 391 頁）、Lie の意味でそれによって定義されるある「有限変換の無限群 \(\G\)」の最も一般の無限小変換からなる。各有限変換は無限小変換から生成される（Grundlagen, §\,7）。\srcfn{1)}{ここから、とくに、\(\G_{\infty\varrho}\) の無限小変換 \(\varDelta x,\varDelta u\) から生成される群 \(\G\) は、再び \(\G_{\infty\varrho}\) に戻ることが従う。というのも \(\G_{\infty\varrho}\) は、任意関数に依存し \(\varDelta x,\varDelta u\) と異なる無限小変換を含まず、またそれらとは独立で、パラメータに依存する変換も含みえないからである。もしそうであれば混合群になってしまう。しかし前の議論により、有限変換は無限小変換によって決定される。} したがってこれは連立系 \[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad t=0\text{ のとき}\right),
\] の積分によって生じる。ただし、任意の \(p(x)\) \NFolio{13}{248}をさらに \(t\) に依存させる必要があるかもしれない。したがって \(\G\) \emph{は実際に} \(\varrho\) \emph{個の任意関数に依存する}。とくに \(p(x)\) を \(t\) に依存しないものとしてよいなら、この依存は任意関数 \(q(x)=t\cdot p(x)\) に関して解析的である。\srcfn{1)}{この後者の場合が常に起こるのではないかという問題は、Lie によって別の定式化で提起された（Grundlagen, §\,7 および §\,13 末尾）。} 導関数 \(\frac{\p u}{\p x},\cdots\) が現れるなら、同じ結論を引き出す前に無限小変換 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) を付加する必要があるかもしれない。

Lie の例（Grundlagen, §\,7）に従って、ここで、明示公式にまで到達できるかなり一般的な場合を示す。その公式は、任意関数の導関数が \(\sigma\) 階まで現れることも示している。したがってこの場合、逆は完全である。これは、\(x\) の\emph{すべての}変換と、それによって「誘導される」\(u\) の変換との群が対応する無限小変換群である。すなわち \(\varDelta u\)、したがって \(u\) が、\(\varDelta x\) に現れる任意関数だけに依存するような \(u\) の変換である。なお \(\varDelta u\) には導関数 \(\frac{\p u}{\p x},\cdots\) が現れないと仮定する。したがって \[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\] 無限小変換 \(\varDelta x=p(x)\) は任意の \(g(y)\) をもつすべての変換 \(x=y+g(y)\) を生成するので、特に \(p(x)\) を \(t\) の関数として、一パラメータ群 \srcnumdisplay[3.8em]{(18)}{x_i=y_i+t\cdot g_i(y),
} が生成されるよう決定できる。これは \(t=0\) で恒等変換となり、\(t=1\) で求める \(x=y+g(y)\) になる。(18) を微分すると \srcnumdisplay[3.8em]{(19)}{\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
} を得る。ここで \(p(x,t)\) は (18) を逆に解くことにより \(g(y)\) から決まる。逆に (18) は、\(t=0\) で \(x_i=y_i\) という副条件により、(19) から生じる。この副条件により積分は一意に定まる。(18) により、\(\varDelta u\) における \(x\) は「積分定数」\(y\) と \(t\) で置き換えられる。そのとき \(g(y)\) はちょうど \(\sigma\) 階導関数まで現れる。なぜなら $
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
$ において \(\frac{\p y}{\p x}\) は \(\frac{\p x}{\p y}\) \NFolio{13}{249}によって表され、一般に \(\frac{\p^\sigma p}{\p x^\sigma}\) は $
\frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma}
$ における値で置き換えられるからである。\(u\) の決定については、したがって方程式系 \[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right)
\qquad (u_i=v_i\ t=0\text{ のとき})
\] を得る。この中では \(t\) と \(u\) だけが変数であり、\(g(y),\ldots\) は係数領域に属する。したがって積分により \[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\] が与えられる。こうして、\emph{任意関数の} \(\sigma\) \emph{個の導関数にちょうど依存する}変換が得られる。(18) により \(g(y)=0\) の場合に恒等変換が含まれる。また群性は、いま述べた手続きが\emph{すべての}変換 \(x=y+g(y)\) を与え、それによって \(u\) の誘導変換が一意に決定されるので、群 \(\G\) が尽くされるという事実から従う。

逆から、任意関数が \(u,\frac{\p u}{\p x},\cdots\) ではなく \(x\) のみに依存すると仮定しても制限でないことも付随的に従う。後者の場合、恒等的変形 (14)、したがって (15) において、\(p^{(\lambda)}\) のほかに \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\) も現れるであろう。ここで \(p^{(\lambda)}\) を順に、\(u,\frac{\p u}{\p x},\cdots\) に関する零次、一次、\(\ldots\) 次のものとし、その係数を \(x\) の任意関数とするなら、再び従属関係 (16) が生じる。ただし数は増える。しかし前の逆により、それらは \(x\) のみに依存する任意関数と組み合わせることによって先の場合に戻すことができる。同様に、従属関係と、それらとは独立な発散関係とが同時に現れることには、混合群が対応することが示される。\srcfn{1)}{§\,3 と同じく、ここでも逆から、\(I\) のほか、それと発散の積分だけ異なる任意の積分 \(I^*\) も、同じ \(\bd u\) をもつ無限群を許すことが従う。ただしここでは \(\varDelta x\) と \(\varDelta u\) は一般に \(u\) の導関数を含む。Einstein は、エネルギー定理のより簡単な定式化を得るため、このような積分 \(I^*\) を一般相対性理論に導入した。Klein の第二ノートの記法をそのまま用いて、この \(I^*\) が許す無限小変換を与える。積分 \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) は、\(w\) の\emph{すべての}変換の群と、それによって \(g_{\mu\nu}\) に誘導される群を許す。これに対応する従属関係（Klein の (30)）は \[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}=0.
\] である。いま \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\)、ただし \(\mathfrak{K}^*=\mathfrak{K}+\Div\) であり、したがって \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\) である。ここで \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) はそれぞれ Lagrange 式を表す。よって与えられた従属関係は \(\mathfrak{K}_{\mu\nu}^*\) に対する従属関係でもある。さらに \(p^\tau\) を掛けて加え、積の微分の変形を逆にたどると \[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0;
\] \[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\] を得る。Lie の微分方程式 \(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) と比較すると、\(I^*\) が許す無限小変換として \[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right);
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma
\] を得る。したがってこれらの無限小変換は \(g^{\mu\nu}\) の一階および二階導関数に依存し、任意の \(p\) を一階導関数まで含む。}

\section*{§\,5. 関係の各成分の不変性}

群 \(\G\) \NFolio{13}{250}を最も単純で通常考察される場合、すなわち変換に \(u\) の導関数を含まず、変換された独立変数が \(u\) ではなく \(x\) だけに依存する場合に特殊化すると、公式中の個々の成分の不変性を推論できる。まずよく知られた議論により、$
\int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x;
$ の不変性が得られ、したがって \(\sum\psi_i\delta u_i\) の相対不変性が得られる。\srcfn{1)}{すなわち、\(\sum\psi_i\delta u_i\) は変換のもとで因子を受け取る。これは代数的不変式論でつねに相対不変性と呼ばれてきたものである。} ここで \(\delta\) は任意の変分を表す。すなわち一方では \[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y,
\] 他方、\(\delta u,\delta\frac{\p u}{\p x},\cdots\) が境界で消えるとき、\(\delta u,\delta\frac{\p u}{\p x},\cdots\) の線型斉次変換により、それに対応する \(\delta v,\delta\frac{\p v}{\p y},\cdots\) も境界で消えるので、\[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x;
\] \[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y,
\] したがって境界で消える \(\delta u,\delta\frac{\p u}{\p x},\cdots\) について \[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\] \[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\] 第三の積分で \(y,v,\delta v\) を \(x,u,\delta u\) \NFolio{13}{251}で表し、それを第一の積分に等置すれば、境界で消え、その他では任意の \(\delta u\) について関係 \[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\] を得る。ここから、よく知られているように、被積分関数は任意の \(\delta u\) に対して消える。\emph{したがって関係} \[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\] \emph{は} \(\delta u\) \emph{に関して恒等的に成り立つ。これは} \(\sum\psi_i\delta u_i\) \emph{の相対不変性を表し、したがって} $
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x
$ \emph{の不変性を表す}。\srcfn{1)}{これらの議論は、\(y\) も \(u\) に依存する場合には失敗する。そのとき \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\) には \(\sum\frac{\p f}{\p y}\delta y\) という項も含まれ、したがって発散への変形は Lagrange 式へ導かないからである。\(u\) の導関数を許す場合にも同様に失敗する。このとき \(\delta v\) は \(\delta u,\delta\frac{\p u}{\p x},\cdots\) の線型結合となり、さらに発散への変形を行った後に初めて恒等式 \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\) へ導くので、右辺にはやはり Lagrange 式が現れない。\par \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) の不変性からすでに発散関係の存在を結論できるかという問題は、逆により、同じ \(\varDelta u,\varDelta x\) に至る必要はないが同じ \(\bd u\) には至る群に関する \(I\) の不変性がそれから結論できるかという問題と同値である。単積分で \(f\) に一階導関数だけが現れる特殊な場合には、有限群について、Lagrange 式の不変性から第一積分の存在を推論できる（例えば Engel, Gött. Nachr. 1916, 270 頁を参照）。}

これを導かれた発散関係と従属関係に適用するには、まず \(\varDelta u,\varDelta x\) から導かれる \(\bd u\) が、実際に変分 \(\delta u\) の変換法則を満たすことを示さなければならない。ただし、\(\bd v\) におけるパラメータ、または任意関数は、\(y,v\) における相似な無限小変換の群に対応するように決定されているものとする。\(\frakT_q\) を、\(x,u\) を \(y,v\) に移す変換とし、\(\frakT_p\) を \(x,u\) における無限小変換とする。このとき \(y,v\) におけるそれに相似な変換は \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\) で与えられ、ここでパラメータまたは任意関数 \(r\) \NFolio{13}{252}は \(p\) と \(q\) によって決まる。式で書けば次のようになる：\[
\frakT_p:\ \xi=x+\varDelta x(x,p);\qquad u^*=u+\varDelta u(x,u,p);
\] \[
\frakT_q:\ y=A(x,q);\qquad v=B(x,u,q);
\] \[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q);\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\] これから \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\) が生じるので、\[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\] である。ただし \(\frakT_q\) の逆により \(x\) を \(y\) の関数とみなし、無限小の項だけを残す。したがって恒等式 \srcnumdisplay[3.8em]{(20)}{\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
} がある。ここで \(\xi=x+\varDelta x\) を \(\xi-\varDelta \xi\) に置き換え、\(\xi\) が \(x\) に戻り、したがって \(\varDelta x\) が消えるようにすると、第一式 (20) により \(\eta\) も \(y=\eta-\varDelta\eta\) に戻る。この代入の下で \(\varDelta u(p)\) が \(\bd u(p)\) へ移るなら、\(\varDelta v(r)\) も \(\bd v(r)\) へ移り、第二式 (20) は \[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\] \[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\] を与える。\emph{したがって} \(\bd v\) \emph{がパラメータまたは任意関数} \(r\) \emph{に依存するものとして取られているかぎり、変分に関する変換公式は実際に満たされる}。\srcfn{1)}{結論が成り立つためには、\(y\) が \(u\) に依存しないこと等々を仮定しなければならないことが、ここでも見られる。例として、Klein が示した \(\delta g^{\mu\nu}\) と \(\delta q_\varrho\) を挙げられる。これらは \(p\) をベクトル変換に従わせると、変分に関する変換を満たす。}

とくに \(\sum\psi_i\bd u_i\) は相対不変であることが従う。したがって (12) により、発散関係は \(y,v\) でも満たされているので、\(\Div B\) の相対不変性も従う。さらに (14) と (13) により、\(\Div\varGamma\) と、\(p^{(\lambda)}\) と組み合わされた従属関係の左辺の相対不変性も従う。変換された公式では、任意の \(p(x)\)（またはパラメータ）は至る所で \(r\) に置き換えられる。ここから、\(\Div(B-\varGamma)\) \NFolio{13}{253}の相対不変性も従う。すなわち、恒等的には消えないが、その発散は恒等的に消える関数系 \(B-\varGamma\) の発散の相対不変性である。

一次元の場合および有限群の場合には、\(\Div B\) の相対不変性から、第一積分の不変性についてさらに結論を引き出すことができる。無限小変換に対応するパラメータの変換は、(20) により線型斉次となる。またすべての変換は可逆であるから、\(\eps\) も変換されたパラメータ \(\eps^*\) に関して線型斉次である。\(\psi=0\) とおいてもこの可逆性は確かに保たれる。なぜなら (20) には \(u\) の導関数が現れないからである。\[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\] で \(\eps^*\) の係数を比較すると、量 \(\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)\) も \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\) の線型斉次関数となる。したがって $
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\ \text{または}\ B^{(\lambda)}(x,u)=\mathrm{const.}
$ から $
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\ \text{または}\ B^{(\lambda)}(y,v)=\mathrm{const.}
$ が従う。\emph{したがって} \(\G_\varrho\) \emph{に対応する} \(\varrho\) \emph{個の第一積分は、それぞれ群を許す}ので、さらに先の積分も単純化される。この最も単純な例は、\(f\) が \(x\) を含まない、またはある \(u\) を含まない場合であり、それぞれ無限小変換 \(\varDelta x=\eps,\varDelta u=0\)、\(\varDelta x=0,\varDelta u=\eps\) に対応する。そのとき \(\bd u=-\eps\frac{d u}{d x}\)、または \(\eps\) である。そして \(B\) は \(f\) と \(\bd u\) から微分と有理演算によって導かれるので、それもまた \(x\)、または \(u\) を含まず、対応する群を許す。\srcfn{1)}{第一積分の存在がすでに \(\int(\sum\psi_i\delta u_i)d x\) の不変性から従う場合、それらは完全な群 \(\G_\varrho\) を許さない。例えば \(\int(u''\delta u)d x\) は無限小変換 \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\) を許す。一方、\(\varDelta x=0,\varDelta u=x\eps_3\) に対応する第一積分 \(u-u'x=\mathrm{const}\) は、\(u\) と \(x\) をともに明示的に含むので、他の二つの無限小変換を許さない。この第一積分に対応して、\(f\) に対する導関数を含む無限小変換がある。こうして、\(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) の不変性は、いずれにせよ \(I\) の不変性より少ないことしか達成しないことがわかる。これは前の注で提起された問題について注意すべきことである。}

\section*{§\,6. Hilbert の一つの主張}

以上から最後に、真性エネルギー定理の失敗と「一般相対性」との関連に関する Hilbert の主張（Klein の第一ノート、Göttinger Nachr. 1917、回答の第一段落）の証明が、一般化された群論的定式化で得られる。

積分 \(I\) \NFolio{13}{254}が \(\G_{\infty\varrho}\) を許すとし、\(\G_\sigma\) を、任意関数の特殊化によって生じる任意の有限群、したがって \(\G_{\infty\varrho}\) の部分群とする。無限群 \(\G_{\infty\varrho}\) には従属関係 (16) が対応し、有限群 \(\G_\sigma\) には発散関係 (13) が対応する。逆に、任意の発散関係の存在から、ある有限群に関する \(I\) の不変性が従う。この有限群が \(\G_\sigma\) と同一であるのは、\(\bd u\) が \(\G_\sigma\) から生じるものの線型結合である場合、かつその場合に限る。したがって \(\G_\sigma\) に関する不変性は、(13) と異なる発散関係へは導きえない。しかし (16) の存在から、\emph{任意の} \(p(x)\) について、\(\G_{\infty\varrho}\) の無限小変換 \(\varDelta u,\varDelta x\) に関する \(I\) の不変性が従うので、とくに、特殊化によってこれらから生じる \(\G_\sigma\) の無限小変換に関する不変性、したがって \(\G_\sigma\) に関する不変性がすでに従う。したがって発散関係 $
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
$ は、(16) の従属関係の帰結でなければならない。(16) はまた $
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
$ とも書ける。ここで \(\chi^{(\lambda)}\) は Lagrange 式とその導関数の線型結合である。\(\psi\) は (13) と (16) の双方に線型に現れるので、発散関係は特に従属関係 (16) の\emph{線型}結合でなければならない。したがって $
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right);
$ かつ \(B^{(\lambda)}\) 自身は、\(\chi\)、すなわち Lagrange 式とその導関数から、および発散が恒等的に消える関数から線型に構成されている。例として §\,2 の末尾に現れる \(B-\varGamma\) があり、ここでは \(\Div(B-\varGamma)=0\) で、同時にその発散は不変量の性格をもつ。\(B^{(\lambda)}\) が示された仕方で Lagrange 式とその導関数から構成されるような発散関係を「非真性」と呼び、残りのすべてを「真性」と呼ぶことにする。

逆に、発散関係が従属関係 (16) の線型結合であり、したがって「非真性」であるなら、\(\G_\sigma\) に関する不変性は \(\G_{\infty\varrho}\) に関する不変性から従う。\(\G_\sigma\) は \(\G_{\infty\varrho}\) の部分群となる。\emph{したがって、有限群} \(\G_\sigma\) \emph{に対応する発散関係が非真性になるのは、} \(\G_\sigma\) \emph{が、} \(I\) \emph{を不変にする無限群の部分群である場合、かつその場合に限る}。

群を特殊化すると、Hilbert のもとの主張がこれから従う。「平行移動群」とは有限群 \[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\] をいう。したがって \[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\] 平行移動群に関する不変性は、知られているように、$
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
$ において \(f\) に \(x\) \NFolio{13}{255}が明示的に現れないことを意味する。対応する \(n\) 個の発散関係 \[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\] \protect\Example{21}を「エネルギー関係」と呼ぶことにする。なぜなら、変分問題に対応する「保存則」\(\Div B^{(\lambda)}=0\) が「エネルギー定理」に、\(B^{(\lambda)}\) が「エネルギー成分」に対応するからである。したがって次を得る。\(I\) \emph{が平行移動群を許すなら、エネルギー関係が非真性となるのは、} \(I\) \emph{が、平行移動群を部分群として含む無限群に関して不変である場合、かつその場合に限る}。\srcfn{1)}{古典力学のエネルギー定理、および古い「相対性理論」のエネルギー定理（そこでは \(\sum d x^2\) がそれ自身へ移る）は「真性」である。ここでは無限群が現れないからである。}

このような無限群の例は、\(x\) の\emph{すべての}変換と、任意関数 \(p(x)\) の\emph{導関数}だけが現れるような \(u(x)\) の誘導変換とからなる群で与えられる。平行移動群は特殊化 \(p^{(i)}(x)=\eps_i\) によって生じる。ただし、この手段と、\(I\) を境界積分で変えることによって生じる群とにより、すでにこのような群の最も一般のものが与えられているかどうかは、未決にしておかなければならない。示された種類の誘導変換は、例えば \(u\) を「全微分形式」の係数変換に従わせることによって生じる。すなわち、\(d x\) のほか高次微分も含む形式 $
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
$ である。より特殊な誘導変換、すなわち \(p(x)\) が一階導関数にだけ現れるものは、通常の微分形式 \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\) の係数変換によって与えられる。これらが通常考えられてきたものである。

さらに示された種類の群として、対数項が現れるため係数変換ではありえないものが、例えば次で与えられる：\[
y=x+p(x);\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\] \[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\] \srcfntext{1)}{これらの無限小変換から、有限変換は §\,4 末尾に示した方法によって逆向きに計算される。} ここで従属関係 (16) は \[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\] となり、非真性エネルギー関係は \[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\] \NFolio{13}{256}となる。この群の最も簡単な不変積分の一つは \[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\] である。最も一般の \(I\) は Lie の微分方程式 (11) \[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\] を積分することによって決まる。\(\varDelta x\) と \(\bd u\) の値を代入し、\(f\) が \(u\) の一階導関数だけに依存すると仮定すると、これは \[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}p''(x)=0
\] （\(p(x),p'(x),p''(x)\) に関する恒等式）となる。すでに二つの関数 \(u(x)\) に対して、この方程式系は導関数を実際に含む解をもつ。すなわち \[
f=(u_1'-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\] ここで \(\varPhi\) は示された引数の任意関数である。

Hilbert は、真性エネルギー定理の失敗が「一般相対性理論」の特徴である、とその主張を述べている。この主張が文字どおり成り立つためには、「一般相対性」という名称を通常より広く理解し、上に述べた \(n\) \NFolio{13}{257}個の任意関数に依存する群にも拡張しなければならない。\srcfn{1)}{これにより、物理学で普通に使われる「相対性」という語は「群に関する不変性」に置き換えられるべきだ、という Klein の注意がふたたび正しいことが確認される。（Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. 第 19 巻, 287 頁, 1910; phys. Zeitschrift に再録。）}

\PaperStart{14}{1919}{一変数代数関数の算術的理論と、他の諸理論および数体論との関係}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 14. 一変数代数関数の算術的理論と、他の諸理論および数体論との関係}\par
\vspace{1em}
エミー・ネーター（ゲッティンゲン）による報告\par
\vspace{0.5em}
Jahresber. d. D. Math.-Verein. 28 (1919), 182--203 頁
\end{center}

以下の報告は、代数関数の個々の理論のあいだに連結環を得たいという願いから生まれた。同時にそれは、算術的理論の議論が本質的に欠けている Brill--Noether の報告\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D. Math. Verein. 第 \textbf{3} 巻 (1894)［Brill--Noether として引用する］。} への補足と見ることもできる。\srcfn{2)}{Kronecker の判別式に関する研究の議論を例外とする。（J. f. M. 第 91 巻.）}

個々の理論の説明としては、Brill--Noether のほか、そこに掲げられた文献を含めて、次の Enzyklopädie の論説が考慮される。

Riemann の理論については Wirtinger (II B 2), 第 1--19 項；

Weierstrass の理論については Wirtinger (II B 2), 第 23, 32, 33, 34 項；

Brill--Noether の代数幾何学的理論については Wirtinger (II B 2), 第 21--31 項；Berzolari (III C 4), 第 23--38 項；

Dedekind--Weber および Hensel--Landsberg の算術的理論については Hensel (II C 5)［Hensel として引用する］；\srcfn{3)}{Dedekind--Weber に関する部分は A. Ostrowski による。}

より一般に、代数量の算術的理論については Landsberg (I C 5)、多変数代数関数の算術的理論については Jung (II C 6)。

数体論については Hilbert の「Zahlbericht」\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D. Math. Verein. 第 \textbf{4} 巻 (1894/95).} および Dirichlet--Dedekind の数論講義［Dedekind--数論として引用する］\srcfn{5)}{Braunschweig, Vieweg, 第 4 版 1894.} を参照されたい。

\par\medskip\begin{center}\emph{目次}\end{center}\par\smallskip
\begin{enumerate}
\item \Historic{14-1}{さまざまな理論の基礎。}
\item \Historic{14-2}{代数的数と代数関数とのあいだの平行性（共役元、基底定理、加群概念）。}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{代数的数と代数関数のイデアル論における平行性と相違。}
\item \Historic{14-4}{級数展開の算術的基礎づけとイデアル論との関係。}
\item \Historic{14-5}{代数関数の算術的理論と幾何学的理論との比較。異なる不変性概念。}
\item \Historic{14-6}{比較の続き。特異点。}
\item \Historic{14-7}{剰余定理とイデアル論の諸定理との比較。}
\item \Historic{14-8}{代数関数と代数的数における超越的問題。}
\end{enumerate}

\par\medskip\textbf{\protect\HistoryTarget{14-1}1. さまざまな理論の基礎}
Riemann の理論は、\emph{存在定理}（Dirichlet の原理、Schwarz--Neumann \protect\Example{4}の方法）に依拠する、唯一の\emph{純粋に超越的な}理論である。ここでは代数関数の\emph{積分}が第一のものであり、代数関数そのものは第二のものである。Riemann \protect\Example{92}面上の関数は、その零点と極によって特徴づけられる。これは算術的理論における多角形（または因子）に対応する。一方 Weierstrass は、関数そのものを、その零点および極とともに語る。存在定理を別にすれば、主要問題は、与えられた極をもつすべての関数を設定することであり、これは第一種および第二種の積分によって遂行される。さらに、極を指定したときになお入ってくる任意定数の数が問題になる。この後者の問いには Riemann--Roch の定理が答える。算術的理論ではこれに多角形類（または因子類）の次元の問いが対応し、代数幾何学的理論では完全線型系の次元の問いが対応するが、ここでも答えは Riemann--Roch の定理によって与えられる。関数の実際の構成は、算術的理論では基底定理によって、代数幾何学的理論では剰余定理によって行われる。とくに、第一種の被積分関数の零点には、算術的理論では微分類が対応し、代数幾何学的理論では特殊群の理論、すなわち \((n-3)\) 次の随伴曲線（\(\varphi\)-曲線）によって切り出される点群の系が対応する。

Riemann の理論が歴史的には他の理論に先行したが、存在定理の厳密な証明は後に初めて得られた。それと同様に、後にもその超越的な補助手段によって、今日に至るまで純粋に代数的または算術的な処理ではなお到達できない代数的問題が処理された。ここではとりわけ Hurwitz の特異対応の理論を挙げなければならない。\srcfn{1)}{A. Hurwitz, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. 第 28 巻.（Brill--Noether 第 10 節を参照。）}

\NFolio{14}{184}代数的数体の理論における超越的な問題設定との類似は、最後の節で論じる。

残りの理論では、\emph{代数関数}が第一のものであり、積分は第二のものである。このうち \emph{Weierstrass の理論}は、冪級数展開と留数定理という超越的基礎の上に立つ。しかしその後は、考慮すべきすべての関数を明示的に与えることによって、代数的に進む。

Hensel--Landsberg の形の\emph{算術的理論}も、\emph{級数展開という超越的基礎}を用いる。しかしこの基礎の上で個々の点に因子を対応させることにより、その後は純粋に算術的に進むので、Weierstrass と Dedekind--Weber との融合と見ることができる。後者と対照的に、この理論は、問題となるすべての基底関数を実際に構成する方法を同時に与える。細部では Dedekind--Weber に比べていくつかの簡略化があり、その本質は「分数的」因子の導入にある。最近 Hensel\srcfn{1)}{Mathematische Zeitschrift 第 4 巻。この基礎づけは彼の報告にも基礎として用いられている。} は、級数展開の理論を算術的に基礎づけた（収束証明のための優関数法を除く）。これによって理論はほとんど純粋に算術的なものになった。

Brill--Noether の\emph{代数幾何学的理論}は、枝の「相続く点」という概念だけを前提にする。この概念は\emph{通常}点における級数展開に帰着され\srcfn{2)}{「特異」な相続く点については Brill--Noether 第 6 節、とくに第 10, 11 項を参照。通常の相続く点とは、例えば接線と曲線との交点、またはより高次の接触点（分岐点）である。}、Weierstrass の元概念に対応する。その後は代数的・有理的な方法、本質的には三元消去理論の方法によって進み、これもまた明示的表示にまで到達する。

Dedekind--Weber の本来の\emph{純粋に算術的な理論}\srcfn{3)}{J. f. M. 92（D.--W. として引用する）。} は、その諸定理がふたたび存在証明の性格をもつという点で Riemann の理論に近い。この理論は方法の完全な純粋性を保つ。\srcfn{4)}{この理由から、この理論は、例えば Hensel--Landsberg の理論よりも、他の理論との比較に適している。後者は以下の比較では時折現れるだけである。--- もっとも、Abel 積分とその反転の理論は、連続性を前提とする限り、D.--W. にも代数的理論のさらなる展開（M. Noether, Ann. 37）にも扱われていない。} 変数が不定元の役割だけを果たすこの理論の算術的基礎づけは、2 で詳しく説明するように、\emph{代数的数}の理論と平行して進む。\srcfn{1)}{Hensel--Landsberg の理論と数論、とくに \(p\)-進数の理論との比較は Hensel に見られる。} \NFolio{14}{185}この基礎づけは、点概念を算術的に導入する手段を与え（Hensel 第 10a 項を参照）、したがって連続性に関するいかなる考察も用いずに絶対 Riemann 面の概念を設定する手段を与える。理論はそれによって形式的な性格を得る。例えば微分の概念も純粋に形式的に導入される。点概念によって得られた基礎の上で、代数幾何学的理論の方法と概念との近い親族性を示すことができる。というのも、後者も元概念を除けば超越的補助手段から自由だからである。これは以下の諸節で行う。

\par\medskip\textbf{\protect\HistoryTarget{14-2}2. 代数的数と代数関数との平行性。（共役元、基底定理、加群概念）}
代数的数体は、有理数体 \(R\) 上の \(n\) 次の体として定義される。一変数の代数関数体は、任意の複素係数をもつ一つの不定元 \(z\) のすべての有理関数からなる体 \(K(z)\) 上の \(n\) 次の体として定義される。したがって両方の体について、基礎体の特殊な性質を完全に捨象するすべての定理が共通に成り立つ。すなわち、基底、ノルム、トレース、判別式に関する定理である。\srcfn{2)}{D.--W., §\,1 および 2；Hensel 第 4 項（注 5 付き）。} Dedekind--Weber はこれらすべての概念を、共役元を用いずに導入する。しかし、Steinitz が Kronecker に従って示したように、\emph{共役体の概念は完全に形式的な仕方で定義できる}ことを注意しておくべきである。\srcfn{3)}{Steinitz, Algebraische Theorie der Körper.（J. f. M. 137, §\,6 および 8.）} すなわち、\(K\) を任意の体、\(\varphi(x)\) を \(K\) 上既約な \(x\) の多項式とすると、\(\varphi(x)\) を法とする剰余類の系は体をなす。\(x\) の剰余類に元 \(j\) を対応させると、同型対応のもとで、多項式 \(f(x)\) によって表される剰余類に元 \(f(j)\) が対応する。\(\varphi(x)\) で割り切れるすべての多項式は零類を表すので、\(\varphi(j)\) は零類に対応する。したがって元 \(j\) は記号的に \(\varphi(x)=0\) の零点と見なすことができ、代数体 \(K(j)\) を生成する。この手続きを反復すると、\(n\) 個の共役体 \(K(j), K(j'),\ldots,K(j^{(n-1)})\) に至る。したがって、とくに代数関数の場合にも、\emph{純粋に算術的な理論を離れることなく}\emph{共役元}について語ることができる。

二つの基礎体 \(R\) と \(K(z)\) \NFolio{14}{186}は、その中ですべての\emph{整な}量の系が定義されているという性質を共有する。それはそれぞれ、有理整数および一つの不定元の整有理関数である。これらの整な量は、任意の二つ \(a\) と \(b\) が\emph{最大公約数} \(d\) をもち、それが \(ma+nb\) の形に表されるという特徴的性質をもつ。ここで \(d,m,n\) もまた \(R\) または \(K(z)\) の整な量である。しかも \(d\) は、この形に表される絶対値最小の数、または次数最小の多項式である。有理整数（または一つの不定元の\emph{整}有理関数）の\emph{素因数への一意分解}を導くこの性質だけに、代数体すなわち上体の整な量に関する諸定理は基づいている。最大公約数の存在を示す考察は、代数体の\emph{基本系}すなわち\emph{整な量の基底}の存在も与える。実際、\emph{整な}量からなる体の基底だけを考えると、その判別式は有理整数または一つの不定元の整有理関数になる。絶対値最小の数、または次数最小の関数に対応する各基底は、基本系をなす。

基底の問題について、より一般の体も含めてより精密な見通しを与えるのが\emph{加群概念}の導入である。この概念は、文献で元の性質に応じて異なる形で現れる定義を含むように定式化する。\emph{基本整域 \(\mathfrak J\) に関する加群}とは、\emph{二つの元の差がふたたびその系に属し、また一つの元と \(\mathfrak J\) の任意の量との積もその系に属する}ような\emph{元の系}である。（\(\mathfrak J\) が有理整数からなる場合、第二の条件は第一の条件から従う。）\srcfn{1)}{加群概念は Dedekind に由来する。彼は数論の第二版で初めて数加群（\(\mathfrak J=\) は有理整数）を導入した。整係数線型形式の加群もそこに暗黙に含まれている。Dedekind--Weber には「関数加群」が現れる。その元は代数関数であり、\(\mathfrak J\) は一つの不定元のすべての整有理関数からなる。--- \(n\) 個の不定元の斉次形式、より一般に多項式の加群は、Hilbert（Annalen 36）に初めて現れる。\(\mathfrak J\) はすべての多項式からなり、元も多項式であるから、この加群はわれわれのイデアル定義に入る。Kronecker の多項式の「加群系」は、抽象的定義からではなく基底から出発する。}

有限個の元からなる基底をもち、その基底によって各元が \(\mathfrak J\) の係数を用いて線型に表される加群を\emph{有限}（有限項）という。とくに一項加群は \(c\cdot\alpha\) の形である。ここで \(\alpha\) は基底元を表し、\(c\) は \(\mathfrak J\) のすべての量を走る。\emph{\emph{元そのものが \(\mathfrak J\) に属する加群を \(\mathfrak J\) におけるイデアルという。}} ここから有限イデアルの概念、とくに一項イデアル（主イデアル）の概念が従う。

\NFolio{14}{187}整な量とイデアルについてのすべての基底定理は、次の定理に基づいている。

\emph{\(M\) を \(\mathfrak J\) に関する加群とし、その元が \(\mathfrak J\) の係数をもつ \(n\) 個の不定元の線型形式からなるとする。もし \(\mathfrak J\) のすべてのイデアルが有限ならば、\(M\) も有限加群である。とくに \(\mathfrak J\) のすべてのイデアルが主イデアルならば、\(M\) は線型独立な形式からなる基底をもつ。}\srcfn{1)}{この定理は、異なる係数領域 \(\mathfrak J\) について文献に別々に現れる。有理整数については、例えば Hilbert, Zahlbericht §\,3 および 4 を参照。複数の不定元の多項式については、Hilbert, Über die vollen Invariantensysteme, §\,2 の末尾（Math. Ann. 42）を参照。}

実際、\(M\) の元が \(l(x)=a_1x_1+\cdots+a_nx_n\) で与えられているなら、係数 \(a_n\) 全体は \(\mathfrak J\) の一つのイデアルを走る。仮定によりそれは \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\) の形である。したがって \(M\) に属する線型形式 $
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x)
$ は \((n-1)\) 個の不定元だけに依存する。ここから有限回反復することで主張が従う。各場合に \(\varrho=1\) ならば、基底はそれぞれ \(n,\ n-1\ldots1\) 個の不定元の \(n\) 個の形式からなり、これによって零でない形式の線型独立性が得られる。

基本系についての定理は、これからさまざまな場合に次のように従う。

代数体が、整な代数元 \(\delta\) を基礎体に添加することによって得られ、\(\mathfrak J\) が基礎体のすべての整な量を表すとする。このとき上体の各整な量は次の表示をもつ（例えば Zahlbericht §\,3 を参照）：\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\] ここで \(a_i\) は \(\mathfrak J\) の量であり、\(\Delta(\delta)\) は \(\delta\) の判別式を表す。代入 $
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
$ によって、すべての整な量の加群は線型形式の加群に移される。したがって、\(\mathfrak J\) のすべてのイデアルが有限であるすべての場合に、基本系の存在が従う。同じ考察は、より一般に、上体の整な量の領域におけるすべてのイデアルが有限であることを示す。さて、とくに有理整数および一つの不定元の整有理関数については、すべてのイデアルが主イデアルである。したがって、代数的数体および一つの不定元の代数関数体における基本系は、\(n\) が次数を表すとき、\emph{ちょうど \(n\) \NFolio{14}{188}個の量}からなることが従う。また、これらの体では上の議論によりすべてのイデアルが有限であるから、同時に相対体の基本系も得られる。それは一般に相対次数が示す数よりも多くの量からなる。\srcfn{1)}{線型形式の加群に関する Steinitz の研究によれば、\(\mathfrak J\) が（有限）代数的数体の整数からなるとき、\(\nu\) を相対次数とすれば \(\nu+1\) 個の基底元で足りる（Math. Ann. 71, §\,4）。} さらに、\(\mathfrak J\) が複数の不定元のすべての多項式の領域を表すならば、\(\mathfrak J\) の各イデアルも有限である。\srcfn{2)}{Hilbert の加群基底定理（Math. Ann. 36）による。ここで一貫性のためイデアルと呼んだ多項式の加群は、通常「形式加群」または単に「加群」と呼ばれる。こうした加群 \(N\) が有限であるという Hilbert の定理も、線型形式に関する定理に帰着できる。すなわち、\(N\) に含まれ、\(\varrho+1\) 個の不定元 \(\xi_1\ldots\xi_\varrho,\eta\) の \(n\) 次の多項式で、項 \(\eta^n\) を含むものを \(f\) とする（これは線型変換によって常に達成できる）。すると \(N\) のすべての多項式は \(f\) を法として \(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\) の形に表されるものに合同である。したがって \(\eta^{n-i}=x_i\) とおけば、それらは線型形式の加群をなす。この加群については、\(\varrho\) 個の不定元の領域のすべてのイデアルが有限であると仮定してよい。これは\emph{一つの}不定元について成り立つからである。} したがって、複数の不定元の代数関数体についても基本系の存在が得られ、それはまた次数が示す数よりも多くの量からなる。

\par\medskip\textbf{\protect\HistoryTarget{14-3}3. 代数的数と代数関数のイデアル論における平行性と相違}
すべてのイデアルが素イデアルの冪の積として一意的に表されるというイデアル論の基本定理の証明は、代数的数と代数関数について共通に実行できる。それは、有理整数および一つの不定元の整有理関数についてすべてのイデアルが主イデアルであるという性質だけに基づく。\srcfn{3)}{Hurwitz: Über die Theorie der Ideale（Gött. Nachr. 1894）の序論の注を参照。Weber の代数学教科書では、Kronecker に従って、汎関数の導入により両方の体について平行に証明が行われている。［Kronecker の理論とイデアル論との関係は「拡張された Gauss の定理」によって媒介される；Hurwitz, 前掲論文］} 証明の主要点は、イデアル \(\frc\) がイデアル \(\fra\) で割り切れること（すなわち \(\frc\) の各元が \(\fra\) に含まれること）から、積表示 \(\frc=\fra\cdot\frb\) が従うことを示す点にある。\srcfn{4)}{Dedekind（数論）でとくに強調されている。補遺 XI, 定理 VII, §\,177；554 頁の注を参照。この定理は\emph{代数}体を扱っているという事実を用いる。多項式のイデアル（加群）についてはもはや成り立たず、そこでは積の代わりに最小公倍数が現れる。} Hurwitz ではこの証明は「拡張された Gauss の定理」に基づく。これは、二つの多項式 \(\varphi\) と \(\psi\) の積の各係数を割る整な量 \(\omega\) \NFolio{14}{189}が、\(\varphi\) と \(\psi\) のすべての係数の積も割るというものである。Dedekind では、この定理と同値な加群定理に基づく。\srcfn{1)}{数論、補遺 XI；定理 VI, §\,173。Dedekind は二つの定理の同値性を指摘している（Über die Begründung der Idealtheorie, Göttinger Nachr. 1895）。}

さらに進むと、補加群の概念（Hensel 第 12 項）、およびそこから分岐イデアル（基本イデアル、共役差積）\(\mathfrak z\) を共通に定義できる（そのノルムが体判別式 \(D\) となる）。そして、\emph{分岐イデアルはすべての主イデアル \(F'(\delta)\) の最大公約数である}という基本定理が成り立つ。ここで \(\delta\) は体のすべての整な量を走り、\(F(\delta)=0\) はその都度対応する既約方程式を表す。これから、\emph{体判別式は、素イデアルの平方で割り切れる有理素数、または \(z\) の一次因子をすべて、かつそれだけを含む} ことが従う。\(F'(\delta)\) 自身については次の表示を得る：\(F'(\delta)=\frf\cdot\mathfrak z\) さらにノルムをとると \(\Delta(\delta)=R^2\cdot D\) ここで \(\frf\) は \(\delta\) から導かれる環（オーダー、整域）の導手を表す。すなわち \(\frf\) は、任意の整な量を掛けた後に加群 \([1,\delta,\ldots\delta^{n-1}]\) で割り切れる（整な）量全体からなる。\(R^2=\operatorname{Norm}\frf\) は、基底 \(1,\delta\ldots\delta^{n-1}\) を整な量の基底に移す置換行列式の平方を表す。\srcfn{2)}{Dedekind, Über die Diskriminante endlicher Körper（Abhandl. der Gött. Ges. d. Wissensch. 第 29 巻, 1882）。そこで代数的数について与えられた定義は、代数関数に直接移すことができる。証明もほとんどそのまま移すことができる。D.--W. における証明の順序は異なる。下を見よ。引用した定理については Zahlbericht, §\,31 および 32 も参照。（そこで \(F'(\delta)\) は代数的整数 \(\delta\) の「共役差積」と呼ばれる。）}

さらなる展開における\emph{相違}は、基礎体の特殊な性質によって条件づけられる。例えば代数的数の場合、\emph{基礎体の元が同時に指数でもある}という事実により、分岐イデアルが、\(p\) をちょうど \(e\) 乗で割る素イデアル \(\frp\) の、\((e-1)\) 乗より高い冪で割り切れる可能性が生じる（すなわち \(e\) が \(p\) \NFolio{14}{190}で割り切れる場合である）。これはさらに慣性体と分岐体の概念\srcfn{3)}{Zahlbericht, §\,39--45 を参照。} へ導くが、これらは代数関数の理論には類似物をもたない。しかし何よりも、基礎体に\emph{無限に多くの定数が存在する}ため、代数関数ではイデアル類数の有限性が消え、それとともに類数の決定に関わるすべての問題も消える。それにもかかわらず、ある意味で、すべての（超越的な）素形式の領域\srcfn{1)}{Klein, Zur Theorie der Abelschen Funktionen（Ann. 36, 1890）。} を類体の超越的類似物と見なすことができる。ここでは各点が一つの形式、すなわち主イデアルによって生成されるからである。

他方、基礎体 \(K(z)\) に\emph{無限に多くの定数が存在すること}は、代数関数について、代数的数には類似物をもたない定理と問題を導く。第一に、このことから証明の配置にある簡略化が生じる。例えば D.--W. による、イデアルの素イデアルへの一意分解の証明では、任意の線型形式 \((z-c)\) が無限に多くの剰余類、すなわちすべての定数をもつという事実を用いることによって、「拡張された Gauss の定理」またはそれと同値な定理を避けることができる（これに対し、素数を法とする剰余類の数は有限である）。\srcfn{2)}{D.--W. §\,9。212, 213 頁の注を参照。}

さらに、\(z\) の整有理関数を係数にもつ任意の多項式が \((z-c)\) を法として一次因子に分解するという事実（これは整係数多項式を \(p\) を法として考える場合には成り立たない）が、本当に新しい結果を導く。この事実は、すべての定数の代わりにすべての代数的数だけをとってもなお成り立つ。\srcfn{3)}{D.--W. は序論で、この場合にも全理論がそのまま保たれることを述べている。} すなわち、ここから\emph{すべての素イデアルが一次のイデアルである}こと\srcfn{4)}{D.--W., §\,9, 第 7 項。}、さらに、\emph{体判別式 \(D\) が}、\(\delta\) がすべての整な量を走るときの\emph{すべての判別式 \(\Delta(\delta)\) の共通部分になる}こと\srcfn{5)}{D.--W., 224 頁。} が従う。この二点はいずれも代数的数の場合と対照的である。続いてここから、分岐イデアルがすべての主イデアル \(F'(\delta)\) の共通部分であることもふたたび従う。

さらに別の相違は、代数的数では\emph{有理数}体 \(R\) が\emph{絶対的に特別なもの}、すなわちその体に含まれる\emph{素体}（単位から導かれる体）であるのに対し、\emph{基礎体 \(K(z)\)} は\emph{相対的なもの}であるという事実によって条件づけられる。任意の非定数関数 \(\xi\) を独立\emph{変数}として選ぶことができ、そのとき体は \(K(\xi)\) 上の代数体となる。各素イデアル \(\frp\) が一次のイデアルであり、したがって各関数が \(\frp\) を法として定数に合同であるという定理を、任意の関数を独立変数にとれるという可能性と合わせると、代数的数を超えて進む最も重要な概念、すなわち純粋に算術的な形での\emph{点概念}に導かれる（Hensel 10a を参照）。\emph{ここでは各点が、関数体に同型な定数体によって代表される。}\srcfn{1)}{よく知られているように、二つの体が「同型」であるとは、和、差、積、商も対応するように一対一対応に置けることをいう。} こう定義された点全体が「絶対 Riemann 面」をなす。この点の定義は体だけに依存し、特殊な変数には依存しない。しかし存在証明は、ある関数を独立変数 \(z\) として区別することによって行われる。点 \(P\) は、各関数に \(\frp\) を法とする定数剰余を割り当てることによって、素イデアル \(\frp\) \NFolio{14}{191}により生成される。したがって、とくに \(\frp\) で割り切れる関数は \(P\) で消え、逆も成り立つ。\(\frp\) が \(z\) におけるすべての素イデアルを走ると、これにより \(z\) が有限であるすべての点が得られる。残りの点は独立変数 \(\zeta=\frac{1}{z}\) を導入することによって生じ、主イデアル \(\zeta\) を割る素イデアルに対応する。もちろん、点概念に付随する概念、例えば多角形、多角形類、多角形類の次元なども、代数的数には類似物をもちえない。

独立変数を自由に選べることは、分解 \(F'(\vartheta)=\frf\cdot\mathfrak z\) にさらに別の解釈を導くことも注意しておくべきである。すなわち、\(\vartheta\) を独立変数と見なすと、対応して \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\) を得る。なぜなら \(\vartheta\) から導かれる環は \(z\) と \(\vartheta\) に関して対称的に定義されていたからである。そして \(\frf\) は二つの主イデアル \(\frac{\p F}{\p z}\) と \(\frac{\p F}{\p\vartheta}\) の最大公約数となる。\emph{導手 \(\frf\) は同時に、\(\vartheta,z\) に関する「二重点イデアル」となる。}\srcfn{2)}{D.--W. 263 頁。}

\par\medskip\textbf{\protect\HistoryTarget{14-4}4. 級数展開の算術的基礎づけとイデアル論との関係} Hensel--Landsberg では、級数展開という超越的補助手段と関数論から借りた点概念が、イデアル論の位置を占める。Hensel が最近与えた代数的数と代数関数のための級数展開の算術的基礎づけ\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen（Math. Zeitschr. 第 2 巻, 1918）および Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen（Math. Zeitschr. 第 4 巻, 1919）。より詳しい説明については Hensel 第 44 項以下を参照。} は、したがってイデアル論の等価物と見なすことができる。実際、この算術的基礎づけは、各素イデアルについて、この素イデアルが主イデアルになるような（超越的）拡大体に移ることにほかならない。そうすれば通常の分解定理が成り立つ。そして、この考察は一つの素数 \(p\)、または一つの一次関数 \(z-a\) \NFolio{14}{192}を割るすべての素イデアルについて行えば十分である。

まず、\(z-a\)、または \(p\)（\(p\)-進数）の整冪級数展開全体からなる超越拡大体を導入する。ただし、それぞれ負冪は高々有限個だけ許す。この体において、代数的数体または関数体を定義する既約方程式は \(\varrho\) 個の既約因子の積に分解する。これは \(p\)、または \(z-a\) が \(\varrho\) 個の「準素」イデアル \(\mathfrak q_1,\ldots\mathfrak q_\varrho\) の積に分解することに対応する。各準素イデアルを素イデアルの冪としてさらに表示すること、\(\mathfrak q_i=\frp_i^{\,l_i}\) は、Hensel では超越拡大体に対して代数的なさらに一つの体を導入することに対応する。そして代数関数の場合、この体は純方程式によって定義できる。代数的数の場合には、より一般に、代数的に解ける方程式によって定義される。代数関数の場合の簡略化は、ここでは慣性体と分岐体（第 3 項参照）が現れないことによる。

これらの研究に現れる素元 \(\pi\) に関する「有限で終わる級数」\srcfn{1)}{Neue Begründung \(\ldots\), 公式 (11)。}（これはまだ超越的な収束証明を必要としない） \[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\] は、\(c_0\ldots c_{\sigma-1}\) が定数で \(v_\sigma\) が体の整元を表すとき、D.--W. にまったく対応する形で見いだされる。\srcfn{2)}{D.--W., 231 頁および §\,15。} そこではこれはイデアル論から導かれ、一つの点における関数の零の位数（または無限大になる位数）を定義するための基礎を与える。

\par\medskip\textbf{\protect\HistoryTarget{14-5}5. 代数関数の算術的理論と幾何学的理論との比較。異なる不変性概念} 「不変」とは、\emph{体だけによって特徴づけられる}任意の概念を意味する。算術的理論では、この不変性は一般にすでに定義の中に与えられている。その定義は、ある基底や区別された変数に関してではなく、体の\emph{すべての}元に関して述べられるからである。上で与えた点概念がその例である。これに対して残りの理論は、ある特殊な変数または基底から出発し、その後で概念がその特殊な選択に依存しないことを示す。ここでは不変性は\emph{双有理変換のもとでの不変性}となる。

すなわち、体が一方では代数元 \(s\) を \(K(z)\) に添加することによって、他方では \(\sigma\) を \(K(\zeta)\) に添加することによって生じるとする。ここで \(f(z,s)=0\)、また \(F(\zeta,\sigma)=0\) は、それぞれ \NFolio{14}{193}\(s\)、また \(\sigma\) の既約方程式を表す。あるいは、さらに一般に、\(K(\eta)\) に有限個の元を添加し、対応する既約方程式 \(g(\eta,\tau_1)=0; g_2(\eta\tau_1\tau_2)=0\ldots\) をもつとする。すると定義により、すべての元は \(z\) と \(s\) によって、\(\zeta\) と \(\sigma\) によって、また \(\eta,\tau_1,\tau_2\ldots\) によって、有理的に表される。とくに \(z\) と \(s\) は \(\zeta\) と \(\sigma\) によって有理的に表され、その逆も成り立つ。同様に \(z\) と \(s\) は \(\eta,\tau_1,\tau_2\ldots\) によって有理的に表され、その逆も成り立つ。したがって平面曲線 \(f(z,s)=0\) は「双有理変換」によって平面曲線 \(F(\zeta,\sigma)=0\) に移り、あるいは \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\) によって定義される変数 \(\eta,\tau_1,\tau_2\ldots\) の空間内の曲線に移る。したがって不変性は、一つの特殊曲線について述べられた定義が、そこから双有理変換によって得られるすべての曲線（任意の次元数の空間内の曲線）について、すなわち Riemann の意味での「類」のすべての曲線について有効なままである、という事実の中に現れる。ここで「点」としては、\(f(a,b)=0\) となるような整合的な値系 \(z=a,s=b\) が定義される。双有理変換のもとで、この点は一般にふたたび \(F(\zeta,\sigma)=0\) の\emph{一つの}整合的な値系 \(\alpha,\beta\) に移る。しかし特殊な場合、\(a,b\) が「特異」点であったときには、\(F(\zeta,\sigma)=0\) 上の複数の「点」に対応することがある。そして \(f(z,s)=0\) の「特異」点が、分離して、または相続いて位置する有限個の単純点に対応するような曲線を常に指定できる（特異点の解消）。\srcfn{1)}{\hypertarget{de-noeth-p14-repeat-note}{}例えば Brill--Noether 第 6 節を参照。「特異」点についてのより詳しい情報は次節に現れる。} 同様に、点群もまた点群に移る。そして適当な変換で対応する単純点の数だけ特異点を数えれば、その点数は不変である。任意の曲線は「通常多重点」をもつ曲線に双有理的に変換できるので、\hyperlink{de-noeth-p14-repeat-note}{\textsuperscript{1)}} 幾何学的理論はその概念をそのような特殊曲線についてだけ展開し、その後で、最も一般の特異点に至るものも含め、任意の双有理変換のもとでの不変性を証明する。

とくに、超楕円的な場合を除いて、その「類」の特別な曲線として、\((p-1)\) 次元空間内のいわゆる「\(\varphi\) の正規曲線」を導入できる。これは特異点をもたない。ここで \(\varphi\) は、斉次化された \(f(z,s)=0\) に対する \(p\) 個の「\((n-3)\) 次の随伴曲線」である。\(f(z,s)=0\) から \(F(\zeta,\sigma)=0\) \NFolio{14}{194}への双有理変換には、\(\varphi\) の線型変換が対応する。したがってこれは射影的意味での不変性である。体のすべての関数を \(\varphi\) の有理関数として表す表示は、幾何学的理論では「不変表示」と呼ばれる。\srcfn{1)}{例えば Brill--Noether 第 8 節を参照。多変数代数関数について、この不変性を線型変換のもとでのそのような不変性に還元できるかという問題は扱われていない。}

したがって \(\varphi\) の\emph{線型系}、またそれらによって切り出される「特殊群」は、各双有理変換のもとで自分自身に移り、したがって体だけによって特徴づけられる。それは算術的理論における微分類に対応する。そこでは不変性が、体の\emph{各}関数を独立変数とする性質によって与えられる定義の中に、ふたたび直接に示されている。

\par\medskip\textbf{\protect\HistoryTarget{14-6}6. 比較の続き。特異点} 点概念の異なる把握と結びついて、代数幾何学的理論で特別な困難を生む曲線の「特異点」は、算術的理論の基礎づけにはまったく現れない。またその結果、幾何学的理論の場合とは違い、「随伴関数」は算術的理論を組み立てるためには必要ではなく、理論の特殊でより高次の部分に属する。一方、幾何学的理論の基礎づけには分岐点が現れない。実際、Aronhold の正規形による積分の表示（Hensel 第 27 項, 公式 80）でも、分岐点は消えてしまう。

5 で与えた特異点の定義は、次のように述べられる。\(f(z,s)=0\)（または高次元空間内の曲線）が \(z=a,s=b\)（または \(z=a; s_i=b_i\)）に\emph{特異点をもつとは、この値系が絶対 Riemann 面の複数の点}（算術的意味での点）\emph{によってとられるか、または一つもしくは複数の点でより高い位数でとられることをいう}。後者の場合、それは \(z\) と \(s\) の双方の分岐多角形の点である。これは幾何学的理論の「相続く点」に対応し、その点は \(f(z,s)=0\)（または高次元空間内の曲線）の（高次の）尖点となる。

体の任意の関数 \(\eta\) は、仮定により \(z\) と \(s\) によって有理的に表される。したがって、同型性により、\(z=a,s=b\) となる絶対 Riemann 面の各点は、\(z\) と \(s\) によって表された各関数 \(\eta\) に、その \(z=a,s=b\) での値を対応させることによって生じる。その点が\emph{特異}であるためには、少なくとも\emph{一つの}関数 \NFolio{14}{195}\(\eta\) が、\(z=a,s=b\) で複数の値をとるか、一つの値系を複数回とらなければならない。そして \(z\) と \(s\) によって有理的に表されるということから、これはその表示において \(z=a,s=b\) で\emph{分子と分母が同時に消える}場合にだけ起こる。したがって\emph{上の定義は、} \(f\), \(\frac{\p f}{\p z}\), \(\frac{\p f}{\p s}\) \emph{が} \(z=a,s=b\) \emph{で消えるという通常の定義と同一である}。実際、この場合 \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) は指定された種類の関数であり、\(z=a,s=b\) で多価である。反対の場合には、たとえ \(0/0\) になっても、各関数は一つの値だけをとる。

算術的点概念では特異点は起こりえない。\emph{一つの}関数にでも異なる値系が対応すれば、二つの点は異なるものと見なされるからである。しかし、算術的点概念の基礎づけに用いられるイデアル論においても、特異点の概念は現れない。これは、体のすべての整な量の\emph{全体}を常に同時に考えるからである。\(z\) に関して代数的に整である \(\delta\) に対し、\(F(z,\delta)=0\) の有限部分にあるすべての特異点は、（第二の定義と第 3 項の末尾に従えば）「二重点イデアル」\(\frf\) によって生成される。さて、基本定理により分岐イデアル \(\mathfrak z\) はすべての主イデアル \(F'(\delta)\) の最大公約数であるから、任意の素イデアル \(\frp\) に対して、対応する \(\frf\) が \(\frp\) で割り切れないような \(\delta\) を指定できる。したがって、\(\frf\) は \(F'(\delta)\) と \(F'(z)\) の最大公約数であるので、少なくとも二つの主イデアル \(F'(\delta)\), \(F'(z)\) の一方は \(\frp\) で割り切れない。したがって、\emph{すべての \(F'(\delta)\) と \(F'(z)\) が同時に消える値系は存在しない}。その結果、値系 \(z=a,\delta_i=b_i\) は絶対 Riemann 面のただ\emph{一つの}点でだけとられる。\emph{体の整代数関数の全体}（これは無限次元空間内の曲線と解釈してよい）\emph{は有限部分に特異点をもたない}。イデアル論で考慮されるのは有限値だけである。

しかし、すべての整な量の基底関数 \(\omega_1\ldots\omega_n\) も有限部分に特異点をもたない。上のことにより、算術的意味での各点は、すべての\emph{整}関数に同型に対応させられた定数系によってすでに\emph{一意的に}決定される。したがって、任意の\emph{整}関数 \(s_i\) によって定義される「空間曲線」が \(s_i=\alpha_i\) において有限部分に特異点をもつならば、\(s_i=\alpha_i\) で複数の値系をとる\emph{整}関数 \(\eta\) が少なくとも\emph{一つ}存在しなければならない。いま \(\omega_1\ldots\omega_n\) がすべての整な量の基底を表すなら、\emph{整}有理な \(a_i\) をもつ \(\delta=a_1\omega_1\ldots+a_n\omega_n\) のため、\(\omega\) \NFolio{14}{196}の各値系には \(\delta\) の\emph{一つの}値系だけが対応する。したがって \(\omega_1\ldots\omega_n\) によって定義される空間曲線は有限部分に特異点をもちえない。さらに、\emph{\(z\) が有限である絶対 Riemann 面の各点は、\(\omega\) に同型に対応させられた定数系によってすでに一意的に定義される。基底関数とはまさに、\(s_i=\alpha_i\) で多価になる関数 \(\eta\) である。} したがって、例えば基底 \(1,\delta\ldots\delta^{n-1}\) の代わりに整な量の基底を導入することによって、特異点の困難は回避される。

幾何学的理論では、絶対 Riemann 面のすべての点を一意的に生成する課題、より一般には与えられた点で無限大になるすべての関数を形成する課題は、随伴形式とその商によって遂行される。形式 \(\psi\) が随伴であるとは、基礎曲線 \(f(z,s)=0\) の各 \(i\) 重点で \(\psi=0\) が少なくとも \((i-1)\) 重点をもつことをいう。高次の特異点は、まず通常多重点に解消されなければならない。\emph{最も一般の関数 \(\eta=\frac{\psi}{\chi}\) について、\(f(z,s)=0\) の特異点において一般に分子と分母が消えなければならない}ことは上で示した。それらが随伴でなければならないことは、いたるところ有限な微分を考察すれば分かる。逆に、随伴性の条件が最も一般の関数を形成するために十分であることは、後で詳しく論じる「剰余定理」が示す。したがって随伴関数は、算術的理論の基底関数の位置を占める。

算術的には、特異点をすべて有限部分にあるものと仮定すれば（これは変換によって常に達成できる）、\emph{随伴形式}は、\emph{「二重点イデアル」\(\frf\) で割り切れる}体の\emph{関数}の分子に対応する。ここから、\emph{基底量 \(\omega_1\ldots\omega_n\) を随伴形式の商として表すこと}、およびそれから\emph{さまざまな表示方法の関係}が、形式的に次のように示される。

\(R(z)\) を、基底 \(1,\delta\ldots\delta^{n-1}\) から基底 \(\omega_1\ldots\omega_n\) への置換行列式とする。すると逆に、各 \(\omega\) は \(z\) と \(\delta\) の整関数を \(R(z)\) で割った商として表される：\(\omega_i=\frac{G_i(z,\delta)}{R(z)}\) \(R(z)\omega_i\) は \(\delta\) から導かれる環に属するから、導手の定義により \(R(z)\) は \(\frf\) で割り切れる［\((R(z))^2=\operatorname{Norm}\frf\) からは、この可除性は \((R(z))^2\) についてだけ従う］。いま \(\omega_i\) は整関数としてすべての有限な \(z\) で有限にとどまるので、分子関数 \(G_i(z,\delta)\) も \(\frf\) で割り切れなければならない。\emph{したがって、すべての \(\omega_i\) \NFolio{14}{197}の分子と分母は随伴である。}しかしこの \(\omega\) の表示から、体のすべての関数が随伴形式の商によって表示されることが従う。

以上により、\emph{幾何学的理論}は、\emph{すべての}整な量を同時に考える算術的理論と対比して、\emph{一つの量 \(\delta\) から導かれる環の理論}（オーダー）として特徴づけられる。したがって、その環の導手、すなわち特異点が決定的な役割を果たすことは明らかである。環（オーダー）の算術的理論と幾何学的理論とのあいだには、さらに別の類似も与えられる。例えば幾何学的理論は、随伴曲線との交わりにおいて特異点へ落ちる交点をどこにも数えず、それとは異なる点群だけを考える。これに対応して Dedekind\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers.（Festschrift Braunschweig 1877）；§\,3--5。（これらの節で代数的数について述べられた定理は、一変数代数関数について文字通り成り立つ。）} は、導手イデアル \(\frf\) と互いに素な環イデアルだけを考え、このイデアル領域に対して、素イデアルへの一意分解を含むすべての可除性法則を立てている。

また、幾何学的理論の基礎にある「代数関数の基本定理」\srcfn{2)}{M. Noether, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. 第 6 巻 (1873).}、あるいは少なくともその直接の帰結は、ある意味で環の算術的理論に類似物をもつ。この定理は、表示可能性 \[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\] の条件を与える。ここで現れるすべての量は \(s,z\) に関して整有理である（より一般には \(x_1x_2x_3\) に関して整かつ斉次である）。これらの条件から、\srcfn{3)}{Brill--Noether, 第 55 項.} \(f(z,s)=0\) によって、商 \(\frac{\psi}{\varphi}\) が \(f\) に随伴であるとき、常に整有理関数 \(B(z,s)\) に等しいことが従う。これに対応するのが、第 3 項の定理、すなわちこれらすべての比較の基礎にある定理である。一つの \(\delta\) から導かれる環の導手 \(\frf\) は、\(f(z,\delta)=0\) の二重点イデアルに等しい。なぜなら、導手の定義により、\(\frf\) で割り切れる各代数的整量はその環に属し、したがって \(z\) と \(\delta\) によって整かつ有理的に表示できるからである。一方、引用した定理は、そのような量が随伴関数であると言っている。\srcfn{4)}{Dedekind に従って、ここでは一貫して \(\delta\) が\emph{整な}代数的量であると仮定している（これは変換によって常に達成できる）。幾何により正確に対応する場合 \(f(z,s)=0\)、すなわち \(s\) が \(z\) に代数的に、しかも整でなく依存してもよい場合は、Hensel--Landsberg が扱っている。Hensel 第 26 項および第 29 項を参照。}

\par\medskip\textbf{\protect\HistoryTarget{14-7}7. 剰余定理とイデアル論の諸定理との比較} \NFolio{14}{198}今述べた「代数関数の基本定理」の帰結は、幾何学的理論において直接に「剰余定理」へ導き、したがって幾何学的理論全体の基礎へ導く。しかし、ある点では、剰余定理は他の基礎よりも再び初等的な性格をもつ。というのも、それはイデアルの素イデアルへの一意分解、より正確にはこの分解定理の基礎にある事実からの直接の帰結として算術的に述べることができ、したがって高次の環の理論には依存しないからである。この算術的定式化へは次のように導かれる。

基礎曲線 \(f(z,\delta)=0\) が、変数の一次分数変換によって常に達成できるように、特異点および考慮している有限個の点群を有限部分にもつものと仮定する。さらに \(\delta\) は \(z\) に代数的に整に依存していると仮定する。これは変数に整な後続の線型変換によって常に達成できる。このとき、\(z=a,\delta=b\) となる絶対 Riemann 面の点 \(P\) を生成する素イデアル \(\frp\) に対して、\(f(z,\delta)=0\) の点 \(z=a,\delta=b\) が対応する。より一般に、イデアル \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) は、対応する重複度をもつ点 \(z=a_i,\delta=b_i\) からなる点群を生成する。そして \(f(z,\delta)=0\) の有限部分にあるすべての点はこのように生成される。点 \(P\) では \(\frp\) で割り切れるすべての関数 \(g_1,g_2\ldots\) が消え、逆にこの関数 \(g\) の全体がイデアル \(\frp\) を生成するから、\(f\) 上の対応する点は \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\) と \(f=0\) との交わりである。イデアル \(\fra\) に対応する点群についても同じである。実際、各イデアルが二つの主イデアルの最大公約数であるという定理により、二つのそのような曲線で常に一つの点群を切り出すのに十分である。とくに主イデアルに対応する点群は\emph{一つの}曲線 \(g(z,\delta)=0\) によって切り出され、逆も成り立つ。主イデアルは完全交差に対応する。

二つの点群 \(A\) と \(B\) は、幾何学的理論において、同じ点群 \(R\) を加えることにより完全交差に完成できるとき、\emph{余剰対応} であると呼ばれる。これらの点群がそれぞれイデアル \(\fra,\frb,\frr\) によって生成されるなら、これらのイデアルのあいだには関係 \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\) があり、これはイデアル \(\fra\) と \(\frb\) が\emph{同値}であることを示す。逆に、二つのイデアルの同値性 \(\fra=\eta\frb\) \NFolio{14}{199}からは、各イデアルが別のイデアルを掛けることによって主イデアルに変換できるという定理に基づいて、常にこの関係が従う。\srcfn{1)}{Dedekind, 数論 §\,181 を参照。すなわち、\(\fra\frr\) が主イデアル \((\alpha)\) となるように \(\frr\) を選ぶと、\(\frb\frr=\eta^{-1}\cdot(\alpha)\) となる。そして \(\frb\frr\) は整な量だけを含むから、\(\eta^{-1}\cdot(\alpha)\) についても同じことが成り立ち、したがってこれも主イデアル \((\beta)\) である。} \emph{したがって、同値なイデアルと余剰対応する点群とは同一の概念である。}

\emph{剰余定理}はいま次のように言う。\emph{\(A\) と \(B\) が余剰対応であるなら、これらは（特異点の外で）同じ剰余をもつ随伴曲線によって切り出される。} 関数の零点と極は常に余剰対応であるから、これは同時に、体の最も一般の関数が随伴形式の商として表されることを証明する。イデアル論の言葉では、剰余定理は単に、\(\fra\) と \(\frb\) のほかに \(\fra\frf\) と \(\frb\frf\) も同値であるということである。ここで \(\frf\) は二重点イデアルを表す。というのも、上によって、常にあるイデアル \(\frm\) が存在して \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) が主イデアルになるからである。\(\alpha=0\) と \(\beta=0\) は、点群 \(A\) と \(B\)、または特異点と異なるその部分点群 \(A'\) と \(B'\) を切り出す随伴曲線である。\srcfn{2)}{\(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\) であり、\(\fra_1,\frb_1,\frf_1\) が互いに素であるなら、すでに \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) が主イデアルとなる。ここで \(\mathfrak n\) は \(\frf\) と互いに素である。任意のイデアルは、与えられたイデアルと互いに素なイデアルを掛けることによって主イデアルに変換できるからである（D.--W. 214 頁；または数論 §\,178, 定理 XI）。} したがって、剰余定理の証明は、算術的には、点を素イデアルに対応させられる可能性と、同値なイデアルを同一のイデアルを掛けることで主イデアルに変換できるという証明の中に含まれている。

余剰対応する二つの点群は、必ずしも同じ数の点からなる必要はない。これは同値なイデアルが同じ次数をもつ必要がないのと同様である。例えば、すべての主イデアルは同値であり、完全交差によって生成されるすべての点群は余剰対応である。同値な多角形（因子）\srcfn{3)}{多角形 \(A\) は絶対 Riemann 面の有限個の点からなる。二つの多角形 \(A\) と \(B\) は、ある関数 \(\eta\) の零点と極であるとき同値と呼ばれる。このとき \(\eta\) は多角形商 \(\eta=\frac{A}{B}\) によって表される。（D.--W. §\,17 および 18。）} との相違は、\(z\) が無限大になる点が \(z\) の素イデアルによって生成されないという事実によって説明される。したがって、\(\fra\) と \(\frb\) の同値性を表すイデアル商 \(\eta=\frac{\fra}{\frb}\) としての関数の表示には、\(z\) が無限大になる点での \(\eta\) の零点や極は現れない。例えば主イデアル \((\alpha)\) \NFolio{14}{200}は、整関数 \(\alpha\) の\emph{零点}に対応する素イデアルの積になる。\(\alpha\) の極は現れない。なぜなら \(\alpha\) が無限大になるのは、\(z\) が無限大になる点に限られるからである。この点で、イデアル論は幾何学的理論における\emph{形式論}の正確な類似である。そこでも同様に零点だけがあり、極はない。

形式から関数への移行は、幾何学的には同じ次数の形式の商を作ることによって行われる。算術的には、これはイデアル類から、不変的に定義された多角形（因子）類への移行に対応する。というのも、ここではもはや特別な変数が区別されていないので、関数を多角形商で表示すると\emph{すべての}零点と極が現れるからである。イデアル類（余剰対応点群の類）と多角形類との関係は次のとおりである。\(\mA\) と \(\mB\) をイデアル \(\fra\) と \(\frb\) によって生成される多角形とし、\(\mN\) を \(z\) が無限大になる点の多角形（\(z\) および \(z\) の整関数の分母多角形）とする。このとき、\(\fra\) と \(\frb\) の同値性から \(\mA\) と \(\mB\) の同値性が従うのは、\(\fra\) と \(\frb\) が同じ次数をもつ場合、かつその場合に限る。一般には、\(\mA\mN^\varrho\) と \(\mB\mN^\sigma\)（\((\varrho\ne\sigma)\)）の同値性だけが従う。したがって、イデアル（または余剰対応点群）を類に分けることは、無限個の多角形類を一つの類にまとめることである。それはまた、多角形を \(\mN\) の冪を法として類に分けることとも見なせる。\srcfn{1)}{Hensel--Landsberg, 第 25 講, 438 頁。--- 二つの変数 \(z\) と \(s\) を多角形商で表すなら、これはこれら各変数の二元斉次化と理解できる。とくに \(z\) と \(s\) が同じ分母多角形をもつように選べば、幾何で通常用いられる三元斉次化が生じる。}

異なる数の点からなる余剰対応点群の場合の剰余定理は、純粋に幾何学的な問題でだけ現れる。代数関数への応用では、実際には多角形類に対応する場合、すなわち同じ数の点をもつ余剰対応点群の場合だけが現れる。一つの点群によって生成される「完全線型系」、すなわちその点群に余剰対応し同じ点数をもつ点群全体は、対応する多角形によって生成される多角形類に正確に対応する。「二つの完全系の和」と「二つの多角形類の積」という概念も一致する。そのような完全系が有限個の線型独立な点群だけを含むことは、剰余定理の直接の帰結である。剰余定理は、系の次元（線型独立な点群の数）を、任意だが固定された次数をもち、剰余群を通るすべての随伴曲線の次元に帰着する。この次元の実際の決定、すなわち \NFolio{14}{201}Riemann--Roch の定理に到達するために、幾何学的理論はまず剰余定理から「還元定理」（固定点に関する定理）\srcfn{1)}{Brill--Noether, 第 58 項。} を導き、そこから Riemann--Roch の定理を導く。

これとまったく対応して、算術的理論は、各多角形類が有限次元であることを示し、整な量の特殊な基底、すなわち補加群によって定義される正規基底によってその次元を決定する。こうして、補加群と分岐多角形との関係の帰結として Riemann--Roch の定理を得る。D.--W. の提示にも還元定理が現れる\srcfn{2)}{D.--W., §\,30, 第 2 項。} が、幾何学的理論におけるような基礎としてではない。第 6 項で述べた基底関数と随伴関数との対応の結果として、ここでも両理論の補助手段のあいだにある対応を立てることができる。要約すれば、二つの理論における概念形成は、本質的には一致していると言える。ただし、定式化を別にして、その配置は異なる。二つの理論は互いに独立に生じた。幾何学的理論のほうが十年早い。さらに注意すべきことは、Riemann--Roch の定理はもともと、Riemann と Roch においても Weierstrass においても、階数定理として現れるということである。問題となるのは行列 \((\varphi_i(x_\varkappa))\) の階数であり、ここで \(\varphi\) は \(n-3\) 次の \(p\) 個の随伴曲線を走り、\(x\) は剰余群の点を走る。

\par\medskip\textbf{\protect\HistoryTarget{14-8}8. 代数関数と代数的数における超越的問題} Hilbert は、とくに代数関数と代数的数における超越的問題の類似を指摘した。\srcfn{3)}{Mathematische Probleme, 問題 12.（Göttinger Nachrichten 1900）} これは本質的には存在問題である。したがって、与えられた Riemann 面（したがって与えられた分岐点）に対して代数関数が存在するかという Riemann の問題は、指定された群と判別式をもつ代数的数体の存在問題に対応する。\srcfn{4)}{これによって示唆された、群から出発する代数関数の扱いは、R. König によって、より一般的な問題の特殊な場合として遂行された。とくに Riemannsche Funktionen- und Differentialsysteme in der Ebene（J. f. M. 第 148 巻）および Math. Ann. 78, 79 を参照。代数体の代わりに、König には \(K(z)\) に関する特殊な有限加群がある。そこでは「類の性質」だけが存在する。} 代数関数の場合には存在証明を一般に実行できるのに対し、代数的数体の領域では、それは特殊な基礎体（有理数、二次数体）について、しかも \NFolio{14}{202}Abel 群についてだけ達成されている。\srcfn{1)}{三次および四次方程式に現れる群の単純な場合と、八次方程式のいくつかのきわめて特殊な群だけは、任意の基礎体について扱うことができる：G. \emph{Bucht}, Über einige algebraische Körper 8. Grades（Arkiv f. Math., Astron. och Physik, 第 6 巻, 第 30 号）。E. Noether, Gleichungen mit vorgeschriebener Gruppe およびそこで引用された Seidelmann の学位論文（Math. Ann. 78）も参照。} これは、有理数上の各 Abel 数体が 1 の根の体から組み立てられるという Kronecker の定理、および相対 Abel 数体についての Fuëter\srcfn{2)}{Math. Ann. 75。} と Hecke\srcfn{3)}{Math. Ann. 76。} の対応する定理に関わる。したがって、求める数体は実際に、指数関数やモジュラー関数という超越的手段によって与えられる。これは代数関数についての純粋な存在証明と対照的である。

代数関数の存在証明には、いたるところ有限な積分の存在が先立つ。これに類似するのは、素数 \(l\) に関して定義される代数的数体の「特異準素数」の存在である。その \(l\) 乗根は相対的に不分岐であり、類体の最初の構成要素を与える。\srcfn{4)}{Furtwängler, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67 および 72。} この存在証明は、数体において指定された剰余指標をもつ素イデアルが常に存在するという定理の本質的な助けを借りて行われる。したがってこの定理は、いたるところ有限な積分の存在が依拠する境界値問題の類似物と見なすことができる。

いたるところ有限な積分は、二つの多角形が同じ類に属するかどうかを決定する超越的判定条件を与える（同じ数の点からなる二つの点群が余剰対応であるかどうかを決定する）。すなわち Abel の定理による判定である。この定理は、「余剰対応する道」に沿ってとった第一種積分が消えると言う。あるいは、対応する微分定理とその逆によっても判定できる。\srcfn{5)}{例えば M. Noether（Ann. 37）の定式化を参照。剰余定理は歴史的には Abel の定理から生じたので、幾何学的理論では積分和に従って点群と線型系の「和」を語る。これは算術的理論における類の「積」と対照的である。}

代数的数体に対する Abel の定理の類似物としては、「\(l\) \NFolio{14}{203}乗冪剰余に対する相互法則」を取らなければならない。これは、体そのもの、または少なくとも適当な上体について、二つのイデアルが同じ類に属するための判定条件を与える。その内容は、この上体において、特異準素数が同じ類のすべてのイデアルに関して同じ剰余指標をもつ、と述べることもできる。この後者の事実は体そのものでも成り立つが、そこでは相互法則とは一致しない。\srcfn{1)}{Furtwängler, 前掲論文, Annalen 67（序論を参照）。}

最後に、Hensel の \(p\)-進数の理論は、代数関数の冪級数展開の類似物を与える。これについては Hensel の報告を参照されたい。

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\PaperStart{15}{1919}{二元形式の整係数不変式系の有限性}\NFolio{15}{138}
\setcounter{footnote}{0}
\Example{5}
\begin{center}
{\Large\bfseries 15. 二元形式の整係数不変式系の有限性}\par
\vspace{1em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1919, 138--156 頁
\end{center}

\vspace{6em}
\begin{center}
著者\par
\vspace{0.5em}
エミー・ネーター（ゲッティンゲン）\par
\vspace{1em}
1919 年 3 月 27 日の会合において F. Klein により提出。
\end{center}

\makeatletter\tagsleft@true\makeatother

以下では、既知の有限性定理の拡張として、次の定理を証明する。\emph{二元基本形式系のすべての整係数の整不変式は、そのうちの有限個の、整係数の整有理関数である。} ここで通常どおり、「不変式」とは常に、基本形式または基本形式系の整有理不変式、すなわち、すべての線型変換の群によって誘導される係数変換に関する不変式を意味する。

証明は、Mertens--Hilbert の有限性証明を整係数性の面で強めたものに基づく。\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889; D. Hilbert, \emph{Math. Ann.} 第 33 巻 (1889) [1888 年 3 月の日付]. Mertens, Crelle 第 100 巻に続いて互いに独立に生じた二つの証明は、内容上は一致している。} この有限性証明は次のように特徴づけられる。基本形式をその線型因子に分解する、より正確には各基本形式に線型形式の積を対応させる。すると各不変式 \(I\) はこれらの線型形式の不変式、したがって斉次化された根の関数に移る。この関数は三つの条件を満たさなければならない。1) 不変性の条件、2) 重み条件、3) 対称性条件である。条件 2) と 3) は、\(I\) が基本形式の係数の整有理関数となるために必要である。条件 \NFolio{15}{139}1) は、\(I\) を線型形式の行列式の整有理関数として表すことによって満たされる。条件 2) は、個々の行列式の代わりに、それらのある種の冪積を新しい変数として用いることによって満たされる。すると条件 3) は、\(I\) が量の行たちの整有理対称関数になること、また逆に、そのような量の行たちの任意の対称関数が基本形式の不変式になることを述べるだけである。\emph{したがって、これらの量の行の基本対称関数が完全系を与える。}

整係数不変式だけを考える場合も、線型形式の不変式について、より強い定理、すなわち\emph{二元線型形式のすべての整係数不変式は、それらの線型形式の行列式の整係数多項式関数である}ことが証明されれば、条件 1) は上とまったく同様に満たされる。私は §\,3 で、これは実際に成り立つことを、これらの行列式の間の任意の素数を法とするすべての関係の全体が、すべての恒等関係の全体と一致する、という形で示す。すなわち、これらの関係に対応する加群は、任意の素数を法としても素加群であり続ける。この検証は、行列式の間の二次関係に対応する二次形式の加群に関して剰余類を正規化することによって行われる。その際、これらの二次形式は、任意の素数を法として加群の整係数基底をなすことが分かる。従来それらは、整係数性を無視したときにだけ加群基底として知られていたものである。

条件 2) を満たすためには変更は不要である。冪積の導入は数係数に影響しないからである。条件 3) はいま、\(n_1!\ldots n_\mu! I\)（ここで \(n_1,\ldots n_\mu\) は個々の基本形式の次数である）が、量の行たちの整係数対称関数になり、逆に、これらの行の任意の整係数対称関数が整係数不変式になることをいう。しかし容易に示されるように、これらの行の整係数対称関数は整係数基底をもち、その基底には基本関数だけではもはや十分でない。Hilbert の整係数加群基底に関する定理を適用すれば、したがって \(I\) 自身に対しても整係数基底が得られる。

§\,1 では、条件 1), 2), 3) に対応する特殊な有限性定理をまとめる。それらから §\,2 で有限性の証明が従う。条件 3) に対応する特殊な有限性定理は、同時に、\emph{整数または代数的整数を係数とする置換からなる有限群の整係数不変式の有限性}も与える。これを §\,4 でなお簡潔に述べる。

\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,1. 特殊な有限性定理.}\end{center}\nopagebreak[4]\par\smallskip

\NFolio{15}{140}まず、導入で述べた不変性、重み、対称性の条件を満たすために用いる、次の特殊な有限性定理を述べる。

\textbf{I.} \emph{二元線型形式の系の任意の整係数不変式は、これらの線型形式の行列式の、整係数の整有理関数である}（証明は §\,3 で与える）。

\textbf{II.} \emph{非負指数をもつ \(n\) 個の変数の冪積からなる任意の系 \(\frS\) が、任意の二つの冪積 \(f\) と \(g\) とともに、その商も、この商が変数に関して整である限り含むとする。このとき \(\frS\) の関数からなる有限の乗法的基底 \(f_1,\ldots,f_k\) が存在し、\(\frS\) の任意の \(f\) に対して \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\) という表示が、非負指数 \(\lambda_1,\ldots,\lambda_k\) によって成り立つ。}

実際、Hilbert の加群基底定理により、\(\frS\) の関数の有限個 \(f_1,\ldots,f_k\) を、各々が実際に \(x\) を含むように選べて、\(\frS\) の任意の非定数 \(f\) はそれらから導かれる加群に属する。\(f\equiv0\modu{(f_1,\ldots,f_k)}\) したがって、任意の \(f=x_1^{i_1}\cdots x_n^{i_n}\) に対して、少なくとも一つの \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) が存在し、\(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\) を満たす。表示 \[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\] \srcfntext{1)}{この表示は直接にも証明でき、逆に Hilbert の定理はこの表示から従う。P. Gordan, Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899 を参照。別の直接証明、およびそこからの定理 II の導出は、A. Ostrowski, Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen, \emph{Math. Ann.} 78 (1916), §\,2,1 および §\,3,2 にある。§\,2 で用いる定理 II の特殊な場合、すなわち指数がディオファントス方程式系のすべての非負解を動く場合は、すでに Gordan-Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, 第 I 巻, 199 頁に見られる。} において、\(A\) は仮定により \(\frS\) に属するが、変数に関する次数は \NFolio{15}{141}\(f\) より小さい。したがってこの議論を有限回繰り返すことで主張が従う（表示を \(f=1\) に対しても成り立たせるには、すべての指数 \(\lambda\) をゼロにすればよい）。

\textbf{III.} \emph{\(n\) 個の量の行に関するすべての整係数の整対称関数は、そのうちの有限個の、整係数の整関数である。}

実際、\(\tau_1(x),\ldots,\tau_n(x)\) を不定元 \(x_1,\ldots,x_n\) の基本対称関数とすると、任意の指数 \(k\) について恒等式 \[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\] があり、ここで \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) は \(\tau(x)\) の整係数の整関数である。\(x_i,y_i,\ldots,z_i\) が第 \(i\) 行の要素であるとき、これらの恒等式および \(y,\ldots,z\) についての対応する恒等式によって、すべての特殊な（単部の）対称関数 \[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\] は、有限個の \[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n;\;0\le b<n;\;\ldots\;0\le c<n)
\] および基本対称関数 \(\tau(x),\tau(y),\ldots,\tau(z)\) の整係数の整関数になる。\srcfn{1)}{Hilbert は前掲論文で、\(\tau(x),\ldots,\tau(z)\) の代わりに冪和を基底に入れる。それによってこの基底も単部の関数だけからなるが、表示の整係数性は失われる。} 以下では生じない、\(n\) 個の行の最も一般の対称関数の場合を考えるなら、同様にして、関数 \[
\begin{gathered}
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
        \\
        (0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots\;0\le c_\lambda<n),
\end{gathered}
\]（ここで \(i_1,i_2,\ldots,i_n\) はすべての置換を動く）が \(\tau(x),\tau(y),\ldots,\tau(z)\) とともに整係数基底をなすことが示される。

\textbf{IV.} \emph{\(F_1(x),\ldots,F_k(x)\) を \(x_1,\ldots,x_n\) の整係数の整関数とし、\(a\) を固定された整数とする。このとき、\(G\) を整係数の整関数として、\(x\) に関して整係数になるすべての関数 \(\frac{G(F)}{a}\) は、そのうちの有限個の、整係数の整関数である。}

実際、Hilbert の整係数加群基底に関する定理により、そのような各 \NFolio{15}{142}\(\frac{G(F)}{a}\) について表示 \[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\] があり、\(A_1,\ldots,A_\varrho\) は \(F\) の整係数多項式関数であり、\(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) はその系に属する。したがって関数 \[
        F_1=\frac{aF_1}{a};\ldots;F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\] が求める基底をなす。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,2. 二元整係数不変式の有限性.}\end{center}\nopagebreak[4]\par\smallskip

\(x,y\) を不定係数をもつ変換 \srcnumdisplay[3.6em]{(1)}{x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y'
} を受ける二元変数とし、\(f\) を係数が不定元である二元基本形式とする。このとき (1) により \srcnumdisplay[3.6em]{(2)}{f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
} \(f\) の整係数不変式とは、周知のように、整係数多項式関数 \(I(a)\) であって\srcfntext{1)}{不変式論でしばしば行われるように、\(f\) を二項係数付きで \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\) と書くならば、すべての整係数不変式 \(I(b)\) の領域は \(I(a)\) の領域に比べて拡大し、ここで用いる有限性の議論は成り立たなくなる。\(I(b)\) はもはや根の整係数関数ではない。} \srcnumdisplay[3.6em]{(3)}{I(a')=|s_{ik}|^\varrho I(a),\qquad \text{（\(a,s_{ik}\) について恒等的に）}\srcfnmark{1)};
} を満たすものをいう。基本形式系の整係数不変式も対応して定義される。個々の基本形式の係数に関する斉次性を定義に含めてもよい。なぜなら、残りの不変式は、そうした個別に斉次な不変式から整線型に構成されるからである。

(2) に加えて、いま\emph{特別な}二元形式 \(g\)、すなわち係数がやはり\emph{不定元}である \(n\) 個の線型形式の積を考える。\srcnumdisplay[3.6em]{(4)}{\begin{aligned}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n(\alpha,\beta)y^n\notag\\
         &=(\alpha'_1x'+\beta'_1y')(\alpha'_2x'+\beta'_2y')\cdots(\alpha'_nx'+\beta'_ny')\notag\\
         &=\sigma'_0x'^n+\sigma'_1x'^{\,n-1}y'+\cdots+\sigma'_ny'^n,
\end{aligned}
} したがって \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) \NFolio{15}{143}は斉次化された基本対称関数を表し、変換後の係数 \(\sigma'_i\) は \(\sigma_i(\alpha',\beta')\) に等しくなる。

これらの基本関数が代数的に独立であることにより、任意の関係 \srcnumdisplay[3.6em]{(5)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{\(\alpha,\beta\) について恒等的に}]
} には、さらに関係 \srcnumdisplay[3.6em]{(6)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{\(\sigma_0,\ldots,\sigma_n\) について恒等的に}],
} が対応し、したがって不定元 \(a_0,\ldots,a_n\) について \srcnumdisplay[3.6em]{(7)}{G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{\(a_0,\ldots,a_n\) について恒等的に}].
} が成り立つ。

いま \(f\) の任意の整係数不変式 \(I(a)\) には、代入 \(a_i=\sigma_i(\alpha,\beta)\) によって、\(g\) の整係数不変式 \(I(\sigma)=H(\alpha,\beta)\) が対応する。このとき \(H\) は \(\alpha,\beta\) の整係数関数になる。この不変式に対して関係 (3) は \srcnumdisplay[3.6em]{(8)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{\(\sigma,s_{ik}\) について恒等的に}],
} となり、\(\sigma'=\sigma(\alpha',\beta')\) であるから、(8) から \srcnumdisplay[3.6em]{(9)}{H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{\(\alpha,\beta;s_{ik}\) について恒等的に}];
} が従う。したがって \(I(\sigma)=H(\alpha,\beta)\) は、\(n\) 個の線型形式 \((\alpha_i x+\beta_i y)\) の整係数不変式になる。逆に、\(H(\alpha,\beta)\) をこれら \(n\) 個の線型形式の整係数不変式、すなわち (9) を満たすものとし、同時に \(H(\alpha,\beta)\) が \(\sigma\) の整係数関数 \(I(\sigma)\) に等しいとする。このとき \[
        H(\alpha',\beta')=I(\sigma(\alpha',\beta'))=I(\sigma')
\] でもあるから、式 (9) は \srcnumdisplay[3.6em]{(9a)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{\(\alpha,\beta;s_{ik}\) について恒等的に}];
} とも書ける。これから (5) と (6) により (8) が、また (7) により (3) が従う。\emph{したがって各整係数不変式 \(I(a)\) には \(n\) 個の線型形式の整係数不変式 \(H(\alpha,\beta)=I(\sigma)\) が対応し、逆も成り立つ。} さらに、\(I_1(a),\ldots,I_k(a)\) がすべての \(I(\alpha)\) の整係数基底ならば、\(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) は、同時に整係数関数 \(I(\sigma)\) \NFolio{15}{144}であるすべての \(H(\alpha,\beta)\) の整係数基底である。ここでも逆が (5), (6), (7) により成り立つ。\emph{したがって、すべての \(I(a)\) に対する整係数基底の存在を証明するには、同時に整係数関数 \(I(\sigma)\) であるすべての整係数不変式 \(H(\alpha,\beta)\) についてそれを証明すれば十分であり、基底 \(
        H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma)
\) が \(I(a)\) に対する基底 \(I_1(a),\ldots I_k(a)\) を与える。}

\(H(\alpha,\beta)=I(\sigma)\) に (4) のすべての整係数不変式を動かせる。(3) により各不変式は \(\sigma\) に関して斉次であり、(4) により各 \(\sigma\) は各線型形式の係数に関して斉次かつ一次であるから、\(H(\alpha,\beta)\) は各行 \(\alpha_i\beta_i\) に関して斉次で、各行において同じ次元をもつ。さらにもちろん、\(n\) 行の対称関数である。逆に、対称関数に関する基本定理により、\(n\) 行の任意の整係数対称関数 \(H(\alpha,\beta)\) が、各行に関して別々に斉次で、各行において同じ次元をもつならば、それは \(\sigma\) の整係数の整関数である。したがって上に述べたことにより、\(H(\alpha,\beta)\) が不変であれば、ただちに不変式 \(I(\sigma)\) である。よって (4) の整係数不変式の全体は、次の性質をもつ整係数関数 \(H(\alpha,\beta)\) の全体として特徴づけられる。\[
\begin{array}{ll}
1) & \text{\(n\) 個の線型形式 \(\alpha_i x+\beta_i y\) の整係数不変式である；}\\
2) & \text{\(n\) 個の行 \(\alpha_i,\beta_i\) のおのおのについて別々に同次で，同じ次元をもつ；}\\
3) & \text{\(n\) 個の行 \(\alpha_i,\beta_i\) について対称である。}
\end{array}
\] 特殊有限性定理 I により、\(H(\alpha,\beta)\) は 1) のために、行列式 \[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\] の整係数多項式関数になる。したがって \[
        H(\alpha,\beta)=G((ik)).
\] この表示において、対称性は \(n\) 行のすべての置換を \(G((ik))\) に適用することで形式的にも表せる。\srcnumdisplay[3.6em]{(10)}{n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
} したがって \(G^*\) は、\((ik)\) の各冪積 \(P\) とともに、\(P\) のすべての置換にわたる和 \(Q=P^{(1)}+\cdots+P^{(n!)}\) も含む。しかも \(G^*\) は有限個の \(Q\) の整係数の線型結合 \(G^*=\sum cQ\) になる。\(Q\) は条件 1), 2), 3) を満たし、したがってそれ自身不変式になるから、\(G^*((ik))\) の代わりに \(Q\) を考えれば十分である。

いま \(P\) を、\(Q\) に現れるすべての \((ik)\) の冪積、すなわち条件 2) を満たす冪積の系 \(\frS\) の中で動かす。二つの \(P\) の商が \((ik)\) に関して\emph{整}ならば、それも条件 2) を満たし、したがって \(\frS\) \NFolio{15}{145}に属する。したがって定理 II により、このような \(P\) が有限個、例えば \(P_1,\ldots,P_\varrho\) があって、任意の \(P\) が \[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\] という形に、非負指数 \(\lambda\) で表される。すべての置換を適用すると、これから \[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho};
\] が得られる。こうして \(Q\) は、それぞれ \(\varrho\) 個の要素をもつ \(n!\) 個の量の行 \[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\] に関する整係数対称関数になる。よって定理 III により、それはこれらの行に関する有限個の対称関数の整係数の整関数である。これらの基底関数は、それ自身 \(Q\) であるか、または \(n!\) 個の要素 \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\) の基本対称関数であり、したがって条件 1), 2), 3) を満たし、整係数不変式 \srcnumdisplay[3.6em]{(11)}{H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
} になる。(10) と \(G^*=\sum cQ\) により、任意の \(H(\alpha,\beta)=I(\sigma)\) はしたがって \[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\] の形である。ここで \(\Phi\) は整係数の整関数を表す。逆に、\(\frac1{n!}\Phi\) が \(\alpha,\beta\) に関して整であれば、それは整係数不変式である。したがって定理 IV により、不変式 (11) にさらに有限個の \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\) を付け加えて、\[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\] が\emph{すべての不変式 \(H(\alpha,\beta)=I(\sigma)\) の整係数基底をなすようにできる。これで一つの基本形式の場合の定理が証明された。}

基本形式の系を扱う場合には、先に述べたように、各基本形式の係数に関する不変式の斉次性を仮定してよい。再び一般の基本形式を、それぞれ線型形式の積であるものに置き換える。その不変式は、1) これらの線型形式の不変式、2) \NFolio{15}{146}線型形式の係数からなる行に関して別々に斉次で、各個別の基本形式に属する行において等しい次元をもつもの、3) 各個別の基本形式に属する行に関して対称なもの、になる。逆に、すべての線型形式の整係数不変式でこれらの条件を満たすものは、再び基本形式系の整係数不変式に対応する。証明は今与えたものと完全に平行である。重み条件（定理 I と II）を満たす個々の行列式の冪積 \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\) ごとに、すべての \(N=n_1!n_2!\cdots n_\mu!\) 個の置換を適用する。ここで \(n_1,\ldots n_\mu\) は基本形式の次数である。このようにして \(N\cdot I\) は、それぞれ \(\varrho\) 個の要素をもつ \(N\) 個の行の整係数対称関数に変換される。これからすべての \(N\cdot I\) に対する整係数基底が得られ、したがって定理 IV により、すべての \(I\) に対する整係数基底が得られる。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,3. 二元線型形式の整係数不変式の基底.}\end{center}\nopagebreak[4]\par\smallskip

特殊有限性定理 I の証明をなお補わなければならない。Clebsch によって初めて証明された既知の定理により、\(n\) 個の線型形式 \(\alpha_i x+\beta_i y\) のすべての整有理不変式は、行列式 \((ik)\) の整有理関数である。したがって、とくに、これらの線型形式のすべての\emph{整係数}不変式は、これらの行列式の整有理関数になるが、必ずしも整係数関数になるとは限らない。

\emph{以下で示すのは、\((ik)\) の間に存在する恒等関係により、この表示は常に整係数でも可能であるということである。}

式で、かつ加群論の言葉で、これは次のように表される。\(\xi_{ik}\), \(i<k\), を不定元とする。このとき、\(F((ik))\) が \(\alpha,\beta\) に関して恒等的に消えるという性質をもつすべての整係数多項式 \(F(\xi_{ik})\) の全体は加群 \(\frM\) をなす。そのような二つの \(F\) の和、およびそのような \(F\) と \(\xi_{ik}\) の任意の整係数多項式との積は、再びこの全体に属する。式では \[
        F((ik))=0\quad [\text{\(\alpha,\beta\) について恒等的に}]
\] ならば \[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{\(\xi_{ik}\) について恒等的に}],
\] かつその逆も成り立つ。

\NFolio{15}{147}いま、これとまったく同様に次が成り立つことを示す。\[
        F((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}]
\] ならば \srcnumdisplay[3.6em]{(1)}{F(\xi_{ik})\equiv0\pmod{(\frM,p)}\quad [\text{\(\xi_{ik}\) について恒等的に}],
} かつその逆も、\emph{任意の}素数 \(p\) について成り立つ。\emph{ゆえに \(\frM\) は、\((ik)\) の間の \(p\) を法とするすべての関係の全体に対応する加群 \(\frM_p\) とも同一である。} この加群は、\(F((ik))\) が \(\alpha,\beta\) に関して恒等的に \(p\) を法として消えるような、すべての整係数多項式 \(F(\xi_{ik})\) からなる。

(1) が\emph{整係数での表示可能性を述べている}ことは次のように分かる。(1) は、\(F((ik))=p\cdot H(\alpha,\beta)\)［\(\alpha,\beta\) に関して恒等的に］ならば \[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{\(\xi_{ik}\) について恒等的に}],
\] が従う、という形にも書ける。したがって \(\frM\) の定義により、\[
        F((ik))=p\cdot G((ik))\quad [\text{\(\alpha,\beta\) について恒等的に}]\srcfnmark{1)}.
\] \srcfntext{1)}{この最後の推論は同時に (1) の逆も証明している。} ゆえに \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\)、すなわち \[
        H(\alpha,\beta)=G((ik)).
\] したがって、表示 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\] ただし \(p_1,\ldots p_\varrho\) は素数、があるならば、これから \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\] も従い、これを有限回繰り返せば表示の整係数性が得られる。

(1) の証明のため、\[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\] で、\((ik)\) の間の二次関係 \[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0
\] に対応する不定元 \(\xi_{ik}\) の形式を表すものとし、これらから導かれる整係数多項式の加群を \(\frN=(f_{ik,rs})\) とする。\[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{ならば}\quad
        F((ik))=0\quad [\text{\(\alpha,\beta\) について恒等的に}],
\] \srcnumdisplay[3.6em]{(2)}{\begin{array}{rcl}
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{ならば }F((ik))&\equiv&0\pmod p\quad[\text{\(\alpha,\beta\) について恒等的に}].
\end{array}
} さて、\(\frN\) に関して剰余類を正規化することで、(2) の逆も成り立つことを示す。すると \(\frN=\frM=\frM_p\) \NFolio{15}{148}となり、(1) が証明される。その際 \(\frN=\frM\) は、\(\frN=\frM_p\) の \(p=0\) の場合の特殊な場合として得られる。\emph{以下の考察には、\(p=0\) の場合も常に含まれている。} 言い換えれば、\emph{\(f_{ik,rs}\) は \(\frM_p\) の、とくに \(\frM_0=\frM\) の整係数加群基底をなす。}

\noindent \emph{a) 二つまたは三つの行 \(\alpha_i\beta_i\) の場合.} まだ四つの異なる添字が現れないので、\(\frN\) は零加群である。したがって、次を示せばよい。\srcnumdisplay[3.6em]{(3)}{\begin{array}{c}
        F((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}]\quad\text{ならば}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}],
\end{array}
} これで \(\frM=\frM_p=0\) により (1) が証明される。

条件 \(F(ik)=p\cdot H(\alpha,\beta)\) は、個々の行に関して\emph{斉次な}成分ごとに別々に満たされなければならないので、以下では常に、\emph{\(F((ik))\) が各個別の行に関して斉次、したがって \(F(\xi_{ik})\) が各添字に関して斉次}であると仮定して十分である。さて二つの行の場合には、ただ\emph{一つ}の行列式 \((12)\) と対応する不定元 \(\xi_{12}\) だけが存在する。仮定した斉次性により \(F=c\cdot\xi_{12}^{\varkappa}\) となる。\[
        c\cdot(12)^{\varkappa}\equiv0\pmod p\quad[\text{\(\alpha,\beta\) について恒等的に}]
\] からは、\((12)\not\equiv0\pmod p\)［\(\alpha,\beta\) に関して恒等的に］であるから、常に \(c\equiv0\pmod p\) が従う。ゆえに \[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}],
\] これで (3)、したがって (1) が証明された。

三つの行の場合には、行列式 \((12),(13),(23)\) と対応する不定元 \(\xi_{12},\xi_{13},\xi_{23}\) がある。したがって \[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\] \(F\) の添字 \(1,2,3\) に関する次数をそれぞれ \(\sigma_1,\sigma_2,\sigma_3\) とする。このとき連立方程式 \[
        \sigma_1=\tau_{12}+\tau_{13};\qquad
        \sigma_2=\tau_{12}+\tau_{23};\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\] が成り立ち、一意な逆 \[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3);\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3);\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3);
\] をもつ。したがって\emph{別々に斉次な}各 \(F\) は高々\emph{一つの}項 \(
        F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}},
\) を含むだけであり、そこから上と同様に (3)、したがって (1) が従う。

\noindent \emph{b) 四つの行 \(\alpha_i,\beta_i\) の場合.} 六つの不定元 \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\) と対応する行列式が現れ、\(\frN=(f_{12,34})\) である。\srcnumdisplay[3.6em]{(4)}{\xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN}
} であるから、\(\xi_{ik}\) の任意の冪積は、積 \(\xi_{14}\xi_{23}\) が現れない冪積の整係数の線型結合に \(\frN\) を法として合同である。したがって任意の多項式 \(F(\xi_{ik})\) に対して \srcnumdisplay[3.6em]{(5)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
} ただし \(F_0\) は積 \(\xi_{14}\xi_{23}\) を含まない。\emph{\(F_0\) を \(F\) の剰余類の正規化多項式と呼ぶ。} \NFolio{15}{149}このとき、(4) は別々に斉次であるから、別々に斉次な \(F\) には再び別々に斉次な \(F_0\) が対応する。

いま \srcnumdisplay[3.6em]{(6)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
} とおく。ただし \(G\) は \(\xi_{34}\) で割れる冪積を含まない。さらに \srcnumdisplay[3.6em]{(7)}{[G]_{(\xi_{i4}=\xi_{i3})}
        =K(\xi_{12},\xi_{13},\xi_{23}).
} とおく。\[
        F((ik))\equiv0\pmod p\quad[\text{\(\alpha,\beta\) について恒等的に}]
\] から、(2) を考慮した (5) により、\srcnumdisplay[3.6em]{(8)}{F_0((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}];
} が従う。\(\alpha_4=\alpha_3,\;\beta_4=\beta_3\) と特殊化すると、(6) と (7) は \[
        K((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}].
\] を与える。したがって a) で証明した結果により、\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}],
\] である。これから下で示すべき残りの主張 \[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}].
\] が従う。したがって (6) は \[
        F_0(\xi_{ik})\equiv\xi_{34}\cdot F_1(\xi_{ik})\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}];
\] を与える。\((34)\not\equiv0\pmod p\)［\(\alpha,\beta\) に関して恒等的に］であるから、(8) から \[
        F_1((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}];
\] も従う。ここで \(F_1(\xi_{ik})\) は再び正規化されており、\(\xi_{34}\) に関する次数は低くなっている。この手続きを有限回繰り返すと \[
        F_0(\xi_{ik})\equiv\xi_{34}^\lambda F_\lambda(\xi_{ik})\pmod p,
\] ただし \(F_\lambda\) は \(\xi_{34}\) に関して次数ゼロであり、したがって直前に示したことにより \(p\) を法として消える。よって \srcnumdisplay[3.6em]{(9)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}],\quad\text{または}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{\(\xi_{ik}\) について恒等的に}],
\end{array}
} を得る。\emph{これで (2) の逆が、したがって (\NFolio{15}{150}1) が証明された。} しかも同時に \(F_0(\xi_{ik})\) に関するより鋭い主張として証明された。\srcfn{1)}{このより鋭い主張は、各剰余類がただ一つの正規化多項式を含むという意味である。}

あとは、\(K(\xi_{ik})\equiv0\pmod p\) から \(G(\xi_{ik})\equiv0\pmod p\) も従うこと、すなわち \(G(\xi_{ik})\not\equiv0\pmod p\) から \(K(\xi_{ik})\not\equiv0\pmod p\) も従うことを付け加えなければならない。\emph{正規化が必要なのは、帰納的推論のこの部分だけである。} 代入 \(\xi_{i4}=\xi_{i3}\) のもとで \(G\) の個々の冪積は消えないから、\(K\) が消えるとすれば、それは \(G\) における異なる冪積に \(K\) では等しい冪積が対応するからでしかない。そしてこれは、それらの冪積が単に添字 3 と 4 の入れ替えによって異なる場合に限って起こり得る。いま、仮定により正規化されたそのような冪積が、例えば \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\] で与えられているとしよう。各添字に関する別々の斉次性の仮定により、一つの \(\xi_{ik}\) における 3 から 4 への置き換えには、別のものにおける 4 から 3 への置き換えが対応しなければならない。したがって問題となる項は \(\xi_{13}\xi_{24}\) の代わりに \(\xi_{14}\xi_{23}\) という積を含むことになり、これは正規化によって排除されている。まったく同様に、\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\] に対して相殺し得るのは、因子 \(\xi_{14}\xi_{23}\) を含む項だけであり、これも正規化により排除されている。\emph{ゆえに \(K(\xi_{ik})\equiv0\pmod p\) から \(G(\xi_{ik})\equiv0\pmod p\) も従う。}

\noindent \emph{c) \(n\) 個の行 \(\alpha_i,\beta_i\) の場合}は、いま扱った四つの行の場合の厳密な一般化として、完全帰納法で解決される。\srcfn{2)}{証明は \(n=3\) の場合にもなお適用される。} まず再び、任意の多項式 \(F\) に対して合同 \srcnumdisplay[3.6em]{(10)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}\quad [\text{\(\xi_{ik}\) について恒等的に}],
} が存在することを示す。ここで \(\frN=(f_{ik,rs})\) で、\(F_0(\xi_{ik})\) は正規化されている。正規化とは次のことを意味するものとする。\emph{\(i,k,r,s\) が四つの異なる添字で \(i<k<r<s\) のとき、\(F_0\) は積 \(\xi_{is}\xi_{kr}\) を含んではならない。すなわち、一つの \(\xi\) の二つの添字が、もう一つのものの二つの添字の間にともに入ってはならない。} \NFolio{15}{151}この正規化は、二つおよび三つの行の場合にはまだ何の制限も課さない。そこではすべての多項式がすでに正規化されているからである。四つの行の場合には、すでに示したように、各剰余類に正規化多項式が存在する。\emph{したがって \((n-1)\) 個の行については、各剰余類に正規化多項式が存在することを証明済みと仮定してよい。}

\(F\) における任意の冪積を \[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\] の形に書く。ただし \(P\) はもはや添字 \(n\) を含まない。仮定により、\(P\) は \(\frN\) を法として整係数の正規化多項式 \(P_0\) に合同である。\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\] もし \(P_0\) が、少なくとも一つの添字 \(i\) に対してこの \(r,s\) が \(i_\lambda\) と \(n\) の間にある（\(i_\lambda<r<s<n\)）ような \(\xi_{rs}\) を含まないならば、すでに正規化に到達している。なぜなら、\(P_0\) から取った任意の二つの \(\xi\) の積について条件が満たされるからである。そうでない場合、\(i_\lambda\) を、\(i_\lambda<r<s<n\) となるそのような添字とし、\(P_0^*\) を \(\xi_{rs}\) を含む \(P_0\) の冪積とする。\[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN}
\] であるから、\begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN},\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*} を得る。ここで \(Q_0\) と \(R_0\) は、\(Q\) と \(R\) の剰余類の正規化多項式を再び表す。\(Q_0\) と \(R_0\) は仮定により存在する。\(Q\) と \(R\) は添字 \(n\) を含まないからである。しかも \(Q\) と \(R\) は単なる冪積なので、それらは確かに整係数多項式である。\(i_\lambda<r<s<n\) であるから、さらに \[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\] \[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\] が成り立つ。したがって \(P_0^*\) から \(Q_0,R_0\) に移ると、この差の和は減少している。この和は必ず \(\ge \sigma\) であるから、この手続きは各冪積 \(P_0^*\) について有限回で停止しなければならない。ゆえに \[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\] ここで\emph{整係数}多項式 \(F_0(\xi_{ik})\) は必ず正規化されている。そうでなければ差の和をさらに下げられるからである。これで (10) が証明された。さらに仮定により、\((n-1)\) 個の添字については各々の\emph{別々に斉次な} \(F\) に\emph{別々に斉次な}正規化 \(F_0\) \NFolio{15}{152}が対応するので、いまの手続きはそれが \(n\) 個の添字についても成り立つことを示す。したがって以下では、別々に斉次な多項式だけを考えればよい。

b) と同様に、\srcnumdisplay[3.6em]{(11)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
} \srcfntext{1)}{(10) と (11) に対応する恒等式：\[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)\cdot F_1((ik))
        \] は、二つの行 \((n-1)\) と \((n)\) を変数の行 \(x,y\) で置き換え、したがって \((n-1,n)\) を \((xy)\) で置き換えるならば、Clebsch--Gordan 級数展開の類似物である。しかし Clebsch--Gordan では極形式による展開が問題であるのに対し、\(F_0\) の正規化は極形式の「初項」に対応し、それによって Clebsch--Gordan では成り立たない整係数性を強制することができる。整係数性を無視したとき \(f_{ik,rs}\) が \(\frM\) の基底をなすことの既知の証明は、まさに Clebsch--Gordan 級数展開によって行われる (Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie, 132 頁)。} とおく。ここで \(G\) は \(\xi_{n-1,n}\) で割れる冪積を含まない。さらに \srcnumdisplay[3.6em]{(12)}{[G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik});
} とおく。正規化の定義が示すように、\(K\) も \(G\) と同じく正規化されている。

再び \(G\) と \(K\) の間には\emph{一対一対応}がある。\(G\) の異なる冪積に \(K\) で同じ冪積が対応することがあり得るのは、それらが単に添字 \(n\) と \((n-1)\) の入れ替えによって異なる場合だけだからである。たとえば、\(G\) が添字 \((n-1)\) に関して次数 \(\varrho\)、添字 \(n\) に関して次数 \(\sigma\) であり、\[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\] が \(G\) の一つの冪積の中で \((n-1)\) と \(n\) に結びつく添字であるとする。(11) により不定元 \(\xi_{n-1,n}\) は \(G\) に現れないので、その個数は \(\varrho+\sigma\) でなければならない。正規化により、その冪積はしたがって \[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\] の形である。ここで \(P(\xi_{ik})\) はもはや添字 \(n\) と \((n-1)\) を含まない。\(n\) と \((n-1)\) を入れ替えると、\(i\ne j\) に対して因子 \(\xi_{in}\xi_{j,n-1}\)（\(i<j\)）が生じる。すると \(j,n-1\) は \(i\) と \(n\) の間にあり、その項は正規化されていないことになる。したがって \(G\) は、\emph{固定された \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\) と固定された \(P\) に対して一つだけの}冪積を含む。これにより、\(G\) の異なる冪積には \(K\) の異なる冪積が対応することが証明された。\srcnumdisplay[3.6em]{(13)}{K(\xi_{ik})\equiv0\pmod p\text{ ならば }G(\xi_{ik})\equiv0\pmod p.
}

\[
        F((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}]
\] から、(2) を考慮した (10) により、\srcnumdisplay[3.6em]{(14)}{F_0((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}]
} が従う。\(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\) と特殊化すると、(11) と (12) は \srcnumdisplay[3.6em]{(15)}{K((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}].
} を与える。\(K(\xi_{ik})\) \NFolio{15}{153}は正規化されており、\((n-1)\) 個の添字だけを含むので、a) および b) (9) で証明したことにより、(15) から \[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}]
\] と仮定することができる。すると (13) により \[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}].
\] である。したがって (11) は \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}F_1(\xi_{ik})\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}],
\] を与える。\((n,n-1)\not\equiv0\pmod p\)［\(\alpha,\beta\) に関して恒等的に］であるから、(14) から \[
        F_1((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\) について恒等的に}];
\] も従う。ここで \(F_1(\xi_{ik})\) は再び正規化され、\(\xi_{n-1,n}\) に関する次数は \(F_0\) より低い。この過程を有限回繰り返すと \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\] ただし \(F_\lambda\) は \(\xi_{n-1,n}\) に関して次数ゼロであり、したがっていま証明したことによって \(p\) を法として消える。こうして \srcnumdisplay[3.6em]{(16)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{\(\xi_{ik}\) について恒等的に}]\quad \text{または}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{\(\xi_{ik}\) について恒等的に}].
\end{array}
} を得る。これは (2) の逆を、したがって (1) を証明する。同時に、帰納的推論で用いた、\(F_0(\xi_{ik})\) に対するより鋭い主張も、\(n\) 個の添字の場合に、したがって一般に証明された。

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,4. 有限群の整係数不変式の有限性.}\end{center}\nopagebreak[4]\par\smallskip

私のノート「Der \NFolio{15}{154}Endlichkeitssatz der Invarianten endlicher Gruppen」\srcfn{1)}{\emph{Math. Ann.} 77, 89 頁 (1915).} で与えた有限性の初等的証明は、§\,1 の特殊有限性定理 III と IV によって、整係数の場合へと強めることができる。一方、Hilbert の加群基底定理に基づく通常の証明はこの整係数性を与えない。整係数加群基底を用いても、群の位数である整数 \(h\) の任意に高い冪が分母に現れる表示しか得られないからである。

以下では、いま引用したノートの記法を用いる。有限群 \(\frH\) は、非零行列式をもつ \(h\) 個の線型変換 \(A_1,\ldots,A_h\) からなるとする。\srcfn{2)}{\(\frH\) が抽象的な有限群に単純に同型であると仮定するだけで十分であろう。すなわち、\(A\) のある変換行列式が消えるなら、\(\frH\) は群 \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\) に相似であるべきであり、ここで \(\mathfrak{G}\) の置換の行列式は消えない。この場合、\(\frH\) の不変式は \(\mathfrak{G}\) の不変式と一致するので、行列式が消えないという条件は実際には一般性を制限しない。} ここで \(A_k\) は線型変換 \[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] あるいは簡潔に \((x^{(k)})=A_k(x)\) を表す。したがって群 \(\frH\) は、要素 \(x_1,\ldots,x_n\) をもつ行 \((x)\) を、要素 \(x_1^{(k)},\ldots,x_n^{(k)}\) をもつ行 \((x^{(k)})\) へ送る。係数 \(a_{i\nu}^{(k)}\) は\emph{代数的整数}であると仮定する。これは一般性を制限しない。J. Schur の定理\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. 定理 VII. \emph{Math. Ann.} 71, 355 頁 (1912).} により、任意の線型変換の有限群は、\(a_{i\nu}^{(k)}\) が代数的整数となるものに相似であるからである。

群の\emph{整係数（絶対）不変式}とは、\emph{\(a_{i\nu}^{(k)}\) から導かれる代数的数体} \(\frK\) \emph{の整数}を係数とする、\(x_1,\ldots,x_n\) の整有理関数であって、\(A_1,\ldots,A_h\) の適用のもとで恒等的に変わらないものをいう。したがってそのような不変式 \(f(x)\) に対しては \srcnumdisplay[3.6em]{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
} 逆に、量の \(h\) 個の行 \((x^{(k)})\) の任意の整係数対称関数も、群の整係数不変式になる。

\(\omega_1,\omega_2,\ldots,\omega_\varrho\) \NFolio{15}{155}を \(\frK\) のすべての整数の基底とする。すると任意の不変式は \[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\] と表せる。ここで \(f_1(x),\ldots,f_\varrho(x)\) は有理整数係数をもつ。したがって (1) により \[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\] ここで個々の和は、量の \(h\) 個の行 \((x^{(k)})\) の対称関数であり、しかも有理整数係数をもつ。したがって定理 III により、それらは、これらの行の有限個の有理整数係数の対称関数によって、有理整数係数で整有理的に表される。上に述べたことにより、これらの基底関数 \(I_1(x),\ldots,I_\sigma(x)\) は、一般には\emph{代数的整数}係数をもつ群の整係数不変式になる。というのも、\(\frH\) は \(A\) とともにその代数的共役変換のすべてを含むとは限らないからである。

したがって表示 \srcnumdisplay[3.6em]{(2)}{h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
} がある。ここで \(G_1,\ldots,G_\varrho\) は有理整数係数をもつ。

いま \(w_1,\ldots,w_\varrho\) を不定元とし、\[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\] に、代入 \(w_i=\omega_i/h\) によって表示 (2) の不変式 \(f(x)\) に対応するすべての \(w\) の線型形式を動かせる。すると Hilbert の整係数加群基底に関する定理により \srcnumdisplay[3.6em]{(3)}{L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
} となる。ここで \(A_i\) は有理整数係数をもち、またすべての \(L\) は \(w\) に関して線型なので、\(A_i\) はもはや \(w\) を含まない。代入 \(w_i=\frac{\omega_i}{h}\) によって \(L_1,\ldots,L_\tau\) に不変式 \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) が対応するなら、(3) はこの代入によって \srcnumdisplay[3.6em]{(4)}{f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
} となる。この表示 (4) は、\(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) が\emph{群 \(\frH\) のすべての整係数不変式の基底をなし、各不変式がこれら有限個の不変式によって、有理整数係数で整有理的に表される}ことを示している。

とくに、群 \(\frH\) \NFolio{15}{156}が、各変換 \(A\) とともに代数的共役な数係数をもつすべての \(A',A'',\ldots\) も含むという性質をもつなら、\(h\) 個の行 \((x^{(k)})\) の有理整数係数の対称関数は、\emph{有理整数}係数をもつ \(x\) の関数になる。これは、とくに対称関数の基底関数についても成り立つ。したがって、\emph{有理整数}係数をもつ不変式 \(f(x)\) に制限するなら、基底関数 \[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\] も有理整数係数をもつ。したがって、この特殊な、一般には群 \(\frH\) に対して満たされない仮定の下では、整係数有限性は有理整数係数の不変式からなる部分領域についても成り立つ。

\makeatletter\tagsleft@false\makeatother

\PaperStart{16}{1920}{形式論における級数展開について}\NFolio{16}{25}
\setcounter{footnote}{0}
\relax
\begin{center}
{\large 形式論における級数展開について}\\[0.5em]
\textbf{（論文「Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen」（Math. Ann. 77, 93 頁）の第 III 節への補遺と訂正。）}\\[0.65em]
著者\\[0.25em]
エミー・ネーター（ゲッティンゲン）\\[0.65em]
Math. Ann. 81 (1920), 25--30 頁
\end{center}

「形式論の級数展開」とは、周知のように、一方では Clebsch--Gordan の級数展開、すなわち二つの二元的な行を含む形式をそれらの行の行列式の冪によって展開し、その係数が\emph{一つ}の変数行だけに関する形式の極形式である、また同じことだが $\Omega$ 過程を適用すると消える、という展開を、各々 $n$ 個の変数からなる任意個の行の形式へ一般化することを意味する。他方では、「複体座標」$t_{ik}$ で現れる正規形の一般化として、異なる段階の量 $t_i, t_{ik}, t_{ikl}\ldots$ を同時に含む形式に対し、正規形による展開を与えることを意味する。しかしこの第二の種類の展開は、Mertens と Deruyts がとくに遂行したように、不変な微分過程によって第一の種類から得ることができる。\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, 第 IIa 部 (1889))、四元の場合。一般の正規形は J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892) にある。この論文を知らずに、Mertens に厳密に従って、私は論文 Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910) の §\,7 で正規形による一般展開を与えた。}

第一種のさまざまな展開はすべて、たとえば Math. Ann. 77, 前掲論文 III で簡潔に素描されているように、各々 $n$ 個の変数からなる $n$ 個の行の形式を、それらの行の行列式の冪によって展開することから従う。このとき係数は、\emph{$(n-1)$ 個の行だけに関する形式の極形式であり、その形式自身は出発形式から極形式の形成と $\Omega$ 過程によって導かれる}。\srcfn{2)}{前掲論文の文献指示を参照。その後、やはり形式的方法に基づくものとして、Schouten, Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), 1481 頁が現れた。} 元来の Clebsch--Gordan \NFolio{16}{26}展開 $(n=2)$ はさらに一歩進んでいた。すなわち、そこに現れる特殊な極化過程は、数係数をも含めて\emph{明示的に}与えられている。

いま、級数展開が線型形式族の問題として、より概念的に捉えられていた上記のノートに私が加えたいのは、数係数を除いて\emph{明示的な表示}である。これは E. Fischer\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).} による、一般加群系に関する研究を特殊化して得られる。

この位置づけへ導くのは、$t_{ik}$ における正規形の解釈である。すなわち「複体座標」$t_{ik}$ を「直線座標」 $
        p_{ik}=(x_i y_k-x_k y_i),
$ で置き換えると、$p_{ik}$ の間に存在する恒等関係のため、形式 $F(p_{ik})$ の表示はもはや一意でない。$F$ の係数の間に、$F$ に現れる $p_{ik}$ の冪積の間と同じ線型関係が成り立つことを要求すれば、一意性を得ることができる。\srcfn{4)}{Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, §\,4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872) を参照。} したがってこの正規形 $\Phi$ については \srcnumdisplay[4.0em]{[1]}{\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[x,y\text{ について恒等的に}],\quad\text{または}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}} が成り立つ。ここで $M$ は $p_{ik}$ の間のすべての恒等関係からなる加群、すなわち $G(p_{ik})$ が $x,y$ に関して恒等的に消えるすべての形式 $G(t_{ik})$ の全体を意味する。$\Phi(t_{ik})$ は複体座標における「正規形」であり、一方で $M$ の基底関数は $t_{ik}$ の二次形式になる。これらの基底関数の因子に関して手続きを反復すると、完全な級数展開が生じる。$t_i,t_{ik},t_{ikl},\ldots$ が同時に現れる場合にも、対応する考察が成り立つ。

\protect\Example{20}極形式による展開も、同様の考え方に帰着される。たとえば形式 $F(x,y,z)$ において、三つの三元的な行 $x=(x_1,x_2,x_3),y,z$ を、二つだけから線型に合成される行 $\xi,\eta,\zeta$、たとえば $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$ で置き換えると、$F(\xi,\eta,\zeta)$ の表示は再び一意でなくなる。ここでも、係数に対して、$F$ に現れる $\xi,\eta,\zeta$ の冪積に対するのと同じ線型関係を指定することができる。この場合、すべての恒等関係からなる加群 $M$ は、三つの行の行列式 $\Delta=(xyz)$ \NFolio{16}{27}を基底関数としてもつので（前掲論文 III, 補題 a)）、[1] の代わりに \srcnumdisplay[4.0em]{[2]}{\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[x,y\text{ について恒等的に}],\quad\text{または}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}} が現れる。$\Phi$ は極形式の形成によって生じることが分かる（前掲論文の式 (2) を参照）。完全な級数展開も、やはり反復によって得られる。

したがって正規形 $\Phi$ の形成は、どちらの場合にも次の問題に従属する。$F(z)$ において不定元 $z_i$ をパラメータ $\xi$ の多項式 $f_i(\xi)$ で置き換え、そのため表示 $F(f_i(\xi))$ がもはや一意でないとき、一意性は、係数の間に $F$ に現れる $f_i(\xi)$ の冪積の間と同じ線型関係が成り立つようにして固定されるべきである。したがって \srcnumdisplay[4.0em]{[3]}{\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\xi\text{ について恒等的に}],\quad\text{または}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}} となる。ここで $M$ は $f_i(\xi)$ の間のすべての恒等関係からなる加群を意味する。

この正規形 $\Phi(z)$ について、E. Fischer は引用した論文の §\,11, I において、数係数を除いて\emph{明示的な}展開を、しかも線型作用によって与えた。同時に彼は、導入 III および §\,6 II において、$M$ に属する差 $F-\Phi$ に対しても、加群基底を知っているという仮定の下で、同じ意味で明示的な式を与えた。そして §\,11 II でこれらの展開を結合することにより、式 [3] を明示的表示で置き換えた。ここでなお未解決の数係数の問題は、同じ論文の §\,12 によれば、線型作用の固有値と固有関数を探す問題（式 82）と同一である。

私は以下の 1. で、Fischer の公式を極形式による級数展開の場合に特殊化し、そこから反復によって級数展開を得る。$\Phi$ を決定するための作用は、このとき\emph{特定の}極化過程に移るので、上で述べた従来知られていた定式化よりかなり精密である。$F-\Phi$ を決定するための作用には、行列式 $\Delta$ による乗法と $\Omega$ 過程が混合して現れる。通常の非明示的な形に至るには、さらに $\Omega\Delta$ が極化過程によって表せることに注意しなければならない。

ここで一つ訂正も加えておく。私は上掲箇所（101 頁, 上から 6 行目）で、二元領域でだけ成り立つ恒等変形 $\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ \NFolio{16}{28}を誤って一般に有効なものと仮定し、それによって、[2] における正規形 $\Phi$ の式を与える基本公式 (2) から級数展開 (3) へ移行した。したがってそこでの考察が与えるのは式 (2) だけであり、その特殊場合として還元定理 (1) だけである。しかし差 $F-\Phi$ の明示的な式が欠けているため、級数展開の根拠づけには足りない。

2. でも同様に特殊化によって [1] の正規形 $\Phi(t_{ik})$ を得る。より一般には正規形 $\Phi(t_i,t_{ik},t_{ikl},\ldots)$ を得て、これは既知の明示的公式へ導く。しかし完全な級数展開を立てるには $M$ の加群基底を知る必要があるので、ここでは不変式論的な道筋（引用した文献を参照）の方が望ましい。この道筋はその知識を要求せず、逆に級数展開によって加群基底を与えるからである。

1. Fischer の §\,11（式 (19) および続く行）によれば、[3] の正規形 $\Phi(z)$ は、そこでは $N(\zeta)$ と書かれており、次で与えられる。\srcnumdisplay[4.0em]{[4]}{\Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),} ここで定数 $a_1\ldots a_r$ は $f(\xi)$ の係数領域に属し、$F(z)$ の次数だけに依存する。作用素 $S$ は \srcnumdisplay[4.0em]{[5]}{\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}} で定義される。\srcfntext{5)}{式 (75) を参照。[3] の場合には、和 $\alpha$ は $p$ 次元のすべての冪積を動くので、(75) は [5] に特殊化される。} [2] において $F$ を $z$ だけに関する $p$ 次元の形式とみなすと、$f_i(\xi)$ は $\lambda_1x_i+\lambda_2y_i$ に特殊化される。したがって \[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y);\quad
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\] また、極化過程で書けば（前掲論文 II, 2 および 3、また略記法についても参照）、\srcnumdisplay[4.0em]{[6]}{SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p F(x,y,z),} となる。[4] \emph{と} [6] \emph{によって、} $\Phi(x,y,z)$ \emph{に対する求める明示的表示が与えられる。} 同時に $\Phi(x,y,z)$ は、冒頭で述べた一般形（前掲論文の (2) における $\sum PH$）、すなわち、2 個の行だけに依存し $F$ から極化過程によって得られる式の極形式、に従属する。まだ決まっていない係数 $a_i$ は有理数である。ここでは $f_i(\xi)$ が有理整数の数係数をもつからである。[2] を \srcnumdisplay[4.0em]{[2a]}{F=\Phi+\Delta F_1,} の形で書けば、Fischer が導入 III と §\,6 II（41 頁）で与えた公式の特殊化により、\srcnumdisplay[4.0em]{[7]}{F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],} が得られる。\srcfntext{6)}{この特殊化された公式を Kerim は、近く刊行される Erlangen の学位論文で、「慣性形式」への応用に用いている。} ここで $\alpha_i$ \NFolio{16}{29}もまた、$F$ の次数だけに依存する有理数である。

反復は次を導く。\[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\] ここで各 $\Phi_i$ は $F_i$ に対応する正規形である。$F_i$ は $z$ に関して次数 $(p-i)$ をもつので、[4] と [6] から \srcnumdisplay[4.0em]{\vspace*{1.45em}[8]}{\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i;\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}F_i.
\end{gathered}} 式 [7] には \[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{また反復により}
\] \srcnumdisplay[4.0em]{[9]}{\begin{gathered}
{}=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F\\
(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\end{gathered}} が対応する。[8] \emph{と} [9] \emph{によって、級数展開} \[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p
\] \emph{において、述べた意味で明示的な表示が達成される。}

{[}7] に恒等変形 $\Omega\Delta F=PF$ を適用する。ただし $P$ は極化過程を表す。\srcfn{7)}{たとえば F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, 式 (5) を参照。} すると、これらの過程が $\Omega$ 過程と可換であるため、既知の公式 \[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF,
\] が得られる。ここから [8] と結びつけて、または前掲論文の考察と結びつけて、たとえば前掲論文の (3) にある既知の級数展開の形が従う。各々 $n$ 個の変数からなる $n$ 個の行 $x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$ を扱う場合には、それに応じて $
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
$ となり、同様に $\Delta$ と $\Omega$ も $n$ 個の行に対して定義される。

2. $F(t_i,t_{ik},t_{ikl},\ldots)$ の正規形については、$f_i(\xi),f_{ik}(\xi),\ldots$ は、一行、二行、さらに $(n-1)$ 行までの行列式 \[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\] によって与えられる。したがって [5] の特殊化として \[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr);\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\] を得る。ここで $\lambda_1,\lambda_2\ldots$ は $t_i,t_{ik},\ldots$ に関する次数を意味する。

\NFolio{16}{30}不変式論的な考察から、ここでは次の合同が従う。すなわち、$F$ の不変式で係数に関して線型なものはすべて、$F$ と $M$ の形式から線型に合成できるので、とくに $M$ に属さない $SF$ についてもそうである。\srcfn{8)}{これは、たとえば私の引用論文 「Zur Invariantentheorie der Formen von $n$ Variabeln」 の §\,6 および §\,7, 2. から従う。} したがって $\Phi\equiv a_1SF\modu{M}$ であり、正規形の性質により、[4] の代わりに単純な関係 \srcnumdisplay[4.0em]{[10]}{\Phi=a_1SF=a_1S\Phi.} が得られる。第二の等式が成り立つのは、$S$ を適用すると $M$ の任意の形式が消えるからである。式 [10] は、正規形 $\Phi$ 自身が同時に固有関数であることを示している。しかも、上の不変式論的考察により、同時に $F$ の不変式でもある他の固有関数は存在しない（[10] については Deruyts の式 (10) および (10') を参照）。

\begin{center}
\textbf{訂正。}
\end{center}

1. 論文 「Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen」（Math. Ann. 77）では、121 頁の上から 8 行目、上から 9 行目、および下から 11 行目で、体 $(H,Y)$ を「体 $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$、ここで $Y',\ldots,Y^{(\lambda_0-1)}$ は $H$ に関する $Y$ の共役を意味する」で置き換えなければならない。これに応じて、120 頁の上から 5 行目、および 121 頁の上から 9 行目の $(H,y)$ は $(H,y,y',\ldots,y^{(\lambda_0-1)})$ で置き換えられる。

2. 論文 「Gleichungen mit vorgeschriebener Gruppe」（Math. Ann. 78）では、Hilbert の既約性定理の定式化、222 頁の下から 3 行目において、「数体 $\Omega$」ではなく、より正確に「\emph{有限代数的}数体 $\Omega$」と言わなければならない。この点を Ostrowski 氏が私に注意してくださった。実際、たとえば\emph{すべての}代数的数の体に関しては、代数的数係数をもつ任意の方程式の群は恒等群である。したがって導入部で「任意の有理性領域」と言うときには、なお有限個のパラメータを添加できる有限代数的数体、またはそのようにして生じる中間体の一つを意味すると理解しなければならない。

\begin{center}
（1919 年 9 月受理。）
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{戦没した K. Hentzelt の消去理論に関する論文について}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{第 11 回会合、1921 年 9 月 23 日金曜日、午前 11 時。}\\
（議長：Loewy。）
\end{center}

\begin{center}
\textbf{1. E. Noether：戦没した K. Hentzelt の消去理論に関する論文について}
\end{center}

Kurt Hentzelt は 1914 年 10 月以来 Dixmuiden の前線で行方不明であり、戦死者に数えなければならない。彼が遺した Erlangen の学位論文は、欠けるところなく組み立てられているが、叙述はほとんど理解不能である。私はその最も本質的な部分を、近く Mathematische Annalen に自由な改作で公表するつもりである。

内容は、\emph{消去理論の一般問題}、すなわち多項式から成るイデアル $\mathfrak M$ のすべての多項式の共通零点を決定する問題に関わる。まず変数に不定係数をもつ線型変換を施すならば、主結果は次のように述べられる。

\emph{イデアル $\mathfrak M$ には、一意に終結式形式 $
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots R^{(i)}(x_i\ldots x_n)\ldots R^{(n)}(x_n)\equiv 0(\mathfrak M)$ を対応させることができる。この $R_{\mathfrak M}$ は $\mathfrak M$ のすべての零点で、かつそれらに限って零になる。$\mathfrak N$ が $\mathfrak M$ の約数であり、$R_{\mathfrak N}$ と $R_{\mathfrak M}$ が一致するならば、$\mathfrak N$ と $\mathfrak M$ 自身もまた一致する。}

定理の第二部は、終結式形式が零点を\emph{特性的重複度}つきで与えることを示している。それは、$\mathfrak M$ を $x_1,\ldots x_{i-1}$ の冪積に関する線型形式の加群と見なすことができる、という事実に基づく。そのとき $R_{\mathfrak M}$ の個々の因子 $R^{(i)}(x_i\ldots x_n)$ は、$x_{i+1},\ldots x_n$ を係数領域に添加したとき、この加群に関するそれぞれの「基本加群」のノルムになる。抽象イデアル論を用いると、次の解釈が得られる。もし $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$ が $\mathfrak M$ の準素イデアル $\mathfrak Q_\lambda$ への分解であり、$\mathfrak L$ が $\mathfrak Q$ の補元であるならば、イデアル $\mathfrak Q$ には、$R^{(i)}(x_i\ldots x_n)$ の準素因子 $Q^{(i)}(x_i\ldots x_n)$ が対応する。この因子は、上に述べた意味で、$\mathfrak Q$ に関する $\mathfrak L$ のノルムを表す。

\PaperStart{19}{1921}{環領域におけるイデアル論}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 環領域におけるイデアル論}\par
\vspace{0.7em}
著者\par
\vspace{0.25em}
エミー・ネーター（ゲッティンゲン）\par\smallskip\emph{Math. Ann. 83 (1921), 24--66 頁}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries 目次。}
\end{center}
\noindent \Historic{19-0}{序論。}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{§\,1. \textbf{環領域、イデアル、有限性条件。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{§\,2. \textbf{有限個の既約イデアルの最小公倍数としてのイデアルの表示。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{§\,3. \textbf{既約イデアルへの二つの異なる分解における成分数の一致。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{§\,4. \protect\Example{77}\protect\Example{78}\textbf{準素イデアル。既約イデアルへの二つの異なる分解における随伴素イデアルの一意性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{§\,5. \textbf{極大準素イデアルの最小公倍数としてのイデアルの表示。随伴素イデアルの一意性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{§\,6. \textbf{相対的に素な意味で既約なイデアルの最小公倍数としてのイデアルの一意表示。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{§\,7. \textbf{孤立イデアルの一意性。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{§\,8. \textbf{互いに素な意味で既約なイデアルの積としてのイデアルの一意表示。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{§\,9. \textbf{研究の加群への拡張。既約加群への分解における成分数の一致。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{§\,10. \textbf{多項式領域という特殊な場合。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{§\,11. \textbf{数論および微分式の理論からの例。}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{§\,12. \textbf{単因子論からの例。}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}序論。}\end{center}\nopagebreak[4]
\NFolio{19}{25}本論文の内容は、\emph{有理整数、あるいは代数的数体におけるイデアルについての分解定理を、任意の整域、さらに一般には環領域におけるイデアルへ移すこと}である。この移行を理解するために、まず有理整数の分解定理を、通常の定式化とは少し異なる形で述べておく。

\[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\] において、素数冪 $q_i$ を分解の成分と見なすと、これらの成分は次の特徴的性質をもつ。

1. それらは\emph{二つずつ互いに素}である。しかし、どの $q$ も二つずつ互いに素な数の積として表すことはできず、この意味で既約性が成り立つ。また二つずつ互いに素であることから、積 $q_1\cdots q_\sigma$ が最小公倍数 $[q_1\cdots q_\sigma]$ に等しいことが従う。

2. 任意の二つの成分 $q_i$ と $q_k$ は\emph{相対的に素}である。すなわち、$b\cdot q_i$ が $q_k$ で割り切れるならば、$b$ も $q_k$ で割り切れる。この意味でも既約性が成り立つ。

3. 各 $q$ は\emph{準素}である。すなわち、積 $b\cdot c$ が $q$ で割り切れ、しかも $b$ が割り切れないならば、$c$ のある冪\footnote{この冪が常に第一冪でよい場合には、よく知られているように素数を扱っていることになる。} が割り切れる。この表示はさらに\emph{極大準素成分}による表示である。なぜなら、異なる二つの $q$ の積はもはや準素でないからである。極大準素成分への分解という観点からも、$q$ は既約である。

4. 各 $q$ は、二つの真の約数の最小公倍数として表すことができない、という意味で\emph{既約}である。

これらの準素数 $q$ と素数 $p$ \protect\Example{99}との関係は次の点にある。各 $q$ に対して、$q$ の約数であり、かつそのある冪が $q$ で割り切れるような $p$ が一つ存在し、符号を除けば一つしか存在しない。これが随伴素数である。$p^\varrho$ がこの種の最小冪であるとき、$\varrho$ を $q$ の指数というが、ここでは特に $p^\varrho$ が $q$ に等しい。したがって\emph{一意性定理}は次のように述べられる。

\emph{有理整数を既約な極大準素成分 \protect\Example{79}$q$ に分解する二つの異なる分解では、成分の個数、随伴素数（符号を除いて）、および指数が一致する。$p^\varrho=q$ であるから、これにより $q$ 自身も（符号を除いて）一致する。}

\NFolio{19}{26}符号によって生じる不定性は、よく知られているように、数そのものの代わりにそれから得られるイデアル（$a$ で割り切れるすべての数）を考えれば取り除かれる。そのとき同じ定式化は、有限代数的数体のイデアルを素イデアル冪に一意分解する場合にそのまま成り立つ。

以下では（§\,1）、領域の各イデアルが有限なイデアル基底をもつ、という\emph{有限性条件}だけを満たせばよい一般の環領域を基礎に置く。このような有限性条件がなければ、既約イデアルも素イデアルも存在するとは限らない。実際、\emph{すべての代数的整数}からなる領域では、\emph{素イデアルへの分解は存在しない}。

明らかになるのは、成分 $q$ の四つの特徴的性質に対応して、一般には\emph{四つの別々の分解が存在し、それぞれが細分によって互いから得られる}、ということである。互いに素な意味で既約なイデアルへの分解は積表示であるが、他の三つの分解は最小公倍数としての簡約（§\,2）表示である。準素イデアル（既約イデアルも準素である）と随伴素イデアルとの\emph{関係}も保たれる。すなわち、各準素イデアル $\ideal Q$ には、$\ideal Q$ の約数であり、かつそのある冪が $\ideal Q$ で割り切れるような随伴素イデアル $\ideal P$ が一意に定まる。$\ideal P^\varrho$ がこのような最小冪であり、$\varrho$ が $\ideal Q$ の指数であるとしても、ここでは $\ideal P^\varrho$ が $\ideal Q$ と一致するとは限らない。\emph{一意性定理}は次のように表される。

\emph{分解 1 と 2 は一意である。分解 3 または 4 の二つの異なる分解では、成分の個数と随伴素イデアルが一致する}\footnote{おそらく、さらに指数も一致し、より一般には対応する成分が同型であると思われる。}\emph{。成分の中に現れる孤立イデアル（§\,7）は一意に定まる。}

分解定理の証明では、まず有限性条件から、Dedekind が有限数加群に対して最初に述べた「有限鎖の定理」を導き、そこから各イデアルを有限個の既約イデアルの最小公倍数として表す表示 4 を得る。成分の可約性の概念を変形することにより、この表示から、基本的な\emph{既約イデアルへの分解 4 に関する一意性定理}が得られる。ついで、有限個ずつの成分をまとめることにより、残りの分解へ進むことができ、その一意性定理は一意性定理 4 の帰結として得られる。

\protect\Example{66}\NFolio{19}{27}最後に（§\,9）、有限個の既約成分による表示は、より弱い仮定のもとでも成り立つことを示す。環領域の可換性は不要であり、イデアルの代わりにその領域に関する加群を考えれば十分である。このより一般の場合にも、二つの異なる分解における成分数の一致はなお成り立つが、素および準素の概念は可換性とイデアル概念に結びついている。これに対し、互いに素という概念は、非可換領域におけるイデアルについても保たれる。

四つの別々の分解が実際に現れる最も単純な環領域は、任意の複素係数をもつ $n$ 変数多項式全体の領域である。ここでは個々の分解を、代数的図形の挙動によって、非有理的に解釈することができ、随伴素イデアルの一意性定理は、代数的図形が既約図形へ一意に分解されるという消去理論の基本定理に対応する。さらなる例は、多項式から作られるすべての有限整域によって与えられる（§\,10）。しかし、偶数全体からなる単純な領域、さらに一般には固定された数で割り切れるすべての数からなる領域でさえ、部分的に分離された分解の例を与える（§\,11）。非可換領域におけるイデアル論の例は単因子論によって与えられる（§\,12）。そこでは既約イデアル、または既約類への一意分解が成り立つ。これらの既約類は単因子の既約構成要素を完全に特徴づけるものであり、通常の単因子論が失敗する領域における単因子の等価物と見なせるかもしれない。

既存文献については次のことを述べておく。任意の複素係数、または整数係数をもつ多項式領域における極大準素イデアルへの分解は Lasker によって与えられ、Macaulay によって個々の点でさらに発展させられた。\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), 20 頁, 定理 VII、XIII. -- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), 66 頁.} 両者は消去理論に依拠し、したがって多項式が既約多項式の積として一意に表されるという事実を用いている。実際には、代数的数体におけるイデアル論が示唆し、本論文が示すように、イデアルの分解定理はこの前提から独立である。準素イデアルもまた、Lasker と Macaulay によって消去理論の概念を基礎として定義されている。

\NFolio{19}{28}既約イデアルへの分解、および相対的に素な意味で既約なイデアルへの分解は、多項式領域の場合でさえ文献では注目されていなかったようである。Macaulay に、孤立準素イデアルの一意性に関する注意があるだけである。

互いに素な意味で既約なイデアルへの分解は、多項式領域について Schmeidler によって与えられた。\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), 29 頁.} その有限性の証明には消去理論が用いられている。しかしそこでは、一意性定理はイデアルの類についてだけ述べられており、イデアル自身については述べられていない。後者の一意性定理は共同論文\footnote{E. Noether--W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), 1 頁.} に現れる。そこでは非可換多項式領域におけるイデアルが関与している。そこでは有限なイデアル基底だけが用いられるので、定理と方法は一般の環領域にも有効であり、本論文によって個数の一致に関してさらに精密化できる（§\,11）。本研究は、これら二つの論文の背後にある概念構成の強い一般化であり、さらなる発展である。二つの論文の本質的特徴は、最小公倍数としての表示から、剰余類の系の加法的分解へ移る点にある。本論文では、叙述を単純にするため、最小公倍数にとどまる。加法的分解に対応するものは、可約性の概念を補元の性質へ変換することである（§\,3）。とはいえ、共同論文の考察に本質的に対応する考察によって、ここに述べるすべての定理は、剰余類の系およびある部分系についての加法的分解定理としても理解できる。この剰余類の系は、最初に基礎とされた環と同じ一般性をもつ環をなす。実際、任意の環は、その環の元の間にある恒等関係全体に対応するイデアルの剰余類の系と見なすことができる。また、残りの関係がすでに領域内で満たされていると仮定すれば、それらの関係の部分系の剰余類の系としても見なせる。

この注意は Fraenkel の諸論文の位置づけも与える。\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), 139 頁. Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), 121 頁.} Fraenkel は、正則元の存在、それらによる除法、分解可能性条件といった制限条件を課された環の加法的分解を考える。対応するイデアルについては、そのような条件のもとで四つの分解が一致する。この一致のため、彼の有限性条件、すなわちイデアルが有限個の真の約数だけをもつという条件（彼は一部ではこれから離れる）も、われわれの条件より強い制限を意味しない。Fraenkel \NFolio{19}{29}の出発点は、彼の諸論文の、異なる、主として代数的な目的によって規定されている。彼はその後、代数的拡大によって、より制限の少ない、より一般の環へ到達する。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{環領域、イデアル、有限性条件。}
\end{center}\nopagebreak[4]

\textbf{1.} 基礎に置く領域 $\Sigma$ は、抽象的定義における（可換）\emph{環}\footnote{この定義は Fraenkel の教授資格論文から、彼の制限条件 6、I、II を省いて取ったものである。そのため加法の交換法則を含める必要があった。したがってこれは、乗法の可逆性を除いた体の定義法則である。} であるとする。すなわち、$\Sigma$ は元 $a,b,c,\ldots,f,g,h,\ldots$ の系からなり、通常の条件を満たす関係が\emph{等号}として定義されている。また二つの演算（結合法）、すなわち\emph{加法}と\emph{乗法}によって、任意の二つの環元 $a$ と $b$ から、それぞれ和 $a+b$ および積 $a\cdot b$ として第三の元が常に一意に得られる。環と、その他はまったく任意である演算は、次の法則を満たさなければならない。
\begin{enumerate}
\item \emph{加法の結合法則：$(a+b)+c=a+(b+c)$。}
\item \emph{加法の交換法則：$a+b=b+a$。}
\item \emph{乗法の結合法則：$(a\cdot b)\cdot c=a\cdot(b\cdot c)$。}
\item \emph{乗法の交換法則：$a\cdot b=b\cdot a$。}
\item \emph{分配法則：$a\cdot(b+c)=a\cdot b+a\cdot c$。}
\item \emph{制限のない一意な減法の法則。} 方程式 $a+x=b$ を満たすただ一つの元 $x$ が $\Sigma$ に存在する。（$x=b-a$ と書く。）
\end{enumerate}
これらの性質から零元の存在が従う。しかし環は単位元をもつとは限らず、二つの元の積が消えても因子の一方が消えるとは限らない。積の消滅から常に一方の因子の消滅が従い、さらに単位元をもつ環を、\emph{真の整域}と呼ぶ。有限和 $a+a\ldots+a$ に対しては、通常の省略記法 $na$ を導入する。ここで整数 $n$ は環元ではなく単なる省略記号とみなし、$a=1\cdot a$、$na+a=(n+1)a$ によって帰納的に定義する。

\textbf{2.} $\Sigma$ における\emph{イデアル} $\ideal M$\footnote{イデアルは大文字のドイツ文字で表す。$\ideal M$ は、通常「加群」または形式加群と呼ばれる多項式のイデアルの例を想起させるものである。なお、§§\,1--3 ではイデアル性ではなく加群性だけを用いる。§\,9 を参照。} とは、$\Sigma$ \NFolio{19}{30}の元の系であって次の二条件を満たすものをいう。
\begin{enumerate}
\item \emph{$\ideal M$ は、$f$ とともに $a\cdot f$ も含む。ただし $a$ は $\Sigma$ の任意の元である。}
\item \emph{$\ideal M$ は、$f$ と $g$ とともに差 $f-g$ も含む}。したがって $f$ とともに任意の整数 $n$ に対する $nf$ も含む。
\end{enumerate}
$f$ が $\ideal M$ の元であることを、通常どおり $f\equiv0(\ideal M)$ と表し、\emph{$f$ は $\ideal M$ で割り切れる}という。$\ideal N$ のすべての元が同時に $\ideal M$ の元であり、したがって $\ideal M$ で割り切れるとき、\emph{$\ideal N$ は $\ideal M$ で割り切れる}という。記号では $\ideal N\equiv0(\ideal M)$ と書く。$\ideal M$ が $\ideal N$ とは異なる元を含み、したがって逆に $\ideal N$ で割り切れないとき、これを $\ideal N$ の\emph{真の約数}という。$\ideal N\equiv0(\ideal M)$；$\ideal M\equiv0(\ideal N)$ からは $\ideal N=\ideal M$ が従う。

他の通常の概念もそのまま保たれる。二つのイデアル \protect\Example{40}$\ideal A$ と $\ideal B$ の\emph{最大公約数}、すなわち $\ideal D=(\ideal A,\ideal B)$ とは、$a$ が $\ideal A$ のすべての元を動き、$b$ が $\ideal B$ のすべての元を動くとき、$a+b$ の形で表される元全体をいう。$\ideal D$ は再びイデアルである。同様に、無限個のイデアルの最大公約数 $\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$ は、毎回有限個のイデアルから取った元の和 $d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$ として表される元 $d$ 全体として定義される。この場合も $\ideal D$ は再びイデアルである。

特に、イデアル $\ideal M$ が有限個の元 $f_1,f_2,\ldots,f_\varrho$ を含み、\[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{すなわち}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\] がすべての $f\equiv0(\ideal M)$ について成り立つとする。ここで $a_i$ は\emph{環領域}の量、$n_i$ は整数である。このとき $\ideal M$ を\emph{有限イデアル}といい、$f_1,\ldots,f_\varrho$ \protect\Example{45}を\emph{イデアル基底}という。

以下では、\emph{有限性条件を満たす環 $\Sigma$ だけを基礎に置く。すなわち、$\Sigma$ のすべてのイデアルは有限であり、したがってイデアル基底をもつ。}

\textbf{3.} 有限性条件から、以後のすべての考察の基礎となる結果がただちに従う。

\textbf{定理 \protect\Example{93}I}（\emph{有限鎖の定理}）\footnote{数加群について Dedekind が最初に述べたもの：Zahlentheorie, Suppl. XI, §\,172, 定理 VIII（第 4 版）。われわれの証明と「鎖」という名称はそこから取った。多項式におけるイデアルについては Lasker, 前掲論文, 56 頁（補題）を参照。しかしいずれの場合にも、この定理は孤立した適用しか受けていない。われわれの適用は一貫して\emph{選択公準}に基づいている。}：\emph{$\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ を $\Sigma$ における可算無限個のイデアルの系とし、各イデアルが次のものによって割り切れるとする。このとき、ある有限の添字 $n$ 以後、すべてのイデアルは同一であり、$\ideal M_n=\ideal M_{n+1}=\cdots$ となる。言い換えれば、$\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ が単純に順序づけられたイデアルの鎖をなし、各イデアルが直前のものの真の約数であるならば、この鎖は有限段で止まる。}

実際、$\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ \NFolio{19}{31}をこの系の最大公約数とし、有限性条件により存在する $\ideal D$ の基底を $f_1\ldots f_k$ とする。割り切りの仮定から、$\ideal D$ の各元は同時に鎖の一つのイデアルの元であることが従う。なぜなら \[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\] ならば $g\equiv0(\ideal M_s)$ であり、したがって $f\equiv0(\ideal M_s)$ であるからである。$f$ がさらに多くの項の和である場合も同じである。したがって、有限の添字 $n$ が存在して \[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\] となる。逆に $\ideal M_n\equiv0(\ideal D)$ であるから $\ideal M_n=\ideal D$ であり、さらに \[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\] であるから、すべての $i$ について $\ideal M_{n+i}=\ideal D=\ideal M_n$ でもある。これで定理が証明された。

逆に、この定理からイデアル基底の存在も再び従うので、\emph{有限性条件は基底を用いないこの形でも}述べることができたことを注意しておく。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{有限個の既約イデアルの最小公倍数としてのイデアルの表示。}
\end{center}\nopagebreak[4]

\protect\Example{56}イデアル $\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ の\emph{最小公倍数} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$ は、通常どおり、$\ideal B_1$、$\ideal B_2$、$\ldots$、$\ideal B_k$ のすべてで割り切れる元全体として定義される。記号では \[
 f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{ならば}\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k])
\] およびその逆が成り立つ、ということである。最小公倍数は再びイデアルであり、イデアル $\ideal B_i$ は\emph{分解の成分}とも呼ばれる。

\textbf{定義 I.} \emph{表示 $\ideal M=[\ideal B_1\cdots\ideal B_k]$ は、どの $\ideal B_i$ も他のイデアルの最小公倍数 $\ideal A_i$ を割り切らず、かつどの $\ideal B_i$ も真の約数で置き換えることができないとき、簡約表示と呼ばれる\footnote{簡約されていない表示の例は、すべての指数 $\lambda\ge2$ について $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ である。$\lambda=1$ に対応する表示 $[(x),(x^2,y)]$ はそれに属する簡約表示である。（この表示は、戦死した K. Hentzelt が、準素イデアルへの分解が一意でない最も簡単な例として私に教えてくれたものである。）}。条件がイデアル $\ideal B_i$ \NFolio{19}{32}についてだけ満たされるとき、その表示は $\ideal B_i$ に関して簡約されているという。最小公倍数 $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ を $\ideal B_i$ の補元という。第一条件だけを満たす表示を最短表示という。}

したがって、イデアルを最小公倍数として表すには、次の結果により、簡約表示に限定すれば十分である。

\textbf{補題 I.} \emph{有限個のイデアルの最小公倍数としてのイデアルの任意の表示は、少なくとも一つの仕方で簡約表示に置き換えられる。特に、そのような表示は逐次分解によって得ることができる。}

実際、$\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ を $\ideal M$ の任意の表示とする。残されたイデアルの最小公倍数を割り切る $\ideal B_i^*$ を順に省く。残りのイデアルがなお $\ideal M$ を与えるので、得られた表示 \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\] では第一条件が満たされる。したがってこれは最短表示であり、この条件はどの $\ideal B_i$ を真の約数で置き換えても満たされ続ける。しかし第二条件は、有限鎖の定理（定理 I）によって常に満たすことができる。すなわち \[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\] と置き、各 $\ideal B_i^{(\nu)}$ が直前のものの真の約数であるとすると、その定理により鎖 $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ は有限段で止まらなければならない。したがって表示 $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ では、$\ideal B_i^{(n)}$ はもはや真の約数で置き換えられない。これは、$\ideal A_i$ を真の約数で置き換えた場合にはなおさら成り立つ。この手続きを各 $\ideal B_i$ に順に適用し、そのたびにすでに簡約された $\ideal B$ とともに補元を作れば、簡約表示が得られる。\footnote{そのような表示が与えられた表示によって一意に定まるわけではないことは、前の例が示す。$(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$（ただし $\lambda\ge2$）に対して、$[(x),(x^2,y)]$ のほかに、任意の $\mu$ について $[(x),(x^2,\mu x+y)]$ も簡約表示である。}

このような表示を逐次的に得るためには、個々の簡約表示 \[
 \ideal M=[\ideal B_1,\ideal C_1],\quad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\] から、そこから生じる表示 $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$ も簡約されていることを示せばよい。そのためには、簡約表示 \[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C];\qquad
 \ideal C=[\ideal C_1,\ideal C_2]
\] とともに $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$ も簡約されていることを示せば十分である。実際、仮定によりどの $\ideal B$ \NFolio{19}{33}もその補元を割り切らない。もしある $\ideal C_i$ についてこれが起これば、第二の簡約表示により $\ideal C_1$ と $\ideal C_2$ は $\ideal C$ の真の約数であるから、第一の表示において仮定に反して $\ideal C$ を真の約数で置き換えられることになる。したがって表示は最短である。さらに仮定によりどの $\ideal B$ も真の約数で置き換えられない。もしある $\ideal C_i$ についてこれが可能であれば、$\ideal C$ の表示が簡約されていることから、これは仮定に反して $\ideal C$ を真の約数で置き換えることに対応する。これで\emph{補題が証明された}。

\textbf{定義 II.} \emph{イデアル $\ideal M$ は、二つの真の約数の最小公倍数として表せるとき可約と呼ばれる。そうでない場合、$\ideal M$ は既約と呼ばれる。}

有限鎖についての定理 I を用い、簡約表示を使って、次を証明する。

\textbf{定理 II.} \emph{すべてのイデアルは、有限個の既約イデアルの最小公倍数として表すことができる。}\footnote{このような表示が一般には一意でないことは、前の例 $(x^2,xy)=[(x),(x^2,\mu x+y)]$ が示す。二つの成分はいずれも、任意の $\mu$ について既約である。実際、$(x)$ のすべての約数は $(x,g(y))$ の形であり、ここで $g(y)$ は $y$ の多項式を表す。したがって二つの最小公倍数もこの形であり、ゆえに $(x)$ の真の約数である。$(x^2,\mu x+y)$ は約数 $(x,y)$ を\emph{一つだけ}もつので、やはり必然的に既約である。}

実際、任意のイデアル $\ideal M$ は、既約であるか（この場合 $\ideal M=[\ideal M]$ が定理 II の要求するような表示である）、または $\ideal M=[\ideal B_1,\ideal C_1]$ となる。ここで $\ideal B_1,\ideal C_1$ は $\ideal M$ の真の約数であり、その表示は補題 I によって簡約されていると仮定できる。$\ideal C_1$ についても同じ二者択一が成り立つ。すなわち、既約であるか、または簡約表示 $\ideal C_1=[\ideal B_2,\ideal C_2]$ が存在する。

このように進めると、簡約表示の列 \srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}} が得られる。鎖 $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$ において、各 $\ideal C_i$ は直前のものの真の約数であり、したがって鎖は有限段で止まる。すなわち、ある添字 $n$ があって $\ideal C_n$ は既約となる。さらに補題 I により表示 $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ は簡約されている。したがって $\ideal C_n$ はその補元 $\ideal A_n$ を割り切ることができず、表示 $\ideal M=[\ideal A_n,\ideal C_n]$ において $\ideal C_n$ を真の約数で置き換えることもできない。必要ならば \NFolio{19}{34}$\ideal A_n$ を真の約数で置き換えて\footnote{実際には、この表示は $\ideal A_n$ に関しても簡約されていることが、§\,3（補題 IV）で補題 I の逆として示される。} 表示を簡約にすれば、すべての\emph{可約イデアルが、既約イデアルとそれに補完的なイデアルとの最小公倍数としての簡約表示をもつ}ことが示される。したがって列 (1) では、一般性を失わずにすべての $\ideal B_i$ を既約と仮定できる。上の議論を繰り返せば、既約な $\ideal C_n$ の存在が得られ、\emph{定理} II \emph{が証明される}。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{既約イデアルへの二つの異なる分解における成分数の一致。}
\end{center}\nopagebreak[4]

成分数の一致を証明するため、まずイデアルの可約性または既約性を、その補元の性質によって表す必要がある。

\textbf{定理 III。}\footnote{定理 III は、Schmeidler および Noether--Schmeidler の論文における加群から剰余群への移行に対応する（序論を参照）。剰余群に対応するのが $\ideal A$ であり、$\ideal N_1$ と $\ideal N_2$ は剰余群が分解される部分群に対応する。} \emph{最短表示 $\ideal M=[\ideal A,\ideal C]$ が $\ideal C$ に関して簡約されているとする。このとき $\ideal C$ が可約であるための必要十分条件は、$\ideal M$ の真の約数である二つのイデアル $\ideal N_1$、$\ideal N_2$ が存在して} \srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.} \emph{を満たすことである。} さらに次も従う。\emph{条件 (2) が満たされ、$\ideal C$ が既約であるならば、少なくとも一つの $\ideal N_i$ は $\ideal M$ の真の約数ではなく、$\ideal N_i=\ideal M$ である。}

$\ideal C=[\ideal C_1,\ideal C_2]$ とし、$\ideal C_1,\ideal C_2$ が $\ideal C$ の真の約数であるとする。このとき \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\] ここでイデアル $[\ideal A,\ideal C_i]$ は $\ideal M$ の真の約数である。そうでなければ $[\ideal A,\ideal C]$ は $\ideal C$ に関して簡約されていないことになるからである。$\ideal A$ による割り切りも満たされているので、\emph{条件} (2) \emph{の必要性が示された}。（表示 (2) は簡約されていない。なぜなら、ある $[\ideal A,\ideal C_i]$ は $\ideal C_i$ に置き換えることができるからである。）

逆に (2) が満たされていると仮定する。イデアル \[
 \ideal C_1=(\ideal C,\ideal N_1);\qquad
 \ideal C_2=(\ideal C,\ideal N_2);\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\] を作る。すると $\ideal C$ は $\ideal C_1$ と $\ideal C_2$ のいずれによっても割り切れ、したがってそれらの最小公倍数 $\ideal C^*$ によっても割り切れる。$\ideal C^*$ が $\ideal C$ によって割り切れることを示すため、\[
 f\equiv0(\ideal C^*);\ \text{したがって}\ f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2)
 \quad\text{あるいは}\quad f=c+n_1;\quad f=\bar c+n_2,
\] とする。ここで $c,\bar c,n_1,n_2$ はそれぞれ $\ideal C,\ideal N_1,\ideal N_2$ の量であり、特に $n_i$ は $\ideal A$ で割り切れる。したがって差 \[
 g=c-\bar c=n_2-n_1
\] \NFolio{19}{35}は $\ideal C$ と $\ideal A$ の両方で割り切れ、ゆえに $\ideal M$ で割り切れる。さらに $n_1=n_2+m$ であるから、$n_1$（同様に $n_2$）は $\ideal N_1$ と $\ideal N_2$ の両方で割り切れ、したがって $\ideal M$ で割り切れる。よって \[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\] ここで $\ideal C_1$ と $\ideal C_2$ は $\ideal C$ の真の約数である。もし $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$ であれば、$\ideal N_i$ は $\ideal C$ で割り切れ、したがって $\ideal N_i$ は $\ideal A$ で割り切れるから $\ideal M$ に等しくなり、仮定に反する。したがって $\ideal C=[\ideal C_1,\ideal C_2]$ は可約であることが分かった。\emph{定理} III \emph{が証明された}。

ほとんど同じ議論により次も示される。

\textbf{補題 II。} \emph{最短表示 $\ideal M=[\ideal A,\ideal C]$ において、イデアル $\ideal C$ を真の約数で置き換えることができるならば、$\ideal C$ は可約である。}

すなわち \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\] とし、\[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\] と置く。再び $\ideal C$ は $\ideal C^*$ で割り切れる。$f\equiv0(\ideal C^*)$ から \[
 f=c_1=a+c.
\] が従う。差 $a=c_1-c$ は $\ideal A$ と $\ideal C_1$ の両方で割り切れ、したがって $\ideal M$ で割り切れる。ゆえに $c_1=c+m$；$f\equiv0(\ideal C)$；$\ideal C^*=\ideal C$ である。\par 仮定により $\ideal C_1$ と $(\ideal A,\ideal C)$ はいずれも $\ideal C$ の真の約数なので、$\ideal C=\ideal C^*$ は可約である。

したがって\emph{既約な} $\ideal C$ は真の約数で置き換えられない。

いま、（\emph{有限}）\emph{個の既約イデアルの最小公倍数としての $\ideal M$ の二つの異なる最短表示} \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\] \emph{が与えられているとする}。補題 II の後の注意により、これらの表示は同時に\emph{簡約されている}。まず次を証明する。

\textbf{補題 III。} \emph{各補元 $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$ に対して、$\ideal M=[\ideal A_i,\ideal D_j]$ となるイデアル $\ideal D_j$ が存在する。}

実際、$\ideal M=[\ideal D_1,\ideal C_1]$、$\ideal C_1=[\ideal D_2,\ideal C_{12}]$ などと置けば、\[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\] \NFolio{19}{36}を得る。ここで $\ideal N_1=[\ideal A_i,\ideal D_1]$、$\ideal N_2=[\ideal A_i,\ideal C_1]$ について定理 III の条件 (2) が満たされる。なぜなら $\ideal M=[\ideal A_i,\ideal B_i]$ は $\ideal B_i$ に関して簡約されており、この表示は最短だからである。$\ideal B_i$ は\emph{既約}と仮定されていたので、いずれかの $\ideal N_i$ が必ず $\ideal M$ に等しい。

$\ideal N_1=\ideal M$ なら補題は証明される。$\ideal N_2=\ideal M$ なら、同様に $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$ となり、同じ議論により再び一つの成分が $\ideal M$ に等しくなる。このように続けると、ある $j<l$ について $\ideal M=[\ideal A_i,\ideal D_j]$ となるか、または $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$ となる。$\ideal C_{1\ldots l-1}=\ideal D_l$ なので、これで\emph{補題が証明される}。

これより次が従う。

\textbf{定理 IV。} \emph{既約イデアルの最小公倍数としてのイデアルの二つの異なる最短表示では、成分の個数は同じである。}

補題により、$i=1$ について \[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 =[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\] である。いま二つの分解 \[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\] を考え、$\ideal B_2$ の補元 $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ に関して前の議論を繰り返すと、\[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
           =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k];
\] を得る。この手続きを続ければ \[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\] となる。仮定により $\ideal M=[\ideal D_1\cdots\ideal D_l]$ は最短表示であり、どの $\ideal D$ も省けないので、$\ideal D_{j_i}$ のうち\emph{相異なる}ものがすべての $\ideal D$ を尽くさなければならない。従って $k\ge l$ である。補題とその後の議論で $\ideal B$ と $\ideal D$ をすべて入れ替えると、同様に $l\ge k$ が得られ、ゆえに $k=l$ である。これで\emph{個数の一致}が証明された。さらに、イデアル $\ideal D_{j_i}$ はすべて互いに異なる。そうでなければ $\ideal D_{j_i}$ による最短表示の成分数が $k$ より少なくなるからである。従って $\ideal D_{j_i}=\ideal D_i$ となるように記号を選べる。同じ理由で、すべての中間表示 $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ も最短であり、補題 II の後の注意により簡約されている。

この個数の一致から、補題 I の逆として次が得られる。

\textbf{補題 IV。} \emph{簡約表示の成分を群にまとめ、それぞれの最小公倍数を作ると、得られる表示も簡約されている。言い換えれば、簡約表示} \[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\] \emph{から、$\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$ と置けば、$\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ も簡約されていることが従う。}

まず、$\ideal N_i$ はその補元 $\ideal L_i$ \NFolio{19}{37}を割り切ることができないことに注意する。これはその約数 $\ideal C_{ij}$ のどれについても成り立たないからであり、従って表示は最短である。$\ideal N_i$ を真の約数で置き換えられないことを示すため、$\ideal C$ をその既約イデアル $\ideal B$ に分解する\footnote{ここでは常に $\ideal B$ による最短、従って簡約された表示を意味する。} と、（補題 I により簡約された）表示 \[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\] が得られる。いま $\ideal M=[\ideal N_i^*,\ideal L_i]$ が $\ideal N_i^*$ に関して簡約されており、$\ideal N_i^*$ が $\ideal N_i$ の\emph{真の}約数であるとする。補題 II により \[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)];
\] となる。この表示は必ず $\ideal N_i^*$ に関して簡約されている。そうでなければ $\ideal N_i^*$ を $\ideal M$ の中でも真の約数で置き換えられるからである。必要なら $(\ideal N_i,\ideal L_i)$ も真の約数で置き換えて、$\ideal N_i$ の簡約表示を得る。次に $\ideal N_i$ の二成分を既約イデアルへ分解すると、$\ideal N_i$ の既約イデアルの個数 $\lambda_i$ は各成分の個数の和になる。従って真の約数 $\ideal N_i^*$ に対応する既約イデアルの個数は必ず $\lambda_i$ より小さい。しかしそのとき $\ideal M=[\ideal N_i^*,\ideal L_i]$ を既約イデアルへ分解すると $\sum_i\lambda_i$ より少ない個数のイデアルになり、\emph{個数の一致に矛盾する}。特別な場合 $\sigma=2$ として、表示 $\ideal M=[\ideal N_i,\ideal L_i]$ が補元 $\ideal L_i$ に関しても簡約されていることが従う。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{準素イデアル。既約イデアルへの二つの異なる分解における随伴素イデアルの一意性。}
\end{center}\nopagebreak[4]

以下で問題となるのは、準素イデアルと既約イデアルとの関係である。

\textbf{定義 III。} \emph{イデアル $\ideal Q$ は、$a\cdot b\equiv0(\ideal Q)$；$a\not\equiv0(\ideal Q)$ から必ず $b^\varkappa\equiv0(\ideal Q)$ が従うとき、準素と呼ばれる。ここで指数 $\varkappa$ は有限の数である。}

この定義は次のようにも言える。積 $a\cdot b$ が $\ideal Q$ で割り切れるならば、一方の因子が割り切れるか、または各因子のある冪が割り切れる。\emph{特に $\varkappa$ が常に 1 に等しいとき、そのイデアルを素イデアルという。}

\NFolio{19}{38}準素イデアル（または素イデアル）の定義から、基底の存在により、イデアルの積だけを用いた次の定式化が従う。\footnote{二つのイデアルの積 $\ideal A\cdot\ideal B$ は、通常どおり、すべての量 $a\cdot b$ およびそれらの有限和から成るイデアルとして理解する。}

\textbf{定義 IIIa。} \emph{イデアル $\ideal Q$ は、$\ideal A\cdot\ideal B\equiv0(\ideal Q)$；$\ideal A\not\equiv0(\ideal Q)$ から必ず $\ideal B^\lambda\equiv0(\ideal Q)$ が従うとき、準素と呼ばれる。$\lambda$ が常に 1 に等しいとき、そのイデアルを素イデアルという。したがって素イデアル $\ideal P$ については、$\ideal A\cdot\ideal B\equiv0(\ideal P)$、$\ideal A\not\equiv0(\ideal P)$ から常に $\ideal B\equiv0(\ideal P)$ が従う。}

IIIa は $\ideal A=(a)$、$\ideal B=(b)$ という特殊な場合として定義 III を含むので、IIIa に従って準素なイデアルは定義 III に従っても準素である。逆に、$\ideal Q$ が III に従って準素であり、IIIa の仮定 $\ideal A\cdot\ideal B\equiv0(\ideal Q)$ が満たされているとする。このとき、$\ideal A\equiv0(\ideal Q)$ が従うか、または $a\cdot\ideal B\equiv0(\ideal Q)$、$a\not\equiv0(\ideal Q)$ となる量 $a\equiv0(\ideal A)$ が少なくとも一つ存在する。$b_1\ldots b_r$ を $\ideal B$ のイデアル基底とすると、定義 III により、$a\cdot b_i\equiv0(\ideal Q)$ であるから、\[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\] である。したがって $
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r
$ であるから、$\lambda=\varkappa_1+\cdots+\varkappa_r$ とすれば、$\lambda$ 個の量 $b$ の任意の積は $\ideal Q$ で割り切れる。これにより、III に従って準素なイデアルは定義 IIIa を満たす。素イデアル $\ideal P$ の特別な場合には、$a\cdot\ideal B\equiv0(\ideal P)$、したがって任意の $b\equiv0(\ideal B)$ について $a\cdot b\equiv0(\ideal P)$ であり、かつ $a\not\equiv0(\ideal P)$ であることから、$b\equiv0(\ideal P)$、従って $\ideal B\equiv0(\ideal P)$ が従う。こうして二つの定義の同値性が証明された。

準素イデアルと素イデアルとの関係は、$p$ のある冪が $\ideal Q$ で割り切れるという性質をもつ元 $p$ 全体 $\ideal P$ が\emph{素イデアル}をなす、という注意によって得られる。まず、$p_1$ と $p_2$ とともに $a p_1$ および $(p_1-p_2)$ もこの性質をもつので、$\ideal P$ がイデアルであることは明らかである。さらに IIIa の定義で用いたのと同じ基底に関する議論により、$\ideal P^\lambda\equiv0(\ideal Q)$ となる数 $\lambda$ の存在が従う。

いま \[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P),
\] とする。このとき $\ideal P$ の定義により \[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q);
\] であり、したがって $\ideal Q$ の定義により \[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{したがって}\qquad b\equiv0(\ideal P),
\] となる。よって $\ideal P$ は\emph{素イデアルであることが示された}。$\ideal P$ はまた、$\ideal B$ のある冪が $\ideal Q$ で割り切れるという性質をもつすべてのイデアル $\ideal B$ の最大公約数としても定義される。それらの各 $\ideal B$ は定義により $\ideal P$ で割り切れるので、それらの $\ideal B$ の最大公約数 $\ideal D$ も割り切れる。逆に $\ideal P$ 自身がそのようなイデアル $\ideal B$ であり、したがって $\ideal D$ で割り切れる。よって $\ideal P=\ideal D$ である。したがって $\ideal P$ \NFolio{19}{39}は、$\ideal Q$ の約数であり、かつそのある冪が $\ideal Q$ で割り切れる素イデアルである。この性質によって、それは一意に定まる。実際、\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q);
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\] から \[
 \ideal P^\lambda\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P);
\] が従い、素イデアルの性質によって \[
 \ideal P\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}\equiv0(\ideal P);\qquad
 \ideal P=\bar{\ideal P}.
\] となる。まとめると次の通りである。

\textbf{定理 V。} \emph{各準素イデアル $\ideal Q$ に対して、$\ideal Q$ の約数であり、かつそのある冪が $\ideal Q$ で割り切れる素イデアル $\ideal P$ が一つ、かつただ一つ存在する。$\ideal P$ を「随伴素イデアル」と呼ぶ。}\footnote{逆が成り立たないことは、例 $\ideal M=(x^2,xy)$ によって示される。素イデアル $(x)$ はすべての条件を満たすが、$\ideal M$ は準素ではない。} \emph{$\ideal P$ は、$\ideal B$ のある冪が $\ideal Q$ で割り切れるという性質をもつすべてのイデアル $\ideal B$ の最大公約数として定義される。$\varrho$ が $\ideal P^\varrho\equiv0(\ideal Q)$ となる最小の数であるとき、$\varrho$ を $\ideal Q$ の指数という。}\footnote{有理整数、または代数的整数の領域の場合のように、一般には $\ideal P^\varrho=\ideal Q$ が成り立つとは限らない。これは次の例が示す：$\ideal Q=(x^2,y)$；$\ideal P=(x,y)$；$\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$；しかし $\ideal Q\not\equiv0(\ideal P^2)$。したがって $\ideal Q$ は $\ideal P^2$ と異なる。}

次に、準素性と既約性の関係を証明する。

\textbf{定理 VI。} \emph{すべての非準素イデアルは可約である。言い換えれば、すべての既約イデアルは準素である。}\footnote{ここで逆が成り立たないことは、たとえば $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$、$\lambda\ge2$ によって示される。このとき $\ideal Q$ は準素であるが可約である。$\ideal Q$ が準素であることは、$x,y$ における次数 $\lambda$ のすべての冪積を含むことから従う。したがって定数項をもたない任意の多項式について、そのある冪は $\ideal Q$ で割り切れる。一方、$a\cdot b\equiv0(\ideal Q)$ において多項式 $b$ が定数項を含むならば、すべての $\varkappa$ について $b^\varkappa\not\equiv0(\ideal Q)$ であり、$\ideal Q$ の基底多項式が斉次であるため $a\cdot b$ の各斉次成分が $\ideal Q$ で割り切れることから、$a$ は $\ideal Q$ で割り切れなければならない。}

$\ideal K$ を\emph{非準素}イデアルとする。すなわち定義 III により、少なくとも一つの量の対 $a,b$ が存在して \srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{（すべての }\varkappa\text{ について）}.} を満たす。いま二つのイデアル \[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\] を作る。これらは (3) により $\ideal K$ の真の約数であり、また \srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).} を満たす。最小公倍数 $\ideal K_0=[\ideal L_0,\ideal N_0]$ の元 $f$ について、次の二つの場合がある。

\emph{第一の場合}、\[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{すなわち}\qquad f\equiv a_1\cdot b\;(\ideal K)
\] \NFolio{19}{40}から常に \[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\] という表示が従うなら、(4) により $f\equiv0(\ideal K)$ となる。従って $\ideal K_0\equiv0(\ideal K)$ であり、$\ideal K\equiv0(\ideal K_0)$ でもあるから $\ideal K=\ideal K_0$ となり、$\ideal K$ は\emph{可約}である。

\emph{第二の場合}、そのような $l_0$ が存在しない $f\equiv0(\ideal K_0)$ が少なくとも一つある。その $f$ に属する $a_1$ を用いて \[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\] を作る。$a_1\cdot b\equiv0(\ideal L_0)$ なので、(4) により \srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);} となり、$\ideal L_1$ は $\ideal L_0$ の\emph{真の}約数である。

$\ideal K_1=[\ideal L_1,\ideal N_1]$ の元 $f$ についても同じ二つの場合がある。

\emph{第一の場合}、\[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\] から \[
 \text{すなわち}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{ならば常に}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\] となり、従って (4') により $\ideal K=\ideal K_1$ である。

\emph{第二の場合}、少なくとも一つの $f$ についてそのような $l_1$ が存在せず、$\ideal L_2=(\ideal L_1,a_2)$、$\ideal N_2=(\ideal K,b^{2^2})$ を作ることになる。このとき $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$ であり、$\ideal L_2$ は $\ideal L_1$ の\emph{真の}約数である。このように続けて、一般に \[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots;
\] \[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\] と定義する。ここで $a_i$ は、ある $f$ が存在して \[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\] \[
 \text{すなわち}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{しかし}\qquad a_i\not\equiv0(\ideal L_{i-1})
\] となるように定められる。従って一般に $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$ であり、$\ideal N_i$ は (3) により $\ideal K$ の\emph{真の}約数、$\ideal L_i$ は $\ideal L_{i-1}$ の\emph{真の}約数である。有限鎖についての定理 I により、\emph{$\ideal L$ の鎖は有限段で、たとえば $\ideal L_n$ で止まらなければならない}。従ってすべての $f\equiv0(\ideal L_n)$；$f\equiv0(\ideal N_n)$ に対して $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}であり、ここで $l_n\equiv0(\ideal L_n)$ である。よって前の議論により $\ideal K=[\ideal L_n,\ideal N_n]$ となり、\emph{$\ideal K$ が可約であることが示された}。

いま証明したことから、\emph{随伴素イデアルの一意性}が次のように従う。

\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\] を、既約イデアルの最小公倍数としての $\ideal M$ の二つの最短、したがって簡約な表示とし、その個数は定理 IV により一致しているとする。そのとき同じ定理により、そこで現れた中間表示（そこで述べたように添字 $j_i=i$ と置ける） \[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\] も最短表示である。したがって \[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i);
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\] である。定理 VI により既約イデアル $\ideal B_i$ と $\ideal D_i$ は準素であるから、二つの数 $\lambda_i$ と $\mu_i$ が存在して \srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).} となる。$\ideal B_i$ と $\ideal D_i$ の随伴素イデアルをそれぞれ $\ideal P_i$ と $\bar{\ideal P}_i$ とする。すなわち $\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$、$\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$ である。(5) から \[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\] が従い、素イデアルの性質により \[
 \ideal P_i\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i);
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\] となる。したがって次を得る。

\textbf{定理 VII。} \emph{既約イデアルの最小公倍数としてのイデアルの二つの異なる最短表示では、随伴素イデアルが一致する。その中には同じものも現れ得る\footnote{これは、たとえば注 ${}^{19})$ の例 $(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$（ただし $\lambda\ge2$）によって示される。ここで二つの随伴素イデアルはいずれも $(x,y)$ である。} し、どの分解でも同じ回数だけ現れる。したがってイデアル自身は、少なくとも一つの仕方で、一方のイデアル $\ideal B_i$ のある冪が対応づけられた $\ideal D_i$ \NFolio{19}{42}で割り切れ、かつ逆も成り立つように対応づけられる。その個数は定理 IV により一致する。}\footnote{既約イデアルの中に含まれる「孤立」イデアルの一意性については §\,7 を参照。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{極大準素イデアルの最小公倍数としてのイデアルの表示。随伴素イデアルの一意性。}
\end{center}\nopagebreak[4]

\textbf{定義 IV。} \emph{最短表示 $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ は、すべての $\ideal Q$ が準素であり、しかも二つの $\ideal Q$ の最小公倍数がもはや準素でないとき、極大準素イデアルの最小公倍数と呼ばれる。}

そのような表示が少なくとも一つ常に存在することは、$\ideal M$ を既約イデアルの最小公倍数として表示できることから従う。これらのイデアルは準素である。すでに極大準素イデアルによる表示になっているか、または二つのイデアルの最小公倍数が再び準素である。後者の場合にはイデアルの個数が一つ減るので、この手続きを繰り返せば有限段階の後に求める表示に到達する。

この表示は補題 IV により簡約されている。逆に、極大準素イデアルによる任意の簡約表示はこのようにして得られる。これは $\ideal Q$ を既約イデアルに分解することから分かる。

ここで定理 VII から対応する一意性定理を導くため、随伴素イデアルとの関係を調べなければならない。

\textbf{定理 VIII。} \emph{準素イデアル $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ がすべて同じ随伴素イデアル $\ideal P$ をもつならば、それらの最小公倍数 $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ も準素であり、$\ideal P$ を随伴素イデアルにもつ。逆に、$\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ が準素イデアル $\ideal Q$ の簡約表示であるならば、すべての $\ideal N_i$ は準素であり、随伴素イデアルとして $\ideal Q$ の随伴素イデアル $\ideal P$ をもつ。}

第一部の証明では、まず各 $i$ について $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$ から、$\tau$ を指数 $\varrho_i$ の最大値として $\ideal P^\tau\equiv0(\ideal Q)$ も従うことを注意する。$\ideal P$ はまた $\ideal Q$ の約数でもあるから、$\ideal Q$ が準素ならば $\ideal P$ は必然的にその随伴素イデアルである。\[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);\qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{（すべての }k\text{ について）}
\] からは \[
 \ideal B\not\equiv0(\ideal P);
 \quad\text{したがって}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\quad\text{（すべての }k\text{ について）};
\] が従う。よって $\ideal A\equiv0(\ideal N_i)$ であり、したがって $\ideal A\equiv0(\ideal Q)$ である。これにより $\ideal Q$ が準素であり、$\ideal P$ が随伴素イデアルであることが証明された。

逆に、まず \[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\] を\emph{準素}イデアル $\ideal N_i$ による $\ideal Q$ の最短表示とし、$\ideal P_i$ をそれらの随伴素イデアルとする。\[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q);\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\] （表示が最短であるため）から \[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q);\qquad
 \text{または}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\] が従う。$\ideal P_i$ \NFolio{19}{43}は同時に $\ideal Q$ の約数であるから、各 $i$ について $\ideal P_i$ は $\ideal Q$ の随伴素イデアル $\ideal P$ と一致する。

なお、\emph{任意の簡約}表示 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ において $\ideal N_i$ が準素であることを示す必要がある。\footnote{ここで簡約表示が本質的であることは、簡約されていない表示の例 $\ideal Q=[x^2,xy,y^\lambda]=[(x^2,xy,y^2,yz),(x,y^\lambda)]$（ただし $\lambda\ge2$）が示す。このとき $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ は、いま証明したことにより準素ではない。なぜなら後者の表示は準素イデアルによる最短表示であるが、随伴素イデアル $(x,y)$ と $(x,y,z)$ は異なるからである。（$\ideal Q$ は注 ${}^{19})$ により準素である。）} そのため、$\ideal N_i$ をその既約イデアル $\ideal B$ に分解する。こうして得られる\emph{最短}表示 $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$ では、すべてのイデアルが準素であり、いま証明したことにより随伴素イデアルとして $\ideal P$ をもつ。すると上で証明した定理の第一部により、各 $\ideal N_i$ についても同じことが成り立つ。これで\emph{定理} VIII \emph{が完全に証明された}。

\textbf{補足。} ここからさらに、\emph{素イデアルは必ず既約である}ことも従う。実際、簡約表示 $\ideal P=[\ideal N,\ideal L]$ から、定理 VIII により $\ideal N\equiv0(\ideal P)$ が得られる。したがって $\ideal P\equiv0(\ideal N)$ でもあるので $\ideal P=\ideal N$ であり、同様に $\ideal P=\ideal L$ である。$\ideal P$ の既約性は直接にも従う。$\ideal P=[\ideal N,\ideal L]$ ならば、$\ideal N\cdot\ideal L\equiv0(\ideal P)$、$\ideal N\not\equiv0(\ideal P)$、$\ideal L\not\equiv0(\ideal P)$ となり、素イデアルの定義性質に反するからである。

いま \[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\] を、極大準素イデアルの最小公倍数としての $\ideal M$ の二つの簡約表示とする。$\ideal Q$ を既約イデアル $\ideal B$ に分解し、同様に $\bar{\ideal Q}$ を既約イデアル $\ideal D$ に分解すると、$\ideal M$ の既約イデアルの最小公倍数としての二つの簡約表示が得られる。定理 VII により、成分の個数も随伴素イデアルも一致する。定理 VIII により、固定した $\ideal Q_i$ に現れるすべての既約イデアル $\ideal B$ は\emph{同じ随伴素イデアル} $\ideal P_i$ をもつ。一方、$\ideal Q_k$ に随伴する $\ideal P_k$ は必ずこれと異なる。そうでなければ、定理 VIII により、極大準素イデアルによる表示ではなくなるからである。したがって $\ideal Q$ の個数 $\alpha$ は、$\ideal B$ の異なる随伴素イデアル $\ideal P$ の個数に等しい。これらの異なる $\ideal P$ \NFolio{19}{44}が $\ideal Q$ の随伴素イデアルをなす。$\bar{\ideal Q}$ についても、その $\ideal D$ への分解に関して同じことが成り立つ。よって定理 VII は、\emph{$\ideal Q$ と $\bar{\ideal Q}$ の個数の一致}と、\emph{それらの随伴素イデアルの一致}を与える。同時に、節のはじめに述べた、既約イデアルを極大準素イデアルにまとめる操作は、同じ随伴素イデアルをもつものすべて、そしてそれらだけをまとめることからなることが分かる。さらに定理 VIII は、極大準素イデアルの既約性の性質を示す。すなわち、それらは極大準素イデアルの最小公倍数としての簡約表示をもたない。

まとめると次の通りである。

\textbf{定理 IX。} \emph{極大準素イデアルの最小公倍数としてのイデアルの二つの簡約表示では、成分の個数と、互いにすべて異なる随伴素イデアルが一致する。言い換えれば、各 $\ideal Q$ には、$\ideal Q$ のある冪が $\bar{\ideal Q}$ で割り切れ、かつ逆も成り立つような $\bar{\ideal Q}$ を一つ、かつただ一つ対応させることができる。}\footnote{異なる表示の例は、定理 II の注 ${}^{12})$ に与えたもの、すなわち任意の $\mu$ について $(x^2,xy)=[(x),(x^2,\mu x+y)]$ である。随伴素イデアル $\ideal P_1=(x)$ と $\ideal P_2=(x,y)$ は異なるので、これらは極大準素イデアルである。--「孤立」極大準素イデアルの一意性については §\,7 を参照。} \emph{$\ideal Q$ と $\bar{\ideal Q}$ は、極大準素イデアルへの分解に関して既約性の性質をもつ。}

\textbf{補足。} 定理 IX は、簡約表示の代わりに\emph{最短}表示だけを仮定した場合にも本質的に有効であることに注意する。たとえば $
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
$ が $\ideal Q_i^*$ に関して簡約されており、$\ideal Q_i^*$ が $\ideal Q_i$ の真の約数であり、$\ideal L_i$ が $\ideal Q_i$ の補元であるとする。このとき補題 IV により $
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)];
$ であり、この表示は $\ideal Q_i^*$ に関して簡約されている。定理 VIII により（定理を適用する際に必要なら $(\ideal L_i,\ideal Q_i)$ を真の約数で置き換える）、$\ideal Q_i^*$ は準素であり、$\ideal Q_i$ と同じ随伴素イデアル $\ideal P_i$ をもつ。手続きを続けると、そのような各表示に対して、成分の個数と随伴素イデアルが一致するように、極大準素イデアルによる簡約表示を対応させることができる。\emph{したがって、最短表示の場合にも、二つの異なる表示では成分の個数と随伴素イデアルが一致する。}

このようにして\emph{一意に}定義される、互いに異なる随伴素イデアルを、簡単に「\emph{$\ideal M$ の随伴素イデアル}」と呼ぶことにする。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{相対的に素な意味で既約なイデアルの最小公倍数としてのイデアルの一意表示。}
\end{center}\nopagebreak[4]

\textbf{定義 V.} \emph{イデアル $\ideal R$ が $\ideal S$ に対して相対的に素であるとは、$\ideal T\cdot\ideal R\equiv0(\ideal S)$ から必ず $\ideal T\equiv0(\ideal S)$ が従うことをいう。$\ideal R$ が $\ideal S$ に対して相対的に素であり、かつ $\ideal S$ も $\ideal R$ に対して相対的に素であるならば、$\ideal R$ と $\ideal S$ は互いに相対的に素であるという。}\footnote{相対的に素であるという条件は対称的でない。例えば、$\ideal R=(x^2,y)$ は $\ideal S=(x)$ に対して相対的に素である。しかし $\ideal S$ は $\ideal R$ に対して相対的に素でない。実際、$\ideal S^2\equiv0(\ideal R)$ であるが、$\ideal T=\ideal S\not\equiv0(\ideal R)$ である。} \emph{イデアルが相対的に素な意味で既約であるとは、互いに相対的に素な真の約数の最小公倍数として表せないことをいう。}

特に、$\ideal T$ の代わりに、$\ideal T\cdot\ideal R\equiv0(\ideal S)$ となるすべての $\ideal T$ \NFolio{19}{45}の最大公約数 $\ideal T_0$ を取るならば、やはり $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ かつ $\ideal S\equiv0(\ideal T_0)$ である。したがって、$\ideal R$ が $\ideal S$ に対して相対的に素であるとき $\ideal T_0=\ideal S$ であり、$\ideal R$ が $\ideal S$ に対して相対的に素でないとき $\ideal T_0$ は $\ideal S$ の真の約数である。\footnote{このように定義される $\ideal T_0$ は、Lasker の「剰余加群」と一致する。また、イデアルの代わりに数の加群へ拡張すると、Dedekind の二つの加群の「商」と一致する。Lasker, 前掲論文, 49 頁; Dedekind (Zahlentheorie), 504 頁.}

一意性の証明は次に基づく。

\textbf{定理 X.} \emph{1. $\ideal R$ がイデアル $\ideal S_1\ldots\ideal S_\lambda$ のそれぞれに対して相対的に素であるならば、$\ideal R$ はそれらの最小公倍数 $\ideal S$ に対しても相対的に素である。}

\emph{2. イデアル $\ideal S_1,
\ldots\ideal S_\lambda$ が $\ideal R$ に対して相対的に素であるならば、それらの最小公倍数 $\ideal S$ も $\ideal R$ に対して相対的に素である。}

\emph{3. $\ideal R$ が $\ideal S$ に対して相対的に素であり、$\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ が $\ideal S$ の簡約表示であるならば、$\ideal R$ は各 $\ideal S_i$ に対しても相対的に素である。}

\emph{4. $\ideal S$ が $\ideal R$ に対して相対的に素であるならば、$\ideal S$ の任意の約数 $\ideal S_i$ も $\ideal R$ に対して相対的に素である。}

1. $\ideal T\cdot\ideal R\equiv0(\ideal S)$ は必ず $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$ を与えるから、仮定により $\ideal T\equiv0(\ideal S_i)$ であり、したがって $\ideal T\equiv0(\ideal S)$ である。

2. 次のように置く。\[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda];
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots;
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda
\] $\ideal T\cdot\ideal S\equiv0(\ideal R)$ から $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$ が従う。よって、仮定により $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$ である。これから再び $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$ が従い、仮定により $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$ となり、最後に $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$ が得られる。したがって $\ideal T\equiv0(\ideal R)$ である。

3. $\ideal C_i$ を $\ideal S_i$ の補元とする。$\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$ と $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$ から、$[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$ が従う。\par もし $\ideal T_0$ が $\ideal S_i$ の真の約数であれば、$\ideal S=[\ideal S_i,\ideal C_i]$ は簡約されているから、$[\ideal T_0,
\ideal C_i]$ は $\ideal S$ の真の約数となり、仮定に反する。

4. $\ideal T_0$ \NFolio{19}{46}が $\ideal R$ の真の約数であるとして、$\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$ からは $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$ も従う。したがって $\ideal T_0$ は $\ideal R$ の真の約数となり、仮定に反する。

定義 V は特に、任意のイデアルが $\Sigma$ の全要素から成る単位イデアル $\ideal O$ に対して相対的に素であることを示す。\footnote{$\ideal O$ が単位の役割を果たすのは、可除性および最小公倍数に関してだけであり、積の形成に関してではない。例えば、定数項をもたない $x$ の整係数多項式全体の領域では $\ideal O=(x)$ であり、偶数全体の領域では $\ideal O=(2)$ である。} ただし、以下の定理は $\ideal O$ と異なるイデアルにだけ適用される。

いま証明した定理 X から、まず次が得られる。

\textbf{補題 V.} \emph{互いに相対的に素で、かつ $\ideal O$ と異なるイデアルたちの最小公倍数としてのイデアルの任意の表示は簡約されている。}

このような表示を \[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,\ideal L_i]
\] とする。定理 X, 2 により、$\ideal L_i$ も $\ideal R_i$ に対して相対的に素である。したがって $\ideal R_i$ は $\ideal L_i$ を割り切ることができず、この表示は最短である。実際、$\ideal L_i\equiv0(\ideal R_i)$ であり、$\ideal L_i$ が $\ideal R_i$ に対して相対的に素であれば、$\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$ から $\ideal O\equiv0(\ideal R_i)$ が従い、したがって $\ideal R_i=\ideal O$ となるが、これは仮定に反する。

もしここで $\ideal R_i$ を真の約数 $\ideal R_i^*$ で置き換えられるならば、補題 II により $\ideal R_i$ は可約であり、\[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,\ideal L_i)].
\] となる。必要ならば $(\ideal R_i,\ideal L_i)$ を真の約数 $(\ideal R_i,\ideal L_i)^*$ で置き換え、同様に $\ideal R_i^*$ も真の約数で置き換えて、$\ideal R_i$ の簡約表示が得られるようにする。このとき定理 X, 3 は、$\ideal L_i$ が $(\ideal R_i,\ideal L_i)^*$ に対しても相対的に素であることを示す。またこのイデアルは、もとの表示が最短であったから、$\ideal O$ とは異なる。しかし $(\ideal R_i,\ideal L_i)^*$ は $(\ideal R_i,\ideal L_i)$ を割り切り、$(\ideal R_i,\ideal L_i)$ は $\ideal L_i$ を割り切るので、矛盾が生じる。

定理 X はさらに、随伴素イデアルとの関係を仲介する次の定理を与える。

\textbf{定理 XI.} \emph{$\ideal R$ が $\ideal S$ に対して相対的に素であり、かつ $\ideal S$ が $\ideal O$ と異なるならば、$\ideal R$ の随伴素イデアル\footnote{$\ideal R$ の随伴素イデアルは §\,5 の終わりで定義された。} で $\ideal S$ の随伴素イデアルによって割り切れるものは存在しない。逆に、そのような割り切り関係が一つも存在しなければ、$\ideal R$ は $\ideal S$ に対して相対的に素であり、もちろん $\ideal S$ は $\ideal O$ と異なる。}

\[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],\qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\] を、$\ideal R$ と $\ideal S$ の極大準素イデアルによる簡約表示とし、$\ideal P_1
\ldots\ideal P_\alpha$ および $\ideal P_1^*
\ldots\ideal P_\beta^*$ をそれらの随伴素イデアルとする。主張を次の形で証明する。すなわち、ある $\ideal P$ がある $\ideal P^*$ で割り切れるならば、$\ideal R$ は $\ideal S$ に対して相対的に素ではあり得ず、また逆も成り立つ。

そこで $\ideal P_\mu\equiv0(\ideal P_\nu^*)$ と仮定する。このとき $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$ でもあり、$\ideal P_\nu^*$ の定義により、これは $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$ を与える。したがって $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$ である。$\ideal R^\tau$ を、$\ideal Q_\nu^*$ で割り切れる $\ideal R$ の最小冪とする。$\tau=1$ ならば $\ideal R$ は $\ideal Q_\nu^*$ で割り切れる。しかし仮定により $\ideal S$ は $\ideal O$ と異なるから、$\ideal R$ は $\ideal Q_\nu^*$ に対して相対的に素でない。$\tau\ge2$ ならば、$\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$ である一方、$\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$ であるから、やはり $\ideal R$ は $\ideal Q_\nu^*$ に対して相対的に素でない。\footnote{$\ideal R^0$ は定義されていない。なぜなら、$\Sigma$ が単位元を含むとは限らないからである。したがって $\tau=1$ の場合を先に扱わなければならなかった。$\Sigma$ が単位元をもつ場合にも、$\ideal S$ に関する仮定により $\tau=0$ の場合は排除される。} どちらの場合にも、定理 X, 3 によって $\ideal R$ は $\ideal S$ に対して相対的に素でないことが従う。

逆に、$\ideal R$ \NFolio{19}{47}が $\ideal S$ に対して相対的に素でないならば、定理 X, 1 により、$\ideal R$ も少なくとも一つの $\ideal Q_\nu^*$ に対して相対的に素でない。したがって \[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*);
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\] であり、$\ideal Q_\nu^*$ は準素であるから、\[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{したがってまた}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\] となる。随伴素イデアルについては、これは \[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*);
\] を意味し、したがって素イデアルの性質により、$\ideal P_\nu^*$ は少なくとも一つの $\ideal P$ を割り切る。これで定理 XI が証明された。

定理 X と定理 XI は、相対的に素な意味で既約なイデアルへの分解の存在\footnote{分解の存在は、§\,2 における有限個の既約イデアルへの分解の存在証明と完全に類似して、直接に証明することもできる。} と一意性を次のように与える。

$\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ を $\ideal M$ の極大準素イデアルによる簡約表示（または少なくとも最短表示）とし、$\ideal P_1,
\ldots,\ideal P_\alpha$ を随伴素イデアルとする。これらの $\ideal P$ を、ある群のイデアルが別の群のイデアルによって割り切れないように、しかも一つの群を、この性質をともにもつ二つの部分群に分けられないように、群にまとめる。

このような群分けを構成するには、定義上、一つの群 $G$ は、各イデアル $\ideal P$ とともに、$\ideal P_1,
\ldots,\ideal P_\alpha$ の中に現れるそのすべての約数および倍数（すなわち $\ideal P$ で割り切れるもの）を含まなければならないことに注意する。例えば、$\ideal P^{(i_1)}$ を $\ideal P$ のすべての倍数、$\ideal P_{j_1}^{(i_1)}$ を $\ideal P^{(i_1)}$ のすべての約数、$\ideal P_{j_1}^{(i_1 i_2)}$ を $\ideal P_{j_1}^{(i_1)}$ のすべての倍数、等々とする。一般に $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ を $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ のすべての倍数、$\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ を $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ のすべての約数とする。全体で有限個のイデアル $\ideal P$ しか問題にならないので、この手続きは有限回の後に止まらなければならない。すなわち、先行するすべてのものと異なるイデアルをもはや与えない。こうして得られるイデアル $\ideal P$ の全体は、実際に求める性質をもつ群 $G$ をなす。

実際、定義により、$G$ は各 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ とともにそのすべての倍数 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ も、各 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ とともにそのすべての約数 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ も含む。その中には $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ のすべての約数も含まれており、一方 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ の倍数はそれ自身再び $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ である。したがって $G$ \NFolio{19}{48}に含まれないイデアルは、$G$ に含まれるイデアルの約数にも倍数にもなり得ない。

$G$ は既約性条件も満たす。実際、二つの部分群 $G^{(1)}$ と $G^{(2)}$ への分割があり、$G^{(1)}$ がたとえば $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$（または $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$）を含むとすると、それに先行するすべてのイデアルも含む。これらは交互に倍数と約数（または約数と倍数）だからである。したがって $\ideal P$ も、よって群 $G$ 全体も含む。$G$ に含まれないイデアルについても同様に進めれば、すべての $\ideal P$ の群分け $G_1
\ldots G_\sigma$ が得られ、これは求める性質をもつ。このような群分けは一意である。実際、$G'_1
\ldots G'_\tau$ を第二の群分けとし、$\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$（または $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$）を $G'_i$ の元とすれば、上に述べたことにより $G'_i$ は群 $G$ 全体を含み、したがって既約性の性質により $G$ と一致する。

さて $\ideal P_{i\mu}$（$\mu$ は $1$ から $\lambda_i$ まで動く）を、一つの群 $G_i$ にまとめられたイデアル $\ideal P$ とする。$\ideal P$ はすべて互いに異なるから、最短表示に対応する準素イデアル $\ideal Q_{i\mu}$ は一意に定まる。\[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{とすれば}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma];
\] と置き、これによって $\ideal M$ の、相対的に素な意味で既約なイデアルへの分解が得られていることを示す。まず注意すべきことに、$\ideal R_i=[\ideal Q_{i_1}\cdots\ideal Q_{i\lambda_i}]$ が最短表示にすぎないときにも定理 XI は適用できる。定理 IX への補足により、随伴素イデアルはそれだけですでに一意に定まっているからである。さて、$\ideal R_i$ の随伴素イデアル $\ideal P_{i\mu}$ で $\ideal R_j$ の随伴素イデアル $\ideal P_{j\nu}$ により割り切れるものはなく、逆もまた同様であるから、定理 XI により $\ideal R_i$ と $\ideal R_j$ は互いに相対的に素である。また、各 $\ideal R_i$ は、群 $G_i$ の既約性の性質により、定理 XI から相対的に素な意味で既約である。可約の場合には、つねに $\ideal O$ と異なるイデアルが問題になるからである。さらに補題 V により、もともと $\ideal Q$ による最短表示から出発しただけであっても、これは簡約表示である。逆に、定理 XI により、相対的に素な意味で既約なイデアルへの任意の分解は、上に述べた $\ideal P_{i\mu}$ の群分けに導く。

いま \[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\] を、$\ideal M$ の相対的に素な意味で既約なイデアルによる第二の表示とする。これは補題 V により簡約されている。$\bar{\ideal R}$ を極大準素イデアルに分解すれば分かるように、随伴素イデアルは一致するから、これらの素イデアルの群分けも（その一意性は上で証明した）一致する。したがって $\tau=\sigma$ となり、記号は $\ideal R_i,
\bar{\ideal R}_i$ \NFolio{19}{49}が同じ群に属するように選ぶことができる。そこで \[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\] を、イデアルと補元による表示とする。このとき $\bar{\ideal R}_i$ は $\ideal R_i$ と同じ群に対応するから、定理 XI により $\ideal L_i$ も $\bar{\ideal R}_i$ に対して相対的に素であり、$\bar{\ideal L}_i$ は $\ideal R_i$ に対して相対的に素である。\[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\] であるから、\[
 \ideal R_i\equiv0(\bar{\ideal R}_i);
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i);
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\] が得られる。以上により次が証明された。

\textbf{定理 XII.} \emph{任意のイデアルは、有限個の、互いに相対的に素で、かつ相対的に素な意味で既約なイデアルの最小公倍数として、一意に表すことができる。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{孤立イデアルの一意性。}
\end{center}\nopagebreak[4]

\textbf{定義 VI.} \emph{最短表示 $\ideal M=[\ideal R,\ideal L]$ が $\ideal L$ に関して簡約されているとする。$\ideal R$ の随伴素イデアルで $\ideal L$ の随伴素イデアルを割り切るものが一つもないとき、言いかえれば $\ideal L$ が $\ideal R$ に対して相対的に素であるとき、$\ideal R$ を孤立イデアルという。}

すると、表示 $\ideal M=[\ideal R,\ideal L]$ は補題 V における表示 $\ideal M=[\ideal R_i,\ideal L_i]$ の条件を満たし、補題 V は次を証明する。

\textbf{補題 VI.} \emph{$\ideal R$ が、$\ideal L$ に関して簡約された最短表示 $\ideal M=[\ideal R,\ideal L]$ の孤立イデアルであるならば、この表示は $\ideal R$ に関しても簡約されている。}

したがって孤立イデアルの場合には簡約表示が問題になるので、$\ideal R$ および $\ideal L$ を既約イデアルへ分解したときに生じる随伴素イデアルは、対応する $\ideal M$ の分解に現れる、一意に定まる随伴素イデアルを互いに補い合う。したがって、$\ideal R$ の既約イデアルへの分解に属する素イデアルで、$\ideal M$ の対応する分解に属する残りの素イデアルを割り切るものはない。逆に、この条件が満たされ、かつ $\ideal R$ が少なくとも一つの表示 $\ideal M=[\ideal R,\ideal L]$ において $\ideal R$ に関して簡約された形で現れ、したがって簡約表示 $\ideal M=[\ideal R,\ideal L^*]$ にも現れるならば、定義 VI により $\ideal R$ は孤立している。このことは、特定の補元 $\ideal L$ に依存しない次の定義を与える。

\textbf{定義 VIa.} \emph{$\ideal R$ が孤立イデアルであるとは、$\ideal R$ の既約イデアルへの分解に属する素イデアルが、$\ideal M$ の対応する分解に属する残りの素イデアルを割り切らず、かつ $\ideal R$ が、$\ideal R$ に関して簡約された少なくとも一つの表示 $\ideal M=[\ideal R,\ideal L]$ に現れることをいう。}\footnote{通常の随伴素イデアル（§\,5 の終わり）を導入するならば、$\ideal L$ の随伴素イデアルがすべて $\ideal R$ のそれらと異なるという特別な条件を付け加えなければならない。定義 VIa によれば、もはや補元に関して表示が簡約されていると仮定する必要はない。}

\[
 \ideal M=[\ideal R,\ideal L]=[\bar{\ideal R},\bar{\ideal L}]
\] を、孤立イデアル $\ideal R$ および $\bar{\ideal R}$ と補元 $\ideal L$ \NFolio{19}{50}および $\bar{\ideal L}$ による $\ideal M$ の二つの表示とし、$\ideal R$ と $\bar{\ideal R}$ の随伴素イデアルが一致しているとする。$\ideal L$ と $\bar{\ideal L}$ を約数 $\ideal L^*$ と $\bar{\ideal L}^{*}$ で置き換えて、表示が簡約されるようにする。すると $\ideal L^*$ と $\bar{\ideal L}^{*}$ の随伴素イデアルも一致する。定理 XI により、$\ideal L^*$ は $\bar{\ideal R}$ に対して相対的に素であり、$\bar{\ideal L}^{*}$ は $\ideal R$ に対して相対的に素である。\[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\] であるから、\[
 \ideal R\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\equiv0(\ideal R);
 \qquad
 \ideal R=\bar{\ideal R};
\] を得る。したがって、孤立イデアルはその随伴素イデアルによって一意に決定される。これは既約イデアルへの分解、あるいは極大準素イデアルへの分解についての定理 VII と IX を精密化するものであり、定理 IX への補足により、最短表示を仮定するだけで足りる。まとめると次のようになる。

\textbf{定理 XIII.} \emph{イデアルを既約イデアル、あるいは極大準素イデアルの最小公倍数として表す任意の最短表示において、孤立した既約イデアル、あるいは孤立した極大準素イデアルは一意に定まる。曖昧さは、非孤立の既約イデアル、あるいは非孤立の極大準素イデアルだけに関わる。}\footnote{多項式からなるイデアルについては、極大準素イデアルへの分解の場合に、この定理はすでに Macaulay によって証明なしに述べられていた。彼の孤立準素イデアルおよび非孤立（imbedded）準素イデアルの定義は、以下で与えるものの非有理的な形と見ることができる。} \emph{一般に、孤立イデアルはその随伴素イデアルによって一意に決定される。}

このような既約イデアル、あるいは極大準素イデアルによる最短表示において、イデアル $\ideal B_i$、あるいは $\ideal Q_j$ が非孤立であるならば、定義により、その補元 $\ideal A_i$、あるいは $\ideal L_j$ は $\ideal P_i$、あるいは $\ideal P_j$ で割り切れる。したがって \[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{またはそれぞれ} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\] 逆に、これらの関係が成り立つならば、$\ideal P_i$、あるいは $\ideal P_j$ は補元の少なくとも一つの随伴素イデアルを割り切り、したがって定理 IX への補足により、$\ideal L_j^*$ に関して簡約された表示を与える $\ideal L_j$ の約数 $\ideal L_j^*$ の一つの随伴素イデアルをも割り切る。したがって $\ideal B_i$、あるいは $\ideal Q_j$ は非孤立である。特に、$\ideal M$ \NFolio{19}{51}の分解において随伴素イデアルが複数回現れる既約イデアル $\ideal B_i$ は、常に非孤立である。\emph{非孤立準素イデアルは、したがって、任意の補元のある冪がそれによって割り切れるという事実によっても特徴づけられる。孤立準素イデアルは、それが起こり得ないという事実によって特徴づけられる。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{互いに素な意味で既約なイデアルの積としてのイデアルの一意表示。}
\end{center}\nopagebreak[4]

基礎に置かれた環領域 $\Sigma$ が単位元をもつ、すなわち $\Sigma$ のすべての元に対して $\varepsilon\cdot a=a$ となる元 $\varepsilon$ をもつとき\footnote{乗法は可換であるから、よく知られているように $\Sigma$ は高々一つの単位元しかもち得ない。実際、二つの単位元 $\varepsilon_1$ と $\varepsilon_2$ に対しては、$\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$ である。}、互いに素なイデアルを次のように定義できる。

\textbf{定義 VIII.} \emph{二つのイデアル $\ideal R$ と $\ideal S$ は、それらの最大公約数が $\Sigma$ \protect\Example{16}の全要素から成る単位イデアル $\ideal O=(\varepsilon)$ であるとき、互いに素であるという。イデアルが互いに素な意味で既約であるとは、二つずつ互いに素なイデアルの最小公倍数として表せないことをいう。}

二つの互いに素なイデアルは、常に互いに相対的に素であることに注意する。定義により、$\varepsilon=r+s$ となる元 $r\equiv0(\ideal R)$ と $s\equiv0(\ideal S)$ が存在する。$\ideal T\cdot\ideal R\equiv0(\ideal S)$ から $\ideal T\cdot r\equiv0(\ideal S)$ が従い、したがって $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$ である。同様に、$\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ から $\bar{\ideal T}\equiv0(\ideal R)$ が従う。\footnote{逆は成り立たない。例えば、$\ideal R=(x)$ と $\ideal S=(y)$ は互いに相対的に素であるが、互いに素ではない。} したがって補題 V により、二つずつ互いに素なイデアルによる任意の表示も簡約されている。

一意性の証明は定理 X の類似に基づく。

\textbf{定理 XIV.} \emph{$\ideal R$ がイデアル $\ideal S_1
\ldots\ideal S_\lambda$ のそれぞれと互いに素であるならば、$\ideal R$ は $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$ とも互いに素である。逆に、$\ideal R$ と $\ideal S$ が互いに素であるならば、$\ideal R$ は各 $\ideal S_j$ と互いに素である。$\ideal R=[\ideal R_1\ldots\ideal R_\mu]$ であり、すべての $\ideal R_i$ がすべての $\ideal S_j$ と互いに素であるならば、$\ideal R$ と $\ideal S$ は互いに素である。ここでも逆が成り立つ。}

実際、$\ideal R$ が各 $\ideal S_j$ と互いに素であるならば、次を満たす元 $s_j$ が存在する。\[
 s_j\equiv0(\ideal S_j);
 \qquad
 s_j\equiv\varepsilon(\ideal R)
\] したがって \[
 s_1\cdot s_2\cdots s_\lambda\equiv0(\ideal S);
 \qquad
 s_1\cdot s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,\ideal S)=(\varepsilon).
\] $(\ideal R,\ideal S)$ \NFolio{19}{52}は各 $(\ideal R,\ideal S_j)$ で割り切れるから、逆も従う。同じ推論を繰り返し適用すれば第二部が得られる。すなわち、固定した $i$ について $\ideal R_i$ が $\ideal S_1,
\ldots,\ideal S_\lambda$ と互いに素であるならば、$\ideal R_i$ は $\ideal S$ と互いに素である。これがすべての $i$ について成り立つならば、互いに素であるという概念は相互的であるから、$\ideal S$ は $\ideal R$ と互いに素である。逆に、$\ideal R$ と $\ideal S$ が互いに素であれば、$\ideal S$ は $\ideal R_i$ と互いに素であり、したがって $\ideal R_i$ は $\ideal S_j$ と互いに素である。

互いに素な意味で既約なイデアルへの分解の存在と一意性\footnote{分解の存在は、ふたたび §\,2 と同様に直接証明できる。一意性の証明も直接に実行できる（序論で Schmeidler および Noether--Schmeidler について述べたことを参照）。ここで与える証明は、互いに素な意味で既約なイデアルの構造についての洞察も与える。} の証明は、相対的に素なイデアルの場合の対応する証明と同じく、一意な群分けの問題に帰着する。しかし、$\ideal M$ の相対的に素な意味で既約なイデアル $\ideal R_1,
\ldots,\ideal R_\sigma$ は定理 XII によって一意に定義されているので、ここでは随伴素イデアルへ戻る必要はない。

$\ideal M$ の一意に定義された相対的に素な意味で既約なイデアル $\ideal R_1,
\ldots,\ideal R_\sigma$ を群にまとめる。ただし、\emph{一つの群の任意のイデアルは、他のどの群の任意のイデアルとも互いに素であり、一方で一つの群は、一方の部分群の任意のイデアルが他方の部分群の任意のイデアルと互いに素であるような二つの部分群には分けられない}ようにする。このような群分けは次のように得られる。定義により、一つの群 $G$ は各イデアル $\ideal R$ とともに、$\ideal R$ と互いに素でないすべてのイデアルを含まなければならない。それらを $\ideal R_{i_1}$ とする。これらと互いに素でないイデアルを $\ideal R_{i_1i_2}$ とする。一般に、$\ideal R_{i_1\ldots i_\lambda}$ を $\ideal R_{i_1\ldots i_{\lambda-1}}$ と互いに素でないイデアルとする。全体で有限個のイデアルしか問題にならないので、この手続きは有限回の後に止まらなければならない。すなわち、先行するすべてのものと異なるイデアルをもはや与えない。こうして得られるイデアルの全体は、求める性質をもつ群 $G$ をなす。実際、$G$ に含まれないすべてのイデアルは、$G$ の構成により、$G$ に含まれるすべてのイデアルと互いに素である。さらに二つの部分群 $G^{(1)}$ と $G^{(2)}$ への分割があり、例えば $\ideal R_{i_1\ldots i_\lambda}$ が $G^{(1)}$ の元であるとする。互いに素であるという性質は相互的であるから、$G^{(1)}$ は $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$ も含まなければならず、したがって $\ideal R$ も、ひいては群 $G$ 全体も含まなければならない。これにより既約性が証明される。$G$ に含まれない群についても同様に進めると、すべての $\ideal R$ の群分け $G_1,
\ldots G_\tau$ が得られる。

\NFolio{19}{53}この群分けは一意である。$G'_1,
\ldots G'_{\tau'}$ が第二の群分けであり、$\ideal R_{i_1\ldots i_\lambda}$ が $G'_i$ の元であるとする。このとき $G'_i$ は $\ideal R$ を含み、したがって $G_1$ を含む。そして既約性条件により、$G_1$ と異なる元を含むことはできない。ゆえに $G'_i$ は $G_1$ に等しい。

$\ideal T_i$ を、群 $G_i$ にまとめられたイデアル $\ideal R$ の最小公倍数とする。\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\] が $\ideal M$ の互いに素な意味で既約なイデアルによる表示であることを示す。まず $\ideal T$ を $\ideal R$ に分解すれば、$[\ideal T_1\cdots\ideal T_\tau]$ が本当に $\ideal M$ を表すことが分かる。定理 XIV により $\ideal T$ は二つずつ互いに素であり、各 $\ideal T$ は互いに素な意味で既約である。これで、そのような表示の存在が証明された。

一意性について、$\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ をこの型の第二の表示とする。$\bar{\ideal T}$ を相対的に素な意味で既約なイデアル $\ideal R$ に分解すると、定理 XIV は、異なる $\bar{\ideal T}$ に現れるイデアル $\ideal R$ が互いに素であり、したがって互いに相対的に素でもあることを示す。ゆえにそれらは、$\ideal M$ の一意に定義された相対的に素な意味で既約なイデアル $\ideal R$ と一致する。またイデアル $\bar{\ideal T}_i$ は、定理 XIV により、述べた性質をもつ $\ideal R$ の群分け $G'_i$ を誘導する。この群分けは一意であり、各 $\bar{\ideal T}_i$ は群 $G'_i=G_i$ によって一意に定まるから、$\bar{\ideal T}_i=\ideal T_i$ である。一意性が証明された。

二つずつ互いに素なイデアルについては、最小公倍数はさらに積に等しい。実際、定理 XIV により、$\ideal M=[\ideal T_1\cdots\ideal T_\tau]$ のとき、補元 $\ideal L_i$ も $\ideal T_i$ と互いに素である。したがって元 \[
 t_i\equiv0(\ideal T_i);
 \qquad
 l_i\equiv0(\ideal L_i);
 \qquad
 \varepsilon=t_i+l_i.
\] が存在する。$f\equiv0(\ideal T_i)$ および $f\equiv0(\ideal L_i)$ から \[
 f=f\varepsilon=ft_i+fl_i
 \quad\text{したがってまた}\quad
 f\equiv0(\ideal L_i\cdot\ideal T_i).
\] が従う。逆に $\ideal L_i\cdot\ideal T_i$ は $[\ideal L_i,\ideal T_i]$ で割り切れるから、$[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$ である。この手続きを $\ideal L_i$ に対して続けると \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\] を得る。したがって次が成り立つ。

\textbf{定理 XV.} \emph{任意のイデアルは、有限個の二つずつ互いに素で、かつ互いに素な意味で既約なイデアルの積として、一意に表すことができる。}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{研究の加群への拡張。既約加群への分解における成分数の一致。}
\end{center}\nopagebreak[4]

\NFolio{19}{54}ここで、準素イデアルや素イデアルではなく\emph{既約}イデアルに関わる最初の三つの節の内容が、より弱い仮定のもとでも成り立つことを示す。これらの節は乗法の可換律を用いず、イデアルが加群であるという性質だけを用いる。したがって、それらは、これから定義する非可換領域に関する加群についても成り立つ。加群の定義は、次の性質をもつ\emph{二重領域 $(\Sigma,T)$} に基づける。

\emph{$\Sigma$ は抽象的に定義された非可換環である}。すなわち、$\Sigma$ は元 $a,b,c,\ldots$ の系であって、そこには環の加法 $(\#)$ と環の乗法 $(\times)$ という二つの結合が定義されており、§\,1 に述べた法則のうち環乗法の可換律 4 を除くものを満たす。

$T$ は元 $\alpha,\beta,\gamma,\ldots$ の系であり、$\Sigma$ と関連してやはり二つの結合が定義されている。一つは\emph{加法}であり、任意の二元 $\alpha,\beta$ から一意な第三の元 $\alpha+\beta$ を作る。もう一つは、\emph{$T$ の元 $\alpha$ に $\Sigma$ の元 $c$ を掛ける乗法}であり、$T$ の元 $c\cdot\alpha$ を一意に作る。\footnote{したがって、ここで扱っているのは「右側」乗法、「右側」領域 $T$、したがって「右側」加群およびイデアルである。もし $T$ を左側乗法 $\alpha\cdot c$ に基づけるならば、左側加群および左側イデアルの対応する理論が得られる。この場合、$M$ は $\alpha$ とともに $\alpha\cdot c$ を含む。結合律は $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$ の形をとる。}

これらの結合について、次の法則が成り立つ。
\begin{enumerate}
\item 加法の結合律：$(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$。
\item 加法の可換律：$\alpha+\beta=\beta+\alpha$。
\item 制限のない一意な減法の法則：方程式 $\alpha+\xi=\beta$ を満たす元 $\xi$ が $T$ の中にただ一つ存在する（$\xi=\beta-\alpha$ と書く）。
\item 乗法の結合律：$a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$。
\item 分配律：\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
これらの条件から、よく知られているように、零元の存在と、減法と乗法の組合せに対する分配律 \[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta;
\] も従う。ただし $(\dot{-})$ は $\Sigma$ における減法を表す。\emph{$\Sigma$ が単位元 $\varepsilon$ を含むならば、$T$ の任意の元 $\alpha$ に対して $\varepsilon\cdot\alpha=\alpha$ が成り立つべきものとする。}

$(\Sigma,T)$ \NFolio{19}{55}における加群 $M$ とは、$T$ の元の系であって次の二条件を満たすものをいう。
\begin{enumerate}
\item \emph{$M$ は、$\alpha$ とともに $c\cdot\alpha$ も含む。ただし $c$ は $\Sigma$ の任意の元である。}
\item \emph{$M$ は、$\alpha$ と $\beta$ とともに差 $\alpha-\beta$ も含む}。したがって $\alpha$ とともに任意の整数 $n$ に対して $n\alpha$ も含む。\footnote{整数はここでも環の元ではなく、略記記号として理解される。}
\end{enumerate}
この定義により、\emph{$T$ 自身が $(\Sigma,T)$ における加群をなす}。特に、領域 $T$ とそこで定められた結合が、領域 $\Sigma$ とそこで成り立つ結合と一致するならば、加群 $M$ は $\Sigma$ における右イデアル $\ideal M$ になる。さらに $\Sigma$ が可換であると仮定すれば、通常のイデアル概念が得られ、それは加群概念の特殊な場合である。\footnote{加群の最も簡単な例は整数係数線型形式の加群である。この場合、$\Sigma$ は有理整数全体から成り、$T$ は整数係数線型形式全体から成る。もう少し一般の加群は、$\Sigma$ と $T$ において有理整数の代わりに代数的整数、あるいは例えば偶整数全体を取れば得られる。線型形式の代わりに各係数複合体を一つの元と見なせば、$\Sigma$ と $T$ における結合は実際には異なる。非可換多項式環領域におけるイデアルは Noether--Schmeidler の共同論文の対象である。他の特殊な非可換領域におけるイデアルは、四元数の数論に関する Hurwitz の講義（Berlin, Springer 1919）およびそこに引用された Du Pasquier の諸論文で扱われている。}

加群については、§\,1 のすべての定義がそのまま有効である。したがって、$\alpha\eqzero{M}$、または $N\eqzero{M}$ とは、$\alpha$、または $N$ のすべての元が $M$ の元であることを意味する。言い換えれば、$\alpha$、または $N$ が $M$ で割り切れるということである。$M$ が $N$ と異なる元を含むとき、$M$ は $N$ の真の約数である。$N\eqzero{M}$ かつ $M\eqzero{N}$ からは $M=N$ が従う。最大公約数と最小公倍数の定義も、文字どおり同じままである。特に、加群 $M$ が有限個の元 $\alpha_1\ldots\alpha_\varrho$ を含み、$M=(\alpha_1\ldots\alpha_\varrho)$ すなわち任意の $\alpha\eqzero{M}$ について \[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\] となるならば、ただし $c_i$ は $\Sigma$ の元、$n_i$ は整数であるが、このとき $M$ を\emph{有限加群}、$\alpha_1\ldots\alpha_\varrho$ を\emph{加群基底}という。

\emph{以下では、§\,1 と同じく、有限性条件を満たす領域 $(\Sigma,T)$ だけを基礎に置く。すなわち、$(\Sigma,T)$ におけるすべての加群は有限であり、したがって加群基底をもつ。}

このような領域 $(\Sigma,T)$ に対しては、そこで与えられた証明が示すように、有限鎖についての定理 I は加群にも成り立つ。したがって、§§\,2 と 3 のすべての仮定が満たされる。最短表示および簡約表示についての定義 I と補題 I は直接移される。同様に、任意の加群を有限個の既約加群の最小公倍数として表せるという定理 \NFolio{19}{56}II も移り、補題 II はこの種の任意の最短表示が同時に簡約されていることを示す。加群の可約性をその補元の性質によって表す定理 III も有効なままであり、そこから補題 III が従い、最後に、\emph{既約加群の最小公倍数としての加群の二つの異なる最短表示における成分数の一致}を述べる定理 IV が従う。定理 IV はまた、簡約表示についての補題 I の逆として補題 IV を与える。

\emph{補足。} 同じ議論は、両側領域 $T$、すなわち右側でも左側でもある領域について、どこでも加群を\emph{両側加群}、すなわち $\alpha$ とともに $c\cdot\alpha$ および $\alpha\cdot c$ を含み、$\alpha$ と $\beta$ とともに $\alpha-\beta$ も含むものと理解しても、これらすべての定理と定義が有効であることを示す。

これらの定理がすべて\emph{可除性}と\emph{最小公倍数}の概念だけに基づくのに対し、さらに先の一意性定理は本質的に\emph{積の概念}に基づくので、直接の移行を許さない。したがって、準素イデアルおよび素イデアルの定義は加群へ移せない。なぜなら、$T$ の二元の積は定義されていないからである。形式的には可能な非可換環への移行も意味を失う。ここでは随伴素イデアルの存在を証明できず\footnote{$p_1^{\lambda_1}\eqzero{\ideal Q}$ および $p_2^{\lambda_2}\eqzero{\ideal Q}$ から、ここでは $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$ が従わない。同様に、$(a\cdot b)^\lambda\eqzero{\ideal Q}$ から $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$ は従わない。したがって、$\ideal P$ がイデアルであることも、素イデアルの性質をもつことも証明できない。両側イデアルについては、$\ideal P$ がイデアルであることは証明できるが、素イデアルであることは証明できない。}、既約イデアルが準素であることの証明も失敗するからである。これら二つの事実が、後続の一意性定理の基礎をなす。これに対して、非可換環が単位元をもつならば、互いに素なイデアルおよび互いに素な意味で既約なイデアルを定義でき、定理 \protect\Example{54}II の証明で用いた議論により、任意のイデアルは\emph{有限個の}二つずつ互いに素で互いに素な意味で既約なイデアルの最小公倍数として表せることが分かる。\footnote{特殊な「完全可約」イデアルについては、ここでも一意性定理を立てることができる。Noether--Schmeidler の共同論文を参照。}

最後に、$(\Sigma,T)$ において有限性条件が成り立つための十分条件を述べる。\emph{$\Sigma$ が単位元を含み、有限性条件を満たし、かつ $T$ 自身が $(\Sigma,T)$ における有限加群であるならば、$(\Sigma,T)$ の任意の加群は有限である。}

\NFolio{19}{57}実際、$\Sigma$ に単位元が存在することから、\[
 \ideal M=(f_1
 \ldots f_\varrho);\qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\] において、$\bar b_i$ が $\Sigma$ の元、$n_i$ が整数であるならば、\[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\] という表示も、$b_i$ を $\Sigma$ の元として成り立つ。なぜなら $f_i=\varepsilon f_i$ であるから $n_if_i=n_i\varepsilon f_i$ であり、$n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ は $\Sigma$ に属するので、$b_i=\bar b_i+n_i\varepsilon$ は $\Sigma$ の元である。$T$ についての仮定は、$T$ の任意の元 $\alpha$ が \[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\] という表示をもつこと、したがって \[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\] という表示をもつことをいう。第二の表示は、$\varepsilon\tau_i=\tau_i$ であるため、前と同様に第一の表示から従う。

$\alpha$ が $(\Sigma,T)$ の加群 $M$ の元を動くとき、$\tau_k$ の係数 $a_k$ は $\Sigma$ のイデアル $\ideal M_k$ を動く。上により、任意の $a_k\eqzero{\ideal M_k}$ に対して \[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\] である。$\alpha^{(i)}$ を、$\tau_k$ の係数が $a_k^{(i)}$ である $M$ の元とする。このとき $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ は $M$ に属し、$\tau_1,
\ldots,\tau_{k-1}$ だけに依存する元である。この手続きを、もはや $\tau_k$ を含まず加群 $M'$ をなすこれらの元全体について繰り返すことができ、有限回の繰返しで主張が証明される。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{多項式領域という特殊な場合。}
\end{center}\nopagebreak[4]

1. 基礎に置かれる環領域 $\Sigma$ を、任意の複素係数をもつ $x_1
\ldots x_n$ の多項式全体とする。加群基底に関する Hilbert の定理（Ann. 36）により、この領域は有限性条件を満たす。問題は、\emph{われわれの定理と、消去理論および加群論の既知の定理との関係}である。

この関係は、Hilbert の既知の定理の次の特殊な場合によって与えられる。\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), §\,3, 313 頁.}

$x_1
\ldots x_n$ の任意の（有限な）値の系で、素イデアル $\ideal P$ のすべての多項式の零点（$\ideal P$ の零点）であるものに対して $f$ が消えるならば、$f$ は $\ideal P$ で割り切れる。言い換えれば、素イデアル $\ideal P$ は、その零点で消える多項式の\emph{全体}から成る。\footnote{Lasker が示したように [Math. Ann. 60 (1905), 607 頁]、この特殊な場合は斉次形式について直接にも証明できる。逆に、Hilbert の定理は斉次および非斉次の場合にそこから再び従う。その定理は次のように表せる。イデアル $\ideal R$ が $\ideal M$ のすべての零点で消えるならば、$\ideal R$ のある冪は $\ideal M$ で割り切れる。この定理も特殊な場合も、$x$ の値域が\emph{代数的に閉じている}ときにだけ成り立つ。したがって、これはわれわれの定理だけからは従わず、根の存在を用いなければならない。例えば、零点が $x_1=0,
\ldots,x_n=0$ だけから成るイデアルが、ある次元以降の $x$ の冪積をすべて含むことを用いる箇所でそうである。残りの証明は、われわれの定理を用いれば Lasker に比べていくらか簡略化できる。Lasker は、イデアルを極大準素イデアルに分解することを証明するためにも Hilbert の定理に訴えなければならないからである。}

したがって、積 $f\cdot g$ が $\ideal P$ \NFolio{19}{58}のすべての零点で消えるならば、少なくとも一方の因子が消える。零点は\emph{既約な代数的図形}をなす。逆に、既約図形をこのように定義するならば、既約図形上で消える多項式全体は素イデアルをなす。したがって、素イデアルと既約図形は一対一に対応する。$\ideal P^\varrho\eqzero{\ideal Q}$ および $\ideal Q\eqzero{\ideal P}$ であるから、準素イデアルの零点はその随伴素イデアルの零点と一致する。\footnote{Macaulay（序論を参照）は、準素イデアルのこの性質、すなわち既約な代数的図形をもつことを定義としている。これに対し Lasker は定義に図形の\emph{次元}という概念だけを取り入れ、それ以外は\emph{抽象的に}定義する。$x_1=0,
\ldots,x_n=0$ でだけ消える準素イデアルは、Lasker において特殊な位置を占める。} したがって、イデアルを極大準素イデアルの最小公倍数として表すことは、そのイデアルのすべての零点を既約図形に分解することを与える。そして Lasker が示したように、逆も成り立つ。\emph{したがって、随伴素イデアルの一意性の証明は、ここでは代数的図形の既約図形への一意分解に関する消去理論の基本定理に対応する}。領域の既約多項式による多項式の一意な積表示が存在せず、したがって消去理論も存在しない特殊な多項式領域においては、それは消去理論のこの定理の等価物と見なすことができる。

孤立準素イデアルに対応する既約図形は、まさに「最小リゾルベント」に現れるものにほかならない。\footnote{例えば J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), 235 頁を参照。} なぜなら、非孤立極大準素イデアルの零点は、少なくとも一つの孤立なものの零点でもあり、その随伴素イデアルは非孤立イデアルのそれによって割り切れるからである。したがって孤立準素イデアルの一意性は、指数において新しい不変な重複度数を与える。準素イデアルを既約なものへ分解する一意性定理も、重複度の意味で消去理論の補足と見なすことができる。

\NFolio{19}{59}これらの注意の後では、種々の分解は代数的図形に対する振舞いによって解釈できる。二つずつ互いに素なイデアルには共通零点をもたない図形が対応する。互いに相対的に素なイデアルでは、一方のイデアルの既約図形が同時に共通零点になることはない。極大準素イデアルは、互いにすべて異なる既約図形においてだけ消える。既約イデアルへの分解では、同じ既約図形が重複して現れることもある。

なお、一般の多項式領域の代わりに、すべての斉次形式の領域を基礎に取ることもできる。この場合、加法は同じ次元の形式についてだけ定義されるが、そこで有効な結合についても一般定理が有効であることは容易に確かめられる。\footnote{曖昧な場合には斉次分解のほかに非斉次分解も存在し得ることを、例 $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$ が示している。}

四つの異なる分解の最も簡単な例は---その式は下に掲げる---、上に述べたことから、たとえば一つの直線と、それに対してねじれの位置にあって互いに交わる二つの直線とによって与えられる。ただし、この二直線の一方は、交点とは異なる一点を、より高い重複度で含むものとする。互いに素な意味で既約なイデアルへの分解には、その直線と、それに対してねじれの位置にある図形とへの分解が対応する。相対的に素な意味で既約なイデアルへの分解では、この図形は二つの直線に分かれる。極大準素イデアルへの分解には、より高い重複度をもつ点の分離が対応し、既約イデアルへの分解は、この点の分解を引き起こす。

この点を原点にとり、この点を通る直線を $y$ 軸、それと交わる直線を $x$ 軸に平行、これらに対してねじれの位置にある直線を $z$ 軸に平行にとれば、このような配置は、たとえば次の\emph{既約イデアル}\footnote{これらのうち最初の三つは素イデアルとして既約である。$\ideal B_4$ は約数 $(x^2,y,z)$ と $(x,y,z)$ だけをもつからであり、$\ideal B_5$ は\emph{任意の}約数が多項式 $xy$ を含むからである。} によって表される：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
\emph{随伴素イデアル}は次のとおりである：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
\emph{極大準素イデアル}は次のとおりである：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
\emph{相対的に素な意味で既約なイデアル}は次のとおりである：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
\emph{互いに素な意味で既約なイデアル}は次のとおりである：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
これから\emph{全イデアル}が得られる：
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
ただし & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
ここで、イデアル $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ \NFolio{19}{60}は孤立しており、したがって既約イデアルへの分解および極大準素イデアルへの分解においても一意に定まる。イデアル $\ideal B_4$ と $\ideal B_5$、あるいは $\ideal Q_4$ は非孤立である。これらは一意には定まらず、たとえば次のもので置き換えることができる：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z),\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z);
\)}\par
 同様に、$\ideal Q_4$ は次のもので置き換えることができる：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. 一般の（および整係数の）多項式領域と同様に、\emph{多項式からなる有限整域}もすべて---加群基底に関する Hilbert の定理が示すように---有限性条件を満たす\footnote{逆に、多項式領域が有限性条件を満たし、すべての多項式が、乗数が $x$ に関して低い次数をもつような表示を少なくとも一つもつならば、その領域は有限整域である。}。ここで係数は任意の体からとることができる。もう一つ、\emph{すべての偶多項式の領域}の例を挙げよう。これは、$x^2\cdot y^2=(xy)^2$ のために、多項式を領域の既約多項式の積として一意に表すことができない最も簡単な領域である。上の例と同じ配置を扱うが、それはこんどは次の\emph{既約イデアル}によって与えられる：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x^2-1,xy,y^2,yz);\qquad
 \ideal B_2=(y^2-1,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\)}\par\medskip
\emph{随伴素イデアル}は次のとおりである：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\)}\par\medskip
$\ideal P_1$ が素イデアルであることは、領域の任意の多項式が次の形になることから従う：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)}\par\smallskip
そこで
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\)}\par\smallskip
\NFolio{19}{61}とすれば、$f_1\cdot f_2\eqzero{\ideal P_1}$ から次の方程式が成り立つことが従う：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0
\)}\par
これから $f_1\eqzero{\ideal P_1}$ または $f_2\eqzero{\ideal P_1}$ が従う。まったく同様に、$\ideal P_2$ が素イデアルであることが分かる。$\ideal P_3$ が素イデアルであるのは、領域の任意の多項式が $\ideal P_3$ を法として $y^2$ の多項式に合同であるからである。$\ideal P_4$ は領域のすべての多項式からなる。したがって $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ も素イデアルとして既約である。一方 $\ideal B_4$ と $\ideal B_5$ は、それぞれ唯一の真の約数 $\ideal P_4$ しかもたないから、必然的に既約である。

既約イデアルから、\emph{極大準素イデアル}が得られる：
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2);
\)}\par\medskip
 \emph{相対的に素な意味で既約なイデアル}：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\)}\par\medskip
 \emph{互いに素な意味で既約なイデアル}：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2).
\)}\par\medskip
第一の例と同様に、次が成り立つ：
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5];
\)}\par
\noindent ただし \(\displaystyle
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad
 \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1;
\)\par
\noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad
ただし \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par
残りの既約イデアル、あるいは極大準素イデアル $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ は、孤立イデアルとして一意に定まる。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{数論および微分式の理論からの例。}
\end{center}\nopagebreak[4]

1. 基礎におく領域 $\Sigma$ は、すべての\emph{偶の有理整数}からなるとする。したがって、$\Sigma$ の各数 $2a$ に数 $a$ を対応させることにより、$\Sigma$ はすべての有理整数の領域と一対一に対応づけられる。これから直ちに、$\Sigma$ の任意のイデアルは主イデアル $(2a)$ であることが従う。ただし、イデアルの各元 $2c$ の基底表示 $2c=n\cdot2a$ において、奇数 $n$ は有限和の略記にすぎない。

この領域の\emph{素イデアル}は $\ideal P_0=\ideal O=(2)$ および $\ideal P=(2p)$ である。ただし $p$ は奇素数を表す。したがって任意の素イデアルは $\ideal P_0$ で割り切れるが、それ以外の素イデアルでは割り切れない。\emph{準素イデアル}は \[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{および}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\] である。それらは同時に\emph{既約イデアル}であり、素イデアルについて述べたことにより、異なる奇素数に属する二つのイデアルは互いに相対的に素であるが、どの $\ideal Q$ もどの $\ideal Q_{\varrho_0}$ に対しても相対的に素ではない\footnote{実際、奇素数 $p_1\ne p_2$ に対して $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ からは常に $2b\eqzero{2p_2^{\varrho_2}}$ が得られる。しかし $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ からは $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$ だけが得られる。}。したがって $\ideal Q_{\varrho_0}$ は唯一の非孤立準素イデアルである。$a$ の素数冪への一意分解は、イデアル \NFolio{19}{62}$(2a)$ の極大準素で同時に既約なイデアルによる\emph{一意}表示 \[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1},\ldots,(2p_\alpha)^{\varrho_\alpha}];
\] に対応する。したがってここでは、多項式領域からの例と対照的に、\emph{非孤立}な極大準素イデアルまで\emph{一意に}定まる。$\varrho_0=0$ の場合、これは同時に互いに相対的に素なイデアルによる表示であり、$\varrho_0>0$ の場合にはこのイデアルは相対的に素な意味で既約である。

したがって、整数全体の領域では四つの異なる分解が一致するのに対し、ここでは一方で極大準素イデアルへの分解と既約イデアルへの分解だけが一致し、他方で $\varrho_0>0$ のときに、互いに素な意味で既約なイデアルへの分解（領域に単位元がないので任意のイデアルは互いに素な意味で既約である）と相対的に素な意味で既約なイデアルへの分解が一致する。$\varrho_0=0$ の場合には、互いに素な意味で既約な分解と相対的に素な意味で既約な分解は異なる。同時にここでは、一つの素イデアルが別の素イデアルで割り切れるが同一ではない例もすでに得られる。さらに一般に、\emph{可除性からは積表示が従わない}ことの例である。この後者の事実は、領域に単位元がないことの帰結であり、また、すべてのイデアルが主イデアルであるにもかかわらず、領域の数を領域の既約数の積として一意に表示することが存在しない理由でもある。したがって最小公倍数の導入が必要になる。なお、すべての偶整数の代わりに、\emph{固定された素数または素数冪で割り切れる数}のすべてを基礎に取っても、状況は全く\emph{同じ}である。

しかし、$\Sigma$ が\emph{合成数} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$ \emph{で割り切れるすべての数}から成る場合には、\emph{既約イデアルと準素イデアルも異なる}。ここでも任意のイデアルは主イデアル $(g\cdot a)$ であり、\emph{素イデアル}は再び $\ideal P_0=\ideal O=(g)$；$\ideal P=(g\cdot p)$ である。ただし $p$ は $g$ を割り切る素数 $\mathfrak p$ とは異なる素数である。しかし\emph{既約イデアル}は $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$；$\ideal B_\varrho=(g\cdot p^\varrho)$ であり、\emph{準素イデアル}は $\ideal Q_\varrho=\ideal B_\varrho$ と、既約イデアルとは異なる $
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu})
$ である。ここで $\ideal B_{\lambda_i}$ と $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ はすべて同じ随伴素イデアル $\ideal P_0=(g)$ をもつ。ここでも既約イデアルへの分解は一意であり、したがって極大準素イデアルへの分解も一意である。よってここでも非孤立イデアルは一意に定まる。

2. \emph{非可換環領域}の例は、Noether-Schmeidler \NFolio{19}{63}の論文で扱われた非可換多項式領域におけるイデアル論によって与えられる。特に問題となるのは「完全可約」イデアル、すなわち分解の成分が二つずつ互いに素で真の約数をもたないイデアルである。したがってそれらの成分はなおさら既約である。よって、そこで証明された同型を補うものとして、§\,9 により、二つの異なる分解における\emph{成分数の一致}も得られる。その論文の特殊な場合として現れる、偏または常線型微分式の系の分解については、これは、一つの常線型微分式という既知の場合においてすら注意されていなかったと思われる結果を与える。

同時に、固定されたイデアル $\ideal M$ のすべての剰余類の系 $T$ は、非可換多項式領域 $\Sigma$ とともに二重領域 $(\Sigma,T)$ を与え、$T$ は $\Sigma$ に関して加群性をもつ。実際、二つの剰余類の差は再び剰余類であり、剰余類に任意の多項式を掛けたものも同様である。一方、二つの剰余類の積は存在しない（前掲論文, §\,3）。したがって、そこで「部分群」と呼ばれた剰余類の系は、基礎環領域 $\Sigma$ が非可換であるような二重領域 $(\Sigma,T)$ における加群の例を与える。

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{単因子論からの例。}
\end{center}\nopagebreak[4]

これは一般的な展開によって要請される単因子論の捉え方である。ただし、理論そのものは\emph{既知}のものとして仮定する。

$\Sigma$ を、通常の行列の意味で加法と乗法を定義した、$n^2$ 個の成分をもつ整行列全体の領域とする。このとき $\Sigma$ は\emph{非可換環領域}であり、したがってイデアルは一般には片側であり、両側イデアルは特殊な場合にすぎない。\footnote{これらの領域のイデアル論は Du Pasquier の諸研究の対象である。Zahlentheorie der Tettarionen, Zürich 学位論文, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906); Zur Theorie der Tettarionenideale, 同誌, 52 (1907)。第二論文の内容は、任意のイデアルが主イデアルであることの証明である。}

まず、\emph{任意のイデアルが主イデアルである}ことを示す。このため、右イデアルの場合には、各行列 $A=(a_{ik})$ \NFolio{19}{64}に整数係数線型形式の加群 \[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,\ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\] を対応させる。逆に、この加群には $\mathsf{A}$ の基底を与える任意の行列が対応し、したがって $A$ のほかに、$U$ をユニモジュラーとして $UA$ も対応する。より一般に、積 $PA$ には $\mathsf{A}$ の倍数である加群 $\mathsf{B}$ が対応する。$\mathsf{A}$ の一つの線型形式は、非零行を一つだけもつような行列 $P$ によって与えられる。

いま、$A_1,A_2,\ldots,A_\nu,\ldots$ をイデアル $\ideal M$ のすべての元とし、$\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ をそれらに割り当てられた加群とする。それらの最大公約数を $\mathsf{A}$ とし、この加群 $\mathsf{A}$ に割り当てられた最も一般の行列を $UA$ とする。すると、$\mathsf{A}$ の各一つの線型形式には、最大公約数の定義により、行列 $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$ が対応する。ここで、前と同じく、$P$ は非零行を一つだけもつ。したがって、$\mathsf{A}$ の基底に対応する行列 $A$ も、この種の表示を、今度は一般の $P$ によってもつことになり、したがって $\ideal M$ の元となる。さらに任意の加群 $\mathsf{A}_i$ は $\mathsf{A}$ で割り切れるから、任意の行列 $A_i$ も $A$ で割り切れる。\emph{$A$、より一般には $UA$ が $\ideal M$ の基底をなす。}左イデアルを扱う場合には、対応して各行列の列を加群の基底と見なすべきである。任意のイデアルは主イデアルであり、そこでは $A$ のほか、$V$ を任意のユニモジュラー行列として $AV$ も基底となる。

単因子論との関係のため、以下では\emph{両側イデアル}を基礎に置く。したがって特に、$A$ がイデアルに属すれば $PAQ$ もそのイデアルに属する。前述により、このようなイデアルの最も一般の基底は $UAV$ であり、$U$ と $V$ はユニモジュラーである。したがって基底元は\emph{同値な行列の一つの類}を尽くす。\footnote{片側イデアルの基底元は右または左の類に対応する。} そしてイデアルと類の間、したがってイデアルとその類の単因子系 $(a_1\mid a_2\mid\cdots\mid a_n)$ の間には一対一の関係がある。ここで $a_i$ は、よく知られているように、非負整数であり、それぞれ次のものを割り切る。したがって、単因子によって定められる標準形に現れる類の行列は、イデアルの特殊な基底と見なせる。イデアル、あるいは類の可除性からは、単因子の可除性が従い、逆も成り立つ。

しかし Du Pasquier は、前掲論文 §\,11 で、任意の両側イデアルについて階数は $n$ であり、すべての単因子が一致することを示した。一般の単因子の場合を考えるためには、したがってイデアルからではなく、直接に両側類（これも大文字のドイツ文字で表す）から出発しなければならない。類 $\mathfrak A=UAV$ \NFolio{19}{65}が別の類 $\mathfrak B$ で割り切れるとは、$A=PBQ$ であることをいう。

一般に、\emph{二つの類の最小公倍数（最大公約数）は、対応する単因子系の最小公倍数（最大公約数）を作ることによって得られる}。\footnote{論文 Zur Theorie der Moduln, Math. Ann. 52 (1899), 1 頁において、E. Steinitz は、類の最小公倍数（最大公約数）を初等系の最小公倍数および最大公約数によって定義している。独立に、類の最小公倍数は H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), 1 頁において「合同合成」として現れる。} 実際、$(a_1\mid a_2\mid\cdots\mid a_n)$；$(b_1\mid b_2\mid\cdots\mid b_n)$；$(c_1\mid c_2\mid\cdots\mid c_n)$（ただし $c_i=[a_i,b_i]$）をそれぞれ $\mathfrak A$, $\mathfrak B$, $\mathfrak C^*$ の単因子系とし、$\mathfrak C=[\mathfrak A,\mathfrak B]$ とする。このとき $\mathfrak C^*$ は $\mathfrak A$ と $\mathfrak B$ で割り切れ、したがって $\mathfrak C$ で割り切れる。逆に、$\mathfrak C$ の単因子は $\mathfrak C^*$ のそれで割り切れるので、$\mathfrak C$ は $\mathfrak C^*$ で割り切れ、したがって $\mathfrak C=\mathfrak C^*$ である。最大公約数についての証明も同様に得られる。

したがって、単因子 \protect\Example{17}$a_i$ の素数冪の最小公倍数としての一意表示は、$\mathfrak A$ を、ただ一つの素数の冪によって与えられる単因子をもつ類 $\mathfrak Q$ の最小公倍数として表すことに対応する。記号で書けば \[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0);
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\] とくに階数 $\varrho$ が $n$ に等しいなら、非可換領域であるにもかかわらず、互いに素で、かつ互いに素な意味で既約な類への一意分解が得られる。

類 $\mathfrak Q$ はさらに、次の単因子系に対応する類へ分解できる。\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1});\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots;\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\] ここで $\mathfrak B_\nu$ では、そのつど数 $1$ が $(\nu-1)$ 回現れる。例えば $r_1=r_2=\cdots=r_\mu=0$ なら、$\mathfrak B_1\ldots \mathfrak B_\mu$ は単位類に等しいので、分解から省かなければならない。$\varrho=n$ のときの $\mathfrak B_{\varrho+1}$ についても同じである。さらに、例えば $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$ なら、$\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$ は $\mathfrak B_\nu$ の真の約数となり、これらも除かなければならない。残るものを $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$ と記し、これらがいま最短表示を与えるものとすれば、$\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ は \emph{$\mathfrak Q$ の既約類への一意分解}である。実際、$\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ が $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ と $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$ の最小公倍数として表されるとする。このとき $\mathfrak C$ と $\mathfrak D$ の単因子系では、最初の $(\nu-1)$ 箇所に数 $1$ がなければならず、$\nu$ \NFolio{19}{66}番目の箇所では指数 $s_1$ または $t_1$、例えば $s_1$ が $r_\nu$ に等しくなければならない。しかし $r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu$ となるので、$\mathfrak C=\mathfrak B_\nu$ であり、したがって $\mathfrak B_\nu$ は\emph{既約である}。\footnote{$\mathfrak B$ は片側類にはなお可約である。ここでは単因子と類との間に一意な関係がもはや存在せず、したがって既約片側類への一意分解も存在しない。H. Brandt から私に与えられた次の例は、右側類への分解についてこれを示している（ここで類は基底行列、または対応する加群によって表される）：\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\] 実際、加群 $(\xi,p\eta)$、$(p\xi,\eta)$、および $(p\xi,(p-1)\xi+\eta)$ はそれぞれ唯一の真の約数として加群 $(\xi,\eta)$ だけをもち、したがって既約であり、互いに異なる。} $\mathfrak B_{\varrho+1}$ についても同じであり、その場合には $p$ を $0$ で置き換える。しかし、最小公倍数の形成が示すように、これらの既約類のそれぞれは、$\mathfrak Q$、あるいは $\mathfrak A$ の単因子系において、ある定まった指数と、その指数が最初に現れる場所とを与え、$\mathfrak B_{\varrho+1}$ は階数を与える。これらの数は $\mathfrak Q$、あるいは $\mathfrak A$ の単因子系によって一意に定まり、単因子と類との関係は一対一であるから、$\mathfrak Q$、そして任意の類の、既約類への分解は\emph{一意である}。

要約すれば、\emph{成分数が有界な整行列の任意の両側類 $\mathfrak A$ は、有限個の既約両側類の最小公倍数として一意に表すことができる。各既約類は、$\mathfrak A$ の単因子系のある定まった素因子、それに属する指数、およびその指数が最初に現れる場所を表す。因子 $0$ に対応する既約類は $\mathfrak A$ の階数を与える。}

\begin{flushleft}
Erlangen, 1920 年 10 月。
\end{flushleft}
\begin{center}
（1920 年 10 月 16 日受理。）
\end{center}

\PaperStart{20}{1922}{絶対既約性のための代数的判定法}\NFolio{20}{26}
\setcounter{footnote}{0}
\section*{20. 絶対既約性のための代数的判定法}
\begin{center}
著者\\[0.25em]
エミー・ネーター（ゲッティンゲン）\\[0.6em]
Math. Ann. 85 (1922), 26--33 頁
\end{center}

\protect\Example{1}任意の抽象的に定義された体から係数をとる多項式は、その係数領域を拡大して得られる代数的閉体においても既約であり続けるとき、\emph{絶対既約}であるという\srcfnmark{1)}。\srcfntext{1)}{任意の体が、本質的に一意に、代数的閉体、すなわち\emph{一つの}変数の任意の多項式が線型因子に分解する体へ拡大できることは、E. Steinitz が「Algebraische Theorie der Körper」 (J. f. M. \textbf{137} (1910), 167 頁) で示した。これにより彼は代数学の基本定理の有理的同等物を与えた。}\addtocounter{footnote}{1} 以下で私は、与えられた体に関する既約性とは対照的に、絶対既約性が\emph{代数的に}把握できることを示す。より正確には次の定理が成り立つ。

\emph{$n\geqq2$ 変数で不定係数をもつ任意の多項式に対して、それらの係数とさらに別の不定元についての、整数係数をもつ整有理関数、すなわち可約性形式を対応させることができる。その対応は、同じ次数の任意の特殊な多項式について、絶対既約性の必要十分条件が可約性形式の非消滅で与えられるようなものである。} 言い換えれば、\emph{可約性形式が不定元について恒等的に消滅し、かつ次数低下を生じさせないような係数の任意の特殊値系に対して、その特殊な多項式は可約であり、また逆も成り立つ。}

多項式の代わりに一つ多い変数に関する斉次形式を考えるなら、次数についての条件は、係数系が恒等的に消滅しないという、より単純な条件に置き換えられる。

この定理から直接の帰結として、A. Ostrowski が最初に述べた次の命題も得られる。\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, 279 頁（補題 296 頁）。通常の数から成る体の場合については、私の知るところでは、Ostrowski も上の主定理に到達していた。彼はこの点に関する研究を近く公表する予定である。私の証明の配置において主定理が任意の抽象的に定義された体に対して成り立つのは、不定元について構成された可約性形式が、\emph{特に基礎に置いた体に依存しない数係数}をもつからである。}

\leavevmode\NFolio{20}{27}\emph{係数が代数的数である任意の絶対既約多項式は、その係数領域を含む有限代数体 $\frK$ の任意の素イデアルを法として既約であり続ける。ただし例外となる $\frK$ の素イデアルは高々有限個である。特に、$\frK$ は有理数体であってもよい。}

相対的整関数の理論へのさらなる応用\srcfn{3)}{D. Hilbert, Mathematische Probleme. Gött. Nachr. 1900, 253 頁, 問題 14。} については、別の機会に論じるつもりである。

1. まず、\emph{$n\geqq2$ 変数で不定係数をもつ任意の多項式が絶対既約である}ことを示す。すなわち \srcnumdisplay{(1)}{\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
} とおく。ここで $A$ および $B$ は不定元を表し、$C(A,B)$ は $A$ と $B$ の整数係数の双線型結合である。したがって商 $D=C(A,B)/C_{0\ldots0}(A,B)$ は、商 $A/A_{0\ldots0}$ および $B/B_{0\ldots0}$ の有理関数である。しかし、これらの関数の個数は引数の個数より多い。実際、それぞれの個数は $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ であり、\[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad n\geqq2,\ l>0,\ m>0\text{ のとき}.
\] が成り立つからである。ゆえに、$D(A,B)$ の間に少なくとも\emph{一つ}の代数的関係が存在し、したがって $C(A,B)$ の間にもそのような関係が存在する。\srcnumdisplay{(2)}{\varPhi(Z)\ne0\quad[Z_{k_1\ldots k_n}\text{ について恒等的に}],\
\varPhi(C(A,B))=0\quad[A,B\text{ について恒等的に}],
} ここで $\varPhi$ は整数係数多項式を表す。

したがって、\emph{不定元 $Z$} を係数にもつ多項式：\srcnumdisplay{(3)}{E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m)
} は、$n\geqq2$ では必然的に\emph{絶対既約}\srcfnmark{4)}である。\srcfntext{4)}{2 の用語でいえば、不定元 $Z$ は $\mathfrak P$ の零点ではないからである。}\addtocounter{footnote}{1}

2. 代入 $Z=C(A,B)$ の下で $A,B$ について恒等的に消滅するこれらの多項式 $\varPhi(Z)$ 全体は、\emph{多項式のイデアル}\srcfnmark{5)}、\srcfntext{5)}{このような全体は通常、加群と呼ばれる。しかし実際には、その特徴的性質、すなわち $\varPhi_1$ と $\varPhi_2$ とともに $\varPhi_1-\varPhi_2$ も含み、$\varPhi$ とともに $\varPsi\cdot\varPhi$ も含むという性質（ここで $\varPsi$ は $Z$ に関する任意の整数係数多項式である）は、イデアルの性質である。}\addtocounter{footnote}{1} より正確には\emph{素イデアル $\mathfrak P$} をなす。なぜなら、代入によって積 $\varPhi_1\varPhi_2$ が消滅するなら、少なくとも一方の因子が消滅するからである。(2) は $A,B$ \NFolio{20}{28}について恒等的に満たされるので、$\mathsf{A},\mathsf{B}$ の任意の特殊値系に対しても成り立つ。このとき $\mathsf{A},\mathsf{B}$、したがって $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ は何らかの体の量を表す。\emph{したがって、拡大体において可約である任意の多項式の係数 $\mathsf{\Gamma}$ は条件 $\varPhi(\mathsf{\Gamma})=0$ を満たす}。すなわち $\mathfrak P$ の、あるいは $\mathfrak P$ の有限個の基底多項式の零点である。残るのは\emph{逆の証明}である。

このためには、新しい変数 $y$ を導入して (1) の多項式を次元 $l,m,l+m$ の\emph{斉次形式} $F(x,y)$、$G(x,y)$、$H(x,y)$ に変えても、$A,B,C$ の間のすべての関係が保たれることに注意する必要がある。したがって、たとえば $F(x,y)$\srcfn{6)}{$F,G,\ldots,f,g,\ldots$ における不定元を特殊値系で置き換えて得られる多項式および形式は、以下を通じて\emph{上線を付して}表す：$\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$。} が $y$ の冪になるような係数 $\mathsf{\Gamma}$ も $\mathfrak P$ の零点となる。この場合、非斉次多項式への移行によって生じるのは $\bar H(x)$ の次数低下であって、分解ではない。以下では、この次数低下を除けば逆が常に成り立つことを示す。したがって特に、\emph{斉次形式については、すべての $\mathsf{\Gamma}$ が消滅しないかぎり、逆は例外なく成り立つ}。言い換えれば、\emph{$\mathfrak P$ の任意の零点は、ある拡大体の量 $\mathsf{A},\mathsf{B}$ によるパラメータ表示 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ から得られる}\srcfnmark{7)}。\srcfntext{7)}{「一般には」$\mathfrak P$ の零点がパラメータ表示によって与えられることは、素イデアル $\mathfrak P$ が既約な代数的図形を定めるという性質から従う。しかし、よく知られているように、そこからは、任意の特殊値系に対してパラメータ表示が失敗しないということは従わない。これは私が当初見落としていた点であり、A. Ostrowski がしばらく前に注意を促してくれた点である。ここで与える証明は、より初等的な概念に基づく。}\addtocounter{footnote}{1}

この証明を、有限個の関数 $\varPhi(Z)$ を直接構成することによって行う。すなわち Kronecker の代入
\begingroup\postdisplaypenalty=10000\relax\[
 x_\lambda=\xi^{d^{\,n-\lambda}}\text{\srcfnmark{8)}}
\]\srcfntext{8)}{Festschrift, 11 頁。}\endgroup
によって、(1) の多項式に\emph{一}変数の多項式を対応させる。ここで指数に空隙が生じることを示し、対応する係数のノルムを形成することによって、関数 $\varPhi(Z)$ と求める判定法に到達する。

\addtocounter{footnote}{1}

3. 次のようにおく。\srcnumdisplay{(4)}{\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
} すると、Kronecker \NFolio{20}{29}の代入によって、(1) の多項式 $F,G,H$ にはそれぞれ次の多項式が対応する。\srcnumdisplay{(5)}{\begin{aligned}
 f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
 g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
 h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
} この対応は周知のように\emph{一対一}である。実際、(5) に現れるすべての\emph{（誘導された）}指数について、$k=0$ ならば $k_1=0,\ldots,k_n=0$ であり、したがって $i+j=i'+j'$ からも $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$ が従う。ゆえに、異なる積 $\xi^i\xi^j$ が同じ指数 $\xi^k$ を与えるのは、対応する積 $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ も同じ指数に至る場合だけである。したがって \srcnumdisplay{(6)}{h(\xi)=f(\xi)g(\xi),
} が得られ、さらに、$f(\xi)$ と $g(\xi)$ に誘導された指数以外の指数が現れないような形で関係 (6) が成り立つなら、逆向きに \srcnumdisplay{(7)}{H(x)=F(x)G(x).
} が得られる。ここで、\emph{$f(\xi)$ と $g(\xi)$ の誘導された指数には実際に空隙が生じる}。$f(\xi)$ の最高指数は $l\cdot d^{n-1}$ であり、第二の最高指数は $(l-1)d^{n-1}+d^{n-2}$ である。その差は $d^{n-2}\cdot(d-1)>1$ である。なぜなら $d=l+m+1\geqq3$ かつ $n\geqq2$ だからである。同じことが $g(\xi)$ についても成り立つ。

不定元 $A,B$ について成り立つ関係 (6) および (7) は、$\mathsf{A},\mathsf{B}$ の任意の特殊値系に対しても成り立つ。このとき次数を保つために、変数 $\eta$ と $y$ によって (6) および (7) を斉次化する。\emph{したがって、斉次形式 $\bar{H}(x,y)$ が代数的拡大体において分解するための必要十分条件は、その拡大体において対応する二元形式 $\bar{h}(\xi,\eta)$ が、各因子に誘導された指数以外の指数が現れないように二つの因子へ分解できることである。}

4. 2 の末尾で述べたノルムの形成を行うために、\[
 a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\] を新しい不定元とする。次のようにおく。\srcnumdisplay{(8)}{\begin{aligned}
 \varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
     =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
 \psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
     =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
 \chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
     =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
} したがって $r,s,t$ は斉次化された基本対称関数を表す。すなわち、それらは各行に関して線型な、行 $a,b$ \NFolio{20}{30}の対称関数であり、各個の行に関して斉次で同じ次元をもつすべての整係数対称関数は、これらから整数係数で整に、しかも一意に構成される。

さらに別の不定元 $u_{\mu\nu}$ を用いて、線型形式 \srcnumdisplay{(9)}{\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
} を作る。ここで和は所定の添字 $\mu$ および $\nu$ にわたる。$\zeta(u)$ と、行 $a,b$ の置換から生じる、$\zeta(u)$ とは異なり互いにも異なるすべての共役との積、すなわち $\zeta(u)$ を $r_\mu(a,b)$ および $s_\nu(a,b)$ の体の関数とみなすときの、$t(a,b)$ の体に関する $\zeta(u)$ のノルム $N(\zeta(u))$ は、すべての行 $a,b$ の整係数対称関数であり、各行に関して斉次で同じ次元をもつ。したがって上で述べたことにより、それは $t(a,b)$ および $u_{\mu\nu}$ の、整数係数をもつ一意に定まる整関数である。\srcnumdisplay{(10)}{N(\zeta(u,a,b))=T(t(a,b),u)\qquad[a,b,u\text{ について恒等的に}].
} 同じ考察から、\[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[a,b,u,z\text{ について恒等的に}]
\] も得られる。ここで、すべての $T$ は $t$ と $u$ の整数係数をもつ整関数である。この恒等式の両辺は $z=\zeta(u)$ に対して消滅する。さらに、基本対称関数 $r(a,b)$ と $s(a,b)$ の代数的独立性により、(8) に従って $t(a,b)$ を $r$ と $s$ の整係数双線型結合 $w(r,s)$ に等しくおき、$\zeta(u)$ を $r$ と $s$ の関数とみなすと、両辺は $r,s$ について恒等的に消滅する。したがって \srcnumdisplay{(11)}{\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[r,s,u\text{ について恒等的に}].\ \text{\srcfnmark{9)}}\end{gathered}
}\srcfntext{9)}{(9) の和をすべての添字に拡張すると、(11) は Gauss の定理の Kronecker による拡張を表し、実質的には Kronecker の証明配置に従ったものである（Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke, 2, 417 頁）。}
\addtocounter{footnote}{1}

恒等式 (10) および (11) は、$a,b$ のすべての特殊値系 $\alpha,\beta$、および $r,s$ のすべての特殊値系 $\varrho,\sigma$ に対して保たれる。特に $\varrho,\sigma$ が、(9) に現れる添字 $\mu,\nu$ に関するすべての積 $\varrho_\mu\sigma_\nu$ を消滅させるように選ばれ、したがって代入によって $\zeta(u)$ が消滅するとき、$w(\varrho,\sigma)=\tau$ とおけば、(11) から \srcnumdisplay{(12)}{T(\tau,u)=0\qquad[u\text{ について恒等的に}].
} が得られる。

逆に、$\tau_0,\ldots,\tau_{p+q}$ を、(12) \emph{が満たされるような}、すべては零でない\emph{値系}とする。代数的拡大体においては分解 \srcnumdisplay{(12)}{\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
} が存在し、ここでどの因子においても $\alpha$ \NFolio{20}{31}と $\beta$ は同時には消滅しない\srcfnmark{10)}\srcfntext{10)}{この有理的な「代数学の基本定理」が、2 の末尾で述べた逆の例外なき妥当性を支える存在定理である。}\addtocounter{footnote}{1} が、いくつかの $\alpha$ または $\beta$ は消滅してもよいので、$\tau=t(\alpha,\beta)$ である。これらの値を (10) に代入し、(12) を用いると、$\zeta(u,\alpha,\beta)$ またはその共役因子の一つが $u$ について恒等的に消滅することが分かる。したがって、$\alpha,\beta$ を適当に番号付けした後で、いま $r(\alpha,\beta)=\varrho$、$s(\alpha,\beta)=\sigma$ とおけば、これは $\bar\chi(\xi,\eta)$ が\emph{少なくとも一つの分解} \srcnumdisplay{(13)}{\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
} \emph{を許し、その際 $\zeta(u)$ に現れるすべての積 $\varrho_\mu\sigma_\nu$ が消滅し、しかし} $\varrho$ の全部または $\sigma$ の全部が\emph{消滅するわけではない}ことを意味する。

5. (8) における次数 $p,q$ を、いま $ld^{n-1}$ および $md^{n-1}$、すなわち (5) における $f(\xi)$ と $g(\xi)$ の次数に等しいものとする。添字 $\mu,\nu$ を $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$ に分ける。ここで $\mu^{(1)}$ は $f(\xi)$ に欠けているすべての指数を走り、$\nu^{(1)}$ は $\psi(\xi,\eta)$ における $\xi$ のすべての指数を走る。対応して、$\nu^{(2)}$ は $g(\xi)$ に欠けているすべての指数を走り、$\mu^{(2)}$ は $\varphi(\xi,\eta)$ における $\xi$ のすべての指数を走る。さらに \[
 e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\] を、(3) の多項式に対応する一変数多項式とし、\[
 S(Z,u)
\] を、$Z$ と $u$ の整数係数多項式とする。これは、(10) の一意に定まる右辺 $T(t,u)$（ただし (9) の和は指定された添字 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$ にわたる）から、$t$ を係数 $Z$ および $e(\xi)$ の対応する零で置き換えて得られる。

いま $r,s$ を $f(\xi)$ と $g(\xi)$ の係数 $A,B$ および対応する零で置き換えると、指定された和について $\zeta(u)$ はこの代入により\emph{消滅する}。さらに $t=w(r,s)$ は $h(\xi)$ の係数 $C(A,B)$ および対応する零へ移る。したがって $T(t,u)$ は $S(C(A,B),u)$ へ移る。恒等式 (11) から \srcnumdisplay{(14)}{S(C(A,B),u)=0\qquad[A,B,u\text{ について恒等的に}].
} が得られる。(\NFolio{20}{32}14) は任意の特殊値系に対して保たれるので、\emph{拡大体で二つの因子に分解する}特殊な $\bar H(x)$、またはより一般に $\bar H(x,y)$ の係数 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ は、条件 \srcnumdisplay{(15)}{S(\mathsf{\Gamma},u)=0\qquad[u\text{ について恒等的に}].
} を満たす。

逆に、多項式 $\bar H(x)$、それぞれ形式 $\bar H(x,y)$ の、すべては零でない係数 $\mathsf{\Gamma}$ について条件 (15) が満たされると仮定する。上の議論により、これは $T(\tau,u)=0$ と同値である。ここで $\tau$ は $\bar h(\xi,\eta)$ のすべての係数を表す。したがって (13) により、$\mathsf{\Gamma}$ の拡大体において分解 \[
 \bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\] が存在し、指定された和のために $\bar f$ と $\bar g$ には誘導された指数以外の指数が現れない。ゆえに \[
 \bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\] という関係が存在する。$y=1$ としてもどの因子も零次にならないなら、特に $\mathsf{\Gamma}$ が $\bar H(x)$ の次数低下を生じさせないなら、さらに \[
 \bar H(x)=\bar F(x)\cdot\bar G(x).
\] が従う。

\emph{したがって条件 (15) は、$\bar H(x,y)$ が、また次数低下を除外したときには $\bar H(x)$ も、拡大体で二つの因子に分解するための必要十分条件である。}

さらに、$S(Z,u)$ は $Z$ と $u$ について恒等的に消滅しえない。なぜなら 1 で、$n\geqq2$ のとき係数を不定元とする多項式、したがって一つ多い変数に関する対応する斉次形式も、絶対既約であることが示されたからである。したがって、$U$ が $u$ の冪積を表すものとして、\[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\] と書ける。ここで $\varPhi_\lambda(Z)$ は (14) により $\mathfrak P$ の多項式である。これにより、\emph{$\mathfrak P$ は、$\mathsf{A}$ と $\mathsf{B}$ を $\mathsf{\Gamma}$ の代数的拡大体に属するものとするパラメータ表示 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ によって与えられるもの以外の零点をもたないことが示された}。よって、2 の末尾で述べた逆が証明された。

6. \emph{絶対既約性の条件}は、いま直接に定式化できる。(3) の $E(x)$ の次数を、可能なすべての方法で二つの正の和 $l+m$ に分解し、各分解について形式 $S(Z,u)$ を作ればよい。これらの形式の積 \srcnumdisplay{(16)}{R(Z,u)=\prod S(Z,u)
} が \emph{$E(x)$ \NFolio{20}{33}の可約性形式}をなす。実際、上で見たように、$\bar E(x)$、それぞれ $\bar E(x,y)$ の任意の分解には (16) の一つの因子の消滅が対応し、また逆も成り立つ。これにより、\emph{序文で述べた主定理が証明され}、同時に可約性形式を有限個の手順で実際に構成できることも示された。

7. \emph{可約性形式} (16) \emph{の存在}から、序文で述べた \emph{Ostrowski の定理}が直ちに従う。\[
 \bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
 \qquad(k_1+\ldots+k_n\leqq v)
\] を、代数的整数 $\mathsf{\Gamma}$ を係数にもつ絶対既約多項式とする。また $\frK$ をすべての $\mathsf{\Gamma}$ を含む有限代数的数体とし、$\mathfrak p$ を $\frK$ の素イデアルとする。

すると、$\bar E(x)$ の正確な次数に対して作られた $E(x)$ の可約性形式 $R(Z,u)$ は、代入 $Z=\mathsf{\Gamma}$ の下でも\emph{零と異なる}。すなわち \[
 R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[u\text{ について恒等的に}].
\] である。したがってイデアル $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ は、$\frK$ の\emph{有限個}の素イデアルによってしか割られない。$\mathfrak p$ がこれら有限個のものと異なれば、$R(\mathsf{\Gamma},u)$ は $\mathfrak p$ を法として恒等的には消滅しない。そして $\mathfrak p$ を法とする剰余類は再び体をなすので、$\bar E(x)$ は \emph{$\mathfrak p$ を法として既約}、より正確には絶対既約であることが従う。同じことは $\bar E(x,y)$ についても成り立つので、$\mathfrak p$ を法として次数低下も生じない。

$\bar E(x)$ の係数が代数的分数である場合には、共通分母 $\varDelta$ を割る有限個の素イデアルからも $\mathfrak p$ を除外しなければならない。残りのすべての素イデアルを法として、$\bar E(x)$ は $\varDelta\cdot\bar E(x)$ に置き換えられ、上の仮定が満たされる。これにより定理が証明された。

\medskip
Erlangen, 1921 年 8 月。

\begin{center}
（1921 年 8 月 28 日受理。）
\end{center}

\PaperStart{21}{1922}{形式的変分法と微分不変式}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922), 68--71 頁（R. Weitzenböck, Differentialinvarianten 所収）
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. 形式的変分法と微分不変式。\footnote{この項目は E. Noether による。}}

すべての微分不変式の生成と主要定理の導出は、変分法の形式的方法によって最も統一的に行うことができる。この原理は Riemann\textsuperscript{78)} にさかのぼり、形式論の面では主として Lipschitz\textsuperscript{73)} によって展開された。

斉次形式 $f(dx)$ に属する変分問題から出発する。ただし \[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\] とする：\srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right)} 部分積分により、不変な方程式系 \[
 2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\] へ導かれる。ここで Lagrange の式 $\psi_i$ は $dx$ に対して反傾である。これは、$\psi_i$ を、部分積分に対応する積分を含まない形式的恒等式（Lagrange の中心方程式\footnote{特殊な $f$ について、この名称は Heun による。彼の論文 IV, 1 II, 447 頁を参照。}） \[
 \delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
 \qquad
 \left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right)
\] によって定義すれば、形式的に最も簡単に分かる。ここで $f$ と $df_\delta$ はともに不変式であり、したがって右辺も不変式である。特に二次形式の場合には \[
 \delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
 =-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\] を得る。ここで $d$ を、それに共変的な $(d+\lambda\delta)$ で置き換え、$\lambda$ の冪を比較すると、対応する恒等式系 \srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.} が得られる。これから $\psi_\mu(d,\delta)$、したがって特に $\psi_\mu(d,d)$ と $\psi_\mu(\delta,\delta)$ も、反傾ベクトルであることが分かる。(141) から $\psi_\mu(d,\delta)$ は \[
 \psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
 \sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\] と計算され、これより共変的なベクトル \srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.} が得られる。$p^\sigma(d,d)=0$ \NFolio{21}{69}とおけば、明らかに測地線の方程式を表す。

共変的なベクトル $p^\sigma(d,\delta)$ が分かれば、共変微分（第 19 項参照）へ直接進むことができる。たとえば $h(d,\delta)$ が二つの系列 $dx$ と $\delta x$ の形式であるとき、式 \srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)} は不変式の差としてそれ自体が不変式であり、しかも二階微分が相殺されるように作られている。したがって $h^{(1)}(dx,\delta x)$ は一階微分だけを含む形式、すなわち $h$ の共変微分を表す。$h$ がさらに多くの系列 $d^{(1)}x,\ldots,d^{(\lambda)}x$ を含む場合にも同様である。\footnote{Lipschitz, J. f. Math. 72 (1870), 17 頁.}

Riemann と Lipschitz による曲率形式の構成も同じ原理に基づく。$\delta^2 f$ から「第二変分の正規形」 \srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,} へ移る。この式は不変式の総和としてそれ自体ふたたび不変式であり、ここでは Lagrange の中心方程式を一般化することによって三階微分が消去されている。二階微分は、共変微分との類推により、差 \srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},} を作ることで消去される。これはまた、次のようにも書ける。\footnote{Lipschitz, J. f. Math. 82 (1876), §\,1.} \srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}} $K$ の構成法則は、$\Omega$ において $p(d,\delta)$ と $p(\delta,\delta)$、すなわち (141) の右辺をそれぞれ零とおくことにより、二階微分を消去する、と述べることもできる。これは Riemann による曲率形式の定義である（第 21 項参照）。ただし、(146) \NFolio{21}{70}が特に明瞭に示すとおり、このように零とおくのは微分を行った後でなければならないことを明記しておく必要がある。Lipschitz の形式的構成法はこの困難を避ける。同様に、共変微分 $h^{(1)}$ (143) も、$\delta h$ の中で $p(d,\delta)\ldots$ を零とおくことによって二階微分を消去する、と定義できる。

曲率形式から共変微分を順次作ることにより、形式の系列 $[\Phi_4,\Phi_5,\ldots\text{ （Christoffel による）}]$ が得られる。Christoffel と Ricci によれば、$f$ を付け加えた後のこの系列の射影不変式は、二次形式の微分不変式のすべてを尽くす。また、線型変換に関するこれらの同値性は、追加の可積分条件なしに二つの二次微分形式の同値性を意味する（第 22 項参照）。この還元定理の内的な理由は、変分問題 (140) から生じる Riemann 正規座標（第 20 項参照）の存在にある。この座標は一点を通る測地線を直線へ変換し、したがって $x$ の任意の変換の下で線型に変換される。ゆえに、すべての不変式の構成と同値性の問題は、正規座標に関する $f$ の展開の各斉次成分についての対応する問題へ帰着する。そして、それらの成分が $f,\Phi_4,\Phi_5,\ldots$ から線型に構成されることが示される。二次形式については、Vermeil\textsuperscript{92)} が E. Noether\textsuperscript{93)} のノートに沿って、これを詳しく実行した。このノートによれば、任意の微分式を基礎に置く場合にも定理と方法は保たれる（第 22 項および第 23 項参照）。これにより、純粋な消去理論の方法に比して、形式的変分法の方法がどれほど広い射程をもつかが分かる。\footnote{以上の説明と、さらに詳しい幾何学的解釈については、「文献」に挙げた F. Klein のゼミナール講演を参照。}

Levi-Cività\textsuperscript{134)} は、$p(d,\delta)$ を零とおくことを「ベクトルの平行移動」として幾何学的に解釈した（Hessenberg\textsuperscript{133)} も参照）。Weyl が公理的に捉えたこの概念は、本質的には二次形式に限られるが、別種の一般化を許す。群を拡張して $g_{ik}$ に任意関数を掛ける場合にも、二次形式に加えて一次形式を基礎に置けば、この概念は保たれる。そのとき $p(d,\delta)$ は一意に定まり、上と同様に不変式を構成し、測地座標を定義できる。しかし $p(d,d)=0$ は、いまや変分問題からは生じない\footnote{H. Weyl, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), 384--411 頁; Raum, Zeit, Materie (3. u. 4. Aufl.).}。還元定理と同値性の問題は、ここではまだ一般には取り組まれていない。最低次の不変式についてだけ、R. \NFolio{21}{71}Weitzenböck が還元定理を与えている。\footnote{Wien. Ber. 129 (1920), 683, 697 頁.}

最後に、一般の「不変変分問題」、すなわち（単一または多重の）積分 $J$ が Lie の意味での何らかの群に関して不変である問題に注意を促しておく。物理的に興味深い特殊な場合は、Hamel\footnote{Math. Ann. 59 (1904), 416--434 頁; Ztschr. Math. Phys. 50 (1904), 1--54 頁.}、Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), 511 頁, 特に §\,9.}、Lorentz\footnote{Verslag der Amsterd. Akad., April, Sept. 1916, Okt. 1916, Mai 1917.}、Fokker\footnote{同誌, Jan. 1917.}、Weyl\footnote{Ann. d. Phys. (4) 54 (1917), 117 頁, §\,2.}、Klein\footnote{Gött. Nachr. 1917, 469--482 頁; 同誌 1918, 171--189 頁.} の研究で扱われている。E. Noether\footnote{Gött. Nachr. 1918, 235--257 頁.} による原理的な定式化は、$J$ が $G_\varrho$（$\varrho$ 個の本質的パラメータをもつ有限群）に関して不変であるとき、これに $\varrho$ 個の線型独立な発散が対応することを示す。また、$\sigma$ 階導関数までを含む $\varrho$ 個の任意関数に依存する無限群に関する不変性には、Lagrange の式とその $\sigma$ 階までの導関数との間の $\varrho$ 個の従属関係が対応する。いずれの場合にも逆が成り立つ。Lagrange の式は群の（相対）不変式となるので、同時に不変式を生成する過程も得られる。

\begin{center}
（1921 年 3 月完了。）
\end{center}
\endgroup

\PaperStart{22}{1923}{K. Hentzelt：多項式イデアルと終結式の理論について（エミー・ネーター改稿）}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923), 53--79 頁\\[0.9em]
{\Large\bfseries 多項式イデアルと終結式の理論について}\\[1.0em]
著者\\[0.45em]
Kurt Hentzelt \(\dagger\)\\[0.8em]
エミー・ネーター（ゲッティンゲン）による改稿\srcfnmark{1)}\\[0.6em]
\rule{4em}{0.4pt}
\end{center}\srcfntext{1)}{Kurt Hentzelt は 1914 年 10 月以来 Dixmuiden 近郊の前線で行方不明であり、戦没者に数えなければならない。ここに掲げる論文は、彼が 1914 年夏に Erlangen で E. Fischer のもとで博士号を取得した博士論文 「Zur Theorie der Formenmoduln und Resultanten」 の最も本質的な部分を、まったく自由に改作したものである。彼自身の着想だけに基づいて書かれたこの学位論文は、論理上の欠落なく構成されている。しかし補題が次々と連なり、すべての概念が四つ五つの添字をもつ公式によって記述され、文章による説明がほぼ全面的に欠けているため、理解には最大の困難が伴う。彼自身は予定していた改作を行うには至らなかった。\par 私はこの仕事を純粋に概念的な形で提示する。それによって、基本思想が一貫して Hentzelt に由来する証明は大幅に簡明になり、また願わくは、この仕事の美しさが明らかになる。――学位論文のうち、基底が与えられたときに現れる関数を有限個の手順で構成する問題に関わる部分は、別稿での公刊に留保する。（E. N.）}

以下で扱うのは、\emph{消去理論の一般問題、すなわち多項式イデアルに属するすべての多項式の共通零点を決定する問題}である。これは、そのイデアルの一つの基底をなす有限個の多項式の零点を決定することと同じである。その際、現れる重複度の概念的な解釈も同時に得られる。各多項式の係数は任意の体に属してよく、零点はそこから得られる代数閉体に属する。さらに、一般性を失うことなく、イデアルは変換されたイデアル（§\,3）であると仮定できる。このとき本質的な結果は次のとおりである。

\emph{任意の多項式イデアル $\mideal$ には、一つの終結式形式を対応させることができる：} \[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal}
\]

\emph{この $R_{\mideal}$ は $\mideal$ のすべての零点で消え、かつそれらでのみ消える。$\nideal$ が $\mideal$ の約数であり、終結式形式 $R_{\nideal}$ と $R_{\mideal}$ が一致するならば、イデアル $\nideal$ と $\mideal$ も一致する。}

\NFolio{22}{54}主定理の第二部は、終結式形式が零点を、それぞれを特徴づける重複度とともに与えることを示す。この第二部は、代数的数体の二つのイデアルについて、一方が他方を割るとき、その二つが一致することと、それらの\emph{ノルム}が一致することとが同値である、という事実に類似する。両定理の内的な根拠も同じである。

実際、各多項式を $x_1\ldots x_{i-1}$ の冪積に関する線型形式とみなし、$x_{i+1}\ldots x_n$ を係数領域に添加すれば、$\mideal$ を線型形式の加群 $\mathfrak M_{i-1}$ とみなせる。そのとき終結式因子 $R^{(i)}$ は、対応する基本加群（§\,1）$\Gmod_{i-1}$ の $\mathfrak M_{i-1}$ に関する\emph{ノルム}に等しくなる。これにより、\emph{$R^{(i)}$ の一因子の次数と指数との積として現れる重複度を、線型独立な剰余類の個数によって解釈すること}も直ちに得られる\srcfn{2)}{これら後者の結果は、イデアルの準素イデアルへの分解を考慮するときに、その本来の意味を示す。準素イデアルに対応する重複度は、そのイデアルを法とする補元の線型独立な剰余類の個数として定義される。この点は別の場所で扱う予定である。（E. N.）}。この事実は、これまでは不定係数に対して終結式を定義できる特殊な場合にしか知られていなかった\srcfn{3)}{Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916), 第 67 項を参照。また Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), 20--116 頁, 98 頁も参照。この場合に終結式と終結式形式が一致することは、注 1) で述べた Hentzelt の未公刊の諸定理で示されている。（E. N.）}。

これらの結果を導くため、§\,1 および §\,2 では、係数が有理整数または一つの不定元の多項式である線型形式の加群についての定理を与える。§\,3 で導入する多項式イデアルとの結びつきは、§\,4 の同型定理によって与えられる。§\,5 は上に述べた主定理の第二部を、§\,7 は零点に関する定理を与え、その前に §\,6 で一般消去理論を展開する。そこでは同時に、新しい不定元を導入したとき、リゾルベントがそれらの不定元の線型形式へ分解されることが証明される。これにより、ここで行う消去について、Kronecker のある主張に対する厳密な証明が得られる\srcfn{4)}{König, Algebraische Größen (Leipzig 1903, Teubner), V, §\,4 における Kronecker の消去理論のための証明の試みが成功していないことは、よく知られている。König が Kronecker の消去理論に導入した重複度についても Hentzelt の主定理の第二部が成り立たないことは、Macaulay, 前掲論文 23 頁に示されており、さらにそこでは Kronecker の消去理論が準素イデアルへの分解に対応しないことも示されている。（E. N.）}。

\section*{§\,1. 線型形式から成る加群。}

最初の二節において、整な量 $a,b,c,\ldots$ \NFolio{22}{55}とは、有理整数、または任意の抽象的に定義された体 $\mathsf{P}$ を係数とする一つの不定元の多項式をいう。また線型形式 $a(\xi),b(\xi),\ldots$ とは、有限個の不定元 $\xi_1\ldots\xi_k$ に関する、整な量を係数とする線型形式をいう。

\emph{線型形式から成る加群 $\Amod$} は次の条件によって定義される。$\Amod$ は $a(\xi)$ と $b(\xi)$ とともに差 $a(\xi)-b(\xi)$ を含み、また $a(\xi)$ とともに $c\cdot a(\xi)$ を含む。ただし $c$ は任意の整な量である。

\emph{$\Amod$ の階数}とは、通常どおり、$\Amod$ に属する線型独立な線型形式の最大個数をいう。\emph{$\Amod$ の第 $\lambda$ 行列式因子 $d_\lambda$} とは、$\Amod$ から得られるすべての $\lambda$ 次行列式、すなわち、$\Amod$ に属する線型形式を任意に $\lambda$ 個取ったとき、その係数行列から作れるすべての $\lambda$ 次行列式の最大公約数をいう。$\varrho$ を $\Amod$ の階数とし、したがって $d_1,\ldots,d_\varrho$ を零でない行列式因子とすると、\emph{$\Amod$ の単因子}は $e_1=d_1$; $e_2=d_2/d_1$; \ldots{}; $e_\varrho=d_\varrho/d_{\varrho-1}$; $e_{\varrho+i}=0$ によって定義される。周知のとおり、$\Amod$ は有限加群であり、ちょうど $\varrho$ 個の線型形式 $a_1(\xi),\ldots,a_\varrho(\xi)$ から成る加群基底をもつ。$\Amod$ に属する任意の線型形式は、この基底の、整な量を係数とする線型結合として表される：$\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$。これらの線型形式の係数行列を $A$ とすれば、$\Amod$ の行列式因子および単因子は、それぞれ $A$ の行列式因子および単因子と一致する。したがってまず、\emph{各単因子 $e_\lambda$ は、その次の $e_{\lambda+1}$ を割る}ことが従う。単因子論による行列等式 \[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
\end{pmatrix}
\] はさらに、単模変換 $\xi=Q(\eta)$ によって新しい不定元 $\eta_1\ldots\eta_k$ を導入すれば、次の加群等式が成り立つことを示す：\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

以下で最も本質的な概念は、次に定義する基本加群である\srcfn{5)}{Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II, Math. Ann. 72 (1912), 297--345 頁, 第 36 項を参照。Hentzelt は、ほかにも Steinitz との接点は見られるものの、少なくとも Steinitz とは独立に、彼のより単純な場合について、式 (4) の形でこの概念に到達したようである。（E. N.）}。

\medskip
\noindent\textbf{定義 I。} \emph{加群 $\Gmod$ は、同じ階数の真の約数をもたないとき、基本加群と呼ばれる}\srcfn{6)}{約数は加群の意味で解する。$\Amod$ が $\Bmod$ で割り切れる、すなわち $\Amod\zero{\Bmod}$ とは、$\Amod$ の各元が $\Bmod$ に含まれることをいう。$\Bmod$ は、$\Amod$ と異なる元を含むとき、真の約数という。}。

したがって、$\Gmod$ \NFolio{22}{56}が基本加群であることは、\begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{ならば常に}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation} が成り立つことと同値である。

任意の加群と基本加群との関係は、次の定理によって与えられる。

\medskip
\noindent\textbf{定理 I。} \emph{任意の加群 $\Amod$ は、それと同じ階数をもつただ一つの基本加群 $\Gmod$ で割り切れる。$\Gmod$ は、$\Amod$ の同じ階数の最小の約数として定義され、} \begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation} \emph{によって表される。この $\Gmod$ を $\Amod$ の基本加群と呼ぶ。}

$\Gmod$ が同じ階数の最小の約数であるべきだという条件は、次のように表される。すなわち $\Gmod$ は、ある関係 \begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation} を満たす線型形式 $g(\xi)$ を、すべて、しかもそれだけ含む。これからまず $\Gmod$ が加群であることが従う。実際、\[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\] とともに、\[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\] も成り立ち、もちろん $b_1\cdot c g_1(\xi)\zero{\Amod}$ も成り立つ。さらに $\Gmod$ は基本加群でもある。実際、\[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\] から (4) により \[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\] が従い、したがって再び (4) により $g(\xi)\zero{\Gmod}$ が従う。

さらに、以上の条件を満たす基本加群で、同じ階数の最小の約数 $\Gmod$ と異なる $\Gmod_1$ は存在しない。実際、$\Gmod_1$ は $\Gmod$ で割り切れなければならないが、基本加群であるから同じ階数の真の約数をもたず、したがって $\Gmod$ と同一である。最後に、(3) の右辺で表される加群は基本加群である。なぜなら、その任意の真の約数は、さらに一つの不定元 $\eta$ を含まなければならず、したがって、より高い階数をもつからである。ゆえに (3) は $\Amod$ の一意に定まる基本加群を与える。これで\emph{定理} I \emph{のすべての部分が証明された}。

\NFolio{22}{57}以下でもう一つ本質的となる概念は、Dedekind による二つの加群の商の概念であり\srcfn{7)}{Dedekind が扱うのは数の加群であり、そこでは\emph{乗法}も定義されている。したがって Dedekind の商は、ここで定義する商とは一致しない。（E. N.）}、次のように定義される。

\medskip
\noindent\textbf{定義 II。} \emph{線型形式から成る二つの加群の商 $\cc=\Amod/\Bmod$ は、条件} \[
 c\cdot\Bmod\zero{\Amod}
\] \emph{を満たす整な量 $c$ 全体として定義される。$\cc$ は整な量から成るイデアル、したがって主イデアルをなす。これに対応して、線型形式から成る加群 $\Amod$ を整な量から成るイデアル $\bb$ で割った商 $\mathfrak C=\Amod/\bb$ は、条件} \[
 c(\xi)\cdot\bb\zero{\Amod}
\] \emph{を満たす線型形式 $c(\xi)$ 全体として定義される。$\mathfrak C$ は再び線型形式から成る加群をなし、$\bb$ が零イデアルでない限り、$\Amod$ と同じ階数をもつ。}

ここで注意すべきことは、定義から明らかなとおり、いずれの商も加群の性質をもつということだけである。そして、整な量から成り加群の性質をもつ系はイデアルである。

商の概念から、基本加群と最高単因子との間に次の関係が得られる。

\medskip
\noindent\textbf{定理 II。} \emph{$\Amod$ の基本加群と最高単因子との間には、相反関係} \begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation} \emph{が成り立つ。ここで $(e_\varrho)$ は $e_\varrho$ が生成する主イデアルを表す。}

実際、各単因子は $e_\varrho$ を割るので、(1) と (3) から \begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{したがって}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation} を得る。したがって $(e_\varrho)$ は商 $\Amod/\Gmod$ で割り切れる。逆も成り立つ。というのは、\[
 b\Gmod\zero{\Amod}
 \quad\text{ならば}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{したがって}\quad b\equiv 0(e_\varrho),
\] だからである。これで (5) の第一式が証明された\srcfn{8)}{$\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$ とおく。ここで各 $\Amod_\lambda$ は最高単因子 $e_{\varrho-\lambda}$ をもつ。このとき、同じ推論によって \[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\] を得る。さらに一般に、$\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$ とおき、$(b_{\lambda\lambda},e_\lambda)=1$ とし、\[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}),
\] と書く。このとき $\Bmod_\lambda$ も最高単因子 $e_{\varrho-\lambda}$ をもつので、\[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
 \] を得る。}。さらに (6) は、$\Gmod$ \NFolio{22}{58}が商 $\Amod/(e_\varrho)$ で割り切れることを示す。この商は $\Amod$ を割る同じ階数の加群であるから、$\Amod$ の基本加群の定義により、逆にこの商も $\Gmod$ で割り切れる。これで (5) の第二式も証明された。

$d$ を、$\Amod$ から得られる恒等的に零でない任意の $\varrho$ 次行列式とする。このとき $d$ は第 $\varrho$ 行列式因子 $d_\varrho$ で割り切れ、したがって $e_\varrho$ でも割り切れる。それゆえ $d\Gmod\zero{\Amod}$ となり、上の結論から $\Gmod=\Amod/(d)$ が従う。しかし後の議論にとって本質的なのは、$\Gmod$ のこの最後の商表示が、単因子に立ち戻らずに証明でき、そのために、より一般的に成り立つということである。すなわち、

\medskip
\noindent\textbf{定理 III。} \emph{整な量を多数の不定元の多項式と解する場合にも}\srcfn{9)}{実際に用いるのは、整な量が加法・減法・乗法によって再び整な量となり、通常の計算法則が成り立つこと、すなわち、それらが環をなすことだけである。さらに、この環では積が零となるのは一方の因子が零となる場合に限られるので、商を作ること（元の対を添加すること）によって、この環を体へ拡大できることだけを用いる。これに対して、加群の基底表示は用いない。したがって (7) は、たとえば、すべての代数的整数から成る領域を係数領域とする場合にも成り立つ。（E. N.）}、\emph{商表示} \begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation} \emph{はなお成り立つ。ここで $d$ は、$\Amod$ から得られる恒等的に零でない任意の $\varrho$ 次行列式である。}

まず、この拡張のもとでも、階数、基本加群、および加群の商という概念は保たれる。ただし、商はこの場合には主イデアルとは限らない。また、基底表示を除けば、定理 I も保たれることは明らかである。

いま、\[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\] を、$\Amod$ に属する $\varrho$ 個の線型独立な線型形式とする。これらは一般には加群基底をなさない。不定元 $\xi$ の番号を、\[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\] となるように定める。すると、次の特殊な形をもつ $\varrho$ 個の線型形式が $\Amod$ に属することが従う：\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation} しかし $\Amod$ は、$\xi_{\varrho+1}\ldots\xi_k$ だけに依存する線型形式 $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$ を含むことはできない。そうでなければ、少なくとも一つの $(\varrho+1)$ 次行列式 $d\cdot c_\sigma$ が零でないことになるからである。

さて、商 $\Amod/(d)$ は $\Amod$ を割る同じ階数の加群であるから、$\Gmod$ で割り切れる。しかし逆も成り立つ。実際、任意の $g(\xi)\zero{\Gmod}$ に対して、定義により \[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{したがって}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\] が成り立つ。一方、(8) により \[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\] となり、それゆえ \[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod},
\] \NFolio{22}{59}を得る。したがって、いま述べたことにより $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$ であり、$c\ne0$ であるから $g_{\varrho+1}=0,\ldots,g_k=0$ でもある。ゆえに $d\cdot g(\xi)\zero{\Amod}$ となり、(7) が証明された。

なお、$d\cdot g(\xi)\zero{\Amod}$ は、二つの加群 $(a_1(\xi),\ldots,a_\varrho(\xi))$ と $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ が同じ階数 $\varrho$ をもつことからも、直接に従う。実際、$g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$ とおけば、$(\varrho+1)$ 次行列式 \[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\] が零となるからである。しかし、上で与えた証明は、§\,4 で式 (30) に続いて再び現れる。

\section*{§\,2. ノルムおよび加群の分解定理。}

ここでは再び、係数が有理整数、または $\mathsf{P}$ を係数とする一変数多項式である線型形式から成る加群を扱う。

\medskip
\noindent\textbf{定義 III。} \emph{通常どおり、$\Amod$ を法として互いに合同な $\xi$ の線型形式を一つの剰余類にまとめる。このとき記号 $\Gmod\mid\Amod$ は、$\Amod$ を法とする $\Gmod$ の剰余類系、すなわち、$\Gmod$ の元から成る $\Amod$ を法とする剰余類すべての系を表す。$\Amod$ に関する $\Gmod$ のノルム---記号では $\Norm(\Gmod\mid\Amod)$---は、$\Gmod$ から $\Amod$ への移行変換の行列式として定義される。すなわち、$\Amod$ の任意の線型独立な加群基底を、$\Amod$ の基本加群 $\Gmod$ の同様な基底によって表す変換の行列式である。}

(1) と (3)、または定理 II への注から、次を得る：\begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

(1)、(3)、および (9) から、よく知られた仕方で次のことが従う。有理整数の場合、$\Norm(\Gmod\mid\Amod)$ \NFolio{22}{60}は $\Amod$ を法とする $\Gmod$ の剰余類の個数を表す。一方、一変数多項式の場合には、剰余類の個数は一般に無限となるが、$\Norm(\Gmod\mid\Amod)$ の次数が、\emph{$\mathsf{P}$ に関して線型独立な剰余類の個数}に等しくなる。$\Bmod$ が $\Amod$ を割る同じ階数の加群であれば、$\Bmod$ は、そのような任意の剰余類の一つの代表元とともに、その剰余類のすべての元を含む。したがってそれは、$\Amod$ に有限個の剰余類、またはそれらの線型結合を添加して得られる。これから直ちに次が従う。

\medskip
\noindent\textbf{定理 IV。} \emph{$\Bmod$ が $\Amod$ を割る同じ階数の加群であり、したがって両者の基本加群が一致し、さらに $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$ であるならば、$\Bmod=\Amod$ である。}

ノルムの分解と加群の分解との関係について、次の定理が成り立つ。

\medskip
\noindent\textbf{定理 V。} \emph{いま} \begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation} \emph{とする。このとき、ともに $\Amod$ を割る同じ階数の加群であって、} \[
 r=\Norm(\Gmod\mid\Rmod),\qquad s=\Norm(\Gmod\mid\Smod)
\] \emph{を満たす $\Rmod$ がただ一つ、同様に $\Smod$ がただ一つ存在する。$\Rmod$ と $\Smod$ は} \[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\] \emph{によって定義され、$\Amod$ は $\Rmod$ と $\Smod$ の最小公倍数に等しい。}\srcfn{10)}{最小公倍数 $[\Rmod,\Smod]$ は加群の意味で解する。すなわち、$\Rmod$ と $\Smod$ の双方で割り切れる線型形式全体である。これに対応して、加群の意味での最大公約数 $(\Rmod,\Smod)$ は、$\Rmod$ の一つの元と $\Smod$ の一つの元との和として表される線型形式全体と解する。} \emph{$r_\varrho=(r,e_\varrho)$、$s_\varrho=(s,e_\varrho)$ とおけば、次の相反関係が成り立つ：} \begin{equation}
 (s_\varrho)=\Amod/(\Rmod);\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

実際、一般に $r_i=(r,e_i)$、$s_i=(s,e_i)$ とおくと、(9) と (10) から \[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\] を得る。また、各 $r_i$ はその次の $r_{i+1}$ を割り、各 $s_i$ はその次の $s_{i+1}$ を割る。そこで \[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\] とおけば、$\Rmod$ と $\Smod$ は $\Amod$ を割る同じ階数の加群となる。$r_i$ と $s_i$ が互いに素であるため、$\Amod$ は $\Rmod$ と $\Smod$ の最小公倍数に等しく、さらに \[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\] \NFolio{22}{61}を得る。さらに、\[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\] が成り立つ。$c\Rmod\zero{\Amod}$ から $cr_\varrho\eta_\varrho\zero{\Amod}$ が従い、したがって $c\zero{(s_\varrho)}$ となる。これで $(s_\varrho)=\Amod/\Rmod$ が証明され、同様に $(r_\varrho)=\Amod/\Smod$ も証明される。また、\[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\] から、すべての $r_i$ が $s_\varrho$ と互いに素であることにより、$b_i\zero{(r_i)}$ が従う。したがって $\Rmod=\Amod/(s_\varrho)$ であり、同様に $\Smod=\Amod/(r_\varrho)$ である。これで相反関係 (11) が証明された。特殊な場合 $r=1$ には、(11) は (5) となる。

なお、$\Rmod$ と $\Smod$ が\emph{一意に定まること}を示さなければならない。定理 V の条件を満たす加群を $\overline{\Rmod}$、$\overline{\Smod}$ とし、それらの単因子を $\bar r_i$、$\bar s_i$ とする。$\bar r_i$ と $\bar s_i$ は $e_i$ の約数であり、\[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\] であるから、さらに \[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i,
\] を得る。したがって $\overline{\Rmod}$ と $\overline{\Smod}$ は、単因子および基本加群に関して、それぞれ $\Rmod$ と $\Smod$ に一致する。そこで、単模変換 $\eta=Q(\zeta)$ によって新しい不定元 $\zeta$ を導入すれば、\[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\] \[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\] となる。$\Amod\zero{\overline{\Rmod}}$ から、\[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\] を得る。したがって $r_is_iq_{ij}\zero{(r_j)}$ である。$(r,s)=1$ であるから、これは $r_iq_{ij}\zero{(r_j)}$、すなわち $\Rmod\zero{\overline{\Rmod}}$ を与える。しかし $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$ であるから、定理 IV により $\Rmod=\overline{\Rmod}$ である。同様に $\Smod=\overline{\Smod}$ である。これで定理 V の\emph{すべての部分が証明された}。

\section*{§\,3. 多項式から成るイデアル。}

$\overline{\mideal}$ を、任意の抽象的に定義された体 $\mathsf{P}$ を係数とする、$n$ 個の不定元 $y_1\ldots y_n$ の\emph{多項式イデアル}とする。すなわち $\overline{\mideal}$ は、$\Phi_1(y)$ と $\Phi_2(y)$ とともに差 $\Phi_1(y)-\Phi_2(y)$ を含み、$\Phi(y)$ とともに $A(y)\cdot\Phi(y)$ を含む。ここで $A(y)$ は $\mathsf{P}$ を係数とする任意の多項式である\srcfn{11)}{概念から自然に生じる「イデアル」という名称は、以前一般に用いられていた「加群」または「形式加群」に代わるものであり、ここですでに、線型形式から成る加群と区別するために必要となる。（E. N.）}。

$y$ に、不定元を係数とする変換 \begin{equation}
 y=U(x);\quad \text{たとえば}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation} \NFolio{22}{62}を施し、不定元 $u_{\mu\nu}$ を多項式の係数領域に添加する。これによって係数領域は体 $\mathsf{P}(u)$ となる。この添加によって $\overline{\mideal}$ は $\overline{\mideal}_{(u)}$ となる。したがって $\overline{\mideal}_{(u)}$ は、$\overline{\mideal}$ に属する多項式 $\Phi_\lambda(y)$ とともに、有限個ずつ取った $\Phi_\lambda$ の線型結合 $\sum \alpha_\lambda(u)\Phi_\lambda(y)$ をすべて含む。ここで $\alpha_\lambda(u)$ は、$\mathsf{P}$ を係数とする $u_{\mu\nu}$ の有理関数である。適当な $u$ の多項式を掛ければ、一般性を失わずに、$\alpha_\lambda(u)$ を $u$ の冪積と仮定できる。したがって、\begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{またその逆も成り立つ}.
\tag{13}
\end{equation} (12) によって $\overline{\mideal}_{(u)}$ は、$\mathsf{P}(u)$ を係数とする $x_1\ldots x_n$ の多項式イデアル $\mideal$ となる：\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{（}y=U(x)\text{ による）}.
\tag{14}
\end{equation} 関係 (14) と (13) を組み合わせると、次のことが得られる：\begin{equation}
 F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ ならば } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation} 一方、(14) と (15) から逆向きに (13) が再び得られる。

\medskip
\noindent\textbf{定義 IV。} \emph{$\mathsf{P}(u)$ を係数とする $x_1\ldots x_n$ の多項式イデアル $\mideal$ で、関係 (15) を満たし、したがって $y=U(x)$ によって $\overline{\mideal}_{(u)}$ から生じるものを、変換されたイデアルと呼ぶ。}

変換されたイデアルは、正則な多項式が存在することによって特徴づけられる。\emph{次数 $r$ の多項式が $x_i$ に関して正則であるとは、零でない係数をもつ項 $x_i^r$ を含むことをいう}。多項式 $F_\lambda(x)$ は $x_1$ に関して正則であることが分かる。以下では、これらの変換されたイデアルを、$x$ のある冪積に関する線型形式から成る加群とみなすことが本質となる。そのために、後で基本加群へ移行する基本イデアルの概念を定めなければならない。まず、以後一貫して用いる記法を定める。

\medskip
\noindent\textbf{記法。} \emph{$F^{(i)},f^{(i)},a^{(i)},\ldots$ は常に、$x_1
\ldots x_{i-1}$ を含まない $x$ の多項式を表す。}

\medskip
\noindent\textbf{定義 V。} \emph{各イデアル $\mideal$ に対して、$n$ 個の基本イデアル $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ を次の規定によって定義する。第 $(i-1)$ 段の基本イデアル $\gideal_{i-1}$ は、ある多項式 $b^{(i)}$---一般には $G(x)$ とともに変わる---が存在して、} \begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation} \emph{を満たすような多項式 $G(x)$ を、すべて、しかもそれだけ含む。}

$\gideal$ が実際にイデアルであることは、式 (4) に続く $\Gmod$ の加群性の証明に正確に対応し、(16) はそこで \NFolio{22}{63}(4) と同じ役割を果たす。$\gideal_i$ \emph{は} $\gideal_{i-1}$ \emph{で割り切れる}。なぜなら、各多項式 $b^{(i+1)}$ は同時に一つの $b^{(i)}$ でもあるからである。

基本イデアルについて、次が成り立つ。

\medskip
\noindent\textbf{定理 VI。} \emph{変換されたイデアルの基本イデアルは変換されたイデアルである}\srcfn{12)}{定理 VI は §\,7 ではじめて用いられる。}。

証明は、よく知られた \emph{Dedekind--Mertens の定理}\srcfn{13)}{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), 1560--1566 頁。---不定係数をもつ多項式への Gauss の定理の Kronecker による拡張は、この定理の直接の帰結である。} に基づく。\emph{$a$ と $b$ を不定元とし、} \[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\] \[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu;
\] \emph{とおく。さらに $\Amod,\Bmod,\mathfrak C$ を、それぞれ $a,b,c$ から有理整数によって導かれる加群とする。このとき、次の恒等式が成り立つような指数 $q$ が存在する}：\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation} ここで $\Amod^q$ は、$a$ の $q$ 次元の冪積と、それらの整係数線型結合から成る。

定理 VI を証明するため、いま \begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation} とおく。ここで $\alpha_\lambda(u)$ と $\beta_\mu(u)$ は $u$ の冪積である。すると (16)、(14)、および (18) により、\begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation} が成り立つ。左辺は $u$ に関する二つの多項式の積であり、それらの係数は多項式 $\varphi_\mu(y)$ および $\Gamma_\lambda(y)$ である。(19) の右辺により、$u$ に関する積多項式の係数は $\overline{\mideal}$ に属する多項式である。そこで (17) の $a,b,c$ を、これらの $y$ の多項式で置き換えると、\[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\cdot \Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}},
\] を得る。これは (18) により、\begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation} と同値である。関係 (16)、(18)、および (20) は、\emph{基本イデアル $\gideal_{i-1}$ が実際に変換されたイデアルである}ことを示す。

\section*{§\,4. 多項式から成るイデアルと線型形式から成る加群との関係。}

常に変換されたイデアルであると仮定する多項式イデアル $\mideal$ \NFolio{22}{64}を、線型形式から成る加群 $\Mmod_{i-1}$（$(i=1\ldots n)$）とみなすため、各多項式 $F(x)$ を、$x_1\ldots x_{i-1}$ の冪積 $\xi_\lambda$ に関する線型形式と考える：\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\] ここで §\,3 の記法により、$a^{(i)}_\lambda$ は $x_i\ldots x_n$ の多項式である。イデアルの定義から、$\Mmod_{i-1}$ が、これらの整な量 $a^{(i)}, b^{(i)},\ldots$ に関して加群の性質をもつことが直ちに従う。さらに、$x_1\ldots x_{i-1}$ の無限個の冪積 $\xi$ は\emph{線型に}しか現れないので、その線型独立性により、$\Mmod_{i-1}$ に対して不定元の役割を果たす。各加群 $\Mmod_{i-1}$ は無限個の不定元 $\xi$ を含むが、各線型形式に現れる不定元は有限個だけである。同様に、各基本イデアル $\gideal_{i-1}$ も線型形式から成る加群 $\Gmod_{i-1}$ とみなす。この場合にも、不定元は $x_1\ldots x_{i-1}$ の冪積である。$i=1$ の場合には、単位に対応する\emph{一つ}の不定元 $\xi_0$ だけが問題となる。

以下のすべての議論の基礎となるのは、このように不定元 $\xi$ が無限個あっても、有限個の不定元に関する線型形式から成る加群へ帰着できるということである。すなわち、

\medskip
\noindent\textbf{定理 VII。} \emph{剰余類系 $\Gmod_{i-1}\mid \Mmod_{i-1}$ は、剰余類系 $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$ と同型である。ここで $\Mmod^*_{i-1}$ は有限個の不定元に関する加群であり、$\Gmod^*_{i-1}$ はその基本加群である。$x_{i+1}\ldots x_n$ を $\mathsf{P}(u)$ に添加すると、加群 $\Mmod_{i-1}$ がもつ $1$ と異なる単因子は有限個だけであり、それらは $\Mmod^*_{i-1}$ の $1$ と異なる単因子である。}

ここで $\Mmod_{i-1}$ の単因子は、注\textsuperscript{8)} と同じように定義する。\par 定理 VII に現れる同型は、次の定義に基づく。

\medskip
\noindent\textbf{定義 V。} \emph{二つの剰余類系を一対一に対応させ、二つの類の差には対応する二つの類の差を対応させ、また一つの類と一つの整な量との積には、対応する類と同じ整な量との積を対応させることができるとき、この二つの剰余類系を同型という。}

定理 VII は\emph{完全帰納法}によって証明される。$i=1$ の場合、定理 VII は明らかである。実際、$\Mmod_0$ は\emph{一つの}不定元 $\xi_0$ \NFolio{22}{65}に関する線型形式から成る加群であり、この不定元は $x$ の零次元の冪積、すなわち単位に対応する。整な量は $x_1\ldots x_n$ のすべての多項式である。基本イデアル $\gideal_0$ は $x_1\ldots x_n$ の全多項式から成る単位イデアルに等しく、したがって $\Gmod_0$ は加群 $(\xi_0)$、すなわち $\Mmod_0$ の基本加群に等しい。それゆえ、ここでは $\Gmod^*_0\mid\Mmod^*_0$ は $\Gmod_0\mid\Mmod_0$ と一致する。最後に、$\Mmod_0$ は階数 $1$ であるから、$1$ と異なる単因子を高々一つしかもたない。

まず $i=1$ から $i=2$ へ進み、ここで得られる $\Gmod_1\mid\Mmod_1$ の構造についての知見を用いて、一般の帰納段階を行う。そのため、はじめに $\Gmod_0\mid\Mmod_0$ について \emph{$x_1$ に関して有界な代表系}を選べることを示す。$\gideal_1$ が $\gideal_0$ で割り切れることにより、これは $\Gmod^*_1$ の有限個の不定元へ導く。

$\mideal$ は変換されたイデアルであるから、§\,3 により、$x_1$ に関して正則な多項式 $C^{(1)}(x)$ を少なくとも一つ含む。その次数を $k$ とする。したがって $\Mmod_0$ は線型形式 $C^{(1)}\xi_0$ を含む。$C^{(1)}(x)$ の正則性により、任意の多項式 $H(x)$ は次の表示をもつ：\begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation} それゆえ、$C^{(1)}\xi_0$ が $\Mmod_0$ に属することから、$\Gmod_0\mid\Mmod_0$ に対して、実際に $x_1$ に関する次数が $k$ に達しない代表系を選べる。

特に、$\gideal_1$ に属する多項式 $G(x)$ と $\mideal$ に属する多項式 $F(x)$ について \begin{equation}
 \left\{\begin{aligned}
  G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
  F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation} とおく。さらに $\Gmod^*_1$ を、すべての線型形式 $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$ から成る系とし、これに対応して $\Mmod^*_1$ を、すべての線型形式 $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$ から成る系とする。すると、$\gideal_1$ と $\mideal$ のイデアル性から、$\Gmod^*_1$ \emph{と} $\Mmod^*_1$ \emph{は}、整な量 $b^{(2)}, c^{(2)}\ldots$ に関する、$\xi_0\ldots\xi_{k-1}$ \emph{の線型形式から成る加群である}ことが従う。同様に、$C^{(1)}(x)$ が生成する主イデアルも、これらの整な量に関する加群を与える：\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\] ここで $\zeta_\nu=x_1^\nu C^{(1)}(x)$ とおく。$\zeta_\nu$ \emph{は、整な量 $b^{(2)}, c^{(2)},\ldots$ に関して、互いに線型独立であり、また有限個の} $\xi$ \emph{からも線型独立である}。$\mathfrak C_1$ が $\Mmod_1$ で、したがって $\Gmod_1$ で割り切れることから、$\Gmod^*_1$ も $\Gmod_1$ で割り切れ、$\Mmod^*_1$ も $\Mmod_1$ で割り切れる。(22) を考慮すると、したがって \begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation} を得る。

(\NFolio{22}{66}23) と $\xi$ および $\zeta$ の線型独立性から、$i=2$ に対する定理 VII は次のように従う。まず、$\mathfrak C_1$ が $\Mmod_1$ で割り切れることにより、$\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$ となる。$\Gmod^*_1\mid\Mmod^*_1$ との同型を示すため、$\Gmod^*_1$ に属するある線型形式族 $g^*(\xi)$ が $\Gmod^*_1\mid\Mmod^*_1$ の代表系をなすとする。$\xi$ と $\zeta$ の線型独立性により、その各元について $g^*(\xi)\equiv 0(\Mmod_1)$ から $g^*(\xi)\equiv 0(\Mmod^*_1)$ が従う。それゆえ、これらの $g^*(\xi)$ は $\Mmod_1$ を法としても互いに合同ではなく、$\Gmod^*_1\mid\Mmod_1$ の代表系をなし、この代表系によって与えられる $\Gmod^*_1\mid\Mmod_1$ \emph{から} $\Gmod^*_1\mid\Mmod^*_1$ \emph{への対応は}、定義 V の意味で\emph{同型である}。

まったく同様に、\par $b^{(2)}g(\xi)\equiv0(\Mmod_1)$、$b^{(2)}\ne0$ から $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$、$b^{(2)}\ne0$ が従う。\par\noindent このことは $\Gmod^*_1$ に属するすべての $g(\xi)$ について、しかもそれらについてだけ成り立つ。なぜなら (23) により、$\Gmod^*_1$ は、基本イデアル $\gideal_1$ に属し、同時に $\xi$ の線型形式である多項式すべてから成るからである。したがって $\Gmod^*_1$ は $\Mmod^*_1$ の基本加群として特徴づけられる。

最後に、$x_3\ldots x_n$ を $\mathsf{P}(u)$ に添加すると、\begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho);\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots);
\end{aligned}\right.
\tag{24}
\end{equation} を得る。したがって、\[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho);\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{など}
\] である。注\textsuperscript{8)} を考慮すると、これにより $e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ が $\Mmod_1$ の単因子であることが分かる。\par これで $i=2$ に対する\emph{定理} VII \emph{のすべての部分が証明された}。

(22) と (23) では、$C^{(1)}(x)$ が $x_1$ に関して正則であることだけを用いたことに注意しよう。したがって、(12) の代わりに特殊な変換 \begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation} を基礎とする場合にも、これらの式と、それらに結びついて定理 VII へ至る議論はそのまま成り立つ。(25) を \begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{または}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n
\end{array}\right.
\tag{26}
\end{equation} と合成すれば、再び (12) が得られる。(25) によって $\overline{\mideal}_{(u)}$ が $\widetilde{\mideal}$ となり、$\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ が $\widetilde{\mideal}$ に対して、$\gideal_1,\Gmod_1\ldots$ が $\mideal$ に対してもつのと同じ意味をもつとする。このとき、\begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation} が成り立つ。

このとき、(27) \emph{は} (26) \emph{の逆変換によって} (23) \emph{からそのまま得られる}。このことは $\mideal$ と $C^{(1)}(x)$ について明らかに成り立ち、したがって $\widetilde{\mathfrak C}_1$ と $\widetilde\Mmod_1$ についても成り立つ。また $\gideal_1$ についても成り立つ。なぜなら、\[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{かつ}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\] は、$z=U_1(x)$ \NFolio{22}{67}によって互いに他を条件づけるからである。したがって (26) によって $\widetilde\gideal_1=\gideal_1$ となり、それゆえ $\widetilde\Gmod_1=\Gmod_1$ となる。さらに、(22) によって与えられる $\Gmod_1^*$ と $\Mmod_1^*$ の定義から、$\widetilde\Gmod_1^*$ と $\widetilde\Mmod_1^*$ についても同じことが成り立ち、したがって表示 (27) 全体について成り立つ。

\emph{一般の帰納的推論}のため、次の\emph{仮定}をおく：\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{「(28)}
\end{equation} ここで $\Gmod^*_{i-1}$ と $\Mmod^*_{i-1}$ は、整な量 $b^{(i)},c^{(i)},\ldots$ に関する、有限個の不定元 $\xi$ の線型形式から成る加群であり、これらの不定元は $x_1,\ldots,x_{i-1}$ のある冪積である。また $\zeta$ は、これらの整な量に関して、互いに線型独立であり、かつ $\xi$ からも線型独立であるとする。(12) の代わりに特殊な変換 \begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n
\end{aligned}
\tag{29}
\end{equation} を基礎とするときにも、(28) に対応する表示と、$\xi$ および $\zeta$ の線型独立性が成り立つものとする。この変換は、\[
 z=U_{i-1}(x)\quad\hbox{または}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n,
\] と合成することによって (12) を与えるものであり、しかも、この特殊な表示は $z=U_{i-1}(x)$ の逆変換によって (28) からそのまま得られるものとする。」

仮定 (28) と $\xi$ および $\zeta$ の線型独立性から、同じ代表系を対応させることにより、$\Gmod_{i-1}\mid\Mmod_{i-1}$ と $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ の同型が従う。これは (23) に続いて用いた議論とまったく同じである。同様に、$\Gmod^*_{i-1}$ は $\Mmod^*_{i-1}$ の基本加群となり、$\Mmod_{i-1}$ は 1 と異なる単因子を有限個しかもたず、それらが $\Mmod^*_{i-1}$ の 1 と異なる単因子であることも従う。

\emph{帰納的推論を実行する}ため、まず再び、$\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ に対して、したがって $\Gmod_{i-1}\mid\Mmod_{i-1}$ に対して、\emph{$x_i$ に関して有界な代表系}を選べることを示さなければならない。これは定理 III の (7) で証明した商表示 \begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation} から従う。ここで $C^{(i)}$ は、$\Mmod^*_{i-1}$ から得られる恒等的に零でない任意の $\rho$ 次行列式であり、$\rho$ は $\Mmod^*_{i-1}$ の階数である。特殊変換 (29) に関する仮定から、$C^{(i)}$ は\emph{常に $x_i$ \NFolio{22}{68}に関して正則であると仮定できる}。実際、$\Mmod^*_{i-1}$ に対応する加群 $\widetilde\Mmod^*_{i-1}$ は同じ階数をもつ。したがって、$\widetilde\Mmod^*_{i-1}$ から得られる恒等的に零でない任意の $\rho$ 次行列式 $\widetilde C^{(i)}$ が、$z=U_{i-1}(x)$ によって正則な $C^{(i)}$ へ移るならば、仮定により $C^{(i)}$ は $\Mmod^*_{i-1}$ から得られる $\rho$ 次行列式となる。

$C^{(i)}$ が存在することから、(8) と同様に、$\xi$ に適切な番号を付ければ、特殊な形をもつ $\rho$ 個の線型形式 \[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\] が $\Mmod^*_{i-1}$ に属することが従う。さて、$\xi$ の任意の線型形式は次の形に直すことができる：\begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation} ここで $a^{(i)}_1\ldots a^{(i)}_\rho$ は $x_i$ に関して有界であり、$C^{(i)}$ の次数 $k$ に達しない。この表示は\emph{一意}である。実際、\[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\] ならば、$x_i$ に関する次数を考慮しながら $\xi_1\ldots\xi_\rho$ の係数を比較することにより、すべての $a^{(i)}$ と $b^{(i)}$ が恒等的に零であることが従う。

特に、いま \[
 H(\xi)\equiv0(\Gmod^*_{i-1});\qquad\hbox{したがって}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{（(30) による）。}
\] とする。すると、定理 III の証明と同じように、\[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1})
\] を得る。したがって、定理 III の場合と同様に $\xi_{\rho+1}\ldots\xi_s$ の係数は零でなければならないから、\[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\] となる。これから $b^{(i)}_\tau$ も有界であり、$c^{(i)}_{\lambda,\tau}$ の最大次数に達しないことが従う。これで、$\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$、すなわち $\Gmod_{i-1}\mid\Mmod_{i-1}$ に対して、ある固定次数 $r$ に達しない、\emph{$x_i$ に関して有界な代表系の存在}が\emph{証明された}。

いま $\vartheta_1\ldots\vartheta_t$ によって、有限個の冪積 \[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho);\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\] を表す。また、可算無限個の式 \[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ 以下無限に}\ldots;\ \lambda=1,2,\ldots,\rho);
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,\nu=0,1\ldots\text{ 以下無限に}\ldots)
\] を一つの無限列 $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$ に並べる。このとき $\vartheta$ \emph{と} $\omega$ \emph{は、それぞれ相互に線型独立であり、また両者の間でも線型独立である}（\emph{整な量} $b^{(i+1)},c^{(i+1)},\ldots$ \emph{に関して}）。実際、\[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\] \NFolio{22}{69}とする。各和は有限個の項だけにわたる。仮定した $\xi$ と $\zeta$ の線型独立性、および整な量 $b^{(i)},\ldots$ に関する $\zeta$ 相互の線型独立性により、すべての $e^{(i+1)}_{\gamma\nu}$ が零となる。さらに表示 (31) の一意性から $c^{(i+1)}_{\alpha\lambda}$ と $c^{(i+1)}_{\beta\tau}$ が零となり、最後に $L_\lambda(\xi)$ の線型独立性から $d^{(i+1)}_{\gamma\lambda}$ が零となる。

いま加群 $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ を、整な量 $b^{(i+1)}$ に関する加群 $\mathfrak C_i$ とみなす。$\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ が $\Mmod_{i-1}$ で割り切れることにより、$\mathfrak C_i$ は $\Mmod_i$ で割り切れ、\[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\] となる。各 $H(x)\equiv0(\gideal_{i-1})$ に対して、(28)、(31)、および上で証明したことから、\[
 H(x)\equiv b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\] が、整な量 $b^{(i+1)},c^{(i+1)}$ に関する加群等式として成り立つ。一方、$\gideal_i$ は $\gideal_{i-1}$ で割り切れ、$\mideal$ は $\gideal_i$ で割り切れる。そこで特に、$\Gmod_i$ に属する各 $G(x)$ と $\Mmod_i$ に属する各 $F(x)$ について \[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),\qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
\] とおき、すべての $g(\vartheta)$ から成る加群を $\Gmod_i^*$、すべての $a(\vartheta)$ から成る加群を $\Mmod_i^*$ と表す。すると、(23) へ導いた議論とまったく同じ議論により、\begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation} を得る。(32) の導出でも、$C^{(i)}$ が $x_i$ に関して正則であることだけを用いた。したがって、特殊変換 (29) の添字を一つ増やして基礎とする場合にも、議論全体がそのまま成り立つ。また、(27) に続く議論とまったく同じ議論により、この特殊な表示は $z=U_i(x)$ の逆変換によって (32) からそのまま得られる。

これによって、一般の帰納段階の仮定 (28) などが、添字を一つ増やした場合についてすべて証明された。そして、すでに示したように、これらの仮定から定理 VII が直ちに従うので、\emph{定理} VII \emph{は一般に証明された}。同時に、$C^{(i)}$ の任意性から生じる \NFolio{22}{70}$\Gmod^*_{i-1},\Mmod^*_{i-1}$ の任意性が、剰余類系 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ の同型によって解消されることも示された。

特に、§\,3 で係数領域として基礎に置いた体 $\mathsf{P}$ の標数が零であるとする。すなわち、$\mathsf{P}$ に含まれ、単位から生成される素体が有理数型であるとする。このとき不定元 $u_{\mu\nu}$ を $\mathsf{P}$ の元 $\bar u_{\mu\nu}$ に特殊化して、$i=1\ldots n$ のそれぞれについて $C^{(i)}$ が $x_i$ に関して正則であり続けるようにできる。上の議論は、\emph{この特殊化のもとでも定理} VII \emph{が保たれる}ことを示す\srcfn{14)}{Hentzelt は、任意の $\mathsf{P}$ の代わりに全複素数体だけを取り、主として後者の場合を扱っている。不定元を基礎に置くのは、本来の消去理論においてだけである。さらに Hentzelt は、ここで与えた推論と本質的に同じ推論によって、終結式形式を作るには、各 $\Mmod_{i-1}$ において、固定された限界を超える何らかの有限次数まで $x$ について進めば十分であることを示している。ただし、定理 VII で与えた $\Gmod_{i-1}\mid\Mmod_{i-1}$ と $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ との同型が欠けており、この同型こそが次数の値からの独立性の理由を明らかにする。（E. N.）}。しかし、この場合、基本加群と単因子が、一般の場合から特殊化 $u_{\mu\nu}=\bar u_{\mu\nu}$ によって必ず生じるとは限らない\srcfn{15)}{$\mideal=(x^2,ux+y)$ に対して $\gideal_0=(1)$、$\gideal_1=(1)$ となる。$C^{(1)}=x^2$ を選べば、$\Gmod_1^*=(1,x)$、$\Mmod_1^*=(ux+y,xy)$ である。ここで $\Mmod_1^*$ は単因子 $y^2$ と $1$ をもち、$C^{(2)}=y^2$ を選べる。$u=0$ とすると、$C^{(1)}$ と $C^{(2)}$ はそれぞれ $x$ と $y$ に関して正則であり続けるが、$\widetilde{\Mmod}_1^*=(y,xy)$ は単因子 $y,y$ をもつ。したがって $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ はなお、有限個の不定元に関する加群の剰余類系と同型であるが、$\Gmod_1\mid\Mmod_1$ とは同型でない。これに対して $C^{(1)}=ux+y$ を選び、$C^{(1)}$ が正則であり続けるように特殊化したならば、同型も保たれたであろう。（E. N.）}。

\section*{§\,5. 多項式から成るイデアルの終結式形式と単因子形式。}

$x_{i+1}\ldots x_n$ を $\mathsf{P}(u)$ に添加する。すると $\Gmod_{i-1}$ と $\Mmod_{i-1}$、したがって $\Gmod^*_{i-1}$ と $\Mmod^*_{i-1}$ も、整な量を\emph{一つ}の不定元 $x_i$ の多項式とみなせる線型形式から成る加群となる。定理 VII により、この場合、$\Mmod_{i-1}$ の $1$ と異なる単因子と、$\Mmod_{i-1}$ の高々有限個の単因子 $1$ は、$\Mmod^*_{i-1}$ の単因子と一致する。これらの単因子の積、すなわち $\Mmod^*_{i-1}$ の第 $\rho$ 行列式因子は、$\Gmod^*_{i-1}$ から $\Mmod^*_{i-1}$ への移行変換の行列式に等しく、したがって定義 III により $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$ に等しかった。(24)、または一般の $i$ について (28) から得られる同様の式により、これらの単因子の積は、$\Gmod_{i-1}$ から $\Mmod_{i-1}$ \NFolio{22}{71}への移行変換の行列式にも等しいことが分かる。したがって、これは $N(\Gmod_{i-1}\mid\Mmod_{i-1})$ と表すべきである。ゆえに、\[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\] となる。ここで多項式 $R^{(i)}(x)$、すなわち $\Mmod^*_{i-1}$ から得られるすべての $\rho$ 次行列式の、多項式の意味での最大公約数は、$x_{i+1}\ldots x_n$ に関して整かつ原始的であると仮定できる。したがって、$C^{(i)}$ の約数として $x_i$ に関して\emph{正則}となる。同様に、$\Mmod_{i-1}$ または $\Mmod^*_{i-1}$ の最高単因子 $E^{(i)}(x)$ も、$x_{i+1}\ldots x_n$ に関して整かつ原始的であり、したがって $x_i$ に関して正則であると仮定できる。これにより、次の定義を得る。

\medskip
\noindent\textbf{定義 VI。} \emph{多項式 $R^{(i)}(x)$ を $\mideal$ の第 $i$ 段終結式と呼び、$E^{(i)}(x)$ を第 $i$ 段単因子と呼ぶ。したがって、第 $i$ 段終結式は基本イデアル $\gideal_{i-1}$ の $\mideal$ に関するノルムであり、$x_{i+1}\ldots x_n$ を $\mathsf{P}(u)$ に添加したもとで、加群 $\Gmod_{i-1}$ の $\Mmod_{i-1}$ に関するノルムとみなされる。同様に、同じ添加のもとで $(E^{(i)}(x))$ は商 $\Mmod_{i-1}/\Gmod_{i-1}$ に等しくなる。$\mideal$ の終結式形式および単因子形式とは、それぞれ積} \[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\] \emph{のことである。}

終結式形式と単因子形式について、次が成り立つ。

\medskip
\noindent\textbf{定理 VIII。} \emph{終結式形式は単因子形式で割り切れる。逆に、$E_\mideal$ のある冪は $R_\mideal$ で割り切れる。$E_\mideal$ と $R_\mideal$ は $\mideal$ で割り切れる。より一般に、$E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$ であり、したがって $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$ である。}

実際、ノルムは最高単因子で割り切れ、逆に、この最高単因子のある冪はノルムで割り切れる。したがって $x_{i+1}\ldots x_n$ を添加すれば、この割り切り関係は $R^{(i)}(x)$ と $E^{(i)}(x)$ について成り立つ。しかし $R^{(i)}(x)$ と $E^{(i)}(x)$ は $x_{i+1}\ldots x_n$ に関して原始多項式であると仮定したので、この割り切り関係はすべての不定元 $x_i,x_{i+1},\ldots,x_n$ に関して成り立つ。それゆえ、すべての不定元 $x$ に関するこれらの式の定義により、$R_\mideal$ は $E_\mideal$ で割り切れ、$E_\mideal$ のある冪は $R_\mideal$ で割り切れる。

さらに、定理 VII と定理 II により、$x_{i+1}\ldots x_n$ を添加したもとで、最高単因子 $E^{(i)}(x)$ は商 $\Mmod_{i-1}/\Gmod_{i-1}$ として定義される。したがって、すべての不定元 $x$ の多項式へ戻ると、各 \begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{に対して}\quad b^{(i+1)}\ne0\quad\hbox{が存在し，}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal)
\tag{33}
\end{equation} となる。特に $\gideal_0$ は単位イデアルに等しいから、\[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0
 \qquad\hbox{したがって}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\] を得る。一般に、\[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\] に対して、(33) により $b^{(i+1)}\ne0$ が存在し、$b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$ となる。したがって $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$ となる。$\gideal_n=\mideal$ であるから、\begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{したがって}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

(33) \NFolio{22}{72}において $G(x)$ が $\gideal_{i-1}$ のイデアル基底をなす有限個の多項式を遍歴するものとし、それらに対応する $b^{(i+1)}(x)$ の積を $c^{(i+1)}(x)$ と書く。このとき、\[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0
 \quad\hbox{したがって}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i)
\] となる。これを上と同じように有限回繰り返すと、\[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\] となり、したがってまた \[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\] となる。これで\emph{定理} VIII \emph{のすべての部分が証明された}。

定理 VIII は本質的に単因子形式の性質に基づく。一方、\emph{終結式形式が} $\mideal$ に対して\emph{特徴的な意味}をもつことは、次の定理が示す。

\medskip
\noindent\textbf{定理 IX。} \emph{$\nideal$ が $\mideal$ の約数---イデアルの意味での約数---であり、終結式形式 $R_\nideal$ と $R_\mideal$ が一致するならば、イデアル $\nideal$ と $\mideal$ は一致する。}

$\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ と $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ を、それぞれ $\mideal$ と $\nideal$ の基本イデアルとする。まず $\gideal_0$ と $\hideal_0$ はともに単位イデアルに等しいから、$\gideal_0=\hideal_0$ である。いま $\gideal_{i-1}=\hideal_{i-1}$ と仮定する。このとき $\Mmod_{i-1}$ と $\Nmod_{i-1}$ は同じ基本加群 $\Gmod_{i-1}$ をもつ。仮定 $R_\nideal=R_\mideal$ は、$x_{i+1}\ldots x_n$ を添加すれば、\[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{あるいは}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}),
\] と書ける。ここで (32) に対応して $\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$ とおいた。したがって $\Nmod^*_{i-1}$ も $\xi$ の線型形式から成る加群であり、$\Gmod^*_{i-1}$ がその基本加群である。$\Mmod_{i-1}$ が $\Nmod_{i-1}$ で割り切れることから、$\Mmod^*_{i-1}$ も $\Nmod^*_{i-1}$ で割り切れる。それゆえ定理 IV により、この添加のもとで $\Nmod^*_{i-1}$ と $\Mmod^*_{i-1}$ は一致し、したがって $\Nmod_{i-1}$ と $\Mmod_{i-1}$ も一致する。ところで、$x_{i+1}\ldots x_n$ の添加とは、$\Mmod_{i-1}$ または $\mideal$ に、\[
 b^{(i+1)}(x)G(x)\equiv0(\mideal);
 \qquad b^{(i+1)}\ne0
\] を満たすすべての多項式 $G(x)$ を加えることを意味する。すなわち、この添加によって $\Mmod_{i-1}$ または $\mideal$ は $\gideal_i$ となり、これに対応して $\nideal$ は $\hideal_i$ となる。したがって $\gideal_i=\hideal_i$ である。ゆえに $\gideal_n=\hideal_n$、すなわち $\mideal=\nideal$ が証明された。

\NFolio{22}{73}最後に、同じ移行原理を定理 V に適用すると、さらに次を得る。

\medskip
\noindent\textbf{定理 X。} \emph{$R^{(i)}=S^{(i)}T^{(i)}$ を、$R^{(i)}$ の、多項式の意味で互いに素な多項式 $S^{(i)}$ と $T^{(i)}$ への分解とする。このとき、ともに $\mideal$ を割り、第 $(i-1)$ 段の基本イデアル $\gideal_{i-1}$ を共有するイデアル $\fraks$ がただ一つ、同様にイデアル $\tideal$ がただ一つ存在し、$S^{(i)}$ は $N(\Gmod_{i-1}\mid\Smod_{i-1})$ に等しく、$T^{(i)}$ は $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$ に等しくなる。$\fraks$ と $\tideal$ は、それぞれ次を満たす多項式 $S(x)$ と $T(x)$ 全体として定義される：} \[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0
\] \[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\] \emph{また、$\gideal_i$ は $\fraks$ と $\tideal$ の最小公倍数に等しい：} \[
 \gideal_i=[\fraks,\tideal].
\]

ここで注意すべきことは、$\fraks$ と $\tideal$ に対する $s^{(i+1)},t^{(i+1)}$ は、それぞれ $\fraks$ と $\tideal$ の基底元に対応する $s^{(i+1)},t^{(i+1)}$ の積として、固定して選べるということだけである。また、上で述べたように、$x_{i+1}\ldots x_n$ を添加すると $\mideal$ は $\gideal_i$ となる。特に、$R^{(i)}$ の分解は、既約多項式の冪---準素因子---に至るまで続けることができ、それに対応して $\gideal_i$ は最小公倍数として表される。

\section*{§\,6. 本来の消去理論。}

定理 VIII または式 (34) により、\emph{終結式形式と単因子形式は} $\mideal$ \emph{で割り切れ、したがって} $\mideal$ \emph{のすべての零点で零となる}。ここで「$\mideal$ の零点」とは、$\mathsf{P}(u;x_{i+1}\ldots x_n)$ から得られる代数的閉体に属する $x_1\ldots x_i$ の値の組\srcfn{16)}{任意の体が、本質的に一意な仕方で代数的閉体へ拡大できることを、Steinitz は Algebraische Theorie der Körper（J. f. M. 137 (1910), 167--309 頁）で示し、それによって代数学の基本定理の有理的な対応物を与えた。実際には、各 $i=1,\ldots,n$ について、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の有限拡大体を扱う。（E. N.）} であって、その値の組において $\mideal$ のすべての多項式が零となるものをいう。ここでは $x_{i+1}\ldots x_n$ を係数領域に添加したものと考える（$(i=1,\ldots,n)$）。後で示すように、これらの添加された $x_{i+1}\ldots x_n$ は $\mathsf{P}(u)$ の量によって置き換えることもできる。\emph{消去理論の内容は、逆に、終結式形式の零点から} $\mideal$ \emph{の零点を導くこと}にある。この逆は、本節で展開する\emph{逐次消去}に基づく。次節では、そこで現れる形式 \NFolio{22}{74}$D^{(i)}(x)$ が $E^{(i)}(x)$ で割り切れることを示すので、$E^{(i)}(x)$ のある冪が $R^{(i)}(x)$ で割り切れることから、求める逆が従う。

ここで与える逐次消去の理論は、次の定理に基づく。

\medskip
\noindent\textbf{定理 XI。} \emph{$\bideal$ を、$\mathsf{P}$ を係数とする一つの不定元 $t$ の多項式から成るイデアル、したがって主イデアルとする。$h(t)$ を $\bideal$ に属する次数 $k$ の多項式とし、$\Bmod$ を、$h(t)$ を法として $\bideal$ が移る、$1,t,\ldots,t^{k-1}$ の線型形式から成る加群とする。このとき $\Bmod$ の階数は $k-p$ である。ここで $p$ は $\bideal$ の基底多項式 $f(t)$ の次数である。}

仮定により $h(t)=h_1(t)\cdot f(t)$ であり、$h_1(t)$ の次数は $k-p$ である。したがって、多項式 $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ が表す、$h(t)$ を法とする $\bideal$ の剰余類は線型独立である。また、$h(t)$ を法とする $\bideal$ の任意の剰余類は、この $k-p$ 個の特別な剰余類によって、$\mathsf{P}$ の係数を用いて線型に表される。一方、$h(t)$ を法として $\bideal$ は $1,t,\ldots,t^{k-1}$ の線型形式から成る加群となるので、その階数はちょうど $k-p$ である。

いま $\aideal=\aideal_1$ を変換された多項式イデアルとし、$A^{(1)}(x)$ を $\aideal_1$ に属する、$x_1$ に関して正則な次数 $k_1$ の多項式とする。また $\mathfrak A_1$ を、$A^{(1)}(x)$ を法として $\aideal_1$ が移る、$1,x_1,\ldots,x_1^{k_1-1}$ の線型形式から成る加群とする。その係数は多項式 $a^{(2)}(x)$ である。さらに $\aideal_2$ を、\emph{$\mathfrak A_1$ から得られるすべての $k_1$ 次行列式から導かれる $x_2\ldots x_n$ のイデアル}とする。定理 XI により、$\aideal_2$ \emph{が零イデアルであるための必要十分条件は、} $\aideal_1$ \emph{に属する多項式が共通の約数}---多項式の意味での約数---\emph{で、$x_1$ に関する次数 $p_1>0$ のものをもつことである}。$\aideal_2$ が零イデアルでなければ、$\aideal$ は変換されたイデアルであると仮定したので、それは $x_2$ に関して正則な次数 $k_2$ の多項式 $A^{(2)}(x)$ を含む。このことは、特殊変換 (25) と (26) から変換 (12) を合成すれば直接に分かる。再び $\mathfrak A_2$ を、$A^{(2)}(x)$ を法として $\aideal_2$ が移る、$1,x_2,\ldots,x_2^{k_2-1}$ の線型形式から成る加群とし、$\aideal_3$ を、$\mathfrak A_2$ から得られるすべての $k_2$ 次行列式から導かれる $x_3\ldots x_n$ のイデアルとする。このイデアルは $x_3$ に関して正則な多項式 $A^{(3)}(x)$ を含まなければならない。

この仕方で、零イデアルに達するか、または $\aideal_{n+1}$ が単位イデアルとなるまで手続きを続ける。$\aideal_{n+1}$ は $x$ を含まないので、零イデアルまたは単位イデアルでしかありえない。\emph{イデアル $\aideal_1,\aideal_2,\ldots$ は、} 基礎に置いた多項式 $A^{(\lambda)}(x)$ には依存せず、\emph{$\aideal$ によって一意に定まる}ことが分かる。これは $\aideal_1=\aideal$ について明らかであるから、$\aideal_1,\ldots,\aideal_\lambda$ について成り立つと仮定してよい。$A^{(\lambda)}(x)$ を法として $\aideal_\lambda$ が線型形式から成る加群 $\mathfrak A_\lambda$ へ移るとき、$\mathfrak A_\lambda$ は、$x_\lambda$ に関する次数が $k_\lambda$ に達しない $\aideal_\lambda$ の多項式全体としても特徴づけられる。したがって $\mathfrak A_\lambda$ は $A^{(\lambda)}(x)$ の\emph{次数} $k_\lambda$ だけに依存する。いま $\bar A^{(\lambda)}(x)$ を $\aideal_\lambda$ に属する、$x_\lambda$ に関して正則な次数 \NFolio{22}{75}$\bar k_\lambda>k_\lambda$ の多項式とし、$\overline{\mathfrak A}_\lambda$ を対応する線型形式から成る加群、$\bar\aideal_{\lambda+1}$ を $\overline{\mathfrak A}_\lambda$ の $\bar k_\lambda$ 次行列式から導かれるイデアルとする。このとき加群等式 \[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}).
\] が成り立つ。$A^{(\lambda)}(x)$ は $x_\lambda$ に関して正則であるから、多項式 $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$ を線型形式の新しい不定元として導入できる。したがって $\mathfrak A_\lambda$ の $k_\lambda$ 次行列式は $\overline{\mathfrak A}_\lambda$ の $\bar k_\lambda$ 次行列式と一致し、それゆえ $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$ となる\srcfn{17)}{原理的には、これは $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ と $\Gmod_{i-1}\mid\Mmod_{i-1}$ との同型の基礎となった推論と同じである。}。

さらに $\aideal_{\lambda+1}$ \emph{は常に} $\aideal_\lambda$ \emph{で割り切れる}。$\aideal_{\lambda+1}$ が零イデアルならば明らかである。そうでなければ $\mathfrak A_\lambda$ の階数は $k_\lambda$ である。したがって $\aideal_{\lambda+1}$ は、定義により、$\mathfrak A_\lambda$ の $k_\lambda$ 次行列式から成るイデアルであり、$\mathfrak A_\lambda$ で、したがって $\aideal_\lambda$ で割り切れる。それゆえ各 $\aideal_{\lambda+1}$ は $\aideal$ で割り切れる。\emph{したがって $\aideal_{n+1}$ が単位イデアルとなるならば、$\aideal$ も単位イデアルである。}

いま $\aideal$ が\emph{単位イデアルと異なる}とし、$\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$ とする。$D^{(i)}(x)$ を、定理 XI により存在する、$\aideal_i$ の全多項式の最大公約数---多項式の意味での約数---とする。$D^{(i)}(x)$ は $A^{(i)}(x)$ の約数であるから、それ自身 $x_i$ に関して正則であり、次数 $p_i>0$ をもつ。$x_{i+1}\ldots x_n$ を $\mathsf{P}(u)$ に添加する。このとき $D^{(i)}(x)$ は、$\mathsf{P}(u;x_{i+1}\ldots x_n)$ の代数拡大体において $p_i$ 個の一次因子に分解する。その一つを $x_i-\bar x_i$ とする。すると $x_i=\bar x_i$ において $\aideal_i$ のすべての多項式が零となり、したがって定理 XI により、この特殊化のもとで $\aideal_{i-1}$ の多項式は最大公約数 $D^{(i-1)}(x)$ をもつ。$D^{(i-1)}(x)$ は $A^{(i-1)}(x)$ の約数であるから、それ自身も $x_{i-1}$ に関して正則であり、次数 $p_{i-1}>0$ をもつ。特に恒等的に零ではなく、$\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$ の拡大体で $p_{i-1}$ 個の一次因子に分解する。その一つを $x_{i-1}-\bar x_{i-1}$ とすれば、これに $\aideal_{i-2}$ から得られる最大公約数が対応する。このように続けると、$\mathsf{P}(u;x_{i+1}\ldots x_n)$ の代数拡大体に属する、$\aideal$ の\emph{有限個の}共通零点に達する。逆に、$\aideal_\lambda$ は $\aideal$ で割り切れるから、$\aideal$ の任意の零点は $\aideal_\lambda$ の零点でもある。特に、$x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ が $\aideal$ の零点であるならば、$\aideal_{i+1}=0$ が従い、$\aideal_i$ の多項式は、一次因子 $x_i-\bar x_i$ をもつ最大公約数をもつ。以上をまとめると、次を得る。

\medskip
\noindent\textbf{定理 XII。} \emph{$\aideal$ は単位イデアルではなく、$\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$ とする。このとき $x_{i+1}\ldots x_n$ を $\mathsf{P}(u)$ \NFolio{22}{76}に添加すれば、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の代数拡大体に属する、有限個の互いに対応する値系 $\bar x_1\ldots\bar x_i$ が存在し、$x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ とおくと、$\aideal$ のすべての多項式が零となる。逆に、このような $\aideal$ の零点が存在するならば、$\aideal_{i+1}=0$ が従い、$\aideal_i$ のすべての多項式の公約数 $D^{(i)}(x)$ で、一次因子 $x_i-\bar x_i$ をもつものが現れる。}

定理 XII は特に、\emph{零点をもたない}任意のイデアル $\aideal$ は\emph{単位イデアル}であることを示す。

値系どうしの対応も明示する分解を得るため、新しい不定元 $v$ を導入し、これらを $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ に添加する。次のようにおく：\begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation} すると、(12) と (35) を合成したものは再び (12) 型の置換となる。ただし、$u_{i\kappa}$ は $w_{i\kappa}=u_{i\kappa}-v_\kappa$ に置き換えられ、より一般に $u_{i+\lambda,\kappa}$ は $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$ に置き換えられる。そこで、置換 (35) が、仮定により変換されたイデアルである $\aideal$ を $\bideal$ へ移すとする。このとき $\bideal$ は、$\aideal$ の $u_{\mu\nu}$ を $w_{\mu\nu}$ で置き換え、$v$ を添加するだけで得られる。同じ過程により、$\bideal$ から定義されるイデアル $\bideal_1,\bideal_2,\ldots$ は $\aideal_1,\aideal_2,\ldots$ から得られる。逆に、$\aideal_\lambda$ は $\bideal_\lambda$ から $v=0$ によって得られる。したがってイデアル $\aideal_\lambda$ と $\bideal_\lambda$ は同時に零イデアルとなるか、同時に零イデアルでなくなる。

いま再び $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$ とする。したがって $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$ でもある。$\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ を $\aideal$ の互いに対応する一組の零点系とする。$\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$ と定義すれば、(35) により、$\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ は $\bideal$ の零点となる。そこで $H^{(i)}(z,x)$ を $\bideal_i$ の全多項式の最大公約数とし、$v$ に関して整かつ原始的であると仮定してよい。このとき定理 XII の最後の部分により、$H^{(i)}(z,x)$ は因子 $
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})
$ をもち、$x_{i+1},\ldots,x_n$ を添加したときに現れる $\aideal$ の各零点には、このような因子が対応する。これで \emph{$H^{(i)}(z,x)$ の分解が尽くされる}こと、すなわち、$z$ \emph{および} $v$ の一次因子に分解されない因子 $H^{(i)}_1$ を $H^{(i)}$ から分離できないことを示さなければならない。それができると仮定する。$v$ に関する原始性の仮定により、$H^{(i)}_1$ は少なくとも一つの一次因子 $z_i-\bar{\bar z}_i$ を含み、ここで $\bar{\bar z}_i$ は $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$ の代数拡大体に属する。$\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ を、これに対応する $\aideal$ の零点とする。この零点は、$x_{i+1}\ldots x_n$ を添加したときに現れる $\aideal$ の\emph{有限個}の零点の一つと一致しなければならず、したがって $v$ に依存しない。それゆえ $\bar{\bar z}_i$ は必然的に $v$ を線型に含み、代数的または有理的で非線型な仕方では含まない。したがって、仮定に反して、$H^{(i)}_1$ から $z$ \emph{および} $v$ のもう一つの一次因子 $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})$ を分離できる。よって、明示的な分解は \[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\] \NFolio{22}{77}となる。$H^{(i)}$ の次数と各指数 $\alpha_\lambda$ は、$D^{(i)}(x)$ の対応する次数および指数と一致しなければならない。なぜなら、$H^{(i)}$ は特殊化 $u_{\mu\nu}=w_{\mu\nu}$ によって $D^{(i)}$ から生じ、$D^{(i)}$ は特殊化 $v=0$ によって $H^{(i)}$ から生じるからである。この分解はさらに、不定元 $u_{\mu\nu}$ を $\mathsf{P}$ に添加したため、$\aideal$ から始める消去においても、$D^{(i)}$ の各零点 $\bar x_i$ には、$\aideal_{i-1}\ldots\aideal_1$ の\emph{線型の}最大公約数、またはその冪が対応し、したがって $\aideal$ の互いに対応する零点系 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ がそのつど\emph{ただ一つ}だけ生じることを示す\srcfn{18)}{ここで与えた逐次消去は、Kronecker の方法とは異なり、与えられたイデアル $\aideal$ だけに依存し、どのイデアル基底にも依存しないことを指摘しておく。特に、指数 $\alpha_\lambda$ についても同じである。Hentzelt によれば、この方法で消去を完全に実行するには、商 $\aideal_i/D^{(i)}$ に対して手続きを続ける必要があるが、次節を考慮すれば、これは省いてよい。（E. N.）}。

\section*{§\,7. 終結式形式と消去理論。}

終結式形式と消去理論との関係を確立するため、§\,6 で述べた逐次消去を、特に\emph{イデアルを第 $i-1$ 段基本イデアルで割った商} $\aideal=\mideal/\gideal_{i-1}$ に適用する。まず、この商が変換されたイデアルであることを示さなければならない。$\mideal$ は変換されたイデアルであり、したがって §\,3 の定理 VI により $\gideal_{i-1}$ も変換されたイデアルである。\[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\] から、\[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)});
 \quad\hbox{したがってまた}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\] が従う。すなわち、\[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{したがって}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal),
\] である。これで $H_\lambda(x)$ が $\mideal/\gideal_{i-1}$ で割り切れることが証明され、したがって、このイデアルが変換されたイデアルであることも証明された。ゆえに §\,6 の消去法を適用できる。

一方、(28)---§\,4---を考慮すれば、(30) は $C^{(i)}(x)$ が $\mideal/\gideal_{i-1}$ で割り切れることを示す。ここで $C^{(i)}(x)$ は、$\Mmod^*_{i-1}$ から得られる恒等的に零でない任意の $\rho$ 次行列式である。$i>1$ \NFolio{22}{78}のとき $C^{(i)}$ は $x_1$ に関して零次であるから、イデアル $\aideal=\aideal_1$ に対応する加群 $\mathfrak A_1$ は多項式 $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$ を含み、したがって $(C^{(i)})^{k_1}$ は $\aideal_2$ で割り切れる。同様に $(C^{(i)})^{k_1k_2}$ は $\aideal_3$ で割り切れ、最後に $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ は $\aideal_i$ で割り切れる。したがって $\aideal_1,\ldots,\aideal_i$ は\emph{零イデアルと異なる}。このことは $i=1$ についても成り立つ。いま $D^{(i)}(x)$ を $\aideal_i$ の全多項式の最大公約数とする。これが次数 $p_i>0$ をもつのは、$\aideal_{i+1}$ が零イデアルとなる場合に限る。$D^{(i)}(x)$ の定義と、$\aideal_i$ が $\aideal$ で割り切れることから、\[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0;
\] を得る。したがって $d^{(i+1)}D^{(i)}$ は、$x_1\ldots x_{i-1}$ を含まない、$\mideal/\gideal_{i-1}$ に属する多項式である。一方、$E^{(i)}(x)$ は、$\Mmod_{i-1}$ または $\Mmod^*_{i-1}$ の最高単因子として、定理 II と §\,4 により、$\mideal/\gideal_{i-1}$ に属し $x_1\ldots x_{i-1}$ を含まない全多項式の、多項式の意味での最大公約数と定義されていた。したがって $d^{(i+1)}D^{(i)}$ となり、さらに $E^{(i)}(x)$ が $x_i$ に関して正則であるため、$D^{(i)}(x)$ も $E^{(i)}(x)$ \emph{で割り切れる}。

同じ議論は、変換 (12) が最初から (35) と合成されていた場合、すなわち不定元 $u_{\mu\nu}$ が $w_{\mu\nu}$ に置き換えられていた場合にも行える。これにより $H^{(i)}(z,x)$ は、対応する $\bar E^{(i)}(z,x)$ で割り切れる。$D^{(i)}(x)$ と $H^{(i)}(z,x)$ が特殊化によって相互に得られるのと同様に、$E^{(i)}(x)$ と $\bar E^{(i)}(z,x)$、また $R^{(i)}(x)$ と $\bar R^{(i)}(z,x)$ も特殊化によって相互に得られる。したがって、一次因子への分解に現れる重複度も相互に一致しなければならない。さらに $E^{(i)}(x)$ のある冪が $R^{(i)}(x)$ で割り切れることを考慮すると、以上を次のようにまとめられる。

\medskip
\noindent\textbf{定理 XIII。} \emph{$R^{(i)}(x)$ を $\mathsf{P}(u,x_{i+1}\ldots x_n)$ の代数拡大体上で一次因子 $x_i-\bar x_i$ に分解するとき、$\bar x_i$ はただ一通りに、互いに対応する一組の値系 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ へ補うことができ、この値系は $\mideal/\gideal_{i-1}$ の零点、したがって $\mideal$ の零点となる。このように $R^{(i)}$ の一次因子から生じる $\mideal$ の有限個の零点---$x_{i+1}\ldots x_n$ を添加した後には有限個となる---は、次の明示的な分解によって一つにまとめられる：} \begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation} \emph{$\bar R^{(i)}(z,x)$ は $z_i$ に関して正則であるから、この分解は、$\mathsf{P}(u)$ に添加された $x_{i+1}\ldots x_n$ を、$\mathsf{P}(u)$ またはそこから導かれる代数的閉体に属する任意の特殊な値系 $\bar x_{i+1}\ldots\bar x_n$ で置き換えても保たれる。}

これにより同時に、\emph{終結式形式の個々の因子に従って} $\mideal$ \emph{の零点を分離すること}も達成された。$\mathsf{P}(u)$ に添加された不定元 $x$ の個数は、対応する代数的図形の\emph{次元}とも呼ばれる。

$\bar R^{(i)}(z,x)$ の分解、またはそれに対応する $R^{(i)}(x)$ \NFolio{22}{79}の分解において、$\mathsf{P}(u,x_{i+1}\ldots x_n)$ に関して共役な因子を一つにまとめると、一般の $\mathsf{P}$ ではそれらの全部または一部が同一となりうるが、$R^{(i)}(x)$ は $\mathsf{P}(u,x_{i+1}\ldots x_n)$ に関して既約な多項式の冪へと分解される：\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\] 定理 X により、この分解には $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$ という表示が対応し、$S^{(i)}_\mu(x)^{\beta_\mu}$ は $\gideal_{i-1}$ のイデアル $\fraks_\mu$ に関するノルム、または $\Gmod_{i-1}$ の $\fraks_\mu$ に対応する加群に関するノルムに等しくなる。これにより\emph{指数} $\beta_\mu$ \emph{の意味}も明らかとなる。とりわけ、$\gamma_\mu$ を $S^{(i)}_\mu$ の次数とすれば、重複度 $\beta_\mu\gamma_\mu$ は、\emph{$\mathsf{P}(u,x_{i+1}\ldots x_n)$ に関して線型独立な、$\gideal_{i-1}$ の $\fraks_\mu$ を法とする剰余類の個数}に等しい。

最後に、$\mathsf{P}$ が標数零である特殊な場合を簡単に考える。$u_{\mu\nu}$ を $\mathsf{P}$ に属する量 $\bar u_{\mu\nu}$ へ特殊化し、$n$ 個の行列式 $C^{(i)}(x)$（$(i=1,2,\ldots,n)$）がそれぞれ $x_i$ に関して正則であり続けるようにすれば\srcfn{19)}{Hentzelt は初めから $u_{\mu\nu}$ にこの特殊化を施している。そのため、$H^{(i)}(z,x)$ および $\bar R^{(i)}(z,x)$ が $z$ \emph{と} $v$ の一次因子へ分解できることを証明するにも、はるかに複雑な考察を用いなければならない。その際に現れる指数は、上で得た指数と必ずしも一致しない。（E. N.）}、$R^{(i)}$ の正則性も保たれる。この特殊化により、$R^{(i)}$ と $\bar R^{(i)}(z,x)$ はいずれも $\Mmod^*_{i-1}$ から得られる全ての $\rho$ 次行列式の公約数となるが、必ずしも最大公約数とはならない。しかし、この後者の性質も保たれるように特殊化を施すことが常にできる。実際、加群基底の存在が示すように、$\bar R^{(i)}(z,x)$ は $\Mmod^*_{i-1}$ から得られる有限個の $\rho$ 次行列式の最大公約数としても特徴づけられる。そのように特殊化された $\bar R^{(i)}(z,x)$ の分解は、(36) において $u_{\mu\nu}$ を $\bar u_{\mu\nu}$ で置き換えるだけで得られる。したがって、消去理論全体が保たれる。

\begin{center}
（1922 年 3 月 17 日受理。）
\end{center}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}
\providecommand{\dd}{\mathrm d}
\providecommand{\D}{\Delta}
\providecommand{\Om}{\Omega}
\providecommand{\dx}{\dd x}
\providecommand{\dy}{\dd y}

\PaperStart{23}{1923}{代数的不変式と微分不変式}\Example{11}\NFolio{23}{177}
\setcounter{footnote}{0}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923), 177--184 頁
\end{center}

\begin{center}
{\Large\bfseries 代数的不変式と微分不変式}\par
\vspace{0.45em}
1922 年 9 月 18 日のライプツィヒでの講演に基づく報告。\par
\vspace{1.0em}
エミー・ネーター（ゲッティンゲン）
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

代数的不変式および微分不変式の発展について報告するにあたり、私は両分野とも、Hilbert の言葉によれば素朴な時期と形式的な時期に続く批判的時期に話を限りたい。この批判的時期を特徴づける名は、代数的不変式については Hilbert 自身、微分不変式については Riemann である。内容の面からいえば、代数的不変式については、これらの問題をめぐって本質的に発達し、ここでその全き鋭さを発揮しえた代数学の算術的方法が、微分不変式については、形式的変分法の方法がそれを特徴づける。そこで私は、個々の対象を越える意義をもつ算術的方法について報告し、第二部では、まさに変分法の方法に即して達成される微分不変式の代数的不変式への従属だけを扱うことにする。

\textbf{1.} \emph{代数的不変式}の基礎には、周知のように、$x_1,\ldots,x_n$ における\emph{一般線型群}がある：\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{または簡単に}\qquad x=S(x'),} ここで $s_{ik}$ は不定元を表し、したがって $\D=|s_{ik}|$ は零でない。いま $f(a,x)$、$g(b,x),\ldots$ を $x$ の形式で、それぞれ次数 $\alpha,\beta,\ldots$ をもち、不定元 $a,b,\ldots$ を係数とするものとする。このとき (1) によって $a,b,\ldots$ の\emph{誘導変換}が生じる。実際、\[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\] から、$a',b',\ldots$ は $a,b,\ldots$ の線型斉次関数となり、その係数は $s_{ik}$ に関してそれぞれ $\alpha,\beta,\ldots$ 次となる：\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .} ここで\emph{不変式}とは、変換 (1) および (2) に対する不変式をいう。すなわち、不定元 $a,b,\ldots,x,y,\ldots$（ここで \NFolio{23}{178}$y=S(y')$ とも変換される）の整有理関数であって、変換を施すと置換行列式の冪を因子として自らを再現するものである：\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).} $I$ の係数は有理数、さらには有理整数であると仮定してよい。任意の数体 $P$ の係数をもつ不変式は、$P$ の係数を用いて、そのような特殊な不変式有限個によって線型的に表せるからである。同様に、$I$ が各系列について別々に斉次であると仮定しても制限にはならない。ここでも任意の不変式は、そのような特殊な不変式有限個の和として組み立てられるからである。

逆に、(1) と (2) は条件 (3) によって再び決定されることに注意しておく。Ostrowski と Schur が最近示したように、\footnote{A. Ostrowski と I. Schur, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922), およびこれに続く Ostrowski の未刊行の研究。} 誘導変換は、各系列ごとに分離して働く線型変換の全体、すなわち、明示できる一定の例外を除いて、$x,y,\ldots$ を含まない任意の不変式 $I$ を許す変換の全体としても特徴づけられる。

二つの不変式の積は再び不変式であるが、和が不変式となるのは、重み、すなわち (3) の指数 $\varrho$ が一致するとき、かつそのときに限られる。しかし行列式一の変換に制限すれば、任意の和も再び不変式となり、そのように制限された群に対するすべての不変式を尽くす。したがって整域、しかも\emph{斉次整域}が得られる。これは、ある多項式がその領域に属すれば、その斉次成分も一つずつ属するような領域であり、ここでは再び (3) に従う各系列ごとに斉次な不変式に帰着する。

ここで、不変式論、ひいては算術的代数学全体がその周囲で発展した根本問題が生じる：\emph{この整域は有限なものか、すなわち、任意の不変式を $I_1,\ldots,I_k$ によって整有理的に $I=G(I_1,\ldots,I_k)$ と表せるような有限の整基底 $I_1,\ldots,I_k$ をもつか。} この問題に対する Hilbert の解法は、整基底の問題をイデアル基底の問題へ還元することに基づく。二元の場合に対する Gordan の証明は、見通しのきかない記号計算のため拡張を許さず、Mertens-Hilbert \NFolio{23}{179}の証明も二元形式を線型形式へ分解するため拡張を許さない。ここでは算術的な根本思想を強調しつつその論旨を手短に示し、次いで関連する三つの問題圏、すなわち有限個の手順による基底の実際の構成、部分群における有限性問題、および整数係数性を考慮した有限性問題へ進みたい。

\textbf{2.} （有限）代数的数体における\emph{イデアルの定義}を思い起こそう。体の数からなる系 $\ma$ は、次を満たすときイデアルと呼ばれる。
\PXXIIIitem{1}{$\ma$ が、その体のすべての整数からなる領域 $\mo$ に属すること、}
\PXXIIIitem{2}{$\alpha$ と $\beta$ が属すれば、差 $\alpha-\beta$ も $\ma$ に属すること、}
\PXXIIIitem{3}{$\alpha$ が属すれば $\lambda\alpha$ も $\ma$ に属すること。ただし $\lambda$ は $\mo$ の任意の元とする。}
そして周知の定理によれば、すべてのイデアルは\emph{イデアル基底}をもち、$\ma=(\alpha_1,\ldots,\alpha_k)$ と書ける。すなわち、$\ma$ の元 $\alpha_1,\ldots,\alpha_k$ が有限個存在し、2. と 3. によって $\ma$ が $\alpha_1,\ldots,\alpha_k$ から導かれ、したがって $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ が $\ma$ の全要素を尽くす。\footnote{$k$ を二まで減らせることは、以下では問題にならない。}

このイデアルの定義は、$\mo$ が整域をなすということだけに基づく。したがってイデアルの概念もイデアル基底の概念も、$\mo$ を任意の整域に置き換えても文字どおり保たれる。

さて Hilbert の有限性証明は、次の三定理に分かれる。
\PXXIIIitem{1}{有理性領域を係数とする $n$ 個の不定元の全多項式の領域では、すべてのイデアルについてイデアル基底定理が成り立ち、したがって任意の系 $\mS$ についても成り立つ。}
\PXXIIIitem{2}{多項式からなる斉次整域 $\mJ$ が有限なものであるための必要十分条件は、$\mJ$ においてイデアル基底定理が成り立つことである。}
\PXXIIIitem{3}{不変式領域 $\mJ$ では、イデアル基底定理は次の強化形で成り立つ。全多項式の領域に関して作った任意のイデアル基底が同時に $\mJ$ のイデアル基底でもあり、したがって}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{ならば常に}\qquad
 I=i_1I_1+\cdots+i_kI_k
\] が成り立つ。ここで $A$ は $a,b,\ldots,x,y,\ldots$ の多項式を、$i$ は不変式を表す。

1. \NFolio{23}{180}の証明は、原理上、代数的数体の場合と同じ推論に基づく。どちらの場合も、イデアル基底の存在は、線型形式からなる加群についての一般定理の直接の帰結である。\footnote{これについては、代数関数の算術理論に関する私の比較報告、Jahresber. 28 (1920), 187 頁および注 2), 188 頁を参照。} 1. から、多項式からなる任意の有限整域についてイデアル基底の存在が直ちに従い、斉次領域について逆も成り立つことは容易に分かる。不変式の特殊な性質が使われるのは 3. だけである。Hilbert では 3. は $\Omega$ 過程に関する周知の定理から従う。一方、近年 E. Fischer は、別の一般定理を基礎にすれば、一般線型群が各変換とともにその反傾変換、またはその共役複素変換を含むという性質だけから 3. を導けることを示した。\footnote{E. Fischer, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915, および Leipzig 講演。}

\textbf{3.} \emph{基底の実際の構成}は、\emph{関数体}の理論を援用して有限性概念をさらに算術的に変形することに基づく。次が成り立つ。
\PXXIIIitem{4}{多項式からなる整域 $\mJ$ が有限なものであるための必要十分条件は、$\mJ$ の中に有限な部分領域 $\mJ'$ が含まれ、$\mJ$ が $\mJ'$ に代数的に整に依存することである。このとき $\mJ'$ の任意の整基底は、これら代数的に整な量の基本系によって $\mJ$ の基底へ補われる。\footnote{Hilbert は（Über die vollen Invariantensysteme, Math. Annalen 42 (1893), §\,1 および 2）、仮定した有限性からこれらの事実が従うことを示した。逆に、代数的に整な依存性から有限性が従うことは、有理基底の存在から分かる（E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), §\,12）。}}
とくに不変式の場合のように、イデアル基底定理が強化形 3. で成り立つ斉次領域 $\mJ$ を考えるなら、そのような領域 $\mJ'$ は、その消滅から $\mJ$ のすべての多項式の消滅が従うような、常に存在する有限個の多項式 $I_1,\ldots,I_s$ の任意の一組を整基底として導かれる。この事実は再びイデアル論の一般定理に基づく。
\PXXIIIitem{5}{多項式からなる任意のイデアル $\ma$ に対し、有理整数 $r$ が存在して、$\ma$ のすべての零点で消える任意のイデアル $\mb$ について $\mb^r$ は $\ma$ で割り切れる。}

不変式の場合には、$I_1,\ldots,I_s$ の\emph{次数の上界}、したがってその個数 $s$ \NFolio{23}{181}の上界も、基礎に置いた基本形式の次数だけに依存する形で決定できる。ここでも不変式の特殊な性質が使われる。すなわち、数値的に特殊化した基本形式の系が零でない不変式をもつための必要十分条件は、$\D=|s_{ik}|$ が変換後の係数上整であることである。

この上界から K. Hentzelt\footnote{私はこの研究を近く遺稿から刊行する予定である。} は、\emph{整基底に属する不変式の次数の上界}を求めた。この上界も基本形式の次数だけに依存する。すなわち彼は、5. の\emph{指数} $r$ について、$\ma$ のイデアル基底に属する多項式の個数と最高次数だけに依存し、それらの係数には依存せず、しかも与えられた数から有限個の手順で計算できる\emph{上界}を与えたのである。原理的には、これによって提起した問題は完全に解決された。ただし、その上界はきわめて高い。例えば三元二次形式では、判別式、すなわち三次の不変式だけですでに $x$ を含まない全不変式の基底となるのに、Hilbert と Hentzelt の評価では数百万にまで達する。

\textbf{4.} 一般線型群の\emph{部分群}の不変式に関する有限性問題では、まだ部分的成果に達したにすぎない。その方法はほとんどもっぱら、Study が直交群について採った手続きに従い、部分群の不変式を一般線型群の同時不変式へ還元することに基づく。Weitzenböck は運動不変式とアフィン不変式について、Deruyts は半不変式と剪断不変式についてこれを実行した。\footnote{文献については、Weitzenböck の不変式論に関する百科事典項目 III E 1 を参照。} この方法がどこまで及ぶかはまだ未決である。2. の末尾で述べた Fischer の指摘も、一連の部分群について有限性問題を解く。とくに直交群については、これにより最も簡単な証明が得られる。しかし半不変式の例は、Fischer が近年指摘したように、\footnote{Leipzig 講演および Math. Zeitschrift。} 部分群では、有限性にもかかわらず、イデアル基底に関する強化形 3. が成り立つ必要はないことを示す。

この有限性問題を体論の意味で捉えると、Hilbert \NFolio{23}{182}の\emph{相対的に整な関数}の問題、すなわち、有理関数体の多項式全体からなる整域が常に有限なものであるかという問題へ至る。この方向では、有限群の不変式に対し、際立った整基底を直接与えられるという、初等的に証明できる事実がある。それは Galois リゾルベントの係数系である。\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} 不変式の有限性定理を\emph{整数係数性}に関して強化できるかという問題も、一般にはまだ解決されていない。確かに Hilbert が示したように、イデアル基底定理は全整数係数多項式の領域についても成り立ち、イデアル基底と整基底との関係 2. もそのまま保たれる。\footnote{この関係から、とくに、私が Math. Ann. 83 (1921) で展開した一般イデアル論の分解定理が、すべての有限整域について成り立つことが従う。} しかし、必要ではない強化形 3. の証明は通用しない。\emph{二元不変式}の場合には、\emph{整数係数での有限性}を証明できる。\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.} その証明は、二元の場合の Mertens-Hilbert の有限性証明を整数係数性に関して強化したものだが、整数係数イデアル基底の定理だけでなく、二元形式を線型形式へ分解することも用いるため、より多くの不定元へ移すことはできない。これに対し、同様の基礎の上で、先に述べた証明を強化すれば、\emph{整数係数での有限性}が\emph{有限群の不変式}について得られる。ただしここでも、基底を実際に与えるのではなく存在証明だけが得られる。\footnote{11) で引用した論文の §\,4。} ここでも、関数体論と一般イデアル論のさらなる発展だけがおそらく目標へ導くであろう。

\textbf{6.} ここで\emph{微分不変式}へ移り、序論で提起した、それを代数的不変式論へ還元する問題に進む。\par 基礎となる群は、周知のように $x_i=x_i(y)$ によって次のように定義される：\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .} (4) によって誘導される変換へ移るには、任意の関数 $f(x,d x)=g(y,d y)$ を基礎に置けばよい。(4) に対する $\delta f,\delta^2f,\ldots$ の不変性を要求すると、$x$ と $d x$ による $f$ の導関数についての変換が得られる。例えば $d x$ に関して斉次な形式に限れば、\[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\] $a'$ は $a$ に関して線型となり、$\frac{\partial a'}{\partial y}$ は $a$ \NFolio{23}{183}と $\frac{\partial a}{\partial x}$ に関して線型となる、等々：\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right),\ldots} そして問題は、変換 (4) と (5) に対する不変性である。このとき現れるすべての量 $
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$ は不定元とみなすべきであるから、各変換の行列式は確かに零でない。形式的に完成した理論を特殊な関数へ適用するときに初めて、ある領域で変換が一意に可逆なままであり、十分な数の微分商が存在するような関数へ制限する問題が生じる。これは、代数の場合、数値的特殊化に際して行列式 $|s_{ik}|$ が零でないと仮定しなければならないのとまったく同じである。

このように、現れるすべての引数を不定元とみなすとき、通常の代数的方法では直接扱えない特殊な線型群を考えることになる。この群では $d x$ の変換と $a'=A_0(a)$ の変換が (1) およびそこから誘導された (2) と一致する。そこで、一般に\emph{新しい引数を導入する}ことによって、変換 (4) と (5) を一般線型群 (1) と、それによって\emph{誘導される変換} (2) へ\emph{還元できる}か、という問題が生じる。

これは実際に可能である。高次微分 $d^2x,\ d\delta x\ldots$ は、$f(x,d x)$ に属する変分問題から生じる Lagrange の導関数と、さらにそれらを極化して得られる結合（Weyl と Schouten のいう接続）で置き換えられる。これらはすべて $d x$ に共変的であり、したがってその変換は一般線型群 (1) によって与えられる。一方、$\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$（より一般には、斉次と仮定した $f$ の $x$ と $d x$ による導関数）は、「高次変分の正規形」から、上記の $d^2x,\ d\delta x\ldots$ の消去によって生じる一定の形式の係数と、それらの「共変微分」 \[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\] で置き換えられる。そして $[\Omega_i^{(k)}]$ は (4) と (5) に対する不変式で $d x$ と $\delta x$ だけに依存するから、その係数は代数的に誘導される変換 (2) を満たす。\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten. 1918.} \NFolio{23}{184}この\emph{還元定理}により、微分不変式論は代数的不変式論に従属する。

$f(x,d x)$ が $d x$ に関して $\alpha$ 次の斉次形式であるとき、$[\Omega_i]$ の列は $[\Omega_\alpha]$ で終わる。二次形式では $[\Omega_2]$ は Riemann の曲率形式と一致し、ここで示した構成過程は、Riemann がラテン語の懸賞論文で与え、またそれとは独立に、Riemann の教授資格講演を受けて Lipschitz が展開した過程とまったく同じである。\footnote{7) で挙げた Weitzenböck の百科事典項目の第二部第 28 項にある、Riemann と Lipschitz に関する私の叙述も参照。} Christoffel と Ricci が二次微分形式について計算で示した還元定理の証明は、「Riemann 正規座標」の導入に基づく。この座標は一点から出る極値曲線を直線に変換する。これによって $x$ の任意の変換に正規座標の線型変換が対応するので、正規座標が一般線型群への移行をもたらす。

Weyl と Schouten に従い、群の定義に変分問題ではなく\emph{接続}だけを基礎に置く場合にも、このような還元定理があるかという問題が生じる。すなわち、Lagrange の導関数に対応して、高次微分を消去する式 $\psi_i(d\delta x,d x,\delta x)$ を立て、二次微分形式との類比により、それ自体は不要な制限、すなわち $\psi_i$ が $d x$ に関して線型であるという制限を加える場合である（任意の斉次 $f(x,d x)$ では、極化した Lagrange の導関数は $d x$ に関して一次斉次にすぎない）。$\psi$ が $d x$ に共変的であることを要求すると、その係数の変換が誘導され、それによって (5) と同様に群が定まる。最低階の不変式については、Weitzenböck が Weyl の場合に還元定理を計算で確認したが、一般的な構成法はまだない。\footnote{次を参照：Weyl, Raum, Zeit, Materie; Schouten, Math. Zeitschr. 13 (1922); Weitzenböck, Sitzungsber. d. Wiener Akademie, 1920 u. 1921.}

\begin{center}
（1922 年 10 月 26 日受理。）
\end{center}
\endgroup

\PaperStart{24}{1923}{消去理論と一般イデアル論}\NFolio{24}{229}
\setcounter{footnote}{0}

\relax
\begin{center}
Math. Ann. 90 (1923), 229--261 頁\\[0.9em]
{\Large\bfseries 消去理論と一般イデアル論}\\[1.0em]
著者\\[0.45em]
エミー・ネーター（ゲッティンゲン）\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

以下で問題となるのは、私が Hentzelt の叙述\footnote{Kurt Hentzelt, Zur Theorie der Polynomideale und Resultanten. E. Noether 編、Math. Ann. 88 (1922), 53--79 頁; 以下 H.-N. と引用する。} に与えた算術的な形、すなわち多項式領域におけるイデアル論と記述しうる形の消去理論を、一般イデアル論\footnote{E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 24--66 頁; 以下 Idealtheorie と引用する。} の中に位置づけることであり、同時に零点に関わる部分を新たに基礎づけることである。ここで参照できるよう、両理論の基本概念、および体論の基本概念\footnote{E. Steinitz, Algebraische Theorie der Körper, J. f. M. 137 (1910), 167--309 頁; 以下 Steinitz と引用する。} を §\,1 で簡潔にまとめておく。

\protect\Example{81}この位置づけと新たな基礎づけは、四つの問題を中心にまとめられる。次元概念の算術的定式化、零点の理論、ノルムおよび単因子に関する分解定理と一般イデアル論の分解定理との関係、そしてノルムおよび単因子形式による素イデアルと準素イデアルの特徴づけである。

\emph{次元概念}（§\,4）の算術的定式化は、素イデアルの鎖によって与えられる。これは、曲面上には曲線があり、曲線上には点があるという事実の算術的対応物である。この算術的定式化は、消去理論におけるパラメータによる定義と同一であることが証明されるが、わずかな修正を加えれば任意の環領域へ移すことができる。また他の諸問題の一部の移行と合わせて、そこではイデアルの構造を正確に見通す手段を与える。このことは別のところで示す予定である。

H.-N. \NFolio{24}{230}では、\emph{零点}の問題は通常どおり、与えられたイデアルに対して直接に、すなわち逐次消去へ戻ることによって扱われるため、検算的性格を完全には避けられない。これと対照的なのが、一変数多項式で常に用いられる道筋である。すなわち、与えられた多項式を素関数の冪（準素関数）の積として表し、各素関数に対して、その剰余類体と同型な零点体を構成する。素関数の次数はこの体の次数を与えるが、同じ零点をもつ準素関数の次数は、この準素関数を法とする剰余類環の次数を与える。各素関数について Galois 拡大体へ移れば、線型因子への分解が得られ、これにより最初に与えた多項式について、零点、線型因子分解、重複度の問題が解決される。これに完全に対応して、ここでは（§\,3）素イデアルを法とする剰余類系を、商の形成によって剰余類体へ拡張し、それに同型な零点体を構成する。この零点体は、たとえば $x_{i+1},\ldots,x_n$ という不定元を添加して生成される部分体を含む。ノルムの次数はこの部分体に関する次数を与え、同時に Galois 拡大体へ移ることによって、単因子形式、したがってノルムの線型因子への分解が得られる。対応する準素イデアルについては零点は同じであり、分解も同時に与えられる。なぜならノルムは素イデアルの単因子形式の冪となるからである（§\,2）。ノルムの次数は、不定元から得られる部分体に関して、準素イデアルを法とする剰余類環の次数を与える。

したがって任意のイデアルの零点の問題は、\emph{ノルムと単因子に関する分解定理と一般イデアル論の分解定理との関係}へ還元される（§\,5）。イデアルの零点が個々の随伴素イデアルの零点から構成されるという事実は、ノルムが最大準素因子へ分解され、それらが個々の随伴素イデアルの単因子形式の冪に等しくなることに対応する。\footnote{消去理論と一般イデアル論のこの並行性は、Kronecker の消去理論では満たされない。H.-N., 注 4) を参照。} これによって一般の場合のノルムの線型因子分解が実現される。重複度は、H.-N. では基本イデアルとその成分によって解釈される。すなわち、ノルムの最大準素因子の次数は、$x_{i+1},\ldots,x_n$ を添加した後の、$(i-1)$ 段の基本イデアルの、$i$ 段の基本イデアルの一成分を法とする線型独立な剰余類の数に等しいとされる。ここでは、$(i-1)$ \NFolio{24}{231}段の基本イデアルが、$(n-i)$ 番目より大きい次元のすべての素イデアルによって一意に定まる分解の孤立成分と同一であることを示す。また $i$ 段の基本イデアルの一成分は、ノルム因子に対応する素イデアルと、より高次元のすべての素イデアルによって定まる分解の孤立成分と同一であることを示す。そして対応するノルム因子の次数は、$x_{i+1},\ldots,x_n$ を添加した後、この成分の剰余類のうち $(i-1)$ 段の基本イデアルの類だけからなる部分環の次数に等しくなる。

\emph{素イデアルおよび真の準素イデアルの特徴づけ}（§\,6）は、剰余類体の考察から直接の帰結として得られる。もとの係数領域が完全体ならば、素関数はノルムおよび単因子形式として素イデアルに対応し、真の準素関数は真の準素イデアルに対応し、逆も成り立つ。係数領域が不完全体である場合には、必要条件または十分条件しか与えられない。例が示すように、素イデアルのノルムが真に準素となることがあり、真の準素イデアルの単因子形式が素関数となることもある。より詳しく言えば、標数 $p$ では、素イデアルのノルムはその単因子形式の $p^g$ 乗（$g\geqq0$）となる。他方、単因子形式が素関数である真の準素イデアルでは、再び例が示すように、ノルムは任意の冪になりうる。最後に\emph{絶対素イデアル}（§\,7）、すなわち係数領域を代数閉体へ拡張しても素イデアルであり続けるものを考察する。（有限）代数的数体の係数をもつ絶対素イデアルについて、この特徴づけは、A. Ostrowski が絶対素関数について最初に述べた定理の移行を導く。すなわち、素イデアルである性質は、高々有限個の例外を除き、数体の任意の素イデアルを法として保たれる。

最後の問題と代数的数体におけるイデアル論との類似も指摘しておこう。そのようなイデアルの単因子形式としては、そのイデアルで割り切れる最小の有理整数を考えるべきである（注 $^{10)}$）。したがって素イデアルの場合、それは常に素数となる。逆に、ノルムが素数になれば直ちにイデアルは素イデアルとなる。証明もまったく並行して進む。したがって上に挙げた例は、不完全体では高次の素イデアルおよび分岐イデアルの類似物が現れるが、完全体では一次の素イデアルだけが存在し、分岐イデアルは存在しないことを示している。

\subsection*{§\,1. 消去理論、一般イデアル論、および体論の基本概念}

1. \emph{領域。} $\bar{\mathfrak{J}}$ \NFolio{24}{232}を、抽象的に定義された体 $\mathsf{P}$ を係数とする $y_1,\ldots,y_n$ のすべての多項式からなる整域とする。$y$ を、不定元 $u_{\mu\nu}$ を係数とする次の変換に従わせる。\footnote{この変換は §\,3 以降を見越して H.-N. よりやや一般的である。そこにあるすべての結果は、このためなおさら保たれる。} \srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n} 逆変換は \srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,} $u_{\mu\nu}$、また相互に有理的に表せるので同じことである $t_{\mu\nu}$ を $\mathsf{P}$ に添加し、係数領域 $\mathsf{P}(u)=\mathsf{P}(t)$ を得る。$\mathfrak{J}$ を、$\mathsf{P}(u)$ を係数とする $x_1,\ldots,x_n$ のすべての多項式からなる整域とする。領域 $\mathfrak{J}$ と $\bar{\mathfrak{J}}$ が消去理論の基礎であり、$\mathfrak{J}$ のイデアル $\fraka,\frakb,\ldots$ および $\bar{\mathfrak{J}}$ のイデアル $\bar{\fraka},\bar{\frakb},\ldots$ を考える。任意の環におけるイデアルはここでは通常どおり、$\alpha$ と $\beta$ とともに $\alpha-\beta$ も含み、$\alpha$ とともに任意の環元 $\lambda$ に対する $\lambda\alpha$ も含むものとして定義する。$\frako$ は常に、すべての元からなる単位イデアルを表す。

2. \emph{変換されたイデアル。} $\mathfrak{J}$ のイデアル $\frakm$ は、$\bar{\mathfrak{J}}$ のイデアル $\barfrakm$ から、$u_{\mu\nu}$ または $t_{\mu\nu}$ を添加した後に (1) によって生じるとき、変換されたものと呼ばれる。したがって、$\bar f(y)$ または $\bar g(y)$ が $\barfrakm$ のすべての多項式を遍歴するとき、$\frakm$ は次のすべての線型結合からなる。\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\] または \[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\] 特に、すべての $f_\lambda(x)=\bar f_\lambda(y)$ が含まれ、同じことであるが、すべての $g_\lambda(x)=\bar g_\lambda(y)$ が含まれる。$f(x)$ および $g(x)$ は $\mathsf{P}(u)=\mathsf{P}(t)$ の量を除いてしか定まらないので、$U_\lambda,T_\lambda$ は一般性を失わず $u$、それぞれ $t$ の冪積であると仮定できる。$U,T$ を任意の他の冪積に置き換えても、特に (1) の列または (1') の行を入れ換えても、対応して $u$ または $t$ \NFolio{24}{233}に依存する係数の入れ換えを行う限り、$f(x),g(x)$ は再び $\frakm$ の多項式へ移る。したがって $\frakm$ は任意の多項式とともに、$x$ を入れ換えて得られるすべての多項式を含む。以下に現れるすべてのイデアルは、明示的に反対を述べない限り、変換されたものと仮定する。変換されていないイデアルは、(1) を $x_i=v_{i1}z_1+\cdots+v_{in}z_n$ と合成することにより、$\mathsf{P}(u,v)$ を係数とする $z$ の多項式領域における変換されたイデアルへ移る。一方、すでに変換されたイデアルに対しては、この合成は $u_{\mu\nu}$ を $u,v$ の双線型結合で置き換えることにすぎない。

3. \emph{記法。} $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ は、以下つねに $x_1,\ldots,x_{i-1}$ を含まない $\mathfrak{J}$ の多項式を意味する。

4. \emph{基本イデアル。} 各イデアル $\frakm$ には、次の取り決めにより $n$ 個の基本イデアル $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$ が対応する。$(i-1)$ 段の基本イデアル $\frakg_{i-1}$ は、ある多項式 $b^{(i)}\ne 0$（一般には $G(x)$ とともに変わる）が存在して $b^{(i)}G(x)\equiv0(\frakm)$ となるような多項式 $G(x)$ をすべて、かつそれだけを含む。イデアル基底の存在から、すべての $G(x)$ に対して固定された少なくとも一つの $B^{(i)}$ が存在して、次が成り立つことも従う。{\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 \tag{2}
\end{equation}} 変換されたイデアルの基本イデアル自身も変換されたイデアルである（H.-N., 定理 VI）。$i$ 段の基本イデアル $\frakg_i$ は、$x_{i+1},\ldots,x_n$ を $\mathsf{P}(u)$ に添加したときに $\frakm$ が移る先のイデアルとしても定義される。ただし、そのときは $x_{i+1},\ldots,x_n$ に関して整な多項式に制限し、これは一般性を失わない。$\frakg_0$ は常に単位イデアル $\frako$ に等しい。

5. \emph{イデアルの加群表示、単因子および個別ノルム。} 各多項式 $f(x)$ を、$x_1,\ldots,x_{i-1}$ の冪積 $\xi$ に関する線型形式とみなし、その係数を多項式 $a^{(i)}$ とみなすと、イデアル $\frakm$ は $a^{(i)}$ の領域に関する線型形式の加群 $\frakM_{i-1}$ へ移る。すなわち $\frakM_{i-1}$ は任意の二つの線型形式とともにその差を含み、線型形式 $l(\xi)$ とともに任意の $a^{(i)}$ に対する $a^{(i)}l(\xi)$ も含む。そのような加群 $\frakM$ の基本加群とは、$b^{(i)}g(\xi)\equiv0(\frakM)$, $b^{(i)}\ne0$ となる線型形式 $g(\xi)$ 全体をいう。したがって基本イデアル $\frakg_{i-1}$ は、加群表示のもとで $\frakM_{i-1}$ の基本加群 $\frakG_{i-1}$ へ移る。$\frakM_{i-1}$ と $\frakG_{i-1}$ は無限個の不定元 $\xi$ に依存するが、各個の線型形式にはそのうち有限個しか現れない。$\frakM_{i-1}$ は、$x_{i+1},\ldots,x_n$ を $\mathsf{P}(u)$ に添加した後、\emph{単位と異なる単因子を有限個しかもたない}という特徴的性質をもつ。すなわち、この添加の後、$\frakG_{i-1}$ と $\frakM_{i-1}$ は基底表示を許す。ただし $\zeta$ は新しい不定元であり、$\xi$ と可逆な線型変換で結ばれ、その変換は $x_i$ に関して整であり、各 $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}にはそのつど有限個の不定元しか現れない。{\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}} ここで各 $E_\mu^{(i)}$ はその前のものを割る（H.-N. (24) および (28)）。

\emph{最高単因子} $E^{(i)}$ は、(2) に現れるすべての $B^{(i)}$ の最大公約数（多項式の意味で）としても定義される。これは $x_{i+1},\ldots,x_n$ に関して整かつ原始的であると仮定でき、そのとき $x_i$ に関して正則である。すなわち、$x$ に関して次数 $\lambda$ ならば、$E^{(i)}$ は零でない係数をもつ項 $x_i^\lambda$ を含む。

(3) に現れるすべての単因子の積 $R^{(i)}$ を、$\frakM_{i-1}$ に関する $\frakG_{i-1}$ のノルム、またはイデアル $\frakm$ の\emph{個別ノルム}と呼ぶ。$x_{i+1},\ldots,x_n$ を添加すると $\frakm$ が $\frakg_i$ へ移ることを考慮すれば、記号で \begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*} (3) が示すように、$x_{i+1},\ldots,x_n$ を添加した後、$R^{(i)}$ は $\frakG_{i-1}$ から $\frakM_{i-1}$ への移行置換の行列式に等しくなる。また $R^{(i)}$ の次数は、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 上線型独立な $\frakG_{i-1}$ の $\frakM_{i-1}$ を法とする剰余類の数、したがって $\frakg_{i-1}$ の $\frakg_i$ を法とする剰余類の数を与える。$R^{(i)}$ は $x_{i+1},\ldots,x_n$ に関して整かつ原始的であると仮定でき、そのとき $x_i$ に関して正則である。$R^{(i)}$ は、常に存在する階数 $\varrho$ の加群 $\frakM^*_{i-1}$ のすべての $\varrho$ 次行列式の最大公約数（多項式の意味で）として計算できる。ただしこの加群は、$\frakG^*_{i-1}$ を $\frakM^*_{i-1}$ の基本加群とするとき、剰余類系 $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ が $\frakG_{i-1}\mid\frakM_{i-1}$ と同型となる性質をもつ（H.-N., 定理 VII および §\,5）。

6. \emph{イデアルの単因子形式とノルム（終結式形式）。} すべての最高単因子の積 $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ を\emph{単因子形式}と呼び、すべての個別ノルムの積 $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ を $\frakm$ の\emph{ノルム（終結式形式）}\footnote{H.-N. では終結式形式という名称だけを用いる。ノルムという名称は算術的性質に対応する。} と呼ぶ。単因子形式とノルムはイデアルで割り切れ、ノルムは単因子形式で割り切れ、後者のある冪はノルムで割り切れる。より一般には次も成り立つ。{\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm)\quad\text{したがって}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{（H.-N. 定理 VIII），} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}} さらに次が成り立つ。$\frakm$ が $\frakn$ で割り切れ、ノルム $R_\frakm$ と $R_\frakn$ が一致するならば、\emph{イデアル $\frakm$ と $\frakn$ も一致する}（H.-N., 定理 IX）。$\frakm$ の約数について、$R^{(1)},R^{(2)},\ldots$ の一致から基本イデアル $\frakg_1,\frakg_2,\ldots$ の一致が従い、また常に \NFolio{24}{235}$\frakg_0=\frako$ であることを考慮すると、同様に次を得る。$\frakn$ が $\frakm$ の\emph{真の約数}なら、$\frakm$ の対応するものと異なる $\frakn$ の最初の個別ノルムは\emph{真の約数}となる。\footnote{これに対して $R_\frakn$ の後の因子は $R_\frakm$ の対応する因子の倍数となることがある。たとえば $\frakm$ が素イデアルで $\frakn$ が単位イデアルでない場合には常にそうである。} \emph{$\frakm$ が多項式 $G^{(i)}\ne0$ を含むなら}、定義により $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ は\emph{単位イデアル}に等しい。したがって 5 で述べた個別ノルムの性質、すなわち線型独立な剰余類の数を決定する性質により、$R^{(1)},\ldots,R^{(i-1)}$ は\emph{単位}に等しくなり、したがって $E^{(1)},\ldots,E^{(i-1)}$ も\emph{単位}に等しくなる。

7. \emph{個別ノルムと単因子の分解；基本イデアルの成分。} 素関数とは $\mathsf{P}(u)$ に関して既約な多項式をいう。準素関数とは、ここでは素関数の冪をいう。真の準素関数とは同時に素関数ではないもの、すなわち一次より高い冪が関わるものをいう。多項式の最大準素因子への分解とは、各因子が準素関数であるが任意の二因子の積はもはや準素でないような分解である。\footnote{素関数と準素関数の定義は、語「イデアル」を「多項式」に置き換えるだけで 11 と正確に類似して定式化することもできる。最大準素因子は 12 の分解における最大準素成分の類似物である。} 個別ノルム $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ の最大準素因子 $Q_\lambda^{(i)}$ への分解に対して、$\frakg_i$ の最小公倍数としての表示 $
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha]
$ が対応し、$Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$ となる。ここで $\frakr_\lambda$ は $(i-1)$ 段の基本イデアルとして $\frakg_{i-1}$ をもち、$i$ 段の基本イデアルと一致する。この $\frakr_\lambda$ を\emph{基本イデアルの成分}と呼ぶ。$\frakr_\lambda$ の最高単因子は、$Q_\lambda^{(i)}$ と $E^{(i)}$ の最大公約数（多項式の意味で）に等しくなり、したがって $E^{(i)}$ の最大準素因子に等しくなる。$\frakr_\lambda$ は、上に述べた基本イデアルに関する挙動と、個別ノルムまたは最高単因子がそれぞれ $R^{(i)}$ または $E^{(i)}$ の最大準素因子となるという要求によって一意に定まる（H.-N., 定理 X）。

8. \emph{次元概念。} イデアル $\frakm$ に対し、$R^{(i)}$ が単位と異なる最初の個別ノルムであるとき、また同値に 6 により $\frakg_i$ が単位イデアルと異なる最初の基本イデアルであるとき、最高次元 $n-i$ を割り当てる。単位イデアル $\frako$ には次元 $-1$ を割り当てる。単位と異なる個別ノルム $R^{(i)}$ \NFolio{24}{236}が\emph{一つ}だけ存在し、したがって $\frakg_i=\frakg_{i+1}=\cdots=\frakm$ であるとき、最高次元を単に $\frakm$ の次元とも呼ぶ。$\frakm$ が多項式 $G^{(i)}\ne0$ を含むなら、6 の終わりの注意が示すように、その最高次元は高々 $n-i$ である。$\frakm$ の最高次元が $n-i$ であり、$\frakn$ が $\frakm$ の約数なら、$\frakn$ の最高次元も高々 $n-i$ である。

9. \emph{ノルム（終結式形式）と零点。} イデアル $\frakm$ の零点とは、$\mathsf{P}(u;x_{i+1},\ldots,x_n)$ の適当な代数拡大体に属する $x_1,\ldots,x_i$ の値の系（$i=1,2,\ldots,n$）であって、$x_{i+1},\ldots,x_n$ を係数領域に添加した後、$\frakm$ のすべての多項式を零にするものをいう。この添加のもとで、ノルム（終結式形式）の各因子 $R^{(i)}$ には、$R^{(i)}$ の次数が示すだけの $\frakm$ の零点が対応する。また $R^{(i)}$ は、$u_{\mu\nu}$ とさらに別の不定元 $v$ の双線型結合 $w_{\mu\nu}$ で書くと、明示的な分解を許す。\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\}^{\lambda_\nu}, \notag
\end{equation} ここで $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ は互いに対応する一組の零点系を表す（H.-N., 定理 XIII。§\,3 で新たな基礎づけを与える）。したがって最高次元 $n-i$ のイデアルの零点の中には $(n-i)$ 個のパラメータに依存する零点が存在するが、それより多くのパラメータに依存するものはない。これにより 8 で与えた次元概念が通常の定式化と一致することが示される。

10. \emph{一般イデアル論の環領域。} 基礎となる領域は、\emph{有限鎖定理}が成り立つ可換環とする。すなわち、各 $\fraka_\lambda$ が直前のものの真の約数（イデアルの意味での約数）であるようなイデアルの鎖 $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$ は有限段で止まる。この要求は、すべてのイデアルがイデアル基底をもつという要求と同値である（Idealtheorie, 定理 I）。したがって特に多項式領域では満たされる。以下の 11, 12, 13 ではこの一般環領域を仮定する。

11. \emph{素イデアルと準素イデアル。} 積が $\frakp$ で割り切れることから少なくとも一つの因子が割り切れることが従うとき、イデアル $\frakp$ を素イデアルと呼ぶ。積が $\frakq$ で割り切れることから、一つの因子が割り切れるか、または各因子のある冪が割り切れることが従うとき、$\frakq$ を準素イデアル、または準素と呼ぶ。記号で書けば、\[
 \fraka\not\equiv0(\frakp),\quad \frakb\not\equiv0(\frakp)\quad\hbox{ならば}\quad \fraka\frakb\not\equiv0(\frakp);
\] \[
 \fraka\not\equiv0(\frakq),\quad \frakb^\varkappa\not\equiv0(\frakq)\ \hbox{（すべての冪 }\varkappa\hbox{ について）}\quad\hbox{ならば}\quad \fraka\frakb\not\equiv0(\frakq).
\] 各準素イデアル $\frakq$ には、ただ一つの随伴素イデアル $\frakp$ が存在する。これは $\frakq$ の約数であり、そのある冪が $\frakq$ で割り切れる。すなわち $\frakq\equiv0(\frakp)$; $\frakp^\rho\equiv0(\frakq)$ である。ここで $\frakp$ は、そのある冪が $\frakq$ で割り切れるすべての環元からなる。定義が示すように、すべての素イデアルは同時に準素イデアルである。真の準素イデアルとは同時に素イデアルではないもの、したがって $\rho>1$ であるものをいう。

12. \emph{分解定理。} \NFolio{24}{237}イデアルを最小公倍数として $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$ と表す表示は、どの $\frakq$ も他のものの最小公倍数、すなわちその補元を割り切らないとき、最短であるという。また各 $\frakq$ が準素であるが任意の二つの $\frakq$ の最小公倍数は準素でないとき、最大準素成分による表示という。すべてのイデアルは\emph{有限個の最大準素成分}による最短表示をもつ。二つの異なるそのような表示では、\emph{成分の個数}と、互いにすべて\emph{異なる}\emph{随伴素イデアル}とが\emph{一致する}。このように一意に定まる素イデアルを、そのイデアルの素イデアル、または随伴素イデアルと呼ぶ（Idealtheorie, 定理 IX）。

13. \emph{分解の孤立成分。} イデアル $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ は、$\frakq_{i_\lambda}$ が $\fraka$ の最大準素成分による少なくとも一つの最短表示に現れ、かつそれらの随伴素イデアルのどれも $\fraka$ の他の素イデアルを割り切らないという条件を満たすとき、$\fraka$ の分解の孤立成分と呼ばれる。分解の\emph{孤立成分}は\emph{その素イデアルによって一意に定まる}。特に孤立した最大準素成分は一意に定まる（Idealtheorie, 定理 XIII）。

14. \emph{標数、完全体と不完全体、第一種拡大。} 体 $\Omega$ は、単位から導かれ $\Omega$ に含まれる素体が有理数体型であるとき標数零であるといい、この素体が素数 $p$ を法とする剰余類系型であるとき標数 $p$ であるという。体 $\Omega$ は、$\Omega$ の係数をもつすべての素関数が適当な拡大体で互いに異なる線型因子に分解されるとき完全体と呼ばれ、そうでないとき不完全体と呼ばれる。標数零の体はすべて完全である。標数 $p$ の体が完全であるための必要十分条件は、各元とともにその $p$ 乗根も含むことである。不完全体における素関数は $x^{p^f}$ に関する次数 $r$ の整関数であり、適当な拡大体では $r$ 個の互いに異なる線型因子の $p^f$ 乗に分解される。$f$ を指数という。適当な拡大体で互いに異なる線型因子に分解され、したがって指数 \NFolio{24}{238}$f$ が零であるような素関数を第一種という。すべての元が第一種、すなわち第一種の素関数の零点であるような拡大を第一種拡大という。第一種の元を添加して得られるすべての拡大は第一種であり、完全体上では第一種拡大しか存在しない（Steinitz, §\,11 および §\,13）。

15. \emph{有限拡大の縮約次数と指数。} $\mathfrak{L}$ が不完全体 $\Omega$ の有限拡大であるとき、$\mathfrak{L}$ は、$\Omega$ に関して第一種であり、$\mathfrak{L}$ における第一種の元すべてかつそれだけからなる次数 $r$ の部分体 $\mathfrak{L}_0$ を含む。$\mathfrak{L}$ の各元の $p^f$ 乗は $\mathfrak{L}_0$ に属し、$\mathfrak{L}$ にはちょうど次数 $rp^f$ の元が存在する。$r$ を縮約次数、$f$ を有限拡大の指数という（Steinitz, §\,14, 1 および §\,14, 5）。

\subsection*{§\,2. 素イデアルおよび準素イデアルの単因子形式とノルム。素イデアルの約数}

以後は §\,1, 1 で定義した多項式領域を一貫して扱う。まず、素イデアルおよび準素イデアルについても変換されたイデアルに制限してよいことを示す。

\emph{補題 I.} \emph{$\bar{\mathfrak{J}}$ の素イデアル $\bar{\frakp}$ の変換されたイデアル $\frakp$ は素イデアルとなる。$\bar{\mathfrak{J}}$ の準素イデアル $\bar{\frakq}$ の変換された $\frakq$ は準素イデアルとなる。言い換えれば、素イデアルまたは準素イデアルであるという性質は、$u_{\mu\nu}$ を $\mathsf{P}$ に添加しても保たれる。}

実際、$\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$ と仮定する。ここで $\fraka$ と $\frakb$ は変換されたイデアルである必要はない。$\fraka$ と $\frakb$ の多項式 $a(x)$, $b(x)$ について $a(x)\not\equiv0(\frakp)$, $b(x)\not\equiv0(\frakp)$ とする。(1) を (1') に従って反転すると、$T$ を一般性を失わず $t_{\mu\nu}$ の冪積と理解して、\[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\] を得る。そして少なくとも一つの $\bar a_j(y)$ と一つの $\bar b_j(y)$ は $\bar{\frakp}$ で割り切れない。たとえば、$T$ に関するある辞書式順序のもとでそれぞれの最高項を $\bar a_r(y)\not\equiv0(\bar{\frakp})$ および $\bar b_s(y)\not\equiv0(\bar{\frakp})$ とすれば、$\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$ でもある。したがって $a(x)b(x)\not\equiv0(\frakp)$、よって $\fraka\frakb\not\equiv0(\frakp)$ であり、$\frakp$ が素イデアルであることが示される。この証明は、素イデアルを法とする剰余類系が零因子をもたない環をなすという事実に依拠しており、この性質は不定元の添加で保たれる。

同様に、$\fraka\not\equiv0(\frakq)$ かつすべての冪 $\varkappa$ について $\frakb^\varkappa\not\equiv0(\frakq)$ \NFolio{24}{239}と仮定する。するとイデアル基底の存在から、$\fraka$ の元 $a(x)$ と $\frakb$ の元 $b(x)$ が存在して、$a(x)\not\equiv0(\frakq)$ かつすべての冪 $\varkappa$ について $b(x)^\varkappa\not\equiv0(\frakq)$ となることが従う。反対の仮定のもとでは、$\frakb$ のある冪が $\frakq$ で割り切れるからである。

$a(x)b(x)=c(x)$ とおき、$a(x),b(x),c(x)$ の係数 $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ からそれぞれ導かれるイデアルを $\fraka^*,\frakb^*,\frakc^*$ とする。するとすべての冪 $\varkappa$ について $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$ である。そうでなければ $b(x)^\varkappa$ が $\frakq$ で割り切れるからである。$\fraka^*\not\equiv0(\bar{\frakq})$ なので、すべての冪 $\lambda$ について $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$ でもなければならない。しかし Dedekind--Mertens の定理\footnote{H.-N., 63 頁および注 13) を参照。} により、$\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$ となる指数 $h$ が存在する。したがって $\frakc^*\not\equiv0(\bar{\frakq})$ である。これから $c(x)\not\equiv0(\frakq)$、従って $\fraka\frakb\not\equiv0(\frakq)$ が得られ、$\frakq$ が準素であることが示される。

イデアルを最小公倍数として表す場合にも、変換されたイデアルに制限してよい。

\emph{補題 II.} \emph{$\bar{\mathfrak{J}}$ における表示 $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ から、$\mathfrak{J}$ における表示 $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$ が従う。ここで $\frakc_\lambda$ は $\bar{\frakc}_\lambda$ の変換されたイデアルである。したがって特に、最大準素成分による任意の最短表示（§\,1, 12）では、それらを変換されたものと仮定してよい。}

実際、$\frakm$ は $[\frakc_1,\ldots,\frakc_\alpha]$ で割り切れる。なぜなら $\frakm$ の任意の多項式 $f(x)$ は、必要なら適当な $u_{\mu\nu}$ の冪を掛けた後、$\sum U_i\bar f_i(y)$ の形をもち、各 $\bar f_i(y)$ は $\barfrakm$ の多項式として仮定によりすべての $\bar{\frakc}_\lambda$ で割り切れるからである。逆に $f(x)$ がすべての $\frakc_\lambda$ で割り切れるなら、それは上の形をもち、したがって $\frakm$ で割り切れる。したがって $\bar{\mathfrak{J}}$ で最大準素成分への分解から出発すれば、$\mathfrak{J}$ で $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ という分解を得る。ここで $\frakq$ は準素イデアルの変換されたイデアルとして補題 I により準素であり、また最大準素成分である。なぜなら $\bar{\mathfrak{J}}$ の相異なる随伴素イデアル $\bar{\frakp}$ は $\mathfrak{J}$ の相異なる $\frakp$ に対応するからである。

いま、素と準素をまだ完全には分離しないまま、単因子形式とノルムによる素イデアルと準素イデアルの第一の特徴づけが必要となる。代数的数体におけるイデアル論との正確な類似で、\footnote{代数的数体のイデアルの最高単因子としては、そのイデアルで割り切れる最小の有理整数、したがって特に素イデアルで割り切れる素数、または準素イデアル（素イデアルの冪）で割り切れる素数冪を考えるべきである。実際、任意のイデアル $\fraka^*$ は、体基底の元 $\omega_1,\ldots,\omega_n$ に関する線型形式の加群 $\mathfrak{A}^*$ でもあり、$(\omega_1,\ldots,\omega_n)$ が $\mathfrak{A}^*$ の基本加群である。したがって $\fraka^*$ で割り切れる最小の有理整数はこの加群 $\mathfrak{A}^*$ の最高単因子となり、$\fraka^*$ のノルムは $\mathfrak{A}^*$ のすべての単因子の積となる。} 次が成り立つ。

\NFolio{24}{240}\emph{定理 I.} \emph{素イデアルの単因子形式は素関数に等しくなり、ノルムはこの素関数の冪となる。準素イデアルについては、単因子形式とノルムは準素関数、すなわち同じ素関数の冪となる。この素関数自体は随伴素イデアルの単因子形式である。素イデアルおよび準素イデアルについて、最高次元は単に次元と呼ぶものと一致する。この次元は準素イデアルとその随伴素イデアルで一致する。}

定理 I は、単因子形式とノルムが単位となる単位イデアルについて明らかに満たされる。いま素イデアル $\frakp$ の最高次元を $(n-i)$ とする。(4), §\,1, 6 により \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp);\quad\hbox{しかし}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\] である。そうでなければ、§\,1, 8 により $\frakp$ の最高次元は高々 $n-i-1$ になる。したがって $\frakg_i\equiv0(\frakp)$ であり、$\frakp$ はその $i$ 段の基本イデアルと同一で、従って $\frakg_{i+1},\frakg_{i+2},\ldots$ とも同一である。よって $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$, $R^{(i+2)},\ldots$ は単位に等しくなり、したがって $R^{(i+1)},R^{(i+2)},\ldots$ の約数である $E^{(i+1)},E^{(i+2)},\ldots$ も単位に等しくなる。ゆえに単因子形式は $E^{(i)}$ に等しくなり、これは素関数 $P^{(i)}$ に等しくなければならない。実際、§\,1, 5 と $\frakg_{i-1}$ が単位イデアルになることを考慮すれば、$E^{(i)}$ は $\frakp$ で割り切れるすべての $B^{(i)}$ の最大公約数（多項式の意味で）として定義される。$E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$ なら、$E^{(i)}$ はその因子 $C_1^{(i)}$ または $C_2^{(i)}$ のどちらかを割り切らなければならないからである。一方、$E^{(i)}$ のある冪は $R^{(i)}$ で割り切れるので、$R^{(i)}$ はこの素関数 $P^{(i)}$ の冪、場合によっては一次の冪となる。同時に $R^{(i)}$ は $\frakp$ のノルムとなる。単位と異なる個別ノルムは $R^{(i)}$ ただ一つしか現れないので、最後に $\frakp$ の最高次元はその単なる次元と一致する。

同様に、準素イデアル $\frakq$ の最高次元を $n-i$ とすれば、上と同様に \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq);\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\] がすべての冪 $\varkappa$ について成り立つ。従って上と同様に $\frakq=\frakg_i$ であり、その単因子形式は $E^{(i)}$、ノルムは $R^{(i)}$、最高次元は単なる次元である。この次元は随伴素イデアルの次元と一致する。実際、$\frakp^\rho\equiv0(\frakq)$, $\frakq\equiv0(\frakp)$ から、$\frakp$ \NFolio{24}{241}の次元 $(n-i)$ は $\frakq$ の次元以下であり、$\frakq$ の次元は $\frakp^\rho$ の次元以下であることが従う。$P^{(i)}$ を $\frakp$ の単因子形式とすると、$(P^{(i)})^\rho\equiv0(\frakp^\rho)$ から後者の最高次元は高々 $n-i$ と分かる。したがって $n-i$ が $\frakp$ と $\frakq$ の次元である。さらに $(P^{(i)})^\rho\equiv0(\frakq)$ から、$E^{(i)}$ は $\frakq$ のすべての $B^{(i)}$ の最大公約数として $P^{(i)}$ の冪となり、その冪は一次の場合もある。同じことが $R^{(i)}$ にも成り立つ。これで定理 I のすべての部分が証明された。

次元概念による素イデアルの特徴づけは次で与えられる。

\emph{定理 II.} \emph{素イデアルは同じ最高次元をもつ真の約数をもたない。逆に、この性質をもつ任意のイデアルは素である。}

証明は次に基づく。

\emph{補題 III.} \emph{体 $\Omega$ を係数とする多項式の素イデアル $\frakp$ について、$\Omega$ 上線型独立な剰余類が有限個しかないなら、$\frakp$ は単位イデアルと異なる真の約数をもたない。言い換えれば、$\frakp$ を法とする剰余類系は体をなす。}

仮定は、任意の $(k+1)$ 個の剰余類の間に $\Omega$ の係数、より正確には $\Omega$ のすべての元で表される剰余類体 $(\Omega)$ の係数による線型関係があるような有限数 $k$ が存在し、しかも $(\Omega)$ 上線型独立な $k$ 個の剰余類の系が少なくとも一つ存在する、ということである。そこから、すべての剰余類は選ばれた任意の $k$ 個の線型独立な系によって線型的に表されることが直ちに従う。いま $\fraka$ を $\frakp$ の真の約数とし、$a(z)\not\equiv0(\frakp)$ を $\fraka$ の多項式とする。$c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ から $
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp)
$ これは、$f_1,\ldots,f_k$ の剰余類とともに $af_1,\ldots,af_k$ の剰余類も $k$ 個の線型独立な系をなし、それを通じて特に単位類が線型的に表されることを意味する。したがって $\fraka$ は単位イデアルである。別の言い方をすれば、剰余類系は体をなす。なぜなら $a(z)\not\equiv0(\frakp)$ なら常に $1\equiv a(z)f(z)(\frakp)$ となる $f(z)$ が存在するからである。

定理 II の前半を証明するには、次を観察すればよい。次元 $(n-i)$ の任意の素イデアル、より一般に最高次元 $(n-i)$ の任意のイデアルは、$\mathsf{P}(u;x_{i+1},\ldots,x_n)$ 上線型独立な剰余類を有限個しかもたない。§\,1, 5 によりその数は $R^{(i)}$ の次数が示す数であり、ここでは $\frakg_{i-1}$ が単位イデアルになるからである。したがって $\frakp$ の任意の真の約数 $\fraka$ は、$x_{i+1},\ldots,x_n$ を $\mathsf{P}(u)$ に添加すると単位イデアルとなる。別の言い方をすれば、$\fraka$ の $i$ 段の基本イデアルは単位イデアルとなり、これは $\fraka$ の最高次元が高々 $n-i-1$ であることを意味する。約数としての非変換されたイデアル \NFolio{24}{242}$\fraka$ についても主張が成り立つようにするには、§\,1, 2 に従って新しい変換領域へ移ればよい。

逆に、$\frakp$ が同じ最高次元 $n-i$ の真の約数をもたないと仮定し、$\fraka\not\equiv0(\frakp)$ および $\frakb\not\equiv0(\frakp)$ とする。$\fraka$ と $\frakb$ は再び変換されたイデアルと仮定する。このとき仮定により、$(\fraka,\frakp)$ と $(\frakb,\frakp)$ はイデアルの意味での最大公約数として $\frakp$ の真の約数となるので、\[
 G^{(i+1)}\equiv0(\fraka,\frakp);\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp);\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\] これから \[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp);\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\] を得る。したがって必ず $\fraka\frakb\not\equiv0(\frakp)$ である。そうでなければ $\frakp$ の最高次元は $n-i$ より小さくなるからである。$\fraka,\frakb$ は変換されたイデアルであるから、$\bar{\frakp}$ は素イデアルであり、補題 I により $\frakp$ も素イデアルである。これで定理 II が証明された。

\subsection*{§\,3. 素イデアルおよび準素イデアルの零点}

零点の理論（§\,1, 9）の直接的な基礎づけへ進む最初の段階、まず素イデアルについての段階は、補題 III を拡張し任意の環の素イデアルに有効な次の補題である。

\emph{補題 IV.} \emph{単位イデアルと異なる任意の素イデアルを法とする剰余類系は、商の形成によって体へ、すなわちその素イデアルの剰余類体へ拡張できる。}

任意のイデアルを法とする剰余類系は環をなす。和、差、積が再び系に属し、剰余類へ移っても結合法則、交換法則、分配法則が保たれるからである。イデアルが特に素であれば、この環は零因子をもたない。素イデアルの定義（§\,1, 11）は、消えない剰余類の積も消えないことを述べているからである。素イデアルが単位イデアルと異なれば、この環は少なくとも零元と異なる元を含む。したがって商の形成、すなわち元の対の添加によって体へ拡張できる。\footnote{Steinitz, §\,3。もとの整域に\emph{一つの}非零元が存在するという仮定で十分である。なぜなら、そのとき商の形成により単位の存在が保証され、もとの領域は体の部分領域となるからである。Steinitz は整域に単位が存在することを仮定している。} こうして剰余類体が定義される。

まず、以下で一貫して用いる記法を定める。

\emph{記法：} 剰余類は一般に、その任意の元を括弧に入れて $(x)\ldots$, $(a(x))\ldots$ と表す。同様に、剰余類からなる体も括弧で表す。特に $(\mathsf{P})$, $(\mathsf{P}(u))$, $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ \NFolio{24}{243}は、それぞれ $\mathsf{P}$, $\mathsf{P}(u)$, $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の元によって代表されうる剰余類すべて、かつそれだけからなる剰余類体を表す。

さらに次のことを前もって述べておく。体 $\mathfrak{K}$ が基礎体 $\Omega$ に関して\emph{代数階数（超越次数）}$k$ をもつとは、$\mathfrak{K}$ が $\Omega$ 上代数的に独立な $k$ 個の量、すなわち超越量の系を少なくとも一つ含み、しかし $\mathfrak{K}$ の任意の $k+1$ 個の量は $\Omega$ 上代数的に従属であることをいう。$\mathfrak{K}$ が部分体 $\Omega(z_1,\ldots,z_s)$ の代数拡大体として表され、ここで $z$ が $\Omega$ 上代数的に独立、すなわち超越的であるなら、必ず $s$ は $k$ に等しい。\footnote{任意標数で有効なこのよく知られた事実の証明については Steinitz, §\,22, 9 を参照。--- $u$ を添加しても代数階数は増えない。なぜなら、関与するのは $\Omega(u)$ の係数をもつもとの元の有理結合だけだからである。また減ることもない。なぜなら、$\Omega(u)$ の係数をもつ $\mathfrak{K}$ の元の間の関係は、$\Omega$ の係数をもつ有限個の関係へ分解されるからである。} 同様に、$u$ が $\mathfrak{K}$ に含まれない不定元を表すとき、$\Omega(u)$ 上の $\mathfrak{K}(u)$ の代数階数は $k$ に等しい。

零点体の構成は、一不定元の素関数に対する通常の道筋\footnote{Steinitz, §\,6。} と完全に類似して進む。

\emph{定理 III.} \emph{次元 $n-i$ の素イデアル $\frakp$ の剰余類体 $(\mathfrak{K})$ には、同型的に $\frakp$ の零点体 $\mathfrak{K}$ を対応させることができる。これは代数階数 $n-i$ をもち、すなわち $n-i$ 個のパラメータに依存し、特に $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の有限拡大体とみなせる。$(\mathfrak{K})$ と $\mathfrak{K}$ の同型は、$(\mathsf{P})$ と $\mathsf{P}$、$(\mathsf{P}(u))$ と $\mathsf{P}(u)$ の同型を含み、$x_{i+1},\ldots,x_n$ をパラメータとして取るときには $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ と $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の同型も含む。逆に、代数階数 $n-i$ の、すなわち $n-i$ 個のパラメータに依存する任意の零点体は、剰余類体 $(\mathfrak{K})$ と同型である。}

定理 III から、よく知られた定理が\emph{系}として従う。すなわち、\emph{イデアル $\fraka$ が素イデアル $\frakp$ のすべての零点で消えるなら、$\fraka$ は $\frakp$ で割り切れる。}

証明のため、まず剰余類体 $(\mathfrak{K})$ が $(\mathsf{P}(u))$ に関して代数階数 $n-i$ をもつことに注意する。実際、$\frakp$ は次元 $n-i$ であるから \NFolio{24}{244}$x_1,\ldots,x_i$ を含まない多項式を含まず、したがって類 $(x_{i+1}),\ldots,(x_n)$ は $(\mathsf{P}(u))$ に関して代数的に独立である。一方、さらに任意の類はこれらに従属である。単因子形式 $P^{(i)}$ が $\frakp$ に属することから、§\,1, 2 により、$\lambda=1,2,\ldots,i$ についてそれぞれ $x_\lambda,x_{i+1},\ldots,x_n$ に依存する多項式がそれに属することも従うからである。したがって $(\mathfrak{K})$ は $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ の有限拡大体となる。§\,1, 5 により、$\frakg_{i-1}$ が単位イデアルであり $\frakg_i$ が定理 I により $\frakp$ に等しいことを考慮すれば、この部分体上の次数はノルムの次数に等しい。

同型な零点体へ移るために、さらに $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ と $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ が、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の各元にその元で代表される剰余類を対応させることにより同型に関係していることを観察する。この対応のもとで、まず $x_{i+1},\ldots,x_n$ の多項式からなる整域と、$(x_{i+1}),\ldots,(x_n)$ の多項式からなる整域は同型に対応する。なぜなら $\frakp$ は $x_1,\ldots,x_i$ を含まない多項式を含まないので、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の異なる多項式は異なる類に対応するからである。同型な整域からは商の形成により同型な体が生じる。$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ と $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ の同型関係は、$\mathsf{P}$ と $(\mathsf{P})$、$\mathsf{P}(u)$ と $(\mathsf{P}(u))$ の関係を含む。この同型を $(\mathfrak{K})$ と零点体 $\mathfrak{K}$ の間のものへ拡張するため、類 $(x_1),\ldots,(x_i)$ に新しい元 $\bar{x}_1,\ldots,\bar{x}_i$ を同型的に対応させる。すなわち、各多項式 $(a(x))$ には多項式 $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ が対応し、和と積は和と積に対応する。商の形成、ただし分母は $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ および $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ から取るものに制限してよい、によって、剰余類体 $(\mathfrak{K})$ には体 $\mathfrak{K}$ が対応する。これは $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ の有限拡大で、その次数はノルムの次数であり、零点体と呼ぶことができる。この対応は、$f(x)\equiv0(\frakp)$ ならば $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ が零になることを意味する。$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ の代わりに、$n-i$ 個の代数的に独立な量を添加して得られる $(\mathfrak{K})$ の任意の他の部分体を、議論全体に用いることもできる。

逆に、代数階数 $n-i$ の任意の零点体 $\mathfrak{K}$ が剰余類体と同型であることは容易に示される。$\mathfrak{K}$ は $\mathsf{P}(u)$ の係数を用いて量 $\bar{x}_1,\ldots,\bar{x}_n$ から有理的に導かれるので、これらの量の中には $\mathsf{P}(u)$ に関して代数的に独立、したがって超越的な元が $n-i$ 個なければならない。特にこれは $\bar{x}_{i+1},\ldots,\bar{x}_n$ について成り立つ。なぜなら $P^{(i)}\equiv0(\frakp)$ なので、上と同様に $\mathfrak{K}$ は $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ の代数拡大体であるからである。仮定により $\frakp$ の任意の多項式 $f(x)$ について $f(\bar{x})$ が零になるので、$(\mathfrak{K})$ に含まれる $(x)$ の多項式領域の各類には、$\bar{x}$ の多項式である $\mathfrak{K}$ \NFolio{24}{245}のただ一つの元が対応し、和と積は和と積に対応する。しかし異なる類には $\mathfrak{K}$ の異なる元が対応する。そうでなければ非零類、したがって適当に掛ければ $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ の多項式で代表される類が $\mathfrak{K}$ の零元に対応し、仮定に反して $\bar{x}_{i+1},\ldots,\bar{x}_n$ は代数的従属関係を満たすことになる。この対応は $\mathfrak{K}$ に含まれる $\bar{x}$ のすべての多項式を尽くす。商の形成、ここでも分母は $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ および $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ から取るものに制限してよい、によって、これらの同型な整域から同型な体が生じる。

いまイデアル $\fraka$ が $\frakp$ のすべての零点、特に $n-i$ 個のパラメータに依存するすべての零点で消えるとする。$a(x)$ を $\fraka$ の任意の多項式とすれば、$a(\bar{x})$ は消える。$\mathfrak{K}$ と $(\mathfrak{K})$ の同型により、類 $(a(x))$ は零類であり、したがって $a(x)$、従って $\fraka$ は $\frakp$ で割り切れる。これで定理 III とその系が証明された。

定理 III から §\,1, 9 の分解へ、まず素イデアルについて移るため、また指数についてより精密な主張を行うためには、次の単因子形式に関する追加の検討が必要である。

\emph{補題 V.} \emph{標数 $p$ において、素イデアルまたは準素イデアルの単因子形式 $E^{(i)}$、より一般に最高次元と単なる次元が一致するイデアル $\fraka$ の単因子形式が、$x_i$ に関して指数 $f$ をもち、したがって $x_i^{p^f}$ の整関数であるなら、それは $x_{i+1},\ldots,x_n$ に関しても、また $E^{(i)}$ に現れる不定元 $u_{\mu\nu}$ および $t_{\mu\nu}$ に関しても指数 $f$ をもつ。特に係数領域が完全体なら、素イデアルの単因子形式 $P^{(i)}$ は $x_i$ に関して常に指数零であり、従って第一種の素関数である。}

このためには次を注意しておく。$\mathsf{P}$ が標数 $p$ の完全体であっても、$\mathsf{P}(u,x_{i+1},\ldots,x_n)$ は不完全となるので、§\,1, 14 から直接に $P^{(i)}$ が第一種となるとは従わない。$E^{(i)}$ が $x_i$ に関して指数 $f$ をもち、別の不定元 $x_{i+\lambda}$ に関して指数 $f'<f$ をもつとする。このとき $u_{\mu\nu}$ または $t_{\mu\nu}$ を入れ換えることにより、§\,1, 2 によって、イデアルで割り切れる零でない多項式 $G^{(i)}$ も存在し、これは $x_i^{p^{f'}}$ の整関数となり、単因子形式の定義により $E^{(i)}$ で割り切れる。しかし $G^{(i)}$ は $E^{(i)}$ と同じ次数をもつから、$\mathsf{P}(u)$ の量を因子とする違いを除いて $E^{(i)}$ と一致しなければならない。したがって必ず $f'$ は $f$ に等しい。ゆえに、$t_{\mu\nu}$ に関して整かつ原始的と仮定できる $E^{(i)}$ は次の形をもつ。\[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\] \NFolio{24}{246}ここで $T_\mu$ は $t$ の冪積を表し、$\bar h$ は $\bar{\fraka}$ で割り切れる。したがって、$T_\mu$ における各 $t$ の指数を、その中に含まれる $p^f$ の最大倍数で置き換えれば、やはり $\fraka$ に属する多項式を得る。上の表示が示すように、これは $c_\lambda(t)$ において各 $t$ の指数を、その中に含まれる $p^f$ の最大倍数で置き換えることに等しい。この代入によって $E^{(i)}$ は $t,x_i,\ldots,x_n$ の多項式に移り、これは定義により $E^{(i)}$ で割り切れ、仮定した原始性のため $t$ に関してもそうである。どの引数についても次数が増していないので、この多項式は $E^{(i)}$ と同一でなければならない。特に $\mathsf{P}$ が完全体なら、$E^{(i)}$ は $x^{p^f},t^{p^f}$ の整関数として $p^f$ 乗である。したがって素イデアルの場合には必ず $f$ は零に等しく、単因子形式 $P^{(i)}$ は第一種の素関数となる。

分解は次のように与えられる。

\emph{定理 IV.} \emph{素イデアルの単因子形式 $P^{(i)}$ は、零点体から導かれる Galois 拡大体において、次の明示的分解を許す。} \[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\] \emph{ここで $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ はそれぞれ、もとの不定元 $y$ における互いに対応する一組の零点系を表し、$t_{1i},\ldots,t_{ni}$ には依存しない。異なる $\nu$ には異なる線型因子が対応する。また指数 $\delta$ は、完全体 $\mathsf{P}$ では一、不完全体では $p^f$（$f\geqq0$）である。新しい不定元 $v$ を添加すると、さらに、$u_{\mu\nu}$ の代わりに $u$ と $v$ の双線型結合を書いて得られる単因子形式の分解} \[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\] \emph{が得られ、ここで $\delta$ は上と同じ意味をもつ。素イデアルのノルム、または $\frakp$ を随伴素イデアルとする準素イデアルのノルムの、$P^{(i)}$ の冪としての分解も同様に与えられる。}

定理 IV の\emph{系}として、\emph{二つの素イデアルが単因子形式 $P^{(i)}$ において一致するなら、それらは同一である。}

\NFolio{24}{247}定理 IV の証明は、単因子形式 $P^{(i)}$ が拡大体 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ の $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 上の基本方程式と同一であることを示すことに帰着する。まず不定元 $u_{\mu\nu}$ および $t_{\mu\nu}$ への依存を見通すために、$\bar{\frakp}$ の剰余類体 $(\bar{\mathfrak{K}})$ へ移る。これは代数階数の定義で述べたことにより、$(\bar{\mathsf{P}})$ に関して代数階数 $n-i$ をもつ。ここで $(\bar{\mathsf{P}})$ は $\mathsf{P}$ の元で表される部分体を表す。$(\mathfrak{K})$ は、$\bar{\mathfrak{J}}$ の多項式で代表されうる類すべてかつそれだけから商形成によって得られる $(\bar{\mathfrak{K}})$ と同型な部分体に、不定元 $u$ または $t$ を添加して生じ、$(\bar{\mathsf{P}})$ と $(\mathsf{P})$ は互いに対応する。したがって $(\mathsf{P}(u))$ に関する $(\mathfrak{K})$ の代数階数は、この部分体の $(\mathsf{P})$ に関する代数階数に等しく、同型により $(\bar{\mathfrak{K}})$ の $(\bar{\mathsf{P}})$ に関する代数階数に等しい。$(\bar{\mathfrak{K}})$ は、$(\bar{\mathsf{P}})$ の係数を用いて類 $(y_1),\ldots,(y_n)$ から有理的に導かれるので、これらの類の中に $(n-i)$ 個の代数的に独立なものが存在し、$(\bar{\mathfrak{K}})$ はそれら $(n-i)$ 個の類を $(\bar{\mathsf{P}})$ に添加して生成される部分体の有限代数拡大体として生じる。\footnote{この注意は、定理 III とその系を $\bar{\frakp}$ の零点体 $\bar{\mathfrak{K}}$ について直接に述べ証明できたことを示している。変換されたイデアルへ移ることによって初めて、任意のイデアルの同じ次元の最大準素成分において、零点の中に同じパラメータが現れることが保証される。そしてそのことによって初めて、任意のイデアルのノルムおよび単因子形式との関連が生じる。}

$x_{i+1},\ldots,x_n$ に現れる不定元 $t_{\sigma\tau}$ だけを添加すると、再び剰余類体が生じる。これは類 $(y_1),\ldots,(y_n)$ と $(x_{i+1}),\ldots,(x_n)$ を含み、$(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ の有限代数拡大体となる。これらは $(\mathfrak{K})$ の部分体と同型な体であるが、同一ではない。異なる不定元の場合、剰余類は同じ元で表されても同じ元を含むわけではないからである。したがって、$(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ に対する類 $(y)$ の依存には、不定元 $t_{\sigma\tau}$ だけが入る。いま $t_{1i},\ldots,t_{ni}$ を添加して類 $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$ を作り、$(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ を $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$ に関する Galois 拡大体内にある $r$ 個の相異なる共役値とする。このとき、第一種拡大であるか否かに応じて、因子 $t-(x_{i\nu})$ の積、またはそれらの $p^f$ 乗の積は、$(\mathsf{P}(t,x_{i+1},\ldots,x_n))$ に関する素関数 $(G)$ である。実際、次数 $r\cdot p^f$ の元が存在するので（§\,1, 15）、すべての元が $t_{1i},\ldots,t_{ni}$ の特殊化で生じる以上、$(x_i)$ \NFolio{24}{248}は必ずそのような元でなければならず、$(x_i)$ は $(G)$ の零点である。$\frakp$ の同型な零点体およびそこから導かれる Galois 拡大体へ移ると、$G$ は線型因子 $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$、またはその $p^f$ 乗への分解を許す。いま $(G)$ は $t=(x_i)$ で消えるので、$G(x_i)$ は $\frakp$ で、したがって $P^{(i)}$ で割り切れる。またそれは $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ に関する素関数であり、$x_{i+1},\ldots,x_n$ に関して原始的であるから、$P^{(i)}$ と同一にならなければならない。これで定理 IV の第一の分解が証明された。

第二の分解へ移るには、第一種拡大であるか否かという性質が不定元の添加で保たれることに注意する。したがって $v_1,\ldots,v_i$ とすべての $t_{\mu\nu}$ を添加した後、類 $(z)=(v_1x_1+\cdots+v_ix_i)$ と共役類 $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$ を作る。するとすべての $t-(z_\nu)$ の積、またはそれらの $p^f$ 乗の積は、再び $t=(z)$ で消える素関数 $(H)$ である。よって $H$ は上と同様に線型因子の積として表され、変換 (1) を $z=v_1x_1+\cdots+v_ix_i$ と合成して $\frakp$ から得られる素イデアルの単因子形式と同一である。ただしこの単因子形式は、相互の特殊化により、$P^{(i)}$ の $u_{\mu\nu}$ を $u$ と $v$ のある双線型結合で置き換えて得られる。\footnote{H.-N., §\,7 を参照。} これらの分解により、ノルムの $P^{(i)}$ の冪としての分解も与えられる。\footnote{第一種拡大、特に完全体上では一次の冪である。不完全体上では、§\,6 の定理 XIII, XIV で示すように $p^g$ 乗となる。} 同様に、$\frakp$ を随伴素イデアルとする準素イデアルのノルムおよび単因子形式の分解も与えられる。

最後に、二つの素イデアルが単因子形式 $P^{(i)}$ において一致するなら、上の分解の帰結として零点において一致する。したがって互いに割り切れ、ゆえに同一である。

\subsection*{§\,4. 次元概念の算術的定式化}

変換されたイデアルの導入に依存しない次元概念の第一の定式化は、次によって与えられる。

\textbf{定理 V.} \emph{素イデアルの次元は、その剰余類体の代数階数によって与えられる。イデアルの最高次元は、その随伴素イデアルの次元数の最大値に等しい。}

\NFolio{24}{249}定理 V の第一部は、定理 IV への第一の注記で証明された。そこでは、$\bar{\frakp}$ の剰余類体 $(\bar{\mathfrak{K}})$ の代数階数が $\frakp$ の剰余類体 $(\mathfrak{K})$ の代数階数に等しく、したがって §\,1, 8 と一致して $\frakp$ の次元に等しいことが示されている。第二部の証明のため、$\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ を最大準素成分による最短表示とする。まず、$\frakm$ の約数としてのどの $\frakq$ も、$\frakm$ より高い次元を持つことはできない。しかしすべての $\frakq$ の積は $\frakm$ で割り切れ、したがって個々の $\frakq$ のすべての単因子形式の積もまたそうである。そこで、$(n-i)$ が $\frakq$ たちの次元数の最大値であるならば、$\frakm$ は多項式 $G^{(i)}\ne0$ を含み、したがって $n-i$ より高い次元を持つことはできない。$\frakq$ の次元数は、定理 I により、それらの随伴素イデアルの次元数と一致する。従って、変換されたイデアルを導入せずに素イデアルの次元をその剰余類体の代数階数によって定義するならば、定理 V の第二部が任意のイデアルの最高次元の定義を与える。

他方、素イデアルの鎖によって次元概念を把握するためには、これも変換されたイデアルの導入には依存しないのであるが、定理 II を補って次を示さなければならない。

\textbf{定理 VI.} \emph{単位イデアルと異なる任意の素イデアルは、必要ならば不定元を添加した後で、次元がちょうど一単位だけ減少した素イデアルを少なくとも一つ約数として持つ。}

実際、$\frakp$ が次元 $(n-i)>0$ を持ち、$v$ が新しい不定元を表すならば、$
 \frakc=(\frakp,x_i-v)
$ は要求された性質を持つイデアルである。これは同型対応から従う。$\frakc=(\frakp^*,x_i-v)$ であり、ここで $\frakp^*$ は、$\frakp$ において $x_i$ を不定元 $v$ で置き換え、係数領域に $v$ を添加して得られる。剰余類も同様に、類 $(x_i)$ を $(v)$ で置き換えることによって得られる。しかし $x_i$ を $\mathsf{P}(u)$ に添加しても $\frakp$ は自分自身に移る。というのは、$
 h(x_i)f(x)\equiv0(\frakp)$, $h(x_i)\ne0
$ からは必ず $f(x)\equiv0(\frakp)$ が従うからである。そうでなければ $\frakp$ は $x_i$ だけに依存する多項式を含み、従って $x_n$ だけに依存する多項式も含むことになり、仮定に反して次元が高々零となる。従って割当て $v\sim x_i$ の下で、$\frakc$ を法とする零類は必ず $\frakp$ を法とする零類に対応し、もちろん逆も成り立つ。したがって $\frakp$ を法とする剰余類系と $\frakc$ を法とする剰余類系の間に同型がある。後者には零因子がないので、$\frakc$ は素イデアルである。この同型の下で、$(x_i)$ と $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ の間の代数従属性は、$(\mathsf{P}(u,v))$ に関する $(x_{i+1}),\ldots,(x_n)$ の間の関係に対応する。一方、$\lambda=1,\ldots,i-1$ \NFolio{24}{250}については、$(x_\lambda)$ と $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ の間の従属性はそのまま残り、従って代数階数をさらに下げることはない。代数階数はちょうど一単位だけ減少した。$\frakp$ が次元零であった場合、$\frakc$ は単位イデアルになる。したがって上の結果はそのまま有効である。従って元の領域 $\bar{\mathfrak{J}}$ では、$
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n)
$ が、$-t_{\lambda i}$ の代わりに $v_\lambda$ とおくとき、求める性質のイデアルとなる。特に $\mathsf{P}$ が無限個の元を含むならば、$v,v_1,\ldots,v_n$ は常に $\mathsf{P}$ の元に特殊化でき、その際、ノルムと単因子形式、したがって $\bar{\fraka}$ の次元は、特殊化されたイデアル $\frakb$ のそれらに等しくなる。\footnote{H.-N., §\,7 の最後の段落を参照。} ただし単因子形式は、素関数のままとは限らない。それにもかかわらず、定理 V により $\frakb$ は望ましい次元の随伴素イデアルを少なくとも一つ持つ。再び $\bar{\mathfrak{J}}$ に戻れば、したがって定理 VI はそこでは不定元を添加せずに成り立つ。

定理 II と定理 VI は、求める鎖による定式化をただちに与える。

\textbf{定理 VII.} \emph{素イデアル $\frakp$ が次元 $n-i$ を持つとは、必要ならば不定元を添加した後で、少なくとも一つの $1+(n-i)+1$ 個の素イデアルからなる鎖} \[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\] \emph{が存在し、その各項が直前の項の真の約数であり、これより多くの項を持つそのような鎖は存在しない、ということである。この定義は、$\mathsf{P}$ が無限個の元を含むとき、元の領域においても、また不定元を導入せずにも成り立つ。}\footnote{この鎖による次元の定義は、代数的数体の場合、通常の素イデアルには次元零を、単位イデアルには次元 $-1$ を、零イデアルには次元 $1$ を与える。実際、後者も素イデアルの定義を満たす。体では非零量の積は常に零と異なるからである。この次元定義の下で、定理 II は代数的数体においても有効である。}

まず、鎖の最後の項は単位イデアルに等しくなければならないことが明らかである。単位イデアルは素イデアルの定義を満たし、そうでなければ $\frako$ を添加して鎖を延長できるからである。$\frako$ 自身については、定理 VII は §\,1, 8 と一致して次元 $-1$ を与える。いま $\frakp$ を $\frako$ と異なり次元 $n-i$ のものとする。このとき鎖の項数は高々 $1+(n-i)+1$ である。定理 II により同じ次元の二つの素イデアルは現れえないからである。逆に、定理 VI \NFolio{24}{251}により、必要ならば新しい不定元を添加した後で、この長さの鎖が少なくとも一つ存在する。鎖の各項で次元がちょうど一単位だけ減少するからである。定理 VII を次元の定義として採用するならば、この定義は明らかに元の領域でも全く同じ形で述べることができ、かつ定理 VI によって $\mathsf{P}$ が無限個の元を含むとき不定元の導入が不要になる。その場合にも、任意のイデアルの最高次元の定義は再び定理 V の第二部によって与えられる。

\subsection*{§\,5. 基本イデアルとその成分の一般イデアル論への位置づけ。イデアルの零点}

問題は、基本イデアルとその成分 (§\,1, 7) を、一般イデアル論の意味での分解 (§\,1, 13) の孤立成分によって特徴づけることである。この特徴づけは、ノルムに対する分解定理と一般イデアル論の分解定理との平行性を示し、さらに素イデアルおよび準素イデアルについて §\,3 で与えた零点の理論を任意のイデアルについて述べることを可能にする。基本イデアルについては次が成り立つ。

\textbf{定理 VIII.} \emph{第 $i$ 段の基本イデアル $\frakg_i$ は、次元 $n-1,n-2,\ldots,n-i$ の随伴素イデアル全体によって一意に決定される分解の孤立成分である。すべての随伴素イデアルが同じ次元を持つならば、イデアルもまたこの次元を持つ。すなわちノルムの因子 $R^{(i)}$ は一つだけ現れる。一般には、ノルムは、随伴素イデアルの間に現れる異なる次元数と同じ数だけ、単位と異なる因子 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$ を持つ。}

証明に先立って、

\textbf{補題 VI.} \emph{イデアルが最小公倍数として $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$ と表示されるならば、その基本イデアル $\frakg_i$ は、各 $\fraka$ の第 $i$ 段の基本イデアル $\frakh_i$ の最小公倍数である。}

というのは、\[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\qquad\hbox{ならば}\qquad
b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\] したがって $\frakg_i$ は $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$ で割り切れる。逆に、\[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\ne0
\] から \[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\] も従い、これによって逆向きの可除性も得られ、補題が証明される。

いま $\frakm$ の随伴素イデアルを次元によって並べる（もちろん、ある次元が存在しないこともあり、そのときは $j_\lambda=0$）：\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\] \NFolio{24}{252}ここで一般に $\frakp_{\lambda,\kappa}$ は次元 $n-\lambda$ の素イデアルを表し、$\frakq_{\lambda,\kappa}$ は $\frakm$ の固定された一つの分解に現れる対応する準素イデアルを表す。このとき定義により、第 $i$ 段の基本イデアルは、$\lambda>i$ であるすべての $\frakq_{\lambda,\kappa}$ については単位イデアルに等しく、$\lambda\leqq i$ については定理 I により $\frakq_{\lambda,\kappa}$ に等しい。したがって補題 VI により、{\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}} となり、この表示は $\frakg_i$ を分解の孤立成分として認識させる。なぜなら、$\frakg_i$ に属するどの素イデアルも、残りの、すべてより低い次元を持つ素イデアルのいずれをも割り切ることができないからである。

特に、次元 $n-i$ の随伴素イデアルだけが現れるならば、(5) により $\frakg_0,\ldots,\frakg_{i-1}$ は単位イデアルに等しく、$\frakg_i=\frakg_{i+1}=\cdots=\frakm$ である。従って $R_\frakm=R^{(i)}$ である。これに対して、異なる次元の素イデアルが現れる、たとえば $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ が零でないならば、(5) により \[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\] 一方、\[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\] したがって因子 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$、そしてそれらだけが、単位と異なる。\footnote{補題 II を考慮すれば、定理 VIII は、基本イデアルが、変換されたイデアルの最小公倍数として、変換されたイデアルになることを改めて与える。定理 VIII は、この事実を用いない H.-N. の諸定理だけに基づくので、これは同時に内的理由を明らかにする新しい証明を与える。H.-N. ではこの定理は零点の理論においてだけ用いられるが、それはここで新たに展開される。}

定理 VIII によって、定理 I は次のように精密化される。

\textbf{定理 IX.} \emph{イデアルが準素であるための必要十分条件は、その単因子形式、したがってそのノルムが準素関数であることである。}

準素イデアルについてこの条件が満たされることは定理 I で示された。逆に、$\frakm$ の単因子形式が $Q^{(i)}=(P^{(i)})^\rho$ で与えられ、ここで $P^{(i)}$ が素関数を表すとする。定理 VIII により、$\frakm$ のすべての素イデアルは同じ次元 $n-i$ を持つ。$\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ から、\[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{したがって}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{したがって}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\] すべての $\frakp_\lambda$ は次元 $n-i$ を持ち、$P^{(i)}$ は素関数であるから、$P^{(i)}$ は各 $\frakp_\lambda$ の単因子形式になる。従って定理 IV の系により、すべての $\frakp_\lambda$ は一致する。したがって最大準素成分を扱っているので、現れうる $\frakp$ は一つだけである。$\frakm$ は準素であり、$\rho=1$ \NFolio{24}{253}の特別な素の場合は除外されない。定理 VIII と IX は、基本イデアルの成分の位置づけへと次のように導く。

\textbf{定理 X.} \emph{$R^{(i)}$ の最大準素因子 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ に対応する基本イデアル $\frakg_i$ の成分 $\frakr_\lambda$ は、次元 $n-1,\ldots,n-i+1$ の随伴素イデアルと、単因子形式が $P_\lambda^{(i)}$ に等しくなる次元 $n-i$ のその素イデアルとによって一意に決定される分解の孤立成分によって与えられる。随伴素イデアルとノルムの最大準素因子とは一対一に対応する。}

§\,1, 7 により、$\frakr_\lambda$ はそれ自身の第 $i$ 段の基本イデアルと一致し、$(i-1)$ 段の基本イデアルとして $\frakg_{i-1}$ を持つ。従って定理 VIII、または (5) により、これらは最短表示 $
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}]
$ を持つ。ここで、すべての $\frakq$ は次元 $n-i$ を持ち、互いに異なる素イデアルに属する。$Q_\lambda^{(i)}$ の定義により、また $\frakr_\lambda$ がその第 $i$ 段の基本イデアルと一致することを考慮して、\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa});
 \quad(\kappa=1,\ldots,t_\lambda)
\quad\hbox{したがって}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{したがって}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})
 \quad\hbox{したがって}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\] となり、これから定理 IX の証明と同様に、$\frakr_\lambda$ の表示には次元 $n-i$ の $\frakq_\lambda$ と随伴する $\frakp_\lambda$ が\emph{一つ}だけ現れうること、また $\frakp_\lambda$ の単因子形式が $P_\lambda^{(i)}$ で与えられることが従う。残るのは、$\frakp_\lambda$ が $\frakm$ の随伴素イデアルであり、$\frakq_\lambda$ が実際に $\frakm$ の最大準素成分による少なくとも一つの表示に現れることを証明することである。すると $\frakr_\lambda$ はまた、分解の孤立成分として認識される。すなわち、素イデアルは同じまたはより低い次元の素イデアルを割り切ることができないからであり、しかも $\frakp_\lambda$ と、より高い次元のすべての随伴素イデアルとによって決定される成分としてである。この証明のためには、$\frakq_\lambda$ が $\frakg_i$ の最短表示に現れることを示せば十分である。というのも、そのような表示は定理 VIII により、常に $\frakm$ の最短表示へ補うことができるからである。したがって示すべきことは、表示 $
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
$ が最短になることだけである。例えば $\frakq_\lambda$ がその補元を割り切る、すなわち $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ が $\frakq_\lambda$ で割り切れるとする。すると $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$ であるから、$\mu\ne\lambda$ に対して $\frakq_\mu$ のある冪が $\frakq_\lambda$ で割り切れることになる。従って、随伴素イデアル $\frakp_\mu$ と $\frakp_\lambda$ は同じ次元を持つから、定理 II によって一致しなければならない。しかしこれは不可能である。なぜなら、それらの単因子形式 $P_\mu^{(i)}$ \NFolio{24}{254}と $P_\lambda^{(i)}$ は定義により相異なるからである。さらに、定理 VIII により次元 $n-i$ の\emph{すべての}随伴素イデアルが対応する $\frakg_i$ の表示は、そのような各素イデアルに対してノルムの最大準素因子が実際に対応することを示す。従って一対一対応が証明された。

定理 X は直ちに定理 IV の移行を与える。

\textbf{定理 XI.} \emph{ノルムの個々の最大準素因子 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ は、積表示} \[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\] \emph{を持つ。ここで $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ は、元の不定元 $y$ における随伴素イデアル $\frakp_\lambda$ の互いに対応する一組の零点系を表し、$t_{1i},\ldots,t_{ni}$ には依存しない。また $\delta_\lambda$ は一または $p^{f_\lambda}$ の値を持つ。これにより、ノルムの線型因子への分解は完全に与えられる。$Q_\lambda^{(i)}$ の次数は、孤立成分 $\frakr_\lambda$ を法とする剰余類の、$\frakg_{i-1}$ の剰余類によって代表される部分環の次数を、しかも商形成によって導かれる剰余類部分体 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ に関して与える。準素イデアルの場合、これはしたがってすべての剰余類の環である。新しい不定元 $v$ を添加すると、さらに分解} \[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

$P_\lambda^{(i)}$ は定理 X により $\frakp_\lambda$ の単因子形式として認識されているので、これは実際には定理 IV の分解の代入にすぎない。次数に関する注記は、§\,1, 5 および 7 で述べられたことの別の定式化にすぎない。\footnote{同様に、H.-N. の注 2 で述べられた重複度の定式化も、定理 X の直ちに出る帰結である。すなわち $x_{i+1},\ldots,x_n$ を添加した後、剰余類系 $\frakg_{i-1}\mid\frakr_\lambda$ は $\frakt_\lambda\mid\frakr_\lambda$ と同型である。ここで $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$ とおく。このことは、$Q_\mu^{(i)}$ が互いに素であることを考慮すれば、線型形式の加群へ戻ること（H.-N., 定理 V）から直接に分かる。$\frakt_\lambda\mid\frakr_\lambda$ は $\frakt_\lambda\mid\frakq_\lambda$ と同型となる。その際 $\frakt_\lambda$ は、$x_{i+1},\ldots,x_n$ を添加した後の $\frakq_\lambda$ の補元から生じる。}

\subsection*{§\,6. 単因子形式とノルムによる素イデアルおよび真の準素イデアルの特徴づけ}

定理 IX \NFolio{24}{255}では準素イデアルが単因子形式とノルムによって特徴づけられたが、これは素の場合を準素の場合の特殊例と見る形での特徴づけにすぎなかった。今度は、素イデアルと真の準素イデアルを分ける必要がある。考察は §\,3 の考察と平行に進む。必要条件または十分条件は容易に述べられる。

\textbf{定理 XII.} \emph{素イデアルであるための必要条件は、その単因子形式が素関数であることであり、十分条件は、そのノルムが素関数であることである。言い換えれば、素イデアルの単因子形式は常に素関数であり、真の準素イデアルのノルムは常に真の準素関数である。}

素イデアルの単因子形式が素関数であることは、すでに定理 I で示された。いまノルム $R_\frakq$ が素関数に等しいと仮定する。この仮定の下で、$\frakq$ の任意の真の約数 $\fraka$ がより低い最高次元を持つことを示す必要がある。そうすれば、定理 II により $\frakq$ は素イデアルとして認識される。実際、§\,1, 6 により、$R_\frakq$ の対応する因子と異なる $R_\fraka$ の最初の因子は真の約数である。$R_\frakq=P^{(i)}$ であるから、$R_\fraka$ の因子 $R^{(i)}$ は $P^{(i)}$ の真の約数、従って単位に等しくなければならない。よって $\fraka$ はより低い最高次元を持つ。

第二の簡単な証明は次の補題に基づき、次の定理もまたこの補題に基づく。

\textbf{補題 VII.} \emph{準素イデアル、より一般には次元 $n-i$ の随伴素イデアルだけを持つイデアルの単因子形式 $E^{(i)}$ を法として、多項式 $H^{(i)}$ によって表される剰余類の系は、このイデアルを法とする剰余類の部分系と同型である。単因子形式の次数は、商体 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ に関するこの剰余類系の次数を与える。}

実際、同じ多項式 $H^{(i)}$ によって表される類を互いに対応させることによって対応を定義する。和と積は和と積に対応する。この対応は一対一でもある。というのは、イデアルを法として零類に属するすべての多項式 $H^{(i)}$ は、定義により $E^{(i)}$ で割り切れるからである。従って零類は $E^{(i)}$ を法とする零類に対応し、逆もまた成り立つ。

いま、あるイデアルのノルムが素関数 $P^{(i)}$、従って単因子形式と同一であるとする。このとき、単因子形式 $P^{(i)}$ を法とする剰余類系と $\frakq$ を法とする剰余類系の次数は、$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ に関して一致する。従って、$P^{(i)}$ を法とする剰余類系と同型な部分系は、$\frakq$ を法とする剰余類を尽くす。この系は零因子を持ちえないので、$\frakq$ は素イデアルである。

一般には、定理 \NFolio{24}{256}XII を必要十分条件にまで鋭くすることはできない。これは後に例によって示される。しかし係数領域 $\mathsf{P}$ が完全体であるとき (§\,1, 14) には、これは可能である。

\textbf{定理 XIII.} \emph{係数領域 $\mathsf{P}$ が完全体であるならば、素イデアルのノルムと単因子形式は素関数となり、したがって互いに一致する。真の準素イデアルのノルムと単因子形式は真の準素関数となる。従って完全体上では、単因子形式が素関数であるという条件は、イデアルが素であるための必要十分条件である。この条件では、単因子形式の代わりにノルムを置いてもよい。}

定理 XII を考慮すれば、完全体上で、単因子形式が素関数であるとすぐにイデアルが素となり、そのときノルムがこの素関数に等しいことを示せば、定理 XIII は証明される。補題 V, §\,3 では、完全体上で単因子形式がそもそも素関数であるならば、それは\emph{第一種}の素関数になることが示された。従って、$(\mR)$ を、$(x_i)$ を $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ に添加して得られる、$P^{(i)}$ を法とする剰余類体 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ とする。このとき $(x_i)$ は第一種の素関数 $(P^{(i)})$ の零点であり、従って例えば Lagrange の公式が示すように、$(y_1),\ldots,(y_n)$ は $(\mR)$ に含まれる。考えているイデアル $\frakq$ を法とする剰余類の部分系で、補題 VII により $(\mR)$ と同型なものは、分母として $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ からのものだけを含むが、したがって剰余類 $(y_1),\ldots,(y_n)$ を含み、よって $\frakq$ を法とする剰余類系を尽くす。これは $(\mR)$ と同型であるため零因子を持ちえないので、$\frakq$ は素イデアルである。$(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ に関する $\frakq$ のこの剰余類体 $(\mathfrak{K})$ の次数は、$\frakq$ のノルムの次数に等しい。他方、$(\mR)$ との同型により、それは単因子形式 $P^{(i)}$ の次数に等しい。従ってノルムと単因子形式は一致しなければならない。

不完全な係数領域に対しても、定理 XII はなお次の精密化を許す。

\textbf{定理 XIV.} \emph{係数領域 $\mathsf{P}$ が標数 $p$ の不完全体であるならば、素イデアルのノルムは単因子形式の $p^g$ 乗である。ここで $0\leqq g\leqq(i-1)f$ であり、$f$ は単因子形式の指数を表し、$n-i$ は素イデアルの次元を表す。}

定理 XIV は、$\frakp$ の剰余類体 $(\mathfrak{K})$ が、$(\mR)$ と同型な部分体 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ に関して次数 $p^g$（$g\geqq0$）を持つ、という主張に等しい。これは §\,1, 15 で述べられた Steinitz の諸定理から直接従い、より正確には次から従う。

\textbf{補題 VIII.} \emph{$\mathfrak L$ を、不完全体 $\Omega$ の有限拡大で、縮約次数 $r$ と指数 $f$ を持つものとする。$\mathfrak L_0$ を $\mathfrak L$ に含まれる第一種の体とし、$\mathfrak M$ を $\mathfrak L_0$ と $\mathfrak L$ の間の中間体とする。このとき $\mathfrak L$ の任意の元の $\mathfrak M$ に関する次数は $p$ の冪である。ただし $p$ は $\Omega$ の標数を表す。}

なぜなら、$\mathfrak L$ の任意の元 $z$ の $p^{f'}$ 乗（$f'\leqq f$）は $\mathfrak L_0$ に属するからである。従って $z$ は、$\mathfrak L_0$ に係数を持つ素関数 $G(t)=(t-z)^{p^{f'}}$ の零点である。$H(t)=(t-z)^\delta$ を、$z$ を零点に持つ $\mathfrak M$ \NFolio{24}{257}上の素関数とする。このとき $H(t)$ も $\mathfrak L_0(z)$ に係数を持つので、$H(t)$ の係数は $\mathfrak M$ と $\mathfrak L_0(z)$ の共通部分の体に属し、従って $\mathfrak L_0$ と $\mathfrak L_0(z)$ の間の中間体に属する。よって $z$ の $\mathfrak M$ に関する次数はこの中間体に関する次数に等しく、従って $p^{f'}$ の約数として $p$ の冪である。

定理 XIV の証明のためには、次のことだけを観察すればよい。すなわち、$r$ が縮約次数を、$f$ が $(\mathfrak{K})$ の指数を表すならば、体 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ は $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ に関して次数 $r\cdot p^f$ を持たなければならず、したがって $(\mathfrak{K})$ に含まれる第一種の体 $(\mathfrak{K}_0)$ は $(\mR')$ の部分体でなければならない。$(\mathfrak{K})$ には次数 $r\cdot p^f$ の元が存在するので（§\,1, 15）、$(x_i)$ は必ずこの次数の元でなければならない。なぜなら $(\mathfrak{K})$ のすべての元は $(x_i)$ における $t_{\mu\nu}$ の特殊化によって生じるからである。$(\mathfrak{K})$ の指数は単因子形式の指数と一致し、$(x_i)^{p^f}$ は次数 $r$ を持ち、$(\mathfrak{K}_0)$ の元であり、従って $(\mathfrak{K}_0)$ の原始元である。$(\mathfrak{K})$ は $(\mR')$ に有限個の元、例えば $(x_1),\ldots,(x_{i-1})$ を添加して得られるので、補題 VIII を有限回繰り返して適用すれば、望む証明と同時に $g$ の評価が得られる。\footnote{A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, 279--298 頁, 特に 288 頁における平行した考察を参照。そこでは対応する定理が証明なしに述べられている。}

ここで、定理 XII が一般には定理 XIV を越えて鋭くできないことを示す例を付け加える。それらは、ノルムが単因子形式の平方に等しい素イデアル（$g>0$）と、単因子形式が素関数である真の準素イデアルに関するものである。後者の例はまた、ここでは定理 XIV の類似物は存在せず、ノルムが単因子形式の任意の冪になりうることを示す。

係数領域 $\mathsf{P}$ を、$2$ を法とする剰余類体に二つの不定元 $\lambda,\mu$ を添加して得るものとし、従ってそれは標数二の不完全体である。イデアル $
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu)
$ を考える。これは素イデアルでなければならない。剰余類系 $(\bar{\mathfrak{K}})$ が体 $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$ \NFolio{24}{258}と同型だからである。体 $(\bar{\mathfrak{K}})$ は $(\bar{\mathsf{P}})$ に関して次数四、縮約次数 $r=1$、指数 $f=2$ を持つ。従って単因子形式 $P^{(2)}$ は二次であり、ノルムは四次であるから $P^{(2)}$ の平方である。このことは §\,1, 5 の加群表示 (3) から直接確認することもできる。得られるのは $
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
$ また、適当に乗じた後には、$
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu)
$

いま $\mathsf{P}$ を、$2$ を法とする剰余類体に一つの不定元 $\lambda$ を添加して得るものとし、基礎としてイデアル $
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
$ を取る。いま与えたものにおいて $\mu=\lambda$ と特殊化することにより、単因子形式として $
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2)
$ が得られ、これは素関数である。なぜなら $t_{12}=(0)$, $t_{22}=(1)$ とすれば素関数 $x_2^2+\lambda$ が得られるからである。しかし $\bar{\frakq}$ は真の準素である。$(y_1+y_2)^2$ を含むが $(y_1+y_2)$ を含まないからである。$\bar{\frakq}$ を法とする、$\mathsf{P}$ 上線型独立な剰余類の数が四であるため、ノルムは $P^{(2)}$ の平方、したがって $p$ 乗に等しくなければならない。

この最後の定理 XIV の類似が常に満たされるわけではないことは、次の例が示す。$\mathsf{P}$ を、$3$ を法とする剰余類体に不定元 $\lambda$ を添加して得るものとし、$
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
$ を基礎に取る。したがって上と同様に真の準素イデアルが問題となる。$y_2^3+\lambda$ も $\bar{\frakq}$ で割り切れることを考慮すると、単因子形式は $
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3
$ に等しく、したがって素関数である。しかし、$\bar{\frakq}$ を法として六つの線型独立な剰余類があるので、ノルムは $P^{(2)}$ の平方に等しい。したがって単因子形式の $p^g$ 乗はここには現れない。

第一の例は、係数領域としての不完全体上では、代数的数体の場合と同じように、一次より高い次数の素イデアルが現れうることを示す。このとき $p^g$ を素イデアルの次数と呼ぶべきである。さらに続く例は分岐イデアルの類似物として理解される。すなわち、素数が素イデアルの高い冪、つまり準素イデアルで割り切れることがある。というのは、注 $^{10)}$ で示されたように、単因子形式は代数的数体のイデアルで割り切れる最小の有理整数に対応するからである。

\subsection*{§\,7. 絶対素イデアル}

$\mathsf{P}$ に係数を持つ素イデアルは、$\mathsf{P}$ を拡大して得られる代数閉体 $\mathsf{A}$ においても素イデアルであり続けるならば、\emph{絶対素イデアル}と呼ばれる。\footnote{代数閉体とは、よく知られているように、\emph{一つの}不定元の任意の多項式が線型因子に分解する体である。任意の体に属する代数閉体の存在と本質的な一意性については Steinitz を見よ。} 対応して、$\mathsf{P}$ に係数を持つ素関数 ${P}$ は、${P}$ \NFolio{24}{259}が $\mathsf{A}$ においても素関数であり続けるならば、\emph{絶対素関数--絶対既約多項式}と呼ばれる。絶対素イデアルの特徴づけは次によって与えられる。

\textbf{定理 XV.} \emph{絶対素イデアルの必要十分条件は、その単因子形式、これは $u$ に関して整かつ原始的と仮定してよいが、$x$ と $u$ の多項式として絶対素関数になることである。単因子形式はノルムと同一になり、したがって条件はノルムについて述べることもできる。}

証明のために、まず一般にノルムと単因子形式は係数領域の代数拡大の下で保存されることを注意する。実際、個々の因子 $R^{(i)}$ および $E^{(i)}$ は多項式の意味で最大公約数として定義されており、この性質は係数領域の代数拡大によって保存される。従って、$\mathsf{P}$ から $\mathsf{A}$ へ移るときにも $P^{(i)}$ は $\frakp$ の単因子形式であり続け、従って係数領域として完全体へ移るときにもそうである。なぜなら、代数閉体はすべて完全体であることが定義から直ちに分かるからである。定理 XIII により、$\frakp$ が絶対素イデアルであるための必要十分条件は、$P^{(i)}$ が $\mathsf{A}(u)$ に関して素関数になることである。すなわち、$P^{(i)}$ を $u$ に関して整かつ原始的と仮定するとき、$x$ と $u$ の多項式として絶対素関数になることである。同時に、定理 XIII により、$\mathsf{A}$ を係数領域とするとすぐに $P^{(i)}$ は $\frakp$ のノルムと同一になる。従って、いま注意したことにより、同じことは $\mathsf{P}$ 上でも成り立つ。これで定理 XV が証明された。

（有限）代数的数体 $\mathfrak K$ に係数を持つ\emph{絶対素関数} ${P}$ については、いま次の定理\footnote{A. Ostrowski, 前掲論文（注 $^{21)}$）, 補題 296 頁。より簡単な証明は E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 26--33 頁, 第 7 項にある。} が成り立つ。すなわち、${P}$ \emph{は} $\mathfrak K$ \emph{の任意の素イデアルを法として素関数、より正確には絶対素関数のままである。ただし} $\mathfrak K$ \emph{の高々有限個の素イデアルを除く}。この定理を絶対素イデアルへ移すことは、次に基づく。

\textbf{定理 XVI.} \emph{係数領域として体の代わりに（有限）代数的数体 $\mathfrak K$ のすべての代数的整数からなる環 $\mathfrak o^*$ を取るならば、多項式イデアルのノルムと単因子形式は、$\mathfrak K$ の任意の素イデアルを法として、ノルムおよび単因子形式として保存される。ただし $\mathfrak K$ の高々有限個の素イデアルを除く。}

証明のためには、§\,1, 1 に対して、基礎となる多項式領域を修正する必要がある。$\bar{\mathfrak{J}}$ \NFolio{24}{260}を、$\mathfrak o^*$、すなわち $\mathfrak K$ の代数的整数を係数とする $y_1,\ldots,y_n$ のすべての多項式からなるものとする。$\mathfrak{J}$ の係数領域を $\mathfrak o^*[u]$、すなわち $\mathfrak o^*$ に係数を持つ $u$ のすべての多項式とする。$\bar{\frakm}$ が $\bar{\mathfrak{J}}$ のイデアルであるならば、(1) によって $\mathfrak{J}$ の変換されたイデアル $\frakm$ に移る。示すべきことは、ノルムを作る際に分母に現れる $\mathfrak o^*[u]$ の多項式は有限個だけである、ということである。そうすれば定理 XVI は直接従う。

まず、§\,1, 5 の加群表示 (3) は、個別ノルムの形成にあたって、$x_{i-1}$ の冪を $x_{i-1}$ に関して正則な多項式を法として簡約することに帰着することに注意する。$C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{低次の項}$ \footnote{H.-N., §\,4 を参照。} ここで $C^{(i-1)}$ のすべての係数、特に $U_{i-1}$ は $\mathfrak o^*[u]$ の元と仮定してよい。これは $x_1,\ldots,x_{i-1}$ の逐次簡約の問題であるから、$x$ に関して整な加群表示は、分母に冪積 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ を除けば、$\mathfrak o^*[u]$ においても整である。$U_1U_2\cdots U_n$ を $u$ の多項式として考えると、その係数によって $\mathfrak K$ のイデアル $\mathfrak r^*$ が定まり、したがってそれは $\mathfrak K$ の有限個の素イデアルでしか割り切れない。$\frakp^*$ をこれら有限個のものと異なるように選び、$\frakp^*$ を法とする剰余類体を係数領域として用いるならば、$\mathfrak o^*$ の各数を $\frakp^*$ を法とするその剰余類で置き換えることによって、もとの加群表示は保存される。

さらに、ノルムと単因子形式は $\mathfrak o^*[u]$ の因子を除いてのみ定まるので、$\mathfrak o^*[u]$ に関しても $\frakm$ で割り切れると仮定してもよい。この仮定の下で、例えば $R^{(i)}=V_i(u)x_i^{l}+\hbox{低次の項}$ とする。このとき、$C^{(i-1)}$ によって定まる階数 $\rho$ の加群 $\mathfrak M_{i-1}^*$ のすべての $\rho$ 次行列式の可除性において、分母には $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ のほかに $V_i$ の冪だけが現れる。そこで $\frakp^*$ を、$V_1V_2\cdots V_n$ によって定まる $\mathfrak K$ のイデアルを割り切る $\mathfrak K$ の有限個の素イデアルともさらに異なるように選ぶ。すると、$\frakp^*$ を法とする剰余類体を係数領域として取るとき、$R^{(i)}$ はこれらの行列式の公約数であり続け、また $\mathfrak M_{i-1}^*$ の階数は保存される。なぜなら $C^{(i)}$ は $\mathfrak M_{i-1}^*$ の $\rho$ 次行列式であったからである。最後に、$R^{(i)}$ がそれぞれの場合に最大公約数であり続けるように $\frakp^*$ をさらに選ばなければならない。$D^{(i)}$ が $\mathfrak M_{i-1}^*$ のすべての $\rho$ 次行列式を動くとする。仮定により、$U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$ であり、ここで \NFolio{24}{261}$T^{(i)}$ たちは多項式の意味で $x$ を含む公約数を持たない。したがって、すべての $T^{(i)}$ から導かれるイデアルは多項式 $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{低次の項},\ W_i\ne0$ を含む。$G^{(i+1)}$ を $x_{i+1}$ に関して正則と仮定してよいことは、変換 (1) に、係数として新しい不定元を用いる $x_{i+1},\ldots,x_n$ の同種の変換を合成することから分かる。そこで、$\frakp^*$ をさらに、$W_1W_2\cdots W_n$ によって定まる $\mathfrak K$ のイデアルを割り切る有限個の素イデアルとも異なるように選ぶならば、$\frakp^*$ を法とする剰余類体を係数領域として用いるとき、$R_\frakm$ は実際にノルムとして保存される。全く同様に、$E_\frakm$ も単因子形式として保存されるように、$\frakp^*$ をさらに選ぶことができる。これで定理 XVI が証明された。

定理 XV と XVI から、\emph{絶対素関数についての定理の一般化}として、またその定理を用いて、次を得る。

\textbf{定理 XVII.} \emph{$\frakp$ が（有限）代数的数体 $\mathfrak K$ の整数を係数とする絶対素イデアルであるならば、$\frakp$ は $\mathfrak K$ の任意の素イデアルを法として素イデアル、より正確には絶対素イデアルであり続ける。ただし $\mathfrak K$ の高々有限個の素イデアルを除く。}

証明のため、$\frakp$ のノルム $R_\frakp$ を、定理 XVI と同じように、$\mathfrak o^*[u]$ に関しても $\frakp$ で割り切れるように選ぶ。すると $R_\frakp=T(u)P^{(i)}(x)$ ここで $P^{(i)}(x)$ は $u$ に関して整かつ原始的と仮定してよい。定理 XV により、$P^{(i)}$ は、$\mathfrak K$ に係数を持つ $u$ と $x$ の多項式と見れば、絶対素関数である。絶対素関数に関する定理により、$P^{(i)}$ は $\mathfrak K$ の任意の素イデアルを法としてこの性質を保つ。ただし $\mathfrak K$ の高々有限個の素イデアルを除く。従って $\frakp^*$ をこれら有限個の素イデアルと異なり、さらに定理 XVI により $\mathfrak K$ の有限個の別の素イデアルとも異なるように選ぶ。すると、$P^{(i)}$ は、$\mathfrak o^*$ の係数を $\frakp^*$ を法とする対応する剰余類で置き換えることで、$\frakp^*$ を法とする剰余類体を係数領域 $\mathsf{P}$ としたときの $\frakp$ のノルムとなり、このノルムは絶対素関数である。したがって $\mathsf{P}$ を係数領域とすれば、定理 XV により $\frakp$ は絶対素イデアルであり続ける。これで定理 XVII が証明された。

\begin{center}
Göttingen, 1923 年 5 月 8 日。\\[1em]
（1923 年 3 月 9 日受理。）
\end{center}

\PaperStart{25}{1924}{消去理論とイデアル論}\NFolio{25}{116}
\section*{25. 消去理論とイデアル論}

\begin{center}
J. Ber. d. DMV 33 (1924), 116--120 頁
\end{center}

\setcounter{footnote}{0}

\begin{center}
1923 年 9 月 25 日、マールブルクで行われた講演。\srcfn{1)}{詳しい叙述と文献情報は Math. Ann. 90 および近日刊行予定の論文に掲載される。}\\[0.5em]
エミー・ネーター（ゲッティンゲン）
\end{center}

以下では、一変数多項式の零点論と完全に平行して消去理論を構成できることを示したい。この構成は、\emph{Hentzelt} の消去理論を、\emph{Steinitz} が展開した体論の方法、および私自身が展開したイデアル論の方法と結びつけることに基づく。

まず、一変数多項式の場合について問題設定を概説する。係数領域としては、素関数などの概念がそれを基準として定まる一つの固定体 $P$ を、終始、基礎に置く。$P$ は Steinitz の意味で抽象的に定義されたものとしてよいが、特殊な場合には、消去理論で以前一般に仮定されていたように、有理数体または複素数全体からなる体と一致してもよい。一変数多項式の零点論は、次の四つの段階に分かれる。

1. \emph{分解定理}。これは、問題を素関数、すなわち $P$ 上既約な多項式に関する問題へ還元する。実際、\[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\] から、ここで $p(x)$ は互いに異なる素関数を、したがって $q(x)$ は「最大準素関数」を表すので、$a(x)$ は素関数 $p(x)$ のすべての零点で、かつそれらの零点でのみ消えることが従う。

2. \emph{素関数 $p(x)$ の零点体の構成}。このような零点体 $\mathfrak K=P(\alpha)$（ここで $\alpha$ は $p(x)$ の零点）は、\emph{Steinitz} によれば、$p(x)$ の剰余類体 $(\mathfrak K)$ と同型な $P$ \NFolio{25}{117}の拡大体として常に構成できる。逆に、$P$ のある拡大体に含まれる任意の零点体は剰余類体 $(\mathfrak K)$ と同型になる。したがって、零点体と剰余類体は抽象的には同一である。

3. \emph{$p(x)$ によって定まる Galois 拡大体における $p(x)$ の一次因子分解}。2. の構成を反復することにより、本質的に一意に定まる Galois 拡大体 $P(\alpha_1,\ldots,\alpha_m)$ に到達する。この体は、$p(x)$ が一次因子に分解するためにちょうど十分なものである。

4. \emph{もとの多項式 $a(x)$ に対する重複度の意味}。1., 2., 3. により、任意の多項式 $a(x)$ について、零点の問題とそれに対応する一次因子分解は解決される。このとき重複度として、個々の準素関数 $q(x)$ の次数、すなわち $q(x)$ を法とする、$P$ 上線型独立な剰余類の個数を考えることができる。実際、係数領域 $P$ が代数閉で $p(x)$ が一次式になる場合、この個数はちょうど零点の重複度となる。

いま一般の消去理論へ移り、$P$ の係数をもつ $x_1,\ldots,x_n$ のすべての多項式からなる領域 $\mathfrak{J}$ を基礎に置く。このとき消去理論は、この多項式領域の\emph{一つのイデアルの零点の理論}として定義できる。イデアル $\mathfrak a$ とは、通常どおり、$f$ と $g$ とともに $f-g$ も、また $f$ とともに $Af$ も $\mathfrak a$ に属するような多項式の系をいう。ここで $A$ は $\mathfrak{J}$ の任意の多項式である。$\mathfrak a$ の零点とは、$P$ の拡大体に属する値の系 $\alpha_1,\ldots,\alpha_n$ であって、イデアルに属するすべての多項式 $f$ に対して $f(\alpha)$ が消えるものをいう。$f_1,\ldots,f_t$ が、常に存在する $\mathfrak a$ のイデアル基底を表す、すなわち $\mathfrak a$ の任意の $f$ に対して $f=A_1f_1+\cdots+A_tf_t$ が成り立つならば、$\mathfrak a$ の零点は明らかに $f_1,\ldots,f_t$ の零点と同一である。逆に、有限個の多項式からなる任意の系は、それらが生成するイデアルの基底とみなせる。したがって、消去理論について上で与えた零点の定義は通常の定義と同一でありながら、基底を恣意的に特別扱いすることから生じる困難を避ける。一変数多項式の場合には主イデアルしか現れないため、この困難は生じない。基底多項式が、単元、すなわち $P$ の量を因子として掛けることを除いて一意に定まるからである。それでも、この場合にもイデアルによる把握はより精密な理解を与える。

消去理論は、一変数の場合に対応して、次の四つの段階に分かれる。

I. \NFolio{25}{118}\emph{分解定理}、すなわち一つのイデアルを最大準素成分によって表すこと。これは、問題を素イデアルに関する問題へ還元することを許す。イデアルが、少なくとも一つの因子を割るときにだけ積を割るならば、素イデアルと呼ぶ。また、積を割る場合に、少なくとも一つの因子または各因子のある冪を割るならば、準素イデアルと呼ぶ。各準素イデアル \protect\Example{80}$\mathfrak q$ には、ただ一つの随伴素イデアル $\mathfrak p$ が存在し、これは $\mathfrak q$ の約数であり、そのある冪は $\mathfrak q$ で割り切れる。最小公倍数としての表示 \[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\] が成り立つ。ここで $\mathfrak q$ は最大準素成分である。すなわち、各 $\mathfrak q$ は準素であるが、任意の二つの $\mathfrak q$ の最小公倍数は準素ではない。さらに、一般性を失うことなく、どの $\mathfrak q$ も残りのものの最小公倍数を割らない、したがってどの $\mathfrak q$ も単に省略できない、と仮定してよい。$\mathfrak p$ は $\mathfrak q$ の随伴素イデアルである。いま、$\mathfrak a$ によって一意に定まるのは $\mathfrak q$ ではないが、それらの随伴素イデアル $\mathfrak p$ は一意に定まり、ここに一変数の場合との類比がある。そして各 $\mathfrak p$ は $\mathfrak a$ の約数であり、逆に $\mathfrak p$ たちのある冪積は $\mathfrak a$ で割り切れるので、イデアルの零点はその随伴素イデアルの零点と一致する。

II. \emph{素イデアル $\mathfrak p$ に対する零点体の構成}。定義により、素イデアルを法とする剰余類は零因子をもたない環をなし、$\mathfrak p$ が単位イデアルと異なるならば、少なくとも零元とは異なる元を含む。したがって、商の形成によって、この環を $\mathfrak p$ の剰余類体 $(\mathfrak K)$ へ拡張できる。$(\mathfrak K)$ と同型な $P$ の拡大体 $\mathfrak K$ を常に構成でき、これは $\mathfrak p$ の零点体となる。すなわち $\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$ であり、ここで $\alpha_1,\ldots,\alpha_n$ は $\mathfrak p$ の一つの零点を表す。この $\mathfrak K$ は $P$ に関して超越次数 $k(0\leqq k<n)$ をもち、したがって $P$ 上代数的に独立な $k$ 個の元を含む一方、任意の $(k+1)$ 個の元は $P$ 上代数的に従属する。逆に、$P$ のある拡大体に含まれる超越次数 $k$ の任意の零点体は剰余類体 $(\mathfrak K)$ と同型になる。したがって、超越次数 $k$ の零点体と剰余類体は抽象的には同一である。

III. \emph{$\mathfrak p$ によって定まる Galois 拡大体における $\mathfrak p$ のノルムの一次因子分解}。変数 $x_1,\ldots,x_n$ が、もとの変数 $y_1,\ldots,y_n$ から、係数として不定元をもつ線型変換によって生成されると考える。このとき、超越次数 $k$ の零点体 $\mathfrak K$ は $P(x_{i+1},\ldots,x_n)$ の有限次代数拡大体とみなせる（$(k=n-i)$）。したがって、$P(x_{i+1},\ldots,x_n)$ \NFolio{25}{119}に関する Galois 拡大体 $\overline{\mathfrak K}$ へ移ることができ、その中で零点 $\alpha_i$ をもつ素関数 $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ は一次因子に分解する。この素関数 $P^{(i)}$ は、もとの変数 $y$ へ戻るとき、基本方程式の役割を果たす。実際、$\alpha_i$ は基本形式 $u_1\beta_1+\cdots+u_n\beta_n$ に等しくなる。ここで $\beta$ は $y$ における零点系であり、パラメータ $x_{i+1},\ldots,x_n$ に代数的に依存する。したがって、一次因子分解はすべての零点にわたる積を与える。しかし、素関数 $P^{(i)}$ またはその冪は、$\mathfrak p$ のノルム $N(\mathfrak p)$ とみなすこともできる。そのためには、$\mathfrak p$ を $x_1,\ldots,x_{i-1}$ の冪積を変数とする線型形式からなる加群とみなし、$P$ の代わりに $P(x_{i+1},\ldots,x_n)$ を係数領域として基礎に置き、ノルムをすべての単因子の積として定義する。単位と異なる単因子は有限個しかない。係数領域 $P$ が完全体ならば、常に $N(\mathfrak p)$ は $P^{(i)}$ に等しくなるが、不完全体では $P^{(i)}$ の冪がノルムとして現れることがある。

IV. \emph{もとのイデアルのノルムと重複度の意味}。対応して、イデアル $\mathfrak a$ を $x_1,\ldots,x_{i-1}$ の冪積を変数とする線型形式からなる加群として順次考える（$(i=1,2,\ldots n)$）。すると、$P(x_{i+1},\ldots,x_n)$ を係数領域として基礎に置いたとき、この加群が単位と異なる単因子をそれぞれ有限個しかもたないことが示される。これは、イデアル基底の存在から従う有限性条件である。各段階における有限個の単因子の積が、それぞれ個別ノルムを与え、ノルム $N(\mathfrak a)$ はすべての個別ノルムの積として定義される。$N(\mathfrak a)$ の最大準素因子 $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ は、$\mathfrak a$ の随伴素イデアル $\mathfrak p$ と一対一に対応し、$Q^{(i)}$ は $P^{(i)}$ の冪となる。ここで $P^{(i)}$（または、場合によっては $P^{(i)}$ の冪）は、$\mathfrak p$ のノルム $N(\mathfrak p)$ を表す。したがって、分解 \[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\] が得られる。ここで、場合によっては $N(\mathfrak p)$ を最高単因子 $E(\mathfrak p)=P^{(i)}$ で置き換える。これにより、I, II, III に従って、$\mathfrak a$ のすべての零点に対するノルムの一次因子分解が完了する。$\mathfrak a$ の個々の素イデアル $\mathfrak p$ に対応する零点の重複度として、$Q^{(i)}$ の次数を考えることができる。これは、$P(x_{i+1},\ldots,x_n)$ 上線型独立な剰余類の個数と解釈できる。より正確には、$\mathfrak p$ とより高次元の素イデアルとによって一意に定まる、分解におけるある孤立成分の剰余類が問題となる。すなわち、第 $i$ 段階の基本イデアルのうち \NFolio{25}{120}$\mathfrak p$ によって定まる成分を法とする、第 $(i-1)$ 段階の基本イデアルの剰余類である。後者の成分は $\mathfrak p$ およびすべてのより高次元の素イデアルを随伴素イデアルにもつが、前者はより高次元の素イデアルだけを随伴素イデアルにもつ。

\emph{一変数の場合の完全な位置づけ}は、ここでも主イデアルへ移ることによって得られる。1. で与えた分解は、そのとき $a(x)$ を基底多項式とみなすか、ノルムとみなすかに応じて、二つの別々の分解に分かれる。すなわち、一つは I に従う、最大準素成分の最小公倍数としての主イデアルの表示であり、ここでは素イデアルの冪積としての表示に帰着する。もう一つは IV に従う、個々の素イデアルのノルムの冪積としてのノルムの分解である。2. による零点体の構成で実際に問題となっているのは、$p(x)$ によって定義された素イデアルの零点体であり、3. ではノルムが一次因子に分解される。4. による重複度の定義は IV で与えた定義に従属する。第零段階の基本イデアルは単位イデアルに等しく、一変数では第一段階の基本イデアルがすでにイデアル自身に等しいからである。

\emph{通常の消去理論の中での位置づけ}は、イデアルのノルムが終結式としての意味をもつことによって与えられる。この見方では、消去理論の古い問題は多項式領域のイデアル論の一部、すなわち、イデアルの分解定理と並んで、それらのノルムの分解および二つの分解の関係を扱う部分となる。

\begin{center}
（1923 年 10 月 19 日受理。）
\end{center}

\PaperStart{26}{1924}{代数的数体におけるイデアル論の抽象的構成}\NFolio{26}{102}
\section*{26. 代数的数体におけるイデアル論の抽象的構成}

\begin{center}
J. Ber. d. DMV 33 (1924), 102 頁
\end{center}

4. E. Noether（ゲッティンゲン）：\emph{代数的数体におけるイデアル論の抽象的構成}

\protect\Example{14}\protect\Example{15}代数的数体におけるイデアル論と完全に同値であり、したがってそのようなイデアル論をもつすべての環を特徴づける抽象的性質が示された。それは、単位元をもち零因子をもたない環であって、二重鎖条件が成り立つもの、すなわちイデアルからなる任意の約数鎖が有限段で止まり、また零イデアルと異なる任意のイデアルを法として任意の倍数鎖も有限段で止まるものであり、かつその商体に関して代数的に整閉であるものである。最後の仮定を外すと、有限オーダーにおけるイデアル論についての定理が得られ、その一部は \protect\Example{109}\protect\Example{100}Dedekind（第 3 版）にすでに証明なしで見られる。

詳しい叙述は Mathematische Annalen に掲載される予定である。

\PaperStart{27}{1925}{イデアル論における Hilbert 数}\NFolio{27}{101}
\section*{27. イデアル論における Hilbert 数}

\begin{center}
J. Ber. d. DMV 34 (1925), 101 頁
\end{center}

--- E. Noether：イデアル論における Hilbert 数。Hilbert 数とは一般に、イデアルの剰余類を数え上げることに関係する数をいう。Hilbert \protect\Example{7}自身はその「特性関数」において、多項式領域の各イデアルに対し、それぞれある限界以上で線型独立な剰余類の正確な個数を与える関数を導入した。低い次数については、Macaulay がこの関数を生成関数によって補い、Ostrowski はその生成関数を明示的に求めることができた。しかし Macaulay はさらに別種の数も与えており、それらは抽象的に定式化できるため、一般のイデアル論にとって最も本質的なものと判明した。一般の分解定理によれば、準素イデアル $\mq$ について定義すれば十分である。ここで問題となるのは、随伴素イデアル $\mpideal$ の剰余類体に関して線型独立な剰余類の個数である。これらの数は部分系に分かれ、各部分系は $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$ の既約成分の数によって与えられる。第 $i$ 部分系の要素数は、$\mq/\mpideal^i$ から $\mq/\mpideal^{i-1}$ へ至る組成列の項数によっても特徴づけられる。全体の組成列とその Hilbert 数は、準素イデアルを素イデアルの冪として表す表示――これは一般の場合、例えば代数的数体の有限オーダーでは、もはや成り立たない――に相当するものをなす。

\PaperStart{28}{1925}{群指標とイデアル論}\Example{38}\NFolio{28}{144}
\section*{28. 群指標とイデアル論}

\begin{center}
J. Ber. d. DMV 34 (1925), 144 頁
\end{center}

3. E. Noether（ゲッティンゲン）：\emph{群指標とイデアル論}

Frobenius の群指標の理論、すなわち有限群の表現論は、完全可約環である群環のイデアル論として捉えられる。したがって、完全可約環の加法的分解における同型定理が一般に展開される。直接分解不能な単純イデアルの直和としての表示は同型を除いて一意であり、同じ両側イデアルに属する分解不能片側イデアルは互いに同型である。したがって同型なイデアルを一つの類にまとめると、両側分解不能イデアルの数と同じだけの異なる分解不能イデアル類が存在する。

完全可約な超複素量の系、特に群環へ特殊化すると、分解不能イデアル類と既約表現類は互いに一意に対応する。さらに両側分解不能イデアルと指標が対応し、両側イデアルの加法的分解不能成分の数は分解不能イデアルの階数に等しい。これにより Frobenius の理論は位置づけられる。

詳しい叙述は Math. Ann. に掲載される予定である。

\PaperStart{29}{1926}{標数 p の有限線型群の不変式の有限性定理}\NFolio{29}{28}
\section*{29. 標数 $p$ の有限線型群の不変式の有限性定理}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926, 28--35 頁
\end{center}

\setcounter{footnote}{0}

\begin{center}
著者\\[0.5em]
\textbf{エミー・ネーター}（ゲッティンゲン）\\[1em]
1926 年 7 月 30 日の会合において R. Courant により提出。
\end{center}

以下で私は、線型置換の有限群の不変式に関するよく知られた有限性定理\PairedNote{\Here-p29-p28-n1}{1)}{有限性の初等的証明については E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916), 89--92 頁を参照。} が、係数領域として通常の数体の代わりに任意の体、特に標数 $p$ の体をとっても成り立つことを示す。\PairedNote{\Here-p29-p28-n2}{2)}{体論の概念については E. Steinitz, Algebraische Theorie der Körper. J. f. M. 137 (1910), 167--309 頁を参照。標数は §\,4、根体は §\,12、商体は §\,3。} ただし、群の位数が $p$ で割り切れると既知の有限性証明は失敗する。そのため、より深い算術的事実、すなわち次の、これまで標数零についてだけ知られていた基準を用いなければならない。

\emph{有限性基準}\PairedNote{\Here-p29-p28-n3}{3)}{E. Noether, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver. 32 (1923), 177--184 頁, 第 3 項, 定理 4 およびそこに挙げた文献を参照。その基準の最後の文では、誤って「$\mathfrak R$ に関する加群基底」（整な量の基本系）とあるが、「$\mathfrak R$ のある部分環に関する」とすべきである。}：体を係数にもつ多項式、より一般には有理関数からなる整域 $\mathfrak J$ が有限であるための必要十分条件は、$\mathfrak J$ の中に有限な部分環 $\mathfrak R$ が含まれ、$\mathfrak J$ が $\mathfrak R$ に代数的かつ整に依存することである。そのとき $\mathfrak R$ の任意の整基底は、$\mathfrak R$ のある部分環に関する $\mathfrak J$ の加群基底によって補われて、$\mathfrak J$ の整基底になる。

この基準は、それ自体独立の興味をもつが、有理基底の存在と、有限拡大の整な量へ移行しても約数鎖条件が保たれるという事実に基づいている。この第二の定理は、直前の \NFolio{29}{29}\protect\Example{101}Artin と v. d. Waerden のノートで、任意の標数について、ただしもとの領域にある有限性仮定を置いた上で証明された。その仮定は有限群の場合には満たされる（根環は有限拡大を表す）。有理基底の存在については、任意の体を係数領域とする場合に有効な証明を与える。これにより、上の制限の下で有限性基準を証明できる。

有限群の不変式について有限性基準が満たされることは、対称関数の原理に基づく。標数零では Galois リゾルベントの係数がすでに整基底を与えるのに対し、一般の場合にはそれらは有限性基準で要求される有限な部分環を生成するだけである。この有限な部分環の存在から、同じ推論によって「相対」不変式および「モジュラー」不変式の有限性が従う。

ここで考える不変式には、Dickson とその学派\PairedNote{\Here-p29-p29-n1}{1)}{Dickson, On Invariants and the theory of Numbers. The Madison Colloquium 1913 を参照。より新しい文献は、その後刊行された Transactions of the American Mathematical Society の諸巻にある。} によって扱われた「射影的不変式 mod $p$」が特殊な場合として含まれる。ここでは、有限性定理はモジュラー不変式については知られていたが、一般の「形式的」不変式については知られていなかった。

\subsection*{§\,1. 有限性基準}

1. \emph{有理基底の存在定理。第一の定式化：} 体 $\mathsf{P}$ を係数とする $n$ 個の不定元の有理関数の任意の系 $S$ は、\emph{有限な有理基底}をもつ。すなわち、この系の有限個の関数が存在し、系の任意の関数はそれら有限個を用いて \(\mathsf{P}\) の係数で有理的に表される。

\emph{第二の定式化：} $\mathfrak K$ \protect\Example{112}を、超越次数 $t\leqq n$ をもつ $\mathsf{P}$ と $\mathsf{P}(x_1,\ldots,x_n)$ の中間体とする。ここで $x_1,\ldots,x_n$ \protect\Example{103}は不定元を表す。$y_1,\ldots,y_t$ を $\mathfrak K$ の既約系\PairedNote{\Here-p29-p29-n2}{2)}{Steinitz に従い、代数的に独立な関数からなる系を既約という。ある系が超越次数 $t$ をもつとは、$t$ 個の元からなる既約系を少なくとも一つ含むが、それより多くの元からなる既約系を含まないことをいう。以下で用いる既約系に関する簡単な定理については Steinitz, §\,22 を参照。} とする。このとき $\mathfrak K$ は $\mathsf{P}(y_1,\ldots,y_t)$ の\emph{有限}代数拡大となる。

二つの定式化は実際には同値である。すべての中間体について有理基底の存在を証明すれば十分である。というのは、系 $S$ \NFolio{29}{30}から導かれる体はそのような中間体 $\mathfrak K$ となり、その有理基底は直ちに $S$ の有理基底を与えるからである。実際 $\mathfrak K$ の任意の元は $S$ の有限個の関数の有理結合になる。他方、第二の定式化からは、$\mathfrak K$ の任意の既約系 $y_1,\ldots,y_t$ に、$\mathfrak K$ を $\mathsf{P}(y_1,\ldots,y_t)$ の有限拡大として特徴づける有限個の関数を加えれば、そのような有理基底が得られる。逆に、第一の定式化により $\mathfrak K$ の有理基底が与えられているなら、超越次数の定義により各基底元は $\mathsf{P}(y_1,\ldots,y_t)$ に代数的に従属しなければならない。したがって $\mathfrak K$ は $\mathsf{P}(y_1,\ldots,y_t)$ の有限代数拡大として特徴づけられる。

定理は\emph{第二の定式化}で証明する。まず $\mathfrak K$ が $\mathsf{P}(x_1,\ldots,x_n)$ と同じ超越次数 $n$ をもつとする。$y_1,\ldots,y_n$ を $\mathfrak K$ の既約系、したがって $\mathsf{P}(x_1,\ldots,x_n)$ の既約系とする。$y_1,\ldots,y_n$ の超越次数が $n$ であるため、各 $x_i$ は $\mathsf{P}(y_1,\ldots,y_n)$ 上代数的である。よって $\mathsf{P}(x_1,\ldots,x_n)$、したがって中間体としての $\mathfrak K$ は、$\mathsf{P}(y_1,\ldots,y_n)$ の有限代数拡大となる。

次に $t<n$ とする。$y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ が $\mathsf{P}(x_1,\ldots,x_n)$ の既約系となるように $x$ の番号づけを選ぶ。すると $x_{t+1},\ldots,x_n$ は $\mathsf{P}(y_1,\ldots,y_t)$ に関して既約であり、代数的依存の推移律により、$\mathfrak K$ および $\mathsf{P}(y_1,\ldots,y_t)$ と $\mathfrak K$ の間の任意の中間体 $\mathfrak M$ に関しても既約である。これは、$\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$ および $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$ が、それぞれ $\mathfrak K$ および $\mathfrak M$ の純超越拡大になることを意味する。したがって $\overline{\mathfrak K}$ のうち $\mathfrak K$ に属さない任意の元は $\mathfrak K$ に関して超越的であり、同様に $\overline{\mathfrak M}$ のうち $\mathfrak M$ に属さない任意の元は $\mathfrak M$ に関して超越的である。同じく $\overline{\mathsf{P}}$ を純超越拡大 $\mathsf{P}(x_{t+1},\ldots,x_n)$ とおく。すると $y_1,\ldots,y_t$ は $\overline{\mathsf{P}}$ に関して既約である。

ここで $\overline{\mathsf{P}}$ を係数領域として基礎に置くことにより、証明はすでに済んだ場合に帰着される。$\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$\PairedNote{\Here-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ は、$\mathsf{P}$ が $\mathfrak K$ に含まれる、すなわち $\mathfrak K$ の部分体である、という意味である。} から、$\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$ が従い、ここで $\overline{\mathfrak K}$ は $\overline{\mathsf{P}}$ に関して $\overline{\mathsf{P}}(x_1,\ldots,x_t)$ と同じ超越次数 $t$ をもつ。したがって $\overline{\mathfrak K}$ は、係数領域を $\overline{\mathsf{P}}$ として、有限な有理基底、例えば $y_1,\ldots,y_t; z_1,\ldots,z_s$ をもつ。ここで $\overline{\mathfrak K}$ は $\mathfrak K$ と $\overline{\mathsf{P}}$ の合成体であるから、$z$ は $\mathfrak K$ から選べる。示すべきことは、$\mathfrak K$ が $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$ に等しいことである。いま $\mathfrak M$ は $\mathsf{P}(y_1,\ldots,y_t)$ と $\mathfrak K$ の中間体である。したがって $\mathfrak K$ の任意の元は \NFolio{29}{31}$\mathfrak M$ に関して代数的である。一方、$\overline{\mathfrak M}$ は $\overline{\mathfrak K}$ に等しく、したがって $\mathfrak K$ は $\overline{\mathfrak M}$ に含まれる。ゆえに $\mathfrak K$ は $\mathfrak M$ と $\overline{\mathfrak M}$ の中間体である。しかし $\overline{\mathfrak M}$ のうち $\mathfrak M$ に属さない任意の元は $\mathfrak M$ に関して超越的であるから、必然的に $\mathfrak K$ は $\mathfrak M$ と同一である。

\emph{系：} $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$ かつ $\mathfrak L$ が $\mathfrak K$ に関して代数的なら、$\mathfrak L$ は\emph{\(\mathfrak K\) の有限代数拡大}である。実際、$\mathfrak L$ の有理基底の各元は $\mathfrak K$ に関して代数的であるから、$\mathfrak L$ は $\mathfrak K$ の有限拡大として特徴づけられる。

2. \emph{有限性基準の証明}。条件が必要であることは明らかである。実際、$\mathfrak J$ \protect\Example{49}が有限整域なら、$\mathfrak J$ 自身を基準に現れる有限な部分環 $\mathfrak R$ とみなせる。

条件は、係数体が標数 $p$ の場合に\emph{根体 \(\mathsf{P}^{1/p}\) が係数体の有限拡大であるという仮定}\PairedNote{\Here-p29-p31-n1}{1)}{28 頁, 注 2 を参照。} の下で十分である。標数零については制限仮定は必要ない。これを証明するには、$\mathfrak J$ が $\mathfrak R$ のある部分環に関して有限な加群基底をもつことを示せばよい。

$\mathfrak K$ を $\mathfrak R$ の商体\hyperlink{\Here-p29-p31-n1}{\srcfnmark{1)}}、$\mathfrak L$ を $\mathfrak J$ の商体とする。これらの商体は、関係する環が零因子をもたないため存在する。そして $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$ が成り立つ。したがって 1. の系により、$\mathfrak L$ は $\mathfrak K$ の\emph{有限}代数拡大体となる。さらに仮定により $\mathfrak J$ の各元は $\mathfrak R$ に関して整であり、したがって $\mathfrak J$ は、$\mathfrak L$ のうち $\mathfrak R$ 上整なすべての元からなる環 $\mathfrak S$ の部分環となる。しかし $\mathfrak R$ が $\mathfrak K$ の中で整閉であるとは何も仮定していないので、有限拡大で約数鎖条件が保たれるという事実を直接用いることはできない。むしろまず、$\mathfrak R$ の中のやはり有限な部分環 $\mathfrak T$ であって、この整閉性を満たすものへ移らなければならない。

まず係数領域 $\mathsf{P}$ が無限個の元を含むと仮定する。このとき $\mathfrak R$ から既約系 $g_1(x),\ldots,g_t(x)$ を、$\mathfrak R$、したがって $\mathfrak J$ が $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$ 上整となるように選べる。すなわち、仮定により存在する $\mathfrak R$ の整基底を \NFolio{29}{32}$f_1(x),\ldots,f_k(x)$ とし、これが既約系をなさないなら、必要なら添字を付け替えたうえで、$f_k$ が満たす関係 $F(f_k;f_1,\ldots,f_{k-1})=0$ を取る。$f_1,\ldots,f_{k-1}$ を \[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\] で置き換えると、$t_i$ を不定元として選ぶ場合、$f_k$、したがって $f_1,\ldots,f_{k-1}$ も、これら新しい関数の上で整に依存する。$\mathsf{P}$ は無限個の元をもつので、この整依存性が保たれるように $t_i$ を $\mathsf{P}$ の元へ特殊化できる。整依存の推移律を用い、有限回の手順の後、求める環 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{\Here-p29-p32-n1}{1)}{Hilbert, Über die vollen Invariantensysteme, §\,1. Math. Ann. 42 (1893), 313--373 頁を参照。} に到達する。すると $\mathfrak L$ は $\mathfrak T$ の商体 $\mathsf{P}(g_1(x),\ldots,g_t(x))$ の有限拡大体となり、$\mathfrak L$ のうち $\mathfrak R$ 上整なすべての元からなる環 $\mathfrak S$ は、$\mathfrak L$ のうち $\mathfrak T$ 上整なすべての元からなる環と同一になる。

$\mathfrak T$ においては、すべてのイデアルの系について約数鎖条件が成り立ち、また $\mathfrak T$ はその商体の中で整閉である。いずれも $\mathfrak T$ が $t$ 個の不定元の多項式領域に同型だからである。さらに $\mathsf{P}^{1/p}$ が $\mathsf{P}$ に関して有限であるという仮定から、$\mathfrak T^{1/p}$ は $\mathfrak T$ に関して有限であることが従う。\PairedNote{\Here-p29-p32-n2}{2)}{序論で引用した Artin--v. d. Waerden のノートを参照。} したがって $\mathfrak S$ においては、すべての $\mathfrak T$-加群の系について約数鎖条件が成り立つ。特に、$\mathfrak T$ を含む $\mathfrak J$ の部分環としての $\mathfrak J$ は、有限な $\mathfrak T$-加群基底\hyperlink{\Here-p29-p32-n2}{\srcfnmark{2)}}をもつ。$\mathfrak S$ に対するこの有限な $\mathfrak T$-加群基底の存在は、$\mathfrak L$ が $\mathsf{P}(g_1(x),\ldots,g_t(x))$ の第一種拡大であるとき、係数領域 $\mathsf{P}$ についていかなる制限仮定もなしに成り立ち続ける。したがって特に $\mathsf{P}$ が標数零である場合には常にそうである。\PairedNote{\Here-p29-p32-n3}{3)}{例えば E. Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, §\,3. Math. Ann. 96 (1926), 26--61 頁を参照。}

$h_1(x),\ldots,h_s(x)$ を $\mathfrak J$ の $\mathfrak T$-加群基底とする。このとき、$\mathfrak J$ の任意の $f(x)$ についての表示 $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$ は（ここで $A$ は $\mathfrak T$ の元として $g$ の多項式を表す）、$g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ が求める整基底をなすことを示している。

体 $\mathsf{P}$ が有限個の元しか含まない場合、ひとつの不定元 $u$、すなわち $\mathfrak J$ に関して超越的な元を添加して得られる体 $\mathsf{P}(u)$ は無限個の元を含む。したがって環 $\mathfrak J(u)$ \protect\Example{48}は、$\mathsf{P}(u)$ を係数領域として有限な整基底をもつ。そして $\mathfrak J(u)$ は $\mathfrak J$ と $\mathsf{P}(u)$ \NFolio{29}{33}の合併環であるから、この基底は $u$ の冪で分けることにより $\mathfrak J$ から選べる。ただしこのとき $\mathfrak J$ の基底元 $g_i$ はもはや既約系をなさないであろう。したがって $\mathfrak T$ の任意の多項式 $f(x)$ は表示 $C(u)f(x)=G(u,g_i,h_i)$ をもつ。ここで $C(u)$ は $\mathsf{P}[u]$ の零でない多項式を表し、$G$ は $u,g_i,h_i$ で整となる。適当な $u$ の冪の係数を比較すると、$g_i(x)$ と $h_i(x)$ が $\mathfrak J$ の整基底を与えることがわかる。これで\emph{有限性基準は一般に証明された}。

\subsection*{§\,2. 不変式の有限性}

1. \emph{標数 \(p\) の有限線型群}とは、標数 $p$ の体 $\mathsf{P}$ を係数とする、$h$ 個の線型置換 $A_1,\ldots,A_h$（行列式は零でない）からなる群 $\mathfrak H$ をいう。ここで $A_k$ は線型置換 \[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n
\] または略して $(x^{(k)})=A_k(x)$ によって表される。したがって群 $\mathfrak H$ は、元 $x_1,\ldots,x_n$ をもつ行 $(x)$ を、元 $x_1^{(k)},\ldots,x_n^{(k)}$ をもつ行 $(x^{(k)})$ へ移す。$A_1,\ldots,A_h$ の中には恒等置換が含まれなければならないので、行 $(x)$ も行 $(x^{(k)})$ の中に含まれる。

群の\emph{整有理（絶対）不変式}とは、$x_1,\ldots,x_n$ の整有理関数で、$\mathsf{P}$ の係数をもち\PairedNote{\Here-p29-p33-n1}{1)}{これは一般性の制限ではない。標数 $p$ の体の係数をもつ任意の不変式は、不変式を定義するために $\mathsf{P}$ と共通の包摂体をもたなければならないが、$\mathsf{P}$ の係数をもつ有限個の不変式の線型結合に分解できるからである。一般の場合には、係数を $\mathsf{P}$ に関して一次独立なものを用いて表せばよい。すると不変性の性質はこれら独立な係数に関して恒等的に満たされる。}、$A_1,\ldots,A_h$ を適用しても恒等的に変わらないものをいう。したがって、行 $(x^{(k)})$ の、$\mathsf{P}$ の係数をもつすべての対称関数はこれらの不変式に属する。逆に、このような任意の不変式に対して \[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{または}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\] が成り立つ。ここから、群の位数 $h$ が標数で割り切れない場合、特に標数零の場合には、行 $(x^{(k)})$ \NFolio{29}{34}の $\mathsf{P}$ の係数をもつ対称関数が不変式全体を尽くすことが従う。これら対称関数は有限な整基底をもつので、この場合には有限性の証明が完了する。同時に、整基底は Galois リゾルベント\PairedNote{\Here-p29-p34-n1}{1)}{28 頁, 注 1 を参照。} の係数の系 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ として得られる：\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. $h$ が $p$ で割り切れる場合には、群のすべての不変式が行 $(x^{(k)})$ の対称関数である必要はない。もはや $h\cdot f(x)$ から $f(x)$ へ結論できないからである。しかし、有限個の不変式 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$、すなわち Galois リゾルベントの係数から導かれる環 $\mathfrak R$ は、すべての不変式からなる系 $\mathfrak J$ の有限な部分環をなし、$\mathfrak J$ が $\mathfrak R$ に関して有限性基準の仮定を満たすことを示せばよい。

まず一般性を失うことなく\PairedNote{\Here-p29-p34-n2}{2)}{33 頁, 注を参照。}、すべての置換係数 $a_{\mu\nu}^{(k)}$ から導かれる $\mathsf{P}$ の部分体 $\overline{\mathsf{P}}$ を係数領域として基礎に置いてよい。この体は有限個の元から導かれるので、素体に有限個の代数的または超越的な元を添加して得られる。素体は完全であるから、$\overline{\mathsf{P}}^{1/p}$ は $\overline{\mathsf{P}}$ に関して有限であることが従う。\PairedNote{\Here-p29-p34-n3}{3)}{32 頁, 注 2 を参照。}

さらに $\mathfrak J$ が $\mathfrak R$ に代数的かつ整に依存することを示さなければならない。1. により、$h$ 個の行 $x^{(k)}$ の中にはもとの $x_1,\ldots,x_n$ も現れる。したがって Galois リゾルベント $\Phi(z,u)$ は、$z=u_1x_1+\cdots+u_nx_n$ とおくと $u$ に関して恒等的に消える。各場合に、$u_i$ だけを一にし他のすべての $u$ を零に特殊化すると、関係 \[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\] が得られる。これは各 $x_i$ が $\mathfrak R$ に代数的かつ整に依存することを示す。すると同じことは $x$ の任意の多項式に対して成り立つ。特に $\mathfrak J$ は $\mathfrak R$ 上整である。これで有限性基準の仮定は満たされ、\emph{不変式の有限性が証明された}。

3. 同じ推論により、\emph{相対不変式およびモジュラー不変式の有限性}も得られることを注意しておく。多項式 $f(x)$ が群の\emph{相対不変式}であるとは、すべての \NFolio{29}{35}$f(x^{(k)})$ が $f(x)$ と $\overline{\mathsf{P}}$ の零でない量の因子だけ異なることをいう。したがって絶対不変式の系、特に $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ から導かれる環 $\mathfrak R$ は、すべての相対不変式から導かれる環の有限な部分環をなす。そして上と同様に、$\mathfrak R$ に関して有限性基準の仮定が満たされる。

多項式 $f(x)$ が群の\emph{モジュラー不変式}であるとは、$\overline{\mathsf{P}}$ の任意の特殊な値の系 $x_1=\alpha_1,\ldots,x_n=\alpha_n$ に対して $f(x)$ が $f(x^{(k)})$ に等しくなることをいう。任意の絶対不変式は同時にモジュラー不変式である。しかし $\overline{\mathsf{P}}$ が有限個の元しか含まない場合、逆は成り立たないことがある。ここでも、$G_{\alpha\alpha_1\ldots\alpha_n}(x)$ から導かれる部分環 $\mathfrak R$ に関して有限性基準の仮定は満たされる。

\PaperStart{30}{1927}{代数的数体および代数関数体におけるイデアル論の抽象的構成}\NFolio{30}{26}

\section*{30. 代数的数体および代数関数体におけるイデアル論の抽象的構成}
\noindent\emph{Math. Ann. 96 (1927), 26--61 頁}

\setcounter{footnote}{0}

\begin{center}
著者\\[0.5em]
エミー・ネーター（ゲッティンゲン）
\end{center}

\protect\Example{111}以下では、代数的数体のすべての整な量のイデアル論と一致するイデアル論をもつすべての環、すなわちそのイデアルが素イデアルの冪の積として一意に表される環の抽象的特徴づけを与える。このような環のよく知られた例には、さらに一つの不定元の代数的関数体のすべての整な量からなる環が属し、またより一般に、Kronecker \protect\Example{83}\protect\Example{28}に従って最高次元のイデアルに制限する、すなわちある商環である汎関数領域へ移るなら、複数の不定元の場合も属する。

基礎に置く可換環について、このイデアル論と完全に同値な公理は次のものである。\footnote{イデアル論の基本概念の定義については、例えば E. Noether, Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 24--66 頁（以下では Idealtheorie として引用）を参照。なお、本論文、とくに §§\,1, 4, 5 でも、最も本質的な概念を簡潔に定式化している。完全を期して、本論文の直接の目的には必要でない材料もいくらか含めた。}

\begin{description}
\item{[}I. 約数鎖条件：] 各イデアルが直前のものの真の約数であるような任意のイデアル鎖は、有限段で止まる。言い換えれば、イデアルの任意の約数鎖には、以後すべてのイデアルが等しくなる添字がある。
\item{[}II. 零イデアルと異なる任意のイデアルを法とする倍数鎖条件：] 零イデアルと異なる固定イデアルの約数だけからなり、各イデアルが直前のものの真の倍数であるような任意のイデアル鎖は、有限段で止まる。
\item{[}III.] 乗法の単位元の存在。
\item{[}IV.] 零因子をもたない環。
\item{[}V. \protect\Example{82}商体における整閉性：] \protect\Example{31}商体の元で環に関して整なものは、すべてその環に属する。
\end{description}

\NFolio{30}{27}これらの公理から、望まれるものに至るまで、次第に制限されたイデアル論を段階的に展開する。逆に、これらすべての公理が実際にそこで満たされることを示す。

約数鎖条件 I からは、私が（Idealtheorie §\,4）示したように、イデアルが、相異なる素イデアルに属する有限個の準素イデアルの最小公倍数として表されることが従う。この証明をここで簡単に想起する（§\,6）。その理由は、イデアル商の概念を用いることで簡単化できるからであり、また一つの見落としを訂正したいからでもある。元の証明は一箇所で、仮定されていない乗法単位元の存在を用いていた。\footnote{P. Urysohn がこの見落としを私に指摘してくれた。私自身による証明の変更は、ここに与える E. Artin によるものよりやや煩雑であった。彼はすでに以前この欠落を自分で埋めており、また私とは独立に、イデアル商による簡単化にも気づいていた。「簡約表示」の導入を避けるさらなる簡単化は、W. Krull, Algebraische Theorie der Ringe III, Math. Ann. 92 (1924), 181--213 頁, 定理 I の関連する問題から取った。}

倍数鎖条件の仮定は（§\,7）、零イデアルと異なる任意のイデアルを法とする剰余類環において、素イデアルが、全元を含む単位イデアルを除いて、真の約数をもたないという効果をもつ。従って、これらのイデアルの準素成分は、単位イデアルに属するものを除いて一意に定まる。やや弱い形ではこの結果はすでに Masazo Sono に見られる。\footnote{On the Reduction of Ideals. Memoirs of the College of Science, Kyoto University, Series A, 7 (1924), 191--204 頁。} 彼の、剰余類環に組成列が存在するという仮定は、この環における「二重鎖条件」と同値であることを末尾（§\,10）で簡単に示す。二重鎖条件とは、零イデアルと異なるイデアルへの制限なしに、約数鎖条件と倍数鎖条件の双方が成り立つことをいう。

さらに公理 III、すなわち単位元の存在が満たされるなら、単位イデアルは随伴素イデアルとして現れない。従って準素成分は一意に定まり、互いに二つずつ互いに素であり、その最小公倍数は積に等しい。公理 I, II, III は代数的数体のすべての有限オーダーに対して成り立つ。すでに Dedekind（Dirichlet--Dedekind, Zahlentheorie, 第 3 版, 第 11 補遺, §\,172）は、証明を完全には詳述しないまま、イデアルを二つずつ互いに素な同種のイデアル（準素成分）の積として一意に表すことを述べていた。

仮定 IV、すなわち零因子がないことからは、零イデアルでも単位イデアルでもないイデアルの異なる冪はすべて相異なること、\par および商体が存在することが従う。最後に、商体における整閉性の公理 \NFolio{30}{28}V も満たされるなら、IV により一意に定まる準素イデアルは素イデアルの冪となり、通常の因数分解定理が得られる（§\,8）。この最後の証明は、Dedekind が数体の場合に（第 3 版, §\,172）すでに整閉性から引き出した帰結に基づく。すなわち、真に分数的な元は、分子の二乗さえ分母で割り切れないように、整な元の商として表せるという帰結である。後の叙述では、この帰結は同じく整閉性の帰結として、はるかに見通しの悪い一般化 Gauss 定理、あるいはそれよりやや強い対応する加群定理によって置き換えられる。これらはいずれも基底元を前提として適用される定理であるが、ここではイデアルそのものを直接扱う。

逆方向（§\,9）では、公理 V 以外の公理はほとんど直接に従う。V は、真に分数的な元が、分子のいかなる冪も分母で割り切れないように常に表されるという証明から従い、これはもともと V から導かれた帰結を強めるものである。この証明が成功するのは、イデアル表示から通常の帰結を引き出した後に限られる。すなわち、固定イデアルを法とする主イデアルによる表示と、分数イデアルの理論、つまり体におけるイデアル商の理論である。素イデアルの冪による表示から整閉性が従うことは \protect\Example{41}Dedekind にもすでに知られていた。第 3 版 §\,172, 522 頁下部の注記がそれを示している。

公理 I から V は、一般には異なる四つの分解、すなわち二つずつ互いに素な最小イデアルへの分解、互いに相対的に素なイデアルへの分解、最大準素成分への分解、既約イデアルへの分解が一致することを含意する。逆に、この一致と公理 I--IV から整閉性が従う。零因子をもつ環では、残りの公理を満たしても、V を商環における整閉性として定義した場合でさえ、必ずしもこれらの分解が一致するとは限らない。有限オーダーのあるイデアルを法とする剰余類環の例がこれを示す（§\,9）。

§\,1 では、環に関して整な量の理論を、整閉性から Dedekind が得た帰結まで概観する。§\,2 \NFolio{30}{29}では、鎖条件が、その環を係数および乗数領域とする線型形式からなる加群へどのように移されるかを示す。\footnote{この形の加群定理は Prüfer（Neue Begründung der algebraischen Zahlentheorie, §\,2, Math. Ann. 94 (1924), 198--243 頁）によるもので、基底定理を移す通常の方法より見通しがよい。} そこから（§\,3）、（第一種の）代数的拡大体の整な量へ移ると、公理 I から IV は任意のオーダーについて保たれ、すべての整な量からなるオーダーでは V も成り立つ、という結論を得る。この事実は、もちろん代数的数体では周知であるが、冒頭で述べた関数体を従属させることを可能にする。特に、複数の不定元の整係数多項式から導かれる汎関数領域が公理を満たすことの簡単な証明により、Kronecker のイデアル論も完全に位置づけられる。\footnote{違いは判別式定理にだけ現れる。素数を法とする汎関数領域の剰余類環が不完全体になり、従って第二種拡大が起こり得るからである。}

後で展開されるイデアル論は、分類だけに用いられる §§\,2, 3 を前提としない。§\,4 と §\,5 では、公理 I から V に依存しない基礎を与える。これにより、理論のどの部分が有限性仮定に依存しないかが、元の基礎づけよりも鋭く浮き出る。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 1.\par}
\vspace{0.35em}
{\bfseries\large 整な量の理論。\par}
\end{center}\nopagebreak[4]

可換環\footnote{よく知られているように、環は、集合上に等号関係が与えられ、さらに二つの演算、加法と乗法が与えられて通常の法則を満たすとき定義される。加法は結合的・可換的で一意に可逆であり、乗法は結合的で、環が可換であるときは可換的であり、加法に関して分配的である。\par 基礎となる等号の定義が集合論的同一性でない場合には、すべての部分系で同じ等号の定義が保たれるように、その部分系（部分環、加群、イデアル）は任意の元とともにそれに等しいすべての元を含まなければならない。同様に、すべての拡大では新しい等号の定義が古いものを含むと仮定しなければならない。\par 「有限個の元」「一意の対応」などのすべての概念は、この等号定義の意味で理解される。例えば「一つだけの元がある」とは、等号を除いて一つだけであることを意味する。なお、等しい元を一つの類にまとめ、これらの類を新しい元として導入することで、等号から集合論的同一性へ常に移れる。\par ここに述べた等号定義に関する注意は R. Hölzer による。} $\mT$ が与えられているとする。これは\emph{零因子をもたず}、\emph{乗法の単位元 $e$} をもつ（公理 III, IV）。$\mT$ の中には、単位元を含む固定された\emph{部分環} $\mR$ \NFolio{30}{30}が区別されている。加群、オーダー、整という概念は、常にこの固定環 $\mR$ に関するものとし、後には簡単のため記号から省く。\footnote{整な量の理論は、零因子を許しても、それに代えて $\mR$ における約数鎖条件を仮定すれば有効であり、§\,2 によりこの仮定は補題の証明も可能にする。この形の整な量の理論は後で使わないので、注で指摘するにとどめる。ここで問題となる定義はすべて、零因子が存在しても有効である。その多くは、よく知られ容易に見られるように、さらに弱い仮定しか必要としない。保たれないのは Dedekind の「数は包絡をもつとき整である」という定式化である。零因子があると、二つの有限加群の商が有限であるとは限らないからである。したがってここではオーダーを加群商としてでなく直接定義する。} $\mR$ の元はラテン文字で、$\mT$ の一般の元はギリシア文字で表す。

1. $\mT$ の元からなる系 $\mM$ は、通常どおり、二つの元 $\alpha$ と $\beta$ とともにその差を含み、$\alpha$ とともに $r\alpha$ も含むとき、\emph{$\mR$-加群}、略して\emph{加群}と呼ばれる。ただし $r$ は $\mR$ の任意の元である。$\mM$ の各元が $\mN$ にも含まれるとき、$\mM$ は $\mN$ で割り切れるといい、$
        \mM\equiv 0(\mN)
$ と表し、$\mM$ を倍数、$\mN$ を約数と呼ぶ。$\mR$-加群で、そのすべての元が $\mR$ に属するものを $\mR$ の\emph{イデアル}と呼ぶ。

明らかに、$\mT$ の任意個の加群の共通部分、すなわち最小公倍数 $[\ldots\mM_i\ldots]$ は再び加群である。$\mT$ 自身も加群である。したがって $\mT$ の元からなる任意の系 $\Sigma$ から\emph{導かれる加群}は、$\Sigma$ を含むすべての加群の共通部分として一意に存在する。任意の加群系の和、すなわち最大公約数 $(\ldots\mM_i\ldots)$ は、それらの和集合から導かれる加群である。二つの加群の積 $\mM\mN$ は、$\mu$ が $\mM$ のすべての元を、$\nu$ が $\mN$ のすべての元を走るときの元 $\mu\nu$ から導かれる加群として定義される。従って積は、環の元について成り立つため、結合律と可換律を満たす。さらに $\mT$ における分配律から、加群についても分配律 $
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots)
$ が従う。まさに $\mT$ におけるこの法則によって、両辺はいずれもすべての元 $\mu_i\alpha$ から導かれる加群だからである。

$\mR$ 自身が加群であるから、$\mR$ が乗数領域であるという条件は $\mR\mM\equiv0(\mM)$ と表せる。仮定により $\mR$ は単位元を含むので、$\mM\equiv0(\mR\mM)$ も成り立ち、従って $\mM=\mR\mM$ である。

加群 $\mM$ は、$\mM$ を導く、\emph{有限}個の元からなる系 $\Sigma$ が少なくとも一つ存在するとき\emph{有限}と呼ばれる。$\Sigma$ の元 $\mu_1,\ldots,\mu_r$ は $
        \mM=(\mu_1,\ldots,\mu_r)
$ \NFolio{30}{31}の加群基底と呼ばれる。二つ、従って有限個の有限加群の和および積は再び有限である。それぞれ基底元の和集合、あるいは基底元の積から導かれるからである。後者の主張は、$\mM$ のすべての元 $\mu$ が基底によって $r_1\mu_1+\ldots+r_k\mu_k$ と表されること、\footnote{$\mR$ が単位元を含まない場合、基底表示は $r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$ の形になる。ここで整数 $n$ は環の元ではなく、反復加法または反復減法を表す記号である。} および $\mT$ における乗法の可換律から従う。この二つはいずれもここで初めて用いられる。

2. $\mT$ の中にある $\mR$ の拡大環、すなわち $\mR$ のすべての元を含む環を\emph{$\mR$-オーダー}、略して\emph{オーダー}と呼ぶ。$\mT$ における任意個のオーダーの共通部分は再びオーダーであり、$\mT$ もまたオーダーである。したがって $\mT$ の元からなる任意の系 $\Sigma$ から導かれるオーダーは一意に存在する。オーダーの和および積は加群の場合と同様に定義され、特に任意のオーダーについて $\mO^2=\mO$ である。

すべてのオーダーは同時に $\mR$-加群である。オーダーは有限加群であるとき有限と呼ばれる。和と積は加群の和と積を作ることで得られるので、1 により有限オーダーの和と積は再び有限オーダーである。さらに次の\emph{推移律}が成り立つ。$\mA$ が有限 $\mR$-オーダーで、$\mB$ が有限 $\mA$-オーダーなら、$\mB$ は有限 $\mR$-オーダーでもある。実際、$\mB$ は同時に $\mR$-オーダーであり、従って $\mR$-加群である。$\alpha_1,\ldots,\alpha_r$ が $\mR$ に関する $\mA$ の加群基底で、$\beta_1,\ldots,\beta_s$ が $\mA$ に関する $\mB$ の加群基底なら、積 $\alpha_i\beta_k$ は明らかに $\mR$ に関する $\mB$ の加群基底をなす。

3. $\mT$ の元 $\alpha$ は、\emph{$\alpha$ から導かれるオーダー $\mR_\alpha$ が有限}であるとき、$\mR$ \emph{に関して整}、略して\emph{整}と呼ばれる。言い換えれば、加群の約数鎖 $
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
$ が有限段で止まり、$\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$ となるときである。この定義には、4. で用いる\emph{第二の定式化}もある。$\mT$ の元 $\alpha$ は、零加群と異なる主加群 $\mC$（すなわち、$\mC$ は\emph{一つの}元 $\gamma\ne0$ から導かれる）が少なくとも一つ存在し、オーダー $\mR_\alpha$ と $\mC$ の積が有限加群であるとき、\emph{整}と呼ばれる。言い換えれば、加群鎖 $\mC\mA_\mu$ が有限段で止まることである。\footnote{$\mR$ に零因子を許す場合には、正則な主加群の存在を要求しなければならない。すなわち $\gamma$ は零因子でない正則元であると仮定しなければならず、零因子のない環ではこれは単に $\gamma\ne0$ である。}

最後に、この定義は\emph{通常の定式化}とも同一である。$\mT$ の元 $\alpha$ は、少なくとも一つの方程式 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ （ただし、$r$ は $\mR$ の元である）を満たすとき整と呼ばれる。

これらの定義は実際に同一である。$\mR_\alpha$ は $\alpha$ \NFolio{30}{32}のすべての冪から導かれる加群と一致するから、$\mR_\alpha$ が有限であるとき、その冪の中から常に加群基底を選ぶことができる。そのような基底が、例えば $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$ で与えられるなら、これは $\mA_\mu$ の鎖が $\mA_n$ で停止することを意味する。逆に $\mA_n=\mA_{n+\nu}\ldots$ はこの基底を与える。さらに $\mA_\mu$ の鎖の停止は、方程式 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ の成立とも同一である。$\mR_\alpha$ が有限であれば $\mC\mR_\alpha$ も有限であり、従って鎖 $\mC\mA_\mu$ は停止する。逆に $\mC\mR_\alpha$ の有限性、したがって $\mC\mA_\mu$ の停止から、$\mA_\mu$ も停止し、従って $\mR_\alpha$ が有限であることが従う。実際、$\mC$ は零加群と異なる主加群であると仮定されているので、$\mC\mA_n=\mC\mA_{n+\nu}$ は $\mA_n=\mA_{n+\nu}$ も与える。

整な量の環性と整依存の推移律は、次の補題に基づく。

\medskip
\emph{補題。} \emph{$\mS$ を $\mT$ の有限オーダーとし、$\alpha$ を $\mS$ の任意の元とする。このとき $\alpha$ から導かれるオーダー $\mR_\alpha$ は有限である。言い換えれば、有限オーダーのすべての元は整である。}

証明は通常の議論による。$\sigma_1,\ldots,\sigma_n$ を $\mS$ の加群基底とする。環性により、$\alpha\sigma_i$ も $\mS$ に属する。従って $
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n
$ したがって $
        \left|r_{ik}-\alpha e_{ik}\right|=0
$ である。ただし $i\ne k$ なら $e_{ik}=0$、$e_{ii}=e$ である。これにより $\alpha$ が整であることが示される。行列式の消滅には、$\mT$、従って $\mS$ が零因子をもたないという仮定を用いる。\footnote{$\mR$ に約数鎖条件を仮定しつつ零因子を許す場合、この補題は §\,2 の加群定理から直ちに従う。その定理によれば鎖条件は $\mS$ からなる加群へ移る。この証明も、数体については Dedekind（第 4 版, §\,173, III）に由来し、文献における鎖条件の最初の応用である。4. の下で与える帰結では、Dedekind はその代わりに、代数的数体におけるイデアルを法とする剰余類の数が有限であるという、より特殊な事実をなお用いている。}

\emph{$\mT$ におけるすべての整な量からなる系 $\mS$ はオーダーをなす。} $\mS$ は $\mR$ を含む。なぜなら、$\mR$ が単位元を基底とする有限 $\mR$-加群をなすので、$\mR$ の元は整だからである。また $\mS$ は環性ももつ。任意の二つの整な量 $\alpha,\beta$ から導かれるオーダー $\mR_{\alpha,\beta}$ は積 $\mR_\alpha\cdot\mR_\beta$ に等しく、したがって有限だからである。ゆえに補題により、$\alpha\pm\beta$ と $\alpha\beta$ は有限オーダーの元として整である。

\medskip
\emph{整依存の推移律：} $\mS$ が整な量からなるオーダーであるなら、$\mT$ の\emph{$\mS$ に関して整な元}はすべて $\mR$ \emph{に関しても整}である。定義により $\alpha$ は方程式 $
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0
$ を満たし、従って $\sigma_1,\ldots,\sigma_m$ から導かれるオーダー $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$ に関しても整である。このオーダーは積 \NFolio{30}{33}$\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$ として有限である。2. で与えた推移律により、$\alpha$ から導かれる有限 $\overline{\mS}$-オーダー $\overline{\mS}_\alpha$ は従って有限 $\mR$-オーダーでもあり、$\alpha$ は有限オーダーの元として補題により整である。

4. 環 $\mR$ は、$\mT$ の、$\mR$ に関して整なすべての元が $\mR$ に属するとき、\emph{$\mT$ において整閉}であると呼ばれる。従って、3. の整な量の定義の第二の定式化によれば、$\mT$ の元 $\alpha$ が $\mR$ に属するための必要十分条件は、零加群と異なる主加群 $\mC$ が少なくとも一つ存在して $\mC\cdot\mR_\alpha$ が有限加群となることである。\footnote{$\mR$ に零因子を許す場合、$\mC$ は再び正則主加群と仮定しなければならない。同様に、帰結 I の元 $c$ も正則と仮定しなければならない。}

整閉環の概念から Dedekind（第 3 版, §\,172）は、これをイデアル論に用いることを可能にする二つの重要な帰結を引き出した。

\medskip
\emph{Dedekind の帰結 I。} \emph{$\mR$ が $\mT$ において整閉であり、さらにもう一つの仮定として、$\mR$ でイデアルの約数鎖条件（公理 I）が成り立つとする。$\beta$ が $\mT$ の整でない元で、$c\ne0$ が $\mR$ の元なら、指数 $\sigma\geqq0$ が存在し、元の列 $
        c,\;c\beta,\ldots,c\beta^r,\ldots
$ において $c,\ldots,c\beta^\sigma$ は整であり、残りはすべて整でない。}

もしすべての元 $c\beta^r$ が整であれば、$\mR$ の整閉性によりそれらは $\mR$ に属する。$\mC$ を $c$ から導かれる加群、$\mB_r$ を $\beta^0,\ldots,\beta^{r-1}$ から導かれる加群とすると、加群鎖 $\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$ はイデアル鎖 $\mc_1,\ldots,\mc_r,\ldots,$ となる。ただし $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$ これは仮定により停止するが、そのとき仮定に反して $\mR_\beta$ は有限となり、$\beta$ は整となる。従って、元 $c\beta^r$ のいくつかは非整である。さらに、一つの非整元があれば、それ以後のすべての元は非整である。実際、$c\beta^\tau$ が整、従って $\mR$ に属するなら、$c\beta^\varrho$ に対して元 $\varrho<\tau$ は $
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
$ を満たし、従って整である。ゆえに、$c\beta^{\sigma+1}$ が最初の非整元であれば、$c$ は整であるから $\sigma\geqq0$ となり、これが求める指数である。

拡大環 $\mT$ を $\mR$ の商体、すなわちすべての元の対を添加して得られる体\footnote{
Steinitz のよく知られた定式化、J. f. M. 137 において。$\mR$ に零因子を許す場合には、分母が $\mR$ の正則元である商対すべてを添加して、商体の代わりに商環を用いなければならない。この場合、\emph{Dedekind の帰結 II はもはや成り立たない}。$n$ は一般に正則元ではないからである。} に特殊化すると、次が得られる。

\medskip
\emph{Dedekind の帰結 II。} \emph{$\mR$ がその商体 $\mK$ の中で整閉であり、$\mR$ でイデアルの約数鎖条件が成り立つとする。$\beta$ が $\mK$ の整でない元なら、$\beta$ は $\mR$ の元の商 $
        \beta=m/n
$ として表され、しかも $m^2/n$ も整でないようにできる。}

$\beta=b/c$ \NFolio{30}{34}と置き、$c\ne0$ とする。このとき列 $c,c\beta=b,c\beta^2\ldots$ の最初の二つの元は確かに整であるから、帰結 I の指数を $\sigma$ とすれば $\sigma\geqq1$ である。そこで $m=c\beta^\sigma$、$n=c\beta^{\sigma-1}$ と置けば（$\sigma\geqq1$ であるから、これらはこの列の整な量である）、$m/n=\beta$ と $m^2/n=c\beta^{\sigma+1}$ はともに整でない。

\emph{整閉性の推移律}は次の形をとる。$\mR$ を $\mT$ の任意の環とし、$\mS$ で $\mR$ に関して整な $\mT$ のすべての量の系を表すとき、$\mS$ は $\mS$ に関して整な $\mT$ のすべての量からもなる。実際、$\mS$ に関して整な量はすべて、3. の推移律により $\mR$ に関しても整であり、従って $\mS$ に属する。

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 2.\par}\vspace{0.35em}{\bfseries\large 有限加群領域における鎖条件。\par}\end{center}\nopagebreak[4]

鎖条件を移す加群定理は、ここでの応用では拡大環の加群についてだけ現れる。証明は一般の加群領域の場合でも同じであるから、そのような領域を出発点とする。

元 $\alpha,\beta\ldots$ からなる系 $\mathsf{M}$ を\emph{環 $\mR$ に関する加群領域}と呼ぶのは、$\mathsf{M}$ に、結果が $\mathsf{M}$ の元として一意に定まる二つの演算、すなわち元の加法的結合と $\mR$ の元による乗法とが与えられ、$\mathsf{M}$ が加法について Abel 群をなし、乗法については結合律が満たされ、かつ分配律が二つの形で成り立つときである。\footnote{Idealtheorie, §\,9 を参照。}

加群領域については、§\,1, 1. で与えた加群定義のうち、乗法に関係しないものはすべて明らかに有効である。特に、$\mathsf{M}$ は、$\mathsf{M}$ の有限個の元 $\xi_1,\ldots,\xi_k$ が存在して、$\mathsf{M}$ が $\xi_1,\ldots,\xi_k$ から導かれる加群、従って $\mR$ に単位元が存在する場合にはすべての線型形式 $r_1\xi_1+\ldots+r_k\xi_k$ の系に、そうでない場合にはそれらの線型形式にさらに追加項 $n_\lambda\xi_\lambda$ を加えたものの系（注 $^{8)}$ を参照）に等しいとき、\emph{有限加群領域}と呼ばれる。

\medskip
\emph{加群定理。} \emph{$\mathsf{M}$ を、単位元をもつ可換環 $\mR$ に関する有限加群領域とし、$\mR$ においてイデアルに対する約数鎖条件、または倍数鎖条件が成り立つとする。このとき $\mathsf{M}$ では、加群に対する約数鎖条件、または倍数鎖条件が成り立つ。}

証明は、$\mathsf{M}$ \NFolio{30}{35}の各加群に対して $\mR$ の有限個のイデアルからなる系を一意に対応させ、加群の真の約数または真の倍数に対して、そのたびに少なくとも一つの真の約数または倍数であるイデアルが対応するようにすることに基づく。

$\mathsf{M}$ の元が\emph{長さ $i$ をもつ}とは、それが少なくとも一つの仕方で $\xi_1,\ldots,\xi_i$ の線型形式として書けるが、$\xi_1,\ldots,\xi_{i-1}$ の線型形式としては表されないことをいう。$\mathsf{M}$ の任意の加群 $\mA$ に、$\mR$ の $k$ 個のイデアル $\mathfrak a_1,\ldots,\mathfrak a_k$ を割り当てる。$\mA_i$ を $\mA$ のうち長さ $\leqq i$ のすべての元からなる加群とし、$\mathfrak a_i$ を $\mA_i$ における $\xi_i$ のすべての係数の系とする。まず次を得る。$\mB$ が $\mA$ の\emph{真の約数}であり、$\mathfrak b_1,\ldots,\mathfrak b_k$ が $\mB$ に対応するイデアルであるなら、$\mathfrak b$ の中には対応する $\mathfrak a$ の\emph{真の約数}が少なくとも一つある。$\mA\equiv0(\mB)$ から $\mA_\lambda\equiv0(\mB_\lambda)$、従って $\lambda=1,2,\ldots,k$ に対して $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$ が従う。仮定により $\mB$ には $\mA$ に含まれない元があり、その中には最小の長さ $i$ をもつものがある。このとき $\mathfrak b_i$ は $\mathfrak a_i$ の真の約数である。実際、$
        \beta=b_1\xi_1+\ldots+b_i\xi_i
$ が $\mB$ におけるそのような最小長の元なら、$b_i\equiv0(\mathfrak b_i)$ だが $\not\equiv0(\mathfrak a_i)$ である。もし $b_i\equiv0(\mathfrak a_i)$ なら、元 $
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA)
$ が存在し、従って $\beta-\alpha\equiv0(\mB)$、$\not\equiv0(\mA)$ で、$\beta$ より長さの短い元が存在することになる。

いま約数鎖または倍数鎖 $
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
$ が与えられ、対応する鎖条件が $\mR$ で成り立つと仮定する。$\mA_r$ に割り当てられたイデアルを $\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ とすれば、各 $\lambda=1,\ldots,k$ について列 $
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots
$ は約数鎖または倍数鎖である。したがって仮定により、すべての $\lambda$ について $\mathfrak a_{\mu\lambda}$ が以後のすべてのイデアルと等しくなる添字 $\mu$ が存在する。すると、いま証明したことにより、加群 $\mA_\mu$ は以後のすべての加群と等しい。こうして\emph{鎖条件は移される}。

これから直ちに次が得られる。

\medskip
\emph{加群定理の系。} \emph{$\mR$ において、零イデアルと異なる任意のイデアルを法として倍数鎖条件が成り立つなら、$\mathsf{M}$ では、割り当てられたイデアル $\mathfrak c_1,\ldots,\mathfrak c_k$ がすべて零イデアルと異なる任意の加群 $\mC$ を法として倍数鎖条件が成り立つ。}
\par これらの仮定の下で、倍数鎖 $\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ が有限段で止まるからである。

\medskip
\emph{補足。} $\mR$ が単位元をもたない環である場合にも、約数鎖条件と、零イデアルと異なるイデアルを法とする倍数鎖条件とが移される。すなわち、$\mA$ の代わりに、形 $
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k}
$ のすべての元からなる系 $\overline{\mA}$ を考える。この系は、$\xi_{k+\lambda}$ を $\xi_\lambda$ で置き換えると再び $\mA$ \NFolio{30}{36}へ移る。この $\overline{\mA}$ に、上と対応して $2k$ 個のイデアル $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$ を割り当てることができる。ここで $\mathfrak a_\lambda$ は $\mR$ のイデアルであり、$\mathfrak n_\lambda$ は有理整数のイデアルである。$\mathfrak n_\lambda$ については、約数鎖条件と任意の非零イデアルを法とする倍数鎖条件の双方が満たされるので、約数鎖条件の証明は $\overline{\mA}$ に対して、従って $\mA$ に対しても有効である。しかし倍数鎖条件については、$\mC$ あるいは $\overline{\mC}$ に割り当てられる $2k$ 個のイデアルがすべて零イデアルと異なることを要求しなければならない。

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 3.\par}\vspace{0.35em}{\bfseries\large 有限拡大体への移行。\par}\end{center}\nopagebreak[4]

数体と関数体の位置づけのためには、序で定式化した公理 I から V が、有限拡大体へ移る際にどのように移されるかを示さなければならない。

1. \emph{$\mR$ において、公理 II、すなわち倍数鎖条件を除くすべての公理 I から V が満たされているとする。$\mK$ を $\mR$ の商体とし、$\mL$ を $\mK$ 上の第一種有限拡大体とする。\footnote{Steinitz に従い、代数的拡大体は、そのすべての元が、適当な拡大体で相異なる線型因子に分解する素関数の零点であるとき、「第一種」と呼ばれる。} このとき、$\mR$ に関して整な $\mL$ のすべての元からなる系 $\mS$ では同じ公理が満たされ、$\mS$ の任意のオーダーでも整閉性を除くすべての公理がなお満たされる。}

§\,1, 3 により、$\mS$ は公理 III, IV、すなわち単位元の存在と零因子の不存在を満たす環をなす。§\,1, 4 の結論により、$\mS$ \protect\Example{30}は $\mL$ において整閉である。同時に、$\mL$ は $\mS$ の商体になる。$\mL$ の任意の元は、$\mR$ の適当な元を掛けることで $\mS$ の元に移されるからである。したがって公理 V は満たされる。

I の証明はよく知られた議論に従う。第一種拡大として、$\mL$ は $\mK$ に一つの元 $\alpha$ を添加して得られ、これは上により $\mR$ に関して整と仮定できる。$\alpha$ のほか、$\mK$ に関する $\mL$ の Galois 体に含まれる共役量 $\alpha',\alpha'',\ldots$ も整である。したがってそれらの差の積も、その差の積の二乗 $D$ も整である。$\alpha,\alpha',\ldots$ はすべて異なるので、$D$ は $\mK$ の零でない量であり、したがって $\mK$ における $\mR$ の整閉性により $\mR$ の量である。通常の議論により、$\mR$ は整閉であるから、$\mS$ は元 $\xi_i=\alpha^i/D$ によって生成される有限 $\mR$-加群領域 $\mathsf{M}$ に含まれる。このためには、$\mS$ の元を $\xi_i$ によって表した表示において、共役元へ移り、得られた線型方程式系を表示の係数について解けばよい。§\,2 の加群定理により、$\mathsf{M}$ のすべての \NFolio{30}{37}$\mR$-加群について約数鎖条件が成り立ち、特に $\mS$ のすべてのイデアルについて成り立つ。$\mS$ の任意のオーダーのイデアルについても同様に約数鎖条件が成り立つ。ここでも $\mathsf{M}$ の中の $\mR$-加群を扱っているからである。さらに任意のオーダーについて、公理 III と IV は満たされる。

2. \emph{$\mR$ においてすべての公理 I から V が満たされるなら、$\mS$ においても同じことが成り立つ。$\mS$ の任意のオーダーでも、整閉性を除いてすべての公理がなお成り立つ。}

1 を踏まえれば、証明すべきは公理 II だけである。§\,2 の加群定理の系により、次を示せば十分である。$\mS$ の非零イデアルを $\mathsf{M}$ の中の $\mR$-加群 $\mC$ と見たとき、$\mC$ に対応する $\mR$ のイデアル $\mc_i$ はすべて零イデアルと異なる。いま $\mC$ は、$\mK$ 上で $\mathsf{M}$ と同じ有限線型階数をもつ。任意の元 $\gamma$ とともに、$\mC$ は $\gamma\alpha^i$ も含むからである。従って各 $\xi_i$ について、$c_i\xi_i$ が $\mC$ に属するような $\mR$ の元 $c_i\ne0$ が存在する。$\xi_i$ による表示の一意性により、ここで添字は体の次数より小さい値だけを走るものとするが、$c_i$ は $\mc_i$ に属し、従ってこれは零イデアルと異なる。この議論は $\mathsf{M}$ と同じ階数のすべてのオーダーに対して有効である。階数の小さいオーダーについてはその商体へ移る。この商体は $\mK$ と $\mL$ の間の中間体としてやはり第一種であり、$\mK$ 上の次数はオーダーの線型階数と一致する。従って同じ議論が保たれる。最後に、$\mS$ と異なる $\mS$ のオーダーは決して整閉ではないことを注意しておく。どのオーダーも $\mR$ を含むので、整閉性はそのオーダーに $\mS$ を含むことを強制するからである。

数体と関数体を従属させるには、したがって基礎領域、すなわち有理整数、一つの不定元の多項式、および複数の不定元の多項式の汎関数領域について、公理 I から V を検証すれば十分である。

3. \emph{有理整数の環 $\mR$、または体係数の一変数多項式の環については、公理 I から V が満たされる。} ここで I と II は、非零数または一変数の非零多項式を法とすると、剰余類が有限個、または線型独立な剰余類が有限個しかないという事実からも、またすべてのイデアルが主イデアルであるという事実からも従う。このことから、イデアルの素イデアル冪の積としての一意分解が従い、従って非零イデアルは有限個のイデアルによってしか割り切れない。公理 \NFolio{30}{38}III と IV は明らかに満たされ、後者は等号の定義の帰結である。整閉性 V は、$\mR$ の元が単元、すなわち 1 の約数を除いて分解不能な元へ一意に分解されることから従う。$\mR$ に含まれない商体の任意の元は、$\mR$ の二つの互いに素な元の商として書ける。従って分子のいかなる冪も分母で割り切れない。このような元は、$\mR$ に関して整であることを特徴づける方程式を満たし得ない。

4. \emph{いま $\mR$ を、体係数または有理整数係数の複数不定元の全多項式の環とする。} このとき公理 III, IV, V は 3 と同様に満たされる。ここでも元の分解不能な元への分解は単元を除いて一意だからである。約数鎖条件 I は、イデアル基底の存在に関する Hilbert の定理の直接の帰結であるが、倍数鎖条件 II はここでは成り立たない。

しかし、\emph{汎関数領域}へ移る、すなわち最高次元のイデアルに制限することによって、公理 II の有効性も得ることができる。その場合、I の有効性も Hilbert の定理を用いずに 3 と同様に証明できる。実際、$\mR$ に不定元 $u$ を添加し、\emph{$\mR$ を係数とする $u$ の全多項式の環 $\mR^*$} を考える。等号は係数ごとに定義される。通常どおり、$\mR^*$ の多項式は、その係数の最大公約数（イデアルの意味での約数ではなく $\mR$ の多項式の意味での約数）が $\mR$ の単元であるとき、（$\mR$ に関して）原始的と呼ぶ。このとき $\mR^*$ のすべての多項式は、$\mR$ の元と $\mR^*$ の原始多項式の積であり、$\mR^*$ の原始多項式の積は再び原始的である。

\emph{従って、$\mR^*$ の商体の元のうち、分母が $\mR^*$ の原始多項式であるもの全体は一つの環、すなわち $\mR$ の汎関数領域 $\mF$ をなす。} この汎関数領域 $\mF$ では、単元はちょうど、分子と分母がともに $\mR^*$ の原始多項式である元である。従って $\mF$ の各元は、$\mR$ の元と $\mF$ の単元の積として一意に表される。ゆえに $\mR$ の元に対する因数分解定理は $\mF$ の元へ移る。従って $\mF$ では、公理 III と IV に加えて、公理 V も 3 と同様に満たされる。

さらに $\mF$ ではすべてのイデアルが\emph{主イデアル}である。なぜなら、イデアルは $\mF$ の任意の元とともに、それに単元を掛けて得られる $\mR$ の元も含み、また $\mR$ の任意の二つの元とともにその最大公約数も含むからである。実際、$f(x)=t(x)\overline f(x)$ および $g(x)=t(x)\overline g(x)$ とすれば、イデアルは \NFolio{30}{39}$t(x)(\overline f(x)+u\overline g(x))$ も含み、$\overline f$ と $\overline g$ が互いに素でその線型結合が従って単元であるなら、$t(x)$ も含む。したがって、イデアルの任意の元 $f(x)$ から始めて、もしイデアルの中にそれで割り切れない元 $g(x)$ があれば、最大公約数 $t(x)$ もイデアルに属し、$f(x)$ の真の約数である。この操作を有限回繰り返すとイデアルの基底元に到達し、そのイデアルが主イデアルであることが分かる。従って $\mF$ では、$\mR$ の元の因数分解に対応して、イデアルの素イデアル冪の積としての一意分解が成り立つ。3 と同様に、公理 I と II が満たされることが従う。ここで考慮すべき $\mF$ の商体の拡大体は、$\mS$ の元を添加して生成できるものだけである。\footnote{これらの拡大体において $\mF$ に関して整な量の系は、$\mR$ から $\mF$ へ移ったのと同じように、$\mS$ から対応する汎関数領域へ移ることによっても得られる。例えば J. König, Algebraische Größen, Leipzig 1903, 468/69 頁を参照。} 1 と 2 を考慮すれば、\emph{数体および関数体について公理 I から V の有効性が確立される}。

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 4.\par}\vspace{0.35em}{\bfseries\large 同型定理。直和。\par}\end{center}\nopagebreak[4]

以下では、環性または加群性だけを仮定し、それ以外の公理は前提としない。

1. $\mathsf{M}$ と $\overline{\mathsf{M}}$ が $\mR$ に関する加群領域（§\,2）であるとき、$\mathsf{M}$ が $\overline{\mathsf{M}}$ に\emph{準同型}（より正確には\emph{加群準同型}）である（$\mathsf{M}\sim\overline{\mathsf{M}}$）とは、$\mathsf{M}$ の各元に $\overline{\mathsf{M}}$ の元が一つかつただ一つ対応し、それによって $\overline{\mathsf{M}}$ が尽くされ、\footnote{すべて $\overline{\mathsf{M}}$ で有効な等号定義の意味において。注 $^{6)}$ を参照。} かつこの対応の下で差および $\mR$ の同じ元による乗法がそれぞれ対応することをいう。従って $\beta\sim\overline\beta$ および $\gamma\sim\overline\gamma$ からは常に $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ および $r\beta\sim r\overline\beta$ が従う。

従って $\mathsf{M}$ の中の $\mR$-加群 $\mB$ には、$\overline{\mathsf{M}}$ の中の $\mR$-加群 $\overline{\mB}$ が準同型的に対応する。また、$\overline{\mathsf{M}}$ の $\mR$-加群 $\overline{\mC}$ の元に対応する $\mathsf{M}$ の元\emph{全体} $\mC^*$ は、$\overline{\mC}$ によって一意に定まる $\mathsf{M}$ の $\mR$-加群、すなわち $\overline{\mC}$ に対応する加群 $\mC^*$ をなし、$\mC^*\sim\overline{\mC}$ である。特に $\mA$ が $\overline{\mathsf{M}}$ の零元に対応する加群であるなら、$\mC^*$ は $\mA$ の約数となり、$\mA$ を法として合同な $\mathsf{M}$ の元の類に分かれる。それらの類は $\overline{\mC}$ の元と一対一に対応する。$\mathsf{M}$ の中の $\mB$ から $\overline{\mathsf{M}}$ の中の $\overline{\mB}$ へ移り、そこから $\mB^*$ へ戻ると、$\mB^*=(\mB,\mA)$ \NFolio{30}{40}となり、すなわち $\mB$ と $\mA$ の最大公約数に等しくなる。従って $\mB$ が $\mA$ の約数であれば $\mB^*=\mB$ である。

$\mathsf{M}$ と $\overline{\mathsf{M}}$ の元の対応が可逆的一対一であるなら、これらの領域は\emph{同型}（より正確には\emph{加群同型}）であると呼ばれ、$\mathsf{M}\simeq\overline{\mathsf{M}}$ と書く。

$\mA$ が $\mathsf{M}$ の任意の $\mR$-加群であるなら、$\mA$ を法とする合同を新しい等号関係とみなすことにより、$\mathsf{M}$ に準同型な加群領域 $\overline{\mathsf{M}}$、すなわち\emph{剰余類加群} $\mathsf{M}\mid\mA$ が生じる。このとき、$\mathsf{M}$ の各元には、$\overline{\mathsf{M}}$ の元のうちそれに等しいものすべてが、しかもそれらだけが対応する。$\overline{\mathsf{M}}$ において等号定義から同一性へ移るとは、$\overline{\mathsf{M}}$ で等しい元をすべて一つの類、すなわち\emph{剰余類}にまとめ、これらの剰余類を $\overline{\mathsf{M}}$ の新しい元とみなすことである。\footnote{これについては注 $^{6)}$ を参照。}

\emph{すべての準同型は剰余類加群への移行によって生じる。} 実際、$\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$ であり、$\mA$ が $\overline{\overline{\mathsf{M}}}$ の零元に対応する加群なら、上で示したように $\overline{\overline{\mathsf{M}}}$ は\emph{剰余類加群} $\mathsf{M}\mid\mA$ \emph{と同型}である。

2. \textbf{第一同型定理。} \emph{$\overline{\mathsf{M}}$ を剰余類加群 $\mathsf{M}\mid\mA$ とし、$\mC$ を $\mA$ の約数とする。このとき同型 $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$ がある。} 実際、$\mA$ を法とする合同は同時に $\mC$ を法とする合同であり、$\mA$ を法として等しい元は $\mC$ を法としても等しいままである。したがって、剰余類加群 $\mathsf{M}\mid\mC$、すなわち $\mC$ を法とする等号を形成するには、まず $\mA$ を法として元を同一視して $\overline{\mathsf{M}}$ へ移り、ついでそれらのうち $\mC$ を法として等しい元をまとめればよい。これは $\overline{\mathsf{M}}$ で $\overline{\mC}$ を法として同一視すること、すなわち $\overline{\mathsf{M}}\mid\overline{\mC}$ を作ることと同じである。

\textbf{第二同型定理。} \emph{$\mB$ と $\mA$ が $\mathsf{M}$ の加群であるなら、$(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$ である。} なぜなら 1 により、$(\mB,\mA)\mid\mA$ を $\overline{\mB}$ と置くと、$\mB$ は $\overline{\mB}$ に準同型となる。そして $\overline{\mB}$ の零元に対応するのは正確に $[\mB,\mA]$ の元なので、主張した同型は再び 1 から従う。

3. $\mR$ と $\overline{\mR}$ が（可換）環であるとき、$\mR$ が $\overline{\mR}$ に\emph{準同型}（より正確には\emph{環準同型}）である、$\mR\sim\overline{\mR}$、とは、$\mR$ の各元に $\overline{\mR}$ の一つかつただ一つの元が対応して $\overline{\mR}$ が尽くされ、この対応の下で差と積が対応することをいう。元の対応が可逆的一対一であるなら、これらの環は\emph{同型}（より正確には\emph{環同型}）と呼ばれ、$\mR\simeq\overline{\mR}$ と書く。

1 と 2 のすべての議論は、加群を $\mR$ のイデアルに置き換え、\footnote{非可換環では両側イデアルを用いなければならない。} 加群準同型および加群同型を環準同型および環同型に置き換えても有効である。特に、$\mc$ \NFolio{30}{41}が $\ma$ の約数なら、\emph{剰余類環} $\mc\mid\ma$ は、$\ma$ を法とする合同を新しい等号関係として導入することで得られる。ここでは、剰余類の積も定義されることに注意しなければならない。

従って $\mc$ は $\mc\mid\ma$ に準同型である。すべての準同型はこのようにして生じ、同型定理は 2 と同様に成り立つ。

\emph{第一同型定理。} $\overline{\mR}$ が剰余類環 $\mR\mid\ma$ を表し、$\mc$ が $\ma$ の約数であるなら、環同型の意味で $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$ である。

\emph{第二同型定理。} $\mb$ と $\ma$ が $\mR$ のイデアルであるなら、環同型 $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$ が成り立つ。\footnote{群論でよく知られているこれらの同型定理は、加群についてはやや特殊な形で最初に Dedekind に現れる（第 3 版, 484 頁を参照）。上記のイデアルに対する形は Masazo Sono, On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919), 2, 215 頁参照、に現れる。いずれの場合にも第二同型定理だけが明示的に述べられている。}

4. ここで、5 の直和に関する定理が従う\emph{互いに素なイデアル}の計算法則\footnote{Dedekind（第 4 版, §\,178, III から VIII）に遡る形である。最近の叙述で一貫して現れる単位元を用いる計算は、はるかに煩雑である。} をまとめる。可換環 $\mR$ において、\emph{乗法の単位元 $e$ の存在}を仮定する。従って $\mR$ の任意のイデアルについて $\ma=\mo\ma$ であり、$\mo$ は単位イデアルを表す。二つのイデアル $\ma,\mb$ は、その最大公約数 $(\ma,\mb)$ が $\mo$ であるとき、互いに素と呼ばれる。

\emph{4$\alpha$. $(\ma,\mb)=\mo$ なら $(\ma,\mb\mc)=(\ma,\mc)$ である。} 実際、$(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ は $(\ma,\mb\mc)$ で割り切れ、逆も成り立つ。従って次が成り立つ。

\emph{4$\beta$. $\mc\mb\equiv0(\ma)$ かつ $(\ma,\mb)=\mo$ なら、$\mc\equiv0(\ma)$ である。} 実際、$\mc\mb\equiv0(\ma)$ は $(\ma,\mb\mc)=\ma$ と同値であり、$(\ma,\mb)=\mo$ であるから、$(\ma,\mc)=\ma$、すなわち $\mc\equiv0(\ma)$ も得られる。さらに次が成り立つ。

\emph{4$\gamma$. イデアル $\ma_1,\ldots,\ma_r$ の各々がイデアル $\mb_1,\ldots,\mb_s$ の各々と互いに素であるなら、$\ma_i$ の積は $\mb_i$ の積と互いに素である。} $(\ma,\mb)=\mo$ および $(\ma,\mc)=\mo$ から $(\ma,\mb\mc)=\mo$ が得られ、有限回繰り返せば主張が従う。

4$\alpha$ と 4$\gamma$ から次が従う。

\emph{4$\delta$. イデアル $\mb_1,\ldots,\mb_r$ が二つずつ互いに素、すなわち $i\ne k$ に対して $(\mb_i,\mb_k)=\mo$ であるなら、その最小公倍数は積に等しい。} $(\ma,\mb)=\mo$ とし、$\mv=[\ma,\mb]$ と置く。すると $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma,\mb)$ \NFolio{30}{42}である。$\ma\mb\equiv0(\mv)$ だから、$\mv=\ma\mb$ が従う。4$\gamma$ を用いて有限回繰り返せば主張が得られる。

\emph{4$\varepsilon$. イデアル $\mb_1,\ldots,\mb_r$ が二つずつ互いに素であり、$\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$ と置くなら、$(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$ であり、従って $(\ma_1,
\ldots,\ma_r)=\mo$ である。} 実際、分配律により $(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$ である。従って $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$ であり、適切な番号づけの下で有限回繰り返せば主張が証明される。

$\ma_i$ は表示 $\mm=[\mb_1,\ldots,\mb_r]$ における $\mb_i$ の補元と呼ばれる。

5. 再び、可換環 $\mR$ が乗法単位元をもつとする。$\mR$ の各元 $c$ が、$a_i$ を $\ma_i$ の元として、ただ一通りに $c=a_1+a_2+\ldots+a_r$ の形で表されるとき、$\mR$ はイデアル $\ma_1,\ldots,\ma_r$ の\emph{直和}であるといい、記号で $\mR=\ma_1+\ma_2+\ldots+\ma_r$ と書く。

\emph{零イデアルが二つずつ互いに素なイデアル $\mb_1,\ldots,\mb_r$ の最小公倍数であり、$\ma_i$ が $\mb_i$ の補元であるなら、$\mR$ はイデアル $\ma_1,\ldots,\ma_r$ の直和である。} $\mo=(\ma_1,\ldots,\ma_r)$ であるから、$\mR$ の任意の元は少なくとも一つの $\ma_i$ による加法表示をもつ。$[\ma_i,\mb_i]=(0)$ であるから、この表示は一意である。$0=a_1+a_2+\ldots+a_r=a_i+b_i$ から $a_i=0$ が得られる。第二同型定理により、$\ma_i$ は\emph{剰余類環 $\mR\mid\mb_i$ と同型}である。$i\ne k$ に対する $\ma_i\ma_k=(0)$ および $\ma_i^2=\ma_i$ という「直交関係」が成り立つ。後者は $\ma_i=\mo\ma_i$ だからである。

\emph{逆に、$\mR$ の直和表示 $\mR=\ma_1+\ma_2+\ldots+\ma_r$ があり、$\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$ と置くなら、$\mb_i$ は二つずつ互いに素であり、その最小公倍数は零イデアルである。} 実際、$\mo=(\ma_i,\mb_i)$ から、$k\ne i$ について $\mo=(\mb_k,\mb_i)$ が従う。$\mb_k$ は $\ma_i$ の約数だからである。さらに $c$ がすべての $\mb_i$ で割り切れるなら、$
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)}
$ である。ただし各場合に $a_i^{(\lambda)}\equiv0(\ma_i)$ である。表示の一意性により、各表示で一つの成分が零であるから、すべての $\lambda$ について $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$ が従い、従って $c=0$ である。\footnote{5 に述べた定理は、直和と直交共通部分との関係に関する一般定理の特殊な場合である。H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. 20 (1924), 165--187 頁, §\,6 を参照。そこに与えられた議論は、加群とイデアルが特殊な場合として含まれるほど一般的に群概念を定式化する場合にも有効である。}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 5.\par}
\vspace{0.35em}
{\bfseries\large 素イデアルと準素イデアル。\par}
\end{center}\nopagebreak[4]

再び $\mR$ \NFolio{30}{43}を可換環とするが、ここではさらなる公理は仮定せず、単位元の存在さえ仮定しない。素イデアルと準素イデアルについての基本事実をまとめる。\footnote{Idealtheorie, §\,4 では公理 I、すなわち約数鎖条件を仮定している。そのため、素イデアルおよび準素イデアルのどの性質がこの公理に依存しないかは、そこでは鋭く切り分けられていない。}

1. $\mR$ のイデアル $\mpideal$ は、剰余類環 $\mR\mid\mpideal$ が零因子をもたない環であるとき、\emph{弱素イデアル}と呼ばれる。すなわち、$a\not\equiv0(\mpideal)$ および $b\not\equiv0(\mpideal)$ から常に $ab\not\equiv0(\mpideal)$ が従う場合である。$\mR$ のイデアル $\mpideal^*$ は、剰余類環 $\mR\mid\mpideal^*$ が零因子\emph{イデアル}をもたない環であるとき、\emph{強素イデアル}と呼ばれる。すなわち、$\ma\not\equiv0(\mpideal^*)$ および $\mb\not\equiv0(\mpideal^*)$ から常に $\ma\mb\not\equiv0(\mpideal^*)$ が従う場合である。\emph{すべての強素イデアルは同時に弱素イデアルである}。これは $\ma,\mb$ を主イデアルに特殊化すれば分かる。逆に、\emph{すべての弱素イデアルも強素イデアルである}。従って単に\emph{素イデアル}といってよい。実際、$\mpideal$ を弱素イデアルとし、$\ma\not\equiv0(\mpideal)$ および $\mb\not\equiv0(\mpideal)$ とする。さらに $a$ と $b$ を、$a\not\equiv0(\mpideal)$ および $b\not\equiv0(\mpideal)$ を満たす $\ma$ と $\mb$ の元とする。すると $ab\not\equiv0(\mpideal)$ であり、従って $\ma\mb\not\equiv0(\mpideal)$ であるから、$\mpideal$ は強素イデアルでもある。

2. $\mR$ のイデアル $\mq$ は、剰余類環 $\mR\mid\mq$ において、すべての零因子のある冪が消えるとき、\emph{弱準素イデアル}と呼ばれる。同値に、$a\not\equiv0(\mq)$ かつすべての $\varkappa$ について $b^\varkappa\not\equiv0(\mq)$ なら常に $ab\not\equiv0(\mq)$ である。$\mR\mid\mq$ で零因子となる $\mR$ のすべての元の系 $\mpideal$ はイデアルをなし、しかも素イデアルである。それは $\mq$ の約数であり、\emph{随伴素イデアル}と呼ばれる。実際、$a$ とともに $ra$ も零因子であり、$a$ と $b$ とともに $a-b$ も零因子である。$a^\varkappa$ と $b^\lambda$ があれば、$(a-b)^{\varkappa+\lambda}$ は常に $\mq$ で割り切れるからである。さらに $a$ が零因子でないなら、定義により $a$ のいかなる冪も零因子ではない。$a\not\equiv0(\mpideal)$ と $b\not\equiv0(\mpideal)$ から $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$ が従い、従って $ab\not\equiv0(\mpideal)$ である。

$\mR$ のイデアル $\mq^*$ は、剰余類環 $\mR\mid\mq^*$ において、すべての零因子\emph{イデアル}のある冪が消えるとき、\emph{強準素イデアル}と呼ばれる。すなわち、$\ma\not\equiv0(\mq^*)$ かつすべての $\varkappa$ について $\mb^\varkappa\not\equiv0(\mq^*)$ なら、常に $\ma\mb\not\equiv0(\mq^*)$ である。弱準素イデアルの場合と同様に、$\mR\mid\mq^*$ で零因子イデアルとなる $\mR$ のすべてのイデアルの最大公約数は、素イデアルをなし、それは $\mq^*$ の約数、すなわち\emph{随伴素イデアル}であることが示される。逆に、同じ随伴素イデアル $\mpideal$ をもつすべての準素イデアルは、$\mpideal$ に属すると言われる。

\emph{すべての強準素イデアルは同時に弱準素イデアルである}。これは \NFolio{30}{44}$\ma,\mb$ を主イデアルに特殊化すれば分かる。しかし一般には\emph{逆は成り立たない}。\footnote{R. Hölzer が私に伝えた次の例がこれを示す。$\mR$ を体係数の可算個の不定元 $x_i$ の多項式領域とし、$\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$ とする。剰余類環における零因子はちょうど $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$ で割り切れる多項式であり、そのような各零因子のある冪は $\mq$ で割り切れる。従って $\mq$ は随伴素イデアル $\mpideal$ をもつ\emph{弱準素イデアル}である。しかし $\mq$ は\emph{強準素イデアルではない}。$\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ および $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$ と置くと、$\ma\mb\equiv0(\mq)$ であるが、$\ma$ または $\mb$ のどの冪も $\mq$ で割り切れない。} \emph{しかし $\mR$ に公理 I、すなわち約数鎖条件を仮定すれば、すべての弱準素イデアルは強準素イデアルでもある。} 従って単に\emph{準素イデアル}といってよい。$\mq$ を弱準素イデアルとし、$\ma\not\equiv0(\mq)$ かつすべての $\varkappa$ について $\mb^\varkappa\not\equiv0(\mq)$ とする。このとき、$a\not\equiv0(\mq)$ かつすべての $\varkappa$ について $b^\varkappa\not\equiv0(\mq)$ を満たす $\ma$ の元 $a$ と $\mb$ の元 $b$ が\emph{存在する}。従って $ab\not\equiv0(\mq)$ であり、ゆえに $\ma\mb\not\equiv0(\mq)$ である。もし $\mb$ の各 $b$ について、ある指数 $\lambda$ が存在して $b^\lambda\equiv0(\mq)$ となるなら、有限個の基底元の指数を $\lambda_1,\ldots,\lambda_r$ として、$\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$ となるからである。\footnote{公理 I から有限イデアル基底を導くには、$\mR$ に固定された整列を用いなければならない。§\,6 を参照。} 同じ議論は、随伴素イデアルを $\mpideal$ とするとき、$\mpideal^\varrho\equiv0(\mq)$ となる最小指数 $\varrho$ が存在することも示す。この $\varrho$ は \emph{$\mq$ の指数}と呼ばれる。

3. 以下では、約数鎖条件を再び\emph{仮定しない}。有限個のイデアルの最小公倍数 $[\ma_1,\ldots,\ma_r]$ は、どの $\ma_i$ も残りのイデアルの最小公倍数を割り切らない、すなわちどの $\ma_i$ も省けないとき、\emph{最短表示}と呼ばれる。

\emph{同じ素イデアル $\mpideal$ に属する有限個の弱準素イデアル、または強準素イデアルの最小公倍数は、再び $\mpideal$ を随伴素イデアルとする弱準素イデアルである。相異なる素イデアルに属する有限個の弱準素イデアル、または強準素イデアルによる最短表示は、弱準素イデアル、または強準素イデアルではない。} $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$ とし、$\mpideal$ を弱準素イデアル $\mq_i$ の随伴素イデアルとする。このとき $\mpideal$ は、ある冪が $\mathfrak{k}$ で割り切れる元全体からも正確になる。$a\not\equiv0(\mathfrak{k})$ かつすべての $\varkappa$ について $b^\varkappa\not\equiv0(\mathfrak{k})$ なら、$b\not\equiv0(\mpideal)$ であり、また少なくとも一つの添字 $i$ について $a\not\equiv0(\mq_i)$ である。従って $ab\not\equiv0(\mq_i)$ であり、ゆえに $ab\not\equiv0(\mathfrak{k})$ である。全体を通して元をイデアルに置き換えると、もはや $\mb\not\equiv0(\mpideal)$ を推論できない。

いま $\mm=[\mq_1,
\ldots,\mq_r]$ を、$i\ne k$ なら $\mpideal_i\ne\mpideal_k$ である弱準素イデアルによる最短表示とし、$r\geqq2$ とする。このとき少なくとも一つの随伴素イデアル、例えば $\mpideal_1$ は、他のどれをも割り切らない。$\mpideal$ たちの任意の真の倍数鎖は高々 $r$ 段で停止しなければならないからである。従って $\mpideal_i$ の元 $a_i$ で、$a_i^{\varrho_i}\equiv0(\mq_i)$ \NFolio{30}{45}であり、かつ $a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$ となるものが存在する。さらに $q_1\not\equiv0(\mm)$ を $\mq_1$ の元とすると、$q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$ であるが、$(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$ のどの冪も $\mm$ で割り切れない。さもなければ $\mpideal_1$ による可除性が従うからである。従って $\mm$ は弱準素イデアルではない。全体を通して元をイデアルに置き換える、すなわち $q_1$ を $\mq_1$ に、$a_i$ を $\ma_i[\not\equiv0(\mpideal_1)$ だが $\ma_i^{\varrho_i}\equiv0(\mq_i)]$ に置き換えれば、強準素イデアルについての証明が得られる。\footnote{約数鎖条件を不要にするこの私の元の証明の修正は、B. L. van der Waerden に負っている。}

4. \emph{加群商とイデアル商。} $\mT$ を $\mR$ の拡大環とし、$\mA,\mB,\mC,\ldots,$ を $\mT$ の中の $\mR$-加群とする。\emph{商} $\mC=\mA:\mB$ は、条件 $\mC\mB\equiv0(\mA)$ と、もし $\mD\mB\equiv0(\mA)$ なら $\mD\equiv0(\mC)$ である、という条件を満たす加群として定義される。すなわち $\mC$ は、$\mC\mB\equiv0(\mA)$ が成り立つ最小の加群である。これは商を、$\mD\mB\equiv0(\mA)$ を満たすすべての加群 $\mD$ の最大公約数として一意に定める。そのような $\mD$ は存在する。零加群が確かにその一つだからである。

定義から次が従う。$\mB$ が $\overline{\mB}$ の倍数であるなら、$\mA:\overline{\mB}$ は $\mA:\mB$ の倍数である。$\mA$ が $\overline{\mA}$ の倍数であるなら、$\mA:\mB$ は $\overline{\mA}:\mB$ の倍数である。また $
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB
$ 拡大環 $\mT$ が $\mR$ と一致すれば、加群商は\emph{イデアル商} $\ma:\mb$ になる。従って上の規則もここで成り立つ。$\ma\mb\equiv0(\ma)$ であるから、$\ma\equiv0(\ma:\mb)$ でもある。

5. \emph{$\ma:\mb=\ma$ であるとき、$\mb$ は $\ma$ に対して相対的に素であるという。} したがって、イデアル $\mb$ が $\ma$ に対して相対的に素であるための必要十分条件は、$\md\mb\equiv0(\ma)$ から常に $\md\equiv0(\ma)$ が従うことである。4. の計算規則から次が従う。\emph{$\mb$ と $\mc$ が $\ma$ に対して相対的に素であれば、それらの積も最小公倍数も $\ma$ に対して相対的に素である。} $\mb$ が $\ma$ に対して相対的に素であり、かつ $\ma$ が $\mb$ に対して相対的に素であるとき、$\ma$ と $\mb$ は互いに相対的に素であるという。§\,4 の 4$\beta$ から次が従う。$\ma$ と $\mb$ が互いに素であれば、両者は互いに相対的に素でもある。

\setcounter{footnote}{25}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 6.\par}
\vspace{0.35em}
{\bfseries\large 約数鎖条件を仮定した場合のイデアル論。\par}
\end{center}\nopagebreak[4]

基礎として、\emph{公理 I、すなわち約数鎖条件を満たす}（可換）環 $\mR$ を取る。以下ではさらに、$\mR$ の\emph{全元の一つの整列順序}が固定されているものとする。これにより同時に $\mR$ の\emph{全イデアルの整列順序}も定まる。実際、二つの仮定から、$\mR$ の各イデアルは有限個の元からなるイデアル基底をもつことが直ちに従う。$\mR$ \NFolio{30}{46}の元の整列順序から、$\mR$ のすべての有限部分集合の準辞書式整列順序へ移り、\footnote{これは次のように理解すべきである。有限部分集合 $\mathfrak A_n$ の元を $a_1,\ldots,a_n$ と表し、添字の順序が $\mR$ で与えられた整列順序と一致するようにする。任意の部分集合 $\mathfrak A_n$ は、$m>n$ 個の元をもつ部分集合に先行するものとする。部分集合 $\mathfrak A_n$ と $\mathfrak B_n$ が同じ個数の元をもつとき、対応する $b_i$ と異なる最初の元 $a_i$ が $\mR$ の整列順序で $b_i$ に先行するならば、$\mathfrak A_n$ は $\mathfrak B_n$ に先行するという。これにより、有限部分集合の任意の系に第一元 $\mathfrak A_n$ が割り当てられる。\par 従って、$\mR$ の整列順序が与えられれば、それ以上の選択公準は不要である。とくに、代数的数体の場合のように $\mR$ が可算であれば、選択公準はまったく関与しない。\par イデアル論における選択公準の役割については、Idealtheorie の注 $^{9)}$ で詳しい説明を加えずに触れておいた。} 各イデアルに対し、その可能な基底のうち、この有限部分集合の整列順序で第一のものを標準基底として割り当てるなら、有限部分集合の整列順序とともにイデアルの整列順序が得られる。

\textbf{定理 I.} \emph{約数鎖条件の仮定の下で、$\mR$ の任意のイデアルは、有限個の既約イデアル、すなわち二つの真の約数の最小公倍数として表せないイデアルの最小公倍数として表される。}

証明には次を示せば十分である。あるイデアル $\mm$ について定理 I が成り立たないなら、$\mm$ は、定理 I が同様に成り立たない真の約数をもつ。このことから、約数鎖条件に反して、有限段で止まらない約数鎖を構成できる。実際、$\mm$ は可約でなければならない。そうでなければ $\mm=[\mm]$ がすでに望む表示を与えるからである。$\mm=[\ma,\mb]$ とすると、定理 I が $\ma$ と $\mb$ の双方に同時に成り立つことはできない。もし成り立てば、$\mm$ についても対応する表示が従うからである。従って、定理 I が成り立たない $\mm$ の真の約数が存在する。そのうち、イデアルの整列順序で第一のものを $\ma_1$ とする。同様に $\ma_1$ から真の約数 $\ma_2$ を構成し、一般に $\ma_i$ から真の約数 $\ma_{i+1}$ を構成すると、有限段で止まらない、しかもよく定まった約数鎖が得られ、仮定に矛盾する。\footnote{定理 I は、全加群の系に対して約数鎖条件を仮定すれば、加群領域についてもまったく同様に成り立つ。定理 I が純粋に集合論的な性格をもつからである。同時に、この定理は、その証明においてイデアルの整列順序が用いられる唯一の定理でもある。ここで問題となるのは、いかなる演算にも依存しない次の集合論的概念である。\par 集合 \(\mathfrak M\) において、その冪集合の部分集合 \(\Sigma\)（すなわち部分集合の系）が区別されているとする。\(\Sigma\) は整列されていると仮定し、\(\Sigma\) の元を例えば \(\Sigma\)-集合と呼ぶことにする。\(\Sigma\) において\emph{鎖条件}を仮定する。すなわち、\(\Sigma\)-集合の鎖 \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\) であって、\(\mathfrak A_\nu\) が \(\mathfrak A_{\nu-1}\) の真の上集合であるようなものは、いずれも有限段で止まる。\(\Sigma\)-集合 \(\mathfrak A\) が、いずれも \(\mathfrak A\) の真の上集合である二つの \(\Sigma\)-集合の共通部分であるとき\emph{可約}といい、そうでないとき既約という。このとき、上の考察から次のことが従う。\emph{任意の \(\Sigma\)-集合は、有限個の既約 \(\Sigma\)-集合の共通部分として表される。}}

\NFolio{30}{47}約数鎖条件を仮定しているので、§\,5, 2 により、単に準素イデアルと言うことができる。準素性と既約性の関係は次で与えられる。

\textbf{定理 II.} \emph{約数鎖条件の仮定の下で、任意の既約イデアルは準素である。言い換えれば、準素でない任意のイデアルは可約である。}

剰余類環 $\mR\mid\mm$ へ移っても、約数鎖条件は準同型により保たれる。$\mm$ の最小公倍数としての表示は、零イデアルの表示に対応し、また第一同型定理（§\,4, 3）により、$\mm$ の準素な約数は $\mR\mid\mm$ の準素イデアルに対応し、逆も成り立つ。従って、剰余類環における零イデアルの分解を考えれば十分である。この環も同じ一般性をもつ環であるから、初めから分解すべきイデアルを $\mR$ の零イデアルと仮定してよい。

そこで、$\mR$ の零イデアルが準素でないと仮定する。従って、イデアル $\ma,\mb$ の組（ここで $\mb$ は主イデアルと仮定してよい）で、$\ma\ne(0)$、かつすべての $\varkappa$ について $\mb^\varkappa\ne(0)$ であるが、しかし $\ma\mb=(0)$ となるものが少なくとも一つ存在する。イデアル商の約数鎖 $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$ を作る。この鎖は仮定により有限段で止まる。例えば $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$ がこの鎖で後に続くすべてのイデアルに等しいとする。従って $\mt=\mt:\mb$、すなわち $\mb$ は $\mt$ に対して相対的に素である。さらに、$\mt$ は $\ma$ の約数であるから零イデアルと異なり、$\mb^\varkappa$ も任意の指数 $\varkappa$ について零イデアルと異なる。従って定理 II の証明には、表示 $
(0)=[\mt,\mb^{m+1}]
$ を示せば十分である。\par 定義により \[
\mb^{m-1}\mt\equiv0(\ma),\qquad\text{したがって}\qquad \mb^m\mt=(0),
\] であるから、残るのは \[
\mc=[\mt,\mb^{m+1}]\equiv0(\mb^m\mt).
\] を示すことだけである。これは、$\mb$ が主イデアルであり、$\mt$ に対して相対的に素であるという仮定から従う。$\mc$ の任意の元 $c$ は、$\mb^{m+1}$ で割り切れるので、$n$ を整数記号として \[
 c=k b^{m+1}+n b^{m+1}=r b^m,
\] という表示をもつ。ただし $r$ は再び $\mR$ の元である。$c\equiv0(\mt)$ から $r b^m\equiv0(\mt)$ が従い、$\mt:\mb=\mt$ であるから $r\equiv0(\mt)$ が従う。よって $c\equiv0(\mt\mb^m)$ であり、定理 II は証明された。

\textbf{定理 III.} \emph{約数鎖条件の仮定の下で、任意のイデアルは、相異なる素イデアルに属する、従って最大の、有限個の準素成分の最小公倍数としての最短表示をもつ\footnote{ここで随伴素イデアルと孤立成分は一意に定まる。Idealtheorie、または W. Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. 90 (1923), 55--64 頁を参照。§\,7 では、そこに現れる単純な特殊場合について、一意性の直接証明を与える。そこに一意なものとして認識される準素イデアルは孤立成分である。}。}

\NFolio{30}{48}このような表示を得るには、定理 I によって存在する既約イデアルによる表示、従って定理 II により準素イデアルによる表示を、最短表示に置き換えさえすればよく、これは常に可能である。同じ素イデアルに属する準素イデアルをまとめると、§\,5, 3 により主張された表示が得られる。これらの準素成分は最大と呼んでよい。なぜなら、それらのうち任意のものの最小公倍数はもはや準素ではないからである。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 7.\par}
\vspace{0.35em}
{\bfseries\large 二重鎖条件を仮定した場合のイデアル論。\par}
\end{center}\nopagebreak[4]

これまで展開された理論に比べて得られる簡単化は、1 と 2 に掲げる補題に基づく。

1. \emph{零因子をもたない可換環で倍数鎖条件が成り立つなら、その環はすでに体である。} 示すべきことは、$a\ne0$ に対して方程式 $ax=b$ が常に環の中に解をもつことである。解が高々一つであることは零因子がないことから従う。

$\ma$ を $a$ から導かれる主イデアルとする。仮定により冪の列は有限段で止まる。$\ma^m$ が以後すべての冪に等しいとする。$\mb$ が $b$ から導かれる主イデアルを表すなら、\[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{ただし}\quad \ma^{m+1}\mb=(a^{m+1}b).
\] 特に元 $a^m b$ は、ここでも $n$ を整数記号として、\[
 a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\] という表示をもつ。ただし $c$ は $\mR$ の元である。零因子がないので、これから $b=ac$ が従い、環が体であることが証明される。

2. 1 から直ちに次が従う。\par \emph{補題：} \emph{倍数鎖条件が可換環で成り立つなら、素イデアルは $\mo$ と異なる真の約数をもたない。}

同様に、次の\emph{補足}も得られる。\emph{公理 II だけ、すなわち零イデアルと異なる任意のイデアルを法とする倍数鎖条件だけが満たされているなら、零イデアルと異なる任意の素イデアルは $\mo$ と異なる真の約数をもたない。}

\NFolio{30}{49}実際、素イデアル $\mpideal$ を法とする剰余類環は、定義により零因子をもたない環である。倍数鎖条件もそこで準同型により保たれるから、1 によりそれは体である。$\mpideal$ の約数と剰余類環のイデアルとの一対一対応から、$\mpideal$ は $\mo$ 以外の真の約数をもたない。\footnote{$\mR$ に単位元が存在する必要はなく、従って $\mR$ の全元からなるイデアル $\mo$ に単位元が存在する必要もない。ただし 1 により、剰余類環には単位類が存在する。この種の最も単純な例は、補足の弱い場合では、すべての偶整数からなる系によって与えられる。}

\textbf{定理 IV.} \emph{可換環で二重鎖条件が成り立つなら、任意のイデアルの最短表示において、単位イデアル $\mo$ に属さない準素成分は一意に定まる。}

\emph{補足。} \emph{公理 I と II の仮定の下で、定理 IV は零イデアルと異なる任意のイデアルについて成り立つ。}

$
\mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
$ を、最大準素成分による $\mm$ の最短表示とし、$\mo,\mpideal_1,\ldots,\mpideal_r$ および $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}$ をそれぞれの随伴素イデアルとする。$\mo$ に属する準素イデアルが現れないときは、$\mq$、それぞれ $\mbar\mq$ を省くものとする。$
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm)
$ であるから、各 $\mbar\mpideal_i$ はある $\mpideal_i$ を割り切らなければならず、従って補題によりこれと同一である。同様に各 $\mpideal_k$ はある $\mbar\mpideal_k$ と一致しなければならないので、$\mo$ と異なる素イデアルは一致し、$\mpideal_\lambda=\mbar\mpideal_\lambda$ となる。さらに $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$ であり、これから $\mq_\lambda\equiv0(\mbar\mq_\lambda)$ が従う。残りの成分は $\mpideal_\lambda$ で割り切れず、従って $\mbar\mq_\lambda$ に対して相対的に素だからである。同様に $\mbar\mq_\lambda\equiv0(\mq_\lambda)$ も従うので、$\mo$ に属さない準素成分の一意性が示された。最後に $\mq$ が実際に現れるなら、最短表示であることから $\mbar\mq$ も実際に現れなければならず、随伴素イデアルの一意性も示される。さらにこの一意性の証明は、$\mo$ に属する準素成分を含まない任意の表示が同時に最短であることも示している。

3. 二重鎖条件にさらに単位元の存在を加えると、定理 IV は次の定理 V へと強められる。

\textbf{定理 V.} \emph{二重鎖条件を満たす単位元をもつ可換環では、任意のイデアルが、有限個の二つずつ互いに素な準素イデアルの積として一意に表される。}

\emph{補足。} \emph{公理 I, II, III の仮定の下で、定理 V は零イデアルと異なる任意のイデアルについて成り立つ。}

単位元が存在するので $\mo^2=\mo$ である。従って $\mo$ に属する任意の準素イデアルは $\mo$ \NFolio{30}{50}に等しく、$\mo$ と異なるイデアルの最短表示には現れ得ない。従って定理 IV により準素成分は一意に定まり、同時に任意の表示は $\mo$ を省くことで最短表示となる。2 の補題により、相異なる二つの素イデアルは常に互いに素である。§\,4, 4 の計算規則により、その準素成分についても同じことが成り立つ。従って最小公倍数は積になる。

これらの仮定からさらに次が従う。

\emph{補題。} \emph{単位元をもち二重鎖条件を満たす可換環では、単位イデアルを除けば、イデアル $\mm$ に対して相対的に素な素イデアルは、$\mm$ を割り切らない素イデアルのすべてであり、かつそれらに限る。相対的に素という概念と互いに素という概念は一致する。}

\emph{補足。} \emph{公理 I, II, III の仮定の下では、$\mm$ は零イデアルと異なるものと仮定しなければならない。}

$\mpideal$ が $\mm$ を割り切らなければ、それは $\mm$ に属するすべての素イデアルと異なり、従って 2 の補題により、（$\mo$ と異なる）それらの素イデアルのいずれでも割り切れない。従って $\mpideal$ は各準素成分に対して相対的に素であり、従って $\mm$ に対して相対的に素である。同時に $\mpideal$ は各準素成分と互いに素であり、従って $\mm$ とも互いに素である。

他方、$\mpideal\ne\mo$ が $\mm$ を割り切るならば、それは随伴素イデアルの一つと一致しなければならない。それが例えば成分 $\mq=\mq_1$ に属するとすれば、$\mq:\mpideal$ は $\mq$ の真の約数となる。なぜなら $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$；$\not\equiv0(\mq)$ だからである。同時に $\mq:\mpideal$ は、$\mpideal^{\varrho-1}$ の約数として、ただ一つの素イデアル $\ne\mo$ でのみ割り切れ、従って準素である。従って、分解の一意性により、$\mm:\mpideal$ で割り切れる積 $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$ も $\mm$ の真の約数である。従って $\mpideal$ は $\mm$ に対して相対的に素でない。

従って、イデアル $\mt\ne\mo$ が $\mm$ に対して相対的に素であるのは、$\mt$ に属するどの素イデアルも $\mm$ を割り切らないとき、かつそのときに限る。この場合 $\mt$ は $\mm$ とも互いに素である。逆に、互いに素な二つのイデアルは常に互いに相対的に素である（§\,5, 5）ので、上の仮定の下では二つの概念は一致する。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 8.\par}
\vspace{0.35em}
{\bfseries\large 商体における整閉性の下でのイデアル論。\par}
\end{center}\nopagebreak[4]

ここまで展開されたイデアル論は、最後の二つの公理を加えることで通常の理論へと精密化される。

1. \emph{補題。} \emph{$\mR$ を零因子をもたず単位元をもつ可換環とし、$\mR$ に約数鎖条件を仮定する（公理 I, \NFolio{30}{51}III, IV）と、$\ma=\ma\mb$ かつ $\ma\ne(0)$ から常に $\mb=\mo$ が従う。従って $
        \mc^\varrho\ne\mc^{\varrho+1}
$ は、零イデアルおよび単位イデアルと異なるすべてのイデアルについて成り立つ。}\footnote{他方、同じ仮定の下でも、$\ma\mb=\ma\mc$ から $\mb=\mc$ を推論することは\emph{できない}。これは次の例が示す。ここで $\mR$ を体の元を係数とする $x,y$ の多項式領域とする：$\ma=(x,y)$；$\mb=(x^2,xy,y^2)$；$\mc=(x^2,y^2)$。実際、$\ma\mb=\ma\mc=\ma^3$ であるが、$\mb\ne\mc$ である。}
\par 証明は補題 §\,1, 3 と同様に得られる。$\ma\mb$ を $\mb$ に関する有限加群と見なすことができるからである。I により存在する $\ma$ のイデアル基底を $\alpha_1,\ldots,\alpha_n$ とすると、$\ma=\ma\mb$ から方程式系 $
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$ が得られる。ただし $i=1,\ldots,n$ について $b_{ik}\equiv0(\mb)$ である。

$\mR$ は零因子をもたないと仮定されているので、これより $|b_{ik}-e_{ik}|=0$ が従う。ただし $i\ne k$ なら $e_{ik}=0$ であり、$e_{ii}=e$ である。ところが方程式 $
        e^n+b_1e^{n-1}+\ldots+b_n=0
$（$b_i\equiv0(\mb)$）から $e\equiv0(\mb)$、従って $\mb=\mo$ が従う。

2. あとは、公理 I から IV に\emph{商体における整閉性}（公理 V）の仮定を加えると、零イデアルと異なる任意の\emph{準素イデアルがその随伴素イデアルの冪である}ことを示すだけである。そこから従う表示 $
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
$ の\emph{一意性}は、零イデアルと異なるすべてのイデアルについて、すでに定理 V と 1 の補題により証明されている。同時に、これらの素イデアルは単位イデアルと異なる真の約数をもたないことも示されている。証明は、指数二の場合には Dedekind の帰結 II（§\,1, 4）を用いて行い、一般の場合は完全帰納法によって行う。

\emph{補題。} \emph{公理 I から V の下で、指数二の準素イデアルは $\mq=\mpideal^2$ 以外に存在しない。}

証明のためには、$
        \mpideal^2\equiv0(\mq);
        \ \mq\equiv0(\mpideal);
        \ \text{しかし }\mq\not\equiv0(\mpideal^2)
$ から必ず $\mq$ が $\mpideal$ に等しいことが従うことを示さなければならない。そこで \[
        c\equiv0(\mq);
        \qquad\text{ゆえに } c\equiv0(\mpideal);
        \qquad\text{しかし } c\not\equiv0(\mpideal^2).
\] とする。すると補題 §\,7, 3 から、$\mo c:\mpideal$ は $\mo c$ の真の約数になる。従って、ある元 $b$ が存在して \[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{しかし }b\not\equiv0(\mo c);
\] となり、従って $\gamma=b/c$ は整でない、すなわち商体に属するが $\mR$ には属さない。

示すべきことは $b\not\equiv0(\mpideal)$ である。そうすれば、$\mq$ は準素で $\mpideal$ に属するので、$\mpideal\equiv0(\mq)$ が従う。

Dedekind の帰結 II により、$\mR$ の元 $m,n$ が存在して $
        \gamma=b/c=m/n
$ となり、さらに $m^2/n$ は整でない。すなわち \[
        bn=mc;
        \qquad m\not\equiv0(\mo n);
        \qquad m^2\not\equiv0(\mo n)
\] である。$b\mpideal$ に $m$ を掛けると \[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{したがって}\qquad \equiv0(\mo nb)
        \qquad\text{これより}\qquad m\mpideal\equiv0(\mo n),
\] \NFolio{30}{52}を得る。最後の結論では、環が零因子をもたないことを用いた。ここから \[
        m\not\equiv0(\mpideal)\quad\text{なぜなら}\quad m^2\not\equiv0(\mo n)\quad\text{かつ}\quad n\equiv0(\mpideal);
\] が従う。後者は §\,7, 3 の補題による。$m\not\equiv0(\mo n)$ であるため、$\mo n:\mpideal$ が $\mo n$ の真の約数だからである。四つの関係 \[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\] は $b\not\equiv0(\mpideal)$ を与える。実際、$\mpideal^2$ は準素なので、まず $mc\not\equiv0(\mpideal^2)$ となり、次に $bn=mc$ から $b\not\equiv0(\mpideal)$ が従う。これで補題が証明された。

3. \emph{補題。} \emph{公理 I から V の下で、指数 $\varrho$ の準素イデアルは $\mq=\mpideal^\varrho$ 以外に存在しない。}

この補題は、公理を用いることなく 2 の補題から導かれる。\footnote{補題 2 の妥当性を仮定した補題 3 の証明は、Masazo Sono, On Congruences II, §§\,9, 10 にある。注 $^{19)}$ を参照。} 証明のため、まず次を示さなければならない。

        $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$ \emph{ならば}、\emph{すべての} $\sigma$ \emph{について} $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$ である。

2 の補題により $\mpideal=(\mo c,\mpideal^2)$ である。そこで $
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma)
$ と仮定し、$\mpideal$ を掛けて分配法則を用いると、\[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\] となる。証明すべき補題は次の第二の形に言い換えられる。

        $\mq\equiv0(\mpideal^\sigma);
        \ \not\equiv0(\mpideal^{\sigma+1})$ \emph{であり}、\emph{かつ} $\lambda\geqq1$ \emph{に対して} $\mpideal^{\sigma+\lambda}\equiv0(\mq)$ \emph{であるならば}、$\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$ \emph{でもある}。

実際、$\mq\equiv0(\mpideal)$；$\not\equiv0(\mpideal^{\varrho+1})$ であるから、各準素イデアルに対してこのような指数 $\sigma\geqq1$ が存在する。ここで $\mq\not\equiv0(\mpideal^{\varrho+1})$ は、$\mpideal^\varrho\equiv0(\mq)$ と、1 の補題による $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ から従う。第二の形を有限回適用すれば $\mpideal^\sigma\equiv0(\mq)$、従って $\mq=\mpideal^\sigma$ が得られる。

第二の形の仮定と $\mpideal^\sigma$ の表示から、$\mq$ の各元 $q$ について \[
        q\equiv bc^\sigma(\mpideal^{\sigma+1})
        \qquad\text{ただし } b\not\equiv0(\mpideal)
        \quad\text{または}\quad
        bc^\sigma\equiv0(\mq,\mpideal^{\sigma+1}).
\] である。$(\mq,\mpideal^{\sigma+1})$ は準素なので、ここから $
        c^\sigma\equiv0(\mq,\mpideal^{\sigma+1})$ すなわち \[
        c^{\sigma+\lambda-1}\equiv0(\mq,\mpideal^{\sigma+\lambda})\quad\text{したがって}\quad\mpideal^{\sigma+\lambda-1}\equiv0(\mq).
\] が従う。

4. まとめると、次が得られる。

\textbf{定理 VI.} \emph{可換環で公理 I から V が成り立つなら、零イデアルおよび単位イデアルと異なる任意のイデアルは、零イデアルおよび単位イデアルと異なる有限個の素イデアルの冪の積として一意に表される。これらの素イデアルは、単位イデアルと異なる真の約数をもたない。}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 9.\par}
\vspace{0.35em}
{\bfseries\large 仮定された分解の帰結としての公理。\par}
\end{center}\nopagebreak[4]

定理 VI により公理 I から V \NFolio{30}{53}から従う通常のイデアル分解の存在から、逆にこれらの公理を導くことができるためには、分解を次の形で仮定しなければならない。

\emph{仮定。} \emph{可換環 $\mR$ において、零元または単位元から導かれるのではない任意のイデアルは、素イデアルの冪の積として一意に表される。これらの素イデアルは、単位元から導かれるのではない単純イデアルである。すなわち $\mo$ と異なる真の約数をもたない。逆にすべての単純イデアルは素イデアルである。一意性は、零元または単位元から導かれるのではない任意のイデアルについて $
        \ma^\varrho\ne\ma^{\varrho+1}
$ となるという鋭い形で成り立つ。}

ここでは単位元の存在を仮定していない。単位元が存在しないなら、「単位元から導かれるのではない」という条件は制限ではない。

1. \emph{公理 III、単位元の存在の証明。} 公理 III が満たされていないと仮定する。仮定に反して、$\mo^2$ が素でない単純イデアルになることを示す。一意性仮定により $\mo\ne\mo^2$ である。従って $\mo\not\equiv0(\mo^2)$ であるが、$\mo^2\equiv0(\mo^2)$ であり、それゆえ $\mo^2$ は素でない。しかし $\mo^2$ は単純である。$\mo^2$ は $\mo$ と異なるどの素イデアルでも割り切れず、従って仮定された積表示により、$\mo$ とも $\mo^2$ とも異なる約数をもたないからである。

2. \emph{公理 IV、零因子がないことの証明。} $a$ が零因子、すなわち $ab=0$ だが $a\ne0$ かつ $b\ne0$ であるとする。すると $a$ と $b$ から導かれる主イデアルの表示を掛け合わせて $
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k}
$ を得る。ここで $\mpideal$ \NFolio{30}{54}は零イデアルおよび単位イデアルと異なる。後者は、単位元が存在するからである。表示は最短、すなわちどの因子を削除しても零イデアルの真の約数を与えるものとして取る。零イデアルについては一意性を仮定していないので、これは自動的ではない。一つの素イデアルだけが現れるなら、$
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1}
$ となり、鋭い一意性要求に反する。複数の素イデアルが現れるなら、\[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\] となる。なぜなら単位元の存在により、$\mpideal_1$ は他のすべての素イデアルと互いに素だからである。これも再び鋭い一意性条件に矛盾する。

3. \emph{公理 I と II、鎖条件の証明。} 仮定により、零イデアルと異なる任意のイデアルについて、\emph{可除性から積表示が従う}こと、すなわち $\mm\equiv0(\ma)$ かつ $\ma\ne\mo$ ならば $\mm=\ma\mb$（ただし $\mb\not\equiv0(\mm)$）と表されることが分かる。いま、\[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\quad\text{かつ}
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\] とすると、各 $\mbar\mpideal$ はある $\mpideal$ と同一であり、$\sigma_i\leqq\varrho_i$ となるから、$\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$ とおけば主張が従う（もちろん $\sigma_i$ のうちいくつかは零となりうる）。従って $\mm$ の約数は、$0\leqq\sigma_i\leqq\varrho_i$ を満たす組合せに対応する有限個しかない。よって、$\mm$ を法とする剰余類環において二重鎖条件が成り立つ。これにより公理 I と II が証明される。約数鎖条件は $\mR$ 自身でも成り立つ。なぜなら零イデアルの真の約数はすべて零イデアルと異なるからである。

\emph{公理} V \emph{、すなわち商体における整閉性の証明}には、イデアル分解の通常の帰結を用いるので、まずそれらを導かなければならない。

4. \emph{零イデアルと異なる任意のイデアルを法とする剰余類環は主イデアル環である。} 剰余類環が零元だけからなる場合には主張は明らかなので、イデアルは単位イデアルと異なると仮定してよい。

まずイデアルが準素で、$\mq=\mpideal^\varrho$ とし、$c\equiv0(\mpideal)$；$\not\equiv0(\mpideal^2)$ とする。このとき 3 により $\mo c=\mpideal\ma$ で $(\ma,\mpideal)=\mo$ である。従って任意の $\sigma\leqq\varrho$ について $
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$ であり、準素イデアルを法とする剰余類環では任意のイデアルが主イデアルである。次に一般に、\[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{ただし }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{また}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\] を剰余類環の対応する直和表示（§\,4, 5）とする。$\mbar\ma_i$ は $\mR\mid\mq_i$ と同型であり、従って $\mbar\ma_i$ の任意のイデアルは主イデアルである。従って、$\mbar\mc$ が剰余類環の任意のイデアルなら、$\mbar\ma_i\mbar\mc$ は主イデアル $\mbar\ma_i\mbar c_i$ となり、\[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\] \NFolio{30}{55}が得られる（ここで $\mbar c=\mbar c_1+\ldots+\mbar c_r$ と置いた）。実際、$\mbar\ma_i\mbar\ma_k=(0)$ および $\mbar c_i\equiv0(\mbar\ma_i)$ により、主イデアル $\mbar\ma_i\mbar c_i$ と $\mbar\ma_i\mbar c$ は $\mbar\ma_i$ の中で一致する。

主イデアル環に関するこの定理は、周知のように、次の形にも述べられる。

\emph{$\mc$ が任意のイデアルなら、それは、与えられたイデアル $\mb$ と互いに素なイデアルを掛けることにより、主イデアルに変えることができる。}

実際、$\mm=\mb\mc$ と置くと、$\mc$ は $\mm$ を法として主イデアルになる。すなわち $
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$ となる。従って $\mo c=\mc\ma$ かつ $(\ma,\mb)=\mo$ である。

5. \emph{分数イデアルの理論。} 商体 $\mK$ 内の任意の有限 $\mR$-加群を\emph{分数イデアル}と呼ぶ。

\emph{定理。} \emph{$\mK$ 内の、零加群と異なる有限 $\mR$-加群は、乗法に関して Abel 群をなす。}

二つの有限 $\mR$-加群の積は再び有限 $\mR$-加群である。乗法は結合的かつ可換である。$\mA=\mo\mA$ であるから、単位イデアルがこの系の単位元である。残るのは、方程式 $\mathfrak A\mX=\mo$ が有限 $\mR$-加群の系において常に解をもつことを示すだけである。

\emph{予備的注意。} 方程式 $\mathfrak A\mT=\mathfrak B$ がただ一つの解をもつなら、$\mT$ は加群商 $\mathfrak B:\mathfrak A$（§\,5, 4）に等しい。なぜなら \[
        \mT\equiv0(\mathfrak B:\mathfrak A);\quad
        \text{したがって }\mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A\cdot(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{または}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\] だからである。まず $\mathfrak A$ が\emph{主加群}で、$\mathfrak A=(\alpha)$ であるなら、$\mX=(e/\alpha)$ は $\mathfrak A\mX=\mo$ の解であり、$\mX$ もまた有限 $\mR$-加群である。従って\emph{任意の有限 $\mR$-加群は、$\mR$ の二つのイデアルの加群商であり}、このことが分数イデアルという名称を正当化する。実際、$\tau_1,\ldots,\tau_r$ が $\mT$ の加群基底であるなら、$\tau_i=t_i/a$ と置き、$\mt$ を $\mR$ において $t_i$ から導かれるイデアルとする。このとき $\mo a\cdot\mT=\mt$ であり、予備的注意により $\mT=(\mt:\mo a)$ が従う。ここで商は $\mK$ の中で取られる。

方程式 $\mathfrak A\mX=\mo$ の解は、いまや一般に与えることができる。$\mathfrak A=\ma:\mo c$ とおき、$\ma\mb$ が主イデアル $\mo a$ に等しくなるように $\mb$ を定める。すると $
        \mathfrak A c=\ma$ これから $
        \mathfrak A\mb c=\mo a$ すなわち $
        \mathfrak A\cdot(\mb c:\mo a)=\mo$ となる。ここで $\mX$ は、イデアルを主イデアルで割った商として、再び有限 $\mR$-加群となる。これによって\emph{証明された群性}から、さらに\emph{任意の二つのイデアルの加群商 $\ma:\mb$} が、方程式 $\mb\mX=\ma$ の解として、\emph{有限 $\mR$-加群}となることが従う。

6. 群性からさらに次の帰結が従う。

\NFolio{30}{56}6$\alpha$. \emph{消去が可能である}。すなわち $\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ から $\mathfrak T=\mathfrak A:\mathfrak B$ が従い、逆も成り立つ。実際、$\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M$ から $\mathfrak T\mathfrak B=\mathfrak A$ が従い、逆も同様である。

6$\beta$. 任意の\emph{分数イデアル}（有限 $\mR$-加群）は\emph{表示をもつ}：$\mathfrak C=\ma:\mb$、\emph{ただし} $\ma$ \emph{と} $\mb$ \emph{は互いに素}。この条件により $\ma$ と $\mb$ は\emph{一意に定まる}。表示の可能性は 5 と 6$\alpha$ から従う。$\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ から $\ma\mbar\mb=\mb\mbar\ma$ が従い、従って $\ma,\mb$ も $\mbar\ma,\mbar\mb$ も互いに素であると仮定すれば一意性が得られる。

6$\gamma$. \emph{整でない}（すなわち $\mK$ に属し、$\mR$ には属さない）\emph{元から導かれる任意の主加群} $\mo\eta$ \emph{は、分子のどの冪も分母で割り切れないような主イデアルの商として表示される}。約した表示で $\mo\eta=\mb:\mc$ とし、従って $(\mb,\mc)=\mo$ とする。（4 により）$\mo b=\mb\ma$ かつ $(\ma,\mc)=\mo$ とする。すると $
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc
$ であり、$\ma\mc=\mo b:\mo\eta$ なので、$\ma\mc$ もまた主イデアルとなり、従って $
        \mo\eta=\mo b:\mo c
$ である。しかし、$(\ma,\mc)=\mo$ かつ $(\mb,\mc)=\mo$ であるから、$\ma\mb$ のどの冪も $\mc$ で割り切れない。

7. \emph{公理} V、\emph{すなわち商体における整閉性の証明。} 6$\gamma$ により、\emph{$\mK$ の整でない任意の元は商表示} $
        \eta=a/c
$ \emph{をもち}、しかも $\mR$ において\emph{分子のどの冪も分母で割り切れない}。というのも、$\mo\eta=\mo b:\mo c$ から、$\eta$ が $\mR$ の単元を除いて商 $b/c$ と一致することが従うからである。従って、このような元 $\eta$ は、$\mR$ に関して整であることを特徴づける方程式を満たすことができない。なぜなら $
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
$ からは $\mR$ において $a^n\equiv0(\mo c)$ が得られるからである。

8. 系：\emph{可換環 $\mR$ において公理 I から IV が成り立ち、かつすべての準素イデアルが既約であるなら、公理 V、すなわち商体における整閉性も成り立つ。} 公理 I から III により、任意の素イデアル冪 $\mpideal^\varrho$ は準素である。これは特に $\mpideal^2$ について成り立つので、仮定により $\mpideal^2$ は既約イデアルである。ここから表示 $
        \mpideal=(\mo c,\mpideal^2)
$ を証明しなければならない。そうすれば、補題 §\,8, 3 によりすべての準素イデアルは素イデアル冪となり、他の仮定と合わせて 7 から整閉性が従う。

約数鎖条件により $
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2)
$ と書ける。ここで $c$ の乗数としては $\mpideal$ を法とする剰余類だけを考えればよく、$c$ は $\mpideal$ を法とする剰余類体上線型独立であると仮定できる。$k>1$ なら、この線型独立性から表示 $
        \mpideal^2=[\mq_1,\mq_2]$ が得られる。ただし $\mq_1=(\mo c_1,\mpideal^2)$ および $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$ と置く。従って $\mq_1$ と $\mq_2$ はいずれも $\mpideal^2$ の真の約数である。従って $\mpideal^2$ は可約となり、仮定に反する。これで $\mpideal=(\mo c,\mpideal^2)$ が、そこから導かれる帰結とともに証明された。

逆に、公理 I から V \NFolio{30}{57}の帰結として、任意の準素イデアルは直ちに既約である。素イデアル冪 $\mpideal^\varrho$ は、$\mpideal^\sigma$ および $\mpideal^\tau$ という形の真の約数の最小公倍数にはなり得ないからである。

9. \emph{環に零因子を許すなら、公理 I から III と商環における整閉性から、任意の準素イデアルが既約であることは従わない。}\footnote{注 $^{12)}$ を参照。} 実際、$\mT$ を、整閉性を除く公理 I から IV がすべて成り立つ環とする。このような環は存在する。例えば、$\mR$ で公理 I から V が成り立つとき、$\mR$ の商体の有限拡大体における有限オーダーのうち、$\mR$ に関して整な量全体の系とは異なるものがそれである（§\,3, 2）。系 8 により、$\mT$ の中には\emph{可約}な準素イデアル $\mq$ が存在する。$\mpideal^\sigma$ を $\mq$ の真の倍数とし、$\mbar\mR$ を剰余類環 $\mT|\mpideal^\sigma$ とする。したがって、この環では、$\mq$ に対応するイデアル $\mbar\mq$ が零イデアルと異なる\emph{可約}な準素イデアルとなる。$\mbar\mR$ では公理 I から III が成り立つが、商環における整閉性も成り立つ。なぜなら、$\mT$ において $\mpideal$ で割り切れない元はすべて $\mpideal^\sigma$ と互いに素になるので、$\mbar\mR$ の正則元はすべて単元であり、したがって $\mbar\mR$ はその商環と一致するからである。

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 10.\par}
\vspace{0.35em}
{\bfseries\large 二重鎖条件と組成列。\par}
\end{center}\nopagebreak[4]

ここで、整列されていると仮定された任意の加群領域（§\,2）について、\emph{二重鎖条件が成り立つという仮定}、すなわち加群の任意の約数鎖および任意の倍数鎖が有限段で止まるという仮定が、\emph{組成列が存在するという仮定}と同値であることを示す。\footnote{領域の加群は加法に関して Abel 群であり、正確には乗数領域が $\mR$ の元からなるので\emph{一般化された}Abel 群である。それらは Abel 群であるから、ここでは組成列の概念は主列の概念と一致する。この節の定理は、「加群」の下に任意の非可換、さらには一般化された群の正規部分群全体を理解しても成り立つ。以前の記法とわずかに異なる記法は、群論を想起させるためのものである。} 加群領域を可換環に特殊化すれば、環の全イデアルの系について対応する事実が得られる。2 では全体を通じて、加群同型を環同型に置き換えなければならない。

加群領域 $\mG$ は、$\mG$ に含まれる $\mR$-加群が \NFolio{30}{58}$\mG$ 自身と零加群 $\mE$ に限られるとき、\emph{単純}と呼ばれる。加群 $\mA$ は、$\mG|\mA$ が単純であるとき、\emph{$\mG$ において単純}と呼ばれる（極大正規部分群）。

\emph{倍数鎖} $
        \mG,\mA_1,\ldots,\mA_r,\mE
$ は、鎖中のすべての加群が相異なり、かつ各\emph{加群が直前の加群において単純}であるとき、すなわち剰余類加群（商群） $\mA_{i-1}|\mA_i$ が単純な加群領域であり、$\mG|\mA_1$ と $\mA_r$ も同様であるとき、\emph{$\mG$ の長さ $r$ の組成列と呼ばれる}。剰余類加群 $\mG|\mA$ を作ることにより、$\mG$ から $\mA\ne\mE$ までの組成列が存在する場合を、通常の組成列の場合に帰着させることができる。

1. \emph{$\mG$ に二重鎖条件が成り立つと仮定すると、$\mG$ に組成列が存在する。} ここで $\mG\ne\mE$ と仮定する。$\mG$ の仮定された整列順序と約数鎖条件から、§\,6 と同様に、準辞書式順序により全加群の系の整列順序が得られる。この整列順序により、約数鎖条件の仮定から、\emph{$\mG$ において単純な加群}が少なくとも一つ存在することが従う。すなわち、$\mE_1$ を整列順序で $\mE$ の第一の真の約数とし、一般に $\mE_i$ を $\mE_{i-1}$ の第一の真の約数とすると、よく定まった鎖 $
        \mE,\mE_1,\ldots,\mE_i,\ldots
$ は有限段で止まり、従って必ず $\mG$ において単純な加群 $\mA_1$ に到達する。$\mA_1\ne\mE$ なら、同じ手続きにより $\mA_1$ において単純な加群 $\mA_2$ が得られる。一般に、$\mA_{i-1}\ne\mE$ なら、$\mA_{i-1}$ において単純な加群 $\mA_i$ が存在する。これにより、よく定まった倍数鎖 $
        \mG,\mA_1,\ldots,\mA_i,\ldots
$ が得られ、これは仮定された倍数鎖条件により有限段で止まり、従って $\mG$ の\emph{組成列}を与える。

2. \emph{$\mG$ に組成列が存在すると仮定すると、$\mG$ で二重鎖条件が成り立つ。} 証明は完全帰納法によるもので、その際 $\mG$ の整列順序を\emph{仮定する必要はない}。帰納法の過程で、組成列の存在だけを仮定した Jordan--Hölder の定理の証明も同時に得られる。\footnote{環の場合については Masazo Sono（注 $^{19)}$）, On Congruences I, §\,11--13 を参照。そこでは非可換群における組成列の類似物も扱われている。すなわち $\mR,\mA_1,\ldots,\mA_r,\mE$ という列で、各 $\mA_i$ は $\mA_{i-1}$ においてイデアルであり、かつ単純であるが、$\mR$ のイデアルである必要はない。実際、倍数鎖を $\mG,\mA_1,\ldots,\mA_i,\ldots$ という鎖で各 $\mA_i$ が $\mA_{i-1}$ において正規であるものと解し、約数鎖を対応して定義するなら、以上の議論はすべて非可換群に対しても有効である。さらに Dedekind, Über die von drei Moduln erzeugte Dualgruppe, Math. Ann. 53 (1900), 371--403 頁も参照。そこでは、はるかに一般的な領域（加群の群）について、存在仮定だけの下で同様に Jordan--Hölder の定理が証明されている（§\,6, XVI）。第二同型定理の代わりにやや弱い対応関係が現れるため、定理の主張もやや弱い。しかし、証明は原理的には上に与えたものと同一である。}

まず $\mG$ が単純で、従って $r=0$ であり、ただ一つの組成列 $\mG,\mE$ だけが存在するとする。このとき次の前提が成り立つ。

$\alpha$) $\mG$ において単純な任意の加群を通って組成列を引くことができる。\par
$\beta$) \NFolio{30}{59}Jordan--Hölder の定理：任意の組成列は同じ長さをもち、商群（剰余類加群）の系は順序を除いて一致する。対応する商群は同型である。\par
$\gamma$) $\mG$ と異なる任意の加群を通って組成列を引くことができる。\par
$\delta$) 倍数鎖条件が成り立つ。\par
$\varepsilon$) 約数鎖条件が成り立つ。

従って、前提 $\alpha)$ から $\varepsilon)$ までは、長さ $\bar r<r+1$ の組成列をもつ任意の加群領域について満たされているとしてよい。\emph{$\mG$ に組成列} $
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
$ \emph{で長さ $r+1$ のものが存在するという仮定}の下で、それらが満たされることを証明する。

2$\alpha$. $\mG$ において $\mA$ 以外に単純な加群がなければ、証明すべきことはない。そこで、$\mB$ を $\mG$ において単純な加群 $\ne\mA$ とし、$\mG$ に\emph{$\mB$ を通る組成列}が存在することを示さなければならない。$\mA$ と $\mB$ はいずれも $\mG$ において単純で、かつ異なるので、必ず $(\mA,\mB)=\mG$ である。$\mM=[\mA,\mB]$ と置く。第二同型定理（§\,4, 2）により、次を得る。\[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{かつ}\qquad
        \mG|\mA\simeq\mB|\mM:
\] 従って $\mM$ は $\mA$ においても $\mB$ においても単純である。$\mA$ は長さ $r<r+1$ の組成列をもつので、前提 $\alpha)$ と $\beta)$ により、$\mA$ の中に $\mM$ を通る長さ $r$ の組成列、例えば $
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$ が存在する。従って $
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
$ は $\mB$ を通る $\mG$ の組成列である。

2$\beta$. \emph{Jordan--Hölder の定理の証明}のため、\[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{かつ}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE
 \quad\text{ただし } s\geqq r
\] を $\mG$ の二つの組成列とする。ここで $\mA$ が $\mB$ に等しいなら、$r<r+1$ に対して成り立つ前提によりすべて済んでいる。そうでなければ、2$\alpha$ で構成された列 \[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{および}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\] との比較から、次のことがわかる。$r<r+1$ \NFolio{30}{60}に対する仮定により、(1) と (3) の商群の系は一致する。同様に、(4) において $\mB$ を通る組成列の長さは $r$ であるから、(2) と (4) の商群の系も一致する。従って $s$ は $r$ に等しい。2$\alpha$ に述べた同型から、さらに (3) と (4) の一致が得られ、従って (1) と (2) の一致が得られる。これで \emph{Jordan--Hölder の定理が証明された}。

2$\gamma$. \emph{予備的注意。} \emph{$\mA,\mB,\mH$ を $\mG$ の加群とし、$\mB$ が $\mA$ において単純であるとする。このとき加群} $(\mB,\mH)$ と $(\mA,\mH)$ \emph{は一致するか、あるいは} $(\mB,\mH)$ \emph{が} $(\mA,\mH)$ \emph{において単純である。} 第二同型定理（§\,4, 2）により次を得る。\[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{すなわち， }\mB\equiv0(\mA)\text{ であるから}\\
(\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{ただし}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\] ここで $\mC\equiv0(\mA)$ である。他方、$\mB\equiv0(\mA)$ かつ $\mB\equiv0((\mB,\mH))$ であるから $\mB\equiv0(\mC)$ でもある。従って $\mC$ は $\mA$ と $\mB$ の間にあり、仮定により $\mA$ または $\mB$ と同一である。これで予備的注意が証明された。

いま再び $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$ を $\mG$ の組成列とし、$\mH$ を $\mG$ と異なる任意の $\mG$ の加群とする。\emph{$\mH$ を通る組成列がある}ことを示すため、加群の列 $
        \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH
$ を作る。予備的注意により、この中の相異なる加群 $\mG,\mC,\mC_1,\ldots,\mC_s,\mH$ は $\mG$ から $\mH$ への組成列をなす。従って $\mC$（特殊場合 2$\alpha$ では $\mH$ と一致する）は $\mG$ において単純な加群である。こうして 2$\alpha$ により、$\mC$ には長さ $r<r+1$ の組成列があるので、帰納仮定により $\mC$ において $\mH$ を通る組成列を取ることができる。$\mG$ を付け加えれば、\emph{$\mG$ において $\mH$ を通る組成列}が得られる。この議論を繰り返すと、そのような組成列はとくに、$\mG$ から $\mH$ まで構成した列の延長として選べることが分かる。

2$\delta$. \emph{倍数鎖条件の証明。} 再び $\mG$ に長さ $r+1$ の組成列が存在すると仮定し、$\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ を倍数鎖とする。各項はその直前の項の真の倍数である。鎖が $\mG$ から始まると仮定しても一般性を失わない。$\mG$ は常に第一項として付け加えられるからである。2$\gamma$ により、$\mB$ を通る組成列が $\mG$ に存在する。従って $\mB$ はより短い長さの組成列をもつ。従って帰納仮定により、鎖 $\mB,\mB_1,\ldots,\mB_\nu,\ldots$ は有限段で止まる。従って $\mG$ を付け加えた後も同じことが成り立つ。

2$\varepsilon$. \emph{約数鎖条件の証明。} \NFolio{30}{61}再び $\mG$ に長さ $r+1$ の組成列が存在すると仮定し、$\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ を約数鎖とする。各項はその直前の項の真の約数である。この鎖が $\mE$ から始まると仮定しても、やはり一般性を失わない。2$\gamma$ により、$\mC$ を通る組成列が $\mG$ にある。従って $\mG|\mC$ にはより短い長さの組成列がある。よって帰納仮定により、$\mG|\mC$ における約数鎖 $\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ は有限段で止まる。第一同型定理（§\,4, 2）が与える一対一対応により、$\mC$ から始まる元の鎖についても同じことが成り立ち、従って $\mE$ を付け加えて延長した鎖についても同じことが成り立つ。

\emph{これにより、組成列の存在と二重鎖条件という二つの仮定の同値性が証明された。}

\begin{center}
（1925 年 8 月 13 日受理。）
\end{center}

\PaperStart{31}{1927}{代数的数体または代数関数体のオーダーに対する判別式定理}\NFolio{31}{82}
\setcounter{footnote}{0}

\section*{31. 代数的数体または代数関数体のオーダーに対する判別式定理}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927), 82--104 頁

\emph{エミー・ネーター}（ゲッティンゲン）\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

\emph{Dedekind} の判別式定理は、周知のとおり次を述べる。ある素数が体の判別式を割るのは、それが少なくとも、ある素イデアルの平方で割り切れるとき、かつそのときに限る。

\protect\Example{72}以下では、この定理が（有限）代数的数体のすべての有限オーダー、すなわち整数からなる環であって有理整数環を含むものすべてについて、次の形で保たれることを示す。\emph{素数 $p$ \protect\Example{12}があるオーダーの判別式を割るのは、そのオーダーにおいて成り立つ主イデアル $(p)$ のイデアル分解}\srcfn{1)}{これについては \emph{E. Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 96 (1926), 26--61 頁を参照されたい。すべての定義については、以下で「イデアル論」として引用するこの論文を参照する。以下で「オーダー」は常に「有限オーダー」を意味し、「環」は可換環を意味する。}\emph{、すなわち最大準素成分への分解の中に、少なくとも一つの真の準素イデアル、つまり素イデアルではない準素イデアルが現れるとき、かつそのときに限る。}

\protect\Example{42}主オーダー、すなわち体のすべての整数からなる系には、素イデアルの冪以外の準素イデアルは存在しないので、特殊化によって \emph{Dedekind} の定理が得られる。

定理の証明は、オーダーから \protect\Example{90}$(p)$ を法とする剰余類環へ移ることにより、その環に含まれる一つの体に関して有限階数をもつ環の分解論へ帰着される。すなわち、同じ体を係数とし、主単位をもつ可換な超複素量の系をなす環の分解論へ帰着される。ここで係数体として現れるのは、とくに有理整数環の \protect\Example{89}$p$ を法とする剰余類体であり、$(p)$ の分解には剰余類環における零イデアルの分解が対応する。

\NFolio{31}{83}\protect\Example{110}\protect\Example{69}そこで、このような有限階数の環を、その零イデアルが（有限個の）素イデアルの最小公倍数として表されるとき\emph{完全可約}と呼ぶならば、問題は完全可約性の判定条件を求めることになる。その一つの判定条件として、係数領域が\emph{完全}体である場合、もとの環が完全可約であることと、係数領域を代数閉体へ拡張した環が完全可約であることとが同値であることがまず得られる。そして、この拡張環については、判別式が零でないことが完全可約性の必要十分条件であるときわめて容易に認められる\srcfn{1)}{特別な場合には \emph{Hilbert} も同様に論じている。Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1896.}。さらに、オーダーの判別式は、任意の素数を法として剰余類環の判別式へ移るから、これで判別式定理が証明される\srcfn{2)}{非可換の場合をも含む関連研究は、ただし\emph{主オーダー}（極大領域）に限定し、有理整数係数を仮定するものとして、刊行されたばかりの \emph{A. Speiser}: Allgemeine Zahlentheorie, Naturf. Gesellschaft Zürich 71 (1926), 8--48 頁に見られる。そこに挙げられたアメリカの文献も参照されたい。}。

数体の代わりに関数体を考えるならば、オーダーは今度はすべての整有理関数からなる基礎領域、あるいは、複数の不定元の代数関数または整係数の代数関数の場合には、有理整係数をもつすべての整な汎関数からなる基礎領域を含まなければならない。この場合には、剰余類環において係数領域が\emph{不完全}な場合も起こりうる。たとえば、整係数の汎関数領域の場合に一つの素数を法とする剰余類環を考えるときがそうである。係数領域が不完全体である場合には、素イデアルを法とする剰余類体が第一種または第二種の拡大体であるかに応じて\srcfn{3)}{\emph{Steinitz} のよく知られた定式化、J. f. M. 137 による。本文 §\,2, 4 の注も参照されたい。}、第一種と第二種の素イデアルを区別しなければならず、それに対応して第一種と第二種の完全可約性を区別しなければならない。上に示した判定条件はいずれも第一種の完全可約性に関するものであり、完全体の場合には第一種の完全可約性だけが現れる。したがって、最も一般の場合の\emph{判別式定理}は次のように述べられる。\emph{基礎領域の素元があるオーダーの判別式を割るのは、$(p)$ のイデアル分解の中に少なくとも一つの真の準素成分、または一つの第二種の素イデアルが現れるとき、かつそのときに限る。}

主オーダーについては、この事実は \emph{Kronecker} により、いくつかの例において初めて認められた。それに先立つ Festschrift には、数体の主オーダーについて成り立つ定式化がなお誤って記されており、しかも証明は遂行されていなかった。主オーダーについては、\emph{Ostrowski}\srcfn{4)}{\emph{A. Ostrowski}: Zur arithmetischen Theorie der algebraischen Größen, Nachr. Gött. Ges. d. Wissensch. 1919.} が上の判別式定理の証明と、それに続くさらなる分岐諸定理を与え、同時に詳細な文献案内も掲げている。最後に、\emph{相対体のすべてのオーダーに対する判別式定理}が、基礎領域の各素イデアルに関する商環へ移ることによって直接の帰結として得られる。この移行の考えは、特殊な場合には知られていたが、\emph{W. Krull}\srcfn{5)}{同人の Danzig 講演を参照されたい。Jhrbr. d. D. Math. Ver. 34, 121 頁.} によって原理的に強調された。より一般的な研究の枠内での商環の体系的理論は、\emph{H. Grell}\PairedNote{\Here-p31-p83-n6}{6)}{Beziehungen zwischen den Idealen verschiedener Ringe（Math. Annalen に掲載予定）。} が与えている。

\NFolio{31}{84}ここで行う、すべてのオーダー、ならびに完全体または不完全体である係数領域の一様な扱いは、イデアル論の知識に加えて、初めから有限階数の環の理論、したがって有限拡大の一般概念を基礎に置き、原始元によって生成される拡大の概念を基礎に置かないことに基づいている。したがって、オーダーの加群基底、およびその基底元相互の関係は、それぞれ体の原始元の冪と定義方程式に代わるものであり\srcfn{1)}{この見方は、\emph{Dedekind} が高次複素数について示した見方と密接に通じる。Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen, Gött. Nachr. 1885.}、あるいは、それぞれ基本形式の冪と基本方程式に代わるものである。

この加群基底は、基礎領域の各素元を法とする剰余類環の基底へ移る。これに対し、原始元の冪からなる基底では、主オーダーにおいてさえそうなるとは限らない。また、複数の不定元をもつ整係数の代数関数が関わると、基本形式の冪からなる基底についてもそうなるとは限らない\srcfn{2)}{\emph{Ostrowski}, 前掲論文、「第一種の不規則性」を参照されたい。}。言い換えれば、基礎領域を係数とする一つの不定元の多項式領域の、任意の定義方程式、または基本方程式を法とする剰余類環は、$p$ を法として、主オーダーの $(p)$ を法とする剰余類環と同型であるとは限らない。この同型が失われることに、通常の叙述における主要な困難がある。ここではこの補助多項式領域が現れないので、これらの困難は自動的に回避される。同時に、剰余類環の加法的分解論は方程式の乗法的分解に相当するものとみなすことができ、ここでも方程式を互いに素な因子に分解することには、多項式剰余類環の加法的分解が対応する。

判別式定理は、オーダーの一般分岐論における最初の定理をなすにすぎないことに注意すべきである。それは、主オーダーにおいて判別式定理と並んで分岐イデアルのより精密な理論があり、それが指数のより正確な決定を可能にするのと同様である。この指数決定は方程式の準素因子の冪表示に基づくが、（$\mathfrak p$ から $\mathfrak q=\mathfrak p^\varrho$ に至る）組成列の長さの決定と解釈できる。そして一般分岐論でも、おそらくこの形で現れるであろう。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,1. 体の拡大環。}
\end{center}\nopagebreak[4]

1. まず\emph{任意の環についての注意}をいくつか述べる。$\mT$ を環、$S$ を $\mT$ の元からなる系とする。このとき「$\mT$ 内で $S$ から生成される環」とは、$\mT$ 内の $S$ を含むすべての環の共通部分をいう。これに応じて、「$\mT$ 内で $S$ から生成されるイデアル」も定義され、また $\mathsf{P}$ が $\mT$ の部分環であるときには、「$\mT$ 内で $S$ から生成される $\mathsf{P}$-加群」も定義される。\srcfn{3)}{これについては「イデアル論」§\,1 を参照されたい。}

$\mR$ \NFolio{31}{85}が $\mT$ の部分環であり、$S$ が $\mT$ の元からなる系であるとする。このとき、\emph{$\mT$ 内で $\mR$ と $S$ から生成される}環を、\emph{$\mR$ に $S$ を環添加して得られる環} $\mR[S]$ と呼ぶ。この環は、$S$ の元に関する $\mR$ 係数多項式のすべてからなる。ただし、その等式関係および演算関係は、$\mT$ における等式関係および演算関係によって定められる。これらの等式関係と演算関係がすでに定まっているため、特別な場合には、多項式全体の一部分、たとえば $S$ の元に関する $\mR$ 係数の線型形式だけを作れば十分である。そのような特別な場合は、たとえば（2 を参照）、$\mR$ が単位元をもつ環であり、$S$ が同じ単位元をもつ体であるときに生じる。このとき、$c_i$ が $S$ に属し、$\gamma_i$ が $\mR$ に属するすべての線型結合 $\sum c_i\gamma_i$ が環 $\mR[S]$ をなす。

しかし、環 $\mR$ だけが与えられ、さらに $\mR$ に含まれない元からなる系 $S$ が、それらの等式関係または相互の演算関係とともに与えられている場合でも、\emph{$\mR$ に $S$ を添加して得られる拡大環} $\mR[S]$ を構成できる。実際、$\mR$ と $S$ を含む環は常に存在する。すなわち、通常の演算規則を定めたうえで、$S$ の元に関する $\mR$ 係数多項式のすべてから形式的に作られる環がそれである。等号の定義には、演算規則を別にすれば、$\mR$ と $S$ において成り立つ等式関係をすべて含めるという制約以外には、なお完全な自由がある。したがって、$\mR$ および $S$ における等しさと、定めた演算とに基づき、$\mR$ と $S$ の等しい元から同じ仕方で作られる多項式だけは、必ず等しいと置かなければならない。このように構成された、$\mR$ と $S$ を含む環 $\mT$ は、$\mT$ 内で $\mR$ と $S$ から生成される環と一致する。\srcfn{1)}{\emph{Steinitz} による商体の構成を参照されたい。}

2. \emph{体の拡大環。} これ以後は、\emph{単位元をもつ環 $\mathfrak R$ を仮定する}。それは\emph{体} $\mathsf{P}$ を\emph{部分環として}含むもの、すなわち体の上環である。このとき、$\mathfrak R$ の単位元 $e$ は同時に $\mathsf{P}$ の単位元となり、この環は $\mathsf{P}$-加群となる。

$\overline{\mathsf{P}}$ が $\mathsf{P}$ の拡大体であるとき、$\mathfrak R$ \emph{に} $\overline{\mathsf{P}}$ \emph{を環添加して得られる拡大環} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ を、次のように定義する。

$\mathfrak R$ \emph{と} $\overline{\mathsf{P}}$ \emph{との}集合としての\emph{共通部分} $[\mathfrak R,\overline{\mathsf{P}}]$ は $\mathsf{P}$ \emph{である}と\emph{仮定}し、さらに、$\mathsf{P}$ \emph{に属さない} $\mathfrak R$ \emph{および} $\overline{\mathsf{P}}$ \emph{の元の間には演算関係が存在しない}ものと仮定する。この仮定は、$\overline{\mathsf{P}}$ を $\mathsf{P}$ の同値な拡大体で置き換えるか、または $\mathfrak R$ を同値な拡大環で置き換えることによって、常に満たすことができる。\srcfn{2)}{\emph{Steinitz} に従い、$\mathsf{P}$ の二つの拡大体は、両者の間に $\mathsf{P}$ の各元を固定する同型写像が存在するとき「同値」と呼ぶ。$\mathsf{P}$ の同値な拡大環も、これに応じて定義する。新しい記号を導入すれば、同値な拡大は常に作ることができる。この同値な拡大を用いる自由は、以下で本質的である。}

形式的に作られる次の形の線型結合 $
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
$ をすべて $\overline{\mathfrak R}$ \emph{の元}と定める。ここで、$\bar c_{i_\lambda}$ \NFolio{31}{86}は $\overline{\mathsf{P}}$ のすべての元を遍歴し、$\gamma_{i_\lambda}$ は $\mathfrak R$ のすべての元を遍歴する。\srcfn{1)}{一般に、$\mathfrak R$ または $\overline{\mathfrak R}$ の元はギリシア文字で、$\mathsf{P}$ または $\overline{\mathsf{P}}$ の元はラテン文字で表すものとする。} この定義は一意でなければならない。すなわち、$\gamma$ を $\mathfrak R$ においてそれと等しい元で置き換え、$\bar c$ を $\overline{\mathsf{P}}$ においてそれと等しい元で置き換えたならば、得られる $\overline{\mathfrak R}$ の元も元のものと等しいと定める。

\emph{和}を、次式によって一意に定める。ここで「一意に」とは、これから定める等号のもとで一つの項をそれと等しいものに置き換えても、結果は同じであるという意味である。$
   \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
   =\sum(\bar c_i+\bar d_i)\gamma_i
$ （$\bar c$ と $\bar d$ の中には零が現れてよく、それによって形式上は同じ $\gamma_i$ が現れる。）

\emph{積}を、同じ意味で次式によって一意に定める。$
   \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
   =\sum \bar c_i\bar d_k\gamma_i\gamma_k
$\par
\emph{等号}を次のように定める。$\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ が $\mathsf{P}$ に関して\emph{線型独立}であるならば、二つの元 $
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   $ と $
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
$ が等しいのは、$\overline{\mathsf{P}}$ において $\bar c_{i_\lambda}$ が $\bar d_{i_\lambda}$ に等しいとき、かつそのときに限る。言い換えれば、$\mathsf{P}$ に関して線型独立な $\mathfrak R$ の元は、$\overline{\mathsf{P}}$ に関しても線型独立であると定める。

和と積の定義によって、これで $\overline{\mathfrak R}$ のすべての元に対する等号の定義が与えられる。実際、それらの元を $\mathfrak R$ の線型独立な元によって表せることが従う。というのも、$\mathfrak R
$ における関係 $
   \mu=c_1\gamma_1+\cdots+c_s\gamma_s$ から、積の定義に従って $\bar b=\bar b e$ を掛けると、$
   \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
      =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s
$ が得られ、したがって和の定義により、すべての元を $\mathfrak R$ の線型独立な元によって表せるからである。

したがって、すべての元が $\mathfrak R$ の線型独立な元によって表されているとき、等号の定義は $\overline{\mathsf{P}}$ における係数の等号となる。それゆえ、$\mathfrak R$ と $\overline{\mathfrak R}$ の双方、または $\overline{\mathsf{P}}$ と $\overline{\mathfrak R}$ の双方に属する元については、それぞれそこで成り立つ等号と一致する。一方、$\overline{\mathfrak R}$ のその他の元については、共通部分に関する仮定と、さらに置いた条件とにより、$\mathfrak R$ および $\overline{\mathsf{P}}$ で成り立つ等号は、これらの元の定義で要求した一意性以上のことを何も述べない。\srcfn{2)}{この仮定がなければ、$\overline{\mathsf{P}}$ に属するが $\mathsf{P}$ には属さない元 $\bar c$ が少なくとも一つ存在して、$\bar c=\bar c e=\gamma$ が成り立つことになる。したがって、$\mathfrak R$ における等号の定義により、$e$ と $\gamma$ は $\mathsf{P}$ に関しては線型独立であるが、$\overline{\mathsf{P}}$ に関しては線型従属となる。$\overline{\mathsf{P}}$ の元と $\mathfrak R$ の元との間の関係のため、上の等号の定義は不可能になる。たとえば、基礎体を中間体で置き換えたときに有限拡大体の次数が下がることを考えればよい。\par \protect\Example{70}これに対して、上の拡大は新しい零因子が現れうることによって特徴づけられる。たとえば、有理係数 $\mathsf{P}$ の多項式領域の、$x^2+1$ を法とする剰余類環は、零因子をもたない環であって体 $\mathsf{P}(\sqrt{-1})$ と同型であるが、係数を $\mathsf{P}(\sqrt{-1})$ に取る多項式領域へ移ると、$(x+i)(x-i)=(x^2+1)$ である一方、どちらの因子も $x^2+1$ では割り切れないことに対応して、零因子が現れる。\par 同様のことは、たとえば任意の有限数体についても成り立つ。これは、高次複素数について \emph{Dedekind} が最初に表明した見解である。この点については §\,6, 4 の末尾を参照されたい。} \NFolio{31}{87}同様に、和と積の一意性を要求しても、それ以上の関係は生じない。等しい元は係数ごとに等しいと仮定でき、したがって形式的に同じ和と積の表示を与えるからである。

これで、環演算のすべての公理が満たされることを直ちに確かめられる。したがって、\emph{環添加によって生成される拡大環} $\mathfrak R[\overline{\mathsf{P}}]$ \emph{は常に存在する}。

3. \emph{$\mathfrak R$ と $\overline{\mathfrak R}$ におけるイデアル。} $\mathfrak a$ が $\mathfrak R$ のイデアルであるとき、加群積 $\overline{\mathfrak R}\mathfrak a$ は $\overline{\mathfrak R}$ のイデアル $\overline{\mathfrak a}$ となり、これを $\mathfrak a$ の\emph{拡大イデアル}という。同時に、$\overline{\mathfrak a}$ は $\overline{\mathfrak R}$ 内で $\mathfrak a$ から生成されるイデアルである。それは、和を毎回有限個の元について取った線型結合 $\sum \bar c_i \alpha_i$ のすべてからなり、ここで $\alpha_i$ は $\mathfrak a$ のすべての元を、$\bar c_i$ は $\overline{\mathsf{P}}$ のすべての元を遍歴する。

$\overline{\mathfrak b}$ が $\overline{\mathfrak R}$ のイデアルであるとき、共通部分 $[\overline{\mathfrak b},\mathfrak R]$ は $\mathfrak R$ のイデアル $\mathfrak b$ となり、これを $\overline{\mathfrak b}$ の\emph{縮約イデアル}という。\srcfn{1)}{\emph{H. Grell}（83 頁の注\textsuperscript{6)}で引用した論文）の記号による。} \emph{$\mathfrak R$ のすべてのイデアル $\mathfrak a$ は縮約イデアルである}。すなわちその拡大イデアル $\overline{\mathfrak a}$ の縮約イデアルである。実際、$[\mathfrak R,\overline{\mathfrak a}]$ の任意の元 $\alpha$ は $\sum \bar c_i \alpha_i$ の形をし、ここで $\alpha_i$ は $\mathsf{P}$ または $\overline{\mathsf{P}}$ に関して線型独立であると仮定してよい。したがって、元 $\alpha,\alpha_i$ は $\overline{\mathfrak R}$ において線型従属となり、等号の定義により $\mathfrak R$ においても線型従属となる。それゆえ、$\alpha$ は $\mathfrak a$ に\emph{属する}。逆も成り立つので、$\mathfrak a$ は $[\mathfrak R,\overline{\mathfrak a}]$ に等しい。

\emph{$\overline{\mathfrak p}$ が $\overline{\mathfrak R}$ の素イデアルであるとき、$\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ は $\mathfrak R$ の素イデアルとなる。} 実際、第二同型定理\srcfn{2)}{「イデアル論」§\,4, 3。同論文では、この定理は同じ環のイデアルについてだけ述べられている。しかし、同じ考察により、上の形の定理が $\overline{\mathfrak R}$ の任意のイデアル $\overline{\mathfrak a}$ についても成り立つことが分かる。実際、環準同型 $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ は、$\overline{\mathfrak R}$ の部分環 $\mathfrak R$ に対して環準同型 $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$ を誘導する。この準同型のもとで零元に対応するのは、$[\mathfrak R,\overline{\mathfrak a}]$ のすべての元であり、またそれらだけである。したがって、環同型 $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$ が得られる。このとき、右辺と左辺の類は $\mathfrak R$ の同じ元によって代表させることができる。証明の各段階で、各元にはそれが代表する類が対応づけられるからである。} により、剰余類環 $\mathfrak R\,|\,\mathfrak p$ は $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$ の一つの部分環と同型であり、したがって零因子をもたない環である。すなわち、次の環同型が成り立つ。$
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
     \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}]
$ ここで $(\mathfrak R,\overline{\mathfrak p})$ は、加群 $\mathfrak R$ と $\overline{\mathfrak p}$ の和、すなわち最大公約数を表す。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,2. 有限階数の環。直和としての表示。}
\end{center}\nopagebreak[4]

1. \emph{有限階数の環。} $\mathfrak A$ が有限 $\mathsf{P}$-加群であるならば、$\mathfrak A$ は $\mathsf{P}$ に関して有限階数、たとえば階数 $k$ をもつ。すなわち、$\mathfrak A$ には $\mathsf{P}$ に関して線型独立な元が $k$ 個存在するが、それより多くは存在しない。したがって、$\mathfrak A$ の元からなる、$\mathsf{P}$ に関して線型独立な $k$ 元系は、どれも $\mathfrak A$ の加群基底をなす。有限階数の $\mathsf{P}$-加群 $\mathfrak B$ が、\emph{同じ}有限階数をもつ別の加群 $\mathfrak A$ で割り切れる、すなわち $\mathfrak B\equiv0\,(\mathfrak A)$ であるならば、両者は同一である。

\emph{これ以後、$\mathfrak R$ は $\mathsf{P}$ に関して有限階数 $n$ をもつものと仮定する。} このとき、$\mathfrak R$ 内の任意の $\mathsf{P}$-加群は有限階数をもつ。したがって、$\mathfrak R$ 内の \NFolio{31}{88}$\mathsf{P}$-加群からなる任意の真の約数鎖では、各加群の階数は直前の加群の階数より大きく、真の倍数鎖では直前の加群の階数より小さくなければならない。したがって、これらの鎖はいずれも有限段で終わる。とくに、\emph{$\mathfrak R$ のすべてのイデアルからなる系について「二重鎖条件」が成り立つ。}

ここから、$\mathfrak R$ の素イデアル $\mathfrak p$ は、単位イデアルと異なる真の約数をもたないことが従う\srcfn{1)}{「イデアル論」§\,7, 2。}。したがって、\emph{単位イデアルと異なる素イデアルを法とする剰余類環} $\mathfrak R\,|\,\mathfrak p$ \emph{は体となる}。$\mathfrak q$ が $\mathfrak p$ に属する準素イデアル、すなわち $\mathfrak q\equiv0\,(\mathfrak p)$ かつ $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$ であるならば、\emph{剰余類環} $\mathfrak R\,|\,\mathfrak q$ \emph{は準素環となる}。すなわち、各零因子のある冪が零となり（しかもこの場合には $\varrho$ 乗がすでに必ず零となる）環であり、$\mathfrak R\,|\,\mathfrak q$ \emph{は零因子と単元だけを含む}。最後の主張は、$\mathfrak p$ で割り切れない任意のイデアルが $\mathfrak p$ と互いに素となり、したがって $\mathfrak q$ とも互いに素となることから直ちに従う。

二重鎖条件と単位元の存在からさらに、\emph{$\mathfrak R$ の任意のイデアル $\mathfrak a$ は、有限個の、どの二つも互いに素な準素イデアルの積として一意に表される}ことが従う\srcfn{2)}{「イデアル論」§\,7, 3、定理 V。}。これらが互いに素であるため、この積は最小公倍数に等しく、剰余類環 $\mathfrak R\,|\,\mathfrak a$ を準素環の直和として表すことに対応する。\srcfn{3)}{「イデアル論」§\,4, 5。本稿の現在のまとめ方で付け加えた内容は、文献の多くの箇所に散在している。} すなわち、$\mathfrak R\,|\,\mathfrak a$ はこれらの環の最大公約数となり、$\mathfrak R\,|\,\mathfrak a$ の各元は、この直和において一意に和として表される。

2. \emph{有限階数の環の、準素環の直和としての表示。} $\mathfrak R$ の零イデアルの表示が \[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
      =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r];
\] によって与えられているとし、これに対応する直和表示を \[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\quad i\ne k\text{ のとき},
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i.
\] とする。このとき $\mathfrak R_i$ は $\mathfrak R$ のイデアルとなり、実際、\[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\] \[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r,
\] となる。また、$\mathfrak R_i$ \emph{は剰余類環} $\mathfrak R\,|\,\mathfrak q_i$ \emph{と同型}となる。すなわち、$\mathfrak R_i$ の各元 $\gamma_i$ には、$\mathfrak R\,|\,\mathfrak q_i$ において $\gamma_i$ によって代表される剰余類が対応する。\srcfn{4)}{「イデアル論」§\,4, 5。} $\mathfrak a$ を $\mathfrak R$ の任意のイデアルとすると、分配法則により \[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\] を得る。ここで $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$ であるから、\emph{成分} $\mathfrak a_i$ は $\mathfrak R_i$ のイデアルであると同時に $\mathfrak R$ のイデアルでもある。イデアルとして、$\mathfrak a_i$ は $\mathfrak R_i$ 自身と同様に有限 $\mathsf{P}$-加群である。和が\emph{直}和であるため、それらの階数の和はそれぞれ $\mathfrak a$ または $\mathfrak R$ の階数に等しい。

\NFolio{31}{89}単位元の和表示が \[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\quad i\ne k\text{ のとき},
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\] によって与えられているとき、$\mathfrak R$ の任意の元 $\gamma$ の表示は \[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
      =\gamma_1+\cdots+\gamma_r,
\] によって一意に与えられる。ここで\emph{成分} $\gamma_i=\gamma_i\varepsilon_i$ は $\mathfrak R_i$ の元であり、同時に $\mathfrak R_i=\mathfrak R\varepsilon_i$ が従う。「直交関係」から \[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r;
\] を得る。したがって $\gamma_i\delta_i$ は積の第 $i$ 成分となり、同様に $\gamma_i+\delta_i$ は和の第 $i$ 成分となる。これらの事実は、$\mathfrak R$ から $\mathfrak R_i$ への準同型からも従う。

環 $\mathfrak R_i$ は\emph{$\mathsf{P}$ と同型な部分体} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$ \emph{を含み}、$\mathsf{P}_i$ \emph{に関して有限階数}をもつ。この階数は、$\mathfrak R_i$ が $\mathsf{P}$\emph{-加群として}もつ\emph{階数に等しい}。実際、$\mathsf{P}$ の各元 $c$ について $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$ となる。したがって、$c\ne0$ ならば $c\varepsilon_i\ne 0$ であり、$\mathsf{P}$ から $\mathsf{P}_i$ への準同型は同型となる。さらに、$\mathfrak R_i$ の元の $\mathsf{P}$ に関する任意の線型従属関係は、$\varepsilon_i$ を掛けることにより $\mathsf{P}_i$ に関する線型従属関係へ移る。逆に、$\mathsf{P}_i=\mathsf{P}\varepsilon_i$ であるため、$\mathsf{P}_i$ に関する任意の関係は同時に $\mathsf{P}$ に関する関係を与える。したがって、$\mathsf{P}$ に関する階数と $\mathsf{P}_i$ に関する階数は一致する。

3. \emph{拡大環の直和表示。} $
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r
$ であるとする。このとき、\emph{$\overline{\mathfrak R}$ には} $
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
$ \emph{という表示が成り立つ}。ここで $\overline{\mathfrak R}_i$ は、\emph{$\overline{\mathfrak R}$ における $\mathfrak R_i$ の拡大イデアル}を表し、同時に\emph{$\overline{\mathfrak R}$ 内で $\mathfrak R_i$ から生成される環}を表す。実際、$(0)=\mathfrak q_1\cdots\mathfrak q_r$ に $\overline{\mathfrak R}$ を掛けると、積表示 $(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$ が得られ、したがって $\overline{\mathfrak q}_i$ は再びどの二つも互いに素となる。それゆえ $\overline{\mathfrak R}$ の直和表示が得られる。そして、この表示の第 $i$ 成分は $
   \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r
$ で与えられるから、これは $\mathfrak R_i$ の拡大イデアルに等しい。しかし §\,1, 3 により、この拡大イデアルは、$\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$ に関して $\mathfrak R_i$ から作られる拡大環 $\mathfrak R_i[\overline{\mathsf{P}}_i]$ と同一である。したがって、\emph{拡大に際しては個々の成分をそれぞれ拡大すれば足りる}。その際、$\overline{\mathfrak R}_i$ は一般にはもはや準素環ではない。

\emph{4. 第一種および第二種の素イデアル。} 1 により、単位イデアルと異なる任意の素イデアルを法とする剰余類環 $\mathfrak R\,|\,\mathfrak p$ は体となる。この体は $\mathsf{P}$ と同型な部分体 $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$ を含む。というのも、$\mathfrak p$ は $\mathsf{P}$ の零でない元を含みえないからである。したがって、$(\mathsf{P})$ は、$\mathsf{P}$ の元を代表元にもつ剰余類全体にほかならない\srcfn{1)}{第二同型定理についての §\,1, 3 の注を参照。}。剰余類環 $\mathfrak R\,|\,\mathfrak p$ は $(\mathsf{P})$ に関して有限階数をもち、したがって有限代数拡大体となる。この拡大が第一種であるか第二種であるかに応じて\srcfn{2)}{\emph{Steinitz} のよく知られた用語では、代数拡大は、その各元が、ある適当な拡大体においてすべて相異なる一次因子に分解する素関数の零点であるとき第一種と呼ばれ、そうでないとき第二種と呼ばれる。}、$\mathfrak p$ を第一種または第二種の素イデアルと呼ぶ。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,3. 完全可約環。}
\end{center}\nopagebreak[4]

1. 環 $\mR$ は、その零イデアルの積表示（§\,2, 2）におけるすべての準素成分が\emph{素イデアル}であるとき、\emph{完全可約}であるという。あるいは、§\,2, \NFolio{31}{90}1 および 2 によりこれと同じことであるが、$\mR$ が\emph{有限個の体の直和}として表されるときである。完全可約環は、その\emph{すべての}素イデアルが\emph{第一種}であるとき（§\,2, 4）、\emph{第一種の完全可約環}といい、そうでない場合には\emph{第二種の完全可約環}という。

したがって、$\mathsf{P}$ が完全体ならば、第一種の完全可約性しか起こらない。とりわけ、代数閉体の場合には常にそうである。以下では特に、$\overline{\mathsf{P}}$ は $\mathsf{P}$ から導かれる代数閉体を表すものとし、$\bR$ は $\mR[\overline{\mathsf{P}}]$ に等しいものとする。

2. \emph{定理。環 $\mR$ が第一種の完全可約環であることと、代数閉体 $\overline{\mathsf{P}}$ による拡大環 $\bR=\mR[\overline{\mathsf{P}}]$ が完全可約（第一種）であることとは同値である。}

証明は三段階に分けて行う。

2a. \emph{$\bR$ の完全可約性、より一般には任意の拡大環の完全可約性から、$\mR$ の完全可約性（第一種または第二種）が従う。}\par 実際、仮定により、$\bR$ の零イデアルは素イデアルの最小公倍数として $
        (\overline{0})=[\bp_1,\ldots,\bp_s]
$ と表される。共通部分をとることにより、$\mR$ では零イデアルの表示 $
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]]
$ が得られ、イデアル $[\mR,\bp_i]$ は §\,1, 3 により素イデアルである。

2b. \emph{$\mR$ の第一種の完全可約性から、$\bR$ の（第一種の）完全可約性が従う。さらに一般に、$\mR$ と $\bR$ の任意の中間環も第一種の完全可約環となる。}

§\,2, 3 により、$\mR$ の直和表示には $\bR$ の対応する直和表示が存在し、その各成分 $\bR_i$ は拡大環 $\mR_i[\overline{\mathsf{P}}_i]$ となる。ここで $\overline{\mathsf{P}}_i$ は、成分 $\mR_i$ の、$\mathsf{P}$ と同型な部分体 $\mathsf{P}_i$ の拡大体であって、$\overline{\mathsf{P}}$ と同型なものである。したがって、\emph{個々の}成分 $\mR_i$ だけを考えればよい。よって一般性を失わず、$\mR$ は\emph{体}であり、しかも\emph{その部分体 $\mathsf{P}$ の第一種有限拡大体}であると仮定できる。したがって、$\mR$ は $\mathsf{P}$ に\emph{一つの}（第一種の）原始元を添加することによって生成される。言い換えると、$\mR$ は\emph{剰余類環 $\mathsf{P}[x]\,|\,f(x)$ と同型}である。ここで $f(x)$ は、一つの不定元 $x$ の多項式領域 $\mathsf{P}[x]$ における\emph{第一種の素関数}を表す。$\Omega$ を $\mathsf{P}$ の拡大体とすると、$\Omega[x]\,|\,f(x)$ は $\mR[\Omega]$ と同型となる。実際、$\mathsf{P}[x]$ から $\Omega[x]$ へ移るとき、剰余類環の階数は変わらず $f(x)$ の次数に等しいので、これはまさに §\,1, 2 で述べた拡大環の構成である。$\Omega[x]$ において $f(x)$ は、どの二つも互いに素な第一種の素関数に分解し、その各々が $\Omega[x]$ の素イデアルを生成する。したがって、$\Omega[x]\,|\,f(x)$ は第一種の完全可約環となり、\emph{同型であることから} $\mR[\Omega]$ \emph{も第一種の完全可約環となる}。これは任意の拡大体 $\Omega$、とくに代数閉体 $\overline{\mathsf{P}}$ について成り立つので、2b が証明された。

2c. \emph{$\mR$ が第二種の完全可約環であるならば、$\bR$ は完全可約ではない。}

2b と同様に、$\mR$ を\emph{体}、それも $\mathsf{P}$ \NFolio{31}{91}の\emph{第二種有限拡大体}であると仮定すれば十分である。$\bR$ の準素環の直和としての表示に、少なくとも\emph{一つの真の準素成分}が現れることを示さなければならない。そのためには、ある冪が零となる $\bR$ の零でない元が存在することを示せば十分である。実際、$\bar\beta\ne0$ ならば、少なくとも\emph{一つの}成分について $\bar\beta_\lambda\ne0$ でなければならず、$\bar\beta^\sigma=0$ ならば $\bar\beta_\lambda^\sigma=0$ でなければならない（§\,2, 2、$\bR$ から $\bR_\lambda$ への準同型）。したがって、$\bR_\lambda$ は体ではない。

$\gamma$ を $\mR$ の指数 $f\geqq 1$ の第二種の元とし、$
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
$ を、$\gamma$ が $\mathsf{P}$ に関して満たす最低次数の方程式とする。ここで $p$ \protect\Example{6}は $\mathsf{P}$ の標数を表す。したがって、$\mR$ の元 $
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
$ は $\mathsf{P}$ に関して線型独立であり、等号の定義により、$\bR$ においても $\overline{\mathsf{P}}$ に関して線型独立のままである。そこで $
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k}
$ とおく。このとき $G(\gamma)$ は $\bR$ の\emph{零でない}元となる。実際、$p>1$ かつ $f\geqq1$ であるから、$kp^{f-1}$ は常に $kp^f$ より小さく、$G(\gamma)$ に現れる $\gamma$ の冪の間に従属関係はありえない。一方、$(G(\gamma))^p$ は $F(\gamma)$ に等しく、したがって零となる。これで 2c が証明された。

2a と 2c から、$\bR$ の完全可約性（第一種）は $\mR$ の第一種の完全可約性を導く。2b から逆が従う。これで 2 の\emph{定理}が\emph{証明された}。

3. \emph{系。$\mR$ が第一種の完全可約環であるならば、$\bR$ は階数一の環、したがって $\overline{\mathsf{P}}$ と同型な体の直和となる。このような階数一の環への分解は、$\Omega$ を $\mathsf{P}$ の有限拡大体とする環 $\mR[\Omega]$ の中にすでに存在する。}

実際、2b により $\bR$ は\emph{体}の直和となる。これらの体は、$\overline{\mathsf{P}}$ と同型な部分体（§\,2, 2）の有限拡大体であるが、$\overline{\mathsf{P}}$ が代数閉体であるため、その部分体と一致する。したがって \[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n
        \quad\hbox{ただし}\quad e=\bar\varepsilon_1+\cdots+\bar\varepsilon_n;
\] となり、$e$ の成分 $\bar\varepsilon_\lambda$ は同時に $\bR$ の（線型独立な）加群基底をなす。

§\,1, 2 に従って $\bar\varepsilon_\lambda$ を、$\mR$ の元 $\gamma$ の $\overline{\mathsf{P}}$ 係数による線型結合として表すと、係数全体が $\mathsf{P}$ の\emph{有限}拡大体 $\Omega$ を定める。したがって $\bar\varepsilon_\lambda$ は $\mR[\Omega]$ \NFolio{31}{92}に属し、加群基底の性質から $
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
$ となる。ゆえに、$\mR[\Omega]$ の中ですでに階数一の環への分解が成り立ち、$\mR[\Omega]$ と $\bR$ の任意の中間環における分解不能な成分は、$\Omega\bar\varepsilon_\lambda$ の拡大環として得られる。\srcfn{1)}{このような最小の拡大体 $\Omega$ は、$\mR$ の成分 $\mR_i=\mR\varepsilon_i$ によって定まる \emph{Galois} 体の合成体として特徴づけられる。実際、2b に従って $\mathsf{P}[x]\,|\,f_i(x)$ が各成分 $\mR_i$ と同型になるように $f_i(x)$ を選ぶ。$\Omega^{(i)}$ を、$\overline{\mathsf{P}}$ に含まれ、$f_i(x)$ を一次因子に分解するのにちょうど十分な \emph{Galois} 拡大体とし、$\Omega$ をすべての $\Omega^{(i)}$ の合成体とする。$f_i(x)$ の一次因子への分解には、$\Omega^{(i)}[x]\,|\,f_i(x)$ を階数一の体の直和として表す表示が対応し、しかも $\Omega^{(i)}$ はそのような表示が成り立つ最小の拡大体である。したがって、同型であることから $\mR_i[\Omega^{(i)}\varepsilon_i]$ についても同じことが成り立ち、ひいては $\mR[\Omega]$ についても成り立つ。}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,4. 行列表現、}\\
\textbf{有限階数の環におけるトレースと判別式。}
\end{center}\nopagebreak[4]

この節と次節では、数体および関数体のオーダーも含めるため、基礎となる環に関する仮定をこれまでよりも少し一般的なものとする。本質的には既知の事柄を一般的かつ一様な形で定式化することが目的である。

\emph{仮定。} $\mR$ は零因子をもたない環 $\Sigma$ の拡大環であり、$\mR$ の単位元はすでに $\Sigma$ に属するものとする。$\mR$ の中の任意の $\Sigma$-加群、したがって特に $\mR$ 自身には、$\Sigma$ に関して線型独立な元からなる有限加群基底が少なくとも一つ存在するものとする。さらに、$\alpha_1,\ldots,\alpha_s$ と並んで $\beta_1,\ldots,\beta_s$ が同じ $\Sigma$-加群の線型独立な加群基底となるのは、その変換行列式が $\Sigma$ の単元であるとき、かつそのときに限る。

この仮定は、これまで考察してきた有限階数の環については明らかに満たされ、その場合には $\Sigma$ は体 $\mathsf{P}$ となる。また、数体および関数体のオーダーについても満たされ、その場合には $\Sigma$ はそれぞれ有理整数の環または汎関数領域となる。\srcfn{2)}{「イデアル論」§\,3 を参照。}

1. \emph{$\mR$ に準同型な行列環。} $\alpha_1,\ldots,\alpha_s$ をイデアル $\ma$ の（線型独立な）$\Sigma$-加群基底とし、$\gamma$ を $\mR$ の任意の元とする。このとき $\gamma\alpha_i$ も $\ma$ に属するので、$\Sigma$ の係数をもつ次の等式が成り立つ。\srcfn{3)}{$\Sigma$ の元はラテン文字で表す。} \[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\] あるいは、$(\tau_1,\ldots,\tau_s)$ が各場合にこれらの元からなる一行行列を表すものとすれば、行列の形では \[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\] となる。

\emph{$\gamma$ が $\mR$ のすべての元を遍歴するとき、基底 $\alpha_i$ によって対応づけられる行列 $C$ 全体は、準同型な環 $R_\alpha$ をなす。また $R_\alpha$ は剰余類環 $\mR\,|\,((0):\ma)$ と同型である。ここで $(0):\ma$ は、零イデアルの $\ma$ \NFolio{31}{93}によるイデアル商を表す。} 実際、差 $\beta-\gamma$ には明らかに $B-C$ が対応し、積についても同様である。というのも \[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}.
\] となるからである。\srcfntext{1)}{\hypertarget{\Here-p31-p93-n1}{}この表記は、$\mR$ が非可換環であり、$\Sigma$ の元がすべての元と可換であると仮定する場合にも、そのまま保たれるように定められている。} とりわけ、$\Sigma$ の元 $c$ には対角行列 $cE$ が対応する。ここで $E$ は、単位元 $e$ に対応する行列 $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$ を表す。さらに、零行列が対応するのは $\gamma\ma$ が零イデアルとなる元 $\gamma$ のすべてであり、かつそれらに限るので、上に述べた同型が得られる。

\emph{$\ma$ の基底 $\bar\alpha$ は、$R_\alpha$ と同型で、しかも同値な行列環 $R_{\bar\alpha}=P^{-1}R_\alpha P$ を生成する。} 実際、$\bar\alpha_1,\ldots,\bar\alpha_s$ を別の（線型独立な）$\Sigma$-加群基底とすれば、$
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P
$ であり、行列 $P$ の行列式は $\Sigma$ の単元である。従って \[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar\alpha_1,\ldots,\bar\alpha_s)P^{-1}CP\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}\quad\hbox{または}\quad R_{\bar\alpha}=P^{-1}R_\alpha P.
\]

2. \emph{イデアル類と表現類。} $\mR$ の二つのイデアル $\ma$ と $\mb$ は、$\mR$\emph{-加群とみなして}\emph{同型}であるとき、\emph{同じイデアル類}に属する。すなわち、それらの元の間に、差と $\mR$ の同じ元による乗法とが対応するような一対一対応があり、$\mR$ の任意の $\gamma$ に対して $\alpha\simeq\beta$ から常に $\gamma\alpha\simeq\gamma\beta$ が従うときである。

1. の行列表現によって生成される二つの環 $R_\alpha$ と $R_{\bar\alpha}$ は、\emph{同値}であるとき、\emph{同じ表現類}に属する。すなわち、$R_{\bar\alpha}=P^{-1}R_\alpha P$ となるような（ユニモジュラー）行列 $P$ が存在するときである。\srcfn{2)}{特殊な場合には解決されている次の問題、すなわち、\emph{すべての}準同型な行列環が、場合によっては線型従属な基底も許すことによって、1. に従い $\mR$ のあるイデアルから生成されるかどうかという問題には、ここでは立ち入らない。定義上、表現類を構成するのは、1. に従い $\mR$ のイデアルから生成される行列環だけである。}

\emph{イデアル類と表現類は一対一に対応する。} 1. では、同一のイデアルの異なる加群基底から生成される環 $R_\alpha$ と $R_{\bar\alpha}$ が、同じ表現類に属することを示した。しかしさらに、同じイデアル類に属する異なるイデアル $\ma$ と $\mb$ からも、同じ表現類に属する環が生成される。実際、$\ma$ の基底 $\alpha_1,\ldots,\alpha_s$ に同型によって対応する $\mb$ の基底を $\beta_1,\ldots,\beta_s$ とする。このとき $\gamma\alpha_i$ と $\gamma\beta_i$ が互いに対応し、同様に $c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ と $c_{1i}\beta_1+\cdots+c_{si}\beta_s$ も互いに対応する。したがって、環 $R_\alpha$ と $R_\beta$ は同一になる。

逆に、$R_\alpha$ と $R_{\bar\beta}$ が同じ表現類に属するとする。すなわち $R_{\bar\beta}=P^{-1}R_\alpha P$ であり、ここで $\alpha_i$ は $\ma$ の基底を、$\bar\beta_i$ は $\mb$ の基底をなすものとする。このとき $
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
$ によっても $\mb$ の一つの基底が得られ、$R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$ となる。そこで、$\ma$ の各元 $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ に $\mb$ の元 $\beta=c_1\beta_1+\cdots+c_s\beta_s$ を対応させる。この対応は一対一であり、和と差も互いに対応する。さらに $R_\alpha=R_\beta$ から、$\gamma\alpha_i$ \NFolio{31}{94}と $\gamma\beta_i$ も互いに対応することが従う。なぜなら、それらはそれぞれ $\alpha_i$ と $\beta_i$ の同じ線型形式によって表されるからである。したがって一般に $\gamma\alpha$ と $\gamma\beta$ が対応し、イデアル $\ma$ と $\mb$ は同じイデアル類に属する。単位イデアルの類を \emph{主類} と呼ぶ。したがって、$\mR$ の任意の基底は、表現類として主類を与える。

3. \emph{類に関する元のトレース。} $C$ を、$R_\alpha$ において $\mR$ の元 $\gamma$ に対応する行列とする。$R_\alpha$ から $R_{\bar\alpha}$ への移行により、行列式 $|C|$、さらに一般に、$t$ を不定元とするときの $|tE-C|$ は表現類の不変量であることが分かる。したがって 2 により、これは同時にイデアル類の不変量、すなわち、略していう \emph{類不変量} である。ゆえに $|tE-C|$ における $t$ の各係数は類不変量となる。特に、$(-t^{s-1})$ の係数を \emph{類に関する $\gamma$ のトレース} と呼ぶことにする。記号で書けば $S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$ である。$t$ を含まない係数 $\pm|C|$ を、類に関する $\gamma$ の\emph{ノルム}と呼ぶ。

\emph{固定した類 $(\ma)$ に関するトレース $S_{(\ma)}(\gamma)$ の全体は一つの $\Sigma$-加群をなし、$\Sigma$-加群とみなした $\mR$ はこの加群へ準同型に写る。} 実際、1 で証明した $\mR$ から $R_\alpha$ への環準同型により $(\beta-\gamma)\sim(B-C)$ および $c\beta\sim cEB=cB$ となる。したがってトレースについて $S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$ および $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$ が従い、加群性と準同型性が得られる。

\emph{注意：$\mR$ が零因子をもたない環ならば、元のトレースは類に依存せずに定まる。したがって単にトレースと呼ぶことができ、ノルムについても同様である。} 実際、零因子をもたない環の場合、零イデアルとは異なる各イデアルは環と同じ階数をもつ。したがって、イデアルの各基底は商体において同時に単位イデアルの基底となる。ゆえに、すべてのトレースとノルムは商体において同時に単位イデアルによって生成され、そのため $\mR$ において類に依存しない。

4. \emph{類に関するイデアルの判別式。} イデアルと類の不変量として現れるのは、判別式そのものではなく、そこから $\Sigma$ において導かれる主イデアルである。

実際、$\varrho_1,\ldots,\varrho_r$ と $\bar\varrho_1,\ldots,\bar\varrho_r$ を、$\mR$ のイデアル $\mathfrak r$ の二組の（線型独立な）$\Sigma$-加群基底とする。\emph{行列式} $|S_{(\ma)}(\varrho_i\varrho_k)|$ と $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ は、$\Sigma$ \emph{のある単元の平方を因子としてのみ異なる}。実際、このことは二つの行列式 $|(\varrho_i\varrho_k)|$ と $|(\bar\varrho_i\bar\varrho_k)|$ について成り立つ。これらは、$\varrho$ と $\bar\varrho$ の間の変換行列式の平方を因子として異なるからである。3 で証明した加群準同型により、$S_{(\ma)}(\varrho_i\varrho_k)$ と $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ の間には、$\varrho_i\varrho_k$ と $\bar\varrho_i\bar\varrho_k$ の間と同じ線型関係が成り立つ。したがって、共変的な変換であることから、行列式にも同じ因子が掛かる。

任意の行列式 $|S_{(\ma)}(\varrho_i\varrho_k)|$ を、単元の平方倍を除いて定まる \emph{類 $(\ma)$ に関する $\mathfrak r$ の判別式} と呼ぶ。また、そこから $\Sigma$ において導かれる主イデアルを \emph{判別イデアル} と呼ぶ。

\emph{注意：$\mR$ が零因子をもたない環ならば、イデアルの判別式は、基礎として選んだ類に依存しない。}

というのも、3 により、この独立性は行列式をなす各要素について個別に成り立つからである。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,5. 類の直和。}
\end{center}\nopagebreak[4]

1. \emph{イデアル類または表現類の直和。} イデアル $\ma$ が直和 $\ma=\mb+\mc$ であるとする。同型により、この類に属する任意のイデアル \NFolio{31}{95}$\bar\ma$ も直和となり、$\bar\ma=\bar\mb+\bar\mc$ と書ける。ここで、これらのイデアルを $\mR$-加群とみなすとき、$\bar\mb$ は $\mb$ に、$\bar\mc$ は $\mc$ にそれぞれ同型である。したがって、\emph{イデアル類の直和} およびその \emph{成分類} について語ることができる。

ある表現類に属する環 $R_\alpha$ が、$R_\alpha$ のイデアルでもある部分環の直和であるとする。同型により、このことはその表現類に属する任意の環 $R_{\bar\alpha}$ についても成り立ち、対応する成分はそれぞれ同値な環となる。したがって、\emph{表現類の直和} およびその \emph{成分類} について語ることができる。

\emph{イデアル類の直和には表現類の直和が対応する。この意味で、類の直和ということにする}\srcfn{1)}{表現類の直和がすべて、どの程度イデアル類の直和によって生成されうるかという問題には、ここでも立ち入らない。}。$\beta_1,\ldots,\beta_l$ を $\mb$ の基底、$\gamma_1,\ldots,\gamma_m$ を $\mc$ の基底とする。直和であることから、$\beta$ と $\gamma$ を合わせたものは $\ma$ の（線型独立な）基底 $\alpha$ をなす。この基底によって生成される行列環を $R_\alpha$ とすると、$\mR$ の任意の元 $\delta$ に対応する $R_\alpha$ の行列は $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ の形をとる。そこで、$R^{(\beta)}$ を $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$ という形の行列すべてからなる系として定め、$R^{(\gamma)}$ も同様に定める。このとき示すべきことは、$R^{(\beta)}$ と $R^{(\gamma)}$ が $R_\alpha$ の部分環をなし、$R_\alpha$ が\emph{これらの直和}となること、また同時に、$R^{(\beta)}$ と $R^{(\gamma)}$ が、$\mb$ と $\mc$ から生成される環 $R_\beta$ と $R_\gamma$ にそれぞれ\emph{同型}となることである。

実際、$R^{(\beta)}$ には準同型によって、$\delta\mc$ が零となる $\mR$ の元 $\delta$ 全体、すなわちイデアル商 $(0):\mc$ に属する元全体が対応する。したがって、この準同型により $R^{(\beta)}$ は $R_\alpha$ のイデアルとなり、$R^{(\gamma)}$ についても同じことが成り立つ。$R_\alpha$ はこれらのイデアルの和となる。しかも、二つの環の積 $R^{(\beta)}R^{(\gamma)}$ が零となるので、この和は直和である。最後に、行列 $D^{(\beta)}$ を、$D^{(\beta)}$ と零だけを含む $R^{(\beta)}$ の行列に対応させる写像は、$R^{(\beta)}$ と $R_\beta$ の間の同型を与える。この意味で、$\ma$ のイデアル類の成分類 $(\mb)$ および $(\mc)$ には、$R_\alpha$ の成分類が対応する。

2. \emph{類の直和におけるトレースと判別式の挙動。} $\ma=\mb+\mc$ とし、トレース $S_{(\ma)}(\delta)$ を定める際に行列 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ を基礎に置くと、1. を考慮して次のことが読み取れる：

\emph{ある類に関して取った元のトレースは、その成分類に関して取ったトレースの和である。}

積 $\mb\mc$ が零となることから、さらに次のことが読み取れる：

\NFolio{31}{96}\emph{$\beta$ が $\mb$ の元であるならば、$S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$ となる。類 $(\ma)$ に関して取った $\beta$ のトレースは、類 $(\mb)$ に関して取ったトレースに等しい。}

これより、§\,4, 4. を考慮すると、さらに次が従う：

\emph{類 $(\ma)$ に関して取った成分イデアル $\mb$ の判別イデアルは、成分類 $(\mb)$ に関して取った $\mb$ の判別イデアルに等しい。}

そして最後に、次が得られる：

\emph{類 $(\ma)$ に関して取った $\ma$ の判別イデアルは、成分類に関して取った各成分の判別イデアルの積に等しい。} 実際、判別式の構成にもトレースの構成にも、直和に対応する $\beta,\gamma$ の基底を採用すると、類 $(\ma)$ に関して取った $\ma$ の判別イデアルの一つの基底は、次で与えられる：\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

3. \emph{拡大環への移行。} $\overline{\Sigma}$ を、$\Sigma$ の零因子をもたない拡大環であって、$\mR$ と $\overline{\Sigma}$ との共通部分が $\Sigma$ で与えられるものとする。また、$\overline{\Sigma}$ を添加して得られる拡大環 $\bR=\mR[\overline{\Sigma}]$ は、§\,1, 2. と同様に、同じ階数をもつ環として定義されるものとする。

\emph{$\ma$ と $\mathfrak r$ を $\mR$ のイデアルとし、$\bar\ma$ と $\bar{\mathfrak r}$ を $\bR$ におけるそれらの拡大イデアルとする。このとき、類 $(\bar\ma)$ に関して取った $\bar{\mathfrak r}$ の判別イデアルもまた、類 $(\ma)$ に関して取った $\mathfrak r$ の判別イデアルの $\overline{\Sigma}$ における拡大イデアルとなる。}実際、$\ma$ または $\mathfrak r$ の任意の基底は、それぞれ $\bar\ma$ または $\bar{\mathfrak r}$ の $\overline{\Sigma}$-加群基底でもあるので、類 $(\bar\ma)$ に関する $\bar{\mathfrak r}$ の判別式の構成には、$\ma$ と $\mathfrak r$ の基底を基礎として用いることができる。したがって特に、主類 $(\bR)$ に関して取った $\bR$ の判別イデアルは、主類 $(\mR)$ に関して取った $\mR$ の判別イデアルの拡大イデアルとなる。このように定義された $\Sigma$ または $\overline{\Sigma}$ のイデアルを、簡単に\emph{環の判別イデアル}と呼ぶ。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,6. 第一種の完全可約性の判別式による判定条件。}
\end{center}\nopagebreak[4]

今後、$\mR$ は\emph{再び体} $\mathsf{P}$ \emph{の拡大環であると仮定}し、$\overline{\mathsf{P}}$ は $\mathsf{P}$ の\emph{拡大体}であるとする。第一種の完全可約性の必要十分条件は判別式が零でないことである、ということが以下で得られる。§\,5, 3. により、$\mR$ の判別イデアルは拡大環 $\bR=\mR[\overline{\mathsf{P}}]$ を用いて決定できる。さらに §\,5, 2. により、$\bR$ を加法的に構成する準素環だけを考察すれば十分である。したがって、まず準素環の判別イデアルを考察する。

1. \emph{特殊な $\mathsf{P}$-加群基底。} $\ma$ と $\mt$ が $\mR$ のイデアルであり、$\ma$ が $\mt$ \emph{で割り切れる}なら、\emph{$\ma$ の任意の基底} $\alpha_1,\ldots,\alpha_s$ は、元 $\tau_{s+1},\ldots,\tau_t$ を添加することにより、$\mt$ の（線型独立な）\emph{加群基底へ補うことができる}\srcfn{1)}{この基底によって与えられる任意の元 $\gamma$ の行列表現は、そのとき $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$ の形となる。逆に、$\mt$ によって与えられるこのような行列表現から、$\mt$ の倍数 $\ma$ の存在が従う。完全可約な場合、分解不能な成分は零イデアルまたは単位イデアルと異なるイデアルをもたないので、これらの成分イデアルの表現類にはこのような表現は現れえない。さらに、§\,5, 1. で与えられた類の直和に関する関係を加味すれば、\emph{文献で通常用いられる完全可約性の定義に到達する}。}。これは、体 $\mathsf{P}$ に関して仮定した有限階数から直ちに従う。

ここで $\mR$ は\emph{準素環であると仮定する}。$\mpideal$ を零イデアルの随伴素イデアル、$\varrho$ を指数とする。すなわち、$\mpideal^{\varrho}=(0)$、$\mpideal^{\varrho-1}\ne(0)$ である。このとき、$\mpideal^{\varrho-1}$ の基底を $\mpideal^{\varrho-2}$ の基底へ、一般には $\mpideal^{\lambda}$ の基底を $\mpideal^{\lambda-1}$ の基底へと順次補っていくことにより、$\mR$ の特殊な $\mathsf{P}$-加群基底が得られる。ただし、$\mR$ \NFolio{31}{97}は $\mpideal^0$ と数える。このような基底を用いて、次を示すことができる：

\emph{$\mR$ が準素環ならば、随伴素イデアル $\mpideal$ で割り切れる任意の元について、主類（§\,4, 2.）に関して取ったトレースは零となる。} 実際、$\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$ を、$\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$ を満たす、このような特殊な $\mathsf{P}$-加群基底とする。$\pi\equiv0\;(\mpideal)$ から $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$ が従う。したがって、この基底によって $\pi$ に対応する行列は対角線上に零しかもたず、$\pi$ のトレースは零となる。

2. \emph{代数閉部分環 $\mathsf{P}$ をもつ準素環の判別イデアル。} $\mR$ の零イデアルが\emph{素イデアル}であり、$\mathsf{P}$ が代数閉ならば、$\mR$ は階数一となり、したがって $\mathsf{P}$ と一致する（§\,3, 3.）。単位元 $e$ を加群基底に取ることができる。すると、$S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$ であり、\emph{判別イデアルは単位イデアルに等しい}。

さらに、代数閉部分環 $\mathsf{P}$ をもつ\emph{真の準素環の判別イデアル}は\emph{零イデアルに等しい}ことを示すことができる。$\mR$ について 1. で与えた特殊な加群基底を用いるか、あるいは単に $\mpideal$ の任意の基底を $\mR$ の基底へ補うと、剰余類環 $\mR\,|\,\mpideal$ が階数一の環となるため、$i_0$ は一に等しくなる。$\pi_{0,1}$ には、たとえば単位元 $e$ を取ることができる。すると、$e^2$ と異なるすべての基底積は $\mpideal$ で割り切れ、それらの主類に関して取ったトレースは零となる。したがって、判別式も少なくとも二行からなる行列式として零となる---$\mR$ は真の準素環と仮定されていたので、$e$ と異なる基底元を少なくとも一つもたなければならない---。この行列式では、$S_{(\mR)}(e^2)$ と異なるすべての要素が零となる。

3. \emph{定理。部分体 $\mathsf{P}$ に関して有限階数の環 $\mR$ が第一種の完全可約であるための必要十分条件は、その判別イデアルが $\mathsf{P}$ における単位イデアルであることである---言い換えれば、単元の平方倍を除いて定まる判別式が零でないことである。}

第一種の完全可約性は、§\,3, 2. の定理により、拡大環 $\bR=\mR[\overline{\mathsf{P}}]$ が完全可約であること、すなわち、その分解不能な成分が $\overline{\mathsf{P}}$ と同型な体となることと同じである。§\,5, 3. により、$\mR$ と $\bR$ \NFolio{31}{98}の判別イデアルは、同時に零イデアルとなるか、または同時に単位イデアルとなる。また、§\,5, 2. により、$\bR$ の判別イデアルは、各成分自身に関して取った各成分の判別イデアルの積となる。ただし、これら個々の判別イデアルは、2. で考察したもの---そこでは各成分は、それ自体で考察される環として現れ、$\bR$ のイデアルとしては現れない---から、それぞれ $\overline{\mathsf{P}}$ と同型な体 $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$ を $\overline{\mathsf{P}}$ 自身で置き換えることによって得られる。したがって、$\bR$ が完全可約であるとき、$\bR$ の判別イデアルは単位イデアルの積としてそれ自身単位イデアルとなる。これに対して、$\bR$ が完全可約でないとき、少なくとも一つの成分について判別イデアルが零イデアルに等しくなるので、$\bR$ の判別イデアルも零イデアルとなる。これで定理が証明された。

4. \emph{第一種の完全可約の場合における、共役元によるトレース、ノルムおよび判別式の表示。} §\,3, 3. により、第一種の完全可約の場合、$\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$ を階数一の環---すなわち $\Omega$ と同型な体---の直和表示とし、$\Omega$ をそのような表示が可能となる最小の拡大体とする。このとき、$\mR$ の $n$ 個の成分は $K_i\bar\varepsilon_i$ で与えられる。ここで各 $K_i$ は $\Omega$ の部分体であり、$\mR$ はそれぞれ $K_i$ に準同型に写る。以下、主類に関して取ったトレース、ノルムおよび判別式を、$K_i$ \emph{の元によって}\emph{表示する}。

$\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ を加群基底として採ると、各元 $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$ には行列 $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$ が対応する。このとき、$\gamma$ が $\mR$ の元ならば、$c_\lambda$ は $K_\lambda$ の元である。したがって、$S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$ となる。ここで $S(\gamma)$ と $N(\gamma)$ は、それぞれ主類に関して取ったトレースとノルムを表す。

さらに、$\alpha_1,\ldots,\alpha_n$ が $\mR$ の元からなる $\mR$ の加群基底を表すなら、判別式 $|S(\alpha_i\alpha_k)|$ はすべての $K_\lambda$ の元によって表示される。$\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$ とする。このとき、$\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$ であり、$S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$ であるから、\[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2.
\] となる。

特に、$\mR$ \emph{自身が体}、すなわち部分体 $\mathsf{P}$ の第一種拡大体であるなら、$\mR$ から $K_i$ への準同型は\emph{同型写像}となる。このとき $\mathsf{P}$ の元は自分自身に対応する---なぜなら $\mathsf{P}$ の成分は $\mathsf{P}\bar\varepsilon_i$ で与えられるからである。したがって $K_i$ は、すべて共通の包含体 $\Omega$ の中にあるので、$\mathsf{P}$ に関して互いに共役な体となる。しかも、上の零でない判別式 $|S(\alpha_i\alpha_k)|$ の行列式表示が示すように、$n$ 個の同型写像はすべて互いに異なる。

\NFolio{31}{99}\emph{$\mR$ が体であるなら、直和としての表示は、$K_1,\ldots,K_n$ において、Galois 拡大体の中にあり $\mR$ と同型である、$\mathsf{P}$ 上 $n$ 次の \protect\Example{95}$n$ \protect\Example{68}個の共役拡大体を与える。トレース、ノルムおよび判別式の表示は、共役元による周知の表示に帰着する。} ここで改めて強調しておくが、$\mR$ は $K_i$ と同値な体であると仮定されているだけであって、Galois 拡大体 $\Omega$ の中にある体であるとは仮定されていない\srcfn{1)}{これについては §\,1, 2. の最後の注を参照。}。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,7. 代数的数体または関数体の}\\
\textbf{オーダーに対する判別式定理。}
\end{center}\nopagebreak[4]

\textbf{1.} ここで考察する数体および関数体はすべて、整元の指定を伴う次の体型に従う---ただし、二つ以上の不定元をもつ代数関数の場合、および整係数の代数関数の場合には、汎関数領域の拡大が問題となる\srcfn{2)}{「イデアル論」§\,3, 3. および 4.}：

$\mH$ を、\emph{零因子をもたず}\emph{単位元をもつ}\emph{主イデアル環}（有理整数の環、ある体を係数とする一つの不定元の多項式領域、汎関数領域）とし、$\mathfrak{K}$ をその\emph{商体}とする。$\mL$ を $\mathfrak{K}$ の\emph{第一種有限拡大}とし、$\mS$ を $\mL$ に属する\emph{$\mH$ に関して整なすべての元からなる環}\srcfn{3)}{環に関して整な量の定義については、「イデアル論」§\,1, 3. を参照。} とする。\emph{$\mS$ の部分環で $\mH$ を含むものをすべてオーダーと呼び、$\mS$ 自身を主オーダーと呼ぶ。}

$\mS$ 内の各 $\mH$-加群、特にオーダーのすべてのイデアルおよびオーダー自身は、$\mH$ に関する\emph{線型独立な加群基底}をもつ\srcfn{4)}{「イデアル論」§\,3, 1.}。$\mL$ が $\mathfrak{K}$ に関して次数 $n$ であるならば、$\mH$ に関して階数 $n$ のオーダーに考察を限れば十分である。というのも、それより低い階数のオーダーはいずれも、商を作ることによって、$\mathfrak{K}$ と $\mL$ の中間体で、まさにその階数と同じ次数をもつものを生成し、その中間体についてもすべての仮定が保たれるからである。

したがって、任意の\emph{オーダー} $\mT$ は §\,4 および §\,5 の\emph{より一般的な仮定}\emph{が当てはまる}環であり、しかも零因子をもたない環である。それゆえ、\emph{オーダーの判別式} $D_\mT$ は、$\mH$ の単元の平方を因子として掛ける違いを除いて、\emph{一意に定義される}。この判別式はまた、$\mathfrak{K}$ の単元を因子として掛ける違いを除いて、$\mathfrak{K}$-加群とみなした体 $\mL$ の判別式と一致し、したがって\emph{零でない}。なぜなら、$\mL$ は第一種の拡大と仮定されているからである（§\,6, 3.）。同時に、この判別式は、§\,6, 4. で与えた共役基底元の行列式の平方による表示をもつ。

$\mT$ におけるイデアル論は、次の定理によって与えられる\srcfn{5)}{「イデアル論」§\,7, 3.}：\emph{$\mT$ において、零イデアルと異なる任意のイデアルは、有限個の、どの二つも互いに素な準素イデアルの積として一意に表される。しかも、それらの随伴素イデアルは、単位イデアルと異なる真の約数をもたない。}

2. \emph{オーダーから体に関して有限階数の環への移行。} $p$ を $\mH$ の素元とする。すなわち、$\mH$ において $p$ から生成される主イデアルは、$\mH$ の零イデアルおよび単位イデアルと異なる素イデアル \NFolio{31}{100}$\mH p$ である。これに応じて、$\mT$ において $p$ から生成される主イデアルを $\mT p$ と記す\srcfn{1)}{今後、主イデアルにはこの表記を用い、それが考察される環を同時に示すことにする。}。\emph{剰余類環 $\mR=\mT\,|\,\mT p$ は、体 $\mH\,|\,\mH p$ と同型な部分体 $\mathsf{P}$ に関して階数 $n$ の環となり、$\mT$ は $\mT\,|\,\mT p$ に準同型に写される。} 準同型 $\mT\sim\mT\,|\,\mT p$ は、任意の剰余類環について一般に成り立つ。$\mR$ が体 $\mH\,|\,\mH p$ と同型な部分体 $\mathsf{P}$ を含むことは、第二同型定理\srcfn{2)}{§\,1 の最後の注を参照。} から従う。実際、部分環 $(\mH,\mT p)\,|\,\mT p$ は $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$ と同型となる。最後に、$\mR$ は $\mathsf{P}$ に関しても階数 $n$ の環となる。実際、たとえば $\alpha_1,\ldots,\alpha_n$ を $\mH$ に関する $\mT$ の線型独立な加群基底とし、$(\alpha_1),\ldots,(\alpha_n)$ を各元 $\alpha_i$ が $\mT p$ を法として定める剰余類とする。このとき、$(\alpha_i)$ の間の $\mathsf{P}$ に関する任意の線型従属関係は、準同型によって合同式 $c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$ から生ずる。すなわち、$\gamma$ を $\mT$ の元として、関係式 $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$ から生ずる。しかし、$\gamma$ が基底 $\alpha_i$ によって表示できることと、その表示の一意性から、各 $c_i$ は $p$ で割り切れる。したがって、$\mathsf{P}$ の元 $(c_i)$ は零となる。これにより、$(\alpha_i)$ が $\mathsf{P}$ に関して線型独立であることが示された。

\emph{準同型によって、$\mT$ の判別式 $D_\mT$ は $\mR$ の判別式へ移り、$\mT p$ のイデアル分解は $\mR$ の零イデアルの分解へ移る。} 実際、先に証明した $(\alpha_i)$ の線型独立性により、$\mR$ の判別式は、この基底を用いて $|S((\alpha_i)(\alpha_k))|$ として作ることができる。したがってそれは、準同型によって、基底 $\alpha_i$ を用いて作られる $\mT$ の判別式 $|S(\alpha_i\alpha_k)|$ から生ずる。ここでトレースの定義の基礎に置かれているのは行列表現であって、$\mT$ には妥当するが $\mR$ には必ずしも妥当しない共役元による表示ではない。ゆえにトレース、したがって判別式は、環の元から環演算によって生ずる。

$\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ が $\mT$ における $\mT p$ の表示であるとき、この表示は準同型によって $\mR$ における $(0)=[(\mq_1),\ldots,(\mq_r)]$ へ移る。このとき、第一同型定理\srcfn{3)}{「イデアル論」§\,4, 3 および §\,6（定理 II の後）を参照。} により、$\mR\,|\,(\mq_i)$ は $\mT\,|\,\mq_i$ と同型となる。したがって、$\mq_i$ と $(\mq_i)$ は同時に真の準素イデアルまたは素イデアルとなり、また準同型により $(\mq_i)$ はどの二つも互いに素である。

\textbf{3. 判別式定理。} \emph{$\mH$ の素元 $p$ がオーダー $\mT$ の判別式 $D_\mT$ を割るのは、$\mT$ における主イデアル $\mT p$ の、どの二つも互いに素な準素成分への分解の中に、少なくとも一つの真の準素成分または少なくとも一つの第二種の素イデアルが現れるとき、かつそのときに限る}\srcfn{4)}{第二種の素イデアルが現れる例は次のとおりである。$\mH$ を、有理整数係数をもつ $x$ のすべての多項式から導かれる汎関数領域とし、$\mathfrak{K}$ をその商体、$\mL$ を $\sqrt{x}$ の添加によって生ずる拡大体とする。$\mH$ に関して加群基底 $1,\sqrt{x}$ をもつオーダー $\mT$ を考える（代入 $x=y^2$ が示すように、これは主オーダーである）。判別式は $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$ となる。主イデアル $\mT2$ は $\mT$ において素イデアルのままであるが、第二種である。実際、オーダー $\mT$ は、加群基底 $1,\sqrt{x}$ をもつため、剰余類環 $\mH[t]\,|\,t^2-x$ と同型である。ここで $t$ は新しい不定元を表す。したがって $\mT\,|\,\mT2=\mR$ は $\mathsf{P}[t]\,|\,t^2-x$ と同型となる。ここで $\mathsf{P}$ は、法 2 の係数をもつ、$x$ および汎関数領域に現れる不定元 $u$ のすべての有理関数からなる体を表す。$t^2-x$ は $\mathsf{P}[t]$ の素関数、それも第二種の素関数であるから、$\mR$ は体、しかも $\mathsf{P}$ の第二種の拡大体となる。したがって $\mT2$ は第二種の素イデアルとなる。他方、$\mT x=(\mT\sqrt{x})^2$ は真の準素イデアルとなる。\par $\mR$ が $\mathsf{P}$ に\emph{一つの}元を添加して生成されることは、一般には成り立たない。一つの不定元 $x$ を $x$ と $y$ に置き換えれば、$1,\sqrt{x},\sqrt{y},\sqrt{xy}$ から導かれるオーダー---これも再び主オーダーとなる---において、主イデアル $\mT2$ が第二種の素イデアルであり、それに対する $\mR$ は $\mathsf{P}$ に二つの元を添加して初めて生成されることが分かる（これらの例については \emph{Ostrowski}, 前掲論文を参照）。}。

\NFolio{31}{101}\emph{剰余類体 $\mH\,|\,\mH p$ が完全体であるならば、$D_\mT$ を割るすべての素元 $p$（かつ、そのような素元だけ）が、少なくとも一つの真の準素成分をもつ。$\mH\,|\,\mH p$ が完全で、$\mT$ として主オーダー $\mS$ を選ぶならば、$p$ が判別式を割ることと、それが少なくとも $\mS$ のある素イデアルの平方で割り切れることとは同値である。}

実際、$\mT$ における主イデアル $\mT p$ のイデアル分解と、$\mR=\mT\,|\,\mT p$ における零イデアルの分解との対応（2 を参照）により、$\mT p$ に真の準素成分または第二種の素イデアルが現れることは、$\mR$ が第一種の完全可約では\emph{ない}ことを意味する。しかし、§\,6, 3 の定理によれば、これは $\mR$ の判別式が零となるとき、かつそのときに限って成り立つ。そして 2 の準同型により、それは $D_\mT$ が $p$ で割り切れることを表す。

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§\,8. 相対体のオーダーに対する判別式定理。}
\end{center}\nopagebreak[4]

主イデアル環 $\mH$ の代わりに、すでに\emph{数体または関数体の主オーダーを出発環として基礎に置く}ならば---より一般には、\emph{乗法環}\srcfn{1)}{この簡略な呼称「乗法環」は、\emph{W. Krull} の小論: Über Multiplikationsringe. Heidelberger Berichte, 1925, 第 5 論文, 第 3 項から採った。ただし \emph{Krull} は、ここに現れる零因子をもたない環を「正則乗法環」と呼んでいる。}、すなわち主オーダーのイデアル論が成り立つ環を基礎に置くならば---、判別式 $D_\mT$ の代わりに、$\mH$ に関する $\mT$ の\emph{判別イデアル}\srcfn{2)}{文献では「相対数体」の場合、主オーダーの判別イデアル、すなわち「相対判別式」だけが現れる。\emph{Hilbert}, Zahlbericht, §\,14 および \emph{Hecke}, Theorie der algebraischen Zahlen, §\,38 を参照。} が現れる。以下の考察によって、判別式定理は完全に移される。

\textbf{1.} $\mH$ を\emph{乗法環}とする。すなわち、これは零因子をもたず単位元をもつ環であり、その中では零イデアルおよび単位イデアルと異なる任意のイデアルが素イデアルの冪積として一意に表され、しかもこれらの素イデアルは単位イデアルと異なる真の約数をもたない\srcfn{3)}{乗法環の公理系については、「イデアル論」、たとえば序論を参照。}。さらに $\mathfrak{K},\mL,\mS,\mT$ を §\,7, 1 におけるとおりに定義する。このとき $\mT$ では、§\,7, 1 に記したイデアル論が成り立つ\srcfn{4)}{「イデアル論」§\,3, 2 および §\,7, 3。}。

特に、\emph{乗法環} $\mH$ が零イデアルおよび単位イデアルと異なる\emph{素イデアル}を\emph{ただ一つ}しかもたないならば、$\mH$ \NFolio{31}{102}は\emph{主イデアル環}となる。実際、$\mpideal$ をこの素イデアルとし、$p\equiv0\;(\mpideal)$ かつ $\not\equiv0\;(\mpideal^2)$ とする。仮定により、零イデアルおよび単位イデアルと異なる任意のイデアルは $\mpideal$ の冪となるから、特に主イデアル $\mH p$ もそうである。したがって $p\not\equiv0\;(\mpideal^2)$ により、必然的に $\mH p$ は $\mpideal$ に等しくなり、これによって $\mpideal$ の任意の冪も主イデアルとなる。零イデアルおよび単位イデアルも同様に主イデアルである。

2. \emph{トレースと判別イデアル。} $\mT$ の各元 $\gamma$ のトレースは、\emph{$\mL$ を $\mathfrak{K}$-加群とみなしたときの、$\mL$ における $\gamma$ のトレースとして定義される}。したがって、$\mL$ の元からなる、$\mathfrak{K}$ に関して線型独立な任意の $n$ 元系を、トレースを定義する行列表現を作るための基底として選ぶことができる。$\alpha_1,\ldots,\alpha_n$ をそのような系とすると、$\mL$ は第一種の拡大であると仮定されているから、$|S(\alpha_i\alpha_k)|$ は $\mathfrak{K}$ の非零元となり、しかも共役基底元の行列式の平方となる（§\,6, 4）。$\mH$ が $\mathfrak{K}$ において整閉であること\srcfn{1)}{「イデアル論」§\,9, 7。} から、すべての $\alpha$ が $\mS$ に属するならば、$|S(\alpha_i\alpha_k)|$ は $\mH$ の元となることが従う。

\emph{判別イデアル：} $\tau_1,\ldots,\tau_n$ に、$\mT$ の元をそれぞれ $n$ 個とるすべての系を走らせる。各系について行列式 $|S(\tau_i\tau_k)|$ を作ると、これは $\mH$ の元となり、しかも $\tau$ が線型独立ならば非零となる。\emph{これらの行列式全体によって $\mH$ 内で生成されるイデアルを、$\mH$ に関するオーダー $\mT$ の判別イデアルと呼ぶ。}したがって、このイデアルは零イデアルとは異なる。

さらに、$m\geqq n$ として、$\beta_1,\ldots,\beta_m$ が $\mT$ の（常に存在する）\srcfn{2)}{「イデアル論」§\,9 および §\,3, 1。}$\mH$-加群基底を表すならば、各 $n$ 個の $\beta$ に対応する有限個の行列式が、判別イデアルのイデアル基底を与える。これは、$\mT$ から $\mT$ のトレース系への加群準同型性（§\,4, 3）から従う。実際、積 $\tau_i\tau_k$ から作られる行列式 $|(\tau_i\tau_k)|$ は、各 $n$ 個の $\beta$ に対応する有限個の行列式 $|(\beta_i\beta_k)|$ によって、$\mH$ の係数を用いて線型に表される。したがって、$|S(\tau_i\tau_k)|$ についても、$|S(\beta_i\beta_k)|$ に関して同じことが成り立つ。特に、オーダーが線型独立な加群基底 $\alpha_1,\ldots,\alpha_n$ をもつならば、行列式 $|S(\alpha_i\alpha_k)|$ を判別イデアルの基底として取ることができる。この定義は §\,7, 1 の定義と一致する。

3. \emph{商環への移行}\srcfn{3)}{この項で引用するすべての定理の証明については、\emph{H. Grell}（83 頁の注\textsuperscript{6)}で引用した論文）を参照。}。$\ma$ を $\mT$ の任意のイデアルとする。このとき商環 $\mT_\ma$ は、$\mT$ の商体 $\mL$ の元のうち、分母に $\ma$ と素な $\mT$ の元をもつもの全体として定義される\srcfn{4)}{$\mT$ の素イデアルは単位イデアルと異なる真の約数をもたないので、ここでは「素」と「互いに素」とが---イデアルの意味で---同義となる。}。環 $\mT_\ma$ は、零イデアルおよび単位イデアルのほかには、$\ma$ \NFolio{31}{103}に属する素イデアルの拡大イデアル以外の素イデアルをもたない。$\mT_\ma$ の零・単位イデアル以外のすべてのイデアルと、$\mT$ のイデアルのうち、それに属する素イデアルが $\ma$ に属する素イデアルの中に含まれるものとの間には、一対一の対応があり、対応する剰余類環は同型である。さらに、零イデアルと単位イデアルもそれぞれ一対一に対応する。

同じ考察は乗法環 $\mH$ にも当てはまる。特に $\mpideal$ を素イデアルとすると、$\mH_\mpideal$ は零イデアルおよび単位イデアルと異なる素イデアルを\emph{ただ一つ}しかもたない。剰余類環の同型により、$\mH$ とともに $\mH_\mpideal$ も乗法環であり、したがって 1 により $\mH_\mpideal$ は\emph{主イデアル環}となる。$\mpideal$ から導かれる素イデアルの基底は、$\mH_\mpideal$ の素元 $p$ となる。$\mH$ の任意のイデアル $\mc$ の拡大イデアルは、$\mpideal$ に属する $\mc$ の準素成分によって生成される。したがって、$\mpideal$ が $\mc$ を $\varrho$ 乗まで割るか、またはまったく割らないかに応じて、この拡大イデアルは $(p)^\varrho$ または単位イデアルに等しくなる。さらに次が従う。$\mH$ の二つのイデアル $\mb$ と $\mc$ の拡大が\emph{すべての商環} $\mH_\mpideal$ で\emph{一致する}ならば、$\mb$ と $\mc$ は\emph{同一}である。実際、両者は同じ素イデアル $\mpideal$ によって同じ冪まで割り切られる。

4. \emph{商環への移行における判別イデアル。} $\mpideal$ を $\mH$ の素イデアルとし、$\mP=\mT\mpideal$ で $\mT$ における拡大イデアルを表す。\emph{商環 $\mT_\mP$ は、主イデアル環 $\mH_\mpideal$ に関して線型独立な元からなる加群基底をもつ。} 同時に、$\mT_\mP$ は、$\mH_\mpideal$ の商体 $\mathfrak{K}$ の拡大体 $\mL$ における有限 $\mH_\mpideal$-オーダーである\srcfn{1)}{証明については \emph{H. Grell} を参照。}。したがって、$\mT_\mP$ では $\mH_\mpideal$ に関して\emph{判別式定理}（§\,7, 3）が\emph{成り立つ}。

このとき、判別式 $D_{\mT_\mP}$ は、$\mH$ に関する $\mT$ の判別イデアルを $\mH_\mpideal$ に拡大して得られるイデアルの基底となる。実際、常に可能であるように、$\mT$ の元 $\alpha_1,\ldots,\alpha_n$ を $\mT_\mP$ の $\mH_\mpideal$-加群基底として取る。このとき $|S(\alpha_i\alpha_k)|$ は判別イデアルに属し、2 により、$\mH_\mpideal$ における任意の行列式 $|S(\tau_i\tau_k)|$ は $|S(\alpha_i \alpha_k)|$ で割り切られる\srcfn{2)}{ここから、$\mH$ が代数的数体の主オーダーである場合、\emph{Hilbert} が定義した相対判別式との一致が得られる（これは \emph{Hecke} の定義したものと一致することが知られている）。実際、$\omega_1,\ldots,\omega_m$ を相対体の主オーダーの $\mH$-加群基底とする---\emph{Hilbert} は特に、有理整数全体の環に関する加群基底を選ぶ---。\emph{Hilbert} に従い、各 $n$ 個の基底元とその共役元とからなるすべての行列式を作る。「相対判別式」は、これらの行列式を二つずつ（同一でも異なってもよい）掛けた積の全体から $\mH$ 内で生成されるイデアルである。\par したがって、相対判別式を $\mH_\mpideal$ に拡大すると、基底 $\alpha_1,\ldots,\alpha_n$ とその共役元との行列式の平方、すなわち $|S(\alpha_i\alpha_k)|$ となる。ゆえに、相対判別式と（相対主オーダーの）判別イデアルとの拡大は、すべての商環 $\mH_\mpideal$ で一致する。3 の末尾により、この二つのイデアルは同一となる。}。

5. \emph{一般判別式定理。} \emph{乗法環 $\mH$ の素イデアル $\mpideal$ が、$\mH$ に関するあるオーダーの判別イデアルを割るのは、$\mT\mpideal$ を $\mT$ の、どの二つも互いに素な準素成分へイデアル分解したとき、その中に少なくとも一つの真の準素成分または少なくとも一つの第二種の素イデアルが現れるとき、かつそのときに限る。}

3 と 4 から、$\mH$ の素イデアル $\mpideal$ が $\mT$ の判別イデアルを割るのは、$\mH_\mpideal$ の $p$ が判別式 $D_{\mT_\mP}$ を割るとき、かつそのときに限る。これは、剰余類環 \NFolio{31}{104}$\mT_\mP\,|\,\mT_\mP p$ が第一種の完全可約ではないことと同じである。3 により、この剰余類環は $\mT\,|\,\mT\mpideal$ と同型であるから、これによって一般判別式定理が証明された。

数体の相対判別式に特殊化すると、次を得る：\emph{数体の主オーダーの素イデアル $\mpideal$ が、ある拡大体の相対判別式を割るのは、$\mpideal$ がその拡大体の主オーダーにおいて、ある素イデアルの平方で割り切れるとき、かつそのときに限る。}

Göttingen, 1926 年 3 月 30 日。

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{13}

\PaperStart{33}{1930}{算術的観点から見た超複素量と表現論}\NFolio{33}{71}
\setcounter{footnote}{0}

\relax
\emph{Atti, Bologna 1928, II (1930), 71--73 頁}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
エミー・ネーター（Göttingen - Germania）\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
超複素量と表現論\\
算術的立場から\footnote{詳しい叙述は Math. Zeitschr. に掲載される予定であり、その続編では非可換 Galois 理論も論じられる。「分解体」については R. Brauer と E. Noether, Ber. Berl. Ak. 1927 を、一般構造定理については本 Atti 所収の G. Köthe の講演をも参照。}
\end{center}

\protect\Example{8}ここでは、表現論、とりわけ群の表現論を、加群類およびイデアル類の理論として捉えられること、さらに後二者が、作用素をもつ群という一般化された群概念のもとに再び組み込まれることを示したい。\footnote{作用素をもつ群は W. Krull (Math. Zeitschr. 23) および O. Schmidt (Math. Zeitschr. 29) に遡る。与えられた表現の簡約問題をここで扱う方法も、可換な表現体に限れば、W. Krull に由来する (Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926)。}

あらかじめ指定された体 $P$ における\emph{群の表現}とは、周知のように次のものをいう。群 $\mathfrak{G}$ の元 $a,b,....$ に、$P$ の係数をもつ行列 $A,B,....$ を対応させ、積 $ab$ に積 $AB$ が対応するようにする。この行列系は群の準同型像となる。この表現と同時に、「群数」、すなわち線型結合 \protect\Example{39}$a\alpha+b\beta+....+c\gamma$ の全体からなる「群環」の表現も与えられる。ここで $a,b,....,c$ はその都度有限個の群元を、$\alpha,\beta,....,\gamma$ はそれぞれ有限個の $P$ の元を走り、$a,b,....,c$ は線型独立とみなし、乗法は群の乗法と演算法則によって定義する。群環の表現は加法についても準同型である。こうして群の表現は、加法と乗法の双方に関する準同型を要求する一般の\emph{環の表現}問題に含まれる。

\protect\Example{63}ここで本質的な問題は二つある。第一は、\emph{与えられた}表現の\emph{簡約}の問題と、その際に現れる既約成分の一意性の問題である。第二は、与えられた環の、与えられた必ずしも可換でない体における可能な表現の\emph{全体}、例えばそのうち既約表現だけの全体を問う問題である。

\emph{第一の問題}ははるかに単純である。このことは、表現される環にも、一般には非可換である表現体にも、いかなる種類の特別な仮定も必要ないという事実から既に分かる。表現が固定次数の行列によって行われるという事実が、必要な有限性仮定をすべて与える。この問題は作用素をもつ群の理論によって完全に扱うことができるので、この理論にここで簡単に触れておきたい。

\NFolio{33}{72}群 $\mathfrak{H}$ は、同時に記号系 $\varTheta,H,....$ --- 作用素 --- が与えられ、$\mathfrak{H}$ の各 $a$ に対して $\varTheta(a),H(a),....$ が一意に定義されて $\mathfrak{H}$ の元を与え、さらに分配法則 $\varTheta(ab)=\varTheta(a)\varTheta(b)$ が満たされるとき、\emph{作用素領域をもつ群}と呼ばれる。同じ作用素領域をもつ二つの群は、通常の意味で同型であり、さらに $a$ と $\bar a$ の対応から $\varTheta(a)$ と $\varTheta(\bar a)$、$H(a)$ と $H(\bar a)....$ の対応も従うとき、作用素同型であるという。そこで部分群としては、それ自身が作用素領域を許すものだけを認めることにする（したがって群が単純であるとは、単位元以外に許容される真の正規部分群をもたないことをいう）。このとき組成列に関する \protect\Example{57}Jordan--Hölder \protect\Example{106}の定理は次の形でなお有効である。作用素領域をもつ群がそもそも組成列をもつならば、因子群の系は、作用素同型の意味で、順序を除いて一意に定まる。同じ仮定のもとで、作用素同型の意味で一意な、直接分解不能因子への分解に関する定理も成り立つ。

\protect\Example{37}\emph{表現問題との関係}は、作用素をもつ群の中に、とくにイデアルと加群が含まれるという事実によって与えられる。これらは加法に関して Abel 群とみなされ、作用素は環元による乗法で与えられる。しかし任意の表現は表現加群、すなわち環および表現体に関する加群によって生成される。より正確には、任意の加群類、すなわち互いに作用素同型な表現加群の任意の類は、同じ表現を生成する。したがって、表現の簡約の一意性の問題は、組成列定理および直積に関する定理によって答えられる。表現加群に適用すると、組成列は各行列に対し、次の形の簡約を与える。\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\] \protect\Example{53}ここで因子群に対応する対角行列は「既約」表現、すなわちそれ自身はもはやこのような簡約を許さない表現を生成する。

\NFolio{33}{73}これらの因子群の類は一意に定まるので、対角表現についても同じことが成り立つ（表現の同値の意味で一意）。同様に、直積に関する定理は、「分解不能」成分への「分解」の一意性を与える。\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\] ここで各 $C_i$ は、さらに組成列定理に従って一意に簡約されうる。

\protect\Example{44}\emph{第二の問題}については、「二重鎖条件」を満たす超複素系、より一般には環の表現の場合を概説したい。結果は、すべての既約（単純）加群類はイデアル類である、というものである。したがって（片側）イデアルから得られる組成列は、その因子群を通じて、すべての既約表現を既に与える。より正確には、根基を法とする剰余類環における組成列で十分であり、後者は「完全可約」環になる。こうして問題は、完全可約環の構造研究に還元される。したがって、自己同型体における表現を出発点とするのが、この問題に適していることが分かる。これは次のように理解される。こうした環の両側単純成分のすべての単純（右）イデアルは同じ類に属し、したがって同じ自己同型環をもつ。イデアルが単純であるため、この自己同型環は体になる。同時にこれは単純左イデアルの自己同型環でもある。単純環そのものは、自己同型体におけるすべての行列から成る系に同型になる。そしてこの表現から、部分体に関するすべての表現、とくに超複素系の係数領域に関するすべての表現が、自己同型体の元そのものを対応する行列で置き換えることによって生じる。こうして、超複素系の場合に知られている Wedderburn の構造定理は、一般群論に由来する概念である自己同型体の概念によってここで再解釈されると同時に、超複素系の表現論の源泉として認識される。非可換体の Galois 理論の新しい問題が生じる。それは「分解体」の問題と密接に結びついている。同時に、分解不能イデアルの自己同型環を通じて、完全可約でない一般の環に対する構造定理への見通しも得られる。最も一般的な作用素をもつ群へ拡張された群論は、ここでも再び秩序づけの原理であることを示している。

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{13}

\PaperStart{35}{1929}{整係数関数からなる極大領域について}\NFolio{35}{65}
\section*{35. 整係数関数からなる極大領域について}

\begin{center}
エミー・ネーター（ゲッティンゲン）\par
\emph{Rec. Soc. Math. Moscou 36 (1929), 65--72 頁}
\end{center}

以下の考察は、相対的に整な関数に関する Hilbert の問題\srcfn{1)}{D. Hilbert, Mathematische Probleme (Gött. Nachr. 1900, 253--297 頁), 問題 14.} に密接に関わるものであり、E. Hecke の折に触れた質問に由来する。Hecke は、自分が補題として必要とした一つの特殊な場合を、直接計算によって処理することができたのである。\srcfn{2)}{E. Hecke, 「Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln」 (Math. Ann. 74 (1913), 465--510 頁), §\,2。Hecke では、有限整域 $\mathfrak{I}$ が、二変数の冪級数の三つの商によって生成され、それらの間には一つの代数関係が成り立つ。}

問題設定は次の通りである。与えられた領域 $\mathfrak{Z}$ の内部で、$x_1,\ldots,x_n$ の整係数関数（多項式、冪級数、またはそれらの商）からなる\emph{極大領域}とは、整数分母を付け加えてもそれ以上拡大できない領域のことである。すなわち、$g(x)$ が $\mathfrak{Z}$ に属し、$a$ が零でない有理整数であるとき、$a \cdot g(x)$ の所属から常に $g(x)$ の所属が従うものをいう。$\mathfrak{Z}$ 内の任意の整域 $\mathfrak{I}$ によって、\emph{極大な} $\mathfrak{M}(\mathfrak{I})$ が一意的に\emph{生成}される。これは、$\mathfrak{Z}$ の関数 $g(x)$ のうち、$a \cdot g(x)$ が $\mathfrak{I}$ に属するような $a \neq 0$ が少なくとも一つ存在するものすべてから成る。

問われるのは、\emph{もとの整域 $\mathfrak{I}$ が有限であった場合}、すなわち $\mathfrak{I}$ に属する有限個の関数 $f_1(x),\ldots,f_r(x)$ に関する整係数多項式全体から成っていた場合に、\emph{この極大な $\mathfrak{M}(\mathfrak{I})$ の分母 $a$ について何が言えるか}である。このとき $\mathfrak{Z}$ としては、$x_1,\ldots,x_n$ の整係数多項式または整係数冪級数の\emph{すべて}、あるいは $f(x)$ に現れる分母とその冪以外の分母を含まない商を取るものとする。

私は、冪級数またはその商の場合には、$f(x)$ 相互の依存関係が\emph{代数的}なものだけであるという付加仮定のもとで、\emph{$a$ を常に、それらを割り切る相異なる素数が有限個に限られるように選べる}ことを示す。ただし、一般にはそれらの素数は任意の高い冪で現れ得る。後者は直ちに明らかである。すなわち、$a\cdot g(x)$ が $\mathfrak{I}$ に属する一方で、$a^{\varrho-1}g(x)^{\varrho}$ がどの指数 $\varrho$ に対してもそこに属さないならば、すべての冪 $a^{\varrho}$ が現れる（例えば $\mathfrak{I}=[2x]$ のとき、$x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$ である）。有界性の問題は次のようにしか定式化できない。一般には無限であるような \protect\Example{22}$\mathfrak{M}(\mathfrak{I})$ の生成系を、対応する分母における素数の指数が有界に留まるように与えられるか、という問題である。関与する素数は有限個であるから、この問題は既知の議論\srcfn{3)}{Hilbert 前掲、または E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, 138--156 頁), §\,1, IV のより詳しい説明を参照。} によって $\mathfrak{M}(\mathfrak{I})$ の有限性の問題と同値であり、したがって整係数の形での、相対的に整な関数に関する Hilbert の問題そのものである。この問題は、ここで用いる方法では決定できない。\srcfn{4)}{したがって例えば、基本形式系の整係数の（射影的）不変式の場合には、それらが通常の意味での完全な不変式系によって、しかも分母に\emph{有限}個の相異なる素数だけを含んで表されることが示される。これは通常の $\varOmega$ 過程の方法からは従わない結果である。しかし整係数での有限性そのものについては何も述べていない。それはこれまで二元基本形式の場合にだけ知られている。（\srcfnmark{3)} で引用した論文を参照。）}

分母 $a$ に現れる相異なる素数 $p$ が\emph{有限}個だけであることの証明は、そのような $p$ のそれぞれに、$\mathfrak{I}$ を生成する $f(x)$ の間の法 $p$ の関係であって、整数係数では $x$ について恒等的に満たされないものが少なくとも一つ対応する、という事実に基づく。別の言い方をすれば、$\mathfrak{o}$ を不定元 $u_1,\ldots,u_r$ に関する整係数多項式領域とすると、対応 $u_i \to f_i(x)$ によって $\mathfrak{I}$ は $\mathfrak{o}$ の準同型像となる。この準同型は $\mathfrak{o}$ \NFolio{35}{66}の素イデアル $\mathfrak{a}$ によって媒介される、すなわち $\mathfrak{I}$ は剰余類環 $\mathfrak{o}/\mathfrak{a}$ と同型になる。これに対応して、$\mathfrak{I}_p$ は $\mathfrak{o}_p$ の準同型像となる。添字は法 $p$ の剰余類への移行を意味し、これは $\mathfrak{I}$ の分母に現れる有限個の素数を除いて可能である。この準同型は再び $\mathfrak{o}_p$ の素イデアル $\mathfrak{c}_p$ によって媒介され、これは $\mathfrak{a}_p$ を含む。すると、$p$ が $\mathfrak{M}(\mathfrak{I})$ の分母に現れることと、$\mathfrak{c}_p$ が $\mathfrak{a}_p$ の真の上位イデアル（イデアルの意味での真の約数）になることとは同値である。これは、$\mathfrak{I}_p$ の超越次数が $\mathfrak{I}$ のそれに比べて下がるか、あるいは $\mathfrak{a}_p$ が素イデアル性を失う場合にだけ起こり得る。\srcfn{5)}{系の「超越次数」とは、周知のように、その系が代数的に依存する代数的に独立な関数の個数、しかも不変な個数のことである。代数的に独立な関数から成る系を既約系と呼ぶ。素イデアルの超越次数（次元）とは、その剰余類体の超越次数をいう。素イデアルは同じ超越次数をもつ真の素約数をもたない。例えば B. L. v. d. Waerden, 「Zur Nullstellentheorie der Polynomideale」, Math. Ann. 96 (1926), 183--208 頁を参照。} これが\emph{有限}個の $p$ についてしか起こらないことは、法 $p$ においても代数的依存関係が関数行列式の消滅をもたらすこと（§\,1）、さらに $\mathfrak{a}$ が絶対素イデアルであり、したがってその素イデアル性を失うのは有限個の $p$ を法とする場合だけであることから従う。\srcfn{6)}{E. Noether, 「Eliminationstheorie und allgemeine Idealtheorie」, Math. Ann. 90 (1923), 229--261 頁, §\,7。この定理は消去理論により\srcfnmark{*)}、絶対既約多項式がその性質を失うのは有限個の素数を法とする場合に限られるというより簡単な定理から従う（A. Ostrowski, 「Zur arithmetischen Theorie der algebraischen Größen」, Gött. Nachr. 1919, 279--298 頁, 296 頁。より簡単な証明は E. Noether, 「Ein algebraisches Kriterium für absolute Irreduzibilität」, Math. Ann. 85 (1922), 26--33 頁, 第 7 項）。$\mathfrak{I}$ がその超越次数よりちょうど\emph{一つ}多い関数を含む整基底を持つ場合、例えば Hecke が扱った場合（注\srcfnmark{2)}）のように、$\mathfrak{a}$ は主イデアルになるので、消去理論を避けてこのより簡単な定理を用いるだけで足りる。素数の代わりに、どこでも（有限な）代数的数体の素イデアルを置くことができる。この定理は $\mathfrak{a}$ が零イデアルの場合にも明らかに成り立つ。} \srcfntext{*)}{すなわち、$\mathfrak{a}$ が標数零の係数をもつので、この論文の補題 V に依存しない。この補題の証明は正しくないのである（そこで示された代入では、すべてが恒等的に消える可能性がある）。正しい証明は B. L. v. d. Waerden: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), 497--541 頁に初めて与えられている。同論文の注\textsuperscript{37)}を参照。

さらに、この論文の 257 頁には、容易に分かる別の訂正が必要である（定理 XIV も §\,7 では用いられていない）。そこでは、$(\mathfrak{R})$ のすべての元は、$(x_i)$ における $t_{\mu,\nu}$ を $(\mathfrak{R}')$ の元へ特殊化することで生じる、と述べられている。実際には、それらは、より一般的な線型形式 $
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$ を特殊化することで生じるが、その指数は $(x_i)$ の指数と同じである。}

なお、すべての考察は、有理整数の代わりに（有限な）代数的数体の整数とその素イデアルを用いる場合にも、わずかな修正で保たれる（§\,4）。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,1. 標数 p の係数領域における関数行列式.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ を、有理関数、あるいはより一般に、形式的に定義された冪級数またはその商とし、その係数は標数 $p$ の体 $\mathrm{P}$ に属するとする。導関数 $\partial f_i/\partial x_k$ も形式的に定義され、通常のすべての計算法則が保たれるものとする。$\varOmega$ は $\mathrm{P}$ の代数閉拡大体を意味する。そのとき、標数零の場合と同様に次が成り立つ。

\emph{$f(x)$ の間に $\varOmega$ 係数の代数的依存関係が存在するなら、関数行列 $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$ の階数は $t$ より小さい}。\srcfn{7)}{元の形では、係数領域 $\mathrm{P}$ を完全体と仮定していた。$\mathrm{P}$ から $\varOmega$ へ移ることによる、完全でない体をも含む任意の体への拡張は B. L. v. d. Waerden に負う。標数 $p$ では、$\mathrm{P}$ が完全であっても逆が成り立たないことを、例 $f=x^p$、$df/dx=0$ が示している。}

多項式領域 $\varOmega[u_1,\ldots,u_t]$ において、$G(f) = 0$ が $x$ に関して恒等的に成り立つようなすべての多項式 $G(u)$ の素イデアルを $\mathfrak{m}$ とする。仮定により $\mathfrak{m}$ は零イデアルではない。$\mathfrak{m}$ に属する\emph{最小}次数の多項式 $G(u) \neq 0$（したがって $\neq \mathrm{const.}$）を取る。このことから特に $G(u)$ は分解不能である。すると通常通り \[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\] が得られる。したがって、関数行列の階数が $t$ より小さいか、またはすべての $\left(\partial G/\partial u_i\right)_{f}$ が消えるかのいずれかである。しかし $G(u)$ は最小次数の多項式として仮定されていたから、すべての $\partial G/\partial u_i$ が消えることになる。よって $G(u)=H(u_1^p,\ldots,u_t^p)$ となる。さらに係数領域 $\varOmega$ は代数閉、したがって完全な体と仮定されていたから、$G(u)=H(u_i^p)=(T(u))^p$ となり、$G(u)$ の選び方に反する。--- 証明はもちろん標数零の場合にも通用し、その場合には最後の推論が不要になる。

\textbf{2.} \emph{系.} \emph{$F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ を整係数関数}（多項式、冪級数またはその商）\emph{とし、その関数行列はちょうど階数 $t$ をもつとする。素数 $p$ は、$F_i(x)$ の分母にも、関数行列のすべての $t$ 行小行列式にも入らないように選ぶ。すると $F_1(x),\ldots,F_t(x)$ は法 $p$ でも代数的に独立のままである。}

実際、$\mathrm{P}$ を法 \NFolio{35}{67}$p$ の剰余類体とし、$f_1(x),\ldots,f_t(x)$ を、$F_1(x),\ldots,F_t(x)$ の整係数をそれぞれ法 $p$ の剰余類で置き換えて得られる $\mathrm{P}$ 上の関数とする。$p$ は $F_i(x)$ の分母に入っていなかったので $f_i(x)$ は定義される。また、関数行列 $(\partial f_i/\partial x_k)$ も、$(\partial F_i/\partial x_k)$ の整係数を法 $p$ の剰余類で置き換えて得られる。$(\partial F_i/\partial x_k)$ には $F_i(x)$ にある以外の分母は現れない。$p$ の選び方により、$(\partial f_i/\partial x_k)$ は階数 $t$ を保つ。したがって、$f_i(x)$ は $\varOmega$ で代数的に独立であり、まして $\mathrm{P}$ でも代数的に独立である。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,2. 定理の定式化.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} 導入部と同様、$\mathfrak{I}$ は $x_1,\ldots,x_n$ の整係数関数、すなわち有理整数係数の多項式または冪級数、あるいはそれらの商からなる整域（零因子をもたない環）を表すものとする。冪級数の場合には、形式的に定義されたものでも、ある領域で収束するものでもよい。用いられるのは、現れる関数が整域をなすという事実だけである。

$\mathfrak{Q}$ を $\mathfrak{I}$ の商体とし、$\mathfrak{Z}$ を $\mathfrak{I}$ と $\mathfrak{Q}$ の間にある整域とする。導入部と同様に、$\mathfrak{M}$ が $\mathfrak{Z}$ において\emph{極大}であるとは、$a \cdot g(x)$ の所属から（$a$ は整数で $\neq 0$、$g(x)$ は $\mathfrak{Z}$ に属する）常に $g(x)$ の所属が従うことをいう。$\mathfrak{I}$ に対しては、$\mathfrak{Z}$ 内で $\mathfrak{I}$ によって生成される極大領域 $\mathfrak{M}(\mathfrak{I})$ が一意的に存在する。これは $\mathfrak{Z}$ 内の $\mathfrak{I}$ を含むすべての極大領域の共通部分として得られる。なぜなら $\mathfrak{Z}$ 自身がそのような領域であり、任意個のそのような領域の共通部分も極大で、かつ $\mathfrak{I}$ を含むからである。$\mathfrak{M}(\mathfrak{I})$ は、少なくとも一つの $a \neq 0$ について $a \cdot g(x)$ が $\mathfrak{I}$ に属するような $\mathfrak{Z}$ のすべての関数 $g(x)$ から成る。実際、これらの $g(x)$ は、$\mathfrak{I}$ を含む $\mathfrak{Z}$ 内の極大領域 $\mathfrak{N}$ をなす。というのも、$b \cdot h(x)$ が $\mathfrak{N}$ に属し、$b \neq 0$ であり、$h(x)$ が $\mathfrak{Z}$ に属するならば、$ab \cdot h(x)$ が $\mathfrak{I}$ に属し、$ab \neq 0$ であることが従い、したがって $h(x)$ は $\mathfrak{N}$ に属するからである。しかも $\mathfrak{I}$ を含む $\mathfrak{Z}$ 内の任意の極大領域 $\mathfrak{M}$ は $\mathfrak{N}$ を含む。なぜなら $a \cdot g(x)$ が $\mathfrak{I}$ に属すれば、$\mathfrak{I}$ が $\mathfrak{M}$ に含まれるので、$a \cdot g(x)$ は $\mathfrak{M}$ に属し、したがって $g(x)$ は $\mathfrak{M}$ に属するからである。

\textbf{2.} いま $\mathfrak{I}$ を、単位元をもつ\emph{有限整域}と仮定し、$f_1(x),\ldots,f_r(x)$ をその整基底とする。すなわち $\mathfrak{I}$ は $f_i(x)$ のすべての整係数多項式から成る。さらに $\mathfrak{Z}$ は、$\mathfrak{Q}$ に属する\emph{整係数の多項式または冪級数のすべて}、あるいは\emph{有限個の $f_i(x)$ に現れる分母以外の分母を含まない}商から成るものとする。ただし当然、それらの分母は任意の冪で現れてよい。また、少なくとも一つの $f_i(x)$ --一般にはすべて-- に \emph{$x$ が実際に現れる}と\emph{仮定する}。そうでなければ、$\mathfrak{I}$ と $\mathfrak{Z}$ は単に一つの分数 $1/c$ に関する整係数多項式全体から成り、証明すべきことはない。

多項式または有理関数の場合には、商体 $\mathfrak{Q}$ は有理数体 $\mathbf{K}$ に関して超越次数 $t$（$1 \leqq t \leqq r$）をもつ。例えば $f_1(x),\ldots,f_t(x)$ が既約系（注\srcfnmark{5)}）をなすなら、$\mathfrak{Q}$ は純超越体 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ の有限代数拡大である。同時に、$f_1(x),\ldots,f_r(x)$ の\emph{関数行列}も、$f_1(x),\ldots,f_t(x)$ の関数行列も、正確に\emph{階数 $t$} をもつ。\srcfn{8)}{この関数行列式定理の純代数的証明については --- ここで扱っているのは標数零である --- B. L. v. d. Waerden, Algebraische Theorie der Differentiation, Nieuw Archief v. Wiskunde (2) 15 (1926), 111--120 頁を参照。}

冪級数またはその商の場合にもこの $\mathfrak{Q}$ \NFolio{35}{68}の構造を保つには、\emph{付加仮定}が必要である。すなわち、$t$ が $f_i(x)$ の関数行列の階数であり、例えば同時に $f_1(x),\ldots,f_t(x)$ の関数行列の階数でもあるなら（したがって §\,1.1 によりこれらは既約系をなす）、$\mathfrak{Q}$ は再び純超越体 $\mathbf{K}(f_1(x),\ldots,f_t(x))$ の有限代数拡大であると仮定する。言い換えれば、$f_{t+1}(x),\ldots,f_r(x)$ は $\mathbf{K}(f_1(x),\ldots,f_t(x))$ に関して\emph{代数的}でなければならない。\srcfn{9)}{Hecke が扱った場合（注\srcfnmark{2)}）のように、対象が解析関数であって、$f_1(x),\ldots,f_t(x)$ が\emph{解析的に独立}である一方、$f_{t+1}(x),\ldots,f_r(x)$ がこれらに代数的に依存しているなら、この付加仮定は満たされる。しかし、この仮定は、形式的に定義された冪級数の場合にも明確な意味をもつように、あえて形式的に（関数行列の階数を用いて）述べてある。これにより、すべての考察は純粋に形式的・代数的な範囲にとどまり、解析関数についての定理は、特殊な場合にこの仮定が満たされることを示すためにのみ必要となる。} この場合にも $t \geqq 1$ となる。なぜなら、標数零ではすべての $\partial f_i/\partial x_k$ が同時に消えることはないからである。

同時に、この条件は、整基底の任意の $t$ 個の関数からなる系で、その関数行列が正確に階数 $t$ をもつものについて従う。というのも、それらは既約系をなしており、残りの関数はそれらに代数的に依存するからである。

\textbf{3.} いま $\mathfrak{o}$ を不定元 $u_1,\ldots,u_r$ に関する整係数多項式領域とすれば、対応 $u_i \to f_i(x)$ が直ちに示すように、$\mathfrak{I}$ は $\mathfrak{o}$ の環準同型像となる。したがって $\mathfrak{I}$ は $\mathfrak{o}/\mathfrak{a}$ と環同型である。ここで $\mathfrak{a}$ は素イデアルである。なぜなら $\mathfrak{I}$ は零因子をもたない環だからである。$\mathfrak{a}$ は、$G(f)$ が $x$ において恒等的に消えるようなすべての多項式 $G(u)$ から成る。

導入部ですでに述べたように、問題は次の定理である。

\emph{定理}：\emph{2 の付加仮定のもとで、$\mathfrak{o}_p$, $\mathfrak{a}_p$, $\mathfrak{I}_p$ を、$\mathfrak{o}$, $\mathfrak{a}$, $\mathfrak{I}$ から整係数を法 $p$ の剰余類で置き換えて得られる領域とする。すると、有限個を超えない例外素数を除いて --この中には、$\mathfrak{I}_p$ が定義されるために、$f_i(x)$ の分母に現れるものが含まれる--、この場合にも、$\mathfrak{o}_p$ から $\mathfrak{I}_p$ への準同型は $\mathfrak{a}_p$ によって媒介される。したがって $\mathfrak{I}_p$ は $\mathfrak{o}_p/\mathfrak{a}_p$ と、さらに $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$ と環同型になる。}

この定理から、$\mathfrak{M}(\mathfrak{I})$ の分母 $a$ に現れる素数が有限個だけであるという事実は、次の系によって得られる。

\emph{系}：\emph{$\mathfrak{I}_p$ が $\mathfrak{o}_p/\mathfrak{a}_p$ と同型になるように $p$ を選ぶなら、$p \cdot g(x)$ が $\mathfrak{I}$ に属し、$g(x)$ が $\mathfrak{Z}$ に属するとき、常に $g(x)$ は $\mathfrak{I}$ に属する。別の言い方をすれば、$\mathfrak{I}$ は、有限個の例外素数以外のすべての素数に関して、$\mathfrak{Z}$ 内で極大である。}

$\mathfrak{o}_p/\mathfrak{a}_p$ は $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$ と同型である。なぜなら、定義により $\mathfrak{o}_p$ は剰余類環 $\mathfrak{o}/p\mathfrak{o}$ であり、対応して $\mathfrak{a}_p$ は $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$ であるからである。したがって、第一同型定理により、$\mathfrak{o}_p/\mathfrak{a}_p$ は、仮定により $\mathfrak{I}_p$ とともに、$\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$ と同型になる。しかしこれは次を意味する。\par
$\mathfrak{Z}$ において $H(f_i(x))\equiv0\ (p)$ であることから、$\mathfrak{o}$ において $H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$ であることが従う。

これは次のように言い換えられる。\par $H(f_i(x)) = pg(x)$（$H(f_i(x))$ は $\mathfrak{I}$ に、$g(x)$ は $\mathfrak{Z}$ に属する）なら、$H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$ が従い、したがって $H(f_i(x)) = pF(f_i(x))$ も成り立ち、これより $g(x) = F(f_i(x))$ となる。ゆえに $g(x)$ は $\mathfrak{I}$ に属する。

有限回これを繰り返すと、\emph{$a$ がどの例外素数にも割られないなら、$a \cdot g(x)$ が $\mathfrak{I}$ に属し、$g(x)$ が $\mathfrak{Z}$ に属することから、常に $g(x)$ が $\mathfrak{I}$ に属することが従う。これで系は証明された。}

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,3. 定理の証明.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} \emph{補題}：\emph{$\mathfrak{I}$ と $\mathfrak{o}$ の間の準同型を媒介する素イデアル $\mathfrak{a}$}（§\,2.3）\emph{は絶対素イデアルである。}

$\mathfrak{o}^*$ を、$u_1,\ldots,u_r$ に関する多項式領域であって、任意の代数数 --分数を含む-- を係数として許すものとする。また $\mathfrak{a}^*$ を、$\mathfrak{a}$ によって $\mathfrak{o}^*$ 内に生成されるイデアルとする。したがって $\mathfrak{a}^*$ は、$a_i$ が任意の代数数で、$G_i(u)$ が $\mathfrak{a}$ に属する多項式であるような線型結合 $a_1 G_1(u) + \cdots + a_s G_s(u)$ 全体から成る。\emph{証明}すべきことは、$\mathfrak{a}^*$ が\emph{素イデアル}であることである。これは、$\mathfrak{a}^*$ が $\mathfrak{o}^*$ から $\mathfrak{I}^*$ への準同型を媒介することを示せばよい。ここで $\mathfrak{I}^*$ \NFolio{35}{69}とは、$f_i(x)$ の多項式で係数として任意の代数数を許すもの全体からなる整域をいう。すなわち、$H(f_i(x))$ が消えるなら、$H(u)$ は $\mathfrak{a}^*$ に属すること（$H(u)$ は $\mathfrak{o}^*$ の元）を示せばよい。

$H(u)$ の有限個の係数から生成される有限数体の線型独立な基底を $\omega_1,\ldots,\omega_s$ とする。このとき \[
a \cdot H(u) = \omega_1 H_1(u) + \cdots + \omega_s H_s(u),
\] が成り立つ。ただし、$H_1(u),\ldots,H_s(u)$ は $\mathfrak{o}$ に属し、$a \neq 0$ は有理整数である。$H(f) = 0$ から $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$ が従い、したがって $H_1(f) = 0,\ldots, H_s(f) = 0$ となる。よって $H_1(u),\ldots,H_s(u)$ は $\mathfrak{a}$ に属し、したがって $H(u)$ は $\mathfrak{a}^*$ に属する。

\textbf{2.} 定理の\emph{証明}は、いまや次の形で行うことができる。

\emph{$p$ を次のように選んだとする。}
\begin{itemize}
\item[I.] $\mathfrak{I}_p$ が\emph{定義されている}。
\item[II.] $\mathfrak{a}_p$ が\emph{素イデアル}（\emph{しかも絶対素イデアル}）\emph{のままである}。
\item[III.] \emph{$\mathfrak{I}_p$ の超越次数が $\mathfrak{I}$ のそれに比べて下がっていない。}
\end{itemize}
\emph{このとき $\mathfrak{o}_p$ から $\mathfrak{I}_p$ への準同型は $\mathfrak{a}_p$ によって媒介される。これらの条件は、有限個を超えない例外素数を除き、すべての素数について満たされる。}

\smallskip 条件 I, II, III に関して例外素数が\emph{有限個}だけであることは、前述から直ちに従う。I は明らかである。例外素数は $f_i(x)$ の分母に入る有限個だけである。II は、補題により $\mathfrak{a}$ が絶対素イデアルであり、この性質を有限個を超えない素数を除くすべての素数を法として保つことから従う（注\srcfnmark{6)}参照）。最後に III は §\,1.2 の系で示されている。なぜなら、$f_1(x),\ldots,f_t(x)$ の関数行列は §\,2.2 により正確に階数 $t$ だからである。

いま $p$ をこれらの例外素数とは異なるように選ぶ。$\mathfrak{o}_p$ から $\mathfrak{I}_p$ への準同型は、あるイデアル $\mathfrak{c}_p$ によって媒介される。このイデアルは素イデアルである。なぜなら $\mathfrak{I}_p$ も零因子をもたない環だからである。またその超越次数は $\mathfrak{I}_p$ の超越次数によって与えられ、したがって少なくとも $t$ である。実際、$\mathfrak{I}_p$ は $\mathfrak{o}_p/\mathfrak{c}_p$ と同型であるから、$\mathfrak{c}_p$ の剰余類体は $\mathfrak{I}_p$ の商体と同型になる。

さらに $\mathfrak{a}_p$ も素イデアルで、$\mathfrak{c}_p$ の倍数（下位イデアル）であるから、$\mathfrak{a}_p$ と $\mathfrak{c}_p$ は、その超越次数が一致するとき、かつそのときに限り一致する。\srcfn{10)}{例えば B. L. v. d. Waerden, 「Zur Nullstellentheorie der Polynomideale」, Math. Ann. 96 (1926), 183--208 頁, §\,3 を参照。} $\mathfrak{c}_p$ の倍数としての $\mathfrak{a}_p$ の超越次数も少なくとも $t$ であり、しかも $u_1,\ldots,u_t$ の $\mathfrak{a}_p$ を法とする類は既約系をなす。この超越次数がちょうど $t$ であることを示せば、すべてが証明される。

ここで、冪級数またはその商の場合には、$\mathfrak{I}$ の商体 $\mathfrak{Q}$ の構造に関する\emph{付加仮定}（§\,2.2）を用いる。それによれば、素イデアル $\mathfrak{a}$ はいずれの場合にも超越次数 $t$ であった。しかも番号付けは、$u_1,\ldots,u_t$ の $\mathfrak{a}$ を法とする類が既約系をなし、$u_{t+1},\ldots,u_r$ の類がこの系に代数的に依存するように選ばれていた。したがって $\mathfrak{a}$ には、整係数かつ原始的な多項式 \[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\] が含まれており、これらは原始性により消えない $\mathfrak{a}_p$ の多項式 \[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\] に移る。しかし、ここで各 $G^*_\lambda$ \NFolio{35}{70}には $u_{t+\lambda}$ が実際に現れなければならない。そうでなければ、$p$ の選び方に反して、$u_1,\ldots,u_t$ の $\mathfrak{a}_p$ を法とする類の間に代数的依存関係が存在することになるからである。こうして $\mathfrak{a}_p$ が\emph{超越次数 $t$ をもつことが示された}。したがってそれは $\mathfrak{c}_p$ と同一であり、\emph{その準同型を媒介する}。これですべてが証明された。

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§\,4. 代数的整数係数への拡張.}\end{center}\nopagebreak[4]

\smallskip

導入部の終わりですでに述べたように、すべての考察は、有理整数の代わりに（有限な）代数的数体 $\mathbf{K}$ の整数を、また素数 $p$ の代わりにその数体の素イデアル $\mathfrak{p}$ を基礎に置いても、わずかな修正で保たれる。このとき §\,1 は完全にそのまま残り、§\,2 における定理の定式化へ導く考察も同様である。ただし証明（§\,3.2）および §\,2.3 の系にはいくつかの補足が必要になる。

\textbf{1.} §\,3.2 では、さらに有限個の素イデアル、すなわち多項式 $G_1(u),\ldots,G_{r-t}(u)$（§\,3.2, (1)）を割るものを例外素イデアルとして加えなければならない。というのも、いまやこれらを原始的と仮定することはもはやできないからである。これによって多項式 $G^*_1(u),\ldots,G^*_{r-t}(u)$（§\,3.2, (2)）が消えないことが保証される。これは条件 III の強化である。条件 II は保たれる。絶対既約性に関する定理は変わらないからである。もちろん I も保たれる。

\textbf{2.} \emph{最終結果}を表す §\,2.3 の\emph{系}は、そこでの最終形に対応して次のように定式化される。

\emph{$\mathbf{K}$ の整数 $\alpha$ が有限個の例外素イデアルのいずれによっても割られないなら、$\alpha \cdot g(x)$ が $\mathfrak{I}$ に属し、$g(x)$ が $\mathfrak{Z}$ に属することから、常に $g(x)$ が $\mathfrak{I}$ に属することが従う。$\mathbf{K}$ の整数 $\lambda_1,\ldots,\lambda_s$ を、それぞれ一つの例外素イデアルで割られるが、その平方でも他の例外素イデアルでも割られないように選べば、分母 $\alpha$ としてはこれらの $\lambda$ の冪積で十分である。}

\smallskip
$(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$ を $\alpha$ の素イデアル分解とし、$\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ は例外素イデアルとは\emph{異なる}とする。したがって各 $\mathfrak{p}_i$ について $\mathfrak{I}_p$ は $\mathfrak{o}_p/\mathfrak{a}_p$ と同型である。$\mathbf{K}$ のすべての整数の環から、$(\alpha)$ によって定められる商環 $\mathfrak{R}$ へ移る。これは、$(\alpha)$ と素、すなわち $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ のいずれによっても割られない整数を、かつそれらだけを分母に加えることによって得られる。$\mathfrak{R}$ では $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ は素イデアルのままであるが主イデアルになり、他のすべての素イデアルは単位イデアルになる。また $(\alpha)$ の分解は同じまま残る。\srcfn{11)}{例えば H. Grell, 「Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern」, Math. Ann. 97 (1927), 524--558 頁, §\,2.1 を参照。} したがって、係数領域を $\mathfrak{R}$ に移しても、系とその証明は §\,2.3 の形そのままで保たれる。つまり、$\alpha \cdot g(x)$ が $\mathfrak{I}$ に属するなら、$g(x) = F(f_i(x))$ となり、ここで多項式 $F(u)$ の係数は $\mathfrak{R}$ に属する。これらの係数の共通分母を $\delta$ とすれば、$\delta$ は $\alpha$ と素である。したがって次の形にも言い換えられる。$\alpha \cdot g(x)$ が $\mathfrak{I}$ に属すれば、$\alpha$ と素な $\delta$ について $\delta \cdot g(x)$ が $\mathfrak{I}$ に属する。ゆえに $(\delta, \alpha)$ は単位イデアルであり、その結果、$\alpha \cdot g(x)$ が $\mathfrak{I}$ に属することから $g(x)$ が $\mathfrak{I}$ に属することが従う。これで上の最終的な系の第一主張が証明された。

\NFolio{35}{71}第二主張を証明するため、$\mathfrak{R}^*$ を有限個の例外素イデアルによって $\mathbf{K}$ 内に定められる商環とし、$\lambda_1,\ldots,\lambda_s$ を $\mathfrak{R}^*$ におけるこれらの素イデアルの基底元とする。これらは整数として取ってよい。$\mathfrak{R}^*$ では、$\alpha$ は $\mathfrak{R}^*$ の単元を除いて $\lambda$ の冪積になる。整数へ戻ると $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}$ が得られる。ただし $\gamma$ と $\beta$ は、どの例外素イデアルによっても割られない。したがって、$\alpha \cdot g(x)$ が $\mathfrak{I}$ に属するならば、$\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ が、またその結果、系の第一主張により $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ も、$\mathfrak{I}$ に属する。

\SummaryStart\leavevmode\NFolio{35}{72}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup

\begin{center}
{\Large\bfseries 整係数関数の極大領域について。}\par
\vspace{0.7em}
{\bfseries Emmy Noether} (Göttingen).\par
\vspace{0.5em}
\emph{（要旨。）}
\end{center}

「零因子」をもたない任意の環（整域）$\mathfrak{I}$ は、同じ種類のある極大領域 $\mathfrak{M}(\mathfrak{I})$ を定める。それは、少なくとも一つの $a\ne0$ について $a\cdot g(x)$ が $\mathfrak{I}$ に含まれるようなすべての関数 $g(x)$ から成る。

本論文では、この極大領域 $\mathfrak{M}(\mathfrak{I})$ の「分母」$a$ の問題を、領域 $\mathfrak{I}$ が有限であったという仮定のもとで考察する。本論文で証明されるのは、これらの $a$ を、そこに因子として現れる素数が全体として有限個だけになるように常に選べる、ということである。同時に、$g(x)$ が冪級数またはそのような級数の商である場合には、領域 $\mathfrak{I}$ を定める関数 $f_1(x),\ldots,f_r(x)$ が相互に代数関係だけで結ばれ得るものと仮定する。

証明は、問題を一般イデアル論のいくつかの問題へ帰着することに基づく。この帰着は、分母 $a$ に因子 $p$ が現れることを、関数 $f_i$ の間の法 $p$ の関係と見なすことによって行われる。

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{イデアルの微分と共役差積}\NFolio{36}{17}

\section*{36. イデアルの微分と共役差積}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930), 17 頁}
\end{center}

2. E. Noether（ゲッティンゲン）：\emph{イデアルの微分と共役差積}

\protect\Example{9}代数的数体の共役差積を，定義\emph{イデアル}の\emph{微分商}として捉える方法を示す。この定義が通常の定義と一致することは，それ自体興味ある構造定理から従う。これらの構造定理は，類似の意味で Lagrange の補間公式の一般化をなす。

詳しい叙述は Math. Ann. に掲載される予定である。

\clearpage\pagestyle{guide}
\clearpage\Drop{\Here-glossary}{1}{独和用語対照表}
\Banner{日本語}{独和用語対照表}
\noindent{\small 各項目に、ドイツ語の用語、本訳で用いた語、および両方の本文における用例のページを示す。最後の欄は、その語が用いられている日本語の著作を指す。横線は、印刷された出典が見つからなかったことを示し、その場合の訳語はわれわれの提案である。語形は引用箇所に従う。\par}\medskip
\GloHead{ドイツ語}{日本語}{DE}{JA}{著作とページ}
\GloRow{1}{absolut irreduzibel}{絶対既約}{---}
\GloRow{2}{absolut vollständiges System}{絶対的完全系}{---}
\GloRow{3}{algebraisch unabhängigen}{代数的に独立}{\GloRef{ja-psrt15}{落合}, 116~頁}
\GloRow{4}{algebraischen Funktionen}{代数関数}{---}
\GloRow{5}{binärer Formen}{二元形式}{---}
\GloRow{6}{Charakteristik}{標数}{\GloRef{ja-psrt15}{落合}, 115~頁}
\GloRow{7}{charakteristischen Funktion}{特性関数}{---}
\GloRow{8}{Darstellungstheorie}{表現論}{\GloRef{ja-umeda30}{梅田}, 1~頁}
\GloRow{9}{Differente}{共役差積}{\GloRef{ja-quad}{中川}, 252~頁 (PDF)}
\GloRow{10}{Differentialausdrücke}{微分式}{---}
\GloRow{11}{Differentialinvarianten}{微分不変式}{---}
\GloRow{12}{Diskriminante}{判別式}{\GloRef{ja-umeda30}{梅田}, 2~頁}
\GloRow{13}{Divergenzrelationen}{発散関係}{---}
\GloRow{14}{Doppelkettensatz}{二重鎖条件}{---}
\GloRow{15}{Einheitselement}{単位元}{\GloRef{ja-quad}{中川}, 3~頁 (PDF)}
\GloRow{16}{Einheitsideal}{単位イデアル}{---}
\GloRow{17}{Elementarteiler}{単因子}{---}
\GloRow{18}{Eliminationstheorie}{消去理論}{---}
\GloRow{19}{Endlichkeitssatz}{有限性定理}{\GloRef{ja-mukai}{向井}, 11~頁}
\GloRow{20}{Entwicklung nach Polaren}{極形式による展開}{---}
\GloRow{21}{Erhaltungssätze}{保存則}{---}
\GloRow{22}{Erzeugendensystem}{生成系}{\GloRef{ja-umeda30}{梅田}, 8~頁}
\GloRow{23}{Faltungsprozeß}{折り畳み過程}{---}
\GloRow{24}{Form}{形式}{---}
\GloRow{25}{Formale Variationsrechnung}{形式的変分法}{---}
\GloRow{26}{Formenreihe}{形式列}{---}
\GloRow{27}{Formensystem}{形式系}{---}
\GloRow{28}{Funktionenkörpers}{関数体}{---}
\GloRow{29}{Galoisschen Resolvente}{Galois リゾルベント}{---}
\GloRow{30}{ganz abgeschlossen}{整閉}{\GloRef{ja-kurano13}{青木、荒井ほか}, 49~頁}
\GloRow{31}{ganz in bezug auf}{\ldots{}に関して整}{---}
\GloRow{32}{ganze rationale Darstellung}{整有理的表示}{---}
\GloRow{33}{ganze rationale Funktionen}{整有理関数}{---}
\GloRow{34}{ganzen algebraischen Zahlen}{代数的整数}{\GloRef{ja-quad}{中川}, 19~頁 (PDF)}
\GloRow{35}{ganzen rationalen (absoluten) Invariante}{整有理(絶対)不変式}{---}
\GloRow{36}{Grad}{次数}{\GloRef{ja-quad}{中川}, 31~頁 (PDF)}
\GloRow{37}{Gruppen mit Operatoren}{作用素をもつ群}{---}
\GloRow{38}{Gruppencharaktere}{群指標}{---}
\GloRow{39}{Gruppenrings}{群環}{\GloRef{ja-psrt34}{伊藤}, 7~頁}
\GloRow{40}{größten gemeinsamen Teiler}{最大公約数}{\GloRef{ja-quad}{中川}, 4~頁 (PDF)}
\GloRow{41}{Hauptideal}{主イデアル}{\GloRef{ja-kurano13}{青木、荒井ほか}, 11~頁}
\GloRow{42}{Hauptordnung}{主オーダー}{---}
\GloRow{43}{Hilbertschen Irreduzibilitätssatz}{Hilbert の既約性定理}{---}
\GloRow{44}{hyperkomplexen Systemen}{超複素系}{---}
\GloRow{45}{Idealbasis}{イデアル基底}{---}
\GloRow{46}{infinitesimale Transformation}{無限小変換}{\GloRef{ja-umeda30}{梅田}, 11~頁}
\GloRow{47}{Integritätsbasis}{整基底}{---}
\GloRow{48}{endliche Integritätsbasis}{有限な整基底}{---}
\GloRow{49}{Integritätsbereich}{整域}{\GloRef{ja-kurano13}{青木、荒井ほか}, 5~頁}
\GloRow{50}{endliche Integritätsbereiche}{有限整域}{---}
\GloRow{51}{Invarianten}{不変式}{\GloRef{ja-umeda30}{梅田}, 5~頁}
\GloRow{52}{Invariantenkörper}{不変式体}{---}
\GloRow{53}{irreduzible}{既約}{---}
\GloRow{54}{irreduzibles Ideal}{既約イデアル}{\GloRef{ja-kurano13}{青木、荒井ほか}, 56~頁}
\GloRow{55}{isomorphe Abbildung}{同型写像}{---}
\GloRow{56}{kleinste gemeinsame Vielfache}{最小公倍数}{\GloRef{ja-quad}{中川}, 19~頁 (PDF)}
\GloRow{57}{Kompositionsreihe}{組成列}{---}
\GloRow{58}{kontinuierliche Gruppe}{連続群}{---}
\GloRow{59}{kontragredient}{反傾}{\GloRef{ja-umeda30}{梅田}, 3~頁}
\GloRow{60}{Kontravarianten}{反変式}{---}
\GloRow{61}{Kovarianten}{共変式}{\GloRef{ja-umeda30}{梅田}, 5~頁}
\GloRow{62}{Körper}{体}{\GloRef{ja-quad}{中川}, 31~頁 (PDF)}
\GloRow{63}{Körper}{体 (斜体)}{---}
\GloRow{64}{Lagrangeschen Ausdrücke}{Lagrange式}{---}
\GloRow{65}{Modul}{法}{\GloRef{ja-quad}{中川}, 3~頁 (PDF)}
\GloRow{66}{Modul}{加群}{\GloRef{ja-kurano13}{青木、荒井ほか}, 11~頁}
\GloRow{67}{Modulbasis}{加群基底}{---}
\GloRow{68}{Norm}{ノルム}{\GloRef{ja-quad}{中川}, 32~頁 (PDF)}
\GloRow{69}{Nullideal}{零イデアル}{---}
\GloRow{70}{Nullteiler}{零因子}{\GloRef{ja-kurano13}{青木、荒井ほか}, 27~頁}
\GloRow{71}{Ordnung}{位数}{---}
\GloRow{72}{Ordnung}{オーダー (整環)}{---}
\GloRow{73}{Ordnung der Gruppe}{群の位数}{\GloRef{ja-kurano13}{青木、荒井ほか}, 9~頁}
\GloRow{74}{Polaren}{極形式}{---}
\GloRow{75}{Polarisation}{極化}{---}
\GloRow{76}{Polynomideale}{多項式イデアル}{---}
\GloRow{77}{Primideale}{素イデアル}{\GloRef{ja-quad}{中川}, 9~頁 (PDF)}
\GloRow{78}{Primäre Ideale}{準素イデアル}{\GloRef{ja-kurano13}{青木、荒井ほか}, 37~頁}
\GloRow{79}{primären Komponenten}{準素成分}{\GloRef{ja-kurano13}{青木、荒井ほか}, 39~頁}
\GloRow{80}{Primärideal}{準素イデアル}{\GloRef{ja-kurano13}{青木、荒井ほか}, 37~頁}
\GloRow{81}{Primärideale}{準素イデアル}{\GloRef{ja-kurano13}{青木、荒井ほか}, 37~頁}
\GloRow{82}{Quotientenkörper}{商体}{\GloRef{ja-kurano13}{青木、荒井ほか}, 42~頁}
\GloRow{83}{Quotientenring}{商環}{---}
\GloRow{84}{Rationalbasis}{有理基底}{---}
\GloRow{85}{rationalen Funktionenkörpern}{有理関数体}{---}
\GloRow{86}{Reduzent}{還元子}{---}
\GloRow{87}{reduzible Formenreihe}{還元可能な形式列}{---}
\GloRow{88}{relativ vollständiges System}{相対的完全系}{---}
\GloRow{89}{Restklassenkörper}{剰余類体}{---}
\GloRow{90}{Restklassenring}{剰余類環}{---}
\GloRow{91}{Resultanten}{終結式}{---}
\GloRow{92}{Riemannschen Fläche}{Riemann 面}{---}
\GloRow{93}{Satz von der endlichen Kette}{有限鎖の定理}{---}
\GloRow{94}{simultane System zweier quadratischen Formen}{二つの二次形式の同時系}{---}
\GloRow{95}{Spur}{トレース}{\GloRef{ja-quad}{中川}, 32~頁 (PDF)}
\GloRow{96}{symbolischen Faltungsprozeß}{記号的折り畳み過程}{---}
\GloRow{97}{symbolischen Methode}{記号的方法}{\GloRef{ja-umeda30}{梅田}, 1~頁}
\GloRow{98}{symmetrischen Funktionen}{対称関数}{---}
\GloRow{99}{Teiler}{約数}{\GloRef{ja-quad}{中川}, 9~頁 (PDF)}
\GloRow{100}{Teilerkette}{約数鎖}{---}
\GloRow{101}{Teilerkettensatz}{約数鎖条件}{---}
\GloRow{102}{ternären biquadratischen Form}{三元四次形式}{---}
\GloRow{103}{Transzendenzgrad}{超越次数}{---}
\GloRow{104}{Überschiebung}{トランスヴェクション}{---}
\GloRow{105}{Unbestimmten}{不定元}{---}
\GloRow{106}{unzerlegbare}{分解不能}{---}
\GloRow{107}{Variationsprobleme}{変分問題}{---}
\GloRow{108}{Variationsrechnung}{変分法}{---}
\GloRow{109}{Vielfachenkette}{倍数鎖}{---}
\GloRow{110}{vollkommenem}{完全}{---}
\GloRow{111}{Zahlkörpers}{数体}{---}
\GloRow{112}{Zwischenkörper}{中間体}{---}
\Subhead{対照表に引用した著作}
\GloWork{ja-quad}{中川仁『代数学演習 代数的整数論』上越教育大学、2012 年度}{https://juen.repo.nii.ac.jp/record/6429/files/quadnf.pdf}
\GloWork{ja-psrt34}{伊藤稔「Cayley–Hamilton 型定理と不変式論」表現論シンポジウム講演集}{https://www.math.sci.hokudai.ac.jp/coe/sympo/psrt/PSRT_34/10--p98-117.pdf}
\GloWork{ja-mukai}{向井茂「不変式の話」『数学セミナー』2005 年 12 月号–2006 年 4 月号}{https://www.kurims.kyoto-u.ac.jp/\~{}mukai/paper/No_sol.pdf}
\GloWork{ja-umeda30}{梅田亨「非可換不変式論としての Capelli 型恒等式」表現論シンポジウム講演集}{https://www.math.sci.hokudai.ac.jp/coe/sympo/psrt/PSRT_30/10Umeda(revised).pdf}
\GloWork{ja-psrt15}{落合啓之「ある概均質ベクトル空間の不変式論」表現論シンポジウム講演集}{https://www.math.sci.hokudai.ac.jp/coe/sympo/psrt/PSRT_15/PSRT_15_105-122.pdf}
\GloWork{ja-kurano13}{青木省吾、荒井悠介ほか『虚2次体の類数公式』藏野研究室卒業論文、明治大学、2013 年度}{https://www.isc.meiji.ac.jp/\~{}kurano/soturon/ronbun/13kurano.pdf}
\clearpage\Drop{\Here-symbols}{1}{各論文の記号}
\Banner{日本語}{各論文の記号}
\noindent{\small 記号の意味は各論文の定めるところによる。ページ番号を押すと該当箇所が開く。\par}
\GloSym{2}{23}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Ordnung}, \textit{Grad}}}{Maisano に関する注では、\emph{Ordnung} は係数に関する次数を、\emph{Grad} は変数に関する次数を数える。他の著者ではこの二つの名称が逆になる。}{論文}
\GloSym{2}{25}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f=a_x^4\)}}{記号の四乗は三元四次形式を表す。記号の一覧で \(a,b,c\) は記号的計算の文字である。括弧 \((abc)\) は行列式を表す。二つの表は、形式を \(x\) と \(u\) に関する次数によって並べている。}{論文}
\GloSym{6}{183}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Integritätsbasis}}}{定義 VI でいう整基底とは、領域のすべての多項式が、\(\Omega\) の係数をもつそれらの多項式として表されるような、有限個の多項式の組である。論文 15 の加群の整係数基底は別の役割をもつ。}{論文}
\GloSym{9}{103}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G\)}}{ここでドイツ文字は数の領域を表す。冒頭の条件 I–IV は、閉じていること、商による表示、および領域がどの有理数や代数的数を含むかを述べる。}{論文}
\GloSym{13}{237}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\psi_i,\ \delta u_i,\ \mathrm{Div}\,A\)}}{\(\psi_i\) は Lagrange 式、\(\delta u_i\) は変分である。発散は \(\partial A_i/\partial x_i\) を独立変数にわたって加えたものである。(3)（\F{13}{238}）では、\(\delta f\) を含む辺に正の符号で現れる。}{論文}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f\equiv0(\mathfrak M),\quad\mathfrak N\equiv0(\mathfrak M)\)}}{第一の合同式は、\(f\) がイデアル \(\mathfrak M\) に属することを表す。第二の合同式では \(\mathfrak M\) が \(\mathfrak N\) を割り切る。今日の包含の記法では \(\mathfrak N\subseteq\mathfrak M\) である。順序に注意されたい。}{論文}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak D=(\mathfrak A,\mathfrak B)\)}}{同じ整除の約束のもとで、最大公約数は \(a\in\mathfrak A\)、\(b\in\mathfrak B\) の和 \(a+b\) の全体からなる。今日ふつう \(\mathfrak A+\mathfrak B\) と書かれるイデアルである。}{論文}
\GloSym{30}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak R,\ e\)}}{固定された部分環 \(\mathfrak R\) は単位元 \(e\) を含む。§\,1 では、加群、オーダー、整従属はこの環に関して考えられている。ここでの \emph{Ordnung} は整数論の意味である。}{論文}
\GloSym{31}{92}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\gamma\alpha_i=\sum_j c_{ji}\alpha_j\)}}{\(C\) の第 \(i\) 列は、第 \(i\) 基底元との積の係数を与える。Noether は基底を行として並べる。\(P\) による基底の変換は \(P^{-1}CP\) を与える（\F{31}{93}）。}{論文}
\GloSym{33}{71}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G,\ P,\ a\mapsto A\)}}{ここで \(\mathfrak G\) は群、\(P\) は係数体を表す。表現は \(ab\) を \(AB\) に移す。\F{33}{72}で \(\mathfrak H\) と読んだ文字は、作用素をもつ群を表す。}{論文}
\GloSym{35}{65}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak I,\ \mathfrak M(\mathfrak I)\)}}{ある零でない整数 \(a\) に対して \(a\cdot g(x)\) が \(\mathfrak I\) に属するとき、関数 \(g(x)\) は極大領域に属する。問題はこの分母にある。論文 6（\F{6}{183}）と同じく、整域についていう\emph{有限}とは、有限個の関数で生成されることをいう。元そのものは無限にありうる。}{論文}
\Subhead{「基底」という語の三つの用法}
\noindent{\small \Gl{84}{有理基底}では有理式による表示が許される。\Gl{47}{整基底}では多項式による表示が許される。\Gl{67}{加群基底}では、指定された環の元を係数とする線型の表示をとる。いずれの場合も、係数領域と生成元に対する条件は各論文に述べられている。\par}

\clearpage\endgroup
\begingroup\EnterLanguage{ko}
\pagestyle{empty}\bookmark[dest=\Pre ko-list,level=0]{한국어}
\Drop{ko-list}{1}{목차}
\Banner{AI가 옮긴 번역}{목차 1--11}
\LHead
\LRow{1}{1907}{삼원 4차 형식의 형식계 구성에 관하여}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{2}{1908}{삼원 4차 형식의 형식계 구성에 관하여}{Über die Bildung des Formensystems der ternären biquadratischen Form}
\LRow{3}{1910}{\(n\)변수 형식의 불변식론에 관하여}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{4}{1911}{\(n\)변수 형식의 불변식론에 관하여}{Zur Invariantentheorie der Formen von \(n\) Variabeln}
\LRow{5}{1913}{유리함수체}{Rationale Funktionenkörper}
\LRow{6}{1915}{유리함수의 체와 계}{Körper und Systeme rationaler Funktionen}
\LRow{7}{1916}{유한군 불변식의 유한성 정리}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}
\LRow{8}{1916}{임의 개수의 기본형식으로 이루어진 계의 불변식의 다항식 표현에 관하여}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}
\LRow{9}{1916}{정수적 초월수로 이루어진 가장 일반적인 영역}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}
\LRow{10}{1916}{동형사상의 함수방정식}{Die Funktionalgleichungen der isomorphen Abbildung}
\LRow{11}{1918}{주어진 군을 갖는 방정식}{Gleichungen mit vorgeschriebener Gruppe}
\clearpage
\Banner{AI가 옮긴 번역}{목차 12--23}
\LHead
\LRow{12}{1918}{임의의 미분식의 불변식}{Invarianten beliebiger Differentialausdrücke}
\LRow{13}{1918}{불변 변분 문제}{Invariante Variationsprobleme}
\LRow{14}{1919}{일변수 대수함수의 산술 이론과, 다른 이론들 및 수체론과의 관계}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}
\LRow{15}{1919}{이원형식의 정수 계수 불변식계의 유한성}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}
\LRow{16}{1920}{형식론에서의 급수전개에 관하여}{Zur Reihenentwicklung in der Formentheorie}
\LRow{18}{1921}{전사한 K.~Hentzelt의 소거론 논문에 관하여}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}
\LRow{19}{1921}{환영역에서의 아이디얼론}{Idealtheorie in Ringbereichen}
\LRow{20}{1922}{절대기약성의 한 대수적 판정기준}{Ein algebraisches Kriterium für absolute Irreduzibilität}
\LRow{21}{1922}{형식적 변분법과 미분불변식}{Formale Variationsrechnung und Differentialinvarianten}
\LRow{22}{1923}{다항식 아이디얼과 종결식의 이론에 관하여}{Bearbeitung von K. Hentzelt \(\dagger\): Zur Theorie der Polynomideale und Resultanten}
\LRow{23}{1923}{대수적 불변식과 미분불변식}{Algebraische und Differentialinvarianten}
\clearpage
\Banner{AI가 옮긴 번역}{목차 24--36}
\LHead
\LRow{24}{1923}{소거론과 일반 아이디얼론}{Eliminationstheorie und allgemeine Idealtheorie}
\LRow{25}{1924}{소거론과 아이디얼론}{Eliminationstheorie und Idealtheorie}
\LRow{26}{1924}{대수적 수체에서 아이디얼론의 추상적 구성}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}
\LRow{27}{1925}{아이디얼론에서의 Hilbert 수}{Hilbertsche Anzahlen in der Idealtheorie}
\LRow{28}{1925}{군 지표와 아이디얼론}{Gruppencharaktere und Idealtheorie}
\LRow{29}{1926}{표수 \(p\)인 유한 선형군의 불변식의 유한성 정리}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik \(p\)}
\LRow{30}{1927}{대수적 수체와 대수함수체에서 아이디얼론의 추상적 구성}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}
\LRow{31}{1927}{대수적 수체 또는 대수함수체의 오더에 대한 판별식 정리}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}
\LRow{33}{1930}{산술적 관점에서 본 초복소수와 표현론}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}
\LRow{35}{1929}{정수 계수 함수로 이루어진 극대영역에 관하여}{Über Maximalbereiche aus ganzzahligen Funktionen}
\LRow{36}{1930}{아이디얼의 미분과 디퍼런트}{Idealdifferentiation und Differente}
\clearpage

\pagestyle{reading}
\setcounter{footnote}{0}\ReaderLanguage{ko}
\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\providecommand{\srcdisplay}[2]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2$}\par\smallskip}
\providecommand{\srcdisplaytwo}[3]{\par\smallskip\noindent
  \makebox[3.2em][l]{#1}\makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2\qquad #3$}\par\smallskip}
\providecommand{\srcdisplayblock}[2]{\par\smallskip\noindent
  \begin{minipage}[c]{3.2em}\raggedright #1\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.2em\relax}\centering
    \(\displaystyle\begin{aligned}#2\end{aligned}\)\end{minipage}\par\smallskip}
\makeatother
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\makeatletter
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\rcdots}{\,\cdots\,}
\providecommand{\srcfn}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnote{#2}\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfnmark}[1]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotemark\addtocounter{footnote}{-1}\endgroup}
\providecommand{\srcfntext}[2]{\begingroup
  \NoetherNewcommand{\thefootnote}{#1}\footnotetext{#2}\endgroup}
\makeatother
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\srcnumdisplay}[3][3.4em]{\par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}\begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\srcspaced}[1]{\leavevmode{\lsstyle\hyphenchar\font=-1 #1}}\providecommand{\srcspacedit}[1]{\leavevmode{\itshape\lsstyle\hyphenchar\font=-1 #1}}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mRprime}{\mathfrak{R}'}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\texorpdfstring}[2]{#1}

\PaperStart{1}{1907}{삼원 4차 형식의 형식계 구성에 관하여}\NFolio{1}{176}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\begin{center}
{\Large\bfseries 1. 삼원 4차 형식의 형식계 구성에 관하여}\par
\vspace{1.2em}
에미 뇌터\par
\vspace{0.8em}
(저자의 학위논문에서 발췌.)\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907), 176--179쪽
\end{center}

삼원 4차 형식의 형식계는 Gordan, Maisano, Pascal의 논문들\srcfn{1)}{P.~Gordan, Über das volle Formensystem der ternären biquadratischen Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen 제XVII권, 217--233쪽. 1880); G.~Maisano, 1. Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado (Giorn. di Battaglini XIX). 2. Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria (Rend. Circ. Mat. di Palermo I. 1887); E.~Pascal, Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori (Memoria premiata dalla R.~Accademia delle scienze fisiche e matematiche di Napoli. 1905).}에서 다루었다. Gordan은 특수한 자기동형 형식 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$의 54개 구성식으로 이루어진 완전한 형식계를 세웠는데, 그 바탕에는 그가 이원 형식론의 형식계에 사용한 것과 비슷한 원리들이 놓여 있다.

Maisano는 일반 4차 형식에 대하여 \protect\Example{24}계수차수 5까지의 형식들\srcfn{2)}{여기서 “계수차수”는 계수에 관한 차수를, “변수차수”는 변수에 관한 차수를 뜻한다.}과 더 높은 계수차수의 몇몇 불변식, 공변식, 반공변식을 제시했다. 그가 사용한 방법은 Gordan이 Math. Annalen 제I권에서 삼원 3차 형식에 적용한 방법이다. Pascal은 \NFolio{1}{177}Maisano의 결과를 이용하면서 주로 4차 형식이 인수들로 분해되는 문제를 다룬다\srcfn{1)}{두 번째 짧은 논문에서 Maisano는 계수차수 6, 변수차수 6인 세 공변식의 선형종속성을 증명하려 한다. 완전히 갖추어지지 않은 이 증명과 달리 Pascal은 계수차수 6인 세 공변식의 선형독립성과 계수차수 9인 세 불변식의 선형독립성을 증명했다고 본다. 그러나 실제로는 한편의 세 공변식 사이와 다른 한편의 세 불변식 사이에 각각 선형관계가 존재한다는 것이 나의 계산에서 드러났다. Pascal의 표기법으로 쓴 명시적 공식은 다음과 같다. \[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta.
\] \[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}.

\emph{내 연구의 목표는 일반 삼원 4차 형식의 형식계를 세우는 것이다. 여기서는 우선 그 주요 토대만을 제시하여, 이른바 “상대 완전계”}\srcfn{2)}{명칭에 관해서는 Gordan-Kerschensteiner, Vorlesungen über Invariantentheorie, 제II권, 227쪽을 보라.}\emph{를 세운다.}

삼원 형식의 계를 구성하는 기본 발상은 이원 형식론에서와 같다. 첫 번째 상대 완전계, 곧 이원 형식론에서 가져온 형식들의 계에서 출발하여 일정한 법칙에 따라 법이 갈수록 높은 계들로 나아간다. 이 과정은 어떤 법의 계가---그 법을 기본형식으로 삼았을 때---유한하고 알려진 것이 되거나, 또는 어떤 법이 불변식을 인수로 갖는 형식들로 환원될 수 있을 때까지 계속된다. 첫째 경우에는 상대 완전계와 그 법의 계에 전이연산을 시행하여 절대 완전계를 얻는다. 둘째 경우에는 상대 완전계와 절대 완전계가 일치한다. Hilbert가 형식계의 유한성을 일반적으로 증명했으므로, 이 절차는 반드시 끝나야 한다.

우리의 경우에는 첫 번째 상대 완전계의 법 $(abc)$를 다음 법들로 환원할 수 있다. \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{및}\quad \nu=(abu)^4;
\] 이로부터 mod $\nu$에 관한 상대 완전계를 쉽게 얻는다. 이제 법열로 다음 형식들을 택한다. \[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\] \[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots
\] 그리고 mod $s$에 관한 상대 완전계를 구성할 때 나타나는 두 이차형식 $u_\varrho^2$와 $t_x^2$를 추가 법으로 덧붙인다. 그러면 $s$ 다음에 오는 법 $(ss'u)^4$가 법 $(\varrho,t)$로 환원 가능함을 보일 수 있다. 그런데 두 이차형식의 연립 형식계는 유한하고 알려져 있으므로, 이로써 앞에서 말한 종결에 도달한다. mod $(\varrho,t)$에 관한 상대 완전계로는 331개의 구성식이 얻어진다. ---

이제 사용한 방법에 관하여 몇 가지를 더 적어 둔다.

형식을 생성하는 기본 과정인 \emph{축약 과정}은 삼원 형식론에서 다음과 같이 정의할 수 있다.

기호적 곱 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\] 에서 인수쌍들을 \[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{또는}\ s_xu_\tau & t_xu_\tau\ \text{또는}\ t_xu_\sigma\\[0.45em]
\text{각각 다음으로} & (stu) & (\sigma\tau x) & s_\sigma\ \text{또는}\ s_\tau & t_\tau\ \text{또는}\ t_\sigma\\[0.45em]
\text{축약} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\] 바꾸면, 그 결과로 생기는 형식들은 원래 형식에서 축약을 통해 얻어진 것이다\srcfn{1)}{Gordan. Math. Annalen, 제XVII권, 219쪽.}.

이때 언제나 $s_\sigma=0;\ t_\tau=0$으로 둘 수도 있다. 각 축약 사이의 관계에 대해서는 다음 정리가 성립한다.

\emph{축약 I과 II는 기본 축약이다. 축약 III과 IV는 합성 순서와 무관하게 이 기본 축약들로 합성할 수 있다. 다시 말해 주어진 식에서 축약으로 생기는 모든 형식을 만들려면 축약 I과 II만 적용하면 된다.}\srcfn{2)}{$n$과 $\mu$, 또는 각각 $m$과 $\nu$가 동시에 0이 되는 경우에는 이 정리에 예외가 생긴다. 그때 “형식열”은 대각 성분 하나로 줄어든다.}

“형식열”이란 하나의 시작형식과, 그 형식 자체에서 축약을 통해 생겨나는 모든 형식을 함께 이르는 것으로 정의한다. 위 정리에 따르면 형식열 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$를 직사각형 도식으로 배열할 수 있다. 도식에서 나아갈 때에는 다음을 얻는다.
\begin{enumerate}
\item \NFolio{1}{179}오른쪽으로 한 열 이동하면, 바로 왼쪽의 형식들에서 축약 I로 생기는 모든 형식,
\item 아래쪽으로 한 행 이동하면, 바로 위의 형식들에서 축약 II로 생기는 모든 형식, 따라서 축약으로 생기는 모든 형식.
\end{enumerate}

이 전제 아래에서 환원자에 관한 정리들은 가장 일반적인 형태로 말할 수 있다. 먼저 다음과 같이 정의한다.
\begin{center}
“환원자란 환원 가능한 형식열이다.”
\end{center}
그러면 다음이 성립한다.

\begin{center}
\emph{어떤 형식열의 시작형식이 환원 가능한 까닭이 그 성분 하나가 환원자와의 축약으로 생겨났기 때문이고, 그 형식열의 끝형식이 바로 그 성분에서 축약으로 생겨났다면, 전체 형식열은 환원 가능하다.}
\end{center}

그 밖의 환원 방법으로는 다음을 들 수 있다.
\begin{enumerate}
\item 이른바 “이중 환원”, 곧 한 형식을 두 가지 방식으로 환원하여 더 높은 형식들 사이의 관계를 얻는 방법,
\item “분해되는 형식과의 축약”. 이 방법은 일부는 환원자를 통한 환원의 성격을, 일부는 “이중 환원”의 성격을 띤다.
\end{enumerate}

\PaperStart{2}{1908}{삼원 4차 형식의 형식계 구성에 관하여}\NFolio{2}{23}
\setcounter{footnote}{0}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}
\providecommand{\qtext}[1]{\glqq #1\grqq{}}
\begin{center}
{\Large\bfseries 2. 삼원 4차 형식의 형식계 구성에 관하여\srcfn{*)}{서론과 제I장의 짧은 발췌문이 “Sitzungsber. der phys.-med. Sozietät Erlangen 1907”, 176--179쪽에 발표되었다.}}\par
\vspace{0.8em}
\emph{에미 뇌터} 양 (에를랑겐)\par
\vspace{1.2em}
Journal f. d. reine u. angew. Math. 134 (1908), 23--90쪽 및 표 2개
\end{center}

\vspace{3em}

\begin{center}
\textbf{서론.}
\end{center}

삼원 4차 형식의 \protect\Example{102}형식계는 \emph{Gordan}, \emph{Maisano}, \emph{Pascal}의 연구에서 다루어졌다\srcfn{**)}{\emph{P.~Gordan}, Über das volle Formensystem der ternären biquadratischen Form \[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\] (Math. Annalen, 제XVII권 (1880), 217--233쪽.) \emph{G.~Maisano}, 1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}. (Giorn. di Battaglini XIX.) 2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}. (Rend. Circ. Mat. di Palermo I, 1887.) \emph{E.~Pascal}, \emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}. (Memoria premiata dalla R.~Accademia delle scienze fisiche e matematiche di Napoli. 1905.)}. \emph{Gordan}은 이원 영역의 형식계에 사용했던 것과 비슷한 \protect\Example{27}원리를 바탕으로, 특수한 자기동형 형식 \(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\)의 54개 구성식으로 이루어진 완전한 형식계를 세웠다.

\emph{Maisano}는 일반 4차 형식에 대해 계수차수 5까지의 \protect\Example{71}형식들\srcfn{***)}{여기서 “계수차수”는 계수에 관한 차수를, \protect\Example{36}“변수차수”는 변수에 관한 차수를 뜻한다.}과 더 높은 계수차수의 몇몇 \protect\Example{51}불변식, \protect\Example{61}공변식, \protect\Example{60}반공변식을 제시하였다. 그 방법은 \emph{Gordan}이 Math. Annalen 제1권에서 삼원 3차 형식에 적용한 것이다. \emph{Pascal}은 \emph{Maisano}의 결과를 이용하여 주로 4차 형식의 인수분해 문제를 다루었다\srcfn{*)}{두 번째 짧은 논문에서 \emph{Maisano}는 계수차수 6, 변수차수 6인 세 공변식의 선형 종속성을 보이려 하였다. 완전하지 못한 이 증명과 달리 \emph{Pascal}은 계수차수 6인 세 공변식의 선형 독립성과 계수차수 9인 세 불변식의 선형 독립성을 증명했다고 여겼다. 그러나 실제로 한편의 세 공변식 사이에, 다른 한편의 세 불변식 사이에 각각 선형 관계가 존재한다는 사실은 이 논문의 공식 (13), §~11과 공식 (22), §~17의 주에서 확인되며, 그곳에 이 관계들이 명시적으로 주어져 있다. \emph{Pascal}의 통지에 따르면 이 모순은 그의 논문 46쪽에 있는 반공변식 $p$(여기서는 $\varrho$라 부른다)의 식에 생긴 수치 오류로 설명된다.}.

\emph{이하 연구의 목적은 일반 삼원 4차 형식의 형식계를 세우는 것이다. 이 논문에서는 그 주된 기초만을 제시하고, 이른바 \protect\Example{88}“상대 완전계”}\srcfn{**)}{명칭에 대해서는 §~3a를 참조하라.}\emph{를 구성한다.}

이 논문은 \emph{Gordan}의 연구와 \NFolio{2}{24}밀접하게 이어져 있지만, 그곳에서 아주 일반적으로만 제시된 원리들을 먼저 세부적으로 전개해야 했다. 축약들 사이의 관계에 관한 한 정리를 이용하고 “형식열”(§~1)을 도입함으로써 환원정리를 엄밀하게 정식화하고 완성하며(§~3), 특수한 급수 전개를 재귀적으로 구성하는 일(§~2)은 환원을 실제로 수행하기 위한 계산 수단을 제공한다.

삼원 형식계를 구성하는 기본 발상은 이원 영역에서와 같다. 첫 번째 상대 완전계, 곧 이원 영역에서 넘겨받은 형식들의 계에서 출발하여 일정한 법칙에 따라 법이 점점 더 높은 계들로 나아간다. 이 과정은 \protect\Example{65}어떤 법의 계가 --- 그 법을 기본형식으로 삼았을 때 --- 마침내 유한하고 알려진 것이 될 때까지, 또는 한 법을 불변식을 인수로 갖는 형식들로 환원할 \protect\Example{104}수 있을 때까지 계속된다. 첫째 경우에는 상대 완전계를 그 법의 계와 전이연산하여 절대 완전계를 얻고, 둘째 경우에는 상대 완전계와 \protect\Example{2}절대 완전계가 일치한다. \emph{Hilbert}가 형식계의 유한성을 일반적으로 증명했으므로, 이 절차는 반드시 유한 단계에서 끝나야 한다.

우리의 경우 첫 번째 상대 완전계의 법 $(abc)$(§~4)은 다음 법들로 환원된다. \[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{및}\quad \nu=(abu)^4
\] (§~5). 이어서 $\nu$를 법으로 하는 상대 완전계를 구한다(§~6). 이 결과들은 일반 4차 \NFolio{2}{25}형식에 대해 이미 \emph{Gordan}의 연구에 제시되어 있지만, 여기의 유도 방식은 더 높은 차수의 형식으로 더 쉽게 옮길 수 있다.

이제 법열로 다음 형식들을 택한다(§~7). \[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

$s$를 법으로 하는 상대 완전계를 구성할 때, 그 계에 나타나는 두 이차형식 $u_\varrho^2$와 $t_x^2$를 법으로 첨가한다(§~9와 10). 따라서 $(s,\varrho,t)$를 법으로 하는 상대 완전계를 구성한다. 이어서 (§~17) 법 $(ss'u)^4$가 법 $\varrho$와 $t$로 환원 가능함을 보인다. 이로써 그다음의 더 높은 계는 $(\varrho,t)$를 법으로 하는 \protect\Example{94}상대 완전계로 넘어간다. 그런데 두 이차형식의 연립계는 유한하고 알려져 있으며, 일반적인 경우 20개의 구성식으로 이루어진다\srcfn{*)}{\emph{Clebsch-Lindemann}, Vorlesungen über Geometrie. (제I권, 288쪽 이하) 서로 동변인 두 형식의 계. \emph{Gordan}, Über Büschel von Kegelschnitten. (Math. Ann. 제XIX권, 530쪽). 서로 반변인 두 형식의 계.}. 그러므로 $(\varrho,t)$를 법으로 하는 상대 완전계를 세움으로써 위에서 말한 종결점에 이른다. 절대 완전계를 만들기 위하여 이 계를 $(\varrho,t)$의 계와 전이연산하는 일은 이후의 과제로 남겨 둔다.

$(\varrho,t)$를 법으로 하는 상대 완전계로 331개의 구성식을 얻으며, 첨부된 표에서는 이를 변수 $x$와 $u$에 관한 차수에 따라 배열하였다.

끝으로 도입한 기호들을 한눈에 볼 수 있도록 정리한다. \begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 제I장. \quad 삼원 형식에 관한 일반 정리.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 1.}\quad \emph{축약 과정. 형식열.}
\end{center}\nopagebreak[4]

형식을 생성하는 기본 과정은 \protect\Example{23}\emph{축약 과정}이며, 삼원 영역에서는 다음과 같이 정의할 수 있다. 기호곱 \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\] \NFolio{2}{26}이 주어졌다고 하자. 인수쌍 \[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{또는}\ s_xu_\tau
\qquad t_xu_\tau\ \text{또는}\ t_xu_\sigma
\] 을 각각 \[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{또는}\ s_\tau
\qquad t_\tau\ \text{또는}\ t_\sigma,
\] 로 바꾸는 것을 축약 \[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\] 라 하면, 이렇게 생기는 형식들은 원래 형식에서 축약으로 얻어진 것이다\srcfn{*)}{\emph{Gordan}, Math. Annalen 제XVII권 219쪽.}.

이때 식 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$는 두 형식의 실제 곱 $S\cdot T$로 볼 수도 있고, 여러 기호열을 가진 하나의 형식으로 볼 수도 있다. \[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\] 첫째 경우에는 형식 $S$와 $T$의 축약이라 하고, 둘째 경우에는 “형식 $\Lambda$의 자기 축약”이라 한다. 간결함을 위해 이하에서는 언제나 다음을 가정한다. 이는 실제로 뒤에서 살필 모든 형식에 성립한다. \srcnumdisplay{(a)}{\begin{gathered}
s_\sigma^\lambda=0,\\
t_\tau^\varkappa=0
\end{gathered}} 여기서 0이 아닌 임의의 $\lambda$와 $\varkappa$를 취하고, 이 식들을 임의의 다른 축약들과 결합한다. 이는 형식 $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$가 이른바 “정규형”임을 뜻한다. 즉 변수 $x$와 $u$에 관해서든 변수 $y$와 $v$에 관해서든 $\Omega$-과정을 적용하면 0이 된다.

따라서 조건 (a)는 아무런 제한도 주지 않으며 언제나 달성할 수 있다\srcfn{*)}{\emph{Gordan}, Math. Annalen 제V권 104쪽 참조.}.

개별 \NFolio{2}{27}축약들 사이의 관계에 대해서는 이제 다음 정리가 성립한다.

\emph{정리 I. 축약 I과 II는 기본 축약이며, 합성 순서와 무관하게 이들로부터 축약 III과 IV를 합성할 수 있다. 다시 말해, 주어진 식에서 축약으로 생기는 모든 형식을 만들기 위해서는 축약 I과 II만 적용하면 된다.}

\textbf{증명:} 항등식 정리와 행렬의 곱정리를 각각 사용하고 (a)를 고려하면 다음이 따른다. \[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\] \[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\] \[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\] 따라서 축약 I과 II를 합성하면 축약 III과 IV가 생긴다. 이는 축약 I, 곧 인수 $(stu)u_\sigma u_\tau$에 축약 II를 적용할 때에도, 축약 II, 곧 인수 $(\sigma\tau x)s_xt_x$에 축약 I을 적용할 때에도 마찬가지이다.

\protect\Example{26}\emph{형식열}\srcfn{**)}{\emph{Clebsch}, Über eine Fundamentalaufgabe der Invariantentheorie (Abh. der Gött. Ges. d. Wiss. 제XVII권), §~17 및 §~18 끝 참조. “형식열”은 더 높은 형식에 따른 배열 원리에 의해 그곳에서 도입한 “본래적으로 환원된 동치계”와 구별된다.} 을 하나의 시작형식과 이 시작형식의 자기 축약으로 생긴 모든 형식으로 이루어진 것으로 정의하고, 그 시작형식으로 형식열을 나타낸다. 여기서 자기 축약이 더 많은 형식을 “더 높은 형식”이라 하며, 서로 동등한 축약 $s_\tau$와 $t_\sigma$ 가운데 하나를 더 높은 것으로 정규화해야 한다. 형식열의 구성 법칙에서 다음이 따른다.

1) 형식열의 각 형식은 시작형식의 기호들에 관해 선형이다.

2) 서로 반변인 기호열을 각각 두 개씩 가진 시작형식에서는 형식열이 유일하게 정해진다. 더 많은 기호열을 가진 시작형식에서는 항등식 정리로 연결되는 축약들 가운데 특정 축약들을 우선시함으로써 형식열을 유일하게 정규화해야 한다.

정리 I에 따라 형식열 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ ($m>n;\ \mu>\nu$)는 \NFolio{2}{28}다음 직사각형 도식으로 배열할 수 있다.
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{여기서 그리고 이하의 비슷한 곳에서, \noethpIIrosette{}가 붙은 아래쪽 부분은 도식의 오른쪽 위에 같은 기호로 표시한 자리에 이어 붙여야 한다.}

이 도식에서

1) 한 열씩 오른쪽으로 나아가면 바로 왼쪽의 형식들에 축약 I을 적용하여 생기는 모든 형식을 얻고,

2) 한 행씩 아래로 나아가면 바로 위의 형식들에 축약 II를 적용하여 생기는 모든 형식을 얻는다.

따라서 축약으로 생기는 모든 형식을 얻는다.

전체 형식열의 임의의 형식 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ 또는 $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$는 새로운 형식열의 시작을 이룬다. 이 새 형식열은 직사각형 도식에서 해당 형식 $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ 또는 $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$를 왼쪽 위 꼭짓점으로 삼고, 인수 $t_\sigma^\varkappa s_\tau^\lambda$를 갖는 모든 형식으로 이루어진다.

후기. 수 $n$과 $\mu$(각각 $m$과 $\nu$)가 0이 되는 경우에는 정리 I에 예외가 생긴다. 이때 축약 I, II 및 IV는 더 이상 존재하지 않지만 축약 III(각각 IV)는 여전히 존재한다. 이 경우에는 다음 도식의 대각 성분을 형식열이라 한다. \[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{또는 각각}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\] \NFolio{2}{29}축약 I과 II가 존재하지 않는 것과 일치하게, 이 경우 형식열의 편극에 따른 급수 전개는 언제나 시작 성분으로 환원된다. 그러나 환원자에 관한 정리들은 성립한다.

\begin{center}
\textbf{§ 2.}\quad \emph{형식열의 편극에 따른 급수 전개}\srcfn{*)}{Study, Methoden zur Theorie der ternären Formen (Teubner 1889) II. §~7 참조. 그곳의 유도와 달리 우리의 유도는 수치 계수 $C_{pr\varrho}$를 빠르게 계산하여 정하는 방법을 제공한다. 특수화 a), a')에서 Clebsch--Study 전개는 다음과 같을 것이다. \[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\] 따라서 인수 $u_x$를 가진 모든 항을 생략해야 한다는 사실을 알고 있을 때 우리의 전개에서는 계산 도중에 이미 나타나는 단순화를 그 전개에서는 할 수 없다.}.
\end{center}

$n$개 변수를 가진 형식에 대해서는 두 종류의 급수 전개가 명시적으로 주어져 있다\srcfn{**)}{Gordan, Über Kombinanten, §~2와 5 (Math. Ann. 제V권) 참조.}.

1) 서로 반변인 변수열을 하나씩 가진 형식 $s_x^m u_\tau^\nu$에 대해서는 $u_x$의 거듭제곱에 따라 진행하는 급수이며, 그 계수들은 “정규형”이다.

2) 서로 동변인 변수열 두 개를 가진 형식 $s_x^m t_x^{n-\lambda}t_y^\lambda$에 대해서는 \protect\Example{74}기본 공변식의 편극(형식열 $s_x^m t_x^n$의 편극)에 따른 전개이며, 삼원 영역에서는 다음과 같다. \[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
 {\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

서로 반변인 변수열을 두 개씩 가진 형식 \[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
\] 에 대해 두 전개를 결합한다. 즉 $u_x$의 \NFolio{2}{30}거듭제곱에 따른 전개를 세우되, 그 계수는 변수 $x$와 $u$에 관해 취한 형식열 $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$의 합성 편극이 되게 한다.

서로 반변인 기호열(각각 변수열)을 두 개씩 가진 경우의 급수만 세우면 충분하다. 기호열(변수열)을 두 개씩 하나의 새로운 열로 묶으면, 더 많은 기호열(변수열)을 가진 형식들을 이 경우로 환원할 수 있기 때문이다.

형식열의 모든 형식이 기호열과 변수열을 각각 두 개만 포함하게 하기 위해 다음과 같이 특수화한다. \[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\] 그리고 특수화 a), a')에 대해 전개를 수행한다.

전개 I을 직접 옮기면 형식 $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$에 대해서는 합성 편극을 얻는다. 그러나 형식 $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$에 대해서는 합성 편극 대신 그러한 편극들의 항들이 생긴다. 이 항들을 계산하려면 계속 새로운 보조변수를 도입하여 마지막에야 서로 같게 놓아야 하므로 계산이 불필요하게 복잡해진다.

따라서 우리는 간접적인 길을 택한다. 형식열의 모든 형식의 합성 편극, 곧 식 \[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa}
\] 을 이 편극들의 시작항들로 나타내고, 그 결과 생기는 재귀 방정식계를 역으로 풀어 원하는 편극에 따른 전개를 얻는다.

전이 원리에 따라 한 형식의 $\lambda$차 편극 $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$ ($\lambda\le n$)에는 다음 전개가 성립한다\srcfn{*)}{Gordan, Die Resultante binärer Formen (Kap. I, §~5). Rend. Circ. Mat. di Palermo XXII. 1906.}. $\lambda>n$인 경우에는 $[s_y^m t_y^n]_{x^{m+n-\lambda}}$의 전개를 통하여 첫째 경우로 돌아간다. \[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\] 이에 대응하여 $\varkappa$차 편극 $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$에는 다음이 성립한다. \[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

두 식을 곱하고 특수화 a)와 a')를 도입하면 다음을 얻는다. \[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\] 여기서 $u_x$의 거듭제곱에 따라 전개하면서 첫째 항을 따로 떼어 낸다. $\sum'_{r,\varrho}$는 항 $r=0$, $\varrho=0$을 생략한다는 뜻이다. 또 26쪽의 (a)를 고려하면 다음을 얻는다. \[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\] 여기서 \[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\lambda\le n,\\
\varkappa\le\nu\text{일 때}.
\end{array}
\] 이고, 수 \[\lambda,n;\varkappa,\nu.\]의 나머지 배열들에 대해서도 이에 대응하는 식을 얻는다. 따라서 식 \[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\] 은 하나의 합성 편극으로 환원된다. 또한 항등식 \[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\] 을 적용하면, 형식열의 더 높은 형식들에 대응하는 같은 방식으로 구성된 식들의 합으로 환원된다.

이를 반복하면 다음 전개에 이른다. \[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\] \NFolio{2}{32}수치 계수 $C_{pr\varrho}$는 (II.)를 반복하여 생기는 방정식계의 계수 $c_{r\varrho}$와 $c'_{r\varrho}$로부터 유일하고 재귀적으로 계산된다(42쪽의 예 참조). 나머지 특수화들에서도 이와 같은 전개를 얻는다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 3.}\quad \emph{환원정리.}
\end{center}\nopagebreak[4]

형식과 형식계의 환원에 관한 잘 알려진 정리들을 이제 §~1과 §~2에 연결하고자 한다. 이를 위해 이원 형식론에서 가져온 몇몇 정의가 필요하다.

a) 주어진 형식열을 법으로 하는 \emph{상대 완전계}란 다음 성질을 지닌 형식계를 말한다. 이 형식들을 임의로 곱한 것을 축약하여 생기는 모든 구성식은 그 계의 형식들로 된 다항식으로 나타낼 수 있으며, 다만 계의 형식들을 법의 계와 축약하여 생긴 식들로 이루어진 가법적 항은 제외한다\srcfn{*)}{Gordan-Kerschensteiner, Vorlesungen über Invariantentheorie. 제II권, 227쪽.}.

b) 어떤 형식이 불변식을 인수로 갖는 형식들 또는 “더 높은 형식들”로 나타낼 수 있을 때 그 형식을 \emph{환원 가능}하다고 한다. 다시 말해, 해당 형식이 속한 전체 형식열의 더 높은 형식들, 또는 법의 기호를 더 높은 차수로 포함하는 형식들로 나타낼 수 있을 때이다.

이제 환원자에 관한 정리들\srcfn{**)}{Gordan, Math. Annalen 제XVII권, 222쪽.}은 가장 일반적인 형태로 다음과 같이 진술할 수 있다.

\textbf{정의:} \protect\Example{86}\emph{환원자란 환원 \protect\Example{87}가능한 형식열이다.}

\textbf{정리 II.} \emph{형식열의 시작형식이 그 항들 가운데 하나가 환원자와 축약하여 생겼기 때문에(환원자를 인수로 갖기 때문에) 환원 가능하고, 그 형식열의 끝형식도 바로 이 항에서 축약하여 생겼다면, 전체 형식열은 환원 가능하다}\srcfn{*)}{정리 II가 가져오는 단순화는 다음 예에서 볼 수 있다. 특수 형식 $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$에 대해서는 $a_\nu^2a_x^2u_\nu^2$가 환원자이다. 따라서 정리 II에 의해 형식열 \[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\] 의 환원이 따른다. 이는 $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$가 항 $a_\nu^2(abu)$에서 축약하여 생겼기 때문이다. 반면 Gordan은 앞의 글 231쪽에서 형식들 \[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\] 을 하나씩 환원한다.}.

\textbf{증명:} 형식열은 시작항을 그 자체 안에서 축약하여 생긴다. 따라서 한편으로는 환원자와 더 높게 축약하여, 다른 한편으로는 환원자를 그 자체 안에서 축약하여 생긴다. 두 경우 모두 §~2에 따라 형식열의 모든 형식은 환원자의 형식열에 대한 편극(전이연산)으로 나타낼 수 있다.

다른 환원 \NFolio{2}{33}방법들에서는 시작형식에서 전체 형식열로 나아가는 추론이 더 이상 성립하지 않는다. 그 방법들은 다음과 같다.

1) 이른바 \emph{“이중 환원”}.

이는 서로 독립적인 두 환원자를 인수로 갖는 식을 두 가지 방식으로 환원하는 것을 뜻하며, 이로써 환원의 도착점이 된 더 높은 형식들 사이의 관계가 생긴다.

한편 “이중 환원”을 체계적으로 적용하면 모든 관계를 얻어야 한다\srcfn{**)}{예를 들어 “이중 환원”으로 다음을 찾았다. 형식 $a_\eta^3$(§~10)의 환원인데, 이 형식은 Maisano가 불필요하게 계에 포함시킨 유일한 형식이다. 이어서 서론의 주에서 언급한 3개의 공변식과 3개의 불변식 사이의 관계도 찾았다.}. 다른 한편, 서로 다른 식들에 적용한 “이중 환원”이 새로운 관계를 내놓지 않을 때에는 더 높은 형식들의 독립성에 대한 판정 기준과 계산 검산을 동시에 얻게 된다.

2) \emph{분해 가능 형식과의 축약.}

여기서 “분해 가능 형식”이란 --- 통상적인 개념을 약간 일반화하여 --- 더 낮은 차수의 형식들의 곱과 “더 높은” 형식들로 나타낼 수 있는 형식을 뜻한다. 형식들의 곱은 한 번 축약하면 다시 곱으로 옮겨 간다. 마찬가지로 \emph{비선형} 형식들의 곱은 특수화 a')와 \NFolio{2}{34}b')(§~2)에서 곱 정리에 따라 두 번 축약하면 다시 곱으로 옮겨 간다. \[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\] 따라서 분해 가능 형식의 1차 편극(전이연산)과 몇몇 2차 편극은 다시 분해 가능 형식이다. 그러므로 다음이 따른다.

분해 가능 형식에 대한 1차(2차) 전이연산의 한 \emph{항}이 분해 가능 형식과 한 번(두 번) 축약하여 생겼다면, 그 항 자체도 분해 가능 형식이 된다.

a) 분해 가능 형식의 형식열에서 바로 다음의 더 높은 형식들이 분해되거나 환원 가능해지는 경우, 또는 한 번 축약할 때 특수화 $y=\widehat{uv}$나 $v=\widehat{xy}$가 일어나는 경우,

b) 나머지 한 번의 축약들이 더 높은 형식으로 이어지는 경우(§~12, B. $H_k$와 $H_k(k\eta x)$ 참조).

그러한 전이연산의 항은 다음 경우에도 분해될 수 있다.

c) 나머지 한 번의 축약들이 더 낮은 형식으로 이어지고, 이 낮은 형식들이 분해 가능 형식과의 축약과는 독립적으로 분해되는 경우이다. 즉 곱들과 환원하려는 형식으로 나타낼 수 있는 경우인데, 이때에는 해당 항의 수치 계수가 항등적으로 0이 되지 않는다는 사실을 매번 계산으로 먼저 확인해야 한다. 이는 낮은 형식의 “이중 환원”에 지나지 않는다(§~23, C. $H_\vartheta(\theta H u)(\theta s u)$ 참조).

분해 가능 형식은 함수행렬식과의 모든 한 번의 축약으로 생기며\srcfn{*)}{Gordan, 앞의 글 §~3 참조.}, 그 밖에도 몇몇 더 높은 축약으로 생긴다. 다음이 성립한다. \[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\] \[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\] 유사한 공식이 쌍대 형식들 \[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{및}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\] 에 대해서도 성립한다.

이 절의 \NFolio{2}{35}정리들에 따라 $S$와 $T$의 축약에서 생기는 모든 환원 불가능한 형식을 세우기 위한 규칙은 다음과 같다.

가장 낮은 축약부터 시작하여, 미리 임의로 정해 둔 경로(예를 들어 행별로 또는 대각 성분에 대칭이 되도록)를 따라 형식열 $ST$를 구성해 나가다가 환원자를 인수로 갖는 형식에 이를 때까지 계속한다. 이 형식이 정하는 형식열은 끝형식이 정리 II에서 세운 조건을 만족하는 즉시 제외한다. 환원 가능한 형식열을 모두 제거한 뒤에는 이중 환원을 적용하여 나머지 환원 가능한 형식들을 모두 제거하고, 분해 가능 형식들도 모두 제거한다. 서로 독립적으로 환원 가능한 형식열들이 겹쳐서 두 번 덮는 전체 형식열의 위치에서는 더 높은 형식들을 환원할 계기가 생긴다(§~11, D 참조).

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 제II장. \quad 상대 완전 기본계.}

\textbf{§ 4.}\quad\emph{첫 번째 상대 완전계.}
\end{center}\nopagebreak[4]

이하에서는 첫 번째 정리를 제외하고 4차 형식에 한정한다. 그러나 법들을 적절히 선택하면 §§~5와 6의 결과를 더 높은 차수의 형식으로 쉽게 옮길 수 있으며, 이 결과들은 3차 형식에도 마찬가지로 성립한다\srcfn{*)}{3차 형식의 경우 이와 유사하게 유도한 대응 공식은 다음과 같다: \[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\] \[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3.
\end{gathered}
\] \[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\] \[ a_s^2a_xu_s=\frac13a_s^3\cdot u_x=\frac13S\cdot u_x. \tag{2.} \] \[ \left. \begin{aligned} (a\Delta u)^2&=a_s-\frac{S}{6}u_x^2,\\ (a\Delta u)^3&=0. \end{aligned} \right\} \tag{3.} \] \[ \left. \begin{aligned} \theta(s)=(ss_1x)^2&=2a_t+\frac13S\cdot\theta-\frac13Tu_x^2,\\ \theta(t)=(tt_1x)^2&=-\frac13S\cdot a_t+\frac23T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T. \end{aligned} \right\} \tag{4.} \] 법의 열: $(abc)$; $\Delta$; $s$; $t$ (법 $t$의 계는 유일한 형식 $t$로 이루어진다).}.

임의 차수의 형식에 대한 첫 번째 상대 완전계는 잘 알려진 다음 정리로 얻어진다.

\noindent\NFolio{2}{36}\textbf{정리 III.} \emph{이원 영역에서 넘겨받은 형식들, 즉 대응하는 이원 형식의 형식계에 속한 형식들로부터 Clebsch의 전이 원리에 따른 경계 첨가로 생기는 형식들은 $(abc)$를 법으로 하는 상대 완전계를 이룬다.}

\noindent\textbf{증명:} 형식 $Q'_1,\ldots Q'_n$이 하나의 이원 기본형식의 완전계를 이룬다는 다음 이원 관계 \[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\] \srcfntext{*)}{Gordan--Kerschensteiner, 앞의 글 134쪽.} 에는 경계 첨가를 통하여 다음 삼원 관계가 대응한다. \[
Q-F(Q_i)=\sum_\lambda u_x\cdot(abc)\varphi_\lambda .
\] 그러나 이것은 바로 $(abc)$를 법으로 하는 상대 완전계의 정의 방정식이다. 4차 형식에서는 넘겨받은 형식들의 계가 다음 형식들로 이루어진다. \[
\begin{gathered}
f=a_x^4;\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,
\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\] 이들 가운데 처음 네 형식은 $((abc),\nu)$를 법으로 하는 상대 완전계를 이룬다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 5.}\quad\emph{법 $(abc)$를 법 $\Delta$와 $\nu$로 환원.}
\end{center}\nopagebreak[4]

괄호 인자 하나로만 주어진 법 $(abc)$는 정의(§~3, a)에 따라 계의 형식들로 환원해야 한다. 달리 말하면 형식열 $(abc)$를 유일하게 정규화해야 한다(§~1 참조).

다음 형식들이 \[
\Delta=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\] 법으로서 충분하다는 것, 즉 형식들 \[
\begin{gathered}
\Delta=(abc)^2a_x^2b_x^2c_x^2,
\qquad a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,
\qquad i=a_\nu^4=(abc)^4
\end{gathered}
\] 이 형식열 $(abc)$를 \NFolio{2}{37}정한다는 것을 보일 것이다. 형식열 $a_\nu$에는 다음 항등식에 따라 형식 $a_\nu^3$이 빠진다. \[
a_\nu^3=(abc)^3a_x(bcu)=\frac13u_x\cdot(abc)^4=\frac13i\cdot u_x.
\]

법 하나를 더 높은 법으로 환원하려면 정의에 따라, 그 법과의 가장 일반적인 축약 또는 고려 대상인 모든 특수 축약을 더 높은 법과의 축약으로 환원해야 한다.

우리의 경우 가장 일반적인 축약은 다음 식들에서 생긴다. \[
(abc)a_x^3b_y^3c_z^3,
\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\] (3차 형식들에서 넘겨받음), \[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\] (2차 형식들에서 넘겨받음), 그리고 이 식들을 편극하여 생긴다.

이 식들을 $\Delta$와 형식열 $a_\nu$의 편극, 또는 각각 그 시작항들로 계산하기 위해 §~2에서와 같이 간접적인 길을 택한다. 편극항들 \[
(abc)^2a_x^2b_y^2c_z^2,
\qquad
 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{등}
\] 을 기호 인자 $(abc)$를 갖는 식들의 선형 결합으로 전개하고, 방정식계를 역으로 풀어 원하는 관계들과 서로 다른 변수 조합에 따라 취한 \NFolio{2}{38}편극들 사이의 한 관계를 얻는다. 계산에는 항등식 정리와 행렬식의 곱 정리를 이용한다.

$(abc)a_x^3b_y^3c_z^3$에 대한 방정식계는 다음과 같다.
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)-\frac12\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3a_\nu(\nu yz)^3a_x^3-\frac32\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)+\frac16i\cdot(xyz)^3
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$은 시작항에서 변수들을 순환 치환하여 생기는 세 항의 합을 뜻한다. 방정식들은 그 합의 각 항에 대해서도 개별적으로 성립한다.}

이로부터 $(abc)a_x^3b_y^3c_z^3$에 대해 다음을 얻고, $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$와 $(abc)a_xb_yc_za_x^2b_x^2c_x^2$에 대해서도 유사한 계산으로 다음을 얻는다. \[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)
+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3\\
&\quad-\frac16a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

이로써 네 형식 $f,\theta,K,j$로 이루어진, $(\Delta,\nu)$를 법으로 하는 상대 완전계를 얻었다.

따라서 이원 영역에서 넘겨받지 않은 $f$와 $\theta$의 모든 전이연산, 그리고 이원 영역에서 $(ab)^4$로 환원 가능한 전이연산 $(a\theta u)^2$는 모두 기호 $\Delta$와 $\nu$로 나타낼 수 있다.

이하에서 기본이 \NFolio{2}{39}되는 환원 공식들을 전개 IV의 특수화로, 또는 더 짧게는 직접 계산(기호의 교환)으로 얻는다. $a_\vartheta(a\theta u)^2$, $a_\vartheta^2(a\theta u)^2$, $(a\theta u)^2$에 대해서는 다음과 같이 둔다. \[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\] $(a\theta u)^2$에 대해서는\srcfn{*)}{Gordan--Kerschensteiner, 앞의 글 92쪽.} 다음을 쓴다. \[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

여기에 역시 법 $(abc)$의 환원에서 생긴 다음 공식도 취한다. \[
\begin{array}{r@{\qquad}l}
(2.) & a_\nu^3a_xu_\nu=\frac13i\cdot u_x.
\end{array}
\]

\emph{공식 (1.)과 (2.), 그리고 기본형식 $\nu$에 대해 이와 유사하게 만든 공식들로부터, 분해 가능 형식들에 관한 관계들을 제외한 이후의 모든 환원 공식이 편극을 통해 유도된다.} 공식 (1.)에서 다음을 알 수 있다.

형식열은 다음과 같이 환원된다. \[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\longrightarrow& \text{기호 }\nu\text{만으로},\\[0.2em]
a_\vartheta &\longrightarrow& \text{기호 }\Delta\text{와 }\nu\text{로},\\[0.2em]
(a\theta u)^2 &\longrightarrow& \text{기호 }j,\Delta\text{와 }\nu\text{로},\\[0.2em]
(a\theta u)^2\text{(축약 I의 경우)} &\longrightarrow& \text{기호 }j\text{와 }\nu\text{로},\\[0.2em]
(a\theta u)^2\text{(축약 II의 경우)} &\longrightarrow& \text{기호 }\Delta\text{와 }\nu\text{로}.
\end{array}
\]

따라서 다음과 같이 바꾸어 쓸 수 있다.
\begingroup
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\begin{enumerate}
\item $(\Delta,\nu)$를 법으로 하여: $j$와의 축약을 $(a\theta u)^2$ 또는 $(a\theta u)^3$과의 대응하는 축약으로 바꾼다.
\item \NFolio{2}{40}$(\nu)$를 법으로 하여: $\Delta$와의 축약을 $a_\vartheta$ 또는 $a_\vartheta(a\theta u)$와의 대응하는 축약으로 바꾸거나, $(a\theta u)^2$과의 특수한 축약으로도 바꾼다(후자는 한 번의 축약 I로만 이어진다).
\end{enumerate}
\endgroup
특히 다음이 성립한다. \[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§ 6.}\quad\emph{법 $(\Delta,\nu)$를 법 $(\nu)$로 환원.}
\end{center}\nopagebreak[4]

앞 절의 환원 공식들은 $\nu$를 법으로 하는 상대 완전계를 직접 세울 수단을 제공한다. 넘겨받은 형식들의 계에는 형식 $\Delta$와 $(a\Delta u)=N$만 덧붙이면 된다는 것을 보일 것이다(3차 형식의 경우와 유사하며, 사실 일반적으로 성립한다).

법 $\Delta$를 환원하기 위해 고려해야 할 모든 특수 축약, 즉 $(\Delta,\nu)$를 법으로 하는 상대 완전계와 $\Delta$의 계 사이의 축약을 살펴본다. 계수에 관한 차수가 가장 낮은 형식들, 곧 $f$와 $\Delta$의 축약에서 출발한다.

\NFolio{2}{41}형식 $(a\Delta u)^2$, $(a\Delta u)^3$, $(a\Delta u)^4$를 환원하기 위해 §~5에 따라 기호 $\Delta$를 형식열의 더 낮은 형식으로 바꾼다. 즉 다음 식들을 \[
a_\vartheta b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\] 1) 형식열 $a_\vartheta$의 편극(기호 $\Delta$와 $\nu$)에 따라,

2) 형식열 $b_\vartheta(b\theta u)^2$의 편극(기호 $\nu$)에 따라

전개하여 다음 환원 공식들을 얻는다(계산은 아래 참조). \[
\begin{aligned}
\text{a)}\quad \underline{(a\Delta u)^2}
&=\frac12(\vartheta \nu x)^2-\frac25f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta \nu x)^2
+u_x^2\left\{\frac16i f-\frac1{40}s\right\},\\
(3.)\quad\text{b)}\quad \underline{(a\Delta u)^3}
&=-\frac3{10}\theta_\nu(\vartheta \nu x),\\
\text{c)}\quad \underline{(a\Delta u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho.
\end{aligned}
\]

($a_j^2$를 소거한 뒤 식 $a_\vartheta^2(b\theta u)^2$, $a_\vartheta^2(b\theta u)^3$, $a_\vartheta^2(a\theta u)^2(b\theta u)^2$, $a_\vartheta^2(a\theta u)(b\theta u)^3$을 이중 환원해도 같은 결과를 얻는다.) 공식 (3.)으로부터 $(a\Delta u)^2$가 법 $\nu$에 관한 환원자임이 따른다. 따라서 다음을 얻는다.

1) $\Delta$의 계의 환원: 형식열 $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$은 환원자 $(a\Delta u)^2$를 인수로 갖는다.

2) 법 $\Delta$와의 축약으로 생긴 계의 환원:

형식열 $(\theta\Delta u)^2$은 환원자 $(a\Delta u)^2$를 인수로 갖는다.

형식 $(\theta\Delta u)$와 $\Delta_\vartheta$에 대해서는 다음을 얻는다. \[
(a\Delta u)^2(abu)=(\theta\Delta u)-u_x\cdot\Delta_\vartheta(\theta\Delta u),
\] \[
(a\Delta u)(a\Delta b)=-\frac12\Delta_\vartheta+\frac12u_x\cdot\Delta_\vartheta^2.
\]

그러나 환원자 $(\theta\Delta u)$로부터 법 $\Delta$와의 축약으로 생기는 계의 환원이 따른다.

\bigskip

따라서 $\nu$를 법으로 하는 상대 완전계는 다음 여섯 형식으로 이루어진다. \[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

\NFolio{2}{42}§~2의 급수 전개에 대한 예로 공식 (3.)a의 유도를 자세히 제시한다. 이후의 계산에서는 최종 공식 III을 직접 세울 것이다. (0이 되는 형식의 편극은 계산 도중에 이미 생략하였다. 첫째 줄은 전개 II에 따라 대입한 값을, 둘째 줄은 연립계의 마지막 방정식부터 시작하여 재귀적으로 구한 최종값을 나타낸다.)

전개 II에 따라 다음이 성립한다. \[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\] \[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{전개 I에 따라}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{전개 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{전개 I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

1)과 4)로부터 다음이 따른다. \[
\begin{aligned}
(a\A u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\[0.4em]
(a\A u)^2&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

($\theta$의 기호로 환산하는 데 대해서는 §§~8과 9를 참조하라.) 공식 (3.)a는 보조변수 $w=x\widehat{ub}$를 도입하여 전개 \NFolio{2}{44}I을 직접 전이하면 더 짧게 계산할 수도 있다. 반면 공식 (3.)b와 (3.)c에서는 우리가 택한 방법이 이미 더 간단해진다. (3.)b에서는 §~9에 따라 인수 $u_x$를 가진 모든 항을 생략해야 한다는 것을 미리 알고 있다. (3.)b와 (3.)c의 계산에는 다음을 얻는다. \[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\A u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[0.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\A u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

후기: §~5에 따라 환원 가능한 $f$와 $j$의 전이연산들도 같은 방식으로 계산된다. 다음을 얻는다. \[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

(3.)과 (4.) 및 이원 영역으로부터의 전이에 의해 다음이 따른다. \[
(\theta\theta'u)^2=\frac13 j\cdot f\modu{\nu}\srcfn{*)}{Gordan--Kerschensteiner, 앞의 글 181쪽.}.
\] 형식열 $(\theta\theta'u)^2$의 나머지 형식들과 형식 $\theta'_\vartheta$는 기호 $\nu$로 환원 가능하다. 따라서 다음과 같이 바꿀 수 있다. \[
\modu{\nu}:\quad f\cdot j\text{와의 축약을 }(\theta\theta'u)^2\text{와의 대응하는 축약으로 바꾼다}.
\] 또한 다음을 얻는다. \[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A.\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 제III장.\quad $(s,\varrho,t)$를 법으로 하는 상대 완전계.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 7.}\quad\emph{계 구성의 개요.}
\end{center}\nopagebreak[4]

$\nu$를 법으로 하는 상대 완전계에서 그다음으로 높은 법을 법으로 하는 상대 완전계로 넘어가려면, 정의 §~3에 따라 이 더 높은 법에 관하여 $\nu$의 계를 구성하고 이를 $\nu$를 법으로 하는 상대 완전계의 형식들과 축약해야 한다. 그런데 $\nu=u_\nu^4$는 4차 반공변식으로서 형식 $f$와 쌍대 관계에 있다. 따라서 $\nu$를 기본형식으로 보면 $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$를 법으로 하는 여섯 형식의 상대 완전계를 얻는다.

그러므로 $s$를 법으로 하는 상대 완전계(계 III)를 구성하려면 다음 두 계를 전이연산해야 한다. \[
\begin{array}{ll}
\text{계 I:} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{와}\vphantom{\dfrac11}\\[0.3em]
\text{계 II:} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\] 형식 $g$는 환원 가능하며, 따라서 계 II는 다섯 형식으로만 이루어진다는 것이 드러날 것이다(공식 (13.)).

\NFolio{2}{46}계산 과정에서 이차형식들 \[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\qquad t=t_x^2=a_\eta^4H_x^2
\] 을 법으로 첨가하여 $(s,\varrho,t)$를 법으로 하는 상대 완전계를 얻는다. 이때 법 $(\varrho,t)$는 법 $s$보다 더 높은 법으로 간주한다.

개별 형식들은 계수차수에 따라 배열한다.

축약 \[
\theta_\eta(K_\eta,\theta_l,\ldots)
\] 을 축약 \[
H_\vartheta(H_k,L_\vartheta,\ldots).
\] 보다 더 높은 것으로 정규화한다. 이로써 §~1과 §~3b에 따라 같은 계수차수의 개별 형식들의 순서가 유일하게 정해진다.

같은 계수차수의 형식들은 표를 이용하여 구성한다.

I. 특정 계수차수를 얻기 위해 계 I과 계 II의 어떤 형식들을 서로 축약해야 하는지 제시한다.

II. 형식열의 도식에 따라 환원 불가능한 형식들을 제시한다.

III. 환원 가능하거나 분해 가능한 형식열 또는 형식을 환원한다. 즉 전체 형식열이 끊기는 위치를 밝히고, 이로써 제시한 것들이 모든 환원 불가능한 구성식을 소진한다는 것을 증명한다.

IV. 결론으로서 1) 새로 생긴 환원자들을 제시하고, 2) 같은 계의 형식들과 곱을 이루어 다른 계의 형식들과 축약하는 데 들어가지 않는 형식들을 제시한다.

다음 두 경우만 나타난다는 것이 드러날 것이다.

1) 계 I의 형식 하나와 계 II의 형식 하나를 각각 축약하는 경우.

2) $\theta$ 또는 $H$의 거듭제곱, 또는 한 계의 두 형식을, 다른 계의 형식 하나씩과 축약하는 경우.

\NFolio{2}{47}다음과 같은 축약 도식을 얻게 될 것이다. \[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{계 I}} & \text{와 축약} & \multicolumn{3}{c}{\text{계 II}}\\[0.25em]
1. & \text{계수차수} & f & & 2. & \text{계수차수} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

계산을 검산하기 위해 “이중 환원” 외에도 다음 두 특수 형식을 이용한다. \[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\dfrac{i}{6}u_x^2,& s&=\dfrac{i}{3}f,\\
a_\eta^2&=-\dfrac19i\theta,& \A_\nu^2&=\dfrac{i}{6}\theta,& \sigma&=-\dfrac{i}{6}j,\\
g&=-\dfrac23i\A,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\dfrac43if,& a_\eta^2&=\dfrac29i\theta,\\
\A_\nu^2&=\dfrac1{15}i\theta,& \sigma&=\dfrac43ij,& g&=\dfrac43i\A,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

후기: 공식 (1.), (2.), (3.), (4.)에 대응하여 기본형식 $\nu$에 대해서는 다음 공식들이 성립한다. \[
\tag{5.}
\begin{array}{@{}c|c|c@{}}
\cdot & \underline{H_\nu}=\dfrac13u_x\cdot\sigma & \cdot\\[0.45em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.45em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.45em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\] \[
\begin{aligned}
A&=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,\\
B&=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,\\
C&=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\end{aligned}
\] \[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-\frac45u_x\cdot s_\eta(Hsu)^2+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 8.}\quad\emph{계수차수 3의 형식들(계 III).}
\end{center}\nopagebreak[4]

\noindent\textbf{$f$와 $\nu$의 축약.}

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{환원:} \[
a_\nu^3=\frac13iu_x\qquad\text{(공식 (2.)).}
\]
\noindent\emph{결론:} 1) $a_\nu^3$은 \NFolio{2}{48}환원자이다. 2) $f$는 반변 형식 $(j)$과의 곱 안에서만 $\nu$와 축약된다. $f$에 대한 $\nu$의 경우에도 마찬가지이다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 9.}\quad\emph{계수차수 4의 형식들(계 III).}
\end{center}\nopagebreak[4]

\noindent\textbf{$\theta$와 $\nu$의 축약.}

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{환원:} 환원자 $a_\nu^3$으로부터 식 $a_\nu^3(abu)$, $a_\nu^3b_\nu$, $a_\nu^3b_\nu(abu)$을 다음과 같이 두고 이중 환원한다. \[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3
=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4
=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s
=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s
=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

다음 공식들이 생긴다. \[
\tag{9}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
&\underline{\theta_\nu^3(\vartheta\nu x)}=0
&\underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{첨가한 법, \S\ 7}).\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
&&
\end{array}
\]

\noindent\emph{결론:} 1) $\theta_\nu^2(\vartheta\nu x)^2$은 \NFolio{2}{49}환원자이다. 2) $\nu$는 반변 형식 $(g)$과의 곱 안에서만 $\theta$와 축약된다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 10.}\quad\emph{계수차수 5의 형식들(계 III).}
\end{center}\nopagebreak[4]

\[
\text{축약:}\left\{\begin{array}{l}
K,j,\A \text{와 }\nu,\\
f\text{와 }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\] \[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

\noindent A) 형식열 $K_\nu^3$: 환원자 $a_\nu^3$.

형식 $K_\nu^2(k\nu x)^2$: 환원자 $\theta_\nu^2(\vartheta\nu x)^2$. \[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\] \NFolio{2}{50}은 §~3에 따라 분해 가능 형식이다.

\noindent B) 형식 \[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\] 이고, 따라서 \[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{\S\ 5 끝부분 참조}).
\]

\noindent C) 형식 $\A_\nu^4$: 환원자 $\theta_\nu^4$.

형식 $\A_\nu^2$와 $\A_\nu^3$: 형식 $\A$를 형식열의 더 낮은 형식들로 바꾸어 얻는 환원자 $a_\nu^3$ 또는 $\theta_\nu^4$(§~5 끝부분), 즉 식들 \[
a_\vartheta a_\nu^3,\qquad
a_\vartheta a_\nu^3\theta_\nu\ \text{및}\
a_\vartheta\theta_\nu^4.
\] 의 이중 환원으로 얻는다. $\A_\nu^3$을 두 가지로 계산하면 더 높은 형식 $a_\eta^3$을 환원할 계기가 생긴다.

\noindent\NFolio{2}{51}\emph{환원 공식:} \[
\tag{10}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{공식의 유도:} \[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\] \[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\] \[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) C)의 $\A_\nu^3$을 이중 환원하여 $a_\eta^3$을 환원한다.

나머지 \NFolio{2}{52}환원들은 §~9의 계산과 쌍대인 계산으로 얻는다.

\noindent\emph{환원 공식:} \[
\tag{11}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3&
\underline{a_\eta^2(aHu)^2}&=\dfrac49 i \nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
&\underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{법으로 첨가}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

1) $(j\nu x)^4$, $\A_\nu^2$, $a_\eta^2(aHu)$는 환원자이다.

2) $\nu$는 반변 형식들과의 곱 안에서만 $K,j,\A$와 축약된다. $f$가 $H$와 축약되는 경우와 $j$가 $\nu$와 축약되는 경우에도 마찬가지다. 왜냐하면 $\theta_\nu(\vartheta\cdot j,\nu,x)^3$이 §~11 B에 따라 환원 가능해지기 때문이다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§11.}\quad \textbf{계수차수 6의 형식들(계 III).}
\end{center}\nopagebreak[4]
\[
\text{축약:}\left\{\begin{array}{l}
\theta^2,\ f\cdot j,\ N \text{과 }\nu,\\
\theta\text{와 }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

\noindent A) $(\vartheta^2\nu x)^4$는 공식 (3.)a에 따라 분해된다. \[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$은 \NFolio{2}{53}공식 (9.)a에 따라 분해된다. 이때 §~6 끝부분에 따라 $f\cdot j$를 $(\theta\theta'u)^2$으로 바꾸고 $\theta_\vartheta'$의 환원 가능성을 이용한다. \[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\] 형식 $a_\nu(j\nu x)^3$과 $a_\nu^2(j\nu x)^2$: 환원자 $a_j$와 $(j\nu x)^4$. \[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\] \[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) 형식열 $N_\nu^2$: 환원자 $\A_\nu^2$. $(n\nu x)$와 $N_\nu(n\nu x)$는 §~3에 따라 함수행렬식에 대한 전이연산으로서 분해된다.

\noindent D) \emph{환원의 개요:}

a) 형식열 $\theta_\eta^2H_\vartheta$: 환원자 $a_\eta^2(aHu)$. (더 높은 기호를 갖는 형식들로 이어진다.)

b) 형식열 $\theta_\eta H_\vartheta$: 이중 환원을 통한 환원자 $a_\eta^2(aHu)$. (더 높은 기호를 갖는 형식들과 전체 형식열의 더 높은 형식들, 즉 형식열 $\theta_\eta^2$로 이어진다.) $\theta_\eta H_\vartheta$ 대신 형식열 \[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\] 을 고찰한다. 여기서 기호 $\theta$를 더 낮은 형식 $(abu)$로 바꾸면 형식열 \[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\] 의 이중 환원을 거쳐 끝형식 \[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\] 에 이른다.

c) 형식열 $\theta_\eta^3$: 형식열 $\theta_\eta H_\vartheta$와 $\theta_\eta^2H_\vartheta$에 동시에 속하는 형식들, 즉 형식열 $\theta_\eta^2H_\vartheta$의 형식들을 이중 환원하여 얻는다. 한편으로는 더 높은 기호를 갖는 형식들로 환원하고, 다른 한편으로는 더 높은 기호를 갖는 형식들과 더 높은 형식열 $\theta_\eta^3$으로 환원한다.

d) 형식 $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\vartheta\eta x)^2$, $\theta_\eta^3(\vartheta\eta x)$: §~9의 계산과 마찬가지로 환원자 $a$를 이용한 이중 환원으로 얻는다.

e) 형식 $\theta_\eta^2(\theta Hu)^2$와 $\theta_\eta^2(\vartheta\eta x)^2$: 환원자 $\A_\nu^2$와 $(a\A u)^4$를 이용하여 식 $\A_\nu^2(a\A u)^4$와 $(a\A\widehat{\nu x})^4$을 이중 환원함으로써 얻는다.

f) 형식 $H_\vartheta$와 $H_\vartheta^2$: 분해 가능 형식이다. $H_\vartheta^2$의 경우 이는 식 $\A_\nu^2(a\A u)^2$의 이중 환원으로, 또는 곱 $(a_\nu^2)^2$, $a_\nu^2\cdot b_{\nu_1}$을 계의 형식들로 직접 \NFolio{2}{54}계산함으로써 얻는다. ($(a_\nu)^2$을 이와 같이 계산하면 분해 가능 형식들 사이의 관계가 생긴다.)

g) 형식열 $\theta\cdot H$의 형식들이 두 가지 환원 방법을 허용하기 때문에, 즉 두 환원 가능한 형식열에 속하기 때문에 다음과 같이 더 높은 형식들이 환원된다. \[
\begin{array}{rl}
g&\theta_\eta^2(\vartheta\eta x)^2\text{의 이중 환원으로: 환원 d)와 e)를 허용한다;}\\[0.3em]
s_\vartheta^2(\theta s u)&\theta_\eta^3(\vartheta\eta x)\text{의 이중 환원으로: 환원 c)와 d)를 허용한다}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\theta_\eta^2H_\vartheta^2\text{의 이중 환원으로: 환원 a)를 허용하고}\\
&\text{환원자 }\theta_\nu^2(\vartheta\nu x)^2\text{을 인자로 갖는다;}\\[0.3em]
s_\nu^2&\theta_\eta^3H_\vartheta\text{의 이중 환원으로: 환원 a)와 c)를 허용한다.}
\end{array}
\] 나머지 형식들의 독립성은 형식열 $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$의 이중 환원으로 증명된다.

\noindent\emph{환원의 실행:}

제시한 구성 법칙에 따르면 이중 환원에서 생기는 관계들이 서로 독립이므로, 환원 a), b), c), d)의 존재는 선험적으로 명백하다. 환원 e), f), g)에서는 항등식이 생기지 않는다는 것을 계산으로 증명해야 한다.

형식열 $\theta\cdot H$의 대각 성분에 대칭을 이루도록 형식 $\theta_\eta$까지 나아가면서, 환원 a), b), c), d)로 얻은 공식들도 일부 계산의 개요와 함께 제시한다. 이 공식들은 일부는 환원 e), f), g)에, 일부는 뒤에서 사용되기 때문이다.

\noindent 1) f)에 따른 $H_\vartheta$와 $H_\vartheta^2$. 다음과 같이 둔다\srcfn{*)}{등호 대신 쓴 기호 $\sim$은 축약 III과 IV에서 생기는 형식들보다 더 높은 형식에 $u_x$를 곱한 곱들을 생략했다는 뜻이다.}. \[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\] \NFolio{2}{55}$\theta_\eta H_\vartheta$의 값을 대입하면 다음 공식들이 생긴다. \[
\tag{12}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2+\frac1{12}s\cdot\nu-\frac19 i f\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) b)에 따른 $\theta_\eta H_\vartheta$: \[
\begin{aligned}
a_\eta^2(aHu)(abu)
&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)\sim\theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\] 공식 (5.)와 (11.)에 따라 다음이 성립한다. \[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) $\theta_\eta H_\vartheta(\theta Hu)$는 b)에 따라 $\theta_\eta H_\vartheta$와 같은 방식으로 계산된다. \[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) b)에 따른 $\theta_\eta H_\vartheta(\vartheta\eta x)$; d)에 따른 $\theta_\eta^2(\vartheta\eta x)$(§~9 참조): \[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\] \[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{ccc}
\theta_\eta H_\vartheta^2\text{: b)에 따라},&
\theta_\eta^2H_\vartheta\text{: a)에 따라},&
\theta_\eta^2H_\vartheta\text{: b)에 따라, 이로써 }\theta_\eta^3\text{: c)에 따라},\\
a_\eta^2(aHb)(bHu)\text{에서};&
a_\eta^2(Hab)(abu)\text{에서};&
a_\eta^3(bHu)(abu)\text{에서}:
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\varrho-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{그리고 이로부터}
\]
\[
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) e)에 따른 $\theta_\eta^2(\theta Hu)^2$: \[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4+\nu\cdot\varrho
\quad(\text{공식 (3.) c에 따라}),
\] \[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{공식 (10.) a에 따라}),
\] \[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) d)와 e)에 따른 $\theta_\eta^2(\vartheta\eta x)^2$. 이로부터 더 높은 형식 $g$를 환원한다.

§~9와 \NFolio{2}{56}유사하게 계산하면 다음이 성립한다. \[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta-\frac1{12}g=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\varrho x)^2+\frac4{15}f\cdot a_\varrho^2+\frac8{15}f\cdot t\quad(\text{공식 (11.)에 따라}).
\end{aligned}
\] \NFolio{2}{57}위와 같은 방식으로 대응하는 계산을 하면 다음이 성립한다. \[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{공식 (3.) c에 따라}),
\] \[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&=-\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{공식 (10.)에 따라}):
\end{aligned}
\] 따라서 \[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\] 이고, g)에 따라 $\theta_\eta^2(\vartheta\eta x)^2$의 두 값을 비교하면 \srcnumdisplay{(13.)\srcfnmark{*)}}{0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{이는 서론의 주에서 언급한 계수차수 6, 변수차수 6인 세 공변식 사이의 관계이다.}

\noindent 8) a)와 b)에 따른 $\theta_\eta^2H_\vartheta(\theta Hu)$, 이로부터 c)에 따른 $\theta_\eta^3(\theta Hu)$(인수 $u_x$를 갖는 형식들은 0이 된다): \[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\varrho x),
\] \[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\varrho x),
\] \[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) a)와 b)에 따른 $\theta_\eta^2H_\vartheta(\vartheta\eta x)$, 이로부터 c)에 따른 $\theta_\eta^3(\vartheta\eta x)$. d)에 따른 $\theta_\eta^3(\vartheta\eta x)$, 이로부터 g)에 따른 더 높은 형식 $s_\vartheta^2(\theta su)$의 환원(인수 $u_x$를 갖는 형식들은 0이 된다): \[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\] \[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\] \[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\varrho(\vartheta\varrho x)+\frac15(atu):
\] \srcnumdisplay{(14.)}{s_\vartheta^2(\theta su)=\frac45\theta_\varrho(\vartheta\varrho x)+\frac25(atu).
}

\noindent \NFolio{2}{58}10) a)에 따라, 또 환원자 $\theta_\nu^2(\vartheta\nu x)^2$을 통하여 얻는 $\theta_\eta^2H_\vartheta^2$, a)와 c)에 따른 $\theta_\eta^3H_\vartheta$, c)에 따른 $\theta_\eta^4$. 이로부터 g)에 따라 더 높은 형식 $s_\vartheta^2(\theta su)^2$과 $s_\nu^2$을 환원한다. \[
\begin{aligned}
\text{a)에 따라}\quad
\theta_\eta^2H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)^2\text{에 의하여}.\quad
\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\varrho x)^2.
\end{aligned}
\] \[
\begin{aligned}
\text{a)에 따라}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\] \[
\begin{aligned}
\text{c)에 따라}\quad
\theta_\eta^3H_\vartheta:\quad a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\varrho x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\] c)에 따라 \[
\theta_\eta^4=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\varrho^2-\frac{14}{45}(\nu\varrho x)^2+\frac2{15}(atu)^2.
\] g)에 따라 $\theta_\eta^2H_\vartheta^2$의 두 값에서 다음을 얻는다.
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (15.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\varrho x)^2-\frac19J\cdot u_x^2\\
&=\frac89i\cdot a_\nu^2+\frac8{15}\theta_\varrho^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\varrho x)^2-\frac4{27}i^2\cdot u_x^2.
\end{aligned}
\)
\end{minipage}
\par\smallskip
g)에 따라 $\theta_\eta^3H_\vartheta$의 두 값에서 다음을 얻는다.
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (16.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
s_\nu^2=\frac43i\cdot a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-\frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2.
\)
\end{minipage}
\par\smallskip
공식 (16.)은 법 $(ss'u)^4$의 \NFolio{2}{59}환원을 위한 기초를, 공식 (13.)은 $s$의 계를 환원하기 위한 기초를 제공한다(§~17.).

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

1) $a_\nu(j\nu x)^3$, $\theta_\eta H_\vartheta$, $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\theta Hu)^2$은 환원자이며, $a_\nu(j\nu x)^2$, $H_\vartheta$, $H_\vartheta^2$은 분해 가능 형식이다.

2) 계 II의 형식 $j(\nu)=g=(\nu\eta x)^4H_x^2$은 환원 가능하다.

3) 유일한 반변 형식 $g$가 환원 가능해지므로, $\nu$는 같은 계의 형식들과의 거듭제곱이나 곱 안에서 계 I과 전혀 축약되지 않는다.

$\theta$는 반공변식으로 볼 때만 곱이나 거듭제곱 안에서 축약되고, 이에 대응하여 $H$는 공변식으로 볼 때만 그러하다(§~13 B 참조).

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 12.}\quad\emph{계수차수 7의 형식들.}
\end{center}\nopagebreak[4]
\[
\text{축약:}\left\{\begin{array}{l}
\theta\cdot K\text{와 }\nu,\\
K,j,\A\text{와 }H,\\
f\text{와 }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$은 분해 가능 형식 $(\vartheta^2\nu x)^4$에 대한 한 번의 전이연산으로서 분해된다.

\noindent B) 형식열 $H_kK_\eta$: 환원자 $H_\vartheta\theta_\eta$.

형식열 $K_\eta^2(KHu)$: 환원자 $a_\eta^2(aHu)$.

형식열 $K_\eta^2(k\eta x)$: 환원자 $\theta_\eta^2(\vartheta\eta x)$.

\NFolio{2}{60}여기서 생기는 형식열 $K_\eta^3$의 이중 환원은 더 높은 형식열 $(j\eta x)^3$을 환원할 계기를 준다.

$(KHu)$, $(k\eta x)$, $K_\eta(k\eta x)$는 §~3에 따른 분해 가능 형식이다.

$H_k(KHu)$와 $K_\eta(KHu)$는 분해 가능 형식 $K_\nu(k\nu x)$ 및 다음 함수행렬식과 한 번 축약하여 생기므로 분해된다. \[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\] $K_\nu^2$의 이중 표현에는 분해 가능 형식들 사이의 한 관계가 대응한다. 다음을 얻는다. \[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{곱정리})\modu{(\nu^3)},\end{aligned}
\] \[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu:
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{이 경우의 $f\cdot\theta_\nu^3\cdot \nu$처럼 반공변식 하나를 포함하는 형식들의 곱은 분해 가능 형식들 사이의 모든 관계에서 생략한다. 계 $s_{IV}$에 공식을 적용할 때에는 이러한 곱들이 아무 의미도 갖지 않기 때문이다.} 형식 $H_k$, $H_k(k\eta x)$, $H_k^2$, $H_k^2(k\eta x)$는 분해 가능 형식 $H_\vartheta$와 $H_\vartheta^2$와 한 번 축약하여 생기므로 분해된다(§~3. 2), a)와 b) 참조).

다음이 성립한다. \[
H_k=H_\vartheta(a\theta u)\sim[H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu).\qquad(\text{2) a의 특수화 }y=\widehat{uv}).
\] \[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S\ 3. 2)b).
\] \[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent \NFolio{2}{61}C) 형식열 $(j\eta x)^3$: B)에 따른 형식열 $K_\eta^3$의 이중 환원으로 환원 가능하다. 다음과 같이 둔다. \[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{\S\ 5 끝부분 참조.})
\end{aligned}
\] 유사한 설정은 형식열의 끝형식까지 성립한다. \[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\] 형식 $(j\eta x)^2$: 1) \protect\Example{75}분해 가능 형식 $H_\vartheta^2$에 대한 관계 ((12.) b)를 두 번 편극하여 분해된다.

2) 곱 $a_\nu\cdot\theta_\nu^3$을 직접 계산하여 분해된다. 이로부터 더 높은 형식 $(\A Hu)^2$이 분해된다. 다음을 얻는다.
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (18.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2\cdot a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3\cdot a_{\nu_1}
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}
\)
\end{minipage}
\par\smallskip
다음과 같이 두었다. \[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{곱정리})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\] \[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) 형식열 $\A_\eta(\A Hu)$: 환원자 $\A_\nu^2$.

$(\A Hu)^2$은 C)에 따른 분해 가능 \NFolio{2}{62}형식이다.

\noindent E) 형식열 $a_l^2(aLu)$: 환원자 $a_\eta^2(aHu)$. 형식 $(aLu)$와 $a_l(aLu)$: §~3에 따라 함수행렬식에 대한 전이연산으로서 분해된다.

\noindent F) 형식열 $a_\sigma^3$: 환원자 $a_\eta^3$.

형식 $a_\sigma^2$와 $a_\sigma^3$: 대응하는 식 \[
H_\nu a_\nu^3\quad\text{및}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{및}\quad H_\nu a_\eta^4
\] 을 이중 환원하여 얻는 환원자 $a_\nu^3$과 $a_\eta^3$ (§~10. C)의 $\A_\nu^2$와 $\A_\nu^3$의 환원 참조).

이로부터 (16.)을 고려하여 더 높은 형식 $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu(asu)^2$ 및 기호 $\R,t$ ($a_\nu a_\varrho^2$)로 된 형식들에 대한 환원을 얻는다.
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (19.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0.
\end{array}\right\}\modu{(\R,t)}
\)
\end{minipage}
\par\smallskip
형식 $a_\sigma$: (12.)b를 편극하여 분해되며, 더 짧게는 다음과 같이 두고 곱 $a_\nu^2\cdot\theta_\nu^3$을 직접 전개하여 분해된다. \[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\] \NFolio{2}{63}그리고 $H_j(j\eta x)^2$의 환원(C)을 고려하면 다음을 얻는다.
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (20.)
\end{minipage}\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.\)
\end{minipage}
\par\smallskip

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

1) $(j\eta x)^3$, $\A_\eta(\A Hu)$, $a_\sigma^2$은 환원자이고, $(j\eta x)^2$, $(\A Hu)^2$, $a_\sigma$는 분해 가능 형식이다.

2) $f$는 반변 형식들과의 곱 안에서만 $L$와 축약되며, $f$와 따라서 $K$ 및 $N$은 $\sigma$와 전혀 축약되지 않고, 그러므로 $(\nu\sigma x)$와도 축약되지 않는다. $H$ 및 $L$과 축약되는 것은, $j$의 경우에는 반변 형식들과의 곱 안에서뿐이고, $\A$의 경우에는 곱 안에서는 전혀 없다($\A_\eta(\A Hu)$와 $(\A Hu)^2$으로부터 따른다). 마찬가지로 $\sigma$와 따라서 $(\nu\sigma x)$는 계 I의 어떤 형식과도 곱 안에서는 축약되지 않는다. 계 II의 곱들 가운데에는 §~11의 결론들을 고려하면 $H$의 거듭제곱과 $H$와 $L$의 곱만 남는다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 13.}\quad\emph{계수차수 8의 형식들(계 III).}
\end{center}\nopagebreak[4]
\[
\text{축약:}\left\{\begin{array}{l}
\A\cdot j\text{와 }\nu,\\
\theta^2,
 f\cdot j,
 N\text{과 }H,\\
\theta\text{와 }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

\noindent A) $\A_\nu(j\nu x)^3$: 환원자 $a_\nu(j\nu x)^3$.

$\A_\nu(j\nu x)^2$은 환원자 $\theta_{\vartheta'}$를 고려할 때 §~3. 2)b에 따라 분해 가능 형식 $a_\nu(j\nu x)^2$에 의해 환원 가능하다. 실제로 §~11 B)에 따라 다음이 성립한다. \[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\] (환원자 $a_j$와 \NFolio{2}{64}$\theta_{\vartheta'}$).

\noindent B) 형식 $H_\vartheta(\vartheta'\eta x)^2$, $H_\vartheta^2(\vartheta'\eta x)$, $H_\vartheta^2(\vartheta'\eta x)^2$은 §~3. 2)b)와 다음 관계에 따라 분해 가능 형식 $H_\vartheta$와 $H_\vartheta^2$, 각각 $H_\vartheta a_\eta$와 $H_\vartheta^2a_\eta$와의 연속적인 한 번의 축약으로 생기므로 분해된다. \[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) 형식열 $a_\eta(j\eta x)^2$: 환원자 $a_j$와 $(j\eta x)^3$.

형식 $a_\eta(j\eta x)$은 분해된다. 환원자 $a_j$와 §~3. 2)a에 따른 분해 가능 형식 $(j\eta x)^2$과의 한 번의 축약을 이용한다(특수화 $y=uv$).

형식 $a_\eta H_j$는 다음 두 방식으로 분해된다. 1) 분해 가능 형식 $a_\nu(j\nu x)^2$과 한 번 축약한다.

2) 분해 가능 형식 $(j\eta x)^2$과 특수하게 두 번 축약한다. 이로부터 분해 가능 형식들 사이의 관계가 생긴다.

$a_\nu(j\nu x)^2$으로부터: \[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\] $(j\eta x)^2$으로부터: \[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\] (반공변식과의 곱은 생략한다). 다음과 같이 둔다. \[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\] 그리고 $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$에서 기호들을 교환한다.

\noindent D) 형식열 $N_\eta(NHu)$: 환원자 $\A_\nu^2$.

$(NHu)$, $(n\eta x)$, $N_\eta(n\eta x)$, $H_n(NHu)$는 분해 가능 형식이며(§~12 B 참조), $(NHu)^2$은 형식 $(\A Hu)^2$과 한 번 축약함으로써 분해된다.

\noindent E) 형식열 $\theta_lL_\vartheta$, $\theta_l^2(\theta Lu)^2$, $\theta_l^2(\vartheta lx)$:

환원자: $\theta_\eta H_\vartheta$, $\theta_\eta^2(\theta Hu)^2$, $\theta_\eta^2(\vartheta\eta x)$.

형식 $(\theta Lu)$, $(\vartheta lx)$, $L_\vartheta$, $L_\vartheta(\theta Lu)$, $\theta_l(\theta Lu)$, $L_\vartheta(\vartheta lx)$, $\theta_l(\vartheta lx)$, $L_\vartheta^2$, $L_\vartheta^2(\theta Lu)$, $\theta_l^2(\theta Lu)$는 분해된다. (§~12 B의 분해 가능 형식들과 쌍대 관계에 있다.)

\noindent F) 형식열 $\theta_\sigma(\vartheta\sigma x)$: 환원자 $a_\sigma^2$.

형식 $(\vartheta\sigma x)$와 $(\vartheta\sigma x)^2$은 분해 가능 형식 $a_\sigma$와 한 번 축약하여 생기므로 분해된다. 두 번 축약하여 생긴 $\theta_\sigma$도 다음 형식열 때문에 분해된다. \[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{modulo }(s,\R,t,i,J):
\] \[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

$\theta^3$ 또는 $\theta^2K$는 \NFolio{2}{65}$H$와 축약되지 않는다. $\theta$는 반공변식으로 볼 때만 거듭제곱이나 곱 안에서 $L$과 축약되며, $\sigma$와 $(\nu\sigma x)$과는 전혀 축약되지 않는다.

$N$은 곱 안에서 계 II의 어떤 형식과도 축약되지 않으며, 계 II 형식들의 거듭제곱이나 곱과도 마찬가지다. 앞 절들의 결론을 고려하면 계 I에 남는 곱은 $f\cdot j$, $\A\cdot j$, $\theta$의 거듭제곱, 그리고 $\theta\cdot K$의 곱뿐이다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 14.}\quad\emph{계수차수 9의 형식들(계 III).}
\end{center}\nopagebreak[4]
\[
\text{축약:}\left\{\begin{array}{l}
\theta\cdot K\text{와 }H,\\
K,j,\A\text{와 }L,\\
j,\A\text{와 }\sigma,\\
f\text{와 }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{환원 불가능 형식들:} \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\] \[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

A) 형식 $H_\vartheta(k\eta x)^3$, $H_\vartheta^2(k\eta x)^2$, $H_\vartheta^2(k\eta x)^3$은 분해 가능 형식들과 연속적으로 한 번 축약하여 생기므로 분해된다.

B) 형식열 $K_lL_k$, $K_l^2(KLu)$, $K_l^2(klx)$:

환원자: $\theta_\eta H_\vartheta$, $a_\eta^2(aHu)$, $\theta_\eta^2(\vartheta\eta x)$.

형식 $K_l$, $K_l(KLu)$, $K_l(klx)$, $(KLu)^2$, $(klx)^2$은 함수행렬식에 대한 전이연산으로서 분해된다(§~3).

형식 $L_k$, $L_k(KLu)$, $L_k(KLu)^2$, $L_k(klx)$, $L_k(klx)^2$, $L_k^2$, $L_k^2(KLu)$, $L_k^2(klx)$, $L_k^3$, $K_l(KLu)^2$, $K_l(klx)^2$은 다음 분해 가능 형식들과 한 번 축약하여 생기므로 분해된다. \[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\] 이는 §~3. 2), a)와 b)에 따른다.

C) 형식열 $(jlx)^3$: 환원자 $(j\eta x)^3$.

형식 $(jlx)^2$과 $L_j(jlx)$은 분해 가능 형식 $(j\eta x)^2$과 한 번 축약하여 생긴다.

D) 형식열 $\A_l(\A Lu)$: 환원자 $\A_\nu^2$.

형식 $(\A Lu)^2$, $(\A Lu)^3$: 분해 가능 형식 $(\A Hu)^2$과 한 번 축약한다.

E) 형식열 $(j\sigma x)^2$: $j$를 형식열의 더 낮은 형식들로 바꾸어 얻는 환원자 $a_\sigma^2$(§~5): \[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots
\qquad
 a_\sigma^2(a\theta\sigma x)^2=\frac13(j\sigma x)^4.
\] F) 형식열 $\A_\sigma^2$: 환원자 $a_\sigma^2$.

형식 $\A_\sigma$: $\A$를 형식열의 더 낮은 형식들로 바꾸어 얻는 환원자 $a_\sigma^2$: \[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{결론:} 형식 $j$만 $\sigma$와 $(\nu\sigma x)$과 \NFolio{2}{67}축약된다.

$\A_l$에 대응하는 형식 $N_l$이 분해되므로 $N$은 $L$과 축약되지 않는다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 15.}\quad\emph{계수차수 10의 형식들(계 III).}
\end{center}\nopagebreak[4]
\[
\text{축약:}\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{와 }L,\\
\theta\text{와 }H^2.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

A)와 B): 나머지 형식들은 분해 가능 형식과 한 번 축약하여 분해된다.

C) 나머지 형식들은 §~13 B)에 따라 쌍대적으로 반대되는 고찰을 통해 분해된다.

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

$\theta^2\cdot K$는 $L$과 축약되지 않으며, 이에 대응하여 $H^2L$은 $K$와 축약되지 않는다. $H^3$과 $H^2L$은 $\theta$와 축약되지 않는다. 이로써 §~7의 축약 도식이 증명된다.

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S\ 16.}\quad\emph{계수차수 11, 12, 13, 15의 형식들(계 III).}
\end{center}\nopagebreak[4]

\noindent\emph{계수차수 11.} \[
\text{축약:}\left\{\begin{array}{l}
\theta\cdot K\text{와 }L,\\
K,j\text{와 }H^2,\\
j\text{와 }(\nu\sigma x),\\
f\text{와 }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{계수차수 12.} \[
\text{축약:}\left\{\begin{array}{l}
\theta^3\text{과 }L,\\
\theta\text{와 }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4.\end{array}
\]

\noindent\emph{계수차수 13.} \[
K\text{와 }H\cdot L\text{의 축약}.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{계수차수 15.} \[
K\text{와 }H^3\text{의 축약}.
\]
\noindent\emph{환원 불가능 형식:} \[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

형식들 $H_{j^3}^2$, $H_{j^4}^2$. 다음 관계식에서 얻는 환원자는 $L_j^3$이다: \[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\] 나머지 형식들은 앞 절들의 고찰에 따라 분해되거나 환원 가능하다.

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

§~7의 축약 \NFolio{2}{69}도식과 §§~8부터 15까지의 결론들에 따라, 이로써 계 III의 환원 불가능 형식들(117개 형식)이 모두 망라되었다.

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries 제IV장.\quad $(\varrho,t)$를 법으로 하는 상대 완전계.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 17.}\quad\emph{법 $(ss'u)^4$와 $s$의 계의 환원.}
\end{center}\nopagebreak[4]

바로 다음의 더 높은 상대 완전계를 구성하려면, §~7과 유사하게 다음 법에 관하여 $s$의 계를 구성하고 \[
\nu(s)=(ss'u)^4
\] $s$를 법으로 하는 상대 완전계의 형식들과 축약해야 한다. 더 높은 법으로서 법 $(\varrho,t)$를 도입하면 다음이 성립함을 보이고자 한다. \[
\begin{array}{ll}
\text{A)}&\text{법 }(ss'u)^4\text{이 환원 가능해지고,}\vphantom{\dfrac11}\\
\text{B)}&s\text{의 계는 단 하나의 형식 }s\text{로 이루어진다.}
\end{array}
\]

A) 법 $(ss'u)^4$의 환원은 §~11의 공식 (16.)으로 구한 환원자 $s_\nu^2$에서 즉시 얻어진다. 다음 식에서 \[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\] $x$를 $\nu_1$에 따라 편극하면 다음을 얻는다. \srcnumdisplay{(21.)\srcfnmark{*)}}{\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
} 이로써 법 $(ss'u)^4$가 환원된다.

\srcfntext{*)}{공식 (21.)에서, 공식 (10.)c를 적용하면 서론의 주에서 언급한 계수차수 9의 세 불변식 사이의 관계가 나온다: \srcnumdisplay{(22.)}{\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) 다음 형식의 환원과 \[
Z=(ss'u)^2=\theta(s)
\] 그에 따른 $s$의 계의 환원은, §~7의 공식 (8.)b에 따라 형식 $Z$를 더 낮은 형식 $g_\nu^2$으로 바꾸고 다음 관계를 고려함으로써 얻어진다. \[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\] \NFolio{2}{70}형식 $g_\nu^2$은 §~11의 공식 (13.)에 따라 환원자 $s_\nu^2$를 인수로 갖는다. 공식 (8.)과 (16.)에 따라 다음이 성립한다. \[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\] 그리고 공식 (13.), (14.), (15.), (16.)에 따라 다음이 성립한다. \[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\] 따라서 다음을 얻는다. \srcnumdisplay{(23.)}{Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
}

따라서 $((ss'u)^4,\varrho,t)$를 법으로 하는 상대 완전계는 $(\varrho,t)$를 법으로 하는 상대 완전계로 넘어가며, 이 계를 알려진 두 이차형식의 계와 전이연산하면 절대 완전계가 생긴다. $(\varrho,t)$를 법으로 하는 상대 완전계를 구성하기 위해서는, 공식 (23.)에 따라 $s$의 계가 형식 $s$로 환원되므로, $(s,\varrho,t)$를 법으로 하는 상대 완전계를 $s$ 및 $s$의 거듭제곱들과 전이연산해야 한다. $s$의 거듭제곱들은 계 I과만 축약하게 됨을 보일 것이다.

같은 \NFolio{2}{71}계수차수와 같은 변수차수를 지닌 형식들 가운데, $(s,\varrho,t)$를 법으로 하는 상대 완전계의 더 높은 형식들을 $s$와 축약하여 생긴 형식들을 “더 높은 형식들”로 정의한다. 이때 $s$와의 축약은 원래 형식들의 편극으로만 간주한다. 이로써 개별 형식들의 배열은 유일하게 정해진다(§~1, 형식열 2 참조). 예를 들면 다음과 같다.
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{은 }s_\eta((\theta Hu)^2,s,u)\text{보다 높다}\srcfnmark{*)},
\]\srcfntext{*)}{간결하게 쓰기 위하여, 완전한 전이연산 $[(\theta Hu)^2]_{\widehat{su}}s$ 대신 전이연산의 항을 계의 형식으로 채택한다. 공식을 세울 때에는 모든 전이연산을 그 선두항으로 바꾼다. 예를 들어 $(\theta_\eta(\theta Hu),s,u)^2$을 $\theta_\eta(\theta Hu)(\theta su)^2$으로 바꾼다.}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{은 }(\theta_\eta(\theta Hu),s,u)^2\text{보다 높다}.
\]

생기는 계를 다음 네 부분계로 나눈다. \[ \begin{array}{ll} \text{계 }s_I:&s\text{와 }s\text{의 거듭제곱을 계 I과 축약하여 생긴다.}\\ \text{계 }s_{II}:&s\text{를 계 II와 축약하여 생긴다.}\\ \text{계 }s_{III}:&s\text{를 계 III의 개별 형식(곱은 제외)과 축약하고,}\\ &\text{또 계 I과 II에서 한 형식씩 취한 곱과 축약하여 생긴다.}\\ \text{계 }s_{IV}:&s\text{를 계 I과 III, II와 III, III과 III에서}\\ &\text{한 형식씩 취한 곱과 축약하여 생긴다.} \end{array} \] 또한 이제부터 모든 공식은 $(\varrho,t)$를 법으로 이해하고, 공식 (27.)부터는 $(\varrho,t,i,J,\text{ 더 높은 형식})$을 법으로 이해한다. 이를 매번 명시하지는 않는다.

환원을 위하여 앞서 얻은 공식들을 모아 적는다. \srcnumdisplay{(24.)}{\begin{aligned}
s_\nu^2&=\frac43i\,a_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,\\
s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\
g&=2s_\vartheta^2-\frac43i\Delta,\\
s_\vartheta^2(\theta su)&=0,\\
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,\quad g_\nu^4=0.
\end{aligned}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:} \[
 s_\nu^2,\quad s_\vartheta^2(\theta su),\quad s_\vartheta^2s_\nu,\quad s_\vartheta^2\theta_\nu
\] 은 환원자이다.

\begingroup
\abovedisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S\ 18.}\quad\emph{계 $s_I$.}
\end{center}\nopagebreak[4]

\[
\text{축약:}\left\{\begin{array}{l}
s\text{와 } f;\ \theta;\ K,j,\Delta;\ f\cdot j,N;\ \Delta\cdot j,\\
s^2\text{과 }\theta,K.
\end{array}\right.
\]

\noindent\emph{환원 불가능 형식들.}

\noindent 계수차수 5: \[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent 계수차수 6: \[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent 계수차수 7: \[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\qquad}l}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4&\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3&
\text{B)}\ s_j,\\
\cdot&s_k^2&\cdot&\cdot,&
\text{C)}\ (\Delta su),\ (\Delta su)^2.
\end{array}
\]

\noindent 계수차수 8: \[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent 계수차수 10: \[
\text{A)}\ s_j(\Delta su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent 계수차수 11: \[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

다음 형식열들은 \[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\Delta su)^3,\quad (Nsu)^3
\] 환원자 $s_\vartheta^2(\theta su)$를 \NFolio{2}{73}인수로 가지며, $s_j^2$과 $(\Delta su)^3$은 $j$와 $\Delta$를 형식열의 더 낮은 형식들로 되돌려서 얻는다: \[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\Delta su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\Delta su)^4+\frac13s_j^2.
\end{aligned}
\] 형식 $s_\vartheta^2s_{\vartheta'}$와 $s_\vartheta^2s_{\vartheta'}^2$: 환원자 $s_\vartheta^2(\theta su)$와 $\theta_{\vartheta'}$: \[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\] 형식열 $s_j(\Delta su)^2$: 환원자 $\Delta_j$와 $(\Delta su)^3$.

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

$s$는 거듭제곱으로는 $f,j,\Delta,N$과 축약되지 않는다. $f,j,\Delta,N$은 반변 형식들과의 곱 안에서만 축약되는데, $f$와의 곱에서는 그 반변 형식이 $x$에 관해 여전히 이차일 수 있고, $\Delta$와의 곱에서는 $x$에 관해 여전히 일차일 수 있다. 즉 다음 형식들의 곱을 고찰해야 한다: \[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{및}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\] 여기서 $(\mu,\lambda)$는 $x$에 관해 $\mu$차이고 $u$에 \NFolio{2}{74}관해 $\lambda$차인 형식을 뜻한다.

$\theta$ 또는 $K$는 임의의 형식과 이루는 거듭제곱이나 곱 안에서 $s$ 또는 $s^2$과 축약되지 않는다. 실제로 함수행렬식 $K$와의 곱 $K\cdot\varphi_x$ ($\varphi\ne f$ 또는 $\theta$)에 대해서는 분해 가능 형식들 사이의 다음 관계가 성립한다: \[
K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi a u).
\] 따라서 위에 제시한 계 $s_I$의 축약 도식이 증명되었다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 19.}\quad\emph{계 $s_{II}$.}
\end{center}\nopagebreak[4]

$s$와 $\nu;\ H;\ L;\ H^2$의 축약.

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{계수차수 6} & \text{계수차수 8} & \text{계수차수 10} & \text{계수차수 12}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

형식열 $s_\eta(Hsu)$와 $s_l(Lsu)$: 환원자 $s_\nu^2$.

형식열 $s_\sigma$: $H_\nu s_\nu^2=\dfrac23s_\sigma$에서 얻는 환원자 $s_\nu^2$.

$(H^2su)^4$은 공식 (7.)a에서 분해된다(§~11. A 참조). 그로부터 $(H\cdot L,s,u)^4$의 분해가 따른다.

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

$s^2$은 계 II와 축약되지 않는다.

$\nu$는 반변 형식과의 곱에서만 축약된다. $H$는 공변식으로 보았을 때 형식 $(1,\lambda)$, $(2,\lambda)$, $(3,\lambda)$ ($\lambda$는 임의)과의 곱에서 축약된다.

$\sigma$와 $(\nu\sigma x)$은 전혀 축약되지 않으며, \NFolio{2}{75}함수행렬식으로서의 $L$은 곱 안에서 축약되지 않는다(계 III의 공변식들에 대한 완전 전이연산은 환원 가능해진다).

계 I과 II의 곱으로 남는 것은 다음과 같다: \[
f\cdot \nu,\qquad \Delta\cdot \nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 20.}\quad\emph{계수차수 7의 형식들(계 $s_{III}$).}
\end{center}\nopagebreak[4]

$s$와 $f\cdot \nu$, $a_\nu$, $a_\nu^2$의 축약.

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,\quad
s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,\qquad a_\nu s_\nu(asu),\qquad a_\nu^2(asu),\qquad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

환원자 $s_\nu^2$과 $s_\eta(Hsu)$와 직접 축약하여 생기는 자명한 환원들은 언급하지 않으며, 함수행렬식과의 전이연산이 분해되는 경우도 마찬가지로 언급하지 않는다.

형식 $a_\nu s_\nu(asu)^2$과 $a_\nu^2s_\nu(asu)^2$: 공식 (19.), §~12 참조; \[
a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\] 형식열 $a_\nu^2s_\nu$: $a_\nu^2$을 더 낮은 형식들로 되돌림으로써 얻는 환원자 $s_\vartheta^2(\theta su)$, 즉 다음 표현들을 이중 환원함으로써 얻는다: \[
s_\vartheta^2(a\theta s)(a\theta u),\qquad
s_\vartheta^2(a\theta s)(a\theta u)^2
\] 다음과 같이 둔다: \[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\] 이때 $(a_\nu^2b_\nu(abu)=0)$이다.

다음 공식들을 얻는다: \srcnumdisplay{(25.)}{\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

1) $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu$은 환원자이다.

2) §~19에서 환원 가능하다고 판정된 형식들 $(\Delta su)^3$, $(\Delta su)^4$의 값들을 얻는다. 대응하는 형식열 $(agu)^2$에 \NFolio{2}{76}대해서도 마찬가지이며, 이 형식열은 $\nu$와 축약할 때 환원자 $g_\nu$에 의해 이중 환원을 일으킨다. \srcnumdisplay{(26.)}{\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\Delta su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
}

공식 (24.)와 (26.)에서, $(i,J)$를 법으로 하여(71쪽 참조): \srcnumdisplay{(27.)}{\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\Delta su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 21.}\quad\emph{계수차수 8의 형식들(계 $s_{III}$).}
\end{center}\nopagebreak[4]

$s$와 계수차수 4의 형식들(계 III)의 축약. (§~9.)

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2,s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

$((\vartheta \nu x),s,u)s_\nu$은 \NFolio{2}{77}§~3에 따라 함수행렬식에 대한 전이연산으로 분해된다.

형식열 $((\vartheta \nu x),s,u)^2s_\nu$: 환원자 $s_\nu^2$과 $s_\vartheta^2\theta_\nu$: \[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\] \[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{(곱정리.)}
\] 형식열 $\theta_\nu s_\nu(\theta su)$: 다음 표현들을 이중 환원하여 얻는 환원자 $a_\nu s_\nu(asu)^2$: \[
a_\nu s_\nu(asu)^2(abu)\quad\text{및}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\] $\theta_\nu s_\nu(\theta su)^3$은 $(agu)^3(abu)(bgu)^3$을 이중 환원하여 얻는다.

형식열 $\theta_\nu(\vartheta \nu x)s_\nu$: 등식 $\theta_\nu(\vartheta \nu x)s_\nu=a_\nu^2(abu)s_\nu$에서 얻는 환원자 $a_\nu^2s_\nu$.

형식열 $(\theta_\nu(\vartheta \nu x)^2,s,u)$: 형식열 $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$의 형식들 가운데 동시에 형식열 $((\vartheta \nu x)su)^2s_\nu$과 $\theta_\nu(\vartheta \nu x)s_\nu$에 속하는 것들을 이중 환원한다.

형식 $(\theta_\nu(\vartheta \nu x),s,u)$은 함수행렬식 $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$에 대한 한 번의 전이연산으로 분해된다.

형식 $((\vartheta \nu x)^2,s,u)^4$: 표현 $(a\A u)^2(\A su)^4$을 이중 환원한다. 또는 공식 (27.)에서 나온 $(\theta gu)^4$를 $(j\eta x)^4$의 환원(§~12 C))과 유사하게 이중 환원한다.

이중 환원을 통하여 다음 공식들을 얻는다: \srcnumdisplay{(28.)}{\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2,\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
} 마지막 것은 $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$에 대응한다.

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

1) $\theta_\nu(\vartheta \nu x)s_\nu$, $(\widehat{\vartheta \nu}su)(\theta su)s_\nu$, $\theta_\nu(\widehat{\vartheta \nu}su)^2$, $(\widehat{\vartheta \nu}su)^2(\theta su)^2$은 환원자이다.

2) 계수차수 4의 형식들 $(5,\lambda)$, $(6,\lambda)$ \NFolio{2}{78}등은 $s^2$과의 축약에 들어가지 않는다.

3) 형식열 $(\theta gu)^2$에 대해서는 공식 (27.)과 이 절의 환원들을 고려함으로써 다음 공식들을 얻는다: \srcnumdisplay{(29.)}{\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4=0.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S\ 22.}\quad\emph{계수차수 9의 형식들(계 $s_{III}$).}
\end{center}\nopagebreak[4]

$s$와 계수차수 5의 형식들(계 III) 및 곱 $\A\cdot \nu$의 축약(§~10).

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\] \[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\] \[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3,s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\] \[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\] \[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2,s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

\NFolio{2}{79}A) 환원들은 한 번 축약하여 §~21의 환원들에서 직접 따른다. 형식열 $K_\nu s_\nu(Ksu)^2$은 환원자 $a_\nu s_\nu(asu)^2$과 $\theta_\nu s_\nu(\theta su)^2$을 인수로 갖는다. 이로부터 다음과 같이 두면 더 높은 형식 $K_\nu^2(Ksu)^2$, $K_\nu^2(Ksu)^3$이 분해된다: \[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) 형식열 $(j\nu x)^2s_\nu$: 다음 식에서 얻는 환원자 $a_\nu^2s_\nu$: \[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\] $((j\nu x)^3,s,u)^2$: 다음 식에서 얻는 환원자 $a_\nu^2s_\nu$: \[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) 형식 $\A_\nu(\A su)^2$과 $s_\nu(\A su)^2$: 공식 (27.)a에서 얻는 환원자 $g_\nu$.

형식 $\A_\nu s_\nu$: 1) $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$에서 얻는 환원자 $a_\nu^2s_\nu$;

2) 공식 (27.)a에 따라 표현식 $(\A s\widehat{\nu x})^2$을 이중 환원함으로써 분해된다.

그로부터 더 높은 형식 $a_\eta s_\eta$의 분해가 따른다.

D) 형식열 $(aHu)^2s_\eta(asu)$: 형식열 $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$을 이중 환원하여 얻는 환원자 $a_\nu s_\nu(asu)^2$; $a_\nu s_\nu(asu)^2$과 $a_\nu s_\nu(asu)^3$에서 $(aHu)^2s_\eta(asu)^2$의 환원을 얻는다. 그로부터 $(a_\eta,s,u)^4$의 환원이 따른다.

형식열 $a_\eta(aHu)s_\eta$: 환원자 $a_\nu^2s_\nu$. $a_\eta^2s_\eta$은 표현식 $(\A s\widehat{\nu x})^3$을 이중 환원하여 얻는다. $a_\eta^2s_\eta$가 형식 $a_\eta(aHu)s_\eta$의 환원 가능 항 $a_\nu^2s_\nu(\nu\nu_1x)$에서 축약으로 생기지 않기 때문이다.

형식열 $(a_\eta^2su)^2$: 다음 식에서 얻는 환원자 $a_\nu^2s_\nu$: \[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\] 형식 $(a_\eta(aHu),s,u)$은 함수행렬식에 대한 전이연산으로서 분해된다.

다음 환원 공식들을 얻는다: \srcnumdisplay{(30.)}{\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots
\quad 0=a_\eta^2s_\eta.
\end{aligned}
}

\noindent\NFolio{2}{80}\emph{결론:}

1) $(j\nu x)^2s_\nu$, $\A_\nu s_\nu$, $\A_\nu(\A su)^2$, 따라서 $N_\nu(Nsu)^2$, $(aHu)^2(asu)s_\eta$, $a_\eta(aHu)s_\eta$, $a_\eta^2(Hsu)^2$은 환원자이다. $a_\eta s_\eta$는 분해 가능 형식이며, 모든 한 번 및 두 번의 축약에서 분해 가능 형식으로 옮겨간다.

2) 계수차수 5의 형식들 $(5,\lambda)$, $(6,\lambda)$ 등은 $s^2$과 축약되지 않는다.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 23.}\quad\emph{계수차수 10의 형식들(계 $s_{III}$).}\end{center}\nopagebreak[4]
$s$와 계수차수 6의 형식들(계 III)의 축약(§~11).

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\] \[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

A) 형식들 $((\vartheta^2\nu x)^3,s,u)^2$, $((\vartheta^2\nu x)^3,s,u)^3$은 분해된다: \[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\] 나머지 형식들은 환원자를 인수로 갖거나 분해 가능 형식들과 한 번 축약하여 생긴다.

B) 환원자는 $a_\nu^2s_\nu$와 $(\widehat{j\nu}su)s_\nu$이다.

C) 1. 형식열 $(\theta Hu)^2s_\eta$: a) 환원자 $(aHu)^2(asu)s_\eta$; b) 형식열 $(\theta gu)^3g_\nu$와 $g_\nu(agu)^3(bgu)^2(abu)$의 이중 환원.

이로부터 더 높은 형식들 $(\theta_\eta su)^3$, $(H_\vartheta(\theta Hu),s,u)^3$, $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$의 환원이 따른다[마지막 형식은 $(H_\vartheta su)^4$ 대신이다].

2. $((\vartheta\eta x),s,u)^4$: 환원자 $(a_\eta su)^4$.

3. $((\vartheta\eta x)^2,s,u)^3$: $(\widehat{\vartheta\eta}su)^2(Hsu)$에서 얻는 환원자 $s_\vartheta^2s_\nu$. 형식들 $(\vartheta\eta x)s_\eta$, $(\vartheta\eta x)^2s_\eta$, $((\vartheta\eta x)^2,s,u)^2$, $\theta_\eta s_\eta$는 \NFolio{2}{81}분해 가능 형식 $a_\eta s_\eta$와 축약하여 분해된다.

4. 형식열 $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$: 환원자 $a_\eta(aHu)s_\eta$와 $a_\eta^2s_\eta$.

형식열 $(\theta_\eta(\vartheta\eta x),s,u)^2$: 환원자 $a_\eta^2(Hsu)^2$ [단, $(\theta_\eta^2(\theta Hu),s,u)^2$은 예외이며, 이는 항 $a_\eta^2(bsu)(Hsu)$에서 축약하여 생긴다].

5. $(H_\vartheta(\vartheta\eta x),s,u)$, $(H_\vartheta(\vartheta\eta x),s,u)^2$: $a_\eta(aHu)s_\eta(abu)$와 $g_\vartheta(\theta gu)g_\nu$의 이중 환원.

형식열 $(H_\vartheta(\vartheta\eta x),s,u)^3$: 환원자 $((\vartheta \nu x)^2,s,u)^2s_\nu$.

6. $(H_\vartheta(\theta Hu),s,u)$는 §~3. 2), c)에 따라 분해 가능 형식 $(\theta_\nu(\vartheta \nu x),s,u)$과 한 번 축약하여 분해된다. 즉 더 낮은 분해 가능 형식 $(H_\vartheta su)^2$을 이중 환원한다:\srcfn{*)}{기호 $\equiv$는 더 낮은 차수의 형식들의 곱을 생략했음을 뜻한다.} \[
\begin{aligned}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{aligned}
\] 1과 \NFolio{2}{82}5에 따라 이중 환원하면 다음 공식들이 생긴다: \[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle
\begin{aligned}
0={}&\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)\\
&-\frac54\theta_\eta(\theta Hu)^2(\theta su)-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2,
\end{aligned}\\[0.55em]
(31.)&\displaystyle 0=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad
0\equiv H_\vartheta(\widehat{\vartheta\eta}su)(Hsu)-4\theta_\eta^2(Hsu).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{결론:}

1) $(\theta Hu)^2s_\eta$, $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$, $(H_\vartheta(\vartheta\eta x),s,u)$, $(\theta_\eta(\vartheta\eta x),s,u)^2$은 환원자이다.

2) 계수차수 6의 형식들 $(5,\lambda)$ 등은 $s^2$과의 축약에 들어가지 않는다.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 24.}\quad\emph{계수차수 11의 형식들(계 $s_{III}$).}\end{center}\nopagebreak[4]
$s$와 계수차수 7의 형식들(계 III)의 축약(§~12).

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\] \[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\] \[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\] \[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

\NFolio{2}{83}A) 기호 $\theta\cdot H$로 나타낸 대응 형식들과 한 번 축약하여 환원되거나 분해된다.

$(K_\eta(KHu)^2,s,u)$와 $(K_\eta(KHu)^2,s,u)^2$: $K_\nu^2(Ksu)$, $K_\nu^2(Ksu)^2$과 축약하여 §~3. 2), a)에 따라 분해된다.

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$: 분해 가능 형식 $K_\nu^2(Ksu)^3$으로부터 §~3. 2), b)에 따라 분해된다.

B) 형식열 $(j\eta x)s_\eta$: 환원자 $(j\nu x)^2s_\nu$.

형식 $H_j(\widehat{j\eta}su)(Hsu)$: 환원자 $(j\nu x)(\widehat{j\nu}su)^2$.

형식 $H_j(j\eta x)(Hsu)$: 환원자 $(j\nu x)^2s_\nu$를 사용하여 분해 가능 형식 $((j\eta x)^2,s,u)^2$을 환원함으로써 분해된다(공식 (18.)a): \[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\] C) 환원자 $\D_\nu s_\nu$와 $\D_\nu(\D su)^2$.

D) 기호 $f\cdot H$로 나타낸 대응 형식들과 한 번 축약하여 환원되거나 분해된다.

E) (30.)c에서 분해 가능 형식열 $(a_\sigma su)^2$의 환원을 얻는다: \[
\begin{aligned}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{aligned}
\]
\noindent\emph{결론:} $s^2$은 계수차수 7의 형식들과 축약되지 않는다.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 25.}\quad\emph{계수차수 12, 13, 14, 15의 형식들(계 $s_{III}$).}\end{center}\nopagebreak[4]
$s$와 계수차수 8, 9, 10, 11의 형식들(계 III)의 축약(§§~13--16).

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:}

\noindent 계수차수 12. \[
\begin{adjustbox}{max width=0.98\linewidth}
$\displaystyle
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{A)}&
\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
&
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\\[1.0em]
\text{C)}&
\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
&
\end{array}$
\end{adjustbox}
\]
\noindent\emph{환원:} \NFolio{2}{84}환원자 또는 분해 가능 형식과 직접 축약하여 생기는 환원은 앞으로 더 이상 언급하지 않는다.

B) $((aHu)H_j,s,u)$와 $(a_\eta(aHu)H_j,s,u)$는 함수행렬식에 대한 전이연산으로서 분해된다.

$(a_\eta(aHu)H_j,s,u)^2$의 분해: 분해 가능 형식 $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$의 이중 환원(§~13. C) \begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) 공식 (31.)로부터 분해 가능 형식 \[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{및}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\] 의 환원이 얻어진다. 즉 곱 $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$와 $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$에 대해 다음을 얻는다: \[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle 0\equiv\theta_\nu^2(\theta su)^2(Hsu),\qquad
0\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\[0.55em]
&\displaystyle 0\equiv a_\nu^2(asu)^2(bHu)^2(bsu)+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\[0.55em]
(32.)&\displaystyle 0\equiv\theta_\nu^3(\theta su)(Hsu)^2
\quad0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\hbox{에서}\\[-0.05em]
&\displaystyle\hfill(\hbox{환원자 }a_\eta^2(Hsu)^2).
\end{array}
\]

\noindent\emph{환원 불가능 형식들.}

\noindent 계수차수 13. \[
\begin{array}{rl}
\text{A)}&((KLu)^3,s,u)^2;\ ((KLu)^3,s,u)^3,\\[0.25em]
\text{B)}&(L_jsu)^2,\\[0.25em]
\text{C)}&((aH^2u)^3,s,u)^2.
\end{array}
\]
\noindent 계수차수 14. \[
\begin{array}{rl}
\text{A)}&((aLu)^2L_j,s,u)^2,\\[0.25em]
\text{B)}&((\theta H^2u)^3,s,u)^2.
\end{array}
\]
\noindent 계수차수 15. \[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{환원:} $(K_l(KLu)^3,s,u)^2$, $(H_\vartheta(\theta H^2u)^3,s,u)$, $((K,H\cdot L,u)^5,s,u)$는 §~3. 2), c)에 따라 분해된다. 즉 분해 가능 형식 $(K_l(KLu)^2,s,u)^3$, $(H_\vartheta(\theta H'u)^2,s,u)^2$, $((K,H\cdot L,u)^4,s,u)^2$을 동시에 고찰한다.

\noindent\emph{결론:} $s^2$은 계 III의 개별 형식들과 축약되지 않는다.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S\ 26.}\quad\emph{계 $s_{IV}$.}\end{center}\nopagebreak[4]
\noindent 1) \emph{$s$와 계 I$\cdot$III의 축약.}

\noindent\emph{환원:} 앞 절들의 환원들 $(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}등)에 따라 형식 $(0,\lambda)$, $(1,\lambda)$, $(2,\lambda)$는 축약 I과 III을 동시에 허용하지 않는다. 따라서 §~18에 따라 계 $s_{IV}$를 만들 때 $f,\D,N$은 곱 안에서 축약되지 않는다.

$j$는 축약되지 않는다. 같은 환원들에 따라 $j$에 반변인 다음 축약들 \[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{등}
\] 에 $j$와 동변인 다음 축약들이 대응하기 때문이다: \[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{등}
\]

\noindent 2) \emph{$s$와 계 II$\cdot$III의 축약}, 즉 $s$와 $H\cdot(1,\lambda)$, $H\cdot(2,\lambda)$, $H\cdot(3,\lambda)$의 축약.

\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\[0.25em]
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4.\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4.\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\[0.25em]
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\[0.25em]
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{환원:} $\nu$는 \NFolio{2}{86}$j$와 마찬가지로 축약되지 않는다.

B)와 D). $(a_\nu^2\cdot H,s,u)^4$과 $(\theta_\nu^2\cdot H,s,u)^4$은 $(gHu)^2=-\frac13s\cdot\sigma$를 고려하면 공식 (27.)c)와 (29.)c)에서 분해된다: \[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\] 그로부터 $(a_\eta(aHu)\cdot H,s,u)^4$, $(\theta_\eta(\theta Hu)\cdot H,s,u)^4$의 분해가 따른다.

$(\theta_\nu^2\cdot H,s,u)^3$, $(\theta_\nu^3\cdot H,s,u)^3$, 그리고 그로부터 $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$은 §~25의 계수차수 12의 형식 C)에 따라 분해된다.

\noindent 3) \emph{$s$와 계 III$\cdot$III의 축약}, 즉 $s$와 계 III의 다음 형식들의 \NFolio{2}{87}축약: \[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad
(1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원 불가능 형식들:} \[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.45em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,\\[0.25em]
&((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{환원:}

기호 $\nu$와 $f$에서 계수차수가 같을 때, 곱 II$\cdot$III은 곱 III$\cdot$III보다 더 높은 것으로 간주한다.

환원들은 일부는 곱들 사이의 관계식(시지지)에서 생기고, 일부는 곱들을 대응하는 분해 가능 형식들로 바꾸고 이 형식들과 $s$의 축약을 환원함으로써 생긴다. (반공변식을 포함하는 곱들은 곱으로 넘어가므로 항상 생략한다.)

A) $f$에 관하여 이차이고, 기호 $\nu$는 임의의 계수차수이다. §~11의 공식 (12.)와 유사한 계산에 따라 다음이 성립한다: \begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*} 그로부터 다음이 따른다: \begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(3)\text{에서}),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(2)\text{에서}),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(1)\text{에서}),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(1)\text{에서}),\\
\end{align*} \[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{(7)에서),}
\] \begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(5)\text{과 }6)\text{에서}),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{공식 (30.) b)에서}).
\end{align*} 다음 형식들의 환원 \[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\] (공식 (31.)과 \NFolio{2}{88}(32.))은 공식 1)부터 11)까지와 함께, 기호 $f$에 관하여 이차이고 $\nu$에 관하여 임의인 곱들과 $s$의 모든 축약을 환원한다.

B) 기호 $f,\theta,j$ 중 각각 두 개의 곱이며, $\nu$는 임의의 계수차수이다. 공식 (17.), (18.), (20.)과 직접 계산에 따라 다음 관계식들이 성립한다: \[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{(A 1)과 유사한 직접 계산).}
\] 그로부터 다음이 따른다: \[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{(1)과 A 6)에서),}
\] \begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{(3), 4)와 A 8)에서),}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{공식 (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\theta_\nu^2(\theta\theta'\widehat{\nu_1x})\text{에서 }6)\text{과 유사하게 유도한다}].
\end{align*} 그로부터 다음이 따른다: \begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(6)\text{에서}),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(8)\text{에서}),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(7)\text{과 }8)\text{에서}),
\end{align*} \[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{(공식 (18.)),}
\] \begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{공식 (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S\ 13. C)).
\end{align*} 공식들은 곱들이 편극 가능해질 \NFolio{2}{89}때까지 전개하였다. 즉, 다음 이유로 축약을 통해 단 \emph{하나}의 새로운 곱만 생기는 때까지이다:
\begin{center}
\begin{tabular}{rl}
a)&곱의 자기 축약이 환원 가능해지고,\\
b)&축약으로 생기는 나머지 곱들이 환원 가능해지거나
\end{tabular}
\end{center}
반공변식으로 이어진다(§~3. 2), a)와 b) 참조).

공식 1)부터 5)까지는 $a_\nu\cdot\theta_\nu$에서 축약으로 생기는 곱들과 $s$의 모든 축약을 환원하고,

공식 6)부터 10)까지는 $a_\nu\cdot\theta_\nu^2$에서 축약으로 생기는 곱들을 환원한다.

§~24 A)에 따르면, 공식 6)부터 10)까지를 고려할 때 $a_\nu^2\cdot\theta_\nu$에서 생기는 곱들과 $s$의 축약들은 분해된다.

다음을 얻는다: \begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*} 환원자들 \[
 ((j\eta x)^2,s,u)^3
 \ [(\vartheta\eta\widehat{su})^2(Hsu)\hbox{에서}.\ \S\ 23.\ C\ 3)],
\] \[
(H_j(j\eta x),s,u)^2\ [\S\ 24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S\ 24,\ C],
\] \[
(a_\sigma su)^2\ [\S\ 24,\ E]
\] 은 공식 11)부터 14)까지와 함께 $a_\nu\cdot\theta_{\nu_1}^3$, $a_\nu^2\cdot\theta_{\nu_1}^2$, $a_\nu^2\cdot\theta_{\nu_1}^3$에서 생기는 모든 곱을 환원한다.

지금까지의 계산은 다음 \emph{결론}으로 요약된다:

상대 완전계 $\modu{(\R,t)}$는 다음 331개 형식과 부분계로 이루어지며, 이어서 이를 표로 배열하여 제시한다: \[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{개 형식}\\
\text{계 I}&6\ \text{개 형식}\\
\text{계 II}&5\ \text{개 형식}\\
\text{계 III}&117\ \text{개 형식}
\end{array}
\right\}
\quad
\begin{gathered}
(s,\varrho,t)\text{를 법으로 하는 상대 완전계}\\
[\text{\Go{\Here-table-1}{표 I 참조}}].
\end{gathered}
\] \[
\left.
\begin{array}{lr}
s&1\ \text{개 형식}\\
\text{계 }s_I&35\ \text{개 형식}\\
\text{계 }s_{II}&9\ \text{개 형식}\\
\text{계 }s_{III}&125\ \text{개 형식}\\
\text{계 }s_{IV}&32\ \text{개 형식}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{표 II 참조}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries 표 I (90쪽 참조).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (맨 위 가로행의 수들은 $x$에 관한 차수를, 첫 번째 세로행의 수들은 $u$에 관한 차수를 나타낸다.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries 표 I (90쪽 참조).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (맨 위 가로행의 수들은 $x$에 관한 차수를, 첫 번째 세로행의 수들은 $u$에 관한 차수를 나타낸다.)\end{center}
\endgroup
\end{landscape}

\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 표 II (90쪽 참조).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (맨 위 가로행의 수들은 $x$에 관한 차수를, 첫 번째 세로행의 수들은 $u$에 관한 차수를 나타낸다.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries 표 II (90쪽 참조).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (맨 위 가로행의 수들은 $x$에 관한 차수를, 첫 번째 세로행의 수들은 $u$에 관한 차수를 나타낸다.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries 표 II (90쪽 참조).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (맨 위 가로행의 수들은 $x$에 관한 차수를, 첫 번째 세로행의 수들은 $u$에 관한 차수를 나타낸다.)\end{center}
\endgroup
\end{landscape}

\PaperStart{3}{1910}{n변수 형식의 불변식론에 관하여}\NFolio{3}{101}

\setcounter{footnote}{0}

\begin{center}
{\Large\bfseries 3. $n$변수 형식의 불변식론에 관하여\srcfn{1)}{1909년 잘츠부르크 자연과학자대회에서 행한 강연.}}\par
\vspace{1.2em}
에미 뇌터 (에를랑겐)\par
\medskip
Jahresbericht d. DMV 19 (1910), 101--104쪽
\end{center}

\vspace{1em}
$n$변수 형식의 사영 불변식론에서는 주된 문제가 해결되었고, 형식계의 유한성이 증명되었다. 그러나 그 밖의 일련의 문제들, 곧 형식들의 연관관계를 연구하는 방법에 관한 문제들은 다루어지지 않았다. 그러한 문제들에 관해 내가 얻은 결과를 간략히 전하고자 한다. 다만 명료성을 위해 먼저 그 문제 설정을, 그것들이 잘 알려져 있는 삼원 영역에서 개략적으로 설명하겠다.

\leavevmode\NFolio{3}{102}나는 먼저 기호적 방법의 두 기본정리를 \protect\Example{97}생각한다. 첫째는 모든 불변 구성식을 기호적으로 표현할 수 있다는 정리이고, 둘째는 불변식들 사이에 성립하는 모든 관계를 적은 수의 기호적 항등식들을 차례로 적용하여 얻을 수 있다는 정리이다. 따라서 기호적 방법은 불변식의 영역을 벗어나지 않고도 모든 관계를 제공한다.\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. §~6. (Leipzig, Teubner 1889.)} 이를 토대로 형식을 생성하는 과정들, 곧 기호적 축약과정과 비기호적 미분과정, 급수전개 이론 등이 이어진다. 이와 관련하여 나의 학위논문\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. §~1. (Crelle's Journal 제134권, 1908.)}에서 증명한 정리 하나를 더 언급하고자 한다. 그 정리는 가능한 두 “동변” 축약을 차례로 적용함으로써 모든 축약을 생성할 수 있다는 것이다. 여기서 내가 말하는 두 축약은 기호적 곱 $s_x t_x u_\sigma u_\tau$에 대한 $(stu)$와 $(\sigma\tau x)$이다. 이 정리를 토대로, 나의 학위논문에서 보인 것처럼 이원 영역과 유사하게 환원자 이론과 형식계의 환원 이론을 세울 수 있다.

이제 $n$원 영역으로 넘어가면, 기호적 방법의 첫 번째 정리조차도 제한된 의미에서만 성립한다. 잘 알려져 있듯이 4원 형식에서는 점좌표와 평면좌표 $x$와 $u$ 외에도 선좌표 $p_{ik}$가 나타나며, 이들은 각각 두 점좌표열로 만든 소행렬식이다. 이와 마찬가지로 $n$원 영역에서는 변수열 $p_\varrho$가 있는데, 그 각각의 원소는 $\varrho$개의 $x$열로 만든 소행렬식이며, 또 기호열 $S^\varrho$가 있는데, 그 원소들은 $u$와 동변인 $\varrho$개의 $s$열로 만든 소행렬식처럼 거동한다. 잘 알려져 있듯이 행렬식에 의한 기호적 표현은 기호열 $S^\varrho$를 $s$열들로 풀어내고 이것들을 서로 다른 행렬식들에 분배할 때에만 성립한다. 그러면 $S^\varrho$에 의존하는 행렬식 결합식들만이 실질적인 의미를 갖는다. 그러나 어떤 행렬식 결합식들이 이를 충족하는지는 한눈에 알 수 없으며, 그 결과 3원 영역에서 언급한 나머지 정리들은 모두 사라진다.

이제 \emph{기호열 $S^\varrho$가 명시적으로 나타나는 기호적 표현}을 얻고 그와 함께 나머지 정리들도 다시 얻기 위한 간단한 원리를 제시하고자 한다. 이것은 대응 행렬에 관한 잘 알려진 정리의 응용이다: “각 변수열 $p_\varrho$에는 다른 변수열 $q_{n-\varrho}$를 일대일로 대응시킬 수 있는데, 그 각각의 원소는 $n-\varrho$개의 $u$열로 만든 소행렬식이며, 이 열들은 방정식 $(u\mid x)=0$에 의해 \NFolio{3}{103}$\varrho$개의 $x$열과 연결된다.” 이에 대응하여 각 기호열 $S^\varrho$에는 다른 기호열 $S_{n-\varrho}$가 대응되며, 이는 $x$와 동변인 $n-\varrho$개의 열로 구성된 것처럼 거동한다. 이 정리는 응용에 적합한 또 다른 형태로도 진술할 수 있다: “두 번째 행렬의 열들이 첫 번째 행렬의 열들과 반변 관계에 있는 모든 행렬곱 $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$\srcfn{1)}{즉, $\varrho$개의 $v$열로 이루어진 행렬과 $\varrho$개의 $y$열로 이루어진 행렬에서 얻은 서로 대응하는 행렬식들의 곱을 합한 것이다.}에는 하나의 행렬식이 \protect\Example{59}대응한다. 역으로 모든 행렬식은 미리 주어진 열의 개수 $\varrho$를 갖는 행렬곱으로 변환할 수 있다.” 따라서 행렬식과 행렬곱은 완전히 동등한 것으로 나타나며, 기호적 방법의 첫 번째 정리는 다음과 같은 형태를 취한다: “모든 불변 구성식은 행렬곱으로 기호적으로 나타낼 수 있다.” 이제 두 기호열 $S^\sigma$, $T^\tau$와 변수열들을 이용하면 이 기호열들을 \emph{명시적으로} 포함하는 행렬곱을 아주 쉽게 만들 수 있다. 따라서 이것은 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ 형태의 불변 구성식을 나타내며, 다음과 같다: \srcnumdisplay[3.2em]{(1)}{\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
  \qquad (\lambda=1,2\ldots\tau\ \text{또는}\ n-\sigma).
}

\noindent 더 중요한 것은 그 역, 곧 \emph{모든 불변 구성식을 행렬곱으로 명시적으로 표현할 수 있다}는 사실이며, 따라서 위 과정은 이원 및 삼원 축약과정의 확장을 뜻한다. 이 역을 증명하려면 기호적 방법의 두 번째 정리를 $n$원 영역으로 옮겨야 한다. 즉 모든 열 $S^\varrho$, $p_\varrho$를 분해 불가능한 것으로 간주할 때의 서로 독립인 분해 불가능한 항등식 전체를 제시해야 한다. 이 항등식들은 $x$와 $u$의 열만을 포함하는 알려진 항등식들로부터\srcfn{2)}{E.~Pascal, Memorie d. R.~Acc. d. Lincei. (4) 5 (1888), 375쪽.} 얻어진다. 이때 행렬식의 곱정리를 행렬에 관한 곱정리 체계로 바꾸고, 바로 이 곱정리들을 이용하여 서로 다른 행렬곱들을 하나로 결합한다. 이렇게 하여 두 쌍대적 공식에 이르는데, 여기서는 그중 하나만을 제시한다. \srcnumdisplay[3.2em]{(2)}{\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
}

이 공식들에 포함된 유일한 특수화, 곧 하나의 $x$열이 들어간다는 조건은 피할 수 없다. 완전히 일반적인 기호열과 변수열을 취하면 하나의 $p_\varrho$열을 개별 $x$열들로 분해하는 항등식인 ‘분해항등식’에 이르게 된다. Clebsch는 이미 자신의 “Fundamentalaufgabe der \NFolio{3}{104}Invariantentheorie”에서 급수전개의 기본 공변식을 유도하는 데 분해항등식의 가장 간단한 특수 경우를 사용하였다. 비명시적 행렬식 표현에서 행렬곱으로의 이행을 매개하는 이 항등식들을 이용하면, 행렬표현을 통해 원하는 명시적 기호표현이 실제로 얻어졌음을 보일 수 있다.

한편 축약과정에 대해서도 삼원 영역에서와 완전히 유사한 정리가 성립하며, 그 위에 환원정리들도 마찬가지 방식으로 세울 수 있다. (1)에서 수 $\lambda$를 축약의 결손이라 하고, $\sigma=\tau$인 축약을 동변이라 부르면, \emph{모든 축약은 결손 1인 동변 축약들을 차례로 적용하여 생성할 수 있다}. 이 정리의 증명은 가장 일반적인 형식들을 ‘정규형’, 즉 모든 불변 미분연산을 적용하면 항등적으로 0이 되는 형식들로 바꿀 수 있다는 사실에 본질적으로 의존한다. 사원 영역에서는 Mertens가 이 마지막 사실을 증명하였다\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. 제98권, 1889.}. 가장 일반적인 미분연산은 기호열을 미분기호로 바꾸어 축약과정으로부터 생긴다는 것이 알려져 있다. 이 미분연산들에 대한 지식을 이용하면, 분해항등식을 적용하여 Mertens의 증명을 거의 그대로 $n$원 영역으로 옮길 수 있다.

\PaperStart{4}{1911}{n변수 형식의 불변식론에 관하여}\NFolio{4}{118}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries $n$변수 형식의\\
불변식론에 관하여\footnote{잘츠부르크 자연과학자 대회에서 발표한 짧은 보고를 참조하라. Jahresbericht d. deutsch. Math.-Vereinigung, 제19권, 101쪽.}}\par
\vspace{0.5em}
\emph{에미 뇌터} 양 (에를랑겐)\par
\medskip
\rule{0.22\linewidth}{0.4pt}\par
\vspace{0.7em}
Journal f. d. reine u. angew. Math. 139 (1911), 118--154쪽
\end{center}

\begin{center}
\textbf{서론.}
\end{center}
$n$개 변수의 형식에 관한 사영 불변식론에서는, 이원 및 삼원 영역을 넘어서면 주된 문제, 즉 형식계의 유한성 증명에 뒤따르는 문제들이 거의 다루어지지 않았다. 그것은 형식들 사이의 상호 의존성과 이 연관관계를 다루는 방법에 관한 문제들이다. 이 방법들은 본질적으로 --- 이원 및 삼원 영역에서는 이것이 완전히 증명되어 있듯이 --- Study가 “기호적 방법의 기본정리”라고 부른 두 정리, 곧 형식의 기호적 표현 가능성에 관한 정리와 기호 항등식에 관한 정리에 기초한다.\footnote{E.~Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. §~6. --- 특수 변환군의 불변식론에서도 이 기본정리들이 나타나는 것에 관해서는 Study, \emph{Das Apollonische Problem} (Math. Ann. 제49권 [1897]) 및 \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, 제10권 [원본: 1] [1909])을 참조하라.} 뒤의 정리는 정수적인 불변 구성식들 사이에 성립하는 모든 관계를 적은 수의 기호 항등식을 차례로 적용하여 얻는다는 것, 따라서 기호적 방법만이 불변식의 영역을 벗어나지 않고 형식들의 연관관계를 파악하게 한다는 것을 말한다.

$n$개 변수로 넘어갈 \NFolio{4}{119}때 생기는 어려움의 근거는 Gordan이 이미 자신의 에를랑겐 강령에서 지적하였다.\footnote{P.~Gordan, Über das Formensystem binärer Formen, 46쪽 (Leipzig, Teubner, 1875).} 그것은 기호적 방법의 첫째 정리가 그 일반적 형태로는 더 이상 성립하지 않는 데 있다. 잘 알려져 있듯이 $n$원 영역에서는 더 높은 단계의 변수열 $p_\rho$\footnote{표기는 §~1을 참조하라.}가 나타나며, 이와 마찬가지로 더 높은 단계의 기호열 $S^\rho$도 나타난다. 실제로 처음 Clebsch가 했듯이\footnote{A.~Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, 제XVII권, 1872).} 임의의 개수의 열 $p_\rho$를 지닌 형식에서 출발하든, F.~Deruyts와 A.~Capelli의 방식에 따라 서로 동변인 임의의 개수의 열 $x$만을 지닌 형식에서 출발하든, 이 열들에 도달한다.\footnote{A.~Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), §~22--24 및 거기에 제시된 문헌을 참조하라.} 그런데 열 $p_\rho$, $S^\rho$를 명시적으로\footnote{명시적 표현의 더 정확한 정의는 §~2에 있다.} 포함하는 기호적 표현은 존재하지 않는다. 따라서 $p_\rho$, $S^\rho$를 각각의 열 $x$와 이에 반변인 열 $s$로 분해하고, 이들을 여러 행렬식에 분배해야 한다. 물론 미분 조건(공식 (19.) 참조)을 이용하면 주어진 행렬식 결합식이 오직 열 $p_\rho$, $S^\rho$에만 의존한다는 성질을 검증할 수 있다. 그러나 이 방법으로는 불변 구성식 전체와 그것을 생성하는 과정 전체를 조망할 수 없다.\footnote{Study에서 유래한, 계산상 매우 유용한 기호법의 한 발전(전달: F.~Engel, Ber. d. K.~Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, 126쪽; 4원 영역에 대해서는 E.~Study, \emph{Geometrie der Dynamen}, 135쪽)도 여기서 말하는 의미의 명시적 표현은 아니다. 예컨대 그것으로부터 형식을 생성하는 비기호적 미분 과정을 얻기는 어려울 것이다.}

이제 우리는 §§~2와 6에서 “대응 행렬에 관한 정리”\footnote{1862년 Graßmann의 확장론 112항을 제외하면, A.~Brill, Über zwei Berührungsprobleme, §~2 (Math. Ann. 제4권, 1871)에 처음 나타난다.}를 적용하여, 행렬식에 의한 표현을 “행렬곱”에 의한 표현으로 바꿈으로써 첫째 기본정리를 일반적인 형태로 다시 얻는 방법을 보인다. §~2에서는 열 $S^\rho,p_\rho$를 \NFolio{4}{120}명시적으로 포함하는 모든 행렬곱이 기본형식의 불변 구성식임을 보인다. §~6에 주어진 역, 즉 모든 불변 구성식이 행렬곱으로 명시적으로 표현된다는 사실은 둘째 기본정리를 전이한 뒤에야(§§~3--5) 얻어진다.

이 정리는 변수열 $x$만을 포함하는 형식에 대해서는 알려져 있다.\footnote{E.~Pascal, Giorn. di mat. 26 (1888), 33, 102쪽; Rendic. d. Accad. d. Linc. (4) 4 (1888), 119쪽; 같은 학술지, Mem. (4) 5 (1888), 375쪽.} 모든 열 $S^\rho,p_\rho$를 분해 불가능한 것으로 보았을 때의 분해 불가능한 항등식 전체를 세우는 일반 문제는 Study가 정식화하였다.\footnote{“Methoden \ldots{}”, 204쪽, 주 17).} 그는 동시에 나타나는 항등식의 개수를 $n$원 영역에서 방법의 어려움을 재는 척도로 본다. 이제 항등식 전체를 하나의 공식 (36.)에 모을 수 있으므로, 이 어려움은 적어도 최소한으로 줄어든다. 다만 실제 적용에서는 (36.)의 몇몇 두드러진 특수한 경우가 자주 나타난다. 예컨대 새 열을 대입하지 않고도 명시적 표현을 허용한다는 특징을 지닌 (20.), (21.), 또는 열 $p_\rho$가 겉보기에는 열 $y$들로 분해되어 나타나므로 “분해 항등식”이라 부르는 공식 (31.)이 그러하다.

이 두 기본정리 위에서 나머지 이론은 쉽게 세울 수 있다. 첫째 정리는 형식을 생성하는 과정, 즉 \protect\Example{96}기호적 축약 과정과 비기호적 미분 과정을 직접 준다.\footnote{“Invariante Gebilde von Nullsystemen” (Sitzungsber. d. Ak. d. Wiss. Wien, 제97권, 제IIa부, 1888)에서 Mertens는 다른 방식, 곧 직접 일반화할 수 없는 방식으로 4원 축약 과정에 도달하였다. 거기서 나타나는 여섯 열 $S^2$의 교대 불변식은 여기서 대입 (11.)을 한 번 적용하여 생기는 불변식과 짝수 불변식의 한 결합식만큼 다르다. 특수한 한 경우의 4원 축약 과정은 P.~Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. 제56권, 1903)에도 나타난다.} 한편 분해 항등식은 이 과정들 가운데 서로 동치인 것을 모두 제거한다(§~6). 더 나아가 미분 과정을 알면 “정규형”이라는 개념을 $n$원 \NFolio{4}{121}영역으로 옮길 수 있고, Mertens가 4원 영역에서 제시한 증명법\footnote{F.~Mertens, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. 제98권. 제IIa부. 1889.)}을 써서 불변 구성식의 한 계를 그와 동치인 정규형의 계로 바꿀 수 있다는 정리를 얻는다(§~7). 나는 이러한 마지막 가정 아래에서, 삼원 축약 과정을 두 기본 축약을 차례로 적용하여 생성할 수 있음을 학위논문에서 보였다.\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (이 학술지 제134권, 1908)} 이 정리와 급수 전개 이론에 기초하여 “형식열” 개념을 도입하고 형식계의 주요 환원정리를 전개하였다. 완전히 마찬가지로 $n$원 영역에서는 축약 과정을 $n-1$개의 기본 축약으로부터 생성할 수 있고(§~8), 환원정리를 세울 수 있다(§~9).

\paragraph{후기.} 잘츠부르크 보고 때 빈의 E.~Müller 교수는 이 논문의 바탕을 이루는 행렬곱 계산이 원리상 Graßmann의 확장론 계산법과 동일하다는 점을 내게 알려 주었다.\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Ersten Bandes zweiter Teil: Die Ausdehnungslehre von 1862. In Gemeinschaft mit H.~Graßmann d. Jüngeren herausgegeben v. Fr. Engel (Leipzig, Teubner 1896).} 실제로 Graßmann의 “조합곱” $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$은 이 열들로 주어진 행렬로 볼 수 있다(§~2 참조). 이때 “전진곱”은 열 자체의 행렬에, “후퇴곱”은 대응하는 열 $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$의 행렬에 해당한다. “혼합곱”에 해당하는 행렬은 여러 열 $S$를 대입 (9.)로 새 열 $P,Q$에 모아 만들게 된다. 여기서 우리의 “대응 열”은 Graßmann의 “보충”에, 우리의 “행렬곱”은 “단계수가 0인 혼합곱”에 해당한다.

이 대응 아래에서 1862년 확장론 113항에 주어진 전개는 우리의 공식 (32.)와 쌍대인 공식과 동일해진다. 특수한 경우 $\rho=1$에서 (32.)는 (17.)로, 쌍대 공식은 (16.)으로 바뀐다. 최근 Müller는 Graßmann \NFolio{4}{122}전개의 이 특수한 경우들로부터\footnote{E.~Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; 제118권. 제IIa부. 1909년 7월), 정리 16, 18.} 앞서 말한 항등식 (20.), (21.)을 유도하였다.

우리의 유도는 Graßmann--Müller의 유도와 달리 항등식의 완전성까지 동시에 증명한다. 여기서 다루는 문제에는 바로 이것이 가장 본질적이다. 또한 우리의 유도는 (20.), (21.)에서 출발하여 지금까지 주목되지 않은 듯한 가장 일반적인 분해 불가능 항등식 (36.)으로 나아간다.

\section*{§~1. 표기와 정의. 알려진 결과의 요약.}
통상적인 방식대로 원소 $x_1,x_2,\ldots,x_n$의 열을 변수열 $x$라 부른다. 이와 마찬가지로 변수열 $p_\rho$ ($\rho=1,2,\ldots,n-1$)라 함은 $\binom n\rho$개의 원소 $p_{i_1i_2\ldots i_\rho}$로 이루어진 열을 뜻한다. 여기서 $p_{i_1i_2\ldots i_\rho}$는 $\rho$개의 열 $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$의 행렬에서 얻는 다음 $\binom n\rho$개의 행렬식이다. \[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n)
\] 대응 행렬에 관한 정리\footnote{예를 들어 Gordan--Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, 제I권, 99쪽을 참조하라.}에 따르면, 각 열 $p_\rho$에는 그 열의 각 원소마다 성립하는 다음 관계를 통하여 둘째 열 $q_{n-\rho}$가 일대일로 대응한다. \begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1}
\end{equation} 여기서 $i$들과 $j$들은 각각 오름차순으로 놓여 있고, 이들을 합하면 1부터 $n$까지의 수를 한 번씩 모두 갖는 순열이 된다. 열 $q_{n-\rho}$는 $(n-\rho)$차 행렬식 $q_{j_1j_2\ldots j_{n-\rho}}$ $\binom n\rho$개로 이루어진다. 이 행렬식들은 $x$에 반변인 $n-\rho$개의 열 $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$의 행렬에서 만들어진다. 이 열들은 다음 $\rho\cdot(n-\rho)$개의 조건방정식을 만족한다. \begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2}
\end{equation} 우리는 Clebsch를 따라\footnote{앞의 글 §~5.} 이 열들을 \NFolio{4}{123}정규화하여, (1.)에 원래 들어가는 비례인자를 1로 놓기로 한다.

Clebsch에 따르면\footnote{앞의 글 §~12.}, 그리고 뒤에 나온 F.~Deruyts와 A.~Capelli의 연구에 따르면(서론 참조), 가장 일반적인 형식들은 $n-1$개의 각 열 $p_\rho$를 기껏해야 하나씩만 포함하는 형식들로 환원할 수 있다. 따라서 이들은 기호적으로 다음과 같이 표현된다. \begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3}
\end{equation} 여기서 (2.)와 유사하게 다음과 같이 놓았다. \[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\] 한 열 $p_\rho$의 원소들 사이에 성립하는 비선형 항등관계 때문에, 기호열 $S^\rho$는 바로 그 항등관계들을 만족하도록 정규화할 수 있다. 즉 이 열은 $x$에 반변인 열 $s^{(1)},s^{(2)},\ldots s^{(\rho)}$로 이루어진 $\rho$행 행렬의 행렬식처럼 행동한다.\footnote{Clebsch, 앞의 글 §~4.} 따라서 각 열 $S^\rho$에는 다음 관계로 다른 한 열 $S_{n-\rho}$가 일대일로 대응한다. \begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4}
\end{equation} 여기서 다시 $i$들과 $j$들은 각각 오름차순으로 놓여 있으며, 합쳐서 1부터 $n$까지의 수를 정확히 모두 소진한다. 열 $S_{n-\rho}$의 원소 $S_{i_1i_2\ldots i_{n-\rho}}$는 $x$에 동변인 $(n-\rho)$개의 열 $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$로 만든 행렬식처럼 행동하며, 열 $s$와 $\sigma$는 다음 $\rho\cdot(n-\rho)$개의 조건으로 연결된다. \begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho)
\tag{5}
\end{equation} 관계 (1.)과 (4.)에 따라 (3.)의 각 인자는 다음 네 가지 서로 동치인 기호적 표현을 갖는다. \begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6}
\end{equation} \footnotetext{Clebsch, 앞의 글 §~5를 참조하라.} 이하에서 언제나 그렇듯이, $(S^\rho q_{n-\rho})$와 $(S_{n-\rho}p_\rho)$는 각각 행렬식 $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$와 $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$의 약기호이다. Laplace 전개를 하면 이 행렬식들이 각각 열 $S^\rho,q_{n-\rho}$ \NFolio{4}{124}및 $S_{n-\rho},p_\rho$에만 의존한다는 것이 드러나며, 위 표기는 바로 이것을 나타내려는 것이다. 앞의 설명에 따라 $(S^\rho\mid p_\rho)$와 $(q_{n-\rho}\mid S_{n-\rho})$는 각각 열 $s$와 $x$의 행렬, 그리고 열 $u$와 $\sigma$의 행렬을 곱한 것을 뜻한다. 여기서 행렬곱이란 서로 대응하는 행렬식들의 곱을 모두 더한 것, 즉 곱행렬의 행렬식 값을 말한다.

기호열(또는 변수열)에 속하는 특성수 $\rho\cdot(n-\rho)$를 Clebsch를 따라 그 열의 무게라 부르고,\footnote{앞의 글 §~11.} 열 $s$의 개수를 나타내는 수 $\rho$를 위 무게지수, 열 $\sigma$의 개수를 나타내는 수 $n-\rho$를 아래 무게지수라 부른다. 관계 (4.)에 따르면 하나의 기호열은 같은 관계 안에서 한 번은 위 무게지수를, 한 번은 아래 무게지수를 달고 나타날 수 있다. 서로 짝을 이루는 열 $p_\rho$와 $q_{n-\rho}$에도 같은 사실이 성립한다. 또한 일반적으로 다음과 같이 표기하기로 한다. 대응 행렬이 열 $x$들로 이루어진 더 높은 단계의 변수열은 $p$로, 그 행렬이 열 $u$들로 이루어진 것은 $q$로 나타낸다. $x$에 동변인 기호열은 작은 그리스 문자 $\sigma,\tau,\alpha,\beta$로, $u$에 동변인 기호열은 작은 라틴 문자 $s,t,a,b$로 나타낸다. 그 밖의 모든 기호열은 무게지수를 붙인 큰 라틴 문자 $S^\sigma$, $T^\tau$, $A^\rho$ 또는 $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$로 나타낸다. 위 무게지수 또는 아래 무게지수에 맞추어, (4.)에서처럼 한 열의 개별 원소도 위 첨자 또는 아래 첨자로 쓴다.

\section*{§~2. 행렬곱에 의한 표현.}
이하에서 우리는 언제나 “행렬곱”을, 같은 수의 열로 이루어진 두 행렬에서 서로 대응하는 행렬식들의 곱을 모두 합한 것으로 이해한다. 이때 둘째 행렬의 열들은 첫째 행렬의 대응 열들에 반변한다. 각 행렬의 열들은 1. 하나씩 주어질 수도 있고, 2. (6.)에서처럼 하나의 열 $S^\rho$로 묶일 수도 있으며, 3. 서로 다른 여러 열 $S^{\rho_1},S^{\rho_2}\ldots$로 합쳐질 수도 있다. 행렬곱은 (6.)에서 사용한 기호 $(\ \mid\ )$로 나타내기로 한다. \NFolio{4}{125}표현 (6.)은 대응 행렬에 관한 정리의 둘째 정식화를 특수하게 적용한 것이다. “모든 $\rho$열 행렬곱 $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$에는 하나의 행렬식이 대응한다. 역으로 모든 행렬식에는 미리 정한 열의 수 $\rho$ ($\rho=1,2,\ldots,n-1$)를 가진 하나의 행렬곱을 대응시킬 수 있다.”\footnote{$\rho>n$이면 행렬곱은 잘 알려져 있듯이 0이 되고, $\rho=n$이면 두 행렬식의 곱이 된다.} 실제로 주어진 행렬곱에서 행렬식으로, 그리고 그 역으로 넘어가기 위해서는 열 $y$들을 하나의 열 $p_\rho$로 묶거나(각각 열 $v$들을 하나의 열 $q_\rho$로 묶고) (1.)에 주어진 대입을 실행하기만 하면 된다. 다만 이때 행렬식의 값은 그 개별 원소들에 의해 직접 주어지는 것이 아니라 Laplace 전개를 거쳐서야 얻어진다. 이와 같이 행렬식과 행렬곱이 동치이므로, 형식의 기호적 표현 가능성에 관한 정리(첫째 기본정리)는 다음과 같이도 표현된다.

\emph{정리 I:} “모든 불변 구성식은 행렬곱으로 기호적으로 표현할 수 있으며, 역으로 모든 행렬곱은 불변 구성식이다.”\footnote{미리 정한 기본형식들의 불변 구성식은 물론 기호열 $S^\rho\ldots$에 의존하는 행렬곱의 결합식뿐이다.}

행렬곱에 의한 표현을 쓰면, 행렬식 표현에 따르는 본질적 난점, 곧 표현이 명시적이지 않다는 난점을 극복할 수 있다.\footnote{서론을 참조하라.} 여기서 “명시적 표현”이란 열 $S^\sigma,T^\tau,\ldots$ 자체나 이들로부터 유일하게 유도할 수 있는 열 $R^\rho$만이 들어가고, 개별 부분열 $s,t,\ldots$는 더 이상 나타나지 않는 표현을 뜻한다. 우리는 §~6에서 기호열 $S^\sigma,T^\tau,\ldots$에만 의존하는 모든 불변 구성식에 대하여 이 기호열들만으로 된 명시적 표현을 얻고, 그와 함께 생성 과정인 축약 과정과 미분 과정을 $n$원 영역으로 옮길 것이다. 명시적 표현이 가능하다는 사실은 다음에서 분명해진다. 가장 단순한 행렬곱들만이 행렬식 표현에서 나타나는 행렬식들에 그대로 대응할 수 있으므로, 그 밖의 모든 행렬곱은 서로 다른 여러 행렬식을 하나의 식으로 묶은 것이다. 실제로 기호열과 변수열을 개별 열 $s,u,x$로 풀어 놓으면, 첫째 기본정리의 통상적인 \NFolio{4}{126}형태에 따라 반드시 행렬식의 결합식이 생긴다. 역으로, 미리 정한 기본형식들의 불변 구성식을 나타내는 모든 행렬식 결합식을 명시적 행렬곱으로 묶을 수 있다는 증명은 둘째 기본정리를 사용하여 §~6에서 얻는다.

이제 두 기호열 $S^\sigma,T^\tau$와 변수열을 이용하여 기본형식 $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$에서 모든 열을 명시적으로 포함하는 불변 구성식을 얻으려면(축약 과정), 이 절의 첫머리에 제시한 정의에 따라 제3종 행렬곱을 하나 만들기만 하면 된다. \begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7}
\end{equation} \footnotetext{수 $\lambda$는 언제나 마지막에 적은 두 수 가운데 작은 것까지만 변한다.} (7.)을 전개하면 다음을 얻는다.
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8}
\end{equation}
\endgroup
즉, 이는 열 $S,T,q,p$에만 의존하는 식이다. 여기서 $\eps=\pm1$이고\footnote{이 표기는 이하 줄곧 유지한다.}, 합은 다음과 같이 이해한다. 각 열 $S\ldots$의 지수들은 그 열 안에서 올바른 순서로 배열하고, 각 조합 $i_1i_2\ldots i_{n-\lambda}$에 대하여 $k$와 $l$은 각각 그때 가능한 수 $i$들의 모든 순열을 따로 돈다. $\sigma\geqq\tau$인 경우 (7.)에 들어가는 수 $\lambda$를 축약의 결손이라 부른다. 이 마지막 제한의 이유는 §~6에서 드러난다.

(7.)에 들어가는 두 행렬의 행렬식들은 새로운 열 $Q^{n-\lambda},P_{n-\lambda}$의 원소로 볼 수 있으며, 이들에 대응하는 열을 $Q_\lambda,P^\lambda$라 하자. 이 열 $Q,P$는 (8.)에 따라 원래의 $S$와 \NFolio{4}{127}$q$, 또는 각각 $T$와 $p$로 나타낼 수 있다. 이를 다음 등식으로 표시한다. \begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{또는}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{또는}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9}
\end{equation} (4.)를 고려하면, (6.)과 마찬가지로 행렬곱 (7.)에는 다음과 같은 서로 동치인 네 가지 기호적 표현이 성립한다. \begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10}
\end{equation} (7.)에는 다음과 같이 놓음으로써 새로운 열을 한 번 더 대입할 수 있다. \begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11}
\end{equation} 여기서도 (8.)은 열 $R$의 원소들의 곱을 열 $S$와 $T$로 유일하게 나타낼 수 있음을 보여 준다. 대입 (9.)와 (11.)은 특히 (7.)에 다른 열들을 사용한 축약을 한 번 더 시행할 때 적용하게 된다.

행렬 표현을 이용하면 열 $p_\rho$의 원소들 사이의 이차 관계(잘 알려져 있듯이 나머지 모든 관계가 여기서 따른다), 따라서 §~1에 따르면 기본형식의 계수에 관해 선형인, 열 $S^\rho$가 만족하는 관계를 불변적으로 세울 수 있다. 그것은 다음 항등식들이다. \begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12}
\end{equation} \footnotetext{Graßmann의 저작 제1권 제2부, 510쪽에 있는 Study의 후기를 참조하라($S^\rho$라는 양이 단순하기 위한 조건).} 여기서 $p$와 $q$는 임의의 양으로 보아야 한다. 결손수 $\lambda$가 홀수인 항등식들은 더 높은 결손의 항등식들로부터 따른다는 것을 §~5에서 볼 것이다. 관계 (12.)는 관계 (5.)의 직접적인 귀결이다. 실제로 \[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\] 이고, 곱정리를 적용하면 (5.) 때문에 0이 되는 $(n-\lambda)$열 행렬식을 얻는다. 항등식 (12.)이 말하는 것은, 모든 축약 유형을 찾기 위해서는 각 변수열에 관해 선형인 형식들의 곱을 축약하는 것으로 충분하다는 것이다. 또는 §~6에 따르면, 정규화된 형식 $(S^\rho\mid p_\rho)^m$은 계수에 관해 선형인 불변 구성식을 갖지 않는다는 것이다.

\NFolio{4}{128}조건 (12.)는 열 $p_\rho$를 특징짓는 데에도 충분하다. 실제로 $p_\rho$의 개별 원소가 어떤 행렬의 행렬식들이라는 성질은 불변적이므로, 그 성질도 불변적으로 표현할 수 있어야 한다. 그런데 정리 VI에 따르면 조건 (12.)는 $p_\rho$에 가능한 가장 큰 불변적 제한을 나타낸다. 즉, 열 $p_\rho$를 계수로 삼아 만든 선형형식은 어떠한 불변 구성식도 갖지 않는다는 제한이다.

\section*{§~3. 기호 항등식\footnote{문제의 정식화와 문헌에 대해서는 서론을 참조하라.}.}
이제 기호적 방법의 둘째 기본정리를 옮겨야 한다. 즉, 모든 열 $S^\rho,p_\rho$를 분해 불가능한 것으로 보았을 때의 기약인 분해 불가능 항등식 전체를 세워야 한다. 이를 위하여 다음을 추가로 정한다. 기호열과 변수열의 의미에 맞추어, 변수열 $p_\rho$를 $p_{\rho-1}y$로 특수화한 뒤 생기는 식에 이 계의 항등식 가운데 하나를 적용하여 얻는 항등식은 합성된 것으로 본다. 반면 $k$개의 기호열을 포함하는 항등식은, 위 과정으로 더 적은 기호열을 가진 항등식에서 생기더라도 분해 불가능한 것으로 본다. 열 $S^\rho,p_\rho$가 항등식에 반드시 명시적으로 들어갈 필요는 없다. 나타나는 행렬곱들이 이 열들에만 의존한다는 것을 보이면, 이들을 분해 불가능한 양으로 이해하기에 충분하다. 그러나 우리는 이 경우에도, 일부에는 대입 (11.)을 적용하여, 언제나 명시적 표현을 얻을 수 있음을 보일 것이다. 일반 항등식은 Pascal이 제시한 특수 항등식들로부터 행렬 표현의 원리를 써서 얻는다. 이 특수 항등식들은 열 $x$와 $u$만을 포함하며, Study가 삼원 영역에서 제시한 항등식을 직접 옮긴 것이다. \begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15}
\end{align} \NFolio{4}{129}(13.)과 (15.)에 각각 $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$와 $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$를 대입하면 두 항등식을 더 얻지만, 우리의 관점에서는 본질적으로 다른 것으로 보지 않는다. (14.)는 행렬식의 곱정리를 나타낸다. 이제 (13.)과 (14.)를(쌍대적으로는 (15.)와 (14.)를) 적절히 만든 행렬의 곱정리 계로 어떻게 바꿀 수 있는지 보이겠다. 곱정리를 한 번은 $\rho$열 행렬에, 한 번은 $(\rho-1)$열 행렬에 적용하면 다음을 얻는다. \[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\] \[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1});\end{aligned}
\] 따라서 $\rho=2,3,\ldots n$일 때 다음과 같은 곱정리 계가 따른다. \begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16}
\end{equation} \footnotetext{항등식 (16.)은 $\rho$개 변수의 영역에서 가져온 항등식 (13.)으로도 볼 수 있다.} $\rho=n$이면 (16.)은 (13.)이 된다. 더 나아가 $p_{n-1}=y^{(2)}p_{n-2}$, $p_{n-2}=y^{(3)}p_{n-3}$ 등으로 특수화하고, 식 $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$, $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$ 등에 항등식 (16.)을 적용하면 (13.)에서 (14.)에 도달한다. 따라서 우리의 정의에 따르면 항등식 (14.)는 항등식 (16.)들로부터 합성된 것이다. 달리 말해, 계 (16.)은 항등식 (13.) 및 (14.)와 동치이다. 계 (16.)은 일반 항등식에 요구한 조건 가운데 하나를 만족한다. 즉, 열 $p_{\rho-1}$을 분해 불가능한 양으로 포함하는 동시에 명시적인 형태로 포함한다. 이것은 이 요구만을 만족하는 유일한 계이다. 실제로 열 $a,x,p$로부터 다른 행렬식이나 행렬곱을 만들 수 없으며, 이들 사이에는 (16.)과 독립인 관계가 있을 수 없다. 그런 관계가 있다면 $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$를 소거하여 $\rho$개($\rho\leqq n$)의 식 $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1})$ 사이의 관계를 얻을 것이다. 그러나 (13.)에 따르면 적어도 $n+1$개의 그러한 식이 하나의 관계에 들어가야 한다. 이와 유사한 고찰로부터 (15.) 및 (14.)와 동치인 다음 계를 얻는다. \begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17}
\end{equation} \NFolio{4}{130}(16.)에서 임의의 열 $A^{\rho_1},B^{\rho_2},\ldots,x,p$ 사이의 항등식으로 넘어가기 위하여 다음을 생각한다. 이 항등식들은 $A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$, $B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$ 등으로 풀어 놓는 순간 (16.)과 같아져야 한다. 또한 개별 식들이 (16.)에 들어가는 유형이라면, (16.)으로 정해지는 연산들을 통해서만 최종식으로 묶일 수 있다. 이제 \begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\leqq n
\tag{18}
\end{equation} 로 놓으면 다음을 얻는다. \begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*} 이제 각각의 합 전체는(그러나 그 합의 일부만으로는 안 된다) 실제로 열 $A^{\rho_1},B^{\rho_2}\ldots$를 분해 불가능한 양으로 포함한다. 그에 필요한 동시에 충분한 다음 조건들을 만족하기 때문이다.\footnote{Capelli, 앞의 글 §~23은 충분조건 $\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$을 제시한다. 여기서 필요충분조건은 Wellstein, Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) §~3에 따라 Poisson 괄호 과정을 적용하면 가장 간단히 얻어진다.} \begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19}
\end{equation} 이 합들이 모든 열을 명시적으로도 포함한다는 것을 보이자. $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$로 놓으면, (16.)과 (10.)에 따라 다음이 나온다. \begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*} 나머지 \NFolio{4}{131}합들도 같은 방식으로 계산하고, 열들이 이미 무게지수로 서로 다르게 특징지어져 있으므로 나중에 $B^{\rho_2}=A^{\rho_2}$, $C^{\rho_3}=A^{\rho_3},\ldots$로 놓으면, 원하는 항등식을 얻는다. \begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20}
\end{equation} 그리고 (17.)로부터 그 쌍대 항등식들을 얻는다. \begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21}
\end{equation} \emph{정리 II.} (20.)과 (21.)로 열 $A^{\rho_i},x,p$ 사이의, 또는 각각 $A_{\sigma_i},u,q$ 사이의 분해 불가능 항등식 전체가 소진된다. 동시에, 대입 (11.)을 하지 않고도 명시적 표현을 허용하는 분해 불가능 항등식 전체도 이들로 소진된다.

정리의 첫째 부분은 (20.)과 (21.)을 유도할 때의 고찰에서 나오며, 둘째 부분은 다음과 같은 두 기호열 사이의 항등식이 존재할 수 없다는 데서 나온다. \[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\] 여기서 $\rho\leqq\tau\leqq\sigma$이고 어느 열도 무게 $1\cdot(n-1)$을 갖지 않는다. ($\rho,\tau,\sigma$에 관한 다른 가정은 열의 표기를 서로 바꾸면 이 경우로 환원된다.) 예를 들어 이 불가능성은 (8.)을 전개하되 $q_\rho=lM^{\rho-1}$, $q_{n-\tau}=lN^{n-\tau-1}$로 특수화하여 얻는다. 이때 $l_1=1$, $M^{2,3,\ldots\rho}=1$, $A^{\rho+1,\ldots\rho+\sigma}=1$로 놓고 열 $l,M,A$의 나머지 모든 원소를 0으로 놓는 한편, $N$과 $B$는 임의로 둔다. 이제 임의의 열 사이의 항등식은 하나의 열 $p_\tau$를 $y^{(1)}y^{(2)}\cdots y^{(\tau)}$로 풀어 놓음으로써 (20.)으로부터 합성되는 항등식으로 바뀐다. 그러므로 (20.)을 기호열 두 개만을 가진 항등식들로부터 생성할 수 있음을 보이기만 하면 정리의 둘째 부분이 증명된다. 실제로 \begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{여기서 }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a}
\end{equation} 에서 $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$로 특수화한다. 즉, \[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{여기서 } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\] 로 특수화하면 세 기호열에 관한 하나의 항등식 (20.)을 얻는다. 그리고 $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ 등으로 계속 특수화하면 일반 항등식 \NFolio{4}{132}(20.)을 얻는다. 따라서 두 기호열과 두 임의의 변수열 사이의 항등식에는 명시적 표현이 존재하지 않는다는 사실로부터, 변수열들 가운데 열 $x$나 $u$가 하나도 없다면 기호열이 임의로 많이 있는 경우에도 명시적 표현이 존재하지 않는다는 결론이 따른다.

\section*{§~4. 분해 항등식.}
이제 임의의 기호열과 변수열 사이의 항등식 가운데 가장 일반적인 경우를 생각한다. 이 항등식의 최종식에는 대입 (11.)을 하지 않은 채로 하나의 열 $p_\tau$가 그 개별 열 $y^{(1)}\cdots y^{(\tau)}$로 분해되어 나타난다. 우리는 이러한 항등식을 “분해 항등식”이라 부른다. 앞 절 끝의 주의에 이어서, 먼저 기호열이 두 개뿐인 경우에 이 항등식을 구한다. 즉, 식 $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$을 전개한다. 이때 다음과 같이 놓는다. \begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22}
\end{equation} 수 $\rho,\sigma,\tau$에 관해서는 네 경우를 구별해야 한다. \[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma,
\end{array}
\] 이 가운데 첫째 경우를 택하여 다룬 뒤 나머지 경우를 짧게 특징짓겠다. 열 $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$를 $y^{(1)}$과 $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$로 분해하면, (20.), (10.), (9.)에 따라 다음이 나온다. \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23}
\end{equation} (23.)의 마지막 항은 원래 식과 정확히 같은 형태를 가진다. 다만 $\sigma$가 $\sigma-1$로, $\tau$가 $\tau-1$로 바뀌었을 뿐이다. 따라서 이 항에도 다시 등식 (23.)을 적용할 수 있다. 그러므로 $\tau\leqq\sigma$이므로 연산 (23.)을 $\tau$번 적용하고 (10.)을 고려하면 다음 관계에 이른다. \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24}
\end{equation} 합 기호 아래의 각 항은 다시 원래 식의 유형을 가진다. $\rho$는 $\rho-1$로, $\sigma$는 $\sigma-i_1+1$로, $\tau$는 $\tau-i_1$로 \NFolio{4}{133}바뀌었으므로 조건 1)은 오히려 더 강하게 충족된다. 따라서 $\tau\leqq\rho$이므로 연산 (24.)을 $\tau$번 적용할 수 있고, 원하는 분해 항등식을 얻는다. \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25}
\end{equation} 부호 $\eps$에 대해서는 (24.)로부터 다음을 얻는다. \begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26}
\end{equation} 여기서 $i_0=0$으로 놓아야 한다. (25.)의 합 기호는 다음과 같이 이해한다. $i_1<i_2\cdots<i_{\alpha-1}$인 각 조합 $i_1i_2\ldots i_{\alpha-1}$에 대하여 $i_{\alpha-1}<i_\alpha\leqq\tau$를 만족하는 $i_\alpha$의 모든 값을 덧붙인다. (25.)의 개별 합들은 (26.)을 고려하면 쉽게 확인할 수 있듯이 (19.)와 유사한 다음 미분방정식을 만족한다. \begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1)
\tag{27}
\end{equation} 따라서 이 합들은 열 $p_\tau$에만 의존한다. 그러므로 이 분해 항등식은 열 $A,B,q,p$ 사이의 분해 불가능 항등식이다. 명시적 표현은 다음 절에서 다시 다룬다.

경우 2)에서도 연산 (23.)은 $\tau$번 적용할 수 있지만, 연산 (24.)는 $\rho$번째 뒤에 중단된다. 따라서 (25.)의 최종식에서는 첫째 합 기호를 $\sum_{\alpha=0}^{\rho}$로 바꾸어야 한다. 경우 3)과 4)에서는 연산 (23.)을 $\sigma$번만 실행할 수 있다. 이때 (24.) 대신 다음 관계가 들어간다. \begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28}
\end{equation} (28.)을 $(\tau-\sigma)$번 반복하면, 그동안 합 기호는 $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$로 바뀌며, (25.)에서 지수 $\alpha=\tau-\sigma$에 해당하는 개별 합의 모든 항을 각각 알맞은 부호와 함께 얻는다. 이는 (28.)의 합 기호 아래 항들에 (23.)을 $(\sigma-i_1+1)$번 \NFolio{4}{134}적용하면 알 수 있다. 그 뒤에는 경우 3)과 4)가 경우 1)과 2)로 넘어간다. 실제로 $\sigma,\tau$에 대응하는 수들은 $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$, $\tau'=\tau-i_{\tau-\sigma}=\sigma'$가 되며, 절차를 계속하면 $\tau'<\sigma'$가 된다. 그러므로 (25.)의 최종식에서는 첫째 합 기호를 $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$로 바꾸어야 한다.

(21.)로부터 이와 유사하게 쌍대적인 분해 항등식을 얻는다. 여기서는 하나의 열 $q_\rho$가 개별 열 $v^{(1)},\ldots,v^{(\rho)}$로 분해된다. 다음과 같이 놓자. \begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29}
\end{equation} 그러면 다음이 나온다. \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30}
\end{equation} 여기서 합 지수 $\beta$는 아래의 두 값 가운데 큰 값부터 위의 두 값 가운데 작은 값까지 변한다. (25.)와 (30.)의 한 개별 합에 속하는 모든 항은 하나의 형식을 다음 편극 과정들로부터 얻은 편극들이다. \[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\] 이를 표현하기 위하여 상수와 곱한 이러한 편극 연산들의 결합식을 $\Pi$로 나타내기로 한다. 그러면 (25.)와 (30.) 대신 다음 관계를 얻는다. \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31}
\end{equation}

\section*{§~5. 명시적 형태의 분해 항등식.}
경우 4)의 (25.)에서 $\tau$를 $\sigma+\rho$로 특수화하면 다음이 나온다. \begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32}
\end{equation} 여기서 $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$, $\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$가 된다. 이것은 (16.)과 (17.)보다 더 일반적인 형태의 행렬 곱정리이며, 곱행렬의 행렬식 \[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\] 을 Laplace 전개하여 얻는다. 따라서 더 일반적인 곱정리는 항등식 (20.), 또는 각각 (21.)로부터 합성되며, 이로써 특수한 형태 (16.), (17.)을 따로 골라낸 이유가 설명된다.

이제 \NFolio{4}{135}관계 (32.)는 분해 항등식을 명시적으로 표현하는 수단을 준다. 이를 위하여 (31.)에 나타나는 형식들을 기본형식으로 본다. 즉, 대입 (11.)을 실행한다. (8.)에 따르면 새로 도입한 열 $R$은 열 $A,B$ 자체로 표현할 수 있고 그 부분열 $a^{(1)}a^{(2)}\ldots$, $b^{(1)}b^{(2)}\ldots$로 표현할 필요가 없으므로, 이 대입은 열 $A,B$에 관한 명시적 표현을 바꾸지 않는다. 따라서 \begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33}
\end{equation} 라 하면, (25.)에서 지수 $\alpha$에 해당하는 개별 합에 대하여 다음이 나온다. \begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34}
\end{equation} 이로써 실제로 명시적인 최종식이 주어진다. $q_\rho$와 $p_\tau$가 들어가는 대칭적인 형태는 (30.)도 같은 최종식에 이른다는 것을 보여 준다. 따라서 이 최종식은 처음의 분해 방식에 의존하지 않는다. (25.)와 (30.) 사이의 차이는 열 $y$와 $v$가 독립적인 의미를 가질 때에만 존재한다. 이때는 우리의 정의에 따른 분해 항등식이 하나의 분해 가능한 항등식으로 바뀐다. 더 많은 기호열을 가진 항등식으로 넘어가려면 §~3 끝에서처럼 한 열 $q_\rho$를 $q_{\rho_1}C^{\sigma_1}$로, 또는 각각 $p_\tau$를 $p_{\tau_1}C_{\tau-\tau_1}$로 풀어 놓기만 하면 된다. 그러면 생기는 식 \begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35}
\end{equation} 은 두 기호열의 경우에 나타나는 유형과 정확히 같다. 따라서 (33.)에 해당하는 대입을 하면 다시 명시적 표현을 허용하며, 이 과정을 반복하면 임의로 많은 열에 대해서도 명시적 표현을 얻는다. 또한 (25.)와 각각 (30.)의 첫째 합과 마지막 합은 (33.)을 적용하지 않고 공식 (32.)만으로 명시적 표현을 주거나, 아예 모든 열을 명시적으로 포함하는 단 하나의 항으로 줄어든다. (32.)에서 $q_\rho$를 $q_{\rho_1}C^{\sigma_1}$ 등으로 풀어 얻는 관계는 가장 일반적인 형태의 곱정리로 볼 수 있다.

요약하면 우리는 다음을 보일 것이다.

\emph{정리 III:} 항등식 \begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36}
\end{equation} 에서 열 $R$은 (33.)으로 정해진다. 이 항등식들과, 여기서 $q_\rho,p_\tau$를 $q_{\rho_1}C^{\sigma_1}$ 등으로 풀어 얻는 항등식들로 분해 불가능 항등식 전체가 소진된다.

실제로 이렇게 생기는 항등식들은 그 종류 가운데 가장 일반적이다. (20.), (21.)에서는 아직 존재하던 무게와 \NFolio{4}{136}개수에 관한 제한을 이제는 개별 열들이 더 이상 받지 않기 때문이다. 또한 이 열들 사이에는 다른 항등식도 존재하지 않는다. 한 열 $p_\tau$를 $y^{(1)}\cdots y^{(\tau)}$로 풀면 가장 일반적인 항등식은 (20.)으로부터, 따라서 §~3 끝에 따르면 (20a.)로부터 합성된다. 그리고 (16.) 뒤에서 논한 합성은 정확히 §~4에서 실행한 합성이다. 임의로 많은 열로 넘어가는 것은, (20a.)의 논의가 보여 주듯이, $q_\rho$를 $q_{\rho_1}C^{\sigma_1}$ 등으로 풀어 얻은 식들에 언제나 같은 연산을 적용함으로써 이루어진다. 이로부터 (20a.) 대신 (20.)에서 직접 넘어가더라도 새로운 것은 생기지 않는다는 결론도 따른다. 이는 한 번은 (25.)에서 열 $q_\rho$를 특수화하고, 다른 한 번은 §~4의 방법으로 (20.)에서 넘어가서 계산하면 쉽게 확인할 수 있다. 두 경우 모두 같은 합들이 생기며, 일반 곱정리(위 참조)를 적용하면 (36.)에서 얻는 항등식으로 바뀐다. 항등식 (20.), (21.)은 특수한 경우 $\tau=1$, $\rho=1$에 해당한다. 이때는 각각 두 개의 개별 합만 나타나므로, 위의 주의에 맞게 대입 (33.) 없이 명시적 표현을 얻으며, 이는 앞서 얻은 결과와 일치한다.

끝으로 분해 항등식의 두 특수한 경우를 짧게 언급하자. (31.)에서 $\tau=\sigma$, $\rho=n-\sigma$로 놓고, 열 $p_\tau$를 $p'_\sigma\sim q'_{n-\sigma}$로 나타내면 다음이 나온다. \begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37}
\end{equation} 이것은 서로 동변인 두 열 $p_\sigma,p'_\sigma$를 가진 한 형식을 기본 공변식들로 전개하는 Clebsch 공식이다.\footnote{Clebsch, 앞의 글, 25--32쪽. Clebsch는 오른쪽의 개별 항들이 열 $A,B$에만 의존한다는 것을 보였다. 그의 식 $\Phi_h$에 (32.)를 적용하면 명시적 표현을 얻을 수 있을 것이다.} 형식 $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$에 속하는 기본 공변식들은 다음과 같다. \begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho}.
 \qquad (\rho=0,1,\ldots m,n)
\tag{38}
\end{equation} \NFolio{4}{137}이를 간단히 말하면, 기본형식으로부터 “결손 $\alpha$의 동변 축약”(§~2 참조)을 하여 얻는다.

둘째로 $\tau=\sigma-\lambda$, $\rho=n-\sigma-\lambda$, $B^\sigma=A^\sigma$로 놓으면 다음이 나온다. \begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}.
\end{aligned}
\tag{39}
\end{equation} 따라서 §~2에서 언급했듯이, 기호열을 특징짓는 조건 (12.) 가운데 결손 $\lambda$가 홀수인 조건은 더 높은 결손의 조건들로부터 따른다. 선형형식 $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$에 대해서는 (39.)로부터, 계수에 관해 이차인 그 기약 불변 구성식들이 짝수 결손의 구성식들로 환원된다는 사실을 얻는다. 이는 이원 및 삼원 영역에서 하나의 선형형식이 불변 구성식을 갖지 않는다는 알려진 사실과 일치한다.

일반 항등식들은 처음에 개별 열들이 조건 (12.)를 만족한다는 가정 아래 유도되었다는 점을 덧붙인다. 그러나 이 개별 열들은 항등식에 선형으로만 들어가므로, 이 항등식들은 조건 (12.)를 만족하지 않는 더 일반적인 열들에 대해서도 성립한다.

\section*{§~6. 불변 구성식의 명시적 표현.\\축약 과정과 미분 과정.}
앞 절들의 결과를 이용하면, §~2에서 진술한 기호적 표현 가능성에 관한 정리(첫째 기본정리)에 명시적 표현 가능성을 덧붙여 완결할 수 있다. 즉, 다음을 보인다.

\emph{정리 IV:} “임의의 기본형식들의 모든 불변 구성식은 행렬곱으로 명시적으로 표현할 수 있다. 다시 말해, 최종식에는 변수열 $p_\rho$ 이외에 원래 형식들의 열 $S^\sigma,\ldots T^\tau$나, 이들로부터 대입 (9.) 또는 (11.)로 유도한 열 $P,Q,R$만이 들어간다.”

증명을 위하여 한 불변 구성식이 변수열뿐 아니라 열 $S^\sigma,\ldots T^\tau$에도 의존한다고 하자. 이 열들은 행렬식에 의한 표현이 가능하도록 개별 열들로 충분히 세분되어 있다고 하자. 즉, $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$이다. 열들은 그 자체로는 임의이지만 확정해 둔 순서 $S^\sigma,\ldots T^\tau$로 \NFolio{4}{138}배열되어 있다고 하자. 이제 첫째 전체 열 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$에, 그 부분열 몇 개에만이 아니라 전체에 의존하는 행렬식 결합식 하나를 택한다. 그런데 이 의존성은 §~3--§~5에 따르면 일반 항등식들의 귀결이다. 이제 한 변수열 $p_\rho$를 열 $y,v$로 풀거나, 뒤에 오는 열 $T$ 가운데 하나를 개별 열 $t$, 또는 각각 $\tau$로 풀면, 가장 일반적인 항등식들은 (20.), (21.)로부터 합성된다. 그런데 이 항등식들은 언제나 열 $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$를 명시적으로 포함하는 식, 즉 (20.), (21.)의 좌변으로 이끈다. 실제로 (19.)를 보면 오른쪽의 완전한 합 전체만이 --- (20a.)의 한 항에 해당하는 그 일부가 아니라 --- $S^\sigma$에만 의존한다는 성질을 가짐을 알 수 있다. 절차를 계속하는 동안 한 번 명시적으로 들어간 모든 열은 계속 명시적으로 남는다. 항등식을 적용하면서 요구될 수 있는 것은 여러 열을 하나로 묶는 것, 즉 대입 (9.)뿐이다. 마지막으로 단 하나의 열 $T^\tau$만 명시적 형태로 바꾸면 되는 단계에서는 두 경우가 가능하다. 자유로운 변수열, 곧 대입 (9.)로 다른 열과 결합되지 않은 변수열이 아직 남아 있을 수 있다. 이를 부분열 $y$ 또는 $v$로 분해하면 절차를 끝낼 수 있고, (31.)에서처럼 모든 열을 명시적으로 포함하는 하나 이상의 형식의 편극들이 생긴다. 자유로운 변수열이 더 이상 없다면, 개별 열 $t$ 또는 $\tau$를 포함하면서 전체 열 $T^\tau$에 의존하는 식들의 총체에서, 그 생성 방식에 따라 분해 항등식의 항들을 알아볼 수 있다. 그런데 이 항들은 §~5에 따라 대입 (11.)을 적용하면 언제나 모든 열에 관한 명시적 표현을 허용한다. \emph{이로써 위 정리는 일반적으로 증명되었다.} 기호열이 두 개만 나타날 때에는 대입 (11.)이 전혀 일어나지 않는다는 점도 덧붙인다. 실제로 $\sigma,n-\sigma,\tau,n-\tau<n$이므로, 변수열이 전혀 들어가지 않을 수 있는 것은 두 기호열이 하나의 행렬식에 결합되어 이미 명시적으로 나타나는 경우뿐이다. 반대로 변수열이 들어가면 (34.)와 (33.)에 따라 대입 (11.)은 불필요해진다.

방금 말한 사실에 따르면 모든 불변 구성식을 생성하기 위해서는 기호열들에 변수열을 덧붙여 가능한 모든 행렬곱으로 결합하는 것으로 충분하다. 가장 일반적인 행렬곱은 다음 형태이다. \begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40}
\end{equation} \NFolio{4}{139}여기서 $P$와 $Q$는 원래 형식들의 열일 수도 있고, 원래 열들에 대입 (9.) 또는 (11.)을 차례로 적용하여 생긴 열일 수도 있으며, 마지막으로 변수열일 수도 있다. 그런데 식 (40.)은 변수열을 이용하면서 매번 두 기호열을 하나의 행렬곱으로 차례로 결합하여 생성할 수 있다. 실제로 \[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\] 에 열 $Q_{\nu_2}$를 결합하면 식 \[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\] 을 얻는다. 따라서 절차를 계속하면 식 (40.)을 얻는다. 이때 $P$와 $Q$가 원래 형식들의 열이 아니라면, (9.)와 (11.)을 방금 보인 사실과 함께 적용하여 이 열들도 매번 두 기호열을 결합하는 절차를 차례로 거쳐 생겼음을 알 수 있다. 따라서 다음이 성립한다.

\emph{정리 V:} 모든 불변 구성식을 생성하는 과정인 축약 과정은, 변수열을 이용하면서 매번 두 기호열을 하나의 행렬곱으로 차례로 결합하는 데 있다.

$\sigma\geqq\tau$인 두 기호열 $S^\sigma,T^\tau$로부터 다음 행렬곱들을 만들 수 있다. \begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43}
\end{align} 그러나 (31.)에서 (42.)와 (43.)에 대하여 다음 값들을 얻는다. \begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a}
\end{align} 따라서 형식 (42.)는 (41.) 및 (41.)의 편극들의 선형식으로 나타낼 수 있고, 형식 (43.)는 기본형식 및 형식 (41.)의 편극들로 나타낼 수 있다. 이와 마찬가지로 (31.)에서 형식 (41.)이 (42.)와 (42.)의 편극들에 선형으로 의존함을 얻는다. 그러므로 Clebsch의 정의에 따르면\footnote{Clebsch, 앞의 글 §~7.} 형식 (42.)는 형식 (41.)와 동치인 반면, (43.)는 기본형식으로 되돌아간다. 따라서 생성 과정은 (41.) 또는 (42.)로 동등하게 주어진다. 우리는 수 $\lambda$에 관해 더 단순한 과정 (41.)을 축약 과정으로 정의하겠다. 축약의 결손인 수 $\lambda$(§~2 참조)는 행렬식의 곱에 \NFolio{4}{140}도달하기까지 부족한 열의 개수를 나타낸다. 정확히는 주어진 축약에서 최대 개수의 열을 포함하는 그 행렬곱에서 부족한 열의 수이다. $\sigma\geqq\tau$일 때 $\lambda$는 두 값 $\tau,n-\sigma$ 가운데 작은 값까지만 변하므로 다음이 성립한다. \begin{equation}
 \lambda\leqq\frac n2,\ n\text{은 짝수};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{은 홀수}.
\tag{44}
\end{equation} 추가 축약으로 열 $p,q$가 기호열로 바뀐 경우에도 (42.)와 (43.)을 (41.)로 환원하는 것은 여전히 성립한다. 실제로 (36.)에 따라 \[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\] 이고, 여기서 열 $R$은 (33.)에 따라 $S$와 $T$에서 생긴다. 따라서 기호열만을 포함하는 이 형식들은, $\sigma-\tau\gtreqless 2\varkappa$인지에 따라 각각 $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ 또는 $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$를 기본형식 및 형식 (41.)과 축약하여 얻는다.

기호적 축약 과정에서 불변 미분 과정을 얻는 방법은 잘 알려져 있다. 기호열 $S^\sigma,T_{n-\tau}$를 미분기호의 열 $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$로 바꾸기만 하면 된다. 이때 각 곱 $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$에는 잘 알려져 있듯이 실제 의미 $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$가 대응한다. 열 $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$는 열 $S^\sigma,T_{n-\tau}$에 동변하므로 이들과 같은 항등식들을 만족하며, 특히 (42.)와 (42a.), (43.)와 (43a.) 사이에 성립하는 항등식들도 만족한다. 요약하면 다음을 얻는다.

\emph{정리 VI:} 임의의 기본형식들의 모든 불변 구성식은 이 기본형식들에 기호적 축약 과정 (41.)을 반복 적용하거나, 다음 불변 미분 과정을 반복 적용하여 생긴다. \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma).
\tag{45}
\end{equation} 각 축약 (41.)에서 형식의 전체 \NFolio{4}{141}무게, 즉 개별 변수열들의 무게의 합(§~1 참조)은 양수 $2(\lambda^2+\lambda(\sigma-\tau))$만큼 감소한다는 점도 언급해야 한다. 따라서 일반적인 유한성 증명과 독립적으로 형식열, 즉 주어진 기본형식의 계수에 관해 선형인 불변 구성식 전체의 유한성이 따른다.\footnote{Clebsch, 앞의 글 §~11 및 12를 참조하라. 기본 공변식 계의 유한성.}

더 나아가 정리 VI는 조건 (12.)를 만족하지 않는 형식들에 대해서도 성립한다. 실제로 (3.)의 각 인자 $\pair{S^\rho}{p_\rho}^{m_\rho}$를 $m_\rho$개의 선형 인자들의 곱 $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$로 바꿀 수 있다. 그러면 불변 구성식들은 선형형식 계의 불변 구성식들로 바뀌며, 이 선형형식들은 나중에 서로 같다고 놓기만 하면 된다. 그런데 각 개별 선형형식에 대해서는 조건 (12.)가 언제나 충족된다. 미분기호를 도입했을 때 이 조건들이 2계 미분계수만을 포함하기 때문이다.

\section*{§~7. 일반 형식의 정규형에 의한 전개.}
이하(§~8)에서 우리는 축약 과정 (41.)의 한 가지 주된 성질, 곧 그것이 기본 축약들로부터 합성될 수 있다는 사실을 유도할 것이다. 그러나 이를 위해서는 Mertens가\footnote{F.~Mertens, \emph{Über invariante Gebilde quaternärer Formen} (서론 참조), 이하 “Mertens”로 인용한다.} 4원 영역에서 제시한 중요한 정리를 $n$원 영역으로 옮길 필요가 있다. 이 정리에 따르면 임의의 유한한 형식계는 그와 동치인 정규형의 계로 바꿀 수 있다. 여기서 우리는 --- 이원 및 삼원의 정의를 일반화하여\footnote{Study, 앞의 글 54쪽.} --- “정규형”을 기본형식 자체를 제외하고 계수에 관해 선형인 모든 불변 구성식이 항등적으로 0이 되는 형식으로 이해한다. 따라서 정리 VI(§~6)에 의해 정규형 $\varphi$는 다음 미분방정식계를 만족한다. \begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma)
\tag{46}
\end{equation} 여기서 열 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$는 임의의 양으로 보아야 한다. 이 미분방정식들은 4원 영역에서 --- $\sigma=\tau=2$일 때 (39.)를 고려하면 --- Mertens가 임의의 열 $p,q$를 도입하지 않고 제시한 10개의 미분방정식(앞의 글, 공식 28))과 \NFolio{4}{142}완전히 일치한다. 이 방정식들과 정리 VI를 알면 그곳의 증명법을 거의 그대로 $n$개 변수의 경우로 옮길 수 있다. 추가해야 할 유일한 것은 분해 항등식 (30.)으로 구성된 형식들이 정규형임을 보이는 증명이다. 4원 영역에서는 이 증명이 더 이상의 변형 없이도 얻어진다. 그러므로 증명을 간략히 서술하는 것으로도 충분하다. 또한 단순화를 위하여 이하에서 유일하게 고려해야 하는 하나의 기본형식 $f$와 그 형식열의 경우(§~6 끝 참조)만을 다룬다. 임의로 많은 기본형식들의 계수에 관해 임의 차수인 불변 구성식에 대해서도 증명은 같기 때문이다.

증명의 기본 착상은 변환된 계수를 도입하여, $n-1$개의 열 $p_\rho$를 가진 한 형식을 $x$에 동변인 $n$개의 열 $\xi$, 곧 변환량의 열들을 가진 형식들로 바꾸는 것이다. 이 형식들로부터 불변 미분 과정에 의해 찾는 정규형들이 직접 유도된다. 일반 형식을 정규형으로 전개하는 것은 서로 동변인 $\rho$개($\rho\leqq n$)의 열 $\xi$를 가진 형식들에 대한 급수 전개를 통하여 이루어진다. 불변 미분 과정은 원래의 열 $p_\rho$를 가진 형식들로 되돌아가게 한다.

$\xi^{(1)},\ldots\xi^{(n)}$을 변환량의 열이라 하자. 그러면 다음이 성립한다. \begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47}
\end{equation} 형식 $f,\varphi,\ldots$의 변환된 계수들을 $(f),(\varphi),\ldots$로 나타내고, 다음과 같이 놓자. \[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\] 그러면 다음을 얻는다. \begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48}
\end{equation} 여기서 $m_{11}+\cdots+m_{1n}=m_1$ 등이 성립한다. 다음 조건을 만족하는 각 계수 $(f)$로부터 \begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49}
\end{equation} 열 $\xi$를 정확히 모두 소진하는 다음 미분 과정을 거치면 \begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50}
\end{equation} 다음 형식을 얻는다. \begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51}
\end{equation} 형식 $\varphi$들이 바로 찾던 정규형들이다. 실제로 \NFolio{4}{143}이들은 정규형을 정의하는 다음 성질들을 가진다.

1. 이들은 기본형식 $f$의 계수에 관해 선형인 불변 구성식이다. 이는 이들이 $f$에 불변 미분 과정 $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ 및 (50.)을 적용하여 생기기 때문이다. 따라서 이들은(§~6 끝에 따라) $f$의 유한 형식열의 편극들의 선형식으로 나타낼 수 있다. 이러한 편극들은 $\varphi$에 들어가는 변수 $p_\rho$를, 변수열 $\mathfrak{p}_\sigma$를 가진 다음 형식, 곧 선형형식들의 곱으로 분해되는 형식의 계수로 간주하여 얻는다. \begin{equation}
 H=(q_{n-1}\mid\mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid\mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid\mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52}
\end{equation} 형식열 $f$와 $H$의 연립불변식들은 고려해야 하는 편극들을 모두 준다. 이들 편극은 각 개별 열 $p_\rho$에 관하여 $\varphi$ 자체와 같은 차수를 가져야 하기 때문이다.

2. 이들은 미분방정식 (46.)을 만족한다. 실제로 $\varphi$에 미분 과정 (45.)을 적용하면 다음이 나온다. \[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau)
\] 분해 항등식 (30.)에서 열 $s$로 만들어진 열 $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$, $p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$를 그곳의 $q_\rho,p_\tau$와 동일시하면 다음을 얻는다. \[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\] 이때 다음이 성립한다. \[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\] 여기서 $i_1,\ldots i_\beta$는 1부터 $\sigma$까지의 수 가운데서 고른, 서로 다른 임의의 $\beta$개 수를 뜻한다. 이제 $\beta>\sigma-\tau$이므로 이 수들 $i_1,\ldots i_\beta$ 중에는 반드시 1부터 $\tau$까지의 수가 들어 있다. 그러면 $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$는 항등적으로 0이 되고, 따라서 각 개별 행렬곱 및 $\varphi'$도 0이 된다.

정규형의 계가 형식열 $f$와 동치임을 보이기 위해 이제 남은 것은, 형식열의 모든 형식을 \NFolio{4}{144}1.에서 정한 의미에서 정규형들의 편극들에 따라 전개할 수 있음을 보이는 것뿐이다. $\Pi$를 다음 편극 연산들의 결합식이라 하자. \srcnumdisplay[4.2em]{(53.)}{\left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho)} 또한 $\Pi^\sigma$를 $i=\sigma$이고 $k<\sigma$인 특수 연산 (53.)들의 결합식이라 하자. 열 $\xi^{(\rho)}$에 관해 차수가 $k_\rho$인, $\rho$개의 열 $\xi^{(1)},\ldots,\xi^{(\rho)}$의 형식 $F$에 대해서는 다음 전개가 성립한다\srcfn{*)}{F.~Mertens, \emph{Über eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., 제91권. 제2부 (1885). 공식 20).}: \srcnumdisplay[4.2em]{(54.)}{F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n)} 여기서 $F_\alpha$는 마지막 열 $\xi^{(\rho)}$에 관해 $\alpha$차이고, $F$에 다음 불변 미분 연산 \srcnumdisplay[4.2em]{(55.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha} 및 $\Pi^\rho$를 적용하여 생긴다. $F_\alpha$를 생성할 때 과정 (55.)를 \srcnumdisplay[4.2em]{(56.)}{\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,} 로 바꾸면, $\rho-1$개의 열 $\xi^{(1)},\ldots,\xi^{(\rho-1)}$만을 가진 형식 $F_\alpha(p_\rho)$가 생기며, 여기에 다시 (54.)를 적용할 수 있다. 이 절차를 계속하면 형식 $G(p_\rho,p_{\rho-1},\ldots,p_1)$에 이른다. 이 형식들로부터 (54.)에 따른 $F$의 전개를 얻으려면, 각 열 $p_\sigma$를 $\xi^{(1)},\ldots,\xi^{(\sigma)}$로 바꾸고 생기는 형식들에 편극 과정 $\Pi$ (53.)를 적용해야 한다. 그러면 (48.)과 비교할 때 변환된 계수 $(G)$들의 합을 얻는다. $\rho=n$이면 첫 단계에서 과정 (55.)를 그대로 둔다. $c$가 수치 상수들을 뜻한다고 하고, 더 나아가 다음과 같이 줄여 쓰자. \srcnumdisplay[4.2em]{(57.)}{(\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,} 그러면 $\rho=n$인 경우에는 \srcnumdisplay[4.2em]{(58.)}{F=\sum c\Delta^\alpha(G),} 을 얻는 반면, $\rho<n$이면 오른쪽에는 $\alpha=0$인 항, 곧 $\sum c(G)$만 나타난다.

(58.)을 변환된 계수 $(f)$ (48.)에 적용하자. 편극 과정 $\Pi^\sigma$는 $\rho\geqq\sigma$인 모든 연산 (56.)과 교환할 수 있고, 변환된 계수의 편극은 다시 변환된 계수가 되므로 다음을 얻는다. \[
\begin{aligned}
 G={}&\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)\\
 ={}&\sum c\varphi
\end{aligned}
\] 따라서 (58.)로부터 다음이 따른다. \srcnumdisplay[4.2em]{(59.)}{(f)=\sum c\Delta^\alpha(\varphi)\qquad\text{(Mertens, 공식 23)).}} (59.)에서 $f$ 자체의 전개로 넘어가기 위해, 다시 변수 $p_\rho$를 $f$에 대응하는 차수 $m_1,\ldots m_{n-1}$을 가진 \NFolio{4}{145}형식 $H$ (52.)의 계수로 간주하고, $m=m_1+\cdots+m_{n-1}$이라 하자. 그러면 불변식의 정의에 따라 다음이 성립한다. \[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\] 열 $\xi$를 정확히 모두 소진하는 과정 $\nabla^m$을 적용하면 다음을 얻는다. \srcnumdisplay[4.2em]{(60.)}{f=\sum c\Phi,} 여기서 형식 $\Phi$는 $\varphi$와 $H$로부터 변수들에 관한 불변 미분 과정을 통해 유도되므로, 형식열 $\varphi$와 $H$의 연립불변식이다\srcfn{*)}{직접 이 결론을 내리는 대신 Mertens, §~7에서는 본질적으로 형식열 $H$를 만드는 데 목적을 둔 일련의 추가 미분 과정들을 도입하는데, 이는 우리의 정리 VI가 수행하는 일이다.}. 그런데 $\varphi$가 정규형이므로 형식열 $\varphi$는 형식 $\varphi$ 자체로 제한되고, 형식열 $H$는 가능한 모든 불변 변수 결합을 포함한다. 따라서 $\varphi$와 $H$의 연립불변식들은 1.에서 말한 의미의 $\varphi$의 편극들이다. 즉, (60.)은 $f$를 정규형들의 편극들에 따라 전개한 것이다. 이제 형식열 $f$의 임의의 형식 $\theta$에 대해서도 같은 전개를 증명해야 한다. $\Gamma$를 $(\theta)$로부터 (50.)에 의해 유도된 정규형들이라 하자. 그러면 다음이 성립한다. \srcnumdisplay[4.2em]{(61.)}{(\theta)=\sum c\Delta^\beta(\Gamma).} 형식 $\theta$는 각 변환된 계수에 대해 성립하는 다음 관계로 특징지어진다. \[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{(Mertens, 공식 9)).}
\] 그런데 $\Delta^\sigma$를 인자로 포함하는 $n$개의 열 $\xi$의 임의의 형식 $F$는 둘째 것인 $\nabla^\sigma\Pi F$도 포함하므로(Mertens, 공식 20)), 다음이 따른다. \[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{따라서}\qquad \Gamma=\sum c\varphi,
\] 그리고 (61.)로부터 (59.)에 대응하는 다음 관계를 얻는다. \[
 (\theta)=\sum c\Delta^\beta(\varphi),
\] 이 관계는 $\theta$에 \NFolio{4}{146}대해 정규형 $\varphi$의 편극들에 따른 전개 (60.)을 이끌어 낸다. 요약하면 다음을 얻는다.

\emph{정리 VII. 모든 형식열 $f$는 그와 동치인 정규형의 계로 바꿀 수 있다.}

\par\Needspace{5.8\baselineskip}\begin{center}
\emph{§~8. 축약 과정의 기본 축약으로의 환원.}
\end{center}\nopagebreak[4]
정리 VII에 이어 이제 §~7의 첫머리에서 언급한 축약 과정의 기본 축약으로의 환원을 수행한다. 이때(§~5 참조) 서로 동변인 두 열 $S^\rho,T^\rho$의 모든 축약을 “\emph{동변 축약}”이라 부르고, 특히 두 열 $S^\rho,T^\rho$의 결손 1인 동변 축약을 “\emph{유형 $\rho$의 기본 축약}”이라 부른다. 그러면 정리 VI를 보완하여 다음을 증명한다.

\emph{정리 VIII: 일반 축약 과정 (41.)은 $\rho=1,2,\ldots n-1$인 유형 $\rho$의 $(n-1)$개 기본 축약으로 합성할 수 있다. 다시 말해, 모든 불변 구성식을 생성하려면 $n-1$개의 기본 축약을 차례로 적용하는 것으로 충분하다.}

이원 영역에서는 축약 과정 (41.)이 가능한 유일한 기본 축약과 곧바로 일치한다. 삼원 영역에서는 내가 학위논문의 §~1에서(서론 참조) 정리 VIII을 증명하였다. 그곳에서는 (44.) 때문에 일반적인 동변 축약들이 여전히 기본 축약들과 동일하다. 주목할 점은 정리 VIII이 $n$개 변수에 대하여 기본 축약들로의 환원을 이루어 내며, 훨씬 약한 동변 축약들로의 환원에 그치지 않는다는 것이다. 증명은 원리상 삼원의 경우를 본뜬 것으로, 기호적 항등식들을 적용하여 가장 일반적인 축약들을 기본 축약들로부터 구성한다. 우리는 다음을 생성할 것이다.
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 결손 1의 임의의 축약을 결손 1의 동변 축약, 즉 기본 축약으로부터 생성한다(삼원의 경우의 대응물),
\item 결손 $\lambda$의 임의의 축약을 결손 $\lambda$의 동변 축약과 결손 1의 임의의 축약으로부터 생성한다,
\item 결손 $\lambda$의 동변 축약을 결손 $\lambda-1$의 동변 축약과 결손 1의 임의의 축약으로부터 생성한다.
\end{enumerate}
이때 \NFolio{4}{147}본질적으로 중요한 것은 정리 VII에 따라 축약하려는 두 형식 $S$와 $T$를 정규형으로 가정한다는 점이다. 따라서 (46.)에 따라 다음 관계들이 성립한다. \srcnumdisplay[4.2em]{\raisebox{-1.7ex}{(62.)}}{\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\geqq\sigma_2,\ \lambda=1,2,\ldots\sigma_2,n-\sigma_1)\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0.
&& (\tau_1\geqq\tau_2,\ \lambda=1,2,\ldots\tau_2,n-\tau_1)
\end{aligned}} 더 나아가 §~2의 끝부분에 따라 형식 $S$와 $T$가 모든 변수열에 관해 선형이라고 가정하면 충분하다. 즉, 구성되는 형식들은 다음 형식열에 속한다. \[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\] \emph{1) $\sigma>\tau$일 때 $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$를 유형 $\tau+\alpha$의 기본 축약들로부터 생성하기; $\alpha=0,1,\ldots\sigma-\tau$.} 유형 $\tau$의 기본 축약 \[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\] 에서 대입 \[
 w\sim T_{n-\tau}p_{\tau-1}
\] 을 통해 위 무게지수가 $\tau+1$인 세 열을 가진 형식열 $f$의 한 형식을 얻는다(§~1 참조). \srcnumdisplay[4.2em]{(63.)}{\pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.} (63.)에 유형 $\tau+1$의 기본 축약을 적용하면 다음을 얻는다. \[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\] 여기에서 (31.)과 대입 $q_{n-\tau-2}w=q'_{n-\tau-1}$을 통해 다음 값을 얻는다. \[
 \eps(q_{n-\tau-2}wS^{\tau+1})\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\] 합 기호 아래의 식은 (62.)에 따라 항등적으로 0이 된다. 따라서 다음 형식에 이른다. \[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\] 이는 (63.)에서 $\tau$를 $\tau+1$로 바꾸어 생기는 형식이다. 그러므로 이 과정을 $(\sigma-\tau)$번 반복하면 찾던 축약에 이른다. \[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\] 방금 수행한 과정을 다음 공식으로 간단히 나타낸다. \srcnumdisplay[4.2em]{(64.)}{T^\tau S^\tau,\quad S^{\tau+1},\quad S^{\tau+2},\ldots S^\sigma;} 여기서는 $S$의 정규형 성질만 사용되었고 $T$의 정규형 성질은 사용되지 않았음을 알 수 있다. (64.)와 쌍대인 과정은 $T$의 정규형 성질만 사용하여 역순으로 수행할 수 있다. 곧 다음 과정이다. \srcnumdisplay[4.2em]{(65.)}{S^\sigma T^\sigma,\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots T^\tau} 이는 \NFolio{4}{148}다음 관계들에 따른다. \begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{여기서 }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*} 끝으로 §~6의 끝부분에서 제시한 전체 무게의 감소와의 관련성을 지적해 두자. 그 값은 결손 1의 축약에서는 $2(1+(\sigma-\tau))$이고, 기본 축약에서는 $2\cdot1$이다. 따라서 기본 축약들로의 합성이 가능하기만 하다면, 위에서 수행한 것처럼 반드시 $\sigma-\tau+1$개의 기본 축약이 필요하다.

\emph{2) 일반 축약을 동변 축약과 기본 축약들로부터 생성하기.} 일반 축약 (41.)의 무게 감소는 $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$이다. 따라서 이를 결손 $\lambda$의 동변 축약(무게 감소 $2\lambda^2$)과, 결손이 1이고 무게지수의 차가 $\lambda-1$인 $\sigma-\tau$개의 축약(무게 감소 $2\{1+(\lambda-1)\}$)으로 분해할 가능성이 생긴다. $\lambda=1$인 경우 이 분해는 1)에서 제시한 분해와 일치한다. 이제 이 분해를 실제로 실현할 수 있음을 보이겠다.

결손 $\lambda$의 동변 축약 \[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\] 에서 대입 $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$을 통해 위 무게지수가 각각 $\tau+\lambda$와 $\tau+1$인 두 열을 가진 형식을 얻는다. \srcnumdisplay[4.2em]{(66.)}{\pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.} 더 낮은 무게지수 $\tau+1$을 가진 열은 정규형에 속한다. 따라서 (66.)에는 (65.)의 순서에 따라 $\lambda$개의 기본 축약으로 합성된 결손 1의 축약을 적용할 수 있다. \[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\] (31.)과 (62.)를 고려하면 이는 다음을 준다. \[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\] 즉, 1)에서 (63.)에 대해 그러했던 것과 마찬가지로 (66.)에서 $\tau$를 $\tau+1$로 바꾸어 \NFolio{4}{149}생기는 형식을 준다. 이 과정을 $(\sigma-\tau)$번 반복하면 찾던 축약에 이른다. \[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\] 이 전체 과정에서는 $S$의 정규형 성질만 사용되었다. $T$를 정규형으로 보면 순서가 완전히 뒤집힌 쌍대 과정에 이르며, 그 공식들은 다음과 같다. \begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{여기서 }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*} \emph{3) 결손 $\lambda-1$의 동변 축약과 기본 축약들로부터 결손 $\lambda$의 동변 축약을 생성하기.} 결손 $\lambda$의 동변 축약에서 무게 감소는 $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$이므로, 이를 결손 $\lambda-1$의 동변 축약과 $2\lambda-1$개의 기본 축약으로 분해할 가능성이 생긴다. 먼저 특별히 $n=2\lambda$로 놓으면 이 분해를 가장 쉽게 찾을 수 있다. 유일하게 가능한 결손 $\lambda$의 동변 축약은 $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$가 된다. 이 축약은 같은 열들의 결손 $\lambda-1$인 축약 $\pair{uS^\lambda}{T_\lambda x}$보다 열 $u$와 $x$를 하나씩 덜 포함한다. 역으로 결손 $\lambda$의 축약을, 열 $u$와 $x$를 소멸시키고(무게 감소 $2(n-1)=2(2\lambda-1)$) 동시에 새로운 기호열 $R^\lambda$를 생성하는 기본 축약들과 결손 $\lambda-1$의 동변 축약으로 합성한다. 이를 수행하는 가장 단순한 축약은 다음 결손 1의 축약이다. \[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\] 여기서 다음과 같이 놓았다. \[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\] 이 축약은 (65.)와 (64.)에 따라 다음 $2\lambda-1$개의 기본 축약으로 합성된다. \srcnumdisplay[4.2em]{(67.)}{T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.} 결손 $\lambda-1$의 축약을 적용하면 (21.)과 (62.)를 고려하여 다음을 얻는다. \[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}=\eps\pair{S^\lambda}{T_\lambda}.
\] 이제 두 열 $S^\rho,T^\rho$와 임의의 $n$에 관한 일반적인 경우는 특수한 경우로부터 직접 옮길 수 있다. (67.) 대신 다음 $2\lambda-1$개의 기본 축약이 들어간다. \srcnumdisplay[4.2em]{(68.)}{T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.} 축약들의 \NFolio{4}{150}전반부는 다음 형식을 준다. \[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\] 여기에 대입 \[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\] 을 하고 축약들의 후반부를 적용하면 다음 형식이 생긴다. \[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\] 다음과 같이 대입하면 \[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\] 결손 $\lambda-1$의 동변 축약에 의해 다음을 얻는다. \srcnumdisplay[4.2em]{(69.)}{\pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.} 이것이 찾던 결손 $\lambda$의 축약임을 보이자. 다음과 같이 대입하고 \[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\] $y$를 풀어 놓으면 다음을 얻는다는 점을 고려하면 \[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0
\] (20.)에 따라 (69.)의 값은 다음과 같다. \[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\] 그런데 이 축약은 유형 (43.)이므로 다음과 동치이다. \[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{여기서 }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\] 여기서 $R_\lambda$는 이미 원하는 최종형을 갖고 있으며, 이 식은 특수한 경우의 형식 $\pair{sT^\lambda}{S_\lambda x}$에 대응한다. 이제 $w$와 $R_\lambda$를 풀어 놓으면 다음을 얻는다는 점을 고려하자. \[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\] 그러면 (21.)에 따라 다음 값을 얻는다. \[\begin{gathered}
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \\ \text{는 다음과 동치:}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\end{gathered}\] 이 전체 과정에서는 $S$의 정규형 성질만 사용되었고 $T$의 정규형 성질은 사용되지 않았다. 따라서 (69.)를 생성하기 위한 결손 $\lambda-1$의 동변 축약은 $2\lambda-3$개의 기본 축약과 결손 $\lambda-2$의 동변 축약으로 바꿀 수 있고, 이 후자의 축약도 다시 기본 축약들로 분해할 수 있으며, 이와 같이 계속할 수 있다. 마찬가지로 $T$의 정규형 성질을 사용하고 쌍대적 과정, 즉 다음 기본 축약들을 적용하면 생성이 이루어진다. \[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\] \NFolio{4}{151}그리고 (69.)와 쌍대적인 축약을 적용한다. 그러면 앞의 축약과 동치인 다음 축약이 생긴다. \[
 \pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\]

2)에서 얻은 분해를 덧붙이면 실제로 \emph{가장 일반적인 축약들을 기본 축약들로부터 생성하는 방법}을 얻는다. 이제 이 생성 방법이 순서의 교환을 제외하면 \emph{유일함}을 증명해야 한다. 즉, 각 축약에는 $\rho=1,2,\ldots n-1$인 유형 $\rho$의 기본 축약 수 $\alpha_\rho$가 오직 하나만 대응함을 보여야 한다.

$m_\rho$를 출발 형식 $f$의 변수열 $p_\rho$에 관한 차수, $l_\rho$를 축약으로 생긴 형식의 차수라 하자. 유형 $\rho$의 각 기본 축약은 차수 $m_{\rho-1},m_\rho,m_{\rho+1}$을 각각 $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$로 바꾼다. 따라서 $\alpha$들은 다음 방정식계를 만족한다. \srcnumdisplay[4.2em]{(70.)}{m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1)} 여기서 $\alpha_0$, $\alpha_n=0$로 놓아야 하며, 이 방정식계의 행렬식은 값 $n$을 갖는다\srcfn{*)}{$\Delta_n$이 $n$행 행렬식을 나타내면 다음 점화식이 성립한다: $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$; 즉 $\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$이다. 왜냐하면 $\Delta_2=3$, $\Delta_1=2$이기 때문이다.}. 따라서 $\alpha$들은 유일하게 결정되며, 정리 VIII에 따라 양의 정수로 결정된다. 이로부터 차 $m_\rho-l_\rho$에 대한 조건들이 생긴다.

이 절의 결과들은 \emph{관계 (62.)에 의거하여} 성립한다. 그러나 관계 (62.)가 성립하지 않는 경우에는 최종식들이 시작식들과 동치인 것이 아니다. 실제로 §~6에서 제시한 동치의 정의는 다음과 같이도 표현할 수 있다\srcfn{**)}{이에 대해서는 다음 절 끝의 고찰을 참조하라.}: “두 형식이 더 높은 축약의 형식들, 즉 더 큰 무게 감소를 보이는 형식들만큼 서로 다를 때, 그리고 오직 그때에만 두 형식은 동치이다.” 이 더 큰 무게 감소는 축약에 들어가는 두 열 $q_{n-\sigma-\lambda},p_{\tau-\lambda}$가 실제로 변수열일 때에는 언제나 일어난다. 이는 (41.), (42.), 이 절에서 동치인 것으로 나타나는 축약들, 그리고 정리 VII의 동치인 형식들의 경우에도 그러했다. 그러나 이 열들이 기호열들로부터 대입을 통해 유도되었을 때에는 그러한 무게 감소가 일어날 필요가 없다. 관계 (62.)에 의거하여 서로 표현할 수 있었던 이 절의 형식들이 바로 그러한 경우였다. 0이 되는 형식들 \NFolio{4}{152}가운데 일부는 오히려 더 큰 전체 무게를 가짐을 쉽게 알 수 있다.

\begin{center}
\emph{§~9. 형식열. 환원정리}\srcfn{*)}{삼원 영역에서의 대응하는 고찰을 참조하라. 학위논문 §§~1--3.}.
\end{center}
§~6(끝)에서 도입한 \emph{형식열}을 이제 조금 더 엄밀하게 다음과 같이 정의한다. 즉 “주어진 출발형식의 계수에 관해 선형인 불변 구성식 전체, 다시 말해 출발형식을 자기 자신에 대해 축약하여 생긴 형식 전체를 \emph{더 높은 형식에 따른 순서로 배열한 것}”이다.

더 높은 형식을 설명하기 위해, 정리 VII에 따라 출발형식이 두 정규형의 곱 $S\cdot T$로 주어졌다고 하자. 그러면 자기 자신에 대한 더 높은 차수의 축약으로 생긴 형식을 \emph{더 높은 형식}이라 부르고, 자기축약의 차수가 같은 형식들 가운데서는 특별히 정규화한 형식을 그렇게 부른다. 더 정확히 말하면, 형식 $A$가 유형 $\rho$의 기본 축약 $\alpha_\rho$개로, 형식 $B$가 그와 같은 기본 축약 $\beta_\rho$개로 생겼다고 하자. 다음 경우에 $B$는 $A$보다 더 높다.
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item 부등식계 $\beta_\rho\geqq\alpha_\rho$, $\rho=1,2,\ldots n-1$에서 적어도 하나의 $\rho$에 대해 엄격한 부등호가 성립하는 경우\srcfn{**)}{이 부등식계에서 일부에는 부호 $>$가, 일부에는 부호 $<$가 성립하면 두 형식은 서로 비교할 수 없다. 한 형식이 다른 형식에서 축약으로 생긴 경우에는 언제나 양의 기본 축약 값계가 대응하므로, 이 경우에는 $\beta_\rho-\alpha_\rho$가 양수이거나 0이어야 하기 때문이다.};
\item 모든 $\rho$에 대해 등호가 성립하지만 하나의 행렬곱으로 묶인 기호열의 수가 더 적은 경우. 이러한 정규화는 §~8의 환원 때문에 필요함을 알 수 있다. 예를 들어 이에 따라 $\pair{S^{n-1}}{T_{n-1}}$은 $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$보다 더 높아진다.
\item 모든 $\rho$에 대해 등호가 성립하고 하나의 행렬곱으로 묶인 기호열의 수마저 같을 때에는, 그 자체로는 임의적이지만 한 번 정한 뒤에는 계속 유지하는 정규화에 의해 $B$를 $A$보다 더 높게 정한다. 하나의 값계 $\alpha$에 속하는 형식의 수는 유한하므로 이러한 정규화는 언제나 가능하다. 예를 들어 한 형식 $S$를 우선시하는 방식(기호열 $S$의 수가 더 많음, 열 $S$의 위쪽 무게지수 합이 더 큼 등)으로 이를 이룰 수 있다.
\end{enumerate}
형식열은 격자점들로 이루어진 $(n-1)$차원 다양체로 배열되어 있다고 생각하는 것이 편리하다. 이때 $n-1$개의 방향은 \NFolio{4}{153}$n-1$개의 기본 축약에 대응한다. 그러면 각각의 형식에는 하나의 값계 $\alpha$, 곧 하나의 양의 정수 격자점이 유일하게 대응하고, 하나의 값계 $\alpha$에 속하는 여러 형식의 순서는 위의 정규화로 유일하게 정해진다. 형식열의 임의의 한 형식은 새로운 형식열의 출발형식이 되며, 이 새 형식열은 전체 형식열 안에 한 부분으로 포함된다. 더 정확히는 새 출발형식에서 시작하여 $n-1$개의 양의 방향으로 나아가 얻는 형식들의 부분으로 포함된다.

정리 VIII과 급수 전개의 일반 이론에 따라 이제 형식열에는 이원 및 삼원 영역의 환원정리들이 그대로 성립한다(학위논문 §~3 참조). 그 가운데 주정리를 간단히 유도하기에 앞서 다음 정의를 둔다.

“주어진 형식계에서 어떤 유한 개의 형식들이 하나의 법으로 묶여 있다고 하자. 불변식을 인수로 갖는 형식들을 통해, 또는 ‘더 높은 형식들’을 통해 표현할 수 있는 형식을 \emph{환원 가능}이라 부른다. 여기서 더 높은 형식들이란 그 형식이 속하는 전체 형식열의 더 높은 형식들, 또는 그 법의 기호들을 더 높은 차수로 포함하는 형식들을 뜻한다. 환원 가능한 형식열을 \emph{환원자}라 부른다.” 그러면 다음이 성립한다.

\emph{정리 IX: 한 형식열의 출발형식이 어떤 환원자와의 축약으로 생겼기 때문에 환원 가능하다면, 이 출발형식에서 생기는 형식열 전체가 환원 가능하다.}

증명을 위해, 형식 $f$와 또 다른 형식 $g$를 축약하여 생긴 형식 $h$는 (45.)에 의해 서로 동변인 여러 변수열 $p_\rho,p'_\rho$를 포함하는 형식 $f$로 볼 수 있음을 생각하자. 급수 전개의 일반 이론에 따르면 이러한 형식들은, 서로 동변인 변수열 $p_\rho,p'_\rho$ 두 개씩에 급수 전개를 차례로 적용함으로써 $f$의 \NFolio{4}{154}기본 공변식들의 편극으로 나타낼 수 있다. 이때 (38.)에 따라 나타나는 기본 공변식들은 동변 축약으로 생성된 형식들이다. 그러나 급수 전개를 적용하는 순서는 여전히 임의적이므로, 특히 기본 축약들로부터 일반 축약을 생성하는 순서에 대응하는 순서를 택할 수 있다. 그러면 생기는 기본 공변식계는 형식열 $f$와 동일해지며, 결손이 더 높은 동변 축약으로 생긴 형식들은 기본 축약으로 생긴 형식들 속에 배열된다. 한편 급수 전개를 임의의 순서로 적용하여도 형식열 $f$의 편극들에 도달하며, 그 순서에는 두 번째 기본 공변식계가 대응한다고 하자. 실제로 형식열은 불변 구성식 전체를 소진하므로, 두 번째 계의 각 형식은 형식열의 편극들, 그중에서도 무게 감소가 같거나 더 큰 형식들의 편극들을 통해 선형으로 표현될 수 있다. 마지막 진술은 다음 사실에서 따른다. 곧 편극들은(§~7 참조) 형식 $h$에 대응하는 차수들을 가진 형식열 $H$ (52.)와 형식열 $f$의 연립불변식으로 볼 수 있다. $H$를 자기 자신에 대해 축약할 때마다 하나의 무게 감소가 대응하며, 이 감소는 치환 (11.)을 시행한 뒤 기호열로, 따라서 $f$의 형식들로 옮겨간다\srcfn{*)}{이 고찰은 동치 개념의 두 번째 표현(§~8 끝)의 바탕이기도 하다. 서로 다른 기본 공변식계에 관한 더 자세한 논의는 삼원 영역에 관한 Study, 앞의 글, II. §~7, 정리 7)과 8)에 있다. 우리의 정리 VII에 따라 같은 논의가 $n$개 변수에도 성립한다.}.

형식열 $h$의 임의의 형식은 $h$를 자기 자신에 대해 축약하여 생긴다. 다시 말해 한편으로는 $g$와 $f$의 더 높은 축약을 통해, 다른 한편으로는 $f$ 또는 $g$를 자기 자신에 대해 축약하여 생긴다. 두 경우 모두 급수 전개는 출발형식 $h$에 관해 위에서 보인 것과 마찬가지로 형식열 $f$의 편극들로 이끈다. 특히 $f$가 환원자라면 환원자의 편극들에 따른 전개가 얻어지므로, 형식열 $h$는 환원 가능하다.

완전 형식계의 환원에 이 정리를 적용하는 방법은 이원 및 삼원 영역에서와 마찬가지로 얻어진다.

\PaperStart{5}{1913}{유리함수체}\NFolio{5}{316}
\setcounter{footnote}{0}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}
{\Large\bfseries 5. 유리함수체\srcfn{1)}{1913년 빈 자연과학자대회에서 행한 강연.}}\par
\vspace{1.2em}
에미 뇌터 (에를랑겐)\par
\medskip
J.~Ber. d. DMV 22 (1913), 316--319쪽
\end{center}

\vspace{2em}

다음 문제들은 원래 E.~Fischer와 나눈 대화에서 비롯되었다. 다만 이 문제들 가운데 몇 가지는 부정원이 \emph{하나}인 특수한 경우에 대하여, 그것도 계수영역에는 더 일반적인 가정을 두고, 이미 E.~Steinitz가 제기하고 해결하였다.\srcfn{2)}{E.~Steinitz: Algebraische Theorie der Körper (특히 §~24). Crelles Journal 137. 1910.}

“\emph{유리함수체}”란, 주어진 수체의 계수를 갖는 $n$개 부정원의 유리함수들을 원소로 하는 체를 뜻한다. 여기서 그 수체는 특히 모든 복소수를 포함하도록 택할 수도 있다. 이러한 체의 예로는 $n$개 변수의 대칭함수체가 있다. 더 일반적으로는 어떤 군의 치환들을 허용하는 $n$개 부정원의 유리함수 전체, 곧 Lagrange 종영역이 있으며, 그 밖에 불변식체가 있다.

앞에서 처음 말한 두 체와 마지막 체 사이에는 특징적인 차이가 있다. 앞의 체들은 \emph{$n$개의 대수적으로 독립인 함수}, 곧 기본대칭함수들을 포함하는 반면, 대수적으로 독립인 불변식의 수는 언제나 부정원의 수보다 작다. 따라서 부정원 몇 개를 수로 치환함으로써 일반적으로 이러한 둘째 종류의 체를 첫째 종류의 체와 일대일로 대응시킬 수 있다는 사실이 중요하다. 그러므로 이하에서는 \emph{첫째 종류의 체}, 즉 \emph{$n$개의 대수적으로 독립인 함수를 갖는 체}로 논의를 한정하겠다. 그러면 그 대응에 의해 결과들은 일반적으로 성립한다.

문제들은 \emph{유리기저, 최소기저, 정기저}라는 세 가지 기본개념을 중심으로 묶인다.

\textbf{1.} \protect\Example{84}“\emph{유리기저}”란 체의 유한개의 함수로 이루어진 집합으로서, 체의 모든 함수를 이 유한개의 함수의 \emph{유리적 결합}으로 나타낼 수 있고 그 계수는 주어진 계수영역에 속하는 것을 뜻한다. 간단한 고찰을 통해 모든 유리함수체에 유리기저가 존재함을 보일 수 있다. 부정원이 \emph{하나}인 경우에는 이러한 고찰이 E.~Steinitz, 앞의 글에도 나온다. 예를 들어 Lagrange의 \NFolio{5}{317}정리에 따르면 기본대칭함수들과 그 군에 속하는 하나의 함수가 앞에서 언급한 Lagrange 종영역의 유리기저를 이룬다.

\textbf{2.} 첫째 종류의 체에서 모든 유리기저는 \emph{적어도} $n$개의 함수를 포함해야 한다. \emph{정확히} $n$개의 함수를 포함하면 그 함수들은 대수적으로 독립이어야 하며, 나는 그러한 기저를 “\emph{최소기저}”라 부른다. 최소기저의 존재 문제는 Lüroth, Castelnuovo 및 Enriques의 정리들을 통해 부분적으로 답할 수 있다.\srcfn{1)}{J.~Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9. 1875. --- G.~Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44. 1893. --- F.~Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. 제21권. 1912년 1월 21일.} 이에 따르면 부정원이 \emph{하나}인 체에는 언제나 최소기저가 존재한다. 그것은 일차분수변환을 제외하면 유일하게 정해지는 그 체의 Lüroth 함수이다(Steinitz §~24 참조). 부정원이 두 개인 체에서는 계수영역의 대수적 확대를 허용할 때 언제나, 그리고 일반적으로는 그때에만 최소기저가 존재한다. 반면 부정원이 세 개 이상인 경우에는 일반적으로 최소기저가 전혀 존재하지 않는다. 최소기저를 갖는 특수한 체들을 특징짓는 일은 아직 시도되지 않았다.

나는 이제 Lagrange 종영역의 최소기저 문제를 더 추적하였다. 여기에서 이 문제는 다음과 같은 의미를 얻는다. “\emph{군 $G$에 속하는 Lagrange 종영역이 최소기저를 가지면, 지정된 군 $G$를 갖는 방정식의} \textbf{전체}\emph{를 유리적 매개변수표현으로 구성할 수 있으며, 그것도 최소기저의 계수영역을 포함하는 모든 수체에 대하여 그러하다} --- \emph{따라서 이 계수영역이 유리수체이면 특히 임의의 모든 수체에 대하여 그러하다.}”

가장 간단한 예는 대칭군이다. 여기에서는 기본대칭함수들이 유리수 계수를 갖는 최소기저를 이룬다. 이로부터 매개변수표현으로서 부정원을 계수로 하는 방정식을 곧바로 얻는다. 이 방정식에서 출발하여 각 수체에 대하여 임의로 많은 아펙트 없는 방정식으로 어떻게 넘어가는지는 Hilbert의 기약성 정리가 보여 준다.

이제 Lüroth와 Castelnuovo의 정리들로부터 3차 및 4차 방정식에 나타나는 모든 군에 대하여 최소기저가 존재한다는 사실이 직접 \NFolio{5}{318}따라온다. 더 나아가 이 최소기저는 유리수 계수를 갖는다는 것도 드러난다. 따라서 \emph{임의의 수체마다 지정된 군을 갖는 3차 및 4차 방정식 전체를 유리적으로 구성할 수 있다}. 순환군과 이면체군에 대해서는 $n$차 단위근의 체를 계수영역으로 갖는 최소기저가 존재하며, 몇몇 다른 메타순환군에 대해서도 마찬가지이다. 최소기저가 어떤 군들을 특징짓는 성질인지 여부는 미결로 남겨 두어야 한다.

\textbf{3.} 마지막 기저개념에 이르기 위하여, 체에 들어 있는 모든 다항식의 집합을 생각한다. \protect\Example{47}“\emph{정기저}”란 이 다항식들 가운데 유한개로 이루어진 집합으로서, 체의 모든 다항식을 이 유한개의 \emph{다항식적 결합}으로 나타낼 수 있고 그 계수는 주어진 계수영역에 속하는 것을 뜻한다. 정기저의 존재 문제는, 예를 들어 불변식계의 유한성을 특수한 경우로 포함하며, Hilbert가 자신의 “Mathematische Probleme”\srcfn{1)}{D.~Hilbert: Mathematische Probleme. 1900년 파리 강연, 문제 14. Göttinger Nachr. 1900.}에서 상대적으로 정수적인 함수의 문제라는 조금 다른 형태로 제기하였다.

현재로서는 정기저가 존재하는 체의 한 부류만을 제시할 수 있다. 즉 그 체가 \emph{$n$개의 다항식으로 이루어진 한 계를 포함하고, 이 다항식들의 최고차항들의 동차 종결식이 0이 아니면, 정기저가 존재한다. 이 기저는 다음 선형형식에 대하여 그 체에서 기약인 방정식의 모든} $u$\emph{에 관한 계수들로 주어진다}: \[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\] \srcfntext{2)}{부정원이 \emph{하나}인 경우, 이 기약방정식은 Lüroth 정리를 증명하기 위한 E.~Steinitz의 논의에 나온다.} 특히 종결식의 값이 계수영역의 \emph{단위원}과 같으면 표현의 \emph{정수성}도 보장된다. 이 체의 부류에 속하는 한 예는 Lagrange 종영역이다. 기본대칭함수들의 종결식 값이 $\pm 1$이기 때문이다. 또 다른 예는 정수성은 없지만, 대수적으로 독립인 다항식을 단 \emph{하나}만 포함하는 모든 체이다. 이때 정기저는 모든 다항식을 포함하는 가장 작은 부분체의 Lüroth 함수와 동일하다. 이와 같이 $n$개 변수의 이차형식에 대한 모든 다항 사영불변식은 판별식의 다항함수라는 것이 알려져 있다.

위의 조건은 정기저가 존재하기 \NFolio{5}{319}위한 충분조건일 뿐, 결코 필요조건은 아니다. 임의의 $n$개 다항식의 종결식이 0이면서도 저 기약방정식의 계수들이 주는 정기저를 갖는 체를 쉽게 구성할 수 있다. 따라서 가장 일반적인 경우에도 혹시 저 방정식의 계수들이 정기저를 주는가라는 문제가 생긴다.

\PaperStart{6}{1915}{유리함수의 체와 계}\NFolio{6}{161}

\begin{center}
{\Large\bfseries 6. 유리함수의 체와 계}\par
\vspace{0.6em}
에미 뇌터 (에를랑겐)\par
\vspace{1.2em}
Math. Ann. 76 (1915), 161--196쪽
\end{center}

\vspace{2em}

이 논문은 임의의 유리함수계와 다항함수계에서의 기저 문제를 다룬다. 그런데 여기에 적용되는 체론의 방법에 따르면, 유리 함수들로 이루어진 \protect\Example{85}체 --- 유리함수체\srcfn{*)}{빈 자연과학자대회 때 발표한 예비보고를 참조하라: Rationale Funktionenkörper --- Jahresber. d. D.~Math.-Ver. 22 (1913) ---; 여기에는 문제 설정과 함수체에 관한 결과의 개요가 제시되어 있다.} --- 에서 이 문제들을 해결하는 일이 본질을 이루며, 그 결과를 임의의 계로 일반화하는 일은 그 따름으로 얻어진다.

일반적인 계의 기저 문제 가운데 지금까지 알려진 것은 Hilbert 정리(Math. Ann. 36)가 보장하는 가군 기저의 존재뿐이다. 이하에서는 유리적 표현가능성의 문제가 임의의 모든 계에 대한 유리기저의 존재와 함께 완전히 해결되며(§~7), 체의 유리기저는 이미 §~4에서 얻어진다. 이 유리기저의 존재 덕분에 처음부터 끝까지 추상적으로 정의된 체나 계에서 출발할 수 있고, 그리하여 계 자체가 아니라 오직 유리기저의 특수한 선택 때문에 생기는 어려움, 예컨대 특수한 분모나 기저함수들의 기본점이 나타나는 일을 피할 수 있다.

체에 대해서는 더 나아가 최소기저, 즉 대수적으로 독립인 함수들로 이루어진 유리기저의 문제도 다룬다(§~6). 체론의 방법은 또한 특별히 구별되는 유리기저인 인볼루션기저\srcfn{**)}{이 명칭은 유리함수체가 기하학적 해석에서 선형공간의 가장 일반적인 인볼루션을 나타내기 때문에 택하였다.}(§~5)로 이끈다. 이 기저는 특히 다항식들로 이루어진 정역에서 본질적인 역할을 한다(§~8). 여기서 이 기저는 고정된 분모를 갖는 표현을 주는데, 그 분모는 정역이 정하는 한 함수의 거듭제곱이다. 이러한 표현은 가령 불변식의 전형표현이라는 특수한 경우에 알려져 있다.

이제 유리적 표현 가능성으로부터 다항식적 표현 가능성, 즉 좁은 의미의 유한성 문제에 대하여 가능한 한 폭넓은 결론을 이끌어 낸다.

지금까지 알려진 유한성 정리들은 모두 다음 사실에 근거한다. 곧 가군 기저에 관한 Hilbert 정리는 \[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\] \NFolio{6}{162}라는 표현이 \[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k
\] 라는 또 하나의 표현을 수반하고, 여기서 $B_i$가 그 계에 속하며 $F$보다 낮은 차수를 갖는 모든 계에 대하여 유한성을 보장한다.

이에 반해 유리기저 정리와 체론의 방법을 이용하면 전혀 다른 종류의 가정 아래에서도 유한성을 결론지을 수 있다.

그리하여 Hilbert의 한 문제(Math. Probleme 14)에 대한 부분적인 답으로서, 유한 정역이며 앞서 말한 인볼루션기저가 그 \protect\Example{50}정기저를 이루는 상대적으로 정수적인 함수들의 한 부류(제1종 상대정수적 영역)를 얻게 된다(§~10). 대수적 정수인 양들의 기본계에 관한 Kronecker 정리에 대한 Hilbert의 증명(Volle Invariantensysteme, §~2; Math. Ann. 42)과 유사하게, 더 나아가 다항식으로 이루어진 모든 정칙계 --- 즉 기본점이 없는 계로 사상할 수 있는 모든 계 --- 가 정기저를 가짐을 보일 수 있다(§~12). 한편 정기저가 없는 비정칙계도 쉽게 제시할 수 있다. 이 사실의 간단한 예로 다음 정리를 들 수 있다. “한 부정원에 관한 무한히 많은 다항식으로 이루어진 임의의 계에는 유한개의 다항식이 존재하여, 그 계의 모든 다항식을 이 유한개에 대한 다항식 결합으로 나타낼 수 있다.” 더 많은 예는 §~13에 있다.

끝으로 마지막 절들(§§~14 및 15)은 정수계수성에 관하여 기저정리들을 강화한다.

이 연구의 본질적인 보조수단은 §~3의 전이 원리이다. 이에 따르면 여기에서 제기한 모든 기저 문제는 부정원의 수와 그 계의 대수적으로 \protect\Example{105}독립인 함수의 수가 \protect\Example{3}일치하는 계들에 대해서만 고찰하면 충분하다.

본 연구의 계기는 E.~Fischer와 나눈 대화, 특히 그가 Lagrange 종영역의 최소기저에 관하여 제기한 질문이었다. 그와 관련된 연구는 지정된 군을 갖는 방정식의 구성으로 이어졌으며(앞에서 인용한 보고 “Rationale Funktionenkörper”의 제2부를 참조하라), 추후 발표로 남겨 둔다.

본 논문이 최초의 보고에 비해 갖는 본질적인 확장은, \NFolio{6}{163}그곳에서는 체나 특수한 정역에 대해서만 진술되었던 기저정리들을 임의의 계로 옮겼다는 데 있다. 이러한 이행은 임의의 계를 포함하는 최소체라는 개념, 곧 정역의 분수체를 일반화한 개념에 힘입어 간단하게 이루어진다(§~7). 체의 유리기저가 알려진 뒤 K.~Hentzelt가 Hilbert의 가군 기저를 거치는 우회로를 통해 임의의 계에도 유리기저가 존재함을 증명할 수 있었던 사실이 이 개념을 세우도록 나를 이끌었다. 또한 내가 정역에 적용한 추론들이 동일한 전제를 만족하는 임의의 계에도 유효하다는 K.~Hentzelt의 지적은 정칙계의 정기저에 관한 정리로도 나를 이끌었다. 그 밖의 몇 가지 개별적인 작은 지적 역시 Hentzelt에게 빚지고 있다.

끝으로, 부정원이 하나인 경우 체의 유리기저와 최소기저가 E.~Steinitz의 “Algebraische Theorie der Körper”, §~24 (Crelles Journ. 137)에 나와 있음을 언급해 둔다. 다만 그곳에서는 계수영역을 가장 일반적인 의미의 체로 가정한다. 여기에서 제시한 정리들이 이러한 더 일반적인 전제 아래 어디까지 유지되는지는 이하에서 다루지 않는다. 어쨌든 증명에는 수정이 필요하다. 예컨대 표수 $p$인 체에서는 함수행렬식 이론에서 가져온 보조수단부터 이미 쓸 수 없기 때문이다.

\section*{§~1. 체 $\Kfield_{n\rho}$와 계 $\Ssys_{n\rho}$.}

이하에서는 $n$개 부정원의 유리함수계, 특히 유리함수체를 고찰한다.

$f(x_1\cdots x_n)$, $g(x_1\cdots x_n)$, \ldots{} 또는 줄여서 $f(x)$, $g(x)$, \ldots{} 로 적은 것은 언제나 $x_1\cdots x_n$의 유리함수를 뜻한다. 이 함수들은 기약표현 --- 즉 분자와 분모가 서로소인 표현 --- \protect\Example{33}으로 주어진다고 가정한다. 다항함수(다항식)는 대문자 $F(x)$, $G(x)$, \ldots{} 로 표시한다. 계수영역 $\Omega$는 어떤 수체로 가정하며, 따라서 특히 모든 복소수를 포함할 수도 있다. $\Omega$에는 또한 유한개의 매개변수가 들어 있을 수도 있다.

$\Omega$의 \NFolio{6}{164}원소들, 즉 모든 0차 함수는 언제나 그 계에 속하는 것으로 간주한다.

이러한 약정 아래 유리함수들로 이루어진 체 --- 유리함수체 --- 를 추상적으로 정의할 수 있다.

\emph{정의 I: 유리함수계가 다음 조건들을 \protect\Example{62}만족할 때 이를 체라 한다:}
\begin{enumerate}
\item \emph{그 계가 $f(x)$를 포함하면, $\Omega$의 모든 원소 $c$에 대하여 $c\cdot f(x)$도 포함한다.}
\item \emph{그 계가 $f(x)$와 $g(x)$를 포함하면 언제나 $f(x)+g(x)$, $f(x)\cdot g(x)$도 포함하며, $g(x)\ne0$일 때에는 몫 $f(x):g(x)$도 포함한다.}\srcfn{*)}{$f(x)$와 $g(x)$는 0차일 수도, 즉 $\Omega$의 원소일 수도 있다.}
\end{enumerate}
특수한 체란 $\Omega$에 유리함수 유한개 \[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\] 를 첨가하여 생기는 체를 말하며, 이를 \[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{또는}\quad
  \Omega(f_1\cdots f_k)
\] 로 표시한다.\srcfn{**)}{이 “특수한 체들”로 이미 모든 체가 망라된다는 사실은 §~4에서 도출된다.} 이 특수한 체들 가운데에는 $\Omega$에 $x_1\cdots x_n$을 첨가하여 생기는 체 \[
  \Omega(x_1\cdots x_n)
\] 도 언급해 둔다. 이 체는 $\Omega$의 계수를 갖는 $x_1\cdots x_n$의 모든 유리함수 전체와 동일하다.

이제 (E.~Steinitz를 따라) 중간체의 개념도 도입한다:
\begin{quote}
“체 $\Mfield$는, $\mathfrak{L}_1$을 포함하고 $\mathfrak{L}_2$에 포함될 때, $\mathfrak{L}_1$과 $\mathfrak{L}_2$ 사이에 놓인다”;
\end{quote}
그러면 정의 I은 다음과 같이도 표현할 수 있다:

$n$개 부정원의 유리함수체는 $\Omega$와 $\Omega(x_1\cdots x_n)$의 중간체로서, 그 체의 적어도 하나의 함수가 이 $n$개의 부정원을 모두 실질적으로 포함한다.

부정원의 수 외에 유리함수계에는 또 하나의 특성수, 곧 대수적으로 독립인 함수의 수 또는 대수적 랭크가 있으며, 이는 다음 정의로 주어진다.

\emph{정의 II: 유리함수계에서 대수적으로 독립인 $\rho$개의 함수를 제시할 수 있지만, 그 계에서 택한 임의의 $(\rho+1)$개 함수는 대수적으로 종속일 때, 그 계는 대수적 랭크 $\rho$를 갖는다.}\srcfn{***)}{$\rho$개의 함수 $f_1(x)\cdots f_\rho(x)$는 모든 관계 \[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad x_1\cdots x_n\text{에 관하여 항등적으로}
\] 로부터 다음이 따라 나올 때 대수적으로 독립이라 한다. \[
F(\lambda_1\cdots \lambda_\rho)=0\quad\lambda_1\cdots \lambda_\rho\text{에 관하여 항등적으로}.
\] 반대의 경우에는 이 함수들을 대수적으로 종속이라 한다.}

$n$개의 부정원에 관한 (유한개 또는 \NFolio{6}{165}무한개의) 유리함수로 이루어지고 대수적 랭크가 $\rho$인 계는 이중 첨자를 사용하여 \[
  \Ssys_{n\rho}
\] 로 나타내기로 한다. 특히 \[
  \Kfield_{n\rho}
\] 는 $n$개의 부정원에 관한 대수적 랭크 $\rho$의 체를 뜻한다. 다음 부등식이 성립한다. \[
  1\leq \rho\leq n.
\]

체 $\Kfield_{nn}$과 $\Kfield_{n\rho}$의 몇 가지 예를 더 제시한다.

1. 체 $\Kfield_{nn}$은 Lagrange 종영역이며, 이는 다음과 같이 정의할 수 있다.
\begin{quote}
“$x_1\cdots x_n$의 유리함수(및 다항함수) 가운데 $x_1\cdots x_n$의 한 순열군 $G$의 순열들을 허용하는 함수 전체.”
\end{quote}
이 체들은 항상 대칭함수체를 포함하며, 따라서 대수적으로 독립인 $n$개의 기본대칭함수도 포함한다.

2. 체 $\Kfield_{n\rho}$의 예로는 하나 또는 여러 기본형식의 유리불변식(및 다항불변식) 전체로 이루어진 사영불변식체가 있다.\srcfn{*)}{행렬식이 $1$인 변환만을 고려하는 편이 적절하다. 그러면 임의로 많은 불변식의 모든 유리결합은 다시 그 변환을 허용하며, 실제로 체를 얻게 된다. 동차인 등중 불변식만 따로 취하면 체를 이루지 않지만, 계 $\Ssys_{n\rho}$는 이룬다.} 대수적으로 독립인 불변식의 수는 언제나 계수의 수보다 작으므로 $\rho<n$이다.

사영군의 부분군에 대한 불변식체에도 같은 사실이 성립한다.

\section*{§~2. 대수적으로 종속인 함수들에 관한 보조정리.}

이 절의 보조정리에 의해 §~3에서 한 계의 대수적 랭크가 진정한 특성수임이 드러날 것이다. 즉 이 보조정리는, $\rho$개의 대수적으로 독립인 함수가 대수적으로 독립인 채로 남도록 몇몇 부정원에 잇따라 수치를 특수화할 때, 이 $\rho$개 함수에 대수적으로 종속인 임의의 함수가 항등적으로 영이 되거나 부정형이 되는 일이 없음을 보여 준다.

그러므로 계 \[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\] 가 대수적 랭크 $\rho$ --- 여기서 $\rho<n$ --- 를 갖고, $h(x)$가 함수들 (1)에 \NFolio{6}{166}대수적으로 종속인 유리함수라고 하자. 알려진 정리들에 따르면 (1)의 함수행렬의 랭크는 $\rho$이다. 따라서 부정원들은 다음이 성립하도록 번호가 매겨져 있다고 하자: \[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\] 여기서 잘 알려진 바와 같이 $G(x)$는 함수들 (1)의 공통분모를 뜻한다.

\emph{이제 수 $a$를 곱 $G(x)\cdot\Gamma(x)$가 $(x_i-a)$로 나누어떨어지지 않도록 택하자}. 여기서 $i$는 $\rho+1,\rho+2,\ldots,n$ 가운데 하나를 뜻한다. 그러면 $x_i=a$일 때 함수들 (1)의 공통분모는 0이 될 수 없고, $\rho$개의 함수 \[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\] 도 대수적으로 독립이다. 앞으로 계 (1)의 대수적 랭크는 대입 $x_i=a$에 의해 보존된다고 말하기로 한다.

함수들 (1)에 관하여 $h(x)$가 만족하는 기약방정식이 다음과 같이 주어졌다고 하자: \[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\] 여기서 $A_0(g_1\cdots g_\rho)$와 $A_\tau(g_1\cdots g_\rho)$는 항등적으로 영이 되지 않는다. 이 식으로부터 다항식들 사이의 항등식을 얻기 위해 다음과 같이 둔다: \[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\] 그리고 $h(x)$가 기약표현으로 주어졌다는 가정에 의해 $H_1(x)$과 $H_2(x)$가 서로소임을 주목한다. (5)에 의해 (4)는 다음과 같이 바뀐다: \[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\] 여기서 $B_k$는 $G,G_i$의 동차형식이고, 음이 아닌 지수 $\sigma_k$ 가운데 적어도 하나는 0이어야 한다.

이제 $H_1(x)$가 $(x_i-a)$로 나누어떨어진다고 가정하면, (6)에 의해 \[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\] 도 $(x_i-a)$로 나누어떨어질 것이다. 가정에 따라 $G(x)$에 대해서는 이것이 배제되어 있다. 따라서 $B_\tau$가 나누어떨어진다면 \[
  A_\tau=B_\tau:G^\lambda
\] 도 나누어떨어지게 되고, 함수들 (3) 사이에 관계 $A_\tau=0$이 성립하게 되는데, 이는 가정한 대수적 독립성에 어긋난다. 끝으로 $H_1(x)$과 \NFolio{6}{167}서로소인 $H_2(x)$도 $(x_i-a)$로 나누어떨어질 수 없다\srcfn{*)}{기약표현에 근거한 이 마지막 결론은, 나머지 가정들을 유지하면서 $x_i=a$, $x_k=b$를 대입하는 경우에는 더 이상 내릴 수 없을 것이다. 그 경우 $H_1(x)$과 $H_2(x)$가 동시에 영이 될 수 있으므로 몫은 대입에 의해 부정형 $=\frac00$이 될 것이다. 예컨대 \[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\] 에 $x_3=0$, $x_4=0$을 대입하는 경우가 그러하다.}; 따라서 $H_1(x)$가 $(x_i-a)$로 나누어떨어진다는 가정은 모순에 이른다. 같은 방식으로 $H_2(x)$도 $(x_i-a)$로 나누어떨어질 수 없음을 보인다. 그러므로 함수 $[h(x)]_{x_i=a}=k(x)$는 항등적으로 영이 될 수도, 부정형이 될 수도 없다.

계 (3)과 다시 기약표현으로 주어졌다고 가정하는 함수 $k(x)$에는 위의 논법을 다시 적용할 수 있으며, 이 절차를 계속하면 마침내 다음 보조정리에 이른다.

\emph{보조정리: 두 계} \[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\] \emph{는 각각 대수적 랭크 $\rho$ --- 여기서 $\rho<n$ --- 를 갖는다고 하고, 예컨대 다음이 성립한다고 하자.} \[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\] \emph{수들} \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] \emph{은 다음 대입에 의해} \[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\] \emph{곱 $G(x)\cdot\Gamma(x)$가 영이 되지 않도록 --- 즉 계 (1)의 대수적 랭크가 보존되도록 --- 택한다고 하자. 잇따른 대입들} \[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\] \emph{에서는 함수들 $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$을 각각 기약표현으로 만든다고 하자. 이 가정들 아래에서는 함수 $h^*(x_1\cdots x_\rho)$의 분자도 분모도 항등적으로 영이 될 수 없으며, 이 함수는 $\frac00$이 될 수도 없다.}\srcfn{**)}{잇따른 대입은 예컨대 앞의 주의 함수 $h(x)$에서 다음을 준다: \[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{§~3. 계 $\Ssys_{n\rho}$에서 계 $\Ssys^*_{\rho\rho}$로의 일대일 대응.}

보조정리로부터 \NFolio{6}{168}몇몇 부정원을 수로 바꿈으로써 계 $\Ssys_{n\rho}$를 계 $\Ssys^*_{\rho\rho}$로 보내는 사상을 곧바로 얻게 된다. 이에 따라 대수적 랭크 $\rho$는 진정한 특성수로 나타난다.

$\Ssys_{n\rho}$의 대수적 랭크가 $\rho$이므로, $\Ssys_{n\rho}$에는 대수적으로 독립인 $\rho$개의 함수 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& g_1(x)\cdots g_\rho(x),
\end{array}
\] 가 존재한다. 또한 $f(x)$가 $\Ssys_{n\rho}$의 임의의 함수를 나타내면, 계 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1(x)\cdots g_\rho(x),\ f(x)
\end{array}
\] 도 대수적 랭크 $\rho$를 가지며, 계 (1)과 (2)는 보조정리의 조건을 충족한다.\srcfn{*)}{필요하다면 부정원들의 번호를 다시 매긴다.}

그러므로 보조정리에 따라 수 \[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\] 를, 계 (1)의 대수적 랭크 $\rho$가 대입에 의해 보존되도록 정하면 --- 이는 임의로 많은 방식으로 가능하다 --- 다음과 같이 정의되는 함수에서 \[
\begin{array}{c}
[f(x)]_{(x_n=a_n)}=f^{(n-1)}(x);\quad
[f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x);\\[0.25em]
[f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}=f^*(x_1\cdots x_\rho)
\end{array}
\] 곧 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& f^*(x_1\cdots x_\rho)
\end{array}
\] 에서는 분자도 분모도 항등적으로 0이 될 수 없다.

이제 $f(x)$가 $\Ssys_{n\rho}$에 속하는 모든 함수(유한개일 수도 무한개일 수도 있다)를 두루 나타내게 하자. 모든 함수 (3)의 전체로 이루어진 계를 생각하자. 이 계는 다음 성질을 갖는다:

1. 이 계는 대수적 랭크 $\rho$를 갖는다. 실제로 이 계는 (1)에서 생기는 함수들 \[
g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\] 을 포함하며, 이 함수들은 $a_n,a_{n-1},\ldots,a_{\rho+1}$의 선택으로 인해 대수적으로 독립이다. 그러므로 이 계를 \[
\Ssys^*_{\rho\rho}
\] 로 나타내기로 한다.\srcfn{**)}{여기서 $f^*(x)$, $g^*(x)$, \ldots{} 는 이하 각각 모두 사상 함수, 즉 $x_1\cdots x_\rho$의 함수로 이해한다.}

2. 함수 $f(x)$와 $f^*(x)$ 사이의 대응은 예외 없이 일대일이다.

실제로 $f_1(x)$와 $f_2(x)$가 $\Ssys_{n\rho}$에 속하면, 그 차 \[
d(x)=f_1(x)-f_2(x)
\] 도 계 (1)에 대수적으로 종속이며, 또한 다음이 성립한다: \[
d^*(x)=f_1^*(x)-f_2^*(x).
\] $d(x)$는 계 (1)과 함께 보조정리의 조건을 충족하므로, \[
d(x)\ne0
\] 이면 반드시 \[
d^*(x)\ne0;
\] 이다. 즉 $\Ssys_{n\rho}$의 서로 다른 함수들에는 $\Ssys^*_{\rho\rho}$의 서로 다른 함수들이 대응한다.

3. $\Ssys^*_{\rho\rho}$에 속하는 함수들 사이의 임의의 관계식 \[
F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
\quad x_1\cdots x_\rho\text{에 관하여 항등적으로}
\] 으로부터 $\Ssys_{n\rho}$에 속하는, 각각 유일하게 대응하는 함수들에 대해 다음이 따라 나온다: \[
F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
\quad x_1\cdots x_n\text{에 관하여 항등적으로}.
\] \NFolio{6}{169}실제로 $f_1(x),f_2(x),\ldots,f_k(x)$와 마찬가지로 이 함수들의 모든 유리 결합도 계 (1)에 대수적으로 종속이다.

또한 (4)의 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& h(x)=F\bigl(f_1(x)\cdots f_k(x)\bigr):\\
& h^*(x)=F\bigl(f_1^*(x)\cdots f_k^*(x)\bigr).
\end{array}
\] 로부터, 보조정리에 따라 \[
h(x)\ne0\quad\text{이면 또한}\quad h^*(x)\ne0;
\] 이 따른다. q. e. d.

요약하면 다음 정리를 얻는다.

\emph{정리 I: (유한 또는 무한히 많은) 유리함수들로 이루어진 각 계 $\Ssys_{n\rho}$에는, $\Ssys^*_{\rho\rho}$의 함수들 사이에 성립하는 모든 관계가 $\Ssys_{n\rho}$에서도 보존되고 그 역도 성립하도록, 계 $\Ssys^*_{\rho\rho}$를 임의로 많은 방식으로 일대일 대응시킬 수 있다. 이때 체 $\Kfield_{n\rho}$에는 (4)에 따라 특히 다시 체 $\Kfield^*_{\rho\rho}$가 대응한다.}

정리 I로부터 앞으로의 모든 증명을 단순하게 하는 다음 따름결과도 얻는다. \emph{계 $\Ssys_{n\rho}$의 성질로서 그 계의 함수들 사이의 유한 또는 무한히 많은 관계로 특징지어지는 것은, 하나의 사상계 $\Ssys^*_{\rho\rho}$에 대하여 성립하기만 하면 계 $\Ssys_{n\rho}$에 대해서도 성립한다.}

이 따름결과를 줄여서 “전이 원리”라고 부른다.

이 사상의 가장 간단한 예는 대수적 불변식론이다. \NFolio{6}{170}실제로 선형변환을 통해 기본형식의 몇몇 계수를 언제나 수치적으로 정하여, 특수형식에 대해 성립하는 모든 관계가 일반적으로도 보존되도록 할 수 있다.

\section*{§~4. 체 $\Kfield_{n\rho}$의 유리기저.}

이하에서 기저 개념을 중심으로 전개되는 연구에서는 시종일관 §~3의 “전이 원리”를 이용한다. 우선 체에 대하여 기저의 존재를 증명하지만, 정의들은 일반적으로 제시한다:

\emph{정의 III: $\Ssys_{n\rho}$에 속하는 유한개의 함수는, $\Ssys_{n\rho}$의 모든 함수를 $\Omega$의 계수를 갖는 이 유한개 함수의 유리결합으로 나타낼 수 있을 때 유리기저라 한다.}

유리기저로부터 유도된 계의 대수적 랭크는 그 유리기저의 대수적 랭크와 같으므로, 유리기저는 대수적으로 독립인 함수 $\rho$개를 포함해야 한다.

먼저 유리기저의 존재 증명에 전이 원리를 적용할 수 있음을 보인다. 실제로 정의 III는 다음과 같이 말할 수 있다:

$\Ssys_{n\rho}$에 속하는 함수들 \[
g_1(x),\ g_2(x),\ldots,g_k(x)
\] 는 다음 무한히 많은 관계가 성립할 때 그리고 그때에만 유리기저를 이룬다: \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& f(x)=\gamma\bigl(g_1(x)\cdots g_k(x)\bigr),
\end{array}
\] 여기서 $f(x)$는 $\Ssys_{n\rho}$의 모든 함수를 두루 나타내고, $\gamma$는 $f$에 따라 달라지는 $k$개 인수의 유리함수를 뜻한다.

그러므로 사상계 $\Ssys^*_{\rho\rho}$에 \[
g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\] 로 주어진 유리기저가 있고, 이것이 관계 \[
f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\] 를 귀결한다면, 정리 I에 따라 $\Ssys_{n\rho}$에서 관계 (1)이 성립한다. 즉 \emph{유리기저에 대한 전이 원리}는 다음과 같다:

\emph{사상계 $\Ssys^*_{\rho\rho}$에 유리기저가 존재하면 원래 계 $\Ssys_{n\rho}$에도 유리기저가 존재한다.}\srcfn{*)}{여기서 다루는 각 기저 문제에 대해서도 전이 원리는 이에 상응하게 진술된다.}

그러므로 모든 체 $\Kfield_{n\rho}$에 대한 유리기저의 존재를 증명하기 위해서는 체 $\Kfield^*_{\rho\rho}$로 제한할 수 있다. 여기서는 E.~Steinitz가 사용한 논법을 직접 일반화하면 목적에 이른다.\srcfn{*)}{E.~Steinitz, Algebraische Theorie der Körper, §~24, Crelles Journ. 137 (1909).}

$\Kfield^*_{\rho\rho}$에서 택한 $\rho$개의 \NFolio{6}{171}대수적으로 독립인 함수로 이루어진 다음 계를 생각하자. \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1^*(x_1\cdots x_\rho),\ldots,g_\rho^*(x_1\cdots x_\rho)
\end{array}
\] $x_1\cdots x_\rho$를 소거하면 $\rho$개의 관계식이 얻어진다. \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& F_1\bigl(g_1^*(x)\cdots g_\rho^*(x),x_1\bigr)=0,\ldots,
F_\rho\bigl(g_1^*(x)\cdots g_\rho^*(x),x_\rho\bigr)=0,
\end{array}
\] 각 관계식 $F_i=0$에는 부정원 $x_i$가 실제로 나타난다. 그렇지 않으면 가정과 달리 계 (2)의 함수들 사이에 대수적 종속관계가 생길 것이기 때문이다. 관계식 (3)은 다음을 뜻한다. \[
x_1,x_2,\ldots,x_\rho
\] 가 \[
\Omega\bigl(g_1^*(x)\cdots g_\rho^*(x)\bigr)
\] 에 관하여 대수적 원소라는 것이다. 따라서 $x_1\cdots x_\rho$를 첨가하여 생기는 체 \[
\Omega\bigl(g_1^*\cdots g_\rho^*;\ x_1\cdots x_\rho\bigr)=\Omega(x_1\cdots x_\rho)
\] 는 $\Omega(g_1^*\cdots g_\rho^*)$ 위의 (유한) 대수적 확대체이다. 알려진 정리\srcfn{**)}{예컨대 Weber, Lehrbuch d. Algebra I, §~144 (제1판) 또는 §~55 (축약판) 참조.}에 따라 $\Kfield^*_{\rho\rho}$는 $\Omega(g_1^*\cdots g_\rho^*)$와 $\Omega(x_1\cdots x_\rho)$의 중간체로서 그 자체가 $\Omega(g_1^*\cdots g_\rho^*)$ 위의 대수적 확대체이며, 한편 $\Omega(x_1\cdots x_\rho)$는 $\Kfield^*_{\rho\rho}$ 위의 대수적 확대체이다. 그러므로 $\Kfield^*_{\rho\rho}$는 $\Omega(g_1^*\cdots g_\rho^*)$에 $\Kfield^*_{\rho\rho}$의 유한 개 원소를 첨가하여 얻어지며, 또는 적절히 택한 함수 \emph{하나}를 첨가하여도 얻어진다. 즉, \[
\Kfield^*_{\rho\rho}
=\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
=\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

전이 원리에 따라 다음을 얻는다.

\emph{정리 II: 모든 체 $\Kfield_{n\rho}$는 대수적 랭크 $\rho$의 유리기저를 갖는다. 특히 이 유리기저는 많아야 $\rho+1$개의 함수를 포함하도록 택할 수 있다.}

$\Kfield_{n\rho}$에서 택한 $\rho$개의 대수적으로 독립인 함수로 이루어진 임의의 계가 $h_1(x)\cdots h_\rho(x)$로 주어졌다고 하자. 이 계는 위의 방법으로 다음 유리기저까지 확장할 수 있다. \[
h_1(x)\cdots h_\rho(x);\ h_{\rho+1}(x)\cdots h_\sigma(x)
\] 정의 성질에 따라 다음 관계식들이 존재한다. \[
\begin{array}{ll}
h_i(x)=\chi_i\bigl(g_1(x)\cdots g_k(x)\bigr)&(i=1,2,\ldots,\sigma),\\
g_j(x)=\psi_j\bigl(h_1(x)\cdots h_\sigma(x)\bigr)&(j=1,2,\ldots,k),
\end{array}
\] 여기서 $\chi_i$, $\psi_j$는 각각 그 인수들의 유리함수를 뜻한다. 즉,

임의의 한 유리기저로부터 다른 모든 유리기저가 쌍유리 변환으로 얻어진다. 또한,

만일 \[
h_1(x)\cdots h_\rho(x)
\] 가 $\Kfield_{n\rho}$에서 택한 $\rho$개의 대수적으로 독립인 함수로 이루어진 임의의 계라면, $\Kfield_{n\rho}$는 \[
\Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\] 위의 (유한) 대수적 확대체이다.

\section*{§~5. 체 $\Kfield_{n\rho}$의 인볼루션형식과 인볼루션기저.}

§~4에서 구성된 모든 유리기저는 임의로 택한 출발함수들에 \NFolio{6}{172}의존한다는 단점을 지녔으나, 이제 우리는 \emph{그 체에 의해 유일하게 결정되는 유리기저}가 존재함을 보인다.

§~4에 따르면 $\Omega(x_1\cdots x_\rho)$는 $\Kfield^*_{\rho\rho}$ 위의 --- 가령 차수가 $i$인 --- 대수적 확대체이며, 다음 등식 때문에 \[
\Kfield^*_{\rho\rho}(x_1\cdots x_\rho)=\Omega(x_1\cdots x_\rho)
\] $\Kfield^*_{\rho\rho}$에 관하여 대수적인 원소 $x_1\cdots x_\rho$를 첨가함으로써 얻어진다. 따라서 우리는 $\Kfield^*_{\rho\rho}$에 관하여 기약다항식 $\Phi^*(z,u)$를 생각하며, 이 다항식은 다음을 근으로 갖는다. \[
z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\] 그리고 이 다항식은 $z$에 관하여 $i$차이다. 더 나아가 $\Phi^*(z,u)$는 $[z-u(x)]$와 켤레인 양들의 곱이므로 $z,u_1\cdots u_\rho$에 관한 $i$차 동차형식이다; 따라서 $z^i$의 계수로서 $u$에 무관한 $\Kfield^*_{\rho\rho}$의 함수를 포함한다. 이 최고차계수를 나누어 $1$로 만들면 기약다항식 $\Phi^*(z,u)$는 유일하게 결정된다. 이와 같이 정의한 동차형식 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle \Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] 을 $\Kfield^*_{\rho\rho}$의 \emph{인볼루션형식}\srcfn{*)}{이 명칭의 이유는 이 절의 끝에서 드러난다; $\sum'$은 $z^i$를 제외한 모든 항에 걸쳐 합을 취한다는 뜻이다.}이라 부르기로 한다; (1)로부터 다음 형식을 얻는다. \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \Phi(z,u)=z^i+\sum{}'g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\] 이는 $\Kfield_{n\rho}$의 한 \emph{인볼루션형식}이다.

인볼루션형식 $\Phi^*(z,u)$의 계수들은 $\Kfield^*_{\rho\rho}$의 유리기저를 이루게 된다. 즉 다음 관계가 성립한다. \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\bigr)=\Kfield^*_{\rho\rho}\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{array}
\] 이를 증명하기 위해, $\Phi^*(z,u)$가 \NFolio{6}{173}$\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$에 속하는 계수들을 가지며, $\Kfield^*_{\rho\rho}$에 관하여 기약이므로 이 부분체에 관해서는 더욱 기약임을 주목한다. 따라서 $\Phi^*(z,u)$는 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$에 관한 $u(x)$의 기약방정식을 나타낸다. 여기서 $\Omega(x_1\cdots x_\rho)$는 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ 위의 차수 $i$인 대수적 확대체임이 따른다. $\Kfield^*_{\rho\rho}$가 $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$와 $\Omega(x_1\cdots x_\rho)$ 사이에 놓이므로, 알려진 바와 같이 차수의 동일성에서 체들의 동일성, 곧 관계 (3)이 따른다. 전이 원리에 따라 $\Phi(z,u)$의 계수들도 이에 대응하여 $\Kfield_{n\rho}$의 유리기저를 이룬다. 따라서 다음 정리를 얻는다.

\emph{정리 III: 인볼루션형식의 계수들은 체에 의해 정해지는 유리기저, 곧 인볼루션기저를 이룬다. 체 $\Kfield_{\rho\rho}$에 대해서는 이 기저가 유일하게 정해진다.}\srcfn{*)}{체 $\Kfield_{n\rho}$의 경우 인볼루션형식은 사상에 의존할 수 있다. 부정원을 계수로 하는 사상을 사용하면 유일성을 얻을 수 있다.}

이제 이 사실과 인볼루션의 기하학적 이론 사이의 연관을 드러내는 무리적 해석을 제시한다.

$\Phi^*(z,u)$를 일차인수로 분해한 것이 어떤 확대체에서 다음과 같이 주어졌다고 하자. \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \Phi^*(z,u)=(z-u_1x_1-\cdots-u_\rho x_\rho)(z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\[0.25em]
& \qquad\qquad\quad (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{array}
\] (1)과 비교하면 함수들 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\] 은 다음 양들의 열들에 대한 기본대칭함수와 항등적으로 같음을 알 수 있다. \[
\begin{array}{@{}l@{\quad}cccc@{}}
(5)&x_1&x_2&\cdots&x_\rho\\
&x_1^{(1)}&x_2^{(1)}&\cdots&x_\rho^{(1)}\\
&\vdots&&&\\
&x_1^{(i-1)}&x_2^{(i-1)}&\cdots&x_\rho^{(i-1)}.
\end{array}
\] 그러므로 $\Kfield^*_{\rho\rho}$의 모든 함수는 이 기본대칭함수들의 유리 결합으로서 양들의 열 (5)에 대하여 대칭이며, 거꾸로 양들의 열 (5)의 모든 대칭함수는 $\Kfield^*_{\rho\rho}$에 속한다.

따라서 \[
f^*(x)=\frac{F^*(x)}{H^*(x)}
\] \NFolio{6}{174}가 $\Kfield^*_{\rho\rho}$의 모든 함수를 두루 취하면, 다음과 같은 무한히 많은 관계로 이루어진 계가 성립한다. \[
\begin{array}{@{}l@{\quad}c@{}}
(6)&\displaystyle \frac{F^*(x)}{H^*(x)}=\frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=\frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})};
\end{array}
\] 또는 이를 한데 쓰면 다음과 같다. \[
F^*(x^{(k)})H^*(x^{(l)})-F^*(x^{(l)})H^*(x^{(k)})=0\qquad\Bigl(\genfrac{}{}{0pt}{}{k}{l}=0,1,\cdots,(i-1)\Bigr);
\] 여기서 $F^*(x^{(k)})$도 $H^*(x^{(k)})$도 --- $F^*(x)$, $H^*(x)$에 켤레이고 형식적으로 대칭이므로 --- 항등적으로 영이 되지 않는다.

거꾸로, 무한히 많은 관계 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)&F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,\qquad H^*(\xi)\ne0
\end{array}
\] 를 만족하는 양들의 열 $\xi$ 각각은 양들의 열 (5)에 속한다.

실제로 $G^*(x)$가 $\Phi^*(z,u)$의 계수들의 공통분모를 뜻한다고 하자. 그러면 가정 (7)에 따라 $\xi$에 관해서도 다항식인 \[
G^*(\xi)\cdot\Phi^*(z,u;\xi)
\] 는 항등적으로 0이 되지 않는다. 즉 $\Phi^*(z,u;\xi)$의 계수들은 부정형이 되지 않으며, 이 함수는 다음 영점을 갖는다. \[
z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho
\] 따라서 (7)에 의해 $\Phi^*(z,u;x)$ 또한 $z=u(\xi)$를 근으로 갖는다. 즉 $\xi$는 양들의 열 (5)에 속한다. (6)에 따라, $\xi$가 켤레인 양들의 열에 관한 방정식계를 만족할 때에도 이에 상응하는 사실이 성립한다: \[
F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] 즉 양들의 열 (5)는 다음 방정식계의 해 $\xi$들로 정의된다. \[
F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;\qquad H^*(\xi)\ne0,
\] 여기서 $\frac{F^*(x)}{H^*(x)}$는 $\Kfield^*_{\rho\rho}$의 모든 함수를 두루 취한다. 이때 양들의 열 $x$는 어떤 켤레인 열로도 바꿀 수 있다.

기하학적으로 각 열 $x$를 하나의 점으로 해석하면 이는 다음을 뜻한다. (7)의 해들은 $\rho$차원 선형공간 $\infty^\rho$ 안에서 각각 $i$개의 점으로 이루어진 군들을 나타내며, 그 군의 어느 한 점으로부터도 개별 군이 유일하게 정해진다. 이러한 점들의 군으로 이루어진 계를 “\emph{선형공간의 인볼루션}”이라 한다.\srcfn{*)}{(7)의 해들 가운데 $F^*(\xi)=0$, $H^*(\xi)=0$이 되는 까닭에 제외된 것들 --- 그리고 인볼루션기저에 대응하는 방정식계에서 제외된 해들도 마찬가지로 --- 을 인볼루션의 기본점이라 한다. 이때 동차화로 생기는 “무한원에 놓인” 점들도 함께 세어야 한다.}

이에 대응하여 체 $\Kfield_{n\rho}$에 \NFolio{6}{175}의해, 선형공간 안에서 곡선, 곡면 등으로 이루어진 하나의 인볼루션이 특징지어진다.

위에서 본 바에 따라, $\Kfield^*_{\rho\rho}$에 관한 $\Omega(x_1\cdots x_\rho)$의 차수 $i$는 부가조건 $H^*(\xi)\ne0$을 갖는 (7)의 해계의 수 --- 이를 $\Kfield^*_{\rho\rho}$의 해계라 부를 수 있다 --- 와 같다. 그러므로 인볼루션기저의 존재 증명에 쓰인 논법은 다음과 같은 무리적 표현도 허용한다.

“$\Lsys^*$가 $\Kfield^*_{\rho\rho}$의 한 약수이고, 체 $\Lsys^*$의 모든 해계가 $\Kfield^*_{\rho\rho}$의 해계이기도 하면, $\Lsys^*$와 $\Kfield^*_{\rho\rho}$는 동일하다.”

전이 원리에 따라 $\Kfield_{n\rho}$의 약수 $\Lsys$에도 이에 대응하는 명제가 성립한다.

\section*{§~6. 체 $\Kfield_{n\rho}$의 최소기저.}

이 절에서는 이미 알려진 정리들을 개관하되, 전이 원리와 유리기저의 존재로 가능해진 확장된 형태로 제시한다.

\emph{정의 IV: 체 $\Kfield_{n\rho}$의 유리기저가 함수의 최소 개수인 $\rho$개만을 포함하고, 따라서 이 함수들이 대수적으로 독립이어야 할 때 이를 최소기저라 한다.}

Lüroth, Castelnuovo, Enriques의 정리들\srcfn{*)}{J.~Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G.~Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F.~Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc, Vol.~21, 1912년 1월 21일.}로부터 다음 사실들이 따른다:

I. 모든 체 $\Kfield_{n1}$에는 최소기저가 존재하며, 그것은 일차분수변환까지 유일하게 정해지는 그 체의 Lüroth 함수이다.

II. 체 $\Kfield_{n2}$에서는 계수영역 $\Omega$의 대수적 확대를 허용할 때 언제나 최소기저가 존재하고, 일반적으로는 그러한 경우에만 존재한다.

III. 체 $\Kfield_{n\rho}$ ($\rho\ge3$)에는 일반적으로 최소기저가 존재하지 않는다. 최소기저를 갖는 특수한 체 $\Kfield_{n\rho}$의 특성화는 아직 시도되지 않았다.

E.~Steinitz가 체 $\Kfield^*_{11}$에 대한 Lüroth 정리에 관하여 제시한 증명\srcfn{**)}{앞의 글 §~24.}을 간단히 개략한다:

$\Phi^*(z,u)$를 $\Kfield^*_{11}$의 인볼루션형식이라 하고, $\psi^*(x)$를 $\Phi^*(z,u)$의 계수들 가운데 부정원 $x$를 실제로 포함하는 임의의 하나라 하자. $\Omega(\psi^*(x))$에 대한 $\Omega(x)$의 차수는 $\Kfield^*_{11}$에 대한 $\Omega(x)$의 \NFolio{6}{176}차수와 같음이 드러나며, 이로부터 두 체가 동일함이 따른다. 또한 $\Omega(\chi^*(x))$가 $\Omega(\psi^*(x))$와 같다고 하자. 그러면 $\chi^*(x)$와 $\psi^*(x)$가 서로 유리적으로 종속되므로, 두 함수가 일차분수적으로 종속됨이 따른다.

그러므로 전이 원리에 따라 Lüroth 정리는 다음과 같이도 진술할 수 있다:

\emph{체 $\Kfield_{n1}$의 최소기저는 인볼루션기저의 임의의 한 함수로 이루어진다. 또한 $\Kfield_{n1}$의 인볼루션기저에 속하는 임의의 두 함수는 서로 일차분수적으로 종속된다.}

G.~Castelnuovo는 세 함수로 이루어진 유리기저에서 유도되는 체 $\Kfield^*_{22}$에 관하여, 인볼루션의 기하학적 이론을 사용하여 사실 II를 증명한다. 계수영역 $\Omega$의 유한 대수적 확대에서도 전이 원리가 유지되므로, 유리기저의 존재에 의해 이 증명은 모든 체 $\Kfield_{n2}$에 대하여 성립한다.

III에 관해서는 Enriques가 3차원 공간에서 비유리 인볼루션을 구성했다는 점, 즉 최소기저를 갖지 않는 체 $\Kfield_{33}$을 구성했다는 점에 주목해야 한다.

\section*{§~7. 유리함수의 임의의 계 $\Ssys_{n\rho}$, 선형족 $\Lsys_{n\rho}$ 및 정역 $\Jdom_{n\rho}$. 유리기저의 존재.}

체 $\Kfield_{n\rho}$의 유리기저가 존재한다는 사실로부터 이제 유리함수와 다항함수의 임의의 계에도 유리기저가 존재한다는 결과가 나올 것이다. 우리는 이 계들을 덧셈, 곱셈, 나눗셈이라는 기본 연산을 거쳐 차례로 서로로부터 생겨나는 순서대로 배열한다.

I. 언제나와 같이 $\Ssys_{n\rho}$는 $n$개의 부정원에 관한, 대수적 랭크가 $\rho$인 유리함수(또는 다항함수)의 임의의 계를 나타낸다. $\Omega$의 원소들도 이 계에 속하는 것으로 센다.

II. 계 $\Lsys_{n\rho}$가 다음 조건들을 만족할 때 이를 \emph{선형족}이라 한다:

1. $\Lsys_{n\rho}$는 $f(x)$와 함께 언제나 $c\cdot f(x)$도 포함한다. 여기서 $c$는 $\Omega$의 임의의 원소이다.

2. $\Lsys_{n\rho}$는 $f(x)$와 $g(x)$와 함께 언제나 $f(x)+g(x)$도 포함한다.

III. 선형족 $\Jdom_{n\rho}$가 다음의 추가 조건을 만족할 때 이를 \emph{정역}이라 한다:

3. $\Jdom_{n\rho}$는 $f(x)$와 $g(x)$와 함께 언제나 $f(x)\cdot g(x)$도 포함한다.

IV. 정역 $\Kfield_{n\rho}$가 다음의 추가 조건을 만족할 때 이를 \emph{체}라 한다:

4. $\Kfield_{n\rho}$는 $f(x)$와 $g(x)$ --- 여기서 $g(x)\ne0$ --- 와 함께 언제나 몫 $f(x):g(x)$도 포함한다.

조건 1부터 4까지는 §~1에서 체에 대하여 제시한 조건들이다.\srcfn{*)}{$f(x)$와 $g(x)$는 0차일 수도 있다. 즉 $\Omega$의 원소일 수도 있다.}

이제 \NFolio{6}{177}이 영역들을 차례로 서로로부터 유도한다.

a) 임의의 계 $\Ssys_{n\rho}$에 다음 조건을 부과하여 이를 선형족 $\Lsys_{n\rho}$로 확대한다:

$\Lsys_{n\rho}$는 $\Ssys_{n\rho}$와 함께, $\Ssys_{n\rho}$의 유한 개 함수로부터 $\Omega$의 계수를 써서 선형적으로 나타낼 수 있는 모든 함수 $h(x)$를, 그리고 오직 그러한 함수들만을 포함한다: \[
h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\] 여기서 $f_1(x)\cdots f_k(x)$는 $\Ssys_{n\rho}$의 모든 함수를 두루 나타내고, $c_1\cdots c_k$는 $\Omega$의 모든 원소를 두루 나타낸다.

이는 계의 함수들에 대한 유리 결합을 첨가해도 계의 대수적 랭크가 유지되기 때문이다. $\Lsys_{n\rho}$는 조건 1과 2를 만족하므로 선형족이다. 더 나아가 $\Ssys_{n\rho}$를 포함하는 모든 선형족은 조건 1과 2에 따라 $\Lsys_{n\rho}$도 포함하므로, $\Lsys_{n\rho}$는 $\Ssys_{n\rho}$를 포함하는 최소 선형족이다.

b) 이에 대응하여 선형족 $\Lsys_{n\rho}$로부터 이를 포함하는 최소 정역 $\Jdom_{n\rho}$을 다음 조건으로 얻는다:

$\Jdom_{n\rho}$는 $\Lsys_{n\rho}$와 함께, $\Lsys_{n\rho}$의 유한 개 함수 $f_1(x)\cdots f_k(x)$의 $\Omega$-계수 \emph{다항식 결합}으로 나타낼 수 있는 모든 함수 $h(x)$를, 그리고 오직 그러한 함수만을 포함한다. 여기서 $f_1(x)\cdots f_k(x)$는 $\Lsys_{n\rho}$의 모든 함수를 두루 나타낸다.

c) 끝으로 정역 $\Jdom_{n\rho}$로부터 이를 포함하는 최소 체 $\Kfield_{n\rho}$를 다음 조건으로 얻는다. $\Kfield_{n\rho}$는 $\Jdom_{n\rho}$와 함께, $\Jdom_{n\rho}$의 두 함수의 몫으로 나타낼 수 있는 모든 함수 $h(x)$를, 그리고 오직 그러한 함수만을 포함한다.

이 세 확대를 한 단계로 합치면 다음을 얻는다:

\emph{모든 계 $\Ssys_{n\rho}$는 다음 조건에 따라 이를 포함하는 최소 체 $\Kfield_{n\rho}$로 확대할 수 있다:}

\emph{$\Kfield_{n\rho}$는 $\Ssys_{n\rho}$와 함께, $\Ssys_{n\rho}$의 유한 개 함수 $f_1(x)\cdots f_k(x)$의 $\Omega$-계수 유리 결합으로 나타낼 수 있는 모든 함수 $h(x)$를, 그리고 오직 그러한 함수만을 포함한다. 여기서 $f_1(x)\cdots f_k(x)$는 $\Ssys_{n\rho}$의 모든 함수를 두루 나타낸다.}

마지막 사실로부터 임의의 영역에 대한 유리기저의 존재가 \NFolio{6}{178}곧바로 따른다:

$\Kfield_{n\rho}$를 $\Ssys_{n\rho}$를 포함하는 최소 체라 하고, $\Kfield_{n\rho}$의 한 유리기저가 다음으로 주어진다고 하자: \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\end{array}
\] $\Kfield_{n\rho}$의 정의에 따라 다음 관계들이 존재한다: \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&h_1(x)=\gamma_1(g_1(x)\cdots g_\lambda(x));\quad\ldots;\quad h_\sigma(x)=\gamma_\sigma(g_\mu(x)\cdots g_\nu(x)),
\end{array}
\] 여기서 $\gamma_1\cdots\gamma_\sigma$는 각자의 인수에 관한 유리함수이고, \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&g_1(x)\cdots g_\lambda(x),\ldots,g_\mu(x)\cdots g_\nu(x)
\end{array}
\] 는 모두 $\Ssys_{n\rho}$에 속한다. 관계 (2)에 따라 (3)도 (1)과 더불어 $\Kfield_{n\rho}$의 유리기저를 이룬다. 또한 (3)의 함수들이 $\Ssys_{n\rho}$에 속하므로, 이는 동시에 $\Ssys_{n\rho}$의 유리기저이다. 따라서 다음을 얻는다.

\emph{정리 IV: 유리함수(또는 다항함수)의 임의의 계 $\Ssys_{n\rho}$에는 그 계의 유한 개 함수로 이루어지고 대수적 랭크가 $\rho$인 유리기저가 존재한다.}

이제 특별히 $\Lsys_{n\rho}$가 선형족이고, \[
\begin{array}{@{}l@{\quad}c@{}}
(4)&g_1(x)\cdots g_\rho(x),\ g_{\rho+1}(x)\cdots g_\nu(x)
\end{array}
\] 가 $\Lsys_{n\rho}$의 유리기저라고 하자. 이를테면 \[
g_1(x)\cdots g_\rho(x)
\] 가 대수적으로 독립이라고 하자. 이제 다음과 같이 두면 \[
g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\] $c_i$들을 $\Omega$의 수들로 다음이 성립하도록 선택할 수 있다: \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&g_1(x)\cdots g_\rho(x),\ g(x)
\end{array}
\] 가 이를 포함하는 최소 체 $\Kfield_{n\rho}$의 유리기저가 된다. 그런데 $\Lsys_{n\rho}$는 선형족이므로 $g(x)$는 $\Lsys_{n\rho}$에 속하고, (5)는 $\Lsys_{n\rho}$의 유리기저를 이룬다. 즉,

\emph{정리 V: 유리함수(또는 다항함수)의 모든 선형족 $\Lsys_{n\rho}$의 유리기저, 따라서 특히 모든 정역 $\Jdom_{n\rho}$과 모든 체 $\Kfield_{n\rho}$의 유리기저는 많아야 $\rho+1$개의 함수(그리고 적어도 $\rho$개)를 포함하도록 특별히 선택할 수 있다.}

따라서 §~4에서 체에 대하여 얻은 유리기저 함수 수의 제한은 그 체가 선형족이라는 성질에 근거한다. 반면 최소기저가 존재하는 경우 $\rho$개의 함수로 제한되는 것은 체에 관한 모든 가정을 사용한다.

끝으로 §~3 (4)에 따라 계와 그 계를 포함하는 최소 계의 모든 특징적 성질은 사상에서도 보존된다는 점을 언급한다.

\section*{§~8. 다항식으로 이루어진 정역 $\Jdom_{n\rho}$의 인볼루션기저.}

\NFolio{6}{179}이하의 절들에서는 원소가 다항함수(다항식)인 계 $\Ssys_{n\rho}$를 다룬다. 우선 다항식으로 이루어진 정역 $\Jdom_{n\rho}$를 다룬다. 이 정역 $\Jdom_{n\rho}$에 대해서는 먼저 나누어짐의 개념들을 정한다.

$F(x),G(x)$를 $\Jdom_{n\rho}$의 두 다항식이라 하고, $L(x)$를 이 다항식들의 공약수라 하여 다음이 성립한다고 하자: \[
F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\] 세 다항식 $L(x),F_1(x),G_1(x)$가 $\Jdom_{n\rho}$에 속할 때, 그리고 그때에만 $L(x)$를 \emph{$\Jdom_{n\rho}$에서의 공약수}라 한다.

$\Jdom_{n\rho}$의 두 다항식이 $\Jdom_{n\rho}$에서 공약수를 갖지 않을 때 이들을 \emph{$\Jdom_{n\rho}$에서 서로소}라 한다.

$\Kfield_{n\rho}$를 $\Jdom_{n\rho}$를 포함하는 최소 체라 하자. 그러면 정의에 따라 $\Kfield_{n\rho}$의 모든 함수는 다음과 같이 나타낼 수 있다: \[
f(x)=F_1(x):F_2(x),
\] 여기서 $F_1(x),F_2(x)$는 $\Jdom_{n\rho}$에 속하며 $\Jdom_{n\rho}$에서 서로소이다. 이에 따라 $\Kfield_{n\rho}$의 여러 함수도 $\Jdom_{n\rho}$에서 공통분모로 통분할 수 있다: \[
f_1(x)=\frac{F_1(x)}{F(x)}\cdots f_k(x)=\frac{F_k(x)}{F(x)}.
\] $\Jdom_{n\rho}$의 다항식 $F(x),F_1(x),\ldots,F_k(x)$가 $\Jdom_{n\rho}$에서 서로소일 때, 그리고 그때에만 $F(x)$를 \emph{$\Jdom_{n\rho}$에서의 최소공통분모}라 한다.

$\Jdom_{n\rho}$에서는 일반적으로 기약다항식으로의 유일분해 법칙이 성립하지 않으므로, 이러한 표현은 여러 방식으로 가능할 수 있다.

이제 인볼루션형식과 인볼루션기저의 개념을 정역에 옮김으로써, $\Kfield_{n\rho}$의 인볼루션기저가 $\Jdom_{n\rho}$에 대하여 갖는 의미를 조사한다. 다음을 두자: \[
\begin{gathered}
\Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 이를 $\Kfield_{n\rho}$의 인볼루션형식이라 하고, $G(x)$를 $\Phi(z,u)$의 계수들에 대한 $\Jdom_{n\rho}$에서의 최소공통분모라 하자. $G(x)$를 곱하면 $\Phi(z,u)$는 형식 $\Psi(z,u)$로 바뀌며, 그 계수들은 $\Jdom_{n\rho}$의 다항식이고 $\Jdom_{n\rho}$에서 서로소이다: \[
\begin{gathered}
G(x)\cdot\Phi(z,u)=\Psi(z,u)=G(x)z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{gathered}
\]

\emph{$\Kfield_{n\rho}$의 인볼루션형식 $\Phi(z,u)$에 $\Jdom_{n\rho}$의 한 다항식을 곱하여 얻어지는 모든 형식 $\Psi(z,u)$ 가운데, $\Psi(z,u)$의 계수들이 $\Jdom_{n\rho}$의 다항식이고 $\Jdom_{n\rho}$에서 서로소가 되도록 얻어진 형식을 $\Jdom_{n\rho}$의 인볼루션형식이라 하고, $\Psi(z,u)$의 계수들을 그에 대응하는 인볼루션기저라 한다.}

\NFolio{6}{180}우선 $\Kfield_{n\rho}$의 인볼루션기저가 갖는 의미로부터, $\Jdom_{n\rho}$의 모든 인볼루션기저가 동시에 유리기저임은 분명하다. 더 조사하기 위하여 사상영역 $\Jdom^*_{\rho\rho}$를 생각하자. 이를 포함하는 최소 체 $\Kfield^*_{\rho\rho}$에 대하여, 근 \[
z=u_1x_1+\cdots+u_\rho x_\rho
\] 을 갖는 기약방정식은 $\Phi^*(z,u)=0$으로 주어진다.

§~5에 따르면 \[
\begin{gathered}
\Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 의 계수들은 $\Kfield^*_{\rho\rho}$에 관하여 서로 켤레인 양들의 열 \[
x,\ x^{(1)}\cdots x^{(i-1)}
\] 의 기본대칭함수들을 나타낸다. $F^*(x)$를 $\Kfield^*_{\rho\rho}$의 임의의 다항식이라 하면, \[
F^*(x)=\frac1i\left(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\right),
\] 이므로 $F^*(x)$는 이 양들의 열에 대한 대칭다항식이다. 따라서 이는 기본대칭함수들, 즉 함수 \[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
\] 의 다항식 결합으로 나타낼 수 있다. 이제 \[
\begin{gathered}
G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)=G^*(x)z^i+
\sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\] 가 $\Jdom^*_{\rho\rho}$의 인볼루션형식이면, 이에 따라 $\Kfield^*_{\rho\rho}$의 모든 다항식, 특히 $\Jdom^*_{\rho\rho}$의 모든 다항식은 몫 \[
G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\] 의 다항식 결합이 된다.

전이 원리를 고려하면 이로부터 다음이 얻어진다.

\emph{정리 VI: 다항식으로 이루어진 모든 정역 $\Jdom_{n\rho}$에는 적어도 하나의 특별한 유리기저, 곧 인볼루션기저가 존재한다. 이 기저는 $\Jdom_{n\rho}$의 모든 다항식을 인볼루션기저의 함수들로 유리적으로 나타낼 때 분모에는 하나의 고정된 함수(그에 대응하는 인볼루션형식의 최고차항의 계수)의 거듭제곱만이 나타나도록 하는 성질을 갖는다.}

\section*{\protect\NFolio{6}{181}§~9. 다항식으로 이루어진 상대정수적 영역 $\Gdom_{n\rho}$.}

이하에서는 정역과 체 사이의 중간 단계를 이루는, 다항식으로 된 특수한 정역들을 고찰한다.

다항식으로 이루어진 정역 $\Gdom_{n\rho}$가 다음 조건을 만족할 때 이를 “상대정수적 영역”이라 한다:

\emph{4a) $\Gdom_{n\rho}$는 $F(x)$와 $G(x)$ --- 여기서 $G(x)\ne0$ --- 와 함께, 몫 $F(x):G(x)$가 부정원들에 대하여 정수적, 즉 다항식일 때, 그리고 그때에만 언제나 이 몫도 포함한다.}

우선 상대정수적 영역이 유리함수체 $\Kfield_{n\sigma}$ ($\sigma\ge \rho$)의 다항식 전체와 동일함을 증명해야 한다.

$\Kfield_{n\rho}$를 $\Gdom_{n\rho}$를 포함하는 최소 체라 하자. $\Kfield_{n\rho}$의 모든 함수 $f(x)$는 $\Gdom_{n\rho}$의 두 다항식의 몫으로 나타낼 수 있다: \[
f(x)=F_1(x):F_2(x),
\] 여기서는 0차 다항식도 허용한다. $f(x)$가 다항식이면 조건 4a)에 따라 $\Gdom_{n\rho}$에 속한다. 또한 $\Gdom_{n\rho}$는 그 밖의 다항식을 포함할 수 없으므로, \emph{모든 상대정수적 영역 $\Gdom_{n\rho}$는 이를 포함하는 최소 체의 다항식 전체와 동일하다.}

거꾸로 $\Kfield_{n\sigma}$를 임의의 유리함수체(즉 주어진 어떤 계를 포함하는 최소 체일 필요는 없는 체)라 하고, $\mathfrak J$를 $\Kfield_{n\sigma}$에 포함되는 다항식 전체라 하자. $\mathfrak J$는 정역의 조건 1, 2, 3과 조건 4a)를 만족하므로 상대정수적 영역이다. 즉 \emph{체 $\Kfield_{n\sigma}$에 포함되는 다항식 전체는 상대정수적 영역 $\Gdom_{n\rho}$ ($\rho\le\sigma$)를 이룬다.}\srcfn{*)}{$\rho=0$일 수도 있다. 즉 $\Kfield_{n\sigma}$의 다항식 전체가 계수영역 $\Omega$의 원소들로 이루어질 수도 있다.}

더 나아가 상대정수적 영역이 Hilbert가 도입한 “상대적으로 정수적인 함수들의 정역”과 동일함을 보인다.\srcfn{**)}{D.~Hilbert: Mathematische Probleme. 1900년 파리 강연, 문제 14 (Göttinger Nachrichten 1900).}

다음을 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1(x)\cdots G_k(x)
\end{array}
\] $\Gdom_{n\rho}$의 유리기저라 하자. 조건 1, 2, 3, 4a)에 따라 다항식 (1)의 유리 결합 가운데 부정원들에 대하여 정수적, 즉 다항식이 되는 모든 것은 $\Gdom_{n\rho}$에 속한다. 거꾸로 $\Gdom_{n\rho}$의 \NFolio{6}{182}모든 다항식은 유리기저의 개념에 따라 다항식 (1)로 유리적으로 나타낼 수 있다. 따라서 $\Gdom_{n\rho}$는 \emph{다항식 (1)의 유리 결합 가운데 부정원들에 대하여 정수적, 즉 다항식인 것들의 전체와 동일하다.} 이로써 특수한 유리기저에서 출발하는 Hilbert의 정의를 얻는다. 반면 우리의 정의는 이 영역의 추상적 성질들만을 사용한다.

상대정수적 영역의 경우에는 §~8에서 일반 정역에 대하여 제시한 공약수의 정의가 간단해진다:

$F(x),G(x)$를 $\Gdom_{n\rho}$의 두 다항식이라 하고, $L(x)$를 이 다항식들의 공약수라 하자. $L(x)$가 $\Gdom_{n\rho}$에 속할 때, 그리고 그때에만 $L(x)$를 \emph{$\Gdom_{n\rho}$에서의 공약수}라 한다.

몫 $F(x):L(x)$와 $G(x):L(x)$가 속한다는 것은 이때 조건 4a)에서 따르기 때문이다.

상대정수적 영역의 또 하나의 본질적 성질은 “$\Gdom_{n\rho}$에 관하여 대수적으로 정수적인 것”의 개념을, 대수적 수체나 체 $\Omega(x_1\cdots x_n)$에 관하여 알려진 것과 똑같이 임의의 방정식을 통해 정의할 수 있다는 점이다.

\emph{정의 V: 한 양 $\xi$가, 최고차항의 계수는 단위원이고 나머지 계수들은 $\Gdom_{n\rho}$의 다항식인 어떤 방정식을 만족할 때, 이를 $\Gdom_{n\rho}$에 관하여 대수적으로 정수적이라고, 또는 상대대수적으로 정수적이라고도 한다.}

상대대수적으로 정수적인 양 $\xi$가 이를테면 방정식 \[
L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0
\] 을 만족한다고 하자. $L(z)$는 이를 포함하는 최소 체 $\Kfield_{n\rho}$에 관하여 기약다항식 \[
M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x)
\] 로 나누어진다. 그런데 이 나누어짐으로부터 잘 알려진 Gauss 정리의 확장\srcfn{*)}{이를테면 J.~König: Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, B.~G.~Teubner, 1903), IX장, §~2 또는 Weber (kleine Ausgabe), §~20 참조.}에 따라 유리함수 $H_1(x)\cdots H_\mu(x)$가 $\Kfield_{n\rho}$의 다항식이며, 따라서 $\Gdom_{n\rho}$에 속함이 따른다. 이로써 상대대수적으로 정수적인 양 $\xi$의 정의를 기약방정식으로도 얻었다. 특히 $\Gdom_{n\rho}$의 모든 다항식 $F(x)$는 방정식 $z-F(x)=0$을 만족하므로 $\Gdom_{n\rho}$에 관하여 대수적으로 정수적이다.

또한 다항식으로 이루어진 정역 $\Jdom_{n\rho}$에 대해서는, 이를 포함하는 최소 체와 마찬가지로 이를 포함하는 최소 상대정수적 영역 $\Gdom_{n\rho}$가 다음 조건으로 정의된다는 점을 언급한다:

$\Gdom_{n\rho}$는 $\Jdom_{n\rho}$와 함께, $\Jdom_{n\rho}$의 두 다항식의 몫으로 나타낼 수 있는 모든 다항식 $H(x)$를, 그리고 오직 그러한 다항식만을 포함한다.

이 정의로부터 더 나아가 다음이 \NFolio{6}{183}따른다. $\Jdom_{n\rho}$의 모든 인볼루션형식과 인볼루션기저로부터, 기저의 모든 다항식이 $\Gdom_{n\rho}$에서 갖는 공약수를 많아야 하나 분리해 냄으로써 $\Gdom_{n\rho}$의 대응하는 인볼루션형식과 인볼루션기저가 생긴다.

$\Jdom_{n\rho}$와 $\Gdom_{n\rho}$는 이를 포함하는 동일한 최소 체 $\Kfield_{n\rho}$를 갖기 때문이다. 또한 $\Jdom_{n\rho}$의 모든 인볼루션형식은 $\Kfield_{n\rho}$의 한 인볼루션형식에 $\Jdom_{n\rho}$의 다항식을 곱하여 생긴다. 따라서 그 계수들은 $\Gdom_{n\rho}$에 속하지만, $\Gdom_{n\rho}$에서 공약수를 가질 수 있다.\srcfn{*)}{예를 들어 $x_1^2$과 $x_1x_2$의 모든 다항식 결합으로 이루어진 정역 $\Jdom_{22}$에 대해서는 다음 인볼루션형식이 얻어진다: \[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\] $x_1^2$은 $\Jdom_{22}$에, 따라서 더더욱 이를 포함하는 최소 상대정수적 영역 $\Gdom_{22}$에 속하고, 그러므로 $\Gdom_{22}$에서 공약수이다. 이에 따라 $\Gdom_{22}$의 인볼루션형식으로 다음이 얻어진다: \[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

끝으로 상대정수적 영역 $\Gdom_{n\rho}$의 \emph{사상영역}은 §~7에 따라 다시 다항식으로 이루어진 정역 $\Jdom^*_{\rho\rho}$이지만, 반드시 상대정수적 영역일 필요는 없다는 점을 언급한다. 실제로 $F(x)$와 $G(x)$가 $\Gdom_{n\rho}$의 두 다항식이고 그 몫이 다항식이 아니어서 $\Gdom_{n\rho}$에 속하지 않으면, 몫 $F^*(x):G^*(x)$도 $\Jdom^*_{\rho\rho}$에 속하지 않는다. 그러나 몇몇 부정원의 특수화로 생기는 이 몫은 얼마든지 다항식일 수 있으며, 그러면 $\Jdom^*_{\rho\rho}$에서는 조건 4a)가 성립하지 않는다.\srcfn{**)}{예를 들어 $\Gdom_{32}$가 $F=x_1^2x_2$, $G=x_1^2(1+x_3)$의 유리 결합인 모든 다항식으로 이루어져 있다고 하자. 허용되는 특수화 $x_3=0$은 $F^*:G^*=x_2$를 주지만, $F:G$는 다항식이 아니다. 따라서 $\Jdom^*_{22}$는 상대정수적 영역이 아니다.}

\section*{§~10. 제1종 상대정수적 영역과 그 정기저.}

§~9 (정의 V)에서 도입한 “상대대수적으로 정수적인 것”의 개념을 이용하면 유한 정역인 상대정수적 영역의 한 부류를 제시할 수 있고, 따라서 D.~Hilbert가 제기한 문제(Mathematische Probleme, 문제 14)에 적어도 이 부류에 대해서는 긍정적으로 답할 수 있다. 다음 정의를 둔다.

\emph{정의 VI: $\Ssys_{n\rho}$의 유한 개 다항식으로 된 집합을 사용하여 $\Ssys_{n\rho}$의 모든 다항식을 이 유한 개 다항식의 $\Omega$-계수 다항식 결합으로 나타낼 수 있을 때, 이 유한 개 다항식을 정기저라 한다. 다항식으로 이루어진 정역이 정기저를 가지면 이를 유한 정역이라 한다.}

인볼루션기저가 정기저임을 보이게 될 상대정수적 영역의 부류를 다음 정의에 따라 제1종 상대정수적 영역이라 부른다.

\emph{정의 VII: 상대정수적 영역 $\Gdom_{n\rho}$는, $x_1\cdots x_\rho$의 임의의 모든 다항식($\Omega$의 계수를 갖는)이 $\Gdom^*_{\rho\rho}$에 대하여 대수적으로 정수적으로 종속되는 상대정수적 영역 $\Gdom^*_{\rho\rho}$를 사상영역으로 가질 때, 제1종이라 한다.}

\NFolio{6}{184}실제로 이 정의에 따르면 부정원 $x_1\cdots x_\rho$와 따라서 선형형식 $u(x)=u_1x_1+\cdots+u_\rho x_\rho$도 $\Gdom^*_{\rho\rho}$에 대하여 대수적으로 정수적으로 종속된다. 그러므로 근 $z=u(x)$를 갖는 기약다항식 --- 이를 포함하는 최소 체 $\Kfield^*_{\rho\rho}$의 인볼루션형식 --- 은 최고차항의 계수가 1이고 나머지 계수들은 $\Gdom^*_{\rho\rho}$의 다항식이다. 따라서 이는 동시에 $\Gdom^*_{\rho\rho}$의 인볼루션형식이며, $\Gdom^*_{\rho\rho}$에는 다른 인볼루션형식이 존재할 수 없다. 전이 원리에 따라 $\Gdom_{n\rho}$도 최고차항의 계수가 1인 인볼루션형식을 갖는다. 정리 VI에 따라 $\Gdom_{n\rho}$의 모든 다항식을 그에 대응하는 인볼루션기저로 유리적으로 나타낼 때 분모에는 이 최고차항의 계수만 들어가므로, 인볼루션기저는 정기저가 된다. 즉,

\emph{정리 VII. 모든 제1종 상대정수적 영역은 유한 정역이다. 정기저는 그 상대정수적 영역을 특징짓는 사상영역에서 얻은 인볼루션기저로 주어진다. 특히 제1종 상대정수적 영역 $\Gdom_{\rho\rho}$의 정기저는 $\Gdom_{\rho\rho}$의 유일하게 정의되는 인볼루션기저로 주어진다.}

제1종 상대정수적 영역에 대한 한 판정법을 더 제시한다. $\Gdom_{n\rho}$가 제1종이고 $\Gdom_{n\rho}$의 한 정기저가 다음으로 주어진다고 하자: \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& F_1(x),F_2(x),\ldots,F_k(x).
\end{array}
\] 그러면 Hilbert의 보조정리\srcfn{*)}{D.~Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), §~1. (거기서는 동차다항식에 대해서만 진술된 보조정리이지만 비동차다항식에도 똑같이 성립한다.)}에 따라 $\Gdom_{n\rho}$에는 대수적으로 독립인 $\rho$개의 다항식 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x),G_2(x),\ldots,G_\rho(x)
\end{array}
\] 가 존재한다. 다항식 (1), 따라서 $\Gdom_{n\rho}$의 모든 다항식은 다항식 (2)에 대하여 대수적으로 정수적으로 종속된다. 사상영역 $\Gdom^*_{\rho\rho}$의 모든 다항식에 대해서도, 그에 대응하는 다항식 \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\end{array}
\] 에 관하여 같은 사실이 성립한다.

따라서 정의 VII에 의해 $x_1\rcdots x_\rho$의 임의의 모든 다항식도 다항식 (3)에 대하여 대수적으로 정수적으로 종속된다.

이제 거꾸로 임의의 상대정수적 영역 $\Gdom_{n\rho}$의 한 사상영역 $\Jdom^*_{\rho\rho}$가 다항식 (\NFolio{6}{185}3)을 $\rho$개 포함하고, $x_1\rcdots x_\rho$의 모든 다항식이 이들에 대하여 대수적으로 정수적으로 종속된다고 하자. 그러면 이로부터 $\Jdom^*_{\rho\rho}$가 상대정수적 영역 $\Gdom^*_{\rho\rho}$임이 나오고, 더 나아가 $\Gdom^*_{\rho\rho}$와 따라서 $\Gdom_{n\rho}$가 제1종임을 보이겠다.

실제로 $F^*(x)$를 $\Jdom^*_{\rho\rho}$를 포함하는 최소 체 $\Kfield^*_{\rho\rho}$의 한 다항식이라 하자. 가정에 따라 이는 다항식 (3)에 대하여 대수적으로 정수적으로 종속된다. 그러면 $\Kfield_{n\rho}$의 대응하는 함수는 $\Gdom_{n\rho}$의 $\rho$개 다항식에 대하여 대수적으로 정수적으로 종속되므로 다항식 $F(x)$이고, 따라서 $\Gdom_{n\rho}$에 속한다. 그러므로 $F^*(x)$는 $\Jdom^*_{\rho\rho}$에 속한다. 따라서 사상영역 $\Jdom^*_{\rho\rho}$는 $\Kfield^*_{\rho\rho}$의 모든 다항식을 포함하여 상대정수적 영역 $\Gdom^*_{\rho\rho}$이다. 그런데 $\Gdom^*_{\rho\rho}$와 따라서 $\Gdom_{n\rho}$에 대해서는 가정과 정의 V 및 VII로부터 이들이 제1종임이 곧바로 따른다. 즉,

\emph{제1종 상대정수적 영역 $\Gdom_{n\rho}$는 한 사상영역 $\Jdom^*_{\rho\rho}$에 $\rho$개의 다항식이 존재하여 $x_1\rcdots x_\rho$의 임의의 모든 다항식이 이들에 대하여 대수적으로 정수적으로 종속된다는 성질로 특징지어진다. 이 가정으로부터 사상영역은 상대정수적 영역임이 나온다.}\srcfn{*)}{예를 들어 §~9의 마지막 주에서 언급한 영역 $\Gdom_{32}$에서는 허용되는 특수화 $x_1=1$이 두 다항식 $F^*=x_2$, $G^*=1+x_3$을 주며, $x_2,x_3$의 임의의 모든 다항식은 이들에 대하여 대수적으로 정수적으로 종속된다. 따라서 $\Gdom_{32}$는 제1종이고, 이때 $F(x)$와 $G(x)$가 정기저이다.}

\section*{§~11. 대수적 정수적 종속에 관한 보조정리.}

이제 $x_1\rcdots x_\rho$의 임의의 모든 다항식이 $x_1\rcdots x_\rho$의 $\rho$개 다항식 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x)
\end{array}
\] 에 대하여 대수적으로 정수적으로 종속되기 위한 판정법을 제시한다.

다항식 (1)이 특별히 동차형식들이라면, (1)을 0으로 만드는 모든 특수한 값의 계에 대하여 대수적으로 정수적으로 종속되는 모든 형식도 동시에 0이 된다. 특히 $x_1\rcdots x_\rho$도 모두 0이 된다.

따라서 형식 (1)은 \[
x_1=0,\ldots,x_\rho=0
\] 이외의 어떤 값의 계에서도 동시에 0이 될 수 없다. 그러므로 그 종결식은 0이 아니어야 한다.

거꾸로 \NFolio{6}{186}이 조건은 충분하기도 하며, 다음 보조정리에 따라 비동차다항식으로 확장할 수 있다.

\emph{보조정리: $x_1\rcdots x_\rho$의 임의의 모든 다항식이 $x_1\rcdots x_\rho$의 $\rho$개 다항식 \[
\tag{1} G_1^*(x)\rcdots G_\rho^*(x)
\] 에 대하여 대수적으로 정수적으로 종속되기 위한 충분조건은, 다항식 (1)의 최고차항들} \[
H_1^*(x)\rcdots H_\rho^*(x)
\] \emph{의 $x_1\rcdots x_\rho$에 관한 종결식이 0이 아닌 것이다:} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& \displaystyle R_0=\left[\begin{array}{c} H_1^*\rcdots H_\rho^*\\ x_1\rcdots x_\rho\end{array}\right]\ne0.
\end{array}
\] \emph{동차형식 (1)에 대해서는 조건 (2)가 필요조건이다.}\srcfn{*)}{종결식 이론에 관해서는 F.~Mertens, Zur Theorie der Elimination (제I부, 제II부), Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. 제IIa부, 제108권 (1899) 참조. (J.~König, Theorie d. algebr. Größen, 제VI장에 일부 재수록.)}

증명을 위하여 다음 다항식들을 만든다: \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \begin{gathered}
\bar G_1^*(x)=G_1^*(x)-\lambda_1,\ldots,\bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
\bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\end{array}
\] 여기서 $\lambda_1\rcdots\lambda_\rho,\mu$는 부정원이고, $\Phi^*(x)$는 $x_1\rcdots x_\rho$의 임의의 다항식이다. 다항식 (3)의 $x_1\rcdots x_\rho,1$에 관한 종결식\srcfn{**)}{즉 다른 부정원 $x_0$을 사용하여 다항식 (3)을 $x$에 관한 차수가 유지되도록 동차화했을 때 $x_1\rcdots x_\rho x_0$에 관한 동차 종결식이다.}이 다음으로 주어진다고 하자: \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& \displaystyle R(\lambda,\mu)=\left[\begin{array}{cc} \bar G_1^*\rcdots \bar G_\rho^*\bar\Phi^*\\ x_1\rcdots x_\rho\quad 1\end{array}\right];
\end{array}
\] 이는 $\lambda_1\rcdots\lambda_\rho,\mu$의 다항함수이다. 이제 F.~Mertens에 따르면 (4)를 $\mu$의 거듭제곱으로 전개했을 때 최고차항의 계수를 명시적으로 제시할 수 있다.\srcfn{***)}{앞의 글 §~3 (정리 I의 증명), 그리고 명시적으로는 §~6 (종결식 $R$의 항 가운데 주어진 거듭제곱곱 $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$을 인자로 포함하는 모든 항의 총체를 정함). 우리의 경우에는 $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, $a_{\sigma\sigma}=(-\mu)$로 둔다. König, VI장, §~9에 재수록.} 다음을 얻는다: \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& (-1)^\tau\cdot R(\lambda,\mu)=R_0^\sigma\cdot\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\end{array}
\] 여기서 $A_1(\lambda)\rcdots A_\tau(\lambda)$는 $\lambda_1\rcdots\lambda_\rho$와 다항식 (3)의 계수들에 관한 정수계수 다항함수이다. 이 전개는 우선 가정 (2) $R_0\ne0$ 아래에서 $R(\lambda,\mu)$도 항등적으로 0일 수 없음을 보여 준다. 또한 $x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$에 관한 항등식 \[
R(\lambda,\mu)\equiv0\pmod{\bar G_1^*(x),\ldots,\bar G_\rho^*(x),\bar\Phi^*(x)}
\] 은 치환 \[
\lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x)
\] 에 따라 다음으로 바뀐다: \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle R(G_i^*(x),\Phi^*(x))=R_0^\sigma\cdot\Phi^{*\tau}(x)+A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots\\
& \displaystyle\qquad +A_\tau(G_i(x))=0,
\end{array}
\] 이로써 보조정리가 증명되었다. 실제로 가정에 따라 $R_0$은 $\Omega$의 한 수이다.

\section*{§~12. 다항식으로 이루어진 정칙계 $\Ssys_{n\rho}$의 정기저.}

§~11의 \NFolio{6}{187}보조정리는 §~10의 결론과 함께 다음 사실을 곧바로 준다.

\emph{$\Gdom_{n\rho}$의 한 사상영역 $\Jdom^*_{\rho\rho}$ 안에 최고차항들의 동차 종결식이 항등적으로 0이 아닌 --- $R_0\ne0$ --- $\rho$개의 다항식이 존재한다면, $\Gdom_{n\rho}$는 제1종이고 따라서 유한 정역이며, 인볼루션기저가 그 정기저이다.}

이제 조건 $R_0\ne0$은 보조정리에 힘입어 정기저의 존재에 대한 두 번째 증명을 가능하게 한다. 이 증명은 본질적으로 D.~Hilbert가 제시한 것으로서\srcfn{*)}{Über die vollen Invariantensysteme, §~2. Hilbert의 경우에는 불변식체의 정기저가 다른 방법으로 이미 존재한다고 가정하고, 이 기저를 한 체의 대수적 정수인 양들에 대한 Kronecker 기본계로 해석하는 일만을 다룬다.}, 인볼루션기저 자체를 식별해 주지는 않지만 그 대신 위 성질을 갖는 모든 계 $\Ssys_{n\rho}$에 한결같이 적용된다.

실제로 $R_0\ne0$이고 따라서 대수적으로 독립인 $\Ssys^*_{\rho\rho}$의 $\rho$개 다항식이 다음과 같이 주어졌다고 하자. \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x).
\end{array}
\] 보조정리에 따르면 $x_1\rcdots x_\rho$의 임의의 다항식, 특히 $\Ssys^*_{\rho\rho}$를 포함하는 최소 체 $\Kfield^*_{\rho\rho}$의 모든 다항식은 다항식 (1)에 대하여 대수적으로 정수적으로 종속된다. 따라서 이에 대응하는 $\Ssys_{n\rho}$의 다항식이 \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x)\rcdots G_\rho(x),
\end{array}
\] 라면, 전이 원리에 따라 $\Ssys_{n\rho}$를 포함하는 최소 체 $\Kfield_{n\rho}$의 모든 다항식, 따라서 특히 $\Ssys_{n\rho}$의 모든 다항식은 다항식 (2)에 대하여 대수적으로 정수적으로 종속된다. 거꾸로 $\Kfield_{n\rho}$의 함수 가운데 다항식 (2)에 대하여 대수적으로 정수적으로 종속되는 것은 모두 다항식이다. 그러므로 (§~4에 따라) $\Kfield_{n\rho}$를 $\Omega(G_1\rcdots G_\rho)$ 위의 대수적 체로 보면, $\Kfield_{n\rho}$의 다항식 전체 --- 상대정수적 영역 $\Gdom_{n\rho}$ --- 는 이 체의 대수적 정수인 \NFolio{6}{188}양들 전체와 일치한다. $G(x)$를 $\Kfield_{n\rho}$의 다항식으로서 (2)를 유리기저로 보충하는 것이라 하고, $D(x)$를 $G(x)$가 $\Omega(G_1\rcdots G_\rho)$에 관하여 만족하는 $k$차 기약방정식의 판별식이라 하자. 그러면 $\Kfield_{n\rho}$의 모든 다항식, 특히 $\Ssys_{n\rho}$의 모든 다항식 $F(x)$은 대수적 정수인 양으로서 다음 표현을 갖는다. \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \displaystyle F(x)=\frac{\Gamma_1(G_i)\cdot G(x)^{k-1}+\Gamma_2(G_i)\cdot G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\end{array}
\]

이제 $F(x)$가 $\Ssys_{n\rho}$의 모든 다항식을 두루 달리게 하자. 이때 해당 함수 $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$로 이루어진 계에 Hilbert의 가군 기저 정리 I (Math. Ann. 36)를 적용하면, $\Ssys_{n\rho}$의 유한개의 다항식 \[
\begin{array}{@{}l@{\quad}c@{}}
(4)& F_1(x),F_2(x),\ldots,F_\lambda(x)
\end{array}
\] 이 존재함을 알 수 있다. 그리하여 $\Ssys_{n\rho}$의 모든 다항식은 다음 표현을 갖는다. \[
\begin{array}{@{}l@{\quad}c@{}}
(5)& F(x)=A_1(G_i)F_1(x)+A_2(G_i)\cdot F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\end{array}
\] 여기서 $A_1\rcdots A_\lambda$는 $G_i(x)$의 다항식이다. 따라서 다항식 (2)와 (4)는 $\Ssys_{n\rho}$의 한 정기저를 이룬다. 즉,

\emph{정리 VIII: 다항식으로 이루어진 계 $\Ssys_{n\rho}$의 한 사상계 $\Ssys^*_{\rho\rho}$ 안에 최고차항들의 종결식이 항등적으로 0이 아닌 --- $R_0\ne0$ --- $\rho$개의 다항식이 존재한다면, $\Ssys_{n\rho}$는 한 정기저를 갖는다.}

이 정리는 쉽게 일반화할 수 있다. $R_0\ne0$인 $\rho$개의 다항식 (1)이 $\Ssys^*_{\rho\rho}$를 포함하는 최소 정역 $\Jdom^*_{\rho\rho}$에 속하기만 하면 충분하다. 실제로 정리 VIII에 이르는 추론은 이 경우에도 표현 (5)가 성립함을 보여 준다. 그런데 정의에 따라 최소 포함 정역 $\Jdom_{n\rho}$의 모든 다항식 $L(x)$은 $\Ssys_{n\rho}$의 유한개의 다항식 --- 이 다항식들은 $L(x)$에 따라 달라진다 --- 으로 다항식적으로 나타낼 수 있다. 따라서 $\Ssys_{n\rho}$에는 $\sigma$개의 다항식 \[
\begin{array}{@{}l@{\quad}c@{}}
(6)& K_1(x),K_2(x),\ldots,K_\sigma(x)
\end{array}
\] 이 존재하여, 다항식 $G_i(x)$는 (6)의 다항식 결합이 된다. 그러므로 (6)과 (4)가 한 정기저를 이룬다. 다음 정의를 도입하자.

\emph{정의 VIII: 다항식으로 이루어진 계 $\Ssys_{n\rho}$를 포함하는 최소 정역의 한 사상영역에 최고차항들의 종결식이 항등적으로 0이 아닌 --- $R_0\ne0$ --- $\rho$개의 다항식이 존재할 때, $\Jdom^*_{\rho\rho}$를 정칙이라고 한다.}

그러면 다음이 성립한다.

\emph{정리 IX: 다항식으로 이루어진 모든 정칙계 $\Ssys_{n\rho}$는 한 정기저를 갖는다.}\srcfn{*)}{정기저가 없는 비정칙계가 존재한다는 것을 Hilbert는 한 예로 보였다(Gött. Nachr. 1891, 233쪽). 다음 예는 조금 더 간단하다. \[
\Ssys_{22}=x_1,
x_1x_2,
x_1x_2^2,
\ldots,
x_1x_2^\nu
\ldots\quad\text{무한히 계속}
\] 여기서 정기저의 존재는 다음 항등식들이 성립하도록 하는 양의 정수 $\nu$가 존재한다는 것과 동치이다. \[
x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\cdots(x_1x_2^\nu)^{i_\nu}.
\qquad(\sigma=1,2,\ldots).
\] $x_1,x_2$에 관한 차수를 비교하면 이미 $\sigma=1$에서 지수들에 대한 두 조건방정식 \[
1=i_0+i_1+i_2+\cdots+i_\nu,
\qquad
\nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\] 을 얻는데, 이는 명백히 음이 아닌 정수해를 갖지 않는다. 따라서 $\Ssys_{22}$는 정기저를 갖지 않는다.}

이제 인볼루션에 대해 §~5에서 한 것과 유사하게 정칙계를 \NFolio{6}{189}기하학적으로 해석한다. 이를 위해 그곳의 (7)에서와 같이 방정식계 \[
\begin{array}{@{}l@{\quad}c@{}}
(7)& L^*(x)-L^*(\xi)=0,
\end{array}
\] 을 고찰하되, $L^*(x)$가 $\Jdom^*_{\rho\rho}$의 모든 다항식을 두루 달리게 한다. $x_0,\xi_0$을 사용하여 동차화하면, (7)이 동차형식들 사이의 다음 방정식계로 옮겨간다고 하자. \[
\begin{array}{@{}l@{\quad}c@{}}
(8)& \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\end{array}
\] 여기서 $H^*(x)$가 $L^*(x)$의 최고차항들을 나타낼 때 다음 관계가 성립한다. \[
\begin{array}{@{}l@{\quad}c@{}}
(9)& H^*(x)\equiv M^*(x)\ \text{mod.}\ x_0.
\end{array}
\]

$\Jdom^*_{\rho\rho}$의 \emph{기본점}이라 함은(§~5의 주 참조) (8)의 해 가운데 $x$와 독립인 것, 곧 $x$에 켤레인 열들과 다른 것을 말한다. 따라서 기본점은 $\xi_1=0,\ldots,\xi_\rho=0$과 다른 값의 계로서 다음을 동시에 만족하는 것이다. \[
\xi_0^m=0,
\qquad M^*(\xi)=0
\] 또는 (9)에 따라 \[
\xi_0=0,
\qquad H^*(\xi)=0.
\]

이제 $R_0\ne0$인 $\rho$개의 형식 $H^*(\xi)$, 곧 공통해를 갖지 않는 형식들이 존재한다면, $\Jdom^*_{\rho\rho}$는 기본점을 가질 수 없다. 특히 $\Ssys^*_{\rho\rho}$가 동차형식들로 이루어져 있다면, $R_0\ne0$일 때 $\Ssys^*_{\rho\rho}$ 역시 기본점을 가질 수 없다. 그러한 기본점은 동시에 $\Jdom^*_{\rho\rho}$의 기본점일 것이기 때문이다. 그러나 그 역도 성립한다. \NFolio{6}{190}이를 위해 모든 형식 $H^*(x)$로 이루어진 계 $\Jdom(H^*)$를 고찰하면, 이 역시 한 정역을 이룬다.

그러므로 Hilbert의 가군 기저 정리 I와 Hilbert 보조정리(§~10의 인용 참조)로부터, 그 소멸이 $\Jdom(H^*)$의 모든 형식의 소멸을 수반하는 $\Jdom(H^*)$의 $\rho$개 형식이 존재함을 얻는다. 이제 $\Jdom^*_{\rho\rho}$가 기본점을 갖지 않는다면 이 $\rho$개 형식은 동시에 0이 될 수 없으므로, 그 종결식은 $R_0\ne0$이다.

따라서 다음이 성립한다.

\emph{다항식으로 이루어진 정칙계 $\Ssys_{n\rho}$는, 이를 포함하는 최소 정역의 한 사상영역 $\Jdom^*_{\rho\rho}$가 기본점을 갖지 않는다는 성질로 특징지어진다. 동차형식으로 이루어진 정칙계 $\Ssys^*_{\rho\rho}$의 경우에는 계 자체가 이미 기본점을 갖지 않는다.}\srcfn{*)}{앞의 주에서 제시한 비정칙계 $\Ssys_{22}$는 다음 기본점을 갖는다. \[
\xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{§~13. 제1종 상대정수적 영역과 정칙계의 예.}

1. 제1종 상대정수적 영역 $\Gdom_{nn}$의 첫 번째 예로, \emph{주어진 순열군 $G$를 허용하는 $x_1\rcdots x_n$의 다항식 전체}, 곧 한 Lagrange 종영역의 다항식 전체를 고찰한다. $x_1\rcdots x_n$은 항등식 \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0\quad(k=1,2,\ldots,n)
\end{array}
\] 에 따라 $\Gdom_{nn}$에 속하는 기본대칭함수들에 대하여 대수적으로 정수적이므로, 정의 V에 따라 $\Gdom_{nn}$에 대하여 대수적으로 정수적으로 종속된다. 따라서 $\Gdom_{nn}$은 제1종이다. 더 나아가 $\Gdom_{nn}$은, 그 원소들이 동차형식이고 $n=\rho$이므로, 제1종 영역으로서(§~10의 결론에 따라) 한 정칙계를 이룬다. 실제로 (1)에 의해 기본대칭함수들의 종결식 $R_0$은 항등적으로 0이 될 수 없으며, 종결식 이론의 계산 규칙에 따르면 $R_0$는 $\pm1$이 된다. $\Gdom_{nn}$의 \emph{인볼루션형식}은 --- $\Gdom_{nn}$이 제1종이고 $n=\rho$이므로 --- 대응하는 Lagrange 종영역의 인볼루션형식으로서 유일하게 정해진다. 이 영역에서 $x_1\rcdots x_n$에 켤레인 양들은 군 $G$의 순열들로 생기므로, 이 인볼루션형식은 다음과 같다. \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\end{array}
\] 여기서 곱은 $G$의 \NFolio{6}{191}모든 순열에 걸쳐 취한다. (2)는 “군 $G$의 Galois 형식”을 나타낸다. 따라서 다음 사실이 성립한다.

\emph{순열군 $G$를 허용하는 $x_1\rcdots x_n$의 모든 다항식은 그 군의 Galois 형식의 계수 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$들의 다항식 결합이다.}

2. \emph{정칙계}의 예로 다항식으로 이루어진 계 $\Ssys_{n1}$, 곧 대수적으로 독립인 다항식을 하나만 포함하는 계를 고찰한다.

실제로 $\Ssys^*_{11}$을 $\Ssys_{n1}$의 한 사상계라 하고 \[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0),
\] 를 $\Ssys^*_{11}$의 한 다항식이라 하면, \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& R_0=a_0\ne0\text{\srcfnmark{*)}}
\end{array}
\] \srcfntext{*)}{Mertens, 앞의 글 §~5.} 가 된다. 그러므로 $\Ssys_{n1}$은 정의 VIII에 따라 정칙이며, 따라서 다음이 성립한다.

\emph{다항식으로 이루어진 모든 계 $\Ssys_{n1}$, 특히 한 부정원의 무한히 많은 다항식으로 이루어진 모든 계는 한 정기저를 갖는다.}\srcfn{**)}{따라서 정기저가 없는 가장 단순한 비정칙계는 계 $\Ssys_{22}$이다. 그러한 계가 실제로 존재한다는 것은 Hilbert의 예와 §~12의 주에 든 예가 보여 준다.}

3. 이제 계 $\Ssys_{n1}$을 상대정수적 영역 $\Gdom_{n1}$로 특수화한다. 이들은 정칙계이므로 §~12에 따라 제1종 상대정수적 영역이다. 따라서 그 정기저는 인볼루션기저로 주어지며, 이 기저는 동시에 이를 포함하는 최소 체 $\Kfield_{n1}$의 인볼루션기저이다. 그런데 §~6에 따르면 $\Kfield_{n1}$의 인볼루션기저의 임의의 함수는 동시에 최소기저이고 --- 우리는 이를 그 체의 Lüroth 함수라 불렀다 --- 인볼루션기저의 모든 함수는 이 Lüroth 함수에 일차분수식으로 종속된다. 우리의 경우 Lüroth 함수는 $\Gdom_{n1}$에 속하므로 다항식이다. 따라서 인볼루션기저의 다른 모든 다항식은 이 Lüroth 함수 $L(x)$에 일차분수식으로 종속되고, (3)에 따라 대수적으로 정수적으로, 따라서 정수적이며 선형적으로 종속된다. 그러므로 이 함수가 정기저가 된다. 여기에 $(u_1=1)$을 놓으면 $\Gdom^*_{11}$의 인볼루션형식은 \[
  \Psi^*(z)=L^*(z)-L^*(x),
\] 가 되며, 여기서도 $L(x)$가 정기저임이 드러난다. 따라서 다음이 성립한다.

\emph{상대정수적 영역 $\Gdom_{n1}$은 제1종이다. 그 정기저는 하나의 다항식, 곧 이를 포함하는 최소 체의 Lüroth 함수로 이루어진다.}

4. 상대정수적 영역 $\Gdom_{n1}$의 특수한 예로, $s$개 변수의 이차형식에 대한 다항 사영불변식들을 들 수 있다. 앞의 \NFolio{6}{192}결과와 일치하게, 이들은 잘 알려진 대로 그 형식의 행렬식 $|a_{ik}|$의 다항식 결합으로 나타낼 수 있다. 그리고 이 행렬식은 동시에 대응하는 불변식체의 Lüroth 함수이다.

\section*{§~14. 정수계수 다항식으로 이루어진 계.}

이제 지금까지 얻은 기저정리들을 정수성에 관하여 강화하고자 한다.

따라서 이하에서는 계수영역 $\Omega$를 (유한) 대수적 수체라 가정한다. 또한 $[\Omega]$는 $\Omega$ 안의 대수적 정수 전체를 나타내며, 이를 줄여서 정수라 부르기로 한다. 정수계수 다항식이란 $[\Omega]$의 계수를 갖는 다항식을 뜻한다. 이제부터 $F(x),G(x),\ldots$는 오직 정수계수 다항식만을 나타낸다.

§~7과 유사하게 정수계수 다항식으로 이루어진 여러 계를 고찰한다.

정수계수 다항식으로 이루어진 임의의 계를 정수계수계 $\Ssys_{n\rho}$라 부른다.

정수계수 선형족 $\Lsys_{n\rho}$은 $F_1(x)$과 $F_2(x)$를 포함할 때마다 $c_1,c_2$가 $[\Omega]$의 임의의 정수인 $c_1F_1(x)+c_2F_2(x)$도 항상 포함하는 정수계수계이다.

정수계수 정역 $\Jdom_{n\rho}$은 $F(x)$과 $G(x)$를 포함할 때마다 그 곱 $F(x)\cdot G(x)$도 항상 포함하는 정수계수 선형족이다.

정수계수 상대정수적 영역 $\Gdom_{n\rho}$은 $F(x)$과 $G(x)$를 포함하고 $G(x)\ne0$일 때, 그 몫 $F(x):G(x)$이 정수계수 다항식인 경우에 그리고 그 경우에만 이 몫도 포함하는 정역이다.

§~7에서와 마찬가지로, 정수계수계 $\Ssys_{n\rho}$를 포함하는 최소 정수계수 정역 $\Jdom_{n\rho}$은 $\Ssys_{n\rho}$의 유한개의 다항식에 대한 정수계수 다항식 결합으로 나타나는 모든 다항식 $H(x)$로 이루어진다.

이를 포함하는 최소 정수계수 상대정수적 영역 $\Gdom_{n\rho}$은 $\Ssys_{n\rho}$의 유한개의 다항식에 대한 유리결합으로 나타나는 모든 정수계수 다항식 $H(x)$로 이루어진다.

이제 기저정리들을 옮기자. 유리기저에 관해서는 오직 “유리적인 것”에만 기초하는 체, 최소 포함 체, 유리기저의 개념은 아무런 변화도 겪지 않는다는 점에 유의해야 한다. 더 나아가 정수계수계 $\Ssys_{n\rho}$의 사상계 $\Ssys^*_{\rho\rho}$를 다시 \NFolio{6}{193}정수계수계가 되도록 임의로 많은 방식으로 선택할 수 있다. 정수계수 선형족에서도 개수의 제한을 이끌어 내는 추론이 그대로 유지되므로 다음이 성립한다.

\emph{정리 V$'$: 모든 정수계수계 $\Ssys_{n\rho}$는 한 유리기저를 갖는다. 특히 정수계수 선형족 $\Lsys_{n\rho}$의 유리기저는 많아야 $\rho+1$개의 다항식을 포함하도록 선택할 수 있다.}

이제 다항식으로 이루어진 정역의 인볼루션기저(§~8)에 대응하는 것을 고찰한다. 이를 위해 \emph{양들의 열에 대한 대칭함수}의 정리를 \emph{정수성}에 관하여 다음 보조정리로 확장해야 한다.

\emph{보조정리. $n$개의 양들의 열 $(yz\cdots t)$} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)&
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1,\\
  y_2&z_2&\cdots&t_2,\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\end{array}
\] \emph{에 대한 정수계수 대칭다항식들은 그 가운데 유한개의 함수로 된 정수계수 다항함수이다. 구체적으로 그 유한개의 함수는 기본대칭함수} \[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\end{array}
\] \emph{와 함수} \[
\begin{array}{@{}l@{\quad}c@{}}
(3)&
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\end{array}
\] \emph{이며, 함수 (3)은 함수 (2)에 대하여 대수적으로 정수적이고 정수계수적으로 종속된다.}

실제로 $n$개의 양 $y_1\cdots
y_n$은 $\sigma_1(y)\cdots
\sigma_n(y)$에 대하여 대수적으로 정수적이고 정수계수적으로 종속된다. $z_1\cdots
z_n$과 $\sigma_1(z)\cdots
\sigma_n(z)$ 사이에도 같은 관계가 성립하며, 그 밖의 열들에도 마찬가지이다. 따라서 양들의 열 (1)에 대한 대칭함수체는 함수 (2)가 정하는 체 위의 대수적 체를 이루고, 이 체의 대수적으로 정수적이며 정수계수적인 양들은 양들의 열 (1)에 대한 정수계수 대칭다항식들과 일치한다. 그러므로 (3)을 Kronecker 기본계로 정하면 보조정리가 증명된다.

이제 $\Jdom_{n\rho}$을 정수계수 정역, $\Jdom^*_{\rho\rho}$을 정수계수 사상영역이라 하고 \[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\] 를 $\Jdom^*_{\rho\rho}$의 인볼루션형식이라 하자. 여기서 $G^*(x)$는 0차, 곧 $[\Omega]$의 한 수일 수도 있다. 그러면 함수 (2)에 대응하는 기본대칭함수들은 다음 몫들 \NFolio{6}{194}가운데 몇몇으로 주어진다. \[
\begin{array}{@{}l@{\quad}c@{}}
(4)&
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\end{array}
\] 보조정리에 따라 함수 (3)은 (2)에 대하여 대수적으로 정수적이고 정수계수적으로 종속된다. 그러므로 대수적 정수인 계수를 갖는 다항식에 대한 Gauss 정리의 확장에 의해, (3)에 대응하는 $\Kfield^*_{\rho\rho}$의 함수들은 \[
\begin{array}{@{}l@{\quad}c@{}}
(5)&
  K_\lambda^*(x):(G^*(x))^\sigma,
\end{array}
\] 로 주어진다. 여기서 $K_\lambda^*(x)$는 $\Kfield^*_{\rho\rho}$의 정수계수 다항식이다. 따라서 $K_\lambda^*(x)$는, 상대정수적 영역을 다루는 경우, 그 영역에 속하고, 일반적으로는 $\Jdom^*_{\rho\rho}$의 다항식들의 몫이다.

이제 $F^*(x)$가 $\Jdom^*_{\rho\rho}$의 임의의 정수계수 다항식이면 \[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr)
\] 이고, 따라서 $i\cdot F^*(x)$는 양들의 열 $x,x^{(1)},\ldots,x^{(i-1)}$에 대한 정수계수 대칭다항식이 된다.

보조정리와 전이 원리에 따라 다음이 성립한다.

\emph{정리 VI$'$: 정수계수 정역 $\Jdom_{n\rho}$에서는 각 인볼루션형식이 하나의 특별한 유리기저를 정하며, $\Jdom_{n\rho}$의 모든 다항식 $F(x)$은 다음 표현을 갖는다.} \[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\] \emph{여기서 $\Gamma$는 정수계수 다항함수이다. 정수계수 상대정수적 영역 $\Gdom_{n\rho}$의 사상영역도 정수계수 상대정수적 영역 $\Gdom^*_{\rho\rho}$인 경우, 분모 $H(x)$는 대응하는 인볼루션형식의 최고차항의 계수로 주어진다.}

\section*{§~15. 제1종 정수계수 상대정수적 영역과 정수계수 정칙계.}

정수계수계에서는 정기저 대신 정수계수 정기저를 사용한다. 이는 그 계의 유한개의 정수계수 다항식으로서, 계의 모든 정수계수 다항식을 이 유한개에 대한 정수계수 다항식 결합으로 나타낼 수 있게 하는 것을 말한다.

정수계수 정기저에 관한 정리들은 본질적으로 앞의 정리들과 나란히 진행되며, 증명만 약간 수정하면 된다.

먼저 정의 V(§~9)를 그대로 옮길 수 있다.

\NFolio{6}{195}\emph{정의 V$'$: 한 양 $\xi$는, 최고차항의 계수가 $[\Omega]$의 한 단원이고 나머지 계수들이 $\Gdom_{n\rho}$의 다항식인 어떤 방정식을 만족할 때, 정수계수 상대정수적 영역 $\Gdom_{n\rho}$에 관하여 대수적으로 정수적이고 정수계수적이라고 한다.}

실제로 대수적 정수인 계수를 갖는 다항식에 대한 Gauss 정리의 확장은 §~9에서와 마찬가지로 이로부터 기약방정식에 의한 정의를 얻을 수 있음을 보여 준다.

정의 V$'$로부터 정의 VII도 옮길 수 있다.

\emph{정의 VII$'$: 정수계수 상대정수적 영역 $\Gdom_{n\rho}$은, $x_1\rcdots x_\rho$의 임의의 정수계수 다항식이 모두 $\Gdom^*_{\rho\rho}$에 대하여 대수적으로 정수적이고 정수계수적으로 종속되는 상대정수적 영역 $\Gdom^*_{\rho\rho}$을 사상영역으로 가질 때, 제1종이라 한다.}

이 제1종 영역들의 유한성을 보이기 위해, 먼저 §~10에서와 마찬가지로 정의로부터 인볼루션형식의 최고차항의 계수가 $[\Omega]$의 한 단원임이 따른다는 점에 유의한다.

따라서 정리 VI$'$ (§~14)에 의해 $\Gdom_{n\rho}$의 모든 다항식 $F(x)$은 다음 표현을 갖는다. \[
  F(x)=\frac{\Gamma(H_1(x)\rcdots H_\sigma(x))}{i}.
\] 이제 정수계수 다항식 $\Gamma(H_1\rcdots H_\sigma)$들로 이루어진 계에, 정수 계수에 대하여 진술된 Hilbert의 정수계수 가군 기저 정리 II (Math. Ann. 36)를 대수적 정수계수 다항식으로 확장한 형태로 적용한다.\srcfn{*)}{$w_1\rcdots w_k$가 $\Omega$의 대수적 정수들에 대한 한 기본계이고 \[
  \Gamma(H_1\rcdots H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\] 로 놓으면, $\Gamma_1(H)\rcdots \Gamma_k(H)$는 보통 정수 계수를 갖는다. 형식 $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$로 이루어진 계에 정리 II를 적용하면 이 확장의 타당성이 곧바로 따른다.} 그러면 정수계수 정기저의 존재가 드러난다. 즉,

\emph{정리 VII$'$: 모든 제1종 정수계수 상대정수적 영역은 한 정수계수 정기저를 갖는다.}

이제 정칙계의 정의를 옮긴다.

\emph{정의 VIII$'$: 정수계수계 $\Ssys_{n\rho}$은, 이를 포함하는 최소 정수계수 정역의 한 사상영역 $\Jdom^*_{\rho\rho}$ 안에 최고차항들의 종결식이 $[\Omega]$의 한 단원인 --- $R_0=\eps$ --- $\rho$개의 다항식이 존재할 때, 정수계수 정칙이라 한다.}

정수계수 정기저의 존재증명을 옮기기 \NFolio{6}{196}위해, §~11의 보조정리가 다음과 같은 더 강한 형태를 갖는다는 점에 유의한다. 이는 §~11의 방정식 (5), (6)과 $A_1(\lambda)\rcdots A_\tau(\lambda)$가 $\lambda_1\rcdots\lambda_\rho$의 정수계수 다항함수라는 사실에서 따른다.

\emph{$x_1\rcdots x_\rho$의 임의의 모든 정수계수 다항식이 $\rho$개의 정수계수 다항식에 대하여 대수적으로 정수적이고 정수계수적으로 종속되기 위한 충분조건은, 이 다항식들의 최고차항들의 종결식이 $[\Omega]$의 한 단원인 것이다 --- $R_0=\eps$.}

이 보조정리로부터 §~12에서와 똑같이 정수계수 정칙계의 모든 다항식 $F(x)$에 대하여 §~12의 표현 (3)을 얻는다. 이제 $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$는 $G_i$의 정수계수 다항식이다. 더 나아가 §~12에서와 같이, 대수적 정수계수 다항식으로 확장한 Hilbert 정리 II (Math. Ann. 36)를 적용하고 이를 최소 포함 정수계수 정역의 정의와 결합하면 정수계수 정기저의 존재를 얻는다. 즉,

\emph{정리 IX$'$: 모든 정수계수 정칙계는 한 정수계수 정기저를 갖는다.}

제1종 정수계수 상대정수적 영역의 예로, §~13의 예 1과 유사하게 한 Lagrange 종영역의 정수계수 다항식 전체 $\Gdom_{nn}$을 들 수 있다. $\Gdom_{nn}$이 정수계수 제1종이라는 사실은 항등식 \[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\] 에서 따른다. 기본대칭함수들의 종결식 값이 $\pm1$이므로, $\Gdom_{nn}$은 정수계수 정칙계이기도 하다.

또 다른 예는 §~14의 보조정리에 따라 $n$개의 양들의 열에 대한 정수계수 대칭다항식 전체로 주어진다.

에를랑겐, 1914년 5월.

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}
\providecommand{\NoetherSrcNote}[2]{\textsuperscript{#1}\RecordCall\begingroup\NoetherNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{#1}~#2}\endgroup}

\PaperStart{7}{1916}{유한군 불변식의 유한성 정리}\NFolio{7}{89}
\setcounter{footnote}{0}
\section*{7. \protect\Example{19}유한군 불변식의 유한성 정리}
\begin{center}
Math. Ann. 77 (1916), 89--92쪽
\end{center}

\begin{center}
{\Large 유한군 불변식의 유한성 정리}\par
\vspace{1.2em}
지은이\par
\vspace{0.8em}
{\scshape 에미 뇌터} 에를랑겐
\end{center}

이하에서는 대칭함수 이론에만 기초한 완전히 초등적인 \emph{유한}군 불변식의 유한성 증명을 제시한다. 이 증명은 동시에 \emph{완전계를 실제로 제시}해 준다. 이에 반해 Hilbert의 가군 기저 정리(Ann. 36)에 \protect\Example{67}의존하는 통상적인 증명은 존재 증명에 그친다.\NoetherSrcNote{*)}{예를 들어 Weber, Lehrbuch der Algebra (제2판) 제2권, §~57을 보라.}

유한군 $\Hgrp$가 행렬식이 0이 아닌 $h$개의 선형변환 $A_1\cdots A_h$로 이루어진다고 하자. 여기서 $A_k$는 선형변환 \[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] 을 나타내며, 이를 줄여서 $(x^{(k)})=A_k(x)$로 쓴다. 따라서 군 $\Hgrp$는 원소가 $x_1\cdots x_n$인 열 $(x)$를 원소가 $x_1^{(k)}\cdots x_n^{(k)}$인 열들 $(x^{(k)})$로 옮긴다. $A_1\cdots A_h$ 가운데 항등변환이 반드시 포함되므로, 열들 $(x^{(k)})$ 가운데에도 열 $(x)$가 포함된다. \protect\Example{35}군의 다항 (절대)불변식이란 $x_1\cdots x_n$의 다항함수 가운데 $A_1\cdots A_h$를 적용해도 항등적으로 변하지 않는 것을 뜻한다. 그러므로 그러한 불변식 $f(x)$에 대해서는 다음이 성립한다: \srcdisplay{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(k)})=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}

1. 공식 (1)은 $f(x)$가 변수열 $(x^{(1)})\cdots(x^{(h)})$의 다항 \emph{대칭}함수임을 나타낸다. 더구나 각 항 $f(x^{(k)})$에는 오직 \emph{하나의} 열 $(x^{(k)})$만 들어 있으므로, 여기서는 보통 \emph{단일형}이라고 부르는 가장 간단한 경우를 다룬다. 변수\emph{열}의 대칭함수에 관한 잘 알려진 정리\NoetherSrcNote{*)}{2절의 주를 보라.}에 따라 $f(x)$는 \NFolio{7}{90}이 열들의 기본대칭함수들로 다항적으로 표현된다. 다시 말해, 다음 ‘Galois 분해식’의 계수 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$로 표현된다: \[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n}
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+\cdots+\alpha_n=h)\\
\alpha\ne h
\end{array}\right)
\] 여기서 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$는 $x$들에 관하여 차수가 $\alpha_1+\cdots+\alpha_n$인 불변식이다. 따라서 다음이 증명되었다:

\emph{Galois 분해식의 계수 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$들은 군의 완전 불변식계를 이룬다. 즉 모든 불변식은 이 유한 개의 불변식들로 다항적으로 표현된다.}

2. (1)에서 출발하여 다음과 같은 한층 더 초등적인 고찰을 할 수도 있다.\NoetherSrcNote{**)}{이는 앞에서 언급한 \emph{단일형}의 경우에 변수열의 대칭함수에 관한 정리를 증명하는 것과 같다.} 이 고찰은 동시에 두 번째 완전계를 준다. 다음과 같이 두자: \[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\] 여기서 $a,b,\cdots,c$는 상수이다. 그러면 (1)에 따라 다음을 얻는다: \[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\] 따라서 모든 불변식은 다음의 특수한 불변식들을 선형결합하여 얻을 수 있으므로, 이 특수한 불변식들에 대해서만 보이면 충분하다: \[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
\] 그런데 수치 인자를 제외하면 $J_{\mu_1\cdots\mu_n}$는 식 \[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\] 에서 $u_1^{\mu_1}\cdots u_n^{\mu_n}$의 계수이다. 여기서 $\mu=\mu_1+\cdots+\mu_n$으로 두었으며, 이 식은 $h$개의 선형형식 \[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}
\] 의 $\mu$차 거듭제곱합을 나타낸다. 잘 알려져 있듯이 무한히 많은 거듭제곱합 $S_\mu$는 \NFolio{7}{91}\[
  S_1,S_2,\cdots,S_h,
\] 의 다항식으로 표현된다. 이들의 계수는 불변식 \[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h)
\] 으로 주어진다. 따라서 두 번째 완전계가 얻어진다:

\emph{군의 완전 불변식계는 $\mu_1+\cdots+\mu_n\leqq h$인 모든 불변식 $J_{\mu_1\cdots\mu_n}$으로 주어진다. 여기서 $h$는 \protect\Example{73}군의 위수이다.}

1절과의 관계는 거듭제곱합 $S_1\cdots S_h$를 \protect\Example{98}$\xi_1\cdots\xi_h$의 기본대칭함수들로 바꿀 수 있다는 관찰로 얻어진다. 이렇게 하면 그곳에서 제시한 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$의 완전계에 이른다. 두 결과는 모두 \emph{모든 불변식을 $x$들에 관한 차수가 군의 위수 $h$를 넘지 않는 불변식들로 다항적으로 표현할 수 있음}을 보여 준다.

3. 방금 증명한 사실로부터 유리 표현에 관한 결론을 이끌어 낼 수 있다. 모든 \emph{유리} 절대불변식은, 분자와 분모에 군에 관한 분모의 켤레들을 곱해 보면 곧 알 수 있듯이, 서로소일 필요가 없는 두 다항 절대불변식의 몫으로 나타낼 수 있다. 따라서 \emph{모든 유리 절대불변식은 Galois 분해식 $\Phi(z,u)$의 계수 $G_{\alpha\alpha_1\cdots\alpha_n}(x)$로 \protect\Example{29}유리적으로 표현된다}. 이 정리는 유한성 정리를 거치지 않고도 여러 방식으로 쉽게 증명할 수 있으며, 이미 Weber II, §~58에 진술되어 있다.\NoetherSrcNote{*)}{그러나 그곳의 증명은 타당하지 않다. 공식 (7)의 함수 $\Psi(t)$가 불변식들을 계수로 갖는다는 것만 보였을 뿐, 그 불변식들이 $\Phi(t)$의 계수들로 유리적으로 표현된다는 것은 보이지 않았기 때문이다. $x_i^{(k)}$를 $\xi_k$로 표현할 때 Lagrange의 보간공식 대신 잘 알려진 미분법을 사용하면 이 빈틈을 피할 수 있다. 이는 항등식 $\Phi(-\xi_k,u)=0$을 모든 $u$에 관하여 미분해서 얻는 관계식 \[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\] 이다. 이에 따라 Weber의 공식 (7), (8) 대신 임의의 유리함수 $\omega(x)$에 대해 다음 공식을 써야 한다: \[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
\omega\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)_{z=-\xi_k},
\] 이 식에는 이제 $\Phi(z,u)$의 계수들만 들어 있으며, $\omega(x)$가 불변식일 때 모든 $k$에 대해 합하면 원하는 표현을 얻는다.}

4. 끝으로 \NFolio{7}{92}여기서 도출한 결과들이 나의 논문 “Körper und Systeme rationaler Funktionen”\NoetherSrcNote{*)}{Math. Ann. 76, 161쪽 (1915).}에 암묵적으로 포함되어 있음을 언급해 둔다. 구체적으로 1절에서 제시한 완전계는 정리 VI와 VII에, 이 유한성 정리와 무관한 유리 표현의 증명은 정리 III에 들어 있다.\NoetherSrcNote{**)}{\emph{상대}불변식에 대해서는 정리 VIII과 IX에 유한성 증명이 들어 있다. 그것 역시 통상적인 증명과는 다른 기초에 서 있지만 존재 증명에 그친다. 이는 상대불변식들이 체를 이루지 않기 때문이다.} 그러나 여기의 특수한 경우에는 증명의 진행과 결과가 일반 이론에 비해 현저히 단순해진다. 일반적인 고찰을 유한군의 불변식에 적용한다는 생각은 E.~Fischer 선생과의 대화에서 얻었다. 2절에서 제시한 증명의 내용---일반적인 경우에는 거기에 나타나는 완전계를 유리적으로 정의할 수 없다---과 3절의 주도 그에게서 비롯되었다.

에를랑겐, 1915년 5월.

\PaperStart{8}{1916}{임의 개수의 기본형식으로 이루어진 계의 불변식의 다항식 표현에 관하여}\NFolio{8}{93}
\section*{8. \protect\Example{32}임의 개수의 기본형식으로 이루어진 계의 불변식의 다항식 표현에 관하여}
\begin{center}
Math. Ann. 77 (1916), 93--102쪽
\end{center}

\begin{center}
{\Large 임의 개수의 기본형식으로 이루어진 계의\\
불변식의 다항식 표현에 관하여}\par
\vspace{1.2em}
지은이\par
\vspace{0.8em}
{\scshape 에미 뇌터} 에를랑겐
\end{center}

D.~Hilbert는 Schwarz 기념논문집에 기고한 “Über die Invarianten eines Systems von beliebig vielen Grundformen”의 끝에서, \emph{이 불변식들을 계 $(J,PJ)$의 유한개의 불변식으로 다항식적으로 나타낼 수 있다}고 추측한다. 여기서 $J$는 기본형식들 가운데 선형독립인 것들의 완전 불변식계를 뜻하고, 불변식 $PJ$는 $J$에서 편극연산을 통해 얻어진다.

아래 I에서 나는 이 추측이 실제로 성립하며, 그것이 다음 환원정리의 간단한 귀결임을 보인다. \emph{각각 $n$개의 변수를 갖는 임의로 많은 변수열의 모든 형식은, 고정된 $n$개의 변수열만을 포함하고 원래 형식에서 편극연산으로 유도된 형식들의 편극들의 합으로 나타낼 수 있다.} 이 환원정리는 F.~Mertens가 처음 정식화한 특수한 경우로서, A.~Capelli, F.~Mertens, J.~Deruyts가 Clebsch--Gordan 급수전개를 각각 $n$개의 변수를 갖는 임의로 많은 변수열의 형식으로 일반화한 결과에 속한다. 그 일반화는 미분연산을 형식적으로 변형하여 증명되었다.\NoetherSrcNote{*)}{F.~Mertens: “Über eine Formel der Determinantentheorie.” (공식 5) Sitzb. d. Ak. d. Wiss. Wien, 제91권, 제II부 (1885), 그리고 더 상세히 (응용과 함께) “Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten”. Monatsh. f. Math. u. Phys. 제4권 (1893). Capelli의 몇몇 증명(1882년 이후)에 대해서는 이를테면 Math. Ann. 37 또는 (자필 석판본) “Lezioni sulla teoria delle forme algebriche” (1902) 참조. J.~Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

II에서는 이 문제를 선형 형식족의 동치 문제로 파악하여 환원정리의 좀 더 개념적인 증명도 제시한다. 이러한 관점과 사용되는 논의의 중요한 부분은 E.~Fischer의 논문 “Über algebraische Modulsysteme”\NoetherSrcNote{*)}{E.~Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, §~1--4, J. f. M. 140 (1911).} 및 그 논문에 이어지는 그의 미발표 정리들에서 가져온 것이다. Fischer는 이 정리들을 사용할 수 있도록 매우 친절하게 허락해 주었다.

마지막으로 III에서는 이에 대응하는 논의가 어떻게 가장 일반적인 급수전개도 이끌어 내는지 보인다.

\subsection*{I.}
$\theta$를 \NFolio{8}{94}$N>n$개의 각 변수열 \[
  A_1,A_2,\ldots,A_N
\] 각각에 대해 동차인 형식이라 하자. 일반적으로 변수열 $A_k$는 $n$개의 원소 \[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}
\] 로 이루어진다고 하자. $\theta$의 계수들은 부정원일 수도 있고, 주어진 유리성 영역의 원소일 수도 있다. 또한 $P$는 편극연산자들 \[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\] 로 이루어진, \emph{유리수 계수를 갖는} 다항식이라 하자. 여기서 곱 $P_{hk}P_{ij}\theta$는 $P_{ij}\theta$에 $P_{hk}$를 적용한 것을 뜻한다.

그러면 앞서 말한 \emph{환원정리}는 항등식 \begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation} 으로 주어진다. 여기서 형식 $Z$는 변수열 \[
  A_1,A_2,\ldots,A_n
\] 만을 포함하며, $\theta$에서 편극연산 $P$를 통해 유도된 형식이다.

이제 같은 차수와 같은 변수 개수를 갖는 $N$개의 형식 \[
  F_1,F_2,\ldots,F_N,
\] 으로 이루어진 기본형식계 $(F)$를 생각하자. 이 형식들의 계수는 각각 $N$개의 변수열 \[
  A_1,A_2,\ldots,A_N
\] 으로 취한다. $(J)$는 유한개의 불변식으로 이루어진 $F_1,\ldots,F_n$의 완전계라 하자. 즉 $F_1,\ldots,F_n$의 모든 불변식을 $(J)$의 불변식들로 된 다항식으로 나타낼 수 있다고 하자. \emph{그러면 증명해야 할 Hilbert의 추측은 다음과 같다. $F_1,\ldots,F_N$의 연립불변식 $S$에 대한 완전계는 유한개의 불변식 $(J,PJ)$로 주어진다. 여기서 $PJ$는 $J$에서 편극연산 $P$를 통해 유도할 수 있는 모든 불변식을 뜻한다.}

\NFolio{8}{95}실제로 $(F)$의 유리수 계수 연립불변식 $S$는 $N$개의 변수열 $A_1,\ldots,A_N$ 각각에 대해 동차인, 유리수 계수의 형식이 된다. 따라서 여기에 항등식 (1)을 적용할 수 있다. 편극연산 $P$를 $S$에 적용하면 다시 불변식이 생긴다는 것은 잘 알려져 있으므로, 형식 $Z$도 다시 불변식이 된다. 더구나 변수열 $A_1,
\ldots,A_n$만을 포함하므로 $F_1,
\ldots,F_n$의 연립불변식이다. 따라서 가정에 의해 이것들은 불변식 $(J)$의 다항함수이다. 그러므로 항등식 (1)은 \[
  S=\sum PY
\] 로 바뀐다. 여기서 $Y$는 불변식 $(J)$의 거듭제곱곱을 뜻한다. 그러나 $Y$에 연산 $P$를 실제로 수행하는 것은, $P$의 정의에 따라 단순 편극연산 $P_{hk}$를 유한번 연속해서 수행하는 것이다. 곱의 미분법칙에 의해 이 연산은 불변식 $(J)$와 $(PJ)$의 곱들의 합을 낳는다. $(J)$와 $(PJ)$의 곱에 $P_{hk}$를 적용하는 경우에도 마찬가지이므로, $PY$ 역시 $(J,PJ)$의 다항식적 결합만을 낳는다. \emph{따라서 모든 불변식 $S$를 $(J,PJ)$로 다항식적으로 나타낼 수 있음이 증명되었다.}

\subsection*{II.}
환원정리의 증명에 앞서 선형 형식족에 관한 몇 가지 사실을 먼저 살펴본다. 여기서 \emph{$K$ 위의 선형 형식족}이란 같은 차수의 형식들로 이루어진 계로서, $\theta_1$과 $\theta_2$가 계에 속하면 $c_1\theta_1+c_2\theta_2$도 언제나 계에 속한다는 닫힘성을 갖는 것을 뜻한다. 여기서 $c_1,c_2$는 주어진 유리성 영역 $K$의 원소이고, $K$는 $\theta$들의 계수영역을 포함한다. 이 형식들 가운데에는 $K$ 위에서 선형독립인 형식이 언제나 유한개, 이를테면 $\rho$개 있고, 임의의 $\rho+1$개 형식은 $K$의 계수를 갖는 하나의 선형관계를 만족한다. 이때 그 형식족은 $K$에 관하여 \emph{랭크 $\rho$}를 갖는다고 한다.\NoetherSrcNote{*)}{같은 차수라는 제한을 버리거나, $K$가 $\theta$들의 계수영역을 포함한다는 제한을 버리면, 랭크가 유한하지 않을 수도 있는 더 일반적인 선형 형식족을 얻는다.} 다음 \emph{사실}은 쉽게 알 수 있다. $\mathfrak L$과 $\mathfrak T$가 $K$ 위에서 같은 랭크 $\rho$를 갖는 두 선형 형식족이고 $\mathfrak T$가 $\mathfrak L$의 부분족이면, $\mathfrak L$과 $\mathfrak T$는 동일하다(동치이다).

이를 전제로 환원정리로 넘어가자. 이제 I의 항등식 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} 의 양변에 같은 편극연산 $P$를 \NFolio{8}{96}적용하면 $P\theta$에 대한 이와 유사한 항등식을 얻는다. 따라서 환원정리는 동시에 $\theta$의 \emph{모든} 편극을 특수한 편극 $PZ$들의 합으로 나타내는 표현을 준다. 한편 이 특수한 편극들은 분명 전체 편극들 가운데 포함되므로, \emph{환원정리는 이 두 선형 형식족이 동치임을 말한다}. 특히 각 \emph{개별} 변수열에서 $\theta$와 같은 차수를 갖는 형식들로 이루어진 부분족들도 동치이다. 이 동치를 증명하기 위하여 형식 $Z$들로 정해지는 하나의 중간 형식족을 더 도입한다. 간단히 하기 위해 먼저 \emph{세 개의 이원 변수열인 경우 $(N=3,n=2)$}에 대한 증명을 제시한 뒤, 이와 나란히 진행되는 일반적인 증명을 짧게 설명한다.

그러므로 $\theta(x,y,z)$가 변수열 \[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\] 에서 각각 차수 $\alpha,\beta,p$를 갖는다고 하자. 우선 $\theta$의 계수는 부정원 $a$라고 하며, 유리수라고 해도 좋다. 이제 다음 세 선형 형식족을 생각한다.

1. 형식족 $\mathfrak L$. 이는 $\theta$에서 편극연산 $P$를 통해 얻어지고 각 변수열 $x,y,z$에서 $\theta$와 같은 차수를 갖는 모든 형식 $f(x,y,z)$로 이루어진다. 특히 $\mathfrak L$은 $\theta$도 포함한다. $f(x,y,z)$를 $x,y,z$와 부정원 $a$에 관한 형식으로 보면, 그 계수영역은 유리수체 $R$이다. $K$ 역시 $R$로 잡아야 한다. $c_1,c_2$가 유리수일 때에만 $c_1P_1+c_2P_2$도 다시 하나의 편극연산 $P$가 되기 때문이다. $\mathfrak L$은 $R$에 관하여 랭크 $\rho$를 갖는다고 하자.

2. 형식족 $\mathfrak S$. 이는 다음 식으로 정의되는 모든 형식 $g(\lambda;x,y)$로 이루어진다. \[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\] 이를 편극연산으로 나타내면 다음과 같다. \[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p
\end{aligned}
\] 이때 다음 식이 성립한다. \[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\] \srcfntext{*)}{I에서와 마찬가지로 \[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\] 를 뜻한다. 따라서 특히 \[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2};
\] \[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]} 따라서 $g_i(xy)$들은 항등식 (1)의 형식 $Z$들을 준다. $g$들은 \NFolio{8}{97}$x,y,\lambda$와 부정원 $a$에 관한 유리수 계수 형식이다. $\mathfrak S$는 $R$에 관하여 랭크 $\sigma$를 갖는다고 하자.

3. 형식족 $\mathfrak T$. 이는 $\mathfrak S$가 $\mathfrak L$에서 생겨나는 것과 같은 방식으로 $\mathfrak S$에서 역편극연산을 통해 생겨난다. $\mathfrak T$의 형식 $h$는 다음 식으로 정의된다. \[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\] 2에 따라 \[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\] 이다. 그러므로 각 $h_i$와 이에 따라 $h$도 형식 $PZ$ 및 그 합이다. $\mathfrak T$는 $R$에 관하여 랭크 $\tau$를 갖는다고 하자.

$\mathfrak T$의 형식 $h(x,y,z)$를 구성한 방식에서 알 수 있듯이, 이 형식들은 $\theta$에서 편극연산 $P$를 통해 얻어졌으며 각 변수열 $x,y,z$에서 $\theta$와 같은 차수를 갖는다. 따라서 \emph{형식족 $\mathfrak T$는 $\mathfrak L$의 부분족}을 이룬다. 그러므로 위에서 말한 \emph{사실}에 따라 두 형식족의 동치를 증명하려면 이제 랭크가 같다는 것만 보이면 된다. 이 랭크를 비교할 때에는 $f(xyz)$의 특수한 구조, 곧 모두 같은 형식 $\theta$의 편극이라는 사실을 더 이상 사용하지 않는다.

\emph{a) $\mathfrak L$과 $\mathfrak S$의 랭크를 비교하는 데에는 다음 보조정리 a)가 쓰인다. $f(x,y,\lambda_1x+\lambda_2y)=0$이면 반드시 $f(x,y,z)=0$이다.} 이는 세 개의 이원 변수열 사이에 성립하는 항등관계 \[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{여기서 }(xy)=(x_1y_2-x_2y_1)\cdots,
\] 에서 곧바로 따른다. 이 관계로부터 \[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\] 를 얻는다. 따라서 $f(x,y,\lambda_1x+\lambda_2y)=0$이 $\lambda$에 관한 항등식으로 성립하면, $\lambda_1=(zy)$, $\lambda_2=(xz)$를 대입하고 $(xy)\ne0$임을 이용하여 반드시 $f(x,y,z)=0$임을 얻는다.

이 보조정리에 따라 \emph{$\mathfrak S$의 형식들과 $\mathfrak L$의 형식들 사이에는 일대일 대응이 존재한다}. 실제로 \[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy);\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\] 이면 반드시 \[
  f_1(xyz)=f_2(xyz).
\] 이다. 더 나아가 \emph{$\mathfrak S$에서 성립하는 모든 관계는 그것과 유일하게 대응하는 $\mathfrak L$의 형식들 사이에서도 보존되며, 그 역도 성립한다}. 왜냐하면 \[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\] 이면 보조정리에 따라 반드시 \[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\] 이기 때문이다. \emph{따라서 $\mathfrak L$과 $\mathfrak S$의 랭크가 같음이 증명되었다. 즉 $\rho=\sigma$이다.}

\emph{b) $\mathfrak S$와 $\mathfrak T$의 랭크를 비교하는 데에는 이에 대응하는 보조정리 b)가 쓰인다. $h(x,y,z)=0$이면 반드시 $g(\lambda;xy)=0$이다.} 이를 \NFolio{8}{98}증명하기 위해, 3에 따라 $h(x,y,z)=0$이라는 것은 다음 각각의 거듭제곱곱이 0이 되는 것과 같은 뜻임을 생각하자. \[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p)
\] 여기서 더 미분하면 다음 거듭제곱곱들도 0이 된다. \[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\] 따라서 이 거듭제곱곱들의 모든 선형결합도, 그러므로 다음 모든 형식도 0이 된다. \[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\] $f$를 특별히 \[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\] 가 되도록 택하면 \[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\] 도 얻는다. 또는 \[
  g(\lambda,xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\] 로 놓으면, 여기서 $G_i$들은 부정원 $a$의 유리수 계수 선형형식이므로, \[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0
\] 이고 따라서 $g(\lambda;xy)=0$이다.

보조정리 b)에서 a)와 똑같은 방식으로 \emph{$\mathfrak S$와 $\mathfrak T$의 랭크가 같음, 즉 $\sigma=\tau$임}이 따른다.

그러므로 a)와 b)에 의해 $\rho=\tau$이다. 또한 $\mathfrak T$는 $\mathfrak L$의 부분족이므로, 이로써 두 선형 형식족의 동치가 증명되었다. 따라서 $\mathfrak L$의 모든 형식, 특히 $\theta$도 선형독립인 $\rho$개의 형식 $h(x,y,z)$의 유리수 계수 선형결합으로 나타낼 수 있다. \[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\] $\theta$의 부정원인 계수 $a$에 대해 유도한 이 항등식은 부정원 $a$를 임의의 유리성 영역의 원소들로 바꾸어도 그대로 성립한다. 따라서 \emph{세 개의 이원 변수열인 경우에 환원정리가 일반적으로 증명되었다.}

각각 $n$개의 변수를 갖는 \NFolio{8}{99}$N$개의 변수열에 대한 일반적인 증명도 완전히 나란히 진행된다. $\theta(A)$가 변수열 $A_i$에서 각각 차수 $\alpha_i$를 갖는다고 하자. 다시 다음 세 선형 형식족을 생각한다.

1. 형식족 $\mathfrak L$은 $\theta(A)$에서 편극연산 $P$를 통해 얻어지고 각 개별 변수열 $A_i$에서 $\theta(A)$와 같은 차수를 갖는 모든 형식 $f(A)$로 이루어진다.

2. 형식족 $\mathfrak S$는 다음 대입을 통해 $f(A)$에서 얻어지는 모든 형식 $g(\lambda;A_1\cdots A_n)$으로 이루어진다. \[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\] 이때 $g(\lambda;A_1\cdots A_n)$에서 $\lambda$의 각 거듭제곱곱의 계수들은 항등식 (1)의 형식 $Z$들을 준다.

3. 형식족 $\mathfrak T$는 다음 식으로 정의되는 모든 형식 $h(A)$로 이루어진다. \[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n);
\end{aligned}
\] $h(A)$는 형식 $PZ$들의 합이다.

이제 임의의 $n+1$개 변수열 사이에 성립하는 항등관계 때문에 보조정리 a)는 그대로 성립한다. 보조정리 b)도 마찬가지로 성립하는데, 그 증명에서는 변수의 개수가 전혀 고려되지 않았기 때문이다. 따라서 $\mathfrak L$과 $\mathfrak T$는 같은 랭크를 가지며, $\mathfrak T$가 $\mathfrak L$의 부분족이므로 두 형식족은 동일하다. 그러므로 항등식 \begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation} 은 부정원인 계수에 대해 성립하고, 따라서 임의의 유리성 영역의 원소들을 계수로 하는 경우에도 성립한다. \emph{이로써 환원정리가 일반적으로 증명되었다.}

\subsection*{III.}
이와 비슷한 고찰을 통해 \emph{일반 급수전개}도 얻을 수 있음을 간단히 보이겠다. 여기서는 $N\le n$이다. $Z$를 각각 $n$개의 원소를 갖는 $n$개 변수열 $A_1\cdots
A_n$에 대해 개별적으로 동차인 형식이라 하고, $\Delta$를 이 변수열들의 행렬식이라 하자. 먼저 (1)에 대응하는 항등식 \begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation} 을 증명한다. 여기서 형식 $H$는 변수열 $A_1\cdots A_{n-1}$만을 포함하고, $Z$에서 연산 $P$를 통해 유도된다.

증명은 II에서 유도한 관계들을 $\Delta$를 법으로 하는 합동식으로 바꾸는 데에 기초한다. 간단히 하기 위해 \emph{세 개의 삼원 변수열} $x,y,z$를 \NFolio{8}{100}전제로 하고, 그 계수들은 부정원이라고 하자.

세 선형 형식족 $\mathfrak L,\mathfrak S,\mathfrak T$를 II의 이원 변수열의 경우와 같이 정의하고 그 랭크를 각각 $\rho,\sigma,\tau$라 하자. 한편 $\rho^*$와 $\tau^*$는 $\Delta$를 법으로 한 $\mathfrak L$과 $\mathfrak T$의 랭크를 뜻한다. 즉 $\mathfrak L$ 안에는 $\Delta$를 법으로 선형독립인 형식이 $\rho^*$개 있지만 $\rho^*+1$개는 존재하지 않는다는 뜻이다. 그러면 II에서와 같이 다음 보조정리가 성립한다.

\emph{보조정리 a): $f(x,y,\lambda_1x+\lambda_2y)=0$이면 반드시 $f(xyz)\equiv0\pmod{\Delta}$이며, 그 역도 성립한다.} 실제로 네 개의 삼원 변수열 사이의 관계 \[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{여기서 }\Delta_1=(yzt)\cdots,
\] 에 따라 세 개의 삼원 변수열 사이에는 언제나 $\Delta$를 법으로 한 선형관계 \[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta};
\] 가 존재한다. 따라서 II에서와 같이 \[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\] 를 얻는다. $f(x,y,\lambda_1x+\lambda_2y)=0$이 $\lambda$에 관한 항등식으로 성립하면, $\Delta$가 기약이고 $\Delta_3$가 $\Delta$로 나누어지지 않으므로 반드시 $f(x,y,z)\equiv0\pmod{\Delta}$이다. 그 역은 $\Delta(x,y,\lambda_1x+\lambda_2y)=0$이므로 분명하다. 여기서 II와 같이 $\rho^*=\sigma$를 얻는다.

보조정리 b)는 그 증명과 함께 그대로 성립하므로 $\sigma=\tau$이다.

$\tau=\tau^*$를 보이기 위해 다음 보조정리를 사용한다.

\emph{보조정리 c): $h(x,y,z)\equiv0\pmod{\Delta}$이면 반드시 $h(x,y,z)=0$이다.} 실제로 $h(x,y,z)$는 편극이므로 잘 알려진 $\Omega$-과정을 적용하면 0이 된다. 이는 다음 미분방정식으로 나타낼 수 있다. \[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(xyz)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\] \srcfntext{*)}{3에 따라 \[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta)
\] 이다. 따라서 행렬식 인자가 0이 되므로 $\Omega(h)$도 0이 된다.} 이제 $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$라 하면, 다시 미분함으로써 다음 식도 0이 된다. \[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z),
\] 따라서 $h(x,y,z)$ 자체도 0이 된다. 그러므로 $\rho^*=\sigma=\tau=\tau^*$이고, $\mathfrak T$가 $\mathfrak L$의 부분족이므로 \emph{항등식 (2)가 증명되었다}. 이와 같은 고찰로 변수가 $n$개인 경우도 증명된다.

항등식 (\NFolio{8}{101}2)를 $\Delta$의 승수에 적용하면 다음 전개를 얻는다. \[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\] 각 $\varphi_i$는 $\Omega$-과정을 적용하면 개별적으로 0이 된다. 일반적으로 $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$이므로, 이 연산을 $i$번 반복하면 \[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\] 이다. 한편 (2)에 의해 \[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\] 이다. 여기서 $H_i$는 $H$가 $Z$에서 유도되는 것과 같은 방식으로 형식 $\Omega^i(Z)$에서 유도된다. 따라서 변수 $n$개로 확장한 보조정리 c)에 의해 $\varphi_i=\sum PH_i$이고, 그러므로 \begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation} 이다. 이는 \emph{각각 $n$개의 변수를 갖는 $n$개 변수열의 형식을 $n-1$개 변수열만을 갖는 형식들의 편극으로 나타내는 가장 일반적인 급수전개}이다.

$n$개의 변수를 갖는 $N$개 변수열의 형식에 대한 급수전개 $(N<n)$는 잘 알려진 대로 간단한 대입을 통해 여기서 얻는다. $N=3$, $n>3$인 경우 \[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z
\] 로 놓고 $H(u,v,w)=Z(\xi,\eta,\zeta)$를 (3)에 따라 전개한다. $\xi,\eta,\zeta$는 결합 $u,v,w$ 안에서만 나타나므로 \[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots;
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\] 이다. $\xi_1=\eta_2=\zeta_3=1$이고 $\xi_2=\xi_3=\cdots=\zeta_2=0$인 특수화에 의해 $H(u,v,w)$는 $H(x,y,z)$로 바뀐다. 또한 $(y\partial/\partial x)$ 등을 행렬식 $(xyz)_{ikl}$에 적용하면 이 행렬식들이 0이 되므로, $\nabla_{uvw}(xyz)$는 수치인자를 제외하면 $\nabla_{xyz}(xyz)=\nabla_{xyz}$로 바뀐다. $N$개의 변수열에서도 같은 사실이 성립한다. 따라서 (3)으로부터 다음 전개를 얻는다. \begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation} 여기서 $\Phi_i$는 $\nabla^i_{A_1\ldots A_N}H$에서 연산 $P$를 통해 유도되며 변수열 $A_1\cdots
A_{N-1}$만을 포함한다. 다만 $\nabla^i$ 안에 나타나는 행렬식 결합들은 예외인데, 앞에서 말했듯이 이들은 편극연산에서 고려되지 않는다.

\NFolio{8}{102}따라서 $\nabla^i$ 안의 이 행렬식들을 부정원 $p$로 바꾸면, 그렇게 생기는 형식들을 다시 (4)에 따라 전개할 수 있다. 이로써 마침내 다음 전개를 얻는다. \begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=A_1\cdots A_N\text{의 행렬식}},
\tag{5}
\end{equation} 여기서 $\psi$들은 원래 형식에서 연산 $P$와 $\nabla_{A_1\ldots A_N}(p)$, $\nabla_{A_1\ldots A_{N-1}}(p)$ 등을 통해 생겨난다. 이 전개들과 그 결합들, 예를 들어 (1)에 나타나는 형식 $Z$에 (3)을 적용한 다음 (4)와 (5)를 적용하여 얻는 전개들을 사용하면, \emph{각각 $n$개의 동변 변수를 갖는 임의로 많은 변수열의 형식에 대해 알려진 모든 전개를 망라한다}.

에를랑겐, 1915년 1월 5일.

\PaperStart{9}{1916}{정수적 초월수로 이루어진 가장 일반적인 영역}\NFolio{9}{103}
\setcounter{footnote}{0}

\section*{9. 정수적 초월수로 이루어진 가장 일반적인 영역}
\begin{center}
에미 뇌터 (에를랑겐)\par
\vspace{1.2em}
Math. Ann. 77 (1916), 103--128쪽
\end{center}

E.~Zermelo는 정렬정리를 이용하여 “정수적 초월수”의 한 영역, 곧 다음과 같은 \emph{추상적} 성질을 지닌 수의 영역 $\mathfrak G$를 구성하였다.
\begin{enumerate}
\item[I.] $\mathfrak G$의 두 수의 합, 차, 곱은 다시 $\mathfrak G$의 수이다.
\item[II.] 모든 실수 또는 복소수는 $\mathfrak G$의 두 수의 몫이다.
\item[III.] 모든 유리정수(또는 대수적 정수)는 $\mathfrak G$의 원소이다.
\item[IV.] 정수가 아닌 유리수(또는 대수적 정수가 아닌 대수적 수)는 어느 것도 $\mathfrak G$에 속하지 않는다.\srcfn{*)}{E.~Zermelo, Über ganze transzendente Zahlen, Math. Ann. 75, [434]쪽 (1914).}
\end{enumerate}

이 구성은 정렬정리로 모든 수의 \emph{대수적 기저}가 존재함을 알 수 있다는 사실에 바탕을 둔다. 다시 말해, 이는 수 $\eta$들의 \emph{계} $\mathsf{H}$로서, \emph{그 수들 사이에는 아무런 대수적 관계도 없지만 그 수들을 써서 다른 모든 수를 대수적으로 나타낼 수 있는} 것이다. 이 기저원소 $\eta$들은 대수적으로 독립이므로 \emph{부정원}으로 볼 수 있고, 따라서 찾는 영역은 계수가 모든 대수적 수의 체 $\mathsf{K}$에 속하는, 부정원 $\eta$의 \emph{유리함수와 대수함수로 이루어진 정역}이 된다.\srcfn{**)}{이 때문에 본 논문의 고찰은 저자의 앞선 논문 Körper und Systeme rationaler Funktionen, Math. Ann. 76, 161쪽 (1915)의 고찰과 부분적으로 나란히 진행된다.} 그러면 Zermelo가 구성한 특수한 영역 $\mathfrak G_\eta$는 다음 \emph{기저 성질}들로 특징지어진다.

$\mathfrak G_\eta$는 다음을 포함한다.
\begin{enumerate}
\item[1)] 모든 기저원소 $\eta$,
\item[2)] 정수적인\srcfn{***)}{이 글에서 “정수적”이라는 말은 언제나 계수가 \emph{모든 대수적 정수}의 정역 $[\mathsf{K}]$에 \protect\Example{34}속한다는 뜻으로 이해한다. $\mathfrak G_\eta$를 정의할 때에는 1)부터 5)까지에서 유리정수 계수만을 고려해도 충분하다. 그러나 더 일반적인 영역에서는 그렇게 하면 기저 성질들이 덜 단순해진다.} 계수를 갖는 $\eta$의 모든 다항식,
\item[3)] 정수적인 계수를 갖는 $\eta$의 모든 정수적 대수함수.
\end{enumerate}
$\mathfrak G_\eta$는 다음을 배제한다.
\begin{enumerate}
\item[4)] 정수적인 계수를 갖는 $\eta$의 모든 분수형 유리함수,
\item[5)] 정수적인 계수를 갖는 $\eta$의 모든 분수형 대수함수.\srcfn{*)}{Zermelo, 앞의 글, §~3.}
\end{enumerate}

그런데 \NFolio{9}{104}Zermelo의 영역 $\mathfrak G_\eta$와 \emph{본질적으로 다른} 영역 $\mathfrak G$가 존재한다는 사실은 쉽게 드러난다(§~2와 §~3의 예 참조). 즉, \emph{어떠한 정렬에서도} 기저 성질 1)부터 5)까지를 모두 갖지 않아, 따라서 어떠한 정렬에서도 Zermelo의 구성으로 만들어 낼 수 없는 영역 $\mathfrak G$가 존재한다. 달리 말하면, $\mathfrak G_\eta$ 위로 일대일이며 동형으로 사상할 수 \emph{없는} 영역 $\mathfrak G$가 존재한다. 이로써 다음에서 완전히 답할 \emph{정수적 초월수로 이루어진 가장 일반적인 영역}에 관한 문제가 생긴다.

이를 위해서는 먼저 어느 기저 성질이 추상적인 정의 성질의 귀결이고, 어느 것이 특수한 구성에서 비롯되는지를 확정해야 한다. 모든 주어진 영역 $\mathfrak G$에 대하여 기저 성질 1)과 2)가 성립하도록 하는 정렬이 존재한다는 것이 §~1에서 드러난다. 따라서 \emph{모든 영역 $\mathfrak G$는 모든 수의 대수적 기저를 이용하여 구성할 수 있다}. 나머지 기저 성질들은 어느 것도 반드시 성립할 필요가 없다(§~2와 §~3). 특히 Zermelo 영역의 또 하나의 추상적 성질인 \emph{대수적 정수성에 대한 폐쇄성}은 모든 영역 $\mathfrak G$에 성립하지 않는다. 이 성질은 다음과 같이 표현할 수 있다.
\begin{enumerate}
\item[V.] $\mathfrak G$의 유한개의 수에 대하여 대수적으로 정수이고, 그 종속방정식의 계수가 정수적인 모든 수는 $\mathfrak G$에 속한다.
\end{enumerate}

I--IV와 더불어 V도 만족하는 특수한 영역을 \emph{대수적으로 정수인 초월수}의 영역 $\mathfrak H$라 부르자. 가장 일반적인 영역 $\mathfrak H$에 대해서는 다음의 단순한 결과가 얻어진다(§~4).
\begin{enumerate}
\item[a)] \emph{같은 기저 $\mathsf{H}$를 이용하여 구성할 수 있는 모든 영역 $\mathfrak H$의 교집합은 그 기저의 모든 정수적 대수함수로 주어진다. 따라서 그 교집합은 Zermelo 영역 $\mathfrak G_\eta$이며, 이 영역 자체도 영역 $\mathfrak H$이다.} (이로써 동시에 Zermelo 영역의 추상적 특징짓기도 얻어진다.)
\item[b)] \emph{모든 영역 $\mathfrak H$는 임의의 계 $\mathfrak S(\eta)$를 $\mathfrak G_\eta$에 대수적으로 정수인 방식으로 첨가하여 얻어진다.\srcfn{**)}{이 표현의 설명은 §~4에 있다.} 여기서 $\mathfrak S(\eta)$가 만족해야 하는 유일한 조건은 그 첨가로 어떠한 분수형 대수수도 그 영역 안으로 들어오지 않는다는 것이다.}
\end{enumerate}

대수적 기저를 바탕에 둘 때 가장 일반적인 영역 $\mathfrak G$에 \NFolio{9}{105}관한 결과는 그보다 덜 단순하다. 이 경우 모든 영역 $\mathfrak G$의 교집합은 그 자체가 영역 $\mathfrak G$가 아니며, 그 결과 가장 일반적인 영역의 구성도 한눈에 파악하기가 더 어렵다(§~5).

영역 $\mathfrak H$에 관한 것과 비슷한 결과를 얻기 위해 대수적 기저를 \emph{유리기저} $\Theta$로 바꾼다. 즉, 이는 수 $\vartheta$들의 \emph{계} $\Theta$로서, \emph{모든 수를 유리적으로 나타낼 수 있게 하면서, 적어도 하나의 정렬순서에서는 어떠한 기저원소도 유한개의 앞선 기저원소를 써서 유리적으로 나타낼 수 없는} 것이다. 이 유리기저 $\Theta$에는 $\vartheta$의 모든 정수 계수 다항식으로 이루어진 정역 $[\Theta]$가 어떠한 분수형 대수수도 포함하지 않는다는 부가조건도 부과해야 한다. (이 부가조건을 만족하는 기저의 구성은 §~7에서 보인다.) 그러면 \emph{유리적으로 정수인 초월수}의 영역이라고도 부를 수 있는 가장 일반적인 영역 $\mathfrak G$에 대해서도 다시 다음의 단순한 결과가 얻어진다(§~6).
\begin{enumerate}
\item[a)] \emph{같은 유리기저 $\Theta$를 이용하여 구성할 수 있는 모든 영역 $\mathfrak G$의 교집합은 그 기저의 모든 다항함수로 주어진다. 따라서 그 교집합은 영역 $[\Theta]$이며, 이 영역 자체도 영역 $\mathfrak G$이다.}
\item[b)] \emph{모든 영역 $\mathfrak G$는 임의의 계 $\mathfrak S(\vartheta)$를 $[\Theta]$에 유리적으로 정수인 방식으로 첨가하여 얻어진다. 여기서 $\mathfrak S(\vartheta)$가 만족해야 하는 유일한 조건은 그 첨가로 어떠한 분수형 대수수도 그 영역 안으로 들어오지 않는다는 것이다.}
\end{enumerate}

영역 $\mathfrak H$와 완전한 유사성을 얻으려면 영역 $\mathfrak G$의 정의 성질 III과 IV에 \emph{대수적} 수를 포함하지 않아야 한다. III과 IV를 이렇게 바꾸면 유리기저를 이용한 정수적 원소의 구성을 \emph{임의의} 체로 옮길 수 있지만(§~10), Zermelo의 구성은 그 체가 대수적으로 닫혀 있음을 전제로 한다.

\emph{$\mathsf{H}$가 모든 대수적 기저를, 그리고 $\Theta$가 부가조건을 만족하는 모든 유리기저를 각각 두루 취하면, 결과} a) \emph{와} b)\emph{로 모든 영역 $\mathfrak H$와 $\mathfrak G$의 전체가 얻어진다.} 서로 동형인 모든 영역을 하나의 동형류로 묶으면, 이 전체에서 부분집합 하나를 골라 §~9에 따라 적어도 가산무한개인 모든 동형류를 대표하게 할 수 있다(§~8).

\par\Needspace{5.8\baselineskip}\begin{center}§ 1.\\[0.3em]\textbf{모든 영역 $\mathfrak G$에 대한 기저 성질 1)과 2)의 증명.}\end{center}\nopagebreak[4]

$\mathfrak G$를 추상적 성질 I--IV를 만족하는, 정수적 초월수로 이루어진 \NFolio{9}{106}임의의 주어진 영역이라 하자. E.~Zermelo가 모든 복소수의 체에 적용한 절차에 따라 $\mathfrak G$에서 \emph{$\mathfrak G$의 모든 수의 대수적 기저} $\mathsf{H}$를 골라낸다. II에 따르면 \emph{모든} 실수 또는 복소수를 $\mathfrak G$의 두 수의 몫으로 나타낼 수 있으므로, $\mathsf{H}$는 동시에 \emph{모든} 수의 대수적 기저이다. 따라서 주어진 모든 영역 $\mathfrak G$에 대하여 모든 수의 대수적 기저를 $\mathfrak G$에 속하도록 선택할 수 있고, 그 결과 \emph{기저 성질} 1)\emph{이 성립한다.} 또한 III에 따라 $\mathfrak G$는 모든 대수적 정수의 정역 $[\mathsf{K}]$를 포함하며, 따라서 I에 따라 기저원소 $\eta$에 관한, 계수가 $[\mathsf{K}]$에 속하는 모든 다항식, 즉 $\eta$의 모든 정수 계수 다항식도 포함한다. 이 다항식들은 정역 $[\mathsf{H}]$를 이룬다. 그러므로 \emph{기저 성질} 2)\emph{도 언제나 성립한다}. 다시 말해, \emph{모든 영역 $\mathfrak G$는 모든 수의 대수적 기저 $\mathsf{H}$를 이용하여, $\mathfrak G$가 정역 $[\mathsf{H}]$를 약수로 포함하도록 구성할 수 있다.}

\emph{주의:} 그렇더라도 기저 $\mathsf{H}$에서 출발하여, 바로 $\mathsf{H}$에 대해서가 아니라 다른 어떤 기저 $\mathsf{H}'$에 대해서 기저 성질 1)과 2)를 갖는 영역 $\mathfrak G$를 구성할 수 있음은 물론이다. 예를 들어 Zermelo 영역 $\mathfrak G_\eta$의 전체 구성에서 어떤 기저원소 $\eta$를 다항식 $f(\eta)$로 바꾸어 영역 $\mathfrak G'$를 얻는다고 하자. $\mathfrak G'$는 $\eta$도 $[\mathsf{H}]$도 포함하지 않는다. 그러나 기저 $\mathsf{H}$에서 기저원소 $\eta$를 $\zeta=f(\eta)$로 바꾸면, $\mathsf{H}$는 다시 대수적 기저 $\mathsf{H}'$가 되며, $\mathfrak G'$에 대해서는 $\mathsf{H}'$에 관한 기저 성질 1)과 2)가 성립한다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 2.\\[0.3em]\textbf{기저 성질 4)와 5)의 배제.}\end{center}\nopagebreak[4]

이제 영역 $\mathfrak G$가 나머지 기저 성질 가운데 어느 것도 반드시 만족할 필요가 없음을 보이겠다. \emph{먼저} Zermelo의 구성에서 정역 $[\mathsf{H}]$를 정수적 유리 “함수식”으로 이루어진 영역으로 바꿈으로써 4)와 5)가 성립하지 않게 한다.

Weber에 따르면,\srcfn{*)}{H.~Weber, Lehrbuch der Algebra. Kleine Ausgabe, §~96과 97.} \emph{유리 함수식}이란 유리수 계수를 갖는 유리함수를 다음과 같이 유일하게 정해지는 꼴로 나타낸 것을 말한다. \[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\] 여기서 $E_1$, $E_2$는 서로소인 원시다항식으로서 유리정수 계수를 가지며, $a$는 양의 유리수, 곧 $A$의 절댓값을 뜻한다. 특히 $a$가 \emph{유리정수}이면 $A$를 \emph{정수적 유리 \NFolio{9}{107}함수식}이라 한다. 정수적 유리 함수식의 특수한 경우에는 유리정수와 유리정수 계수의 다항식이 포함된다. 반면 정수가 아닌 유리수와 정수가 아닌 유리수 계수의 다항식은 분수형 유리 함수식으로 분류해야 한다.

\emph{이제 영역 $\mathfrak G$가 각각 유한개의 기저원소 $\eta$에 관한 모든 정수적 유리 함수식의 전체 $\mathfrak J$와, $\mathfrak J$에 대하여 대수적으로 정수인 모든 함수로 이루어진다고 하자.} 여기서 후자의 함수란 최고차항의 계수가 단위원이고 나머지 계수들이 정수적 유리 함수식인 \emph{어떤} 방정식을 만족하는 함수이다.

$\mathfrak G$가 성질 I--IV를 만족한다는 증명은 Zermelo의 해당 증명과 정확히 나란히 진행되므로 간단히만 적겠다. 우선 $\mathfrak G$가 Zermelo 영역 $\mathfrak G_\eta$를 약수로 포함하므로 II와 III은 명백하다. 또한 유리정수 계수 다항식에 관한 Gauss 정리에 따르면 정수적 유리 함수식들의 합, 차, 곱도 다시 \emph{정수적} 유리 함수식이다. 따라서 $\mathfrak J$는 정역을 이룬다. 알려진 논법에 따라\srcfn{*)}{예컨대 Weber, §~97, 8 참조.} $\mathfrak G$도 정역이 되므로 I이 성립한다. 더 나아가 확장된 Gauss 정리로부터\srcfn{**)}{Weber, §~20, 5.} 다음 두 보조정리가 따른다. “$z$가 \emph{어떤} 방정식을 통해 $\mathfrak J$에 대하여 대수적으로 정수이면, 모든 유리 함수식의 체에 대하여 $z$가 만족하는 \emph{기약}방정식을 통해서도 그러하다.”\srcfn{***)}{Weber, §~97, 4 참조.} 그리고 “어떤 대수적 수가 만족하는, 모든 유리수의 체에 대하여 기약인 방정식은 모든 유리 함수식의 체에 대해서도 기약이다.” 그러므로 $\mathfrak G$는 분수형 대수수를 포함할 수 없다. 이로써 IV와 따라서 추상적 성질 I--IV가 모두 성립함이 증명되었다.

\emph{그러나 어떠한 정렬에서도 $\mathfrak G$로부터, $\mathfrak G$가 기저원소들의 모든 분수형 유리함수와 분수형 대수함수를 배제하도록 기저를 골라낼 수는 없다.} 실제로 영역의 어떤 함수 $z(\eta)$를 기저원소로 고른다고 하자. 이 함수는 다음 방정식으로 정의된다. \[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\] 여기서 $A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$ 는 정수적 유리 함수식이다. 그러면 함수 $\frac{a_k}{z}$는 $\mathfrak G$에 속하며, $\frac{a_k}{\sqrt z}$, $\frac{a_k}{\sqrt[3]z}$ 등도 마찬가지이다.\srcfn{*)}{완전히 같은 방식으로, $\eta$의 \emph{모든} 대수함수에 어떤 유리정수를 곱하여 함수식 영역 $\mathfrak G$의 원소로 만들 수 있다. 따라서 이 영역은 \emph{모든 복소수를 $\mathfrak G$의 한 원소와 한 유리정수의 몫으로 나타낼 수 있다}는 성질을 갖는다. 이는 대수적 수의 경우와 유사하다.} 따라서 \emph{영역 $\mathfrak G$들의 전체에 대하여} \emph{기저 성질} 4)\emph{와} 5)가 배제된다.

\emph{주의:} \NFolio{9}{108}§~3의 한 예는 $\mathfrak G$가 분수형 유리수나 분수형 대수수를 포함하지 않으면서도, 모든 정렬에서 \emph{분수형 유리 함수식}을 포함할 수 있음을 보일 것이다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 3.\\[0.3em]\textbf{기저 성질 3)의 배제.}\end{center}\nopagebreak[4]

기저 성질 3)을 배제하기 위해 일반화된 \emph{가군 영역}을 사용한다. 이 영역에서는 영역의 다항식에 들어가는 인수가 더 이상 부정원 자체가 아니라 부정원들의 모든 정수적 대수함수이며,\srcfn{**)}{여기서 “정수적 대수함수”는 언제나 \emph{정수적인} 계수를 갖는 것을 뜻한다. 즉, 최고차항의 계수가 단위원이고 나머지 계수들이 대수적 정수 계수를 갖는 $\eta$의 다항식, 곧 $[\mathsf{H}]$의 다항식인 어떤 방정식을 만족하는 함수이다. 특히 $[\mathsf{H}]$의 모든 다항식은 정수적 대수함수에 속한다.} 부정원 자체는 가군 기저의 역할을 맡는다.

\emph{$\mathfrak G$는 다음 모든 양으로 이루어진다고 하자.} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\end{array}
\] \emph{여기서 $\alpha$는 모든 대수적 정수를, $\eta_1\cdots \eta_t$는 모든 기저원소를 두루 취하며, $g_1(\eta)\cdots g_t(\eta)$는 $\eta_1\cdots\eta_t$의 각 고정된 조합마다 서로 독립적으로 $\eta$의 모든 정수적 대수함수를 두루 취한다.}\srcfn{***)}{가군 성질은 양 $z-\alpha$에 성립한다.}

이 가군 영역이 성질 I--IV를 만족함은 쉽게 증명할 수 있다. 우선 두 양 $z$를 더하거나 빼거나 곱해도 다시 꼴 (1)이 되므로 I이 성립한다. 또한 $\mathfrak G$는 모든 기저원소 $\eta$를 포함하고, $g(\eta)$가 $\eta$의 모든 정수적 대수함수를 두루 취할 때 모든 양 $\eta\cdot g(\eta)$도 포함한다. 따라서 $\eta$의 모든 \emph{정수적} 대수함수, 나아가 $\eta$의 모든 대수함수를 $\mathfrak G$의 두 양의 몫으로 나타낼 수 있으므로 II가 증명된다. 더 나아가 표현 (1)은 특히 $g_1=0\cdots g_t=0$으로 놓을 때 모든 대수적 정수를 포함한다. 그러나 $z$는 어떤 분수형 대수수와도 같아질 수 없다. 실제로 $z$가 대수적 수 $\beta$를 나타낸다면 \[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\] \NFolio{9}{109}가 $\eta$에 관하여 항등적으로 성립하므로 반드시 $\beta=\alpha$이다. 이는 다음 특수화에서 알 수 있다. \[
 \eta_1=0\cdots \eta_t=0,
\] 이때 승수 $g_1(\eta)\cdots g_t(\eta)$는 \emph{정수적} 대수함수이므로 유한한 값을 유지한다. 곧 \emph{정수적} 대수함수나 수로 바뀐다.\srcfn{*)}{IV에 대한 이 더 자세한 증명은 이 절 끝의 확장된 예 때문에 제시하였다. 여기서는 $z$가 구성상 \emph{정수적} 대수함수라는 지적만으로도 충분하다.} 따라서 $\mathfrak G$는 조건 I--IV를 만족한다.

\emph{반대로, 어떠한 정렬에서도 기저원소들의 모든 정수적 대수함수가 $\mathfrak G$에 속하도록 $\mathfrak G$에서 기저를 골라낼 수는 없다.} 실제로 영역에서 기저원소로 고를 임의의 함수 $z(\eta)$를 생각하자. 이 함수는 부정원 $\eta$를 실제로 포함해야 한다. 그러면 \(\zeta=\sqrt[\nu]{z-\alpha}
\) 로 주어지는 함수들은 $\nu$가 $z$에 따라 정해지는 어떤 유한한 경계를 넘으면 더 이상 $\mathfrak G$에 속할 수 없음을 보이겠다.

가령 $\zeta$가 $\mathfrak G$에 속한다고 하자. 그러면 (1)에 따라 다음 꼴이 된다. \[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\] 여기서 $h_1(\eta)\cdots h_\tau(\eta)$는 다시 $\eta$의 \emph{정수적} 대수함수이고, $\eta_{i_1}\cdots\eta_{i_\tau}$는 임의의 기저원소로서 특히 $\eta_1\cdots\eta_t$와 일치할 수도 있다. 먼저 대수적 정수 $\gamma$가 0임을 보인다. $h_1(\eta)\cdots h_\tau(\eta)$가 \emph{정수적} 대수함수이므로, 나머지 $\eta$의 값이 어떠하든 $\eta_{i_1}=0\cdots\eta_{i_\tau}=0$이면 $\zeta$는 $\gamma$와 같다. 특히 다음과 같이 놓으면 $\zeta$는 $\gamma$와 같다. \[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\] 그러나 이 특수화에서는 (1)에 따라 함수 $(z-\alpha)$가 0이 되고, 따라서 $\zeta$도 0이 된다. 그러므로 $\gamma=0$이며 \[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\] 를 얻는다. 이를 $\nu$제곱하면 \[
 \zeta^\nu=z-\alpha=F_\nu(\eta)
\] 를 얻는다. 여기서 $F_\nu(\eta)$는 $\eta_{i_1}\cdots\eta_{i_\tau}$에 관한 $\nu$차 동차형식으로서 항등적으로 0이 되지 않으며, 그 계수들은 $\eta$의 정수적 대수함수이다. 한편 (1)에 따라 $\eta$의 \emph{정수적} 대수함수인 $z-\alpha$는 $[\mathsf{H}]$에 대하여 기약인 다음 방정식을 만족한다. \[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\] 여기서 마지막 계수 $C(\eta)$는 $(z-\alpha)$와 그 켤레들의 곱인 다항식이며, 그 \emph{차수}를 $\lambda$라 하자. 다른 \NFolio{9}{110}한편 $z-\alpha=F_\nu(\eta)$에서 $F_\nu(\eta)$와 그에 대응하는 켤레들을 곱하면 \[
 C(\eta)=G_{\nu\varkappa}(\eta),
\] 를 얻는다. 여기서 $G_{\nu\varkappa}(\eta)$는 $\eta_{i_1}\cdots\eta_{i_\tau}$에 관한 $\nu\varkappa$차 동차형식이고, 그 계수들은 $\eta$의 다항식이다. 따라서 $G_{\nu\varkappa}$의 $\eta$에 관한 \emph{차수는 적어도} $\nu\varkappa$이고, 곧 $\lambda\geqq\nu\varkappa$이다. 다시 말해, \emph{$\nu>\frac{\lambda}{\varkappa}$인 함수 $\sqrt[\nu]{z-\alpha}$는 $\mathfrak G$에 속하지 않는다. 따라서 영역 $\mathfrak G$들의 전체에 대하여 기저 성질} 3)\emph{이 배제된다.}

\emph{주의:} 방금 구성한 영역을 조금 일반화하면 어떠한 정렬에서도 \emph{분수형 함수식}을 포함하는 영역 $\mathfrak G$를 얻는다. $\mathfrak G$가 다음과 같은 모든 양으로 이루어진다고 하자. \[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\] 다만 이제 $\gamma(\eta)$는 $\eta$의 대수적으로 정수이되 \emph{반드시 정수적인 계수를 갖지는 않는} 모든 함수를 두루 취한다. 성질 I--IV의 증명은 위와 같다. 그런데 $\mathfrak G$는 각 함수 $z$와 더불어 $a\cdot(z-\alpha)$도 포함하며, 여기서 $a$는 임의의 유리수 또는 분수형 대수수이다. 따라서 어떠한 정렬에서도 분수형 함수식이 나타난다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 4.\\[0.3em]\textbf{대수적으로 정수인 초월수로 이루어진 가장 일반적인 영역.}\end{center}\nopagebreak[4]

다음을 더 편리하게 서술하기 위해 다음 표현을 도입하자. “\emph{양 $z$는 $\mathfrak T$에 대하여 대수적으로 정수이다}.” 이는 $\mathfrak T$가 임의로 주어진 영역일 때, $z$가 최고차항의 계수는 단위원이고 나머지 계수들은 $\mathfrak T$의 양들로 된 정수 계수 다항식인 \emph{어떤} 방정식을 만족한다는 뜻이다.\srcfn{*)}{$\mathfrak T$가 정역이면 최고차항의 계수는 단위원이고 나머지 계수들은 $\mathfrak T$의 양이 된다.}

영역 $\mathfrak T$가 다음 조건을 만족하면 이를 \emph{대수적 정수성에 관하여 닫혀 있다}고 한다(서론 참조).
\begin{enumerate}
\item[V.] $\mathfrak T$에 대하여 대수적으로 정수인 모든 양은 $\mathfrak T$에 속한다.
\end{enumerate}

먼저 Zermelo 영역 $\mathfrak G_\eta$가 \emph{추상적 성질} V를 가짐을 보이겠다. 어떤 양 $z$가 방정식 $f(z)=0$을 통하여 $\mathfrak G_\eta$에 대하여 대수적으로 정수인 것으로 하자. $f(z)$에 $[\mathsf{H}]$에 관한 켤레들을 곱하면 $z$가 $[\mathsf{H}]$에 대해서도 대수적으로 정수임을 알 수 있고, 따라서 이는 $\mathfrak G_\eta$에 속한다. §~2에서 살펴본 함수식 영역도 마찬가지로 대수적 정수성에 관하여 닫혀 있다.

반면 §~3에서 살펴본 가군 영역은 기저 성질 3)을 갖지 않으므로 성질 V가 모든 영역 $\mathfrak G$에 성립하지는 않음을 보여 준다. 더 정확히 말하면, §~3에서는 그 \NFolio{9}{111}가군 영역이 영역의 어떠한 \emph{초월 원소}에 관해서도 대수적 정수성에 관하여 닫혀 있지 않음이 드러났다. 물론 III과 IV에 따라 영역의 \emph{각 대수적 원소}에 관해서는 닫혀 있다.

따라서 먼저 영역 $\mathfrak G$들의 전체 가운데 추상적 성질 V까지 갖는 것들을 골라내고, 이를 “\emph{대수적으로 정수인 초월수로 이루어진 영역 $\mathfrak H$}”라 부르기로 한다.

$\mathfrak H$를 그러한 영역이라 하고, $\mathsf{H}$를 $\mathfrak H$의 모든 수의 대수적 기저라 하자. II에 따라 $\mathsf{H}$는 동시에 \emph{모든} 수의 대수적 기저이다. III, I, V에 따라 $\mathfrak H$는 $\mathsf{H}$와 더불어 $\eta$의 모든 정수적 대수함수, 곧 Zermelo 영역 $\mathfrak G_\eta$도 포함한다. 따라서 §~1과 마찬가지로 다음이 성립한다. \emph{대수적으로 정수인 초월수로 이루어진 모든 영역 $\mathfrak H$는 모든 수의 대수적 기저를 이용하여, $\mathfrak H$가 Zermelo 영역 $\mathfrak G_\eta$를 약수로 포함하도록 구성할 수 있다.}

이제 $\mathsf{H}$를 모든 수의 임의의 대수적 기저라 하고, $\mathsf{H}$를 포함하는 모든 영역 $\mathfrak H$의 전체를 $\mathfrak M(\mathfrak H)$로 나타내자. 방금 증명한 바에 따라 $\mathfrak M(\mathfrak H)$의 각 영역 $\mathfrak H$는 Zermelo 영역 $\mathfrak G_\eta$를 약수로 포함한다. 또한 $\mathfrak G_\eta$ 자체도 영역 $\mathfrak H$이므로, $\mathfrak G_\eta$는 $\mathfrak M(\mathfrak H)$의 모든 영역 $\mathfrak H$의 \emph{최대공약수, 곧 교집합}이다. 이로써 $\mathfrak G_\eta$가 추상적으로 정의된다. 동시에 $\mathfrak M(\mathfrak H)$가 교집합을 취하는 연산에 관하여 닫혀 있음도 곧바로 따른다. 즉, $\mathfrak M(\mathfrak H)$의 어떠한 부분계에 속하는 모든 영역 $\mathfrak H$의 교집합도 $\mathfrak M(\mathfrak H)$에 속한다. 실제로 교집합에는 I과 V가 성립하고, $\mathfrak G_\eta$가 약수이므로 II와 III도 성립하며, 그 교집합이 $\mathfrak H$의 약수이므로 IV도 성립한다.

§~2의 함수식 영역 예가 보여 주듯이, 영역 $\mathfrak H$는 일반적으로 $\mathfrak G_\eta$ 외에도 다른 함수들을 포함한다. $\psi(\eta)$를 그러한 $\eta$의 유리함수 또는 대수함수라 하자. 그러면 I에 따라 $\mathfrak H$는 $\psi$와 $\mathfrak G_\eta$의 함수들 가운데 각각 유한개를 택해 만든 모든 다항식 결합도 포함한다. 이렇게 생기는 정역, 곧 계수가 $\mathfrak G_\eta$에 속하는 $\psi$의 모든 다항식으로 이루어진 정역을 $[\mathfrak G_\eta,\psi]$로 나타내고, 이 과정을 “\emph{$\mathfrak G_\eta$에 $\psi$를 다항식적으로 첨가하는 것}”이라 하자. 더 나아가 V에 따라 $[\mathfrak G_\eta,\psi]$에 대하여 대수적으로 정수인 모든 함수도 $\mathfrak H$에 속한다. 이렇게 생기는 영역을 $\{\mathfrak G_\eta,\psi\}$로 나타내고, 이 과정을 “\emph{$\mathfrak G_\eta$에 $\psi$를 대수적 정수로 첨가하는 것}”이라 하자. $\{\mathfrak G_\eta,\psi\}$는 계수가 $\mathfrak G_\eta$에 속하는 $\psi$의 모든 정수적 대수함수로 이루어지므로, 알려진 논법에 따라\srcfn{*)}{예컨대 Weber, §~97, 6과 7 참조.} 정역이다.

$\{\mathfrak G_\eta,\psi\}$도 대수적 정수성에 관하여 닫혀 있어 조건 V를 만족함을 보이겠다. 실제로 $z$가 다음 방정식을 통하여 $\{\mathfrak G_\eta,\psi\}$에 대하여 대수적으로 정수인 것으로 하자. \[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\] 여기서 $a\cdots c$는 $\{\mathfrak G_\eta,\psi\}$의 양으로서 계수가 $[\mathfrak G_\eta,\psi]$에 속하는 다음 방정식들을 만족한다. \[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\] \NFolio{9}{112}그 근들을 $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$라 하자. 이제 근들의 모든 조합에 걸쳐 곱을 만들면 \[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\] 를 얻는다. $g(z)$의 최고차항의 계수는 단위원이고 나머지 계수들은 $[\mathfrak G_\eta,\psi]$의 양이므로, $z$는 $\{\mathfrak G_\eta,\psi\}$에 속한다.\srcfn{*)}{따라서 \emph{어떤} 방정식에 의해 대수적으로 정수인 것을 정의하면, I과 V를 증명할 때 기초체에 관한 기약성 개념이 필요하지 않다. §~2도 참조하라. 거기서는 IV를 증명하기 위해서만, 임의의 방정식에 의한 대수적 정수성의 정의에서 기약방정식으로 넘어가는 보조정리가 필요하다. 이 보조정리는 현재의 경우 일반적으로 더 이상 성립하지 않으므로, IV를 함수 $\psi$에 대한 별도의 조건으로 부과해야 한다.}

따라서 영역 $\{\mathfrak G_\eta,\psi\}$는 성질 I과 V를 가지며, $\mathfrak G_\eta$가 그 약수이므로 II와 III도 가진다. IV의 성립 여부는 $\psi$의 선택에 달려 있다. 예를 들어 $\psi=\frac{1}{n\cdot\eta}$이면 $\frac1n$이 영역에 속하므로 IV가 성립하지 않는다. 반면 §~2에 따라 $\psi=\frac1\eta$일 때나 $\psi=\frac{\eta}{n}$일 때에는 IV가 성립한다. 실제로 후자의 경우 $\{\mathfrak G_\eta,\psi\}$의 어떤 함수가 대수적 수를 나타내면 $\eta=0$으로 놓아도 그 값이 유지된다. 그러면 그 함수는 $\mathfrak G_\eta$의 함수로 바뀌고, 따라서 대수적 정수로 바뀐다.

\emph{그러므로 대수적 정수 첨가를 통해 어떠한 분수형 대수수도 영역에 들어오지 않는다는 조건을 $\psi$에 부과하면, $\{\mathfrak G_\eta,\psi\}$는 영역 $\mathfrak H$가 된다.}

$\eta$의 유리함수 또는 대수함수로 이루어진 \emph{임의의 계} $\mathfrak S$를 $\mathfrak G_\eta$에 \emph{다항식적으로} 또는 \emph{대수적 정수로 첨가}하는 것도 완전히 같은 방식으로 정의한다. 다항식적 첨가는 정역 $[\mathfrak G_\eta,\mathfrak S]$를 낳는다. 이는 $\mathfrak G_\eta$와 $\mathfrak S$에서 각각 유한개씩 택한 양으로 만든 모든 정수 계수 다항식으로 이루어진다. 대수적 정수 첨가는 영역 $\{\mathfrak G_\eta,\mathfrak S\}$를 낳는다. 이는 $[\mathfrak G_\eta,\mathfrak S]$에 대하여 \NFolio{9}{113}대수적으로 정수인 모든 양으로 이루어진다. 위와 글자 그대로 같은 방식으로 정역 $\{\mathfrak G_\eta,\mathfrak S\}$가 대수적 정수성에 관하여 닫혀 있고 II와 III도 만족함을 알 수 있다. 따라서 위와 마찬가지로 다음이 성립한다.

\emph{대수적 정수 첨가를 통해 어떠한 분수형 대수수도 영역에 들어오지 않는다는 조건을 $\mathfrak S$에 부과하면, $\{\mathfrak G_\eta,\mathfrak S\}$는 영역 $\mathfrak H$가 된다.} 다시 말해 $\mathfrak S$는 허용 가능한 계가 된다.\srcfn{*)}{더 일반적으로도 같은 방식으로 다음을 알 수 있다. $\mathfrak T$를 임의의 영역이라 하고 $\{\mathfrak T\}$가 $\mathfrak T$에 대하여 대수적으로 정수인 모든 양의 전체를 나타낸다면, $\{\mathfrak T\}$는 대수적 정수성에 관하여 닫혀 있다.}

이제 그 역도 성립한다는 사실이 중요하다. 따라서 $\mathfrak S$가 모든 허용 가능한 계를 두루 취하면 영역 $\{\mathfrak G_\eta,\mathfrak S\}$가 실제로 $\mathfrak M(\mathfrak H)$의 모든 영역 $\mathfrak H$를 빠짐없이 준다. 실제로 $\mathfrak H$를 $\mathfrak M(\mathfrak H)$의 임의의 영역이라 하고, $\mathfrak L=\mathfrak H-\mathfrak G_\eta$가 $\mathfrak H$에 속하지만 $\mathfrak G_\eta$에는 속하지 않는 모든 함수로 이루어진 계를 나타낸다고 하자. V에 따라 $\mathfrak H$는 영역 $\{\mathfrak G_\eta,\mathfrak L\}$을 약수로 포함한다. 반대로 $\{\mathfrak G_\eta,\mathfrak L\}$도 $\mathfrak H$를 약수로 포함한다. 실제로 이는 $\mathfrak G_\eta$와 $\mathfrak L$을 모두 포함하며, 두 계가 공통 원소를 갖지 않으므로 그 합집합인 $\mathfrak H$도 포함한다. 따라서 $\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$이다. $\mathfrak H$가 IV를 만족하므로 $\mathfrak L$은 물론 허용 가능한 계이다.\srcfn{**)}{$\mathfrak L$의 한 부분계를 첨가하는 것만으로도 충분할 수 있다. 예를 들어 §~2의 함수식 영역은 모든 정수적 유리 함수식 가운데 다항식을 제외한 것들을 $\mathfrak G_\eta$에 대수적 정수로 첨가하여 얻어진다.}

$\mathsf{H}$가 가능한 모든 대수적 기저를 두루 취하면, 처음에 증명한 대로 $\mathfrak M(\mathfrak H)$는 모든 영역 $\mathfrak H$의 전체를 두루 취한다. 따라서 대수적으로 정수인 초월수로 이루어진 가장 일반적인 영역 $\mathfrak H$에 관한 물음은 이 절의 다음 결과들로 완전히 답해진다.
\begin{enumerate}
\item[a)] \emph{$\mathfrak M(\mathfrak H)$의 모든 영역 $\mathfrak H$의 교집합은 Zermelo 영역 $\mathfrak G_\eta$이며, 이 영역 자체도 영역 $\mathfrak H$이다. $\mathfrak M(\mathfrak H)$는 교집합을 취하는 연산에 관하여 닫혀 있다.}
\item[b)] \emph{$\mathfrak M(\mathfrak H)$의 각 영역 $\mathfrak H$는 허용 가능한 계 $\mathfrak S$를 $\mathfrak G_\eta$에 대수적 정수로 첨가하여 생긴다. $\mathsf{H}$가 가능한 모든 대수적 기저를 두루 취하면 $\mathfrak M(\mathfrak H)$는 모든 영역 $\mathfrak H$의 전체를 두루 취한다.}\srcfn{***)}{허용 가능한 계 $\mathfrak S$는 다음과 같이 찾을 수 있다. $\eta$의 모든 분수형 대수함수에 임의의 정렬순서 $\Omega$를 부여하고, 그 함수를 $\mathfrak G_\eta$와 앞서 받아들인 함수들에 대수적 정수로 첨가했을 때 분수형 대수수를 만들어 내는 경우를 제외하고 나머지 모든 함수를 $\mathfrak S$에 넣는다. 이 절차는 임의의 위치에서 멈출 수 있다. $\Omega$가 모든 정렬순서를 두루 취하고, 각 고정된 $\Omega$에서 임의의 위치마다 절차를 멈추게 하면 모든 허용 가능한 계 $\mathfrak S$가 빠짐없이 얻어진다.}
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}§ 5.\\[0.3em]\textbf{대수적 기저를 바탕으로 한 정수적 초월수로 이루어진 가장 일반적인 영역.}\end{center}\nopagebreak[4]

$\mathsf{H}$를 \NFolio{9}{114}모든 수의 임의의 대수적 기저라 하고, $\mathsf{H}$와 따라서 $[\mathsf{H}]$를 포함하는 모든 영역 $\mathfrak G$의 전체를 $\mathfrak M(\mathfrak G)$로 나타내자. $\mathsf{H}$가 임의의 모든 기저를 두루 취하면 $\mathfrak M(\mathfrak G)$는 모든 영역 $\mathfrak G$의 전체를 두루 취한다. 그러므로 §~4에서와 마찬가지로 $\mathfrak M(\mathfrak G)$에 속하는 영역 $\mathfrak G$만 살펴보면 된다.

$\mathfrak M(\mathfrak G)$의 영역 $\mathfrak G$들은 모두 $[\mathsf{H}]$를 약수로 포함한다. 그러나 $[\mathsf{H}]$ 자체는 영역 $\mathfrak G$가 아니므로, §~4에서처럼 $[\mathsf{H}]$가 최대공약수라고 결론지을 수는 없다. 그럼에도 실제로 그러하다는 사실은 §~3의 가군 영역을 조금 일반화하여 얻는 $\mathfrak M(\mathfrak G)$의 가산개 영역 $\mathfrak G$가 보여 준다. 이 영역들의 공통 원소는 실제로 $[\mathsf{H}]$의 원소뿐이다.

\emph{영역 $\mathfrak G_\nu$} $(\nu=1,2\cdots$ in inf.$)$ \emph{는, 각 고정된 $\nu$에 대하여, 다음 모든 양으로 이루어진다고 하자.} \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\end{array}
\] \emph{여기서 $f(\eta)$는 $\eta$의 모든 정수 계수 다항식을, $\eta_1\cdots\eta_t$는 모든 기저원소를 두루 취한다. 또한 $g_1(\eta)\cdots g_t(\eta)$는 $\eta_1^\nu\cdots\eta_t^\nu$의 각 고정된 조합마다 서로 독립적으로 $\eta$의 모든 정수적 대수함수를 두루 취한다.}

§~3에서와 같은 방식으로 영역 $\mathfrak G_\nu$가 추상적 성질 I--IV를 가짐을 알 수 있다. $\mathfrak G_\nu$는 정수적 대수함수만을 포함하며, $\nu=1$일 때에는 §~3의 영역과 일치한다. 이제 영역 $\mathfrak G_\nu$들이 $[\mathsf{H}]$의 다항식 $f(\eta)$ 이외에는 어떠한 공통 원소도 갖지 않음을 보이겠다. $z$를 $\eta$의 임의의 정수적 대수함수이되 유리함수는 아닌 것으로 하고, $[\mathsf{H}]$에 대하여 기약인 다음 방정식을 만족한다고 하자. \[
\begin{array}{@{}l@{\quad}c@{}}
(2)& z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0
\end{array}
\] 따라서 $\varkappa>1$이다. 다항식 $a_1(\eta)\cdots a_\varkappa(\eta)$의 차수 가운데 가장 큰 것을 $\lambda$라 하자. $z$가 $\mathfrak G_\nu$에 속하면 양 $\zeta=z-f(\eta)$도 $[\mathsf{H}]$에 대하여 기약인 다음 방정식을 만족한다. \[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0,
\end{array}
\] $b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$는 $\zeta$의 대칭함수이므로, (1)에 따라 그 최저차항의 차수는 각각 적어도 $\nu,2\nu,\cdots,\varkappa\nu$이다. (2)와 (3)을 비교하면 \[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\] 를 얻는다. 그러므로 양 $\xi=z+\frac{a_1(\eta)}{\varkappa}$가 방정식 \srcnumdisplay[3.2em]{(4)}{\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
} 을 만족하면 \srcnumdisplay[3.2em]{(5)}{\xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};\qquad
c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}
} 가 된다. 여기서 $b_1(\eta)$은 \NFolio{9}{115}차수가 적어도 $\nu$인 항들로 시작한다. 한편 (2)와 (4)를 비교하면 $c_i(\eta)$는 (2)의 계수 $a_i(\eta)$에 관하여 차수가 $\varkappa$이므로, $\eta$에 관해서는 차수가 \emph{기껏해야} $\varkappa\cdot\lambda$이다. 반면 모든 $b_i(\eta)$는 차수가 적어도 $\nu$인 항들로 시작한다. 따라서 $\nu>\varkappa\cdot\lambda$로 택하면 (5)에서 \[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{또는}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\] 을 얻는다. 이는 가정에 반하여 $z$가 $\eta$의 유리함수가 된다는 뜻이다. 따라서 다음이 성립한다.

$z$가 $\eta$의 정수적 대수함수이되 유리함수가 아니라면, $\nu>\varkappa\lambda$인 어떠한 영역 $\mathfrak G_\nu$에도 $z$가 속할 수 없다. 다시 말해 다음과 같다.

\emph{$\mathfrak M(\mathfrak G)$의 모든 영역 $\mathfrak G$의 교집합은 정역 $[\mathsf{H}]$이다. 이 정역 자체는 영역 $\mathfrak G$가 아니므로, $\mathfrak M(\mathfrak G)$는 교집합을 취하는 연산에 관하여 닫혀 있지 않다.}

따라서 대수적 기저를 이용해 가장 일반적인 영역 $\mathfrak G$를 구성하는 일은 영역 $\mathfrak H$의 경우보다 파악하기 어렵다. 영역 $[\mathsf{H}]$는 성질 I, III, IV를 가진다. 그러므로 임의의 계 $\mathfrak S$를 다항식적으로 첨가하면 생기는 정역 $[\mathsf{H},\mathfrak S]$에는 성질 I과 III이 그대로 남지만, IV는 $\mathfrak S$에 부과해야 할 별도의 조건이 된다. 영역 $\mathfrak G$가 생기려면 II도 $\mathfrak S$에 대한 조건으로 부과해야 한다. 달리 말하면, $(\mathsf{H})$에 관하여\srcfn{*)}{$(\mathsf{H})$는 계수가 대수적 수인 $\eta$의 모든 유리함수로 이루어진 체를 뜻한다.} 유한한 $(\mathsf{H})$ 위의 체 $\mathfrak K$마다, $\mathfrak K$에 관하여 유한한 $\mathfrak K$ 위의 체 $\mathfrak L$이 존재하여, $[\mathsf{H},\mathfrak S]$가 $\mathfrak L$의 한 원시원소를 포함해야 한다.\srcfn{**)}{이에 관해서는 §~7 참조.} 역으로 $\mathfrak M(\mathfrak G)$의 각 영역 $\mathfrak G$도 $[\mathsf{H},\mathfrak S]$ 꼴로 나타낼 수 있다. 따라서 $\mathfrak S$가 이와 같이 제한된 모든 계를 두루 취하게 하면 $\mathfrak M(\mathfrak G)$의 모든 영역 $\mathfrak G$를 얻는다. 이러한 계 $\mathfrak S$의 구조는 다음 절에서 “유리기저”를 이용하면 더 간단하게 드러나며, 동시에 §~4의 정리들과 완전한 유사성이 얻어진다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 6.\\[0.3em]\textbf{유리기저를 바탕으로 한\\
정수적 초월수로 이루어진 가장 일반적인 영역.}\end{center}\nopagebreak[4]

대수적 기저와 유사하게 유리기저를 다음과 같이 정의한다. “수 $\vartheta$들의 계 $\Theta$가 모든 수를 유리적으로 --- $\mathsf{K}$의 계수를 써서\srcfn{*)}{유리함수는 언제나 대수적 수를 계수로 갖는 것을 뜻한다. 이 \emph{대수적} 수 계수들은 III과 IV 때문에 정의에 들어 있다. III과 IV에서도, 그리고 유리기저의 정의에서도 \emph{유리}수 계수를 요구하는 편이 더 상응할 것이다. 이 경우 모든 대수적 수의 체 $\mathsf{K}$를 모든 유리수의 체로 바꾸기만 하면 §~6과 §~7의 결론은 글자 그대로 유지된다.} --- 나타낼 수 있게 하면서, 적어도 하나의 정렬순서에서는 어떠한 기저원소도 유한개의 앞선 기저원소를 써서 --- $\mathsf{K}$의 계수로 --- 유리적으로 나타낼 수 없을 때, $\Theta$를 \NFolio{9}{116}모든 수의 유리기저라 한다.”\srcfn{**)}{선형기저와 대수적 기저의 경우와 달리 여기서는 원소의 순서가 구실을 한다. 예를 들어 $\eta,\sqrt{\eta}$의 순서에서는 두 원소를 모두 넣어야 하지만, 역순에서는 $\sqrt{\eta}$만 넣으면 된다.}

정수적 초월수의 영역 $\mathfrak G$에 정렬순서 $\Omega$가 주어졌다고 하자. 그러면 $\mathfrak G$의 어떤 양 $z$가 $\mathfrak G$의 유한개의 앞선 양을 써서 유리적으로 나타내어질 수 있다. 다시 말해, $z=\varphi(\zeta)$라는 방정식을 만족할 수 있다. 여기서 $\varphi(\zeta)$는 계수가 $\mathsf{K}$에 속하는, $\zeta_1\cdots\zeta_t$의 유리함수이다. 특히 이 영역의 모든 대수적 수 $\alpha$는 방정식 $z=\alpha$를 만족한다. $\mathfrak G$의 나머지 양 $\vartheta$들은 계 $\Theta$를 이루며, 이 계가 $\mathfrak G$의 모든 양의 유리기저임을 보이겠다. 실제로 가정에 따라 각 양 $\vartheta$는 $\Theta$의 앞선 양들에 유리적으로 종속되지 않는다. 또한 귀납 논법\srcfn{***)}{Zermelo, 앞의 글 §~1 참조.}은 모든 관계 $z=\varphi(\zeta)$가 관계 $z=\psi(\vartheta)$를 수반함을 보여 준다. 그렇지 않다면 $\vartheta$들로 유리적으로 나타낼 수 없는 \emph{첫} 원소 $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$가 존재해야 하지만, 그보다 앞선 $\zeta_1\cdots\zeta_t$는 $\vartheta$들의 유리함수이므로 모순이 생긴다. $\Theta$는 II에 따라 동시에 모든 수의 유리기저이다. III와 I에 따라 $\mathfrak G$는 $\Theta$와 더불어 $\vartheta$의 모든 정수 계수 다항식으로 이루어진 정역 $[\Theta]$를 약수로 포함하며, IV에 따라 $[\Theta]$는 어떠한 분수형 대수수도 포함하지 않는다. 따라서 모든 수의 유리기저 $\Theta$는, $\Theta$에서 유도된 정역 $[\Theta]$가 어떠한 분수형 대수수도 포함하지 않는다는 부가조건을 만족한다.\srcfn{*)}{이것이 실제 조건이라는 사실은, 예를 들어 두 양 $\eta,\frac1{2\sqrt{\eta}}$는 기저 원소로 허용되지 않지만 $\eta,\frac1{\sqrt{\eta}}$는 허용된다는 데서 드러난다.} 즉 $\Theta$는 모든 수에 대한 \emph{부가조건을 만족하는 \NFolio{9}{117}유리기저}이다. 그러므로 §~2와 유사하게 다음이 성립한다. \emph{각 영역 $\mathfrak G$는 부가조건을 만족하는 유리기저를 이용하여 구성할 수 있으며, 이때 $\mathfrak G$는 정역 $[\Theta]$를 약수로 포함한다.}

$\Theta$를 모든 수에 대한 부가조건을 만족하는 임의의 유리기저라고 하자. 이러한 기저의 존재는 영역 $\mathfrak G$의 존재로 보장된다. $\Theta$와 따라서 $[\Theta]$를 포함하는 모든 영역 $\mathfrak G$의 전체를 $\mathfrak N(\mathfrak G)$로 나타내자. $\Theta$가 부가조건을 만족하는 임의의 모든 기저를 두루 취하면, 위의 결과에 따라 $\mathfrak N(\mathfrak G)$는 모든 영역 $\mathfrak G$의 전체를 두루 취한다. 따라서 다시 $\mathfrak N(\mathfrak G)$에 속하는 영역 $\mathfrak G$만 살펴보면 된다.

이제 $[\Theta]$ 자체가 영역 $\mathfrak G$이다. 실제로 모든 수는 $\Theta$로 유리적으로, 곧 $[\Theta]$의 두 다항식의 몫으로 나타낼 수 있으며, $[\Theta]$는 그 구성에 따라 나머지 조건 I, III, IV도 만족한다. \emph{따라서 $[\Theta]$는 $\mathfrak N(\mathfrak G)$의 모든 영역 $\mathfrak G$의 최대공약수, 곧 교집합이다. 또한 $\mathfrak N(\mathfrak G)$는 교집합을 취하는 연산에 관하여 닫혀 있다. 즉 $\mathfrak N(\mathfrak G)$의 임의의 부분계에 속하는 모든 영역 $\mathfrak G$의 교집합도 $\mathfrak N(\mathfrak G)$에 속한다.} 실제로 그 교집합에는 I이 성립하고, II와 III은 $[\Theta]$가 약수이라는 데서 따르며, IV는 그 교집합 영역이 어떤 영역 $\mathfrak G$에 약수로 포함된다는 데서 따른다.

$\vartheta$의 유리함수로 이루어진 임의의 계 $\mathfrak S$를 $[\Theta]$에 다항식적으로 첨가하자. $\vartheta$의 모든 대수함수는 유리기저의 성질에 따라 어떤 다른 $\vartheta$들을 써서 유리적으로 나타낼 수 있다. 그러면 정역 $[\Theta,\mathfrak S]$가 생기며, 이 정역에는 성질 I, II, III이 성립한다. 따라서 $\mathfrak S$가 “허용 가능한 계”, 곧 다항식적 첨가로 어떠한 분수형 대수수도 영역 안에 들어오지 않는다는 조건을 만족하면 이는 영역 $\mathfrak G$가 된다. 역으로 $\mathfrak N(\mathfrak G)$의 각 영역 $\mathfrak G$도 $\mathfrak S$를 나머지 계 $\mathfrak G-[\Theta]$로 잡으면 표현 $[\Theta,\mathfrak S]$를 갖는다. 따라서 가장 일반적인 영역 $\mathfrak G$에 대해서도 §~4와 완전히 유사한 다음 결과들이 성립한다.
\begin{enumerate}
\item[a)] \emph{$\mathfrak N(\mathfrak G)$의 모든 영역 $\mathfrak G$의 교집합은 정역 $[\Theta]$이며, 이 정역 자체도 영역 $\mathfrak G$이다. $\mathfrak N(\mathfrak G)$는 교집합을 취하는 연산에 관하여 닫혀 있다.}
\item[b)] \emph{$\mathfrak N(\mathfrak G)$의 각 영역 $\mathfrak G$는 허용 가능한 계 $\mathfrak S$를 $[\Theta]$에 다항식적으로 첨가하여 생긴다. $\Theta$가 부가조건을 만족하는 가능한 모든 유리기저를 두루 취하면, $\mathfrak N(\mathfrak G)$는 모든 영역 $\mathfrak G$의 전체를 두루 취한다.}\srcfn{*)}{가장 일반적인 허용 가능한 계 $\mathfrak S$에 관해서는 §~4에서 말한 내용에서 “대수적”을 “유리적”으로 바꾸기만 하면 된다.}
\end{enumerate}

\emph{주의:} $\Theta$에서 \NFolio{9}{118}$\Theta$의 모든 양에 대한 대수적 기저 $\mathsf{H}$를 골라내면, $\mathsf{H}$는 동시에 모든 수의 대수적 기저가 된다. 역으로 모든 대수적 기저는, 정렬순서에서 $\mathsf{H}$를 맨 앞에 놓으면 유리기저로 확장할 수 있다. 이에 따라 §~5에서 대수적 기저를 이용하여 영역 $\mathfrak G$를 구성한 방식을 다음과 같이 해석할 수 있다. $[\mathsf{H}]$에 첨가할 계 $\mathfrak S$를 두 부분계 $\mathfrak S_1$과 $\mathfrak S_2$로 나눈다. $\mathfrak S_1$을 첨가하는 것은 $\mathsf{H}$를 부가조건을 만족하는 유리기저로 확장하는 것과 같고, 그 뒤 허용 가능한 계 $\mathfrak S_2$를 다시 다항식적으로 첨가한다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 7.\\[0.3em]\textbf{부가조건을 만족하는 가장 일반적인 유리기저의\\
구성.}\end{center}\nopagebreak[4]

앞 절의 결과는 모든 수에 대하여 부가조건을 만족하는 유리기저의 \emph{존재}는 증명했지만, 주어진 정렬순서에 따른 그 구성법은 제시하지 않았다는 점에서 보충이 필요하다. 이 구성은 영역 $\mathfrak G$ 대신 모든 복소수의 체를 다룰 때 부가조건 때문에 더 복잡해진다.\srcfn{**)}{§~6 b)에서는 $\Theta$가 대수적 기저와 기저원소들의 대수적으로 \emph{정수인} 함수들로 이루어진 그러한 특수한 유리기저들만 두루 취하게 해도 충분하다. 그러면 부가조건은 저절로 만족된다. 이를 보려면 §~6에 따라 $\mathfrak G$에서 고른 대수적 기저를 유리기저로 확장하고, 그렇게 얻은 기저에서 $\eta$의 각 분수형 대수함수에 적절히 고른 $\eta$의 다항식을 곱하기만 하면 된다. 그러면 기저 성질은 보존된다. 이 구성은 모든 복소수의 체에도 변함없이 옮길 수 있다. 그러나 §~6에서 생기는, 부가조건을 만족하는 \emph{가장 일반적인} 유리기저의 문제는 그 자체로도 독립적인 관심을 지닌다.}

모든 복소수의 체에 정렬순서 $\Omega$를 부여하자. 그러면 다음 세 가지 유형의 양이 나타날 수 있다.
\begin{enumerate}
\item[1.] 양 $y$. 이를 앞선 --- 3)에서 재귀적으로 정의되는 --- 기저원소들\srcfn{***)}{귀납 논법이 보여 주듯이 그러한 재귀적 정의는 가능하다.}에 다항식적으로 첨가하면, 생기는 정역 안에 분수형 대수수가 들어오게 된다. 앞선 기저원소가 하나도 없으면 이 정역은 $y$의 모든 정수 계수 다항식으로 이루어진다. 특히 모든 분수형 \NFolio{9}{119}대수수는 양 $y$이다. 생기는 정역이 양 $y=\beta$를 포함하기 때문이다.
\item[2.] 성질 1)을 갖지는 않지만, 앞선 수들 가운데 $y$가 아닌 유한개의 수를 써서 유리적으로 나타낼 수 있는 양 $z$. 즉 이들은 $z=\varphi(\zeta_1\cdots\zeta_t)$라는 관계를 만족한다. 여기서 $\varphi$는 계수가 $\mathsf{K}$에 속하는 유리함수이고, $\zeta$들 가운데에는 어떠한 $y$도 없다. 특히 모든 대수적 정수 $\alpha$가 여기에 속한다. 이들은 성질 1)을 갖지 않으며 관계 $z=\alpha$를 만족하기 때문이다.
\item[3.] 1)도 2)도 성립하지 않으며, 앞으로 기저원소라 부를 양 $\vartheta$. 특히 정렬순서에서 첫 번째 초월수 $\vartheta_0$는 그러한 기저원소이다. $\vartheta_0$의 정수 계수 다항식으로는 어떠한 분수형 대수수도 나타낼 수 없고, $\vartheta_0$는 앞선 대수적 수들에 유리적으로 종속될 수도 없기 때문이다.
\end{enumerate}

\emph{이제 모든 기저원소 $\vartheta$로 이루어진 계 $\Theta$가 모든 수에 대하여 부가조건을 만족하는 유리기저임을 보이겠다.}

어떠한 $\vartheta$도 양 $y$가 아니므로 정역 $[\Theta]$는 분수형 대수수를 포함할 수 없다. 따라서 부가조건이 만족된다. 또한 어떠한 $\vartheta$도 양 $z$가 아니므로 각 $\vartheta$는 앞선 기저원소들에 유리적으로 종속되지 않는다. 더 나아가 §~6에서와 똑같은 귀납 논법으로, $\zeta$들 가운데 양 $y$가 하나도 없는 모든 관계 $z=\varphi(\zeta)$는 관계 $z=\psi(\vartheta)$를 수반함을 알 수 있다. 따라서 모든 양 $z$는 $\vartheta$들을 써서 유리적으로 나타낼 수 있다.

이제 더 많은 수고를 요하는 것은 양 $y$도 $\vartheta$들을 써서 유리적으로 나타낼 수 있음을 증명하는 일뿐이다. 먼저 $y$가 $\vartheta$들에 \emph{대수적으로} 종속됨을 보이겠다. 가정에 따라 각 $y$마다 다음 표현을 허용하는 분수형 대수수 $\beta$가 적어도 하나 존재한다. \[
\begin{array}{@{}l@{\quad}c@{}}
(1)& \beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\end{array}
\] 여기서 $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$는 $[\Theta]$의 다항식이므로 어떠한 분수형 대수수도 나타낼 수 없다. 만약 $y$가 $\vartheta$들에 대수적으로 독립이라면 (1)은 $y$에 관한 항등식이어야 하며, 따라서 $\beta=f_0(\vartheta)$가 된다. 이는 $[\Theta]$의 성질과 모순된다.

이 대수적 종속으로부터 \emph{유리적} 종속을 이끌어 내기 위하여 $\Theta$에서 $\Theta$의 모든 양에 대한 대수적 기저 $\mathsf{H}$를 골라낸다. 그러면 각 $y$는 $\vartheta$들의 대수함수이므로 $\eta$들에도 대수적으로 종속된다. 따라서 $y=y(\eta)$는 $(\mathsf{H})$ 위의 대수적 확대체 $(\mathsf{H},y(\eta))$를 정한다. 모든 $\eta$가 동시에 양 $\vartheta$이므로, 유리적 \NFolio{9}{120}종속의 증명은 그러한 각 체에 대하여 $\vartheta$들의 유리함수인 원시원소가 존재함을 보이는 일로 귀착된다. 더 정확히는 $y(\eta)$에 $\eta$의 어떤 다항식을 곱하면 성질 1)을 잃고, 따라서 그러한 원시원소로 바뀜을 보이겠다.

알려져 있듯이 $(\mathsf{H})$와 $(\mathsf{H},y)$ 사이에는 \emph{유한개}의 중간체만 존재한다. 그 가운데 $\vartheta$들로 유리적으로 나타낼 수 있는 원시원소를 가진 것들을 $\mathfrak L_0=(\mathsf{H})$, $\mathfrak L_1\cdots\mathfrak L_\sigma$라 하자. 그러면 그 체의 \emph{각} 원소는 $\vartheta$들의 유리함수가 된다. 이 조건은 적어도 $\mathfrak L_0=(\mathsf{H})$에 대해서는 언제나 만족된다. $\mathfrak L_i$에 속하는 원시함수가 $\frac{g_i(\vartheta)}{h_i(\vartheta)}$로 주어졌다고 하고, 여기서 $g_i,h_i$는 $[\Theta]$의 다항식이라 하자. 그러면 적절한 정수 $\alpha_i$를 택할 때 $[\Theta]$의 다항식 \[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta),
\] 는 $\mathfrak L_i$ 또는 $\mathfrak L_i$ 위의 어떤 대수적 확대체의 원시함수가 된다.\srcfn{*)}{이에 관해서는 §~5의 끝을 참조하라.} 따라서 $\mathfrak L_i$에 속하는 각 함수 $\psi(\eta)$는 다음과 같이 나타낼 수 있다. \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)}
\end{array}
\] 여기서 $a(\eta)$, $a_1(\eta)\cdots a_\varkappa(\eta)$는 $\eta$의 정수 계수 다항식이며, 따라서 $A(\eta,\zeta_i)$와 $a(\eta)$는 $[\Theta]$의 양이다.

$y$가 $\mathfrak L_i$에 관하여 만족하는 기약방정식이 (2)에 따라 다음 꼴이라고 하자. \[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\] 이 방정식의 모든 계수는 $[\Theta]$에 속한다. 그러면 함수 $y_i=f^{(i)}(\eta)\cdot y$는 $\mathfrak L_i$에 관하여 마찬가지로 기약인 다음 방정식을 만족한다. \[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)=0
\] 따라서 이 함수는 동시에 $[\mathsf{H},\zeta_i]$에 대하여 대수적으로 정수이며, $y_i$에 $\eta$의 임의의 다항식을 곱한 것에도 같은 사실이 성립한다. 특히 함수 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\end{array}
\] 는 각각 $\mathfrak L_i$에 관한 다음 기약방정식에 의하여 모든 정역 $[\mathsf{H},\zeta_i]$에 대하여 대수적으로 정수이다. \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\end{array}
\] 이제 $Y$가 우리가 찾는, $\vartheta$들로 유리적으로 나타낼 수 있는 원시원소임을 보이겠다. $Y$와 $[\Theta]$를 써서 어떤 대수적 수 $\gamma$가 다음과 같이 나타난다고 하자. \srcnumdisplay[3.2em]{(5)}{\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu
} 여기서 $k_0(\vartheta)\cdots k_\nu(\vartheta)$는 \NFolio{9}{121}$[\Theta]$의 다항식이다. 이제 (5)의 계수 영역에서 생기는 체 $\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$에 관하여 $Y$가 만족하는 기약방정식을 정하자. 알려져 있듯이 이 방정식은 $(\mathsf{H})$와 $(\mathsf{H},Y)$ 사이에 놓인 $\mathfrak K$와 $(\mathsf{H},Y)$의 교집합체에 관하여 $Y$가 만족하는 기약방정식으로 주어진다. 한편 (3)에 따라 $(\mathsf{H},Y)$는 $(\mathsf{H},y)$와 같다. 더 나아가 $\mathfrak K$의 모든 원소, 따라서 교집합체의 모든 원소는 유한개의 $\vartheta$를 써서 유리적으로 나타낼 수 있으므로, 이 교집합체는 반드시 $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ 가운데 하나, 이를테면 $\mathfrak L_\tau$이다. 따라서 찾는 기약방정식의 차수는 (4)에 따라 $\lambda_\tau$이며, 다음과 같다. \srcnumdisplay[3.2em]{(6)}{Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
} 그 계수들은 $[\Theta]$의 다항식이다. (6)에 따라 (5)를 다음과 같이 바꿀 수 있다. \srcnumdisplay[3.2em]{(7)}{\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
} 여기서 $K_0(\vartheta),K_1(\vartheta),\cdots$는 $\mathfrak K$에 속하면서 동시에 $[\Theta]$의 다항식이다. 그런데 $\gamma$는 대수적 수이므로 관계 (7)의 $Y$에 관한 차수는 $\lambda_\tau$에 이르지 못하며, 따라서 (7)은 $Y$에 관하여 \emph{항등적으로} 성립한다. 그러므로 \[
 \gamma=K_0(\vartheta),
\] 즉 $\gamma$는 $[\Theta]$에 속하고, 따라서 대수적 \emph{정수}이다.

이제 $\gamma$가 $Y$와 $[\Theta]$를 써서 나타낼 수 있는 모든 대수적 수를 두루 취하게 하자. 그러면 $(\mathsf{H},Y)$와 그에 딸린 체 $\mathfrak K$의 교집합체는 언제나 $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ 가운데 하나일 뿐이며, 위의 모든 결론은 그대로 유지된다. 다시 말해 \emph{$Y$를 $[\Theta]$에 다항식적으로 첨가해도 어떠한 분수형 대수수도 나타낼 수 없다}. 따라서 $Y$는 더 이상 성질 1)을 갖지 않는다. 그러므로 2) 또는 3)에 따라 양 $z$나 $\vartheta$이며, 따라서 유한개의 $\vartheta$를 써서 유리적으로 나타낼 수 있다. (3)에 따라 $y$에도 같은 사실이 성립한다. 이로써 \emph{$\Theta$가 모든 수의 유리기저임이 증명되었다.} 역으로 정렬순서에서 $\Theta$를 맨 앞에 두면, 부가조건을 만족하는 모든 유리기저를 1), 2), 3)에 따라 구성할 수 있다. 따라서 다음이 증명되었다. 1), 2), 3)\emph{에 주어진 구성은 모든 수에 대하여 부가조건을 만족하는 가장 일반적인 유리기저를 산출한다.}

\par\Needspace{9\baselineskip}\begin{center}§ 8.\\[0.3em]\textbf{영역 $\mathfrak G$와 $\mathfrak H$의 동형류 분류.\srcfn{*)}{E.~Steinitz, Algebraische Theorie der Körper. Crelles Journal 137 (1910), 특히 §~23과 §~24 참조. (§~23에서는 이미 대수적 기저의 존재가 증명되어 있다.)}}\end{center}\nopagebreak[4]

가장 일반적인 영역 $\mathfrak G$와 \NFolio{9}{122}$\mathfrak H$에 관한 물음과 더불어, 아래에서 더 정확히 규정할 의미에서 같은 구성 원리로 만들어 낼 수 없는 \emph{본질적으로 서로 다른} 영역들에 관한 물음이 제기된다. 이는 이 영역들을 동형류로 분류하는 데 이른다.

\emph{두 영역의 원소들을 일대일로 대응시켜, 한 영역의 임의의 두 원소의 합과 곱에 언제나 대응하는 원소들의 합과 곱이 대응하게 할 수 있을 때, 두 영역은 같은 동형류에 속한다거나 서로 동형이라고 하기로 한다.} 이 정의에 따르면 모든 동형 대응에서 영과 단위원은 각각 자기 자신에 대응하고, 유한개의 원소 사이에 성립하는 모든 대수적 관계는 대응하는 원소들에 대해서도 보존되며 그 역도 성립한다. 따라서 단위원뿐 아니라 모든 유리수도 자기 자신에 대응한다. 반면 대수적 수 전체와 마찬가지로 대수적 정수 전체는 각각 자기 자신 안으로 옮겨지지만, 개별 대수적 수에는 그 켤레가 대응할 수도 있다.

먼저, 고정된 대수적 기저 $\mathsf{H}$를 포함하는 모든 영역 $\mathfrak G$의 전체 $\mathfrak M(\mathfrak G)$에 속하는 각 영역은 다른 대수적 기저 $\mathsf{H}^*$에 딸린 전체 $\mathfrak M^*(\mathfrak G)$의 한 영역과 동형임을 지적해 두자. 실제로 모든 복소수의 체는 어느 대수적 기저에서든 \emph{대수적} 확대를 거쳐 생기므로 그 기저와 같은 기수를 가진다.\srcfn{**)}{Steinitz, §~23과 §~24.} 따라서 $\mathsf{H}$와 $\mathsf{H}^*$는 같은 기수를 가지며, 기저원소 $\eta_i$와 $\eta_i^*$를 서로 대응시키면 원하는 동형사상을 얻는다.\srcfn{***)}{물론 이 논법은 두 \emph{유리}기저 $\Theta$와 $\Theta^*$에 딸린 집합 $\mathfrak N(\mathfrak G)$와 $\mathfrak N^*(\mathfrak G)$에는 적용되지 않는다. $\Theta$와 $\Theta^*$를 서로 유리적으로 나타낼 수 있다는 사실만으로는 $\mathfrak N(\mathfrak G)$와 $\mathfrak N^*(\mathfrak G)$가 동형이라고 결론지을 수 없다. 다만 이 사실은 체 $(\Theta)$와 $(\Theta^*)$ 사이의 동형 대응을 준다.} 그러나 §~2, §~3, §~5의 예에서 알 수 있듯이 $\mathfrak M(\mathfrak G)$는 \emph{서로 동형이 아닌}, 곧 \emph{본질적으로 서로 다른} 영역 $\mathfrak G$들을 포함한다. 동형사상은 모든 대수적 관계를 보존하므로 대수적 기저에는 다시 대수적 기저가 대응해야 한다. 그런데 §~2와 §~3에서는 함수식 \NFolio{9}{123}영역과 가군 영역에 Zermelo 영역의 모든 기저 성질을 만족하는 대수적 기저가 존재하지 않음을 보였다. §~2의 함수식 영역은 대수적 정수성에 관하여 닫혀 있으므로, 부분집합 $\mathfrak M(\mathfrak H)$도 본질적으로 서로 다른 영역 $\mathfrak H$들을 포함한다.

이제 기저를 구성할 때와 마찬가지로 $\mathfrak M(\mathfrak G)$에서 다음 성질을 가진 부분집합 $\mathfrak L(\mathfrak G)$를 골라낼 수 있음을 보이겠다. $\mathfrak L(\mathfrak G)$에 속하는 영역 $\mathfrak G$들은 모두 본질적으로 서로 다르지만, $\mathfrak M(\mathfrak G)$의 각 영역, 따라서 모든 영역 $\mathfrak G$는 $\mathfrak L(\mathfrak G)$의 한 영역과 동형이다. $\mathfrak M(\mathfrak G)$에 정렬순서 $\Omega$를 부여하자. 그러면 $\mathfrak M(\mathfrak G)$의 영역 $\mathfrak G$는 앞선 어떤 영역과 동형일 수도 있고 그렇지 않을 수도 있다. 앞선 어느 영역과도 동형이 아닌 영역 $\mathfrak G$들은 집합 $\mathfrak L(\mathfrak G)$를 이룬다. 구성상 이 집합에는 본질적으로 서로 다른 영역 $\mathfrak G$만 들어 있다. 또한 귀납 논법에 따르면 $\mathfrak M(\mathfrak G)$의 각 영역은 $\mathfrak L(\mathfrak G)$의 한 영역과 동형이다. 실제로 이 성질을 만족하지 않는 첫 영역이 $\mathfrak G_1$이라고 하자. $\mathfrak G_1$은 $\mathfrak L(\mathfrak G)$에 속하거나, 앞선 영역 $\mathfrak G_0$와 동형이다. 후자는 가정에 따라 $\mathfrak L(\mathfrak G)$의 한 영역과 동형이므로 $\mathfrak G_1$도 그러하다. 모든 영역 $\mathfrak G$는 어떤 집합 $\mathfrak M^*(\mathfrak G)$에 속하고, 따라서 $\mathfrak M(\mathfrak G)$의 한 영역과 동형이다. \emph{그러므로 $\mathfrak L(\mathfrak G)$는 영역 $\mathfrak G$의 모든 동형류를 대표한다.}

$\mathfrak L(\mathfrak G)$의 영역 $\mathfrak G$에서 기저원소 $\eta$를 다른 임의의 기저의 기저원소 $\eta^*$로 바꾸면, 위에서 보았듯이 $\mathfrak G$와 동형인 영역이 생긴다. 역으로 $\mathfrak G^*$를 임의의 영역, 따라서 $\mathfrak L(\mathfrak G)$의 어떤 영역 $\mathfrak G$와 동형인 영역이라 하자. 이때 기저원소 $\eta$에 $\mathfrak G^*$의 원소 $\eta^*$가 대응한다면, 이 원소들은 다시 대수적 기저를 이룬다. 또한 $\mathfrak G^*$는 $\eta^*$의 대수함수 가운데 $\mathfrak G$가 $\eta$에 관하여 포함하는 것과 같은 함수들, 또는 그 켤레들을 포함한다. 따라서 \emph{$\mathfrak G$와 동형인 모든 영역}은 $\mathfrak G$와 $(\mathsf{H})$에 관한 그 켤레 영역들에서\srcfn{*)}{$\mathfrak G$의 켤레 영역에 속하는 원소들은 II에 따라 분명 $\mathfrak G$의 원소들을 써서 \emph{유리적으로} 나타낼 수 있다. 그러나 반드시 \emph{다항식적으로} 나타낼 수 있는 것은 아니므로, 켤레 영역은 $\mathfrak G$와 다를 수 있다.} --- 켤레 영역이 $\mathfrak G$와 다를 경우에는 이들도 포함하여 --- 대수적 기저 $\mathsf{H}$가 가능한 모든 대수적 기저를 두루 취하게 함으로써 얻어진다. $\mathfrak L(\mathfrak G)$의 고정된 각 영역 $\mathfrak G_i$에서 이 방법으로 동형류 $\mathfrak K_i$가 생긴다. 이 동형류는 $\mathfrak G_i$와 동형인 모든 영역 $\mathfrak G$만을 빠짐없이 포함하지만, 같은 영역을 여러 번, 심지어 무한히 여러 번 포함할 수도 있다. 위의 방법으로 $\mathfrak K_i$에서 $\mathfrak G_i$와 동형인 각 영역을 정확히 한 번씩만 포함하는 부분집합 $\mathfrak K_i^*$를 골라낼 수 있다. $\mathfrak K_i^*$가 모든 동형류를 두루 취하게 하면, 모든 영역 $\mathfrak G$를 각각 \NFolio{9}{124}정확히 한 번씩 얻는다. 물론 동형류 $\mathfrak K_i$를 특징짓는 데에는 $\mathfrak G_i$ 대신 그 동형류의 다른 어느 영역을 써도 된다. 그 영역에서도 위와 같이 $\mathfrak K_i$의 모든 영역을 이끌어 낼 수 있기 때문이다. 요약하면 다음과 같다.

\emph{$\mathfrak M(\mathfrak G)$에서 부분집합 $\mathfrak L(\mathfrak G)$를 골라내어, $\mathfrak L(\mathfrak G)$의 영역 $\mathfrak G$들을 모든 동형류의 전체와 중복 없이 일대일로 대응시킬 수 있다. 이때 $\mathfrak G_i$에 딸린 동형류 $\mathfrak K_i$는 $\mathfrak G_i$와 $(\mathsf{H})$에 관한 그 켤레 영역들에서 $\mathsf{H}$가 가능한 모든 대수적 기저를 두루 취하게 함으로써 생긴다. $\mathfrak K_i^*$가 $\mathfrak K_i$의 서로 다른 모든 영역을 뜻하고, $\mathfrak K_i^*$가 모든 동형류를 두루 취하게 하면, 모든 영역 $\mathfrak G$를 각각 정확히 한 번씩 얻는다.}\srcfn{*)}{$\mathfrak
M(\mathfrak G)$는 §~6과 §~7에 따라 다음과 같이 구성한다. §~7에 따라 대수적 기저 $\mathsf{H}$를 그것에서 생기는, 부가조건을 만족하는 각 유리기저 $\Theta$로 확장하고, 각 $\Theta$에 대하여 §~6$^{\mathrm b}$에 따라 $\Theta$를 포함하는 모든 영역 $\mathfrak G$의 전체 $\mathfrak N(\mathfrak G)$를 만든다.}

대수적으로 정수인 초월수로 이루어진 영역 $\mathfrak H$에 대해서도 같은 사실이 성립한다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 9.\\[0.3em]\textbf{영역 $\mathfrak G$의 가산무한히 많은 동형류의 한 예.}\end{center}\nopagebreak[4]

§~4$^{\mathrm b}$와 §~6$^{\mathrm b}$에 제시한 구성들의 기수는 그곳의 주에서 알 수 있듯이 모든 정렬순서의 기수와 같고, 따라서 연속체의 기수를 $c$라 할 때 $2^c$와 같다. 그러나 여기서 각 영역을 정확히 한 번씩 센 모든 영역 $\mathfrak G$의 전체가 갖는 기수를 역으로 알아낼 수는 없으며, 모든 동형류의 기수는 더더욱 알아낼 수 없다. 동형류의 수가 유한하지 않다는 사실을 §~5의 영역들과 비슷한 가산무한히 많은 영역 $\mathfrak G$의 예로 보이겠다. 이 영역들은 모두 본질적으로 서로 다름이 드러날 것이므로 가산무한히 많은 동형류를 준다.\srcfn{**)}{§~5의 영역 $\mathfrak G$들도 마찬가지로 가산무한히 많은 동형류를 주지만, 그 증명은 조금 더 복잡하다.}

§~5의 (1)과 마찬가지로 \emph{영역 $\mathfrak G_\sigma$가 다음 모든 양으로 이루어진다고 하자.} \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\end{array}
\] \emph{여기서 $a_i(\eta)$는 $\eta$의 $i$차 동차형식을 뜻하고, 가군 $\mathfrak M_\sigma$는 $\eta$의 모든 $\sigma$차 거듭제곱곱을 기저로}\srcfn{***)}{물론 개별 $z$마다 가군에 나타나는 $\eta$의 거듭제곱곱은 \emph{유한}개뿐이다.}\emph{, $\eta$의 모든 정수적 대수함수를 승수로 가진다.} 두 영역 $\mathfrak G_\sigma$와 $\mathfrak G_\tau$ $(\sigma\ne\tau)$ 사이에 동형 대응이 있으면 가군 $\mathfrak M_\sigma$와 $\mathfrak M_\tau$도 반드시 서로 동형으로 대응함을 보이겠다. 그러면 그러한 동형 대응이 불가능하다는 결론이 쉽게 따른다. $\mathfrak G_\tau$의 \NFolio{9}{125}부정원들을 $\zeta$라 하고, 동형 대응에 따라 이 $\zeta$들에 $\mathfrak G_\sigma$의 양 $f(\eta)$들이 대응한다고 하자. 동형 대응은 몫을 취해도 보존되므로, $\zeta$의 모든 정수적 대수함수로 이루어진 영역 $\mathfrak G_\zeta$에는 \emph{대수적 정수성에 관하여 닫힌 영역} $\mathfrak T$가 대응한다. 이 영역은 $f(\eta)$에 대하여 대수적으로 정수인 모든 함수로 이루어지며, 따라서 이 함수들은 $\eta$에 관해서도 대수적으로 정수이다.

(1)의 한 양에 $\mathfrak M_\tau$의 한 양이 대응한다고 하자. $\mathfrak M_\tau$의 가군 성질에 따라 (1)에 $\mathfrak T$의 임의의 양 $\psi(\eta)$를 곱한 것도 $\mathfrak G_\sigma$에 속해야 한다. 식으로 쓰면 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] 모든 $\eta$를 영으로 놓으면 $a_0\cdot\psi(0)=b_0$를 얻으므로, (2)는 다음과 같이 바뀐다. \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\] $\psi(\eta)$와 더불어 각 $\nu$에 대하여 함수 \[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\] 도 $\mathfrak T$에 속하고 $\chi_\nu(0)=0$이므로, (3)과 마찬가지로 다음 식들이 성립한다. \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\end{array}
\] $\chi_1=\psi(\eta)-\psi(0)$와 그 $\varkappa-1$개 켤레의 곱을 차수 $\lambda$인 $A(\eta)$라 하자. $\chi_1(0)=0$이므로 $A(\eta)$는 차수가 적어도 1인 항들로 시작해야 한다. (4)에서 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\end{array}
\] 를 얻는다. 따라서 $a_0\ne0$이면 §~3에서와 마찬가지로 $\lambda>\nu\varkappa$이다. 그러나 $\nu<\frac{\lambda}{\varkappa}$라는 제한은 $\mathfrak T$가 대수적 정수성에 관하여 닫혀 있다는 사실과 모순되므로, 반드시 $a_0=0$이다. 이제 (4)에서 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1};
\end{array}
\] 을 얻는다. $A(\eta)$가 차수 적어도 1인 항들로 시작하므로 여기서 $c_1^{(\nu)}(\eta)=0$이 따른다. 그러므로 (5)와 완전히 마찬가지로 각 $\nu$에 대하여 \[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa}
\] 이고, 여기서 $a_1(\eta)=0$을 얻는다. 이 과정을 계속하여 (5)와 (6)을 번갈아 적용하면 \[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\] 을 얻는다. $\mathfrak G_\tau$에 관해서도 같은 논법이 성립하므로, \emph{$\mathfrak G_\sigma$와 $\mathfrak G_\tau$ $(\sigma\ne\tau)$ 사이의 모든 동형 대응에서 가군 $\mathfrak M_\sigma$와 $\mathfrak M_\tau$는 서로 동형으로 대응한다.}

이를테면 $\sigma>\tau$라고 하자. 부정원 $\zeta$에는 $\mathfrak G_\sigma$의 양 $f(\eta)$가 대응했다. $\mathfrak G_\tau$의 모든 양은 $\mathfrak M_\tau$를 \NFolio{9}{126}법으로 하여 $\zeta$의 다항식으로 나타낼 수 있고, $\mathfrak M_\tau$와 $\mathfrak M_\sigma$가 서로 대응하므로 $\mathfrak G_\sigma$의 모든 양은 $\mathfrak M_\sigma$를 법으로 하여 $f(\eta)$의 다항식으로 나타난다. $\sigma>\tau\geqq1$이므로 부정원 $\eta$는 분명 $\mathfrak M_\sigma$에 속하지 않고, 따라서 $\mathfrak M_\sigma$를 법으로 하여 $f(\eta)$의 다항식으로 나타낼 수 있으므로, 선형항이 0이 되지 않는 $f(\eta)$가 있어야 한다. 그러므로 다음 대응이 있다고 하자. \[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\] \[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad a_0\ne0\text{일 때};
\] \[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad a_0=0\text{일 때}.
\] $\zeta^\tau$는 $\mathfrak M_\tau$에 속한다. 그러나 $[f(\eta)]^\tau$는 0이 되지 않는 $0$차 또는 $\tau$차 항으로 시작하고, $\tau<\sigma$이므로 $\mathfrak M_\sigma$에 속할 수 없다. 이는 앞서 얻은 $\mathfrak M_\sigma$와 $\mathfrak M_\tau$의 대응과 모순이다. $\tau>\sigma$인 경우는 $\eta$와 $\zeta$를 맞바꾸면 함께 처리되므로, \emph{영역 $\mathfrak G_\sigma$와 $\mathfrak G_\tau$가} \emph{서로 동형이 아니며, 곧 본질적으로 서로 다름}이 증명되었다. \emph{따라서 영역 $\mathfrak G_i$} $(i=1,2,\cdots$ in inf.$)$ \emph{는 영역 $\mathfrak G$의 가산무한히 많은 동형류의 한 예를 준다.}

\emph{주의.} 이처럼 서로 다른 두 영역 $\mathfrak G_i$는 동형이 아니지만, \emph{두 영역} 각각이 다른 영역의 일부분과 동형일 수는 있다.\srcfn{*)}{이러한 현상은 체에서도 나타날 수 있다. Steinitz, 앞의 글 끝부분 참조.} 이를테면 $\tau=1$이고 $\sigma$는 임의라고 하자. \[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\] 대응 $\zeta=\eta$에 따라 $\mathfrak G_\sigma$는 $\mathfrak G_1$의 진약수가 된다. 역으로 $\mathfrak G_1$과 $\mathfrak G_\sigma$에서 일대일인 대응 $\zeta=\eta^\sigma$, $\eta=\sqrt[\sigma]{\zeta}$에 따라 $\mathfrak G_1$은 $\mathfrak G_\sigma$의 진약수가 된다. 따라서 각 $\mathfrak G_\sigma$는 자기 자신의 진약수와도 동형이다. 그러므로 교집합이라는 개념과 달리 교집합 동형류, 곧 그 동형류의 각 영역이 다른 모든 동형류의 각 영역의 \emph{진}약수와 동형인 그러한 동형류라는 개념은 존재하지 않는다. 적어도 유일하게 정해지는 것으로는 존재하지 않는다.

\par\Needspace{5.8\baselineskip}\begin{center}§ 10.\\[0.3em]\textbf{임의의 체의 정수적 양.}\end{center}\nopagebreak[4]

앞 절들에서 전개한 내용은, 영역 $\mathfrak G$의 정의 성질 III과 IV에 \emph{대수적} 수를 포함시키지 않는 한, $\mathfrak G$에 관해서는 모든 복소수의 전체가 체를 이룬다는 사실에만 의존했다.\srcfn{**)}{§~7에서만 유리수의 “소체”가 무한히 많은 원소를 갖는다는 추가 가정을 사용했다. 원소가 유한개뿐인 소체의 경우에는, 뒤에서 보듯이 이 절이 단순히 빠진다.} 영역 $\mathfrak H$에 관해서는 이 \NFolio{9}{127}체가 대수적으로 닫혀 있다는 사실을 추가로 사용했다. 따라서 얻은 결과들은 Weber와 E.~Steinitz가\srcfn{*)}{앞의 글 서론.} “결합법칙과 교환법칙을 따르고 분배법칙으로 연결되며, 제한 없이 유일하게 역연산을 할 수 있는 두 연산, 곧 덧셈과 곱셈을 갖춘 원소들의 계”라고 추상적으로 정의한 \emph{가장 일반적인 체}로 곧바로 일반화된다.\srcfn{**)}{영으로 나누는 것만은 제외해야 한다.}

그러한 모든 체는 단위원을 포함하고, 따라서 단위원에서 덧셈과 곱셈 및 그 역연산으로 이끌어 낸 “소체”를 포함한다. 이 소체는 유리수형(표수 0)이거나 소수 $p$에 대한 잉여류계형(표수 $p$)이다.\srcfn{***)}{Steinitz, §~4.} 이때 \emph{소체의 정수적 양}은 단위원에서 덧셈과 뺄셈으로 생기는 양으로 잘 정의된다. 표수 $p$의 소체에서는 정수적 양이 이미 소체 전체를 소진하므로 소체의 분수형 양은 존재하지 않는다. 모든 대수적으로 닫힌 체는 소체에 관하여 대수적인 모든 원소를 소체에 첨가하여 얻는 “절대대수체”를 포함한다. 따라서 표수 0인 체에서는 이 체가 모든 대수적 수의 체와 같은 유형이다. \emph{절대대수체의 대수적 정수인 양}은 소체의 정수적 양에 대하여, 또는 같은 말로 단위원에 대하여 대수적으로 정수인 모든 양으로 잘 정의된다. 그러므로 표수 $p$의 체에서는 절대대수체의 분수형 대수적 양도 존재하지 않는다. 이러한 예비 고찰에 따라 “정수적” 양과 “대수적으로 정수인” 양의 정의를 각각 임의의 체와 임의의 대수적으로 닫힌 체로 옮길 수 있다. \emph{체 $\mathfrak K$의 정수적 양}은 \emph{$\mathfrak K$의 양들로 이루어진 정역 $\mathfrak G$로 정의한다. 이 정역의 분수체}\srcfn{$\dagger$)}{즉 $\mathfrak G$의 두 양의 모든 몫으로 이루어진 체.}\emph{는 $\mathfrak K$ 전체와 같고, 이 정역은 단위원을 포함하지만 소체의 분수형 양은 포함하지 않는다.}

\emph{대수적으로 닫힌 체 $\mathfrak L$의 대수적 정수인 양}은 \emph{$\mathfrak L$의 양들로 이루어지고 대수적 정수성에 관하여 닫힌 정역 $\mathfrak H$로 정의한다. 이 정역의 분수체는 $\mathfrak L$ 전체와 같고, 이 정역은 단위원을 포함하지만 절대대수체의 분수형 대수적 양은 포함하지 않는다.}

\NFolio{9}{128}표수 0인 체에 대해서는 앞 절들에서 얻은 결과들이 글자 그대로 성립한다. 다만 “대수적 수”를 각각 소체 또는 절대대수체의 양으로 바꾸면 된다. 표수 $p$인 체에서는 소체에 분수형 양이 없기 때문에 결과들이 훨씬 더 단순해진다. 유리기저와 첨가할 계에 관한 부가조건이 완전히 사라지는 것이다.\srcfn{*)}{이 절의 첫 주 참조.} 따라서 결과는 다음과 같다. \emph{추상적 정의에 따라 표수 $p$인 체의 정수적 양으로 허용되는 것은 임의의 유리기저에서 생기는 각 정역, 체 자체, 그리고 이 정역들과 체 사이에 놓인 모든 정역이다.} 이에 대응하여 \emph{소수 표수의 대수적으로 닫힌 체에서 대수적 정수인 양으로 간주되는 것은, 대수적 기저에서 생긴 정역과 체 자체 사이에 놓인 대수적 정수성에 관하여 닫힌 각 정역이며, 두 경계 영역도 포함된다.} 따라서 소수 표수의 가장 일반적인 체에서는 그 소체에서와 마찬가지로 정수적인 것과 분수형인 것의 차이가 희미해진다.

\medskip
에를랑겐, 1915년 3월 30일.

\PaperStart{10}{1916}{동형사상의 함수방정식}\NFolio{10}{536}
\setcounter{footnote}{0}

\relax
\begin{center}
{\Large\bfseries 10. 동형사상의\\ 함수방정식}\par
\vspace{0.75em}
지은이\par
\vspace{0.75em}
에미 뇌터 (괴팅겐)\par
\vspace{1em}
Math. Ann. 77 (1916), 536--545쪽
\end{center}

\vspace{3em}

Dedekind에 따르면,\srcfn{*)}{예를 들어 Dirichlet--Dedekind, Vorlesungen über Zahlentheorie (제4판), 부록 XI, §~161 \protect\Example{55}참조. 군론을 본뜬 “동형사상” 또는 “동형”이라는 명칭은 후대 문헌에서야 나타난다. Dedekind는 “체의 치환”이라고 말한다.} \emph{체} \(\Afield\)\emph{를 한 계} \(\Bfield\) --- 이것 역시 체임이 뒤에 드러난다 --- \emph{위로 보내는 동형사상}이란 \emph{다음과 같이 유일하게 정해지는 대응을 뜻한다.} \emph{\(\Afield\)의 각 원소에는 \(\Bfield\)의 원소가 오직 하나씩 대응하고, \(\Afield\)의 임의의 두 원소의 합·차·곱·몫에는 언제나 \(\Bfield\)에서 유일하게 대응하는 원소들의 합·차·곱·몫이 대응한다.}

그러한 사상이 위의 조건에 따라 단일값인 함수 \(f(z)\)로 주어진다고 하자. \(z\)가 체 \(\Afield\)의 모든 원소 \(x,y,\cdots\)를 달릴 때, \(f(z)\)는 다음 함수방정식으로 특징지어진다. \[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\] \emph{이 글에서는 \(x,y,\cdots\)가 모든 실수와 복소수를 달릴 때 이 함수방정식들의 가장 일반적인 단일값 해 \(f(z)\), 곧 모든 복소수의 체의 동형사상을 주는 가장 일반적인 함수 \(f(z)\)를 제시한다.}\srcfn{**)}{이 문제는 Landau 선생이 언젠가 내게 제기한 것이다. 나중에 알게 되었지만, 해의 \emph{일부}는 이미 H.~Lebesgue, “Sur les transformations ponctuelles, transformant les plans en plans”, Atti Acad. Torino, 1906/07에 있으며, A.~Ostrowski, “Über einige Fragen der allgemeinen Körpertheorie”, Crelles Journal 143 (1913), §~2에도 암묵적으로 들어 있다.} 임의의 체에 대한 해도 완전히 같은 방식으로 얻어진다.

G.~Hamel은\srcfn{*)}{G.~Hamel, “Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\)”, Math. Ann. 60 (1905), 459쪽.} 모든 수의 \NFolio{10}{537}\emph{선형}기저를 이용하여 함수방정식 (1)의 가장 일반적인 해를 구성했다. 여기서 제시하는 (1)--(4)의 해, 곧 유리연산과 대수연산을 보존하는 사상함수의 구성은 모든 수의 \emph{유리기저}와 \emph{대수적 기저}를 이용한다. 1에서 동형사상을 좀 더 정확히 논한 뒤, 2에서는 \(f(z)\)에 필요한 조건을 제시하고, 3에서는 이 조건들이 충분함을 밝혀 실제 구성에 이른다.\srcfn{**)}{내 논문 “Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen”, Math. Ann. 77 (1915), 103쪽, 특히 §~8과 §~10의 병행하는 논의를 참조하라.} 잘 알려져 있듯이 (1)--(4)의 해는 \(f(z)=z\)와 \(\overline z\)를 제외하면 불연속이다. 4에서는 더 나아가 그 해들이 “극도로 불연속”임을 보인다. 이는 G.~Hamel이 (1)의 실수값 해에 대하여 증명한 사실이지만, 거기서도 복소수의 경우에는 반드시 성립할 필요가 없다.\srcfn{***)}{Hamel이 쓴 “완전 불연속”이라는 명칭은 다른 문헌에서는 다른 뜻으로 쓰인다.}

\medskip
1. 먼저 함수방정식 (1)--(4)에서 나오는 몇 가지 귀결을 일반적인 체 \(\Afield\)에 대하여 직접 살펴보자. (1)과 단일값성에서 \(f(0)=0\)이 따른다. 따라서 \(f(y)\)이면 원래의 \(y\)도 0일 수 없고, 함수방정식 (1)--(4)에 의해 \emph{모든 값 \(f(z)\)로 이루어진 상집합 \(\Bfield\)는 다시 체를 이룬다.} 거꾸로 초기조건 \(f(0)=0\)을 부과하면 (2)에서 함수 \(f(z)\)의 단일값성이 따른다. 그러므로 \emph{단일값성의 요구와 초기조건 \(f(0)=0\)은 동치이다.} (4)에서 \(f(z)\)가 항등적으로 0일 수 없음이 따르고, 다시 (3)에서 \(f(z)\)는 \(z=0\)일 때에만 0임이 따른다. 실제로 \(f(y)=0\), \(y\ne0\)이라면 \(\frac{z}{y}\) 역시 \(\Afield\)에 속하므로 \[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\] 이 되어, (4)에 모순되게 \(f(z)\)가 항등적으로 0이 된다. 따라서 \(f(x)=f(y)\)이면 \(x=y\)이다. 즉 \(f(z)\)의 각 값에도 \(z\)의 값이 정확히 하나씩 대응한다. \emph{따라서 \(f(z)\)는 \(z\)의 일대일 함수이다.} 함수방정식에서 알 수 있듯이 역함수가 주는 사상도 다시 동형사상이다. 모든 유리연산은 유한번의 덧셈과 곱셈 및 그 역연산으로 합성되므로, 다음과 같이 말할 수도 있다. \emph{동형사상은 \(\Afield\)의 원소와 \(\Bfield\)의 원소 사이에 일대일 대응을 세우며, \(\Afield\)의 유한개의 원소 사이에 성립하는 모든 유리관계} \[
F(x,y,\cdots,t)=0
\] \emph{는 \(\Bfield\)에서도 보존되고 그 역도 성립한다.}

체에 대해서는 함수방정식 (1)과 (3), \(f(z)\)가 항등적으로 0이 아니라는 조건, 초기조건 \(f(0)=0\)만으로도 \(f(z)\)가 이미 \NFolio{10}{538}특징지어진다는 점도 덧붙여 둔다. 실제로 (1)에서 \(x\)를 \(\Afield\)에 속하는 \((x-y)\)로 바꾸면 (2)가 나오고, (2)와 \(f(0)=0\)에서 \(f(z)\)의 단일값성이 나온다. 위에서 보았듯이 (3)에서 \(x\)를 \(\Afield\)에 속하는 \(\frac{x}{y}\)로 바꾸면 \(y\ne0\)일 때 \(f(y)\)임이 나오므로 (4)와 일대일성이 함께 성립한다. 체 대신 정역 \(\Jdom\)을 바탕으로 삼으면 \(\frac{x}{y}\)가 \(\Jdom\)에 속하지 않을 수 있으므로 (3)에서 일대일성을 결론 내릴 수 없다. 이 경우에는 다음과 같은 가장 널리 알려진 서술이면 충분하다. 동형사상이란 \(\Jdom\)과 \(\Jdom'\)의 원소 사이의 \emph{일대일} 대응으로서, 합과 곱에 언제나 합과 곱이 대응하는 것이다.\srcfn{*)}{1에 대해서는 Dedekind, 앞의 글 §~161 참조.}

\medskip
2. 이제부터는 간단히 하기 위하여 \(\Afield\) 대신 모든 실수와 복소수의 체 \(\Cfield\)를 바탕으로 삼는다. 우선 \(f(z)\)가 취하는 값들의 집합을 논하자. (3) 또는 (4)에서 \(f(1)=1\)이 나오고, 함수방정식들에 의해 모든 \emph{유리수} \(\alpha\)에 대하여 \(f(\alpha)=\alpha\)가 나온다. 따라서 \emph{모든 유리수는 사상에서 자기 자신에 대응한다.} \emph{대수적 수} \(\beta\)는 유리수 계수의 기약방정식 \(F(\beta,\alpha)=0\)을 만족하므로, 1과 방금 한 관찰에 따라 \(f(\beta)\)에 대하여 \(F(f(\beta),\alpha)=0\)이 나온다. 따라서 \emph{각 대수적 수는 자기 자신 또는 자기의 한 켤레수로 옮겨가며}, 일대일성에 의해 대수적 수 전체에는 다시 모든 대수적 수의 체가 대응한다. \emph{초월수}의 거동을 알아보고 동시에 켤레값들을 구별하기 위하여 모든 수의 \emph{유리기저}\srcfn{**)}{위에서 인용한 “ganze transzendente Zahlen”에 관한 내 논문의 §~6 참조.}를 택한다. 이는 모든 수를 유리수 계수의\srcfn{***)}{여기서 “유리함수”는 그 계수도 \emph{유리수}인 것만을 뜻한다.} 유리식으로 표현하게 하는 수 \(\vartheta\)들의 계 \(\Theta\)로서, 적어도 하나의 정렬순서에서는 어떤 기저수도 그보다 앞선 유한개의 수로 유리적으로 표현되지 않는 것이다. 이 기저의 존재는 선형기저와 대수적 기저의 경우와 꼭 마찬가지로 정렬정리에서 따른다. \(\Cfield\)에 \NFolio{10}{539}정렬순서 \(\Omega\)를 주자. 그러면 각 수는 앞선 유한개의 수로 유리적으로 표현되거나, 그렇지 않으면 앞선 수들에 대하여 유리적으로 독립이다. 후자의 수들이 기저 \(\Theta\)를 이루며, 초한귀납법으로 모든 수가 실제로 유한개의 \(\vartheta\)로 유리적으로 표현됨을 알 수 있다.

각 기저수 \(\vartheta\)에 대하여 “절단체 \(\Kfield(\vartheta)\)”를 \(\vartheta\)보다 정렬순서에서 앞선 기저수들의 모든 유리적 결합으로 정의한다. 첫 번째 기저수의 절단체는 모든 유리수의 체 \(\Rfield\)로 본다. \(\vartheta\)는 \(\Kfield(\vartheta)\)에 대하여 두 가지 거동을 보일 수 있다. 곧 \(\Kfield(\vartheta)\) 위에서 대수적으로 종속이거나 대수적으로 독립이다. 1에 따라 \(\Cfield\)에서 성립하는 모든 관계가 상의 체에서도 성립하고 그 역도 성립하므로, \(\vartheta\)들에 대응하는 값 \(f(\vartheta)\)의 전체는 상의 영역의 기저를 이루며 \(\Theta\)의 정렬순서에 의해 그 자체도 정렬된다. 특히 절단체 \(\Kfield(\vartheta)\)에는 절단체 \(\Kfield(f(\vartheta))\)가 대응한다. \(\vartheta\)가 \(\Kfield(\vartheta)\) 위에서 대수적으로 종속인지 독립인지에 따라 \(f(\vartheta)\)도 \(\Kfield(f(\vartheta))\) 위에서 같은 성질을 가지며, 종속인 경우에는 \(\vartheta\)와 \(f(\vartheta)\)의 기약방정식들도 서로 대응한다. 각각 \(\Kfield(\vartheta)\) 위에서 대수적으로 독립인 값 \(\vartheta\)들의 전체는, 다시 초한귀납법으로 알 수 있듯이, 모든 수의 \emph{대수적 기저}\srcfn{*)}{E.~Zermelo, “Über ganze transzendente Zahlen”, §~1, Math. Ann. 75 (1914) 참조.}를 이룬다. 즉 이는 모든 수를 대수적으로 표현할 수 있게 하면서 그 원소들 사이에는 아무 대수관계도 없는 수 \(\eta\)들의 계 \(\mathsf{H}\)이다. 이 대수적 기저 \(\mathsf{H}\)에는 상의 영역에서 다시 대수적 기저 \(\mathsf{Z}\)가 대응하며, 이것은 일대일성 때문에 \(\mathsf{H}\)와 같은 기수를 갖는다. 이 기수는 연속체의 기수인데, 대수적 확대는 기수를 증가시키지 않는다는 것이 잘 알려져 있기 때문이다.\srcfn{**)}{E.~Steinitz, “Algebraische Theorie der Körper”, Crelles Journal 137 (1910), §~24 참조.} 값 \(f(\vartheta)\)를 알면 모든 값의 집합에서 \(f(z)\)가 곧바로 정해진다. 실제로 \(z=\psi(\vartheta)\)이면 언제나 \(f(z)=\psi(f(\vartheta))\)이다.

\medskip
3. 이제 앞에서 찾은 필요조건들이 실제로 \(f(z)\)를 구성하기에도 충분함을 보이자. 대수적 기저 \(\mathsf{H}\)에 일대일로 대응시킬 기저 \(\mathsf{Z}\)를 다음과 같이 구성하여 \(\mathsf{H}\)와 짝짓는다. 두 번째 정렬순서 \(\Omega'\)를 택하여 모든 수의 대수적 기저 \(\mathsf{Z}'\)를 얻는다. 원소를 \(\zeta\)라 쓰는 \(\mathsf{Z}\)를 \(\mathsf{Z}'\)와 같은 기수, 따라서 \(\mathsf{H}\)와 같은 기수를 갖는 \(\mathsf{Z}'\)의 부분집합으로 잡는다. 이제 \(\mathsf{H}\)의 각 원소 \(\eta_i\)에 \NFolio{10}{540}같은 첨자의 \(\zeta_i\)를 다음 규칙으로 일대일 대응시킨다. \(\zeta_i\)는, \(\eta_i\)보다 앞선 \(\mathsf{H}\)의 어떤 원소에도 대응하지 않은 \(\mathsf{Z}\)의 원소들 가운데, 정렬순서 \(\Omega'\)에서 \emph{첫 번째} 원소이다.

이제 \(f(z)\)를 다음과 같이 \emph{정의한다.}
\begin{enumerate}
\item[a)] \emph{모든 유리수} \(\alpha\)\emph{에 대하여} \(f(0)=0\), \(f(\alpha)=\alpha\)로 둔다.
\item[b)] \emph{대수적 기저} \(\mathsf{H}\)\emph{의 모든 원소에 대하여} \(f(\eta_i)=\zeta_i\)로 둔다.
\item[c)] \emph{유리기저} \(\Theta\)\emph{의 나머지 모든 원소} \(\vartheta\)\emph{에 대하여 --- 이 원소들은 절단체} \(\Kfield(\vartheta)\) \emph{위에서 대수적으로 종속이고, 따라서} \(\Kfield(\vartheta)\)\emph{에서 기약인 방정식} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\)\emph{을 만족한다 --- 방정식} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\)\emph{의 한 영점으로 정한다.}
\item[d)] \emph{나머지 모든 값} \(z\)\emph{는} \(\Theta\)\emph{의 정의에 따라} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\)\emph{로 나타낼 수 있으므로,} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\)\emph{로 정한다.}\srcfn{*)}{(d)는 (a)를 특수한 경우로 포함한다.}
\end{enumerate}
이렇게 정의한 \(f(z)\)가 실제로 함수방정식 (1)--(4)를 만족함을 보이려면, 1에 따라 (1)과 (3)만 확인하면 충분하다. \(\Cfield\)는 체이고, \(f(z)\)는 (a)와 (b)에 의해 항등적으로 0이 아니며 초기조건 \(f(0)=0\)도 만족하기 때문이다. 유리기저 \(\Theta\)를 사용하여 \(x,y,x+y\)를 다음과 같이 나타내자. \[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\] \(f(z)\)가 함수방정식 (1), 곧 \[
f(x)+f(y)-f(x+y)=0
\] 을 만족한다는 것은 (d)에 따라 다음 함의와 같다. \[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\] 이면 언제나 \[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\] 이다. 여기서 \(H_1,H_2\)는 그 인수들의 \emph{다항}함수이다. 함수방정식 (3)도 정확히 같은 꼴의 조건으로 귀착된다. 따라서 모든 함수방정식이 성립한다는 것은 다음 조건, 곧 1과 2에 따라 필요하기도 한 조건과 같다. \emph{모든} 다항함수 \(H(\vartheta)\)에 대하여 \(H(\vartheta)=0\)\emph{이면} 언제나 \(H(f(\vartheta))=0\)\emph{이고}, \(H(\vartheta)\ne0\)\emph{이면} 언제나 \(H(f(\vartheta))\ne0\)\emph{이다}. 뒤의 조건은 분모가 나타나기 때문에 필요하다.

초한귀납법으로 이 조건이 실제로 성립함을 보일 수 있다. \(H(\vartheta_1\cdots\vartheta_t)\)에서 \(\vartheta_t\)가 \(\vartheta_1\cdots\vartheta_t\) 가운데 정렬순서상 마지막인 기저원소라고 하자.\srcfn{**)}{\(\vartheta\)들에 관하여 \emph{0}차인 식 \(H(\vartheta)\)는 사상에서 자기 자신으로 옮겨가므로 더 살필 필요가 없다.} 그러면 \(H(\vartheta_1\cdots\vartheta_t)=0\)은 \(\vartheta_t\)가 \NFolio{10}{541}절단체 \(\Kfield(\vartheta_t)\) 위에서 만족하는 관계로 볼 수 있고, \(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\)도 \(f(\vartheta_t)\)가 \(\Kfield(f(\vartheta_t))\) 위에서 만족하는 관계로 볼 수 있다. 모든 관계 \(H(\vartheta)=0\)이 \(f(\vartheta)\)에 대해서도 성립하고 그 역도 성립하는 것이 아니라면, \(\Kfield(\vartheta_0)\)에 관하여 성립하는 적어도 한 관계가 상의 체에서 보존되지 않거나 그 역이 성립하지 않는 최초의 기저원소, 이를테면 \(\vartheta_0\)가 있어야 하며, 그보다 앞선 절단체 \(\Kfield(\vartheta_0)\)와 \(\Kfield(f(\vartheta_0))\)는 서로 동형이어야 한다. 특히 (a)에 따라 \(\Theta\)의 첫 기저원소의 절단체, 즉 모든 유리수의 체 \(\Rfield\)는 그 상의 체와 동형이다. 이제 \(H(\vartheta_0)\)를 \[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\] 의 꼴로 쓰자. 여기서 \(a_i(\vartheta)\)는 \(\Kfield(\vartheta_0)\)의 원소이다. 두 경우가 있다.

1) \(\vartheta_0\)가 \(\Kfield(\vartheta_0)\) 위에서 대수적으로 독립인 경우. 그러면 \(H(\vartheta_0)=0\)은 \(\vartheta_0\)에 관한 항등식으로 성립하고,\srcfn{*)}{\(x,y,\cdots\)를 \(\vartheta\)들로 표현할 수 있기 때문에 이런 꼴의 관계도 충분히 나타날 수 있다.} 모든 계수에 대하여 \(a_i(\vartheta)=0\)이다. 따라서 \(\Kfield(\vartheta_0)\)와 \(\Kfield(f(\vartheta_0))\)의 동형성에 의해 \(a_i(f(\vartheta))=0\)이다. 그러므로 \(H(\vartheta_0)=0\)이면 언제나 \(H(f(\vartheta_0))=0\)이다. 거꾸로 \(H(f(\vartheta_0))=0\)이라고 하자. \(\vartheta_0\)는 \(\Kfield(\vartheta_0)\) 위에서 대수적으로 독립이므로 대수적 기저 \(\mathsf{H}\)에 속한다. 따라서 (b)에 의해 \(f(\vartheta_0)\)는 대수적 기저 \(\mathsf{Z}\)에 속하고 \(\Kfield(f(\vartheta_0))\) 위에서 대수적으로 독립이다. 그러므로 모든 \(a_i(f(\vartheta))\)가 0이고, 동형성에 의해 모든 \(a_i(\vartheta)\)도 0이다. 따라서 \(H(f(\vartheta_0))=0\)에서 \(H(\vartheta_0)=0\)이 따르며, 동치로 \(H(\vartheta_0)\ne0\)이면 \(H(f(\vartheta_0))\ne0\)이다.

2) \(\vartheta_0\)가 \(\Kfield(\vartheta_0)\) 위에서 대수적으로 종속인 경우. 그러면 \(H(\vartheta_0)\)는 \(\Kfield(\vartheta_0)\) 위에서 기약인 방정식 \(F(\vartheta_0)\)으로 나누어지며, 다시 말해 \(t\)에 관하여 항등적으로 \[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\] 가 성립한다. 나타나는 계수들이 모두 \(\Kfield(\vartheta_0)\)에 속하므로, 그와 동형인 체 \(\Kfield(f(\vartheta_0))\)에서는 대응하는 관계 \[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\] 가 성립한다. 그런데 (c)에서 \(f(\vartheta_0)\)를 \(F(t;f(\vartheta))\)의 영점으로 택했으므로, \(H(\vartheta_0)=0\)에서 \(H(f(\vartheta_0))=0\)이 따른다.

거꾸로 \(H(f(\vartheta_0))=0\)이라고 하자. 그러면 \(H(t;a_i(f(\vartheta)))\)가 \(\Kfield(f(\vartheta_0))\) 위에서 기약인 다항식 \(F(t;f(\vartheta))\)으로 나누어진다는 데서, 동형인 체 \(\Kfield(\vartheta_0)\)에 대하여 \(H(t;a_i(\vartheta))\)가 \(F(t;\vartheta)\)로 나누어짐이 똑같이 따른다. \(F(t;f(\vartheta))\)는 \(\vartheta_0\)의 기약방정식에서 동형관계로 생겨났고 이 관계는 일대일이므로, \(F(t;\vartheta)\)는 반드시 \(\vartheta_0\)를 영점으로 갖는 기약함수이다. 따라서 \(H(f(\vartheta_0))=0\)에서 \(H(\vartheta_0)=0\)이 따르며, 동치로 \(H(\vartheta_0)\ne0\)이면 \(H(f(\vartheta_0))\ne0\)이다.

\NFolio{10}{542}따라서 서로 동형인 절단체 \(\Kfield(\vartheta_0)\)와 \(\Kfield(f(\vartheta_0))\)에 각각 \(\vartheta_0\)와 \(f(\vartheta_0)\)를 첨가하면 다시 서로 동형인 체가 생긴다. 어떤 \(\vartheta_0\)에서 이것이 실패한다는 가정은 모순에 이른다. 이로써 \emph{(a)--(d)로 정의한 함수 \(f(z)\)가 실제로 함수방정식 (1)--(4)의 해이며, 2에 따라 가장 일반적인 해임}이 증명되었다.

\(f(z)\)를 구성하는 데 쓴 모든 논의는 모든 수의 집합 \(\Cfield\)가 체라는 사실만을 사용했다. 따라서 그 논의는 추상적으로 정의된 임의의 체 \(\Afield\)에도 적용된다. 이때 유리수체 \(\Rfield\)에는 \(\Afield\)의 “소체”, 즉 \(\Afield\)의 단위원에서 덧셈과 곱셈 및 그 역연산으로 생성되는 체가 대응한다. 그러므로 (a)--(d)에서 유리수를 소체의 원소로 바꾸면, \emph{그렇게 얻은 함수 \(f(z)\)는 추상적으로 정의된 임의의 체의 가장 일반적인 동형사상을 준다.}

\medskip
4. 이제 모든 실수와 복소수의 체 \(\Cfield\)에 대하여 정의한 함수 \(f(z)\)가 --- 잘 알려져 있듯이 \(f(z)=z\) 또는 \(\overline z\)를 제외하면 불연속이다 --- \emph{극도로 불연속}임을 보이자. 이는 모든 실수 또는 복소수 \(z_0\)의 근방에, \(f(z)\)가 임의로 미리 지정한 값 \(Z_0\)에 임의로 가까워지는 값 \(z\)가 존재한다는 뜻이다. G.~Hamel이 앞의 글에서 보였듯이, 이런 극도의 불연속성은 모든 \emph{실수}에 정의된 함수방정식 (1)의 \emph{실수값} 해 \(\varphi(x)\)가 갖는다. 그러나 아래의 예들이 보이듯이 복소수에 정의된 해가 반드시 그런 것은 아니다. Hamel의 논법은 다음과 같다. \(\varphi(x)\)가 \(C\cdot x\)와 다르면, 선형기저의 적어도 두 값\srcfn{*)}{모든 (실)수의 선형기저란, 모든 (실)수를 유리수 계수로 선형적으로 표현할 수 있게 하면서, 임의의 유한개의 기저수 사이에는 유리수 계수의 선형관계가 없는 (실)수들의 계이다.}, 이를테면 \(x_1\)와 \(x_2\)가 있어서 \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\)이다. 그러면 두 방정식 \[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\] 은 실수 \(\alpha,\beta\)에 관한 해를 갖는다. 따라서 \emph{유리수} \(\alpha,\beta\)를 사용하여 \(a\)와 \(b\)를 임의로 가깝게 근사할 수 있다. 그런데 \(\alpha,\beta\)가 \emph{유리수}이면 \(\alpha\varphi(x_1)+\beta\varphi(x_2)\)는 실제로 \(\varphi(\alpha x_1+\beta x_2)\)이다. 복소수값의 집합에서는 이 논법이 실패한다. 실제로 복소수에 정의된 \NFolio{10}{543}(1)의 해 가운데 불연속이지만 극도로 불연속은 아닌 것을 줄 수 있다. 예를 들면 \[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x));
\] 이며, 여기서 \(\varphi(x)\)는 실수에서 극도로 불연속인 실수값 해이다. 더 간단한 예는 \(\varphi(z)=\varphi(x)\)이다. 두 경우 모두 \(\varphi(z)\)의 실수부는 극도로 불연속이지만 허수부는 실수부에 의해 함께 결정된다.

랭크의 개념을 도입하면 이 거동과 함수 \(f(z)\)의 거동이 모두 분명해진다. \(z=x+iy\), \(\varphi(z)=X+iY\)로 쓰고, 다음과 같은 선형독립인 관계 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] 가 0개, 1개, 2개 또는 3개 존재함에 따라 \(\varphi(z)\)의 랭크를 각각 4, 3, 2 또는 1이라고 부르자. 여기서 \(c\)들은 물론 실수이다.

1) \(\varphi(z)\)의 \emph{랭크가 4}인 경우. 선형기저의 적어도 네 값 \(z_1,z_2,z_3,z_4\)를 택하여 행렬식 \[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\] 이 0이 아니게 할 수 있다. 따라서 방정식 \[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\] 은 실수 \(\alpha,\cdots,\delta\)에 관한 해를 가지며, \emph{유리수} \(\alpha,\beta,\gamma,\delta\)를 사용하여 \(a,b,A,B\)를 임의로 가깝게 근사할 수 있다. 또한 \[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\] 이다. 따라서 “일반적으로” 해 \(\varphi(z)\)는 복소수에서도 극도로 불연속이며, \(z_0=a+ib\)의 근방에서 \(\varphi(z)\)의 \emph{불연속값들은 이차원 선형다양체를 이룬다.}

2) \(\varphi(z)\)의 \emph{랭크가 3}인 경우. 선형기저에서 적어도 세 값 \(z_1,z_2,z_3\)를 택하여 위 행렬식의 랭크가 3이 되게 할 수 있다. 관계 \[
c_1a+c_2b+c_3A+c_4B=0
\] 을 만족하는 값 \(a,b,A,B\), 그리고 그런 값들만 임의로 가깝게 근사할 수 있다. \emph{불연속값들}은 \(z_0=a+ib\)가 정하는 \emph{일차원 선형다양체}를 이룬다. \NFolio{10}{544}위의 예들이 보이듯이 이 경우는 실제로 나타날 수 있다.

3) \(\varphi(z)\)의 \emph{랭크가 2}인 경우. 언제나 두 복소수 \(z_1,z_2\)를 택하여 \(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\) 이 되게 할 수 있으므로, 관계들은 \[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\] 의 꼴이다. 이로부터 얻는 \[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\] 는 복소수 영역에서 함수방정식 (1)의 가장 일반적인 \emph{연속}해이다.

4) \(\varphi(z)\)의 \emph{랭크가 1}인 경우. 이 경우는 복소수 영역에서는 나타날 수 없고, \emph{실수} 영역에서는 \emph{연속}해 \(\varphi(x)=C\cdot x\)를 뜻한다.

이제 모든 실수와 복소수에 정의된 \emph{함수방정식 (1)--(4)의 해 \(f(z)\)는 랭크 2 또는 4만을} 가질 수 있음을 보이자. 랭크 2인 경우에는 3)의 결과에 \(f(1)=1\), \(f(i)=\pm i\)를 대입하면 두 \emph{연속}함수 \(f(z)=z\)와 \(\overline z\)만 나온다. 랭크 1은 이미 위에서 배제했으므로 랭크 3을 배제하면 된다. 따라서 적어도 하나의 관계 \[
c_1x+c_2y+c_3X+c_4Y=0,
\] 가 존재하여 \(f(z)\)의 랭크가 3 이하라고 가정하고, 이 가정 아래에서는 언제나 실제 랭크가 더 낮음을 보이자. 다시 \(f(1)=1\), \(f(i)=\pm i\)를 대입하면 이 관계는 \[
c_3(X-x)+c_4(Y\mp y)=0,
\] 이 되며, 여기서 \(c_3\)와 \(c_4\)는 동시에 0일 수 없다. 먼저 \(c_4=0\)이라고 하자. 관계 \((X-x)=0\)은 순허수 \(z\)에는 순허수 \(f(z)\)가 대응함을 뜻한다. 따라서 모든 실수 \(\mathfrak{y}\)에 대하여 \(f(i\mathfrak{y})=i\cdot\Yreal\)이며, 여기서 \(\Yreal\)도 실수이다. 그런데 \[
f(i\mathfrak{y})=\pm i f(\mathfrak{y})\quad\text{따라서 또한}\quad f(\mathfrak{y})=\pm\Yreal;
\] 이다. 따라서 실수 \(z\)에는 실수 \(f(z)\)가 대응하고, \((X-x)\) 때문에 모든 실수는 자기 자신으로 옮겨간다. 그러므로 \(f(z)=z\) 또는 \(\overline z\)뿐이며, 실제 랭크는 2이다. \(c_3=0\), \(c_4\ne0\)인 경우도 완전히 같은 방식으로 결론을 얻는다.

이제 \(c_3\)와 \(c_4\)가 모두 0이 아니라고 하자. 그러면 관계를 \[
(Y\mp y)=c\cdot(X-x)
\] 로 \NFolio{10}{545}쓸 수 있으며, \(c\)는 0이 아닌 유한한 \emph{실수}이다. 이 관계는 \(y=\pm cx\)이면 \(Y=c\cdot X\)가 됨을 뜻한다. 따라서 함수방정식들을 함께 사용하면 모든 실수 \(\mathfrak{x}\)에 대하여 \[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\] 이다. 여기서 \(\Xreal\)도 실수이다. 1에 따라 \(f(\mathfrak{x})\)에 곱해진 인자는 항등적으로 0일 수 없으므로 나누어 \[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\] 를 얻는다. \(\sigma\)와 \(\tau\)는 실수이며 \(\mathfrak{x}\)와 \(\Xreal\)에 무관하다. 특히 \(\mathfrak{x}=1\)에도 실수 \(\mathfrak{X}_0\)가 대응하고, 조건 \(1=\mathfrak{X}_0(\sigma+i\tau)\)는 반드시 \(\tau=0\)임을 보인다. 따라서 \(f(\mathfrak{x})=\sigma\cdot\Xreal\)이다. 즉 실수 \(z\)에는 실수 \(f(z)\)가 대응하며, \(y=0\)이면 반드시 \(Y=0\)이다. 그러면 \emph{실수} \(z\)에 대한 선형관계는 \(X-x=0\)이 된다.\srcfn{*)}{여기서는 \(c\ne0\), 즉 \(c_3\)도 \(c_4\)도 0이 아니라는 사실을 쓴다. 앞에서는 \(c_4\ne0\)만을 썼으므로 둘 중 하나가 0인 경우를 먼저 따로 다루어야 했다.} 모든 실수는 자기 자신에 대응하므로 \(f(z)=z\) 또는 \(\overline z\)뿐이고, 실제 랭크는 2이다. 이로써 모든 경우에 랭크 3이 배제되었다. 그런데 앞 절들의 논의가 보이듯이 불연속해는 실제로 존재하고, 따라서 그 랭크는 반드시 4이다. 그러므로 1)에 의해 다음 정리가 성립한다. \emph{“함수방정식 (1)--(4)의 모든 해 \(f(z)\)는, 연속해 \(f(z)=z\)와 \(\overline z\)를 제외하면, 실수와 복소수에서 극도로 불연속이다.”}\srcfn{**)}{Lebesgue는 앞의 글에서 \(f(z)\)의 실수부와 허수부가 모두 \(x\)와 \(y\)의 “비가측” 함수임을 보인다. 그러나 4의 처음에 든 예 \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\)가 보이듯이, 이 사실만으로는 복소수에서의 극도의 불연속성이 따라오지 않는다.}

\medskip
에를랑겐, 1915년 10월 30일.

\PaperStart{11}{1918}{주어진 군을 갖는 방정식}\NFolio{11}{221}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 11. 주어진 군을 갖는 방정식}\par
\vspace{0.75em}
지은이\par
\vspace{0.75em}
에미 뇌터 (괴팅겐)\par
\vspace{1.5em}
Math. Ann. 78 (1918), 221--229쪽
\end{center}

\vspace{4em}

지정된 군을 갖는 방정식을 구성하는 문제에는 두 방향에서 접근할 수 있다. 간단히 말하면, 근을 특징짓는 “무리적” 방향과 계수를 특징짓는 “유리적” 방향이다.

함수론적·산술적으로 연구하는 “무리적” 방향에는, 유리수 영역의 모든 Abel 체가 원분체라는 Kronecker의 정리와 이차 수체에 대한 상대 Abel 체의 대응하는 정리들이 있다. 이 정리들은 한편으로 이러한 특수한 유리성 영역에서 모든 Abel 군을 실현할 수 있음을 보이고, 다른 한편으로 방정식의 \emph{전체}를 주면서 그 방정식들이 정의하는 수체의 구조를 더 깊이 드러낸다. 그러나 각각의 정리는 하나의 특수한 유리성 영역에 한정되며, 새로운 유리성 영역마다 완전히 새로운 처리가 필요하다.

대수적으로 연구하는 “유리적” 방향은 Hilbert의 \protect\Example{43}기약성 정리에 의존한다. 이 정리에 따르면 계수의 표현에서는 매개변수표현만을 생각해도 된다. 예를 들어 임의의 유리성 영역에 대하여 교대군을 갖는 방정식이 임의로 많이 존재한다는 사실이 이 방향에 속한다. 여기서는 방정식이 정의하는 체의 구조에 대한 위와 같은 통찰을 얻을 수 없는 것이 당연하다. 그러나 이 “유리적” 방향의 장점은 군의 실현가능성이 \emph{모든 유리성 영역에 대하여 동시에} 증명된다는 데 있다. 다만 지금까지 알려진 매개변수표현은 일반적으로 방정식 전체를 주지 않는다.\srcfn{*)}{\emph{가해}방정식에서는 계수의 매개변수표현을 근의 매개변수표현으로 바꿀 수 있다. 최근 F.~Mertens는 몇몇 8차 군에 대하여 가장 일반적인 근의 표현을 제시했다. “Gleichungen 8ten Grades mit Quaternionengruppen”, Sitzb. d. Ak. d. Wiss., Wien, 제IIa부, 제125권, 735쪽. 이 논문에 따르면 G.~Bucht는 그보다 앞서 언제나 만들 수 있는 3차·4차 방정식의 정규형과 앞서 말한 군을 갖는 8차 방정식의 정규형에 대하여 가장 일반적인 근의 식을 제시했다. “Über einige algebraische Körper achten Grades”, Arkiv for Math., Astron. och Physik, 제6권, 제30호. [교정 때의 추가.]}

이 글은 “유리적” 방향에 대한 한 기여이다. 곧 \emph{임의의 유리성 영역에서 지정된 군을 갖는 방정식의 \emph{전체}를 주는 매개변수표현의 존재}를 위한 \emph{충분조건}을 제시한다. \NFolio{11}{222}이 조건은 군에 속하는 불변체, 즉 \protect\Example{52}Lagrange 종영역을 그 영역의 \emph{독립인} 함수들로 유리적으로 나타낼 수 있어서 “최소기저”를 갖는다는 것이다. 달리 말하면, 그 불변체가 $n$개 부정원의 모든 유리함수체와 동형이라는 것이다. §~2에서 보겠지만, 예를 들어 3차와 4차 방정식에서 나타나는 모든 군이 이 조건을 만족한다. 이 3차·4차 방정식의 실제 작성과 더 정확한 논의는 F.~Seidelmann의 학위논문\srcfn{*)}{“Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich”, Erlangen, 1916.}에 있으며, 그 요약이 이 글 바로 뒤에 실려 있다.

Lagrange 종영역의 최소기저 문제는, 논문 “Körper und Systeme rationaler Funktionen”(Math. Ann. 76)에서 이미 언급했듯이, 위에서 말한 연관관계와는 독립적으로 E.~Fischer가 내게 제기한 것이며, 이 연구의 계기가 되었다.\srcfn{**)}{“Rationale Funktionenkörper”에 관한 예비보고의 제2부, Jahresb. d. d. Math. Vereinig., 제22권 (1913) 참조.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 1.\\[0.75em]
\textbf{매개변수표현을 위한 충분조건.}
\end{center}\nopagebreak[4]

1. 지정된 군을 갖는 방정식의 구성을 매개변수표현으로 환원할 수 있음은 Hilbert의 기약성 정리에서 따른다. 이 정리는 다음을 말한다. 방정식 \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\] 을 생각하자. 여기서 $F_i(\lambda_1\cdots\lambda_r)$는 독립인 매개변수 $\lambda_1\cdots\lambda_r$의 유리함수이고, 그 계수는 수체\srcfn{***)}{수체 대신 일반적인 유리성 영역을 놓아도 된다.} $\Omega$에 속한다. 이 방정식이 $\Omega$의 계수를 갖는 $\lambda_1\cdots\lambda_r$의 모든 유리함수의 체 $\Omega(\lambda_1\cdots\lambda_r)$에 대하여 군 $\Gamma$를 갖는다면, 매개변수 $\lambda$를 \NFolio{11}{223}임의로 많은 방식으로 유리수로 바꾸어 그 결과 생기는 수치방정식 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\] 이 $\Omega$에 대하여 바로 군 $\Gamma$를 갖게 할 수 있다. 그런 $g(x)$를 더 정확히 $g_\Gamma$라고 쓰자.

이제 $\lambda_1\cdots\lambda_r$가 $\Omega$의 모든 원소를 달릴 때, \emph{그 결과 생기는 수치방정식} (2)\emph{가 모든 $g_\Gamma$의 \emph{전체}를 달리게 하는 매개변수표현} (1)\emph{을 줄 수 있는지}가 문제이다. 다만 군을 축소시키는 $\Omega$의 원소들은 제외한다.\srcfn{*)}{$g(x)=0$에 중근이 나타나는 경우도 여기에 포함된다.} 달리 말하면, 비선형 방정식계 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\] 이 $g_\Gamma$에 대응하는 모든 값의 계 $a_1\cdots a_n$에 대하여 해를, 그것도 $\Omega$의 원소 $\lambda_1\cdots\lambda_r$로 된 해를 가져야 한다. 방정식계 (3)은 비선형이므로, $g_\Gamma$의 \emph{전체}를 \emph{하나의} 매개변수표현으로 얻으려는 요구에는 처음부터 제한이 필요하다. 이러한 비선형 방정식계에는 대수관계 $H(a_1\cdots a_n)=0$을 만족하는 특이한 값의 계 $a_1\cdots a_n$이 언제나 나타날 수 있고, 이들에 대해서는 해가 \emph{전혀} 존재하지 않기 때문이다.\srcfn{**)}{이는 “비선형 방정식계의 양자택일”에 관한 논문에서 곧 일반적으로 전개할 예정이다.} 그때는 매개변수표현 (1)이 실패하므로 보충표현이 필요하다. 그러나 여기서는 뒤에서 보듯이 $a_1\cdots a_n$의 이 특이한 값들을 간단히 특징지을 수 있다.

2. 그런 매개변수표현을 얻기 위하여 우리는 더 강하게, $\lambda_i$들이 \emph{부정원으로 간주한 근들에 관하여 항등적으로, 군에 속하는 자연스러운 무리량}일 것을 요구한다. 그 뜻은 다음과 같다. (1)의 매개변수 $\lambda_1\cdots\lambda_r$를 부정원 $x_1\cdots x_n$의 적절한 \emph{유리}함수 $\varphi_1(x)\cdots\varphi_r(x)$, 곧 $\Omega$의 계수를 갖는 함수로 바꾸었을 때, (1)이 \[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\] 으로 옮겨가야 한다. 여기서 $\sigma_1(x)\ldots\sigma_n(x)$는 $x_1\ldots x_n$의 기본대칭함수이다. 또 $h(x)$는 그렇게 $\Omega(\lambda_1\ldots\lambda_r)$에서 생기는 유리성 영역 $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$에 대하여 군 $\Gamma$를 가져야 한다. 매개변수들이 독립이므로 $\varphi_1(x)\ldots\varphi_r(x)$도 대수적으로 독립인 함수여야 한다.

이 요구를 정확히 하려면 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$와 군 $\Gamma$의 관계를 밝혀야 한다. 먼저 $h(x)$가 $h_\Gamma$가 되는 가장 일반적인 유리성 영역 $K$를 정하자. $\mathfrak L_\Gamma$를 $x_1\ldots x_n$의 유리수 계수 유리함수 가운데 $\Gamma$를 허용하는 모든 함수의 체라고 하자. 이는 $\Gamma$에 속하는 “Lagrange \NFolio{11}{224}종영역” 또는 $\Gamma$의 불변체라고도 부른다. 또 $\Omega(\mathfrak L_\Gamma)$를 $\Omega$에 $\mathfrak L_\Gamma$를 첨가하여 생기는 대응하는 체라고 하자. 따라서 $\mathfrak L_\Gamma$는 $x_1\ldots x_n$의 모든 유리수 계수 유리함수의 체 $\mathfrak R(x_1\ldots x_n)$의 약수이다. 군의 정의에 따르면 가장 일반적인 영역 $K$는 \emph{$\mathfrak L_\Gamma$를 약수로 포함하며 $\mathfrak R(x_1\ldots x_n)$과의 교집합이 정확히 $\mathfrak L_\Gamma$인 임의의 체}이다. 이에 따라 $\Omega$를 포함하는 모든 영역 $K$에 대해서는 $\Omega(x_1\ldots x_n)$과의 교집합이 $\Omega(\mathfrak L_\Gamma)$이다. 특히 우리의 요구에 따라 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$는 그러한 영역 $K$이므로, $\Omega(\varphi_1(x)\ldots\varphi_r(x))$과 $\Omega(x_1\ldots x_n)$의 교집합은 $\Omega(\mathfrak L_\Gamma)$이다. 다른 한편 $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ 자체가 $\Omega(x_1\ldots x_n)$의 약수이므로, $\Omega(\varphi_1(x)\ldots\varphi_r(x))$는 정확히 $\Omega(\mathfrak L_\Gamma)$와 같다. 따라서 우리의 요구는 \emph{Lagrange 종영역 $\Omega(\mathfrak L_\Gamma)$가 대수적으로 독립인 함수 $\varphi_1(x)\ldots\varphi_r(x)$를 $\Omega$에 첨가하여 생겨야 한다}는 뜻이다. 이때 $\mathfrak L_\Gamma$는 대수적으로 독립인 $n$개의 기본대칭함수를 포함하고, 다른 한편 대수적으로 독립인 함수는 $n$개를 넘을 수 없으므로 $r=n$이어야 한다. 이제 $\varphi_1(x)\ldots\varphi_n(x)$가 $\Omega(\mathfrak L_\Gamma)$의 \emph{최소기저}를 이룬다고 말하자. 같은 뜻으로 $\mathfrak L_\Gamma$가 $\Omega$의 계수를 갖는 최소기저를 가진다고도 말한다.

3. 이제 중요한 점은 이 논의 전체를 거꾸로 돌릴 수 있으며, 그 결과 실제로 원하는 매개변수표현의 충분조건을 얻는다는 것이다.\srcfn{*)}{2의 요구는 1의 요구보다 강해졌으므로 이 조건들이 필요조건일 필요는 없다.} 따라서 $\varphi_1(x)\ldots\varphi_n(x)$가 $\Omega(\mathfrak L_\Gamma)$의 최소기저라고 가정하자. $\Omega$는 $\varphi_1(x)\ldots\varphi_n(x)$의 계수를 포함하는 가장 작은 체라고 하자. 그러면 $\Omega$는 반드시 대수적 수체이고, 특히 모든 유리수의 체 $\mathfrak R$일 수 있다. $\sigma_1(x),\ldots,\sigma_n(x)$가 $\Omega(\mathfrak L_\Gamma)$에 속하므로, $F_i$를 그 인수들의 유리함수라고 할 때 $x_1\ldots x_n$에 관한 항등식 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\] 이 성립한다. 거꾸로 $\varphi_1(x)\ldots\varphi_n(x)$, 따라서 $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$는 $\sigma_1(x)\ldots\sigma_n(x)$에 대수적으로 종속이며, $\Omega(\sigma_1(x)\ldots\sigma_n(x))$ 위에서 기약인 방정식 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\] 을 만족한다. 이 역시 $x$들에 관한 항등식이다.

(5)에 의해 항등식 (6)은 \[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\] 으로 바뀐다. $\varphi_1(x)\ldots\varphi_n(x)$가 대수적으로 독립이므로 (7)은 $x$에 관해서뿐 아니라 $\varphi_i$에 관해서도 항등적으로 성립한다. 즉 독립인 \emph{매개변수} $\lambda$에 관하여 \[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\] \NFolio{11}{225}이 항등적으로 성립한다. 항등식 (8)에서 방정식 \[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\] 이 $\Omega(\lambda_1\ldots\lambda_n)$\emph{에 대하여 군} $\Gamma$를 가짐을 추론할 수 있다. 실제로 이 항등식은 유리적으로 알려진 $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$가 $\Gamma$에 속하는 근의 함수임을 보인다. 한편 $\lambda_i=\varphi_i(x)$를 대입해 보면 $\Gamma$의 진부분군에 속하는 함수가 추가로 유리적으로 알려질 수 없음을 알 수 있고, 같은 대입에서 $\lambda$가 자기의 모든 켤레값과 다름도 알 수 있다. 더 나아가 $\Omega^*$가 $\Omega$를 포함하는 임의의 수체이면 $f(x)$는 $\Omega^*(\lambda_1\ldots\lambda_n)$\emph{에 대하여 군} $\Gamma$를 갖는다. 2에 따라 $\lambda_i=\varphi_i(x)$를 대입했을 때 $\Omega^*$를 첨가해도 군이 축소되지 않기 때문이다.

이제 1에서 수정한 의미로 $f(x)$가 실제로 모든 $g_\Gamma$의 \emph{전체}를 달림을 보이면 된다. (5)에 의해 $F_i(\lambda)$는 그 인수 $\lambda$의 대수적으로 독립인 함수들이다. 따라서 방정식계 \[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\] 은 아직 명시해야 할 특이한 경우를 제외하면 임의의 값의 계 $a_1\ldots a_n$에 대하여 해를 갖는다. $\Omega^*$에 대한 어떤 $g_\Gamma$에 대응하는 값의 계 $a_1\ldots a_n$에서는, 그때 생기는 $\lambda_i$가 군에 속하는 자연스러운 무리량이므로\srcfn{*)}{아래도 참조하라.} $\Omega^*$\emph{의 원소}가 된다. 따라서 $\lambda_1\ldots\lambda_n$가 모든 값의 계를 달리면 $g(x)$는 수정된 의미에서 모든 방정식을 달리고, 그 가운데에는 $\Omega^*$\emph{의 값}에 대응하는 $g_\Gamma$의 \emph{전체}가 포함된다. 거꾸로 Hilbert의 기약성 정리에 따라 $\Omega^*$의 $\lambda$ 값에는 “일반적으로” 역시 방정식 $g_\Gamma$가 대응한다. 그러므로 1에서 수정한 의미로 \emph{매개변수표현} (9)\emph{에 의해} 실제로 \emph{$\Omega^*$에 대한 모든 $g_\Gamma$의 전체}를 얻는다.

이제 매개변수표현이 실패하는 특이한 값의 계를 정하면 된다. 최소기저의 함수들을 분자와 분모로 나누어 \[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\] 라고 하자. 이것을 항등식 (5)에 대입하고 약분하지 않은 채 \[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{또는}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\] 을 얻는다고 하자. 그러면 모든 $H_k(x)$의 곱은 모든 \NFolio{11}{226}분모 $\chi_i(x)$의 곱으로 나누어진다. 근의 계 $\alpha_1\ldots\alpha_n$가 \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\] 을 만족하면 어느 분모 $\chi_i(\alpha)$도 0이 아니다. 따라서 (11)을 $H_k(\alpha)$로 나누어 \[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\] 을 얻는다. 분모가 0이 아니므로 $\varphi_i(\alpha)$는 \emph{유한한} 값을 취하며, $g_\Gamma$의 경우에는 $\Omega^*$의 원소가 된다. $a_k=(-1)^k\sigma_k(\alpha)$가 되도록 $\alpha_1\ldots\alpha_n$를 정하면 (12)는 (10)의 해를 준다.\srcfn{*)}{이로써 방정식을 푸는 문제는 독립인 함수들로 이루어진 방정식계 \[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\] 을 푸는 문제로 환원된다.}

따라서 \emph{특이할 수 있는} 계수의 계 $a_k=(-1)^k\sigma_k(\alpha)$는 \[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\] 을 만족하는 것뿐이다. 그런 경우 (11)은 표현식이 아니라 $0=0$으로 바뀐다. 이렇게 정의된 특이한 $a_1\ldots a_n$ 가운데 어떤 수체에 대하여 $g_\Gamma$에 대응하는 것이 있는지는 따로 조사해야 한다.\srcfn{**)}{예를 들어 F.~Seidelmann이 앞의 글에서 보였듯이, 3차·4차 방정식의 \emph{교대}군에서만 그러한 특이한 값의 계에 대응하는 방정식이 나타나며, 그것도 3차 단위근의 체를 포함하는 수체 $\Omega^*$에서만 나타난다. 이때는 매번 간단한 보충표현을 줄 수 있다.} 이를 요약하면 다음 정리를 얻는다.

\emph{정리:} \emph{군 $\Gamma$에 속하는 Lagrange 종영역이 $\Omega$의 계수를 갖는 최소기저를 가지면}\srcfn{***)}{\emph{하나의} 최소기저가 존재하면, 원래의 기저에서 가역 유리변환으로 유도되는 최소기저가 임의로 많이 존재함이 곧바로 따른다.} \emph{$\Omega$를 포함하는 모든 수체 $\Omega^*$에 대하여, $\Omega^*$에 대한 지정된 군 $\Gamma$를 갖는 방정식의 \emph{전체}를 매개변수표현 (9)로 유리적으로 구성할 수 있다. 다만 매개변수표현에 관하여 특이한 방정식들은 예외일 수 있으며, 이들은 따로 제시할 수 있다. 매개변수는 군을 축소시키지 않는 $\Omega^*$의 모든 값을 달려야 한다. 최소기저의 계수영역 $\Omega$가 모든 유리수의 체 $\mathfrak R$이면 이 구성은 임의의 모든 수체에 대하여 가능하다.}

Hilbert의 기약성 정리에 따르면, 군을 축소시키는 $\Omega^*$의 값들을 제외해도 매개변수다양체의 차원은 낮아지지 않는다. 따라서 다음도 성립한다. \emph{최소기저가 존재하면 $\Omega^*$에 \NFolio{11}{227}대한 군 $\Gamma$의 방정식들의 다양체는 아펙트가 없는 방정식들의 다양체와 같다. 아펙트 때문에 다양체의 차원이 낮아지지 않는다.}

\par\Needspace{5.8\baselineskip}\begin{center}
§ 2.\\[0.75em]
\textbf{특수한 방정식에 대한 응용.}
\end{center}\nopagebreak[4]

이제 3차와 4차 방정식에서 나타나는 모든 군에 최소기저가 존재함을 보이자. 이를 위하여 먼저 일반적으로 $n$차 방정식의 문제를 $n-2$개 부정원의 문제로 환원할 수 있음을 보인다. 첫 번째 환원은 두 번째로 높은 항을 없애는 선형 Tschirnhaus 변환에 해당한다. 첫 기저함수로 $\varphi_1(x)=\sigma_1(x)$를 택한다. 또 $\mathfrak L_\Gamma$는 $x_1\ldots x_n$의 \emph{동차}형식 가운데 $\Gamma$를 허용하는 모든 형식으로부터 유리적으로 생성됨을 유의하자. $p(x_1\ldots x_n)$가 그러한 형식이라고 하자. 그러면 \[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\] 도 $\Gamma$를 허용하므로 $\mathfrak L_\Gamma$에 속한다. 더 나아가 \[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x)
\] 또는 \[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x)
\] 이며, 여기서 $p_1(x)$는 $\mathfrak L_\Gamma$에 속하고 그 차수는 $p(x)$보다 낮다. 이 과정을 계속하면 $\mathfrak L_\Gamma$의 모든 동차형식, 따라서 $\mathfrak L_\Gamma$의 모든 유리함수를 $\varphi_1(x)=\sigma_1(x)$와 동차형식 \[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\] 으로 유리적으로 나타낼 수 있다. 그런데 $y_i$들 사이에는 선형관계 $\sum y_i=0$이 있으므로, $q(x)$들은 \emph{$(n-1)$개의 인수에만 의존한다.}

두 번째 환원은 $q(x)$들이 그 인수들의 \emph{동차}형식이라는 사실에 바탕을 둔다. 두 번째 기저함수로 \[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)};\quad \text{여기서 }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i);\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\] 를 택한다. 따라서 $\varphi_2(x)$는 $\sum y_i=0$을 만족하는 $y_i$, 곧 $(n-1)$개 인수의 \NFolio{11}{228}1차 동차분수함수이다. $\varphi_2(x)$를 사용하면 모든 $q(x)$를 역시 $\mathfrak L_\Gamma$에 속하는 \[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\] 로 유리적으로 나타낼 수 있다. 여기서 $\lambda$는 $q(x)$의 차수이다. 그러므로 $r(x)$는 0차 동차함수이고, $\sum y_i=0$을 만족하는 비 $y_1:y_2:\cdots:y_n$, 곧 $(n-2)$개의 \emph{인수}에만 의존한다. 따라서 $\mathfrak L_\Gamma$는 $
\varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
$ 와 \emph{이 $(n-2)$개 인수에 의존하는 $\mathfrak L_\Gamma$의 모든 함수 $r(x)$의 체}\srcfn{*)}{두 번째 항이 없는 $n$차 방정식 \[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0
\] 에서는 이 두 번째 환원에, $a_2\neq0$, $a_3\neq0$일 때 언제나 가능한 치환 $y=\frac{x\cdot a_2}{a_3}$가 대응한다. 이 치환으로 $f(x)$는 한 인자를 제외하면 \[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\] 으로, 따라서 $n-2$개의 매개변수만을 포함하는 방정식 \[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\] 으로 옮겨간다.}으로 유리적으로 표현된다. 이로써 원하는 환원이 이루어졌다.

특히 3차와 4차 방정식에서는 각각 하나와 두 개의 인수를 갖는 함수체로 환원된다. Lüroth와 Castelnuovo의 정리에 따라 이러한 함수체에는 언제나 최소기저가 존재한다.\srcfn{**)}{J.~Lüroth, “Beweis eines Satzes über rationale Kurven”, Math. Ann. 9 (1875); G.~Castelnuovo, “Sulla razionalità delle involuzioni piane”, Math. Ann. 44 (1893). 두 개보다 많은 부정원의 체에는 최소기저가 존재하지 않을 수 있다는 사실은 F.~Enriques가 반례로 보였다. Rend. Acc. Linc., Vol.~21, 1912년 1월 21일.} 부정원이 \emph{하나}인 경우 최소기저는 \emph{유리}연산으로 유도할 수 있으므로, 특히 $\mathfrak L_\Gamma$에 대해서는 \emph{유리수 계수}만을 갖는다. 부정원이 둘이면 Castelnuovo의 정리에 따라 대수적 수체 $\Omega$의 계수를 갖는 기저가 필요할 수도 있다. 그러나 실제 조사(F.~Seidelmann, 앞의 글 참조)에 따르면 이 경우에도 각 $\mathfrak L_\Gamma$에 유리수 계수의 기저가 존재한다. 4원군에 대해서는 그러한 유리수 계수 기저 \[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\] 를 택할 수 있다는 사실에서 거의 계산 없이 이를 알 수 있다. 여기서 \[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\] 이다. 교대군은 세 기저함수 $\varphi_2,\varphi_3,\varphi_4$의 순환군으로, 각 8원군은 이 함수들 가운데 \NFolio{11}{229}두 개씩의 대칭군으로 옮겨가므로, 문제가 3차와 2차 방정식의 군으로 환원된다. 한편 순환군에 대해서는 Abel이 이미 유리수 계수의 기저를 알고 있었지만 그러한 말로 정식화하지는 않았다.\srcfn{*)}{Weber, Algebra (kleine Ausgabe), §~93, 공식 (12) 참조.} 따라서 다음이 증명되었다. \emph{지정된 군을 갖는 3차와 4차 방정식 전체는, 매개변수표현에 관하여 특이한 방정식들은 예외일 수 있지만, 임의의 모든 유리성 영역에서 매개변수표현으로 유리적으로 구성할 수 있다. 그 다양체는 아펙트가 없는 방정식들의 다양체와 같다.}

실제 조사(F.~Seidelmann, 앞의 글 참조)에 따르면, 3차 단위근의 체를 포함하는 유리성 영역에 대한 교대군의 경우에만 보충표현이 필요하다. 그 밖의 모든 경우에는 매개변수표현 하나가 예외 없이 방정식 전체를 준다.

끝으로 모든 \emph{Abel 군}에 대해서도 최소기저가 알려져 있음을 덧붙인다.\srcfn{**)}{E.~Fischer, “Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen”, Gött. Nachr. 1915; “Zur Theorie der endlichen Abelschen Gruppen”, Math. Ann. 77 (1915).} 그러나 이때의 기저는 군의 지표들에서 유도되는 원분체의 계수를 갖는다. 따라서 지정된 군을 갖는 방정식의 구성에 관하여 이 경우에는 새로운 결과를 얻을 수 없다.

괴팅겐, 1916년 7월.

\PaperStart{12}{1918}{임의의 미분식의 불변식}\Example{10}\NFolio{12}{37}
\setcounter{footnote}{0}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries 12. 임의의 미분식의 불변식}\par
\vspace{0.8em}
지은이\par
\vspace{0.8em}
\textbf{에미 뇌터} (괴팅겐)\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, 37--44쪽
\end{center}

\vspace{3em}
\begin{center}
1918년 1월 25일 회의에서 F.~Klein이 제출.
\end{center}

미분식이란 \(n\)개의 변수 \(x_1\ldots x_n\)과 그 미분 \(dx_1\ldots dx_n\)의 함수 \(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\) 를 뜻한다. 이 함수는 각각 \(n\)개의 인수로 된 두 계 모두에 관하여 해석적이라고 가정하지만 반드시 실함수일 필요는 없다. 이제 변수의 모든 해석적 변환으로 이루어진 군을 바탕에 두면, 이에 미분의 모든 선형변환으로 이루어진 군이 대응한다. \srcnumdisplay{(1)}{x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
} 이 변환으로 \(f(x,dx)\)가 \(g(y,dy)\)로 옮겨 간다고 하자. \(f(x,dx)\)의 \emph{불변식}이란 이 군과, 이 군이 고차 미분 \(d^2x,d\delta x\ldots\) 및 \(f(x,dx)\)의 도함수들에 유도하는 군에 대한 불변식을 뜻한다. 다시 말해 \emph{임의의} \(f\)에 대하여 (1)에 따라 변수들과 나타나는 모든 미분에 관하여 항등적으로 \[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\] 을 만족하는 해석함수 \(J\)이다. \srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\) 는 이하에서 줄여 쓴 표기로서 \[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\] 를 뜻하며, 지표들은 \(1\)부터 \(n\)까지의 임의의 수이다.} 여러 미분식으로 이루어진 연립계의 불변식도 완전히 같은 방식으로 정의한다. 그러한 불변식이 특히 일차 미분 \(dx,\delta x\)와 이 미분들에 관한 도함수만을 포함하고 변수에 관한 도함수는 포함하지 \NFolio{12}{38}않는다면, 함수에 변수가 나타난다는 사실과 미분의 선형변환은 고려할 필요가 없다. 이 특수한 불변식들은 부정원을 계수로 하는, 미분 \(dx,\delta x\)의 모든 선형변환으로 이루어진 군에 대한 불변식이 되며, 이하에서는 연립계의 \emph{사영}불변식이라 부르겠다.

Christoffel(Crelle 70)과 Ricci(Math. Annalen 54)는 이차 동차 미분형식에 대하여, 모든 불변식이 그 연립계의 사영불변식이 되도록 하는 불변 구성들의 한 계를 세웠다. 이로써 불변식 전체와 동치성의 문제는 선형불변식론의 문제로 환원된다. 나는 이를 “환원정리”라 부르고자 한다. 완전계는 가산무한개의 형식으로 이루어지지만, 각 유한 차수 \(\varrho\)의 불변식, 곧 변수에 관한 \(\varrho\)차보다 높은 도함수를 포함하지 않는 불변식에는 유한개의 형식만 필요하다.

이하에서는 \emph{임의의 미분식}에 대하여 \emph{“환원정리”가 성립함}을 보인다. 여기서도 완전계는 가산무한개의 불변 구성으로 이루어지되, 각 유한 차수에는 유한개만 필요하다. Christoffel과 Ricci는 불변식을 만들고 환원정리를 증명할 때 조망하기 어려운 소거에 의존한다. 이에 반해 나는 불변적인 미분과정과 변분과정으로 불변식을 직접 만든다. 변분과정도 다른 매개변수에 관한 미분과정으로 간단히 볼 수 있다. Lagrange(Mécanique analytique, 제2부, 제IV절)에 이어 Riemann(Werke XXII)과 Lipschitz(Crelle 70, 72)는 이 불변 미분과정의 알고리즘을 이차 미분형식에 대하여 전개하였으나 환원정리에까지 이르지는 않았다. 환원정리의 증명에 쓰이는 도구는 Riemann이 이차형식에 도입한 “정규좌표”이다(Werke XIII). 이 좌표는 대응하는 변분문제에서 한 점으로부터 나가는 극값곡선들을 직선으로 바꾸지만, 동차 미분식 \(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\) 에 대해서만 존재한다.\srcfn{1)}{\(\varPhi(\varkappa)=\varkappa^c\)가 됨을 쉽게 알 수 있으며, 여기서 \(c\)는 임의의 실수 또는 복소수이다.} \NFolio{12}{39}그러나 비동차 경우는 이 경우로 환원할 수 있다.

\begin{center}
\textbf{I. 불변식의 생성.}
\end{center}

일반적으로 끝나지 않는 \(f(x,dx)\)의 사영불변식 열은 편극들로 주어진다. 미분의 변환이 선형이므로 \(f(x,dx)=g(y,dy)\)에서 \(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\) 도 따라온다. 이를 \(\lambda\)에 관하여 전개하면 불변성을 특징짓는 다음 관계들이 생긴다. \srcnumdisplay{(2)}{\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma.\\
\vdots
\end{gathered}
}

각 편극에 변분과정 \(\bdelta\)를 적용하면 끝나지 않는 일반 불변식 열을 얻는다. \srcnumdisplay{(3)}{\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma.\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
} 관계 (2)와 (3)에서는 (1)을 이용하여 \(f(x,dx)\)의 도함수들에 대한 변환법칙을 읽어 낼 수 있지만, 이하에서는 이를 쓰지 않는다. 이제 불변식 (3)을 선형결합하면 “\(\varrho\)차 변분의 정규형”을 얻을 수 있다. \(\varrho=1\)인 경우는 Lagrange에게, \(\varrho=2\)인 경우는 Riemann에게서 찾을 수 있다. 이 정규형은 \((\varrho+1)\)차 혼합미분 \(d^\varrho\delta\), \(d^{\varrho-1}\delta^2\ldots\) 이 소거된다는 성질로 특징지어진다. 구체적으로 다음을 얻는다. \srcnumdisplay{(4)}{\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho}.\\
\vdots
\end{gathered}
}

이제 Riemann의 한 착상을 일반화하면 불변식 (4)에서 일차 미분만을 포함하는 불변식으로 나아갈 수 있다. 이러한 불변식을 “기본함수”라 부르겠다. 실제로 \(\varOmega_1\)에서 \NFolio{12}{40}미분들을 미분몫으로 바꾸면, \(\varOmega_1=0\)은 \(\delta x\)에 관하여 항등적으로 $
f\!\left(\frac{dx}{dt}\right)
$ 에 딸린 변분문제의 Lagrange 방정식과 정확히 같아진다. 이제 방향 \((d+\lambda\delta)\)가 이 Lagrange 방정식들을 만족한다는 불변조건을 세운다. \srcnumdisplay{(5)}{\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\bdelta x\text{에 관하여 항등적으로}),
\end{gathered}
} \emph{동차}인 \(f(dx)\)에서는 \(\bdelta=d+\lambda\delta\)를 대입하여 다음도 따라온다. \srcnumdisplay{(6)}{(d+\lambda\delta)f(dx+\lambda\delta x)=0,
} 다만 일차 동차인 경우는 예외이다. 이 경우 방정식계 (5)는 독립인 조건을 \((n-1)\)개만 주므로, (6)을 새 조건으로 덧붙인다. (5), 또는 (5)와 (6)에서 \(\lambda\)의 0차, 1차, 2차 계수를 각각 0으로 두면 세 불변 방정식계 \(\varphi=0\), \(\psi=0\), \(\chi=0\) 을 얻는다. 이들은 \(\bdelta x\)에 관하여 항등적이며, 이를 이용하면 \(d^2x,d\delta x,\delta^2x\)를 일차 미분으로 나타낼 수 있다. 더 나아가 다음 불변 방정식계는 모든 고차 미분을 일차 미분으로 나타내는 데 정확히 충분하다\srcfn{1)}{선형형식 \(\sum A_i\,dx_i\)만은 따로 다루어야 한다. 이 경우 방정식계 (5)에 이차 미분이 들어 있지 않기 때문이다.}. \srcnumdisplay{(7)}{\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
} 따라서 함수 (4)를 불변 방정식계 (7)과 결합하면 일차 미분만을 포함하는 기본함수 \([\varOmega_\varrho]\)를 얻으며, 이때 \([\varOmega_1]\)은 항등적으로 0이 된다.

마찬가지로 기본함수 \(h\)의 미분 \(\delta h(dx,\delta x)\)에서도 (7)을 이용하여 다시 하나의 기본함수를 얻을 수 있다. 이를 \(h\)의 “공변미분” \([h^{(1)}]\)이라 부르겠다. 일반적으로 \([h^{(\sigma)}]\)는 \([h^{(\sigma-1)}]\)의 공변미분을 뜻한다. 이 두 과정은 다음의 이중 무한 기본함수 열을 준다. \srcnumdisplay{(8)}{\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

\NFolio{12}{41}고차 미분을 일차 미분으로 나타내는 방정식들의 좌변은 일차 미분과 동변임도 알 수 있다. 즉 같은 선형변환을 따른다. 따라서 고차 미분 대신 이 좌변들 \(p,q,r\ldots\)을 불변식의 인수로 도입하면, 그 불변식은 도함수들 이외에는 서로 동변인 양들에만 의존한다. 위에서 제시한 함수 (8)의 구성은 바로 이 새 양들을 도입하는 것과 같다. 각 불변식은 이로써 불변식들의 합으로 바뀌며, 그 가운데 \(dx,\delta x\)만을 포함하고 \(p,q,r\ldots\)은 포함하지 않는 항을 골라낸다.

이하에서는 동차성 가정 $f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$ 아래에서 \emph{기본함수} (8)\emph{이 찾고 있는 완전계 전체를 이룸}을 보인다.

\begin{center}
\textbf{II. 정규좌표, 동치성과 환원정리.}
\end{center}

\(f\!\left(\frac{dx}{dt}\right)\)에 딸린 변분문제를 적분하면 정규좌표에 이른다. \srcnumdisplay{(9)}{\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\delta x\text{에 관하여 항등적으로}),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{귀결 또는 추가조건으로서}).
\end{gathered}
} \(f(dx)\)가 동차라는 가정 때문에 이 방정식계는 매개변수 치환 \(t=\varkappa\cdot\tau\) 아래에서 자기 자신으로 옮겨진다. 따라서 (9)를 이용하여 \(\frac{d^\varrho x_i}{dt^\varrho}\)를 일차 도함수의 함수 \(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\)로 나타내면, \(\varphi_\varrho^{(i)}\)는 \(\varrho\)차 동차가 된다. \srcnumdisplay{(10)}{\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
} 이제 (9)를 적분할 때 \(t=t_0\)에서 초깃값 $
x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
$ 을 주고 다음과 같이 둔다. \srcnumdisplay{(11)}{u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
} 여기서 \(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\)이므로 \NFolio{12}{42}매개변수 \((t-t_0)\)는 “극값곡선의 길이”에 비례한다. 그러면 \((t-t_0)\)의 거듭제곱으로 전개하여 (10)에 따라 다음을 얻는다. \srcnumdisplay{(12)}{x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
} 이 전개는 변수변환 \(x_i=x_i(u)\)로 볼 수 있으며, 이때 \(u\)가 바로 Riemann 정규좌표이다. 따라서 이 좌표는 (11)과 (12)에 따라 \((x_0)\)를 지나는 극값곡선들을 직선으로 바꾼다. 또 임의의 변수변환 \(x=x(y)\)에는 (11)에 따라 대응하는 정규좌표들의 \emph{선형}변환 \(u=u(v)\)가 대응한다. 그 계수들은 임의로 택한 값의 계 \((x)_0\)에만 의존하므로, 미분 \(du,\delta u\)도 \(u\) 자체와 같은 변환을 따른다.

(12)에 따라 \(f(x,dx)\)가 \(F(u,du)\)로 옮겨 간다고 하자. 이를 \(u\)의 거듭제곱으로 전개하면 \srcnumdisplay{(13)}{F(u,du)=F_0(u,du)+F_1(u,du)+\cdots F_\varrho(u,du)+\cdots
} 여기서 \(F_\varrho(u,du)\)는 \(u\)에 관한 \(\varrho\)차 동차형식이다. 변환 \(u=u(v)\)가 선형이므로 \(F(u,du)=G(v,dv)\)이면 각 동차 성분도 서로 대응한다. \srcnumdisplay{(14)}{F_\varrho(u,du)=G_\varrho(v,dv).
} 따라서 \((x)_0\)를 임의의 고정된 상수 값의 계로 택하면, (13)과 (14)는 \(f(dx)\)와 \(g(dy)\)의 동치성이 대응하는 함수계 \(F_\varrho(u,du)\)들의 \emph{선형}변환에 관한 동치성과 같은 뜻임을 보여 준다. 더 나아가 \(F_\varrho(u,du)\), 또는 대응하는 \(F_\varrho(\delta u,du)\)는 점 \(x=(x)_0\)에서 취한 \(f(dx)\)의 불변식이며, 이 점 \(x=(x)_0\)에 대한 기본함수의 완전계를 이룬다. 실제로 \[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\] 이고, 이 마지막 도함수는 (12)를 이용하여 점 \(x=(x)_0\)에서 취한 \(f(dx)\)의 도함수들로 나타낼 수 있다. 대응하게 만든 \(G(dv)\)의 도함수도 \(g(dy)\)의 도함수들로 나타낼 수 있다. 또한 \[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\] \NFolio{12}{43}이므로, 점 \(x=(x)_0\)에서 취한 \(f(dx)=F(du)\)의 모든 불변식은 고차 미분들을 \(dx,\delta x\)와 동변인 \(p,q,r\ldots\)로 바꾸기만 하면 \(F(\delta u,du)\)들의 사영불변식이 된다. 이제 \((x)_0\)를 매개변수로 볼 수 있다. 점 \(x=(x)_0\)에서의 각 불변식에는 \((x)_0\)를 다시 \(x\)로 바꾸어 얻는 \(f(dx)\)의 불변식이 대응한다. 따라서 \(F_\varrho(\delta u,du)\)들이 점 \(x=(x)_0\)에서 취한 불변식 \(\varPsi_\varrho(\delta x,dx)\)가 된다면 --- \(x=(x)_0\)에서 \(du,\delta u\)는 \(dx,\delta x\)로 옮겨 간다 --- \(\varPsi_\varrho\) 자체가 한 완전계의 기본함수들을 이룬다. 이제 이 기본함수계를 \(f(dx)\)의 명시적인 불변식들, 곧 함수 (8)로 표현해야 한다. 미분과정에 의한 생성법은 이것이 가능함을 보여 준다. 최고차항에 대해서는 이 과정들이 단순한 편극과정이 되며, Clebsch--Gordan의 급수전개와 비슷한 변형에 생략한 항들에 관한 귀납을 결합하면 명제가 증명된다. 연립계의 불변식을 다루는 경우에는, \(f(dx)\)에 딸린 정규좌표를 다른 미분식들에 도입해 보면 알 수 있듯이 기본함수 (8)에 그 다른 미분식들의 공변미분도 덧붙여야 한다.

\(f(dx)\)와 \(g(dy)\)의 동치성은 (14)의 동치성으로 환원되었으므로, 이제 \(\varPsi_\varrho\)들의 동치성, 또는 함수 (8)의 미분에 대한 선형변환 아래의 동치성과도 같은 뜻이 된다. (14)로 환원할 수 있다는 사실에서 알 수 있듯이 이때 별도의 적분가능조건은 필요하지 않다. 이로써 \emph{환원정리의 모든 부분이 증명되었다}. 특히 함수열 \([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) 이 항등적으로 0이 되는 것은 \(f(dx)\)를 상수계수를 가진 식으로 변환할 수 있기 위한 필요충분조건이다.

마지막으로 모든 해석적 변환의 군 대신 한 부분군을 바탕에 두면, 대응하는 \(u\)의 선형변환군도 사영군의 한 부분군으로 바뀐다. \(f(dx)\)의 불변식들은 다시 함수 (8)의 선형변환에 대한 불변식이 되지만, 이제는 이 부분군에 대한 불변식이다. 따라서 동차화하면 \emph{비동차 함수} \(f(dx)\)의 경우를 아핀군으로 환원할 수 있고, 그 \NFolio{12}{44}완전계는 변수를 하나 더 두고 만든 함수 (8)에서 이끌어 낼 수 있다.

이차형식, 더 일반적으로 \(p\)차 형식의 특수 경우는 다음과 같이 환원정리에서 얻어진다. 이 경우 함수계는 \([\varOmega_2]\), 더 일반적으로는 \([\varOmega_p]\)와 그 공변미분들에서 끝나며, 그 뒤의 모든 기본함수는 이들의 사영불변식이 된다. 이로써 이차형식에서 Riemann 곡률형식 \([\varOmega_2]\)가 갖는 특별한 위치가 설명된다. 이차형식, 또는 \(p\)차 형식의 동치성 문제는 \([\varOmega_2]\), 또는 \([\varOmega_2]\ldots[\varOmega_p]\)와 그 공변미분들의 선형변환 아래의 동치성으로 환원된다. 또 \([\varOmega_2]\), 또는 \([\varOmega_2]\ldots[\varOmega_p]\)가 항등적으로 0이 되는 것은 상수계수를 가진 형식으로 변환하기 위한 필요충분조건이다. 이차형식에 대해서는 이 명제가 가장 잘 알려진 결과들 가운데 하나이다.

더 자세한 서술은 곧 Math. Annalen에 출판할 예정이다.

\PaperStart{13}{1918}{불변 변분 문제}\NFolio{13}{235}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries 13. 불변 변분 문제}\par
\vspace{0.6em}
(F.~Klein의 박사학위 취득 50주년을 기념하여.)\par
\vspace{0.6em}
지은이\par
\vspace{0.8em}
\textbf{에미 뇌터} (괴팅겐)\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, 235--257쪽
\end{center}

\vspace{3em}
\begin{center}
1918년 7월 26일 회의에서 F.~Klein이 제출.\srcfn{1)}{원고의 최종본은 9월 말에야 제출되었다.}
\end{center}

여기서는 Lie의 \protect\Example{107}의미에서 연속군을 허용하는 변분문제를 다룬다. 이에 대응하는 미분방정식들에 대한 귀결은 §~1에서 정식화하고 뒤의 절들에서 증명하는 정리들에 가장 일반적으로 표현되어 있다. 변분문제에서 생기는 이 미분방정식들에 대해서는 군을 허용하는 임의의 미분방정식, 곧 Lie가 연구한 방정식들보다 훨씬 더 정밀한 명제를 세울 수 있다. 따라서 이하의 논의는 형식적 변분법의 방법과 Lie 군론의 방법을 결합한다. 특수한 군과 변분문제에 \protect\Example{108}대해서 이 방법들의 결합은 새롭지 않다. 특수한 유한군에 대해서는 Hamel과 Herglotz를, 특수한 무한군에 대해서는 Lorentz와 그의 제자들(예컨대 Fokker), Weyl과 Klein을 들 수 있다\srcfn{2)}{Hamel: Math. Ann. 제59권 및 Zeitschrift f. Math. u. Phys. 제50권. Herglotz: Ann. d. Phys. (4) 제36권, 특히 §~9, 511쪽. Fokker, Verslag d. Amsterdamer Akad., 1917년 1월 27일. 다른 문헌은 Klein의 둘째 글, Göttinger Nachrichten, 1918년 7월 19일을 보라.\par 막 출판된 Kneser의 논문(Math. Zeitschrift 제2권)에서는 비슷한 방법으로 불변식을 세운다.}. 특히 Klein의 둘째 글과 이 논의는 서로 영향을 주고받았으며, 이에 \NFolio{13}{236}관해서는 Klein 논문의 맺음말을 참조할 수 있다.

\section*{§~1. 예비사항과 정리의 정식화.}

이하에 나타나는 모든 함수는 해석적이거나 적어도 연속이고 필요한 유한차수만큼 연속미분가능하며, 생각하는 영역에서 단일값이라고 가정한다.

잘 알려져 있듯이 “변환군”이란 각 변환의 역변환도 그 계에 들어 있고, 그 계의 임의의 두 변환을 합성한 것도 다시 그 계에 들어 있는 변환계를 뜻한다. 변환들이 \emph{본질적인} 매개변수 \(\eps\) \(\varrho\)개에 해석적으로 의존하는 가장 일반적인 변환 안에 포함될 때, 다시 말해 이 \(\varrho\)개 매개변수를 더 적은 매개변수들의 \(\varrho\)개 함수로 나타낼 수 없을 때 그 군을 \emph{유한 연속}군 \(\G_\varrho\)라 한다. 이에 대응하여 \emph{무한 연속}군 \(\G_{\infty\varrho}\)란 가장 일반적인 변환이 본질적인 임의함수 \(p(x)\) \(\varrho\)개와 그 도함수들에 해석적으로, 또는 적어도 연속이며 필요한 유한차수만큼 연속미분가능하게 의존하는 군이다. 그 중간에는 임의함수에는 의존하지 않지만 무한히 많은 매개변수에 의존하는 군이 있다. 끝으로 임의함수와 매개변수 모두에 의존하는 군을 \emph{혼합군}이라 한다\srcfn{1)}{Lie는 “Grundlagen für die Theorie der unendlichen kontinuierlichen Transformationsgruppen”(\protect\Example{58}Ber. d. K.~Sächs. Ges. der Wissensch. 1891) [이하 “Grundlagen”으로 인용]에서 무한 연속군을, 변환들이 편미분방정식계의 가장 일반적인 해로 주어지며 그 해들이 유한개의 매개변수에만 의존하지 않는 변환군으로 정의한다. 이 정의로 위에서 말한 유한군과 다른 유형들 가운데 하나를 얻는다. 반대로 무한히 많은 매개변수라는 극한적인 경우가 반드시 미분방정식계를 만족해야 하는 것은 아니다.}.

\(x_1,\ldots,x_n\)을 독립변수라 하고 \(u_1(x),\ldots,u_\mu(x)\)를 그에 종속하는 함수들이라 하자. \(x\)와 \(u\)에 한 군의 변환들을 적용하면 변환의 가역성 때문에 변환된 양들 가운데 다시 정확히 \(n\)개의 독립변수 \(y_1,\ldots,y_n\)이 들어 있어야 한다. 그에 종속하는 나머지 함수들을 \(v_1(y),\ldots,v_\mu(y)\)라 하자. 변환에는 \(u\)의 \NFolio{13}{237}\(x\)에 대한 도함수 \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\) 도 나타날 수 있다\srcfn{1)}{가능한 곳에서는 합을 쓸 때도 지표를 생략한다. 예를 들어 \(\frac{\p^2u}{\p x^2}\)는 \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\) 등을 뜻한다.}. 관계 \[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\] 가 성립하면 그 함수를 군의 \emph{불변식}이라 한다. 특히 적분 \(I\)는 다음 관계가 성립할 때 군의 불변식이 된다. \[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\[0.5em]
&\displaystyle\quad
=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{array}
\] \srcfntext{2)}{\(d x,d y\)는 각각 \(d x_1\ldots d x_n,d y_1\ldots d y_n\)의 줄임표기이다.} 적분은 \emph{임의의} 실수 \(x\)-영역과 그에 대응하는 \(y\)-영역에서 한다\srcfn{3)}{변환에 나타나는 모든 인수 \(x,u,\eps,p(x)\)는 실수라고 가정하되 계수는 복소수여도 된다. 그러나 최종결과들은 \(x,u\), 매개변수, 임의함수에 관한 \emph{항등식}이므로 모든 함수가 해석적이면 복소수 값에 대해서도 성립한다. 결과의 큰 부분은 적분 없이도 근거 지을 수 있으므로 그 부분의 증명에는 실수로의 제한도 필요 없다. 반면 §~2 끝과 §~5 시작의 고찰은 적분 없이 수행하기 어려워 보인다.}.

한편 불변일 필요가 없는 임의의 적분 \(I\)에 대하여 제1변분 \(\delta I\)를 만들고, 변분법의 규칙에 따라 부분적분으로 바꾼다. \(\delta u\)와 나타나는 모든 도함수가 경계에서 0이 되고 그 밖에서는 임의라고 가정하면 잘 알려진 바와 같이 \[
\begin{array}{@{}l@{\quad}l@{}}
(2)&\displaystyle
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\end{array}
\] 를 얻는다. 여기서 \(\psi\)들은 \protect\Example{64}\emph{Lagrange 식}, 곧 대응 변분문제 \(\delta I=0\)의 Lagrange 방정식의 좌변이다. 경계항들도 함께 쓰면 이 적분관계에는 \(\delta u\)와 그 도함수에 관한 적분 없는 \emph{항등식}이 대응한다. 부분적분이 보여 주듯 이 경계항들은 \emph{발산식}의 적분, 곧 \[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\] \NFolio{13}{238}꼴의 식의 적분이다. 여기서 \(A\)는 \(\delta u\)와 그 도함수에 관하여 선형이다. 따라서 \[
\begin{array}{@{}l@{\quad}l@{}}
(3)&\displaystyle \sum\psi_i\,\delta u_i=\delta f+\Div A.
\end{array}
\] 를 얻는다. 특히 \(f\)가 \(u\)의 \emph{일차}도함수만 포함하면, 단일적분의 경우 항등식 (3)은 Heun이 “Lagrange 중심방정식”이라 부른 식과 같다. \[
\begin{array}{@{}l@{\quad}l@{}}
(4)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\end{array}
\] \(n\)중적분의 경우 (3)은 \[
\begin{array}{@{}l@{\quad}l@{}}
(5)&\displaystyle
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_1}}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_n}}\,\delta u_i\right).
\end{array}
\] 이 된다. 단일적분이고 \(u\)의 도함수가 \(\varkappa\)차까지 나타나는 경우 (3)은 \[
\begin{array}{@{}l@{\quad}l@{}}
(6)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f -\\[0.25em]
&\displaystyle
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}+\\[0.25em]
&\displaystyle
+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}+\cdots\\[0.25em]
&\displaystyle
\phantom{{}+{}}\vdots\qquad\vdots\qquad\vdots\\[0.15em]
&\displaystyle
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}
\end{array}
\] 로 주어지며, \(n\)중적분에도 이에 대응하는 항등식이 성립한다. 특히 \(A\)에는 \(\delta u\)의 \((\varkappa-1)\)차 도함수까지 들어 있다. (4), (5), (6)이 실제로 Lagrange 식 \(\psi_i\)들을 정의한다는 사실은, 우변의 결합에서 \(\delta u\)의 모든 고차도함수가 소거되는 반면 부분적분이 \emph{유일하게} 이끄는 관계 (2)는 충족된다는 데서 따라온다.

이하에서 다룰 두 정리는 다음과 같다.

I. \emph{적분 \(I\)가 \(\G_\varrho\)에 관하여 불변이면 Lagrange 식들의 선형독립인 결합 \(\varrho\)개가 발산식이 된다. 역으로 이로부터 \(I\)의 \(\G_\varrho\)에 관한 불변성이 따라온다. 이 정리는 매개변수가 무한히 많은 극한적인 경우에도 성립한다.}

II. \emph{적분 \(I\)가, 임의함수들이 \(\sigma\)차 도함수까지 나타나는 \(\G_{\infty\varrho}\)에 관하여 불변이면, Lagrange 식들과 그 \(\sigma\)차까지의 도함수들 사이에 \(\varrho\)개의 항등관계가 성립한다. 여기서도 역이 성립한다}\srcfn{1)}{몇 가지 자명한 예외는 §~2, 둘째 주를 보라.}.

\NFolio{13}{239}혼합군에 대해서는 두 정리의 명제가 모두 성립한다. 따라서 종속관계와, 그와 독립인 발산관계가 함께 나타난다.

이 항등식들에서 대응 변분\emph{문제}로 넘어가 \(\psi=0\)으로 두면\srcfn{2)}{조금 더 일반적으로는 \(\psi_i=T_i\)로 둘 수도 있다. §~3의 첫째 주를 보라.}, 정리 I은 일차원의 경우 발산식이 전미분이 되므로 \(\varrho\)개의 제1적분이 존재함을 말한다. 다만 이 제1적분들 사이에는 비선형 종속관계가 있을 수 있다\srcfn{3)}{§~3의 끝을 보라.}. 다차원의 경우에는 최근 흔히 “보존법칙”이라 부르는 발산방정식을 얻는다. 정리 II는 Lagrange 방정식 가운데 \(\varrho\)개가 나머지 방정식들의 귀결임을 말한다.

역을 제외한 정리 II의 가장 간단한 예는 Weierstrass의 매개변수표시이다. 잘 알려져 있듯 일차동차성 아래에서는 독립변수 \(x\)를 \(u\)는 바꾸지 않는 \(x\)의 임의함수로 바꾸어도 적분이 불변이다. \((y=p(x);\ v_i(y)=u_i(x))\) 따라서 도함수 없이 \emph{하나의} 임의함수가 나타나며, 이에 대응하여 Lagrange 식들 자체 사이에 잘 알려진 선형관계 $
\sum \psi_i\,\frac{d u_i}{d x}=0.
$ 가 성립한다. 또 다른 예는 물리학자들의 “일반상대성이론”이다. 여기서는 \emph{모든} \(x\)-변환의 군 \(y_i=p_i(x)\) 을 다루고, \(u\), 곧 \(g_{\mu\nu}\)와 \(q\)라 표시되는 양들은 이 변환이 이차 및 일차 미분형식의 계수에 유도하는 변환을 받는다. 이 변환들에는 임의함수 \(p(x)\)의 일차도함수가 들어 있다. 이에 대응하여 Lagrange 식들과 그 일차도함수들 사이에 잘 알려진 \(n\)개의 종속관계가 성립한다\srcfn{4)}{예컨대 Klein의 서술을 보라.}.

\NFolio{13}{240}특히 변환에서 \(u(x)\)의 도함수를 허용하지 않고, 변환된 독립변수들은 \(u\)가 아니라 \(x\)에만 의존하게 하여 군을 특수화하면 다음이 성립한다. §~5에서 보이듯 \(I\)의 불변성에서 \(\sum\psi_i\delta u_i\)의 상대불변성이 따라오고\srcfn{1)}{즉 \(\sum \psi_i\delta u_i\)는 변환할 때 한 인자를 얻는다.}, 매개변수에 적절한 변환을 가하면 정리 I에 나타나는 발산식들도 상대불변이다. 여기서 앞에서 말한 제1적분들도 그 군을 허용함이 따라온다. 정리 II에서도 임의함수들로 묶은 종속관계의 좌변들이 상대불변이다. 또 여기서 발산이 항등적으로 0이 되면서 군을 허용하는 함수가 하나 생기는데, 물리학자들의 상대성이론에서는 이것이 종속관계와 에너지법칙의 연관을 매개한다\srcfn{2)}{Klein의 둘째 글을 보라.}. 끝으로 정리 II는 “일반상대성”에서 고유한 에너지법칙이 실패한다는 Hilbert의 관련 주장을 군론적으로 증명한다. 이러한 부가 설명까지 포함하면 정리 I은 역학 등에서 알려진 제1적분에 관한 모든 정리를 포함하고, 정리 II는 “일반상대성이론”의 가능한 가장 넓은 군론적 일반화라고 할 수 있다.

\section*{§~2. 발산관계와 종속관계.}

\(\G\)를 유한 또는 무한 연속군이라 하자. 그러면 항등변환에 매개변수 \(\eps\), 또는 임의함수 \(p(x)\)의 값 0이 대응하게 언제나 만들 수 있다\srcfn{3)}{예컨대 Lie: “Grundlagen”, 331쪽을 보라. 임의함수를 다루는 경우에는 매개변수의 특수값 \(a^\sigma\)를 고정함수 \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\)로 바꾸고, 이에 따라 \(a^\sigma+\eps\)을 \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\)로 바꾸어야 한다.}. 따라서 가장 일반적인 변환은 \[\begin{aligned}
y_i&=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots\\
v_i(y)&=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots
\end{aligned}\] 꼴이다. 여기서 \(\varDelta x_i,\varDelta u_i\)는 \(\eps\), 또는 \(p(x)\)와 그 도함수들에 관한 최저차항이다. 이 항들은 그 \NFolio{13}{241}양들에 관하여 \emph{선형}이라고 가정한다. 뒤에서 보이듯 이는 일반성을 제한하지 않는다.

이제 적분 \(I\)가 \(\G\)에 관하여 불변이어서 관계 (1)을 만족한다고 하자. 그러면 특히 \(I\)는 \(\G\)에 들어 있는 무한소변환 \[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i;
\] 에 관하여도 불변이다. 이 변환에 대하여 (1)은 \srcnumdisplay[3.8em]{(7)}{\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
} 가 된다. 첫 적분은 \(x\)-영역에 대응하는 \(x+\varDelta x\)-영역에서 해야 한다. 그러나 무한소 \(\varDelta x\)에 성립하는 변형 \srcnumdisplay[3.8em]{(8)}{\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
} 을 사용하면 이를 \(x\)-영역에서의 적분으로 바꿀 수 있다. 따라서 무한소변환 \(\varDelta u\) 대신 변분 \srcnumdisplay[3.8em]{(9)}{\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
} 를 도입하면 (7), (8)은 다음과 같이 된다. \srcnumdisplay[3.8em]{(10)}{0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
}
\par 우변은 종속변수와 독립변수의 동시변분에 대한 잘 알려진 공식이다. 관계 (10)은 \emph{임의의} 모든 영역에서 적분할 때 성립하므로 피적분함수는 항등적으로 0이 되어야 한다. 따라서 \(I\)의 불변성을 나타내는 Lie의 미분방정식은 관계 \srcnumdisplay[3.8em]{(11)}{\bd f+\Div(f\cdot\varDelta x)=0.
} 이 된다. (3)에 따라 \(\bd f\)를 Lagrange 식으로 나타내면 \srcnumdisplay[3.8em]{(12)}{\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
} 를 얻는다. 이 관계는 각 \emph{불변}적분 \(I\)에 \NFolio{13}{242}대하여 나타나는 모든 인수에 관한 항등식이고, 바로 \(I\)에 대한 Lie의 미분방정식의 구하는 형태이다\srcfn{1)}{자명한 경우에는 (12)가 \(0=0\)이 된다. 이는 \(\varDelta x,\varDelta u\)가 \(u\)의 도함수에도 의존할 때에만 일어날 수 있으며, \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\)인 경우이다. 이러한 무한소변환들은 언제나 군에서 분리하고, 정리를 정식화할 때에는 나머지 매개변수 또는 임의함수만 세어야 한다. 나머지 무한소변환들이 언제나 다시 군을 이루는지는 여기서 결정하지 않는다.}.

먼저 \(\G\)가 \emph{유한 연속군} \(\G_\varrho\)\emph{라고 하자}. 가정에 따라 \(\varDelta u\)와 \(\varDelta x\)가 매개변수 \(\eps_1,\ldots,\eps_\varrho\)에 관하여 선형이므로, (9)에 따라 \(\bd u\)와 그 도함수들도 그러하다. 따라서 \(A\)과 \(B\)도 \(\eps\)에 관하여 선형이다. 그러므로 \[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\] 로 두자. 여기서 \(\bd u^{(1)},\ldots\)는 \(x,u,\frac{\p u}{\p x},\cdots\)의 함수들이다. 그러면 (12)에서 \protect\Example{13}구하는 발산관계 \srcnumdisplay[3.8em]{(13)}{\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
} 가 따라온다. \emph{따라서 Lagrange 식들의 선형독립인 결합} \(\varrho\)\emph{개가 발산식이 된다}. 선형독립성은 다음에서 따라온다. (9)에 따라 \(\bd u=0,\ \varDelta x=0\)이면 \(\varDelta u=0,\ \varDelta x=0\)이 되어 무한소변환들 사이에 종속관계가 생긴다. 그러나 어떠한 매개변수값에도 그러한 종속관계가 성립할 수 없다. 그렇지 않으면 이 무한소변환들을 적분하여 다시 얻는 \(\G_\varrho\)가 \(\varrho\)보다 적은 본질매개변수에 의존할 것이기 때문이다. 다른 가능성인 \(\bd u=0,\ \Div(f\varDelta x)=0\)은 이미 제외하였다. 이 추론은 매개변수가 무한히 많은 극한적인 경우에도 성립한다.

이제 \(\G\)가 \emph{무한 연속군} \(\G_{\infty\varrho}\)라고 하자. 그러면 \(\bd u\)와 그 도함수들, 따라서 \(B\)도 임의함수 \(p(x)\)와 그 도함수들에 관하여 다시 선형이 된다\srcfn{2)}{\(p\)가 \(u,\frac{\p u}{\p x},\cdots\)와 무관하다고 가정해도 일반성을 잃지 않는다는 사실은 역정리가 보여 준다.}. (12)와는 아직 무관하게 \(\bd u\)의 값을 대입하여 \[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\] \NFolio{13}{243}라고 하자. 이제 부분적분 공식과 유사하게 항등식 \[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ 발산}
\] 에 따라 \(p\)의 도함수들을 \(p\) 자체와, \(p\) 및 그 도함수들에 관하여 선형인 발산식들로 바꿀 수 있다. 따라서 \srcnumdisplay[3.8em]{(14)}{\begin{aligned}
\sum\psi_i\bd u_i
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}+\Div\varGamma
\end{aligned}
} 를 얻고, 이를 (12)와 결합하면 \srcnumdisplay[3.8em]{(15)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
} 을 얻는다. 이제 임의의 영역에 걸쳐 (15)의 \(n\)중적분을 취하고, \(p(x)\)가 \((B-\varGamma)\)에 나타나는 모든 도함수와 함께 경계에서 0이 되도록 택한다. 발산식의 적분은 경계적분으로 환원되므로, (15)의 좌변의 적분도 경계에서 충분히 많은 도함수와 함께 0이 되는 임의의 \(p(x)\)에 대하여 영이다. 잘 알려진 추론에 따라 그 피적분함수는 모든 \(p(x)\)에 대하여 0이 되어야 하므로 다음 \(\varrho\)개의 관계를 얻는다. \srcnumdisplay[3.8em]{(16)}{\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho)
} \emph{이것들이, \(I\)가} \(\G_{\infty\varrho}\)\emph{에 관하여 불변일 때 Lagrange 식들과 그 도함수들 사이에 성립하는, 구하는 종속관계들이다}. 선형독립성은 위와 마찬가지로 드러난다. 역방향의 논증이 (12)로 되돌아가기 때문이며, 또한 §~4에서 더 자세히 설명하듯 무한소변환들로부터 다시 유한변환들을 추론할 수 있기 때문이다. 따라서 \(\G_{\infty\varrho}\)에서는 이미 무한소변환들 속에 언제나 \(\varrho\)개의 임의의 변환이 나타난다. (15)와 (16)에서는 또한 \(\Div(B-\varGamma)=0\)이 따라온다.

“혼합군”에 맞추어 \(\varDelta x\)와 \(\varDelta u\)를 \(\eps\)들과 \(p(x)\)들에 관하여 선형으로 놓으면, 한 번은 \(p(x)\)들을 영으로, 다른 한 번은 \(\eps\)들을 영으로 둠으로써 발산관계 (13)과 종속관계 (16)이 모두 성립함을 알 수 있다.

\section*{§~3. 유한군의 경우 역정리.}

역을 보이려면 \NFolio{13}{244}우선 앞의 고찰을 본질적으로 역순으로 밟아야 한다. (13)이 성립하면 이를 \(\eps\)들로 곱하고 더하여 (12)를 얻고, 항등식 (3)에 따라 여기서 $
\bd f+\Div(A-B)=0.
$ 이라는 관계를 얻는다. 따라서 \(\varDelta x=\frac{1}{f}\cdot(A-B)\) 로 두면 (11)에 도달한다. 이를 적분하면 마침내 (7), 즉 \(\varDelta I=0\)을 얻으므로, \(I\)는 \(\varDelta x,\varDelta u\)로 정해지는 무한소변환에 대하여 불변이다. 여기서 \(\varDelta u\)는 (9)에 따라 \(\varDelta x\)와 \(\bd u\)로부터 정해지고, \(\varDelta x\)와 \(\varDelta u\)는 매개변수들에 관하여 \emph{선형}이 된다. 잘 알려진 바와 같이 \(\varDelta I=0\)이면 다음 연립계를 적분하여 생기는 유한변환들에 대해서도 \(I\)가 불변이다. \srcnumdisplay[3.8em]{(17)}{\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad t=0\text{일 때}\right).
} 이 유한변환들은 \(\varrho\)개의 매개변수 \(a_1\ldots a_\varrho\), 즉 \(t\eps_1,\ldots,t\eps_\varrho\)라는 결합들을 포함한다. 선형독립인 발산관계 (13)이 \(\varrho\)개, 그리고 오직 \(\varrho\)개만 존재한다는 가정으로부터, 유한변환들이 도함수 \(\frac{\p u}{\p x}\)를 포함하지 않는 한 언제나 군을 이룬다는 것도 따라온다. 그렇지 않다면 Lie 괄호과정으로 생기는 \protect\Example{46}무한소변환들 가운데 적어도 하나는 나머지 \(\varrho\)개의 선형결합이 아닐 것이다. \(I\)는 이 변환도 허용하므로 선형독립인 발산관계가 \(\varrho\)개보다 많아질 것이다. 아니면 이 무한소변환은 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\)인 특수한 형태일 것이다. 그러나 그러면 가정에 어긋나게 \(\varDelta x\) 또는 \(\varDelta u\)가 도함수에 의존할 것이다. \(\varDelta x\)나 \(\varDelta u\)에 도함수가 나타날 때 이 경우가 실제로 생길 수 있는지는 여기서 미결로 남겨야 한다. 이때 군의 성질을 다시 얻으려면 위에서 정한 \(\varDelta x\)에 \(\Div(f\cdot\varDelta x)=0\)을 만족하는 모든 함수 \(\varDelta x\)를 더해야 한다. 그러나 약속에 따라 이로써 추가되는 매개변수들은 세지 않는다. \emph{이로써 역정리가 증명되었다}.

이 역정리로부터 실제로 \(\varDelta x\)와 \(\varDelta u\)를 매개변수들에 관하여 \emph{선형}이라고 가정할 수 있다는 것도 따라온다. 만일 \(\varDelta u\)와 \(\varDelta x\)가 \(\eps\)에 관하여 더 높은 차수의 형식들이라면, \(\eps\)의 거듭제곱곱들이 선형독립이므로 \NFolio{13}{245}전적으로 같은 종류의 관계 (13)이 단지 더 많이 생긴다. 역정리에 따라 이 관계들로부터, 무한소변환들이 매개변수를 \emph{선형}으로 포함하는 한 군에 대한 \(I\)의 불변성이 따라온다. 이 군이 정확히 \(\varrho\)개의 매개변수를 포함해야 한다면, 원래 \(\eps\)의 고차항들로부터 얻은 발산관계들 사이에 선형 종속관계가 있어야 한다.

\(\varDelta x\)와 \(\varDelta u\)가 \(u\)의 도함수들도 포함하는 경우, 유한변환들은 \(u\)의 무한히 많은 도함수에 의존할 수 있다는 점도 덧붙여 두자. 실제로 이 경우 (17)을 적분하면서 $
\frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2}
$ 를 정하려 하면 $
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
$ 가 나타나므로, 일반적으로 각 단계에서 \(u\)의 도함수의 개수가 늘어난다. 한 예는 다음과 같다. \[
f=\frac12 u'^2;\qquad
\psi=-u'';\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps;
\] \[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\] 발산식의 Lagrange 식들은 항등적으로 0이 되므로, 역정리는 끝으로 다음 사실도 보여 준다. \(I\)가 한 \(\G_\varrho\)를 허용한다면, \(I\)와 경계적분, 즉 발산식의 적분만큼만 다른 모든 적분도 같은 \(\bd u\)를 갖는 한 \(\G_\varrho\)를 허용한다. 그 무한소변환들은 일반적으로 \(u\)의 도함수들을 포함한다. 이를테면 위의 예에 따라 $
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
$ 는 무한소변환 \(\varDelta u=x\eps,\ \varDelta x=0\)을 허용하지만, \(f\)에 대응하는 무한소변환들에는 \(u\)의 도함수들이 나타난다.

변분\emph{문제}로 넘어가, 즉 \(\psi_i=0\)으로 두면\srcfn{1)}{물리학에서는 \(\psi_i=0\), 또는 좀 더 일반적으로 새로 추가되는 함수들을 \(T_i\)라 할 때 \(\psi_i=T_i\)를 “장방정식”이라 부른다. \(\psi_i=T_i\)인 경우 항등식 (13)은 방정식 \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\)로 바뀌며, 물리학에서는 이것들도 보존법칙이라 부른다.}, (13)은 방정식 $
\Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0,
$ 으로 바뀌는데, 이들은 흔히 “보존법칙”이라 불린다. 일차원인 경우에는 $
B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const};
$ 가 따라온다. \(\varDelta u\)와 \(\varDelta x\)가 \(f\)에 나타나는 \(\varkappa\)차 도함수보다 더 높은 도함수를 포함하지 않는 한, (6)에 따라 여기서 \(B\)들은 기껏해야 \(u\)의 \((2\varkappa-1)\)차 도함수를 포함한다. 일반적으로 \(\psi\)에는 \(2\varkappa\)차 \NFolio{13}{246}도함수가 나타나므로\srcfn{1)}{\(f\)가 \(\varkappa\)차 도함수들에 관하여 비선형인 한 그러하다.}, 이로써 \(\varrho\)\emph{개의 제1적분이 존재한다}. 이들 사이에 비선형 종속관계가 있을 수 있다는 사실은 위의 \(f\)가 다시 보여 준다. 선형독립인 \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\)에는 선형독립인 관계 $
u''=\frac{d}{d x}u';\
u''\cdot u'=\frac12\frac{d}{d x}(u')^2;
$ 가 대응하지만, 제1적분 \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\) 사이에는 비선형 종속관계가 있다. 여기서는 \(\varDelta u,\varDelta x\)가 \(u\)의 도함수를 포함하지 않는 초등적인 경우를 다룬다\srcfn{2)}{그렇지 않으면 모든 \(\lambda\)에 대하여 \(u'^\lambda=\mathrm{const.}\)도 얻는다. 이는 \[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\] 에 대응한다.}.

\section*{§~4. 무한군의 경우 역정리.}

먼저 \(\varDelta x\)와 \(\varDelta u\)의 선형성을 가정해도 제한이 없음을 보이자. 여기서는 역정리를 쓰지 않고도, \(\G_{\infty\varrho}\)가 형식적으로 \(\varrho\)개, \emph{그리고 오직} \(\varrho\)개의 임의함수에 의존한다는 사실에서 이를 얻는다. 실제로 비선형인 경우에는 변환들을 합성할 때 최저차항들이 서로 더해지므로 임의함수의 수가 늘어남을 알 수 있다. 이를테면 \[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)
=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}\\
&\qquad+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots\qquad\left(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\right);
\end{aligned}
\] 이에 대응하여 \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\) 라고 하자. 이를 \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\) 와 합성하면 최저차항에 대하여 \[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\] 를 얻는다. 여기서 \(a\), \(b\)와 다른 어떤 계수가 영이 아니어서 \(\sigma>1\)에 대하여 항 $
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
$ 이 실제로 나타난다면, 이를 \emph{한} 함수의 미분계수나 그러한 미분계수의 \NFolio{13}{247}거듭제곱곱으로 쓸 수 없다. 따라서 가정에 어긋나게 임의함수의 수가 늘어난다. \(a\), \(b\)와 다른 모든 계수가 영이라면, 지수 \(\nu_1\ldots\nu_\varrho\)의 값에 따라 둘째 항이 첫째 항의 미분계수가 되어 실제로 선형성이 생기거나(예를 들어 \(\G_{\infty1}\)에서는 언제나 그러하다), 이 경우에도 임의함수의 수가 늘어난다. 그러므로 무한소변환들은 \(p(x)\)의 \emph{선형성} 때문에 선형 편미분방정식계를 만족한다. 또한 군의 성질이 성립하므로, 이들은 Lie의 정의에 따른 “무한소변환들의 무한군”을 이룬다(Grundlagen, §~10).

이제 \emph{역정리}는 유한군의 경우와 비슷하게 얻어진다. 종속관계 (16)이 성립하면 이를 \(p^{(\lambda)}(x)\)로 곱하고 더한 뒤 항등변형 (14)를 적용하여 $
\sum\psi_i\bd u_i=\Div\varGamma;
$ 를 얻는다. 여기서 §~3과 마찬가지로 \(\varDelta x\)와 \(\varDelta u\)가 정해지고, 이 무한소변환들에 대한 \(I\)의 불변성이 따라온다. 이 변환들은 실제로 \(\varrho\)개의 임의함수와 그 \(\sigma\)차까지의 도함수들에 선형으로 의존한다. 이 무한소변환들이 도함수 \(\frac{\p u}{\p x},\cdots\)를 포함하지 않을 때 반드시 군을 이룬다는 사실도 §~3에서와 같이 따라온다. 그렇지 않다면 합성에 의해 \emph{더 많은} 임의함수가 나타날 것이지만, 가정에 따르면 종속관계 (16)은 \(\varrho\)개뿐이기 때문이다. 따라서 이들은 “무한소변환들의 무한군”을 이룬다. 그러나 그러한 군은(Grundlagen, 정리 VII, 391쪽) 이로써 정의되는, Lie의 의미에서의 어떤 “유한변환들의 무한군 \(\G\)”의 가장 일반적인 무한소변환들로 이루어진다. 각 유한변환은 무한소변환들로부터 생성되며(Grundlagen, §~7)\srcfn{1)}{특히 이로부터 \(\G_{\infty\varrho}\)의 무한소변환 \(\varDelta x,\varDelta u\)로부터 생성된 군 \(\G\)가 다시 \(\G_{\infty\varrho}\)로 돌아온다는 것이 따라온다. 실제로 \(\G_{\infty\varrho}\)는 임의함수에 의존하면서 \(\varDelta x,\varDelta u\)와 다른 무한소변환들을 포함하지 않는다. 또한 매개변수에 의존하면서 이들과 독립인 변환들도 포함할 수 없다. 그렇다면 혼합군이 될 것이기 때문이다. 한편 위에서 본 바와 같이 무한소변환들이 유한변환들을 정한다.}, 따라서 다음 연립계를 적분하여 생긴다. \[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad t=0\text{일 때}\right),
\] 다만 여기서는 임의의 \(p(x)\)가 \NFolio{13}{248}\(t\)에도 의존한다고 가정해야 할 수 있다. 따라서 \(\G\)\emph{는 실제로} \(\varrho\)\emph{개의 임의함수에 의존한다}. 특히 \(p(x)\)를 \(t\)와 무관하다고 해도 충분하다면, 이 의존성은 임의함수 \(q(x)=t\cdot p(x)\)에 관하여 해석적이다\srcfn{1)}{언제나 이 후자의 경우가 성립하는가라는 문제는 Lie가 다른 형식으로 제기하였다(Grundlagen, §~7 및 §~13 끝).}. 도함수 \(\frac{\p u}{\p x},\cdots\)가 나타나는 경우에는 같은 결론을 내리기 전에 \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\)인 무한소변환들을 더해야 할 수도 있다.

Lie의 한 예(Grundlagen, §~7)에 이어, 명시적 공식들까지 나아갈 수 있는 꽤 일반적인 경우를 하나 더 들자. 이 공식들은 동시에 임의함수들의 도함수가 정확히 \(\sigma\)차까지 나타난다는 것을 보여 주므로 이 경우 역정리는 완전하다. 이는 \emph{모든} \(x\)의 변환과, 그로써 “유도된” \(u\)의 변환으로 이루어진 군에 대응하는 무한소변환군이다. 다시 말해 \(\varDelta u\), 따라서 \(u\)가 \(\varDelta x\)에 나타나는 임의함수들에만 의존하는 \(u\)의 변환이다. 또한 \(\varDelta u\)에는 도함수 \(\frac{\p u}{\p x},\cdots\)가 나타나지 않는다고 가정한다. 그러면 \[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\] 이다. 무한소변환 \(\varDelta x=p(x)\)는 임의의 \(g(y)\)를 갖는 모든 변환 \(x=y+g(y)\)를 생성한다. 특히 \(p(x)\)의 \(t\) 의존성을 정하여 일매개변수군 \srcnumdisplay[3.8em]{(18)}{x_i=y_i+t\cdot g_i(y),
} 을 생성할 수 있다. 이 군은 \(t=0\)일 때 항등변환이고 \(t=1\)일 때 구하는 \(x=y+g(y)\)가 된다. 실제로 (18)을 미분하면 \srcnumdisplay[3.8em]{(19)}{\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
} 를 얻는다. 여기서 \(p(x,t)\)는 (18)을 역으로 풀어 \(g(y)\)로부터 정해진다. 거꾸로 (19)에 보조조건 \(t=0\)일 때 \(x_i=y_i\)를 붙여 적분을 유일하게 정하면 (18)을 얻는다. (18)에 따라 \(\varDelta u\) 안의 \(x\)들을 적분상수 \(y\)와 \(t\)로 바꿀 수 있다. 이때 \(g(y)\)는 정확히 \(\sigma\)차 도함수까지 나타난다. 즉 $
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
$ 에서 \(\frac{\p y}{\p x}\)를 \(\frac{\p x}{\p y}\)로 \NFolio{13}{249}나타내고, 일반적으로 \(\frac{\p^\sigma p}{\p x^\sigma}\)를 $
\frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma}
$ 로 나타낸 값으로 바꾼다. 따라서 \(u\)를 정하기 위한 방정식계는 \[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right)
\qquad (u_i=v_i\ t=0\text{일 때})
\] 가 된다. 여기서는 \(t\)와 \(u\)만 변수이고 \(g(y),\ldots\)는 계수영역에 속한다. 따라서 적분하면 \[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\] 을 얻는다. 즉 \emph{임의함수들의 도함수에 정확히} \(\sigma\)\emph{차까지 의존하는} 변환들이다. (18)에 따라 \(g(y)=0\)이면 그 안에 항등변환이 포함된다. 또한 주어진 절차는 \emph{모든} 변환 \(x=y+g(y)\)를 낳고, 이로부터 유도된 \(u\)의 변환이 유일하게 정해지므로, 이 절차가 군 \(\G\)를 모두 소진한다. 따라서 군의 성질도 따라온다.

역정리로부터, 임의함수들이 \(u,\frac{\p u}{\p x},\cdots\)가 아니라 \(x\)에만 의존한다고 가정해도 제한이 없다는 사실도 부수적으로 따라온다. 후자의 경우라면 항등변형 (14), 따라서 (15)에는 \(p^{(\lambda)}\)들 외에도 \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\)가 나타날 것이다. 이제 \(p^{(\lambda)}\)들을 차례로 \(u,\frac{\p u}{\p x},\cdots\)의 0차, 1차, \(\ldots\) 형식으로 잡고 그 계수들을 \(x\)의 임의함수로 두면, 다시 종속관계 (16)을 단지 더 많이 얻는다. 그러나 위의 역정리에 따라 이들을 \(x\)에만 의존하는 임의함수들과 함께 묶으면 앞의 경우로 돌아간다. 마찬가지로 종속관계와, 이들과 독립인 발산관계가 동시에 나타나면 혼합군이 대응함을 보일 수 있다\srcfn{1)}{§~3에서와 마찬가지로, 역정리로부터 \(I\)뿐 아니라 발산식의 적분만큼 다른 모든 적분 \(I^*\)도 같은 \(\bd u\)를 갖는 무한군을 허용한다는 것이 여기서도 따라온다. 다만 \(\varDelta x\)와 \(\varDelta u\)에는 일반적으로 \(u\)의 도함수들이 나타난다. Einstein은 일반상대성이론에서 에너지법칙들을 더 간단히 쓰기 위해 그러한 적분 \(I^*\)를 도입하였다. 둘째 Klein 논문의 표기를 그대로 따라 이 \(I^*\)가 허용하는 무한소변환들을 제시하겠다. 적분 \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\)는 \emph{모든} \(w\)의 변환과, 그로써 유도되는 \(g_{\mu\nu}\)의 변환으로 이루어진 군을 허용한다. 이에 종속관계(Klein의 (30)) \[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}=0.
\] 가 대응한다. 이제 \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\)이며, 여기서 \(\mathfrak{K}^*=\mathfrak{K}+\Div\)이다. 따라서 \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\)이다. 여기서 \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\)는 각각 Lagrange 식을 뜻한다. 그러므로 위의 종속관계들은 \(\mathfrak{K}_{\mu\nu}^*\)에 대해서도 성립한다. 이를 \(p^\tau\)로 곱하고 더한 뒤 곱의 미분법칙을 역으로 적용하면 \[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0;
\] \[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\] 을 얻는다. 이를 Lie의 미분방정식 \(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\)과 비교하면 \[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right);
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma
\] 를 \(I^*\)가 허용하는 무한소변환들로 얻는다. 따라서 이 무한소변환들은 \(g^{\mu\nu}\)의 1차와 2차 도함수에 의존하며, 임의의 \(p\)를 1차 도함수까지 포함한다.}.

\section*{§~5. 관계를 이루는 각 성분의 불변성.}

변환들에 \(u\)의 도함수가 나타나지 않고 변환된 독립변수들이 \(u\)가 아니라 \(x\)에만 의존한다고 함으로써 군 \(\G\)를 통상 \NFolio{13}{250}고찰하는 가장 단순한 경우로 특수화하면, 공식들을 이루는 각 성분의 불변성을 추론할 수 있다. 먼저 잘 알려진 추론에 따라 $
\int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x;
$ 가 불변이고, 따라서 \(\delta\)가 임의의 변분을 뜻할 때 \(\sum\psi_i\delta u_i\)가 상대불변임을 얻는다\srcfn{1)}{즉 \(\sum\psi_i\delta u_i\)는 변환할 때 한 인자를 얻는데, 대수적 불변식론에서는 이것을 언제나 상대불변성이라 불러 왔다.}. 실제로 한편으로는 \[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y,
\] 이고, 다른 한편으로 경계에서 0이 되는 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)에 대하여 다음이 성립한다. \(\delta u,\delta\frac{\p u}{\p x},\cdots\)의 변환이 선형이고 동차이므로 이에 대응하는 \(\delta v,\delta\frac{\p v}{\p y},\cdots\)도 경계에서 0이 된다. \[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x;
\] \[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y,
\] 따라서 경계에서 0이 되는 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)에 대하여 \[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\] \[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\] 이다. 셋째 적분에서 \(y,v,\delta v\)를 \(x,u,\delta u\)로 나타내고 \NFolio{13}{251}이를 첫째 적분과 같게 두면, 경계에서는 0이 되지만 그 밖에서는 임의인 \(\delta u\)에 대하여 \[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\] 이라는 관계를 얻는다. 잘 알려진 바와 같이 여기서 임의의 \(\delta u\)에 대하여 피적분함수가 0이 됨이 따라온다. \emph{따라서} \(\delta u\)\emph{에 관하여 항등적으로 다음 관계가 성립한다}. \[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\] \emph{이 관계는} \(\sum\psi_i\delta u_i\)\emph{의 상대불변성, 따라서} $
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x
$ \emph{의 불변성을 말한다}\srcfn{1)}{\(y\)도 \(u\)에 의존하면 이 추론은 성립하지 않는다. 그때에는 \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\)가 \(\sum\frac{\p f}{\p y}\delta y\)라는 항들도 포함하여, 발산변형이 Lagrange 식들로 이어지지 않기 때문이다. \(u\)의 도함수들을 허용할 때도 마찬가지이다. 그러면 \(\delta v\)는 \(\delta u,\delta\frac{\p u}{\p x},\cdots\)의 선형결합이 되므로, 한 번 더 발산변형을 거친 뒤에야 항등식 \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\)을 얻고, 따라서 오른쪽에는 다시 Lagrange 식들이 나타나지 않는다.\par \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\)의 불변성만으로 발산관계의 존재를 추론할 수 있는가라는 문제는, 역정리에 따르면 동일한 \(\varDelta u,\varDelta x\)를 줄 필요는 없지만 동일한 \(\bd u\)를 주는 어떤 군에 대하여 \(I\)가 불변임을 그로부터 추론할 수 있는가라는 문제와 동치이다. 단일적분이고 \(f\)에 1차 도함수만 나타나는 특수한 경우에는 유한군에 관하여 Lagrange 식들의 불변성에서 제1적분의 존재를 추론할 수 있다(예: Engel, Gött. Nachr. 1916, 270쪽 참조).}.

이것을 유도된 발산관계와 종속관계에 적용하려면, 먼저 \(\varDelta u,\varDelta x\)로부터 유도된 \(\bd u\)가 실제로 변분 \(\delta u\)의 변환법칙을 만족함을 보여야 한다. 다만 \(\bd v\)에 나타나는 매개변수 또는 임의함수는 \(y,v\)에서의 닮은 무한소변환군에 맞게 정해야 한다. \(\frakT_q\)가 \(x,u\)를 \(y,v\)로 옮기는 변환이고 \(\frakT_p\)가 \(x,u\)에서의 무한소변환이라 하자. 그러면 \(y,v\)에서 이에 닮은 변환은 \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\)로 주어지며, 그 매개변수 또는 임의함수 \(r\)는 \NFolio{13}{252}\(p\)와 \(q\)로부터 정해진다. 공식으로 쓰면 \[
\frakT_p:\ \xi=x+\varDelta x(x,p);\qquad u^*=u+\varDelta u(x,u,p);
\] \[
\frakT_q:\ y=A(x,q);\qquad v=B(x,u,q);
\] \[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q);\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\] 여기서 \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\), 즉 \[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\] 를 얻는다. 이때 \(\frakT_q\)의 역변환에 따라 \(x\)를 \(y\)의 함수로 보고 무한소항들만 고려한다. 따라서 다음 항등식이 성립한다. \srcnumdisplay[3.8em]{(20)}{\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
} 여기서 \(\xi=x+\varDelta x\)를 \(\xi-\varDelta \xi\)로 바꾸면 \(\xi\)는 다시 \(x\)가 되고 \(\varDelta x\)는 0이 된다. 따라서 (20)의 첫째 공식에 따라 \(\eta\)도 다시 \(y=\eta-\varDelta\eta\)가 된다. 이 치환으로 \(\varDelta u(p)\)가 \(\bd u(p)\)로 바뀌므로 \(\varDelta v(r)\)도 \(\bd v(r)\)로 바뀌고, (20)의 둘째 공식은 \[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\] \[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\] 를 준다. \emph{따라서} \(\bd v\)\emph{가 매개변수 또는 임의함수} \(r\)\emph{에 의존한다고 가정하기만 하면 실제로 변분의 변환공식들이 성립한다}\srcfn{1)}{이 추론이 성립하려면 \(y\)가 \(u\)와 무관해야 한다는 것 등이 다시 드러난다. 한 예로 Klein이 제시한 \(\delta g^{\mu\nu}\)와 \(\delta q_\varrho\)를 들 수 있다. \(p\)에 벡터변환을 가하면 이들은 변분의 변환법칙을 만족한다.}.

특히 \(\sum\psi_i\bd u_i\)가 상대불변임이 따라온다. 따라서 발산관계들이 \(y,v\)에서도 성립하므로 (12)에 따라 \(\Div B\)도 상대불변이다. 나아가 (14)와 (13)에 따라 \(\Div\varGamma\)와, 종속관계들의 좌변을 \(p^{(\lambda)}\)들과 묶은 식도 상대불변이다. 변환된 공식들에서는 언제나 임의의 \(p(x)\), 또는 매개변수들을 \(r\)로 바꾸어야 한다. 여기서 \(\Div(B-\varGamma)\)의 상대불변성도 따라온다. \NFolio{13}{253}이는 항등적으로 0이 되지 않는 함수계 \(B-\varGamma\)의 발산식이지만, 그 발산 자체는 항등적으로 0이 된다.

일차원이고 유한군인 경우에는 \(\Div B\)의 상대불변성으로부터 제1적분의 불변성도 추론할 수 있다. (20)에 따라 무한소변환에 대응하는 매개변수변환은 선형이고 동차이다. 또한 모든 변환이 가역이므로 \(\eps\)들도 변환된 매개변수 \(\eps^*\)의 선형 동차함수이다. (20)에는 \(u\)의 도함수가 나타나지 않으므로 \(\psi=0\)으로 두어도 이 가역성은 확실히 유지된다. 식 \[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\] 에서 \(\eps^*\)의 계수들을 비교하면, \(\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)\)들도 \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\)들의 선형 동차함수가 된다. 따라서 $
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\ \text{또는}\ B^{(\lambda)}(x,u)=\mathrm{const.}
$ 이면 $
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\ \text{또는}\ B^{(\lambda)}(y,v)=\mathrm{const.}
$ 도 따라온다. \emph{따라서} \(\G_\varrho\)\emph{에 대응하는} \(\varrho\)\emph{개의 제1적분은 각각 이 군을 허용하며}, 그래서 이어지는 적분도 단순해진다. 이에 대한 가장 단순한 예는 \(f\)가 \(x\), 또는 한 \(u\)와 무관한 경우이며, 이는 각각 무한소변환 \(\varDelta x=\eps,\varDelta u=0\)과 \(\varDelta x=0,\varDelta u=\eps\)에 대응한다. 그러면 각각 \(\bd u=-\eps\frac{d u}{d x}\)와 \(\eps\)가 된다. \(B\)는 \(f\)와 \(\bd u\)로부터 미분과 유리결합을 거쳐 유도되므로, 역시 각각 \(x\)와 \(u\)에 무관하고 따라서 대응하는 군들을 허용한다\srcfn{1)}{\(\int(\sum\psi_i\delta u_i)d x\)의 불변성만으로 이미 제1적분들의 존재가 따라오는 경우, 이 제1적분들은 완전한 군 \(\G_\varrho\)를 허용하지 않는다. 예를 들어 \(\int(u''\delta u)d x\)는 무한소변환 \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\)을 허용한다. 그러나 \(\varDelta x=0,\varDelta u=x\eps_3\)에 대응하는 제1적분 \(u-u'x=\mathrm{const}\)는 \(u\)와 \(x\)를 모두 명시적으로 포함하므로 다른 두 무한소변환을 허용하지 않는다. 이 제1적분에 대응하는 \(f\)의 무한소변환들이 도함수들을 포함하는 것이다. 따라서 \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\)의 불변성이 \(I\)의 불변성보다 아무튼 더 적은 것을 준다는 사실을 알 수 있다. 이는 앞의 주에서 제기한 문제와 관련하여 덧붙일 점이다.}.

\section*{§~6. Hilbert의 한 주장.}

앞의 결과들로부터 끝으로 “일반상대성”과 고유한 에너지법칙의 실패 사이의 연관에 관한 Hilbert의 주장(첫째 Klein 논문, Göttinger Nachr. 1917, 답변 제1문단)을 일반화된 군론적 형태로 증명할 수 있다.

적분 \(I\)가 \NFolio{13}{254}\(\G_{\infty\varrho}\)를 허용하고, \(\G_\sigma\)는 임의함수들을 특수화하여 생기는 임의의 유한군, 즉 \(\G_{\infty\varrho}\)의 부분군이라고 하자. 그러면 무한군 \(\G_{\infty\varrho}\)에는 종속관계 (16)이, 유한군 \(\G_\sigma\)에는 발산관계 (13)이 대응한다. 거꾸로 어떤 발산관계들이 성립하면 한 유한군에 대한 \(I\)의 불변성이 따라오며, 그 군은 \(\bd u\)들이 \(\G_\sigma\)로부터 생기는 것들의 선형결합일 때 그리고 그때에만 \(\G_\sigma\)와 같다. 따라서 \(\G_\sigma\)에 대한 불변성은 (13)과 다른 발산관계들을 낳을 수 없다. 한편 (16)이 성립하면 \emph{임의의} \(p(x)\)에 대하여 \(\G_{\infty\varrho}\)의 무한소변환 \(\varDelta u,\varDelta x\)에 대한 \(I\)의 불변성이 따라온다. 특히 그로부터 특수화하여 얻는 \(\G_\sigma\)의 무한소변환들, 따라서 \(\G_\sigma\)에 대한 불변성도 이미 따라온다. 그러므로 발산관계 $
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
$ 는 종속관계 (16)의 귀결이어야 한다. 후자는 다음과 같이 쓸 수도 있다. $
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
$ 여기서 \(\chi^{(\lambda)}\)는 Lagrange 식들과 그 도함수들의 선형결합이다. \(\psi\)는 (13)과 (16) 양쪽에서 선형으로 들어가므로, 발산관계들은 특히 종속관계 (16)의 \emph{선형}결합이어야 한다. 따라서 $
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right);
$ 가 된다. 그러므로 \(B^{(\lambda)}\) 자체는 \(\chi\), 즉 Lagrange 식들과 그 도함수들의 선형결합, 그리고 발산이 항등적으로 0이 되는 함수들로 이루어진다. 후자의 예로 §~2 끝의 \(B-\varGamma\)가 있는데, 여기서는 \(\Div(B-\varGamma)=0\)이고 그 발산은 동시에 불변식의 성질을 갖는다. \(B^{(\lambda)}\)들을 말한 방식으로 Lagrange 식들과 그 도함수들로 구성할 수 있는 발산관계를 “비고유”, 나머지를 모두 “고유”라고 부르겠다.

거꾸로 발산관계들이 종속관계 (16)의 선형결합, 즉 “비고유”라면 \(\G_\sigma\)에 대한 불변성은 \(\G_{\infty\varrho}\)에 대한 불변성에서 따라온다. 따라서 \(\G_\sigma\)는 \(\G_{\infty\varrho}\)의 부분군이 된다. \emph{그러므로 유한군} \(\G_\sigma\)\emph{에 대응하는 발산관계들은,} \(\G_\sigma\)\emph{가} \(I\)\emph{를 불변으로 두는 어떤 무한군의 부분군일 때 그리고 그때에만 비고유이다}.

군들을 특수화하면 여기서 Hilbert의 원래 주장을 얻는다. “평행이동군”은 다음 유한군을 뜻한다고 하자. \[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\] 따라서 \[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\] 잘 알려진 바와 같이 평행이동군에 대한 불변성은 $
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
$ 에서 \(f\)에 \(x\)가 \NFolio{13}{255}명시적으로 나타나지 않음을 뜻한다. 이에 대응하는 \(n\)개의 발산관계 \[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\] 를 “에너지 관계”라고 부르자. 변분문제에 대응하는 \protect\Example{21}“보존법칙” \(\Div B^{(\lambda)}=0\)은 “에너지법칙”에, \(B^{(\lambda)}\)는 “에너지 성분”에 대응하기 때문이다. 그러면 다음이 성립한다. \(I\)\emph{가 평행이동군을 허용할 때, 에너지 관계들은} \(I\)\emph{가 평행이동군을 부분군으로 포함하는 한 무한군에 대하여 불변일 때 그리고 그때에만 비고유이다}\srcfn{1)}{고전역학의 에너지법칙과 옛 “상대성이론”의 에너지법칙(여기서는 \(\sum d x^2\)가 자기 자신으로 옮겨진다)은 무한군이 나타나지 않으므로 “고유”이다.}.

그러한 무한군의 한 예는 \emph{모든} \(x\)의 변환과 그로써 유도되는 \(u(x)\)의 변환으로 이루어진 군이다. 이때 유도된 변환에는 임의함수 \(p(x)\)의 \emph{도함수}들만 나타나며, \(p^{(i)}(x)=\eps_i\)로 특수화하면 평행이동군을 얻는다. 그러나 이것들과, \(I\)를 경계적분만큼 바꾸어 생기는 군들로 이미 가장 일반적인 모든 군을 얻는지는 미결로 남겨야 한다. 말한 종류의 유도된 변환들은, 예컨대 \(u\)에 “전미분형식”의 계수변환을 가하면 생긴다. 여기서 전미분형식이란 $
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
$ 처럼 \(d x\) 외에 고차 미분들도 포함하는 형식이다. \(p(x)\)가 1차 도함수로만 나타나는 더 특수한 유도변환들은 보통의 미분형식 \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\)의 계수변환들로 주어지며, 보통은 이것들만 고찰해 왔다.

말한 종류의 또 다른 군으로 다음을 들 수 있다. 로그항이 나타나므로 이것은 계수변환일 수 없다. \[
y=x+p(x);\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\] \[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\] \srcfntext{1)}{이 무한소변환들로부터 유한변환들을 역으로 계산하는 데에는 §~4 끝에서 제시한 방법을 쓴다.} 여기서 종속관계 (16)은 \[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\] 이 되고, 비고유 에너지 관계는 \[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\] \NFolio{13}{256}이 된다. 이 군의 가장 단순한 불변적분 하나는 \[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\] 이다. 가장 일반적인 \(I\)는 Lie의 미분방정식 (11) \[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\] 을 적분하여 정해진다. \(f\)가 \(u\)의 1차 도함수들에만 의존한다고 가정하고 \(\varDelta x\)와 \(\bd u\)의 값을 대입하면 이 방정식은 \[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}p''(x)=0
\] 으로 바뀐다. 이는 \(p(x),p'(x),p''(x)\)에 관한 항등식이다. 이 방정식계는 두 함수 \(u(x)\)만으로도 도함수를 실제로 포함하는 해 \[
f=(u_1'-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\] 를 갖는다. 여기서 \(\varPhi\)는 표시된 인수들의 임의함수이다.

Hilbert는 고유한 에너지법칙의 실패가 “일반상대성이론”의 특징이라는 형태로 자신의 주장을 진술한다. 이 주장이 문자 그대로 성립하려면 “일반상대성”이라는 명칭을 통상적인 것보다 넓게 이해하여, 앞에서 다룬 \(n\)개의 임의함수에 \NFolio{13}{257}의존하는 군들까지 포함해야 한다\srcfn{1)}{이로써 물리학에서 통용되는 “상대성”이라는 명칭을 “한 군에 관한 불변성”으로 바꾸어야 한다는 Klein의 논평이 옳다는 사실도 다시 확인된다. (Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. 제19권, 287쪽, 1910; phys. Zeitschrift에도 재수록.)}.

\PaperStart{14}{1919}{일변수 대수함수의 산술 이론과, 다른 이론들 및 수체론과의 관계}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 14. 일변수 대수함수의 산술 이론과, 다른 이론들 및 수체론과의 관계}\par
\vspace{1em}
괴팅겐의 에미 뇌터의 보고\par
\vspace{0.5em}
Jahresber. d. D.~Math.-Verein. 28 (1919), 182--203쪽
\end{center}

이 보고서는 대수함수에 관한 개별 이론들을 서로 이어 주는 고리를 마련하려는 뜻에서 생겼다. 동시에 산술이론에 대한 논의가 본질적으로 빠져 있는 Brill--Noether의 보고\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D.~Math. Verein. \textbf{3} (1894) [이하 Brill--Noether].}를 보완하는 글로 볼 수 있다\srcfn{2)}{Kronecker의 판별식 연구에 대한 논의는 예외이다. (J. f. M. 91.)}.

Brill--Noether 외에도 각 이론에 대해서는 다음 백과사전 논문들과 거기에 실린 문헌을 참고할 수 있다.

Riemann 이론: Wirtinger (II B 2), 1--19번;

Weierstrass 이론: Wirtinger (II B 2), 23, 32, 33, 34번;

Brill--Noether의 대수기하학적 이론: Wirtinger (II B 2), 21--31번; Berzolari (III C 4), 23--38번;

Dedekind--Weber 및 Hensel--Landsberg의 산술이론: Hensel (II C 5) [이하 Hensel]\srcfn{3)}{Dedekind--Weber에 관한 부분은 A.~Ostrowski가 썼다.};

더 일반적으로 대수적 원소의 산술이론: Landsberg (I C 5), 여러 변수 대수함수의 산술이론: Jung (II C 6).

수체론에 대해서는 Hilbert의 “Zahlbericht”\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D.~Math. Verein. \textbf{4} (1894/95).}와 Dirichlet--Dedekind의 Vorlesungen über Zahlentheorie [이하 Dedekind-Zahlentheorie]\srcfn{5)}{Braunschweig, Vieweg, 제4판, 1894.}를 참조하라.

\par\medskip\begin{center}\emph{목차.}\end{center}\par\smallskip
\begin{enumerate}
\item \Historic{14-1}{여러 이론의 기초.}
\item \Historic{14-2}{대수적 수와 대수함수의 평행성(켤레원소, 기저정리, 가군 개념).}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{대수적 수와 대수함수의 아이디얼론에서 나타나는 평행성과 차이.}
\item \Historic{14-4}{급수전개의 산술적 기초와 아이디얼론의 관계.}
\item \Historic{14-5}{대수함수의 산술이론과 기하학적 이론의 비교. 서로 다른 불변성 개념.}
\item \Historic{14-6}{비교의 계속. 특이점.}
\item \Historic{14-7}{잔여정리와 아이디얼론 정리들의 비교.}
\item \Historic{14-8}{대수함수와 대수적 수에서의 초월적 문제.}
\end{enumerate}

\par\medskip\textbf{\protect\HistoryTarget{14-1}1. 여러 이론의 기초.}
Riemann의 이론은 \emph{순전히 초월적}이며 \emph{존재정리}(Dirichlet 원리, Schwarz--Neumann \protect\Example{4}방법)에 바탕을 둔 유일한 이론이다. 여기서는 대수함수의 \emph{적분}이 일차적이고 대수함수 \protect\Example{92}자체가 이차적이다. Riemann 곡면 위의 함수는 영점과 극점으로 특징지어지는데, 이는 산술이론의 폴리곤(또는 인자)에 대응한다. 한편 Weierstrass도 함수 자체를 그 영점 및 극점과 함께 다룬다. 존재정리 외의 주된 문제는 주어진 극점들을 갖는 모든 함수를 세우는 것이며, 이는 제1종 및 제2종 적분을 통해 해결된다. 더 나아가 극점들을 지정한 뒤에도 들어가는 임의상수의 수를 묻는다. 이 마지막 문제에는 Riemann--Roch 정리가 답한다. 산술이론에서는 폴리곤류(또는 인자류)의 차원을 묻는 문제가, 대수기하학적 이론에서는 완전 선형계의 차원을 묻는 문제가 이에 대응하며, 여기서도 Riemann--Roch 정리가 답을 준다. 함수의 실제 구성은 산술이론에서는 기저정리로, 대수기하학적 이론에서는 잔여정리로 이루어진다. 특히 제1종 적분의 피적분함수의 영점들에는 산술이론의 미분류가 대응하고, 대수기하학적 이론의 특수점군 이론, 즉 \((n-3)\)차 수반곡선인 \(\varphi\)-곡선이 잘라 내는 점군들의 선형계가 대응한다.

Riemann 이론은 역사적으로 다른 이론들보다 앞섰지만 존재정리들의 엄밀한 증명은 뒤에 이루어졌다. 마찬가지로 훗날에도 그 초월적 도구로, 순수 대수적 또는 산술적 방법으로는 오늘날까지 접근할 수 없는 대수적 문제들을 해결하였다. 여기서는 무엇보다 특이대응에 관한 Hurwitz의 이론을 들어야 한다\srcfn{1)}{A.~Hurwitz, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. 28. (Brill--Noether 제10절 참조.)}.

대수적 \NFolio{14}{184}수체론의 초월적 문제들과의 유추는 마지막 절에서 논의한다.

나머지 이론들에서는 \emph{대수함수}가 일차적이고 적분이 이차적이다. \emph{Weierstrass 이론}은 거듭제곱급수 전개와 유수정리라는 초월적 기초 위에 서지만, 그 뒤에는 고려되는 모든 함수를 명시적으로 제시하면서 대수적으로 전개된다.

Hensel--Landsberg의 형태를 취한 \emph{산술이론}도 \emph{급수전개라는 초월적 기초}를 쓴다. 그러나 이 기초 위에서 각 점에 인자를 대응시킨 뒤에는 순수 산술적으로 진행하므로, Weierstrass와 Dedekind--Weber의 융합으로 볼 수 있다. 후자의 이론과 달리, 고려되는 모든 기저함수를 실제로 구성하는 방법도 함께 준다. 세부적으로는 특히 “분수” 인자를 도입함으로써 Dedekind--Weber 보다 여러 점에서 단순해진다. 최근 Hensel\srcfn{1)}{Mathematische Zeitschrift 4; 그의 보고도 이 기초에 바탕을 둔다.}은 수렴증명을 위한 우세급수법만 제외하고 급수전개 이론에 산술적 기초를 주었으며, 이로써 이 이론은 거의 순수 산술적이 되었다.

Brill--Noether의 \emph{대수기하학적 이론}은 한 가지의 “연속하는 점들”이라는 개념만을 전제로 한다. 이는 \emph{보통점}에서의 급수전개로 환원되고\srcfn{2)}{연속하는 “특이”점에 대해서는 Brill--Noether 제6절, 특히 10, 11번을 참조하라. 보통의 연속점은 이를테면 접선과 곡선의 교점 또는 고차 접촉점(분기점)이다.} Weierstrass의 원소 개념에 대응한다. 그 뒤에는 대수적 유리방법, 본질적으로 삼원 소거론의 방법을 써서 진행하며, 이 이론도 명시적 표현에까지 이른다.

Dedekind--Weber의 원래 \emph{순수 산술이론}\srcfn{3)}{J. f. M. 92 [이하 D.--W.].}은 그 정리들이 다시 존재증명의 성격을 띤다는 점에서 Riemann 이론과 가깝고, 방법의 완전한 순수성을 지킨다\srcfn{4)}{그 때문에 이후의 비교에서는 가끔만 나타나는 Hensel--Landsberg 이론보다 다른 이론들과 비교하기에 더 알맞다. 다만 Abel 적분과 그 역에 관한 이론은 연속성을 전제하는 한 D.--W.에서도, 대수이론의 후속 발전(M.~Noether, Ann. 37)에서도 다루어지지 않았다.}. 변수들이 단지 부정원의 역할만 하는 이 산술적 기초는 제2절에서 더 자세히 밝히듯 \emph{대수적 수}의 이론과 평행하게 진행된다\srcfn{1)}{Hensel에서는 Hensel--Landsberg 이론과 수론, 특히 \(p\)-진수론의 비교를 볼 수 있다.}. \NFolio{14}{185}이 기초는 점 개념을 산술적으로 도입할 수 있게 하며(Hensel 10a 참조), 그 결과 연속성에 대한 어떤 고찰도 없이 절대 Riemann 곡면의 개념을 세울 수 있게 한다. 이로써 이론은 형식적인 성격을 얻는다. 예를 들어 미분의 개념도 순전히 형식적으로 도입된다. 점 개념으로 얻은 기초 위에서는, 원소 개념을 제외하면 역시 초월적 도구를 쓰지 않는 대수기하학적 이론의 방법 및 개념과 가까운 친족관계를 밝힐 수 있다. 이를 뒤의 절들에서 수행하겠다.

\par\medskip\textbf{\protect\HistoryTarget{14-2}2. 대수적 수와 대수함수의 평행성. (켤레원소, 기저정리, 가군 개념).}
대수적 수체는 유리수체 \(R\) 위의 \(n\)차 체로 정의되고, 한 변수 대수함수체는 임의의 복소계수를 갖는 한 부정원 \(z\)의 모든 유리함수의 체 \(K(z)\) 위의 \(n\)차 체로 정의된다. 따라서 기초체의 특수한 성질을 완전히 도외시하는 모든 정리, 즉 기저, 노름, 대각합, 판별식에 관한 정리들은 두 체에 공통으로 성립한다\srcfn{2)}{D.--W., §~1, 2; Hensel 4번(주 5 포함).}. Dedekind--Weber에서는 이 개념들을 모두 켤레원소 없이 도입한다. 그러나 Steinitz가 Kronecker를 이어 보였듯, \emph{켤레체의 개념은 완전히 형식적으로 정의할 수 있다}.\srcfn{3)}{Steinitz, Algebraische Theorie der Körper. (J. f. M. 137, §~6, 8.)} 실제로 \(K\)가 임의의 체이고 \(\varphi(x)\)가 \(K\)에서 기약인 \(x\)의 다항식이면, \(\varphi(x)\)를 법으로 한 잉여류계는 체를 이룬다. \(x\)의 잉여류에 원소 \(j\)를 대응시키면, 동형대응 아래 다항식 \(f(x)\)가 대표하는 잉여류에는 원소 \(f(j)\)가 대응한다. \(\varphi(x)\)로 나누어지는 모든 다항식은 영류를 대표하므로 \(\varphi(j)\)는 영류에 대응한다. 따라서 \(j\)를 기호적으로 \(\varphi(x)=0\)의 영점으로 볼 수 있고, 이것이 대수체 \(K(j)\)를 생성한다. 이 절차를 반복하면 \(n\)개의 켤레체 \(K(j), K(j'),\ldots,K(j^{(n-1)})\)를 얻는다. 그러므로 특히 대수함수에서도 \emph{순수 산술이론을 벗어나지 않고} \emph{켤레원소}를 말할 수 있다.

두 기초체 \(R\)과 \(K(z)\)에는 모든 \emph{정수적} 원소의 계가 정의되어 \NFolio{14}{186}있다는 공통점이 있다. 각각 유리정수와 한 부정원의 다항함수이다. 이 정수적 원소들은 임의의 두 원소 \(a\)와 \(b\)가 \emph{최대공약수} \(d\)를 가지며 \(ma+nb\) 로 쓸 수 있다는 특징을 갖는다. 여기서 \(d,m,n\)도 각각 \(R\) 또는 \(K(z)\)의 정수적 원소이고, \(d\)는 이 형태로 나타낼 수 있는 절댓값이 가장 작은 수 또는 차수가 가장 낮은 다항식이다. 대수체 또는 확대체의 정수적 원소에 관한 정리들은 오직 이 성질에만 바탕을 두며, 이 성질은 유리정수 또는 한 부정원의 다항식에 대한 \emph{소인수분해의 유일성}을 낳는다. 최대공약수의 존재를 보이는 논증은 대수체의 정수적 원소들에 대한 \emph{기본계}, 즉 \emph{기저}의 존재도 준다. 실제로 \emph{정수적} 원소들로 이루어진 체의 기저들만 생각하면 그 판별식은 유리정수 또는 한 부정원의 다항식이 된다. 절댓값이 가장 작은 수 또는 차수가 가장 낮은 함수를 주는 모든 기저가 기본계를 이룬다.

더 일반적인 체까지 포함하여 기저 문제를 더 정확히 이해하려면 \emph{가군 개념}을 도입한다. 문헌에서 원소의 성질에 따라 서로 다르게 나타나는 정의들을 포괄하도록 다음처럼 정하겠다. \emph{기초정역 \(\mathfrak J\)에 관한 가군}이란, \emph{두 원소의 차가 다시 그 계에 속하고 한 원소와 \(\mathfrak J\)의 임의의 원소의 곱도 그 계에 속하는 원소계}를 말한다. \(\mathfrak J\)가 유리정수 전체이면 둘째 조건은 첫째 조건에서 따라온다\srcfn{1)}{가군 개념은 Dedekind에게서 비롯되었다. 그는 Zahlentheorie 제2판에서 수가군(\(\mathfrak J=\) 유리정수)을 처음 도입했으며, 정수계수 선형형식의 가군도 거기에 암묵적으로 포함되어 있다. Dedekind--Weber에서는 원소가 대수함수이고 \(\mathfrak J\)가 한 부정원의 모든 다항식으로 이루어진 “함수가군”이 나타난다. \(n\)개 부정원의 동차형식, 더 일반적으로 다항식의 가군은 Hilbert(Annalen 36)에게서 처음 나타난다. 여기서는 \(\mathfrak J\)가 모든 다항식으로 이루어지고 원소들 역시 다항식이므로 이 가군은 우리의 아이디얼 정의에 들어간다. Kronecker의 다항식 “가군계”는 추상적 정의가 아니라 기저에서 출발한다.}.

유한개의 원소로 이루어진 기저를 가져서 모든 원소를 \(\mathfrak J\)의 계수로 선형표현할 수 있는 가군을 \emph{유한}(유한생성) 가군이라 한다. 특히 일생성 가군은 \(c\cdot\alpha\) 꼴이며, 여기서 \(\alpha\)는 기저원소이고 \(c\)는 \(\mathfrak J\)의 모든 원소를 돈다. \emph{원소 자체가 \(\mathfrak J\)에 속하는 가군을 \(\mathfrak J\)의 아이디얼이라 한다.} 여기서 유한 아이디얼, 특히 일생성 아이디얼인 주아이디얼의 개념이 따라온다.

정수적 \NFolio{14}{187}원소와 아이디얼에 관한 모든 기저정리는 다음 정리에 바탕을 둔다.

\emph{\(M\)이 기초정역 \(\mathfrak J\)에 관한 가군이고, 그 원소들이 \(\mathfrak J\)의 계수를 갖는 \(n\)개 부정원의 선형형식들이라고 하자. \(\mathfrak J\)의 모든 아이디얼이 유한이면 \(M\)도 유한가군이다. 특히 \(\mathfrak J\)의 모든 아이디얼이 주아이디얼이면 \(M\)은 선형독립인 형식들로 이루어진 기저를 갖는다.}\srcfn{1)}{이 정리는 여러 계수영역 \(\mathfrak J\)에 대하여 문헌에 따로 나타난다. 유리정수에 대해서는 이를테면 Hilbert, Zahlbericht §~3, 4를, 여러 부정원의 다항식에 대해서는 Hilbert, Über die vollen Invariantensysteme, §~2 끝(Math. Ann. 42)을 참조하라.}

실제로 \(M\)의 원소들이 \(l(x)=a_1x_1+\cdots+a_nx_n\) 으로 주어지면, 계수 \(a_n\) 전체는 \(\mathfrak J\)의 한 아이디얼을 돈다. 가정에 따라 이는 \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\) 꼴이다. 따라서 \(M\)에 속하는 선형형식 $
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x)
$ 은 \((n-1)\)개의 부정원에만 의존한다. 이를 유한번 반복하면 명제가 따라온다. 매 단계에서 \(\varrho=1\)이면 기저는 각각 \(n,\ n-1\ldots1\)개의 부정원에 의존하는 \(n\)개의 형식으로 이루어지고, 따라서 영이 아닌 형식들은 선형독립이다.

이로부터 여러 경우의 기본계 정리를 다음과 같이 얻는다.

대수체가 정수적 대수원소 \(\delta\)를 기초체에 첨가하여 생기고, \(\mathfrak J\)가 기초체의 모든 정수적 원소로 이루어진다고 하자. 그러면 확대체의 모든 정수적 원소는 다음 표현을 갖는다(이를테면 Zahlbericht §~3 참조). \[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\] 여기서 \(a_i\)들은 \(\mathfrak J\)의 원소이고 \(\Delta(\delta)\)는 \(\delta\)의 판별식이다. 치환 $
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
$ 에 의해 모든 정수적 원소의 가군은 선형형식의 가군으로 바뀐다. 따라서 \(\mathfrak J\)의 모든 아이디얼이 유한인 모든 경우에 기본계가 존재한다. 같은 논증은 더 일반적으로 확대체의 정수적 원소 정역에 있는 모든 아이디얼이 유한임을 보여 준다. 특히 유리정수 또는 한 부정원의 다항식에서는 모든 아이디얼이 주아이디얼이다. 그러므로 대수적 수체 또는 한 변수 대수함수체의 차수가 \(n\)이면 그 기본계는 \NFolio{14}{188}\emph{정확히 \(n\)개의 원소}로 이루어진다. 또한 앞에서 본 바와 같이 이 체들의 모든 아이디얼이 유한이므로 상대체에도 기본계가 존재하며, 일반적으로 그 원소 수는 상대차수보다 많다\srcfn{1)}{\(\mathfrak J\)가 한 유한 대수적 수체의 정수환일 때 선형형식의 가군에 관한 Steinitz의 연구에 따르면, 상대차수가 \(\nu\)일 때 \(\nu+1\)개의 기저원소면 충분하다(Math. Ann. 71, §~4).}. 더 나아가 \(\mathfrak J\)가 여러 부정원의 모든 다항식으로 이루어진 영역일 때도 \(\mathfrak J\)의 모든 아이디얼은 유한이므로\srcfn{2)}{Hilbert의 가군 기저정리(Math. Ann. 36)에 따른다. 여기서 일관성을 위해 아이디얼이라 부른 다항식 가군은 보통 “형식가군” 또는 단순히 “가군”이라 한다. 그러한 가군 \(N\)이 유한이라는 Hilbert의 정리도 선형형식 정리로 환원할 수 있다. 실제로 \(f\)가 \(N\)에 속하는 \(\varrho+1\)개 부정원 \(\xi_1\ldots\xi_\varrho,\eta\)의 \(n\)차 다항식이고 항 \(\eta^n\)을 포함한다고 하자. 이는 선형변환으로 언제나 달성할 수 있다. 그러면 \(N\)의 모든 다항식은 \(f\)를 법으로 하여 \(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\) 꼴인 것과 합동이다. 따라서 \(\eta^{n-i}=x_i\)로 두면 선형형식의 가군을 이룬다. \emph{한} 부정원에 대해서는 명제가 성립하므로 귀납적으로 \(\varrho\)개 부정원의 영역에서 모든 아이디얼을 유한이라고 가정할 수 있다.}, 여러 변수 대수함수체에도 기본계가 존재한다. 이 경우에도 그 원소 수는 차수보다 많다.

\par\medskip\textbf{\protect\HistoryTarget{14-3}3. 대수적 수와 대수함수의 아이디얼론에서 나타나는 평행성과 차이.}
모든 아이디얼이 소아이디얼들의 거듭제곱곱으로 유일하게 표현된다는 아이디얼론의 기본정리는 대수적 수와 대수함수에 대하여 함께 증명할 수 있다. 유리정수 또는 한 부정원의 다항식에서는 모든 아이디얼이 주아이디얼이라는 성질만을 쓰면 된다\srcfn{3)}{Hurwitz: Über die Theorie der Ideale (Gött. Nachr. 1894)의 서론에 있는 논평을 참조하라. Weber의 Lehrbuch der Algebra에서는 Kronecker를 따라 함수식을 도입하여 두 체에 평행한 증명을 준다. [Kronecker 이론과 아이디얼론 사이의 연결은 “확장된 Gauss 정리”가 담당한다. Hurwitz, 앞의 글.]}. 증명의 핵심은 아이디얼 \(\frc\)가 아이디얼 \(\fra\)로 나누어진다는 것, 즉 \(\frc\)의 모든 원소가 \(\fra\)에 들어 있다는 것으로부터 곱표현 \(\frc=\fra\cdot\frb\)가 따라옴을 보이는 데 있다\srcfn{4)}{Dedekind(Zahlentheorie), 보유 XI, 정리 VII, §~177에서 특히 강조되어 있다. 554쪽의 주도 참조하라. 이 정리는 \emph{대수}체를 다룬다는 사실을 쓰며, 다항식의 아이디얼(가군)에는 더 이상 성립하지 않는다. 그 경우 곱 대신 최소공배수가 나타난다.}. Hurwitz의 증명은 “확장된 Gauss 정리”에 바탕을 둔다. 이 정리에 따르면 두 다항식 \(\varphi\)와 \(\psi\)의 곱의 모든 계수를 나누는 정수적 원소 \(\omega\)는 \NFolio{14}{189}\(\varphi\)와 \(\psi\)의 모든 계수의 곱도 나눈다. Dedekind의 증명은 이 정리와 동치인 가군정리에 바탕을 둔다\srcfn{1)}{Zahlentheorie, 보유 XI, 정리 VI, §~173. 두 정리의 동치성은 Dedekind가 지적하였다(Über die Begründung der Idealtheorie, Göttinger Nachr. 1895).}.

더 나아가 여가군의 개념(Hensel 12번)과 그로부터 분기아이디얼(기초아이디얼, 디퍼런트) \(\mathfrak z\)을 함께 정의할 수 있다. 그 노름은 체판별식 \(D\)가 된다. 또한 다음 기본정리가 성립한다. \emph{분기아이디얼은 모든 주아이디얼 \(F'(\delta)\)의 최대공약수이다}. 여기서 \(\delta\)는 체의 모든 정수적 원소를 돌고, \(F(\delta)=0\)은 그때마다 대응하는 기약방정식이다. 여기서 \emph{체판별식은 소아이디얼의 제곱으로 나누어지는 유리소수 또는 \(z\)의 일차인자만을, 그리고 그 모두를 포함한다}는 것이 따라온다. \(F'(\delta)\) 자체에 대해서는 \(F'(\delta)=\frf\cdot\mathfrak z\) 라는 표현을 얻고, 노름을 취하면 \(\Delta(\delta)=R^2\cdot D\) 를 얻는다. 여기서 \(\frf\)는 \(\delta\)로부터 생성되는 환(오더, 정역)의 도체이다. 즉 \(\frf\)는 임의의 정수적 원소와 곱했을 때 가군 \([1,\delta,\ldots\delta^{n-1}]\)로 나누어지는 모든 (정수적) 원소로 이루어진다. \(R^2=\operatorname{Norm}\frf\)는 기저 \(1,\delta\ldots\delta^{n-1}\)을 정수적 원소들의 기저로 옮기는 치환행렬식의 제곱이다\srcfn{2)}{Dedekind, Über die Diskriminante endlicher Körper (Abhandl. der Gött. Ges. d. Wissensch. 29, 1882). 거기서 대수적 수에 대하여 준 정의들은 대수함수로 곧바로 옮길 수 있고, 증명들도 거의 그대로 옮길 수 있다. D.--W.의 증명 배열은 이와 다르다. 아래를 보라. 인용한 정리들에 대해서는 Zahlbericht, §~31, 32도 참조하라. 거기서는 \(F'(\delta)\)를 정수 \(\delta\)의 “디퍼런트”라 부른다.}.

뒤의 전개에서 생기는 \emph{차이}는 기초체의 특수한 성질들 때문이다. 대수적 수의 경우에는 \emph{기초체의 원소들이 동시에 지수}라는 사실 때문에, \(e\)제곱으로 \(p\)를 나누는 소아이디얼 \(\frp\)의 \((e-1)\)제곱보다 높은 거듭제곱이 분기아이디얼을 나눌 수 있다. 이는 \(e\)가 \(p\)로 나누어질 때 일어난다. 그 결과 관성체와 분기체라는 더 나아간 개념들\srcfn{3)}{Zahlbericht, §~39--45 참조.}이 생기지만, 대수함수 이론에는 그 유사물이 없다. 무엇보다 대수함수에서는 기초체에 \emph{상수가 무한히 많이 존재}하므로 아이디얼류의 수가 유한하다는 성질이 사라지고, 이에 따라 유수의 결정과 관련된 모든 문제도 사라진다. 다만 어떤 의미에서는 모든 (초월적) 소형식의 영역\srcfn{1)}{Klein, Zur Theorie der Abelschen Funktionen (Ann. 36, 1890).}을 \NFolio{14}{190}유체의 초월적 유사물로 볼 수 있다. 여기서는 각 점이 하나의 형식, 즉 한 주아이디얼로 생성되기 때문이다.

반대로 기초체 \(K(z)\)에 \emph{상수가 무한히 많이 존재}한다는 사실은 대수함수에서 대수적 수에는 유사물이 없는 정리와 문제를 낳는다. 먼저 증명의 배열이 어느 정도 단순해진다. 예를 들어 D.--W.가 아이디얼의 소아이디얼 분해 유일성을 증명할 때, 각 선형형식 \((z-c)\)가 모든 상수라는 무한히 많은 잉여류를 갖는다는 사실을 이용하여 “확장된 Gauss 정리”나 그와 동치인 정리를 피할 수 있다. 반면 한 소수를 법으로 한 잉여류의 수는 유한하다\srcfn{2)}{D.--W. §~9. 212, 213쪽의 주를 참조하라.}.

실제로 새로운 결과를 낳는 것은 다음 사실이다. 계수가 \(z\)의 다항식인 모든 다항식은 \((z-c)\)를 법으로 일차인자들로 분해된다. 정수계수 다항식을 \(p\)를 법으로 볼 때에는 성립하지 않는 성질이다. 이 사실은 모든 상수 대신 모든 대수적 수만을 취해도 여전히 성립한다\srcfn{3)}{이 경우에도 이론 전체가 유지된다는 점을 D.--W.가 서론에서 지적한다.}. 여기서 \emph{모든 소아이디얼은 일차 아이디얼}이라는 것이 따라오고\srcfn{4)}{D.--W., §~9, 7번.}, 더 나아가 \emph{체판별식 \(D\)는 모든 판별식 \(\Delta(\delta)\)의 교집합}이 된다. 여기서 \(\delta\)는 모든 정수적 원소를 돈다\srcfn{5)}{D.--W., 224쪽.}. 두 사실 모두 대수적 수의 경우와 대조된다. 그 뒤에는 다시 분기아이디얼이 모든 주아이디얼 \(F'(\delta)\)의 교집합임이 따라온다.

또 다른 차이는, 대수적 수에서는 \emph{유리수}의 기초체 \(R\)가 \emph{절대적으로 특별한} 것, 즉 그 체에 포함된 \emph{소체}(단위원으로 생성되는 체)인 반면, \emph{기초체 \(K(z)\)}는 \emph{상대적인} 것이라는 데서 생긴다. 상수가 아닌 임의의 함수 \(\xi\)를 독립\emph{변수}로 택할 수 있으며, 그러면 원래 체는 \(K(\xi)\) 위의 대수체가 된다. 모든 소아이디얼 \(\frp\)가 일차 아이디얼이라는 정리, 즉 모든 함수가 \(\frp\)를 법으로 한 상수와 합동이라는 정리를 임의의 함수를 독립변수로 택할 수 있다는 사실과 결합하면, 대수적 수의 경우를 넘어서는 가장 중요한 개념인 \emph{점 개념}을 순수 산술적 형태로 얻는다(Hensel 10a 참조). \emph{각 점은 함수체와 동형인 한 상수체로 표현된다}\srcfn{1)}{잘 알려져 있듯 두 체가 “동형”이라는 것은 합, 차, 곱, 몫도 대응하도록 일대일로 서로 대응시킬 수 있다는 뜻이다.}. 이렇게 정의한 모든 점이 “절대 Riemann 곡면”을 이룬다. 이 점 정의는 체에만 의존하고 특정 변수에는 의존하지 않는다. 다만 존재증명에서는 어떤 함수 하나를 독립변수 \(z\)로 특별히 택한다. 각 함수에 \(\frp\)를 \NFolio{14}{191}법으로 한 상수 잉여를 대응시키면 소아이디얼 \(\frp\)가 점 \(P\)를 생성한다. 특히 \(\frp\)로 나누어지는 함수들은 \(P\)에서 0이 되고, 그 역도 성립한다. \(\frp\)가 \(z\)에 관한 모든 소아이디얼을 돌면 \(z\)가 유한인 모든 점을 얻는다. 나머지 점들은 독립변수 \(\zeta=\frac{1}{z}\)를 도입하여 얻으며, 주아이디얼 \(\zeta\)를 나누는 소아이디얼들에 대응한다. 당연히 점 개념에 이어지는 폴리곤, 폴리곤류, 폴리곤류의 차원 등의 개념도 대수적 수에는 유사물이 없다.

독립변수를 자유롭게 택할 수 있다는 사실은 분해 \(F'(\vartheta)=\frf\cdot\mathfrak z\)에 또 다른 해석도 준다. \(\vartheta\)를 독립변수로 보면, \(\vartheta\)로 생성되는 환은 \(z\)와 \(\vartheta\)에 관하여 대칭적으로 정의되었으므로, 이에 대응하여 \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\) 를 얻는다. 그리고 \(\frf\)는 두 주아이디얼 \(\frac{\p F}{\p z}\)와 \(\frac{\p F}{\p\vartheta}\)의 최대공약수가 된다. 즉 \emph{도체 \(\frf\)는 동시에 \(\vartheta,z\)에 관한 “이중점 아이디얼”이다}\srcfn{2)}{D.--W., 263쪽.}.

\par\medskip\textbf{\protect\HistoryTarget{14-4}4. 급수전개의 산술적 기초와 아이디얼론의 관계.} Hensel--Landsberg에서는 급수전개라는 초월적 도구와 함수론에서 가져온 점 개념이 아이디얼론을 대신한다. 최근 Hensel이 대수적 수와 대수함수의 급수전개에 부여한 산술적 기초\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (Math. Zeitschr. 2, 1918), 그리고 Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (Math. Zeitschr. 4, 1919). 더 자세한 서술은 Hensel 44번 이하를 참조하라.}는 따라서 아이디얼론과 동등한 것으로 볼 수 있다. 실제로 이 산술적 기초는 각 소아이디얼마다 그 소아이디얼이 주아이디얼이 되는 한 초월적 확대체로 넘어가서 통상적인 분해정리들이 성립하게 하는 데 귀착된다. 이 고찰은 한 소수 \(p\), 또는 일차함수 \(z-a\)를 나누는 모든 소아이디얼에 대하여 \NFolio{14}{192}수행하면 충분하다.

먼저 \(z-a\), 또는 \(p\)의 정수 거듭제곱에 따른 모든 급수전개로 이루어지고 음의 거듭제곱은 매번 많아야 유한개만 허용하는 초월적 확대체(\(p\)-진수)를 도입한다. 이 체에서 대수적 수체 또는 함수체를 정의하는 기약방정식은 \(\varrho\)개의 기약인자의 곱으로 분해되며, 이는 \(p\) 또는 \(z-a\)가 \(\varrho\)개의 “으뜸” 아이디얼 \(\mathfrak q_1,\ldots\mathfrak q_\varrho\)의 곱으로 분해되는 데 대응한다. 각 으뜸아이디얼을 다시 소아이디얼의 거듭제곱 \(\mathfrak q_i=\frp_i^{\,l_i}\) 으로 나타내는 데에는, Hensel의 방법에서 초월적 확대체 위의 또 다른 대수체를 도입하는 것이 대응한다. 대수함수의 경우 이 체는 순수방정식으로 정의할 수 있고, 대수적 수의 경우에는 더 일반적으로 대수적으로 풀 수 있는 방정식으로 정의할 수 있다. 대수함수에서의 단순화는 이 경우 관성체와 분기체가 나타나지 않는다는 사실에 기인한다(제3절 참조).

이 연구들에서 나타나는, 소원소 \(\pi\)\srcfn{1)}{Neue Begründung \(\ldots\), 식 (11).}에 관한 “종결급수”(아직 초월적인 수렴증명을 요구하지 않는다) \[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\] 에서 \(c_0\ldots c_{\sigma-1}\)는 상수이고 \(v_\sigma\)는 체의 정수적 원소인데, 이와 정확히 대응하는 식을 D.--W.에서도 볼 수 있다\srcfn{2)}{D.--W., 231쪽 및 §~15.}. 거기서는 아이디얼론으로부터 이를 유도하며, 이 식이 한 점에서 함수가 영이 되는 차수 또는 무한대가 되는 차수를 정의하는 기초를 준다.

\par\medskip\textbf{\protect\HistoryTarget{14-5}5. 대수함수의 산술이론과 기하학적 이론의 비교. 서로 다른 불변성 개념.} “불변”이라는 것은 \emph{오직 체 자체로 특징지어지는} 모든 개념을 말한다. 산술이론에서는 일반적으로 정의부터 체의 \emph{모든} 원소에 관하여 진술되고 어떤 기저나 특별히 선택한 변수에 관하여 진술되지 않으므로, 이 불변성이 이미 정의에 들어 있다. 앞에서 제시한 점 개념이 그 예이다. 반면 다른 이론들은 특정한 변수나 기저에서 출발하여 그 뒤에 그 개념이 이 선택과 무관함을 보인다. 여기서 불변성은 \emph{쌍유리변환에 대한 불변성}이 된다.

실제로 한편으로 체가 \(K(z)\)에 대수원소 \(s\)를 첨가하여 생기고, 다른 한편으로 \(K(\zeta)\)에 \(\sigma\)를 첨가하여 생긴다고 하자. 여기서 \(f(z,s)=0\)과 \(F(\zeta,\sigma)=0\)은 \NFolio{14}{193}각각 \(s\)와 \(\sigma\)의 기약방정식이다. 더 일반적으로는 \(K(\eta)\)에 유한개의 원소를 첨가하고 대응하는 기약방정식들을 \(g(\eta,\tau_1)=0; g_2(\eta\tau_1\tau_2)=0\ldots\) 로 둘 수도 있다. 그러면 정의에 따라 모든 원소는 \(z\)와 \(s\)로도, \(\zeta\)와 \(\sigma\)로도, 또 \(\eta,\tau_1,\tau_2\ldots\)로도 유리적으로 표현된다. 특히 \(z\)와 \(s\)는 \(\zeta\)와 \(\sigma\)로 유리적으로 표현되고 그 역도 성립한다. 마찬가지로 \(z\)와 \(s\)는 \(\eta,\tau_1,\tau_2\ldots\)로 유리적으로 표현되고 그 역도 성립한다. 따라서 평면곡선 \(f(z,s)=0\)은 “쌍유리변환”으로 평면곡선 \(F(\zeta,\sigma)=0\)으로 옮겨지며, 또는 변수 \(\eta,\tau_1,\tau_2\ldots\)의 공간에서 \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\)으로 정의되는 곡선으로 옮겨진다. 불변성은 특정 곡선에 대하여 진술한 정의가 그 곡선에서 쌍유리변환으로 생기는 모든 곡선, 즉 임의 차원의 공간에 있는 모든 곡선에 대하여 유지된다는 방식으로 나타난다. 이들은 Riemann의 의미에서 한 “류”를 이룬다. 여기서 “점”은 \(f(a,b)=0\)을 만족하는 서로 결부된 값의 계 \(z=a,s=b\)로 정의된다. 이 점은 쌍유리변환으로 일반적으로 다시 \(F(\zeta,\sigma)=0\) 위의 \emph{하나의} 결부된 값의 계 \(\alpha,\beta\)로 옮겨진다. 그러나 \(a,b\)가 “특이”점인 특별한 경우에는 \(F(\zeta,\sigma)=0\) 위의 여러 “점”에 대응할 수 있다. 또한 \(f(z,s)=0\)의 한 “특이”점이 유한개의 단순점, 즉 서로 떨어져 있거나 이웃한 점들에 대응하는 곡선을 언제나 줄 수 있다. 이것이 특이점 해소이다\srcfn{1)}{\hypertarget{de-noeth-p14-repeat-note}{}예를 들어 Brill--Noether 제6절을 참조하라. “특이”점에 관한 자세한 내용은 다음 절에 있다.}. 마찬가지로 점군은 다시 점군으로 옮겨진다. 적절한 변환에서 특이점에 대응하는 단순점들의 수만큼 그 특이점을 세면 점의 수는 불변이다. 모든 곡선은 “보통 다중”점들만 갖는 곡선으로 쌍유리변환할 수 있으므로\hyperlink{de-noeth-p14-repeat-note}{\textsuperscript{1)}}, 기하학적 이론은 그러한 특별한 곡선들에 대해서만 개념들을 전개한 뒤, 가장 일반적인 특이점들을 낳는 변환까지 포함한 모든 쌍유리변환에 대하여 불변임을 보인다.

특히 초타원인 경우를 제외하면 이 “류”에서 특별한 곡선으로 \((p-1)\)차원 공간의 이른바 “\(\varphi\)들의 정규곡선”을 도입할 수 있다. 이 곡선은 특이점을 갖지 않는다. 여기서 \(\varphi\)들은 동차화한 \(f(z,s)=0\)에 대한 \(p\)개의 “수반 \((n-3)\)차 곡선”이다. \(f(z,s)=0\)을 \(F(\zeta,\sigma)=0\)으로 옮기는 \NFolio{14}{194}쌍유리변환에는 \(\varphi\)들의 선형변환이 대응하므로, 여기서는 사영적 의미의 불변성을 다루게 된다. 체의 모든 함수를 \(\varphi\)들의 유리함수로 표현하는 것을 기하학적 이론에서는 “불변표현”이라 한다\srcfn{1)}{예를 들어 Brill--Noether 제8절을 참조하라. 여러 변수 대수함수에서는 불변성을 선형변환에 대한 불변성으로 환원할 수 있는가라는 문제가 다루어지지 않았다.}.

따라서 \(\varphi\)들의 \emph{선형계}, 또는 이들이 잘라 내는 “특수점군”의 선형계는 모든 쌍유리변환 아래 자기 자신으로 옮겨지며, 오직 체로만 특징지어진다. 이는 산술이론의 미분류에 대응한다. 산술이론에서는 다시 체의 \emph{모든} 함수를 독립변수로 보았을 때의 성질들로 정의하기 때문에 불변성이 정의에 직접 나타난다.

\par\medskip\textbf{\protect\HistoryTarget{14-6}6. 비교의 계속. 특이점.} 점 개념을 서로 다르게 이해한다는 사실과 관련하여, 대수기하학적 이론에서 특별한 어려움을 일으키는 곡선의 “특이점”은 산술이론의 기초에는 전혀 나타나지 않는다. 따라서 기하학적 이론에서 이론을 세우는 데 필요한 “수반함수”도 산술이론의 구성에는 필요하지 않고, 더 높은 특수 부분에만 속한다. 반대로 기하학적 이론의 기초에는 분기점이 나타나지 않는다. 실제로 Aronhold 정규형으로 적분을 표현할 때에도 분기점은 사라진다(Hensel 27번, 식 80).

제5절에서 준 특이점의 정의는 다음과 같이 쓸 수 있다. \(f(z,s)=0\), 또는 더 높은 차원 공간의 한 곡선이 \(z=a,s=b\), 또는 \(z=a; s_i=b_i\)에서 \emph{특이점을 갖는다는 것은, 이 값의 계를 절대 Riemann 곡면의 둘 이상의 점}(산술적 의미의 점)\emph{이 취하거나, 하나 이상의 점이 더 높은 차수로 취한다는 뜻이다.} 후자의 경우에는 \(z\)의 분기폴리곤에도 \(s\)의 분기폴리곤에도 속하는 한 점을 다룬다. 이는 기하학적 이론의 “연속하는 점들”에 대응하며, 그 점은 \(f(z,s)=0\), 또는 더 높은 차원 공간의 곡선의 고차 첨점이 된다.

가정에 따라 체의 임의의 함수 \(\eta\)는 \(z\)와 \(s\)로 유리적으로 표현된다. 그러므로 동형성 때문에, \(z=a,s=b\)가 되는 절대 Riemann 곡면의 각 점은, \(z\)와 \(s\)로 나타낸 각 함수 \(\eta\)에 \(z=a,s=b\)에서의 값을 대응시킴으로써 생긴다. 그 점이 \emph{특이}하려면, \(z=a,s=b\)에서 여러 값을 취하거나 어떤 값의 계를 여러 번 \NFolio{14}{195}취하는 함수 \(\eta\)가 적어도 \emph{하나} 있어야 한다. \(z\)와 \(s\)에 의한 유리표현 때문에 이는 그 표현의 \emph{분자와 분모가} \(z=a,s=b\)\emph{에서 동시에 0이 될 때}에만 가능하다. 여기서 \emph{위 정의는, \(z=a,s=b\)에서 \(f\), \(\frac{\p f}{\p z}\), \(\frac{\p f}{\p s}\)가 모두 0이 된다는 통상적인 정의와 동일하다}는 것이 따라온다. 실제로 이 경우 \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) 는 말한 종류의 함수로서 \(z=a,s=b\)에서 여러 값을 갖는다. 반대의 경우에는 어떤 함수가 \(0/0\) 꼴이 되더라도 오직 한 값만을 취한다.

산술적 점 개념에서는 어떤 \emph{한} 함수에 서로 다른 값의 계가 대응하기만 해도 두 점을 서로 다르다고 보기 때문에 특이점이 나타날 수 없다. 산술적 점 개념의 기초가 되는 아이디얼론에서도, 체의 정수적 원소 \emph{전체}를 언제나 동시에 고려하기 때문에 특이점 개념이 나타나지 않는다. 실제로 \(\delta\)가 \(z\)에 대하여 정수적인 \(F(z,\delta)=0\)의 유한영역 특이점들은 모두, 둘째 정의와 제3절 끝에 따라 “이중점 아이디얼” \(\frf\)로 생성된다. 한편 기본정리에 따라 분기아이디얼 \(\mathfrak z\)는 모든 주아이디얼 \(F'(\delta)\)의 최대공약수이다. 따라서 각 소아이디얼 \(\frp\)에 대하여 대응하는 \(\frf\)가 \(\frp\)로 나누어지지 않도록 \(\delta\)를 택할 수 있다. 또 \(\frf\)는 \(F'(\delta)\)와 \(F'(z)\)의 최대공약수이므로, 두 주아이디얼 \(F'(\delta)\)와 \(F'(z)\) 가운데 적어도 하나는 \(\frp\)로 나누어지지 않는다. 그러므로 \emph{모든 \(F'(\delta)\)와 \(F'(z)\)가 동시에 0이 되는 값의 계는 없다}. 따라서 값의 계 \(z=a,\delta_i=b_i\)는 절대 Riemann 곡면의 \emph{한} 점에서만 취해진다. 즉 무한차원 공간의 곡선으로 해석할 수 있는 \emph{체의 모든 정수적 대수함수 전체는 유한영역에서 특이점을 갖지 않는다}. 아이디얼론에서는 유한값만을 다룬다.

모든 정수적 원소의 기저함수 \(\omega_1\ldots\omega_n\) 역시 유한영역에서 특이점을 갖지 않는다. 앞에서 본 바와 같이 모든 \emph{정수적} 함수와 동형으로 대응하는 상수계만으로도 산술적 의미의 각 점은 이미 \emph{유일하게} 정해진다. 따라서 임의의 \emph{정수적} 함수 \(s_i\)들로 정의되는 “공간곡선”이 \(s_i=\alpha_i\)에서 유한영역의 특이점을 갖는다면, \(s_i=\alpha_i\)에서 여러 값의 계를 취하는 \emph{정수적} 함수 \(\eta\)가 적어도 \emph{하나} 있어야 한다. 이제 \(\omega_1\ldots\omega_n\)이 모든 정수적 원소의 기저이면 \(\delta=a_1\omega_1\ldots+a_n\omega_n\) 이고 \(a_i\)들이 \emph{정수적} 유리함수이므로, \(\omega\)의 각 \NFolio{14}{196}값의 계에는 \(\delta\)의 값의 계 \emph{하나}만이 대응한다. 따라서 \(\omega_1\ldots\omega_n\)이 정의하는 공간곡선은 유한영역에 특이점을 가질 수 없다. 또한 \emph{\(z\)가 유한인 절대 Riemann 곡면의 각 점은 \(\omega\)들과 동형으로 대응하는 상수계 하나만으로 이미 유일하게 정의된다. 기저함수들은 바로 \(s_i=\alpha_i\)에서 여러 값을 갖게 되는 함수 \(\eta\)들이다.} 그러므로 예컨대 기저 \(1,\delta\ldots\delta^{n-1}\) 대신 정수적 원소들의 기저를 도입하면 특이점의 어려움을 피할 수 있다.

기하학적 이론에서는 절대 Riemann 곡면의 모든 점을 유일하게 생성하는 문제, 더 일반적으로 주어진 점들에서 극을 갖는 모든 함수를 구성하는 문제를 수반형식과 그 몫을 통해 해결한다. 형식 \(\psi\)가 수반이라는 것은 기초곡선 \(f(z,s)=0\)의 각 \(i\)중점에서 \(\psi=0\)이 적어도 \((i-1)\)중점을 갖는다는 뜻이다. 고차 특이점은 먼저 보통 다중점들로 해소해야 한다. \emph{\(f(z,s)=0\)의 한 특이점에서 가장 일반적인 함수 \(\eta=\frac{\psi}{\chi}\)의 분자와 분모가 모두 0이 되어야 한다}는 사실은 위에서 보았다. 그것들이 수반이어야 함은 전역적으로 유한인 미분들을 고찰하면 드러난다. 거꾸로 수반조건들이 가장 일반적인 함수를 구성하는 데 충분하다는 것은 뒤에서 더 자세히 다룰 “잔여정리”가 보여 준다. 따라서 수반함수들은 산술이론의 기저함수들을 대신한다.

모든 특이점이 유한영역에 놓인다고 가정하자. 이는 변환으로 언제나 달성할 수 있다. 그러면 산술적으로 한 \emph{수반형식}에는 체에서 \emph{“이중점 아이디얼” \(\frf\)로 나누어지는 함수의 분자}가 대응한다. 이로부터 형식적으로 \emph{기저원소 \(\omega_1\ldots\omega_n\)을 수반형식의 몫으로 나타내는 표현}과, 그 결과 \emph{서로 다른 표현방식들의 관계}를 다음처럼 얻는다.

\(R(z)\)가 기저 \(1,\delta\ldots\delta^{n-1}\)을 기저 \(\omega_1\ldots\omega_n\)으로 옮기는 치환행렬식이라 하자. 거꾸로 각 \(\omega\)는 \(z\)와 \(\delta\)의 다항함수를 \(R(z)\)로 나눈 몫으로 표현된다: \(\omega_i=\frac{G_i(z,\delta)}{R(z)}\). 따라서 \(R(z)\omega_i\)는 \(\delta\)로 생성되는 환에 속하므로, 도체의 정의에 따라 \(R(z)\)는 \(\frf\)로 나누어져야 한다. \((R(z))^2=\operatorname{Norm}\frf\)에서는 \((R(z))^2\)에 대해서만 이 나누어짐이 따라온다. 한편 \(\omega_i\)는 정수적 함수이므로 유한한 모든 \(z\)에서 유한하게 남는다. 따라서 분자함수 \(G_i(z,\delta)\)도 \(\frf\)로 나누어져야 한다. 즉 \emph{모든 \(\omega_i\)의 분자와 \NFolio{14}{197}분모는 수반이다.} \(\omega\)들의 이 표현으로부터 체의 모든 함수를 수반형식의 몫으로 나타내는 표현이 따라온다.

앞의 결과에 따르면 \emph{기하학적 이론}은 \emph{한 원소 \(\delta\)로 생성되는 환}(오더)\emph{의 이론}으로 특징지을 수 있다. 이는 \emph{모든} 정수적 원소를 동시에 고찰하는 산술이론과 대조된다. 따라서 환의 도체, 즉 특이점들이 결정적인 역할을 한다는 것이 분명하다. 환(오더)의 산술이론과 기하학적 이론 사이에는 더 많은 유추가 있다. 예를 들어 기하학적 이론은 수반곡선과의 교차에서 특이점으로 들어가는 교점들을 어디에서도 세지 않고, 그와 다른 점군들만을 고찰한다. 이에 대응하여 Dedekind\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers (Braunschweig 기념논문집, 1877), §~3--5. 이 절들에서 대수적 수에 관하여 진술한 정리들은 한 변수 대수함수에도 문자 그대로 성립한다.}는 도체아이디얼 \(\frf\)와 서로소인 환의 아이디얼들만을 고찰하고, 이 범위의 아이디얼에 대하여 소아이디얼 분해의 유일성을 포함한 모든 나누어짐의 법칙을 세운다.

기하학적 이론의 기초가 되는 “대수함수의 기본정리”\srcfn{2)}{M.~Noether, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. 6 (1873).}, 또는 적어도 그 직접적인 한 귀결도 어떤 의미에서는 환의 산술이론에서 유사물을 갖는다. 이 정리는 \[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\] 로 표현할 수 있기 위한 조건들을 제시한다. 여기서 나타나는 모든 양은 \(s,z\)의 다항식이며, 더 일반적으로 \(x_1x_2x_3\)의 정수적 동차형식이다. 이 조건들에서\srcfn{3)}{Brill--Noether, 55번.}, \(f(z,s)=0\)을 이용할 때 몫 \(\frac{\psi}{\varphi}\)가 \(f\)에 수반이면 언제나 한 다항함수 \(B(z,s)\)와 같아진다는 것이 따라온다. 이에 대응하는 것은 이 모든 비교의 기초가 되는 제3절의 정리, 즉 \(\delta\)로 생성되는 환의 도체 \(\frf\)가 \(f(z,\delta)=0\)의 이중점 아이디얼과 같다는 정리이다. 실제로 도체의 정의에 따라 \(\frf\)로 나누어지는 모든 정수적 대수원소는 환에 속하므로 \(z\)와 \(\delta\)의 다항식으로 표현된다. 반면 방금 말한 정리는 그러한 원소가 수반함수라고 말한다\srcfn{4)}{여기서는 Dedekind를 따라 \(\delta\)가 \emph{정수적} 대수원소라는 가정을 계속 두었다. 이는 변환으로 언제나 달성할 수 있다. 기하학에 더 정확히 대응하여 \(s\)가 \(z\)에 대하여 대수적 분수함수일 수도 있는 \(f(z,s)=0\)의 경우는 Hensel--Landsberg가 다룬다. Hensel 26, 29번 참조.}.

\par\medskip\textbf{\protect\HistoryTarget{14-7}7. 잔여정리와 아이디얼론 정리들의 비교.} 방금 말한 “대수함수의 기본정리”의 귀결은 기하학적 이론에서 곧바로 “잔여정리”로 이어지며, \NFolio{14}{198}그 결과 기하학적 이론 전체가 세워지는 기초로 이어진다. 그러나 어떤 면에서 잔여정리는 다른 기초들보다 더 초등적이다. 산술적으로는 소아이디얼 분해의 유일성, 더 정확히는 그 분해정리의 바탕에 있는 사실들의 직접적인 귀결로 표현할 수 있으므로 더 높은 환론에 의존하지 않기 때문이다. 다음과 같이 하면 이 산술적 표현에 도달한다.

변수들을 분수선형변환하여 기초곡선 \(f(z,\delta)=0\)의 특이점들과 고려하는 유한개의 점군이 모두 유한영역에 놓이게 하자. 또한 그 뒤에 변수들에 대하여 정수적인 선형변환을 가하여 \(\delta\)가 \(z\)에 대하여 정수적이게 하자. 그러면 절대 Riemann 곡면에서 \(z=a,\delta=b\)가 되는 점 \(P\)를 생성하는 소아이디얼 \(\frp\)에는 \(f(z,\delta)=0\) 위의 점 \(z=a,\delta=b\)가 대응한다. 더 일반적으로 아이디얼 \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) 은 각 점 \(z=a_i,\delta=b_i\)를 대응하는 중복도만큼 포함하는 점군을 생성한다. \(f(z,\delta)=0\) 위의 유한영역에 있는 모든 점이 이렇게 생성된다. 한 점 \(P\)에서는 \(\frp\)로 나누어지는 모든 함수 \(g_1,g_2\ldots\)가 0이 되고, 거꾸로 이 함수들 \(g\) 전체가 아이디얼 \(\frp\)를 생성한다. 따라서 \(f\) 위의 대응점은 \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\)과 \(f=0\)의 교점이다. 아이디얼 \(\fra\)에 대응하는 점군도 마찬가지이다. 모든 아이디얼이 두 주아이디얼의 최대공약수라는 정리에 따라, 한 점군을 잘라 내는 데에는 언제나 그러한 곡선 두 개면 충분하다. 특히 한 주아이디얼에 대응하는 점군은 \emph{하나의} 곡선 \(g(z,\delta)=0\)이 잘라 내며 그 역도 성립한다. 주아이디얼은 완전교차에 대응한다.

기하학적 이론에서는 두 점군 \(A\)와 \(B\)가 같은 점군 \(R\)과 합쳐져 완전교차를 이룰 때 이들을 \emph{공잔여}라고 부른다. 이 점군들을 각각 아이디얼 \(\fra,\frb,\frr\)가 생성한다면 \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\) 라는 관계가 성립하며, 이는 아이디얼 \(\fra\)와 \(\frb\)가 \emph{동치}임을 보여 준다. 거꾸로 두 아이디얼의 동치 \(\fra=\eta\frb\)로부터도, 모든 아이디얼은 다른 한 아이디얼을 곱하면 \NFolio{14}{199}주아이디얼이 된다는 정리에 따라 언제나 이 관계가 따라온다\srcfn{1)}{Dedekind, Zahlentheorie §~181 참조. 실제로 \(\fra\frr\)가 한 주아이디얼 \((\alpha)\)와 같아지도록 \(\frr\)을 택하면 \(\frb\frr=\eta^{-1}\cdot(\alpha)\)이다. \(\frb\frr\)은 정수적 원소들만을 포함하므로 \(\eta^{-1}\cdot(\alpha)\)도 그러하며, 따라서 이것도 주아이디얼 \((\beta)\)가 된다.}. 즉 \emph{동치인 아이디얼과 공잔여 점군은 동일한 개념이다.}

이제 \emph{잔여정리}는 다음과 같이 말한다. \emph{\(A\)와 \(B\)가 공잔여이면, 같은 잔여를 갖는 수반곡선들로 (특이점들을 제외하고) 두 점군을 잘라 낼 수 있다.} 한 함수의 영점과 극점은 언제나 공잔여이므로, 이 정리는 동시에 체의 가장 일반적인 함수를 수반형식의 몫으로 표현할 수 있음을 증명한다. 아이디얼론의 언어로 쓰면, 잔여정리는 \(\fra\)와 \(\frb\)뿐 아니라 \(\fra\frf\)와 \(\frb\frf\)도 동치라는 사실에 불과하다. 여기서 \(\frf\)는 이중점 아이디얼이다. 실제로 위의 결과에 따라 \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) 가 주아이디얼이 되게 하는 아이디얼 \(\frm\)이 언제나 존재한다. \(\alpha=0\)와 \(\beta=0\)은 점군 \(A\)와 \(B\), 더 정확히는 그 가운데 특이점과 다른 부분군 \(A'\)와 \(B'\)를 잘라 내는 수반곡선들이다\srcfn{2)}{\(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\)이고 \(\fra_1,\frb_1,\frf_1\)가 서로소라면, 이미 \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\)이 주아이디얼이 된다. 여기서 \(\mathfrak n\)은 \(\frf\)와 서로소이다. 실제로 모든 아이디얼은 주어진 한 아이디얼과 서로소인 아이디얼을 곱하여 주아이디얼로 만들 수 있다(D.--W. 214쪽 또는 Zahlentheorie, §~178, 정리 XI).}. 따라서 잔여정리의 산술적 증명은 소아이디얼들에 점들을 대응시킬 수 있다는 사실과, 동치인 아이디얼들을 같은 하나의 아이디얼로 곱하여 주아이디얼들로 만들 수 있다는 사실에 있다.

공잔여 점군들은 같은 수의 점으로 이루어질 필요가 없다. 마찬가지로 동치인 아이디얼들도 같은 차수일 필요가 없다. 예를 들어 모든 주아이디얼은 서로 동치이고, 완전교차가 생성하는 모든 점군은 서로 공잔여이다. 동치인 폴리곤(인자)과의 이러한 차이\srcfn{3)}{폴리곤 \(A\)는 절대 Riemann 곡면의 유한개의 점으로 이루어진다. 두 폴리곤 \(A\)와 \(B\)가 한 함수 \(\eta\)의 영점과 극점이면 이들을 동치라고 한다. 그러면 \(\eta\)는 폴리곤의 몫 \(\eta=\frac{A}{B}\)으로 표현된다(D.--W. §~17, 18).}는 \(z\)가 무한대가 되는 점들이 \(z\)에 관한 소아이디얼로 생성되지 않는다는 사실에서 설명된다. 아이디얼의 몫 \(\eta=\frac{\fra}{\frb}\) 으로 함수를 표현하는 것은 \(\fra\)와 \(\frb\)의 동치를 말하지만, 여기에는 \(z\)가 무한대가 되는 곳에 있는 \(\eta\)의 영점이나 극점이 나타나지 않는다. 예를 들어 주아이디얼 \((\alpha)\)는 \NFolio{14}{200}정수적 함수 \(\alpha\)의 \emph{영점}에 대응하는 소아이디얼들의 곱이다. \(\alpha\)의 극점들은 나타나지 않는다. \(\alpha\)는 \(z\)가 무한대가 되는 점에서만 무한대가 되기 때문이다. 이런 의미에서 아이디얼론은 기하학적 이론의 \emph{형식론}과 정확히 대응한다. 형식론에도 영점만 있고 극점은 없다.

기하학에서는 같은 차수의 형식들로 몫을 만들어 형식에서 함수로 넘어간다. 산술적으로 이에 대응하는 것은 아이디얼류에서 불변적으로 정의된 폴리곤류(인자류)로 넘어가는 일이다. 이제 더 이상 어떤 변수도 특별히 선택되지 않으므로, 함수를 폴리곤의 몫으로 나타내면 \emph{모든} 영점과 극점이 드러난다. 아이디얼류, 즉 공잔여 점군의 류와 폴리곤류의 관계는 다음과 같다. 아이디얼 \(\fra\)와 \(\frb\)가 생성하는 폴리곤을 각각 \(\mA\)와 \(\mB\)라 하고, \(z\)가 무한대가 되는 점들의 폴리곤, 즉 \(z\)와 \(z\)의 정수적 함수들의 분모폴리곤을 \(\mN\)이라 하자. \(\fra\)와 \(\frb\)가 동치일 때 \(\mA\)와 \(\mB\)가 동치인 것은 \(\fra\)와 \(\frb\)의 차수가 같을 때 그리고 그때에만 성립한다. 일반적으로는 \(\mA\mN^\varrho\)와 \(\mB\mN^\sigma\) \((\varrho\ne\sigma)\)의 동치만이 따라온다. 따라서 아이디얼들, 또는 공잔여 점군들을 류로 나누는 것은 무한히 많은 폴리곤류를 한 류로 합치는 것이다. 이것은 폴리곤들을 \(\mN\)의 거듭제곱을 법으로 한 류들로 나누는 것으로도 볼 수 있다\srcfn{1)}{Hensel--Landsberg, 제25강, 438쪽. 두 변수 \(z\)와 \(s\)를 폴리곤의 몫으로 표현하면 이는 각 변수를 이원 동차화하는 것으로 볼 수 있다. 특히 \(z\)와 \(s\)가 같은 분모폴리곤을 갖도록 택하면 기하학에서 통상 쓰는 삼원 동차화가 생긴다.}.

서로 다른 수의 점으로 이루어진 공잔여 점군에 대한 잔여정리는 순수 기하학적 문제에서만 나타난다. 대수함수에 적용할 때에는 실제로 같은 수의 공잔여 점들, 즉 폴리곤류에 대응하는 경우만 나타난다. 한 점군이 생성하는 “완전 선형계”, 곧 같은 수의 점으로 이루어지고 그 점군과 공잔여인 모든 점군은 대응하는 폴리곤이 생성하는 폴리곤류와 정확히 일치한다. “두 완전 선형계의 합”과 “두 폴리곤류의 곱”이라는 개념들도 일치한다. 그러한 완전 선형계가 유한개의 선형독립인 점군만을 포함한다는 사실은 잔여정리의 직접적인 귀결이다. 잔여정리는 그 선형계의 차원, 즉 선형독립인 점군의 수를, 잔여군을 지나는 \NFolio{14}{201}임의의 고정된 차수의 모든 수반곡선의 차원으로 환원한다. 이 차원을 실제로 정하는 Riemann--Roch 정리에 도달하기 위해 기하학적 이론은 잔여정리로부터 먼저 “환원정리”, 즉 고정점에 관한 정리\srcfn{1)}{Brill--Noether, 58번.}를 이끌어 내고, 다시 거기서 Riemann--Roch 정리를 얻는다.

완전히 이에 대응하여 산술이론은 각 폴리곤류의 차원이 유한함을 보이고, 정수적 원소들의 특수한 기저인 정규기저를 통해 그 차원을 정한다. 이 기저는 여가군을 이용하여 정의된다. 이로써 여가군과 분기폴리곤의 관계에서 Riemann--Roch 정리를 얻는다. D.--W.의 서술에서는 환원정리도 나타나지만\srcfn{2)}{D.--W., §~30, 2번.}, 기하학적 이론에서처럼 기초로 쓰이지는 않는다. 따라서 제6절에서 언급한 기저와 수반함수의 대응 때문에, 여기에서도 두 이론의 보조수단들 사이에 어느 정도의 대응이 있음을 확인할 수 있다. 요약하면 두 이론의 개념 구성은 표현과 배열이 다르기는 해도 본질적으로 일치한다. 두 이론은 서로 독립적으로 생겼으며, 기하학적 이론이 약 10년 앞선다. 끝으로 Riemann--Roch 정리는 원래 Riemann과 Roch에게서, 또 Weierstrass에게서 랭크정리로 나타났음을 덧붙인다. 여기서 다루는 것은 행렬 \((\varphi_i(x_\varkappa))\) 의 랭크이다. \(\varphi\)들은 \(p\)개의 수반 \(n-3\)차 곡선을 돌고, \(x\)들은 잔여군의 점들을 돈다.

\par\medskip\textbf{\protect\HistoryTarget{14-8}8. 대수함수와 대수적 수에서의 초월적 문제.} 대수함수와 대수적 수의 초월적 문제들 사이의 유추는 특히 Hilbert가 지적하였다\srcfn{3)}{Mathematische Probleme, 문제 12. (Göttinger Nachrichten 1900).}. 본질적으로 존재문제를 다룬다. 주어진 Riemann 곡면, 따라서 주어진 분기점을 갖는 대수함수가 존재하는가라는 Riemann의 문제에는, 주어진 군과 판별식을 갖는 대수적 수체가 존재하는가라는 문제가 대응한다\srcfn{4)}{그로부터 자연스럽게 생기는, 군에서 출발하여 대수함수를 다루는 방법은 R.~König이 더 일반적인 문제들의 특수한 경우로 수행하였다. 특히 Riemannsche Funktionen- und Differentialsysteme in der Ebene (J. f. M. 148), 그리고 Math. Ann. 78, 79를 참조하라. König에서는 대수체 대신 \(K(z)\)에 관한 특수한 유한가군이 나타나며, “류의 성질”만이 성립한다.}. 대수함수의 경우에는 존재증명을 일반적으로 수행할 수 있지만, 대수적 수체에서는 특수한 기초체, 즉 유리수체와 이차수체에 \NFolio{14}{202}대해서, 그리고 Abel 군에 대해서만 성공하였다\srcfn{1)}{삼차와 사차 방정식에서 나타나는 군들의 단순한 경우와 팔차 방정식에서의 몇몇 매우 특수한 군들만은 임의의 기초체에 대하여 다룰 수 있다. G. \emph{Bucht}, Über einige algebraische Körper 8. Grades (Arkiv f. Math., Astron. och Physik 6, 제30호). E.~Noether, Gleichungen mit vorgeschriebener Gruppe와 거기서 인용한 Seidelmann의 학위논문(Math. Ann. 78)도 참조하라.}. 여기서 문제되는 것은 유리수체 위의 모든 Abel 수체가 단위근체들로부터 합성된다는 Kronecker의 정리와, 상대 Abel 수체에 대한 Fueter\srcfn{2)}{Math. Ann. 75.} 및 Hecke\srcfn{3)}{Math. Ann. 76.}의 대응 정리들이다. 따라서 구하는 수체들은 지수함수와 모듈러함수라는 초월적 수단을 통해 실제로 주어진다. 이는 대수함수에서의 순수 존재증명과 대조된다.

대수함수의 존재증명에는 전역적으로 유한인 적분들의 존재가 선행한다. 이에 대한 유사물은 한 대수적 수체에서 소수 \(l\)에 관하여 정의되는 “특이 으뜸수”의 존재이다. 그 \(l\)제곱근들은 상대적으로 비분기이고 유체를 구성하는 최초의 벽돌이 된다\srcfn{4)}{Furtwängler, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67, 72.}. 이 존재증명에는 수체 안에 주어진 잉여지표를 갖는 소아이디얼이 언제나 존재한다는 정리가 본질적으로 쓰인다. 따라서 이 정리는 전역적으로 유한인 적분의 존재가 바탕을 두는 경곗값문제의 유사물로 볼 수 있다.

전역적으로 유한인 적분들은 두 폴리곤이 같은 류에 속하는지, 즉 같은 수의 점으로 이루어진 두 점군이 공잔여인지를 판정하는 초월적 기준을 준다. 이것은 “공잔여 경로”에 걸쳐 취한 제1종 적분들이 0이 된다고 말하는 Abel 정리, 또는 그 역을 포함한 대응 미분정리이다\srcfn{5)}{예를 들어 M.~Noether(Ann. 37)의 표현을 참조하라. 역사적으로 잔여정리가 Abel 정리에서 생겨났기 때문에 기하학적 이론은 적분의 합을 본떠 점군과 선형계의 “합”을 말한다. 이는 산술이론에서 류의 “곱”을 말하는 것과 대조된다.}.

대수적 수체에서 Abel 정리의 유사물은 “\(l\)제곱잉여의 상호법칙”이다. 이는 수체 자체에서, 또는 적어도 적절한 확대체에서 두 \NFolio{14}{203}아이디얼이 같은 류에 속한다는 판정기준을 준다. 그 내용은 이 확대체에서 특이 으뜸수들이 같은 류의 모든 아이디얼에 관하여 같은 잉여지표를 갖는다는 식으로도 쓸 수 있다. 이 마지막 사실은 원래 체에서도 성립하지만, 그곳에서는 상호법칙과 일치하지 않는다\srcfn{1)}{Furtwängler, 앞의 글, Annalen 67 (서론 참조).}.

끝으로 Hensel의 \(p\)-진수론은 대수함수의 거듭제곱급수 전개에 대한 유사물을 준다. 이에 대해서는 Hensel의 보고를 참조하라.

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\PaperStart{15}{1919}{이원형식의 정수 계수 불변식계의 유한성}\NFolio{15}{138}
\setcounter{footnote}{0}
\Example{5}
\begin{center}
{\Large\bfseries 15. 이원형식의 정수 계수 불변식계의 유한성}\par
\vspace{1em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1919, 138--156쪽
\end{center}

\vspace{6em}
\begin{center}
지은이\par
\vspace{0.5em}
에미 뇌터 (괴팅겐)\par
\vspace{1em}
1919년 3월 27일 회의에서 F.~Klein이 제출.
\end{center}

\makeatletter\tagsleft@true\makeatother

이 글에서는 잘 알려진 유한성 정리를 확장하여 다음 정리를 증명한다. \emph{한 이원 기본형식계의 모든 정수 계수 다항불변식은 그 가운데 유한개에 관한 정수 계수 다항함수이다.} 통상적인 용법과 같이 여기서 “불변식”은 언제나 한 기본형식 또는 기본형식계의 다항불변식을, 더구나 모든 선형변환의 군이 유도하는 계수변환에 관한 불변식을 뜻하는 것으로 한다.

증명은 Mertens--Hilbert의 유한성 증명을 정수성에 관하여 강화하는 데에 바탕을 둔다\srcfn{1)}{F.~Mertens, Wiener Sitzungsberichte, 1889년 1월; D.~Hilbert, \emph{Math. Ann.} 제33권 (1889) [1888년 3월 날짜]. Mertens의 Crelle 제100권 논문에 이어 서로 독립적으로 나온 두 증명은 내용상 일치한다.}. 이 유한성 증명은 다음과 같이 특징지을 수 있다. 기본형식들을 일차인수들로 분해한다. 더 정확히 말하면 각 기본형식에 선형형식들의 곱을 대응시킨다. 그러면 각 불변식 \(I\)는 이 선형형식들의 불변식, 곧 동차화한 근들의 함수로 넘어간다. 이 함수는 세 조건을 만족해야 한다. 1) 불변성 조건, 2) 가중치 조건, 3) 대칭성 조건이다. 조건 2), 3)은 \(I\)가 기본형식의 계수들에 대하여 정수적이고 유리적이 되기 위하여 \NFolio{15}{139}필요하다. 조건 1)은 \(I\)를 선형형식들의 행렬식에 관한 다항함수로 나타내어 만족시킨다. 조건 2)는 개별 행렬식 대신 그 행렬식들의 어떤 거듭제곱곱들을 새로운 독립변수로 삼아 만족시킨다. 이제 조건 3)은 \(I\)가 변수열들의 다항 대칭함수가 된다는 것뿐이며, 역으로 변수열들의 그러한 각 대칭함수는 기본형식들의 불변식이 된다. \emph{따라서 이 변수열들의 기본대칭함수들이 완전계를 이룬다.}

이제 정수 계수 불변식만을 생각하자. 선형형식의 불변식에 관하여 \emph{이원 선형형식의 모든 정수 계수 불변식은 이 선형형식들의 행렬식에 관한 정수 계수 다항함수이다}라는 더 강한 정리를 증명하면 조건 1)은 위와 똑같이 충족된다. 이것이 실제로 옳다는 사실을 §~3에서 보인다. 그곳에서는 이 행렬식들 사이에 어떤 소수를 법으로 성립하는 모든 관계의 전체가 항등관계의 전체와 일치한다는 형태로 증명한다. 즉 이 관계들에 대응하는 가군은 각 소수를 법으로 해도 소가군으로 남는다. 증명은 행렬식들 사이의 이차관계에 대응하는 이차형식들의 가군에 관하여 잉여류들을 정규화하여 이루어진다. 이 이차형식들은 각 소수를 법으로 해도 가군의 정수 계수 기저를 이룬다. 이전에는 정수성을 무시할 때에만 가군 기저를 이룬다는 사실이 알려져 있었다.

조건 2)를 충족하는 데에는 아무 수정도 필요 없다. 거듭제곱곱을 도입해도 수계수는 영향을 받지 않기 때문이다. 조건 3)은 이제 \(n_1!\ldots n_\mu! I\)(여기서 \(n_1,\ldots n_\mu\)는 개별 기본형식들의 차수를 뜻한다)가 변수열들의 정수 계수 대칭함수가 된다는 뜻이고, 역으로 이 변수열들의 각 정수 계수 대칭함수는 정수 계수 불변식이 된다는 뜻이다. 그런데 쉽게 보일 수 있듯이, 변수열들의 이 정수 계수 대칭함수들은 정수 계수 기저를 가지는데, 다만 여기에는 기본대칭함수들만으로는 더 이상 충분하지 않다. Hilbert의 정수 계수 가군 기저 정리를 적용하면 여기서 \(I\)들 자체에 대해서도 정수 계수 기저를 얻는다.

§~1에서는 조건 1), 2), 3)에 각각 대응하는 특수 유한성 정리들을 모은다. §~2에서는 이 정리들로 유한성 증명을 이끌어 낸다. 조건 3)에 대응하는 특수 유한성 정리들은 동시에 \emph{정수 계수 또는 대수적 정수 계수 치환들로 이루어진 유한군의 정수 계수 불변식의 유한성}을 주며, §~4에서 이를 간단히 설명한다.

\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~1. 특수 유한성 정리들.}\end{center}\nopagebreak[4]\par\smallskip

\NFolio{15}{140}서론에서 말한 불변성, 가중치, 대칭성의 조건을 만족시키는 데 쓰일 다음 특수 유한성 정리들을 먼저 말해 둔다.

\textbf{I.} \emph{이원 선형형식계의 각 정수 계수 불변식은 이 선형형식들의 행렬식에 관한 정수 계수 다항함수이다} (증명은 §~3에서 한다).

\textbf{II.} \emph{음이 아닌 지수를 갖는 \(n\)개 변수의 거듭제곱곱들로 이루어진 계 \(\frS\)가, 임의의 두 거듭제곱곱 \(f\)와 \(g\)와 함께 그 몫도---이 몫이 변수들에 대하여 정수적이기만 하면---포함한다고 하자. 그러면 이 계는 \(\frS\)의 함수들로 이루어진 유한 곱셈기저 \(f_1,\ldots,f_k\)를 가지며, \(\frS\)의 각 \(f\)에 대하여 음이 아닌 지수 \(\lambda_1,\ldots,\lambda_k\)를 갖는 표현 \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\)가 성립한다.}

실제로 Hilbert의 가군 기저 정리에 따라, \(x\)를 모두 실제로 포함하는 \(\frS\)의 유한개의 함수 \(f_1,\ldots,f_k\)가 존재하여, \(\frS\)의 상수가 아닌 각 \(f\)는 이들로부터 유도되는 가군에 속한다. 곧 \(f\equiv0\modu{(f_1,\ldots,f_k)}\)이다. 이로부터 각 \(f=x_1^{i_1}\cdots x_n^{i_n}\)에 대하여 \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\)인 \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\)가 적어도 하나 존재함이 따라온다. 표현 \[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\] \srcfntext{1)}{이 표현은 직접 증명할 수도 있고, 그러면 이로부터 역으로 Hilbert의 정리가 다시 따라온다. P.~Gordan: Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899 참조. 이 표현의 또 다른 직접 증명은, 이로부터 정리 II도 이끌어 내는 것으로, A.~Ostrowski: Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen (\emph{Math. Ann.} 78, 1916) §~2, 1 및 §~3, 2에 있다. §~2에서 쓰는 정리 II의 특수한 경우, 곧 지수들이 디오판토스 방정식계의 음이 아닌 모든 해를 두루 취하는 경우는 이미 Gordan-Kerschensteiner: \emph{Vorlesungen über Invariantentheorie}, 제1권, 199쪽에 있다.} 에서 가정에 따라 \(A\)는 \(\frS\)에 속하지만 변수들에 관한 차수는 \NFolio{15}{141}\(f\)보다 낮으므로, 이 추론을 유한번 되풀이하면 주장이 따라온다(이 표현이 \(f=1\)에 대해서도 성립하게 하려면 모든 지수 \(\lambda\)를 0으로 두기만 하면 된다).

\textbf{III.} \emph{\(n\)개 변수열의 모든 정수 계수 다항 대칭함수는 그 가운데 유한개에 관한 정수 계수 다항함수이다.}

\(\tau_1(x),\ldots,\tau_n(x)\)를 부정원 \(x_1,\ldots,x_n\)의 기본대칭함수들이라 하자. 그러면 각 지수 \(k\)에 대하여 항등식 \[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\] 이 성립한다. 여기서 \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\)는 \(\tau(x)\)의 정수 계수 다항함수이다. 이제 \(x_i,y_i,\ldots,z_i\)를 \(i\)번째 열의 원소들이라 하자. 그러면 이 항등식과 \(y,\ldots,z\)에 대한 대응 항등식들에 따라 모든 특수한 (단일형) 대칭함수 \[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\] 는 유한개의 함수 \[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n;\;0\le b<n;\;\ldots\;0\le c<n)
\] 와 기본대칭함수 \(\tau(x),\tau(y),\ldots,\tau(z)\)의 정수 계수 다항함수가 된다\srcfn{1)}{Hilbert는 앞의 글에서 \(\tau(x),\ldots,\tau(z)\) 대신 거듭제곱합들을 기저에 넣는다. 그러면 기저도 단일형 함수들만으로 이루어지지만 표현의 정수성이 사라진다.}. 이하에서는 나타나지 않는 가장 일반적인 \(n\)개 열의 대칭함수의 경우에도 마찬가지로, 함수들 \[
\begin{gathered}
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
        \\
        (0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots\;0\le c_\lambda<n),
\end{gathered}
\] ---여기서 \(i_1,i_2,\ldots,i_n\)은 모든 순열을 두루 취한다---이 \(\tau(x),\tau(y),\ldots,\tau(z)\)들과 함께 정수 계수 기저를 이룸이 드러난다.

\textbf{IV.} \emph{\(F_1(x),\ldots,F_k(x)\)를 \(x_1,\ldots,x_n\)의 정수 계수 다항함수들이라 하고 \(a\)를 고정된 정수라 하자. 그러면, \(G\)를 정수 계수 다항함수라 할 때 \(x\)에 관하여 정수 계수가 되는 모든 함수 \(\frac{G(F)}{a}\)는 그 가운데 유한개에 관한 정수 계수 다항함수이다.}

실제로 Hilbert의 정수 계수 가군 기저 \NFolio{15}{142}정리에 따라 각 \(\frac{G(F)}{a}\)는 \[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\] 로 나타난다. 여기서 \(A_1,\ldots,A_\varrho\)는 \(F\)의 정수 계수 다항함수이고, \(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) 도 해당 계에 속한다. 따라서 함수들 \[
        F_1=\frac{aF_1}{a};\ldots;F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\] 가 구하는 기저를 이룬다.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~2. 정수 계수 이원불변식의 유한성.}\end{center}\nopagebreak[4]\par\smallskip

\(x,y\)를, 부정원을 계수로 하는 변환 \srcnumdisplay[3.6em]{(1)}{x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y'
} 을 받는 이원변수라 하고, \(f\)를 계수가 부정원인 이원 기본형식이라 하자. 그러면 (1)에 따라 \srcnumdisplay[3.6em]{(2)}{f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
} 이다. 잘 알려져 있듯이 \(f\)의 정수 계수 불변식이란 \srcnumdisplay[3.6em]{(3)}{I(a')=|s_{ik}|^\varrho I(a),\qquad \text{(\(a,s_{ik}\)에 관하여 항등적으로)}\srcfnmark{1)};
} 을 만족하는 정수 계수 다항함수 \(I(a)\)를 뜻한다\srcfntext{1)}{불변식론에서 흔히 하듯 \(f\)를 이항계수와 함께 \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\)로 쓰면, 모든 정수 계수 불변식 \(I(b)\)의 영역은 \(I(a)\)의 영역보다 넓어지고 여기서 쓰는 유한성 논법은 실패한다. \(I(b)\)가 더는 근들의 정수 계수 다항함수가 되지 않기 때문이다.}. 기본형식계의 정수 계수 불변식도 이에 맞추어 정의한다. 각 기본형식의 계수들에 관한 동차성을 정의에 함께 넣어도 된다. 각 형식에 관하여 따로 동차인 불변식들의 정수 계수 선형결합으로 나머지 불변식들을 만들 수 있기 때문이다.

이제 (2) 이외에 또 하나의 \emph{특수한} 이원형식 \(g\), 곧 계수들이 다시 \emph{부정원}인 \(n\)개 선형형식의 곱을 생각하자. \srcnumdisplay[3.6em]{(4)}{\begin{aligned}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n(\alpha,\beta)y^n\notag\\
         &=(\alpha'_1x'+\beta'_1y')(\alpha'_2x'+\beta'_2y')\cdots(\alpha'_nx'+\beta'_ny')\notag\\
         &=\sigma'_0x'^n+\sigma'_1x'^{\,n-1}y'+\cdots+\sigma'_ny'^n,
\end{aligned}
} 여기서 \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\)는 동차화한 \NFolio{15}{143}기본대칭함수들이고, 변환된 계수 \(\sigma'_i\)는 \(\sigma_i(\alpha',\beta')\)와 같다.

이 기본대칭함수들이 대수적으로 독립이므로 각 관계 \srcnumdisplay[3.6em]{(5)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]
} 에는 관계 \srcnumdisplay[3.6em]{(6)}{G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{\(\sigma_0,\ldots,\sigma_n\)에 관하여 항등적으로}],
} 이 대응하고, 따라서 부정원 \(a_0,\ldots,a_n\)에 대해서도 \srcnumdisplay[3.6em]{(7)}{G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{\(a_0,\ldots,a_n\)에 관하여 항등적으로}].
} 이 대응한다.

\(f\)의 각 정수 계수 불변식 \(I(a)\)에는 치환 \(a_i=\sigma_i(\alpha,\beta)\)을 통하여 \(g\)의 정수 계수 불변식 \(I(\sigma)=H(\alpha,\beta)\)가 대응하며, 여기서 \(H\)는 \(\alpha,\beta\)의 정수 계수 함수가 된다. 이 불변식에 대하여 관계 (3)은 \srcnumdisplay[3.6em]{(8)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{\(\sigma,s_{ik}\)에 관하여 항등적으로}],
} 으로 넘어가고, \(\sigma'=\sigma(\alpha',\beta')\)이므로 (8)에서 \srcnumdisplay[3.6em]{(9)}{H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{\(\alpha,\beta;s_{ik}\)에 관하여 항등적으로}];
} 이 따라온다. 따라서 \(I(\sigma)=H(\alpha,\beta)\)는 \(n\)개 선형형식 \((\alpha_i x+\beta_i y)\)의 정수 계수 불변식이 된다. 이제 역으로 \(H(\alpha,\beta)\)가 이 \(n\)개 선형형식의 정수 계수 불변식이어서 (9)가 만족되고, 동시에 \(H(\alpha,\beta)\)가 \(\sigma\)의 정수 계수 함수 \(I(\sigma)\)와 같다고 하자. 그러면 \[
        H(\alpha',\beta')=I(\sigma(\alpha',\beta'))=I(\sigma')
\] 도 성립하므로 (9)는 \srcnumdisplay[3.6em]{(9a)}{I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{\(\alpha,\beta;s_{ik}\)에 관하여 항등적으로}];
} 으로도 쓸 수 있다. 이로부터 (5)와 (6)에 따라 (8)도, 또 (7)에 따라 (3)도 따라온다. \emph{따라서 각 정수 계수 불변식 \(I(a)\)에는 \(n\)개 선형형식의 정수 계수 불변식 \(H(\alpha,\beta)=I(\sigma)\)가 대응하고, 그 역도 성립한다.} 나아가 \(I_1(a),\ldots,I_k(a)\)가 모든 \(I(\alpha)\)의 정수 계수 기저이면, \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\)는 동시에 정수 계수 함수 \(I(\sigma)\)이기도 \NFolio{15}{144}한 모든 \(H(\alpha,\beta)\)의 정수 계수 기저가 된다. 여기서도 (5), (6), (7)에 따라 역이 성립한다. \emph{그러므로 모든 \(I(a)\)에 대한 정수 계수 기저의 존재를 증명하려면, 동시에 정수 계수 함수 \(I(\sigma)\)이기도 한 모든 정수 계수 불변식 \(H(\alpha,\beta)\)에 대하여 이를 증명하면 충분하다. 그리고 기저 \(
        H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma)
\)는 \(I(a)\)들에 대한 기저 \(I_1(a),\ldots I_k(a)\)를 준다.}

이제 \(H(\alpha,\beta)=I(\sigma)\)가 (4)의 모든 정수 계수 불변식을 두루 취하게 하자. (3) 때문에 각 불변식은 \(\sigma\)들에 관하여 동차가 되고, (4)에 따라 각 \(\sigma\)는 각 선형형식의 계수들에 관하여 동차이며 일차이므로, \(H(\alpha,\beta)\)는 각 열 \(\alpha_i\beta_i\)에 관하여 동차이고 각 열에서 차원이 같으며, 물론 그 밖에 \(n\)개 열의 대칭함수가 된다. 역으로 각 열에 관하여 따로 동차이고 차원이 같은, \(n\)개 열의 각 정수 계수 대칭함수 \(H(\alpha,\beta)\)는 대칭함수의 기본정리에 따라 \(\sigma\)들의 정수 계수 다항함수가 되고, 따라서 \(H(\alpha,\beta)\)가 불변이기만 하면 위의 결과에 따라 불변식 \(I(\sigma)\)가 된다. 그러므로 (4)의 정수 계수 불변식 전체는 다음 성질들을 가진 정수 계수 함수 \(H(\alpha,\beta)\)의 전체로 특징지어진다. \[
\begin{array}{ll}
1) & \text{\(n\)개의 선형형식 \(\alpha_i x+\beta_i y\)의 정수 계수 불변식이다;}\\
2) & \text{\(n\)개의 열 \(\alpha_i,\beta_i\) 각각에 관하여 따로 동차이고 차원이 같다;}\\
3) & \text{\(n\)개의 열 \(\alpha_i,\beta_i\)에 관하여 대칭이다.}
\end{array}
\] 특수 유한성 정리 I에 따라 \(H(\alpha,\beta)\)는 1) 때문에 행렬식들 \[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\] 의 정수 계수 다항함수가 되고, 따라서 \[
        H(\alpha,\beta)=G((ik)).
\] 이 표현에서는 \(G((ik))\)에 \(n\)개 열의 모든 순열을 적용함으로써 대칭성을 형식적으로도 나타낼 수 있다. \srcnumdisplay[3.6em]{(10)}{n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
} 따라서 \(G^*\)는 \((ik)\)들의 각 거듭제곱곱 \(P\)와 함께 \(P\)의 모든 순열에 걸친 합 \(Q=P^{(1)}+\cdots+P^{(n!)}\)도 포함하며, 더구나 \(G^*\)는 유한개의 \(Q\)의 정수 계수 선형결합 \(G^*=\sum cQ\)가 된다. \(Q\)들은 조건 1), 2), 3)을 만족하고 따라서 그 자체가 불변식이 되므로, \(G^*((ik))\) 대신 \(Q\)들을 생각하면 충분하다.

이제 \(P\)가 \(Q\)들에 나타나는, 곧 조건 2)를 만족하는, \((ik)\)들의 모든 거듭제곱곱의 계 \(\frS\)를 두루 취하게 하자. 두 \(P\)의 몫이 \((ik)\)들에 관하여 \emph{정수적}이면 그 몫도 마찬가지로 조건 2)를 만족하므로 \(\frS\)에 \NFolio{15}{145}속한다. 따라서 정리 II에 따라 그러한 \(P\)가 유한개, 이를테면 \(P_1,\ldots,P_\varrho\)가 존재하여, 각 \(P\)는 음이 아닌 지수 \(\lambda\)를 가지고 \[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\] 의 꼴로 나타내진다. 이로부터 모든 순열을 적용하여 \[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho};
\] 를 얻는다. 따라서 \(Q\)는 각각 \(\varrho\)개 원소로 이루어진 다음 \(n!\)개 변수열의 정수 계수 대칭함수가 되고, \[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\] 그러므로 정리 III에 따라 이 열들의 유한개의 대칭함수에 관한 정수 계수 다항함수가 된다. 이 기저함수들은 그 자체가 \(Q\)이거나 \(n!\)개 원소 \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\)의 기본대칭함수이고, 따라서 조건 1), 2), 3)을 만족하며 정수 계수 불변식 \srcnumdisplay[3.6em]{(11)}{H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
} 이 된다. 그러므로 (10)에 따라 \(G^*=\sum cQ\) 때문에 각 \(H(\alpha,\beta)=I(\sigma)\)는 \[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\] 의 꼴이 되고, 여기서 \(\Phi\)는 정수 계수 다항함수를 뜻한다. 역으로 \(\frac1{n!}\Phi\)는 \(\alpha,\beta\)에 대하여 정수적이 되기만 하면 정수 계수 불변식이 된다. 따라서 정리 IV에 따라 불변식 (11)에 유한개의 \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\)를 더 첨가하여, \[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\] \emph{가 모든 불변식 \(H(\alpha,\beta)=I(\sigma)\)의 정수 계수 기저를 이루게 할 수 있다. 이로써 기본형식이 하나인 경우에 정리가 증명되었다.}

기본형식계를 다룰 때에는 위에서 말했듯 각 기본형식의 계수에 관한 불변식의 동차성을 가정할 수 있다. 다시 일반 기본형식들을 각각 선형형식들의 곱인 형식으로 바꾼다. 그러면 그 불변식들은 1) 이 선형형식들의 불변식이고, 2) \NFolio{15}{146}선형형식의 계수들로 이루어진 각 열에 관하여 동차이며 한 기본형식에 속한 열들에서는 차수가 같고, 3) 각 기본형식에 속한 열들에 관하여 대칭이다. 역으로 이 조건들을 만족하는 모든 선형형식의 정수 계수 불변식에는 다시 기본형식계의 정수 계수 불변식이 대응한다. 증명은 위의 증명과 완전히 나란히 진행된다. 개별 행렬식들의 가중치 조건을 만족하는 각 거듭제곱곱 \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\) (정리 I, II)에 모든 \(N=n_1!n_2!\cdots n_\mu!\) 개의 순열을 적용한다. 여기서 \(n_1,\ldots n_\mu\)는 기본형식들의 차수이다. 그러면 \(N\cdot I\)는 각각 \(\varrho\)개 원소로 이루어진 \(N\)개 열의 정수 계수 대칭함수로 넘어간다. 여기서 모든 \(N\cdot I\)의 정수 계수 기저를 얻고, 이어서 정리 IV에 따라 모든 \(I\)의 정수 계수 기저를 얻는다.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~3. 이원 선형형식의 정수 계수 불변식의 기저.}\end{center}\nopagebreak[4]\par\smallskip

이제 특수 유한성 정리 I의 증명을 보충해야 한다. Clebsch가 처음 증명한 잘 알려진 정리에 따르면, \(n\)개 선형형식 \(\alpha_i x+\beta_i y\)의 모든 다항불변식은 행렬식 \((ik)\)들의 다항함수이다. 따라서 이 선형형식들의 모든 \emph{정수 계수} 불변식도 이 행렬식들의 다항함수이지만 반드시 정수 계수 다항함수인 것은 아니다.

\emph{이하에서는 \((ik)\)들 사이에 성립하는 항등관계들을 사용하면 이 표현을 언제나 정수 계수로도 만들 수 있음을 보인다.}

이를 공식과 가군론의 언어로 쓰면 다음과 같다. \(i<k\)인 \(\xi_{ik}\)들을 부정원이라 하자. \(F((ik))\)가 \(\alpha,\beta\)에 관하여 항등적으로 0이 되는 모든 정수 계수 다항식 \(F(\xi_{ik})\)의 전체는 가군 \(\frM\)을 이룬다. 두 \(F\)의 합과 한 \(F\)에 \(\xi_{ik}\)들의 임의의 정수 계수 다항식을 곱한 것도 이 전체에 속하기 때문이다. 공식으로 쓰면 \[
        F((ik))=0\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]
\] 에서 \[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\] 이 따라오고, 그 역도 성립한다.

이제 이에 완전히 \NFolio{15}{147}대응하여 다음이 성립함을 보이겠다. \[
        F((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]
\] 이면 \srcnumdisplay[3.6em]{(1)}{F(\xi_{ik})\equiv0\pmod{(\frM,p)}\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
} 이고 그 역도 성립하며, 더구나 \emph{모든} 소수 \(p\)에 대하여 그러하다. \emph{따라서 \(\frM\)은, \((ik)\)들의 \(p\)를 법으로 하는 모든 관계의 전체에 대응하는 가군 \(\frM_p\)와도 같다.} 이 가군은 \(F((ik))\)가 \(p\)를 법으로 \(\alpha,\beta\)에 관하여 항등적으로 0이 되는 모든 정수 계수 다항식 \(F(\xi_{ik})\)로 이루어진다.

(1)이 \emph{정수 계수 표현 가능성}을 뜻한다는 사실은 다음과 같이 알 수 있다. (1)은 이렇게도 쓸 수 있다. \(F((ik))=p\cdot H(\alpha,\beta)\)가 \(\alpha,\beta\)에 관한 항등식이면 \[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\] 이고, 따라서 \(\frM\)의 정의에 따라 \[
        F((ik))=p\cdot G((ik))\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]\srcfnmark{1)}.
\] \srcfntext{1)}{이 마지막 추론은 동시에 (1)의 역을 증명한다.} 이다. 그러므로 \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\), 즉 \[
        H(\alpha,\beta)=G((ik)).
\] 이다. 따라서 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\] 와 같은 표현이 있고 \(p_1,\ldots p_\varrho\)가 소수이면 \[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\] 와 같은 표현도 있다. 이를 유한번 반복하면 표현의 정수성이 따라온다.

(1)을 증명하기 위하여 \[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\] 를 \((ik)\)들 사이의 이차관계 \[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0
\] 에 대응하는 부정원 \(\xi_{ik}\)들의 형식이라 하고, \(\frN=(f_{ik,rs})\)를 이 형식들이 생성하는 정수 계수 다항식 가군이라 하자. 그러면 \[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{이면}\quad
        F((ik))=0\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}],
\] 이고, \srcnumdisplay[3.6em]{(2)}{\begin{array}{rcl}
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{이면 }F((ik))&\equiv&0\pmod p\quad[\text{\(\alpha,\beta\)에 관하여 항등적으로}].
\end{array}
} 이다. \(\frN\)에 관한 잉여류의 정규화를 이용하여 (2)의 역도 성립함을 보이겠다. 그러면 \(\frN=\frM=\frM_p\)이고 \NFolio{15}{148}(1)이 증명된다. 여기서 \(\frN=\frM\)은 \(p=0\)으로 둔 \(\frN=\frM_p\)의 특수한 경우로 얻어진다. \emph{이하의 고찰에는 \(p=0\)인 경우도 언제나 포함된다.} 달리 말하면, \emph{\(f_{ik,rs}\)들은 \(\frM_p\), 특히 \(\frM_0=\frM\)의 정수 계수 가군 기저를 이룬다.}

\noindent \emph{a) 두 열 또는 세 열 \(\alpha_i\beta_i\)인 경우.} 서로 다른 네 지표가 아직 나타나지 않으므로 \(\frN\)은 영가군이다. 따라서 \srcnumdisplay[3.6em]{(3)}{\begin{array}{c}
        F((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]\quad\text{이면}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\end{array}
} 을 보이면 된다. 그러면 \(\frM=\frM_p=0\)인 (1)이 증명된다.

조건 \(F(ik)=p\cdot H(\alpha,\beta)\)는 각 열에 관하여 \emph{동차인} 성분마다 따로 충족되어야 하므로, 언제나 \emph{\(F((ik))\)가 각 열에 관하여 동차라고, 따라서 \(F(\xi_{ik})\)가 각 지표에 관하여 동차라고} 가정하면 충분하다. 그런데 두 열인 경우에는 행렬식 \((12)\) \emph{하나}와 이에 대응하는 부정원 \(\xi_{12}\)만 있다. 따라서 가정한 동차성 때문에 \(F=c\cdot\xi_{12}^{\varkappa}\)이 된다. 그런데 \[
        c\cdot(12)^{\varkappa}\equiv0\pmod p\quad[\text{\(\alpha,\beta\)에 관하여 항등적으로}]
\] 에서, \((12)\not\equiv0\pmod p\) [\(\alpha,\beta\)에 관하여 항등적으로]이므로, 언제나 \(c\equiv0\pmod p\)이 따라온다. 따라서 \[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\] 이고, 이로써 (3)이, 그러므로 (1)이 증명되었다.

세 열인 경우에는 행렬식 \((12),(13),(23)\)과 그에 대응하는 부정원 \(\xi_{12},\xi_{13},\xi_{23}\)이 있다. 따라서 \[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\] \(F\)가 지표 \(1,2,3\)에 관하여 각각 차수 \(\sigma_1,\sigma_2,\sigma_3\)라고 하자. 그러면 \[
        \sigma_1=\tau_{12}+\tau_{13};\qquad
        \sigma_2=\tau_{12}+\tau_{23};\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\] 이고, 역은 유일하게 \[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3);\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3);\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3);
\] 로 주어진다. 따라서 \emph{각 지표에 관하여 동차인} \(F\)는 많아야 \emph{한} 항만 포함한다. \(
        F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}},
\) 여기서 위와 마찬가지로 (3), 따라서 (1)이 성립한다.

\noindent \emph{b) 네 열 \(\alpha_i,\beta_i\)인 경우.} 여섯 부정원 \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\)와 대응 행렬식들이 나타나고, \(\frN=(f_{12,34})\)이다. 관계 \srcnumdisplay[3.6em]{(4)}{\xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN}
} 에 따라 \(\xi_{ik}\)들의 각 거듭제곱곱은 \(\frN\)을 법으로 할 때 곱 \(\xi_{14}\xi_{23}\)을 포함하지 않는 거듭제곱곱들의 정수 계수 선형결합과 합동이다. 따라서 각 다항식 \(F(\xi_{ik})\)에 대하여 \srcnumdisplay[3.6em]{(5)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
} 이고, 여기서 \(F_0\)는 곱 \(\xi_{14}\xi_{23}\)을 포함하지 않는다. \emph{\(F_0\)를 \(F\)의 잉여류의 정규화 다항식이라 \NFolio{15}{149}부르겠다.} (4)가 각 지표에 관하여 동차이므로, 각 지표에 관하여 동차인 \(F\)에는 같은 성질의 \(F_0\)가 대응한다.

이제 \srcnumdisplay[3.6em]{(6)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
} 로 두자. 여기서 \(G\)는 \(\xi_{34}\)로 나누어지는 거듭제곱곱을 하나도 포함하지 않는다. 또 \srcnumdisplay[3.6em]{(7)}{[G]_{(\xi_{i4}=\xi_{i3})}
        =K(\xi_{12},\xi_{13},\xi_{23}).
} 로 둔다. \[
        F((ik))\equiv0\pmod p\quad[\text{\(\alpha,\beta\)에 관하여 항등적으로}]
\] 에서 (5)와 (2)에 따라 \srcnumdisplay[3.6em]{(8)}{F_0((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}];
} 이 따라온다. 여기에 \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\)을 특수화하고 (6), (7)을 사용하면 \[
        K((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}].
\] 이다. 따라서 a)에서 증명한 결과에 따라 \[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\] 이고, 여기서 아래에서 보충하여 보일 바와 같이 \[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}].
\] 이 따라온다. 그러므로 (6)에 따라 \[
        F_0(\xi_{ik})\equiv\xi_{34}\cdot F_1(\xi_{ik})\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}];
\] 이다. \((34)\not\equiv0\pmod p\) [\(\alpha,\beta\)에 관하여 항등적으로]이므로 (8)에서 \[
        F_1((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}];
\] 도 따라온다. 여기서 \(F_1(\xi_{ik})\)는 다시 정규화되어 있고 \(\xi_{34}\)에 관한 차수가 더 낮다. 이 절차를 유한번 반복하면 \[
        F_0(\xi_{ik})\equiv\xi_{34}^\lambda F_\lambda(\xi_{ik})\pmod p,
\] 를 얻는다. \(F_\lambda\)의 \(\xi_{34}\)에 관한 차수는 0이므로 방금 증명한 바에 따라 \(p\)를 법으로 0이 된다. 따라서 \srcnumdisplay[3.6em]{(9)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],\quad\text{또는}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\end{array}
} 이다. \emph{이로써 (2)의 역, 따라서 (\NFolio{15}{150}1)이 증명되었다.} 동시에 \(F_0(\xi_{ik})\)에 관한 더 강한 명제도 얻었다\srcfn{1)}{이 더 강한 명제는 각 잉여류가 정규화 다항식을 정확히 하나만 포함한다는 뜻이다.}.

\(K(\xi_{ik})\equiv0\pmod p\)에서 \(G(\xi_{ik})\equiv0\pmod p\)이 따라옴, 곧 \(G(\xi_{ik})\not\equiv0\pmod p\)에서 \(K(\xi_{ik})\not\equiv0\pmod p\)이 따라옴을 보충해야 한다. \emph{귀납추론의 이 부분에서만 정규화가 필요하다.} 치환 \(\xi_{i4}=\xi_{i3}\)으로 \(G\)의 개별 거듭제곱곱은 0이 되지 않는다. 따라서 \(K\)가 0이 되려면 \(G\)의 서로 다른 거듭제곱곱들이 \(K\)의 같은 거듭제곱곱에 대응해야 한다. 이는 그 거듭제곱곱들이 지표 3과 4의 맞바꿈만으로 서로 달라질 때에만 가능하다. 예컨대 가정에 따라 정규화된 한 거듭제곱곱이 \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\] 로 주어졌다고 하자. 각 지표에 관한 동차성 때문에 한 \(\xi_{ik}\)에서 3을 4로 바꾸는 것에는 다른 것에서 4를 3으로 바꾸는 것이 대응해야 한다. 따라서 문제가 되는 항은 \(\xi_{13}\xi_{24}\) 대신 곱 \(\xi_{14}\xi_{23}\)을 포함해야 하지만, 정규화에 따라 이는 배제된다. 완전히 같은 방식으로 \[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\] 와 소거될 수 있는 항도 인수 \(\xi_{14}\xi_{23}\)을 포함해야 하므로 정규화에 따라 배제된다. \emph{따라서 \(K(\xi_{ik})\equiv0\pmod p\)에서 \(G(\xi_{ik})\equiv0\pmod p\)이 따라온다.}

\noindent \emph{c) \(n\)개 열 \(\alpha_i,\beta_i\)인 경우}는 이제, 방금 다룬 네 열인 경우를 그대로 일반화하여, 완전귀납법으로 처리할 수 있다\srcfn{2)}{이 증명은 \(n=3\)인 경우에도 성립한다.}. 먼저 다시, 각 다항식 \(F\)에 대하여 합동식 \srcnumdisplay[3.6em]{(10)}{F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
} 이 성립함을 보이겠다. 여기서 \(\frN=(f_{ik,rs})\)이고 \(F_0(\xi_{ik})\)는 정규화되어 있다. 이때 정규화는 다음을 뜻하는 것으로 한다. \emph{\(i,k,r,s\)가 서로 다른 네 지표이고 \(i<k<r<s\)이면, \(F_0\)는 곱 \(\xi_{is}\xi_{kr}\)을 포함하지 않는다. 곧 한 \(\xi\)의 두 지표가 다른 것의 두 지표 사이에 함께 놓이지 않는다.} 이 정규화는 두 열이나 세 열인 경우에는 아직 아무 제한도 되지 않으므로 \NFolio{15}{151}그때에는 모든 다항식이 정규화되어 있다. 네 열인 경우에도 앞에서 보인 대로 각 잉여류에 대하여 정규화된 다항식이 존재한다. \emph{따라서 \((n-1)\)개 열에 대해서는 각 잉여류에 정규화된 다항식이 존재함이 증명되었다고 가정할 수 있다.}

\(F\)의 임의의 거듭제곱곱을 \[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\] 꼴로 쓰자. 여기서 \(P\)는 지표 \(n\)을 더는 포함하지 않는다. 따라서 가정에 따라 \(P\)는 \(\frN\)을 법으로 하여 정규화된 정수 계수 다항식 \(P_0\)와 합동이다. \[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\] 이제 \(P_0\)가, 적어도 하나의 지표 \(i\)에 대하여 이 \(r,s\)가 \(i_\lambda\)과 \(n\) 사이에 놓이는(\(i_\lambda<r<s<n\)) 그러한 \(\xi_{rs}\)를 포함하지 않는다면, 정규화는 이미 이루어져 있다. \(P_0\)의 임의의 두 \(\xi\)의 곱에 대해서는 가정이 충족되어 있기 때문이다. 그렇지 않으면 \(i_\lambda\)를 \(i_\lambda<r<s<n\)인 그러한 지표라 하고, \(P_0^*\)를 \(P_0\)의 거듭제곱곱 가운데 \(\xi_{rs}\)를 포함하는 것이라 하자. 그러면 \[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN}
\] 때문에 \begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN},\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*} 이 되며, 여기서 \(Q_0\)와 \(R_0\)는 다시 \(Q\)와 \(R\)의 잉여류의 정규화된 다항식을 뜻한다. \(Q_0\)와 \(R_0\)는, \(Q\)와 \(R\)가 지표 \(n\)을 포함하지 않으므로 가정에 따라 존재하고, \(Q\)와 \(R\)가 단순히 거듭제곱곱이므로 확실히 정수 계수 다항식이다. 그런데 \(i_\lambda<r<s<n\) 때문에 또한 \[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\] \[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\] 이 따라온다. 따라서 \(P_0^*\)에서 \(Q_0,R_0\)로 넘어감으로써 이 차들의 합은 작아졌다. 그리고 이 합은 반드시 \(\ge \sigma\)이므로, 이 절차는 각 거듭제곱곱 \(P_0^*\)에 대하여 유한 단계에서 멈추어야 한다. 그러므로 \[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\] 이 되며, 여기서 \emph{정수 계수} 다항식 \(F_0(\xi_{ik})\)는 반드시 정규화되어 있다. 그렇지 않으면 차들의 합을 더 낮출 수 있기 때문이다. 이로써 (10)이 증명되었다. 나아가 가정에 따라 \((n-1)\)개 지표에서는 \emph{각 지표에 관하여 동차인} 각 \(F\)에 \emph{각 지표에 관하여 동차인} 정규화된 \(F_0\)가 \NFolio{15}{152}대응하므로, 위의 절차는 \(n\)개 지표에서도 그러함을 보여 준다. 따라서 이하에서는 각 지표에 관하여 동차인 다항식만을 다룬다.

b)에서와 비슷하게 다시 \srcnumdisplay[3.6em]{(11)}{F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
} \srcfntext{1)}{(10), (11)에 대응하는 항등식 \[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)\cdot F_1((ik))
        \] 은, 두 열 \((n-1)\)과 \((n)\)을 변수열 \(x,y\)로, 따라서 \((n-1,n)\)을 \((xy)\)로 바꾸면 Clebsch--Gordan 급수전개의 유사물이 된다. 그런데 Clebsch--Gordan에서는 편극에 따른 전개를 다루지만 \(F_0\)의 정규화는 편극의 “첫 항”에 대응하며, 이로써 Clebsch--Gordan에서는 성립하지 않는 정수성을 강제할 수 있다. 정수성을 무시하면 \(f_{ik,rs}\)들이 \(\frM\)의 기저를 이룬다는 잘 알려진 증명은 바로 Clebsch--Gordan 급수전개에 의하여 이루어진다(Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie, 132쪽).} 로 둔다. 여기서 \(G\)는 \(\xi_{n-1,n}\)으로 나누어지는 거듭제곱곱을 하나도 포함하지 않는다. 또 \srcnumdisplay[3.6em]{(12)}{[G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik});
} 로 둔다. 정규화의 정의에서 알 수 있듯 \(G\)뿐 아니라 \(K\)도 정규화되어 있다.

그러면 \(G\)와 \(K\) 사이에는 다시 \emph{일대일 대응}이 성립한다. 실제로 \(G\)의 서로 다른 거듭제곱곱들이 \(K\)에서 같은 거듭제곱곱에 대응할 수 있는 것은 오직 지표 \(n\)과 \((n-1)\)의 맞바꿈으로만 서로 다를 때이다. 예컨대 \(G\)의 지표 \((n-1)\)에 관한 차수가 \(\varrho\), 지표 \(n\)에 관한 차수가 \(\sigma\)라 하고, \[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\] 를 \(G\)의 한 거듭제곱곱에서 \((n-1)\) 및 \(n\)과 연결된 지표들이라 하자. (11)에 따라 부정원 \(\xi_{n-1,n}\)이 \(G\)에 나타나지 않으므로 그 개수는 \(\varrho+\sigma\)이다. 정규화에 따라 그 거듭제곱곱은 \[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\] 꼴이고, \(P(\xi_{ik})\)에는 지표 \(n\)과 \((n-1)\)가 더는 나타나지 않는다. \(i\ne j\)일 때 \(n\)과 \((n-1)\)를 맞바꾸면 인수 \(\xi_{in}\xi_{j,n-1}\), \(i<j\)가 생긴다. 그러면 \(j,n-1\)이 \(i\)와 \(n\) 사이에 놓여 그 항은 정규화되어 있지 않다. 따라서 \(G\)는 \emph{고정된 \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\)와 고정된 \(P\)에 대하여 오직 하나의} 거듭제곱곱을 포함한다. 이로써 \(G\)의 서로 다른 거듭제곱곱들에는 \(K\)의 서로 다른 거듭제곱곱이 대응함이 증명되었다. \srcnumdisplay[3.6em]{(13)}{\text{따라서 }K(\xi_{ik})\equiv0\pmod p\text{이면 }G(\xi_{ik})\equiv0\pmod p.
}

\[
        F((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]
\] 에서 (10)과 (2)에 따라 \srcnumdisplay[3.6em]{(14)}{F_0((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}]
} 이 따라온다. 여기에 \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\)을 특수화하고 (11), (12)를 쓰면 \srcnumdisplay[3.6em]{(15)}{K((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}].
} 이다. \(K(\xi_{ik})\)는 \NFolio{15}{153}정규화되어 있고 지표가 \((n-1)\)개뿐이다. 따라서 a)와 b)의 (9)에서 증명한 결과를 (15)에 적용하면 \[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}]
\] 이라고 둘 수 있고, (13)에 따라 \[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}].
\] 이 따라온다. 그러므로 (11)에 따라 \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}F_1(\xi_{ik})\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}],
\] 이다. \((n,n-1)\not\equiv0\pmod p\) [\(\alpha,\beta\)에 관하여 항등적으로]이므로 (14)에서 \[
        F_1((ik))\equiv0\pmod p\quad [\text{\(\alpha,\beta\)에 관하여 항등적으로}];
\] 도 따라온다. 여기서 \(F_1(\xi_{ik})\)는 다시 정규화되어 있고, \(\xi_{n-1,n}\)에 관한 차수가 \(F_0\)보다 낮다. 이 절차를 유한번 반복하면 \[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\] 이고, \(F_\lambda\)의 \(\xi_{n-1,n}\)에 관한 차수는 0이므로 방금 증명한 결과에 따라 \(p\)를 법으로 0이 된다. 따라서 \srcnumdisplay[3.6em]{(16)}{\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}]\quad \text{또는}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{\(\xi_{ik}\)에 관하여 항등적으로}].
\end{array}
} 이다. 이로써 (2)의 역, 따라서 (1)이 증명되었다. 동시에 귀납추론에서 사용한 \(F_0(\xi_{ik})\)에 관한 더 강한 명제도 \(n\)개 지표의 경우에, 따라서 일반적으로 증명되었다.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~4. 유한군의 정수 계수 불변식의 유한성.}\end{center}\nopagebreak[4]\par\smallskip

나의 글 \NFolio{15}{154}“Der Endlichkeitssatz der Invarianten endlicher Gruppen”\srcfn{1)}{\emph{Math. Ann.} 77, 89쪽 (1915).}에서 제시한 초등적인 유한성 증명은 §~1의 특수 유한성 정리 III, IV를 사용하여 정수성까지 강화할 수 있다. 반면 Hilbert의 가군 기저 정리에 근거한 통상적 증명은 이 정수성을 주지 않는다. 정수 계수 가군 기저를 사용해도 군의 위수인 정수 \(h\)의 임의로 높은 거듭제곱이 분모에 나타나는 표현만 얻기 때문이다.

이하에서는 위 글의 기호를 그대로 따른다. 유한군 \(\frH\)가 행렬식이 0이 아닌 \(h\)개의 선형변환 \(A_1,\ldots,A_h\)로 이루어진다고 하자\srcfn{2)}{\(\frH\)가 한 추상 유한군과 한 단계 동형이라고 가정하는 것으로도 충분하다. 즉 \(A\) 가운데 어떤 변환행렬식이 0이 되면 \(\frH\)가 \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\) 꼴의 군과 상사이고, \(\mathfrak{G}\)의 치환행렬식들은 0이 되지 않는다고 하면 된다. 이 경우 \(\frH\)의 불변식은 \(\mathfrak{G}\)의 불변식과 일치하므로 행렬식의 비소멸 조건은 실제로 일반성을 제한하지 않는다.}. \(A_k\)는 선형변환 \[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\] 또는 줄여서 \((x^{(k)})=A_k(x)\)를 나타낸다. 따라서 군 \(\frH\)는 원소 \(x_1,\ldots,x_n\)으로 이루어진 열 \((x)\)를 원소 \(x_1^{(k)},\ldots,x_n^{(k)}\)으로 이루어진 열 \((x^{(k)})\)들로 보낸다. 계수 \(a_{i\nu}^{(k)}\)는 \emph{대수적 정수}라고 가정한다. J.~Schur의 정리\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. 정리 VII. \emph{Math. Ann.} 71, 355쪽 (1912).}에 따라 각 유한 선형변환군은 \(a_{i\nu}^{(k)}\)들이 대수적 정수가 되는 군과 상사이므로, 이는 일반성을 제한하지 않는다.

군의 \emph{정수 계수 (절대)불변식}이란 \(x_1,\ldots,x_n\)의 다항함수로서 \(a_{i\nu}^{(k)}\)들이 생성하는 대수적 수체 \(\frK\)의 \emph{대수적 정수}들을 계수로 가지며 \(A_1,\ldots,A_h\)를 적용해도 항등적으로 바뀌지 않는 것을 뜻한다고 하자. 그러한 불변식 \(f(x)\)에 대해서는 \srcnumdisplay[3.6em]{(1)}{f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
} 이다. 역으로 \(h\)개 변수열 \((x^{(k)})\)의 각 정수 계수 대칭함수도 군의 정수 계수 불변식이 된다.

\(\omega_1,\omega_2,\ldots,\omega_\varrho\)를 \NFolio{15}{155}\(\frK\)의 모든 대수적 정수의 기저라 하자. 그러면 각 불변식은 \[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\] 로 나타낼 수 있고, \(f_1(x),\ldots,f_\varrho(x)\)는 유리정수 계수를 갖는다. (1)에 따라 \[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\] 이다. 여기서 각 합은 유리정수 계수를 갖는 \(h\)개 변수열 \((x^{(k)})\)의 대칭함수이다. 따라서 정리 III에 따라, 이 합들은 변수열들의 유한개의 유리정수 계수 대칭함수에 관한 유리정수 계수 다항함수로 나타난다. 이 기저함수 \(I_1(x),\ldots,I_\sigma(x)\)는 위의 결과에 따라 군의 정수 계수 불변식이 된다. 다만 \(\frH\)가 일반적으로 \(A\)와 함께 대수적으로 켤레인 모든 변환을 포함하지는 않으므로 그 계수는 일반적으로 \emph{대수적 정수}이다.

따라서 \srcnumdisplay[3.6em]{(2)}{h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
} 인 표현이 성립하고, \(G_1,\ldots,G_\varrho\)는 유리정수 계수를 갖는다.

이제 \(w_1,\ldots,w_\varrho\)를 부정원이라 하고, \[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\] 가 \(w_i=\omega_i/h\)라는 치환으로 표현 (2)의 불변식 \(f(x)\)에 대응하는 모든 \(w\)의 선형형식을 두루 취하게 하자. Hilbert의 정수 계수 가군 기저 정리에 따라 \srcnumdisplay[3.6em]{(3)}{L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
} 이고, \(A_i\)들은 유리정수 계수를 갖는다. 모든 \(L\)이 \(w\)에 관하여 선형이므로 \(A_i\)들에는 \(w\)가 더는 나타나지 않는다. 치환 \(w_i=\frac{\omega_i}{h}\)에 따라 \(L_1,\ldots,L_\tau\)에 각각 불변식 \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\)가 대응한다고 하자. 이 치환으로 (3)은 \srcnumdisplay[3.6em]{(4)}{f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
} 으로 넘어간다. 표현 (4)는 \(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \emph{가 군 \(\frH\)의 모든 정수 계수 불변식의 기저를 이루며, 각 불변식은 이 유한개의 불변식에 관한 유리정수 계수 다항함수로 나타남}을 보여 준다.

특히 군 \(\frH\)가 \NFolio{15}{156}각 변환 \(A\)와 함께, 대수적으로 켤레인 수계수를 갖는 모든 \(A',A'',\ldots\)도 포함한다는 성질을 가지면, \(h\)개 열 \((x^{(k)})\)의 유리정수 계수 대칭함수들은 \emph{유리정수} 계수를 갖는 \(x\)의 함수가 된다. 이는 특히 대칭함수들의 기저함수에 대해서도 성립한다. 따라서 \emph{유리정수} 계수를 갖는 불변식 \(f(x)\)로 제한하면 기저함수 \[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\] 도 유리정수 계수를 갖는다. 그러므로 일반적으로 군 \(\frH\)에 대해서는 충족되지 않는 이 특수한 가정 아래에서는, 유리정수 계수 불변식들의 부분영역에 대해서도 정수 계수의 유한성이 성립한다.

\makeatletter\tagsleft@false\makeatother

\PaperStart{16}{1920}{형식론에서의 급수전개에 관하여}\NFolio{16}{25}
\setcounter{footnote}{0}
\relax
\begin{center}
{\large 형식론에서의 급수전개에 관하여}\\[0.5em]
\textbf{(논문 “Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen”(Math. Ann. 77, 93쪽)의 제III절에 대한 보충과 정정.)}\\[0.65em]
지은이\\[0.25em]
에미 뇌터 (괴팅겐)\\[0.65em]
Math. Ann. 81 (1920), 25--30쪽
\end{center}

“형식론의 급수전개”란 잘 알려져 있듯이, 한편으로는 Clebsch--Gordan 급수전개---곧 두 이원 변수열을 포함하는 형식을 이 두 열의 행렬식의 거듭제곱에 따라 전개하는 것으로, 그 계수들은 \emph{하나}의 변수열만을 갖는 형식들의 편극이거나, 이와 같은 말로, $\Omega$-과정을 적용하면 0이 된다---를, 각각 $n$개의 변수로 이루어진 임의로 많은 열을 갖는 형식으로 일반화한 것을 뜻한다. 다른 한편으로는 “콤플렉스 좌표” $t_{ik}$에서 나타나는 정규형의 일반화로서, 서로 다른 단계의 양 $t_i, t_{ik}, t_{ikl}\ldots$를 동시에 포함하는 형식들을 정규형에 따라 전개하는 것을 뜻한다. 그런데 이 두 번째 종류의 전개는, 특히 Mertens와 Deruyts가 수행했듯이, 불변 미분연산에 의하여 첫 번째 전개에서 얻을 수 있다.\srcfn{1)}{4원 경우에는 F.~Mertens, “Über invariante Gebilde quaternärer Formen”, Sitzber. d. Ak. d. Wiss. Wien 98, 제IIa부 (1889). 일반 정규형은 J.~Deruyts, “Sur la réduction des fonctions invariantes dans le système des variables géométriques”, Bulletins de l'Ac. R. de Belgique 24 (1892)에 있다. 나는 이 논문을 알지 못한 채 Mertens를 정확히 따라 “Zur Invariantentheorie der Formen von $n$ Variabeln”, J. f. M. 139 (1910), §~7에서 정규형에 따른 일반 전개를 제시했다.}

첫째 종류의 여러 전개는 모두---이를테면 Math. Ann. 77, 앞의 글 III에서 간단히 개괄했듯이---각각 $n$개의 변수로 이루어진 $n$개 열의 형식을 이 열들의 행렬식의 거듭제곱에 따라 전개하는 데서 따라 나온다. 이때 계수들은 \emph{단지 $(n-1)$개 열만을 갖는 형식들의 편극이며, 그 형식들 자체도 원래 형식에서 편극과 $\Omega$-과정으로 유도된다}.\srcfn{2)}{앞의 글의 문헌 목록 참조. 그 뒤에 출판되었고 역시 형식적 방법에 바탕을 둔 논문으로 Schouten, “Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad”, Verslag Ak. Amsterdam 27 (1919), 1481쪽이 있다.} 원래의 Clebsch--Gordan \NFolio{16}{26}전개 $(n=2)$는 한 걸음 더 나아가, 거기 나타나는 특수한 편극연산들을 수치계수까지 포함하여 \emph{명시적으로} 제시하였다.

이제 내가 위의 논문---여기서는 급수전개를 좀 더 개념적으로 선형 형식족의 문제로 파악하였다---에 덧붙이고자 하는 것은, 수치계수를 제외하고는 \emph{명시적인 표현}이다. 이 표현은 일반 가군계에 관한 E.~Fischer의 연구\srcfn{3)}{E.~Fischer, “Über die Differentiationsprozesse der Algebra”, J. f. M. 148 (1917).}를 특수화하여 얻어진다.

이러한 포섭으로 이끄는 것은 $t_{ik}$에 관한 정규형의 해석이다. “콤플렉스 좌표” $t_{ik}$를 “선좌표” $
        p_{ik}=(x_i y_k-x_k y_i),
$ 로 바꾸면, $p_{ik}$들 사이의 항등관계 때문에 형식 $F(p_{ik})$의 표현은 더 이상 유일하지 않다. $F$의 계수들 사이에 $F$에 나타나는 $p_{ik}$의 거듭제곱곱들 사이와 같은 선형관계가 성립하도록 요구하면 유일성을 얻을 수 있다.\srcfn{4)}{Clebsch, “Über eine Fundamentalaufgabe der Invariantentheorie”, §~4, Abh. d. K.~G. d. Wissensch. zu Göttingen 17 (1872) 참조.} 그러므로 이 정규형 $\Phi$에 대하여 \srcnumdisplay[4.0em]{[1]}{\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[x,y\text{에 관하여 항등적으로}],\quad\text{또는}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}} 가 성립한다. 여기서 $M$은 $p_{ik}$들 사이의 모든 항등관계의 가군이다. 즉 $G(p_{ik})$가 $x,y$에 관하여 항등적으로 0이 되는 모든 형식 $G(t_{ik})$의 전체이다. $\Phi(t_{ik})$는 콤플렉스 좌표의 “정규형”이고, $M$의 기저함수들은 $t_{ik}$의 이차형식이다. 이 기저함수들의 인자들에 대하여 절차를 반복하면 완전한 급수전개가 생긴다. $t_i,t_{ik},t_{ikl},\ldots$가 동시에 나타나는 경우에도 같은 논의가 성립한다.

편극에 따른 전개도 비슷한 \protect\Example{20}사고 과정으로 환원할 수 있다. 이를테면 형식 $F(x,y,z)$에서 세 삼원 열 $x=(x_1,x_2,x_3),y,z$를, 단지 두 열의 선형결합으로 나타낼 수 있는 열 $\xi,\eta,\zeta$(이를테면 $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$)로 바꾸면, $F(\xi,\eta,\zeta)$의 표현은 다시 유일하지 않게 된다. 여기서도 계수들에 대하여, $F$에 나타나는 $\xi,\eta,\zeta$의 거듭제곱곱들에 대해서와 같은 선형관계를 요구할 수 있다. 그런데 여기서 모든 항등관계의 가군 $M$은 세 열의 행렬식 $\Delta=(xyz)$를 \NFolio{16}{27}기저함수로 가지므로(앞의 글 III, 보조정리 a)), [1] 대신 \srcnumdisplay[4.0em]{[2]}{\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[x,y\text{에 관하여 항등적으로}],\quad\text{또는}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}} 이 나타난다. $\Phi$는 편극으로 생겨남이 드러나며(앞의 글 공식 (2) 참조), 완전한 급수전개는 다시 반복으로 얻어진다.

따라서 두 경우 모두 정규형 $\Phi$의 구성은 다음 문제에 포함된다. $F(z)$의 부정원 $z_i$를 매개변수 $\xi$의 다항식 $f_i(\xi)$로 바꾸어 $F(f_i(\xi))$의 표현이 더 이상 유일하지 않게 되었다고 하자. 그러면 계수들 사이에 $F$에 나타나는 $f_i(\xi)$의 거듭제곱곱들 사이와 같은 선형관계가 성립하도록 하여 유일성을 정하고자 한다. 따라서 \srcnumdisplay[4.0em]{[3]}{\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\xi\text{에 관하여 항등적으로}],\quad\text{또는}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}} 이며, 여기서 $M$은 $f_i(\xi)$들 사이의 모든 항등관계의 가군이다.

E.~Fischer는 앞에서 인용한 논문의 §~11, I에서 이 정규형 $\Phi(z)$에 대하여, 수치계수를 제외하고는 \emph{명시적인} 전개를, 더구나 선형연산에 의하여 제시하였다. 동시에 서론 III과 §~6 II에서는 $M$에 속하는 차 $F-\Phi$도, 가군 기저를 안다는 가정 아래, 같은 뜻에서 명시적인 식으로 주었다. §~11 II에서 이 전개들을 결합하여 공식 [3]을 명시적인 표현으로 바꾸어 놓았다. 아직 정해지지 않은 수치계수를 구하는 문제는 같은 논문의 §~12에 따라 선형연산들의 고윳값과 고유함수를 구하는 문제(공식 82)와 같다.

이제 1에서는 Fischer의 공식들을 편극에 따른 급수전개의 경우로 특수화하고, 반복을 통하여 급수전개를 얻는다. 이때 $\Phi$를 정하는 연산은 \emph{특정한} 편극연산으로 바뀐다. 이는 위에서 말한 종래의 서술보다 훨씬 정확하다. $F-\Phi$를 정하는 연산에는 행렬식 $\Delta$와의 곱셈과 $\Omega$-과정이 섞여 나타난다. 통상적인 비명시적 꼴을 얻으려면 $\Omega\Delta$를 편극연산들로 나타낼 수 있다는 점도 사용해야 한다.

이 자리에서 정정 하나를 덧붙인다. 나는 앞의 글에서(101쪽, 위에서 6행) 이원 영역에서만 성립하는 항등변형---$\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$---을 \NFolio{16}{28}실수로 일반적으로 성립한다고 가정하였고, 이로써 [2]의 정규형 $\Phi$의 식을 주는 기본공식 (2)에서 급수전개 (3)으로 넘어갔다. 따라서 그곳의 고찰로부터는 공식 (2)와 그 특수한 경우인 환원정리 (1)만 얻어지며, 차 $F-\Phi$의 명시적인 식이 없으므로 급수전개를 정당화하는 데에는 충분하지 않다.

2에서도 마찬가지로 특수화를 통하여 [1]의 정규형 $\Phi(t_{ik})$, 더 일반적으로 정규형 $\Phi(t_i,t_{ik},t_{ikl},\ldots)$를 얻으며, 이는 알려진 명시적 공식들로 이어진다. 그러나 완전한 급수전개를 작성하려면 $M$의 가군 기저를 알아야 하므로, 여기서는 위에서 든 문헌의 불변식론적 방법이 낫다. 이 방법은 그 지식을 요구하지 않고, 오히려 급수전개를 이용하여 가군 기저를 주기 때문이다.

1. Fischer의 §~11(공식 (19)와 그다음 줄들)에 따르면 [3]의 정규형 $\Phi(z)$---그곳에서는 $N(\zeta)$---는 \srcnumdisplay[4.0em]{[4]}{\Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),} 로 주어진다. 여기서 상수 $a_1\ldots a_r$는 $f(\xi)$의 계수영역에 속하며 $F(z)$의 차수에만 의존한다. 연산자 $S$는 \srcnumdisplay[4.0em]{[5]}{\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}} 로 정의된다.\srcfntext{5)}{공식 (75) 참조. [3]의 경우 합 $\alpha$는 $p$차원의 모든 거듭제곱곱에 걸치므로 (75)는 [5]로 특수화된다.} [2]에서 $F$를 $z$만에 관한 $p$차원의 형식으로 보면 $f_i(\xi)$는 $\lambda_1x_i+\lambda_2y_i$로 특수화되고, 따라서 \[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y);\quad
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\] 이, 또는 편극연산으로 쓰면(앞의 글 II, 2와 3 참조. 약기법에 대해서도 그러하다) \srcnumdisplay[4.0em]{[6]}{SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p F(x,y,z),} 이 된다. [4]\emph{와} [6]\emph{에 의하여 원하는} $\Phi(x,y,z)$\emph{의 명시적인 식이 주어진다}. 동시에 $\Phi(x,y,z)$는 처음에 말한 일반형(앞의 글 (2)의 $\sum PH$), 곧 두 열에만 의존하고 $F$에서 편극연산으로 얻어지는 식들의 편극에 포섭된다. 아직 정해지지 않은 계수 $a_i$는 유리수이다. 여기서는 $f_i(\xi)$가 유리정수 계수를 갖기 때문이다. [2]를 \srcnumdisplay[4.0em]{[2a]}{F=\Phi+\Delta F_1,} 의 꼴로 쓰면, Fischer의 서론 III과 §~6 II(41쪽)에 제시된 공식을 특수화하여 \srcnumdisplay[4.0em]{[7]}{F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],} 이 나온다.\srcfntext{6)}{Kerim은 곧 출판될 에를랑겐 학위논문에서 이 특수화된 공식을 “관성형식”에 적용한다.} 여기서 $\alpha_i$들은 \NFolio{16}{29}다시 $F$의 차수에만 의존하는 유리수이다.

반복하면 \[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\] 를 얻으며, 각 $\Phi_i$는 $F_i$에 대응하는 정규형이다. $F_i$는 $z$에 관하여 $(p-i)$차이므로 [4]와 [6]에 의해 \srcnumdisplay[4.0em]{\vspace*{1.45em}[8]}{\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i;\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}F_i.
\end{gathered}} 이다. 공식 [7]에는 \[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{그리고 반복하여}
\] \srcnumdisplay[4.0em]{[9]}{\begin{gathered}
{}=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F\\
(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\end{gathered}} 가 대응한다. [8]\emph{과} [9]\emph{에 의하여 급수전개} \[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p
\]\emph{에서, 위에서 말한 의미로 명시적인 표현이 이루어졌다.}

{[}7]에 항등변형 $\Omega\Delta F=PF$를 적용하자. 여기서 $P$는 편극연산을 뜻한다.\srcfn{7)}{예를 들어 F.~Mertens, “Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten”, Monatsh. f. Math. u. Phys. 4, 공식 (5) 참조.} 이 연산들이 $\Omega$-과정과 교환하므로 알려진 공식 \[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF,
\] 를 얻는다. 이것과 [8] 또는 앞의 글의 고찰을 결합하면, 이를테면 앞의 글 (3)과 같은 알려진 급수전개의 서술이 나온다. 각각 $n$개의 변수로 이루어진 $n$개 열, $x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$을 다룰 때에는 이에 대응하여 $
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
$ 이고, $\Delta$와 $\Omega$도 $n$개 변수열에 맞추어 정의한다.

2. $F(t_i,t_{ik},t_{ikl},\ldots)$의 정규형에서는 $f_i(\xi),f_{ik}(\xi),\ldots$가 1차, 2차에서 $(n-1)$차까지의 행렬식 \[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\] 으로 주어진다. 따라서 [5]를 특수화하면 \[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr);\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\] 를 얻는다. 여기서 $\lambda_1,\lambda_2\ldots$는 $t_i,t_{ik},\ldots$에 관한 차수이다.

\NFolio{16}{30}불변식론적 논의에서 다음 합동식이 나온다. $\Phi\equiv a_1SF\modu{M}$ 실제로 $F$의 계수에 선형인 모든 불변식은 $F$와 $M$의 형식들의 선형결합으로 나타낼 수 있으며, 특히 $M$에 속하지 않는 $SF$도 그렇다.\srcfn{8)}{예를 들어 내가 인용한 논문 “Zur Invariantentheorie der Formen von $n$ Variabeln”의 §~6 및 §~7, 2에서 따른다.} 정규형의 성질을 함께 쓰면 [4] 대신 간단한 관계 \srcnumdisplay[4.0em]{[10]}{\Phi=a_1SF=a_1S\Phi.} 를 얻는다. 두 번째 등식은 $S$를 적용하면 $M$의 모든 형식이 0이 되기 때문에 성립한다. 공식 [10]은 정규형 $\Phi$ 자체가 동시에 고유함수임을 보인다. 위의 불변식론적 논의에 따라, 동시에 $F$의 불변식인 다른 고유함수는 없다([10]에 대해서는 Deruyts의 공식 (10), (10')도 참조).

\begin{center}
\textbf{정정.}
\end{center}

1. 논문 “Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen”(Math. Ann. 77)의 121쪽 위에서 여덟째 줄, 위에서 아홉째 줄, 아래에서 열한째 줄에서 체 $(H,Y)$를 “체 $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$, 여기서 $Y',\ldots,Y^{(\lambda_0-1)}$는 $H$에 대한 $Y$의 켤레들이다”로 바꾸어야 한다. 이에 따라 120쪽 위에서 다섯째 줄과 121쪽 위에서 아홉째 줄에서도 $(H,y)$를 $(H,y,y',\ldots,y^{(\lambda_0-1)})$로 바꾸어야 한다.

2. 논문 “Gleichungen mit vorgeschriebener Gruppe”(Math. Ann. 78)에서 Hilbert의 기약성 정리를 서술한 222쪽 아래에서 셋째 줄의 “수체 $\Omega$”는 더 정확히 “\emph{유한 대수적} 수체 $\Omega$”라고 해야 한다. Ostrowski 선생이 이 점을 알려 주었다. 실제로 이를테면 \emph{모든} 대수적 수의 체에 대해서는 대수적 수 계수의 모든 방정식의 군이 항등군이다. 이에 따라 서론의 “임의의 유리성 영역”도 유한 대수적 수체에 유한개의 매개변수를 첨가하여 얻는 체 또는 그렇게 생긴 체의 한 중간체를 뜻한다.

\begin{center}
(1919년 9월 채택.)
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{전사한 K.~Hentzelt의 소거론 논문에 관하여}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{제11차 회의, 1921년 9월 23일 금요일, 오전 11시.}\\
(의장: Loewy.)
\end{center}

\begin{center}
\textbf{1. E.~Noether: 전사한 K.~Hentzelt의 소거론 논문에 관하여}
\end{center}

Kurt Hentzelt는 1914년 10월 이래 Dixmuiden 부근에서 실종되었으며, 사망자로 꼽지 않을 수 없다. 그가 빈틈없이 구성했으나 거의 이해할 수 없게 서술한 채 남긴 에를랑겐 학위논문의 가장 본질적인 부분을, 나는 자유롭게 다시 정리하여 조만간 Mathematische Annalen에 발표하고자 한다.

문제는 \emph{소거론의 일반적인 문제}, 곧 아이디얼 $\mathfrak M$에 속하는 모든 다항식의 공통 영점을 결정하는 것이다. 먼저 변수들에 부정원을 계수로 하는 선형변환을 가하면, 주된 결과는 다음과 같이 말할 수 있다.

\emph{아이디얼 $\mathfrak M$에는 하나의 종결식형 $
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots R^{(i)}(x_i\ldots x_n)\ldots R^{(n)}(x_n)\equiv 0(\mathfrak M)$을 유일하게 대응시킬 수 있으며, $R_{\mathfrak M}$은 $\mathfrak M$의 모든 영점에서, 그리고 오직 그 영점들에서만 0이 된다. $\mathfrak N$이 $\mathfrak M$의 약수이고 $R_{\mathfrak N}$과 $R_{\mathfrak M}$이 일치하면, $\mathfrak N$과 $\mathfrak M$ 자체도 일치한다.}

정리의 둘째 부분은 종결식형이 영점들을 \emph{특유한 중복도}로 준다는 것을 보여 준다. 이 부분은 $\mathfrak M$을 $x_1,\ldots x_{i-1}$의 거듭제곱곱들에 관한 선형형식 가군으로 볼 수 있다는 사실에 근거한다. 그러면 $x_{i+1},\ldots x_n$을 계수영역에 첨가할 때, $R_{\mathfrak M}$의 각 인자 $R^{(i)}(x_i\ldots x_n)$는 이 가군에 대한 해당 “기초가군”의 노름이 된다. 추상 아이디얼론을 끌어들이면 이에 대하여 다음과 같은 해석을 얻는다. $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$이 $\mathfrak M$의 으뜸아이디얼 $\mathfrak Q_\lambda$로의 분해이고 $\mathfrak L$이 $\mathfrak Q$의 보충부분이면, 아이디얼 $\mathfrak Q$에는 $R^{(i)}(x_i\ldots x_n)$의 으뜸인자 $Q^{(i)}(x_i\ldots x_n)$가 대응하며, 이는 위에서 말한 의미에서 $\mathfrak Q$에 대한 $\mathfrak L$의 노름을 나타낸다.

\PaperStart{19}{1921}{환영역에서의 아이디얼론}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries 환영역에서의 아이디얼론}\par
\vspace{0.7em}
지은이\par
\vspace{0.25em}
에미 뇌터 (괴팅겐)\par\smallskip\emph{Math. Ann. 83 (1921), 24--66쪽}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries 목차.}
\end{center}
\noindent \Historic{19-0}{서론.}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{§~1. \textbf{환영역, 아이디얼, 유한성 조건.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{§~2. \textbf{한 아이디얼을 유한개의 기약아이디얼의 최소공배수로 나타내기.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{§~3. \textbf{기약아이디얼로의 서로 다른 두 분해에서 성분수의 일치.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{§~4. \protect\Example{78}\textbf{으뜸아이디얼. 기약아이디얼로의 \protect\Example{77}서로 다른 두 분해에서 연관 소아이디얼의 유일성.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{§~5. \textbf{한 아이디얼을 극대 으뜸아이디얼들의 최소공배수로 나타내기. 연관 소아이디얼의 유일성.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{§~6. \textbf{한 아이디얼을 상대소-기약 아이디얼들의 최소공배수로 유일하게 나타내기.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{§~7. \textbf{고립아이디얼의 유일성.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{§~8. \textbf{한 아이디얼을 서로소-기약 아이디얼들의 곱으로 유일하게 나타내기.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{§~9. \textbf{가군으로의 고찰 확장. 기약가군으로의 분해에서 성분수의 일치.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{§~10. \textbf{다항식영역의 특수한 경우.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{§~11. \textbf{수론과 미분식 이론의 예.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{§~12. \textbf{기본인자론의 예.}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}서론.}\end{center}\nopagebreak[4]
이 논문의 내용은 \emph{유리정수의 분해정리, 또는 대수적 수체에서 아이디얼의 분해정리를 임의의 정역, 더 일반적으로는 환영역의 아이디얼로 옮기는 것}이다. 이 \NFolio{19}{25}옮김을 이해하기 위해 먼저 유리정수의 분해정리를 통상적인 정식화와 조금 다른 꼴로 적어 두자.

식 \[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\] 에서 소수의 거듭제곱 $q_i$들을 분해의 성분으로 보면, 이 성분들은 다음과 같은 특징을 갖는다.

1. 이들은 \emph{쌍마다 서로소}이다. 그러나 어느 $q$도 쌍마다 서로소인 수들의 곱으로 나타낼 수 없으므로, 이 뜻에서 기약성도 성립한다. 쌍마다 서로소라는 사실에서 곱 $q_1\cdots q_\sigma$가 최소공배수 $[q_1\cdots q_\sigma]$와 같다는 것도 따른다.

2. 임의의 두 성분 $q_i$와 $q_k$는 \emph{상대소}이다. 곧 $b\cdot q_i$가 $q_k$로 나누어지면 $b$가 $q_k$로 나누어진다. 이 뜻에서도 기약성이 성립한다.

3. 각 $q$는 \emph{으뜸}이다. 곧 곱 $b\cdot c$가 $q$로 나누어지지만 $b$는 나누어지지 않으면, $c$의 어떤 거듭제곱\footnote{이 거듭제곱을 언제나 첫째 거듭제곱으로 잡을 수 있으면, 잘 알려진 대로 소수를 얻는다.}이 나누어진다. 더 나아가 서로 다른 두 $q$의 곱은 더 이상 으뜸이 아니므로, 이 표현은 \emph{극대 으뜸성분들}에 의한 표현이다. 극대 으뜸성분들로의 분해에 관해서도 $q$들은 기약이다.

4. 각 $q$는 두 진약수의 최소공배수로 나타낼 수 없다는 뜻에서 \emph{기약}이다.

이 으뜸수 $q$와 소수 $p$의 관계는, 각 $q$마다 $q$의 약수이면서 그 어떤 거듭제곱이 $q$로 나누어지는 $p$가 하나, \protect\Example{99}그리고 (부호를 제외하면) 오직 하나 존재한다는 데 있다. 이것이 연관 소수이다. $p^\varrho$가 그런 거듭제곱 가운데 가장 낮은 것, 곧 $\varrho$가 $q$의 지수이면, 여기서는 특히 $p^\varrho$가 $q$와 같아진다. 이제 \emph{유일성 정리}는 다음과 같이 말할 수 있다.

\emph{한 유리정수를 기약인 극대 \protect\Example{79}으뜸성분 $q$들로 나타내는 서로 다른 두 분해에서는 성분수, 연관 소수들(부호를 제외하고), 그리고 지수들이 일치한다. $p^\varrho=q$이므로 $q$들 자체도 부호를 제외하고 일치한다.}

수 대신 그 수에서 유도되는 아이디얼, 곧 \NFolio{19}{26}$a$로 나누어지는 모든 수를 고찰하면 부호에서 생기는 부정성이 사라진다는 것은 잘 알려져 있다. 그러면 같은 정식화가 (유한) 대수적 수체의 아이디얼을 소아이디얼의 거듭제곱으로 유일하게 분해하는 정리에 그대로 적용된다.

이하에서는 (§~1) 각 아이디얼이 유한 아이디얼 기저를 갖는다는 \emph{유한성 조건}만을 만족하는 일반 환영역을 바탕으로 삼는다. 이러한 유한성 조건이 없으면 기약아이디얼과 소아이디얼이 존재하지 않을 수도 있다. 실제로 \emph{모든 대수적 정수}의 영역에는 \emph{소아이디얼로의 분해가 없다}.

성분 $q$의 네 가지 특징에 대응하여 일반적으로는 \emph{서로 구별되는 네 분해가 존재하며, 각 분해는 앞의 분해를 더 세분하여 얻어짐}이 드러난다. 서로소-기약 아이디얼로의 분해는 곱표현이고, 나머지 세 분해는 최소공배수에 의한 축약표현(§~2)이다. 으뜸아이디얼과 연관 소아이디얼 사이의 \emph{관계}도 유지된다. 기약아이디얼도 으뜸아이디얼이다. 각 으뜸아이디얼 $\ideal Q$에는 $\ideal Q$의 약수이고 그 어떤 거듭제곱이 $\ideal Q$로 나누어지는 연관 소아이디얼 $\ideal P$가 유일하게 정해진다. $\ideal P^\varrho$가 그러한 거듭제곱 가운데 가장 낮은 것, 곧 $\varrho$가 $\ideal Q$의 지수라고 해도 여기서는 $\ideal P^\varrho$와 $\ideal Q$가 일치할 필요가 없다. 이제 \emph{유일성 정리}는 다음과 같이 말한다.

\emph{분해 1과 2는 유일하다. 분해 3 또는 4의 서로 다른 두 표현에서는 성분수와 연관 소아이디얼들이 일치한다}\footnote{아마 지수들도 일치하며, 더 일반적으로 대응 성분들이 동형이라는 사실도 성립할 것이다.}\emph{. 성분들 가운데 나타나는 고립아이디얼(§~7)은 유일하게 정해진다.}

분해정리를 증명하기 위해 먼저 유한성 조건에서 Dedekind가 유한 수가군에 대하여 처음 말한 “유한사슬 정리”를 이끌어 내고, 그로부터 각 아이디얼을 유한개의 기약아이디얼의 최소공배수로 나타내는 분해 4를 얻는다. 한 성분의 가약성 개념을 바꾸어 쓰면 \emph{기약아이디얼로의 분해 4에 관한 기본 유일성 정리}가 나온다. 이어서 매번 유한개의 성분을 묶어 나머지 분해들로 올라가며, 그 유일성 정리들은 분해 4의 유일성 정리에서 따라온다.

끝으로 (§~9) 유한개의 기약성분에 의한 표현은 더 약한 \NFolio{19}{27}가정 아래에서도 성립함을 보인다. 환영역의 가환성은 필요하지 않고, 아이디얼 대신 그 영역에 관한 가군을 \protect\Example{66}고찰해도 충분하다. 이 더 일반적인 경우에도 서로 다른 두 분해에서 성분수는 일치한다. 반면 소와 으뜸이라는 개념은 가환성과 아이디얼 개념에 매여 있다. 그러나 비가환 영역의 아이디얼에서는 서로소라는 개념이 그대로 남는다.

실제로 서로 구별되는 네 분해가 나타나는 가장 간단한 환영역은 임의의 복소수 계수를 갖는 $n$변수 다항식 전체의 영역이다. 여기서는 각 분해를 대수도형의 거동으로 무리적으로 해석할 수 있고, 연관 소아이디얼에 관한 유일성 정리는 대수도형을 기약인 것들로 유일하게 분해할 수 있다는 소거론의 기본정리에 대응한다. 그 밖의 예는 다항식으로 이루어진 모든 유한 정역이다(§~10). 그러나 모든 짝수의 단순한 영역, 더 일반적으로 한 고정된 수로 나누어지는 모든 수의 영역에서도 이미 일부 분리된 분해의 예를 볼 수 있다(§~11). 비가환 영역의 아이디얼론의 한 예는 기본인자론(§~12)이 준다. 거기서는 기약아이디얼 또는 기약류로의 유일한 분해가 성립한다. 이 기약류들은 기본인자의 기약성분을 완전히 특징짓고, 보통의 기본인자론이 성립하지 않는 영역에서는 그 등가물로 볼 수도 있을 것이다.

기존 문헌에 관해서는 다음을 말해 둘 필요가 있다. 임의의 복소수 계수 또는 정수 계수를 갖는 다항식영역에서 극대 으뜸아이디얼로의 분해는 Lasker가 제시했고, Macaulay가 몇몇 점에서 더 발전시켰다.\footnote{E.~Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), 20쪽, 정리 VII, XIII. --- F.~S.~Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), 66쪽.} 두 사람은 모두 소거론, 곧 다항식이 기약다항식들의 곱으로 유일하게 표현된다는 사실을 이용한다. 그러나 대수적 수체의 아이디얼론에서 짐작할 수 있고 이 논문이 보여 주듯, 아이디얼의 분해정리들은 실제로 이 가정과 무관하다. Lasker와 Macaulay는 으뜸아이디얼도 소거론의 개념들을 바탕으로 정의한다.

기약아이디얼로의 분해와 상대소-기약 아이디얼로의 분해는 \NFolio{19}{28}다항식영역에 대해서도 문헌에서 주목되지 않은 듯하다. Macaulay에게서 고립된 으뜸아이디얼의 유일성에 관한 한 논평만을 찾을 수 있다.

다항식영역에서 서로소-기약 아이디얼로의 분해는 Schmeidler\footnote{W.~Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), 29쪽.}가 유한성 증명에 소거론을 사용하여 제시했다. 그러나 거기서는 유일성 정리가 아이디얼 자체가 아니라 아이디얼의 류에 대해서만 진술된다. 아이디얼 자체에 관한 이 유일성 정리는 비가환 다항식영역의 아이디얼을 다룬 공동논문\footnote{E.~Noether --- W.~Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), 1쪽.}에 있다. 그곳에서는 유한 아이디얼 기저만을 사용하므로 정리와 방법은 일반 환영역에서도 유지되며, 이 논문에 의해 성분수의 일치라는 점에서 더 날카롭게 만들 수 있다(§~11). 이 논문의 고찰은 두 앞선 논문의 개념구성을 크게 일반화하고 발전시킨 것이다. 두 논문의 핵심은 최소공배수에 의한 표현에서 잉여류계의 가법적 분해로 넘어가는 데 있다. 여기서는 서술을 간단히 하려고 다시 최소공배수를 사용한다. 그러면 가법적 분해에는 가약성 개념을 보충부분의 성질로 바꾸어 쓰는 것이 대응한다(§~3). 그러나 본질적으로 그 공동논문과 같은 고찰을 거치면, 여기에 제시한 모든 정리를 잉여류계와 어떤 부분계의 가법적 분해정리로 볼 수도 있다. 이 잉여류계는 처음에 바탕으로 삼은 환과 똑같이 일반적인 환을 이룬다. 실제로 임의의 환은 환원소들 사이의 모든 항등관계 전체에 대응하는 아이디얼의 잉여류계로 볼 수 있다. 또는 나머지 관계들을 영역 안에서도 성립한다고 가정하면, 이 관계들의 한 부분계에 대응하는 아이디얼의 잉여류계로도 볼 수 있다.

이 논평은 Fraenkel의 연구들이 어디에 놓이는지도 보여 준다.\footnote{A.~Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), 139쪽. Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), 121쪽.} Fraenkel은 네 분해가 일치하도록 제한조건(정칙원소의 존재, 그 원소들에 의한 나눗셈, 분해가능성 조건)을 부과한 환의 가법적 분해를 고찰한다. 네 분해가 일치하기 때문에, 아이디얼이 유한개의 \NFolio{19}{29}진약수만을 가져야 한다는 그의 유한성 조건도 --- 그는 일부 경우 이 조건을 쓰지 않기도 한다 --- 우리의 조건보다 더 강한 제한이 아니다. Fraenkel의 출발점은 본질적으로 대수적인 다른 목표들 때문에 정해진 것이며, 그는 대수적 확대를 통해 제한조건이 더 적은 일반적인 환들에 이른다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{환영역, 아이디얼, 유한성 조건.}
\end{center}\nopagebreak[4]

\textbf{1.} 바탕 영역 $\Sigma$는 추상적으로 정의된 (가환) \emph{환}이라 하자.\footnote{이 정의는 Fraenkel의 교수자격논문에서 제한조건 6, I, II를 빼고 가져온 것이다. 그 대신 덧셈의 교환법칙을 포함해야 했다. 따라서 이는 곱셈의 가역성을 제외한 체의 정의법칙들이다.} 곧 $\Sigma$는 원소 $a,b,c,\ldots,f,g,h,\ldots$들의 계로 이루어지고, 그 안에는 통상적인 조건들을 만족하는 한 관계가 \emph{상등}으로 정의되어 있으며, 두 연산(결합방식) \emph{덧셈}과 \emph{곱셈}에 의하여 임의의 두 환원소 $a$와 $b$에서 각각 합 $a+b$와 곱 $a\cdot b$라는 제3의 원소가 언제나 유일하게 얻어진다. 이때 환과, 그 밖에는 전혀 임의적인 이 연산들은 다음 법칙들을 만족해야 한다.
\begin{enumerate}
\item \emph{덧셈의 결합법칙: $(a+b)+c=a+(b+c)$.}
\item \emph{덧셈의 교환법칙: $a+b=b+a$.}
\item \emph{곱셈의 결합법칙: $(a\cdot b)\cdot c=a\cdot(b\cdot c)$.}
\item \emph{곱셈의 교환법칙: $a\cdot b=b\cdot a$.}
\item \emph{분배법칙: $a\cdot(b+c)=a\cdot b+a\cdot c$.}
\item \emph{제한 없이 유일한 뺄셈의 법칙.} 방정식 $a+x=b$를 만족하는 원소 $x$가 $\Sigma$에 오직 하나 존재한다. (이를 $x=b-a$로 나타낸다.)
\end{enumerate}
이 성질들에서 영원의 존재가 따른다. 그러나 환에 단위원이 있을 필요는 없으며, 어느 인자도 영이 아닌데 두 원소의 곱이 영이 될 수도 있다. 곱이 영이면 언제나 한 인자가 영이고, 그뿐 아니라 단위원도 갖는 환을 \emph{진정한 정역}이라 한다. 유한합 $a+a\ldots+a$에는 통상적인 약기호 $na$를 도입한다. 이때 정수 $n$은 환원소가 아니라 단지 약기호로 보아야 하며, $a=1\cdot a$, $na+a=(n+1)a$로 재귀적으로 정의된다.

\textbf{2.} $\Sigma$의 한 \emph{아이디얼} $\ideal M$\footnote{아이디얼은 대문자 독일체로 나타낸다. $\ideal M$은 보통 “가군” 또는 형식가군이라 불리는 다항식 아이디얼의 예를 떠올리게 하려고 택한 기호이다. 덧붙여 §§~1--3에서는 아이디얼 성질이 아니라 가군 성질만을 사용한다. 이에 관해서는 §~9를 보라.}이란 다음 두 조건을 만족하는 $\Sigma$ \NFolio{19}{30}원소들의 계를 뜻한다.
\begin{enumerate}
\item \emph{$\ideal M$은 $f$와 함께 $a\cdot f$도 포함한다. 여기서 $a$는 $\Sigma$의 임의의 원소이다.}
\item \emph{$\ideal M$은 $f$와 $g$와 함께 그 차 $f-g$도 포함한다.} 따라서 $f$와 함께 모든 정수 $n$에 대한 $nf$도 포함한다.
\end{enumerate}
$f$가 $\ideal M$의 원소이면 통상처럼 $f\equiv0(\ideal M)$으로 나타내고, \emph{$f$가 $\ideal M$로 나누어진다}고 말한다. $\ideal N$의 모든 원소가 동시에 $\ideal M$의 원소, 곧 $\ideal M$로 나누어질 때 \emph{$\ideal N$이 $\ideal M$로 나누어진다}고 말하며 $\ideal N\equiv0(\ideal M)$으로 쓴다. $\ideal N$의 \emph{진약수}란, $\ideal N$과 다른 원소를 포함하고 따라서 역으로 $\ideal N$로 나누어지지 않는 $\ideal M$을 말한다. $\ideal N\equiv0(\ideal M)$과 $\ideal M\equiv0(\ideal N)$에서 $\ideal N=\ideal M$이 따른다.

그 밖의 익숙한 개념들도 문자 그대로 \protect\Example{40}유지된다. 두 아이디얼 $\ideal A$와 $\ideal B$의 \emph{최대공약수} $\ideal D=(\ideal A,\ideal B)$는 $a$가 $\ideal A$의 모든 원소를, $b$가 $\ideal B$의 모든 원소를 돌 때 $a+b$ 꼴로 나타나는 원소 전체를 뜻한다. $\ideal D$는 다시 아이디얼이다. 무한히 많은 아이디얼의 최대공약수 $\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$도 매번 유한개의 아이디얼에서 택한 원소들의 합 $d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$으로 나타나는 모든 원소 $d$의 전체로 정의된다. 여기서도 $\ideal D$는 다시 아이디얼이다.

특히 아이디얼 $\ideal M$이 유한개의 원소 $f_1,f_2,\ldots,f_\varrho$를 포함하고 \[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{즉}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\] 가 모든 $f\equiv0(\ideal M)$에 대하여 성립한다고 하자. 여기서 $a_i$들은 \emph{환영역}의 원소이고 $n_i$들은 정수이다. 그러면 $\ideal M$을 \emph{유한아이디얼}, $f_1,\ldots,f_\varrho$를 한 \emph{아이디얼 \protect\Example{45}기저}라 한다.

\emph{이하에서는 다음 유한성 조건을 만족하는 환 $\Sigma$만을 바탕으로 삼는다. $\Sigma$의 각 아이디얼은 유한아이디얼, 곧 아이디얼 기저를 갖는 아이디얼이다.}

\textbf{3.} 유한성 조건에서 이후의 모든 고찰의 바탕이 되는 다음 정리가 바로 따른다.

\textbf{정리 \protect\Example{93}I} (\emph{유한사슬 정리})\footnote{Dedekind가 수가군에 대하여 처음 진술하였다: Zahlentheorie, Suppl. XI, §~172, 정리 VIII (제4판). 우리의 증명과 “사슬”이라는 명칭은 그곳에서 가져왔다. 다항식 아이디얼에 대해서는 Lasker, 앞의 글 56쪽(보조정리)에 있다. 그러나 두 경우 모두 이 정리는 산발적으로만 쓰였다. 우리의 적용은 모두 \emph{선택공리}에 바탕을 둔다.}: \emph{$\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$가 $\Sigma$의 가산무한 아이디얼계이고 각 아이디얼이 바로 다음 아이디얼로 나누어진다면, 어떤 유한한 지표 $n$부터 모든 아이디얼은 동일하다: $\ideal M_n=\ideal M_{n+1}=\cdots$. 달리 말하면 $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$가 각 아이디얼이 바로 앞 아이디얼의 진약수인 단순순서 아이디얼사슬을 이루면, 이 사슬은 유한 단계에서 끝난다.}

실제로 $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$를 \NFolio{19}{31}이 계의 최대공약수라 하고, 유한성 조건에 의해 언제나 존재하는 $\ideal D$의 기저를 $f_1\ldots f_k$라 하자. 나누어진다는 가정에 따라 $\ideal D$의 각 원소는 동시에 사슬의 한 아이디얼에 속한다. 실제로 \[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\] 이면 $g\equiv0(\ideal M_s)$이고, 따라서 $f\equiv0(\ideal M_s)$이다. $f$가 더 많은 성분의 합일 때도 마찬가지이다. 그러므로 어떤 유한한 지표 $n$이 존재하여 \[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\] 이 된다. 역으로 $\ideal M_n\equiv0(\ideal D)$이므로 $\ideal M_n=\ideal D$이다. 더 나아가 \[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\] 이므로 모든 $i$에 대하여 $\ideal M_{n+i}=\ideal D=\ideal M_n$이다. 이로써 정리가 증명되었다.

역으로 이 정리에서 다시 아이디얼 기저의 존재가 따라온다는 점도 주목하자. 따라서 \emph{유한성 조건을 이렇게 기저를 쓰지 않는 꼴로} 진술할 수도 있었다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{한 아이디얼을 유한개의 기약아이디얼의 최소공배수로 나타내기.}
\end{center}\nopagebreak[4]

\protect\Example{56}아이디얼 $\ideal B_1,\ideal B_2,\ldots,\ideal B_k$의 \emph{최소공배수} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$를 통상처럼 $\ideal B_1$로도, $\ideal B_2$로도, $\ldots$, $\ideal B_k$로도 나누어지는 모든 원소의 전체로 정의하자. 기호로 쓰면 \[
 f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{이면}\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k])
\] 이고, 그 역도 성립한다. 최소공배수는 다시 아이디얼이다. 아이디얼 $\ideal B_i$들을 이 \emph{분해의 성분}이라고도 한다.

\textbf{정의 I.} \emph{표현 $\ideal M=[\ideal B_1\cdots\ideal B_k]$에서 어느 $\ideal B_i$도 나머지 아이디얼들의 최소공배수 $\ideal A_i$의 약수가 아니고, 어느 $\ideal B_i$도 진약수로 바꿀 수 없으면 이 표현을 축약표현이라 한다.\footnote{축약되지 않은 표현의 한 예는 모든 지수 $\lambda\ge2$에 대한 $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$이다. $\lambda=1$에 대응하는 표현 $[(x),(x^2,y)]$은 그에 대응하는 축약표현이다. (전쟁에서 전사한 K.~Hentzelt가 으뜸아이디얼로의 분해가 유일하지 않음을 보여 주는 가장 간단한 예로 이 표현을 알려 주었다.)} 두 조건이 아이디얼 $\ideal B_i$에 \NFolio{19}{32}대해서만 만족되면 이 표현을 $\ideal B_i$에 관하여 축약되었다고 한다. 최소공배수 $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$를 $\ideal B_i$의 보충부분이라 한다. 첫째 조건만을 만족하는 표현을 최단표현이라 한다.}

이제 한 아이디얼을 최소공배수로 나타낼 때에는 다음 정리에 따라 축약표현만 고찰하면 충분하다.

\textbf{보조정리 I.} \emph{한 아이디얼을 유한개의 아이디얼의 최소공배수로 나타낸 모든 표현은 적어도 한 가지 방식으로 축약표현으로 바꿀 수 있다. 특히 연속적인 분해로 그러한 표현을 얻을 수 있다.}

실제로 $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$가 $\ideal M$의 임의의 표현이라고 하자. 남겨 둔 아이디얼들의 최소공배수를 나누는 $\ideal B_i^*$들을 차례로 버린다. 나머지 아이디얼들도 여전히 $\ideal M$을 주므로, 이렇게 생긴 표현 \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\] 에서는 첫째 조건이 만족되고, 따라서 이 표현은 최단표현이다. 어느 $\ideal B_i$를 진약수로 바꾸어도 이 조건은 유지된다. 둘째 조건은 유한사슬 정리(정리 I)에 따라 언제나 만족시킬 수 있다. 실제로 \[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\] 라고 하자. 여기서 각 $\ideal B_i^{(\nu)}$는 바로 앞 아이디얼의 진약수이다. 그러면 이 정리에 따라 사슬 $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$는 유한 단계에서 끝나야 한다. 따라서 표현 $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$에서는 $\ideal B_i^{(n)}$을 그 진약수로 바꿀 수 없다. $\ideal A_i$를 진약수로 바꾸면 이 사실은 더욱 분명히 유지된다. 그러므로 이미 축약된 $\ideal B$들을 포함하여 매번 보충부분을 만들면서 이 절차를 각 $\ideal B_i$에 차례로 적용하면 축약표현을 얻는다.\footnote{앞의 예는 주어진 표현이 그러한 축약표현을 유일하게 정하지 않음을 보여 준다. $\lambda\ge2$일 때 $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$에는 $[(x),(x^2,y)]$뿐 아니라 임의의 $\mu$에 대한 $[(x),(x^2,\mu x+y)]$도 대응하는 축약표현이다.}

그러한 표현을 연속적으로 얻으려면, 각각 축약된 표현들 \[
 \ideal M=[\ideal B_1,\ideal C_1],\quad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\] 에서 생기는 표현 $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$도 축약되었음을 보이면 된다. 이를 위해서는 축약표현 \[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C];\qquad
 \ideal C=[\ideal C_1,\ideal C_2]
\] 에서 $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$도 축약되었음을 보이면 충분하다. 실제로 가정에 따라 어느 $\ideal B$도 \NFolio{19}{33}그 보충부분의 약수가 아니다. 어느 $\ideal C_i$가 그 보충부분의 약수라면, 둘째 축약표현에 따라 $\ideal C_1$와 $\ideal C_2$가 $\ideal C$의 진약수이므로, 첫째 표현에서 $\ideal C$를 진약수로 바꿀 수 있게 되어 가정에 어긋난다. 따라서 이 표현은 최단이다. 더 나아가 가정에 따라 어느 $\ideal B$도 진약수로 바꿀 수 없다. 어느 $\ideal C_i$를 진약수로 바꿀 수 있다면, $\ideal C$의 표현이 축약되어 있으므로 이는 $\ideal C$를 진약수로 바꾸는 것에 대응하여 다시 가정에 어긋난다. 이로써 \emph{보조정리가 증명되었다}.

\textbf{정의 II.} \emph{한 아이디얼 $\ideal M$은 두 진약수의 최소공배수로 나타낼 수 있으면 가약이라 하고, 그 반대의 경우에는 $\ideal M$을 기약이라 한다.}

이제 축약표현을 이용하여 유한사슬 정리인 정리 I로 다음을 증명한다.

\textbf{정리 II.} \emph{각 아이디얼은 유한개의 기약아이디얼의 최소공배수로 나타낼 수 있다.}\footnote{그러한 표현이 일반적으로 유일하지 않다는 것은 앞의 예 $(x^2,xy)=[(x),(x^2,\mu x+y)]$가 보여 준다. 두 성분은 임의의 $\mu$에 대하여 기약이다. 실제로 $(x)$의 모든 약수는 $(x,g(y))$ 꼴이며, 여기서 $g(y)$는 $y$의 다항식이다. 따라서 그러한 두 약수의 최소공배수도 이 꼴이고 $(x)$의 진약수가 된다. $(x^2,\mu x+y)$는 \emph{하나의} 약수 $(x,y)$만을 가지므로 반드시 역시 기약이다.}

실제로 임의의 아이디얼 $\ideal M$은 기약이거나 가약이다. 기약이면 $\ideal M=[\ideal M]$가 정리 II가 요구하는 표현이다. 가약이면 $\ideal M=[\ideal B_1,\ideal C_1]$이고, 여기서 $\ideal B_1,\ideal C_1$은 $\ideal M$의 진약수이며 보조정리 I에 따라 이 표현을 축약되었다고 가정할 수 있다. $\ideal C_1$에도 같은 양자택일이 성립한다. 곧 이것이 기약이거나, 축약표현 $\ideal C_1=[\ideal B_2,\ideal C_2]$가 존재한다.

계속하면 축약표현들의 열 \srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}} 을 얻는다. 사슬 $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$에서 각 $\ideal C_i$은 바로 앞 아이디얼의 진약수이므로 사슬은 유한 단계에서 끝난다. 따라서 $\ideal C_n$이 기약인 지표 $n$이 존재한다. 보조정리 I에 따라 표현 $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$도 축약되어 있다. 따라서 $\ideal C_n$은 보충부분 $\ideal A_n$의 약수가 될 수 없고, 표현 $\ideal M=[\ideal A_n,\ideal C_n]$에서 $\ideal C_n$을 진약수로 바꿀 수 없다. \NFolio{19}{34}필요하면 $\ideal A_n$을 진약수로 바꾸어\footnote{실제로 이 표현은 $\ideal A_n$에 관해서도 축약되어 있다. 이는 §~3의 보조정리 IV에서 보조정리 I의 역으로 증명한다.} 전체 표현을 축약하면, 모든 \emph{가약아이디얼이 한 기약아이디얼과 그 보충아이디얼의 최소공배수로 된 축약표현을 가짐}을 알 수 있다. 그러므로 (1)에서는 일반성을 잃지 않고 모든 $\ideal B_i$를 기약이라고 가정할 수 있다. 위의 논증을 되풀이하면 기약인 $\ideal C_n$의 존재를 얻고, 이로써 \emph{정리} II\emph{가 증명된다}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{기약아이디얼로의 서로 다른 두 분해에서 성분수의 일치.}
\end{center}\nopagebreak[4]

성분 수의 동일성을 증명하려면 먼저 한 아이디얼의 가약성 또는 기약성을 그 보충부분의 성질로 나타내야 한다. 이는 다음 정리가 해 준다.

\textbf{정리 III.}\footnote{정리 III은 Schmeidler와 Noether--Schmeidler의 논문들에서 가군으로부터 잉여군으로 넘어가는 과정에 대응한다(서론 참조). $\ideal A$는 잉여군에, $\ideal N_1$과 $\ideal N_2$는 그 잉여군이 분해되는 부분군들에 대응한다.} \emph{최단표현 $\ideal M=[\ideal A,\ideal C]$가 $\ideal C$에 관하여 축약되어 있다고 하자. 이때 $\ideal C$가 가약이기 위한 필요충분조건은 $\ideal M$의 진약수인 두 아이디얼 $\ideal N_1$와 $\ideal N_2$가 존재하여 다음을 만족하는 것이다.} \srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.} 또한 이로부터 다음이 따른다. \emph{조건 (2)가 성립하고 $\ideal C$가 기약이면, $\ideal N_i$ 중 적어도 하나는 $\ideal M$의 진약수가 아니며 $\ideal N_i=\ideal M$이다.}

$\ideal C=[\ideal C_1,\ideal C_2]$이고 $\ideal C_1,\ideal C_2$가 $\ideal C$의 진약수라고 하자. 그러면 \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\] 여기서 아이디얼 $[\ideal A,\ideal C_i]$는 $\ideal M$의 진약수이다. 그렇지 않으면 $[\ideal A,\ideal C]$가 $\ideal C$에 관하여 축약되어 있지 않기 때문이다. 또한 이 아이디얼들은 $\ideal A$로 나누어지므로 \emph{조건} (2)\emph{의 필요성이 증명되었다}. (표현 (2)는 축약되어 있지 않다. $[\ideal A,\ideal C_i]$를 $\ideal C_i$로 바꿀 수 있기 때문이다.)

이제 거꾸로 (2)가 성립한다고 하자. 아이디얼들을 \[
 \ideal C_1=(\ideal C,\ideal N_1);\qquad
 \ideal C_2=(\ideal C,\ideal N_2);\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\] 로 만든다. 그러면 $\ideal C$는 $\ideal C_1$과 $\ideal C_2$ 각각으로 나누어지고, 따라서 그 최소공배수 $\ideal C^*$로도 나누어진다. $\ideal C^*$가 $\ideal C$로 나누어짐을 보이기 위하여 \[
 f\equiv0(\ideal C^*);\ \text{따라서}\ f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2)
 \quad\text{또는}\quad f=c+n_1;\quad f=\bar c+n_2,
\] 라고 하자. 여기서 $c,\bar c,n_1,n_2$는 각각 $\ideal C,\ideal N_1,\ideal N_2$에 속하는 원소들이며, 특히 $n_i$는 $\ideal A$로 나누어진다. 따라서 차 \[
 g=c-\bar c=n_2-n_1
\] \NFolio{19}{35}는 $\ideal C$와 $\ideal A$ 양쪽으로 나누어지고, 따라서 $\ideal M$으로 나누어진다. 더 나아가 $n_1=n_2+m$이므로 $n_1$은(마찬가지로 $n_2$도) $\ideal N_1$과 $\ideal N_2$ 양쪽으로 나누어지고, 따라서 $\ideal M$으로 나누어진다. 그러므로 \[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\] 를 얻는다. 이때 $\ideal C_1$과 $\ideal C_2$는 $\ideal C$의 진약수이다. 실제로 $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$라면 $\ideal N_i$이 $\ideal C$로 나누어질 것이고, 따라서 $\ideal N_i$은 $\ideal A$로도 나누어지므로 가정에 어긋나게 $\ideal M$과 같아질 것이다. 이로써 $\ideal C=[\ideal C_1,\ideal C_2]$가 가약임이 밝혀졌고, \emph{정리} III\emph{이 증명되었다}.

거의 같은 논증이 다음 결과도 준다는 점을 덧붙여 둔다.

\textbf{보조정리 II.} \emph{최단표현 $\ideal M=[\ideal A,\ideal C]$에서 아이디얼 $\ideal C$를 진약수로 바꿀 수 있으면 $\ideal C$는 가약이다.}

실제로 \[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\] 이라고 하고 \[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\] 로 놓자. 그러면 다시 $\ideal C$가 $\ideal C^*$로 나누어진다. 또한 $f\equiv0(\ideal C^*)$로부터 \[
 f=c_1=a+c.
\] 를 얻는다. 따라서 차 $a=c_1-c$는 $\ideal A$와 $\ideal C_1$ 양쪽으로 나누어지고, 따라서 $\ideal M$으로 나누어진다. 그러므로 $c_1=c+m$; $f\equiv0(\ideal C)$; $\ideal C^*=\ideal C$이 된다.\par 가정에 따라 $\ideal C_1$과 $(\ideal A,\ideal C)$가 모두 $\ideal C$의 진약수이므로, 이로써 $\ideal C=\ideal C^*$가 가약임이 밝혀졌다.

따라서 \emph{기약}아이디얼 $\ideal C$는 진약수로 바꿀 수 없다.

이제 $\ideal M$을 (\emph{유한개의}) \emph{기약아이디얼의 최소공배수로 나타내는 서로 다른 두 최단표현} \[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\] \emph{이 주어졌다고 하자}. 보조정리 II 뒤의 주의에 따라 이 표현들은 동시에 \emph{축약되어} 있다. 먼저 다음을 증명한다.

\textbf{보조정리 III.} \emph{각 보충부분 $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$에 대하여 $\ideal M=[\ideal A_i,\ideal D_j]$가 되게 하는 아이디얼 $\ideal D_j$가 존재한다.}

실제로 $\ideal M=[\ideal D_1,\ideal C_1]$, $\ideal C_1=[\ideal D_2,\ideal C_{12}]$ 등으로 놓으면 \[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\] \NFolio{19}{36}을 얻는다. 여기서 $\ideal N_1=[\ideal A_i,\ideal D_1]$, $\ideal N_2=[\ideal A_i,\ideal C_1]$에 대하여 정리 III의 조건 (2)가 성립한다. 실제로 $\ideal M=[\ideal A_i,\ideal B_i]$는 $\ideal B_i$에 관하여 축약되어 있고 최단표현이다. 그런데 $\ideal B_i$가 \emph{기약}이라고 가정했으므로 반드시 $\ideal N_i$ 중 하나가 $\ideal M$과 같아야 한다.

$\ideal N_1=\ideal M$이면 보조정리가 증명된다. $\ideal N_2=\ideal M$이면 그에 따라 $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$가 되고, 같은 논증에 의하여 여기서도 한 성분이 $\ideal M$과 같아야 한다. 이 과정을 계속하면 $j<l$일 때 $\ideal M=[\ideal A_i,\ideal D_j]$가 되거나, 아니면 $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$가 된다. $\ideal C_{1\ldots l-1}=\ideal D_l$이므로 이로써 \emph{보조정리가 증명되었다}.

이제 이로부터 다음을 얻는다.

\textbf{정리 IV.} \emph{한 아이디얼을 기약아이디얼들의 최소공배수로 나타내는 서로 다른 두 최단표현에서 성분의 수는 같다.}

실제로 $i=1$에 대하여 보조정리로부터 \[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 =[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\] 를 얻는다. 이제 두 분해 \[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\] 를 생각하고, $\ideal B_2$의 보충부분 $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$에 관하여 위의 논증을 반복하면 \[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
           =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k];
\] 를 얻으며, 이 절차를 계속하면 \[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\] 가 된다. 가정에 따라 표현 $\ideal M=[\ideal D_1\cdots\ideal D_l]$은 최단이므로 어느 $\ideal D$도 생략할 수 없다. 따라서 $\ideal D_{j_i}$들 가운데 \emph{서로 다른} 것들이 모든 $\ideal D$를 빠짐없이 포함해야 하며, 이에 따라 $k\ge l$이다. 보조정리와 이어지는 모든 논증에서 $\ideal B$와 $\ideal D$를 서로 바꾸면 마찬가지로 $l\ge k$를 얻는다. 그러므로 $k=l$이고, 이로써 \emph{성분 수의 동일성}이 증명되었다. 또한 이로부터 아이디얼 $\ideal D_{j_i}$들이 모두 서로 다름을 알 수 있다. 그렇지 않으면 $\ideal D_{j_i}$들로 된 최단표현에 $k$개보다 적은 성분이 나타날 것이기 때문이다. 따라서 지표를 $\ideal D_{j_i}=\ideal D_i$가 되도록 정할 수 있다. 같은 이유로 모든 중간표현 $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$도 최단이고, 따라서 보조정리 II 뒤의 주의에 따라 축약되어 있다.

성분 수의 동일성은 다음 보조정리를 통하여 보조정리 I의 역을 준다.

\textbf{보조정리 IV.} \emph{축약표현의 성분들을 여러 묶음으로 모으고 각 묶음의 최소공배수를 취하면, 그 결과로 생기는 표현도 축약되어 있다. 다시 말해 축약표현} \[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\] \emph{에서 $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$로 놓으면 $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$도 축약되어 있다.}

먼저 $\ideal N_i$는 그 보충부분 $\ideal L_i$의 약수가 \NFolio{19}{37}될 수 없다. 실제로 이것의 약수 $\ideal C_{ij}$ 가운데 어느 것도 그러하지 않기 때문이다. 따라서 이 표현은 최단이다. $\ideal N_i$를 진약수로 바꿀 수 없음을 보이기 위하여 각 $\ideal C$를 그 기약아이디얼 $\ideal B$들로 분해한다.\footnote{여기서는 언제나 $\ideal B$들로 된 최단표현, 따라서 축약표현을 뜻한다.} 그러면 보조정리 I에 따라 축약된 표현들 \[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\] 을 얻는다. 이제 $\ideal M=[\ideal N_i^*,\ideal L_i]$가 $\ideal N_i^*$에 관하여 축약되어 있고, $\ideal N_i^*$가 $\ideal N_i$의 \emph{진}약수라고 하자. 보조정리 II에 따라 \[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)];
\] 이다. 이 표현은 반드시 $\ideal N_i^*$에 관하여 축약되어 있다. 그렇지 않으면 $\ideal M$에서도 $\ideal N_i^*$를 진약수로 바꿀 수 있기 때문이다. 이제 필요하면 $(\ideal N_i,\ideal L_i)$도 진약수로 바꾸어 $\ideal N_i$의 축약표현을 얻는다. $\ideal N_i$의 이 두 성분을 기약아이디얼들로 분해하면, $\ideal N_i$의 기약아이디얼 수 $\lambda_i$는 두 성분의 기약아이디얼 수의 합이 된다. 따라서 진약수 $\ideal N_i^*$에 대응하는 기약아이디얼의 수는 반드시 $\lambda_i$보다 작다. 그러면 $\ideal M=[\ideal N_i^*,\ideal L_i]$를 기약아이디얼들로 분해할 때에도 아이디얼의 수가 $\sum_i\lambda_i$보다 작아지므로, \emph{성분 수의 동일성에 모순된다}. 특수한 경우 $\sigma=2$로부터 표현 $\ideal M=[\ideal N_i,\ideal L_i]$가 보충부분 $\ideal L_i$에 관해서도 축약되어 있음이 또한 따른다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{으뜸아이디얼. 기약아이디얼로의 서로 다른 두 분해에서 연관 소아이디얼의 유일성.}
\end{center}\nopagebreak[4]

이하에서는 으뜸아이디얼과 기약아이디얼 사이의 관계를 다룬다.

\textbf{정의 III.} \emph{$a\cdot b\equiv0(\ideal Q)$, $a\not\equiv0(\ideal Q)$로부터 반드시 $b^\varkappa\equiv0(\ideal Q)$가 따르고 지수 $\varkappa$가 유한한 수이면, 아이디얼 $\ideal Q$를 으뜸아이디얼이라 한다.}

이 정의는 다음과 같이 말할 수도 있다. 곱 $a\cdot b$가 $\ideal Q$로 나누어지면 한 인자가 나누어지거나, 각 인자의 어떤 거듭제곱이 나누어진다. \emph{특히 $\varkappa$가 언제나 1과 같으면 그 아이디얼을 소아이디얼이라 한다.}

으뜸아이디얼(또는 소아이디얼)의 \NFolio{19}{38}정의와 기저의 존재로부터, 아이디얼의 곱만을 사용하는 다음 정의를 얻는다.\footnote{두 아이디얼의 곱 $\ideal A\cdot\ideal B$는 통상적으로 원소 $a\cdot b$ 전체와 그 유한합들로 이루어진 아이디얼을 뜻한다.}

\textbf{정의 IIIa.} \emph{$\ideal A\cdot\ideal B\equiv0(\ideal Q)$, $\ideal A\not\equiv0(\ideal Q)$로부터 반드시 $\ideal B^\lambda\equiv0(\ideal Q)$가 따르면 아이디얼 $\ideal Q$를 으뜸아이디얼이라 한다. $\lambda$가 언제나 1과 같으면 그 아이디얼을 소아이디얼이라 한다. 따라서 소아이디얼 $\ideal P$에 대해서는 $\ideal A\cdot\ideal B\equiv0(\ideal P)$, $\ideal A\not\equiv0(\ideal P)$로부터 언제나 $\ideal B\equiv0(\ideal P)$가 따른다.}

IIIa에서 $\ideal A=(a)$, $\ideal B=(b)$로 놓으면 정의 III이 특수한 경우로 포함되므로, IIIa에 따라 으뜸인 모든 아이디얼은 III에 따라서도 으뜸이다. 거꾸로 $\ideal Q$가 III에 따라 으뜸이고 IIIa의 가정 $\ideal A\cdot\ideal B\equiv0(\ideal Q)$가 성립한다고 하자. 그러면 $\ideal A\equiv0(\ideal Q)$이거나, 아니면 $a\cdot\ideal B\equiv0(\ideal Q)$이면서 $a\not\equiv0(\ideal Q)$인 원소 $a\equiv0(\ideal A)$가 적어도 하나 존재한다. 이제 $b_1\ldots b_r$가 $\ideal B$의 아이디얼 기저이면 $a\cdot b_i\equiv0(\ideal Q)$이므로 정의 III에 따라 \[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\] 를 얻는다. 또한 $
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r
$ 이므로 $\lambda=\varkappa_1+\cdots+\varkappa_r$로 놓으면 임의의 $\lambda$개의 원소 $b$의 곱이 $\ideal Q$로 나누어진다. 이로써 III에 따라 으뜸인 아이디얼이 정의 IIIa도 만족함이 증명되었다. 특히 소아이디얼 $\ideal P$의 경우에는 $a\cdot\ideal B\equiv0(\ideal P)$, 따라서 모든 $b\equiv0(\ideal B)$에 대하여 $a\cdot b\equiv0(\ideal P)$이고 $a\not\equiv0(\ideal P)$이면 $b\equiv0(\ideal P)$, 따라서 $\ideal B\equiv0(\ideal P)$가 따른다. 이로써 두 정의의 동치가 증명되었다.

으뜸아이디얼과 소아이디얼의 관계는 다음 관찰로 얻어진다. $p$의 어떤 거듭제곱이 $\ideal Q$로 나누어진다는 성질을 가진 모든 원소 $p$의 전체 $\ideal P$는 \emph{소아이디얼}을 이룬다. 먼저 $p_1$와 $p_2$와 함께 $a p_1$과 $(p_1-p_2)$도 이 성질을 가지므로 $\ideal P$가 아이디얼임은 분명하다. 또한 정의 IIIa에서 사용한 기저 논증에 따라 어떤 수 $\lambda$가 존재하여 $\ideal P^\lambda\equiv0(\ideal Q)$가 된다.

이제 \[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P),
\] 라고 하자. $\ideal P$의 정의에 따라 \[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q);
\] 이고, 따라서 $\ideal Q$의 정의에 따라 \[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{따라서}\qquad b\equiv0(\ideal P),
\] 이다. 이로써 $\ideal P$가 \emph{소아이디얼임이 증명되었다}. 또한 $\ideal P$는 $\ideal B$의 어떤 거듭제곱이 $\ideal Q$로 나누어진다는 성질을 가진 모든 아이디얼 $\ideal B$의 최대공약수로도 정의된다. 실제로 그러한 각 $\ideal B$는 정의에 따라 $\ideal P$로 나누어지므로, 이 $\ideal B$들의 최대공약수 $\ideal D$도 그러하다. 거꾸로 $\ideal P$ 자체가 그러한 아이디얼 $\ideal B$이므로 $\ideal D$로 나누어지고, 따라서 $\ideal P=\ideal D$이다. 그러므로 $\ideal P$는 \NFolio{19}{39}$\ideal Q$의 약수이고 그 어떤 거듭제곱이 $\ideal Q$로 나누어지는 소아이디얼이며, 이 성질로 유일하게 정해진다. 실제로 \[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q);
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\] 이면 \[
 \ideal P^\lambda\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P);
\] 이고, 소아이디얼의 성질에 따라 \[
 \ideal P\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}\equiv0(\ideal P);\qquad
 \ideal P=\bar{\ideal P}.
\] 를 얻는다. 정리하면 다음과 같다.

\textbf{정리 V.} \emph{각 으뜸아이디얼 $\ideal Q$에 대하여, $\ideal Q$의 약수이면서 그 어떤 거듭제곱이 $\ideal Q$로 나누어지는 소아이디얼 $\ideal P$가 유일하게 존재한다. $\ideal P$를 $\ideal Q$의 “연관 소아이디얼”이라 한다.}\footnote{역이 성립하지 않음은 예 $\ideal M=(x^2,xy)$가 보여 준다. 소아이디얼 $(x)$는 모든 조건을 만족하지만 $\ideal M$은 으뜸아이디얼이 아니다.} \emph{$\ideal P$는 어떤 거듭제곱이 $\ideal B$로 나누어지는 성질을 가진 모든 아이디얼 $\ideal B$의 최대공약수로 정의된다. $\ideal P^\varrho\equiv0(\ideal Q)$가 되게 하는 가장 작은 수를 $\varrho$라 하면, $\varrho$를 $\ideal Q$의 지수라 한다.}\footnote{유리정수 또는 대수적 정수의 영역에서와 달리 일반적으로 $\ideal P^\varrho=\ideal Q$가 되지 않음은 다음 예가 보여 준다. $\ideal Q=(x^2,y)$, $\ideal P=(x,y)$, $\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$이지만 $\ideal Q\not\equiv0(\ideal P^2)$이다. 따라서 $\ideal Q$는 $\ideal P^2$와 다르다.}

이제 으뜸성과 기약성 사이의 관계로서 다음을 증명한다.

\textbf{정리 VI.} \emph{으뜸아이디얼이 아닌 모든 아이디얼은 가약이다. 다시 말해 모든 기약아이디얼은 으뜸아이디얼이다.}\footnote{역이 성립하지 않음은 예를 들어 $\lambda\ge2$일 때 $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$가 보여 준다. 여기서 $\ideal Q$는 으뜸이지만 가약이다. $\ideal Q$가 으뜸임은 이 아이디얼이 $x,y$의 모든 $\lambda$차 거듭제곱곱을 포함한다는 데서 따른다. 따라서 상수항이 없는 모든 다항식의 어떤 거듭제곱은 $\ideal Q$로 나누어진다. 그런데 $a\cdot b\equiv0(\ideal Q)$에서 다항식 $b$가 상수항을 포함한다면, 즉 모든 $\varkappa$에 대하여 $b^\varkappa\not\equiv0(\ideal Q)$이면, $\ideal Q$의 기저다항식들이 동차이므로 $a\cdot b$의 각 동차성분이 $\ideal Q$로 나누어진다는 사실에서 $a$가 $\ideal Q$로 나누어져야 한다.}

$\ideal K$가 \emph{으뜸이 아닌} 아이디얼이라고 하자. 그러면 정의 III에 따라 적어도 한 원소쌍 $a,b$가 존재하여 \srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{(모든 }\varkappa\text{에 대하여)}.} 를 만족한다. 이제 두 아이디얼 \[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\] 를 만든다. 이들은 (3)에 따라 $\ideal K$의 진약수이며, 또한 (3)에 따라 \srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).} 이다. 최소공배수 $\ideal K_0=[\ideal L_0,\ideal N_0]$의 원소 $f$에 대해서는 다음 둘 중 하나가 성립한다.

\emph{첫째,} \[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{즉}\qquad f\equiv a_1\cdot b\;(\ideal K)
\] \NFolio{19}{40}로부터 언제나 \[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\] 인 표현이 따른다. 그러면 (4)에 따라 $f\equiv0(\ideal K)$이고, 따라서 $\ideal K_0\equiv0(\ideal K)$이다. 또한 $\ideal K\equiv0(\ideal K_0)$이므로 $\ideal K=\ideal K_0$이다. 이로써 $\ideal K$가 \emph{가약}임이 증명된다.

\emph{둘째,} 그러한 $l_0$가 존재하지 않는 $f\equiv0(\ideal K_0)$가 적어도 하나 있다. 이때 이 $f$에 대응하는 $a_1$을 이용하여 \[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\] 를 만든다. $a_1\cdot b\equiv0(\ideal L_0)$이므로 (4)에 따라 \srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);} 도 성립하고, $\ideal L_1$은 $\ideal L_0$의 \emph{진}약수가 된다.

$\ideal K_1=[\ideal L_1,\ideal N_1]$의 원소 $f$에 대해서도 같은 양자택일이 성립한다.

\emph{첫째,} \[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\] 즉 \[
 \text{즉}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{이면 언제나}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\] 가 따른다. 그러면 (4')에 따라 $\ideal K=\ideal K_1$이다.

\emph{둘째,} 적어도 한 $f$에 대하여 그러한 $l_1$이 존재하지 않는다. 이 경우 $\ideal L_2=(\ideal L_1,a_2)$, $\ideal N_2=(\ideal K,b^{2^2})$를 만들게 되며, $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$이고 $\ideal L_2$는 $\ideal L_1$의 \emph{진}약수이다. 이 과정을 계속하여 일반적으로 \[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots;
\] \[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\] 로 정의한다. 여기서 $a_i$들은 어떤 $f$가 존재하여 \[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\] 즉 \[
 \text{즉}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{그러나}\qquad a_i\not\equiv0(\ideal L_{i-1})
\] 가 되도록 정해진다. 그러면 일반적으로 $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$이고, (3)에 따라 $\ideal N_i$는 $\ideal K$의 \emph{진}약수이며 $\ideal L_i$는 $\ideal L_{i-1}$의 \emph{진}약수이다. 따라서 유한사슬 정리인 정리 I에 따라 \emph{$\ideal L$들의 사슬은 유한 단계에서, 이를테면 $\ideal L_n$에서, 끝나야 한다}. 그러면 모든 $f\equiv0(\ideal L_n)$; $f\equiv0(\ideal N_n)$에 대하여 $l_n\equiv0(\ideal L_n)$인 $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$가 \NFolio{19}{41}된다. 따라서 위의 논증에 따라 $\ideal K=[\ideal L_n,\ideal N_n]$이며, \emph{이로써 $\ideal K$가 가약임이 증명되었다}.

방금 증명한 결과로부터 \emph{연관 소아이디얼의 유일성}을 다음과 같이 얻는다.

\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\] 가 $\ideal M$을 기약아이디얼들의 최소공배수로 나타내는 두 최단표현이라고 하자. 이들은 축약되어 있으며, 정리 IV에 따라 성분의 수도 같다. 또한 정리 IV에 따라 거기서 나타난 중간표현들은(그곳에서 언급했듯 지표를 $j_i=i$로 놓을 수 있다) \[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\] 처럼 최단표현이다. 따라서 \[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i);
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\] 이다. 이제 정리 VI에 따라 기약아이디얼 $\ideal B_i$와 $\ideal D_i$는 으뜸이므로, 두 수 $\lambda_i$와 $\mu_i$가 존재하여 \srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).} 가 된다. $\ideal B_i$와 $\ideal D_i$의 연관 소아이디얼을 각각 $\ideal P_i$, $\bar{\ideal P}_i$라 하자. 곧 $\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$, $\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$라 하자. 그러면 (5)에 따라 \[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\] 이고, 소아이디얼의 성질에 따라 \[
 \ideal P_i\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i);
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\] 를 얻는다. 이로써 다음이 증명되었다.

\textbf{정리 VII.} \emph{한 아이디얼을 기약아이디얼들의 최소공배수로 나타내는 서로 다른 두 최단표현에서 연관 소아이디얼들은 서로 일치한다. 그 가운데 같은 소아이디얼이 나타날 수도 있으며, 각 분해에서 같은 횟수로 나타난다.\footnote{이를테면 주 ${}^{19})$의 예, 곧 $\lambda\ge2$일 때 $(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$가 이를 보여 준다. 여기서 두 연관 소아이디얼은 $(x,y)$이다.} 따라서 두 표현의 아이디얼들은 적어도 한 가지 방식으로 쌍을 지어, 각 아이디얼 $\ideal B_i$의 어떤 거듭제곱이 짝지어진 $\ideal D_i$로 \NFolio{19}{42}나누어지고 그 역도 성립하게 할 수 있다. 그 수는 정리 IV에 따라 같다.}\footnote{기약아이디얼들 가운데 들어 있는 “고립” 아이디얼의 유일성에 대해서는 §~7을 참조하라.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{한 아이디얼을 극대 으뜸아이디얼들의 최소공배수로 나타내기. 연관 소아이디얼의 유일성.}
\end{center}\nopagebreak[4]

\textbf{정의 IV.} \emph{최단표현 $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$에서 모든 $\ideal Q$가 으뜸이지만 어느 두 $\ideal Q$의 최소공배수도 더 이상 으뜸이 아니면, 이 표현을 극대 으뜸아이디얼들의 최소공배수라고 한다.}

그러한 표현이 적어도 하나 언제나 존재한다는 사실은 $\ideal M$을 기약아이디얼들의 최소공배수로 나타내는 표현에서 따른다. 실제로 기약아이디얼들은 으뜸이다. 이미 극대 으뜸아이디얼들로 된 표현이거나, 아니면 어떤 두 아이디얼의 최소공배수가 다시 으뜸이다. 후자의 경우 아이디얼의 수가 하나 줄어들므로, 이 절차를 반복하면 유한 단계 뒤에 원하는 표현을 얻는다.

이 표현은 보조정리 IV에 따라 축약되어 있다. 거꾸로 극대 으뜸아이디얼들로 된 모든 축약표현은 $\ideal Q$들을 기약아이디얼들로 분해해 보면 이러한 방식으로 생긴다.

여기서 정리 VII로부터 그에 대응하는 유일성 정리를 얻으려면 연관 소아이디얼과의 관계를 다음과 같이 조사해야 한다.

\textbf{정리 VIII.} \emph{으뜸아이디얼 $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$가 모두 같은 연관 소아이디얼 $\ideal P$를 가지면, 그 최소공배수 $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$도 으뜸이고 $\ideal P$를 연관 소아이디얼로 가진다. 거꾸로 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$가 으뜸아이디얼 $\ideal Q$의 축약표현이면, 모든 $\ideal N_i$는 으뜸이고 $\ideal Q$의 연관 소아이디얼 $\ideal P$를 자신의 연관 소아이디얼로 가진다.}

주장의 첫 부분을 증명하기 위해 먼저 각 $i$에 대하여 $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$이면 $\ideal P^\tau\equiv0(\ideal Q)$도 성립함을 관찰하자. 여기서 $\tau$는 지표 $\varrho_i$들 가운데 가장 큰 것이다. 또한 $\ideal P$는 $\ideal Q$의 약수이므로, $\ideal Q$가 으뜸이기만 하면 $\ideal P$는 반드시 그 연관 소아이디얼이다. 이제 \[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);\qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{(모든 }k\text{에 대하여)}
\] 이면 \[
 \ideal B\not\equiv0(\ideal P);
 \quad\text{따라서}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\quad\text{(모든 }k\text{에 대하여)};
\] 이다. 그러므로 $\ideal A\equiv0(\ideal N_i)$이고, 따라서 $\ideal A\equiv0(\ideal Q)$이다. 이로써 $\ideal Q$가 으뜸이고 $\ideal P$가 그 연관 소아이디얼임이 증명되었다.

이제 거꾸로 먼저 \[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\] 를 \emph{으뜸}아이디얼 $\ideal N_i$들에 의한 $\ideal Q$의 최단표현이라 하고, $\ideal P_i$를 각각의 연관 소아이디얼이라 하자. 그러면 \[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q);\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\] (최단표현이므로)에서 \[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q);\qquad
 \text{또는}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\] 를 얻는다. 그런데 $\ideal P_i$는 \NFolio{19}{43}동시에 $\ideal Q$의 약수이므로, 각 $i$에 대하여 $\ideal P_i$는 $\ideal Q$의 연관 소아이디얼 $\ideal P$와 일치한다.

이제 \emph{모든 축약}표현 $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$에서 $\ideal N_i$들이 으뜸임을 보이는 일만 남았다.\footnote{여기서 축약표현이라는 가정이 본질적임은 축약되지 않은 다음 표현이 보여 준다. $\lambda\ge2$일 때 $\ideal Q=[x^2,xy,y^\lambda]=[(x^2,xy,y^2,yz),(x,y^\lambda)]$이다. 여기서 $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$는 위에서 증명한 바에 따라 으뜸이 아니다. 실제로 뒤의 표현은 으뜸아이디얼들로 된 최단표현이지만 연관 소아이디얼 $(x,y)$와 $(x,y,z)$가 서로 다르다. ($\ideal Q$가 으뜸임은 주 ${}^{19})$에 따른다.)} 이를 위해 $\ideal N_i$들을 그 기약아이디얼 $\ideal B$들로 분해하자. 이렇게 생긴 \emph{최단}표현 $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$에서는 각 아이디얼이 으뜸이고, 방금 증명한 결과에 따라 $\ideal P$를 연관 소아이디얼로 가진다. 그러면 위에서 증명한 정리의 첫 부분에 따라 각 $\ideal N_i$에도 같은 사실이 성립한다. 이로써 \emph{정리} VIII\emph{이 완전히 증명되었다}.

\textbf{보충.} 이로부터 \emph{소아이디얼은 반드시 기약}임이 또한 따른다. 실제로 축약표현 $\ideal P=[\ideal N,\ideal L]$에서 정리 VIII에 따라 $\ideal N\equiv0(\ideal P)$이고, $\ideal P\equiv0(\ideal N)$이기도 하므로 $\ideal P=\ideal N$이며 마찬가지로 $\ideal P=\ideal L$이다. $\ideal P$의 기약성은 직접 얻을 수도 있다. 실제로 $\ideal P=[\ideal N,\ideal L]$이면 $\ideal N\cdot\ideal L\equiv0(\ideal P)$이지만 $\ideal N\not\equiv0(\ideal P)$, $\ideal L\not\equiv0(\ideal P)$여서 소아이디얼의 정의 성질에 모순된다.

이제 \[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\] 가 $\ideal M$을 극대 으뜸아이디얼들의 최소공배수로 나타내는 두 축약표현이라고 하자. $\ideal Q$들을 기약아이디얼 $\ideal B$들로, $\bar{\ideal Q}$들을 그에 대응하여 기약아이디얼 $\ideal D$들로 분해하면, $\ideal M$을 기약아이디얼들의 최소공배수로 나타내는 두 축약표현을 얻는다. 정리 VII에 따라 두 표현에서는 성분의 수와 연관 소아이디얼들이 모두 일치한다. 정리 VIII에 따라 고정된 $\ideal Q_i$에서 나타나는 모든 기약아이디얼 $\ideal B$는 \emph{같은 연관 소아이디얼} $\ideal P_i$를 가진다. 한편 $\ideal Q_k$에 속하는 $\ideal P_k$는 반드시 그와 다르다. 그렇지 않으면 정리 VIII에 따라 극대 으뜸아이디얼들로 된 표현이 아니기 때문이다. 따라서 $\ideal Q$들의 수 $\alpha$는 $\ideal B$들의 서로 다른 연관 소아이디얼 $\ideal P$들의 수와 같고, 이 서로 다른 $\ideal P$들이 \NFolio{19}{44}$\ideal Q$들의 연관 소아이디얼들을 이룬다. $\bar{\ideal Q}$들을 $\ideal D$들로 분해한 것에 대해서도 같은 사실이 성립한다. 그러므로 정리 VII로부터 \emph{$\ideal Q$와 $\bar{\ideal Q}$의 수가 같고} \emph{그 연관 소아이디얼들이 일치함}을 얻는다. 동시에 이 절의 첫머리에서 설명한, 기약아이디얼들을 극대 으뜸아이디얼들로 모으는 과정은 같은 연관 소아이디얼을 가진 것들을 모두, 그리고 오직 그것들만 한데 모으는 과정임을 알 수 있다. 더 나아가 정리 VIII은 극대 으뜸아이디얼의 기약성 성질을 보여 준다. 즉 극대 으뜸아이디얼은 극대 으뜸아이디얼들의 최소공배수로 된 축약표현을 허용하지 않는다.

정리하면 다음이 증명되었다.

\textbf{정리 IX.} \emph{한 아이디얼을 극대 으뜸아이디얼들의 최소공배수로 나타내는 두 축약표현에서 성분의 수와 연관 소아이디얼들이 일치하며, 이 소아이디얼들은 모두 서로 다르다. 다시 말해 각 $\ideal Q$에 $\bar{\ideal Q}$ 하나를 일대일로 대응시켜, $\ideal Q$의 어떤 거듭제곱이 $\bar{\ideal Q}$로 나누어지고 그 역도 성립하게 할 수 있다.}\footnote{서로 다른 표현의 한 예는 정리 II에 붙인 주 ${}^{12})$에 든 것이다. 임의의 $\mu$에 대하여 $(x^2,xy)=[(x),(x^2,\mu x+y)]$이다. 연관 소아이디얼 $\ideal P_1=(x)$, $\ideal P_2=(x,y)$가 서로 다르므로 이들은 극대 으뜸아이디얼이다. “고립” 극대 으뜸아이디얼의 유일성에 대해서는 §~7을 참조하라.} \emph{또한 $\ideal Q$들과 $\bar{\ideal Q}$들은 극대 으뜸아이디얼로의 분해에 관하여 기약성 성질을 가진다.}

\textbf{보충.} 정리 IX는 축약표현 대신 \emph{최단}표현만을 가정해도 본질적으로 그대로 성립한다는 점을 덧붙여 둔다. 예를 들어 $
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
$ 가 $\ideal Q_i^*$에 관하여 축약되어 있고, $\ideal Q_i^*$가 $\ideal Q_i$의 진약수이며, $\ideal L_i$가 $\ideal Q_i$의 보충부분이라고 하자. 그러면 보조정리 IV에 따라 $
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)];
$ 이고, 이 표현은 $\ideal Q_i^*$에 관하여 축약되어 있다. 정리 VIII을 적용할 때 필요하면 $(\ideal L_i,\ideal Q_i)$를 진약수로 바꾸어도 되므로, $\ideal Q_i^*$는 으뜸이고 $\ideal Q_i$와 같은 연관 소아이디얼 $\ideal P_i$를 가진다. 이 절차를 계속하면 그러한 각 표현에 극대 으뜸아이디얼들로 된 축약표현을 대응시킬 수 있으며, 성분의 수와 연관 소아이디얼들은 일치한다. \emph{따라서 최단표현의 경우에도 서로 다른 두 표현에서 성분의 수와 연관 소아이디얼들이 일치한다.}

이렇게 \emph{유일하게} 정의되는 서로 다른 연관 소아이디얼들을 줄여서 “\emph{$\ideal M$의 연관 소아이디얼들}”이라 부르기로 한다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{한 아이디얼을 상대소-기약아이디얼들의 최소공배수로 유일하게 나타내기.}
\end{center}\nopagebreak[4]

\textbf{정의 V.} \emph{$\ideal T\cdot\ideal R\equiv0(\ideal S)$로부터 반드시 $\ideal T\equiv0(\ideal S)$가 따르면 아이디얼 $\ideal R$을 $\ideal S$에 대하여 상대소라고 한다. $\ideal R$이 $\ideal S$에 대하여 상대소이고 $\ideal S$도 $\ideal R$에 대하여 상대소이면, $\ideal R$과 $\ideal S$를 서로 상대소라고 한다.}\footnote{상대소 조건은 대칭적이지 않다. 예를 들어 $\ideal R=(x^2,y)$는 $\ideal S=(x)$에 대하여 상대소이지만, $\ideal S$는 $\ideal R$에 대하여 상대소가 아니다. 실제로 $\ideal S^2\equiv0(\ideal R)$이지만 $\ideal T=\ideal S\not\equiv0(\ideal R)$이다.} \emph{한 아이디얼을 서로 상대소인 두 진약수의 최소공배수로 나타낼 수 없으면 그 아이디얼을 상대소-기약이라 한다.}

특히 $\ideal T$ \NFolio{19}{45}대신, $\ideal T\cdot\ideal R\equiv0(\ideal S)$인 모든 $\ideal T$의 최대공약수 $\ideal T_0$를 취하면, $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$이고 $\ideal S\equiv0(\ideal T_0)$이다. 따라서 $\ideal R$이 $\ideal S$에 대하여 상대소이면 $\ideal T_0=\ideal S$이고, $\ideal R$이 $\ideal S$에 대하여 상대소가 아니면 $\ideal T_0$는 $\ideal S$의 진약수이다.\footnote{이렇게 정의한 $\ideal T_0$는 Lasker의 “잔여가군”과 일치하며, 아이디얼 대신 수가군으로 확장하면 Dedekind의 두 가군의 “몫”과 일치한다. Lasker, 앞의 글 49쪽; Dedekind (Zahlentheorie), 504쪽.}

유일성 증명의 바탕은 다음 정리이다.

\textbf{정리 X.} 1. \emph{$\ideal R$이 아이디얼 $\ideal S_1\ldots\ideal S_\lambda$ 각각에 대하여 상대소이면, $\ideal R$은 그 최소공배수 $\ideal S$에 대해서도 상대소이다.}

2. \emph{아이디얼 $\ideal S_1,
\ldots\ideal S_\lambda$가 각각 $\ideal R$에 대하여 상대소이면, 그 최소공배수 $\ideal S$도 $\ideal R$에 대하여 상대소이다.}

3. \emph{$\ideal R$이 $\ideal S$에 대하여 상대소이고 $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$가 $\ideal S$의 축약표현이면, $\ideal R$은 각 $\ideal S_i$에 대해서도 상대소이다.}

4. \emph{$\ideal S$가 $\ideal R$에 대하여 상대소이면, $\ideal S$의 모든 약수 $\ideal S_i$도 $\ideal R$에 대하여 상대소이다.}

1. $\ideal T\cdot\ideal R\equiv0(\ideal S)$로부터 반드시 $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$가 따르므로, 가정에 따라 $\ideal T\equiv0(\ideal S_i)$이고 따라서 $\ideal T\equiv0(\ideal S)$이다.

2. 다음과 같이 놓자. \[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda];
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots;
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda
\] $\ideal T\cdot\ideal S\equiv0(\ideal R)$로부터 $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$가 따르고, 따라서 가정에 따라 $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$이다. 여기서 다시 $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$, 따라서 $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$를 얻는다. 마침내 $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$이고, 따라서 $\ideal T\equiv0(\ideal R)$이다.

3. $\ideal C_i$를 $\ideal S_i$의 보충부분이라 하자. $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$이면 $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$이기도 하므로 $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$이다.\par 만일 $\ideal T_0$가 $\ideal S_i$의 진약수라면, 축약표현 $\ideal S=[\ideal S_i,\ideal C_i]$ 때문에 $[\ideal T_0,
\ideal C_i]$도 $\ideal S$의 진약수가 되어 가정에 어긋난다.

4. $\ideal T_0$가 \NFolio{19}{46}$\ideal R$의 진약수이고 $\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$이면 $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$도 성립한다. 따라서 $\ideal T_0$가 $\ideal R$의 진약수가 되어 가정에 어긋난다.

정의 V에 따르면 특히 모든 아이디얼은 $\Sigma$의 모든 원소로 이루어진 단위아이디얼 $\ideal O$에 대하여 상대소이다.\footnote{$\ideal O$는 나누어짐과 최소공배수에 대해서만 단위의 구실을 하고, 곱셈에 대해서는 그렇지 않다. 예를 들어 상수항이 없는 $x$의 정수계수 다항식 전체의 영역에서는 $\ideal O=(x)$이고, 모든 짝수의 영역에서는 $\ideal O=(2)$이다.} 그러나 다음 정리들은 $\ideal O$와 다른 아이디얼들에 대해서만 성립한다.

방금 증명한 정리 X로부터 먼저 다음을 얻는다.

\textbf{보조정리 V.} \emph{한 아이디얼을 $\ideal O$와 다르며 서로 상대소인 아이디얼들의 최소공배수로 나타내는 모든 표현은 축약되어 있다.}

\[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,\ideal L_i]
\] 가 그러한 표현이라고 하자. 정리 X의 2에 따라 $\ideal L_i$도 $\ideal R_i$에 대하여 상대소이다. 따라서 $\ideal R_i$는 $\ideal L_i$의 약수가 될 수 없고, 이 표현은 최단이다. 실제로 $\ideal L_i\equiv0(\ideal R_i)$이면서 $\ideal L_i$가 $\ideal R_i$에 대하여 상대소라면 $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$로부터 $\ideal O\equiv0(\ideal R_i)$, 따라서 $\ideal R_i=\ideal O$가 따르지만 이는 가정에서 배제되었다.

이제 $\ideal R_i$를 진약수 $\ideal R_i^*$로 바꿀 수 있다고 하자. 그러면 보조정리 II에 따라 $\ideal R_i$는 가약이고 \[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,\ideal L_i)].
\] 이다. 여기서 필요하면 $(\ideal R_i,\ideal L_i)$를 진약수 $(\ideal R_i,\ideal L_i)^*$로 바꾸고 $\ideal R_i^*$도 진약수로 바꾸어 $\ideal R_i$의 축약표현을 얻는다. 그러면 정리 X의 3에 따라 $\ideal L_i$는 $(\ideal R_i,\ideal L_i)^*$에 대해서도 상대소이고, 이 아이디얼은 최단표현 때문에 $\ideal O$와 다르다. 그런데 $(\ideal R_i,\ideal L_i)^*$는 $(\ideal R_i,\ideal L_i)$의 약수이고 $(\ideal R_i,\ideal L_i)$는 $\ideal L_i$의 약수이므로 모순이다.

정리 X로부터 연관 소아이디얼과의 관계를 주는 다음 정리도 얻는다.

\textbf{정리 XI.} \emph{$\ideal R$이 $\ideal S$에 대하여 상대소이고 $\ideal S$가 $\ideal O$와 다르면, $\ideal R$의 어느 연관 소아이디얼도\footnote{$\ideal R$의 연관 소아이디얼의 정의는 §~5의 끝을 보라.} $\ideal S$의 연관 소아이디얼로 나누어지지 않는다. 거꾸로 그러한 나누어짐이 하나도 없으면 $\ideal R$은 $\ideal S$에 대하여 상대소이고, 물론 $\ideal S$는 $\ideal O$와 다르다.}

\[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],\qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\] 가 $\ideal R$과 $\ideal S$를 극대 으뜸아이디얼들로 나타내는 축약표현이고, $\ideal P_1
\ldots\ideal P_\alpha$와 $\ideal P_1^*
\ldots\ideal P_\beta^*$가 각각 연관 소아이디얼들이라고 하자. 우리는 다음과 같은 형태로 주장을 보인다. 어떤 $\ideal P$가 어떤 $\ideal P^*$로 나누어지면 $\ideal R$은 $\ideal S$에 대하여 상대소일 수 없으며, 그 역도 성립한다.

실제로 $\ideal P_\mu\equiv0(\ideal P_\nu^*)$라고 하자. 그러면 $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$이기도 하고, $\ideal P_\nu^*$의 정의에 따라 $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$, 따라서 $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$이다. $\ideal R$의 거듭제곱 가운데 $\ideal Q_\nu^*$로 나누어지는 가장 낮은 것을 $\ideal R^\tau$라고 하자. $\tau=1$이면 $\ideal R$이 $\ideal Q_\nu^*$로 나누어진다. 그런데 가정에 따라 $\ideal S$가 $\ideal O$와 다르므로 $\ideal R$은 $\ideal Q_\nu^*$에 대하여 상대소가 아니다. $\tau\ge2$이면 $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$, $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$이므로 역시 $\ideal R$은 $\ideal Q_\nu^*$에 대하여 상대소가 아니다.\footnote{$\Sigma$가 단위원을 포함할 필요가 없으므로 $\ideal R^0$은 정의되지 않는다. 따라서 $\tau=1$인 경우를 먼저 따로 다루어야 했다. $\Sigma$가 단위원을 포함하는 경우에도 $\tau=0$은 $\ideal S$에 관한 가정 때문에 배제된다.} 그러므로 두 경우 모두 정리 X의 3에 따라 $\ideal R$은 $\ideal S$에 대해서도 상대소가 아니다.

거꾸로 $\ideal R$이 \NFolio{19}{47}$\ideal S$에 대하여 상대소가 아니면, 정리 X의 1에 따라 $\ideal R$은 적어도 하나의 $\ideal Q_\nu^*$에 대하여 상대소가 아니다. 따라서 \[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*);
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\] 이고, $\ideal Q_\nu^*$가 으뜸이므로 \[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{따라서 또한}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\] 이다. 그러면 연관 소아이디얼들에 대하여 \[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*);
\] 를 얻는다. 소아이디얼의 성질에 따라 적어도 하나의 $\ideal P$가 $\ideal P_\nu^*$로 나누어진다. 이로써 정리 XI가 증명되었다.

이제 정리 X와 XI로부터 상대소-기약아이디얼로의 분해가 존재하고\footnote{분해의 존재는 §~2에서 유한개의 기약아이디얼로의 분해가 존재함을 증명한 것과 정확히 같은 방식으로 직접 증명할 수도 있다.} 유일함을 다음과 같이 얻는다.

$\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$가 $\ideal M$을 극대 으뜸아이디얼들로 나타내는 축약표현(또는 적어도 최단표현)이고, $\ideal P_1,
\ldots,\ideal P_\alpha$가 연관 소아이디얼들이라고 하자. 어느 한 묶음의 아이디얼도 다른 묶음의 아이디얼로 나누어지지 않도록 $\ideal P$들을 묶음들로 나누되, 각 묶음 자체는 이 성질을 갖는 두 부분묶음으로 더 나눌 수 없게 한다.

그러한 묶음 나눔을 구성하려면, 정의상 각 묶음 $G$가 한 아이디얼 $\ideal P$와 함께 $\ideal P_1,
\ldots,\ideal P_\alpha$ 가운데 나타나는 그 모든 약수와 배수(즉 $\ideal P$로 나누어지는 아이디얼)를 포함해야 함을 관찰하면 된다. 이를테면 $\ideal P^{(i_1)}$들을 $\ideal P$의 모든 배수, $\ideal P_{j_1}^{(i_1)}$들을 $\ideal P^{(i_1)}$의 모든 약수, $\ideal P_{j_1}^{(i_1 i_2)}$들을 $\ideal P_{j_1}^{(i_1)}$의 모든 배수 등으로 정한다. 일반적으로 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$들을 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$의 모든 배수로, $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$들을 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$의 모든 약수로 정한다. 전체적으로 유한개의 아이디얼 $\ideal P$만을 다루므로 이 절차는 유한 단계 뒤에 끝나야 한다. 곧 앞서 나온 모든 아이디얼과 다른 새 아이디얼을 더 이상 내놓지 않는다. 이렇게 얻은 아이디얼 $\ideal P$들의 전체는 실제로 원하는 성질을 가진 한 묶음 $G$를 이룬다.

실제로 정의에 따라 $G$는 각 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$와 함께 그 모든 배수 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$를 포함하고, 각 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$와 함께 그 모든 약수 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$를 포함한다. 여기에는 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$의 모든 약수도 들어 있고, $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$의 배수들은 그 자체가 다시 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$이다. 따라서 $G$에 들어 있지 \NFolio{19}{48}않은 아이디얼은 $G$에 들어 있는 아이디얼의 약수도 배수도 될 수 없다.

$G$는 기약성 조건도 만족한다. 실제로 두 부분묶음 $G^{(1)}$, $G^{(2)}$로의 분할이 있고, 이를테면 $G^{(1)}$이 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$(또는 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$)를 포함한다고 하자. 그러면 앞선 아이디얼들은 번갈아 그 배수와 약수(또는 약수와 배수)이므로 이 부분묶음은 그 모두를 포함하고, 따라서 $\ideal P$와 묶음 $G$ 전체를 포함한다. $G$에 들어 있지 않은 아이디얼들에 같은 절차를 적용하면 모든 $\ideal P$의 묶음 나눔 $G_1
\ldots G_\sigma$를 얻으며, 이 분할은 원하는 성질들을 가진다. 그러한 묶음 나눔은 유일하다. 실제로 $G'_1
\ldots G'_\tau$가 두 번째 분할이고 $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$(또는 $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$)가 $G'_i$의 원소이면, 위의 논증에 따라 $G'_i$는 묶음 $G$ 전체를 포함하고, 기약성 성질에 따라 $G$와 일치한다.

이제 $\ideal P_{i\mu}$(여기서 $\mu$는 $1$부터 $\lambda_i$까지 변한다)가 묶음 $G_i$에 함께 묶인 아이디얼 $\ideal P$들을 나타낸다고 하자. $\ideal P$들이 모두 서로 다르므로 최단표현에서 이들에 대응하는 으뜸아이디얼 $\ideal Q_{i\mu}$들은 유일하게 정해진다. 이제 \[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{라 하면}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma];
\] 로 놓자. 이것이 $\ideal M$의 상대소-기약아이디얼 분해임을 보이겠다. 먼저 $\ideal R_i=[\ideal Q_{i_1}\cdots\ideal Q_{i\lambda_i}]$가 최단표현일 뿐이어도 정리 XI를 적용할 수 있음을 관찰하자. 정리 IX의 보충에 따라 연관 소아이디얼들이 이미 유일하게 정의되기 때문이다. 이제 $\ideal R_i$의 어느 연관 소아이디얼 $\ideal P_{i\mu}$도 $\ideal R_j$의 연관 소아이디얼 $\ideal P_{j\nu}$로 나누어지지 않고, 그 역도 성립하므로 정리 XI에 따라 $\ideal R_i$와 $\ideal R_j$는 서로 상대소이다. 또한 각 $\ideal R_i$는 묶음 $G_i$의 기약성 성질 때문에 정리 XI에 따라 상대소-기약이다. 가약인 경우에는 언제나 $\ideal O$와 다른 아이디얼들만을 다루기 때문이다. 더 나아가 처음에 $\ideal Q$들의 최단표현만에서 출발했더라도 보조정리 V에 따라 이 표현은 축약되어 있다. 거꾸로 정리 XI에 따라 상대소-기약아이디얼로의 모든 분해는 위에서 설명한 $\ideal P_{i\mu}$들의 묶음 나눔을 낳는다.

이제 \[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\] 가 $\ideal M$을 상대소-기약아이디얼들로 나타내는 두 번째 표현이라고 하자. 이 표현은 보조정리 V에 따라 축약되어 있다. $\bar{\ideal R}$들을 극대 으뜸아이디얼들로 분해해 보면 연관 소아이디얼들이 일치하므로, 위에서 유일성을 증명한 이 소아이디얼들의 묶음 나눔도 일치한다. 따라서 $\tau=\sigma$이고, $\ideal R_i,
\bar{\ideal R}_i$가 같은 \NFolio{19}{49}묶음에 속하도록 지표를 정할 수 있다. 이제 아이디얼과 보충부분으로 된 표현을 \[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\] 라 하자. $\bar{\ideal R}_i$가 $\ideal R_i$와 같은 묶음에 대응하므로 정리 XI에 따라 $\ideal L_i$는 $\bar{\ideal R}_i$에 대하여 상대소이고, $\bar{\ideal L}_i$는 $\ideal R_i$에 대하여 상대소이다. 또한 \[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\] 이므로 \[
 \ideal R_i\equiv0(\bar{\ideal R}_i);
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i);
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\] 를 얻는다. 이로써 다음이 증명되었다.

\textbf{정리 XII.} \emph{각 아이디얼은 유한개의 서로 상대소인 상대소-기약아이디얼들의 최소공배수로 유일하게 나타낼 수 있다.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{고립아이디얼의 유일성.}
\end{center}\nopagebreak[4]

\textbf{정의 VI.} \emph{최단표현 $\ideal M=[\ideal R,\ideal L]$가 $\ideal L$에 관하여 축약되어 있다고 하자. $\ideal R$의 어느 연관 소아이디얼도 $\ideal L$의 연관 소아이디얼의 약수가 아니면, 다시 말해 $\ideal L$이 $\ideal R$에 대하여 상대소이면 $\ideal R$을 고립아이디얼이라 한다.}

그러면 표현 $\ideal M=[\ideal R,\ideal L]$은 보조정리 V의 표현 $\ideal M=[\ideal R_i,\ideal L_i]$에 대한 조건을 만족하므로, 보조정리 V와 함께 다음이 증명된다.

\textbf{보조정리 VI.} \emph{$\ideal R$이 $\ideal L$에 관하여 축약된 최단표현 $\ideal M=[\ideal R,\ideal L]$의 고립아이디얼이면, 이 표현은 $\ideal R$에 관해서도 축약되어 있다.}

따라서 고립아이디얼의 경우에는 축약표현을 다루므로, $\ideal R$과 $\ideal L$을 기약아이디얼들로 분해할 때 나타나는 연관 소아이디얼들을 합치면 그에 대응하는 $\ideal M$의 분해에서 나타나는 유일하게 정해진 연관 소아이디얼들이 된다. 그러므로 $\ideal R$의 기약아이디얼 분해에 속하는 어느 소아이디얼도, 그에 대응하는 $\ideal M$의 분해에 속하는 나머지 소아이디얼의 약수가 아니다. 거꾸로 이 조건이 성립하고 $\ideal R$이 $\ideal R$에 관하여 축약된 적어도 하나의 표현 $\ideal M=[\ideal R,\ideal L]$에 나타나면, 따라서 어떤 축약표현 $\ideal M=[\ideal R,\ideal L^*]$에도 나타나면, 정의 VI에 따라 $\ideal R$은 고립되어 있다. 이로부터 특정 보충부분 $\ideal L$에 의존하지 않는 다음 정의를 얻는다.

\textbf{정의 VIa.} \emph{$\ideal R$의 기약아이디얼 분해에 속하는 소아이디얼들이 그에 대응하는 $\ideal M$의 분해에 속하는 나머지 소아이디얼들의 약수가 아니고, $\ideal R$이 $\ideal R$에 관하여 축약된 적어도 하나의 표현 $\ideal M=[\ideal R,\ideal L]$에 나타나면 $\ideal R$을 고립아이디얼이라 한다.}\footnote{통상적인 연관 소아이디얼들(§~5 끝)을 사용한다면, $\ideal L$의 연관 소아이디얼들이 모두 $\ideal R$의 연관 소아이디얼들과 다르다는 조건을 따로 덧붙여야 한다. 따라서 정의 VIa에서는 표현이 보충부분에 관하여 축약되어 있다고 더 이상 가정할 필요가 없다.}

이제 \[
 \ideal M=[\ideal R,\ideal L]=[\bar{\ideal R},\bar{\ideal L}]
\] 가 고립아이디얼 $\ideal R$와 $\bar{\ideal R}$, 보충부분 $\ideal L$와 \NFolio{19}{50}$\bar{\ideal L}$에 의한 $\ideal M$의 두 표현이고, $\ideal R$과 $\bar{\ideal R}$의 연관 소아이디얼들이 일치한다고 하자. 표현들이 축약되도록 $\ideal L$과 $\bar{\ideal L}$을 각각 약수 $\ideal L^*$와 $\bar{\ideal L}^{*}$로 바꾸면, $\ideal L^*$와 $\bar{\ideal L}^{*}$의 연관 소아이디얼들도 일치한다. 따라서 정리 XI에 따라 $\ideal L^*$는 $\bar{\ideal R}$에 대하여 상대소이고 $\bar{\ideal L}^{*}$는 $\ideal R$에 대하여 상대소이다. 또한 \[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\] 이므로 \[
 \ideal R\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\equiv0(\ideal R);
 \qquad
 \ideal R=\bar{\ideal R};
\] 를 얻는다. 따라서 고립아이디얼들은 연관 소아이디얼들에 의해 유일하게 정해진다. 특히 이것은 기약아이디얼 또는 극대 으뜸아이디얼로의 분해에 관한 정리 VII과 IX를 강화한다. 정리 IX의 보충에 따라 여기서는 최단표현만을 가정해도 된다. 정리하면 다음과 같다.

\textbf{정리 XIII.} \emph{한 아이디얼을 기약아이디얼들 또는 극대 으뜸아이디얼들의 최소공배수로 나타내는 모든 최단표현에서, 고립된 기약아이디얼들 또는 고립된 극대 으뜸아이디얼들은 유일하게 정해진다. 다의성은 고립되지 않은 기약아이디얼들 또는 극대 으뜸아이디얼들에만 관계한다.}\footnote{다항식의 아이디얼을 극대 으뜸아이디얼들로 분해하는 경우에 이 정리는 이미 Macaulay가 증명 없이 제시하였다. 고립 및 비고립(매입된) 으뜸아이디얼에 대한 그의 정의는 아래에서 제시하는 것의 무리적 정식화로 볼 수 있다.} \emph{일반적으로 고립아이디얼들은 연관 소아이디얼들에 의해 유일하게 정해진다.}

그러한 기약아이디얼 또는 극대 으뜸아이디얼의 최단표현에서 아이디얼 $\ideal B_i$ 또는 $\ideal Q_j$가 고립되어 있지 않다고 하자. 그러면 정의에 따라 보충부분 $\ideal A_i$ 또는 $\ideal L_j$는 $\ideal P_i$ 또는 $\ideal P_j$로 나누어지고, 따라서 \[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{또는 각각} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\] 이다. 거꾸로 이 관계들이 성립하면 $\ideal P_i$ 또는 $\ideal P_j$는 보충부분의 적어도 하나의 연관 소아이디얼의 약수이다. 따라서 정리 IX의 보충에 따라, $\ideal L_j$의 약수로서 $\ideal L_j^*$에 관하여 축약된 표현을 주는 $\ideal L_j^*$의 한 연관 소아이디얼의 약수이기도 하다. 그러므로 $\ideal B_i$ 또는 $\ideal Q_j$는 고립되어 있지 않다. 특히 $\ideal M$의 \NFolio{19}{51}분해에서 연관 소아이디얼이 한 번보다 많이 나타나는 기약아이디얼 $\ideal B_i$는 언제나 고립되어 있지 않다. \emph{따라서 고립되지 않은 으뜸아이디얼은 모든 보충부분의 어떤 거듭제곱이 그 아이디얼로 나누어진다는 성질로도 특징지어지고, 고립된 으뜸아이디얼은 이 성질이 성립할 수 없다는 것으로 특징지어진다.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{한 아이디얼을 서로소-기약아이디얼들의 곱으로 유일하게 나타내기.}
\end{center}\nopagebreak[4]

바탕 환영역 $\Sigma$가 단위원, 즉 $\Sigma$의 모든 원소에 대하여 $\varepsilon\cdot a=a$가 되는 원소 $\varepsilon$을 가진다고 하자.\footnote{곱셈이 가환이므로 $\Sigma$는 잘 알려진 대로 단위원을 둘 이상 가질 수 없다. 실제로 임의의 두 단위원 $\varepsilon_1$와 $\varepsilon_2$에 대하여 $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$이다.} 그러면 서로소 아이디얼들을 다음과 같이 정의할 수 있다.

\textbf{정의 VIII.} \emph{두 아이디얼 $\ideal R$과 $\ideal S$는 그 최대공약수가 $\Sigma$의 모든 원소로 \protect\Example{16}이루어진 단위아이디얼 $\ideal O=(\varepsilon)$와 같으면 서로소라고 한다. 한 아이디얼을 쌍마다 서로소인 아이디얼들의 최소공배수로 나타낼 수 없으면 그 아이디얼을 서로소-기약이라 한다.}

서로소인 두 아이디얼은 언제나 서로 상대소임을 관찰하자. 실제로 정의에 따라 $\varepsilon=r+s$이 되는 두 원소 $r\equiv0(\ideal R)$, $s\equiv0(\ideal S)$이 존재한다. $\ideal T\cdot\ideal R\equiv0(\ideal S)$이면 $\ideal T\cdot r\equiv0(\ideal S)$이고, 따라서 $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$이다. 마찬가지로 $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$이면 $\bar{\ideal T}\equiv0(\ideal R)$이다.\footnote{그러나 역은 성립하지 않는다. 예를 들어 아이디얼 $\ideal R=(x)$와 $\ideal S=(y)$는 서로 상대소이지만 서로소는 아니다.} 따라서 보조정리 V에 따라 쌍마다 서로소인 아이디얼들로 된 모든 표현은 동시에 축약되어 있다.

유일성 증명의 바탕은 정리 X에 대응하는 다음 정리이다.

\textbf{정리 XIV.} \emph{$\ideal R$이 아이디얼 $\ideal S_1
\ldots\ideal S_\lambda$ 각각과 서로소이면, $\ideal R$은 $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$와도 서로소이다. 거꾸로 $\ideal R$과 $\ideal S$가 서로소이면 $\ideal R$은 각 $\ideal S_j$와도 서로소이다. $\ideal R=[\ideal R_1\ldots\ideal R_\mu]$이고 각 $\ideal R_i$가 각 $\ideal S_j$와 서로소이면 $\ideal R$과 $\ideal S$는 서로소이며, 여기서도 역이 성립한다.}

실제로 $\ideal R$이 각 $\ideal S_j$와 서로소이면 \[
 s_j\equiv0(\ideal S_j);
 \qquad
 s_j\equiv\varepsilon(\ideal R)
\] 인 원소 $s_j$들이 존재한다. 따라서 \[
 s_1\cdot s_2\cdots s_\lambda\equiv0(\ideal S);
 \qquad
 s_1\cdot s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,\ideal S)=(\varepsilon).
\] 이다. 한편 $(\ideal R,\ideal S)$는 \NFolio{19}{52}각 $(\ideal R,\ideal S_j)$로 나누어지므로 역도 성립한다. 이 논증을 여러 번 적용하면 주장의 둘째 부분을 얻는다. 실제로 고정된 $i$에 대하여 $\ideal R_i$가 $\ideal S_1,
\ldots,\ideal S_\lambda$ 각각과 서로소이면 $\ideal R_i$는 $\ideal S$와 서로소이다. 이 사실이 모든 $i$에 대하여 성립하면 서로소 개념이 상호적이므로 $\ideal S$는 $\ideal R$과 서로소이다. 거꾸로 $\ideal R$과 $\ideal S$가 서로소이면 $\ideal S$는 각 $\ideal R_i$와 서로소이고, 따라서 $\ideal R_i$는 $\ideal S_j$와 서로소이다.

서로소-기약아이디얼로의 분해가 존재하고 유일함을 보이는 증명은\footnote{분해의 존재는 다시 §~2와 비슷하게 직접 증명할 수 있고, 유일성도 직접 증명할 수 있다(서론에서 Schmeidler와 Noether--Schmeidler에 관하여 말한 내용을 참조하라). 여기서 제시하는 증명은 서로소-기약아이디얼의 구조도 함께 밝혀 준다.} 상대소아이디얼의 경우에 대응하는 증명처럼 유일한 묶음 나눔로 귀착된다. 그러나 $\ideal M$의 상대소-기약아이디얼 $\ideal R_1,
\ldots,\ideal R_\sigma$는 정리 XII에 따라 유일하게 정해져 있으므로, 여기서는 연관 소아이디얼들로 거슬러 올라갈 필요가 없다.

$\ideal M$의 유일하게 정해진 상대소-기약아이디얼 $\ideal R_1,
\ldots,\ideal R_\sigma$를 다음과 같이 묶음들로 나누는다. \emph{한 묶음의 각 아이디얼이 다른 묶음의 각 아이디얼과 서로소가 되게 하되, 각 묶음 자체는 한 부분묶음의 각 아이디얼이 다른 부분묶음의 각 아이디얼과 서로소가 되도록 두 부분묶음으로 나눌 수 없게 한다.} 그러한 묶음 나눔은 다음과 같이 얻는다. 정의상 각 묶음 $G$는 한 아이디얼 $\ideal R$과 함께 $\ideal R$과 서로소가 아닌 모든 아이디얼도 포함해야 한다. 이들을 $\ideal R_{i_1}$이라 하자. 다시 이들과 서로소가 아닌 아이디얼들을 $\ideal R_{i_1i_2}$라 하고, 일반적으로 $\ideal R_{i_1\ldots i_\lambda}$가 $\ideal R_{i_1\ldots i_{\lambda-1}}$과 서로소가 아니라고 하자. 전체적으로 유한개의 아이디얼만을 다루므로 이 절차는 유한 단계 뒤에 끝나야 한다. 곧 앞서 나온 모든 아이디얼과 다른 새 아이디얼을 더 이상 내놓지 않는다. 이렇게 얻은 아이디얼들의 전체는 원하는 성질을 가진 한 묶음 $G$를 이룬다. 실제로 $G$에 들어 있지 않은 모든 아이디얼은 구성에 따라 $G$에 들어 있는 모든 아이디얼과 서로소이다. 더 나아가 $G$가 두 부분묶음 $G^{(1)}$, $G^{(2)}$로 나뉘고 이를테면 $\ideal R_{i_1\ldots i_\lambda}$가 $G^{(1)}$의 원소라고 하자. 서로소성은 상호적이므로 $G^{(1)}$은 $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$과 $\ideal R$, 따라서 묶음 $G$ 전체도 포함해야 한다. 이로써 기약성이 증명되었다. $G$에 들어 있지 않은 아이디얼들에 같은 절차를 적용하면 모든 $\ideal R$의 묶음 나눔 $G_1,
\ldots G_\tau$를 얻는다.

이 \NFolio{19}{53}묶음 나눔은 유일하다. 실제로 $G'_1,
\ldots G'_{\tau'}$가 두 번째 분할이고 $\ideal R_{i_1\ldots i_\lambda}$가 $G'_i$의 원소라고 하자. 그러면 $G'_i$는 $\ideal R$과 따라서 $G_1$도 포함하며, 기약성 조건 때문에 $G_1$과 다른 원소를 포함할 수 없다. 그러므로 $G'_i$는 $G_1$과 같다.

이제 $\ideal T_i$를 묶음 $G_i$에 모인 아이디얼 $\ideal R$들의 최소공배수라 하자. 그러면 \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\] 가 $\ideal M$을 서로소-기약아이디얼들로 나타내는 표현임을 보이겠다. 먼저 $\ideal T$들을 $\ideal R$들로 분해해 보면 $[\ideal T_1\cdots\ideal T_\tau]$가 실제로 $\ideal M$을 나타냄을 알 수 있다. 또한 정리 XIV에 따라 $\ideal T$들은 쌍마다 서로소이고, 각 $\ideal T$는 서로소-기약이다. 이로써 그러한 표현의 존재가 증명되었다.

유일성을 증명하기 위하여 $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$가 그러한 두 번째 표현이라고 하자. $\bar{\ideal T}$들을 상대소-기약아이디얼 $\ideal R$들로 분해하면 서로 다른 $\bar{\ideal T}$에서 나타나는 $\ideal R$들은 정리 XIV에 따라 서로소이고, 따라서 서로 상대소이기도 하다. 그러므로 이들은 $\ideal M$의 유일하게 정해진 상대소-기약아이디얼 $\ideal R$들과 일치한다. 또한 정리 XIV에 따라 $\bar{\ideal T}_i$들은 앞서 말한 성질을 가진 $\ideal R$들의 묶음 나눔 $G'_i$를 만든다. 그런데 이 묶음 나눔은 유일하고 각 $\bar{\ideal T}_i$는 묶음 $G'_i=G_i$에 의해 유일하게 정해지므로 $\bar{\ideal T}_i=\ideal T_i$이다. 이로써 유일성이 증명되었다.

쌍마다 서로소인 아이디얼들에서는 최소공배수가 곱과 같다. 실제로 정리 XIV에 따라 $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$에서 보충부분 $\ideal L_i$도 $\ideal T_i$와 서로소이다. 따라서 \[
 t_i\equiv0(\ideal T_i);
 \qquad
 l_i\equiv0(\ideal L_i);
 \qquad
 \varepsilon=t_i+l_i.
\] 인 원소들이 존재한다. $f\equiv0(\ideal T_i)$, $f\equiv0(\ideal L_i)$이면 \[
 f=f\varepsilon=ft_i+fl_i
 \quad\text{따라서 또한}\quad
 f\equiv0(\ideal L_i\cdot\ideal T_i).
\] 이다. 거꾸로 $\ideal L_i\cdot\ideal T_i$는 $[\ideal L_i,\ideal T_i]$로 나누어지므로 $[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$이다. 이 절차를 $\ideal L_i$에 계속 적용하면 마침내 \[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\] 를 얻는다. 이로써 다음이 증명되었다.

\textbf{정리 XV.} \emph{각 아이디얼은 유한개의 쌍마다 서로소인 서로소-기약아이디얼들의 곱으로 유일하게 나타낼 수 있다.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{가군으로의 고찰 확장. 기약가군으로의 분해에서 성분수의 일치.}
\end{center}\nopagebreak[4]

이제 \NFolio{19}{54}으뜸아이디얼이나 소아이디얼이 아니라 \emph{기약아이디얼}에 관한 앞의 세 절의 내용이 더 약한 가정 아래에서도 성립함을 보이겠다. 실제로 그 절들은 곱셈의 교환법칙을 사용하지 않고 아이디얼이 가군이라는 성질만을 사용한다. 따라서 이제 정의할 비가환 영역에 관한 가군에도 그대로 성립한다. 가군을 정의하려면 다음 성질들을 가진 \emph{이중영역 $(\Sigma,T)$}를 바탕으로 삼아야 한다.

\emph{$\Sigma$는 추상적으로 정의된 비가환환이다.} 즉 $\Sigma$는 원소 $a,b,c,\ldots$의 계이고, 이 원소들에는 환의 덧셈 $(\#)$과 환의 곱셈 $(\times)$이라는 두 연산이 정의되어 있다. 이 연산들은 §~1에서 세운 법칙들 가운데 환의 곱셈에 관한 교환법칙 4를 제외한 모든 법칙을 만족한다.

$T$는 원소 $\alpha,\beta,\gamma,\ldots$의 계이며, $\Sigma$와 결합하여 여기에도 두 연산이 정의되어 있다. \emph{덧셈}은 두 원소 $\alpha,\beta$에서 세 번째 원소 $\alpha+\beta$를 유일하게 만들고, \emph{$T$의 원소 $\alpha$와 $\Sigma$의 원소 $c$의 곱셈}은 $T$의 원소 $c\cdot\alpha$를 유일하게 만든다.\footnote{따라서 여기서는 “우측” 곱셈, “우측” 영역 $T$, 그리고 그에 따라 “우측” 가군과 아이디얼을 다룬다. $T$에 좌측 곱셈 $\alpha\cdot c$를 바탕으로 삼으면 좌측가군과 좌측아이디얼의 대응하는 이론을 얻는다. 즉 $M$은 $\alpha$와 함께 $\alpha\cdot c$도 포함한다. 이때 결합법칙은 $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$ 꼴이다.}

이 연산들에는 다음 법칙들이 성립한다.
\begin{enumerate}
\item 덧셈의 결합법칙: $(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$.
\item 덧셈의 교환법칙: $\alpha+\beta=\beta+\alpha$.
\item 제한 없고 유일한 뺄셈의 법칙: 방정식 $\alpha+\xi=\beta$를 만족하는 원소 $\xi$가 $T$에 유일하게 존재한다($\xi=\beta-\alpha$로 쓴다).
\item 곱셈의 결합법칙: $a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$.
\item 분배법칙: \[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
이 조건들로부터 영원소의 존재와 뺄셈과 곱셈의 결합에 대해서도 분배법칙 \[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta;
\] 이 성립함은 잘 알려져 있다. 여기서 $(\dot{-})$는 $\Sigma$에서의 뺄셈이다. \emph{$\Sigma$가 단위원 $\varepsilon$을 포함하면 $T$의 모든 원소 $\alpha$에 대하여 $\varepsilon\cdot\alpha=\alpha$가 성립한다고 하자.}

$(\Sigma,T)$의 \NFolio{19}{55}가군 $M$은 다음 두 조건을 만족하는 $T$의 원소들의 계를 뜻한다.
\begin{enumerate}
\item \emph{$M$은 $\alpha$와 함께 $c\cdot\alpha$도 포함한다. 여기서 $c$는 $\Sigma$의 임의의 원소이다.}
\item \emph{$M$은 $\alpha$와 $\beta$와 함께 그 차 $\alpha-\beta$도 포함한다.} 따라서 $\alpha$와 함께 모든 정수 $n$에 대한 $n\alpha$도 포함한다.\footnote{정수는 다시 환의 원소가 아니라 줄여 쓰는 기호로 이해해야 한다.}
\end{enumerate}
이 정의에 따라 \emph{$T$ 자체도 $(\Sigma,T)$의 가군을 이룬다.} 특히 영역 $T$와 거기서 정한 연산들이 영역 $\Sigma$ 및 그 연산들과 일치하면 가군 $M$은 $\Sigma$의 우측아이디얼 $\ideal M$이 된다. 더 나아가 $\Sigma$가 가환이라고 가정하면 통상적인 아이디얼 개념을 얻는다. 따라서 아이디얼은 가군 개념의 특수한 경우이다.\footnote{가장 간단한 가군의 예는 정수계수 선형형식들의 가군이다. 여기서 $\Sigma$는 모든 유리정수로, $T$는 모든 정수계수 선형형식으로 이루어진다. $\Sigma$와 $T$에서 유리정수 대신 대수적 정수를 쓰거나, 이를테면 모든 짝수를 쓰면 조금 더 일반적인 가군을 얻는다. 선형형식 대신 매번 계수 전체를 하나의 원소로 보면 $\Sigma$와 $T$의 연산들은 실제로 서로 다르다. 비가환 다항식 환영역의 아이디얼은 Noether--Schmeidler의 공동논문에서 다룬다. 다른 특수한 비가환 영역의 아이디얼은 Hurwitz의 Vorlesungen über die Zahlentheorie der Quaternionen (Berlin, Springer 1919)과 거기서 인용한 Du Pasquier의 논문들에서 다룬다.}

가군에 대해서도 §~1의 모든 정의가 유지된다. 따라서 $\alpha\eqzero{M}$ 또는 $N\eqzero{M}$은 $\alpha$ 또는 $N$의 모든 원소가 $M$의 원소임을 뜻한다. 달리 말해 $\alpha$ 또는 $N$은 $M$으로 나누어진다. $M$이 $N$과 다른 원소들을 포함하면 $M$은 $N$의 진약수가 된다. $N\eqzero{M}$, $M\eqzero{N}$이면 $M=N$이다. 최대공약수와 최소공배수의 정의도 글자 그대로 유지된다. 특히 가군 $M$이 유한개의 원소 $\alpha_1\ldots\alpha_\varrho$를 포함하고 $M=(\alpha_1\ldots\alpha_\varrho)$, 즉 모든 $\alpha\eqzero{M}$에 대하여 \[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\] 가 되며, 여기서 $c_i$가 $\Sigma$의 원소이고 $n_i$가 정수이면, $M$을 \emph{유한가군}, $\alpha_1\ldots\alpha_\varrho$를 \emph{가군 기저}라고 한다.

\emph{이하에서는 §~1과 마찬가지로 다음 유한성 조건을 만족하는 영역 $(\Sigma,T)$만을 바탕으로 삼는다. $(\Sigma,T)$의 모든 가군은 유한가군, 따라서 가군 기저를 가진다.}

그러면 정리 I의 유한사슬 정리는 그곳의 증명이 보여 주듯 이 영역 $(\Sigma,T)$의 가군에도 성립하고, 따라서 §§~2, 3의 모든 전제가 충족된다. 최단표현과 축약표현에 관한 정의 I과 보조정리 I을 직접 옮길 수 있다. 각 가군을 유한개의 기약가군의 최소공배수로 나타낼 수 있다는 정리 II도 마찬가지이며, \NFolio{19}{56}보조정리 II는 그러한 최단표현이 모두 동시에 축약되어 있음을 보여 준다. 가군의 가약성을 그 보충부분의 성질로 나타내는 정리 III도 유지되고, 여기서 보조정리 III과 마침내 \emph{한 가군을 기약가군들의 최소공배수로 나타내는 서로 다른 두 최단표현에서 성분 수가 같다}는 정리 IV가 따른다. 또한 정리 IV는 축약표현에 관한 보조정리 I의 역인 보조정리 IV를 준다.

\emph{보충.} 같은 논증은 양쪽 영역 $T$, 즉 우측이면서 좌측인 영역에 대하여 가군을 일관되게 \emph{양쪽가군}, 곧 $\alpha$와 함께 $c\cdot\alpha$와 $\alpha\cdot c$를 모두 포함하고 $\alpha$와 $\beta$와 함께 $\alpha-\beta$를 포함하는 가군으로 이해해도 이 모든 정리와 정의가 유지됨을 보여 준다.

이 모든 정리는 \emph{나누어짐}과 \emph{최소공배수}라는 개념에만 의존하지만, 뒤의 유일성 정리들은 본질적으로 \emph{곱}의 개념에 의존하므로 직접 옮길 수 없다. 예를 들어 $T$의 두 원소의 곱이 정의되어 있지 않으므로 으뜸아이디얼과 소아이디얼의 정의를 가군으로 옮길 수 없다. 형식적으로 가능한 비가환환으로의 이식도 의미를 잃는다. 여기서는 연관 소아이디얼의 존재를 증명할 수 없고\footnote{실제로 여기서는 $p_1^{\lambda_1}\eqzero{\ideal Q}$, $p_2^{\lambda_2}\eqzero{\ideal Q}$로부터 $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$가 따르지 않으며, $(a\cdot b)^\lambda\eqzero{\ideal Q}$로부터 $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$도 따르지 않는다. 따라서 $\ideal P$가 아이디얼임도 증명할 수 없고, 소아이디얼의 성질을 가짐도 증명할 수 없다. 양쪽아이디얼의 경우에는 $\ideal P$가 아이디얼임은 증명할 수 있지만 소아이디얼임은 증명할 수 없다.} 기약아이디얼이 \protect\Example{54}으뜸임을 보이는 증명도 실패하기 때문이다. 그런데 이 두 사실이 뒤의 유일성 정리들의 토대이다. 반면 비가환환이 단위원을 가지면 서로소 및 서로소-기약아이디얼을 정의할 수 있고, 정리 II의 증명에 사용한 논증은 각 아이디얼을 \emph{유한개의} 쌍마다 서로소인 서로소-기약아이디얼들의 최소공배수로 나타낼 수 있음을 보여 준다.\footnote{특수한 “완전가약” 아이디얼에 대해서는 여기서도 유일성 정리를 세울 수 있다. Noether--Schmeidler의 공동논문을 참조하라.}

끝으로 $(\Sigma,T)$가 유한성 조건을 만족하기 위한 충분조건을 하나 덧붙인다. \emph{$\Sigma$가 단위원을 가지고 유한성 조건을 만족하며, $T$ 자체가 $(\Sigma,T)$의 유한가군이면 $(\Sigma,T)$의 모든 가군은 유한가군이다.}

\NFolio{19}{57}실제로 $\Sigma$에 단위원이 존재하므로 \[
 \ideal M=(f_1
 \ldots f_\varrho);\qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\] 여기서 $\bar b_i$는 $\Sigma$의 원소이고 $n_i$는 정수인 표현은 \[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\] 라는 표현도 준다. 여기서 $b_i$는 $\Sigma$의 원소이다. 실제로 $f_i=\varepsilon f_i$이므로 $n_if_i=n_i\varepsilon f_i$이고, $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$는 $\Sigma$에 속하므로 $b_i=\bar b_i+n_i\varepsilon$도 $\Sigma$의 원소이다. 이제 $T$에 관한 가정은 $T$의 모든 원소 $\alpha$가 \[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\] 꼴의 표현, 따라서 \[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\] 꼴의 표현을 가진다는 뜻이다. 둘째 표현은 $\varepsilon\tau_i=\tau_i$이므로 앞에서와 같이 첫째 표현에서 얻어진다.

이제 $\alpha$가 $(\Sigma,T)$의 한 가군 $M$의 원소들을 두루 달리면, $\tau_k$의 계수 $a_k$들은 $\Sigma$의 한 아이디얼 $\ideal M_k$를 두루 달린다. 따라서 위의 결과에 따라 모든 $a_k\eqzero{\ideal M_k}$는 \[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\] 로 나타난다. $\alpha^{(i)}$가 $M$의 원소이고 그 $\tau_k$의 계수가 $a_k^{(i)}$라고 하자. 그러면 $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$는 $M$에 속하면서 $\tau_1,
\ldots,\tau_{k-1}$에만 의존하는 원소이다. $\tau_k$를 더 이상 포함하지 않는 이 원소들 전체는 가군 $M'$을 이루며, 여기에 같은 절차를 반복할 수 있다. 유한번 반복하면 주장이 증명된다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{다항식영역의 특수한 경우.}
\end{center}\nopagebreak[4]

1. 바탕 환영역 $\Sigma$가 임의의 복소수 계수를 갖는 $x_1
\ldots x_n$의 모든 다항식으로 이루어진다고 하자. 이 환영역은 Hilbert의 가군 기저 정리(Ann. 36)에 따라 유한성 조건을 만족한다. 여기서는 \emph{우리 정리들과 소거론 및 가군론의 알려진 정리들 사이의 관계}를 다룬다.

이 관계는 잘 알려진 Hilbert 정리의 다음 특수한 경우로 얻어진다.\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), §~3, 313쪽.}

$f$가 소아이디얼 $\ideal P$의 모든 다항식의 영점인 $x_1
\ldots x_n$의 모든 유한 값계($\ideal P$의 영점)에서 0이 되면 $f$는 $\ideal P$로 나누어진다. 다시 말해 소아이디얼 $\ideal P$는 그 영점들에서 0이 되는 다항식 \emph{전체}로 이루어진다.\footnote{Lasker [Math. Ann. 60 (1905), 607쪽]가 보였듯 이 특수한 경우는 동차형식의 경우 직접 증명할 수도 있다. 거꾸로 여기서 동차 및 비동차 경우의 Hilbert 정리가 다시 따르며, 이를 다음과 같이 말할 수 있다. 아이디얼 $\ideal R$이 $\ideal M$의 모든 영점에서 0이 되면 $\ideal R$의 어떤 거듭제곱은 $\ideal M$으로 나누어진다. 그러나 이 정리와 위의 특수한 경우는 $x$의 값영역이 \emph{대수적으로 닫혀 있을 때}에만 성립한다. 따라서 우리 정리들만으로는 따를 수 없고 근의 존재를 이용해야 한다. 이를테면 영점이 $x_1=0,
\ldots,x_n=0$뿐인 아이디얼은 어떤 차수 이상인 $x$들의 모든 거듭제곱곱을 포함한다는 대목에서 그러하다. 나머지 증명은 우리 정리들을 이용하면 Lasker의 증명보다 조금 단순해진다. Lasker는 한 아이디얼을 극대 으뜸아이디얼들로 분해하는 일에도 Hilbert 정리를 사용해야 했기 때문이다.}

따라서 곱 $f\cdot g$가 $\ideal P$의 모든 영점에서 0이면 적어도 한 인자가 그 모든 영점에서 0이 된다. 그 영점들은 \emph{기약 대수도형}을 이룬다. \NFolio{19}{58}거꾸로 이것을 기약도형의 정의로 삼으면, 한 기약도형에서 0이 되는 모든 다항식은 소아이디얼을 이룬다. 따라서 소아이디얼과 기약도형은 일대일로 대응한다. 또한 $\ideal Q\eqzero{\ideal P}$, $\ideal P^\varrho\eqzero{\ideal Q}$이므로 으뜸아이디얼의 영점들은 그 연관 소아이디얼의 영점들과 일치한다.\footnote{으뜸아이디얼이 기약도형 하나를 가진다는 이 성질을 Macaulay는 정의로 삼는다(서론 참조). 반면 Lasker는 도형의 \emph{차원}이라는 개념만 정의에 넣고, 나머지는 \emph{추상적으로} 정의한다. $x_1=0,
\ldots,x_n=0$에서만 0이 되는 으뜸아이디얼은 Lasker에게 특수한 지위를 가진다.} 그러므로 한 아이디얼을 극대 으뜸아이디얼들의 최소공배수로 나타내면 그 아이디얼의 모든 영점을 기약도형들로 분해하게 되며, Lasker가 보였듯 그 역도 성립한다. \emph{따라서 연관 소아이디얼의 유일성을 증명하는 것은 여기서 대수도형을 기약도형들로 유일하게 분해할 수 있다는 소거론의 기본정리에 대응한다.} 영역의 다항식들을 영역의 기약다항식들의 곱으로 유일하게 나타낼 수 없고 따라서 소거론도 존재하지 않는 특수한 다항식영역에서는, 우리의 정리를 그 소거론 정리의 동치물로 볼 수 있다.

고립된 으뜸아이디얼들에 대응하는 기약도형들은 정확히 “최소 분해식”\footnote{예를 들어 J.~König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), 235쪽을 참조하라.}에 나타나는 것들이다. 실제로 고립되지 않은 각 극대 으뜸아이디얼의 영점들은 적어도 하나의 고립아이디얼의 영점이기도 하다. 곧 고립되지 않은 아이디얼의 연관 소아이디얼로 그 연관 소아이디얼이 나누어지는 고립아이디얼이다. 따라서 고립된 으뜸아이디얼의 유일성은 그 지수들에서 새로운 불변 중복도수를 준다. 으뜸아이디얼들을 기약아이디얼들로 분해하는 데 관한 유일성 정리들도 중복도의 관점에서 소거론을 보완하는 것으로 볼 수 있다.

이 \NFolio{19}{59}관찰들에 따라 여러 분해가 대수도형에 대하여 갖는 의미를 해석할 수 있다. 쌍마다 서로소인 아이디얼들에는 공통영점을 갖지 않는 도형들이 대응한다. 서로 상대소인 아이디얼들의 경우 한 아이디얼의 어느 기약도형도 다른 아이디얼의 공통영점도형이 아니다. 극대 으뜸아이디얼들은 모두 서로 다른 기약도형에서만 0이 된다. 기약아이디얼로 분해할 때에는 같은 기약도형이 여러 번 나타날 수도 있다.

일반 다항식영역 대신 모든 동차형식의 영역을 바탕으로 삼아도 된다는 점을 덧붙인다. 거기서는 같은 차수의 형식들에 대해서만 덧셈이 정의되지만, 이 연산들 아래에서도 일반 정리들이 유지됨을 쉽게 확인할 수 있다.\footnote{그러나 다의성이 있는 경우 동차분해뿐 아니라 비동차분해도 존재할 수 있음은 다음 예가 보여 준다. $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$.}

서로 다른 네 분해의 가장 간단한 예 하나는, 아래에 공식을 적을 것인데, 위의 논의에 따라 한 직선과 그 직선과 각각 꼬인 위치에 있으면서 서로 교차하는 두 직선으로 주어진다. 이 두 직선 가운데 하나는 두 직선의 교점과 다른 한 점을 더 높은 중복도로 포함한다. 서로소-기약아이디얼 분해에는 첫 직선과 그에 꼬인 위치에 있는 도형으로의 분해가 대응한다. 이 도형은 상대소-기약아이디얼 분해에서 두 직선으로 나뉜다. 극대 으뜸아이디얼 분해에는 더 높은 중복도의 점을 분리해 내는 일이 대응하고, 기약아이디얼 분해에는 이 점의 분해가 수반된다.

이 점을 원점으로, 그 점을 지나는 직선을 $y$축으로, 이 직선과 교차하는 직선을 $x$축에 평행하게, 그에 꼬인 위치의 직선을 $z$축에 평행하게 잡으면, 그러한 배치는 다음 \emph{기약아이디얼들}로 나타낼 수 있다.\footnote{이 가운데 처음 세 아이디얼은 소아이디얼이므로 기약이다. $\ideal B_4$는 약수 $(x^2,y,z)$와 $(x,y,z)$만 가지므로 기약이고, $\ideal B_5$는 그 \emph{모든} 약수가 다항식 $xy$를 포함하므로 기약이다.}
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
\emph{연관 소아이디얼들}은 다음과 같다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
\emph{극대 으뜸아이디얼들}은 다음과 같다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
\emph{상대소-기약아이디얼들}은 다음과 같다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
\emph{서로소-기약아이디얼들}은 다음과 같다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
이로부터 다음 \emph{전체아이디얼}을 얻는다.
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
여기서는 다음과 같다. & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
이때 아이디얼 $\ideal B_1$, $\ideal B_2$, $\ideal B_3$은 \NFolio{19}{60}고립되어 있고, 따라서 기약아이디얼 및 극대 으뜸아이디얼로의 분해에서도 유일하게 정해진다. 아이디얼 $\ideal B_4$와 $\ideal B_5$, 또 $\ideal Q_4$는 고립되어 있지 않다. 이들은 유일하게 정해지지 않고, 이를테면 다음으로 바꿀 수 있다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z),\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z);
\)}\par
 마찬가지로 $\ideal Q_4$는 다음으로 바꿀 수 있다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. 일반 (그리고 정수계수) 다항식영역과 마찬가지로, 다항식으로 이루어진 모든 \emph{유한 정역}도 --- Hilbert의 가군 기저 정리가 보여 주듯 --- 유한성 조건을 만족한다.\footnote{거꾸로 한 다항식영역이 유한성 조건을 만족하고, 각 다항식이 $x$에 관하여 더 낮은 차수의 승수를 사용하는 표현을 적어도 하나 허용하면 그 영역은 유한 정역이다.} 이때 계수들은 임의의 체에 속하게 할 수 있다. 여기서는 \emph{모든 짝다항식의 영역}에 대한 예를 하나 더 제시한다. 이는 $x^2\cdot y^2=(xy)^2$ 때문에 영역의 다항식들을 영역의 기약다항식들의 곱으로 유일하게 나타낼 수 없는 가장 간단한 영역이다. 앞의 예와 같은 배치를 이제 다음 \emph{기약아이디얼들}로 나타낸다.
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x^2-1,xy,y^2,yz);\qquad
 \ideal B_2=(y^2-1,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\)}\par\medskip
\emph{연관 소아이디얼들}은 다음과 같다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\)}\par\medskip
$\ideal P_1$이 소아이디얼이 된다는 것은 영역의 각 다항식이 다음 꼴이 된다는 데서 따른다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)}\par\smallskip
그러므로 다음과 같다고 하자.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\)}\par\smallskip
\NFolio{19}{61}그러면 $f_1\cdot f_2\eqzero{\ideal P_1}$로부터 다음 방정식들이 성립함이 따르고,
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0
\)}\par
여기서 $f_1\eqzero{\ideal P_1}$ 또는 $f_2\eqzero{\ideal P_1}$를 얻는다. 꼭 같은 방식으로 $\ideal P_2$가 소아이디얼이 됨을 알 수 있다. $\ideal P_3$는, 영역의 각 다항식이 $\ideal P_3$를 법으로 $y^2$의 다항식과 합동이므로, 소아이디얼이다. $\ideal P_4$는 영역의 모든 다항식으로 이루어진다. 따라서 $\ideal B_1$; $\ideal B_2$와 $\ideal B_3$도 소아이디얼로서 기약이다. 그런데 $\ideal B_4$와 $\ideal B_5$는 각각 진약수 $\ideal P_4$ 하나만을 가지므로 반드시 기약이다.

기약아이디얼들로부터 다음 \emph{극대 으뜸아이디얼들}을 얻는다.
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2);
\)}\par\medskip
 다음은 \emph{상대소-기약아이디얼들}이다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\)}\par\medskip
 다음은 \emph{서로소-기약아이디얼들}이다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2).
\)}\par\medskip
첫째 예에서와 마찬가지로 다음과 같다.
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5];
\)}\par
\noindent 여기서 \(\displaystyle
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad
 \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1;
\)\par
\noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad
여기서 \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par
나머지 기약아이디얼 또는 극대 으뜸아이디얼 $\ideal B_1$, $\ideal B_2$, $\ideal B_3$은 고립아이디얼이므로 유일하게 정해진다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{수론과 미분식 이론의 예.}
\end{center}\nopagebreak[4]

1. 바탕 영역 $\Sigma$가 모든 \emph{짝수 유리정수}로 이루어진다고 하자. 그러면 $\Sigma$의 각 수 $2a$에 수 $a$를 대응시킴으로써 $\Sigma$를 모든 유리정수의 영역과 일대일로 대응시킬 수 있다. 여기서 곧바로 $\Sigma$의 모든 아이디얼이 주아이디얼 $(2a)$임이 따른다. 아이디얼의 각 원소 $2c$에 대한 기저표현 $2c=n\cdot2a$에서 홀수 $n$은 유한합을 줄여 쓰는 기호일 뿐이다.

이 영역의 \emph{소아이디얼들}은 $\ideal P_0=\ideal O=(2)$와 $\ideal P=(2p)$로 주어지며, 여기서 $p$는 홀수 소수이다. 따라서 각 소아이디얼은 $\ideal P_0$로 나누어지지만 다른 어느 소아이디얼로도 나누어지지 않는다. \emph{으뜸아이디얼들}은 \[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{및}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\] 로 주어진다. 이들은 동시에 \emph{기약아이디얼들}이다. 소아이디얼들에 관하여 방금 말한 사실에 따라 서로 다른 홀수 소수에 속하는 어느 두 아이디얼도 서로 상대소이지만, 어느 $\ideal Q$도 어떤 $\ideal Q_{\varrho_0}$에 대해서는 상대소가 아니다.\footnote{실제로 홀수 $p_1\ne p_2$에 대하여 $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$이면 언제나 $2b\eqzero{2p_2^{\varrho_2}}$이다. 그러나 $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$에서는 $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$만이 따른다.} 따라서 $\ideal Q_{\varrho_0}$들이 유일한 비고립 으뜸아이디얼들이다. $a$를 소수 거듭제곱들로 유일하게 분해하는 것에는 \NFolio{19}{62}아이디얼 $(2a)$을 극대 으뜸아이디얼이면서 동시에 기약아이디얼인 것들로 나타내는 \emph{유일한} 표현 \[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1},\ldots,(2p_\alpha)^{\varrho_\alpha}];
\] 이 대응한다. 따라서 다항식영역의 예들과 달리 여기서는 \emph{비고립} 극대 으뜸아이디얼들도 \emph{유일하게} 정해진다. $\varrho_0=0$이면 이 표현은 동시에 서로 상대소인 아이디얼들로 된 표현이고, $\varrho_0>0$이면 그 아이디얼은 상대소-기약이다.

그러므로 모든 정수의 영역에서는 서로 다른 네 분해가 일치하지만, 여기서는 한편으로 극대 으뜸아이디얼 분해와 기약아이디얼 분해만이 일치한다. 다른 한편 $\varrho_0>0$일 때에는 서로소-기약 분해(영역이 단위원을 갖지 않으므로 모든 아이디얼이 서로소-기약이다)와 상대소-기약 분해가 일치하지만, $\varrho_0=0$일 때에는 서로소-기약 분해와 상대소-기약 분해가 서로 달라진다. 동시에 여기서는 한 소아이디얼이 다른 소아이디얼로 나누어지면서도 그와 같지 않을 수 있다는 예, 더 일반적으로 \emph{나누어짐으로부터 곱표현이 따르지 않는다}는 예를 이미 얻는다. 후자의 사실은 영역에 단위원이 없다는 데서 생기며, 모든 아이디얼이 주아이디얼임에도 영역의 수들을 영역의 기약수들의 곱으로 유일하게 나타낼 수 없는 이유이기도 하다. 따라서 여기서는 최소공배수를 도입하는 일이 필요하다. 모든 짝수 대신 \emph{고정된 소수 또는 소수 거듭제곱으로 나누어지는 모든 수}를 바탕으로 삼아도 사정은 정확히 \emph{똑같다}는 점을 덧붙인다.

반면 $\Sigma$가 \emph{합성수} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$\emph{로 나누어지는 모든 수}로 이루어지면 \emph{기약아이디얼과 으뜸아이디얼도 서로 달라진다.} 다시 모든 아이디얼은 주아이디얼 $(g\cdot a)$이다. \emph{소아이디얼들}은 다시 $\ideal P_0=\ideal O=(g)$와 $\ideal P=(g\cdot p)$로 주어지는데, 여기서 $p$는 $g$를 나누는 소수 $\mathfrak p$들과 다른 소수이다. 반면 \emph{기약아이디얼들}은 $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$와 $\ideal B_\varrho=(g\cdot p^\varrho)$로 주어진다. \emph{으뜸아이디얼들}은 $\ideal Q_\varrho=\ideal B_\varrho$와, 기약아이디얼들과는 다른 $
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu})
$ 로 주어진다. 여기서 $\ideal B_{\lambda_i}$들과 $\ideal Q_{\lambda_1\ldots\lambda_\nu}$는 모두 같은 연관 소아이디얼 $\ideal P_0=(g)$를 가진다. 여기서도 기약아이디얼로의 분해는 유일하고, 따라서 극대 으뜸아이디얼로의 분해도 유일하다. 그러므로 여기서도 비고립아이디얼들까지 유일하게 정해진다.

2. \emph{비가환 환영역}의 한 예는 Noether--Schmeidler의 논문에서 다룬 비가환 다항식영역의 아이디얼론이다. 특히 그 논문은 “완전가약” \NFolio{19}{63}아이디얼, 즉 분해의 성분들이 쌍마다 서로소이고 진약수를 갖지 않는 아이디얼을 다룬다. 따라서 성분들은 더더욱 기약이다. 그러므로 거기서 증명한 동형성에 더하여 §~9로부터 서로 다른 두 분해에서 \emph{성분 수가 같다}는 결과를 얻는다. 이로써 그 논문의 특수한 경우로 나오는 편미분 또는 상미분 선형미분식들의 연립계 분해에 관한 결과를 얻는데, 이 결과는 상미분 선형미분식 하나라는 잘 알려진 경우에도 지적된 적이 없는 듯하다.

동시에 고정된 아이디얼 $\ideal M$의 모든 잉여류로 이루어진 계 $T$는 비가환 다항식영역 $\Sigma$와 함께 이중영역 $(\Sigma,T)$를 이루며, $T$는 $\Sigma$에 관한 가군 성질을 가진다. 실제로 두 잉여류의 차는 다시 잉여류이고, 한 잉여류와 임의의 다항식의 곱도 잉여류이지만 두 잉여류의 곱은 존재하지 않는다(앞의 글 §~3). 그곳에서 “부분군”이라고 부른 잉여류의 계들은 따라서 바탕 환영역 $\Sigma$가 비가환인 이중영역 $(\Sigma,T)$의 가군 예를 이룬다.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{기본인자론의 예.}
\end{center}\nopagebreak[4]

여기서는 일반 전개에서 도출되는 기본인자론의 관점을 제시하지만, 기본인자론 자체는 \emph{알려져 있다}고 가정한다.

$\Sigma$를 $n^2$개의 원소를 가진 모든 정수행렬의 영역이라 하고, 덧셈과 곱셈은 행렬에 통상적인 뜻으로 정의하자. 그러면 $\Sigma$는 \emph{비가환 환영역}이다. 따라서 아이디얼들은 일반적으로 한쪽이고, 양쪽아이디얼들은 그 특수한 경우로만 포함된다.\footnote{이 영역의 아이디얼론은 Du Pasquier의 다음 논문들에서 다룬다: Zahlentheorie der Tettarionen, Dissertation Zürich, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906). Zur Theorie der Tettarionenideale, 같은 곳, 52 (1907). 둘째 논문의 내용은 모든 아이디얼이 주아이디얼임을 증명하는 것이다.}

먼저 \emph{모든 아이디얼이 주아이디얼임}을 보이겠다. 이를 위하여 우측아이디얼의 경우 각 행렬 $A=(a_{ik})$에 \NFolio{19}{64}정수계수 선형형식들의 가군 \[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,\ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\] 을 대응시킨다. 거꾸로 이 가군에는 $\mathsf{A}$의 기저를 주는 모든 행렬, 곧 $A$뿐 아니라 $U$가 유니모듈러인 $UA$도 대응한다. 더 일반적으로 곱 $PA$에는 $\mathsf{A}$의 배수인 가군 $\mathsf{B}$가 대응한다. $\mathsf{A}$의 한 선형형식은 0이 아닌 행을 하나만 가진 $P$들로 주어진다.

이제 $A_1,A_2,\ldots,A_\nu,\ldots$가 아이디얼 $\ideal M$의 모든 원소이고, $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$가 그에 대응하는 가군들이라고 하자. 이 가군들의 최대공약수를 $\mathsf{A}$라 하고, 이 가군 $\mathsf{A}$에 대응하는 가장 일반적인 행렬을 $UA$라 하자. 최대공약수의 정의에 따라 $\mathsf{A}$의 각 선형형식에는 행렬 $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$가 대응하며, 위에서와 같이 각 $P$는 0이 아닌 행을 하나만 가진다. 따라서 $\mathsf{A}$의 한 기저에 대응하는 행렬 $A$도 이제 일반적인 $P$를 사용한 그러한 표현을 가지며, 그 결과 $\ideal M$의 원소가 된다. 더 나아가 각 가군 $\mathsf{A}_i$는 $\mathsf{A}$로 나누어지므로 각 행렬 $A_i$도 $A$로 나누어진다. \emph{따라서 $A$, 더 일반적으로 $UA$가 $\ideal M$의 기저를 이룬다.} 좌측아이디얼의 경우에는 그에 맞추어 각 행렬의 열들을 한 가군의 기저로 보아야 한다. 모든 아이디얼은 주아이디얼이고, $A$와 함께 $AV$도 그 기저가 되며, 여기서 $V$는 임의의 유니모듈러 행렬이다.

이제 기본인자론과 연결하기 위하여 이하에서는 \emph{양쪽아이디얼}을 바탕으로 삼는다. 따라서 특히 $A$와 함께 $PAQ$도 아이디얼에 속한다. 그러면 위의 결과에 따라 그러한 아이디얼의 가장 일반적인 기저는 $UAV$로 주어지며, 여기서 $U$와 $V$는 유니모듈러이다. 따라서 기저원소들은 \emph{서로 동치인 행렬들의 한 류}를 모두 이룬다.\footnote{한쪽아이디얼의 기저원소들에는 각각 우측류 또는 좌측류가 대응한다.} 아이디얼과 류 사이에는 일대일 관계가 있고, 따라서 아이디얼과 그 류의 기본인자계 $(a_1\mid a_2\mid\cdots\mid a_n)$ 사이에도 일대일 관계가 있다. 여기서 $a_i$들은 잘 알려진 대로 음이 아닌 정수이며 각 수는 그 다음 수를 나눈다. 기본인자들이 정하는 표준형에 나타나는 그 류의 행렬을 따라서 아이디얼의 특별한 기저로 볼 수 있다. 아이디얼 또는 류의 나누어짐에서 기본인자들의 나누어짐이 따르고, 그 역도 성립한다.

그런데 Du Pasquier는 앞의 글 §~11에서 모든 양쪽아이디얼의 랭크가 $n$이고 모든 기본인자가 일치함을 보였다. 따라서 일반적인 기본인자를 다루려면 아이디얼이 아니라 양쪽류 자체에서 직접 출발해야 한다(이 류들도 큰 독일문자로 나타낸다). 이때 한 류 $\mathfrak A=UAV$는 \NFolio{19}{65}$A=PBQ$가 될 때 다른 류 $\mathfrak B$로 나누어진다.

일반적으로 다음이 성립한다. \emph{두 류의 최소공배수(최대공약수)는 대응하는 기본인자계들의 최소공배수(최대공약수)를 취하여 얻는다.}\footnote{논문 Zur Theorie der Moduln, Math. Ann. 52 (1899), 1쪽에서 E.~Steinitz는 기본인자계들의 최소공배수와 최대공약수로 류의 최소공배수(최대공약수)를 정의한다. 이와 독립적으로 류의 최소공배수는 H.~Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), 1쪽에 “합동합성”이라는 이름으로 나타난다.} 실제로 $(a_1\mid a_2\mid\cdots\mid a_n)$; $(b_1\mid b_2\mid\cdots\mid b_n)$; $(c_1\mid c_2\mid\cdots\mid c_n)$가---여기서 $c_i=[a_i,b_i]$이다---각각 $\mathfrak A$, $\mathfrak B$, $\mathfrak C^*$의 기본인자계라고 하자. 또한 $\mathfrak C=[\mathfrak A,\mathfrak B]$라 하자. 그러면 $\mathfrak C^*$는 $\mathfrak A$와 $\mathfrak B$로, 따라서 $\mathfrak C$로 나누어진다. 거꾸로 $\mathfrak C$의 기본인자들은 $\mathfrak C^*$의 기본인자들로 나누어지므로 $\mathfrak C$는 $\mathfrak C^*$로 나누어진다. 따라서 $\mathfrak C=\mathfrak C^*$이다. 최대공약수의 증명도 그에 맞추어 얻어진다.

기본인자 \protect\Example{17}$a_i$를 소수 거듭제곱들의 최소공배수로 유일하게 나타내는 것에는 $\mathfrak A$를 류 $\mathfrak Q$들의 최소공배수로 나타내는 표현이 대응한다. 이 류들의 기본인자는 한 소수의 거듭제곱들로 주어지며, 기호로는 \[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0);
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\] 이다. 특히 랭크 $\varrho$가 $n$과 같으면 이는 서로소인 서로소-기약류들로의 분해이며, 비가환 영역임에도 이 분해는 유일하다.

류 $\mathfrak Q$는 다음 기본인자계들에 대응하는 류들로 더 분해할 수 있다. \[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1});\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots;\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\] 여기서 $\mathfrak B_\nu$에는 매번 수 $1$이 $(\nu-1)$번 나타난다. 이를테면 $r_1=r_2=\cdots=r_\mu=0$이면 $\mathfrak B_1\ldots \mathfrak B_\mu$는 단위류와 같아지므로 분해에서 생략해야 한다. $\varrho=n$이면 $\mathfrak B_{\varrho+1}$에도 같은 말이 성립한다. 더 나아가 이를테면 $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$이면 $\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$는 $\mathfrak B_\nu$의 진약수가 되므로 역시 제외해야 한다. 남은 류들을 $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$라 하면 이들은 이제 최단표현을 주고, $\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ 는 \emph{$\mathfrak Q$를 기약류들로 나타내는 유일한 분해}이다. 실제로 $\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ 를 $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ 와 $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$ 의 최소공배수로 나타낼 수 있다고 하자. 그러면 $\mathfrak C$와 $\mathfrak D$의 기본인자계에서 처음 $(\nu-1)$자리에는 수 $1$이 놓여야 한다. $\nu$번째 \NFolio{19}{66}자리에서는 지수 $s_1$ 또는 $t_1$, 이를테면 $s_1$이 $r_\nu$와 같아야 한다. 그런데 $r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu$ 이므로 $\mathfrak C=\mathfrak B_\nu$이다. 따라서 $\mathfrak B_\nu$는 \emph{기약}이다.\footnote{반면 $\mathfrak B$들은 한쪽류들로는 더 분해될 수 있다. 여기서는 기본인자와 류 사이의 관계가 더 이상 일대일이 아니고, 따라서 기약 한쪽류들로의 분해도 유일하지 않다. H.~Brandt가 알려 준 다음 우측류 분해의 예가 이를 보여 준다. 여기서 류는 한 기저행렬 또는 그에 대응하는 가군으로 나타낸다. \[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\] 실제로 가군 $(\xi,p\eta)$, $(p\xi,\eta)$, $(p\xi,(p-1)\xi+\eta)$는 각각 진약수로 가군 $(\xi,\eta)$만을 가지므로 기약이며, 더 나아가 서로 다르다.} $p$를 $0$으로 바꾸면 $\mathfrak B_{\varrho+1}$에도 같은 사실이 성립한다. 그런데 이 기약류들은 각각 최소공배수를 만들 때 하나의 특정한 지수와 그 지수가 $\mathfrak Q$ 또는 $\mathfrak A$의 기본인자계에서 처음 나타나는 자리를 주며, $\mathfrak B_{\varrho+1}$은 랭크를 준다. 이 수들은 $\mathfrak Q$ 또는 $\mathfrak A$의 기본인자계에 의해 유일하게 정해지고 기본인자와 류 사이의 관계는 일대일이므로, $\mathfrak Q$의 기약류 분해, 마찬가지로 임의의 류의 기약류 분해는 \emph{유일하다}.

정리하면 다음과 같다. \emph{원소 수가 제한된 정수행렬들의 모든 양쪽류 $\mathfrak A$는 유한개의 기약 양쪽류들의 최소공배수로 유일하게 나타낼 수 있다. 각 기약류는 $\mathfrak A$의 기본인자계의 고정된 소인수 하나, 그에 딸린 지수 하나, 그리고 그 지수가 처음 나타나는 자리를 나타낸다. 인수 $0$에 대응하는 기약류는 $\mathfrak A$의 랭크를 나타낸다.}

\begin{flushleft}
에를랑겐, 1920년 10월.
\end{flushleft}
\begin{center}
(1920년 10월 16일 접수.)
\end{center}

\PaperStart{20}{1922}{절대기약성의 한 대수적 판정기준}\NFolio{20}{26}
\setcounter{footnote}{0}
\section*{20. 절대기약성의 한 대수적 판정기준}
\begin{center}
지은이\\[0.25em]
에미 뇌터 (괴팅겐)\\[0.6em]
Math. Ann. 85 (1922), 26--33쪽
\end{center}

임의의 추상적으로 정의된 체에 계수를 둔 다항식은, 그 \protect\Example{1}계수영역을 확대하여 얻을 수 있는 대수적으로 닫힌 체에서도 기약으로 남을 때 \emph{절대기약}이라고 한다\srcfnmark{1)}. \srcfntext{1)}{모든 체는 본질적으로 유일한 방식으로 대수적으로 닫힌 체, 곧 \emph{한} 변수의 모든 다항식이 일차인자들로 분해되는 체로 확대될 수 있음을 E.~Steinitz가 “Algebraische Theorie der Körper”(J. f. M. \textbf{137} (1910), 167쪽)에서 보였다. 이로써 그는 대수학의 기본정리에 대한 유리적 등가물을 제시하였다.}\addtocounter{footnote}{1} 이하에서는 주어진 체에 대한 기약성과 달리 절대기약성은 \emph{대수적으로} 포착할 수 있음을 보이겠다. 더 정확히는 다음 정리가 성립한다.

\emph{부정원을 계수로 하는 $n\geqq2$개 변수의 각 다항식에는 그 계수들과 또 다른 부정원들의 정수계수 다항함수 하나, 곧 가약성형식을 대응시킬 수 있다. 같은 차수의 각 특수 다항식이 절대기약이기 위한 필요충분조건은 그 가약성형식이 0이 되지 않는 것이다.} 다시 말해, \emph{가약성형식이 부정원들에 관하여 항등적으로 0이 되고 차수저하를 일으키지 않는 계수의 각 특수 값의 계에 대하여 특수 다항식은 가약이며, 역도 성립한다.}

다항식 대신 변수를 하나 더 가진 동차형식을 생각하면, 차수조건은 계수계가 항등적으로 0이 되지 않는다는 더 간단한 조건으로 바뀐다.

이 정리에서는 A.~Ostrowski가 처음 세운 다음 명제도 직접 따라 나온다.\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, 279쪽(296쪽의 보조정리). 통상적인 수로 이루어진 체의 경우에는 Ostrowski도 위의 주정리에 도달한 것으로 알고 있으며, 그 연구를 곧 출판할 예정이다. 나의 증명 배열에서 주정리가 임의의 추상적으로 정의된 체에 대하여 성립하는 것은 부정원들에 대하여 만든 가약성형식이 \emph{특별히 바탕에 둔 체와 무관한 수계수}를 갖기 때문이다.}

\leavevmode\NFolio{20}{27}\emph{대수적 수를 계수로 하는 모든 절대기약 다항식은, 계수영역을 포함하는 유한 대수적 수체 $\frK$의 모든 소아이디얼을 법으로 하여 기약으로 남으며, 많아야 $\frK$의 유한개의 소아이디얼만 예외이다. 특히 $\frK$는 유리수체일 수도 있다.}

상대적으로 정수적인 함수의 이론에 대한 더 많은 응용\srcfn{3)}{D.~Hilbert, Mathematische Probleme. Gött. Nachr. 1900, 253쪽, 문제 14.}은 다른 곳에서 다룰 예정이다.

1. 우선 \emph{부정원을 계수로 하는 $n\geqq2$개 변수의 모든 다항식이 절대기약}임을 보이자. 다음과 같이 두자. \srcnumdisplay{(1)}{\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
} 여기서 $A$와 $B$는 부정원이고 $C(A,B)$는 $A$와 $B$의 정수계수 쌍선형 결합이 된다. 따라서 몫 $D=C(A,B)/C_{0\ldots0}(A,B)$ 들은 몫 $A/A_{0\ldots0}$와 $B/B_{0\ldots0}$의 유리함수이다. 그런데 이 함수들의 개수는 인수들의 개수보다 크다. 각각 $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ 개이며 \[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad n\geqq2,\ l>0,\ m>0\text{일 때}.
\] 이기 때문이다. 그러므로 $D(A,B)$들 사이에는 적어도 \emph{하나의} 대수적 관계가 있고, 따라서 $C(A,B)$들 사이에도 그러한 관계가 있다. \srcnumdisplay{(2)}{\varPhi(Z)\ne0\quad[Z_{k_1\ldots k_n}\text{에 관하여 항등적으로}],\
\varPhi(C(A,B))=0\quad[A,B\text{에 관하여 항등적으로}],
} 여기서 $\varPhi$는 정수계수 다항식이다.

따라서 \emph{부정원 $Z$}를 계수로 가진 다항식 \srcnumdisplay{(3)}{E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m)
} 은 $n\geqq2$일 때 반드시 \emph{절대기약}이다\srcfnmark{4)}. \srcfntext{4)}{2절의 표현을 쓰면, 부정원 $Z$가 $\mathfrak P$의 영점이 아니기 때문이다.}\addtocounter{footnote}{1}

2. $Z=C(A,B)$를 대입할 때 $A,B$에 관하여 항등적으로 0이 되는 이 다항식 $\varPhi(Z)$들의 전체는 \emph{다항식들로 이루어진 아이디얼}\srcfnmark{5)}을 이루며,\srcfntext{5)}{이러한 전체는 보통 가군이라 부른다. 그러나 이를 특징짓는 성질은 $\varPhi_1$과 $\varPhi_2$와 함께 $\varPhi_1-\varPhi_2$도 포함하고, $\varPhi$와 함께 $\varPsi\cdot\varPhi$도 포함한다는 것이다. 여기서 $\varPsi$는 $Z$의 임의의 정수계수 다항식이다. 이는 바로 아이디얼의 성질이다.}\addtocounter{footnote}{1} 더 정확히는 \emph{소아이디얼 $\mathfrak P$}을 이룬다. 실제로 이 대입에 의하여 곱 $\varPhi_1\varPhi_2$가 0이 되면 적어도 한 인자가 0이 된다. (2)는 $A,B$에 관하여 \NFolio{20}{28}항등적으로 성립하므로 모든 특수한 값의 계 $\mathsf{A},\mathsf{B}$에 대해서도 그대로 성립한다. 여기서 $\mathsf{A},\mathsf{B}$, 따라서 또한 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$는 임의의 체의 원소를 뜻한다. \emph{그러므로 어떤 확대체에서 가약인 모든 다항식의 계수 $\mathsf{\Gamma}$는 조건 $\varPhi(\mathsf{\Gamma})=0$을 만족하며}, $\mathfrak P$의, 또는 $\mathfrak P$의 유한개의 기저다항식의 영점이다. 이제 남은 것은 \emph{역의 증명}이다.

이에 대하여, 새로운 변수 $y$를 도입하여 다항식 (1)을 차수 $l,m,l+m$의 \emph{동차형식} $F(x,y)$, $G(x,y)$, $H(x,y)$로 바꾸어도 $A,B,C$ 사이의 모든 관계가 유지됨을 주의해야 한다. 따라서 이를테면 $F(x,y)$\srcfn{6)}{$F,G,\ldots,f,g,\ldots$의 부정원들을 특수한 값의 계로 바꾸어 생기는 다항식과 형식은 언제나 \emph{윗줄을 그어} 표시한다: $\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$.}가 $y$의 한 거듭제곱이 되는 계수, 곧 비동차 다항식으로 넘어갈 때 $\bar H(x)$의 차수저하가 대응하고 분해는 대응하지 않는 계수 $\mathsf{\Gamma}$도 $\mathfrak P$의 영점이 된다. 이 차수저하를 제외하면 역이 언제나 성립함을, 따라서 특히 \emph{동차형식에 대해서는 역이 예외 없이 성립함}을---$\mathsf{\Gamma}$가 모두 0이 되지 않는 한--- 보게 될 것이다. 달리 말하면 \emph{$\mathfrak P$의 각 영점은 한 확대체의 원소 $\mathsf{A},\mathsf{B}$에 의한 매개표현 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$으로 주어진다}\srcfnmark{7)}.\srcfntext{7)}{$\mathfrak P$의 영점들이 “일반적으로” 매개표현으로 주어진다는 것은, 기약 대수도형을 정의한다는 소아이디얼 $\mathfrak P$의 성질에서 따라온다. 그러나 잘 알려진 대로 이로부터---내가 처음에 놓쳤고 A.~Ostrowski가 오래전에 지적해 준 점인데---매개표현이 어떤 특수한 값의 계에서도 실패하지 않는다는 것은 따라오지 않는다. --- 여기서 제시하는 증명은 더 초등적인 개념들에 바탕을 둔다.}\addtocounter{footnote}{1}

이를 증명하기 위하여 유한개의 함수 $\varPhi(Z)$를 직접 구성한다. 즉 Kronecker 치환
\begingroup\postdisplaypenalty=10000\relax\[
 x_\lambda=\xi^{d^{\,n-\lambda}}\text{\srcfnmark{8)}}
\]\srcfntext{8)}{Festschrift, 11쪽.}\endgroup
을 이용하여 (1)의 다항식들을 \emph{한} 변수의 다항식들에 대응시킨다. 그 지수들에 결락이 생김을 보이고, 대응하는 계수의 노름을 만들어 함수 $\varPhi(Z)$와 찾는 판정기준을 얻는다.

\addtocounter{footnote}{1}

3. 다음과 같이 두자. \srcnumdisplay{(4)}{\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
} Kronecker \NFolio{20}{29}치환에 따라 (1)의 $F,G,H$에는 각각 다음 다항식들이 대응한다. \srcnumdisplay{(5)}{\begin{aligned}
 f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
 g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
 h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
} 이 대응은 잘 알려져 있듯이 \emph{일대일}이다. (5)에 나타나는 모든 \emph{유도지수}에 대하여 $k=0$이면 $k_1=0,\ldots,k_n=0$이기 때문이다. 따라서 $i+j=i'+j'$이면 $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$ 이다. 그러므로 서로 다른 곱 $\xi^i\xi^j$가 같은 지수 $\xi^k$를 주는 것은, 대응하는 $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ 도 같은 지수를 줄 때뿐이다. 따라서 \srcnumdisplay{(6)}{h(\xi)=f(\xi)g(\xi),
} 를 얻으며, $f(\xi)$와 $g(\xi)$에 유도지수 이외의 지수가 나타나지 않는 관계 (6)가 성립하면 거꾸로 \srcnumdisplay{(7)}{H(x)=F(x)G(x).
} 를 얻는다. 이때 \emph{$f(\xi)$와 $g(\xi)$의 유도지수에는 실제로 결락이 생긴다.} $f(\xi)$의 최고지수는 $l\cdot d^{n-1}$, 그다음 지수는 $(l-1)d^{n-1}+d^{n-2}$이고, 그 차는 $d^{n-2}\cdot(d-1)>1$ 이다. 실제로 $d=l+m+1\geqq3$, $n\geqq2$이다. $g(\xi)$에 대해서도 같다.

부정원 $A,B$에 대하여 성립하는 관계 (6)과 (7)은 모든 특수한 값의 계 $\mathsf{A},\mathsf{B}$에 대해서도 유지된다. 이때 차수가 보존되도록 변수 $\eta$와 $y$를 써서 (6)과 (7)을 동차화한다. \emph{따라서 동차형식 $\bar{H}(x,y)$가 한 대수적 확대체에서 인수분해되는 것은, 그 체에서 대응하는 이원형식 $\bar{h}(\xi,\eta)$가 두 인자로 분해되고 그 인자들에 유도지수 이외의 지수가 나타나지 않을 때 그리고 그때뿐이다.}

4. 2절 끝에서 말한 노름의 구성을 수행하기 위하여 \[
 a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\] 를 새 부정원들이라 하자. 다음과 같이 둔다. \srcnumdisplay{(8)}{\begin{aligned}
 \varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
     =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
 \psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
     =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
 \chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
     =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
} 여기서 $r,s,t$는 각각 동차화한 기본대칭함수이다. 즉 각 열에 관하여 선형인 $a,b$ 열들의 대칭함수로서, 각 열에 \NFolio{20}{30}관하여 따로 같은 차수로 동차인 모든 정수계수 다항 대칭함수는 이들로 정수계수 다항식으로, 그리고 오직 한 가지 방식으로 나타난다.

이제 또 다른 부정원 $u_{\mu\nu}$를 써서 선형형식 \srcnumdisplay{(9)}{\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
} 를 만든다. 합은 미리 정한 지표 $\mu$와 $\nu$에 걸쳐 취한다. $\zeta(u)$와, 열 $a,b$의 치환에 의하여 생기는, $\zeta(u)$과도 다르고 서로도 다른 모든 켤레의 곱---$\zeta(u)$를 $r_\mu(a,b)$와 $s_\nu(a,b)$의 체의 함수로 볼 때, $t(a,b)$의 체에 관한 $\zeta(u)$의 노름 $N(\zeta(u))$---은 그러면 모든 열 $a,b$의 정수계수 대칭함수가 되고, 각 열에 관하여 같은 차수로 동차이다. 따라서 위에서 말한 바에 따라 $t(a,b)$와 $u_{\mu\nu}$의 유일하게 정해지는 정수계수 다항함수가 된다. \srcnumdisplay{(10)}{N(\zeta(u,a,b))=T(t(a,b),u)\qquad[a,b,u\text{에 관하여 항등적으로}].
} 같은 고찰은 \[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[a,b,u,z\text{에 관하여 항등적으로}]
\] 도 성립함을 보여 주며, 여기서 모든 $T$는 $t$와 $u$의 정수계수 다항함수를 뜻한다. 이 항등식의 양변은 $z=\zeta(u)$일 때 0이 된다. 그것도 기본대칭함수 $r(a,b)$, $s(a,b)$가 대수적으로 독립이므로, (8)에 따라 $t(a,b)$를 $r$와 $s$의 정수계수 쌍선형 결합 $w(r,s)$와 같다고 놓고 $\zeta(u)$를 $r$와 $s$의 함수로 보면, $r,s$에 관하여 항등적으로 0이 된다. 따라서 \srcnumdisplay{(11)}{\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[r,s,u\text{에 관하여 항등적으로}].\ \text{\srcfnmark{9)}}\end{gathered}
} \srcfntext{9)}{(9)의 합을 모든 지표에 걸쳐 취하면 (11)은 Gauss 정리에 대한 Kronecker의 확장이 되며, 증명의 배열도 본질적으로 Kronecker의 것이다. Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke 2, 417쪽.}
\addtocounter{footnote}{1}

항등식 (10)과 (11)은 $a,b$의 모든 특수 값의 계 $\alpha,\beta$, 또는 $r,s$의 특수 값의 계 $\varrho,\sigma$에서도 유지된다. 특히 (9)에 나타나는 지표 $\mu,\nu$에 대하여 모든 곱 $\varrho_\mu\sigma_\nu$가 0이 되도록 $\varrho,\sigma$를 택하면, 대입에 따라 $\zeta(u)$가 0이 된다. $w(\varrho,\sigma)=\tau$로 두면 (11)에서 \srcnumdisplay{(12)}{T(\tau,u)=0\qquad[u\text{에 관하여 항등적으로}].
} 를 얻는다.

역으로 $\tau_0,\ldots,\tau_{p+q}$를 모두 0이 되지는 않는 \emph{값의 계로서}, (12)\emph{를 만족하는} 것이라 하자. 한 대수적 확대체에서는 \srcnumdisplay{(12)}{\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
} 라는 분해가 존재한다. 각 인자에서 $\alpha$와 \NFolio{20}{31}$\beta$가 동시에 0이 되지는 않지만\srcfnmark{10)}, 몇몇 $\alpha$ 또는 $\beta$는 0이 될 수 있다. \srcfntext{10)}{이 유리적 “대수학의 기본정리”가 2절 끝에서 말한 역이 예외 없이 성립한다는 사실의 바탕이 되는 존재정리이다.}\addtocounter{footnote}{1} 따라서 $\tau=t(\alpha,\beta)$이다. 이 값들을 (10)에 넣으면 (12)에 따라 $\zeta(u,\alpha,\beta)$ 또는 그 켤레인자 하나가 $u$에 관하여 항등적으로 0이 된다. $\alpha,\beta$의 번호를 알맞게 매긴 뒤 $r(\alpha,\beta)=\varrho$, $s(\alpha,\beta)=\sigma$로 두면, 이는 $\bar\chi(\xi,\eta)$가 \emph{적어도 하나의 다음 분해를 허용한다}는 뜻이다. \srcnumdisplay{(13)}{\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
} \emph{여기서 $\zeta(u)$에 나타나는 모든 곱 $\varrho_\mu\sigma_\nu$는 0이 되지만, $\varrho$ 전체나 $\sigma$ 전체가 0이 되지는 않는다.}

5. 이제 (8)의 차수 $p,q$가 $ld^{n-1}$와 $md^{n-1}$와, 곧 (5)의 $f(\xi)$와 $g(\xi)$의 차수와 같다고 하자. 지표 $\mu,\nu$를 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$로 나누되, $\mu^{(1)}$은 $f(\xi)$에 없는 모든 지수를, $\nu^{(1)}$은 $\psi(\xi,\eta)$에서의 $\xi$의 모든 지수를, 마찬가지로 $\nu^{(2)}$는 $g(\xi)$에 없는 모든 지수를, $\mu^{(2)}$는 $\varphi(\xi,\eta)$에서의 $\xi$의 모든 지수를 두루 돌게 하자. 나아가 \[
 e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\] 을 다항식 (3)에 대응하는 한 변수의 다항식이라 하고, \[
 S(Z,u)
\] 은 $Z$와 $u$의 정수계수 다항식으로서, $T(t,u)$---(9)에서 합을 위의 지표 $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$에 걸쳐 취할 때 (10)의 유일하게 정해지는 우변---에서 $t$들을 $e(\xi)$의 계수 $Z$와 해당하는 0들로 바꾸어 생기는 것이라 하자.

이제 $r,s$를 $f(\xi)$와 $g(\xi)$의 계수 $A,B$와 대응하는 0들로 바꾸면, 이 대입에 의하여 위에서 지정한 합에서는 $\zeta(u)$가 \emph{0이 된다}. 또 $t=w(r,s)$는 $h(\xi)$의 계수 $C(A,B)$와 대응하는 0들로 바뀌므로, $T(t,u)$는 $S(C(A,B),u)$로 바뀐다. 따라서 항등식 (11)에서 \srcnumdisplay{(14)}{S(C(A,B),u)=0\qquad[A,B,u\text{에 관하여 항등적으로}].
} 을 얻는다. \NFolio{20}{32}(14)는 각 특수 값의 계에서도 유지된다. 그러므로 한 \emph{확대체에서 두 인자로 분해되는} 특수 $\bar H(x)$, 또는 일반적인 $\bar H(x,y)$의 계수 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$는 조건 \srcnumdisplay{(15)}{S(\mathsf{\Gamma},u)=0\qquad[u\text{에 관하여 항등적으로}].
} 을 만족한다.

역으로 모두 0이 되지는 않는 다항식 $\bar H(x)$, 또는 형식 $\bar H(x,y)$의 계수 $\mathsf{\Gamma}$가 조건 (15)를 만족한다고 하자. 위에서 본 바에 따라 이는 $T(\tau,u)=0$과 동치이며, 여기서 $\tau$는 $\bar h(\xi,\eta)$의 모든 계수를 뜻한다. (13)에 따라 $\mathsf{\Gamma}$의 한 확대체에는 \[
 \bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\] 라는 분해가 존재한다. 지정한 합 때문에 $\bar f$와 $\bar g$에는 유도지수 이외의 지수가 나타나지 않는다. 따라서 \[
 \bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\] 라는 관계가 성립한다. $y=1$일 때 어느 인자도 0차가 되지 않으면, 특히 $\mathsf{\Gamma}$가 $\bar H(x)$의 차수저하를 일으키지 않으면 \[
 \bar H(x)=\bar F(x)\cdot\bar G(x).
\] 도 성립한다.

\emph{그러므로 조건} (15)\emph{는 $\bar H(x,y)$가---차수저하를 제외하면 $\bar H(x)$도---한 확대체에서 두 인자로 분해되기 위한 필요충분조건이다.}

이로부터 또한 $S(Z,u)$가 $Z$와 $u$에 관하여 항등적으로 0이 될 수 없음이 따라온다. 1절에서 $n\geqq2$일 때 부정원을 계수로 하는 다항식, 따라서 변수가 하나 더 많은 대응하는 동차형식도 절대기약임을 보였기 때문이다. 그러므로 $U$를 $u$의 거듭제곱곱이라 할 때 \[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\] 이 되고, 여기서 $\varPhi_\lambda(Z)$들은 (14)에 따라 $\mathfrak P$의 다항식이 된다. 이로써 \emph{$\mathfrak P$에는, $\mathsf{A}$와 $\mathsf{B}$가 $\mathsf{\Gamma}$의 한 대수적 확대체에 속하는 매개표현 $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$으로 주어지는 것 이외의 영점이 없음을 보였다.} 따라서 2절 끝에서 말한 역이 증명되었다.

6. 이제 \emph{절대기약성의 조건}을 직접 정식화할 수 있다. (3)의 $E(x)$의 차수를 가능한 모든 방식으로 두 양의 정수의 합 $l+m$으로 나누고, 각 분해에 대하여 형식 $S(Z,u)$를 만들면 된다. 이 형식들을 모두 곱한 \srcnumdisplay{(16)}{R(Z,u)=\prod S(Z,u)
} 이 $E(x)$의 \NFolio{20}{33}\emph{가약성형식}이다. 실제로 위에서 본 바에 따라 $\bar E(x)$, 또는 $\bar E(x,y)$가 분해될 때마다 (16)의 한 인자가 0이 되고, 역도 성립한다. 이로써 \emph{서론에서 세운 주정리가 증명되었고}, 동시에 가약성형식을 유한 단계로 실제 구성하는 방법도 보였다.

7. \emph{가약성형식의 존재} (16)에서 서론에서 말한 \emph{Ostrowski 정리}가 곧바로 따라 나온다. 대수적 정수 $\mathsf{\Gamma}$를 계수로 가진 절대기약 다항식을 \[
 \bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
 \qquad(k_1+\ldots+k_n\leqq v)
\] 라 하자. $\frK$는 모든 $\mathsf{\Gamma}$를 포함하는 유한 대수적 수체이고, $\mathfrak p$는 $\frK$의 소아이디얼이라 하자.

$\bar E(x)$의 정확한 차수에 맞추어 만든 $E(x)$의 가약성형식 $R(Z,u)$는 $Z=\mathsf{\Gamma}$를 대입해도 \emph{0이 아니며}, \[
 R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[u\text{에 관하여 항등적으로}].
\] 가 된다. 따라서 아이디얼 $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$은 $\frK$의 소아이디얼들 가운데 \emph{유한개}로만 나누어진다. 그러므로 $\mathfrak p$가 이 유한개와 다르면 $R(\mathsf{\Gamma},u)$는 $\mathfrak p$를 법으로 하여 항등적으로 0이 되지 않는다. $\mathfrak p$를 법으로 한 잉여류들이 다시 체를 이루므로, $\bar E(x)$는 \emph{$\mathfrak p$를 법으로 하여 기약}, 더 정확히는 절대기약이다. $\bar E(x,y)$도 마찬가지이므로 $\mathfrak p$를 법으로 한 차수저하도 일어나지 않는다.

$\bar E(x)$의 계수들이 대수적 분수라면, $\mathfrak p$는 공통분모 $\varDelta$를 나누는 유한개의 소아이디얼과도 다르다고 가정해야 한다. 나머지 모든 소아이디얼을 법으로 할 때에는 $\bar E(x)$를 $\varDelta\cdot\bar E(x)$로 바꿀 수 있으므로 위 가정들이 성립한다. 이로써 정리가 증명되었다.

\medskip
에를랑겐, 1921년 8월.

\begin{center}
(1921년 8월 28일 접수.)
\end{center}

\PaperStart{21}{1922}{형식적 변분법과 미분불변식}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922), 68--71쪽 (R.~Weitzenböck, Differentialinvarianten에 수록)
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. 형식적 변분법과 미분불변식.\footnote{이 항목은 E.~Noether가 집필하였다.}}

모든 미분불변식을 생성하고 주요 정리들을 유도하는 일은 변분법의 형식적 방법을 사용하면 가장 통일적으로 수행할 수 있다. 이 원리는 Riemann\textsuperscript{78)}에게서 비롯되었고, 형식론의 관점에서는 Lipschitz\textsuperscript{73)}가 이를 가장 본격적으로 전개하였다.

동차형식 $f(dx)$ --- 여기서 \[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\] 이라고 하자 --- 에 딸린 변분문제 \srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right)} 에서 출발하면, 부분적분을 거쳐 다음 불변 방정식계에 이른다. \[
 2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\] Lagrange 식 $\psi_i$들은 $dx$에 반변이다. 이를 형식적으로 가장 간단히 확인하려면, 부분적분에 대응하면서 적분을 포함하지 않는 다음 형식적 항등식으로 $\psi_i$를 정의하면 된다(Lagrange의 중심방정식\footnote{특수한 $f$에 관한 이 명칭은 Heun에게서 비롯되었다. 그의 논문 IV, 1 II, 447쪽 참조.}). \[
 \delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
 \qquad
 \left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right)
\] $f$와 $df_\delta$가 모두 불변식이므로 우변도 불변식이다. 특히 이차형식의 경우에는 \[
 \delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
 =-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\] 를 얻는다. 여기서 $d$를 그것과 동변인 $(d+\lambda\delta)$로 바꾸고 $\lambda$의 거듭제곱별로 계수를 비교하면, 이에 대응하는 다음 항등식계를 얻는다. \srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.} 여기서 $\psi_\mu(d,\delta)$가 반변벡터임이, 따라서 특히 $\psi_\mu(d,d)$와 $\psi_\mu(\delta,\delta)$도 반변벡터임이 따른다. (141)에서 $\psi_\mu(d,\delta)$를 계산하면 \[
 \psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
 \sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\] 이고, 여기서 다음 동변벡터를 얻는다. \srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.} $p^\sigma(d,d)=0$으로 \NFolio{21}{69}놓으면 측지선의 방정식이 됨은 분명하다.

동변벡터 $p^\sigma(d,\delta)$를 알면 공변미분을 곧바로 얻을 수 있다(19번 참조). 이를테면 $h(d,\delta)$가 두 열 $dx$와 $\delta x$의 형식이라면, \srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)} 은 불변식들의 차이이므로 그 자체도 불변식이며, 이차 미분들이 소거되도록 만들어져 있다. 따라서 $h^{(1)}(dx,\delta x)$는 일차 미분만을 포함하는 형식, 곧 $h$의 공변미분이다. $h$가 더 많은 열 $d^{(1)}x,\ldots,d^{(\lambda)}x$를 포함할 때에도 같은 사실이 성립한다.\footnote{Lipschitz, J. f. Math. 72 (1870), 17쪽.}

Riemann과 Lipschitz의 곡률형식도 같은 원리에 따라 구성된다. $\delta^2 f$에서 출발하여 “제2변분의 정규형” \srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,} 으로 넘어간다. 이는 불변식들의 결합이므로 다시 불변식이며, Lagrange의 중심방정식을 일반화하여 삼차 미분들이 이미 소거되어 있다. 이차 미분은 공변미분의 경우와 마찬가지로 다음 차이를 만들어 소거한다. \srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},} 이는 다음과 같이 쓸 수도 있다.\footnote{Lipschitz, J. f. Math. 82 (1876), §~1.} \srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}} $K$의 구성법은 $\Omega$에서 $p(d,\delta)$와 $p(\delta,\delta)$, 또는 (141)의 우변들을 영으로 놓아 이차 미분을 소거하는 것이라고도 표현할 수 있다. 이것이 Riemann의 곡률형식 정의이다(21번 참조). 다만 (146)이 특히 분명히 보여 주듯이, 미분을 수행한 뒤에야 비로소 영으로 놓아야 \NFolio{21}{70}한다는 점을 명시적으로 유의해야 한다. Lipschitz의 형식적 구성법은 이 어려움을 피한다. 마찬가지로 공변미분 $h^{(1)}$ (143)도 $\delta h$에서 $p(d,\delta)\ldots$를 영으로 놓아 이차 미분을 소거한 것으로 정의할 수 있다.

곡률형식에 공변미분을 차례로 취하면 형식열 $[\Phi_4,\Phi_5,\ldots\text{ (Christoffel의 기호)}]$을 얻는다. Christoffel과 Ricci에 따르면 여기에 $f$를 덧붙였을 때 이 형식열의 사영불변식들은 이차형식의 모든 미분불변식을 빠짐없이 주며, 별도의 적분가능성 조건 없이 선형변환에 관한 이 형식열의 동치는 두 이차 미분형식의 동치를 뜻한다(22번 참조). 이 환원정리의 내적인 근거는 변분문제 (140)에서 생기는 Riemann 정규좌표의 존재에 있다(20번 참조). 이 좌표는 한 점을 지나는 측지선들을 직선으로 바꾸므로, $x$를 임의로 변환할 때 선형적으로 변환된다. 따라서 모든 불변식을 구성하는 문제와 동치 문제는 $f$를 정규좌표로 전개했을 때의 각 동차 성분에 관한 대응 문제로 환원된다. 그리고 이 성분들은 $f,\Phi_4,\Phi_5,\ldots$의 선형결합으로 이루어짐을 보일 수 있다. 이차형식의 경우에는 E.~Noether의 주\textsuperscript{93)}에 의거하여 Vermeil\textsuperscript{92)}이 이를 상세히 수행하였다. 그 주에 따르면 임의의 미분식을 바탕으로 삼아도 정리와 방법은 그대로 유지된다(22번과 23번 참조). 이로써 순수 소거론의 방법에 견주어 형식적 변분법의 방법이 갖는 효력이 드러난다.\footnote{이 설명과 더 많은 기하학적 해석에 관해서는 “문헌” 아래에 적힌 F.~Klein의 세미나 강연들을 참조하라.}

Levi-Civita\textsuperscript{134)}는 $p(d,\delta)$를 영으로 놓는 것을 “벡터의 평행이동”이라고 기하학적으로 해석하였다(Hessenberg\textsuperscript{133)}도 참조). Weyl이 공리적으로 정식화한 이 개념은 본질적으로 이차형식에 한정되지만, 다른 방향의 일반화를 허용한다. 이차형식뿐 아니라 선형형식 하나를 함께 바탕으로 삼으면, 군을 확장하여 $g_{ik}$에 임의의 함수를 곱하더라도 이 개념은 보존된다. 이때 $p(d,\delta)$는 유일하게 정해지고, 위와 같은 방식으로 불변식을 구성하고 측지좌표를 정의할 수 있다. 그러나 이제 $p(d,d)=0$은 더 이상 변분문제에서 생기지 않는다\footnote{H.~Weyl, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), 384--411쪽 및 Raum, Zeit, Materie (제3판 및 제4판).}. 여기서 환원정리와 동치에 관한 문제는 \NFolio{21}{71}아직 일반적으로 다루어지지 않았다. 가장 낮은 차수의 불변식에 대해서만 R.~Weitzenböck이 환원정리를 제시하였다.\footnote{Wien. Ber. 129 (1920), 683쪽 및 697쪽.}

마지막으로 일반적인 “불변 변분문제”, 곧 (단일 또는 다중) 적분 $J$가 Lie의 의미에서의 어떤 군에 대하여 불변인 문제를 지적해 두자. 물리학적으로 흥미로운 특수한 경우는 Hamel\footnote{Math. Ann. 59 (1904), 416--434쪽; Ztschr. Math. Phys. 50 (1904), 1--54쪽.}, Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), 511쪽, 특히 §~9.}, Lorentz\footnote{Verslag der Amsterd. Akad., 1916년 4월ㆍ9월ㆍ10월 및 1917년 5월.}, Fokker\footnote{같은 곳, 1917년 1월.}, Weyl\footnote{Ann. d. Phys. (4) 54 (1917), 117쪽, §~2.}, Klein\footnote{Gött. Nachr. 1917, 469--482쪽; 같은 곳 1918, 171--189쪽.}의 논문들에서 다루어진다. E.~Noether의 원리적 정식화\footnote{Gött. Nachr. 1918, 235--257쪽.}에 따르면, 한 $G_\varrho$(본질적 매개변수 $\varrho$개를 갖는 유한군)에 대한 $J$의 불변성에는 선형독립인 발산 $\varrho$개가 대응하고, $\sigma$차 도함수까지의 임의함수 $\varrho$개를 포함하는 무한군에 대한 불변성에는 Lagrange 식들과 그 $\sigma$차까지의 도함수 사이의 종속관계 $\varrho$개가 대응한다. 두 경우 모두 역도 성립한다. Lagrange 식들이 그 군의 (상대) 불변식이 되므로, 동시에 하나의 불변식 생성과정을 얻는다.

\begin{center}
(1921년 3월 탈고.)
\end{center}
\endgroup

\PaperStart{22}{1923}{K.~Hentzelt: 다항식 아이디얼과 종결식의 이론에 관하여 (에미 뇌터 재정리)}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923), 53--79쪽\\[0.9em]
{\Large\bfseries 다항식 아이디얼과 종결식의 이론에 관하여}\\[1.0em]
지은이\\[0.45em]
Kurt Hentzelt \(\dagger\)\\[0.8em]
괴팅겐의 에미 뇌터가 다시 정리\srcfnmark{1)}\\[0.6em]
\rule{4em}{0.4pt}
\end{center}\srcfntext{1)}{Kurt Hentzelt은 1914년 10월 이래 딕스뮈드 전선에서 실종되었으며 사망자로 보아야 한다. 이 글은 그가 1914년 여름 에를랑겐에서 E.~Fischer의 지도 아래 제출한 학위논문 “Zur Theorie der Formenmoduln und Resultanten”의 가장 본질적인 부분을 완전히 자유롭게 다시 쓴 것이다. 전적으로 독창적인 착상으로 쓴 그 학위논문은 빈틈없이 구성되었지만, 보조정리가 보조정리를 잇고 모든 개념이 네댓 개 지표를 가진 공식으로만 서술되며 본문이 거의 전혀 없다. 그래서 이해하기가 극도로 어렵다. 본인은 계획한 개작을 완수하지 못했다.\par 나는 이 연구를 순전히 개념적인 형태로 다시 제시한다. 이로써 기본착상이 한결같이 Hentzelt에게서 비롯된 증명들이 크게 단순해지고, 바라건대 이 연구의 아름다움도 드러날 것이다. 주어진 기저에서 유한개의 단계로 나타나는 함수들을 실제로 구성하는 문제를 다룬 학위논문의 부분은 별도 출판을 위해 남겨 둔다. (E.~N.)}

이하에서는 \emph{다항식 아이디얼에 속하는 모든 다항식의 공통영점을 정한다는 소거론의 일반문제}를 다룬다. 이는 그 아이디얼의 기저를 이루는 임의의 유한개 다항식의 영점을 정하는 것과 같다. 동시에 나타나는 중복도에 대한 개념적 해석도 얻을 것이다. 다항식의 계수는 임의의 체에 속해도 되며, 영점은 그 체에서 유도되는 대수적으로 닫힌 체에 속한다. 또한 일반성을 잃지 않고 아이디얼을 변환된 아이디얼(§~3)이라고 가정할 수 있다. 그러면 본질적인 결과는 다음과 같다.

\emph{다항식들로 이루어진 각 아이디얼 $\mideal$에는 종결식형} \[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal}
\] \emph{을 대응시켜,}

\emph{$R_{\mideal}$이 $\mideal$의 모든 영점에서, 그리고 오직 그 영점들에서만 0이 되도록 할 수 있다. $\nideal$이 $\mideal$의 약수이고 종결식형 $R_{\nideal}$과 $R_{\mideal}$이 일치하면, 아이디얼 $\nideal$과 $\mideal$도 일치한다.}

주정리의 둘째 부분은 종결식형이 \NFolio{22}{54}각 영점을 특징적인 중복도와 함께 준다는 것을 보여 준다. 이는 한 아이디얼이 다른 아이디얼의 약수인 두 대수적 수체 아이디얼이 그 \emph{노름}이 같을 때 그리고 그때에만 같다는 사실의 유사물이며, 두 정리의 내적 근거도 같다.

실제로 각 다항식을 $x_1\ldots x_{i-1}$의 거듭제곱곱들에 관한 선형형식으로 보고 $x_{i+1}\ldots x_n$을 계수영역에 첨가하면, $\mideal$을 선형형식 가군 $\mathfrak M_{i-1}$로 볼 수 있다. 종결식인자 $R^{(i)}$는 그때 대응하는 기초가군(§~1) $\Gmod_{i-1}$의 $\mathfrak M_{i-1}$에 대한 \emph{노름}과 같아진다. 따라서 \emph{$R^{(i)}$의 한 인자의 차수와 지수의 곱으로 주어지는 중복도를 선형독립인 잉여류의 수로 해석}할 수 있다\srcfn{2)}{이 마지막 결과들의 진정한 의미는 아이디얼의 으뜸아이디얼 분해를 함께 고려할 때 드러난다. 한 으뜸아이디얼에 대응하는 중복도는 그 아이디얼에 대한 보충부분의 선형독립인 잉여류 수로 정의된다. 이는 다른 곳에서 다루겠다. (E.~N.)}. 지금까지 이 사실은 부정원인 계수에 대하여 종결식을 정의할 수 있는 특수한 경우에만 알려져 있었다\srcfn{3)}{Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916), 67항; 또한 Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), 20--116쪽, 98쪽 참조. 이 경우 종결식과 종결식형이 일치한다는 것은 주 1)에서 말한, 아직 출판되지 않은 Hentzelt의 정리들에서 증명되어 있다. (E.~N.)}.

이 결과들을 유도하기 위해 §~1과 §~2에서는 계수가 유리정수 또는 한 부정원의 다항식인 선형형식 가군에 관한 정리들을 제시한다. §~3에서 도입하는 다항식 아이디얼과의 연결은 §~4의 동형정리가 맡는다. §~5는 위에서 말한 주정리의 둘째 부분을, §~7은 영점에 관한 정리를 준다. 그에 앞선 §~6에서는 일반 소거론을 전개한다. 여기서는 새 부정원들을 도입하여 분해식이 이 부정원들의 선형형식들로 분해됨도 증명한다. 이로써 여기서 제시하는 소거법 안에서 Kronecker의 한 주장에 엄밀한 증명을 준다\srcfn{4)}{König, Algebraische Größen (Leipzig 1903, Teubner), V, §~4가 Kronecker 소거론에 대하여 시도한 증명은 성공하지 못한 것으로 알려져 있다. König이 Kronecker 소거론에 도입한 중복도들에 대해서도 Hentzelt 주정리의 둘째 부분이 성립하지 않는다는 사실은 Macaulay, 앞의 글 23쪽에 나와 있다. 거기서는 Kronecker 소거론이 으뜸아이디얼 분해와 대응하지 않는다는 것도 보인다. (E.~N.)}.

\section*{§~1. 선형형식의 가군.}

앞의 두 절에서 정수적 원소 $a,b,c,\ldots$란 \NFolio{22}{55}유리정수 또는 추상적으로 정의된 임의의 체 $\mathsf{P}$를 계수체로 갖는 한 부정원의 다항식을 뜻한다. 선형형식 $a(\xi),b(\xi),\ldots$란 정수적 원소를 계수로 갖는 유한개의 부정원 $\xi_1\ldots\xi_k$의 선형형식을 뜻한다.

\emph{선형형식의 가군 $\Amod$}은 다음 조건으로 정의한다. $\Amod$는 $a(\xi)$와 $b(\xi)$와 함께 차 $a(\xi)-b(\xi)$도, $a(\xi)$와 함께 $c\cdot a(\xi)$도 포함한다. 여기서 $c$는 임의의 정수적 원소를 뜻한다.

\emph{$\Amod$의 랭크}란 통상처럼 $\Amod$에 속하는 선형독립인 선형형식의 최대수를 말하고, $\Amod$\emph{의 $\lambda$번째 행렬식인자 $d_\lambda$}란 $\Amod$에서 얻는 모든 $\lambda$차 행렬식(곧 $\Amod$의 선형형식 $\lambda$개씩의 계수행렬에서 만들 수 있는 모든 $\lambda$차 행렬식)의 최대공약수를 말한다. $\varrho$가 $\Amod$의 랭크이고 따라서 $d_1,\ldots,d_\varrho$가 0이 아닌 행렬식인자들이면, $\Amod$\emph{의 기본인자}는 $e_1=d_1$; $e_2=d_2/d_1$; \ldots{}; $e_\varrho=d_\varrho/d_{\varrho-1}$; $e_{\varrho+i}=0$ 으로 정의한다. 잘 알려져 있듯이 $\Amod$은 유한가군으로서 정확히 $\varrho$개의 선형형식 $a_1(\xi),\ldots,a_\varrho(\xi)$로 이루어진 가군 기저를 가지며, $\Amod$의 모든 선형형식은 이 기저에 의하여 정수적 원소를 계수로 하는 선형결합으로 나타내진다. $\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$ 따라서 $A$가 이 선형형식들의 계수행렬이면 $\Amod$의 행렬식인자와 기본인자는 $A$의 것들과 일치하며, 여기서 우선 \emph{각 기본인자 $e_\lambda$가 다음 기본인자 $e_{\lambda+1}$을 나눈다}는 것이 따라온다. 기본인자론에 따라 성립하는 행렬방정식 \[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
\end{pmatrix}
\] 은 나아가---유니모듈러변환 $\xi=Q(\eta)$에 의하여 새 부정원 $\eta_1\ldots\eta_k$를 도입하면---다음 가군등식이 성립함을 보여 준다. \begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

이하에서 가장 중요한 개념은 기초가군의 개념이다\srcfn{5)}{Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II. Math. Ann. 72 (1912), 297--345쪽, 36항 참조. 다른 접점들도 있지만, 적어도 Hentzelt은 더 단순한 자신의 경우에서 Steinitz와 독립적으로 식 (4)의 형태로 이 개념에 도달한 듯하다. (E.~N.)}.

\medskip
\noindent\textbf{정의 I.} \emph{같은 랭크의 진약수를 갖지 않는 가군 $\Gmod$을 기초가군이라 한다}\srcfn{6)}{여기서 약수는 가군의 의미이다. $\Amod$의 모든 원소가 $\Bmod$에 들어갈 때 $\Amod$은 $\Bmod$로 나누어진다고 쓰며, $\Amod\zero{\Bmod}$이다. $\Bmod$가 $\Amod$에 없는 원소를 포함하면 진약수라고 한다.}.

따라서 $\Gmod$이 \NFolio{22}{56}기초가군인 것은 \begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{이면 언제나}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation} 가 언제나 성립할 때 그리고 그때뿐이다.

임의의 가군과 기초가군의 관계는 다음 정리가 준다.

\medskip
\noindent\textbf{정리 I.} \emph{모든 가군 $\Amod$은 같은 랭크의 기초가군 단 하나 $\Gmod$로 나누어진다. $\Gmod$은 $\Amod$의 같은 랭크를 가진 최소약수로 정의되며 다음과 같이 나타내진다.} \begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation} \emph{$\Gmod$을 $\Amod$의 기초가군이라 부르기로 한다.}

$\Gmod$이 같은 랭크의 최소약수라는 조건은 다음처럼 표현된다. $\Gmod$은 관계 \begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation} 를 만족하는 선형형식 $g(\xi)$만을, 그리고 그 모두를 포함한다. 여기서 먼저 $\Gmod$이 가군임을 알 수 있다. 실제로 \[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\] 이면 \[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\] 이고, 물론 $b_1\cdot c g_1(\xi)\zero{\Amod}$도 성립한다. $\Gmod$은 또한 기초가군이다. 실제로 \[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\] 이면 (4)에 따라 \[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\] 이고, 다시 (4)에 따라 $g(\xi)\zero{\Gmod}$이다.

조건들을 만족하면서 같은 랭크의 최소약수 $\Gmod$과 다른 기초가군 $\Gmod_1$은 존재하지 않는다. $\Gmod_1$은 $\Gmod$로 나누어져야 하지만 기초가군으로서 같은 랭크의 진약수를 갖지 않으므로 $\Gmod$과 같다. 끝으로 (3)의 오른쪽이 나타내는 가군은 기초가군이다. 그 진약수는 또 다른 부정원 $\eta$를 포함해야 하므로 더 높은 랭크를 갖기 때문이다. 따라서 (3)은 $\Amod$의 유일하게 정의된 기초가군을 주며, 이로써 \emph{정리} I\emph{이 모든 부분에서 증명되었다}.

이하에서 또 \NFolio{22}{57}하나 중요한 개념은 두 가군의 몫이라는 Dedekind의 개념이다\srcfn{7)}{Dedekind는 \emph{곱셈}도 정의되는 수가군을 다루므로 그의 몫은 여기서 정의하는 몫과 일치하지 않는다. (E.~N.)}.

\medskip
\noindent\textbf{정의 II.} \emph{두 선형형식 가군의 몫 $\cc=\Amod/\Bmod$은 조건} \[
 c\cdot\Bmod\zero{\Amod}
\] \emph{을 만족하는 정수적 원소 $c$ 전체로 정의한다. $\cc$는 정수적 원소들의 아이디얼, 따라서 주아이디얼이다. 이에 대응하여 선형형식 가군 $\Amod$을 정수적 원소의 아이디얼 $\bb$로 나눈 몫 $\mathfrak C=\Amod/\bb$는 조건} \[
 c(\xi)\cdot\bb\zero{\Amod}
\] \emph{을 만족하는 선형형식 $c(\xi)$ 전체로 정의한다. $\mathfrak C$는 다시 선형형식 가군이며, $\bb$가 영아이디얼이 아니면 $\Amod$과 같은 랭크를 갖는다.}

정의에 따라 각 몫이 가군의 성질을 갖는다는 것은 분명하다. 한편 정수적 원소들로 이루어지고 가군의 성질을 갖는 계는 아이디얼이다.

몫 개념은 기초가군과 최고 기본인자 사이에 다음 관계를 준다.

\medskip
\noindent\textbf{정리 II.} \emph{$\Amod$의 기초가군과 최고 기본인자 사이에는 다음 역관계가 성립한다.} \begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation} \emph{여기서 $(e_\varrho)$는 $e_\varrho$에서 유도된 주아이디얼을 뜻한다.}

모든 기본인자가 $e_\varrho$를 나누므로 (1), (3)에 따라 \begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{따라서}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation} 이다. 그러므로 $(e_\varrho)$는 몫 $\Amod/\Gmod$으로 나누어진다. 역도 성립한다. 실제로 \[
 b\Gmod\zero{\Amod}
 \quad\text{이면}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{따라서}\quad b\equiv 0(e_\varrho),
\] 이로써 (5)의 첫째 공식이 증명된다\srcfn{8)}{$\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$로 두자. 따라서 여기서 $\Amod_\lambda$의 최고 기본인자는 $e_{\varrho-\lambda}$이다. 같은 추론으로 \[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\] 를 얻는다. 더 일반적으로 $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$로 두고 $(b_{\lambda\lambda},e_\lambda)=1$이라 하며 \[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}),
\] 로 두자. 그러면 $\Bmod_\lambda$의 최고 기본인자도 $e_{\varrho-\lambda}$이므로 \[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
 \] 이다.}. 또한 (6)은 $\Gmod$이 \NFolio{22}{58}몫 $\Amod/(e_\varrho)$으로 나누어짐을 보인다. 이 몫은 $\Amod$의 같은 랭크를 가진 약수이므로, $\Amod$의 기초가군 정의에 따라 거꾸로 $\Gmod$로도 나누어진다. 이로써 (5)의 둘째 공식도 증명되었다.

$d$가 $\Amod$에서 얻는 항등적으로 영이 아닌 임의의 $\varrho$차 행렬식이라 하자. 그러면 $d$는 $\varrho$번째 행렬식인자 $d_\varrho$, 따라서 $e_\varrho$로 나누어진다. 그러므로 $d\Gmod\zero{\Amod}$이고 앞의 추론에서 $\Gmod=\Amod/(d)$가 따라온다. 뒤에서 중요한 점은 $\Gmod$의 이 몫표현을 기본인자로 돌아가지 않고도 증명할 수 있어서 더 일반적으로 성립한다는 사실이다.

\medskip
\noindent\textbf{정리 III.} \emph{정수적 원소를 여러 부정원의 다항식으로 이해하더라도}\srcfn{9)}{실제로 쓰는 것은 정수적 원소들이 통상적인 계산법칙 아래 덧셈, 뺄셈, 곱셈으로 닫혀서 환을 이룬다는 것, 그리고 이 환에서 곱이 0이 되면 한 인자가 0이 되어서 원소쌍을 첨가하는 몫구성으로 체까지 확대할 수 있다는 것뿐이다. 반면 가군의 기저표현은 쓰지 않는다. 따라서 예를 들어 모든 대수적 정수의 영역을 계수로 삼을 때에도 (7)이 성립한다. (E.~N.)}, \emph{몫표현} \begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation} \emph{이 여전히 성립한다. 여기서 $d$는 $\Amod$에서 얻는 항등적으로 영이 아닌 임의의 $\varrho$차 행렬식이다.}

이 확대 아래에서도 랭크, 기초가군, 가군몫의 개념은 유지된다. 다만 이제 가군몫은 주아이디얼일 필요가 없다. 또한 기저표현을 제외하면 정리 I도 유지된다.

이제 \[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\] 가 $\Amod$에 속하는 $\varrho$개의 선형독립인 선형형식이라고 하자. 이들은 일반적으로 가군 기저를 이루지 않는다. 부정원 $\xi$들의 번호를 \[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\] 가 되도록 정하자. 그러면 다음 특별한 모양의 $\varrho$개 선형형식이 $\Amod$에 속한다. \begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation} 그러나 $\Amod$은 $\xi_{\varrho+1}\ldots\xi_k$에만 의존하는 선형형식 $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$ 을 포함할 수 없다. 그렇다면 적어도 하나의 $(\varrho+1)$차 행렬식 $d\cdot c_\sigma$가 영이 아닐 것이기 때문이다.

이제 몫 $\Amod/(d)$는 $\Amod$의 같은 랭크를 가진 약수이므로 $\Gmod$로 나누어진다. 그런데 역도 성립한다. 실제로 각 $g(\xi)\zero{\Gmod}$에 대하여 정의에 따라 다음이 성립한다. \[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{따라서}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\] 그런데 (8)에 따라 \[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\] 그러므로 \[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod},
\] \NFolio{22}{59}따라서 방금 지적한 바에 따라 $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$이고, 이로써 $c\ne0$이므로 $g_{\varrho+1}=0,\ldots,g_k=0$도, 그러므로 $d\cdot g(\xi)\zero{\Amod}$도 성립한다. 이로써 (7)이 증명되었다.

$d\cdot g(\xi)\zero{\Amod}$은 두 가군 $(a_1(\xi),\ldots,a_\varrho(\xi))$과 $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ 이 같은 랭크 $\varrho$를 갖는다는 사실에서도 직접 따라온다. 실제로 $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$로 두면 $(\varrho+1)$차 행렬식 \[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\] 이 0이 된다. 그러나 위에서 준 증명은 §~4에서 식 (30)에 이어 다시 나타난다.

\section*{§~2. 노름과 가군의 분해정리.}

이제 다시 유리정수 또는 $\mathsf{P}$를 계수체로 갖는 한 부정원의 다항식에 관한 선형형식 가군을 다룬다.

\medskip
\noindent\textbf{정의 III.} \emph{통상처럼 $\xi$의 선형형식 가운데 $\Amod$을 법으로 서로 합동인 것들을 한 잉여류로 묶자. 기호 $\Gmod\mid\Amod$은 $\Amod$에 관한 $\Gmod$의 잉여류계, 즉 $\Gmod$의 원소들로 이루어진 $\Amod$의 모든 잉여류의 계를 뜻한다. $\Amod$에 대한 $\Gmod$의 노름, 기호로 $\Norm(\Gmod\mid\Amod)$, 은 $\Gmod$에서 $\Amod$으로 넘어가는 치환의 행렬식으로 정의한다. 즉 $\Amod$의 임의의 선형독립인 가군 기저를 $\Amod$의 기초가군 $\Gmod$의 그러한 기저로 나타내는 치환의 행렬식이다.}

(1)과 (3), 또는 정리 II에 대한 주의에서 다음을 얻는다. \begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

(1), (3), (9)에서 잘 알려진 방식으로 다음이 따라온다. 유리정수의 경우 $\Norm(\Gmod\mid\Amod)$은 \NFolio{22}{60}$\Amod$에 관한 $\Gmod$의 잉여류 수를 나타낸다. 한 부정원의 다항식인 경우에는 잉여류의 수가 일반적으로 무한이지만, $\Norm(\Gmod\mid\Amod)$의 차수는 \emph{$\mathsf{P}$에 관하여 선형독립인 잉여류의 수}와 같다. $\Bmod$이 $\Amod$의 같은 랭크를 가진 약수이면, $\Bmod$은 그러한 한 잉여류의 대표원과 함께 그 잉여류의 모든 원소를 포함한다. 따라서 이는 $\Amod$에 유한개의 잉여류 또는 그 선형결합들을 덧붙여 얻는다. 여기서 곧바로 다음이 따라온다.

\medskip
\noindent\textbf{정리 IV.} \emph{$\Bmod$이 $\Amod$의 같은 랭크를 가진 약수라서 두 기초가군이 같고, 또한 $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$ 이면 $\Bmod=\Amod$이다.}

노름의 분해와 가군의 분해 사이의 관계에 대해서는 다음이 성립한다.

\medskip
\noindent\textbf{정리 V.} \emph{다음이라고 하자.} \begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation} \emph{그러면 $\Amod$의 같은 랭크를 가진 약수로서} \[
 r=\Norm(\Gmod\mid\Rmod),\qquad s=\Norm(\Gmod\mid\Smod)
\] \emph{가 되는 가군 $\Rmod$이 단 하나, 또 가군 $\Smod$이 단 하나 존재한다. $\Rmod$과 $\Smod$은} \[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\] \emph{로 정의되며, $\Amod$은 $\Rmod$과 $\Smod$의 최소공배수와 같아진다.}\srcfn{10)}{최소공배수 $[\Rmod,\Smod]$은 가군의 뜻에서 이해한다. 곧 $\Rmod$로도 $\Smod$으로도 나누어지는 선형형식의 전체이다. 이에 대응하여 최대공약수 $(\Rmod,\Smod)$은 가군의 뜻에서 $\Rmod$의 한 원소와 $\Smod$의 한 원소의 합으로 나타낼 수 있는 선형형식의 전체로 이해해야 한다.} \emph{$r_\varrho=(r,e_\varrho)$, $s_\varrho=(s,e_\varrho)$로 두면 다음 역관계가 성립한다.} \begin{equation}
 (s_\varrho)=\Amod/(\Rmod);\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

실제로 일반적으로 $r_i=(r,e_i)$, $s_i=(s,e_i)$로 두면 (9)와 (10)에 따라 \[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\] 이고, 각 $r_i$와 $s_i$는 각각 다음 $r_{i+1}$과 $s_{i+1}$을 나눈다. 따라서 \[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\] 로 두면 $\Rmod$과 $\Smod$은 $\Amod$의 같은 랭크를 가진 약수가 된다. $r_i$와 $s_i$가 서로소이므로 $\Amod$은 $\Rmod$과 $\Smod$의 최소공배수와 같고, 또한 \[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\] \NFolio{22}{61}이다. 나아가 \[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\] 이 성립한다. $c\Rmod\zero{\Amod}$에서 $cr_\varrho\eta_\varrho\zero{\Amod}$, 따라서 $c\zero{(s_\varrho)}$이 따라온다. 이로써 $(s_\varrho)=\Amod/\Rmod$이, 마찬가지로 $(r_\varrho)=\Amod/\Smod$이 증명되었다. 또 \[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\] 에서, 모든 $r_i$가 $s_\varrho$와 서로소이므로 $b_i\zero{(r_i)}$가, 따라서 $\Rmod=\Amod/(s_\varrho)$이, 마찬가지로 $\Smod=\Amod/(r_\varrho)$이 따라온다. 이로써 역관계 (11)이 증명되었다. 이는 특수한 경우 $r=1$에는 (5)로 넘어간다.

이제 $\Rmod$과 $\Smod$이 \emph{유일하게 정해짐}을 보여야 한다. $\overline{\Rmod}$과 $\overline{\Smod}$을 정리 V의 조건을 만족하는 가군, $\bar r_i$와 $\bar s_i$를 그 기본인자라 하자. $\bar r_i$와 $\bar s_i$는 $e_i$의 약수이므로, \[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\] 때문에 \[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i,
\] 도 성립한다. 따라서 $\overline{\Rmod}$과 $\overline{\Smod}$은 각각 $\Rmod$과 $\Smod$과 기본인자와 기초가군이 일치한다. 그러므로 유니모듈러치환 $\eta=Q(\zeta)$에 의하여 새 부정원 $\zeta$를 도입하면 \[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\] \[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\] 이 된다. 따라서 $\Amod\zero{\overline{\Rmod}}$에서 \[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\] 그러므로 $r_is_iq_{ij}\zero{(r_j)}$가 나온다. $(r,s)=1$이므로 이는 $r_iq_{ij}\zero{(r_j)}$, 곧 $\Rmod\zero{\overline{\Rmod}}$을 준다. 그런데 $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$ 이므로 정리 IV에 따라 $\Rmod=\overline{\Rmod}$이고, 마찬가지로 $\Smod=\overline{\Smod}$이다. 이로써 정리 V가 \emph{모든 부분에서 증명되었다}.

\section*{§~3. 다항식의 아이디얼.}

$\overline{\mideal}$이 추상적으로 정의된 임의의 체 $\mathsf{P}$를 계수체로 갖는 $n$개 부정원 $y_1\ldots y_n$의 \emph{다항식 아이디얼}이라고 하자. 즉 $\overline{\mideal}$은 $\Phi_1(y)$와 $\Phi_2(y)$와 함께 차 $\Phi_1(y)-\Phi_2(y)$도, $\Phi(y)$와 함께 $A(y)\cdot\Phi(y)$도 포함한다. 여기서 $A(y)$는 $\mathsf{P}$의 원소를 계수로 하는 임의의 다항식을 뜻한다\srcfn{11)}{개념상 자연스러운 “아이디얼”이라는 명칭은 예전에 널리 쓰던 “가군” 또는 “형식가군” 대신 쓰인다. 여기서는 이미 선형형식 가군과 구별하기 위해서도 이 명칭이 필요하다. (E.~N.)}.

$y$들에 부정원을 계수로 하는 변환 \begin{equation}
 y=U(x);\quad \text{예를 들어}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation} 을 \NFolio{22}{62}가하고, 부정원 $u_{\mu\nu}$들을 다항식의 계수영역에 첨가하자. 그러면 계수영역은 체 $\mathsf{P}(u)$로 바뀐다. 이 첨가로 $\overline{\mideal}$이 $\overline{\mideal}_{(u)}$로 바뀐다고 하자. 그러면 $\overline{\mideal}_{(u)}$은 $\overline{\mideal}$의 다항식 $\Phi_\lambda(y)$들과 함께, 매번 유한개의 $\Phi_\lambda$를 취한 모든 선형결합 $\sum \alpha_\lambda(u)\Phi_\lambda(y)$ 도 포함한다. 여기서 $\alpha_\lambda(u)$는 $\mathsf{P}$의 계수를 갖는 $u_{\mu\nu}$들의 유리함수이다. 알맞은 $u$의 다항식을 곱하면 일반성을 잃지 않고 $\alpha_\lambda(u)$들을 $u$의 거듭제곱곱이라고 가정할 수 있다. 따라서 다음이 성립한다. \begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{그리고 그 역도 성립한다}.
\tag{13}
\end{equation} (12)에 따라 $\overline{\mideal}_{(u)}$은 $\mathsf{P}(u)$를 계수체로 갖는 $x_1\ldots x_n$의 다항식 아이디얼 $\mideal$로 옮겨진다. \begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{(}y=U(x)\text{에 의하여)}.
\tag{14}
\end{equation} 관계 (14), (13)을 결합하면 다음을 얻는다. \begin{equation}
 F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{이면 } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation} 반대로 (14), (15)에서 다시 (13)을 얻는다.

\medskip
\noindent\textbf{정의 IV.} \emph{$\mathsf{P}(u)$를 계수체로 갖는 $x_1\ldots x_n$의 다항식 아이디얼 $\mideal$ 가운데 관계 (15)를 만족하는 것, 즉 $y=U(x)$에 따라 $\overline{\mideal}_{(u)}$에서 생기는 것을 변환된 아이디얼이라 한다.}

변환된 아이디얼의 특징은 정칙 다항식의 존재이다. \emph{$r$차 다항식이 영이 아닌 계수의 항 $x_i^r$을 포함하면 $x_i$에 관하여 정칙이라고 한다.} 다항식 $F_\lambda(x)$들이 $x_1$에 관하여 정칙임을 알 수 있다. 이하에서는 주로 이 변환된 아이디얼들을 $x$의 특정한 거듭제곱곱들에 관한 선형형식 가군으로 볼 것이다. 이를 위해 나중에 기초가군으로 옮겨갈 기초아이디얼의 개념을 정해야 한다. 먼저 이제부터 계속 쓸 표기를 정한다.

\medskip
\noindent\textbf{표기.} \emph{$F^{(i)},f^{(i)},a^{(i)},\ldots$는 언제나 $x_1
\ldots x_{i-1}$과 무관한 $x$의 다항식을 뜻한다.}

\medskip
\noindent\textbf{정의 V.} \emph{각 아이디얼 $\mideal$에는 $n$개의 기초아이디얼 $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$이 다음처럼 정의된다. $(i-1)$단계 기초아이디얼 $\gideal_{i-1}$은, 일반적으로 $G(x)$에 따라 달라지는 다항식 $b^{(i)}$가 존재하여 \begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation} 이 되는 다항식 $G(x)$만을, 그리고 그 모두를 포함한다.}

$\gideal$들이 실제로 아이디얼이라는 증명은 식 (4) 뒤에서 $\Gmod$의 가군 성질을 증명한 것과 정확히 대응하며, (16)은 (4)의 \NFolio{22}{63}유사물이다. 각 다항식 $b^{(i+1)}$은 동시에 $b^{(i)}$이므로 $\gideal_i$\emph{는} $\gideal_{i-1}$\emph{로 나누어진다}.

기초아이디얼에 대해서는 다음이 성립한다.

\medskip
\noindent\textbf{정리 VI.} \emph{변환된 아이디얼의 기초아이디얼들도 변환된 아이디얼이다}\srcfn{12)}{정리 VI은 §~7에서 처음 쓴다.}.

증명은 잘 알려진 \emph{Dedekind--Mertens의 정리}\srcfn{13)}{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F.~Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), 1560--1566쪽. --- Gauss 정리를 부정원을 계수로 하는 다항식으로 확장한 Kronecker의 정리는 이 정리의 직접적인 귀결이다.}에 바탕을 둔다. \emph{$a$와 $b$를 부정원이라 하고 다음과 같이 두자.} \[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\] \[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu;
\] \emph{나아가 $\Amod,\Bmod,\mathfrak C$가 각각 $a,b,c$들에서 유리정수에 의하여 유도되는 가군을 뜻한다고 하면, 다음 항등식이 성립하도록 하는 지수 $q$가 존재한다.} \begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation} 여기서 $\Amod^q$는 $a$들의 $q$차 거듭제곱곱들과 그 정수계수 선형결합들로 이루어진다.

정리 VI을 증명하기 위해 \begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation} 로 두자. 따라서 여기서 $\alpha_\lambda(u)$와 $\beta_\mu(u)$는 $u$의 거듭제곱곱을 뜻한다. 그러면 (16), (14), (18)에 따라 \begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation} 왼쪽은 $u$에 관한 두 다항식의 곱이고, 그 계수는 다항식 $\varphi_\mu(y)$과 $\Gamma_\lambda(y)$이다. (19)의 오른쪽에 따라 곱다항식의 $u$에 관한 계수들은 $\overline{\mideal}$에 속하는 다항식이다. 따라서 (17)에서 $a,b,c$를 이 $y$의 다항식들로 바꾸면 \[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\cdot \Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}},
\] 를 얻는다. (18)에 따라 이는 \begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation} 과 같다. 관계 (16), (18), (20)은 \emph{기초아이디얼 $\gideal_{i-1}$들이 실제로 변환된 아이디얼}임을 보여 준다.

\section*{§~4. 다항식 아이디얼과 선형형식 가군의 관계.}

언제나 변환된 것이라고 가정하는 다항식 아이디얼 $\mideal$을 \NFolio{22}{64}선형형식 가군 $\Mmod_{i-1}$ $(i=1\ldots n)$로 보기 위해 각 다항식 $F(x)$를 $x_1\ldots x_{i-1}$의 거듭제곱곱 $\xi_\lambda$들에 관한 선형형식으로 본다. \[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\] §~3의 표기에 따라 $a^{(i)}_\lambda$는 $x_i\ldots x_n$의 다항식이다. 아이디얼의 정의에서 $\Mmod_{i-1}$이 이 정수적 원소 $a^{(i)}, b^{(i)},\ldots$에 관하여 가군 성질을 가짐이 곧바로 따라온다. 또한 $x_1\ldots x_{i-1}$의 무한히 많은 거듭제곱곱 $\xi$는 오직 \emph{선형}으로 나타나므로, 서로 선형독립이라는 사실 때문에 $\Mmod_{i-1}$에 대하여 부정원의 역할을 한다. 각 가군 $\Mmod_{i-1}$은 무한히 많은 부정원 $\xi$를 포함하지만, 한 선형형식에는 그 가운데 유한개만 나타난다. 마찬가지로 각 기초아이디얼 $\gideal_{i-1}$을 선형형식 가군 $\Gmod_{i-1}$로 보며, 부정원은 다시 $x_1\ldots x_{i-1}$의 거듭제곱곱이다. $i=1$일 때에는 단위원에 대응하는 \emph{하나의} 부정원 $\xi_0$만 있다.

이하의 모든 내용은 다음 정리에 따라, 이처럼 부정원 $\xi$가 무한히 많아도 유한개의 부정원에 관한 선형형식 가군으로 제한할 수 있다는 사실에 바탕을 둔다.

\medskip
\noindent\textbf{정리 VII.} \emph{잉여류계 $\Gmod_{i-1}\mid \Mmod_{i-1}$은 잉여류계 $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$과 동형이다. 여기서 $\Mmod^*_{i-1}$은 유한개의 부정원에 관한 가군이고 $\Gmod^*_{i-1}$은 그 기초가군이다. $x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$에 첨가하면 $\Mmod_{i-1}$은 $1$과 다른 기본인자를 유한개만 가지며, 이들은 $\Mmod^*_{i-1}$의 $1$과 다른 기본인자들이다.}

여기서 $\Mmod_{i-1}$의 기본인자는 주 \textsuperscript{8)}과 같이 정의한다.\par 정리 VII의 동형은 다음 정의에 따른다.

\medskip
\noindent\textbf{정의 V.} \emph{두 잉여류계를 일대일로 대응시킬 수 있고, 두 류의 차에는 대응하는 두 류의 차가 대응하며, 한 류와 한 정수적 원소의 곱에는 대응하는 류와 같은 정수적 원소의 곱이 대응하면 두 잉여류계를 동형이라고 한다.}

정리 VII은 \emph{완전귀납법}으로 증명한다. $i=1$일 때에는 분명하다. $\Mmod_0$은 $x$의 0차 거듭제곱곱, 즉 단위원에 대응하는 \emph{하나의} 부정원 $\xi_0$에 \NFolio{22}{65}관한 선형형식 가군이고, 정수적 원소들은 $x_1\ldots x_n$의 모든 다항식이다. 기초아이디얼 $\gideal_0$은 $x_1\ldots x_n$의 모든 다항식으로 이루어진 단위아이디얼이고, $\Gmod_0$은 $\Mmod_0$의 기초가군인 가군 $(\xi_0)$과 같다. 따라서 $\Gmod^*_0\mid\Mmod^*_0$은 $\Gmod_0\mid\Mmod_0$과 같다. 끝으로 랭크 $1$인 $\Mmod_0$은 $1$과 다른 기본인자를 기껏해야 하나만 갖는다.

먼저 $i=1$에서 $i=2$로 넘어간다. 이때 $\Gmod_1\mid\Mmod_1$의 구조를 파악한 뒤 일반적인 귀납단계를 수행할 것이다. 우선 $\Gmod_0\mid\Mmod_0$에 대하여 \emph{$x_1$에 관하여 제한된 대표원계}를 택할 수 있음을 보인다. 그러면 $\gideal_1$이 $\gideal_0$으로 나누어진다는 사실에 따라 $\Gmod^*_1$의 부정원은 유한개가 된다.

§~3에 따라 변환된 아이디얼 $\mideal$은 $x_1$에 관하여 정칙인 다항식 $C^{(1)}(x)$을 적어도 하나 포함한다. 그 차수를 $k$라 하자. 따라서 $\Mmod_0$은 선형형식 $C^{(1)}\xi_0$을 포함한다. $C^{(1)}(x)$의 정칙성 때문에 모든 다항식 $H(x)$은 \begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation} 로 표현된다. 그러므로 $C^{(1)}\xi_0$이 $\Mmod_0$에 속한다는 사실에 따라, $\Gmod_0\mid\Mmod_0$의 대표원계를 $x_1$에 관한 차수가 $k$에 미치지 않는 것들로 실제로 택할 수 있다.

특히 $\gideal_1$의 다항식 $G(x)$와 $\mideal$의 다항식 $F(x)$에 대하여 \begin{equation}
 \left\{\begin{aligned}
  G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
  F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation} 로 두자. $\Gmod^*_1$은 모든 선형형식 $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$ 의 계, $\Mmod^*_1$은 이에 대응하는 모든 $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$ 의 계라고 하자. $\gideal_1$과 $\mideal$의 아이디얼 성질로부터 $\Gmod^*_1$\emph{과 $\Mmod^*_1$은} 정수적 원소 $b^{(2)}, c^{(2)}\ldots$에 관하여 $\xi_0\ldots\xi_{k-1}$\emph{의 선형형식들로 이루어진 가군}임이 따라온다. $C^{(1)}(x)$가 생성하는 주아이디얼도 이 정수적 원소들에 관한 가군 \[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\] 을 주며, 여기서 $\zeta_\nu=x_1^\nu C^{(1)}(x)$이다. $\zeta_\nu$들은 \emph{이 정수적 원소 $b^{(2)}, c^{(2)},\ldots$에 관하여 선형독립이며, 그것도 서로 간에도 유한개의 $\xi$들과도 그러하다}. $\mathfrak C_1$이 $\Mmod_1$, 따라서 $\Gmod_1$로 나누어진다는 사실에서 $\Gmod^*_1$도 $\Gmod_1$로, $\Mmod^*_1$도 $\Mmod_1$로 각각 나누어짐이 따라온다. (22)를 함께 고려하면 \begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation} 을 얻는다.

(\NFolio{22}{66}23)과 $\xi$와 $\zeta$의 선형독립성에서 $i=2$에 대한 정리 VII이 다음처럼 따라온다. 먼저 $\mathfrak C_1$이 $\Mmod_1$로 나누어지므로 $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$이다. $\Gmod^*_1\mid\Mmod^*_1$과의 동형을 보이기 위해, $\Gmod^*_1$의 어떤 선형형식 $g^*(\xi)$들이 $\Gmod^*_1\mid\Mmod^*_1$의 대표원계를 이룬다고 하자. $\xi$와 $\zeta$의 선형독립성 때문에 $g^*(\xi)\equiv 0(\Mmod_1)$이면 $g^*(\xi)\equiv 0(\Mmod^*_1)$이다. 따라서 $g^*(\xi)$들은 $\Mmod_1$을 법으로도 서로 합동이 아니고, $\Gmod^*_1\mid\Mmod_1$의 대표원계를 이룬다. 이 대표원계가 매개하는 $\Gmod^*_1\mid\Mmod_1$\emph{과} $\Gmod^*_1\mid\Mmod^*_1$ \emph{사이의 대응은} 정의 V에 따라 \emph{동형이다}.

완전히 이에 대응하여 다음을 얻는다.\par $b^{(2)}g(\xi)\equiv0(\Mmod_1)$, $b^{(2)}\ne0$이면 $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$, $b^{(2)}\ne0$이다.\par\noindent 이 조건은 $\Gmod^*_1$에 속하는 모든 $g(\xi)$에 대하여, 그리고 오직 그 형식들에 대해서만 성립한다. (23)에 따라 $\Gmod^*_1$은 기초아이디얼 $\gideal_1$의 다항식 가운데 동시에 $\xi$의 선형형식인 것들 전체이기 때문이다. 따라서 $\Gmod^*_1$은 $\Mmod^*_1$의 기초가군으로 특징지어진다.

끝으로 $x_3\ldots x_n$을 $\mathsf{P}(u)$에 첨가하면 \begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho);\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots);
\end{aligned}\right.
\tag{24}
\end{equation} 이고, 따라서 \[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho);\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{등}
\] 이다. 주 \textsuperscript{8)}을 고려하면 $e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ 가 $\Mmod_1$의 기본인자임을 알 수 있다.\par 이로써 $i=2$에 대하여 \emph{정리} VII\emph{이 모든 부분에서 증명되었다}.

(22), (23)은 $C^{(1)}(x)$가 $x_1$에 관하여 정칙이라는 사실만을 썼다는 점을 주목하자. 따라서 (12) 대신 특수한 변환 \begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation} 을 기초로 해도 이 식들과 정리 VII로 이어지는 논증은 그대로 성립한다. 이를 \begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{또는}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n
\end{array}\right.
\tag{26}
\end{equation} 과 합성하면 다시 (12)를 얻는다. $\overline{\mideal}_{(u)}$가 (25)에 따라 $\widetilde{\mideal}$로 옮겨지고, $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$가 $\widetilde{\mideal}$에 대하여, $\gideal_1,\Gmod_1\ldots$가 $\mideal$에 대하여 갖는 것에 대응하는 뜻을 갖는다면 \begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation} 이 성립한다.

이때 (27)\emph{은} (23)\emph{에서 단순히} (26)\emph{의 역에 의하여 생긴다}. 실제로 이는 $\mideal$과 $C^{(1)}(x)$에 대하여, 따라서 $\widetilde{\mathfrak C}_1$과 $\widetilde\Mmod_1$에 대해서도 분명히 성립한다. 그런데 $\gideal_1$에 대해서도 성립한다. \[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{그리고}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\] 이 $z=U_1(x)$에 \NFolio{22}{67}의하여 서로를 함의하기 때문이다. 그러므로 (26)에 의하여 $\widetilde\gideal_1=\gideal_1$이 되고, 따라서 $\widetilde\Gmod_1=\Gmod_1$도 성립한다. 이로써 (22)가 주는 $\Gmod_1^*$과 $\Mmod_1^*$의 정의에 따라 $\widetilde\Gmod_1^*$과 $\widetilde\Mmod_1^*$에 대해서도, 따라서 표현 (27) 전체에 대해서도 같은 것이 성립한다.

\emph{일반적인 귀납추론}을 위하여 다음 \emph{가정}이 성립한다고 하자. \begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{“(28)}
\end{equation} 여기서 $\Gmod^*_{i-1}$과 $\Mmod^*_{i-1}$은---정수적 원소 $b^{(i)},c^{(i)},\ldots$에 관한---유한개의 부정원 $\xi$, 곧 $x_1,\ldots,x_{i-1}$의 어떤 거듭제곱곱들의 선형형식으로 이루어진 가군을 뜻하고, $\zeta$들은 이 정수적 원소들에 관하여 서로 간에도 $\xi$들과도 선형독립이라고 하자. 또 (12) 대신, \[
 z=U_{i-1}(x)\quad\hbox{또는}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n,
\] 에 의하여 (12)로 합성될 수 있는 특수한 변환 \begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n
\end{aligned}
\tag{29}
\end{equation} 을 바탕으로 삼을 때에도 (28)에 대응하는 표현과 $\xi$와 $\zeta$의 선형독립성이 성립하며, 더구나 이 특수한 표현은 (28)에서 단순히 $z=U_{i-1}(x)$의 역에 의하여 생긴다고 하자.”

가정 (28)과 $\xi$와 $\zeta$의 선형독립성에서, 위에서 (23)에 이어 쓴 것과 똑같은 논증으로 같은 대표원계를 대응시켜 $\Gmod_{i-1}\mid\Mmod_{i-1}$과 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$의 동형을 얻는다. 마찬가지로 $\Gmod^*_{i-1}$이 $\Mmod^*_{i-1}$의 기초가군이고, $\Mmod_{i-1}$이 1과 다른 기본인자를 유한개만 가지며 그것들이 $\Mmod^*_{i-1}$의 1과 다른 기본인자들임을 얻는다.

\emph{귀납추론을 수행}하려면 먼저 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, 따라서 $\Gmod_{i-1}\mid\Mmod_{i-1}$에 대하여 \emph{$x_i$에 관하여 제한된 대표원계}를 택할 수 있음을 다시 보여야 한다. 이는 정리 III의 (7)에서 증명한 몫표현 \begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation} 에서 따라온다. 여기서 $C^{(i)}$는 $\Mmod^*_{i-1}$에서 얻는 항등적으로 영이 아닌 임의의 $\rho$차 행렬식이고, $\rho$는 $\Mmod^*_{i-1}$의 랭크이다. 특수한 변환 (29)에 관한 가정에서 $C^{(i)}$를 \emph{언제나 $x_i$에 관하여 정칙이라고 가정할 수 있다}는 \NFolio{22}{68}것이 따라온다. 실제로 $\Mmod^*_{i-1}$에 대응하는 가군 $\widetilde\Mmod^*_{i-1}$은 같은 랭크를 갖는다. $\widetilde C^{(i)}$가 $\widetilde\Mmod^*_{i-1}$에서 얻는 항등적으로 영이 아닌 임의의 $\rho$차 행렬식이고 $z=U_{i-1}(x)$에 따라 정칙인 $C^{(i)}$로 옮겨진다면, 가정에 따라 $C^{(i)}$는 $\Mmod^*_{i-1}$에서 얻는 $\rho$차 행렬식이다.

$C^{(i)}$가 존재하면 (8)에 대응하여 $\xi$들의 번호를 알맞게 정했을 때 특별한 모양의 $\rho$개 선형형식 \[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\] 이 $\Mmod^*_{i-1}$에 속한다. 이제 $\xi$의 모든 선형형식은 \begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation} 로 만들 수 있다. 여기서 $a^{(i)}_1\ldots a^{(i)}_\rho$는 $x_i$의 차수가 제한되어 $C^{(i)}$의 차수 $k$에 미치지 않는다. 이 표현은 \emph{유일하다}. 실제로 \[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\] 에서, $x_i$에 관한 차수를 고려하면서 $\xi_1\ldots\xi_\rho$의 계수를 비교하면 모든 $a^{(i)}$와 $b^{(i)}$가 항등적으로 0이 됨이 따라온다.

특히 \[
 H(\xi)\equiv0(\Gmod^*_{i-1});\qquad\hbox{따라서}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{((30)에 의하여).}
\] 라고 하자. 정리 III의 증명에서처럼 \[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1})
\] 을 얻는다. 정리 III에서와 같이 $\xi_{\rho+1}\ldots\xi_s$의 계수들이 0이 되어야 하므로 \[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\] 따라서 $b^{(i)}_\tau$들의 차수도 제한되며 $c^{(i)}_{\lambda,\tau}$들의 최대차수에 미치지 않는다. 이로써 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, 즉 $\Gmod_{i-1}\mid\Mmod_{i-1}$에 대하여 어떤 고정된 차수 $r$에 미치지 않는, \emph{$x_i$에 관하여 제한된 대표원계의 존재}가 \emph{증명되었다}.

이제 유한개의 거듭제곱곱 \[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho);\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\] 를 $\vartheta_1\ldots\vartheta_t$로 나타내고, 가산무한개의 식 \[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ 무한히 계속}\ldots;\ \lambda=1,2,\ldots,\rho);
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,\nu=0,1\ldots\text{ 무한히 계속}\ldots)
\] 을 단순무한열 $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$로 배열하면, $\vartheta$들\emph{과} $\omega$들은 \emph{각각 서로 간에도, 두 계 사이에서도 선형독립}이며, 이는 \emph{정수적 원소} $b^{(i+1)},c^{(i+1)},\ldots$에 관해서이다. 실제로 각 합이 유한개의 항에 걸치는 \[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\] \NFolio{22}{69}에서, 가정한 $\xi$와 $\zeta$의 선형독립성과 정수적 원소 $b^{(i)},\ldots$에 관한 $\zeta$들 서로 간의 선형독립성 때문에 모든 $e^{(i+1)}_{\gamma\nu}$가 0이 된다. 나아가 표현 (31)의 유일성에서 $c^{(i+1)}_{\alpha\lambda}$와 $c^{(i+1)}_{\beta\tau}$가 0이 되고, 여기서 끝으로 $L_\lambda(\xi)$의 선형독립성 때문에 $d^{(i+1)}_{\gamma\lambda}$가 0이 된다.

이제 가군 $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$을 정수적 원소 $b^{(i+1)}$에 관한 가군 $\mathfrak C_i$로 보자. $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$가 $\Mmod_{i-1}$로 나누어지므로 $\mathfrak C_i$는 $\Mmod_i$로 나누어지고, \[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\] 이다. 각 $H(x)\equiv0(\gideal_{i-1})$에 대하여 (28), (31)과 방금 증명한 결과에서 \[
 H(x)\equiv b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\] 라는, 정수적 원소 $b^{(i+1)},c^{(i+1)}$에 관한 가군등식을 얻는다. 한편 $\gideal_i$는 $\gideal_{i-1}$로 나누어지고 $\mideal$은 $\gideal_i$로 나누어진다. 특히 $\Gmod_i$의 각 $G(x)$와 $\Mmod_i$의 각 $F(x)$에 대하여 \[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),\qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
\] 로 두자. 모든 $g(\vartheta)$의 가군을 $\Gmod_i^*$, 모든 $a(\vartheta)$의 가군을 $\Mmod_i^*$라 하면, (23)으로 이끈 것과 정확히 같은 논증으로 \begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation} 을 얻는다. (32)를 유도할 때에도 $C^{(i)}$가 $x_i$에 관하여 정칙이라는 사실만을 썼다. 따라서 지표를 하나 올려 특수한 변환 (29)을 기초로 해도 논증 전체가 유지된다. (27)에 이어진 것과 정확히 같은 논증은 이 특수한 표현이 $z=U_i(x)$의 역변환에 따라 (32)에서 단순히 생김을 보여 준다.

이로써 일반적인 귀납단계의 가정 (28) 등이 한 단계 높은 지표에 대하여 모두 증명되었다. 앞에서 보았듯 이 가정들에서 정리 VII이 직접 따라오므로, \emph{정리} VII은 \emph{이로써 일반적으로 증명되었다}. 동시에 $C^{(i)}$들의 선택에 \NFolio{22}{70}따른 $\Gmod^*_{i-1},\Mmod^*_{i-1}$의 임의성은 잉여류계 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$의 동형을 통해 다시 사라진다는 것도 보였다.

특히 §~3에서 계수체로 삼은 $\mathsf{P}$의 표수가 영, 즉 $\mathsf{P}$에 포함되고 단위원으로 생성되는 소체가 유리수체의 유형이면, 각 $i=1\ldots n$에 대하여 $C^{(i)}$가 $x_i$에 관하여 정칙으로 남도록 부정원 $u_{\mu\nu}$들을 $\mathsf{P}$의 원소 $\bar u_{\mu\nu}$로 특수화할 수 있다. 위의 논증은 \emph{정리} VII이 \emph{이 특수화 아래에서도 유지됨}을 보여 준다\srcfn{14)}{Hentzelt은 임의의 $\mathsf{P}$ 대신 복소수체만을 택하고 주로 이 마지막 경우를 고찰했으며, 본래의 소거론에서만 부정원들을 기초로 삼았다. 그는 이어서, 본문에서 제시한 추론들을 본질적으로 사용하여 종결식형을 구성할 때 각 $\Mmod_{i-1}$에서 $x$에 관하여 어떤 고정된 경계를 넘는 유한한 차수까지만 진행하면 충분함을 보였다. 그러나 정리 VII이 주는 $\Gmod_{i-1}\mid\Mmod_{i-1}$과 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$의 동형이 빠져 있어서, 차수들에 대한 이 독립성의 근거는 드러나지 않는다. (E.~N.)}. 다만 기초가군과 기본인자들은 일반적인 경우를 $u_{\mu\nu}=\bar u_{\mu\nu}$로 특수화하여 반드시 생길 필요는 없다\srcfn{15)}{$\mideal=(x^2,ux+y)$에 대하여 $\gideal_0=(1)$, $\gideal_1=(1)$이 된다. $C^{(1)}=x^2$을 택하면 $\Gmod_1^*=(1,x)$; $\Mmod_1^*=(ux+y,xy)$이 되고, 이때 $\Mmod_1^*$의 기본인자는 $y^2$과 $1$이며 $C^{(2)}=y^2$으로 택할 수 있다. $u=0$에 대하여 $C^{(1)}$과 $C^{(2)}$은 각각 $x$과 $y$에 관하여 정칙으로 남지만, $\widetilde{\Mmod}_1^*=(y,xy)$의 기본인자는 $y,y$이다. 따라서 이 경우에도 $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$은 한 유한가군의 잉여류계와 동형이 되지만, $\Gmod_1\mid\Mmod_1$과는 동형이 아니다. 반대로 $C^{(1)}=ux+y$를 택하고 $C^{(1)}$이 정칙으로 남도록 특수화했다면 동형도 유지되었을 것이다. (E.~N.)}.

\section*{§~5. 다항식 아이디얼의 종결식형과 기본인자형.}

$x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$에 첨가하자. 그러면 $\Gmod_{i-1}$과 $\Mmod_{i-1}$이, 따라서 $\Gmod^*_{i-1}$과 $\Mmod^*_{i-1}$도, 정수적 원소들을 \emph{한} 부정원 $x_i$의 다항식으로 볼 수 있는 선형형식 가군으로 넘어간다. 정리 VII에 따라 이 경우 $\Mmod_{i-1}$의 $1$과 다른 기본인자들, 그리고 많아야 유한개의 $\Mmod_{i-1}$의 기본인자 $1$이 $\Mmod^*_{i-1}$의 기본인자들과 일치한다. 이 기본인자들의 곱, 곧 $\Mmod^*_{i-1}$의 $\rho$번째 행렬식인자는 $\Gmod^*_{i-1}$에서 $\Mmod^*_{i-1}$로 가는 이행치환의 행렬식과, 따라서 정의 III에 따라 $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$과 같았다. (24), 또는 일반적인 $i$에 대하여 (28)에서 나오는 유사한 공식에 따르면, 이 기본인자들의 곱은 $\Gmod_{i-1}$에서 $\Mmod_{i-1}$로 \NFolio{22}{71}가는 이행치환의 행렬식과도 같아지고, 따라서 $N(\Gmod_{i-1}\mid\Mmod_{i-1})$으로 나타내야 한다. 그러므로 \[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\] 이 되며, 여기서 다항식 $R^{(i)}(x)$, 곧 $\Mmod^*_{i-1}$의 모든 $\rho$차 행렬식의 다항식의 뜻에서의 최대공약수는 $x_{i+1}\ldots x_n$에 대하여 정수적이고 원시적이라고 가정할 수 있고, 따라서 $C^{(i)}$의 약수로서 $x_i$에 관하여 \emph{정칙}이 된다. 마찬가지로 $\Mmod_{i-1}$ 또는 $\Mmod^*_{i-1}$의 최고 기본인자 $E^{(i)}(x)$도 $x_{i+1}\ldots x_n$에 대하여 정수적이고 원시적이라고, 따라서 $x_i$에 관하여 정칙이라고 가정할 수 있다. 이로써 다음 정의에 이른다.

\medskip
\noindent\textbf{정의 VI.} \emph{다항식 $R^{(i)}(x)$을 $\mideal$의 $i$단계 종결식이라 하고 $E^{(i)}(x)$을 $i$단계 기본인자라 한다. 따라서 $i$단계 종결식은 기초아이디얼 $\gideal_{i-1}$의 $\mideal$에 대한 노름, 즉 $x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$에 첨가했을 때 가군 $\Gmod_{i-1}$의 $\Mmod_{i-1}$에 대한 노름이다. 같은 첨가 아래 $(E^{(i)}(x))$은 몫 $\Mmod_{i-1}/\Gmod_{i-1}$과 같다. 곱} \[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\] \emph{을 각각 $\mideal$의 종결식형과 기본인자형이라 한다.}

종결식형과 기본인자형에 대해서는 다음이 성립한다.

\medskip
\noindent\textbf{정리 VIII.} \emph{종결식형은 기본인자형으로 나누어지고, 거꾸로 $E_\mideal$의 어떤 거듭제곱은 $R_\mideal$로 나누어진다. $E_\mideal$과 $R_\mideal$은 $\mideal$로 나누어진다. 더 일반적으로 $E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$, 따라서 $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$이 된다.}

노름은 최고 기본인자로 나누어지고 거꾸로 이 최고 기본인자의 한 거듭제곱은 노름으로 나누어지므로, $x_{i+1}\ldots x_n$을 첨가했을 때 $R^{(i)}(x)$과 $E^{(i)}(x)$에 대하여 이 나누어짐이 따라온다. 그런데 $R^{(i)}(x)$과 $E^{(i)}(x)$은 $x_{i+1}\ldots x_n$에 관하여 원시적인 다항식으로 가정했으므로, 모든 부정원 $x_i,x_{i+1},\ldots,x_n$에 관하여도 이 나누어짐이 성립한다. 따라서 이 표현들의 정의에 따라 모든 부정원 $x$에 관하여 $R_\mideal$은 $E_\mideal$로 나누어지고 $E_\mideal$의 어떤 거듭제곱은 $R_\mideal$로 나누어진다.

정리 VII과 정리 II에 따라 $x_{i+1}\ldots x_n$을 첨가했을 때 최고 기본인자 $E^{(i)}(x)$은 몫 $\Mmod_{i-1}/\Gmod_{i-1}$으로 정의된다. 따라서 다시 모든 부정원 $x$의 다항식으로 돌아오면 각 \begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{에 대하여}\quad b^{(i+1)}\ne0\hbox{가 존재하여}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal)
\tag{33}
\end{equation} 이 된다. 특히 $\gideal_0$은 단위아이디얼과 같으므로 \[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0
 \qquad\hbox{따라서}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\] 일반적으로 (33)에 따라 \[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\] 에 대하여 $b^{(i+1)}\ne0$가 존재하여 $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$, 따라서 $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$이 된다. $\gideal_n=\mideal$이므로 다음을 얻는다. \begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{따라서}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

(\NFolio{22}{72}33)의 $G(x)$가 $\gideal_{i-1}$의 한 아이디얼 기저에 속하는 유한개의 다항식을 돌게 하고, $c^{(i+1)}(x)$를 이에 대응하는 $b^{(i+1)}(x)$들의 곱이라고 하자. 그러면 \[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0
 \quad\hbox{따라서}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i)
\] 이고, 여기서 위와 같이 유한번 반복하여 \[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\] 이, 따라서 \[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\] 도 나온다. 이로써 \emph{정리} VIII\emph{이 모든 부분에서 증명되었다}.

정리 VIII은 본질적으로 기본인자형의 성질에 바탕을 둔다. 그러나 $\mideal$에 대하여 \emph{종결식형이 특징적인 의미}를 갖는다는 것은 다음 정리가 보여 준다.

\medskip
\noindent\textbf{정리 IX.} \emph{$\nideal$이---약수를 아이디얼의 뜻에서 이해하여---$\mideal$의 약수이고 종결식형 $R_\nideal$과 $R_\mideal$이 일치하면, 아이디얼 $\nideal$과 $\mideal$도 일치한다.}

실제로 $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$과 $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$을 각각 $\mideal$과 $\nideal$의 기초아이디얼들이라 하면, 먼저 $\gideal_0$과 $\hideal_0$은 단위아이디얼과 같아지고 따라서 $\gideal_0=\hideal_0$이다. 이제 $\gideal_{i-1}=\hideal_{i-1}$이라고, 따라서 $\Mmod_{i-1}$과 $\Nmod_{i-1}$이 모두 같은 기초가군 $\Gmod_{i-1}$을 갖는다고 가정하면, 전제 $R_\nideal=R_\mideal$은 $x_{i+1}\ldots x_n$을 첨가했을 때 다음 꼴로 쓸 수 있다. \[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{또는}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}),
\] 여기서는 (32)에 대응하여 $\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$ 으로 두었고, 따라서 $\Nmod^*_{i-1}$도 $\xi$의 선형형식 가군이 되며 $\Gmod^*_{i-1}$이 그 기초가군이 된다. $\Mmod_{i-1}$이 $\Nmod_{i-1}$로 나누어지고 이로써 $\Mmod^*_{i-1}$도 $\Nmod^*_{i-1}$로 나누어지므로, 정리 IV에 따라 이 첨가 아래에서 두 가군 $\Nmod^*_{i-1}$과 $\Mmod^*_{i-1}$이, 따라서 $\Nmod_{i-1}$과 $\Mmod_{i-1}$도 일치한다. 그런데 $x_{i+1}\ldots x_n$을 첨가한다는 것은 $\Mmod_{i-1}$ 또는 $\mideal$에 \[
 b^{(i+1)}(x)G(x)\equiv0(\mideal);
 \qquad b^{(i+1)}\ne0
\] 이 되는 모든 다항식 $G(x)$를 덧붙인다는 뜻이다. 곧 이 첨가에 의하여 $\Mmod_{i-1}$ 또는 $\mideal$은 $\gideal_i$로, 마찬가지로 $\nideal$은 $\hideal_i$로 넘어간다. 따라서 $\gideal_i=\hideal_i$이, 그러므로 $\gideal_n=\hideal_n$, 곧 $\mideal=\nideal$이 증명되었다.

\NFolio{22}{73}끝으로 같은 이행원리를 정리 V에 적용하면 다음을 얻는다.

\medskip
\noindent\textbf{정리 X.} \emph{$R^{(i)}=S^{(i)}T^{(i)}$를 $R^{(i)}$의---다항식의 뜻에서---서로소인 다항식 $S^{(i)}$과 $T^{(i)}$으로의 분해라 하자. 그러면 $\mideal$의 약수이고 같은 $(i-1)$단계 기초아이디얼 $\gideal_{i-1}$을 가지며 $S^{(i)}$이 $N(\Gmod_{i-1}\mid\Smod_{i-1})$과, $T^{(i)}$이 $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$과 같아지는 아이디얼 $\fraks$가 단 하나, 또 아이디얼 $\tideal$가 단 하나 존재한다. $\fraks$와 $\tideal$는 각각} \[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0
\] \[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\] \emph{이 되는 다항식 $S(x)$와 $T(x)$의 전체로 정의되며, $\gideal_i$는 $\fraks$와 $\tideal$의 최소공배수와 같아진다.} \[
 \gideal_i=[\fraks,\tideal].
\]

이에 대해서는 다음만 주의하면 된다. $s^{(i+1)},t^{(i+1)}$는 $\fraks$와 $\tideal$의 기저원소들에 각각 대응하는 $s^{(i+1)},t^{(i+1)}$들의 곱으로서 $\fraks$와 $\tideal$에 대하여 고정하여 택할 수 있고, 위에서 말했듯이 $x_{i+1}\ldots x_n$을 첨가하면 $\mideal$은 $\gideal_i$로 바뀐다. 특히 $R^{(i)}$의 분해는 기약다항식들의 거듭제곱---으뜸인자---까지 계속할 수 있으며, 이는 $\gideal_i$에 대해서도 이에 대응하는 최소공배수로서의 표현을 가져온다.

\section*{§~6. 본래의 소거론.}

정리 VIII 또는 식 (34)에 따르면 \emph{종결식형과 기본인자형은} $\mideal$\emph{로 나누어지고, 따라서} $\mideal$\emph{의 모든 영점에서 0이 된다}. 여기서 “$\mideal$의 영점”이란, $x_{i+1}\ldots x_n$을 계수영역에 첨가했다고 생각할 때 $(i=1,\ldots,n)$, $\mideal$의 모든 다항식이 0이 되는 $x_1\ldots x_i$의 값의 계---$\mathsf{P}(u;x_{i+1}\ldots x_n)$에서 유도되는 대수적으로 닫힌 체에 속하는\srcfn{16)}{모든 체가 본질적으로 유일한 방식으로 대수적으로 닫힌 체까지 확대될 수 있다는 사실은 Steinitz가 그의 Algebraische Theorie der Körper (J. f. M. 137 (1910), 167--309쪽)에서 증명하였고, 이로써 대수학의 기본정리에 대한 유리적 등가물이 주어졌다. 실제로 각 $i=1,\ldots,n$에 대해서는 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 유한확대체만 다룬다. (E.~N.)}---를 말한다. 뒤에서 보이듯이 첨가한 이 $x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$의 원소들로 바꿀 수도 있다. \emph{소거론의 내용은 거꾸로} $\mideal$\emph{의 영점들을 종결식형의 영점들에서 유도하는 것이다}. 이 역은 이 절에서 전개할 \emph{연속소거}에 \NFolio{22}{74}바탕을 둔다. 다음 절에서 이때 나타나는 형식 $D^{(i)}(x)$이 $E^{(i)}(x)$으로 나누어짐을 증명하면, $E^{(i)}(x)$의 한 거듭제곱이 $R^{(i)}(x)$으로 나누어진다는 사실에서 원하는 역이 따라온다.

여기서 제시할 연속소거론은 다음 정리에 바탕을 둔다.

\medskip
\noindent\textbf{정리 XI.} \emph{$\bideal$을 $\mathsf{P}$의 원소를 계수로 하는 한 부정원 $t$의 다항식 아이디얼, 따라서 주아이디얼이라 하고, $h(t)$를 $\bideal$의 $k$차 다항식, $\Bmod$을 $\bideal$이 $h(t)$를 법으로 하여 넘어가는 $1,t,\ldots,t^{k-1}$의 선형형식 가군이라 하자. 그러면 $p$가 $\bideal$의 기저다항식 $f(t)$의 차수를 뜻할 때, $\Bmod$의 랭크는 $k-p$이다.}

가정에 따라 $h(t)=h_1(t)\cdot f(t)$이고 $h_1(t)$의 차수는 $k-p$이다. 따라서 다항식 $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ 이 대표하는 $\bideal$의 $h(t)$에 관한 잉여류들은 선형독립이다. 또한 $h(t)$에 관한 $\bideal$의 각 잉여류는 $\mathsf{P}$의 계수를 갖는 선형결합으로 이 $k-p$개의 특별한 류들로 표현된다. 한편 $\bideal$은 $h(t)$를 법으로 하여 $1,t,\ldots,t^{k-1}$의 선형형식 가군으로 옮겨지므로 그 랭크는 정확히 $k-p$이다.

이제 $\aideal=\aideal_1$을 변환된 다항식 아이디얼, $A^{(1)}(x)$을 $\aideal_1$에 속하고 $x_1$에 관하여 정칙인 $k_1$차 다항식이라 하고, $\mathfrak A_1$을 $\aideal_1$이 $A^{(1)}(x)$을 법으로 하여 넘어가는, 다항식 $a^{(2)}(x)$를 계수로 하는 $1,x_1,\ldots,x_1^{k_1-1}$의 선형형식 가군이라 하자. 나아가 $\aideal_2$를 \emph{$\mathfrak A_1$의 모든 $k_1$차 행렬식에서 유도된 $x_2\ldots x_n$의 아이디얼}이라 하자. 정리 XI에 따라 $\aideal_2$는 $\aideal_1$\emph{의 다항식들이 $x_1$에 관하여 차수 $p_1>0$인 공약수}---약수를 다항식의 뜻에서 이해하여---\emph{를 가질 때 그리고 그때에만 영아이디얼과 같다}. $\aideal_2$가 영아이디얼과 다르면, $\aideal$을 변환된 아이디얼이라고 가정했으므로 이는 $x_2$에 관하여 정칙인 $k_2$차 다항식 $A^{(2)}(x)$을 포함한다. 이는 변환 (12)를 특수한 변환 (25)와 (26)으로 합성하면 직접 알 수 있다. 다시 $\mathfrak A_2$를 $\aideal_2$가 $A^{(2)}(x)$을 법으로 하여 넘어가는 $1,x_2,\ldots,x_2^{k_2-1}$의 선형형식 가군이라 하고, $\aideal_3$을 $\mathfrak A_2$의 모든 $k_2$차 행렬식에서 유도된 $x_3\ldots x_n$의 아이디얼이라 하자. 이 아이디얼은 $x_3$에 관하여 정칙인 다항식 $A^{(3)}(x)$을 포함해야 한다.

이런 식으로 이 절차를 영아이디얼에 이르거나 $\aideal_{n+1}$이 단위아이디얼과 같아질 때까지 계속한다. $\aideal_{n+1}$은 $x$를 포함하지 않으므로 영아이디얼 또는 단위아이디얼일 수밖에 없기 때문이다. \emph{아이디얼 $\aideal_1,\aideal_2,\ldots$이 $\aideal$에 의하여 유일하게 정해짐}을, 곧 바탕으로 택한 다항식 $A^{(\lambda)}(x)$과 무관함을 알 수 있다. 이는 $\aideal_1=\aideal$에 대해서는 분명하므로 $\aideal_1,\ldots,\aideal_\lambda$에 대하여 가정할 수 있다. 이제 $\aideal_\lambda$가 $A^{(\lambda)}(x)$을 법으로 하여 선형형식 가군 $\mathfrak A_\lambda$로 넘어간다고 하면, $\mathfrak A_\lambda$는 $x_\lambda$에 관한 차수가 $k_\lambda$에 미치지 않는 $\aideal_\lambda$의 다항식 전체로도 특징지을 수 있다. 따라서 $\mathfrak A_\lambda$는 $A^{(\lambda)}(x)$의 \emph{차수} $k_\lambda$에만 의존한다. 이제 $\bar A^{(\lambda)}(x)$을 $\aideal_\lambda$에 속하고 $x_\lambda$에 관하여 정칙인 \NFolio{22}{75}차수 $\bar k_\lambda>k_\lambda$의 다항식, $\overline{\mathfrak A}_\lambda$를 대응하는 선형형식 가군, $\bar\aideal_{\lambda+1}$을 $\overline{\mathfrak A}_\lambda$의 $\bar k_\lambda$차 행렬식들에서 유도된 아이디얼이라 하자. 그러면 가군등식 \[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}).
\] 이 성립한다. 그런데 $A^{(\lambda)}(x)$이 $x_\lambda$에 관하여 정칙이므로 다항식 $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$를 선형형식의 새 부정원으로 도입할 수 있고, 여기서 $\mathfrak A_\lambda$의 $k_\lambda$차 행렬식들과 $\overline{\mathfrak A}_\lambda$의 $\bar k_\lambda$차 행렬식들이 일치함이 따라온다. 따라서 $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$이다\srcfn{17)}{이는 원리상 $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$과 $\Gmod_{i-1}\mid\Mmod_{i-1}$의 동형이 바탕을 둔 것과 같은 추론이다.}.

또한 $\aideal_{\lambda+1}$은 언제나 $\aideal_\lambda$\emph{로 나누어진다}. 이는 $\aideal_{\lambda+1}$이 영아이디얼이면 분명하다. 그 반대의 경우에는 $\mathfrak A_\lambda$의 랭크가 $k_\lambda$이다. 따라서 정의에 따라 $\mathfrak A_\lambda$의 $k_\lambda$차 행렬식들로 이루어지는 $\aideal_{\lambda+1}$은 $\mathfrak A_\lambda$로, 그러므로 $\aideal_\lambda$로 나누어진다. 따라서 각 $\aideal_{\lambda+1}$은 $\aideal$로 나누어진다. \emph{그러므로 $\aideal_{n+1}$이 단위아이디얼과 같아지면 $\aideal$도 단위아이디얼과 같다}.

이제 $\aideal$이 \emph{단위아이디얼과 다르고} $\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$ 이라고 하자. $D^{(i)}(x)$는 정리 XI에 따라 존재하는 $\aideal_i$의 모든 다항식의 최대공약수, 즉 다항식 의미의 공약수이다. $A^{(i)}(x)$의 약수이므로 $D^{(i)}(x)$ 자체도 $x_i$에 관하여 정칙이고 차수는 $p_i>0$이다. $x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$에 첨가하자. 그러면 $D^{(i)}(x)$은 $\mathsf{P}(u;x_{i+1}\ldots x_n)$의 한 대수적 확대체에서 $p_i$개의 일차인자로 분해된다. $x_i-\bar x_i$를 그러한 일차인자의 하나라 하자. 그러면 $x_i=\bar x_i$에서 $\aideal_i$의 모든 다항식이 0이 되고, 정리 XI에 따라 $\aideal_{i-1}$의 다항식들은 최대공약수 $D^{(i-1)}(x)$을 얻는다. $A^{(i-1)}(x)$의 약수이므로 $D^{(i-1)}(x)$도 $x_{i-1}$에 관하여 정칙이고 차수는 $p_{i-1}>0$이다. 특히 항등적으로 0이 될 수 없고, $\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$의 한 확대체에서 $p_{i-1}$개의 일차인자로 분해된다. $x_{i-1}-\bar x_{i-1}$가 그러한 일차인자의 하나이면 이에 $\aideal_{i-2}$의 최대공약수가 대응한다. 이 과정을 계속하면 $\mathsf{P}(u;x_{i+1}\ldots x_n)$의 한 대수적 확대체에 속하는 $\aideal$의 \emph{유한개의} 공통영점에 이른다. 거꾸로 $\aideal_\lambda$는 $\aideal$로 나누어지므로 $\aideal$의 모든 영점은 $\aideal_\lambda$의 영점이기도 하다. 특히 $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ 이 $\aideal$의 영점이면 $\aideal_{i+1}=0$이고, $\aideal_i$의 다항식들은 일차인자 $x_i-\bar x_i$를 갖는 최대공약수를 얻는다. 요약하면 다음과 같다.

\medskip
\noindent\textbf{정리 XII.} \emph{$\aideal$이 단위아이디얼과 다르고 $\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$ 이라고 하자. $x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$에 \NFolio{22}{76}첨가하면 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 한 대수적 확대체에 속하는 서로 결부된 값의 계 $\bar x_1\ldots\bar x_i$가 유한개 존재하여, $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$에서 $\aideal$의 모든 다항식이 0이 된다. 거꾸로 $\aideal$의 그러한 영점이 있으면 $\aideal_{i+1}=0$이고, $\aideal_i$의 모든 다항식은 일차인자 $x_i-\bar x_i$를 갖는 공약수 $D^{(i)}(x)$를 갖는다.}

특히 정리 XII는 \emph{영점을 갖지 않는} 모든 아이디얼 $\aideal$이 \emph{단위아이디얼}과 같아짐을 보여 준다.

값의 계가 서로 결부되는 방식까지 명시적으로 보여 주는 분해를 얻기 위해, $\mathsf{P}(u,x_{i+1},\ldots,x_n)$에 첨가할 새 부정원 $v$들을 도입한다. 다음과 같이 두자. \begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation} (12)와 (35)를 합성하면 다시 (12)형의 치환을 얻는다. 다만 $u_{i\kappa}$는 $w_{i\kappa}=u_{i\kappa}-v_\kappa$로, 더 일반적으로 $u_{i+\lambda,\kappa}$는 $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$ 로 바뀐다. 따라서 치환 (35)가 변환된 아이디얼 $\aideal$을 $\bideal$로 옮기면, $\bideal$은 $\aideal$에서 $u_{\mu\nu}$를 $w_{\mu\nu}$로 바꾸고 $v$들을 첨가하여 생긴다. 같은 과정으로 $\bideal$이 정의하는 아이디얼 $\bideal_1,\bideal_2,\ldots$은 $\aideal_1,\aideal_2,\ldots$에서 생긴다. 거꾸로 $v=0$에 의하여 $\bideal_\lambda$에서 $\aideal_\lambda$가 나온다. 따라서 아이디얼 $\aideal_\lambda$와 $\bideal_\lambda$는 동시에 영아이디얼이거나 동시에 영아이디얼과 다르다.

다시 $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$ 이라 하자. 그러면 $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$도 성립한다. $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$이 서로 결부된 $\aideal$의 영점계이고 $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$ 로 정의하면, (35)에 따라 $\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$은 $\bideal$의 영점이다. 이제 $H^{(i)}(z,x)$가 $\bideal_i$의 모든 다항식의 최대공약수라고 하자. 이는 $v$에 대하여 정수적이고 원시적이라고 가정할 수 있다. 그러면 정리 XII의 마지막 부분에 따라 $H^{(i)}(z,x)$은 인자 $
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})
$ 를 갖는다. $x_{i+1},\ldots,x_n$을 첨가했을 때 나타나는 $\aideal$의 각 영점에 그러한 인자가 대응한다. 이로써 \emph{$H^{(i)}(z,x)$의 분해가 남김없이 얻어짐}을 보여야 한다. 즉 $z$\emph{와} $v$에 관한 일차인자들로 분해되지 않는 인자 $H^{(i)}_1$를 $H^{(i)}$에서 떼어 낼 수 없음을 보여야 한다. 그러한 인자가 있다고 하자. 그러면 가정한 $v$에 관한 원시성 때문에 $H^{(i)}_1$은 적어도 하나의 일차인자 $z_i-\bar{\bar z}_i$를 가지며, $\bar{\bar z}_i$는 $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$의 한 대수적 확대체에 속한다. $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$이 이에 대응하는 $\aideal$의 영점이면, 이는 $x_{i+1}\ldots x_n$을 첨가했을 때 나타나는 \emph{유한}개의 $\aideal$의 영점 가운데 하나와 일치해야 하므로 $v$와 무관하다. 따라서 $\bar{\bar z}_i$는 $v$들을 반드시 선형으로 포함하며, 대수적으로나 유리비선형으로 포함하지 않는다. 그러면 가정에 어긋나게 $H^{(i)}_1$에서 $z$\emph{와} $v$에 관한 또 하나의 일차인자 $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})$ 를 떼어 낼 수 있다. 따라서 명시적인 분해 \[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\] \NFolio{22}{77}를 얻는다. $H^{(i)}$의 차수와 각 지수 $\alpha_\lambda$는 $D^{(i)}(x)$의 대응하는 것들과 같아야 한다. $H^{(i)}$은 $D^{(i)}$에서 $u_{\mu\nu}=w_{\mu\nu}$로 특수화하여 생기고, $D^{(i)}$은 $H^{(i)}$에서 $v=0$으로 특수화하여 생기기 때문이다. 그러므로 이 분해는 또 다음을 보여 준다. 부정원 $u_{\mu\nu}$들을 $\mathsf{P}$에 첨가했기 때문에, $\aideal$에서 시작하는 소거에서도 $D^{(i)}$의 각 영점 $\bar x_i$에는 $\aideal_{i-1}\ldots\aideal_1$의 매번 \emph{일차}인 최대공약수 또는 그러한 것의 거듭제곱이 대응한다. 따라서 매번 $\aideal$의 서로 결부된 영점계 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$가 \emph{하나}만 생긴다\srcfn{18)}{여기서 제시한 연속소거는 Kronecker의 방법과 달리 주어진 아이디얼 $\aideal$에만 의존하고 어떤 아이디얼 기저에도 의존하지 않는다. 따라서 특히 지수 $\alpha_\lambda$들도 기저와 무관하다. Hentzelt에 따르면 이 방법으로 소거를 완전히 수행하려면 몫 $\aideal_i/D^{(i)}$에 대하여 절차를 계속해야 하지만, 다음 절을 고려하여 여기서는 생략한다. (E.~N.)}.

\section*{§~7. 종결식형과 소거론.}

종결식형과 소거론의 관계를 얻기 위해 §~6에서 준 연속소거를 특히 \emph{아이디얼을 그 $i-1$단계 기초아이디얼로 나눈 몫} $\aideal=\mideal/\gideal_{i-1}$ 에 적용한다. 먼저 이 몫이 변환된 아이디얼임을 보여야 한다. $\mideal$은 변환되었고, 따라서 §~3의 정리 VI에 따라 $\gideal_{i-1}$도 변환되었다. 따라서 \[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\] 에서 \[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)});
 \quad\hbox{따라서 또한}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\] 또는 \[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{따라서}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal),
\] 이 따라오고, 이로써 $H_\lambda(x)$가 $\mideal/\gideal_{i-1}$로 나누어짐이, 그리고 이 아이디얼이 변환된 것임이 증명되었다. 따라서 §~6의 소거법을 적용할 수 있다.

한편 §~4의 (28)을 고려하면 (30)은 $C^{(i)}(x)$가 $\mideal/\gideal_{i-1}$로 나누어짐을 보여 준다. 여기서 $C^{(i)}(x)$는 $\Mmod^*_{i-1}$에서 얻는 항등적으로 영이 아닌 임의의 $\rho$차 행렬식이다. $i>1$이면 \NFolio{22}{78}$C^{(i)}$은 $x_1$에 관하여 0차이므로, 아이디얼 $\aideal=\aideal_1$에 대응하는 가군 $\mathfrak A_1$은 다항식 $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$ 을 포함한다. 따라서 $(C^{(i)})^{k_1}$은 $\aideal_2$로 나누어진다. 마찬가지로 $(C^{(i)})^{k_1k_2}$은 $\aideal_3$으로 나누어지고, 끝으로 $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ 은 $\aideal_i$로 나누어진다. 그러므로 $\aideal_1,\ldots,\aideal_i$는 \emph{영아이디얼과 다르며}, 이는 $i=1$일 때에도 성립한다. 이제 $D^{(i)}(x)$가 $\aideal_i$의 모든 다항식의 최대공약수라고 하자. 그 차수가 $p_i>0$인 것은 $\aideal_{i+1}$이 영아이디얼일 때뿐이다. $D^{(i)}(x)$의 정의와 $\aideal_i$가 $\aideal$로 나누어진다는 사실에서 \[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0;
\] 을 얻는다. 따라서 $d^{(i+1)}D^{(i)}$은 $x_1\ldots x_{i-1}$과 무관하고 $\mideal/\gideal_{i-1}$에 속하는 다항식이다. 한편 $E^{(i)}(x)$은 $\Mmod_{i-1}$, 또는 $\Mmod^*_{i-1}$의 최고 기본인자이며, 정리 II와 §~4에 따라 $\mideal/\gideal_{i-1}$에 속하면서 $x_1\ldots x_{i-1}$과 무관한 모든 다항식의 다항식 의미의 최대공약수로 정의되었다. 따라서 $d^{(i+1)}D^{(i)}$은, 그리고 $E^{(i)}(x)$이 $x_i$에 관하여 정칙이므로 $D^{(i)}(x)$\emph{도}, $E^{(i)}(x)$\emph{로 나누어진다}.

같은 고찰은 처음부터 변환 (12)를 (35)와 합성했을 때에도, 곧 부정원 $u_{\mu\nu}$를 $w_{\mu\nu}$로 바꾸었을 때에도 할 수 있으며, 이는 $H^{(i)}(z,x)$이 대응하는 $\bar E^{(i)}(z,x)$으로 나누어짐을 준다. $D^{(i)}(x)$과 $H^{(i)}(z,x)$과 마찬가지로 $E^{(i)}(x)$과 $\bar E^{(i)}(z,x)$도, 또 $R^{(i)}(x)$과 $\bar R^{(i)}(z,x)$도 서로 특수화에 의하여 얻어지므로, 여기서도 일차인자 분해에서의 중복도들이 서로 일치해야 한다. 나아가 $E^{(i)}(x)$의 한 거듭제곱이 $R^{(i)}(x)$으로 나누어짐을 고려하면, 요약하여 다음을 얻는다.

\medskip
\noindent\textbf{정리 XIII.} \emph{$R^{(i)}(x)$을 $\mathsf{P}(u,x_{i+1}\ldots x_n)$의 한 대수적 확대체에서 일차인자 $x_i-\bar x_i$들로 분해하면, $\bar x_i$를 서로 결부된 값의 계 $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ 로 보충하는 방법은 유일하며, 이 값의 계는 $\mideal/\gideal_{i-1}$, 따라서 $\mideal$의 영점이 된다. $R^{(i)}$의 일차인자들에서 이렇게 생기는 $\mideal$의 유한개의 영점, 즉 $x_{i+1}\ldots x_n$을 첨가한 뒤의 유한개의 영점은 다음 명시적인 분해로 요약된다.} \begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation} \emph{$\bar R^{(i)}(z,x)$이 $z_i$에 관하여 정칙이므로, $\mathsf{P}(u)$에 첨가한 $x_{i+1}\ldots x_n$을 $\mathsf{P}(u)$, 또는 거기서 유도되는 대수적으로 닫힌 체의 임의의 특수한 값의 계 $\bar x_{i+1}\ldots\bar x_n$으로 바꾸어도 이 분해는 유지된다.}

이로써 동시에 $\mideal$의 \emph{영점들을 종결식형의 개별 인자들에 따라 분리}하는 일이 이루어졌다. $\mathsf{P}(u)$에 첨가된 부정원 $x$의 수는 대응하는 대수도형의 \emph{차원}이라고도 부른다.

$\bar R^{(i)}(z,x)$, 또는 $R^{(i)}(x)$의 \NFolio{22}{79}대응 분해에서 $\mathsf{P}(u,x_{i+1}\ldots x_n)$에 관하여 켤레인 인자들을 묶자. 일반적인 $\mathsf{P}$에서는 이 인자들이 전부 또는 일부 동일할 수 있다. 그러면 $R^{(i)}(x)$을 $\mathsf{P}(u,x_{i+1}\ldots x_n)$에 관하여 기약인 다항식들의 거듭제곱으로 분해한 식 \[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\] 을 얻는다. 정리 X에 따라 이 분해에는 표현 $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$ 이 대응한다. 여기서 $S^{(i)}_\mu(x)^{\beta_\mu}$은 $\gideal_{i-1}$의 아이디얼 $\fraks_\mu$에 대한 노름, 또는 가군 $\Gmod_{i-1}$의 $\fraks_\mu$에 대응하는 가군에 대한 노름이다. 따라서 \emph{지수} $\beta_\mu$\emph{의 의미}도 분명해졌다. 특히 $\gamma_\mu$가 $S^{(i)}_\mu$의 차수를 뜻할 때 중복도 $\beta_\mu\gamma_\mu$는 $\fraks_\mu$에 관한 $\gideal_{i-1}$\emph{의 잉여류 가운데} $\mathsf{P}(u,x_{i+1}\ldots x_n)$\emph{에 관하여 선형독립인 것의 수}와 같아진다.

끝으로 $\mathsf{P}$의 표수가 영인 특수한 경우를 간단히 보자. $n$개의 행렬식 $C^{(i)}(x)$ $(i=1,2,\ldots,n)$이 각각 $x_i$에 관하여 정칙으로 남도록 $u_{\mu\nu}$를 $\mathsf{P}$의 원소 $\bar u_{\mu\nu}$로 특수화하면\srcfn{19)}{Hentzelt은 처음부터 $u_{\mu\nu}$에 이 특수화를 가한다. 그래서 $H^{(i)}(z,x)$, 또는 $\bar R^{(i)}(z,x)$이 $z$\emph{와} $v$에 관한 일차인자들로 분해됨을 보이는 데 훨씬 복잡한 고찰을 써야 한다. 이때 나타나는 지수들은 위의 지수들과 반드시 일치하지는 않는다. (E.~N.)}, $R^{(i)}$의 정칙성도 유지된다. 이 특수화 아래 $R^{(i)}$, 그리고 $\bar R^{(i)}(z,x)$은 $\Mmod^*_{i-1}$의 모든 $\rho$차 행렬식의 공약수로 남지만 반드시 최대공약수일 필요는 없다. 그러나 이 마지막 성질도 유지되도록 언제나 특수화할 수 있다. 실제로 가군 기저의 존재가 보여 주듯 $\bar R^{(i)}(z,x)$은 $\Mmod^*_{i-1}$에서 얻는 유한개의 $\rho$차 행렬식의 최대공약수로도 특징지을 수 있다. 이렇게 특수화한 $\bar R^{(i)}(z,x)$의 분해는 (36)에서 $u_{\mu\nu}$를 $\bar u_{\mu\nu}$로 바꾸어 단순히 얻어지므로, 소거론 전체가 유지된다.

\begin{center}
(1922년 3월 17일 접수.)
\end{center}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}
\providecommand{\dd}{\mathrm d}
\providecommand{\D}{\Delta}
\providecommand{\Om}{\Omega}
\providecommand{\dx}{\dd x}
\providecommand{\dy}{\dd y}

\PaperStart{23}{1923}{대수적 불변식과 미분불변식}\Example{11}\NFolio{23}{177}
\setcounter{footnote}{0}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923), 177--184쪽
\end{center}

\begin{center}
{\Large\bfseries 대수적 불변식과 미분불변식}\par
\vspace{0.45em}
1922년 9월 18일 라이프치히에서 한 강연에 따른 보고.\par
\vspace{1.0em}
에미 뇌터 (괴팅겐)
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

대수불변식과 미분불변식의 발전을 보고하면서, 두 분야 모두에서 Hilbert의 표현에 따르면 소박한 시기와 형식적 시기 뒤에 오는 비판적 시기에 논의를 한정하고자 한다. 이 비판적 시기는 대수불변식의 경우 Hilbert 자신의 이름으로, 미분불변식의 경우 Riemann의 이름으로 특징지어진다. 내용을 기준으로 말하면, 전자에서는 이러한 문제를 다루는 과정에서 본질적으로 발달하고 여기서 그 온전한 위력을 드러낼 수 있었던 대수학의 산술적 방법이, 후자에서는 형식적 변분법의 방법이 그 특징이다. 따라서 나는 특수한 대상 자체를 넘어서는 의의를 가진 산술적 방법을 보고하고, 둘째 부분에서는 변분법의 방법을 따라 이루어지는 미분불변식을 대수불변식에 종속시키는 것만을 다루어도 된다.

\textbf{1.} 잘 알려져 있듯이 \emph{대수불변식}의 바탕에는 $x_1,\ldots,x_n$의 \emph{일반선형군} \srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{또는 간단히}\qquad x=S(x'),} 이 있다. 여기서 $s_{ik}$는 부정원이고, 따라서 $\D=|s_{ik}|$는 영이 아니다. 이제 $f(a,x)$, $g(b,x),\ldots$가 $x$에 관한 차수 $\alpha,\beta,\ldots$의 형식이고 그 계수가 부정원 $a,b,\ldots$라면, (1)에 따라 $a,b,\ldots$의 \emph{유도변환}이 생긴다. 실제로 \[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\] 에서 $a',b',\ldots$가 $a,b,\ldots$의 선형 동차함수가 되고, 그 계수들은 $s_{ik}$에 관하여 각각 차수 $\alpha,\beta,\ldots$임을 알 수 있다. \srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .} 이제 \emph{불변식}이란 변환 (1)과 (2)에 대한 불변식을 말한다. 즉 부정원 $a,b,\ldots,x,y,\ldots$의 다항함수 \NFolio{23}{178}--- 여기서 $y=S(y')$이기도 하다 --- 로서, 변환을 적용하면 치환행렬식의 한 거듭제곱이라는 인자만큼 달라진 채 다시 자신을 주는 것이다. \srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).} 임의의 수체 $P$에 계수를 둔 각 불변식은 유리수 계수 또는 정수 계수를 가진 유한개의 특수 불변식의 $P$-선형결합으로 나타낼 수 있으므로, $I$의 계수는 유리수, 나아가 정수라고 가정할 수 있다. 마찬가지로 각 불변식은 각 열에 관하여 따로 동차인 유한개의 특수 불변식의 합이므로, $I$가 각 열에 관하여 따로 동차라고 가정해도 제한이 없다.

역으로 조건 (3)을 요구하면 (1)과 (2)도 다시 결정된다는 점을 지적해 두자. 최근 Ostrowski와 Schur가 보였듯이,\footnote{A.~Ostrowski와 I.~Schur, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922), 및 이에 이어지는 Ostrowski의 미출판 연구.} 유도변환은 각 열마다 따로 작용하는 선형변환들 가운데, 명시할 수 있는 몇 가지 예외를 제외하면 $x,y,\ldots$를 포함하지 않는 임의의 불변식 $I$를 허용하는 변환들의 전체로도 특징지을 수 있다.

두 불변식의 곱은 다시 불변식이지만, 합은 가중치, 곧 (3)의 지수 $\varrho$가 일치할 때 그리고 그때에만 불변식이다. 그러나 행렬식이 1인 변환들로 제한하면 임의의 합도 다시 불변식이며, 이렇게 제한된 군에 대한 모든 불변식을 빠짐없이 얻는다. 따라서 하나의 정역, 더 정확히는 \emph{동차 정역}을 얻는다. 여기서 동차 정역이란 어떤 다항식이 영역에 속하면 그 동차 성분들도 각각 그 영역에 속하는 영역을 말한다. 이 경우에는 다시 (3)의 각 열에 관하여 따로 동차인 불변식들로 귀착된다.

여기서 불변식론과 산술대수학 전체가 발전하는 계기가 된 근본 문제가 생긴다. \emph{이 정역은 유한한가? 즉 모든 불변식을 $I_1,\ldots,I_k$의 다항식으로 나타낼 수 있게 하는 유한 정기저 $I_1,\ldots,I_k$를 가지는가, $I=G(I_1,\ldots,I_k)$} Hilbert의 해법은 정기저의 문제를 아이디얼 기저의 문제로 환원한다. Gordan의 이원형식에 대한 증명은 조망하기 어려운 기호계산 때문에 확장할 수 없고, Mertens--Hilbert의 증명은 이원형식을 \NFolio{23}{179}선형형식들로 분해하는 것을 사용하기 때문에 확장할 수 없다. 여기서는 산술적 기본사상을 강조하면서 Hilbert의 논법을 간단히 개괄한 뒤, 그와 이어지는 세 문제군, 곧 유한 단계에 의한 기저의 실제 구성, 부분군에서의 유한성 문제, 정수성을 고려한 유한성 문제를 다루겠다.

\textbf{2.} (유한) 대수적 수체에서의 \emph{아이디얼 정의}를 상기하자. 그 체의 수들로 이루어진 계 $\ma$가 아이디얼이라는 것은 다음을 뜻한다.
\PXXIIIitem{1}{$\ma$는 그 체의 모든 대수적 정수의 영역 $\mo$에 포함된다.}
\PXXIIIitem{2}{$\alpha$와 $\beta$와 함께 그 차 $\alpha-\beta$도 $\ma$에 속한다.}
\PXXIIIitem{3}{$\alpha$와 함께 $\lambda\alpha$도 $\ma$에 속한다. 여기서 $\lambda$는 $\mo$의 임의의 원소를 뜻한다.}
그리고 잘 알려진 대로, 모든 아이디얼은 \emph{아이디얼 기저}를 갖는다, 곧 $\ma=(\alpha_1,\ldots,\alpha_k)$가 된다는 정리가 성립한다. 즉 $\ma$에는 유한개의 원소 $\alpha_1,\ldots,\alpha_k$가 있어서 2와 3에 의하여 $\alpha_1,\ldots,\alpha_k$에서 $\ma$를 이끌어 낼 수 있고, 따라서 $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$가 $\ma$의 모든 원소를 빠짐없이 준다.\footnote{$k$를 2까지 줄일 수 있다는 사실은 이하의 논의와 무관하다.}

이 아이디얼 정의는 $\mo$가 정역이라는 사실에만 의존한다. 따라서 $\mo$를 임의의 정역으로 바꾸어도 아이디얼의 개념과 아이디얼 기저의 개념은 글자 그대로 유지된다.

이제 Hilbert의 유한성 증명은 다음 세 정리로 나뉜다.
\PXXIIIitem{1}{유리성 영역에 계수를 둔 $n$개 부정원의 모든 다항식의 영역에서는 모든 아이디얼에 대하여 아이디얼 기저 정리가 성립하며, 따라서 임의의 계 $\mS$에 대해서도 성립한다.}
\PXXIIIitem{2}{다항식들로 이루어진 동차 정역 $\mJ$가 유한한 것은 $\mJ$에서 아이디얼 기저 정리가 성립할 때 그리고 그때뿐이다.}
\PXXIIIitem{3}{불변식 영역 $\mJ$에서는 아이디얼 기저 정리가 다음의 강화된 형태로 성립한다. 모든 다항식의 영역에 관하여 만든 아이디얼 기저는 동시에 $\mJ$ 안에서도 아이디얼 기저이다. 즉}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{이면 언제나}\qquad
 I=i_1I_1+\cdots+i_kI_k
\] 이다. 여기서 $A$들은 $a,b,\ldots,x,y,\ldots$의 다항식이고, $i$들은 불변식이다.

정리 1의 증명은 원리상 대수적 수체의 경우와 같은 추론에 바탕을 둔다. 두 경우 모두 아이디얼 기저의 존재는 선형형식들의 가군에 관한 한 일반정리의 직접적인 \NFolio{23}{180}귀결이다.\footnote{이에 관해서는 대수함수의 산술이론에 관한 나의 비교 보고, Jahresber. 28 (1920), 187쪽 및 188쪽 주 2)를 참조하라.} 정리 1에서 다항식들로 이루어진 모든 유한 정역에 아이디얼 기저가 존재함이 직접 따라오며, 동차 영역에서는 그 역도 성립함을 쉽게 알 수 있다. 정리 3에서만 불변식의 특수한 성질이 사용된다. Hilbert에게서 정리 3은 $\Omega$-과정에 관한 알려진 정리의 귀결로 얻어진다. 최근 E.~Fischer는 다른 일반정리들을 바탕으로 하면, 각 변환과 더불어 그에 반변인 변환, 또는 이 반변변환의 복소켤레도 포함한다는 일반선형군의 성질만으로 정리 3을 이끌어 낼 수 있음을 보였다.\footnote{E.~Fischer, Über die Endlichkeit der Invarianten, Göttinger Nachrichten 1915 및 라이프치히 강연.}

\textbf{3.} \emph{기저의 실제 구성}은 \emph{함수체} 이론을 도입하여 유한성의 개념을 한 번 더 산술적으로 바꾸어 쓰는 데 바탕을 둔다. 다음이 성립한다.
\PXXIIIitem{4}{다항식들로 이루어진 정역 $\mJ$가 유한한 것은 $\mJ$ 안에 유한 부분정역 $\mJ'$가 있어서 $\mJ$가 $\mJ'$에 대하여 대수적으로 정수적일 때 그리고 그때뿐이다. 이 경우 $\mJ'$의 임의의 정기저에 이 대수적으로 정수적인 원소들의 한 기본계를 덧붙이면 $\mJ$의 기저를 얻는다.\footnote{Hilbert는 Über die vollen Invariantensysteme, Math. Annalen 42 (1893), §~1과 §~2에서 가정한 유한성으로부터 이 사실들이 따름을 보였다. 역으로 대수적으로 정수적인 종속성에서 유한성이 따르는 것은 유리기저의 존재에서 나온다(E.~Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), §~12).}}
특히 불변식의 경우처럼 아이디얼 기저 정리가 강화된 형태 3으로 성립하는 동차 영역 $\mJ$를 생각하자. 그러면 그러한 영역 $\mJ'$는 다음 성질을 가진, 언제나 존재하는 어떤 유한개의 다항식 $I_1,\ldots,I_s$에서 정기저를 취하여 만들어 낼 수 있다. 이 다항식들이 모두 영이면 $\mJ$의 모든 다항식도 영이다. 이 사실은 다시 아이디얼론의 한 일반정리에 바탕을 둔다.
\PXXIIIitem{5}{다항식 아이디얼 $\ma$마다 유리정수 $r$이 존재하여, $\ma$의 모든 영점에서 영이 되는 각 아이디얼 $\mb$에 대하여 $\mb^r$은 $\ma$로 나누어진다.}

불변식의 경우에는 $I_1,\ldots,I_s$의 \emph{차수에 대한 상계}, 따라서 그 개수 $s$에 대한 상계도 정할 수 있으며, 이 상계는 바탕에 놓인 기본형식들의 차수에만 의존한다. 이 대목에서는 \NFolio{23}{181}불변식의 특수한 성질이 다시 사용된다. 수치적으로 특수화한 기본형식계가 영이 아닌 불변식을 갖는 것은 $\D=|s_{ik}|$가 변환된 계수들에 대하여 대수적으로 정수적일 때 그리고 그때뿐이라는 정리가 그것이다.

K.~Hentzelt는\footnote{나는 곧 이 유고를 출판할 예정이다.} 이 상계에서 \emph{정기저에 속하는 불변식들의 차수에 대한 상계}를 정했다. 이 상계도 기본형식들의 차수에만 의존한다. 그는 정리 5의 \emph{지수} $r$에 대하여, $\ma$의 한 아이디얼 기저에 속하는 다항식들의 개수와 최대차수에만 의존하고 그 계수들과는 무관하며 주어진 수들에서 유한 단계로 계산할 수 있는 \emph{상계}를 제시함으로써 이를 해냈다. 원리상 이로써 제기한 문제는 완전히 해결된다. 다만 그 상계는 상당히 크다. 예를 들어 삼원 이차형식에서는 판별식, 곧 3차 불변식 하나만으로도 $x$를 포함하지 않는 모든 불변식의 기저가 되지만, Hilbert와 Hentzelt의 방법으로는 상계가 수백만까지 올라간다.

\textbf{4.} 일반선형군의 \emph{부분군}에 대한 불변식의 유한성 문제에서는 아직 부분적인 결과만 얻었다. 그 방법은 거의 전적으로 Study가 직교군에 대하여 사용한 절차, 곧 부분군의 불변식을 일반선형군의 연립불변식으로 환원하는 데 바탕을 둔다. Weitzenböck은 운동불변식과 아핀불변식에 대하여, Deruyts는 반불변식과 평행이동불변식에 대하여 이를 수행하였다.\footnote{문헌은 불변식론에 관한 Weitzenböck의 백과사전 논문 III E 1을 참조하라.} 이 방법이 어디까지 미치는지는 아직 결정되지 않았다. 2절 끝에서 언급한 Fischer의 관찰도 여러 부분군의 유한성 문제를 해결하며, 특히 직교군에 대한 가장 간단한 증명을 준다. 그러나 반불변식의 예는 부분군에서는 유한성이 성립하더라도 아이디얼 기저에 관한 강화된 명제 3이 성립하지 않을 수 있음을 보여 준다. Fischer는 최근 이 점을 지적하였다.\footnote{라이프치히 강연 및 Math. Zeitschrift.}

여기서의 유한성 문제를 체론의 관점에서 정식화하면, Hilbert가 제기한 \emph{상대적으로 정수적인 함수}의 문제에 이른다. 즉 유리함수체에 속하는 모든 다항식으로 이루어진 정역은 언제나 유한한가라는 물음이다. 이 방향의 한 결과로, 유한군의 불변식에 \NFolio{23}{182}대해서는 초등적으로 증명할 수 있는 특별한 정기저를 직접 제시할 수 있다. 그것은 Galois 분해식의 계수계이다.\footnote{E.~Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen, Math. Ann. 77 (1916).}

\textbf{5.} 불변식의 유한성 정리를 \emph{정수성}에 관하여 강화할 수 있는가라는 문제도 일반적으로는 아직 해결되지 않았다. Hilbert가 보였듯이 모든 정수 계수 다항식의 영역에서도 아이디얼 기저 정리는 성립하고, 아이디얼 기저와 정기저 사이의 연관 2도 그대로 유지된다.\footnote{특히 이 연관에서, 내가 Math. Ann. 83 (1921)에서 전개한 일반 아이디얼론의 분해정리가 모든 유한 정역에 대하여 성립함이 따른다.} 그러나 필수적이지는 않은 강화된 형태 3에 대한 증명은 실패한다. \emph{이원 불변식}의 경우에는 \emph{정수 계수 유한성}을 증명할 수 있다.\footnote{E.~Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen, Göttinger Nachrichten 1919.} 이 증명은 이원형식에 대한 Mertens--Hilbert 유한성 증명을 정수성에 관하여 강화한 것으로, 정수 계수 아이디얼 기저 정리뿐 아니라 이원형식을 선형형식들로 분해하는 것도 사용한다. 따라서 더 많은 부정원으로 옮길 수는 없다. 반면 비슷한 토대 위에서 \emph{유한군의 불변식}에 대한 \emph{정수 계수 유한성}을 위에서 언급한 증명의 강화로 얻을 수 있다. 다만 여기서도 기저를 실제로 제시하지는 못하고 존재만을 증명한다.\footnote{주 11)에 인용한 논문의 §~4.} 이 문제에서도 함수체 이론과 일반 아이디얼론을 한층 더 발전시켜야만 목표에 이를 수 있을 것이다.

\textbf{6.} 이제 \emph{미분불변식}과, 서론에서 제기한 그것을 대수불변식론으로 환원하는 문제로 넘어가겠다.\par 여기서 바탕이 되는 군은 잘 알려져 있듯이 $x_i=x_i(y)$에 의하여 다음과 같이 정의된다. \srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .} (4)가 유도하는 변환으로 넘어가기 위해 임의의 함수 $f(x,d x)=g(y,d y)$를 바탕으로 삼을 수 있다. $\delta f,\delta^2f,\ldots$가 (4)에 대하여 불변이라고 요구하면, $f$를 $x$와 $d x$로 미분한 도함수들의 변환을 얻는다. 이를테면 $d x$에 관한 동차형식으로 제한하면 \[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\] 이고, $a'$는 $a$에 관하여 선형이며, $\frac{\partial a'}{\partial y}$는 $a$와 \NFolio{23}{183}$\frac{\partial a}{\partial x}$에 관하여 선형이고, 그 뒤도 마찬가지이다. \srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right),\ldots} 따라서 문제는 변환 (4)와 (5)에 대한 불변성이다. 이때 나타나는 모든 양 $
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$ 은 부정원으로 보아야 하므로 각 변환의 행렬식은 분명 영이 아니다. 형식적으로 완성된 이론을 특수한 함수에 적용할 때에야 비로소, 어떤 영역에서 변환이 유일하게 역변환될 수 있고 충분한 수의 미분몫이 존재하는 함수들로 제한해야 하는가라는 문제가 생긴다. 이는 대수적 경우 수치적 특수화에서 행렬식 $|s_{ik}|$가 영이 아니라고 가정해야 하는 것과 완전히 같다.

나타나는 모든 인수를 부정원으로 보는 이 관점에서 문제의 군은 보통의 대수적 방법으로 직접 다룰 수 없는 특수한 선형군이다. 이 군에서 $d x$의 변환과 $a'=A_0(a)$의 변환은 각각 (1)과 유도변환 (2)에 일치한다. 여기서 \emph{새 인수들을 도입}하여 변환 (4)와 (5)를 일반선형군 (1)과 그것이 \emph{유도하는 변환} (2)으로 일반적으로 \emph{환원}할 수 있는가라는 문제가 생긴다.

실제로 그렇게 할 수 있다. 고차 미분 $d^2x,\ d\delta x\ldots$는 $f(x,d x)$에 딸린 변분문제에서 생기는 Lagrange 도함수들과, 그것들을 다시 편극하여 얻는 결합들(Weyl과 Schouten의 용어로 접속)로 바꾸어야 한다. 이들은 모두 $d x$에 동변이므로 그 변환은 일반선형군 (1)로 주어진다. 한편 $\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$ 또는 더 일반적으로 동차라고 가정한 $f$를 $x$와 $d x$로 미분한 도함수들은 다음 형식들의 계수로 바꾸어야 한다. 즉 “고차 변분의 정규형”에서 위에 제시한 방법으로 $d^2x,\ d\delta x\ldots$를 소거하여 생기는 어떤 형식들과 그 “공변미분” \[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\] 의 계수들이다. $[\Omega_i^{(k)}]$는 (4)와 (5)에 대한 불변식이며 $d x$와 $\delta x$에만 의존하므로, 이 계수들은 대수적으로 유도된 변환 (2)을 따른다.\footnote{E.~Noether, Invarianten beliebiger Differentialausdrücke, Göttinger Nachrichten 1918.} 이 \emph{환원정리}에 \NFolio{23}{184}따라 미분불변식론은 대수불변식론에 종속된다.

$f(x,d x)$가 $d x$에 관한 $\alpha$차 동차형식이면 $[\Omega_i]$의 열은 $[\Omega_\alpha]$에서 끝난다. 이차형식의 경우 $[\Omega_2]$는 Riemann의 곡률형식과 같아지며, 여기서 제시한 구성과정은 Riemann이 라틴어 현상논문에서 제시한 바로 그 과정이다. Riemann의 교수자격취득 강연에 이어 Lipschitz도 이와 독립적으로 같은 과정을 전개하였다.\footnote{주 7)에 언급한 Weitzenböck의 백과사전 논문 제2부 28번에 실린 Riemann과 Lipschitz에 관한 나의 설명도 참조하라.} Christoffel과 Ricci가 이차 미분형식에 대하여 계산으로 증명한 환원정리는 한 점에서 나가는 극값곡선들을 직선으로 바꾸는 “Riemann 정규좌표”의 도입에 바탕을 둔다. 이 좌표에서는 $x$의 임의의 변환에 정규좌표의 선형변환이 대응하므로, 일반선형군으로 넘어갈 수 있다.

Weyl과 Schouten의 절차처럼 군을 정의할 때 변분문제가 아니라 하나의 \emph{접속}만을 바탕으로 삼는 경우에도 그러한 환원정리가 성립하는가라는 문제가 생긴다. 즉 Lagrange 도함수에 대응하여 고차 미분을 소거하는 식 $\psi_i(d\delta x,d x,\delta x)$를 세우고, 이차 미분형식과 비슷하게 그 자체로는 불필요한 조건, 곧 $\psi_i$가 $d x$에 관하여 선형이어야 한다는 조건을 덧붙이는 경우이다. 임의의 동차 $f(x,d x)$에서는 편극된 Lagrange 도함수가 $d x$에 관하여 일차 동차일 뿐이다. $\psi$가 $d x$에 동변이어야 한다고 요구하면 그 계수들의 변환이 유도되고, 따라서 (5)와 비슷하게 군이 정해진다. Weitzenböck은 Weyl의 경우 가장 낮은 차수의 불변식들에 대하여 환원정리를 계산으로 확인했지만, 일반적인 접근법은 아직 없다.\footnote{이에 관해서는 Weyl, Raum, Zeit, Materie; Schouten, Math. Zeitschr. 13 (1922); Weitzenböck, Sitzungsber. d. Wiener Akademie, 1920 및 1921을 참조하라.}

\begin{center}
(1922년 10월 26일 접수.)
\end{center}
\endgroup

\PaperStart{24}{1923}{소거론과 일반 아이디얼론}\NFolio{24}{229}
\setcounter{footnote}{0}

\relax
\begin{center}
Math. Ann. 90 (1923), 229--261쪽\\[0.9em]
{\Large\bfseries 소거론과 일반 아이디얼론}\\[1.0em]
지은이\\[0.45em]
에미 뇌터 (괴팅겐)\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

이하에서는 소거론---내가 Hentzelt의 서술에 준 산술적 형태\footnote{Hentzelt, Kurt: Zur Theorie der Polynomideale und Resultanten. E.~Noether 편. Math. Ann. 88 (1922), 53--79쪽. 이하 H.-N.으로 인용한다.}로서, 다항식영역에서의 아이디얼론이라 부를 수 있는 것---을 일반 아이디얼론\footnote{Noether, E.: Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), 24--66쪽. 이하 Idealtheorie로 인용한다.} 안에 배치하고, 동시에 영점에 관한 부분을 새로 정초하는 일을 다룬다. 두 이론의 기본개념은 체론의 기본개념\footnote{Steinitz, E.: Algebraische Theorie der Körper, J. f. M. 137 (1910), 167--309쪽. 이하 Steinitz로 인용한다.}과 마찬가지로 §~1에 짧게 모아 두었으므로, 여기서는 이를 참조할 수 있다.

이 배치와 새로운 정초는 네 문제를 중심으로 한다. 차원개념의 산술적 정식화, 영점이론, 노름과 기본인자의 분해정리와 일반 아이디얼론의 분해정리 사이의 관계, 그리고 노름과 기본인자형에 의한 소아이디얼과 \protect\Example{81}으뜸아이디얼의 특징짓기가 그것이다.

\emph{차원개념}의 산술적 정식화(§~4)는 소아이디얼의 사슬로 주어진다. 이는 곡면 위에 곡선이 있고 곡선 위에 점이 있다는 사실의 산술적 등가물이다. 소거론의 매개변수 정의와 일치함이 증명되는 이 산술적 정식화는 조금만 고치면 임의의 환영역으로 옮길 수 있다. 나머지 문제들의 어떤 부분들을 함께 옮기면 거기서 아이디얼의 구조를 정확히 통찰할 수 있으며, 이는 다른 곳에서 보이겠다.

H.-N.에서는 통상적인 방식대로 주어진 아이디얼의 \emph{영점} 문제를 연속소거로 돌아가 직접 \NFolio{24}{230}다룬다. 이 때문에 검산의 성격을 완전히 피하지는 못한다. 이와 대조되는 것은 한 변수의 다항식에 늘 쓰는 방법이다. 주어진 다항식을 소함수들의 거듭제곱(으뜸함수)들의 곱으로 나타내고, 각각의 소함수에 대하여 영점체를 잉여류체와 동형인 체로서 구성한다. 소함수의 차수는 이 체의 차수를 주고, 그 영점이 소함수의 영점과 일치하는 으뜸함수의 차수는 이 으뜸함수에 따른 잉여류환의 차수를 준다. 각 소함수에 관하여 Galois 체로 넘어가면 일차인수분해를 얻는다. 이로써 원래 다항식의 영점, 일차인수분해, 중복도 문제가 해결된다. 이와 완전히 나란하게 여기서는(§~3) 한 소아이디얼에 따른 잉여류계를 몫을 만들어 잉여류체로 확대하고, 그와 동형인 영점체를 구성한다. 이 영점체는 $x_{i+1},\ldots,x_n$ 같은 부정원들을 첨가하여 생성한 부분체를 포함한다. 노름의 차수는 이 부분체에 관한 차수를 주며, 동시에 Galois 체로 넘어가면 기본인자형과 따라서 노름의 일차인수분해를 얻는다. 한편 이에 속하는 으뜸아이디얼의 영점들은 이와 같다. 노름이 소아이디얼의 기본인자형의 한 거듭제곱이 되므로(§~2) 분해도 함께 주어진다. 노름의 차수는 으뜸아이디얼에 따른 잉여류환이 부정원들에서 유도된 부분체에 관하여 갖는 차수를 준다.

이에 따라 임의의 아이디얼의 영점 문제는 \emph{노름과 기본인자의 분해정리와 일반 아이디얼론의 분해정리 사이의 관계}(§~5)로 환원된다. 아이디얼의 영점들이 그 개별 연관 소아이디얼들의 영점들로 이루어진다는 사실에는 노름을 극대 으뜸인자들로 분해하는 것이 대응한다. 이 인자들은 각 연관 소아이디얼의 기본인자형의 거듭제곱과 같다.\footnote{소거론과 일반 아이디얼론의 이 평행성은 Kronecker의 소거론에서는 성립하지 않는다. H.-N., 주 4)를 보라.} 이로써 노름의 일차인수분해가 일반적으로 이루어진다. H.-N.에서는 중복도를 기초아이디얼들과 그 성분들로 해석한다. 노름의 한 극대 으뜸인자의 차수는 $x_{i+1},\ldots,x_n$을 첨가했을 때 $(i-1)$단계 기초아이디얼을 $i$단계 기초아이디얼의 한 성분으로 나눈 선형독립 잉여류들의 수와 같다. 이제 $(i-1)$단계 \NFolio{24}{231}기초아이디얼은 $(n-i)$차원보다 높은 모든 소아이디얼들에 의해 유일하게 정의되는 분해의 고립성분과 같음이 증명된다. $i$단계 기초아이디얼의 한 성분은 노름의 인자에 대응하는 소아이디얼과 더 높은 차원의 모든 소아이디얼들에 의해 정의되는 분해의 고립성분과 같다. 그리고 대응하는 노름인자의 차수는 $x_{i+1},\ldots,x_n$을 첨가했을 때, 이 성분의 잉여류들 가운데 $(i-1)$단계 기초아이디얼의 류들만으로 이루어진 부분환의 차수와 같다.

\emph{소아이디얼과 진으뜸아이디얼의 특징짓기}(§~6)는 잉여류체를 고찰하면 직접 따라온다. 원래 계수영역이 완전체이면 소아이디얼에는 노름과 기본인자형으로 소함수들이, 진으뜸아이디얼에는 진으뜸함수들이 대응하며, 역도 성립한다. 계수영역이 비완전체이면 필요조건 또는 충분조건만 줄 수 있다. 예들이 보여 주듯 한 소아이디얼의 노름이 진으뜸함수가 될 수도 있고, 한 진으뜸아이디얼의 기본인자형이 소함수가 될 수도 있다. 더 정확히 말하면 표수 $p$에서 소아이디얼의 노름은 그 기본인자형의 $p^g$제곱($g\geqq0$)이 된다. 반면 기본인자형이 소함수인 진으뜸아이디얼의 노름은 임의의 거듭제곱이 될 수 있으며, 이 역시 예들이 보여 준다. 끝으로 \emph{절대소아이디얼}(§~7), 곧 계수영역을 대수적으로 닫힌 체로 확대해도 소아이디얼로 남는 아이디얼들을 고찰한다. 한 유한 대수적 수체의 계수를 갖는 절대소아이디얼의 경우, 위 특징짓기에서 A.~Ostrowski가 절대소함수에 대하여 처음 세운 정리가 옮겨진다. 많아야 유한개의 예외를 제외하면 수체의 모든 소아이디얼을 법으로 해도 소아이디얼이라는 성질이 유지된다.

이 마지막 문제와 대수적 수체의 아이디얼론 사이의 유사성도 지적해 두자. 그러한 아이디얼의 기본인자형으로는 그 아이디얼로 나누어지는 가장 작은 유리정수를 보아야 한다(주 $^{10)}$). 따라서 이는 소아이디얼에 대해서는 언제나 소수가 되며, 역으로 한 아이디얼은 그 노름이 소수이기만 하면 소아이디얼이 된다. 증명도 완전히 평행하게 진행된다. 그러므로 위에서 든 예들은, 비완전체에서는 고차 소아이디얼과 분기아이디얼의 유사물이 나타나지만 완전체에서는 1차 소아이디얼만 있고 분기아이디얼은 없음을 보여 준다.

\subsection*{§~1. 소거론, 일반 아이디얼론, 체론의 기본개념}

1. \emph{영역.} $\bar{\mathfrak{J}}$를, \NFolio{24}{232}추상적으로 정의된 체 $\mathsf{P}$의 원소를 계수로 하는 $y_1,\ldots,y_n$의 모든 다항식의 정역이라 하자. $y$들에 부정원 $u_{\mu\nu}$를 계수로 갖는 변환을 가한다.\footnote{§~3 등을 고려하여 이 변환은 H.-N.의 것보다 조금 더 일반적이며, 따라서 그곳의 모든 결과는 더욱 그대로 유지된다.} \srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n} 그 역변환은 \srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,} 이다. 그리고 $u_{\mu\nu}$들을, 또는---서로 유리적으로 나타낼 수 있으므로 이와 같은 뜻인데---$t_{\mu\nu}$들을 $\mathsf{P}$에 첨가하여 계수영역 $\mathsf{P}(u)=\mathsf{P}(t)$이 생기게 한다. $\mathfrak{J}$는 $\mathsf{P}(u)$의 원소를 계수로 하는 $x_1,\ldots,x_n$의 모든 다항식의 정역을 나타낸다고 하자. 영역 $\mathfrak{J}$와 $\bar{\mathfrak{J}}$가 소거론의 바탕이며, $\mathfrak{J}$의 아이디얼 $\fraka,\frakb,\ldots$와 $\bar{\mathfrak{J}}$의 아이디얼 $\bar{\fraka},\bar{\frakb},\ldots$를 고찰한다. 이때 임의의 환에서 아이디얼은 통상적으로 $\alpha$와 $\beta$와 함께 $\alpha-\beta$도, $\alpha$와 함께 $\lambda\alpha$도 포함하는 것으로 정의한다. 여기서 $\lambda$는 임의의 환원소를 뜻한다. $\frako$는 언제나 모든 원소로 이루어진 단위아이디얼을 뜻한다.

2. \emph{변환된 아이디얼.} $\mathfrak{J}$의 아이디얼 $\frakm$이, $u_{\mu\nu}$ 또는 $t_{\mu\nu}$를 첨가했을 때 $\bar{\mathfrak{J}}$의 한 아이디얼 $\barfrakm$에서 (1)에 의하여 생기면 이를 변환된 아이디얼이라 한다. 따라서 $\bar f(y)$ 또는 $\bar g(y)$가 $\barfrakm$의 모든 다항식을 두루 돌 때 $\frakm$은 모든 선형결합 \[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\] 또는 \[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\] 로 이루어진다. 여기에는 특히 모든 $f_\lambda(x)=\bar f_\lambda(y)$이, 또는 결국 같은 말이지만 모든 $g_\lambda(x)=\bar g_\lambda(y)$가 들어 있다. $f(x)$와 $g(x)$는 각각 $\mathsf{P}(u)=\mathsf{P}(t)$의 양을 제외하고만 정해지므로, 일반성을 잃지 않고 $U_\lambda,T_\lambda$를 각각 $u$와 $t$의 거듭제곱곱이라고 가정할 수 있다. $U,T$를 임의의 다른 거듭제곱곱으로 바꾸면, 따라서 특히 (1)의 열들 또는 (1')의 행들을 맞바꾸면, $f(x),g(x)$는 다시 $\frakm$의 다항식으로 넘어간다. 그러므로 $\frakm$은 임의의 한 다항식과 함께, $u$ 또는 $t$에 의존하는 \NFolio{24}{233}계수들에서 대응하는 맞바꿈을 하기만 하면, 그로부터 $x$들을 맞바꾸어 생기는 모든 다항식도 포함한다. 이하에 나오는 모든 아이디얼은---반대임을 명시하지 않는 한---변환된 것이라고 가정한다. 변환되지 않은 아이디얼은 (1)을 $x_i=v_{i1}z_1+\cdots+v_{in}z_n$과 합성함으로써, $\mathsf{P}(u,v)$의 원소를 계수로 하는 $z$의 다항식영역의 변환된 아이디얼로 넘어간다. 반면 변환된 아이디얼에서는 이 합성이 단지 $u_{\mu\nu}$를 $u,v$의 쌍선형 결합들로 바꾸는 것에 지나지 않는다.

3. \emph{표기.} $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$는 시종일관 $\mathfrak{J}$의 다항식 가운데 $x_1,\ldots,x_{i-1}$을 포함하지 않는 것들을 뜻한다.

4. \emph{기초아이디얼.} 각 아이디얼 $\frakm$에는 다음 규정에 의하여 $n$개의 기초아이디얼 $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$이 대응한다. $(i-1)$단계 기초아이디얼 $\frakg_{i-1}$은, $b^{(i)}G(x)\equiv0(\frakm)$이 되도록 하는---일반적으로 $G(x)$에 따라 변하는---다항식 $b^{(i)}\ne 0$이 존재하는 모든 다항식 $G(x)$을, 그리고 그러한 다항식만을 포함한다. 아이디얼 기저의 존재로부터, 모든 $G(x)$에 대하여 고정된 $B^{(i)}$가 적어도 하나 존재함도 따라오며, 따라서 {\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 \tag{2}
\end{equation}} 이 된다. 변환된 아이디얼의 기초아이디얼은 그 자체가 변환된 아이디얼이 된다(H.-N. 정리 VI). $i$단계 기초아이디얼 $\frakg_i$는, $x_{i+1},\ldots,x_n$을 $\mathsf{P}(u)$에 첨가했을 때 $\frakm$이 넘어가는 아이디얼로도 정의된다. 다만 이때---그래도 일반성을 잃지 않는데---$x_{i+1},\ldots,x_n$에 대하여 정수적인 다항식들로 제한한다. $\frakg_0$은 언제나 단위아이디얼 $\frako$와 같아진다.

5. \emph{아이디얼의 가군표현, 기본인자와 개별노름.} 각 다항식 $f(x)$을, 다항식 $a^{(i)}$를 계수로 하는 $x_1,\ldots,x_{i-1}$의 거듭제곱곱 $\xi$에 관한 선형형식으로 보면, 아이디얼 $\frakm$은 $a^{(i)}$들의 영역에 관한 선형형식들의 가군 $\frakM_{i-1}$으로 넘어간다. 곧 $\frakM_{i-1}$은 임의의 두 선형형식과 함께 그 차도, 한 선형형식 $l(\xi)$와 함께 임의의 $a^{(i)}$에 대한 $a^{(i)}l(\xi)$도 포함한다. 그러한 가군 $\frakM$의 기초가군이란 $b^{(i)}g(\xi)\equiv0(\frakM)$, $b^{(i)}\ne0$이 되는 선형형식 $g(\xi)$들의 전체를 말한다. 따라서 가군표현에서 기초아이디얼 $\frakg_{i-1}$은 $\frakM_{i-1}$의 기초가군 $\frakG_{i-1}$으로 넘어간다. $\frakM_{i-1}$과 $\frakG_{i-1}$은 무한히 많은 부정원 $\xi$에 의존하지만, 각각의 선형형식에는 이 부정원들 가운데 유한개만 나타난다. $\frakM_{i-1}$은 $x_{i+1},\ldots,x_n$을 $\mathsf{P}(u)$에 첨가했을 때 \emph{단위원과 다른 기본인자를 유한개만} 갖는다는 특징적인 성질을 가진다. 곧 $\frakG_{i-1}$과 $\frakM_{i-1}$은 이 첨가 아래---$\zeta$를, $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$에 \NFolio{24}{234}매번 이 부정원들 가운데 유한개만 나타나도록 하는, $x_i$에 대하여 정수적인 가역 선형변환으로 $\xi$들과 연결된 새 부정원이라 할 때---다음 기저표현을 갖는다. {\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}} 여기서 각 $E_\mu^{(i)}$는 그 앞의 것을 나눈다(H.-N. (24)와 (28)).

\emph{최고 기본인자} $E^{(i)}$는 (2)에 나타나는 모든 $B^{(i)}$의---다항식의 뜻에서의---최대공약수로도 정의된다. 이는 $x_{i+1},\ldots,x_n$에 대하여 정수적이고 원시적이라고 가정할 수 있으며, 그러면 $x_i$에 관하여 정칙이 된다. 곧 $x$들에 관한 차수가 $\lambda$일 때 $E^{(i)}$는 0 아닌 계수를 갖는 항 $x_i^\lambda$를 포함한다.

(3)에 나타나는 모든 기본인자의 곱 $R^{(i)}$을 $\frakM_{i-1}$에 따른 $\frakG_{i-1}$의 노름, 또는 아이디얼 $\frakm$의 \emph{개별노름}이라 한다. $x_{i+1},\ldots,x_n$을 첨가하면 $\frakm$이 $\frakg_i$로 넘어간다는 점을 고려하여 기호로 쓰면 \begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*} (3)이 보여 주듯이, $x_{i+1},\ldots,x_n$을 첨가하면 $R^{(i)}$은 $\frakG_{i-1}$에서 $\frakM_{i-1}$로 가는 이행치환의 행렬식과 같아지고, $R^{(i)}$의 차수는 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$에 관하여 선형독립인, $\frakM_{i-1}$에 따른 $\frakG_{i-1}$의 잉여류들, 따라서 $\frakg_i$에 따른 $\frakg_{i-1}$의 잉여류들의 수를 준다. $R^{(i)}$은 $x_{i+1},\ldots,x_n$에 대하여 정수적이고 원시적이라고 가정할 수 있으며, 그러면 $x_i$에 관하여 정칙이 된다. $R^{(i)}$은, $\frakM^*_{i-1}$의 기초가군을 $\frakG^*_{i-1}$이라 할 때 잉여류계 $\frakG^*_{i-1}\mid\frakM^*_{i-1}$이 $\frakG_{i-1}\mid\frakM_{i-1}$과 동형이 된다는 성질을 갖고 언제나 존재하는, 랭크 $\varrho$의 임의의 가군 $\frakM^*_{i-1}$의 모든 $\varrho$차 행렬식들의---다항식의 뜻에서의---최대공약수로 계산할 수 있다(H.-N. 정리 VII과 §~5).

6. \emph{아이디얼의 기본인자형과 노름(종결식형).} 모든 최고 기본인자의 곱 $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$을 $\frakm$의 \emph{기본인자형}이라 하고, 모든 개별노름의 곱 $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$을 그 \emph{노름}(종결식형)\footnote{H.-N.에서는 종결식형이라는 명칭만 쓴다. 노름이라는 명칭은 산술적 성질에 대응한다.}이라 한다. 기본인자형과 노름은 아이디얼로 나누어지고, 노름은 기본인자형으로, 기본인자형의 한 거듭제곱은 노름으로 나누어진다. 더 일반적으로 {\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm)\quad\text{따라서}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{(H.-N. 정리 VIII),} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}} 이 성립하며, 나아가 $\frakm$이 $\frakn$으로 나누어지고 노름 $R_\frakm$과 $R_\frakn$이 일치하면 \emph{아이디얼 $\frakm$과 $\frakn$도 일치한다}(H.-N. 정리 IX). $\frakm$의 한 약수에 대하여 $R^{(1)},R^{(2)},\ldots$가 일치하면 기초아이디얼 $\frakg_1,\frakg_2,\ldots$도 일치하고 \NFolio{24}{235}언제나 $\frakg_0=\frako$임에 주의하면, 완전히 이에 대응하여 다음을 얻는다. $\frakn$이 $\frakm$의 \emph{진약수}이면, $\frakn$의 개별노름 가운데 $\frakm$의 대응하는 개별노름과 처음으로 다른 것은 \emph{진약수}가 된다.\footnote{반면 $R_\frakn$의 뒤쪽 인자들은 $R_\frakm$의 대응 인자들의 배수가 될 수 있다. 예컨대 $\frakm$이 소아이디얼이고 $\frakn$이 단위아이디얼이 아닐 때에는 언제나 그렇다.} \emph{$\frakm$이 다항식 $G^{(i)}\ne0$를 포함하면}, 정의에 따라 $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$은 \emph{단위아이디얼}과 같아진다. 따라서 선형독립인 잉여류들의 수를 정한다는, 5에서 말한 개별노름의 성질에 따라 $R^{(1)},\ldots,R^{(i-1)}$은 \emph{단위원}과 같아지고, 그러므로 $E^{(1)},\ldots,E^{(i-1)}$도 \emph{단위원}과 같아진다.

7. \emph{개별노름과 기본인자의 분해, 기초아이디얼의 성분들.} $\mathsf{P}(u)$에 관하여 기약인 다항식을 소함수라 하고, 소함수의 거듭제곱을 으뜸함수라 한다. 진으뜸함수란 동시에 소함수가 아닌 으뜸함수, 따라서 1제곱보다 높은 거듭제곱인 것을 말한다. 한 다항식의 극대 으뜸인자들로의 분해란 각 인자가 으뜸함수이지만 임의의 두 인자의 곱은 더 이상 으뜸이 아닌 분해이다.\footnote{소함수와 으뜸함수의 정의는 11과 정확히 나란히 아이디얼이라는 말만 다항식으로 바꾸어도 된다. 극대 으뜸인자들은 12의 분해에서 극대 으뜸성분들에 대응한다.} 개별노름 $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$을 극대 으뜸인자 $Q_\lambda^{(i)}$들로 분해하는 데에는 $\frakg_i$를 최소공배수 $
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha]
$ 로 나타내는 것이 대응하며, $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$이다. 이때 $\frakr_\lambda$는 $\frakg_{i-1}$을 $(i-1)$단계 기초아이디얼로 가지며 그 $i$단계 기초아이디얼과 일치한다. $\frakr_\lambda$들을 \emph{기초아이디얼의 성분들}이라 한다. $\frakr_\lambda$의 최고 기본인자는 $Q_\lambda^{(i)}$와 $E^{(i)}$의 다항식 의미의 최대공약수, 따라서 $E^{(i)}$의 한 극대 으뜸인자와 같다. $\frakr_\lambda$들은 위에서 말한 기초아이디얼들에 관한 거동과, 개별노름 또는 최고 기본인자가 각각 $R^{(i)}$ 또는 $E^{(i)}$의 극대 으뜸인자가 되어야 한다는 요구에 의해 유일하게 결정된다(H.-N. 정리 X).

8. \emph{차원개념.} 아이디얼 $\frakm$에는, $R^{(i)}$이 단위원과 다른 첫 개별노름일 때---또는 6에 따라 이와 같은 뜻인데, $\frakg_i$가 단위아이디얼과 다른 첫 기초아이디얼일 때---최고차원 $n-i$를 부여한다. 단위아이디얼 $\frako$에는 차원 $-1$을 부여한다. 단위원과 다른 개별노름 $R^{(i)}$이 \NFolio{24}{236}\emph{하나}만 있으면, 따라서 $\frakg_i=\frakg_{i+1}=\cdots=\frakm$이 되면, 최고차원을 $\frakm$의 차원이라고도 한다. $\frakm$이 다항식 $G^{(i)}\ne0$을 포함하면, 6의 끝에 있는 주의가 보여 주듯이 그 최고차원은 많아야 $n-i$이다. $\frakm$의 최고차원이 $n-i$이고 $\frakn$이 $\frakm$의 약수이면, 따라서 $\frakn$의 최고차원은 많아야 $n-i$이다.

9. \emph{노름(종결식형)과 영점.} 아이디얼 $\frakm$의 영점이란, $\mathsf{P}(u;x_{i+1},\ldots,x_n)$의 적당한 대수적 확대체에 속하는 $x_1,\ldots,x_i$의 모든 값의 계($i=1,2,\ldots,n$) 가운데, $x_{i+1},\ldots,x_n$을 계수영역에 첨가했을 때 $\frakm$의 모든 다항식이 0이 되는 것을 말한다. 이 첨가 아래 노름(종결식형)의 각 인자 $R^{(i)}$에는 $R^{(i)}$의 차수가 가리키는 만큼의 $\frakm$의 영점이 대응하고, $R^{(i)}$은 $u_{\mu\nu}$와 그 밖의 부정원 $v$의 쌍선형 결합 $w_{\mu\nu}$로 쓰면 다음 명시적 분해를 갖는다. \begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\}^{\lambda_\nu}, \notag
\end{equation} 여기서 $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$는 서로 짝을 이루는 영점들의 한 계를 뜻한다(H.-N. 정리 XIII. §~3에서 새로운 증명을 준다). 따라서 최고차원 $n-i$인 아이디얼의 영점들 가운데에는 $(n-i)$개의 매개변수에 의존하는 것은 있지만, 그보다 많은 매개변수에 의존하는 것은 없다. 이로써 8에서 준 차원개념이 통상적인 정식화와 일치함을 보였다.

10. \emph{일반 아이디얼론의 환영역.} 바탕으로 삼는 영역은 \emph{유한사슬 정리}가 성립하는 가환환이라 하자. 곧 각 $\fraka_\lambda$가 바로 앞의 것의 진약수---아이디얼의 뜻에서의 약수---인 아이디얼들의 모든 사슬 $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$은 유한 단계에서 멈춘다. 이 요구는 모든 아이디얼이 아이디얼 기저를 갖는다는 다른 요구와 동등하고(Idealtheorie, 정리 I), 따라서 특히 다항식영역에 대하여 충족된다. 이어지는 11, 12, 13에서는 이 일반적인 환영역을 바탕으로 삼는다.

11. \emph{소아이디얼과 으뜸아이디얼.} 아이디얼 $\frakp$는, 한 곱이 $\frakp$로 나누어짐에서 적어도 한 인자가 나누어짐이 따라올 때 소아이디얼이라 한다. $\frakq$는, 한 곱이 $\frakq$로 나누어짐에서 한 인자가 나누어짐 또는 각 인자의 한 거듭제곱이 나누어짐이 따라올 때 으뜸아이디얼---또는 으뜸---이라 한다. 기호로 쓰면 \[
 \fraka\not\equiv0(\frakp),\quad \frakb\not\equiv0(\frakp)\quad\hbox{이면}\quad \fraka\frakb\not\equiv0(\frakp);
\] \[
 \fraka\not\equiv0(\frakq),\quad \frakb^\varkappa\not\equiv0(\frakq)\ \hbox{(모든 거듭제곱 }\varkappa\hbox{에 대하여)}\quad\hbox{이면}\quad \fraka\frakb\not\equiv0(\frakq).
\] 각 으뜸아이디얼 $\frakq$에는 단 하나의 연관 소아이디얼 $\frakp$가 있어서, 이는 $\frakq$의 약수이고 그 한 거듭제곱은 $\frakq$로 나누어진다. 곧 $\frakq\equiv0(\frakp)$, $\frakp^\rho\equiv0(\frakq)$이다. 이때 $\frakp$는 한 거듭제곱이 $\frakq$로 나누어지는 모든 환원소로 이루어진다. 정의가 보여 주듯이 모든 소아이디얼은 동시에 으뜸아이디얼이다. 진으뜸아이디얼이란 동시에 소아이디얼이 아닌 것, 따라서 $\rho>1$이 되는 것을 말한다.

12. \emph{분해정리.} 아이디얼을 \NFolio{24}{237}최소공배수로 나타낸 표현 $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$은, 어느 $\frakq$도 나머지의 최소공배수---그 보충부분---를 나누지 않을 때 최단표현이라 한다. 또 각 $\frakq$가 으뜸이지만 임의의 두 $\frakq$의 최소공배수가 으뜸이 아닐 때, 극대 으뜸성분들에 의한 최단표현이라 한다. 모든 아이디얼은 \emph{유한개의 극대 으뜸성분}에 의한 최단표현을 갖는다. 그러한 서로 다른 두 표현에서 \emph{성분들의 수가}, 그리고 모두 서로 \emph{다른} \emph{연관 소아이디얼들}은 \emph{일치한다}. 이렇게 유일하게 정해지는 소아이디얼들을 그 아이디얼의 소아이디얼 또는 연관 소아이디얼이라 하겠다(Idealtheorie, 정리 IX).

13. \emph{분해의 고립성분.} 아이디얼 $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$는, $\frakq_{i_\lambda}$들이 $\fraka$의 극대 으뜸성분들에 의한 적어도 하나의 최단표현에 나타나고 그 연관 소아이디얼 가운데 어느 것도 $\fraka$의 나머지 소아이디얼 가운데 하나를 나누지 않는다는 조건을 만족할 때, $\fraka$의 분해의 고립성분이라 한다. 분해의 \emph{고립성분들}은 \emph{그 소아이디얼들에 의하여 유일하게 정해진다}. 따라서 특히 고립된 극대 으뜸성분들은 유일하게 정해진다(Idealtheorie, 정리 XIII).

14. \emph{표수, 완전체와 비완전체, 제1종 확대.} 체 $\Omega$은, $\Omega$에 포함되고 단위원에서 유도되는 소체가 유리수체의 유형이면 표수 0이라 하고, 이 소체가 소수 $p$에 따른 잉여류계의 유형이면 표수 $p$이라 한다. 체 $\Omega$는, $\Omega$의 원소를 계수로 하는 모든 소함수가 적당한 확대체에서 서로 다른 일차인자들로 분해되면 완전체라 하고, 그 반대의 경우에는 비완전체라 한다. 표수 0인 모든 체는 완전체이다. 그런데 표수 $p$인 체가 완전체인 것은 각 원소와 함께 그 $p$제곱근도 포함할 때 그리고 그때에만이다. 비완전체에서의 소함수는 $x^{p^f}$의 $r$차 다항함수이고, 적당한 확대체에서 서로 다른 $r$개 일차인자의 $p^f$제곱들로 분해된다. $f$를 지수라 한다. 소함수는 적당한 확대체에서 서로 다른 일차인자들로 \NFolio{24}{238}분해되면, 곧 지수 $f$가 0이 되면 제1종이라 한다. 확대는 모든 원소가 제1종, 곧 제1종 소함수의 영점이면 제1종이라 한다. 제1종 원소 하나를 첨가하여 생기는 모든 확대는 제1종이다. 완전체에는 제1종 확대만 있다(Steinitz, §~11과 §~13).

15. \emph{유한확대의 축약차수와 지수.} $\mathfrak{L}$가 비완전체 $\Omega$의 유한확대이면, $\mathfrak{L}$ 안에는 $\Omega$에 관하여 제1종이고 $\mathfrak{L}$의 모든 제1종 원소, 그리고 오직 그 원소들만으로 이루어진 차수 $r$의 부분체 $\mathfrak{L}_0$가 있다. $\mathfrak{L}$의 모든 원소의 $p^f$제곱은 $\mathfrak{L}_0$에 속하고, 정확히 차수 $rp^f$인 원소들도 $\mathfrak{L}$ 안에 있다. $r$을 축약차수, $f$를 이 유한확대의 지수라 한다(Steinitz, §~14, 1과 §~14, 5).

\subsection*{§~2. 소아이디얼과 으뜸아이디얼의 기본인자형과 노름. 소아이디얼의 약수}

이제부터는 시종일관 §~1, 1에서 정의한 다항식영역을 다룬다. 먼저 소아이디얼과 으뜸아이디얼도 변환된 아이디얼로 제한하여 다룰 수 있음을 보여야 한다.

\emph{보조정리 I.} \emph{$\bar{\mathfrak{J}}$의 소아이디얼 $\bar{\frakp}$의 변환된 아이디얼 $\frakp$는 소아이디얼이 되고, $\bar{\mathfrak{J}}$의 으뜸아이디얼 $\bar{\frakq}$의 변환된 아이디얼 $\frakq$는 으뜸아이디얼이 된다. 달리 말하면, 소아이디얼 또는 으뜸아이디얼이라는 성질은 $u_{\mu\nu}$를 $\mathsf{P}$에 첨가해도 유지된다.}

실제로 $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$라고 가정하자. 여기서 $\fraka$와 $\frakb$는 반드시 변환된 아이디얼일 필요는 없다. 이를테면 $a(x)\not\equiv0(\frakp)$, $b(x)\not\equiv0(\frakp)$이라 하자. 여기서 $a(x)$와 $b(x)$는 $\fraka$와 $\frakb$의 다항식을 뜻한다. (1)을 (1')에 따라 역변환하면---일반성을 잃지 않고 $T$를 $t_{\mu\nu}$의 거듭제곱곱으로 이해하여---\[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\] 이 나오며, 적어도 하나의 $\bar a_j(y)$와 하나의 $\bar b_j(y)$는 $\bar{\frakp}$로 나누어지지 않아야 한다. 이를테면 $\bar a_r(y)\not\equiv0(\bar{\frakp})$, $\bar b_s(y)\not\equiv0(\bar{\frakp})$를 $T$들을 어떤 사전식 순서로 배열했을 때의 각각의 최고항이라 하자. 그러면 $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$도 성립하고, 따라서 $a(x)b(x)\not\equiv0(\frakp)$, 그러므로 $\fraka\frakb\not\equiv0(\frakp)$이 되어, $\frakp$가 소아이디얼임이 증명되었다. 이 증명은 분명히, 소아이디얼에 따른 잉여류계가 영인자 없는 환을 이룬다는 사실, 그리고 이 성질이 부정원을 첨가해도 유지된다는 사실에 근거한다.

이에 대응하여 $\fraka\not\equiv0(\frakq)$, 그리고 모든 거듭제곱 $\varkappa$에 대하여 $\frakb^\varkappa\not\equiv0(\frakq)$라고 \NFolio{24}{239}하자. 아이디얼 기저가 존재하므로 $\fraka$의 어떤 $a(x)$와 $\frakb$의 어떤 $b(x)$를 $a(x)\not\equiv0(\frakq)$, 그리고 모든 거듭제곱 $\varkappa$에 대하여 $b(x)^\varkappa\not\equiv0(\frakq)$이도록 택할 수 있다. 그렇지 않다고 가정하면 $\frakb$의 어떤 거듭제곱이 $\frakq$로 나누어질 것이기 때문이다.

$a(x)b(x)=c(x)$라 두고, $\fraka^*,\frakb^*,\frakc^*$를 각각 $a(x),b(x),c(x)$의 계수 $\bar a_j(y),\bar b_j(y),\bar c_j(y)$에서 유도되는 아이디얼이라 하자. 모든 거듭제곱 $\varkappa$에 대하여 $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$이다. 그렇지 않으면 $b(x)^\varkappa$가 $\frakq$로 나누어지기 때문이다. $\fraka^*\not\equiv0(\bar{\frakq})$이므로 모든 거듭제곱 $\lambda$에 대하여 $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$이어야 한다. 그런데 Dedekind--Mertens 정리\footnote{H.-N., 63쪽과 주 13)을 보라.}에 따라 $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$이 되게 하는 지수 $h$가 존재한다. 따라서 $\frakc^*\not\equiv0(\bar{\frakq})$이어야 한다. 이는 $c(x)\not\equiv0(\frakq)$, 따라서 $\fraka\frakb\not\equiv0(\frakq)$을 준다. 이로써 $\frakq$가 으뜸임을 보였다.

한 아이디얼을 최소공배수로 나타낼 때에도, 다음에 따라 변환된 아이디얼로 제한할 수 있다.

\emph{보조정리 II.} \emph{$\bar{\mathfrak{J}}$에서 $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$라는 표현이 있으면 $\mathfrak{J}$에서 $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$라는 표현을 얻는다. 여기서 $\frakc_\lambda$들은 $\bar{\frakc}_\lambda$들을 변환하여 얻은 아이디얼들이다. 따라서 특히 극대 으뜸성분들에 의한 모든 최단표현(§~1, 12)에서도 이 성분들을 변환된 아이디얼들이라고 가정할 수 있다.}

$\frakm$의 모든 다항식 $f(x)$은 필요하면 $u_{\mu\nu}$의 적당한 거듭제곱을 곱한 뒤 $\sum U_i\bar f_i(y)$ 꼴이고, 각 $\bar f_i(y)$는 $\barfrakm$의 다항식으로서 가정상 모든 $\bar{\frakc}_\lambda$로 나누어지므로, $\frakm$은 $[\frakc_1,\ldots,\frakc_\alpha]$로 나누어진다. 역으로 $f(x)$가 각 $\frakc_\lambda$로 나누어지면 위 꼴이고, 따라서 $\frakm$으로 나누어진다. 그러므로 $\bar{\mathfrak{J}}$의 극대 으뜸성분들에 의한 분해에서 출발하면 $\mathfrak{J}$에서 분해 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$를 얻는다. 여기서 $\frakq$들은 보조정리 I에 따라 으뜸아이디얼들의 변환이므로 으뜸이다. 또 $\bar{\mathfrak{J}}$의 서로 다른 연관 소아이디얼 $\bar{\frakp}$들에는 $\mathfrak{J}$의 서로 다른 $\frakp$들이 대응하므로 이들은 극대 으뜸성분들이다.

이제 소아이디얼과 으뜸아이디얼을 기본인자형과 노름으로 처음 특징짓는다. 아직 소인 것과 으뜸인 것을 완전히 분리하지는 않는다. 대수적 수체의 아이디얼론과 정확히 나란히 다음이 성립한다.\footnote{대수적 수체의 아이디얼에서 최고 기본인자는 그 아이디얼로 나누어지는 가장 작은 유리정수라고 보아야 한다. 따라서 특히 소아이디얼의 경우에는 그 소아이디얼로 나누어지는 소수이고, 으뜸아이디얼(소아이디얼의 거듭제곱)의 경우에는 소수의 거듭제곱이다. 실제로 모든 아이디얼 $\fraka^*$는 동시에 체기저 $\omega_1,\ldots,\omega_n$의 원소들에 관한 선형형식들의 가군 $\mathfrak{A}^*$이고, $(\omega_1,\ldots,\omega_n)$은 $\mathfrak{A}^*$의 기초가군이다. 따라서 $\fraka^*$로 나누어지는 가장 작은 유리정수가 가군 $\mathfrak{A}^*$의 최고 기본인자이고, $\fraka^*$의 노름은 $\mathfrak{A}^*$의 모든 기본인자의 곱이다.}

\NFolio{24}{240}\emph{정리 I.} \emph{한 소아이디얼의 기본인자형은 소함수이고, 그 노름은 이 소함수의 한 거듭제곱이다. 으뜸아이디얼의 경우 기본인자형과 노름은 으뜸함수이고, 더 정확히는 같은 소함수의 거듭제곱들이다. 이 소함수 자체는 연관 소아이디얼의 기본인자형이다. 소아이디얼과 으뜸아이디얼에서는 최고차원이 곧 차원이고, 으뜸아이디얼과 그 연관 소아이디얼의 차원은 일치한다.}

정리 I은 단위아이디얼에 대해서는 분명히 성립한다. 그 기본인자형과 노름이 단위원과 같아지기 때문이다. 이제 소아이디얼 $\frakp$의 최고차원이 $(n-i)$라 하자. (4), §~1, 6에 따라 \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp);\quad\hbox{그러나}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\] 이 된다. 그렇지 않으면 §~1, 8에 따라 $\frakp$의 최고차원이 많아야 $n-i-1$가 될 것이기 때문이다. 따라서 $\frakg_i\equiv0(\frakp)$이 되고, $\frakp$는 그 $i$단계 기초아이디얼과, 그러므로 $\frakg_{i+1},\frakg_{i+2},\ldots$와도 동일하다. 그래서 $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$, $R^{(i+2)},\ldots$은 단위원과 같아지고, 따라서 $R^{(i+1)},R^{(i+2)},\ldots$의 약수인 $E^{(i+1)},E^{(i+2)},\ldots$도 그러하다. 그러므로 기본인자형은 $E^{(i)}$과 같아지며, 이것은 한 소함수 $P^{(i)}$와 같아야 한다. 실제로 §~1, 5에 따라, 그리고 $\frakg_{i-1}$이 단위아이디얼과 같아진다는 점을 고려하면, $E^{(i)}$은 $\frakp$로 나누어지는 모든 $B^{(i)}$의---다항식의 뜻에서의---최대공약수로 정의된다. 따라서 $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$에서는, $E^{(i)}$이 자기의 인자 $C_1^{(i)}$ 또는 $C_2^{(i)}$ 가운데 하나를 나누어야 한다는 것이 따라 나올 것이다. 그런데 $E^{(i)}$의 한 거듭제곱이 $R^{(i)}$으로 나누어지므로 $R^{(i)}$은 이 소함수 $P^{(i)}$의 한 거듭제곱---첫 거듭제곱일 수도 있다---과 같아진다. 동시에 $R^{(i)}$은 $\frakp$의 노름이 된다. 단위원과 다른 개별노름 $R^{(i)}$이 하나만 나타나므로, 끝으로 $\frakp$의 최고차원은 단순한 차원과 일치한다.

이에 대응하여 으뜸아이디얼 $\frakq$의 최고차원이 $n-i$라고 하자. 그러면 위와 같이 \[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq);\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\] 가 모든 거듭제곱 $\varkappa$에 대하여 성립한다. 따라서 위와 같이 $\frakq=\frakg_i$이고, 그 기본인자형은 $E^{(i)}$, 노름은 $R^{(i)}$이며, 최고차원은 곧 차원이다. 이 차원은 연관 소아이디얼의 차원과 같다. 실제로 $\frakp^\rho\equiv0(\frakq)$, $\frakq\equiv0(\frakp)$에서 \NFolio{24}{241}$\frakp$의 차원 $(n-i)$은 기껏해야 $\frakq$의 차원이고, $\frakq$의 차원은 기껏해야 $\frakp^\rho$의 차원임이 따른다. $P^{(i)}$이 $\frakp$의 기본인자형일 때 $(P^{(i)})^\rho\equiv0(\frakp^\rho)$이므로 마지막 최고차원은 기껏해야 $n-i$이다. 따라서 $n-i$은 $\frakp$와 $\frakq$의 차원이다. 더 나아가 $(P^{(i)})^\rho\equiv0(\frakq)$에서 $E^{(i)}$은 $\frakq$의 모든 $B^{(i)}$의 최대공약수로서 $P^{(i)}$의 한 거듭제곱이며, 첫 거듭제곱일 수도 있다. 따라서 $R^{(i)}$에도 같은 사실이 성립한다. 이로써 정리 I의 모든 부분을 증명하였다.

차원개념에 의한 소아이디얼의 특징짓기는 다음 정리가 준다.

\emph{정리 II.} \emph{소아이디얼은 같은 최고차원을 갖는 진약수를 갖지 않는다. 역으로 그러한 진약수를 갖지 않는 모든 아이디얼은 소아이디얼이다.}

증명은 다음 보조정리에 바탕을 둔다.

\emph{보조정리 III.} \emph{한 체 $\Omega$의 계수를 갖는 다항식들의 소아이디얼 $\frakp$가 $\Omega$에 관하여 선형독립인 잉여류를 유한개만 가지면, $\frakp$는 단위아이디얼과 다른 진약수를 갖지 않는다. 달리 말하면 $\frakp$에 따른 잉여류계는 체이다.}

이 가정은 다음을 뜻한다. 각각 $(k+1)$개의 잉여류 사이에는 $\Omega$의 원소를 계수로 하는---더 정확히는 $\Omega$의 모든 원소가 대표하는 잉여류체 $(\Omega)$의 원소를 계수로 하는---선형종속관계가 있지만, $(\Omega)$에 관하여 선형독립인 $k$개의 잉여류로 이루어진 계는 적어도 하나 존재하도록 하는 유한한 수 $k$가 있다. 이로부터 모든 잉여류를 임의의 선형독립인 $k$개의 계에 의하여 선형으로 나타낼 수 있음이 곧바로 따라온다. 이제 $\fraka$를 $\frakp$의 진약수, $a(z)\not\equiv0(\frakp)$을 $\fraka$의 다항식이라 하자. 그러면 $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$에서 $
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp)
$ 도 따라온다. 그런데 이는 $f_1,\ldots,f_k$의 잉여류들과 함께 $af_1,\ldots,af_k$의 잉여류들도 $k$개의 선형독립인 계를 이루며, 따라서 특히 단위류를 이들에 의하여 선형으로 나타낼 수 있다는 뜻이다. 그러므로 $\fraka$는 단위아이디얼과 같아진다. 달리 말하면 잉여류계는 체를 이룬다. $a(z)\not\equiv0(\frakp)$에 대하여 $1\equiv a(z)f(z)(\frakp)$이 되는 $f(z)$가 언제나 있기 때문이다.

정리 II의 첫 부분을 증명하려면 차원 $(n-i)$인 모든 소아이디얼, 더 일반적으로 최고차원 $(n-i)$인 모든 아이디얼이 $\mathsf{P}(u;x_{i+1},\ldots,x_n)$에 관하여 선형독립인 잉여류를 유한개만 가진다는 점만 주목하면 된다. $\frakg_{i-1}$이 여기서 단위아이디얼이므로 그 수는 (§~1, 5) $R^{(i)}$의 차수가 주는 수이다. 따라서 $\frakp$의 모든 진약수 $\fraka$는 $x_{i+1},\ldots,x_n$을 $\mathsf{P}(u)$에 첨가하면 단위아이디얼로 간다. 달리 말하면 $\fraka$의 $i$단계 기초아이디얼은 단위아이디얼이고, 따라서 $\fraka$의 최고차원은 기껏해야 $n-i-1$이다. 변환되지 \NFolio{24}{242}않은 아이디얼 $\fraka$도 약수로 허용하려면 §~1, 2에 따라 새로운 변환된 영역으로 넘어가기만 하면 된다.

이제 역으로 $\frakp$가 같은 최고차원 $n-i$의 진약수를 갖지 않는다고 하고, $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$이라 하자. 여기서 $\fraka$와 $\frakb$는 다시 변환된 아이디얼이라고 가정한다. 그러면 $(\fraka,\frakp)$와 $(\frakb,\frakp)$는 최대공약수로서---아이디얼의 뜻에서---$\frakp$의 진약수가 되므로, 가정에 따라 \[
 G^{(i+1)}\equiv0(\fraka,\frakp);\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp);\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\] 이 된다. 그런데 이는 \[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp);\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\] 을 주고, 따라서 반드시 $\fraka\frakb\not\equiv0(\frakp)$이 따라온다. 그렇지 않으면 $\frakp$의 최고차원이 $n-i$보다 작을 것이기 때문이다. $\fraka,\frakb$가 변환된 아이디얼이므로 $\bar{\frakp}$가, 그리고 보조정리 I에 따라 $\frakp$도 소아이디얼임이 나온다. 이로써 정리 II가 증명되었다.

\subsection*{§~3. 소아이디얼과 으뜸아이디얼의 영점}

먼저 소아이디얼에 관하여 영점이론(§~1, 9)을 직접 정초하는 길을 열어 주는 것은 보조정리 III을 확장한 다음 보조정리이다. 이는 임의의 환의 소아이디얼에 대하여 성립한다.

\emph{보조정리 IV.} \emph{단위아이디얼과 다른 임의의 소아이디얼에 따른 잉여류계는 분수몫을 만들어 한 체, 곧 그 소아이디얼의 잉여류체로 확대할 수 있다.}

임의의 아이디얼에 따른 잉여류계는 환을 이룬다. 합과 차와 곱이 다시 그 계에 속하고, 결합법칙·교환법칙·분배법칙은 잉여류로 넘어가도 유지되기 때문이다. 특별히 소아이디얼이면 이 환에는 영인자가 없다. 소아이디얼의 정의(§~1, 11)가 0이 되지 않는 잉여류들의 곱도 0이 되지 않는다고 말하기 때문이다. 소아이디얼이 단위아이디얼과 다르면 이 환에는 영원소와 다른 원소가 적어도 하나 있으므로, 분수몫을 만드는 것, 곧 원소쌍들을 첨가하는 것으로 체까지 확대할 수 있다.\footnote{Steinitz, §~3. 원래 정역에 영과 다른 원소가 \emph{하나} 있다는 가정으로 충분하다. 그러면 분수몫을 만들 때 단위원의 존재가 보장되어 원래 영역이 그 체의 부분영역이 되기 때문이다. Steinitz는 정역에 단위원이 존재한다고 가정한다.} 이로써 잉여류체가 정의된다.

이하에 앞서, 줄곧 유지할 다음 표기를 말해 둔다.

\emph{표기:} 잉여류는 일반적으로 그 류의 임의의 한 원소를 괄호에 넣어 $(x)\ldots$, $(a(x))\ldots$와 같이 나타내고, 마찬가지로 잉여류들로 이루어진 체도 괄호로 나타내기로 한다. 특히 $(\mathsf{P})$, $(\mathsf{P}(u))$, $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$는 \NFolio{24}{243}$\mathsf{P}$, $\mathsf{P}(u)$, $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 원소들로 대표될 수 있는 모든 잉여류로, 그리고 그러한 잉여류만으로 이루어진 잉여류체를 나타낸다.

나아가 다음도 미리 말해 둔다. 체 $\mathfrak{K}$는, $\mathfrak{K}$이 $\Omega$에 관하여 대수적으로 독립인 원소---초월원소--- $k$개의 계를 적어도 하나 포함하지만 $\mathfrak{K}$의 각각 $k+1$개의 원소는 $\Omega$에 관하여 대수적으로 종속일 때, 바탕체 $\Omega$에 관하여 \emph{대수적 랭크(초월 차수)} $k$를 갖는다고 한다. $\mathfrak{K}$을, $z$들이 $\Omega$에 관하여 대수적으로 독립---초월적---인 부분체 $\Omega(z_1,\ldots,z_s)$의 대수적 확대체로 나타낼 수 있으면, 반드시 $s$는 $k$와 같아진다.\footnote{임의의 표수에서 성립하는 이 알려진 사실의 증명은 Steinitz, §~22, 9를 보라. $u$들을 첨가해도 대수적 랭크는 커질 수 없다. 원래 원소들과 $\Omega(u)$의 계수로 이루어진 유리적 결합만을 다루기 때문이다. 또 작아질 수도 없다. $\mathfrak{K}$의 원소들 사이의 $\Omega(u)$-계수 관계는 유한개의 $\Omega$-계수 관계로 분해되기 때문이다.} 마찬가지로 $u$들이 $\mathfrak{K}$에 포함되지 않은 부정원들을 뜻하면, $\Omega(u)$에 관한 $\mathfrak{K}(u)$의 대수적 랭크는 $k$와 같아진다.

이제 한 부정원의 소함수에 통상적으로 쓰는 방법\footnote{Steinitz, §~6.}과 완전히 나란하게 다음 정리에 따라 영점체를 구성한다.

\emph{정리 III.} \emph{차원 $n-i$인 소아이디얼 $\frakp$의 잉여류체 $(\mathfrak{K})$에는 $\frakp$의 영점체 $\mathfrak{K}$를 동형으로 대응시킬 수 있다. 이 체의 대수적 랭크는 $n-i$, 곧 $n-i$개의 매개변수에 의존하며, 특히 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 유한확대체로 볼 수 있다. $(\mathfrak{K})$과 $\mathfrak{K}$ 사이의 동형은 $(\mathsf{P})$와 $\mathsf{P}$, $(\mathsf{P}(u))$와 $\mathsf{P}(u)$ 사이의 동형을 포함하고, $x_{i+1},\ldots,x_n$을 매개변수로 삼으면 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$와 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ 사이의 동형도 포함한다. 역으로 대수적 랭크가 $n-i$, 곧 $n-i$개의 매개변수에 의존하는 모든 영점체는 잉여류체 $(\mathfrak{K})$과 동형이다.}

정리 III은 \emph{따름정리}로서 잘 알려진 다음 정리를 준다. \emph{한 아이디얼 $\fraka$가 소아이디얼 $\frakp$의 모든 영점에서 0이 되면, $\fraka$는 $\frakp$로 나누어진다.}

증명을 위해 먼저 $(\mathsf{P}(u))$에 관한 잉여류체 $(\mathfrak{K})$의 대수적 랭크가 \NFolio{24}{244}$n-i$임을 주목한다. $(x_{i+1}),\ldots,(x_n)$의 류들은 $(\mathsf{P}(u))$에 관하여 대수적으로 독립이다. 차원이 $n-i$인 $\frakp$는 $x_1,\ldots,x_i$와 무관한 다항식을 포함하지 않기 때문이다. 그러나 다른 모든 류는 이 류들에 종속이다. 기본인자형 $P^{(i)}$이 $\frakp$에 속하므로 §~1, 2에 따라 $\lambda=1,2,\ldots,i$ 각각에 대하여 $x_\lambda,x_{i+1},\ldots,x_n$에 의존하는 다항식도 $\frakp$에 속하기 때문이다. 따라서 $(\mathfrak{K})$은 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$의 유한확대체가 된다. §~1, 5에서 $\frakg_{i-1}$은 단위아이디얼이고 정리 I에 따라 $\frakg_i$임을 고려하면, 이 부분체에 관한 차수는 노름의 차수와 같다.

동형인 영점체로 넘어가기 위해서는 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$과 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 사이에 다음 동형이 있음을 더 주목해야 한다. $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 각 원소에 그 원소가 나타내는 잉여류를 대응시키면 된다. 우선 $x_{i+1},\ldots,x_n$, 또는 $(x_{i+1}),\ldots,(x_n)$의 다항식들로 이루어진 정역들이 이 대응으로 동형이다. $\frakp$에는 $x_1,\ldots,x_i$와 무관한 다항식이 없으므로 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 서로 다른 다항식들에는 서로 다른 류들이 대응하기 때문이다. 동형인 정역들에서 분수몫을 만들면 동형인 체들이 생긴다. $\mathsf{P}(u,x_{i+1},\ldots,x_n)$과 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 사이의 이 동형은 $\mathsf{P}$와 $(\mathsf{P})$, $\mathsf{P}(u)$와 $(\mathsf{P}(u))$ 사이의 동형을 포함한다. 이 동형을 $(\mathfrak{K})$과 한 영점체 $\mathfrak{K}$ 사이의 동형으로 확대하기 위하여, 류 $(x_1),\ldots,(x_i)$에 어떤 새 원소 $\bar{x}_1,\ldots,\bar{x}_i$를 동형으로 대응시키자. 곧 각 다항식 $(a(x))$에는 다항식 $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$이 대응하고, 합에는 합이, 곱에는 곱이 대응하게 한다. 이제 분수몫을 만들면 --- 분모를 각각 부분체 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$와 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 원소들로 제한해도 된다 --- 잉여류체 $(\mathfrak{K})$에 체 $\mathfrak{K}$가 대응한다. 이 체는 노름의 차수를 갖는 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$의 유한확대체가 되며, 영점체라고 부를 수 있다. 실제로 이 대응은 $f(x)\equiv0(\frakp)$이면 $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$이 0이 된다고 말한다. 이 전체 논의에서 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 대신 $(\mathfrak{K})$의 대수적으로 독립인 $n-i$개 원소를 첨가하여 생기는 다른 임의의 부분체를 써도 된다.

역으로 대수적 랭크가 $n-i$인 모든 영점체 $\mathfrak{K}$이 잉여류체와 동형임을 쉽게 보일 수 있다. $\mathfrak{K}$은 $\bar{x}_1,\ldots,\bar{x}_n$에서 $\mathsf{P}(u)$의 계수를 갖는 유리식으로 얻어지므로, 이 원소들 가운데 $n-i$개는 대수적으로 독립, 곧 $\mathsf{P}(u)$에 관하여 초월적이어야 한다. 특히 $\bar{x}_{i+1},\ldots,\bar{x}_n$이 그러해야 한다. $P^{(i)}\equiv0(\frakp)$에서 앞에서처럼 $\mathfrak{K}$이 $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$의 대수적 확대체임이 따르기 때문이다. 가정상 $\frakp$의 모든 다항식 $f(x)$에 대하여 $f(\bar{x})$가 0이 되므로, $(\mathfrak{K})$ 안의 $(x)$들의 다항식영역에 속하는 각 류에는 $\bar{x}$들의 다항식인 $\mathfrak{K}$의 \NFolio{24}{245}원소가 하나씩만 대응하고, 합에는 합이, 곱에는 곱이 대응한다. 서로 다른 류들에는 $\mathfrak{K}$의 서로 다른 원소들이 대응한다. 그렇지 않으면 영과 다른 어떤 류, 따라서 적당히 곱한 뒤에는 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$의 다항식이 나타내는 어떤 류에 $\mathfrak{K}$의 영원소가 대응하게 되어, 가정에 어긋나게 $\bar{x}_{i+1},\ldots,\bar{x}_n$ 사이에 대수적 종속관계가 생긴다. 이 대응은 $\mathfrak{K}$에 들어 있는 $\bar{x}$들의 모든 다항식을 소진한다. 이제 분수몫을 만들면 --- 다시 분모를 각각 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$과 $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$의 원소들로 제한해도 된다 --- 이 동형인 정역들에서 동형인 체들이 생긴다.

이제 아이디얼 $\fraka$가 $\frakp$의 모든 영점, 특히 $n-i$개의 매개변수에 의존하는 모든 영점에서 0이 된다고 하자. $a(x)$가 $\fraka$의 임의의 다항식이면 $a(\bar{x})$가 0이 된다. $\mathfrak{K}$과 $(\mathfrak{K})$ 사이의 동형에 따라 $(a(x))$은 영류이고, 따라서 $a(x)$, 나아가 $\fraka$가 $\frakp$로 나누어진다. 이로써 정리 III과 따름정리를 증명하였다.

정리 III에서 §~1, 9에 준 분해로 넘어가려면, 우선 소아이디얼의 경우에도 지수에 관하여 더 정확한 명제를 얻기 위해 기본인자형을 더 조사해야 한다.

\emph{보조정리 V.} \emph{표수가 $p$일 때 소아이디얼 또는 으뜸아이디얼의 기본인자형 $E^{(i)}$, 더 일반적으로 최고차원과 단순한 차원이 일치하는 아이디얼 $\fraka$의 기본인자형이 $x_i$에 관하여 지수 $f$, 곧 $x_i^{p^f}$의 다항식이면, $x_{i+1},\ldots,x_n$과 $E^{(i)}$에 나타나는 부정원 $u_{\mu\nu}$, 또는 $t_{\mu\nu}$에 관해서도 지수 $f$이다. 특히 계수영역이 완전체이면 소아이디얼의 기본인자형 $P^{(i)}$은 언제나 $x_i$에 관하여 지수 0, 곧 제1종 소함수이다.}

여기서 $\mathsf{P}$가 표수 $p$의 완전체이면 $\mathsf{P}(u,x_{i+1},\ldots,x_n)$은 비완전체가 되므로, §~1, 14만으로는 $P^{(i)}$이 제1종이라고 곧바로 결론 내릴 수 없다는 점을 주의해야 한다. 이제 $E^{(i)}$이 $x_i$에 관하여 지수 $f$이지만 다른 부정원 $x_{i+\lambda}$를 지수 $f'<f$로 포함한다고 하자. $u_{\mu\nu}$, 또는 $t_{\mu\nu}$들을 서로 바꾸면 §~1, 2에 따라 아이디얼로 나누어지는 영과 다른 다항식 $G^{(i)}$도 존재한다. 이는 $x_i^{p^{f'}}$의 다항식이고, 기본인자형의 정의에 따라 $E^{(i)}$으로 나누어진다. 그러나 $G^{(i)}$은 $E^{(i)}$과 차수가 같아지므로 $\mathsf{P}(u)$의 한 원소인 인자를 제외하고 $E^{(i)}$과 일치해야 하고, 따라서 반드시 $f'$은 $f$와 같아진다. 그러므로 $t_{\mu\nu}$들에 대하여 정수적이고 원시적이라고 가정할 수 있는 $E^{(i)}$은 다음 꼴이다. \[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\] \NFolio{24}{246}여기서 $T_\mu$는 $t$들의 거듭제곱곱이고, $\bar h$들은 $\bar{\fraka}$로 나누어진다. 따라서 $T_\mu$에서 각 $t$의 지수를 그 안에 포함된 $p^f$의 최대배수로 바꾸어도 $\fraka$에 속하는 다항식을 얻는다. 위 표현에서 보듯 이는 $c_\lambda(t)$에서 각 $t$의 지수를 그 안에 포함된 $p^f$의 최대배수로 바꾸는 것과 같다. 이 치환으로 $E^{(i)}$은 $t,x_i,\ldots,x_n$의 한 다항식으로 가는데, 정의에 따라 이 다항식은 $E^{(i)}$으로 나누어지며, 가정한 원시성 때문에 $t$들에 관해서도 그러하다. 어느 인수에 관해서도 차수가 늘지 않았으므로 이 다항식은 $E^{(i)}$과 동일해야 한다. 특히 $\mathsf{P}$가 완전체이면 $E^{(i)}$은 $x^{p^f},t^{p^f}$의 다항식으로서 $p^f$제곱이다. 따라서 소아이디얼을 다룰 때에는 반드시 $f$이고, 기본인자형 $P^{(i)}$은 제1종 소함수이다.

이제 분해는 다음 정리로 주어진다.

\emph{정리 IV.} \emph{소아이디얼의 기본인자형 $P^{(i)}$은 영점체에서 유도된 Galois 체 안에서 다음과 같이 명시적으로 분해된다.} \[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\] \emph{여기서 $\bar y_{1\nu},\ldots,\bar y_{n\nu}$는 각각 서로 대응하고 $t_{1i},\ldots,t_{ni}$와 무관한 원래 부정원 $y$들의 영점계이며, 서로 다른 $\nu$에는 서로 다른 일차인자가 대응한다. 지수 $\delta$는 $\mathsf{P}$가 완전체이면 1이고, 비완전체이면 $p^f$ ($f\geqq0$)이다. 이로써 새 부정원 $v$들을 첨가하고 $u_{\mu\nu}$ 대신 $u$와 $v$의 쌍선형 결합을 넣어 쓴 기본인자형의 분해도 함께 정해진다.} \[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\] \emph{여기서 $\delta$는 위와 같은 뜻이다. 마찬가지로 소아이디얼의 노름, 또는 $\frakp$를 연관 소아이디얼로 갖는 으뜸아이디얼의 노름이 $P^{(i)}$의 거듭제곱으로 분해되는 것도 함께 주어진다.}

정리 IV의 \emph{따름정리}로서 또한 다음을 얻는다. \emph{두 소아이디얼의 기본인자형 $P^{(i)}$이 일치하면, 두 소아이디얼은 동일하다.}

\NFolio{24}{247}정리 IV의 증명은 기본인자형 $P^{(i)}$이 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$의 확대체 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$의 기본방정식과 동일함을 보이는 것으로 귀착된다. 먼저 부정원 $u_{\mu\nu}$, 또는 $t_{\mu\nu}$에 대한 의존성을 알아보기 위하여 $\bar{\frakp}$의 잉여류체 $(\bar{\mathfrak{K}})$로 넘어가자. 대수적 랭크의 정의에서 말한 바에 따라 이 체는 $(\bar{\mathsf{P}})$에 관하여 대수적 랭크 $n-i$이어야 한다. 여기서 $(\bar{\mathsf{P}})$는 $\mathsf{P}$의 원소들이 나타내는 부분체이다. 실제로 $(\mathfrak{K})$은 $(\bar{\mathfrak{K}})$과 동형인 한 부분체에 부정원 $u$, 또는 $t$를 첨가하여 생긴다. 이 부분체는 $\bar{\mathfrak{J}}$의 다항식들로 나타낼 수 있는 모든 류와 오직 그 류들에서 분수몫을 만들어 얻으며, $(\bar{\mathsf{P}})$와 $(\mathsf{P})$가 서로 대응한다. 따라서 $(\mathsf{P}(u))$에 관한 $(\bar{\mathfrak{K}})$의 대수적 랭크는 $(\bar{\mathsf{P}})$에 관한 이 부분체의 대수적 랭크와 같고, 동형에 따라 다시 $(\mathsf{P})$에 관한 $(\bar{\mathfrak{K}})$의 대수적 랭크와 같다. $(\mathfrak{K})$은 류 $(y_1),\ldots,(y_n)$에서 $(\bar{\mathsf{P}})$의 계수를 갖는 유리식으로 얻어지므로 이 류들 가운데 $(n-i)$개는 대수적으로 독립이어야 하며, $(\bar{\mathfrak{K}})$은 이 $(n-i)$개 류를 $(\bar{\mathsf{P}})$에 첨가하여 생기는 부분체의 유한 대수적 확대체이다.\footnote{이 관찰은 정리 III과 그 따름정리를 $\bar{\frakp}$의 영점체 $\bar{\mathfrak{K}}$에 대하여 직접 진술하고 증명할 수도 있었음을 보여 준다. 그러나 변환된 아이디얼로 넘어가야 임의의 아이디얼에서 같은 차원을 가진 극대 으뜸성분들의 영점에 같은 매개변수들이 나타난다. 그래야 비로소 임의의 아이디얼의 노름과 기본인자형과의 연결이 생긴다.}

$x_{i+1},\ldots,x_n$에 나타나는 부정원 $t_{\sigma\tau}$들만 첨가하면, 류 $(y_1),\ldots,(y_n)$과 $(x_{i+1}),\ldots,(x_n)$을 포함하고 $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$의 유한 대수적 확대체인 또 하나의 잉여류체를 얻는다. 여기의 체들은 $(\mathfrak{K})$의 부분체들과 동형이지만 동일하지는 않다. 부정원들이 다르면 잉여류들이 같은 원소들로 나타나더라도 같은 원소들을 포함하지 않아 동일하지 않기 때문이다. 따라서 $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$에 대한 류 $(y)$들의 의존성에는 부정원 $t_{\sigma\tau}$들만 들어간다. 이제 $t_{1i},\ldots,t_{ni}$를 첨가하여 류 $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$을 만들고, $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ 를 $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$에 관한 Galois 체 안의 서로 다른 $r$개 켤레값이라 하자. 확대가 제1종인지 아닌지에 따라 인자 $t-(x_{i\nu})$들의 곱, 또는 그 $p^f$제곱들의 곱은 $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$에 관한 소함수 $(G)$이다. 실제로 차수가 $r\cdot p^f$인 원소들이 존재하므로(§~1, 15), 각 원소가 $t_{1i},\ldots,t_{ni}$의 특수화로 생기는 이상 $(x_i)$도 \NFolio{24}{248}반드시 그런 원소이다. 그리고 $(x_i)$는 $(G)$의 영점이다. $\frakp$의 동형인 영점체와 거기서 유도된 Galois 체로 넘어가면, 여기서 $G$는 일차인자 $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$들, 또는 그 $p^f$제곱들로 분해된다. 한편 $(G)$는 $t=(x_i)$에서 0이 되므로 $G(x_i)$은 $\frakp$, 따라서 $P^{(i)}$으로 나누어지고, $\mathsf{P}(u,x_{i+1},\ldots,x_n)$에 관한 소함수이며 $x_{i+1},\ldots,x_n$에 관하여 원시적이므로 $P^{(i)}$과 동일하다. 이로써 정리 IV의 첫 분해를 증명하였다.

둘째 분해로 넘어가기 위하여, 부정원을 첨가해도 제1종 확대인지 아닌지라는 성질은 유지됨을 주목하자. $v_1,\ldots,v_i$와 모든 $t_{\mu\nu}$를 첨가한 뒤 류 $(z)=(v_1x_1+\cdots+v_ix_i)$와 켤레류 $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$를 만들면, 모든 $t-(z_\nu)$의 곱, 또는 그 $p^f$제곱들의 곱은 다시 $t=(z)$에서 0이 되는 소함수 $(H)$이다. 따라서 $H$는 위와 같이 일차인자들의 곱으로 나타낼 수 있고, 변환 (1)에 $z=v_1x_1+\cdots+v_ix_i$를 합성하여 $\frakp$에서 얻은 소아이디얼의 기본인자형과 동일하다. 상호 특수화 때문에 이 기본인자형은 $P^{(i)}$에서 $u_{\mu\nu}$들을 $u$와 $v$의 어떤 쌍선형 결합들로 바꾸어 얻어진다.\footnote{H.-N., §~7을 보라.} 이 분해들로써 노름이 $P^{(i)}$의 한 거듭제곱으로 분해되는 것도 주어진다.\footnote{제1종 확대, 특히 완전체에서는 첫째 거듭제곱이고, 비완전체에서는 $p^g$제곱이다. 이는 §~6의 정리 XIII과 XIV에서 보일 것이다.} 마찬가지로 $\frakp$를 연관 소아이디얼로 갖는 으뜸아이디얼의 노름과 기본인자형의 분해도 주어진다.

끝으로 두 소아이디얼의 기본인자형 $P^{(i)}$이 일치하면 위 분해에 따라 그 영점들도 일치한다. 따라서 각 아이디얼은 다른 아이디얼로 나누어지고, 두 아이디얼은 동일하다.

\subsection*{§~4. 차원개념의 산술적 정식화.}

변환된 아이디얼의 도입과 무관한 차원개념의 첫 정식화는 다음 정리가 준다.

\emph{정리 V.} \emph{한 소아이디얼의 차원은 그 잉여류체의 대수적 랭크로 주어진다. 한 아이디얼의 최고차원은 그 연관 소아이디얼들의 차원수 가운데 가장 큰 것과 같다.}

\NFolio{24}{249}정리 V의 첫 부분은 정리 IV의 첫째 주에서 이미 증명하였다. 거기서는 $\bar{\frakp}$의 잉여류체 $(\bar{\mathfrak{K}})$의 대수적 랭크가 $\frakp$의 잉여류체 $(\mathfrak{K})$의 대수적 랭크와 같고, 따라서 §~1, 8과 일치하게 $\frakp$의 차원과 같음을 보였다. 둘째 부분을 증명하기 위해 $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$가 극대 으뜸성분들에 의한 최단표현이라고 하자. 우선 각 $\frakq$는 $\frakm$의 약수이므로 $\frakm$보다 높은 차원을 가질 수 없다. 한편 모든 $\frakq$의 곱은 $\frakm$으로 나누어지고, 따라서 개별 $\frakq$의 모든 기본인자형의 곱도 그러하다. 그러므로 $(n-i)$가 $\frakq$들의 차원수 가운데 가장 크다면 $\frakm$은 다항식 $G^{(i)}\ne0$을 포함하고, 따라서 그 차원은 $n-i$보다 높을 수 없다. 정리 I에 따라 $\frakq$들의 차원수는 그 연관 소아이디얼들의 차원수와 일치한다. 변환된 아이디얼을 도입하지 않고 소아이디얼의 차원을 잉여류체의 대수적 랭크로 정의하면, 정리 V의 둘째 부분은 임의의 아이디얼의 최고차원을 정의한다.

한편 소아이디얼들의 사슬을 이용하여 역시 변환된 아이디얼의 도입과 무관하게 차원개념을 정식화하려면, 정리 II를 보충하여 다음을 보여야 한다.

\emph{정리 VI.} \emph{단위아이디얼과 다른 모든 소아이디얼은 --- 필요하면 부정원들을 첨가한 뒤 --- 차원이 정확히 하나 작은 소아이디얼을 적어도 하나 약수로 갖는다.}

실제로 $\frakp$의 차원이 $(n-i)>0$이고 $v$가 새 부정원이면 $
 \frakc=(\frakp,x_i-v)
$ 는 원하는 성질을 가진 아이디얼이다. 이는 동형대응에서 따른다. 곧 $\frakc=(\frakp^*,x_i-v)$이며, 여기서 $\frakp^*$는 $\frakp$에서 $x_i$를 부정원 $v$로 바꾸고 $v$를 계수영역에 첨가하여 얻는다. 잉여류들도 마찬가지로 류 $(x_i)$를 $(v)$로 바꾸어 얻는다. 그런데 $x_i$를 $\mathsf{P}(u)$에 첨가해도 $\frakp$는 자기 자신으로 간다. 실제로 $
 h(x_i)f(x)\equiv0(\frakp)$, $h(x_i)\ne0
$에서 반드시 $f(x)\equiv0(\frakp)$이 따라온다. $\frakp$가 $x_i$에만 의존하는 다항식을 포함한다면 $x_n$에만 의존하는 다항식도 포함하여, 가정에 어긋나게 차원이 기껏해야 0이 되기 때문이다. 따라서 대응 $v\sim x_i$ 아래에서 $\frakc$에 따른 영류에는 반드시 $\frakp$에 따른 영류가 대응하고, 그 역도 물론 성립한다. 이로써 $\frakp$와 $\frakc$에 따른 잉여류계들 사이에 동형대응이 생긴다. 뒤의 잉여류계에는 영인자가 없으므로 $\frakc$는 소아이디얼이다. 이 동형대응 아래에서 $(x_i)$와 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 사이의 대수적 종속관계에는 $(\mathsf{P}(u,v))$에 관한 $(x_{i+1}),\ldots,(x_n)$ 사이의 한 관계가 대응한다. 반면 $\lambda=1,\ldots,i-1$에 \NFolio{24}{250}대하여 $(x_\lambda)$와 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ 사이의 종속관계들은 그대로 유지되어 대수적 랭크를 더 낮추지 않는다. 따라서 대수적 랭크는 정확히 하나 작아졌다. $\frakp$의 차원이 0이었다면 $\frakc$는 단위아이디얼이 되므로 위 결과는 여전히 성립한다. 따라서 원래 영역 $\bar{\mathfrak{J}}$에서는 $
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n)
$ 가 원하는 성질을 가진 아이디얼이다. 여기서 $-t_{\lambda i}$ 대신 $v_\lambda$로 두었다. 특히 $\mathsf{P}$가 무한개의 원소를 포함하면 $v,v_1,\ldots,v_n$을 언제나 $\mathsf{P}$의 원소들로 특수화하여, $\bar{\fraka}$의 노름과 기본인자형, 따라서 차원이 특수화된 아이디얼 $\frakb$의 것과 같게 할 수 있다.\footnote{H.-N., §~7의 마지막 단락을 보라.} 다만 이때 기본인자형은 더 이상 소함수로 남지 않을 수 있다. 정리 V에 따라 $\frakb$는 원하는 차원의 연관 소아이디얼을 적어도 하나 갖는다. 다시 $\bar{\mathfrak{J}}$로 돌아가면, 이 경우 정리 VI는 어떠한 부정원도 첨가하지 않고 성립한다.

정리 II와 정리 VI는 곧바로 원하는 정식화를 준다.

\emph{정리 VII.} \emph{한 소아이디얼 $\frakp$의 차원이 $n-i$라는 것은 --- 필요하면 부정원들을 첨가한 뒤 --- 다음과 같은 $1+(n-i)+1$개의 소아이디얼로 이루어진 사슬이 적어도 하나 존재한다는 뜻이다.} \[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\] \emph{여기서 각 아이디얼은 바로 앞 아이디얼의 진약수이고, 항의 수가 더 많은 그러한 사슬은 존재하지 않는다. $\mathsf{P}$가 무한개의 원소를 포함하면 이 정의는 부정원을 전혀 도입하지 않고 원래 영역에서도 성립한다.}\footnote{차원의 이 사슬정의는 대수적 수체의 경우 통상적인 소아이디얼들에는 차원 0, 단위아이디얼에는 차원 $-1$, 영아이디얼에는 차원 $1$을 준다. 실제로 영아이디얼도 소아이디얼의 정의를 만족한다. 체에서는 0이 되지 않는 원소들의 곱이 언제나 영과 다르기 때문이다. 이 차원정의 아래에서도 정리 II는 대수적 수체에서 성립한다.}

우선 사슬의 마지막 항은 소아이디얼의 정의를 만족하는 단위아이디얼이어야 한다. 그렇지 않으면 $\frako$를 덧붙여 사슬을 늘일 수 있기 때문이다. $\frako$ 자체에는 정리 VII에 따라 §~1, 8과 일치하게 차원 $-1$이 주어진다. 이제 $\frakp$가 $\frako$와 다르고 그 차원이 $n-i$라 하자. 정리 II에 따라 같은 차원의 소아이디얼 두 개가 나타날 수 없으므로 사슬의 항 수는 기껏해야 $1+(n-i)+1$이다. 그러나 정리 VI에 따라 --- 필요하면 새 부정원들을 첨가하여 --- 각 항마다 차원이 정확히 하나씩 \NFolio{24}{251}작아지는 이 항 수의 사슬이 적어도 하나 존재한다. 정리 VII를 차원의 정의로 삼으면 --- 이 정의는 원래 영역에서도 그대로 말할 수 있고, $\mathsf{P}$가 무한개의 원소를 가지면 정리 VI에 따라 부정원을 도입할 필요도 없다 --- 임의의 아이디얼의 최고차원은 다시 정리 V의 둘째 부분으로 정의된다.

\subsection*{§~5. 기초아이디얼과 그 성분들의 일반 아이디얼론 안에서의 배치. 아이디얼의 영점.}

여기서는 기초아이디얼과 그 성분들(§~1, 7)을 일반 아이디얼론의 뜻에서 분해의 고립성분들(§~1, 13)로 특징짓는다. 이 특징은 노름의 분해정리와 일반 아이디얼론의 분해정리가 서로 나란히 진행됨을 보여 주고, §~3에서 소아이디얼과 으뜸아이디얼에 대하여 준 영점이론을 임의의 아이디얼에 대하여 진술할 수 있게 한다. 기초아이디얼에 대해서는 다음이 성립한다.

\emph{정리 VIII.} \emph{$i$단계 기초아이디얼 $\frakg_i$는 차원이 $n-1,n-2,\ldots,n-i$인 모든 연관 소아이디얼들에 의해 유일하게 결정되는 분해의 고립성분이다. 모든 연관 소아이디얼의 차원이 같으면 아이디얼 자체도 그 차원을 갖는다. 곧 노름에는 인자 $R^{(i)}$ 하나만 나타난다. 일반적으로 노름에는 연관 소아이디얼들 사이에 서로 다른 차원수가 나타나는 수만큼 단위원과 다른 인자 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$가 있다.}

증명에 앞서 다음을 둔다.

\emph{보조정리 VI.} \emph{한 아이디얼이 최소공배수 $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$로 나타나 있으면, 그 기초아이디얼 $\frakg_i$는 $\fraka$들의 $i$단계 기초아이디얼 $\frakh_i$들의 최소공배수이다.}

실제로 \[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\qquad\hbox{이면}\qquad
b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\] 따라서 $\frakg_i$는 $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$로 나누어진다. 역으로 \[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\ne0
\] 에서 \[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\] 도, 그러므로 역방향의 나누어짐도 따라온다. 이로써 보조정리가 증명되었다.

이제 $\frakm$의 연관 소아이디얼들을 차원에 따라 다음과 같이 배열하자. 물론 어떤 차원들은 빠질 수도 있으며, 그때 $j_\lambda=0$이다. \[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\] \NFolio{24}{252}일반적으로 $\frakp_{\lambda,\kappa}$는 차원 $n-\lambda$인 소아이디얼을 뜻하고, $\frakq_{\lambda,\kappa}$는 $\frakm$의 어떤 고정된 분해에 나타나는 그에 대응하는 으뜸아이디얼이라 하자. 정의에 따라 $\lambda>i$인 모든 $\frakq_{\lambda,\kappa}$의 $i$단계 기초아이디얼은 단위아이디얼이고, $\lambda\leqq i$이면 정리 I에 따라 그 기초아이디얼은 $\frakq_{\lambda,\kappa}$와 같다. 따라서 보조정리 VI에서 {\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}} 를 얻는다. 이 표현은 $\frakg_i$가 분해의 고립성분임을 보여 준다. $\frakg_i$의 연관 소아이디얼 가운데 어느 것도, 모두 더 낮은 차원을 가진 나머지 소아이디얼 가운데 하나를 나눌 수 없기 때문이다.

특별히 연관 소아이디얼들 가운데 차원 $n-i$인 것들만 나타나면, (5)에 따라 $\frakg_0,\ldots,\frakg_{i-1}$은 단위아이디얼이고 $\frakg_i=\frakg_{i+1}=\cdots=\frakm$이다. 따라서 $R_\frakm=R^{(i)}$이다. 서로 다른 차원의 소아이디얼들이 있어서, 이를테면 $j_i,j_{i+\sigma},j_{i+\tau},\ldots$가 영과 다르면 (5)에 따라 \[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\] 이지만 \[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\] 이다. 따라서 인자 $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$와 오직 이 인자들만 단위원과 다르다.\footnote{정리 VIII에서 보조정리 II도 함께 고려하면, 기초아이디얼은 변환된 아이디얼들의 최소공배수로서 다시 변환된 아이디얼임이 따른다. 정리 VIII은 이 사실을 쓰지 않는 H.-N.의 정리들에만 근거하므로, 이로써 내적인 이유까지 드러내는 새 증명을 얻는다. H.-N.에서는 이 정리가 영점이론에서만 쓰이며, 그 이론은 여기서 새로 전개하였다.}

정리 VIII을 이용하면 정리 I을 다음과 같이 강화할 수 있다.

\emph{정리 IX.} \emph{한 아이디얼이 으뜸인 것은 그 기본인자형이---따라서 그 노름이---으뜸함수일 때 그리고 그때에만이다.}

으뜸아이디얼이 이 조건을 만족함은 정리 I에서 보였다. 역으로 $\frakm$의 기본인자형이 $Q^{(i)}=(P^{(i)})^\rho$이고 $P^{(i)}$이 소함수라고 하자. 정리 VIII에 따라 $\frakm$의 모든 소아이디얼은 같은 차원 $n-i$을 갖는다. $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$에서 \[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{따라서}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{따라서}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\] 를 얻는다. 이제 모든 $\frakp_\lambda$의 차원이 $n-i$이고 $P^{(i)}$은 소함수이므로, $P^{(i)}$은 각 $\frakp_\lambda$의 기본인자형과 같다. 따라서 정리 IV의 따름정리에 따라 모든 $\frakp_\lambda$가 일치한다. 극대 으뜸성분들을 다루고 있으므로 하나의 $\frakp$만 나타날 수 있고, $\frakm$은 으뜸이다. $\rho=1$일 \NFolio{24}{253}때 소아이디얼이라는 특수한 경우도 배제되지 않는다. 정리 VIII과 IX에서 기초아이디얼의 성분들을 다음과 같이 배치할 수 있다.

\emph{정리 X.} \emph{$R^{(i)}$의 극대 으뜸인자 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$에 대응하는 기초아이디얼 $\frakg_i$의 성분 $\frakr_\lambda$는, 차원이 $n-1,\ldots,n-i+1$인 연관 소아이디얼들과 기본인자형이 $P_\lambda^{(i)}$인 차원 $n-i$의 그 소아이디얼에 의해 유일하게 결정되는 분해의 고립성분이다. 연관 소아이디얼들과 노름의 극대 으뜸인자들은 일대일로 대응한다.}

§~1, 7에 따라 $\frakr_\lambda$는 그 $i$단계 기초아이디얼과 일치하고, $\frakg_{i-1}$을 $(i-1)$단계 기초아이디얼로 갖는다. 따라서 정리 VIII, 또는 (5)에 따라 다음 최단표현이 있다. $
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}]
$ 여기서 모든 $\frakq$의 차원은 $n-i$이고 서로 다른 소아이디얼들에 속한다. $Q_\lambda^{(i)}$의 정의와 $\frakr_\lambda$가 그 $i$단계 기초아이디얼과 일치한다는 사실에서 \[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa});
 \quad(\kappa=1,\ldots,t_\lambda)
\quad\hbox{따라서}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{따라서}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})
 \quad\hbox{따라서}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\] 이다. 정리 IX의 증명과 마찬가지로 여기서 $\frakr_\lambda$의 표현에는 차원 $n-i$인 \emph{하나}의 $\frakq_\lambda$와 그 연관 소아이디얼 $\frakp_\lambda$만 나타날 수 있고, $\frakp_\lambda$의 기본인자형은 $P_\lambda^{(i)}$이다. 이제 $\frakp_\lambda$가 $\frakm$의 연관 소아이디얼임을, 곧 $\frakq_\lambda$가 $\frakm$을 극대 으뜸성분들로 나타내는 표현 가운데 적어도 하나에 실제로 나타남을 보여야 한다. 그러면 어떤 소아이디얼도 같은 차원이나 더 낮은 차원의 소아이디얼을 나눌 수 없으므로 $\frakr_\lambda$가 분해의 고립성분, 더 정확히는 $\frakp_\lambda$와 더 높은 차원의 모든 연관 소아이디얼들에 의해 정해지는 성분임도 드러난다. 이를 위해서는 $\frakq_\lambda$가 $\frakg_i$의 한 최단표현에 나타남만 보이면 된다. 정리 VIII에 따라 그러한 표현은 언제나 $\frakm$의 한 최단표현으로 보충할 수 있기 때문이다. 따라서 $
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
$ 가 최단임만 보이면 된다. 이를테면 $\frakq_\lambda$가 그 보충부분을 나누어 $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ 가 $\frakq_\lambda$로 나누어진다고 하자. $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$이므로 어떤 $\mu\ne\lambda$에 대하여 $\frakq_\mu$의 한 거듭제곱이 $\frakq_\lambda$로 나누어진다. 연관 소아이디얼 $\frakp_\mu$와 $\frakp_\lambda$의 차원이 같으므로 정리 II에 따라 이 소아이디얼들이 일치해야 한다. 그러나 정의상 그 기본인자형 $P_\mu^{(i)}$과 \NFolio{24}{254}$P_\lambda^{(i)}$은 서로 다르므로 이는 불가능하다. 정리 VIII에 따라 차원 $n-i$인 \emph{모든} 연관 소아이디얼이 $\frakg_i$에 대응하며, 이것의 표현은 나아가 각각의 그러한 소아이디얼에 노름의 극대 으뜸인자가 실제로 하나씩 대응함도 보여 준다. 이로써 일대일 대응을 증명하였다.

정리 X에서 정리 IV를 곧바로 다음과 같이 옮길 수 있다.

\emph{정리 XI.} \emph{노름의 각 극대 으뜸인자 $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$는 다음 곱표현을 갖는다.} \[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\] \emph{여기서 $\bar y_{1\nu},\ldots,\bar y_{n\nu}$는 각각 원래 부정원 $y$에서 연관 소아이디얼 $\frakp_\lambda$의 서로 대응하고 $t_{1i},\ldots,t_{ni}$와 무관한 영점계이고, $\delta_\lambda$는 1 또는 $p^{f_\lambda}$이다. 이로써 노름의 일차인수분해가 완전히 주어진다. $Q_\lambda^{(i)}$의 차수는 고립성분 $\frakr_\lambda$에 따른 잉여류 가운데 $\frakg_{i-1}$의 잉여류들로 나타나는 부분환이 분수몫으로 유도된 잉여류 부분체 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$에 관하여 갖는 차수를 준다. 으뜸아이디얼의 경우에는 모든 잉여류로 이루어진 환을 말한다. 새 부정원 $v$들을 첨가하면 다음 분해도 얻는다.} \[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

정리 X에 따라 $P_\lambda^{(i)}$이 $\frakp_\lambda$의 기본인자형임을 알았으므로, 실제로는 정리 IV의 분해를 대입했을 뿐이다. 차수에 관한 주의도 §~1, 5와 7에서 말한 것을 달리 표현한 것일 뿐이다.\footnote{마찬가지로 H.-N.의 주 2)에 언급된 중복도의 정식화도 정리 X에서 곧바로 따른다. 실제로 $x_{i+1},\ldots,x_n$을 첨가하면 잉여류계 $\frakg_{i-1}\mid\frakr_\lambda$는 $\frakt_\lambda\mid\frakr_\lambda$와 동형이다. 여기서 $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$로 둔다. $Q_\mu^{(i)}$들이 서로소임을 고려하면 선형형식의 가군으로 돌아가는 것(H.-N., 정리 V)에서 이 사실이 곧바로 드러난다. 또 $\frakt_\lambda\mid\frakr_\lambda$는 $\frakt_\lambda\mid\frakq_\lambda$와 동형이다. 이때 $\frakt_\lambda$는 $\frakq_\lambda$의 보충부분에 $x_{i+1},\ldots,x_n$을 첨가하여 생긴다.}

\subsection*{§~6. 기본인자형과 노름에 의한 소아이디얼과 진으뜸아이디얼의 특징짓기.}

정리 IX에서는 기본인자형과 노름으로 으뜸아이디얼을 특징지었지만, 소아이디얼을 으뜸아이디얼의 \NFolio{24}{255}특수한 경우로 보는 데 그쳤다. 이제 소아이디얼과 진으뜸아이디얼을 분리해야 하며, 논의는 §~3과 나란히 진행된다. 필요조건이나 충분조건은 다음과 같이 쉽게 줄 수 있다.

\emph{정리 XII.} \emph{소아이디얼의 필요조건은 기본인자형이 소함수인 것이고, 충분조건은 노름이 소함수인 것이다. 달리 말하면 소아이디얼의 기본인자형은 언제나 소함수이고, 진으뜸아이디얼의 노름은 언제나 진으뜸함수이다.}

소아이디얼의 기본인자형이 소함수임은 정리 I에서 이미 보였다. 이제 노름 $R_\frakq$가 소함수와 같다고 하자. 이 가정 아래에서 $\frakq$의 모든 진약수 $\fraka$가 더 낮은 최고차원을 가짐을 보이면, 정리 II에 따라 $\frakq$가 소아이디얼임이 드러난다. 실제로 §~1, 6에 따르면 노름 $R_\fraka$의 인자들 가운데 $R_\frakq$의 대응 인자와 처음으로 다른 것은 진약수이다. $R_\frakq=P^{(i)}$이므로 $R_\fraka$의 인자 $R^{(i)}$은 $P^{(i)}$의 진약수와 같아야 하고, 따라서 단위원이다. 그러므로 $\fraka$의 최고차원은 더 낮다.

둘째의 간단한 증명은 다음 정리에도 바탕이 되는 보조정리를 이용한다.

\emph{보조정리 VII.} \emph{으뜸아이디얼의 기본인자형 $E^{(i)}$, 더 일반적으로 차원 $n-i$의 연관 소아이디얼들만 갖는 한 아이디얼의 기본인자형에 따른 잉여류 가운데 다항식 $H^{(i)}$들로 나타나는 잉여류계는, 그 아이디얼에 따른 잉여류의 한 부분계와 동형이다. 기본인자형의 차수는 분수체 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$에 관한 이 잉여류계의 차수를 준다.}

실제로 같은 다항식 $H^{(i)}$으로 나타나는 류들을 서로 대응시키면 대응을 만들 수 있으며, 합에는 합이, 곱에는 곱이 대응한다. 이 대응은 일대일이기도 하다. 그 아이디얼에 따른 영류에 속하는 모든 다항식 $H^{(i)}$은 정의상 $E^{(i)}$으로 나누어지기 때문이다. 따라서 영류에는 $E^{(i)}$에 따른 영류가 대응하고, 그 역도 물론 성립한다.

이제 한 아이디얼의 노름이 소함수 $P^{(i)}$이고, 따라서 기본인자형과 같다고 하자. 그러면 기본인자형 $P^{(i)}$과 $\frakq$에 따른 잉여류계들의 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$에 관한 차수는 일치한다. 따라서 $P^{(i)}$에 따른 잉여류계와 동형인 부분계가 $\frakq$에 따른 잉여류들을 모두 소진한다. 이 계에는 영인자가 없으므로 $\frakq$는 소아이디얼이다.

일반적으로 정리 \NFolio{24}{256}XII는 뒤의 예들이 보여 주듯 필요충분조건으로 강화할 수 없다. 그러나 계수영역 $\mathsf{P}$가 완전체(§~1, 14)이면 다음 정리가 성립한다.

\emph{정리 XIII.} \emph{계수영역 $\mathsf{P}$가 완전체이면 소아이디얼의 노름과 기본인자형은 소함수이고, 따라서 서로 같다. 진으뜸아이디얼의 노름과 기본인자형은 진으뜸함수이다. 그러므로 완전체에서는 기본인자형이 소함수라는 조건이 소아이디얼의 필요충분조건이다. 이 조건에서 기본인자형 대신 노름을 써도 된다.}

정리 XII를 고려하면, 완전체에서 기본인자형이 소함수인 순간 그 아이디얼이 소아이디얼이고 그 노름도 이 소함수와 같음을 보이면 정리 XIII가 증명된다. 보조정리 V, §~3에서 완전체의 경우 기본인자형이 소함수이기만 하면 \emph{제1종} 소함수가 됨을 보였다. 따라서 $(\mR)$을 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$에 $(x_i)$를 첨가하여 얻은 $P^{(i)}$에 따른 잉여류체 $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$라고 하자. 그러면 $(x_i)$는 제1종 소함수 $(P^{(i)})$의 영점이다. 따라서 이를테면 Lagrange 공식이 보여 주듯 $(y_1),\ldots,(y_n)$은 $(\mR)$에 들어 있다. 보조정리 VII에 따라 $(\mR)$과 동형인, 고찰하는 아이디얼 $\frakq$에 따른 잉여류의 부분계 --- 여기서는 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$의 원소들이 분모에 나타날 뿐이다 --- 는 잉여류 $(y_1),\ldots,(y_n)$을 포함하고, 따라서 $\frakq$에 따른 잉여류계를 모두 소진한다. 이 부분계는 $(\mR)$과 동형이어서 영인자를 가질 수 없으므로 $\frakq$는 소아이디얼이다. $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$에 관한 $\frakq$의 이 잉여류체 $(\mathfrak{K})$의 차수는 $\frakq$의 노름의 차수와 같다. 한편 $(\mR)$과의 동형에 따라 기본인자형 $P^{(i)}$의 차수와도 같으므로, 노름과 기본인자형은 일치해야 한다.

비완전체의 경우에도 정리 XII를 다음과 같이 강화할 수 있다.

\emph{정리 XIV.} \emph{계수영역 $\mathsf{P}$가 표수 $p$의 비완전체이면, 한 소아이디얼의 노름은 그 기본인자형의 $p^g$제곱이다. 여기서 $0\leqq g\leqq(i-1)f$이고, $f$는 기본인자형의 지수, $n-i$는 소아이디얼의 차원이다.}

정리 XIV는 $\frakp$의 잉여류체 $(\mathfrak{K})$이, $(\mR)$과 동형인 부분체 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ 에 관하여 $p^g$차 ($g\geqq0$)가 된다는 주장으로 귀착된다. 이는 §~1, 15에 제시한 Steinitz의 정리들, 더 정확히는 다음 보조정리에서 곧바로 따른다.

\emph{보조정리 VIII.} \emph{$\mathfrak L$이 비완전체 $\Omega$의 축약차수 $r$, 지수 $f$인 유한확대이고, $\mathfrak L_0$가 $\mathfrak L$ 안의 제1종 부분체이며, $\mathfrak M$이 $\mathfrak L_0$와 $\mathfrak L$ 사이의 중간체이면, $\mathfrak L$의 각 원소가 $\mathfrak M$에 관하여 갖는 차수는 $p$의 거듭제곱이다. 여기서 $p$는 $\Omega$의 표수이다.}

실제로 $\mathfrak L$의 각 원소 $z$의 $p^{f'}$제곱 ($f'\leqq f$)은 $\mathfrak L_0$에 속한다. 따라서 $z$는 $\mathfrak L_0$의 계수를 갖는 소함수 $G(t)=(t-z)^{p^{f'}}$의 영점이다. $H(t)=(t-z)^\delta$를 $z$를 영점으로 갖는 $\mathfrak M$ \NFolio{24}{257}위의 소함수라 하자. 그러면 $H(t)$는 $\mathfrak L_0(z)$의 계수도 가지므로, $H(t)$의 계수들은 $\mathfrak M$과 $\mathfrak L_0(z)$의 교차체, 곧 $\mathfrak L_0$와 $\mathfrak L_0(z)$ 사이의 한 중간체에 속한다. 따라서 $\mathfrak M$에 관한 $z$의 차수는 이 중간체에 관한 차수와 같고, $p^{f'}$의 약수이므로 $p$의 거듭제곱이다.

정리 XIV를 증명하려면 이제 다음만 주의하면 된다. $r$가 $(\mathfrak{K})$의 축약차수를, $f$가 그 지수를 뜻할 때, 체 $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$는 $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$에 관하여 $r\cdot p^f$차이어야 하고, 따라서 $(\mathfrak{K})$에 포함된 제1종 체 $(\mathfrak{K}_0)$는 $(\mR')$의 부분체이어야 한다. 실제로 $(\mathfrak{K})$에는 차수 $r\cdot p^f$인 원소들이 있으므로(§~1, 15), 반드시 $(x_i)$가 이 차수를 가져야 한다. $(\mathfrak{K})$의 모든 원소는 $(x_i)$에서 $t_{\mu\nu}$들을 특수화하여 생기기 때문이다. 따라서 $(\mathfrak{K})$의 지수는 기본인자형의 지수와 일치하고, $(x_i)^{p^f}$는 차수 $r$이며 $(\mathfrak{K}_0)$의 원소, 그러므로 $(\mathfrak{K}_0)$의 원시원소가 된다. 그런데 $(\mathfrak{K})$은 유한개의 원소---이를테면 $(x_1),\ldots,(x_{i-1})$---를 $(\mR')$에 첨가하여 생기므로, 보조정리 VIII을 유한번 적용하면 원하는 증명과 동시에 $g$에 대한 평가를 얻는다.\footnote{이와 나란히 진행되는 A.~Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, 279--298쪽, 특히 대응 정리가 증명 없이 진술된 288쪽을 보라.}

끝으로 정리 XII를 일반적으로 정리 XIV보다 더 강화할 수 없음을 보여 주는 예들을 덧붙인다. 노름이 기본인자형의 제곱인 소아이디얼 ($g>0$)과, 기본인자형이 소함수인 진으뜸아이디얼들을 제시할 것이다. 뒤의 예는 여기에는 정리 XIV의 유사물이 없고, 노름이 기본인자형의 임의의 거듭제곱이 될 수 있음도 함께 보여 준다.

계수영역 $\mathsf{P}$를 법 $2$의 잉여류체에 두 부정원 $\lambda,\mu$를 첨가하여 얻자. 이는 표수 2의 비완전체이다. 아이디얼 $
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu)
$ 를 고찰하자. 그 잉여류계 $(\bar{\mathfrak{K}})$이 체 $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$와 \NFolio{24}{258}동형이므로 이는 소아이디얼이다. $(\bar{\mathfrak{K}})$은 $(\bar{\mathsf{P}})$에 관하여 4차, 축약차수 $r=1$, 지수 $f=2$이다. 따라서 기본인자형 $P^{(2)}$은 2차이고 노름은 4차여서 $P^{(2)}$의 제곱이다. §~1, 5의 가군표현 (3)으로도 이를 쉽게 검산할 수 있으며, 다음을 얻는다. $
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
$ 또는 적당히 곱하면 $
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu)
$

이제 $\mathsf{P}$를 법 $2$의 잉여류체에 부정원 $\lambda$ 하나를 첨가하여 얻고, 아이디얼 $
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
$ 를 바탕으로 삼자. 위에 준 기본인자형에서 $\mu=\lambda$로 특수화하면 $
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2)
$ 를 얻는다. $t_{12}=(0)$, $t_{22}=(1)$로 두면 소함수 $x_2^2+\lambda$가 되므로 이것은 소함수이다. 그러나 $\bar{\frakq}$는 $(y_1+y_2)^2$을 포함하지만 $(y_1+y_2)$는 포함하지 않으므로 진으뜸이다. $\bar{\frakq}$에 따른 잉여류 가운데 $\mathsf{P}$에 관하여 선형독립인 것의 수가 4이므로, 노름은 $P^{(2)}$의 제곱, 곧 $p$제곱과 같아야 한다.

정리 XIV의 이 마지막 유사물이 언제나 성립하지는 않음을 다음 예가 보여 준다. $\mathsf{P}$를 법 $3$의 잉여류체에 부정원 $\lambda$를 첨가하여 얻고, $
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
$ 를 바탕으로 삼자. 그러면 위와 같이 진으뜸아이디얼이다. $y_2^3+\lambda$도 $\bar{\frakq}$로 나누어짐을 고려하면 기본인자형은 $
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3
$ 이므로 소함수이다. 그러나 $\bar{\frakq}$에 따른 선형독립인 잉여류가 여섯 개이므로 노름은 $P^{(2)}$의 제곱이다. 따라서 여기서는 기본인자형의 $p^g$제곱이 나타나지 않는다.

첫 예는 비완전체를 계수영역으로 삼으면 대수적 수체에서와 똑같이 1보다 높은 차수의 소아이디얼들이 나타날 수 있고, 이때 $p^g$를 소아이디얼의 차수라고 불러야 함을 보여 준다. 뒤의 예들은 분기아이디얼의 유사물, 곧 한 소수가 한 소아이디얼의 더 높은 거듭제곱인 으뜸아이디얼로 나누어지는 현상으로 보아야 한다. 주 $^{10)}$에서 보였듯 기본인자형은 대수적 수체에서 한 아이디얼로 나누어지는 가장 작은 유리정수에 대응하기 때문이다.

\subsection*{§~7. 절대소아이디얼.}

$\mathsf{P}$의 원소를 계수로 하는 소아이디얼은, $\mathsf{P}$를 확대하여 얻을 수 있는 대수적으로 닫힌 체 $\mathsf{A}$에서도 소아이디얼로 남으면 \emph{절대소아이디얼}이라 한다\footnote{잘 알려졌듯 대수적으로 닫힌 체란 \emph{한} 부정원의 모든 다항식이 일차인자들로 분해되는 체이다. 임의의 체에 속하는 대수적으로 닫힌 체의 존재와 본질적 유일성은 Steinitz를 보라.}. 이에 대응하여 $\mathsf{P}$의 원소를 계수로 하는 소함수 ${P}$는, ${P}$가 \NFolio{24}{259}$\mathsf{A}$에서도 소함수로 남으면 \emph{절대소함수---절대기약다항식}---이라 한다. 절대소아이디얼의 특징은 다음 정리가 준다.

\emph{정리 XV.} \emph{한 절대소아이디얼의 필요충분조건은 $u$들에 대하여 정수적이고 원시적이라고 가정할 수 있는 그 기본인자형이 $x$와 $u$의 다항식으로서 절대소함수인 것이다. 기본인자형은 노름과 같으므로 이 조건을 노름으로 진술해도 된다.}

증명을 위해 먼저 계수영역을 대수적으로 확대해도 일반적으로 노름과 기본인자형은 그대로 유지됨을 주목한다. 개별 인자 $R^{(i)}$, 또는 $E^{(i)}$은 다항식 의미의 최대공약수로 정의되며, 이 성질은 계수영역의 대수적 확대 아래에서도 유지되기 때문이다. 따라서 $\mathsf{P}$에서 $\mathsf{A}$로 넘어갈 때도 $P^{(i)}$은 $\frakp$의 기본인자형으로 남는다. 이는 계수영역을 완전체로 바꾸는 것이다. 대수적으로 닫힌 체는 정의에서 곧바로 알 수 있듯 완전체이기 때문이다. 따라서 정리 XIII에 따라 $\frakp$가 절대소아이디얼일 필요충분조건은 $P^{(i)}$이 $\mathsf{A}(u)$에 관하여 소함수인 것이다. $P^{(i)}$을 $u$들에 대하여 정수적이고 원시적이라고 가정하면, 이는 $x$와 $u$의 다항식으로서 절대소함수라는 뜻이다. 동시에 $\mathsf{A}$를 계수영역으로 삼는 순간 정리 XIII에 따라 $P^{(i)}$은 $\frakp$의 노름과도 같다. 앞서 말한 바에 따라 $\mathsf{P}$를 바탕으로 삼아도 똑같이 성립한다. 이로써 정리 XV를 증명하였다.

이제 한 (유한) 대수적 수체 $\mathfrak K$의 원소를 계수로 하는 \emph{절대소함수} ${P}$에 대해서는, ${P}$가 $\mathfrak K$\emph{의 모든 소아이디얼을 법으로 하여 소함수로, 더 정확히는 절대소함수로 남으며, 많아야} $\mathfrak K$\emph{의 유한개의 소아이디얼만 예외}라는 정리\footnote{A.~Ostrowski: 앞의 글(주 $^{21)}$), 296쪽의 보조정리. 더 간단한 증명은 E.~Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 26--33쪽, 7항에 있다.}가 성립한다. 이 정리를 절대소아이디얼로 옮기는 데에는 다음이 바탕이 된다.

\emph{정리 XVI.} \emph{계수영역으로 한 체 대신 한 (유한) 대수적 수체 $\mathfrak K$의 모든 대수적 정수의 환 $\mathfrak o^*$을 바탕으로 삼으면, 한 다항식아이디얼의 노름과 기본인자형은 $\mathfrak K$의 모든 소아이디얼을 법으로 하여 노름과 기본인자형으로 유지되며, 많아야 $\mathfrak K$의 유한개의 소아이디얼만 예외이다.}

증명을 위해 §~1, 1의 다항식영역을 조금 바꾸어야 한다. $\bar{\mathfrak{J}}$는 \NFolio{24}{260}$y_1,\ldots,y_n$의 모든 다항식 가운데 계수가 $\mathfrak o^*$, 곧 $\mathfrak K$의 대수적 정수인 것들로 이루어진다고 하자. $\mathfrak{J}$의 계수영역은 $\mathfrak o^*[u]$, 곧 계수가 $\mathfrak o^*$인 $u$들의 모든 다항식으로 이루어져 있다고 하자. $\bar{\frakm}$이 $\bar{\mathfrak{J}}$의 아이디얼이면 변환 (1)에 따라 $\mathfrak{J}$의 변환된 아이디얼 $\frakm$으로 간다. 노름을 만들 때 $\mathfrak o^*[u]$의 유한개 다항식만 분모에 나타남을 보이면 정리 XVI가 곧바로 따른다.

우선 §~1, 5의 가군표현 (3)으로 개별노름을 만드는 것은 $x_{i-1}$에 관하여 정칙인 다항식 $C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{낮은 차수의 항}$ 을 법으로 $x_{i-1}$의 거듭제곱들을 환원하는 것으로 귀착됨을 주목한다.\footnote{H.-N., §~4를 보라.} 여기서 $C^{(i-1)}$의 모든 계수, 특히 $U_{i-1}$을 $\mathfrak o^*[u]$의 원소라고 가정할 수 있다. $x_1,\ldots,x_{i-1}$을 차례로 환원하므로, $x$에 대하여 정수적인 가군표현은 분모에 나타나는 거듭제곱곱 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$만 제외하면 $\mathfrak o^*[u]$에서도 정수적이다. 그런데 $u$의 다항식으로 본 곱 $U_1U_2\cdots U_n$의 계수들은 $\mathfrak K$의 한 아이디얼 $\mathfrak r^*$을 정하고, 이는 $\mathfrak K$의 유한개 소아이디얼로만 나누어진다. 이 유한개와 다른 $\frakp^*$를 택하고 $\frakp^*$에 따른 잉여류체를 계수영역으로 삼으면, $\mathfrak o^*$의 각 수를 $\frakp^*$에 따른 그 잉여류로 바꾸기만 하여 원래 가군표현이 유지된다.

나아가 노름과 기본인자형은 $\mathfrak o^*[u]$의 인자를 제외하고만 정해지므로, $\mathfrak o^*[u]$에 관해서도 $\frakm$으로 나누어진다고 가정할 수 있다. 이 가정 아래 이를테면 $R^{(i)}=V_i(u)x_i^{l}+\hbox{낮은 차수의 항}$ 이라 하자. 그러면 $C^{(i-1)}$이 정하는 랭크 $\rho$의 가군 $\mathfrak M_{i-1}^*$의 모든 $\rho$차 행렬식을 나눌 때, 분모에는 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ 외에 $V_i$의 거듭제곱만 나타난다. 따라서 $\frakp^*$를, $V_1V_2\cdots V_n$이 정하는 $\mathfrak K$의 아이디얼을 나누는 $\mathfrak K$의 유한개의 소아이디얼과도 다르게 택하면, $\frakp^*$에 따른 잉여류체를 계수영역으로 바탕에 둘 때 $R^{(i)}$은 이 행렬식들의 공약수로 남고 $\mathfrak M_{i-1}^*$의 랭크도 유지된다. $C^{(i)}$이 $\mathfrak M_{i-1}^*$의 한 $\rho$차 행렬식이었기 때문이다. 끝으로 $R^{(i)}$이 매번 최대공약수로 남도록 $\frakp^*$를 더 골라야 한다. $D^{(i)}$이 $\mathfrak M_{i-1}^*$의 모든 $\rho$차 행렬식을 두루 돌게 하자. 그러면 가정에 따라 $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$ 이 되고, \NFolio{24}{261}여기서 $T^{(i)}$들은 다항식의 뜻에서 $x$를 포함하는 공약수를 갖지 않는다. 따라서 모든 $T^{(i)}$에서 유도된 아이디얼은 다항식 $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{낮은 차수의 항},\ W_i\ne0$ 을 포함한다. 이때 $G^{(i+1)}$을 $x_{i+1}$에 관하여 정칙이라고 가정할 수 있음은, 변환 (1)을 새로운 부정원을 계수로 하는 $x_{i+1},\ldots,x_n$의 변환과 합성해 보면 드러난다. 그러므로 $\frakp^*$를, $W_1W_2\cdots W_n$이 정하는 $\mathfrak K$의 아이디얼을 나누는 유한개의 소아이디얼과도 다르게 택하면, $\frakp^*$에 따른 잉여류체를 계수영역으로 바탕에 둘 때 실제로 $R_\frakm$은 노름으로 유지된다. 완전히 이에 대응하여 $\frakp^*$를 더 골라 $E_\frakm$도 기본인자형으로 유지되게 할 수 있다. 이로써 정리 XVI이 증명되었다.

정리 XV와 XVI에서, \emph{절대소함수에 관한 정리의 일반화}로서, 그리고 이 정리를 이용하여 다음이 따라온다.

\emph{정리 XVII.} \emph{$\frakp$가 한 (유한) 대수적 수체 $\mathfrak K$의 정수를 계수로 하는 절대소아이디얼이면, $\frakp$는 $\mathfrak K$의 모든 소아이디얼을 법으로 하여 소아이디얼로, 더 정확히는 절대소아이디얼로 남으며, 많아야 $\mathfrak K$의 유한개의 소아이디얼만 예외이다.}

증명을 위하여 $\frakp$의 노름 $R_\frakp$를 정리 XVI에서처럼 $\mathfrak o^*[u]$에 관해서도 $\frakp$로 나누어지도록 택하자. 그러면 $R_\frakp=T(u)P^{(i)}(x)$이 되고, 여기서 $P^{(i)}(x)$는 $u$들에 대하여 정수적이고 원시적이라고 가정할 수 있다. 따라서 $P^{(i)}$은 정리 XV에 따라, $\mathfrak K$의 원소를 계수로 하는 $u$와 $x$의 다항식으로 볼 때 절대소함수가 된다. 절대소함수에 관한 정리에 따라 $P^{(i)}$은 이 성질을 $\mathfrak K$의 모든 소아이디얼을 법으로 하여 유지하며, 많아야 $\mathfrak K$의 유한개의 소아이디얼만 예외이다. 따라서 $\frakp^*$를 이 유한개의 소아이디얼과 다르게, 그리고 정리 XVI에 따라 $\mathfrak K$의 다른 유한개의 소아이디얼과도 다르게 택하면, $P^{(i)}$은---$\mathfrak o^*$의 원소인 그 계수들을 $\frakp^*$에 따른 해당 잉여류로 바꾸어---$\frakp^*$에 따른 잉여류체를 계수영역 $\mathsf{P}$로 바탕에 둘 때 $\frakp$의 노름이 되고, 이 노름은 절대소함수가 된다. 그러므로 $\mathsf{P}$를 계수영역으로 바탕에 두면 $\frakp$는 정리 XV에 따라 절대소아이디얼로 남는다. 이로써 정리 XVII이 증명되었다.

\begin{center}
괴팅겐, 1923년 5월 8일.\\[1em]
(1923년 3월 9일 접수.)
\end{center}

\PaperStart{25}{1924}{소거론과 아이디얼론}\NFolio{25}{116}
\section*{25. 소거론과 아이디얼론}

\begin{center}
J.~Ber. d. DMV 33 (1924), 116--120쪽
\end{center}

\setcounter{footnote}{0}

\begin{center}
1923년 9월 25일 마르부르크에서 한 강연.\srcfn{1)}{상세한 서술과 참고문헌은 Math. Ann. 90 및 곧 출판될 논문에 있다.}\\[0.5em]
에미 뇌터 (괴팅겐)
\end{center}

이 글에서는 소거론을 일변수 다항식의 영점이론과 완전히 나란하게 세울 수 있음을 보이고자 한다. 이 구성은 \emph{Hentzelt}의 소거론을 \emph{Steinitz}가 전개한 체론의 방법 및 내가 스스로 전개한 아이디얼론의 방법과 결합하는 데 바탕을 둔다.

먼저 일변수 다항식의 경우에 문제를 개괄하겠다. 계수영역으로는 고정된 체 $P$를 시종일관 택하며, 소함수 등의 개념은 이 체를 기준으로 한다. $P$는 Steinitz의 의미에서 추상적으로 정의된 체여도 되고, 물론 특수한 경우에는 유리수체 또는 예전 소거론에서 일반적으로 가정하던 모든 복소수의 체와 같아도 된다. 일변수 다항식의 영점이론은 다음 네 단계로 나뉜다.

1. \emph{분해정리.} 이 정리는 문제를 소함수, 곧 $P$에서 기약인 다항식에 관한 문제로 환원한다. 실제로 \[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\] 에서 $p(x)$들이 서로 다른 소함수이고 $q(x)$들이 따라서 “극대 으뜸함수”라면, $a(x)$는 소함수 $p(x)$들의 모든 영점에서, 그리고 오직 그 영점들에서만 0이 된다.

2. \emph{소함수 $p(x)$의 영점체 구성.} $\alpha$를 $p(x)$의 한 영점이라고 할 때, \emph{Steinitz}에 따라 그러한 영점체 $\mathfrak K=P(\alpha)$를 $p(x)$의 잉여류체 $(\mathfrak K)$와 동형인 $P$의 \NFolio{25}{117}확대체로 언제나 구성할 수 있다. 거꾸로 $P$의 어떤 확대체 안에 있는 영점체도 잉여류체 $(\mathfrak K)$와 동형이다. 따라서 영점체와 잉여류체는 추상적으로 동일하다.

3. \emph{$p(x)$가 정하는 Galois 체에서 $p(x)$를 일차인수들로 분해하기.} 2의 구성을 반복하면 본질적으로 유일하게 정해지는 Galois 체 $P(\alpha_1,\ldots,\alpha_m)$에 이른다. 이 체는 $p(x)$가 일차인수들로 분해되기에 꼭 충분한 체이다.

4. \emph{원래 다항식 $a(x)$에서 중복도의 의미.} 1, 2, 3에 의해 임의의 다항식 $a(x)$의 영점 문제와 그에 대응하는 일차인수분해가 해결된다. 이때 각 으뜸함수 $q(x)$의 차수, 곧 $q(x)$에 대한 잉여류들 가운데 $P$에 관하여 선형독립인 것들의 수를 중복도로 볼 수 있다. 계수영역 $P$이 대수적으로 닫혀 있는 경우에는 $p(x)$들이 일차식이 되므로, 이 수는 바로 영점의 중복도와 같아진다.

이제 일반적인 소거론으로 넘어가자. 즉 $P$의 원소를 계수로 하는 $x_1,\ldots,x_n$의 모든 다항식의 영역 $\mathfrak{J}$를 바탕으로 삼는다. 그러면 소거론은 이 다항식영역의 \emph{한 아이디얼의 영점에 관한 이론}으로 정의할 수 있다. 여기서 아이디얼 $\mathfrak a$란 통상적인 뜻대로, $f$와 $g$와 함께 $f-g$도, $f$와 함께 $Af$도 $\mathfrak a$에 속하는 다항식들의 계를 말한다. 이때 $A$는 $\mathfrak{J}$의 임의의 다항식이다. $\mathfrak a$의 영점이란 $P$의 어떤 확대체에 속하는 값의 계 $\alpha_1,\ldots,\alpha_n$로서, 아이디얼에 속하는 모든 다항식 $f$에 대하여 $f(\alpha)$가 0이 되는 것을 말한다. $f_1,\ldots,f_t$가 언제나 존재하는 $\mathfrak a$의 아이디얼 기저를 뜻하면---곧 $\mathfrak a$의 모든 $f$에 대하여 $f=A_1f_1+\cdots+A_tf_t$이 성립하면---, $\mathfrak a$의 영점은 분명히 $f_1,\ldots,f_t$의 영점과 같다. 거꾸로 유한개의 다항식으로 이루어진 모든 계는 그것에서 유도된 아이디얼의 기저로 볼 수 있으므로, 위에서 소거론에 대하여 준 영점의 정의는 통상적인 정의와 같지만, 한 기저를 임의로 특별히 택하는 데 있는 어려움을 피한다. 일변수 다항식에서는 주아이디얼만을 다루므로 이런 어려움이 나타나지 않는다. 기저다항식이 단위원---$P$의 원소---인 인자를 제외하고 유일하게 정해지기 때문이다. 그러나 이 경우에도 아이디얼의 관점은 더 정확한 통찰을 줄 것이다.

소거론도 일변수의 경우와 마찬가지로 네 단계로 나뉜다.

I. \emph{분해정리}---곧 \NFolio{25}{118}아이디얼을 극대 으뜸성분들로 나타내는 것---. 이 정리는 문제를 소아이디얼에 관한 문제로 환원하게 해 준다. 이때 한 아이디얼은, 적어도 한 인자를 나눌 때에만 한 곱을 나누면 소아이디얼이라 하고, 적어도 한 인자 또는 각 \protect\Example{80}인자의 한 거듭제곱을 나눌 때에만 한 곱을 나누면 으뜸아이디얼이라 한다. 각 으뜸아이디얼 $\mathfrak q$에는 단 하나의 연관 소아이디얼 $\mathfrak p$가 있어서, 이는 $\mathfrak q$의 약수이고 그 한 거듭제곱은 $\mathfrak q$로 나누어진다. 최소공배수로서 다음 표현이 성립한다. \[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\] 여기서 $\mathfrak q$들은 극대 으뜸성분이다. 즉 각 $\mathfrak q$는 으뜸이지만 임의의 두 $\mathfrak q$의 최소공배수는 으뜸이 아니다. 또한 일반성을 잃지 않고, 어느 $\mathfrak q$도 나머지 것들의 최소공배수를 나누지 않는다고, 따라서 어느 $\mathfrak q$도 단순히 생략할 수 없다고 가정해도 된다. $\mathfrak p$들은 $\mathfrak q$들의 연관 소아이디얼이다. 그런데 $\mathfrak q$들은 그렇지 않지만, 그 연관 소아이디얼 $\mathfrak p$들은---그리고 여기에 일변수의 경우와의 유사성이 있다---$\mathfrak a$에 의하여 유일하게 정해진다. 그리고 각 $\mathfrak p$는 $\mathfrak a$의 약수이고 거꾸로 $\mathfrak p$들의 한 거듭제곱곱은 $\mathfrak a$로 나누어지므로, 아이디얼의 영점들은 그 연관 소아이디얼들의 영점들과 일치한다.

II. \emph{소아이디얼 $\mathfrak p$의 영점체 구성.} 한 소아이디얼에 대한 잉여류들은 정의에 따라 영인자가 없는 환을 이루고, 이 환은 $\mathfrak p$가 단위아이디얼과 다르기만 하면 영원소와 다른 원소를 적어도 하나 포함한다. 따라서 이 환은 몫을 만듦으로써 $\mathfrak p$의 잉여류체 $(\mathfrak K)$로 확대할 수 있다. $(\mathfrak K)$와 동형인 $P$의 확대체 $\mathfrak K$을 언제나 구성할 수 있으며, 이것은 $\mathfrak p$의 영점체가 된다. 즉 $\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$이 되고, 여기서 $\alpha_1,\ldots,\alpha_n$은 $\mathfrak p$의 한 영점을 뜻한다. 이때 $\mathfrak K$은 $P$에 관하여 초월 차수 $k(0\leqq k<n)$을 갖는다. 곧 $P$에 관하여 대수적으로 독립인 원소 $k$개를 포함하지만, 임의의 $(k+1)$개 원소는 $P$에 관하여 대수적으로 종속이 된다. 거꾸로 $P$의 어떤 확대체 안에 있는 초월 차수 $k$의 모든 영점체는 잉여류체 $(\mathfrak K)$와 동형이 된다. 따라서 초월 차수 $k$의 영점체와 잉여류체는 추상적으로 동일하다.

III. \emph{$\mathfrak p$가 정하는 Galois 체에서 $\mathfrak p$의 노름을 일차인수들로 분해하기.} 변수 $x_1,\ldots,x_n$이 원래 변수 $y_1,\ldots,y_n$에서 부정원을 계수로 하는 선형변환에 의하여 생겨났다고 가정하면, 초월 차수 $k$의 영점체 $\mathfrak K$을 $P(x_{i+1},\ldots,x_n)$의 유한 대수적 확대체로 볼 수 있다 $(k=n-i)$. \NFolio{25}{119}따라서 $P(x_{i+1},\ldots,x_n)$에 관한 Galois 체 $\overline{\mathfrak K}$로 넘어갈 수 있으며, 이 체에서 영점 $\alpha_i$를 갖는 소함수 $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$가 일차인수들로 분해된다. 이 소함수 $P^{(i)}$는 원래 변수 $y$로 돌아가면 기본방정식의 역할을 한다. 실제로 $\alpha_i$는 기본형식 $u_1\beta_1+\cdots+u_n\beta_n$와 같아지며, 여기서 $\beta$는 매개변수 $x_{i+1},\ldots,x_n$에 대수적으로 종속인, $y$들에서의 한 영점계를 뜻한다. 따라서 일차인수분해는 모든 영점에 걸친 곱을 준다. 그런데 소함수 $P^{(i)}$ 또는 그 한 거듭제곱은 $\mathfrak p$의 노름 $N(\mathfrak p)$으로도 볼 수 있다. 곧 $\mathfrak p$를 $x_1,\ldots,x_{i-1}$의 거듭제곱곱들에 관한 선형형식들의 가군으로 보고, $P$ 대신 $P(x_{i+1},\ldots,x_n)$를 계수영역으로 바탕에 두며, 노름을 모든 기본인자---그 가운데 유한개만이 단위원과 다르다---의 곱으로 정의하면 된다. 이때 계수영역이 완전체 $P$이면 언제나 $N(\mathfrak p)$은 $P^{(i)}$와 같아지고, 비완전체이면 노름으로 $P^{(i)}$의 한 거듭제곱이 나타날 수 있다.

IV. \emph{원래 아이디얼의 노름과 중복도의 의미.} 이에 대응하여 아이디얼 $\mathfrak a$를 차례로 $x_1,\ldots,x_{i-1}$의 거듭제곱곱들에 관한 선형형식들의 가군으로 보면 $(i=1,2,\ldots n)$, 이 가군은 $P(x_{i+1},\ldots,x_n)$를 바탕으로 삼을 때 매번 단위원과 다른 기본인자를 유한개만 가짐을 보일 수 있다. 이 유한성 조건은 아이디얼 기저의 존재에서 따라오는 것이다. 매번 유한개인 이 기본인자들의 곱이 개별노름을 주고, 노름 $N(\mathfrak a)$은 모든 개별노름의 곱으로 정의된다. $N(\mathfrak a)$의 극대 으뜸인수 $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$들은 $\mathfrak a$의 연관 소아이디얼 $\mathfrak p$들과 일대일로 대응하는데, 이때 $Q^{(i)}$는 $P^{(i)}$의 한 거듭제곱이 되고, 여기서 $P^{(i)}$는 (또는 경우에 따라 $P^{(i)}$의 한 거듭제곱은) $\mathfrak p$의 노름 $N(\mathfrak p)$을 뜻한다. 따라서 분해 \[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\] 가 나오며---여기서 경우에 따라 $N(\mathfrak p)$는 최고 기본인자 $E(\mathfrak p)=P^{(i)}$로 바꾸어야 한다---, 이로써 I, II, III에 따라 $\mathfrak a$의 모든 영점에 대하여 노름의 일차인수분해가 이루어졌다. $\mathfrak a$의 각 소아이디얼 $\mathfrak p$에 대응하는 영점들의 중복도로는 $Q^{(i)}$의 차수를 볼 수 있으며, 이 차수는 $P(x_{i+1},\ldots,x_n)$에 관하여 선형독립인 잉여류들의 수로 해석된다. 더 정확히는, $\mathfrak p$와 더 높은 차원의 소아이디얼들에 의하여 유일하게 정해지는, 분해의 어떤 고립성분들의 잉여류, 곧 $\mathfrak p$가 정하는 $i$단계 \NFolio{25}{120}기초아이디얼의 성분에 따른 $(i-1)$단계 기초아이디얼의 잉여류를 말한다. 뒤의 성분은 $\mathfrak p$와 더 높은 차원의 모든 소아이디얼을 연관 소아이디얼로 갖고, 앞의 기초아이디얼은 더 높은 차원의 소아이디얼들만을 갖는다.

여기서도 주아이디얼로 넘어가면 \emph{일변수의 경우의 배치}를 완전하게 얻는다. 1의 분해는 $a(x)$를 기저다항식으로 보느냐 노름으로 보느냐에 따라 두 분해로 갈라진다. 하나는 I에 따라 주아이디얼을 극대 으뜸성분들의 최소공배수로 나타내는 것이며, 여기서는 소아이디얼들의 거듭제곱곱으로 나타내는 것과 같다. 다른 하나는 IV에 따라 노름을 각 소아이디얼의 노름들의 거듭제곱곱으로 분해하는 것이다. 2에서 영점체를 구성한다는 것은 실제로 $p(x)$가 정의하는 소아이디얼의 영점체를 구성한다는 뜻이고, 3에서는 노름을 일차인수들로 분해한다. 4의 중복도 정의는 IV의 정의에 포함된다. 일변수에서는 0단계 기초아이디얼이 단위아이디얼과 같고, 1단계 기초아이디얼이 이미 아이디얼 자체와 같아지기 때문이다.

\emph{통상적인 소거론 안에서의 배치}는 아이디얼의 노름이 종결식의 의미를 갖는다는 것으로 주어진다. 따라서 이 관점에서 소거론의 옛 문제는 다항식영역의 아이디얼론의 한 부분, 곧 아이디얼의 분해정리뿐 아니라 그 노름의 분해와 두 분해의 관계를 다루는 부분이 된다.

\begin{center}
(1923년 10월 19일 접수.)
\end{center}

\PaperStart{26}{1924}{대수적 수체에서 아이디얼론의 추상적 구성}\NFolio{26}{102}
\section*{26. 대수적 수체에서 아이디얼론의 추상적 구성}

\begin{center}
J.~Ber. d. DMV 33 (1924), 102쪽
\end{center}

4. E.~Noether (괴팅겐): \emph{대수적 수체에서 아이디얼론의 추상적 구성}

대수적 수체에서의 아이디얼론과 완전히 동치이고, 따라서 그러한 아이디얼론을 갖는 모든 환을 특징짓는 추상적 성질들이 제시되었다. 그것들은 단위원을 갖고 영인자가 없는 환들로서 이중사슬조건이 \protect\Example{15}성립하는 것들이다. 즉, 아이디얼들의 \protect\Example{14}모든 약수사슬은 유한 \protect\Example{100}단계에서 멈추고, 영아이디얼과 다른 각 아이디얼을 \protect\Example{109}법으로 한 모든 배수사슬도 마찬가지로 유한 단계에서 멈춘다. 또한 이 환들은 그 분수체 안에서 정수적으로 닫혀 있다. 마지막 가정을 버리면 유한 오더에서의 아이디얼론에 관한 정리들이 얻어지며, 그 일부는 이미 Dedekind(제3판)에 증명 없이 실려 있다.

상세한 논의는 Mathematische Annalen에 게재될 예정이다.

\PaperStart{27}{1925}{아이디얼론에서의 Hilbert 수}\NFolio{27}{101}
\section*{27. 아이디얼론에서의 Hilbert 수}

\begin{center}
J.~Ber. d. DMV 34 (1925), 101쪽
\end{center}

--- E.~Noether: 아이디얼론에서의 Hilbert 수. 일반적으로 Hilbert 수란 아이디얼의 잉여류를 세는 데 관계되는 수를 말한다. Hilbert 자신은 \protect\Example{7}“특성함수”에서, 다항식영역의 아이디얼에 대해 매번 어떤 한계부터 선형독립인 잉여류의 정확한 수를 주는 함수를 제시했다. 더 낮은 차수에 대해서는 Macaulay가 이 함수를 생성함수로 보완했고, Ostrowski가 그것을 명시적으로 계산할 수 있었다. 그런데 Macaulay는 또 다른 종류의 수들도 제시했으며, 이 수들은 추상적으로 정식화할 수 있기 때문에 일반 아이디얼론에 가장 본질적인 것으로 드러났다. 일반 분해정리에 따라 으뜸아이디얼 $\mq$에 대해서만 정의하면 충분하다. 여기서 말하는 수는 연관 소아이디얼 $\mpideal$의 잉여류체에 관하여 선형독립인 잉여류의 수이다. 이 수들은 각각 $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$의 기약 성분의 수로 주어지는 부분계들로 나뉜다. $i$번째 부분계의 수는 $\mq/\mpideal^i$에서 $\mq/\mpideal^{i-1}$까지 이르는 합성열의 항의 수로도 특징지어진다. 전체 합성열과 그 Hilbert 수들은, 일반적인 경우---예컨대 대수적 수체의 유한 오더에서---더 이상 성립하지 않는, 으뜸아이디얼을 소아이디얼의 거듭제곱으로 나타내는 표현에 상당하는 것을 이룬다.

\PaperStart{28}{1925}{군 지표와 아이디얼론}\Example{38}\NFolio{28}{144}
\section*{28. 군 지표와 아이디얼론}

\begin{center}
J.~Ber. d. DMV 34 (1925), 144쪽
\end{center}

3. E.~Noether (괴팅겐): \emph{군 지표와 아이디얼론}

Frobenius의 군 지표 이론, 즉 유한군의 표현론은 완전가약환인 군환의 아이디얼론으로 이해된다. 따라서 완전가약환의 덧셈 분해에 관한 동형 정리들을 일반적으로 전개한다. 직접 분해 불가능한 단순 아이디얼들의 직합으로 나타내는 방법은 동형을 제외하면 유일하며, 동일한 양쪽 아이디얼에 속하는 분해 불가능한 한쪽 아이디얼들은 서로 동형이다. 그러므로 서로 동형인 아이디얼들을 하나의 류로 묶으면, 서로 다른 분해 불가능 아이디얼류의 수는 양쪽 분해 불가능 아이디얼의 수와 같다.

완전가약인 초복소수계, 특히 군환으로 특수화하면, 분해 불가능 아이디얼류와 기약 표현류가 서로 일대일로 대응한다. 또한 양쪽 분해 불가능 아이디얼과 지표가 서로 대응하며, 한 양쪽 아이디얼의 덧셈적 분해 불가능 성분 수는 그 분해 불가능 아이디얼의 랭크와 같다. 이로써 Frobenius의 이론은 이 틀 안에 자리 잡는다.

자세한 논의는 Math. Ann.에 게재될 예정이다.

\PaperStart{29}{1926}{표수 p인 유한 선형군의 불변식의 유한성 정리}\NFolio{29}{28}
\section*{29. 표수 $p$인 유한 선형군의 불변식의 유한성 정리}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926, 28--35쪽
\end{center}

\setcounter{footnote}{0}

\begin{center}
지은이\\[0.5em]
\textbf{에미 뇌터} (괴팅겐)\\[1em]
1926년 7월 30일 회의에서 R.~Courant가 제출.
\end{center}

이하에서 나는 선형 치환의 유한군에 대한 불변식의 잘 알려진 유한성 정리\PairedNote{\Here-p29-p28-n1}{1)}{초등적인 유한성 증명은 E.~Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916), 89--92쪽을 참조하라.}가 계수 영역으로 보통의 수체 대신 임의의 체, 따라서 특히 표수 $p$인 체\PairedNote{\Here-p29-p28-n2}{2)}{체론의 개념에 대해서는 E.~Steinitz, Algebraische Theorie der Körper. J. f. M. 137 (1910), 167--309쪽을 참조하라. 표수는 §~4, 근체는 §~12, 분수체는 §~3에 있다.}를 택하는 경우에도 성립함을 보인다. 그러나 군의 위수가 $p$로 나누어지는 순간 기존의 유한성 증명들은 작동하지 않는다. 더 깊은 산술적 사실, 곧 지금까지 표수 0에 대해서만 알려져 있던 다음 명제를 이용해야 한다.

\emph{유한성 판정기준}\PairedNote{\Here-p29-p28-n3}{3)}{E.~Noether, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver. 32 (1923), 177--184쪽, 3항, 정리 4 및 그곳에 제시된 문헌을 참조하라. 그 판정기준의 마지막 문장에는 “$\mathfrak R$에 관한 가군 기저”(정수적 원소들의 기본계)라고 잘못 적혀 있으며, “$\mathfrak R$의 어떤 부분환에 관한 가군 기저”가 옳다.}: 체의 계수를 갖는 다항식, 더 일반적으로는 유리함수로 이루어진 정역 $\mathfrak J$가 유한한 것은, $\mathfrak J$ 안에 유한 부분환 $\mathfrak R$이 포함되어 있고 $\mathfrak J$가 $\mathfrak R$에 대해 정수적일 때 그리고 그때에 한한다. 그러면 $\mathfrak R$의 모든 정기저에 $\mathfrak R$의 어떤 부분환에 관한 $\mathfrak J$의 가군 기저를 덧붙이면 $\mathfrak J$의 정기저가 된다.

그 자체로 독립적인 관심을 끄는 이 판정기준은 유리 기저의 존재와, 유한 확대의 정수적 원소들로 \protect\Example{101}넘어갈 때 약수사슬조건이 \NFolio{29}{29}보존된다는 사실에 기초한다. 이 두 번째 정리는 바로 앞의 Artin과 v. d. Waerden의 논문에서 임의의 표수에 대해 증명되었지만, 원래의 영역에 관한 어떤 유한성 가정 아래에서만 증명되었다. 그 가정은 유한군의 경우에 충족된다(근환이 유한 확대를 이룬다). 나는 임의의 체를 계수 영역으로 하는 경우에 유리 기저가 존재함을 증명한다. 이로써 위의 제한 아래에서 유한성 판정기준을 증명할 수 있다.

유한군의 불변식이 유한성 판정기준을 만족한다는 사실은 대칭함수의 원리에 기초한다. 그러나 표수 0에서는 Galois 분해식의 계수들이 이미 정기저를 주는 반면, 일반적인 경우에는 그 계수들이 유한성 판정기준에서 요구하는 유한 부분환만을 생성한다. 이 유한 부분환의 존재로부터 같은 논법에 따라 “상대” 불변식과 “모듈러” 불변식의 유한성이 따라온다.

여기서 다루는 불변식에는 Dickson과 그 학파\PairedNote{\Here-p29-p29-n1}{1)}{Dickson, On Invariants and the Theory of Numbers. The Madison Colloquium 1913을 참조하라. 그 이후의 문헌은 그때부터 출간된 Transactions of the American Mathematical Society의 여러 권에 실려 있다.}가 다룬 “법 $p$의 사영 불변식”이 특수한 경우로 포함된다. 이 경우 모듈러 불변식에 대해서는 유한성 정리가 알려져 있었지만, 일반적인 “형식적” 불변식에 대해서는 알려져 있지 않았다.

\subsection*{§~1. 유한성 판정기준.}

1. \emph{유리 기저의 존재 정리. 제1형식:} 체 $\mathsf{P}$의 원소를 계수로 하는, $n$개의 부정원의 유리함수들로 이루어진 임의의 계 $S$는 \emph{유한 유리 기저}를 갖는다. 즉 계의 모든 함수를 \(\mathsf{P}\)의 원소를 계수로 하여 유리적으로 나타낼 수 있게 하는 유한 개의 함수가 계 안에 있다.

\emph{제2형식:} $\mathfrak K$를 \protect\Example{112}$\mathsf{P}$와 $\mathsf{P}(x_1,\ldots,x_n)$ 사이의---여기서 $x_1,\ldots,x_n$은 부정원을 뜻한다---초월 \protect\Example{103}차수 $t\leqq n$인 중간체라 하고, $y_1,\ldots,y_t$를 $\mathfrak K$의 기약계\PairedNote{\Here-p29-p29-n2}{2)}{Steinitz의 용어로, 대수적으로 독립인 함수들로 이루어진 계를 기약계라 한다. 적어도 $t$개의 원소로 이루어진 기약계를 하나 포함하지만 그보다 많은 원소로 이루어진 기약계는 포함하지 않는 계를 초월 차수 $t$의 계라 한다. 이하에서 쓰는 기약계에 관한 간단한 정리들은 Steinitz, §~22를 참조하라.}라 하자. 그러면 $\mathfrak K$는 $\mathsf{P}(y_1,\ldots,y_t)$의 \emph{유한} 대수적 확대가 된다.

두 형식은 실제로 동치다. 모든 중간체에 대해 유리 기저의 존재를 증명하면 충분하다. 계 $S$에서 \NFolio{29}{30}유도된 체는 그러한 중간체 $\mathfrak K$가 되고, 그 유리 기저는 곧바로 $S$의 유리 기저를 주기 때문이다. $\mathfrak K$의 모든 원소가 $S$의 유한 개 함수의 유리식 결합이 되는 것이다. 한편 제2형식에 따르면, $\mathfrak K$ 안의 임의의 기약계 $y_1,\ldots,y_t$에 $\mathfrak K$를 $\mathsf{P}(y_1,\ldots,y_t)$의 유한 확대가 되게 하는 유한 개의 함수를 덧붙이면 그러한 유리 기저를 얻는다. 반대로 제1형식에 따라 $\mathfrak K$의 유리 기저가 주어졌다면, 초월 차수의 정의에 의해 각 기저 원소는 $\mathsf{P}(y_1,\ldots,y_t)$ 위에서 대수적이어야 한다. 따라서 $\mathfrak K$는 $\mathsf{P}(y_1,\ldots,y_t)$의 유한 대수적 확대가 된다.

이 정리는 \emph{제2형식}으로 증명하겠다. 먼저 $\mathfrak K$의 초월 차수가 $\mathsf{P}(x_1,\ldots,x_n)$과 같은 $n$이라고 하자. $y_1,\ldots,y_n$을 $\mathfrak K$ 안의 기약계라 하면, 따라서 이것은 $\mathsf{P}(x_1,\ldots,x_n)$ 안의 기약계이기도 하다. $y_1,\ldots,y_n$의 초월 차수가 $n$이므로 각 $x_i$는 $\mathsf{P}(y_1,\ldots,y_n)$ 위에서 대수적이다. 그러므로 $\mathsf{P}(x_1,\ldots,x_n)$은 $\mathsf{P}(y_1,\ldots,y_n)$의 유한 대수적 확대이고, 그 중간체인 $\mathfrak K$도 그러하다.

이제 $t<n$이라 하자. $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$이 $\mathsf{P}(x_1,\ldots,x_n)$의 기약계를 이루도록 $x$들의 번호를 정하자. 그러면 $x_{t+1},\ldots,x_n$은 $\mathsf{P}(y_1,\ldots,y_t)$에 관하여 기약이고, 따라서 대수적 종속성의 추이법칙에 따라 $\mathfrak K$에 관해서도, 또 $\mathsf{P}(y_1,\ldots,y_t)$와 $\mathfrak K$ 사이의 모든 중간체 $\mathfrak M$에 관해서도 기약이다. 이는 $\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$과 $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$이 각각 $\mathfrak K$와 $\mathfrak M$의 순수 초월 확대가 된다는 뜻이다. 곧 $\mathfrak K$에 속하지 않는 $\overline{\mathfrak K}$의 모든 원소는 $\mathfrak K$에 관하여 초월적이고, 마찬가지로 $\mathfrak M$에 속하지 않는 $\overline{\mathfrak M}$의 모든 원소는 $\mathfrak M$에 관하여 초월적이다. 또한 $\overline{\mathsf{P}}$를 순수 초월 확대 $\mathsf{P}(x_{t+1},\ldots,x_n)$와 같다고 놓으면, $y_1,\ldots,y_t$는 $\overline{\mathsf{P}}$에 관하여 기약이 된다.

이제 $\overline{\mathsf{P}}$를 계수 영역으로 바탕에 둠으로써 증명을 위에서 처리한 경우로 환원할 수 있다. 실제로 $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$\PairedNote{\Here-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$는 $\mathsf{P}$가 $\mathfrak K$에 포함된다는, 곧 $\mathfrak K$의 부분체라는 뜻이다.}에서 $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$ 이 따라오며, 여기서 $\overline{\mathfrak K}$는 $\overline{\mathsf{P}}$에 관하여 $\overline{\mathsf{P}}(x_1,\ldots,x_t)$과 같은 초월 차수 $t$를 갖는다. 따라서 $\overline{\mathfrak K}$는 $\overline{\mathsf{P}}$를 계수 영역으로 하여 유한 유리 기저, 이를테면 $y_1,\ldots,y_t; z_1,\ldots,z_s$를 갖는다. 이때 $\overline{\mathfrak K}$가 $\mathfrak K$와 $\overline{\mathsf{P}}$의 합성체이므로 $z$들은 $\mathfrak K$에서 택할 수 있다. 이제 $\mathfrak K$가 $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$ 과 같음을 보여야 한다. $\mathfrak M$은 $\mathsf{P}(y_1,\ldots,y_t)$와 $\mathfrak K$ 사이의 중간체가 되므로 $\mathfrak K$의 모든 원소는 \NFolio{29}{31}$\mathfrak M$에 관하여 대수적이다. 한편 $\overline{\mathfrak M}$은 $\overline{\mathfrak K}$와 같아지고, 따라서 $\mathfrak K$는 $\overline{\mathfrak M}$에 포함된다. 그러므로 $\mathfrak K$는 $\mathfrak M$과 $\overline{\mathfrak M}$ 사이의 중간체가 되고, $\mathfrak M$에 속하지 않는 $\overline{\mathfrak M}$의 모든 원소는 $\mathfrak M$에 관하여 초월적이므로, 반드시 $\mathfrak K$는 $\mathfrak M$과 동일해진다.

\emph{따름정리:} $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$이고 $\mathfrak L$이 $\mathfrak K$ 위에서 대수적이면, $\mathfrak L$은 \emph{\(\mathfrak K\)의 유한 대수적 확대}다. 실제로 $\mathfrak L$의 유리 기저의 모든 원소는 $\mathfrak K$ 위에서 대수적이므로, $\mathfrak L$은 $\mathfrak K$의 유한 확대가 된다.

2. \emph{유한성 판정기준의 증명.} 이 조건이 필요함은 명백하다. 실제로 $\mathfrak J$가 \protect\Example{49}유한 정역이면, $\mathfrak J$ 자체를 판정기준에 나타나는 유한 부분환 $\mathfrak R$로 잡을 수 있다.

이 조건은 \emph{근체 \(\mathsf{P}^{1/p}\)가 계수체의 유한 확대라는 가정}\PairedNote{\Here-p29-p31-n1}{1)}{28쪽 각주 2 참조.} 아래에서, 계수체의 표수가 $p$인 경우에, 충분하다. 표수가 0인 경우에는 아무 제한 가정도 필요하지 않다. 이를 증명하려면 $\mathfrak J$가 $\mathfrak R$의 어떤 부분환에 관한 유한 가군 기저를 가짐을 보여야 한다.

$\mathfrak K$를 $\mathfrak R$의 분수체\hyperlink{\Here-p29-p31-n1}{\srcfnmark{1)}}라 하고 $\mathfrak L$을 $\mathfrak J$의 분수체라 하자. 영인자가 없는 환들이므로 이 분수체들은 존재하며, $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$이 된다. 따라서 $\mathfrak L$은 1의 따름정리에 따라 $\mathfrak K$의 \emph{유한} 대수적 확대체가 된다. 또한 가정에 따라 $\mathfrak J$의 모든 원소는 $\mathfrak R$에 대하여 정수적이므로, $\mathfrak J$는 $\mathfrak L$의 원소 가운데 $\mathfrak R$에 대하여 정수적인 모든 원소로 이루어진 환 $\mathfrak S$의 부분환이 된다. 그러나 $\mathfrak R$이 $\mathfrak K$에서 정수적으로 닫혀 있다는 것은 전혀 가정하지 않았으므로, 유한 확대에서 약수사슬조건이 보존된다는 사실을 직접 이용할 수는 없다. 오히려 먼저, 마찬가지로 유한하고 이 정수적 닫힘이 충족되는 $\mathfrak R$의 부분환 $\mathfrak T$로 넘어가야 한다.

우선 계수체 $\mathsf{P}$가 무한히 많은 원소를 가진다고 가정하자. 그러면 $\mathfrak R$, 따라서 $\mathfrak J$도 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$에 대해 정수적이 되도록, $\mathfrak R$에서 기약계 $g_1(x),\ldots,g_t(x)$를 골라낼 수 있다. 실제로 가정에 따라 존재하는 $\mathfrak R$의 정기저를 $f_1(x),\ldots,f_k(x)$라 \NFolio{29}{32}하자. 이 함수들이 기약계를 이루지 않는다면, 필요할 경우 지표를 다시 매긴 뒤 $f_k$가 만족하는 관계식 $F(f_k;f_1,\ldots,f_{k-1})=0$을 잡자. $f_1,\ldots,f_{k-1}$을 \[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\] 로 바꾸면, $t_i$들을 부정원으로 택했을 때 $f_k$, 따라서 $f_1,\ldots,f_{k-1}$도 이 새로운 함수들에 대해 정수적이다. 또한 $\mathsf{P}$가 무한히 많은 원소를 가지므로, 이 정수적 종속 관계가 유지되도록 $t_i$들을 $\mathsf{P}$의 원소들로 특수화할 수 있다. 따라서 정수적 종속성의 추이법칙을 적용하면서 이 과정을 유한 번 반복하면 원하는 환 $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{\Here-p29-p32-n1}{1)}{Hilbert, Über die vollen Invariantensysteme, §~1. Math. Ann. 42 (1893), 313--373쪽 참조.}를 얻는다. 그러면 $\mathfrak L$은 $\mathfrak T$의 분수체 $\mathsf{P}(g_1(x),\ldots,g_t(x))$의 유한 차수의 확대체가 되고, $\mathfrak L$에서 $\mathfrak R$에 대해 정수적인 모든 원소로 이루어진 환 $\mathfrak S$는 $\mathfrak L$에서 $\mathfrak T$에 대해 정수적인 모든 원소로 이루어진 환과 일치한다.

$\mathfrak T$에서는 모든 아이디얼의 계에 대하여 약수사슬조건이 성립하고 $\mathfrak T$는 그 분수체에서 정수적으로 닫혀 있다. 둘 다 $\mathfrak T$가 $t$개의 부정원의 다항식영역과 동형이기 때문이다. $\mathsf{P}^{1/p}$가 $\mathsf{P}$에 관하여 유한하다는 가정에서 나아가 $\mathfrak T^{1/p}$가 $\mathfrak T$에 관하여 유한함이 따라온다\PairedNote{\Here-p29-p32-n2}{2)}{서론에서 인용한 Artin-v. d. Waerden의 논문 참조.}. 따라서 $\mathfrak S$에서는 모든 $\mathfrak T$-가군의 계에 대하여 약수사슬조건이 성립한다. 특히 $\mathfrak J$는 $\mathfrak T$를 포함하는 $\mathfrak S$의 부분환으로서 유한 $\mathfrak T$-가군 기저\hyperlink{\Here-p29-p32-n2}{\srcfnmark{2)}}를 갖는다. 나아가 $\mathfrak J$의 유한 $\mathfrak T$-가군 기저의 존재는, $\mathfrak L$이 $\mathsf{P}(g_1(x),\ldots,g_t(x))$의 제1종 확대가 되면, 따라서 특히 $\mathsf{P}$의 표수가 0이면 언제나, 계수 영역 $\mathsf{P}$에 관한 어떤 제한 가정도 없이 성립한다\PairedNote{\Here-p29-p32-n3}{3)}{예컨대 E.~Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, §~3. Math. Ann. 96 (1926), 26--61쪽 참조.}.

$h_1(x),\ldots,h_s(x)$를 $\mathfrak J$의 $\mathfrak T$-가군 기저라 하자. 그러면 $\mathfrak J$의 임의의 $f(x)$에 대한 표현 $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$---여기서 $A$들은 $\mathfrak T$의 원소로서 $g$들의 다항식을 뜻한다---은 $g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$가 구하는 정기저를 이룸을 보여 준다.

체 $\mathsf{P}$가 유한 개의 원소만을 포함하더라도, 부정원 $u$---곧 $\mathfrak J$에 관하여 초월적인 원소---를 첨가하여 생기는 체 $\mathsf{P}(u)$는 무한히 많은 원소를 포함한다. 따라서 환 $\mathfrak J(u)$는 \protect\Example{48}$\mathsf{P}(u)$를 계수 영역으로 하여 유한 정기저를 갖는다. 그리고 $\mathfrak J(u)$는 $\mathfrak J$와 $\mathsf{P}(u)$의 합성환이므로, \NFolio{29}{33}이 기저는---$u$의 거듭제곱에 따라 분해함으로써---$\mathfrak J$에서 택할 수 있다. 다만 이때 $\mathfrak T$의 기저원소 $g_i$들은 이제 더 이상 기약계를 이루지 않을 것이다. 이로써 $\mathfrak J$의 모든 다항식 $f(x)$는 다음 표현을 갖는다: $C(u)f(x)=G(u,g_i,h_i)$. 여기서 $C(u)$는 $\mathsf{P}[u]$의 0이 아닌 다항식을 뜻하고, $G$는 $u,g_i,h_i$에 대하여 정수적이다. $u$의 적당한 거듭제곱의 계수를 비교하면 $g_i(x)$와 $h_i(x)$가 $\mathfrak J$의 정기저를 이룸을 알 수 있다. 이로써 \emph{유한성 판정기준이 일반적으로 증명되었다}.

\subsection*{§~2. 불변식의 유한성.}

1. \emph{표수 \(p\)인 유한 선형군}이라 함은, 표수 $p$인 체 $\mathsf{P}$의 원소를 계수로 하는, (행렬식이 0이 아닌) $h$개의 선형 치환 $A_1,\ldots,A_h$로 이루어진 군 $\mathfrak H$를 말한다. 여기서 $A_k$는 다음 선형 치환 \[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n
\] 을 나타내며, 이를 줄여서 $(x^{(k)})=A_k(x)$라 쓴다. 따라서 군 $\mathfrak H$는 $x_1,\ldots,x_n$으로 이루어진 변수열 $(x)$을 $x_1^{(k)},\ldots,x_n^{(k)}$으로 이루어진 변수열들 $(x^{(k)})$로 보낸다. $A_1,\ldots,A_h$ 가운데 항등치환이 반드시 포함되므로, 변수열들 $(x^{(k)})$ 가운데에는 $(x)$도 포함된다.

\emph{군의 다항 (절대)불변식}이라 함은 $x_1,\ldots,x_n$에 관한 다항함수로서 --- 계수는 $\mathsf{P}$\PairedNote{\Here-p29-p33-n1}{1)}{이는 일반성을 제한하지 않는다. 실제로 표수 $p$인 어떤 체의 계수를 갖는 임의의 불변식은 --- 그 불변식들이 정의되려면 이 체와 $\mathsf{P}$가 공통의 확대체를 가져야 한다 --- $\mathsf{P}$의 계수를 갖는 유한 개의 불변식들의 선형결합으로 나타낼 수 있다. 일반적인 경우에는 계수들을 $\mathsf{P}$ 위에서 선형독립인 원소들의 선형결합으로 나타내기만 하면 된다. 그러면 불변성은 이 독립원소들에 관하여 항등적으로 성립한다.}에서 취하고 --- $A_1,\ldots,A_h$를 적용해도 항등적으로 변하지 않는 것을 말한다. 따라서 변수열들 $(x^{(k)})$에 관한 대칭함수 중 $\mathsf{P}$의 계수를 갖는 것은 모두 이러한 불변식이다. 역으로 이러한 모든 불변식에 대해서는 다음이 성립한다. \[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{또는}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\] 따라서 군의 위수 $h$가 표수로 나누어지지 않는 경우 --- 특히 표수가 0인 경우 --- 변수열들 $(x^{(k)})$에 \NFolio{29}{34}관한 대칭함수 중 계수를 $\mathsf{P}$에서 취한 것들이 불변식 전체를 이룬다. 그런데 이 대칭함수들은 유한 정기저를 가지므로, 이 경우 유한성의 증명이 완성된다. 동시에 Galois 분해식\PairedNote{\Here-p29-p34-n1}{1)}{28쪽 각주 1 참조.}의 계수계 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$가 정기저를 이룬다. \[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. $h$가 $p$로 나누어지는 경우에는 이제 $h\cdot f(x)$로부터 $f(x)$를 추론할 수 없으므로, 군의 모든 불변식이 반드시 변수열들 $(x^{(k)})$에 관한 대칭함수일 필요는 없다. 그러나 유한 개의 불변식 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ --- 곧 Galois 분해식의 계수들 --- 에서 생성된 환 $\mathfrak R$은 모든 불변식으로 이루어진 계 $\mathfrak J$의 유한 부분환을 이룬다. 그리고 $\mathfrak J$가 $\mathfrak R$에 관하여 유한성 판정기준의 가정들을 만족함을 보여야 한다.

우선 일반성을 잃지 않고\PairedNote{\Here-p29-p34-n2}{2)}{33쪽 각주 참조.} 모든 치환계수 $a_{\mu\nu}^{(k)}$로 생성되는 $\mathsf{P}$의 부분체 $\overline{\mathsf{P}}$를 계수체로 삼을 수 있다. 이 유한 개의 원소로 생성된 체는 소체에 유한 개의 대수적 또는 초월적 원소를 첨가하여 얻어진다. 그리고 소체가 완전체이므로, $\overline{\mathsf{P}}^{1/p}$가 $\overline{\mathsf{P}}$의 유한 차수 확대체임이 따른다.\PairedNote{\Here-p29-p34-n3}{3)}{32쪽 각주 2 참조.}

더 나아가 $\mathfrak J$가 $\mathfrak R$에 대해 정수적임을 보여야 한다. 1에 의하면 $h$개의 변수열 $x^{(k)}$ 가운데에는 본래의 $x_1,\ldots,x_n$도 나타난다. 따라서 $z=u_1x_1+\cdots+u_nx_n$으로 두면 Galois 분해식 $\Phi(z,u)$는 $u$에 관하여 항등적으로 0이 된다. 매번 $u_i$만 단위원과 같게 두고 나머지 모든 $u$를 0으로 특수화하면 다음 관계식을 얻는다. \[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\] 이 관계식은 각 $x_i$가 $\mathfrak R$에 대해 정수적임을 보여 준다. 그러면 $x$에 관한 임의의 다항식에 대해서도 같은 사실이 성립한다. 특히 $\mathfrak J$는 $\mathfrak R$에 대해 정수적이다. 이로써 유한성 판정기준의 가정들이 만족되며, \emph{불변식의 유한성이 증명되었다}.

3. 같은 논법으로 \emph{상대불변식과 모듈러 불변식의 유한성}도 얻어진다는 점을 덧붙여 둔다. 각 $f(x^{(k)})$가 $f(x)$에 $\overline{\mathsf{P}}$의 0이 아닌 인자를 곱한 것과 같을 때, 다항식 $f(x)$를 이 \NFolio{29}{35}군의 \emph{상대불변식}이라 한다. 따라서 절대불변식 전체---특히 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$로부터 얻어지는 환 $\mathfrak R$---는 모든 상대불변식으로부터 얻어지는 환의 유한 부분환을 이룬다. 또한 위와 마찬가지로 $\mathfrak R$에 관하여 유한성 판정기준의 가정들이 충족된다.

다항식 $f(x)$는, $\overline{\mathsf{P}}$의 모든 특수한 값의 계 $x_1=\alpha_1,\ldots,x_n=\alpha_n$에 대하여 $f(x)$가 $f(x^{(k)})$와 같아질 때, 이 군의 \emph{모듈러 불변식}이라 한다. 모든 절대불변식은 동시에 모듈러 불변식이다. 그러나 $\overline{\mathsf{P}}$가 유한 개의 원소만 가지면 그 역은 성립할 필요가 없다. 여기서도 $G_{\alpha\alpha_1\ldots\alpha_n}(x)$로부터 얻어지는 부분환 $\mathfrak R$에 관하여 유한성 판정기준의 가정들이 충족된다.

\PaperStart{30}{1927}{대수적 수체와 대수함수체에서 아이디얼론의 추상적 구성}\NFolio{30}{26}

\section*{30. 대수적 수체와 대수함수체에서 아이디얼론의 추상적 구성}
\noindent\emph{Math. Ann. 96 (1927), 26--61쪽}

\setcounter{footnote}{0}

\begin{center}
지은이\\[0.5em]
에미 뇌터 (괴팅겐)
\end{center}

이하에서는 아이디얼론이 대수적 수체의 모든 정수적 원소가 이루는 환의 아이디얼론과 일치하는 모든 환, 다시 말해 그 아이디얼들이 \protect\Example{111}소아이디얼들의 거듭제곱곱으로 유일하게 표현되는 모든 환을 추상적으로 특징짓는다. 가장 잘 알려진 예로는 한 부정원의 대수함수체의 모든 정수적 원소가 \protect\Example{28}이루는 환도 이에 속한다. 더 일반적으로 여러 부정원의 경우에도, Kronecker를 따라 최고차원 아이디얼로 제한하여 어떤 분수환인 \protect\Example{83}함수식영역으로 넘어가면 마찬가지이다.

이 아이디얼론과 완전히 동치인 공리들은 바탕이 되는 가환환에 대하여 다음과 같다\footnote{아이디얼론의 기본개념 정의는 예컨대 E.~Noether, Idealtheorie in Ringbereichen, Math. Ann. \textbf{83} (1921), 24--66쪽(이하 Idealtheorie로 인용)을 보라. 가장 본질적인 개념들은 이 논문에서도, 특히 §§~1, 4, 5에서 짧게 정식화한다. 완전성을 위하여 이 논문의 직접적 목적에는 필요하지 않은 내용도 얼마간 포함하였다.}.

\begin{description}
\item{[}I. 약수사슬조건:] 각 아이디얼이 앞선 아이디얼의 진약수인 아이디얼 사슬은 유한 단계에서 멈춘다. 다시 말해, 모든 아이디얼 약수사슬에는 그 뒤의 모든 아이디얼이 서로 같아지는 한 지표가 존재한다.
\item{[}II. 영아이디얼과 다른 각 아이디얼을 법으로 한 배수사슬조건:] 모두 어떤 고정된 비영아이디얼의 약수인 아이디얼들의 사슬에서, 각 아이디얼이 앞선 아이디얼의 진배수이면 그 사슬은 유한 단계에서 멈춘다.
\item{[}III.] 곱셈의 단위원의 존재.
\item{[}IV.] 영인자가 없는 환.
\item{[}V. 분수체에서의 \protect\Example{82}정수적 닫힘:] 분수체의 원소 가운데 환에 대하여 \protect\Example{31}정수적인 것은 모두 그 환에 속한다.
\end{description}

나는 \NFolio{30}{27}이 공리들로부터 점차 더 강하게 제한되는 아이디얼론을 전개하여 마침내 찾는 이론에 이르고, 역으로 그 이론에서는 이 공리들이 실제로 모두 성립함을 보인다.

내가 (Idealtheorie §~4)에서 보였듯이, 약수사슬조건 I로부터 한 아이디얼을 서로 다른 소아이디얼들에 속하는 유한개의 으뜸아이디얼의 최소공배수로 나타내는 표현이 나온다. 여기서는 이 증명을 짧게 되풀이한다(§~6). 아이디얼 몫 개념을 쓰면 증명이 단순해지고, 한 가지 잘못도 바로잡아야 하기 때문이다. 원래 증명은 한 곳에서 가정하지 않은 곱셈 단위원의 존재를 사용한다\footnote{P.~Urysohn이 이 잘못을 지적하였다. 내가 고친 증명은 여기 제시하는 E.~Artin의 증명보다 조금 번거로웠다. Artin은 이미 더 일찍 스스로 이 틈을 메웠고, 나와 독립적으로 아이디얼 몫을 이용한 단순화도 생각해 냈다. 또한 “축약표현”을 도입하지 않아도 되는 또 하나의 단순화는 W.~Krull의 관련 문제에서 가져왔다. W.~Krull: Algebraische Theorie der Ringe III, Math. Ann. \textbf{92} (1924), 181--213쪽, 정리 I.}.

배수사슬조건을 가정하면(§~7), 각 비영아이디얼에 따른 잉여류환에서 한 소아이디얼은 모든 원소를 포함하는 단위아이디얼을 제외하고는 진약수를 가질 수 없다. 그러면 단위아이디얼에 속하는 것들을 제외한 이 아이디얼들의 으뜸성분은 유일하게 결정된다. 이 결과는 조금 덜 날카로운 형태로 이미 Masazo Sono에게서 나타난다\footnote{On the Reduction of Ideals. Memoirs of the College of Science, Kyoto University, Series A, 7 (1924), 191--204쪽.}. 그가 잉여류환에 합성열이 존재한다고 둔 가정은 이 환에서의 “이중사슬조건”과 동치임을 마지막에(§~10) 짧게 보인다. 여기서 이중사슬조건이란 비영아이디얼에 국한하지 않고 약수사슬조건과 배수사슬조건이 모두 성립한다는 뜻이다.

공리 III, 곧 단위원의 존재까지 성립하면 단위아이디얼은 연관 소아이디얼로 나타나지 않는다. 따라서 으뜸성분들은 유일하게 결정되고, 쌍마다 서로소이며, 그 최소공배수는 그 곱과 같다. 공리 I, II, III은 대수적 수체의 모든 유한 오더에 성립한다. 이 경우 Dedekind는 이미 Dirichlet--Dedekind, Zahlentheorie, 제3판, 제11보유, §~172에서 완전히 전개된 증명 없이도 한 아이디얼을 쌍마다 서로소인 동종 아이디얼들(으뜸성분들)의 곱으로 유일하게 나타내는 표현을 진술하였다.

가정 IV, 곧 영인자가 없다는 사실로부터 영아이디얼 및 단위아이디얼과 다른 한 아이디얼의 서로 다른 거듭제곱들이 모두 서로 다르고 분수체가 존재한다는 것이 따른다.\par 끝으로 분수체 안에서 정수적으로 닫혀 있다는 공리 V까지 성립하면 \NFolio{30}{28}으뜸아이디얼들은 --- IV 때문에 유일하게 결정되는 --- 소아이디얼의 거듭제곱이 되고, 이로써 통상적인 분해정리를 얻는다(§~8). 이 마지막 증명은 수체의 경우 Dedekind가 이미 제3판 §~172에서 정수적 닫힘으로부터 끌어낸 따름정리에 기초한다. 즉 진분수 원소를 정수적 원소들의 몫으로 나타내되, 분자의 제곱조차 분모로 나누어지지 않게 할 수 있다. 후대의 서술에서는 역시 정수적 닫힘의 결과인 훨씬 덜 투명한 일반화된 Gauss 정리나, 그에 대응하면서 조금 더 많은 내용을 말하는 가군정리들이 이 따름정리를 대신한다. 이 정리들은 모두 적용할 때 기저원소들을 전제하지만 여기서는 아이디얼 자체를 다룬다.

역방향(§~9)에서는 공리 V 이외의 공리들이 거의 직접 나온다. 공리 V는 진분수 원소를 언제나 그 분자의 어떤 거듭제곱도 분모로 나누어지지 않도록 나타낼 수 있음을 보이면 따른다. 이는 애초 V에서 끌어낸 따름정리를 더 강화한 것이다. 그러나 이 증명은 아이디얼 표현으로부터 통상적인 결론들, 곧 고정된 한 아이디얼을 법으로 한 주아이디얼 \protect\Example{41}표현과 분수아이디얼, 즉 체 안의 아이디얼 몫 이론을 이끌어 낸 뒤에야 가능하다. 소아이디얼 거듭제곱에 의한 표현으로부터 정수적 닫힘이 따른다는 사실도 Dedekind에게 이미 알려져 있었음은 제3판 §~172, 522쪽 아래의 주의가 보여 준다.

공리 I--V에 따르면, 일반적으로는 서로 구별되는 네 분해, 곧 쌍마다 서로소인 최소 아이디얼들로의 분해, 서로 상대소인 아이디얼들로의 분해, 극대 으뜸성분들로의 분해, 기약아이디얼들로의 분해가 서로 일치한다. 역으로 이 일치와 공리 I--IV로부터 정수적 닫힘이 나온다. 영인자를 갖는 환에서는 나머지 공리들이 성립하더라도 --- 이때 V는 분수환에서의 정수적 닫힘으로 정의한다 --- 분해들이 반드시 일치하지는 않는다. 유한 오더의 어떤 아이디얼에 따른 잉여류환이 그 예이다(§~9).

§~1에서는 한 환에 대하여 정수적인 원소들의 이론을, 정수적 닫힘에서 나오는 Dedekind의 따름정리까지 개관한다. §~2에서는 계수영역이자 곱셈자영역인 이 환을 갖는 선형형식들의 가군으로 사슬조건들이 \NFolio{30}{29}어떻게 옮겨지는지를 보인다\footnote{이 형태의 가군정리는 Prüfer에게서 나왔으며(Neue Begründung der algebraischen Zahlentheorie, §~2, Math. Ann. \textbf{94} (1924), 198--243쪽), 통상적인 기저정리의 이행보다 더 투명하다.}. 이로부터 §~3에서는 대수적 확대체(제1종)의 정수적 원소들로 넘어갈 때 모든 오더에서 공리 I--IV가 보존되고, 모든 정수적 원소로 이루어진 오더에는 V도 성립한다는 결론을 끌어낸다. 대수적 수체에 관해서는 물론 알려진 이 사실 덕분에 처음에 말한 함수체들도 이 체계 아래 들어온다. 특히 여러 부정원의 정수계수 다항식들에서 유도된 함수식영역이 공리들을 만족한다는 간단한 증명으로 Kronecker의 아이디얼론도 완전히 포괄된다\footnote{따라서 차이는 판별식정리에서 비로소 나타난다. 한 소수를 법으로 한 함수식영역의 잉여류환이 비완전체가 되어 제2종 확대가 생길 수 있기 때문이다.}.

그 뒤에 전개되는 아이디얼론은 분류를 위해서만 쓰인 §§~2, 3을 전제하지 않는다. §§~4, 5에서는 공리 I--V와 독립적인 기초를 제시한다. 이로써 이론의 어느 부분이 유한성 가정과 무관한지가 원래의 정초에서보다 더 분명해진다.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 1.\par}
\vspace{0.35em}
{\bfseries\large 정수적 원소의 이론.\par}
\end{center}\nopagebreak[4]

\emph{영인자가 없고} \emph{곱셈 단위원 $e$}를 갖는(공리 III, IV) 가환환\footnote{잘 알려져 있듯이, 한 집합에 상등관계와 두 연산인 덧셈과 곱셈이 주어져 통상적인 법칙들을 만족하면 환이 정의된다. 덧셈은 결합적이고 가환적이며 유일하게 역산할 수 있고, 곱셈은 결합적이며 --- 가환환이면 가환적이기도 하고 --- 덧셈에 대하여 분배적이다.\par 여기서 바탕이 되는 상등의 정의가 집합론적 동일성이 아니라면, 각 부분계에서도 같은 상등의 정의를 유지하기 위하여 그러한 부분계(부분환, 가군, 아이디얼)는 한 원소와 더불어 그와 같은 모든 원소도 포함해야 한다. 마찬가지로 모든 확대에서는 새 상등의 정의가 옛 정의를 포함한다고 가정해야 한다.\par “유한개의 원소”, “유일한 대응” 등의 모든 개념은 이 상등의 정의에 따라 이해한다. 예컨대 “정확히 하나의 원소”가 있다는 말은 서로 같은 것들을 제외하면 하나뿐이라는 뜻이다. 같은 원소들을 한 류로 묶고 이 류들을 새 원소로 삼으면 언제나 상등에서 집합론적 동일성으로 넘어갈 수 있다.\par 상등의 정의에 관한 이 주의들은 R.~Hölzer에게서 나왔다.} $\mT$를 바탕으로 하고, $\mT$ 안에 단위원을 포함하는 고정된 \emph{부분환} $\mR$을 \NFolio{30}{30}특별히 택한다. 가군, 오더, 정수적이라는 개념은 줄곧 이 고정된 환 $\mR$에 관한 것으로 하며, 뒤에서는 간단히 하려고 표기에서 이를 생략한다\footnote{영인자를 허용하는 대신 $\mR$에 약수사슬조건을 가정해도 정수적 원소의 이론은 유지되며, §~2에 따라 보조정리도 증명할 수 있다. 그러나 이 형태의 정수적 원소는 뒤에서 쓰지 않으므로 각주에서만 언급한다. 영인자가 있어도 여기서 다루는 정의들은 모두 유지된다. 잘 알려져 있고 쉽게 알 수 있듯이, 그 대부분은 훨씬 약한 가정만을 필요로 한다. 다만 Dedekind의 정식화 “어떤 수가 외피를 가지면 정수적이다”는 유지되지 않는다. 영인자가 생기면 두 유한 가군의 몫이 유한하지 않을 수 있기 때문이다. 그래서 여기서는 오더도 가군 몫으로가 아니라 직접 정의한다.}. ($\mR$의 원소는 라틴 문자로, 일반적인 $\mT$의 원소는 그리스 문자로 나타낸다.)

1. $\mT$의 원소들로 이루어진 계 $\mM$이 두 원소 $\alpha$와 $\beta$와 더불어 그 차도, $\alpha$와 더불어 $r\alpha$도 포함하면---여기서 $r$는 $\mR$의 임의의 원소를 뜻한다---, 통상대로 이를 \emph{$\mR$-가군}, 줄여서 \emph{가군}이라 한다. $\mM$의 모든 원소가 $\mN$에도 들어 있을 때 $\mM$은 $\mN$으로 나누어진다, $
        \mM\equiv 0(\mN)
$ 고 하고, $\mM$을 배수, $\mN$을 약수라 한다. 원소가 모두 $\mR$에 속하는 $\mR$-가군을 $\mR$의 \emph{아이디얼}이라 한다.

분명히 $\mT$의 임의의 많은 가군의 교집합, 곧 최소공배수 $[\ldots\mM_i\ldots]$도 다시 가군이고, $\mT$ 자체도 가군이다. 따라서 $\mT$의 원소들의 임의의 계 $\Sigma$에서 \emph{생성되는 가군}은 $\Sigma$를 포함하는 모든 가군의 교집합으로서 유일하게 존재한다. 임의의 가군계의 합, 곧 최대공약수 $(\ldots\mM_i\ldots)$은 그 합집합에서 생성되는 가군이다. 두 가군의 곱 $\mM\mN$은 $\mu$가 $\mM$의 모든 원소를, $\nu$가 $\mN$의 모든 원소를 달릴 때 원소 $\mu\nu$들에서 생성되는 가군으로 정의한다. 환원소에 대해 결합법칙과 교환법칙이 성립하므로 가군의 곱도 이를 만족한다. $\mT$의 분배법칙에서 가군에 대한 분배법칙 $
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots)
$ 도 따른다. 실제로 $\mT$의 바로 그 분배법칙에 따라 양변은 모두 모든 원소 $\mu_i\alpha$에서 생성되는 가군이다.

$\mR$ 자체가 가군이므로, $\mR$이 곱셈자영역이라는 조건은 $\mR\mM\equiv0(\mM)$으로 나타낼 수 있다. 가정에 따라 $\mR$이 단위원을 포함하므로 $\mM\equiv0(\mR\mM)$도 성립하고, 따라서 $\mM=\mR\mM$이다.

$\mM$이 \emph{유한}하다는 것은 $\mM$을 생성하는 원소가 \emph{유한개}인 계 $\Sigma$가 적어도 하나 있다는 뜻이다. $\Sigma$의 원소 $\mu_1,\ldots,\mu_r$를 $
        \mM=(\mu_1,\ldots,\mu_r)
$ \NFolio{30}{31}의 가군 기저라 한다. 두 유한 가군의 합과 곱, 따라서 유한개의 유한 가군의 합과 곱도 다시 유한하다. 각각 기저원소들의 합집합과 곱들에서 생성되기 때문이다. 곱에 대한 말은 $\mM$의 모든 원소 $\mu$가 기저에 따라 $r_1\mu_1+\ldots+r_k\mu_k$로 표현된다는 사실\footnote{$\mR$이 단위원을 포함하지 않으면 기저표현은 $r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$ 꼴이 된다. 여기서 정수 $n$은 환원소가 아니라 반복된 덧셈 또는 뺄셈을 나타내는 기호이다.}과 $\mT$의 곱셈 교환법칙에서 따른다. 이 두 사실은 여기서 처음으로 쓰인다.

2. $\mR$의 원소를 모두 포함하면서 $\mT$ 안에 놓인 $\mR$의 확대환을 \emph{$\mR$-오더}, 줄여서 \emph{오더}라 한다. $\mT$ 안의 임의의 많은 오더의 교집합도 다시 오더이고 $\mT$도 오더이므로, $\mT$의 원소들의 임의의 계 $\Sigma$에서 생성되는 오더가 유일하게 존재한다. 오더의 합과 곱은 가군의 경우와 마찬가지로 정의할 수 있고, 특히 모든 오더에 대해 $\mO^2=\mO$이다.

모든 오더는 동시에 $\mR$-가군이다. 오더가 유한하다는 것은 그것이 유한 가군이라는 뜻이다. 합과 곱은 가군의 합과 곱으로 만들어지므로 1에 따라 유한 오더의 합과 곱도 다시 유한 오더이다. 또한 다음 \emph{추이법칙}이 성립한다. $\mA$가 유한 $\mR$-오더이고 $\mB$가 유한 $\mA$-오더이면, $\mB$는 유한 $\mR$-오더이기도 하다. 실제로 $\mB$는 동시에 $\mR$-오더, 따라서 $\mR$-가군이 된다. 그런데 $\alpha_1,\ldots,\alpha_r$가 $\mR$에 관한 $\mA$의 가군 기저이고 $\beta_1,\ldots,\beta_s$가 $\mA$에 관한 $\mB$의 가군 기저이면, 곱 $\alpha_i\beta_k$들이 분명 $\mR$에 관한 $\mB$의 가군 기저를 이룬다.

3. $\mT$의 원소 $\alpha$는 \emph{$\alpha$에서 생성되는 오더 $\mR_\alpha$가 유한}할 때 \emph{$\mR$에 대하여 정수적}, 줄여서 \emph{정수적}이라 한다. 달리 말하면 가군의 약수사슬 $
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
$ 이 유한 단계에서 멈추어 $\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$가 된다는 뜻이다. 이 정의는 4에서 쓸 다음 \emph{두 번째 형태}로도 쓸 수 있다. $\mT$의 원소 $\alpha$가 \emph{정수적}이라는 것은, 영가군과 다른 주가군 $\mC$---곧 $\mC$는 \emph{한} 원소 $\gamma\ne0$에서 생성된다---가 적어도 하나 존재하여 오더 $\mR_\alpha$와 $\mC$의 곱이 유한 가군이 된다는 뜻이다. 달리 말하면 가군의 사슬 $\mC\mA_\mu$가 유한 단계에서 멈춘다\footnote{$\mR$에 영인자를 허용하면 정칙 주가군의 존재를 요구해야 한다. 즉 $\gamma$가 영인자가 아닌 정칙원소라고 가정해야 하며, 영인자가 없는 환에서는 이는 $\gamma\ne0$과 같다.}.

끝으로 이 정의는 \emph{통상적인 형태}와도 같다. $\mT$의 원소 $\alpha$가 정수적이라는 것은 $\mR$의 원소 $r$를 계수로 하는 방정식 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ 을 적어도 하나 만족한다는 뜻이다.

이 여러 정의는 실제로 서로 같다. $\mR_\alpha$는 $\alpha$의 모든 거듭제곱에서 생성되는 가군과 같으므로, \NFolio{30}{32}유한한 $\mR_\alpha$에는 언제나 이 거듭제곱들로 이루어진 가군 기저를 택할 수 있다. 예컨대 그 기저가 $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$이면 $\mA_\mu$의 사슬이 $\mA_n$에서 멈춘다는 뜻이고, 역으로 $\mA_n=\mA_{n+\nu}\ldots$에서 이 기저가 나온다. $\mA_\mu$의 사슬이 멈춘다는 것은 방정식 $
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$ 이 성립하는 것과도 같다. $\mR_\alpha$가 유한하면 $\mC\mR_\alpha$도 유한하므로 $\mC\mA_\mu$의 사슬이 멈춘다. 역으로 $\mC\mR_\alpha$가 유한하여 $\mC\mA_\mu$가 멈추면 $\mA_\mu$도 멈추고, 따라서 $\mR_\alpha$가 유한하다. $\mC$를 비영 주가군으로 가정했으므로 $\mC\mA_n=\mC\mA_{n+\nu}$에서 언제나 $\mA_n=\mA_{n+\nu}$가 나오기 때문이다.

정수적 원소들이 환을 이룬다는 사실과 정수적 종속성의 추이법칙은 다음 보조정리에 기초한다.

\medskip
\emph{보조정리.} \emph{$\mS$가 $\mT$의 유한 오더이고 $\alpha$가 $\mS$의 임의의 원소이면, $\alpha$에서 생성되는 오더 $\mR_\alpha$는 유한하다. 다시 말해, 유한 오더의 모든 원소는 정수적이다.}

증명은 통상적인 추론에서 나온다. $\sigma_1,\ldots,\sigma_n$이 $\mS$의 가군 기저이면, 환의 성질에 따라 $\alpha\sigma_i$도 $\mS$에 속한다. 따라서 $
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n
$ 이고, 여기서 $
        \left|r_{ik}-\alpha e_{ik}\right|=0
$ 을 얻는다. $i\ne k$이면 $e_{ik}=0$, $e_{ii}=e$이므로 이 식은 $\alpha$가 정수적임을 보인다. 행렬식이 0이 됨을 보일 때 $\mT$, 따라서 $\mS$에 영인자가 없다는 가정을 쓴다\footnote{$\mR$에 약수사슬조건을 가정하되 영인자를 허용하면, 이 보조정리는 §~2의 가군정리에서 직접 따른다. 그 정리에 따르면 사슬조건이 $\mS$의 가군들로 옮겨진다. 수체에 대한 이 증명 역시 Dedekind에게서 나왔고(제4판, §~173, III), 문헌에서 사슬조건을 처음 적용한 예이다. 아래 4의 따름정리들에서 Dedekind는 그 대신 대수적 수체의 한 아이디얼에 따른 잉여류의 수가 유한하다는 더 특수한 사실을 아직 사용한다.}.

\emph{$\mT$의 모든 정수적 원소의 계 $\mS$는 오더를 이룬다.} $\mS$는 $\mR$을 포함한다. 실제로 $\mR$의 원소들은 정수적이다. $\mR$은 단위원을 기저로 하는 유한 $\mR$-가군이기 때문이다. $\mS$는 환의 성질도 갖는다. 임의의 두 정수적 원소 $\alpha,\beta$에서 생성되는 오더 $\mR_{\alpha,\beta}$는 곱 $\mR_\alpha\cdot\mR_\beta$와 같아서 유한하다. 따라서 보조정리에 의해 유한 오더의 원소 $\alpha\pm\beta$와 $\alpha\beta$는 정수적이다.

\medskip
\emph{정수적 종속성의 추이법칙:} $\mS$가 정수적 원소들로 이루어진 오더이면, \emph{$\mS$에 대하여 정수적인 $\mT$의 모든 원소}는 $\mR$\emph{에 관해서도 정수적}이다. 정의에 따라 $\alpha$는 방정식 $
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0
$ 을 만족하고, 따라서 $\sigma_1,\ldots,\sigma_m$에서 생성되는 오더 $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$에 관해서도 정수적이다. \NFolio{30}{33}이 오더는 곱 $\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$이므로 유한하다. 따라서 2의 추이법칙에 따라 $\alpha$에서 생성되는 유한 $\overline{\mS}$-오더 $\overline{\mS}_\alpha$는 유한 $\mR$-오더이기도 하고, 보조정리에 따라 $\alpha$는 유한 오더의 원소로서 정수적이다.

4. $\mR$에 대하여 정수적인 $\mT$의 모든 원소가 $\mR$에 속하면 $\mR$을 \emph{$\mT$ 안에서 정수적으로 닫혀 있다}고 한다. 3의 정수적 원소 정의의 두 번째 형태에 따르면, $\mT$의 원소 $\alpha$가 $\mR$에 속할 필요충분조건은 영가군과 다른 주가군 $\mC$가 적어도 하나 존재하여 $\mC\cdot\mR_\alpha$가 유한 가군을 이루는 것이다\footnote{$\mR$에 영인자를 허용하면 $\mC$를 다시 정칙 주가군으로 가정해야 하고, 따름정리 I의 원소 $c$도 정칙이라고 가정해야 한다.}.

Dedekind는 정수적으로 닫힌 환이라는 개념에서 아이디얼론에 이 개념을 적용할 수 있게 하는 중요한 따름정리 두 개를 끌어냈다(제3판, §~172).

\medskip
\emph{Dedekind의 따름정리 I.} \emph{$\mR$이 $\mT$ 안에서 정수적으로 닫혀 있고, 추가로 $\mR$의 아이디얼에 대한 약수사슬조건(공리 I)이 성립한다고 하자. $\beta$가 $\mT$의 정수적이지 않은 원소이고 $c\ne0$이 $\mR$의 원소이면, 원소들의 열 $
        c,\;c\beta,\ldots,c\beta^r,\ldots
$ 에서 $c,\ldots,c\beta^\sigma$는 정수적이고 그 뒤의 모든 원소는 정수적이지 않게 하는 지수 $\sigma\geqq0$가 존재한다.}

모든 원소 $c\beta^r$가 정수적이라면 $\mR$의 정수적 닫힘에 따라 모두 $\mR$에 속한다. 그러면 가군의 사슬 $\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$, 여기서 $\mC$는 $c$에서, $\mB_r$은 $\beta^0,\ldots,\beta^{r-1}$에서 생성되는 가군인데, 이는 $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$인 아이디얼의 사슬 $\mc_1,\ldots,\mc_r,\ldots,$로 바뀐다. 이 사슬은 가정에 따라 유한 단계에서 멈춘다. 그러면 $\mR_\beta$가 유한하고 $\beta$가 정수적이 되어 가정에 모순된다. 따라서 $c\beta^r$ 가운데 정수적이지 않은 원소가 있다. 더 나아가 하나가 정수적이지 않으면 뒤의 모든 원소도 정수적이지 않다. 실제로 $c\beta^\tau$가 정수적, 따라서 $\mR$에 속한다면 $\varrho<\tau$인 $c\beta^\varrho$는 방정식 $
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
$ 을 만족하므로 역시 정수적이다. 따라서 $c\beta^{\sigma+1}$이 최초의 정수적이지 않은 원소라면 $c$가 정수적이므로 $\sigma\geqq0$이고, 이것이 찾는 지수이다.

확대환 $\mT$를 $\mR$의 분수체, 곧 모든 원소쌍을 첨가하여 생기는 체\footnote{
잘 알려진 Steinitz의 정식화, J. f. M. \textbf{137}. $\mR$에 영인자를 허용하면, 분수체 대신 $\mR$의 정칙원소를 분모로 하는 모든 몫쌍을 첨가하여 얻는 분수환을 써야 한다. 이 경우에는 \emph{Dedekind의 따름정리 II가 더 이상 성립하지 않는다}. 일반적으로 $n$이 정칙원소가 되지 않기 때문이다.}로 특수화하면 다음이 따른다.

\medskip
\emph{Dedekind의 따름정리 II.} \emph{$\mR$이 그 분수체 $\mK$ 안에서 정수적으로 닫혀 있고 $\mR$에서 아이디얼에 대한 약수사슬조건이 성립한다고 하자. $\beta$가 $\mK$의 정수적이지 않은 원소이면, $\beta$를 $\mR$의 원소들의 몫 $
        \beta=m/n
$ 으로 나타내되 $m^2/n$도 정수적이지 않게 할 수 있다.}

$\beta=b/c$, \NFolio{30}{34}$c\ne0$이라 쓰면 열 $c,c\beta=b,c\beta^2\ldots$의 첫 두 원소는 확실히 정수적이다. 따라서 따름정리 I의 지수 $\sigma$는 $\sigma\geqq1$이다. $m=c\beta^\sigma$, $n=c\beta^{\sigma-1}$로 놓으면 --- $\sigma\geqq1$이므로 이들은 열의 정수적 원소들이다 --- $m/n=\beta$와 $m^2/n=c\beta^{\sigma+1}$은 정수적이지 않게 된다.

\emph{정수적 닫힘의 추이법칙}은 다음 형태로 성립한다. $\mR$을 $\mT$의 임의의 환이라 하고, $\mS$를 $\mT$ 안에서 $\mR$에 대하여 정수적인 모든 원소의 계라 하자. 그러면 $\mS$는 $\mS$에 대하여 정수적인 $\mT$의 모든 원소로도 이루어진다. 실제로 $\mS$에 대하여 정수적인 모든 원소는 3의 추이법칙에 따라 $\mR$에 대해서도 정수적이므로 $\mS$에 속한다.

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 2.\par}\vspace{0.35em}{\bfseries\large 유한 가군영역에서의 사슬조건.\par}\end{center}\nopagebreak[4]

사슬조건들이 옮겨진다는 가군정리는 여기서의 적용에서는 확대환의 가군에 대해서만 나타난다. 그러나 일반 가군영역의 경우에도 증명이 같으므로 그러한 일반 영역을 바탕에 둔다.

원소 $\alpha,\beta\ldots$의 계 $\mathsf{M}$에 다음 두 연산, 곧 원소들의 덧셈 연산과 원소에 $\mR$의 원소를 곱하는 연산이 주어져 언제나 $\mathsf{M}$의 원소를 유일하게 낳고, $\mathsf{M}$이 덧셈에 관하여 Abel 군을 이루며 곱셈에는 결합법칙이 성립하고 분배법칙이 두 형태로 모두 성립하면, $\mathsf{M}$을 \emph{환 $\mR$에 관한 가군영역}이라 한다\footnote{Idealtheorie, §~9 참조.}.

가군영역에는 §~1, 1에서 제시한 가군 정의 가운데 곱셈을 언급하지 않는 것들이 분명 모두 유지된다. 특히 $\mathsf{M}$에서 유한개의 원소 $\xi_1,\ldots,\xi_k$를 택하여 $\mathsf{M}$이 $\xi_1,\ldots,\xi_k$에서 생성되는 가군, 곧 $\mR$에 단위원이 있을 때 모든 선형형식 $r_1\xi_1+\ldots+r_k\xi_k$의 계와 같으면 $\mathsf{M}$을 \emph{유한 가군영역}이라 한다. 단위원이 없으면 여기에 항 $n_\lambda\xi_\lambda$들도 더해진다(주 $^{8)}$ 참조).

\medskip
\emph{가군정리.} \emph{$\mathsf{M}$이 단위원을 갖는 가환환 $\mR$에 관한 유한 가군영역이고, $\mR$에서 아이디얼의 약수사슬조건 또는 배수사슬조건이 성립하면, $\mathsf{M}$에서 가군의 약수사슬조건 또는 배수사슬조건이 각각 성립한다.}

증명은 $\mathsf{M}$의 \NFolio{30}{35}각 가군에 $\mR$의 유한개의 아이디얼로 이루어진 한 계를 유일하게 대응시키되, 가군의 진약수 또는 진배수에는 대응 아이디얼 가운데 적어도 하나의 진약수 또는 진배수가 각각 대응하게 하는 데 기초한다.

$\mathsf{M}$의 한 원소가 $\xi_1,\ldots,\xi_i$의 선형형식으로 적어도 한 가지 방식으로 표현되지만 $\xi_1,\ldots,\xi_{i-1}$의 선형형식으로는 표현되지 않으면 그 원소의 \emph{길이가 $i$}라고 한다. 이제 $\mathsf{M}$의 임의의 가군 $\mA$에 $\mR$의 $k$개 아이디얼 $\mathfrak a_1,\ldots,\mathfrak a_k$를 다음과 같이 대응시킨다. $\mA_i$는 길이가 $\leqq i$인 $\mA$의 모든 원소가 이루는 가군이고, $\mathfrak a_i$는 $\mA_i$에서 $\xi_i$의 계수들이 이루는 계이다. 우선 다음이 따른다. $\mB$가 $\mA$의 \emph{진약수}이고 $\mathfrak b_1,\ldots,\mathfrak b_k$가 $\mB$에 대응하는 아이디얼들이면, $\mathfrak b$ 가운데 적어도 하나는 대응하는 $\mathfrak a$의 \emph{진약수}이다. 실제로 $\mA\equiv0(\mB)$에서 $\mA_\lambda\equiv0(\mB_\lambda)$, 따라서 $\lambda=1,2,\ldots,k$에 대해 $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$가 나온다. 가정에 따라 $\mB$에는 $\mA$에 들어 있지 않은 원소가 있고, 따라서 그런 원소 가운데 최소 길이 $i$인 것도 있다. 그러면 $\mathfrak b_i$는 $\mathfrak a_i$의 진약수이다. 실제로 그러한 최소 길이의 원소 $
        \beta=b_1\xi_1+\ldots+b_i\xi_i
$ 를 $\mB$에서 택하면 $b_i\equiv0(\mathfrak b_i)$이지만 $\not\equiv0(\mathfrak a_i)$이다. 만일 $b_i\equiv0(\mathfrak a_i)$라면 원소 $
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA)
$ 가 존재하고, 따라서 $\beta$보다 길이가 짧으면서 $\beta-\alpha\equiv0(\mB)$, $\not\equiv0(\mA)$인 원소가 존재하여 최소성에 모순된다.

이제 약수사슬 또는 배수사슬 $
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
$ 이 주어지고 $\mR$에서 각각 약수사슬조건 또는 배수사슬조건이 성립한다고 하자. $\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$가 $\mA_r$에 대응하는 아이디얼이면, $\lambda=1,\ldots,k$마다 열 $
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots
$ 은 약수사슬 또는 배수사슬을 이룬다. 따라서 어떤 지표 $\mu$가 존재하여 모든 $\lambda$에 대해 아이디얼 $\mathfrak a_{\mu\lambda}$가 그 뒤의 모든 아이디얼과 같다. 그러면 위에서 증명한 바에 따라 가군 $\mA_\mu$도 그 뒤의 모든 가군과 같아진다. 이로써 \emph{사슬조건들이 옮겨졌다}.

곧바로 다음을 얻는다.

\medskip
\emph{가군정리의 따름정리.} \emph{$\mR$에서 영아이디얼과 다른 각 아이디얼을 법으로 한 배수사슬조건이 성립하면, $\mathsf{M}$에서는 대응하는 아이디얼 $\mathfrak c_1,\ldots,\mathfrak c_k$가 모두 영아이디얼과 다른 각 가군 $\mC$를 법으로 한 배수사슬조건이 성립한다.}
\par 실제로 이 가정 아래에서는 배수사슬 $\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$가 유한 단계에서 멈춘다.

\medskip
\emph{덧붙이는 주의.} $\mR$이 단위원 없는 환이어도 약수사슬조건과 비영아이디얼을 법으로 한 배수사슬조건은 여전히 옮겨진다. 실제로 $\mA$ 대신 $
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k}
$ 꼴의 모든 원소가 이루는 계 $\overline{\mA}$를 고찰한다. $\xi_{k+\lambda}$를 $\xi_\lambda$로 바꾸면 이 계는 다시 $\mA$가 \NFolio{30}{36}된다. 위와 마찬가지로 $\overline{\mA}$에 $2k$개 아이디얼 $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$를 대응시킬 수 있다. 여기서 $\mathfrak a_\lambda$는 $\mR$의 아이디얼이고 $\mathfrak n_\lambda$는 정수환의 아이디얼이다. $\mathfrak n_\lambda$에는 약수사슬조건과 각 비영아이디얼을 법으로 한 배수사슬조건이 성립하므로, $\overline{\mA}$, 따라서 $\mA$에 대한 약수사슬조건의 증명은 그대로 유지된다. 배수사슬조건에서는 $\mC$, 또는 $\overline{\mC}$에 대응하는 $2k$개 아이디얼이 모두 비영아이디얼이라고 요구해야 한다.

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 3.\par}\vspace{0.35em}{\bfseries\large 유한 확대체로의 이행.\par}\end{center}\nopagebreak[4]

수체와 함수체를 이 체계 아래 넣으려면, 서론에서 정식화한 공리 I--V가 유한 확대체로 넘어갈 때 어떻게 옮겨지는지를 보여야 한다.

1. \emph{$\mR$에서 공리 II, 곧 배수사슬조건을 제외한 공리 I--V가 모두 성립한다고 하자. $\mK$는 $\mR$의 분수체이고 $\mL$은 $\mK$의 유한 제1종 확대체라 하자\footnote{Steinitz에 따르면, 모든 원소가 어떤 적당한 확대체에서 서로 다른 일차인자들로 분해되는 소함수의 영점이면 그 대수적 확대체를 “제1종”이라 한다.}. 그러면 $\mL$ 안에서 $\mR$에 대하여 정수적인 모든 원소의 계 $\mS$에는 같은 공리들이 성립하며, $\mS$ 안의 모든 오더에는 정수적 닫힘을 제외한 이 공리들이 모두 성립한다.}

§~1, 3에 따라 $\mS$는 공리 III, IV, 곧 단위원의 존재와 영인자가 없다는 성질이 성립하는 환을 이룬다. §~1, 4의 끝에 따라 $\mS$는 \protect\Example{30}$\mL$ 안에서 정수적으로 닫혀 있다. 또한 $\mL$의 모든 원소는 $\mR$의 적당한 원소를 곱하면 $\mS$의 원소가 되므로 $\mL$은 $\mS$의 분수체이다. 따라서 공리 V가 성립한다.

I의 증명은 알려진 추론으로 얻어진다. 제1종 확대인 $\mL$은 $\mK$에 단 한 원소 $\alpha$를 첨가하여 생기며, 위에 따라 이 원소가 $\mR$에 대하여 정수적이라고 가정할 수 있다. $\alpha$와 더불어 $\mK$에 대한 $\mL$의 Galois 체 안에 있는 켤레원소 $\alpha',\alpha'',\ldots$도 정수적이며, 따라서 그 차들의 곱과 이 차곱의 제곱 $D$도 정수적이다. $\alpha,\alpha',\ldots$가 모두 서로 다르므로 $D$는 $\mK$의 비영원소이고, $\mR$이 $\mK$ 안에서 정수적으로 닫혀 있으므로 $\mR$의 원소이다. 통상적인 추론에 따라 $\mR$의 정수적 닫힘 때문에 $\mS$는 원소 $\xi_i=\alpha^i/D$들이 생성하는, $\mR$에 관한 유한 가군영역 $\mathsf{M}$에 포함된다. 이를 보이려면 $\mS$의 한 원소를 $\xi_i$들로 나타낸 표현에서 켤레원소들로 넘어간 다음 표현계수에 대한 선형방정식계를 풀기만 하면 된다. §~2의 가군정리에 따라 $\mathsf{M}$ 안의 모든 \NFolio{30}{37}$\mR$-가군, 특히 $\mS$의 모든 아이디얼에 약수사슬조건이 성립한다. $\mS$ 안의 임의의 오더의 아이디얼들도 $\mathsf{M}$ 안의 $\mR$-가군이므로 이들에도 약수사슬조건이 성립하고, 모든 오더에는 공리 III, IV도 성립한다.

2. \emph{$\mR$에서 공리 I--V가 모두 성립하면 $\mS$에서도 모두 성립한다. $\mS$ 안의 모든 오더에는 정수적 닫힘을 제외한 모든 공리가 여전히 성립한다.}

1을 고려하면 공리 II만 더 증명하면 된다. §~2의 가군정리의 따름정리에 따라 다음을 보이면 충분하다. $\mS$의 비영아이디얼을 $\mathsf{M}$ 안의 $\mR$-가군 $\mC$로 볼 때, $\mC$에 대응하는 $\mR$의 아이디얼 $\mc_i$가 모두 비영아이디얼이어야 한다. 그런데 $\mC$는 $\mK$에 관하여 $\mathsf{M}$과 같은 유한 선형 랭크를 갖는다. 실제로 $\mC$는 임의의 한 원소 $\gamma$와 더불어 $\gamma\alpha^i$도 포함한다. 따라서 각 $\xi_i$에 대해 $c_i\xi_i$가 $\mC$에 속하게 하는 $\mR$의 원소 $c_i\ne0$가 존재한다. $\xi_i$에 의한 표현의 유일성에 따라 --- 지표는 체의 차수보다 작은 값만 달린다 --- $c_i$는 $\mc_i$에 속하고, 따라서 이것은 비영아이디얼이 된다. 이 논의는 $\mathsf{M}$과 같은 랭크를 갖는 모든 오더에도 유지된다. 더 낮은 랭크의 오더에 대해서는 그 분수체로 넘어간다. 이 체는 $\mK$와 $\mL$의 중간체로서 역시 제1종이고, $\mK$에 대한 그 차수는 오더의 선형 랭크와 같으므로 위 논의가 유지된다. 끝으로 $\mS$와 다른 $\mS$의 오더는 결코 정수적으로 닫혀 있지 않다. 모든 오더가 $\mR$도 포함하므로, 정수적으로 닫혀 있다면 $\mS$까지 포함해야 하기 때문이다.

그러므로 수체와 함수체를 이 체계 아래 넣으려면 기초영역, 곧 정수, 한 부정원의 다항식, 여러 부정원의 다항식의 함수식영역에서 공리 I--V가 성립함을 보이면 충분하다.

3. \emph{유리정수의, 또는 한 체의 원소를 계수로 하는 한 부정원의 다항식의 환 $\mR$에는 공리 I--V가 성립한다.} I과 II는 각 비영수 또는 한 부정원의 각 비영다항식을 법으로 한 잉여류가 각각 유한개, 또는 선형독립인 것이 유한개라는 사실에서 나온다. 또는 모든 아이디얼이 주아이디얼이라는 사실에서도 나온다. 이 사실로부터 아이디얼이 소아이디얼의 거듭제곱곱으로 유일하게 분해되고, 따라서 한 비영아이디얼을 \NFolio{30}{38}나누는 아이디얼은 유한개뿐이라는 것이 따른다. 공리 III, IV는 분명 성립하고, IV는 상등의 정의에서 따른다. 정수적 닫힘 V는 다음에서 나온다. $\mR$의 원소들은 단위원, 곧 1의 약수들을 제외하면 기약원소들로 유일하게 분해된다. 따라서 $\mR$에 들어 있지 않은 분수체의 모든 원소를 $\mR$의 서로소인 두 원소의 몫으로 나타낼 수 있고, 그 분자의 어떤 거듭제곱도 분모로 나누어지지 않는다. 그러므로 그러한 원소는 $\mR$에 대하여 정수적임을 특징짓는 방정식을 만족할 수 없다.

4. \emph{이제 $\mR$을 한 체의 계수 또는 유리정수 계수를 갖는 여러 부정원의 모든 다항식이 이루는 환이라 하자.} 이 경우에도 원소가 단위원을 제외하고 기약원소들로 유일하게 분해되므로, 3에서와 같이 공리 III, IV, V가 성립한다. 약수사슬조건 I은 아이디얼 기저의 존재에 관한 Hilbert 정리의 직접적인 결과이지만, 배수사슬조건 II는 여기서 성립하지 않는다.

그러나 최고차원 아이디얼로 제한하는 것과 같은 \emph{함수식영역}으로 넘어가면 공리 II까지 성립하게 할 수 있다. 그러면 I도 Hilbert 정리를 쓰지 않고 3에서와 같이 증명할 수 있다. 실제로 $\mR$에 한 부정원 $u$를 첨가하여, \emph{$\mR$의 원소를 계수로 하는 $u$의 모든 다항식이 이루는 환 $\mR^*$}을 고찰하고 상등을 계수의 상등으로 정의한다. 통상대로 $\mR^*$의 한 다항식의 계수들의 최대공약수 --- 여기서는 아이디얼 약수가 아니라 $\mR$의 다항식이라는 뜻의 약수이다 --- 이 $\mR$의 단위원이면 그 다항식을 $\mR$에 관하여 원시적이라 한다. 그러면 $\mR^*$의 모든 다항식은 $\mR$의 한 원소와 $\mR^*$의 한 원시다항식의 곱이고, $\mR^*$의 원시다항식들의 곱은 다시 원시적이다.

\emph{$\mR^*$의 분수체 원소 가운데 분모가 $\mR^*$의 원시다항식인 것들의 전체는 하나의 환, 곧 $\mR$의 함수식영역 $\mF$를 이룬다.} 함수식영역 $\mF$에서는 분자와 분모가 모두 $\mR^*$의 원시다항식인 원소들이 정확히 단위원이다. 따라서 $\mF$의 모든 원소는 $\mR$의 한 원소와 $\mF$의 한 단위원의 곱으로 유일하게 표현된다. 이로써 $\mR$ 원소들의 분해정리가 $\mF$의 원소들로 옮겨지고, $\mF$에는 공리 III, IV와 더불어 3에서처럼 V도 성립한다.

또한 $\mF$의 모든 아이디얼은 \emph{주아이디얼}이 된다. 실제로 한 아이디얼은 $\mF$의 임의의 한 원소와 더불어, 여기에 한 단위원을 곱하여 얻는 $\mR$의 원소도 포함한다. 그리고 $\mR$의 임의의 두 원소와 더불어 그 최대공약수도 포함한다. 왜냐하면 아이디얼이 $f(x)=t(x)\overline f(x)$와 $g(x)=t(x)\overline g(x)$를 \NFolio{30}{39}포함하면 $t(x)(\overline f(x)+u\overline g(x))$도 포함하고, $\overline f$와 $\overline g$가 서로소여서 그 선형결합이 단위원이 되면 $t(x)$도 포함하기 때문이다. 따라서 아이디얼의 임의의 원소 $f(x)$에서 시작하여, 아이디얼 안에 이것으로 나누어지지 않는 $g(x)$가 있으면 최대공약수 $t(x)$도 아이디얼에 속하며 $f(x)$의 진약수가 된다. 이 과정을 유한번 되풀이하면 아이디얼의 한 기저원소에 이르고, 따라서 그 아이디얼은 주아이디얼이다. 그러므로 $\mF$에서 아이디얼은 $\mR$ 원소들의 분해에 대응하여 소아이디얼들의 거듭제곱곱으로 유일하게 분해되고, 이로부터 3에서와 같이 공리 I, II가 성립한다. 여기서 고려하는 $\mF$의 분수체의 확대체들은 $\mS$의 한 원소를 첨가하여 생성할 수 있는 것들뿐이다\footnote{이 확대체들에서 $\mF$에 대하여 정수적인 원소의 계는 $\mR$에서 $\mF$로 넘어간 것과 마찬가지로 $\mS$에서 대응하는 함수식영역으로 넘어가도 얻어진다. 예컨대 J.~König, Algebraische Größen, Leipzig 1903, 468/69쪽을 보라.}. 이로써 1, 2를 고려하여 \emph{수체와 함수체에서 공리 I--V가 성립함을 알았다}.

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large § 4.\par}\vspace{0.35em}{\bfseries\large 동형정리. 직합.\par}\end{center}\nopagebreak[4]

이하에서는 환 또는 가군의 성질만을 가정하고 다른 공리는 전제하지 않는다.

1. $\mathsf{M}$과 $\overline{\mathsf{M}}$이 $\mR$에 관한 가군영역(§~2)일 때, $\mathsf{M}$의 각 원소에 $\overline{\mathsf{M}}$의 원소가 단 하나 대응하여 이로써 $\overline{\mathsf{M}}$이 모두 채워지고\footnote{모두 $\overline{\mathsf{M}}$에서 통용되는 상등의 정의의 뜻에서이다. 주 $^{6)}$ 참조.}, 이 대응에서 차와 $\mR$의 같은 원소에 의한 곱셈이 서로 대응하면, 곧 $\beta\sim\overline\beta$와 $\gamma\sim\overline\gamma$에서 언제나 $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$와 $r\beta\sim r\overline\beta$이 따라오면, $\mathsf{M}$이 $\overline{\mathsf{M}}$에 \emph{준동형}(더 정확히는 \emph{가군준동형})이라 하고 $\mathsf{M}\sim\overline{\mathsf{M}}$으로 쓴다.

따라서 $\mathsf{M}$의 $\mR$-가군 $\mB$에는 $\overline{\mathsf{M}}$의 $\mR$-가군 $\overline{\mB}$가 준동형으로 대응한다. 또한 $\overline{\mathsf{M}}$의 한 $\mR$-가군 $\overline{\mC}$의 원소들이 대응하는 $\mathsf{M}$의 원소 \emph{전체} $\mC^*$는, $\overline{\mC}$에 의하여 유일하게 정해지는 $\mathsf{M}$의 $\mR$-가군, 곧 $\overline{\mC}$에 대응하는 가군 $\mC^*$을 이루며 $\mC^*\sim\overline{\mC}$이다. 특히 $\mA$가 $\overline{\mathsf{M}}$의 영원소에 대응하는 가군이면, $\mC^*$는 $\mA$의 약수가 되고, $\mA$를 법으로 합동인 $\mathsf{M}$의 원소들의 류들로 나뉘며, 이 류들은 $\overline{\mC}$의 원소들과 일대일로 대응한다. $\mathsf{M}$의 $\mB$에서 $\overline{\mathsf{M}}$의 $\overline{\mB}$로 갔다가 거기서 다시 $\mB^*$로 돌아오면 $\mB^*=(\mB,\mA)$, \NFolio{30}{40}따라서 $\mB$와 $\mA$의 최대공약수가 된다. 그러므로 $\mB$가 $\mA$의 약수이면 $\mB^*=\mB$이다.

$\mathsf{M}$과 $\overline{\mathsf{M}}$의 원소 대응이 양방향으로 유일하면 두 영역을 \emph{동형}(더 정확히는 \emph{가군동형})이라 하고 $\mathsf{M}\simeq\overline{\mathsf{M}}$으로 쓴다.

$\mA$가 $\mathsf{M}$ 안의 임의의 $\mR$-가군일 때, $\mA$에 따른 합동을 새 상등관계로 삼으면 $\mathsf{M}$과 준동형인 가군영역 $\overline{\mathsf{M}}$, 곧 \emph{잉여류가군} $\mathsf{M}\mid\mA$가 생긴다. 이때 $\mathsf{M}$의 각 원소에는 $\overline{\mathsf{M}}$에서 그와 같은 모든 원소만이 대응한다. $\overline{\mathsf{M}}$에서 상등의 정의로부터 동일성으로 넘어간다는 것은 $\overline{\mathsf{M}}$에서 같은 모든 원소를 하나의 류, 곧 \emph{잉여류}로 묶고 이 잉여류들을 $\overline{\mathsf{M}}$의 새 원소로 본다는 뜻이다\footnote{이에 대해서는 주 $^{6)}$ 참조.}.

\emph{잉여류가군으로 넘어가면 모든 준동형이 생성된다.} 실제로 $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$이고 $\mA$가 $\overline{\overline{\mathsf{M}}}$의 영원소에 대응하는 가군이면, 위에서 보았듯이 $\overline{\overline{\mathsf{M}}}$은 \emph{잉여류가군} $\mathsf{M}\mid\mA$\emph{와 동형}이다.

2. \emph{제1동형정리.} \emph{$\overline{\mathsf{M}}$이 잉여류가군 $\mathsf{M}\mid\mA$이고 $\mC$가 $\mA$의 약수이면 $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$ 이다.} 실제로 $\mA$에 따른 합동은 $\mC$에 따른 합동이기도 하다. 따라서 $\mA$에 따라 같은 원소들은 $\mC$에 따라서도 같고, 먼저 원소들을 $\mA$에 따라 같게 놓아 $\overline{\mathsf{M}}$으로 넘어간 뒤 그 가운데 $\mC$에 따라 같은 것들을 묶어서 잉여류가군 $\mathsf{M}\mid\mC$, 곧 $\mC$에 따른 상등을 만들 수 있다. 이는 $\overline{\mathsf{M}}$에서 $\overline{\mC}$에 따라 같게 놓는 것, 곧 $\overline{\mathsf{M}}\mid\overline{\mC}$를 만드는 것과 같다.

\emph{제2동형정리.} \emph{$\mB$와 $\mA$가 $\mathsf{M}$의 가군이면 $(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$ 이다.} 실제로 1에 따라, $(\mB,\mA)\mid\mA$을 $\overline{\mB}$와 같다고 놓으면 $\mB$는 $\overline{\mB}$와 준동형이 된다. 이때 $[\mB,\mA]$의 모든 원소와 오직 이 원소들만이 $\overline{\mB}$의 영원소에 대응하므로, 다시 1에 따라 위 동형을 얻는다.

3. $\mR$과 $\overline{\mR}$이 (가환)환일 때, $\mR$의 각 원소에 $\overline{\mR}$의 원소가 단 하나 대응하여 이로써 $\overline{\mR}$이 모두 채워지고 이 대응에서 차와 곱이 서로 대응하면, $\mR$이 $\overline{\mR}$에 \emph{준동형}(더 정확히는 \emph{환준동형})이라 하고 $\mR\sim\overline{\mR}$으로 쓴다. 원소의 대응이 양방향으로 유일하면 두 환을 \emph{동형}(더 정확히는 \emph{환동형})이라 하고 $\mR\simeq\overline{\mR}$으로 쓴다.

1, 2의 모든 논의에서 가군을 $\mR$의 아이디얼로 바꾸고\footnote{비가환환에서는 양쪽아이디얼을 바탕에 두어야 한다.}, 가군준동형과 가군동형을 환준동형과 환동형으로 바꾸어도 그대로 성립한다. 특히 $\mc$가 \NFolio{30}{41}$\ma$의 약수이면, $\ma$에 따른 합동을 새 상등관계로 도입하여 \emph{잉여류환} $\mc\mid\ma$를 얻는다. 이제 잉여류의 곱도 정의된다는 점에 유의해야 한다.

$\mc$는 $\mc\mid\ma$와 준동형이고, 모든 준동형은 이 방식으로 생성된다. 2에서와 같은 동형정리들이 성립한다.

\emph{제1동형정리.} $\overline{\mR}$이 잉여류환 $\mR\mid\ma$이고 $\mc$가 $\ma$의 약수이면 환동형의 뜻에서 $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$ 이다.

\emph{제2동형정리.} $\mb$와 $\ma$가 $\mR$의 아이디얼이면 환동형 $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$ 이 성립한다\footnote{군론에서 알려진 이 동형정리들은 가군에 대해서는 조금 더 특수한 형태로 Dedekind에게서 처음 나타난다(제3판, 484쪽). 위의 아이디얼 형태는 Masazo Sono: On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919), 특히 2, 215쪽에 있다. 각각 제2동형정리만 명시적으로 진술되어 있다.}.

4. 이하에서는 \emph{서로소인 아이디얼}들에 관한 계산법칙들을 모으며\footnote{Dedekind에게서 유래한 형태(제4판, §~178, III--VIII)로 제시한다. 근래의 서술에서 늘 나타나는 단위원을 이용한 계산은 훨씬 번거롭다.}, 여기서 5의 직합에 관한 정리들이 나온다. 가환환 $\mR$에 곱셈의 \emph{단위원 $e$의 존재}를 가정한다. $\mo$를 단위아이디얼이라 하면 모든 아이디얼 $\mR$에 대해 $\ma=\mo\ma$이다. 두 아이디얼 $\ma,\mb$의 최대공약수 $(\ma,\mb)$가 $\mo$이면 둘을 서로소라 한다.

\emph{4$\alpha$. $(\ma,\mb)=\mo$이면 $(\ma,\mb\mc)=(\ma,\mc)$이다.} 실제로 $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ 는 $(\ma,\mb\mc)$로 나누어지고, 역으로도 그러하다. 이로부터 다음이 따른다.

\emph{4$\beta$. $\mc\mb\equiv0(\ma)$, $(\ma,\mb)=\mo$이면 $\mc\equiv0(\ma)$이다.} 실제로 $\mc\mb\equiv0(\ma)$는 $(\ma,\mb\mc)=\ma$와 같은 말이다. 그러므로 $(\ma,\mb)=\mo$에 따라 $(\ma,\mc)=\ma$, 곧 $\mc\equiv0(\ma)$이기도 하다. 더 나아가 다음이 따른다.

\emph{4$\gamma$. 아이디얼 $\ma_1,\ldots,\ma_r$ 각각이 아이디얼 $\mb_1,\ldots,\mb_s$ 각각과 서로소이면, $\ma_i$들의 곱은 $\mb_i$들의 곱과 서로소이다.} 실제로 $(\ma,\mb)=\mo$, $(\ma,\mc)=\mo$에서 $(\ma,\mb\mc)=\mo$가 나오고, 이를 유한번 되풀이하면 주장에 이른다.

4$\alpha$, 4$\gamma$에서 다음을 얻는다.

\emph{4$\delta$. 아이디얼 $\mb_1,\ldots,\mb_r$이 쌍마다 서로소, 곧 $i\ne k$일 때 $(\mb_i,\mb_k)=\mo$이면, 그 최소공배수는 그 곱과 같다.} $(\ma,\mb)=\mo$, $\mv=[\ma,\mb]$라 하자. 그러면 $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma,\mb)$이고, \NFolio{30}{42}$\ma\mb\equiv0(\mv)$이므로 $\mv=\ma\mb$이다. 4$\gamma$에 유의하며 이를 유한번 되풀이하면 주장에 이른다.

\emph{4$\varepsilon$. 아이디얼 $\mb_1,\ldots,\mb_r$이 쌍마다 서로소이고 $\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$ 로 놓으면 $(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$, 따라서 $(\ma_1,
\ldots,\ma_r)=\mo$이다.} 실제로 분배법칙에 따라 $(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$이다. 따라서 $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$이고, 번호를 알맞게 매겨 이를 유한번 되풀이하면 주장에 이른다.

$\mm=[\mb_1,\ldots,\mb_r]$이라는 표현에서 $\ma_i$를 $\mb_i$의 보충부분이라 한다.

5. 다시 가환환 $\mR$에 곱셈 단위원이 존재한다고 가정한다. $\mR$의 모든 원소 $c$가 $c=a_1+a_2+\ldots+a_r$ 꼴로---여기서 각 $a_i$는 $\ma_i$의 원소이다---정확히 한 가지 방식으로 표현되면, 환 $\mR$을 아이디얼 $\ma_1,\ldots,\ma_r$의 \emph{직합}이라 하고 $\mR=\ma_1+\ma_2+\ldots+\ma_r$로 쓴다.

\emph{영아이디얼이 쌍마다 서로소인 아이디얼 $\mb_1,\ldots,\mb_r$의 최소공배수이고 $\ma_i$가 $\mb_i$의 보충부분이면, $\mR$은 아이디얼 $\ma_1,\ldots,\ma_r$의 직합이다.} 실제로 $\mo=(\ma_1,\ldots,\ma_r)$이므로 $\mR$의 모든 원소는 $\ma_i$들에 의한 덧셈표현을 적어도 하나 가진다. $[\ma_i,\mb_i]=(0)$이므로 이 표현은 유일하다. 실제로 $0=a_1+a_2+\ldots+a_r=a_i+b_i$이면 $a_i=0$이다. 제2동형정리에 따라 $\ma_i$는 \emph{잉여류환 $\mR\mid\mb_i$와 동형}이다. “직교관계” $\ma_i\ma_k=(0)$ ($i\ne k$)와 $\ma_i^2=\ma_i$가 성립한다. 마지막 식은 $\ma_i=\mo\ma_i$에서 나온다.

\emph{역으로 $\mR$의 직합 표현 $\mR=\ma_1+\ma_2+\ldots+\ma_r$ 이 존재하고 $\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$ 로 놓으면, $\mb_i$들은 쌍마다 서로소이고 그 최소공배수는 영아이디얼이다.} 실제로 $\mo=(\ma_i,\mb_i)$에서 $k\ne i$일 때 $\mb_k$가 $\ma_i$의 약수이므로 $\mo=(\mb_k,\mb_i)$가 따른다. 또 $c$가 모든 $\mb_i$로 나누어진다고 하자. 그러면 $
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)}
$ 이고 각 $a_i^{(\lambda)}\equiv0(\ma_i)$이다. 표현의 유일성에 따라 매번 한 성분이 0이 되는 데서 모든 $\lambda$에 대해 $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$이고, 따라서 $c=0$이다\footnote{5의 정리들은 직합과 직접교집합의 관계에 관한 일반정리의 특수한 경우이다. H.~Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. \textbf{20} (1924), 165--187쪽, §~6을 보라. 그곳의 논의는 군 개념을 가군과 아이디얼이 특수한 경우로 들어갈 만큼 일반적으로 잡아도 그대로 유지된다.}.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 5.\par}
\vspace{0.35em}
{\bfseries\large 소아이디얼과 으뜸아이디얼.\par}
\end{center}\nopagebreak[4]

다시 $\mR$을 가환환이라 하되, \NFolio{30}{43}단위원의 존재를 포함하여 다른 어떤 공리도 가정하지 않는다. 소아이디얼과 으뜸아이디얼에 관한 기본사실들을 모은다\footnote{Idealtheorie, §~4에서는 약수사슬조건이라는 공리 I을 가정하였다. 그래서 소아이디얼과 으뜸아이디얼의 어느 성질이 이 공리와 무관한지가 뚜렷하게 드러나지 않는다.}.

1. $\mR$의 한 아이디얼 $\mpideal$에 따른 잉여류환 $\mR\mid\mpideal$이 영인자가 없는 환이면 이를 \emph{약한 소아이디얼}이라 한다. 즉 $a\not\equiv0(\mpideal)$, $b\not\equiv0(\mpideal)$이면 언제나 $ab\not\equiv0(\mpideal)$이다. $\mR$의 한 아이디얼 $\mpideal^*$에 따른 잉여류환 $\mR\mid\mpideal^*$에 \emph{영인자아이디얼}이 없으면 이를 \emph{강한 소아이디얼}이라 한다. 즉 $\ma\not\equiv0(\mpideal^*)$, $\mb\not\equiv0(\mpideal^*)$이면 언제나 $\ma\mb\not\equiv0(\mpideal^*)$이다. $\ma,\mb$를 주아이디얼로 특수화하면 \emph{모든 강한 소아이디얼은 약한 소아이디얼이기도 하다}. 역으로 \emph{모든 약한 소아이디얼도 강한 소아이디얼}이므로, 단순히 \emph{소아이디얼}이라 말할 수 있다. 실제로 $\mpideal$이 약한 소아이디얼이고 $\ma\not\equiv0(\mpideal)$, $\mb\not\equiv0(\mpideal)$이라 하자. 또 $a$와 $b$를 각각 $a\not\equiv0(\mpideal)$, $b\not\equiv0(\mpideal)$인 $\ma$와 $\mb$의 원소라 하자. 그러면 $ab\not\equiv0(\mpideal)$, 따라서 $\ma\mb\not\equiv0(\mpideal)$이므로 $\mpideal$은 강한 소아이디얼이기도 하다.

2. 잉여류환 $\mR\mid\mq$에서 모든 영인자의 어떤 거듭제곱이 0이 되면 $\mR$의 아이디얼 $\mq$를 \emph{약한 으뜸아이디얼}이라 한다. 즉 $a\not\equiv0(\mq)$이고 모든 $\varkappa$에 대해 $b^\varkappa\not\equiv0(\mq)$이면 언제나 $ab\not\equiv0(\mq)$이다. $\mR\mid\mq$에서 영인자가 되는 $\mR$의 모든 원소의 계 $\mpideal$은 아이디얼을 이루며, $\mq$의 약수인 소아이디얼이다. 이를 \emph{연관 소아이디얼}이라 한다. 실제로 $a$와 더불어 $ra$도 영인자이고, $a$와 $b$와 더불어 $a-b$도 영인자이다. 마지막 말은 $a^\varkappa$, $b^\lambda$와 더불어 $(a-b)^{\varkappa+\lambda}$도 언제나 $\mq$로 나누어지기 때문이다. 또한 $a$가 영인자가 아니면 정의에 따라 $a$의 어떤 거듭제곱도 영인자가 아니다. 따라서 $a\not\equiv0(\mpideal)$, $b\not\equiv0(\mpideal)$이면 $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$, 따라서 $ab\not\equiv0(\mpideal)$이다.

잉여류환 $\mR\mid\mq^*$에서 모든 영인자\emph{아이디얼}의 어떤 거듭제곱이 0이 되면 $\mR$의 아이디얼 $\mq^*$를 \emph{강한 으뜸아이디얼}이라 한다. 즉 $\ma\not\equiv0(\mq^*)$이고 모든 $\varkappa$에 대해 $\mb^\varkappa\not\equiv0(\mq^*)$이면 언제나 $\ma\mb\not\equiv0(\mq^*)$이다. 약한 으뜸아이디얼의 경우와 같이 다음을 보인다. $\mR\mid\mq^*$에서 영인자아이디얼이 되는 $\mR$의 모든 아이디얼의 최대공약수는 $\mq^*$의 약수인 한 소아이디얼, 곧 \emph{연관 소아이디얼}을 이룬다. 역으로 같은 연관 소아이디얼 $\mpideal$을 갖는 모든 으뜸아이디얼을 “$\mpideal$에 속한다”고 한다.

\NFolio{30}{44}$\ma,\mb$를 주아이디얼로 특수화하면 \emph{모든 강한 으뜸아이디얼은 약한 으뜸아이디얼이기도 하다}. \emph{그러나 일반적으로 그 역은 성립하지 않는다}\footnote{R.~Hölzer가 알려 준 다음 예가 이를 보인다. $\mR$을 한 체를 계수로 하는 가산개의 부정원 $x_i$의 다항식영역이라 하고 $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$ 라 하자. 잉여류환의 영인자들은 정확히 $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$로 나누어지는 다항식들이며, 이 영인자들의 어떤 거듭제곱은 각각 $\mq$로 나누어진다. 따라서 $\mq$는 $\mpideal$을 연관 소아이디얼로 갖는 \emph{약한 으뜸아이디얼}이다. 그러나 $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$, $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$로 놓으면 $\ma\mb\equiv0(\mq)$이지만 $\ma$나 $\mb$의 어떤 거듭제곱도 $\mq$로 나누어지지 않으므로 $\mq$는 \emph{강한 으뜸아이디얼이 아니다}.}. \emph{그러나 $\mR$에 약수사슬조건이라는 공리 I을 가정하면 모든 약한 으뜸아이디얼은 강한 으뜸아이디얼이기도 하다.} 따라서 단순히 \emph{으뜸아이디얼}이라 말할 수 있다. 실제로 $\mq$가 약한 으뜸아이디얼이고 $\ma\not\equiv0(\mq)$, 또 모든 $\varkappa$에 대해 $\mb^\varkappa\not\equiv0(\mq)$이라 하자. 그러면 $a\not\equiv0(\mq)$이고 모든 $\varkappa$에 대해 $b^\varkappa\not\equiv0(\mq)$인, $\ma$의 원소 $a$와 $\mb$의 원소 $b$\emph{가 존재한다}. 따라서 $ab\not\equiv0(\mq)$, 곧 $\ma\mb\not\equiv0(\mq)$이다. 실제로 $\mb$의 각 $b$마다 $b^\lambda\equiv0(\mq)$이게 하는 지수 $\lambda$가 존재한다면, 유한개의 기저원소의 지수를 $\lambda_1,\ldots,\lambda_r$라 할 때 $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$일 것이다\footnote{공리 I로부터 유한 아이디얼 기저를 끌어내려면 $\mR$에 고정된 정렬순서를 바탕에 두어야 한다(§~6 참조).}. 이 마지막 논의는 다음도 보인다. $\mpideal$이 연관 소아이디얼을 뜻할 때 $\mpideal^\varrho\equiv0(\mq)$이 되게 하는 (최소) 지수 $\varrho$가 존재한다. $\varrho$를 \emph{$\mq$의 지수}라 한다.

3. 이하에서는 다시 약수사슬조건을 \emph{가정하지 않는다}. 유한개의 아이디얼의 최소공배수 $[\ma_1,\ldots,\ma_r]$에서 어떤 $\ma_i$도 나머지 아이디얼들의 최소공배수를 나누지 않아 어느 $\ma_i$도 생략할 수 없으면 이를 \emph{최단표현}이라 한다.

\emph{같은 소아이디얼 $\mpideal$에 속하는 유한개의 약한 또는 강한 으뜸아이디얼의 최소공배수는 다시 $\mpideal$을 연관 소아이디얼로 갖는 약한 으뜸아이디얼이다. 서로 다른 소아이디얼들에 속하는 유한개의 약한 또는 강한 으뜸아이디얼에 의한 최단표현은 약한 또는 강한 으뜸아이디얼이 아니다.} $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$이고 $\mpideal$이 약한 으뜸아이디얼 $\mq_i$들의 연관 소아이디얼이라 하자. 그러면 $\mpideal$은 어떤 거듭제곱이 $\mathfrak{k}$로 나누어지는 모든 원소의 전체이기도 하다. $a\not\equiv0(\mathfrak{k})$이고 모든 $\varkappa$에 대해 $b^\varkappa\not\equiv0(\mathfrak{k})$이면 $b\not\equiv0(\mpideal)$이고, 적어도 한 지표 $i$에 대해 $a\not\equiv0(\mq_i)$이다. 따라서 $ab\not\equiv0(\mq_i)$, 곧 $ab\not\equiv0(\mathfrak{k})$이다. 줄곧 원소를 아이디얼로 바꾸면 더는 $\mb\not\equiv0(\mpideal)$을 결론낼 수 없다.

이제 $\mm=[\mq_1,
\ldots,\mq_r]$을, $i\ne k$일 때 $\mpideal_i\ne\mpideal_k$인 약한 으뜸아이디얼들에 의한 최단표현이라 하고 $r\geqq2$이라 하자. 그러면 연관 소아이디얼들 가운데 나머지 어느 것도 나누지 않는 것이 적어도 하나, 이를테면 $\mpideal_1$이 있다. $\mpideal$들의 모든 진배수사슬은 많아야 $r$단계 뒤에 멈추어야 하기 때문이다. 따라서 $a_i^{\varrho_i}\equiv0(\mq_i)$이고 \NFolio{30}{45}$a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$이 되는 $\mpideal_i$의 원소 $a_i$들이 있다. 나아가 $q_1\not\equiv0(\mm)$을 $\mq_1$의 원소라 하면, $q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$ 이 되지만 $(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$의 어떤 거듭제곱도 $\mm$으로 나누어지지 않는다. 그렇지 않으면 $\mpideal_1$로 나누어짐이 따라올 것이기 때문이다. 따라서 $\mm$은 약한 으뜸아이디얼이 아니다. 줄곧 원소를 아이디얼로 바꾸면, 곧 $q_1$을 $\mq_1$로, $a_i$를 $\ma_i[\not\equiv0(\mpideal_1)$이지만 $\ma_i^{\varrho_i}\equiv0(\mq_i)]$인 것으로 바꾸면, 강한 으뜸아이디얼에 대한 증명이 나온다\footnote{약수사슬조건을 불필요하게 만든 이 원래 증명의 수정은 B.~L. van der Waerden에게서 배웠다.}.

4. \emph{가군 몫과 아이디얼 몫.} $\mT$를 $\mR$의 확대환이라 하고, $\mA,\mB,\mC,\ldots,$를 $\mT$ 안의 $\mR$-가군이라 하자. \emph{몫} $\mC=\mA:\mB$는 다음 조건을 만족하는 가군으로 정의한다. $\mC\mB\equiv0(\mA)$이고, $\mD\mB\equiv0(\mA)$이면 $\mD\equiv0(\mC)$이다. 따라서 $\mC$는 $\mC\mB\equiv0(\mA)$이게 하는 “가장 작은” 가군이다. 이 조건으로 몫은 $\mD\mB\equiv0(\mA)$인 모든 가군 $\mD$의 최대공약수로서 유일하게 결정된다. 영가군은 확실히 그러한 가군이므로 이 $\mD$들은 존재한다.

정의로부터 다음이 따른다. $\mB$가 $\overline{\mB}$의 배수이면 $\mA:\overline{\mB}$는 $\mA:\mB$의 배수이다. $\mA$가 $\overline{\mA}$의 배수이면 $\mA:\mB$는 $\overline{\mA}:\mB$의 배수이다. 또한 $
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB
$ 이다. 확대환 $\mT$가 $\mR$과 같으면 가군 몫은 \emph{아이디얼 몫} $\ma:\mb$이 되고, 위 계산법칙들이 그대로 성립한다. $\ma\mb\equiv0(\ma)$이므로 이 경우에는 $\ma\equiv0(\ma:\mb)$도 따른다.

5. \emph{$\ma:\mb=\ma$이면 $\mb$가 $\ma$에 대하여 상대소라고 한다.} 따라서 $\mb$가 $\ma$에 대하여 상대소일 필요충분조건은 $\md\mb\equiv0(\ma)$이면 언제나 $\md\equiv0(\ma)$인 것이다. 4의 계산법칙에서 다음이 따른다. \emph{$\mb$와 $\mc$가 $\ma$에 대하여 상대소이면 그 곱과 최소공배수도 $\ma$에 대하여 상대소이다.} $\mb$가 $\ma$에 대하여 상대소이고 $\ma$도 $\mb$에 대하여 상대소이면 $\ma$와 $\mb$를 서로 상대소라고 한다. §~4, 4$\beta$에서, $\ma$와 $\mb$가 서로소이면 서로 상대소이기도 하다는 것이 따른다.

\setcounter{footnote}{25}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 6.\par}
\vspace{0.35em}
{\bfseries\large 약수사슬조건을 가정한 아이디얼론.\par}
\end{center}\nopagebreak[4]

약수사슬조건이라는 \emph{공리 I이 성립}하는 가환환 $\mR$을 바탕에 두고, 이하에서는 언제나 $\mR$의 \emph{모든 원소에 대한 고정된 정렬순서}도 바탕에 둔다. 그러면 $\mR$의 \emph{모든 아이디얼에도 정렬순서}가 주어진다. 실제로 이 두 가정에서 $\mR$의 모든 아이디얼이 유한개의 원소로 이루어진 아이디얼 기저를 갖는다는 것이 곧바로 나온다. 이제 $\mR$ 원소의 \NFolio{30}{46}정렬순서에서 $\mR$의 모든 유한 부분집합의 준사전식 순서로 넘어가고\footnote{그 뜻은 다음과 같다. 유한 부분집합 $\mathfrak A_n$의 원소 $a_1,\ldots,a_n$을, 지표의 순서가 $\mR$에 주어진 정렬순서와 일치하도록 나타낸다고 하자. 각 부분집합 $\mathfrak A_n$은 원소가 $m>n$개인 부분집합보다 앞선다. $\mathfrak A_n$과 $\mathfrak B_n$이 같은 수의 원소로 이루어진 부분집합이면, 대응하는 $b_i$와 다른 첫 원소 $a_i$가 $\mR$의 정렬순서에서 $b_i$보다 앞설 때 $\mathfrak A_n$이 $\mathfrak B_n$보다 앞선다고 한다. 이로써 유한 부분집합들의 모든 계에 첫 원소 $\mathfrak A_n$이 대응한다.\par 따라서 $\mR$의 정렬순서가 주어지면 다른 선택공리는 필요 없다. 특히 대수적 수체의 경우처럼 $\mR$이 가산집합이면 선택공리를 전혀 바탕에 두지 않는다.\par 아이디얼론에서 선택공리가 하는 역할은 Idealtheorie, 주 $^{9)}$에서 자세한 설명 없이 지적하였다.}, 각 아이디얼에는 가능한 여러 기저 가운데 유한 부분집합의 정렬순서에서 첫째인 것을 특수기저로 대응시키면, 유한 부분집합들과 더불어 아이디얼들도 정렬된다.

\emph{정리 I.} \emph{약수사슬조건을 가정하면 $\mR$의 모든 아이디얼은 유한개의 기약아이디얼의 최소공배수로 표현된다. 여기서 기약아이디얼이란 두 진약수의 최소공배수로 표현되지 않는 아이디얼이다.}

증명을 위해 다음을 보이면 된다. 한 아이디얼 $\mm$에 정리 I이 성립하지 않으면, $\mm$에는 정리 I이 역시 성립하지 않는 진약수가 있다. 그러면 가정한 약수사슬조건에 어긋나게 유한 단계에서 멈추지 않는 약수사슬을 구성할 수 있다. 실제로 $\mm$은 가약이어야 한다. 그렇지 않으면 $\mm=[\mm]$이 요구되는 표현을 주기 때문이다. $\mm=[\ma,\mb]$이면 정리 I은 $\ma$와 $\mb$에 동시에 성립할 수 없다. 그렇다면 $\mm$에도 대응하는 표현이 생기기 때문이다. 따라서 $\mm$에는 정리 I이 성립하지 않는 진약수들이 있고, 그 가운데 아이디얼의 정렬순서에서 첫째를 $\ma_1$이라 하자. 같은 방식으로 $\ma_1$의 진약수 $\ma_2$, 일반적으로 $\ma_i$의 진약수 $\ma_{i+1}$를 구성하면, 잘 정의되면서 유한 단계에서 멈추지 않는 약수사슬을 얻어 가정에 모순된다\footnote{모든 가군계에 약수사슬조건을 가정하면 정리 I은 가군영역에도 그대로 성립한다. 정리 I은 순전히 집합론적 성격을 가지며, 아이디얼의 정렬순서를 증명에 쓰는 유일한 정리이기도 하다. 모든 연산과 무관하게 다음 집합론적 개념들만 문제된다.\par 한 집합 \(\mathfrak M\)에서 그 멱집합의 한 부분집합 \(\Sigma\), 곧 부분집합들의 한 계를 택한다. \(\Sigma\)가 정렬되어 있다고 가정하고, \(\Sigma\)의 원소를 이를테면 \(\Sigma\)-집합이라 부르자. \(\Sigma\)에는 \emph{사슬조건}을 가정한다. 곧 \(\mathfrak A_\nu\)가 \(\mathfrak A_{\nu-1}\)의 진상위집합인 \(\Sigma\)-집합들의 모든 사슬 \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\)는 유한 단계에서 멈춘다. \(\Sigma\)-집합 \(\mathfrak A\)는, 모두 \(\mathfrak A\)의 진상위집합인 두 \(\Sigma\)-집합의 교집합이면 \emph{가약}, 그 반대의 경우에는 기약이라 한다. 그러면 위의 논의는 다음을 준다. \emph{모든 \(\Sigma\)-집합은 유한개의 기약 \(\Sigma\)-집합의 교집합으로 나타낼 수 있다.}}.

가정한 \NFolio{30}{47}약수사슬조건에 따라 §~5, 2에서 단순히 으뜸아이디얼이라 말할 수 있다. 으뜸성과 기약성의 관계는 다음과 같다.

\emph{정리 II.} \emph{약수사슬조건을 가정하면 모든 기약아이디얼은 으뜸이다. 다시 말해, 으뜸이 아닌 모든 아이디얼은 가약이다.}

잉여류환 $\mR\mid\mm$으로 넘어가도 준동형 때문에 약수사슬조건이 유지되고, $\mm$을 최소공배수로 나타내는 표현에는 영아이디얼의 표현이 대응하며, 제1동형정리(§~4, 3)에 따라 $\mm$의 으뜸 약수에는 $\mR\mid\mm$의 으뜸아이디얼이 대응하고 그 역도 성립한다. 따라서 잉여류환에서 영아이디얼을 분해하는 문제로 제한할 수 있다. 이 환도 같은 일반성을 가지므로 처음부터 분해할 아이디얼을 $\mR$의 영아이디얼이라 해도 된다.

이제 $\mR$의 영아이디얼이 으뜸이 아니라고 하자. 그러면 $\ma\ne(0)$, 모든 $\varkappa$에 대해 $\mb^\varkappa\ne(0)$이지만 $\ma\mb=(0)$인 아이디얼쌍 $\ma,\mb$가 적어도 하나 존재하며, $\mb$는 주아이디얼이라고 가정해도 된다. 가정에 따라 유한 단계에서 멈추는 아이디얼 몫의 약수사슬 $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$ 을 만든다. 예컨대 $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$가 이 사슬에서 그 뒤의 모든 아이디얼과 같다고 하자. 그러면 $\mt=\mt:\mb$, 곧 $\mb$가 $\mt$에 대하여 상대소이다. 또한 $\mt$는 $\ma$의 약수이므로 영아이디얼과 다르고, 모든 지수 $\varkappa$에 대해 $\mb^\varkappa$도 영아이디얼과 다르다. 따라서 정리 II를 증명하려면 표현 $
(0)=[\mt,\mb^{m+1}]
$ 을 보이면 충분하다.\par 정의에 따라 \[
\mb^{m-1}\mt\equiv0(\ma),\qquad\text{따라서}\qquad \mb^m\mt=(0),
\] 이다. 그러므로 \[
\mc=[\mt,\mb^{m+1}]\equiv0(\mb^m\mt).
\] 만 보이면 된다. 이는 $\mb$가 주아이디얼이고 $\mt$에 대하여 상대소라는 가정에서 따른다. $\mc$의 모든 원소 $c$는 $\mb^{m+1}$로 나누어지므로, $n$을 정수의 기호라 할 때 \[
 c=k b^{m+1}+n b^{m+1}=r b^m,
\] 으로 표현된다. 여기서 $r$은 다시 $\mR$의 원소이다. $c\equiv0(\mt)$에서 $r b^m\equiv0(\mt)$이고, $\mt:\mb=\mt$이므로 $r\equiv0(\mt)$이다. 따라서 $c\equiv0(\mt\mb^m)$이고 정리 II가 증명되었다.

\emph{정리 III.} \emph{약수사슬조건을 가정하면 모든 아이디얼은 서로 다른 소아이디얼들에 속하는 유한개의 으뜸아이디얼, 곧 극대 으뜸성분들의 최소공배수로 된 최단표현을 갖는다}\footnote{연관 소아이디얼들과 고립성분들은 유일하게 결정된다. Idealtheorie, 또는 W.~Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. \textbf{90} (1923), 55--64쪽을 보라. §~7에서는 그곳에 나타나는 단순한 특수한 경우에 유일성을 직접 증명한다. 그곳에서 유일하다고 판정되는 으뜸아이디얼들은 고립성분이다.}.

그러한 \NFolio{30}{48}표현을 얻으려면 정리 I에 따라 존재하는 기약아이디얼, 따라서 정리 II에 따라 으뜸아이디얼에 의한 표현을 가능한 대로 최단표현으로 바꾸기만 하면 된다. 같은 소아이디얼에 속하는 으뜸아이디얼들을 묶으면 §~5, 3에 따라 요구되는 표현을 얻는다. 이 성분들 가운데 어떤 것들의 최소공배수도 더는 으뜸이 아니므로 으뜸성분들을 극대라고 부를 수 있다.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 7.\par}
\vspace{0.35em}
{\bfseries\large 이중사슬조건을 가정한 아이디얼론.\par}
\end{center}\nopagebreak[4]

지금까지 전개한 이론에 비해 생기는 단순화는 1, 2에서 제시할 보조정리들에 기초한다.

1. \emph{영인자가 없는 가환환에서 배수사슬조건이 성립하면 그 환은 체이기도 하다.} $a\ne0$일 때 방정식 $ax=b$가 언제나 환 안에서 해를 갖는다는 것을 보이면 된다. 해가 둘 이상일 수 없다는 것은 환에 영인자가 없다는 가정에서 따른다.

$\ma$를 $a$에서 생성되는 주아이디얼이라 하자. 가정에 따라 거듭제곱의 열은 유한 단계에서 멈춘다. 예컨대 $\ma^m$이 그 뒤의 모든 것과 같다고 하자. $\mb$를 $b$에서 생성되는 주아이디얼이라 하면 \[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{단}\quad \ma^{m+1}\mb=(a^{m+1}b).
\] 특히 원소 $a^m b$에 대해, $n$을 정수의 기호라 할 때 \[
 a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\] 인 표현이 나온다. 여기서 $c$는 다시 $\mR$의 원소이다. 가정에 따라 영인자가 없으므로 $b=ac$이고, 체의 성질이 증명되었다.

2. 1에서 곧바로 다음을 얻는다.\par \emph{보조정리:} \emph{가환환에서 배수사슬조건이 성립하면, 소아이디얼은 $\mo$와 다른 진약수를 갖지 않는다.}

마찬가지로 다음 \emph{보충}이 따른다. \emph{비영아이디얼을 법으로 한 배수사슬조건이라는 공리 II만 성립하면, 모든 비영 소아이디얼은 $\mo$와 다른 진약수를 갖지 않는다.}

\NFolio{30}{49}실제로 소아이디얼 $\mpideal$에 따른 잉여류환은 정의에 따라 영인자가 없는 환이고, 준동형 때문에 여기서도 배수사슬조건이 성립하므로 1에 따라 체이다. $\mpideal$의 약수들과 잉여류환의 아이디얼들이 일대일로 대응하므로 $\mpideal$은 $\mo$와 다른 진약수를 갖지 않는다\footnote{$\mR$, 따라서 $\mo$, 곧 $\mR$의 모든 원소로 이루어진 단위아이디얼에는 단위원이 존재하지 않아도 된다. 1에 따라 잉여류환에는 한 단위류가 존재하지만 그렇다. 이 종류의 가장 단순한 예는 --- 보충의 더 약한 경우에 해당한다 --- 모든 짝수의 계이다.}.

\emph{정리 IV.} \emph{가환환에서 이중사슬조건이 성립하면, 한 아이디얼의 모든 최단표현에서 단위아이디얼 $\mo$에 속하지 않는 으뜸성분들은 유일하게 결정된다.}

\emph{보충.} \emph{공리 I, II를 가정하면 정리 IV는 모든 비영아이디얼에 성립한다.}

$
\mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
$ 가 $\mm$의 극대 으뜸성분들에 의한 최단표현이고, $\mo,\mpideal_1,\ldots,\mpideal_r$ 및 $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}$가 각각 연관 소아이디얼이라 하자. $\mo$에 속하는 으뜸아이디얼이 나타나지 않으면 $\mq$, 또는 $\mbar\mq$는 생략한다. 식 $
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm)
$ 때문에 각 $\mbar\mpideal_i$는 어떤 $\mpideal_i$을 나누어야 하고, 보조정리에 따라 그 아이디얼과 같다. 똑같이 각 $\mpideal_k$도 어떤 $\mbar\mpideal_k$와 같아야 하므로 $\mo$와 다른 소아이디얼들은 일치하여 $\mpideal_\lambda=\mbar\mpideal_\lambda$이다. 또한 $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$에서 $\mq_\lambda\equiv0(\mbar\mq_\lambda)$가 나온다. 나머지 성분들은 $\mpideal_\lambda$로 나누어지지 않으므로 $\mbar\mq_\lambda$에 대하여 상대소이기 때문이다. 마찬가지로 $\mbar\mq_\lambda\equiv0(\mq_\lambda)$이므로 $\mo$에 속하지 않는 으뜸성분들의 유일성이 증명되었다. 끝으로 $\mq$가 실제로 나타나면 최단표현 때문에 $\mbar\mq$도 실제로 나타나야 하므로 연관 소아이디얼의 유일성도 증명된다. 이 유일성 증명은 $\mo$에 속하는 으뜸성분을 포함하지 않는 모든 표현이 동시에 최단임도 보인다.

3. 이중사슬조건의 가정에 단위원의 존재를 더하면 정리 IV는 다음 정리 V로 강화된다.

\emph{정리 V.} \emph{단위원을 갖는 가환환에서 이중사슬조건이 성립하면, 모든 아이디얼은 쌍마다 서로소인 유한개의 으뜸아이디얼의 곱으로 유일하게 표현된다.}

\emph{보충.} \emph{공리 I, II, III을 가정하면 정리 V는 모든 비영아이디얼에 성립한다.}

단위원이 존재하므로 $\mo^2=\mo$이고, 따라서 $\mo$에 속하는 모든 으뜸아이디얼은 $\mo$와 같다. 그러한 \NFolio{30}{50}성분은 $\mo$와 다른 아이디얼의 최단표현에는 나타날 수 없다. 따라서 정리 IV에 따라 으뜸성분들이 유일하게 결정된다. 동시에 $\mo$를 생략하면 모든 표현이 최단표현이 된다. 또한 2의 보조정리에 따라 서로 다른 두 소아이디얼은 언제나 서로소이다. 따라서 §~4, 4의 계산법칙에 따라 으뜸성분들도 서로소이고, 최소공배수는 그 곱이 된다.

가정들로부터 다음 보조정리도 따른다.

\emph{보조정리.} \emph{단위원과 이중사슬조건을 갖는 가환환에서, 단위아이디얼 이외에 한 아이디얼 $\mm$에 대하여 상대소인 소아이디얼은 $\mm$를 나누지 않는 모든 소아이디얼이고 그것들뿐이다. 상대소와 서로소라는 개념은 일치한다.}

\emph{보충.} \emph{공리 I, II, III을 가정하는 경우에는 $\mm$이 영아이디얼과 다르다고 가정해야 한다.}

$\mpideal$이 $\mm$를 나누지 않으면, $\mm$에 속하는 모든 소아이디얼과 다르고, 따라서 2의 보조정리에 따라 이들---$\mo$와 다른---소아이디얼 가운데 어느 것으로도 나누어지지 않는다. 그러므로 $\mpideal$은 모든 으뜸성분에 대하여, 따라서 $\mm$에 대하여 상대소이다. 동시에 $\mpideal$은 모든 으뜸성분과, 따라서 $\mm$과 서로소이다.

$\mpideal\ne\mo$가 $\mm$를 나누면 연관 소아이디얼 가운데 하나와 일치해야 한다. 이를테면 성분 $\mq=\mq_1$에 속한다고 하자. 그러면 $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$; $\not\equiv0(\mq)$이므로 $\mq:\mpideal$은 $\mq$의 진약수가 된다. 동시에 $\mq:\mpideal$은 $\mpideal^{\varrho-1}$의 약수로서 단 하나의 소아이디얼 $\ne\mo$로만 나누어지고, 따라서 으뜸이다. 그러므로 유일분해에 따라 $\mm:\mpideal$로 나누어지는 곱 $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$도 $\mm$의 진약수가 된다. 따라서 $\mpideal$은 $\mm$에 대하여 상대소가 아니다.

그러므로 아이디얼 $\mt\ne\mo$가 $\mm$에 대하여 상대소일 필요충분조건은 $\mt$에 속하는 소아이디얼 가운데 어느 것도 $\mm$를 나누지 않는 것이다. 이 경우 $\mt$는 $\mm$과 서로소이기도 하다. 역으로 서로소인 두 아이디얼은 언제나 서로 상대소이므로(§~5, 5), 위 가정 아래에서는 두 개념이 일치한다.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 8.\par}
\vspace{0.35em}
{\bfseries\large 분수체 안에서 정수적으로 닫힌 경우의 아이디얼론.\par}
\end{center}\nopagebreak[4]

지금까지 전개한 아이디얼론에 마지막 두 공리를 더하여 통상적인 더 강한 이론으로 만든다.

1. \emph{보조정리.} \emph{$\mR$이 단위원을 갖고 영인자가 없는 가환환이며 $\mR$에서 약수사슬조건을 가정하면(공리 \NFolio{30}{51}I, III, IV), $\ma=\ma\mb$, $\ma\ne(0)$에서 언제나 $\mb=\mo$가 따른다. 따라서 영아이디얼 및 단위아이디얼과 다른 모든 아이디얼에 대해 $
        \mc^\varrho\ne\mc^{\varrho+1}
$ 이다}\footnote{반대로 같은 가정 아래에서도 $\ma\mb=\ma\mc$에서 $\mb=\mc$를 결론낼 수는 \emph{없다}. 다음 예가 이를 보인다. $\mR$을 한 체를 계수로 하는 $x,y$의 다항식영역이라 하고 $\ma=(x,y)$; $\mb=(x^2,xy,y^2)$; $\mc=(x^2,y^2)$ 라 하자. 실제로 $\ma\mb=\ma\mc=\ma^3$이지만 $\mb\ne\mc$이다.}.
\par 증명은 $\ma\mb$를 $\mb$에 관한 유한 가군으로 보면 §~1, 3의 보조정리와 같이 나온다. 공리 I에 따라 존재하는 $\ma$의 아이디얼 기저를 $\alpha_1,\ldots,\alpha_n$이라 하면, $\ma=\ma\mb$에서, $i=1,\ldots,n$에 대하여 $b_{ik}\equiv0(\mb)$인 연립방정식 $
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$ 을 얻는다.

$\mR$에 영인자가 없으므로 여기서 $|b_{ik}-e_{ik}|=0$이 따른다. $i\ne k$이면 $e_{ik}=0$, $e_{ii}=e$이다. 그런데 $b_i\equiv0(\mb)$인 방정식 $
        e^n+b_1e^{n-1}+\ldots+b_n=0
$ 에서 $e\equiv0(\mb)$, 따라서 $\mb=\mo$가 따른다.

2. 이제 공리 I--IV에 \emph{분수체에서의 정수적 닫힘}의 가정(공리 V)을 더하면 모든 비영 \emph{으뜸아이디얼이 그 연관 소아이디얼의 한 거듭제곱}이 됨을 보이기만 하면 된다. 그러면 모든 비영아이디얼에 대한 표현 $
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
$ 의 \emph{유일성}은 정리 V와 1의 보조정리로 이미 증명되었다. 동시에 이 소아이디얼들은 단위아이디얼과 다른 진약수를 갖지 않는다는 것도 보였다. 지수가 2인 경우는 Dedekind의 따름정리 II(§~1, 4)를 이용하여 증명하고, 일반적인 경우는 완전귀납법으로 증명한다.

\emph{보조정리.} \emph{공리 I--V를 가정하면 지수가 2인 으뜸아이디얼은 $\mq=\mpideal^2$뿐이다.}

이를 증명하려면 $
        \mpideal^2\equiv0(\mq);
        \ \mq\equiv0(\mpideal);
        \ \text{그러나 }\mq\not\equiv0(\mpideal^2)
$ 에서 반드시 $\mq$가 $\mpideal$과 같음이 따라옴을 보이면 된다. 따라서 \[
        c\equiv0(\mq);
        \qquad\text{그러므로 } c\equiv0(\mpideal);
        \qquad\text{그러나 } c\not\equiv0(\mpideal^2).
\] 라 하자. §~7, 3의 보조정리에서 $\mo c:\mpideal$이 $\mo c$의 진약수임이 따른다. 따라서 \[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{그러나 }b\not\equiv0(\mo c);
\] 이게 하는 원소 $b$가 존재한다. 그러므로 $\gamma=b/c$는 정수적이지 않다. 즉 분수체에는 속하지만 $\mR$에는 속하지 않는다.

$b\not\equiv0(\mpideal)$임을 보이면 된다. 그러면 $\mq$가 $\mpideal$에 속하는 으뜸아이디얼이므로 $\mpideal\equiv0(\mq)$가 따른다.

Dedekind의 따름정리 II에 따라 $\mR$의 원소 $m,n$을 택하여 $
        \gamma=b/c=m/n
$ 이고 $m^2/n$도 정수적이지 않게 할 수 있다. 따라서 \[
        bn=mc;
        \qquad m\not\equiv0(\mo n);
        \qquad m^2\not\equiv0(\mo n)
\] 이 된다. $b\mpideal$에 $m$을 곱하면 \[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{따라서}\qquad \equiv0(\mo nb)
        \qquad\text{그리고 이로부터}\qquad m\mpideal\equiv0(\mo n),
\] \NFolio{30}{52}마지막 결론은 환에 영인자가 없기 때문에 성립한다. 이로부터 \[
        m\not\equiv0(\mpideal)\quad\text{왜냐하면}\quad m^2\not\equiv0(\mo n)\quad\text{그리고}\quad n\equiv0(\mpideal);
\] 이 따른다. 마지막 관계는 §~7, 3의 보조정리에서 나온다. $m\not\equiv0(\mo n)$이므로 $\mo n:\mpideal$은 $\mo n$의 진약수이기 때문이다. 이제 네 관계 \[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\] 에서 $b\not\equiv0(\mpideal)$이 나온다. 실제로 $\mpideal^2$가 으뜸이므로 우선 $mc\not\equiv0(\mpideal^2)$이고, $bn=mc$에서 $b\not\equiv0(\mpideal)$이 따른다. 이로써 보조정리가 증명되었다.

3. \emph{보조정리.} \emph{공리 I--V를 가정하면 지수가 $\varrho$인 으뜸아이디얼은 $\mq=\mpideal^\varrho$뿐이다.}

이 보조정리는 공리를 더 쓰지 않고 2의 보조정리에서 나온다\footnote{보조정리 2가 성립한다고 가정한 보조정리 3의 증명은 Masazo Sono, On Congruences II, §§~9, 10에 있다. 주 $^{19)}$ 참조.}. 먼저 다음을 보여야 한다.

        $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$\emph{이면}, \emph{모든} $\sigma$\emph{에 대하여} $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$\emph{가 된다}.

2의 보조정리에 따라 $\mpideal=(\mo c,\mpideal^2)$이다. 따라서 $
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma)
$ 를 가정하고 양변에 $\mpideal$을 곱하면 분배법칙에 따라 \[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\] 이다. 증명할 보조정리는 다음 두 번째 형태로 바꿀 수 있다.

        $\mq\equiv0(\mpideal^\sigma);
        \ \not\equiv0(\mpideal^{\sigma+1})$\emph{이고}, $\lambda\geqq1$\emph{인 어떤 지수에 대하여} $\mpideal^{\sigma+\lambda}\equiv0(\mq)$\emph{이면}, $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$\emph{이기도 하다}.

실제로 $\mq\equiv0(\mpideal)$이고 $\not\equiv0(\mpideal^{\varrho+1})$이므로 모든 으뜸아이디얼에 그러한 지수 $\sigma\geqq1$가 존재한다. 이때 $\mpideal^\varrho\equiv0(\mq)$와 $\mpideal^\varrho\ne\mpideal^{\varrho+1}$에서 1의 보조정리에 따라 $\mq\not\equiv0(\mpideal^{\varrho+1})$가 따른다. 두 번째 형태를 유한번 적용하면 $\mpideal^\sigma\equiv0(\mq)$, 따라서 $\mq=\mpideal^\sigma$가 된다.

두 번째 형태의 가정에서, $\mpideal^\sigma$의 표현을 고려하면, $\mq$의 각 원소 $q$에 대하여 다음이 따른다. \[
        q\equiv bc^\sigma(\mpideal^{\sigma+1})
        \qquad\text{단 } b\not\equiv0(\mpideal)
        \quad\text{또는}\quad
        bc^\sigma\equiv0(\mq,\mpideal^{\sigma+1}).
\] $(\mq,\mpideal^{\sigma+1})$가 으뜸이므로 여기서 $
        c^\sigma\equiv0(\mq,\mpideal^{\sigma+1})$ 또는 \[
        c^{\sigma+\lambda-1}\equiv0(\mq,\mpideal^{\sigma+\lambda})\quad\text{따라서}\quad\mpideal^{\sigma+\lambda-1}\equiv0(\mq).
\] 가 따른다.

4. 요약하면 다음과 같다.

\emph{정리 VI.} \emph{가환환에서 공리 I--V가 성립하면, 영아이디얼 및 단위아이디얼과 다른 모든 아이디얼은 영아이디얼 및 단위아이디얼과 다른 유한개의 소아이디얼의 거듭제곱곱으로 유일하게 표현된다. 이 소아이디얼들은 단위아이디얼과 다른 진약수를 갖지 않는다.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 9.\par}
\vspace{0.35em}
{\bfseries\large 가정한 분해에서 공리들을 이끌어 내기.\par}
\end{center}\nopagebreak[4]

정리 VI에 따라 공리 I--V에서 \NFolio{30}{53}나오는 통상적인 아이디얼 분해의 존재로부터 역으로 이 공리들을 이끌어 내기 위해서는 분해를 다음 형태로 가정해야 한다.

\emph{가정.} \emph{가환환 $\mR$에서 영원소 또는 단위원에서 생성되지 않는 모든 아이디얼은 소아이디얼들의 거듭제곱곱으로 유일하게 표현된다. 이 소아이디얼들은 단위원에서 생성되지 않는 단순아이디얼, 곧 $\mo$와 다른 진약수를 갖지 않는 아이디얼이다. 역으로 모든 단순아이디얼은 소아이디얼이다. 유일성은 영원소 또는 단위원에서 생성되지 않는 모든 아이디얼에 대해} $
        \ma^\varrho\ne\ma^{\varrho+1}
$ \emph{이라는 강한 형태로 성립한다.}

여기서는 단위원의 존재를 가정하지 않는다. 단위원이 없으면 “단위원에서 생성되지 않는다”는 조건은 아무 제한도 주지 않는다.

1. \emph{공리 III(단위원의 존재)의 증명.} 공리 III이 성립하지 않는다고 하자. 그러면 가정에 어긋나게 $\mo^2$이 소아이디얼은 아니지만 단순아이디얼임을 보이면 된다. 유일성 가정에 따라 $\mo\ne\mo^2$이다. 따라서 $\mo\not\equiv0(\mo^2)$이지만 $\mo^2\equiv0(\mo^2)$이므로 $\mo^2$은 소아이디얼이 아니다. 그러나 $\mo^2$은 단순하다. $\mo^2$은 $\mo$와 다른 어느 소아이디얼로도 나누어질 수 없으므로, 가정한 곱표현에 따라 $\mo$나 $\mo^2$과 다른 약수를 갖지 않기 때문이다.

2. \emph{공리 IV(영인자가 없는 환)의 증명.} $a$가 영인자, 곧 $ab=0$이지만 $a\ne0$, $b\ne0$이라고 하자. $a$와 $b$에서 생성되는 주아이디얼들의 표현을 곱하면 $
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k}
$ 를 얻는다. 단위원이 존재하므로 $\mpideal$들은 영아이디얼 및 단위아이디얼과 다르다. 어떤 한 인자를 생략하면 영아이디얼의 진약수가 되도록 이 표현이 최단이라고 가정한다. 영아이디얼에는 유일표현에 관한 가정을 두지 않았으므로 이 조건은 저절로 성립하는 \NFolio{30}{54}것이 아니다. 이 표현에 소아이디얼이 하나만 나타나면 $
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1}
$ 이어서 강한 유일성 조건에 모순된다. 둘 이상의 소아이디얼이 나타나면 \[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\] 단위원이 존재하므로 $\mpideal_1$은 나머지 모든 소아이디얼과 서로소이기 때문이다. 이 경우에도 강한 유일성 조건에 모순된다.

3. \emph{공리 I과 II(사슬조건)의 증명.} 가정들로부터 모든 비영아이디얼에 대해 \emph{나누어짐에서 곱표현이 따른다}. 즉 $\mm\equiv0(\ma)$와 $\ma\ne\mo$에서 $\mb\not\equiv0(\mm)$인 $\mm=\ma\mb$가 따른다. 실제로 \[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\quad\text{그리고}
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\] 라 하자. 그러면 각 $\mbar\mpideal$은 어떤 $\mpideal$과 같고 $\sigma_i\leqq\varrho_i$이다. 따라서 일부 $\sigma_i$는 0일 수 있게 하여 $\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$ 로 놓으면 주장에 이른다. 그러므로 $\mm$의 약수들은 $0\leqq\sigma_i\leqq\varrho_i$의 조합들에 대응하는 유한개뿐이다. 따라서 $\mm$에 따른 잉여류환에는 이중사슬조건이 성립한다. 이로써 공리 I, II가 증명되었다. 약수사슬조건은 $\mR$ 자체에도 성립한다. 영아이디얼의 모든 진약수는 영아이디얼과 다르기 때문이다.

\emph{분수체에서의 정수적 닫힘이라는 공리} V\emph{의 증명}은 아이디얼 분해에서 나오는 통상적인 결론들을 전제하므로, 이를 먼저 유도해야 한다.

4. \emph{모든 비영아이디얼에 따른 잉여류환은 주아이디얼환이다.} 단위아이디얼에 따른 잉여류환은 영원소만으로 이루어져 조건이 분명 성립하므로, 여기서 아이디얼은 단위아이디얼과도 다르다고 가정해도 된다.

먼저 아이디얼이 으뜸인 경우 $\mq=\mpideal^\varrho$라 하자. $c\equiv0(\mpideal)$, $\not\equiv0(\mpideal^2)$이면 3에 따라 $(\ma,\mpideal)=\mo$인 $\mo c=\mpideal\ma$가 된다. 따라서 모든 $\sigma\leqq\varrho$에 대해 $
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$ 이고, 으뜸아이디얼에 따른 잉여류환의 모든 아이디얼은 주아이디얼이다. 이제 일반적으로 \[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{단 }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{그리고}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\] 을 잉여류환을 직합으로 나타낸 대응하는 표현이라 하자(§~4, 5). $\mbar\ma_i$는 $\mR\mid\mq_i$와 동형이 되고, 따라서 $\mbar\ma_i$의 모든 아이디얼은 주아이디얼이다. $\mbar\mc$가 잉여류환의 임의의 아이디얼이면 $\mbar\ma_i\mbar\mc$는 주아이디얼 $\mbar\ma_i\mbar c_i$이다. 따라서 \[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\] \NFolio{30}{55}여기서 $\mbar c=\mbar c_1+\ldots+\mbar c_r$로 놓았다. 실제로 $\mbar\ma_i\mbar\ma_k=(0)$이고 $\mbar c_i\equiv0(\mbar\ma_i)$이므로, $\mbar\ma_i$ 안의 주아이디얼 $\mbar\ma_i\mbar c_i$와 $\mbar\ma_i\mbar c$는 일치한다.

잘 알려져 있듯이 주아이디얼환에 관한 정리는 다음 형태로도 쓸 수 있다.

\emph{$\mc$가 임의의 아이디얼이면, 이는 주어진 한 아이디얼 $\mb$와 서로소인 아이디얼을 곱하여 주아이디얼로 바꿀 수 있다.}

실제로 $\mm=\mb\mc$로 놓으면 $\mc$는 $\mm$을 법으로 주아이디얼이 된다. 즉 $
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$ 따라서 $\mo c=\mc\ma$이고 $(\ma,\mb)=\mo$이다.

5. \emph{분수아이디얼의 이론.} 분수체 $\mK$의 모든 유한 $\mR$-가군을 \emph{분수아이디얼}이라 한다.

\emph{정리.} \emph{$\mK$ 안의 비영 유한 $\mR$-가군들은 곱셈에 관하여 Abel 군을 이룬다.}

두 유한 $\mR$-가군의 곱은 다시 유한 $\mR$-가군이고, 곱셈은 결합적이며 가환적이다. $\mA=\mo\mA$이므로 단위아이디얼은 이 계의 단위원이다. 따라서 방정식 $\mathfrak A\mX=\mo$가 유한 $\mR$-가군의 계 안에서 언제나 해를 갖는다는 것만 보이면 된다.

\emph{예비 설명.} 방정식 $\mathfrak A\mT=\mathfrak B$가 정확히 하나의 해를 가지면 $\mT$는 가군 몫 $\mathfrak B:\mathfrak A$와 같다(§~5, 4). 실제로 \[
        \mT\equiv0(\mathfrak B:\mathfrak A);\quad
        \text{따라서 }\mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A\cdot(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{또는}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\] 이 된다. 이제 먼저 $\mathfrak A$가 \emph{주가군}, 곧 $\mathfrak A=(\alpha)$이면 $\mX=(e/\alpha)$가 $\mathfrak A\mX=\mo$의 해이고, $\mX$는 다시 유한 $\mR$-가군이다. 이로부터 다음이 따른다. \emph{모든 유한 $\mR$-가군은 $\mR$의 두 아이디얼의 가군 몫이다.} 이 사실은 분수아이디얼이라는 이름을 정당화한다. 실제로 $\tau_1,\ldots,\tau_r$가 $\mT$의 가군 기저이고 $\tau_i=t_i/a$이며 $\mt$가 $t_i$들에서 생성되는 $\mR$의 아이디얼이면 $\mo a\cdot\mT=\mt$ 따라서 예비 설명에 따라 $\mK$ 안에서 몫을 취하여 $\mT=(\mt:\mo a)$이다.

이제 $\mathfrak A\mX=\mo$의 해를 일반적으로 줄 수 있다. $\mathfrak A=\ma:\mo c$로 놓고 $\ma\mb$가 주아이디얼 $\mo a$가 되도록 $\mb$를 택한다. 그러면 $
        \mathfrak A c=\ma$, 여기서 $
        \mathfrak A\mb c=\mo a$ 또는 $
        \mathfrak A\cdot(\mb c:\mo a)=\mo$ 이 나온다. 이때 $\mX$는 한 아이디얼을 한 주아이디얼로 나눈 몫이므로 다시 유한 $\mR$-가군이다. 이로써 \emph{군의 성질이 증명}되었다. 또 이로부터 \emph{임의의 두 아이디얼의 가군 몫 $\ma:\mb$}는 방정식 $\mb\mX=\ma$의 해로서 \emph{유한 $\mR$-가군}이라는 것이 따른다.

6. 군의 성질에서 다음 결론들이 나온다.

\NFolio{30}{56}6$\alpha$. \emph{약분할 수 있다.} 즉 $\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$이면 $\mathfrak T=\mathfrak A:\mathfrak B$이고 그 역도 성립한다. 실제로 $\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M$에서 $\mathfrak T\mathfrak B=\mathfrak A$가 나오며 그 역도 성립한다.

6$\beta$. 모든 \emph{분수아이디얼}(유한 $\mR$-가군)은 $\ma$\emph{와} $\mb$\emph{가 서로소인} \emph{표현} $\mathfrak C=\ma:\mb$\emph{를 갖는다}. 이 조건으로 $\ma$와 $\mb$는 \emph{유일하게 결정된다}. 표현의 가능성은 5와 6$\alpha$에서 나온다. 한편 $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ 이면 $\ma\mbar\mb=\mb\mbar\ma$이다. $\ma,\mb$도 서로소이고 $\mbar\ma,\mbar\mb$도 서로소라고 가정하면 여기서 유일성이 나온다.

6$\gamma$. \emph{정수적이지 않은} (곧 $\mK$에는 속하지만 $\mR$에는 속하지 않는) \emph{원소에서 생성되는 모든 주가군} $\mo\eta$\emph{는, 분자의 어떤 거듭제곱도 분모로 나누어지지 않도록, 주아이디얼들의 몫으로 표현된다}. 약분된 표현으로 $\mo\eta=\mb:\mc$, 따라서 $(\mb,\mc)=\mo$라 하자. 또 (4에 따라) $\mo b=\mb\ma$, $(\ma,\mc)=\mo$이라 하자. 그러면 $
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc
$ 이 되고, $\ma\mc=\mo b:\mo\eta$이므로 $\ma\mc$도 주아이디얼이 되어 $
        \mo\eta=\mo b:\mo c
$ 이다. 그런데 $(\ma,\mc)=\mo$, $(\mb,\mc)=\mo$이므로 $\ma\mb$의 어떤 거듭제곱도 $\mc$로 나누어지지 않는다.

7. \emph{분수체 안에서 정수적으로 닫혀 있다는 공리 V의 증명.} 6$\gamma$에서 \emph{$\mK$의 모든 정수적이지 않은 원소는} $
        \eta=a/c
$ \emph{로 표현되되, $\mR$에서 분자의 어떤 거듭제곱도 분모로 나누어지지 않게 할 수 있다.} 실제로 $\mo\eta=\mo b:\mo c$이면 $\eta$는 몫 $b/c$와 $\mR$의 한 단위원만큼만 다르다. 따라서 그러한 $\eta$는 $\mR$에 대하여 정수적임을 특징짓는 어떤 방정식도 만족할 수 없다. 실제로 $
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
$ 이면 $\mR$에서 $a^n\equiv0(\mo c)$가 되기 때문이다.

8. \emph{따름정리: 가환환 $\mR$에서 공리 I--IV가 성립하고 모든 으뜸아이디얼이 기약이면, 분수체 안에서 정수적으로 닫혀 있다는 공리 V도 성립한다.} 공리 I--III에 따라 모든 소아이디얼 거듭제곱 $\mpideal^\varrho$는 으뜸아이디얼이다. 특히 $\mpideal^2$도 그러하고, 따라서 가정에 따라 $\mpideal^2$은 기약아이디얼이 된다. 이로부터 표현 $
        \mpideal=(\mo c,\mpideal^2)
$ 를 보이면 된다. 그러면 §~8, 3의 보조정리에 따라 모든 으뜸아이디얼이 소아이디얼 거듭제곱이 되고, 이는 다른 가정들과 함께 7에 따라 정수적 닫힘을 낳는다.

약수사슬조건에 따라 $
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2)
$ 이고, 여기서 $c$의 곱셈자로는 $\mpideal$에 따른 잉여류들만 고려하면 되며, $c$들은 $\mpideal$에 따른 잉여류체에 관하여 선형독립이라고 가정할 수 있다. 그런데 이 선형독립성으로부터 $k>1$이면 표현 $
        \mpideal^2=[\mq_1,\mq_2]$ 이 따르며, 여기서 $\mq_1=(\mo c_1,\mpideal^2)$, $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$ 로 놓았다. 따라서 $\mq_1$와 $\mq_2$는 $\mpideal^2$의 진약수이고, $\mpideal^2$은 가정에 어긋나게 가약이 된다. 이로써 $\mpideal=(\mo c,\mpideal^2)$와 그에 따르는 결론이 증명되었다.

역으로 공리 I--V의 결과로 모든 으뜸아이디얼이 \NFolio{30}{57}기약이라는 것은 곧바로 알 수 있다. 소아이디얼 거듭제곱 $\mpideal^\varrho$는 $\mpideal^\sigma$과 $\mpideal^\tau$ 꼴의 진약수들의 최소공배수로 표현될 수 없기 때문이다.

9. \emph{환에 영인자를 허용하면, 공리 I--III과 분수환 안에서의 정수적 닫힘으로부터 모든 으뜸아이디얼이 기약이라는 것은 따르지 않는다}\footnote{주 $^{12)}$ 참조.}. 실제로 $\mT$를 정수적 닫힘을 제외한 공리 I--IV가 모두 성립하는 환이라 하자. 그런 환은 존재한다. 예컨대 $\mR$에 공리 I--V가 성립할 때, $\mR$의 분수체의 한 유한 확대체 안에서 $\mR$에 대하여 정수적인 모든 원소의 계와 다른 유한 오더들이 그러하다(§~3, 2). 따름정리 8에 따라 $\mT$에는 \emph{가약} 으뜸아이디얼 $\mq$가 존재한다. $\mpideal^\sigma$를 $\mq$의 진배수라 하고 $\mbar\mR$을 잉여류환 $\mT|\mpideal^\sigma$라 하자. 그러면 여기서 $\mq$에 대응하는 아이디얼 $\mbar\mq$는 비영 \emph{가약} 으뜸아이디얼이 된다. $\mbar\mR$에는 공리 I--III이 성립하고 분수환 안에서의 정수적 닫힘도 성립한다. 실제로 $\mT$에서 $\mpideal$로 나누어지지 않는 모든 원소는 $\mpideal^\sigma$와 서로소이므로, $\mbar\mR$의 모든 정칙원소는 단위원이다. 따라서 $\mbar\mR$은 그 분수환과 같다.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large § 10.\par}
\vspace{0.35em}
{\bfseries\large 이중사슬조건과 합성열.\par}
\end{center}\nopagebreak[4]

이하에서는 정렬되어 있다고 가정한 임의의 가군영역(§~2)에 대하여 \emph{이중사슬조건이 성립한다는 가정}, 곧 모든 가군 약수사슬과 배수사슬이 유한 단계에서 멈춘다는 가정이 \emph{합성열이 존재한다는 가정}과 같음을 보인다\footnote{이 영역의 가군들은 덧셈에 관하여 Abel 군을 이룬다. 곱셈자영역이 $\mR$의 원소들로 이루어지므로 정확히는 \emph{일반화된} Abel 군이다. Abel 군이므로 합성열과 주열이라는 개념은 일치한다. 이 절의 정리들은 “가군”을 임의의 비가환 일반화군을 포함한 한 군의 모든 정규부분군의 전체로 이해해도 성립한다. 뒤의 표기가 앞의 표기와 조금 다른 것은 군론을 떠올리게 하려는 것이다.}. 가군영역을 가환환으로 특수화하면 환의 모든 아이디얼계에 대한 대응 사실들이 나온다. 이때 2에서는 줄곧 가군동형을 환동형으로 바꾸어야 한다.

가군영역 $\mG$ 안에 $\mG$ 자체와 영가군 $\mE$ 이외의 $\mR$-가군이 \NFolio{30}{58}없으면 $\mG$를 \emph{단순}하다고 한다. $\mG|\mA$가 단순하면 가군 $\mA$를 $\mG$ 안에서 \emph{단순}하다고 한다(극대 정규부분군).

\emph{배수사슬} $
        \mG,\mA_1,\ldots,\mA_r,\mE
$ \emph{의 모든 가군이 서로 다르고 각 가군이 앞선 가군 안에서 단순하면 이를 길이 $r$인 $\mG$의 합성열이라 한다.} 즉 잉여류가군, 곧 몫군 $\mA_{i-1}|\mA_i$들과 $\mG|\mA_1$, $\mA_r$가 단순 가군영역이다. 잉여류가군 $\mG|\mA$를 만들면 $\mG$에서 $\mA\ne\mE$까지의 합성열이 존재하는 경우를 합성열 자체의 경우로 환원할 수 있다.

1. \emph{$\mG$에서 이중사슬조건이 성립한다고 가정하면 $\mG$에는 합성열이 존재한다.} 여기서 $\mG\ne\mE$라고 가정한다. $\mG$의 정렬순서와 약수사슬조건으로부터 §~6에서처럼 준사전식 순서를 써서 모든 가군계의 정렬순서를 얻는다. 이 정렬순서와 약수사슬조건의 가정에 따라 \emph{$\mG$ 안에서 단순한 가군}이 적어도 하나 존재한다. 실제로 $\mE_1$을 정렬순서에서 $\mE$의 첫 진약수라 하고, 일반적으로 $\mE_i$를 $\mE_{i-1}$의 첫 진약수라 하면 잘 정의된 사슬 $
        \mE,\mE_1,\ldots,\mE_i,\ldots
$ 은 유한 단계에서 멈춘다. 따라서 반드시 $\mG$ 안에서 단순한 가군 $\mA_1$에 이른다. $\mA_1\ne\mE$이면 같은 방법으로 $\mA_1$ 안에서 단순한 가군 $\mA_2$를 얻는다. 일반적으로 $\mA_{i-1}\ne\mE$이면 $\mA_{i-1}$ 안에서 단순한 가군 $\mA_i$가 존재한다. 이 방식으로 잘 정의된 배수사슬 $
        \mG,\mA_1,\ldots,\mA_i,\ldots
$ 을 얻는다. 이 사슬은 배수사슬조건의 가정에 따라 유한 단계에서 멈추므로 \emph{$\mG$의 합성열}을 준다.

2. \emph{$\mG$에 합성열이 존재한다고 가정하면 $\mG$에서 이중사슬조건이 성립한다.} 증명은 완전귀납법으로 하며, $\mG$에 정렬순서를 \emph{가정하지 않아도} 된다. 귀납과정에서는 합성열의 존재만을 가정한 Jordan--Hölder 정리의 증명도 함께 나온다\footnote{환의 경우는 Masazo Sono(주 $^{19)}$), On Congruences I, §§~11--13을 보라. 그곳에서는 비가환군에서 합성열에 대응하는 것, 곧 $\mR,\mA_1,\ldots,\mA_r,\mE$ 꼴의 열도 다룬다. 여기서 각 $\mA_i$는 $\mA_{i-1}$ 안의 단순아이디얼이지만 $\mR$의 아이디얼일 필요는 없다. 실제로 비가환군에서도 배수사슬을 각각 $\mA_i$가 $\mA_{i-1}$의 정규부분군인 $\mG,\mA_1,\ldots,\mA_i,\ldots$로 이해하고 약수사슬도 그에 맞게 정의하면 위 논의가 모두 유지된다. 또 Dedekind, Über die von drei Moduln erzeugte Dualgruppe, Math. Ann. \textbf{53} (1900), 371--403쪽을 보라. 그 논문에서도 훨씬 일반적인 영역(가군군)에 대해 존재만을 가정하여 Jordan--Hölder 정리를 증명한다(§~6, XVI). 여기서는 제2동형정리 대신 조금 더 약한 대응관계가 나타나므로 정리의 진술도 조금 더 약하지만, 증명은 원리상 위의 증명과 같다.}.

먼저 $\mG$가 단순, 곧 $r=0$이어서 합성열 $\mG,\mE$만 존재한다고 하자. 이때 다음 명제들이 성립한다.

$\alpha$) $\mG$ 안에서 단순한 모든 가군을 지나는 합성열을 그을 수 있다.\par
$\beta$) \NFolio{30}{59}Jordan--Hölder 정리: 모든 합성열의 길이는 같고, 몫군(잉여류가군)의 계는 순서를 제외하고 일치한다. 즉 대응하는 몫군들은 동형이다.\par
$\gamma$) $\mG$와 다른 임의의 가군을 지나는 합성열을 그을 수 있다.\par
$\delta$) 배수사슬조건이 성립한다.\par
$\varepsilon$) 약수사슬조건이 성립한다.

따라서 길이 $\bar r<r+1$인 합성열을 갖는 모든 가군영역에는 $\alpha)$--$\varepsilon)$이 성립한다고 가정할 수 있다. 이제 \emph{$\mG$에 길이 $r+1$인 합성열} $
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
$ \emph{이 존재한다는 가정} 아래에서 이 명제들을 증명한다.

2$\alpha$. $\mA$와 다른, $\mG$ 안에서 단순한 가군이 없으면 증명할 것이 없다. 그러므로 $\mB$를 $\mG$ 안에서 단순한 가군 $\ne\mA$라 하자. $\mG$에 \emph{$\mB$를 지나는 합성열}이 존재함을 보여야 한다. $\mA$와 $\mB$가 모두 $\mG$ 안에서 단순하고 서로 다르므로 반드시 $(\mA,\mB)=\mG$이 된다. 또 $\mM=[\mA,\mB]$로 놓으면 제2동형정리(§~4, 2)에 따라 \[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{그리고}\qquad
        \mG|\mA\simeq\mB|\mM:
\] 이고, 따라서 $\mM$은 $\mA$와 $\mB$ 안에서 단순하다. $\mA$는 길이 $r<r+1$인 합성열을 가지므로 귀납가정 $\alpha)$, $\beta)$에 따라 $\mA$에는 $\mM$을 지나는 길이 $r$인 합성열, 이를테면 $
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$ 이 존재한다. 그러므로 $
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
$ 는 $\mB$를 지나는 $\mG$의 합성열이다.

2$\beta$. \emph{Jordan--Hölder 정리를 증명}하기 위하여 \[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{그리고}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE
 \quad\text{단 } s\geqq r
\] 를 $\mG$의 두 합성열이라 하자. 여기서 $\mA$가 $\mB$와 같으면 $r<r+1$에 대한 귀납가정으로 모두 끝난다. 그렇지 않으면 2$\alpha$에서 구성한 열 \[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{및}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\] 과 비교한다. $r<r+1$에 \NFolio{30}{60}대한 귀납가정에 따라 (1)과 (3)의 몫군계가 일치하고, (4)에서 $\mB$를 지나는 합성열의 길이가 $r$이므로 (2)와 (4)의 몫군계도 일치한다. 따라서 $s$은 $r$과 같다. 또한 2$\alpha$의 동형에 따라 (3)과 (4)가 일치한다. 이로써 (1)과 (2)가 일치하며 \emph{Jordan--Hölder 정리가 증명되었다}.

2$\gamma$. \emph{예비 설명.} \emph{$\mA,\mB,\mH$가 $\mG$의 가군이고 $\mB$가 $\mA$ 안에서 단순하면, $(\mB,\mH)$와 $(\mA,\mH)$는 서로 같거나 $(\mB,\mH)$가 $(\mA,\mH)$ 안에서 단순하다.} 제2동형정리(§~4, 2)에 따라 \[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{또는 --- }\mB\equiv0(\mA)\text{ 이므로 ---}\\
(\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{단}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\] 여기서 $\mC\equiv0(\mA)$이다. 한편 $\mB\equiv0(\mA)$, $\mB\equiv0((\mB,\mH))$이므로 $\mB\equiv0(\mC)$이기도 하다. 따라서 $\mC$는 $\mA$와 $\mB$ 사이에 놓이고, 가정에 따라 $\mA$ 또는 $\mB$와 같아 예비 설명이 따른다.

이제 다시 $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$를 $\mG$의 한 합성열이라 하고, $\mH$를 $\mG$와 다른 $\mG$의 임의의 가군이라 하자. \emph{$\mH$를 지나는 합성열}이 존재함을 보이기 위하여 가군의 열 $
        \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH
$ 을 만든다. 예비 설명에 따라 이들 가운데 서로 다른 가군 $\mG,\mC,\mC_1,\ldots,\mC_s,\mH$는 $\mG$에서 $\mH$까지의 합성열을 이룬다. 따라서 $\mC$는 $\mG$ 안에서 단순한 가군이고, 특수한 경우 2$\alpha$에서는 $\mH$와 같다. 그러므로 2$\alpha$에 따라 $\mC$에는 길이 $r<r+1$인 합성열이 존재하고, 귀납가정에 따라 $\mC$에서 $\mH$를 지나는 합성열을 그을 수 있다. 여기에 $\mG$를 덧붙이면 \emph{$\mG$에서 $\mH$를 지나는 합성열}을 얻는다. 이 논의를 되풀이하면 특히 그러한 합성열을 $\mG$에서 $\mH$까지 구성한 열의 연장으로 택할 수 있음도 알 수 있다.

2$\delta$. \emph{배수사슬조건의 증명.} 다시 $\mG$에 길이 $r+1$인 합성열이 존재한다고 가정하고, $\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ 를 각 가군이 앞선 가군의 진배수인 배수사슬이라 하자. 언제나 $\mG$를 첫 항으로 덧붙일 수 있으므로 사슬이 $\mG$에서 시작한다고 해도 일반성을 잃지 않는다. 2$\gamma$에 따라 $\mG$ 안에는 $\mB$를 지나는 합성열이 있고, 따라서 $\mB$는 더 짧은 합성열을 갖는다. 그러므로 귀납가정에 따라 사슬 $\mB,\mB_1,\ldots,\mB_\nu,\ldots$은 유한 단계에서 멈추고, $\mG$를 덧붙인 사슬도 마찬가지이다.

2$\varepsilon$. \emph{약수사슬조건의 증명.} \NFolio{30}{61}다시 $\mG$에 길이 $r+1$인 합성열이 존재한다고 가정하고, $\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ 를 각 가군이 앞선 가군의 진약수인 약수사슬이라 하자. 사슬이 $\mE$에서 시작한다고 해도 역시 일반성을 잃지 않는다. 2$\gamma$에 따라 $\mG$ 안에는 $\mC$를 지나는 합성열이 있고, 따라서 $\mG|\mC$에는 더 짧은 합성열이 있다. 그러므로 귀납가정에 따라 $\mG|\mC$의 약수사슬 $\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ 은 유한 단계에서 멈춘다. 제1동형정리(§~4, 2)에 따른 일대일 대응 때문에 원래의 $\mC$에서 시작하는 사슬도 마찬가지이고, $\mE$를 덧붙인 사슬도 그러하다.

\emph{이로써 두 가정, 곧 합성열의 존재와 이중사슬조건의 동치가 증명되었다.}

\begin{center}
(1925년 8월 13일 접수.)
\end{center}

\PaperStart{31}{1927}{대수적 수체 또는 대수함수체의 오더에 대한 판별식 정리}\NFolio{31}{82}
\setcounter{footnote}{0}

\section*{31. 대수적 수체 또는 대수함수체의 오더에 대한 판별식 정리}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927), 82--104쪽

\emph{에미 뇌터} (괴팅겐)\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

\emph{Dedekind}의 판별식 정리는 잘 알려진 대로 다음을 말한다. 한 소수가 체의 판별식을 나누는 것은 적어도 한 소아이디얼의 제곱으로 나누어질 때 그리고 그때에만이다.

이 글에서는 이 정리가 한 (유한) \protect\Example{72}대수적 수체의 모든 유한 오더---곧 유리정수환을 포함하는, 정수들로 이루어진 모든 환---에 대하여 다음 꼴로 유지됨을 보이겠다. \emph{한 소수 $p$가 한 오더의 판별식을 \protect\Example{12}나누는 것은, (그 오더에서 성립하는) 아이디얼 분해}\srcfn{1)}{이에 대해서는 \emph{E.~Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern. Math. Ann. 96, (1926), 26--61쪽 참조. 모든 정의에 대해서는 “Idealtheorie”로 인용하는 이 논문을 참조하라. 이하에서 “오더”는 언제나 “유한 오더”를, “환”은 가환환을 뜻한다.}\emph{, 곧 주아이디얼 $(p)$의 극대 으뜸성분들로의 분해에 적어도 하나의 진으뜸아이디얼, 곧 소아이디얼이 아닌 으뜸아이디얼이 나타날 때 그리고 그때에만이다.}

주오더, 곧 \protect\Example{42}그 체의 모든 대수적 정수로 이루어진 계에서는 소아이디얼의 거듭제곱 이외의 으뜸아이디얼이 없으므로, 특수화하면 \emph{Dedekind}의 정리가 나온다.

이 정리의 증명은 \protect\Example{90}오더의 $(p)$를 법으로 하는 잉여류환으로 넘어감으로써, 환 안에 포함된 한 체에 관하여 유한 랭크인 환, 따라서 주단위원을 가지고 바로 이 체의 원소를 계수로 하는 가환 초복소수계를 이루는 환의 분해이론으로 환원된다. \protect\Example{89}여기서 계수체로는 특히 유리정수의 $p$를 법으로 하는 잉여류체가 나타나고, $(p)$의 분해에는 잉여류환에서 영아이디얼의 분해가 대응한다.

그러므로 그러한 유한 랭크 환에서 영아이디얼을 유한개의 \protect\Example{69}소아이디얼의 최소공배수로 나타낼 수 있을 때 그 환을 \emph{완전가약}이라 부르면, 문제는 완전가약성의 판정조건을 구하는 것이 된다. 그러한 판정조건으로서 \protect\Example{110}우선, 계수영역이 \emph{완전}체이면 그 환이 완전가약인 것은 대수적으로 닫힌 계수영역을 갖는 확대환이 완전가약일 때 그리고 그때에만임을 얻는다. 그런데 이 \NFolio{31}{83}확대환에서는 판별식이 0이 아니라는 것이 완전가약성의 필요충분조건임을 아주 간단히 알 수 있다\srcfn{1)}{한 특수한 경우에 \emph{Hilbert}는 비슷하게 추론한다: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1896.}. 오더의 판별식은 각 소수를 법으로 하여 잉여류환의 판별식으로 옮겨가므로, 이로써 판별식 정리가 증명된다\srcfn{2)}{비가환인 경우도 다루지만 \emph{주오더}(극대영역)에 한정되고 유리정수 계수를 전제하는, 이와 관련된 연구가 막 출판된 \emph{A.~Speiser}의 논문 Allgemeine Zahlentheorie. Naturf. Gesellschaft Zürich, 71, (1926), 8--48쪽에 있다. 거기 제시된 미국 문헌도 참조.}.

수체 대신 함수체를 고찰하면---이때 오더는 모든 다항함수의 기초영역을, 또는 여러 부정원의 대수함수나 정수 계수 대수함수의 경우에는 정수적 유리 계수를 갖는 모든 정수적 함수식의 기초영역을 포함해야 한다---, 잉여류환에서 계수영역이 \emph{불완전}한 경우도 나타날 수 있다. 예컨대 정수 계수 함수식영역의 경우에 한 소수에 대한 잉여류환을 다룰 때 그러하다. 계수영역이 불완전체이면 제1종과 제2종 소아이디얼을---소아이디얼에 대한 잉여류체가 제1종 확대체인지 제2종 확대체인지에 따라\srcfn{3)}{잘 알려진 \emph{Steinitz}의 정식화로, J. f. M. 137. 이 논문의 §~2, 4에 붙인 주 참조.}---구별해야 하고, 이에 따라 제1종과 제2종 완전가약성을 구별해야 한다. 위에서 말한 판정조건들은 모두, 완전체의 경우에 유일하게 나타나는 제1종 완전가약성에 관한 것이다. 이로써 가장 일반적인 경우의 \emph{판별식 정리}는 다음을 말한다. \emph{기초영역의 한 소원소가 한 오더의 판별식을 나누는 것은, $(p)$의 아이디얼 분해에 적어도 하나의 진으뜸성분 또는 한 제2종 소아이디얼이 나타날 때 그리고 그때에만이다.}

이 사실은 주오더에 대하여 \emph{Kronecker}가 처음으로 예들에서 알아차렸는데, 기념논문에는 아직 잘못되어 수체의 주오더에 대하여 성립하는 정식화가, 다만 완결된 증명 없이, 실려 있었다. 주오더에 대해서는 \emph{Ostrowski}\srcfn{4)}{\emph{A.~Ostrowski}: Zur arithmetischen Theorie der algebraischen Größen. Nachr. Gött. Ges. d. Wissensch. 1919.}가 위 판별식 정리의 증명과 그에 이어지는 그 밖의 분기정리들을 제시했으며, 거기에는 상세한 문헌목록도 있다. 끝으로 직접적인 결과로서 \emph{상대체의 모든 오더에 대한 판별식 정리}가, 더구나 기초영역의 각 소아이디얼에 관한 분수환으로 넘어감으로써 얻어진다. 이러한 이행의 착상---특수한 경우에는 알려져 있다---은 \emph{W.~Krull}\srcfn{5)}{그의 단치히 강연 참조: Jhrbr. d. D.~Math. Ver. 34, \emph{121}쪽.}이 원리적으로 강조하였고, 더 일반적인 연구의 틀에서 분수환의 체계적 이론은 \emph{H.~Grell}\PairedNote{\Here-p31-p83-n6}{6)}{Beziehungen zwischen den Idealen verschiedener Ringe (Math. Annalen에 실릴 예정).}이 제시한다.

여기서 하는, 모든 오더의---또한 완전한 계수영역과 \NFolio{31}{84}불완전한 계수영역의---한결같은 처리는, 아이디얼론의 지식 이외에, 유한 랭크 환의 이론과 이로써 유한 확대의 일반적 개념을 처음부터 기초로 삼고, 원시원소로 생성되는 확대의 개념을 기초로 삼지 않는다는 데에 바탕을 둔다. 따라서 오더의 가군 기저---그 원소들 사이의 관계와 함께---가 체의 원시원소의 거듭제곱과 정의방정식을 대신하며\srcfn{1)}{이 관점은 고차 복소수에 관하여 \emph{Dedekind}가 취한 관점과 밀접하게 맞닿아 있다: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1885.}, 또는 기본형식의 거듭제곱과 기본방정식을 대신한다.

그러한 가군 기저는 기초영역의 각 소원소를 법으로 하여 잉여류환의 기저로 옮겨간다. 반면 원시원소의 거듭제곱으로 이루어진 기저는 주오더에서조차 그렇게 되지 않을 수 있고, 기본형식의 거듭제곱으로 이루어진 기저도 여러 부정원의 정수 계수 대수함수를 다룰 때에는 그렇다\srcfn{2)}{\emph{Ostrowski}, 앞의 글, “제1종 비정칙성” 참조.}. 달리 말하면, 한 부정원의---기초영역의 원소를 계수로 하는---다항식영역의 임의의 정의방정식 또는 기본방정식에 따른 잉여류환은 $p$를 법으로 했을 때 주오더의 $(p)$에 따른 잉여류환과 동형일 필요가 없다. 그리고 바로 동형이 이렇게 성립하지 않게 되는 데에 통상적인 서술의 주된 어려움이 있다. 여기서는 이 보조 다항식영역이 나타나지 않으므로 그런 어려움을 저절로 피한다. 동시에 잉여류환의 덧셈적 분해이론은 방정식의 곱셈적 분해와 동등한 것으로 볼 수 있다. 방정식을 서로소인 인자들로 분해하면 다항식 잉여류환에서도 덧셈적 분해가 이에 대응한다.

판별식 정리는 오더의 일반 분기이론에서 첫 정리에 지나지 않을 수 있음을 덧붙여 둔다. 주오더에서도 판별식 정리 옆에는 분기아이디얼의 더 세밀한 이론이 있어 지수를 더 정확히 결정할 수 있다. 이 지수결정은 방정식의 으뜸인자들의 거듭제곱표현에 바탕을 두며, $\mathfrak p$에서 $\mathfrak q=\mathfrak p^\varrho$까지의 합성열 길이를 정하는 것으로 해석할 수 있다. 일반 분기이론에서도 이 꼴로 나타날 것으로 예상한다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~1. 체의 확대환.}
\end{center}\nopagebreak[4]

1. 먼저 \emph{임의의 환에 관한} 몇 가지 주의를 말해 둔다. $\mT$가 환이고 $S$가 $\mT$의 원소계일 때, “$\mT$에서 $S$로부터 유도된 환”이란 $S$를 포함하는 $\mT$의 모든 환의 교집합을 뜻한다. “$\mT$에서 $S$로부터 유도된 아이디얼”도 이에 따라 정의하고, $\mathsf{P}$가 $\mT$의 부분환이면 “$\mT$에서 $S$로부터 유도된 $\mathsf{P}$-가군”도 마찬가지로 정의한다\srcfn{3)}{이에 대해서는 Idealtheorie §~1 참조.}.

$\mR$이 \NFolio{31}{85}$\mT$의 부분환이고 $S$가 $\mT$의 원소계이면, \emph{$\mT$에서 $\mR$과 $S$로부터 유도된} 환을 \emph{$S$를 $\mR$에 환으로 첨가하여 생긴 환} $\mR[S]$라 한다. 이 환은 $\mR$의 원소를 계수로 하는, $S$의 원소들의 모든 다항식으로 이루어지며, 여기서 등식관계와 연산관계는 $\mT$에서의 등식관계와 연산관계로 정해진다. 이미 정해져 있는 이 등식관계와 연산관계 덕분에, 특수한 경우에는 모든 다항식의 일부 계만을---이를테면 $\mR$의 원소를 계수로 하는 $S$의 모든 선형형식만을---만드는 것으로 충분하다. 그러한 특수한 경우는 예컨대 $\mR$이 단위원을 갖는 환이고 $S$가 같은 단위원을 갖는 체일 때이다(2 참조). 이때 $c_i$가 $S$에 속하고 $\gamma_i$가 $\mR$에 속하는 모든 선형결합 $\sum c_i\gamma_i$가 환 $\mR[S]$를 이룬다.

그런데 환 $\mR$만 주어지고, 이 밖에 $\mR$에 포함되지 않으면서 등식관계 또는 서로의 연산관계를 갖는 원소들의 계 $S$가 주어졌을 때에도, \emph{$S$를 $\mR$에 첨가하여 생기는 확대환} $\mR[S]$를 구성할 수 있다. 이를 위해서는 $\mR$과 $S$를 포함하는 환이 언제나 존재함을, 곧 통상적인 연산규칙을 정하고 $\mR$의 원소를 계수로 하는 $S$의 모든 다항식으로부터 형식적으로 만들어진 환이 그러함을 보이면 된다. 이때 등식의 정의에는---연산규칙을 제외하고---$\mR$과 $S$에서 성립하는 등식의 정의를 포함해야 한다는 제한만 있을 뿐 아직 완전한 자유가 있다. 따라서 $\mR$과 $S$에서의 등식과 연산에 의하여 $\mR$과 $S$의 같은 원소들로부터 같은 방식으로 만들어지는 다항식들만은 반드시 같다고 놓아야 한다. 이렇게 구성한, $\mR$과 $S$를 포함하는 환 $\mT$는 $\mT$에서 $\mR$과 $S$로부터 유도된 환과 동일해진다\srcfn{1)}{\emph{Steinitz}의 분수체 구성 참조.}.

2. \emph{체의 확대환.} 이제부터는, 한 \emph{체} $\mathsf{P}$를 \emph{부분환으로} 포함하는, 따라서 체의 상환인 \emph{단위원을 갖는 환 $\mathfrak R$을 가정한다}. 그러면 $\mathfrak R$의 단위원 $e$는 동시에 $\mathsf{P}$의 단위원이 되고, 이 환은 $\mathsf{P}$-가군이 된다.

$\overline{\mathsf{P}}$가 $\mathsf{P}$의 확대체일 때, $\overline{\mathsf{P}}$\emph{를} $\mathfrak R$\emph{에 환으로 첨가하여 생기는 확대환} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$을 다음과 같이 정의한다.

\emph{다음을 가정한다.} $\mathfrak R$\emph{과} $\overline{\mathsf{P}}$\emph{의} 집합론적 \emph{교집합} $[\mathfrak R,\overline{\mathsf{P}}]$\emph{가} $\mathsf{P}$\emph{로 주어지고}, 나아가 $\mathfrak R$\emph{과} $\overline{\mathsf{P}}$\emph{의,} $\mathsf{P}$\emph{에 속하지 않는 원소들 사이에는 아무 연산관계도} 없다. 이 가정은, $\overline{\mathsf{P}}$를 $\mathsf{P}$의 동치인 확대체로 바꾸거나 $\mathfrak R$을 동치인 확대환으로 바꿈으로써 언제나 이룰 수 있다\srcfn{2)}{\emph{Steinitz}에 따르면 $\mathsf{P}$의 두 확대체가 $\mathsf{P}$를 원소별로 자기 자신에 대응시키는 동형사상을 가질 때 “동치”라 한다. $\mathsf{P}$의 동치인 확대환도 이에 맞추어 정의한다. 새 기호를 도입하면 언제나 동치인 확대를 만들 수 있다. 동치인 확대를 자유롭게 쓰는 것은 이하에서 본질적이다.}.

$\overline{\mathfrak R}$의 \emph{원소}는 형식적으로 만든 모든 선형결합 $
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
$ 으로 정의한다. 여기서 $\bar c_{i_\lambda}$는 \NFolio{31}{86}$\overline{\mathsf{P}}$의 모든 원소를, $\gamma_{i_\lambda}$는 $\mathfrak R$의 모든 원소를 두루 돈다\srcfn{1)}{일반적으로 $\mathfrak R$ 또는 $\overline{\mathfrak R}$의 원소는 그리스 문자로, $\mathsf{P}$ 또는 $\overline{\mathsf{P}}$의 원소는 라틴 문자로 나타낸다.}. 이 정의는 일의적이어야 한다. 곧 $\gamma$들을 $\mathfrak R$에서 그들과 같은 원소들로, $\bar c$들을 $\overline{\mathsf{P}}$에서 그들과 같은 원소들로 바꾸어도 $\overline{\mathfrak R}$의 원소 역시 같다고 정의한다.

\emph{합}은 다음과 같이 일의적으로, 즉 한 항을 앞으로 정할 등식의 정의에서 그와 같은 것으로 바꾸어도 결과가 같도록 정의한다. $
   \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
   =\sum(\bar c_i+\bar d_i)\gamma_i
$ ($\bar c$와 $\bar d$ 가운데 0이 나타날 수 있으므로 형식적으로 같은 $\gamma_i$들이 나타난다.)

\emph{곱}도 같은 뜻에서 일의적으로 정의한다. $
   \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
   =\sum \bar c_i\bar d_k\gamma_i\gamma_k
$\par
\emph{등식의 정의}를 위하여 다음과 같이 정한다. $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$가 $\mathsf{P}$에 관하여 \emph{선형독립}이면, 두 원소 $
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   $와 $
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
$는 $\overline{\mathsf{P}}$에서 $\bar c_{i_\lambda}$가 $\bar d_{i_\lambda}$와 같을 때에만 (그리고 그때에는 언제나) 같다고 한다. 달리 말하면, $\mathsf{P}$에 관하여 선형독립인 $\mathfrak R$의 원소들은 $\overline{\mathsf{P}}$에 관해서도 선형독립이라고 정한다.

합과 곱의 정의로부터 $\overline{\mathfrak R}$의 모든 원소에 대한 등식의 정의가 정해진다. 실제로 모든 원소를 $\mathfrak R$의 선형독립인 원소들로 표현할 수 있기 때문이다. $\mathfrak R
$에서의 관계 $
   \mu=c_1\gamma_1+\cdots+c_s\gamma_s$로부터 $\bar b=\bar b e$를 곱하여 곱의 정의에 따라 $
   \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
      =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s
$ 를 얻고, 합의 정의에 따라 모든 원소를 $\mathfrak R$의 선형독립인 원소들로 나타낼 수 있다.

따라서 모든 원소를 $\mathfrak R$의 선형독립인 원소들로 나타내면 등식은 $\overline{\mathsf{P}}$에서의 계수 일치가 된다. 그러므로 $\mathfrak R$과 $\overline{\mathfrak R}$에 동시에 속하거나 $\overline{\mathsf{P}}$와 $\overline{\mathfrak R}$에 동시에 속하는 원소들에 대해서는 그곳에서 유효한 등식과 일치한다. 반면 $\mathfrak R$과 $\overline{\mathsf{P}}$에서 성립하는 등식은 교집합 가정과 그 부가조건 때문에 $\overline{\mathfrak R}$의 나머지 원소들에 대해서는 정의 때 요구한 일의성 이외의 아무것도 말하지 않는다\srcfn{2)}{이 가정이 없으면 $\overline{\mathsf{P}}$의 $\mathsf{P}$에 속하지 않는 원소 $\bar c$ 가운데 적어도 하나에 대하여 $\bar c=\bar c e=\gamma$가 성립한다. 그러면 $\mathfrak R$의 등식 정의에 따라 $e$와 $\gamma$는 $\mathsf{P}$에 관해서는 선형독립이지만 $\overline{\mathsf{P}}$에 관해서는 종속이다. $\overline{\mathsf{P}}$와 $\mathfrak R$의 원소 사이의 관계 때문에 위의 등식 정의는 불가능해진다. 예를 들어 기초체를 중간체로 바꿀 때 유한 확대체의 차수가 낮아지는 경우를 생각하면 된다.\par 반면 위의 확대는 새로운 영인자가 나타날 수 있다는 \protect\Example{70}점으로 특징지어진다. 예컨대 유리계수 다항식영역 $\mathsf{P}$의 $x^2+1$에 따른 잉여류환은 영인자가 없는 환으로서 체 $\mathsf{P}(\sqrt{-1})$와 동형이지만, 계수를 $\mathsf{P}(\sqrt{-1})$로 확대하면 $(x+i)(x-i)=(x^2+1)$이고 어느 인자도 $x^2+1$로 나누어지지 않는 데 대응하여 영인자가 나타난다.\par 모든 유한 수체에서도 이에 대응하는 것이 성립한다. 이것이 고차 복소수에 대하여 \emph{Dedekind}가 처음 말한 관점이다. §~6, 4의 끝도 보라.}. 같은 이유로 합과 곱의 일의성을 \NFolio{31}{87}요구해도 새로운 관계가 생기지 않는다. 같은 원소들을 계수가 같은 것으로 가정할 수 있으므로 형식적으로 같은 합과 곱의 식이 나오기 때문이다.

이제 환 연산의 모든 공리가 충족됨을 곧바로 확인할 수 있다. 따라서 \emph{환 첨가로 생성되는 확대환} $\mathfrak R[\overline{\mathsf{P}}]$\emph{은 언제나 존재한다}.

3. \emph{$\mathfrak R$과 $\overline{\mathfrak R}$의 아이디얼.} $\mathfrak a$가 $\mathfrak R$의 아이디얼이면, 가군곱 $\overline{\mathfrak R}\mathfrak a$는 $\overline{\mathfrak R}$의 아이디얼 $\overline{\mathfrak a}$, 곧 $\mathfrak a$의 \emph{확대아이디얼}이 된다. 동시에 $\overline{\mathfrak a}$는 $\overline{\mathfrak R}$에서 $\mathfrak a$로부터 유도된 아이디얼이 된다. 이는 모든 선형결합 $\sum \bar c_i \alpha_i$로 이루어지는데, 합은 각각 유한개의 원소에 걸쳐 취하고, $\alpha_i$는 $\mathfrak a$의 모든 원소를, $\bar c_i$는 $\overline{\mathsf{P}}$의 모든 원소를 두루 돈다.

$\overline{\mathfrak b}$가 $\overline{\mathfrak R}$의 아이디얼이면, 교집합 $[\overline{\mathfrak b},\mathfrak R]$은 $\mathfrak R$의 아이디얼 $\mathfrak b$, 곧 $\overline{\mathfrak b}$의 \emph{수축아이디얼}이 된다\srcfn{1)}{\emph{H.~Grell}(주 \textsuperscript{6)}, 83쪽에서 인용한 논문)의 명칭이다.}. $\mathfrak R$\emph{의 모든 아이디얼} $\mathfrak a$\emph{는 수축아이디얼}, 더구나 자기의 확대아이디얼 $\overline{\mathfrak a}$의 수축아이디얼이다. 실제로 $[\mathfrak R,\overline{\mathfrak a}]$의 각 원소 $\alpha$는 $\sum \bar c_i \alpha_i$ 꼴이고, 여기서 $\alpha_i$들은 $\mathsf{P}$ 또는 $\overline{\mathsf{P}}$에 관하여 선형독립이라고 가정할 수 있다. 따라서 원소 $\alpha,\alpha_i$는 $\overline{\mathfrak R}$에서, 그러므로 등식의 정의에 따라 $\mathfrak R$에서도 선형종속이 된다. 그래서 $\alpha$는 $\mathfrak a$에 속한다. 역도 성립하므로 $\mathfrak a$는 $[\mathfrak R,\overline{\mathfrak a}]$과 같아진다.

$\overline{\mathfrak p}$\emph{가} $\overline{\mathfrak R}$\emph{의 소아이디얼이면,} $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$\emph{는} $\mathfrak R$\emph{의 소아이디얼이 된다.} 실제로 제2동형정리\srcfn{2)}{Idealtheorie, §~4, 3. 거기서는 이 정리를 같은 환의 아이디얼에 대해서만 말했지만, 같은 고찰은 이 정리가 $\overline{\mathfrak R}$의 임의의 아이디얼 $\overline{\mathfrak a}$에 대하여 위의 꼴로 성립함을 보여 준다. 실제로 환 준동형 $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$에 의하여 $\overline{\mathfrak R}$의 부분환 $\mathfrak R$에 대하여 환 준동형 $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$가 유도된다. 이 준동형에서는 $[\mathfrak R,\overline{\mathfrak a}]$의 모든 원소에, 그리고 그 원소들에만 영원소가 대응하므로 환 동형 $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$이 나온다. 이때 좌우의 류들은 $\mathfrak R$의 같은 원소들로 대표될 수 있다. 증명의 각 단계에서 원소에 그 원소가 대표하는 류를 대응시키기 때문이다.}에 따라 잉여류환 $\mathfrak R\,|\,\mathfrak p$는 $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$의 한 부분환과 동형이 되고, 따라서 영인자가 없는 환이 된다. 곧 환 동형 $
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
     \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}]
$이 성립하며, 여기서 $(\mathfrak R,\overline{\mathfrak p})$는 가군 $\mathfrak R$과 $\overline{\mathfrak p}$의 합, 곧 최대공약수를 뜻한다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~2. 유한 랭크 환. 직합으로의 표현.}
\end{center}\nopagebreak[4]

1. \emph{유한 랭크 환.} $\mathfrak A$이 유한 $\mathsf{P}$-가군이면, $\mathfrak A$은 $\mathsf{P}$에 관하여 유한 랭크, 이를테면 $k$를 갖는다. 곧 $\mathfrak A$에는 $\mathsf{P}$에 관하여 선형독립인 원소가 $k$개 있고 그보다 많지는 않으며, 따라서 $\mathfrak A$의, $\mathsf{P}$에 관하여 선형독립인 $k$개 원소로 이루어진 모든 계는 $\mathfrak A$의 가군 기저를 이룬다. 유한 랭크의 한 $\mathsf{P}$-가군 $\mathfrak B$가 \emph{같은} 유한 랭크의 다른 가군 $\mathfrak A$로 나누어지면, 곧 $\mathfrak B\equiv0\,(\mathfrak A)$이면, 둘은 동일하다.

\emph{이제부터} $\mathfrak R$\emph{은} $\mathsf{P}$\emph{에 관하여 유한 랭크} $n$\emph{이라고 가정한다}. 그러면 $\mathfrak R$의 모든 $\mathsf{P}$-가군도 유한 랭크가 된다. 따라서 $\mathfrak R$의 $\mathsf{P}$-가군들의 모든 \NFolio{31}{88}진약수사슬 또는 진배수사슬에서 각 가군의 랭크는 바로 앞 가군의 랭크보다 각각 크거나 작아야 하므로, 이 사슬들은 유한 단계에서 멈춘다. 특히 $\mathfrak R$\emph{의 모든 아이디얼의 계에 대하여 “이중사슬조건”이 성립한다}.

이로부터\srcfn{1)}{Idealtheorie, §~7, 2.}, $\mathfrak R$의 소아이디얼 $\mathfrak p$는 단위아이디얼과 다른 진약수를 갖지 않으며, 따라서 \emph{단위아이디얼과 다른 소아이디얼에 대한 잉여류환} $\mathfrak R\,|\,\mathfrak p$\emph{는 체가 된다}는 것이 따라온다. $\mathfrak q$가 $\mathfrak p$에 속하는 으뜸아이디얼, 곧 $\mathfrak q\equiv0\,(\mathfrak p)$이고 $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$이면, \emph{잉여류환} $\mathfrak R\,|\,\mathfrak q$\emph{는 으뜸환}, 곧 각 영인자의 한 거듭제곱(더구나 여기서는 어쨌든 이미 $\varrho$제곱)이 0이 되는 환이 되고, $\mathfrak R\,|\,\mathfrak q$\emph{은 영인자와 단위만을 포함한다}. 마지막 사실은, $\mathfrak p$로 나누어지지 않는 모든 아이디얼이 $\mathfrak p$와, 따라서 $\mathfrak q$와 서로소가 된다는 데서 곧바로 따라온다.

이중사슬조건과 단위원의 존재로부터 나아가\srcfn{2)}{Idealtheorie, §~7, 3. 정리 V.}, $\mathfrak R$\emph{의 모든 아이디얼} $\mathfrak a$\emph{를 유한개의 쌍마다 서로소인 으뜸아이디얼의 곱으로 유일하게 나타낼 수 있다}는 것이 따라온다. 이 곱은 서로소성 때문에 최소공배수와 같고, 잉여류환 $\mathfrak R\,|\,\mathfrak a$를 으뜸환들의 직합으로 나타내는 것에 대응한다\srcfn{3)}{Idealtheorie, §~4, 5. 지금의 정리에서 덧붙인 것은 문헌의 여러 곳에 흩어져 있다.}. 곧 $\mathfrak R\,|\,\mathfrak a$는 이 환들의 최대공약수가 되고, $\mathfrak R\,|\,\mathfrak a$의 각 원소의 합표현은 유일하다.

2. \emph{유한 랭크 환을 으뜸환들의 직합으로 나타내기.} $\mathfrak R$의 영아이디얼의 표현이 \[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
      =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r];
\] 로 주어지고, 이에 대응하는 직합으로의 표현이 \[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\quad i\ne k\text{일 때},
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i.
\] 이라 하자. 이때 $\mathfrak R_i$는 $\mathfrak R$의 아이디얼이 되고, 더구나 \[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\] \[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r,
\] 이 되며, $\mathfrak R_i$\emph{는 잉여류환} $\mathfrak R\,|\,\mathfrak q_i$\emph{와 동형이} 된다. 더 자세히는 $\mathfrak R_i$의 각 원소 $\gamma_i$에 $\mathfrak R\,|\,\mathfrak q_i$에서 $\gamma_i$가 대표하는 류가 대응한다\srcfn{4)}{Idealtheorie, §~4, 5.}. $\mathfrak a$가 $\mathfrak R$의 임의의 아이디얼이면 분배법칙에 따라 \[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\] 이 되며, 여기서 $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$ 때문에 \emph{성분} $\mathfrak a_i$는 $\mathfrak R_i$에서나 $\mathfrak R$에서나 아이디얼이다. 아이디얼로서 $\mathfrak a_i$는 $\mathfrak R_i$ 자체와 마찬가지로 유한 $\mathsf{P}$-가군이다. \emph{직}합이므로 이들의 랭크의 합은 각각 $\mathfrak a$와 $\mathfrak R$의 랭크가 된다.

\NFolio{31}{89}단위원의 합표현이 \[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\quad i\ne k\text{일 때},
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\] 로 주어지면, $\mathfrak R$의 임의의 원소 $\gamma$는 유일하게 \[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
      =\gamma_1+\cdots+\gamma_r,
\] 로 나타난다. 여기서 \emph{성분} $\gamma_i=\gamma_i\varepsilon_i$는 $\mathfrak R_i$의 원소이고, 동시에 $\mathfrak R_i=\mathfrak R\varepsilon_i$이다. “직교관계”로부터 \[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r;
\] 가 나온다. 따라서 $\gamma_i\delta_i$는 곱의 $i$번째 성분이고, $\gamma_i+\delta_i$는 합의 $i$번째 성분이다. 이는 $\mathfrak R$에서 $\mathfrak R_i$로 가는 준동형에서도 따라온다.

환 $\mathfrak R_i$\emph{는} $\mathsf{P}$\emph{와 동형인 부분체} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$\emph{를 포함하고} $\mathsf{P}_i$\emph{에 관하여 유한 랭크}이다. 이 랭크는 $\mathfrak R_i$\emph{가} $\mathsf{P}$\emph{-가군으로서} 갖는 \emph{랭크와 같다}. 실제로 $\mathsf{P}$의 각 원소 $c$에 대하여 $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$가 되고, 따라서 $c\ne0$이면 $c\varepsilon_i\ne 0$이 된다. 그래서 $\mathsf{P}$와 $\mathsf{P}_i$ 사이의 준동형은 동형이 된다. 나아가 $\mathfrak R_i$의 원소들의 $\mathsf{P}$에 관한 모든 선형종속관계는 $\varepsilon_i$를 곱하면 $\mathsf{P}_i$에 관한 그러한 관계로 넘어가고, 역으로---$\mathsf{P}_i=\mathsf{P}\varepsilon_i$ 때문에---$\mathsf{P}_i$에 관한 모든 관계는 동시에 $\mathsf{P}$에 관한 관계이므로, $\mathsf{P}$와 $\mathsf{P}_i$에 관한 랭크는 일치한다.

3. \emph{확대환의 직합표현.} $
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r
$이면 $\overline{\mathfrak R}$\emph{에 대하여 표현} $
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
$\emph{이 성립한다.} 여기서 $\overline{\mathfrak R}_i$\emph{는} $\overline{\mathfrak R}$\emph{에서} $\mathfrak R_i$\emph{의 확대아이디얼}을 뜻하며, 동시에 $\overline{\mathfrak R}$\emph{에서} $\mathfrak R_i$\emph{로부터 유도된 환}을 뜻한다. 실제로 $(0)=\mathfrak q_1\cdots\mathfrak q_r$에 $\overline{\mathfrak R}$을 곱하면 곱표현 $(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$이 나오고, 따라서 $\overline{\mathfrak q}_i$들은 다시 쌍마다 서로소가 된다. 그래서 $\overline{\mathfrak R}$에 대하여 직합으로의 표현이 얻어진다. 그리고 이 표현의 $i$번째 성분은 $
   \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r
$로 주어지므로 $\mathfrak R_i$의 확대아이디얼과 같아진다. 그런데 이 확대아이디얼은 §~1, 3에 따라, $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$에 관하여 $\mathfrak R_i$로부터 만든 확대환 $\mathfrak R_i[\overline{\mathsf{P}}_i]$와 동일하다. \emph{따라서 확대할 때에는 각 성분을 확대하는 것으로 충분하다.} 이때 $\overline{\mathfrak R}_i$는 일반적으로 더 이상 으뜸환이 아니다.

4. \emph{제1종과 제2종 소아이디얼.} 1에 따라, 단위아이디얼과 다른 각 소아이디얼에 대한 잉여류환 $\mathfrak R\,|\,\mathfrak p$는 체가 된다. 이 체는 $\mathsf{P}$와 동형인 부분체 $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$를 갖는데, $\mathfrak p$가 $\mathsf{P}$의 0 아닌 원소를 포함할 수 없기 때문이다. 따라서 $(\mathsf{P})$는 $\mathsf{P}$의 원소로 대표될 수 있는 모든 류로, 그리고 그러한 류만으로 이루어진다\srcfn{1)}{제2동형정리에 관한 §~1, 3의 주를 보라.}. $\mathfrak R\,|\,\mathfrak p$는 $(\mathsf{P})$에 관하여 유한 랭크, 따라서 유한 대수적 확대체가 된다. 이 확대가 제1종인지 제2종인지에 따라\srcfn{2)}{잘 알려진 \emph{Steinitz}의 용어로, 대수적 확대는 각 원소가 적당한 확대체에서 모두 서로 다른 일차인자들로 분해되는 소함수의 영점이면 제1종이라 하고, 그렇지 않으면 제2종이라 한다.} $\mathfrak p$를 제1종 또는 제2종 소아이디얼이라 한다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~3. 완전가약환.}
\end{center}\nopagebreak[4]

1. 환 $\mR$은 그 영아이디얼의 곱표현(§~2, 2)에서 모든 으뜸성분이 \emph{소아이디얼}이 될 때 \emph{완전가약}이라 한다. 또는---§~2, \NFolio{31}{90}1과 2에 따라 이와 같은 것인데---$\mR$을 \emph{유한개의 체의 직합}으로 나타낼 수 있을 때 그렇게 부른다. 완전가약환은 \emph{모든} 소아이디얼이 \emph{제1종}이면 \emph{제1종 완전가약}이라 하고(§~2, 4), 그 반대의 경우에는 \emph{제2종 완전가약}이라 한다.

따라서 $\mathsf{P}$가 완전체이면 제1종 완전가약성만 있다. 대수적으로 닫힌 체의 경우는 특히 언제나 그러하다. 이하에서 $\overline{\mathsf{P}}$는 특히 $\mathsf{P}$로부터 유도된 대수적으로 닫힌 체를 뜻하고, $\bR$은 $\mR[\overline{\mathsf{P}}]$과 같다고 하자.

2. \emph{정리. 환 $\mR$이 제1종 완전가약인 것은, 대수적으로 닫힌 $\overline{\mathsf{P}}$를 갖는 확대환 $\bR=\mR[\overline{\mathsf{P}}]$이 (제1종) 완전가약일 때 그리고 그때에만이다.}

증명은 세 단계로 이루어진다.

2a. \emph{$\bR$의---더 일반적으로 어떤 확대환의---완전가약성으로부터 $\mR$의 (제1종 또는 제2종) 완전가약성이 따라온다.}\par 실제로 가정에 따라 $\bR$의 영아이디얼에 대하여, 소아이디얼들의 최소공배수로서의 표현 $
        (\overline{0})=[\bp_1,\ldots,\bp_s]
$이 성립한다. 교집합을 취하면 $\mR$에서 영아이디얼의 표현 $
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]]
$이 나온다. 그런데 아이디얼 $[\mR,\bp_i]$들은 §~1, 3에 따라 소아이디얼이다.

2b. \emph{$\mR$의 제1종 완전가약성으로부터 $\bR$의 (제1종) 완전가약성이, 더 일반적으로 $\mR$과 $\bR$ 사이의 모든 중간환의 제1종 완전가약성이 따라온다.}

§~2, 3에 따라 $\mR$의 직합으로의 표현에는 $\bR$의 그러한 표현이, 각 성분 $\bR_i$가 확대환 $\mR_i[\overline{\mathsf{P}}_i]$가 되도록---여기서 $\overline{\mathsf{P}}_i$는 $\overline{\mathsf{P}}$와 동형이며, 성분 $\mR_i$의 $\mathsf{P}$와 동형인 부분체 $\mathsf{P}_i$의 확대체이다---대응하므로, \emph{개별} 성분 $\mR_i$를 고찰하면 충분하다. 따라서 일반성을 잃지 않고 $\mR$이 \emph{체}, 더구나 \emph{그 부분체} $\mathsf{P}$\emph{의 유한 제1종 확대체}라고 가정할 수 있다. 그러면 $\mR$은 (제1종) 원시원소 \emph{하나}를 $\mathsf{P}$에 첨가하여 생성된다. 달리 말하면 $\mR$은 \emph{잉여류환} $\mathsf{P}[x]\,|\,f(x)$\emph{과 동형이} 되며, 여기서 $f(x)$는 한 부정원 $x$의 다항식영역 $\mathsf{P}[x]$에서의 \emph{한 제1종 소함수}를 뜻한다. $\Omega$가 $\mathsf{P}$의 확대체이면 $\Omega[x]\,|\,f(x)$는 $\mR[\Omega]$와 동형이 된다. 실제로 $\mathsf{P}[x]$에서 $\Omega[x]$로 넘어갈 때 잉여류환의 랭크가 유지되므로---$f(x)$의 차수와 같다---, 이는 정확히 §~1, 2에서 말한 확대환의 구성이다. $\Omega[x]$에서 $f(x)$는 쌍마다 서로소인 제1종 소함수들로 분해되고, 그 각각은 $\Omega[x]$에서 한 소아이디얼을 생성한다. 그런데 이는 $\Omega[x]\,|\,f(x)$이, 따라서 \emph{동형에 의하여} $\mR[\Omega]$\emph{도 제1종 완전가약}이 된다는 뜻이다. 이는 모든 확대체 $\Omega$에 대하여, 특히 대수적으로 닫힌 $\overline{\mathsf{P}}$에 대해서도 성립하므로, 이로써 2b가 증명되었다.

2c. \emph{$\mR$이 제2종 완전가약이면, $\bR$은 완전가약이 아니다.}

2b에서와 마찬가지로 $\mR$을 \emph{체로}, 더구나 $\mathsf{P}$의 \emph{유한 제2종 확대체}로 \NFolio{31}{91}가정하면 충분하다. $\bR$을 으뜸환들의 직합으로 나타낼 때 적어도 \emph{하나의 진으뜸성분}이 나타남을 보여야 한다. 이를 위해서는 한 거듭제곱이 0이 되는, $\bR$의 0 아닌 원소가 있음을 증명하면 충분하다. 실제로 $\bar\beta\ne0$이면 적어도 \emph{하나의} 성분이 $\bar\beta_\lambda\ne0$이어야 하고, $\bar\beta^\sigma=0$이면 $\bar\beta_\lambda^\sigma=0$이어야 하며(§~2, 2, $\bR$에서 $\bR_\lambda$로 가는 준동형), 따라서 $\bR_\lambda$는 체가 아니다.

$\gamma$를 $\mR$의 지수 $f\geqq 1$인 제2종 원소라 하고, $
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
$ 을 $\gamma$가 $\mathsf{P}$에 관하여 만족하는 최저 차수의 방정식이라 하자. 여기서 $p$는 \protect\Example{6}$\mathsf{P}$의 표수를 뜻한다. 따라서 $\mR$의 원소들 $
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
$ 은 $\mathsf{P}$에 관하여 선형독립이고, 그러므로 등식의 정의에 따라 $\bR$에서도 $\overline{\mathsf{P}}$에 관하여 선형독립으로 남는다. 그래서 $
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k}
$ 로 두면 $G(\gamma)$는 $\bR$의 \emph{0이 아닌} 원소가 된다. 실제로 $p>1$과 $f\geqq1$ 때문에 $kp^{f-1}$은 언제나 $kp^f$보다 작고, 따라서 $G(\gamma)$에 나타나는 $\gamma$의 거듭제곱들 사이에는 종속관계가 있을 수 없다. 그런데 $(G(\gamma))^p$은 $F(\gamma)$와 같아지고, 따라서 0이 된다. 이로써 2c가 증명되었다.

2a와 2c에서 $\bR$의 제1종 완전가약성이 $\mR$의 제1종 완전가약성을 함의하고, 2b에서 그 역이 나온다. 이로써 2의 \emph{정리가 증명되었다}.

3. \emph{따름정리. $\mR$이 제1종 완전가약이면 $\bR$은 랭크 1인 환들, 곧 $\overline{\mathsf{P}}$와 동형인 체들의 직합이 된다. 랭크 1인 환들로의 이러한 분해는 이미 한 환 $\mR[\Omega]$에서 존재하며, 여기서 $\Omega$는 $\mathsf{P}$의 유한 확대체이다.}

실제로 2b에 따라 $\bR$은 \emph{체}들의 직합이 되고, 이 체들은 $\overline{\mathsf{P}}$와 동형인 부분체들의 유한 확대이므로(§~2, 2), $\overline{\mathsf{P}}$가 대수적으로 닫혀 있다는 데서 그 부분체들과 동일하다. 따라서 \[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n
        \quad\hbox{단}\quad e=\bar\varepsilon_1+\cdots+\bar\varepsilon_n;
\] 을 얻는다. $e$의 성분 $\bar\varepsilon_\lambda$들은 동시에 $\bR$의 (선형독립인) 가군 기저를 이룬다.

§~1, 2에 따라 $\bar\varepsilon_\lambda$들을, $\overline{\mathsf{P}}$의 원소를 계수로 하는 $\mR$의 원소 $\gamma$들의 선형결합으로 나타내면, 모든 계수의 계는 $\mathsf{P}$의 한 \emph{유한} 확대체 $\Omega$를 정한다. 따라서 $\bar\varepsilon_\lambda$들은 $\mR[\Omega]$에 속하고, \NFolio{31}{92}가군 기저의 성질로부터 $
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
$이 나온다. 그러므로 이미 $\mR[\Omega]$에서 랭크 1인 환들로의 분해가 성립하고, $\mR[\Omega]$와 $\bR$ 사이의 각 중간환에서는 분해 불가능한 성분들이 $\Omega\bar\varepsilon_\lambda$의 확대환으로 생긴다\srcfn{1)}{그러한 최소 확대체 $\Omega$는 $\mR$의 성분 $\mR_i=\mR\varepsilon_i$가 정하는 \emph{Galois} 체들의 합성체로 특징지을 수 있다. 실제로 2b의 $f_i(x)$를 $\mathsf{P}[x]\,|\,f_i(x)$가 각각 성분 $\mR_i$와 동형이 되도록 택하자. $\Omega^{(i)}$를 $f_i(x)$를 일차인자들로 분해하기에 꼭 충분한, $\overline{\mathsf{P}}$ 안의 \emph{Galois} 확대체라 하고, $\Omega$를 모든 $\Omega^{(i)}$의 합성체라 하자. $f_i(x)$가 일차인자들로 분해되는 데에는 $\Omega^{(i)}[x]\,|\,f_i(x)$를 랭크 1인 체들의 직합으로 나타내는 것이 대응하고, $\Omega^{(i)}$는 이것이 가능한 최소 확대체이다. 따라서 동형에 의해 $\mR_i[\Omega^{(i)}\varepsilon_i]$, 나아가 $\mR[\Omega]$에도 같은 사실이 성립한다.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~4. 행렬표현,}\\
\textbf{유한 랭크 환의 대각합과 판별식.}
\end{center}\nopagebreak[4]

수체와 함수체의 오더도 포함하기 위하여 이 절과 다음 절에서는 기초환에 대한 가정을 지금까지보다 조금 일반적으로 둔다. 본질적으로 알려진 사실들을 일반적이고 통일된 꼴로 정식화하려는 것이다.

\emph{가정:} $\mR$은 영인자가 없는 환 $\Sigma$의 확대환이고, $\mR$의 단위원은 이미 $\Sigma$에 속한다고 하자. $\mR$의 각 $\Sigma$-가군, 특히 $\mR$ 자체에는 $\Sigma$에 관하여 선형독립인 원소들로 이루어진 유한 가군 기저가 적어도 하나 존재한다고 하자. 그러면 $\beta_1,\ldots,\beta_s$가 $\alpha_1,\ldots,\alpha_s$와 같은 $\Sigma$-가군의 선형독립인 가군 기저인 것은 그 사이의 변환행렬식이 $\Sigma$의 단위일 때 그리고 오직 그때이다.

이 가정은 지금까지 고찰한 유한 랭크 환에서 분명히 충족되며, 이때 $\Sigma$는 체 $\mathsf{P}$이다. 수체와 함수체의 오더에서도 충족되며, 이때 $\Sigma$는 각각 유리정수환 또는 함수식영역이다\srcfn{2)}{Idealtheorie, §~3 참조.}.

1. \emph{$\mR$과 준동형인 행렬환.} $\alpha_1,\ldots,\alpha_s$를 아이디얼 $\ma$의 (선형독립인) $\Sigma$-가군 기저라 하고, $\gamma$를 $\mR$의 임의의 원소라 하자. 그러면 $\gamma\alpha_i$도 $\ma$에 속하므로, $\Sigma$의 원소를 계수로 하는 등식\srcfn{3)}{$\Sigma$의 원소는 라틴 문자로 나타낸다.} \[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\] 이, 또는 $(\tau_1,\ldots,\tau_s)$로 각각 이 원소들로 이루어진 한 행짜리 행렬을 나타내면 행렬꼴로 \[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\] 이 성립한다.

\emph{$\gamma$가 $\mR$의 모든 원소를 두루 돌면 기저 $\alpha_i$에 따라 대응하는 행렬 $C$들의 전체는 준동형 행렬환 $R_\alpha$를 이룬다. $R_\alpha$는 잉여류환 $\mR\,|\,((0):\ma)$와 동형이며, 여기서 $(0):\ma$는 영아이디얼을 $\ma$로 나눈 아이디얼 \NFolio{31}{93}몫이다.} 실제로 차 $\beta-\gamma$에는 분명히 $B-C$가 대응한다. 곱에 대해서도 같다. 곧 \[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}.
\] \srcfntext{1)}{\hypertarget{\Here-p31-p93-n1}{}표기법은 $\Sigma$가 모든 원소와 교환한다고 가정한 비가환환 $\mR$에서도 그대로 유지되도록 배열하였다.} 특히 $\Sigma$의 원소 $c$에는 대각행렬 $cE$가 대응한다. 여기서 $E$는 단위원 $e$에 대응하는 행렬 $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$이다. 또한 $\gamma\ma$가 영아이디얼인 원소 $\gamma$들과 오직 그 원소들에 영행렬이 대응하므로 위의 동형을 얻는다.

\emph{$\ma$의 기저 $\bar\alpha$는 $R_\alpha$와 동형이고 더구나 동치인 행렬환 $R_{\bar\alpha}=P^{-1}R_\alpha P$를 생성한다.} $\bar\alpha_1,\ldots,\bar\alpha_s$를 또 하나의 (선형독립인) $\Sigma$-가군 기저라 하자. 따라서 $
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P
$이고, 여기서 행렬 $P$의 행렬식은 $\Sigma$의 단위가 된다. 그러므로 \[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar\alpha_1,\ldots,\bar\alpha_s)P^{-1}CP\text{\hyperlink{\Here-p31-p93-n1}{\textsuperscript{1)}}}\quad\hbox{또는}\quad R_{\bar\alpha}=P^{-1}R_\alpha P.
\] 이 된다.

2. \emph{아이디얼류와 표현류.} $\mR$의 두 아이디얼 $\ma$와 $\mb$는---$\mR$\emph{-가군으로} 볼 때---\emph{동형}이면, 곧 그 원소들을 일대일로 대응시켜 차와 $\mR$의 같은 원소에 의한 곱셈이 서로 대응하게 할 수 있으면, 따라서 $\alpha\simeq\beta$에서 $\mR$의 임의의 $\gamma$에 대하여 언제나 $\gamma\alpha\simeq\gamma\beta$이 따라오면, \emph{같은 아이디얼류에} 속한다고 한다.

1의 행렬표현으로 생성된 두 환 $R_\alpha$와 $R_{\bar\alpha}$는 \emph{동치}이면, 곧 $R_{\bar\alpha}=P^{-1}R_\alpha P$가 되는 (유니모듈러) 행렬 $P$가 있으면, \emph{같은 표현류에} 속한다고 한다\srcfn{2)}{\emph{모든} 준동형 행렬환을 $\mR$의 한 아이디얼에 의하여 1에 따라---경우에 따라서는 선형종속인 기저도 허용하여---생성할 수 있는가 하는, 특수한 경우에는 해결된 문제는 여기서 다루지 않는다. 표현류는 정의에 따라 1에 따라 $\mR$의 아이디얼들이 생성하는 행렬환들로만 이루어진다.}.

\emph{아이디얼류와 표현류는 일대일로 대응한다.} 1에서, 하나의 같은 아이디얼의 서로 다른 가군 기저들이 같은 표현류에 속하는 환 $R_\alpha$와 $R_{\bar\alpha}$를 생성함을 보였다. 그런데 나아가, 같은 아이디얼류의 서로 다른 아이디얼 $\ma$와 $\mb$도 같은 표현류의 환을 생성한다. 실제로 $\beta_1,\ldots,\beta_s$를 동형에 의하여 $\ma$의 기저 $\alpha_1,\ldots,\alpha_s$에 대응하는 $\mb$의 기저라 하자. 그러면 $\gamma\alpha_i$와 $\gamma\beta_i$가, 마찬가지로 $c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$와 $c_{1i}\beta_1+\cdots+c_{si}\beta_s$가 대응하므로, 환 $R_\alpha$와 $R_\beta$는 동일해진다.

역으로 $R_\alpha$와 $R_{\bar\beta}$가 같은 표현류에 속하여 $R_{\bar\beta}=P^{-1}R_\alpha P$라 하자. 여기서 $\alpha_i$는 $\ma$의 기저이고 $\bar\beta_i$는 $\mb$의 기저이다. 그러면 $
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
$ 도 $\mb$의 기저이고 $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$이다. 이제 $\ma$의 각 원소 $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$에 $\mb$의 원소 $\beta=c_1\beta_1+\cdots+c_s\beta_s$를 대응시키면, 이 대응은 일대일이고 합과 차를 보존한다. $R_\alpha=R_\beta$에서 $\gamma\alpha_i$와 \NFolio{31}{94}$\gamma\beta_i$도 대응한다. 이들은 각각 $\alpha_i$와 $\beta_i$의 같은 선형형식으로 표현되기 때문이다. 따라서 일반적으로 $\gamma\alpha$와 $\gamma\beta$가 대응하고, 아이디얼 $\ma$와 $\mb$는 같은 아이디얼류에 속한다. 단위아이디얼의 류를 \emph{주류}라 한다. 따라서 $\mR$의 모든 기저는 주류를 표현류로 낳는다.

3. \emph{한 류에 관한 원소의 대각합.} $C$가 $R_\alpha$에서 $\mR$의 원소 $\gamma$에 대응하는 행렬이라 하자. $R_\alpha$에서 $R_{\bar\alpha}$로 옮겨가는 것을 보면 행렬식 $|C|$, 더 일반적으로 $t$가 부정원일 때 $|tE-C|$는 표현류의 불변량이다. 2에 따라 이는 동시에 아이디얼류의 불변량, 줄여서 \emph{류불변량}이다. 따라서 $|tE-C|$에서 $t$의 각 계수는 류불변량이 된다. 특히 $(-t^{s-1})$의 계수를 \emph{류에 관한 $\gamma$의 대각합}이라 하고 $S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$ 로 쓴다. $t$가 없는 계수 $\pm|C|$는 \emph{류에 관한 $\gamma$의 노름}이라 한다.

\emph{고정된 류 $(\ma)$에 관한 대각합 $S_{(\ma)}(\gamma)$들은 $\Sigma$-가군을 이루며, $\Sigma$-가군으로 본 $\mR$은 이 가군에 준동형이 된다.} 실제로 1에서 증명한 $\mR$에서 $R_\alpha$로의 환 준동형에 따라 $(\beta-\gamma)\sim(B-C)$, $c\beta\sim cEB=cB$이다. 그런데 이로부터 대각합에 대하여 $S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$과 $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$, 곧 가군의 성질과 준동형성이 따라온다.

\emph{주의: $\mR$이 영인자가 없는 환이면 원소의 대각합은 류와 무관하게 정의된다. 따라서 단순히 대각합이라고 할 수 있으며, 노름도 마찬가지이다.} 실제로 영인자가 없는 환에서는 영아이디얼이 아닌 모든 아이디얼의 랭크가 환의 랭크와 같다. 따라서 한 아이디얼의 각 기저는 분수체에서 동시에 단위아이디얼의 기저이다. 모든 대각합과 노름은 분수체에서 동시에 단위아이디얼로 생성되므로 $\mR$에서 류와 무관하다.

4. \emph{한 류에 관한 아이디얼의 판별식.} 판별식 자체가 아니라, 비로소 그 판별식이 $\Sigma$에서 유도하는 주아이디얼이 아이디얼과 류의 불변량임이 드러날 것이다.

$\varrho_1,\ldots,\varrho_r$와 $\bar\varrho_1,\ldots,\bar\varrho_r$가 $\mR$의 한 아이디얼 $\mathfrak r$의 두 선형독립인 $\Sigma$-가군 기저라 하자. \emph{행렬식} $|S_{(\ma)}(\varrho_i\varrho_k)|$와 $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$는 $\Sigma$\emph{의 한 단위의 제곱을 인자로 하는 차이만 있다}. 실제로 이는 두 행렬식 $|(\varrho_i\varrho_k)|$와 $|(\bar\varrho_i\bar\varrho_k)|$에 대해 성립하며, 두 행렬식은 $\varrho$와 $\bar\varrho$ 사이의 변환행렬식의 제곱만큼 다르다. 3에서 증명한 가군 준동형성 때문에 $S_{(\ma)}(\varrho_i\varrho_k)$와 $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ 사이에는 $\varrho_i\varrho_k$와 $\bar\varrho_i\bar\varrho_k$ 사이와 같은 선형관계가 성립한다. 따라서 동변변환에 의해 행렬식은 같은 인자를 얻는다.

단위의 제곱을 제외하고 정해지는 \emph{류 $(\ma)$에 관한 $\mathfrak r$의 판별식}이라고 각 행렬식 $|S_{(\ma)}(\varrho_i\varrho_k)|$을 부르고, 그것이 $\Sigma$에서 유도하는 주아이디얼을 \emph{판별식아이디얼}이라 한다.

\emph{주의: $\mR$이 영인자가 없는 환이면, 아이디얼의 판별식은 바탕으로 삼은 류와 무관하다.}

이는 3에 따라 행렬식의 각 원소에 대해 무관성이 성립하기 때문이다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~5. 류의 직합.}
\end{center}\nopagebreak[4]

1. \emph{아이디얼류 또는 표현류의 직합.} 아이디얼 $\ma$가 직합 $\ma=\mb+\mc$이면, 동형으로부터 그 류의 모든 \NFolio{31}{95}아이디얼 $\bar\ma$도 직합 $\bar\ma=\bar\mb+\bar\mc$이 됨이 따라온다. 이때 아이디얼들을 $\mR$-가군으로 보면 $\bar\mb$는 $\mb$와, $\bar\mc$는 $\mc$와 각각 동형이 된다. 따라서 \emph{아이디얼류의 직합}과 \emph{성분류}를 말할 수 있다.

한 표현류의 어떤 환 $R_\alpha$가 $R_\alpha$의 아이디얼이기도 한 부분환들의 직합이면, 동형에 의해 그 표현류의 모든 환 $R_{\bar\alpha}$에 대해서도 같고, 성분들은 동치인 환들이 된다. 따라서 \emph{표현류의 직합}과 \emph{성분류}를 말할 수 있다.

\emph{아이디얼류의 직합에는 표현류의 직합이 대응한다. 이 뜻에서 류의 직합이라는 말을 쓰기로 한다}\srcfn{1)}{표현류의 모든 직합을 아이디얼류의 직합에 의하여 어느 정도까지 생성할 수 있는가 하는 문제도 역시 다루지 않기로 한다.}. $\beta_1,\ldots,\beta_l$를 $\mb$의 기저, $\gamma_1,\ldots,\gamma_m$을 $\mc$의 기저라 하자. 그러면 직합이므로 $\beta$들과 $\gamma$들은 함께 $\ma$의 (선형독립인) 기저 $\alpha$를 이룬다. $R_\alpha$를 이 기저가 생성하는 행렬환이라 하면, $\mR$의 임의의 원소 $\delta$에 $R_\alpha$에서 대응하는 행렬은 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ 꼴이 된다. 그러므로 $R^{(\beta)}$를 모든 행렬 $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$의 계로 정의하고 $R^{(\gamma)}$도 마찬가지로 정의하면, $R^{(\beta)}$와 $R^{(\gamma)}$가 $R_\alpha$의 부분환을 이루고 $R_\alpha$가 \emph{이들의 직합}이 됨을 보여야 한다. 동시에 $R^{(\beta)}$와 $R^{(\gamma)}$는 각각 $\mb$와 $\mc$가 생성하는 환 $R_\beta$와 $R_\gamma$에 \emph{동형}이 된다.

실제로 $R^{(\beta)}$에는 준동형에 의하여 $\mR$의 원소 $\delta$ 가운데 $\delta\mc$가 0이 되는 것, 곧 몫아이디얼 $(0):\mc$에 속하는 것이 모두 대응한다. 따라서 준동형 때문에 $R^{(\beta)}$는 $R_\alpha$의 아이디얼이 되고, $R^{(\gamma)}$에 대해서도 같다. $R_\alpha$는 이 아이디얼들의 합이 되며, 두 환의 곱 $R^{(\beta)}R^{(\gamma)}$가 0이 되므로 더구나 직합이 된다. 끝으로 행렬 $D^{(\beta)}$를, $D^{(\beta)}$와 0들을 포함하는 $R^{(\beta)}$의 행렬에 대응시키면 $R^{(\beta)}$와 $R_\beta$ 사이의 동형을 얻는다. 이 뜻에서 $\ma$의 아이디얼류의 성분류 $(\mb)$와 $(\mc)$에는 $R_\alpha$의 성분류들이 대응한다.

2. \emph{류의 직합에서 대각합과 판별식의 거동.} $\ma=\mb+\mc$이고 대각합 $S_{(\ma)}(\delta)$를 정하기 위하여 행렬 $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$을 바탕으로 삼으면, 이로부터 1을 고려하여 다음을 읽어낸다.

\emph{한 류에 관하여 취한 원소의 대각합은 각 성분류에 관하여 취한 대각합들의 합이다.}

곱 $\mb\mc$가 0이므로 또한 다음을 읽어낼 수 있다.

\NFolio{31}{96}\emph{$\beta$가 $\mb$의 원소이면 $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$이 된다. 류 $(\ma)$에 관하여 취한 $\beta$의 대각합은 류 $(\mb)$에 관하여 취한 대각합과 같다.}

§~4, 4를 함께 고려하면 다음이 따라온다.

\emph{류 $(\ma)$에 관하여 취한 성분아이디얼 $\mb$의 판별식아이디얼은 성분류 $(\mb)$에 관하여 취한 $\mb$의 판별식아이디얼과 같다.}

끝으로 다음을 얻는다.

\emph{류 $(\ma)$에 관하여 취한 $\ma$의 판별식아이디얼은 각 성분류에 관하여 취한 성분들의 판별식아이디얼의 곱과 같다.} 실제로 판별식과 대각합을 만들 때 모두 직합에 대응하는 $\beta,\gamma$의 기저를 바탕으로 삼으면, $(\ma)$에 관한 $\ma$의 판별식아이디얼의 한 기저는 \[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\] 이다.

3. \emph{확대환으로의 이행.} $\overline{\Sigma}$가 $\Sigma$의 영인자 없는 확대환이고 $\mR$과 $\overline{\Sigma}$의 교집합이 $\Sigma$라고 하자. $\overline{\Sigma}$를 첨가하여 얻는 확대환 $\bR=\mR[\overline{\Sigma}]$는 §~1, 2와 같이 같은 랭크의 환으로 정의한다.

\emph{$\ma$와 $\mathfrak r$이 $\mR$의 아이디얼이고 $\bar\ma$와 $\bar{\mathfrak r}$이 $\bR$에서의 그 확대아이디얼이면, $(\bar\ma)$에 관하여 취한 $\bar{\mathfrak r}$의 판별식아이디얼도 $(\ma)$에 관하여 취한 $\mathfrak r$의 판별식아이디얼의 $\overline{\Sigma}$에서의 확대아이디얼이 된다.} 실제로 $\ma$나 $\mathfrak r$의 모든 기저는 $\bar\ma$나 $\bar{\mathfrak r}$의 $\overline{\Sigma}$-가군 기저이기도 하므로, $(\bar\ma)$에 관한 $\bar{\mathfrak r}$의 판별식을 만들 때 $\ma$와 $\mathfrak r$의 기저를 바탕으로 삼을 수 있다. 특히 주류 $(\bR)$에 관한 $\bR$의 판별식아이디얼은 주류 $(\mR)$에 관한 $\mR$의 판별식아이디얼의 확대아이디얼이 된다. 이렇게 정의한 $\Sigma$, 또는 $\overline{\Sigma}$에서의 아이디얼을 줄여서 \emph{환의 판별식아이디얼}이라 하겠다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~6. 제1종 완전가약성에 대한 판별식 판정조건.}
\end{center}\nopagebreak[4]

이제부터 $\mR$은 \emph{다시 체} $\mathsf{P}$\emph{의 확대환이라고 가정하고}, $\overline{\mathsf{P}}$는 $\mathsf{P}$의 \emph{확대체}라 하자. 제1종 완전가약성의 필요충분조건으로는 판별식이 0이 아님을 얻게 될 것이다. §~5, 3에 따라 $\mR$의 판별식아이디얼은 확대환 $\bR=\mR[\overline{\mathsf{P}}]$에 의하여 정할 수 있다. 더구나 §~5, 2에 따라 $\bR$을 덧셈적으로 이루는 으뜸환들로 제한하면 충분하다. 따라서 먼저 으뜸환의 판별식아이디얼을 고찰한다.

1. \emph{특수한 $\mathsf{P}$-가군 기저.} $\ma$와 $\mt$가 $\mR$의 아이디얼이고 $\ma$가 $\mt$\emph{로 나누어지면,} $\ma$\emph{의 모든 기저} $\alpha_1,\ldots,\alpha_s$에 원소 $\tau_{s+1},\ldots,\tau_t$를 덧붙여 $\mt$\emph{의 (선형독립인) 가군 기저로 보충할} 수 있다\srcfn{1)}{이 기저가 매개하는 임의의 원소 $\gamma$의 행렬표현은 $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$ 꼴이고, 역으로 $\mt$가 매개하는 그러한 행렬표현에서는 $\mt$의 배수 $\ma$가 존재한다. 완전가약인 경우에는 분해 불가능한 성분들이 영아이디얼과 단위아이디얼 이외의 아이디얼을 갖지 않으므로, 이 성분아이디얼의 표현류에는 그러한 표현이 나타날 수 없다. §~5, 1에서 준 류의 직합 사이의 관계를 함께 고려하면 \emph{문헌에서 통상 쓰는 완전가약성의 정의에 이른다}.}. 이는 체 $\mathsf{P}$에 관하여 유한 랭크라고 가정한 데에서 곧바로 따라온다.

이제 $\mR$을 \emph{으뜸환이라고 가정하자}. $\mpideal$을 영아이디얼의 연관 소아이디얼, $\varrho$를 그 지수라 하자. 곧 $\mpideal^{\varrho}=(0)$, $\mpideal^{\varrho-1}\ne(0)$이다. $\mpideal^{\varrho-1}$의 기저를 $\mpideal^{\varrho-2}$의 기저로 보충하고, 일반적으로 $\mpideal^{\lambda}$의 기저를 $\mpideal^{\lambda-1}$의 기저로 차례로 보충하면 $\mR$의 특수한 $\mathsf{P}$-가군 기저를 얻는다. \NFolio{31}{97}여기서 $\mR$은 $\mpideal^0$으로 센다. 이 기저로 다음을 보일 수 있다.

$\mR$이 \emph{으뜸환이면, 그 연관 소아이디얼} $\mpideal$\emph{로 나누어지는 모든 원소의, 주류}(§~4, 2)\emph{에 관하여 취한 대각합은 0이 된다}. 실제로 $\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$을 $\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$인 그러한 특수한 $\mathsf{P}$-가군 기저라 하자. $\pi\equiv0\;(\mpideal)$에서 $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$이 따라온다. 따라서 이 기저에 의하여 $\pi$에 대응하는 행렬은 대각선에 0만을 포함하고, $\pi$의 대각합은 0이 된다.

2. \emph{대수적으로 닫힌 부분환 $\mathsf{P}$를 갖는 으뜸환의 판별식아이디얼.} $\mR$의 영아이디얼이 \emph{소아이디얼}이고 $\mathsf{P}$가 대수적으로 닫혀 있으면, $\mR$은 랭크 1이 되고 따라서 $\mathsf{P}$와 동일해진다(§~3, 3). 단위원 $e$를 가군 기저로 택할 수 있다. 그러면 $S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$이 되고, \emph{판별식아이디얼은 단위아이디얼과 같아진다}.

나아가 대수적으로 닫힌 부분환 $\mathsf{P}$를 갖는 \emph{진으뜸환의 판별식아이디얼}은 \emph{영아이디얼과 같아진다}는 것을 보일 수 있다. $\mR$에 대하여 1에서 말한 특수한 가군 기저를 바탕으로 삼으면---또는 단지 $\mpideal$의 어떤 기저를 $\mR$의 기저로 보충하기만 해도---, 잉여류환 $\mR\,|\,\mpideal$이 랭크 1인 환이 되므로 $i_0$는 1과 같아진다. $\pi_{0,1}$로는 이를테면 단위원 $e$를 택할 수 있다. 그러면 $e^2$와 다른 모든 기저곱은 $\mpideal$로 나누어지고, 주류에 관하여 취한 그 대각합은 0이 된다. 따라서 판별식도, 적어도 2차인 행렬식으로서---$\mR$은 진으뜸이라고 가정했으므로 $e$와 다른 기저원소를 적어도 하나 가져야 한다---$S_{(\mR)}(e^2)$과 다른 모든 성분이 0이 되므로, 0이 된다.

3. \emph{정리. 한 부분체 $\mathsf{P}$에 관하여 유한 랭크인 환 $\mR$이 제1종 완전가약인 것은, 그 판별식아이디얼이 $\mathsf{P}$의 단위아이디얼일 때 그리고 그때에만이다. 달리 말하면, 단위의 제곱을 제외하고 정해지는 판별식이 0이 아닐 때 그리고 그때에만이다.}

§~3, 2의 정리에 따라 제1종 완전가약성은 확대환 $\bR=\mR[\overline{\mathsf{P}}]$이 완전가약이라는 것, 곧 그 분해 불가능한 성분들이 $\overline{\mathsf{P}}$와 동형인 체라는 것과 같다. §~5, 3에 따라 $\mR$과 $\bR$의 판별식아이디얼은 동시에 \NFolio{31}{98}영아이디얼이거나 동시에 단위아이디얼이다. §~5, 2에 따라 $\bR$의 판별식아이디얼은 각 성분에 관하여 취한 성분들의 판별식아이디얼의 곱이다. 이 개별 판별식아이디얼은 2에서 고찰한 것, 곧 성분들을 $\bR$의 아이디얼이 아니라 독립된 환으로 본 것에서, 매번 $\overline{\mathsf{P}}$와 동형인 체 $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$를 $\overline{\mathsf{P}}$ 자체로 바꾸어 얻는다. 그러므로 $\bR$이 완전가약이면 $\bR$의 판별식아이디얼은 단위아이디얼들의 곱으로서 그 자체가 단위아이디얼이 된다. $\bR$이 완전가약이 아니면 적어도 한 성분에 대하여 판별식아이디얼이 영아이디얼과 같아지고, 이로써 $\bR$의 판별식아이디얼도 영아이디얼이 된다. 이로써 정리가 증명되었다.

4. \emph{제1종 완전가약인 경우 켤레원소에 의한 대각합, 노름, 판별식의 표현.} §~3, 3에 따라, 제1종 완전가약일 때 $\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$을 랭크 1인 환들---곧 $\Omega$와 동형인 체들---의 직합으로의 표현이라 하고, $\Omega$를 그러한 표현이 가능한 최소의 확대체라 하자. 그러면 $\mR$의 $n$개 성분은 $K_i\bar\varepsilon_i$로 주어지며, 여기서 각 $K_i$는 $\Omega$의 부분체이고 $\mR$은 $K_i$에 준동형이다. (주류에 관한) 대각합, 노름, 판별식을 $K_i$\emph{의 원소들로 표현하고자} 한다.

$\bar\varepsilon_1,\ldots,\bar\varepsilon_n$을 가군 기저로 바탕에 두면 각 원소 $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$에는 행렬 $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$이 대응하며, 여기서 $\gamma$가 $\mR$의 원소이면 $c_\lambda$는 $K_\lambda$의 원소이다. 따라서 $S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$이 되고, 여기서 $S(\gamma)$는 주류에 관한 대각합을, $N(\gamma)$은 노름을 뜻한다.

나아가 $\alpha_1,\ldots,\alpha_n$이 $\mR$의 원소들로 이루어진 $\mR$의 가군 기저를 뜻하면, 판별식 $|S(\alpha_i\alpha_k)|$은 모든 $K_\lambda$의 원소들로 표현되어야 한다. $\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$, 따라서 $\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$이고 $S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$이라 하자. 그러면 \[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2.
\]

특히 $\mR$\emph{이 그 자체로 체}, 곧 부분체 $\mathsf{P}$의 제1종 확대체이면, $\mR$에서 $K_i$로 가는 준동형은 \emph{동형}으로 넘어가며, 이때 $\mathsf{P}$의 원소들은 자기 자신에 대응한다. $\mathsf{P}$의 성분이 $\mathsf{P}\bar\varepsilon_i$로 주어지기 때문이다. 따라서 $K_i$들은---모두 공통의 포괄체 $\Omega$ 안에 있으므로---$\mathsf{P}$에 관하여 켤레인 체가 된다. 더구나 $n$개의 동형은, 0이 아닌 판별식 $|S(\alpha_i\alpha_k)|$의 위 행렬식 표현이 보여 주듯이, 모두 서로 다르다.

\NFolio{31}{99}\emph{$\mR$이 체이면, $K_1,\ldots,K_n$으로의 직합표현은 Galois 확대체 안에 있고 $\mR$과 동형이며 $\mathsf{P}$ 위의 $n$차 \protect\Example{95}확대체인 \protect\Example{68}$n$개의 켤레체를 준다. 대각합·노름·판별식의 표현은 켤레원소에 의한 잘 알려진 표현으로 옮겨간다.} 여기서 $\mR$은 단지 $K_i$들과 동치이고 Galois 확대체 $\Omega$ 안에 있지는 않은 체로 가정되어 있음을 다시 한번 지적해 둔다\srcfn{1)}{§~1, 2의 마지막 주를 보라.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~7. 대수적 수체 또는 함수체의}\\
\textbf{오더에 대한 판별식 정리.}
\end{center}\nopagebreak[4]

1. 여기서 고찰하는 수체와 함수체는 모두, 정수적 원소를 지정한 다음과 같은 체 유형에 들어간다. 여러 부정원의 대수함수와 정수 계수 대수함수의 경우에는 함수식영역의 확대를 다룬다\srcfn{2)}{Idealtheorie, §~3, 3과 4.}.

$\mH$를 \emph{영인자가 없고} \emph{단위원을 갖는 주아이디얼환}(유리정수의 환, 한 체의 원소를 계수로 하는 한 부정원의 다항식영역, 함수식영역)이라 하고, $\mathfrak{K}$를 그 \emph{분수체}라 하자. $\mL$을 $\mathfrak{K}$의 \emph{유한 제1종 확대}라 하고, $\mS$를 $\mL$의 \emph{$\mH$에 대하여 정수적인 모든 원소의 환}이라 하자\srcfn{3)}{한 환에 대하여 정수적인 원소의 정의에 대해서는 Idealtheorie, §~1, 3 참조.}. \emph{$\mH$를 포함하는 $\mS$의 모든 부분환을 오더라 하고, $\mS$ 자체를 주오더라 한다.}

$\mS$의 모든 $\mH$-가군, 특히 한 오더의 모든 아이디얼과 오더 자체는 $\mH$에 관한 \emph{선형독립인 가군 기저}를 갖는다\srcfn{4)}{Idealtheorie, §~3, 1.}. $\mL$이 $\mathfrak{K}$에 관하여 차수 $n$이면 $\mH$에 관하여 랭크 $n$인 오더들만 고찰하면 충분하다. 더 낮은 랭크의 각 오더는 몫을 만들면 $\mathfrak{K}$과 $\mL$ 사이에 그 랭크와 같은 차수의 중간체를 생성하며, 그 체에서도 모든 가정이 유지되기 때문이다.

따라서 각 \emph{오더} $\mT$는 §~4와 §~5의 \emph{더 일반적인 가정}이 \emph{충족되는} 환이고, 더구나 영인자가 없는 환이다. 그러므로 \emph{오더의 판별식} $D_\mT$는 $\mH$의 한 단위의 제곱인 인자를 제외하고 \emph{유일하게 정의된다}. 동시에 이 판별식은 $\mathfrak{K}$의 한 단위인 인자를 제외하고, $\mathfrak{K}$-가군으로 본 체 $\mL$의 판별식과 동일하며, 따라서 $\mL$을 제1종 확대라고 가정했으므로 \emph{0이 아니다}(§~6, 3). 동시에 이 판별식에 대하여, §~6, 4에서 말한 켤레기저원소들의 행렬식의 제곱에 의한 표현이 성립한다.

$\mT$의 아이디얼론은 다음 정리로 주어진다\srcfn{5)}{Idealtheorie, §~7, 3.}. \emph{$\mT$에서 영아이디얼이 아닌 모든 아이디얼은 유한개의 쌍마다 서로소인 으뜸아이디얼의 곱으로 유일하게 나타난다. 그 연관 소아이디얼은 단위아이디얼과 다른 진약수를 갖지 않는다.}

2. \emph{오더에서 한 체에 관하여 유한 랭크인 환으로의 이행.} $p$를 $\mH$의 소원소, 곧 $\mH$에서 $p$로부터 유도된 주아이디얼을 영아이디얼과도 \NFolio{31}{100}단위아이디얼과도 다른, $\mH$의 소아이디얼 $\mH p$라 하자. 이에 따라 $\mT p$는 $\mT$에서 $p$로부터 유도된 주아이디얼을 나타낸다고 하자\srcfn{1)}{이제부터 주아이디얼을 어느 환에서 고찰하는지를 동시에 나타내기 위해 이 표기법을 쓴다.}. \emph{잉여류환 $\mR=\mT\,|\,\mT p$는 체 $\mH\,|\,\mH p$와 동형인 한 부분체 $\mathsf{P}$에 관하여 랭크 $n$인 환이 되고, $\mT$는 $\mT\,|\,\mT p$에 준동형이 된다.} 준동형 $\mT\sim\mT\,|\,\mT p$는 모든 잉여류환에 대하여 일반적으로 성립한다. $\mR$이 $\mH\,|\,\mH p$와 동형인 부분체 $\mathsf{P}$를 포함한다는 것은 제2동형정리에서 따라온다\srcfn{2)}{§~1의 마지막 주를 보라.}. 부분환 $(\mH,\mT p)\,|\,\mT p$가 $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$와 동형이 되기 때문이다. 끝으로 $\mR$은 $\mathsf{P}$에 관하여 랭크도 $n$이 된다. 실제로 이를테면 $\alpha_1,\ldots,\alpha_n$을 $\mH$에 관한 $\mT$의 선형독립인 가군 기저라 하고, $(\alpha_1),\ldots,(\alpha_n)$을 원소 $\alpha_i$들이 정하는 $\mT p$에 대한 잉여류라 하자. 그러면 $(\alpha_i)$들 사이의 $\mathsf{P}$에 관한 모든 선형종속관계는 준동형에 의하여 합동식 $c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$으로부터, 곧 $\gamma$가 $\mT$의 원소인 관계 $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$로부터 생긴다. 그런데 $\gamma$를 $\alpha_i$들의 기저로 나타낼 수 있고 이 표현이 유일하다는 데서, 각 $c_i$가 $p$로 나누어지고 따라서 $\mathsf{P}$의 원소 $(c_i)$가 0이 된다는 것이 따라온다. 이로써 $\mathsf{P}$에 관한 $(\alpha_i)$들의 선형독립성이 밝혀졌다.

\emph{이 준동형에 따라 $\mT$의 판별식 $D_\mT$는 $\mR$의 판별식으로 옮겨가고, $\mT p$의 아이디얼 분해는 $\mR$의 영아이디얼 분해로 옮겨간다.} 방금 증명한 $(\alpha_i)$의 선형독립성 때문에 $\mR$의 판별식은 이 기저에 의해 $|S((\alpha_i)(\alpha_k))|$로 만들 수 있다. 따라서 준동형에 의하여, $\alpha_i$의 기저로 만든 $\mT$의 판별식 $|S(\alpha_i\alpha_k)|$에서 생긴다. 여기서 대각합의 정의에는 행렬표현을 바탕으로 삼았고, $\mT$에는 성립하지만 $\mR$에는 반드시 성립하지는 않는 켤레원소에 의한 표현을 바탕으로 삼지 않았다. 그러므로 대각합과 판별식은 환의 원소들로부터 환 연산만으로 생긴다.

$\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ 가 $\mT$에서 $\mT p$의 표현이면, 준동형에 따라 $\mR$에서는 $(0)=[(\mq_1),\ldots,(\mq_r)]$ 로 옮겨간다. 제1동형정리\srcfn{3)}{Idealtheorie, §~4, 3과 §~6(정리 II 다음) 참조.}에 따라 $\mR\,|\,(\mq_i)$는 $\mT\,|\,\mq_i$와 동형이다. 따라서 $\mq_i$와 $(\mq_i)$는 동시에 진으뜸아이디얼이거나 동시에 소아이디얼이다. 또한 준동형 때문에 $(\mq_i)$들은 쌍마다 서로소이다.

3. \emph{판별식 정리.} \emph{$\mH$의 한 소원소 $p$가 한 오더 $\mT$의 판별식 $D_\mT$를 나누는 것은, 주아이디얼 $\mT p$를 $\mT$의 쌍마다 서로소인 으뜸성분들로 분해할 때 적어도 하나의 진으뜸성분 또는 적어도 하나의 제2종 소아이디얼이 나타날 때 그리고 그때에만이다}\srcfn{4)}{제2종 소아이디얼이 나타나는 예는 다음과 같다. $\mH$를 $x$의 모든 유리정수 계수 다항식으로부터 유도된 함수식영역, $\mathfrak{K}$를 그 분수체, $\mL$을 $\sqrt{x}$를 첨가한 확대체라 하자. $\mH$에 관한 가군 기저 $1,\sqrt{x}$를 갖는 오더 $\mT$를 고찰한다. 치환 $x=y^2$에서 보듯 이는 주오더이다. 판별식은 $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$이다. 주아이디얼 $\mT2$는 $\mT$에서 소아이디얼로 남지만 제2종이다. 실제로 가군 기저 $1,\sqrt{x}$ 때문에 오더 $\mT$는 새 부정원 $t$에 대하여 잉여류환 $\mH[t]\,|\,t^2-x$와 동형이다. 따라서 $\mT\,|\,\mT2=\mR$은 $\mathsf{P}[t]\,|\,t^2-x$와 동형이며, 여기서 $\mathsf{P}$는, 2를 법으로 하는 계수를 갖는, $x$와 함수식영역에 나타나는 부정원 $u$의 모든 유리함수의 체를 뜻한다. $t^2-x$는 $\mathsf{P}[t]$의 소함수이고 더구나 제2종 소함수이므로 $\mR$은 체, 더구나 $\mathsf{P}$의 제2종 확대체가 된다. 따라서 $\mT2$는 제2종 소아이디얼이다. 반면 $\mT x=(\mT\sqrt{x})^2$는 진으뜸이 된다.\par $\mR$이 \emph{하나의} 원소를 $\mathsf{P}$에 첨가하여 생성된다는 것은 일반적으로 옳지 않다. 한 부정원 $x$를 $x$와 $y$로 바꾸기만 하면, $1,\sqrt{x},\sqrt{y},\sqrt{xy}$에서 유도된 오더---이는 다시 주오더가 된다---에서 주아이디얼 $\mT2$는 제2종 소아이디얼이고, 이에 대하여 $\mR$은 비로소 두 원소를 $\mathsf{P}$에 첨가하여 생성됨을 알 수 있다(이 예들에 대해서는 \emph{Ostrowski}, 앞의 글 참조).}.

\NFolio{31}{101}\emph{따라서 잉여류체 $\mH\,|\,\mH p$가 완전체이면, $D_\mT$를 나누는 각 소원소 $p$는 (그리고 그러한 소원소만이) 적어도 하나의 진으뜸성분을 갖는다. $\mH\,|\,\mH p$가 완전하고 $\mT$로 주오더 $\mS$를 택하면, $p$가 판별식을 나누는 것은 적어도 $\mS$의 한 소아이디얼의 제곱으로 나누어질 때 그리고 그때에만이다.}

실제로 $\mT$에서 주아이디얼 $\mT p$의 아이디얼 분해와 $\mR=\mT\,|\,\mT p$에서 영아이디얼의 분해가 대응하므로(2를 보라), $\mT p$에 진으뜸성분 또는 제2종 소아이디얼이 나타난다는 것은 $\mR$이 제1종 완전가약이 \emph{아니라}는 뜻이다. §~6, 3의 정리에 따라 이는 $\mR$의 판별식이 0일 때 그리고 오직 그때이며, 2의 준동형에 따라 이는 $p$가 $D_\mT$를 나눈다는 뜻이다.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{§~8. 상대체의 오더에 대한 판별식 정리.}
\end{center}\nopagebreak[4]

주아이디얼환 $\mH$ 대신 이미 \emph{출발환으로 한 수체나 함수체의 주오더를 바탕으로 삼으면}---더 일반적으로 \emph{곱셈환}\srcfn{1)}{“곱셈환”이라는 짧은 명칭은 \emph{W.~Krull}의 논문 Über Multiplikationsringe. Heidelberger Berichte, 1925, 5. Abhandlung, 3항에서 따온 것이다. 다만 \emph{Krull}은 여기 나타나는 영인자 없는 환을 “정칙 곱셈환”이라 부른다.}, 곧 주오더의 아이디얼론이 성립하는 환을 바탕으로 삼으면---, 판별식 $D_\mT$ 대신 $\mH$에 관한 $\mT$의 \emph{판별식아이디얼}이 나타난다\srcfn{2)}{문헌에는 “상대수체”의 경우 주오더의 판별식아이디얼, 곧 “상대판별식”만 나타난다. \emph{Hilbert}, Zahlbericht, §~14와 \emph{Hecke}, Theorie der algebraischen Zahlen, §~38 참조.}. 판별식 정리는 다음 고찰에 의하여 완전히 옮겨진다.

1. $\mH$를 \emph{곱셈환}, 곧 영인자가 없고 단위원을 가지며, 영아이디얼도 단위아이디얼도 아닌 모든 아이디얼을 소아이디얼들의 거듭제곱의 곱으로 유일하게 나타낼 수 있고 그 소아이디얼들이 단위아이디얼과 다른 진약수를 갖지 않는 환이라 하자\srcfn{3)}{곱셈환의 공리계에 대해서는 Idealtheorie, 이를테면 서론 참조.}. 또 $\mathfrak{K},\mL,\mS,\mT$를 §~7, 1과 같이 정의하자. 그러면 $\mT$에는 §~7, 1에서 말한 아이디얼론이 성립한다\srcfn{4)}{Idealtheorie, §~3, 2와 §~7, 3.}.

특히 한 \emph{곱셈환} $\mH$가 영아이디얼과 단위아이디얼과 다른 \emph{소아이디얼}을 \emph{하나}만 가지면, $\mH$는 \emph{주아이디얼환}이 \NFolio{31}{102}된다. 실제로 $\mpideal$을 이 소아이디얼이라 하고, $p\equiv0\;(\mpideal)$, $\not\equiv0\;(\mpideal^2)$이라 하자. 가정에 따라 영아이디얼과 단위아이디얼과 다른 모든 아이디얼은 $\mpideal$의 거듭제곱이 되므로, 이는 특히 주아이디얼 $\mH p$에 대해서도 성립한다. 따라서 $p\not\equiv0\;(\mpideal^2)$ 때문에 $\mH p$는 반드시 $\mpideal$과 같아지고, 이로써 $\mpideal$의 모든 거듭제곱도 주아이디얼이 된다. 마찬가지로 영아이디얼과 단위아이디얼은 주아이디얼이다.

2. \emph{대각합과 판별식아이디얼.} $\mT$의 각 원소 $\gamma$의 대각합은 \emph{$\mL$의 원소 $\gamma$의 대각합으로 정의된다}. 여기서 $\mL$은 $\mathfrak{K}$\emph{-가군으로 본다}. 따라서 $\mL$의, $\mathfrak{K}$에 관하여 선형독립인 $n$개 원소의 모든 계를, 대각합을 정의하는 행렬표현을 생성하기 위한 기저로 택할 수 있다. $\alpha_1,\ldots,\alpha_n$이 그러한 계이면---$\mL$을 제1종 확대라고 가정했으므로---$|S(\alpha_i\alpha_k)|$는 $\mathfrak{K}$의 0 아닌 원소, 더구나 켤레기저원소들의 행렬식의 제곱이 된다(§~6, 4). $\mH$가 $\mathfrak{K}$에서 정수적으로 닫혀 있다는 것\srcfn{1)}{Idealtheorie, §~9, 7.}으로부터, 모든 $\alpha$가 $\mS$에 속하기만 하면 $|S(\alpha_i\alpha_k)|$는 $\mH$의 원소임이 따라온다.

\emph{판별식아이디얼:} $\tau_1,\ldots,\tau_n$이 $\mT$의 각각 $n$개 원소로 이루어진 모든 계를 두루 돌게 하자. 각 계에 대하여 행렬식 $|S(\tau_i\tau_k)|$을 만든다. 이는 $\mH$의 원소가 되고, 더구나 $\tau$들이 선형독립이기만 하면 0이 아니다. \emph{이 행렬식들 전체로부터} $\mH$\emph{에서 유도되는 아이디얼}을 $\mH$\emph{에 관한} \emph{오더} $\mT$\emph{의 판별식아이디얼}이라 한다. 따라서 이는 영아이디얼과 다르다.

나아가 $\beta_1,\ldots,\beta_m$가 $m\geqq n$이면서 $\mT$의 (언제나 존재하는)\srcfn{2)}{Idealtheorie, §~9와 §~3, 1.} $\mH$-가군 기저를 뜻하면, 각각 $n$개의 원소 $\beta$에 대응하는 유한개의 행렬식은 판별식아이디얼의 아이디얼 기저를 준다. 이는 $\mT$에서 $\mT$의 대각합들의 계로 가는 가군 준동형에서 따라온다(§~4, 3). 실제로 곱 $\tau_i\tau_k$들로 만든 행렬식 $|(\tau_i\tau_k)|$은, 각각 $n$개의 원소 $\beta$에 대응하는 유한개의 행렬식 $|(\beta_i\beta_k)|$에 의하여 $\mH$의 원소를 계수로 하는 선형결합으로 나타내진다. 따라서 $|S(\beta_i\beta_k)|$들에 관하여 $|S(\tau_i\tau_k)|$들에 대해서도 같은 것이 성립한다. 특히 오더가 선형독립인 가군 기저 $\alpha_1,\ldots,\alpha_n$을 가지면, 행렬식 $|S(\alpha_i\alpha_k)|$을 판별식아이디얼의 기저로 택할 수 있다. 이 정의는 §~7, 1의 정의와 일치한다.

3. \emph{분수환으로의 이행}\srcfn{3)}{이 항에서 든 모든 정리의 증명에 대해서는 \emph{H.~Grell}(주 \textsuperscript{6)}, 83쪽에서 인용한 논문) 참조.}. $\ma$가 $\mT$의 임의의 아이디얼이면, 분수환 $\mT_\ma$는, $\mT$의 분수체 $\mL$의 원소들 가운데 $\ma$와 서로소인 $\mT$의 원소를 분모로 갖는 것들의 전체로 정의된다\srcfn{4)}{$\mT$의 소아이디얼들은 단위아이디얼과 다른 진약수를 갖지 않으므로, 여기서는 소라는 것과---아이디얼의 뜻에서---서로소라는 것이 같다.}. 환 $\mT_\ma$에서 영아이디얼과 단위아이디얼 이외의 소아이디얼은 $\ma$의 연관 소아이디얼들의 \NFolio{31}{103}확대아이디얼뿐이다. $\mT_\ma$의 영아이디얼·단위아이디얼이 아닌 모든 아이디얼과, 그 연관 소아이디얼들이 $\ma$의 연관 소아이디얼들 가운데 포함되는 $\mT$의 아이디얼들 사이에는 일대일 대응이 있고 잉여류환들이 동형이다. 영아이디얼과 단위아이디얼도 각각 서로 일대일로 대응한다.

같은 고찰이 곱셈환 $\mH$에 대해서도 성립한다. 특히 $\mpideal$이 소아이디얼이면, $\mH_\mpideal$은 영아이디얼과 단위아이디얼과 다른 소아이디얼을 \emph{하나}만 갖는다. 잉여류환들의 동형 때문에 $\mH$와 함께 $\mH_\mpideal$도 곱셈환이고, 따라서 1에 따라 $\mH_\mpideal$은 \emph{주아이디얼환}이 된다. $\mpideal$에서 유도된 소아이디얼의 기저는 $\mH_\mpideal$의 한 소원소 $p$가 된다. $\mH$의 임의의 아이디얼 $\mc$의 확대아이디얼은 $\mc$의 $\mpideal$에 속하는 으뜸성분에 의하여 생성되고, 따라서 $\mpideal$이 $\mc$를---더구나 $\varrho$제곱으로---나누는지 나누지 않는지에 따라 $(p)^\varrho$와 같거나 단위아이디얼과 같아진다. 이로부터 다시 다음이 따라온다. $\mH$의 두 아이디얼 $\mb$와 $\mc$의 확대가 \emph{모든 분수환} $\mH_\mpideal$에서 \emph{일치하면}, $\mb$와 $\mc$는 \emph{동일하다}. 이들은 같은 소아이디얼 $\mpideal$들로, 같은 거듭제곱까지 나누어지기 때문이다.

4. \emph{분수환으로의 이행에서 판별식아이디얼.} $\mpideal$을 $\mH$의 소아이디얼이라 하고, $\mP=\mT\mpideal$으로 $\mT$에서의 확대아이디얼을 나타내자. \emph{분수환 $\mT_\mP$는 주아이디얼환 $\mH_\mpideal$에 관하여 선형독립인 원소들로 이루어진 가군 기저를 갖는다}. 동시에 $\mT_\mP$는 $\mH_\mpideal$의 분수체 $\mathfrak{K}$의 확대체 $\mL$ 안의 유한 $\mH_\mpideal$-오더이다\srcfn{1)}{증명에 대해서는 \emph{H.~Grell} 참조.}. 따라서 $\mT_\mP$에서는 $\mH_\mpideal$에 관하여 \emph{판별식 정리}(§~7, 3)\emph{가 성립한다}.

이때 판별식 $D_{\mT_\mP}$는, $\mH$에 관한 $\mT$의 판별식아이디얼의, $\mH_\mpideal$에서 취한 확대아이디얼의 기저를 이룬다. 실제로, 언제나 가능한 대로, $\mT_\mP$의 $\mH_\mpideal$-가군 기저로 $\mT$의 원소 $\alpha_1,\ldots,\alpha_n$을 택하자. 그러면 $|S(\alpha_i \alpha_k)|$는 판별식아이디얼에 속하고, 2에 따라 모든 행렬식 $|S(\tau_i\tau_k)|$은 $\mH_\mpideal$에서 $|S(\alpha_i\alpha_k)|$로 나누어진다\srcfn{2)}{이로부터---$\mH$가 한 대수적 수체의 주오더일 때---\emph{Hilbert}가 정의한 상대판별식(이는 잘 알려진 대로 \emph{Hecke}가 정의한 것과 일치한다)과의 일치가 나온다. 실제로 $\omega_1,\ldots,\omega_m$이 상대체의 주오더의 $\mH$-가군 기저를 뜻한다고 하고---\emph{Hilbert}는 특히 유리정수의 환에 관한 가군 기저를 택한다---, \emph{Hilbert}를 따라 각각 $n$개의 기저원소와 그 켤레원소들로 이루어진 모든 행렬식을 만들자. “상대판별식”은 이 행렬식들 가운데 각각 (같거나 다른) 둘의 곱으로부터 $\mH$에서 유도되는 아이디얼이다.\par 따라서 상대판별식은 $\mH_\mpideal$에서 기저 $\alpha_1,\ldots,\alpha_n$과 그 켤레원소들의 행렬식 제곱, 곧 $|S(\alpha_i\alpha_k)|$으로 옮겨간다. 그러므로 상대판별식의 확대와 (상대 주오더의) 판별식아이디얼의 확대는 모든 분수환 $\mH_\mpideal$에서 일치하고, 3의 끝에 따라 두 아이디얼은 동일하다.}.

5. \emph{일반 판별식 정리.} \emph{한 곱셈환 $\mH$의 소아이디얼 $\mpideal$이 $\mH$에 관한 한 오더의 판별식아이디얼을 나누는 것은, $\mT\mpideal$을 $\mT$의 쌍마다 서로소인 으뜸성분들로 분해할 때 적어도 하나의 진으뜸성분 또는 적어도 하나의 제2종 소아이디얼이 나타날 때 그리고 그때에만이다.}

3과 4에 따라 $\mH$의 소아이디얼 $\mpideal$이 $\mT$의 판별식아이디얼을 나누는 것은 $\mH_\mpideal$의 $p$가 판별식 $D_{\mT_\mP}$를 나눌 때 그리고 그때에만이다. \NFolio{31}{104}이는 잉여류환 $\mT_\mP\,|\,\mT_\mP p$가 제1종 완전가약이 아니라는 것과 같다. 3에 따라 이 잉여류환은 $\mT\,|\,\mT\mpideal$과 동형이므로, 이로써 일반 판별식 정리가 증명된다.

수체의 상대판별식으로 특수화하면 다음을 얻는다. \emph{한 수체의 주오더의 소아이디얼 $\mpideal$이 한 확대체의 상대판별식을 나누는 것은, 확대체의 주오더에서 $\mpideal$이 한 소아이디얼의 제곱으로 나누어질 때 그리고 오직 그때이다.}

괴팅겐, 1926년 3월 30일.

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{13}

\PaperStart{33}{1930}{산술적 관점에서 본 초복소수와 표현론}\NFolio{33}{71}
\setcounter{footnote}{0}

\relax
\emph{Atti, Bologna 1928, II (1930), 71--73쪽}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
에미 뇌터 (Göttingen - Germania)\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
초복소수와 표현론\\
산술적 관점에서\footnote{상세한 논의는 Math. Zeitschr.에 실릴 예정이며, 그 속편에서는 비가환 Galois 이론도 다룰 것이다. 또한 “분해체”에 관해서는 R.~Brauer와 E.~Noether, Ber. Berl. Ak. 1927을, 일반 구조정리에 관해서는 이 회의록에 실린 G.~Köthe의 강연을 참조하라.}
\end{center}

나는 표현론---특히 군의 \protect\Example{8}표현---이 가군류와 아이디얼류의 이론으로 어떻게 파악되는지, 그리고 이 후자의 것들이 다시 일반화된 군 개념, 곧 연산자를 가진 군에 어떻게 포섭되는지를 여러분에게 보이고자 한다\footnote{연산자를 가진 군이라는 개념은 W.~Krull (Math. Zeitschr. 23)과 O.~Schmidt (Math. Zeitschr. 29)에 거슬러 올라간다. 여기서 제시하는, 주어진 표현의 환원 문제에 대한 처리도---표현체가 가환인 경우로 제한하면---W.~Krull에게서 비롯한다(Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926).}.

주어진 체 $P$ 위에서 \emph{군의 표현}이란 잘 알려진 대로 다음을 뜻한다. 군 $\mathfrak{G}$의 원소 $a,b,....$에 $P$의 원소를 계수로 하는 행렬 $A,B,....$를 대응시켜, 곱 $ab$에 곱 $AB$가 대응하도록 한다. 그러면 이 행렬계는 군의 준동형상이 된다. 이 표현은 동시에 \protect\Example{39}“군환”의 표현도 준다. 군환은 모든 “군수”, 곧 $a\alpha+b\beta+....+c\gamma$ 꼴의 모든 선형결합으로 이루어진다. 여기서 $a,b,....,c$는 각각 유한개의 군 원소로 이루어진 모든 조합을, $\alpha,\beta,....,\gamma$는 이에 대응하여 $P$의 각각 유한개의 원소로 이루어진 모든 조합을 움직인다($a,b,....,c$는 선형독립으로 간주하며, 곱셈은 군의 곱셈과 연산법칙으로 정의한다). 군환의 표현은 덧셈에 관해서도 준동형이 된다. 이로써 군의 표현은 덧셈과 곱셈에 관한 준동형성을 요구하는 \emph{환의 표현}이라는 일반 문제에 포함된다.

여기서 두 문제가 본질적이다. 첫째는 \emph{주어진} 표현의 \emph{환원}과 그때 나타나는 기약 성분들의 유일성 문제이다. 둘째는 주어진 환이, 주어진 체이되 반드시 가환일 필요는 없는 체 위에서 가질 수 있는 표현---이를테면 기약표현만---의 \emph{전체}에 관한 \protect\Example{63}문제이다.

\emph{첫째 문제}는 훨씬 간단하다. 이는 표현될 환과---일반적으로 비가환인---표현체에 아무런 특별한 가정도 필요하지 않다는 점에서 이미 드러난다. 표현이 고정된 차수의 행렬들로 이루어진다는 사실이 필요한 모든 유한성 가정을 준다. 이 문제는 연산자를 가진 군의 이론으로 완전히 다룰 수 있으므로, 이제 그 이론을 간단히 살펴보겠다.

\NFolio{33}{72}군 $\mathfrak{H}$을 \emph{연산자 영역을 가진 군}이라 하는 것은, 동시에 기호들의 계 $\varTheta,H,....$---곧 연산자들---가 주어져 있어서, $\mathfrak{H}$의 각 $a$에 대해 결합 $\varTheta(a),H(a),....$이 유일하게 정의되고 $\mathfrak{H}$의 원소를 주며, 또한 분배법칙 $\varTheta(ab)=\varTheta(a)\varTheta(b)$이 성립할 때이다. 같은 연산자 영역을 가진 두 군이 통상적인 의미에서 동형이고, 또한 $a$와 $\bar a$가 서로 대응하면 $\varTheta(a)$와 $\varTheta(\bar a)$, $H(a)$와 $H(\bar a)....$도 각각 서로 대응할 때, 이 두 군을 연산자 동형이라 한다. 이제 부분군으로는 그 자체도 이 연산자 영역을 허용하는 것만을 인정하자. 그러면 군이 단순하다는 것은 단위원 이외에는 허용되는 진정규부분군을 갖지 않는다는 뜻이다. 이때 \protect\Example{57}합성열에 관한 Jordan--Hölder 정리는 다음 형태로 그대로 성립한다. 연산자 영역을 가진 군이 합성열을 하나라도 가지면, 그 인자군들의 계는 연산자 동형의 의미에서 순서의 차이를 제외하고 유일하게 결정된다. 또한 같은 전제 아래, 직접분해 불가능한 인자들로의 분해가 연산자 동형의 의미에서 유일하다는 \protect\Example{106}정리도 성립한다.

\emph{표현 문제와의 연관}은 특히 아이디얼과 가군도 \protect\Example{37}연산자를 가진 군에 속한다는 데서 나온다. 이때 아이디얼과 가군은 덧셈에 관한 Abel 군으로 보고, 연산자는 환 원소와의 곱셈으로 준다. 한편 모든 표현은 표현가군, 곧 환과 표현체에 관한 가군으로부터 생성된다. 더 정확히 말하면, 서로 연산자 동형인 표현가군들의 류인 각 가군류는 동일한 표현을 생성한다. 이로써 표현의 환원이 유일한가 하는 문제는 합성열 정리와 직접곱 정리로 해결된다. 합성열을 표현가군에 적용하면 각 행렬에 대해 다음 꼴의 환원을 얻는다. \[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\] 여기서 인자군들에 대응하는 대각행렬들은 “기약” \protect\Example{53}표현, 곧 그 자체는 더 이상 이러한 환원을 허용하지 않는 표현을 생성한다.

\NFolio{33}{73}그런데 이 인자군들의 류가 유일하게 결정되므로 대각표현들도 마찬가지로 유일하다. 여기서 유일성은 표현의 동치라는 의미에서의 유일성이다. 이와 마찬가지로 직접곱 정리는 “분해 불가능한” 성분들로의 “분해”의 유일성을 준다. \[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\] 이때 각 $C_i$는 다시 합성열 정리에 따라 유일하게 환원될 수 있다.

\emph{둘째 문제}는 초복소수계의 표현, 더 일반적으로는 \protect\Example{44}“이중사슬조건”을 만족하는 환의 표현의 경우를 들어 개략적으로 설명하고자 한다. 그 결과는 모든 기약(단순) 가군류가 아이디얼류라는 것, 따라서 한쪽 아이디얼들로 이루어진 합성열의 인자군들이 이미 모든 기약 표현을 준다는 것이다. 더 정확히 말하면 라디칼로 나눈 잉여류환에서의 합성열이면 충분하며, 이 잉여류환은 “완전가약” 환이 된다. 이로써 문제는 완전가약환의 구조를 조사하는 문제로 환원된다. 또한 자기동형체에서의 표현을 출발점으로 삼는 것이 이 문제에 알맞음이 드러난다. 그 뜻은 다음과 같다. 이러한 환의 양쪽 단순 성분에 속하는 모든 단순 오른쪽 아이디얼은 같은 류에 속하므로 동일한 자기동형환을 가진다. 이 자기동형환은 아이디얼의 단순성 때문에 체가 되며, 동시에 단순 왼쪽 아이디얼들의 자기동형환이기도 하다. 단순환 자체는 자기동형체 위의 모든 행렬로 이루어진 환과 동형이 된다. 그리고 이 표현으로부터 부분체에 관한 모든 표현, 특히 초복소수계의 계수영역에 관한 모든 표현이 생겨난다. 이는 자기동형체의 원소 자체를 각각 그에 대응하는 행렬로 바꿈으로써 얻어진다. 이리하여 초복소수계의 경우에 알려진 Wedderburn 구조정리는 일반 군론에서 유래한 자기동형체 개념을 통해 새롭게 해석되고, 동시에 초복소수계 표현론의 원천으로 인식된다. 이로써 비가환체의 Galois 이론이라는 새로운 문제들이 생겨나며, 이 문제들은 “분해체” 문제와 밀접하게 관련된다. 동시에 직접분해 불가능한 아이디얼의 자기동형환을 통해 일반적인 완전가약이 아닌 환의 구조정리를 내다볼 수 있게 된다. 군론은 연산자를 가진 가장 일반적인 군들로까지 확장됨으로써 여기에서도 다시 질서를 부여하는 원리임이 드러난다.

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{13}

\PaperStart{35}{1929}{정수 계수 함수로 이루어진 극대영역에 관하여}\NFolio{35}{65}
\section*{35. 정수 계수 함수로 이루어진 극대영역에 관하여}

\begin{center}
에미 뇌터 (괴팅겐)\par
\emph{Rec. Soc. Math. Moscou 36 (1929), 65--72쪽}
\end{center}

다음 연구는 상대적으로 정수적인 함수에 관한 Hilbert의 문제와 밀접하게 맞닿아 있다\srcfn{1)}{D.~Hilbert, Mathematische Probleme (Gött. Nachr. 1900, 253--297쪽), 문제 14.}. 이 연구는 E.~Hecke가 우연히 던진 물음에서 비롯하였는데, 그는 보조정리로 필요했던 한 특수한 경우를 직접 계산으로 처리할 수 있었다\srcfn{2)}{E.~Hecke, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln (Math. Ann. 74 (1913), 465--510쪽), §~2. Hecke의 경우 유한 정역 $\mathfrak{I}$은 두 변수의 거듭제곱급수의 몫 세 개로 생성되며, 이들 사이에는 하나의 대수적 관계가 있다.}.

문제는 다음과 같다. 주어진 영역 $\mathfrak{Z}$ 안에서 $x_1,\ldots,x_n$의 정수 계수 함수---다항식, 거듭제곱급수 또는 그러한 것들의 몫---로 이루어진 \emph{극대영역}이란 정수 분모를 첨가하여 더는 확대할 수 없는 영역을 뜻한다. 곧 $g(x)$가 $\mathfrak{Z}$에 속하고 $a$가 0이 아닌 유리정수일 때, $a \cdot g(x)$가 영역에 속하면 언제나 $g(x)$도 영역에 속하는 것이다. $\mathfrak{Z}$ 안의 각 정역 $\mathfrak{I}$은 하나의 \emph{극대} 영역 $\mathfrak{M}(\mathfrak{I})$을 유일하게 \emph{생성}하는데, 이것은 $a \cdot g(x)$가 $\mathfrak{I}$에 속하게 하는 $a \neq 0$가 적어도 하나 있는, $\mathfrak{Z}$의 모든 함수 $g(x)$로 이루어진다.

문제는 \emph{처음의 정역 $\mathfrak{I}$이 유한 정역이었을 때 이 극대영역 $\mathfrak{M}(\mathfrak{I})$의 분모 $a$에 관하여 무엇을 말할 수 있는가}이다. 곧 이 정역이 $\mathfrak{I}$의 유한개의 함수 $f_1(x),\ldots,f_r(x)$의 모든 정수 계수 다항식으로 이루어진 경우이다. 여기서 $\mathfrak{Z}$로는 $x_1,\ldots,x_n$의 \emph{모든} 정수 계수 다항식 또는 거듭제곱급수를 택하고, 몫의 경우에는 $f(x)$들에 나타나는 분모와 그 거듭제곱 이외의 분모를 포함하지 않는 것들을 택한다.

거듭제곱급수나 그 몫의 경우에는 $f(x)$ 사이에 \emph{대수적} 종속관계만 있다는 추가 가정 아래, \emph{$a$들을 언제나 그 안에 서로 다른 소수가 유한개만 나누어 들어가도록 택할 수 있음}을 보이겠다. 다만 이 소수들은 일반적으로 임의의 거듭제곱으로 나누어 들어간다. 이 마지막 사실은 곧바로 분명하다. $a\cdot g(x)$는 $\mathfrak{I}$에 속하지만 $a^{\varrho-1}g(x)^{\varrho}$는 어떤 지수 $\varrho$에 대해서도 속하지 않는다면, 모든 거듭제곱 $a^{\varrho}$이 나타나기 때문이다(예컨대 $\mathfrak{I}=[2x]$; $x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$). 유계성에 관한 물음은 다음과 같이만 세울 수 있다. \protect\Example{22}일반적으로 무한한 $\mathfrak{M}(\mathfrak{I})$의 생성계를, 대응하는 분모에서 소수들의 지수가 유계로 머물도록 제시할 수 있는가? 이 물음은---소수가 유한개이므로---알려진 추론에 따라\srcfn{3)}{Hilbert, 앞의 글, 또는 E.~Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, 138--156쪽), §~1, IV의 더 상세한 서술 참조.} $\mathfrak{M}(\mathfrak{I})$의 유한성에 관한 물음과 같으며, 따라서 상대적으로 정수적인 함수에 관한 Hilbert의 문제를 정수 계수로 세운 것과 같다. 이는 여기서 쓴 방법으로는 내가 결정할 수 없는 물음이다\srcfn{4)}{따라서 예컨대 한 기본형식계의 정수 계수 (사영) 불변식의 경우, 이들이 통상적 의미의 한 완전불변식계로 나타내지며 그 분모에는 서로 다른 소수가 \emph{유한개}만 나타남을 보인 것이다. 이는 통상적인 $\varOmega$-과정의 방법에서는 따라오지 않는 결과이다. 그러나 정수 계수의 유한성 자체에 대해서는 아무것도 말하지 않은 것이며, 이는 지금까지 이원 기본형식의 경우에만 알려져 있다. (\srcfnmark{3)}에서 인용한 논문 참조.)}.

분모 $a$를 나누는 서로 다른 소수 $p$가 \emph{유한개}뿐이라는 증명은 다음 사실에 근거한다. 그러한 각 $p$에는 $\mathfrak{I}$을 생성하는 $f(x)$들 사이의 $p$를 법으로 하는 관계가 적어도 하나 대응하는데, 이 관계는 정수 계수로서 $x$에 관하여 항등적으로는 성립하지 않는 것이다. 달리 말해, $\mathfrak{o}$가 부정원 $u_1,\ldots,u_r$의 정수 계수 다항식영역을 뜻하면, 대응 $u_i \to f_i(x)$에 의하여 $\mathfrak{I}$은 $\mathfrak{o}$의 준동형상이 된다. 이 준동형은 $\mathfrak{o}$의 한 \NFolio{35}{66}소아이디얼 $\mathfrak{a}$에 의하여 매개된다(곧 $\mathfrak{I}$은 잉여류환 $\mathfrak{o}/\mathfrak{a}$와 동형이 된다). 이에 따라 $\mathfrak{I}_p$는 $\mathfrak{o}_p$의 준동형상이 된다. 여기서 아래첨자는 $p$를 법으로 하는 잉여류로 넘어감을 뜻하며, 이 이행은 $\mathfrak{I}$의 분모에 나타나는 유한개의 소수를 제외하면 가능하다. 이 준동형은 다시 $\mathfrak{a}_p$를 포함하는 $\mathfrak{o}_p$의 한 소아이디얼 $\mathfrak{c}_p$에 의하여 매개된다. $p$가 $\mathfrak{M}(\mathfrak{I})$의 분모에 나타나는 것은 $\mathfrak{c}_p$가 $\mathfrak{a}_p$의 진상위아이디얼(아이디얼 의미의 진약수)이 될 때 그리고 그때에만이다. 이는 $\mathfrak{I}_p$의 초월 차수가 $\mathfrak{I}$에 비하여 낮아지거나 $\mathfrak{a}_p$가 소아이디얼이라는 성질을 잃을 때에만 일어날 수 있다\srcfn{5)}{한 계의 “초월 차수”란 잘 알려진 대로 그 계가 대수적으로 종속되는, 대수적으로 독립인 함수들의---불변적인---개수를 뜻한다. 대수적으로 독립인 함수들로 이루어진 계를 기약계라 한다. 소아이디얼의 초월 차수(차원)란 그 잉여류체의 초월 차수를 뜻한다. 소아이디얼은 같은 초월 차수의 진소약수를 갖지 않는다(가령 B.~L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), 183--208쪽 참조).}. 이것이 \emph{유한개}의 $p$에 대해서만 일어난다는 것은, $p$를 법으로 해도 대수적 종속관계가 함수행렬식이 0이 됨을 수반한다는 사실(§~1)과, 나아가 $\mathfrak{a}$가 절대소아이디얼임이 밝혀지고 따라서 유한개의 $p$를 법으로 할 때에만 소아이디얼이라는 성질을 잃는다는 사실에서 따라온다\srcfn{6)}{E.~Noether, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), 229--261쪽, §~7. 이 정리는 소거론\srcfnmark{*)}에 의하여, 절대기약다항식은 유한개의 소수를 법으로 할 때에만 이 성질을 잃는다는 더 간단한 정리에서 따라온다(A.~Ostrowski, Zur arithmetischen Theorie der algebraischen Grössen, Gött. Nachr. 1919, 279--298쪽, 그중 296쪽. 더 간단한 증명은 E.~Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), 26--33쪽, 7항에 있다). $\mathfrak{I}$이 그 초월 차수보다 정확히 \emph{하나} 더 많은 함수를 포함하는 정기저를 가져서---가령 Hecke가 고찰한 경우(주 \srcfnmark{2)})처럼---$\mathfrak{a}$가 주아이디얼이 되면, 소거론을 피하고 이 더 간단한 정리를 쓰는 것만으로 충분하다. 어디서나 소수 대신 한 (유한) 대수적 수체의 소아이디얼을 놓을 수 있다. 이 정리는 $\mathfrak{a}$가 영아이디얼일 때에도 분명히 성립한다.}\srcfntext{*)}{더구나 $\mathfrak{a}$가 표수 0의 계수를 가지므로, 이 논문의 보조정리 V와는 무관하게 그러하다. 실은 이 보조정리의 증명이 옳지 않다(거기서 제시한 치환에서는 모든 것이 항등적으로 0이 될 수 있다). 옳은 증명은 B.~L. v. d. Waerden: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), 497--541쪽에 비로소 나온다. 그곳의 주 \textsuperscript{37)} 참조.

이 논문의 257쪽에는 쉽게 알 수 있는 정정이 하나 더 필요하다(정리 XIV도 마찬가지로 §~7에서 사용되지 않는다). 거기에는 $(\mathfrak{R})$의 모든 원소가 $(x_i)$ 안의 $t_{\mu,\nu}$를---$(\mathfrak{R}')$의 원소로---특수화하여 생긴다고 되어 있다. 실제로는 더 일반적인 선형형식 $
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$ 을 특수화하여 생기지만, 그 지수는 $(x_i)$의 지수와 같다.}.

또한 유리정수 대신 한 (유한) 대수적 수체의 정수와 그 소아이디얼을 놓아도, 모든 고찰은 조금만 고치면 그대로 성립한다는 점도 덧붙여 둔다(§~4).

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~1. 표수 p인 계수영역에서의\\
함수행렬식.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$을 표수 $p$인 체 $\mathrm{P}$의 원소를 계수로 하는 유리함수, 또는 더 일반적으로 형식적으로 정의된 거듭제곱급수나 그 몫이라 하자. 도함수 $\partial f_i/\partial x_k$도 형식적으로 정의되고 통상의 계산법칙이 모두 유지된다고 하자. $\varOmega$는 $\mathrm{P}$의 대수적으로 닫힌 확대체라 하자. 그러면 표수 0에서와 마찬가지로 다음이 성립한다.

\emph{$f(x)$ 사이에 $\varOmega$의 원소를 계수로 하는 대수적 종속관계가 있으면, 함수행렬 $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$의 랭크는 $t$보다 작아진다}\srcfn{7)}{처음 원고에서는 계수영역 $\mathrm{P}$를 완전체라고 가정했었다. 완전체가 아닌 체까지 포함하여 임의의 체로 확장한 것은---$\mathrm{P}$에서 $\varOmega$로 넘어감으로써---B.~L. v. d. Waerden에게 힘입은 것이다. 표수 $p$에서는 완전체 $\mathrm{P}$의 경우에도 역이 성립하지 않음을 예 $f=x^p$, $df/dx=0$이 보여 준다.}.

다항식영역 $\varOmega[u_1,\ldots,u_t]$에서, $G(f) = 0$가 $x$에 관하여 항등적으로 성립하는 모든 다항식 $G(u)$로 이루어진 소아이디얼을 $\mathfrak{m}$이라 하자. 가정에 따라 $\mathfrak{m}$은 영아이디얼과 다르다. $G(u) \neq 0$(따라서 $\neq \mathrm{const.}$)을 $\mathfrak{m}$에 속하는 \emph{최저} 차수의 다항식이라 하자. 이로부터 특히 $G(u)$가 분해 불가능함이 따라온다. 그러면 통상적인 방법으로 \[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\] 을 얻으며, 따라서 함수행렬의 랭크가 $t$보다 작거나 아니면 모든 $\left(\partial G/\partial u_i\right)_{f}$가 0이 된다. 그런데 $G(u)$를 최저 차수의 다항식으로 가정했으므로, 이로부터 모든 $\partial G/\partial u_i$가 0이 됨이 따라온다. 그러므로 $G(u)=H(u_1^p,\ldots,u_t^p)$이다. 또 계수영역 $\varOmega$를 대수적으로 닫힌 체, 따라서 완전체로 가정했으므로 더 나아가 $G(u)=H(u_i^p)=(T(u))^p$가 되는데, 이는 $G(u)$의 선택에 어긋난다. 물론 이 증명은 표수 0에서도 성립하며, 그 경우 마지막 추론은 필요 없다.

\textbf{2.} \emph{따름정리.} \emph{$F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$를 함수행렬의 랭크가 정확히 $t$인 정수 계수 함수}(다항식, 거듭제곱급수 또는 그러한 것들의 몫)\emph{라 하자. 소수 $p$를, $F_i(x)$의 분모를 나누지 않고 함수행렬의 모든 $t$차 행렬식을 나누지는 않도록 택하자. 그러면 $F_1(x),\ldots,F_t(x)$는 $p$를 법으로 해도 대수적으로 독립이다.}

실제로 $\mathrm{P}$를 \NFolio{35}{67}$p$에 대한 잉여류체라 하고, $f_1(x),\ldots,f_t(x)$를 $F_1(x),\ldots,F_t(x)$의 정수 계수들을 $p$에 대한 그 잉여류로 바꾸어 얻는 $\mathrm{P}$ 위의 함수들이라 하자. $p$가 $F_i(x)$의 분모를 나누지 않았으므로 $f_i(x)$들은 정의된다. 이들의 함수행렬 $(\partial f_i/\partial x_k)$도 $(\partial F_i/\partial x_k)$의 정수 계수들을 $p$에 대한 그 잉여류로 바꾸어 얻어진다---$(\partial F_i/\partial x_k)$에는 $F_i(x)$에 나타나는 분모 이외의 분모가 나타나지 않는다---. $p$의 선택에 따라 $(\partial f_i/\partial x_k)$의 랭크는 그대로 $t$이다. 따라서 $f_i(x)$들은 $\varOmega$에서 대수적으로 독립이고, $\mathrm{P}$에서는 더욱 그러하다.

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~2. 정리의 정식화.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} 서론에서와 같이 $\mathfrak{I}$은 $x_1,\ldots,x_n$의 정수 계수 함수---유리정수 계수의 다항식이나 거듭제곱급수 또는 그러한 것들의 몫---로 이루어진 정역(영인수가 없는 환)이라 하자. 거듭제곱급수는 형식적으로 정의된 것이어도 되고 어떤 영역에서 수렴하는 것이어도 된다. 사용되는 것은 해당 함수들이 정역을 이룬다는 사실뿐이다.

$\mathfrak{Q}$를 $\mathfrak{I}$의 분수체라 하고, $\mathfrak{Z}$를 $\mathfrak{I}$과 $\mathfrak{Q}$ 사이의 정역이라 하자. 서론에서와 같이, $a \cdot g(x)$가 속하면---여기서 $a$는 정수 $\neq 0$이고 $g(x)$는 $\mathfrak{Z}$에 속한다---언제나 $g(x)$도 속하게 될 때, $\mathfrak{M}$을 $\mathfrak{Z}$ 안에서 \emph{극대}라고 한다. $\mathfrak{I}$에 대해서는 $\mathfrak{I}$이 $\mathfrak{Z}$ 안에서 생성하는 극대영역 $\mathfrak{M}(\mathfrak{I})$이 유일하게 존재하는데, 이는 $\mathfrak{I}$을 포함하는 $\mathfrak{Z}$ 안의 모든 극대영역의 교집합이다. 실제로 $\mathfrak{Z}$ 자체가 그러한 영역이고, 임의로 많은 극대영역과 함께 그 교집합도 극대이며 $\mathfrak{I}$을 포함한다. $\mathfrak{M}(\mathfrak{I})$은 $a \cdot g(x)$가 $\mathfrak{I}$에 속하게 하는 $a \neq 0$가 적어도 하나 있는, $\mathfrak{Z}$의 모든 함수 $g(x)$로 이루어진다. 실제로 이 $g(x)$들은 $\mathfrak{I}$을 포함하는 $\mathfrak{Z}$ 안의 극대영역 $\mathfrak{N}$을 이룬다. $b \cdot h(x)$가 $\mathfrak{N}$에 속하고 $b \neq 0$이며 $h(x)$가 $\mathfrak{Z}$에 속하면, $ab \cdot h(x)$가 $\mathfrak{I}$에 속하고 $ab \neq 0$이므로 $h(x)$가 $\mathfrak{N}$에 속하기 때문이다. 한편 $\mathfrak{I}$을 포함하는 $\mathfrak{Z}$ 안의 모든 극대영역 $\mathfrak{M}$은 $\mathfrak{N}$을 포함한다. $a \cdot g(x)$가 $\mathfrak{I}$에 속하면, $\mathfrak{I}$이 $\mathfrak{M}$에 들어 있으므로 $a \cdot g(x)$는 $\mathfrak{M}$에 속하고, 따라서 $g(x)$는 $\mathfrak{M}$에 속하기 때문이다.

\textbf{2.} 이제 $\mathfrak{I}$을 단위원을 가진 \emph{유한 정역}이라 가정하고, $f_1(x),\ldots,f_r(x)$를 그 정기저라 하자. 곧 $\mathfrak{I}$은 $f_i(x)$들의 모든 정수 계수 다항식으로 이루어진다. 또 $\mathfrak{Z}$는 $\mathfrak{Q}$에 속하는 \emph{모든 정수 계수 다항식 또는 거듭제곱급수}로, 또는 \emph{유한개의 $f_i(x)$에 나타나는 분모 이외의 분모를 포함하지 않는} 그러한 몫으로 이루어진다고 하자. 이 분모들은 물론 임의의 거듭제곱으로 허용한다. 나아가 적어도 하나의 $f_i(x)$에---일반적으로는 그 모두에---\emph{$x$가 실제로 나타난다}고 \emph{가정}하자. 그렇지 않으면 $\mathfrak{I}$과 $\mathfrak{Z}$는 단지 한 분수 $1/c$의 모든 정수 계수 다항식으로 이루어져 증명할 것이 없기 때문이다.

따라서 다항식 또는 유리함수의 경우 분수체 $\mathfrak{Q}$는 유리수체 $\mathbf{K}$에 관하여 초월 차수 $t$를 가지며, $1 \leqq t \leqq r$이다. 그리고 가령 $f_1(x),\ldots,f_t(x)$가 기약계(주 \srcfnmark{5)})를 이루면, $\mathfrak{Q}$는 순수초월체 $\mathbf{K}(f_1(x),\ldots,f_t(x))$의 유한 대수적 확대가 된다. 동시에 $f_1(x),\ldots,f_r(x)$의 \emph{함수행렬}과 마찬가지로 $f_1(x),\ldots,f_t(x)$의 함수행렬은 정확히 \emph{랭크 $t$}를 갖는다\srcfn{8)}{이 함수행렬식 정리---표수 0의 경우이다---의 순수 대수적 증명은 B.~L. v. d. Waerden, Algebraische Theorie der Differentiation, Nieuw Archief v. Wiskunde (2) 15 (1926), 111--120쪽 참조.}.

거듭제곱급수나 그 몫의 경우에도 $\mathfrak{Q}$가 이 구조를 유지하도록 하려면 \emph{추가 가정}을 \NFolio{35}{68}두어야 한다. $t$가 $f_i(x)$들의 함수행렬의 랭크이고 가령 동시에 $f_1(x),\ldots,f_t(x)$의 함수행렬의 랭크이기도 하면---따라서 이 함수들이 §~1, 1에 따라 기약계를 이루면---, 다시 $\mathfrak{Q}$가 순수초월체 $\mathbf{K}(f_1(x),\ldots,f_t(x))$의 유한 대수적 확대라고 하자. 곧 $f_{t+1}(x),\ldots,f_r(x)$가 $\mathbf{K}(f_1(x),\ldots,f_t(x))$에 관하여 \emph{대수적}이라고 하자\srcfn{9)}{이 추가 가정은---Hecke가 고찰한 경우(주 \srcfnmark{2)})처럼---해석함수를 다루고, $f_1(x),\ldots,f_t(x)$는 \emph{해석적으로 독립}이지만 $f_{t+1}(x),\ldots,f_r(x)$는 이들에 대수적으로 종속될 때 충족된다. 그러나 이 가정은 형식적으로 정의된 거듭제곱급수의 경우에도 분명한 뜻을 갖도록 일부러 형식적으로---함수행렬의 랭크로---서술하였다. 이로써 모든 고찰은 순전히 형식대수적인 범위에 머물고, 해석함수에 관한 정리는 특수한 경우에 이 가정이 충족됨을 증명하는 데에만 필요하게 된다.}. 여기서도 다시 $t \geqq 1$이다. 표수가 0이므로 모든 $\partial f_i/\partial x_k$가 0이 되지는 않기 때문이다.

동시에 이 조건은 함수행렬의 랭크가 정확히 $t$인, 정기저의 함수 $t$개로 이루어진 모든 계에 대해서도 따라온다. 실제로 그러한 함수들은 기약계를 이루고, 따라서 나머지 함수들은 그 계에 대수적으로 종속되기 때문이다.

\textbf{3.} 이제 $\mathfrak{o}$를 부정원 $u_1,\ldots,u_r$의 정수 계수 다항식영역이라 하자. 그러면 대응 $u_i \to f_i(x)$가 곧바로 보여 주듯이 $\mathfrak{I}$은 $\mathfrak{o}$의 환준동형상이 된다. 따라서 $\mathfrak{I}$은 $\mathfrak{o}/\mathfrak{a}$와 환동형이 되며, 여기서 $\mathfrak{I}$이 영인수가 없는 환이므로 $\mathfrak{a}$는 소아이디얼이다. $\mathfrak{a}$는 $G(f)$가 $x$에 관하여 항등적으로 0이 되는 모든 다항식 $G(u)$로 이루어진다.

서론에서 이미 언급했듯이, 문제는 다음 정리이다.

\emph{정리}: \emph{2의 추가 가정 아래, $\mathfrak{o}_p$, $\mathfrak{a}_p$, $\mathfrak{I}_p$를 $\mathfrak{o}$, $\mathfrak{a}$, $\mathfrak{I}$에서 정수 계수들을 $p$를 법으로 하는 그 잉여류로 바꾸어 얻는 영역들이라 하자. 그러면 많아야 유한개의 소수---$\mathfrak{I}_p$가 정의되도록, $f_i(x)$의 분모에 나타나는 소수들이 여기에 속한다---를 제외하면, 이때에도 $\mathfrak{o}_p$에서 $\mathfrak{I}_p$로 가는 준동형은 $\mathfrak{a}_p$에 의하여 매개된다. 따라서 $\mathfrak{I}_p$는 $\mathfrak{o}_p/\mathfrak{a}_p$와, 그러므로 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$와 환동형이 된다.}

이 정리로부터 $\mathfrak{M}(\mathfrak{I})$의 분모 $a$에 유한개의 소수만 나타난다는 사실이 다음을 통하여 나온다.

\emph{따름정리}: \emph{$p$를 $\mathfrak{I}_p$가 $\mathfrak{o}_p/\mathfrak{a}_p$와 동형이 되도록 택하면, $p \cdot g(x)$가 $\mathfrak{I}$에 속하고 $g(x)$가 $\mathfrak{Z}$에 속할 때 언제나 $g(x)$는 $\mathfrak{I}$에 속한다. 달리 말하면, $\mathfrak{I}$은 유한개의 예외소수와 다른 모든 소수에 관하여 $\mathfrak{Z}$ 안에서 극대이다.}

$\mathfrak{o}_p/\mathfrak{a}_p$는 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$와 동형이 된다. 실제로 정의에 따라 $\mathfrak{o}_p$는 잉여류환 $\mathfrak{o}/p\mathfrak{o}$와 같고, 마찬가지로 $\mathfrak{a}_p$는 $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$와 같다. 따라서---제1동형정리에 의하여---$\mathfrak{o}_p/\mathfrak{a}_p$가, 그러므로 가정에 따라 $\mathfrak{I}_p$도 $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$와 동형이 된다. 그런데 이는 다음을 뜻한다.\par
$\mathfrak{Z}$에서 $H(f_i(x))\equiv0\ (p)$이면 $\mathfrak{o}$에서 $H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$이다.

이를 다음과 같이 바꿔 쓸 수 있다.\par $H(f_i(x)) = pg(x)$ [$H(f_i(x))$는 $\mathfrak{I}$에 속하고, $g(x)$는 $\mathfrak{Z}$에 속한다]에서 $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$이, 따라서 또한 $H(f_i(x)) = pF(f_i(x))$가, 그러므로 $g(x) = F(f_i(x))$가 따라온다. 곧 $g(x)$는 $\mathfrak{I}$에 속한다.

이를 유한번 되풀이하면 다음을 얻는다. \emph{$a$가 어느 예외소수로도 나누어지지 않으면, $a \cdot g(x)$가 $\mathfrak{I}$에 속하고 $g(x)$가 $\mathfrak{Z}$에 속할 때 언제나 $g(x)$가 $\mathfrak{I}$에 속함이 따라온다. 이로써 따름정리가 증명되었다.}

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~3. 정리의 증명.}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} \emph{보조정리}: \emph{$\mathfrak{I}$과 $\mathfrak{o}$ 사이의 준동형을 매개하는 소아이디얼 $\mathfrak{a}$}(§~2, 3)\emph{는 절대소아이디얼이다.}

$\mathfrak{o}^*$를, 임의의 대수적 수---분수인 것도 포함하여---를 계수로 하는 $u_1,\ldots,u_r$의 다항식영역이라 하고, $\mathfrak{a}^*$를 $\mathfrak{o}^*$에서 $\mathfrak{a}$가 생성하는 아이디얼이라 하자. 따라서 $\mathfrak{a}^*$는 모든 선형결합 $a_1 G_1(u) + \cdots + a_s G_s(u)$로 이루어지는데, 여기서 $a_i$는 임의의 대수적 수이고 $G_i(u)$는 $\mathfrak{a}$의 다항식이다. \emph{증명할} 것은 $\mathfrak{a}^*$가 \emph{소아이디얼}이라는 것이다. 이는 $\mathfrak{o}^*$에서 $\mathfrak{I}^*$로 가는 준동형이 $\mathfrak{a}^*$에 의하여 매개됨을 보이면 증명된다---여기서 $\mathfrak{I}^*$는 임의의 \NFolio{35}{69}대수적 수를 계수로 하는 $f_i(x)$의 모든 다항식으로 이루어진 정역을 뜻한다---. 곧 $H(f_i(x))$가 0이 되면 ($\mathfrak{o}^*$에 속하는 $H(u)$에 대하여) $H(u)$가 $\mathfrak{a}^*$에 속함을 보이면 된다.

$\omega_1,\ldots,\omega_s$를 $H(u)$의 유한개의 계수가 생성하는 유한 수체의 선형독립 기저라 하자. 그러면 \[
a \cdot H(u) = \omega_1 H_1(u) + \cdots + \omega_s H_s(u),
\] 이 되며, 여기서 $H_1(u),\ldots,H_s(u)$는 $\mathfrak{o}$에 속하고 $a \neq 0$은 유리정수이다. 따라서 $H(f) = 0$에서 $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$이, 그러므로 $H_1(f) = 0,\ldots, H_s(f) = 0$이 따라온다. 그래서 $H_1(u),\ldots,H_s(u)$는 $\mathfrak{a}$에 속하고, 따라서 $H(u)$는 $\mathfrak{a}^*$에 속한다.

\textbf{2.} 이제 이 정리의 \emph{증명}은 다음 형태로 할 수 있다.

\emph{$p$를,}
\begin{itemize}
\item[I.] \emph{$\mathfrak{I}_p$가 정의되고,}
\item[II.] $\mathfrak{a}_p$가 \emph{소아이디얼로}(\emph{더구나 절대소아이디얼로}) \emph{남으며,}
\item[III.] \emph{$\mathfrak{I}_p$의 초월 차수가 $\mathfrak{I}$의 초월 차수에 비하여 낮아지지 않도록 택하면,}
\end{itemize}
\emph{$\mathfrak{o}_p$에서 $\mathfrak{I}_p$로 가는 준동형은 $\mathfrak{a}_p$에 의하여 매개된다. 이 조건들은 많아야 유한개의 예외소수를 제외하면 모든 소수에 대하여 충족된다.}

\smallskip 조건 I, II, III에 관하여 예외소수가 \emph{유한개}뿐이라는 것은 앞에서 말한 것으로부터 곧바로 따라온다. I은 분명하다. 예외소수는 $f_i(x)$의 분모를 나누는 유한개의 소수뿐이다. II는, 보조정리에 따라 $\mathfrak{a}$가 절대소아이디얼이고 따라서 이 성질이 많아야 유한개를 제외한 모든 소수를 법으로 하여 유지된다는 데에서 나온다(주 \srcfnmark{6)} 참조). 끝으로 III은 §~1, 2의 따름정리에서 보였다. $f_1(x),\ldots,f_t(x)$의 함수행렬이 §~2, 2에 따라 정확히 랭크 $t$를 갖기 때문이다.

이제 $p$를 이 예외소수들과 다르게 택하자. $\mathfrak{o}_p$에서 $\mathfrak{I}_p$로 가는 준동형은 한 아이디얼 $\mathfrak{c}_p$에 의하여 매개되는데, 이것은---$\mathfrak{I}_p$도 영인수가 없는 환이므로---소아이디얼이고, 그 초월 차수는 $\mathfrak{I}_p$의 초월 차수로 주어지며 따라서 적어도 $t$이다. 실제로 $\mathfrak{I}_p$가 $\mathfrak{o}_p/\mathfrak{c}_p$와 동형이므로 $\mathfrak{c}_p$의 잉여류체는 $\mathfrak{I}_p$의 분수체와 동형이 된다.

$\mathfrak{a}_p$도 소아이디얼이고 $\mathfrak{c}_p$의 배수(부분아이디얼)이므로, $\mathfrak{a}_p$와 $\mathfrak{c}_p$는 그 초월 차수가 일치할 때 그리고 그때에만 일치한다\srcfn{10)}{예컨대 B.~L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), 183--208쪽, §~3 참조.}. $\mathfrak{c}_p$의 배수인 $\mathfrak{a}_p$의 초월 차수도 마찬가지로 적어도 $t$와 같으며, 더구나 $u_1,\ldots,u_t$의 $\mathfrak{a}_p$를 법으로 하는 류들이 기약계를 이룬다. 이 초월 차수가 정확히 $t$와 같아짐을 보여야 하며, 그러면 모든 것이 증명된다.

여기서 거듭제곱급수나 그 몫의 경우에는 $\mathfrak{I}$의 분수체 $\mathfrak{Q}$의 구조에 관한 \emph{추가 가정}을 사용한다(§~2, 2). 그에 따르면 소아이디얼 $\mathfrak{a}$는 어느 경우에나 초월 차수가 $t$였다. 더구나 번호는 $u_1,\ldots,u_t$의 $\mathfrak{a}$를 법으로 하는 류들이 기약계를 이루고 $u_{t+1},\ldots,u_r$의 류들이 그 계에 대수적으로 종속되도록 택했다. 따라서 $\mathfrak{a}$에는 정수 계수이고 원시적인 다항식 \[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\] 이 들어 있었고, 이들은 $\mathfrak{a}_p$의 다항식 \[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\] 으로 넘어가는데, 원시성 때문에 0이 되지 않는다. 그런데 여기서 $G^*_\lambda$에는 \NFolio{35}{70}각각 $u_{t+\lambda}$가 실제로 나타나야 한다. 그렇지 않으면 $p$의 선택에 어긋나게 $u_1,\ldots,u_t$의 $\mathfrak{a}_p$를 법으로 하는 류들 사이에 대수적 종속관계가 있게 되기 때문이다. 이로써 $\mathfrak{a}_p$\emph{의 초월 차수가 $t$임이 증명되었다}. 따라서 이것은 $\mathfrak{c}_p$와 같고 \emph{준동형을 매개하며}, 이로써 모든 것이 증명되었다.

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textbf{§~4. 대수적 정수인 계수로의 확장.}\end{center}\nopagebreak[4]

\smallskip

서론 끝에서 이미 말했듯이, 유리정수 대신 한 (유한) 대수적 수체 $\mathbf{K}$의 정수를, 소수 $p$ 대신 이 수체의 소아이디얼 $\mathfrak{p}$를 기초로 삼아도 모든 고찰은 조금만 고치면 그대로 성립한다. 이때 §~1은 완전히 그대로 유지되고, §~2에서 정리의 정식화에 이르는 고찰도 마찬가지이다. 증명(§~3, 2)과 §~2, 3의 따름정리에는 몇 가지 보충이 필요하다.

\textbf{1.} §~3, 2에서는 예외소아이디얼에 다항식 $G_1(u),\ldots,G_{r-t}(u)$을 나누는 유한개의 소아이디얼을 더 추가해야 한다(§~3, 2, (1)). 이제는 이 다항식들을 원시적이라고 가정할 수 없기 때문이다. 그러면 다항식 $G^*_1(u),\ldots,G^*_{r-t}(u)$이 0이 되지 않음(§~3, 2, (2))이 보장된다. 이는 조건 III을 강화한 것이다. 절대기약성에 관한 정리는 바뀌지 않으므로 조건 II는 그대로 유지되고, 물론 I도 그대로 유지된다.

\textbf{2.} \emph{최종 결과}를 나타내는 §~2, 3의 \emph{따름정리}는 그곳의 마지막 서술에 맞추어 다음과 같이 정식화해야 한다.

\emph{$\mathbf{K}$의 정수 $\alpha$가 유한개의 예외소아이디얼 가운데 어느 것으로도 나누어지지 않으면, $\alpha \cdot g(x)$가 $\mathfrak{I}$에 속하고 $g(x)$가 $\mathfrak{Z}$에 속할 때 언제나 $g(x)$가 $\mathfrak{I}$에 속함이 따라온다. $\mathbf{K}$의 정수 $\lambda_1,\ldots,\lambda_s$를, 각각 하나의 예외소아이디얼로는 나누어지지만 그 제곱으로도 나머지 예외소아이디얼로도 나누어지지 않도록 택하면, 분모 $\alpha$로는 이 $\lambda$들의 거듭제곱곱으로 충분하다.}

\smallskip
$(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$을 $\alpha$의 소아이디얼분해라 하고 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$가 예외소아이디얼들과 \emph{다르다고} 하자. 따라서 각 $\mathfrak{p}_i$에 대하여 $\mathfrak{I}_p$는 $\mathfrak{o}_p/\mathfrak{a}_p$와 동형이다. $\mathbf{K}$의 모든 정수로 이루어진 환에서 $(\alpha)$에 의하여 정의되는 분수환 $\mathfrak{R}$로 넘어가자. 이는 $(\alpha)$와 서로소인, 곧 소아이디얼 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ 가운데 어느 것으로도 나누어지지 않는 모든 정수를, 그리고 그러한 정수만을 분모로 첨가하여 이루어진다. $\mathfrak{R}$에서 소아이디얼 $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$는 소아이디얼로 남지만 주아이디얼이 되고, 나머지는 모두 단위아이디얼과 같아진다. $(\alpha)$의 분해는 그대로이다\srcfn{11)}{예컨대 H.~Grell, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), 524--558쪽, §~2, 1 참조.}. 따라서 계수영역으로서 $\mathfrak{R}$로 넘어갈 때 따름정리와 그 증명은 정확히 §~2, 3의 형태로 그대로 성립한다. 그런데 이는 다음을 뜻한다. $\alpha \cdot g(x)$가 $\mathfrak{I}$에 속하면 $g(x) = F(f_i(x))$가 따라오며, 여기서 다항식 $F(u)$의 계수는 $\mathfrak{R}$에 속한다. $\delta$가 이 계수들의 공통분모라면---따라서 $\delta$는 $\alpha$와 서로소이다---, 이를 다음과 같이 쓸 수도 있다. $\mathfrak{I}$에 속하는 $\alpha \cdot g(x)$에 대하여, $\alpha$와 서로소인 $\delta$로써 $\delta \cdot g(x)$가 $\mathfrak{I}$에 속한다. 따라서 $(\delta, \alpha)$는 단위아이디얼과 같아지고, 이로써 $\mathfrak{I}$에 속하는 $\alpha \cdot g(x)$에 대하여 $g(x)$가 $\mathfrak{I}$에 속함이 따라온다. 이로써 위 최종 추론의 첫째 주장이 증명되었다.

둘째 \NFolio{35}{71}주장을 증명하기 위하여, $\mathfrak{R}^*$를 유한개의 예외소아이디얼에 의하여 정의되는 $\mathbf{K}$ 안의 분수환이라 하고, $\lambda_1,\ldots,\lambda_s$를 $\mathfrak{R}^*$에서의 이 소아이디얼들의 기저원소라 하자. 이들은 정수라고 가정해도 된다. $\mathfrak{R}^*$에서 $\alpha$는 $\mathfrak{R}^*$의 단위원을 제외하면 $\lambda$들의 거듭제곱곱이 된다. 따라서 정수로 되돌아가면 $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}$ 가 나오는데, 여기서 $\gamma$와 $\beta$는 어느 예외소아이디얼로도 나누어지지 않는다. 그러므로 $\mathfrak{I}$에 속하는 $\alpha \cdot g(x)$에 대하여 $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$가, 따라서 따름정리의 첫째 주장에 의하여 $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$도 $\mathfrak{I}$에 속함이 따라온다.

\SummaryStart\leavevmode\NFolio{35}{72}
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup

\begin{center}
{\Large\bfseries 정수 계수 함수의 극대영역에 관하여.}\par
\vspace{0.7em}
{\bfseries Emmy Noether} (괴팅겐).\par
\vspace{0.5em}
\emph{(요약.)}
\end{center}

“영인수”가 없는 모든 환(정역) $\mathfrak{I}$은 같은 유형의 어떤 극대영역 $\mathfrak{M}(\mathfrak{I})$을 결정한다. 이는 $a\cdot g(x)$가 $\mathfrak{I}$에 속하게 하는 $a\ne0$가 적어도 하나 존재하는 모든 함수 $g(x)$로 이루어진다.

이 논문에서는 영역 $\mathfrak{I}$이 유한하다는 가정 아래 이 극대영역 $\mathfrak{M}(\mathfrak{I})$의 “분모” $a$에 관한 문제를 연구한다. 논문에서는 이 $a$들을 언제나 그 안에 (전체를 통틀어) 유한개의 소수만 인수로 들어가도록 택할 수 있음을 증명한다. 이때 $g(x)$가 거듭제곱급수 또는 그러한 급수의 몫인 경우에는, 영역 $\mathfrak{I}$을 정하는 함수 $f_1(x),\ldots,f_r(x)$들이 서로 대수적 관계로만 연결될 수 있다고 가정한다.

증명은 문제를 일반 아이디얼론의 몇 가지 문제로 환원하는 데에 바탕을 둔다. 이 환원은 분모 $a$에 인수 $p$가 나타나는 것을 함수 $f_i$들 사이의 $p$를 법으로 하는 관계로 봄으로써 이루어진다.

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{아이디얼의 미분과 디퍼런트}\NFolio{36}{17}

\section*{36. 아이디얼의 미분과 디퍼런트}

\begin{center}
\emph{J.~Ber. d. DMV 39 (1930), 17쪽}
\end{center}

2. E.~Noether (괴팅겐): \emph{아이디얼의 미분과 디퍼런트}

대수적 수체의 \protect\Example{9}디퍼런트가 그것을 정의하는 \emph{아이디얼}의 \emph{미분몫}으로 어떻게 파악될 수 있는지를 보인다. 이 정의가 통상적인 정의와 일치함은, 그 자체로 흥미로운 구조정리들에서 따라온다. 이 정리들은 유사한 의미에서 Lagrange 보간공식의 일반화를 뜻한다.

상세한 서술은 Math. Ann.에 실릴 예정이다.

\clearpage\pagestyle{guide}
\clearpage\Drop{\Here-glossary}{1}{독한 용어 대조표}
\Banner{한국어}{독한 용어 대조표}
\noindent{\small 각 항목은 독일어 용어, 이 번역에서 쓴 말, 그리고 두 본문에서 용례가 있는 쪽을 보인다. 마지막 칸은 대한수학회 수학용어집에서 그 말이 실린 항목을 영어 표제어로 가리킨다. 용어집의 말이 다르면 괄호 안에 적었다. 줄표는 출처를 찾지 못했다는 뜻이며, 그때의 번역어는 우리의 제안이다. 낱말의 꼴은 인용한 곳을 따른다.\par}\medskip
\GloHead{독일어}{한국어}{DE}{KO}{저작과 쪽}
\GloRow{1}{absolut irreduzibel}{절대기약}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=absolutely+irreducible}{absolutely irreducible}}
\GloRow{2}{absolut vollständiges System}{절대 완전계}{---}
\GloRow{3}{algebraisch unabhängigen}{대수적으로 독립}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=algebraically+independent}{algebraically independent} (대수적 독립인)}
\GloRow{4}{algebraischen Funktionen}{대수함수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=algebraic+function}{algebraic function}}
\GloRow{5}{binärer Formen}{이원형식}{---}
\GloRow{6}{Charakteristik}{표수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=characteristic}{characteristic}}
\GloRow{7}{charakteristischen Funktion}{특성함수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=characteristic+function}{characteristic function}}
\GloRow{8}{Darstellungstheorie}{표현론}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=representation}{representation}}
\GloRow{9}{Differente}{디퍼런트}{---}
\GloRow{10}{Differentialausdrücke}{미분식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=divergence+differential+expression}{divergence differential expression}}
\GloRow{11}{Differentialinvarianten}{미분불변식}{---}
\GloRow{12}{Diskriminante}{판별식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=discriminant}{discriminant}}
\GloRow{13}{Divergenzrelationen}{발산관계}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=divergence}{divergence}}
\GloRow{14}{Doppelkettensatz}{이중사슬조건}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=chain+condition}{chain condition}}
\GloRow{15}{Einheitselement}{단위원}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=unit+element}{unit element}}
\GloRow{16}{Einheitsideal}{단위아이디얼}{---}
\GloRow{17}{Elementarteiler}{기본인자}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=elementary+divisor}{elementary divisor}}
\GloRow{18}{Eliminationstheorie}{소거론}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=elimination}{elimination}}
\GloRow{19}{Endlichkeitssatz}{유한성 정리}{---}
\GloRow{20}{Entwicklung nach Polaren}{편극에 따른 전개}{---}
\GloRow{21}{Erhaltungssätze}{보존법칙}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=conservation+law}{conservation law}}
\GloRow{22}{Erzeugendensystem}{생성계}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=generating+set}{generating set} (생성집합)}
\GloRow{23}{Faltungsprozeß}{축약 과정}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=contraction}{contraction}}
\GloRow{24}{Form}{형식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=symmetric+form}{symmetric form}}
\GloRow{25}{Formale Variationsrechnung}{형식적 변분법}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=calculus+of+variation}{calculus of variation}}
\GloRow{26}{Formenreihe}{형식열}{---}
\GloRow{27}{Formensystem}{형식계}{---}
\GloRow{28}{Funktionenkörpers}{함수체}{---}
\GloRow{29}{Galoisschen Resolvente}{Galois 분해식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=resolvent+family}{resolvent family} (분해식족)}
\GloRow{30}{ganz abgeschlossen}{정수적으로 닫힌}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=integrally+closed}{integrally closed}}
\GloRow{31}{ganz in bezug auf}{\ldots{}에 대하여 정수적}{---}
\GloRow{32}{ganze rationale Darstellung}{다항식 표현}{---}
\GloRow{33}{ganze rationale Funktionen}{다항함수}{---}
\GloRow{34}{ganzen algebraischen Zahlen}{대수적 정수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=algebraic+integer}{algebraic integer}}
\GloRow{35}{ganzen rationalen (absoluten) Invariante}{다항 (절대)불변식}{---}
\GloRow{36}{Grad}{차수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=degree}{degree}}
\GloRow{37}{Gruppen mit Operatoren}{연산자를 가진 군}{---}
\GloRow{38}{Gruppencharaktere}{군 지표}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=character}{character}}
\GloRow{39}{Gruppenrings}{군환}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=group+ring}{group ring}}
\GloRow{40}{größten gemeinsamen Teiler}{최대공약수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=greatest+common+divisor}{greatest common divisor}}
\GloRow{41}{Hauptideal}{주아이디얼}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=principal+ideal}{principal ideal}}
\GloRow{42}{Hauptordnung}{주오더}{---}
\GloRow{43}{Hilbertschen Irreduzibilitätssatz}{Hilbert의 기약성 정리}{---}
\GloRow{44}{hyperkomplexen Systemen}{초복소수계}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=hypercomplex+system}{hypercomplex system} (다원체계)}
\GloRow{45}{Idealbasis}{아이디얼 기저}{---}
\GloRow{46}{infinitesimale Transformation}{무한소변환}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=infinitesimal+transformation}{infinitesimal transformation}}
\GloRow{47}{Integritätsbasis}{정기저}{---}
\GloRow{48}{endliche Integritätsbasis}{유한 정기저}{---}
\GloRow{49}{Integritätsbereich}{정역}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=integral+domain}{integral domain}}
\GloRow{50}{endliche Integritätsbereiche}{유한 정역}{---}
\GloRow{51}{Invarianten}{불변식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=invariant}{invariant}}
\GloRow{52}{Invariantenkörper}{불변체}{---}
\GloRow{53}{irreduzible}{기약}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=irreducible}{irreducible}}
\GloRow{54}{irreduzibles Ideal}{기약아이디얼}{---}
\GloRow{55}{isomorphe Abbildung}{동형사상}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=isomorphism}{isomorphism}}
\GloRow{56}{kleinste gemeinsame Vielfache}{최소공배수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=least+common+multiple}{least common multiple}}
\GloRow{57}{Kompositionsreihe}{합성열}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=composition+series}{composition series}}
\GloRow{58}{kontinuierliche Gruppe}{연속군}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=continuous+group}{continuous group}}
\GloRow{59}{kontragredient}{반변}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=contravariant}{contravariant}}
\GloRow{60}{Kontravarianten}{반공변식}{---}
\GloRow{61}{Kovarianten}{공변식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=covariant}{covariant}}
\GloRow{62}{Körper}{체}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=field}{field}}
\GloRow{63}{Körper}{체 (나눗셈환)}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=division+ring}{division ring}}
\GloRow{64}{Lagrangeschen Ausdrücke}{Lagrange 식}{---}
\GloRow{65}{Modul}{법}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=modulus}{modulus}}
\GloRow{66}{Modul}{가군}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=module}{module}}
\GloRow{67}{Modulbasis}{가군 기저}{---}
\GloRow{68}{Norm}{노름}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=norm}{norm}}
\GloRow{69}{Nullideal}{영아이디얼}{---}
\GloRow{70}{Nullteiler}{영인자}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=zero+divisor}{zero divisor}}
\GloRow{71}{Ordnung}{계수차수}{---}
\GloRow{72}{Ordnung}{오더}{---}
\GloRow{73}{Ordnung der Gruppe}{군의 위수}{---}
\GloRow{74}{Polaren}{편극}{---}
\GloRow{75}{Polarisation}{편극}{---}
\GloRow{76}{Polynomideale}{다항식 아이디얼}{---}
\GloRow{77}{Primideale}{소아이디얼}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=prime+ideal}{prime ideal}}
\GloRow{78}{Primäre Ideale}{으뜸아이디얼}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=primary+ideal}{primary ideal}}
\GloRow{79}{primären Komponenten}{으뜸성분}{---}
\GloRow{80}{Primärideal}{으뜸아이디얼}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=primary+ideal}{primary ideal}}
\GloRow{81}{Primärideale}{으뜸아이디얼}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=primary+ideal}{primary ideal}}
\GloRow{82}{Quotientenkörper}{분수체}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=quotient+field}{quotient field} (몫체)}
\GloRow{83}{Quotientenring}{분수환}{---}
\GloRow{84}{Rationalbasis}{유리기저}{---}
\GloRow{85}{rationalen Funktionenkörpern}{유리함수체}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=rational+function}{rational function}}
\GloRow{86}{Reduzent}{환원자}{---}
\GloRow{87}{reduzible Formenreihe}{환원 가능한 형식열}{---}
\GloRow{88}{relativ vollständiges System}{상대 완전계}{---}
\GloRow{89}{Restklassenkörper}{잉여류체}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=residue+class+field}{residue class field}}
\GloRow{90}{Restklassenring}{잉여류환}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=residue+class+ring}{residue class ring}}
\GloRow{91}{Resultanten}{종결식}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=resultant}{resultant}}
\GloRow{92}{Riemannschen Fläche}{Riemann 곡면}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=Riemann+surface}{Riemann surface} (리만 곡면)}
\GloRow{93}{Satz von der endlichen Kette}{유한사슬 정리}{---}
\GloRow{94}{simultane System zweier quadratischen Formen}{두 이차형식의 연립계}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=quadratic+form}{quadratic form}}
\GloRow{95}{Spur}{대각합}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=trace}{trace}}
\GloRow{96}{symbolischen Faltungsprozeß}{기호적 축약 과정}{---}
\GloRow{97}{symbolischen Methode}{기호적 방법}{---}
\GloRow{98}{symmetrischen Funktionen}{대칭함수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=symmetric+function}{symmetric function}}
\GloRow{99}{Teiler}{약수}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=divisor}{divisor}}
\GloRow{100}{Teilerkette}{약수사슬}{---}
\GloRow{101}{Teilerkettensatz}{약수사슬조건}{---}
\GloRow{102}{ternären biquadratischen Form}{삼원 4차 형식}{---}
\GloRow{103}{Transzendenzgrad}{초월 차수}{---}
\GloRow{104}{Überschiebung}{전이연산}{---}
\GloRow{105}{Unbestimmten}{부정원}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=indeterminate}{indeterminate}}
\GloRow{106}{unzerlegbare}{분해 불가능}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=indecomposable}{indecomposable}}
\GloRow{107}{Variationsprobleme}{변분문제}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=variational+problem}{variational problem}}
\GloRow{108}{Variationsrechnung}{변분법}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=calculus+of+variation}{calculus of variation}}
\GloRow{109}{Vielfachenkette}{배수사슬}{---}
\GloRow{110}{vollkommenem}{완전}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=perfect+field}{perfect field}}
\GloRow{111}{Zahlkörpers}{수체}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=number+field}{number field}}
\GloRow{112}{Zwischenkörper}{중간체}{\GloRef{ko-kms}{대한수학회}, \href{https://www.kms.or.kr/mathdict/list.html?key=ename\&keyword=intermediate+field}{intermediate field}}
\Subhead{대조표에 인용한 저작}
\GloWork{ko-kms}{대한수학회, 수학용어 (온라인 용어집)}{https://www.kms.or.kr/mathdict/list.html}
\clearpage\Drop{\Here-symbols}{1}{각 논문의 기호}
\Banner{한국어}{각 논문의 기호}
\noindent{\small 기호의 뜻은 각 논문에서 정한 바를 따른다. 쪽 번호를 누르면 해당하는 곳이 열린다.\par}
\GloSym{2}{23}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Ordnung}, \textit{Grad}}}{Maisano에 관한 주에서 \emph{계수차수}(Ordnung)는 계수에 관한 차수를, \emph{변수차수}(Grad)는 변수에 관한 차수를 센다. 다른 저자들은 두 이름을 거꾸로 쓴다.}{논문}
\GloSym{2}{25}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f=a_x^4\)}}{기호의 네제곱은 삼항 사차형식을 나타낸다. 기호 목록에서 \(a,b,c\)는 기호 계산의 문자이다. 괄호 \((abc)\)는 행렬식을 나타낸다. 두 표는 형식을 \(x\)와 \(u\)에 관한 차수에 따라 배열한다.}{논문}
\GloSym{6}{183}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \textit{Integritätsbasis}}}{정의 VI에서 정기저란, 영역의 모든 다항식이 \(\Omega\)의 계수를 갖는 그 다항식들의 다항식이 되는 유한개의 다항식을 말한다. 논문 15에 나오는 가군의 정수 계수 기저는 다른 구실을 한다.}{논문}
\GloSym{9}{103}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G\)}}{여기서 독일 문자는 수의 영역을 나타낸다. 첫머리의 조건 I–IV는 닫혀 있음, 몫에 의한 표현, 그리고 영역이 어떤 유리수나 대수적 수를 포함하는지를 말한다.}{논문}
\GloSym{13}{237}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\psi_i,\ \delta u_i,\ \mathrm{Div}\,A\)}}{\(\psi_i\)는 Lagrange 식이고 \(\delta u_i\)는 변분이다. 발산은 \(\partial A_i/\partial x_i\)를 독립변수에 걸쳐 더한 것이다. (3)에서는(\F{13}{238}) \(\delta f\)를 포함하는 변에 양의 부호로 나타난다.}{논문}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(f\equiv0(\mathfrak M),\quad\mathfrak N\equiv0(\mathfrak M)\)}}{첫째 합동식은 \(f\)가 아이디얼 \(\mathfrak M\)에 속함을 말한다. 둘째 합동식에서는 \(\mathfrak M\)이 \(\mathfrak N\)을 나눈다. 오늘날의 포함 기호로는 \(\mathfrak N\subseteq\mathfrak M\)이다. 순서가 중요하다.}{논문}
\GloSym{19}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak D=(\mathfrak A,\mathfrak B)\)}}{같은 나눗셈 약속에 따라 최대공약수는 \(a\in\mathfrak A\), \(b\in\mathfrak B\)인 합 \(a+b\) 전체로 이루어진다. 오늘날 보통 \(\mathfrak A+\mathfrak B\)로 쓰는 아이디얼이다.}{논문}
\GloSym{30}{30}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak R,\ e\)}}{고정된 부분환 \(\mathfrak R\)은 단위원 \(e\)를 포함한다. §\,1에서 가군, 오더, 정수적 종속은 이 환에 관하여 이해한다. 여기서 \emph{Ordnung}은 정수론의 뜻이다.}{논문}
\GloSym{31}{92}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\gamma\alpha_i=\sum_j c_{ji}\alpha_j\)}}{\(C\)의 \(i\)째 열은 \(i\)째 기저원소와의 곱의 계수를 준다. Noether는 기저를 행으로 늘어놓는다. \(P\)에 의한 기저변환은 \(P^{-1}CP\)를 준다(\F{31}{93}).}{논문}
\GloSym{33}{71}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak G,\ P,\ a\mapsto A\)}}{여기서 \(\mathfrak G\)는 군을, \(P\)는 계수체를 나타낸다. 표현은 \(ab\)를 \(AB\)로 보낸다. \F{33}{72}에서 \(\mathfrak H\)로 읽은 문자는 연산자를 가진 군을 나타낸다.}{논문}
\GloSym{35}{65}{{\normalfont\fontencoding{T1}\fontfamily{lmr}\selectfont \(\mathfrak I,\ \mathfrak M(\mathfrak I)\)}}{영이 아닌 어떤 정수 \(a\)에 대하여 \(a\cdot g(x)\)가 \(\mathfrak I\)에 속하면 함수 \(g(x)\)는 극대영역에 속한다. 문제는 이 분모에 있다. 논문 6(\F{6}{183})에서와 같이 정역에 대해 쓰는 \emph{유한}이라는 말은 유한개의 함수로 생성됨을 뜻한다. 원소 자체는 무한히 많을 수 있다.}{논문}
\Subhead{‘기저’라는 말의 세 가지 쓰임}
\noindent{\small \Gl{84}{유리기저}에서는 유리식에 의한 표현을 허용한다. \Gl{47}{정기저}에서는 다항식에 의한 표현을 허용한다. \Gl{67}{가군 기저}에서는 지정된 환의 원소를 계수로 하는 선형 표현을 쓴다. 어느 경우에나 계수영역과 생성원에 대한 조건은 각 논문에 적혀 있다.\par}

\clearpage\endgroup
\renewcommand{\Here}{en}\renewcommand{\Other}{de}\renewcommand{\HereName}{English}\csname L@en@words\endcsname
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. The reference below the terms links to a \Go{sources}{work in English} that illustrates the usage or explains the corresponding concept. Inflections follow the passages cited.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[7]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{5pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent Paper~#4\enspace\textcolor{Hairline}{/}\enspace\Go{ref-#5}{[#5] #6}, #7\strut\par\endgroup
\vskip 5pt\Rule\end{minipage}\par\penalty0}

\vfill
\TermRow{1}{absolut irreduzibel}{absolutely irreducible}{20}{18}{Kaltofen}{Abstract and \S\,1, pp.~1–3 of author's copy}
\vfill
\TermRow{2}{absolut vollständiges System}{absolutely complete system}{2}{1}{Glenn}{\S\,5.1.1, p.~109}
\vfill
\TermRow{3}{algebraisch unabhängigen}{algebraically independent}{6}{6}{Milne}{Lemma 9.11, p.~116}
\vfill
\TermRow{4}{algebraischen Funktionen}{algebraic functions}{14}{10}{Stichtenoth}{Definition 1.1.1 and Example 1.1.3, p.~1}
\vfill
\TermRow{5}{binärer Formen}{Binary Forms}{15}{1}{Glenn}{\S\,2.1, p.~29}
\vfill
\TermRow{6}{Charakteristik}{characteristic}{31}{6}{Milne}{Ch. 1, pp.~8–10 (characteristic exponent)}
\vfill
\TermRow{7}{charakteristischen Funktion}{characteristic function}{27}{19}{Maclagan}{\S\,7, Definition 7.2 (Hilbert function for a graded algebra)}
\vfill
\TermRow{8}{Darstellungstheorie}{representation theory}{33}{13}{Etingof et al.}{\S\,1.3, pp.~7–8}
\vfill
\TermRow{9}{Differente}{different}{36}{11}{Conrad}{\S\,1, p.~1 and \S\,4}
\vfill
\TermRow{10}{Differentialausdrücke}{differential expressions}{12}{5}{Noether, trans. Tavel}{abstract and \S\,1, equation (3)}
\vfill
\TermRow{11}{Differentialinvarianten}{Differential Invariants}{23}{8}{Olver}{\S\,1, p.~1}
\vfill
\TermRow{12}{Diskriminante}{discriminant}{31}{11}{Conrad}{\S\,1, p.~1}
\vfill
\TermRow{13}{Divergenzrelationen}{divergence relations}{13}{5}{Noether, trans. Tavel}{\S\,2, equations (12)–(13)}
\vfill
\TermRow{14}{Doppelkettensatz}{double chain condition}{26}{15}{Stacks Project}{\S\,10.53, Lemma 10.53.6 (both chain conditions, Noether imposes the descending condition in nonzero quotients)}
\clearpage\TermHeading
\vfill
\TermRow{15}{Einheitselement}{identity element}{26}{7}{Milne}{Ch. 1, basic definitions, p.~14}
\vfill
\TermRow{16}{Einheitsideal}{unit ideal}{19}{20}{Bosch}{\S\,1.1, p.~11, Definition 3}
\vfill
\TermRow{17}{Elementarteiler}{elementary divisors}{19}{4}{Noether, trans. Berlyne}{\S\,12, p.~49}
\vfill
\TermRow{18}{Eliminationstheorie}{elimination theory}{18}{9}{Verschelde}{Lecture 2, Resultants}
\vfill
\TermRow{19}{Endlichkeitssatz}{finiteness theorem}{7}{3}{Noether, trans. McLarty}{p.~1, opening and conclusion of \S\,1}
\vfill
\TermRow{20}{Entwicklung nach Polaren}{expansion according to polars}{16}{1}{Glenn}{\S\,9.2.1, pp.~183–184 (polarization)}
\vfill
\TermRow{21}{Erhaltungssätze}{conservation laws}{13}{5}{Noether, trans. Tavel}{\S\,6, energy relationships}
\vfill
\TermRow{22}{Erzeugendensystem}{system of generators}{35}{7}{Milne}{Ch. 1, pp.~14–15 (algebra generators)}
\vfill
\TermRow{23}{Faltungsprozeß}{folding process}{2}{1}{Glenn}{\S\,5.1.1, p.~108 (convolution)}
\vfill
\TermRow{24}{Form}{form}{1}{1}{Glenn}{\S\,2.1, p.~29 (homogeneous polynomial)}
\vfill
\TermRow{25}{Formale Variationsrechnung}{Formal Calculus of Variations}{21}{5}{Noether, trans. Tavel}{abstract}
\vfill
\TermRow{26}{Formenreihe}{form sequence}{2}{2}{Glenn}{\S\,9, p.~224 (modular form-sequence, explicitly credited to Noether)}
\vfill
\TermRow{27}{Formensystem}{form system}{2}{1}{Glenn}{\S\,5.1.1, pp.~108–109 (complete or fundamental system)}
\vfill
\TermRow{28}{Funktionenkörpers}{function field}{30}{10}{Stichtenoth}{Definition 1.1.1, p.~1}
\vfill
\TermRow{29}{Galoisschen Resolvente}{Galois resolvent}{7}{3}{Noether, trans. McLarty}{p.~1, \S\,1}
\vfill
\TermRow{30}{ganz abgeschlossen}{integrally closed}{30}{7}{Milne}{Definition 2.8, p.~28}
\clearpage\TermHeading
\vfill
\TermRow{31}{ganz in bezug auf}{integral with respect to}{30}{7}{Milne}{Definition 2.5, p.~28 (integrality)}
\vfill
\TermRow{32}{ganze rationale Darstellung}{polynomial representation}{8}{3}{Noether, trans. McLarty}{p.~1, \S\,1 (integral rational presentation)}
\vfill
\TermRow{33}{ganze rationale Funktionen}{integral rational functions}{6}{3}{Noether, trans. McLarty}{p.~1, definition preceding eq. (1)}
\vfill
\TermRow{34}{ganzen algebraischen Zahlen}{algebraic integers}{9}{7}{Milne}{Definition 2.5, p.~28}
\vfill
\TermRow{35}{ganzen rationalen (absoluten) Invariante}{polynomial (absolute) invariant}{7}{3}{Noether, trans. McLarty}{p.~1, definition preceding eq. (1)}
\vfill
\TermRow{36}{Grad}{degree}{2}{1}{Glenn}{\S\,2.2.1 (Glenn's order in variables corresponds to Noether's degree here)}
\vfill
\TermRow{37}{Gruppen mit Operatoren}{groups with operators}{33}{14}{Birkhoff}{Applications to algebra, \S\,4 (groups with operators)}
\vfill
\TermRow{38}{Gruppencharaktere}{Group Characters}{28}{13}{Etingof et al.}{\S\,3.5, Theorem 3.8 (finite group characters)}
\vfill
\TermRow{39}{Gruppenrings}{group ring}{33}{13}{Etingof et al.}{\S\,1.2, example 5 (group algebra)}
\vfill
\TermRow{40}{größten gemeinsamen Teiler}{greatest common divisor}{19}{4}{Noether, trans. Berlyne}{\S\,1, p.~7 (sum of ideals)}
\vfill
\TermRow{41}{Hauptideal}{principal ideal}{30}{20}{Bosch}{\S\,1.1, p.~11 (principal ideals)}
\vfill
\TermRow{42}{Hauptordnung}{principal order}{31}{12}{Rothkegel}{\S\,1, p.~155 (maximal order, ring of integers)}
\vfill
\TermRow{43}{Hilbertschen Irreduzibilitätssatz}{Hilbert's irreducibility theorem}{11}{17}{Serre}{Theorem 3.4.1, p.~25}
\vfill
\TermRow{44}{hyperkomplexen Systemen}{hypercomplex systems}{33}{14}{Birkhoff}{Applications to algebra, \S\,3, exercise 4 (hypercomplex algebra)}
\vfill
\TermRow{45}{Idealbasis}{ideal basis}{19}{4}{Noether, trans. Berlyne}{\S\,1, p.~8}
\vfill
\TermRow{46}{infinitesimale Transformation}{infinitesimal transformation}{13}{5}{Noether, trans. Tavel}{\S\,3, following eq. (17)}
\clearpage\TermHeading
\vfill
\TermRow{47}{Integritätsbasis}{integrity basis}{5}{16}{Desmorat et al.}{Definition 4.1 (polynomial generators in the invariant case)}
\vfill
\TermRow{48}{endliche Integritätsbasis}{finite integrity basis}{29}{16}{Desmorat et al.}{Definition 4.1 (finite generating set)}
\vfill
\TermRow{49}{Integritätsbereich}{integral domain}{29}{21}{Jacobson}{\S\,2.2, Types of Rings}
\vfill
\TermRow{50}{endliche Integritätsbereiche}{finite integral domains}{6}{21}{Jacobson}{\S\,2.2, Types of Rings (see the qualification in the notation guide)}
\vfill
\TermRow{51}{Invarianten}{invariants}{2}{1}{Glenn}{\S\,9.2.4, p.~190}
\vfill
\TermRow{52}{Invariantenkörper}{invariant field}{11}{6}{Milne}{Ch. 3, definition preceding Theorem 3.4 (fixed field)}
\vfill
\TermRow{53}{irreduzible}{irreducible}{33}{13}{Etingof et al.}{Definition 1.12, p.~8}
\vfill
\TermRow{54}{irreduzibles Ideal}{irreducible ideal}{19}{4}{Noether, trans. Berlyne}{\S\,9, p.~38 (the noncommutative discussion)}
\vfill
\TermRow{55}{isomorphe Abbildung}{isomorphic mapping}{10}{20}{Bosch}{\S\,1.1, Definition 2 (isomorphism of rings)}
\vfill
\TermRow{56}{kleinste gemeinsame Vielfache}{least common multiple}{19}{4}{Noether, trans. Berlyne}{\S\,2, opening, p.~9 (intersection of ideals)}
\vfill
\TermRow{57}{Kompositionsreihe}{composition series}{33}{14}{Birkhoff}{Applications to algebra, \S\,4 (groups with operators and Jordan–Hölder theorem)}
\vfill
\TermRow{58}{kontinuierliche Gruppe}{continuous group}{13}{5}{Noether, trans. Tavel}{\S\,1, definition of finite and infinite continuous groups}
\vfill
\TermRow{59}{kontragredient}{contragredient}{3}{1}{Glenn}{\S\,9.1.2, p.~178}
\vfill
\TermRow{60}{Kontravarianten}{contravariants}{2}{1}{Glenn}{\S\,9.2.4, p.~190}
\vfill
\TermRow{61}{Kovarianten}{covariants}{2}{1}{Glenn}{\S\,9.2.4, p.~190}
\vfill
\TermRow{62}{Körper}{field}{6}{6}{Milne}{Definition 1.1, p.~8 (commutative field)}
\clearpage\TermHeading
\vfill
\TermRow{63}{Körper}{division ring}{33}{21}{Jacobson}{\S\,2.2, Types of Rings (in the possibly noncommutative sense)}
\vfill
\TermRow{64}{Lagrangeschen Ausdrücke}{Lagrange expressions}{13}{5}{Noether, trans. Tavel}{\S\,1, between eqs. (2) and (3)}
\vfill
\TermRow{65}{Modul}{modulus}{2}{1}{Glenn}{\S\,5.1.1, pp.~108–109}
\vfill
\TermRow{66}{Modul}{module}{19}{4}{Noether, trans. Berlyne}{\S\,9 (modules relative to a ring)}
\vfill
\TermRow{67}{Modulbasis}{module bases}{7}{4}{Noether, trans. Berlyne}{\S\,1, definition of ideal basis and footnote 8 (ideals called modules)}
\vfill
\TermRow{68}{Norm}{norm}{31}{7}{Milne}{Ch. 2, p.~31, Proposition 2.19}
\vfill
\TermRow{69}{Nullideal}{zero ideal}{31}{20}{Bosch}{\S\,1.1, p.~11, Definition 3}
\vfill
\TermRow{70}{Nullteiler}{zero divisors}{31}{21}{Jacobson}{\S\,2.2, Types of Rings}
\vfill
\TermRow{71}{Ordnung}{order}{2}{1}{Glenn}{\S\,2.2.1 (Glenn's degree in coefficients corresponds to Noether's order here)}
\vfill
\TermRow{72}{Ordnung}{order}{31}{12}{Rothkegel}{\S\,1, p.~155}
\vfill
\TermRow{73}{Ordnung der Gruppe}{order of the group}{7}{3}{Noether, trans. McLarty}{\S\,2, p.~2}
\vfill
\TermRow{74}{Polaren}{polars}{2}{1}{Glenn}{\S\,9.2.1, pp.~183–184}
\vfill
\TermRow{75}{Polarisation}{polarization}{2}{1}{Glenn}{\S\,9.2.1, pp.~183–184}
\vfill
\TermRow{76}{Polynomideale}{Polynomial Ideals}{22}{4}{Noether, trans. Berlyne}{\S\,10, polynomial rings}
\vfill
\TermRow{77}{Primideale}{prime ideals}{19}{4}{Noether, trans. Berlyne}{\S\,4, Definition III, p.~16}
\vfill
\TermRow{78}{Primäre Ideale}{Primary Ideals}{19}{4}{Noether, trans. Berlyne}{\S\,4, Definition III, p.~16}
\clearpage\TermHeading
\vfill
\TermRow{79}{primären Komponenten}{primary components}{19}{4}{Noether, trans. Berlyne}{Introduction, p.~3}
\vfill
\TermRow{80}{Primärideal}{primary ideal}{25}{4}{Noether, trans. Berlyne}{\S\,4, Definition III}
\vfill
\TermRow{81}{Primärideale}{primary ideals}{24}{4}{Noether, trans. Berlyne}{\S\,4, Definition III}
\vfill
\TermRow{82}{Quotientenkörper}{quotient field}{30}{7}{Milne}{Definition 2.8, p.~28 (field of fractions)}
\vfill
\TermRow{83}{Quotientenring}{quotient ring}{30}{20}{Bosch}{\S\,1.2, p.~21, Example (2) (total quotient ring)}
\vfill
\TermRow{84}{Rationalbasis}{rational basis}{5}{6}{Milne}{Theorem 9.19, p.~117 (field generation, one-variable case)}
\vfill
\TermRow{85}{rationalen Funktionenkörpern}{rational function fields}{6}{10}{Stichtenoth}{Example 1.1.3, p.~1 (one variable)}
\vfill
\TermRow{86}{Reduzent}{reducer}{2}{2}{Glenn}{\S\S\,8–9, pp.~222–225 (reducible modulus and form-sequence, Noether's particular definition is in paper 2, \S\,3)}
\vfill
\TermRow{87}{reduzible Formenreihe}{reducible form sequence}{2}{2}{Glenn}{\S\S\,8–9, pp.~222–225 (reducible modulus and form-sequences)}
\vfill
\TermRow{88}{relativ vollständiges System}{relatively complete system}{2}{1}{Glenn}{\S\,5.1.1, pp.~108–109}
\vfill
\TermRow{89}{Restklassenkörper}{residue-class field}{31}{7}{Milne}{Ch. 7, p.~127 (residue field)}
\vfill
\TermRow{90}{Restklassenring}{residue-class ring}{31}{7}{Milne}{Ch. 1, p.~14 (quotient ring)}
\vfill
\TermRow{91}{Resultanten}{Resultants}{22}{9}{Verschelde}{Lecture 2, Resultants}
\vfill
\TermRow{92}{Riemannschen Fläche}{Riemann surface}{14}{6}{Milne}{Example 9.15(b), p.~117}
\vfill
\TermRow{93}{Satz von der endlichen Kette}{theorem on the finite chain}{19}{4}{Noether, trans. Berlyne}{\S\,1, Theorem I, p.~8 (ascending chain condition)}
\vfill
\TermRow{94}{simultane System zweier quadratischen Formen}{simultaneous system of two quadratic forms}{2}{1}{Glenn}{\S\,9.2.4, pp.~188–190}
\vfill
\TermRow{95}{Spur}{trace}{31}{7}{Milne}{Ch. 2, p.~31, Proposition 2.19}
\clearpage\TermHeading
\vfill
\TermRow{96}{symbolischen Faltungsprozeß}{symbolic folding process}{4}{2}{Glenn}{\S\,9, pp.~224–225 (convolution)}
\vfill
\TermRow{97}{symbolischen Methode}{symbolic method}{3}{1}{Glenn}{\S\,4.3.1, pp.~82–83 (symbolical products)}
\vfill
\TermRow{98}{symmetrischen Funktionen}{symmetric functions}{7}{3}{Noether, trans. McLarty}{p.~1, \S\,1}
\vfill
\TermRow{99}{Teiler}{divisor}{19}{4}{Noether, trans. Berlyne}{\S\,1, p.~7}
\vfill
\TermRow{100}{Teilerkette}{divisor chain}{26}{4}{Noether, trans. Berlyne}{\S\,1, Theorem I (ascending chain condition)}
\vfill
\TermRow{101}{Teilerkettensatz}{divisor-chain theorem}{29}{4}{Noether, trans. Berlyne}{\S\,1, Theorem I, p.~8 (ascending chain condition)}
\vfill
\TermRow{102}{ternären biquadratischen Form}{ternary biquadratic form}{2}{1}{Glenn}{\S\S\,2.2.1, 9.2.1 (ternary homogeneous form of variable degree four)}
\vfill
\TermRow{103}{Transzendenzgrad}{transcendence degree}{29}{6}{Milne}{Ch. 9, preceding Example 9.15 and Proposition 9.16, pp.~116–117}
\vfill
\TermRow{104}{Überschiebung}{transvection}{2}{1}{Glenn}{\S\,9.2.1, pp.~183–184}
\vfill
\TermRow{105}{Unbestimmten}{indeterminates}{6}{6}{Milne}{\S\,1.5, p.~10}
\vfill
\TermRow{106}{unzerlegbare}{indecomposable}{33}{13}{Etingof et al.}{Definition 1.15, p.~8}
\vfill
\TermRow{107}{Variationsprobleme}{variational problems}{13}{5}{Noether, trans. Tavel}{abstract (problems in variation)}
\vfill
\TermRow{108}{Variationsrechnung}{calculus of variations}{13}{5}{Noether, trans. Tavel}{abstract}
\vfill
\TermRow{109}{Vielfachenkette}{multiple chain}{26}{15}{Stacks Project}{\S\,10.53, Definition 10.53.1 (descending chain condition)}
\vfill
\TermRow{110}{vollkommenem}{perfect}{31}{6}{Milne}{Proposition 2.24, p.~33}
\vfill
\TermRow{111}{Zahlkörpers}{number field}{30}{7}{Milne}{p.~2 (definition of algebraic number field)}
\vfill
\TermRow{112}{Zwischenkörper}{intermediate field}{29}{6}{Milne}{Ch. 9, Theorem 9.19, p.~117}
\vfill\clearpage
\Drop{symbols}{0}{Notation in the papers}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation in the papers}
\noindent The symbols below have the meanings given in the individual papers. Click a printed page number to open the corresponding passage. The two columns of links refer to the same printing.
\newcommand{\UseSymbol}[4]{\par\addvspace{10pt}\noindent\begin{minipage}{\linewidth}
\raggedright\noindent{\color{Ink}\large #3}\hfill{\sffamily\small Paper #1\quad\Go{de-f-#1-#2}{Original #2}\quad\Go{en-f-#1-#2}{English #2}}\par\smallskip
#4\par\vskip 8pt\Rule\end{minipage}\par}
\UseSymbol{2}{23}{\textit{Ordnung} and \textit{Grad}}{In the note on Maisano, \emph{order} counts degree in the coefficients, \emph{degree} counts degree in the variables. Other accounts reverse these names. Compare \Go{ref-1}{Glenn, §2.2.1}.}
\UseSymbol{2}{25}{\( f=a_x^4 \)}{The symbolic fourth power represents the ternary quartic. In the list of symbols, \(a,b,c\) are letters of the symbolic calculus. The bracket \((abc)\) represents a determinant. The two \Go{de-table-1}{original} and \Go{en-table-1}{translated} tables sort the forms by their degrees in \(x\) and \(u\).}
\UseSymbol{6}{183}{\textit{Integritätsbasis}}{In Definition VI an \Go{g-47}{integrity basis} is a finite family of polynomials in terms of which every polynomial of the domain is a polynomial with coefficients in \(\Omega\). Compare \Go{ref-16}{Desmorat et al., Definition 4.1} for the invariant case. An \emph{integral basis} of a module in paper~15 has a different role.}
\UseSymbol{9}{103}{\(\mathfrak G\)}{Here the Fraktur letter denotes a domain of numbers. The conditions I–IV at the opening specify closure, representation by quotients, and which rational or algebraic numbers the domain contains.}
\UseSymbol{13}{237}{\(\psi_i,\ \delta u_i,\ \mathrm{Div}\,A\)}{The \(\psi_i\) are the Lagrange expressions and the \(\delta u_i\) the variations. The divergence sums \(\partial A_i/\partial x_i\) over the independent variables. In (3), on \Go{de-f-13-238}{p.~238} (\Go{en-f-13-238}{English}), it occurs with a plus sign on the side containing \(\delta f\).}
\UseSymbol{19}{30}{\( f\equiv0(\mathfrak M),\quad\mathfrak N\equiv0(\mathfrak M)\)}{The first congruence says that \(f\) belongs to the ideal \(\mathfrak M\). In the second, \(\mathfrak M\) divides \(\mathfrak N\). In modern inclusion notation this means \(\mathfrak N\subseteq\mathfrak M\). Their order matters.}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Ideals, orders and representations}
\UseSymbol{19}{30}{\( \mathfrak D=(\mathfrak A,\mathfrak B) \)}{In the same divisibility convention the greatest common divisor consists of sums \(a+b\) with \(a\in\mathfrak A\) and \(b\in\mathfrak B\). This is the ideal now usually written \(\mathfrak A+\mathfrak B\).}
\UseSymbol{30}{30}{\( \mathfrak R,\ e \)}{The fixed subring \(\mathfrak R\) contains the multiplicative identity \(e\). In §1, modules, orders and integrality are understood relative to this ring. Here \emph{order} has its number-theoretic sense.}
\UseSymbol{31}{92}{\( \gamma\alpha_i=\sum_j c_{ji}\alpha_j \)}{The \(i\)th column of \(C\) gives the coefficients of the product with the \(i\)th basis element. Noether arranges the basis as a row. A change of basis by \(P\) gives \(P^{-1}CP\) on \Go{de-f-31-93}{p.~93} (\Go{en-f-31-93}{English}).}
\UseSymbol{33}{71}{\(\mathfrak G,\ P,\ a\mapsto A\)}{Here \(\mathfrak G\) denotes a group, \(P\) the field of coefficients. The representation sends \(ab\) to \(AB\). On \Go{de-f-33-72}{p.~72} (\Go{en-f-33-72}{English}) the letter read here as \(\mathfrak H\) denotes a group with operators.}

\UseSymbol{35}{65}{\(\mathfrak I,\ \mathfrak M(\mathfrak I)\)}{A function \(g(x)\) belongs to the maximal domain if \(a\cdot g(x)\) belongs to \(\mathfrak I\) for some nonzero integer \(a\). The problem concerns these denominators. As in \Go{de-f-6-183}{paper~6} (\Go{en-f-6-183}{English}), the word \emph{finite} applied here to the integral domain means generated by finitely many functions. Its elements can be infinite in number.}
\Subhead{Three uses of the word \emph{basis}}
\noindent A \Go{g-84}{rational basis} permits rational expressions. An \Go{g-47}{integrity basis} permits polynomial expressions. For a \Go{g-67}{module basis}, the expressions are linear, with coefficients in the indicated ring. In each case the paper specifies the coefficient domain and the requirements on the generators.

\clearpage
\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it. Linked editions and translations supply terminology and points of comparison.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize Entries\enspace #3\strut}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Oliver E. Glenn, A Treatise on the Theory of Invariants, Ginn and Co., 1915, Project Gutenberg eBook 9933 (2015 retypesetting, section and page locators refer to that version).\enspace\href{https://www.gutenberg.org/ebooks/9933}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2},\enspace \Go{g-5}{5},\enspace \Go{g-20}{20},\enspace \Go{g-23}{23},\enspace \Go{g-24}{24},\enspace \Go{g-27}{27},\enspace \Go{g-36}{36},\enspace \Go{g-51}{51},\enspace \Go{g-59}{59},\enspace \Go{g-60}{60},\enspace \Go{g-61}{61},\enspace \Go{g-65}{65},\enspace \Go{g-71}{71},\enspace \Go{g-74}{74},\enspace \Go{g-75}{75},\enspace \Go{g-88}{88},\enspace \Go{g-94}{94},\enspace \Go{g-97}{97},\enspace \Go{g-102}{102},\enspace \Go{g-104}{104}}
\GRef{2}{Oliver E. Glenn, A Memoir on the Invariants of Biternary Quantics, American Journal of Mathematics 50 (1928), 209–230.}{\Go{g-26}{26},\enspace \Go{g-86}{86},\enspace \Go{g-87}{87},\enspace \Go{g-96}{96}}
\GRef{3}{Emmy Noether, The Finiteness Theorem for Invariants of a Finite Group, English translation by Colin McLarty of the 1916 paper, arXiv:1503.07849v1, 2015.\enspace\href{https://arxiv.org/abs/1503.07849v1}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19},\enspace \Go{g-29}{29},\enspace \Go{g-32}{32},\enspace \Go{g-33}{33},\enspace \Go{g-35}{35},\enspace \Go{g-73}{73},\enspace \Go{g-98}{98}}
\GRef{4}{Emmy Noether, Ideal Theory in Rings (Idealtheorie in Ringbereichen), English translation by Daniel Berlyne of the 1921 paper, arXiv:1401.2577v1, 2014.\enspace\href{https://arxiv.org/abs/1401.2577v1}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17},\enspace \Go{g-40}{40},\enspace \Go{g-45}{45},\enspace \Go{g-54}{54},\enspace \Go{g-56}{56},\enspace \Go{g-66}{66},\enspace \Go{g-67}{67},\enspace \Go{g-76}{76},\enspace \Go{g-77}{77},\enspace \Go{g-78}{78},\enspace \Go{g-79}{79},\enspace \Go{g-80}{80},\enspace \Go{g-81}{81},\enspace \Go{g-93}{93},\enspace \Go{g-99}{99},\enspace \Go{g-100}{100},\enspace \Go{g-101}{101}}
\GRef{5}{Emmy Noether, Invariant Variation Problems, translated by M. A. Tavel, Transport Theory and Statistical Physics 1 (1971), 183–207, arXiv:physics/0503066v3, 2018.\enspace\href{https://arxiv.org/abs/physics/0503066v3}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10},\enspace \Go{g-13}{13},\enspace \Go{g-21}{21},\enspace \Go{g-25}{25},\enspace \Go{g-46}{46},\enspace \Go{g-58}{58},\enspace \Go{g-64}{64},\enspace \Go{g-107}{107},\enspace \Go{g-108}{108}}
\GRef{6}{James S. Milne, Fields and Galois Theory, version 5.10, September 2022.\enspace\href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3},\enspace \Go{g-6}{6},\enspace \Go{g-52}{52},\enspace \Go{g-62}{62},\enspace \Go{g-84}{84},\enspace \Go{g-92}{92},\enspace \Go{g-103}{103},\enspace \Go{g-105}{105},\enspace \Go{g-110}{110},\enspace \Go{g-112}{112}}
\GRef{7}{James S. Milne, Algebraic Number Theory, version 3.08, July 2020.\enspace\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15},\enspace \Go{g-22}{22},\enspace \Go{g-30}{30},\enspace \Go{g-31}{31},\enspace \Go{g-34}{34},\enspace \Go{g-68}{68},\enspace \Go{g-82}{82},\enspace \Go{g-89}{89},\enspace \Go{g-90}{90},\enspace \Go{g-95}{95},\enspace \Go{g-111}{111}}
\GRef{8}{Peter J. Olver, Differential Invariant Algebras, manuscript dated November 16, 2018.\enspace\href{https://www-users.cse.umn.edu/~olver/mf_/dia.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}}
\GRef{9}{Jan Verschelde, Analytic Symbolic Computation, Lecture 2, Elimination Methods, University of Illinois Chicago.\enspace\href{https://homepages.math.uic.edu/~jan/mcs563/mcs563notes/lec02.html}{\sffamily\footnotesize [Online]}}{\Go{g-18}{18},\enspace \Go{g-91}{91}}
\GRef{10}{Henning Stichtenoth, Algebraic Function Fields and Codes, 2nd edition, Graduate Texts in Mathematics 254, Springer, 2009.}{\Go{g-4}{4},\enspace \Go{g-28}{28},\enspace \Go{g-85}{85}}
\GRef{11}{Keith Conrad, The Different Ideal, expository notes.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/different.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9},\enspace \Go{g-12}{12}}
\GRef{12}{Beata Rothkegel, Maximality of Orders in Number Fields, Banach Center Publications 121 (2020), 155–160. DOI 10.4064/bc121-14.}{\Go{g-42}{42},\enspace \Go{g-72}{72}}
\GRef{13}{Pavel Etingof, Oleg Golberg, Sebastian Hensel, Tiankai Liu, Alex Schwendner, Dmitry Vaintrob and Elena Yudovina, Introduction to Representation Theory, arXiv:0901.0827v5.\enspace\href{https://arxiv.org/abs/0901.0827v5}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8},\enspace \Go{g-38}{38},\enspace \Go{g-39}{39},\enspace \Go{g-53}{53},\enspace \Go{g-106}{106}}
\GRef{14}{Garrett Birkhoff, Lattice Theory, revised edition, American Mathematical Society Colloquium Publications 25, 1948.}{\Go{g-37}{37},\enspace \Go{g-44}{44},\enspace \Go{g-57}{57}}
\GRef{15}{The Stacks Project Authors, The Stacks Project, Section 10.53, Artinian Rings, tag 00J4.\enspace\href{https://stacks.math.columbia.edu/tag/00J4}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14},\enspace \Go{g-109}{109}}
\GRef{16}{Boris Desmorat, Marc Olive, Nicolas Auffray, Rodrigue Desmorat and Boris Kolev, Computation of Minimal Covariants Bases for 2D Coupled Constitutive Laws, arXiv:2007.01576v2, 2023.\enspace\href{https://arxiv.org/abs/2007.01576v2}{\sffamily\footnotesize [Online]}}{\Go{g-47}{47},\enspace \Go{g-48}{48}}
\GRef{17}{Jean-Pierre Serre, Topics in Galois Theory, notes by Henri Darmon, 1991 Harvard-course manuscript.\enspace\href{https://www.math.mcgill.ca/~darmon/pub/Articles/Serre/c.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-43}{43}}
\GRef{18}{Erich Kaltofen, Fast Parallel Absolute Irreducibility Testing, Journal of Symbolic Computation 1 (1985), 57–67.}{\Go{g-1}{1}}
\GRef{19}{Diane Maclagan, Algebraic Geometry, lecture notes by Florian Bouyer, 2011.\enspace\href{https://warwick.ac.uk/fac/sci/maths/people/staff/fbouyer/algebraic_geometry_lecture_notes.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}}
\GRef{20}{Siegfried Bosch, Algebraic Geometry and Commutative Algebra, 2nd edition, Universitext, Springer, 2022. DOI 10.1007/978-1-4471-7523-0.}{\Go{g-16}{16},\enspace \Go{g-41}{41},\enspace \Go{g-55}{55},\enspace \Go{g-69}{69},\enspace \Go{g-83}{83}}
\GRef{21}{Nathan Jacobson, Basic Algebra I, 2nd edition, W. H. Freeman, 1985.}{\Go{g-49}{49},\enspace \Go{g-50}{50},\enspace \Go{g-63}{63},\enspace \Go{g-70}{70}}
\clearpage
\Drop{edition}{0}{Texts, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Texts, sources and credits}
\noindent This selection follows the numbering of Emmy Noether's \emph{Gesammelte Abhandlungen}. It contains papers 1–16, 18–31, 33, 35 and 36. Papers 1 and 3 are the shorter announcements preceding papers 2 and 4. In each pair the titles coincide.

Paper~34 is omitted as a precaution. Noether describes B.\,L. van der Waerden's account of her 1927--28 lectures as a free adaptation that they prepared for print together (\emph{Mathematische Zeitschrift}~30 (1929), p.~641, note~1). His contribution to the wording may still be protected by copyright in the European Union.

\Subhead{Reading the two texts}
The \Go{list-1}{contents} give the page of each paper in both parts. The language switch at the head of a page opens the other version of the indicated paper. The numbers in the outer margin refer to the original printing. Each opens a corresponding passage in the other language. A number identifies material on that printed page, whose beginning need not coincide with a line break here. References in the historical text retain their own pagination.

The two tables following paper~2 are divided into panels. The key from Table~I is repeated throughout. The links above the panels select rows by degree in \(u\). Open \Go{de-table-1}{Table~I} or \Go{de-table-2}{Table~II} in German, or \Go{en-table-1}{Table~I} or \Go{en-table-2}{Table~II} in English. Links in the historical contents of \Go{de-14}{paper~14} and \Go{de-19}{paper~19} lead to the corresponding sections, as do the links in the \Go{en-14}{first} and \Go{en-19}{second} translated lists.

\Subhead{The printed texts}
The German texts are AI transcriptions of the original publications. The source for each paper is identified at its head. This reading edition retains editorial emendations of apparent misprints from the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/sources/noether}{German edition} and its \href{https://github.com/KokunoYumeto/emmy-noether-en}{English counterpart}. The line breaks follow the layout of this reader. In paper~2, pp.~76–78, three indistinct subscripts \(\nu\) are supplied from the repeated sequence on p.~77 and \Go{de-table-2}{Table~II}. Table~I retains the reading \( (KHu)^2 \) at degrees \(x=4\), \(u=9\), following the form in \S\,12. The English texts are AI translations. The bracketed qualification on the zero function in paper~6, p.~174, is editorial. Note markers follow local usage and can repeat. In paper~9, p.~103, the supplied number [434] identifies the first page of E.~Zermelo's article in \emph{Mathematische Annalen}~75 (1914), 434–442.

Paper~21 is Noether's contribution to R.~Weitzenböck's \emph{Differentialinvarianten}. Paper~22 is Kurt Hentzelt's work, edited by Noether. Paper~33 was presented at the Bologna congress of 1928. The date given here is the imprint date of \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1928.2/ICM1928.2.ocr.pdf}{volume II of the proceedings}. The Russian summary printed with paper~35 appears at the end of that paper. Its English translation follows the translated paper.

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-5.4 Pro and GPT-5.6 Sol (ultra) worked on the German transcription. GPT-5.6 Sol produced most of the English translation. GPT-6 Astra (ultra) edited and typeset the English and supplied editorial readings in papers 4, 6, 15 and 31. Anthropic Claude Opus 5.5 (max) compared the German with scans, aligned formulas, edited notes and prepared the selection in pdf\LaTeX. OpenAI GPT-6.2 Sol (max) translated additional notes and the closing paragraph of paper~13.\par\smallskip
\noindent GPT-6.2 Sol (ultra) compared the two texts, revised the English and compiled the glossary. Google Gemini 4 Neon (extra high) compared parallel passages and selected scans. Anthropic Claude Opus 5.5 (high) and Gemini checked the layout and selected readings in a proof copy. OpenAI Codex with GPT-6.3 Astra (max) edited the texts, checked readings against print and prepared the navigation, notation guide and typesetting.\par\smallskip
\noindent The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The cited works retain their own terms.\par\endgroup

\clearpage\Drop{further}{0}{The translations into other languages}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{The translations into other languages}
\noindent Each language follows the German text of this reader, paper by paper, with the same numbers in the outer margin. Formulas, note marks and page numbers are taken from the German by script. The words inside formulas are translated. Names of persons are kept in Latin script; Noether's own name stands in the script of the language at the head of a paper. Titles of cited works stay in their own language.

\Subhead{How the texts were made and read}
\noindent The Chinese, Japanese and Korean texts were translated mainly by OpenAI GPT-5.6 Sol (ultra), then corrected and typeset by GPT-6 Astra (ultra) and Anthropic Claude Opus 5.5 (max); GPT-6.2 Sol (max) supplied passages that were missing in the Chinese and Japanese. The Chinese text in traditional characters is the one in simplified characters, converted with OpenCC.

Anthropic Claude Opus 5.6 (extra high) then read every paper in each of these languages whole beside the German and corrected it. Claude Opus 5.6 (max) settled the terms of each language, prepared the glossaries and notation guides, and built the pages. All of this is the work of AI. Corrections are welcome in the \href{https://github.com/KokunoYumeto/emmy-noether/issues}{issues of the edition's repository}.

\Subhead{Chinese, Japanese and Korean characters}
\noindent Not every \TeX{} system has fonts for these scripts. The files that end in \verb|-glyphs.tex| therefore hold the shape of each character that is used, drawn after Noto Serif CJK and Noto Sans CJK (Adobe and Google, SIL Open Font License 1.1), and \verb|glyphsource.sty| puts it in its place. The text in the source is ordinary Unicode, and it can be searched and copied in the PDF. These font data remain under that licence, whose text stands at the top of each of the files, and are not covered by the CC0 dedication of this edition.

\Subhead{The glossaries}
\noindent The glossary at the end of each language has the same numbers as the German–English one. A reference names a textbook, article or thesis in that language and a page on which the term stands; for Korean it names the entry in the dictionary of the Korean Mathematical Society. The references were checked by script. A dash marks a term for which no such source was found, and the rendering is then a proposal. Some of Noether's own terms, such as \emph{Integritätsbasis}, \emph{Reduzent} or \emph{Teilerkettensatz}, are rendered literally, so that her vocabulary stays visible beside the terms in use today.

\Subhead{Translating the source into a further language}
\noindent The files of this edition can serve as the starting point. In each language file the formulas, the commands \verb|\NFolio| (printed page), \verb|\Example| (glossary example), \verb|\PaperStart| and the note marks stay as they are. The running text, the words inside \verb|\text{...}| and the headings are translated. The glossary and the notation guide are in the files that end in \verb|-guide.tex|.

\Subhead{The other volume}
\noindent The same papers in Spanish, French, Russian, Ukrainian and Vietnamese, with the German and the English, form a volume of their own: \href{https://hexagonmath.org/2612.03292}{hexagon:2612.03292}.

\end{document}